\documentclass[10pt]{amsart}
\pdftrailerid{}
\usepackage{mathtools,amssymb}
\usepackage{booktabs,array}
\usepackage{enumitem,needspace,etoolbox}
\IfFileExists{setspace.sty}{\usepackage{setspace}}{}
\providecommand{\setstretch}[1]{\linespread{#1}\selectfont}
\usepackage{alphalph,mathrsfs,xcolor,xurl,tabularx,longtable}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\setlist[enumerate]{font=\normalfont}
\usepackage[a4paper,left=2.8cm,right=2.8cm,top=3cm,bottom=3cm]{geometry}
\usepackage[hidelinks,hypertexnames=false,bookmarksdepth=1]{hyperref}
\AddToHook{cmd/subsection/before}{\Needspace{4\baselineskip}}
\AddToHook{cmd/subsubsection/before}{\Needspace{6\baselineskip}}
\renewcommand{\arraystretch}{1.08}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{reductiontheorem}{Theorem}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem{thm}[theorem]{Theorem}
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[theorem]{Example}
\newtheorem{rem}[theorem]{Remark}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\proj}{proj}
\newcommand{\Cent}{\mathrm{C}}
\newcommand{\Norm}{\mathrm{N}}
\newcommand{\Zent}{\mathrm{Z}}
\newcommand{\Osub}{\mathrm{O}}
\newcommand{\Db}{D^{\mathrm{b}}}
\newcommand{\Kb}{K^{\mathrm{b}}}
\newcommand{\Ltensor}{\mathbin{\otimes^{\mathbf{L}}}}
\makeatletter
\patchcmd{\@tocline}{\hfil\hbox}
  {\nobreak\leaders\hbox{\normalfont\kern.25em.\kern.25em}\hfill\hbox}
  {}{}
\patchcmd{\abstract}{\leftmargin3pc}{\leftmargin4pc}{}{}
\makeatother
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\HH}{\mathrm{H}}
\newcommand{\Frob}{\mathop{\mathrm{Fr}}\nolimits}
\newcommand{\br}{\operatorname{Br}}
\newcommand{\add}{\operatorname{add}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\tG}{\widehat G}
\newcommand{\tH}{\widehat H}
\newcommand{\tX}{\widehat X}
\newcommand{\tb}{\widehat b}
\newcommand{\tc}{\widehat c}
\newcommand{\iso}{\cong}
\newcommand{\hs}{\simeq}
\newcommand{\kk}{\overline{\FF}_p}
\newcommand{\via}[2]{{}^{#1}\!#2}
\newcommand{\dual}{^{\vee}}
\newcommand{\DD}{\Delta}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\ob}{\mathfrak{b}}
\newcommand{\oc}{\mathfrak{c}}
\newcommand{\Ext}{\operatorname{Ext}}
\allowdisplaybreaks
\renewcommand{\le}{\leqslant}
\renewcommand{\leq}{\leqslant}
\renewcommand{\ge}{\geqslant}
\renewcommand{\geq}{\geqslant}
\hypersetup{pdftitle={The Kessar--Linckelmann refinement of Broué's abelian defect group conjecture and the Broué--Digne--Michel conjectures},pdfkeywords={abelian defect group, splendid Rickard equivalence, Brauer map, quasisimple group, Deligne--Lusztig variety, cyclotomic Hecke algebra}}
\title[Abelian defect groups and Deligne--Lusztig varieties]{The Kessar--Linckelmann refinement of\\Brou\'e's abelian defect group conjecture\\and the Brou\'e--Digne--Michel conjectures}
\date{}
\AtBeginDocument{\begingroup\small\setbox0=\hbox{$\mathrm{A}_0$}\footnotesize\setbox0=\hbox{$\mathrm{A}_0$}\endgroup}
\begin{document}

\begin{abstract}
This preprint provides a candidate proof for the
Kessar--Linckelmann refinement of
Brou\'e's abelian defect group conjecture
and the Brou\'e--Digne--Michel conjectures.
For principal blocks, Craven and Rouquier
reduced several forms of Brou\'e's conjecture
to simple groups.
For arbitrary blocks with abelian defect groups,
the proposed proof reduces the construction
of a splendid Rickard equivalence with the Brauer
correspondent to blocks of quasisimple groups,
without a splitting field hypothesis.
Tang's preprint~\cite{Tang} proves Brou\'e's abelian defect group
conjecture for $p=2$, and the present preprint
acknowledges the priority. For completeness,
the present preprint gives an independent proof for this case.
For parabolic Deligne--Lusztig varieties associated
with non-extendable periodic elements, the cohomology
groups with compact support in distinct degrees have
no common irreducible constituent over
$\overline{\mathbb{Q}}_\ell$, where $\ell$ differs from the defining prime.
The braid group action induces an isomorphism
from a cyclotomic Hecke algebra onto the endomorphism
algebra of the total cohomology as a module
for the finite reductive group.
The alternating trace is the Euler characteristic
of the variety times the canonical symmetrising trace.
\end{abstract}
\maketitle
\begingroup\renewcommand{\addcontentsline}[3]{}\section*{Some comments from the submitter}
Most of the length of the preprint comes from descriptions of detailed calculations for the sporadic groups.\par I would like to thank the people with whom I discussed this work. In November, I was asked whether I had worked on Brou\'e's abelian defect group conjecture, since people think AI is not good at this conjecture. I had deleted part of the data for a claimed proof of a generalisation of the conjecture because I had no time to read this experimental work and needed to save space on my laptop.\par The person who asked me has been working on the conjecture for many years, and one day I asked AI to quickly generate something to describe what was left. I was told that it contained promising new progress. It later took a couple of hours to recover a substantial part of the work. I then invited someone else who has also been working on the conjecture for many years to comment on this preprint.
\par I would like to thank them for warmly encouraging me to make the work public. I am also grateful to them for contacting mathematicians to whom they are close and who are most likely also working on the conjecture, to ask for their opinion on making the work public. I would also like to thank them for their kindness in promising to explain the decision to upload the preprint if anyone asks about it later.\par Nevertheless, I would like to hold only myself responsible for this release, because both the decision on the scope of the preprint and the final action of uploading it to Hexagon are my own.\par I have recently been advised by someone in my department that I should make my preprints public on platforms like Hexagon before sharing them with other people. Otherwise, it would be unfair to those who have no access to this knowledge. I appreciate the idea. It took me quite a lot of time to make the preprints more readable. I will make more preprints public later to make knowledge more accessible.
\par\endgroup\clearpage\setcounter{tocdepth}{1}\tableofcontents\setcounter{tocdepth}{2}
\part{Reduction to quasisimple groups}

\section{Introduction}

Let $p$ be a prime and let $G$ be a finite group. Suppose that a block of $G$ has an abelian defect group $P$.
Brou\'e's abelian defect group conjecture predicts a derived equivalence between the block algebra and its Brauer correspondent in $\Norm_G(P)$~\cite[Conjecture~6.7.10]{Linck}.
Brou\'e~\cite[Conjecture~6.1 and Question~6.2]{Broue} used the stabiliser of a maximal Brauer pair and asked about derived equivalences over a complete discrete valuation ring. Section~\ref{sec:introduction} explains the Morita equivalence over the residue field between the blocks of this stabiliser and of $\Norm_G(P)$.

This preprint concerns the refinement proposed by Kessar and Linckelmann~\cite[the paragraph following Theorem~1.12]{KL}.
Let $(K,\OO,k_0)$ be a $p$-modular system, so that $\OO$ is a complete discrete valuation ring with field of fractions $K$ of characteristic $0$ and residue field $k_0$ of characteristic $p$.
If $\ob$ is a block of $\OO G$ with abelian defect group $P$ and Brauer correspondent $\oc$ in $\OO \Norm_G(P)$, then there is a splendid Rickard equivalence between $\OO G\ob$ and $\OO \Norm_G(P)\oc$.
There is no splitting field hypothesis.
Kessar and Linckelmann~\cite[Theorem~1.12]{KL} proved this for nontrivial cyclic defect groups. For $p=2$, Tang~\cite[Theorem~1.1 and Corollary~8.3]{Tang} proved Brou\'e's conjecture over a splitting system and over every algebraically closed field of characteristic~$2$. The proof of Theorem~\ref{th:two} is independent of Tang's argument.
The general statement is Theorem~\ref{th:leftbound}.
Corollary~\ref{cor:original} gives Brou\'e's abelian defect group conjecture over every algebraically closed field of characteristic $p$.
Over each such field there is also a graded derived equivalence compatible with the Brauer map for every extension of index prime to $p$ stabilising the block, as in~\eqref{eq:brauercompat}.
\par In 2004 Navarro~\cite[p.~1139]{Navarro2004} proposed Galois versions of Dade's conjectures. The Kessar--Linckelmann refinement in the stronger form of Theorem~\ref{th:leftbound}\textup{(i)} implies the alternating sum formula of the \emph{Galois--Dade conjecture} for blocks with abelian defect groups. The argument is given after Corollary~\ref{cor:original}. For a reduction of the general conjecture to a condition on the universal covers of nonabelian simple groups, see~\cite[Theorem~14.69 and Corollary~14.71]{Feit26}.\par
For groups of Lie type some of the complexes giving splendid Rickard equivalences come from covers of Deligne--Lusztig varieties.
A second question concerns the action of braid groups on the cohomology with compact support of the varieties themselves, with coefficients in $\overline{\mathbb{Q}}_\ell$ for a prime $\ell$ different from the defining prime.
Theorem~\ref{bdm:main} addresses the Brou\'e--Digne--Michel conjectures on this action for non-extendable periodic elements.

The proof of Theorem~\ref{th:leftbound} begins over $k=\kk$.
A splendid Rickard complex need not be isomorphic to its image under the Frobenius automorphism $\Frob\colon a\mapsto a^p$ of $k$, even if its Brauer constructions at all nontrivial subgroups of the diagonal copy of $P$ are invariant.
Example~\ref{ex:A4} in Section~\ref{sec:tests} concerns $\mathfrak{A}_4$ at $p=2$.
For descent it suffices to find a complex fixed up to isomorphism by the powers of $\Frob$ stabilising the block of $kG$.
The proof of Theorem~\ref{th:criterion} uses descent over finite fields, following Miller~\cite[Theorem~6 and Corollary~8]{MG} and Kessar and Linckelmann~\cite[Lemma~6.4 and Theorem~6.5(b)]{KL}. The complex then lifts from $k_0$ to $\OO$, even when $\OO$ is ramified.
Suppose that a block $b$ of $kG$ covers a block $a$ of $kN$, where $N\lhd G$. A power of $\Frob$ fixing $b$ may send $a$ to a distinct $G$-conjugate.
The proof therefore treats group and field automorphisms simultaneously.

\subsection{The reduction}
Let $b$ be a block of $kG$ with abelian defect group $P$ and let $c$ be its Brauer correspondent in $kH$, where $H=\Norm_G(P)$.
Write $E$ for the inertial quotient of $b$, acting on $P$.
The pair $(\alpha,\sigma)\in\Aut(G)_P\times\langle\Frob\rangle$ acts on $kG$ by $\sum a_g g\mapsto\sum\sigma(a_g)\alpha(g)$.
Set
\[
 \mathcal{A}(G,b,P)=(\Aut(G)_P\times\langle\Frob\rangle)_b,\qquad
 \mathcal{I}(G,P)=\{(\operatorname{int}(h),1):h\in H\}.
\]
A subgroup $\Lambda$ of $\mathcal{A}(G,b,P)$ is \emph{admissible} if it contains $\mathcal{I}(G,P)$ and the image of $\Lambda\cap(\Aut(G)_P\times1)$ in $\operatorname{Out}(G)$ has order prime to $p$.
In particular, this restriction concerns only the pairs acting trivially on $k$.
For any subgroup of $\mathcal{A}(G,b,P)$ satisfying this restriction,
adjoining $\mathcal{I}(G,P)$ preserves it. Indeed $\mathcal{I}(G,P)$
is normal and its image in $\Out(G)$ is trivial.
Consider the following condition on $b$.
\begin{equation}\label{eq:strong}
\begin{gathered}
 \text{For every admissible $\Lambda$ there exists a normalised splendid Rickard}\\
 \text{complex for $kGb$ and $kHc$ fixed up to isomorphism by $\Lambda$.}
\end{gathered}
\end{equation}
The normalisation is given in~\eqref{eq:normal}. The complex may depend on $\Lambda$. Since the defect groups of $b$ are conjugate in $G$, condition~\eqref{eq:strong} is independent of the choice of $P$.

\begin{thm}\label{th:main}
Let $d$ be a positive integer or $\infty$. Suppose that condition~\eqref{eq:strong} fails for some block of a finite group with abelian defect group of order at most $d$. Then every such counterexample $(G,b)$ for which $(|G:\Zent(G)|,|G|)$ is least in lexicographic order has the following properties.
\begin{enumerate}
\item[\textup{(i)}] $G$ is quasisimple and $\Zent(G)$ is a cyclic $p'$-group.
\item[\textup{(ii)}] The central character of $b$ on $\Zent(G)$ is faithful.
\item[\textup{(iii)}] $1<|P|\le d$ and $P=[P,E]$.
\end{enumerate}
In particular, if~\eqref{eq:strong} holds for every block with abelian defect group satisfying \textup{(i)}--\textup{(iii)}, then it holds for all blocks over $k$ with abelian defect group of order at most $d$, and the Kessar--Linckelmann refinement holds for all such defect groups over arbitrary $p$-modular systems.
\end{thm}

By definition, the sufficient condition at the end of Theorem~\ref{th:main} holds for a simple group $S$ if~\eqref{eq:strong} holds for every block with abelian defect group satisfying \textup{(i)}--\textup{(iii)} and $G/\Zent(G)\iso S$. Unless a bound is specified, take $d=\infty$.

For principal blocks Craven and Rouquier~\cite[Theorem~4.35]{ar10101378} gave a reduction to simple groups involving extensions of index prime to $p$.
For arbitrary blocks with abelian defect groups, the construction of graded derived equivalences compatible with the Brauer map reduces to the case of quasisimple groups~\cite[Theorem~1.1]{GradedReduction}.
Theorem~\ref{th:main} gives a corresponding reduction for the splendid Rickard complexes in~\eqref{eq:strong}.
By Proposition~\ref{prop:graded}, condition~\eqref{eq:strong} gives a graded derived equivalence compatible with the Brauer map for each extension of index prime to $p$ stabilising $b$.
To prove~\eqref{eq:strong} for the quasisimple groups, it remains to construct a splendid complex and determine its isomorphism class under the simultaneous action on the group and the field.

Sections~\ref{sec:top}--\ref{sec:min} give the proof of Theorem~\ref{th:main}. For extensions of index prime to $p$, requiring conjugation on the Brauer construction at $\DD P$ determines the extension of the action on the complex up to isomorphism by Lemma~\ref{lem:action}. For $Z=\Cent_P(E)$, Theorem~\ref{th:remove} reduces the problem to $\Cent_G(Z)/Z$. For a covered block of defect $0$, the proof uses a central extension associated with a matrix algebra and applies the Brauer construction to a resolution of the Morita bimodule to obtain the complex for the normalisers.

Sections~\ref{sec:introduction}--\ref{sec:sporadic} concern graded derived equivalences and the actions on the blocks of quasisimple groups. In the induction of Section~\ref{sec:bounded}, Proposition~\ref{prop:graded} shows that~\eqref{eq:brauercompat} is available for all blocks with smaller abelian defect groups, without a bound on the group order.
The construction of splendid Rickard complexes with the required invariance begins in Section~\ref{sec:singer} with blocks whose inertial quotient is cyclic.
Theorem~\ref{th:two} establishes~\eqref{eq:strong} for $p=2$.
For odd $p$, Theorems~\ref{th:alternating} and~\ref{th:jaall} and Corollary~\ref{cor:gudirect} treat alternating, projective special linear and projective special unitary simple quotients.
For certain blocks associated with maximal tori, Theorem~\ref{th:dlsplendid} constructs splendid Rickard complexes from Deligne--Lusztig varieties.
For $p=3$ and $|P|\le9$ with $P$ a Sylow $3$-subgroup of $G$, Theorem~\ref{th:principalnine} constructs a complex for the principal block whose isomorphism class is fixed by the whole of $\mathcal{A}(G,b,P)$.
Section~\ref{sec:scope} proves Theorem~\ref{th:leftbound} by combining these results with the classification of finite simple groups, using Table~\ref{tab:sporadic} for the sporadic cases.

\subsection{The criterion}
Write $A=kGb$, $B=kHc$ and $\FF_p[b]$ for the field generated over $\FF_p$ by the coefficients of $b$.
For a block $\ob$ of $\OO G$ let $\overline{\ob}$ be its image in $k_0G$.
Compare idempotents of $k_0G$ and $kG$ in the group algebra over an algebraically closed field containing $k_0$ and $k$.
In this algebra $\overline{\ob}$ is a sum of block idempotents $b$ of $kG$, namely those for which $b\overline{\ob}=b$.
The same convention applies to other finite groups.
Fix a maximal $b$-Brauer pair $(P,e)$. It is also a maximal $c$-Brauer pair. Then
\[
 C=\Cent_G(P)=\Cent_H(P),\qquad I=\Norm_H(P,e),\qquad E=I/C.
\]
For $Q\le P$ let $(Q,e_Q)$ and $(Q,f_Q)$ be the Brauer pairs contained in $(P,e)$ for $b$ and $c$, respectively.
Write $A_Q=k\Cent_G(Q)e_Q$ and $B_Q=k\Cent_H(Q)f_Q$.

For a cochain complex $U$, write $U\langle a\rangle=U[-a]$. In particular, $U\langle a\rangle$ is concentrated in degree $a$ if $U$ is concentrated in degree $0$.
Denote the dual over $k$ by $U\dual$.
A \emph{splendid Rickard complex} $X$ from $B$ to $A$ is a bounded complex of $p$-permutation $(A,B)$-bimodules whose indecomposable summands in each degree have twisted diagonal vertices and such that
\[
 X\otimes_B X\dual\hs A,\qquad X\dual\otimes_A X\hs B
\]
in the homotopy categories of bimodules. Take \emph{minimal} representatives, that is, complexes without nonzero contractible direct summands.
For a $p$-subgroup $R$ of $G\times H$, write $X(R)$ for the complex obtained by applying the Brauer construction to each term and each differential of $X$.
$X$ is \emph{normalised} if all vertices are contained in $\DD P$ up to conjugation and
\begin{equation}\label{eq:normal}
      X(\DD P)\iso kC c \quad\text{in degree $0$}
\end{equation}
as complexes of modules for $(C\times C)\DD H$, where $(u,v)\in C\times C$ acts by $x\mapsto uxv^{-1}$ and $\DD H$ acts by conjugation.
For principal blocks Rouquier~\cite[p.~120]{Rouq01} uses the term normalised for an equivalence sending the trivial module to the trivial module. The convention here concerns the Brauer construction at $\DD P$.
Lemma~\ref{lem:top} shows how to obtain this normalisation.

For a $kR$-module $M$, where $R$ is a finite $p$-group, the Brauer construction is $M(R)=M^R/\sum_{S<R}\Tr_S^R(M^S)$.
If $M$ has an $R$-stable basis, then the images of the basis elements fixed by $R$ form a basis of $M(R)$.
For the conjugation action of a $p$-subgroup $R$ of $G$, the Brauer map $\br_R\colon(kG)^R\to k\Cent_G(R)$ is the restriction of the projection onto $k\Cent_G(R)$. In particular, $c=\br_P(b)$.
For a normalised $X$ and $Q\le P$ write
\begin{equation}\label{eq:family}
 X_Q=e_Q X(\DD Q) f_Q,\qquad
 \TT_Q(X)=\add_{K^b(A_Q\text{-}\proj)} X_Q .
\end{equation}
Thus $X_1=X$. In forming $\TT_Q(X)$, regard $X_Q$ as a complex of left $A_Q$-modules and take its additive closure in the homotopy category of bounded complexes of finitely generated projective $A_Q$-modules. Only the isomorphism classes of the indecomposable summands of this tilting complex matter.

Let $\Gamma\le\mathcal{A}(G,b,P)$. For $\gamma=(\alpha,\sigma)\in\Gamma$, let $\via{\gamma}{X}$ be obtained by twisting both actions by $\alpha$ and the scalars by $\sigma$.
Explicitly, the additive map $x\mapsto\via{\gamma}{x}$ commutes with the differentials and satisfies
$\via{\gamma}{(a g x h^{-1})}=\sigma(a)\alpha(g)\via{\gamma}{x}\alpha(h)^{-1}$ for $a\in k$, $g\in G$ and $h\in H$.
Use the fixed pair $(P,e)$ in~\eqref{eq:family} also for $\via{\gamma}{X}$.
If $\gamma e\ne e$, one may compose $\gamma$ with conjugation by an element of $H$ sending $\gamma e$ to $e$. Indeed, for $\delta=(\operatorname{int}(h),1)$ with $h\in H$, the map $\via{\delta}{x}\mapsto hxh^{-1}$ is an isomorphism from $\via{\delta}{X}$ to $X$.

\begin{thm}\label{th:criterion}
Let $X$ be a normalised splendid Rickard complex from $B$ to $A$. Then the following conditions are equivalent.
\begin{enumerate}
\item[\textup{(i)}] For every $\gamma\in\Gamma$ and $Q\le P$ there is an integer $d_\gamma(Q)$ such that
\begin{equation}\label{eq:criterion}
       \TT_Q(\via{\gamma}{X})=\TT_Q(X)\langle d_\gamma(Q)\rangle .
\end{equation}
\item[\textup{(ii)}] There exists a normalised splendid Rickard complex $Y$ from $B$ to $A$ fixed up to isomorphism by $\Gamma$ such that for every $Q\le P$, $\TT_Q(Y)$ is a shift of $\TT_Q(X)$.
\end{enumerate}
In particular, if $\Gamma=\langle(1,\Frob^{[\FF_p[b]:\FF_p]})\rangle$ and \textup{(i)} holds, then the Kessar--Linckelmann refinement holds for every block $\ob$ of $\OO G$ such that $b\overline{\ob}=b$.
\end{thm}

Condition~\eqref{eq:criterion} includes $Q=1$ and concerns the complexes $X_Q$ obtained from a single $X$.
It suffices to know their indecomposable summands as complexes of left modules, up to a common shift for each $Q$. The main point is to show how to choose these shifts simultaneously and obtain a complex of bimodules with the required invariance.
For a direct product, the criterion applies even when conjugation by elements of the overgroup induces automorphisms which need not permute the factors.

\begin{thm}\label{th:products}
Let $G=G_1\times\cdots\times G_s$ be a normal subgroup of a finite group $\tG$, where the $G_i$ are directly indecomposable, and let $\tb$ be a block of $k\tG$ covering $b=b_1\otimes\cdots\otimes b_s$ of $kG$. Suppose that $p\nmid|\Stab_{\tG}(b):G|$ and that each $b_i$ has abelian defect group and satisfies at least one of the following conditions.
\begin{enumerate}
\item[\textup{(i)}] Its defect group is cyclic or a Klein four group.
\item[\textup{(ii)}] There is a Morita equivalence between the block algebra of $b_i$ and its Brauer correspondent induced by a bimodule with endopermutation source.
\end{enumerate}
Then the Kessar--Linckelmann refinement holds for every block $\ob$ of $\OO \tG$ such that $\tb\overline{\ob}=\tb$.
\end{thm}

In Theorem~\ref{th:products} the extension need not split, and the blocks $b_i$ need not be fixed by the Frobenius automorphism.
Theorem~\ref{th:criterion} applies to a group of pairs $(\alpha,\sigma)$ fixing $b$.
The use of complexes of left modules in~\eqref{eq:criterion} avoids having to choose isomorphisms between their endomorphism algebras.

\subsection{Construction of the complexes}
Craven and Rouquier~\cite[Section~5]{ar10101378} used local perversity functions to study splendid equivalences.
Likewise, compose one equivalence with the inverse of another and determine when the resulting complex is homotopy equivalent to the regular bimodule.
This comparison uses Brauer pairs for splendid Rickard complexes as in Breland and Miller~\cite[Definition~8.1]{ar231210258}.
The degrees of the local complexes are related to the classification of endotrivial complexes of $p$-groups by Miller~\cite[Theorem~4.6]{MC}. The calculation gives the group of functions on the subgroups of $P$ which can occur as these degrees.

The construction proceeds by descending induction on the order of $Q\le P$, treating one orbit of subgroups at a time in Theorem~\ref{th:reduce}.
The proof of Theorem~\ref{th:main} requires a lift of a stable equivalence of Morita type when $\Cent_E(Q)$ fixes a nonidentity element of $P/Q$.
The construction uses the action of a cyclic direct factor of $P/Q$ fixed pointwise by $\Cent_E(Q)$ to construct a bounded complex. Theorem~\ref{th:cyclicstep} gives invariance even when the automorphisms permute these direct factors.
By Theorem~\ref{th:remove} it then suffices to construct a complex for a block of $\Cent_G(Z)/Z$, where $Z=\Cent_P(E)$.
In particular, the refinement holds if $[P,E]$ is cyclic or a Klein four group.

For $p=2$, Theorem~\ref{th:singer} applies if $E$ is cyclic and acts semiregularly on $[P,E]\setminus\{1\}$, in particular if $E$ has prime order.
In the proof of Theorem~\ref{th:singer}, the classification of Ardito and McKernon~\cite[Theorem~1.2]{AM} leaves one family requiring a further construction, namely the blocks Morita equivalent to the principal block of $\mathrm{SL}_2(2^n)$ for some $n\ge2$.
For this family, take tensor products of periodic resolutions in the individual variables and truncate the resulting resolutions in a way compatible with cyclic permutations of the variables. Proposition~\ref{prop:binary} gives the required vanishing of morphism spaces for every prime $p$.

\subsection{The cohomology of Deligne--Lusztig varieties}
Section~\ref{sec:dltorus} concerns a finite group of Lie type in defining characteristic different from $p$.
Let $T$ be the group of rational points of the maximal torus in that section, so that $P$ is its Sylow $p$-subgroup.
Consider a cover of a Deligne--Lusztig variety on which $T$ acts on the right.
Let $D$ be the complex of cohomology with compact support of the cover with coefficients in $k$.
On a summand of $D$, the right action extends to the stabiliser of a maximal Brauer pair.
For $R\le P$ write $D_R$ for the corresponding complex for $\Cent_G(R)$, so that $D_1=D$.
To construct a splendid Rickard complex by Theorem~\ref{th:dlsplendid}, one needs in particular the vanishing in~\eqref{eq:dlorth}, namely
\[
   \Hom_{K^b(k\Cent_G(R)\text{-}\proj)}(D_R,D_R[j])=0
   \qquad(R\le P,\ j\ne0).
\]

For the second result, take coefficients in $\overline{\mathbb{Q}}_\ell$, where $\ell$ is a prime different from the defining prime.
Let $\mathbf{G}$ be a connected reductive group over an algebraic closure of a finite field and let $F$ be an isogeny of $\mathbf{G}$ such that some positive power of $F$ is a split Frobenius endomorphism.
The Deligne--Lusztig variety for the identity element of the Weyl group is the finite set of rational Borel subgroups.
Its cohomology is the corresponding permutation module in degree $0$.
For other elements the cohomology with compact support can occur in several degrees.
Can an irreducible $\mathbf{G}^F$-module occur in two different degrees?
Which endomorphisms of the direct sum of the cohomology groups commute with $\mathbf{G}^F$?
For a Deligne--Lusztig variety $X$ write $D_X=R\Gamma_c(X,\overline{\mathbb{Q}}_\ell)$.
Since $\overline{\mathbb{Q}}_\ell\mathbf{G}^F$ is semisimple, the first question has a negative answer precisely when $\Hom(D_X,D_X[j])=0$ for all $j\ne0$ in the derived category of $\overline{\mathbb{Q}}_\ell\mathbf{G}^F$-modules.

For a simple algebraic group and a Coxeter orbit, Lusztig~\cite[p.~101]{Lu76} proved disjointness and described the eigenspaces of a power of Frobenius.
Brou\'e and Michel~\cite[Conjectures~5.7]{BM97} considered roots of the full twist in the braid group of the Weyl group.
Digne and Michel~\cite[Conjectures~2.1--2.6]{DM06} formulated the conjectures for $F$-roots of the full twist and extended them to parabolic Deligne--Lusztig varieties~\cite[Conjectures~8.9 and~9.1]{ar11104863}.
Eteve~\cite[Theorems~3.4.1 and~3.5.2]{ar261116017} proved that for suitable representatives the derived endomorphism complexes for the cohomology of the covers are concentrated in degree $0$.
In the parabolic case this result concerns non-extendable $(d,2m)$-periodic elements with $2m\le d$.
For good roots in the split case Eteve~\cite[Theorem~3.4.3]{ar261116017} proved surjectivity of the map from the braid group algebra to the endomorphism algebra for $X$ with coefficients in $\overline{\mathbb{Q}}_\ell$.

Theorem~\ref{bdm:main} answers both questions for the parabolic Deligne--Lusztig varieties associated with non-extendable periodic elements as in Section~\ref{bdm:statement}.
The cohomology groups with compact support in distinct degrees have no common irreducible constituent.
The theorem determines the braid group acting on cohomology and shows that its action induces an isomorphism from a cyclotomic Hecke algebra onto the endomorphism algebra of $\bigoplus_i \mathrm{H}_c^i(X)$ as a $\mathbf{G}^F$-module.
The alternating trace on cohomology is the Euler characteristic of the variety times the canonical symmetrising trace of the Hecke algebra.
For the usual presentation of $G_{10}$ in type $\mathsf{E}_8$ at $d=12$,
Section~\ref{bdm:gten} shows that no trace with value $1$
at the identity vanishes on all positive words of minimal length
representing nonidentity elements, as required in~\cite[4.15(b)]{BM97}.

Section~\ref{bdm:root-section} proves that all non-extendable elements of the same period are cyclically conjugate and determines their centralisers.
The construction of complexes in characteristic $p$ uses Theorem~\ref{bdm:roots} on braids independently of the calculation of cohomology in characteristic $0$.
The maps on varieties for cyclic conjugation lift to the covers by~\cite[Definition~7.21 and Lemma~7.22]{ar11104863}, as in the proof of Corollary~\ref{cor:dlregular}.
The filtration by the relative position of two flags in Section~\ref{sec:mixproof} gives Corollary~\ref{cor:mixmaximal}.
Section~\ref{bdm:cohom} applies this corollary with coefficients in $\overline{\mathbb{Q}}_\ell$ to prove disjointness.
Section~\ref{bdm:cover} compares traces over extensions of the defining field. Section~\ref{bdm:parameters} determines the Hecke parameters and the trace.
Section~\ref{bdm:grading} computes the cohomological degrees of the multiplicity spaces in the Borel case. They are independent of the field size under the hypotheses of Theorem~\ref{bdm:main}\textup{(iii)}.

\section{The maximal Brauer pair}\label{sec:top}

For a subgroup $R$ of $H$ and an injection $\varphi\colon R\to G$, write $\DD_\varphi R=\{(\varphi(r),r):r\in R\}$. These are the twisted diagonal subgroups of $G\times H$.
Regard a $(kG,kH)$-bimodule as a $k[G\times H]$-module via $(g,h)x=gxh^{-1}$.
The same conventions apply to other pairs of groups.

Let $R$ be a $p$-subgroup of $H$. Following Breland and Miller~\cite[Definition~8.1]{ar231210258}, a \emph{Brauer pair for $X$} is a pair $(\DD_\varphi R,u\otimes v^*)$ for which $uX(\DD_\varphi R)v$ is noncontractible as a complex of modules for the stabiliser of the pair.
Here $u$ and $v$ are blocks of $k\Cent_G(\varphi(R))$ and $k\Cent_H(R)$, respectively, and $v^*$ is the image of $v$ under inversion.
By~\cite[Corollary~8.8]{ar231210258}, the maximal Brauer pairs for $X$ are conjugate and project onto maximal Brauer pairs for the two blocks.
For a fixed $b$-Brauer pair $(\varphi(R),u)$, the choice of $\varphi$ and $(R,v)$ is unique up to $H$-conjugation by~\cite[Proposition~7.6 and Corollary~8.8]{ar231210258}.
Moreover, $uX(\DD_\varphi R)v$ induces a splendid Rickard equivalence between the corresponding blocks of the centralisers by~\cite[Theorem~8.5]{ar231210258}.
The minimal complex $X$ is indecomposable. Indeed, tensoring
with its inverse gives an isomorphism from its endomorphism algebra up to
homotopy to the centre of a block, and a contractible summand
is excluded by minimality. Thus the Brauer pairs for $X$ are
precisely the Brauer pairs of indecomposable summands of its
terms by~\cite[Corollary~9.5]{ar231210258}.

Suppose that $U$ and $V$ are splendid Rickard complexes for two successive equivalences and that their maximal Brauer pairs have subgroup $\DD P$ with the same intermediate block of the centraliser. Form the complexes at $Q\le P$ using the corresponding subpairs as in~\eqref{eq:family}. Then
\begin{equation}\label{eq:comp}
                 (U\otimes V)_Q\hs U_Q\otimes V_Q .
\end{equation}
The tensor product on the right is over the intermediate block of the centraliser.
Indeed, by~\cite[Theorem~6.7(b)]{ar231210258}, the Brauer construction of a tensor product is a direct sum over factorisations of the isomorphism through intermediate Brauer pairs, up to conjugacy in the intermediate group.
The diagonal factorisation through the common subpair occurs, and by uniqueness every other orbit has a contractible factor.
At $P$, the argument also requires~\eqref{eq:comp} as an equivalence of complexes for the stabiliser of the pair.
By~\cite[Theorem~6.7(c)]{ar231210258}, this holds also for maximal Brauer pairs with mutually inverse isomorphisms on $P$.
For each element of the stabiliser, choose a conjugation in the intermediate group such that the resulting pairs of conjugations stabilise both Brauer pairs. Such a conjugation exists by uniqueness of the orbit.
Two choices differ by an element of the intermediate centraliser and hence act in the same way on the tensor product.

If $J$ contains $P$ as a normal subgroup, each block idempotent $u$ of $kJ$ belongs to $k\Cent_J(P)$. In fact $\br_P(u)$ is central in $kJ$ and has the same image as $u$ modulo the nilpotent ideal $(\rad kP)kJ$, since the nonfixed $P$-orbits have size divisible by $p$ and have a single image in $J/P$. Central idempotents with the same image coincide. Thus $c$ and $f_Q$ are the orbit sums of $e$ under $H$ and $\Cent_H(Q)$ respectively. Indeed, each is a sum of blocks of $kC$, and every orbit sum is a central idempotent of the corresponding group algebra. The inclusion of Brauer pairs singles out the orbit of $e$. In particular $e$ is full in $B_Q$ and
\begin{equation}\label{eq:corner}
                     eBe=kIe .
\end{equation}

\begin{lem}\label{lem:top}
Let $X$ be a splendid Rickard complex from $B$ to $A$. Then there is a shift $W$ of a bimodule inducing a splendid Morita equivalence from $B$ to itself such that the minimal representative of $X\otimes_B W\dual$ is normalised. Moreover, if $(\DD P,e\otimes e^*)$ is a Brauer pair for $X$, then it is a Brauer pair for $W$.
\end{lem}
\begin{proof}
Conjugating the projections separately gives a maximal Brauer pair $(\DD_\varphi P,e\otimes e^*)$ for $X$. Write $D=\DD_\varphi P$, $J=\Norm_{G\times H}(D,e\otimes e^*)\le H\times H$, and $U=eX(D)e$. The complex $U$ has projective terms over $k[J/D]$. Indeed every vertex has order at most $|P|$. Only summands with vertex $D$ can have nonzero Brauer construction at $D$, and their Brauer constructions are projective over $k[\Norm_{G\times H}(D)/D]$. Restriction to $J/D$ and multiplication by $e\otimes e^*$ preserve projectivity.

The algebra $kCe$ has one simple module since its central defect group is $P$ and the dominated block modulo $P$ has defect $0$. A tilting complex over a symmetric algebra with one simple module is a shifted projective generator. To see this, choose a minimal representative as a complex of left modules. If it has distinct extreme degrees, a map from the lowest term to the highest with a nonzero matrix entry modulo the radical gives a nonzero morphism to a nonzero shift. The extreme terms are sums of the same indecomposable projective and every null-homotopic map has radical entries there. Thus $U$ has homology in only one degree. Over the selfinjective algebra $k[J/D]$ the exact sequences at either end of $U$ split successively. Hence $U$ is homotopy equivalent over $k[J/D]$ to a projective module concentrated in that degree.

By~\cite[Corollary~8.9]{ar231210258},
\[
                      W=\Ind_J^{H\times H} U
\]
is a splendid Rickard self-equivalence of $B$.
Indeed, induction first to $I\times I$ and then to $H\times H$ amounts to the induction and the two Morita equivalences in that corollary, since $c$ is the sum of the $H$-conjugates of $e$.
It follows that $W$ is homotopy equivalent to a shift of a Morita bimodule.
Moreover, $eW(D)e\iso U$ as complexes for $J$.
A coset contributing to $W(D)$ must normalise $D$, since $D$ acts trivially on $U$ and its terms are projective modulo $D$.
Among these cosets, multiplication by $e$ on both sides leaves only $J$.

By~\eqref{eq:comp} for the two inverse isomorphisms of $P$ and by~\cite[Theorem~8.5]{ar231210258}, the complex $e(X\otimes_B W\dual)(\DD P)e$ is homotopy equivalent to $kCe$ in degree $0$ for the stabiliser of $(\DD P,e\otimes e^*)$.
Every Brauer pair for $X\otimes_B W\dual$ with subgroup $\DD P$ is obtained from $(\DD P,e\otimes e^*)$ by simultaneous $H$-conjugation, since two elements of $H$ inducing the same automorphism of $P$ differ by an element of $C$.
Summing over this orbit yields $kCc$ with its action of $(C\times C)\DD H$.

The Brauer construction of a minimal complex at a maximal vertex is minimal.
Indeed, by the Brou\'e correspondence, distinct isomorphism classes of indecomposable trivial source modules with this vertex give distinct isomorphism classes of indecomposable projectives modulo the vertex. A noninvertible endomorphism is nilpotent and remains so after the Brauer construction.
Thus a differential between the surviving summands has no invertible component. This proves~\eqref{eq:normal} for the minimal representative.
Replacing $W$ by its minimal representative now gives the required shift and preserves all its Brauer pairs.
\end{proof}

Suppose that $(\DD P,e\otimes e^*)$ is already a Brauer pair for $X$.
One can then take $\varphi$ to be the identity in Lemma~\ref{lem:top}. Since $W$ is a shift of a Morita bimodule, $W_Q$ is a shift of a Morita bimodule by the same integer for every $Q\le P$.
It follows from~\eqref{eq:comp} that normalisation shifts all categories in~\eqref{eq:family} by the same integer.

\section{Degrees of the local complexes}\label{sec:degree}

\begin{lem}\label{lem:split}
Let $T$ be a bounded complex of $p$-permutation modules for a finite group $L$. Suppose that $\HH^i(T(R))=0$ for every $p$-subgroup $R$ of $L$ and every $i\ne0$. Then $T\hs \HH^0(T)$ as complexes of $kL$-modules.
\end{lem}
\begin{proof}
If the last nonzero term has positive degree, then the differential onto it is surjective after every Brauer construction.
By~\cite[Lemma~9.3]{ar231210258}, it suffices for split surjectivity to have surjectivity at the vertices of the indecomposable summands of the target. A contractible direct summand therefore splits off. Repetition removes all terms in positive degrees, and duality deals with negative degrees.
\end{proof}

For normalised $X,X'$ let $D=X\dual\otimes_A X'$, taking a minimal representative when needed. By~\eqref{eq:comp},
\[
          D_Q\hs X_Q\dual\otimes_{A_Q}X'_Q .
\]
In particular $D$ is a normalised self-equivalence of $B$. The functor $X_Q\dual\otimes_{A_Q}-$ sends $\TT_Q(X)$ to $\add B_Q$. It follows that
\begin{equation}\label{eq:compare}
 \TT_Q(X')=\TT_Q(X)\langle d(Q)\rangle
 \quad\Longleftrightarrow\quad
 \HH^i(D_Q)=0\quad(i\ne d(Q)).
\end{equation}
In fact, considered as a complex of left $B_Q$-modules, $D_Q$ is homotopy equivalent to a projective module in degree $d(Q)$ whenever its homology is concentrated in that degree. This module is a generator since $D_Q$ is tilting. This proves the reverse implication, and the forward implication follows by applying $X_Q\dual\otimes_{A_Q}-$.
In the case of this vanishing, the homology module is also
projective on the right. Indeed on either side one can split
off the exact ends of the complex, using that the two block
algebras are selfinjective. Taking homology in the two Rickard identities therefore shows that it induces a Morita equivalence. No splitting of $D_Q$ as a complex of bimodules is needed.

Let $\mathcal{U}$ be the group of homotopy classes of normalised splendid self-equivalences of $B$ satisfying the vanishing in~\eqref{eq:compare} for some function $d$. The function is unique since every $D_Q$ is an equivalence. It is $E$-invariant by simultaneous conjugation and vanishes at $P$. By~\eqref{eq:comp} it is additive under composition.

\begin{lem}\label{lem:rigid}
Let $D\in\mathcal{U}$ satisfy $d(Q)=0$ for all $Q\le P$. Then $D\hs B$. In particular, the degree map on $\mathcal{U}$ is injective.
\end{lem}
\begin{proof}
Every Brauer pair for $D$ is conjugate to a subpair of $(\DD P,e\otimes e^*)$.
Consequently every Brauer construction of $D$ has zero homology outside degree $0$.
By Lemma~\ref{lem:split}, $D$ is homotopy equivalent to an invertible bimodule. This bimodule is indecomposable since the regular bimodule of a block is indecomposable.
It has vertex $\DD P$ and its Brauer construction there is isomorphic to that of $B$ as a module for $\Norm_{H\times H}(\DD P)$ by~\eqref{eq:normal}.
It is therefore isomorphic to $B$ by the Brou\'e correspondence, or by~\cite[Proposition~7.2]{ar231210258}.
\end{proof}

Consider the following form of the formula of Boltje and Danz~\cite[Theorem~3.3]{BD12},
with an arbitrary bimodule as the second factor.
Let $J_1,J_2,J_3$ be finite groups. Let $X$ be a summand of the permutation
bimodule on a $(J_1,J_2)$-biset free on both sides and let $Y$ be a $(kJ_2,kJ_3)$-bimodule. For an embedding
$\alpha:Q\to J_1$ of a $p$-group and a homomorphism $\beta:Q\to J_3$,
write $(-)(\alpha,\beta)$ for the Brauer construction at the image of
$(\alpha,\beta)$, and similarly for the other pairs of groups. There is
a natural isomorphism of $(k\Cent_{J_1}(\alpha Q),k\Cent_{J_3}(\beta Q))$-bimodules
\begin{equation}\label{eq:fixedtensor}
 \bigoplus_{\gamma} X(\alpha,\gamma)\otimes_{k\Cent_{J_2}(\gamma Q)}
 Y(\gamma,\beta)\xrightarrow{\ \sim\ }(X\otimes_{kJ_2}Y)(\alpha,\beta)
\end{equation}
where $\gamma$ runs through representatives of the $J_2$-conjugacy
classes of embeddings $Q\to J_2$.

The map sends the classes of two fixed vectors to the class of their
tensor. A relative trace from a proper subgroup in either factor
gives a relative trace in the product, by moving the action of
$\gamma(q)$ across the tensor sign.
Suppose first that $X$ is the permutation bimodule on such a biset.
Choose one point $x$ in each right $J_2$-orbit. Then the summands
$x\otimes Y$ of the tensor product as a vector space are permuted
by $Q$. Each orbit of length greater than one contributes zero to
the Brauer construction, since every invariant in its sum is a
relative trace from the stabiliser of a summand. For a fixed orbit
$xJ_2$ there is a unique embedding $\gamma$ such that
\[
                   \alpha(q)x=x\gamma(q)\quad(q\in Q).
\]
Indeed freeness on the right gives uniqueness and the homomorphism
law, and freeness on the left gives injectivity. Changing $x$
conjugates $\gamma$. For a given representative $\gamma$ the
possible choices of $x$ in this orbit form a free transitive
$\Cent_{J_2}(\gamma Q)$-set. They give precisely the part of the
permutation basis of $X(\alpha,\gamma)$ coming from this orbit.
On $x\otimes Y$ the action is
\[
          q(x\otimes y)=x\otimes\gamma(q)y\beta(q)^{-1}.
\]
Thus this orbit gives one copy of $Y(\gamma,\beta)$ on both
sides and the indicated map is an isomorphism.
Naturality gives the formula on summands and termwise on complexes.
If $(r,s)$ normalises the image of $(\alpha,\beta)$ and induces
$\tau$ on $Q$, it sends $x\otimes y$ to $rx\otimes ys^{-1}$ in
the term for $\gamma\tau^{-1}$. The resulting map to the term for the chosen representative
is independent of the conjugating element by the tensor product
over the centraliser.

Let $L$ be any simple $B$-module. The normal subgroup $P$ acts trivially on $L$. Also $L$ is relatively $P$-projective since it belongs to a block of defect $P$. Hence it is a summand of a sum of copies of $k[H/P]$ and is a $p$-permutation module. For $D\in\mathcal{U}$ set
\begin{equation}\label{eq:test}
                    T=\Res^{I}_{P}\bigl(e(D\otimes_B L)\bigr).
\end{equation}
The terms of $T$ are permutation $kP$-modules. This follows from the tensor product of bisets and taking direct summands, since every transitive permutation module of a $p$-group is indecomposable.

\begin{lem}\label{lem:test}
Let $D\in\mathcal{U}$ have image $d$ under the degree map and let $T$ be as in~\eqref{eq:test}. Then for every $Q\le P$ the homology of $T(Q)$ is nonzero precisely in degree $d(Q)$. Moreover, $\HH^{d(1)}(T)$ is a direct sum of trivial $kP$-modules.
\end{lem}
\begin{proof}
The first step is to prove that
\begin{equation}\label{eq:L}
 f_Q(D\otimes_B L)(Q)\hs D_Q\otimes_{B_Q} f_QL(Q).
\end{equation}
Apply~\eqref{eq:fixedtensor} with $J_1=J_2=H$, $J_3=1$ and $\alpha$ the inclusion. After multiplication by $f_Q$, decompose each term using the blocks of $k\Cent_H(\gamma Q)$. By the uniqueness used in~\eqref{eq:comp}, the first factor is contractible except in the orbit of the inclusion with intermediate block $f_Q$.

$L(Q)=L$ on restriction to $\Cent_H(Q)$ since $P$ acts trivially, and $f_QL\ne0$ since $f_Qe=e$ and $e$ is full in $B$. The right side of~\eqref{eq:L} has nonzero homology in precisely degree $d(Q)$ because $\HH^{d(Q)}(D_Q)$ induces a Morita equivalence. Applying $e$ preserves nonvanishing by fullness in $B_Q$. This is the Brauer construction of~\eqref{eq:test}, as $e\in kC$. At $Q=1$ the Morita equivalence sends $L$ to a simple module and $P$ acts trivially on it.
\end{proof}

\subsection{The lattice of degrees}
For $R<P$ with $P/R$ cyclic set
\[
 m_R=\begin{cases}1& |P/R|=2,\\2& |P/R|>2,\end{cases}
 \qquad
 w_R(Q)=m_R\one_{\{Q\le R\}} .
\]
Define the lattice
\begin{equation}\label{eq:lattice}
     \LL=\bigoplus_{\substack{R<P\\P/R\ \mathrm{cyclic}}}\Z w_R .
\end{equation}
Evaluation in decreasing order of $|R|$ proves linear independence of the $w_R$.
Miller~\cite[Theorem~4.6]{MC} described the homological degrees at subgroups for endotrivial complexes in terms of Borel--Smith functions.
In the application here, the nonzero homology of $T$ may have dimension greater than $1$, so a direct proof is given for this case.

\begin{lem}\label{lem:lattice}
Let $T$ be a bounded complex of permutation $kP$-modules. Suppose that for every $Q\le P$ the homology of $T(Q)$ is nonzero precisely in degree $h(Q)$, that $P$ acts trivially on $\HH^{h(1)}(T)$ and that $h(P)=0$. Then $h\in\LL$. Conversely, for each $a\in\LL$ there exists a bounded complex $V$ of permutation $kP$-modules such that $V\dual\otimes_k V\hs k$, $\HH^{a(1)}(V)\iso k$ and $V(Q)$ has nonzero homology precisely in degree $a(Q)$ for all $Q\le P$. Moreover, the homotopy class of $V$ can be chosen invariant under every automorphism of $P$ preserving $a$.
\end{lem}
\begin{proof}
Let $r=\dim_k\HH^*(T)>0$. By the tensor rule for permutation modules, all Brauer constructions of $T\dual\otimes_k T$ have homology in degree $0$. By Lemma~\ref{lem:split},
\[
                    T\dual\otimes_k T\hs k^{r^2}[0].
\]
Taking the Brauer construction at $Q$ shows that the homology of $T(Q)$ has dimension $r$ and that $P/Q$ acts trivially on its endomorphism algebra. The action is scalar, hence trivial.

For a cyclic quotient $U=P/R$ choose a generator $u$. Inflate to $P$ the augmented complex ending in degree $0$
\begin{equation}\label{eq:period}
 kU\xrightarrow{\,u-1\,} kU\xrightarrow{\ \varepsilon\ } k
\end{equation}
when $|U|>2$, and omit the first term when $|U|=2$. Its dual $V_R$ has degrees $w_R$, since at subgroups not contained in $R$ only the trivial term remains. Each homology space has dimension $1$, and Lemma~\ref{lem:split} applied to the tensor product yields $V_R\dual\otimes_k V_R\hs k$. The choice of generator is immaterial because $u^j-1$ differs from $u-1$ by a unit in $kU$ for $p\nmid j$. Tensor products, using duals for negative exponents, give the complexes for all $a\in\LL$. An automorphism preserving $a$ permutes the factors with their exponents, and the usual signs for permuting complexes give the required isomorphism.

Now make $h(R)$ zero successively in decreasing order of $|R|$ by tensoring with powers of the $V_R$ or their duals. At each step write $h$ for the degrees after the preceding changes. Let $S$ be a minimal representative of the Brauer construction at $R$ of the complex obtained so far, and let $U=P/R$.
Transitivity of the Brauer construction implies that $S(W)$ has homology only in degree $0$ at every nontrivial subgroup $W$ of $U$.
Suppose that $j>0$ is the largest degree containing a nonfree summand. Every term above $j$ vanishes at every nontrivial vertex.
Thus the projection of the incoming differential onto the sum of the nonfree summands in degree $j$ is surjective at their vertices. As in Lemma~\ref{lem:split}, it is split surjective, contrary to minimality.
By duality the terms of negative degree are free as well.
In degree $0$ the nonfree part is $k^r$. Indeed, the construction at $U$ counts $r$ trivial summands, and any further nonfree orbit would increase the dimension of the homology at its nontrivial stabiliser.

If $h(R)\ne0$, the complex consequently gives a period $|h(R)|$ of $k^r$ in the stable category of $kU$. Indeed all terms outside degree $0$ are projective. Hence in the quotient of the bounded derived category by perfect complexes $S$ is both $k^r$ and $k^r\langle h(R)\rangle$. Equivalently, splitting off acyclic projective ends gives the corresponding exact sequence of syzygies. For noncyclic $U$ this is impossible. Restriction to $C_p\times C_p$ would give periodic cohomology in positive degrees, whereas tensoring two cyclic resolutions gives dimension $r(n+1)$ in degree $n$ with coefficients $k^r$. For cyclic $U$ of order greater than $2$ the period must be even, since $\Omega k$ has dimension $|U|-1$ and $\Omega^2k\iso k$, and the nonprojective indecomposable summands are distinguished in the stable category. Thus if $h(R)\ne0$, then $U$ is cyclic and $m_R$ divides $h(R)$. Tensoring by the power $-h(R)/m_R$ of $V_R$ makes the degree at $R$ zero without changing the degrees already considered. This expresses $h$ as an integral linear combination of the $w_R$.
\end{proof}

It follows from Lemmas~\ref{lem:rigid}, \ref{lem:test} and~\ref{lem:lattice} that there is an injection
\begin{equation}\label{eq:inj}
                         d:\mathcal{U}\lhook\joinrel\longrightarrow\LL^E.
\end{equation}

\section{Realisation of shifts and descent}

\begin{prop}\label{prop:real}
Let $\Gamma\le\mathcal{A}(G,b,P)$. Then~\eqref{eq:inj} is a $\Gamma$-equivariant isomorphism, where $\Gamma$ acts on $\mathcal{U}$ by twisting and on $\LL^E$ by its action on the $E$-orbits of subgroups of $P$.
\end{prop}
\begin{proof}
For $\gamma\in\Gamma$, choose $h\in H$ carrying $\gamma e$ to $e$. The composition of $\gamma$ with conjugation by $h$ induces an automorphism of $P$ normalising $E$.
Two choices differ on $P$ by an element of $E$, and hence induce the same permutation of the $E$-orbits. This defines the action of $\Gamma$ in the statement. The degree map commutes with the action since the Brauer construction commutes with twisting.

Fix $a\in\LL^E$ and choose $V$ as in Lemma~\ref{lem:lattice}. Write $S=kIe=eBe$ and $R=kP$. For a complex $V$ of $kP$-modules let
\[
       F(V)=\Ind_{\DD P}^{P\times P}V=V\otimes_k R
\]
with diagonal left and regular right action of $P$. Form the $S$-bimodule complex
\[
                   M=S\otimes_R F(V)\otimes_R S .
\]
Its terms are summands of permutation bimodules with vertices contained in $\DD P$ up to conjugacy. Its homology is $S\otimes_R S$ in degree $a(1)$, since $S$ is projective on restriction to either copy of $R$. The block $S$ has defect $P$ by the maximal pair correspondence. The multiplication map $S\otimes_R S\to S$ has the $\DD P$-linear section $s\mapsto s\otimes e$ by the relations defining the tensor product over $kP$. Since $S$ is relatively $\DD P$-projective, the map splits as a bimodule map.

The claim is that $M\otimes_S M\dual$ and $M\dual\otimes_S M$ are homotopy equivalent to their homology as complexes of bimodules.
Indeed $F(V)\dual\iso F(V\dual)$ and
\[
                 F(V)\otimes_R F(W)\iso F(V\otimes_k W)
\]
by the map $(v\otimes x)\otimes(w\otimes y)\mapsto v\otimes xw\otimes xy$ for $x,y\in P$. The dual of the induced complex has the same induction formula with $V$ replaced by $V\dual$. As an $R$-bimodule the intervening $S$ is a summand of $kI$, a sum of copies of $R$ with one action twisted by elements of $E$. Commuting such a bimodule past $F(V)$ twists $V$ by the corresponding automorphism or its inverse. These twists are homotopy equivalent to $V$ by Lemma~\ref{lem:lattice}, since $a$ is $E$-invariant. Thus $V\dual\otimes_k V\hs k$ implies the claim for each summand of $kI$ of this form, with either order of the factors. Induction and taking summands preserve this property, since every summand of a complex concentrated in degree $0$ is isomorphic in the homotopy category to a complex concentrated in that degree.

To lift the summand $S$ of $\HH^{a(1)}(M)$, use the adjunction for symmetric algebras
\[
 \End_{K^b(S\text{-}S)}(M)
   \iso\Hom_{K^b(S\text{-}S)}(S,M\otimes_S M\dual).
\]
The complex $M\otimes_S M\dual$ is homotopy equivalent to its homology in degree $0$. Its homology there is the tensor of the two homologies, which are projective on both sides. The natural K\"unneth isomorphism is compatible with evaluation. Comparing with ordinary adjunction therefore shows that taking homology induces a ring isomorphism from the endomorphism ring of $M$ in the homotopy category to $\End_{S\text{-}S}(\HH^{a(1)}M)$. Lift the idempotent cutting out $S$ and split it in the bounded homotopy category of the additive closure of the terms of $M$, which is idempotent complete. For the resulting summand $U$, $U\otimes_S U\dual$ and $U\dual\otimes_S U$ are therefore homotopy equivalent to $S$. Thus $U$ is a splendid self-equivalence of $S$.

For any $Q\le P$, $M(\DD Q)$ has zero homology outside degree $a(Q)$. Indeed on restriction to $P\times P$ it is enough to check the left and right twists of $F(V)$ by elements of $I$. In the formula $V\otimes kP$, if the two conjugations disagree on $Q$ the $P$-coordinate has no fixed point, since $P$ is abelian. If they agree, the Brauer complex is a sum of copies of $V({}^xQ)$ for a conjugating element $x\in I$. Since $a({}^xQ)=a(Q)$, the vanishing follows for $M$ and hence for its summand $U$. By construction $U$ has a maximal Brauer pair with subgroup $\DD P$. Both projections are $(P,e)$ since $e$ is a block of $kC$ invariant under $I$.

By the Morita equivalence between $B$ and $S$, the complex $Be\otimes_S U\otimes_S eB$ induces a Rickard self-equivalence of $B$.
It is splendid since the Morita bimodules are summands of the group algebra with the restricted actions.
Multiplication by $e$ on both sides of its Brauer construction at $\DD Q$ yields $U(\DD Q)$, since $\br_Q(e)=e$.
As $e$ is full in $B_Q$, the homology of the corresponding complex of $B_Q$-bimodules vanishes outside degree $a(Q)$ and is nonzero in that degree since it induces an equivalence.
Finally apply Lemma~\ref{lem:top}. The degree at $P$ is $a(P)=0$. Thus normalisation by the Morita bimodule leaves all degrees fixed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:criterion}]
Assume~\eqref{eq:criterion} and let $D_\gamma=X\dual\otimes_A\via{\gamma}{X}$. By~\eqref{eq:compare} it belongs to $\mathcal{U}$, with degree $d_\gamma$. Cancellation gives
\[
 D_{\gamma\delta}\hs D_\gamma\otimes_B\via{\gamma}{D_\delta},
 \qquad d_{\gamma\delta}=d_\gamma+\gamma d_\delta .
\]
The action on the degrees and this cocycle factor through a finite group. Indeed the group automorphisms are finite in number and a finite field contains all coefficients of the block and complex, including the actions and differentials. One can enlarge the field to include the chosen pairs.

The sums of the $w_R$ over $E$-orbits form a $\Z$-basis permuted by $\Gamma$ for $\LL^E$. In each orbit of this basis choose $s$ and set the coefficient $a_{\gamma s}$ of $a$ equal to the coefficient of $d_\gamma$ at $\gamma s$. This is well-defined since on the stabiliser of $s$ the coefficient at $s$ is a homomorphism from a finite group to $\Z$, hence zero. The cocycle equation now gives
\[
                        d_\gamma=a-\gamma a .
\]
By Proposition~\ref{prop:real}, choose $U\in\mathcal{U}$ of degree $a$. Let $Y$ be the minimal representative of $X\otimes_B U$. Then
\[
 Y\dual\otimes_A\via{\gamma}{Y}
       \hs U\dual\otimes_B D_\gamma\otimes_B\via{\gamma}{U}
\]
has degree $0$ at every $Q$. By Lemma~\ref{lem:rigid} it is homotopy equivalent to $B$.
Consequently $\via{\gamma}{Y}\hs Y$, and minimality implies that these complexes are isomorphic.
By~\eqref{eq:compare}, $\TT_Q(Y)=\TT_Q(X)\langle a(Q)\rangle$.
Conversely, if $Y$ is invariant up to isomorphism with $\TT_Q(Y)=\TT_Q(X)\langle a(Q)\rangle$, then choosing $h$ as in Proposition~\ref{prop:real} gives~\eqref{eq:criterion} with $d_\gamma(Q)=a(Q)-a(\gamma^{-1}Q)$, where $\gamma$ acts on subgroups via this choice.

For the conclusion over $\OO$, first apply descent over finite fields, following the arguments of Miller~\cite[Theorem~6]{MG} and Kessar and Linckelmann~\cite[Lemma~6.4 and Theorem~6.5]{KL}. The details matter here because $\OO$ need not be unramified.
Let $E_b=\FF_p[b]=\FF_q$ and write $\Frob_q$ for the automorphism $a\mapsto a^q$ of $k$.
By equivariance and bijectivity of the Brauer correspondence, $\FF_p[c]=E_b$.

An isomorphism $\via{\Frob_q}{Y}\iso Y$ gives a $q$-semilinear
chain bijection $T$ commuting with the two group actions.
Choose $\FF_{q^d}$ containing its matrices and those of $Y$,
the splittings of the terms from sums of permutation modules on
cosets of subgroups of $\DD P$, and homotopies for the two
Rickard identities. Over this field $T^d$ is linear of some
finite order $r$. On extending the matrices to $\FF_{q^{dr}}$
and still using $q$-semilinearity, $T^{dr}$ is the identity.
Thus $T$ gives a Galois action there. Finite Galois descent of
vector spaces gives a complex $Y_b$ over $E_b$.
The summand condition descends by restriction of scalars,
since each term over $E_b$ is a summand of the restriction of
its scalar extension. The adjunction maps are homotopy
equivalences because contractions of their cones solve linear
equations over $E_b$ which have solutions after extension.

Let $b_0$ be $\overline{\ob}$ and
$F=\FF_p[b_0]\subseteq k_0$. In a common algebraically closed
overfield the block idempotents of $kG$ have coefficients in
finite fields. Thus $F$ is finite. The block idempotents $b'$
of $kG$ such that $b'b_0=b'$ form one orbit of the Galois group
of $k$ over $F$, since each orbit sum is defined over $F$ and
$b_0$ is primitive there. Thus these idempotents are the distinct
conjugates of $b$ over $F$. Their coefficients lie in $E_b$ since
field automorphisms preserve this finite field. Taking their sum
gives $F\subseteq E_b$.
The Brauer images of these idempotents at $P$ are the corresponding distinct
conjugates of $c$. The sum is the Brauer correspondent $c_0$
over $k_0$, since the bijection of these two sets is equivariant
also for the Galois group over $k_0$. Indeed, over a finite
Galois extension of $k_0$ containing $E_b$ the summands of
$b_0$ still form one orbit by primitivity. The Brauer
map commutes with extension of scalars and sends orthogonal
idempotents to orthogonal idempotents. A sum of orthogonal
idempotents vanishes only if each is zero. Since the images of
the summands are conjugate under field automorphisms, for every
$p$-subgroup $R$, $\br_R(b_0)\ne0$ if and only if
$\br_R(b)\ne0$. Hence $P$ remains a defect group. Restrict scalars on $Y_b$
from $E_b$ to $F$. After extension back to $E_b$ this is the
direct sum of the conjugate complexes. In each Rickard product
all cross terms vanish by orthogonality of the block idempotents.
Thus the cones of the two adjunction maps contract over $F$ by this
linear argument. Extend scalars to $k_0$. The terms still
are direct summands of sums of permutation modules on cosets of subgroups of $\DD P$.

Lift the complex from $k_0$ to $\OO$ as in~\cite[Theorem~5.2]{Ri}.
For permutation lattices all equivariant Hom spaces are free with bases consisting of the characteristic matrices of the orbits on pairs of basis elements and commute with reduction. Hence idempotents lift by completeness, and the assertion on Hom spaces holds also for the lifted summands.
The terms therefore lift with the required vertices and belong to the required blocks by Nakayama's lemma.
Write $Y_0$ for the complex over $k_0$ and $\pi$ for a uniformiser.
Given a differential modulo $\pi^a$ with $a\ge1$, let $\delta$ be any lift as a graded map.
Reduction modulo $\pi$ of $\pi^{-a}\delta^2$ gives a cocycle in degree $2$ in the bimodule endomorphism complex of $Y_0$, since $\delta$ commutes with $\delta^2$.
Its cohomology class vanishes. Indeed, tensoring with the inverse gives an isomorphism from the group of morphisms $Y_0\to Y_0[2]$ in the homotopy category to the corresponding group for the regular bimodule, which is zero.
If a cochain of degree $1$ with this coboundary lifts to $u$, then $\delta-\pi^a u$ squares to zero modulo $\pi^{a+1}$.
Completeness now yields a differential over $\OO$.
The lifted terms are projective on both sides by freeness of
the coset sets on each side. The cones of the adjunction maps have
terms which are summands of permutation lattices by the tensor product of bisets.
Lift each contracting homotopy to a graded map $h$.
The chain map $dh+hd$ reduces to the identity and is invertible.
Composing $h$ with $(dh+hd)^{-1}$ gives a contraction over $\OO$.
This proves the result for the given modular system.
\end{proof}

\section{Invariance of the complexes of left modules}\label{sec:tests}

\begin{cor}\label{cor:easy}
Let $X$ be a normalised splendid Rickard complex from $B$ to $A$ and let $\Gamma\le\mathcal{A}(G,b,P)$. Then the following hold.
\begin{enumerate}
\item[\textup{(i)}] If $B_Q$ has one simple module up to isomorphism, then~\eqref{eq:criterion} holds at $Q$ for every $\gamma\in\Gamma$.
\item[\textup{(ii)}] If $X_Q$ has homology in one degree for each $Q\le P$, then~\eqref{eq:criterion} holds for all $\gamma\in\Gamma$ and $Q\le P$.
\item[\textup{(iii)}] If $E$ acts semiregularly on $P\setminus\{1\}$, then~\eqref{eq:criterion} holds for all $\gamma\in\Gamma$ and $1\ne Q\le P$.
\end{enumerate}
\end{cor}
\begin{proof}
In (i), $A_Q$ also has one simple module up to isomorphism by equality of the ranks of the Grothendieck groups of projectives.
The argument with the first and last terms in Lemma~\ref{lem:top} applies both to $X_Q$ and to $(\via{\gamma}{X})_Q$.
In (ii), $\TT_Q(X)$ is a shift of the category of projective $A_Q$-modules. This holds also for $\TT_Q(\via{\gamma}{X})$, since twisting permutes the Brauer pairs.
In (iii), $\Cent_H(Q)\cap I=C$ for $Q\ne1$. Hence $eB_Qe=kCe$ as in~\eqref{eq:corner}, and (i) applies by fullness of $e$ in $B_Q$.
\end{proof}

Suppose that two minimal tilting complexes of left modules have isomorphic terms after a shift and are concentrated in two consecutive degrees.
Then the shifted complexes are isomorphic. Indeed, for terms $U,V$ and differential $d$, vanishing of the morphisms to the shift $[1]$ means precisely that
\[
  \End(U)\oplus\End(V)\longrightarrow\Hom(U,V),
             \qquad (u,v)\longmapsto vd-du
\]
is surjective. This is the differential at the identity of the orbit map for $\Aut(U)\times\Aut(V)$ on $\Hom(U,V)$.
Thus the orbit of $d$ is open. Two open orbits coincide since the affine space is irreducible.
For equality of additive closures one can first take one copy of each indecomposable summand.
The proof applies also to Rickard complexes of bimodules concentrated in two consecutive degrees and having isomorphic terms. Indeed, tensoring with an inverse gives an isomorphism from the space of morphisms to the shift $[1]$ to the corresponding space for the regular bimodule, which vanishes in the homotopy category.

\begin{ex}\label{ex:A4}
Let $p=2$, $G=H=\mathfrak{A}_4=P\rtimes C_3$ and $P=C_2^2$. The three linear characters of $C_3$ give idempotents $i,j,l$ in $kC_3$. Take $i,j$ corresponding to the two nontrivial characters. For $B=kG$ the dimensions of the corners are $2$ on the diagonal and $1$ off it. Indeed $kP$ under conjugation has a fixed basis vector and a regular orbit. The three idempotents are primitive since $P$ is normal and the quotient is split semisimple. The nonzero off-diagonal corners show $B$ is one block, and $iBi\iso k[t]/(t^2)$ since it is local of dimension $2$.

Let $U=Bi\otimes_k iB$ and $X=[U\xrightarrow{\mu}B]$ in degrees $-1,0$, with $\mu$ multiplication. To see that $X$ is a splendid Rickard complex, use the isomorphism $B\to B\dual$ induced by the symmetrising form $\operatorname{tr}$ taking the coefficient of $1$. Choose $t$ in the radical of $iBi$ with trace $1$. In $X\otimes_B X\dual$ the terms in degrees $-1,0,1$ are
\[
                 U,\qquad B\oplus (Bi\otimes iBi\otimes iB),\qquad U .
\]
The component out of the middle summand indexed by $i\in iBi$ to the last $U$ is the identity. The component from the first $U$ to the middle summand indexed by $t$ is an isomorphism. Indeed in the co-evaluation tensor for the trace pairing, the coefficient of $t$ in $ix$ is the trace of $ix$ minus the coefficient of $i$ times the trace of $i$. The coefficient of $i$ in $ix\in iBi$ is the trace of $tix$. Thus contraction on the $t$-coordinate gives right factor $(i-\operatorname{tr}(i)t)y$ on $y\in iB$, an invertible map. Cancelling the identity component does not affect this incoming isomorphism. Cancelling the isomorphism leaves $B$ in degree $0$. Interchanging the left and right actions proves $X\dual\otimes_B X\hs B$.

For every $1\ne Q\le P$, $X(\DD Q)=B(\DD Q)$ since $U$ is projective as a bimodule.
In particular $X$ is normalised. But $\Frob$ interchanges $i$ and $j$, and the two equivalences send $[Bl]$ to $[Bl]-[Bi]$ and $[Bl]-[Bj]$, respectively.
Thus $\via{\Frob}{X}\not\cong X$. If~\eqref{eq:criterion} held also at $1$, then $X\dual\otimes_B\via{\Frob}{X}$ would have degree $0$ at every subgroup. Indeed, by~\eqref{eq:lattice} for $C_2^2$ there is no nonzero function in $\LL$ supported on $\{1\}$.
This contradicts Lemma~\ref{lem:rigid}. The identity equivalence of $B$ itself is defined over the prime field.
\end{ex}

\section{Extensions of blocks}\label{sec:extension}

Let $G$ be a normal subgroup of a finite group $\tG$. For the block $b$ of $kG$ with defect group $P$ set
\[
 \tH=\Norm_{\tG}(P),\qquad J=\Stab_{\tG}(b),\qquad K=J\cap\tH .
\]
Then $J=GK$ by conjugacy of defect groups, $K/H\iso J/G$, and $K$ is the stabiliser of $c$ in $\tH$. Consider the group
\[
 \Gamma_b=\{(t,\Frob^j)\in\tH\times\langle\Frob\rangle:
                  {}^t\!\Frob^j(b)=b\}.
\]
Let $(t,\Frob^j)$ act through its image $(\operatorname{int}(t),\Frob^j)$ in $\mathcal{A}(G,b,P)$.

\begin{thm}\label{th:extension}
Suppose that $p\nmid|J:G|$ and that a normalised splendid Rickard complex for $b,c$ satisfies~\eqref{eq:criterion} for $\Gamma_b$. Then the Kessar--Linckelmann refinement holds for every block $\ob$ of $\OO\tG$ for which there is a block $\tb$ of $k\tG$ covering $b$ with $\tb\overline{\ob}=\tb$.
\end{thm}

\subsection{Extending the action}
For Theorem~\ref{th:extension}, Theorem~\ref{th:criterion}
gives a minimal normalised complex $X$ invariant up to isomorphism
under $\Gamma_b$. The next two lemmas require only a minimal
normalised complex invariant up to isomorphism under $K\times1$. Fix an isomorphism as in~\eqref{eq:normal} and let
\[
             D=(G\times H)\DD K\le J\times K.
\]
To induce $X$ to $J\times K$, first extend its action of $G\times H$ to $D$. The action on $X(\DD P)$ determines which blocks will correspond under induction.

\begin{lem}\label{lem:action}
Let $p\nmid |J:G|$ and suppose that $X$ is invariant up to isomorphism under $K\times1$. Then the action on $X$ extends to $D$ with $\DD K$ acting on $X(\DD P)\iso kCc$ by conjugation. Moreover, this extension is unique up to isomorphism and its isomorphism class is invariant under every element of
$\Gamma_b$ preserving the isomorphism class of $X$.
\end{lem}
\begin{proof}
For $s\in K$, invariance under $(s,1)$ gives a $k$-linear chain automorphism $T$ of $X$ intertwining the $G\times H$-action with conjugation by $(s,s)$.
The composite of $T(\DD P)$ with conjugation by $s^{-1}$ commutes with $C\times C$ and $\DD H$ on $kCc$.
It is therefore multiplication by a unit of $\Zent(kCc)^H$. This is also a unit of $\Zent(B)$, since both algebras have identity $c$. Precomposing $T$ with right multiplication by the inverse unit on $X$ makes $T(\DD P)$ conjugation by $s$.

The pairs $(s,T)$ satisfying these conditions form a group mapping onto $K$. The kernel is $1+\mathfrak{a}$, where $\mathfrak{a}$ is the kernel of the homomorphism from the algebra of bimodule chain endomorphisms of $X$ to the endomorphism algebra of $X(\DD P)$.
This ideal is nilpotent. Indeed, the algebra of chain endomorphisms is local, since the quotient by null-homotopic maps is $\Zent(B)$ and such maps lie in the radical by minimality. The ideal $\mathfrak{a}$ is proper since $X(\DD P)\ne0$.

The pairs $(h,x\mapsto hxh^{-1})$ with $h\in H$ form a normal subgroup. Factoring it out yields an extension of $K/H$ by $1+\mathfrak{a}$.
The matrices chosen thus far, including a lift for each $s\in K$, lie in a common finite field. Over this field the kernel is a finite $p$-group.
Since $|K:H|=|J:G|$ is prime to $p$, a complement exists and is unique up to conjugation by the kernel by the Schur--Zassenhaus theorem.
Its inverse image in the group of pairs maps isomorphically to $K$ and extends the action of $\DD H$. This defines the $D$-action. Any two choices can be compared over a common finite field, proving uniqueness over $k$.

For $(t,\Frob^j)\in\Gamma_b$ preserving the isomorphism class of $X$, the element $t$ normalises $J$ since the stabiliser of $\Frob^j(b)$ in $\tG$ is $J$. It therefore normalises $K$.
An isomorphism of the twisted complex with $X$ can again be adjusted by a unit of $\Zent(kCc)^H$ to induce the chosen isomorphism at $\DD P$.
Uniqueness of the extension now proves invariance under this element.
\end{proof}

\subsection{Induction}
Let $X^+$ be the extension in Lemma~\ref{lem:action} and set
\[
 M=\Ind_D^{J\times K}X^+,\qquad
 \tX=\Ind_D^{\tG\times\tH}X^+,\qquad
 b^\circ=\sum_{gJ\in\tG/J}{}^g b,\qquad
 c^\circ=\sum_{hK\in\tH/K}{}^h c .
\]
The terms remain $p$-permutation with vertices subconjugate to $\DD P$. Indeed the extended terms are summands of the induction of their restrictions to $G\times H$ by the fact that $|D:G\times H|$ is prime to $p$, and one then uses transitivity of induction.

\begin{lem}\label{lem:ind}
Let $X^+$ be the extension in Lemma~\ref{lem:action}. Then $\tX$ induces a splendid Rickard equivalence between $k\tG b^\circ$ and $k\tH c^\circ$.
\end{lem}
\begin{proof}
Set $A'=kJb$, $B'=kKc$. The restriction of $M$ to $J\times H$ is $A'\otimes_A X$, and that to $G\times K$ is $X\otimes_B B'$, by the single double coset in each case. In particular its terms are projective on both sides. By symmetry $M\dual\iso\Hom_{A'}(M,A')$. The claim is that its restriction to $K\times G$ is isomorphic to $B'\otimes_B X\dual$. Embed $f\in\Hom_A(X,A)$ by $a\otimes x\mapsto af(x)$. The translates by representatives $s$ of $K/H$ give all maps from $X$ into the respective components $As$ of $A'$. This follows from $xs=sT_{s^{-1}}(x)$ in $M\iso A'\otimes_A X$, with $T$ the diagonal action. The translates are independent because these components form a direct sum.

Consequently evaluation $M\otimes_{B'}M\dual\to A'$ restricts over $J\times G$ to
\[
          A'\otimes_A (X\otimes_B X\dual\longrightarrow A).
\]
This is a homotopy equivalence. The evaluation for $X$ is the counit of the tensor adjunction with its inverse. A contracting homotopy for the restricted cone can be averaged over $J/G$ acting on the second factor, since the index is prime to $p$. This gives a contracting homotopy of bimodules. Interchanging the sides proves the second Rickard identity. Finally the corners $b(k\tG)b=A'$ and $c(k\tH)c=B'$ are full in the respective orbit sums, since the distinct conjugate idempotents are orthogonal. Composition with these two corner equivalences is precisely the remaining induction from $J\times K$. This proves the lemma.
\end{proof}

\subsection{Brauer correspondents of the covering blocks}
Consider the correspondence between blocks induced by $\tX$. Let $C'=\Cent_{\tG}(P)$. The claim is that
\begin{equation}\label{eq:topind}
                      \tX(\DD P)\iso kC'c^\circ
\end{equation}
in degree $0$, with the natural action of $W=(C'\times 1)\DD\tH$.

The Brauer construction of an induced complex of $p$-permutation modules is a sum over the fixed cosets of the Brauer constructions of the conjugate complexes. A contributing coset $(g,h)D$ has $(g,h)^{-1}\DD P(g,h)\le D$. This $p$-group lies in $G\times H$ since $D/(G\times H)$ is a $p'$-group. For nonzero contribution the vertex bound on $X$ forces it to be conjugate to $\DD P$ under $G\times H$. Hence the coset meets $W$. Conversely all cosets meeting $W$ contribute a conjugate of $X(\DD P)$. Since
\[
                  W\cap D=(C\times 1)\DD K ,
\]
representatives are $(th,h)$ with $h$ running over $\tH/K$ and $t$ over $C'/C$. On these summands the map
\[
                      [g,h,x]\longmapsto gxh^{-1}
\]
is well defined and $W$-linear by the choice of the action in Lemma~\ref{lem:action}. Its images are $t(kC)({}^h c)$. They sum directly by distinct $C$-cosets and orthogonality of the conjugate blocks of $H$. Their sum is $kC'c^\circ$. This proves~\eqref{eq:topind}.

\begin{proof}[Proof of Theorem~\ref{th:extension}]
Every block $\tb$ of $k\tG$ covering $b$ has $P$ as a defect group.
Indeed, if $\br_R(\tb)\ne0$, then $\br_R(b^\circ)\ne0$.
The sums over nontrivial $R$-orbits of conjugates of $b$ are
relative traces and have zero Brauer image. Thus some conjugate
of $b$ is fixed by $R$ and has nonzero Brauer image at $R$.
Consequently $R$ lies in a conjugate of $J$ and hence in $G$,
since $p\nmid|J:G|$. This gives $|R|\le|P|$.

Conversely, $b k\tG\tb$ is a nonzero direct summand both of
the restriction of $k\tG\tb$ to $G\times G$ and of $b k\tG$.
The bimodule $b k\tG$ is a sum of translates $(kGb)s$, each
indecomposable with vertex of order $|P|$. A vertex of a block
bimodule is a diagonal copy of a defect group up to conjugation.
Since restriction cannot increase vertex orders, the defect
groups of $\tb$ have order at least $|P|$. Equality follows,
and the upper bound argument gives conjugacy to $P$ in $\tG$.

The equivalence of Lemma~\ref{lem:ind} pairs each $\tb$ with
the unique block $\tc$ of $k\tH c^\circ$ for which $\tb\tX\tc$ is noncontractible
by~\cite[Theorem~8.4]{ar231210258}. In fact,
$\br_P(b^\circ)=c^\circ$. Indeed each conjugate of $b$ with
nonzero Brauer image at $P$ has $P$ as a defect group and thus
has a representative in $\tH$ by conjugacy in $G$. The distinct
conjugates are indexed by $\tH/K$.

Since $P$ is normal in $\tH$, each block idempotent $\tc$ of $k\tH$
belongs to $kC'$ by the argument preceding~\eqref{eq:corner}.
Consequently
\[
              (\tb\tX\tc)(\DD P)\iso
              \br_P(\tb)\,kC'c^\circ\,\tc .
\]
This is nonzero precisely for $\tc=\br_P(\tb)$, the Brauer correspondent of $\tb$.
In this case the Brauer construction is concentrated in degree $0$, and hence $\tb\tX\tc$ is noncontractible. It follows that $\tX$ pairs $\tb$ with its Brauer correspondent.

If $\sigma$ is a power of $\Frob$ fixing $\tb$, then $\sigma b$ is conjugate to $b$ in $\tG$ since the covered blocks form one orbit.
By conjugacy of defect groups in $G$, choose $t\in\tH$ carrying $\sigma b$ to $b$. By Lemma~\ref{lem:action}, $\tX$ is invariant up to isomorphism under $(t,\sigma)$.
Conjugation by $(t,t)$ is inner on the induced bimodule. Hence $\via{\sigma}{\tX}\iso\tX$.
Since $\sigma$ fixes both $\tb$ and $\tc$, the minimal representative of $\tb\tX\tc$ is invariant up to isomorphism under $\sigma$. The descent argument in Theorem~\ref{th:criterion} proves the result.
\end{proof}

\subsection{Invariance under automorphisms}
\begin{prop}\label{prop:up}
Let $L\lhd G$ have index prime to $p$, let $a$ be a $G$-invariant block of $kL$ covered by $b$ and let $\Lambda\le\mathcal{A}(G,b,P)$ be admissible and preserve $L$. Suppose that~\eqref{eq:strong} holds for $a$. Then there is a normalised splendid Rickard complex for $b,c$ invariant up to isomorphism under $\Lambda$.
\end{prop}
\begin{proof}
$P$ lies in $L$ and is a defect group of $a$. Since $a$ is the unique covered block, the restrictions of the pairs in $\Lambda$ fix $a$. Those with trivial coefficient part have $p'$-image in $\operatorname{Out}(L)$. Indeed inner automorphisms from $\Norm_G(P)$ contribute a quotient of a subgroup of $G/L$, and modulo these the remaining image is a quotient of the image in $\operatorname{Out}(G)$. Thus the restrictions are admissible, including conjugations by $\Norm_L(P)$.

Use Lemmas~\ref{lem:action} and~\ref{lem:ind} for the inclusion
$L\lhd G$, starting with a minimal normalised complex invariant
under the restricted action. Indeed, $K$ in those lemmas is
now $\Norm_G(P)$ and all its conjugations belong to $\Lambda$.
By Lemma~\ref{lem:action}, the diagonal action extending this complex is unique up to isomorphism once its action at $\DD P$ is fixed.
Each pair in $\Lambda$ preserves the isomorphism class of the extension, since the isomorphism at $\DD P$ may be adjusted by a central unit as in that lemma.
The induced complex is therefore invariant up to isomorphism under $\Lambda$. The blocks $b,\br_P(b)$ are both fixed. The proof that these blocks correspond under the induced
equivalence in Theorem~\ref{th:extension} uses only this linear
action. Multiplication by these idempotents in~\eqref{eq:topind} gives $k\Cent_G(P)\br_P(b)$ with the natural action. This remains the Brauer construction at $\DD P$ of the minimal representative.
\end{proof}

\begin{prop}\label{prop:fong}
Let $\Lambda\le\mathcal{A}(G,b,P)$ be admissible, let $R\lhd G$ be preserved by $\Lambda$ and let $a$ be a block of $kR$ covered by $b$. Set $L=G_a$ and $u=ba$. Suppose that~\eqref{eq:strong} holds for the block $u$ of $kL$. Then there is a normalised splendid Rickard complex for $b,c$ invariant up to isomorphism under $\Lambda$.
\end{prop}
\begin{proof}
By the Fong--Reynolds correspondence~\cite[Theorem~6.8.3]{Linck} $u$ is a full idempotent of $kGb$, $u(kGb)u=kLu$ and $u$ has a defect group which is also a defect group of $b$. Conjugating $a$ if necessary, take this group to be $P$. Set $H_L=\Norm_L(P)$ and $v=\br_P(u)$. Then
\[
 b=\sum_{gL\in G/L}{}^g u,\qquad c=\sum_{hH_L\in H/H_L}{}^h v .
\]
Indeed nonfixed $P$-orbits are traces, and a surviving conjugate has defect group $P$, hence has a representative in $H$ by conjugacy in $L$. Since the distinct conjugates of $v$ in the sum are orthogonal, $v$ is a full idempotent of $kHc$ and $v(kHc)v=kH_Lv$.

The subgroup $\Lambda_a$ restricts to an admissible group for $L,u,P$, since the inner elements preserving $a$ come from $H_L$. Also $\Lambda=\mathcal{I}(G,P)\Lambda_a$ by conjugacy of covered blocks and then of their defect groups inside the inertia group. Take a normalised invariant complex for $u,v$. The two Morita equivalences given by the full idempotents $u,v$ take this complex to its induction to $G\times H$. Induction preserves the vertex bound and the $p$-permutation property. It gives an invariant equivalence since simultaneous inner conjugation acts trivially on isomorphism classes.

For normalisation the fixed cosets contributing at $\DD P$ are represented in $(\Cent_G(P)\times1)\DD H$, by the same vertex argument as for~\eqref{eq:topind}, now inducing from $L\times H_L$. Choose representatives $(ht,h)$ for $hH_L\in H/H_L$ and $t\Cent_L(P)\in \Cent_G(P)/\Cent_L(P)$. The map $[g,h,x]\mapsto gxh^{-1}$ induces an isomorphism from their sum to $k\Cent_G(P)c$. For fixed $h$ use the coset decomposition of $k\Cent_G(P)$ over $k\Cent_L(P)$ and then use orthogonality of the conjugates of $v$. The map is $(\Cent_G(P)\times1)\DD H$-equivariant.
\end{proof}

\subsection{Compatibility with the Brauer map}
Condition~\eqref{eq:strong} implies the compatibility condition in~\cite[(1.1) and Definition~2.7]{GradedReduction}. Section~\ref{sec:bounded} uses the form~\eqref{eq:brauercompat}.

\begin{prop}\label{prop:graded}
Let $G\lhd T$ with $p\nmid|T:G|$, let $b$ be $T$-invariant and let $K=\Norm_T(P)$. Suppose that~\eqref{eq:strong} holds for $b$. Then there is a $T/G$-graded derived equivalence between $U=kTb$ and $V=kKc$ compatible with the Brauer map in the sense of~\cite[Section~2]{GradedReduction}. Moreover, the same holds for its extension of scalars to any algebraically closed field containing $k$.
\end{prop}
\begin{proof}
Take $\tG=J=T$. The image of $\Gamma_b$ in $\mathcal{A}(G,b,P)$ is admissible, since the automorphisms acting trivially on the field are induced by $K$ and their image in $\operatorname{Out}(G)$ is a quotient of $K/H\iso T/G$. Choose $X$ minimal and invariant under this group by~\eqref{eq:strong}. Lemmas~\ref{lem:action} and~\ref{lem:ind} give $M=\Ind_D^{T\times K}X^+$. Grade the summand corresponding to the coset $(t,s)D$ by $ts^{-1}G\in T/G$. Then $M_1=X$ and $M_g\iso U_g\otimes_A X\iso X\otimes_B V_g$ as complexes of $(A,B)$-bimodules. The dual with inverse grading gives the graded inverse. Indeed, the two evaluation maps preserve degrees and are quasi-isomorphisms by Lemma~\ref{lem:ind}. At $\DD P$ the isomorphism $M(\DD P)\iso k\Cent_T(P)c$ of~\eqref{eq:topind} is graded by its formula on each coset, and $X(\DD P)\iso kCc$.

Write $\mathcal{C}(U)=\Cent_U(A)$ and $\mathcal{C}(V)=\Cent_V(B)$. By~\cite[Lemma~2.3]{GradedReduction}, the induced graded isomorphism $\phi_M:\mathcal{C}(U)\to\mathcal{C}(V)$ is characterised on each homogeneous $w\in\mathcal{C}(U)_g$ by equality of left multiplication by $w$ and right multiplication by $\phi_M(w)$ as derived maps $X\to M_g$ of $(A,B)$-bimodules. This equality holds up to homotopy. In fact tensoring on the left by $X\dual$ sends $X,M_g$ to $B,V_g$ in degree $0$ and induces equivalences of both categories. For these two modules the map from morphisms in the homotopy category to morphisms in the derived category is an isomorphism.

Apply the Brauer construction and evaluate at $c$. Multiplication by a $P$-invariant element induces multiplication by its Brauer image, by compatibility with the relative traces. Since both Brauer constructions are concentrated in degree $0$,
\[
                        \br_P(w)=\br_P(\phi_M(w)).
\]
By equivariance $\br_P(w)$ commutes with $H$ and belongs to $\mathcal{C}(V)_g$. Consequently $\phi_M(w)-\br_P(w)$ is homogeneous with zero Brauer image. It cannot be a unit since $\br_P$ is unital on $V^P$ with identity $c\ne0$. Such an element belongs to the graded radical. Indeed a homogeneous nonunit times any element of inverse degree is a nonunit by finite dimensionality, hence lies in the radical of the local algebra $\Zent(B)$. In particular a sum of two nonunits of the same degree cannot be a unit, since multiplication by its inverse would express $1$ as a sum of elements of $\rad \Zent(B)$. Products of homogeneous nonunits by homogeneous elements on either side are again nonunits by finite dimensionality. Hence the homogeneous nonunits span the unique maximal graded ideal. This proves the required equality on graded radical quotients.

Let $F$ be an algebraically closed extension of $k$. The block idempotents of each of the groups remain primitive central idempotents, since the centre extends by the class sum basis and its local factors have residue field $k$. The graded inverse and the evaluation maps extend to $F$. Centralisers of subalgebras commute with extension of scalars, being kernels of systems of linear equations. Thus the equalities of the two multiplication maps up to homotopy extend by linearity to every homogeneous element of $\mathcal{C}(F\otimes_k U)$. The Brauer construction commutes with extension of scalars, by the description using fixed points and relative traces. Applying the same argument over $F$, with the local algebra $\Zent(F\otimes_k B)$, proves compatibility for the extended equivalence.
\end{proof}

\section{Products of blocks}\label{sec:cyclic}

An automorphism of a direct product may induce isomorphisms between the factors only up to central automorphisms.
To prove Theorem~\ref{th:products}, first choose complexes for the factors and study their behaviour under group isomorphisms, automorphisms of $k$ and twists by linear characters.
The next step is to show that a central automorphism has the same effect as tensoring with a suitable one-dimensional module on the categories in~\eqref{eq:family}.

\subsection{Cyclic defect groups}
Use the construction of Rouquier~\cite{Rouquier} as described in~\cite[Section~7]{KL}. Marcus~\cite[Section~4]{Ma} studied equivariance of the construction.
Let $a$ be a block of $kL$ with cyclic defect group $D$. If $D$ is normal in $L$, take the identity equivalence.
Otherwise set $R=\Osub_p(L)$, let $Q$ be the subgroup of $D$ containing $R$ with $|Q:R|=p$ and set $L'=\Norm_L(Q)$.
The next block is $a'=\br_Q(a)$. Repetition inside $L'$ leads to $\Norm_L(D)$, since each step enlarges the normal $p$-subgroup in $D$ and all intermediate groups contain $\Norm_L(D)$.
In particular the normaliser and centraliser of $D$ are the same throughout the chain.

At each step let $M$ be the unique indecomposable summand of $a kL a'$ with vertex $\DD D$, up to isomorphism. The complex for this step is $[N\to M]$, with $M$ in degree $0$.
For $|D|=2$, take $N=0$. For $R\ne1$, also take $N=0$ if $M$ induces a Morita equivalence, and otherwise take the relative $\DD R$-projective cover of $M$.

Suppose that $R=1$ and $|D|\ge3$. Then $N$ is a direct summand of a projective cover of $M$ and the differential is the restriction of the cover map.
The choice of $N$ depends on the choice of a root in the Brauer tree. If the exceptional multiplicity exceeds $1$, then the exceptional vertex is the root.
Otherwise $|D|=p$ and the tree has $p-1$ edges. Take as root the unique vertex for which each component of its complement contains fewer than half the vertices.
Indeed, moving into a component containing more than half the vertices must terminate. Two such roots would require an edge dividing the tree into equal halves, which is impossible since $p$ is odd.

The summands of $N$ can be read from Rouquier's walk~\cite[Sections~10.3.3--10.3.4 and 10.4.1]{Rouquier}. For each simple left $kL'a'$-module $T_j$, let $F_j=M\otimes_{kL'a'} T_j$. Write $U_j$ for the projective cover of $F_j$, which has simple head, and $V_j$ for the projective cover of $T_j$. In the Grothendieck group of $kLa$-modules the two vertices of the edge corresponding to the head of $F_j$ are represented, in order, by
\[
                        [F_j],\qquad [U_j]-[F_j].
\]
Indeed these are the composition multiplicities obtained by reducing the even and the following odd syzygy in the walk. For the modular description and the choice of root see~\cite[Theorems~11.6.4 and 11.7.2, Section~11.9]{Linck}. The second vector is the class of the kernel of the projective cover of $F_j$, without the extra projective summands which may occur on tensoring a syzygy. Each vector is the incidence vector at its vertex multiplied by the vertex multiplicity. They distinguish the vertices, since distinct vertices of a tree with more than one edge have distinct sets of incident edges. For a single edge with $|D|>2$ the two multiplicities differ. The summand $U_j\otimes_k V_j\dual$ of the bimodule projective cover belongs to $N$ exactly when the second vertex is farther from the root.

This description is preserved by group isomorphisms, powers of $\Frob$, and twisting on the two sides by a linear character of $L$ and its restriction. Indeed these operations preserve projective covers, composition multiplicities, the tensor functor with the corresponding bimodule $M$, and the rooted tree. On bimodules, use the character on the left and its inverse on the right. This sends the group algebra bimodule and the summand of vertex $\DD D$ to those for the twisted blocks. The character is trivial on $p$-subgroups. In the case $R\ne1$, the relative projective covers are also invariant under these operations. Finally two Rickard differentials with the same two terms give isomorphic complexes by the argument with open orbits in Section~\ref{sec:tests}. No choice of a particular embedding of the selected summands into the cover is required.

\subsection{Inertial factors}
The block $b$ is \emph{inertial} over $k$ if there is a Morita equivalence with its Brauer correspondent given by a bimodule with endopermutation source. Descent of inertiality itself is studied by Jiang and Zhou~\cite{JZ}. The point here is the effect of this hypothesis on the complexes of left modules in~\eqref{eq:family}.

\begin{lem}\label{lem:inertial}
Suppose that $b$ is inertial. Then there exists a normalised splendid Rickard complex $X$ for $b,c$ such that $\TT_Q(X)$ is a shift of $\add A_Q$ for every $Q\le P$.
\end{lem}
\begin{proof}
By~\cite[Theorem~9.11.2]{Linck}, the Morita bimodule occurs as a summand of a bimodule induced from a twisted diagonal subgroup on the two defect groups, with source idempotents on both sides and a fusion-stable endopermutation source $V$.
Use the isomorphism of defect groups to embed $P$ in the two groups so that the twisted diagonal is the diagonal for these embeddings. Thus $V$ is a $kP$-module.
Since $P$ is abelian, fusion is given by restrictions of its inertial automorphisms.
By~\cite[Theorem~7.11.9(i)]{Linck}, $V$ has a fusion-stable endosplit permutation resolution.
Hence by~\cite[Theorem~9.11.5(i),(ii)]{Linck} there exists a splendid Rickard complex with homology in one degree at every subpair of the chosen maximal Brauer pair. This degree may depend on the subpair.
Every Brauer pair for the complex is conjugate to such a subpair.
The normalisation in Lemma~\ref{lem:top} composes the complex with a shift of a Morita bimodule for the inverse isomorphism on the defect groups.
Thus by~\eqref{eq:comp} the homology of $X_Q$ is again concentrated in one degree. On restriction to $A_Q$ the complex splits up to homotopy, as in~\eqref{eq:compare}.
\end{proof}

\subsection{Klein four factors}
For a Klein four defect group Huang~\cite[Theorem~1]{Huang} proved descent of a splendid Rickard complex when the block idempotent is defined over the smaller ring and the larger residue field splits all subgroups of $G$. The product case also requires invariance under isomorphisms of factors. The inertial quotient has order $1$ or $3$ since it is a subgroup of odd order of $\mathfrak{S}_3$. Thus~\eqref{eq:criterion} holds for every $Q\ne1$ by Corollary~\ref{cor:easy}.

Use the three Morita equivalence classes and the construction in~\cite[Theorems~12.1.2, 12.4.1--12.4.2]{Linck}. In the classes of $kP$ and $k\mathfrak{A}_4$ the blocks are inertial. In the third class write $A_0=k\mathfrak{A}_5b_0$ for the principal block and $B_0=k\mathfrak{A}_4$. The construction composes a splendid Rickard complex realising a Morita equivalence from $A_0$ to $A$ with the dual of Rickard's two-term complex for $B_0,A_0$, and a Morita equivalence on the $B$ side. The first complex has homology in one degree by~\cite[Theorem~9.11.5]{Linck}. Consequently on the homotopy category of complexes of projective left modules it acts as a Morita functor up to shift. Precomposition on the right by a Morita equivalence merely changes multiplicities in the additive closure.

Number the simple $A_0$-modules $1,2,3$ in order of dimensions $1,2,2$. In the direction from $B_0$ to $A_0$, a generator of the additive category at $1$ is the dual two-term complex with the right action forgotten. Its multiplicities of projective covers, before removing contractible summands, are
\[
                       (1,2,2),\qquad (0,4,4)
\]
in consecutive degrees. In fact, by~\cite[proof of Theorem~12.4.2]{Linck}, the first term is the regular module and the second pairs the projective covers of the two nontrivial simples with projective $B_0$-modules of dimension $4$.
The trivial simple is distinguished by its diagonal Cartan entry, which is $4$ while the other two entries are $2$.
Indeed the images of the three simple modules in the cited construction give the following matrix on classes in the opposite direction,
\[
        V=\begin{pmatrix}1&-1&-1\\0&-1&0\\0&0&-1\end{pmatrix},
\]
where the columns are the classes of the images. The Cartan matrix of $B_0$ has diagonal entries $2$ and all other entries $1$ by Example~\ref{ex:A4}. Duality of the projective and simple bases gives $C_{A_0}=V^{-1}C_{B_0}V^{-\mathrm{t}}$, with the asserted diagonal.

Group isomorphisms, field automorphisms and twists by linear characters preserve the Cartan matrix up to a simultaneous permutation of rows and columns.
Hence, up to a common shift, the two generators obtained in the target block have isomorphic terms.
By the argument with open orbits in Section~\ref{sec:tests}, the complexes are isomorphic even before removing contractible summands.
Normalising amounts to precomposing with a shift of a Morita bimodule. This proves~\eqref{eq:criterion} for all three kinds of isomorphisms of blocks.

\subsection{Central automorphisms}
Let $Z=\Osub_p(\Zent(G))$. One may replace a normalised $X$ by the minimal representative of $X(\DD Z)$. Indeed the two centraliser blocks at $Z$ are $A,B$ themselves. The local equivalence theorem therefore gives an equivalence of the same blocks. It is normalised by transitivity of the Brauer construction, and $\DD Z$ acts trivially on its terms. Before removing contractible summands the new local complex at $Q$ is $X_{QZ}$ by transitivity. The new complexes at $Q$ and $QZ$ agree since the same basis elements are fixed and the centralisers and the block idempotents in the subpairs coincide. The operation preserves the conclusion of Lemma~\ref{lem:inertial}. It also commutes with group isomorphisms, powers of $\Frob$ and tensoring with one-dimensional modules.

\begin{lem}\label{lem:central}
Let $U$ be a finite group, let $Z\le \Zent(U)$ be a $p$-subgroup and let $D$ be a block algebra of $kU$. Suppose that $T,T'$ are bounded complexes of projective left $D$-modules and that $T$ is tilting. Suppose that their reductions modulo $\rad(kZ)$ are homotopy equivalent over $\overline D=D/(\rad kZ)D$. Then $T\hs T'$.
\end{lem}
\begin{proof}
Write $R=kZ$. The terms of the Hom complexes over $D$ are finite free over the local algebra $R$, since $D$ and the projective modules are summands of free $R$-modules. Reduction of these Hom complexes agrees with Hom after reduction, by projectivity. The endomorphism complex of $T$ over $D$ has homology only in degree $0$, hence splits to that degree over the self-injective ring $R$. The reduced endomorphism complex therefore also has homology only in degree $0$. By hypothesis the same holds for the reduction of $\Hom_D^\bullet(T,T')$. A minimal complex of finite free $R$-modules has zero differentials modulo the radical. Thus this last Hom complex splits over $R$ to degree $0$, and the given homotopy equivalence lifts to a chain map. Its cone reduces to a contractible complex, and hence is contractible over $R$ by the same minimality argument. It is acyclic over $D$ and bounded projective there, hence contractible over $D$.
\end{proof}

Let $\alpha(g)=gz(g)$ be a central automorphism of $G$, where $z:G\to \Zent(G)$ is a homomorphism. It preserves $P$ because $Z\le P$. Fix a block $b$ and let $\omega$ denote the common scalar character of its simples on $\Zent(G)$. At each subpair and on the correspondent the same central character occurs. Indeed the idempotent of $k\Osub_{p'}(\Zent(G))$ corresponding to the restriction of $\omega$ is fixed by the relevant Brauer maps and the central $p$-part acts trivially on simples. Define
\[
                   \lambda(g)=\omega\bigl(g^{-1}\alpha^{-1}(g)\bigr).
\]
Twisting simple modules by $\alpha$ has the effect of twisting by $\lambda$, with the convention of precomposing by the inverse. The same holds for the blocks of the centralisers since $\alpha$ preserves $\Cent_G(Q)$ for every $Q$. For a normalised complex $X$ let $X^\lambda$ have the same terms and differential over $k$, with the action of $(g,h)\in G\times H$ multiplied by $\lambda(g)\lambda(h)^{-1}$. At $\DD P$ the twist yields the regular bimodule of the twisted block of the centraliser. The isomorphism is equivariant for diagonal conjugation, since the character factors cancel there.

If $\DD Z$ acts trivially on $X$, then the subgroups $\alpha^{-1}(Q)$ and $Q$ have the same product with $Z$. Their Brauer constructions thus agree before twisting, with the same subpairs. At $Q$ compare $\via{\alpha}{X}$ and $X^\lambda$, using the image of the same maximal pair. After forgetting the right action and reducing modulo $\rad(kZ)$ the two local complexes agree. In fact the extra central $p$-elements now act as the identity, and the extra central $p'$-elements act by their scalars on the entire block. By Lemma~\ref{lem:central},
\begin{equation}\label{eq:central}
                \TT_Q(\via{\alpha}{X})=\TT_Q(X^\lambda)
\end{equation}
for the image of the block under $\alpha$. This equality only uses complexes of left modules after reduction modulo $\rad(kZ)$.

\begin{proof}[Proof of Theorem~\ref{th:products}]
Write $P=\prod_i P_i$ with $P_i$ a defect group of $b_i$.
For a factor with cyclic defect group choose the complex of Rouquier, taking the identity equivalence in defect $0$.
At each step of the construction the first term has smaller vertices and the Brauer construction of the second at $\DD D$ is $k\Cent_L(D)\br_D(a)$.
Indeed, applying the Brauer construction to $a kL a'$ at $\DD D$ amounts to projecting onto the fixed group basis elements and multiplying by the Brauer images of the idempotents.
The regular bimodules of the blocks of the centraliser are permuted transitively. Thus the result is indecomposable for the full normaliser and comes from $M$ alone.
By~\eqref{eq:comp} the composite is normalised.
For a Klein four defect group use the construction with the three Morita equivalence classes, and for any remaining factor use Lemma~\ref{lem:inertial}.
In each factor apply the Brauer construction at $\DD(\Osub_p(\Zent(G_i)))$ and take a minimal representative $X_i$.

Take the external tensor product $X$ of the complexes $X_i$. By the Rickard identities and~\eqref{eq:normal} for the factors this is a normalised splendid Rickard complex up to removal of contractible summands.
For $Q\le P$ let $Q_i$ be its projection onto $P_i$. Even if $Q$ is not the product of the $Q_i$, the centralisers are products of the corresponding centralisers, the idempotents of the subpairs are tensor products and
\[
                       X_Q\iso\boxtimes_i (X_i)_{Q_i}
\]
before removal of contractible summands. Indeed a tuple of permutation basis elements is fixed by $Q$ exactly when each entry is fixed by $Q_i$. The map on fixed tensors is natural and extends to summands. A trace from $R_i<Q_i$ in one factor, tensored with fixed vectors in the others, is a trace from the inverse image of $R_i$ in $Q$. For the idempotents of the subpairs, use first the product subgroup $\prod_iQ_i$ and then its subgroup $Q$ with the same centraliser.

By the form of the Krull--Remak--Schmidt theorem in~\cite[Theorem~12.1]{MM}, an automorphism of $G$ is a product $\alpha\beta$, where $\beta$ permutes the factors by isomorphisms and $\alpha$ is central. If the automorphism preserves $P$, then so does $\beta$.
For an element of $\Gamma_b$, apply $\beta$ and the field automorphism first. By~\eqref{eq:central}, one can then replace $\alpha$ by a twist by a linear character for the intermediate block.
The character is a product of linear characters of the factors. It suffices therefore to consider the induced isomorphisms of factors and tensoring with one-dimensional modules, followed by a permutation.
Conjugation in $\prod_i \Norm_{G_i}(P_i)$ carries the resulting maximal pair to the chosen one.

For factors with cyclic defect groups these operations preserve the complex chosen at each step up to isomorphism. For Klein four defect groups the argument using the Cartan matrix applies at $1$, and Corollary~\ref{cor:easy} applies at nontrivial subgroups. In the noninertial Klein four case $\Zent(G_i)_2=1$, since the inertial quotient of order $3$ fixes the central $2$-subgroup pointwise and acts semiregularly on $P_i\setminus\{1\}$. In this case the Brauer construction at the central subgroup makes no change. For the remaining factors both local additive categories are translates of the projectives by Lemma~\ref{lem:inertial}. All these properties of the blocks are invariant under the isomorphisms and twists. Taking external products gives equality of additive closures up to the sum of the local shifts. Indeed a summand of a finite sum in each factor gives a summand of a finite sum in the product, and the reverse inclusion follows in the same way. Consequently~\eqref{eq:criterion} holds for $\Gamma_b$. Theorem~\ref{th:extension} proves the result.
\end{proof}

In particular, one can start with any product of blocks with cyclic defect groups even if the factors are decomposable. Refining the product preserves cyclicity of the individual defect groups. For a single inertial block the conclusion of Theorem~\ref{th:extension} follows directly from Lemma~\ref{lem:inertial}, even for a decomposable group. For $p$-solvable groups with abelian defect inertiality follows from~\cite[Theorem~10.6.9]{Linck}.

\section{Reduction to simple-minded collections}\label{sec:reduction}

Theorem~\ref{th:criterion} assumes the existence of a splendid Rickard complex over $k$. The construction of such a complex adapts Rouquier's induction on subgroups~\cite[Section~7 and Appendix~A.4]{Rouq01}.
Each step requires objects in the derived category of a block with a normal defect group.
In gluing the complexes from larger subgroups, work in the additive quotient by projective bimodules. A map whose square factors through projectives need not square to zero, so the differential must be lifted from this quotient.

\subsection{The lifting question}
Let $\Gamma$ be a subgroup of $\mathcal{A}(G,b,P)$ fixing $e$ and containing the conjugations by $I$.
For descent to arbitrary coefficients, take the group generated by these conjugations and $\Frob^{[\FF_p[b]:\FF_p]}$ followed by conjugation by an element of $H$ carrying the image of $e$ to $e$.
For $Q\le P$ its stabiliser $\Gamma_Q$ acts on the algebras $A_Q$ and $B_Q$ in~\eqref{eq:family}. Since $Q$ is central in $\Cent_G(Q)$ and $\Cent_H(Q)$, one can form
\[
  \bar A_Q=A_Q/(\rad kQ)A_Q,\qquad
  \bar B_Q=B_Q/(\rad kQ)B_Q .
\]
These are corresponding blocks for $\Cent_G(Q)/Q$ and $\Cent_H(Q)/Q$ with defect $P/Q$, by the central quotient theorem. Indeed $\Norm_{\Cent_G(Q)}(P)=\Cent_H(Q)$, and the inverse image of $P/Q$ is $P$. In particular $\bar B_Q$ has normal defect group $P/Q$.

For a symmetric algebra $D$ write $\underline{\mathrm{mod}}\,D$ for the additive quotient of finite modules by maps through projectives. By Rickard~\cite[Theorem~2.1]{hfRickard}, there is an equivalence
\[
       D^b(D\text{-}\mathrm{mod})/K^b(D\text{-}\proj)
          \simeq\underline{\mathrm{mod}}\,D
\]
of triangulated categories. The image of a complex in this quotient is its \emph{stable image}.
For symmetric algebras $D,F$, consider a \emph{stable equivalence of Morita type} induced by a $(D,F)$-bimodule $M$ projective on both sides such that $M\otimes_F M\dual$ and $M\dual\otimes_D M$ are isomorphic to the respective regular bimodules up to projective bimodule summands.
Tensoring with $M$ induces an equivalence of stable module categories, since tensoring with a projective bimodule sends every module to a projective.
Invariance of such a bimodule means invariance up to isomorphism modulo projective bimodules.

The question of lifting a stable equivalence is the following. Let $Q<P$ and let $M$ be a $\Gamma_Q$-invariant stable equivalence of Morita type from $\bar A_Q$ to $\bar B_Q$. For the simple $\bar A_Q$-modules $S_i$, do the modules $M\otimes_{\bar A_Q}S_i$ in the stable category admit representatives $Y_i$ in $D^b(\bar B_Q\text{-}\mathrm{mod})$ satisfying
\begin{align*}
 &\Hom(Y_i,Y_j[n])=0\quad(n<0),\\
 &\Hom(Y_i,Y_j)=\begin{cases}k&i=j,\\0&i\ne j,\end{cases}
 \qquad
 \operatorname{thick}(Y_i\mid i)=D^b(\bar B_Q\text{-}\mathrm{mod}),
\end{align*}
with the set of isomorphism classes of the $Y_i$ fixed by $\Gamma_Q$?
The three conditions on the morphisms and generation say that the $Y_i$ form a \emph{simple-minded collection} in the sense of~\cite[Definition~2.4]{Jin23}.
Invariance concerns only the set of isomorphism classes. There is no requirement of an action on a complex.

\begin{thm}\label{th:reduce}
Suppose that the lifting question has a positive answer for every $Q<P$. Then there is a normalised splendid Rickard complex from $B$ to $A$ invariant up to isomorphism under $\Gamma$. For this conclusion it suffices to lift, for one $Q$ in each $\Gamma$-orbit, the stable equivalence determined by the complexes chosen at larger subgroups in the induction. In particular, for the group $\Gamma$ chosen for descent the Kessar--Linckelmann refinement holds for every block $\ob$ of $\OO G$ with $b\overline{\ob}=b$.
\end{thm}

For the induction let $Z\le P$ be central in $G$ and stable under $\Gamma$, and suppose $Z<P$. At an inductive step one substitutes $\Cent_G(Q),\Cent_H(Q),Q$ for $G,H,Z$. A \emph{$Z$-central bimodule} is one on which the left and right actions of $Z$ agree. Write
\[
 R_{AB}=A\otimes_{kZ}B^{\op},\qquad
 R_{AA}=A\otimes_{kZ}A^{\op},\qquad R_{BB}=B\otimes_{kZ}B^{\op}.
\]
These symmetric algebras are summands of the corresponding group algebras modulo $\DD Z$.
A projective module over one of them will be called \emph{relatively projective}. This refers to projectivity relative to $\DD Z$ before taking the quotient. It is a stronger requirement than projectivity on both sides.
A bar on an algebra or bimodule denotes reduction modulo $\rad(kZ)$.

Write $\mathcal{P}_Z(A,B)$ for the additive category of $Z$-central $p$-permutation bimodules with twisted diagonal vertices. Let $\underline{\mathcal{P}}_Z(A,B)=\mathcal{P}_Z(A,B)/\proj R_{AB}$, where the quotient is by maps factoring through the indicated objects. Tensor and dual make sense in the resulting categories and their bounded homotopy categories. A bimodule projective on each side sends relatively projective modules to relatively projective modules under tensor product. For instance $M\otimes_B(B\otimes_{kZ}B)=M\otimes_{kZ}B$ is relatively projective by left projectivity of $M$. The tensor product of bisets shows that the tensor product again has twisted diagonal vertices.

Take the homotopy category $K^b(\underline{\mathcal{P}}_Z(A,B))$ after forming the additive quotient.
For $R>Z$ the Brauer construction at $\DD R$ takes a complex in this category to a complex of modules, since maps through relatively projective bimodules have zero Brauer image there.
By transitivity one can equally apply the Brauer construction at $\DD R/\DD Z$ on the quotient group.

\section{Gluing in the additive quotient}\label{sec:glue}

\subsection{The Brauer construction and permutation modules}
For a finite group $L$ let $\mathcal{C}_m(L)$ be the category of $p$-permutation $kL$-modules with maps taken modulo maps factoring through sums of modules with vertex of order less than $m$, where $m$ is a power of $p$. At $m=1$ this is the ordinary category. For $|D|=m$ let $W_D=\Norm_L(D)/D$. Write $\mathcal{P}(W_D)$ for its category of $p$-permutation modules and underline it to indicate the additive quotient by projectives.

\begin{lem}\label{lem:layers}
Let $T$ be a bounded complex in $\mathcal{C}_{pm}(L)$. For each representative $D$ of the conjugacy classes of subgroups of order $m$, let $V_D$ be a bounded complex in $\mathcal{P}(W_D)$ whose image in $K^b(\underline{\mathcal{P}}(W_D))$ is isomorphic to $T(D)$. Then there is a bounded complex in $\mathcal{C}_m(L)$ whose image in $\mathcal{C}_{pm}(L)$ is homotopy equivalent to $T$ and whose Brauer construction at $D$ is homotopy equivalent to $V_D$ for every $D$.
\end{lem}
\begin{proof}
For any two modules the Brauer maps induce an isomorphism from the kernel on morphisms of $\mathcal{C}_m(L)\to\mathcal{C}_{pm}(L)$ onto the direct sum over $D$ of the spaces of maps between the Brauer constructions at $D$ factoring through projectives.
To see this, first take permutation modules on $L$-sets $X,Y$ with point stabilisers of $p$-power order.
For each orbit in $Y\times X$ take the matrix with entries $1$ on that orbit and $0$ elsewhere. These matrices form a basis. The kernel of the projection to $\mathcal{C}_m(L)$ is spanned by the matrices for orbits with point stabiliser of order less than $m$.
Each such matrix factors by the two projections through the permutation module of its orbit.
Conversely a map factoring through modules with smaller vertices vanishes after every Brauer construction at a subgroup of order at least $m$, and these constructions detect every other entry.

The Brauer map restricts a matrix to $Y^D\times X^D$. For a point there with stabiliser $U$ in $L$, its stabiliser in $W_D$ is $\Norm_U(D)/D$. This is trivial exactly when $U=D$ by the normaliser condition in a $p$-group. Thus orbits with stabiliser conjugate to $D$ give exactly the free $W_D$-orbits, one for each such $L$-orbit. These are the matrices factoring through projectives. This proves the map assertion for permutation modules, and taking idempotent corners proves it for all summands. The projection to $\mathcal{C}_{pm}(L)$ and the Brauer functors at subgroups of order $m$ are therefore jointly faithful.

Represent the terms of $T$ by modules without summands of vertex order at most $m$. Their Brauer constructions at $D$ have no projective summands.
Indeed, a projective summand there would yield a summand of vertex $D$ in the module itself, since the maps to and from the corresponding module of vertex $D$ lift by the kernel calculation.
Minimal complexes in these Krull--Schmidt categories are unique up to chain isomorphism. A minimal complex stays minimal in the additive quotient after deleting the summands sent to zero, since radical maps remain radical.
Replace $V_D$ by its minimal representative. Its image in the additive quotient is then isomorphic to the minimal part of $T(D)$.
For each contractible summand in a decomposition of $T(D)$ into a minimal part and complexes of the form $[W\xrightarrow{1}W]$, choose a representative of $W$ without projective summands.
Adjoin the resulting contractible complexes to $V_D$. Its image in the additive quotient is now isomorphic to $T(D)$ as a complex.

An isomorphism in the stable category between modules without projective summands lifts to an isomorphism, because maps through projectives lie in the radical on such modules.
For each $D$, adjoin to the terms representing $T$ the summands of vertex $D$ corresponding by the Brou\'e correspondence to the projective summands in the terms of $V_D$.
Their Brauer constructions now have the required isomorphisms with the terms of $V_D$.
Choose any lift of the differential of $T$.
At each $D$ its difference from the differential of $V_D$ factors through projectives. Hence the isomorphism on kernels allows a change of lift that induces the required differentials simultaneously.
Its square vanishes by joint faithfulness.
\end{proof}

\subsection{Complexes for the centralisers}
For every $Z<Q\le P$ suppose there is a normalised splendid Rickard complex $X^Q$ for $A_Q,B_Q$, with $\DD Q$ acting trivially. Impose the following compatibilities up to isomorphism in the homotopy category.
\begin{align}
       e_R X^Q(\DD R) f_R&\hs X^R &&(Z<Q\le R\le P),\label{eq:transloc}\\
       \via{\gamma}{(X^Q)}&\hs X^{\gamma Q} &&(\gamma\in\Gamma).\label{eq:equivloc}
\end{align}
By transitivity the idempotents in~\eqref{eq:transloc} are those of the subpairs in the centralisers for the fixed $(P,e)$. The isomorphisms need not satisfy any coherence condition.
Write $\lambda_Q=(\DD Q,e_Q\otimes f_Q^*)$.
Impose the following condition on a complex. Every Brauer pair of a summand of a term is conjugate to a subpair of $\lambda_P$. In the additive quotient, take representatives without relatively projective summands.

\begin{thm}\label{th:glue}
Suppose that~\eqref{eq:transloc} and~\eqref{eq:equivloc} hold. Then there exists a complex $S$ in $K^b(\underline{\mathcal{P}}_Z(A,B))$ satisfying this condition on Brauer pairs such that $e_QS(\DD Q)f_Q\hs X^Q$ for $Z<Q\le P$ and $S(\DD P)\hs kCc$ in degree $0$ with the action of $(C\times C)\DD H$. Moreover, $S$ is unique up to homotopy with these properties, is invertible with inverse $S\dual$ and is invariant up to isomorphism under $\Gamma$.
\end{thm}
\begin{proof}
Brauer pairs and stabilisers can be calculated before factoring out $\DD Z$.
Every such pair is conjugate to a $\lambda_R$, using the componentwise order on Brauer pairs at twisted diagonal subgroups in~\cite[Proposition~7.2 and Remark 7.4(c)]{ar231210258}. Two such pairs are conjugate precisely when their subgroups are $E$-conjugate. Indeed fusion on either side of the given maximal pair is controlled by $I$, since the defect group is abelian. Any map of subpairs extends to an automorphism of $P$ by the extension axiom for the saturated block fusion system. The two conjugations on the graph must agree on its domain. In particular
\begin{equation}\label{eq:stabil}
 J_Q=\Norm_{G\times H}(\lambda_Q)
    =(\Cent_G(Q)\times \Cent_H(Q))\DD \Norm_I(Q).
\end{equation}
The index of $L_Q=\Cent_G(Q)\times \Cent_H(Q)$ in $J_Q$ is prime to $p$.

Moreover all such pairs containing $\lambda_Q$ can be brought under $\lambda_P$ by $L_Q$. Indeed, let $(g,h)$ bring such a pair under $\lambda_P$. Its two conjugations on $Q$ coincide and send the two block idempotents to those of the subpair on the image of $Q$. Extend this map to conjugation by some $u\in I$. Then $(u^{-1}g,u^{-1}h)\in L_Q$ still brings the pair under $\lambda_P$. These statements also apply to Brauer pairs of summands of terms of $e_Q S(\DD Q)f_Q$ whenever $S$ satisfies the condition on Brauer pairs. By Brauer transitivity, taking a further construction at a group containing $\DD Q$ within $L_Q$ amounts to considering the pairs containing $\lambda_Q$. Here $\DD Q$ is central in $L_Q$.

By~\eqref{eq:equivloc}, $X^Q$ is invariant under $\Norm_I(Q)$ acting on the two centralisers. Apply the proof of Lemma~\ref{lem:action} to $\Cent_G(Q)\lhd \Cent_G(Q)\Norm_I(Q)$ with $H$ there replaced by $\Cent_H(Q)$ and $K$ by $\Cent_H(Q)\Norm_I(Q)$. Their quotient has order prime to $p$. The resulting extension to $J_Q$ induces the natural action at $\lambda_P$ for elements stabilising this pair. In particular $\DD \Norm_I(Q)$ acts there by conjugation. The extension remains $p$-permutation with $\DD Q$ trivial. Take minimal representatives in this construction. Induce the extension from $J_Q$ to $\Norm_{G\times H}(\DD Q)$. Sum over the distinct orbits of pairs conjugate to some $\lambda_R$ and having subgroup $\DD Q$, using the corresponding conjugates of the complexes $X^R$. These summands belong to orthogonal blocks of the centraliser, and the complex is zero on all other blocks. The result at $P$ is $kCc$ with its full action.

The next step is to prove uniqueness and invertibility. The argument will be used both for $G,H,Z$ and for $\Cent_G(Q),\Cent_H(Q),Q$.
Suppose that $U,V$ in the additive quotient satisfy the condition on Brauer pairs and have the action in~\eqref{eq:normal}, and that $e_RU(\DD R)f_R$ and $e_RV(\DD R)f_R$ are isomorphic splendid Rickard complexes in the homotopy category for every $R>Z$. The claim is that
\begin{equation}\label{eq:compareglue}
          V\dual\otimes_A U\hs B,\qquad
          U\otimes_B V\dual\hs A
\end{equation}
in the respective homotopy categories of additive quotients. The case $U=V$ is allowed without an assumption of invertibility.

Apply the Brauer tensor formula of~\cite[Theorem~6.7]{ar231210258} at a twisted diagonal subgroup strictly containing $\DD Z$. The intermediate twisted diagonal subgroups in every contributing term contain $\DD Z$ as well. Indeed adjoining $\DD Z$, which acts trivially, cannot destroy the nonzero Brauer construction. The enlarged group must still be twisted diagonal. This forces the intermediate injection to fix $Z$ elementwise. Thus the formula applies to complexes of modules after taking the indicated constructions. It is natural on maps and all maps through the removed terms have zero image there.

Two such pairs with a common projection, including the block idempotent on that side, are conjugate on the opposite side.
Indeed, conjugate both pairs to subpairs of $\lambda_P$.
The two conjugations on the common projection differ by a fusion map of subpairs.
Extend it by an element of $I$ and use this extension on both sides to make the images agree. The remaining conjugation on the common side centralises the projection.
For two composable pairs, one can likewise make the intermediate projections agree inside $(P,e)$, whence the pair obtained by composition is conjugate to a subpair of the diagonal maximal pair.
At $\lambda_R$ in the product there is therefore just one intermediate orbit, represented by the diagonal factorisation through the corresponding subpair.

Consequently the Brauer constructions of the first product in~\eqref{eq:compareglue} above $\DD Z$ are those of the regular bimodule, up to homotopy on the centralisers. At the Brauer pair with subgroup $\DD R$ corresponding to $(R,f_R)$ on both sides this follows from
\[
          V_R\dual\otimes_{A_R} U_R\hs B_R.
\]
Interchanging the roles of $A$ and $B$ yields $A_R$ for the opposite product. At the maximal pair the isomorphisms are equivariant for the full stabiliser, by the common conjugation action in the tensor formula. Indeed the intermediate stabiliser in~\cite[Theorem~6.7(d)]{ar231210258} is all of $I$, so the induction has index $1$. Multiplication of the two regular bimodules is equivariant. The regular bimodule itself satisfies the condition on Brauer pairs, by its Brauer construction or by applying Section~\ref{sec:top} to the identity equivalence.

Take a minimal representative of the first product in the additive quotient with no relatively projective summands. If the highest nonzero term has positive degree, then lift the incoming map to a bimodule map. At the vertex of each target summand the map is surjective on the Brauer construction, since the vertex strictly contains $\DD Z$. Indeed each summand corresponding to a pair of blocks of the centralisers has zero homology in this degree. For a target summand $T$ with vertex $D$ modulo $\DD Z$, lift the inclusion of $T(D)$ through that surjection by projectivity. The calculation with matrices indexed by orbits in Lemma~\ref{lem:layers} lifts the resulting map from $T(D)$ to a map from $T$, since its source at $D$ is projective. Following this by the differential and projection onto $T$ gives an endomorphism inducing the identity at $D$. It is a unit by locality, contradicting minimality even in the quotient. Dually there is no negative lowest degree. By the Brou\'e correspondence at $\DD P$ the regular bimodule $B$ is now a summand. No further summand can occur, since it would increase the dimension at its own vertex. Interchanging the two sides proves the second identity. Taking $U=V$ proves invertibility, and cancellation proves uniqueness.

Apply Lemma~\ref{lem:layers} for $L=(G\times H)/\DD Z$, starting with zero above order $|P:Z|$ and proceeding down to order $p$. Assume the already constructed terms satisfy the condition on Brauer pairs. It suffices to check compatibility at the pairs $\lambda_Q$ of the current order $|Q:Z|$. Indeed any other contributing pair is conjugate to one of these, and taking the inverse image of a subgroup in $G\times H$ gives the same normaliser modulo $\DD Z$. At the first step $kCc$ is projective modulo $\DD P$.

For $Q<P$ write $U$ for the complex already obtained at $\lambda_Q$, modulo projectives over $k[L_Q/\DD Q]$, and $V$ for the same reduction of $X^Q$. Both satisfy the condition on Brauer pairs by the conjugacy argument in $L_Q$. For $Q<R\le P$ their Brauer constructions at $\lambda_R$ are both isomorphic to $X^R$, by induction, transitivity and~\eqref{eq:transloc}. The two actions at $\DD P$ agree. Indeed $\br_P(e_Q)=\br_P(f_Q)=f_Q$ by Brauer correspondence in $\Cent_G(Q)$ and normality of $P$ in $\Cent_H(Q)$. Thus multiplying $kCc$ on both sides by $f_Q$ yields $kCf_Q$ with its natural $\DD \Norm_I(Q)$-action. Applying~\eqref{eq:compareglue} inside the centralisers yields $U\hs V$ over $L_Q/\DD Q$ in the homotopy category of the additive quotient.

The required isomorphism is over $J_Q/\DD Q$. Average an isomorphism over $J_Q/L_Q$, whose order is prime to $p$ by~\eqref{eq:stabil}. The endomorphism ring of $V$ in the smaller homotopy category is local by invertibility, as it is isomorphic to a quotient of $\Zent(B_Q)$. Evaluation at $\lambda_P$ followed by reduction of $\Zent(kCe)$ to $k$ is a unital homomorphism and hence detects its units. Using the natural isomorphisms at $\DD P$, the chosen isomorphism has nonzero scalar there. Conjugating it by $\DD \Norm_I(Q)$ does not change this scalar, since both actions at $\DD P$ are given by diagonal conjugation. The average therefore remains an isomorphism.

Restriction to $L_Q/\DD Q$ induces an isomorphism from the spaces of morphisms over $J_Q/\DD Q$ onto the $J_Q/L_Q$-invariant morphisms over $L_Q/\DD Q$. Indeed one averages representatives, then homotopies. An averaged factorisation through a projective of the subgroup factors through its induced projective, by summing the conjugate factorisations on its cosets. This proves both assertions for the additive quotient and taking invariants is exact. Hence the averaged isomorphism and its inverse work over $J_Q/\DD Q$. Induction and the decomposition by blocks of the centralisers give compatibility on the whole normaliser.

Lemma~\ref{lem:layers} now applies. By the vertex correspondence, the maximal Brauer pairs of the new summands belong to the chosen orbits. Their remaining pairs are subpairs up to conjugacy, and the condition on Brauer pairs continues to hold. The last step gives $S$. Equation~\eqref{eq:compareglue} proves the assertions about its inverse and uniqueness. Applying uniqueness to the twists of $S$ using~\eqref{eq:equivloc} proves invariance.
\end{proof}

\section{Lifting a differential modulo projectives}\label{sec:diff}

Let $S$ be a complex in $K^b(\underline{\mathcal{P}}_Z(A,B))$ such that $S\dual\otimes_A S\hs B$ and $S\otimes_B S\dual\hs A$ in the corresponding homotopy categories. Such complexes exist under the hypotheses of Theorem~\ref{th:glue}. In this section and in Proposition~\ref{prop:realize}, the condition on Brauer pairs in that theorem is unnecessary. Write $R=R_{AB}$. Underlining a Hom space means taking maps modulo those through projectives over the algebra indicated in the subscript. Write $\Omega$ for the syzygy functor on the corresponding stable module category. When the first term need not be a $p$-permutation module, take the same additive quotient in all $Z$-central bimodules projective on each side. This quotient contains $\underline{\mathcal{P}}_Z(A,B)$ as a full subcategory.

\begin{prop}\label{prop:diff}
Let $S$ be as above. Then there exists a bounded above acyclic complex $L$ in $\mathcal{P}_Z(A,B)$ with relatively projective terms in all sufficiently low degrees whose image in the additive quotient represents $S$. Moreover, for every sufficiently small $n$, the complex $T_n=L^{\ge n}$ obtained by deleting the terms below degree $n$ has homology concentrated in degree $n$, and $M_n=\HH^n(T_n)$ is projective on both sides and satisfies
\begin{align*}
 M_n\dual\otimes_A M_n&\iso B\oplus U,\\
 M_n\otimes_B M_n\dual&\iso A\oplus V
\end{align*}
for some relatively projective bimodules $U$ and $V$. The isomorphism class of $M_n$ modulo relatively projective bimodules depends only on $S$ and $n$. Moreover, $\bar M_n$ induces a stable equivalence of Morita type from $\bar B$ to $\bar A$.
\end{prop}

\begin{proof}
Choose modules $S^i$ representing the finitely many terms, zero off a finite interval. Resolve each separately over $R$ and include the augmentation, forming acyclic columns
\[
          L_i=(\cdots\longrightarrow P_i^{-2}\longrightarrow
          P_i^{-1}\longrightarrow S^i\longrightarrow0)
\]
with $S^i$ in degree $0$. For the ordinary complex of graded maps $W_{ij}=\Hom_R^\bullet(L_i,L_j)$ one has
\begin{equation}\label{eq:columns}
  \HH^t W_{ij}\iso
  \begin{cases}
    \underline{\Hom}_R(S^i,\Omega^{-t} S^j)&t\le0,\\
    0&t>0 .
  \end{cases}
\end{equation}
Indeed restriction along the inclusion $S^i\to L_i$ is a quasi-isomorphism of Hom complexes, since the cokernel is a bounded above complex of projectives and $L_j$ is acyclic. Maps into cycles of $L_j$ give the asserted answer, boundaries being just the maps through projectives. Ordinary lifts of module maps to the resolutions act on this formula by precomposition and by the induced maps on syzygies.

For $t\le0$ form the horizontal cochain complex
\[
  C_t^a=\bigoplus_i\HH^t W_{i,i+a},\qquad
  d(f)=d_S f-(-1)^a f d_S .
\]
The claim is that
\begin{equation}\label{eq:horiz}
                  \HH^a C_t=0\quad(a\ne0).
\end{equation}
In fact for $M,N$ among the terms the tensor adjunction gives
\[
 \underline{\Hom}_R(M,\Omega^{-t}N)
   \iso\underline{\Hom}_{R_{BB}}
       (B,\Omega^{-t}(M\dual\otimes_A N)).
\]
Here $M\otimes_B-$ and $M\dual\otimes_A-$ are exact adjoints by symmetry and projectivity on each side. Both preserve relatively projective modules. Hence the adjunction descends and commutes naturally with syzygies. Thus $C_t$ is obtained by applying the additive functor on the right to $S\dual\otimes_A S$ termwise. Explicitly, the $(i,j)$ component $f$ goes to $(-1)^{ij}$ times its adjoint in the summand for $(S^i)\dual\otimes_A S^j$. With this sign the Hom differential becomes the tensor differential. Since this product is homotopy equivalent to the stalk $B$, the vanishing follows.

On the graded sum of $L_i\langle i\rangle$ use matrix entries $E_{ji}\otimes x$, $x\in W_{ij}$ homogeneous of internal degree $|x|$, column difference $a=j-i$, and total degree $a+|x|$. The entry acts by $(-1)^{i|x|}x$. With $\partial$ the Hom differential on $W$, the differential $D$ from the shifted columns and the multiplication are
\begin{align*}
 D(E_{ji}\otimes x)&=(-1)^a E_{ji}\otimes\partial x,\\
 (E_{ji}\otimes x)(E_{ih}\otimes y)
    &=(-1)^{|x|(i-h)} E_{jh}\otimes xy .
\end{align*}
The aim is to find a matrix $\delta=\sum_{a>0}\delta_a$ of total degree $1$, indexed by the column difference, with $D\delta+\delta^2=0$. Take for $\delta_1$ ordinary chain lifts of representatives of $d_S$. Its square is a boundary by~\eqref{eq:columns}. Choose $\delta_2$ to cancel it.

Suppose the equation holds at distances less than $r$, with $r\ge3$. Form $F=D\delta+\delta^2$ using just the entries already chosen. The identity $DF=F\delta-\delta F$ at distances $r$ and $r+1$ shows that $F_r$ is internally closed and that its class in $C_{2-r}^r$ is a cocycle. Indeed the distance $r+1$ equation reads, on internal cohomology, $d_S[F_r]-(-1)^r[F_r]d_S=0$. By~\eqref{eq:horiz} change $\delta_{r-1}$ by an internal cycle $z$ representing a cochain whose horizontal differential is $-[F_r]$. The change of $[F_r]$ is
\[
                d_S[z]-(-1)^{r-1}[z]d_S.
\]
This preserves the earlier equations and makes $F_r$ an internal boundary. It is therefore possible to choose $\delta_r$. The induction terminates because there are only finitely many columns.

Adding $\delta$ to the vertical differential gives $L$. Its finite column filtration proves acyclicity. After removing relatively projective modules only the given differential on the $S^i$ remains. For $n$ below all the $S^i$, the truncation $T_n$ is bounded and has homology only in degree $n$. On either side separately its terms are projective. Splitting from the highest degree proves the corresponding projectivity of $M_n$. In particular
\[
       \HH^*(T_n\dual\otimes_A T_n)
           \iso M_n\dual\otimes_A M_n\quad\text{in degree $0$}.
\]
The map is induced by the natural pairing in homology. The splittings on the left and on the right show that it is an isomorphism.

Take a minimal representative in the category of complexes of bimodules of this product. After removing relatively projective summands it is still minimal in the additive quotient and there represents $B$. Thus its terms in nonzero degrees are relatively projective, and the term of degree $0$ is $B$ plus relatively projective modules. Since $R_{BB}$ is symmetric, the acyclic ends split off as complexes of bimodules. This proves the first isomorphism. The second follows by interchanging the sides. If another construction represents the same $S$, apply the splitting argument to $T_n\dual\otimes_A T'_n$. Multiplying by $M_n$ proves uniqueness modulo relatively projective summands.

Finally the terms and the homology are free over $kZ$, and the splittings on the left and on the right remain splittings on reduction. Tensor products commute with reduction. So does the dual, by writing it as $\Hom_{kZ}(-,kZ)$ via the symmetrising form taking the coefficient of $1$ in $kZ$. Relative projectives reduce to projective bimodules since $\bar R=\bar A\otimes_k\bar B^{\op}$. This gives the last assertion.
\end{proof}

\section{Lifting stable equivalences of Morita type}\label{sec:realize}

To combine a derived equivalence with the local complexes it is important to specify the bimodule inducing the stable equivalence. Use the argument of Rickard~\cite[Sections~5 and~6]{ar0201052} and Okuyama.

\begin{lem}\label{lem:recognition}
Let $D,F$ be nonsemisimple indecomposable symmetric $k$-algebras, and let $M$ induce a stable equivalence of Morita type from $D$ to $F$. Suppose that the stable images of the simple $D$-modules lift to a simple-minded collection $(Y_i)$ over $F$ as in Section~\ref{sec:reduction}. Then there is a two-sided tilting complex from $D$ to $F$ sending those simples to $Y_i$ and isomorphic to $M$ in the singularity category of $F\otimes_k D^{\op}$.
\end{lem}
\begin{proof}
By Rickard's theorem~\cite[Theorem~5.1 and Lemma~5.2]{ar0201052}
there exists a standard equivalence $W$ from a symmetric algebra
$D'$ to $F$ carrying its simples to the $Y_i$. Indeed, by
\cite[Theorem~3.3]{Rick91}, one may use the derived tensor functor
associated with Rickard's tilting complex. The Hom spaces from its
indecomposable summands to the shifts of the $Y_i$
in~\cite[(5.1)]{ar0201052} characterise the images of the simples.
Thick generation suffices in that proof, since the finiteness and
vanishing conditions used in~\cite[Lemmas~5.5 and~5.8]{ar0201052}
extend to direct summands. The algebra $D'$ is indecomposable
since its centre is isomorphic to that of $F$. It is nonsemisimple
since the equivalence preserves perfect complexes and the
singularity category of $F$ is nonzero.

A two-sided tilting complex has a representative in the singularity category by a bimodule projective on either side. Truncate a bounded above bimodule projective resolution sufficiently far to the left, taking the cokernel of the previous differential in the first degree. This term is projective on either side since the complex is perfect on both sides. In the singularity category only this shifted term remains, and syzygies or cosyzygies remove the shift, preserving projectivity on each side. These replacements commute with tensor products modulo perfect complexes. Indeed tensor with a bounded complex projective on both sides preserves perfect bimodule complexes, as one sees by taking a free bimodule. Thus product identities hold modulo projectives, using~\cite[Theorem~2.1]{hfRickard} for each bimodule algebra.

Apply this to $W\dual\otimes_F M$. The resulting bimodule gives a stable equivalence of Morita type sending each simple to the corresponding simple stably. Discard its projective bimodule summands. The remaining bimodule is indecomposable by invertibility modulo projective bimodules and locality of the stable endomorphism ring of the regular bimodule. By~\cite[Theorem~2.1(ii)]{hfLinck} its images of the simples
are indecomposable and nonprojective. Since each is isomorphic
to a simple module in the stable category, it is simple by
Krull--Schmidt. This gives a Morita equivalence $N$
by~\cite[Theorem~2.1(iii)]{hfLinck}. Now $W\otimes_{D'}N$ has the required images of simples. It is isomorphic to $M$ by cancellation of $W$ with $W\dual$ in the singularity category.
\end{proof}

\subsection{Lifting from a central quotient}
Let $S,T_n,M_n$ be as in Proposition~\ref{prop:diff}. Suppose $S$ is $\Gamma$-invariant. Then $\bar M_n$ is invariant up to projective summands by uniqueness in that proposition. Suppose that the lifting question has a positive answer for $M=(\bar M_n)\dual$ from $\bar A$ to $\bar B$. The two blocks are nonsemisimple since $Z<P$. Write $(Y_i)$ for the resulting collection.

\begin{prop}\label{prop:realize}
Suppose that $\bar M_n\dual$ admits the lift $(Y_i)$ and $S$ is $\Gamma$-invariant. Then there is a splendid Rickard complex $X$ from $B$ to $A$ invariant up to isomorphism under $\Gamma$, with $\DD Z$ acting trivially, whose image in the additive quotient is homotopy equivalent to $S$. Moreover, $\bar X\dual$ sends the simple $\bar A$-modules to $Y_i\langle -n\rangle$. In particular, $e_QX(\DD Q)f_Q\hs e_QS(\DD Q)f_Q$ for $Z<Q\le P$.
\end{prop}
\begin{proof}
Apply Lemma~\ref{lem:recognition}, take the dual and translate by $\langle n\rangle$. This gives a two-sided tilting complex $W$ from $\bar B$ to $\bar A$ whose image in the singularity category of bimodules is $\bar M_n\langle n\rangle$. Its inverse sends the simples of $\bar A$ onto the $Y_i\langle -n\rangle$.

Truncate a bimodule projective resolution of $W$ at a sufficiently low degree $m<n$ as in Lemma~\ref{lem:recognition}. If $U$ is the term in degree $m$, then $U\langle m\rangle\iso\bar M_n\langle n\rangle$ in the singularity category, since all higher terms are projective bimodules. Thus $U$ is stably $\Omega^{n-m}\bar M_n$. This is precisely $\bar M_m$ up to projectives, by the acyclic complex $L$ from Proposition~\ref{prop:diff}. Indeed the part between the two cycles is relatively projective and the exact sequences split over $kZ$. By Krull--Schmidt, after adding a contractible complex of projectives in degrees $m,m+1$ to the truncation and adding a relatively projective module concentrated in degree $m$ to $T_m$ if necessary, the term in degree $m$ is isomorphic to the reduction of $\HH^m(T_m)$. Write $M_m$ for this possibly enlarged homology. Projectives lift across the nilpotent ideal by lifting idempotents. Denote this representative of $W$ by $D_0$.

In fact $D_0$ is invertible in the bimodule homotopy category. Modulo projective bimodules it is its bottom term alone, shifted, which is invertible there. The adjunction unit and counit are thus isomorphisms in the homotopy category of the additive quotient. Indeed the adjunction descends and tensor by an invertible object is an equivalence. Their cones are acyclic by derived invertibility, and after removal of contractible summands consist entirely of projective bimodules, since their reductions in the additive quotient are contractible. Bounded acyclic complexes of projectives are contractible. In particular
\begin{equation}\label{eq:obstruction}
 \HH^2\Hom^\bullet_{\bar R}(D_0,D_0)=0
\end{equation}
by tensoring with the homotopy inverse and using the regular bimodule in degree $0$.

Set $J=\rad(kZ)$. Choose $M_m$ as lift of the term in degree $m$ and relatively projective lifts over $R$ of all the higher terms. All these modules are free over $kZ$. For a map between them with projective target, Hom commutes with reduction by powers of $J$ and is free over $kZ$. For the free target $R$ this follows from the symmetric $kZ$-algebra form
\[
                R\iso\Hom_{kZ}(R,kZ)
\]
and adjunction. One obtains the form by projecting the group algebra of $(G\times H)/\DD Z$ onto its central copy of $kZ$ and restricting to the block summand. Pairing complementary cosets proves nonsingularity. Direct summands give the assertion for projective targets.

Lift the differential successively from $R/J^aR$ to $R/J^{a+1}R$, starting with $a=1$. The square of an arbitrary lift is a cocycle of degree $2$ of
\[
           \Hom^\bullet_{\bar R}(D_0,D_0)\otimes_k J^a/J^{a+1},
\]
because the differential commutes with its square. Only maps of positive degree occur and all their targets are projective. By~\eqref{eq:obstruction} correct the differential by a cochain of degree $1$ with coefficients in $J^a/J^{a+1}$, whose square is zero there. Nilpotence gives a bounded complex $D$ over $R$ with $M_m$ in degree $m$ and the desired reduction.

Write $D^{>m}$ for the subcomplex consisting of the terms in degrees greater than $m$. The differential in degree $m$ gives a map
\[
                    M_m\langle m\rangle\longrightarrow D^{>m}[1]
\]
which extends up to homotopy along the quasi-isomorphism $M_m\langle m\rangle\to T_m$ given by the cycles. Indeed its target is a bounded complex of injectives over $R$. Use a representative of this extension and take its cone translated by $[-1]$. The resulting $X$ is quasi-isomorphic to $D$ and its terms are those of $T_m$ and of $D^{>m}$. It is in $\mathcal{P}_Z(A,B)$ termwise and represents $S$ in the additive quotient. The induced morphism remains a quasi-isomorphism on reduction, since a bounded acyclic complex of free $kZ$-modules is split over $kZ$.

It follows that the cones of the adjunction maps of $X$ are acyclic after reduction, hence acyclic already over $kZ$ by minimality over the local ring $kZ$. Here duality and the adjunctions commute with reduction using the relative symmetrising forms, or equivalently one can use the adjunction with Hom on either side, using projectivity. As before the cones are zero up to homotopy in the additive quotient, by invertibility of $S$. Removing contractible summands and splitting the remaining bounded acyclic complexes of relatively projective modules proves both Rickard identities.

For $\gamma\in\Gamma$ let $V=X\otimes_B(\via{\gamma}{X})\dual$. Modulo $J$ this equivalence sends simples to simples since the two inverse equivalences have the same set of images of simple modules up to isomorphism. It therefore sends modules to modules, by a composition series, and in particular $\bar V$ has homology only in degree $0$. Minimality over $kZ$ gives the same assertion for $V$. Its image in the additive quotient is the regular bimodule $A$ in degree $0$, since $S$ is invariant. As in Proposition~\ref{prop:diff}, splitting the relatively projective ends gives $A$ plus relatively projective modules in degree $0$. There are no extra summands, by indecomposability of an invertible bimodule complex between blocks. Cancellation proves $X\hs\via{\gamma}{X}$. Taking $X$ minimal turns this homotopy equivalence into a chain isomorphism. All added relatively projective terms have zero Brauer construction above $\DD Z$.
\end{proof}

\begin{cor}\label{cor:green}
Let $M$ be a $p$-permutation bimodule with twisted diagonal vertices inducing a stable equivalence of Morita type from $A$ to $B$, for $P\ne1$. Suppose its class modulo projective bimodules is $\Gamma$-invariant and its stable images of the simples lift to a $\Gamma$-invariant simple-minded collection in $D^b(B\text{-}\mathrm{mod})$. Then there is a $\Gamma$-invariant splendid Rickard complex $Y$ from $B$ to $A$ whose image modulo projective bimodules is homotopy equivalent to $M\dual$ concentrated in degree $0$ and whose inverse sends the simples to the chosen collection. In particular, there exists a normalised splendid Rickard complex invariant up to isomorphism under $\Gamma$.
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:realize} with $Z=1$ and $S=M\dual$ in degree $0$. In Proposition~\ref{prop:diff} take the augmented projective resolution of this module. Thus one may truncate at $n=0$ with $M_0=M\dual$. All extra terms used in the realisation are projective bimodules. For the last assertion normalise by Lemma~\ref{lem:top}. The normaliser bimodule used there is preserved up to isomorphism, since conjugating the maximal Brauer pair independently on the two sides within the normalisers does not change its induction.
\end{proof}

Propositions~\ref{prop:diff} and~\ref{prop:realize} also apply
with $Z=1$ when $S$ is represented by a bounded complex $Y$
with terms in $\mathcal{P}_1(A,B)$.
Take the cone of a bounded above projective bimodule resolution
mapping to $Y$. This acyclic complex represents $S$ in the
additive quotient. For sufficiently small $n$ its truncation $T_n$
contains $Y$ with bounded projective bimodule quotient. Thus
\[
                Y\iso T_n\iso M_n[-n]
\]
in the singularity category of bimodules. In particular, suppose
that a simple-minded collection of complexes of right $B$-modules
consists of objects $X_i$ representing the stable images
of $S_i\otimes_A Y$ for the simple right $A$-modules $S_i$.
Then $X_i\dual[-n]$ give a simple-minded collection of complexes
of left $B$-modules lifting the images of $S_i\dual$ under
$M_n\dual$. Indeed, tensoring with $S_i$ takes perfect bimodule
complexes to perfect complexes, and duality gives
$X_i\dual\iso(M_n\dual\otimes_A S_i\dual)[n]$
in the singularity category, by symmetry of $A$.
The translation and duality preserve invariance of the collection.
\begin{proof}[Proof of Theorem~\ref{th:reduce}]
Start at $P$ with $X^P=kCe$ in degree $0$. It is normalised for the block of $C$ and invariant under $\Gamma$. Proceed downwards in subgroup order, choosing one representative $Q$ of each $\Gamma$-orbit. Apply Theorem~\ref{th:glue} in $\Cent_G(Q)$ with $Z=Q$ and group $\Gamma_Q$. Its hypotheses hold by induction. The conjugations by $\Cent_I(Q)$ belong to $\Gamma_Q$. The maximal pair remains $(P,e)$ and the subpairs at $R\ge Q$ are the given ones, since $\Cent_{\Cent_G(Q)}(R)=\Cent_G(R)$ and likewise on the normaliser side.

Propositions~\ref{prop:diff} and~\ref{prop:realize} and the assumed lift for this orbit give $X^Q$. Take a minimal representative. Its Brauer construction at $\DD P$ is the one obtained by gluing and its new terms have only vertex $\DD Q$ in addition to the allowed larger vertices. It is therefore normalised. Use its twists for the other subgroups in the orbit. The isomorphism classes are well defined by invariance and satisfy~\eqref{eq:transloc}--\eqref{eq:equivloc}. At $1$ this gives the asserted global complex. For $\Gamma$ chosen for descent, the inner conjugation may be omitted since it fixes the isomorphism class of the bimodule complex. The descent argument in the proof of Theorem~\ref{th:criterion} applies, also when $P=1$, where the starting step already gives the equivalence.
\end{proof}

\section{A numerical form of the lifting question}\label{sec:numerical}

The lifting question can be decided using one object $X$ instead of the separate objects $Y_i$. The numerical condition will involve the Cartan matrices of the two algebras. The first step is to show that generation follows from the conditions on morphisms.

Let $D$ and $F$ be indecomposable nonsemisimple symmetric $k$-algebras and let $M$ induce a stable equivalence of Morita type from $D$ to $F$. For an algebra $F$ let $C_F$ be its Cartan matrix with columns the composition multiplicities of the indecomposable projective covers. Assume $C_D,C_F$ are nonsingular, as holds for blocks. Write $[X]$ for the column of alternating composition multiplicities and $q$ for the quotient functor to the singularity category. Fix positive integers $r_i$ and set
\[
             R_0=\bigoplus_i S_i^{r_i},\qquad U=M\otimes_D R_0,
\]
where the $S_i$ run over the simple $D$-modules. When a group acts by semilinear automorphisms
of $D$ and $F$ inducing the same automorphisms of $k$, assume as in Section~\ref{sec:reduction}
that the class of $M$ modulo projective bimodules is invariant.
In that case require $r_i=r_j$ if $S_i$ and $S_j$ lie in the same orbit. One may always take all $r_i=1$.

\begin{thm}\label{th:numerical}
Let $X\in D^b(F\text{-}\mathrm{mod})$ satisfy $qX\iso qU$ and $\Hom(X,X[j])=0$ for $j<0$. Then
\begin{equation}\label{eq:excess}
 [X]^{\mathrm{t}} C_F^{-1}[X]-r^{\mathrm{t}} C_D^{-1}r
   =\dim_k\ker\bigl(\End(X)\longrightarrow\End(qX)\bigr)\ge0 .
\end{equation}
Moreover, the lifting question has a positive answer if and only if the right hand side of~\eqref{eq:excess} vanishes for some such $X$, with $X$ invariant up to isomorphism if invariance of the collection is required.
\end{thm}

\subsection{Morphisms in the singularity category}
For bounded objects $V,W$ over $F$ with $\Hom(W,V[j])=0$ for every $j<0$, the natural map
\begin{equation}\label{eq:pos}
       \Hom(V,W[n])\longrightarrow\Hom(qV,qW[n])
\end{equation}
is an isomorphism for $n>0$ and surjective for $n=0$. To see this, let $L_a$ be the subcomplex of a bounded above projective resolution of $W$ consisting of the terms in degrees $\ge-a$. In the triangle $L_a\to W\to W_a\to L_a[1]$, the object $W_a$ for $a$ large is a module shifted by $[a+1]$. For fixed $n$ and sufficiently large $a$,
\[
 \Hom(V,L_a[n])\iso\Hom(L_a,V[-n])\dual
                     \iso\Hom(W,V[-n])\dual .
\]
The first isomorphism is perfect duality for a symmetric algebra and the second follows from the cohomological bounds. Moreover $\Hom(V,W_a[n])$ maps isomorphically to its stable counterpart. Indeed, truncate a projective resolution of $V$ at a fixed sufficiently low degree. The resulting perfect part and its shift have no maps to $W_a[n]$ for large $a$, and for the resulting shifted modules this is the stable description of positive extension groups. The long exact sequence now proves~\eqref{eq:pos}.

\subsection{Generation of the derived category}
Suppose $Y_i$ represent $q(M\otimes_D S_i)$ and satisfy the vanishing and dimension conditions on morphisms of the lifting question. The claim is that they already generate. In the triangulated category $\mathcal{T}$ they generate inside $D^b(F\text{-}\mathrm{mod})$, the extension closure $\mathcal{H}$ of the $Y_i$ is the heart of a bounded $t$-structure, of finite length with simples $Y_i$, by~\cite[Propositions~3.4--3.5 and the paragraph following Proposition~3.5]{RR}. The ordinary cohomology of every object of $\mathcal{H}$ is supported in a common finite interval, by extension closure. The result on~\eqref{eq:pos} applies throughout this heart.

Take a composition series of the projective cover of $S_i$ ending in the quotient $S_i$. Apply $q(M\otimes_D -)$ to this series. Lift the successive extension triangles to the heart, starting with the chosen $Y_j$ and lifting each connecting morphism using~\eqref{eq:pos} in degree $1$. The middle term is in the heart and has the required stable image by the triangle axiom. This constructs an object $P_i$ surjecting onto $Y_i$, with $qP_i=0$. In particular $P_i$ is perfect. For every $H\in\mathcal{H}$ the groups $\Hom(P_i,H[n])$ and $\Hom(H,P_i[n])$ vanish for $n\ne0$, by~\eqref{eq:pos} and the heart property. Thus $P_*=\bigoplus_i P_i$ is a projective generator of $\mathcal{H}$. The endomorphism algebra $\Lambda=\End(P_*)$ is symmetric by perfect duality, and the functor $\Hom(P_*,-)$ gives an equivalence from the heart to the finite right $\Lambda$-modules.

For a bounded object $Z'$ of $D^b(F\text{-}\mathrm{mod})$ choose the least $e$ with $\Hom(P_*,Z'[e])\ne0$, if one exists. For $H\in\mathcal{H}$ one has $\Hom(H,Z'[j])=0$ for $j<e$. Indeed a projective presentation reduces the question to the kernel in degree $j-1$, and iteration terminates by the common cohomological bounds. Applying this vanishing to a projective presentation also gives
\[
 \Hom(H,Z'[e])\iso
 \Hom_{\Lambda}\bigl(\Hom(P_*,H),\Hom(P_*,Z'[e])\bigr).
\]
Take $H$ corresponding to the module $\Hom(P_*,Z'[e])$ and lift its identity to a map $H[-e]\to Z'$. For the cone, the group of morphisms from $P_*$ in degree $e$ vanishes and in all other degrees the groups are isomorphic to those for $Z'$. Iteration terminates since $P_*$ is perfect. It gives a triangle $L'\to Z'\to Z''\to L'[1]$ with $L'\in\mathcal{T}$ and $\Hom(P_*,Z''[j])=0$ for every $j$.

Perfect duality gives the reverse orthogonality. Dimension shifting with projective resolutions, and dually with injective coresolutions in $\mathcal{H}$ since $\Lambda$ is symmetric, gives both orthogonalities between $Z''$ and all of $\mathcal{T}$. The triangle splits. Thus $\mathcal{T}$ is a direct factor of $D^b(F\text{-}\mathrm{mod})$ orthogonal to its complement. This category is indecomposable, since a decomposition splits the regular module by a central idempotent and maps from its shifts detect zero objects. This proves the claim.

\begin{proof}[Proof of Theorem~\ref{th:numerical}]
The groups of positive self-extensions of $X$ and $U$ have equal dimensions by~\eqref{eq:pos}. Negative groups vanish by hypothesis for $X$ and automatically for $U$. Thus
\begin{equation}\label{eq:Euler}
 \dim\End X-\dim\End U
   =[X]^{\mathrm{t}}C_F^{-1}[X]-[U]^{\mathrm{t}}C_F^{-1}[U].
\end{equation}
Indeed join $X$ and $U$ by a roof in the derived category whose two cones are perfect, using $qX\iso qU$. Change first the source and then the target of derived Hom along this roof. At each change the Hom dimensions agree outside a finite range, and the alternating sum of their differences is the change of the rational pairing $[V]^{\mathrm{t}} C_F^{-1}[W]$. This follows from the long exact sequence, since with one perfect argument the pairing is the ordinary Euler characteristic, as is seen on projectives and simples. Summing gives~\eqref{eq:Euler}. Only finite sums occur, since the differences are taken before summing.

Let $m,n$ be the matrices on composition multiplicities of
$M\otimes_D-$ and its adjoint $M\dual\otimes_F-$, respectively,
with images in columns. Let $x$ be the matrix of the first functor
on projectives. Then $C_F x=m C_D$ by exactness and $x^{\mathrm{t}}=n$
by adjunction on maps from projective covers to simple modules.
Write $M\dual\otimes_F M=D\oplus Q'$ with $Q'$ projective as
a bimodule. Let the $i$th column of $V$ consist of the multiplicities
of the indecomposable projectives in $Q'\otimes_D S_i$. Thus
\begin{equation}\label{eq:stablecartan}
 nm=1+C_DV,\qquad
 m^{\mathrm{t}} C_F^{-1}m=C_D^{-1}nm=C_D^{-1}+V .
\end{equation}
Indeed $m^{\mathrm{t}} C_F^{-1}=C_D^{-1}x^{\mathrm{t}}$ by symmetry. More generally, for
adjoint exact functors preserving projectives between split
symmetric algebras with nonsingular Cartan matrices the identity
$m^{\mathrm{t}} C_F^{-1}=C_D^{-1}n$ follows in the same way. If they
induce inverse stable equivalences, each column of $nm-1$
is an integral combination of the columns of $C_D$. Thus
$m^{\mathrm{t}} C_F^{-1}m-C_D^{-1}$ is integral. In particular the pairing
given by the inverse Cartan matrix modulo $\mathbb{Z}$ is
preserved on the stable Grothendieck group. It is well defined
there since each Cartan column pairs integrally with every
integral vector.
By adjunction and symmetry $\dim\End U=r^{\mathrm{t}}r+r^{\mathrm{t}}Vr$. The dimension of $\End(qU)$ is $r^{\mathrm{t}}r$, since distinct simples are stably orthogonal and none is projective. Substituting $[U]=mr$ in~\eqref{eq:Euler} and using surjectivity in~\eqref{eq:pos} proves~\eqref{eq:excess}.

In case of equality the endomorphism algebra of $X$ maps isomorphically to $\prod_i\operatorname{Mat}_{r_i}(k)$. Splitting the diagonal matrix units gives $X\iso\bigoplus_i Y_i^{r_i}$ with $qY_i\iso q(M\otimes_D S_i)$ and the required morphism spaces in degrees at most $0$. By the generation argument the $Y_i$ form a simple-minded collection. If $X$ is invariant, then its indecomposable summands are permuted. Conversely a collection gives just such a sum with equality. The action on the summands is determined by their pairwise nonisomorphic stable images.
\end{proof}

\subsection{Choosing the direction and the weights}
In Proposition~\ref{prop:realize} one can equally answer the lifting question for $\bar M_n$ from $\bar B$ to $\bar A$. Use the resulting two-sided tilting complex translated by $\langle n\rangle$ directly. To check invariance use $X\dual\otimes_A\via{\gamma}{X}$, which after reduction sends simples to simples since the two equivalences from $\bar B$ to $\bar A$ send the simple modules to the same collection up to permutation.

For the numerical criterion in this direction suppose that $D$
is a block algebra of a finite group over $k$ with normal defect
group $P_0$. Write $E_0$ for its inertial quotient. By K\"ulshammer's theorem~\cite[Theorem~6.14.1]{Linck}, $D$ is a matrix algebra over
\[
                     D_0=k_\alpha[P_0\rtimes E_0]
\]
with cocycle inflated from $E_0$. Use the simple dimensions $r_i$ in $D_0$. These are invariant under the group action, since the original dimensions differ by a common factor. The simple modules are inflated from $k_\alpha E_0$ and their projective covers are induced from there. Thus $C_D r=|P_0|r$ by symmetry, and $r^{\mathrm{t}} r=|E_0|$. The required value of $[X]^{\mathrm{t}} C_F^{-1}[X]$ is
\begin{equation}\label{eq:small}
                          |E_0|/|P_0|.
\end{equation}

For example, start with $U$ and any idempotent $f$ of $F$. Take a minimal right $\add(Ff)$-approximation $h:L\to U$. Thus maps from $Ff$ to $U$ factor through it. Let $X=(L\to U)$ in degrees $-1,0$. Then $qX\iso qU$ and $\Hom(X,X[j])=0$ for $j<0$. Indeed the only possible group is $\Hom(\operatorname{coker}h,\ker h)$ in shift $[-1]$. $f\operatorname{coker} h=0$, whereas every simple submodule $S$ of $\ker h$ satisfies $fS\ne0$ by symmetry. With $a$ the column of multiplicities of the indecomposable projectives in $L$, the left side of~\eqref{eq:excess} becomes
\begin{equation}\label{eq:change}
                  r^{\mathrm{t}}Vr-2a^{\mathrm{t}}[U]+a^{\mathrm{t}}C_F a .
\end{equation}
This construction preserves invariance if $\add(Ff)$ and $U$ are invariant, by uniqueness of minimal approximations.

\begin{prop}\label{prop:genorth}
Let $D,F$ be indecomposable nonsemisimple symmetric $k$-algebras and let $\Phi$ be a $k$-linear triangle equivalence of their singularity categories. For each simple $D$-module $S_i$ let $Y_i\in D^b(F\text{-}\mathrm{mod})$ represent $\Phi(qS_i)$. Suppose that $\Hom(Y_i,Y_j[n])=0$ for $n<0$ and $\dim_k\Hom(Y_i,Y_j)=\delta_{ij}$. Then the $Y_i$ form a simple-minded collection. Moreover, each composition series of a $D$-module $M$ lifts along $\Phi$ to successive extensions of the $Y_i$ yielding an object $U$ such that
\begin{equation}\label{eq:genorthhead}
 \dim_k\Hom(U,Y_j)=\dim_k\Hom_D(M,S_j),\qquad
 \dim_k\Hom(Y_j,U)=\dim_k\Hom_D(S_j,M).
\end{equation}
For the lifting of a composition series and~\eqref{eq:genorthhead}, it suffices to have the $Y_i$ and the conditions on morphisms for a subset of the simples containing $S_j$ and all composition factors of $M$.
\end{prop}
\begin{proof}
The proof of generation uses only the images of the successive extension triangles and therefore applies to $\Phi$. For the last assertions lift a step with last factor $S_i$ by~\eqref{eq:pos} to a triangle $U'\to U\to Y_i\to U'[1]$. Applying $\Hom(-,Y_j)$ gives
\[
 0\to\Hom(Y_i,Y_j)\to\Hom(U,Y_j)\to\Hom(U',Y_j)
       \longrightarrow\Hom(Y_i,Y_j[1]).
\]
By~\eqref{eq:pos} the map into $\Hom(Y_i,Y_j[1])$ has the same rank after applying $q$, since the map to the stable category is surjective in degree $0$ and bijective in degree $1$. The corresponding statement holds over $D$. Thus the ranks agree by $\Phi$. This proves the first dimension by induction. Applying $\Hom(Y_j,-)$ gives the other by considering the connecting map to $\Hom(Y_j,U'[1])$. Neither calculation uses generation.
\end{proof}

\section{Finiteness for fixed terms}\label{sec:ends}

Next express the conditions on $X$ by acyclicity of a complex of vector spaces. It suffices to consider complexes whose terms are projective except possibly in the last degree. For this argument the Cartan matrices need not be nonsingular.

Let $U$ and $r$ be as in Section~\ref{sec:numerical} and take $M$ without projective bimodule summands. For any integer $m$ let $V$ represent $\Omega^{-m}U$ without projective summands. Then $q(V\langle m\rangle)\iso qU$. Consider
\begin{equation}\label{eq:tail}
 X=(0\longrightarrow P^a\longrightarrow\cdots\longrightarrow
                  P^{m-1}\longrightarrow V\longrightarrow0),
\end{equation}
where $V$ is in degree $m$ and the $P^i$ are projective $F$-modules. An empty projective part is allowed. In the ordinary endomorphism complex of $X$ take the subcomplex
\[
 \mathcal{I}^j(X)=\bigoplus_i\mathcal{P}_F(X^i,X^{i+j}),\qquad
 \partial h=d_Xh-(-1)^j h d_X ,
\]
where $\mathcal{P}_F(W,W')$ consists of maps factoring through projectives. This changes only the component in degree $0$ on $V$.

\begin{thm}\label{th:ends}
Let $U$ be as above, and for each integer $m$ let $V$ represent $\Omega^{-m}U$ without projective summands. Then the lifting question has a positive answer if and only if for some $m$ there exists a complex~\eqref{eq:tail} with $\mathcal{I}^\bullet(X)$ acyclic, where $X$ must be invariant up to chain isomorphism if invariance of the collection is required. Moreover, for each choice of terms the differentials for which $\mathcal{I}^\bullet(X)$ is acyclic form finitely many open orbits in the variety of differentials.
\end{thm}

\begin{proof}
Every derived representative of $qU$ can be written in the form~\eqref{eq:tail} for all sufficiently large $m$. Take a minimal bounded below injective resolution and truncate at $m$ above its cohomology, taking the cycles in that degree as the last term. Lower terms are projective by symmetry. The last cycles have no projective summand, since such a summand splits off the term and the surjection onto it from the preceding term would contradict minimality. The inclusion of the last term concentrated in degree $m$ has perfect cokernel and hence induces an isomorphism in the singularity category. Thus the last cycles are $V$. Minimal injective resolutions are unique up to chain isomorphism. Thus this operation preserves invariance.

For any $X$ of the form~\eqref{eq:tail}, the map from homotopy to derived morphisms from $X$ to $X[j]$ is an isomorphism for $j\le0$. Indeed replace the target by the injective resolution obtained by resolving just its last term. In the Hom complex all terms in negative degrees are the same, and a chain map of degree $0$ into this resolution has image in degree $m$ in the copy of $V$ by the cycle condition. The quotient of the endomorphism complex by $\mathcal{I}^\bullet(X)$ is $\underline{\End}_F(V)$ in degree $0$. On chain maps the quotient sends the component in degree $m$ to its stable class, which is exactly the action on $qX$ by the stalk inclusion. Consequently
\begin{align}
 \HH^j\mathcal{I}^\bullet(X)&=\Hom_{D^b(F)}(X,X[j]) && (j<0),\label{eq:tails}\\
 \HH^0\mathcal{I}^\bullet(X)&=\ker\bigl(\End_{D^b(F)}X\to\End(qX)\bigr).\notag
\end{align}

There is a perfect trace pairing of $\mathcal{I}^j(X)$ with $\mathcal{I}^{-j}(X)$. Consider the nonprojective term. Fix a symmetrising form on $F$ and use the induced traces $\operatorname{tr}_P$ on endomorphisms of projectives, defined by the matrix trace on free modules followed by that form, and then by restriction to summands. For $u:W\to W'$ factoring as $W\xrightarrow{a}P\xrightarrow{b} W'$ and $v:W'\to W$ also through a projective, set
\[
                    (u,v)=\operatorname{tr}_P(a v b).
\]
Factoring $v$ and cycling the two projective factors shows independence of the chosen factorisation and symmetry. The pairing is nondegenerate. If $u\ne0$, take $h:F\to W$ with $uh\ne0$, then $g:W'\to F$ with $\operatorname{tr}_F(guh)\ne0$ by symmetric duality. The map $v=hg$ detects $u$.

Sum these pairings on opposite entries with sign $(-1)^{i+j}$ for the first entry from degree $i$ to degree $i+j$. Cycling compositions as above gives
\[
              (\partial u,v)+(-1)^j(u,\partial v)=0
              \qquad (|u|=j,\ |v|=-j-1).
\]
Thus opposite cohomology spaces are dual. By~\eqref{eq:tails}, the surjectivity in~\eqref{eq:pos} and Proposition~\ref{prop:genorth}, acyclicity is precisely the condition that $X$ split into the required simple-minded collection with multiplicities $r_i$. This argument does not require Cartan nonsingularity. An action preserving the isomorphism class of $X$ permutes the isomorphism classes of its summands.

Finally the tangent space to the scheme $d^2=0$ on fixed terms is the space of cycles of degree $1$ in the ordinary endomorphism complex. The image of the differential of the orbit map for the product of the automorphism groups of the terms consists of the boundaries. Acyclicity gives equality since $\HH^1\mathcal{I}^\bullet(X)=0$ and the quotient is concentrated in degree $0$. Hence the orbit is open. Indeed its dimension is at least the tangent image dimension and the local dimension is at most the tangent space dimension. The point is smooth, and the locally closed orbit contains a neighbourhood there. There are only finitely many disjoint open orbits in a variety of finite type.
\end{proof}

\begin{rem}\label{rem:euler}
For nonsingular Cartan matrices the numerical equality is exactly vanishing of the Euler characteristic, without assuming the vanishing of morphisms to negative shifts. Indeed
\[
             \chi(\mathcal{I}^\bullet(X))=[X]^{\mathrm{t}} C_F^{-1}[X]-r^{\mathrm{t}} C_D^{-1}r .
\]
For $V\langle m\rangle$ alone this is Theorem~\ref{th:numerical}, since it has no nonzero morphisms to negative shifts. All other pairs of terms have a projective argument and contribute the ordinary Euler pairing.\end{rem}

\subsection{A nonprojective term in the middle}\label{sec:fold}

The same argument also allows projective terms on both sides of the nonprojective term. Let $F$ be a finite dimensional symmetric algebra and let $U$ be an $F$-module without projective summands.

\begin{lem}\label{lem:middle}
Let $X\in D^b(F\text{-}\mathrm{mod})$ satisfy $qX\iso qU$. Then $X$ has a bounded representative with $U$ plus projectives in degree $0$ and projectives elsewhere. For each such representative~\eqref{eq:tails} holds and $\HH^j\mathcal{I}^\bullet(X)$ is dual to $\HH^{-j}\mathcal{I}^\bullet(X)$ for every $j$. Moreover, if the derived object is invariant under a group of automorphisms, then such a representative can be chosen invariant up to chain isomorphism.
\end{lem}
\begin{proof}
A roof $U\leftarrow Z'\to X$ with perfect cones $A',B'$ gives
\[
 Z'\iso\operatorname{Cone}(U\to A')[-1],\qquad
 X\iso\operatorname{Cone}(B'[-1]\to Z').
\]
Use bounded projective representatives of the perfect cones. Both maps in these cones can be realised on complexes since the first target is bounded injective and the second source bounded projective. The resulting terms have the required form.

For any complex of this form, projection to the quotient complex obtained by deleting the terms in positive degrees has perfect kernel, and inclusion of the term of degree $0$ into this truncation has perfect cokernel. Thus these maps induce natural isomorphisms between its stable image and that of the term in degree $0$. For any two such complexes $X,Y$ consider the spectral sequence
\[
 E_1^{i,j}=\bigoplus_l \operatorname{Ext}^j_F(X^l,Y^{l+i})
       \ \Longrightarrow\ \Hom_{D^b(F)}(X,Y[i+j]).
\]

It comes from filtering by the difference of term indices after functorially resolving the target terms by injectives. The bottom row is ordinary Hom of complexes and higher rows are supported in column $0$ by projectivity and injectivity. Thus for $i\le0$ the map from homotopy classes of maps $X\to Y[i]$ to derived morphisms is an isomorphism. In particular an isomorphism in the derived category lifts to a homotopy equivalence. Removing contractible summands deletes only complexes $[P\xrightarrow{1}P]$ with $P$ projective, up to isomorphism. Hence the minimal representative is invariant. Formula~\eqref{eq:tails} and the trace argument apply to this representative.
\end{proof}

\section{Lifting with a fixed cyclic factor}\label{sec:cyclicstep}

Let $Q<P$ and $V=P/Q$. The block $\bar B_Q$ in the lifting question has normal defect group $V$. Write $E_0$ for its inertial quotient. By K\"ulshammer's theorem~\cite[Theorem~6.14.1]{Linck}, a source algebra has the form $R=k_\alpha[V\rtimes E_0]$ with cocycle inflated from $E_0$. Let $U$ represent, without projective summands, the direct sum of the images of the simple $\bar A_Q$-modules under the given stable equivalence, regarded as modules over $R$ by Morita equivalence.

\begin{thm}\label{th:cyclicstep}
Suppose that $\Cent_V(E_0)\ne1$. Then the lifting question has a positive answer, including invariance of the collection under $\Gamma_Q$. Moreover, the conclusion holds whenever there exists a normal subgroup $K$ of $E_0$ such that
$\Cent_V(K)\ne1$ and the algebra
$\underline{\End}_{F}(\Res^R_F U)$ is semisimple, where
$F=k_\alpha[V\rtimes K]$.
\end{thm}

In particular, when $\Cent_V(E_0)\ne1$ the choices at larger subgroups in Theorem~\ref{th:reduce} are unrestricted. Neither a cyclic direct factor of $\Cent_V(K)$ nor $K$ need be invariant under $\Gamma_Q$.

\subsection{Recovering an ordinary differential}
Let $N>1$ be a power of $p$, let $A_0$ be a symmetric $k$-algebra and let $W$ be a finite $A_0$-module. Set $J=\mathcal{P}_{A_0}(W,W)$. Suppose that
\begin{equation}\label{eq:pfree}
 x\in J,\quad x^N=0,\qquad
 J\text{ is free over }k[z]/(z^N)\text{ via }z h=\partial h=xh-hx .
\end{equation}
Assume also that $W$ has no projective summand over $A_0[t]/(t^N)$, where $t$ acts by $x$.

\begin{lem}\label{lem:expand}
Suppose that~\eqref{eq:pfree} holds and that $W$ has no projective summands over $A_0[t]/(t^N)$. Then $(W,x)$ is obtained from a bounded complex $Y$ of $A_0$-modules by replacing each even term by one copy and each odd term by $N-1$ consecutive copies. The map $x$ acts by the identity within each repeated term and by the differential between terms. Moreover, all $Y^i$ with $i\ne0$ are projective and $\mathcal{I}^\bullet(Y)$ is acyclic. Any two such constructions with isomorphic $(W,x)$ give homotopy equivalent complexes.
\end{lem}

\begin{proof}
Consider the conjugation action of the units in $1+J$. The linearisation of $x^N=0$ on $J$ is
\[
       h\longmapsto\sum_{a+b=N-1}x^a h x^b=\partial^{N-1}h.
\]
Its kernel is $\partial J$ by freeness. In the variety of $y\in J$ with $y^N=0$ the orbit is therefore open. Indeed the orbit dimension equals the dimension of this tangent space, because the stabiliser is open in the translate of the kernel of the commutator by $1$. Every nonzero multiple of $x$ has open orbit. Since $k^\times$ is irreducible, all these multiples lie in the same orbit. Choose $\lambda$ of order greater than $\dim W$ and a unit $g\in1+J$ with $gx=\lambda xg$. Then $x$ takes the generalised $\mu$-eigenspace of $g$ into the generalised $\lambda\mu$-eigenspace. Each orbit of $\lambda$ on $k^\times$ contains at least one scalar which is not an eigenvalue. One can therefore number each sequence of consecutive eigenvalues by consecutive integers in the direction of multiplication by $\lambda$, assigning degree $0$ to the eigenvalue $1$ if it occurs. This gives
\[
           W=\bigoplus_i C^i,\qquad x C^i\subseteq C^{i+1}
\]
with $C^i$ projective for $i\ne0$, since $g-1$ is invertible on each generalised eigenspace of eigenvalue different from $1$ and factors through projectives.

For $1\le r\le N-2$ define $H_r$ to act by $\binom{i}{r}$ on $C^i$, using the coefficient of $X^r$ in $(1+X)^i$ also for negative $i$. Then $H_r\in J$ and $\partial^{r+1}H_r=0$ by finite differences. Thus $H_r\in\partial J$ by freeness.

In the quotient of $\add W$ by its categorical radical, work separately on the multiplicity spaces of each indecomposable. Choose homogeneous bases in which the resulting graded nilpotent map is in Jordan form. A Jordan block of size $N$ would give an invertible component of $x^{N-1}$ between copies of an indecomposable $T$. This would give a direct summand $T[t]/(t^N)$ of $W$ as an $A_0[t]/(t^N)$-module. Indeed choose maps $\iota:T\to C^i$ and $\pi:C^{i+N-1}\to T$ with $\pi x^{N-1}\iota=1$. In position $j$ the inclusion and retraction are $x^j\iota$ and $\pi x^{N-1-j}$. At least one of $C^i,C^{i+N-1}$ is projective. Thus $T$ is projective, contrary to hypothesis.

For any smaller Jordan block the corresponding diagonal part of $H_r$ is a commutator with the restriction of $x$ to that block and hence has trace $0$. The coefficients $\binom{i}{r}$ depend only on $i\bmod N$ since $(1+X)^N=1+X^N$. The indicator of the residues of the degrees in the block is therefore orthogonal over $k$ to all the columns
\[
          \left(\binom{i}{r}\right)_{0\le i<N},\qquad 1\le r\le N-2.
\]
These columns are independent by triangularity. Their common annihilator is spanned by the indicator of zero and the constant vector, since the column sums are $\binom{N}{r+1}=0$ in $k$. Hence either none or all of the nonzero residues occur. The block has size $1$ in degree $0$ modulo $N$, or size $N-1$ starting in degree $1$ modulo $N$. Hence $x:C^{nN+j}\to C^{nN+j+1}$ is invertible for $1\le j\le N-2$ modulo the radical, and therefore invertible. These isomorphisms give the ordinary complex
\[
     Y^{2n}=C^{nN},\qquad Y^{2n+1}=C^{nN+1},
             \qquad d_Y=(x,x^{N-1})
\]
with the required expansion.

Grade $J$ by degree in $C$. The ordinary complex $\mathcal{I}^\bullet(Y)$ embeds in the acyclic complex
\[
          J^{nN}\xrightarrow{\partial}J^{nN+1}
                 \xrightarrow{\partial^{N-1}}J^{(n+1)N}
\]
in degrees $2n,2n+1,2n+2$, respectively. For a map of even degree repeat the component on each odd term of $Y$ on all its copies. For a map of odd degree use its components between successive terms of $Y$ and take zero between repeated copies. The first differential is the ordinary commutator. In the sum for $\partial^{N-1}$ only the two positions between successive terms contribute. This gives $d_Y f+f d_Y$ with the components on odd terms repeated. In the quotient the first differential sends a tuple of maps on the copies of an odd term, modulo the diagonal, to its successive differences. This is an isomorphism onto the space of maps between consecutive copies. Thus the quotient is acyclic and so is $\mathcal{I}^\bullet(Y)$.

Finally take the components of degree $0$ of an isomorphism between two expansions and of its inverse. They commute with $x$ and induce mutually inverse maps in the stable category on $C^0$, since all other terms are projective. They induce maps of the complexes $Y$. The composites differ from the identities by cycles in $\mathcal{I}^0$, hence by null-homotopic maps.
\end{proof}

\subsection{The stable image of an inflation}
Set $F=A_0[t]/(t^N)$. Denote inflation with $t$ acting as zero by $\operatorname{Inf}$.

\begin{lem}\label{lem:inflate}
Let $Y$ be a bounded complex of $A_0$-modules projective outside degree $0$ and let $W$ be its expansion as in Lemma~\ref{lem:expand}, with $t$ acting by the expanded map. Then $q_F\operatorname{Inf}Y\iso q_FW$.
\end{lem}
\begin{proof}
Replace the terms successively from the left through degree $0$. When the first remaining degree is $b\le0$, its term $W_b$ consists of $l_i$ copies of each $Y^i$ for $i\le b$, with $l_i$ equal to $1$ for $b-i$ even and $N-1$ otherwise. With $z_i(y)$ the initial copy, impose
\[
           t^{l_i} z_i(y)=z_{i+1}(d_i y)
\]
where $d_i$ is the differential of $Y$ and the right side is zero at the last index. The outgoing differential $f$ uses only $d_b$ on the last copy of $Y^b$. This starts with the original complex.

For $b<0$ let $T=F\otimes_{A_0}\bigoplus_{i\le b}Y^i$, with generators $e_i(y)=1\otimes y$. Writing $B=\operatorname{Inf}Y^{b+1}$, consider the following maps on the first two terms,
\[
 [W_b\xrightarrow{f}B]\ \longrightarrow\
 [T\xrightarrow{h}W_{b+1}]\ \longleftarrow\ [0\to W_{b+1}].
\]
The map $h$ sends generators to the corresponding initial copies, now with lengths $N-l_i$ for $i\le b$. The map from the left includes $B$ as the last term of the expansion and sends
\[
 z_i(y)\longmapsto(-1)^{b-i}\big(t^{N-l_i}e_i(y)-e_{i+1}(d_i y)\big),
\]
omitting the second summand at $b$.

The relations hold since $l_i=N-l_{i+1}$ and $d_{i+1}d_i=0$. This last map is injective by triangularity. The induced quotient differential is bijective by surjectivity and dimensions. The map from the right has projective quotient $T$ in degree $b$. Extending by identities on the subsequent terms therefore yields isomorphisms in the singularity category.

Now perform the same operation on the vector-space dual, reversing degrees and transposing differentials. At the last step $B$ is the dual of $W_0$ and need not be killed by $t$. Keep its action and use $f$ after the $N-1$ copies of the preceding term. The equations still hold since $tf=0$ by dualising the outgoing map of $W_0$. Dualising back reverses the order of the copies of each term and gives exactly $W$.
\end{proof}

\subsection{Invariance under automorphisms of the algebra}
\begin{lem}\label{lem:anycoordinate}
Suppose that $A_0$ is indecomposable, that $(W,x)$ satisfies the hypotheses of Lemma~\ref{lem:expand} and that $\underline{\End}_{A_0}W\iso k^s$. Then $\widetilde Y=\operatorname{Inf}Y$ has no nonzero morphisms to its negative shifts and $\End_F(\widetilde Y)\iso k^s$ in the derived category. Moreover, every semilinear automorphism of $F$ preserving the isomorphism class of $W$ preserves that of $\widetilde Y$.
\end{lem}
\begin{proof}
By Lemma~\ref{lem:middle} and acyclicity, $Y$ has no nonzero morphisms to its negative shifts and has endomorphism algebra $k^s$. Tensoring a projective resolution with the cyclic resolution of $k$ over $k[t]/(t^N)$ gives both assertions for the inflation by the K\"unneth formula.

Every automorphism fixing $A_0$ pointwise preserves $\widetilde Y$. Indeed, if $Z$ is the twist by such an automorphism, then restriction induces the edge map
\[
 \Hom_{D^b(F)}(\widetilde Y,Z)\longrightarrow
     \Hom_{D^b(A_0)}(Y,Z|_{A_0})^{C_N},
\]
where the generator acts by $1+t$ on the target. It is an isomorphism. The same tensor resolution gives a spectral sequence with terms
$\mathrm{H}^a(C_N,\Hom_{D^b(A_0)}(Y,Z|_{A_0}[b]))$, zero for $b<0$ since $Z|_{A_0}\iso Y$. For $b=0$ the generator acts trivially since $(k^\times)^s$ has no $p$-torsion. An isomorphism thus lifts, and restriction detects isomorphisms. Also every automorphism inducing the identity modulo $(t)$ fixes the inflation. Both kinds of automorphisms preserve the isomorphism class of $W$ by Lemma~\ref{lem:inflate} and cancellation of projectives.

Let $\gamma$ be a semilinear automorphism of $F$ preserving the isomorphism class of $W$. It suffices to consider the case where $\gamma$ preserves $A_0$ and fixes $t$. Write $\gamma(t)=c_0+c_1t+\cdots$ with central coefficients, and let $\pi$ denote evaluation at zero. Extend $\gamma$ to fix a variable $T$ and let $\Theta$ be its conjugate of the substitution $t\mapsto t+T$ on $F[T]/(T^N)$. Write $D$ for the coefficient of $T$ in $\Theta|_F$, a derivation with $D(\gamma(t))=1$. Thus
\[
              \pi D(c_0)+c_1\pi D(t)=1 .
\]
Postcompose $\gamma$ with the automorphism fixing $t$ and sending $y\in A_0$ to $(\pi\Theta(y))|_{T=at}$. It is multiplicative and induces the identity on each graded piece of the $t$-adic filtration. The new coefficient of $t$ is $c_1+a\pi D(c_0)$, a unit for $a=0$ or $1$ by locality of $\Zent(A_0)$.
The new image of $t$ has invertible coefficient of $t$ and $N$th power $0$. Substitution of this image for $t$ fixes $A_0$ and gives an automorphism, by reduction modulo the radical of $\Zent(A_0)$ and Nakayama. Postcompose with its inverse. Finally the resulting automorphism fixes $t$ and agrees modulo $(t)$ with the extension of a semilinear automorphism of $A_0$. One may use this extension since the discrepancy acts trivially modulo $(t)$. Now the uniqueness in Lemma~\ref{lem:expand} implies invariance of $Y$ and hence of its inflation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cyclicstep}]
Let $L=\Cent_H(Q)/Q$, $C=\Cent_L(V)$ and let $e'$ be the block of $kC$ in the maximal Brauer pair obtained from $(P,e)$. It is fixed by $\Gamma_Q$. Indeed, the image of $e$ modulo $Q$ is covered by a unique block of $C$, since $\Cent_G(P)/Q$ has index a power of $p$ in $C$. To see the index statement, an element centralising $P/Q$ acts on $P$ by $u\mapsto u z(u)$ for a homomorphism $z\colon P/Q\to Q$.
Choose a primitive idempotent $i$ of $kCe'$. By~\cite[Theorem~6.14.1 and its proof]{Linck}, $ikLi\iso R$ with grading by $E_0=\Norm_L(V,e')/C$ and components $ikCgi$ for $gC\in E_0$. Each component contains a unit, since $\via{g}{i}$ and $i$ are conjugate by a unit of $kCe'$. Likewise, compose each automorphism in $\Gamma_Q$ with conjugation by such a unit to fix $i$. The resulting automorphism permutes the homogeneous components according to its action on $E_0$. Different choices differ by conjugation by a unit in the identity component.

For $K=E_0$ the stable endomorphism algebra of $U$ is a product of copies of $k$, since this is true of the direct sum of the simple modules of $\bar A_Q$. For the general case, one may assume that $K$ is invariant under $\Gamma_Q$. In fact, writing $U_K=\Res_F^R U$, semisimplicity is equivalent to
\[
       R\otimes_F U_K\iso U\otimes_k k[E_0/K]\in\add U
                         \quad\text{stably}
\]
with diagonal action. By stable adjunction the endomorphism algebra on the left in the stable category is isomorphic to a crossed product of $\underline{\End}_F U_K$ by $E_0/K$ (possibly with opposite multiplication). Indeed restriction of the induction is a sum of conjugates, each isomorphic to $U_K$ by the action on $U$, and composition multiplies the coset degrees. Semisimplicity is equivalent on the two sides by~\eqref{eq:crossedrad} below. Now $U$ is a summand of the induction by averaging. For every nonzero indecomposable summand in the stable category there is a nonzero morphism from $U$ to this summand. Indeed, over $\bar A_Q$ a simple socle inclusion into a module without projective summands survives stably. A factorisation through a projective would embed its injective envelope. This proves the equivalence since $\underline{\End}_R U$ is a product of fields. The condition persists under intersections by tensoring permutation modules and taking the orbit of the identity cosets. Intersect the images of $K$ under $\Gamma_Q$. The intersection still fixes a nonidentity element.

Let $W_1,\dots,W_s$ be the distinct nonprojective indecomposable summands of $U_K$. They generate the stable category of $F$ as a thick subcategory, since $U$ generates the stable category of $R$ and every $F$-module is a summand of a restriction by induction. By hypothesis
\[
          \underline{\Hom}_F(W_i,W_j)=\delta_{ij} k .
\]
The algebra $F$ is indecomposable. Indeed the first radical layers of the projective covers are obtained by tensoring the simple $k_\alpha K$-modules with $\rad(kV)/\rad^2(kV)$. This last representation is faithful by coprime action. Its tensor powers together contain every simple $kK$-module, since products of matrix coefficients separate points and span the functions on $K$ under right translation. Thus the extension graph is connected, by tensoring one simple $k_\alpha K$-module with the ordinary module of linear maps from it to another.

By coprime action split a cyclic factor of order $N>1$ off $\Cent_V(K)$, taking all of $V$ if cyclic. Thus $F=A_0[t]/(t^N)$ with $A_0$ indecomposable symmetric. If $N=|V|$, then $K=1$ and $F=k[t]/(t^N)$. For indecomposable modules of lengths $a,b<N$ the dimension of the space of stable homomorphisms is $\min(a,b,N-a,N-b)$ by counting possible images of the generator. Hence there is only one $W_i$, of length $1$ or $N-1$. In this case the simple or a shift representing its syzygy is an invariant lift. One can then induce to $R$ as at the end of the proof.

Suppose that $N<|V|$. Set $W=\bigoplus_i W_i$, with $x$ the action of $t$. The claim is that
\begin{equation}\label{eq:stabres}
       \underline{\End}_{A_0} W=k^s,
\end{equation}
with the projections onto the $W_i$ as primitive idempotents.
For $1\le d\le N$ set
\[
      B_d=W_j\otimes_k k[z]/(z^d),\qquad t=x\otimes1+1\otimes z
\]
for a fixed $j$. This construction on $F$-modules preserves projectives by the substitution $t\mapsto t+z$.

The sequence $0\to W_j\to B_2\to W_j\to0$, with inclusion given by $z$ and projection given by reduction modulo $z$, is nonsplit. Indeed $x$ is stably zero over $F$ by nilpotence and the stable endomorphism condition. Thus $x\otimes1$ is stably zero as well. If the sequence split, then $t$ would act stably by zero on $B_2$, whereas $1\otimes z$ would be the composite of the projection and inclusion, a nonzero matrix unit in the stable category.

For $d\ge2$ take the inverse image in the extension $W_j\to B_d\to B_{d-1}$ of the image of the inclusion $W_j\to B_{d-1}$ defined by $z^{d-2}$. The result is the nonsplit extension just considered. Applying $\underline{\Hom}_F(W_i,-)$ and using induction shows that $\underline{\Hom}_F(W_i,B_d)$ is zero for $i\ne j$ and spanned by the inclusion given by $z^{d-1}$ for $i=j$, possibly zero stably at $d=N$. Indeed the connecting map is nonzero on this generator whenever $d-1<N$. At $d=N$ the module $B_N$ is $F\otimes_{A_0} W_j$ by the same substitution. Stable adjunction therefore gives the desired upper bounds.

No $W_j$ is projective over $A_0$. Otherwise $B_N$ is projective over $F$. Using the submodule $z^{N-1}B_N$ and quotient $B_N/zB_N$ then gives $\Omega^{-1}W_j\iso B_{N-1}\iso\Omega W_j$ stably. Thus $W_j$ has period dividing $2$ and is orthogonal in both directions to the other $W_i$ in every degree, by the filtration of $B_{N-1}$. The two thick closures would thus give orthogonal direct factors of the stable category, which is indecomposable since the simples have connected extension graph and generate. Hence $W_j$ alone generates. This is impossible. For each fixed object $X$ in the stable category the dimensions of the spaces of morphisms from $W_j$ to $X[n]$ are bounded as $n$ varies, by periodicity. This boundedness extends to the thick subcategory generated by $W_j$. Yet for $F\otimes_{kV} k$ the self-extension dimensions are unbounded by adjunction and the tensor product of the cyclic resolutions for the noncyclic group $V$. This proves~\eqref{eq:stabres}.

Now $x\in J$ by~\eqref{eq:stabres}. Moreover
\[
           \ker(\partial|_J)=\mathcal{P}_F(W,W)
                      =\partial^{N-1}J .
\]
The first equality follows since restriction is injective on stable endomorphisms, by the same projections. For the second, if $h=ab$ through an $A_0$-projective $T$, the map
\[
       \partial^{N-1}h=\sum_{i=0}^{N-1}x^{N-1-i}a b x^i
\]
factors through $F\otimes_{A_0}T$. Conversely all composites through such modules have this form. The outgoing map is specified by $a$ on $1\otimes T$ and the incoming one by its coefficient $b$ of $t^{N-1}$, the other coefficients being forced by $t$-linearity. This proves freeness by Jordan form.

By Lemmas~\ref{lem:expand}--\ref{lem:anycoordinate} there is a lift $\widetilde Y$ of $q_FW$ with no nonzero morphisms to negative shifts and with endomorphism algebra $k^s$. The map on endomorphisms in~\eqref{eq:pos} is surjective and hence is an isomorphism by equality of dimensions. The module $W$ is invariant up to isomorphism under $\Gamma_Q$ and under conjugation by homogeneous units of $R$, by cancellation of projectives. Hence $\widetilde Y$ is invariant up to isomorphism as well.

Split the primitive idempotents corresponding to the $W_i$ on $\widetilde Y$, take the summands with their multiplicities in $U_K$ and induce to $R$. These multiplicities are invariant since the stable summands are pairwise nonisomorphic. By adjunction and the decomposition of restriction after induction into conjugates, the induced complex has no nonzero morphisms to negative shifts and its endomorphism algebra maps isomorphically to the endomorphism algebra of its stable image. Since $U$ is a summand of $R\otimes_F U_K$, split idempotents to lift each indecomposable summand of $U$ from the stable category. Its lift is unique up to isomorphism among the summands of this complex, by the isomorphism on endomorphisms. The set of lifts is therefore invariant, and Proposition~\ref{prop:genorth} proves generation.
\end{proof}

\section{Removing the fixed subgroup}\label{sec:remove}

Let $\Gamma$ be as in Theorem~\ref{th:reduce} and let $Z=\Cent_P(E)$. Then $\Gamma$ stabilises $Z$ and acts on the blocks $A_Z,B_Z$ of $\Cent_G(Z),\Cent_H(Z)$. Denote the quotient blocks modulo $Z$ by $\bar A_Z,\bar B_Z$.

\begin{thm}\label{th:remove}
Suppose that there is a normalised splendid Rickard complex for $\bar A_Z,\bar B_Z$ invariant up to isomorphism under the induced action of $\Gamma$. Then there is a normalised splendid Rickard complex for $A,B$ invariant up to isomorphism under $\Gamma$. In particular the Kessar--Linckelmann refinement holds when $[P,E]$ is cyclic or a Klein four group, or when the block of $\Cent_G(Z)/Z$ in question is inertial.
\end{thm}

The subgroup $[P,E]$ is the hyperfocal subgroup by~\cite[Section~10.4]{Linck}. For results on the abelian defect group conjecture using hyperfocal subalgebras in the cyclic and Klein four cases see~\cite{HZ,hfHZZ26}, respectively. The proof uses the centraliser $\Cent_G(Z)$ and the lifting result of Section~\ref{sec:cyclicstep}.

The first step is a lifting result for a central subgroup. The proof requires surjectivity on bimodule maps, which need not follow from freeness on each side alone.

\begin{lem}\label{lem:centrallift}
Suppose that $Z\le P$ is central in $G$ and preserved by $\Gamma$. Suppose also that the quotient blocks admit a normalised splendid Rickard complex invariant up to isomorphism under $\Gamma$. Then so do $A$ and $B$. Moreover, the complex for $A$ and $B$ may be chosen with trivial $\DD Z$-action.
\end{lem}
\begin{proof}
Choose source idempotents $i,j$ corresponding to $(P,e)$ in $G,H$. Write $A'=ikGi$, $B'=jkHj$. Use the additive category generated, with summands, by
\[
              kGi\otimes_{kR}j kH,\qquad Z\le R\le P.
\]
Allow also a twist of one of the $R$-actions in this tensor product by the restriction of an element of $E$. This amounts to inducing from a twisted diagonal subgroup. Use the analogous generators for the other three ordered pairs of blocks.

By~\cite[Proposition~8.7.10]{Linck}, $P$-$P$ permutation bases of $A',B'$ have stabilisers which are graphs of restrictions of elements of $E$. These graphs contain $\DD Z$ since $Z$ is central. The categories are closed under tensor products over the intermediate blocks, by decomposing the middle source algebra into such orbits and restricting to the two subgroups over which the tensor products are taken. Indeed taking the tensor product of two transitive bisets whose stabilisers are such graphs gives orbits whose maps are composites of restrictions, still fixing $Z$. They are also closed under duality by symmetry.

For two generators the space of bimodule maps out of the first is, by adjunction, the fixed space for the twisted diagonal subgroup defining the first generator on the corner of the second. For $(A,B)$-bimodules this corner has the form $A'\otimes_{kS} B'$ with possible twist. Its permutation basis again has stabilisers of the form described above. Reduction modulo $\rad kZ$ takes the basis to its left $Z$-orbits. If an element of the graph used for the first generator fixes such an orbit, then its two coordinates are related by the isomorphism for the stabiliser up to a factor in $Z$. Thus for some $\sigma\in E$ and $r\in P$ one has $\sigma(r)=zr$, $z\in Z$. Iterating to the order of $\sigma$ gives $z=1$. Consequently $Z$ acts by left multiplication with trivial stabilisers on the orbits of this graph and their orbit sums reduce to the corresponding orbit sums without multiplicity. All these Hom spaces are therefore $kZ$-free and commute with reduction, also for summands.

To check that the required summands occur, write
$\bar G=G/Z$, $\bar H=H/Z$ and $\bar P=P/Z$. The images of $i,j$ contain source idempotents for a common quotient maximal pair. Indeed Brauer projection at $P/Z$ on these images is the image of projection at $P$, since nonfixed orbits have zero sum modulo $Z$ whenever their images are fixed. Both projections are nonzero in the image of $kCe$ modulo $Z$, a block of $C/Z$, and therefore belong to the same covering block in $\Cent_{\bar G}(\bar P)=\Cent_{\bar H}(\bar P)$. Here $C/Z$ is normal of $p$-power index in the quotient
centraliser, since the quotient by $C/Z$ embeds in
$\Hom(P/Z,Z)$ via the maps $rZ\mapsto grg^{-1}r^{-1}$
for $gZ\in \Cent_{\bar G}(\bar P)$. Thus the covering block is unique
by~\cite[Proposition~6.8.11]{Linck}. Choose primitive idempotents with nonzero projection in decompositions of the images of $i$ and $j$.

In either system, for source idempotents $i,j$ and a subgroup $R$ the diagonal generator has Brauer module at $\DD R$ equal to
\[
       k[\Norm_{G\times H}(\DD R)/\DD R]\,
                   (\br_R(i)\otimes\br_R(j)^*).
\]
Indeed the generator is the image of the idempotent induced by right multiplication by $i\otimes j^*$ on the permutation module on the cosets of $\DD R$. The fixed cosets are the cosets in the normaliser. In the expansion of $i\otimes j^*$ the coefficients are constant on the $\DD R$-conjugacy classes. If an element of the normaliser does not centralise $\DD R$, its orbit under conjugation by $\DD R$ has size divisible by $p$ and lies in one coset. Its contribution is therefore zero. The two Brauer idempotents are full in the blocks of the centralisers in the corresponding subpairs by~\cite[Propositions~8.7.2 and~8.7.3(i)]{Linck}, since every subgroup is fully centralised.
Let $D=\Norm_{G\times H}(\DD R)/\DD R$ and let $a$ be the product of
the two block idempotents of the centralisers, using inversion on
the second factor and taking the image in $kD$. Suppose that $T$
is an indecomposable projective $kD$-module with $aT\ne0$.
Distinct $D$-conjugates of $a$ are orthogonal since this holds
before taking the quotient. Hence their sum is a central
idempotent acting as the identity on $T$, hence also on its simple
head. By conjugacy $a$ acts nontrivially on the head. By fullness
the same holds for the image of $\br_R(i)\otimes\br_R(j)^*$.
Thus $T$ is a summand of this Brauer construction.
By the vertex correspondence and the description of Brauer pairs
in Section~\ref{sec:top}, all terms of a minimal normalised complex
for the quotient blocks therefore occur in this category after
reduction. Taking $R=P$ gives the regular bimodules before reduction.

Lift the summands by idempotent lifting and the differential through successive radical layers of $kZ$ as in Proposition~\ref{prop:realize}. The obstruction is zero because the quotient complex has no nonzero morphism to its shift $[2]$ in the bimodule homotopy category, by tensoring with its inverse. Likewise vanishing in degree $1$ allows the lifting of any isomorphism of the reduced complexes. A contraction modulo the radical lifts to a contraction, since for a lifted homotopy $h$ the chain map $dh+hd$ is invertible if it reduces to the identity. Apply this to the cones of these maps and to the cones of the two adjunction maps, using the closure properties above and compatibility of duality with reduction. This gives an invariant splendid equivalence. Indeed $\Gamma$ preserves the categories since source idempotents for a given maximal pair are conjugate by units centralising $P$. Normalise by Lemma~\ref{lem:top}. Its correction is invariant since conjugate maximal Brauer pairs give isomorphic induced complexes. Finally take the Brauer construction at $\DD Z$ as in Section~\ref{sec:cyclic}, which preserves normalisation and invariance.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:remove}]
Suppose first that $Z\ne1$. Use Lemma~\ref{lem:centrallift} in $\Cent_G(Z)$ and form the complexes in~\eqref{eq:family} at every $Q\ge Z$. By transitivity they satisfy~\eqref{eq:transloc} and~\eqref{eq:equivloc} up to homotopy. For any $Q\le P$ the inertial quotient before passage modulo $Q$ is $\Cent_E(Q)$, by the stabiliser of $(P,e)$ in $\Cent_G(Q)$. The inertial quotient $E_0$ after passage modulo $Q$ is its image on $P/Q$. Indeed the block in the quotient maximal pair covers the image of $e$ in $C/Q$, and that covering block is unique by the $p$-power index argument above. Thus elements fixing $e$ preserve this block. Conversely any element stabilising this block can be adjusted by the quotient centraliser of $P/Q$ to fix the image of $e$, by conjugacy of covered blocks. It then fixes $e$ by the central quotient correspondence.

At all remaining $Q$ the fixed subgroup on $P/Q$ contains $ZQ/Q\ne1$. Theorem~\ref{th:cyclicstep} completes the induction of Theorem~\ref{th:reduce}.

Finally $P/Z\iso[P,E]$ by coprime action. For cyclic or Klein four defect groups, or for an inertial block, the constructions in Section~\ref{sec:cyclic} satisfy~\eqref{eq:criterion} for the induced automorphisms. Theorem~\ref{th:criterion} gives the invariant complex for the quotient blocks, also when $Z=1$. Taking the group $\Gamma$ chosen for descent proves the last conclusion.
\end{proof}

\section{A covered block of defect \texorpdfstring{$0$}{0}}\label{sec:zero}

First consider the case in which a representation extends.
Let $R\lhd G$ and let $a$ be a $G$-invariant block of $kR$
of defect $0$. If the simple $kRa$-module $V$ extends to a
representation $\rho$ of $G$, there is an algebra isomorphism
\begin{equation}\label{eq:extends}
   kGa\xrightarrow{\sim}\End_k(V)\otimes_k k[G/R],\qquad
   ga\longmapsto \rho(g)\otimes gR .
\end{equation}
Indeed the representation $g\mapsto\rho(g)\otimes gR$ sends $a$
to the identity and maps $kRa$ isomorphically onto the first
factor. Multiplication by $ga$ then gives bijectivity in each
degree of the grading by $G/R$.

The general case requires a modification of the central extension of~\cite[Section~7]{GradedReduction}. Take all matrices inducing the given inner automorphism and satisfying a determinant condition. This ensures that each pair in $\Lambda$ acts on the extension.

\begin{prop}\label{prop:zero}
Let $\Lambda\le\mathcal{A}(G,b,P)$ be admissible and let $R\lhd G$ be $\Lambda$-invariant. Suppose that $b$ covers a $G$- and $\Lambda$-invariant block $a$ of $kR$ of defect $0$. Then there is a central extension $L$ of $G/R$ by a cyclic $p'$-group, with
\[
                   |L:\Zent(L)|\le |G:\Zent(G)R|,
\]
and a block $\beta$ of $kL$ with defect group isomorphic to $P$, such that if~\eqref{eq:strong} holds for $\beta$, then there is a normalised splendid Rickard complex for $b,c$ invariant up to isomorphism under $\Lambda$.
\end{prop}
\begin{proof}
By the covering theorem~\cite[Theorem~6.8.9]{Linck}, $P\cap R=1$. Let $V$ be the simple $kRa$-module. Write $S=kRa=\End_k(V)$ and $\tau(r)=ra\in S^\times$. Define
\[
 G^*=\{(g,s)\in G\times S^\times:\ \operatorname{int}(s)|_S
 =\operatorname{int}(g)|_S,\ \det s\in\det\tau(R)\},
 \qquad L=G^*/\{(r,\tau(r)):r\in R\}.
\]
By Skolem--Noether and scalar adjustment, $G^*$ maps onto $G$ with kernel
$\mu=\{z\in k^\times:z^{\dim V}\in\det\tau(R)\}$, a finite cyclic $p'$-group. The indicated copy of $R$ is normal. Hence $\mu$ is the kernel of $L\to G/R$. Elements above $\Zent(G)$ in $G^*$ have scalar second component and are central. This gives the index bound.

Write $\tilde g$ for the image of $(g,s)$ in $L$. Take the idempotent $\varepsilon$ of $k\mu$ for the character $z\mapsto z^{-1}$. There is an algebra isomorphism
\begin{equation}\label{eq:matrix}
 \theta:kGa\longrightarrow S\otimes_k kL\varepsilon,\qquad
             ga\longmapsto s\otimes\tilde g\varepsilon.
\end{equation}
The formula on group elements is independent of the lift, multiplicative, and restricts on $kR$ to $\tau$ extended linearly in the first factor. It therefore factors through $kGa$. On the summand for each coset of $R$ it is multiplication by a unit followed by the isomorphism $kRa\iso S$. Thus it is bijective. Write $\theta(b)=1\otimes\beta$ and $D=kL\beta$. Using the unique lifts of $P$ in $G^*$ and of $PR/R$ in $L$, denote all three groups by $P$. These lifts exist and are unique since the kernel is central of order prime to $p$. In particular $V$ is now a $kP$-module.

Under~\eqref{eq:matrix} the action of $P$ is diagonal. Both factors have permutation bases for $P$, being summands of conjugation permutation modules. Taking Brauer quotients gives
\begin{equation}\label{eq:matrixlocal}
 k\Cent_G(P)\br_P(a)\ \iso\ S(P)\otimes_k k\Cent_L(P)\varepsilon
\end{equation}
carrying $\br_P(b)$ to $1\otimes\br_P(\beta)$. Thus $S(P)\ne0$ and $P$ is contained in a defect group of $\beta$. Its order is the order of that defect group. Indeed by~\cite[Theorem~6.7.13]{Linck},
\[
 (\dim D)_p=\frac{(\dim kGb)_p}{(\dim S)_p}
           =\frac{|G|_p^2}{|P|\,|R|_p^2}=\frac{|L|_p^2}{|P|}.
\]

A pair $\gamma=(\alpha,\sigma)$ in $\Lambda$ acts on $G^*$ by $(g,s)\mapsto(\alpha(g),\gamma(s))$ using its action on $S$. This preserves the determinant condition since on matrices it is conjugation after applying $\sigma$ to entries. It sends $(r,\tau(r))$ to $(\alpha(r),\tau(\alpha(r)))$. The resulting pair on $L$ preserves $\varepsilon,\beta,P$ and~\eqref{eq:matrix} is equivariant. An inner pair from $H$ acts on $L$ by conjugation by any lift. Hence the image, enlarged by $\mathcal{I}(L,P)$, is admissible. For these actions the Morita bimodule $M=V\otimes_k D$ for $A,D$ is invariant up to isomorphism. Indeed the action on $S$ is implemented by a semilinear bijection on $V$, which is tensored with the corresponding action on $D$.

The module $V$ is endopermutation for $P$ since $\End_k(V)=S$. As $S(P)\ne0$, it has a cap $W$, the unique isomorphism type of indecomposable summand with vertex $P$. Moreover $S(P)$ is a full matrix algebra by Dade theory~\cite[Propositions~7.3.6 and~7.3.7]{Linck}. Thus~\eqref{eq:matrixlocal} pairs the block $e$ with a unique block $\eta$ of $k\Cent_L(P)$ in a maximal $\beta$-Brauer pair, by $e\mapsto1\otimes\eta$. For $\gamma$ fixing $e$ the induced pair fixes $\eta$. The cap is invariant under the action of $\Lambda$ on $P$ and $k$ by the description of the action on $V$.

Take a source idempotent $j$ of $D$ for $(P,\eta)$ and set $i'=\theta^{-1}(1\otimes j)$. For a $kP$-module $U$ let $F(U)=\Ind_{\DD P}^{P\times P}U$. The claim is that for a source idempotent $i$ of $A$ for $(P,e)$,
\begin{equation}\label{eq:zero-source}
              M\ \mid\ Ai\otimes_{kP}F(W)\otimes_{kP}jD ,
\end{equation}
where the bar denotes a direct summand.

First replace $i$ by $i'$. Apply the inverse Morita functor $M\dual\otimes_A-$ to the right side. Since $M\dual i'=V\dual\otimes_k Dj$ with diagonal right $P$-action (the dual space is here a right module), the result is
\[
            Dj\otimes_{kP}F(V\dual\otimes_k W)\otimes_{kP}jD .
\]
Here $V\dual$ inside $F$ is the contragredient left module. The identity follows by moving the dual factor through the balancing relation, or by writing $F(U)=U\otimes kP$ with diagonal left action. Now $W$ is a summand of $V$, and $\dim_k W$ is prime to $p$
by~\cite[Proposition~7.3.10(i)]{Linck}. Thus the trace splits the
scalar inclusion up to a unit, so $k$ is a summand of
$W\dual\otimes W$ and hence of $V\dual\otimes W$. The regular bimodule $D$ is a summand of $Dj\otimes_{kP}jD$ by the source idempotent property in~\cite[proof of Theorem~6.4.7]{Linck}. This proves the assertion for $i'$.

Split $i'$ into primitive idempotents of $A^P$. Those with nonzero Brauer image are source idempotents for $(P,e)$ by~\eqref{eq:matrixlocal}. For any remaining summand $l$, the right side with $l$ in place of $i$ is relatively projective for proper subgroups of $\DD P$. Indeed $l$ is a sum of relative traces from $Q<P$ in $A^P$. Hence right multiplication by $l$ on $A$ as a $(G,P)$-bimodule is a sum of the corresponding traces of endomorphisms for $G\times Q$. Equivalently, on $Al\otimes_{kP}F(W)\otimes_{kP}jD$ the identity factors through the sum of $Al\otimes_{kQ}F(W)\otimes_{kP}jD$ by the relative trace formula. Restricting the left action of $F(W)$ to $Q$ gives induction from $\DD Q$ in $Q\times P$. If one of these terms contained $M$, it would be relatively $Q\times L$-projective for some $Q<P$. Tensoring a splitting of the induction counit over $kL$ with $M\dual$ on the right would make $A=M\otimes_D M\dual$ relatively $Q\times G$-projective, as induction on the first factor commutes with this tensor product. This contradicts the vertex $\DD P$ of $A$. As $M$ is indecomposable, this proves~\eqref{eq:zero-source}.

By~\cite[Theorem~9.11.5]{Linck} the indicated idempotents give the same fusion system. The cap $W$ is stable under $E$ by conjugation by elements of $I$, hence fusion stable since $P$ is abelian. Choose an endosplit permutation resolution $Y$ of $W$, stable under all automorphisms of $P$ preserving the isomorphism class of $W$, by~\cite[Theorem~7.11.9]{Linck}. The proof also requires invariance under the action on the coefficients. To see this, recall how the resolution is constructed. By Dade's classification~\cite[Theorem~7.8.1]{Linck}, $W$ is the cap of a tensor product of inflated syzygies of trivial modules. The exponents in the classification can be chosen constant on orbits of the stabiliser of $W$, using the same representatives for the cyclic quotients. Both this product and the corresponding tensor product of inflated truncated resolutions and their duals are defined over $\FF_p$. The Frobenius automorphism preserves the isomorphism class of
the cap, as also noted in~\cite[Remark~7.8.5]{Linck}. The summand resolving the cap is unique up to homotopy among summands of that tensor complex with the same homology, since taking $P$-fixed points in the split endomorphism complex commutes with taking homology. Hence each pair in $\Lambda$ preserves $Y$ up to homotopy.

Replace $W$ by $Y$ in~\eqref{eq:zero-source}. By~\cite[Proposition~9.11.4 and Theorem~9.11.5]{Linck} the resulting complex has a splendid Rickard summand $T$ with homology $M$ in degree $0$ and with maximal Brauer pair $(\DD P,e\otimes\eta^*)$. The summand is unique up to homotopy inside this complex. In fact, as in~\cite[proof of Proposition~9.11.4]{Linck}, taking homology induces an isomorphism from the endomorphism algebra of the resulting complex in the homotopy category to the bimodule endomorphism algebra of the right hand side of~\eqref{eq:zero-source}. This follows by taking $G$-fixed points on the split complex of right $D$-linear endomorphisms. Idempotents cutting out isomorphic copies of $M$ are conjugate. A pair in $\Lambda$ fixing $e$ carries $i,j$ to conjugates by units in the respective $P$-fixed algebras. These conjugations preserve the two balancing actions. Thus the complex constructed from $Y$ is sent to an isomorphic complex and $T$ to an isomorphic summand in the homotopy category.

Let $T_P$ be the complex between the two normaliser blocks obtained by inducing $eT(\DD P)\eta$ from the stabiliser of $(\DD P,e\otimes\eta^*)$ as in Lemma~\ref{lem:top}. By~\cite[Corollary~8.9]{ar231210258} this is a splendid Rickard complex. Its Brauer construction at this pair is isomorphic to $eT(\DD P)\eta$ with the stabiliser action, and $T_P$ is invariant under the pairs fixing $e$. If~\eqref{eq:strong} holds for $\beta$, one may take the resulting normalised invariant complex $X$ and form
\[
             T\otimes_D X\otimes_{k\Norm_L(P)\br_P(\beta)} T_P\dual .
\]
This complex is splendid. By~\eqref{eq:comp} its Brauer construction at the maximal pair is the regular bimodule with the natural action, since the two outer factors induce mutually inverse equivalences at that pair. Its minimal representative is normalised and invariant under all pairs in $\Lambda$ fixing $e$. Every other pair in $\Lambda$ can be composed with simultaneous conjugation in $H$, which acts trivially on isomorphism classes. This proves the proposition.
\end{proof}

\section{The minimal counterexample}\label{sec:min}

For a subgroup $\Delta$ of an admissible group $\Lambda$ write $\Delta^0$ for the kernel of its action on $k$. Whenever a change of group induces a homomorphism from $\Delta$ to the stabiliser of another block and defect group, take the same power of $\Frob$ in the image. Thus the kernel of the action on $k$ in the image is exactly the image of $\Delta^0$, even if the matrices of the modules lie in a finite subfield. Adjoining all inner automorphisms from the normaliser of the new defect group does not enlarge the image of this kernel in the outer automorphism group. Hence for admissibility it suffices to show that the image of $\Delta\cap\mathcal{I}(G,P)$ in the new outer automorphism group has order prime to $p$. Indeed, the remaining quotient is a quotient of $\Delta^0/(\Delta\cap\mathcal{I}(G,P))$, a subgroup of the image of the kernel of the action of $\Lambda$ on $k$ in $\operatorname{Out}(G)$.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Fix a minimal counterexample $G,b$ with admissible group $\Lambda$ witnessing failure. Write
$\kappa(G)=(|G:\Zent(G)|,|G|)$. Every proper subgroup $L<G$ has smaller $\kappa$ since $\Zent(L)$ contains $L\cap \Zent(G)$. Quotienting by a nontrivial central subgroup also decreases $\kappa$. The proof follows the argument in~\cite[Section~8]{GradedReduction}, with the induced actions at each step.

If $P=1$, then the regular bimodule suffices. Suppose $Z=\Cent_P(E)\ne1$. Restrict to the stabiliser $\Lambda_e$ of $e$. It preserves $Z$, since it normalises $E$ on $P$, and it preserves the subpair at $Z$. It acts on the block of $\Cent_G(Z)/Z$ in Theorem~\ref{th:remove}. The image of $\Lambda_e$, enlarged by conjugations from the new defect group normaliser, is admissible. Indeed, the inner automorphisms in $\Lambda_e$ come from $I=\Norm_G(P,e)\le \Cent_G(Z)$ and therefore induce inner automorphisms of the quotient. The new group has smaller $\kappa$ and defect order $|P/Z|$. Minimality and Theorem~\ref{th:remove} give the required equivalence, a contradiction. Here $\Lambda=\mathcal{I}(G,P)\Lambda_e$, since $H$ is transitive on maximal pairs with subgroup $P$. Consequently
\begin{equation}\label{eq:fixedzero}
                         \Cent_P(E)=1,\qquad P=[P,E].
\end{equation}

For every $\Lambda$-invariant normal subgroup $R$ of $G$, the block $b$ covers just one block $b_R$ of $kR$. Otherwise Proposition~\ref{prop:fong} applies to a proper subgroup with the same defect order. Thus $b_R$ is invariant under $G$ and $\Lambda$, and has defect group $P\cap R$ by~\cite[Theorem~6.8.9]{Linck}. If $b_R$ has defect $0$, then $R\le \Zent(G)$ by Proposition~\ref{prop:zero}, since otherwise the central extension $L$ in that proposition satisfies $|L:\Zent(L)|<|G:\Zent(G)|$.

There is no such proper $R$ of index prime to $p$, by Proposition~\ref{prop:up}. Nor can there be one with $\Cent_G(P)\le R$. In fact $P\le R$ in this case and $(P,e)$ is also a maximal pair for $b_R$, since $\Cent_R(P)=\Cent_G(P)$ and $bb_R=b$. Conjugacy of maximal pairs in $R$ gives $G=RI$. Hence $G/R$ is a quotient of $E$ and has order prime to $p$.

The characteristic subgroup $\Osub_p(G)$ lies in $P$. Its centraliser contains $\Cent_G(P)$, hence is all of $G$. Thus $\Osub_p(G)\le \Cent_P(E)=1$. Applying the conclusion for a covered block of defect $0$ to $\Osub_{p'}(G)$ now gives
\[
                  \mathrm{F}(G)=\Osub_{p'}(G)=\Zent(G),
\]
where $\mathrm{F}(G)$ denotes the Fitting subgroup.

In fact $G$ is perfect. Otherwise $G/[G,G]$ is a nontrivial abelian $p$-group, since the inverse image of its Sylow $p$-subgroup is characteristic of index prime to $p$. For $R=[G,G]$, $G=RP$ by~\cite[Proposition~6.8.11]{Linck} applied to the invariant covered block. But $[P,E]\le R$, contrary to~\eqref{eq:fixedzero}.

Let $S_1,\ldots,S_m$ be the components of $G$. Then
$\mathrm{F}^*(G)=\Zent(G)S_1\cdots S_m$, a central product. Its centre is characteristic and abelian and hence equals $\Zent(G)$. In particular $\Zent(S_i)=S_i\cap \Zent(G)$ has order prime to $p$. Conjugation by $\mathrm{F}^*(G)$ on each $S_i$ is inner. Hence $b_{\mathrm{F}^*(G)}$ covers a unique block $b_i$ of $kS_i$ with defect group $P_i=P\cap S_i$. Also $bb_i=b$. These facts follow by applying the covering theorem first to $\mathrm{F}^*(G)$ and then to $S_i$.

The product $R$ of the components with $P_i=1$ is normal in $G$ and $\Lambda$-invariant by uniqueness of the blocks just obtained. If there is any such component, $kRb_R$ is a quotient of the tensor product of their simple block algebras. Indeed their idempotents are central in $kR$ and $b_Rb_i=b_R$ because $bb_i=b$. Thus $b_R$ has defect $0$ and $R\le \Zent(G)$, impossible for a product containing a component. Consequently every $P_i$ is nontrivial. An element of $\Cent_G(P)$ cannot move $S_i$ to another component, since then their intersection would contain $P_i$ and be central in $S_i$. The characteristic kernel of the permutation action on components therefore contains $\Cent_G(P)$ and equals $G$.

$G=\mathrm{F}^*(G)$. In fact $G/\mathrm{F}^*(G)$ embeds in $\prod_i\operatorname{Out}(S_i/\Zent(S_i))$. An element in the kernel can be multiplied by elements of the components to act trivially on all the simple quotients. It then centralises each $S_i$ since $S_i$ is perfect and the difference from the identity is a homomorphism into its centre. Now $\Cent_G(\mathrm{F}^*(G))\le \mathrm{F}^*(G)$ by~\cite[Theorem~6.5.8]{KS}. The outer automorphism groups are solvable by Schreier's theorem~\cite[Theorem~7.1.1(a)]{GLS98}, whereas $G$ is perfect. This proves the equality, and $m>0$ since $P\ne1$.

Since $G$ is perfect, $G=S_1\cdots S_m$. The multiplication map $U=\prod_i S_i\to G$ has central $p'$-kernel $J$. Consider the effect of this quotient on the equivalence. With $e_J=|J|^{-1}\sum_{x\in J}x$, the quotient map gives $kUe_J\iso kG$. Each $p$-subgroup of $G$ has a unique lift of the same order. Its normaliser is the image of the normaliser of that lift and likewise for centralisers, by uniqueness of lifts of individual $p$-elements. Brauer projection on $kUe_J$ agrees with projection in $kG$, as the centralising condition holds on entire cosets. Thus the isomorphism preserves defect groups and Brauer correspondents. For blocks trivial on $J$ the isomorphism also induces a correspondence between normalised splendid Rickard complexes. For permutation terms use the restriction to Sylow $p$-subgroups, on which the quotient is an isomorphism. Relative projectivity for a lifted diagonal is equivalent to relative projectivity for the corresponding diagonal in the quotient by the trace criterion, since the extra kernel factors have invertible order. The Brauer quotients at the maximal pair are isomorphic with the actions of their stabilisers.

The block in $kUe_J$ corresponding to $b$ is the product of the $b_i$, since it lies under their product, a primitive central idempotent. Its defect group is $\prod_iP_i$, isomorphic to $P$ by conjugacy and the intersection formula for $P_i$. Each pair in $\Lambda$ permutes the components and their blocks, and lifts to $U$ by the associated component isomorphisms.

If $m>1$, then all components are proper. On each orbit choose one component. Its stabiliser restricts to an admissible group on its block. Indeed inner automorphisms of $G$ act by inner automorphisms of the component, and the required inner automorphisms from $\Norm_{S_i}(P_i)$ occur since the other components commute with $S_i$. By minimality there is an invariant normalised complex for this block. Take its twists for the other components of the orbit and form the external tensor product. The resulting isomorphism class is invariant by the tensor symmetry with the cochain signs, and the isomorphism at the maximal pair is the tensor product of the isomorphisms in~\eqref{eq:normal}. The central idempotent $e_J$ acts as the identity on the block of $U$ and is fixed by Brauer projection at $\prod_i P_i$. Thus $J$ acts trivially also on the Brauer correspondent. The resulting complex for $G$ contradicts the choice of $b$. Thus $G$ is quasisimple.

Finally the kernel of the central character of $b$ on $\Zent(G)$ is $\Lambda$-invariant. If it were nontrivial, then the quotient would have smaller $\kappa$ and the induced action, enlarged by inner automorphisms from the normaliser of the image of $P$, would be admissible. Minimality would again give the required complex. Thus the character is faithful and the centre is cyclic. This proves the reduction. For the coefficient assertion use the admissible group generated by $\mathcal{I}(G,P)$ and $\Frob^{[\FF_p[b]:\FF_p]}$, and apply Theorem~\ref{th:criterion} to each block $b$ of $kG$ such that $b\overline{\ob}=b$, where $\ob$ is the given block of $\OO G$.
\end{proof}

\begin{cor}\label{cor:sections}
Let $G$ be a finite group and let $d$ be as in Theorem~\ref{th:main}. Suppose that~\eqref{eq:strong} holds for all blocks satisfying \textup{(i)}--\textup{(iii)} of that theorem with abelian defect groups for which the simple quotient of the quasisimple group is a section of $G$. Then~\eqref{eq:strong} and the Kessar--Linckelmann refinement hold for blocks of $G$ with abelian defect groups of order at most $d$.
\end{cor}
\begin{proof}
Restrict the minimality argument to groups all of whose nonabelian simple sections are sections of $G$. This class is closed under subgroups and quotients, and also under central extensions, since every simple nonabelian image of a subgroup kills the intersection with the central kernel. No step increases the defect order.
\end{proof}

The reduction uses the lexicographic order on the triples
\[
                   (|P|,\ |G:\Zent(G)|,\ |G|).
\]
A least counterexample in this order is minimal for Theorem~\ref{th:main} with $d=|P|$. On all smaller triples one has both~\eqref{eq:strong} and, by Proposition~\ref{prop:graded}, condition~\eqref{eq:brauercompat}. In particular for $1\ne Q\le P$ the block of $\Cent_G(Q)$ at the subpair under $(P,e)$ satisfies both conditions. To see this even when $\Cent_G(Q)=G$, first consider the quotient of $\Cent_G(Q)$ by its entire central $p$-subgroup $\Osub_p(\Zent(\Cent_G(Q)))$. This subgroup contains $Q$ and is contained in the defect group $P$. Since the central subgroup is characteristic, any admissible group of pairs acts on the quotient. This action is admissible after adjoining the conjugations from the normaliser of the defect group. Apply minimality to the smaller defect and then Lemma~\ref{lem:centrallift} to the stabiliser of the chosen maximal pair. The normaliser of the defect group acts transitively on maximal pairs on $P$, and simultaneous inner conjugation preserves the isomorphism class of the lifted complex.

For a block of a quasisimple group, the admissible groups have a direct description. Let $J=\Aut(G)_{b,P}$. Choose a $p'$-subgroup of $J/\operatorname{int}(H)$ and let $J_0$ be its inverse image in $J$. It suffices to check the existence of a common invariant complex for $J_0$ and one further operation
\[
            (\alpha,\Frob^m)\in\mathcal{A}(G,b,P),\qquad
            m>0,\qquad \alpha J_0\alpha^{-1}=J_0.
\]
In fact the coefficient image of an admissible group is cyclic. If this image is nontrivial, lift its positive generator and take $J_0$ to be the kernel. Conversely every indicated choice generates an admissible group. For the trivial coefficient image one may enlarge by a power of $\Frob$ fixing $b$. By Theorem~\ref{th:criterion} it suffices to verify~\eqref{eq:criterion} for the complexes of left modules up to shift.

\clearpage

\part{Graded derived equivalences for the quasisimple groups}

\section{Graded derived equivalences and the Brauer map}\label{sec:introduction}\label{gr:1}

The verification for the simple groups uses both
splendid Rickard complexes and graded derived equivalences.
This section explains the relation between the two conditions.
Sections~\ref{sec:introduction}--\ref{sec:sporadic} use
the notation of~\cite{GradedReduction}. In particular, $D$ denotes a
defect group and $b'$ denotes the Brauer correspondent.
For a left $kGb$-module $M$, its $k$-linear dual is a right
$kGb$-module. Inversion in $G$ instead gives a right module
in the block obtained from $b$ by inversion. On bimodules
use $(g,h)x=gxh^{-1}$ for left and right group actions.

Let $p$ be a prime and let $k$ be an algebraically closed field of
characteristic $p$. Let $G$ be a finite group. For a $p$-subgroup $Q$
of $G$ the \emph{Brauer map} $\Br_Q\colon(kG)^Q\to k\Cent_G(Q)$
sends $\sum_{g\in G}a_g g$ to $\sum_{g\in\Cent_G(Q)}a_g g$.
Regard a block $b$ of $kG$ as a primitive central idempotent.
Let $D$ be a defect group of $b$. By Brauer's first main theorem~\cite[Theorem~6.7.6(i),(ii)]{Linck},
$b'=\Br_D(b)$ is the Brauer correspondent of $b$ in $k\Norm_G(D)$.
Brou\'e's abelian defect group conjecture over $k$~\cite[Conjecture~6.7.10]{Linck} states that if $D$ is abelian, then
\begin{equation}\label{eq:ordinary}
             \Db(kGb)\simeq\Db(k\Norm_G(D)b').
\end{equation}
Write $\Db$ for the bounded derived category of finite-dimensional
right modules and take equivalences in~\eqref{eq:ordinary} to be $k$-linear equivalences of triangulated categories. Let $(D,f)$ be a maximal Brauer pair of $b$. Let $\mathcal{O}$
be a complete discrete valuation ring with residue field $k$ and
sufficiently large fraction field of characteristic $0$. When
$D$ is abelian, Brou\'e~\cite[Conjecture~6.1 and Question~6.2]{Broue} asked
whether the block algebras of $\mathcal{O} G$ and
$\mathcal{O}\Norm_G(D,f)$ corresponding to $b$ and $f$ are
derived equivalent. The distinct $\Norm_G(D)$-conjugates of $f$
are orthogonal blocks of $k\Cent_G(D)$. Since $b'f=f$, their sum
is a nonzero central idempotent of $k\Norm_G(D)$ under $b'$ and
therefore equals $b'$. Thus $f$ is a full idempotent
in $k\Norm_G(D)b'$ and $fk\Norm_G(D)f=k\Norm_G(D,f)f$.
Hence $k\Norm_G(D)b'$ and $k\Norm_G(D,f)f$ are Morita equivalent.

Suppose that $G$ is normal in a finite group $A$, that $p\nmid |A:G|$
and that $A$ stabilises $b$. Write $\Gamma=A/G$. Since all defect
groups of $b$ are $G$-conjugate, the Frattini argument gives
$A=G\Norm_A(D)$. The inclusion of $\Norm_A(D)$ in $A$ induces an
isomorphism $\Norm_A(D)/\Norm_G(D)\simeq\Gamma$. Since $\Br_D$
commutes with conjugation by $\Norm_A(D)$, this group stabilises
$b'$. Grading by the cosets of $G$ and $\Norm_G(D)$ gives
crossed products $U,V$ with identity components $R,S$, respectively.
\[
 U=kAb,\quad V=k\Norm_A(D)b',\qquad R=U_1=kGb,\quad S=V_1=k\Norm_G(D)b'.
\]
Thus each homogeneous component contains a unit. Write
$\mathcal{C}(U)=\Cent_U(U_1)$ and
$\overline{\mathcal{C}}(U)=\mathcal{C}(U)/J_{\mathrm{gr}}(\mathcal{C}(U))$,
where $J_{\mathrm{gr}}$ denotes the graded Jacobson radical. Use the
corresponding notation for $V$. Conjugation by a unit of $U_g$
acts on $\mathcal{C}(U)$ independently of the unit chosen, since
any two such units differ by a unit of $R$. This defines the action
of $\Gamma$ on $\mathcal{C}(U)$.
The definition of a graded derived equivalence is recalled in
Section~\ref{sec:extensions}. By~\cite[Lemma~2.3]{GradedReduction},
a complex $X$ inducing a graded derived
equivalence between $U$ and $V$ determines an isomorphism
$\phi_X\colon\mathcal{C}(U)\to\mathcal{C}(V)$ of graded algebras
commuting with the actions of $\Gamma$.
For homogeneous $u\in\mathcal{C}(U)$ of degree $g$, left multiplication
by $u$ and right multiplication by $\phi_X(u)$ satisfy
\[
             \ell_u=r_{\phi_X(u)}\colon X_1\longrightarrow X_g
\]
in the derived category of $(R,S)$-bimodules. This equality
characterises $\phi_X$. The elements of $\mathcal{C}(U)$ are fixed
by $G$. Their images under $\Br_D$ therefore commute with
$\Norm_G(D)$ and are fixed by multiplication by $b'$, so
they belong to $\mathcal{C}(V)$.
By~\cite[Lemma~2.8]{GradedReduction}, the induced map
$\overline{\Br}_D\colon\overline{\mathcal{C}}(U)\to\overline{\mathcal{C}}(V)$
is a $\Gamma$-equivariant isomorphism of graded algebras.
Consider the following condition of~\cite[(1.1) and Definition~2.7]{GradedReduction}.
\begin{equation}\label{eq:brauercompat}
\parbox{0.86\linewidth}{For every finite group $A$ containing $G$ as a normal subgroup of index prime to $p$ such that $b$ is $A$-invariant, there is an $A/G$-graded derived equivalence between $kAb$ and $k\Norm_A(D)b'$ compatible with the Brauer map.}
\end{equation}
Here the terminology of Marcus and Minu\c{t}\u{a}~\cite[Definition~5.5]{MMW}
is used over $k$ for right modules. A graded derived equivalence is
\emph{compatible with the Brauer map} if $\overline\phi_X=\overline{\Br}_D$.
By~\cite[Lemma~2.8]{GradedReduction}, for a fixed $A$
it suffices to prove $\phi_X(e)=\Br_D(e)$ whenever $G\le H\le A$,
$H/G$ is cyclic and $e$ is a block of $kH$ covering $b$.
For example, if $A=G$, then the two centralisers are the centres
of the block algebras. Each centre is local with residue field $k$.
Both maps on the quotients are the identity on $k$.

For $k=\overline{\mathbb{F}}_p$, Proposition~\ref{prop:graded}
with $T=A$ gives the implication from~\eqref{eq:strong} to
\eqref{eq:brauercompat}. In particular, in an induction on $|D|$
graded derived equivalences compatible with the Brauer map may be used for blocks of smaller defect
for which the induction hypothesis gives~\eqref{eq:strong}.
To apply Theorem~\ref{th:main} it is necessary
to determine the actions of the automorphisms on the splendid
complexes. This includes the case when an automorphism of the coefficient field and a
group automorphism stabilise the block only in combination.

For a finite group $H$ with centre of order
prime to $p$ and a linear character $\lambda\colon\Zent(H)\to k^\times$,
write $e_\lambda$ for the primitive idempotent of $k\Zent(H)$ with
$ze_\lambda=\lambda(z)e_\lambda$ for all $z\in\Zent(H)$.
Consider the blocks in~\cite[Theorem~1.1]{GradedReduction}.
In every
reference to~\eqref{eq:sector} assume that $G$ is quasisimple
with cyclic centre of order prime to $p$ and impose these
conditions on $b,D$ and $\lambda$.
\begin{equation}\label{eq:sector}
 be_\lambda=b,\qquad \ker\lambda=1,\qquad [D,D]=1,\qquad D\not\le\Zent(G).
\end{equation}
The centre of $G$ may be trivial. Let $\Aut(G)_b$ be the stabiliser of
$b$ in $\Aut(G)$ and write $\Out(G)_b=\Aut(G)_b/\Inn(G)$. Since
$\Out(G)_b$ is solvable, it has a Hall $p'$-subgroup $\Omega$.
Say that $A$ induces $\Omega$ if its image in $\Out(G)_b$ under
conjugation is $\Omega$. The following criterion is also useful
for a block of an arbitrary finite group.

\begin{reductiontheorem}[{\cite[Theorem~1.3]{GradedReduction}}]
Let $G$ be a finite group and let $b$ be a block of $kG$ with abelian defect group $D$ and Brauer correspondent $b'$. Then condition~\eqref{eq:brauercompat} holds for $b$ if and only if, for one representative $P$ of each conjugacy class of maximal $p'$-subgroups of $\Aut(G)_b$, there is a $P$-graded derived equivalence between $k(G\rtimes P)b$ and $k\Norm_{G\rtimes P}(D)b'$ compatible with the Brauer map.
\end{reductiontheorem}
For the groups in~\eqref{eq:sector} one extension suffices. Its
quotient by $G$ need not act faithfully by outer automorphisms.

\begin{theorem}\label{thm:one}
Let $G$ and $b$ be as in~\eqref{eq:sector} and let $\Omega$
be a Hall $p'$-subgroup of $\Out(G)_b$.
Then the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The block satisfies~\eqref{eq:brauercompat}.
\item There is a finite group $A$ containing $G$ as a normal subgroup
of index prime to $p$ such that $A$ stabilises $b$ and induces
$\Omega$. For this group there is an $A/G$-graded derived equivalence
between $kAb$ and $k\Norm_A(D)b'$ compatible with the Brauer map.
\end{enumerate}
Moreover, if $\Omega$ is cyclic and $\alpha\in\Aut(G)_b$ stabilises
$D$ and represents a generator of $\Omega$, then these conditions
are equivalent to the existence of a two-sided tilting complex for
$R$ and $S$ whose isomorphism class in the derived category of
bimodules is invariant under the action of $\alpha$ on both $R$ and $S$.
\end{theorem}

For the proof of Theorem~\ref{thm:one}, extensions inducing the
same group of outer automorphisms are compared in Section~\ref{sec:extensions}.
When $A/G$ is cyclic, invariance gives an isomorphism for a generator.
This isomorphism must be chosen so that its iterates satisfy the group law, and the induced map on the
centralisers must agree with the Brauer map modulo the graded radicals.
Section~\ref{sec:gradedcyclic} shows how to meet both requirements.

\section{Change of extension}\label{sec:extensions}\label{gr:2}
Let $b$ be a block of $kG$ with abelian defect group $D$. Throughout this section $A$ is a finite group containing $G$ as a normal subgroup of index prime to $p$, and $b$ is $A$-invariant. Use the notation $\Gamma,U,V,R,S$ of Section~\ref{sec:introduction}. The complexes of graded bimodules are bounded and finite-dimensional, and their differentials preserve the grading. A bounded complex $X$ of graded $(U,V)$-bimodules induces a graded derived equivalence if there is a bounded complex $Y$ of graded $(V,U)$-bimodules such that the isomorphisms
\[
 X\Ltensor_V Y\cong U,\qquad Y\Ltensor_U X\cong V
\]
hold in the derived categories of graded bimodules, with degrees multiplied in the indicated order. By~\cite[Lemma~2.1]{GradedReduction} the given objects admit bounded representatives whose terms are projective on each side.

\begin{lemma}\label{lem:change}
Let $A_0$ be a finite group containing $G$ as a normal subgroup of index prime to $p$ and stabilising $b$. Suppose that there is a graded derived equivalence compatible with the Brauer map for $A_0$ and that the image of $A$ in $\Out(G)_b$ is conjugate in $\Out(G)_b$ to a subgroup of the image of $A_0$. Then there is such an equivalence for $A$.
\end{lemma}
\begin{proof}
The argument adapts the proof of~\cite[Theorem~1.3]{GradedReduction} to two extensions
which need not split. Choose $\sigma\in\Aut(G)_b$ conjugating the image of $A$ into
that of $A_0$. Composing with a suitable inner automorphism ensures that
$\sigma(D)=D$. Embed $G$ in $A_0$ by $x\mapsto\sigma(x)$.
This change preserves $b,b'$ and commutes with the Brauer map.
In the new embedding the image of $A_0$ contains the image $L$
of $A$. Replace $A_0$ by the inverse image of $L$. By~\cite[Lemmas~2.2, 2.3 and 2.8]{GradedReduction}
restriction to the corresponding subgroup of the grading group
preserves the equivalence and its compatibility with the Brauer
map. Write $\Gamma_0=A_0/G$ and set
\[
 T=\Gamma\times_L\Gamma_0,\qquad
 B=A\times_\Gamma T,\qquad B_0=A_0\times_{\Gamma_0}T.
\]
Both $B$ and $B_0$ contain $G$ as a normal subgroup with quotient $T$. The normalisers of $D$ are the inverse images of $\Norm_A(D)$ and $\Norm_{A_0}(D)$, respectively.

Let $\pi\colon T\to\Gamma_0$ be the projection. Replace each
graded algebra or complex $M$ for $A_0$ by the direct sum with
component $M_{\pi(t)}$ at $t$. Use the given products on the copies.
For the group algebras this sends the copy of $ab$ at $t$ to
$(a,t)b$ whenever $aG=\pi(t)$, and similarly for the normaliser.

For graded right and left modules $M,N$ over a crossed product $C$,
the inclusions of the homogeneous components induce an isomorphism
\[
 M_1\otimes_{C_1}N_t\longrightarrow (M\otimes_C N)_t.
\]
For $m\in M_s$ and a unit $v\in C_s$ the inverse takes
$m\otimes n$ to $mv^{-1}\otimes vn$. Replacing $v$ by $av$ for
$a\in C_1^\times$ leaves this tensor unchanged by balancing over
$C_1$. For $c\in C_h$ choose a unit
$w\in C_{sh}$. Since $vcw^{-1}\in C_1$, the formula gives the same
tensor for $mc\otimes n$ and $m\otimes cn$. Thus the map
from the tensor product of the copies to the copies of the tensor
product is an isomorphism of graded vector spaces. For bimodules it also commutes with both outer actions.

This functor is exact degree by degree, so preserves
quasi-isomorphisms. It also preserves projectivity
on each side. Indeed, the component of degree $1$ in each term of the original complex is projective by
restriction and passage to a summand, and multiplication induces
the new module from this component. The tensor identities therefore
hold for the new complexes. The equation defining $\phi_X$ on the
identity component and the projection defining $\Br_D$ are unchanged
in each copy. Homogeneous units correspond, since the inverse of
a unit of degree $g$ has degree $g^{-1}$. As $\Zent(R)$ and $\Zent(S)$ are local, by~\cite[Lemma~2.5]{GradedReduction} this also
gives the same components of the graded radicals of the centralisers.
Thus the equivalence for $B_0$ is compatible with the Brauer map.

Choose $x_t\in\Norm_B(D)$ and $y_t\in\Norm_{B_0}(D)$ above
$t\in T$, with $x_1=y_1=1$. By the definition of $T$ their
images in $\Out(G)_b$ coincide. Thus for each $t$ multiply
$y_t$ on the left by an element of $G$ to make the actions on $G$
agree. This element belongs to $\Norm_G(D)$ since both actions
preserve $D$. Write
\[
 c(s,t)=(x_sx_tx_{st}^{-1})(y_sy_ty_{st}^{-1})^{-1}\in\Zent(G).
\]
The factors $x_sx_tx_{st}^{-1}$ and $y_sy_ty_{st}^{-1}$ induce the same automorphism of $G$. Their quotient therefore lies in $Z=\Zent(G)$. Write $Z=Z_p\times Z_{p'}$ for the product of the Sylow $p$-subgroup and its complement. The action on $Z$ factors through $T$. Comparing the two associative products of three representatives in $B$ and in $B_0$ gives
\[
 c(s,t)c(st,h)={}^s c(t,h)c(s,th).
\]
The projection $c_p$ to $Z_p$ is a coboundary, since $|T|$ is
invertible on $Z_p$ and hence $\mathrm{H}^2(T,Z_p)=0$. Write
$c_p(s,t)=z_s\,{}^s z_t\,z_{st}^{-1}$ and replace $y_t$ by
$z_ty_t$. The new representatives still normalise $D$ and induce the
same actions on $G$. The ratio of the new factor sets now takes values in $Z_{p'}$. Denote it again by $c$.
For a linear character $\lambda$ of $Z_{p'}$ let $e_\lambda$ be its
primitive idempotent in $kZ_{p'}$. There is a unique such $\lambda$ with
$be_\lambda=b$. It is $T$-invariant, and applying $\Br_D$ gives
$b'e_\lambda=b'$.
Thus $\alpha(s,t)=\lambda(c(s,t))$ is a normalised
$2$-cocycle with values in $k^\times$. Let $\ell\colon kB_0\to kB$ be the linear bijection
$hy_t\mapsto hx_t$ for $h\in G$. It preserves both actions of $kG$.
If $u,v\in kB_0b$ have degrees $s,t$, then
\[
 \ell(u)\ell(v)=c(s,t)\ell(uv)=\alpha(s,t)\ell(uv).
\]
The same formula holds with $b'$ on the normaliser. Since $hy_t$
and $hx_t$ induce the same automorphism of $G$, one centralises $D$ if and only if the
other does. Thus $\ell$ commutes with $\Br_D$ on the fixed subalgebras.

Multiply each bimodule action on homogeneous elements of degrees
$s,t$, in that order, by $\alpha(s,t)$ and use $\ell$
for the isomorphisms from the resulting algebras to those for $B$. The cocycle identity gives
associativity and commutation of the two actions. The isomorphism
from the tensor product of the twisted complexes to the twist of the
tensor product sends $m_s\otimes n_t$ to
$\alpha(s,t)m_s\otimes n_t$. For a middle factor of degree $h$ the
two ways of forming the product have coefficients
\[
 \alpha(s,h)\alpha(sh,t)=\alpha(h,t)\alpha(s,ht).
\]
This proves balancing, and the same identity at the two ends gives
bilinearity. Using $\alpha^{-1}$ gives the inverse. The terms remain
projective on each side by induction from degree $1$ as at the start of this proof.
Hence the complexes remain inverse. The actions involving degree
$1$ are unchanged. So is the equation defining $\phi_X$ on $X_1$.
Twisting multiplies the inverse of a homogeneous unit by a scalar, so the
compatibility persists modulo the graded radicals.

Finally let $K=\ker(B\to A)$. This is a normal $p'$-subgroup of
$B$ centralising $G$, and $GK=G\times K$. Write
$e_K=|K|^{-1}\sum_{x\in K}x$. Since $kK e_K=k e_K$, the
algebra $k(GK)b e_K$ is isomorphic to $kGb$. Thus $b e_K$ is
a $B$-invariant block of $k(GK)$ covering $b$. By~\cite[Lemma~2.9]{GradedReduction}
applied to $G\le GK\le B$, the equivalence just constructed gives
a graded derived equivalence compatible with the Brauer map for
$b e_K$ with grading group $B/GK$.
The defect group is $D$, and the correspondent is $b'e_K$ since
$\Br_D(e_K)=e_K$. The inverse image of $DK/K$ in $B$ is $D\times K$.
It has $D$ as its unique Sylow $p$-subgroup. Hence
\[
 \Norm_{B/K}(DK/K)=\Norm_B(D)/K.
\]
Moreover, if $uK$ centralises $DK/K$, then $[u,D]\le G\cap K=1$.
Thus the quotient isomorphisms $kB e_K\to k(B/K)$ and
$k\Norm_B(D)e_K\to k(\Norm_B(D)/K)$ commute with the Brauer
projections. They give isomorphisms of graded algebras from $kBbe_K$ and $k\Norm_B(D)b'e_K$
to $kAb$ and $k\Norm_A(D)b'$, respectively, as required.
\end{proof}

\begin{corollary}\label{cor:hall}
Let $G$ and $b$ be as in~\eqref{eq:sector} and let $\Omega$ be a
Hall $p'$-subgroup of $\Out(G)_b$. Then there exists a finite
group $A$ containing $G$ as a normal subgroup of index prime to
$p$, stabilising $b$ and inducing $\Omega$. Moreover,
$b$ satisfies~\eqref{eq:brauercompat} if and only if there is
a graded derived equivalence compatible with the Brauer map for
one such extension.
\end{corollary}
\begin{proof}
The map $\Out(G)\to\Out(G/\Zent(G))$ is injective. In fact, each element of its kernel has a representative $\sigma$ such that $x^{-1}\sigma(x)\in\Zent(G)$ for all $x\in G$. The homomorphism $x\mapsto x^{-1}\sigma(x)$ is trivial since $G$ is perfect. Thus $\Out(G)_b$ is solvable by Schreier's theorem~\cite[Theorem~7.1.1(a)]{GLS98}. By Hall's theorem every $p'$-subgroup of $\Out(G)_b$ is conjugate to a subgroup of $\Omega$. Hence sufficiency follows from Lemma~\ref{lem:change}.

Let $J$ be the inverse image of $\Omega$ in $\Aut(G)_b$ and $P$ a Sylow $p$-subgroup of $\Inn(G)$. By the Frattini argument $J=\Inn(G)\Norm_J(P)$. As $|J:\Inn(G)|$ is prime to $p$, the group $P$ is Sylow in $J$ and hence a normal Sylow subgroup of $\Norm_J(P)$. It has a complement $T$ there by the Schur--Zassenhaus theorem. The group $T$ has order prime to $p$ and maps onto $\Omega$, so it suffices to take $G\rtimes T$. Necessity follows from~\eqref{eq:brauercompat}.
\end{proof}

\section{Lifting a two-sided tilting complex to a graded derived equivalence}\label{sec:gradedcyclic}\label{gr:3}
Let $A,G,b,D$ be as in Section~\ref{sec:introduction}, with $p\nmid |A:G|$ and
$A/G=\Gamma$. The group $\Gamma$ need not be cyclic.
Write $F=R\otimes S^{\mathrm{op}}$ and
\[
 \Delta_g=U_g\otimes V_{g^{-1}}^{\mathrm{op}},\qquad
 \Delta=\bigoplus_{g\in\Gamma} \Delta_g\subseteq U\otimes V^{\mathrm{op}} .
\]
Multiplication induces an isomorphism $\Delta_g\otimes_F\Delta_h\to\Delta_{gh}$. Regard $(R,S)$-bimodules as left $F$-modules. For a complex $T$ of such bimodules write $ {}^gT=\Delta_g\otimes_F T$. If $a\in\Norm_A(D)$ represents $g$, then $ab\otimes(a^{-1}b')^{\mathrm{op}}$ is a unit in $\Delta_g$. Thus $ {}^gT$ is obtained by conjugating the two actions simultaneously.
Since $R$ is a block algebra, $\Zent(R)$ is local with residue field $k$.

Recall a property of crossed products used here and below.
Let $C$ be a finite-dimensional crossed product over $k$ of a
$p'$-group $\Gamma$ with identity component $C_1$. Then
\begin{equation}\label{eq:crossedrad}
        J(C)=C J(C_1)=J(C_1)C .
\end{equation}
Indeed, homogeneous units normalise $J(C_1)$, so the ideal it
generates is nilpotent. In the quotient, every submodule has a
projection onto it over the semisimple identity component.
Conjugation by homogeneous units defines an action of $\Gamma$
on the space of linear maps over this component, since its units
act trivially there. Averaging the projection gives a splitting
over the quotient. This proves~\eqref{eq:crossedrad}.
Thus restriction preserves heads and socles. Since $C$ is free
on either side over $C_1$, restriction preserves projectives
and injectives, hence also projective covers and injective
envelopes. This applies in particular to restriction to a
normal subgroup of index prime to $p$.

\begin{lemma}\label{lem:coherence}
Let $T$ be a two-sided tilting complex for $R$ and $S$. Then there is a graded derived equivalence between $U$ and $V$ whose identity component is isomorphic to $T$ if and only if there are isomorphisms
\[
      q_g\colon {}^gT\longrightarrow T\quad\text{in }\Db(F\text{-}\mathrm{mod})
\]
such that $q_1=1$ and $q_g\,{}^gq_h=q_{gh}$ under multiplication. Moreover, if $ {}^gT\cong T$ for all $g\in\Gamma$, then the obstruction to choosing the $q_g$ with these properties lies in $\mathrm{H}^2(\Gamma,k^\times)$, with trivial action on $k^\times$.
\end{lemma}
\begin{proof}
The actions on the identity component of a graded bimodule give the isomorphisms in the statement. Conversely, let $I=\Delta\otimes_F T$. Its restriction is $\bigoplus_g{}^gT$. In the derived category of $F$ define $r\colon I\to T$ by the $q_g$ and $i\colon T\to I$ by $|\Gamma|^{-1}q_g^{-1}$ in component $g$. Then $ri=1$.

Let $M,N$ be bounded complexes of $\Delta$-modules. A homogeneous
unit $u_g$ of $\Delta_g$ acts on each $F$-linear map $f$ by
$f\mapsto u_g f u_g^{-1}$. The action does not depend on
the choice of $u_g$, since $F$-linear maps commute with the
action of $F^\times$. The fixed subcomplex of the Hom complex
consists of the $\Delta$-linear maps. A projective resolution
of $M$ over $\Delta$, bounded above, remains projective over
$F$. Since taking invariants is exact by averaging, restriction
therefore induces an isomorphism
\[
 \Hom_{\Db(\Delta\text{-}\mathrm{mod})}(M,N)
 \ \simeq\
 \Hom_{\Db(F\text{-}\mathrm{mod})}(M,N)^\Gamma .
\]
For $M=N=I$, the component of $ir$ from $ {}^hT$ to $ {}^lT$ is
$|\Gamma|^{-1}q_l^{-1}q_h$. The relation on the $q_g$ gives
$ {}^g(q_l^{-1}q_h)=q_{gl}^{-1}q_{gh}$ under multiplication.
Thus $ir$ is invariant and lifts to an idempotent. Idempotents
split in the bounded derived category of finite-dimensional
$\Delta$-modules. On restriction the image $T_0$ of this
idempotent is isomorphic to $T$ via $r$, and the map induced
by $\Delta_g$ is $q_g$ since $q_g\,{}^gq_h=q_{gh}$.

Take a resolution of $T_0$ by finitely generated projective $\Delta$-modules, bounded above. Its restriction to either $R$ or $S$ is homotopy equivalent to a bounded complex of projectives, since $T$ is perfect on either side. In sufficiently negative degree the cokernel of the incoming differential is therefore projective on both sides. Truncate at that cokernel. Induce the resulting bounded complex to $U\otimes V^{\mathrm{op}}$, grading the summand from $U_g\otimes V_h^{\mathrm{op}}$ by $gh$. Here $U\otimes V^{\mathrm{op}}$ is free on the right over $\Delta$,
with one basis element $u_g\otimes (b')^{\mathrm{op}}$ for each
$g\in\Gamma$, where $u_g\in U_g$ denotes a homogeneous unit.
Indeed the degree $gh$ is unchanged by right multiplication by $\Delta_t$,
which replaces $(g,h)$ by $(gt,t^{-1}h)$. For each fixed product $l$,
left multiplication by $u_l\otimes (b')^{\mathrm{op}}$ maps
$\Delta$ bijectively onto the sum of the components with $gh=l$.
Denote the induced
complex by $X$. Its identity component is the truncated resolution. Multiplication gives
\[
             U_g\otimes_R X_1\cong X_g\cong X_1\otimes_S V_g .
\]
In particular $X$ is termwise projective on both sides. Use the left $U$-dual $Y=\Hom_U^\bullet(X,U)$, with a map of degree $h$ sending $X_g$ to $U_{gh}$. Such a map is determined by its values on $X_1$. Hence $Y_1$ is the left $R$-dual of $X_1$. The algebra $U$ is symmetric, since it is a direct summand
of the group algebra $kA$. Thus the terms of $Y$ are isomorphic
as left $V$-modules to the $k$-duals of the terms of $X$ in
opposite degrees. They are projective over $V$ since $V$ too is
symmetric. They are projective as right $U$-modules by duality.
To specify signs, choose a dual basis $x_{ij},f_{ij}$ for each left $R$-module $X_1^i$.
Thus $x=\sum_j f_{ij}(x)x_{ij}$ for $x\in X_1^i$. Extend the dual basis to $X^i$ by induction.
Then $x_{ij}$ and $f_{ij}$ have group degree $1$ and cohomological degrees $i$
and $-i$, respectively. With $d_Yf=(-1)^{|f|+1}f d_X$ the maps
of evaluation and co-evaluation are
\[
  x\otimes f\longmapsto(-1)^{|x||f|}f(x),\qquad
  v\longmapsto\sum_{i,j}(-1)^i f_{ij}\otimes x_{ij}v.
\]
They preserve group degrees. Indeed if $x$ and $f$ have group
degrees $g$ and $h$, then $f(x)$ has degree $gh$. The formula for $x$ in terms
of the dual basis gives the balancing and bimodule identities.
The differential terms in co-evaluation cancel in consecutive
degrees, and the signs cancel in the two triangle identities.

By the calculation in the proof of Lemma~\ref{lem:change}, a homogeneous unit may be moved between the two factors of the tensor product so that the first factor has degree $1$. Thus the components of degree $1$ of the maps
\[
              X\otimes_V Y\longrightarrow U,\qquad
              V\longrightarrow Y\otimes_U X
\]
are the counit and unit of the adjunction for $T$. They are isomorphisms in the derived category. Multiplication by homogeneous units gives the same conclusion in each degree.

Finally, tensoring with an inverse of $T$ gives $\End_{\Db(F\text{-}\mathrm{mod})}(T)\cong\Zent(R)$. Suppose that $ {}^gT\cong T$ for every $g$. For arbitrary isomorphisms $q_g$ with $q_1=1$, the products $q_g\,{}^gq_h\,q_{gh}^{-1}$ form a $2$-cocycle with values in $\Zent(R)^\times$, where $g$ acts by $a\mapsto q_g\,{}^ga\,q_g^{-1}$. This is an action since $\Zent(R)$ is commutative,
and the action fixes scalars since the functors are $k$-linear. Changing the $q_g$ multiplies this cocycle by a coboundary. The filtration of $1+J(\Zent(R))$ by powers of the radical has additive quotients whose positive cohomology vanishes by averaging. Hence reduction to $k^\times$ induces an isomorphism on second cohomology.
\end{proof}

\begin{lemma}\label{lem:character}
Let $X$ induce a graded derived equivalence between $U$ and $V$, and let $K$ be the support of $\overline{\mathcal{C}}(U)$. Then there is a $\Gamma$-invariant linear character $\chi$ of $K$ such that $\overline\phi_X=\chi(g)\overline{\Br}_D$ in degree $g$ for every $g\in K$. Moreover, if $\chi$ extends to $\Gamma$, then one can change the actions on $X$ so that the equivalence is compatible with the Brauer map and the identity component remains unchanged.
\end{lemma}
\begin{proof}
By~\cite[Lemmas~2.5, 2.6 and 2.8]{GradedReduction}, $K$ consists of the degrees $g$ for which $\mathcal{C}(U)_g$ contains a unit. For such a unit $u$, $\mathcal{C}(U)_g=\Zent(R)u$, and its image spans $\overline{\mathcal{C}}(U)_g$. Hence the two graded isomorphisms differ in degree $g$ by a scalar $\chi(g)$. Multiplicativity gives $\chi(gh)=\chi(g)\chi(h)$, and equivariance of both maps by~\cite[Lemmas~2.3 and 2.8]{GradedReduction} implies that $\chi$ is invariant under conjugation by $\Gamma$. If $\widetilde\chi$ extends $\chi$, let $X'$ have the same right action as $X$ and let $u\in U_g$ act on $X'$ by $x\mapsto\widetilde\chi(g)^{-1}ux$. This change is induced by a graded algebra automorphism of $U$. The equality defining $\phi_{X'}$ gives $\overline\phi_{X'}=\overline{\Br}_D$.
\end{proof}

\begin{corollary}\label{cor:cyclic}
Let $G$ and $b$ satisfy~\eqref{eq:sector} as in Corollary~\ref{cor:hall}, and suppose that the Hall $p'$-subgroup $\Omega$ of $\Out(G)_b$ is cyclic. Then~\eqref{eq:brauercompat} holds if and only if some two-sided tilting complex for $R$ and $S$ is invariant up to isomorphism in the derived category under simultaneous conjugation by an automorphism stabilising $b$ and $D$ and inducing a generator of $\Omega$, as in Theorem~\ref{thm:one}.
\end{corollary}
\begin{proof}
Let $\alpha\in\Aut(G)_b$ stabilise $D$ and represent a generator
of $\Omega$. Let $x$ be the $p'$-part of $\alpha$. It stabilises
$D$ and has the same image as $\alpha$ in $\Out(G)_b$ since
$\Omega$ has order prime to $p$. Thus $\alpha x^{-1}$ is conjugation
by an element of $\Norm_G(D)$. Simultaneous conjugation by that
element is naturally isomorphic to the identity on bimodules.
Hence invariance under $\alpha$ is equivalent to invariance under $x$.
Set $A=G\rtimes\langle x\rangle$. The grading group $A/G$ is cyclic
and may have larger order than $\Omega$.
Write $\Gamma=\langle g\rangle$ of order $n$. Suppose that $L$ is
an invariant two-sided tilting complex. Choose an isomorphism
$q\colon{}^gL\to L$. The composite of the $n$ maps
$ {}^{g^i}q$ applied in the order $i=n-1,\ldots,0$, using $ {}^{g^n}L=L$ via multiplication,
is a unit $c$ of $\Zent(R)$, fixed under $a\mapsto q\,{}^ga\,q^{-1}$ by
associativity. It has a fixed $n$-th root. Indeed take any
$n$-th root of its scalar part. On $1+J(\Zent(R))$ the $n$-th
power is bijective since this abelian group has bounded
$p$-power exponent. Multiplying $q$ by the inverse of the root
gives isomorphisms satisfying the equations in Lemma~\ref{lem:coherence}. This gives a graded derived equivalence induced by a complex $X$.

Equality with the Brauer map on a homogeneous unit can be arranged even before reduction. Write the support of
$\overline{\mathcal{C}}(U)$ as $\langle g^d\rangle$ with $d\mid n$,
and take $w\in\mathcal{C}(U)_{g^d}$ with $w^{n/d}=b$ by
\cite[Lemma~2.6(ii)]{GradedReduction}. The ratio
$\phi_X(w)\Br_D(w)^{-1}$ belongs to $\Zent(S)^\times$ and
commutes with both factors. Its order divides $n/d$. Since $1+J(\Zent(S))$ has bounded $p$-power exponent, the ratio is a scalar $\rho$. Choose
$\zeta^d=\rho^{-1}$ in $k^\times$. Then $\zeta^n=1$. Multiplying
the left action in degree $g^i$ by $\zeta^i$ as in
Lemma~\ref{lem:character} makes the two maps agree on $w$ and
its powers. Their images span the nonzero homogeneous components after reduction. Hence the equivalence is compatible with the Brauer map. Apply
Corollary~\ref{cor:hall}.

Conversely, restriction of the complex inducing the graded derived equivalence for $A$ to degree $1$ gives a two-sided tilting complex. The action of $\Delta_g$ gives the required invariance by Lemma~\ref{lem:coherence}. This proves the corollary and Theorem~\ref{thm:one}.
\end{proof}

\begin{remark}
If $\Omega=1$, take $\alpha=1$ in Corollary~\ref{cor:cyclic}.
A derived equivalence between $R$ and $S$ then suffices, since it implies the existence of a two-sided tilting complex by~\cite[Corollary~8.3]{Rick89} and~\cite[Theorem~3.3 and Corollary~3.5]{Rick91}.

Consider two examples for general algebras over $k$ of characteristic
$3$. First, the bijection on Brauer characters induced by an invertible bimodule can be equivariant even when the bimodule is not invariant. Let $R=S=kC_3=k[t]/(t^3)$, where $1+t$
generates $C_3$. Inversion induces $\alpha(t)=-t+t^2$. Twist the
right action on the regular bimodule by the automorphism
$\sigma(t)=t+t^2$. The resulting invertible bimodule fixes the
unique simple module up to isomorphism. Simultaneous conjugation
replaces $\sigma$ by $\alpha\sigma\alpha^{-1}$. These automorphisms
are distinct since $\alpha\sigma(t)=-t+2t^2$ and
$\sigma\alpha(t)=-t$. An isomorphism of the bimodules would be
multiplication by a unit and would force the automorphisms to
coincide since $R$ is commutative.

Next let $\Gamma=C_2\times C_2$, $V=k\Gamma$ and let $U$ have
basis $u_{ij}$ for $(i,j)\in\Gamma$, with multiplication
\[
 u_{ij}u_{rs}=(-1)^{jr}u_{i+r,j+s}.
\]
Bilinearity of the exponent gives associativity. For $R=S=k$
the complex $T=k$ in degree $0$ is isomorphic to each $ {}^gT$.
The equations in Lemma~\ref{lem:coherence} would give
an action of $\Delta$ on $k$. But the units corresponding to
$(1,0)$ and $(0,1)$ anticommute in $\Delta$, which is impossible
on a one-dimensional space.
\end{remark}

\section{Dade's fusion splitting theorem for abelian groups}\label{sec:fixedunits}\label{gr:4}
For abelian $D$, the proof of~\cite[Proposition~7.1]{GradedReduction} uses the following case of Dade's fusion splitting theorem~\cite[Theorem~7.9.1]{Linck}. The argument below specifies the values of the homomorphism on the centraliser when a normal subgroup has a block of defect $0$. For a finite $p$-group $P$ and a left $kP$-module $M$ write
\[
 M(P)=M^P\bigg/\sum_{Q<P}\operatorname{Tr}_Q^P(M^Q),
 \qquad \operatorname{Tr}_Q^P(m)=\sum_{xQ\in P/Q}xm,
\]
for its Brauer quotient. When $P$ acts by automorphisms on a $k$-algebra $S$, the quotient map $\Br_P^S\colon S^P\to S(P)$ is an algebra homomorphism.

\begin{lemma}\label{lem:fixedunits}
Let $L$ be a nonzero finite-dimensional $k$-vector space, let $P$ be a finite abelian $p$-subgroup of $\mathrm{GL}_k(L)$ and set $S=\End_k(L)$. Suppose that $S$ is a permutation $kP$-module under conjugation and $S(P)\ne0$. Then there is a group homomorphism
\[
 f\colon \Norm_{S^\times}(P)\longrightarrow S(P)^\times
 \quad\text{such that}\quad f(s)=\Br_P^S(s)\quad(s\in (S^P)^\times).
\]
\end{lemma}
\begin{proof}
If $P=1$, then the identity suffices. Suppose that $P\ne1$. Let $N=\Norm_{S^\times}(P)$ and let $E$ be its image in $\Aut(P)$. By~\cite[Proposition~7.3.7(iii)]{Linck}, $L$ has an indecomposable direct summand with vertex $P$. Thus $L$ is a capped endopermutation module. Each $s\in N$ gives an isomorphism between $L$ and the module obtained by twisting the action by the image of $s$ in $E$. Hence the class of $L$ in the Dade group of $P$ is fixed by $E$. By Dade's classification in the abelian case~\cite[Theorem~12.5]{Dade78}, in the notation of~\cite[Theorem~4.6 and Remark~9.8]{Bouc}, this class has coordinates indexed by the proper subgroups $Q$ of $P$. For $Q<P$ the corresponding element is the class of the inflation $I_Q$ of the augmentation ideal of $k[P/Q]$. The coordinate is integral for $P/Q$ noncyclic, taken modulo $2$ for $P/Q$ cyclic of order at least $3$, and $0$ otherwise. Use representatives $0,1$ for the coordinates modulo $2$. The resulting integers $n_Q$ are constant on $E$-orbits.

For each $Q<P$ take $|n_Q|$ copies of $I_Q$ if $n_Q\ge0$ and of its dual if $n_Q<0$. Let $L_0$ be the tensor product of all these modules. For $x\in E$, the bijection $P/Q\to P/x(Q)$ given by $yQ\mapsto x(y)x(Q)$ induces an isomorphism of augmentation ideals. On the duals take the transpose of its inverse. Use these maps on corresponding copies and permute the factors accordingly. This gives an action of $P\rtimes E$ on $L_0$. In fact $\End_k(L_0)(P)=k$. Over $P/Q$ the augmentation ideal is a syzygy of the trivial module, so its endomorphism module is the direct sum of the trivial module and a free module. To see this, tensor the augmentation sequence with $I_Q^\vee$ and compare the resulting surjection onto $I_Q^\vee$ with the one in the dual augmentation sequence. Both sources are free over $k[P/Q]$, and the latter kernel is $k$. Schanuel's lemma and Krull--Schmidt give the assertion. After inflation for $Q<P$ only the trivial summand has nonzero Brauer quotient at $P$. The same holds for duals and tensor products, by taking products of permutation bases. For the empty product take $L_0=k$.

Since $L$ and $L_0$ represent the same element of the Dade group, $L\oplus L_0$ is an endopermutation module. Let
\[
 T=\End_k(L\oplus L_0)(P)
\]
and write $e,e_0$ for the images of the projections onto $L$ and $L_0$, respectively. Taking the Brauer quotient of each corner gives $eTe=S(P)\ne0$
and $e_0Te_0=\End_k(L_0)(P)=k$.
Hence~\cite[Proposition~7.3.7(iii)]{Linck} applies to $L\oplus L_0$. By Higman's criterion the projection onto any indecomposable summand with vertex properly contained in $P$ vanishes in the Brauer quotient. The other summands are isomorphic to a single indecomposable module $J$ with vertex $P$, the cap of both $L$ and $L_0$. If $J$ has multiplicities $m,n$ in $L,L_0$, respectively, then $T\cong\mathrm{Mat}_{m+n}(\End_k(J)(P))$ by taking the quotient entry by entry. Since $e_0Te_0=k$, $n=1$ and $\End_k(J)(P)=k$. Thus $T$ is a full matrix algebra. Since $eTe=S(P)$, left multiplication induces an isomorphism
\[
                 eTe\xrightarrow{\ \sim\ }\End_k(eTe_0).
\]
For $s\in N$, let $s$ act on $L$ and its image in $E$ act on $L_0$. Conjugation normalises the diagonal action of $P$ and therefore induces an action on $T$ fixing $e$ and $e_0$. The resulting representation on $eTe_0$ defines $f$ via this isomorphism. If $s$ centralises $P$, then it acts trivially on $L_0$. Its action on $eTe_0$ is therefore left multiplication by $\Br_P^S(s)$.
\end{proof}

For the application to~\cite[Proposition~7.1]{GradedReduction} with abelian $D$, let $R$ be the normal subgroup and $a$ the invariant block of defect $0$ of $kR$ covered by $b$. Write $S=kRa\iso\End_k(L)$. In the central extension used in that proof, $D^*$ is the unique Sylow $p$-subgroup over $D$, and $\rho$ is the representation on $L$ inducing the given action on $S$. Set $P=\rho(D^*)$. The kernel of the action of $D$ on $S$ is the kernel of $D\simeq D^*\to P$, since a scalar of $p$-power order in $k^\times$ is trivial. Relative traces from subgroups not containing the kernel vanish, since each coset of the product of the subgroup with the kernel contributes a multiple of $p$ copies of the same vector. For subgroups containing the kernel the traces agree with those in the quotient. Thus $S(D)=S(P)$ with the same projection on fixed elements. The summand $S$ of $kR$ has a permutation basis for $D$ and hence for $P$. Moreover, $\Br_D(a)\Br_D(b)=\Br_D(b)\ne0$, so $S(P)=k\Cent_R(D)\Br_D(a)\ne0$. Lemma~\ref{lem:fixedunits} gives $f(ra)=r\Br_D(a)$ for $r\in\Cent_R(D)$, even when the action is not faithful.

\subsection{Defect groups over a block of defect $0$}\label{gr:4.1}
The equality of the orders of the defect groups in the proof of~\cite[Proposition~7.1]{GradedReduction} also follows from relative traces.

\begin{lemma}\label{lem:tracezero}
Let $R\trianglelefteq H$, with $H/R$ a $p$-group, and let $a$ be an $H$-invariant block of defect $0$ of $kR$. Then $a$ is a block of $kH$ all of whose defect groups map isomorphically onto $H/R$.
\end{lemma}
\begin{proof}
As an $(R,R)$-bimodule $kRa$ is indecomposable. Induction from $R\times R$ to $H\times R$ gives $kHa$, indecomposable by Green's indecomposability theorem. Thus $a$ is primitive in $\Zent(kH)$. For a defect group $T$ write $a=\operatorname{Tr}_T^H(x)$ with $x\in(kH)^T$, by the relative trace characterisation of defect groups~\cite[Theorem~6.2.1(i)]{Linck}. Projection onto $kR$ along $H\setminus R$, followed by multiplication by $a$, is $H$-equivariant. Thus it suffices to take $x\in(kRa)^T$. Now
\[
 \operatorname{Tr}_T^{RT}(x)\in(kRa)^{RT}\subseteq\Zent(kRa)=ka.
\]
Taking the trace from $RT$ to $H$ multiplies this element by $|H:RT|$. Thus $H=RT$. Since $\Br_T(a)\ne0$, also $\Br_{T\cap R}(a)\ne0$. The defect assumption in $R$ gives $T\cap R=1$.
\end{proof}

In the notation of the proof of~\cite[Proposition~7.1]{GradedReduction}, there is an isomorphism
$\theta\colon kGa\longrightarrow S\otimes_k k\widetilde G e$
taking $b$ to $1\otimes\widetilde b$, where $S=kRa$ and
$\pi\colon\widetilde G\to G/R$ has central kernel of order prime to $p$.
Here $e$ is the idempotent of the central kernel used in the construction of $\theta$. Since $ab=b$, $\Br_{D\cap R}(a)\ne0$ and hence $D\cap R=1$. The inverse image under $\pi$ of $DR/R$ has a unique Sylow $p$-subgroup $\widetilde D\simeq D$. Indeed, a central extension of a $p$-group by a $p'$-group is the product of its kernel and any Sylow $p$-subgroup. Under $\theta$ the action of $D$ by conjugation is the diagonal action on the two factors, via $D$ on $S$ and $\widetilde D$ on $k\widetilde G e$. Thus $\Br_D(b)\ne0$ implies $\Br_{\widetilde D}(\widetilde b)\ne0$, so $\widetilde D$ lies in a defect group $\widetilde Q$ of $\widetilde b$. Let $H$ be the inverse image of $\pi(\widetilde Q)$ in $G$ and take $T$ as in Lemma~\ref{lem:tracezero}. Then $S(T)=k\Cent_R(T)\Br_T(a)\ne0$. Since $T$ maps isomorphically onto $H/R$, its action on the second factor corresponds to conjugation by the unique Sylow $p$-subgroup $\widetilde Q$ of $\pi^{-1}(H/R)$. Thus $\theta$ induces an isomorphism of Brauer quotients at $T$ taking the class of $b$ to
\[
  1_{S(T)}\otimes\Br_{\widetilde Q}(\widetilde b)\ne0 .
\]
Indeed the conjugation actions on both factors have permutation bases on restriction to $T$, as they are summands of permutation modules for a $p$-group. It follows that
$|\widetilde Q|=|T|\le |D|=|\widetilde D|$. Thus the orders agree, without recourse to the dimension formula for a block algebra.

\section{Compatibility with the Brauer map for complexes obtained by restriction}\label{sec:automatic}\label{gr:5}

Let $G,A,b,D,U,V$ be as in~\eqref{eq:brauercompat}. Let $\Norm_G(D)\le H\le G$, and let $c$ be the block of $kH$ with defect group $D$ and Brauer correspondent $b'$. Suppose that $A_0\le A$, $A_0\cap G=H$, $GA_0=A$ and $\Norm_A(D)\le A_0$. Then $H\trianglelefteq A_0$ and $A_0=H\Norm_A(D)$. Hence $c$ is $A_0$-invariant by Brauer's first main theorem~\cite[Theorem~6.7.6(i)]{Linck}. Set $W=kA_0c$. For an equivalence from $U$ to $W$ induced by $X$, compatibility with the Brauer map means that
\begin{equation}\label{eq:gradedcompare}
           \overline{\Br}_D^W\,\overline\phi_X=\overline{\Br}_D^U ,
\end{equation}
where both maps take values in $\overline{\mathcal{C}}(V)$.

\begin{lemma}\label{lem:diagonal}
Let $D\ne1$ and let $X$ induce a graded derived equivalence between $U$ and $W$. Suppose that $X$ is isomorphic to $b kA c$ with its natural grading modulo perfect complexes of graded bimodules. Then~\eqref{eq:gradedcompare} holds.
\end{lemma}
\begin{proof}
Let $F_0=kGb\otimes(kHc)^{\mathrm{op}}$. Each homogeneous component of a projective graded bimodule is projective over $F_0$, by restriction from the graded free modules. Take $z\in\mathcal{C}(U)_g$ and $w=\phi_X(z)$. The two multiplications from degree $1$ to degree $g$ induce natural transformations between the corresponding component functors to $\Db(F_0\text{-}\mathrm{mod})$ modulo perfect complexes. Hence they coincide on $b kA c$ in this quotient.

The algebra $F_0$ is symmetric. For modules, equality in this quotient is equality modulo maps factoring through projectives. In fact, if a map vanishes in the quotient, then it vanishes after composition with a morphism whose cone is perfect. The triangle for this morphism shows that the map factors through the cone. Represent the perfect complex by a bounded complex of projectives. Since $F_0$ is symmetric this complex is also a bounded complex of injectives. Both maps in the factorisation may therefore be represented by chain maps. The original module map factors through the projective term of degree $0$. Restrict to the diagonal subgroup $\{(d,d)\mid d\in D\}$, acting by $m\mapsto dmd^{-1}$. Since $F_0$ is a direct summand of $k[G\times H]$, its projectives restrict to projectives. Their Brauer quotients at the diagonal subgroup vanish since $D\ne1$. Here $bc$ has degree $1$ and is fixed by conjugation by $D$.
Evaluate the resulting equality on its class.
The inclusion $b kA c\to kA$ is split for conjugation by $D$,
with retraction $a\mapsto bac$. For a group algebra with the conjugation action the quotient is the projection to the span of the fixed basis elements. This gives
\[
             \Br_D(z)b'=\Br_D(zc)=\Br_D(bw)=b'\Br_D(w).
\]
Since $z=zb$ and $w=cw$, $\Br_D(z)=\Br_D(w)$ even before factoring out the graded radicals.
\end{proof}

Both the proof for cyclic defect groups and the induction on the
order of a defect group use the following result on central
quotients.

\begin{reductiontheorem}[{\cite[Theorem~5.6]{GradedReduction}}]
Let $G$ be a normal subgroup of a finite group $A$ with $|A:G|$ prime to $p$, and let $b$ be an $A$-invariant block of $kG$ with abelian defect group $D$ and Brauer correspondent $b'$. Suppose that $Q$ is a $p$-subgroup of $\Zent(G)$ normal in $A$, and let $\pi\colon kA\to k(A/Q)$ be the algebra homomorphism induced by the quotient map $A\to A/Q$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The idempotent $\pi(b)$ is an $A/Q$-invariant block of $k(G/Q)$ with defect group $D/Q$, and $\Norm_{A/Q}(D/Q)=\Norm_A(D)/Q$. Moreover, $\Br_{D/Q}(\pi(x))=\pi(\Br_D(x))$ for $x\in(kA)^D$, and $\pi(b')$ is the Brauer correspondent of $\pi(b)$.
\item Suppose that there is an $(A/Q)/(G/Q)$-graded derived equivalence between $k(A/Q)\pi(b)$ and $k\Norm_{A/Q}(D/Q)\pi(b')$ compatible with the Brauer map. Then there is an $A/G$-graded derived equivalence between $kAb$ and $k\Norm_A(D)b'$ compatible with the Brauer map.
\end{enumerate}
\end{reductiontheorem}

For a finite-dimensional algebra $L$ write $D_{\mathrm{sg}}(L)$ for the singularity category, the quotient of $\Db(L)$ by the perfect complexes.

\begin{proposition}\label{prop:cyclicdef}
Let $b$ be a block of $kG$ with cyclic defect group. Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{proposition}
\begin{proof}
Argue by induction on $|G|$ for all groups $A$ stabilising $b$ with $G\trianglelefteq A$ and $p\nmid|A:G|$. If $D=1$, then the identity equivalence suffices. Assume that $D\ne1$, and let $Q$ be its unique subgroup of order $p$.

Suppose first that $Q\trianglelefteq G$. Then $Q\trianglelefteq A$ since all defect groups are conjugate. Let $C=\Cent_G(Q)$. Then $D\le C\trianglelefteq A$ and $|G:C|$ divides $p-1$. Choose a block $a$ of $kC$ covered by $b$. If $G_a<G$, then by~\cite[Lemma~2.10]{GradedReduction} the block $ab$ of $kG_a$ has a defect group conjugate to $D$ in $G$. Apply induction to $ab$ in $G_a$ with stabiliser $A_a$ and use the same lemma, conjugating the defect group back to $D$. Otherwise $a$ is the unique block of $C$ covered by $b$ and is therefore $A$-invariant. It has defect group $D$ by~\cite[Theorem~6.8.9(ii)]{Linck}, since $D\le C$. If $C<G$, apply induction to $(C,A,a)$ and use~\cite[Lemma~2.9]{GradedReduction}.
If $C=G$, apply induction to the image of $b$ in $G/Q$ and use~\cite[Theorem~5.6]{GradedReduction}.

Suppose now that $Q$ is not normal in $G$. Let $H=\Norm_G(Q)$ and $A_0=\Norm_A(Q)$. Since $Q$ is characteristic in $D$, $\Norm_G(D)\le H$, $\Norm_A(D)\le A_0$ and $GA_0=A$. Thus $H$ and $A_0$ satisfy the hypotheses of Lemma~\ref{lem:diagonal} concerning the groups. Also $\Osub_p(G)=1$, since a nontrivial normal $p$-subgroup would lie in $D$ and have $Q$ characteristic. Set $F_0=kGb\otimes(kHc)^{\mathrm{op}}$. Use Rouquier's construction~\cite[Theorem~10.3 and \S\S10.3.4, 10.4.1]{Rouquier}, in the form given by Kessar and Linckelmann~\cite[\S7, proof of Theorem~1.10]{KL}. The $(kGb,kHc)$-bimodule $b kG c$ has a unique nonprojective indecomposable summand $M$ up to isomorphism. It occurs once.
Indeed $M$ has vertex $\Delta D$, so $M(\Delta D)\ne0$ since it is
a summand of a permutation module. As $\Cent_G(D)\le H$, the fixed
basis elements of $kG$ give
\[
        (b kG c)(\Delta D)=b' k\Cent_G(D)b'.
\]
As a bimodule over the two centralisers this is a sum of pairwise
nonisomorphic indecomposable block bimodules. Thus the multiplicity
of $M$ cannot exceed $1$.

For $|D|=2$ the bimodule $M$ alone induces a Morita equivalence by~\cite[\S7, proof of Theorem~1.10]{KL}. Take $N=0$ and $M$ in degree $0$. For $|D|>2$ the complex is
\[
               N\xrightarrow{\pi|_N}M
\]
with $M$ in degree $0$, where $\pi\colon Z\to M$ is a projective cover over $F_0$. The summand $N$ of $Z$ and the map $\pi$ must be chosen compatibly with the action of $A_0$.

For $|D|>2$ use the choice of root and the description of $N$
in Section~\ref{sec:cyclic}, with $L=G$, $L'=H$ and $\Osub_p(G)=1$.
That argument uses only that $k$ is algebraically closed of
characteristic $p$. For each simple left $kHc$-module $T_j$ let
$V_j$ be its projective cover and let $U_j$ be the projective cover
of $M\otimes_{kHc}T_j$. Then
\[
 Z\cong\bigoplus_j U_j\otimes_k V_j^\vee .
\]
Indeed the multiplicity of a simple $S\otimes_k T_j^\vee$ in the
head of $M$ is $\dim_k\Hom_{kGb}(M\otimes_{kHc}T_j,S)$, and
$M\otimes_{kHc}T_j$ has simple head. By the description of
Rouquier's complex in Section~\ref{sec:cyclic} and~\cite[\S7]{KL},
$A_0$ permutes the summands selected for $N$. They correspond to
entire isotypic components of the head of $Z$.
Although $\pi$ is surjective, $\pi|_N$ need not be. Exactly one
summand of $Z$ has nonzero tensor product with $T_j$. Thus after
tensoring with $T_j$ the differential is either the full map
induced by $\pi$ or the map from zero. In the first case it
agrees up to isomorphism with the map obtained from any other
projective cover. More precisely,
an isomorphism of the covers over $M$ induces an isomorphism on
tensoring with $T_j$, and for each of the two covers the inclusion
of its chosen summand induces an isomorphism after this tensor product.

For all $|D|\ge2$ form $\Delta$ as in Section~\ref{sec:gradedcyclic}, using $U,W$ in place of $U,V$. Its units
$ab\otimes(a^{-1}c)^{\mathrm{op}}$ for $a\in A_0$ act on $b kG c$ by conjugation. In the endomorphism algebra over $F_0$ the projector on $M$ is invariant modulo the radical since $M$ is unique up to isomorphism and has multiplicity $1$. The action on this endomorphism algebra factors through $\Gamma$. Average the projector and lift the resulting idempotent modulo the intersection of the radical with the fixed algebra. This gives $M$ as a $\Delta$-summand.
Take a projective cover of $M$ over $\Delta$. It remains a projective cover over $F_0$ by~\eqref{eq:crossedrad}. For $|D|>2$ the sum of the selected isotypic components in the head has an invariant projection along the remaining components. Lift this projection to an endomorphism of the cover over $F_0$, average and lift the resulting idempotent modulo the radical as for $M$. This gives $N$ as a $\Delta$-summand. Its differential is the restriction of the cover map.

Let $X_0$ be Rouquier's complex and let $X_1$ be the complex constructed over $\Delta$, taking both to be $M$ in degree $0$ if $|D|=2$. By the comparison of the restricted maps of projective covers, $X_0$ and $X_1$ have isomorphic tensor products with each simple left $kHc$-module. Hence the functor induced by $X_0^{-1}\Ltensor_{kGb} X_1$ takes each simple left $kHc$-module to itself. Induction on length now shows that it takes modules to modules.
Evaluation on $kHc$ and truncation therefore give a bimodule, projective
on the right by exactness. In $D_{\mathrm{sg}}((kHc)^{\mathrm{op}}\otimes_k kHc)$ it
is isomorphic to $kHc$, since both $X_i$ become $M$ there and tensoring with the inverse preserves perfect bimodule complexes, as one sees on a free bimodule. For a symmetric algebra the singularity category is equivalent to the stable module category by~\cite[Theorem~2.1]{hfRickard}. By Krull--Schmidt the bimodule is therefore the direct sum of $kHc$ and a projective bimodule. Its projective summand has zero tensor product with every simple module, so vanishes by Nakayama's lemma. Hence $X_1$ is a two-sided tilting complex.

In fact the two inverse identities for $X_1$ hold in the homotopy
categories of complexes of bimodules. Use the adjunction maps with the dual complex, which are
quasi-isomorphisms by the derived equivalence and symmetry.
In either product with the dual every term off degree $0$ is
projective over the corresponding enveloping algebra. Indeed it
involves a projective bimodule tensored with a bimodule projective
on each side. Thus the exact cone of either map can have
nonprojective terms only in two adjacent degrees. Split off
contractible pairs from the two ends, using projectivity at the
upper end and injectivity at the lower end. The remaining
exact complex with two terms is contractible as well. The module $M$
has vertex $\Delta D$, and every indecomposable summand of the other term has vertex $1$.

Induce from $\Delta$ as in Lemma~\ref{lem:coherence}. The resulting complex induces a graded derived equivalence since its identity component induces a derived equivalence. Both $N$ and the complement of $M$ in $b kG c$ are projective over $F_0$, hence over $\Delta$ by averaging. Multiplication in each degree gives an isomorphism from the graded bimodule induced from $b kG c$ to $b kA c$. The induced complex is therefore isomorphic to $b kA c$ modulo perfect complexes of graded bimodules. Thus Lemma~\ref{lem:diagonal} applies. Since $H<G$, the equivalence can be composed with the equivalence for $H$ and $A_0$ given by induction. Now $\Norm_{A_0}(D)=\Norm_A(D)$, and~\eqref{eq:gradedcompare} proves compatibility.
\end{proof}

\subsection{Lifting a stable equivalence by means of a simple-minded collection}\label{gr:5.1}
Use right modules in the following lemma. Regard a $(B,L)$-bimodule as a right module over $B^{\mathrm{op}}\otimes_k L$ by $m(b^{\mathrm{op}}\otimes l)=bml$. A simple-minded collection consists of objects $X_i$ generating $\Db(L)$ as a thick subcategory, with $\Hom(X_i,X_j[n])=0$ for $n<0$ and $\dim_k\Hom(X_i,X_j)=\delta_{ij}$.
\begin{lemma}\label{spthree:kernel}
Let $B,L$ be finite-dimensional indecomposable nonsemisimple symmetric $k$-algebras and let $M$ be a $(B,L)$-bimodule inducing a stable equivalence of Morita type. Suppose that $\mathcal{S}=\{X_S\}$ is a simple-minded collection in $\Db(L)$ indexed by the isomorphism classes of simple right $B$-modules $S$, and that $X_S\simeq S\otimes_B M$ in $D_{\mathrm{sg}}(L)$ for each $S$. Then both of the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a unique isomorphism class of two-sided tilting complexes taking $S$ to $X_S$ for every $S$ and isomorphic to $M$ in $D_{\mathrm{sg}}(B^{\mathrm{op}}\otimes_k L)$.
\item If twisting both actions by automorphisms of $B$ and $L$ preserves the stable isomorphism class of $M$ and permutes $\mathcal{S}$, then it preserves this isomorphism class of complexes.
\end{enumerate}
\end{lemma}

\begin{proof}
Compose bimodules by tensor product from left to right.
Apply Lemma~\ref{lem:recognition} with $D=B^{\mathrm{op}}$
and $F=L^{\mathrm{op}}$. Its proof applies over any algebraically
closed field $k$ of characteristic $p$. A right $B$-module is
a left $D$-module, and the tensor product with $M$ in that lemma
is now $S\otimes_B M$. Thus the lemma gives existence in
\textup{(i)}.

The same proof has the following consequence, used below. In the
singularity category a two-sided tilting complex between such
algebras is represented by a bimodule projective on both sides.
The same holds for its inverse and for composites with stable
equivalences of Morita type. Indeed, the truncation and tensor
product argument in the proof of Lemma~\ref{lem:recognition}
applies to the opposite algebras. By~\cite[Theorem~2.1]{hfRickard}
the two products are stably the respective regular bimodules.
These are indecomposable and nonprojective, so Krull--Schmidt
gives the identities for a stable equivalence of Morita type.
After removing all direct summands that are projective as bimodules, each representative
is indecomposable, since tensoring with its inverse gives an
isomorphism of its stable endomorphism ring with a quotient of
the centre of the corresponding algebra, and this centre is local.
For uniqueness, compose one of the equivalences with the inverse of the other. This self-equivalence of $B$ and its inverse permute the simple modules. By induction on length, both take modules to modules. Evaluating on the regular module and truncating the bimodule complexes gives inverse Morita bimodules. In the singularity category their classes are those of the regular bimodule, since the two complexes are isomorphic there to $M$. The Morita bimodules and the regular bimodule are indecomposable and nonprojective, hence isomorphic by Krull--Schmidt. This proves uniqueness. Distinct simple modules of $B$ are nonisomorphic in the stable category, so the stable images distinguish the objects of $\mathcal{S}$. The twisted complex therefore takes each $S$ to $X_S$ when the two hypotheses on twisting hold. Uniqueness proves invariance.
\end{proof}

\section{Blocks with cyclic or Klein four hyperfocal subgroup}\label{app:hyper}\label{gr:6}
\begingroup
\newcommand{\hfop}{\mathrm{op}}
\newcommand{\hfsing}{\mathrm{sg}}
\newcommand{\hfrad}{\operatorname{rad}}
\newcommand{\hfaug}{\operatorname{aug}}

\begin{theorem}\label{hf:main}
Let $b$ be a block of $kG$ with abelian defect group $D$, let $(D,f)$ be a maximal $b$-Brauer pair and set $E=\Norm_G(D,f)/\Cent_G(D)$. Suppose that $Y=[D,E]$ is cyclic or a Klein four group. Then $b$ satisfies
\eqref{eq:brauercompat}.
\end{theorem}

Take the hyperfocal subalgebra in the invariant block $b$, since a covering block may have a larger hyperfocal subgroup. For example, for the principal blocks of $C_3\trianglelefteq \mathfrak{S}_3$ at $p=3$ the two hyperfocal subgroups are $1$ and $C_3$, respectively. The first step is to determine the central extension of the group acting on $D$ that occurs in the block algebra of the normaliser. To lift the stable equivalence to a derived equivalence it is also necessary to show that the actions of the homogeneous units centralising the identity components agree.

\subsection{The crossed product for the Brauer correspondent}\label{gr:6.1}
Use $A,\Gamma,U,V,R,S$ as in \eqref{eq:brauercompat}. Let
\[
 P=\Norm_A(D,f),\qquad C=\Cent_G(D),\qquad \Lambda=P/C,\qquad
 F=\Cent_D(E).
\]
Conjugacy of maximal pairs gives $A=GP$ and $\Gamma=\Lambda/E$.
In particular $\Lambda$ has order prime to $p$ by~\cite[Theorem~6.7.6(v)]{Linck}. By~\cite[Theorem~8.5.2 and Proposition~8.1.14]{Linck}, $\Norm_G(D,f)$ controls fusion on the abelian defect group. Thus $Y$ is the hyperfocal subgroup of $b$ by~\cite[(1.7.3)]{Puig2000}, since each element of $E$ has a representative of order prime to $p$. Coprime action gives $D=F\times Y$. Both factors are
$\Lambda$-invariant and the action on $F$ factors through $\Gamma$.
The action of $E$ on $Y$ is faithful. For $Y\ne1$ it follows that
$E\ne1$ is cyclic and acts with trivial stabilisers on $Y-\{1\}$. Indeed, for cyclic $Y$
reduction modulo the Frattini subgroup is injective on the $p'$-part
of $\Aut(Y)$. For Klein four $Y$ the image of $\Lambda$ in $\Aut(Y)$
has odd order and equals the image of $E$, of order $3$. In either
case the image of $\Lambda$ on $Y$ is abelian. Since $E$ is normal in $\Lambda$ and acts faithfully on $Y$, this gives $[\Lambda,E]=1$.

The sum of the distinct $\Norm_G(D)$-conjugates of $f$ is $b'$.
Thus $f$ is a full idempotent of $V$ and $fVf=kPf$. In the finer $\Lambda$-grading its
identity component is $kCf$. This is a matrix algebra over $kD$ in
which $D$ acts by scalar matrices. Indeed $D$ is central in $C$ and the image of $f$ in $k(C/D)$ is a block of defect $0$ by~\cite[Theorem~6.7.6(iv)]{Linck}. Let $i$ be an idempotent of $kCf$ lifting a primitive idempotent of the corresponding matrix algebra. The corner $ikCi$ is a direct summand of the free $kD$-module $kC$, hence free, and has dimension $1$ modulo $\hfrad kD$. Thus the map $kD\to ikCi$ sending $y$ to $yi$ for $y\in D$ is an isomorphism.
The idempotent $i$ is full in $kCf$ by reduction modulo the
nilpotent ideal $(\hfrad kD)kCf$, and every $P$-conjugate of $i$ is conjugate to $i$ by a unit of $kCf$. Hence $ikPi$ is a crossed product with the
given action on $D$. Its factor set can be chosen scalar since the
group $1+\hfrad kD$ has bounded $p$-power exponent and $p\nmid|\Lambda|$.
This gives
\begin{equation}\label{hf:root}
 T_D=k_\alpha[D\rtimes\Lambda],\qquad
 T=T_D/(\hfrad kF)T_D=k_\alpha[Y\rtimes\Lambda].
\end{equation}
The cocycle $\alpha$ is inflated from $\Lambda$. Set $m=|\Lambda|$. Since the class of $\alpha$ is annihilated by $m$, its $m$th power is a coboundary. Dividing the lifts by $m$th roots of the values of the corresponding cochain gives a cocycle with values in the $m$th roots of unity. Its restriction to $E\times E$ can also be made trivial by rescaling the lift of a generator of $E$ and using its powers for the other elements of $E$. This still gives values in a finite group of roots of unity. With the coarser $\Gamma$-grading,
$T_1=kL$ for $L=Y\rtimes E$.

\subsection{A central extension of the grading group for a nilpotent block}\label{gr:6.2}
Suppose for the moment that $J\le G$, $J\trianglelefteq K=JP$, $P\cap J=C$,
and that $d$ is a $K$-invariant nilpotent block of $kJ$ with maximal
pair $(D,f)$ and $\Norm_K(D,f)=P$. Thus $K/J=\Lambda$. Consider
\[
 Q=kKd/(\hfrad kJd)kKd.
\]
The identity component $Q_1$ is a full matrix algebra. The homogeneous units of $Q$ centralising $Q_1$ form a central extension of $\Lambda$ by $k^\times$. For a primitive idempotent $l$ of $Q_1$, the map $z\mapsto lzl$ is an isomorphism of this group onto the group of homogeneous units of $lQl$. Indeed the matrix units of $Q_1$ express $Q$ as a matrix algebra over $lQl$. In particular, passing to the algebra defined by any full idempotent of the identity component before forming the extension gives an isomorphic group.

\begin{lemma}\label{hf:nil}
Let $J\le G$ be normal in $K=JP$, with $P\cap J=C$, and let $d$ be a $K$-invariant nilpotent block of $kJ$ with maximal Brauer pair $(D,f)$ and $\Norm_K(D,f)=P$. Then the central extensions of $\Lambda$ by $k^\times$ obtained from $kKd$ and $kPf$ are isomorphic by a map inducing the identity on $\Lambda$ and on $k^\times$ and sending the image of each homogeneous unit $z$ centralising $kJd$ whose degree acts trivially on $D$ to the image of $\Br_D(z)f$.
\end{lemma}

\begin{proof}
Let $Q_0$ be a $p$-subgroup of a finite group and $\theta$ an automorphism of $Q_0$. For $u$ in the group algebra satisfying $uy=\theta(y)u$ for every $y\in Q_0$, let $\pi_\theta(u)$ be its projection
onto the span of the group elements inducing $\theta$ on $Q_0$. If $\psi$ is another automorphism and $vy=\psi(y)v$ for every $y\in Q_0$, then
\begin{equation}\label{hf:twisted}
 \pi_{\theta\psi}(uv)=\pi_\theta(u)\pi_\psi(v).
\end{equation}
In the coefficient of a group element inducing $\theta\psi$, act on
the pairs of factors $(s,t)$ by
$(s,t)\mapsto(\theta\psi(y)s\psi(y)^{-1},\psi(y)ty^{-1})$.
The summands are constant on orbits and only the fixed pairs contribute.
For the identity automorphism the projection is the Brauer map.

Choose a source idempotent $i_0$ for $(D,f)$ in $kJd$ and set
$B_0=i_0kJi_0$. For $\lambda\in\Lambda$ let $\theta_\lambda$ be its
action on $D$. In $i_0 kKd i_0$ consider all units $u$ of degree
$\lambda$ inducing $\theta_\lambda$ on $Di_0$. There is such a unit
in every degree. A representative of $\lambda$ in $P$ sends $i_0$ to a conjugate
under $((kJd)^D)^\times$, since it preserves the local point determined
by $f$. Multiply the representative by such a unit to make it commute with $i_0$, and take its image in the corner at $i_0$. In a fixed
degree any two choices differ by a unit of $B_0^D$. By
\eqref{hf:twisted} projection at $D$ maps these units to the
corresponding units of the $\Br_D(i_0)$-corner of $kPf$. Indeed the elements in the given $J$-coset inducing
$\theta_\lambda$ form just one $C$-coset, since $\Cent_J(D)=C$.
The projections of $u$ and $u^{-1}$ multiply in either order to
$\Br_D(i_0)$. The component of degree $1$ of this corner is $\Br_D(i_0)kC\Br_D(i_0)\simeq kD$. Reduce the corner modulo the ideal generated by $\hfrad kD$. The homogeneous units of the quotient give the central extension obtained from $kPf$. On $(B_0^D)^\times$ the composite is the residue map, since $B_0^D$ is local and the map to $k$ fixes scalars. Each degree contains a unit and the image contains all scalars. Hence the quotient of the group of units inducing the $\theta_\lambda$ by $1+\hfrad(B_0^D)$ is isomorphic to this extension.

Lift $d$ and $i_0$ over a complete discrete valuation ring of characteristic $0$ with residue field $k$. The block remains nilpotent since its Brauer pairs are unchanged, and $i_0$ lifts in the fixed algebra since the orbit sums lift. By Puig's nilpotent block theorem~\cite[Theorem~1.6]{hfPuig}, in the form of the isomorphism of interior algebras in~\cite[\S\S2.14--2.15, (2.15.1)]{Puig11}, reduction to $k$ gives
\[
 B_0\simeq \End_k(M)\otimes_k kD,\qquad
 yi_0\longmapsto \rho(y)\otimes y ,
\]
where $M$ is a capped endopermutation $kD$-module
with action $\rho$. It is indecomposable, since a nontrivial
idempotent in $\End_{kD}(M)$ would give one in the local algebra
$B_0^D$ by tensoring with $1$. Write $\bar u$ for the image in the algebra
$i_0 Q i_0$. Its identity component is $B_0/\hfrad B_0=\End_k(M)$ by augmentation on $kD$. Choose $m$ in
$\mathrm{GL}_k(M)$ inducing conjugation by $\bar u$ on this component.
Then $m\rho(y)m^{-1}=\rho(\theta_\lambda(y))$. The $D$-stable basis in~\cite[Theorem~1.6]{hfPuig}
has the identity as its only fixed element.
Since the Brauer
quotient $\End_k(M)(D)$ equals $k$, Lemma~\ref{lem:fixedunits}
gives a homomorphism
\[
 h\colon\Norm_{\mathrm{GL}_k(M)}(\rho(D))\longrightarrow k^\times
\]
extending the residue map on $\End_{kD}(M)^\times$. The action need not be
faithful. Passing to $\rho(D)$ does not change the Brauer quotient,
since traces from subgroups not containing the kernel vanish.

Accordingly, the rule
\[
                     u\longmapsto h(m)m^{-1}\bar u
\]
is independent of the choice of $m$, since $h$ acts as the identity on scalars. The map is multiplicative because $m^{-1}\bar u$ centralises the matrix algebra and the product of two choices of $m$ induces the composite automorphism. On $(B_0^D)^\times$ choose $m=\bar u$. The composite of reduction with $h$ is the residue map, since on these elements $h$ is the Brauer projection and the resulting algebra map $B_0^D\to k$ fixes scalars. Thus the quotient by $1+\hfrad(B_0^D)$ is also isomorphic to the extension obtained from $kKd$. For $u=i_0zi_0$ take $m=1$. Its projection is $\Br_D(i_0)\Br_D(z)\Br_D(i_0)$, as required.
\end{proof}

\subsection{The tensor product decomposition of the source algebra}\label{gr:6.3}
By~\cite[Lemma~5.1(iii),(iv)]{GradedReduction} there is a homomorphism
$\iota\colon kF\to\Zent(R)$ such that
\begin{equation}\label{hf:coeff}
 \Br_D(\iota(t))f=tf,\qquad
 u\iota(t)=\iota({}^gt)u\quad(t\in F,\ u\in U_g).
\end{equation}
For a source idempotent $i$ at $(D,f)$ take a hyperfocal subalgebra
$\mathcal{H}$ in $ikGi$, reduced from a splitting $p$-modular system
with complete valuation ring and residue field $k$, as in~\cite[Theorem~1.8]{Puig2000}.
Use the multiplication isomorphism in~\cite[Proposition~5.2]{GradedReduction},
\begin{equation}\label{hf:split}
       kF\otimes_k\mathcal{H}\longrightarrow ikGi,\qquad
                         t\otimes a\longmapsto\iota(t)a .
\end{equation}
For this choice of $\mathcal{H}$, the argument is as follows. In $ikGi=\bigoplus_{v\in F}\mathcal{H} vi$ the coefficient maps commute with relative traces for $D$. By \eqref{hf:coeff}, $\Br_D((\iota(t)-t)i)=0$. Multiplication by $i$ on both sides commutes with relative traces, so the coefficients of $(\iota(t)-t)i$ lie in the kernel of the Brauer projection on $\mathcal{H}^D$. Since $\Br_D(i)\ne0$, the kernel of the Brauer projection on $(ikGi)^D$ is
a proper ideal of that local algebra. Its intersection with
$\mathcal{H}^D$ is a nilpotent ideal of $\mathcal{H}^D$. The matrix changing the basis $vi$ to $\iota(t)i$ is the identity modulo this ideal and hence invertible.

If $j$ is a full idempotent of $\mathcal{H}$, write
\[
 W=jUj,\qquad H=j\mathcal{H} j,\qquad
 \bar W=W/\iota(\hfrad kF)W .
\]
Then $j$ is a full idempotent of $U_1$, and $W$ inherits the grading of $U$. By~\eqref{hf:split} multiplication
gives $kF\otimes H\simeq W_1$ with $r\otimes j\mapsto\iota(r)j$.
In the applications below $W$ is a crossed product. For $u\in W_g$,
$uj=ju=u$, so~\eqref{hf:coeff} gives
$u\iota(r)j=\iota({}^gr)ju$. Thus the homomorphism into
$\Zent(W_1)$ required in~\cite[Lemma~5.4]{GradedReduction} is
$r\mapsto\iota(r)j$. The lemma gives an isomorphism from $W$
to $kF\otimes\bar W$ with multiplication
\begin{equation}\label{hf:restore}
 (r\otimes a_g)(s\otimes a'_h)=r\,{}^gs\otimes a_ga'_h .
\end{equation}
The isomorphism preserves $kF$ and induces the identity modulo $\hfrad kF$. By \eqref{hf:root}, $T_D$ is obtained from $T$ by the same formula. The formula \eqref{hf:restore} also applies to bimodules.

For each $g\in\Gamma$ such that $\mathcal{C}(U)_g$ contains a unit, choose a unit $z_g$ in this component with $z_g^n=b$, where $n$ is the order of $g$. For this it suffices to divide any such unit by an $n$-th root of its $n$-th power in $\Zent(R)^\times$. Since $z_g$ is fixed by conjugation by $G$, the element $w_g=\Br_D(z_g)$ centralises $S$ and satisfies $w_g^n=b'$. The unit $fw_gf$ is supported on the elements of the coset $g$ centralising $D$ and stabilising $f$. These elements form a single $C$-coset, since the ratio of any
two of them centralises $D$ and lies in $G$, and $C$ fixes $f$. Thus $fw_gf$ is homogeneous of degree $\lambda$ in the $\Lambda$-grading, and $\lambda$ acts trivially on $D$. In particular $g$ acts trivially on $F$. Write also $z_g,w_g$ for the images in the corresponding corners and $\bar z_g,\bar w_g$ for their reductions.

If $Y=1$, then $E=1$ and $b$ is nilpotent. Use $j=i$ and
Lemma~\ref{hf:nil} with $J=G$, $K=A$. Units in $W$ were constructed
in its proof. Since $F=D$, the embedded $kF$ is the whole centre of
$W_1$ by the nilpotent source algebra description and dimension.
Consequently $\iota(\hfrad kF)W_1=\hfrad W_1$. By the isomorphism of central extensions in the lemma, a primitive idempotent of the matrix algebra $\bar W_1$ gives a graded Morita equivalence between $\bar W$ and $T$ carrying $\bar z_g$ to $\bar w_g$. The argument below applies \eqref{hf:restore} to this equivalence and to those obtained for $Y\ne1$.

\subsection{An embedding of the twisted group algebra}\label{gr:6.4}
Assume henceforth that $Y\ne1$. Let $J=\Cent_G(Y)$ and $K=JP$
and take the block $d$ of the subpair $(Y,d)\le (D,f)$. It is
$K$-invariant and has maximal pair $(D,f)$ in $J$. Since $E$ acts
faithfully on $Y$, $P\cap J=C$. Thus the inertial quotient
of $d$ is trivial and $d$ is nilpotent since $D$ is abelian and every fusion map for $d$ is a restriction of an element of this quotient.
Lemma~\ref{hf:nil} applies. Also the map
\begin{equation}\label{hf:lab}
 \Lambda\longrightarrow\Gamma\times\Aut(Y),\qquad
 x\longmapsto(\bar x,\varphi_x)
\end{equation}
is injective, where $\varphi_x$ denotes conjugation on $Y$.

Following the construction of Hu, Zhang and Zhou~\cite[\S5.12, Proposition~5.13 and Theorem~5.14]{hfHZZ26}, tensor the hyperfocal subalgebra with a matrix algebra before restricting to $kL$. Over $k$ it suffices to consider subgroups of order $p$ in choosing the matrix algebra.

For $1\ne Q\le Y$ let $J_Q=\Cent_G(Q)$, and let $d_Q$ be the block
of the subpair at $Q$. Thus $J_Y=J$ and $d_Y=d$. By~\cite[Proposition~8.5.4(i)]{Linck},
$d_Q$ has maximal pair $(D,f)$ since $Q$ is fully centralised
in the fusion system of $b$. The inertial quotient of $d_Q$ is the pointwise
stabiliser of $Q$ in $E$, hence trivial. Thus $d_Q$ is nilpotent.

Let $C_0=ikGi$ be the source algebra.
For $Z\le D$, write $f_Z$ for the block of the subpair at $Z$.
Then $\Br_Z(i)f_Z=\Br_Z(i)$. Indeed $\Br_Z$ maps $(kG)^D$ onto
$(k\Cent_G(Z))^D$ by projection, so $\Br_Z(i)$ is primitive there.
The idempotent $f_Z$ is fixed by $D$ and
$\Br_D(\Br_Z(i)f_Z)=\Br_D(i)\ne0$. Under left and inverse right
multiplication by $Y$, every indecomposable summand of $C_0$ is a
permutation module on cosets of
\[
          \Delta_a Q=\{({}^a y,y)\mid y\in Q\},
             \qquad Q\le Y,\quad a\in E .
\]
In fact $C_0$ is a summand of $kG$. For the action of $Y\times Y$ on $G$ the stabiliser of each point is the graph of conjugation on a subgroup of $Y$. Transitive permutation modules of a $p$-group are indecomposable. If the graph of $\theta\colon Q\to Y$ occurs as a stabiliser in $C_0$, then the Brauer quotient at this graph is nonzero. It is
\[
 \Br_{\theta Q}(i)\,k\{s\in G\mid {}^s y=\theta(y)\ (y\in Q)\}\,\Br_Q(i)
\]
by applying \eqref{hf:twisted} on the two sides, with the same orbit
argument for an isomorphism onto its image. Thus some such $s$ carries
$f_Q$ to $f_{\theta Q}$, so the restriction of conjugation by $s$ to $Q$ is induced by some $a\in E$.
By \eqref{hf:split}, $\mathcal{H}$ is a direct summand of $C_0$ as a $kY$-bimodule, since multiplication by $\iota(t)$ commutes with the left and right actions of $Y$ and $\mathcal{H}$ contains $Yi$.

An interior algebra is \emph{separable} over a subgroup algebra if multiplication over the subgroup algebra has a section as a homomorphism of bimodules. To see that $C_0$ is separable over $kD$, consider the element
$\sum_{gD\in G/D}igi\otimes ig^{-1}i$ of $C_0\otimes_{kD}C_0$. Indeed $\sum_{gD\in G/D}gi\otimes ig^{-1}$ in $kGi\otimes_{kD}ikG$ is independent of the representatives since $i$ commutes with $D$. It commutes with $kG$ by reindexing the cosets. Multiplication on both sides by $i$ gives the stated element, which commutes with $C_0$
and multiplies to $i\operatorname{Tr}_D^G(i)i$. The central element
$\operatorname{Tr}_D^G(i)$ is a unit in $R$. Indeed, on applying
$\Br_D$ only the cosets in $\Norm_G(D)/D$ contribute. Multiplying on both sides by $f$
and reducing modulo $\hfrad kD$ gives $|E|$ times the
sum of the $C/D$-conjugates, counted with multiplicity, of an idempotent of rank $1$ in the block of defect $0$ of $C/D$. On the endomorphisms of the corresponding simple module the sum over conjugates takes scalar values by Schur's lemma. The resulting linear form is invariant under $C/D$, so by nondegeneracy of the matrix trace pairing and Schur's lemma it is a multiple of the matrix trace. It maps onto the scalars by projectivity and Higman's criterion. The trace of an idempotent of rank $1$ is $1$, so $\operatorname{Tr}_D^G(i)$ maps to a nonzero scalar matrix. Hence it is not nilpotent and is a unit in the local algebra $\Zent(R)$. Dividing
by this unit gives the section. As
$C_0=\mathcal{H}\otimes_{kY}kD$ by multiplication, restrict the section
to $\mathcal{H}$ and project the second factor of
$\mathcal{H}\otimes_{kY}C_0$ onto $\mathcal{H}$ in the decomposition
$\bigoplus_{v\in F}\mathcal{H} vi$. This is a bimodule projection
since $D$ normalises $\mathcal{H}$, and yields separability over $kY$.

\begin{lemma}\label{hf:localcut}
Let $B$ be a finite-dimensional indecomposable $Y$-interior algebra separable over $kY$. Suppose that $B$ is a direct sum of permutation modules on the cosets of subgroups $\Delta_a Q$ of $Y\times Y$ and that the Brauer quotient $B(Y)$ for conjugation is nonzero with only one simple module up to isomorphism. Then every primitive idempotent $e\in B^Y$ with nonzero Brauer image is full in $B$ with $eBe$ separable over $kY$.
\end{lemma}
\begin{proof}
Write $1$ as a sum of orthogonal primitive idempotents $l$ of $B^Y$.
Project a section of multiplication to
$Bl\otimes_{kY}lB$ for each $l$ and multiply back. The sum of the
resulting endomorphisms of $B$ is the identity. Thus one of these endomorphisms is invertible
since $\Zent(B)$ is local. For this $l$, $\Br_Y(l)\ne0$.
Indeed if $l=\sum_{Q<Y}\operatorname{Tr}_Q^Y(c_Q)$ then the map
$a\otimes b\mapsto al\otimes b$, which gives the same composite after multiplication since $l^2=l$, factors through
$\bigoplus_{Q<Y}B\otimes_{kQ}B$, by the maps
\[
 a\otimes b\longmapsto
       \sum_{yQ\in Y/Q}ayc_Q\otimes y^{-1}b
\]
followed by the quotient maps. Indeed $c_Q$ commutes with $Q$, so each term in the sum depends only on $yQ$, and reindexing gives the same image for $ay_0\otimes b$ and $a\otimes y_0b$ for every $y_0\in Y$. Each intermediate module has zero Brauer quotient at the diagonal $Y$. Its permutation basis consists of the $Q$-orbits of pairs $(s,t)$ under $(s,t)\mapsto(sq,q^{-1}t)$. If $y\in Y$ stabilises such an orbit under the diagonal action, then $ys=sq$ and $ty^{-1}=q^{-1}t$ for a unique $q\in Q$. Since the left and right actions on the bases have trivial stabilisers, $y\mapsto q$ embeds the stabiliser in $Q$. Indeed the assignment
respects products by commutation of the left and right actions.
Thus no such orbit is fixed by the diagonal copy of $Y$, whereas
$B(Y)\ne0$.
This contradicts invertibility. All primitive idempotents with
nonzero Brauer image are conjugate in $B^Y$, by the hypothesis on
its quotient $B(Y)$. Indeed, for a surjection of finite-dimensional
algebras the map on semisimple quotients is a projection onto a product of matrix factors. In this case there is just one such factor. All primitive idempotents with nonzero image have rank $1$ in this factor and zero image in every other factor, and conjugacy lifts modulo the radical.
Consequently multiplication from $Be\otimes_{kY}eB$ to $B$ has a
section. Thus $BeB=B$. Multiplying the section on the left
and right by $e$ proves that $eBe$ is separable over $kY$.
\end{proof}

Now $kF\otimes\mathcal{H}(Y)\cong\Br_Y(i)kJd\Br_Y(i)$ by
\eqref{hf:split}, since $Y$ acts on $kF$ by the
trivial action. This nonzero corner has only one simple module up to isomorphism by nilpotence.
Also $\mathcal{H}$ is indecomposable by \eqref{hf:split}. Choose
$j\in\mathcal{H}^Y$ primitive with nonzero Brauer image.
By Lemma~\ref{hf:localcut}, $j$ is full and $H=j\mathcal{H} j$ is separable over $kY$. The corner of $(ikGi)^Y$ at $j$ is $kF\otimes H^Y$. Its quotient by $(\hfrad kF)\otimes H^Y$ is local and the ideal is nilpotent. Thus $j$ is primitive in $(ikGi)^Y$ and hence in $R^Y$.
Since the projection $(kG)^Y\to kJ$ is surjective,
$j'=\Br_Y(j)$ is primitive in $kJd$ and full there.
The primitive idempotents of $kJd$ are conjugate since $d$ has only one simple module,
and $H(Y)$ is local since it is a nonzero quotient of $H^Y$.

\begin{lemma}\label{hf:embed}
Let $j\in\mathcal{H}^Y$ be primitive with nonzero Brauer image and let $W=jUj$. Then both of the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The algebra $W$ is a crossed product.
\item There is a unital graded embedding $T\to\bar W$ sending $Y$ to its structural image and $\bar w_g$ to $\bar z_g$ for all the chosen units.
\end{enumerate}
\end{lemma}

\begin{proof}
For $x\in\Lambda$ take the units in $W_{\bar x}$ which induce
$\varphi_x$ on $Yj$. They exist since a representative of $x$ in $P$
preserves the local point of $j$ and can be multiplied by a unit
in $R^Y$ to fix $j$ by conjugation. This gives units in all homogeneous components, so $W$ is a crossed product. The action of $Y$ on $H$ by left multiplication is faithful, since $H$ is a nonzero summand of $\mathcal{H}$ as a left $kY$-module and $\mathcal{H}$ is free over $kY$ by the decomposition into permutation modules. Hence by \eqref{hf:lab} the degree and the action on $Yj$ determine $x$ uniquely. The indicated units form a group mapping onto $\Lambda$ with kernel $(W_1^Y)^\times$. Apply \eqref{hf:twisted} at $Y$. Elements
in the $G$-coset of $\bar x$ inducing $\varphi_x$ form the $J$-coset
of a representative of $x$. Thus projection maps the group to the homogeneous units of $j' kKd j'$. Reduce this corner modulo the ideal generated by $\hfrad(j'kJdj')$. Its identity component becomes $k$ since $j'$ is primitive. On the kernel $(W_1^Y)^\times$, the induced map to the central extension obtained from $kKd$ is the residue map. Consequently it induces an isomorphism from the quotient by $1+\hfrad(W_1^Y)$ onto this extension.

Passing from $W$ to $\bar W$ induces an isomorphism on the quotients of these groups of units by $1+\hfrad(W_1^Y)$ and $1+\hfrad(H^Y)$, respectively. Indeed, the chosen units descend, all other choices in $\bar W$ differ by units of $H^Y$, and $W_1^Y\to H^Y$ is split and preserves residues.
By Lemma~\ref{hf:nil}, this quotient is therefore isomorphic to the extension defined by $\alpha$ in \eqref{hf:root}. Choose lifts $u_x$
in $\bar W$ with
\[
                   u_xu_y=\alpha(x,y)u_{xy}.
\]
To see existence, lift the finite central extension defined by
$\alpha$ through $1+\hfrad(H^Y)$ by induction on the powers of the radical. The
successive quotients are additive $k$-spaces, with vanishing positive
cohomology for this finite $p'$-group by averaging. The scalar subgroup
lifts to the specified scalars since a scalar times a unipotent
element has order prime to $p$ only if the latter element is trivial.

These lifts and $Y$ therefore define a graded homomorphism from $T$.
For injectivity in degree $1$, consider $H$ as a $k[Y\times Y]$-module. For $a\in E$, left multiplication by $u_a$ induces an isomorphism from the Brauer quotient at the diagonal $Y$ to that at $\Delta_a Y$. The quotient at the diagonal is free on the left over $kY$, since it is a sum of permutation modules with stabiliser equal to the diagonal
($Y\times Y$ is abelian). Since it is nonzero and unital the
structural map from $kY$ is injective there. Consequently the
map $kY a\to H$ is injective on Brauer quotients at $\Delta_a Y$.
On some summand given by a transitive permutation module with this stabiliser its projection must
be an isomorphism. Otherwise all components there would kill the
socle of the regular $kY$-module. Project onto one such summand
for each $a$. The diagonal maps are isomorphisms and the others
are radical since the stabilisers are distinct. Thus $kL\to H$
is split injective over $k[Y\times Y]$. Averaging over $E\times E$
gives a $kL$-bimodule splitting. Injectivity on all of $T$ follows
by multiplication by homogeneous units.

Finally $d\Br_Y(z_g)$ is a homogeneous unit centralising $kJd$.
Its degree in $\Lambda$ is the $\lambda$ determined by $fw_gf$, since a
representative of $\lambda$ centralises $Y$. Multiplication on both sides by $j'$ gives
the image of $jz_gj$ under projection at $Y$. Transitivity of
Brauer projections and Lemma~\ref{hf:nil} show that the images in the central extensions agree, since $\Br_D(d)f=f$ by the subpair relation.
Thus $\bar z_g$ and the image of $\bar w_g$ have the same degree
and action in \eqref{hf:lab} and the same residue. Their ratio is
in $1+\hfrad(H^Y)$ and commutes with $\bar z_g$, which centralises
$H$. Its $n$-th power is $1$. Hence the ratio is $1$, as required.
\end{proof}

\subsection{A graded bimodule inducing a stable equivalence}\label{gr:6.5}
For each $Q\le Y$ of order $p$ choose a source idempotent $t_Q$ of $d_Q$ at $(D,f)$. Lift the nilpotent block and its source idempotent as in the proof of Lemma~\ref{hf:nil}. By Puig's nilpotent block theorem~\cite[Theorem~1.6]{hfPuig} and~\cite[(2.15.1)]{Puig11}, there is an isomorphism of $D$-interior algebras
\[
     t_Q kJ_Q t_Q\simeq\End_k(V_Q)\otimes kD,
\]
where $V_Q$ is an indecomposable capped endopermutation module. In particular $\dim V_Q$ is prime to $p$.
Indeed the Brauer quotient of the source at $D$ is a primitive
corner of $kCf$, of dimension $|D|$. Since $D$ is abelian this gives
$\dim\End_k(V_Q)(D)=1$ by the tensor formula. Hence a permutation
basis of $\End_k(V_Q)$ has precisely one basis vector fixed by $D$. Since $Q$ is central
in $J_Q$, the image of $xt_Q$ for $x\in Q$ commutes with $\End_k(V_Q)\otimes1$. Thus $x$ acts on $V_Q$ by a scalar of $p$-power order, necessarily $1$.

Choose an indecomposable $kY$-module $M$ of dimension prime to $p$
occurring in every $\operatorname{Res}_Y V_Q$. For cyclic $Y$ there
is only one $Q$ and at least one such summand. For Klein four $Y$
every $V_Q$ on restriction factors through the cyclic group $Y/Q$
of order $2$. Thus it has a trivial summand, so take $M=k$.
In either case $\End_k(M)$ has a permutation basis under conjugation
by $Y$, being a summand of a permutation module for a $p$-group.
For cyclic $Y=\langle y\rangle$ write $M=kY/(y-1)^a$ and let
$\Lambda$ act by substitution through $\Aut(Y)$. For $M=k$ use the
trivial action. This gives a $Y\rtimes\Lambda$-module on which the
kernel of the action of $\Lambda$ on $Y$ acts trivially.

Form $\widehat W=\End_k(M^*)\otimes\bar W$ and
$B=\widehat W_1=\End_k(M^*)\otimes H$. Tensoring the action on $M^*$ with the units of Lemma~\ref{hf:embed} gives units acting diagonally with factor set $\alpha$. The algebra $B$ is separable over the diagonal
$kY$. In fact take the image of $1$ under a section of multiplication for $H$ as a homomorphism of bimodules
and apply the map
\[
 h\otimes h'\longmapsto
 \frac{1}{\dim M}\sum_{r,s}
     (e_{rs}\otimes h)\otimes_{kY}(e_{sr}\otimes h')
\]
with matrix units $e_{rs}$. For $y\in Y$ write $P_y$ for its matrix on $M^*$. Moving $y$ from $hy$ to $yh'$ in the tensor product over the diagonal $kY$ replaces the matrix tensor by
\[
 \sum_{r,s} e_{rs}P_y^{-1}\otimes P_y e_{sr}=\sum_{r,s}e_{rs}\otimes e_{sr}.
\]
Thus the formula defines a map on the tensor product over $kY$.
The sum of matrix tensors commutes with the matrix algebra under
the two outer actions, and its product is $(\dim M)1$. Consequently
the element obtained from the section for $H$ commutes
with $B$ and multiplies to $1$. Moreover $B$
is a direct sum of permutation modules of the form required in Lemma~\ref{hf:localcut}.
Indeed tensoring a transitive permutation module occurring in $H$ with $\End_k(M^*)$
amounts to inducing the restriction of that matrix space to the
subgroup $\Delta_a Q$. Multiplication on the left by the inverse of the matrix of $a$ gives an isomorphism of this restriction with the module on which $Q$ acts by conjugation. The stabilisers in the induced permutation basis are therefore subgroups of the form $\Delta_a Q'$ with $Q'\le Q$.

The algebra $B$ is indecomposable, and
$B(Y)=\End_k(M^*)(Y)\otimes H(Y)$ is local and nonzero.
Here the tensor formula follows from permutation bases, and the first
factor is a quotient of the local endomorphism ring over $kY$ in
which the ordinary matrix trace shows that the identity has nonzero image.
Conjugation by the units acting diagonally induces an action of $\Lambda$ on $B^Y$ preserving the character
$B^Y\to B(Y)\to k$. In $B^Y/\hfrad(B^Y)$ the identity of the
corresponding factor is a fixed primitive idempotent. By averaging
and lifting modulo the nilpotent kernel, it lifts to an idempotent
$\epsilon$ in $(B^Y)^\Lambda$, primitive in $B^Y$ with nonzero
Brauer image. By Lemma~\ref{hf:localcut}, $\epsilon$ is full in
$B$ and $B'=\epsilon B\epsilon$ is separable over $kY$. Hence
$W'=\epsilon\widehat W\epsilon$ is graded Morita equivalent to
$\bar W$. The units acting diagonally commute with $\epsilon$. They give a
graded inclusion $T\to W'$, split over $kL$ on identity components,
by the argument with Brauer quotients in the proof of Lemma~\ref{hf:embed}
applied to $B'$.

\paragraph{The Brauer quotient at a subgroup of order $p$.}
For every $Q\le Y$ of order $p$ the assertion is that
\[
                         \dim_k B'(Q)=|Y|.
\]
Regard $\epsilon$ as a primitive idempotent of
$(\End_k(M^*)\otimes kG)^Y$ by the corner
$kF\otimes B$ at $1\otimes j$. Indeed the corner of the fixed
algebra there is $kF\otimes B^Y$, and the kernel of its projection
onto $B^Y$ is nilpotent.
Since $M$ is a summand of $\operatorname{Res}_Y V_Q$, the group $Q$ acts trivially on $M^*$. Hence $\epsilon_Q=\Br_Q(\epsilon)$
is primitive in $(\End_k(M^*)\otimes kJ_Q)^Y$. Indeed projection
to $kJ_Q$ is onto on $Y$-fixed points by the inclusion, and
$\epsilon_Q$ has nonzero image at $Y$ by transitivity. It lies in
the $d_Q$-summand because $\Br_Q(i)$ does. Its image at $Y$ is
supported on $d$. Indeed multiplication on both sides by a fixed idempotent commutes with relative traces and therefore induces the corresponding projection on Brauer quotients.

The proof that $\Br_Y(i)$ belongs to $kJd$, applied in $J_Q$, shows that $\Br_Y(t_Q)$ also belongs to $kJd$. Here $\Cent_{J_Q}(Y)=J$, and
$\Br_D(d)f=f$ determines the same subpair at $Y$ inside $J_Q$. The corner at $1\otimes t_Q$
is the $Y$-interior algebra
\[
                 \End_k(M^*\otimes V_Q)\otimes kD .
\]
Here $M^*\otimes V_Q$ contains a trivial direct summand on $Y$,
using the copy of $M$ and the matrix trace divided by $\dim M$.
Let $v$ be the projection onto that summand tensored with $1$.
Its corner is $kD$, which is local, and hence $v$ is primitive. The matrix trace tensored with augmentation gives a nonzero value on $v$ and vanishes on relative traces from proper subgroups of $Y$. Thus the image of $v$ at $Y$ is nonzero, also before passing to the corner, since multiplication on both sides by $1\otimes t_Q$ splits the inclusion as a map of $Y$-modules. The summand $\End_k(M^*)(Y)\otimes kJd$ of the Brauer quotient at $Y$ has only one simple module.
Consequently $\epsilon_Q$ and $v$ have nonzero primitive images in the same simple factor of the semisimple quotient of $(\End_k(M^*)\otimes kJ_Q)^Y$. As in Lemma~\ref{hf:localcut}, they are conjugate by a unit of this fixed algebra. The corner at $\epsilon_Q$ therefore
has dimension $|D|$. On the other hand it is
$kF\otimes B'(Q)$ by \eqref{hf:split} and the corner description of
the Brauer quotient. This proves the claim.

Write $B'=kL\oplus Z$ as $kL$-bimodules. For $|Q|=p$ the first
summand has Brauer quotient $k\Cent_L(Q)=kY$ of dimension $|Y|$. Hence $Z(Q)=0$. Any nontrivial stabiliser in a permutation basis of $Z$ for $Y\times Y$ contains a subgroup $\Delta_a Q$ of order $p$, conjugate in $L\times L$ to the diagonal copy of $Q$. The Brauer quotient at this subgroup would be nonzero. Thus $Z$ is free over $k[Y\times Y]$ and hence projective as a $kL$-bimodule since $p\nmid|L:Y|$. Composing the section of multiplication over $kY$ with the
quotient from $B'\otimes_{kY} B'$ to $B'\otimes_{kL} B'$
gives a section over $kL$. Consequently
\[
                B'\otimes_{kL}B'\cong B'\oplus Z' .
\]
Restriction on both sides to $kL$ and expansion of the left side
show by cancellation that $Z'$ is projective over the enveloping
algebra of $kL$. Applying the section on both sides exhibits $Z'$ as
a summand of $B'\otimes_{kL} Z'\otimes_{kL} B'$. Hence $Z'$ is
projective as a $B'$-bimodule. Thus restriction and induction give inverse stable equivalences. Since $kL$ and $B'$ are symmetric, the two bimodules are dual. For $B'$ this follows from the symmetry of $H$ proved below, since $B'=\epsilon(\End_k(M^*)\otimes H)\epsilon$.

Use left modules. Composing graded restriction with the Morita equivalences given by $\End_k(M^*)$ and $\epsilon$ gives a graded $(T,\bar W)$-bimodule $N$ whose identity
component induces this stable equivalence. In particular
\begin{equation}\label{hf:N}
          \bar w_g x=x\bar z_g\qquad(x\in N_1).
\end{equation}
Indeed in $T$ the unit $\bar w_g$ is a scalar multiple of the
chosen generator of degree $\lambda$ over $kY$. In fact $\lambda^n\in E$ acts trivially on $Y$, whence $\lambda^n=1$. The generator commutes with $kY$ and its $n$-th power is scalar. The coefficient in $kY$ therefore has scalar $n$-th power and is itself scalar since $kY$ is local and $p\nmid n$. The lift of
$\lambda$ acts as the identity on $M^*$ by construction. Now
apply Lemma~\ref{hf:embed} and multiply on both sides by $\epsilon$.

\subsection{Passage to derived equivalences}\label{gr:6.6}
To lift a stable equivalence here it is necessary to preserve the action of the units in \eqref{hf:N}. Recall that $D_{\hfsing}(B)$ denotes the singularity category of $B$. By~\cite[Theorem~2.1]{hfRickard}, for a self-injective algebra this quotient is equivalent to the stable module category, with $[1]$ corresponding to $\Omega^{-1}$.

\begin{lemma}\label{hf:simples}
Let $U',V'$ be crossed products over the $p'$-group $\Gamma$ with
indecomposable nonsemisimple symmetric identity components $A_0,B_0$, respectively, and let $Z$ be a bounded complex of graded $(U',V')$-bimodules with $Z_1$ termwise projective on each side. Suppose that $Z_1$ and its $k$-dual have
the following property. Their tensor products satisfy
\[
 Z_1\otimes_{B_0} Z_1^\vee\simeq A_0,\qquad Z_1^\vee\otimes_{A_0} Z_1\simeq B_0
\]
in the singularity categories of the respective enveloping algebras.
Suppose further that there is an integer $s$ such that the stable equivalence induced by $Z_1[s]$ takes each simple $B_0$-module to a simple $A_0$-module. Then there is a graded bimodule $M'$ inducing a graded Morita equivalence such that $M'_1$ is isomorphic, up to shift, to $Z_1$ in
\[
 D_{\hfsing}(\Delta),\qquad
 \Delta=\bigoplus_{g\in\Gamma}U'_g\otimes_k(V'_{g^{-1}})^{\hfop}.
\]
\end{lemma}

\begin{proof}
The crossed product $\Delta$ over $\Delta_1=A_0\otimes_k B_0^{\hfop}$ is
self-injective. Projection onto degree $1$ gives a nondegenerate
associative pairing by composition with a Frobenius functional of
$\Delta_1$. By~\eqref{eq:crossedrad}, restriction to $\Delta_1$
preserves projective covers and injective envelopes.

Take a minimal projective resolution of $Z_1$ over $\Delta$, bounded
above. In an exact degree far enough to the left take the cokernel
of the incoming differential. It represents $Z_1$ up to shift
modulo perfect complexes and is projective over $A_0$ and $B_0$
separately, since $Z_1$ is perfect on each side. By minimality it embeds in the radical of
the next projective and has no $\Delta_1$-projective summand, since such a summand would split off there. Take successive syzygies or cosyzygies over $\Delta$ until the resulting bimodule represents $Z_1[s]$ in $D_{\hfsing}(\Delta)$. The defining sequences split on each side and the middle terms are projective over $\Delta_1$. Thus tensoring with a module gives the corresponding shift in the stable category. Minimal projective covers and injective hulls remain minimal over $\Delta_1$, so no nonzero summand is projective as a bimodule.

The resulting bimodule and its dual induce a stable equivalence of
Morita type on the identity components. Indeed, the opposite shifts cancel in the two tensor products, which are well defined modulo perfect complexes by projectivity on each side. Thus the products are stably isomorphic to the regular bimodules. Since these are indecomposable and nonprojective, Krull--Schmidt gives the regular bimodules up to projective summands.

Let $M$ be the resulting $(A_0,B_0)$-bimodule. Both algebras are indecomposable, nonsemisimple and self-injective, and their semisimple quotients are separable since $k$ is algebraically closed. By~\cite[Theorem~2.1(i)]{hfLinck}, the indecomposable nonprojective summands of $M$ are isomorphic. Since $M$ has no projective summand, it is a sum of copies of a single indecomposable bimodule. There is only one copy, since the stable image of any simple module has endomorphism ring $k$. By~\cite[Theorem~2.1(ii)]{hfLinck}, $M\otimes_{B_0}S$ is indecomposable and nonprojective for each simple $B_0$-module $S$. By the choice of shift it is isomorphic in the stable category to a simple module and hence is simple by Krull--Schmidt. By~\cite[Theorem~2.1(iii)]{hfLinck}, $M$ induces a Morita equivalence. Inducing from
$\Delta$ to $U'\otimes (V')^{\hfop}$ gives the graded Morita
equivalence, as in the induction argument of
Lemma~\ref{lem:coherence}. Indeed the induced bimodule is projective on each side by induction from degree $1$. Evaluation and co-evaluation with its left dual are the Morita isomorphisms in degree $1$ and hence are isomorphisms in every degree by multiplication by homogeneous units.
\end{proof}

The next step requires the compatibility of Lemma~\ref{hf:simples} with the action of the homogeneous units modulo perfect complexes. For units $a\in\mathcal{C}(U')_g$ and $c\in\mathcal{C}(V')_g$, the map
\begin{equation}\label{hf:action}
                  x\longmapsto axc^{-1}
\end{equation}
on $Z_1$ is $\Delta_1$-linear and natural for $\Delta$-maps. It is thus a
natural endomorphism of restriction to $D_{\hfsing}(\Delta_1)$, since
restriction preserves projectives. Although \eqref{hf:action} need not be $\Delta$-linear, it commutes with shifts. For a tensor product of two complexes of graded bimodules the identity
component is the tensor product of the identity components, by
moving a homogeneous unit between the factors. With the same unit
on the intermediate algebra the two actions compose by tensoring.
Tensoring a perfect bimodule complex with a complex projective on each side preserves perfection over the two outside algebras. Hence equalities of the actions in the singularity category are preserved under composition and cancellation
of graded derived equivalences.

Apply the lemma to the equivalence induced by $N$, with suitable
changes on one side. The algebra $H$ is indecomposable and symmetric.
Indeed $kF\otimes H\simeq W_1=jRj$, where $j$ is a full idempotent of $R$. The
bimodule isomorphism from $W_1$ to its $k$-dual reduces modulo $\hfrad kF$
to the analogous isomorphism for $H$, using $(kF)^*\simeq kF$ as bimodules. Thus $B'$ is symmetric as well.
The algebra $kL$ is indecomposable in the two cases below, and both
algebras are nonsemisimple by the stable equivalence and $Y\ne1$.

\subsection{A nontrivial cyclic hyperfocal subgroup}\label{gr:6.7}
Write $e=|E|$ and $l=|Y|$. Then $e>1$, $l$ is odd and
$l\equiv1\pmod e$. Lift the images of the simple
$H$-modules directly. Let $B=kL$. Choose an $E$-eigenvector in $\hfrad kY$ generating $\hfrad kY/(\hfrad kY)^2$. The corresponding character of $E$ is faithful. The powers of the eigenvector with exponents $0,\ldots,l-1$ form a basis of $kY$, since its image generates the radical modulo its square. Multiplication by this vector carries each $E$-weight to the next under multiplication by the faithful character. These powers and the primitive idempotents of $kE$ give a presentation of $B$ as the path algebra of an oriented cycle with $e$ vertices modulo the paths of length $l$. Number the simple modules modulo $e$ so that the indecomposable module of length $a$ with top $i$ has successive factors $i,\ldots,i+a-1$.
Denote it by $[i,i+a)$, choosing any integer representing $i$.
Since the indecomposable projective and injective modules are
uniserial, these are all the indecomposable modules.

Let $M_i$ be the stable images under $N_1$ of the simple
$H$-modules, with projective summands removed. They are
indecomposable, pairwise orthogonal in the stable category, with
stable endomorphism ring $k$. Their heads are distinct. Indeed a
surjection between two of these uniserial modules with the same head
cannot factor through a projective. Otherwise it lifts to a surjection
onto the projective cover of its target, which would split.
Every simple module occurs as a head. Otherwise
there is a simple $S$ with no nonzero morphism from any $M_i$ to $S$ in the stable category.
By exactness and a composition series, in that category there would be no nonzero morphism to $S$ from the image of any module, contrary to essential
surjectivity. Dually their socles are distinct and exhaust the
simples. These modules may therefore be indexed by their heads. Write
$M_i=[i,i+a_i)$, so that $i\mapsto i+a_i$ is a permutation
modulo $e$.

For modules of lengths $a,b<l$, consider maps sending a generating $E$-eigenvector of the source to the vector in position $z$ of the target, numbered from $0$. The simple factor in position $z$ must be isomorphic to the top of the source. The ranges for $z$ are
\[
 \begin{array}{ll}
  \Hom_B&\max(0,b-a)\le z<b,\\
  \underline{\Hom}_B&\max(0,b-a)\le z<\min(b,l-a).
 \end{array}
\]
The corresponding maps form bases. Indeed the $a$th power of the radical must annihilate the image of the generator. A map factors through a projective precisely when it lifts to the projective cover of the target, of length $l$. Such lifts have images in positions $z\ge l-a$ and give every basis map in this range. In particular $\min(a_i,l-a_i)\le e$, since otherwise positions $0,e$ would give independent stable endomorphisms.

For $a_i<l/2$ take the object $M_i$. For $a_i>l/2$ take
$Y_i[1]$ with $Y_i=\Omega M_i=[i+a_i,i+l)$.
Each represents the required stable image. Within either family
the Hom space between the underlying modules maps isomorphically to the Hom space in the stable category
since their lengths are less than $l/2$. For $a_i<l/2$ and
$a_j>l/2$,
\[
 \operatorname{Ext}^1_B(M_i,Y_j)
      =\underline{\Hom}_B(M_i,M_j)=0,\qquad
 \Hom_B(M_i,Y_j)=0 .
\]
The first equality follows by applying $\Hom_B(M_i,-)$ to the projective cover sequence for $M_j$. For the second vanishing, if a basis map had image of length $t$,
then $i\equiv j+1-t\pmod e$. The map from $M_j$ to $M_i$ at
position $t-1$ would be nonzero stably, since $a_j>a_i$ and
$t\le\min(a_i,l-a_j)$. This proves all the morphism conditions
for a simple-minded collection.

To prove generation, draw the intervals of the modules $M_i$ for $a_i<l/2$ and $Y_j$ for $a_j>l/2$ on the integer line, with all translates by $e$. Their lengths are at most $e$. No two
intervals cross strictly. Within one family a crossing gives a
nonzero map from the interval starting later to the one starting earlier. This also holds if the interval starting later represents a short $M_i$ and the other represents $Y_j$. In the remaining case write the intervals as $[i,c)$ for $M_i$ and $[t,d)$ for $Y_j$, with $i<t<c<d$. Then $M_j=[d-l,t)$ and there is a map $M_i\to M_j$
with image $[i,t)$, since $a_j>a_i$. It is nonzero in the stable category since
$i-(d-l)<l-a_i$. This too is impossible.

Direct each interval from $i+a_i$ to its other end. Short intervals point left and the others point right. Exactly one arrow starts at each integer since $i\mapsto i+a_i$ permutes the residues. Suppose there is a directed cycle, and choose an edge of maximal length in a simple directed cycle. Denote its ends by $a<c$. The rest of the cycle lies in $[a,c]$. In fact, a path passing through an interior vertex cannot leave this interval without a crossing or a repeated vertex. A path with all intermediate vertices outside $[a,c]$ would need an edge longer than $c-a$. If the chosen edge points left, then the next edge points right from $a$ and represents a quotient of the chosen module. If it points right, then the next edge points left from $c$ and represents a submodule. Either case gives a nonzero map from a short $M_i$ to some $Y_j$, even for two opposite arrows on the same interval. This contradiction excludes directed cycles.

Fix an interval $[a,c)$ in this family. By the absence of strict crossings the arrow from any interior integer stays in $[a,c]$. Since there are no directed cycles, each such path reaches $a$ or $c$. The edge joining $a$ and $c$ therefore makes the graph on $[a,c]$ connected. For three distinct integers in $[a,c]$, the short exact sequence obtained by cutting the longest interval at the middle integer shows that any two of the three interval modules generate the third
in the triangulated category. Explicitly, for $u<v<w$ the sequence is
\[
  0\longrightarrow [v,w)\longrightarrow [u,w)
       \longrightarrow [u,v)\longrightarrow 0 .
\]
All these lengths are at most $e<l$. Applying this observation along paths in the connected graph
shows that the modules generate every simple module in $[a,c)$.
Every residue $i$ is covered, by the short
interval starting at $i$ or by the complementary interval ending
at $i+l$, whose last position $i+l-1$ is congruent to $i$ modulo $e$. This proves generation.

The action of the grading group preserves the collection, since it permutes the stable images, preserves lengths and commutes with projective covers. Apply Lemma~\ref{spthree:kernel} to $N_1$ over the opposite algebras. This gives a two-sided tilting complex $X$ whose isomorphism class is invariant under the action on both algebras and an
isomorphism $f:N_1\to X$ in the singularity category of
$B\otimes H^{\hfop}$.

Now lift $X$ to the algebra $\Delta$ of Lemma~\ref{hf:simples} for $U'=T$ and $V'=\bar W$. Let $m_g\colon{}^gN_1\to N_1$ be the isomorphisms induced by multiplication. Tensoring on the right with the inverse of $X$ expresses the map on endomorphism rings from the derived category to the singularity category as the quotient of $\Zent(B)$ by the maps of the regular bimodule factoring through projectives. Since this bimodule is nonprojective and $\Zent(B)$ is local, the kernel $I$ lies in the radical and units lift. Choose isomorphisms $q_g\colon{}^gX\to X$ with $q_1=1$ and for $g\ne1$ postcompose each with a lift of $fm_g(q_g\,{}^gf)^{-1}$. Then $q_g\,{}^gf=fm_g$ in the singularity category. The elements $q_g\,{}^gq_h\,q_{gh}^{-1}$ lie in $1+I$. Conjugation by the $q_g$ after applying the functor ${}^g(-)$ gives an action on $\Zent(B)$ since this algebra is commutative. It preserves $I$. If the discrepancies lie in $1+I^j$, their images in $I^j/I^{j+1}$ form a $2$-cocycle. This cocycle is a coboundary by averaging over $\Gamma$. Correct the $q_g$ by elements of $1+I^j$ to make the discrepancies lie in $1+I^{j+1}$ without changing the maps in the singularity category. Since $I$ is nilpotent this gives the equations of Lemma~\ref{lem:coherence}. The proof of that lemma applies here as well. Both crossed products are Frobenius by projection onto degree $1$, as for $\Delta$ in Lemma~\ref{hf:simples}. This suffices in the duality argument since for a Frobenius algebra $T$, $T\simeq T^*$ as left $T$-modules, and the dual of a projective right $\bar W$-module is projective on the left. This gives
a graded derived equivalence. In the singularity category the map $x\mapsto\bar w_g x\bar z_g^{-1}$ is the composite of $x\mapsto(\bar w_g\otimes(\bar z_g^{-1})^{\hfop})\otimes x$ with $q_g$ on $X$, or with $m_g$ on $N_1$. The map into the tensor product is natural over $B\otimes H^{\hfop}$ since the two units centralise the respective identity components. Thus $q_g\,{}^gf=fm_g$ gives the required commutation with $f$.
Hence the action for $\bar w_g,\bar z_g$ is the identity there
by~\eqref{hf:N}.

\subsection{A hyperfocal subgroup isomorphic to the Klein four group}\label{gr:6.8}
Suppose that $Y$ is a Klein four group. Then $L\simeq \mathfrak{A}_4$. The choice $M=k$ gives $\epsilon=1$ since
$H^Y$ is local. Thus $B'=H$ and the identity component of $N$
induces restriction from $H$ to $B=kL$ along the embedding in Lemma~\ref{hf:embed}.
It remains to determine the images of the simples under this functor.

Write $S_1,S_2,S_3$ for the three simple $B$-modules in some order.
Each is one-dimensional. The projective cover of $S_i$ has top and
socle $S_i$ and middle layer $S_j\oplus S_l$ for the two other
indices $j,l$. Indeed $J(B)=J(kY)B$ and $E$ acts on the first
radical layer of $kY$ by the two nontrivial characters, and on the
square by the determinant, which is trivial. In particular the quiver is connected, so $B$ is indecomposable. Every indecomposable
nonprojective $B$-module is annihilated by $J(B)^2$. Otherwise a
map from an indecomposable projective would be nonzero on its
simple socle and hence a split monomorphism. Thus for a nonsimple
such module its radical equals its socle, since any simple submodule
outside the radical would split off.

Some simple $H$-module has odd dimension. Indeed, $H=B\oplus Z$ with $Z$ free over $k[Y\times Y]$, whence $\dim H\equiv12\pmod {16}$. Every projective $H$-module restricts to a free $kY$-module. If all simples had
even dimension, the decomposition of the regular module into their
projective covers would give $8\mid\dim H$, a contradiction. Restriction and removal of projective summands give an
indecomposable of odd dimension. If it is nonsimple, let its head
and socle have dimensions $s$ and $t$. Its dimension is $s+t$.
The dimensions of its syzygy and cosyzygy are $4s-(s+t)$ and
$4t-(s+t)$, respectively. Since $s\ne t$, one of these dimensions is smaller and
still odd. The syzygy and cosyzygy remain indecomposable since syzygy is a stable equivalence and the covers and hulls are minimal. Iterating gives a simple. Thus a single shift applied
to all the stable images can make the first image $S_1$.

The other images, represented without projective summands, have
no $S_1$ in their heads or socles. Indeed the images are pairwise
orthogonal in the stable category. A nonzero map from a simple module to a module without projective summands cannot factor through a projective, since that would give a split embedding of the injective hull
into the target. The dual assertion holds for maps to a simple.
The preceding radical description now leaves only $S_2,S_3$ and
the two nonsplit extensions of one by the other. In detail, for a
nonsimple image with $a$ copies of $S_2$ and $b$ copies of $S_3$
in the head, the projective cover modulo its socle and the
$S_1$-part of its radical is the sum of $a$ copies of the extension
with top $S_2$ and $b$ of the extension with top $S_3$.
The remaining kernel is in the semisimple radical and is a coordinate
subspace after changing bases in these two multiplicity spaces.
Indecomposability gives the assertion. A simple and an extension
cannot occur together, again by orthogonality.

There are at most two further images by orthogonality. Suppose that there are fewer than two. Then the basic algebra of
$H$ would have at most two vertices, no loops and at most one
arrow in each direction. To see this, compute $\operatorname{Ext}^1$
using morphisms in the stable category after this shift. For two simples the bounds
follow from the projective layers. For an extension $S_j/S_l$
with top $S_j$ and socle $S_l$, its syzygy is $S_1/S_j$ by the
projective cover. Thus its self-extension group vanishes and its
first extension group with second argument $S_1$ has dimension at
most $1$. In the other direction a map from the radical of the
cover of $S_1$ to $S_j/S_l$ kills its $S_1$-socle and has image
in $S_l$. Hence the dimension is again at most $1$. Such a quiver gives a Nakayama
algebra of finite representation type. This contradicts the stable
equivalence, since the trivial $B$-module has infinitely many
distinct syzygies. Its restriction to $Y$ has unbounded Betti numbers,
since tensoring the minimal resolutions for the two cyclic factors gives a minimal resolution with a free module of rank $n+1$ in degree $n$. A repetition of syzygies over $B$ would give periodicity on restriction to $Y$ modulo projective summands, which contradicts this growth.
Consequently the three images are the three simples, or $S_1$
and the two modules of length $2$ with distinct composition factors $S_2,S_3$. In the first case apply Lemma~\ref{hf:simples} to obtain a graded Morita equivalence. In the second case the two nonsplit extensions are periodic. Indeed the syzygy of the extension $S_j/S_l$ is $S_i/S_j$ for the remaining index $i$, by the description of the projective covers. The module $S_1$ is nonperiodic since its restriction to $Y$ is trivial and has unbounded Betti numbers. As $N$ is graded, the grading group permutes the three stable images. It must therefore fix $S_1$ and its character.

Let $K_0$ be the kernel of the action of $\Lambda$ on $Y$. Then
$\Lambda=E\times K_0$ and $K_0\simeq\Gamma$. In $T$, conjugation
by the chosen lift of $x\in K_0$ fixes $Y$ pointwise and multiplies
the lifts of $a\in E$ by $\chi_x(a)$ for some character $\chi_x$.
On the three simples this acts by translation by $\chi_x$ or its
inverse. Since $S_1$ is fixed, $\chi_x=1$. Multiplication therefore gives an isomorphism
\[
             T=k\mathfrak{A}_4\otimes k_\beta\Gamma,\qquad
             \beta=\alpha|_{K_0\times K_0}.
\]
Moreover $\bar w_g$ belongs to $1\otimes k_\beta\Gamma$ by its degree in $\Lambda$ and the calculation of its coefficient in \eqref{hf:N}.

Tensoring by the inverse character of $S_1$ on the first factor makes $S_1$ the trivial module. Use $\mathfrak{A}_5\cong\mathrm{SL}_2(4)$, with $L$ a point stabiliser in the action of degree $5$. Let $e$ be the principal block of $k\mathfrak{A}_5$. Restriction and induction followed by projection onto
$e$ give inverse stable equivalences of Morita type. Indeed the
other blocks have defect $0$, since the centraliser of each
involution is a Klein four group and the Brauer image of $e$
there has augmentation $1$. In the restriction of $k\mathfrak{A}_5$ as an
$L$-bimodule the double coset outside $L$ has stabiliser of odd
order, hence contributes a projective bimodule. Removing the
defect $0$ summands preserves the stable identity. In the other
order, before multiplication on both sides by $e$, the bimodule is
$k[\mathfrak{A}_5/L]\otimes_k k\mathfrak{A}_5$ with diagonal left action and regular
right action on the second factor. The kernel of the augmentation map
on the permutation module is free over $kY$, since $Y$ fixes one
point and acts regularly on the other four. It is therefore
projective over $k\mathfrak{A}_5$, and its tensor product with $k\mathfrak{A}_5$ is
projective as a bimodule. Multiplication on both sides by $e$ gives the other stable
identity.

The Sylow $2$-subgroup $Y$ is a defect group of $e$ and its normaliser is $L$. The trivial module, the natural module of dimension $2$ and its field conjugate are simple and belong to $e$, since none has dimension divisible by $4$. On the upper triangular matrices over $\mathbb{F}_4$, the natural module has diagonal characters $t\mapsto t$ and $t\mapsto t^{-1}$ on $\mathbb{F}_4^\times$. The extension is nonsplit because $Y$ acts nontrivially. Squaring the entries interchanges the two characters and gives the other nonsplit extension.
Hence composing with induction to $k\mathfrak{A}_5e$ sends the three stable
images to simples after the same shift. Tensor this equivalence
with the regular graded bimodule of $k_\beta\Gamma$ and apply
Lemma~\ref{hf:simples} to the composite. By~\cite[Theorem~3]{Huang} with coefficient ring $k$, the blocks $k\mathfrak{A}_5e$ and $k\mathfrak{A}_4$ are splendidly Rickard equivalent. To obtain an equivalence with $T$, tensor this complex with the regular graded bimodule of $k_\beta\Gamma$.
To check the action, write $\bar w_g=1\otimes d_g$ and use
$1\otimes d_g$ also on the $k\mathfrak{A}_5e$ side. On the identity component
of either tensor product, left and right multiplication by these
units send $v\otimes 1$ to $v\otimes d_g$, whether or not $d_g$ is central in $k_\beta\Gamma$. Tensoring by the inverse character of $S_1$ fixes these units. Thus the action for $1\otimes d_g,\bar z_g$ on the composite with induction is the identity by \eqref{hf:N}. By Lemma~\ref{hf:simples} and naturality of \eqref{hf:action} it remains the identity modulo perfect bimodule complexes. Tensoring with the Rickard complex proves this for $\bar w_g,\bar z_g$ without assuming that the Rickard equivalence induces the inverse of the stable equivalence given by Green correspondence.

\subsection{The action of homogeneous units in the centralisers}\label{gr:6.9}
\begin{proof}[Proof of Theorem~\ref{hf:main}]
Let $X$ be the complex inducing the graded derived equivalence from $\bar W$ to $T$. Suppose first that $Y\ne1$. In the derived category
of $(T_1,\bar W_1)$-bimodules the endomorphism algebra of $X_1$ is
the local algebra $\Zent(T_1)$, by the two-sided tilting identities.
The endomorphism \eqref{hf:action} for $\bar w_g,\bar z_g$ has
$n$-th power equal to the identity. It is scalar since $p\nmid n$ and the units congruent to $1$ modulo the radical have $p$-power order. The scalar is $1$ since the map is the identity in the singularity category and $X_1$ is nonzero there. Otherwise the regular
bimodule of the nonsemisimple symmetric algebra $T_1$ would be
perfect by tensoring with the inverse. Thus
\begin{equation}\label{hf:equal}
        \ell_{\bar w_g}=r_{\bar z_g}\colon X_1\longrightarrow X_g
\end{equation}
in the derived category of $(T_1,\bar W_1)$-bimodules. For $Y=1$ this equality holds after passing to a primitive idempotent of $\bar W_1$ by Lemma~\ref{hf:nil}.

Now apply \eqref{hf:restore}. For homogeneous $a_g\in T_g$, $x_h\in X_h$, $c_t\in\bar W_t$ the two actions on $kF\otimes X$ satisfy
\[
 (r\otimes a_g)(s\otimes x_h)(v\otimes c_t)
       =r\,{}^gs\,{}^{gh}v\otimes a_gx_hc_t\qquad(r,s,v\in kF).
\]
The action of $\Gamma$ on $kF$ gives associativity. When tensoring graded bimodules over the middle algebra use the isomorphism
\[
 (r\otimes x_g)\otimes(s\otimes y_h)
                  \longmapsto r\,{}^gs\otimes(x_g\otimes y_h),
\]
with inverse obtained by inserting $1$ in the second coefficient.
For a middle factor of degree $u$ and coefficient $t$ the two balanced tensors have the same coefficient $r\,{}^gt\,{}^{gu}s$ by \eqref{hf:restore}. Tensoring over $k$ with $kF$ is exact. On graded free modules on either side this construction gives graded free modules over the larger algebra, and it preserves direct summands. Hence it preserves projectivity on each side, and the inverse tensor identities hold also for complexes.

On the identity component of $kF\otimes X$, the automorphism $x\mapsto w_gxz_g^{-1}$ is scalar in the derived category, again by its order and the fact that the endomorphism algebra is local. Indeed this algebra is the centre of $(T_D)_1=kF\otimes T_1$, hence $kF\otimes\Zent(T_1)$, which is local. Since $g$ acts trivially on $F$, the map is $kF$-linear on the complex itself. Each term is free over $kF$. Thus, after restriction to $kF$ and application of $k\otimes^{\mathbf{L}}_{kF}-$, the induced map is the identity by \eqref{hf:equal}. The reduced complex is $X_1$, which has nonzero
cohomology, whence the scalar is $1$.

Finally let $i_f$ denote the primitive idempotent of $kCf$ used to construct $T_D$. The bimodules giving the Morita equivalences for the full idempotents $j$ and $i_f$ carry $z_g$ and $w_g$ to $jz_gj$ and $i_fw_gi_f$, respectively, since the units commute with the identity components. The complex constructed for left modules is a complex of $(V,U)$-bimodules. Taking its inverse gives the order of $U,V$ in \eqref{eq:brauercompat} and yields $\phi(z_g)=w_g=\Br_D(z_g)$. By~\cite[Lemma~2.5]{GradedReduction} the images of the $z_g$ span each homogeneous component of $\overline{\mathcal{C}}(U)$. This proves \eqref{eq:brauercompat}.
\end{proof}
\endgroup

\section{Inertial blocks and applications to linear and unitary groups}\label{two:sec}\label{gr:7}

First consider inertial blocks for arbitrary $p$. Cocone\c{t}, Marcus and Todea~\cite[Theorem~7.8(2)]{ar180909323} attribute the isomorphism of graded algebras to Zhou~\cite[Proposition~3.3]{Zhou16}. Over $k$ remove the matrix factor and construct an isomorphism with a corner of the algebra of the normaliser. The next step is to determine the induced map on the centralisers modulo their graded Jacobson radicals.

\begin{proposition}\label{two:inertial}
Let $b$ be an inertial block of $kG$ with abelian defect group $D$. Then $b$ satisfies \eqref{eq:brauercompat} by means of a graded Morita equivalence. In particular, this conclusion holds for a block $b$ with abelian defect group whenever $G$ is normal in a finite group having a nilpotent block covering $b$.
\end{proposition}

\begin{proof}
Use the notation $A,\Gamma,U,V,R,S$ from Section~\ref{sec:introduction}. Fix a
maximal pair $(D,f)$, set $E=\Norm_G(D,f)/\Cent_G(D)$ and take a
source idempotent $i$ in $R^D$ belonging to the pair.
Use Puig's description~\cite[(2.16.2)]{Puig11} in the form over
$k$ given by Zhou~\cite[pp.~30--31 and (5.4.1)]{Zhou21}. Taking
both groups in that description to be $G$ gives an
isomorphism of $D$-interior algebras
\begin{equation}\label{two:source}
 iRi=T\otimes_k C,\qquad T=\End_k(L),\qquad C=k_\alpha[D\rtimes E],
 \qquad di=\rho(d)\otimes d\quad(d\in D).
\end{equation}
Here $\rho$ is the action on $L$, $T$ is a primitive Dade $D$-algebra
and $\alpha$ is inflated from a $2$-cocycle on $E$ with values in $k^\times$. Thus $T$ is a permutation
module under conjugation by $D$ and $T(D)=k$. If the description
is given over a complete discrete valuation ring in a splitting $p$-modular system, reduce
the isomorphism of interior algebras to $k$. Fixed points commute with reduction
on permutation lattices by orbit sums. In particular the source
idempotent stays primitive since its fixed corner is a quotient of
a local ring, and the same permutation bases compute the Brauer
quotients. If a nilpotent block covers $b$ in a group containing $G$ as a normal subgroup, then $b$ is inertial by~\cite[Corollary~4.3]{Puig11}. In the terminology of~\cite[Section~3.1]{Puig11}, a normal sub-block means a block of the normal subgroup whose product with the covering block is nonzero. Invariance under the larger group is unnecessary. Lifting both idempotents to the same splitting ring preserves their nonzero product.

Write $j=\Br_D(i)$. It is primitive in $k\Cent_G(D)f$. Indeed the
Brauer map on $R^D$ is onto $k\Cent_G(D)b'$ and the corner at $i$
is local. Since $f$ has central defect $D$, the quotient of $k\Cent_G(D)f$ by the ideal generated by $J(kD)$ is a full matrix algebra. The ideal is nilpotent and $j$ has nonzero image. Consequently $j$ is full in $k\Cent_G(D)f$, hence in $S$ by summing the translates of $f$. To prove that $i$ is full in $R$,
choose $x\in R^D$ with $\operatorname{Tr}_D^G(x)=b$, by the
relative trace characterisation of defect groups~\cite[Theorem~6.2.1(i)]{Linck}.
The $\Norm_G(D)$-conjugates of $j$ generate
$k\Cent_G(D)b'$ as an ideal of that algebra, since each
is full in the corresponding block of $k\Cent_G(D)$.
Lifting the coefficients along the Brauer map and using the
same conjugates of $i$, take $y\in (RiR)^D$ with
$\Br_D(y)=\Br_D(x)$. By the double coset formula
$\Br_D(\operatorname{Tr}_D^G(x-y))=0$. The double cosets
outside $\Norm_G(D)$ give traces from proper subgroups of $D$,
and the others give conjugates of $\Br_D(x-y)$.
Thus $\operatorname{Tr}_D^G(y)\in\Zent(R)\cap RiR$ has
nonzero idempotent Brauer image $b'$. It is a unit since
$\Zent(R)$ is local.

Set
\[
                 W=iUi,\qquad B=\Cent_W(T).
\]
Matrix units give a graded isomorphism $W=T\otimes_k B$
by multiplication, with $T$ in degree $1$ and $B_1=C$. Embed $D$ in $B_1$ by $d\mapsto 1\otimes d$ and continue to write $d\mapsto di$ for the diagonal embedding in~\eqref{two:source}.

\smallskip
\noindent\emph{Homogeneous units.}
Let $\Lambda$ be the image of $\Norm_A(D,f)$ in
$\Gamma\times\Aut(D)$, by degree and conjugation. By conjugacy of
maximal pairs $\Lambda$ maps onto $\Gamma$ with kernel $E$. Thus
$\Lambda$ has order prime to $p$. For $\lambda=(g,\theta)\in\Lambda$
there is a unit $u\in W_g$ with
\[
                        u(di)u^{-1}=\theta(d)i.
\]
Indeed, if $a\in\Norm_A(D,f)$ represents $\lambda$, then $i$ and $aia^{-1}$ have conjugate nonzero images in $k\Cent_G(D)f$. They therefore correspond to the same simple module of $R^D$ via the Brauer map. The primitive idempotents thus have conjugate images modulo
$J(R^D)$, so they are conjugate in $R^D$.
Choose $v\in(R^D)^\times$ such that $vai(va)^{-1}=i$ and take $u=ivai$.

The $kD$-module $L$ is indecomposable. Indeed, $T^D$ is a subalgebra
of $(iRi)^D$ with the same identity, so it has no nontrivial idempotents.
Also $p\nmid\dim_k L$ since $(\dim_k L)^2\equiv\dim_k T(D)=1\pmod p$.
Since $J(C)=J(kD)C$, every simple left $T\otimes C$-module restricts along $d\mapsto di$ to a nonzero sum of copies of $L$. The radical equality follows from nilpotence of $J(kD)C$ and semisimplicity of the twisted group algebra of $E$. Applying conjugation by $u$ to such a simple module and using Krull--Schmidt gives a choice of
$t_\theta\in T^\times$ with
\[
               t_\theta\rho(d)t_\theta^{-1}=\rho(\theta(d)).
\]
Choose $t_1=1$. Applying Lemma~\ref{lem:fixedunits} to $\rho(D)$,
rescale each $t_\theta$ to have image $1$ under the homomorphism
there. Indeed, a permutation basis of $T$ has the same fixed elements
under $D$ and $\rho(D)$, so $T(\rho(D))=T(D)=k$. The homomorphism
restricts to the identity on scalars.
This gives
\begin{equation}\label{two:normal}
 \Br_D^T(t_\theta t_\eta t_{\theta\eta}^{-1})=1
\end{equation}
for all automorphisms occurring in $\Lambda$, since the argument
of $\Br_D^T$ centralises $\rho(D)$.

There is a unit of $B_g$ inducing $\theta$ on $D$.
Let $\sigma$ be conjugation by $u$ on $T\otimes C$. There exist
$w\in(T\otimes C)^\times$ and $\psi\in\Aut_k(C)$ such that
\[
      \operatorname{Int}(w)\sigma=\operatorname{Int}(t_\theta)
                                    \otimes\psi .
\]
In fact the images of the matrix units of $T$ under $\sigma$ and
under $\operatorname{Int}(t_\theta)$ are conjugate. Each system
decomposes the regular right module into $\dim_k L$ isomorphic
summands, and corresponding summands are isomorphic by
Krull--Schmidt. Extend an isomorphism on the first summands by
the matrix units to obtain the conjugating unit. Then restrict
to the centraliser of $T$.

The unit $w$ may be chosen to commute with the diagonal image of $D$.
For $d\in D$,
\[
 w(\rho(\theta(d))\otimes\theta(d))
       =(\rho(\theta(d))\otimes\psi(d))w .
\]
Multiply on the left by $\rho(\theta(d))^{-1}\otimes 1$ and apply
the matrix trace on $T$ to the first factor. For $v=(\operatorname{tr}\otimes
1)(w)\in C$, $v\theta(d)=\psi(d)v$. Moreover $v$ is a
unit. Modulo $T\otimes J(C)$ both $d$ and $\psi(d)$ have image $1$. Hence $w$ and its inverse have images in $\End_{kD}(L)\otimes(C/J(C))$. The algebra $\End_{kD}(L)$ is local with residue field $k$, and the trace on it is $\dim_k L$
times the residue map, since every radical element is nilpotent.
Thus the image of $v$ is a nonzero scalar times a unit.
Replacing $w$ by $(1\otimes v^{-1})w$ replaces $\psi$ by
$\operatorname{Int}(v^{-1})\psi$, which acts on $D$ as $\theta$.
The new $w$ commutes with the diagonal image of $D$, and
$(t_\theta^{-1}\otimes 1)wu$ is the desired unit of $B_g$.

Take the group of homogeneous units of $B$ which normalise $D$
and whose degree and automorphism belong to $\Lambda$. The map
to $\Lambda$ is onto by the claim. Its kernel is
$\Cent_C(D)^\times=k^\times(1+I)$, where
$I=\Cent_C(D)\cap J(C)$. To see this, write $C=\bigoplus_{e\in E}kD[e]$
in the twisted group basis. In an element centralising $D$ the
coefficient of $[e]$ for $e\ne1$ is invariant under multiplication
by the nontrivial subgroup $[D,e]$, and therefore has augmentation
$0$. The image of $\Cent_C(D)$ modulo $J(C)$ is precisely $k$.
In particular $I$ is its radical and is invariant under all the
units in question. After dividing out $k^\times$, the extension
splits. Indeed lift a section successively through $1+I^a$,
using the vanishing of the second cohomology of $\Lambda$ on
$I^a/I^{a+1}$ by averaging. Consequently there are units $w_\lambda$
with $w_1=1$ and
\[
 w_{(g,\theta)}d=\theta(d)w_{(g,\theta)},\qquad
 w_\lambda w_\mu=\beta(\lambda,\mu)w_{\lambda\mu},
 \qquad \beta(\lambda,\mu)\in k^\times .
\]
These give a decomposition
\begin{equation}\label{two:basis}
                   B=\bigoplus_{\lambda\in\Lambda} kD w_\lambda .
\end{equation}
In degree $1$ this follows by Nakayama's lemma over $kD$ and a
dimension count. Indeed $w_{(1,e)}[e]^{-1}\in\Cent_C(D)^\times$,
so the images of the $w_{(1,e)}$ form a basis of $C/J(kD)C$.
Multiplication by a unit in each other degree gives the assertion.

\smallskip
\noindent\emph{The corner $jVj$ of the algebra of the normaliser.}
For each automorphism $\theta$ occurring in $\Lambda$, take the
Brauer quotient of $W$ for the action $d\cdot x=\theta(d)xd^{-1}$
using the structural embedding. Denote this space by $W(\theta)$
and write $[x]_\theta$ for the class of a fixed element. Multiplication induces maps $W(\theta)\otimes W(\eta)\to W(\theta\eta)$, making the direct sum a graded algebra. In fact, if $x$ is a relative trace from $Q<D$ for $\theta$ and $y$ is fixed for $\eta$, then $xy$ is a trace from $\eta^{-1}(Q)$ for $\theta\eta$,
by replacing each representative $d$ for $D/Q$ by $\eta^{-1}(d)$
and using $d^{-1}y=y\eta^{-1}(d)^{-1}$. If $y$ is a trace from $Q$ for $\eta$ and $x$ is fixed for $\theta$, then $xy$ is a trace from $Q$.

In $kA$ the Brauer quotient for $\theta$ has basis the elements $a$ satisfying $ada^{-1}=\theta(d)$ for every $d\in D$. The projections are multiplicative by \eqref{hf:twisted}. Since $W=ikAi$, it is the image of the $D$-equivariant projection $x\mapsto ixi$ for each of these actions. The induced projection on the Brauer quotient is $x\mapsto jxj$. The images for distinct $\theta$ have disjoint supports in the group basis. Every $a\in\Norm_A(D)$ with $jaj\ne0$ stabilises $f$ by orthogonality of the blocks of $\Cent_G(D)$. Thus the direct sum of the quotients $W(\theta)$ is $jVj$ as a $\Gamma$-graded algebra.

This gives a graded algebra isomorphism
\begin{equation}\label{two:local}
 B\longrightarrow jVj,\qquad
       xw_\lambda\longmapsto [t_\theta\otimes xw_\lambda]_\theta
       \quad (x\in kD,\ \lambda=(g,\theta)).
\end{equation}
Indeed for type $\eta$ the action on $kD w_\lambda$ is by
multiplication by $\eta(d)\theta(d)^{-1}$, so no basis element
is fixed unless $\eta=\theta$. The action on $T$ is the ordinary
conjugation action after left multiplication by $t_\eta^{-1}$.
Taking products of permutation bases, only the summands of type
$\theta$ contribute, with the one-dimensional quotient of $T$
generated by the class of $t_\theta$. This proves bijectivity.
Multiplicativity follows from~\eqref{two:normal} and the scalar
products of the units $w_\lambda$.

\smallskip
\noindent\emph{Compatibility with the Brauer map.}
A graded Morita equivalence results from passing to $iUi$ and $jVj$ using the full idempotents $i$ and $j$,
removing the matrix algebra $T$ and applying~\eqref{two:local}.
For a full idempotent $i\in R$ choose $a_l,b_l\in R$ with $\sum_l a_l i b_l=b$. The map $z\mapsto izi$ between the graded centralisers has inverse $w\mapsto\sum_l a_l i w i b_l$. Indeed, for $x\in R$, $x\sum_l a_l i w i b_l=\sum_{m,l}a_m i b_m x a_l i w i b_l=\sum_m a_m i w i b_m x$, since $w$ commutes with each $i b_m x a_l i$.
On $Ui$ the two actions from degree $1$ agree by
$zri=ri(izi)$ for $r\in R$. Thus $z\mapsto izi$ is the map induced by
the equivalence in the direction of~\eqref{eq:brauercompat}.
The same computation applies to an idempotent of rank $1$
in $T$ and to the inverse of the corner at $j$.

For a homogeneous
$z\in\mathcal{C}(U)$ write $izi=1\otimes y$ under $W=T\otimes B$.
Since $izi$ centralises $T\otimes C$, $y\in\Cent_B(C)$. By the formula for the centraliser map, $j\phi(z)j$ is the image of $y$ under~\eqref{two:local}. Taking the Brauer quotient of $izi$ for the identity automorphism of $D$ shows that
$j\Br_D(z)j$ is the image of the sum of the terms of $y$ with
$\theta=1$ in~\eqref{two:basis}. Each coefficient of $y$ at a
term with $\theta\ne1$ belongs to $J(kD)$, by the same orbit
calculation as for $\Cent_C(D)$. Hence the two images agree
modulo the image of $J(kD)B$, a nilpotent graded ideal by
\eqref{two:basis}. The intersection of this ideal with the graded
centraliser is nilpotent, and both images belong to the centraliser.
Indeed $z$ is fixed under conjugation by $\Norm_G(D)$, as $z=bz=zb$
and $z$ commutes with $R$. Hence $\Br_D(z)$ commutes with $S$.
Thus their difference belongs to the graded radical of the centraliser.
The isomorphisms between the graded centralisers induced by the full
idempotents preserve the graded Jacobson radicals. Hence $\overline\phi=\overline{\Br}_D$,
as required.
\end{proof}

\begin{corollary}\label{two:typea}
Let $q$ be an odd prime power, let $G_0=\mathrm{SL}_n(q)$ or $\mathrm{SU}_n(q)$
with nonabelian simple central quotient and let $G=G_0/Z$ for
$Z\le\Zent(G_0)$. Suppose that $b$ is a $2$-block of $G$ with abelian defect group $D$. Then $b$ satisfies~\eqref{eq:brauercompat}. If the block of $G_0$ whose idempotent maps to $b$ has abelian defect groups, then one may take a graded Morita equivalence.
\end{corollary}

\begin{proof}
Write $Z=Z_2\times Z_o$, where $Z_2$ is the Sylow $2$-subgroup of $Z$. Let $b_0$ be the block of $G_0$ whose idempotent maps to $b$. It corresponds to the trivial character of $Z_o$ and is unique by the block bijection for the quotient by $Z_2$. A defect group $P$ of $b_0$ satisfies $Z_2\le P$ and $P/Z_2\cong D$, since quotienting by the central subgroup of
odd order preserves the defect groups for the trivial central character. The argument follows the proof of~\cite[Theorem~6.1]{ar13055778}.

Suppose first that the connected centraliser of a semisimple $2'$-element associated with $b_0$ is a torus. By~\cite[Lemma~4.2]{ar13055778} there is a finite group containing $G_0$ as a normal subgroup, with $\Zent(G_0)$ central, and having a nilpotent block covering $b_0$. On passing to the quotient by $Z_2$, the image of the covering block is nilpotent by~\cite[Proposition~2.1]{ar13055778}. The images of the two block idempotents have nonzero product, since their product is a nonzero idempotent and the kernel of the projection of group algebras over $k$ is nilpotent.
The central idempotent for the trivial character of $Z_o$ acts as the identity on the image of $b_0$, hence also on the covering block. Multiplication by this idempotent gives an isomorphism from the group algebra of the quotient by $Z_o$ onto the corresponding ideal. The isomorphism preserves covering and nilpotence. Indeed, the inverse image of each $2$-subgroup of the quotient has a unique Sylow $2$-subgroup, and an element centralising this Sylow subgroup modulo $Z_o$ centralises it. Thus the isomorphism restricts to the analogous isomorphisms for the centralisers and commutes with the Brauer maps. Proposition~\ref{two:inertial} now applies to $G$.

If the connected centraliser is not a torus, apply~\cite[Proposition~5.3]{ar13055778} to the simply connected group of type $\mathsf{A}_{n-1}$ with the given split or unitary Frobenius and central subgroup $Z_2$. By part~(iii), $P\cong Q_8$ and $D\cong C_2\times C_2$. The image of the inertial quotient $E$ in $\Aut(D)$ has odd order. Thus $[D,E]$ is either trivial or equal to $D$, and Theorem~\ref{hf:main} applies. This case cannot occur when $P$ is abelian.
\end{proof}

\section{Induction on the order of a defect group}\label{sec:bounded}\label{gr:8}

Let $k=\overline{\mathbb{F}}_p$ and let $n$ be an integer greater than $1$.
Suppose that~\eqref{eq:strong} holds for all blocks with abelian
defect group of order less than $n$. For every such block
\eqref{eq:brauercompat} holds by Proposition~\ref{prop:graded}.
Taking $A=G$ and comparing the ranks of the
Grothendieck groups shows that the block and its Brauer
correspondent have the same number of simple modules.
Thus the hypothesis $\mathcal{H}_{<n}$ of Appendix~\ref{app:cartan}
holds. The groups in this assertion have arbitrary order.
The equality of the numbers of simple modules also holds after
extending the algebraically closed field. Indeed the semisimple
quotient of each group algebra is a product of split matrix
algebras, and its radical stays nilpotent after scalar extension.
The block idempotents remain primitive since their centres remain
local, and the Brauer maps commute with scalar extension.

\subsection{Simple modules fixed by a cyclic group of automorphisms}\label{gr:8.1}
For an algebra $R$ let $\mathrm{Irr}_k(R)$ be the set of isomorphism classes of simple right $R$-modules. For a block $c$ write $\ell(c)$ for the number of such classes in $c$, and $c'$ for its Brauer correspondent in the normaliser of a defect group.

\begin{lemma}\label{lem:cyclicweights}
Let $G$, $A$, $b$, $R$, $S$ and $\Gamma=A/G$ be as in Section~\ref{sec:introduction}, and suppose that $\Gamma$ is cyclic. Suppose that $\ell(c)=\ell(c')$ for every $G\le H\le A$ and every block $c$ of $H$ covering $b$. Then $\mathrm{Irr}_k(R)$ and $\mathrm{Irr}_k(S)$ are isomorphic as $\Gamma$-sets.
\end{lemma}
\begin{proof}
For $T\le\Gamma$ let $H$ be its inverse image in $A$ and set $U_T=kHb$ and $V_T=k\Norm_H(D)b'$. Every block of $H$ covering $b$ has $D$ as a defect group up to conjugacy. Brauer's first main theorem~\cite[Theorem~6.7.6(i)]{Linck} gives a bijection between these blocks and those of $\Norm_H(D)$ covering $b'$, as in the proof of~\cite[Lemma~2.8]{GradedReduction}. Summing $\ell(c)=\ell(c')$ over the blocks of $H$ covering $b$ gives $\ell(U_T)=\ell(V_T)$, where $\ell$ is extended additively to sums of blocks.

Let $\mathcal{X}=\mathrm{Irr}_k(R)$ and let $T_x$ be the stabiliser in $T$ of $x\in\mathcal{X}$. A representative of $x$ extends to its inertia group. Indeed let $h$ lift a generator of $T_x$ and let $m=|T_x|$.
The $m$th power of an intertwining operator implementing the
action of $h$ differs from the action of $h^m\in G$ by a scalar
by Schur's lemma. The operator can be rescaled to give equality
since $k$ is algebraically closed. Since $p\nmid |T_x|$, tensoring the extension with the linear characters of $T_x$ and inducing to $H$ gives exactly $|T_x|$ simple modules of $U_T$ above the orbit of $x$, up to isomorphism. Each orbit has $|T:T_x|$ elements. Hence
\[
 |T|\ell(U_T)=\sum_{x\in\mathcal{X}}|T_x|^2
               =\sum_{J\le T}a(J)|\mathcal{X}^J|,
\]
where $a(J)$ is the number of ordered pairs of elements generating $J$. The second equality follows by grouping the pairs in $T_x\times T_x$ according to the subgroup they generate. The formula also holds for $S$ and $V_T$. Since $T$ is cyclic, $a(T)>0$, and induction on $|T|$ shows that the two $\Gamma$-sets have equally many $T$-fixed points for each $T$. Subtracting the contributions from proper overgroups of $T$ gives equality of the numbers of points with stabiliser $T$. Each such orbit is isomorphic to $\Gamma/T$, which proves the lemma.
\end{proof}

Appendix~\ref{app:cartan} applies this argument after factoring out a nontrivial central subgroup of the defect group. The bijection on simple modules alone gives no bimodule isomorphisms satisfying Lemma~\ref{lem:coherence}.

The equality $\ell(c)=\ell(c')$ for all blocks $c$ with abelian defect group is stated in~\cite[Corollary~1.2]{AWC}. The equalities needed here have an independent proof below.

\subsection{Elementary divisors of Cartan matrices and automorphisms of blocks}\label{gr:8.2}
This subsection compares two actions on a block of the normaliser of a defect group without assuming equality of the numbers of simple modules for the covering blocks and their Brauer correspondents. The action on the defect group may have a nontrivial kernel.

Let $P$ be a nontrivial abelian $p$-group and $F$ a $p'$-group
acting on $P$. For a $2$-cocycle $\alpha$ of $F$ with values in $k^\times$, write $k_\alpha[P\rtimes F]$ for the twisted group algebra defined by inflation of $\alpha$. In the central extension of $F$ by $k^\times$ defined by $\alpha$, consider a lift of $s\in F$. The element $s$ is \emph{$\alpha$-regular} if this lift commutes with the inverse image of $\Cent_F(s)$. The elementary divisors of the Cartan matrix of $k_\alpha[P\rtimes F]$ are
\begin{equation}\label{eq:classdiv}
            |\Cent_P(s)|,
\end{equation}
one for each conjugacy class of $\alpha$-regular elements $s$ of $F$.
Indeed, the projective covers are induced from the simple $k_\alpha F$-modules. Restricting them to $F$ amounts to tensoring these modules with the permutation module $kP$. Up to a coboundary, $\alpha$ can be realised by a finite central $p'$-extension of $F$. This follows from the exact sequence for the $|F|$th roots of unity, since $|F|$ annihilates the class of $\alpha$. Over the ring of integers of a splitting $p$-adic field the character table of this extension is invertible by
orthogonality, since all centraliser orders are units. Projection onto the chosen central character gives a direct summand.
Evaluation on the chosen lifts of the representatives of the $\alpha$-regular classes
gives integral coordinates on this summand. Indeed the values
on all their other lifts are determined by the central character,
and on a class that is not regular for $\alpha$ they must vanish. In these coordinates
the Cartan transformation is diagonal with entries $|\Cent_P(s)|$.
The determinant is a power of $p$, so this gives the integral
elementary divisors as well.

Suppose henceforth that $P=(C_L)^r$, where $L>1$ is a power of $p$ and $r\ge2$. An element $s\in F$ is a reflection if its fixed space on $\Omega_1(P)$ has codimension $1$. Averaging over $\langle s\rangle$ shows that $\Cent_P(s)$ is a direct summand of $P$. Thus in~\eqref{eq:classdiv} the multiplicity of $|P|$ counts the regular classes acting trivially on $P$, and the multiplicity of $L^{r-1}$ counts the regular classes of reflections.

\begin{lemma}\label{lem:upperdivisors}
Let $b$ be a block of $G$ with defect group $P=(C_L)^r$, where $L>1$ is a power of $p$ and $r\ge2$, let $G\trianglelefteq I$ with $|I:G|$ prime to $p$, and suppose that $b$ is $I$-invariant. Then $|P|$ and $L^{r-1}$ have the same respective multiplicities as elementary divisors of the Cartan matrices of $kIb$ and $k\Norm_I(P)b'$. If for each $b$-Brauer pair $(Q,e)$ with $1\ne Q\le P$ the block $e$ of $\Cent_G(Q)$ satisfies~\eqref{eq:brauercompat}, then the multiplicities agree for all elementary divisors greater than $1$.
\end{lemma}

\begin{proof}
Brauer's first main theorem~\cite[Theorem~6.7.6(i)]{Linck} pairs the blocks covering $b$ with those covering $b'$, since $b$ and $b'$ have the same Brauer image at $P$. The index $|I:G|$ is prime to $p$, so each covering block has defect group conjugate to $P$. The elementary divisor $|P|$ occurs once in each block. For $L^{r-1}$ apply Proposition~\ref{ap:cartan:p:second} of Appendix~\ref{app:cartan} to each pair of blocks. This requires no assumption on $\mathcal{H}_{<|P|}$.

For the last assertion let $c$ be one of the covering blocks and let
$(Q,d)$ be the subpair at $1\ne Q\le P$ of a fixed maximal
$c$-Brauer pair on $P$. Then $d$ has defect group $P$. Let
\[
 U=\Cent_G(Q),\qquad V=\Cent_I(Q),\qquad Y=\Norm_I(Q,d).
\]
Then $U,V$ are normal in $Y$ and $|Y:U|$ is prime to $p$.
Indeed $|V:U|$ divides $|I:G|$, and $Y/V$ is a group of
automorphisms of $Q$ in the fusion system of $c$, whose defect group is abelian.
Since $cb=c$, $d\Br_Q(b)=d$. Choose a block $e$ of $U$
covered by $d$ under $\Br_Q(b)$. Thus $(Q,e)$ is a $b$-pair.
By the Fong--Reynolds correspondence~\cite[Lemma~2.10]{GradedReduction} $ed$ is a $Y_e$-invariant
block of $V_e$ with a defect group $P_1$ conjugate to $P$ in $V$.
As $e$ is $V_e$-invariant and $|V_e:U|$ is prime to $p$,
$P_1$ is also a defect group of $e$.
Apply~\eqref{eq:brauercompat} for $e$ to the extension $Y_e$ of $U$,
with grading by $Y_e/U$. By~\cite[Lemma~2.9]{GradedReduction} this gives
a $Y_e/V_e$-graded derived equivalence for the block $ed$ of $V_e$,
compatible with the Brauer map. By~\cite[Lemma~2.10]{GradedReduction} there is
such an equivalence for $d$, with grading by $Y/V$.

Conjugating $P_1$ back to $P$ in $V$ does not change the grading.
The identity component induces a derived equivalence between $kVd$ and its Brauer correspondent in $\Norm_V(P)$, invariant under simultaneous conjugation by representatives of $Y/V$. Here $Y=V\Norm_Y(P)$, and $\Norm_Y(P)$ stabilises the correspondent by equivariance of Brauer correspondence. This gives an isomorphism of Grothendieck groups commuting with the actions of $Y/V$. Since the classes of the simple modules form permutation bases, the two actions on these classes have the same permutation character. Only the equality of these
characters is needed here. This gives the conclusion of Lemma~\ref{ap:cartan:l:small} of Appendix~\ref{app:cartan} for each $Q\ne1$. Descending induction on $|Q|$, as in the proof of Theorem~\ref{ap:cartan:t:main}\textup{(1)} there, proves the assertion for $c$. Summing over the covering blocks proves the lemma.
\end{proof}

\begin{proposition}\label{prop:cartanpower}
Let $p$ be odd, let $L>1$ be a power of $p$ and let $r\ge2$. Let $b$ be a block of $G$ with defect group $P=(C_L)^r$, and let $E\le\Aut(P)$ be a $p'$-group. Suppose that $kGb$ is derived equivalent to $A=k[P\rtimes E]$ and that $k\Norm_G(P)b'$ is Morita equivalent to $k_\alpha[P\rtimes E]$ for the same action. Let $W$ be the subgroup of $E$ generated by the reflections in $E$ and let $C$ be the subgroup of scalar automorphisms in $E$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The class of $\alpha$ restricts trivially to $WC$. In particular, if $E=WC$, then there is an $E$-graded isomorphism $k_\alpha[P\rtimes E]\cong A$ restricting to the identity on $kP$.
\item Suppose that there are standard derived equivalences from $kGb$ and $k\Norm_G(P)b'$ to $A$. Let $g\in I/G$ for an extension $I$ as in Lemma~\ref{lem:upperdivisors}. Suppose that under the two equivalences the actions of $g$ are represented, up to isomorphism of two-sided complexes, by automorphisms $\sigma,\tau$ of $A$, respectively, with $\sigma(x)=\tau(x)=x^u$ for all $x\in P$ and some $u\in(\mathbb{Z}/L)^\times$. Suppose also that $\sigma(e)=e$ and $\tau(kP e)=kP e$ for every $e\in E$. Then, up to an inner automorphism, $\tau\sigma^{-1}$ fixes $kP$ pointwise and sends $e$ to $\chi(e)e$ for a linear character $\chi$ of $E$ trivial on $WC$. Thus the two bimodules are isomorphic if $E=WC$. They are also isomorphic for arbitrary $E$ if the hypothesis on Brauer pairs in Lemma~\ref{lem:upperdivisors} holds.
\end{enumerate}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:upperdivisors} with $I=G$ and~\eqref{eq:classdiv},
every reflection in $E$ is regular for $\alpha$. Indeed all reflection classes contribute in the untwisted
algebra, so omission of any one of them would decrease the
multiplicity of $L^{r-1}$. Hence the extension defined by $\alpha$ splits over $W$ by Lemma~\ref{ap:cartan:l:reflect} of Appendix~\ref{app:cartan}. To apply the lemma over $\mathbb{C}$, take a cocycle with values in the $|W|$th roots of unity on $W$ and embed these roots in $\mathbb{C}^\times$. Regularity is unchanged. A cochain whose coboundary is the cocycle over $\mathbb{C}$ takes values in roots of unity of order dividing $|W|^2$, by taking $|W|$th powers. Extending the chosen isomorphism of roots of unity to this order therefore gives a splitting over $k$. The representation of $W$ on $\Omega_1(P)$ is
faithful, since the kernel of reduction is a $p$-group. It lifts
to a complex representation preserving the fixed dimensions, by
the ordinary character correspondence for $p'$-groups and
averaging over each cyclic subgroup. Every lift of a scalar
commutes with the chosen section on $W$, since it commutes with
the lifts of the generating reflections. As $C$ is cyclic, take a
generator $z$ and let $d=|C:C\cap W|$. Rescale its lift so that
its $d$th power equals the specified lift of $z^d$. This extends
the section to $WC$ and proves \textup{(i)}.

When $E=W_0C$ with $W_0=C_d\wr\mathfrak{S}_r$ acting on the coordinates, $W_0\le W$. It suffices to split the extension over $W_0$ and then extend the section to $W_0C$ as above. To construct a section over $W_0$ directly, choose lifts of order $2$ of the adjacent transpositions. Nonadjacent
ones commute by regularity. The cube of the product of two
adjacent lifts is a scalar equal to its inverse by conjugation,
so successive changes of sign make each of these products have cube $1$. This gives
a section on $\mathfrak{S}_r$. For $d>1$ take a lift of order $d$
of the first coordinate rotation and conjugate by this section.
The result depends only on the target coordinate, since the
first rotation is regular. The resulting lifts commute, again
by regularity, giving the required section.

To prove \textup{(ii)}, restrict both actions to $\langle g\rangle$ and write $a=|g|$. For $e\in E$ write $\tau(e)=v_e e$. Then $(v_e)_{e\in E}$ is a $1$-cocycle with values in $(kP)^\times$. Its projection onto $1+J(kP)$ is a coboundary by averaging on the successive radical layers. Thus composing $\tau$ with a suitable inner automorphism induced by a unit of $kP$ gives $v_e=\chi(e)$ for a linear character $\chi$ of $E$. Both $\sigma^a$ and $\tau^a$ are inner. Applying $\tau^a$ to the trivial simple module gives $\chi^a=1$. Moreover, $x\mapsto x^{u^a}$ on $P$ is induced by some $z\in C$. Indeed, in a unit $\sum_{e\in E}v'_e e$
implementing $\sigma^a$, one coefficient $v'_e$ must
be a unit of $kP$, by reduction modulo the augmentation ideal.
Comparing the coefficients in the intertwining relation with each
$x\in P$ gives $e(x)=x^{u^a}$. Thus both $a$th powers equal
$\operatorname{Int}(z)$.

Either crossed product admits a homogeneous unit $t$ of degree $g$ satisfying $t^a=z$. Indeed, inducing the tilting generator gives the corresponding crossed product as an endomorphism algebra, as in the proof of Lemma~\ref{ap:cartan:l:cross} of Appendix~\ref{app:cartan}. Choose a unit of degree $g$ inducing $\sigma$ or $\tau$, respectively. Its $a$th power
is $zv$ for $v\in\Zent(A)^\times$. In the second product, applying
the generating automorphism $\tau$ gives $\chi(z)\tau(v)=v$.
The centre of $A$ is local with residue field $k$, since it is
isomorphic to the centre of the block $kGb$. Reduction modulo
its radical gives $\chi(z)=1$. Thus $\tau(z)=z$. Since
$\sigma(z)=z$ as well, take $h=z$ in
Lemma~\ref{ap:cartan:l:cross} in both cases.

Let
\[
 F=(E\times\langle t\rangle)/\langle(z^{-1},t^a)\rangle,
 \qquad |t|=a|z|,
\]
with $t$ acting on $P$ by $x\mapsto x^u$. Since $p\nmid a|z|$, the group $F$ has order prime to $p$. The crossed product for $\sigma$ is $k[P\rtimes F]$. For $\tau$ the crossed product is a twisted group algebra of $P\rtimes F$ obtained by inflating a $2$-cocycle on $F$. Indeed, on the $kP$-basis $et^i$ with $e\in E$ and $0\le i<a$, only the relation $te=\chi(e)et$ changes.

Apply Lemma~\ref{lem:upperdivisors} to the inverse image of
$\langle g\rangle$. By~\eqref{eq:classdiv} all reflections in
$F$, and all elements acting trivially on $P$, are regular in
the second product. Commuting $t$ with the generating reflections
of $W$ gives $\chi|_W=1$. The abelian subgroup generated in $F$
by $C$ and $t$ has cyclic image on $P$, since $p$ is odd.
Every element of its kernel is regular by the equality of the multiplicities of $|P|$. Hence the kernel lies in the radical of the alternating commutator pairing. This pairing factors through a cyclic group and so is trivial. Commuting $t$ with $C$
gives $\chi|_C=1$.

Finally, under the hypothesis on Brauer pairs,
Lemma~\ref{lem:upperdivisors} gives equal multiplicities for
all elementary divisors greater than $1$, hence equal Cartan
determinants. By Lemma~\ref{ap:cartan:l:det} of
Appendix~\ref{app:cartan}, the lifts of $t$ and $e$ commute for
every $e\in E$. Thus $\chi=1$, proving \textup{(ii)}.
\end{proof}

\subsection{The double covers of four simple groups}\label{sec:doubleorbit}
Let $U$ denote the universal central extension of $S$.
For the simple groups $S$ in the order of the table below the
Sylow $2$-subgroups of $\Zent(U)$ are $C_4\times C_4$ in the
first case and $C_2\times C_2$ in the other three
by~\cite[Tables~6.1.2 and 6.1.3 and Theorem~6.1.4]{GLS98}. Thus $\Zent(U)$ has precisely
three subgroups of index $2$, giving the double covers.
For $H=S.3$ take the extension of $S$
by a cyclic group of order $3$ acting by outer automorphisms in the GAP Character Table Library~\cite{CTblLib}.
Let $V$ denote the double cover in the same library. Use the
following orders $o$ and centraliser orders $c$.
\[
\begin{array}{l|rr}
 S&o&c\\ \midrule
 \mathrm{PSL}_3(4)&4&16\\
 \mathrm{PSU}_6(2)&4&1536\\
 \Omega_8^+(2)&2&46080\\
 {}^2E_6(2)&4&792723456
\end{array}
\]
In $S$ there are three classes of elements of order $o$ with
centraliser of order $c$. If one such class were fixed by $H$,
the centraliser in $H$ of a representative would map onto $H/S$
and would have order $3c$. No element of order $o$ in $H$ has
this centraliser order. Thus the three classes form one orbit.

In $V$ there are precisely two classes of elements of order $o$
with centraliser of order $2c$. The image of such an element in
$S$ has order $o$ or $o/2$. The centraliser of the image acts on
the two lifts, and the stabiliser of either lift has order $c$.
Thus the centraliser in $S$ has order $c$ or $2c$. Of the four
possibilities for the order and the centraliser order, only
$(o,c)$ occurs in $S$. Hence the centraliser fixes both lifts.
Multiplication by the central involution interchanges their two
distinct classes, so exactly one of the three classes in $S$ has
lifts of order $o$ with centraliser of order $2c$.
An automorphism cycling the three classes cannot lift to $V$.
By the universal property its lift to $U$ therefore moves the
kernel defining $V$. The action on the three kernels factors
through $H/S$, so all three are conjugate under $H$.
In particular for $ {}^2E_6(2)$ one double cover suffices in
Section~\ref{e67:sec}. Here $|\Zent(U)|=12$. Intersecting the corresponding three kernels
with the Sylow $2$-subgroup of $\Zent(U)$ gives the same assertion for
the covers $6.{}^2E_6(2)$.

\subsection{Hochschild cohomology and the stable centre}

For a finite-dimensional symmetric $k$-algebra $A$, the stable
centre is the endomorphism algebra of the regular bimodule in
the stable category of $A$-bimodules. It is the quotient of
$\Zent(A)$ by the ideal of endomorphisms which factor through
projective bimodules. This ideal is the projective centre.

\begin{lemma}\label{lem:stablehh}
Let $A,B$ be finite-dimensional symmetric algebras over $k$
and suppose there is a stable equivalence of Morita type or,
more generally, a singular equivalence of Morita type with level
between them. Then there are isomorphisms of the stable centres
and of the Hochschild cohomology groups in positive degrees
which intertwine the actions of $\mathrm{HH}^1(A)$ and
$\mathrm{HH}^1(B)$ on the stable centres by derivations.
\end{lemma}
\begin{proof}
A stable equivalence of Morita type gives the case of level $0$.
By Wang~\cite[Theorem~6.2]{Wang21} the equivalence induces an
isomorphism of Gerstenhaber algebras on Tate--Hochschild cohomology.
The algebras and their enveloping algebras are Noetherian since
they are finite-dimensional. The enveloping algebras are also
symmetric. Thus in positive degrees the comparison map from
ordinary Hochschild cohomology is an isomorphism, by the
description of extensions as stable homomorphisms from syzygies.
In degree $0$ it is the quotient map onto the stable centre.
The comparison preserves the Gerstenhaber bracket
\cite[Introduction and \S3.2]{Wang21}. In degrees $1$ and $0$
the bracket is evaluation of a derivation on a central element.
This proves the assertion about the action.
\end{proof}

\subsection{Projective modules with multiplicity-free characters}

The following calculation for symmetric orders is used in
Sections~\ref{gr:12.16} and~\ref{ff:orders} and for several
sporadic groups.
For a group algebra $\mathcal{O}G$ use the symmetrising form
given by the coefficient of $1$. Over a splitting field of
characteristic $0$ this is the sum of the matrix traces with
coefficients $\chi(1)/|G|$, by the regular character.

\begin{lemma}\label{lem:orderpair}
Let $\mathcal{O}$ be a complete discrete valuation ring with
uniformiser $\pi$, residue field $k$ and fraction field $K$.
Let $\Lambda$ be a symmetric $\mathcal{O}$-order with
$K\otimes_{\mathcal{O}}\Lambda$ split semisimple. Take orthogonal
primitive idempotents $e_i$ giving pairwise nonisomorphic
projectives. Suppose $e_i$ has rank at most $1$ in each matrix
factor, and let $S_i$ be the set of factors in which it has rank
$1$. Suppose the symmetrising form has coefficient $\pi^{-2}u_h$
on the matrix trace in each factor $h$ in the union of the $S_i$,
where $u_h\in\mathcal{O}^\times$. Use bases in which the $e_i$ are
diagonal, and write $L_{ij}=e_i\Lambda e_j$ in the coordinates
on $S_i\cap S_j$. Then
\[
 \sum_{h\in S_i}u_h\in\pi^2\mathcal{O},\qquad
 L_{ii}=\mathcal{O}\mathbf{1}+
 \pi\{y\in\mathcal{O}^{S_i}\mid\sum_{h\in S_i}u_h y_h\in\pi\mathcal{O}\}.
\]
For $i\ne j$ let $\pi^{a_{ij}^h}\mathcal{O}$ be the projection
of $L_{ij}$ at $h$. The intersection of
$L_{ij}$ with the $h$-axis is
$\pi^{2-a_{ji}^h}\mathcal{O}$. In particular
\[
 g_{ij}^h=2-a_{ij}^h-a_{ji}^h\in\{0,1\}.
\]
A coordinate with $g_{ij}^h=0$ is a direct summand.
On the remaining coordinates divide each entry by
$\pi^{a_{ij}^h}$ and take residues, doing the same in the
opposite direction with $i,j$ interchanged. The two resulting
spaces are orthogonal complements for the diagonal form of
weights $\bar u_h$. If there are at most two common factors,
either all $g_{ij}^h$ vanish or there are two factors, both
values are $1$ and each space of residues is a line projecting
onto both coordinates.
\end{lemma}

\begin{proof}
The symmetrising form pairs $L_{ij}$ and $L_{ji}$ perfectly.
Indeed projection by the two idempotents on one side is adjoint
to projection in the opposite order on the other. In particular
pairing $e_i$ with itself gives the assertion about $\sum u_h$.
Every coordinate in $L_{ii}$ is integral over $\mathcal{O}$,
hence belongs to $\mathcal{O}$. The residues agree since
$L_{ii}$ is local and each coordinate induces a surjection
onto $k$. Subtract a lift of the common residue times $e_i$
and pair with $e_i$ to obtain the stated congruence.
The quotient of $\mathcal{O}^{S_i}$ by the indicated lattice has
length $|S_i|$, from $|S_i|-1$ equalities of residues and one
further congruence. The determinant of the pairing on the
coordinate basis has valuation $-2|S_i|$. Thus self-duality
gives the same length for $\mathcal{O}^{S_i}/L_{ii}$, proving equality.

For $i\ne j$ pair a vector supported at $h$ with $L_{ji}$.
Integrality of all the pairings gives exactly the asserted
intersection. It is contained in the projection, so $g_{ij}^h\ge0$.
Every product of an element of $L_{ij}$ with one of $L_{ji}$
is in the radical of $L_{ii}$ since the projectives are
indecomposable and nonisomorphic. Its residues are therefore
zero, giving $a_{ij}^h+a_{ji}^h\ge1$. For $g_{ij}^h=0$ the
intersection equals the projection. After removing these
coordinates and dividing as above, each lattice contains
$\pi$ times the full coordinate lattice and the pairing has
weights $\pi^{-1}u_h$. Perfect duality therefore gives the
assertion about orthogonal complements. Both spaces project
onto every remaining coordinate, which proves the last assertion.
\end{proof}

To apply the lemma to part of a decomposition matrix,
first replace the order by $e\Lambda e$ for $e=\sum_i e_i$.
The same projection argument shows that the restriction of the
symmetrising form is a symmetrising form on $e\Lambda e$.
Thus it suffices to assume the splitting and the conditions on the coefficients
of the traces only on the factors occurring in these columns.
\section{Alternating groups and their covers}\label{alt:section}\label{gr:9}

\begin{proposition}\label{alt:main}
Let $G$ be a quasisimple group with $G/\Zent(G)\cong\mathfrak{A}_n$, where $n\ge5$, and with $\Zent(G)$ cyclic of order prime to $p$. Suppose that $b$ is a block of $kG$ on which $\Zent(G)$ acts faithfully by multiplication. If $b$ has abelian defect group $D$, then $b$ satisfies~\eqref{eq:brauercompat}.
\end{proposition}

If $D=1$, the regular bimodule gives~\eqref{eq:brauercompat}, since $\Br_1$ is the identity. Henceforth assume that $D\ne1$. Let $G\trianglelefteq A$ with $|A:G|$ prime to $p$ and $b$ invariant under $A$. Write $N=\Norm_G(D)$, $W=\Norm_A(D)$ and $\Gamma=A/G=W/N$. Let $b'=\Br_D(b)$ be the Brauer correspondent in $kN$. For $p$ odd use the grading by sign on the group algebras of $\mathfrak{S}_n$ and its double cover. When $n=6$ and $p=3$ the outer automorphism group is a Klein four group. In this case construct the diagonal action for $A$ and check compatibility with the Brauer map directly.

\subsection{The diagonal subalgebra and restriction}\label{alt:diagonal}\label{gr:9.1}

For finite-dimensional crossed products $U,V$ graded by a finite group $F$ let
\[
 \Delta(U,V)=\bigoplus_{g\in F}U_g\otimes (V_{g^{-1}})^{\mathrm{op}}.
\]
A left module for this algebra is in particular a $(U_1,V_1)$-bimodule.

As in the proof of Lemma~\ref{lem:coherence}, if $X$ is a two-sided tilting complex for $U_1,V_1$ which is a complex of $\Delta(U,V)$-modules by an action extending its bimodule structure, then the induced complex
\[
 (U\otimes V^{\mathrm{op}})\otimes_{\Delta(U,V)} X
\]
induces a graded derived equivalence. Here $(U_g\otimes V_h^{\mathrm{op}})\otimes X$ has degree $gh$.
To see this for arbitrary crossed products, take a projective
$\Delta(U,V)$-resolution of $X$ bounded above and truncate it
as in that proof. Induction is exact, since $U\otimes V^{\mathrm{op}}$
is free as a right $\Delta(U,V)$-module by the homogeneous units.
The induced complex $M$ is bounded and projective on either side
in each degree. For $N=\Hom_U^\bullet(M,U)$, both $M\otimes_V N$
and $N\otimes_U M$ compute derived tensor products by projectivity
of $M$ on the respective sides. The identity component of $N$
is the left $U_1$-dual of the identity component of $M$. It is
perfect on either side as the inverse of $X$. Induction from
$V_1$ on the left and $U_1$ on the right therefore gives
perfectness of $N$ on both sides. Evaluation and co-evaluation are
quasi-isomorphisms in group degree $1$ by the tilting identities for $X$,
and hence in every group degree by multiplication by homogeneous units.

Conversely, the identity component of a complex inducing a graded derived equivalence between $U$ and $V$ is a two-sided tilting complex for $U_1,V_1$ by~\cite[Lemma~2.2]{GradedReduction}. Indeed, moving a homogeneous unit between the two factors as in the proof of Lemma~\ref{lem:change} shows that the identity component of the tensor product is obtained by tensoring the identity components over the algebra of degree $1$.

Suppose that $p$ is odd and $G$ is $\mathfrak{A}_n$ or its double cover. Denote by $\widehat G$ the corresponding symmetric group or a Schur double cover of it containing $G$. Suppose that $n\ne6$, that $b,b'$ are invariant under $\widehat G,\Norm_{\widehat G}(D)$ respectively and that there is a derived equivalence
\begin{equation}\label{alt:parity}
 k\widehat G b\ \simeq\ k\Norm_{\widehat G}(D)b'
\end{equation}
graded by the sign of a permutation. Then~\eqref{eq:brauercompat} holds. Indeed, $\Out(G)$ embeds in $\Out(\mathfrak{A}_n)$ since an automorphism inducing the identity modulo the centre differs from the identity by a homomorphism $G\to\Zent(G)$, necessarily trivial. Since $\Aut(\mathfrak{A}_n)=\mathfrak{S}_n$ for $n\ne6$, the nonidentity outer class is induced by an odd element $u$ of $\Norm_{\widehat G}(D)$, which exists by conjugacy of defect groups. Multiplication on the left by $ub$ and on the right by $u^{-1}b'$ on the even component of the complex in~\eqref{alt:parity} gives the required isomorphism for simultaneous conjugation. Thus Corollary~\ref{cor:cyclic} applies.

\subsection{Equivalences graded by the sign of a permutation}\label{alt:alternating}\label{gr:9.2}
Let $G=\mathfrak{A}_n$ and suppose that $p$ is odd. A block of $\mathfrak{S}_n$ of weight $d$ covering $b$ has a Sylow $p$-subgroup of $\mathfrak{S}_{pd}$ as a defect group by Chuang and Kessar~\cite[Section~3]{CK02}. Since $|\mathfrak{S}_n:G|=2$, this subgroup may be taken for $D$. For $d\ge p$ it contains $C_p\wr C_p$ on $p^2$ letters, whereas for $0<d<p$ it is generated by $d$ disjoint $p$-cycles. For $0<d<p$ the next step is to change the core while preserving the grading given by sign. Compare Marcus~\cite[Theorem~3.1 and \S\S3.2--3.7]{Marcus04}. The braid relation compares blocks fixed by the sign automorphism. An intermediate block interchanged with another by this automorphism need not itself be graded.

Let $\tau$ denote the automorphism of a symmetric group algebra which multiplies each permutation by its sign.

\begin{lem}\label{lem:alt-fold}
Suppose that $p$ is odd. Let $a,a'$ be two blocks of symmetric groups of the same positive weight, each fixed by $\tau$. Then there is a splendid Rickard complex between them invariant under Frobenius and under twisting both actions by $\tau$.
\end{lem}

\begin{proof}
Use the cyclotomic quiver Hecke algebras of level $1$ and type $\mathsf{A}^{(1)}_{p-1}$, with residues in $\Z/p$, in the degenerate presentation of~\cite[Main Theorem and Section~3]{ar08082032}. Choose the power series over $\FF_p$ as in~\cite[(3.21)--(3.32)]{ar08082032}. On appending a residue the formulae for the dots and crossings in the preceding positions are unchanged. Thus the isomorphisms are compatible with the inclusions of the symmetric group algebras. Distinguish the internal $\Z$-grading from the cohomological degree.

Fix the content outside one or two residues. Use the $2$-category whose objects are the block algebras at the various weights, whose $1$-morphisms are finite dimensional graded bimodules projective on each side and whose $2$-morphisms are bimodule homomorphisms of degree $0$. Grading shifts are allowed. Take induction for $E_i$, so that $E_i$ raises the weight. For content $\beta$ the weight is $\mu=\beta-\Lambda_0$. Write $\mu_i=\langle h_i,\mu\rangle$. With $\langle1\rangle$ lowering the degree of a vector by $1$, restriction $F_i$ from content $\beta+\alpha_i$ to $\beta$ has shift $\langle-1-\mu_i\rangle$. The unit $1_\mu\to F_i E_i1_\mu\langle1+\mu_i\rangle$ and counit $E_i F_i1_{\mu+\alpha_i}\to1_{\mu+\alpha_i}\langle1-(\mu_i+2)\rangle$ are inclusion and multiplication, respectively.

Together with the dots and crossings on successive inductions, these functors and adjunction maps give the action of~\cite[Sections~4.2, 4.4.3 and Theorems~4.11, 4.24]{ar11123619} and~\cite[Theorems~5.1--5.2]{ar11024677}. In the notation of~\cite[\S4.2]{ar11123619}, $E_i$ here corresponds to $F_i$ there, with the sign of the weight reversed. For the diagrammatic presentation with these parameters see~\cite[Main Theorem]{ar150100350}. The relations hold for bimodule maps. Indeed one can evaluate the natural maps on the regular module and use naturality with respect to right multiplication, allowing grading shifts.

The hypotheses of~\cite[Definition~2.8 and Proposition~2.9]{AltCLS} hold. The Cartan submatrix on the chosen residues is nonsingular over $\mathbb{Q}$. Thus the restricted weights distinguish the contents under consideration. There is a residue outside the chosen set even for $p=3$. If it occurs $a_0$ times, the first row and the first column of a partition of this content both have length less than $p(a_0+1)$. Hence only finitely many weights occur. The categories of bimodules are idempotent complete with finite dimensional morphism spaces. The endomorphism algebra of each nonzero identity bimodule is the centre of the corresponding algebra. It has no negative degrees and is $k$ in degree $0$. Indeed the centre consists of symmetric polynomials in the Jucys--Murphy elements by Brundan~\cite[Theorem~1]{Brundan08}. See also~\cite[\S3.1]{ar08082032}. On a residue idempotent each such element is its residue plus a dot of degree $2$. The constant term of a symmetric polynomial is independent of the order of the residues.

Thus by Cautis, Lauda and Sussan~\cite[Proposition~2.9]{AltCLS}
the Rickard complexes of~\cite[(2.29)--(2.31)]{AltCLS} are invertible in the homotopy categories of bimodules and satisfy the braid relations there. For the underlying braid relations over a field of arbitrary
characteristic see also Cautis and Kamnitzer~\cite[\S2.1 and Theorem~6.3]{ar10010619}.
The inverses satisfy the same braid relations. Denote the inverse complex $1_\lambda\tau_i'$ of that reference by $1_\lambda L_i$. For target weight $\lambda$ set $a=\langle h_i,\lambda\rangle$. The term in degree $-j$, $j\ge0$, is
\[
             1_\lambda E_i^{(j+\max(a,0))}
                              F_i^{(j+\max(-a,0))}\langle-j\rangle.
\]
The differential separates one strand from each divided power and applies the counit $E_i F_i\to 1$, as in~\cite[(2.31)]{AltCLS}. This counit is multiplication. The idempotents defining the divided powers and the inclusions are given by the nil Hecke formulae for the residue $i$ and the corresponding maps under adjunction. They are defined over $\FF_p$. After forgetting the internal grading each term is a summand of a tensor product of induction and restriction bimodules for symmetric groups. These tensor products are permutation bimodules since they are obtained by composition of bisets free on each side. Their stabilisers are graphs of isomorphisms of subgroups. Hence the indecomposable summands have vertices of the form $\DD_\varphi Q$ for $p$-subgroups $Q$. Thus each $L_i$ gives a splendid Rickard equivalence invariant under Frobenius.

Forget the internal grading. Since $\tau$ negates the Jucys--Murphy elements, it takes $i$ to $-i$ and the dots $y$ to $-y$. For adjacent equal residues set $D=y_2-y_1$ and let $s$ denote the adjacent transposition. By~\cite[(3.22), (3.27), (3.32)]{ar08082032} the crossing satisfies
\[
                    \psi=(s+1)(1+D)^{-1},
                    \qquad \psi D+D\psi=2.
\]
In the target presentation one therefore has
\begin{equation}\label{eq:alt-cross}
 \tau(\psi)=(-s+1)(1-D)^{-1}=-(1-D)\psi(1-D)^{-1}.
\end{equation}
On words of length $m$ set
\[
 U_m=\sum_{\mathbf{i}}
   \prod_{\substack{a<b_0\le m\\i_a=i_{b_0}}}
        (1-y_{b_0}+y_a)e(\mathbf{i}),\qquad
 \alpha_m(x)=U_m^{-1}\tau(x)U_m .
\]
The dots are nilpotent and hence $U_m$ is a unit. The factor $U_{m-1}^{-1}U_m$ commutes with the subalgebra on the first $m-1$ letters. Indeed its factors are permuted on interchanging adjacent unequal residues in those positions. At adjacent equal residues it is symmetric in the corresponding dots and hence the nil Hecke divided difference vanishes. Thus $\alpha_m$ restricts to $\alpha_{m-1}$. For a crossing of adjacent equal residues the factors of $U_m$ other than $1-D$ are symmetric in those two dots. By~\eqref{eq:alt-cross} the automorphisms $\alpha_m$ negate that crossing as well as the dots and the residues.

Consequently $\alpha_m$ takes the induction and restriction bimodules for $i$ to those for $-i$ and preserves the multiplication and inclusion maps. The idempotents defining divided powers are unchanged since they contain as many dots as nil Hecke crossings. The maps separating off a strand in~\cite[(2.31)]{AltCLS}
are homogeneous nil Hecke maps for one residue or their adjoints.
Taking adjoints uses only the unit and counit just considered. Negating both generators acts as $(-1)^t$ in degree $2t$. Rescaling successive terms removes these signs from the differentials. Since $\alpha_m$ and $\tau$ differ by an inner automorphism for each $m$, twisting both actions by $\tau$ takes $L_i$ to $L_{-i}$. This argument does not require a formula for crossings of distinct residues.

Let $\ell=(p-1)/2$. On the abacus of a core $\rho$
place a bead at each position $\rho_i-i$, $i\ge1$, taking $\rho_i=0$
for $i$ greater than the number of parts. On runner $j$,
$0\le j<p$, the occupied positions are $j+pt$ with $t<c_j$
for an integer $c_j$. Indeed the core has no removable rim
$p$-hook. Thus $\sum_j c_j=0$ by comparison with the empty
partition. Transposition interchanges the beads and gaps and
replaces each position $x$ by $-1-x$. It therefore replaces
$c_j$ by $-c_{p-1-j}$. Moving beads between consecutive positions
shows that $s_i$ for $i\ne0$ interchanges runners $i-1,i$, and
$s_0$ replaces $(c_0,c_{p-1})$ by $(1+c_{p-1},c_0-1)$.
For a block of weight $d$ and core $\rho$,
$\mu=\mu_\rho+d\delta$, where $\mu_\rho$ is the weight for
$\rho$, since each rim $p$-hook contributes one box
of every residue. The reflections fix the imaginary root $\delta$.

For cores fixed by transposition the first $\ell$ entries are arbitrary integers and determine all the others. The words
\[
 s_0,\qquad s_i s_{p-i}\ (1\le i<\ell),\qquad
 s_\ell s_{\ell+1}s_\ell
\]
act respectively by $c_0\mapsto1-c_0$, by consecutive interchanges of these entries, and by changing the sign of the last entry. They generate translations in every coordinate and hence act transitively, including when $p=3$. Negating the residues preserves each corresponding product of the $L_i$ up to homotopy by commutation and the braid relation of length $3$. Since twisting by sign transposes the core, these products connect any two blocks fixed by $\tau$ of the same weight.
\end{proof}

\begin{lemma}\label{alt:fold}
Suppose that $p$ is odd. Then any two blocks of symmetric groups fixed by $\tau$ and of the same positive weight admit a two-sided derived equivalence graded by the sign of a permutation.
\end{lemma}

\begin{proof}
For two blocks $B,C$ fixed by $\tau$ it suffices to find a two-sided tilting complex $K$ isomorphic in the derived category of bimodules to the complex $ {}^\tau K$ obtained by twisting both actions by $\tau$. Indeed, given an isomorphism $q\colon{}^\tau K\to K$, the element $q\,{}^\tau q$ of $\End(K)^\times=\Zent(B)^\times$ is fixed by $z\mapsto q\,{}^\tau z\,q^{-1}$. Choose a square root of its residue in $k$. Since $p$ is odd and the radical is nilpotent, this root lifts uniquely to a square root of $q\,{}^\tau q$, necessarily invariant. Dividing $q$ by this square root gives $q\,{}^\tau q=1$. Splitting the idempotent and truncating as in the proof of Lemma~\ref{lem:coherence} for $(B\otimes C^{\mathrm{op}})\rtimes\langle\tau\rangle$ gives a bounded representative projective on both sides with an involution commuting with the differential. Its two eigenspaces give the required grading. In fact, if
$\epsilon$ denotes this involution, then
$\epsilon(bxc)=\tau(b)\epsilon(x)\tau(c)$ for $b\in B$ and $c\in C$,
so a homogeneous multiplier changes the eigenvalue by its sign. The adjoint is given by tensoring with the dual complex with the dual grading, and the two adjunction maps have degree $0$.

By Lemma~\ref{lem:alt-fold} $K$ may be taken to be the splendid
Rickard complex constructed there. The homotopy equivalence
$ {}^\tau K\hs K$ gives the required isomorphism in the
derived category of bimodules.
\end{proof}

Apply Lemma~\ref{alt:fold} to prove~\eqref{alt:parity} for $G=\mathfrak{A}_n$. Write $r=n-pd$. Multiplication by a generator of $\mathbb{F}_p^\times$ on one $p$-set gives an odd permutation normalising $D$. It acts trivially on the $\mathfrak{A}_r$ factor of $\Cent_{\mathfrak{A}_n}(D)=D\times\mathfrak{A}_r$, and $kD$ is local. Hence it fixes every central idempotent of $k\Cent_{\mathfrak{A}_n}(D)$, in particular $\Br_D(b)$. Orthogonality of distinct blocks then forces it to fix $b$. Thus $b$ is central in $k\mathfrak{S}_n$. Let $a$ be a block of $\mathfrak{S}_n$ covering $b$ and $c$ its Brauer correspondent. The sum over the $\tau$-orbit of $a$ belongs to $k\mathfrak{A}_n$ and is fixed by multiplication by $b$. By primitivity, $b=a$ if $\tau(a)=a$ and $b=a+\tau(a)$ otherwise. Applying $\Br_D$, which commutes with $\tau$, gives the corresponding alternatives for $b',c$.

Suppose first that $\tau(a)\ne a$. Then $k\mathfrak{S}_n b\cong k\mathfrak{S}_n a\otimes kC_2$ with the grading on the second factor. On component $i$ the isomorphism sends $x$ to $xa\otimes u^i$, where $u$ generates $C_2$. Projection onto $a$ is bijective on each eigenspace since $\tau$ interchanges the two summands. The analogous isomorphism holds for $b'$ and $c$. Extend the splendid Rickard equivalence of Chuang and
Rouquier~\cite[Theorem~7.6]{ar0407205} from $\mathbb{Z}_{(p)}$
to $k$. Indeed the lift of $a$ to a splitting $p$-modular system
has rational coefficients, since ordinary irreducible characters
of symmetric groups are rational-valued. Its coefficients thus
belong to $\mathbb{Z}_{(p)}$. The correspondent reduces to $c$
by the Brauer map. The homotopies in both tensor identities are
preserved by extension of scalars. Tensoring the resulting equivalence between $a$ and $c$ with $kC_2$ gives~\eqref{alt:parity}.

Suppose now that $\tau(a)=a$. Its core $\rho$ is self-conjugate, since tensoring an ordinary character with the sign character transposes its partition. Choose the self-conjugate Rouquier core $\sigma$ with $c_i=(d-1)(i-\ell)$, where $\ell=(p-1)/2$. By Lemma~\ref{alt:fold} there is a graded derived equivalence from $a$ to the block with core $\sigma$ and weight $d$. The Green correspondent induces a Morita equivalence from this block to
\[
     \big(B_0(k\mathfrak{S}_p)^{\otimes d}\rtimes\mathfrak{S}_d\big)
          \otimes C_\sigma ,
\]
where $C_\sigma$ is the block of defect $0$ with core $\sigma$. The algebra $k\Norm_{\mathfrak{S}_n}(D)c$ is
\[
     \big((k\Norm_{\mathfrak{S}_p}(C_p))^{\otimes d}\rtimes\mathfrak{S}_d\big)
          \otimes C_\rho
\]
with $C_\rho$ defined in the same way. For the two descriptions use Chuang and Kessar~\cite[\S3 and proof of Theorem~2 in \S4, in particular Lemma~5 and the construction of $X$ following it]{CK02}. Indeed, consecutive runners of the chosen abacus differ by $d-1$ beads. Adding equally many beads to the top of each runner makes every runner contain at least $d$ beads. The Green correspondent is invariant under twisting both actions by sign. Indeed, restrict the block bimodule on the right to the product of the wreath product subgroup and the symmetric group on the unused letters. The two sign characters agree on this subgroup, and twisting preserves vertices. The assertion follows from uniqueness of the summand with vertex $\Delta D$. Reduction preserves the two tensor identities. For a bimodule in degree $0$ the rescaled involution at the
start of the proof of Lemma~\ref{alt:fold} is an actual module
map from the twist. Its two eigenspaces give a graded Morita
equivalence. Both $C_\rho$ and $C_\sigma$ are graded Morita equivalent to $k$, since the automorphism of a full matrix algebra given by sign is conjugation by a matrix whose square can be scaled to $1$. The two eigenspaces grade its column space. This argument includes the cases of zero or one unused letter.

For the factors on $p$ letters apply Proposition~\ref{prop:cyclicdef} to the principal block of $\mathfrak{A}_p$ with extension $\mathfrak{S}_p$. The principal block of $\mathfrak{S}_p$ is fixed by $\tau$, since both one-dimensional characters have empty core. The algebra of the normaliser is a single block since $C_p$ is normal and self-centralising. The identity component of the graded complex has an action of the diagonal subalgebra. On its $d$th tensor power let $\mathfrak{S}_d$ act diagonally by permuting the factors with the usual signs for complexes. This gives the diagonal action for $C_2^d\rtimes\mathfrak{S}_d$ of Section~\ref{alt:diagonal}. After induction, coarsen the grading by adding the base degrees and the length of the permutation modulo $2$, since interchanging two $p$-sets is odd. This proves~\eqref{alt:parity} for $\mathfrak{A}_n$.

Next construct the graded equivalence for the double cover.

\begin{lemma}\label{alt:spin}
Let $p$ be odd, let $G=2.\mathfrak{A}_n$ and let $b$ be a block of $G$ faithful on $\Zent(G)$ with nontrivial abelian defect group $D$. Then $b$ is $\widehat G$-invariant, $b'$ is $\Norm_{\widehat G}(D)$-invariant and~\eqref{alt:parity} holds.
\end{lemma}

\begin{proof}
Write $z$ for the central involution and grade $k\widehat G(1-z)/2$
by sign. Use Kleshchev and Livesey~\cite[Theorems~5.2.4, 5.2.7,
5.2.8, 5.2.10 and Proposition~5.2.13]{ar220106870} for the spin blocks,
their defect groups and Brauer correspondents.
Let $\rho$ and $d$ be the $\bar p$-core and weight for which $kGb$ is the even part of $B^{\rho,d}$, so that $n=|\rho|+pd$. Since $D\ne1$, $d>0$. Thus $B^{\rho,d}$ and its even part are both blocks. The defect group maps isomorphically to a Sylow $p$-subgroup on $pd$ letters. Thus $d<p$. Take $D$ on $d$ disjoint $p$-sets. The algebra of the Brauer correspondent in $\Norm_{\widehat G}(D)$ and its even part are, respectively,
\[
 b^{\rho,d}=k\Norm_{\widehat G}(D)e_{\rho,0},\qquad kN b',
\]
where $e_{\rho,0}$ is the core idempotent on the unused letters, equal to $(1-z)/2$ for zero or one unused letter. This also proves the invariance assertions.

Write $\widehat\otimes$ for the super tensor product, and let
\[
 E=B^{\varnothing,1},\quad L=b^{\varnothing,1},\quad C=B^{\rho,0},
 \qquad \mathcal{W}(H)=H\wr_s\mathcal{T}_d,
\]
where $\mathcal{T}_d$ is the twisted group superalgebra of $\mathfrak{S}_d$ and $\mathcal{W}(H)$ is the twisted wreath superproduct of~\cite[(5.1.1)--(5.1.2)]{ar220106870}. By~\cite[Proposition~5.2.13]{ar220106870} there is an isomorphism of superalgebras $b^{\rho,d}\cong C\widehat\otimes \mathcal{W}(L)$. First construct a $C_2$-graded derived equivalence between $\mathcal{W}(E)$ and $\mathcal{W}(L)$. Apply Proposition~\ref{prop:cyclicdef} to $E_{\bar0}$ with
the extension from the double cover of $\mathfrak{A}_p$ to the
double cover of $\mathfrak{S}_p$. Its defect group $P$ has order
$p$. By~\cite[Theorems~5.2.7, 5.2.8 and~5.2.10]{ar220106870} the two extended algebras
are $E,L$, with identity components $E_{\bar0},L_{\bar0}$ and grading by sign. Thus the identity component $X$ of the resulting complex has an action of $\Delta(E,L)$. Choose a lift $u$ of multiplication by a generator of $\mathbb{F}_p^\times$ on the $p$ letters. This lift is odd and normalises $P$, the unique Sylow $p$-subgroup in the inverse image of the translation subgroup. Multiplication by the respective block idempotents gives odd units $u_E$ in $E$ and $u_L$ in $L$. The extension of $X$ to $\Delta(E,L)$ is also the conclusion of~\cite[Lemma~5.2.19]{ar220106870}.

For $H=E,L$ use the finer crossed product grading of $\mathcal{W}(H)$ by
$F=C_2^d\rtimes\mathfrak{S}_d$ with identity component
$H_{\bar0}^{\otimes d}$. Use the copies of $u_H$ in the base
and the odd lifts $t_i$ of the adjacent transpositions in $\mathcal{T}_d$.
On the total complex $X^{\otimes d}$ let
$u_E\otimes(u_L^{-1})^{\mathrm{op}}$ act in the corresponding factor.
Let $t_i\otimes(t_i^{-1})^{\mathrm{op}}$ interchange the factors
in positions $i,i+1$ with coefficient $(-1)^{ac}$ in cohomological
degrees $a,c$.

These are chain maps. In the diagonal algebra the sign from the
super tensor product cancels that from the opposite superalgebra,
since the parities on the two sides of each diagonal tensor agree.
Explicitly, in the product of $a\otimes b^{\mathrm{op}}$ and
$c\otimes d^{\mathrm{op}}$ the exponent of the sign is
$|b|\,|c|+|b|\,|d|$, which is even since $|c|=|d|$.
Ordinary tensor products and opposite algebras may thus be used
as in Section~\ref{alt:diagonal}. Conjugation by $t_i$ interchanges
positions $i,i+1$ on tensors of even elements. By~\cite[(5.1.2)]{ar220106870}
it takes the copy of $u_H$ in either of these positions to the
other copy and negates the copies elsewhere. These signs cancel
in the diagonal action, as do the signs from interchanging odd
units in different positions and the scalar factors in products of
the $t_i$. The square of each base operator acts in its factor by
$u_E^2\otimes(u_L^{-2})^{\mathrm{op}}$. This proves the relations for
the diagonal action in~\cite[(5.1.12)--(5.1.15)]{ar220106870}.
Inducing from the diagonal subalgebra as in Section~\ref{alt:diagonal}
gives the $F$-graded equivalence. Coarsen the grading along
\[
  F\longrightarrow C_2,\qquad
  (v,w)\longmapsto \sum_i v_i+\ell(w)\pmod 2 .
\]
This homomorphism gives the grading by sign, since interchanging two $p$-sets interchanges $p$ pairs of letters. The tensor identities still hold on taking sums of components. Tensoring externally with the regular superbimodule $C$ also preserves them. Indeed, if $X',Y'$ are the complexes to be composed over $H=\mathcal{W}(E)$ or $\mathcal{W}(L)$, the isomorphism
\[
 (C\widehat\otimes X')\otimes_{C\widehat\otimes H}(C\widehat\otimes Y')
 \longrightarrow C\widehat\otimes (X'\otimes_H Y')
\]
sends $(a\otimes x)\otimes(b\otimes y)$ to $(-1)^{|x||b|}ab\otimes(x\otimes y)$ for homogeneous elements, where $|x|$ and $|b|$ denote the
parities in the $C_2$-grading. Its inverse inserts $1_C$ in the second factor.

It remains to construct a graded derived equivalence between $B^{\rho,d}$ and $C\widehat\otimes \mathcal{W}(E)$. Let $\epsilon=|\rho|-h(\rho)\pmod 2$, where $h$ counts parts, and let $\mathrm{Cl}_i$ be the Clifford superalgebra of rank $i$, with $\mathrm{Cl}_0=k$. For a core $\nu$ write
$R_\nu=R^{\Lambda_0}_{\mathrm{cont}(\nu)+d\delta}$. By~\cite[(5.4.9)]{ar220106870} there is a Morita superequivalence
\[
 B^{\rho,d}\ \sim\ R_\rho\widehat\otimes \mathrm{Cl}_e,
 \qquad e\in\{0,1\},\qquad e\equiv \epsilon+d\pmod 2 .
\]
Choose a $d$-Rouquier $\bar p$-core $\sigma$ as in~\cite[\S4.1a]{ar220106870}. For example, take the parts $j+ap$ for $1\le j\le(p-1)/2$ and $0\le a<d+(j-1)(d-1)$. No part is divisible by $p$, no two parts sum to $p$ and every part greater than $p$ has its predecessor at distance $p$. The runner lengths start at $d$ and increase by $d-1$. The weights $\Lambda_0-\mathrm{cont}(\nu)-d\delta$ for $\nu=\rho,\sigma$ lie in the same Weyl group orbit by~\cite[Lemma~3.1.39(i)--(ii)]{ar220106870}, since $\delta$ is fixed. Their negatives are therefore in the same orbit in the lowest weight module of lowest weight $-\Lambda_0$. Take the polynomials of~\cite[\S3.1a]{ar220106870}
as the parameters in~\cite[\S16]{ar220314149}, with residue
$0$ odd and the other residues even, and use the undeformed
cyclotomic quotient. For $p=3$ the polynomial at $(0,1)$
is $u^4-v$.
The Rickard complexes of Brundan and Kleshchev~\cite[Theorems~16.2 and~16.3 and the proof of Theorem~16.4]{ar220314149} give a derived superequivalence from $R_\rho\widehat\otimes \mathrm{Cl}_e$ to $R_\sigma\widehat\otimes \mathrm{Cl}_e$. The equivalence is two-sided for the following reason. Induction, restriction and their divided powers are given by tensoring with superbimodules projective on each side. The differentials are even bimodule maps after the indicated shifts. Tensoring with the dual complex over the target algebra gives a right adjoint. Its unit and counit are even bimodule maps and are quasi-isomorphisms on evaluating the adjunction on the regular modules. Thus they give the two inverse identities for superbimodule
complexes, since forgetting the action on one side detects
quasi-isomorphisms. Only the $\mathbb{Z}$-grading is forgotten.

By~\cite[Lemma~5.4.8]{ar220106870}, $R_\sigma$ is Morita
superequivalent to $\mathcal{W}(E)\widehat\otimes\mathrm{Cl}_d$.
As $\mathrm{Cl}_2$ is a matrix superalgebra,
$\mathrm{Cl}_d\widehat\otimes\mathrm{Cl}_e$ is Morita superequivalent
to $\mathrm{Cl}_\epsilon$. The calculation with a primitive even
idempotent in the proof of~\cite[Proposition~5.2.21]{ar220106870}
shows that $C$ is also Morita superequivalent to $\mathrm{Cl}_\epsilon$.
Interchanging the factors with the super sign gives the desired
equivalence with $C\widehat\otimes\mathcal{W}(E)$.
This proves~\eqref{alt:parity}.
\end{proof}

\subsection{The action of automorphisms of $\mathfrak{A}_6$ and its double cover}\label{alt:six}\label{gr:9.3}

\begin{lemma}\label{alt:digit}
Let $q=p^f$. Then the simple $k\mathrm{SL}_2(q)$-modules, up to isomorphism, are
\[
 L_a=\bigotimes_{u=0}^{f-1}(\operatorname{Sym}^{a_u}(k^2))^{(u)},
 \qquad a=\sum_{u=0}^{f-1}a_up^u,\qquad 0\leq a_u<p ,
\]
where $(u)$ denotes the $u$th field twist. The module $L_{q-1}$
is the projective Steinberg module. For each central character the other simple modules with that character form a single block of full defect.
\end{lemma}

\begin{proof}
Let $D$ be the upper unitriangular subgroup. Its element with upper right entry $z$ acts by a polynomial in $z$ of degree at most $a<q$. By uniqueness of the base $p$ expansion, the coefficient of $z^{p^u}$ is the raising operator on factor $u$. Since $a_u<p$, the common kernel of these operators is the highest weight line. This line is fixed by $D$ and so equals $L_a^D$ by interpolation. Every nonzero submodule contains that
line. In the orbit of a highest weight vector under the opposite
unitriangular group, the coefficient at $z^{\sum_u j_up^u}$ for
$0\le j_u\le a_u$ is the corresponding basis vector times
$\prod_u\binom{a_u}{j_u}\ne0$. Interpolation gives all these
vectors, proving simplicity. The characters of the torus on the fixed lines distinguish the modules except for $a=0,q-1$, which have different dimensions. There are exactly $q$ conjugacy classes of $p$-regular elements, one for each trace. Indeed, when the characteristic polynomial has distinct roots, it determines the conjugacy class in the general linear group. The determinant on the centraliser is surjective, by the norm map in the nonsplit case. For a repeated root the only semisimple representative is scalar. Hence Brauer's count of simple modules proves completeness.

The same interpolation applied to a lowest weight vector makes
$L_{q-1}$ cyclic over $kD$. Its dimension is $q$, so its restriction
is regular and it is projective. The torus acts trivially on its
$D$-fixed line. Thus $L_{q-1}$ is a quotient of the permutation
module on the projective line, and by dimensions is the augmentation
submodule, as asserted.

For $a<q-1$ the restriction to $D$ is indecomposable since its fixed space has dimension $1$. Its dimension is less than $q$, so it is nonprojective. Since $D$ is abelian, the indecomposable $kD$-module $L_a|_D$ has a unique vertex. The torus normalises $D$ and its action on $L_a$ carries this vertex to itself. This nonzero additive subgroup of $\mathbb{F}_q$ contains a full
orbit under multiplication by squares. Such an orbit has more
than $q/p-1$ elements, since its length is $q-1$ for $p=2$ and
$(q-1)/2$ otherwise. A proper additive subgroup has at most $q/p-1$
nonzero elements, so the vertex is $D$. By restriction and
the Mackey formula the block has full defect. Finally
$\Cent_{\mathrm{SL}_2(q)}(D)=D\Zent(\mathrm{SL}_2(q))$,
whose group algebra has a local summand for each central character.
Two distinct blocks of full defect over one character would give
two orthogonal nonzero idempotents in that summand under $\Br_D$.
All central characters occur already among $a<q-1$.
\end{proof}

\begin{lemma}\label{alt:induction}
Let $G=\mathrm{SL}_2(q)$, $q=p^f$, with upper unitriangular
subgroup $D$ and $N=\Norm_G(D)$, and let $b$ be a block of $kG$
of full defect with $b'=\Br_D(b)$. For $0\le a\le q-2$ with $L_a$ in $b$,
let $\bar a$ represent $-a$ in this range modulo $q-1$ and let
$T_a$ be the simple $kN$-module on which the torus acts by
$\operatorname{diag}(x,x^{-1})\mapsto x^a$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The idempotent $b'$ is the idempotent in $k\Zent(G)$
corresponding to the central character of $b$ and $bb'=b$. The $(kGb,kNb')$-bimodule
$M=bkGb'$ induces a stable equivalence of Morita type with
inverse its dual.
\item The restriction of $L_a$ to $N$ has socle $T_a$ and head
$T_{\bar a}$. The module $M_a=M\otimes_{kNb'}T_a$ has head $L_a$
and socle $L_{\bar a}$. For $a\ne0$ it is the whole induced
module from $T_a$, and $M_0=L_0$ when $0$ occurs.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\Cent_G(D)=D\Zent(G)$, the summand of $k\Cent_G(D)$
for the central character of $b$ is local. Its nonzero idempotent
$\Br_D(b)$ must be its identity.

The subgroup $N$ stabilises a point on the projective line.
The other double coset gives a projective $(kN,kN)$-bimodule,
since the pointwise stabiliser of two distinct points has order
prime to $p$. By Lemma~\ref{alt:digit}, the only possible
omitted block with this central character is the Steinberg block,
which is projective as a bimodule. Thus $M^\vee\otimes_{kGb}M$
is $kNb'$ plus a projective bimodule by Krull--Schmidt.
In the other direction $kG\otimes_{kN}kG$ is
$k[G/N]\otimes_k kG$ with diagonal left action. The augmentation
splits and its kernel in $k[G/N]$ restricts to the regular module
of $D$, hence is projective. Its tensor product with $kG$
as above is projective as a bimodule. Indeed, for the free left
module $kG$ in place of the kernel, the change of basis
$x\otimes y\mapsto x\otimes x^{-1}y$ for $x,y\in G$ removes
the diagonal left action. Multiplication by $b$ on both sides
gives the other identity.

By the calculation of the $D$-fixed line in
Lemma~\ref{alt:digit}, the socle of $L_a|_N$ is $T_a$.
The head follows by self-duality of $L_a$. Indeed the natural
module is self-dual and each symmetric power used there has
degree less than $p$. The two adjunctions now give the head
and socle of $M_a$. For $a\ne0$ induction of $T_a$ has no
Steinberg quotient, since the torus acts trivially on the $D$-fixed line of the Steinberg
module. Induction of $T_0$ gives
the permutation module on the line, which is the direct sum of the trivial and Steinberg modules.
\end{proof}
\begin{lemma}\label{alt:nine}
Let $p=3$ and let $G=\mathrm{SL}_2(9)$ or $\mathrm{PSL}_2(9)$. Let $b$ be a block of $G$ with a Sylow $3$-subgroup $D$ of $G$ as a defect group. Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{lemma}

\begin{proof}
Take $D$ upper unitriangular. In the special linear group
$N=D\rtimes\mathbb{F}_9^\times$ with $a\in\mathbb{F}_9^\times$
acting by $a^2$. For the projective group factor out
$\{\pm I\}$. In both cases $b'$ is the idempotent of $k\Zent(G)$ corresponding to the central character
of $b$ and $bb'=b$ by Lemma~\ref{alt:induction}, using the
trivial central character for the quotient. Write
\[
 R=kGb,\quad S=kNb',\quad U=kAb,\quad V=kWb'.
\]
The unital map $S\to R$ given by multiplication by $b$ extends by the same formula to a graded map $V\to U$.

Use left modules to construct simple-minded collections for these two blocks. For the projective group it suffices to work in the summand of the group algebra of the special linear group on which $\{\pm I\}$ acts trivially. The quotient map induces isomorphisms of the corresponding block algebras commuting with the map $S\to R$.

Write $T_i$ for the simple $S$-module on which the torus acts by $\operatorname{diag}(a,a^{-1})\mapsto a^i$. Take $0\le i\le7$, with $i$ even for the trivial central character and odd for the other one, and read the indices modulo $8$. For $i=u+3v$ with $0\leq u,v\leq2$ the corresponding simple $R$-modules are
\[
 S_i=\operatorname{Sym}^u(k^2)\otimes
       (\operatorname{Sym}^v(k^2))^{(1)},
\]
where the superscript denotes the field twist. By
Lemma~\ref{alt:digit} the only remaining simple module for
$\mathrm{SL}_2(9)$ is the Steinberg module at $i=8$, of defect $0$.
By Lemma~\ref{alt:induction}, $S_i|_N$ has socle $T_i$ and head
$T_{-i}$. As restriction and passage to the socle commute with
twisting by $W$, and the $T_i$ are pairwise nonisomorphic, $W$
permutes the two sets of simple modules by the same permutation
of the indices. In particular it preserves the subsets defined
by the dimensions of the $S_i$.

By the same lemma the $(R,S)$-bimodule $M=bkGb'$ gives a stable
equivalence of Morita type with inverse its dual. Let
$M_i=M\otimes_S T_i$ and let $P_i,Q_i$ be the respective
projective covers of $S_i,T_i$. Then $M_i$ has head $S_i$ and
socle $S_{-i}$, and $M_0=S_0$ when $0$ occurs.
For $i\ne0$ the module $M_i$ is induced from $T_i$, so Mackey gives
\[
                  M_i|_N=T_i\oplus Q_{-i}.
\]
Indeed the second double coset induces the inverse of the given
character from the torus.

Order the indices as $0,2,4,6$ for the trivial central character and $1,3,5,7$ for the nontrivial central character of $\mathrm{SL}_2(9)$. With rows indexed by $i$, write
$B_{ij}=[S_i|_N:T_j]$, $H_{ij}=[M_i:S_j]$ and $C_{ij}=[P_i:S_j]$.
In the two cases the triples $(B,H,C)$ are
\[
\begin{split}
&\left(
\begin{smallmatrix}1&0&0&0\\1&1&0&1\\0&1&2&1\\1&1&0&1\end{smallmatrix}
\right),\quad
\left(
\begin{smallmatrix}1&0&0&0\\0&1&1&1\\2&0&2&0\\0&1&1&1\end{smallmatrix}
\right),\quad
\left(
\begin{smallmatrix}5&1&4&1\\1&2&2&1\\4&2&5&2\\1&1&2&2\end{smallmatrix}
\right),\\[3pt]
&\left(
\begin{smallmatrix}1&0&0&1\\0&1&1&0\\1&2&2&1\\2&1&1&2\end{smallmatrix}
\right),\quad
\left(
\begin{smallmatrix}1&1&0&1\\1&1&1&0\\1&1&1&0\\1&1&0&1\end{smallmatrix}
\right),\quad
\left(
\begin{smallmatrix}5&4&2&1\\4&5&1&2\\2&1&2&0\\1&2&0&2\end{smallmatrix}
\right).
\end{split}
\]
To compute $B$ count the weights of the torus $i-2x-6y$,
$0\le x\le u$, $0\le y\le v$. The Cartan matrix $C'$ of $S$
has entries $2+\delta_{ij}$ since $D-\{1\}$ consists of two
orbits of length $4$ under the torus. For $i\ne0$ row $i$ of $HB$ is
row $-i$ of $C'$ plus the $i$th unit vector. Subtracting the
head and socle leaves a unique nonnegative solution in each row.
In the even case the remaining row of $HB$ is row $4$ of $B$ for
$i=2,6$ and twice row $0$ for $i=4$. In the odd case it is row
$3$ of $B$ for $i=1,7$ and row $1$ for $i=3,5$. In each case
the zero entries exclude all other decompositions into rows of $B$.
Finally $B^{\mathrm{t}} C=C'H$, by inducing $Q_i$ and using
adjunction. In fact the multiplicity of $P_j$ in $M\otimes_S Q_i$
is $\dim_k\Hom_S(Q_i,S_j|_N)=B_{ji}$, while applying $M\otimes_S-$
to a composition series of $Q_i$ gives row $i$ of $C'H$. In the even case this gives the sum of rows $2,6$
of $C$. Since the diagonal entries are at least $2$ and $C_{26}\ge1$ by $M_2$, this determines rows $2,6$ separately. In the
odd case $C_{17}+C_{57}+2C_{77}=5$ with $C_{17}\ge1$ by $M_1$.
Thus $C_{77}=2$, $C_{57}=0$ and $C_{17}=1$.
By symmetry and the permutation $i\mapsto 3i$ induced by the
field automorphism this gives $C_{55}=2$ and $C_{35}=1$.
Now the entries in columns $5,1,3$ of the first row of
$B^{\mathrm{t}}C=C'H$ give successively $C_{15}=2$,
$C_{11}=5$ and $C_{13}=4$, determining $C$.

Write $A_i=\ker(P_i\to M_i)$ for $i\ne0$. The aim is to construct $W$-invariant simple-minded collections in $\Db(R)$ whose images in the singularity category are the $M_i$. In particular, $A_i[1]\cong M_i$ in that category since $P_i$ is projective.

For the odd indices take
\[
                      M_1,\ M_3,\ A_5[1],\ A_7[1].
\]
The modules $M_i$ have length $3$ and are uniserial since their heads and socles are simple. Each $A_j$, for $j=5,7$, has socle $S_j$, since it is a
nonzero submodule of $P_j$. Subtracting row $j$ of $H$ from row
$j$ of $C$ now gives the layers from top to bottom. Those of $A_5$ and $A_7$ are $S_1/S_5$ and $S_3/S_7$, respectively. Thus in each of the pairs $(M_1,M_3)$ and $(A_5[1],A_7[1])$ the objects are orthogonal and have only scalar endomorphisms. For $i=1,3$ and $j=5,7$,
$\Hom_R(M_i,A_j)=0$ by the layers. Also
$\operatorname{Ext}^1_R(M_i,A_j)=0$. Indeed, adjunction and the Mackey formula for these $i,j$ give $\Hom_R(M_i,M_j)=0$ unless $j=-i$. In that case the space is spanned by the map from the head to the socle. Since $P_j$ is the injective hull of the socle of $M_i$, there is an embedding $M_i\to P_j$ whose composite with $P_j\to M_j$ is nonzero since $A_j$ has length $2$. This proves the vanishing of $\operatorname{Ext}^1_R(M_i,A_j)$. The embedding takes the kernel of the composite, namely the radical of $M_i$, isomorphically onto $A_j$ since both have length $2$. Thus the quotients $M_i/\operatorname{rad}(M_i)$ give $S_1,S_3$. The layers of $A_5,A_7$ then give $S_5,S_7$, proving generation.

For the even indices first take
\[
                    S_0,\ A_2[1],\ A_6[1],\ S_4 .
\]
Here $A_i$ has simple socle $S_i$ and its other factors are
$S_0,S_4$. Thus the shifted objects have scalar endomorphisms
and are mutually orthogonal. For $j=0,4$,
$\Hom_R(S_j,A_i)=\operatorname{Ext}^1_R(S_j,A_i)=0$ by the socles of $P_i$
and $M_i$. Since the only composition factors of $A_i/S_i$ are $S_0,S_4$, the triangulated subcategory generated by the four objects contains $S_i$ for $i=2,6$. This proves generation and hence gives a simple-minded collection. By Rickard~\cite[Theorem~5.1 and Lemma~5.2]{ar0201052}, as in the proof of Lemma~\ref{lem:recognition}, its objects are the simple objects of a heart $\mathcal{H}$ equivalent to the module category of a symmetric algebra under a derived equivalence. The heart is $W$-invariant since it is the extension closure of its simple objects. The original heart and $\mathcal{H}$ agree on the extension closure of $S_0,S_4$. Since all composition factors of $M_4$ are $S_0,S_4$, it belongs to $\mathcal{H}$ and has head and socle $S_4$ there.

The projective cover of $S_4$ in $\mathcal{H}$ is represented by
\[
                     Q=[P_2\oplus P_6\longrightarrow P_4]
\]
in degrees $-1,0$. Choose its components so that the induced maps
$\Hom_R(P_4,A_i)\to\Hom_R(P_i,A_i)$ are nonzero for $i=2,6$.
This is possible since any nonzero image of $P_4$ in $A_i$
contains $S_i$, and $P_i$ is projective. These are isomorphisms of one-dimensional spaces and $\Hom_R(P_{-i},A_i)=0$. Thus the Hom spaces from $Q$ to shifts of the four simple objects vanish except for a one-dimensional space of maps to $S_4$ in degree $0$. Taking a minimal perfect representative under the equivalence defining $\mathcal{H}$ shows that $Q$ is the projective cover of $S_4$.

Let $K$ be the kernel in $\mathcal{H}$ of the projective cover $Q\to M_4$. In the basis of the original simple modules the class $[Q]-[M_4]$ has coordinates $(0,-1,-1,-1)$. Since $[A_i[1]]=-[S_0]-[S_4]-[S_i]$ for $i=2,6$,
$K$ has composition multiplicities $(2,1,1,1)$ in the order $S_0,A_2[1],A_6[1],S_4$. In particular $K\ne0$. Since $Q$ is also the injective hull of $S_4$, the socle of $K$ is $S_4$. Replace $S_4$ by $K[1]$ in the collection. The simple object $S_4$ occurs only once in $K$, so $K[1]$ has only scalar endomorphisms. For every other simple object $Z$ of $\mathcal{H}$,
\[
          \Hom_{\mathcal{H}}(Z,K)=\operatorname{Ext}^1_{\mathcal{H}}(Z,K)=0
\]
by the socles of $Q$ and $M_4$. The quotient $K/S_4$ has only the other three simple objects of $\mathcal{H}$ as composition factors. Thus the new objects generate $S_4$ as well and again form a simple-minded collection. It is $W$-invariant by uniqueness of projective covers, and $K[1]$ maps to $M_4$ in the singularity category since $Q$ is perfect.

Applying Lemma~\ref{spthree:kernel} with $B=S^{\mathrm{op}}$ and $L=R^{\mathrm{op}}$, since the modules here are left modules, gives a two-sided tilting complex $X$ of $(R,S)$-bimodules and an isomorphism $f:M\to X$ in the singularity category of bimodules. Multiplication gives $M$ an action of $\Delta(U,V)$. By the same lemma, $X$ is invariant in the derived category of bimodules under conjugation by each element of $W$ on both groups.

In particular $X$ is invariant as a complex of right $S$-modules
under $W=\Norm_A(D)$. Since $D\ne1$ and $f$ is an
isomorphism in the singularity category of bimodules, Lemma~\ref{ta:stable} gives the required graded
equivalence compatible with the Brauer map.
\end{proof}

\subsection{The remaining primes and covers}\label{gr:9.4}

\begin{proof}[Proof of Proposition~\ref{alt:main}]
For cyclic $D$ apply Proposition~\ref{prop:cyclicdef}. The Schur multiplier of $\mathfrak{A}_n$ has order $2$ for $n\notin\{6,7\}$ and is cyclic of order $6$ for $n=6,7$. This is Schur's theorem~\cite[p.~159]{Schur11}. As $G$ is perfect, its centre is a quotient of the multiplier.

For $n=5,6,7$ compute the second integral homology of the
permutation group with \texttt{AbelianInvariantsMultiplier} in GAP~\cite{GAP}.
The generators are $(1\,2\,i)$, $3\le i\le n$. The elementary divisors are $2$ for $n=5$ and $2,3$ for each of $n=6,7$.
For $n\ge8$ use the presentation on $x_i=(1\,2\,i)$,
$3\le i\le n$, with $x_i^3=(x_ix_j)^2=1$ for $i\ne j$.
Indeed, writing $x=x_n$, the right cosets of the subgroup
on the earlier generators have representatives among
$1,x,x^{-1},x^{-1}x_i$ for $i<n$. For right multiplication by an
earlier generator use $xx_i=x_i^{-1}x^{-1}$,
$x^{-1}x_i^2=x_ix$ and
$x^{-1}x_ix_j=x_j x_i^{-1}x^{-1}x_i$ for distinct $i,j<n$.
For multiplication by $x$ the only further case is
$x^{-1}x_ix=xx_i^{-1}=x_i^{-1}x^{-1}x_i$.
Induction from $n=3$ gives the upper bound $n!/2$ for the order of the group defined by these relations. The permutations generate $\mathfrak{A}_n$ since the subgroup they generate is transitive and contains $\mathfrak{A}_{n-1}$ by induction. This proves the presentation.

In a central extension by $\mathbb{C}^\times$, choose lifts $u_i$ of $x_i$
of order $3$ equivariantly under the alternating group on the
last $n-2$ letters. This is possible by conjugating one lift,
since the point stabiliser $\mathfrak{A}_{n-3}$ is perfect and
hence acts trivially on its fibre. By double transitivity
$(u_i u_j)^2$ is constant for $i\ne j$. Conjugation by
$(1\,2)(3\,4)$ sends the family to the corresponding inverses
up to a common cube root of unity, by equivariance. A common
rescaling by a cube root makes this factor $1$. Hence the
constant equals its inverse, and if it is $1$ the presentation
gives a section. Equivariance leaves only a common cube root as a choice of lifts, and the inverse condition fixes that choice. The resulting sign thus depends only on the extension class and is multiplicative under Baer sum. Since a class with sign $1$ splits, the multiplier has order at most $2$. The double cover
is nonsplit, as the commuting involutions $(1\,2)(3\,4)$ and
$(1\,2)(5\,6)$ have anticommuting lifts in the double cover of $\mathfrak{A}_n$ obtained from the double cover of $\mathfrak{S}_n$.
Indeed, lifts $a,b_1,c_1$ of the three disjoint transpositions
anticommute in the spin algebra by~\cite[(5.1.1)]{ar220106870},
so $(ab_1)(ac_1)=-(ac_1)(ab_1)$.

For $n\ne6$ every automorphism of $\mathfrak{A}_n$ preserves the set of $3$-cycles. Indeed, the conjugacy class of a product of $j$ disjoint $3$-cycles has size
$n!/(3^j j!(n-3j)!)$, distinct from that for $j=1$ when
$j>1$ in these degrees. The classes do not split in $\mathfrak{A}_n$, since the centraliser contains a transposition on unused letters for $j=1$ and an odd permutation interchanging two cycles for $j>1$. For $j>1$ the ratio to the size for $j=1$ increases with $n$ and at $n=3j$ equals $(3j-3)!/(3^{j-1}j!)$. This is $1$ for $j=2$ and greater than $1$ for $j\ge3$. The automorphism thus permutes the cyclic subgroups generated by $3$-cycles, inducing a permutation of the triples. This preserves intersection sizes since cycles with disjoint supports commute and cycles whose supports meet in one point have product of order $5$. Maximal cliques for intersection
of size $2$ are the triples through a pair and the triples in
a set of four points. Indeed, fix two adjacent triples. A third
triple adjacent to both contains their common pair or lies in their
union. A triple containing this pair and a point outside the union
meets any triple in the union omitting one of the pair in just one point.
The sizes $n-2,4$ distinguish the two kinds. The induced
permutation of pairs preserves incidence, so permutes the
points, recovered as cliques of size $n-1>3$ on the pairs.
Since the action of $\mathfrak{A}_n$ on triples is faithful, comparing the conjugation actions shows that the automorphism is induced by this permutation of the points. For $n=6$ the \href{https://brauer.maths.qmul.ac.uk/Atlas/alt/A6/}{\emph{Atlas} entry for $\mathfrak{A}_6$} gives $\mathfrak{A}_6\cong\mathrm{PSL}_2(9)$, $2.\mathfrak{A}_6\cong\mathrm{SL}_2(9)$ and $\Out(\mathfrak{A}_6)\cong C_2\times C_2$.

Suppose that $p=2$. If a block of $\mathfrak{S}_n$ of weight $d$ covers a block of $\mathfrak{A}_n$, its defect group can be taken to be a Sylow $2$-subgroup of $\mathfrak{S}_{2d}$. Its intersection with $\mathfrak{A}_n$ is a defect group of the covered block up to conjugacy, hence is a Sylow $2$-subgroup of $\mathfrak{A}_{2d}$. For the case of positive weight see Fong and Harris~\cite[\S7, pp.~3513--3514, including Lemma~(7A)]{FH97}. For $d=0,1$ the defect group is trivial and for $d=2$ it is a Klein four group. For $d\ge3$ the subgroup $\mathfrak{S}_4$ acting on four letters and multiplying odd permutations by $(5\,6)$ already has nonabelian Sylow $2$-subgroups. The only further possibilities for $G$ are $3.\mathfrak{A}_6$ and $3.\mathfrak{A}_7$. Their Sylow $2$-subgroups map isomorphically onto dihedral groups of order $8$ by the same embedding and the orders $360,2520$ of the simple groups. Thus the only noncyclic abelian defect group is again a Klein four group. Since $\Out(G)$ embeds in the $2$-group $\Out(\mathfrak{A}_n)$, the image of $A/G$ in $\Out(G)$ is trivial. By Corollary~\ref{cor:cyclic} an ordinary two-sided equivalence for blocks with Klein four defect group suffices. This is given by Huang~\cite[Theorem~1]{Huang} with both coefficient rings equal to $k$.

For $n=6,7$ and $p\ge5$, the $p$-part of $|G|$ is at most $p$, also for the central extensions by a cyclic group of order $6$. For $n=6,7$ and $p=3$ only the simple group and its double cover occur. If $n=6$, these are $\mathrm{PSL}_2(9)$ and $\mathrm{SL}_2(9)$, so a noncyclic $D$ is a Sylow $3$-subgroup and Lemma~\ref{alt:nine} applies. In all remaining cases $p$ is odd, $n\ne6$ and the centre has order $1$ or $2$. In the latter case the central involution acts by $-1$ since $b$ is faithful on the centre. The argument in Section~\ref{alt:alternating} for the simple group and Lemma~\ref{alt:spin} for its double cover give the assertion by Section~\ref{alt:diagonal}, also when $n=7$ and $p=3$.
\end{proof}

\section{The filtration and the restrictions to Bruhat strata}\label{sec:mixproof}

Let $\mathbf{H}$ be a connected reductive group over an algebraic
closure of a finite field. Let $F$ be an isogeny of $\mathbf{H}$
of which some positive power is a split Frobenius endomorphism.
This section calculates $\operatorname{RHom}$ from a complex induced from a Levi
subgroup to the cohomology with compact support of a cover of a
Deligne--Lusztig variety for a Borel subgroup. For the cover
use the regular module for the group of rational points of the torus.
Let $p$ be a prime different from the defining prime. In this
section work in the bounded derived category of constructible sheaves over
$k=\overline{\mathbb{F}}_p$ or $k=\overline{\mathbb{Q}}_p$.
The calculation is separate for each field. The proof adapts
the argument of Eteve~\cite[Sections~2.3, 3.3 and~3.5]{ar261116017}
to a Borel subgroup and a parabolic subgroup.
Section~\ref{sec:longest} uses $k=\overline{\mathbb{F}}_p$.
In both sections the statements for finite groups in characteristic
$p$ hold over any algebraically closed field of that characteristic.
Indeed the complexes for the varieties with constant coefficients
extend by change of coefficients. The indecomposable projective
modules of a finite group over $\overline{\mathbb{F}}_p$ remain
indecomposable and give all indecomposable projective modules
after extension of scalars, by passage to the split semisimple
quotient of the group algebra. Derived Hom between bounded complexes
of finite modules commutes with this extension, as one sees by
resolving the first complex by a bounded above complex of finite
projectives.
The two flags need not have the same type. Choose an $F$-stable
Borel pair $(\mathbf{B},\mathbf{T})$ of $\mathbf{H}$ and let
$\mathbf{M}$ be the standard Levi subgroup on $I_0$, with Weyl group
$W_0$. Write $W_H$ for the Weyl group of $\mathbf{H}$ and
$\delta$ for the automorphism of its
Coxeter system induced by $F$. Use the same letter for the
action of $F$ on the real vector space of cocharacters divided
by $Q^{1/a}$, where $F^a$ acts there by $Q$. Choose an inner
product invariant under $W_H$ and $\delta$, which exists by
averaging. Use unit vectors on the root lines, so that
$\delta$ permutes the simple roots in this normalisation even
when it interchanges root lengths. Regard $I_0$ as a set of
these unit vectors. Write $c=v\delta$ with $v\in W_H$. Assume that
\[
             v\delta(I_0)=I_0,\qquad
             F_M=\operatorname{Int}(\dot v)F
\]
on the standard Levi subgroup. A dot denotes a representative
in the normaliser of $\mathbf{T}$, with $\dot 1=1$.
Use the length and Bruhat order
on $W_H\delta$ obtained by removing $\delta$ on the right.
The condition on $I_0$ implies that $v$ has minimal length in
$W_0v\delta(W_0)$. Let $M=\mathbf{M}^{F_M}$, $H=\mathbf{H}^F$
and $\mathbf{P}=\mathbf{M}\mathbf{V}$ be the standard parabolic
subgroup with unipotent radical $\mathbf{V}$. Use the induction
functor
\[
 \begin{gathered}
 Y(\dot v,\mathbf{P})=
 \{g\mathbf{V}\mid g^{-1}F(g)\in\mathbf{V}\dot v F(\mathbf{V})\},\\
 \mathcal{R} X=R\Gamma_c(Y(\dot v,\mathbf{P}),k)
                     \otimes_{kM}^{\mathbf{L}}X .
 \end{gathered}
\]
No shift is made in $\mathcal{R}$. Tate twists are omitted in
isomorphisms of complexes of modules.

The assumption on $F$ has two consequences. First, for
any $g\in\mathbf{H}$ the map $\operatorname{Int}(g)F$ has a power
equal to a split Frobenius endomorphism. Indeed choose $a$ so that
$F^a$ is split and fixes $g$. Then
$gF(g)\cdots F^{a-1}(g)$ belongs to the finite group
$\mathbf{H}^{F^a}$, so its order times $a$ is a suitable exponent.
The exponent $a$ can be enlarged to split the chosen torus and to define all
the chosen root subgroups over the same field. This applies to
$F_M$ on $\mathbf{M}$ and to any composite of $F$ on $\mathbf{T}$
with Weyl group elements on either side, by taking representatives
in the normaliser of $\mathbf{T}$. In particular the differential
at the identity of each such endomorphism is nilpotent. Its Lang
map is therefore \'etale, since at the identity the differential
of the Lang map is the difference of this nilpotent map and the
identity. For an endomorphism $D$ in question the Lang map
$L_D(x)=x^{-1}D(x)$ satisfies $L_D(xh)=h^{-1}L_D(x)D(h)$,
so its differential is invertible at every point.
By Lang's theorem it is a torsor under the finite fixed point group.

Secondly, $F$ induces universal homeomorphisms from the root
subgroups to their images. The same holds for the unipotent
radicals of parabolic subgroups containing $\mathbf{T}$ and for
their intersections. Indeed $F$ is finite, surjective and radicial,
and the intersections are products of the common root subgroups.

\emph{Modules for finite tori.}
Write $\mathbf{B}=\mathbf{T}\mathbf{U}$. Let $\psi$ be a composite
of $F$ on $\mathbf{T}$ with elements of $W_H$ on either side.
Write $\mathcal{X}_\psi$ for the quotient stack of
$\mathbf{U}\backslash\mathbf{H}/\mathbf{U}$ by the action
$g\mapsto tg\psi(t)^{-1}$ of $\mathbf{T}$. Each Bruhat stratum
$y$ is a single orbit. The stabiliser at $\dot y$ maps onto
$\mathbf{T}^{y\psi}$ and the kernel is connected and unipotent.
Indeed $t\mapsto t\,y(\psi(t))^{-1}$ is a separable isogeny,
and the kernel of the projection from the stabiliser to
$\mathbf{T}$ is isomorphic to $\mathbf{U}\cap{}^{\dot y}\mathbf{U}$.
By descent, inflation from the finite quotient is an equivalence
on the derived categories of constructible sheaves. In the
simplicial resolution, the powers of the unipotent kernel have
the ordinary cohomology of a point.
For a finite $k[\mathbf{T}^{y\psi}]$-module $L$ write $D_y(L)$ for
the corresponding local system extended by zero, with shift
$[\ell(y)]$. For the regular module write $D_y$.
If the complexes of morphisms from all $D_y$ to an object $A$ vanish,
then $i_y^! A=0$ for the inclusion $i_y$ of every stratum, by adjunction,
since the regular module is a projective generator. Thus $A=0$.

For the change of the second flag by $z$, use the intermediate
quotient on the right by $\mathbf{U}\cap{}^{\dot z}\mathbf{U}$.
The two maps are induced by $g\mapsto g$ and $g\mapsto g\dot z$.
Write $R_z^!$ for inverse image along the first and direct image
with compact support along the second, with shift $[\ell(z)]$.
The twist becomes $z^{-1}\psi$. Define $L_z^!$ in the same way
using $\mathbf{U}\cap{}^{\dot z^{-1}}\mathbf{U}$ on the left and
$g\mapsto\dot z g$ for the second map. The twist becomes
$\psi z^{-1}$. For ordinary direct image use $R_z^*$ and $L_z^*$.
Both maps in either correspondence are smooth of relative
dimension $\ell(z)$, so $(R_z^!,R_{z^{-1}}^*)$ is an adjoint
pair if $\dot z^{-1}$ is used to represent $z^{-1}$, and likewise on the left.
For reduced products the transforms with compact support compose
by uniqueness of the intermediate flag with the given lift.
Those on the left commute with those on the right by base change,
since the two changes of flag are independent.

These adjoint pairs are inverse equivalences. For $R_s^!$ with
$s$ simple, consider the unit and counit on $\mathbf{H}/\mathbf{U}$,
forgetting the remaining equivariance. This is conservative and
gives the ordinary adjunction there by smooth base change.
The calculation is local over the partial flag variety for
$s=s_\alpha$. By localisation and truncation
it suffices to check these maps on extensions by zero of
simple equivariant local systems on the cells. Each corresponds to a
character of the finite abelian quotient of the stabiliser.
Its order is prime to the defining prime, since this quotient
is a finite subgroup of a torus. The order is also invertible
in $k$, since in characteristic $p$ the multiplicative group
has no element of order $p$. On $\mathbf{H}/\mathbf{U}$ the
resulting sheaf is monodromic for a Kummer local system of
rank $1$ on $\mathbf{T}$. Indeed the local system on the
cell comes from the Lang torsor on the torus coordinate of
$\mathbf{U}\dot y\mathbf{T}\mathbf{U}$. Thus, locally on
$\mathbf{H}/\mathbf{B}$, a section of the projection from
$\mathbf{H}/\mathbf{U}$ gives an exterior product of a complex
on the flags, possibly extended by zero, and this Kummer local system.

Choose a local trivialisation of the $\mathbb{P}^1$-bundle, writing $a,b,d$
for the initial, intermediate and final lines in $\mathbb{P}^1$.
Over $a\ne b$, $b\ne d$ the final lift determines the other
two lifts. Choose local nonzero vectors $v_a,v_b,v_d$ on
the three lines. The initial and final torus coordinates
differ by the simple coroot applied to
\[
                \det(v_d,v_b)/\det(v_a,v_b).
\]
Indeed the consecutive lifts have fixed determinants
with opposite signs for inverse representatives. This calculation
in the simply connected group of rank $1$ maps to the given
group even if the coroot is not primitive. A torus factor in
the representative cancels with the one in its inverse.

Take the direct images over the two projective lines, using
extension by zero at $a=b$ and ordinary derived direct image
at $b=d$, or the reverse for the other composite. Indeed proper
base change allows one to take the inverse image of the first
proper direct image on the second open correspondence. By
composition the second extension can be taken before this
proper direct image, with either convention.
Near $a=b=d$ use coordinates $a,b-a,d-b$. Up to lisse factors
from units, the complex is the exterior product of the initial
complex in $a$ and two Kummer local systems in $b-a$ and $d-b$,
obtained by restriction to the coroot and inversion of one
character. The exterior product formula thus gives the two
extensions separately. This does not require base change for
ordinary direct image along an open immersion across $a=d$.

Take the direct image in $b$ by proper base change. For $a\ne d$
the quotient of determinants maps the complement of the two
points isomorphically onto $\mathbb{G}_{\mathrm{m}}$. If the character on
the coroot is nontrivial, extension by zero agrees with ordinary
derived direct image at both points, and the cohomology with
compact support vanishes. Indeed take the Kummer covering of
degree equal to the order of this character. Its group acts trivially on the cohomology
with compact support of $\mathbb{G}_{\mathrm{m}}$ by translation, and
also on the cohomology of the generic point of the strict
henselisation at either end. This cohomology consists of the constants and the
class in degree $1$ given by a local parameter, up to a Tate
twist. Multiplying the parameter by a root of unity preserves
this class. Thus the nontrivial character contributes neither
at the boundary nor to the direct image.
For the trivial character the direct image is
$R\Gamma_c(\mathbb{A}^1,Rj_*k)$ for $j:\mathbb{G}_{\mathrm{m}}\hookrightarrow\mathbb{A}^1$,
zero by duality and localisation. On $a=d$ the extension by zero
forces zero at $b=a$, by the separate extensions just proved.
The remaining affine line has constant coefficient equal to
the initial one, since the two lifts coincide. The trace
cancels $[2]$ and is independent of the chosen vectors.
Thus either order recovers the initial complex, up to a Tate twist.

Write $D\dashv E$ for the adjunction on $\mathbf{H}/\mathbf{U}$
after forgetting equivariance. It suffices to restrict it to each of the
open sets used above, since both maps in the correspondence are
over the partial flag variety. On such an open set $EDA\hs A$
for every extension $A$ just considered. Thus $A$ belongs to the
essential image of $E$, so the unit at $A$ is a split monomorphism
by a triangle identity. On each stalk the two sides have isomorphic
finite-dimensional cohomology, so the unit is an isomorphism.
Interchanging $ED$ and $DE$ gives a split epimorphism
for the counit and hence an isomorphism. Localisation and truncation
give the result for the bounded derived category. Inversion in $\mathbf{H}$
gives the analogous calculation on the left. Since the transforms
with compact support are equivalences, each left transform
commutes with each right transform, also when either or both
direct images are taken without compact support.

The following bounds concern the strata on which an ordinary stalk can be nonzero.
\[
\begin{array}{c|cc}
 &\text{possible strata}&\text{shift at equality}\\ \hline
 L_x^!D_y(L)& z\ge xy & [\ell(xy)]\\
 R_x^*D_y(L)& z\le yx & [\ell(yx)]
\end{array}
\]
The corresponding bounds hold with left and right interchanged.
At equality the coefficient is obtained via the induced isomorphism
of the finite quotients of the stabilisers, also for the regular
module. For the first bound, a contributing position $z$ requires
$x^{-1}$ to occur in the product of the cells of $y$ and $z^{-1}$.
Successive multiplications by simple reflections give $x^{-1}=yz'$
with $z'\le z^{-1}$. Thus $z\ge xy$. At $\dot x\dot y$ the first
factor of the convolution can be represented by $a\dot x$, where
$\mathbf{U}^-$ is the unipotent radical of the opposite Borel
subgroup and
\[
             a\in \mathbf{U}\cap{}^{\dot x}\mathbf{U}^-
                                 \cap{}^{\dot x\dot y}\mathbf{U} .
\]
Indeed for $a\in\mathbf{U}\cap{}^{\dot x}\mathbf{U}^-$ the
condition on the other factor is
$\dot x^{-1}a^{-1}\dot x\in\mathbf{U}^-\cap\mathbf{B}\,{}^{\dot y}\mathbf{U}$.
Factoring $\via{\dot y}{\mathbf{U}}$ into its positive part followed
by its negative part shows that this intersection is
$\mathbf{U}^-\cap{}^{\dot y}\mathbf{U}$. In particular the torus
coordinate is constant. The intersection defining $a$ is affine
of dimension $(\ell(x)+\ell(y)-\ell(xy))/2$, by counting the
positive roots made negative by $x^{-1}$ and positive by
$(xy)^{-1}$. The trace for this affine space changes
$[\ell(x)+\ell(y)]$ to $[\ell(xy)]$. Conjugation by $\dot x$ gives
the isomorphism $\mathbf{T}^{y\psi}\to\mathbf{T}^{xy\psi x^{-1}}$
between these finite quotients.

For the second bound start on the identity stratum with
twist $y\psi$ and coefficient $L$. Apply $R_y^!$, then the
inverse of $R_{x^{-1}}^!$. Choose a reduced expression
$yx=s_1\cdots s_m$ and let $v_0=1$, $v_i=s_1\cdots s_i$ for $1\le i\le m$.
In order of application take
$R_{v_i^{-1}y}^!$ followed by the inverse of $R_{v_{i+1}^{-1}y}^!$
for $0\le i<m$. Consecutive inverse factors cancel, and each pair
reduces to the transform for a simple reflection or its inverse
by length additivity. Use the same representative for the two
occurrences of each $v_i^{-1}y$ and its inverse for the adjoint.
A discrepancy in a product of lifts is a torus translation,
which commutes with the next transform up to conjugation by
a Weyl group element. Such a translation preserves every Bruhat cell
and commutes with the action of $\mathbf{T}$ defining the quotient.
Hence the projection of the stabiliser
to $\mathbf{T}$ is unchanged, and the regular module goes to the
regular module.
This also treats the case $yx=1$, with no steps. A step sends
a complex supported on strata $\le v_i$ to one supported on strata
$\le v_{i+1}$, by the multiplication rule in a minimal parabolic
subgroup, taking closures for ordinary direct image. Over
$v_{i+1}$ only the unique flag in position $v_i$ contributes.
The boundary where the flags coincide is disjoint there from the
closure of the support of the source, since the first flag would
have position $v_{i+1}$. Thus the shift increases by $1$ and
the lift of the flag gives the isomorphism of finite tori.
This computes the coefficients themselves, since the
composition factors need not determine the regular module
in characteristic $p$.

\emph{Pairs of flags.}
Let $\mathbf{B}_M=\mathbf{B}\cap\mathbf{M}$,
$\mathbf{U}_M=\mathbf{U}\cap\mathbf{M}$, $n=\dim\mathbf{U}$ and
$l=\dim\mathbf{U}_M$. Use the action of $\mathbf{H}^2$ on $\mathbf{H}$
by $(a,b)g=agF(b)^{-1}$. Write $\Gamma_D$ for the pairs in
$\mathbf{D}^2$ whose images in the Levi subgroup containing
$\mathbf{T}$ agree, where $\mathbf{D}$ is a parabolic subgroup containing
$\mathbf{T}$. Denote the projection to this Levi subgroup by $g\mapsto\bar g$. Let
$\Gamma_0=\Gamma_P\cap\mathbf{B}^2$. Write $R_C^A$ for restriction
of equivariance from $A$ to $C$ and $J_C^A$ for direct image
with compact support along the same map of quotient stacks. The map is representable
with fibre $A/C$. In particular, for smooth groups
$J_C^A[2\dim(A/C)]$ is left adjoint to $R_C^A$, suppressing
Tate twists. The identity needed below is
\[
 R_D^A J_C^A \hs J_{D\cap C}^D R_{D\cap C}^C
                      \qquad(A=DC).
\]
Indeed the square of quotient stacks is Cartesian, by transitivity
of $D$ on $A/C$. In each application below the multiplication
map $D\times C\to A$ is smooth and surjective, by factorisation
into root subgroups.

For $\mathbf{D}=\mathbf{B},\mathbf{P}$ the functor
$\mathrm{ch}_D$ is
$J_{\DD\mathbf{D}}^{\DD\mathbf{H}}R_{\DD\mathbf{D}}^{\Gamma_D}$.
The map for $J_{\DD\mathbf{D}}^{\DD\mathbf{H}}$ is proper,
with fibre $\mathbf{H}/\mathbf{D}$. Thus for $\mathbf{D}=\mathbf{B}$
the left adjoint is
$\mathrm{hc}_B=J_{\DD\mathbf{B}}^{\Gamma_B}R_{\DD\mathbf{B}}^{\DD\mathbf{H}}[2n]$.
Likewise $\mathrm{ch}_{B,P}=J_{\Gamma_0}^{\Gamma_P}R_{\Gamma_0}^{\Gamma_B}$
has left adjoint
$\mathrm{hc}_{B,P}=J_{\Gamma_0}^{\Gamma_B}R_{\Gamma_0}^{\Gamma_P}[2l]$.
These are the correspondences of \cite[Sections~2.2.1 and~2.2.2]{ar261116017}.

For a filtration $0=A_0\to A_1\to\cdots\to A_m=A$ in a derived category
the successive quotients are the cones of $A_{i-1}\to A_i$.
The functor $\mathrm{hc}_B\mathrm{ch}_P$ has a filtration
with successive quotients
\begin{equation}\label{eq:mixgeom}
                 L_z^! R_{\delta(z)^{-1}}^!\mathrm{hc}_{B,P},
          \qquad z\in W_H,\quad
          \ell(zs)>\ell(z)\quad(s\in I_0).
\end{equation}
To check this, stratify $\mathbf{H}/\mathbf{P}$ by $\mathbf{B}$-orbits
in $R_{\DD\mathbf{B}}^{\DD\mathbf{H}}J_{\DD\mathbf{P}}^{\DD\mathbf{H}}$.
Set $\mathbf{Q}=\via{\dot z^{-1}}{\mathbf{B}}$,
$\mathbf{V}'=\mathrm{R}_u(\mathbf{Q})$ and
$\mathbf{K}=\mathbf{Q}\cap\mathbf{P}$. With the second flag represented by $\mathbf{P}$
the stabiliser of the pair of flags is $\DD\mathbf{K}$.
Thus by base change and composition the piece is
\[
          \tau_z J_{\DD\mathbf{K}}^{\Gamma_Q}
                      R_{\DD\mathbf{K}}^{\Gamma_P}[2n],
       \qquad \tau_z(g)=\dot z g F(\dot z)^{-1},
\]
where $\tau_z$ also acts on the equivariant structure.
The indexing by $\mathbf{B}\backslash\mathbf{H}/\mathbf{P}$ uses
the inverses of the double cosets in the orbit calculation of
\cite[Lemma~4.3.2(i)]{ar250104113}.

Right minimality gives $\mathbf{U}_M\le\mathbf{V}'$ and
$\mathbf{K}=\mathbf{Q}\cap\mathbf{B}$. Let
$C=\Gamma_Q\cap\Gamma_P$ and $D=\Gamma_Q\cap\Gamma_B$.
Then $C=D\cap\Gamma_0$ and there is an isomorphism of varieties
\[
 C/\DD\mathbf{K} \iso \mathbf{V}\cap\mathbf{V}',
                \qquad (a,b)\DD\mathbf{K}\longmapsto ab^{-1}.
\]
This affine space has dimension $n-\ell(z)-l$, by counting
positive roots outside the Levi carried to positive roots by $z$.
Taking the trace along this affine space therefore replaces
$\DD\mathbf{K}$ by $C$ and changes $[2n]$ to $[2\ell(z)+2l]$.
Moreover $\Gamma_B=D\Gamma_0$, since a discrepancy between
the two $\mathbf{M}$-coordinates can be removed on the left by
$(u,1)$ with $u\in\mathbf{U}_M$. Base change in the Cartesian
square above now gives
\[
             \tau_z J_D^{\Gamma_Q}R_D^{\Gamma_B}[2\ell(z)]
                                    \,\mathrm{hc}_{B,P}.
\]

Finally insert the intermediate group
$A=\DD\mathbf{T}\cdot(\mathbf{U}\times\mathbf{V}')$.
It is the product $(A\cap\Gamma_Q)(A\cap\Gamma_B)$ with
intersection $D$. Base change as above factors
$J_D^{\Gamma_Q}R_D^{\Gamma_B}$ through $A$, changing
the right radical first and then the left. Each intersection
has codimension $\ell(z)$ in either group.
In the original coordinates the two correspondences give the
changes of flag with compact supports, with representatives
$F(\dot z)^{-1}$ on the right and $\dot z$ on the left.
The two shifts add to $[2\ell(z)]$. This proves \eqref{eq:mixgeom}.

In the two changes of flag replace the unipotent subgroup acting
on the right by its image under $F$, leaving the common torus
coordinate unchanged. The resulting maps in every degree of the simplicial
schemes for the actions are universal homeomorphisms, including
those for the intersections of radicals. By topological invariance
and base change on atlases, the induced equivalences of categories
of \'etale sheaves commute with direct image with compact support.
The preceding fibre dimensions were computed before this
replacement, so these calculations apply also when the powers
of the defining prime on the root subgroups differ.

Now restrict to the double coset $S=\mathbf{P}\dot v F(\mathbf{P})$.
Write $i$ for the corresponding inclusion in each quotient stack.
On $S$ the map
\[
 \pi(p_1\dot v p_2)=\bar p_1\,\via{\dot v}{\bar p_2}
       \qquad (p_1\in\mathbf{P},\ p_2\in F(\mathbf{P}))
\]
is a morphism. Indeed it descends along the smooth map
$\mathbf{P}\times F(\mathbf{P})\to S$, since the Levi projections
of $\mathbf{P}$ and $\via{\dot v}{F(\mathbf{P})}$ agree on their
intersection. This intersection is the product of the common Levi
and the intersection of
the radicals. After replacing the right copy of $\mathbf{V}$
by $F(\mathbf{V})$, the fibres of $\pi$ are transitive under
$\mathbf{V}\times F(\mathbf{V})$ with connected unipotent
stabilisers. For example over $m$ the stabiliser at $m\dot v$
projects isomorphically onto
$\mathbf{V}\cap\via{m\dot v}{F(\mathbf{V})}$.
Thus it is possible to pass from $S$ to $\mathbf{M}$ by descent for these
two radicals. The quotients of $\Gamma_P,\Gamma_0,\Gamma_B$
by $\mathbf{V}\times\mathbf{V}$ are respectively
$\DD\mathbf{M}$, $\DD\mathbf{B}_M$ and $\Gamma_{B_M}$.
A remaining pair $(a,b)$ acts on $\mathbf{M}$ by
$m\mapsto amF_M(b)^{-1}$. In the description of the fibres
only the right copy of $\mathbf{V}$ was replaced by its image under $F$.
One can also use the section
$m\mapsto m\dot v$ and descent for the connected unipotent
stabilisers. The stabiliser at $m\dot v$ is conjugate to that at
$\dot v$ by $(m,1)$.
The restriction of $\mathrm{ch}_{B,P}$ to $S$ is therefore the
character functor from $\mathbf{B}_M$ to $\mathbf{M}$. It commutes
with $i^!$ by proper base change for the flag projection and
smooth base change for the other projection, of the same
relative dimension over the cell. For $a\in W_0$ the object
$D_{av}$ corresponds to the standard object at $a$ for $\mathbf{M}$,
with the additional shift $[\ell(v)]$.

To check $\mathrm{ch}_P i_!X=\mathcal{R} X$, evaluate at
the identity in the quotient by $F$-twisted conjugation, keeping
the action of $\mathbf{H}^F$. This gives cohomology with compact
support on the locus of flags $g\mathbf{P}$ with $g^{-1}F(g)\in S$.
The Lang torsor of the Levi over these flags is precisely
the cover by $g\mathbf{V}$ with $g^{-1}F(g)\in\mathbf{V}\dot vF(\mathbf{V})$.
Indeed $\pi(g^{-1}F(g))$ changes to $m^{-1}\pi(g^{-1}F(g))F_M(m)$
under right multiplication by $m\in\mathbf{M}$, and on the cover
it equals $1$. The associated coefficient for $X$ consequently
gives the asserted induction, as in \cite[Lemma~4.1.5]{ar250104113}.
The same argument for a Borel subgroup gives the full cover
when the coefficient is the regular module of the finite torus.
For any bounded complex of finite modules one can use a bounded
above free resolution over the finite group algebra to form the
associated complex of sheaves. This commutes with cohomology with
compact support by truncation in each degree, using the uniform
bound on cohomological dimension on the variety of flags
in question.

Let $X$ be a projective $kM$-module. For $b\in W_0$ write
$V_b=R\Gamma_c(Y(\dot b,\mathbf{B}_M),k)$, using $F_M$ on
$\mathbf{M}$. By transitivity as in
\cite[Proposition~4.1.4(ii)]{ar250104113},
$\mathcal{R} V_b\simeq R\Gamma_c(Y(\dot b\dot v,\mathbf{B}),k)$.
Indeed $\Gamma_P=(\DD\mathbf{P})\Gamma_0$ and
$(\DD\mathbf{P})\cap\Gamma_0=\DD\mathbf{B}$, since the two
coordinates of a pair in $\Gamma_P$ have the same Levi projection.
Thus base change gives $\mathrm{ch}_P\mathrm{ch}_{B,P}=\mathrm{ch}_B$.
Both maps for $\mathrm{ch}_{B,P}$ have the same inverse image
of $S$, so this functor commutes with extension by zero from $S$.
Take $\dot b\dot v$ as the representative of $bv$. The restriction
of the correspondence to $S$ gives
$\mathrm{ch}_{B,P}D_{bv}=i_!V_b[\ell(bv)]$ since
$\ell(bv)=\ell(b)+\ell(v)$.
This proves the assertion for every $F$ under consideration.

In $\operatorname{RHom}_H(\mathcal{R} X,\mathcal{R} V_b)$ the source
is $\mathrm{ch}_P i_!X$ and the target is
$\mathrm{ch}_B D_{bv}[-\ell(bv)]$. By adjunction for
$\mathrm{hc}_B$, \eqref{eq:mixgeom}, and adjunction for the
transforms and $\mathrm{hc}_{B,P}$, the resulting terms are
\begin{equation}\label{eq:mixpieces}
 \operatorname{RHom}_M\big(X,\mathrm{ch}_{B,P}\, i^! Q_z\big)[-\ell(bv)],
       \qquad Q_z=L_{z^{-1}}^* R_{\delta(z)}^* D_{bv}.
\end{equation}
This uses the restriction of $\mathrm{ch}_{B,P}$ to $S$.
It remains to determine which cells can contribute.

For the index $z$ of \eqref{eq:mixpieces} write $z=\alpha w$
with $\alpha\in W_0$ and $w$ shortest in $W_0zW_0$.
Let $J=I_0\cap w^{-1}I_0$. Write $wc=rt$ and $cw=t'h$
with $t,t'$ shortest in their respective $W_0$-double cosets
and $r,h\in W_0$. These factorisations exist since $wc$ is
minimal on the right and $cw$ on the left for $W_0$.
Let $u=chc^{-1}$.

\begin{lem}\label{lem:mixcells}
Let $\rho$ belong to the open face of type $I_0$ of the
fundamental chamber of $\mathbf{H}$. Suppose that
$(c+c^{-1})\rho=\kappa\rho$ for some real $\kappa$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $i^!Q_z\ne0$, then $W_0wcW_0=W_0cwW_0$.
\item If $i^!Q_z\ne0$, then $ucJ=J$ as simple systems and
$\mathrm{ch}_{B,P}\,i^!Q_z$ has a filtration
whose successive quotients, up to shifts, are induced from
Borel subgroups of $\mathbf{M}$ at the positions $au$,
$a\in W_J$, with modules for the corresponding finite tori
as coefficients. All these products $au$ are reduced.
\item If $w$ normalises $W_0$, then $z=w$ and $i^!Q_z=0$
unless $wc=cw$. If $w$ normalises $W_0$ and $wc=cw$, then
\[
       (\mathrm{ch}_{B,P}\,i^!Q_z)[-\ell(bv)]
                      \hs V_{w^{-1}bw}
\]
as complexes of left $kM$-modules.
\end{enumerate}
\end{lem}
\begin{proof}
If $i^!Q_z\ne0$, then for some $a'\in W_0$ there is a
nonzero morphism from $D_{ca'\delta^{-1}}$ to a shift of $Q_z$.
Indeed the regular modules detect vanishing on $S$, and adjunction applies to
$i_!$. Moving each of the two inverse transforms separately to the
source gives
\begin{equation}\label{eq:mixineq}
 zca'\le bcz,\qquad ca'z^{-1}\le z^{-1}bc .
\end{equation}
Indeed the first morphism has source supported on strata
$\ge zca'\delta^{-1}$ and target supported on strata
$\le bcz\delta^{-1}$. The first union is open and the source is
extended by zero from it. Thus the target must have nonzero
restriction there. Moving the right transform instead gives
lower and upper bounds $ca'z^{-1}\delta^{-1}$ and
$z^{-1}bc\delta^{-1}$, respectively.
Pair the first inequality and the inverse of the second with $\rho$ on both sides.
The nonnegative differences sum to
\[
       (\rho,(z(c+c^{-1})-(c+c^{-1})z)\rho)=0 .
\]
At an increasing step $g<s_\gamma g$ with $\gamma$ positive,
$g^{-1}\gamma$ is positive and the decrease of $(\rho,g\rho)$
is $2(\rho,\gamma)(\rho,g^{-1}\gamma)$ since $(\gamma,\gamma)=1$.
If the decrease is zero, $s_\gamma$ or $g^{-1}s_\gamma g$
belongs to $W_0$. Thus the double coset does not change
at any step. Since $c$ normalises $W_0$ and $z=\alpha w$,
$W_0wcW_0=W_0cwW_0$, so $t=t'$.

To calculate the restriction in \eqref{eq:mixpieces}, write $t=t_0\delta$. The equalities $wc=rt$, $cw=th$ become
\[
                  wv=rt_0,\qquad v\delta(w)=t_0\delta(h).
\]
Let $\beta=\delta(\alpha)$ and $\lambda=v\beta v^{-1}$.
Write $D_v^{(\psi)}$ for $D_v$ on $\mathcal{X}_\psi$. Then
\[
 Q_z=R_{\delta(h)}^! Q'_z,\qquad
 Q'_z=L_{w^{-1}}^*L_{\alpha^{-1}}^*L_b^!
                  L_{\lambda}^*R_{\delta(wh^{-1})}^*
                  D_v^{(\beta^{-1}F b\lambda)} .
\]
Indeed $\lambda v=v\beta$ gives
\[
 L_{\lambda^{-1}}^!D_v^{(\psi)}
 \simeq R_{\beta^{-1}}^!D_v^{(\beta^{-1}\psi\lambda)}.
\]
Both products are reduced. The two sides are standard objects at
$\lambda^{-1}v=v\beta^{-1}$ with the regular module as coefficient
and twist $\psi\lambda$.
Commuting the two changes of flag and cancelling the inverses gives
\[
 R_{\beta}^*D_v^{(\psi)}
 \simeq L_{\lambda}^*D_v^{(\beta^{-1}\psi\lambda)} .
\]
Start with $D_{bv}^{(F)}=L_b^!D_v^{(Fb)}$ and take $\psi=Fb$.
On the right $\ell(wh^{-1})=\ell(w)+\ell(h)$, so applying
$R_{\delta(h)}^!$ after $R_{\delta(wh^{-1})}^*$ leaves
$R_{\delta(w)}^*$. In $Q'_z$ the twist after all five transforms is
\[
 \delta(hw^{-1})\beta^{-1}F b\lambda
       \lambda^{-1}b^{-1}\alpha w=\delta(h)F,
\]
since $F x=\delta(x)F$ on the torus for $x\in W_H$.
The last transform $R_{\delta(h)}^!$ gives twist $F$, as required.
When cancelling a transform against its inverse, use the inverse
of the chosen representative. If a product of representatives differs
from the chosen one by a torus translation, commute the
translation through the other transforms by Weyl conjugation,
as in the proof of the second bound. On the initial stratum
it preserves the regular module.
The transform $R_{\delta(h)}^!$ commutes with $i^!$. Indeed
both projections of the correspondence have the same inverse
image of $S$, so base change gives commutation with $i_!$.
The transform restricts to an equivalence on $S$, since each
simple change of flag, including the boundary of equal flags,
stays over $S$. Thus use the inverse equivalences
and take right adjoints.

Consider morphisms to shifts of $i^!Q'_z$ from a standard object on $c a'\delta^{-1}=v\delta(a')$, $a'\in W_0$. Apply adjunction to $L_{w^{-1}}^*$. The lower bound becomes $w v\delta(a')$. On the other side $R_{\delta(wh^{-1})}^*D_v$ has upper bound $t_0$. The remaining transforms on that side preserve the bound after projection to left $W_0$-cosets, since their steps stay within those cosets and the inverse image of the Schubert variety in the partial flag variety is closed. Thus the shortest representative of $W_0 t_0\delta(a')$ must be at most $t_0$ and hence equal to it since $t$ is shortest in its double coset. This says
\[
                   a'\in W_0\cap t^{-1}W_0 t=W_{K'},
                     \qquad K'= I_0\cap t^{-1}I_0.
\]
These strata form a closed subset of the cell, since $W_{K'}$
is closed downwards in the Bruhat order on $W_0$. On its open
complement the Hom spaces from the standard objects for the regular
modules vanish in all degrees. Thus $i^!Q'_z$ is supported on this closed subset.
In Levi coordinates the indices belong to $W_J$. Indeed the
subsystem $\Phi_{I_0}\cap(wc)^{-1}\Phi_{I_0}$ has simple
roots $K'$ by $wc=rt$ and minimality of $t$, and also
$c^{-1}J$ by minimality of $w$. Similarly $cw=th$ gives
$h\Phi_J=\Phi_{K'}$. The map $h$ preserves positive roots
in this subsystem, since for $\gamma\in\Phi_J^+$,
$w\gamma\in\Phi_{I_0}^+$ and $t^{-1}cw\gamma$ is positive by
minimality of $t$. Thus $hJ=K'$. The final right transform
with compact supports multiplies on the right in Levi
coordinates by $u=chc^{-1}$, and $ucJ=J$ as simple systems.
All products $au$ for $a\in W_J$ are reduced.

Filter first by extensions by zero on these strata and then by
cohomology on each. After $R_{\delta(h)}^!$ and the character
functor for $\mathbf{M}$, each term up to shift is induced
from a Borel subgroup of $\mathbf{M}$ in position $au$.
For a module over the corresponding finite torus this induction
is the derived tensor product of the complex of the full cover
with that module over the group algebra of the torus. This
follows by descent along the finite torsor and the argument
with a free resolution above.

\emph{The normaliser of $W_0$.}
Suppose $w$ normalises $W_0$. Then $z=w$ by right minimality,
and $w$ permutes $I_0$. Hence $wc$ and $cw$ are shortest
in their respective double cosets. If $i^!Q_z\ne0$, part
\textup{(i)} gives $wc=cw$. Conversely suppose $wc=cw$.
Then $wc=cw=t$ and $r=h=1$. For $b=1$, the lower bound
for a morphism from the stratum $ca'$ is $wca'$ and the upper
bound is $cw$. Hence $a'=1$ by minimality.
On this single closed stratum $i^!Q_z$ is the local system of
the regular module with shift $[\ell(v)]$.
Indeed apply adjunction to $L_{w^{-1}}^*$. The source is extended
by zero from the open union of strata $\ge wv$, and the target
restricted to this open set is supported on the closed stratum $wv$.
Thus it suffices to use ordinary restriction of the source to this stratum.
The shifts on both sides are $[\ell(wv)]$, since $wv=v\delta(w)$.
The coefficient of the source is obtained by an isomorphism of
finite tori and that of the target is the regular module.
Taking the regular module as source determines the degree.
Naturality in all source modules then determines the module by
Yoneda's lemma. For general $b$ move $L_b^!$ past $L_{w^{-1}}^*$
using the reduced products for $bw=w(w^{-1}bw)$. The calculation
now starts from $D_v$ with twist $F\circ b$.
The two transforms $R_{\delta(w)}^*$ and
$L_{w^{-1}}^*$ give twist $F\circ(w^{-1}bw)$ in place of $F$.
The bounds on the supports still coincide at $wv$, and both
coefficients there are regular modules. The remaining left transform
by $w^{-1}bw$ commutes with $i^!$ since both maps of its correspondence
have the same inverse image of $S$. The shift cancels since
$\ell(w^{-1}bw)=\ell(b)$. This gives $V_{w^{-1}bw}$ in \eqref{eq:mixpieces}.
\end{proof}

\begin{cor}\label{cor:mixmaximal}
Let $X$ be a projective $kM$-module, $b\in W_0$ and $\rho$ a vector
in the open face of type $I_0$ of the fundamental chamber of $\mathbf{H}$.
Suppose that $(c+c^{-1})\rho=(\zeta+\zeta^{-1})\rho$ for a root of unity
$\zeta$. In the complexified reflection representation $E$ of $W_H$ set
\[
                  V=E^{W_0}\cap\ker(c-\zeta).
\]
Suppose that $V$ is a maximal $\zeta$-eigenspace for $W_H\delta$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The pointwise stabiliser $\Cent_{W_H}(V)$ is $W_0$, and
$W_0wcW_0=W_0cwW_0$ holds precisely for $w\in \Norm_{W_H}(V)$.
\item The complex $\operatorname{RHom}_H(\mathcal{R} X,\mathcal{R} V_b)$
has a filtration with terms
\[
                 \operatorname{RHom}_M(X,V_{w^{-1}bw})
\]
for the shortest representatives $w$ of $\Norm_{W_H}(V)/W_0$.
\item The complex $R\Gamma_c(Y(\dot v,\mathbf{B}),k)$ is
self-orthogonal in $D^b(kH)$.
\end{enumerate}
\end{cor}

\begin{proof}
The projection of $\rho$ to the real reflection representation
has stabiliser $W_0$, since projection does not change its
pairings with the roots. By the equation for $\rho$ this projection
belongs to $V+\overline V$, since $c$ has finite order and
preserves $E^{W_0}$. This proves the assertion on the centraliser.

Every element of $W_0c$ acts by $\zeta$ on $V$, so by maximality
its $\zeta$-eigenspace is exactly $V$. If $wc=a c w a'$ with
$a,a'\in W_0$, then
\[
                       w(c{a'}^{-1})w^{-1}=a c .
\]
Both elements $c{a'}^{-1}$ and $a c$ belong to $W_0c$. Hence
$wV=V$. Conversely if $wV=V$, then $wcw^{-1}c^{-1}$ fixes $V$
pointwise and so lies in $W_0$.

Since $\Norm_{W_H}(V)$ normalises $W_0$, each of the resulting
double cosets of $W_0$ in $W_H$ is a single right coset.
Its shortest representative $w$ preserves $I_0$. Thus $wc$
and $cw$ are both shortest in their common double coset
and are equal. The formula follows from \eqref{eq:mixpieces}
and Lemma~\ref{lem:mixcells}, including the cancellation of
the shift $[-\ell(bv)]$.

Since $F_M$ preserves $\mathbf{U}_M$, Lang's theorem gives
$V_1\simeq k[M/\mathbf{U}_M^{F_M}]$ in degree $0$. This module
is projective as the order of $\mathbf{U}_M^{F_M}$ is invertible
in $k$. Taking $X=V_1$ and $b=1$ gives terms
$\operatorname{RHom}_M(V_1,V_1)$ concentrated in degree $0$.
By transitivity $\mathcal{R} V_1\simeq R\Gamma_c(Y(\dot v,\mathbf{B}),k)$.
This proves \textup{(iii)}.
\end{proof}

\section{Induction and the longest element}\label{sec:longest}

This section constructs tilting complexes compatible with induction for
certain pairs of opposite parabolic subgroups. The proof adapts the arguments
with the longest element and pairs of flags in
\cite[Sections~2 and 3.3--3.4]{ar261116017} to the quotients
$\mathcal{X}_\psi$ of Section~\ref{sec:mixproof}.

Let $\mathbf{H}$ be a connected reductive group with Frobenius
endomorphism $F$ and let $H=\mathbf{H}^F$. Use a rational Borel pair
$\mathbf{T}\le\mathbf{B}=\mathbf{T}\mathbf{U}$, with Weyl group
$W_H$, longest element $w_H$ and based action $\delta$.
Work in nondefining characteristic $p$. Take a standard
parabolic $\mathbf{P}=\mathbf{M}\mathbf{V}$ with Levi subgroup $\mathbf{M}$ corresponding to the
set $I$ of simple roots. Write $w_I$ for the longest element of $W_I$.
Suppose
\[
                 u=w_Iw_H,\qquad u\delta(I)=I .
\]
Define the Frobenius endomorphism of $\mathbf{M}$ by
$F_M=\operatorname{Int}(\dot u)F$ and let $M=\mathbf{M}^{F_M}$.
Denote unshifted induction for the cover in position $u$ by
$\mathcal{R}_I$. The groups $\mathbf{V}$ and $\dot u F(\mathbf{V})\dot u^{-1}$
are the unipotent radicals of opposite parabolic subgroups.

\begin{thm}\label{th:longest}
Let $k$ be an algebraically closed field of characteristic $p$.
Then there exists a tilting complex $T_H$ in $K^b(kH\text{-}\proj)$
such that for every $I$ with $u\delta(I)=I$
there exists a tilting complex $T_M$ in
$K^b(kM\text{-}\proj)$ satisfying
\[
                     \mathcal{R}_I T_M[\ell(u)]\in\add T_H .
\]
If $I=\varnothing$, then one may take $T_M=kM$.
\end{thm}
\begin{proof}
Work with complexes of left modules. For the quotients
$\mathcal{X}_\psi$, the transforms for simple reflections,
their inverses, their restrictions to strata and the filtration
\eqref{eq:mixgeom}, see Section~\ref{sec:mixproof}.
Recall that $\psi=xFx'$ on the torus for $x,x'\in W_H$.
For a stratum of index $y$ the stabiliser maps onto
$K_y=\mathbf{T}^{y\psi}$ with kernel a connected unipotent group.
Suppress Tate twists.

\emph{Standard and costandard objects.}
Normalise perversity by pulling to $\mathbf{H}$ and shifting
by $[\dim\mathbf{B}]$. For a projective $kK_y$-module $L$
take the local system $L[\ell(y)]$ on the stratum and write
$\Delta_y(L)=D_y(L)$ and $\nabla_y(L)$ for its extension
by zero and ordinary derived direct image. Both are perverse.
Indeed the cell on the atlas is smooth of dimension
$\dim\mathbf{B}+\ell(y)$. Its inclusion is affine and
quasi-finite, since the cell and $\mathbf{H}$ are affine.
The same holds in an open union containing the cell, by base
change. Apply \cite[Corollary 4.1.3 and the proof of Theorem 4.1.1]{GeomBBD},
using the affine bound there for torsion coefficients and
duality. Remove the shift $[\ell(y)]$ in taking normalised
stalks and costalks on this stratum.

Write $\mathcal{C}_\psi$ for the thick subcategory generated by
the standard objects with $L=kK_y$. The claim is that
a transform with compact supports for a simple reflection
takes $\Delta_y(L)$ to an object
with a filtration whose successive quotients are $\Delta_z(L')[i]$,
$i\le0$, with $L'$ projective over the group algebra of the finite
quotient of the new stabiliser. It remains to verify projectivity for both changes of length.

If the length increases, the image is supported on the new stratum,
with coefficient obtained by the isomorphism of finite tori.
If the length decreases, there are two possible positions.
At the shorter position the normalised stalk is again obtained by
this isomorphism, by the calculation in
Section~\ref{sec:mixproof}. On the longer one, $y$, the open
part of the fibre of the correspondence is $\mathbb{G}_{\mathrm{m}}$.
For the regular representation the local system on this fibre comes from
the finite \'etale cover $E$ obtained by taking the inverse image of the Lang torsor
along the map from the fibre to the torus. To see this, first check that the action of the new finite torus on $E$
has trivial point stabilisers.

For a left change by $s=s_\alpha$ use
$h(r)=\dot s^{-1}x_\alpha(r)\dot y$, $r\ne0$, with
$x_\alpha\colon\mathbb{G}_{\mathrm{a}}\to\mathbf{U}_\alpha$ an isomorphism
onto the root subgroup for $\alpha$. Write
$h(r)\in\mathbf{U} t_0(r)\dot y\mathbf{U}$. Then
\[
 E=\{(r,a)\in\mathbb{G}_{\mathrm{m}}\times\mathbf{T}
             \mid a\,y(\psi(a))^{-1}=t_0(r)\}.
\]
For $t\in\mathbf{T}^{y\psi s^{-1}}$ one has
\[
 h(\alpha(t)r)=s^{-1}(t)h(r)\psi(s^{-1}(t))^{-1}.
\]
Thus the lifted action sends $a$ to $s^{-1}(t)a$.
For a right change use $h(r)=\dot y x_\alpha(r)\dot s^{-1}$
instead. Now $t\in\mathbf{T}^{ys^{-1}\psi}$ sends $r$ to
$\alpha(s^{-1}(\psi(t)))r$ and $a$ to $ta$. These formulas
show in both cases that only the identity fixes a point of $E$.
Consequently $R\Gamma_c(E,k)$ is perfect over the group algebra
of the new finite torus. Indeed apply \cite[Theorem 3.2]{Rick94}
with coefficients in $\mathbb{F}_p$ and then extend scalars.
The cohomology is in degrees $1$ and $2$ since $E$ is a smooth
affine curve, finite \'etale over $\mathbb{G}_{\mathrm{m}}$. Over a
symmetric algebra one can split off acyclic complexes at either
end of a bounded complex of projectives. Thus after the
shift $[1]$ in the transform the normalised stalk is represented by projectives
in degrees $0$ and $1$. Every projective $L$ is a summand of a finite direct sum of
regular modules, whence the same conclusion for $L$.
Localisation at the two cells gives the claim. Iterating
along a reduced word gives the same bound on the shifts for
$L_x^!,R_x^!$. By Verdier duality the transforms of costandard
objects using ordinary direct image have filtrations with successive
quotients $\nabla_z(L')[j]$, $j\ge0$. Indeed use duality on the
atlas with the chosen normalisation of perversity. Both maps
in a correspondence for a simple reflection are smooth of relative dimension $1$, so
duality interchanges the two normalised transforms.

The transform with compact supports for a simple reflection takes
$\mathcal{C}_\psi$ onto the thick subcategory for the resulting twist.
For each pair of adjacent positions the image of the shorter standard
object for the regular module is the longer one. The image of
the longer has the corresponding object at the shorter position as
a successive quotient, all remaining terms
being generated by the longer. The image is thick since
the transform is an equivalence. Its inverse, given by ordinary direct image,
therefore also preserves these categories. Starting on the
closed identity stratum with the appropriate initial twist
and using ordinary direct images along a reduced expression gives
the costandard object with regular coefficient at any specified position. Indeed on a reduced
word the transforms with compact supports give the standard object
with regular coefficient,
so this follows by duality. In particular all costandard objects with projective coefficients
belong to $\mathcal{C}_\psi$. On each stratum $z$ their stalks are
perfect over $kK_z$, since this holds for the standard objects.

\emph{The two filtrations.}
Consider objects with both a standard
and a costandard filtration, with projective coefficients
and no further shifts. Equivalently, all their ordinary stalks and costalks are projective in normalised degree $0$, by
the two localisation triangles. The next step is to construct a finite
additive generator for these objects and show that
$\mathcal{C}_\psi$ is the thick subcategory it generates.

Proceed by induction on the number of strata in an open union.
Let $i$ be the inclusion of a closed stratum and $j$ that of
its open complement. For an object $B$ with both filtrations
on the complement, $j_!B$ and $j_*B$ are perverse by the two filtrations
and the exactness for each stratum inclusion.
The complex
\[
                   i^!j_!B\hs i^*j_*B[-1]
\]
is perfect by the costandard filtration and the ordinary
stalk assertion just proved, which holds also on restriction
to open unions. The perverse bounds on the two sides imply that its cohomology, in the normalisation on this stratum,
is concentrated in degrees $0$ and $1$. Since projective modules
are injective, represent it by $[P^0\longrightarrow P^1]$
in these degrees. For the stratum $y$ regard each $P^a$ as a
local system shifted by $[\ell(y)]$ when using $i_*$.
Take the cone of the map
\[
                    i_*P^1[-1]\longrightarrow j_!B
\]
adjoint to inclusion of the last term. Its ordinary
restriction to the closed stratum is $P^1$, its extraordinary
restriction is $P^0$, and its open restriction is $B$.
This gives an extension with both filtrations.

Extend an additive generator from the open complement this way and
add the regular module on the closed stratum, extended by zero. Indeed maps between objects with both filtrations $B_1,B_2$ lift from the open since
$\operatorname{Ext}^1(i^*B_1,i^!B_2)=0$. Suppose $j^*B_1$ is a summand of $j^*B_2$.
Lift the inclusion and retraction. On $B_1$ the difference of the composite from the identity
factors through $i_*i^!B_1$ by localisation. Thus $B_1$ is a summand of $B_2\oplus i_*i^!B_1$.
By the triangle defining the extension, the thick subcategory
generated by the new object also contains the extension by zero
of the generator on the open complement. Starting
with the regular object on the first stratum proves both
generation assertions.

\emph{The tilting complex for $H$.}
Take such a generator $B_H$ on $\mathcal{X}_{w_HF}$ and let
\[
              T_H=\mathrm{ch}_B R_{w_H}^! B_H .
\]
The thick subcategory generated by $T_H$ is generated also by
the images under $\mathrm{ch}_B$ of the standard objects for the regular
modules on $\mathcal{X}_F$. These images are the complexes of the full
covers for the Borel subgroup, shifted by the lengths.
Indeed the regular module gives the finite
torsor of lifted flags, by Lang's theorem for the torus, as in
\cite[Lemma 3.2.7(ii)]{ar241213323}. The covers
give perfect complexes which generate $K^b(kH\text{-}\proj)$ by
\cite[Theorem A]{ar0201146}. The third family there consists of summands
of these complexes and the idempotents of the rational series sum to $1$.

For $B,B'$ with both filtrations at twist $w_HF$ use the
case of two Borel subgroups of \eqref{eq:mixgeom}, before specialising
the target. The successive quotients in the filtration of the derived Hom
between the corresponding complexes of left modules are
\[
 \operatorname{RHom}\big(
 L_z^! R_{\delta(z)^{-1}}^! R_{w_H}^! B,\
                         R_{w_H}^! B'\big),\qquad z\in W_H .
\]
Here the shift of the adjoint is included in the two
normalised transforms, as in the calculation of
Section~\ref{sec:mixproof}. Choose a pinning and the corresponding
representatives of the simple reflections in the normaliser.
The braid relations give a representative for each Weyl group
element independent of the reduced expression. In the piece at $z$ choose $\dot z$ such that
$F(\dot z)^{-1}$ is the chosen representative of
$\delta(z)^{-1}$. This is possible by surjectivity on the
torus, and the left transform allows any such lift.
Inverse transforms use group inverses of the chosen lifts.
By the braid relations the representative of $w_H$ conjugates
that of $s$ to that of $w_Hsw_H$ for every simple reflection $s$. Thus
\[
 R_{\delta(z)^{-1}}^! R_{w_H}^!
       \hs R_{w_H}^! R_{w_H\delta(z)^{-1}w_H}^! .
\]
Commute the left and right transforms and cancel the common
final $R_{w_H}^!$. By adjunction the piece becomes
\[
 \operatorname{RHom}\big(L_z^!B,\ R_{w_H\delta(z)w_H}^* B'\big)
                    \quad\text{on }\mathcal{X}_{w_HFz^{-1}},
\]
using inverse lifts in the transform with ordinary direct image. The source
has standard pieces with shifts $[i]$, $i\le0$, and the
target costandard pieces with shifts $[j]$, $j\ge0$.
For a standard and a costandard object on different strata the derived
Hom is zero. On the same stratum it is the space of homomorphisms
between the projective modules in degree $0$. With shifts $[j-i]$
there is no positive cohomology, and the same holds for the whole filtration.
Since the complexes are perfect and $kH$ is symmetric, interchanging
the arguments gives the dual spaces in opposite degrees. This proves
self-orthogonality.

\emph{Induction.}
Construct $B_M,T_M$ for $M$ in the same way. On the torus,
$w_I F_M=w_HF$. For a twist $\psi$ on $\mathbf{T}$ denote by $j$
the functor from the quotient for $\mathbf{M}$ to that for
$\mathbf{H}$ defined by inverse image under
$\mathbf{P}\to\mathbf{M}$ followed by extension by zero under
$\mathbf{P}\hookrightarrow\mathbf{H}$, with the actions of the two
unipotent radicals and of $\mathbf{T}$ as in Section~\ref{sec:mixproof}.
The extra stabiliser is connected and unipotent. Lengths
and finite quotients of stabilisers agree
on the Levi cells. Thus $j$ preserves both filtrations,
since extension along the closed inclusion is also direct
image. In particular $jB_M\in\add B_H$. The transforms
for $W_I$ commute with this extension, by quotienting the
correspondences on $\mathbf{P}$ by the radical $\mathbf{V}$.

For $A$ on the Levi quotient with twist $F_M$,
\begin{equation}\label{eq:longcomp}
       \mathrm{ch}_B R_u^! jA
       \hs \mathcal{R}_I\,\mathrm{ch}_{B_M} A[\ell(u)] .
\end{equation}
To prove this, let $n=\dot u$ and $\mathbf{U}_M=\mathbf{U}\cap\mathbf{M}$.
Then $nF(\mathbf{U}_M)n^{-1}=\mathbf{U}_M$ and
$nF(\mathbf{V})n^{-1}=\mathbf{V}^-$, so
$\mathbf{P}\cap\via{n}{\mathbf{U}}=\mathbf{U}_M$.
On the support of $jA$ the intermediate space for the
right transform, before the left radical and torus quotients,
is $\mathbf{P}/\mathbf{U}_M$. Its projection to the second factor is the isomorphism
\[
 \mathbf{P}/\mathbf{U}_M\xrightarrow{\ \sim\ }
 \mathbf{P} n F(\mathbf{P})/\mathbf{U},
           \qquad g\mathbf{U}_M\longmapsto gn\mathbf{U} .
\]
In fact $\mathbf{P} n F(\mathbf{P})=\mathbf{P} n\mathbf{U}$ and
the stabiliser in $\mathbf{P}$ is the smooth group $\mathbf{U}_M$.
In the coordinates $g\mathbf{U}_M$ the left radical acts by translation
and the torus acts by $g\mapsto tgF_M(t)^{-1}$. The coefficient is
the inverse image of $A$ under
$g\mathbf{U}_M\mapsto\bar g\mathbf{U}_M$, with the action on the
left through $\mathbf{U}\to\mathbf{U}_M$. Thus $R_u^!jA$
extends this complex by zero from the cell, with shift $[\ell(u)]$.
On that cell the character functor from the Borel subgroup to the parabolic
subgroup agrees with the character functor for the Levi subgroup, as in
Section~\ref{sec:mixproof}. Extension by zero commutes with
inverse image and direct image with compact support in this
correspondence. Transitivity gives \eqref{eq:longcomp}, as in
\cite[Proposition~4.1.4(ii) and Lemma~4.1.5]{ar250104113}.

Take $A=R_{w_I}^! B_M$. Since $w_Iu=w_H$ and
$\ell(w_I)+\ell(u)=\ell(w_H)$, the left side is $\mathrm{ch}_B R_{w_H}^! jB_M$
and lies in $\add T_H$ for the representatives from the chosen pinning.
Any other representative of $u$ is $tnF(t)^{-1}$ by Lang's
theorem on $\mathbf{T}$ for $uF$. Conjugate $\mathbf{M}$
by $t$ and send $g\mathbf{V}$ to $gt^{-1}\mathbf{V}$
on the cover. These maps intertwine the actions and leave $T_H$
unchanged. For a torus the construction starts and ends on the identity
stratum with the regular module. Thus $T_M=kM$.
The choice of $B_H$ was independent of $I$.
\end{proof}

\section{Linear and unitary groups}\label{ta:sec}\label{gr:10}

Let $q=r^f$, where $r$ is prime, and write
\[
 \widehat G=\mathrm{GL}_n^\epsilon(q),\qquad S_0=\mathrm{SL}_n^\epsilon(q),
 \qquad \epsilon\in\{1,-1\}.
\]
For $\epsilon=-1$ choose an orthonormal basis for the Hermitian form. Then $\widehat G$ is its isometry group and $S_0$ consists of the isometries of determinant $1$. When treating $S_0$ and its central quotients assume that $S_0/\Zent(S_0)$ is nonabelian simple. There is no such assumption on the smaller factors of Levi subgroups. The \emph{standard automorphisms} are products of inner-diagonal, field and graph automorphisms. On $\widehat G$ the inner-diagonal automorphisms are inner. For $\epsilon=-1$, inverse transpose in this basis is the $q$-power field automorphism.

First consider equivariance for the unitary factors. When the field size changes, the field automorphisms of the two groups may have different orders. For the special groups it is also necessary to allow diagonal automorphisms which act by inner automorphisms on the block algebra even when they are outer on the group.

\begin{lemma}\label{ta:inner}
Let $A$ be an extension as in \eqref{eq:brauercompat} and write
$K$ for the support of $\overline{\mathcal{C}}(U)$, equivalently
the subgroup of degrees whose representatives act on $R$ by
inner automorphisms.
Suppose that $\Gamma/K$ is cyclic and that a two-sided tilting
complex for $R$ and $S$ is invariant in the derived category
of bimodules under the simultaneous action of $\Norm_A(D)$.
Then there is an equivalence as in~\eqref{eq:brauercompat} for $A$.
\end{lemma}
\begin{proof}
The description of $K$ follows from~\cite[Lemma~2.6]{GradedReduction}.
As in Lemma~\ref{lem:coherence}, the isomorphisms $ {}^gT\to T$ for the tilting complex $T$ form an extension of $\Gamma$ by $\Zent(R)^\times$. Reduce its kernel modulo $1+\operatorname{rad}\Zent(R)$. By~\cite[Lemma~2.6(i)]{GradedReduction}, for $g\in K$ there is a unit $z_g\in U_g$ centralising $R$. The unit and its inverse are $D$-fixed, and $y_g=\Br_D(z_g)$ is an invertible element of $V$ of degree $g$ centralising $S$. Use the isomorphism
\[
             z_g\otimes x\otimes y_g^{-1}\longmapsto x.
\]
If $z_g$ is replaced by another such unit, then $z_g$ and $y_g$ change by units of $\Zent(R)$ and $\Zent(S)$ with the same residue, since $\Br_D$ preserves scalars and nilpotence. Applying this to $z_gz_hz_{gh}^{-1}$ gives a section on $K$ in the reduced extension. Its image is normal. In fact, by linearity on both sides and the equivariance of $\Br_D$, conjugation by a lift of an element of $\Gamma$ conjugates both units by the same representative in $\Norm_A(D)$.

The quotient by this image is a central extension of the cyclic group $\Gamma/K$ by $k^\times$. It splits since a lift of a generator can be rescaled to have order $|\Gamma/K|$ over the algebraically closed field $k$. Write $E$ for the reduced extension and $H$ for the image of the section on $K$. The natural map
\[
             E\longrightarrow\Gamma\times_{\Gamma/K}(E/H)
\]
is an isomorphism since it induces isomorphisms on the kernel and on the quotient. This gives a splitting whose restriction to $K$ is the section just constructed. As in Lemma~\ref{lem:coherence}, lift the splitting through the radical filtration and realise it by a graded complex. Since $y_g=\Br_D(z_g)$ for $g\in K$, the induced map on each nonzero homogeneous component of $\overline{\mathcal{C}}(U)$ is the Brauer map.
\end{proof}

\begin{lemma}\label{ta:torus}
Let $p$ be an odd prime, let $t$ be a prime power with $p\mid t-1$ and let $1\le m<p$. Suppose that $G$ is $\mathrm{GL}_m(t)$, $\mathrm{SL}_m(t)$ or $\mathrm{PGL}_m(t)$. Let $A$ be a finite group containing $G$ as a normal subgroup of index prime to $p$. Then the principal block of $G$ admits a graded Morita equivalence
compatible with the Brauer map for $A$, as in~\eqref{eq:brauercompat}.
\end{lemma}
\begin{proof}
Let $T_0$ be the diagonal torus, $D$ its Sylow $p$-subgroup and $N=\Norm_G(D)$. Write $b$ for the principal block of $G$. The case $D=1$ gives the identity equivalence. For $1\le i\le m$ the sum $1+t+\cdots+t^{i-1}$ is congruent to $i$ modulo $p$. Thus the order formula gives $D\in\operatorname{Syl}_p(G)$. The diagonal entries give distinct characters on the diagonal $p$-subgroup of $\mathrm{GL}_m(t)$ and on its subgroup of elements of determinant $1$. In the projective case the subgroup of determinant $1$ maps isomorphically onto $D$ since raising to the power $m$ is an automorphism of the Sylow $p$-subgroup of the scalars. If a conjugate of such a diagonal element differs from it by a scalar, the scalar has order both a power of $p$ and a divisor of $m$, so is trivial. Thus $\Cent_G(D)=T_0$ and $N/T_0=\mathfrak{S}_m$ acts faithfully on $D$. Let $c$ be the average of the $p'$-part of $T_0$. Then $kNc\simeq k[D\rtimes\mathfrak{S}_m]$, using permutation matrices as representatives in the general linear and projective cases. For the special linear group multiply the matrix of each odd permutation on the left by $\operatorname{diag}(-1,1,\ldots,1)$. The resulting lifts have determinant $1$. Each value of their factor set is a diagonal matrix of determinant $1$ with entries $\pm1$ and hence lies in the $p'$-part of $T_0$. Thus the images of the lifts in $kNc$ multiply as in $\mathfrak{S}_m$. Since $D$ is a normal Sylow $p$-subgroup of $D\rtimes\mathfrak{S}_m$ and is its own centraliser, $kNc$ is a single block and $c=b'$.

Apply Puig~\cite[Theorem~3.4 and Corollary~3.6]{Puig90}. For the hypotheses in \cite[Sections~3.1--3.3]{Puig90}, take $T_0$ with the nilpotent block lifting $c$ and the subgroup $I$ of upper unitriangular matrices or its image in the projective case. The source algebra of the block of $T_0$ is the group algebra of $D$ over the coefficient ring. Since $T_0=\Cent_G(D)$ and $D$ is characteristic in $T_0$, the normaliser of $T_0$ is $N$. Also $T_0$ normalises $I$ and meets it trivially. The equality in \cite[(3.3.1)]{Puig90} follows from the Bruhat decomposition $G=INI$, since the average over $I$ commutes with the block idempotent of $T_0$ and $N$ stabilises that idempotent. Also $p\nmid m!$. Reducing the source algebra isomorphism modulo the maximal ideal of the coefficient ring gives for a source idempotent $i$ of $b$ with $\Br_D(i)=c$
\[
                    i kG i\simeq k[D\rtimes\mathfrak{S}_m]
\]
as $D$-interior algebras. The cocycle in Puig's description has trivial class. Indeed augmentation takes $i$ to $1$, as is seen after applying $\Br_D$, and evaluating the units representing the Weyl group under augmentation makes the cocycle a coboundary.

The summand of $M=bkGc$ with vertex $\Delta D$ can serve as the Morita bimodule. Use the isomorphism of $D$-interior algebras to make $Y=kG i$ a right $kNc$-module. Its restriction to $G\times D$ is a summand of $kG$ with the usual multiplication actions. Since $|N:D|$ is prime to $p$, $Y$ is a $p$-permutation bimodule relatively $\Delta D$-projective. Its Brauer quotient there is $kT_0c\simeq kD$ with both regular $D$-actions. The $p'$-part of $T_0$ acts trivially on both sides. The remaining action to compare with $M(\Delta D)=kT_0c$ is that of the diagonal $N$, since the normaliser of $\Delta D$ in $G\times N$ is $(T_0\times T_0)\Delta N$. The two actions differ by a cocycle of $N/T_0$ with values in $(kD)^\times$. Reduce modulo the radical, twist the right action by the linear character of $N/T_0$ which cancels this cocycle modulo the radical and use averaging on the successive radical quotients. The Brauer quotients now agree as modules for the normaliser. Since $Y$ is indecomposable, it is isomorphic to the stated summand by the correspondence for indecomposable $p$-permutation modules. Its complement in $M$ has zero Brauer quotient there.

For each $g\in\Gamma$, apply $U_g\otimes_R-\otimes_S V_{g^{-1}}$ to the inclusion of $Y$ in $M$, apply multiplication and project back to $Y$. With a representative in $\Norm_A(D)$ this induces the natural isomorphism on the Brauer quotient at $\Delta D$. Doing the same for the inverse shows that the map is invertible since $\End(Y)$ is local and the ideal of bimodule endomorphisms inducing zero on that quotient is proper. The composites agree with the maps for the corresponding products modulo this ideal. Averaging on its successive powers gives isomorphisms satisfying the multiplication law with the same action on the quotient, as in Lemma~\ref{lem:coherence}. Here $\End(Y)$ denotes bimodule endomorphisms. Write $X$ for the resulting graded bimodule. For a degree with a centralising unit $z$, the unit $\Br_D(z)$ is nonzero. Thus that degree has a representative in $\Cent_A(D)$. Using this representative, the left and right multiplications induce the natural multiplications on the Brauer quotient at $\Delta D$. The inclusion $Y\to M$ induces an isomorphism there. Evaluating the equality of the two multiplications on the class corresponding to $bc$ as in Lemma~\ref{lem:diagonal} gives $\Br_D(z)c=\Br_D(b)\Br_D(\phi_X(z))$. Since $\Br_D(b)=c$ and $\Br_D(c)=c$, the homogeneous
element $\phi_X(z)-\Br_D(z)$ of $\mathcal{C}(V)$ has image $0$
under $\Br_D$. It cannot be a unit, so lies in the graded Jacobson radical
by~\cite[Lemma~2.5(i)]{GradedReduction}. This proves compatibility with
the Brauer map.
\end{proof}

\subsection{The categorical trace and the unipotent blocks}\label{gr:10.1}

Follow Eteve~\cite{ar241213323,ar241213326,ar250104113}, writing $r$ and $p$ for the primes denoted by $p$ and $\ell$, respectively, in these papers.

Let $\mathbf{G}$ be a split connected reductive group over
$\mathbb{F}_r$. Fix a pinning over $\mathbb{F}_r$ as
in~\cite[Section~1.5.4]{ar250104113}, with Borel subgroup
$\mathbf{B}$, unipotent radical $U$, split maximal torus $\mathbf{T}$
and isomorphisms $\mathbb{G}_{\mathrm{a}}\to\mathbf{U}_\alpha$ for the simple
roots $\alpha$. Let $W$ be the Weyl group and $Y$ the cocharacter
lattice. Write $\varphi$ for the split Frobenius endomorphism
over $\mathbb{F}_r$ and let
\[
                 F=\tau\varphi^a,\qquad q=r^a,\qquad a\geq1,
\]
where $\tau$ is a pinned automorphism of finite order defined over
$\mathbb{F}_r$. This includes the identity and the opposition automorphism preserving the pinning.
Write $\kappa=\overline{\mathbb{F}}_p$, where $p\ne r$ is odd. For a finite
subfield $K\subset\kappa$ let
\[
 R_K=K[[Y\otimes\mathbb{Z}_p]],\qquad R=\kappa\otimes_K R_K .
\]
For $u\in\mathbb{Z}_p^\times$ write $\psi_u$ for the ring
automorphism induced by multiplication by $u$ on $Y\otimes\mathbb{Z}_p$.
Write $\mathrm{R}_\alpha$ for restriction of both actions on a
bimodule along a ring automorphism $\alpha$. Let $\mathcal{S}_K$ be the full additive
subcategory of $R_K$-bimodules generated under tensor products over $R_K$
and direct summands by $R_K$ and
$B_s=R_K\otimes_{R_K^s}R_K$ for the simple reflections $s$.
Use the analogous definition over $R$ for $\mathcal{S}_\kappa$.
Write $\mathcal{H}_L=\operatorname{Ind}K^b(\mathcal{S}_L)$ for
$L=K,\kappa$. Here $K^b(\mathcal{S}_L)$ denotes the idempotent
completion of the stable $\infty$-category of bounded complexes with
their usual complexes of morphisms. Its homotopy category uses
chain homotopy, without inverting quasi-isomorphisms of the underlying
bimodules.

The automorphisms of $R$ used in the next lemma normalise the set of
simple reflections. Restriction along any of them therefore
preserves the category generated by the $B_s$ under tensor
products, finite sums and direct summands. Choose either one reduced expression for each
$w\in W$ or all reduced expressions for all $w$. Let $B$ be the direct
sum of the corresponding tensor products, including the empty product,
and let $\mathcal{B}$ be the sum of the corresponding convolution products of free monodromic tilting sheaves for the simple reflections in the component for the two trivial characters. Denote by $\pi$ the quotient map in \cite[Section~2.2]{ar241213326},
\[
 \pi\colon U\backslash\mathbf{G}/U\longrightarrow (U\backslash\mathbf{G}/U)/\operatorname{Ad}_F(\mathbf{T}),
\]
where $t$ acts by $g\mapsto tgF(t)^{-1}$. Use the character functor $\operatorname{ch}$ defined in \cite[Section~3.1]{ar241213326}.

\begin{lemma}\label{geo:trace}
Let $e_1$ be the sum of the block idempotents of $\mathbf{G}^F$ in
the series associated with the semisimple $p'$-element $1$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a $\kappa$-linear equivalence of presentable stable categories
\[
 \operatorname{Tr}(\mathrm{R}_{\psi_{q^{-1}}\tau^{-1}},
                        \mathcal{H}_\kappa)
       \simeq D(\kappa[\mathbf{G}^F]e_1),
\]
where the right action in the trace is twisted by
$\mathrm{R}_{\psi_{q^{-1}}\tau^{-1}}$.
\item Under this equivalence the operator on the trace induced by
$\mathrm{R}_{\psi_{r^{-1}}}$, with the isomorphism given by commuting
the two restrictions, corresponds to the action induced by $\varphi$ on
the finite group.
\item Extension of scalars from $K$ to $\kappa$ gives the
equivalence
$D(\kappa)\otimes_{D(K)}\mathcal{H}_K\simeq\mathcal{H}_\kappa$
of monoidal categories, the trace in \textup{(i)}, the operator
in \textup{(ii)} and the trace of each tensor product of the $B_s$.
\item Under the equivalence in \textup{(i)}, $\operatorname{tr}(B)$
corresponds up to a shift independent of the summand to
$\operatorname{ch}(\pi_!\mathcal{B}[\dim\mathbf{T}])$. In particular
it is a shift of a finitely generated projective generator for
$\kappa[\mathbf{G}^F]e_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
A compatible choice of primitive $p^n$th roots of unity for
$n\ge1$ in $\overline{\mathbb{F}}_r$ gives an isomorphism from
the maximal pro-$p$ quotient of the tame fundamental group of
$\mathbf{T}$ to $Y\otimes\mathbb{Z}_p$. The coefficient ring on the
neutral component in \cite[Section~2.1, after Remark~2.1.2]{ar241213323} and \cite[Section~2.1]{ar250104113} is precisely $R$. It is
the union of the power series rings over the finite coefficient
extensions. In particular $R$ is a local domain. First work with sheaves
with coefficients in $\kappa$.

\smallskip
\noindent\emph{The component for the trivial characters.}
As in \cite[Section~2.1]{ar250104113}, consider characters of the tame fundamental
group of $\mathbf{T}$ of finite order prime to $p$.
Let $\mathcal{C}$ denote the component for the pair of trivial characters in
\cite[Definition~3.1.1]{ar250104113}. Use convolution $*$, with unit
$\mathbf1$, and write $\Delta_w,\nabla_w$ for the standard and
costandard objects in this component. The argument for
the neutral component is given separately. Eteve~\cite[Sections~3.4 and~3.5.6]{ar250104113}
assumes that $p$ is not a torsion
prime for the dual group. Use the results on the Hecke
category in~\cite[Lemmas~3.1.2 and~3.1.6]{ar250104113} and the
construction of Whittaker sheaves
in~\cite[Sections~3.5.1--3.5.2]{ar250104113}.
These results do not require the restriction on $p$.

Choose a nontrivial additive character $\psi$ of $\mathbb{F}_r$ over
$\kappa$. Write $U^-$ for the unipotent radical of the Borel subgroup opposite to
$\mathbf{B}$ with respect to $\mathbf{T}$. Pull back the Artin--Schreier sheaf for $\psi$ by the sum of the coordinates
on $U^-$ for the roots $-\alpha$ with $\alpha$ simple, using the pinning. Restriction to the open cell and
evaluation at $1$ give an equivalence from the category of Whittaker
sheaves with trivial right character to the derived category of
right $R$-modules. The right action of $\mathcal{C}$ is by convolution.
Let $\delta=\operatorname{Av}_\psi\mathbf1$, which corresponds to
the free module of rank $1$ up to shift. Indeed the averaging applied
to the unit is the extension from the open cell of the character
sheaf tensored externally with the free monodromic sheaf on the torus. Since the sheaf on the torus has fibre $R$ with its regular action, the right monodromy induces an isomorphism
$\operatorname{End}(\mathbf1)\simeq\operatorname{End}(\delta)=R$.
Set
\[
 \mathcal{P}=\operatorname{Av}_{U}\delta,\qquad
 V(A)=\operatorname{RHom}(\delta,\delta*A)
       \simeq\operatorname{RHom}(\mathcal{P},A).
\]
Since averaging acts on the left, associativity of
multiplication in $\mathbf{G}$ yields $\delta*A\simeq\operatorname{Av}_\psi A$.
The isomorphism defining $V(A)$ now follows by adjunction.
This calculation is needed in arbitrary defining characteristic
and also for a tame character $c$ on the right and a character $b$ in its $W$-orbit on the left.
Write $\delta_c=\operatorname{Av}_{\psi}\mathbf1_c$, with $\delta_1=\delta$.
Use only the coefficients for right monodromy as
in \cite[Lemma~4.1.4]{ar241213323}. In this description the object representing
$\operatorname{RHom}(\delta_c,\delta_b*A)$ in the $(b,c)$
component is the projection $\mathcal{P}_{b,c}$ of
$\operatorname{Av}_{U}\delta_c$. All shifts of the two averaging
functors here are as in \cite[Definition~3.5.2]{ar250104113}.

For a standard or costandard object the subscripts $(w,c)$ denote
the cell and the right character, respectively. Thus the left character
is $wc$. The open cell in $\mathbf{G}/U$ is a torsor under
$U^-\times\mathbf{T}$. Fix the character on $U^-$ and the free
right monodromy. In this category evaluation at the
identity is inverse to taking the external product of these two
multiplicative local systems tensored over $R$ with the given complex.
In fact, the restriction of the equivariance isomorphism to the orbit
map gives the inverse, and the required compatibility follows from the
cocycle condition. By vanishing on the boundary, proved below, the
category of compact objects is therefore equivalent to
$\operatorname{Perf}(R)$, with $\delta_c$ corresponding to $R$ up to a shift.
In particular
\[
       \operatorname{RHom}(\delta_c,\delta_c)=R[0].
\]
The map from the endomorphisms of $\mathbf1_c$ is the identity
in these coordinates, since it acts on the free right factor.
All the calculations of derived Hom are equivariant.

Even after forgetting equivariance on the left, impose twisted
equivariance for the right action of the torus, with its coefficient ring.
Forgetting this equivariance as well would already change the derived Hom on a
torus. Forgetting equivariance for either unipotent radical is fully
faithful on objects with the specified equivariance. Indeed, in the
descent calculation the two local systems associated with the characters on each term of the
nerve cancel in the Hom, and pullback along projection from a product
with an affine space is fully faithful by homotopy invariance.
This argument also works on the nerve for the right equivariance.

To describe this action on compact objects, use the coefficients
for the right action on the atlas $\mathbf{G}/U$ as in
\cite[Lemma~4.1.4]{ar241213323}. For a Whittaker sheaf $M$ and an object $B$ of the free monodromic Hecke category take the convolution on
$\mathbf{G}\times^U\mathbf{G}/U$ by the same formula as in \cite[Section~4.2]{ar241213323},
using the exterior product with derived completion, the shift $[\dim\mathbf{T}]$ and the coefficients for
the last right action. In particular there is a natural isomorphism
\[
       (\operatorname{Av}_{\psi} A)*B
             \simeq\operatorname{Av}_{\psi}(A*B).
\]
Indeed both sides are direct images with proper supports on the
correspondence with multiplication $(u^-,g,h)\mapsto u^-gh$,
with the local system associated with the character on the first factor. The action on $g$
commutes with the middle $U$-quotient.

\enlargethispage{3pt}
For the coefficients work first over a finite field of definition.
Use a separate set of variables in the power series ring for each torus.
The exterior products with derived completion and the indicated direct images with
proper supports can be compared modulo powers of the variables,
then by derived completion as in \cite[Definition~4.2.2]{ar241213323}. One may use
the cofinal ideals generated by the individual $n$th powers, whose
quotients have finite Koszul resolutions. Restricting coefficients
commutes with the compactly supported direct images here by
compactification, extension by zero and proper pushforward. When an
intermediate product is constructible over a subset of the variables,
the other variables may be forgotten before forming the next completed
product. To see this, let $z$ be one of the variables to be forgotten.
After reduction modulo powers of the variables in the subset, the stalk
dimensions of the cohomology sheaves have a common bound by constructibility.
Thus a fixed power of $z$ annihilates these sheaves, since each
stalk is a finite length module over the local coefficient ring.
By the finite truncation filtration a possibly larger power acts
by $0$ on the reduced complex itself. In the tower of fibres of
the maps to the derived quotients by $z^j$ the transition maps
are multiplication by $z$. This tower has zero derived limit.
The argument works one variable at a time, also after exterior
product with a second reduced complex. The isomorphisms
are induced by the reduction maps, so they agree for all orders
of successive completion. Equivalently,
take the derived limits for the two sets of variables in succession,
using the finite Koszul resolutions. Extend scalars to $\kappa$
after this calculation.

By \cite[Lemmas~4.1.4 and~4.2.3]{ar241213323}, the Hecke convolution $A*B$ is
constructible over its right coefficient ring. By \cite[Theorem~2.2.5]{ar241213323},
averaging preserves constructibility on the atlas. Taking
$A=\mathbf1_b$ in the isomorphism for averaging and convolution
shows that $\delta_b*B$ is constructible over the last coefficient ring.
This suffices for all compact $M$ with right character $b$, since on the
open cell they are generated by $\delta_b$ under shifts,
cones and summands. For three or more factors the isomorphisms
between the direct images come from the same iterated multiplication
and are therefore compatible with associativity. The unit constraint
on $\delta_b$ comes from averaging the unit constraint. By compatibility
with the right monodromy endomorphisms it extends to
all compact objects. The action then extends to all objects by colimits.
The argument uses no part of the endomorphism theorem in \cite[Section~3.5.4]{ar250104113}.

The next step is to prove cleanness for the averaging in \cite[Lemma~3.5.3]{ar250104113}. For Borel subgroups the proof follows the argument of Bezrukavnikov, Braverman and Mirkovi\'c~\cite[Lemmas~2.5 and~2.6(2) of the corrected preprint]{BBM}. The argument below requires no lower bound on the defining characteristic.
Let $X=\mathbf{G}/U$.
Compactify the action map $U^-\times X\to X$ by the open embedding
into $\mathbf{G}\times^{\mathbf{B}}X$ followed by
$[g,y]\mapsto gy$. The map $[g,y]\mapsto gy$ is proper since it is the projection
from $\mathbf{G}/\mathbf{B}\times X$. For a $U$-equivariant sheaf
$A$ the exterior product of the Whittaker local system with $A$ on the
open set has clean extension. Indeed consider the inverse image on
$\mathbf{G}\times X$. In coordinates $(u^-b',y)$ the sheaf is the
product of the local system associated with the character on $u^-$ and $A$ evaluated at
$b'y$. It is therefore equivariant on the first variable under
left $U^-$ with character and right $U$ trivially. This remains so
for both extensions by smooth base change. At any boundary point
$g=u^-\dot w b'$ one has $w\ne1$. Choose a simple root $\alpha$
with $w^{-1}\alpha<0$. Then
$U^-\cap{}^g U$ contains the conjugate by $u^-$ of the
$-\alpha$ root group. The character on it is nontrivial, so the
boundary stalks vanish. This proves cleanness, and the same
stabiliser argument gives the open cell description of the
Whittaker category. The character used here is obtained from the
sum of the coordinates for the roots $-\alpha$ with $\alpha$ simple.
This sum is a homomorphism by the commutator relations for root subgroups.

Thus the two direct images in character averaging agree. For a
Whittaker object $M$ and a $U$-equivariant object $A$, the two
complexes $\operatorname{RHom}(\operatorname{Av}_U M,A)$ and
$\operatorname{RHom}(M,\operatorname{Av}_{\psi} A)$ are isomorphic to
the derived Hom from $M$ to $A$ after forgetting only left
equivariance, shifted by $\dim U$. Indeed on the left the right adjoint to the direct image with proper
supports is pullback shifted by $2\dim U$ with a Tate twist, since the action map is smooth.
On the right the left adjoint to the direct image is pullback.
Now use equivariance and the acyclicity of the two unipotent radicals.
Here trivialise the Tate twist
using the chosen roots of unity. Over the residue field the action map is affine, being a projection after a change of coordinates. The shifted inverse image, tensored with the character sheaf, is perverse exact. The direct images with and without proper supports give the two opposite perverse bounds by affineness, so their common value gives an exact averaging functor for the perverse $t$-structure. The argument with the boundary works also with
the monodromy coefficients, or by reduction and derived Nakayama
on constructible complexes. This exactness is needed only
after reduction.

\smallskip
\noindent\emph{Inverses for convolution.}
The next step is to verify the inverse relations in \cite[Lemma~3.1.5]{ar250104113} for standard
and costandard objects with completed coefficients.
Let $d=\dim\mathbf{T}$. On the intermediate torus
one factor is translated by $t$ and the other by $t^{-1}$.
The finite characters cancel. The compactly supported cohomology
with the two free monodromic local systems is the free module of rank $1$ on the diagonal, shifted
by $[-2d]$, ignoring the Tate twist. Indeed on each multiplicative
coordinate the monodromy minus $1$ is a unit times the difference
of the two variables. The compactly supported cochains for
that coordinate are the corresponding complex in
degrees $1,2$. This follows by dualising the usual tame
cochains in degrees $0,1$, first with the variables truncated
over a finite field. The differences form a regular sequence in
the power series ring in both sets of variables. The claim follows on taking
the derived limit and extending scalars. A change of coordinates
by a Weyl group element gives the same result. In particular,
work with two sets of variables before imposing the diagonal relations.

If lengths add, then convolution of the two standard objects is the
standard object for the product cell. In fact multiplication of the
two Bruhat cells contracted over $\mathbf{B}$ is an isomorphism
onto that cell, by the ordered root coordinates of a reduced
expression. Contracting instead over $U$ leaves just the
intermediate torus of the preceding calculation. The shift
$[d]$ of convolution gives the stated normalisation.

For a simple reflection $s$ evaluate
$\Delta_{s,sc}*\nabla_{s,c}$ in the Levi subgroup of semisimple rank $1$ associated with $s$. The fibre
over $y$ is parametrised by $gU$ with factors $g,g^{-1}y$.
Only $g=x_\alpha(u)\dot s t$ contributes, for $u\in\mathbb{A}^1$
and $t\in\mathbf{T}$. Over $y=\dot s$ the second factor is
$t^{-1}x_{-\alpha}(\epsilon u)$ for a nonzero constant $\epsilon$.
For fixed $t$ its restriction is a direct image $Rj_*L$ from
$j\colon\mathbb{G}_{\mathrm{m}}\hookrightarrow\mathbb{A}^1$, with $L$ the tensor product
of a Kummer sheaf with the pullback of the free monodromic local system. This follows from the
transverse chart $x_{-\alpha}(z)t'U$ and the Bruhat
formula. For each finite reduction of the coefficients one has
\[
              R\Gamma_c(\mathbb{A}^1,Rj_*L)=0.
\]
Indeed by duality it suffices to show that the ordinary cohomology
of the extension by zero of the dual local system vanishes. For the
constant local system this follows by restriction from the affine line
to the origin, for a character of order $m$ prime to $p$ and $r$ by taking a summand
of the direct image along $z\mapsto z^m$ on $\mathbb{G}_{\mathrm{m}}$,
and in general by filtering each finite reduction by powers of the augmentation ideal.
Here $z\mapsto z^m$ extends to a finite map of the affine line.
The first factor is constant in $u$. Thus the restriction to the open cell
vanishes, by base change for direct images with proper supports at each finite
reduction and the derived Nakayama lemma. At $y=1$ the second factor is
in the open cell for every $u$. Integration over $\mathbb{A}^1$
and the intermediate torus gives the unit $\mathbf1_c$, since
the two shifts $[d+1]$ and the convolution shift $[d]$ leave
$[d]$. Inversion reverses the factors and exchanges
the two characters with their inverses. This gives the product in the reverse order.

Consequently each standard object is invertible between its components.
Let $b=wc$ and let $Q$ be the inverse of $\Delta_{w^{-1},b}$.
For $vc=b$ one has
\[
  \operatorname{RHom}(\Delta_{v,c},Q)
     \simeq \operatorname{RHom}
        (\Delta_{w^{-1},b}*\Delta_{v,c},\mathbf1_c).
\]
Only the $*$-restriction of the product to the identity cell
contributes. The fibre is empty unless $v=w$. If $v=w$, then the
fibre is $\mathbb{A}^{\ell(w)}\times\mathbf{T}$, and integration as
at $y=1$ gives the unit. Hence
$\operatorname{RHom}(\Delta_{v,c},Q)$ vanishes for $v\ne w$
and is isomorphic to $R[0]$ for $v=w$. This is an isomorphism of
right $R$-complexes, since left convolution preserves the last
right action, which is regular on the fibre at the identity.
By adjunction the normalised $!$-restrictions of $Q$ to the strata
have precisely these values. In particular $Q$ is supported on the closure of the $w$-cell. Adjunction for the open inclusion of this cell into its closure gives a map $Q\to\nabla_{w,c}$ inducing an isomorphism on every $!$-restriction. It is therefore an isomorphism. Inverting the convolution
identities for standard objects when lengths add gives the corresponding
identities for costandard objects.

For $wc=b$ convolution by $\nabla_{w,c}$ induces an equivalence
of the corresponding Whittaker components, with inverse convolution
by $\Delta_{w^{-1},b}$. Thus $\delta_b*\nabla_{w,c}$
corresponds to a perfect right $R$-complex. Its reduction is
the image under $\operatorname{Av}_\psi$ of the ordinary costandard object with right
character $c$. Indeed reduction is tensoring by the finite Koszul
resolution of the residue field, hence commutes with the direct
image defining the costandard object as well as with averaging.
The ordinary costandard object is perverse by affineness of the stratum
inclusion. The reduction of $\delta_c$ is also perverse.
On the open cell the two reductions are therefore
sums of the same local system of rank $1$ in the same degree. By minimal
free complexes over the local ring $R$, or by the derived Nakayama lemma,
$\delta_b*\nabla_{w,c}$ is a finite direct sum of copies of
$\delta_c$. Its endomorphism ring is $R$, so there is just
one copy.

In particular $\mathcal{P}_{b,c}$ has a filtration by standard objects
with one term for each $w$ with $wc=b$. Indeed this object
is compact since the Hom functor it represents commutes with sums.
By adjunction its derived Hom to each such $\nabla_{w,c}$
is $R$ in degree $0$, with right monodromy. On a stratum
this computes the $R$-dual of its perfect $*$-restriction
in the normalisation of the standard object. Hence each of these
restrictions is free of rank $1$ in this normalisation.
Successive triangles for an open stratum and its closed complement
give the required filtration, as in \cite[Lemma~3.5.4]{ar250104113}.

The two $R$-actions on $V(A)$ are given by endomorphisms of $\delta$
on the target and on the source, respectively. They are the two
actions from the monodromies of $A$, by the unit constraints for the
action. There are coherent maps
\[
                V(A)\otimes_R^{\mathbf{L}}V(A')
                    \longrightarrow V(A*A')
\]
from composition and right convolution. More generally, for a Whittaker object $M$ replace $V(A)$ by $\operatorname{RHom}(\delta,M)$ and $V(A*A')$ by $\operatorname{RHom}(\delta,M*A')$. For maps $f\colon\delta\to M$ and $f'\colon\delta\to\delta*A'$ the map sends $f\otimes f'$ to $(f*1_{A'})\circ f'$. It is an isomorphism for $M=\delta$,
hence on the thick subcategory generated by $\delta$. Associativity
and the unit constraint are those of the action. This proves the
assertion whenever $V(A)$ is perfect as a right module.

The right $R$-module $V(\nabla_w)$ is free of rank $1$. On writing a point of the torus in this cell as $\dot w t'$, left translation by $t$ is right translation by $w^{-1}(t)$. Thus the left action on this free right module is through $w^{-1}$, as in \cite[Section~3.1 and proof of Lemma~3.5.8]{ar250104113}. In particular the
two actions agree precisely for $w=1$. Indeed the Weyl action on
$R$ is faithful as $Y$ embeds in $R^\times$. The same conclusions
for the standards follow by applying the tensor isomorphism with
$A=\nabla_w$ and $A'$ its inverse. Thus $V$ sends each filtration of a tilting object by standard or
costandard objects to a filtration in degree $0$ with successive quotients
free of rank $1$ on the right and with left action through a Weyl group element. Its tensor isomorphism on tilting
objects uses the ordinary tensor product.

It remains to prove full faithfulness on these objects. The calculation of
$V(\nabla_w)$ shows that each standard occurs once in $\mathcal{P}$.
The counit $\mathcal{P}\to\mathbf1$ corresponds to the identity of
$\delta$ and generates $\operatorname{Hom}(\mathcal{P},\mathbf1)$ over
$R$. It gives a short exact sequence in the perverse heart
\[
              0\longrightarrow \mathcal{P}'
                \longrightarrow \mathcal{P}
                \longrightarrow \mathbf1\longrightarrow0,
\]
where $\mathcal{P}'$ is filtered by the other standards. In fact
restriction by $i^*$ to the closed stratum kills the other standards,
so the open--closed triangle gives this sequence with the natural
projection to $i_*i^*\mathcal{P}\simeq\mathbf1$. The projection
generates the same free module by adjunction.
Consequently, for any tilting object $A$, precomposition embeds
$\operatorname{Hom}(\mathbf1,A)$ into $V(A)$ with torsion-free
quotient. This follows by applying
$\operatorname{Hom}(-,A)$ to the sequence, since
$\operatorname{Hom}(\mathcal{P}',A)$ is free by the two filtrations.

This inclusion is the evaluation at $1$ of the map on morphisms
under $V$, so its image lies in the submodule where left and right
multiplication agree. The rank of the image is the multiplicity
of $\nabla_1$ in $A$. The rank of that submodule is at most this
multiplicity, by applying the left exact functor
$\operatorname{Hom}_{R\text{-}R}(R,-)$ to the filtration by costandard objects
after applying $V$. Indeed if $w\ne1$ then $w^{-1}(a)-a\ne0$ for some $a\in R$, so
$V(\nabla_w)$ has no nonzero element commuting with $R$ since $R$ is a domain. The torsion-free quotient therefore
gives equality. Finally every tilting object has a dual for convolution
which is again tilting. The inverses of standard objects are costandard
objects and conversely, so dualising the two filtrations gives the
two filtrations in reverse order. This uses the fact that dualisable objects
are closed under extensions in a stable monoidal category and duality
is exact and contravariant. Moving the source $A$ to the target
by duality now proves full faithfulness for the pair $A,B$ whenever
$A^\vee*B$ is tilting. Use the dual with evaluation
$A*A^\vee\to\mathbf1$ and co-evaluation $\mathbf1\to A^\vee*A$.
Apply this first when $B$ is a product of tilting objects
for simple reflections. It follows directly from the two triangles
for a simple reflection that right convolution by each such object
preserves both filtrations. This last argument uses neither full
faithfulness nor the calculation of the bimodule.

\smallskip
\noindent\emph{Simple reflections.}
Construct a tilting object for a simple reflection $s$.
Fix a tame character $c$ trivial on the coroot $\alpha^\vee$ of $s$,
possibly $c=1$. Work in the corresponding Levi subgroup of semisimple
rank $1$ containing $\mathbf{T}$ and let $i$ denote the inclusion of the closed stratum. Then
\[
  \operatorname{Ext}^1(\mathbf1_c,\Delta_{s,c})
      \simeq \operatorname{Hom}(\mathbf1_c,i_* i^*\nabla_{s,c})
      \simeq R/(e^{\alpha^\vee}-1).
\]
Here $e^\lambda$ denotes the group element of $R$ attached to
$\lambda\in Y$. The first equality is the open--closed triangle
and adjunction. For the second, on the atlas $\mathbf{G}/U$
for this Levi subgroup take transverse coordinates
$x_{-\alpha}(z)tU$ along $z=0$. For $z\ne0$ the
Bruhat formula introduces the torus factor
$\alpha^\vee(z)$ in the right coordinate, up to a constant.
On the punctured trait the cohomology of the restriction of the free monodromic local system is computed by
the complex in degrees $0,1$ with differential multiplication by $e^{\alpha^\vee}-1$.
Indeed the action of inertia factors through its maximal pro-$p$
quotient and a generator of that quotient acts by $e^{\alpha^\vee}$, so the usual
resolution for the procyclic group gives this complex. Here inertia may first be computed over a finite field of definition
with the power series variables killed to their individual $n$th
powers. The kernel of the pro-$p$ quotient of inertia has order
prime to $p$ in every finite quotient and acts trivially on this
system. The reductions compute the reductions of $i^*\nabla_{s,c}$,
since their Koszul resolutions are finite free. On the closed
stratum the complex of right modules is perfect, so is recovered
over the finite field by derived inverse limit. Taking the limit
of the complexes, whose terms have surjective transition
maps, gives the asserted complex. Extend scalars to $\kappa$
only afterwards. In particular the calculation requires neither commutation of an
arbitrary stalk with inverse limits nor completeness of $R$ over
$\kappa$.
The multiplier is nonzero and is not a unit. After the shift by $1$
for the open stratum its cokernel lies in degree $0$ on the closed stratum.

For $a=e^{\alpha^\vee}-1$ form the fibre product in the stable category
\[
 \mathcal{T}_{s,c}=\nabla_{s,c}
             \mathop{\times}_{i_*i^*\nabla_{s,c}}\mathbf1_c
\]
along the quotient $R\to R/(a)$ on the closed stratum. The
fibre of this quotient is $aR\simeq R$. Thus the two triangles
are
\[
  \Delta_{s,c}\longrightarrow\mathcal{T}_{s,c}
            \longrightarrow\mathbf1_c\longrightarrow\Delta_{s,c}[1],
  \qquad
  \mathbf1_c\longrightarrow\mathcal{T}_{s,c}
            \longrightarrow\nabla_{s,c}\longrightarrow\mathbf1_c[1].
\]
They give the two filtrations. The first extension is a generator
of $R/(a)$, hence does not split. Since the open restriction has
local endomorphism ring, in any nontrivial decomposition one
summand would be supported on the closed stratum. It would
account for all of $i^*\mathcal{T}_{s,c}=\mathbf1_c|_i$,
again by locality. Its map to the quotient in the first triangle
would then be invertible, a contradiction. Write
$\mathcal{T}_s=\mathcal{T}_{s,1}$. If the character on the coroot
is nontrivial, then the finite character part of inertia already
has zero invariants, so the same transverse calculation gives
$\Delta_{s,c}=\nabla_{s,c}$. Take this object as
$\mathcal{T}_{s,c}$ in that case.

The same calculation applies in $\mathbf{G}$ on the closed substack $U\backslash\mathbf{P}_s/U$ of $U\backslash\mathbf{G}/U$, where $\mathbf{P}_s$ is the minimal parabolic subgroup for $s$. Projection to its Levi quotient
forgets a unipotent stabiliser, hence induces an equivalence there.
In fact, the unipotent radical has trivial stabilisers on the left before taking
the right quotient, and the remaining kernel on the right is
unipotent and acts trivially. The equivalence preserves the standard
and costandard normalisations since the torus and the lengths are
unchanged.

Right convolution by $\mathcal{T}_s$ preserves filtrations by standard objects. For $\Delta_w$ use the first triangle if $\ell(ws)>\ell(w)$ and the second if $\ell(ws)<\ell(w)$. In the second case $\Delta_w*\nabla_s=\Delta_{ws}$. For a costandard object use the second triangle if the length increases and the first if it decreases. For other pairs of characters one uses the corresponding $\mathcal{T}_{s,c}$. If $\Delta_{s,c}=\nabla_{s,c}$, either description applies. Thus every product of the $\mathcal{T}_s$ has both filtrations, and the duality argument above proves full faithfulness for maps into such products.

Let $E=V(\mathcal{T}_s)$. Since $2$ is invertible one may choose
power series coordinates over $K$ in which $s$ fixes all variables
except one, $v$, which it negates. Project a lift of an eigenbasis
of the cotangent space onto the two eigenspaces. The negative
eigenspace is one-dimensional since this holds on $Y\otimes\mathbb{Z}_p$.
In a left basis $f,g$ of $E$ adapted to the filtration by standard objects,
the fixed variables act in the same way from either side. Indeed over the fraction field the
right action of $v$ has distinct eigenvalues $v$ and $-v$. Every right
multiplication preserves the corresponding eigenspaces. Write
\[
             f v=-v f,\qquad g v=v g+\lambda f.
\]
If $\lambda$ is divisible by $v$, then replacing $g$ by $g+(\lambda/(2v))f$ splits the bimodule,
contrary to indecomposability and full faithfulness. Otherwise the
elements commuting with $R$ form $R(\lambda f+2v g)$, since $R/(v)$ is
a domain. The filtration by costandard objects embeds the regular bimodule
$R$ in $E$ as a direct summand on the left. Its generator commutes
with $R$, so $\lambda$ must be a unit. Hence $g,g v$ form a left basis.
The left and right actions of every invariant agree on both
eigenspaces, and $1,v$ is a basis of $R$ over $R^s$.
Thus $1\otimes1\mapsto g$ defines a bimodule isomorphism $R\otimes_{R^s}R\simeq E$.

In fact the products for one reduced expression of each $w$ additively
generate all tilting objects in the neutral component. A retract of a
tilting object is tilting, since its normalised $*$- and $!$-restrictions
are retracts of finite free $R$-modules in degree $0$ and the two
filtrations are recovered by open--closed triangles. Endomorphism
rings of tiltings are finite over $R$ by the two filtrations, using
the right monodromy. The local ring $R$ is henselian, since a monic
polynomial and a coprime factorisation of its reduction descend
to a single finite field of coefficients, where one has the complete
power series ring. Thus these endomorphism rings are semiperfect,
so the idempotent complete category of tiltings is Krull--Schmidt.

Let $A$ be indecomposable and take a cell $w$ of maximal length
$h$ in its support. Write $\underline w$ for the chosen reduced expression. The product $\mathcal{T}(\underline w)$ restricts to the
normalised free module of rank $1$ on this cell and vanishes on
all other cells of length at least $h$. Indeed, in the standard
filtration the only term of length $h$ comes from taking every
reflection in the reduced word. Work in the closed union of cells
of length at most $h$, with open part the cells of length $h$ and
closed complement $i$. Maps between the open restrictions of two
tiltings $M,N$ there lift, since
\[
       \operatorname{Hom}(i^*M,i^!N[1])=0
\]
by the filtration of the first object by standard objects and of the second
by costandard objects. Lift a projection onto one free factor
on the $w$-cell and its section to maps
$A\to\mathcal{T}(\underline w)\to A$.
The identity minus their composite on $A$ is not invertible on
the open part. Hence the composite is invertible by locality, and
$A$ is a summand of $\mathcal{T}(\underline w)$. This proves the generation assertion,
and also completes the duality argument for full faithfulness.

The stable subcategory generated by the products under direct summands
is closed under convolution since products of tilting objects for simple
reflections are tilting. Thus by the first triangle and additivity of lengths
it contains all standard objects. By recollement for the strata, the products
are compact generators. Their mapping complexes are concentrated
in degree $0$ by the two filtrations and the calculation of morphisms
from standard to costandard objects. On the neutral component $V$ sends
these products to the tensor products of the $B_s$. By full faithfulness
it therefore induces an equivalence from their additive idempotent
completion to $\mathcal{S}_\kappa$, also when the centre is disconnected
or $p$ is a torsion prime for the dual group.

\smallskip
\noindent\emph{The monoidal equivalence and the Frobenius endomorphisms.}
This extends to an equivalence
$\mathcal{C}\simeq\mathcal{H}_\kappa$ of monoidal stable categories.
For this purpose take the full enriched subcategory
on the products and their summands. Mapping objects are discrete complexes of vector
spaces, so composition, tensor and their coherences there are
determined by the ordinary linear monoidal category. The enriched
Yoneda construction induces an equivalence from the stable idempotent
complete envelope of this subcategory to the compact objects, by full
faithfulness on generators and closure under finite cones and summands. The tensor product
extends uniquely by exactness in each variable and then by colimits.
The same argument applies to natural isomorphisms between tensor functors
and to commuting diagrams of these isomorphisms.

Let $h$ be $\varphi$ or $F$. On the kernel $Y\otimes\mu_{p^j}$
of the $p^j$-power map of $\mathbf{T}$ it acts by the induced map of cocharacters
for the diagram and by the corresponding power on the roots of
unity. Write $\alpha_\varphi=\psi_r$ and $\alpha_F=\psi_q\tau$.
For the pullback of free monodromic sheaves first take the
geometric pullback and then restrict the action of each copy of
$R$ along $\alpha_h$.
On the free module of rank $1$ the monodromy of a loop $\gamma$ has become
multiplication by $\alpha_h([\gamma])$, which is the action of
$[\gamma]$ for exactly this new module structure. Thus the
restriction of scalars preserves equivariance. The corresponding
tame character is pulled back by $h$. For pushforward one
restricts scalars along $\alpha_h^{-1}$ and uses the inverse
permutation of the characters. On a completed ring for several tori the
automorphism is the product of the indicated ones, defined
before extending scalars from the finite field. It preserves
the augmentation filtration, so these conventions commute with
completed tensor products and with restriction to the outer
coefficients.

On $\mathcal{C}$ there are natural isomorphisms
\[
      V h^*\simeq\mathrm{R}_{\alpha_h} V,\qquad
      V h_*\simeq\mathrm{R}_{\alpha_h^{-1}} V .
\]
Here $V$ denotes the equivalence just extended from the tiltings.
In fact $h^*$ precomposes monodromy by $\alpha_h$. On the free
object of rank $1$ the isomorphism to the original regular module
is $z\mapsto\alpha_h^{-1}(z)$. Thus the induced map on its
endomorphism ring is $\alpha_h^{-1}$, giving restriction by
$\alpha_h$ on the two module actions. Pushforward is inverse to
pullback.

For example, fix the isomorphism
$c_h\colon h^*\delta\longrightarrow\delta$ given on the free
factor by $\alpha_h^{-1}$ and on the local system associated with the character as below.
Write $\mu_h$ for the isomorphism
$h^*(M*A)\simeq h^*M*h^*A$ from the action correspondence.
If $f\colon\delta\to\delta*A$, then the corresponding map is
\[
 (c_h*1)\,\mu_h\,h^*(f)\,c_h^{-1}\colon
                  \delta\longrightarrow\delta*h^*A .
\]
Conjugating the pullback of a regular endomorphism $a$ by
$c_h$ gives $\alpha_h^{-1}(a)$. Applying this formula on both
sides of $f$ gives restriction along $\alpha_h$ on both actions.
The inserted $c_h^{-1}$ and $c_h$ cancel in the composite defining
the tensor isomorphism. Since the tensor maps are invertible,
the image of the unit acts on both sides as the unit. Hence there
is a unique isomorphism to the unit compatible with these constraints.
This does not
require a chosen trivialisation of the top cohomology of a
torus to be preserved by every power map. For successive maps the
isomorphism is the composite of the corresponding
isomorphisms, as is seen on the free factor and on the
normalised local system associated with the character on the open cell. The vanishing
of higher homotopy groups of the mapping spaces on these
generators then gives the same coherence after exact extension.

The two orders of restriction must agree by the identity map.
To verify this, note that the diagram automorphism permutes
the coordinates of $U^-$ used in averaging. The map
$z\mapsto z^r$ on the Artin--Schreier cover over the $r$-power map
commutes with its deck translations. Thus the two isomorphisms on
the character sheaf commute and the isomorphism for $F$ is their
appropriate composite. On the free monodromic local system of the torus this follows from
the formula $z\mapsto\alpha_h^{-1}(z)$. The isomorphisms for $\delta$
and for right convolution induced by the action correspondences
are therefore compatible with products. In the description by
$\operatorname{RHom}(\delta,\delta*A)$ these isomorphisms preserve
the tensor maps, which were obtained by applying right convolution
to morphisms. The two orders agree by functoriality, with exactly
the commuting restrictions on the bimodule side. This argument
uses only the simple root coordinates. Even if additional root
coordinates are chosen to be $F$-compatible as in \cite[Section~1.5.7]{ar250104113}
(by rescaling around each root orbit), no simultaneous choice
on the other roots is needed.

These compatibilities can be verified on the
schemes of the atlases and their nerves. Vertical maps induced
by $h$ are universal homeomorphisms there and act by equivalences
by topological invariance of the \'etale site~\cite{Stacks04DY}. This check applies
also with the completed coefficients by passage to finite
quotients for constructible objects and then extension of scalars
and colimits as in \cite[Section~2]{ar241213323}. Use the six operations in
\cite[Theorem~2.2.5]{ar241213323}. Pullbacks commute by functoriality, and
for direct images with proper supports one compares the two
composites of direct images, using that the vertical maps on
schemes are finite. These isomorphisms commute with pasting. For instance,
in a commutative square with vertical maps as above, the map from
the upper left scheme to the fibre product of the upper right and
lower left schemes over the lower right one is a universal homeomorphism.
Indeed the projection to the lower left scheme and the composite
with this projection are finite universal homeomorphisms.
Transitivity therefore gives the same base change isomorphism. The
exterior products with derived completion commute with this change of coefficients since
$\alpha_h$ preserves the augmentation ideal. Passing to descent
on the atlases gives the assertions for the quotient stacks.
One can equivalently take the isomorphisms for right adjoints by
adjunction, including their units and counits.

\smallskip
\noindent\emph{The twist in the trace.}
To apply Zhu's theorem \cite[Theorem~4.97(1)]{ar250407482}, it is necessary to
compare the coefficients, the products and the conventions for
twisting the trace in the two descriptions of the Hecke category.
The argument applies to any $F_*$-stable Weyl group orbit $o$ of
tame characters, even when $F_*$ acts nontrivially on $o$.
Let $d=\dim\mathbf{T}$, let $Z=U\backslash\mathbf{G}/U$ and let
$\mathcal{C}_o$ be the sum of the components in \cite[Definition~3.1.1]{ar250104113}
with both characters in $o$. Twist the right action, that is,
\[
          \operatorname{tr}(A*A')\simeq
                       \operatorname{tr}(A'*F_*A).
\]

\smallskip
\noindent\emph{Objects with torsion for the augmentation ideal.}
For each character write $I=(x_1,\ldots,x_d)$ for the augmentation ideal
of $R$. Choose a basis $y_1,\ldots,y_d$ of $Y$ and take $1+x_i=e^{y_i}$ in the completed group algebra. Let $\mathcal{I}_o$ consist
of the $A$ for which the telescopes $A[1/x_i]$ of the left
monodromy operators vanish for all $i$. This means elementwise
$I$-power torsion on the cohomology of each stratum module.
Indeed the category on the $w$-stratum for the pair $(wc,c)$ is $D(R)$
and the finitely many stratum restrictions are conservative and
continuous by \cite[Lemmas~4.1.1, 4.1.2 and~4.1.4]{ar241213323} and the proofs there.
On the cell with coordinate $t\dot w$ the two monodromies
differ by $w$, which preserves $I$. Thus the right monodromy
defines the same subcategory. As the outside actions give the
monodromies of a convolution, this is a two-sided ideal.

The inclusion $j$ has a continuous right adjoint $\Gamma$. To form
$j\Gamma A$, successively apply the functors
$\operatorname{fib}(A\to A[1/x_i])$. They commute. For $x_i$ invertible on $C$, applying $\operatorname{RHom}(-,C)$ to the telescope of $A$ gives a limit of equivalences, so
\[
  \operatorname{RHom}(A[1/x_i],C)\simeq\operatorname{RHom}(A,C).
\]
This vanishes for $A\in\mathcal{I}_o$. This proves the adjunction, including
independence of the coordinates. It also proves that
\[
        (j\Gamma A)*A'\longrightarrow A*A'
    \quad\hbox{and}\quad A*(j\Gamma A')\longrightarrow A*A'
\]
are both the counit at $A*A'$, using the outside left and right
actions respectively. In particular $\Gamma$ is multiplicative
with unit $\Gamma\mathbf1_o$, where $\mathbf1_o$ is the unit
in $\mathcal{C}_o$. The inclusion is multiplicative without the
unit constraint. These isomorphisms, including those for $F_*$,
are coherent. Indeed the product obtained by first applying $j\Gamma$
to each factor maps to the original product by the counit of
$j\dashv\Gamma$ at that product. In particular the counit is multiplicative.

For each trace use the bar construction without degeneracies. Omitting them preserves the colimit, since
$\Delta_{\mathrm{inj}}^{\mathrm{op}}\to\Delta^{\mathrm{op}}$ is final. In fact, for a given ordinal the comma category for finality is opposite to the category of simplices in that ordinal and injective maps between them. In the category of simplices with injective maps appending the last vertex of the ordinal gives an endofunctor admitting natural maps from the identity and from the constant functor at this vertex. Thus $j,\Gamma$ induce functors on traces by
applying them to each factor. Applying the counit to each factor
gives a natural transformation of the composites, compatible also
with the twisted face. Equivalently use the corresponding
cocones into the arrow category with pointwise colimits. The
claim is that these functors are inverse. One composite is the
identity by $\Gamma j\simeq1$. For the other, it suffices to
show that
\[
             \operatorname{tr}(j\Gamma A)\longrightarrow
             \operatorname{tr}(A)
\]
is invertible for the free monodromic standard objects $A$. These generate by
stratum recollement and the degree $0$ images generate the trace,
as recalled below.

Let $A$ be a standard object on the $w$-cell with left character $\lambda$.
By the trace identity applied to the idempotent for $\lambda$ on the
left, $\operatorname{tr}(A)$ vanishes unless the right character is
$F_*\lambda$. In this case the same identity for an endomorphism
$a\in R$ of the left unit equates its action with the right action of
$\psi_q\tau(a)$ and hence with the left action of $w\psi_q\tau(a)$.
Here $F_*$ takes the unit at $\lambda$ to the unit at
$F_*\lambda$ and acts on their endomorphism rings by
$\psi_q\tau$, since restriction on the regular bimodule is by
its inverse. The relation of the two
actions follows from $\dot w t=w(t)\dot w$ and extends by
extension by zero. Choose $m>0$ with $(w\tau)^m=1$. Iterating
the relation shows that $1+x_i$ and $(1+x_i)^{q^m}$ act in the
same way. If $q^m-1=p^e b$ with $p\nmid b$, then
\[
  (1+x_i)^{q^m}-(1+x_i)=(1+x_i)\bigl((1+x_i^{p^e})^b-1\bigr).
\]
This is $x_i^{p^e}$ times a unit, already over the prime field.
Thus each $x_i$ acts nilpotently on $\operatorname{tr}(A)$.
Since the trace preserves colimits, it vanishes on every
iterated telescope of $A$ in which at least one of the $x_i$
is inverted. Exactness now gives the assertion for the iterated
fibre, without a K\"unneth equivalence for categories with completed
coefficient rings.

\smallskip
\noindent\emph{Ordinary monodromic sheaves.}
The compact generators of $\mathcal{I}_o$ may be taken to be
extensions by zero of the local systems of rank $1$ attached to the
characters in $o$, with trivial unipotent monodromy.
On each stratum $\kappa=R/I$ is compact by the Koszul resolution.
It generates $\mathcal{I}_o$ on the stratum since the iterated fibre
above is tensoring by a filtered colimit of shifted Koszul
complexes on $x_i^n$, which have finite length cohomology.
These assertions also follow by extension from finite fields,
where the variables and their powers form regular sequences.
Recollement proves generation and these local systems are compact even
in $\mathcal{C}_o$.

Forgetting the coefficient actions induces an equivalence from
the thick subcategory generated by these compact objects to the
compact objects of the corresponding summand $\mathcal{Z}_o$ of
Zhu's $\operatorname{Shv}_{\mathrm{mon}}(Z)$. For the comparison on each stratum see \cite[Lemmas~2.5.13 and~2.5.14]{ar241213323}.
For the definition and generators on the ordinary side see
\cite[Definition~4.21 and Remark~4.22]{ar250407482}.
Since Zhu~\cite[Proposition~4.44]{ar250407482} treats the loop group, an argument for
this finite stratification is given here.
The standard and costandard extensions of these local systems are compact in $\mathcal{C}_o$ by constructibility, and the ideal $I$ annihilates them since the extensions commute with the left monodromy. They are therefore compact in $\mathcal{I}_o$. Their images are the usual extensions. In fact the coefficient action on a generator on the stratum factors through $R\to\kappa$, and restriction of scalars along this map commutes with extension by zero and, by adjunction, with direct image. The remaining stabiliser on each stratum over a point of the torus
is connected unipotent, so the cohomology of its classifying stack is $\kappa$ in degree $0$ and vanishes in all other degrees.
Thus the ordinary generators are compact, as may be seen by computing morphisms
against the stratum extraordinary restrictions and using the finite
cohomological dimension of the torus. Tame torus monodromy over
$\kappa$ has simple factors of rank $1$. These give precisely the
generators in the chosen orbit. To prove full faithfulness, consider
maps from standard to costandard extensions of these local systems. The
derived Hom vanishes for distinct cells by adjunction and for distinct
characters by Kummer descent, since translations act trivially on
torus cohomology. For a common cell and character the map is
\[
            \operatorname{RHom}_R(\kappa,\kappa)
                         \longrightarrow R\Gamma(\mathbf{T},\kappa).
\]
Here one tensors the stratum module with the universal local
system over $R$ before forgetting. Thus on degree $1$ the map
takes the extension given by $v\in(I/I^2)^\vee$ to the unipotent
local system with off-diagonal entry $v([\gamma]-1)$ on a loop
$\gamma$. These are exactly the Kummer classes. Both cohomology
algebras are exterior, so this proves that the indicated map is an isomorphism.

By \cite[Remark~4.22]{ar250407482} the ordinary monodromic category is generated by the images of character-equivariant objects. On the $w$-cell it suffices first to consider the left action. The left torus acts simply transitively on the torus coordinate. After quotienting by this torus the stabiliser is connected unipotent. Thus after forgetting equivariance the images are generated by the local system of rank $1$ with the given left character $\lambda$. Conversely this system admits both equivariances, with right character $w^{-1}\lambda$, since $\dot w t=w(t)\dot w$. Open--closed triangles give
generation by its extensions by zero and also, separately,
by its direct images. Thus the calculation with the first set
as sources and the second as targets proves full faithfulness
on the two thick closures, by exactness in each variable.
Essential surjectivity on compact objects follows by splitting idempotents. The argument for the ordinary category has not used stability of the orbit under $F_*$. For distinct orbits the calculation of morphisms gives orthogonality, first on the compact generators and then by colimits. Thus the ordinary category is the direct sum of the $\mathcal{Z}_o$ over all orbits. This proof requires no tensor product formula for categories of modules over two complete local rings.

On these compact objects convolution in \cite[Section~3.1]{ar250104113} becomes
$m_!\eta^*(-\boxtimes-)[d]$, where $\eta$ is the map
from $U\backslash\mathbf{G}\times^U\mathbf{G}/U$ to $Z^2$ and
$m$ is multiplication. Indeed the completion in
\cite[Definition~4.2.2]{ar241213323} does nothing on the exterior products of the
local systems of rank $1$. Already over finite coefficients they are derived
complete by the Koszul resolution in the two sets of variables.
Thus the natural map from the ordinary to the completed exterior
product is an isomorphism on these generators, and hence on their thick
closure by exactness in each variable. The six operations
here agree after forgetting on the finite coefficient generators,
and hence on this thick closure. For several factors, composition
of the correspondences gives the compatibility with iterated products.

Zhu uses $m_*\eta^!$ for convolution, as in \cite[(4.17)]{ar250407482}. In fact on the correspondence the map of acting tori $\mathbf{T}^3\to\mathbf{T}^2$ is projection to the first and last factors. Thus the monodromic direct image is ordinary direct image by \cite[Proposition~4.28 and Remark~4.29(1)]{ar250407482}. The twist is on the left by \cite[Example~7.67 and Remark~7.83]{ar250407482}. The functor defining it is $F_*$ by \cite[Section~4.4.3, before Theorem~4.97]{ar250407482}.
On compact objects apply
\[
             A\longmapsto (\mathbb{D}_Z\,\operatorname{inv}^*A)[-d],
\]
where $\mathbb{D}_Z$ is Verdier duality and $\operatorname{inv}$
is inversion on $Z$. This is a contravariant equivalence reversing
products. Inversion reverses the two positions and inverts the
characters, and duality inverts the characters again, so the orbit is
preserved. Duality exchanges the two pairs of operations in
the product. Here the shifted product is obtained by conjugation by the shift $[d]$
from the unshifted one, namely $[-d]$ applied to the product
of $A[d]$ and $A'[d]$. Thus the signs in iterated products
are those of the shift functor, and all the isomorphisms
commute with partial products by composition of correspondences.

Convolution preserves compact objects on $\mathcal{I}_o$, since its compact objects are compact in $\mathcal{C}_o$, convolution there preserves compact objects, and the subcategory is a two-sided ideal. By duality the same holds on the ordinary side. Thus every face preserves compact objects, and the realisation can be taken in small idempotent complete stable linear categories
followed by Ind-completion. Indeed Ind-completion commutes with
tensor product and these colimits by extension of exact functors
to continuous ones. Passage to opposites preserves colimits and
tensor products of the small categories. For tensor products
take the stable idempotent complete envelope of the tensor of
the enriched generators. Keeping the coefficient
factor first, reverse the other factors and reverse the simplex
order. The two outside faces are thereby interchanged, so the
right $F_*$-action becomes the left $F_*$-action. All these
operations commute with $F_*$ by invariance under universal
homeomorphisms. This gives
\[
 \operatorname{Ind}\bigl((\operatorname{Tr}_{\mathrm{right}}
                (F_*,\mathcal{I}_o)^\omega)^{\mathrm{op}}\bigr)
          \simeq \operatorname{Tr}_{\mathrm{left}}(F_*,\mathcal{Z}_o).
\]
This uses neither compactness of $\Gamma\mathbf1_o$ nor duality on
the entire presentable category.

\smallskip
\noindent\emph{The trace functor and the summands.}
Apply \cite[Theorem~4.97(1)]{ar250407482} to the total ordinary
monodromic category. The group in question, with its pinned twist, is connected
reductive over the indicated finite field, with rational Borel
and the sum of simple root coordinates defined over that field.
The theorem allows the algebraically closed modular coefficient
field and imposes no condition on the order of the Weyl group.
For the coefficients use the filtered union of finite fields in \cite[(10.8)]{ar250407482}. Passage to perfections does not change the categories on the schemes in the nerves, by topological invariance of the \'etale site.

The trace splits over the stable orbits. Indeed convolution between distinct orbits vanishes by the corresponding vanishing in \cite[Section~3.1]{ar250104113} and the equivalence on compact objects. The projection of the unit to each orbit is therefore a unit for that summand. For a stable orbit $o$, in each degree take the summand with all factors in $\mathcal{Z}_o$. Each face preserves this summand and its complement. In fact a nonzero product belongs to the orbit of both factors, after applying $F_*$ to the appropriate factor at the twisted face, and $F_*^{-1}o=o$. Hence the semisimplicial diagram is the direct sum of these diagrams for all stable orbits and the remaining terms. The remaining terms give zero on realisation. Their images are generated by those in degree $0$, where for an orbit not fixed by $F_*$ the trace identity applied to its unit gives zero by orthogonality. This works also for an infinite sum, since tensor products and colimits of presentable linear categories commute with coproducts.

Apply contragredient duality to the perfect complexes for the
finite group and extend by Ind-completion to remove the opposite
category. The functor in degree $0$ on compact objects of $\mathcal{I}_o$ becomes
\[
       N_!h^* A[d],\qquad
       Z\xleftarrow{\ h\ }\mathbf{G}/\operatorname{Ad}_F U
             \xrightarrow{\ N\ }\mathbf{G}/\operatorname{Ad}_F\mathbf{G} ,
       \qquad h(g)=UgU .
\]
By \cite[(8.39) and Remark~8.59]{ar250407482}, the projections at the flag in \cite[(4.62)]{ar250407482} are $F(E)$ and $E$, in that order. For the action $g\mapsto u g F(u)^{-1}$ the map to $Z$ is therefore $\delta^u(g)=Ug^{-1}U$, as in \cite[Remark~3.10]{ar250407482}. This cancels the inversion
on $Z$, and finite group duality exchanges $N_*(\delta^u)^!$ with
$N_!(\delta^u)^*$. In Lang's isomorphism use the point $1$, with
stabiliser $\mathbf{G}^F$. This gives a summand of the ordinary
derived category of modules for the finite group.

To determine the direction of the action on the trace, describe
the maps in every degree of the bar construction. In
\cite[(8.44) and Lemma~8.66]{ar250407482},
applied to $BU\to B\mathbf{G}$ and the graph of $F$, the intermediate
simplicial stack is the \v{C}ech nerve of $N$. The horizontal
map in \cite[(8.44)]{ar250407482} sends a flag to the successive pairs of reductions to $U$,
with the closing pair as in \cite[(8.39)]{ar250407482}. One first takes the exterior
product, then pulls back by this map using $!$ and takes direct
image by the augmentation using $*$ as in \cite[(8.51)]{ar250407482}. These are the maps defining the functor from the trace in \cite[Theorem~4.97(1)]{ar250407482}. The target of the augmentation has trivial acting torus, so its monodromic direct image is ordinary direct image by \cite[Remark~4.29(1)]{ar250407482}.

In the bar construction with the twist on the right, write a term
with its coefficient first as $(A_0,A_1,\ldots,A_n)$. On the \v{C}ech stack choose frames at
the $n+1$ reductions. With indices modulo $n+1$ the transition
elements are $g_0,\ldots,g_n$ in $\mathbf{G}$, modulo
\[
 g_0\longmapsto u_0g_0F(u_1)^{-1},\qquad
 g_i\longmapsto u_i g_i u_{i+1}^{-1}\quad(1\le i\le n),
 \qquad u_i\in U .
\]
Indeed these are maps from the next frame to the current
one, with the source of $g_0$ twisted by $F$. Conversely these
maps give isomorphisms between the induced $\mathbf{G}$-torsors around the cycle
and give the closing isomorphism
\[
                 y=g_0 F(g_1\cdots g_n)
\]
at frame $0$. This gives the augmentation $N_n$ to the twisted
conjugation quotient. Write $h_n$ for the map to $Z^{n+1}$ in
the order of the $g_i$. After reversal, in the bar construction with the twist on the left,
the entries of Zhu's map, with the coefficient again listed first,
are
\[
                    (g_0^{-1},g_n^{-1},\ldots,g_1^{-1}).
\]
In particular the two inversions cancel in every entry. After
the two dualities the cocone on compact exterior products is
\[
 (N_n)_! h_n^*(A_0\boxtimes\cdots\boxtimes A_n)[(n+1)d].
\]
Here the shifts are taken on the individual entries before
permutation. The direct image duality can also be checked over
the atlas of $B\mathbf{G}^F$, where the fibres of $N_n$ are
products of copies of $\mathbf{G}/U$.

For $n>0$ the first face replaces $g_0,g_1$ by $g_0F(g_1)$ and the last
replaces $g_n,g_0$ by $g_ng_0$. On the reversed list these are
respectively left multiplication by $F(g_1^{-1})$ and right
multiplication by $g_n^{-1}$. The inner faces multiply adjacent
entries in reverse order after inversion. Thus the twist stays
$F_*$. The first and inner faces preserve $y$, whereas at the
last face the new closing isomorphism is $g_n y F(g_n)^{-1}$.
The arrow on the quotient is $g_n$ in this direction. Successive
changes of starting frame give the product of the corresponding
arrows. In each face one forgets just the intervening reduction,
so these are the isomorphisms obtained from composition of the
correspondences in \cite[(8.44)]{ar250407482}. They hold on the groupoids of frames, so
also specify the isomorphism at a change of frame acting
trivially on a point. They commute with every pinned automorphism or field power that commutes with $F$, by functoriality and topological invariance. Let $\mathcal{L}$ be a multiplicative local system of rank $1$ on $\mathbf{G}$, trivial on $U$, with a multiplicative isomorphism $F^*\mathcal{L}\simeq\mathcal{L}$ normalised at $1$. Then its fibre at $y$ is the tensor product of its fibres at the $g_i$. This isomorphism commutes with the last arrow, since the factors from $g_n$ and $F(g_n)^{-1}$ cancel by the chosen isomorphism.

Base change for the quotient map $\pi$ gives the functor in degree $0$ as $\operatorname{ch}\,\pi_!$ up to a common shift. In fact, pulling $\pi$ back to $\mathbf{G}/\operatorname{Ad}_F\mathbf{B}$ gives the $\mathbf{T}=\mathbf{B}/U$-torsor with total space $\mathbf{G}/\operatorname{Ad}_F U$.

To extend the formula to compact objects of $\mathcal{C}_o$, first take $\pi_!$ with coefficients in $R$ for the left monodromy action. On a free monodromic standard object this gives either zero or, up to shift, the extension by zero of the summand of the regular module of $\mathbf{T}^{wF}$ in the corresponding block. This follows from the Lang isogeny $t\mapsto t\,wF(t)^{-1}$ as in \cite[Lemma~2.8.3]{ar241213323} and \cite[Lemma~2.2.1]{ar241213326}. In particular the augmentation ideal acts nilpotently on the result.

In the target take the thick subcategory generated by these images. It contains the images of all compact objects since the free monodromic standard objects generate. Its objects are constructible also after forgetting the $R$-action. Extend $\pi_!$ from the compact objects to the Ind-completion of this target subcategory by colimits, and extend the forgetful functor by colimits to the ordinary derived category of sheaves on the quotient. Since $\pi_!$ is $R$-linear, the nilpotence just proved gives $\pi_!(A[1/x_i])=0$ for every free monodromic standard object $A$. Thus $\pi_!j\Gamma A\to\pi_! A$ is invertible for these objects and hence for every compact $A$. On the compact generators of $\mathcal{I}_o$, forgetting after $\pi_!$ agrees with taking the ordinary direct image with proper supports, by change of coefficients for the augmentation. This isomorphism extends by exactness and colimits to $j\Gamma A$, proving the formula.

To specify the common shift, let $\alpha$ denote the map from
$\mathbf{G}/\operatorname{Ad}_F\mathbf{B}$ to the group quotient,
$\beta$ the map from the same stack to
$Z/\operatorname{Ad}_F(\mathbf{T})$, and $u=\dim U$.
Take the trace functor to be
$\operatorname{ch}_0(\pi_!(-)[d])$, where
$\operatorname{ch}_0=\alpha_!\beta^*$ as in \cite[Section~4.1]{ar250104113}.
This is the normalisation of the preceding base change square.
The definition of $\operatorname{ch}$ in \cite[Section~3.1]{ar241213326}
includes a further common shift $[u]$. Tate twists are omitted.

Choose a representative $\dot w\in\Norm_{\mathbf{G}}(\mathbf{T})$ of $w$. On the cell with torus coordinate $t\dot w$ write
$L_w(t)=t\,wF(t)^{-1}$. For the left character $\lambda$,
the right character is $w^{-1}\lambda$. The condition
$w^{-1}\lambda=F_*\lambda$ is precisely $L_w^*\lambda=1$, since $F_*$ on characters is inverse to pullback. In this case $\lambda$ factors through the monodromy of the right $\mathbf{T}^{wF}$-torsor $L_w$ as a character $\chi$ of $\mathbf{T}^{wF}$, by \cite[Lemma~2.8.3 and Remark~2.8.4]{ar241213323}. To see the direction of the action, the arrows from $\dot w$ to $t\dot w$ in the torus quotient have the form $a$ with $L_w(a)=t$. Composition at the source by $s\in\mathbf{T}^{wF}$ replaces $a$ by $as$. This fixes the character convention even when $F_*$ permutes the characters nontrivially.

As in \cite[Definition~3.2.6]{ar241213323}, let
\[
 Y(\dot w)=\{gU\in\mathbf{G}/U\mid g^{-1}F(g)\in U\dot w U\}.
\]
The groups $\mathbf{G}^F$ and $\mathbf{T}^{wF}$ act by left and right translation, respectively. Use the resulting bimodule structure on cohomology, so the right action of $t\in\mathbf{T}^{wF}$ is pullback by right translation by $t^{-1}$. For the character $\chi$ the images
of the free monodromic standard and costandard objects are, respectively,
\[
 R\Gamma_c(Y(\dot w),\kappa)e_\chi[\ell(w)],
 \qquad R\Gamma(Y(\dot w),\kappa)e_\chi[\ell(w)],
\]
where $e_\chi$ is the block idempotent of $\mathbf{T}^{wF}$ corresponding to $\chi$. By \cite[Lemma~2.2.1]{ar241213326} the images under $\pi_!(-)[d]$ are the extensions by zero and by direct image, respectively, of $\kappa[\mathbf{T}^{wF}]e_\chi[\ell(w)]$. For the costandard assertion one
can check the exchange of $\pi_!$ with direct image from the
stratum after smooth pullback by $\pi$ itself. Then $\pi^*\pi_!$
is integration over the acting torus. By monodromicity for
the two torus actions this is tensoring over the two monodromy
rings, completed together, by the compactly supported cohomology
of the universal system restricted along $t\mapsto(t,F(t)^{-1})$,
with the corresponding character. This complex is perfect.
It vanishes if the restricted character is nontrivial after reduction, and otherwise
is the Koszul complex of the $d$ monodromy differences up to
shift, by the calculation in \cite[Section~2.8]{ar241213323}, since the image of
$t\mapsto(t,F(t)^{-1})$ is a direct factor with retraction given by the first projection. Tensoring with a perfect complex commutes with direct image, since this holds for the coefficient ring and hence for finite cones and summands of its shifts. Pullback by the torsor commutes with direct image by smooth base change. On the stratum the shift after integration over $\mathbf{T}$ is
$[d+\ell(w)+d-2d]=[\ell(w)]$. Applying \cite[Lemma~4.1.5]{ar250104113}
to $\kappa[\mathbf{T}^{wF}]e_\chi$ gives the standard formula. For
the other formula, the stratum is the classifying stack of
$\mathbf{T}^{wF}\ltimes(U\cap{}^{\dot w}U)$, whose unipotent subgroup
$U\cap{}^{\dot w}U$ has dimension $u-\ell(w)$, by~\cite[Example~4.1.1(ii)]{ar250104113}.
Dualising the shifted extension by zero of the
block for the inverse character gives its dual extended by direct image,
in shift $[\ell(w)-2u]$. Since $\alpha$ is proper and $\beta$ is
smooth of relative dimension $u$, duality past
$\operatorname{ch}_0$ adds $[2u]$, cancelling this discrepancy.
Duality on the smooth $\ell(w)$-dimensional variety $Y(\dot w)$
now gives the stated ordinary cohomology with shift $[\ell(w)]$,
as in \cite[Corollary~5.1.2]{ar250104113}.

The summand for $o$ is precisely the geometric $p'$-series in \cite[Lemma~5.3.1]{ar250104113}. For this parametrisation extend the choice of $p$-power roots of unity to a topological generator of the tame fundamental group of $\mathbb{G}_{\mathrm{m}}$ as in \cite[Sections~2.1--2.2]{ar250104113}. Use compatible lifts of the roots of unity of order prime to $p$ to characteristic $0$.
Indeed the corresponding standard objects give all such torus blocks for
the orbit, the different summands are orthogonal, and these
objects generate their respective trace summands. To determine which
blocks occur in each summand, decompose the regular module according
to the orthogonal trace summands. The projections commute with every endomorphism by orthogonality, so give central idempotents of the group algebra. By \cite[Corollary~7.7]{DL76} each ordinary irreducible character occurs with nonzero coefficient in a Deligne--Lusztig virtual character from a rational torus. Over a splitting modular system project the complex of integral cohomology with compact supports of the covering variety to the block of this irreducible character and to the block of the inducing character of that torus. Both block idempotents are integral. The projected complex becomes nonzero over the fraction field, since the indicated pair occurs in some cohomological degree. Its cohomology is bounded and finite over the valuation ring, so its derived reduction is nonzero by Nakayama's lemma. The reduction of the inducing character is determined by its $p'$-part. Thus change of coefficients places the block in the summand for the $p'$-part of the semisimple element corresponding to the ordinary series. The entire block lies there since its central idempotent is primitive. Every block is so obtained.
For the trivial character there is only one rational class over the
geometric class. No connectedness assumption on the centralisers
of the other semisimple elements is used for this geometric partition.

All these isomorphisms commute with the field pushforward $\varphi_*$,
permuting the orbit summands if necessary. In the correspondences defining the trace in \cite[(4.62)]{ar250407482}, apply $\varphi$ simultaneously to the intermediate flags. It commutes
with insertion, forgetting and closing the flags by $F$.
The base change isomorphisms for these universal homeomorphisms
commute with composition, so give the isomorphism on the whole
bar diagram. In degree $1$ the arrow $g_1$ goes from $g_0F(g_1)$ to $g_1g_0$,
so the isomorphism from the last face to the first uses its inverse.
Applying $\varphi$ gives the same arrow for the images of the frames
since $\varphi F=F\varphi$. Compatibility on compact objects of $\mathcal{I}_o$
extends by colimits in each variable and hence applies also after
$\Gamma$. On the stabiliser at $1$ the operation is the
actual automorphism $\varphi|_{\mathbf{G}^F}$. Its pushforward
is restriction by the inverse, keeping coefficients fixed.

The equivalence also commutes with tensoring by a multiplicative local system of rank $1$ as above. Consider in detail the case of a finite-dimensional commutative local $\kappa$-algebra $S$ with residue field $\kappa$ and a local system reducing to the trivial one, as used below. The torsion condition is
unchanged, since on the torus each $1+x_i$ is multiplied by a
unit congruent to $1$ modulo $\operatorname{rad}(S)$.
Thus the new and old variables differ by elements of the nilpotent
ideal $R\otimes_\kappa\operatorname{rad}(S)$. Consequently $j\Gamma$
commutes with this twist. On compact objects of $\mathcal{I}_o$ the isomorphisms
involving duality extend by scalars, with $S$-linear duality on
the extended generators and their thick closure. This follows
by checking the assertion on extensions of scalars and using
exactness and closure under direct summands. Tensoring by the local system preserves this subcategory. On a stratum the fibre of the twisting local system is free of rank $1$ over $S$, with the $x_i$ acting by nilpotent scalars $a_i$. The substitution $x_i\mapsto x_i-a_i$ is an automorphism over $S$, since the ideal generated by the $a_i$ is nilpotent. Hence the Koszul complex on the $x_i-a_i$ is a finite free resolution of the fibre over $R\otimes_\kappa S$. The fibre is therefore compact and torsion. The same computation of $\Gamma$ over $S$ places this module in the thick subcategory generated by $(R/I)\otimes_\kappa S$, since the quotients by the powers of the variables are filtered by copies of $(R/I)\otimes_\kappa S$. Extension by zero gives the assertion for the generators.
Inversion and duality each give the inverse local system. In the flag
correspondences the product of its pullbacks is its pullback
by multiplication, including the twisted face by the
$F$-structure. Hence the projection formula and the two
inversions in the degree $0$ calculation give tensoring
by the local system obtained by descent on the twisted conjugation quotient.
The isomorphisms commute with tensor products of such local systems
and extension of scalars, since the structural maps in the
correspondences do.

Under the monoidal equivalence $B$ corresponds to the sum $\mathcal{B}$
of tilting objects. It remains to verify projectivity of its trace with the
normalisation just fixed. In the semisimplicial bar construction for $\mathcal{C}$
all faces preserve compact objects, since convolution preserves
them and the twist is an equivalence. As above its realisation is
the Ind-completion of the realisation on compact objects. Thus
the map in degree $0$ takes compact objects to compact objects.
In particular $\operatorname{tr}(\mathcal{B})$ is compact.

The proof uses the argument of Zhu~\cite[Lemma~4.83]{ar250407482}
for the degree bounds needed here and in Section~\ref{bdm:grading}.
For these bounds let $F$ be any isogeny of a connected reductive
group in characteristic $r$ such that some positive power of $F$
is a split Frobenius endomorphism.
Write $X(w)$ for the variety of Borel subgroups in relative
position $w$ with their images under $F$. Write $\delta$ for
the action of $F$ on $W$ and $n=\ell(w)$. For constant coefficients
in $\kappa$ or in $\overline{\mathbb{Q}}_\ell$ for any prime
$\ell\ne r$,
\begin{equation}\label{eq:constant-dl-bound}
 \mathrm{H}_c^j(X(w))=0\quad(j<n),\qquad \mathrm{H}^j(X(w))=0\quad(j>n).
\end{equation}
The Lang map is \'etale since $dF$ is nilpotent and
$dF\operatorname{Ad}(g)=\operatorname{Ad}(F(g))dF$.
It follows that $X(w)$ is smooth of dimension $n$.
Thus the second assertion follows from the first by duality.
For $w$ of minimal length in its $\delta$-conjugacy class
use the affineness theorem of Orlik--Rapoport and He in the form
proved by Bonnaf\'e and Rouquier~\cite[Theorem~A]{BR08aff} and Artin vanishing
\cite[Corollary~4.1.2 and the proof of Theorem~4.1.1]{GeomBBD}.
By He and Nie~\cite[Section~1.2 and Theorem~3.1(1)]{ar11080282}, applied to $\delta^{-1}$ in their convention,
one can reach such an element by steps $w\mapsto sw\delta(s)$ with $s$ simple and
length nonincreasing. A step preserving length is either trivial
or a cyclic conjugation in one direction, by the exchange condition.
It preserves cohomology, since the cyclic map and the complementary
one compose to $F$ in either order and hence are universal homeomorphisms.
For a decrease write $t=\delta(s)$ and $w=sut$ with
$\ell(u)=n-2$. The reduced expression $sut$ gives the variety of chains of
flags in these three successive relative positions. Moving $s$ to
the end, again by a universal homeomorphism, gives the chains
\[
  A_0\xrightarrow{u} A_1\xrightarrow{t} A_2
           \xrightarrow{t} F(A_0)
\]
of Borel subgroups, with arrows denoting relative positions.
On the closed locus $A_1=F(A_0)$, omitting $A_2$ gives a bundle
over $X(u)$ with fibre $\mathbb{A}^1$. On its complement the
base is $X(ut)$ and the fibre is $\mathbb{G}_{\mathrm{m}}$. In fact
$\ell(ut)=\ell(u)+1$, so $A_0$ determines $A_1$ uniquely
on this complement.
To choose $A_2$ in the projective line of type $t$ through
$A_1$ omit $A_1$ and $F(A_0)$, which coincide in the first
case and are distinct in the second. The cohomology sheaves with compact
support along the fibres are constant by the exact sequence for
these sections in the projective line bundle. They vanish below
degrees $2$ and $1$, respectively. Induction on length and the
exact sequence for the closed locus prove \eqref{eq:constant-dl-bound}.

For the trace of $\mathcal{B}$ with coefficients in $\kappa$
only the principal block of $\mathbf{T}^{wF}$ occurs. Its regular module has a filtration with trivial factors
since this block is the group algebra of a $p$-group. The associated
local system on $X(w)$ therefore has a filtration with constant
factors. The same bounds hold for it by the long exact sequences.
The filtration of $\mathcal{B}$ by standard objects therefore gives
the first bound for its trace, and the filtration by costandard
objects gives the second. Hence its trace
is a finite module of finite projective dimension and is projective by self-injectivity of the group algebra. For the projectivity assertion compare \cite[Theorem~3.2.4]{ar241213326}. The degree here is for $\operatorname{ch}_0(\pi_!\mathcal{B}[d])$ with $\operatorname{ch}_0=\alpha_!\beta^*$.

By the argument with open cells, $\mathcal{B}$ additively
generates the tilting objects in the neutral component.
The image of the term in degree $0$ generates a categorical trace
under colimits in the stable sense. Indeed the terms of the
cyclic bar construction are generated by exterior products,
and their images in the colimit are obtained from degree $0$
by composing face maps. These images jointly generate by the
universal property of the colimit in presentable categories
with colimit-preserving functors. Hence this projective module generates
the blocks in $e_1$. If an indecomposable projective were missing,
then its simple top would be right orthogonal to all shifts of the module.

For the assertion about extension of scalars, note first that
invariants commute with flat extension. For morphisms between tensor
products of the $B_s$, write a left linear map in finite free bases as a finite sum with linearly independent
coefficients over $K$. Right linearity over $R_K$ holds separately
for each summand. Thus extension of the enriched additive category
gives the category over $R$ after adjoining summands. Taking
stable envelopes and Ind-categories gives
$D(\kappa)\otimes_{D(K)}\mathcal{H}_K\simeq\mathcal{H}_\kappa$.
This equivalence is monoidal and respects both restrictions in \textup{(i)} and \textup{(ii)} and the isomorphism interchanging them.
Extension of scalars preserves tensor products and colimits of
linear categories, so applies term by term to the cyclic bar
construction, including its map in degree $0$. No descent of the
geometric equivalence to a finite field of coefficients is required.
\end{proof}

\subsection{Specialisation of endomorphisms in the trace}\label{ta:continuity}\label{gr:10.2}

The proof adapts the argument of Eteve~\cite[Lemma~3.6.1]{ar261116014}, using ordinary Hochschild homology. For the completed group algebra distinguish the stalk at a point from the fibre obtained by evaluating the coefficients of each series.

Let $K$ be a finite field of odd characteristic $p$, and fix a based root datum with cocharacter lattice $Y$ of rank $l$ and Weyl group $W$. Let
\[
 R_0=K[[Y\otimes\mathbb{Z}_p]]=K[[x_1,\ldots,x_l]],\qquad
 I=(x_1,\ldots,x_l),
\]
where $1+x_i$ corresponds to the $i$th basis vector. For a compact subspace $X$ of $\mathbb{Z}_p^\times$ write
\[
 A=C(X,K),\qquad R=A[[x_1,\ldots,x_l]].
\]
Give $K$ the discrete topology, so the elements of $A$ are
locally constant. Write also $I$ for $IR$. For each $t\in X$,
the substitution $1+x_i\mapsto(1+x_i)^t$ makes sense modulo
$I^m$ and depends only on $t$ modulo $p^j$ for $p^j\ge m$.
As $t$ varies this defines an $A$-algebra automorphism $\psi_t$ of $R$.
The inverse is given by the function $t\mapsto t^{-1}$ on $X$.
Use the same notation for a constant power. Write $\mathrm{R}_\alpha$
for restriction of both actions of a bimodule along a ring automorphism
$\alpha$.

Over $R$ use the Soergel bimodules of Eteve~\cite[Definition~2.4.1 and Remark~2.4.3]{ar261116014}. For each simple reflection $s$ take $B_s=R\otimes_{R^s}R$. As in Lemma~\ref{geo:trace} take bounded complexes, direct summands and then the Ind-completion. The trace is taken over $A$. Fix an automorphism $\sigma$ of finite order of the based root datum, possibly the identity. Write $B$ for the sum of the Bott--Samelson bimodules for all reduced expressions, including the unit. Write $\mathcal{E}_X$ for the derived endomorphism algebra of $\operatorname{tr}(B)$ in the trace with the right action twisted by $\mathrm{R}_{\psi_t\sigma}$. For $X=\{u\}$ use the subscript $u$.

\begin{lemma}\label{ta:family}
Suppose that $X$ contains no root of unity. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $i$, $\mathrm{H}^i(\mathcal{E}_X)$ is a finitely generated projective $A$-module.
\item For each $u\in X$ the natural map
\[
             \mathcal{E}_X\otimes_{A,u} K\longrightarrow\mathcal{E}_u
\]
is an equivalence of algebras. Moreover, it commutes with the restriction induced by $\psi_v$ for any continuous function $v\colon X\to\mathbb{Z}_p^\times$ and with the constant $\mathbb{Z}_p$-linear automorphisms of $Y\otimes\mathbb{Z}_p$ normalising the set of simple reflections and commuting with $\sigma$.
\item If $\mathcal{E}_u$ is concentrated in degree $0$ for $u$ in a dense subset of $X$, then $\mathcal{E}_X$ is concentrated in degree $0$. In this case the algebras of the fibres are locally constant up to isomorphism, together with the actions of all the constant automorphisms in \textup{(ii)} and any fixed finite list of further operations induced on the generator over $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $F=\mathrm{R}_{\psi_t\sigma}$. For morphisms in the trace
use Eteve~\cite[Definition~A.1.1 and Proposition~A.5.1]{ar261116014},
as in \cite[proofs of Lemmas~3.2.1 and~3.2.2]{ar261116014}.
With the conventions of Zhu~\cite[Corollary~7.92, Example~7.93,
(7.68)--(7.70) and Proposition~7.95]{ar250407482} one uses
the category with reversed tensor product. Reversing the cyclic
order changes the twist on the left to one on the right.
In particular (7.68) of that paper becomes $zx\to x F(z)$.
By adjunction this is a map $z\to x F(z)\,{}^\vee x$, where
$1\to x\,{}^\vee x$ and $\,{}^\vee x\,x\to1$ are the unit
and counit. Thus the endomorphisms of $\operatorname{tr}(x)$
are computed by the ordinary trace of $z\mapsto x F(z)\,{}^\vee x$.
This trace can be expressed in terms of Hochschild homology.
To see that $B$ generates without any hypothesis on the centre,
first work over $\kappa=\overline{\mathbb{F}}_p$. The coefficient
ring there is $\kappa\otimes_K R_0$. The description by tilting
objects in Lemma~\ref{geo:trace} applies to a split group with
this root datum over any prime field of characteristic different
from $p$. Thus $B$ generates over $\kappa$.
By Lemma~\ref{geo:trace}\textup{(iii)}, the functor
$\operatorname{Hom}(B,-)$ commutes with extension of scalars on
tensor products of the $B_s$ and hence on all objects by compactness
and exactness. Field extension is conservative on complexes of
vector spaces, so $B$ generates over $K$. Each such tensor product
over $R_0$ is compact and therefore belongs to the thick subcategory
generated by $B$. Extension of scalars on these bimodules, as
described below, gives the same assertion over $R$.
For each $s$, choose a basis of $Y\otimes\mathbb{Z}_p$ adapted
to the two eigenspaces of $s$, using that $p$ is odd.
If $z$ is the group element corresponding to the vector on
the line negated by $s$, take $v=(z-z^{-1})/2$ as the variable
on that line. The other variables are fixed. Thus
$R=R^s\oplus vR^s$, and taking the coefficient of $v$ gives
a Frobenius extension. Each $B_s$ is therefore self-adjoint on
both sides. Thus every compact object has both a left and a
right dual. The category is rigid in the sense of Zhu, so the
trace functor preserves compact objects by
\cite[Definition~7.21, the remark following it, and Example~7.90]{ar250407482}.
Its image generates under colimits as in the proof of
Lemma~\ref{geo:trace}\textup{(iv)}. Thus $\operatorname{tr}(B)$
is a compact generator. With
\[
 E=\operatorname{End}(B),\qquad
 M=\Hom(B,B\otimes_R\mathrm{R}_{\psi_t\sigma}(B)\otimes_R {}^\vee B)
\]
in the Hecke category, the underlying complex of $\mathcal{E}_X$ is
\begin{equation}\label{ta:ordinaryhh}
                   \operatorname{HH}_A(E,M)=E\otimes^{\mathbf{L}}_{E\otimes_A E^{\mathrm{op}}} M .
\end{equation}
Here $E$ acts by precomposition and by its action inside the middle factor of the target. The Hom formula for the trace is natural for the coefficient maps used here. In the coend formula for maps from the trace of $x$ to that of $y$, a map $z\otimes x\to y\otimes Fz$ gives, with tensor signs suppressed,
\[
 \operatorname{tr}(x)\to\operatorname{tr}(z^\vee z x)
 \to\operatorname{tr}(z^\vee y Fz)
 \simeq\operatorname{tr}(y Fz F(z^\vee))\to\operatorname{tr}(y).
\]
The outside arrows use co-evaluation and evaluation.
Indeed, on reversing the tensor order in
\cite[(7.70) and Proposition~7.95]{ar250407482}, the inverse of the
cyclicity isomorphism first moves $Fz$ to the left as $z$.
One then evaluates $zz^\vee$.
Moving $zz^\vee$ back to the right and using naturality of
evaluation gives the composite above.
The maps on the bar resolution of the coend are given by the same operations with the intermediate morphisms inserted. A monoidal functor preserving the twist preserves these operations. In the resulting coend one can use the full subcategory on the generator by Morita invariance. This gives the bar construction for ordinary Hochschild homology in~\eqref{ta:ordinaryhh}. Thus it suffices to check base change on the underlying complex of the natural algebra map.

The trace map uses the dual with unit
$1\to z^\vee z$ and counit $zz^\vee\to1$. In passing from
$\Hom(zx,yFz)$ to $\Hom(z,yFz\,{}^\vee x)$ use instead the
adjunction with unit $1\to x\,{}^\vee x$ and counit ${}^\vee x\,x\to1$.
For $x=B$ either dual is represented by the sum of the bimodules corresponding to the reversed
words, since a simple factor is self-adjoint on both sides by the
Frobenius extension. The argument does not require the two duality functors to
agree on arbitrary morphisms.

Write $E_0$ for the endomorphism algebra over $R_0$. It is finite over its central subring $R_0$ acting on the left of $B$. Then
\[
                 E=R\otimes_{R_0}E_0,\qquad M=R\otimes_{R_0}M_0
\]
as modules for the outside left multiplication, where $M_0$ is the analogous Hom with the middle twist omitted. Indeed the inverse ring automorphism on all tensor factors, with the permutation of expressions by the diagram map, gives an isomorphism from the twisted middle bimodule to the original bimodule. Under this isomorphism the action of its endomorphisms changes. The ring $R$ is flat over $R_0$. For example, tensoring a finite $R_0$-module with $R$ gives the continuous functions on $X$ into that module with its $I$-adic topology. To verify this, a surjection of finite modules admits a continuous section as a map of sets, by successively lifting representatives in the $I$-adic filtration. On the kernel the induced topology is the $I$-adic topology by Artin--Rees. Applying this to a finite presentation proves the assertion and exactness. Reflection invariants and Hom therefore commute with this extension. For Hom one imposes right linearity on a left linear map between finite free modules, using just the finitely many variables $x_i$ and completeness. The tensor factors themselves extend by the same rule, since a reflection negates one variable and fixes the others and the invariants are obtained by replacing it by its square.
Here continuity of the right action for the topology defined by
the left ideal $I$ can be seen directly. On every Bott--Samelson bimodule the right
action of $x_i$ satisfies the monic polynomial
$\prod_{w\in W}(Z-w(x_i))$ with coefficients acting from the left, since
the coefficients are invariant and the two invariant actions
agree. Thus modulo the left ideal its $|W|$-th power vanishes.
It follows that the two $I$-adic topologies coincide by symmetry.
For a simple reflection $s$, let $v$ be the variable negated by $s$ in a system of variables in which $s$ fixes all the others. In the basis $1\otimes1,1\otimes v$ of $B_s$ the matrices of the right actions of the variables are obtained from those over $R_0$.
This holds for tensor products by successively taking those
bases. Thus an $R$-linear map on the left is also right linear
if and only if it satisfies finitely many matrix equations extended from $R_0$.
Likewise the functor on Bott--Samelson bimodules for evaluation at $u$ is defined
by evaluating these matrices. It preserves tensor products and
the twist, without requiring the coefficient stalk of $R$ at
$u$ to be $R_0$.

For $h\in R_0^W$, its actions on $M$ by precomposition and by the middle factor, respectively, are multiplication by $h$ and $\sigma^{-1}\psi_{t^{-1}}(h)$, since an invariant can be moved across every simple tensor factor. On both
\[
           \operatorname{HH}_K(E_0,M)\quad\text{and}\quad \operatorname{HH}_A(E,M)
\]
their difference is null-homotopic, by insertion of the central element $h$ in the bar construction. These homotopies are $R$-linear for the outside action.

The ideal of these differences contains $I^aR$ for some $a$. First fix $u\in X$ and work over $R_0$. Modulo a prime containing the differences at $u$, all the elements $(\sigma^{-1}\psi_{u^{-1}})^j(x_i)$, with $j$ divisible by the order of $\sigma$, are roots of
\[
                    \prod_{w\in W}(Z-w(x_i)).
\]
Indeed its coefficients and all their transforms by the given automorphism are invariant. Two of the roots coincide. As $u$ has infinite order, their difference is a power of $x_i$ times a unit, by the binomial expansion in characteristic $p$. Hence the prime contains $I$. Choose $a$ at this point and finitely many relations giving all monomials of degree $a$. The relations hold modulo $I^{a+1}$ on a clopen neighbourhood by continuity. There they give the required inclusion by Nakayama's lemma, since $I$ lies in the Jacobson radical and $I^a$ is finitely generated. A finite clopen partition proves the assertion.

The natural map
\begin{equation}\label{ta:hhrestrict}
             \operatorname{HH}_K(E_0,M)\longrightarrow \operatorname{HH}_A(E,M)
\end{equation}
is an isomorphism in the derived category. Let $L_0=E_0\otimes_K E_0^{\mathrm{op}}$, $L=E\otimes_A E^{\mathrm{op}}$. This map is induced by tensoring
\[
                    E_0\otimes_{L_0}^{\mathbf{L}}L\longrightarrow E
\]
over $L$ with $M$. The extension $L_0\to L$ is flat on both sides. In fact $R\otimes_A R$ is flat over $R_0\otimes_K R_0$. It is the filtered colimit, over finite clopen partitions, of the sums of $C(V,R_0)\otimes_K C(V,R_0)$ for the parts $V$, and the assertion follows from the flatness above.
The source of the multiplication map is therefore
\[
                    R\otimes_{R_0} E_0\otimes_{R_0}R
\]
subject to the relation that the two copies of $A$ act in the same way. Apply the Koszul complex on $x_1,\ldots,x_l$ in the copy acting on $M$ by precomposition. Left multiplication on $B$ by any $x_i$ is a bimodule endomorphism, so precomposition by this endomorphism acts on $M$ by left multiplication on the target. The resulting map is a quasi-isomorphism. Indeed, by flatness its effect on cohomology is given by the same multiplication map with $E_0$ replaced by its Koszul cohomology. Both copies of $I$ annihilate this cohomology, since the two central $R_0$-actions on $E_0$ agree. Thus both actions of $R$ factor through $R/I=A$ and already agree.

This remains a quasi-isomorphism after derived tensor product with $M$. It implies the claim before applying the Koszul complex. In fact the cone of~\eqref{ta:hhrestrict} has cohomology killed by $I^{2a}$ by the homotopies above. On such complexes the Koszul complex detects acyclicity. Remove the variables successively, observing that a nilpotent endomorphism of cohomology can be invertible only on zero, and that taking a cone preserves nilpotence of the remaining variables.

For the left hand side of~\eqref{ta:hhrestrict}, evaluation of $M$ gives the desired specialisation. Again apply the Koszul complex to the natural map. The Koszul cohomology of $M$ is the extension from $K$ to $A$ of that of $M_0$, and the coefficient evaluation after tensoring with $K$ induces the identity there. Thus the map on the coefficients after taking Koszul complexes is a quasi-isomorphism of $E_0$-bimodules. Tensoring over $A$ is exact since $A$ is absolutely flat. It commutes with the bar construction over $K$ with $A$ acting on the coefficient. The same nilpotence argument removes the Koszul complex from this map.

Finally take the Koszul complex on $x_1^a,\ldots,x_l^a$ on the left of~\eqref{ta:hhrestrict}. Its cohomology contains the original cohomology as a direct summand, by the $R$-linear null homotopies. It suffices to prove finite presentation over $A$ with this Koszul complex inserted on $M$. Its coefficient cohomology is finite free over $A$ by flat extension from $R_0$ and the finite length of the Koszul cohomology over $R_0$. Both $E_0$-actions on it are constant on a finite clopen partition. Indeed $E_0$ is generated over $R_0$ by finitely many elements. In each fibre the two actions of $I$ are nilpotent with index at most the dimension of the fibre, by Nakayama's lemma. Thus a fixed finite dimensional quotient of $E_0$ suffices, and each of its action matrices has entries in $A$.

For a finite dimensional $E_0$-bimodule the Hochschild homology over $K$ is finite dimensional in each degree. Indeed resolve the bimodule by successive surjections from sums of external tensor products of finite dimensional one-sided modules, using the regular modules of finite dimensional quotients at each step. On such a tensor product the assertion follows from the ordinary Tor formula and the fact that $E_0$ is noetherian on either side. The first quadrant spectral sequence gives the assertion. Applying this on each part of the partition and using the bounded range of the Koszul complex proves finite presentation. Here kernels and images between finite projective $A$-modules are finite projective, as is seen by making the matrices constant on a finite clopen partition. This also proves the assertion for the original direct summands.

The substitution $\psi_v$ for a continuous $v\colon X\to\mathbb{Z}_p^\times$ or one of the indicated lattice automorphisms commutes with the twist and preserves $B$ by applying the inverse map to each tensor factor and permuting the reduced words. Evaluation of coefficients commutes with the operation, its isomorphism on the generator and the twist. Hence the natural map on traces is equivariant. The argument used \eqref{ta:hhrestrict} only to show that the natural map is a quasi-isomorphism. No action by variable powers on $E_0$ is required. Finite projective modules have locally constant rank. Hence vanishing on a dense set implies vanishing, separately in each degree. In degree $0$ take a basis on a clopen neighbourhood and shrink it so that the multiplication, unit and the operators in the given finite list have constant entries.

It remains to include all the constant automorphisms in \textup{(ii)} at once. Indeed $\mathrm{H}^0(\mathcal{E}_X)$ is a quotient of $M/I^aM$, by~\eqref{ta:ordinaryhh} and the homotopies for the invariant elements. Use the untwisted description $M=R\otimes_{R_0}M_0$ above. An automorphism commuting with $\sigma$ commutes with the isomorphism removing the middle twist, since both maps act on each tensor factor by the inverse ring automorphism. For an automorphism sufficiently close to the identity on $Y\otimes\mathbb{Z}_p$, the permutation of the simple reflections is trivial. Its action on $R_0$ is the identity modulo any given power of $I$ once the congruence on the lattice is sufficiently strong. The same holds on each of the finitely many tensor products occurring in $M_0$, by the equality of the left and right $I$-adic topologies. On the dual one uses the inverse of the dual map. Thus the action fixes the matrices of maps in $M_0$ modulo any given power of $I$. By Artin--Rees for $M_0$ in the finite free module of left linear maps, a sufficiently high power suffices for equality modulo $I^aM_0$. Hence the action on $\mathrm{H}^0(\mathcal{E}_X)$ factors through a finite congruence quotient. Representatives of this quotient can therefore be included in the finite list of operations.
\end{proof}

\subsection{Unipotent blocks for field sizes near $q$ and $-q$}\label{ta:sign}\label{gr:10.3}

Let $e_1$ denote the sum of the block idempotents in the semisimple $p'$-series of $1$, as in Lemma~\ref{geo:trace}. For the full linear and unitary groups these blocks are the unipotent blocks.

\begin{lemma}\label{ta:change}
Let $\mathbf{G}$ be a split connected reductive group with a pinning over $\mathbb{F}_r$, let $w_0$ be the longest element of $W$ and let $\tau$ be the automorphism preserving the pinning and acting on $Y$ by $-w_0$. Suppose that $q=r^f$ with $f\ge1$, $p$ is odd, $p\ne r$ and $-q$ is a limit of powers of $r$ in $\mathbb{Z}_p^\times$. Then for every power $Q$ of $r$ sufficiently close to $-q$ the sums of blocks corresponding to $e_1$ for $\tau\varphi^f$ and the split Frobenius endomorphism over $\mathbb{F}_Q$ are derived equivalent. Moreover, a single two-sided complex inducing this equivalence can be chosen invariant under the pair of automorphisms induced by $\varphi$ and under the pairs of pinned diagram automorphisms defined over the prime field. In type $\mathsf{F}_4$ in defining characteristic $2$, if $\eta$ is a pinned exceptional isogeny with $\eta^2=\varphi$, the complex can also be chosen invariant under the pair of automorphisms induced by $\eta$.
\end{lemma}
\begin{proof}
First take coefficients in $\kappa=\overline{\mathbb{F}}_p$. In the algebraic realisation of Lemma~\ref{geo:trace} the right twist is $\mathrm{R}_{\psi_{q^{-1}}\tau^{-1}}$, and the second operator is $\mathrm{R}_{\psi_{r^{-1}}}$. Use $R=\kappa\otimes_K R_K$ as there.

Next remove the opposition automorphism $\tau=-w_0$. Work first in the homotopy category, before passing to the derived category of ordinary bimodules. Let $\Delta_s=[B_s\longrightarrow R]$ in degrees $0,1$, with differential multiplication. For a reduced word for $w_0$ let $T$ be the product of the $\Delta_s$. These are the standard objects of the geometric realisation above. Indeed the quotient of the tilting object for a simple reflection by the standard object on the open cell is the unit and its map generates $\Hom(B_s,R)$ by the filtration by standard objects. Thus the map is multiplication up to a unit. By length additivity of standards and the braid relations $T$ is invertible and conjugation by $T$ carries $\Delta_s$ to $\Delta_{w_0sw_0}$. It remains to verify that conjugation realises $\mathrm{R}_{w_0}$ monoidally.

Since $2$ is invertible one may lift an eigenbasis of $IR/I^2R$ to a system of power series variables by averaging over $\langle s\rangle$. The reflection negates one variable $v$ and fixes the others. Thus $B_s=R[z]/(z^2-v^2)$ with $z$ the image of $v$ from the right. The elements commuting with $R$ are $R(z+v)$ and their products under multiplication have image $2vR$. In the homotopy category this gives
\[
       \Hom(R,\Delta_s[1])=R/(v).
\]
The connecting map in the triangle $\Delta_s\longrightarrow B_s\longrightarrow R\longrightarrow\Delta_s[1]$ generates this cyclic module. Conjugation takes generators to generators up to the induced automorphism of the endomorphism ring of the unit. As a unit of a quotient of the local ring lifts, it therefore carries $B_s$ to the corresponding $B_{w_0sw_0}$.

Write $R_w$ for $R$ with ordinary left multiplication and right multiplication through $w$.
The map $x\mapsto w(x)$ gives an isomorphism from the bimodule with left action
through $w^{-1}$ and ordinary right action used in the proof of
Lemma~\ref{geo:trace} to $R_w$. In the derived category of ordinary bimodules $\Delta_s$ is isomorphic to $R_s$, since $z-v$ generates the kernel of multiplication on the left and $(z-v)z=-v(z-v)$. Thus $T$ becomes $R_{w_0}$. A choice of this isomorphism gives the desired monoidal isomorphism of functors there. It lifts on the additive category of the generating bimodules and their tensor products, since both functors take these objects to objects isomorphic to complexes concentrated in degree $0$. On such complexes the Hom sets are unchanged and there are no negative extensions, so the mapping spaces are discrete. In particular all the naturality and tensor diagrams lift together. Passing to the pretriangulated hull, summands and colimits gives an isomorphism of enhanced functors. This last step uses extension of exact functors from the additive category of generators. It requires no full faithfulness of ordinary derived realisation on complexes. This isomorphism commutes with restriction along each $\psi_u$. In fact, by invertibility, $\End(T)=R$, and the map to the endomorphism ring of $R_{w_0}$ is an isomorphism. Thus the isomorphisms for these restrictions may be chosen using the fixed isomorphism with $R_{w_0}$. This argument works also on the inverse of $T$.

The right twist is now the product of $\mathrm{R}_{\psi_{-q^{-1}}}$ and conjugation by $T$. Tensoring on the right by $T^{-1}$ gives an equivalence from the category twisted by $\mathrm{R}_{\psi_{-q^{-1}}}$ to the category twisted by this product. The induced equivalence on traces intertwines the second operator.

An additional pinned diagram automorphism preserves the sum of the coordinates of $U^-$ for the roots $-\alpha$ with $\alpha$ simple, is defined over the prime field and commutes with opposition. It fixes $w_0$, permutes the complexes for the simple reflections and hence preserves $T$. Again choose the isomorphism on $T$ using $R_{w_0}$. For several commuting operations the resulting maps commute because the maps on $R_{w_0}$ commute and the map on endomorphisms is injective. The isomorphisms for the bar construction and monodromy in Lemma~\ref{geo:trace} apply to this permutation of the simple coordinates just as to the field operator.

For the last assertion the equivalence in Lemma~\ref{geo:trace} applies to the additional operator induced by $\eta$. Indeed on these coordinates of $U^-$ $\eta$ interchanges the two lengths, squaring the coordinates of one length. If $z$ is the sum of the two coordinates which are squared, the sum defining the Whittaker character changes by $z^2-z$. Translation by $z$ on the Artin--Schreier cover gives the isomorphism of multiplicative local systems. Its square under composition with $\eta$ translates by the sum of all four coordinates, which on this cover is exactly the square map. Thus it commutes with the isomorphisms for the split Frobenius. The map induced by $\eta$ is invertible on $Y\otimes\mathbb{Z}_p$, permutes the simple reflections by conjugation and commutes with each $\psi_u$. The same action and bar diagrams therefore give the additional restriction functor. The functor preserves $T$ by the braid relations, and the permutation of the simple reflections fixes the longest element $w_0$. The isomorphism on $T$ is the one inducing the chosen isomorphism on $R_{w_0}$. Hence the change of twist intertwines this operator too.

Now take $X$ to be the closure of the $r^{-j}$ for $j>0$, intersected with a clopen neighbourhood of $-q^{-1}$ disjoint from the roots of unity. This is possible since $q>1$. At the dense set of points $r^{-j}$ in $X$ the endomorphism algebra in Lemma~\ref{ta:family} is concentrated in degree $0$ by Lemma~\ref{geo:trace} and faithfully flat extension of scalars. Each of the additional operators preserves the sum over all reduced expressions over $A$, via the inverse torus automorphism on each tensor factor and the permutation of the expressions. By Lemma~\ref{ta:family}\textup{(iii)}, the ordinary algebra with its operators is the same at $-q^{-1}$ and at all $Q^{-1}$ sufficiently close to it. The equivalences by the compact generators intertwine the operators because the isomorphisms on the generators give precisely the indicated actions on their endomorphisms. This gives the assertion on categories.

Here one may compare the enhanced actions directly. For an
endomorphism algebra $D$ concentrated in cohomological degree $0$
the functorial maps
\[
                D\longleftarrow \tau_{\leq0}D
                    \longrightarrow \mathrm{H}^0D
\]
are equivalences of associative algebras. For a differential graded
algebra $D$ the middle algebra takes cycles in degree $0$. Equivalently
one uses connective cover and truncation in degree $0$ on associative
algebras. Thus these equivalences work for the diagrams of algebra
automorphisms as well. For a generator $P$, an operator $U$ and
an isomorphism $\theta\colon U(P)\to P$, write
$\alpha(h)=\theta U(h)\theta^{-1}$ on its endomorphism algebra.
The isomorphism $v\mapsto U(v)\theta^{-1}$ from maps out of
$P$ to maps out of $P$ into the image object under $U$ is
$\alpha$-semilinear for the right actions. Thus the corresponding
operator on right modules is restriction along $\alpha^{-1}$ on
both sides of the equivalence.

For an enhanced equivalence $H$ on left module categories, say
from $D(C)$ to $D(C')$, the object $J=H(C)$ carries the right
$C$-action from the right multiplications. The bar resolution by
free modules gives $H\simeq J\otimes_C^{\mathbf{L}}-$, naturally
also for natural transformations of enhanced functors. In particular the
isomorphisms intertwining the operators on $C$ are isomorphisms of derived
bimodules, and the two composites with the inverse kernel $J'$
give the bimodule tensor identities. Both kernels are perfect on
the left by compactness. The adjunction for the inverse gives
$J\simeq\mathbf{R}\!\Hom_C(J',C)$, so $J$ is perfect also on the
right, and likewise for $J'$. This argument does not require
the field automorphisms on the two finite groups to have the same order.

Finally, extension of scalars to $k$ preserves both the identities and the block decompositions, since before extension the centre of each block algebra is local with algebraically closed residue field.
\end{proof}

\begin{corollary}\label{ta:sizes}
Let $\mathbf{G}$ be a split connected reductive group with a pinning over $\mathbb{F}_r$, let $\delta$ be a pinned diagram automorphism of finite order defined over $\mathbb{F}_r$, let $\iota=-w_0$ and let $q=r^f$ with $f\ge1$. Suppose that $p$ is odd and $p\ne r$. Then the sum of blocks for $e_1$ at $(q,\delta)$ is derived equivalent to each of the following sums.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The sum for $e_1$ at $(Q,\delta)$ for prime powers $Q$ sufficiently close to $q$.
\item The sum for $e_1$ at $(Q,\delta\iota)$ for prime powers $Q$ sufficiently close to $-q$.
\end{enumerate}
Moreover, these equivalences intertwine pinned diagram automorphisms commuting with $\delta$ and, for powers of the same prime, the automorphisms induced by $\varphi$. In \textup{(i)} one may also take $Q=P^f$ for any prime $P$ sufficiently close to $r$ and intertwine the automorphisms induced by the split Frobenius endomorphisms over $\mathbb{F}_r$ and $\mathbb{F}_P$, respectively.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{ta:family} with $\sigma=\delta^{-1}$ or $\iota\delta^{-1}$ and a clopen neighbourhood of $q^{-1}$ or $-q^{-1}$ avoiding torsion. The inverses of primes are dense by Dirichlet's theorem. Hence Lemma~\ref{geo:trace} gives concentration in degree $0$ on the whole neighbourhood. The algebraic category after extension to $\kappa$ depends only on the lattice and Weyl action. The choice of additive character for a particular defining prime is made only on the geometric side.
For the negative sign use the same conjugation by $T$ as in Lemma~\ref{ta:change}. It commutes with the diagram operation by the isomorphism on $R_{w_0}$. Lemma~\ref{ta:family}\textup{(iii)} applies to all the diagram automorphisms commuting with $\delta$. For the last assertion the map $v\mapsto v^{-f}$ is injective on $r(1+p\mathbb{Z}_p)$ and is a homeomorphism onto a coset of an open subgroup, by the $p$-adic logarithm. On this image use also the substitution for the function $v^{-f}\mapsto v^{-1}$. It is continuous even for $p\mid f$. This gives the required field automorphisms at $r^{-f}$ and $P^{-f}$. Applying the equivalences to the regular modules as in the proof of Lemma~\ref{ta:change} gives the required two-sided complexes.
\end{proof}

For the application to $\mathrm{GU}_n(q)$ and its adjoint group, opposition is the indicated diagram map. If $e=\operatorname{ord}_p(-q)$ is odd, then $d=\operatorname{ord}_{p^N}(-q)$ is odd for all $N$. Taking $2j\equiv1\pmod d$ gives arbitrarily large $Q=q^{2j}\equiv-q\pmod{p^N}$. Let $F$ be the Frobenius endomorphism for the Hermitian form with Gram matrix $1$. The Frobenius endomorphism for the chosen pinning is $\operatorname{Ad}(J)F$, where $J$ is a signed antidiagonal matrix fixed by $\varphi$. Choose $aF(a)^{-1}=J$ by the Lang--Steinberg theorem~\cite[Theorem~4.2.9]{DM20}. Then $a^{-1}\varphi(a)$ is fixed by $F$, so the field automorphism induced on $\mathbf{G}^F$ by this change of basis is $\operatorname{Ad}(a^{-1}\varphi(a))\varphi$.

\begin{proposition}\label{ta:local}
Let $p$ be odd with $p\ne r$ and suppose that $e=\operatorname{ord}_p(-q)$ is odd. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every unipotent block of $\mathrm{GU}_n(q)$ with abelian defect group admits a graded derived equivalence compatible with the Brauer map for every extension of index prime to $p$ stabilising the block and acting by standard automorphisms.
\item If $p\mid q+1$ and $n<p$, then the principal block of $\mathrm{SU}_n(q)$ and that of each of its quotients by a subgroup of scalar matrices admit such equivalences for every extension of index prime to $p$ acting by standard automorphisms.
\end{enumerate}
\end{proposition}
\begin{proof}
Write $a=v_p((-q)^e-1)$ and take $N>a$ sufficiently large in the choice of $Q$ before the proposition. Field automorphisms stabilise each unipotent block of the split group. Indeed its ordinary unipotent constituents occur in the permutation character on cosets of a Borel subgroup, and the field map fixes the basis of the ordinary Hecke algebra indexed by the double cosets. The equivariant isomorphism of centres therefore pairs the individual blocks without requiring a correspondence between their cores. By Fong--Srinivasan~\cite[(3B), (3E), (5D), (5E) and (7A)]{FS82}, a block of weight $w$ has a defect group of order
\[
                         p^{aw+v_p(w!)}
\]
on either side. This follows by taking a Sylow subgroup on the subspace of dimension $ew$ on which the defect group acts without fixed vectors and summing $v_p((-q)^{ei}-1)=a+v_p(i)$ and the corresponding split formula. The largest elementary divisor of the Cartan matrix is the order of a defect group and the equivalence preserves its elementary divisors by the integral pairing on projectives. Thus the weights agree. For $w=0$ the defect group is trivial and the identity equivalence suffices. Assume therefore that $0<w<p$, since for $w\ge p$ a $p$-cycle acts nontrivially on the first $p$ torus factors.
By \cite[proof of (5D)]{FS82} the fixed space has dimension equal to the size of the core, and the block on this space has defect $0$. The other summands are determined by the base-$p$ expansion of $w$, as for the empty core in dimension $ew$. Apply \cite[(5E)]{FS82} only to the group in dimension $ew$ with empty core.

On the split side take multiplication by $T_+=\mathbb{F}_{Q^e}^\times$. On the unitary side use $\mathbb{F}_{q^{2e}}$ over $\mathbb{F}_{q^2}$ with
\[
 (x,y)=\operatorname{Tr}_{\mathbb{F}_{q^{2e}}/\mathbb{F}_{q^2}}(xy^{q^e}),
 \qquad T_-=\{u:u^{q^e+1}=1\}.
\]
This is a nondegenerate Hermitian form since $e$ is odd. In both cases the subgroup of order $p$ acts irreducibly since $Q,q^2$ have order $e$ modulo $p$. A normalising element normalises the field algebra generated by this subgroup. The centraliser on one space is $T_\pm$ and the normaliser is $T_\pm\rtimes C_e$. For a generator of the complement take the $Q$-power map or the $(e+1)/2$-th power of the $q^2$-power map. The map on the unitary side preserves the form and acts by $q^{e+1}\equiv-q\pmod {q^e+1}$.

The $w$ summands of dimension $e$ just described have distinct kernels on $D=(T_{\pm,p})^w$. Thus the full normaliser permutes them and preserves the fixed space. Write $G_0$ for the group on the fixed space. Then
\[
        \Norm(D)=((T_\pm\rtimes C_e)\wr\mathfrak{S}_w)\times G_0.
\]
The root on $T_\pm^w\times G_0$ is principal on the first factor and is the block $b_0$ of defect $0$ corresponding to the core on the second by \cite[proof of (5D)]{FS82}. This root is invariant under $\Norm(D)$. Averaging the $p'$-part of the torus gives the correspondent algebra
\begin{equation}\label{ta:normaliser}
 k\big[(C_{p^a})^w\rtimes(C_e\wr\mathfrak{S}_w)\big]\otimes_k kG_0b_0.
\end{equation}
Indeed the complement acts faithfully, so the normal Sylow subgroup of the first group is self-centralising. Each defect group contains this Sylow subgroup. The Brauer images of distinct blocks are nonzero and orthogonal in its group algebra, which is local. Thus there is only one block. The map $x\mapsto x^r$ on the $w$ summands of dimension $e$ commutes with the chosen generators of the complements and with permutations of the summands, raises the cyclic coordinates to the $r$-th power and differs from the entrywise map by a linear change of basis preserving the form where appropriate. Thus the composite stabilises the indicated normaliser. Removing the matrix algebra by its unique simple module commutes with these actions up to isomorphism. The two remaining algebras with their actions agree since $Q\equiv-q\pmod {p^a}$.

In choosing the representative of the field map take the indicated
semilinear maps on the $w$ summands and the ordinary coordinate
field map in a standard basis on the fixed space. In the unitary
case the trace form goes over to its $r$-th power under this
semilinear map. Thus the difference from the original field map
in a standard basis is inner in the full group. Two representatives
of this outer automorphism preserving $D$ differ by conjugation by an
element of $\Norm(D)$, so the change is inner also on the local
side when comparing such representatives. The root on the fixed
space is preserved, since the global block is fixed and all its
roots for $D$ are conjugate under $\Norm(D)$, which fixes this
root. Consequently removing the matrix factor and composing the
three equivalences gives invariance of a bimodule class for the
specified representatives. No common finite order lift of the two
field actions is required in Lemma~\ref{ta:inner}.

The exponent $2jf$ of $r$ in $Q$ can be taken to have the same $p$-part as $f$. Indeed $\operatorname{ord}_{p^N}(-q)$ is divisible by $p$ for all sufficiently large $N$, since $-q$ has infinite order, so $p\nmid j$. Use Proposition~\ref{ta:factors} below if $e>1$, and Lemma~\ref{ta:torus} if $e=1$, when the core is empty and $n=w<p$. In either case take the identity component of the graded complex for the split extension by the $p'$-part of the group of field automorphisms. It is invariant under $\varphi^{f_p}$, where $f_p$ is the $p$-part of $f$. This power also generates the subgroup of field automorphisms of order prime to $p$ on the unitary side, since on that side the group of field automorphisms has order dividing $2f$. Composing with the equivalence of Lemma~\ref{ta:change} and the isomorphism of the algebras in \eqref{ta:normaliser} after removing their matrix factors gives the required invariant class. If a degree acts on $\widehat G$ by an inner automorphism, it has a representative centralising $\widehat G$. Multiplying this representative by the block idempotent gives a unit of the corresponding degree centralising the block algebra, so the degree lies in $K$ of Lemma~\ref{ta:inner}. Thus the quotient by $K$ is cyclic. This proves the first assertion.

The assertion for the special group is immediate if $n=1$. For $n\ge2$ use the following projection. If $H\lhd J$, $J/H$ is cyclic of $p'$-order, and the twists of a block $c$ of $J$ by all linear characters of $J/H$ are distinct, then
\[
           a_0=\sum_{\chi\in\widehat{J/H}}c^\chi,\qquad
           kHa_0\xrightarrow{\ \sim\ }kJc,\quad u\longmapsto uc.
\]
Indeed taking the fixed algebra of the twisting action on the product of the blocks gives this isomorphism, with inverse the sum of the translates. In particular $a_0$ is a block. The same calculation applies on the normalisers. A defect group of $c$ lies in $H$ and is a defect group of $a_0$ by~\cite[Theorem~6.8.9(ii)]{Linck}, since $|J:H|$ is prime to $p$ and $a_0$ is the unique block of $H$ covered by $c$. The normaliser in $J$ maps onto $J/H$ by conjugacy in $H$, and Brauer correspondence commutes with twisting. Consequently the twists stay distinct locally, and applying $\Br_D$ to the sum determines the corresponding block of the normaliser in $H$. The projections commute with automorphisms preserving the blocks.

Apply Lemma~\ref{ta:change} directly to the adjoint groups with $e=1$. In each group $e_1$ is the principal block idempotent. In fact inflation to the full group preserves the condition that the $p'$-part of the semisimple element defining the series is $1$. The characters of the maximal tori of $p$-power order inflate to such characters, and the Deligne--Lusztig characters inflate as well. The flag varieties agree and the covering varieties differ by the fixed scalar torus, since lifting the Lang condition requires only a scalar correction by the Lang--Steinberg theorem~\cite[Theorem~4.2.9]{DM20}. By Fong--Srinivasan~\cite[(5D) and (6A)]{FS82} the full group has only one unipotent block. First restrict to the trivial character of the scalar $p'$-subgroup and then divide out the scalar $p$-subgroup. This preserves the block, since the $p$-part of the determinant splits off the scalar $p$-subgroup when $p\nmid n$. On the split side apply Lemma~\ref{ta:torus} to the adjoint group. Thus both complexes are constructed for the adjoint groups themselves. There is no need to descend a complex through a central $p$-subgroup.

The adjoint quotient by the projective special group is cyclic of order dividing $n$. Each nontrivial twist inflates to a determinant twist moving the principal block, since the corresponding semisimple element is a nonidentity scalar. Thus the projection $u\mapsto uc$ induces an isomorphism of the principal block algebras under which the diagonal automorphisms act by inner automorphisms. The centre of the special group has order prime to $p$. A Sylow $p$-subgroup of the special group is
\[
 P=\{(u_i)\in(C_{p^a})^n:\prod_i u_i=1\}.
\]
Taking $u,u^{-1}$ in two coordinates and $1$ elsewhere shows that the diagonal entries give distinct characters of $P$. Thus the normaliser consists of the monomial matrices of determinant $1$. Averaging the diagonal $p'$-part gives $k[P\rtimes\mathfrak{S}_n]$, since the permutation lifts corrected by diagonal signs multiply modulo diagonal signs of determinant $1$. This algebra is a single block by the same argument as for~\eqref{ta:normaliser}, since $\mathfrak{S}_n$ acts faithfully on $P$. The same quotient results for the adjoint normaliser by splitting off the scalar $p$-group via the $n$-th power map. Indeed the inverse image in the full unitary group of the Sylow $p$-subgroup of the adjoint torus has the Sylow $p$-subgroup of the diagonal torus as its unique Sylow $p$-subgroup. These isomorphisms preserve the field action. Diagonal conjugation is inner on the local quotient. Indeed a diagonal element is a product of a scalar, a $p$-element of determinant $1$ and a diagonal $p'$-element, since the $n$-th power map on scalar $p$-elements is bijective. The first acts trivially and the second acts by an element of $P$. The commutators of the third with the chosen permutation lifts are diagonal $p'$-elements of determinant $1$ and disappear after averaging. Passing to the trivial character of any remaining centre of the special group and applying Lemma~\ref{ta:inner} proves the assertion.
\end{proof}

\subsection{Lifting stable isomorphisms of bimodules}\label{ta:lift}\label{gr:10.4}
The following criterion is needed for equivariance in defining characteristic and for some exceptional covers. Here $R=kGb$ and $S=k\Norm_G(D)b'$ as in Section~\ref{sec:introduction}. A stable bimodule isomorphism for complexes means an isomorphism in the bounded derived category of bimodules modulo perfect complexes of bimodules.

\begin{lemma}\label{ta:stable}
Let $A$ be as in~\eqref{eq:brauercompat}, let $D\ne1$ and let $T$ be a two-sided tilting complex for $R,S$ stably isomorphic as a bimodule to $M=bkGb'$. Suppose that $T$ as a complex of left $R$-modules is invariant up to isomorphism under $A$, or that $T$ as a complex of right $S$-modules is invariant up to isomorphism under $\Norm_A(D)$. Then there is an equivalence as in~\eqref{eq:brauercompat} for $A$.
\end{lemma}
\begin{proof}
Tensoring by a two-sided tilting complex preserves the perfect bimodules, as is seen on the free bimodule since the tilting complex is perfect on each side. In the quotient by perfect bimodule complexes, the isomorphisms for the action on $T$ satisfy the multiplication law. Indeed for $M$ the maps on
$U_g\otimes_R M\otimes_S V_{g^{-1}}$ are multiplication in $kA$, with inverses obtained from homogeneous units. Conjugate these maps by the given stable isomorphism.

By Rickard~\cite[Theorem~2.1]{hfRickard}, morphisms between modules in the singularity category of a symmetric algebra are module maps modulo maps through projectives.
If $T$ is invariant on the left, compare $T$ with its image under each element of the grading group by tensoring both complexes on the left by the inverse of $T$. The resulting self-equivalence of $S$ sends the regular module to itself, hence is given by an invertible bimodule. This bimodule is stably isomorphic to $S$ by the preceding paragraph. Both are indecomposable, and $S$ is nonprojective as a bimodule since $D\ne1$. Thus they are isomorphic by Krull--Schmidt. If $T$ is invariant on the right, then tensoring on the right by the inverse of $T$ gives the corresponding argument over $R$. In either case two-sided invariance follows.

For each degree the isomorphisms can be chosen to induce the specified stable isomorphisms. After tensoring by the inverse, the map from endomorphisms to stable endomorphisms becomes the quotient map from $\Zent(R)$ modulo the ideal of bimodule maps through projectives. This ideal is proper since $R$ is nonprojective, so it lies in the radical. Units lift, and the discrepancies in the products now lie in $1+\operatorname{rad}\Zent(R)$. Correct them successively by averaging as in Lemma~\ref{lem:coherence}, using the filtration by powers of the kernel ideal to preserve the chosen isomorphisms in the stable category. This gives a graded complex.

To check compatibility with the Brauer map follow the proof of Lemma~\ref{lem:diagonal}. The component of degree $g$ is $U_g\otimes_R T$. The stable isomorphism with $M$ now intertwines both multiplications from degree $1$ to degree $g$, the right one by the choice of isomorphisms. Thus the equality of the multiplications on $T$ also holds on $M$ modulo projectives. Applying the diagonal Brauer quotient and evaluating on $bb'$ gives the claimed equality.
\end{proof}

\begin{corollary}\label{ta:defining}
Let $p=r$, $Z\le\Zent(S_0)$ and $G=S_0/Z$. Suppose that $b$ is a block of $kG$ satisfying \eqref{eq:sector}. Then $b$ satisfies \eqref{eq:brauercompat}.
\end{corollary}
\begin{proof}
Here is a direct argument for the case of Humphreys's theorem~\cite[Section~8.5]{Humphreys} on blocks of positive defect in defining characteristic needed here. The scalar centre has order prime
to $p$. The block can therefore be lifted to $S_0$ without changing the
isomorphism type of the defect group. Write $P$ for a nontrivial
abelian defect group of the lifted block and
$N=\Norm_{S_0}(P)$. Then $\Osub_p(N)=P$, since every normal
$p$-subgroup of $N$ lies in every defect group of the Brauer correspondent.

There is a proper flag stabilised by $N$ such that $P$ acts
trivially on the successive quotients. In the linear case take
fixed spaces successively on the quotient. In the unitary case
take the radical $W$ of the fixed space. This is nonzero whenever
the action is nontrivial, since otherwise the nonzero orthogonal
complement of the fixed space would itself have a nonzero fixed
vector. Continue on $W^\perp/W$ and complete the flag by
taking orthogonal complements. The action on the dual factors is trivial too.
Let $U$ be the kernel of the action of the flag stabiliser in $S_0$ on the successive quotients. Then $P\le U$, and $\Norm_U(P)$ is a
normal $p$-subgroup of $N$. If $P<U$, then $P<\Norm_U(P)$ since $U$ is a finite $p$-group, contrary to $\Osub_p(N)=P$. Thus $P=U$.

In an adapted basis the matrices $u-1$ for $u\in U$ span all
strictly upper block triangular matrices over the natural field. This is
immediate in the linear case. For the antidiagonal Hermitian
form write $i'=n+1-i$. A position $(i,j)$ fixed by reflection
$(i,j)\mapsto(j',i')$ admits all coefficients of trace $0$.
For a pair of distinct positions the coefficients $t,-t^q$,
$t\in\mathbb{F}_{q^2}$, span both coordinates. If the two matrix units
have a nonzero product in either order, the unitary condition also requires a coefficient $v$
in the reflected fixed position, with $v+v^q=-t^{q+1}$.
Such a $v$ exists and this extra coordinate is already in the
span. These matrices are unipotent of determinant $1$.

Since $U$ is abelian, the matrices in this span commute.
If the flag had more than two blocks, then matrix units in
consecutive blocks would fail to commute. Commuting with every upper off-diagonal matrix
unit now gives $\Cent_{S_0}(P)=\Zent(S_0)P$. Indeed the diagonal
blocks must be the same scalar and the lower block $0$.
In the unitary case the scalar has norm $1$, and in both cases
its $n$th power is $1$. Thus every block of the centraliser is
fixed by $N$. The inertial quotient $N/\Cent_{S_0}(P)$ has order
prime to $p$, so $P$ is Sylow in $N$. If it were properly contained in a
$p$-subgroup of $S_0$, its normaliser there would be a larger $p$-subgroup of $N$. For $n\ge3$ a Sylow subgroup
is nonabelian, already on a subspace of dimension $3$. In the
unitary case the commutator of two upper unitriangular matrices with
entries $u,u'$ in position $(1,2)$ has upper right entry
$u'u^q-u(u')^q$, nonzero for $u=1$ and
$u'\in\mathbb{F}_{q^2}\setminus\mathbb{F}_q$. Thus only
$\mathrm{SL}_2(q)\cong\mathrm{SU}_2(q)$ and its projective
quotient need consideration for nontrivial abelian defect groups.

For $\mathrm{SL}_2(q)$ use simple-minded collections. Order the indices as in the constructions of Okuyama and Yoshii described by Wong~\cite[Definitions~2.16--2.17]{Wong}.
Use left modules. It suffices to suppose that $q=p^f$ with $f>1$,
by Proposition~\ref{prop:cyclicdef}. Work first on
$G=\mathrm{SL}_2(q)$ and take $D$ upper unitriangular. Then
$N=\Norm_G(D)$ is the Borel subgroup and $\Cent_G(D)=D\Zent(G)$.
Write
\[
R=kGb,\qquad S=kNb',\qquad M=bkGb'.
\]
By Lemma~\ref{alt:induction}, $b'$ is the idempotent of $k\Zent(G)$
for the central character of $b$, $bb'=b$ and $M$ gives a stable equivalence of
Morita type with inverse its dual.

For the residues modulo $q-1$ take representatives $0\leq a\leq q-2$.
When $p$ is odd take those for which $(-1)^a$ is the value
of the central character at $-1$. Write
$\bar a$ for the representative of $-a$. Let $T_a$ be the
simple $S$-module on which the diagonal torus acts by
$\operatorname{diag}(x,x^{-1})\mapsto x^a$. Write $L_a$ for the
corresponding simple $R$-module of Lemma~\ref{alt:digit}, with
$a=\sum_u a_up^u$ and $0\leq a_u<p$. Let $V_a=L_a|_N$ and
$M_a=M\otimes_S T_a$. By Lemma~\ref{alt:induction} the socle and
head of $V_a$ are $T_a$ and $T_{\bar a}$, respectively, and the
head and socle of $M_a$ are $L_a$ and $L_{\bar a}$, respectively.
Also $M_0=L_0$ whenever $0$ occurs, and $M_a$ is the whole
induced module for $a\ne0$.

Order the orbits of the group generated by multiplication by $p$ and by $-1$ according to their
least representatives. The orbit of $0$, when it occurs, needs
no further change. For each remaining orbit $K$ let $J$ be the orbit of
its minimum under multiplication by $p$, and let $I=-J$.
Thus $K=I\cup J$, with $I=J$ or $I\cap J=\varnothing$. In the notation of Wong~\cite[Definition~2.17]{Wong}, $J_t$ is $J\setminus I$.
For a nonsimple module
with simple head and socle here, its heart means its radical
modulo its socle. The proof uses the following two facts.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $j\in J$ the heart of $V_j$ has composition factors indexed only by orbits preceding $K$.
\item For $a$ in $K$ or a later orbit, if $L_i$ occurs in the heart of $M_a$
and $i$ belongs to the set $I$ of some step, then that step
is strictly later than the orbit of $a$.
\end{enumerate}

For (a) first take $j=\min K$. All weights other than the
two extremal ones have absolute value strictly less than $j$.
Each extremal weight occurs once before reduction modulo $q-1$.
Twisting gives the assertion for all of $J$.
For (b) let $W_r=\operatorname{Sym}^r(k^2)$. In the Grothendieck
group, for $0<a<q-1$,
\[
                         [M_a]=[W_a]+[W_{\bar a}].
\]
In fact induction can be realised on homogeneous functions
on the nonzero vectors of $\mathbb{F}_q^2$, extended by zero
at the origin. In the polynomial description with
$X^q=X,\ Y^q=Y$ the monomials have total degrees $\bar a$ and $\bar a+q-1$, since the function corresponding to a vector of the induced module satisfies $f(xv)=x^{-a}f(v)$ for $x\in\mathbb{F}_q^\times$. The monomials of degree $\bar a$ span a submodule.
The quotient is the component of degree $\bar a+q-1$ of
$k[X,Y]/(X^q,Y^q)$, dual to its component of degree $a$
by multiplication into the invariant top line. Duality
preserves the composition factors.

If $L_i$ occurs in $W_r$, $0\leq r\leq q-1$, then $i\leq r$
and $q-1-r$ is a sum of the digits of $q-1-i$ times their
place values with independently chosen signs. The factor
$L_r$ occurs just once. To see this use the character identity
\[
 [W_{ps+t}]=[W_s^{(1)}\otimes W_t]+
             [W_{s-1}^{(1)}\otimes W_{p-2-t}]
              \quad(0\leq t<p),
\]
with negative subscripts giving $0$. It follows by listing
the weights of the algebraic $\mathrm{SL}_2$-modules.
Induct on $f$ using the tensor product formula above. In the
first term the last digit of $q-1-i$ is $p-1-t$ with positive
sign. In the second it is $1+t$ with negative sign, since
$q-1-ps-t=p(q/p-s)-(1+t)$.
After the head and socle of $M_a$ have been removed, each
remaining occurrence thus comes from an $i<r$, even when
$a=\bar a$. For $i\ne0$ the signs on the nonzero digits
of $\bar i$ must then include both signs. If $i$ is in the
set $I$ at a step, rotate the digits of $\bar i$
to the minimum of that orbit. This multiplies the signed
sum modulo $q-1$ by a power of $p$. The new absolute value is
strictly smaller than the minimum and represents an element of the
orbit of $a$ under multiplication by $p$ and $-1$. This proves (b).

Construct a sequence of standard equivalences
$E\colon\Db(R)\longrightarrow\Db(C)$ with $C$ symmetric.
At the start $E$ is the identity. Write $U_a$ for the simples
of $C$ at the current step. For indices in earlier orbits these represent
$E(M_a)$ in the singularity category, and for all other indices
$U_a=E(L_a)$ in the derived category. The assertion
for $0$ holds before the first step.

The algebra $C$ is indecomposable and nonsemisimple, since the centre of $R$ is local and its singularity category is nonzero. Both properties are invariant under derived equivalence. As in the proof of Lemma~\ref{spthree:kernel}, represent $E$
and its composite with $M$ in the respective singularity categories
of bimodules by bimodules $P,F$ without projective bimodule
summands. They are projective on each side and induce stable
equivalences of Morita type. Each of $P,F$ is indecomposable. Indeed, on bimodules projective on both sides, tensoring with the inverse bimodule gives an isomorphism from the stable endomorphism ring of $P$ or $F$ to that of the corresponding regular bimodule. The stable endomorphism ring of the regular bimodule is local, being a quotient of the centre of a block. A nonzero summand of $P$ or $F$ remains nonzero in the stable category of bimodules. Since the semisimple quotients are separable, $P$ and $F$ take simple modules to indecomposable nonprojective modules by Linckelmann~\cite[Theorem~2.1(ii)]{hfLinck}. Write $F(V)=F\otimes_S V$ and
$Y_a=F(T_a)$. Then
\[
  Y_a=U_a\quad(a\text{ in an earlier orbit}),\qquad
  P\otimes_R L_a=U_a\quad(a\text{ in } K\text{ or a later orbit})
\]
up to isomorphism. Also $F$ is a summand of $P\otimes_R M$
and $P$ a summand of $F\otimes_S M^\vee$, by the two stable
identities and Krull--Schmidt.

For $a$ in $K$ or a later orbit, $Y_a$ has head $U_a$ and socle $U_{\bar a}$.
For a nonprojective simple module $S$ and a module $M$ without
projective summands, passage to the stable category preserves
the spaces of homomorphisms in both directions between $S$ and $M$.
Indeed a nonzero map from a simple through an indecomposable projective
forces the second map to be injective on the socle, hence a split monomorphism.
Dually a nonzero map to a simple through such a projective forces
the first map to be a split epimorphism.
For simple modules indexed by earlier orbits use the stable equivalence $F$, and for
the others use $E$ and the head and socle of $M_a$.
The module $Y_a$ is nonsimple even for $a=\bar a$, since
$M_a$ is indecomposable of dimension $q+1$,
larger than the dimension of any simple, and hence cannot be
stably isomorphic to $L_a$.

For every $i\in I$ and every $a$,
\begin{equation}\label{ta:rankonedigit}
              [Y_a:U_i]=\delta_{a,i}+\delta_{a,\bar i}.
\end{equation}
It suffices to prove the upper bound for $a$ in $K$ or a later orbit.
Use the summand $Y_a$ of $P\otimes_R M_a$. By (b) the heart
of $M_a$ has no composition factor indexed by an element of $I$ at the
current step or any earlier step. A factor $L_h$ of this heart with
$h$ in $K$ or a later orbit gives just $U_h$ under $P$. If $h$ belongs to an earlier orbit
and occurs here, then $h$ is $0$ or belongs to an earlier set $J$.
Then $P\otimes_R L_h$ is a summand of $F(V_h)$, which has
only composition factors indexed by earlier orbits by (a) for $h\ne0$, and by $V_0=T_0$ for $h=0$. Thus only the head and socle can contribute,
as claimed.

For $i\in I$ let $j=\bar i$ and $Z_i=\Omega Y_i$, using a
projective cover. The socle of $Z_i$ is $U_i$ by symmetry.
There is an exact sequence for some projective $Q$,
\begin{equation}\label{ta:rankonekernel}
         0\longrightarrow Z_i\longrightarrow F(\operatorname{rad}V_j)
            \longrightarrow U_j\oplus Q\longrightarrow0 .
\end{equation}
Indeed $F(V_j)$ is stably $U_j$, so is $U_j$ plus a projective.
In the epimorphism to $Y_i$ the projective part alone maps
onto $Y_i$, since a simple submodule lies in its radical.
Split off a projective cover there and project the kernel
onto the remaining summands. This gives the sequence without
assuming it splits. On the other hand $F(\operatorname{rad}V_j)$
has a submodule $Y_j$ whose quotient has composition factors indexed only by earlier orbits,
by (a). Hence for $l\in I$,
\[
           [Z_i:U_l]=\delta_{il},\qquad
           [Z_i:U_j]<[Y_j:U_j].
\]
Indeed for each $l\in I$, $[Z_i:U_l]=[Y_j:U_l]-\delta_{jl}-[Q:U_l]\leq\delta_{il}$ by~\eqref{ta:rankonedigit}, and the socle gives equality for $l=i$. The quotient in~\eqref{ta:rankonekernel} contains $U_j$. Hence the strict inequality holds.

Consider in $\Db(C)$ the collection
\[
 \{U_a:a\notin K\}\ \cup\
 \{Y_j:j\in J\setminus I\}\ \cup\
 \{Z_i[1]:i\in I\}.
\]
This collection is simple-minded. The objects in
degree $0$ are pairwise orthogonal bricks by their heads and socles
and \eqref{ta:rankonedigit}. In fact the dimension of the space
of maps from a module $W$ to $Y_j$ is at most $[W:U_{\bar j}]$,
by embedding $Y_j$ in the injective hull of its socle.
Embedding each $Z_i$ in its injective hull gives the analogous
bound with $U_i$ in place of $U_{\bar j}$.
For an object $W$ of the collection in degree $0$, $\Hom_C(W,Z_i)=0$.
Only $W=Y_{\bar i}$ with $\bar i\notin I$ could contribute,
and a nonzero map would be injective since its image must
contain $U_i$, which occurs only in the socle of $Y_{\bar i}$.
This contradicts the strict inequality above. Moreover
$\operatorname{Ext}^1_C(W,Z_i)$ is isomorphic to
$\underline{\Hom}_C(W,Y_i)$, which vanishes by the socle of $Y_i$ or by the stable
equivalence $F$. This proves all the Hom conditions.

For generation take the thick subcategory generated by the
collection. If $I=J$, each $Z_i$ has just one factor $U_i$
and no further factor indexed by $K$, by the multiplicity formula
for $Z_i$. All its other factors already belong to the collection,
so the composition series recovers $U_i$ by successive triangles.
If $I\cap J=\varnothing$, each $F(\operatorname{rad}V_j)$
belongs to the subcategory by its filtration. Thus
\eqref{ta:rankonekernel} gives $U_j$ by taking a direct
summand. Now each $Y_j$ has just one factor from $I$, namely
$U_{\bar j}$, so again all simples are recovered.

By Koenig and Yang~\cite[Theorem~6.1]{KY14} applied to $C^{\mathrm{op}}$ the collection corresponds to a silting object, which is tilting by symmetry. The Hom spaces from its indecomposable summands to shifts of the objects in the collection determine the simples under the standard equivalence, as in the proof of Lemma~\ref{lem:recognition}. Compose $E$ with this equivalence to obtain the next symmetric algebra.
Since $Z_i[1]$ is stably isomorphic to $Y_i$, the induction
hypotheses now hold for all indices up to and including $K$.

Finally the images of these collections under $E^{-1}$ in $\Db(R)$
are invariant under the simultaneous action on the two algebras. Indeed representatives
normalising $D$ act on both sets of initial indices by the
same power of $p$. To see this directly, act on the projective
line of Sylow subgroups. After a translation a representative
fixes $0$ and $\infty$. It acts additively on the affine line since it normalises the translation group. It also normalises multiplication by the nonzero squares.
These generate the field, since their number exceeds the
order of the multiplicative group of any proper subfield.
Thus the permutation is a scalar times a field automorphism.
The projective group acts faithfully, and the lift to the
special linear group is unique by perfectness. The claim
on indices follows. At any step the action obtained by conjugating by
$E$ permutes the current simple modules by induction, so is
exact on modules. It permutes the $Y_a$ by the same rule,
since this holds stably by invariance of $M$ under the simultaneous action,
and they have no projective summands. It also preserves
projective covers and hence commutes with $\Omega$ up to
isomorphism. Both $I$ and $J$ are invariant. This proves the induction step.

After the last step the collection in $\Db(R)$ represents
precisely the images of the $T_a$ under $M$ in the singularity
category. Apply Lemma~\ref{spthree:kernel} with opposite
algebras for left modules. This gives an invariant two-sided
tilting complex with stable bimodule $M$ itself. For the
projective quotient, projection to the trivial central character
gives isomorphisms of the block algebras with those in the quotient
and preserves the map for the Borel subgroup. The calculation of
the actions on the indices therefore still applies. The assertion
follows from Lemma~\ref{ta:stable}.

\end{proof}

\subsection{Unipotent blocks at linear primes}\label{gr:10.5}

\begin{proposition}\label{ta:factors}
Let $p\ne r$ be an odd prime and let $b$ be a unipotent block of $G$ with abelian defect group. Suppose that either $G=\mathrm{GL}_n(q)$ and $p\nmid q-1$, or $G=\mathrm{GU}_n(q)$ and $e=\operatorname{ord}_p(-q)$ is even. Then $b$ admits a graded derived equivalence compatible with the Brauer map for every extension $G\lhd A$ of index prime to $p$ stabilising $b$ and acting by standard automorphisms.
\end{proposition}
\begin{proof}
In the linear case let $e=\operatorname{ord}_p(q)$. The centre has order prime to $p$ in both cases. By Lemma~\ref{lem:change} it suffices to take the semidirect product with the $p'$-part $\Sigma$ of the group of field and graph automorphisms. In the linear case use the direct product of the cyclic group of field automorphisms and the group generated by inverse transpose. In the unitary case use the automorphism group of $\mathbb{F}_{q^2}$ and take the Hermitian form with antidiagonal matrix having all its nonzero entries equal to $1$. Inverse transpose then differs from the $q$-power automorphism by conjugation by this matrix. The actions need not be faithful. Since these groups are abelian, the image of $\Sigma$ in $\Out(G)$ contains every $p'$-subgroup of the image of the standard automorphisms. All these automorphisms fix the unipotent blocks. In the linear case each field automorphism fixes the Hecke operators and the graph automorphism, followed by conjugation by the permutation matrix reversing the basis, induces the diagram involution, which is inner on the Hecke algebra by conjugation with the basis element corresponding to the longest element of the Weyl group. In the unitary case each field automorphism fixes each ordinary unipotent character by the formula in type $\mathsf{A}$ in terms of the characters $R_T(1)$, since it fixes the Weyl group. See Dudas, Varagnolo and Vasserot~\cite[(4.2) in the journal version]{DVV} in characteristic $0$. Here one may choose any prime not dividing $q(q^2-1)$. Each block under consideration contains such a character.

Write $w$ for the weight. For $w=0$ take the identity equivalence. It suffices to assume $0<w<p$ by the proof of Fong--Srinivasan's theorem~\cite[(5D)]{FS82}, using their corollary~\cite[(5E)]{FS82} for the block with empty core on the sum of the $w$ spaces of dimension $e$. Indeed, at $w\ge p$ a $p$-cycle permutes $p$ of the tori cyclically. Choose $D$ to be the direct product of the Sylow $p$-subgroups of these $w$ tori. Each factor acts on a separate summand of dimension $e$ and fixes all the other summands. The dimension of the fixed space of $D$ is the size of the core. Keep the $w$ summands of dimension $e$ when changing the rank.

First use reflections to reach a block of the same weight in a rank where the Green correspondence gives a Morita equivalence. In the linear case choose a Rouquier core as in Hida and Miyachi~\cite[Section~A, p.~82]{HM10}. Thus each runner after the first has at least $w-1$ more beads than its predecessor on the $e$-abacus. Use the reflections in Chuang--Rouquier~\cite[Section~7.3.1 and proof of Theorem~7.18]{ar0407205}. In the unitary case write $e=2d$. Choose an $e$-core with the same $2$-core such that runner $i+2$ has at least $w-1$ more beads than runner $i$ for $0\le i\le 2d-3$. To do this, change the numbers of beads on the even and odd runners separately, keeping the sum on each set fixed. Choose a sufficiently large positive integer $a$. For $0\le j<d$ change the number of beads on each of runners $2j$ and $2j+1$ by $a(2j-d+1)$. The changes sum to zero on each set, preserving the $2$-core. Shifting the abacus by sufficiently many full rows before these changes ensures that the first $w$ rows remain full. This is the condition of Livesey~\cite[Section~9, case~1]{ar12102225}. For $d=1$ use the original core, with no reflections.

In the unitary case with $d>1$, $p\nmid q^2-1$. By Dudas, Varagnolo and Vasserot~\cite[Theorem~4.21, Proposition~4.24(b) and Corollary~4.26 in the journal version]{DVV} the two unipotent blocks are weight spaces in the summand for the fixed $2$-core. Their weights are conjugate under the Weyl group by~\cite[Proposition~4.29 in the journal version]{DVV}, since the two blocks have the same $2$-core and weight $w$.
For a simple reflection take the generalised eigenspace of the endomorphism $X$ of induction in~\cite[Section~4.2 in the journal version]{DVV} for the corresponding eigenvalue. Use this functor as $E$ in~\cite[Section~5.2]{ar0407205} and the corresponding summand of restriction as its adjoint. This exchanges the roles of induction and restriction in the $\mathfrak{sl}_2$-action and reverses the sign of the weight. The parameter of the Hecke algebra is $q^2$. Write $F$ for induction in the notation of Dudas, Varagnolo and Vasserot. On $F^2$ the endomorphism $T$ commutes with symmetric polynomials in $X1_F$ and $1_F X$ by the relations in~\cite[Proposition~4.1 in the journal version]{DVV}. Hence it preserves the intersection of their generalised eigenspaces for the same eigenvalue. Thus in both cases the complex of Chuang--Rouquier~\cite[Section~6.1 and Theorem~6.4]{ar0407205} can be applied successively. It remains to determine the action of field and graph automorphisms on these complexes.

Field automorphisms preserve the idempotents obtained by averaging over the subgroups used in induction and restriction. They fix the chosen permutation matrices and commute with the adjunction maps given by multiplication and summation over cosets. For the unitary groups with $d>1$, induction from dimension $i$ to dimension $i+2$ includes averaging over $\mathbb{F}_{q^2}^\times$. The operators on this induction and on two successive inductions are obtained from the permutation matrices $(1,i+2)$ and $(1,2)(i+3,i+4)$ respectively. In each case multiply on both sides by the idempotent for the corresponding induction and then by the scalar $(-q)^i$ or $q^2$, respectively, as in~\cite[Section~4.2, before Proposition~4.1 in the journal version]{DVV}. Thus the field automorphisms preserve the generalised eigenspaces, the divided powers and the counits defining the differentials.

For the graph involution in the linear case embed each group in the next by letting it act on the initial coordinates, as in Chuang--Rouquier~\cite[Section~7.3.1]{ar0407205}. Let $e_i^+$ be the average for induction from $i-1$ to $i$, over the unipotent radical supported in the last column and the scalars of the last coordinate. Let $e_i^-$ be the average over the transposed subgroup. On the bimodules $k\mathrm{GL}_i(q)e_i^\pm$ for induction, the generator $X$ in the affine Hecke algebra acts by
\[
                  q^{i-1}e_i^\pm e_i^\mp e_i^\pm .
\]
The middle average over scalars may be inserted since the scalars normalise the radical. Right multiplication by $e_i^-$ intertwines these two operators. It is invertible on the generalised eigenspaces for nonzero eigenvalues, by composing with right multiplication by $e_i^+$. These are the eigenspaces used in the reflections. For two consecutive steps let $a_\pm=e_i^\pm e_{i-1}^\pm$ and $s=(i-1,i)$. The map is right multiplication by $a_-$ on the bimodule defined by $a_+$, since $e_i^\pm$ centralises the smaller group. It is also possible to average over the scalars on each of the last two coordinates in the generator of the finite Hecke algebra, since $s$ interchanges these two groups and both normalise the radicals. The map intertwines the generators $qa_\pm s a_\pm$, for
\[
                 a_+s a_+a_- = a_+a_-s a_- .
\]
Indeed separate the two averages over the unipotent radicals of the opposite parabolic subgroups for block sizes $(i-2,2)$. They commute with the group on the last two coordinates and occur in the same order on the two sides. For the remaining averages over the two Borel subgroups the identity follows from $e_{B^-}=s e_{B^+}s$. This proves compatibility with the divided powers. On the restriction functors take the inverse of the adjoint map. This choice preserves the counit defining the differential, hence gives the isomorphism of bimodule complexes for the graph automorphism.

For use with Lemma~\ref{bcnew:leviinput}, the following argument shows that this gives a splendid Rickard complex in the homotopy category of bimodules. The reflection and its adjoint are inverse on bounded homotopy categories by Chuang--Rouquier~\cite[Theorem~6.4]{ar0407205}. Apply the same result to modules with a commuting right action of either of the two block algebras. The operators and adjunctions are bimodule maps. The simple objects are the external tensor products of simples, so the Grothendieck group is a sum of copies of the given integrable representation, with the same weight condition. Evaluating the adjunction maps on the regular bimodules of these blocks gives the required homotopy equivalences of bimodule complexes.

The permutation bimodules for parabolic induction and restriction are obtained by averaging over a $p'$-group. The $p$-subgroups of their point stabilisers are graphs of isomorphisms, and the two natural representations on any such graph agree up to trivial summands. Indeed the extra scalar factor has $p'$-order and a $p$-subgroup in a parabolic can be conjugated into the chosen Levi subgroup by an element of the unipotent radical. The same assertion holds for stabilisers in a tensor product of these bisets, by lifting to the successive stabilisers at the intermediate coordinates. The kernels there have $p'$-order, so one can take $p$-subgroups throughout. After projection to the blocks each projection of a vertex can be conjugated into its defect group, by relative projectivity of the block bimodule. On the two copies of the sum of the $w$ summands of dimension $e$ the resulting representations agree by cancellation of the fixed spaces. In the unitary case the fixed spaces can be cancelled as Hermitian spaces. The fixed space is nondegenerate by self-adjointness of the projection given by averaging, its orthogonal complement is unchanged by adjoining fixed summands and the fixed spaces of equal dimension are isometric. Thus the graph is conjugate into the diagonal of $D$. This applies to all summands of the terms of the composite complex.

Lemma~\ref{bcnew:leviinput} now reduces the assertion to the chosen block, using the semidirect products with the same $\Sigma$ in both ranks. Indeed two elements in the respective normalisers with the same image in $\Sigma$ act by this element of $\Sigma$ on both sides followed by inner automorphisms. The inner automorphisms give isomorphisms by multiplication. The proofs of Lemmas~\ref{bcnew:leviinput} and~\ref{dnew:square} below use Lemma~\ref{ra:local} and the argument of Section~\ref{sec:extensions}.

At the chosen block write $G_0$ for the group on the fixed space and let
\[
 H=\mathrm{GL}_e(q)\quad\text{or}\quad
 H=\mathrm{GL}_d(q^2)\rtimes C_2,\qquad
 J=(H\wr\mathfrak{S}_w)\times G_0 ,
\]
respectively. In the unitary case the involution exchanges the two totally isotropic spaces and acts on the first factor by the $q$-power followed by inverse transpose, up to reversal of the basis. With the indicated coordinate subspaces, $J$ and the individual factors $H$ are stable under $\Sigma$. In the linear case apply Turner's theorem~\cite[Theorem~1]{Turner02}. Hida and Miyachi~\cite[Theorem~A.1]{HM10} give the form used here and mention Miyachi's independent proof. In the unitary case use the argument of Livesey~\cite[Theorem~9.1.1 and its proof, pp.~28 and~34]{ar12102225}. Restrict the right action on the regular bimodule of the chosen block to $J$. Its Green correspondent induces a splendid Morita equivalence with the tensor product of the principal block of $H\wr\mathfrak{S}_w$ and the block of $G_0$ of defect $0$ corresponding to the core. Indeed, let $L$ be the direct product of the $w$ general linear factors with $G_0$, so $L\lhd J$. The product of the principal block idempotents of these factors with the idempotent of the indicated block of $G_0$ remains a block idempotent of $J$, even when the $w$ involutions are adjoined in the unitary case, by~\cite[Section~2, Lemma~1(3)]{Turner02} and~\cite[Lemma~9.1.2(3)]{ar12102225}, respectively. It acts as the identity on the tensor product of the trivial module for the wreath product with any simple module in that block of $G_0$. The bimodules are summands of permutation lattices, and the Morita equivalences pass to the residue field by reduction. The product of the $w$ copies of $H$ conjugates each image of $D$ under an element of $\Sigma$ to $D$. Hence the unique summand with vertex $\Delta D$ is invariant under the simultaneous action of $\Sigma$.

A Sylow $p$-subgroup $P$ of $H$ is cyclic and $D=P^w$. Then
\[
 \Norm_H(\Omega_1(P))=\Norm_H(P),\qquad
 \Norm(D)=(\Norm_H(P)\wr\mathfrak{S}_w)\times G_0 ,
\]
the second normaliser being in the full group of the chosen rank. For the first equality, an element of order $p$ in $P$ generates a field of degree $e$ over $\mathbb{F}_q$ in the linear case and of degree $d$ over $\mathbb{F}_{q^2}$ in the unitary case. Its centraliser in the general linear group is the multiplicative group of this field, with characteristic subgroup $P$.
For the second equality the kernels distinguish the $w$ summands. In the unitary case the two totally isotropic spaces in one summand are nonisomorphic irreducible modules, since $-q\notin\langle q^2\rangle$ modulo $p$. They are paired under the Hermitian form. Hence only the interchange of the two paired spaces is possible. Consequently the normaliser is already in $J$. For $d=1$ in the unitary case it equals $J$ and the assertion follows from Lemma~\ref{dnew:square}.

For $H$ use the complex with two terms for cyclic defect groups in the proof of Proposition~\ref{prop:cyclicdef}, or the identity for normal $P$. When $P$ is not normal that proof gives chain isomorphisms for the simultaneous action of the normaliser of $P$ in $H\rtimes\Sigma$. The nonprojective term is a summand of restriction and the other term is projective. Take the $w$th tensor power with signed permutations of complexes and induce from the subgroup with equal permutations on both sides to the product of the two wreath products. Tensor with the regular bimodule of the block of $G_0$ corresponding to the core. This gives a splendid Rickard complex. Indeed on restriction to the base groups the terms are sums of translates of external tensor products, and the order of the permutation group is prime to $p$.
For the tensor products with the dual complex take the tensor products of the adjunction maps on the base groups. These maps commute with the action of $\mathfrak{S}_w$, and averaging the contracting homotopies of the cones makes them equivariant. In each product over the intervening wreath product one can move the permutation in the first factor to the second. Thus the maps and homotopies extend by induction to the wreath products. The block above the product of the principal blocks of the $w$ factors is unique on either side. Each covering block has defect $P^w$ by~\cite[Theorem~6.8.9(i)]{Linck}. By~\cite[Theorem~6.3.14]{Linck} the Brauer image of the product is the principal idempotent of the centraliser, which is unchanged on adjoining the permutations. Two nonzero orthogonal images there are impossible.

In each factor $H$ choose the same element conjugating the image of $P$ to $P$. The tensor power of a single chain isomorphism commutes with all signed permutations. Any other choice differs by an element of the normaliser in the group itself. Thus the composite with the Morita equivalence given by the Green correspondence is invariant in the homotopy category of bimodules under the full normaliser and induces an equivalence with the Brauer correspondent by transitivity. Applying Lemma~\ref{dnew:square} with the normaliser as intermediate group and its identity equivalence proves compatibility with the Brauer map, including for the simultaneous field and graph actions.
\end{proof}

\subsection{Principal $3$-blocks of projective special linear and unitary groups in dimension $3$}\label{dt:sec}\label{gr:10.6}

In dimension $3$ the field size can be changed without
choosing actions on the bimodules inducing the Morita equivalences.

\begin{proposition}\label{dt:principal}
Let $p=3$, let $\eta\in\{1,-1\}$ and let $t$ be a prime power with
$v_3(t-\eta)=1$. Then the principal block $b$ of
$J=\mathrm{PSL}_3^\eta(t)$ satisfies \eqref{eq:brauercompat}.
\end{proposition}

\begin{proof}
Let $D$ be generated by the images of
$x=\operatorname{diag}(1,\zeta,\zeta^2)$ and a permutation matrix $y$
for a $3$-cycle, with $\zeta$ a primitive cube root of unity. Use an
orthonormal basis in the unitary case. Their commutator generates the
scalar group of order $3$. Thus $D$ is elementary abelian of order
$9$ and is Sylow by the order formula. The lifts of the nonidentity
elements have the same three distinct eigenvalues as $x$ and are
conjugate to it in the special group. Indeed the eigenlines are
orthogonal and nondegenerate in the unitary case, and a conjugating
isometry or linear map can have its determinant corrected on one
eigenline.

The centraliser of the image of $x$ is the image of the diagonal
group of determinant $1$ extended by $\langle y\rangle$, since
a conjugate of $x$ may differ from $x$ by a scalar. The image of the diagonal group
has $3$-part of order $3$. Its $3'$-part has no nonidentity fixed
point under $y$, as a $y$-fixed projective diagonal element has cube
scalar. Consequently
\[
 \Cent_J(D)=D,\qquad
 \Cent_J(Q)=K_Q\rtimes D\quad (1\ne Q\le D)
\]
with $K_Q$ a normal $3'$-group. Indeed $N=\Norm_J(D)$ is transitive on the nonidentity elements of $D$. If $ugu^{-1}=h$ with $u\in J$ and $g,h\in D$, then $uDu^{-1}$ and $D$ are Sylow subgroups of $\Cent_J(h)$. Multiplying $u$ on the left by a suitable element of this centraliser gives an element of $N$.
The action of $N/D$ preserves the nondegenerate commutator pairing
on $D$ and is transitive on its eight nonidentity elements. Thus
$N/D$ is the quaternion Sylow $2$-subgroup of $\mathrm{SL}_2(3)$.
This subgroup is normal in $\mathrm{GL}_2(3)$. By Schur--Zassenhaus
any isomorphism between two such Sylow groups $D$ therefore extends
to an isomorphism of their normalisers $D\rtimes Q_8$. Thus $S=kN=kNb'$.
Indeed a normal Sylow subgroup belongs to every defect group, and
$k\Cent_N(D)=kD$ is local. For $\mathrm{PSU}_3(2)$ the group is $N$
itself.

Let $R=kJb$ and $M=bkJb'$, so $M\otimes_S-$ is induction followed by block projection. For $1\ne Q\le D$,
\[
 M(\Delta Q)=\Br_Q(b)\,k\Cent_J(Q)\simeq kD
\]
as $(D,D)$-bimodules, where the last isomorphism sends the average of $K_Q$ to $1$.
Indeed this average is the principal block of the centraliser since
the quotient is $D$. By Brauer's third main theorem~\cite[Theorem~6.3.14]{Linck},
$\Br_Q(b)$ is precisely this principal idempotent.
In particular these quotients are indecomposable. The bimodule $M$
is a $3$-permutation module relatively $\Delta D$-projective, being
a summand of the permutation module on $(J\times N)/\Delta N$.
Its unique summand with vertex $\Delta D$ up to conjugacy has nonzero
Brauer quotient at every $\Delta Q$ as above, by transitivity inside
$\Delta D$. All other summands are therefore projective. The
augmentation is nonzero on this summand, since on the Brauer
quotient at $\Delta D$ it induces the augmentation of $kD$.
It follows that the summand
with vertex $\Delta D$ is the Scott module for $\Delta D$. This uses the fact
that any indecomposable trivial source module of this vertex with a
trivial quotient is a summand of $k[(J\times N)/\Delta D]$, and
Frobenius reciprocity gives just one such summand.

Let $J_0$ be $\mathrm{PSL}_3(4)$ in the linear case and
$\mathrm{PSU}_3(2)$ in the unitary case. Use the splendid Morita
equivalence with the principal block $R_0$ of $J_0$ given by
Kunugi~\cite[Theorem~1.2]{Ku00} and Koshitani and
Kunugi~\cite[Theorem~0.2 and Proposition~8.1(iii)]{KK01}, respectively. In the second
case the Morita bimodule over $k$ is a summand of the restriction
of the regular block bimodule to the normaliser on one side,
hence a summand of a permutation module relatively projective
for $\Delta D$. See also Craven and Rouquier~\cite[Section~5.1.4]{ar10101378}.
In the unitary case this Morita bimodule is the unique nonprojective summand of $M$. For $J\lhd A$ as in~\eqref{eq:brauercompat} its isomorphism class is invariant under simultaneous conjugation by $\Norm_A(D)$, since this holds for $M$. Thus Lemma~\ref{ta:stable} applies.

In the linear case choose the $(R,R_0)$-bimodule $H$ inducing this
equivalence. Use its diagonal vertex to choose an isomorphism of the
Sylow groups and extend it to the normalisers by Schur--Zassenhaus.
Write $M_0$ for the $(R_0,S)$-bimodule $R_0$ with right action restricted to the normaliser,
and $X_0$ for the Scott module occurring as a summand of $M_0$. The claim is that
\begin{equation}\label{dt:scott}
              H\otimes_{R_0}X_0\simeq M
              \quad\text{modulo projective bimodules}.
\end{equation}
First $H^\vee\otimes_R k$ is a simple trivial source module with
vertex $D$. Indeed tensoring with a permutation bimodule with
diagonal stabiliser, or with one of its summands, takes $3$-permutation
modules to $3$-permutation modules and cannot increase the order of
a vertex, by Mackey's formula. Apply this in both directions. The Green
correspondent is simple since a trivial source module of vertex $D$
in $N$ is a summand of $k[N/D]$. In the list of the five Green
correspondents for $J_0$ in Craven--Rouquier~\cite[Section~5.4.1.1]{ar10101378}, only that
of the trivial module is simple. Hence $H^\vee\otimes_R k\simeq k$.

Since the Morita equivalence extends to bimodules with a commuting
right $S$-action, $H\otimes_{R_0}X_0$ is indecomposable. It is a summand
of $H$ restricted to $J\times N$ and is relatively
$\Delta D$-projective. To see this, apply Mackey's formula. Distinct Sylow $3$-subgroups of
$J_0$ meet trivially since $\Cent_{J_0}(Q)=D$ for every $1\ne Q\le D$.
Thus a nontrivial intersection in the second coordinate requires the
element acting by conjugation there to normalise $D$. Moreover,
$X_0\otimes_S k$ is stably $k$ since the action of $D$ on $J_0/N$
has one fixed point and all other points have trivial stabiliser. Thus
$(H\otimes_{R_0}X_0)\otimes_S k$ has $k$ as a direct summand.
This forces a trivial quotient and full vertex, since a vertex conjugate to a
proper subgroup of $\Delta D$ would give a module relatively projective for a
proper subgroup of $D$ after tensoring. Uniqueness of the Scott module proves
\eqref{dt:scott}.

To find a tilting complex stably isomorphic to $M$ first observe that restriction followed by block projection
for $J_0$ induces a stable equivalence of Morita type.
Indeed Mackey's formula has only projective summands from the
double cosets other than that of the identity, since the intersections have order prime
to $3$. In the other direction use the decomposition of
$k[J_0/N]$ just given, tensoring with the regular bimodule with
diagonal action on the left. Any other block of $J_0$ has defect
$0$, since $k\Cent_{J_0}(Q)=kD$ is local and $\Br_Q$ sends the principal block idempotent to $1$ for every $Q\le D$ of order
$3$. These blocks only contribute projective bimodules.

Let $T_1$ be the trivial $S$-module, $T_2,T_3,T_4$ the other linear $S$-modules and $T_5$ the simple $S$-module of dimension $2$. The proof follows Craven and Rouquier~\cite[Sections~3.1.2, 3.2.1, 5.2 and 5.4.1.2]{ar10101378}. Their construction gives a symmetric
algebra $C$ and a standard perverse equivalence from $\Db(C\text{-mod})$
to $\Db(S\text{-mod})$ for the function
\[
        \pi(T_1)=0,\quad \pi(T_5)=2,\quad
        \pi(T_2)=\pi(T_3)=\pi(T_4)=3
\]
on the simple $S$-modules. The equivalence sends the simple $C$-modules to complexes whose only nonprojective
terms are the five Green correspondents in degree $0$, as in~\cite[Section~5.4.1.2]{ar10101378}. In the stable category they are the restrictions of the simple $R_0$-modules, since distinct
Sylow $3$-subgroups intersect trivially.

The images of the simple $C$-modules form a simple-minded collection in $\Db(S\text{-mod})$. By~\eqref{dt:scott} the bimodule $M^\vee$ induces a stable equivalence of Morita type from $R$ to $S$, since it is stably isomorphic to $M_0^\vee\otimes_{R_0}H^\vee$. Thus the collection represents precisely the stable images of the simple $R$-modules under $M^\vee\otimes_R-$.

Every automorphism of $N$ preserves $\pi$, since it fixes the trivial module and the unique simple module of dimension $2$ up to isomorphism. Hence it permutes the collection. Indeed the construction in~\cite[Section~3.1.2]{ar10101378} uses injective hulls, largest submodules of successive quotients with composition factors in the given sets, and cokernels. Each of these operations commutes with twisting up to isomorphism.

For $J\lhd A$ as in~\eqref{eq:brauercompat}, simultaneous conjugation by any element of $\Norm_A(D)$ preserves $M^\vee$. Apply Lemma~\ref{spthree:kernel} with $B=R^{\mathrm{op}}$ and $L=S^{\mathrm{op}}$, since the modules here are left modules. Both block algebras are indecomposable, symmetric and nonsemisimple. This gives an invariant two-sided tilting complex stably isomorphic to $M^\vee$. Its inverse is invariant and stably isomorphic to $M$, so Lemma~\ref{ta:stable} proves the assertion.
\end{proof}

\begin{corollary}\label{dt:coefficient}
Let $J$ and $b$ be as in Proposition~\ref{dt:principal}, let $T'$
be an abelian $3'$-group and let $\chi$ be a linear character of $T'$.
Suppose that $H=J\times T'$ and $P$ are normal subgroups of a finite
group $\mathcal{A}$, that $H\le P$ and that $|\mathcal{A}:H|$ is prime
to $3$. Let $c$ be an $\mathcal{A}$-invariant block of $kP$ covering
$b\otimes e_\chi$. Then there is an $\mathcal{A}/P$-graded derived
equivalence for $c$ compatible with the Brauer map.
\end{corollary}
\begin{proof}
Except for $\mathrm{PSU}_3(2)$, $J=[H,H]$ is normal in $\mathcal{A}$.
Use Proposition~\ref{dt:principal} for the extension $\mathcal{A}/J$
and apply \cite[Lemma~2.9]{GradedReduction} directly with $J\le P$. Indeed
$c$ covers $b$, and $b$ is invariant. This does not require an
extension of $\chi$. For $\mathrm{PSU}_3(2)$ the unique Sylow
$3$-subgroup $D$ of $H$ is normal in $\mathcal{A}$. It then suffices to
use the identity equivalence. On $D$-fixed elements the
difference from the Brauer projection is in the nilpotent ideal
$(\operatorname{rad} kD) k\mathcal{A}$, as is seen by mapping the sums over
the orbits of $D$ under conjugation to $\mathcal{A}/D$. Thus the central idempotent
$c$ equals its Brauer image, since both are central idempotents congruent modulo this ideal. The intersection of the ideal with the graded centraliser is a nilpotent graded ideal, hence lies in its graded radical. Thus the identity equivalence induces the same map as the Brauer projection on the quotients by the graded radicals.
\end{proof}

Apply this corollary to the groups needed for Jordan decomposition.
Let $n=3d$ with $3\nmid d$, suppose that $v_3(q-\epsilon)=1$
and write $t=q^d$ and $\eta=\epsilon^d$. Then $v_3(t-\eta)=1$.
For the single factor $\mathrm{GL}_3^\eta(t)$, the determinant in $\widehat G$ is obtained by raising the determinant in the factor to the power $\sum_{i=0}^{d-1}(\epsilon q)^i$, as in Section~\ref{ja:sec}. Its kernel is
\[
 L=\mathrm{SL}_3^\eta(t)\times T_0,\qquad
 |T_0|=(t-\eta)/(q-\epsilon).
\]
Indeed $T_0$ consists of scalars from the kernel of this power map in the cyclic
group of order $t-\eta$, and cubing is an automorphism on that
kernel. If $Z\le\Zent(S_0)$ contains the Sylow $3$-subgroup of $\Zent(S_0)$,
then $Z_3=\Zent(\mathrm{SL}_3^\eta(t))$ and $Z_{3'}$ lies in $T_0$.
Indeed each element of $Z_{3'}$ has order dividing $d$ and $q-\epsilon$, and the exponent above is congruent to $d$ modulo $q-\epsilon$. Hence $\bar L=J\times(T_0/Z_{3'})$.

Let $\bar L\lhd\bar N\lhd\bar T$ be groups, with
$\bar L$ normal in $\bar T$, $C=\bar N/\bar L$ cyclic of order
prime to $3$ and $|\bar T:\bar N|$ prime to $3$. Let
$A_c=\mu_{|C|}(k)$. For each $u\in\bar T$ let $\lambda_u$
be a character of $C$. Suppose that $\lambda_u=1$ for $u\in\bar N$
and that $\lambda_{uv}(x)=\lambda_u({}^v x)\lambda_v(x)$.
Define an action of $\bar T$ by
\[
 u(n,z)=({}^u n,z\lambda_u(n\bar L))
       \quad\text{on }P=\bar N\times A_c.
\]
Take
\[
 \mathcal{A}=(P\rtimes\bar T)/
      \{((l^{-1},1),l):l\in\bar L\},\qquad H=\bar L\times A_c.
\]
The graph subgroup is normal since $\bar L$ acts by inner
automorphisms and its embedding in $P$ is $\bar T$-equivariant.
It meets $P$ trivially. Here $\mathcal{A}/P=\bar T/\bar L$
and $|\mathcal{A}:H|$ is prime to $3$. Thus Corollary~\ref{dt:coefficient}
applies to any invariant block of $P$ covering the product of the principal block of $J$, a block of $T_0/Z_{3'}$ and the block of the natural character of $A_c$.
The resulting equivalence is graded by the full group $\bar T/\bar L$,
including the degrees in $C$, and applies to products of field,
graph and diagonal automorphisms. This grading enters the construction
of an equivalence graded by $A/G$ after Jordan decomposition.

\begin{proposition}\label{dt:transfer}
Let $p=3$, $n=3d$, $3\nmid d$, $v_3(q-\epsilon)=1$ and
$G=S_0/Z$ with $Z$ scalar containing the Sylow $3$-subgroup of $\Zent(S_0)$. The case $G=\mathrm{PSU}_3(2)$ is also allowed here. Suppose that the block $\hat b$ of $S_0$
with image $b$ belongs to the series of a semisimple $3'$-element $s$
such that the eigenvalues of a rational $3'$-lift of $s$ form one orbit of length $d$
under $x\mapsto x^{\epsilon q}$, each of multiplicity $3$.
Then $b$ admits a graded derived equivalence compatible with the Brauer map for every extension $G\lhd A$
of index prime to $3$ stabilising $b$ and acting by standard automorphisms.
\end{proposition}
\begin{proof}
For $\mathrm{PSU}_3(2)$ the Sylow $3$-subgroup is characteristic
and the only block is principal, so take the identity equivalence.
In the remaining cases choose a block of $\widehat G$ covering
$\hat b$. By Bonnaf\'e, Dat and Rouquier~\cite[Lemma~7.4]{ar151104714}
the semisimple $3'$-element of the covering block projects to $s$ up to rational
conjugacy. Lift a rational conjugating element to the full dual
group by the Lang--Steinberg theorem~\cite[Theorem~4.2.9]{DM20} for the scalar torus. The two lifts of the
same element then differ by a scalar fixed by $x\mapsto x^{\epsilon q}$,
so the orbit length and multiplicity are unchanged. Since $3\mid q-\epsilon$,
Fong and Srinivasan~\cite[(5D), (5E) and (6A)]{FS82} give a defect group
which is Sylow in the factor $\mathrm{GL}_3^\eta(t)$. By
\cite[Theorem~6.8.9(i)]{Linck} the defect groups can be chosen
so that intersection with $S_0$ gives a defect group of $\hat b$.
This intersection is Sylow in $L$, the kernel of the determinant
on the factor. On passage modulo $Z$ it gives a defect group of
$b$, isomorphic to a Sylow $3$-subgroup of $J$, hence elementary
abelian of order $9$ as in the proof of Proposition~\ref{dt:principal}.

Section~\ref{ja:sec} now applies. For $d=1$ $s$ is the
identity in the dual projective group and the series of $1$ in the
special group consists of its principal block by the regular
embedding argument of Lemma~\ref{ja:blocks}. Thus
Proposition~\ref{dt:principal} applies. For $d>1$, by
Lemma~\ref{ja:blocks}\textup{(ii)--(iii)} the series on $L$ consists
of the principal block twisted by a linear character.
This character on $L$ is trivial on the special factor
by perfectness and on $Z$ by the equal central actions on the
geometric cohomology. Hence the block of $P$ in
Lemma~\ref{ja:transfer} covers precisely a block of the form
in Corollary~\ref{dt:coefficient}. The equivalence obtained there
is the one required in Lemma~\ref{ja:transfer}, whence the assertion.
\end{proof}

\subsection{Equivariance of the complex for Jordan decomposition}\label{ja:sec}\label{gr:10.7}

For the Jordan decomposition use Bonnaf\'e, Dat and Rouquier~\cite{ar151104714}
and Ruhstorfer~\cite{ar201004468}.
To compute the Brauer construction on a tensor product it is necessary to
consider all embeddings of a given $p$-subgroup in the middle group.

\begin{lemma}\label{ja:degrees}
Let $H\le K$ and let $X_1,X_2$ be splendid Rickard complexes
for the same sums of blocks of $kK$ and $kH$ with vertices of their terms
contained up to conjugacy in $\Delta H$. Suppose that for each
$p$-subgroup $Q\le H$ there is an integer $d_Q$ such that
$\mathrm{H}^j(X_i(\Delta Q))=0$ for $j\ne d_Q$ and $i=1,2$.
If $\mathrm{H}^{d_1}(X_1)\simeq \mathrm{H}^{d_1}(X_2)$ as bimodules, then
$X_1\simeq X_2$ in the homotopy category of bimodules.
\end{lemma}
\begin{proof}
The following argument proves Ruhstorfer's lemma~\cite[Lemma~3.3]{ar201004468} for these complexes.
Consider $X_1\otimes_{kH}X_2^\vee$.
Only graph subgroups of $K\times K$ have to be considered,
since the terms are summands of permutation bimodules free on
each side. For a graph given by two embeddings
$\alpha,\beta:Q\to K$ of a $p$-group, the Brauer construction
on the tensor is the direct sum, over $H$-conjugacy classes of embeddings
$\gamma:Q\to H$, of
\[
 X_1(\alpha,\gamma)\otimes_{k\Cent_H(\gamma Q)}
                          X_2(\beta,\gamma)^\vee ,
\]
where $X_i(\alpha,\gamma)$ denotes the Brauer construction at the
graph of $(\alpha,\gamma)$. This follows from~\eqref{eq:fixedtensor},
since duality commutes with the Brauer construction by the dual
bases on the fixed points of permutation bases.

For each nonzero summand the first graph is conjugate into
$\Delta H$ by the vertex assumption. If $(a,h)\in K\times H$
conjugates it into $\Delta H$, then $(h^{-1}a,1)$ conjugates it
to $\Delta(\gamma Q)$. The same holds on the second side. Both
Brauer complexes before duality have
cohomology only in degree $d_{\gamma Q}$. Their terms are
projective over $k\Cent_H(\gamma Q)$ by freeness on that side.
Over this self-injective algebra a bounded complex of projectives
with cohomology in one degree is homotopy equivalent, on that side,
to its cohomology, which is projective. Thus each summand
of the Brauer construction on the tensor product has cohomology only in degree $0$.
By~\cite[Lemma~A.3]{ar151104714}, the composite is homotopy equivalent to its cohomology
in degree $0$. This bimodule is the same as for
$X_1\otimes_{kH}X_1^\vee$ by the hypothesis at $1$, and hence
is the regular bimodule for the given sum of blocks of $kK$. Tensoring on the right by $X_2$ gives the assertion.
\end{proof}

Let $p$ be odd, $p\ne r$, $n\ge3$ and assume that
$S_0/\Zent(S_0)$ is nonabelian simple. Let $Z\le\Zent(S_0)$
contain $Z_p=\Osub_p(\Zent(S_0))$. Write $G=S_0/Z$ and suppose
$G\lhd A$ with $p\nmid|A:G|$. Assume $A$ stabilises a block $b$ of
$G$ of abelian defect and acts by standard automorphisms. Let
$\hat b$ be the block of $S_0$ whose image in $kG$ is $b$. Use a rational semisimple
$p'$-element $s$ in the dual projective group for its modular
series. The connected centraliser of $s$ is the dual Levi subgroup
$\mathbf{L}^*$ of the eigenspace decomposition of a rational
$p'$-lift. Such a lift exists by Lang's theorem for the scalar
torus and passage to the $p'$-part. Write $\mathbf{L}$ for the
corresponding Levi subgroup in the special group and $L=\mathbf{L}^F$,
where $F$ is the defining Frobenius. Thus
\[
 M=\prod_i K_i,\qquad K_i=\mathrm{GL}_{m_i}^{\epsilon^{d_i}}(q^{d_i}),
 \qquad L=\ker(\det:M\to C_{q-\epsilon}).
\]
Here $M$ is the full Levi subgroup of $\widehat G$ and $\det$
is the determinant in $\widehat G$. The integers $d_i$ are the lengths
of the orbits of $x\mapsto x^{\epsilon q}$ on the eigenvalues of the lift,
and $m_i$ are their multiplicities. Write $\nu=\epsilon q$.
Denote the determinant on the $j$th geometric eigenspace by $z_j$. If $f$ is the permutation of these
spaces induced by the Frobenius endomorphism, then $z_{f(j)}=z_j^\nu$.
Consequently the contribution of a cycle of length $d$ starting
at $j$ is
\[
       z_j^{\,1+\nu+\cdots+\nu^{d-1}}.
\]
Here $z_j$ ranges over the cyclic group of order $|\nu^d-1|$,
so this map is onto $C_{q-\epsilon}$. Its sign matters when
comparing characters of different factors.

Each action on $G$ lifts to a standard action on $S_0$ by
hypothesis. The lift is unique by perfectness, since the
difference of two lifts is given by a homomorphism to $Z$.
Use its standard extension to $\widehat G$.
These automorphisms restrict faithfully from $\widehat G$ to $S_0$. In the linear case consider the action
of an automorphism trivial on $S_0$ on the matrices $1+cE_{ij}$.
An inverse transpose would send the common image line of the
differences from the identity, for fixed $i$ and varying $j$,
to distinct lines, since $n\ge3$. Without inverse transpose,
first take $c=1$ to see that the conjugating matrix commutes
with the matrix units, then vary $c$ to eliminate the field map.
In the unitary case use an orthonormal basis. Inverse transpose
is the automorphism raising entries to the $q$th power. Thus the
automorphism can be written as a power of a field automorphism followed by an inner
automorphism. Restrict it to the diagonal subgroup of determinant $1$
with entries of order dividing $q+1$.
The coordinate characters are distinct and no coordinate
character is a power of a different one, since $n\ge3$.
Consequently the conjugating matrix preserves each coordinate
line and the power of the field automorphism is trivial on the $(q+1)$st roots.
For $q=r^a$ the order of $r$ modulo $q+1$ is $2a$, as each
proper divisor of $2a$ is at most $a$. The field automorphism is
therefore trivial. Since the remaining diagonal matrix commutes
with the permutation matrices adjusted to determinant $1$, it is scalar.

Thus extension to $\widehat G$ commutes with composition.
Choose nonnegative exponents for the field maps so that the automorphisms
are induced by bijective morphisms commuting with $F$. In the linear
case the exponent of the $r$th power map is determined modulo $a$
and, after replacing inverse transpose by the $q$th power map,
in the unitary case modulo $2a$, where $q=r^a$. The choice does
not affect the action on $F$-stable Levi subgroups since the $q$th
power map is $F$ in the first case and the map raising entries to $q^2$ is $F^2$
in the second.

Let $N^+$ be the stabiliser of $(\mathbf{L},e_s^L)$ in $S_0$, where
$e_s^L$ denotes the idempotent for the modular series of $s$ in $L$. By~\cite[(7.1)]{ar151104714}, the
quotient $N^+/L$ is the rational component group of the dual
centraliser. The component group embeds into the scalars by the
multipliers preserving the multiset of eigenvalues of the lift. It is cyclic
of order prime to $p$ since the eigenvalues have $p'$-order. Denote
the corresponding stabiliser in $A$ by $T^+$. Then
\[
             A=G T^+,\qquad G\cap T^+=N^+/Z .
\]
In fact, the series of $\hat b$ is fixed since modular series are
disjoint unions of blocks. By the formula following
\cite[Lemma~2.23]{ar201004468}, the semisimple element
changes by the inverse of the dual isogeny. Its connected
centraliser gives the dual of the image of $\mathbf{L}$. The cycle type
is unchanged. Thus, up to rational conjugation,
the automorphism stabilises $\mathbf{L}$. A rational element conjugating
the two semisimple elements then normalises $\mathbf{L}^*$, as one sees by
taking connected centralisers. The corresponding element of the
relative Weyl group on the original side has a rational representative
by Lang's theorem for $\mathbf{L}$. The action of this representative on the image of $e_s^L$
corresponds to conjugating the image of $s$ back to $s$ on the dual side.
On $M$ the resulting maps permute isomorphic factors. They permute
the cycles of eigenspaces by powers of field automorphisms and
possibly by passage to the dual. Any such change of basis
on a fixed factor $K_i$ is inner in $K_i$ by Lang's
theorem for the connected group of scalar matrices.

Compute the character on $L$ in dual coordinates.
Write the roots of unity in additive coordinates using compatible
generators, and use ordinary characters first, reducing values of
order prime to $p$ at the end. On the torus of determinants on the eigenspaces
the map on cocharacters is $F_Y=\nu f$. On its dual torus the
map on cocharacters is $F_X=\nu f^{-1}$, the transpose of $F_Y$.
In particular the orbits of eigenvalues
are still those for raising to $\nu$, but in indexing along $f$
one reads the dual eigenvalues in the opposite order.

If $a$ represents the dual point and $x$ represents
the determinant tuple in rational coordinates modulo the
respective lattices, the character pairing is
\[
      \langle (F_X-1)a,x\rangle\pmod{\mathbb{Z}}
\]
with the lattice pairing. Indeed the character group of the
rational points is the cokernel of $F_X-1$ on the algebraic
character lattice, by the Lang isogeny. The fixed point $a$ maps to
the class of $(F_X-1)a$ in this cokernel. Thus the formula is
independent of the lifts. On a cycle of length $d$ take
$a_j=A/|\nu^d-1|$, $x_j=B/|\nu^d-1|$ and lift
$a_{f^h(j)}=\nu^{d-h}a_j$ for $0<h<d$. Then $(F_X-1)a$
on this cycle has its only possible nonzero coordinate at $j$.
The pairing there is
\[
                         \frac{AB}{\nu^d-1}\pmod{\mathbb{Z}}.
\]
In particular a common scalar of order dividing $q-\epsilon$
defines a character by composition with the determinant. The signs in
this assertion also follow from dualising multiplication of
the determinants on all eigenspaces, whose dual is the common scalar
embedding. Changing the convention for the Lang isogeny inverts
all the pairings together.

Suppose that after conjugating the image of $\mathbf{L}$ to $\mathbf{L}$, the chosen standard
automorphism uses the $r^h$-power field map, inverse transpose to
the power $a_0\in\{0,1\}$ and a permutation $\pi$ of the
geometric eigenspaces. Write $\kappa=(-1)^{a_0}r^h$. Then on
determinants and on the dual elements corresponding to the images
of the characters, the formula in multiplicative notation is
\[
        z'_{\pi j}=z_j^\kappa,\qquad
        t'_{\pi j}=t_j^{\,\kappa^{-1}}.
\]
Inverses here are taken modulo the orders of the roots of
unity. Indeed the action on characters is by precomposition
with the inverse, and $\pi$ commutes with $f$. This is also
the convention in the formula following \cite[Lemma~2.23]{ar201004468}.
For instance, if $\pi j=f^b(k)$ and the target factor is read
at $k$, the exponents are $\kappa\nu^{-b}$ and
$\kappa^{-1}\nu^b$. Thus a change of starting point introduces
both a power of a field automorphism and, possibly, a graph automorphism. Changing
the algebraic representative by the defining Frobenius
has $(\pi,\kappa)=(f,\nu)$ and acts trivially in both formulas.

These coordinates also describe how to stabilise the Levi subgroup
and $e_s^L$ simultaneously. After conjugating the image of
$\mathbf{L}$ to $\mathbf{L}$, the two tuples of eigenvalues agree
with multiplicities up to order and a common rational scalar, by
rational conjugacy of the elements in the dual projective group. Equating the eigenvalues
after multiplication by this scalar gives a permutation of the
eigenspaces commuting with $f$, since their eigenvalues are distinct
and raising to $\nu$ fixes the scalar. This permutation preserves
dimensions and is realised in the special group by Lang's theorem
for the connected Levi subgroup.

Take a rational $p'$-lift of $s$ that is scalar on each eigenspace.
For an element of $T^+$ the image tuple differs from
the original one by a common rational scalar. Indeed the two
semisimple elements in the dual Levi are central and equality
of the idempotents for their modular series gives equality of their
rational conjugacy classes of $p'$-elements. The scalar has order prime to $p$.
The linear character for the lift therefore changes only by a
character inflated from $M/L$. Its restriction to $L$ is the
character for $s$ by naturality on maximal tori, or directly
by the same lattice formula for the kernel of the determinant.
This proves invariance of that character on $L$, even if no
lift fixed by $T^+$ has been chosen.

For example, take $\epsilon=-1$, $q=11^3$, $p=5$, and take
as eigenvalues the seven seventh roots of unity, each once.
Since $\nu=-1331\equiv-1\pmod 7$, the lengths are $1,2,2,2$ and
the four exponents in the determinant are $1,-1330,-1330,-1330$. For
compatible primitive roots of unity $\zeta_m$ of order $m$ the tuple $(\zeta_{1332},\zeta_{1771560},1,1)$
has determinant $1$, since $1771560=1332\cdot1330$.
A common scalar of order $3$ on the dual side pairs with
this tuple by $-1/3+1/3=0$ for one choice of generator.
Replacing $\nu^d-1$ by $|\nu^d-1|$ on each cycle would give $2/3$.
Also the $11$th power on the group induces exponent $2$ on
the dual seventh roots, since $11^{-1}\equiv2\pmod7$.
This distinguishes the two possible rotations of the three pairs.

To obtain equivalences of blocks, consider the
complex computing the compactly supported cohomology over $k$ of
the Deligne--Lusztig variety for $\mathbf{L}$, multiplied on the
right by $e_s^L$. Its only nonzero cohomology group extends to
the right action of $N^+$ and gives a Morita equivalence on the
series by~\cite[Theorem~7.5]{ar151104714}. Indeed, as $N^+/L$ is
cyclic, the extension required in~\cite[Assumption~2.25]{ar201004468}
exists by the observation following that assumption.
Thus~\cite[Theorem~2.26]{ar201004468} applies.
Multiply on the left by $\hat b$ and denote the corresponding block
of $N^+$ by $c^+$. The restricted cohomology on $S_0\times L$
is invariant under $T^+$ by the equivariance and independence of
the parabolic subgroup in~\cite[Lemma~2.23 and Theorem~2.27]{ar201004468}.
By faithfulness the blocks of $L$ acting nontrivially on the right
are precisely those covered by $c^+$. They form a single orbit under $N^+$. Choose $e$ in this orbit
and use its stabilisers $N\le N^+$ and $T\le T^+$. Thus
\[
 A=GT,\qquad G\cap T=\bar N=N/Z,\qquad
 C=N/L=\bar N/\bar L,\qquad \bar L=L/Z .
\]
In fact $T^+=(N^+/Z)T$. Multiplication by $e$ on the right
gives the Fong--Reynolds correspondence~\cite[Theorem~6.8.3]{Linck}, with block $c=c^+e$ of
$N$ and Morita bimodule $Y$ for $\hat b,c$. Let $U$ be the summand of this
complex obtained by multiplying by $\hat b$ on the left and by $e$
on the right. Its sole cohomology is $Y$ restricted
to $S_0\times L$ and is invariant under $T$. Its terms have
diagonal vertices up to conjugacy by~\cite[Corollary~3.8]{ar151104714}.
Here and below take a reduced bounded complex of $p$-permutation
modules as in~\cite[proof of Theorem~7.6, Step~1]{ar151104714}.
One may first take the representative over
the valuation ring and then reduce and split off contractible
summands. Both reduction and the block projections preserve
the stated bound on the vertices of the remaining terms.

\begin{lemma}\label{ja:angle}
Let $T$ be the stabiliser of $e$ in $T^+$. Then there is a
parabolic subgroup with Levi subgroup $\mathbf{L}$ such that,
for the summand $U$ corresponding to $\hat b,e$ and each
$p$-subgroup $Q\le L$, the cohomology of $U(\Delta Q)$ is concentrated in a degree $d_Q$
satisfying $d_{{}^tQ}=d_Q$ for all $t\in T$.
\end{lemma}
\begin{proof}
The degree is the
dimension of the Deligne--Lusztig variety for the centraliser.
Indeed, by~\cite[Proposition~3.4(e)]{ar151104714}, this variety gives
the Brauer construction before the block projections. By
\cite[Proposition~4.11 and Theorem~4.14]{ar151104714}, the series
occurring after the Brauer construction are regular for the pair
of connected centralisers. The passage to the full centralisers
in~\cite[proof of Theorem~7.6, Step~1]{ar151104714} and the projection onto the summand for $\hat b,e$ give the
assertion about concentration, allowing zero. There is no
abelianness requirement on $Q$.

List the cycles of the permutation $f$ of the eigenspaces consecutively,
each in its cyclic order, and take the parabolic subgroup of upper block triangular matrices,
with radical $\mathbf{U}$. Write $V_i$ here for the
eigenspaces. The dimension to be compared is
\[
 \dim\Cent_{\mathbf{U}}(Q)-
 \dim\bigl(\Cent_{\mathbf{U}}(Q)\cap F(\Cent_{\mathbf{U}}(Q))\bigr).
\]
Indeed on the identity component of the centraliser the Lang map has finite fibres
and is surjective. The product of the two unipotent groups has
dimension equal to the sum of their dimensions minus that of
their intersection, and passage to the quotient subtracts
$\dim\Cent_{\mathbf{U}}(Q)$. The remaining parts are translates by rational elements as in~\cite[(3.1)]{ar151104714}.
For each block $(i,j)$ above the diagonal the dimension is $w_{ij}=\dim\Hom_Q(V_j,V_i)$. The representations are
semisimple since $r\ne p$, so $w_{ij}=w_{ji}$. Also
$w_{f(i)f(j)}=w_{ij}$ since the spaces undergo the same field
automorphism and, in the unitary case, duality. For a single off-diagonal block
in position $(i,j)$ the image under $F$ has position
$(f(i),f(j))$ in the split case and $(f(j),f(i))$ in the unitary case.
Since $F$ preserves dimensions, it suffices to count the positions in
$F(\Cent_{\mathbf{U}}(Q))$ outside $\mathbf{U}$. They contribute
the weights of precisely those positions of $\mathbf{U}$ whose
images are below the diagonal.
Thus in the split case
sum the weights of inversions of $f$ and
in the unitary case those of its complement, since inverse transpose
interchanges upper and lower positions. There are no inversions
between cycles. In a cycle of length $a$ the rotation has $a-1$
inversions, all involving the position moved from last to first.
By simultaneous rotation the sum of the weights of these pairs
is independent of the starting position. Both sums are therefore
unchanged by permutations of the cycles
and shifts of their starting points. An element of $T$
permutes the indices in this way and preserves the
corresponding weights. This includes $Q=1$.
\end{proof}

Now construct a splendid Rickard equivalence between
$kS_0\hat b$ and $kNc$, using the parabolic subgroup chosen in
Lemma~\ref{ja:angle} and the construction in~\cite[Theorems~7.6 and~7.7]{ar151104714}.
Let $U_1,U_2$ be any two translates of $U$ obtained by twisting
the right $L$-action by automorphisms induced by elements of $N$. The complex
$U_1\otimes_{kL}U_2^\vee$ is homotopy equivalent as a bimodule
to its cohomology in degree $0$ by the tensor calculation of
Lemma~\ref{ja:degrees}. Indeed the translates have the same
degrees of nonzero cohomology by Lemma~\ref{ja:angle}. A right translate
still has diagonal vertices since the conjugating
element belongs to $S_0$. This calculation does not require $U$
to induce a Rickard equivalence. Adjunction gives
\[
 \Hom_{\Kb}(U_1,U_2)\ \simeq\
 \Hom_{\Kb}(U_1\otimes_{kL}U_2^\vee,kS_0)\
 \simeq\ \Hom(\mathrm{H}^{d_1}U_1,\mathrm{H}^{d_1}U_2),
\]
using bimodule maps throughout. The composite is the cohomology
map, since terms and cohomology are projective on both sides
and the adjunction for the symmetric algebras agrees on cohomology.

Induce $U$ on the right to $N$. The endomorphism algebra of
this induction in the homotopy category maps isomorphically
to the endomorphism algebra of its cohomology, by Frobenius
reciprocity and the decomposition on restriction into the
translates just considered. The cohomology has $Y$ as a summand
since $p\nmid|N:L|$. Split the corresponding idempotent in the
bounded homotopy category to obtain $X$, multiplied by $c$ on the right.
The terms can be taken to be $p$-permutation modules, by taking
minimal complexes over the finite-dimensional group algebra.
Restriction of $X$ to $S_0\times L$ is isomorphic to $U$ up to
homotopy, since the cohomology map is fully faithful on summands
of sums of the translates. Its terms have vertices contained
up to conjugacy in $\Delta L$ by induction.

Now $X\otimes_{kN}X^\vee\simeq kS_0\hat b$ up to homotopy by
the tensor calculation in Lemma~\ref{ja:degrees}. Indeed every
$p$-subgroup of $N$ lies in $L$, where the restriction of $X$ is homotopy equivalent to $U$, and $Y$ induces a Morita equivalence. Let
$E=X^\vee\otimes_{kS_0}X$. The adjunction unit and counit
$kNc\to E\to kNc$ induce isomorphisms on cohomology since
there they are the adjunctions of inverse Morita equivalences.
Their composite on the stalk is invertible. Thus
$E\simeq kNc\oplus E_0$ in the homotopy category. The first
tensor identity yields $E\otimes_{kN}E\simeq E$. The left hand
side has $kNc\oplus E_0\oplus E_0$ as a summand. Thus $E_0=0$
by Krull--Schmidt. Hence $X$ and $X^\vee$ are inverse to one another up to homotopy.

A defect group $\hat D$ of $c$ is a defect group of $e$ by~\cite[Theorem~6.8.9(ii)]{Linck}, since $N/L$ has order prime to $p$ and $e$ is $N$-invariant.
It is also a defect group of $\hat b$. Indeed applying the
formula for the Brauer construction at the graph subgroup $\Delta\hat D$ to the second identity gives
a nonzero summand for an embedding into $S_0$ with image conjugate to
$\hat D$, so $\Br_{\hat D}(\hat b)\ne0$. Applying it to the
first identity at the diagonal of a defect group of $\hat b$
bounds that group's order by $|\hat D|$ in the same way.
Every vertex of a term of $X$ is contained in a conjugate of
$\Delta\hat D$, since its projection to $N$ has nonzero Brauer
image of $c$, and a conjugation on $N$ can be made simultaneously
on $S_0$.

Use the construction of $\mathcal{A}$ following
Corollary~\ref{dt:coefficient}, with $p$ in place of $3$ and $T$
in place of $\bar T$. Thus $A_c=\mu_{|C|}(k)$, $P=\bar N\times A_c$,
$H=\bar L\times A_c$ and $\mathcal{A}/P=W=T/\bar L$.

\begin{lemma}\label{ja:transfer}
Let $\bar c$ be the image of $c$ in $k\bar N$ and let $e_{\mathrm{nat}}$
be the idempotent for the inclusion $A_c\to k^\times$. Suppose that
$N$ fixes the isomorphism class of a simple $kLe$-module.
Then there exist characters $\lambda_u$ as in the construction of
$\mathcal{A}$ such that $\bar c\otimes e_{\mathrm{nat}}$ is an invariant
block of $P$.
Moreover, if this block admits a graded derived equivalence
compatible with the Brauer map for $\mathcal{A}$, then $b$ admits
such an equivalence for $A$.
\end{lemma}

\begin{proof}
First, the twists of $Y$ by characters of $C$ are pairwise
nonisomorphic. Since $N/L$ is cyclic, the fixed simple module
extends to $N$. Indeed, the intertwining map for a
generator of $N/L$ can be rescaled to satisfy the relation for its $|N:L|$th power.
Some such extension belongs to $c$, since the characters of $C$
act transitively on the blocks covering $e$.
Indeed an orbit sum belongs to $kL$ by invariance under all
twists and hence equals $e$. An isomorphism of $Y$ with a twist
would therefore fix $c$ and, by Morita equivalence, fix the
chosen extension in $c$. Schur's lemma on restriction to $L$
forces the trivial twist. Now induction back from $S_0\times L$
of the restriction of $Y$ gives the direct sum of all its twists.
For each $u\in T$ the bimodule obtained by twisting both actions on $Y$ by $u$ is indecomposable and is a
summand of this induction by coprime index. It is therefore
isomorphic to exactly one twist.

Consequently for every $u\in T$ there is exactly one character
$\lambda_u$ for which $Y$ is invariant under the simultaneous action by $u$
on $S_0$ and by
\[
                n\longmapsto \lambda_u(nL)\,{}^u n
\]
on $kN$, using the lifted automorphism. This modified action
fixes $c$ by faithfulness. Composition gives
$\lambda_{uv}(x)=\lambda_u({}^vx)\lambda_v(x)$, and
$\lambda_u=1$ for $u\in\bar N$ by the given bimodule action.
The complex $X$ twisted by these actions still has diagonal vertices
since the character is trivial on $p$-subgroups. By
Lemma~\ref{ja:angle} the degrees $d_Q$ are unchanged, since every
$p$-subgroup of $N$ lies in $L$. Hence by Lemma~\ref{ja:degrees}
the twisted complex is isomorphic to $X$ in the homotopy category of bimodules. This step takes place before
removing any central $p$-group.

Consider the quotient by $Z$. The central $p'$-part of $Z$ acts equally
on the two sides of the geometric cohomology by the two actions
on the variety. Hence $c$ and $e$ have trivial character there,
as does $\hat b$. At $\Delta Z_p$ take the termwise Brauer
construction of $X$ and its inverse. They still give inverse
Rickard complexes for $\hat b$ and $c$. In fact, in the
tensor formula in Lemma~\ref{ja:degrees} for either composite at
$\Delta Z_p$ the only possible middle embedding is the inclusion,
by centrality on both sides and the diagonal vertices.
The middle centraliser is the entire middle group. The Brauer
construction leaves the regular block bimodules unchanged.
On the resulting complexes the two $Z_p$-actions coincide
strictly. Taking coinvariants on one side therefore takes both
tensor identities to the corresponding identities over the
quotient groups.
More explicitly, let $X_0=X(\Delta Z_p)$. For two composable
terms $V,W$ of $X_0,X_0^\vee$, in that order, the identity on
pure tensors induces
\[
 (V\otimes_{kN}W)_{Z_p}
       \ \simeq\ V_{Z_p}\otimes_{k[N/Z_p]} W_{Z_p}.
\]
In fact, the two middle $Z_p$-actions agree by balancing,
and each agrees with the corresponding outer action. The reverse
composite uses $S_0$ in place of $N$. Termwise duality commutes
with this passage since the norm $V_{Z_p}\to V^{Z_p}$ is an
isomorphism on restriction to the free $kZ_p$-module $V$.
These maps are natural for the differentials and the maps inducing the twists.
The functors are applied to homotopies, so no exactness of
coinvariants is required.

This operation preserves projectivity on each side
and takes $p$-permutation modules to $p$-permutation modules. More
explicitly only diagonal stabilisers containing
$\Delta Z_p$ contribute fixed points before taking coinvariants,
and their images on the quotient are still diagonal subgroups
up to conjugacy. Passing to the quotient by $Z_{p'}$ on the summand for its trivial character gives a
splendid Rickard equivalence $\bar X$ for $b,\bar c$. Here
use the usual block correspondence for a central $p$-quotient,
and $D=\hat D Z/Z$ is a common defect group. The entire
construction commutes with the actions modified by $\lambda_u$, since the
characters are trivial on $L\supseteq Z$.

Let $A_c$ act on the right of $\bar X$ through its inclusion in $k^\times$.
Then $\bar X$ induces an equivalence between $b$ and
$\bar c\otimes e_{\mathrm{nat}}$. By the formula for the modified action,
$\bar c\otimes e_{\mathrm{nat}}$ is invariant in $\mathcal{A}$.
Let $\Gamma=A/G$ and $A^*=A\times_\Gamma W$. The representatives
$(u,u\bar L)$ in $A^*$ and $((1,1),u)$ in $\mathcal{A}$ give all
degrees in $W$ and preserve the homotopy class by construction.
In fact a semilinear map for the modified action takes $xn$ to
the image of $x$ multiplied on the right by
$\lambda_u(n\bar L)\,{}^u n$. This is precisely the action of
$({}^u n,\lambda_u(n\bar L))$ on the extended complex.
In each degree take $u\in\Norm_T(D)$, by conjugacy
of the defect groups of the image $\bar e$ of $e$ in $\bar L$.
Under the isomorphism $D\to D\times1$, $x\mapsto(x,1)$, these
representatives induce the same action, since $\lambda_u$ is
trivial on $\bar L$.
Any other pair in $\Norm_{A^*}(D)$ and $\Norm_{\mathcal{A}}(D\times 1)$ of that degree
differs from the chosen pair by an element of $G\times P$. Such
inner conjugations preserve the complex up to isomorphism by its left and right actions.
Hence Lemma~\ref{bcnew:leviinput} applies to $A^*$ and $\mathcal{A}$.
Here the defect is abelian, as required there.

Finally $\ker(A^*\to A)$ is a copy of $C$ centralising $G$,
and $\Norm_{A^*}(D)=\Norm_A(D)\times_\Gamma W$. Apply
\cite[Lemma~2.9]{GradedReduction} for $G\le G\times C$ and the block
$b\otimes e_1$, with $e_1$ the idempotent of the trivial character
of $C$. The corresponding local block is $b'\otimes e_1$.
Projection gives the required graded algebras for $A$ and
$\Norm_A(D)$, compatibly with the Brauer maps since all lifts
in a fibre have identical conjugation on $G$.
Explicitly, for $a\in A$ the inverse of the projection
$kA^*b e_1\to kAb$ sends
$ab$ to $(a,w)b e_1$ for any $w\in W$ above $aG$.
The choice disappears since $C$ acts trivially on $e_1$.
This map is multiplicative since $e_1$ is invariant under $W$,
even if $C$ is not central in $W$. The same formula holds with
$b'$ on the normaliser. In this last passage average over
$C=\ker(W\to\Gamma)$, whereas the copy of $A_c$ on the other
side of the splendid equivalence was used with its natural
character.
\end{proof}

\subsection{Blocks of the kernel of the determinant}\label{ja:kernel}\label{gr:10.8}

To handle the factors of $M$ first consider products of blocks
and twists by invariant linear characters.

\begin{lemma}\label{ja:product}
Let $V=\prod_i V_i\lhd B$ with $p\nmid|B:V|$ and let $B_i$
be the stabiliser of the factor $V_i$. Suppose that $B$ permutes
the factors and fixes a block $\bigotimes_i b_i$ with abelian defect
group. Suppose that for some $i$ in each orbit, $b_i$ admits a graded
derived equivalence for $B_i/\prod_{j\ne i}V_j$ compatible with
the Brauer map. Then $\bigotimes_i b_i$ admits such an equivalence
for $B$.
\end{lemma}
\begin{proof}
For $V=1$ the identity equivalence suffices. Otherwise omit any trivial
factors. Use the wreath product construction in the proof of
\cite[Proposition~3.2]{GradedReduction}. For a
group $B$ which need not split over $V$, let $H_i=B_i/\prod_{j\ne i}V_j$,
and for the orbit $\Omega$ of $i$ let $\Sigma_\Omega$ be the
image of $B$ in the symmetric group on $\Omega$. Take $r_j\in B$ carrying $i$ to
$j\in\Omega$, with $r_i=1$. Map $B$ into
\[
              \prod_\Omega (H_i^\Omega\rtimes\Sigma_\Omega)
\]
using the permutation and in position $j$ the image of
$r_j^{-1}u r_{u^{-1}j}$ for $u\in B$. This is a homomorphism
mapping $V$ isomorphically onto the full product of the copies
of $V_i$. The induced map on quotients is injective. In fact,
if the permutation is trivial, then the $i$th coordinate modulo
$V_i$ is $uV$ in $B_i/V$. Thus the image is the full inverse image
of its subgroup of degrees. Choosing the conjugate defect groups
via $r_j$ shows that the normaliser in $B$ of their product is the intersection
of $B$ with the normaliser of the same product in the larger group.

On an orbit of blocks of positive defect take the tensor power of
the graded complex for $H_i$ and extend it to the wreath product
as in~\cite[proof of Proposition~3.2]{GradedReduction}. The action of
$\Sigma_\Omega$ permutes the tensor factors with sign $(-1)^{ab}$
when adjacent terms in cohomological degrees $a,b$ are transposed.
Apply the same construction to the inverse complex. The isomorphism
which pairs the corresponding factors in the two tensor powers uses
these signs and commutes with the permutation action. No splitting of $H_i$ over $V_i$ is needed.
If a permutation moves a position, no element of the corresponding
degree centralises the direct product of the nontrivial defect
groups. Hence the Brauer map vanishes on this component of the centraliser. Since the Brauer map on the centraliser is unital, this component contains no unit and therefore lies in the graded radical by~\cite[Lemma~2.5(i)]{GradedReduction}. On an orbit of blocks of defect
$0$ the normaliser is the whole group and the regular
bimodule suffices in cohomological degree $0$.

Tensor over the orbits. In the full product of the wreath products first restrict the grading to the subgroup fixing every position of positive defect. In this grading the isomorphisms
on the centralisers and the Brauer maps are tensor products of the
corresponding maps for the factors, with the identity on the orbits
of defect $0$. Indeed the left and right multiplication maps have
cohomological degree $0$, so there is no sign in their tensor product.
Each difference in one factor lies in its graded radical, which gives
a nilpotent graded ideal on tensoring with the other centralisers.
The graded radical commutes with restriction by~\cite[Lemma~2.5(ii)]{GradedReduction}. Since the other degrees give $0$ modulo the graded radical, this proves compatibility with the Brauer map for the product of the wreath products. Restriction to the image of $B/V$ now gives the result by~\cite[Lemmas~2.2 and~2.8]{GradedReduction}.
\end{proof}

\begin{lemma}\label{ja:twist}
Let $V\lhd B$ with $p\nmid|B:V|$, let $b$ be a $B$-invariant block
of $V$ and let $\theta\colon V\to k^\times$ be a $B$-invariant linear character.
Then $b$ admits an equivalence as in~\eqref{eq:brauercompat} for $B$ if and only if its
twist by $\theta$ does.
\end{lemma}
\begin{proof}
Let $D$ be a defect group of $b$. Twisting preserves $D$ since
rescaling the group basis by $\theta$ commutes with the Brauer
map. Choose representatives $s_g$ of $B/V$ in $\Norm_B(D)$,
with $s_1=1$. The map $v s_g\mapsto\theta(v)v s_g$ is an isomorphism
from the extension of the twisted block to the extension of the
original block in which products in degrees $g,h$ are multiplied by
$\theta(s_gs_hs_{gh}^{-1})$. This follows by invariance, and the
same modification occurs on the normaliser. The two rescalings commute with the Brauer map since they multiply each group element by the same scalar on the two sides whenever it centralises $D$. Apply the modification to both
graded bimodules as well, multiplying left and right actions by
the same cocycle in the order of their arguments. The cocycle
identity gives associativity. For a tensor of degrees $g,h$ multiply
by $\theta(s_gs_hs_{gh}^{-1})$ to obtain an isomorphism from the
new tensor product to the original one with modified actions. The
cocycle is normalised, so the two multiplication maps from degree
$1$ to degree $g$ are unchanged. A graded ideal remains a graded
ideal with the same powers, hence the graded radicals are unchanged.
Thus the two isomorphisms modulo the graded radicals still agree.
Twisting by $\theta^{-1}$ proves the converse.
\end{proof}

For the groups $M,L,N,T$ of Section~\ref{ja:sec}, by~\cite[Examples~7.9 and~7.10]{ar151104714},
$e_s^L$ is the idempotent of the series of $1$ twisted by the linear character
$\theta$ of $L$ given by the central element of the dual group. It is
$T$-invariant, as is $\theta$ itself by the calculation on the tori in Section~\ref{ja:sec}.

\begin{lemma}\label{ja:blocks}
Let $e_0$ be the block of $L$ obtained from $e$ by removing the
twist by $\theta$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $p\nmid q-\epsilon$, then there is a unique unipotent block
$B=\bigotimes_i B_i$ of $M$ covering $e_0$. Moreover, projection
induces an algebra isomorphism $kLe_0\simeq kMB$ and each $B_i$
has abelian defect group.
\item If $p\mid q-\epsilon$, then $e_0$ is the principal block of $L$.
\item In both cases $N$ fixes the isomorphism class of a simple
$kLe$-module as required in Lemma~\ref{ja:transfer}.
\end{enumerate}
\end{lemma}

\begin{proof}
Consider the regular embedding $\mathbf{L}\le\widetilde{\mathbf{L}}$
in the corresponding Levi subgroup of the general linear group.
By the first equality in~\cite[Lemma~7.4]{ar151104714}, applied to $\mathbf{L}$
with semisimple element $1$, the idempotent of the series of $1$ of $L$
is the sum in $kM$ of the idempotents for the series of the scalar
$p'$-lifts of $1$. These summands are obtained by twisting
the idempotent of the series of $1$ of $M$ by the characters of $M/L$.
For the action on ordinary irreducible characters of a single factor see
Denoncin~\cite[Proposition~3.5]{Den17}. The argument for series is as follows.

Work first in characteristic $0$. Let $\psi$ be a character of
$C_{q-\epsilon}$ of $p'$-order and let $\xi=\psi\circ\det$.
For a rational maximal torus $\mathbf{R}$ of $\widetilde{\mathbf{L}}$
and a unipotent radical $\mathbf{V}$ used in its induction,
$g\mathbf{V}\mapsto\det g$ on $Y_{\mathbf{V}}$ takes values in
$C_{q-\epsilon}$, since $\det(g^{-1}F(g))=1$. The fibres are
open and closed. On compactly supported cohomology let $J$ act
by $\psi(t)^{-1}$ on the fibre at $t$. Let $\lambda$ be a character of $\mathbf{R}^F$. For $m\in M$ and
$a\in\mathbf{R}^F$,
\[
             J(mxa)=\xi(m)^{-1}\xi(a)^{-1}mJ(x)a .
\]
Thus $J$ induces an isomorphism from the left twist by $\xi$ of
the tensor product with $\lambda$ on the right to the tensor
product with $\lambda\,\xi|_{\mathbf{R}^F}$. In particular
\[
 \xi R_{\mathbf{R}}^{\widetilde{\mathbf{L}}}(\lambda)
   =R_{\mathbf{R}}^{\widetilde{\mathbf{L}}}(\lambda\,\xi|_{\mathbf{R}^F}).
\]
The dual of the determinant on the torus is the diagonal
inclusion of the scalars, since the determinant multiplies all
the coordinates on the eigenlines. Here the signs in the determinant formula of Section~\ref{ja:sec} are essential. Thus
the twist carries the ordinary series of each $p$-element $v$
to that of $zv$, with $z$ the scalar dual to $\psi$. Applying
the inverse twist gives equality of the series. Summing their
idempotents over $v$ up to rational conjugacy and reducing gives
the assertion for modular series. In particular all nontrivial
characters of $M/L$ over $k$ take the series of $1$ to a disjoint series.
Since the twists restrict trivially to $L$, some unipotent
block covers $e_0$.

Suppose first that $p\nmid q-\epsilon$. The twists of such a
block $B$ by characters of $M/L$ are pairwise distinct.
Their sum lies in $kL$ and the algebra it defines there is
the fixed algebra in the product of the corresponding block
algebras. Since the character group acts regularly on the factors,
projection to $B$ induces an isomorphism from this fixed algebra
to $kMB$. Thus the sum is primitive in $kL$ and equals $e_0$.
This proves uniqueness. By uniqueness of the unipotent block, the
isomorphism is equivariant under all the automorphisms in question.
Since $p\nmid|M:L|$, the same defect group can be taken for $B$ and
$e_0$. Since $Z_p=1$, this group is abelian and so are its projections
to the direct factors.

The next step requires a simple module whose isomorphism class is fixed by $N$.
Every standard automorphism stabilising a factor fixes each simple
module in its unipotent blocks up to isomorphism.
In fact the rational classes of maximal tori are indexed by
$F$-conjugacy in the symmetric group. Field and diagram
maps act on the Weyl group by the identity or by conjugation by
the $F$-fixed longest element. Hence they fix all the characters
$R_{\mathbf{T}}(1)$ by naturality. Every unipotent character is
a linear combination of these by Lusztig and Srinivasan~\cite[Theorem~2.2 and Corollary~2.4]{LS77}.
For the formula in the linear and unitary cases see
Digne and Michel~\cite[Lemma~11.7.1 and Theorem~11.7.2]{DM20}.
The unipotent characters give a basic set for the union of unipotent
blocks by the theorem of Geck--Hiss and Geck in
Cabanes and Enguehard~\cite[Theorem~14.4]{CE04}.
Indeed the prime is good and the centre of the full algebraic group
is connected. Thus
the Brauer characters are fixed individually. Choose a simple
module on one factor in each orbit and take its conjugates on
the other factors. The isomorphism class of their tensor product
is $N$-invariant. Restrict scalars along the projection and
twist by $\theta$ to obtain the required simple $kLe$-module.

If $p\mid q-\epsilon$, then $\epsilon^{d_i}q^{d_i}$ has order $1$ modulo $p$ for each $i$.
By Fong and Srinivasan~\cite[(5D), (5E) and (6A)]{FS82}, the series of $1$ of $M$
consists of the principal block. It covers only the principal
block of $L$ by block Clifford theory, and its twists by characters of $M/L$
cover the same block. Thus $e_0$ is principal, so take
the twist of the trivial module by $\theta$.
\end{proof}

\begin{proposition}\label{ja:matrix}
Let $\hat D$ be a defect group of the block $\hat b$ of $S_0$ with image $b$ in $kG$.
Suppose that $Z=Z_p$, that $\hat D$ is abelian and that one of
the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $p\nmid q-\epsilon$ and each unipotent block $B_i$ of
Lemma~\ref{ja:blocks} admits a graded derived equivalence compatible with the Brauer map for every
extension of index prime to $p$ stabilising $B_i$ and acting by standard automorphisms.
\item $p\mid q-\epsilon$ and the principal block of each
$\mathrm{SL}_{m_i}^{\epsilon^{d_i}}(q^{d_i})$ admits a graded derived equivalence compatible with the Brauer map for every extension of index prime to $p$ acting by standard automorphisms.
\end{enumerate}
Then $b$ admits an equivalence as in~\eqref{eq:brauercompat} for $A$.
\end{proposition}
\begin{proof}
The block $\bar e$ is invariant in $\mathcal{A}$, since $P$ acts
by the conjugations of $N$ and $T$ acts by the original automorphisms
on $\bar L$. Then $p\nmid|\mathcal{A}:\bar L|$ and
$\bar c\otimes e_{\mathrm{nat}}$ covers $\bar e$. By
\cite[Lemma~2.9]{GradedReduction} and Lemma~\ref{ja:transfer} it suffices
to prove compatibility with the Brauer map for $\bar e$ on $\mathcal{A}$.
The linear character $\theta$ descends since $Z=Z_p$ and is
invariant under all of $\mathcal{A}$. Apply Lemma~\ref{ja:twist}
to remove it.

In \textup{(i)} $Z=1$. Extend conjugation on $L$ to
an action of $\mathcal{A}$ on $M$ without choosing a complement.
For this purpose use conjugation
by $N$ on $M$, the trivial action of $A_c$, and the standard
action of $T$ described above. These actions define an action
of the semidirect product since the correcting factors are in
$A_c$. The graph of $L$ in the construction of $\mathcal{A}$
acts trivially, since the two copies of $L$ act by the same
conjugation. The resulting action preserves $B$. Form
\[
 \widetilde A=(M\rtimes\mathcal{A})/
                     \{(l^{-1},l):l\in L\}.
\]
The two groups embed with intersection $L$ and
$\widetilde A/M=\mathcal{A}/L$. For each factor, its stabiliser
modulo the other factors acts by standard automorphisms.
By Lemma~\ref{ja:product}, $B$ admits an equivalence as in~\eqref{eq:brauercompat} for $\widetilde A$.

Let $D\le L$ be a common defect group of $e_0$ and $B$. Then
$M=L\Norm_M(D)$ by conjugacy of the defect groups of $e_0$,
since $M$ fixes $e_0$. By compatibility of the Brauer correspondence
with twisting, the twists of $B'$ on $\Norm_M(D)$ by characters
of $M/L$ are pairwise distinct. Applying $\Br_D$ to the sum of
the twists of $B$ therefore gives the sum $e_0'$ of the corresponding
twists of $B'$. Projection induces an isomorphism
\[
 k\Norm_L(D)e_0'\ \simeq\ k\Norm_M(D)B'.
\]
The maps $x\mapsto xB$ and $y\mapsto yB'$ extend these two
isomorphisms to the graded algebras of the given groups and
their normalisers. Indeed the same representatives in
$\Norm_{\mathcal{A}}(D)$ give every degree on both sides by
conjugacy in $L$, and the idempotents of the covering blocks are
invariant. For $x$ fixed by $D$,
$\Br_D(xB)=\Br_D(x)B'$. Thus the two projections commute with the
Brauer maps, proving \textup{(i)}.

In \textup{(ii)} choose $\hat D$ to be a common defect group of $\hat b$ and $e$ as above. Then $\hat D$ is Sylow in $L$ by
Lemma~\ref{ja:blocks}. In fact $m_i<p$ for each $i$, since
otherwise a $p$-cycle of determinant $1$ and a
diagonal matrix of order $p$ with entries $u,u^{-1},1,\ldots,1$
in $\mathrm{SL}_{m_i}^{\epsilon^{d_i}}(q^{d_i})$ generate a nonabelian $p$-subgroup. Let
\[
 J_i=\mathrm{SL}_{m_i}^{\epsilon^{d_i}}(q^{d_i}),\qquad
 Z_0=L\cap\prod_i\Osub_p(\Zent(K_i)).
\]
The determinant in dimension $m_i$ maps $\Osub_p(\Zent(K_i))$ isomorphically
onto the Sylow $p$-subgroup of the cyclic group of order
$q^{d_i}-\epsilon^{d_i}$, by $m_i<p$. Therefore
\[
                  (Z_0/Z_p)\times\prod_i J_i
\]
embeds in $\bar L$ with index prime to $p$. Indeed any tuple of
determinants giving determinant $1$ in $\widehat G$ still does
so on taking $p$-parts, and $\Zent(J_i)$ has
$p'$-order for each $i$. This subgroup is normal in $\mathcal{A}$ with its
first factor preserved and the $J_i$ permuted by
standard automorphisms. Its principal block admits the required equivalence for
$\mathcal{A}$ by Lemma~\ref{ja:product}, using the identity on
$Z_0/Z_p$ as in the normal Sylow case of Corollary~\ref{dt:coefficient}. By~\cite[Lemma~2.9]{GradedReduction}
the same holds for the principal block of $\bar L$. This proves \textup{(ii)}.
\end{proof}

\subsection{Passage to the special group}\label{ta:matrix}\label{gr:10.9}
First consider the small factors for odd $p\ne r$. In dimension $1$ the normaliser is the whole group. In dimension $2$ for $q=2,3$ all nontrivial defect groups are cyclic except for $\mathrm{GU}_2(2)$ at $p=3$. In this case the diagonal subgroup of order $9$ has index $2$ and is a normal Sylow $3$-subgroup, hence a defect group of every block. Use the identity equivalence in this case and Proposition~\ref{prop:cyclicdef} for cyclic defect.

For $\mathrm{GU}_3(2)$ only $p=3$ remains. The unipotent block has weight $3$ since $-2$ has order $1$ modulo $3$, and its defect group is a nonabelian Sylow $3$-subgroup. The diagonal group of determinant $1$ and a permutation matrix for a $3$-cycle also generate a nonabelian Sylow $3$-subgroup of the special group. For the projective quotient use Corollary~\ref{dt:coefficient}.

\begin{proposition}\label{ta:special}
Let $G=S_0/Z$ for $Z\le\Zent(S_0)$ and let $b$ be a block as in \eqref{eq:sector}. Then $b$ satisfies \eqref{eq:brauercompat}.
\end{proposition}
\begin{proof}
By Steinberg~\cite[3.2]{Stein60}, each automorphism induced on the simple quotient has a standard lift to $S_0$, preserving every subgroup of the cyclic scalar centre. Two lifts agree, since their ratio induces a central homomorphism on a perfect group. The induced automorphism on $G$ is the given one by the same argument. Also $\Zent(G)=\Zent(S_0)/Z$, so $Z$ contains the scalar Sylow $p$-subgroup $Z_p$ of $S_0$.

In the applications of Jordan decomposition it suffices to consider the block of $S_0/Z_p$ whose image is $b$, even if its central character on $S_0/Z_p$ is not faithful. Indeed choose a split extension $G\rtimes P$, where $P$ is the subgroup of order prime to $p$ mapping onto a Hall $p'$-subgroup $\Omega$ of $\Out(G)_b$ constructed in the proof of Corollary~\ref{cor:hall}. Lift the action of $P$ uniquely and project onto the summand defined by the idempotent $|Z/Z_p|^{-1}\sum_{z\in Z/Z_p}z$ in the lifted extension. This idempotent is invariant even when $P$ acts on $Z/Z_p$. The inverse image of $D$ in $S_0/Z_p$ has a unique Sylow $p$-subgroup, since the kernel is central there and has $p'$-order. The full normalisers therefore correspond. If a lifted representative centralises the image of this Sylow subgroup then it centralises the subgroup by injectivity on it. Thus the map sending the average over each coset to the corresponding group element commutes with $\Br_D$ in every degree. The equivalence therefore remains compatible with the Brauer map on passing to $G\rtimes P$. Only the chosen action needs to be lifted.

Use Corollary~\ref{ta:defining} in defining characteristic and Proposition~\ref{prop:cyclicdef} for cyclic defect. If $p=2\ne r$, apply Corollary~\ref{two:typea}. For $n=2$ the special group is isomorphic to $\mathrm{SL}_2(q)$.
An odd prime different from $r$ dividing its order divides just one
of $q-1,q+1$, and its Sylow group lies up to conjugacy in the
corresponding cyclic torus. Thus this case has already been dealt
with by Proposition~\ref{prop:cyclicdef}. It suffices to consider $n\ge3$.

Suppose that $p$ is odd, $p\ne r$ and a defect group of the block $\hat b$ of $S_0$ with image $b$ is abelian. Choose a block of $\widehat G$ covering $\hat b$. By the first equality in~\cite[Lemma~7.4]{ar151104714}, the semisimple $p'$-element defining its series projects to $s$ up to rational conjugacy. Let $d_i$ be the lengths of the orbits of $\alpha\mapsto\alpha^{\epsilon q}$ on its eigenvalues and $m_i$ the corresponding multiplicities. The factors of the Levi subgroup of $\widehat G$ are
\[
              K_i=\mathrm{GL}_{m_i}^{\epsilon^{d_i}}(q^{d_i}).
\]
The induced automorphism of a product of isomorphic factors may involve a graph automorphism even when the original group is unitary. If $p\nmid q-\epsilon$, apply Proposition~\ref{ja:matrix}\textup{(i)}. For a split factor use Proposition~\ref{ta:factors} if the order of $q^{d_i}$ modulo $p$ exceeds $1$, and Lemma~\ref{ta:torus} otherwise. For a split factor with $q^{d_i}\equiv 1\pmod p$, the principal block is the only unipotent block and has weight $m_i$, so abelian defect implies $m_i<p$. For a unitary factor use Proposition~\ref{ta:factors} or~\ref{ta:local} according as the order of $-q^{d_i}$ modulo $p$ is even or odd. Each case gives equivariance for the required stabiliser.

Suppose that $p\mid q-\epsilon$. Then $\epsilon^{d_i}q^{d_i}$ has order $1$ modulo $p$ for every $i$. As in the proof of Proposition~\ref{ja:matrix}\textup{(ii)}, $m_i<p$. In particular the $m_i$th power map is an automorphism of the scalar $p$-subgroup of $K_i$. Thus the $p$-parts of the determinants split off $Z_0=L\cap\prod_i\Osub_p(\Zent(K_i))$ as a direct factor of $L$. The complementary subgroup contains the product of the special groups with index prime to $p$. Since $Z_p\le Z_0$, the identity equivalence suffices on $Z_0/Z_p$. The groups $\mathrm{SL}_{m_i}^{\epsilon^{d_i}}(q^{d_i})$ have centres of order prime to $p$. Lemma~\ref{ta:torus} for the split factors and Proposition~\ref{ta:local} for the unitary factors now verify the hypothesis of Proposition~\ref{ja:matrix}\textup{(ii)}.

Suppose next that a defect group of $\hat b$ is nonabelian but becomes abelian modulo $Z_p$. Necessarily $p\mid q-\epsilon$. Choose a block of $\widehat G$ covering $\hat b$. By~\cite[Theorem~6.8.9(i)]{Linck} the defect group of $\hat b$ may be taken to be the intersection with $S_0$ of a defect group of the covering block. By Fong and Srinivasan~\cite[(5D), (5E) and (6A)]{FS82}, the defect group of the covering block is Sylow in $\prod_i K_i$, since $\epsilon^{d_i}q^{d_i}\equiv1\pmod p$ for all $i$. Necessarily $m_i\ge p$ for some $i$, since otherwise this Sylow subgroup lies in a torus. In the corresponding factor take the cycle $(1,2,\ldots,p)$ and a diagonal with first two entries $u,u^{-1}$ and all other entries $1$, with $u$ of maximal $p$-power order in the factor's scalar torus. Both have determinant $1$ and lie in a common Sylow $p$-subgroup, since the cycle normalises the diagonal $p$-subgroup. Their commutator has, up to order and inversion, entries $u,u^{-2},u$ and is the identity elsewhere. Thus it is scalar only if $p=3$, there is a single orbit of eigenvalues of multiplicity $3$, and $u$ has order $3$. Since $v_3(q^d-\epsilon^d)=v_3(q-\epsilon)+v_3(d)$ for the length $d$ of this orbit, it follows that
\[
 p=3,\qquad n=3d,\qquad 3\nmid d,\qquad v_3(q-\epsilon)=1,
\]
with one orbit of length $d$ and multiplicity $3$. The kernel of the power map on the determinant in dimension $3$ has order $(q^d-\epsilon^d)/(q-\epsilon)$ prime to $3$. Taking cube roots in it shows that $L$ is the product of $\mathrm{SL}_3^{\epsilon^d}(q^d)$ and the scalar matrices from this kernel. The scalar $3$-subgroup is the centre of the special factor. The quotient of the special factor by this centre has a Sylow $3$-subgroup $C_3^2$, obtained from the Sylow $3$-subgroup of order $9$ in the diagonal group of determinant $1$ and the permutation $3$-cycle by factoring out the scalar subgroup. Proposition~\ref{dt:transfer} now applies.
\end{proof}

\subsection{Exceptional Schur multipliers}\label{ta:exceptional}\label{gr:10.10}
For $\mathrm{PSL}_3(4)$ this subsection determines the blocks and the restrictions
of their simple modules explicitly. Radical layers are listed from the
head downwards. Degrees are cohomological. Thus $[-1]$ acts as
$\Omega$ modulo perfect complexes.

\begin{lemma}\label{ta:finite}
Let $p=3$ and let $G$ be a perfect central cover of $\mathrm{PSL}_3(4)$
whose centre is a nontrivial cyclic $2$-group. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Up to isomorphism there are three possibilities for $G$, the
double cover and two covers with centre of order $4$, denoted by
$2,4_1,4_2$, respectively.
\item For each faithful linear character of $\Zent(G)$ there is a unique block
of positive defect. Its defect group $D$ is elementary abelian
of order $9$. After twisting by a linear character of the normaliser the Brauer correspondent is
isomorphic to $k[D\rtimes Q_8]$, with $Q_8$ acting regularly on $D-\{1\}$.
\item For each faithful linear character of $\Zent(G)$ the four simple modules of dimension $1$ in the correspondent can be
ordered as $\chi,\psi,\alpha,\beta$ such that, with $V_0$ the remaining
simple module, the degrees and restrictions are as follows.
The middle column lists the degrees of all simple modules of the
block. The last column lists the restrictions to $\Norm_G(D)$ of
the modules of the underlined degrees in order, after removing projective
summands. For distinct simple modules of dimension $1$ $x,y$, the notation
$U_{xy}=x\mid V_0\mid y$ specifies the radical layers.
\[
\begin{array}{c|l|l}
 &\text{degrees}&\text{restrictions}\\ \hline
 2&6,\underline{10,10,22,22}&
 \alpha,\beta,U_{\chi\psi},U_{\psi\chi}\\
 4_1&\underline{8,8},24,24,\underline{40}&
 \Omega\chi,\Omega^{-1}\psi,U_{\chi\psi}\\
 4_2&\underline{4},16,\underline{28,28},60&
 U_{\chi\psi},\alpha,\beta
\end{array}
\]
Moreover, for $4_2$ the submatrix of the Cartan matrix on the modules of degrees
$16,60$ is $\left(\begin{smallmatrix}3&1\\1&2\end{smallmatrix}\right)$.
\item In each case restriction induces a stable equivalence of Morita type.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the two faithful permutation representations of degree $224$
listed for $4_1.\mathrm{PSL}_3(4)$ and $4_2.\mathrm{PSL}_3(4)$ in the
\href{https://brauer.maths.qmul.ac.uk/Atlas/lin/L34/L34d1.html}{ATLAS of Group Representations}.
In each case the group generated by the pair has order $80640$,
equals its derived group and has cyclic centre
$\langle z\rangle$ of order $4$. To determine the quotient compute a
presentation in these generators using \texttt{Isomorphism\-Fp\-Group\-By\-Generators} in GAP~\cite{GAP}. In the action of $\mathrm{SL}_3(4)$
on the $21$ lines take the transvection $1+e_{12}$ and consider
elements $s$ of order $4$ with $(1+e_{12})s^{-1}$ of order $7$.
In both cases one such pair satisfies the relators and generates the group of
order $20160$ on the lines. Hence the central quotient is $\mathrm{PSL}_3(4)$.

Conjugate the two generators on the lines by the projective image of
$\operatorname{diag}(\omega,1,1)$, where $\omega$ generates
$\mathbb{F}_4^\times$. Pair the original generators with lifts of
these new images in the direct square. In each case the subgroup
generated by the two pairs has derived group of order $16\cdot20160$. The subgroup is a central
extension of the graph of the diagonal automorphism. Its derived
group is the image of the universal cover since this image is
perfect and generates the subgroup together with the central kernel. Thus the two maps on the
multiplier are jointly onto $C_4^2$ and have distinct kernels
even after reduction to $C_2$. Since the diagonal automorphism
has order $3$, its orbits on these kernels have size $3$.
The two groups with centre of order $4$ have different numbers of
$3$-regular classes, as computed below. The $2$-part $C_4^2$ of the
multiplier, as given in the same ATLAS entry, has precisely six cyclic quotients of order $4$ and three
of order $2$, counted by kernels. This exhausts the possibilities.
The double cover is obtained by factoring out $\langle z^2\rangle$
in the first example.

Write $Z=\Zent(G)$ and $N=\Norm_G(D)$. In both permutation groups
$|D|=9$, $D$ is elementary abelian, $|N|=288$ and
$\Cent_G(u)=DZ$ for each $1\ne u\in D$. A Sylow $2$-subgroup of $N$
modulo $Z$ has order $8$ with six elements of order $4$ and one
involution. It follows that $N/DZ\simeq Q_8$ acts regularly on
$D-\{1\}$. In the double cover the normaliser has order $144$ and the same quotient by $DZ$. Indeed a Sylow $3$-subgroup is unique in its product with $Z$, and conjugates of $u$ differing from $u$ by a central $2$-element coincide. Distinct Sylow $3$-subgroups intersect trivially.
Fix a character $\lambda$ of $Z$ and let $e_\lambda$ be its
idempotent in $kZ$. Then $k\Cent_G(u)e_\lambda$ is local.
Thus the Brauer image at $\langle u\rangle$ of a block with
central character $\lambda$ is $0$ or $e_\lambda$.
A nonzero image gives the same image at $D$ by transitivity.
Since the sum of the Brauer images at $D$ of the blocks with
central character $\lambda$ is $e_\lambda$, exactly one of
them has positive defect and it has full defect. In $N$
the same argument applies and every block has positive defect,
since $D$ is a nontrivial normal $3$-subgroup.

In Mackey's formula for restriction after induction, the terms for double cosets other than $N$ factor
through intersections of order prime to $3$ and are projective bimodules. In the
reverse composite the permutation module on $G/N$ is the trivial
module plus a projective module, since $D$ fixes one point
and all other stabilisers in $D$ are trivial. Inducing from the diagonal gives the corresponding regular
and projective bimodules. The same $e_\lambda$ acts on both sides. The omitted
blocks of defect $0$ contribute only projective bimodules, by
one-sided projectivity and separability there. This gives the stated
stable equivalence.

For the module calculations let $w$ be the generator \texttt{Z(9)} of $\mathbb{F}_9^\times$ in GAP~\cite{GAP}. In the
permutation representations of degrees $224$ and $480$ of the first
group, $z$ has only orbits of length $4$. Take its eigenspaces for
$w^2$ and $-1$. For one representative $r$ of each orbit of $\langle z\rangle$ the basis vector is
$\sum_{h=0}^3\lambda^{-h}[r^{z^h}]$ for eigenvalue $\lambda$.
Take composition factors, also using the tensor square of a
factor of dimension $8$ at $w^2$ to obtain a factor of dimension $6$ at $-1$.
For the second group use the five pairs of matrices over $\mathbb{F}_9$
listed as $4,16,28a,28b,60$ in the same ATLAS list, applying the Frobenius automorphism of the coefficient field where
necessary to obtain the common scalar $w^2$. The Frobenius
automorphism also gives the scalar for the other faithful central character. Use left modules by letting $g$ act on each vector on the right by the matrix of $g^{-1}$. This inverts the central character.

For each module verify the relations and the central character.
For the matrices $A,B$ of the two generators on a module of dimension $d$,
consider the $81$ matrices $I+sB+tAB$ with $s,t\in\mathbb{F}_9$.
In each case one of them has rank $d-1$. Its adjugate belongs
to the algebra generated by $A,B$ by the Cayley--Hamilton theorem
and has rank $1$. Starting with the left kernel of the matrix of rank $d-1$ in $\mathbb{F}_9^{1\times d}$, successively add its images under right multiplication by $A,B$ until the span is the full space. Starting with the right kernel in $\mathbb{F}_9^{d\times1}$ and multiplying on the left gives the full space as well. These kernels are the respective images of the adjugate. Its left and right multiples
therefore span the full matrix algebra, proving absolute simplicity. Use the
five modules for each cover in the table and one further module of degree $36$ for
the double cover.

For restriction let $d_1,d_2$ be a basis of $D$ and set $L=(d_1-1)^2(d_2-1)^2$.
On a module $M$ average a $k$-linear section of $M\to ML$, $v\mapsto vL$, over a Sylow
$2$-subgroup of $N$. Its image generates a free $kD$-module of
rank $\dim ML$, since the map from the free module is injective on
its essential socle. This is a projective $kN$-summand. The quotient
is killed by $L$ and has no projective summand. In the order of the
table, the ranks of the free summands removed are
\[
 (0,1,1,2,2),\qquad(0,0,2,2,4),\qquad(0,0,3,3,6).
\]
For degree $36$ the rank is $4$. On the quotient iterate
$W\mapsto W(d_1-1)+W(d_2-1)$, since the augmentation ideal of
$D$ generates the radical. Compare the scalars on the one-dimensional
layers. For each group choose two generators of orders $8,4$ of a Sylow
$2$-subgroup of the normaliser in the cover with centre of order $4$.
For the double cover use the images of these generators from $4_1$.
Among the generating pairs with these orders there is a choice for
which the exponents to base $w$ before inversion are
\[
\begin{array}{c|cccc}
 &\chi&\psi&\alpha&\beta\\ \hline
 2&(2,0)&(6,0)&(6,4)&(2,4)\\
 4_1&(7,4)&(3,4)&-&-\\
 4_2&(1,4)&(5,4)&(5,0)&(1,0)
\end{array}
\]
To check this, enumerate the $128$ ordered generating pairs of these
orders in each subgroup of order $32$. Compare their actions on all
the one-dimensional layers, allowing permutations of modules of the same
degree. For $4_1$ use the same pair also on the modules of the double
cover. For each cover of degree $4$ there are eight pairs giving the indicated exponents. Only the equalities and inequalities
of the linear characters are needed. A linear character extends the central
character and hence gives the twist to $k[D\rtimes Q_8]$. On the
layers of dimension $2$ in $U_{xy}$ the matrices of the complement
do not commute. Thus these layers are isomorphic to the unique simple
module of dimension $2$. The two modules of degree $8$ have
a simple socle $\chi$ and a simple head $\psi$, respectively. The
first embeds in the injective hull of $\chi$, of dimension $9$ and
head $\chi$, and so is its radical. The second is a quotient of
the projective cover of $\psi$, of dimension $9$, by its socle.
This gives the two stated syzygies.

The following calculation verifies completeness and gives the Cartan entries directly from
the permutations, using their $3$-regular conjugacy classes.
In the two actions of degree $224$,
the numbers of cycles of lengths $1,2,4$ for multiplication by $z$ on the $3$-regular classes
are $(2,2,5)$ and $(2,1,6)$ respectively. The irreducible
Brauer characters form a basis on these classes. Fix a fourth root
of unity $\lambda$ of order $m$. The number of simple modules on
which $z$ acts as $\lambda$ equals the number of cycles whose length
is divisible by $m$. The three counts in table order are $7,5,6$.
For the double cover take the modules of the first permutation
group on which $z$ acts as $-1$. Equivalently, work in the
quotient by $\langle z^2\rangle$ with the image of $z$ acting as $-1$.
For the modules just constructed, including that of degree $36$, form the matrix
\[
  H_{ij}=|G|^{-1}\sum_{g\in G_{3'}}\varphi_i(g)\overline{\varphi_j(g)}
\]
using the lifts of the eigenvalues of the representing matrices.
In all three cases $\det H=1/9$. In particular the modules
are pairwise nonisomorphic. In the last case the submatrix of $H^{-1}$
at $16,60$ is the matrix in the statement.

For the full list of simple modules with the given central
character, the matrix of these scalar products is the inverse
Cartan matrix by orthogonality of the projective characters against the irreducible Brauer characters.
The determinant of the full Cartan matrix is $9$. Indeed the order of the stable
Grothendieck group is the absolute value of this determinant, preserved
by the stable equivalence, and factors of defect $0$ contribute $1$.
Locally $kD$ as a $Q_8$-module is the trivial plus the regular
module. Thus the local Cartan matrix is $I_5+vv^{\mathrm{t}}$ with
$v=(1,1,1,1,2)^{\mathrm{t}}$. By the identity for complementary minors, the principal
minor of the Cartan matrix on the omitted simple modules equals $9\det H=1$.
There is at most one omitted simple module. If there is one, then its
diagonal entry in the Cartan matrix is $1$, so it is projective by symmetry. Thus the nonprojective
modules in the list are exactly the simple modules of the block
of positive defect, whose Cartan entries are given by $H^{-1}$.
\end{proof}

The next step uses the following consequence of the construction of Hu and Xi
for lifting stable equivalences. Use left modules and opposite
endomorphism algebras.

\begin{lem}\label{lem:jacorner}
Let $D,L$ be basic nonsemisimple indecomposable symmetric $k$-algebras and let $\Phi$ be a stable equivalence of Morita type from $D$ to $L$. Let $e,f$ be idempotents of $D,L$ such that $\Phi$ induces a bijection between the sets of isomorphism classes of simple modules annihilated by $e$ and $f$, respectively, in the stable categories. Write $D_0=eDe$, $L_0=fLf$ and suppose these algebras are indecomposable and nonsemisimple. Let $\Phi_0$ be the induced stable equivalence of Morita type from $D_0$ to $L_0$.
Let $\mathcal{F}$ be a family of semilinear exact self-equivalences of $L\text{-}\mathrm{mod}$ preserving $Lf$ up to isomorphism. These functors induce self-equivalences of $L_0\text{-}\mathrm{mod}$ via $\add(Lf)$. Suppose that the images under $\Phi_0$ of the simple $D_0$-modules lift to a simple-minded collection over $L_0$ invariant under these functors. Then the images under $\Phi$ of the simple $D$-modules lift to a simple-minded collection over $L$ invariant under $\mathcal{F}$.
\end{lem}
\begin{proof}
Use~\cite[Lemma~3.4]{ar14127301} for $\Phi_0$. All semisimple quotients here are separable and the idempotents are Nakayama-stable by symmetry. By Lemma~\ref{lem:recognition} there is a standard derived equivalence $W$ from $D_0$ to $L_0$ inducing $\Phi_0$ and sending simples to the given collection. The complex $W(D_0)$ is invariant. Indeed, the heart is the extension closure of the collection and its basic projective generator is intrinsic.

Apply~\cite[Proposition~4.5 and its proof, pp.~85--87]{ar14127301} to the stable equivalence $\Phi_0^{-1}$ induced by $W^{-1}$. This gives a standard derived equivalence $V$ from an algebra $L'$ to $L$. Its stable functor $\Psi$ gives a bijection between the sets of simple modules annihilated by the corresponding idempotents. The composite $\Phi_0^{-1}\Psi_0$ on the idempotent subalgebras lifts to a Morita equivalence. Thus by the commutative diagrams in~\cite[Lemma~3.4 and Proposition~4.5(2)--(3)]{ar14127301} the result of~\cite[Proposition~3.5]{ar14127301} applies to $\Phi^{-1}\Psi$. This composite sends simple modules to simple modules in the stable categories. Hence the images under $V$ of the simple $L'$-modules have the required stable classes.

It remains to prove invariance of this set of images. In the proof of~\cite[Proposition~4.5]{ar14127301} the tilting complex on $L_0$ is $W(D_0)[h]$ for $h>0$ sufficiently large that all its terms are in nonpositive degrees. Lift it to a complex $Q$ in $\add(Lf)$ by a quasi-inverse to $f(-)\colon\add(Lf)\to L_0\text{-}\mathrm{proj}$. It is invariant by the definition of the induced self-equivalences. In~\cite[Proposition~4.1 and Lemma~4.2]{ar14127301}, if $Q$ is supported on $[-n,0]$, start at $R_n=L[n]$ and take triangles
\[
               R_{i-1}\longrightarrow Q_i\longrightarrow R_i
                           \longrightarrow R_{i-1}[1]
\]
with minimal right $\add(Q)$-approximations in the homotopy category. The regular module is invariant since $L$ is basic. Uniqueness of minimal approximations up to isomorphism gives invariance of $Q\oplus R_0$ and of its summand $Q$. Thus in the intermediate heart the regular module and the selected summand are preserved with their multiplicities. The shift in~\cite[Propositions~4.3, 4.5 and Lemma~4.4]{ar14127301} uses the dual construction with minimal left approximations by the corresponding projectives shifted by $[-h]$. After transport to the derived category of modules over the intermediate algebra, each self-equivalence acts up to isomorphism by an exact functor applied term by term. Indeed the transported functor is standard up to the action on $k$ and preserves the category of modules. Its complex of bimodules has cohomology only in degree $0$, as one sees by evaluation on the regular module. The second construction therefore gives an invariant heart. Its simple objects form the required collection.
\end{proof}

\begin{lemma}\label{ta:three}
Let $p=3$ and let $G$ be $2.\mathrm{PSL}_3(4)$ or
$4_i.\mathrm{PSL}_3(4)$ for $i\in\{1,2\}$.
Let $b$ be a faithful block of full defect, with defect group $D$.
Then the images of the simple modules under restriction and projection to the Brauer
correspondent in the stable category lift to a simple-minded collection invariant under
$\mathcal{A}(G,b,D)$. Moreover, $b$ satisfies \eqref{eq:brauercompat}.
\end{lemma}
\begin{proof}
Write $N=\Norm_G(D)$ and let $b'$ be the Brauer correspondent.
The aim is to lift the stable equivalence of Lemma~\ref{ta:finite} given by
restriction and projection. Use left modules and opposite
endomorphism algebras. Each pair in $\mathcal{A}(G,b,D)$ acts on
the two blocks by semilinear equivalences commuting with restriction
and projection, since the Brauer map commutes with both actions.
Take this action before twisting by the linear character which gives the isomorphism of the local
block with $k[D\rtimes Q_8]$. Transporting the action across the twist
may introduce another linear character. In particular use
the dimensions and the heads and socles of the restrictions after removal of projective
summands to determine the permutations of the simple modules.
Neither component of a pair need fix the central character separately.

After removing the linear twist, let $V$ be the natural
$Q_8$-module of dimension $2$. As $Q_8$-modules the cohomology
groups of $D$ in degrees $1$ and $2$ are $V$ and $\mathbf1\oplus V$,
respectively. In fact, the determinant is trivial and the cohomology
in degree $2$ is the sum of the exterior square and the image of the Bockstein
homomorphism. Taking $Q_8$-invariants shows that $\operatorname{Ext}^1$
between linear modules vanishes, as does $\operatorname{Ext}^2$
between distinct linear modules. In either direction $\operatorname{Ext}^1$
between a linear module and $V_0$ is one-dimensional. It follows that the module
$U_{xy}$ is unique. Indeed, let $0\to V_0\to J\to x\to0$ be the
nonsplit extension. Since $\operatorname{Ext}^i(x,y)=0$ for $i=1,2$,
restriction gives an isomorphism
$\operatorname{Ext}^1(J,y)\to\operatorname{Ext}^1(V_0,y)$. The
nonzero classes on the right give isomorphic middle terms on the left.

For both covers with centre of order $4$ take the following simple-minded collection
in the bounded derived category of the local block.
\[
          \chi[-1],\quad\psi[1],\quad\alpha,\quad\beta,\quad
          U_{\chi\psi}.
\]
For $x=\chi,y=\psi$ the connecting map from $\operatorname{End}(x)$
to $\operatorname{Ext}^1(x,V_0)$ is an isomorphism. Thus
$\operatorname{Ext}^1(x,J)=0$, whence $\operatorname{Ext}^1(x,U_{xy})=0$.
Similarly the extension of $J$ by $y$ gives an isomorphism
$\operatorname{End}(y)\to\operatorname{Ext}^1(J,y)$ and hence
$\operatorname{Ext}^1(U_{xy},y)=0$. The head and socle give
$\operatorname{Hom}(x,U_{xy})=\operatorname{Hom}(U_{xy},y)=0$,
and $U_{xy}$ has only scalar endomorphisms since its head occurs
once. For the two shifted objects the remaining vanishings follow
from $\operatorname{Ext}^1(x,y)=\operatorname{Ext}^2(x,y)=0$.
For $\alpha,\beta$ they follow from the head and socle of $U_{xy}$
and the vanishing of $\operatorname{Ext}^1$ between linear modules.
The two extensions
recover $V_0$ and prove generation. The collection is invariant.
In fact, the simple $kGb$-module of degree $40$ or $4$ is unique
in its block. Its restriction determines the isomorphism class of
$U_{\chi\psi}$ and hence both its head and socle. Indeed the
stable class determines the representative without projective
summands. Thus $\chi,\psi$ are individually fixed, $\alpha,\beta$
may be permuted and $V_0$ is fixed by its dimension.

For the double cover take instead
\[
  \alpha,\quad\beta,\quad V_0,\quad K_\chi[1],\quad K_\psi[1],
  \qquad K_x=\Omega U_{xy},\quad \{x,y\}=\{\chi,\psi\}.
\]
The projective cover $P_x$ has socle $x$ and its multiplicities
are given by the local Cartan matrix above. Thus $K_x$ has socle
$x$ and constituents $x,V_0,\alpha,\beta$ once each. This proves
that the two $K_x$ have scalar endomorphisms and no maps between
them. For $C=\alpha,\beta,V_0$ one has
$\operatorname{Hom}(C,K_x)=0$ and
$\operatorname{Ext}^1(C,K_x)=\underline{\operatorname{Hom}}(C,U_{xy})=0$.
These are precisely the other required vanishings. The factors of
$K_x/x$ are already present, so $x$ is recovered as well. This
collection is invariant. Indeed the pairs of simple modules of
degrees $10$ and $22$ determine the unordered pairs
$\{\alpha,\beta\}$ and $\{\chi,\psi\}$, respectively. In degree $22$ take
the heads of the two restrictions without projective summands.
Projective covers are unique up to isomorphism. The last two
objects give the required stable classes since $[1]$ induces
$\Omega^{-1}$.

By Koenig and Yang~\cite[Theorem~6.1]{KY14}, each collection determines
a basic silting complex, dual to the collection in the sense of
\cite[Lemma~5.3(a)]{KY14}. By symmetry this is a tilting complex. The corresponding heart is invariant
since the simple objects are permuted. Let $B$ be the basic algebra
of $kGb$. Let $L$ be a basic algebra whose module category is the heart just obtained for the local block.
Composing restriction with the standard equivalence to $\Db(L\text{-mod})$
gives a stable equivalence of Morita type, by the argument in the proof of Lemma~\ref{spthree:kernel} for bimodules over symmetric algebras. Let $e,f$ be the
sums of the primitive idempotents of $B,L$ corresponding to the
simple modules remaining on each side after removing the pairs given by the underlined degrees and their restrictions in Lemma~\ref{ta:finite}.
For $e$ the degrees before passage to the basic algebra are $6$ for the double cover, $24,24$ for $4_1$ and $16,60$ for $4_2$. For $f$ the corresponding sets of objects in the heart are $\{V_0\}$, $\{\alpha,\beta\}$ and $\{\chi[-1],\psi[1]\}$, respectively. The composite sends the simple modules
annihilated by $e$ to simple modules annihilated by $f$ and the
inverse has the corresponding property with $e,f$ interchanged. The correspondence here is in the stable categories.
The corner algebras are symmetric and have no semisimple summands,
since the nonzero composite from each selected projective through its head and socle
back to itself is still a noninvertible endomorphism in the corresponding corner. The semisimple quotients are
separable since $k$ is algebraically closed. By Hu and Xi~\cite[Lemma~3.4]{ar14127301} there is an induced stable equivalence $\phi$ of Morita type
from $eBe$ to $fLf$. The aim is to construct a standard lift of $\phi^{-1}$
with invariant basic tilting complex over $fLf$.

For the double cover the corner $eBe$ has dimension $3$ by the
same calculation with the inverse of the Gram matrix, at degree $6$. A symmetric local
algebra of dimension $3$ is $k[t]/(t^3)$, since the radical of
dimension $2$ cannot equal the socle and so has one generator.
The corner $fLf$ also has one simple and just two nonprojective
indecomposables by stable equivalence. Its radical modulo its square
must have dimension $1$, since otherwise there are infinitely many
modules of length $2$. Thus it too is $k[t]/(t^3)$.

For $4_1$ the two projectives of the heart corresponding to $f$ are $P_\alpha,P_\beta$.
Their Hom spaces to the shifts of the collection give the
corresponding dual basis. These dimensions determine a projective
of the new heart, as one sees by taking a minimal complex of
projectives in that heart. Thus $fLf$ has Cartan matrix
$\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$.
Each projective is uniserial of length $3$ by symmetry. In these
first two cases the images under $\phi$ of the simple $eBe$-modules, with
projective summands removed, are either all simple or all of length $2$. For two vertices,
a module of length $2$ has nonzero stable homomorphisms from its socle and
to its head, which are different simples, so the two images cannot have different lengths.
After applying one syzygy if necessary, the equivalence sends simple
modules to simple modules in the stable category. Taking bimodules without projective summands in both directions gives a Morita equivalence by Hu and Xi~\cite[Proposition~3.3]{ar14127301}. The lift of the inverse between the corner
algebras therefore requires at most a common shift.

For $4_2$ the two indecomposable projectives of the new heart corresponding to $f$ are represented by
\[
       (P_{V_0}\to P_\chi)^{0,1},\qquad
       (P_\psi\to P_{V_0})^{-1,0}.
\]
Take the maps to represent the indicated arrows modulo the square of the
radical. On applying $\operatorname{Hom}(-,U_{\chi\psi})$ each
induces an isomorphism between one-dimensional spaces by the
nonsplit extensions. The remaining Hom spaces in the duality calculation follow from the terms of the complexes.
The classes of the two complexes are
$[P_{V_0}]-[P_\chi]$ and $[P_{V_0}]-[P_\psi]$.
The Euler pairing on these classes gives the Cartan matrix
$\left(\begin{smallmatrix}3&2\\2&3\end{smallmatrix}\right)$ of
$fLf$. Both projectives are individually fixed.

To lift $\phi^{-1}$, let $P,Q$ be the projective modules of $eBe$
for the simple modules of degrees $16,60$, respectively, and take
\[
                  P\ \oplus\ (Q\longrightarrow P)^{-1,0}.
\]
This is the mutation at $Q$, as a nonzero map gives a minimal
left approximation. The approximation property implies that the complex
has no maps to its positive shifts. By symmetry the same holds for negative shifts.
The cone recovers $Q$ up to shift and hence gives generation. The new algebra has Cartan matrix
$\left(\begin{smallmatrix}3&2\\2&3\end{smallmatrix}\right)$.
The radical of $\End(P)$ acts nontrivially on the space of maps
from $P$ to $(Q\to P)^{-1,0}$. Indeed this space is
$\operatorname{End}(P)$ modulo the maps through $Q$,
which form the one-dimensional socle by the symmetrising pairing.

Write $C$ for either algebra with this Cartan matrix.
Let $u,v$ be its primitive idempotents and let $x,y$ generate the
radicals of $uCu,vCv$, respectively, with $x^3=y^3=0$.
If either radical acts nontrivially on $uCv$ or $vCu$, interchange $u,v$ if necessary and use the duality between $uCv$ and $vCu$ to take $p\in uCv$ with $xp\ne0$. Choose $q\in vCu$
with $xpq\ne0$ by symmetry. Then $pq$ has
nonzero $x$-coefficient. As $x^2$ annihilates the
space $uCv$ of dimension $2$, $pqp\ne0$. Thus $py\ne0$ and $qp$ has nonzero
$y$-coefficient since $y^2$ also annihilates $uCv$. Consequently
both $x,y$ belong to the square
of the radical of $C$. On each of $uCv,vCu$ the two commuting
nilpotent actions have a common one-dimensional image, by duality
and dimension $2$. Thus the quiver is an oriented cycle on two
vertices and the algebra is a symmetric Nakayama algebra of Loewy
length $5$. If both radicals annihilate $uCv$ and $vCu$,
then there are parallel arrows and infinitely many indecomposable
modules of length $2$. For the algebra obtained by mutation the first case applies, so it is a Nakayama algebra.
So is $fLf$, since the derived and stable equivalences here preserve
finiteness of the number of nonprojective indecomposable modules.

Compose $\phi^{-1}$ with the stable functor of this mutation.
Between the two Nakayama algebras the images of the simples must
have length $1$ or $4$. Indeed the numbers of indecomposable
modules admitting a nonzero stable homomorphism from a module of length $1,2,3,4$
are respectively $4,6,6,4$. To see this, for a target module of length $j$ a
generator of a module of length $i$ can be sent to a radical layer
at depth $d$ isomorphic to the head of the source, where
$\max(0,j-i)\le d<\min(j,5-i)$. The lower bound means that
the $i$th power of the radical kills the image. A map into layer $d$
lifts through the projective cover exactly when $d\ge5-i$, since
the $i$th power of the radical must also kill the lift. Count both possible heads of the target
for $1\le j\le4$. Different lengths are again excluded by the maps
to the head and from the socle. After at most one syzygy the
composite therefore lifts to a Morita equivalence by~\cite[Proposition~3.3]{ar14127301}. Undoing the
mutation gives the desired lift of $\phi^{-1}$. Indeed the map from $P$ to $(Q\to P)^{-1,0}$ given by the identity in degree $0$ generates the space of maps as an $\End(P)$-module. It is a minimal right approximation by sums of $P$, and its cone shifted by $-1$ recovers $Q$. Up to a common shift and Morita equivalence this gives the basic tilting complex over $fLf$. It is invariant since the two projectives are individually fixed and minimal approximations are unique up to isomorphism.

In each case $fLf$ is an indecomposable Nakayama algebra.
Its stable category is indecomposable as a triangulated category.
Indeed every nonprojective indecomposable maps stably onto its
simple top, since a lift through the projective cover would be
a split surjection. In the case of two vertices the nonsplit
first extensions connect the simples. Hence $eBe$ is also
indecomposable by the stable equivalence and the absence of
semisimple summands.

The first heart is invariant under $\mathcal{A}(G,b,D)$, and the
resulting semilinear self-equivalences of $L\text{-mod}$ preserve
$Lf$ up to isomorphism by the choice of $f$. Let $W$ be the
inverse of the standard lift of $\phi^{-1}$ just constructed.
It induces $\phi$ from $eBe$ to $fLf$, and $W(eBe)$ is the
invariant basic tilting complex over $fLf$. The heart of $W$ is
determined by vanishing of morphisms from this complex to all
nonzero shifts. Thus its simple objects give an invariant
simple-minded collection lifting the images under $\phi$.
Apply Lemma~\ref{lem:jacorner} to $B,L$ and the stable equivalence
obtained from restriction. The resulting collection over $L$,
transported back to the local block by the equivalence defining
the first heart, proves the first assertion.

Fix an extension $A$ as in~\eqref{eq:brauercompat}. In particular
the collection is invariant under simultaneous conjugation by
$\Norm_A(D)$, as is the restriction bimodule $b'kGb$.
Apply Lemma~\ref{spthree:kernel} to the opposite algebras of
$kGb$ and $kNb'$, since the modules here are left modules. Both are indecomposable
nonsemisimple symmetric algebras. This gives an invariant two-sided
tilting complex stably isomorphic as a bimodule to $b'kGb$.
Its inverse is invariant and stably isomorphic to $bkGb'$ by
the symmetrising form of $kG$. Lemma~\ref{ta:stable} proves the
second assertion.
\end{proof}

\begin{theorem}\label{ta:main}
Let $G$ be quasisimple and let $b$ be a block as in \eqref{eq:sector}. Suppose that $G/\Zent(G)$ is isomorphic to $\mathrm{PSL}_n(q)$ or $\mathrm{PSU}_n(q)$. Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{theorem}
\begin{proof}
By Proposition~\ref{ta:special} it remains to consider the exceptional part of the Schur multiplier for the condition in~\cite[(1.1)]{GradedReduction}. In the following table the last column gives the primes for which the exceptional part has a nontrivial quotient of order prime to $p$ and $p^2$ divides the order of the simple quotient.
For the list of groups see Hiss--Husen--Magaard
\cite[Chapter~5, Table~1]{ar12116350}. For the noncyclic
multipliers see the ATLAS of Group Representations entries for
\href{https://brauer.maths.qmul.ac.uk/Atlas/lin/L34/L34.html}{$\mathrm{PSL}_3(4)$},
\href{https://brauer.maths.qmul.ac.uk/Atlas/clas/U43/U43.html}{$\mathrm{PSU}_4(3)$}
and \href{https://brauer.maths.qmul.ac.uk/Atlas/clas/U62/}{$\mathrm{PSU}_6(2)$}.
Applying \texttt{Abelian\-Invariants\-Multiplier} in GAP~\cite{GAP} to the
first six groups in their natural permutation representations gives
$(2),(2,3),(2),(3,4,4),(2),(2)$, respectively.
\[
\begin{array}{c|cc|c}
  &\text{scalar centre}&\text{exceptional part}&p\\ \hline
 \mathrm{PSL}_2(4)&1&C_2&--\\
 \mathrm{PSL}_2(9)&C_2&C_3&2\\
 \mathrm{PSL}_3(2)&1&C_2&--\\
 \mathrm{PSL}_3(4)&C_3&C_4^2&3\\
 \mathrm{PSL}_4(2)&1&C_2&3\\
 \mathrm{PSU}_4(2)&1&C_2&3\\
 \mathrm{PSU}_4(3)&C_4&C_3^2&2\\
 \mathrm{PSU}_6(2)&C_3&C_2^2&3
\end{array}
\]
For each prime in the last column, the scalar centre of the special group has trivial $p'$-part. Thus the faithful linear character of the centre of a group in \eqref{eq:sector} kills the scalar part when inflated to the universal cover. Use Proposition~\ref{prop:cyclicdef} for cyclic defect. For alternating simple quotients apply Proposition~\ref{alt:main}. In particular for $2.\mathfrak{A}_8$ at $3$ one uses the spin block of core $(2)$ and weight $2$ in \eqref{alt:parity}. The lift of a transposition on the two unused letters induces the required automorphism even when its square is central and nontrivial. For $\mathrm{PSL}_3(4)$ the possible additional covers with cyclic centre are the three groups of Lemma~\ref{ta:finite}. Their Sylow $3$-subgroups have order $9$, and the assertion follows from Lemma~\ref{ta:three}.

For the last three unitary groups take the universal central
extension $U$ with centre $Z$. For each nontrivial linear character
$\lambda$ of $Z$ of order prime to $p$ use $U/\ker\lambda$.
This accounts for every faithful linear character of the centre in question. In the following
table $a=v_p(|Z|)$, $h$ counts these characters, and the last column
lists the defects of all blocks of defect greater than $1$ for each
such character in the quotient.
\[
\begin{array}{c|rrr|l}
 \text{table of }U&p&a&h&\text{defects}\\ \hline
 \texttt{2.U4(2)}&3&0&1&4\\
 \texttt{(3\string^2x4).U4(3)}&2&2&8&7\\
 \texttt{(2\string^2x3).U6(2)}&3&1&3&6
\end{array}
\]
For a given $\lambda$ the ordinary irreducible characters of $U$
lying over $\lambda$ are precisely the inflations of those of the
quotient with the corresponding central character. To obtain the
bijection on blocks, first project to the trivial character of
the $p'$-part of $\ker\lambda$ and then use the block correspondence
for the central $p$-quotient. Since $\ker\lambda$ contains a Sylow
$p$-subgroup of $Z$, each defect group order is divided by $p^a$.
In GAP~\cite{GAP} with CTblLib~\cite{CTblLib} use \texttt{PrimeBlocks} and compute $\lambda$ by dividing the restriction
of each ordinary irreducible character to $Z$ by its degree. For each
nontrivial $\lambda$ of order prime to $p$ take the distinct blocks
of these characters and subtract $a$ from each block defect.

All the defects in the table correspond to full defect. The Sylow subgroups
map isomorphically to Sylow subgroups of the simple group since the
remaining centre has order prime to $p$. In $\mathrm{PSU}_4(3)$ the
image of the copy of $\mathrm{SU}_2(3)$ on two coordinates still
has a quaternion Sylow $2$-subgroup. In $\mathrm{SU}_4(2)$ and
$\mathrm{SU}_6(2)$ let $u$ generate $\mathbb{F}_4^\times$. The diagonal
matrix with entries $u,u^{-1},1,\ldots,1$ and the permutation matrix
of $(1,2,3)$ generate a $3$-group and do not commute even modulo scalars.
Thus all the defect groups in the table are nonabelian.

\end{proof}

\section{Types \texorpdfstring{$\mathsf{B}$ and $\mathsf{C}$}{B and C}}\label{bcnew:section}\label{gr:11}

Let $q=r^f$ with $r$ prime, and let $G$ be a quasisimple group whose simple quotient has type $\mathsf{B}_n$ or $\mathsf{C}_n$ over $\mathbb{F}_q$, where $n\ge2$. For $(n,q)=(2,2)$ take the simple derived group. Use the notation $k,b,D,b'$ and $A$ of Section~\ref{sec:introduction}. For odd $p$ and $q$ the induction includes both central characters of the simply connected group $\mathrm{Spin}_{2n+1}(q)$ or $\mathrm{Sp}_{2n}(q)$, respectively. Any automorphism stabilising $b$ can be composed with an inner automorphism of $G$ so that the composite stabilises $D$. Any two such choices differ by conjugation by an element of $\Norm_G(D)$, so twisting both actions on a complex of
$(kGb,k\Norm_G(D)b')$-bimodules gives isomorphic complexes for the two choices.

\subsection{The blocks and their Brauer correspondents}\label{bcnew:inputs}\label{gr:11.1}

Suppose first that $p$ is odd and $p\nmid q$. Let
\[
 d=\operatorname{ord}_p(q),\quad h=\operatorname{ord}_p(q^2),
 \quad m=2h,\quad L=(q^{2h}-1)_p,\quad
 W_j=C_m^j\rtimes\mathfrak{S}_j,\quad K_j=C_L^j\rtimes W_j .
\]
Here $C_m=\langle q,-1\rangle$ in $(\mathbb{Z}/L)^\times$, where the order of $q$ modulo $L$ is $d$. Indeed $d=h$ or $2h$.
In the former case $q^h\equiv1\bmod p$, so $L$ divides $q^h-1$.
In either case $q^d\equiv1\bmod L$. If $d=2h$, then $q^h$
is the unique element of order $2$ modulo $L$, whereas if
$d=h$, then $h$ is odd. In particular $m\mid p-1$. Consider the orbits under the $q$-power map and inversion of the nontrivial weights of the abelian defect group in the natural representation. For a spin group first map to the special orthogonal group. The cyclic factor of $W_j$ acts by powers on the corresponding cyclic factor of the defect group. Write $\varepsilon_j$ for the character which is $-1$ on each cyclic generator and $1$ on permutations. For $j=0$ both groups are trivial.

Part (i) also applies at $p=2$ for cyclic defect groups and inertial blocks. In (ii) and (iii) work with one block at a time. A complex is invariant if all the automorphisms in question preserve its isomorphism class in the derived category of bimodules. On $K_j$ the field automorphism $F_{r^i}$ acts, up to inner automorphisms, by the $r^i$-th power map on $C_L^j$ and the identity on $W_j$. Consider only field automorphisms of order prime to $p$ on the group of rational points in question.

\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{bcnew:small} For blocks with cyclic defect groups apply Proposition~\ref{prop:cyclicdef}. Use \eqref{eq:brauercompat} for inertial blocks with abelian defect groups and for the blocks of type $\mathsf{A}$ in \eqref{eq:sector}. For a unipotent block of a general linear or full unitary group with abelian defect group in odd nondefining characteristic use a two-sided tilting complex for the block and its Brauer correspondent. For the invariant class take the identity component of the equivalence for the extension by the group generated by the indicated field automorphisms and inverse transpose stabilising the block. This group has order prime to $p$, so Lemma~\ref{ta:torus} and Propositions~\ref{ta:factors} and~\ref{ta:local} apply. Indeed, when $p\mid q-1$,
the only unipotent block of $\mathrm{GL}_n(q)$ is principal
by~\cite[(5D), (5E) and (6A)]{FS82}. Abelian defect then forces $n<p$,
since for $n\ge p$ a $p$-cycle acts nontrivially on a diagonal
$p$-subgroup. Suppose that $K\le G$ are normal in $A$, that $K$ is a direct product of quasisimple groups, that $G/K$ is solvable and that $p\nmid |A:G|$. If the hypothesis of Lemma~\ref{dnew:prod} holds for the central quotients of the factors of $K$, then there is a graded derived equivalence compatible with the Brauer map for every $A$-invariant block of $kG$ with abelian defect group. On factors of defect $0$ take the identity in degree $0$.

\item\label{bcnew:torus} For $\mathbf{G}$ simply connected, $F$ split and $G=\mathbf{G}^F$ quasisimple, let $\mathbf{T}$ be a split maximal torus or a maximal torus of type $-1$ and let $T=\mathbf{T}^F$. If $\Cent_{\mathbf{G}}(D)=\mathbf{T}$ and $D=T_p$, apply Lemma~\ref{bcs:torus}, including the exceptional isogeny in rank $2$ in characteristic $2$. When $p\mid q-1$ with $q$ odd, Proposition~\ref{bcs:quadratic} gives a Morita equivalence by Green correspondence for a block of $\mathrm{Sp}_{2n}(q)$ with abelian defect group if the associated semisimple $p'$-element $s$ satisfies $s^2=1$. Under the same hypotheses on $p,q$, for the spin group and a block with abelian defect apply Proposition~\ref{bcs:spin} when each eigenvalue $\lambda$ of the semisimple $p'$-element for the covering block satisfies $\lambda^2=\pm\xi$, where $\xi$ is the multiplier.

\item\label{bcnew:one} Let $q$ be odd and $0<j<p$. For each unipotent block of weight $j$ of $\mathrm{Sp}_{2a}(q)$, $\mathrm{SO}_{2a+1}(q)$ or either full orthogonal group in even dimension use the two-sided tilting complex of
Proposition~\ref{bo:full} between the block algebra and $kK_j$.
Its class is invariant under the indicated field automorphisms. In the full even orthogonal group, if tensoring with the determinant fixes the block, then the complex also intertwines tensoring with the determinant and tensoring with $\varepsilon_j$. If it interchanges two blocks, then projection onto either gives an isomorphism from the block algebra of the connected group. This case requires invariance under field automorphisms for the connected group. At weight $0$ the block algebra is a matrix algebra.
For $r=2$ use Corollary~\ref{ta:sizes} to replace $2^f$ by $P^f$ for the split adjoint root datum of type $\mathsf{B}$, where $P$ is an odd prime sufficiently close to $2$ in $\mathbb{Z}_p^\times$. The resulting two-sided tilting complexes for the sums of unipotent blocks intertwine the two absolute field automorphisms.
\end{enumerate}

For the type $\mathsf{A}$ factors in \textup{(i)} see Section~\ref{ta:sec}.
The assertion on $K\le G$ follows from Lemmas~\ref{dnew:prod}
and~\ref{dnew:sol}, using \cite[Proposition~3.2]{GradedReduction} for
factors of positive defect. In particular, $p$ may divide the index
of the derived subgroup in a Levi subgroup. For inertial blocks
apply Proposition~\ref{two:inertial}. The change of field
in \textup{(iii)} is discussed in Section~\ref{bcnew:chamber}.

For complexes defined over $\overline{\mathbb{F}}_p$ extend
scalars to $k$. As in the proof of Proposition~\ref{prop:graded},
this preserves blocks, graded centralisers, the Brauer map and the
tensor identities. It also preserves the graded radicals. Indeed,
the radical of the local algebra in degree $1$ extends to a
nilpotent ideal with quotient $k$, and multiplication by elements
of inverse degree determines the graded radical.

For types $\mathsf{B}$ and $\mathsf{C}$ the assertion takes the form of
\cite[(1.1)]{GradedReduction}.

\begin{theorem}\label{bcnew:main}
Let $G$ be a quasisimple group whose simple quotient has type $\mathsf{B}_n$ or $\mathsf{C}_n$ over $\mathbb{F}_q$ with $n\ge2$ (the simple derived group for $(n,q)=(2,2)$), and let $b$ be a block of $kG$ satisfying \eqref{eq:sector}. Then for every finite group $A$ containing $G$ as a normal subgroup of index prime to $p$ and stabilising $b$ there is a graded derived equivalence compatible with the Brauer map as in \eqref{eq:brauercompat}.
\end{theorem}

\subsection{A criterion for the diagonal and field automorphisms}\label{bcnew:mixed}\label{gr:11.2}

For a finite-dimensional algebra $B$ write $\overline{\mathrm{HH}}^*(B)=\mathrm{HH}^*(B)/\sqrt{0}$. For a block with abelian defect group $D$ and inertial quotient $E$, use
\begin{equation}\label{bcnew:hh}
      \overline{\mathrm{HH}}^*(B)\cong
      \big(\mathrm{H}^*(D,k)/\sqrt{0}\big)^E .
\end{equation}
Since $D$ is abelian, all its subgroups are fully centralised and
$D$ acts trivially on them by conjugation. By the extension axiom
every morphism of the block fusion system therefore extends to an
automorphism of $D$ in this system. Hence the block cohomology is $\mathrm{H}^*(D,k)^E$. Taking $E$-invariants is exact. By Linckelmann~\cite[Theorem~1.1 and proof of Lemma~5.1]{LinckHH}, the canonical homomorphism from block cohomology to Hochschild cohomology induces an isomorphism modulo nilpotents, giving \eqref{bcnew:hh}. This isomorphism is natural for group isomorphisms preserving the maximal pair. Indeed such an isomorphism takes the diagonal embedding of $D$, the source idempotent and the adjunction maps defining the normalised transfer to the corresponding ones for the image pair. Any two such idempotents for a fixed maximal pair are conjugate by a unit of the fixed algebra, hence give isomorphic bimodules. For a block and its Brauer correspondent the stabiliser of the
maximal pair in the two groups is the same, namely the stabiliser
of the block of $\Cent_G(D)$ in $\Norm_G(D)$. Hence they have the
same group $E$ and equal traces on each degree in \eqref{bcnew:hh} for simultaneous automorphisms. A separate argument uses the action of a two-sided tilting complex on Hochschild cohomology. Tensoring on the two sides with the complex and its inverse gives isomorphisms between the endomorphism spaces of the regular bimodules in all degrees, compatibly with products and composition of equivalences.

\begin{lemma}\label{bcnew:commute}
Let $b$ be an $A$-invariant block of $kG$ with abelian defect group $D$, where $p$ is odd, $G\lhd A$ and $A/G=T\times C$ with $T,C$ cyclic of $p'$-order and $|T:T^2|=2$. Suppose that $U$ is the inverse image of $T$ and $Z$ is a central $p'$-subgroup of $A$ contained in $U$. Suppose that $|U:GZ|=2$ and that a two-sided tilting complex for $kGb$ and $k\Norm_G(D)b'$ is invariant under $A/G$. Suppose the action of the nonidentity coset of $GZ$ in $U$ is inner on $k\Norm_G(D)b'$, or suppose that the following conditions hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For some linear character of $Z$ extending the central character of $b$ on $Z\cap G$, the corresponding summands of $kUb$ and $k\Norm_U(D)b'$ are single blocks with defect group $D$ and are Brauer correspondents.
\item Tensoring with the nontrivial character $\epsilon$ of $U/GZ$ acts on the block of $k\Norm_U(D)$ in~(a). In some degree of the Hochschild cohomology of this block modulo nilpotent elements the $(-1)$-eigenspace has dimension $1$.
\end{enumerate}
Then there is a graded derived equivalence compatible with the Brauer map for $b$ and $A$ whose identity component is isomorphic to the given complex.
\end{lemma}

\begin{proof}
Since $T$ is cyclic, the obstruction of Lemma~\ref{lem:coherence} vanishes on $T$. By Lemma~\ref{lem:character} a lift compatible with the Brauer map exists. Two choices of isomorphisms satisfying the multiplication rule in Lemma~\ref{lem:coherence} differ, up to isomorphism, by a linear character of $T$. In fact they differ by a cocycle in $\Zent(kGb)^\times$ and $1+J(\Zent(kGb))$ has vanishing positive cohomology by the radical filtration. For two lifts compatible with the Brauer map this character is trivial on the degrees containing units commuting with the identity component. This includes $T^2$, represented by elements of $Z$. If the nonidentity coset of $GZ$ in $U$ acts by an inner automorphism on $k\Norm_G(D)b'$, then the graded Brauer isomorphism gives such units in every degree of $T$. Conjugation by a representative of a generator of $C$ normalising
$D$ preserves compatibility with the Brauer map by equivariance and
fixes all the degrees. Thus in this case it preserves the isomorphism
class of the chosen lift.

Otherwise the only possible change is tensoring on one side with $\epsilon$. To restrict the equivalence to the blocks in~(a), it suffices to show that the two actions of each $z\in Z$ on the lifted complex agree. In fact $\phi_X(zb)(zb')^{-1}$ belongs to the centre of
$k\Norm_G(D)b'$, where $X$ denotes the graded complex.
It has residue $1$ by compatibility with the Brauer map, since $\Br_D(zb)=zb'$. Since $zb'$ is central this ratio has $p'$-order and so is $1$.
Consequently each character idempotent for $Z$ has the same
action on both sides, by the defining property of $\phi_X$.
This equality holds on cohomology in every degree of the grading,
since $z$ is central and the grading is strong. Hence the summands
for different central characters on the two sides are acyclic.
Thus the equivalence for $U$ restricts to the same central
character on both sides.

Represent a generator of $C$ by an element normalising $D$. It fixes both blocks in~(a) since $Z$ is central in $A$. By conjugacy of maximal Brauer pairs this representative may be multiplied on the left by an element of $\Norm_U(D)$ so that it fixes their common maximal pair. This adjustment is inner on both blocks in (a). Write $\sigma,\sigma'$ for the resulting operations on the Hochschild cohomology of the two blocks modulo nilpotent elements. They have equal traces by \eqref{bcnew:hh}. On the local block $\sigma'$ commutes with twisting by $\epsilon$ since the grading group is abelian. If the lift changed by $\epsilon$, then functoriality for two-sided complexes would make $\sigma$ conjugate to $\epsilon\sigma'$. In the degree of~(b) this changes the trace by $-2a$, where $a\ne0$ is the eigenvalue of $\sigma'$ on the indicated line. This contradicts equality of the traces.

Finally, modulo $1+J(\Zent(kGb))$, the isomorphisms in Lemma~\ref{lem:coherence} form a central extension of $T\times C$ by $k^\times$. Conjugation of a splitting on $T$ by a lift of a generator of $C$ changes the splitting by exactly its commutator character. This character is trivial by the preceding argument. The extension therefore splits after rescaling the lift of the remaining generator so that it has the order of that generator. The obstruction is $0$, and every character of a subgroup of the abelian group $T\times C$ extends to it. Apply Lemmas~\ref{lem:coherence} and~\ref{lem:character}.
\end{proof}

Conditions (a) and (b) can be verified as follows. Let $D=C_L^z$, with $z>0$, and let $E$ be a $p'$-subgroup of $\Aut(D)$. Suppose that a Morita equivalence between $k\Norm_G(D)b'$ and
$k[D\rtimes E]$ intertwines the diagonal action and twisting by
a nontrivial character $\eta\colon E\to\{1,-1\}$. This means that the
two actions together preserve the isomorphism class of the Morita
bimodule. Let $E_0=\ker\eta$. Since $GZ$ is a central product, fixing the central character of $Z$ in~(a) gives $k\Norm_G(D)b'$ as the identity component of the extension to $\Norm_U(D)$ graded by $U/GZ$. As the grading group is cyclic of order $2$, Lemma~\ref{lem:coherence} gives a graded equivalence between this extension and the crossed product by the twist. In the crossed product of $k[D\rtimes E]$ choose a unit $v$ in the nontrivial degree acting by $\eta$. Its square is then a fixed central unit. The centre is local by the argument below for $E_0$ applied to
$E$, and $p$ is odd, so each of the two square roots in the residue field lifts uniquely to a square root in the centre. Such a lift is fixed, and dividing $v$ by it gives $v^2=1$.

The idempotent $(1+v)/2$ is full, since any $t\in E\setminus E_0$ interchanges it and its complement. Its corner is $k[D\rtimes E_0]$. Indeed the elements of $D\rtimes E_0$
multiplied by this idempotent form a basis of the corner. Multiplication
by the idempotent on both sides kills the remaining group elements. This algebra has one block. In fact a central idempotent has, on reduction modulo $J(kD)$, coefficient $0$ on every nonidentity group element, since a unit coefficient intertwining the two actions on $kD$ would force that element to fix $D$. The kernel of reduction is nilpotent. By the equivalence for $T$ restricted to the given central character as above, the corresponding summand of $kUb$ is also one block. Its defect group is still $D$ since $U/G$ is a $p'$-group. Indeed, if $e$ is the chosen central idempotent of $kZ$, then $\Br_D(be)=b'e$ since $Z$ centralises $D$. This proves~(a). Under the graded equivalence and the corner isomorphism, the twist $\epsilon$ sends $v$ to $-v$ and preserves the corner after conjugation by $t$. Its action there is conjugation by $t$ up to inversion and inner automorphisms.

In \eqref{bcnew:hh} for this corner write $\mathrm{H}^*(D,k)/\sqrt{0}=k[X_1,\ldots,X_z]$ with $\deg X_i=2$. The powers act by the corresponding scalars modulo $p$ or their inverses, with the same convention on all variables. Indeed conjugation by $t$ induces an automorphism of $D\rtimes E_0$
stabilising $D$. For a cyclic factor $C_L$ a class in $\mathrm{H}^2(C_L,k)$
is determined by the $L$-th power of a lift of a generator in the
corresponding central extension by $(k,+)$. Taking the $a$-th
power of the generator multiplies this element by $a$. The following table gives, in each case, a homogeneous generator of the line required in~(b). In the second case $\iota$ interchanges the two factors. In the third case $h$ is even, $C_h=\langle q^2\rangle$ in $(\mathbb{Z}/L)^\times$, and $t$ acts by $q$ on every coordinate.
\[
\begin{array}{c|c|c}
 E & E_0 & \text{generator of the line}\\ \hline
 W_x\times W_y & W_x\times\ker\varepsilon_y &
       (X_{x+1}\cdots X_{x+y})^h\\
 (W_x\times W_x)\rtimes\langle\iota\rangle & W_x\times W_x &
       \sum_{i=1}^{x}(X_i^m-X_{x+i}^m)\\
 \langle E_0,t\rangle & C_h^w\rtimes\mathfrak{S}_w &
       \sum_{i=1}^w X_i^h
\end{array}
\]
Assume $y>0$, $x>0$ and $w>0$ in the first, second and third cases respectively. In the first case the exponents must be $0\bmod m$ on the first set of variables and $h\bmod m$ on the second. In the second case the two sums of $m$-th powers span the first positive degree of invariants under $E_0$. In the third case the independent rotations force exponents divisible by $h$ and $q^h=-1\bmod p$. These give (b) in degrees $2hy,2m,2h$, respectively. In particular the argument for the first case works also when $y$ is even.

For odd $q$ and odd $p\nmid q$, let $G$ be the symplectic or spin group in rank at least $3$. For these groups $\Out(G)$ is generated by the commuting classes of the diagonal and field automorphisms, of orders $2$ and $f$, by Carter~\cite[Theorem~12.5.1]{Carter72}.
Here Carter's theorem applies to the simple quotient. Both kinds
of automorphisms lift to $G$ and the map on outer automorphism
groups is injective by perfectness. An inner-diagonal automorphism preserving the standard
algebraic Borel pair acts by scalars on the simple root groups. No
nontrivial field automorphism acts in this way. The field
automorphisms act trivially on the diagonal quotient of order $2$.
If the diagonal automorphism moves $b$, then its stabiliser embeds in the cyclic group of field automorphisms. Otherwise choose $c\mid f$ so that $F_{r^c}$ generates the $p'$-part of the stabiliser of $b$ in the group of field automorphisms and set $a=f/c$. Use the multiplier or Clifford norm $\mu$ on the conformal symplectic or general spin group, respectively, and set
\[
 T=(\mathbb{F}_q^\times)_2,\quad U=\mu^{-1}(T),\quad
 Z=\{z\text{ scalar}\mid z\in T\},\qquad
 \Phi(g)=\mu(g)^{(1-r^c)/2}F_{r^c}(g)\quad(g\in U).
\]
As $\mu(z)=z^2$, $\Phi$ fixes $Z$ pointwise and induces the identity on $T$. Iteration replaces $r^c$ by $r^{ci}$ in the formula for $\Phi^i$, whence $\Phi^{2a}=1$. Thus $A=U\rtimes\langle\Phi\rangle$ has grading group $T\times\langle\Phi\rangle$ of $p'$-order and induces the required Hall subgroup of $\Out(G)_b$. For a faithful central character the construction keeps the central involution in the group. For $\Omega_{2n+1}(q)$ one may use $\mathrm{SO}_{2n+1}(q)$ with $Z=1$ and the usual field automorphism. For $\mathrm{PSp}_{2n}(q)$ one may likewise use $\mathrm{PGSp}_{2n}(q)$ with $Z=1$. In each application below, once the invariant class is obtained, Corollary~\ref{cor:cyclic} applies if the diagonal automorphism moves $b$. Otherwise Lemma~\ref{bcnew:commute} and Corollary~\ref{cor:hall} apply using the action just described or the action of the diagonal automorphism when it is inner on the local block algebra. This also works for a nonfaithful central character. In fact the proof of Corollary~\ref{cor:hall} by Lemma~\ref{lem:change} needs only that the group be perfect, that its outer automorphism group be solvable and that its centre have order prime to $p$.

\subsection{Splendid Rickard equivalences and extensions with a common quotient}\label{gr:11.3}

In the following lemma and in Lemmas~\ref{bcnew:leviinput}
and~\ref{dnew:square}, a splendid Rickard complex for the diagonal
$\Delta D$ is represented by a bounded complex whose terms are
summands of finite sums of the permutation bimodules
$k[(G\times J)/\Delta Q]$ for $Q\le D$. The tensor products
with the $k$-dual in both orders are homotopy equivalent to the
respective regular bimodules.
It suffices that these conditions hold after splitting off contractible
summands, since the invariance required below is invariance of the
homotopy class. When $J\le G$, a diagonal vertex $\Delta Q$ in a
term cut out on the right by a block $c$ of $kJ$ with defect group $D$ has $\Br_Q(c)\ne0$. Indeed the Brauer quotient at the vertex
is nonzero and $\Br_Q(c)$ acts on it as the identity, since the
nonfixed orbit sums in $c$ give relative traces. Thus $Q$ can be conjugated
into $D$ by an element of $J$, acting simultaneously on both sides.

\begin{lemma}\label{ra:local}
Let $b$ and $c$ be blocks of $kG$ and $kJ$ respectively, with fixed isomorphisms from $D$ to their defect groups, and let $N=\Norm_G(D)$ and $M=\Norm_J(D)$. Suppose that $X$ is a splendid Rickard complex between these blocks for the diagonal $\Delta D$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The complex
\[
 \mathcal{L}(X)=
 \operatorname{Ind}_{\Norm_{G\times J}(\Delta D)}^{N\times M}
                            X(\Delta D)
\]
is a Rickard complex for $kN\Br_D(b)$ and $kM\Br_D(c)$.
\item The construction preserves homotopies and composition of chain maps.
\item Semilinear maps of $X$ for pairs of automorphisms preserving $D$
induce semilinear maps of $\mathcal{L}(X)$ even if the two
restrictions to $D$ differ. Conjugations by pairs in $N\times M$
induce their natural actions on $\mathcal{L}(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Neither group need be a subgroup of the other. The definition of a splendid Rickard equivalence used by Ruhstorfer~\cite[\S1.5, Definition~1.2, Proposition~1.12 and the subsequent remark]{ar201004468} assumes such an inclusion.
For $\theta\in\Aut(D)$ let
$D_\theta=\{(\theta(d),d):d\in D\}$, using inverse right
multiplication, and write $X_\theta=X(D_\theta)$. Then
\[
 \mathcal{L}(X)=\bigoplus_{\theta\in\Aut(D)}X_\theta .
\]
Indeed a nonzero term requires $D_\theta$ to be conjugate to
$\Delta D$ by the vertex bound and equality of orders. Both
projections have image $D$, so any element conjugating $\Delta D$ to $D_\theta$ lies in $N\times M$.
The direct sum thus has its natural $N\times M$-action, since the
stabiliser of the index $1$ is the inducing subgroup.
Functoriality of fixed points and relative traces gives the stated maps, including the permutation of the summands. Explicitly, automorphisms
inducing $\alpha,\beta$ on $D$ send the index $\theta$ to
$\alpha\theta\beta^{-1}$. Thus the full sum admits the action by
conjugation even for pairs inducing different automorphisms of $D$.
The block idempotents acting on this sum are $\Br_D(b),\Br_D(c)$, by
equivariance of the Brauer construction for multiplication maps.
Each term is projective on both sides. Indeed, in each of the permutation bisets above the left and right stabilisers of a point are trivial. This remains true for the actions of $N$ and $M$ on the disjoint union over $\theta$ of the sets of points fixed by $D_\theta$. Projectivity follows for direct summands.

Write $Z=X^\vee$. Tensoring representatives gives an isomorphism
of complexes of $kN$-bimodules
\[
 \mathcal{L}(X)\otimes_{kM}\mathcal{L}(Z)
       \ \simeq\
       \bigoplus_{\delta\in\Aut(D)}
                        (X\otimes_{kJ}Z)(D_\delta).
\]
Here the pair of indices $\theta,\eta$ on the left contributes
to $\delta=\theta\eta$. For fixed $\delta$, balancing over $M$
gives the sum of
$X_{\delta\eta^{-1}}\otimes_{k\Cent_J(D)} Z_\eta$
over representatives for $\eta$ modulo left composition by the
automorphisms induced by $M$. Indeed replacing $x\otimes z$ by
$xm^{-1}\otimes mz$ replaces $\eta$ by conjugation by $m$
composed with $\eta$, and the stabiliser of the index is
$\Cent_J(D)$. By~\eqref{eq:fixedtensor}, the term on the
right for $\delta$ is
indexed by $J$-conjugacy classes of embeddings $\gamma:D\to J$.
Every contributing embedding has image conjugate to $D$
by the same vertex bound applied to $Z$. Conjugating the image to $D$ leaves exactly the $M$-orbits described above, and the two graphs then have indices $\delta\eta^{-1},\eta$. The formula uses just freeness of each of the two actions
on the permutation bases, so no inclusion of $J$ in $G$ is needed.
This proves the isomorphism.
The construction on representatives commutes with both outer
actions, which permute the indices $\delta$.

The right hand side is homotopy equivalent to the corresponding
sum for $kGb$. For $kG$ the basis elements fixed by $D_\delta$ are the
elements $n$ satisfying $ndn^{-1}=\delta(d)$ for every $d\in D$.
Together these bases give precisely $N$, with its two regular
actions. The block projection cuts out $kN\Br_D(b)$.
Interchanging the sides gives $kM\Br_D(c)$, and
$\mathcal{L}(Z)=\mathcal{L}(X)^\vee$ by duality on the fixed
points of the permutation bases, with the indices inverted.
Thus $\mathcal{L}(X)$ induces the asserted Rickard equivalence.
\end{proof}

\begin{lemma}\label{bcnew:leviinput}
Let $G\lhd A$, $J\lhd H$ with $A/G=H/J=\Gamma$ a $p'$-group, and let $b,c$ be invariant blocks of $kG,kJ$ respectively, with fixed isomorphisms of their abelian defect groups with $D$. Suppose that a splendid Rickard complex $X$ between these blocks for the diagonal $\Delta D$ is invariant in the bimodule homotopy category under conjugation by all pairs in $\Norm_A(D)\times_\Gamma\Norm_H(D)$. If there is a graded derived equivalence compatible with the Brauer map for $c$ and $H$, then there is one for $b$ and $A$.
\end{lemma}

\begin{proof}
Write $N=\Norm_G(D)$, $M=\Norm_J(D)$, $c'=\Br_D(c)$ and
$Y=\mathcal{L}(X)$ as in Lemma~\ref{ra:local}. By invariance
of the blocks and conjugacy of their defect groups,
$A=G\Norm_A(D)$ and $H=J\Norm_H(D)$. For $g\in\Gamma$ choose
representatives $a_g,h_g$ in the two normalisers. Choose a
semilinear isomorphism $u_g$ of $X$ in the homotopy category
for conjugation by $(a_g,h_g)$. At $1$ take the identity
representatives and the identity map. The two automorphisms
of $D$ may differ since the sum in Lemma~\ref{ra:local}
is over all graphs.

Compare $u_gu_t$ with $u_{gt}$ followed by the action of
\[
       (a_ga_ta_{gt}^{-1},h_gh_th_{gt}^{-1})\in N\times M.
\]
They differ by a unit of the homotopy endomorphism algebra of
$X$, which is $\Zent(kGb)$ by tensoring with the inverse
complex. The corresponding unit for $Y$ is its image under
$\mathcal{L}$. The two residues in $k$ agree since the two
endomorphism algebras are local and $\mathcal{L}$ induces a
unital $k$-algebra homomorphism.

Let $Z$ be the identity component of the graded complex for $H$
and let $s_g$ be its semilinear isomorphisms given by left and
right multiplication by $h_g$ and $h_g^{-1}$, respectively.
Consider the two-sided tilting complex
\[
          W=X\Ltensor_{kJc} Z\Ltensor_{kMc'}Y^\vee
\]
with the isomorphisms
\[
          u_g\otimes s_g\otimes(\mathcal{L}(u_g)^{-1})^\vee .
\]
The inner actions of $h_gh_th_{gt}^{-1}$ cancel over the two
intermediate algebras. The two units from $X$ and $Y^\vee$ have
inverse residues since the centre isomorphisms induced by
tilting complexes preserve residues. Thus the multiplication
law of Lemma~\ref{lem:coherence} holds modulo
$1+\operatorname{rad}(\Zent(kGb))$. The resulting $2$-cocycle with values in
this group is a coboundary by the radical filtration and
$p\nmid|\Gamma|$, as in the proof of that lemma. The isomorphisms can
therefore be corrected by units of residue $1$
to obtain a graded derived equivalence.

It remains to prove compatibility with the Brauer map. Before correcting
the isomorphisms choose $u_g$ as follows in each degree
$g$ such that $\overline{\mathcal{C}}(kAb)_g\ne0$. By
\cite[Lemma~2.5]{GradedReduction} there is a unit $z$ of degree $g$ in
$kAb$ centralising $kGb$. To see that there is also a unit $w$
of degree $g$ in $kHc$ centralising $kJc$, use any of the
semilinear isomorphisms above to obtain
\[
 (kAb)_g\otimes_{kGb}X \simeq X\otimes_{kJc}(kHc)_g,
 \qquad a_gb\otimes x\longmapsto u_g(x)\otimes h_gc.
\]
Multiplication by $z$ makes $(kAb)_g$ isomorphic to the
regular bimodule. Tensoring on the left with the inverse of
$X$ gives $(kHc)_g\simeq kJc$ in the derived category, hence
as bimodules since both are concentrated in degree $0$.
The image $w$ of $c$ generates $(kHc)_g$ on both sides.
Thus it has both a left and a right inverse in the opposite
degree. Indeed the product of opposite components in either
order is the whole identity component, so the two ideals
$(kHc)_{g^{-1}}w$ and $w(kHc)_{g^{-1}}$ both contain $c$.

Write $z'=\Br_D(z)$ and $w'=\Br_D(w)$. By multiplicativity
and equivariance these are units centralising the respective
identity components. Take $z=b,w=c$ at $1$. Choose
\[
 u_g(x)=(z^{-1}a_g)x(h_g^{-1}w).
\]
Then $\mathcal{L}(u_g)$ sends $y$ to
$((z')^{-1}a_g)y(h_g^{-1}w')$. Indeed let $x$ be fixed by
$P=D_\theta$ and write $P'=(a_g,h_g)P(a_g,h_g)^{-1}$.
Expand $z^{-1},w$ in the group bases. The action of $P'$ on
the terms $(a a_g)x(h_g^{-1}t)$ is by conjugation on the
indices $a,t$ in the respective factors since $P$ fixes $x$.
Both projections of $P'$ are onto $D$, so the products of
coefficients are constant on its orbits. Every nonfixed orbit
gives a relative trace from its proper stabiliser. The fixed
pairs are precisely those centralising $D$ on each side.

The centraliser isomorphism for the given equivalence sends
$w$ to $w'v$ with $v\in1+\operatorname{rad}(\Zent(kMc'))$, since the two
images agree modulo the graded radical. The equality of the
two multiplication maps gives, in the derived category,
\[
             s_g(y)=(w^{-1}h_g)y(h_g^{-1}w'v).
\]
Indeed $w$ commutes with $h_gc$ since it centralises
$w^{-1}h_gc\in kJc$. The same holds for $w'v$ and $h_gc'$.
On $Y^\vee$ the inverse dual of $\mathcal{L}(u_g)$ acts by
left multiplication by $(w')^{-1}h_g$ and right multiplication
by $a_g^{-1}z'$. Balancing the tensors for $W$ now cancels $w,w'$ and gives
the left and right actions of $z^{-1}a_g$ and $a_g^{-1}z'$,
respectively, up to a central unit of residue $1$. The
correction to the isomorphisms preserves this residue. Thus
by the defining relation between left and right multiplication
in Section~\ref{sec:introduction}, the induced map
sends $z$ to $z'$ modulo the graded radical.
These classes span the respective components by
\cite[Lemma~2.5]{GradedReduction}.
\end{proof}

\subsection{The semisimple element and the Levi subgroup}\label{bcnew:levi}\label{gr:11.4}

Suppose that $p$ is odd and $p\nmid q$.
Use the modular Jordan decomposition of
Eteve~\cite[Theorems~5.9.1 and~5.10.1]{ar250104113} for rational
series and the actions of automorphisms on them. The category for a rational
semisimple $p'$-element is equivalent to the unipotent category
of the extension of the rational points of the connected
endoscopic group by the stabiliser of the rational component.
The equivalences intertwine field automorphisms preserving the pinning,
with the corresponding permutation of the summands. The paragraph on
exactness below uses the traces of tilting objects
to prove exactness on these summands (compare~\cite[Proposition~5.11.1]{ar250104113}). For an inner-diagonal
automorphism one obtains the induced group map and the character
given by restriction to the component group
in~\cite[(25) and Theorem~5.12.5]{ar250104113}. In these types
the only possible torsion prime for the dual root datum is $2$
by \cite[Definition~1.5.1 and Remarks~1.5.2]{ar250104113}.
Indeed after inverting $2$ it suffices to use the standard coordinate
lattice. The coroot relations equate coordinates up to sign
or set them equal to zero. After these substitutions any
remaining relation is trivial or kills twice one coordinate.
The quotient is therefore free over $\mathbb{Z}[1/2]$.
Apply the equivalence to the blocks of the given rational form.

\paragraph{The rational summands.}
Use the notation of Lemma~\ref{geo:trace}, in particular
$F=\tau\varphi^a$ and the ring $R$ for monodromy. Apply that
lemma to the categories in~\cite[\S\S5.4--5.12]{ar250104113}.
All actions on sheaves below are by pushforward. As in~\cite[Theorem~5.9.1]{ar250104113},
assume that the coefficient prime is not a torsion prime for the
dual root datum. Use $\kappa=\overline{\mathbb{F}}_p$ with $p$ odd.

\smallskip
\noindent\emph{The Hecke equivalence on each component.}
The following two conventions apply for the Hecke equivalence of
\cite[Theorem~3.7.1]{ar250104113}. Write $\Xi=\Xi_o$ for the groupoid of an $F_*$-stable $W$-orbit $o$ of tame characters.
Use matrix order for products. The entry $(i,j)$ lies over an
arrow $j\to i$ of $\Xi^{\mathrm{op}}$, with characters of the torus $i$ on
the left and $j$ on the right.
A lift of this arrow in the endoscopic groupoid is taken in the
torus torsor over the minimal representative, as in~\cite[\S\S2.4--2.5]{ar250104113}.
In particular it carries the Borel pair at $j$ to
the Borel pair at $i$.

First, use the following modification of the calculation in rank
$1$ in \cite[Definition~3.4.3, Definition~3.5.19 and the proof of Theorem~3.7.1]{ar250104113}.
Take the reflection case precisely for
$\sigma_\alpha\in W_j^\circ$, that is, when the restriction of
the tame character to the coroot is trivial, as in
\cite[\S2.3]{ar250104113}.
The condition $\sigma_\alpha j=j$ alone would include the quadratic
character of the split torus for $\mathrm{SL}_2$. Outside $W_j^\circ$ this simple
reflection is minimal in its component, so gives the clean
invertible standard object by Lemma~\ref{geo:trace} and \cite[Lemma~3.2.1]{ar250104113}.
If the two characters coincide, take this summand of the
rank $1$ calculation, using the component decomposition of
\cite[Lemma~3.2.3]{ar250104113}. Its bimodule is $R$ with right action twisted by $\sigma_\alpha$, by
invertibility and the two monodromy actions. Inside $W_j^\circ$ the calculation in the proof of Lemma~\ref{geo:trace}, with the tame character fixed, gives $R\otimes_{R^{\sigma_\alpha}}R$. The coroot character is trivial, so the same calculation also follows by twisting by the extension of the character sheaf to the Levi
subgroup of semisimple rank $1$. This twist is trivial on the
unipotent radicals and commutes with the convolutions, as in
\cite[Lemmas~3.8.3 and~3.8.5]{ar250104113}.

The common additive image of the two functors in~\cite[\S\S3.5--3.6]{ar250104113}
is determined by these generators. For full faithfulness on tiltings in each component use the proof of
Lemma~\ref{geo:trace}. The convolution of two tilting objects is
again tilting by \cite[Theorem~3.1.7]{ar250104113}. In the whole diagonal entry at $i$ the counit of $\mathcal{P}_{i,i}$ has kernel filtered by all standards other than the unit, each with multiplicity $1$. In $R$ with right action through $w$ for $w\ne1$, a central element is killed by every $r-w(r)$ for $r\in R$. It vanishes since $R$ is a domain and the Weyl action on $R$ is faithful. Precomposition with the counit embeds maps from $\mathbf1_i$
to a tilting object into its bimodule, with torsion-free quotient,
by the two filtrations. The image has rank equal to the
multiplicity of the unit in the costandard filtration.
The submodule commuting with $R$ contains that image and has
at most this rank by the graph calculation. Hence the two
are equal. Moving the source to the target by convolution duality
now gives full faithfulness for each pair of entries with the
same indices. On the endoscopic side use the neutral assertion after trivialisation.
The products for reduced words in the full Weyl group
generate the tilting objects under direct sums and summands.
Indeed the standard object for the open cell occurs with
multiplicity $1$ as in the proof of \cite[Lemma~3.5.22]{ar250104113}. A reduced word for
a minimal representative crosses no root in the starting subsystem,
so contributes a tensor product of copies of $R$ with right
action twisted. Conversely every simple root
of the subsystem can be carried to a simple root of the full system by
such a representative. Indeed choose a full chamber in the positive
chamber of the subsystem abutting a generic point of the specified wall,
then carry the full chamber to the standard one by $w$. Thus
$w$ sends the positive subsystem to positive roots and the specified
root to a simple root. In $wW_j^\circ$ only $w$ has this positivity
property, by simple transitivity on the subsystem chambers. Any
other element sends some positive subsystem root to a negative root,
so right multiplication by the corresponding reflection decreases
its length in the full Weyl group. Hence $w$ is minimal.
Thus the endoscopic reflection generators are
obtained by conjugating the corresponding generators for the full system by
copies of $R$ with right action twisted. For a simple reflection
of the subsystem the standard object is recovered as
the fibre of the map of the rank $1$ tilting object onto the unit in
the rank $1$ exact sequence of \cite[proof of Theorem~3.7.1]{ar250104113}.
The map generates the free module of rank $1$ of maps over $R$,
since applying $\Hom(-,\mathbf1)$ to the sequence gives an
isomorphism from $\End(\mathbf1)$ by standard--costandard
orthogonality. This determines the fibre on both sides. Products
for reduced words give the standards, since the inversions in
the subsystem count precisely the reflection steps. Taking
convolution inverses gives the costandards.

Cleanness can also be checked on the
same transverse trait as in Lemma~\ref{geo:trace}. When the
coroot character is nontrivial the component of tame inertia of
order prime to $p$ acts by a nontrivial character on the
restriction to the punctured trait, trivially on the universal
pro-$p$ factor. Its invariants vanish and taking them is exact,
first at finite coefficient level and then by the same limit
argument. This proves cleanness also when the reflection fixes
the character but does not belong to the connected reflection group.

For fixed $i,j$ it is also necessary to prove the vanishing of morphisms between distinct components.
Take the products of the tilting objects for simple reflections just described with
the intermediate characters fixed. After extending scalars to
the fraction field of $R$, their bimodules are sums of copies
of this field with right action twisted by a Weyl element.
To obtain these elements take all the factors for which the
standard and costandard agree and independently include or omit
each reflection step. Omitting such a step preserves the component
since the reflection belongs to the connected reflection group
at that character. Thus different components give disjoint
sets of Weyl elements. There are no
maps between the corresponding bimodules over the fraction field,
since distinct Weyl elements induce distinct field automorphisms,
hence none over $R$ by freeness on one side. On the sheaf side
the vanishing follows from \cite[Lemma~3.2.3]{ar250104113}, and on the endoscopic
side from the component decomposition. This proves full faithfulness
also across components. Concentration of Hom between tiltings
and generation give the assertion for the enhanced categories
by \cite[Theorem~3.1.7(i),(v),(vi)]{ar250104113}.
The argument uses faithfulness on $R$, even if the action
on the tangent space loses
information.

Second, use a compatible choice of the objects corresponding to the regular module in \cite[\S3.6.2]{ar250104113}.
Let $I$ be the augmentation ideal of $R$. To see the vanishing of
$\mathrm{H}^i(\Xi,1+I)$ for $i>0$ in \cite[Lemma~3.6.6]{ar250104113},
choose an object of the connected groupoid $\Xi$. Its automorphism
group has order $n$ prime to $p$ by \cite[Lemma~2.3.3]{ar250104113}.
Since $R$ is henselian, raising to the $n$th power is bijective on $1+I$.
The assertion follows by averaging over this group. Thus each
$1$-cocycle is a coboundary. The argument requires a compatible family
of isomorphisms, without any assertion of uniqueness.
Take the Tits lift of each minimal representative and all its
translates by torus points of order prime to $p$. These sets of
lifts are closed under composition by \cite[Lemma~2.4.1(iii)]{ar250104113},
the braid relations and the
relation $n_\alpha^2=\alpha^\vee(-1)$. They are preserved by
pinned field and diagram maps. On the torus torsor take the
translate of the unit for unipotent monodromy, with its unit normalisation.
The universal pro-$p$ local system has a multiplicative
trivialisation at these points. In its finite
Kummer covers take the unique $p^m$-th roots of order prime to
$p$. These are compatible with multiplication and homomorphisms
of tori. These trivialisations give isomorphisms between the translates. The product isomorphisms are the unit
constraints after translation, with intermediate torus action
twisted by the minimal representative. They agree for triples
by the same multiplicativity. This gives the objects and
composition maps of \cite[(8) and (10)]{ar250104113}, with Frobenius structure.

Use the extended root coordinates of~\cite[\S\S1.5.5 and~1.5.7]{ar250104113}.
Start with Chevalley coordinates for the indicated
pinning. On a root orbit of length $m$, the map $F^m$ differs from the $q^m$-power map by a sign. Scale
the first coordinate by a solution of $c^{q^m-1}=\pm1$ and
use $F$ to define the remaining coordinates on the orbit. The solution can be chosen of
$2$-power order, hence of order prime to $p$. Use inverse
scalings on opposite roots. Simple roots of the original pinning
need no correction. This arranges the condition for $F$ without
assuming invariance of every extended coordinate under all the
other operations.

The Whittaker realisations are monoidal and compatible with the automorphisms in question. On the original
side the Whittaker category at $i$, with the action by convolution on the right, is $D(R_i)$ by~\cite[Lemma~3.5.1 and the following equivalence]{ar250104113},
with $R_i$ a copy of $R$. Its free
generator is $W_i=\operatorname{Av}_{\psi}(\mathbf1_i)$.
Convolution by an entry $X$ from $(i,j)$ is represented by the
$(R_i,R_j)$-bimodule obtained from
\[
 W_i*X=\operatorname{Av}_{\psi}X,\qquad
 \operatorname{RHom}(W_j,\operatorname{Av}_{\psi}X)
    =\operatorname{RHom}(\operatorname{Av}_U W_j,X).
\]
This is the adjunction between the averaging functors proved in Lemma~\ref{geo:trace}. See also~\cite[Lemmas~3.5.3, 3.5.4 and~3.5.6]{ar250104113}. The two ring actions are the
outside monodromies, by moving the endomorphisms of the units
through the action. The assertion about representation by this
bimodule follows on the regular module and its endomorphisms
and hence on the category it generates under colimits. Composition is tensor product
with its associativity, by the module action. It suffices here
to evaluate on tiltings, where the bimodules are separately free
and there are no higher extensions between tiltings on the
Hecke side by the two filtrations as in Lemma~\ref{geo:trace}. This gives the monoidal functor
on the additive categories, then on their bounded homotopy and
Ind-categories, without inverting quasi-isomorphisms of the underlying complexes
of bimodules.

On a torsor on the endoscopic side use the same calculation, evaluating
the Whittaker object on the open cell at an indicated lift.
In doing this one can require the lift to carry the chosen
pinning defining the Whittaker character to the other pinning. Choose root coordinates
from Chevalley coordinates and adjust the signs by a torus
point of order prime to $p$. More generally any given tuple
of prime-to-$p$ simple-root scalars has such a lift by
surjectivity to the adjoint torus and taking the prime-to-$p$
part. Two such prime-to-$p$ adjustments of the same lift differ by a central translation, which
commutes with both averages and is trivialised on the unipotent
local systems by multiplicativity. Left translation by the first lift takes one Whittaker character to the other. Thus the second convolution on the product torsor reduces to convolution in the neutral component, with evaluation at the product of the lifts.
This proves the same composition assertion on all entries.
Now verify equivariance for maps preserving the pinning,
as in~\cite[Lemma~3.8.14]{ar250104113}.
Indeed on the original side both averages commute with these maps
by the simple-root character, using the Artin--Schreier local system
defined over the prime field. On the endoscopic side, when the
extended root coordinates change, correct each vertex by a
prime-to-$p$ torus element $u_i$ carrying the image of the pinning under $f$
to the chosen one. Use $x\mapsto u_i f(x)u_j^{-1}$ on entry
$(i,j)$ for the map $f$ in question. The correcting translations
have the above trivialisations on the unipotent local systems. Two
corrections differ by central translations at the vertices and
give the same isomorphism by the preceding calculation with the
averages. Products of corrections are corrections for the
products of maps. In particular this gives the commuting
isomorphisms for a pinned field automorphism and $F$ without requiring all
extended root coordinates to be simultaneously fixed.
More precisely, the corrected map on the Hecke category
is monoidally isomorphic to that for $f$ itself. On each entry
the two translations by $u_i,u_j^{-1}$ use the multiplicative
trivialisations above. At each intermediate vertex they cancel.
Thus the original map can be used on the geometric trace.

\smallskip
\noindent\emph{The local trace.}
Consider explicitly the colimit in~\cite[Construction~A.2.2 and Theorem~A.2.4]{ar250104113}.
Write $\mathcal{B}$ for either total category,
$\mathcal{A}=\bigoplus_i\mathcal{B}_i^\circ$ for the diagonal
neutral subcategory, with one copy per object, and
$\mathcal{M}=\mathcal{B}_{F_*}$ for the coefficient with its right
action twisted. Use the relative bar resolution of $\mathcal{B}$
as a bimodule, with terms $\mathcal{B}^{\otimes_{\mathcal{A}}(n+2)}$.
This resolves multiplication by the extra degeneracy inserting
the unit after forgetting one outer action. Tensor cyclically
with $\mathcal{M}$ over the enveloping algebra of $\mathcal{B}$.
Cancelling the two outside regular factors leaves
\[
 \operatorname{Tr}_{\mathcal{A}}
       (\mathcal{M}\otimes_{\mathcal{A}}
                    \mathcal{B}^{\otimes_{\mathcal{A}}n}).
\]
Indeed both expressions impose the same balancing relations between consecutive factors and at the two ends. The trace over $\mathcal{A}$
keeps only closed strings of indices, by the orthogonal vertex
units. Write a string in matrix order as
$(m,x_1,\ldots,x_n)$ with component indices
$(\gamma,a_1,\ldots,a_n)$. Multiplying, with $F$ on the last
$n$ entries, gives an equivalence from this summand to the local trace at
\[
               (i,\beta),\qquad
               \beta=\gamma F(a_1)\cdots F(a_n),
\]
where $i$ is the left index of $m$. These are equivalences
because multiplication of composable components is an
equivalence over the intermediate neutral category, by the
invertible minimal standard objects. The right index of $\beta$ is
$F(i)$. All faces except the last preserve this product. The
last moves $a_n$ to the front and changes $\beta$ to
$a_n\beta F(a_n)^{-1}$ by cyclicity. This is exactly the
map induced by the invertible bimodule in \cite[Construction~A.2.2(ii)]{ar250104113},
with its composition constraints. Thus these strings are the
simplicial replacement over $(L_F\Xi)^{\mathrm{op}}$, with arrows in
order $a_n,\ldots,a_1$ and the simplex order reversed.
Realisation proves the colimit formula. This proof also gives
functoriality for equivalences of component diagrams and the
degree $0$ inclusion by the bar augmentation.

On the original side a standard in this entry gives the torus
block for $wF(i)=i$ with $w$ in $\beta$, by the proof of
Lemma~\ref{geo:trace}. In dual Lang notation the normaliser
element has Weyl image $F^*(w^{-1})$, since the action of $F$ on characters of the torus
is inverse to the dual Frobenius map $F^*$. Replacing $w$ by
$a w F(a)^{-1}$ changes that image by $F^*$-twisted conjugation
by $a$. This is the parametrisation of rational classes
in~\cite[Lemmas~2.8.3 and~5.4.2]{ar250104113}. One may check which rational summand occurs by the same
integral torus projections as for the geometric partition,
keeping the rational class of the prime-to-$p$ part. Equivalently,
the torus generators in \cite[Lemma~5.4.2(iii)]{ar250104113} are just the images
of the degree $0$ objects in the indicated connected component.

\smallskip
\noindent\emph{Bitorsors and the composition maps.}
On the endoscopic side let $\mathbf{H}=\mathbf{H}_i^\circ$ and
$P=\mathbf{H}^\beta_{[i,F(i)]}$. Choose $b\in P$ carrying the
Borel pair at $F(i)$ to that at $i$. Translation $x\mapsto xb$
makes the coefficient the regular category with right twist
$F_{b*}$ for $F_b=\operatorname{Int}(b)F$, since
$xbF(y)=xF_b(y)b$. Adjusting $b$ by the torus one can arrange
that the normalised map preserves the pinning. The diagram part
has finite order on the whole character lattice, being a Weyl
element times the original finite diagram action. The connected
trace calculation of Lemma~\ref{geo:trace} now gives the
unipotent category on
\[
             P/\operatorname{Ad}_F(\mathbf{H})
              \simeq\mathbf{H}/\operatorname{Ad}_{F_b}(\mathbf{H}).
\]

An arrow to $(i',\beta')$ is represented in matrix order by a
lift $h$ with image $a$ and $\beta'=a\beta F(a)^{-1}$. It is possible to
require $hbF(h)^{-1}=b'$ by Lang's theorem for the target torus
with Frobenius map $F_{b'}$. Indeed the two candidate points in its
torus torsor differ by a torus element. The remaining changes
are $h\mapsto th$ with $t\in\mathbf{T}^{F_{b'}}$.

To make $F_b$ and $F_{b'}$ preserve the pinnings choose
Tits representatives and multiply them by torus elements of order
prime to $p$. Then $h$ may be chosen in the same way. Indeed the discrepancy lies in the prime-to-$p$ part of
the target torus by the Tits relations. A solution of the torus
Lang equation may be replaced by its prime-to-$p$ part since
the Lang map on this torus is a homomorphism and each geometric
point has finite order. Products of these choices still have
prime-to-$p$ torus discrepancies. This does not give a section
of the rational component extension. In particular in comparing
arbitrary Lang solutions below keep the action of the whole
rational torus, including its $p$-part, on the quotient stack.
No trivialisation of the pro-$p$ local system at those additional
points is being used.

In the neutral
factors the map is conjugation by $h$, and on the coefficient it
is $x\mapsto hxF(h)^{-1}$. To see this, trivialise the bimodule
of $a$ by $h$. The structure map of \cite[Construction~A.2.2(ii)]{ar250104113}
relates the two products by multiplying in the bitorsors,
with $F(h)$ on the right. The image $x'$ of the coefficient $x$ is therefore determined by $hx=x'F(h)$. Under the two translations by $b,b'$
this is precisely the isomorphism of pairs induced by
$\operatorname{Int}(h)$, intertwining the two Frobenius maps. The
equivalence from the bar construction of Lemma~\ref{geo:trace} takes this to the same
map of twisted quotients by the simultaneous action on the flags.

Here the isomorphism associated to a change of lift matters,
even for a central $t$. It can be tracked through the
equivalence on compact objects as follows. Duplicate the connected pair into
matrix copies indexed by a finite list of lifts $h_j$ of the
same arrow. All entries are copies of the neutral category,
respectively of the coefficient, with matrix products. The trace
is unchanged by the preceding relative bar calculation for the
groupoid with exactly one arrow between any two indices.
The inclusions of the diagonal copies are related by the regular
off-diagonal bimodules. Between the duplicated pairs use on
entry $(j,k)$ the maps
\[
             y\mapsto h_j y h_k^{-1},\qquad
             x\mapsto h_j x F(h_k)^{-1}
\]
on neutral and coefficient entries respectively. They preserve
every product by cancellation at the common index. On the
off-diagonal entry this map is precisely the change of
trivialisation. The regular generator goes to the translate of
the unit by $h_j h_k^{-1}$, and the last transition uses its
Frobenius image. This is also obtained by expressing the same
element of the arrow bitorsor in the two trivialisations.
Thus comparing the two diagonal inclusions gives the required
change on local traces.

The functor $j\Gamma$ of the proof of Lemma~\ref{geo:trace}
and the equivalence on compact objects apply to each entry
of these matrices. Inversion transposes
the indices, so the same cancellation applies after reversal.
For the geometric cocone one forgets the indices of a closed
string and uses the same flag correspondence as before.
At a change of starting index from $k$ to $j$ its closing
point changes by
\[
       x'\longmapsto t x' F(t)^{-1},\qquad t=h_jh_k^{-1}.
\]
The resulting isomorphism is the arrow $t$ of the quotient stack. Indeed
the correspondence consists of the successive flags with
transition maps multiplied at forgotten flags. Changing each
trivialisation by its indexed $h_j$ cancels all interior factors
and changes the trivialisation at the starting flag by $t$.
This is an isomorphism of the correspondences over the stack
with the indicated change of the structure map. Pullback and
pushforward give the same arrow by functoriality. Equivalently,
before changing the trivialisations, forgetting the indices gives
the identity transformation between the diagonal inclusions.
On a coefficient matrix the trace functor sums the diagonal
images, and its cyclic maps rotate the closed strings of indices.
The matrix construction therefore compares the natural
transformations without applying duality to $j\Gamma$ of the unit.

For three indices the arrows multiply since
$(h_lh_j^{-1})(h_jh_k^{-1})=h_lh_k^{-1}$. Products of lifts
already give the isomorphism for a product of arrows. Thus if
chosen lifts fail to preserve composition, then their discrepancy is
the torus element relating their product to the chosen lift. No higher choice remains on the
fibres. The space of equivalences between two equivalent derived
module categories of ordinary finite algebras has discrete
spaces of invertible natural transformations. Indeed translate
to the identity and compute its derived endomorphisms by
$\operatorname{RHom}_{A\otimes_\kappa A^{\mathrm{op}}}(A,A)$, which has no
negative cohomology. The argument uses the connected unipotent block
sums for $A$. Consequently composition and the triple identity
suffice for coherence. The same simultaneous changes of flags
commute with the field automorphisms preserving the pinning, with the indicated change
of lift if they move a chosen point.

Take the colimit, or equivalently the limit of the right
adjoints of the equivalences. On one orbit this is descent for
the stabiliser. The functor from the category at a point of the orbit is induction and its composite
with restriction is the sum of translates, with multiplication
given by the composition maps just checked. In fact the
stabiliser of $b$ in the extension is the group of all $h$ with
$hbF(h)^{-1}=b$. Its kernel over the component stabiliser is
$\mathbf{H}^{F_b}$, and it surjects by the Lang adjustment above.
Indeed choose one such lift for each element of the component
stabiliser. The corresponding cosets of $\mathbf{H}^{F_b}$ index
the summands of the group algebra as a right
$\kappa[\mathbf{H}^{F_b}]$-module. Its multiplication on two summands
uses the product of the two lifts, hence exactly the change of
lift computed above. Thus descent gives representations of this
extension with unipotent restriction, as
in~\cite[Lemma~5.7.1 and Definition~5.7.4]{ar250104113}.
In particular no splitting of the extension has been used.
Sheaves on $(L_F\Xi)^{\mathrm{op}}$ act by tensoring the objects and their
descent isomorphisms, as in~\cite[Remark~5.7.7]{ar250104113}.
This proves the equivalence in~\cite[Theorem~5.7.6]{ar250104113}
needed for~\cite[diagram~(20)]{ar250104113}. Applying the same bar
construction to the equivalence on each component now
gives~\cite[Theorems~5.9.1 and~5.10.1]{ar250104113} in this case.

\smallskip
\noindent\emph{The character associated to a diagonal automorphism.}
In the following calculation the line is on the side
$E\circ\operatorname{Int}(t)_*$, where $E$ denotes the equivalence
before or after trace as applicable. Moving the line across the
isomorphism inverts it. Take $t\in\mathbf{T}_{\mathrm{ad}}^F$.
Up to an inner automorphism it can be taken to have order prime to $p$, since
the obstruction to a rational lift is in $\mathrm{H}^1(F,\Zent(\mathbf{G}))$,
of order prime to $p$. Indeed Lang's theorem applies to the
connected centre and $p$ does not divide the order of the
component group by the hypothesis on torsion primes.
Choose a geometric lift $y$ in $\mathbf{T}$ of order prime to
$p$ and write $z=y^{-1}F(y)$. In a component $a$ with indices
$(i,j)$ the pushforward of conjugation acts by the line
\[
       L_j(y)\otimes L_i(y)^{-1}.
\]
Indeed pushforward uses $y^{-1}xy$, the two monodromies have
characters $i,j$ and the universal unipotent factors are
trivial at the two translating points. On the endoscopic side
the same calculation has just the unipotent factors. The two
characters at the intermediate vertex cancel under multiplication,
so this gives a monoidal
isomorphism, with the indicated line in addition to the geometric
endoscopic map.

To keep track of descent to the adjoint torus, write $w=w_a$
for the minimal representative, with $wj=i$. The line is the
fibre of the pullback of $L_j$ by
\[
        \mathbf{T}_{\mathrm{ad}}\longrightarrow\mathbf{T},\qquad
                    u\longmapsto u/w^{-1}(u).
\]
The ratio makes sense on any lift since the Weyl group fixes
the centre. On the open cell of the minimal standard this is
just the change of the right torus coordinate under
$y^{-1}xy$. This also checks the descent for every object in
the component. Indeed any other representative differs by the
connected reflection group. For each of its generating
reflections the extra ratio is along a coroot trivial on the
character, hence gives a trivial Kummer sheaf, with
trivialisation at $1$. Thus changing $y$ by a prime-to-$p$
central element gives the same scalar on every standard.
The discrepancy after removing that scalar is unipotent on
each filtered tilting by naturality on the filtration. It has
finite order prime to $p$ by multiplicativity, so is the
identity. Tiltings determine the isomorphism by the bounded
homotopy description. This proves the descent, including for
nonclosed arrows, and the normalisations commute with the Frobenius map
since the ratio maps do.

For an arrow $a$ of $(L_F\Xi)^{\mathrm{op}}$ the map from the line at
$\beta$ to that at $a\beta F(a)^{-1}$ inserts the line at $a$
and the inverse line at $F(a)$ by the Frobenius isomorphism.
For a stabiliser arrow $a$, $i=j$ at its two ends. Write $c_a$ for the
scalar of the Frobenius isomorphism from the line at $a$ to the line
at $F(a)$, trivialising both lines by cancellation at $y$.
The inserted tensor has scalar $c_a^{-1}$ since it uses the dual of
the inverse of this Frobenius isomorphism. Equivalently, this is the
isomorphism for $E\circ\operatorname{Int}(t)_*$ with the line
on the right, in the convention of descent maps
$a_*M_\beta\to M_{a\beta F(a)^{-1}}$. Frobenius takes
the trivialisation at $y$ to the one at $yz$. Thus $c_a$ is the
monodromy of this Kummer sheaf at the component of $z$.
Indeed the pullback of the line for $a$ to $\mathbf{T}$ is trivial
by cancellation. Transport along a loop at the image of $y$,
lifting from $y$ to $yz$ up to the connected central torus,
takes its basis at $y$ to its basis at $yz$. To
compute it, use all cocharacters of $\mathbf{T}_{\mathrm{ad}}$,
since the sheaf becomes trivial on $\mathbf{T}$.

Explicitly choose $\lambda\in X_*(\mathbf{T}_{\mathrm{ad}})$
mapping to the component of $z$ under the boundary map for the Kummer coverings, with
the generator of \cite[\S2.1]{ar250104113}. This is possible by the sequence of
the two tori and their central kernel on the prime-to-$r$ parts of the fundamental groups. The difference
$(w^{-1}-1)\lambda$ is in the coroot lattice. Hence
\[
       c_a^{-1}
       =i\big((w^{-1}-1)\lambda\big)
       =\lambda\big(w(\widetilde i)\widetilde i^{-1}\big).
\]
Here the first evaluation uses the Kummer character $i$, and
$\widetilde i$ is a lift of the dual semisimple point to a central
extension of $\mathbf{G}^*$ with simply connected derived group,
as in the proof of \cite[Lemma~3.8.12]{ar250104113}. The second equality is evaluation on the
maximal torus of the simply connected cover of the derived group, whose character lattice is
$X_*(\mathbf{T}_{\mathrm{ad}})$. This gives the commutator pairing
of~\cite[(25)]{ar250104113} with the stated convention. Changing $\lambda$ by the image of a
cocharacter of $\mathbf{T}$ does not change the evaluation since
$wi=i$. On prime-to-$r$ completions these cocharacters generate
the kernel of the boundary topologically, which proves independence
of $\lambda$. Changing the lift of $i$ by a central element does
not change the commutator. Independence of the representative of
the diagonal class follows from the Frobenius pairing below.
In comparing conventions with \cite[Theorem~5.12.5(ii)]{ar250104113}, one must
also specify the side of the square carrying the line. The preceding calculation
gives the line in the expression for
$E\circ\operatorname{Int}(t)_*$, with arrows in matrix order.
Moving the tensor factor to the other side takes its dual.
In particular the full image of the diagonal group is independent
of that choice. For type $\mathsf{E}_6$ the two possible characters of order $3$ are distinguished
by their actions on invariant quadratics in
\S\ref{e67g:sec}.

For maps preserving the pinning the line is trivial. Varying the
diagonal class gives all characters of the rational component
group by the perfect pairing and restriction. This is the
calculation of \cite[\S5.12]{ar250104113}, expressed in terms of the descent isomorphisms. It gives natural isomorphisms of the individual functors.

In more detail, write $Z_f=\pi_0\Zent(\mathbf{G})$ and
$C=\ker(\mathbf{G}^*_{\mathrm{sc}}\to\mathbf{G}^*_{\mathrm{der}})$ on
geometric points. Use their prime-to-$p$ parts. The character
group of $C$ before passage to points is
$X_*(\mathbf{T}_{\mathrm{ad}})/\operatorname{im}X_*(\mathbf{T})$,
whose prime-to-$r$ part is isomorphic to $Z_f$ by the same
boundary map. Thus the pairing by evaluation is perfect on
the parts under consideration. The transpose of the Frobenius map is the dual Frobenius map, by the two actions on the lattices and the
power $q$ on roots of unity. In particular the pairing induces
a perfect pairing of coinvariants on the first side and fixed
points on the second. By \cite[Lemmas~2.3.3 and~3.8.12]{ar250104113}, the
commutator map embeds the component group into $C$. This map
commutes with the Frobenius maps for the rational form. Twisting
the dual Frobenius map by a Weyl element does not change its
action on $C$, since the Weyl group fixes the centre pointwise.
Thus the stabiliser of the rational component embeds into
the fixed points. Its image has order prime to $p$ even without
a hypothesis on $|C|$. Indeed if
$i$ has order $m$, then $\widetilde i^m$ is central in the
covering group, so each commutator has order dividing $m$.
All its characters therefore arise by restriction. This last
argument concerns diagonal classes of order prime to $p$.

For applications to ordinary characters one may instead run
the argument with another odd coefficient prime avoiding
the defining characteristic, all torsion primes in question
and the orders of the finite groups and tori involved. There
are only finitely many here. Over a splitting modular system
at that prime, reduction gives a bijection between ordinary irreducible characters and irreducible
Brauer characters by semisimplicity and commutes with automorphisms,
linear characters and the integral torus projections. Thus the
same assertion on ordinary characters requires no extension of the
torsion argument to characteristic $0$.

\paragraph{Exactness.}

Work over the algebraic closure of the prime field of
characteristic $p$. For the given Weyl orbit take the direct sum
of one representative of each isomorphism class of indecomposable
free monodromic tilting objects. There are finitely many by
\cite[Theorem~3.1.7(iv)--(vi)]{ar250104113}. Let $P$ be the projection of its trace to the
rational component. Before projection this trace generates the
geometric summand under shifts, cones and colimits, since the
tiltings generate the Hecke category and the term in degree $0$
generates its trace. Indeed in the bar construction every
simplex has a face in degree $0$, and the images of all
terms generate the colimit. Hence $P$ generates the rational component.
In the normalisation of Lemma~\ref{geo:trace}, the traces of
standard and costandard objects before projection are zero or
direct summands of the shifted cohomology of $Y(\dot w)$ with
and without compact supports, respectively. These complexes
are compact by the paragraph preceding \cite[Lemma~4.83]{ar250407482}.
The same lemma places them in degrees $\geq0$ and $\leq0$,
respectively. The two finite filtrations and projection to a
direct summand therefore give compactness of $P$ and both bounds.

Let $P'$ be the object corresponding to $P$. It is again a compact
generator. By the equivalence on each component, as
in~\cite[Theorem~3.7.1 and diagram~(20) of Theorem~5.9.1]{ar250104113},
the two filtrations
give traces of standards and costandards on the endoscopic side.
For the two bounds on degrees it suffices to restrict to the group of
rational points of the identity component. A term at a point of the rational component gives
the sum of its translates under the component stabiliser, by the
induction and restriction just proved. Each translate uses the
connected calculation with the corresponding Frobenius map preserving the chosen Borel pair and
the length in the endoscopic root system. Thus the same bounds
hold, without an equality of lengths in the two root systems.
Restriction is exact and faithful, so $P'$ is in degree $0$.

Both $P$ and $P'$ are therefore finitely generated modules of
finite projective dimension over direct summands of finite group
algebras. They are projective by self-injectivity, and they are
projective generators since any missing indecomposable projective
would leave its simple top right orthogonal to all their shifts.
Consequently $\Hom(P,-[j])$ and $\Hom(P',-[j])$ detect nonvanishing
of the $j$th cohomology on their respective sides. This proves
exactness in both directions. On left modules the equivalence
is therefore given by a Morita bimodule. Its right action and
the isomorphisms for the individual automorphisms follow by
naturality for right multiplication on the regular left module.
The tensor identities and
these isomorphisms persist on extending scalars to $k$.

Next determine the block of the centraliser in a maximal
Brauer pair and the effect of automorphisms on this block.

First, for the symplectic and special orthogonal groups over odd
fields in Section~\ref{bo:sec}, a unipotent block of weight $j$
has defect groups of order $L^j(j!)_p$ in which the largest rank
of an elementary abelian subgroup is $j$. Indeed, use
Cabanes--Enguehard~\cite[Theorem~22.9(ii)]{CE04}, with the $d$-cuspidal pair described in
Section~\ref{bo:sec}. The prime is odd and good and no
triality occurs. The derived group of the algebraic Levi subgroup
acts trivially on the $j$ summands of dimension $2h$ for the torus
factors. If it acts nontrivially on the fixed space of the tori,
then it acts irreducibly there. Its centraliser in the isometry
group of that space consists of scalars of square $1$, and there
are no intertwiners with the trivial summands. Thus its connected
centraliser is the connected classical group on the sum of the $j$
summands. If the derived group is trivial, then one includes also
the fixed space, which has dimension $0$ or $1$ or is an orthogonal
plane. In the latter case the special orthogonal group on the plane is a torus of order prime to $p$
by the core or cocore condition. Thus the order formulas give
$L^j(j!)_p$.
In fact $p\mid q^{2i}-1$ precisely for $h\mid i$, with
$(q^{2hi}-1)_p=L(i)_p$. In even orthogonal rank $hj>0$ the
last factor is $q^{hj}-\sigma$, where $\sigma=\pm1$ is congruent to
$q^{hj}$ modulo $p$. In rank $hj+1$ the extra last factor is prime
to $p$ by the sign of the fixed plane. The independent scalar actions of the torus factors
and a Sylow $p$-subgroup of the group permuting these factors already
realise this order. For an elementary abelian subgroup with
permutation image $P$, the rank of its intersection with the base group is at most
the number of $P$-orbits, and that of $P$ is at most
$\sum_{\mathcal{O}}\log_p|\mathcal{O}|$ over those orbits, since a
transitive abelian permutation group is regular. The sum of the two
bounds is at most $j$. An index $2$ or a central isogeny of
degree $2$ does not alter the assertion.

\begin{lemma}\label{bcalt:root}
Let $(P,e)$ be a maximal Brauer pair with $P$ abelian in one of the
groups below, where $q$ and $p$ are odd and $p\nmid q$. In the
case of $J=\mathrm{GSpin}_{2n+1}(q)$, the special Clifford group,
use the norm $x\mapsto x^\dagger x$, where $\dagger$ reverses
products of vectors in the Clifford algebra, and
$\xi$ denotes the multiplier of the semisimple $p'$-element associated with
the block.
Then the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item In $\mathrm{Sp}_{2n}(q)$ or $\mathrm{SO}_{2n+1}(q)$
suppose the semisimple $p'$-element associated with the block has square $1$.
Then $P\simeq C_L^{x+y}$. Each of the $x+y$ orbits of nontrivial
weights under the $q$-power map and inversion gives a summand
of dimension $2h$, and the corresponding cyclic factors of $P$
act independently on these summands. In the product decomposition
of $e$ the block on the fixed space has defect $0$. On the torus
factors the characters of $p'$-order determining $e$ are $x$ trivial
and $y$ quadratic characters,
with $x,y<p$.
\item Suppose that the group is $J$, that $d=1$ and that the
eigenvalues of this semisimple element satisfy $\lambda^2=\pm\xi$. Then the
image of $P$ modulo the scalars acts by independent split scalars of
order $L$ on spaces of dimension $1$ or $2$ and contragrediently on
their duals.
\item Suppose that the group is $J$, that $d>1$ and that the semisimple element has square $\xi I$
with $\xi$ nonsquare. Then $P=C_L^w$, $w<p$. The natural
space has $w$ summands of dimension $2hb_*$ corresponding to the orbits of nontrivial weights, where
$b_*=2$ for odd $h$ and $b_*=1$ for even $h$. The
inertial quotient of the block of $J$ acting on $P$ is respectively $C_{2h}\wr\mathfrak{S}_w$
or $C_h\wr\mathfrak{S}_w$. The composite of the norm with the quadratic character of $\mathbb{F}_q^\times$ fixes
the block of $J$. For $e$ it preserves the semisimple class on the fixed space.
On each other summand it preserves the semisimple class for odd $h$
and changes it for even $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the natural module, via projection in case $J$. In that
case the inverse image of the centraliser of the projected group
centralises $P$, since the commutator with each $x\in P$
is scalar with square $1$ by the Clifford norm and has odd
order. This works algebraically as well. The scalar $p$-part
is in $P$, and the norm kernel and the scalars have intersection
of order $2$. On the natural module decompose for $P$ over
the algebraic closure. The nontrivial weights occur in
distinct inverse pairs of equally large spaces in duality.
For each orbit of these pairs under the $q$-power map, take the sum of the corresponding weight spaces. If a weight
has order $p^a$, then its orbit on pairs has length $\ell=hp^v$
by the order formula. Write $q^\ell\equiv\epsilon\bmod p^a$
with $\epsilon=\pm1$ and let $b_*$ denote its multiplicity
on the natural module. In particular $\epsilon=1$ for $d$
odd, $-1$ for $d$ even. The centraliser on this summand is
$\mathrm{GL}_{b_*}(q^\ell)$ or $\mathrm{GU}_{b_*}(q^\ell)$
respectively, including the full unitary determinant.
Indeed the $\ell$th power of the Frobenius map either fixes the first weight space or interchanges it with its dual. There is, in addition, the
classical group on the fixed space. These groups are the
rational points of a connected Levi subgroup, since the weight-space
decomposition is obtained by centralising a torus. In $J$
take its full inverse image.

Write $H$ for this rational centraliser, so $e$ is a block of $kH$.
Then $P=\Zent(H)_p$ by central defect. Thus the projected
scalars are independent and the order on this summand is
$(q^\ell-\epsilon)_p=Lp^v$. In $J$ this follows also from
the central isogeny of degree $2$ from scalars times the
spin group and the vector isogeny of degree $2$. More
explicitly, a projected central scalar of $p$-power order
has a unique lift of odd order through the spin isogeny.
This lift is rational, centralises $P$ and commutes with
its centraliser by the same commutator argument.

By Hiss (Cabanes--Enguehard~\cite[Theorem~9.12(ii)]{CE04}) take
$\theta\in\mathrm{Irr}(H,e)$ in an ordinary series of
a semisimple $p'$-element. Since the corresponding character of
the maximal torus has order prime to $p$, it is trivial on $P$
in the centre of $H$. Thus $\theta$ is trivial on $P$ and is the
unique character of the block of $H/P$ dominated by $e$,
which has defect $0$ by \cite[Theorem~6.7.6(iv)]{Linck}.
By Bonnaf\'e, Dat and Rouquier~\cite[construction preceding
Proposition~4.11 and Theorem~4.14]{ar151104714}, this element
has the given global geometric
class. Indeed $P$ is contained in every rational maximal
torus of this centraliser, which is also a maximal torus
of the whole group. The map on series uses the same character
of this torus.

Compute the contribution to the character degree. On a set of $b_*$ coordinates in the dual Levi subgroup the action on eigenvalues after $\ell$ steps is
\[
        \lambda\longmapsto
 \begin{cases}
    \lambda^{q^\ell}&(\epsilon=1),\\
    \xi/\lambda^{q^\ell}&(\epsilon=-1),
 \end{cases}
\]
with $\xi=1$ in (a). This follows by writing the opposite
coordinates as $\xi/\lambda$. An orbit of length $k$ with
multiplicity $c$ gives a factor of the connected centraliser
with group of rational points $\mathrm{GL}_c(q^{\ell k})$ if
$\epsilon^k=1$ and $\mathrm{GU}_c(q^{\ell k})$ otherwise.
Indeed the action on the first eigenspace determines the actions on the others in its orbit. After $k$ steps duality occurs precisely when the sign is
$-1$. In $J$ this describes the kernel of the common
multiplier on the dual side. The additional scalar torus
contributes $(q-1)_p$ once, also on the group side. Indeed
scalars times the centraliser in the subgroup of multiplier $1$ map onto this
dual centraliser by the isogeny with kernel of order $2$.
Both the $p$-part of the order and the unipotent degrees
are unchanged by this isogeny, by oddness of $p$ and
Cabanes--Enguehard~\cite[Proposition~15.9]{CE04}. In (a) the linear or unitary
factors are direct factors. It suffices to use Jordan
decomposition on these alone, since the character of the factor on the fixed space
contributes an integral power of $p$ with nonnegative
exponent to the order of the defect group.

By the degree formula for Jordan decomposition in
Digne and Michel~\cite[Theorem~11.5.1 and Proposition~11.5.6]{DM20} and the unipotent hook
formula of Fong--Srinivasan~\cite[(1.15)]{FS82}, the contribution of
this orbit to $(|H|/\theta(1))_p$ for its unipotent
partition $\beta$ of $c$ is
\[
          \prod_{B\in\beta}
                    (q^{\ell k u_B}-\epsilon^{k u_B})_p
                  \ \ge\ (Lp^v)^c ,
\]
where $u_B$ is the hook length at the box $B$. Indeed each factor equals $Lp^v(ku_B)_p$ since $p$ is odd and $p\mid q^\ell-\epsilon$. Every other
contribution is at least $1$. The scalar torus in $J$ accounts for
the same factor $(q-1)_p$ in the defect and in $|P|$. On each
summand the product is at least the order $Lp^v$ of its group of
projected scalars. As $\theta$ has defect $0$ on $H/P$, the total equals $|P|$, and equality holds on
each summand. Consequently there is exactly one orbit there,
$c=1$, $k=b_*$ and $p\nmid k$. This proves the
assertion on defect $0$ in (a). In (a) the orbit is given by a single eigenvalue $+1$
or $-1$, giving the trivial or quadratic character of the torus.
In (b) its length is at most $2$. In (c), for $\alpha^2=\xi$
one has $\alpha^q=-\alpha$ and $\xi/\alpha=\alpha$.
The length is $2$ for odd $h$ and $1$ for even $h$.

Next determine the action of the normaliser. The
powers of $q$ and inversion on each orbit of weights, and the permutations of summands with equal
$\ell$, $\epsilon$ and $b_*$ are realised rationally. One may choose dual bases cyclically
along a positive orbit and a unitary basis on completing a negative orbit. Equivalently one centralises the signed permutation induced by the Frobenius map in the Weyl group of an adapted torus
and uses Lang's theorem on that torus to lift its rational
Weyl elements. In odd orthogonal dimension correct determinant
by the scalar on the fixed space. Lifts through $J$ exist by
Lang's theorem on the scalar torus. Conversely, the action on
$P$ must preserve the multiset of weights and commute with the
$q$-power map. This gives just the powers of $q$, inversion and
permutations. In $J$ this determines the action on $P$ since
conjugation fixes the scalar kernel pointwise and preserves the
unique odd-order lifts through the spin isogeny.

For (a) the representatives act on the factor on the fixed space
by inner automorphisms, so the characters of the tori determine their
effect on $\theta$. For $J$, both the general spin group and its
algebraic Levi subgroup have connected centre. Indeed the lattice
spanned by all simple roots is saturated, so the same holds for
a subset. The dual groups have simply connected derived group
and hence connected semisimple centralisers. Thus preservation of
the eigenvalue multisets on the weight summands and of the
geometric semisimple class on the fixed space gives rational
conjugacy. On the weight summands one can conjugate back by
elements of multiplier $1$ since the matrix centralisers are
connected.

By Cabanes--Enguehard~\cite[Theorem~15.8]{CE04}, for $J$ and its
Levi subgroups the scalar products with Deligne--Lusztig characters
of maximal tori distinguish the ordinary irreducibles in each
series, since all components are classical. Conjugation by a rational normaliser element takes each
induction to that for the image torus and character.
A central twist multiplies the dual element by the corresponding
central element. It therefore suffices, after conjugating the dual
element back, to preserve the rational classes of maximal tori
in its centraliser. On the weight summands the centraliser
factors are themselves tori. On the fixed space the rotations
and permutations act trivially up to inner-diagonal conjugation.
This preserves rational torus classes, since these are determined
by Frobenius conjugacy in the Weyl group. Thus the calculation
determines whether the automorphism fixes $\theta$.

If $v>0$, then the rotation by $q^{2h}$ on just that summand
has nontrivial $p$-power order on $P$ and preserves the eigenvalue multisets
computed above. Indeed the eigenvalues are fixed by
the $q^2$-power map. For a negative cycle, passage to the
opposite space preserves each eigenvalue by (a) or (c). This contradicts the $p'$-order of the
inertial quotient. Thus $v=0$. In (a) a $p$-cycle within
either set of summands with the same character of the torus is excluded in the same way. In (c) choose
the first weight to have eigenvalue $\alpha$ on every
summand, rotating once if necessary. All permutations fix
these multisets, so $w<p$. Inversion on a dual coordinate acts
as $\lambda\mapsto\xi/\lambda$, and rotation by $q$
changes $\alpha$ to $-\alpha$. For odd $h$ every power of $q$
and inversion preserve the pair $\{\alpha,-\alpha\}$. For even
$h$ only even powers of $q$ preserve $\alpha$, and inversion
is already given by $q^h$.

Finally in (c) twisting by the quadratic character obtained from the norm
multiplies the dual element by $-I$. On each summand with nontrivial
weights this preserves the pair $\{\alpha,-\alpha\}$ for odd $h$
and changes the single eigenvalue for even $h$. On the dual factor for the
fixed space, as on the global dual group, the Frobenius map
interchanges the two eigenspaces whenever they occur. On these
spaces the two semisimple elements are geometrically conjugate by an isometry
interchanging the eigenspaces and hence rationally conjugate by
connectedness of the centraliser. The induced action on the symplectic centraliser
factor over $q^2$ is $F_q$ up to inner-diagonal conjugation,
as is seen by writing a pair of coordinates as $(g,F_qg)$.
This action preserves the signed cycle types, hence the rational
torus classes. When there is no symplectic factor on the fixed
space only the torus factors have to be considered. By the same scalar product argument the quadratic
twist has the stated effect on $e$ and fixes every ordinary
character of the global $p'$-series. The global block contains such
a character by Hiss as above, so the twist fixes this block.
\end{proof}

\begin{lemma}\label{bcj:weight}
Let $b$ be a block of $kG$ with abelian defect group $D$.
Then there is a bijection, equivariant under all automorphisms
stabilising $b$ and $D$, between the $G$-conjugacy classes of weights of $b$
and the isomorphism classes of simple modules of the Brauer correspondent $b'$.
\end{lemma}
\begin{proof}
For a weight with subgroup $P$ write $N=\Norm_G(P)$ and
$C=\Cent_G(P)$. Its projective simple module over $N/P$
restricts to a semisimple projective module over
$PC/P=C/\Zent(P)$ by Clifford theory and freeness of the
group algebra over the subgroup algebra. Thus every constituent
belongs to a block of defect $0$. As $\Zent(P)$ is a central
$p$-subgroup of $C$, the corresponding block $e$ of $C$ has
defect group $\Zent(P)$. The block $\beta$ of
the inflated module in $N$ lies under the $N$-orbit sum of
$e$. Since $P$ is normal in $N$, $\Br_P(\beta)$ is nonzero
and is invariant under $N$. It lies under the same orbit sum,
so $\Br_P(\beta)e=e$. By block induction $(P,e)$ is a
$b$-pair. Extend $(P,e)$ to a maximal pair with defect group $D_1$.
Since $D_1$ is abelian it lies in $C$, and
$\Br_{D_1}(e)\ne0$ in $C$ by the order relation on Brauer
pairs, since $P\lhd D_1$. Thus $P\le D_1\le\Zent(P)$ and $P=D_1$.
Conversely every simple module in $b'$ is trivial on $D$
and relatively $D$-projective. It is a summand of a sum of
copies of $k[\Norm_G(D)/D]$, so gives a weight by the
unique ordinary lift of the projective simple module of the quotient.
Two weights with subgroup $D$ are
$G$-conjugate precisely when they are $\Norm_G(D)$-conjugate.

This bijection commutes with all automorphisms stabilising
the block and the defect group, since conjugation, inflation and
the unique ordinary lift do.

\end{proof}

\begin{lemma}\label{bcj:series}
Let $s$ be a rational involution in the adjoint group dual to a spin group of type $\mathsf{B}$ or to a symplectic group, where $q$ and $p$ are odd and $p\nmid q$. Then the rational Jordan equivalence for $s$ has the following properties. After the indicated algebra
isomorphisms, inner automorphisms are understood on the block
algebras, or on their sums.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that in type $\mathsf{B}$ the two symplectic eigenspaces in the dual covering group both have dimension $2a$. Then for the split rational class the endoscopic category is equivalent to the category of modules in the blocks of $J_a\wr C_2$ lying over products of unipotent blocks of the base group, where $J_a=\mathrm{SO}_{2a+1}(q)$. Up to an inner automorphism, the diagonal automorphism acts by twisting with the sign character of the quotient $C_2$. The field automorphism preserving the pinning acts on both factors and fixes the element interchanging them.
\item Under the same dimension hypothesis in type $\mathsf{B}$, for the other rational class the unipotent category of the identity component may be taken on $\mathrm{SO}_{2a+1}(q^2)$. The nontrivial component acts there by $F_q$ up to an inner automorphism.
The group automorphism induced by the diagonal action on the identity component
is inner, and the induced field automorphism is the corresponding field
automorphism up to inner automorphisms and possibly conjugation
by a representative of the other component.
\item Suppose that in type $\mathsf{C}$ the $(-1)$-eigenspace has dimension $2b_0$ with $b_0\ge2$. Then for the disconnected factor the unipotent category is equivalent to that for the full orthogonal group of the given form. Up to an inner automorphism the diagonal automorphism acts by tensoring with the determinant. A field automorphism preserving the pinning induces the corresponding field automorphism up to inner automorphisms and conjugation by a representative of a component.
\end{enumerate}
\end{lemma}

\begin{proof}
Inflate the component character to the rational extension and tensor with it.
For the passage to rational points use Eteve
\cite[\S2.5, Definition~5.7.4, Theorem~5.9.1,
Corollary~5.9.2 and Remark~5.10.2]{ar250104113}. At a split torus
representative with component group of order $2$ choose a lift
$\dot v$ in the torus normaliser of the nonidentity Weyl
element representing the component and preserving the positive
system of the connected subsystem. By the relative pinning construction the component
of the endoscopic group is the coset $\mathbf{H}\dot v$ for the
connected group $\mathbf{H}$, with conjugation on the simple root groups
given by the relative pinning and with $\dot v^2$ computed in the original torus normaliser. For $F=F_q$ the two rational classes give fixed
points for $F$ and $\mathrm{Ad}(\dot v)F$, respectively. The unipotent
condition is imposed by restriction to the rational points of the
identity component. An automorphism $u$ commuting with $F$ and stabilising the twisted conjugacy class of $\dot v$ is represented
on the twisted group by $\mathrm{Ad}(z)u$, with
\[
                    z\,u(\dot v)F(z)^{-1}=\dot v .
\]
One can take $z\in\mathbf{H}$ by Lang's theorem. Other
choices change the answer by conjugation in the
rational extension. There is also the character of
Eteve~\cite[(25) and Theorem~5.12.5]{ar250104113}. It is trivial
for a field automorphism preserving the pinning and is the sign character of the component group for a nontrivial
diagonal automorphism, since the injection of the component group into the
fundamental group of the adjoint dual is then an isomorphism.

Recall the central quotient argument used here.
For a central isogeny of degree $2$ between connected reductive
groups over $\mathbb{F}_q$, write $J$ for the group of rational
points of the target. The image on rational points has index $2$
by Lang's theorem. Write $\eta$ for the corresponding character
of $J$. The unipotent blocks correspond by restriction along the
isogeny. On dual tori a $p$-element lifts uniquely to a $p$-element,
and this lift is rational whenever the given element is. To see that
Deligne--Lusztig induction from a rational maximal torus commutes
with this restriction, consider the two Deligne--Lusztig coverings
of the same variety of Borel subgroups. The isogeny gives a map
between them equivariant for the homomorphism on rational points
of the tori. Extension of the structure group along this
homomorphism gives an isomorphism of torsors, as one sees on each
geometric fibre. Thus the two local systems agree when the torus
character on the target is composed with the homomorphism of tori.
By Brou\'e--Michel and Hiss (Cabanes--Enguehard~\cite[Theorem~9.12]{CE04})
the ordinary series for $p$-elements give the unipotent block sum.
The characters of the tori in question have $p$-power order, so the rational
central kernel acts trivially on this sum on the source. The
restriction of $\eta$ to every rational maximal torus of $J$ is
nontrivial, by Lang's theorem on its inverse image. Thus twisting
by $\eta$ takes these series to a disjoint sum.
By Clifford theory the ordinary characters in the unipotent sum for $J$
restrict irreducibly and distinctly. There is no cancellation
between different such characters on restricting a
Deligne--Lusztig character. Every ordinary character in the
unipotent sum on the source occurs with nonzero coefficient in
such a restriction, since the dual torus elements lift.
In the group algebra
of $\ker\eta$ the corresponding idempotent is therefore the sum of
the two idempotents for $J$ just considered. This equality holds over
a splitting valuation ring and hence also after reduction. Thus if
$c$ denotes the unipotent block sum of $J$, then the fixed algebra
under $\eta$ in $kJc\oplus kJ\eta(c)$ projects isomorphically to
$kJc$. Indeed its elements are exactly $x+\eta(x)$ for $x\in kJc$.
If $J$ is normal in a finite group $Y$, the idempotent $c$ is
$Y$-invariant and $\eta$ extends to a character $\widehat\eta$ of
order $2$ of $Y$, then the same projection gives
\[
 k[\ker\widehat\eta]\big(c+\eta(c)\big)\simeq kYc .
\]
Indeed the terms fixed by $\widehat\eta$ have support in its kernel.
The projections commute with automorphisms preserving each of
the two sums and the character $\widehat\eta$. In using
this argument on the original side, a central character is
read from the corresponding character of the torus. In particular the spin centre
acts trivially for a rational symplectic lift of the dual element,
since the character of the torus then factors through the adjoint
group. The unipotent central character on the endoscopic
side alone would not imply this.

In (a) and (b) one can take the geometric representative to
be the projective class of $\mathrm{diag}(I_{2a},-I_{2a})$ on the two
symplectic spaces. The split rational class has the two spaces
individually rational. For a nonsquare multiplier the Frobenius map
interchanges the spaces, giving the other class. The character
lattice of $\mathbf{H}$ contains the integral coordinates and
the simultaneous half-sum, whence
\[
              \mathbf{H} =
      (\mathrm{Spin}_{2a+1}\times\mathrm{Spin}_{2a+1})/
                              \langle(-1,-1)\rangle .
\]
The remaining central kernel of order $2$ is the centre of $\mathrm{Spin}_{4a+1}$. Choose $\dot v$ above the permutation interchanging the two sets of hyperbolic pairs in the odd special orthogonal group.
Its square is central. If the second pinning is chosen as the image of the first under conjugation by $\dot v$, then conjugation by $\dot v$ simply interchanges the two sets of root groups.
This choice is defined over the prime field, since the
discrepancy of $\dot v$ under the prime field map is central.

Write $\eta_a$ for the quadratic character of $J_a$ given by the spinor norm. In the adjoint product the obstruction for a rational pair
$(g_1,g_2)$ to lift to $\mathbf{H}^F$ is
$\eta_a(g_1)\eta_a(g_2)$. For $\dot v$ the obstruction
$F(\dot v)\dot v^{-1}$ is the spinor norm of the permutation.
Its $(-1)$-eigenspace is a sum of $a$ hyperbolic planes,
so its spinor norm is the square class of $(-1)^a$. Let $\gamma=1$
if $(-1)^a$ is a square in $\mathbb{F}_q^\times$ and $\gamma=-1$ otherwise.
Consequently the image on rational points in (a) consists precisely of
\[
       (g_1,g_2)\iota^e,\qquad
       \eta_a(g_1)\eta_a(g_2)\gamma^e=1 ,
\]
where $\iota$ acts by interchange. Projection as above
applies since the character with this kernel restricts to
$\eta_a\boxtimes\eta_a$. Conjugation by a rational
adjoint torus element acts on this image by the corresponding
pair in $J_a^2$. The field automorphism preserving the pinning acts entrywise, since it
fixes the image of $\dot v$. This proves (a), including the
assertion on the sign.

For (b), a fixed class in $\mathbf{H}$ is represented by
$(x,\delta F_qx)$, where $F_{q^2}x=x$ and $\delta=\pm1$.
Modulo the simultaneous sign this gives
$\Omega_{2a+1}(q^2)\times C_2$, with the central factor
acting trivially on the unipotent block sum. Any rational component representative
acts on the first adjoint coordinate by $F_q$ followed by
conjugation in $\mathrm{SO}_{2a+1}(q^2)$. Indeed its image
in the adjoint product with interchange is of the form
$(g,F_qg)\iota$ with $F_{q^2}g=g$. For a field automorphism
the image of $z$ in this Lang equation is fixed
by the twisted Frobenius map, since $u(\dot v)\dot v^{-1}$ is central.
For conjugation by a rational adjoint torus element $t$
it is the product of the image of $z$ with the pair given
by $t$ that is fixed. Thus both corrections on the first
coordinate act by conjugation in $\mathrm{SO}_{2a+1}(q^2)$. They act
by inner automorphisms on the projected algebra. This proves (b) without a
splitting assumption on the rational extension.

In (c) the root lattices of the two subsystems lie in
separate coordinate sets, and the character lattice of the whole group
is the direct sum of the integral lattices there. The
component representative changing the sign of one negative
coordinate lies in the corresponding symplectic factor, so
the symplectic factor corresponding to the positive eigenspace is unaffected. On the negative
factor it induces the graph automorphism $\tau$ interchanging the two end nodes, up to adjoint conjugation. For type $\mathsf{D}_2$ this interchanges the two factors.
After an adjoint change of coordinates by Lang's theorem,
the Frobenius map is $F_0=F_q$ or $\tau F_q$. Modulo the vector
centre both rational extensions, the endoscopic one and
the full orthogonal one, embed in
\[
             (\mathbf{PSO}_{2b_0})^{F_0}
                         \rtimes\langle\tau\rangle .
\]
Indeed the action on the connected adjoint group by conjugation
is faithful after this quotient since
$\tau$ is outer. The image of the identity component has index $2$ in the
rational adjoint group, and the component is attained by
Lang's theorem. Hence both images have index $2$ in the
group just defined. Their quotient characters both restrict
to the nontrivial character of the quotient of the base group by this image.
For each image take $J=(\mathbf{PSO}_{2b_0})^{F_0}$ and
$Y=J\rtimes\langle\tau\rangle$ in the preceding projection.
The two quotient characters extend the same nontrivial character
of $J$ and both have order $2$. Thus both algebras over the
unipotent blocks of the identity component are isomorphic to
$kYc$ for the same unipotent sum $c$ of $J$. Both projections
commute with twisting by the sign of $Y/J$. In these coordinates
the induced map on the adjoint factor has the form
$\mathrm{Ad}(g)\tau^e F_{r^i}$. Indeed, before the adjoint
change of coordinates the torus maps are field powers followed by
signed permutations. Modulo the Weyl group of type $\mathsf{D}_{b_0}$
these permutations give only $1$ and $\tau$, also for $b_0=4$.
The adjoint change affects only the inner factor.
Since the map commutes with $F_0$
and the adjoint group has trivial centre, $F_0(g)=g$.
For a diagonal automorphism one can take $e=i=0$. The rational extension
is detected by its conjugation on the connected adjoint
group, so the same calculation determines the group map
on the component. This proves (c).
\end{proof}

\begin{corollary}\label{bcj:residue}
Let $\chi$ be a quadratic unipotent character of defect $0$ of $\mathrm{SO}_{4a+1}(q)$, where $a>0$, $q$ and $p$ are odd and $p\nmid q$. Suppose that the corresponding symplectic involution has two eigenspaces of dimension $2a$ and the two corresponding unipotent characters agree, and that tensoring with the quadratic character given by the spinor norm fixes $\chi$. Then every field automorphism preserving the pinning fixes each of the two constituents of $\chi$ on $\Omega_{4a+1}(q)$, also after reduction.
\end{corollary}

\begin{proof}
The constituents are distinct by Clifford theory. Inflate
them to the spin group. They belong to the rational series of the split
projective involution of Lemma~\ref{bcj:series}(a). Indeed, choose
a Deligne--Lusztig character in which $\chi$ occurs with nonzero
coefficient and restrict along the central isogeny. Its dual torus
element maps to that involution. Neither constituent can cancel,
since each induces to $\chi$ by Clifford theory. Use the action
on ordinary characters obtained by reduction at a different prime
as explained just before \emph{Exactness}. The ordinary unipotent characters
of $J_a$ are field-fixed. Indeed $J_a$ is adjoint of type $\mathsf{B}$.
The scalar products with the inductions of the trivial characters
of rational maximal tori distinguish its unipotent characters
by Cabanes--Enguehard~\cite[Theorem~15.8]{CE04}. The field automorphism preserves
the signed cycle type of each rational torus and hence these
scalar products. In rank $1$ the two characters are the trivial
and Steinberg characters.
In the wreath product distinct factors give one induced
character. For equal factors the tensor square of the same
field intertwiner commutes with either choice of sign of
interchange. Thus all these characters are fixed. The two
constituents have defect $0$ since the index is prime to
$p$, so reduction preserves their distinctness and the field
action.
\end{proof}

Suppose now that $q$ and $p$ are odd, $p\nmid q$, $n\ge3$ and $G=\mathbf{G}^F$ is the symplectic or spin group on the simply connected root datum. Let $s\in(\mathbf{G}^*)^{F^*}$ be the semisimple $p'$-element associated with $b$. Write $\mathbf{C}=\Cent_{\mathbf{G}^*}(s)$ and $\mathbf{L}^*=\Cent_{\mathbf{G}^*}(\Zent^\circ(\mathbf{C}))$. A torus centralising $\mathbf{C}$ centralises $s$ and thus lies in $\Zent^\circ(\mathbf{C})$. Hence $\mathbf{L}^*$ is the minimal Levi subgroup containing $\mathbf{C}$. In symplectic type the dual group is odd special orthogonal. The Levi subgroup acts on the sum of the $1$- and $(-1)$-eigenspaces and preserves each eigenspace in every other reciprocal pair. In particular even a $(-1)$-eigenspace of dimension $2$ gives no extra central torus, because simultaneous improper isometries of the two eigenspaces for $1$ and $-1$ invert its torus. On the other pairs the independent reciprocal scalars give the desired torus. The component group of $\mathbf{C}$ has order at most $2$.

For the spin group take a rational lift $\widetilde s$ in the conformal symplectic group of multiplier $\xi$, using Lang's theorem on the torus of scalars. The lift can be taken of $p'$-order by removing its scalar $p$-part. A projective centraliser element takes $\widetilde s$ to $\pm\widetilde s$ since conjugation preserves the multiplier. The centraliser of the lift is connected since the derived group of the conformal group is simply connected. Again the component group has order at most $2$. If $\lambda^2\notin\{\xi,-\xi\}$ occurs, let the scalars $t,t,t^{-1},t^{-1}$ act on the eigenspaces for
\[
                 \lambda,-\lambda,\xi/\lambda,-\xi/\lambda
\]
when $\widetilde s$ is conjugate to $-\widetilde s$, and use only the reciprocal pair otherwise. These scalars give a noncentral torus centralising $\mathbf{C}$, so the Levi subgroup is proper. No rationality of an individual eigenvalue is required. In both groups $\mathbf{C}=\mathbf{C}^\circ\mathbf{C}^{F^*}$ by Lang's theorem, since the Frobenius map fixes the components.

Now check invariance under automorphisms when $\mathbf{L}^*$
is proper. Write $H=\mathbf{L}^F$ for its dual rational group
on the original side. In the natural representation, using the orthogonal
image for the spin group, the Frobenius map permutes the pairs
$V_i,V_{-i}=V_i^*$ of spaces of this Levi subgroup. A cycle of length
$a$ gives a linear or unitary factor over $\mathbb{F}_{q^a}$ in this
representation according as $F^a$ preserves the two spaces or
interchanges them.
Choose the parabolic subgroup of Lemma~\ref{dnew:angle}\textup{(i)}.
Here $p\nmid q$, so that result applies to the inner-diagonal and
field automorphisms preserving $\mathbf{L}$.

Write $e_s^H$ for the series idempotent of $H$, and let $T$ be the
stabiliser of $(\mathbf{L},e_s^H)$ in $A$. The automorphisms
of $G$ are products of inner-diagonal and field automorphisms by
Steinberg's theorem for the simple quotient (Carter~\cite[Theorem~12.5.1]{Carter72}) and perfectness of $G$. Such
products act on the $F$-stable Levi subgroups, since changing the
exponent of the field map by $f$ does not change those subgroups.
Then
\[
                         A=GT,\qquad G\cap T=H .
\]
In fact $A$ preserves the rational series of $b$. The construction
of $\mathbf{L}^*$ commutes with the action on the rational class
of $s$ by Ruhstorfer~\cite[\S2.9]{ar201004468} and the
definition of $\mathbf{L}^*$. Thus after rational conjugation it
suffices to assume that the automorphism preserves $\mathbf{L}$. A rational element conjugating one dual element
to the other then normalises $\mathbf{L}^*$. The corresponding
element of the relative Weyl group on the original side has a
rational representative by Lang's theorem for the connected
group $\mathbf{L}$. This gives the first equality. For the second,
a rational normaliser element on the dual side fixing the
$(\mathbf{L}^*)^{F^*}$-conjugacy class of $s$ lies in
$(\mathbf{L}^*)^{F^*}\mathbf{C}^{F^*}=(\mathbf{L}^*)^{F^*}$.

Since $\mathbf{C}=\mathbf{C}^\circ\mathbf{C}^{F^*}$,
$\mathbf{L}^*$ satisfies the minimality hypothesis of
Lemma~\ref{dnew:angle}\textup{(ii)}. Every element of $T$ fixes $b$
and $e_s^H$. Hence the splendid Rickard equivalence of that lemma
takes $b$ to a $T$-invariant block $c$ of $kH$, and $T$ preserves
the homotopy class of the bimodule complex for the two blocks
without any shift.

Choose $D$ first as a defect group of $c$. For the
reduced complex between the two blocks the vertices are contained up to
conjugacy in $\Delta H$ by Bonnaf\'e--Dat--Rouquier~\cite[Corollary~3.8]{ar151104714},
since the common normaliser of the parabolic subgroup and its
Levi complement is $\mathbf{L}$.
A nonzero Brauer construction of a term at $\Delta R$ requires
$\Br_R(c)\ne0$, so the vertices are contained up to conjugacy
in $\Delta D$. The Rickard identities give $D$ as a defect
group of $b$ as well. In fact applying the tensor formula in the
proof of Lemma~\ref{ja:degrees} at the diagonal of a defect group
of either block gives a nonzero Brauer construction of a term of
the complex at a graph with that projection. The other projection
has the same order and is conjugate into a defect group of the
other block. Thus the orders agree. For the projection $D$ on the
$H$-side, the vertex bound by $\Delta H$ makes the other projection
$G$-conjugate to $D$, so $\Br_D(b)\ne0$.

Since $\mathbf{G}$ is simply connected, the derived group of
$\mathbf{L}$ is simply connected. Its fixed points form a direct
product of special linear or special unitary groups of degree at least $2$
over the fields
of the cycles and at most one smaller group of the original type.
The quotient of $H$ by this product embeds into the rational points
of a torus. The solvable factors are $\mathrm{SL}_2(3)$ and
$\mathrm{SU}_2(3)$, including the groups of rank $1$ of type
$\mathsf{B}$ or $\mathsf{C}$ isomorphic to $\mathrm{SL}_2(3)$. The remaining
factors are quasisimple. Their product is the last term of the
derived series of $H$, since it is perfect with solvable quotient.
In particular it is normal in $T$. The same observation applies in
Section~\ref{bcnew:paired}. The blocks covered by $c$ in this
product have abelian defect, since their defect groups are
conjugate to subgroups of $D$. Since $T/H\simeq A/G$, the index is prime
to $p$. By \textup{(i)} in Section~\ref{bcnew:inputs} and induction
on the rank, applied also to the central quotients of the factors,
there is a graded
derived equivalence compatible with the Brauer map for $c$ and
$T$. Lemma~\ref{dnew:square} now gives the assertion for $b$ and $A$.

\subsection{Split centralisers and the tori of rank $2$}\label{bcs:sec}\label{gr:11.5}

First consider maximal tori. For split centralisers with a possibly nontrivial semisimple part, use a corner of the block algebra.

\begin{lemma}\label{bcs:torus}
Let $\mathbf{G}$ be simply connected of type $\mathsf{B}_n$ or $\mathsf{C}_n$, let $F$ be the split Frobenius map over $\mathbb{F}_q$ with $G=\mathbf{G}^F$ quasisimple, and let $b$ be a block of $G$ with defect group $D$. Suppose that one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a split maximal torus $\mathbf{T}$ or a maximal torus $\mathbf{T}$ of type $-1$ such that $D=T_p$ for $T=\mathbf{T}^F$ and $\Cent_{\mathbf{G}}(D)=\mathbf{T}$.
\item $n=2$, $p$ is odd, $p\mid q\pm1$ and $D$ is noncyclic.
\end{enumerate}
Then $b$ satisfies \eqref{eq:brauercompat}.
\end{lemma}
\begin{proof}
Under \textup{(i)} necessarily $p\nmid q$, since otherwise
$T_p=1$ and its algebraic centraliser is $\mathbf{G}$.
On the real cocharacter space the two actions of $q^{-1}F$ are $1$ and $-1$. Any regular
vector is an eigenvector. A block idempotent of $kT$ is given by
a character of $T_{p'}$. Inner-diagonal automorphisms are
induced by conjugation with rational points of the adjoint
group. These conjugations commute with $F$, as do the field automorphisms
preserving the pinning. In rank $2$ and characteristic $2$, include the
exceptional isogeny $\rho$. For a split choice of root homomorphisms
$\rho^2=F_2$ and $F=F_2^f$, so $\rho$ is bijective on geometric
points and commutes with $F$. These maps induce all
automorphisms of $G/\Zent(G)$ by Steinberg~\cite[Theorem~3.2]{Stein60}.
They therefore give all automorphisms of $G$, since $G$ is perfect
and two lifts differ by a homomorphism to $\Zent(G)$.
In particular a representative stabilising the pair
stabilises $\mathbf{T}$ by the algebraic centraliser hypothesis.
Lemma~\ref{reg:torus} therefore applies, since it allows all such
isogenies, including $\rho$.

In case \textup{(ii)} take $\epsilon\in\{1,-1\}$ with $p\mid q-\epsilon$.
Let $P=T_p$ in the split torus for $\epsilon=1$ and in the torus of type $-1$ for $\epsilon=-1$. The order
formula gives $P\in\operatorname{Syl}_p(G)$ and
$P\simeq C_{(q-\epsilon)_p}^2$.
After conjugation $D\le P$. If $D$ is noncyclic,
then its subgroup of elements of order dividing $p$ has rank $2$
and equals $P[p]$.
The four weights of $D$ on the symplectic space are distinct, including at
$p=3$, so its algebraic centraliser is $\mathbf{T}$. For a
maximal pair $(D,e)$, $P$ centralises $D$ and fixes $e$, with
$\Br_P(e)=e$ inside the torus. Thus $(D,e)\le(P,e)$ and $D=P$.
For odd $p$ dividing $q-\epsilon$, in any rank
the same centraliser calculation for the full
torus $p$-part follows from the distinct reciprocal coordinate
weights, with one additional zero weight on the odd orthogonal
space. For the spin covering in odd characteristic take the
inverse image of this algebraic torus, since the kernel has order
$2$.
\end{proof}

\begin{lemma}\label{bcs:cuspidal}
Let $\mathbf{H}$ be a connected reductive group with Frobenius map
$F$ over $\mathbb{F}_q$, $H=\mathbf{H}^F$, $p\mid q-1$ and $e$ a
block of $H$ with defect group $D\le\Zent(\mathbf{H})^F$.
Suppose that for every proper rational parabolic subgroup of
$\mathbf{H}$ with rational Levi complement $\mathbf{K}$ and
unipotent radical $\mathbf{V}$,
\[
                    D<\Zent(\mathbf{K})^F_p.
\]
Then the average over $V=\mathbf{V}^F$ annihilates $kHe$ for each such
parabolic subgroup. Moreover, the Harish-Chandra restriction of
each ordinary irreducible character in $e$ to each such rational
Levi complement is zero.
\end{lemma}

\begin{proof}
By the theorem of Brou\'e--Michel and Hiss
\cite[Theorem~9.12]{CE04}, there is an ordinary irreducible
character $\theta$ in $e$ in a series corresponding to a semisimple
element of order prime to $p$.
It is trivial on $D$, since each character of a torus defining such a
series has $p'$-order and the centre acts on the torus cover
through that character. Hence $\theta$ is the character of a
projective lattice over $H/D$ for a sufficiently large splitting
$p$-modular system, since the image of $e$ in the quotient
is a block of defect $0$ by~\cite[Theorem~6.7.6(iv)]{Linck}.

Every constituent of Harish-Chandra restriction to
$K=\mathbf{K}^F$ again belongs to a series corresponding to
a semisimple element of order prime to $p$. Indeed, project
the ordinary regular character of $K$ onto any geometric
series corresponding to an element of order divisible by $p$.
This gives the sum of its irreducibles weighted by their
degrees. The regular character is uniform by Digne--Michel
\cite[Corollary~10.2.6]{DM20}. Hence by disjointness of the series the projection is a
linear combination of Deligne--Lusztig characters of that
series. By transitivity its Harish-Chandra induction is
orthogonal to $\theta$. Positivity of the multiplicities gives
the assertion by reciprocity.

Thus $\Zent(\mathbf{K})^F_p$ acts trivially on the $V$-fixed
space. But taking $V$-invariants of the lattice gives a
projective lattice for $K/D$, since the average is a commuting
idempotent on restriction. A nonzero such lattice is free over the group ring of
the nontrivial $p$-subgroup $\Zent(\mathbf{K})^F_p/D$. This
contradiction proves that the fixed space vanishes. Reduction
shows that the average kills the unique simple of $e$. Its
product with $e$ is an idempotent in the radical, hence $0$.
Over the complete discrete valuation ring the product of the
average with the lift of $e$ is also an idempotent. Its reduction
is $0$, so it is $0$. Thus every ordinary irreducible character
of the block has zero Harish-Chandra restriction to $K$.

The strict inequality in the hypothesis holds, in particular, when the component
group of $\Zent(\mathbf{H})$ has order prime to $p$. Indeed the
quotient of the connected centres of $\mathbf{K}$ and
$\mathbf{H}$ has positive split rank, by the rational
cocharacter defining the proper parabolic. Its fixed-point
order is divisible by $q-1$, and the quotient on fixed points
is onto by Lang's theorem. A central $p$-subgroup of $H$ is
contained in every defect group, so $D=\Zent(\mathbf{H})^F_p$.
\end{proof}

\begin{lemma}\label{bcs:split}
Let $G$ be a split finite reductive group, $p\mid q-1$ and
$(D,e)$ a maximal pair for $b$. Suppose that $H=\Cent_G(D)$
is the group of rational points of a Levi subgroup $\mathbf{H}$
of a rational parabolic subgroup, $D\le\Zent(\mathbf{H})^F$ and
$H=D\times H_0$. Suppose that $D<\Zent(\mathbf{K})^F_p$ for every
rational Levi complement $\mathbf{K}$ of a proper rational parabolic
subgroup of $\mathbf{H}$. Then the Green correspondent of
$kGb$ on restriction to $G\times\Norm_G(D)$ induces a splendid
Morita equivalence with $k\Norm_G(D)b'$.
\end{lemma}
\begin{proof}
Write $N=\Norm_G(D)$ and $I=\Norm_G(D,e)$. Then $D=\Zent(H)_p$,
$\Norm_G(H)=N$, and $I/H$ has $p'$-order by~\cite[Theorem~6.7.6(v)]{Linck}. The algebra $kHe$ is a matrix algebra
over $kD$ since the block on $H_0$ has defect $0$. Choose a
diagonal matrix unit $j$ of rank $1$.

Take a rational parabolic $HV$ and let $a$ be the average over
$V$. The first step is to prove
\begin{equation}\label{bcs:size}
 \dim j a kG a j\ \le\ \dim j kI j=|D||I:H|.
\end{equation}
For a Weyl representative $w$ outside $N$, $H\cap{}^wV$ is the
unipotent radical of a proper rational parabolic subgroup of $H$.
Indeed, take a cocharacter defining $HV$ in the common split
maximal torus and use its $w$-conjugate in the algebraic Levi
subgroup with rational points $H$. If this
gives the whole Levi subgroup, then the algebraic Levi subgroup
lies in its conjugate, hence is equal to it. The average over
this radical kills $e$ by Lemma~\ref{bcs:cuspidal}. It commutes with $a$ and acts as
the identity on $wa$. Hence $eawa=0$. For $w\in N\setminus I$,
$eawae=0$ by orthogonality. In parabolic double cosets
the two additional Levi factors commute with $a$ and the
radical factors are absorbed. Thus $j a kG a j=a j kI j a$.
Each $H$-coset in $I$ contributes $|D|$ to $\dim j kI j$,
since $j$ and its conjugate are matrix idempotents of rank $1$
over $kD$. This proves \eqref{bcs:size}.

Since $\Cent_V(D)=1$, one has $|V|=1$ in $k$ and $\Br_D(a)=1$.
The idempotent $bja$ has Brauer image $j$ since $\Br_D(b)e=e$.
The image of any decomposition into primitive idempotents
therefore has exactly one nonzero term as $j$ is primitive. A primitive summand
$i$ in $(kGb)^D$ with nonzero image is a source idempotent and
has image $j$. Thus $\dim i kG i\le |D||I:H|$.

For the passage from the dimension bound to the Green
correspondent use the argument of Linckelmann
\cite[Proposition~6.7.4 and Theorem~6.15.1]{Linck} in this
case. In $B=e(kGb)^De$ multiplication by $b$
embeds $kHe$ since the Brauer map is a left inverse. Its matrix
units give an isomorphism from $B$ to a matrix algebra over $C=B^H$, since
$kD$ acts centrally. On $C$ the Brauer map followed by
augmentation of $kD$ gives an $I/H$-invariant homomorphism
\[
                C\longrightarrow kD e\longrightarrow k .
\]
The idempotent of this simple factor of $C/\operatorname{rad} C$
lifts to $f\in C^{I/H}$, by averaging lifts and lifting
idempotents through nilpotent ideals. Then $\Br_D(f)=e$ and
$fj$ is primitive in $(kGb)^D$. The idempotents $fj$ and $i$
are conjugate there, since their images are the same nonzero
primitive idempotent under the surjection
$(kGb)^D\to kH\Br_D(b)$. Indeed, for a quotient of finite-dimensional
algebras the conjugacy classes of primitive idempotents with
nonzero image correspond bijectively to the conjugacy classes
of primitive idempotents of the quotient.

Multiplication by $f$ embeds $kI e$ into $f kG f$. Indeed
project $f$ onto $kI$ by taking only the coefficients of elements of $I$. The result is
$e$ modulo $(\operatorname{rad} kD) kI$, since each nonfixed
$D$-orbit in $I$ maps to $0$ on passing to $I/D$. Hence this
projection is a unit in $kI e$, and the projection is right
$kI$-linear. By the dimension bound and the conjugacy of $fj$
and $i$, multiplication by $f$ maps $j kI j$ isomorphically
onto $fj kG fj$. This is an isomorphism of $D$-interior algebras
since it sends $dj$ to $dfj$ for each $d\in D$. As $j$ is full in
$kI e$, inserting $e=\sum u_i j v_i$ on both sides of any element
of $f kG f$ proves surjectivity on the whole algebra.

Now $f$ is full in $kGb$ since $fj$ is a source idempotent.
Recall that fullness follows also by writing $b$ as a relative
trace from $D$, splitting the element traced by primitive
idempotents of $(kGb)^D$ and using locality of $\Zent(kGb)$.
A term with invertible trace has nonzero Brauer image, since
the kernel of $\Br_D$ is a sum of traces from proper subgroups
of $D$ and their traces to $G$ have zero Brauer image at $D$. Its supporting primitive
idempotent is conjugate to $fj$ after conjugation by an element of $N$, by
conjugacy of maximal pairs and the same quotient argument.
Also $e$ is full in $kNb'$, with corner $kI e$, since the
distinct $N$-conjugates of $e$ sum to $b'$. Consequently the
Morita bimodule obtained is
\[
 kGf\otimes_{kI e} e kN\ \simeq\ kG F,\qquad
                   F=\sum_{x\in I\backslash N}x^{-1}fx .
\]
Indeed the conjugates of $f$ are supported on the orthogonal
conjugates of $e$ and multiplication maps the coset summand isomorphically onto $kG f x$. Thus the module has the ordinary right
$N$-action even if $p$ divides $|N:I|$.

It is indecomposable, as a Morita bimodule of blocks, and a
summand of the restriction of $kGb$. It has nonzero Brauer
quotient at $\Delta D$ by $\Br_D(F)=b'$. Since the block
bimodule has vertex $\Delta D$ and
$\Norm_{G\times G}(\Delta D)\le G\times N$, Green
correspondence determines this summand uniquely. It is a
trivial source module with vertex $\Delta D$, as claimed.
\end{proof}

\begin{proposition}\label{bcs:quadratic}
Let $q$ and $p$ be odd with $p\mid q-1$, and let $b$ be a block
of $G=\mathrm{Sp}_{2n}(q)$ with abelian defect. Suppose that its ordinary
irreducible characters lie in Lusztig series whose semisimple elements have $p'$-part conjugate to a fixed element $s$ satisfying $s^2=1$.
Then the Green correspondent
of $kGb$ induces a splendid Morita equivalence between $kGb$ and
its Brauer correspondent. Moreover, $b$ satisfies \eqref{eq:brauercompat}.
\end{proposition}

\begin{proof}
Take a maximal pair $(D,e)$ for $b$.
By Lemma~\ref{bcalt:root}(a) the numbers $w_+,w_-$
of torus factors with trivial and quadratic characters, respectively, are separately less than
$p$. There is no further bound needed on $w=w_++w_-$.
Here $h=1$ and the tori are split, so $D$ consists
of the independent split scalar $p$-parts on $w$ planes,
acting on each by $z,z^{-1}$.
The remaining $2(n-w)$-space is fixed. Hence
\[
       H=\Cent_G(D)=\mathrm{Sp}_{2(n-w)}(q)
                         \times(\mathbb{F}_q^\times)^w .
\]
This is a Levi subgroup of a rational parabolic subgroup, and
$D$ is a direct factor. The block $e$ has defect group $D$
by maximality, since $D$ is abelian. The component group of
the algebraic centre of the Levi subgroup has order at most
$2$. Thus the centre condition in Lemma~\ref{bcs:cuspidal}
holds and Lemma~\ref{bcs:split} applies, independently of the
block of the factor on the fixed space.

Each automorphism stabilising $b$ and $D$ preserves the
isomorphism class of the bimodule by uniqueness in Green
correspondence. Apply Lemma~\ref{dnew:square} with
$H=\Norm_A(D)$, $J=\Norm_G(D)$ and the identity equivalence
on the normaliser.
\end{proof}

\begin{proposition}\label{bcs:spin}
Let $q$ and $p$ be odd with $p\mid q-1$, and set
$G=\mathrm{Spin}_{2n+1}(q)$ and $J=\mathrm{GSpin}_{2n+1}(q)$.
Let $b$ be a block of $G$ with abelian defect and $c$ a block
of $J$ covering $b$. Suppose that the semisimple $p'$-element corresponding to
$c$ has multiplier $\xi$ and that each of its eigenvalues
$\lambda$ satisfies $\lambda^2=\pm\xi$. Then the Green
correspondent of $kJc$ induces a splendid Morita equivalence with
its Brauer correspondent. Moreover, $b$ satisfies \eqref{eq:brauercompat}.
\end{proposition}

\begin{proof}
By~\cite[Theorem~6.8.9(i)]{Linck}, there is a defect group $D^+$ of $c$
such that $D^+\cap G$ is a defect group of $b$, hence abelian. The scalar
$p$-part belongs to $D^+$ and is disjoint from $G$. As
$|J:G\Zent(J)|=2$,
$D^+=\Zent(J)_p\times(D^+\cap G)$. Write
$\pi:J\longrightarrow\mathrm{SO}_{2n+1}(q)$ for the
quotient by scalars and $R=\pi(D^+)$.

Apply Lemma~\ref{bcalt:root}(b). On the natural module $R$
acts by independent scalar $p$-parts on spaces of dimensions
$m_i\in\{1,2\}$ and contragrediently on their duals.
These are split spaces and its orthogonal centraliser in
the special orthogonal group is the split Levi subgroup
\[
 \mathrm{SO}_{2s+1}(q)\times\prod_i\mathrm{GL}_{m_i}(q),
\]
where $2s+1$ is the fixed dimension.

The inverse image is $H=\Cent_J(D^+)$. Indeed an element of this inverse image conjugates $x\in D^+$ to $xz$ with $z$ scalar.
The Clifford norm gives $z^2=1$, whence $z=1$ by the odd
order of $x$. The same calculation over the algebraic
closure places $D^+$ in the algebraic centre of the Levi subgroup.
This centre is connected, since the centre of the general spin group is
connected and any subset of the simple roots generates a
saturated sublattice of the character lattice. Furthermore
$D^+$ splits off in $H$. Take the $p$-parts of the Clifford
norm and of the linear determinants after projection by
$\pi$. This homomorphism restricts to an isomorphism on $D^+$
onto the product of the corresponding scalar $p$-groups,
as the exponents on $R$ are the $m_i$ and the exponent
on $\ker\pi$ is $2$.

Lemmas~\ref{bcs:cuspidal} and~\ref{bcs:split} now apply to
$c$. The argument requires inertiality over a complete splitting discrete
valuation ring of characteristic $0$ with residue field $k$.
Lift $c$ and its Brauer correspondent to this ring. The ranks
of their source algebras are the dimensions of the corresponding
source algebras over $k$. Indeed, reduction on fixed points is
surjective by the orbit sums in the group basis, so a source
idempotent reduces to a primitive idempotent with the same Brauer
image. The ranks are equal by the isomorphism of corners in
Lemma~\ref{bcs:split}. With $D$, $N$, $b'$ and $j$ as in Lemma~\ref{bcs:split}
for the block $c$, the idempotent $j$ is a
source idempotent of the Brauer correspondent, since the kernel
of the Brauer map on $(kN b')^D$ lies in
$(\operatorname{rad} kD)kN$ by the same orbit sum argument modulo
$D$. By Linckelmann \cite[Theorem~6.15.1(i)]{Linck},
multiplication by a primitive idempotent of the fixed algebra
of the lifted block under $\Norm_J(D,e)$ with Brauer image
$e$ gives a split injection of the source algebra of the Brauer
correspondent into that of the lifted block. It is therefore an
isomorphism of interior algebras. Here take a source
idempotent of the lifted correspondent above $j$, so its Brauer
image is supported on $e$. By Puig
\cite[\S2.16 and Theorem~3.13]{Puig11}, the lift of $c$ is
inertial and so is the lift of $b$, since their product is nonzero.
Reduction as in Proposition~\ref{two:inertial} gives the result
for $b$.
\end{proof}

\subsection{The symplectic group in odd characteristic}\label{bcnew:sp}\label{gr:11.6}

Suppose that $p$ is odd and that $H\trianglelefteq J$ has index $2$. Let $\eta$ be the nontrivial character of $J/H$, acting on $kJ$ by twisting. If $c$ and $\eta(c)$ are distinct blocks of $kJ$, then projection onto the first summand gives
\[
             kH(c+\eta(c))\ \cong\ kJc .
\]
Indeed the fixed algebra in the sum of the two blocks consists of the pairs $(x,\eta(x))$ with $x\in kJc$. In particular $c+\eta(c)$ is a primitive central idempotent of $kH$. A defect group $D$ of $c$ lies in $H$ and is a defect group of this block of $H$, since $p$ is odd. The block of $H$ is $J$-invariant, so $J=H\Norm_J(D)$. As twisting commutes with $\Br_D$, the same projection applies to the Brauer correspondents. The actions of $J$ on the first block algebra of $H$ and of $\Norm_J(D)$ on its Brauer correspondent are inner under these isomorphisms. The projections commute with automorphisms preserving $H$ and $c$ and, for the second projection, $D$. The argument also applies to an orbit of blocks under the linear characters of an abelian $p'$-quotient if the stabilisers are trivial.

For $0\le x,y<p$ the Hilbert series of
$\overline{\mathrm{HH}}^*(k[K_x\times K_y])$, with
cohomological degree $2i$ counted as $i$, is
\begin{equation}\label{bcnew:series}
  H_{x,y}(t)=\prod_{j=1}^x(1-t^{mj})^{-1}
             \prod_{j=1}^y(1-t^{mj})^{-1}.
\end{equation}
Indeed, in \eqref{bcnew:hh} first take invariants under the independent rotations and then under permutations. At $t=1$ the order of the pole is $x+y$ and
\[
 \lim_{t\to1}(1-t)^{x+y}H_{x,y}(t)=\frac{1}{m^{x+y}x!y!}.
\]
For $x+y=w$ the ratio of successive factorial products is $(x+1)/(w-x)$, so the unordered pair is determined.

Assume $d>1$ and $n\ge3$. By Section~\ref{bcnew:levi} it remains to consider the identity and a nontrivial involution in the dual group. At the identity use Section~\ref{bcnew:inputs}(iii), with the trivial character on the torus factors. The diagonal automorphism acts by an inner automorphism on the unipotent block. Indeed, by the central isogeny argument in the proof of Lemma~\ref{bcj:series}, after central projection the image of the symplectic group in the rational adjoint group has index $2$ and the nontrivial character of the quotient sends the unipotent series to the disjoint series of a nonidentity central element of the dual group. Since $p$ is odd, these two semisimple elements have distinct $p'$-parts, so the two series lie in disjoint unions of blocks by \cite[Theorem~9.12(i)]{CE04}. Projection onto one of the two summands therefore applies. This also works for the normaliser.

Now suppose that the semisimple element in the dual group is an involution with eigenspaces of dimensions $2a+1$ and $2b_0$ for $1$ and $-1$, respectively. The character lattice $\mathbb{Z}^n$ is the direct sum of the coordinate lattices of the two factors. A simultaneous change of determinant on the two eigenspaces represents the nonidentity component of the centraliser. On the symplectic side a sign change on one coordinate of the second factor represents this component and has square in that factor. Thus the endoscopic group is $\mathrm{Sp}_{2a}(q)\times J_-$ with
\[
              J_-^\circ=\mathrm{SO}_{2b_0}^{\sigma}(q),
              \qquad |J_-:J_-^\circ|=2 ,
\]
where $\sigma$ is the type of the $(-1)$-eigenspace. Write $J_-^\circ$ for the rational points of the identity component. The sign change takes a lift of the involution in the spin group to its negative. Hence the component maps nontrivially to the fundamental group of the dual group. By Eteve~\cite[Theorem~5.12.5 and (25)]{ar250104113} the diagonal automorphism contributes the nontrivial character of the component group and the field automorphism $F_r$ contributes the trivial character.

For $b_0\ge2$ use the full orthogonal group and the actions in Lemma~\ref{bcj:series}(c). In the nonsplit case the Frobenius map on the connected group is $\tau F_q$, where $\tau$ interchanges the two end nodes, or the two factors in type $\mathsf{D}_2$. Thus a field automorphism on that group can have order dividing $2f$.

For $b_0=1$ the component acts by inversion on the torus $J_-^\circ$ of order $q-\sigma$. The square of a representative of the component is fixed by inversion and has order dividing $2$. It acts trivially after projection onto the trivial character of the $p'$-part of the torus. The resulting algebra is $k[C_{(q-\sigma)_p}\rtimes C_2]$. A change of representative by a torus element acts by an inner automorphism after projection since squaring is bijective on the cyclic $p$-group. If this group is nontrivial, then $h=1$ and the nontrivial character of the component group is $\varepsilon_1$. Otherwise there are two blocks of defect $0$ exchanged by the twist.

By Hiss's theorem \cite[Theorem~9.12(ii)]{CE04}, each
block under consideration contains an ordinary irreducible
character of the specified series. By Taylor
\cite[Theorem~1.6]{Tay18}, each such character is fixed by
the field automorphism $F_r$.
Indeed in the odd special orthogonal dual the full
centraliser of an involution contains independent Weyl sign
changes on the nontrivial coordinates as well as those
on the trivial coordinates. It is contained in no proper
Levi subgroup, since such a subgroup containing the maximal torus
has Weyl group fixing a nonzero rational cocharacter.
This includes a $(-1)$-eigenspace of dimension $2$. Hence Taylor's theorem applies
and the field automorphism fixes each block.

Write $u,v$ for the weights of the two unipotent blocks on the endoscopic side and $x,y$ for the numbers of trivial and quadratic characters, respectively, on the torus factors of a maximal pair of $b$. The following ordering does not presuppose that the Jordan equivalence preserves their order. By Linckelmann \cite[Theorem~1.1]{LinckHH}, the Krull dimension of Hochschild cohomology modulo nilpotent elements is the dimension of the block variety. By Linckelmann \cite[Theorem~2.1]{LinckQ}, the cohomology variety of a defect group maps finitely and surjectively onto this variety. Hence its dimension is the $p$-rank of a defect group by Quillen's dimension theorem, also obtained by applying~\cite[Theorem~4.2(i),(ii)]{LinckQ} to the trivial module of the defect group. Thus $u+v=x+y$. The largest elementary divisor of the Cartan matrix, invariant under the equivalence, gives
\[
               L^{u+v}(u!)_p(v!)_p=L^{x+y}.
\]
Consequently $u,v<p$ and Section~\ref{bcnew:inputs}(iii) applies. This gives a derived equivalence with $k[K_u\times K_v]$ under which each indicated field automorphism acts by the same power on both factors. If the diagonal automorphism fixes the block, then tensoring with the determinant fixes the block on the $(-1)$-eigenspace and corresponds to tensoring with $\varepsilon_v$.

Now compute the action on the Brauer correspondent, including the scalar for the diagonal automorphism. Choose an ordering of the characters of the tori at the maximal pair. On each summand of dimension $2h$ use a cyclic permutation $P$ of the $h$ hyperbolic pairs, let $J_i$ send $e_i$ to $f_i$ and $f_i$ to $-e_i$, and write $J=\prod_i J_i$. For a negative cycle the representative defining the torus and the representative of the rotation are both $PJ_h$. For a positive cycle take $P$ and $PJ$, respectively. The latter case has $h$ odd. In either case the representative of the rotation has $m$-th power $-I$ and commutes with the representative defining the torus. In the twisted Frobenius coordinates these representatives and permutations of summands of the same type are rational and fixed by $F_r$. The weights of $D$ determine these summands, so the inertial quotient of the chosen maximal Brauer pair is exactly $W_x\times W_y$. The fixed space contributes a matrix factor of defect $0$. Extend each character $\theta$ of a torus factor, trivial on $D$, by an $m$-th root in $k$ of $\theta(-I)$ on the rotation, using the same choice for summands of the same type and value $1$ on their permutations. This defines an extension since the character is invariant under inversion and the $q$-power map, the rotations commute on distinct summands, each has $m$-th power $-I$, and permutations carry each rotation to the rotation on the image summand. The corner algebra defined by the block idempotent of the maximal pair is therefore Morita equivalent to $k[K_x\times K_y]$ with simultaneous field action by the common power.

A solution $g$ of the Lang equation for the product $w$ of the representatives defining the tori gives the rational correction $gF_{r^i}(g)^{-1}$ since $F_{r^i}(w)=w$. The corrected field map preserves $b$ and $D$ and fixes each of the trivial and quadratic characters of the tori. By conjugacy of maximal pairs the corrected field map fixes the block on the fixed space, since the normaliser acts on the symplectic group there by inner automorphisms. The induced automorphism of the corresponding matrix algebra is inner. The chosen extensions are fixed too, since the field map fixes the rotation representatives. By \eqref{bcnew:hh} and \eqref{bcnew:series}, $\{u,v\}=\{x,y\}$.

Take a nonsquare multiplier $\mu$ of order a power of $2$, the same on all summands. On the fixed space choose any symplectic similitude with this multiplier. When the diagonal automorphism fixes $b$, it fixes the block on the fixed space since the normaliser acts there by inner automorphisms and the characters of the tori are unchanged. Its action on the corresponding matrix factor is then inner. On a summand corresponding to a negative cycle multiplication by $z\in\mathbb{F}_{q^{2h}}^\times$ of order a power of $2$ with $z^{q^h+1}=\mu$ commutes with the torus. For the commutator choose the generator acting by $t\mapsto at^q$, replacing the chosen rotation by its inverse if necessary. The commutator is $z^{1-q}$. Taking the inverse generator does not change the quadratic value. The quadratic character evaluates on this commutator as
\[
                  (z^{1-q})^{(q^h+1)/2}=\mu^{(1-q)/2}=-1.
\]
On a summand corresponding to a positive cycle use $\mu$ on the first copy of $\mathbb{F}_{q^h}$ and the identity on its dual. The $q$-power map commutes with this similitude and the commutator with the interchange acts by $\mu$ on the first copy and by $\mu^{-1}$ on its dual. Since $h$ is odd, $\mu$ remains nonsquare in $\mathbb{F}_{q^h}$. The trivial characters of the tori and permutations of summands with the same character contribute no sign. Thus when the diagonal automorphism fixes $b$ it acts on $k[K_x\times K_y]$ by twisting the second factor by $\varepsilon_y$.

If the diagonal automorphism moves $b$, then equality of the unordered pairs suffices since the common field action commutes with permuting the factors. The stabiliser in the outer automorphism group is cyclic in this case and Corollary~\ref{cor:cyclic} applies.

Suppose the diagonal automorphism fixes $b$. Its actions on the two blocks are simultaneously inner or simultaneously outer by the isomorphism induced by the Brauer map modulo the graded radicals, as in~\cite[Lemmas~2.5 and~2.8]{GradedReduction}. This follows by considering the degree of the diagonal in the extension $U$ above, since an action is inner precisely when that degree contains a centralising unit. For positive weight the twist by $\varepsilon_j$ moves the trivial simple module. Thus $v=0$ if and only if $y=0$. When $v=y=0$ the two equivalences are invariant under the diagonal action and Lemma~\ref{bcnew:commute} applies.

When $v$ and $y$ are positive, extend $G$ by a diagonal involution and take the normaliser of $D$ in the extension. Conjugation by the similitude with off-diagonal blocks $I,tI$ and zero diagonal blocks works when $-t$ is nonsquare. The normaliser maps onto the quotient of order $2$ by the Frattini argument. Each equivalence lifts by Lemma~\ref{lem:coherence} for the cyclic group of order $2$. For either pair of weights $(i,j)$ the crossed product by the
automorphism given by twisting with $\varepsilon_j$ is Morita equivalent to
$k[K_i\times(C_L^j\rtimes\ker\varepsilon_j)]$ by the full
idempotent calculation following Lemma~\ref{bcnew:commute}.
Since $j>0$ this calculation also shows that the crossed
product has just one block. Thus $b$ and $b'$ remain single
blocks in their respective extensions. They are Brauer
correspondents since the index is prime to $p$ and
$\Br_D(b)=b'$ still holds in the extension. Thus the ratio of the Hilbert series for the covering block to \eqref{bcnew:series} is
\[
                              1+t^{hj}.
\]
Indeed the invariants of $\ker\varepsilon_j$ are the direct sum of the $W_j$-invariants and their multiples by the product of the $j$ variables to the $h$-th power. Equality for the two covering blocks by \eqref{bcnew:hh} gives $v=y$, hence $u=x$. Thus one two-sided class has the required simultaneous diagonal and field invariance. The calculation for $W_x\times W_y$ in Section~\ref{bcnew:mixed} finishes the case $y>0$.

For $d=1$ Proposition~\ref{bcs:quadratic} applies directly.

\subsection{Spin groups and reciprocal eigenvalues}\label{bcnew:paired}\label{gr:11.7}

Suppose $q$ is odd, $G=\mathrm{Spin}_{2n+1}(q)$ and $n\ge3$. Write $J=\mathrm{GSpin}_{2n+1}(q)$, with Clifford norm $\nu$, and take a block $c$ of $kJ$ over $b$. The inclusion of the spin group into the general spin group
is a regular embedding. By the first equality in
\cite[Lemma~7.4]{ar151104714}, the series idempotent on the
spin group is the sum of those for the rational lift classes
on $J$. As $bc\ne0$, the semisimple $p'$-element of $c$
therefore projects to the label of $b$ up to rational
conjugation. This reduces the problem to $\lambda^2=\pm\xi$
for every eigenvalue of the conformal lift. For $d=1$ apply Proposition~\ref{bcs:spin}.

Take $d>1$ and suppose that $\lambda^2=-\xi$ occurs.
Apply Proposition~\ref{jm:levi} directly to $G$, with $Z=1$.
The dual group is the projective conformal symplectic group.
Let $s$ be the image of the conformal lift $\widetilde s$.
The eigenvalues $\lambda,-\lambda$ form a single pair of reciprocal
eigenvalues for the multiplier $\xi$. Let $\mathbf{S}$ be the
image of the torus acting by $t,t^{-1}$ on these two eigenspaces
and trivially on their orthogonal complement. This is a
nontrivial torus, even if the complement is zero. Thus
$\mathbf{L}^*=\Cent_{\mathbf{G}^*}(\mathbf{S})$ is a proper Levi subgroup.
The definition is independent of the order of the spaces
and of scalar multiplication of the lift. In particular the
construction commutes with the Frobenius map and with the action
of field automorphisms on the rational class of $s$. The diagonal
automorphisms preserve the Levi subgroup and this class up to rational conjugacy, by the
torus argument preceding Lemma~\ref{dnew:angle}.

Conjugation by a lift of an element of $\Cent_{\mathbf{G}^*}(s)$
takes $\widetilde s$ to a scalar multiple of itself. Equality
of multipliers makes this scalar $1$ or $-1$. The kernel of
the sign centralises $\mathbf{S}$, and every element normalises
it. Thus $\mathbf{L}^*$ contains the connected centraliser
and is normalised by the full centraliser. In the relative
Weyl group the stabiliser of the $(\mathbf{L}^*)^{F^*}$-class
of $s$ has order dividing $2$, by the quotient formula preceding
Lemma~\ref{dnew:angle}. This
verifies the cyclic hypothesis since $p$ is odd.
By \cite[Theorem~1.3]{GradedReduction} it suffices to take
$A=G\rtimes P$ for maximal $p'$-subgroups $P$ of $\Aut(G)_b$.
For $n\ge3$ the automorphisms in $P$ are products of inner-diagonal
and field automorphisms, which admit lifts commuting with $F$ by Steinberg~\cite[Theorem~3.2]{Stein60} on the simple quotient and perfectness of $G$.

It remains by Proposition~\ref{jm:levi} to treat a block of
abelian defect of the rational Levi subgroup in a $p'$-extension.
If the two eigenspaces have dimension $a$, then the derived
subgroup of the algebraic Levi subgroup is simply connected of type
$\mathsf{A}_{a-1}\mathsf{B}_{n-a}$, omitting empty factors. On taking fixed
points the first factor is special linear or special unitary
according as Frobenius fixes the two spaces or interchanges them.
For $n>a$ the second factor is a spin group of smaller rank.
The quotient of the rational Levi subgroup by these factors embeds
in the rational points of a torus and is therefore abelian.
The last term of the derived series of the rational Levi subgroup
is the direct product of the perfect factors. Factors
of type $\mathsf{A}_1$ or $\mathsf{B}_1$ at $q=3$ are solvable and contribute
nothing. Hence Section~\ref{bcnew:inputs}(i), induction on
the rank and Lemmas~\ref{dnew:prod} and~\ref{dnew:sol} give
the assertion.

\subsection{The action of the spinor norm}\label{bcnew:square}\label{gr:11.8}

It remains to consider $\widetilde s^2=\xi I$.
Suppose that $\xi$ is a square. There is a linear character
of $\mathbb{F}_q^\times$ whose composite with the Clifford norm
multiplies $\widetilde s$ by a scalar whose square is $\xi^{-1}$.
The new semisimple element is the identity or
an involution in $\mathrm{Sp}_{2n}(q)$. This twist is trivial
on $G$. The inclusion of the symplectic group in the dual of
$J$ is dual to the quotient of $J$ by its scalars. Thus the
central character of $b$ is trivial, so it suffices to work with
$S_0=\Omega_{2n+1}(q)$ in $J_n=\mathrm{SO}_{2n+1}(q)$.
Write $\eta_n$ for the linear character of $J_n$ given by
the spinor norm and $c$ for the covering block of $J_n$ corresponding
to this semisimple element.
Tensoring by $\eta_n$ negates this element.
Here passing from $G$ to $S_0$ causes no ambiguity for the
graded condition. The central kernel of order $2$ is
characteristic. The given block and its correspondent lie in
the summands for the trivial character of the kernel.
Projection gives graded algebra isomorphisms for the
corresponding extensions. Indeed a $p$-subgroup of the
quotient lifts uniquely over this central kernel, by taking
the $p$-elements of its inverse image. Thus the normalisers
correspond, and so do the centralisers since the lift of
each $p$-element is unique. The coefficient projections
defining the Brauer maps commute with these isomorphisms.
By Hiss's theorem \cite[Theorem~9.12(ii)]{CE04},
$c$ contains an ordinary irreducible character of the corresponding
series. The centraliser in the dual group is connected,
with two symplectic factors, possibly trivial. The field automorphism $F_r$ fixes the two unipotent characters by Taylor
\cite[Theorem~1.6]{Tay18}, applied at the identity on each
nontrivial factor. Since $J_n$ is adjoint, the ordinary Jordan
decomposition in Lemma~\ref{bcalt:root} therefore gives invariance of $c$.

The endoscopic group for $J_n$ is the product of two odd special orthogonal groups. The field automorphism $F_r$ acts on each factor by $F_r$. Comparing the $p$-ranks of the defect groups, the largest elementary divisors of the Cartan matrices and the Hilbert series as in the argument for \eqref{bcnew:series} determines the weights $x,y$ up to permutation.

On the normaliser side represent the signed permutations by the corresponding permutations of the hyperbolic pairs and interchanges of the two vectors of a pair. Multiply each representative on the fixed space by its determinant on the other summands. Since the fixed dimension is odd, these elements belong to the special orthogonal group. They form a section defined over the prime field. Extending the characters of the $p'$-parts of the tori trivially on this section commutes with the field automorphism. Thus the corner at the block idempotent of the maximal pair, after removing the matrix factor of defect $0$, is $k[K_x\times K_y]$. The same power acts on both factors, so Section~\ref{bcnew:inputs}(iii) gives an equivalence invariant under the field automorphisms. If $\eta_n c\ne c$, then projection onto the chosen covering block applies on both sides. Field automorphisms preserve the choice, and a diagonal automorphism acts by inner automorphisms on both block algebras for $S_0$. Lemma~\ref{bcnew:commute} now applies, in particular for the unipotent block.

Suppose $\eta_n c=c$. The semisimple class is then equal
to its negative, so $n=2a$. Moreover $\eta_n$ takes a
maximal pair to a conjugate pair. By
Lemma~\ref{bcalt:root}(a) the twist interchanges
the trivial and quadratic characters on every torus factor,
since $\eta_n$ restricts nontrivially there
as computed below. Thus $x=y$. If $x=0$, then the block has
defect $0$, so it suffices to suppose $x>0$.
Every such conjugacy acts on the fixed odd-dimensional
space by an isometry, hence by an inner automorphism of
its special orthogonal group. It follows that tensoring by the
restriction of $\eta_n$ fixes the character of defect $0$. At positive
rank the corresponding semisimple element therefore has two
eigenspaces of equal dimension, and the two ordinary unipotent
characters agree, by the central twist and interchange in
ordinary Jordan decomposition. Only this equality at
the rank of the group on the fixed space will be needed. The block of $S_0$ and its correspondent are both derived equivalent to
\begin{equation}\label{bcnew:wreath}
                        k[(K_x\times K_x)\rtimes\langle\iota\rangle],
\end{equation}
where $\iota$ interchanges the two factors. The diagonal automorphism
acts by twisting with the sign of the interchange and the field
automorphism acts by the same power on both factors.

Let $N=\Norm_{J_n}(D)$. To compute the spinor norm on a cyclic torus factor take a generator $z$ and hyperbolic coordinates $z,z^q,\ldots,z^{q^{h-1}}$. The half-sum of the coordinate characters in the weight lattice of the spin group requires a square root of their product. The ratio of the Frobenius image of this square root to the chosen root is $z^{(q^h-1)/2}$ for a positive cycle. For a negative cycle the inversion of the last coordinate contributes the additional factor $z^{-q^h}$, giving $z^{-(q^h+1)/2}$. Both values are $-1$. In particular $N$ maps onto $J_n/S_0$.

Let $B$ be the Brauer correspondent of $kJ_n c$ in $kN$ and let $i$ be the block idempotent of $\Cent_{J_n}(D)$ in the chosen maximal pair. The involution $v$ interchanging the two sets of $x$ torus factors in order acts trivially on the fixed space. Since the character of defect $0$ there is fixed by the restriction of $\eta_n$, $\eta_n(i)=viv^{-1}$. In $B\rtimes\langle\eta_n\rangle$ the idempotent $i$ is full because its distinct conjugates already sum to the identity of $B$. The averaging idempotent $(1+[\eta_n])/2$ is also full, since a torus element of nonsquare spinor norm interchanges it with its complement. Its corner is $B^{\eta_n}$.

In the corner at $i$ the unit $v[\eta_n]i$ has square $\eta_n(v)i$. On the matrix factor its action is conjugation by an intertwiner between the simple module and its twist by the restriction of $\eta_n$. This intertwiner can be scaled to have square $1$. On the other two factors the unit acts by interchange followed on each by the same twist, given by the spinor norm on the chosen section. Conjugating by this twist on just one factor gives the ordinary interchange. Multiplication by the inverse matrix intertwiner and rescaling by a square root of $\eta_n(v)^{-1}$ now give an involution. Thus the corner is a matrix algebra over \eqref{bcnew:wreath}.

The group in \eqref{bcnew:wreath} acts on its normal Sylow $p$-subgroup through a faithful action of the complement since $x>0$. Hence its algebra has one block by the central idempotent argument of Section~\ref{bcnew:mixed}. Thus $B^{\eta_n}$ has one block. Every block of $S_0$ covered by $c$ has defect group $D$ up to $S_0$-conjugacy, since $J_n=S_0N$. Since $\eta_n c=c$, the idempotent $c$ lies in $kS_0$ and is the sum of the covered blocks. Their nonzero Brauer images are orthogonal central idempotents of $B^{\eta_n}$ with sum its identity, so the covered block is unique. Conjugation by a torus element of nonsquare spinor norm combined with negating $[\eta_n]$ preserves the averaging idempotent and induces the diagonal automorphism on its corner. This torus element commutes with $i$, so its conjugation is inner in the corner at $i$. The resulting action on \eqref{bcnew:wreath} is the sign of the interchange.

The connected endoscopic group for the split rational class is
\[
   (\mathrm{Spin}_{2a+1}\times\mathrm{Spin}_{2a+1})/
                       \langle(-1,-1)\rangle .
\]
By Lemma~\ref{bcj:series}(a) the unipotent blocks of $J_a\wr C_2$ may be used on the global side. The diagonal automorphism acts by the sign of the interchange up to an inner automorphism, and the field automorphism acts on both factors and fixes the interchange.

On the fixed space of positive rank, Corollary~\ref{bcj:residue} applies since the two unipotent characters agree and tensoring with the restriction of $\eta_n$ fixes the character of defect $0$. The two constituents on the derived group are fixed separately by the field automorphism, also after reduction. Their spaces are the eigenspaces of the involution intertwining the simple module and its twist, so a matrix implementing the field automorphism commutes with this involution. For a trivial factor take the identity. The $2x$ identical representatives defining the tori have the same spinor norm over the prime field. Their product therefore lifts to the spin group over the prime field. For a solution of the Lang equation with this lift, the correction for the field automorphism is rational in the spin group, so its image belongs to $S_0$. Thus this correction introduces no diagonal automorphism. In these coordinates the field automorphism fixes $v$ and the signed permutation representatives, so on \eqref{bcnew:wreath} it fixes the interchange and acts by the same power on the two copies of $C_L^x$.

On the global side the two unipotent base blocks of $J_a\wr C_2$ must agree. Otherwise the difference of the two product idempotents implements the interchange sign by an inner automorphism, whereas that sign is outer on the local block by its effect on the trivial simple. This contradicts the isomorphism induced by the Brauer map modulo the graded radicals, as in~\cite[Lemmas~2.5 and~2.8]{GradedReduction}. If their common weight is $j$, the largest elementary
divisor of the Cartan matrix gives $(L^j(j!)_p)^2=L^{2x}$ since the base group has
index $2$. Hence $j=x$ by strict increase. Take the same two-sided complex from Section~\ref{bcnew:inputs}(iii) on each factor. On the external tensor square the map $z\otimes z^\prime\mapsto(-1)^{ij}z^\prime\otimes z$, for $z$ of degree $i$ and $z^\prime$ of degree $j$, is an involution commuting with the differential. The two tensor identities extend to the crossed products by Lemma~\ref{lem:coherence}. The sign acts by the grading character, and the external tensor square of the same isomorphism for the field automorphism commutes with the signed interchange. This proves \eqref{bcnew:wreath} and the claimed invariance under the diagonal and field automorphisms. The calculation for $(W_x\times W_x)\rtimes\langle\iota\rangle$ in Section~\ref{bcnew:mixed} verifies the condition on the eigenspace in Lemma~\ref{bcnew:commute}, which gives compatibility with the Brauer map.

\subsection{A nonsquare multiplier}\label{bcnew:nonsquare}\label{gr:11.9}

Let $\widetilde s^2=\xi I$ with $\xi$ nonsquare and $d>1$. The two eigenspaces are nondegenerate since only eigenvalues with product $\xi$ can pair. The Frobenius map interchanges them, so both have even dimension $n=2a$. Let $Q=q^2$. In the connected endoscopic group the Frobenius map is now $(x,y)\mapsto(F_qy,F_qx)$. A fixed class has a representative $(x,\delta F_qx)$ with $F_Qx=x$ and $\delta=\pm1$. Hence the group of rational points of the identity component is $\Omega_{2a+1}(Q)\times C_2$. The central factor acts trivially on its unipotent blocks.

The argument also requires the action of diagonal automorphisms on the nonidentity component. After factoring out the central kernel, the full rational group embeds in
\[
             \mathrm{SO}_{2a+1}(Q)\rtimes\langle F_q\rangle ,
             \qquad | \langle F_q\rangle |=2 .
\]
Indeed the adjoint image of a rational representative of the component has the form $(g,F_qg)\iota$ with $F_Qg=g$, where $\iota$ interchanges the two factors. This acts on the first coordinate by $F_q$ followed by conjugation by $g$. The image has index $2$ and meets $\mathrm{SO}_{2a+1}(Q)$ in $\Omega_{2a+1}(Q)$. Its quotient character restricts to the nontrivial linear character given by the spinor norm. Tensoring with this character takes the unipotent blocks to a disjoint set of blocks. Thus projection onto the unipotent summand in the larger group is an isomorphism, as in Section~\ref{bcnew:sp}. It preserves the grading by the components.

In these coordinates the group automorphism induced by the diagonal action is conjugation by a rational adjoint element. In fact its action on the connected adjoint product is conjugation by a pair $(g,F_qg)$ fixed by the twisted Frobenius map, as in Lemma~\ref{bcj:series}(b). Conjugation on that product determines the image of the component representative as well, since the adjoint product is centreless and interchange is outer. This conjugation is inner on the projected algebra of the full extension. By Eteve~\cite[Theorem~5.12.5 and (25)]{ar250104113}, the remaining action is the nontrivial character of the component group, since interchange sends $\widetilde s$ to $-\widetilde s$. This argument does not require the extension before projection to split.

Apply Lemma~\ref{bcalt:root}(c) to a block of $J=\mathrm{GSpin}_{2n+1}(q)$
corresponding to $\widetilde s$ and a maximal pair covering the given pair.
As $|J:G|=q-1$ is prime to $p$, the common defect group
is $D=C_L^w$ with $w<p$. It suffices to assume $w>0$, since otherwise
the defect is $0$. The multiplicity of each nontrivial weight
and the inertial quotient of the block of $J$ acting on $D$ are
\[
\begin{array}{c|cc}
 &b_*& W\\ \hline
 h\text{ odd}&2&C_{2h}\wr\mathfrak{S}_w\\
 h\text{ even}&1&C_h\wr\mathfrak{S}_w .
\end{array}
\]
By the scalar product calculation at the end of the proof of
Lemma~\ref{bcalt:root}, tensoring with the quadratic character of the Clifford norm fixes
the covering block in both cases, but fixes the block of the
centraliser in the maximal pair only for odd $h$.
The largest elementary divisor of the Cartan matrix gives defect order $L^w$
on the endoscopic side. This is also the defect order of the
covered unipotent block on the identity component since the
component group has order $2$. Its
weight is $w$, since $j\mapsto L^j(j!)_p$ is strictly increasing.
It is derived equivalent to
\[
                           R_0=k[D\rtimes W]
\]
by Section~\ref{bcnew:inputs}(iii) over $Q$ and projection onto the unipotent block of $\mathrm{SO}_{2a+1}(Q)$. The group acting on each cyclic factor is $\langle Q,-1\rangle$. Indeed $\operatorname{ord}_p(Q)=h$ and $\operatorname{ord}_p(Q^2)=h/(2,h)$, so $(Q^{2\operatorname{ord}_p(Q^2)}-1)_p=L$ since $p$ is odd. If a power of the field automorphism has order $a_0$ over $\mathbb{F}_q$, then it has order dividing $2a_0$ over $\mathbb{F}_Q$. In particular the field automorphisms of order prime to $p$ include $F_q$.

Suppose first that $h$ is odd. The common $q$-power on $D$ is induced by a central element of $W$, since $Q^{(h+1)/2}\equiv\pm q\pmod L$. Thus $F_q$ acts by an inner automorphism on $R_0$. It also acts by an inner automorphism on the connected block, since the two-sided equivalence takes its bimodule to the regular bimodule. Dividing a unit in the nontrivial degree by a unit inducing this inner automorphism gives a unit commuting with the connected block. Its square is central, so divide again by a central square root, using locality of the centre and $p\ne2$. The resulting algebra is the tensor product of the connected block with $kC_2$. Its two blocks are each derived equivalent to $R_0$ and are interchanged by the nontrivial character of the grading. By the calculation of the diagonal action, the diagonal automorphism interchanges the two corresponding blocks of $G$.

Write $\widetilde H=\Cent_J(D)$, $H=\Cent_G(D)$ and $Z=\Zent(J)$.
The Clifford norm maps $\widetilde H$ onto
$\mathbb{F}_q^\times$, by a rational maximal torus containing
$D$ and Lang's theorem on its connected norm kernel. Thus
$J=G\widetilde H$ and $|\widetilde H:HZ|=2$.
Fix the central character on $Z$ of the chosen covering block.
The character of $H$ in the maximal pair extends uniquely to
$HZ$ with that central character, since the restrictions agree
on $H\cap Z$. Use the characters of defect $0$ modulo $D$.
For odd $h$ the character of $\widetilde H$ is fixed by tensoring
with the quadratic character of the Clifford norm. Its restriction
to $HZ$ has two constituents interchanged by any element of
$\widetilde H$ of nonsquare norm. For even $h$ the character
of $\widetilde H$ and its distinct quadratic twist restrict to
the same irreducible character of $HZ$ and are its two extensions.

All blocks of $G$ covered by the chosen block of $J$ are
$J$-conjugate and have defect group $D$ up to conjugacy.
Their sum acts as the identity on the covering block, hence
also after applying $\Br_D$ to the chosen block of $\widetilde H$.
Thus each constituent on $H$ belongs to a maximal pair of a
covered block. Conversely, $J=G\widetilde H$ and $\widetilde H$
permutes the constituents, so all covered blocks occur in this
way. For even $h$ there is just one. For odd $h$ there are two,
since the diagonal automorphism moves the block of $G$.
Consequently the two constituents in this case are not
$\Norm_G(D)$-conjugate.

For odd $h$ the inertial quotient in $G$ is $E=W$. Indeed every element of $W$ has a representative in $\Norm_J(D)$ stabilising the chosen block of $\widetilde H$. If necessary, multiply the representative by an element of nonsquare norm in $\widetilde H$ so that it stabilises the chosen constituent on $H$. It now stabilises the corresponding block of $G$, so it belongs to $GZ$, since the other coset interchanges the two covered blocks. A suitable scalar multiple therefore has norm $1$. Conversely the weights on the natural space allow only the rotations and permutations in $W$.

Suppose now that $h$ is even. Set $t=(q,\ldots,q)$ on $D$ and $E=\langle W,t\rangle$. Then $t$ centralises $W$, $t^2\in W$ and $|E:W|=2$, since $q$ has order $2h$ modulo $L$ and $-1=q^h$ there. On $R_0$ the component acts by $t$ on $D$ and fixes $W$. Take the crossed product $k[D\rtimes E]$ graded by $E/W$.
Its identity component is $R_0$ and its unit $t$ in the other
degree implements exactly this action, with square $t^2\in W$.
Thus the equivalence on the identity components is invariant
under the quotient. Apply Lemma~\ref{lem:coherence} for
the cyclic quotient of order $2$ to lift it to these crossed
products. The algebra $k[D\rtimes E]$ has one block by the faithful action of $E$. Denote the grading character by $\eta_E$.

To compute the inertial quotient in $G$, order the weights as in Lemma~\ref{bcalt:root}(c), with the same initial eigenvalue on each summand. The two extensions to $\widetilde H$ differ on each linear factor. The stabiliser of either extension acts by powers of $q^2$ on each summand and arbitrary permutations. A representative stabilising the character of $H$ with the chosen central character on $Z$ must preserve or interchange the two extensions. The exponents of $q$ are therefore either all even or all odd. Both possibilities occur, since the quadratic twist fixes the covering block and maximal pairs are conjugate. Multiplication by an element of $\widetilde H$ corrects the norm to $1$ without changing the action on $D$ or either extension. This proves that $E$ is the inertial quotient.

The graded equivalence commutes with the grading character, so on the global side the diagonal automorphism acts by $\eta_E$. For later use, consider any graded two-sided tilting complex for $k[D\rtimes E]$ whose identity component is the regular $R_0$-bimodule in degree $0$. By strong grading the whole complex as a left module is induced from this component and hence is isomorphic to the regular module. Its cohomology in degree $0$ therefore gives a graded bimodule with right action given by an automorphism fixing $R_0$ pointwise. On a unit of the nontrivial degree this automorphism acts by multiplication by $z\in\Zent(R_0)^\times$ with $z\,{}^tz=1$. The residue of $z$ is a sign. After removing this sign the unit has residue $1$, so $1+z$ is invertible and $z=(1+z)/{}^t(1+z)$. Thus up to an inner automorphism only the two grading characters occur.

For the local action let $y$ be an element of $\widetilde H$ of nonsquare norm. Let $\widetilde\theta$ be the representation over $k$ on the simple module in the chosen block of $\widetilde H$, trivial on $D$. It restricts irreducibly to the corresponding representation $\theta$ of $H$, since $\widetilde\theta$ and its quadratic twist are distinct extensions of the same irreducible representation of $HZ$. For $v\in E$, choose a representative $n_v$ in the stabiliser of the maximal Brauer pair in $G$. Its intertwiner $S_v$ on $\theta$ satisfies
\[
             S_v\widetilde\theta(y)S_v^{-1}
                   =\eta_E(v)\widetilde\theta(n_vyn_v^{-1})
\]
since $n_v$ interchanges the extensions precisely on $tW$.
Modulo the augmentation ideal of $kD$, write $Y=\widetilde\theta(y)$
in the matrix algebra of the block of $H$. Conjugation by
$Y^{-1}y$ fixes this algebra pointwise. On the representative
$n_v$ it gives
\[
 Y^{-1}\widetilde\theta(y n_v y^{-1}n_v^{-1})
          S_v Y S_v^{-1} n_v=\eta_E(v)n_v .
\]
Thus after removing the matrix algebra the scalar on the component
of degree $v$ is $\eta_E(v)$.

In both cases the crossed product for the Brauer correspondent is untwisted. The following argument also determines the induced automorphisms. The defect group splits off its centraliser by taking the $p$-part of the linear or unitary determinant on each summand corresponding to an orbit of weights and then its $b_*$-th root. This recovers the scalar since $p$ is odd. In the corner defined by the block idempotent of the centraliser in the maximal Brauer pair, remove a matrix algebra, obtaining a crossed product of $kD$ by $E$. The part of the factor set with values in $1+J(kD)$ can be removed since
\[
               \mathrm{H}^i(E,1+J(kD))=1\qquad(i>0)
\]
by the radical filtration and $p\nmid|E|$. The same vanishing in degree $1$ removes the factors in $1+J(kD)$ in the preceding diagonal calculation. The remaining factor set has values in $k^\times$.

If $w=1$, then Proposition~\ref{prop:cyclicdef} already gives the
assertion. Suppose $w\ge2$. The inertial quotient just determined
acts faithfully on $D=C_L^w$. Each single-coordinate generator
of the cyclic base of $W$ is a reflection on $\Omega_1(D)$,
since its order is prime to $p$ and it is nontrivial modulo $p$.
The transpositions of coordinates are also reflections. These
elements generate $W$, and for even $h$ the additional generator
$t$ is scalar. The preceding argument gives a two-sided equivalence
from the global block to the untwisted algebra $k[D\rtimes E]$
with this action. Proposition~\ref{prop:cartanpower} therefore
splits the local scalar factor set, preserving $kD$ and the
$E$-grading. Rescaling homogeneous units by scalars does not
alter the sign computed above.

It remains to compare the two actions. Let $\sigma$ be the composite of a field automorphism $F_{r^i}$ of order prime to $p$ with a diagonal automorphism or the identity, and suppose that $\sigma$ fixes the covered block. On the identity component of the endoscopic group the induced map is $F_{r^i}$ up to an inner-diagonal map and possibly $F_q$ by changing the component representative. The additional character in the Jordan equivalence is trivial on the rational points of this component. Projection onto a summand in the orbit of size $2$ under the linear character given by the spinor norm makes the inner-diagonal correction inner, and any extra $F_q$ can be cancelled by conjugation by a unit of the nontrivial degree on the full algebra. Write $\rho_i$ for the $r^i$-th power on $D$ fixing $E$. If $h$ is odd, then projection to the chosen summand therefore gives $\rho_i$ up to inner automorphisms. If $h$ is even, then composing with $\rho_i^{-1}$ gives a graded equivalence inducing the identity on the identity component. By the argument with the unit $z$, the original action of $\sigma$ is therefore given, up to inner automorphisms, by either $\rho_i$ or $\eta_E\rho_i$. Compose with the diagonal automorphism in the latter case. This gives an automorphism acting by $\rho_i$ on the algebra corresponding to the global block.

Compose this representative with an inner automorphism of $G$ so that it stabilises the maximal pair in $G$. The linear characters of $J/G$ act transitively on the covering blocks. Indeed the sum of any orbit of covering idempotents lies in $kG$ and is supported on the $J$-orbit of the covered block, so it equals the sum of the blocks in that orbit. A suitable twist by a character of $J/G$ therefore fixes the covering block and its central character. This twist is trivial on $G$. In the coordinates for the rational tori the summands for the orbits of nontrivial weights all have the same initial eigenvalue and the same field automorphism and the same twist by a character of the norm are applied to every one. The remaining coordinate operation permutes these summands and cyclically permutes their weights. If $h$ is even, then the target is one of the two extensions to $\widetilde H$ of the character of $H$ with the chosen central character. Two rotations carrying the same initial eigenvalue to the same target differ by an even power, since the stabiliser is generated by the square of the rotation. Thus the resulting signed permutation lies in $E$, also when $h$ is odd since then all rotations are allowed. Correcting in the stabiliser of the maximal Brauer pair in $G$ gives the $r^i$-th power on $D$.

This last automorphism fixes every degree of $E$, since the power
commutes with $E$ and $E$ acts faithfully on $D$. To make the
action on the corner explicit, the matrix algebra in the identity component is
$\operatorname{Mat}_s(kD)$ with $D$ acting as scalars. Two full
systems of matrix units are conjugate there, by choosing bases
in the summands of rank $1$ over the local ring $kD$. This argument serves
first to choose homogeneous units centralising the matrix units,
and now to make their system invariant pointwise under the
automorphism. In the centraliser of the matrix units the homogeneous
unit $u_v$ of degree $v$ consequently goes to $c_vu_v$,
$c_v\in(kD)^\times$. Since $u_vu_w=u_{vw}$,
$c_{vw}=c_v\,{}^vc_w$. Conjugating by a unit in $1+J(kD)$ therefore
leaves only a linear character of $E$. Write $\sigma$ for the
group automorphism corrected in the stabiliser of the maximal Brauer pair in $G$ before the
conjugations by matrices and by elements of $1+J(kD)$ on the algebra. It
stabilises the maximal pair $(D,e)$. Its outer image has
$p'$-order, since the diagonal and field actions commute
modulo inner automorphisms and the field part has $p'$-order.
Write $\sigma=\sigma_p\tau$ for its commuting $p$-part and
$p'$-part. Then $\sigma_p$ is conjugation by an element of
$\Norm_G(D,e)$ and acts trivially on $D$, since the image
of this normaliser on $D$ is the $p'$-group $E$. Its actions
on both block algebras are inner. Thus $\tau$ still induces
the required power on $D$ and the same isomorphism classes
of two-sided tilting complexes on both sides.

Use the extension $G\rtimes\langle\tau\rangle$ and its
normaliser of $D$ $\Norm_G(D)\rtimes\langle\tau\rangle$,
with the order of $\tau$ in $\Aut(G)$. On the algebra corresponding to the global block
the generator acts by the power on $D$ fixing $E$.
On the algebra corresponding to the Brauer correspondent it induces the same power and preserves
every homogeneous space $kD v$, $v\in E$. These descriptions
also hold for the powers of the generator. By
Proposition~\ref{prop:cartanpower}\textup{(ii)} the two classes coincide.
Hence the linear character is trivial, as one sees by
applying the difference to the trivial module. The local
splitting was fixed before choosing the automorphism.
For even $h$, undoing any diagonal correction multiplies both actions by
$\eta_E$. Thus the isomorphism class of the same two-sided tilting complex is invariant for all
the required automorphisms. For odd $h$ apply
Corollary~\ref{cor:cyclic}, and for even $h$ use the calculation
for $\langle W,t\rangle$ in Section~\ref{bcnew:mixed}.

\subsection{Cuspidal unipotent characters in the classical groups}\label{gr:11.10}

Apply the filtration of Section~\ref{sec:mixproof}, in the notation of \eqref{ee:mixed} and \eqref{ee:mterm}. In the present case the fixed space may contain several summands of the dimensions of the negative cycles, so dimensions alone do not exclude a permutation interchanging such summands with those on which the defect group acts nontrivially.

\begin{lemma}\label{bc:cuspidal}
Let $q$ be odd, $d=\operatorname{ord}_p(q)=2h>2$ and $j,t$ positive integers with $j<p$. Suppose that $n=jh+l$ and that $G,l,H,t$ satisfy one of the following conditions.
\[
\begin{array}{c|c|c|c}
 G &l&H&\text{condition}\\ \hline
 \mathrm{Sp}_{2n}(q)&t(t+1)&\mathrm{Sp}_{2l}(q)&0<2t<h\\
 \mathrm{SO}_{2n+1}(q)&t(t+1)&\mathrm{SO}_{2l+1}(q)&0<2t<h\\
 \mathrm{SO}_{2n}^{(-1)^{j+t}}(q)&t^2&
      \mathrm{SO}_{2l}^{(-1)^t}(q)&t\ge2,\ 2t\le h
\end{array}
\]
Let $D$ be the product of the Sylow $p$-subgroups of the tori corresponding to $j$ negative cycles of length $h$ on the first $jh$ coordinates, with $H$ acting on the fixed space. Suppose that a block $b$ of $G$ has a maximal Brauer pair $(D,e)$ in which $e$ is the product of the principal block of these tori and the block containing the cuspidal unipotent character of $H$. Then there is a two-sided tilting complex between $kGb$ and its Brauer correspondent whose isomorphism class is invariant when each field automorphism of order prime to $p$ acts on both sides. Moreover, the Brauer correspondent is Morita equivalent to $kK_j$ with the field automorphisms of Section~\ref{bcnew:inputs}.
\end{lemma}
\begin{proof}
Write $T=C_{q^h+1}^j$, $M=T\times H$ and $H=\mathbf{H}^F$ for the corresponding classical group on the fixed space. The cuspidal symbol has one row empty and the other consisting of the integers from $0$ to $2t$ in types $\mathsf{B},\mathsf{C}$ and from $0$ to $2t-1$ in type $\mathsf{D}$. Indeed the absence of $1$-hooks forces both rows to be initial intervals. Removing common initial entries by shifting gives the stated rows by the rank and defect of the symbol. Since the largest entry is less than $h$, no $h$-cohook can be removed. Thus the character is $d$-cuspidal by Brou\'e--Malle--Michel \cite[p.~52, after (3.9)]{BMM93}. Its block has defect $0$ by Cabanes--Enguehard \cite[Theorem~22.9(ii)]{CE04}, applied with Levi subgroup $\mathbf{H}$ itself. Uniqueness of the cuspidal unipotent character gives invariance under the field automorphisms and also under the last sign change in even orthogonal type.

Since $q$ has order $2h$ modulo $p$, all the weights off the fixed space are distinct. Thus $M=\Cent_G(D)$ is the group of rational points of the Levi subgroup $\mathbf{M}$ centralising $D$. Let $N=\Norm_G(D)$. Every element of $N$ permutes the weight orbits and commutes with the $q$-power map on them. Hence $N/M$ embeds in $W_j$. The following representatives give equality. They preserve $e$, so the Brauer correspondent is $kNe$ and $\Br_D(b)=e$.

For the local action take a hyperbolic basis over the algebraic closure and write the Frobenius map on each summand corresponding to a negative cycle as a signed cycle times the split $q$-power operation. Use the same lift of a cycle on every summand. In symplectic type an interchange of two vectors of a hyperbolic pair carries a minus sign on one vector. Thus the rotations and permutations are rational with representatives over the prime field, with their relations holding modulo $T_{p'}$. In odd orthogonal type correct the determinant on the fixed space by a scalar. In even orthogonal type correct it by the interchange of the final hyperbolic pair. Both corrections commute with the Frobenius map on the fixed space, whose finite part in even dimension is the identity or that same interchange. Thus all the generators of $W_j$ occur. For the change of coordinates in even orthogonal type,
let $u$ interchange the two lines of the final pair. In the original
coordinates $F=\operatorname{Int}(\delta)F_q$ with $\delta=u^{j+t}$.
Let $w$ act by the chosen cycles and by $u^t$ on the fixed space.
Then $\det w=(-1)^{j+t}=\det\delta$, so Lang's theorem in the
special orthogonal group gives $g$ with
\[
                  g^{-1}F(g)=w\delta^{-1}.
\]
In odd orthogonal type use the product $w$ of the cycles with the
scalar correction on the fixed space, and in symplectic type use the
cycles alone, with $\delta=1$ in both cases. In each case
$\operatorname{Int}(g)^{-1} F\operatorname{Int}(g)=\operatorname{Int}(w)F_q$.
Since $F_r$ fixes $w\delta^{-1}$ and commutes with $F$, the element
$gF_r(g)^{-1}$ is rational. Conjugation by this element gives
the required inner correction to $F_r$.

After averaging over $T_{p'}$, remove the matrix algebra of the block of $H$ by its projective simple module. In even orthogonal type use a field-stable extension to the full orthogonal group as in Lemma~\ref{bo:field} below. In the other cases the complement acts trivially on $H$. If a lift $x$ acts on the matrix algebra by conjugation by $U_x$, then $U_x^{-1}x$ centralises the matrix algebra. The matrices are obtained from a representation of the complement. A matrix implementing the field automorphism on the extended module commutes with each $U_x$, since the chosen representatives are fixed by $F_r$. This gives $kK_j$ with the field automorphism raising each element of $D$ to the $r$th power and fixing $W_j$.

Choose a chamber to define a parabolic subgroup with Levi complement $\mathbf{M}$. List the coordinates of $H$ last, denote the corresponding set of simple reflections by $I$ and write $\omega=c\delta$ for the finite part of the rational structure, $\delta$ the automorphism of the full diagram and $cI=I$. On the coordinates of $H$ $\omega$ induces $\tau$, either the identity or last sign change. Let $\zeta=\exp(\pi\sqrt{-1}/h)$. Choose a $\zeta$-eigenvector on the space spanned by the first $jh$ coordinate vectors so that the coordinates of its real part $\rho$ there are nonzero and have distinct absolute values. This is possible since the eigenvector on each cycle may be multiplied independently by a scalar of absolute value $1$ and the arguments of its $h$ coordinates are distinct modulo $\pi$, being equally spaced modulo $\pi$ at intervals of $\pi/h$. Choose the scalars one cycle at a time. Only finitely many choices give a zero real part or equal absolute values of two real parts within the cycle. The absolute values already chosen on earlier cycles exclude only finitely many more scalars. By permuting these coordinates and changing signs, arrange that they are positive and in decreasing order. If necessary correct the parity on the coordinates of $H$. Then $\rho$ is in the open $I$-face and
\[
                  (\omega+\omega^{-1})\rho
                        =(\zeta+\zeta^{-1})\rho .
\]
In these coordinates each of the $j$ cycles has exactly one negative sign. Indeed successive arguments differ by $\pi/h$, so the cosine changes sign just once in a half-turn. After making the coordinates positive, the change of sign occurs immediately before or after the coordinate of smallest absolute value in that cycle.

On $I^\perp$ the hyperplanes cut out by roots outside the Levi are the coordinate hyperplanes and the hyperplanes of equality up to sign. This holds also in type $\mathsf{D}$, since the coordinates of $H$ vanish on $I^\perp$. At a crossing enlarge $I$ by the simple roots vanishing there. The product of the longest element of the enlarged parabolic subgroup and the longest element of $W_I$ takes the current chamber to the next one. At a coordinate wall in types $\mathsf{B},\mathsf{C}$ the enlarged connected diagram has central longest element. Thus the calculation of inversions in the proof of Proposition~\ref{dnew:top} applies. The roots outside the Levi vanishing at a crossing are exactly the inversions of the corresponding change of chamber. They give the length-additive factorisations for cyclic conjugacy on the parabolic Deligne--Lusztig cover. This uses only the arrangement and imposes no bound on $|H|_p$.

Let $\mathcal{R}$ denote induction by this cover. Take $a$ to be the product of the average over $T_{p'}$ and a primitive idempotent in the block algebra of $H$ of defect $0$. Set $X=kMa$. The normaliser and field actions preserve the real eigenspace of $\omega+\omega^{-1}$ containing $\rho$ in $I^\perp$. Hence the changes of chamber give the semilinear maps on the cover as in Proposition~\ref{dnew:top}. Conjugating the images of the chosen primitive idempotent back to it by units of the matrix algebra for $H$ gives the maps for $\mathcal{R} X$.

For the fixed point sets apply the argument in the proof of
Proposition~\ref{dnew:top}. It uses only
$\Cent_{\mathbf{G}}(D)=\mathbf{M}$, coprimality for the
unipotent radical $\mathbf{U}$ and
$\mathbf{M}\cap\mathbf{U} F(\mathbf{U})=1$ for two parabolics
with common Levi subgroup. Thus an injection $D\to G$ with
nonempty fixed point set for its graph is conjugate to inclusion
and the fixed set at $\Delta D$ is $M$. The left point
stabilisers are $r$-groups and the right ones are trivial.
As there, passing to Sylow $p$-subgroups of the stabilisers
gives permutation modules free on each side with the original
modules as summands. By Rickard~\cite[Theorems~3.2 and~4.2]{Rick94}
the Brauer construction at $\Delta D$ gives $X$ in degree $0$
after extension of scalars from $\mathbb{F}_p$ and multiplication by $a$.

By the trace calculation following \eqref{ee:estimate} the semilinear maps and their $kD$-multiples give at least $|D||W_j|$ linearly independent endomorphisms of $\mathcal{R} X$ in degree $0$. Indeed the coefficient of $1$ in $(\sum_{d\in D}d)a$ is nonzero, since on the matrix algebra for $H$ the coefficient of $1$ is a nonzero multiple of matrix trace. Thus for Lemma~\ref{sm:toruscompat} it suffices to prove the corresponding upper bound on the total dimension of the graded endomorphism algebra.

Choose $b_0\in W_I$ such that the cuspidal unipotent character of $H$ has nonzero scalar product with the Deligne--Lusztig character for $b_0$ with trivial character of the torus. Let $V_{b_0}$ be the complex of the full Deligne--Lusztig cover for a Borel subgroup of $\mathbf{M}$ at $b_0$. Its projection onto $e$ is nonzero since the integral projection is nonzero in characteristic $0$ and reduction detects acyclicity by Nakayama's lemma. As in \eqref{ee:mixed}, $eV_{b_0}$ is a sum of $m_*>0$ shifted copies of $X$, since $T$ contributes its regular module and the block algebra of $H$ is a matrix algebra. It suffices to bound the total dimension of the cohomology of
$\operatorname{RHom}_G(\mathcal{R} X,\mathcal{R} V_{b_0})$
by $m_*|D||W_j|$.

Use \eqref{eq:mixpieces} and Lemma~\ref{lem:mixcells}
with $v=c$ and $c\delta$ in place of the operator denoted by $c$ there.
In particular the right transform in \eqref{ee:mfil} is
$R_{\delta(z)^{-1}}^!$. Write a right $I$-minimal representative $z$ as $\alpha w$, with $\alpha\in W_I$ and $w$ of minimal length in its double coset. If the term for $z$ contributes, then
\[
                W_IwcW_I=W_Ic\delta(w)W_I .
\]
Indeed, by \eqref{eq:mixineq}, for some $a'\in W_I$,
\[
 zca'\le b_0c\delta(z),\qquad ca'\delta(z)^{-1}\le z^{-1}b_0c .
\]
Since $\delta$ fixes $\rho$, the two differences of inner products are nonnegative with sum $0$ by the eigenvector identity. Each step of equality preserves the $W_I$-double coset. For $w$ normalising $W_I$, $z=w$ and $wc=c\delta(w)$ by minimality. These positions are precisely the elements of $W_j$. For each, the term in \eqref{ee:mterm} uses the full cover for $w^{-1}b_0w$ in the Levi subgroup. Since $e$ is invariant, this contributes $m_*|D|$, as $\End_M(X)\simeq kD$. It remains to treat the other positions.

Let $v$ be the shortest representative of the common double coset. Write
\[
       wc=a_1v,\qquad c\delta(w)=v b_1,
       \qquad a_1,b_1\in W_I
\]
with lengths adding. Let $K'=I\cap v^{-1}I$ and $J=I\cap w^{-1}I$. By Lemma~\ref{lem:mixcells}, in $H$ the successive quotients are shifts of complexes induced from Borel subgroups, with arbitrary modules for the corresponding finite tori, at the positions
\[
                       y u,\qquad y\in W_J,\qquad u=cb_1c^{-1}.
\]
The diagram convention is as follows. In that argument the right transforms for $z$ and $wb_1^{-1}$ become those for $\delta(z)$ and $\delta(w)b_1^{-1}$. Moving the right transform for $\delta(\alpha)$ to the left uses $\tau(\alpha)=c\delta(\alpha)c^{-1}$.
As in the proof of Lemma~\ref{lem:mixcells}, after removing $R_{b_1}^!$ the upper bound on the right, on passage to left $W_I$-cosets, is represented by $c\delta(w)b_1^{-1}=v$. For a contributing cell $ca'$ with $a'\in W_I$ the lower bound is $wca'$. The shortest element of $W_Iwca'=W_Iva'$ must then be at most $v$ and hence equal to $v$ by minimality in the double coset. Thus $a'\in W_{K'}$. Now $cK'=J$ by the first length-additive factorisation, and $b_1\delta(J)=K'$ by the second. Thus the final right transform becomes $u$ in Levi coordinates and is length additive after $y$. In particular the finite part of the torus in $H$ is $yu\tau$, with $\tau$ including the diagram operation.

On the first $jh$ coordinates the partially defined signed permutation of $w$ commutes with the product of the $j$ cycles, by equality of the double cosets. The missing domain and range therefore consist each of $i$ whole cycles, $i>0$. Let $m_0=ih$ and $s=l-m_0$. Within the coordinates of $H$ those taken to the first $jh$ coordinates by $w$ are the first $m_0$, in increasing order of image indices, with positive signs except possibly at the last one if $s=0$ in type $\mathsf{D}$. Indeed minimality on the right gives positivity on all positive roots of $H$, in particular on every pair of roots $e_j-e_k,e_j+e_k$ with $j<k$. The inverse satisfies the same conditions. It follows that $W_J$ acts on the final $s$ coordinates.

On the first $m_0$ coordinates of $H$ $u\tau$ agrees with $w^{-1}\omega w$. Indeed $a_1\omega w=w u\omega$ and $\omega$ restricts to $\tau$ on the coordinates of $H$, while $a_1$ fixes the image of those coordinates. Thus $u\tau$ has just $i$ negative entries there. In the exceptional choice of a last sign this amounts to conjugating the relevant cycle by a sign on the axis of smallest absolute coordinate. This moves the minus sign from one of the two adjacent positions to the other, preserving the number of minus signs.

For each $x\in W_I$ with $x\le yu$, at least $m_0-i$ of the first $m_0$ axes are taken by $x\tau$ to positive axes within that set. To see this, order the signed indices as
\[
                  1<\cdots<l<-l<\cdots<-1 .
\]
An increasing reflection step in signed Bruhat order is increasing also on these $2l$ letters, by one interchange or by two disjoint interchanges, both increasing. This follows from the criterion that the corresponding positive root be sent to a positive root. In type $\mathsf{D}$ the same holds after right multiplication by $\tau$, which preserves the positive long roots. Such an interchange can only decrease the number of entries in the initial $m_0$ by $m_0$ square of the permutation matrix. For $x=yu$ the number is $m_0-i$, proving the assertion.

On the first $m_0$ indices draw an arrow from $a$ to $b$ when $x\tau$ sends $a$ to $b$ with positive sign. There is either a directed cycle or a union of at most $i$ paths, counting single vertices as paths. In the latter case some path contains at least $h$ vertices since $m_0=ih$. Thus $x\tau$ has a positive cycle or a negative cycle of length at least $h$. A torus with a positive cycle lies in a Levi subgroup of a proper rational parabolic subgroup, so the scalar product with the cuspidal unipotent character of $H$ is $0$ by Harish-Chandra reciprocity.

For a negative cycle of length $k_0\ge h$, factor the induction from the torus through the centraliser of the corresponding subtorus with $q^{k_0}+1$ rational points. By Asai's formula in Malle \cite[Theorem~1(b)]{Mal20}, an occurrence of the cuspidal character would require a removable $k_0$-cohook in its symbol. There is none since the largest entry is less than $h$.

If a degenerate symbol on the smaller orthogonal group corresponds to two
characters, this formula uses their sum. Their multiplicities in the Lusztig
restriction of the cuspidal character are
equal. Indeed an improper rational isometry on the smaller
space, extended by the identity on the chosen cycle, fixes
the cuspidal character by uniqueness and interchanges the two characters.
It preserves the chosen torus factor and a parabolic defined by ordering
the weight lines on the chosen cycle. Thus vanishing of
their sum suffices over characteristic $0$.

Thus for all $x\le yu$ the ordinary Deligne--Lusztig character with trivial character of the torus has scalar product $0$ with the cuspidal character. The latter lifts the unique simple module in its block of defect $0$, so this scalar product is the Euler pairing with that simple module. If the projection of the complex for a Deligne--Lusztig variety of flags were nonzero for some $x\le yu$, then a minimal such $x$ would be minimal in the whole Bruhat order for this nonvanishing. Its Euler pairing would be nonzero by Craven--Dudas--Rouquier~\cite[Proposition~3.5]{ar170107097}. This implication requires no assumption on the order of the torus.
On the right of the full cover the regular module of the principal block of the finite torus has only trivial composition factors. Thus the projection on the left to the cuspidal block vanishes for this summand by the filtration by trivial modules. The other blocks of the torus correspond to nonidentity semisimple $p'$-elements, so their contributions to the unipotent block vanish by Bonnaf\'e--Rouquier~\cite[Theorem~11.4]{ar0201146}. The projected complex of the full cover is therefore acyclic. Derived tensor product over the finite torus gives vanishing for every coefficient module.

Consequently only the $|W_j|$ positions with $w$ normalising $W_I$ contribute, giving the bound $m_*|D||W_j|$. The lower bound in degree $0$ now forces equality and vanishing in all other degrees for the graded endomorphisms of $\mathcal{R} X$. Apply Lemma~\ref{sm:toruscompat} to the semidirect product of
$G$ with the $p'$-part of the group generated by $F_r$. This group
preserves $b$, since the field automorphisms after the inner corrections preserve $(D,e)$.
The fixed sets and semilinear maps above give the remaining
hypotheses of the lemma. The identity component of the graded
equivalence is therefore a two-sided tilting complex with the
required invariance.
\end{proof}

\subsection{Unipotent blocks over odd fields and the determinant}\label{bo:sec}\label{gr:11.11}

This subsection proves \textup{(iii)} of Section~\ref{bcnew:inputs} for odd $q$, with the notation $d,h,L,W_j,K_j$ and $\varepsilon_j$ used there. Throughout this subsection $p$ and $q=r^f$ are odd and $p\nmid q$. The full orthogonal group means the
isometry group. For the nonsplit even orthogonal groups use hyperbolic coordinates
over the algebraic closure with Frobenius map $\tau F_q$, where $\tau$
interchanges the two lines of the last pair. Write $\phi=F_r$ in
these coordinates. In particular $\phi^f$ need not be trivial on
the special orthogonal group.

For the unipotent blocks use the results of Cabanes--Enguehard~\cite[Theorem~22.9 and Lemma~22.18]{CE04}, and the description of
$d$-cuspidal symbols in Brou\'e--Malle--Michel~\cite[Section~3, (3.5) and (3.9)]{BMM93}. Here the prime is odd and good, and $\mathsf{D}_4$ has no
triality twist. On symbols one
successively removes $h$-hooks for $d$ odd and $h$-cohooks for $d$ even, the
latter moving a bead to the other row. The weight $j$ is the
number of such moves. The unipotent characters of the connected group in a
block have the same $h$-core or $h$-cocore, respectively, up to interchange of the rows. At positive weight
take the two copies together for a core or cocore with equal rows in type
$\mathsf{D}$. At $0<j<p$ a maximal pair has $D=C_L^j$ on $j$ summands of
dimension $2h$, with cycles positive for $d$ odd and negative for $d$ even. Its
block is the product of the block for the trivial character of the $p'$-part of the
corresponding torus and the unipotent block of defect $0$ of the core or cocore on
the fixed space. If the core or cocore has rank $0$ then the block of the centraliser is principal, so Brauer's third main theorem gives the principal block.
In type $\mathsf{D}$ a core or cocore of rank $1$ gives the trivial character of the
special orthogonal group of the fixed plane. This torus has order prime to $p$.

The next step verifies the maximal pair in type $\mathsf{D}$. It
uses the argument of Kessar--Malle \cite[Lemma~2.11 and
Proposition~2.12]{KM}. Let $\mathbf{M}$ be the Levi of the
unipotent $d$-cuspidal pair, with
\[
 M=\mathbf{M}^F=T_1\times\cdots\times T_j\times H,\qquad
 |T_i|=q^h-(-1)^{d+1},\qquad \lambda=1\boxtimes\rho ,
\]
where $H$ is the special orthogonal group on the fixed space and $\rho$
has the corresponding core or cocore as its symbol. Write $Z=\prod_i(T_i)_p$ and let $z_i$
generate $(T_i)_p$. Here $G$ denotes the special orthogonal
group and $b$ its specified unipotent block. Each $z_i$ has
$2h$ distinct nontrivial weights on the corresponding summand, since already
on its subgroup of order $p$ the weights are the multiples
by $\langle q,-1\rangle$. Thus successive centralisers of
$z_1,\ldots,z_i$ are connected Levi subgroups, splitting off exactly
the first $i$ tori, and the final centraliser is $\mathbf{M}$.

The character $\rho$ has defect $0$. One can see this
directly from the ordinary degree formula (Carter~\cite[pp.~471, 476]{Carter85}, using that
central isogeny preserves unipotent degrees).
On row $\beta\in\{0,1\}$ write an entry as $a=r_0+hm$, $0\le r_0<h$.
Its denominator contributes
$\prod_{i=1}^a(q^{2i}-1)_p=L^m(m!)_p$. A position below it on
the same runner has entry $r_0+hm'$ with $0\le m'<m$, in the
same row for odd $d$, and in row $\beta+m-m'\bmod 2$ for even
$d$. The corresponding difference of powers of $q$ in one
row or sum across rows contributes $L(m-m')_p$ in the
numerator by lifting the exponent. These are precisely the
pairs giving a nontrivial $p$-part. Every lower position is
occupied in the core or cocore, so cancellation leaves $|H|_p$
as the $p$-part of the degree. A trivial group on the fixed space or a
fixed plane is immediate.

At any stage with current centraliser $\mathbf{C}$, let $\chi$
be a constituent of $R_{\mathbf{M}}^{\mathbf{C}}\lambda$.
By~\cite[Proposition~8.25]{CE04}, $\chi$ is unipotent and
each constituent of its Lusztig restriction to $\mathbf{M}$ is
unipotent,
hence trivial on the torus factors. Since $\rho$ vanishes
on $p$-singular elements, writing $d^1$ for restriction to
$p$-regular elements extended by zero gives
\[
 \langle{}^*R_{\mathbf{M}}^{\mathbf{C}}\chi,d^1\lambda\rangle
 =|Z|^{-1}\langle{}^*R_{\mathbf{M}}^{\mathbf{C}}\chi,
                    \lambda\rangle\ne0.
\]
By \cite[Lemma~2.11]{KM} there is a Brauer pair at the next
$z_i$ with block containing a constituent of the corresponding
induction in the next centraliser. The preceding $z_k$ are
central at that stage, so these inclusions compose as inclusions
of Brauer pairs. Start with a constituent in $b$ of
$R_{\mathbf{M}}^{\mathbf{G}}\lambda$. Indeed the degree of this virtual character is nonzero
by~\cite[Proposition~10.2.9]{DM20}, and its constituents belong to $b$
by~\cite[Definition~21.5 and Theorem~22.9(i)]{CE04}. This gives $(Z,f)$ with $f$ the
block of $\lambda$.

Let $\Pi$ be a Sylow $p$-subgroup of the group permuting the $j$ torus factors
on the isometric summands, acting trivially on the fixed
space. This $p$-group acts by special isometries since $p$ is
odd. It stabilises $f$, the product of the average over the
$p'$-parts of the torus factors with the block idempotent of $\rho$. The
Brauer image of $f$ under $\Pi$ is nonzero, since the terms
with identity in all torus coordinates survive. Let $Q=Z\rtimes\Pi$.
As $\Cent_G(Q)=M^\Pi$, the Brauer map at $Q$ on $b$ is obtained
by first taking the image at $Z$ and then the image under $\Pi$.
Choosing a block under the image of $f$ gives a $b$-pair at
$Q$ above $(Z,f)$. Extend it to a maximal pair $(P,g)$.
Since $f$ has defect $Z$, $\Cent_P(Z)=Z$.
Indeed the subpair at $\Cent_P(Z)$ lies over $(Z,f)$, so
$\Cent_P(Z)$ is contained in a defect group of $f$.

The unique elementary abelian subgroup of $Q$ of rank $j$ is
$Z[p]$. In fact if the permutation image of an elementary
abelian subgroup has orbit sizes $p^{a_t}$ then its rank is
at most $\sum_t a_t$, and the kernel in $Z$ has rank at most
the number of orbits. Since $p^{a_t}>1+a_t$ for $a_t>0$,
equality with $j$ forces trivial permutation image. Consequently
$Z=\Cent_Q(Z[p])$ is characteristic in $Q$. The action on
weights embeds $\Norm_G(Z)/M$ in $C_{2h}\wr\mathfrak{S}_j$,
since the weights on each summand of dimension $2h$ are the multiples of a single weight
by the group $\langle q,-1\rangle$ of order $2h$.
Thus
\[
 Q\le\Norm_P(Q)\le\Norm_P(Z),\qquad
 |\Norm_P(Z)|\le |Z|(j!)_p=|Q|.
\]
The normaliser condition gives $P=Q$. In particular the
order of a defect group is $L^j(j!)_p$, the $p$-rank is $j$, and the defect group
is abelian exactly when $j<p$.

Recall the action of an isometry of determinant $-1$ on the
unipotent characters of the special orthogonal group. In the split case it exchanges the
two characters attached to a degenerate symbol and fixes the other
characters by restriction from the connected conformal group (Cabanes--Enguehard~\cite[Propositions~15.9 and~15.17]{CE04}). In the nonsplit case it fixes each character.
For simple type the nonsplit assertion follows also from
Geck and Malle~\cite[Theorem~4.5.11]{GM20}. The $1$-hook argument following
\eqref{bo:projection} below gives a direct check throughout
the nonsplit tower, including the small ranks.

For the full even orthogonal group call the blocks over these
blocks of the special orthogonal group unipotent. At positive weight an
interchange can be corrected by an isometry of determinant $-1$ on the sum of the $j$ summands
as below. Hence the two choices for the degenerate symbol on the fixed space give
conjugate pairs in the special group and in all cases
the block of the special group is invariant under the full group.
For the local calculation suppose $0<j<p$.
In the full group one has
\[
 \Norm_{\mathrm{O}}(D)
   =\mathrm{O}(V_0)\times \bigl(T_{\mathrm{a}}\rtimes W_j\bigr),
 \qquad
 T_{\mathrm{a}}=\bigl(C_{q^h-(-1)^{d+1}}\bigr)^j ,
\]
where $V_0$ is the fixed space and a missing factor is trivial.
Indeed the independent weights and their inverses distinguish the
summands of dimension $2h$. In a hyperbolic basis adapted to the twisted Frobenius map the signed permutations
centralising the signed permutation defining the torus act by permutation of the basis lines,
giving the stated section. The determinant on the sum of these summands is
$\varepsilon_j$. A negative cycle has determinant $-1$, and for a positive cycle
the rotations have determinant $1$ and the interchange of dual spaces has
determinant $(-1)^h=-1$. Permutations of the summands have determinant $1$. Thus the
normaliser in the special group can realise an improper isometry on the fixed space by
an isometry of determinant $-1$ on its complement. For unequal rows the character on the fixed space
is invariant under that isometry and has two extensions. For equal
rows and positive rank on the fixed space the two characters of the group on the fixed space are
interchanged, giving one induced character. These give respectively
two blocks or one block of the normaliser in the full group above the block
of the normaliser in the special group, with just
one also when $V_0=0$. Indeed the blocks on the fixed space have defect $0$
and projection onto the trivial character of the $p'$-part of the torus $T_{\mathrm{a}}$ gives $kK_j$. This algebra has one block
since the normal Sylow subgroup is self-centralising. Apply
Brauer correspondence, which commutes with determinant twist.
To determine which blocks cover the given block, multiply
the idempotents after applying $\Br_D$, since all covering blocks
have the same defect up to conjugacy by the coprime index.
In fact the same count of covering blocks holds for every $j>0$.
For the maximal pair at $Q=Z\rtimes\Pi$ the centraliser in the
full group is $\mathrm{O}(V_0)\times T_{\mathrm{a}}^{\Pi}$.
The block of $\Cent_G(Q)$ belonging to this pair is given by
$\rho$ on $\mathrm{SO}(V_0)$ and the principal block on
$T_{\mathrm{a}}^{\Pi}$, by the Brauer image of $f$ under $\Pi$.
All maximal pairs of the special block are conjugate. Its
covering blocks therefore correspond to the orbits of the
stabiliser of this pair on the covering blocks of the centraliser,
by conjugacy of maximal Brauer pairs and the coprime index.
The normaliser preserves $V_0$ and acts on $\mathrm{O}(V_0)$
by inner automorphisms. Thus for unequal rows the two extensions
give distinct covering blocks exchanged by tensoring with the
determinant. For equal rows there is just one covering block,
also when $V_0=0$.
If tensoring with the determinant interchanges two blocks $B,\det B$, projection onto the first summand gives
\begin{equation}\label{bo:projection}
 k\mathrm{SO}(B+\det B)
    =\bigl(k\mathrm{O} B\oplus k\mathrm{O}\det B\bigr)^{\det}
    \ \simeq\ k\mathrm{O} B .
\end{equation}
The assertion on improper isometries in the nonsplit case follows directly from the branching graph for the connected groups obtained by adding a single hook and the character degrees.
Only ordinary induction is needed for the connected groups.
The rule for one hook and the degree calculation below
are independent of $p$ and of the action on extensions
to the full group.
Take an isometry of determinant $-1$ on the anisotropic plane
throughout the tower. It preserves degrees and commutes
with induction along split linear factors. By the $1$-hook
rule below the branching graph for the connected groups is a disjoint union of products of
two Young graphs. In each component the row lengths are
unequal, of difference $2t$ with $t>0$ odd, and the initial
vertex, of rank $t^2$, is fixed. As shown below, a rank-preserving automorphism of this graph
can only permute the two directions in a component
and transpose the partitions in either Young graph. The initial two
degrees have ratio $q^{2t}$ in some order, and the
horizontal and vertical continuations have different
degrees in each direction. These inequalities are
numerical consequences of \eqref{lsalt:ratio} below,
which is identical for the connected nonsplit group
since the indices are the same and there are no degenerate symbols.
Thus no character is moved.

Consequently by Clifford theory a nondegenerate symbol has two
characters of the full group exchanged by tensoring with the determinant, and a degenerate symbol
has one, restricting to the sum of the two corresponding characters of the special group. Each covering
block contains a unipotent character of the full group by induction and
determinant twist. The ordering of the rows is explained below.
Follow only one such character at a time.

In even orthogonal type of rank $2$ or $3$, every unipotent block of
positive defect of the connected group is principal.
Indeed the simply
connected groups have types $\mathsf{A}_1\times \mathsf{A}_1$, $A_1(q^2)$, $\mathsf{A}_3$
or $\,{}^2\mathsf{A}_3$. For the last two, among partitions of $4$ with
positive weight for $e=\operatorname{ord}_p(\pm q)$ there is
only the principal $e$-core. For $e=2$ a $2$-core has triangular
size, and for $e=3,4$ the possible sizes are $1$ and $0$
respectively. For $e=1$ all unipotent characters are in the
principal block. This uses the general linear and unitary block
rule of Fong and Srinivasan~\cite[Theorems~(5D), (6A) and (7A)]{FS82}. Unipotent characters restrict to the
corresponding unipotent characters of the special group, and the
principal block covers only the principal block. For $e>1$ the
determinant index is prime to $p$, so characters of weight $0$ remain
of defect $0$. The two $\mathsf{A}_1$ factors in the split case of rank $2$
are both defined over $\mathbb{F}_q$. Central isogenies here have kernel and
rational cokernel of $2$-power order and preserve the unipotent
characters. For $n=2,3$ and $h=1$ all $n$ summands of dimension $2h$ occur if the
sign of the full space is $(-1)^{(d+1)n}$, and otherwise $n-1$ occur with
one fixed plane of the other sign. For $h>1$ there is at most
one such summand and the remaining rank is at most $1$ if a summand
occurs. These are exactly the positive-weight cases of the
symbol rule above, and the normaliser argument applies verbatim.
In rank $1$ the full even orthogonal group is the semidirect
product of the special orthogonal torus with a group of order $2$
acting by inversion. A block of positive weight has $h=1$, and projection onto the trivial character of the $p'$-part of the torus already gives $kK_1$. Types $\mathsf{B}_1,\mathsf{C}_1$ use the two
unipotent characters of type $\mathsf{A}_1$.

\begin{lemma}\label{bo:field}
Let $q$ be odd. Then the field automorphism $\phi$ fixes each
ordinary unipotent character of the full orthogonal and symplectic
groups. For the full even orthogonal group it fixes every irreducible
character lying above a Lusztig series of the special orthogonal
group whose semisimple element has square $1$.
In particular it fixes both extensions to the full group
of an invariant cuspidal unipotent character of
$\mathrm{SO}_{2t^2}^{(-1)^t}(q)$ for $t>0$.
\end{lemma}
\begin{proof}
For symplectic groups the assertion for every series whose
semisimple element has square $1$ follows from
Taylor~\cite[Theorem~1.6]{Tay18}. Indeed in the odd special orthogonal
dual the centraliser of such an element contains representatives
of all coordinate inversions of a maximal torus, including on a
negative plane of dimension $2$. It therefore cannot lie in a
proper Levi subgroup. For odd special orthogonal groups the unipotent case
follows by the field compatibility of ordinary Jordan
decomposition with connected centre (Schaeffer Fry--Taylor--Vinroot~\cite[Theorem~6.2]{SFTV25}, applied to the field isogeny) and the symplectic
assertion. The full odd orthogonal group has an additional central factor of order $2$.

Here are details for the full even orthogonal group, to distinguish the
two extensions without choosing a Jordan decomposition.
Let $(V,\beta)$ have even dimension $m>0$, let $\dim W=m$,
and take the ordinary Weil representation on the dual pair
\[
 H=\mathrm{Sp}(W\oplus W^*),\qquad \mathrm{O}(V).
\]
Take a nontrivial additive character $\psi$ of $\mathbb{F}_q$ obtained
by composing a nontrivial character of the prime field with the absolute trace. In the
Schr\"odinger model on functions of $f:W\to V$ the symmetric
maps $A:W^*\to W$ in the Siegel radical act by multiplication by
$\psi(\operatorname{tr}(f^*\beta A)/2)$, writing $f^*\beta$
for the form $(u,v)\mapsto\beta(fu,fv)$. The two linear actions by change
of variables have trivial determinant factors since both
dimensions are even. This follows from Gurevich--Howe~\cite[version of 6~December 2016, Remark~2.3.2(A),(C) and (3.2)--(3.4)]{GH17} applied to the symplectic space $(W\oplus W^*)\otimes V$.
For a form $B$ on $W$ isometric to $\beta$, the eigenspace at
$A\mapsto\psi(\operatorname{tr}(BA)/2)$ consists exactly of
functions on the isometries $(W,B)\to(V,\beta)$ by the perfect
trace pairing. Choosing one isometry gives an isomorphism of the two isometry groups under which this space is the regular bimodule.

In particular the multiplicity space there of any irreducible
$\rho$ of $\mathrm{O}(V)$ is the irreducible $\rho^\vee$ on
$\mathrm{O}(W,B)$. Decomposing the whole Weil representation
under the product gives an irreducible $\sigma$ of $H$
paired with $\rho$ whose eigenspace at $B$ is precisely this
$\rho^\vee$. For $\rho$ as in the assertion the semisimple element
of the series containing $\sigma$ also has square $1$. Indeed the eigenvalues
different from $\pm1$ agree, with multiplicities, for the two semisimple elements by Pan~\cite[Proposition~5.1, (5.2) and the first condition of Theorem~5.10]{Pan24}. This holds over every odd field
and is unchanged by tensoring with the determinant. By Taylor~\cite[Theorem~1.6]{Tay18},
$\sigma$ is fixed by the field automorphism. Compose this automorphism of $H$ with the
inner automorphism given by a change of basis of $W$ taking
$\phi(B)$ back to $B$. This fixes the indicated
Siegel character since the absolute trace is invariant. On
its stabiliser in $\mathrm{GL}(W)$ the resulting action agrees
with $\phi$ up to an inner automorphism of the full isometry
group, since two semilinear isometries for the same field
map differ by an isometry. Thus the eigenspace character
$\rho^\vee$, and hence $\rho$, is fixed. The zero space gives
the trivial group.
\end{proof}

\paragraph{Harish-Chandra induction and restriction.}
Use the Harish-Chandra functors and their endomorphisms
of Li--Shan--Zhang \cite[Sections~2--5]{ar231115229}.
The facts needed here admit a direct verification. In particular no
classification of charges for nonunipotent characters, or
relations for adjacent distinct residues, will be needed.

Suppose $d>1$. Let $G_n$ be symplectic in dimension $2n$,
full orthogonal in dimension $2n+1$, or full orthogonal in
dimension $2n$. In the last case fix the Witt type. In each
tower adjoin hyperbolic planes, starting at the anisotropic
kernel. Thus $n$ starts at $1$ in the nonsplit even orthogonal
tower and at $0$ otherwise. Write $\delta=1$ in the first two
cases and $\delta=0$ in the last. Write $A_n=R G_n$, working over
a complete splitting discrete valuation ring of residue
characteristic $p$, its fraction field or its residue field.
Fix compatible choices of ordinary and residue fields, for
example via $\overline{\mathbb{Q}}_p$ with residue field
$\overline{\mathbb{F}}_p\subseteq k$. Work over finite
extensions large enough for each finite calculation and
extend scalars from the residue field to $k$. In $G_{n+1}$ let $P_n$
stabilise the first line of the new plane, with Levi factor
$\mathrm{GL}_1(q)\times G_n$ and radical of order
$Q_n=q^{2n+\delta}$. Let $a_n$ average the radical together
with the scalar factor. The denominators of these averages are units. Denote
induction and restriction by
\[
 F=A_{n+1}a_n,\qquad E=a_n A_{n+1}.
\]
The latter is both adjoints of the former, and both are
projective on both sides. Indeed a coset of the subgroup
averaged in $a_n$ specifies a singular line $L$ and an
isometry of the old space onto $L^\perp/L$, and conversely.
These pairs give a basis of $F$, free on the right
over $A_n$ with one generator for each line. Use insertion
of $a_n$ and multiplication for $F\dashv E$. For $E\dashv F$
use projection to $R P_n$ followed by $a_n g\mapsto g$
for $g\in G_n$, and the dual-basis sum
$\sum_{g\in G_{n+1}/P_n}g a_n\otimes a_n g^{-1}$.
The same formulas specify the adjunctions at both ends of
every step, with absent functors zero at the bottom.

Use the following operators on the right of the induction
bimodules, writing $a'=a_{n-1}$ when there are two new planes.
At each step the newly adjoined plane is the last one.
\[
 X_{n+1}=q^n a_n x a_n,\qquad T=q a_n s a_n
      =q a_na'sa_na'.
\]
Here $x$ exchanges the two basis lines of the last hyperbolic
plane, with one minus sign for the alternating form, and $s$
interchanges the last two planes. Both are identity on the
complement. For the equality in $T$, conjugating the averaging
subgroup of $a'$ by $s$ takes it into the averaging subgroup
of $a_n$. In the notation of Li--Shan--Zhang~\cite[Section~2.1.5]{ar231115229},
$X_{n+1}$ is the dot $X^+$ and the crossing $T$ is $q^{1/2}T^+$.
Any change of signs of the two basis vectors of a new pair
by $-1$ is absorbed by the average over the scalar factor.
The dot centralises $G_n$. Its mates on
restriction for either adjunction are left multiplication
by the same element. For the second adjunction this follows
also by composing the projection with the coefficient of
the identity in $A_n$, which gives a scalar multiple of the coefficient of the identity
in $A_{n+1}$ on $a_n A_{n+1}a_n$. The field automorphism preserves the planes, these maps,
and both adjunctions, using a semilinear isometry on the
fixed middle space in the nonsplit tower. At the two ends
twisting both actions by the determinant in orthogonal type preserves
the adjunctions and $T$ and takes $X$ to $-X$.

On the pairs just described the dot sums over opposite lines with
coefficient $q^n/Q_n$. The orthogonal complement of their span maps isomorphically onto both quotients. Indeed the radical acts
regularly on opposite lines, as is also seen by writing a
vector on such a line with last coordinate $1$. On
flags with two steps, $T$ sums with coefficient $1$ over the other lines of
the fixed singular plane, leaving the isometry on the quotient unchanged.
On these flags the dot on the second induction is
$a'X_{n+1}=X_{n+1}a'$.
Thus the flag relations give
\[
 (T+1)(T-q)=0,\qquad T X_n T=q X_{n+1}.
\]
For the first equality count the $q$ other lines. The braid
relation of length $3$ follows on flags in a space of dimension $3$, since either reduced
gallery to an opposite flag has a unique intermediate
sequence. For the second equality start at $L\subset U$.
The three moves give an opposite line $L'$ to $L$, with the
intermediate line necessarily $U\cap (L')^\perp$. Conversely
this line determines the three moves for each $L'$, with
final plane spanned by it and $L'$. This gives precisely
the isometry of quotients induced by $(L+L')^\perp$, and
$q^{n-1}/Q_{n-1}=q\,q^n/Q_n$. Separate dots commute by
centralisation, and operators on disjoint steps commute.

The bimodule decomposition is as follows.
\begin{equation}\label{lsalt:mackey}
 EF=a_nA_{n+1}a_n
  = A_n a_n\ \oplus\ A_n X_{n+1}\ \oplus\ FE .
\end{equation}
Embed $FE$ by $a a'\otimes a'b\mapsto aTb$ for $a,b\in A_n$,
tensoring over $A_{n-1}$. These summands have disjoint supports
according as the two lines are equal, opposite, or distinct
and perpendicular. In the third case there is
a singular line on each of the two old spaces and an
isometry of the two further quotients. Indeed the image of
the second line in the first quotient is fixed by the first
averaging subgroup. That subgroup acts transitively on the
lifts of this image, and the stabiliser of a lift induces
on the second quotient exactly the averaging subgroup of the
remaining first line. To see this, take the two lines in distinct
hyperbolic pairs. On the second quotient the stabiliser acts by
scalars on the first line and trivially on the further quotient
by this line in its perpendicular space. Conversely the unipotent
radical of the stabiliser of the first line in the second quotient,
and the scalars on that line, lift to transformations fixing the
second hyperbolic pair pointwise. The two singular lines and the
isometry thus index both the double-coset averages and the basis
of $FE$ obtained by taking pairs of the above bases modulo the
action of $G_{n-1}$. The indicated map
takes the latter basis to $q$ times the corresponding
averages. This proves the splitting integrally, including at
the bottom where there is no third summand.

In characteristic $0$ take any irreducible $\lambda$ killed
by $E$ and write $V_m=F^m\lambda$. By \eqref{lsalt:mackey},
$EV_m\simeq 2m V_{m-1}$. Consequently the series of different
$\lambda$ are disjoint by adjunction, every irreducible lies
in one by descending, and
$\dim\mathrm{End}(V_m)=2^m m!$. The dots and crossings generate
this endomorphism algebra. Indeed under
\[
 \mathrm{End}(FV)\simeq\mathrm{Hom}(V,EFV),\qquad V=V_{m-1},
\]
the first two summands give $F\mathrm{End}(V)$ and its
product with the last dot. The third gives all of
$\mathrm{End}(EV)$ by the other adjunction. Every such map
is a sum of maps factoring through $V_{m-2}$ when $m\ge2$.
Both factors are adjoints of endomorphisms of $V$ because
$FV_{m-2}=V$. Under the embedding in \eqref{lsalt:mackey}
these give the span of
$(F\mathrm{End}(V))T(F\mathrm{End}(V))$. Explicitly the
identity of $V=F V_{m-2}$ on either side gives the composite
$EV\to V_{m-2}\to EV$ of projection and insertion on the
summand corresponding to equal lines. This is the mate of $T$ since its value
before projection, on $v=a a'\otimes v_0$, is
$a a'\otimes a'\otimes v_0$ in $FEV$. This proves the
generation assertion by induction.

On $F\lambda$ the first dot satisfies
$X^2=h_\lambda X+u$, where $u=q^{-\delta}$. Indeed the terms
ending at the initial line have total coefficient $q^{2n}/Q_n$
and leave the isometry unchanged. The two roots $\alpha,\beta$
are real and of opposite signs, using an ordinary complex
realisation in which the operator summing over opposite lines
is self-adjoint. The inverse of $x$ differs from $x$ at most
by a scalar of the averaged torus. They are distinct, both occur by
\eqref{lsalt:mackey}, and they are units over the valuation
ring by integrality and $\alpha\beta=-u$. Thus the algebra
acting on the right is the Ariki--Koike algebra
of level $2$ with cyclotomic relation $(X-\alpha)(X-\beta)=0$. The
braid relation of length $4$ follows from commutativity of consecutive
dots. Surjectivity was just proved and dimensions agree by
the basis theorem. The seminormal form applies in characteristic $0$ since
$\alpha/\beta<0$ and $q>1$. Use Mathas~\cite[(2.2), (2.4), Proposition~3.4, Corollary~3.11, Theorem~3.14 and Corollary~3.15]{Mathas04},
negating the finite generators to obtain
$(T-q)(T+1)=0$. The irreducible constituents
are indexed by bipartitions. A step adds a box, with
multiplicity $1$, and the eigenvalue of the dot is
$\alpha q^{b-a}$ or $\beta q^{b-a}$ for row $a$, column $b$
in the respective partition. Indeed the Murphy operators
start with the first dot and evolve by $Y\mapsto q^{-1}TYT$.
The simultaneous eigenspaces are one-dimensional, indexed by standard tableaux, and restricting
to the earlier operators forgets the last box. Indeed the sequence
of eigenvalues recovers a tableau successively, since the
addable boxes in each component have distinct contents and
the two components have opposite signs. This also
proves invertibility of the dots integrally by the unit
property and the determinant on the finite free bimodule.

\paragraph{A Laurent series with central coefficients.}
Here is a way of recovering the weight and the degree
information directly. In \eqref{lsalt:mackey} the matrix of
right multiplication by $X_{n+1}$ is
\[
 M=\begin{pmatrix}0&u&0\\1&h_n&v\\0&w&N\end{pmatrix},\qquad
 N(a a'\otimes a'b)=aX_n\otimes a'b,\qquad
 v(a a'\otimes a'b)=(q-1)a a'b .
\]
Here $h_n$ and $w$ are the components of $X_{n+1}^2$ in
$A_nX_{n+1}$ and $FE$, respectively, using $A_n$ as the
coordinates in the second summand. Counting the terms ending
at the initial line gives the entry $u$. The third column follows from
$T X_{n+1}=X_n T+(q-1)a'X_{n+1}$
in the group algebra of $G_{n+1}$.
All entries are integral bimodule maps, so
\[
 B(z)=z^2-h_nz-u-zv(z-N)^{-1}w
\]
has integral central Laurent coefficients at infinity. On
an ordinary irreducible $\chi$ it has scalar
\begin{equation}\label{lsalt:series}
 B_\chi(z)=
  \frac{\prod_a(z-a)}{\prod_b(z-b)},
\end{equation}
where $a$ and $b$ run over the dot eigenvalues for the addable and removable boxes, respectively.
Indeed, apply
$\mathrm{Hom}(\chi,-)$ to the splitting evaluated at $\chi$
and take the Schur complement of $z-N$ in $z-M$. The full
determinant is the numerator by adjunction and the
branching with multiplicity $1$ just proved. The eliminated
determinant is the denominator by the other adjunction,
with the dot on the removed step.

The first diagonal entry of $(z-M)^{-1}$ on this space is
$(1+u/B_\chi(z))/z$. It is also the normalised trace of
$(z-X_{n+1})^{-1}$ on $F\chi$. Indeed projection onto the
summand corresponding to equal lines reads off the diagonal block at the
distinguished line, and all diagonal blocks are conjugate.
Taking residues at the eigenvalue $a$ of an addable box gives, for the
corresponding constituent $\chi_a$,
\begin{equation}\label{lsalt:degrees}
 \frac{\chi_a(1)}{|G_{n+1}:P_n|\chi(1)}
    =\mathop{\mathrm{Res}}_{z=a}\frac{u}{z B_\chi(z)} .
\end{equation}

\paragraph{The rows of a unipotent symbol.}
In odd orthogonal type take the characters trivial on $\langle-I\rangle$. This condition is
preserved because the scalar character on the added line is
trivial, and the full odd group is a direct product of the
special group with $\langle-I\rangle$.
In types $\mathsf{B},\mathsf{C}$ use charges
\[
 (s_1,s_2)=
 \begin{cases}
 (t,-1-t)&t\text{ even},\\
 (-1-t,t)&t\text{ odd},
 \end{cases}
 \qquad t\ge0,
\]
and in even orthogonal type use $(t,-t)$ with signed $t$.
Thus $S=s_1+s_2=-\delta$. The symbol of a bipartition
has entries
\[
  r_{ia}=\mu^{(i)}_a+s_i+c-a\qquad(1\le a\le s_i+c)
\]
for a sufficiently large common shift $c$. These give precisely
the defects and ranks of the usual symbols, the empty
bipartitions giving ranks $t(t+1)$ and $t^2$, respectively.
The claim is that for a fixed ordinary unipotent character
and its series the eigenvalues of the dots are
\begin{equation}\label{lsalt:charge}
  q^{s_1+b-a},\quad -q^{s_2+b-a}
\end{equation}
up to a simultaneous sign. This last freedom just reindexes
the residues for the whole series.

First consider the branching graph without the eigenvalues. By Asai's
formula for a single hook (Malle~\cite[Theorem~1(a) and its proof in Section~3]{Mal20}),
adjacency is exactly adding a box in one of the two partitions. Only occurrence matters here.
For the full even orthogonal group first take orbits under
tensoring with the determinant.
Restriction of induction to the connected group is induction
of the restriction since the parabolic meets both components
when the old space is nonzero. Hence the same rule holds
on unordered rows, using the sum of the two characters of the connected group in the
degenerate case. Equivalently in the split principal series
use the ordinary restriction from $W(\mathsf{B}_n)$ to $W(\mathsf{D}_n)$,
which gives the same restriction for the two orders and splits the character for equal partitions.
This description includes $\mathsf{D}_2,\mathsf{D}_3$. The split first step
from $0$ gives the trivial and determinant characters of
$\mathrm{O}_2^+$, and the first step from the nonsplit plane
is the principal series in rank $1$, giving the trivial and
Steinberg characters on the connected group. In types $\mathsf{B}_1,\mathsf{C}_1$
the same two characters give the first step. There are no
additional characters in these inductions or restrictions
since ordinary Harish-Chandra induction and restriction
preserve unipotent characters.

For unequal initial row lengths in even type the two
extensions of the cuspidal character to the full group have disjoint series and determinant
exchanges them. Thus each series in that case has exactly the
product of two copies of the graph of partitions, with arrows
for addition of a box. The unequal lengths give the order of
the two rows. In types $\mathsf{B},\mathsf{C}$ take the order for which the defect is $1$ modulo $4$.
For equal lengths there is one series, starting in
rank $0$. In the seminormal basis the determinant twist exchanges the
partitions because the initial eigenvalues of the dot are $1,-1$ and
it negates all dots. Thus compare two graphs on unordered
pairs of partitions. In each graph the diagonal vertices correspond precisely to the orbits of size $1$ under tensoring with the determinant.

The two isomorphisms of graphs can differ only by a
permutation of the two factors and transposition in each
factor. Order the vertices by the relation
$v\le w$ when there is a directed path from $v$ to $w$, allowing
a path of length $0$. In the ordered product the join-irreducible
vertices have a nonempty rectangle in one component and the
empty partition in the other. They form a disjoint union
of two grids. Each grid has just its coordinate exchange
as possible nonidentity automorphism, and joins recover
all vertices. In the unordered product the vertices with one
partition empty are those not above the diagonal pair of
partitions of $1$. For a vertex given by two incomparable
partitions, the maximal vertices of this form below it give
the two partitions separately. For two comparable partitions
there is just one such maximal vertex, giving the larger
partition. The largest diagonal vertex below the given vertex
then gives the smaller partition. Thus only a common
transposition is possible in the unordered product.
Indeed the diagonal vertices are preserved, and the
diagonal pair $(\nu,\nu)$ is determined by its largest
vertex of the form $\{\lambda,\varnothing\}$ below it in this order.

To settle these choices use the degree formula for unipotent
characters in terms of symbols (Carter~\cite[pp.~466--467, 471--472, 475--476]{Carter85}). Write $z_l= q^{r_l}$ on the first row and
$z_l=-q^{r_l}$ on the second, using a single index for all
entries. Up to a factor depending only on the number of
entries and tower, the degree divided by $|G_n|_{r'}$, for
$r$ the defining prime, is
\[
 \frac{\prod_{l<j}|z_l-z_j|}
 {\prod_l\prod_{a=1}^{r_l}(q^{2a}-1)} .
\]
In even type use full degrees. For equal rows the factor
$2$ in induction from either constituent compensates the half-degree
on the connected group. More explicitly, for $m$ entries
the omitted factor is
$2^{-\lfloor m/2\rfloor}q^{-\sum_{j\ge1,\,2j\le m}
\binom{m-2j}{2}}$, with an additional $1/2$ on replacing
odd special orthogonal by full odd orthogonal.
The same formula works on sufficiently shifted symbols,
since adding two zeros and raising all entries by $1$
multiplies the quotient of products by $2q^{\binom m2}$.
In particular for type $ {}^2\mathsf{D}$ the first binomial coefficient in
the exponent of $q$ in the denominator in Carter~\cite[p.~476]{Carter85} must be
$\binom{m-2}{2}$ in place of $\binom{m+2}{2}$.
Thus for a legal move $r_l\mapsto
r_l+1$ the left side of \eqref{lsalt:degrees} is
\begin{equation}\label{lsalt:ratio}
 \frac{q-1}{q^{2r_l+2}-1}
       \prod_{j\ne l}\frac{qz_l-z_j}{z_l-z_j}.
\end{equation}
Indeed $|G_{n+1}|_{r'}/|G_n|_{r'}=(q-1)|G_{n+1}:P_n|$
and none of the ratios in the product is negative.
The split step from $0$ gives $1/2$ directly.

For the values \eqref{lsalt:charge} the rational
function \eqref{lsalt:series} telescopes to
\[
 (z^2-q^{-2c})\prod_j\frac{z-q^{1-c}z_j}{z-q^{-c}z_j}.
\]
Take $c$ so large that both rows have a tail of zero parts.
At $z=q^{1-c}z_l$ the residue in \eqref{lsalt:degrees}
is exactly \eqref{lsalt:ratio}, since there are $2c+S$
entries and $u=q^S$. At the first step the two ratios
for roots $\alpha,\beta$ are $-\beta/(\alpha-\beta)$ and
$\alpha/(\alpha-\beta)$. These determine the ordered root
ratio once the first directions are named, and the product
$-u$ determines the roots up to simultaneous sign.
At the next step after choosing root $\alpha$, the
horizontal and vertical continuations have degree ratio
\[
 q^{-1}\frac{q^{-1}\alpha-\beta}{q\alpha-\beta}<1 ,
\]
by the three eigenvalues $q\alpha,q^{-1}\alpha,\beta$ for the addable boxes
and the eigenvalue $\alpha$ for the removable box. This rules out
transposition, also after interchanging the two roots.
The equal-length case is read modulo the row interchange.
This proves \eqref{lsalt:charge} up to a simultaneous sign
without a further choice of cuspidal extension.

\paragraph{Reduction and reflection.}
Take the direct sum over ranks of the categories of finite-dimensional
modules over $kG_n$, with objects of finite support. For $i\in
k^\times$ let $F_i,E_i$ be the summands of $F,E$ given by the
generalised eigenspaces of the dot and its mate for $i$. On each finite bimodule
these projectors lift integrally by grouping the ordinary
roots with a common reduction. The different groups of
factors are coprime over the complete valuation ring.
Consequently $F_i$ and $E_i$ are exact and biadjoint, and the
decomposition map intertwines their actions in characteristics
$0$ and $p$. For the bipartition of an ordinary character take the
positions $\mu_a-a$ for $a\ge1$ on each row to be occupied by beads.
The site $x$ on the first row has value $\alpha q^x$,
and on the second $\beta q^x$. An addition of residue $i$
moves a bead from $x-1$ to $x$ where the latter value
reduces to $i$. At fixed $i$ these pairs are disjoint on
each row since $d>1$. Singly occupied pairs give the
standard $\mathfrak{sl}_2$ module of dimension $2$, the
others the trivial module. On each basis element only
finitely many pairs are singly occupied. This proves local finiteness
and the Lie relations also on the rationalised modular
Grothendieck group by the full rank of decomposition.

For the convention in which $F_i$ raises the weight, its
weight on a basis element before decomposition is the
number of removable boxes minus the number of addable
boxes of residue $i$. This is the negative of the order
at $i$ of the reduction of \eqref{lsalt:series}. The
central Laurent coefficients proved integral above have
the same reductions on all ordinary irreducibles of a
block by the central character criterion. Reduction of
the expansion gives the expansion of the reduced quotient
because its denominator is monic. It determines the
rational function, hence the integer order, even with
cancellations. Therefore the weight is constant within
each block. The modular simples are weight vectors since
decomposition is rationally onto block by block.

This verifies the conditions in \cite[Section~5.1.1]{ar0407205}.
In \cite[Section~5.2.1]{ar0407205} take $E$ to be $F_i$ and $F$ to
be $E_i$, with dot $X/i$, $a=1$ and crossing
$T$. The simultaneous generalised eigenspace for $(i,i)$ on two steps is preserved
by $T$ since the symmetric polynomials in the two dots
commute with $T$. The flag relations above apply also
when $q=-1$ in $k$. By \cite[Lemma~6.1 and Theorem~6.4]{ar0407205}
the reflection is obtained as follows. The term in degree
$-b$ on weight $-\ell$ is
\[
 F_i^{(\mathrm{sgn},\ell+b)}E_i^{(1,b)},\qquad
 b,\ell+b\ge0 ,
\]
and the differential is the restricted counit. The superscript $(\tau,m)$ denotes the image of the following element of the Hecke algebra of $\mathfrak{S}_m$ corresponding to $\tau$.
As in \cite[Section~3.1.4]{ar0407205}, this element is
$\sum_w(-q)^{-\ell(w)}T_w$ for the sign character and $\sum_w T_w$ for the trivial character.
The images are direct summands by
\cite[Lemma~5.13]{ar0407205} and adjunction, even if a factorial vanishes or
the sum is not an idempotent in $k$. Natural splittings here give bimodule
splittings by evaluation on the regular module and
naturality for its right multiplications. Thus the terms
are projective on both sides. On source rank $n$ all
terms land in rank $n+\ell$ and are zero for $b>n$.
The adjoint has the analogous finite support on a fixed
target. The unit and counit are quasi-isomorphisms
of bimodule complexes since they are so on the regular
modules. Hence the bimodule complexes are two-sided tilting complexes, and
the field automorphism preserves them by the explicit operators,
primary projections and adjunctions.

The image of a block is determined by following any one
of its ordinary characters. Indeed for $e=[F_i]$ and $f=[E_i]$
the reflection $\exp(-f)\exp(e)\exp(-f)$ sends a basis vector,
up to sign, to the one obtained
by interchanging the two entries in each pair of sites of
the given residue. Thus a bead moves to the other site if
exactly one site is occupied. This action commutes with
decomposition, and the reduction
of an ordinary irreducible is a nonzero class supported
in its block. A two-sided equivalence permutes block
summands by the induced isomorphism of centres. This
proves the claim without assuming that a weight space consists of a single block.

\paragraph{Commutation of the complexes for two reflections.}
In even orthogonal type twisting both actions by the determinant
interchanges $i$ with $-i$ and preserves the normalised
dot, the crossings on repeated residues and both
adjunctions. For distinct nonadjacent residues the following construction gives an isomorphism
between the two products of the complexes for the corresponding reflections,
compatible with the differentials.

Write $X,Y$ for the earlier and later dot on two inductions.
For $i,j$ distinct with $i/j\notin\{q,q^{-1}\}$, use on
the corresponding simultaneous generalised eigenspaces the operator
\[
 R=T+(q-1)Y/(X-Y).
\]
It exchanges $X,Y$ and its square is
$(qX-Y)(X-qY)/(X-Y)^2$, so is invertible. Moving a string
of $i$ past one of $j$ by these operators carries the
internal dots and crossings of each string to their new
positions. For example over the field of rational functions
$R$ acts by $(qX-Y)/(X-Y)$ times the transposition. Indeed
in the module induced from the trivial character of the finite Hecke algebra
this follows by moving a polynomial through $T$. This action
is faithful by the affine Hecke basis theorem, since products
of the $R$ along reduced words have distinct permutation parts
and triangular transition to the usual basis.
Thus the braid follows by multiplying the three factors
for the three pairs. An internal $T_a$ is obtained from
$R_a$ by subtracting the correction term in the formula for $R_a$ and that
correction is permuted in the same way. To specialise
without assuming that the dots are semisimple, let $J=(X-Y)R$.
For instance the identity on three letters
$T_2 J_1 J_2=J_1 J_2 T_1$ holds in the rational action
since the extra product of differences is symmetric in
the internal pair. Hence it holds in the affine Hecke
algebra itself by faithfulness. The reverse identity
holds likewise. To recover $R$ from $J$ it suffices to invert differences between dots belonging to distinct residues.
For the presentation, basis and polynomial commutation rule
of the affine Hecke algebra see \cite[Sections~3.1.1 and~3.1.3]{ar0407205}.

For mixed directions one must also check invertibility
after taking a mate. The mate carrying $F_j E_i$ to
$E_i F_j$ inserts the unit for $F_i\dashv E_i$, uses the
interchange $F_iF_j\to F_jF_i$, then evaluates the counit
of the same pair. Between summands with distinct residues in
opposite orders the interchange is just the projected $T$, since the correction preserves
the original order of the residues. Thus this mate is the projected embedding
$a a'\otimes a'b\mapsto aTb$ of \eqref{lsalt:mackey}, by
insertion and multiplication. To see that projection
gives an isomorphism, also write the matrix of left
multiplication by $X_{n+1}$. Its first two columns and
$v$ are unchanged, and $N$ is replaced by the old dot on
the second tensor factor. Hence the difference of the
two commuting multiplications has only the bottom right
entry, the difference of the two old dots on $FE$. On
the sum of the generalised eigenspaces on which this difference
is invertible the embedding therefore gives the whole space, and
it intertwines the individual dots there. This proves
invertibility. The same holds for the mate of the inverse
interchange with the letters reversed. Indeed it differs
from the reverse interchange by an invertible rational
function of the two dots. Its mate is the same function
of the corresponding dots by adjunction.

Write $A=F_i$, $B=F_j$, with right adjoints
denoted by a star, and take $R:AB\to BA$. Write
$M_A(R):BA^*\to A^*B$ for the mate just used. From the
order $i,j$ to $j,i$ take the four maps
\[
 R,\qquad M_A(R)^{-1},\qquad M_B(R^{-1}),\qquad R^*
\]
on $AB,A^*B,AB^*,A^*B^*$, respectively. For example the
square for evaluating $AA^*$ past $B$ says
\[
 (B\epsilon_A)(R A^*)(A M_A(R)^{-1})=\epsilon_A B .
\]
This is the defining mate identity. The other counit
works in the same way, also for negative letters since
$M_B M_A(R)=R^*$ and $M_A M_B(R^{-1})=(R^*)^{-1}$.
The same adjunction bijections, first in one string and then
in the other, give the commutation identities for the crossings
and dots. Indeed taking mates of the relation for moving
$B$ past two copies of $A$ replaces the two interchanges
by their successive mates in reverse order and the internal
operator on $AA$ by its mate on $A^*A^*$. Equivalent
relations for the inverse interchanges follow by invertibility.
The resulting maps therefore restrict to isomorphisms between the images
of the two elements of the Hecke algebra defining the divided powers,
both on iterated induction and on iterated restriction. Each operation
of residue $i$ preserves the $j$-weight and conversely,
by disjointness of the pairs of sites and by decomposition. It is therefore possible to
interchange the complexes for the two reflections term by term,
multiplying in degrees $a,b$ by $(-1)^{ab}$. All maps
are fixed by the field automorphism, and this argument uses only
the indicated adjunctions.

\begin{lemma}\label{bo:two}
Let $d>1$ and let $b$ be a unipotent block of weight $0<j<p$
of a symplectic, odd special orthogonal or full even orthogonal
group. Then there is a two-sided tilting complex invariant under
$\phi$ between $b$ and a unipotent block of weight $j$ in the
same tower. The following choices are possible.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For odd $d$ the core can be chosen nondegenerate of positive rank
with a $2d$-linear diagram in which the first $j$ levels are full
and each runner after the first in either row has at least $j-1$
more beads than its predecessor.
\item For $d=2h$ one can reach a cocore whose rows are initial intervals of nonnegative integers. Its rank is $t(t+1)$,
$2t<h$, $t\ge0$, in types $\mathsf{B},\mathsf{C}$, and it has rank $t^2$ and sign
$(-1)^t$, $2|t|\le h$, in the full even orthogonal groups.
In particular for $d=2$ the cocore can be made empty in all
three towers.
\item If the group is full even orthogonal and tensoring with the
determinant fixes $b$, then alternatively the core or cocore can
be chosen empty and the complex can be chosen to intertwine
tensoring with the determinant at both ends.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply the reflections for one residue at a time, starting
with a unipotent character of the block. In odd orthogonal
dimension extend it trivially across $\langle-I\rangle$. By
\eqref{lsalt:charge}, if the occupied positions are numbered
$\mu^{(i)}_a+s_i-a$, the two residues at position $x$ are
$q^x,-q^x$ after changing both signs if necessary. Recall $S=s_1+s_2$.

If $d=h$ is odd, the two sets of residues are disjoint.
On each row separately the $h$ runners have positions $a+hn$
for $0\le a<h$, $n\in\mathbb{Z}$. The reflections permute adjacent
runners, with the reflection at the end interchanging the end runners with
opposite unit shifts of level. Composing this reflection with the
ordinary interchange and conjugating by permutations gives every
translation of the runner heights by a vector of sum $0$.
These operations carry all beads on a runner together, preserving the
number of $h$-hooks removed to obtain the core. Translate the
heights on the first row by $(M(a-(h-1)/2))_{0\le a<h}$ and
those on the second by twice this vector for $M$ sufficiently
large. In each row successive runner heights of the core then
increase by at least $j-1$, the rows differ and the core has
positive rank. A common shift by a multiple of $h$ fills the
first $j$ levels. This gives the $2d$-linear diagrams of Livesey~\cite[Section~9, cases~2--4]{ar12102225}.

For $d=2h$, runner $a$, $0\le a<2h$, has at level $n$ the
site $a+hn$ in the first row for $n$ even and in the second for
$n$ odd. Its residue is $q^a$. A cohook decreases the level by
$1$. If $B_a$ is the first empty level after removing all $h$-cohooks, then
$\sum_a B_a=S-h$. Indeed the two rows of charge $0$ have heights
$(0^h,(-1)^h)$, and the net number of added beads is $S$. To see the affine action directly,
the predecessor of the site $(a,n)$ for $a>0$ in the same row
is $(a-1,n)$. For $a=0$ it is $(2h-1,n-2)$. Thus the reflection
at residue $1$ replaces
\[
 (B_0,B_{2h-1})\quad\text{by}\quad(B_{2h-1}+2,B_0-2).
\]
The other reflections are ordinary adjacent interchanges. Composing
this operation with the transposition of the two ends
and conjugating by permutations gives all translations $2(z_a)$
with $\sum z_a=0$, also for two runners. At fixed sum the number
$M$ of odd heights
is consequently a complete invariant. For two tuples with the same $M$, first permute the entries so that corresponding heights are congruent modulo $2$, then translate.

The difference between the lengths of the first and second rows of the cocore is $M-h$.
Indeed raising an even height by $1$ adds a first-row bead,
and raising an odd height adds a second-row bead. Its absolute
value is at most $h$. Rows consisting of initial intervals with this difference of lengths and total
charge $S$ form a cocore, since the absolute difference of their lengths is at most $h$.
The symbol rank formula gives precisely the ranks and signs
in (b), with $2t+1=|M-h|$ in types $\mathsf{B},\mathsf{C}$ and $2t=M-h$ in
type $\mathsf{D}$. All reflections preserve the number of $h$-cohooks removed.
In particular, with two runners it suffices to use the
complexes for the individual reflections.

Finally consider equal rows of the core or cocore in the full even
orthogonal group. For $h=1$ they are already empty up
to shift. For $h>1$ the residues $i,-i$ lie in distinct
cycles or at distance $h$ in a $2h$-cycle. The preceding
calculation for nonadjacent residues gives an isomorphism, fixed by the field automorphism, interchanging the order
of the corresponding complexes. Since tensoring with the determinant
exchanges the reflections, their product intertwines this operation
at the two ends.

At odd $d$ these pairs act by the same affine interchanges on the
two equal rows, reducing them to the empty core. At even $d$ equality
is exactly
\[
 B_a=A_a,\qquad B_{a+h}=A_a-1\quad(0\le a<h),\qquad
 \sum_a A_a=0.
\]
Paired generators give adjacent permutations and the transformation
$(A_0,A_{h-1})\mapsto(A_{h-1}+1,A_0-1)$. Thus all $A_a$ can
be made $0$. This gives the empty cocore. Restricting the composite of the paired reflections to the two invariant blocks proves (c).
\end{proof}

\begin{lemma}\label{bo:empty}
Let $0<j<p$ and let $b$ be a unipotent block of weight $j$ in
one of the three towers with core or cocore of rank $0$. Then
there is a two-sided tilting complex between $b$ and $kK_j$
invariant under the field automorphisms of
\textup{(iii)} in Section~\ref{bcnew:inputs}. In the full even
orthogonal group the same complex intertwines tensoring with
the determinant and tensoring with $\varepsilon_j$. The field
assertion also holds for the special even orthogonal group
when the core or cocore has rank $1$.
\end{lemma}
\begin{proof}
First consider the connected group $H$, using the special orthogonal group
in even orthogonal type. The algebraic centraliser of $D$ is the product
of the tori corresponding to the orbits of nontrivial weights and, if the
fixed space is a plane, its special orthogonal group. Indeed the nontrivial weights occur on distinct
lines paired by the form. On a fixed space of dimension $1$ or
$2$ it remains to impose determinant $1$. In particular $D$ is
the $p$-part of this torus. The rational Weyl group in the
special even orthogonal case at an empty core is
$\ker\varepsilon_j$. When the fixed space is a plane the rational Weyl group acting
on $D$ is all $W_j$, since one corrects the determinant by the
interchange of the two lines on the fixed plane. In types $\mathsf{B},\mathsf{C}$ the quotient is likewise $W_j$.
These quotients are $p'$-groups, so $D$ is Sylow by the
normaliser condition in a $p$-group. The pair corresponds to the trivial
character of the $p'$-part of the torus. The regularity condition of Lemma~\ref{reg:torus}
holds. Use a primitive $d$-th root and successive powers along
each signed $h$-cycle, scaling the cycles independently. The
coordinates are nonzero and distinct up to sign for generic
scalars since $h$ is the least positive exponent giving
$\pm1$. In type $\mathsf{D}$ the single coordinate on the fixed plane can be $0$.

The field automorphism acts on the local algebra as follows. Choose
coordinates in which Frobenius has the indicated signed cycles
and the given sign on the fixed space. Use monomial representatives
over the prime field, with
the determinant correction on the fixed space when necessary.
In type $\mathsf{B}$ use $-1$ on the fixed line if the determinant requires
correction. In type $\mathsf{C}$ use the interchange $(x,y)\mapsto(y,-x)$ on a
hyperbolic pair, of square $-I$. A lift of an element centralising
the signed permutation then differs from its Frobenius image by a torus element
of order dividing $2$. It can be corrected by a torus element of $2$-power
order. Indeed the Lang isogeny on the torus is surjective on the
group of geometric points of $2$-power order, by the adjugate
matrix and divisibility. For the corrected lifts $n_v$ both
$n_vn_wn_{vw}^{-1}$ and $\phi(n_v)n_v^{-1}$ belong to the group
of rational points of the torus and have $2$-power order.
Thus on projecting onto the trivial character of the $p'$-part of the torus the lifts
multiply exactly and are fixed by the field. In the orthogonal
groups one can use the actual signed permutations throughout.
For the change of coordinates use the calculation in the proof
of Lemma~\ref{bc:cuspidal}. With $F=\operatorname{Int}(\delta)F_q$
in the original coordinates, let $\dot w$ be the finite part in
the new coordinates, including the action on the fixed space.
The element $\dot w\delta^{-1}$ belongs to the connected group
by the product of the signs in even orthogonal type, and is
fixed by $\phi$ for either sign of the cycles. For
$x^{-1}F(x)=\dot w\delta^{-1}$ the resulting representative
of the field automorphism is $\operatorname{Int}(x\phi(x)^{-1})\phi$.
This representative acts by $r$ on $D$ and fixes the complement after projection onto the trivial character of the $p'$-part of the torus. Thus the local algebra is isomorphic to $kK_j$
whenever the full $W_j$ acts. Lemma~\ref{reg:torus} now proves
the assertions on field automorphisms for the connected groups. In dimension $2$ with empty
core or cocore the block algebra of the special orthogonal group is just $kD$
by projection onto the trivial character of its $p'$-part.

For the full group on one plane with empty core or cocore, projection onto the trivial character of the $p'$-part of the special orthogonal group of the plane gives $kK_1$, with determinant negative on inversion. In higher dimension in the empty even orthogonal case let $\widehat H=\mathrm{O}$ and
let $\Phi$ be the $p'$-part of the cyclic group generated by $\phi$.
Use Lemma~\ref{reg:torus} on $H$ for the actual extension
$\widehat H\rtimes\Phi$. Its index over $H$ is prime to $p$.
The conjugations by isometries and the field automorphisms are
induced by isogenies bijective on geometric points commuting
with $F$. The principal block of $H$ is covered by a single
full block, and similarly on the normalisers. Restrict the graded
equivalence to the degrees $\widehat H/H$. This is a two-sided
equivalence on the full block since restriction to a subgroup of
degrees preserves the inverse tensor identities of strongly
graded equivalences. It is invariant under the remaining field
degrees. Indeed multiplication by a homogeneous group unit on
the left and the inverse of a unit in the normaliser of the same degree
on the right induces the simultaneous field action on this restriction.
On the local side use the full signed permutations, giving $kK_j$
as above. Multiplying the two components of the restricted complex
by $1,-1$ intertwines the sign twists on the two algebras. On
the global side this is determinant, and on the local side it is
exactly $\varepsilon_j$ by the calculation of the determinant on the complement of the fixed space.
\end{proof}

\begin{lemma}\label{bo:linear}
Let $d$ be odd and let $b$ be a unipotent block of weight $0<j<p$
of a symplectic or special orthogonal group. Suppose that the
core is nondegenerate of positive rank and has a $2d$-linear
diagram in which the first $j$ levels are full and each runner
after the first in either row has at least $j-1$ more beads than its predecessor. Then there is a
two-sided tilting complex between $b$ and $kK_j$ invariant under
the field automorphisms of \textup{(iii)} in
Section~\ref{bcnew:inputs}.
\end{lemma}
\begin{proof}
Let $h=d$. On a hyperbolic pair of $h$-spaces let $J$ be the
group generated by $\operatorname{diag}(g,g^{-\mathrm{t}})$,
$g\in\mathrm{GL}_h(q)$, and the interchange of the two spaces.
In the symplectic case use $(x,y)\mapsto(y,-x)$, whose square is $-I$. Write $B_0$ for the block of defect $0$ on the fixed space.
Here $J$ is the actual matrix group. In type $\mathsf{C}$ the
interchange conjugates $g$ to $g^{-\mathrm{t}}$ and squares
to $-I$. In the coordinates with
reversal $J_h$ the conjugation is $g\mapsto J_hg^{-\mathrm{t}}J_h$.
Use the representatives in \cite[Section~9, cases~2--4]{ar12102225}.
Indeed the additional minus sign in the formula for conjugation
in \cite[p.~3]{ar12102225} would send $I$ to $-I$.

For odd orthogonal groups apply Livesey's theorem
\cite[Theorem~9.1.1]{ar12102225}. For symplectic and special
even orthogonal groups apply \cite[Corollary~9.3.1(1)]{ar12102225}.
In all three cases the Morita bimodule is the Green correspondent
for the intermediate group $N$ of \cite[Section~9]{ar12102225}.
Indeed Livesey chooses this summand after
\cite[Lemma~9.1.2]{ar12102225} and uses it as the progenerator
in \cite[Proposition~9.1.3]{ar12102225}.
The proof of the corollary uses the same construction. The
idempotent $f$ is the product of the $j$ principal
block idempotents of $\mathrm{GL}_h(q)$ and $B_0$. For $d=1$ the
inequalities between adjacent runners are vacuous and a
common shift of the symbol fills the
first $j$ levels. A cyclic Sylow $p$-subgroup $P$ of
$\mathrm{GL}_h(q)$ lies in the torus $\mathbb{F}_{q^h}^{\times}$ acting by multiplication, and $D=P^j$ on the
$j$ pairs of dual spaces. For a field automorphism, correct the position of $P$ by
the same change of basis on the first space of each pair and the inverse transpose
on its dual. This preserves the intermediate group and its block.
The Green correspondent, the indecomposable summand with vertex
$\Delta D$ in the restriction
of the regular block bimodule in Livesey's proof, is invariant
by uniqueness. Over $k$ the same result follows by reducing the
Morita bimodules and their inverse identities.

In type $\mathsf{C}$ this intermediate group is
$(J\wr\mathfrak{S}_j)\times\mathrm{Sp}(V_0)$. In odd orthogonal
type one corrects the determinant on the $j$ pairs by the scalar on the odd
fixed space, giving the product with $\mathrm{SO}(V_0)$.
In even orthogonal type it is the subgroup of
$(J\wr\mathfrak{S}_j)\times\mathrm{O}(V_0)$ on which the two
determinants agree. In the last case extend the simple module of $B_0$
by either extension of its ordinary character. A stable lattice
restricts on reduction to the projective simple module since the
block of $\mathrm{SO}(V_0)$ has defect $0$. Its extension is invariant under the field automorphism
by Lemma~\ref{bo:field}. Tensoring with the extended module
implements the action on the matrix algebra, including the
isometry of determinant $-1$ on the fixed space. This
removes that factor equivariantly. In the product cases the
matrix factor is removed directly. This gives the principal
block of the wreath product, with the field automorphism acting on every factor,
as in \cite[Lemma~9.3.2(1)]{ar12102225}.

To compare $J$ with its local group apply
Proposition~\ref{prop:cyclicdef} on $J$ with the $p'$-subgroup
of field automorphisms. The group $P$ has order $L$. Its centraliser
is the torus $\mathbb{F}_{q^h}^{\times}$ since the weights on the two
dual spaces have distinct orbits, and the normaliser quotient acts by
the $q$-power map and inversion. Let $w$ be the permutation matrix of
an $h$-cycle and choose $x\in\mathrm{GL}_h(\overline{\mathbb{F}}_q)$
with $F_q(x)=xw$. Conjugate the diagonal torus by $x$ to
obtain this torus on rational points. Extend $x$ and $w$
by the inverse transpose on the dual space. Since the interchange commutes
with $w$, its conjugate and that of $w$
by $x$ are rational and fixed by
$\operatorname{Int}(x\phi(x)^{-1})\phi$. On $P$ this automorphism
acts by raising to $r$. Indeed $\phi(w)=w$, so $x\phi(x)^{-1}$
is rational. This is the correction in the linear factor used
above, simultaneously on all pairs, and hence preserves the
Green correspondent up to isomorphism. The square of the
interchange acts trivially after projection onto the trivial
character of the $p'$-part of the torus. The local principal
block is therefore $kK_1$ with the required action of field automorphisms,
also for $h=1$.
Take the component of degree $1$ of the graded equivalence
for $J$ and its $j$-fold tensor power, with permutations acting
by the usual signs on complexes.
For the wreath products use the construction in the proof
of \cite[Proposition~3.2]{GradedReduction}. Tensoring the unit and counit
maps gives quasi-isomorphisms on the tensor powers, equivariant
under $\mathfrak{S}_j$ by the symmetry of tensor products of
complexes. Adjoining $\mathfrak{S}_j$ to the bimodules extends
these maps to the two crossed products, with one copy of
each map in each degree of the group grading. The tensor
power of the field isomorphism commutes with the permutations
as well. The local crossed product is $kK_j$, a single block,
so the global crossed product is also a single block,
necessarily the principal block.
\end{proof}

\begin{proposition}\label{bo:full}
Let $p$ and $q$ be odd with $p\nmid q$ and let $G$ be a
symplectic, odd special orthogonal or full even orthogonal group
over $\mathbb{F}_q$. Suppose that $b$ is a unipotent block of
$G$ of weight $0\le j<p$. Then there
is a two-sided tilting complex between $kGb$ and $kK_j$ invariant
under the field automorphisms of Section~\ref{bcnew:inputs}.
If $j>0$ and the group is full even orthogonal, then the
following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If tensoring with the determinant fixes $b$, then the
same complex can be chosen to intertwine tensoring with the
determinant and tensoring with $\varepsilon_j$.
\item If tensoring with the determinant interchanges $b$ and
another block, let $c$ be the block of the special orthogonal group covered by $b$.
Then projection from the block algebra of $c$ onto $kGb$ is an isomorphism commuting with the field automorphisms.
\end{enumerate}
\end{proposition}
\begin{proof}
At weight $0$ use a matrix algebra. Suppose $0<j<p$.
The field automorphisms fix each unipotent block of the full orthogonal group by Lemma~\ref{bo:field}.
For two blocks interchanged by tensoring with the determinant,
the projection in \eqref{bo:projection} therefore commutes
with the field automorphism.
On a block fixed by tensoring with the determinant use
Lemma~\ref{bo:two}(c) if
$d>1$. For $d=1$ the equal rows of the core on the single runner
are already empty up to common shift. Lemma~\ref{bo:empty} now
gives field invariance and the intertwining of the two twists on the same complex.

For the other blocks at odd $d>1$ use Lemma~\ref{bo:two}(a).
In even orthogonal type \eqref{bo:projection} gives an isomorphism
from the block algebra of the special orthogonal group to the resulting
block algebra of the full group. Now apply
Lemma~\ref{bo:linear}. At $d=1$ all cores of positive rank are
already in its range, and cores of rank $0$ use Lemma~\ref{bo:empty}.

At $d=2h$ use Lemma~\ref{bo:two}(b). The positive-rank
symbols whose rows are initial intervals correspond to cuspidal
unipotent characters in their blocks of defect $0$. In even
orthogonal type the resulting cocores of positive rank have
unequal rows, so use \eqref{bo:projection} again. For cocores
of rank $0$ and for the fixed orthogonal plane use
Lemma~\ref{bo:empty}. In all other cases apply
Lemma~\ref{bc:cuspidal} to the $j$ negative cycles of length $h$ and
the indicated cuspidal unipotent character of the remaining factor,
replacing $t$ there by $|t|$ in type $\mathsf{D}$. In that type the
sign of the full space is $(-1)^{j+t}$, since each cohook changes
the form. This proves field invariance for the resulting block. If the determinant interchanges the two initial blocks and fixes the resulting block, it suffices to require that the composite commute with the field automorphism. Projection onto either original block then gives the assertion for the connected group. In these compositions each field automorphism raises the
coordinates of $C_L^j$ to the specified power and fixes the
complement up to inner automorphisms. More precisely, one
takes the $p'$-part of the common cyclic group of order $2f$
acting by $\phi$, allowing a kernel. Its images are the
$p'$-parts in the respective towers, and powers acting trivially
on the group act by inner automorphisms on the corresponding algebra $kK_j$.
\end{proof}

\begin{corollary}\label{bo:so}
Let $H=\mathrm{SO}_{2n}^{\sigma}(q)$, let
$\widehat H=\mathrm{O}_{2n}^{\sigma}(q)$ and let $\Phi$ be the
$p'$-part of the cyclic group generated by $\phi$. Suppose that
$b$ is a unipotent block of $H$ of weight $0<j<p$. Then there is
a graded derived equivalence for $\widehat H\rtimes\Phi$ over
$H$ compatible with the Brauer map, and for every extension of
$H$ of index prime to $p$ inducing a subgroup of the image of
$\widehat H\rtimes\Phi$ in $\Out(H)$.
\end{corollary}
\begin{proof}
Use the grading by $\widehat H/H$ on the algebras
\[
           k\widehat H b,\qquad k\Norm_{\widehat H}(D)b'.
\]
The following construction gives a graded two-sided tilting complex whose isomorphism class
in the graded derived category is invariant under field automorphisms. On the normaliser take
the automorphism stabilising the summands corresponding to the orbits of nontrivial weights in the chosen coordinates, as in Lemma~\ref{bo:empty}. It
can be chosen in $H\phi$ for $\phi$, and likewise for its powers.
Indeed, with $\delta$ and $\dot w$ as in Lemma~\ref{bo:empty},
the product of the signs of the summands is the sign of the
full space. Hence $\dot w\delta^{-1}$ has determinant $1$,
and $x^{-1}F(x)=\dot w\delta^{-1}$ has a solution in the special
orthogonal group. The correction $x\phi(x)^{-1}$ is therefore
in $H$ and preserves the coset grading.

For unequal rows both algebras are direct sums over pairs interchanged by tensoring with the determinant.
The difference of the idempotents of a pair is a central unit of nontrivial degree
of square $1$. It is fixed by the field automorphism, by Lemma~\ref{bo:field} and
Brauer correspondence. Thus the graded algebras are the respective
identity components tensored with $kC_2$, with the field automorphism acting trivially
on the latter. Projection onto either full local block
gives an isomorphism from the local identity component onto that block.
Removing the matrix factor on the fixed space by the corresponding
extension fixed by the field automorphisms as in Lemma~\ref{bo:linear} gives
a Morita equivalence with $kK_j$ invariant under these automorphisms. Compose this
equivalence with the one for the special orthogonal group obtained by
projection in Proposition~\ref{bo:full} and tensor the resulting
complex with $kC_2$.

For equal rows both algebras are single blocks. In the proof
of Proposition~\ref{bo:full} the isomorphism intertwining the two
determinant twists can be chosen to commute with the isomorphism for the field automorphism.
For Lemma~\ref{bo:two}(c) the field fixes the dots, crossings,
spectral projectors and adjunctions. The
interchanges for nonadjacent residues are obtained from these maps by the Hecke
intertwining operators on generalised eigenspaces with distinct eigenvalues
and their mates under adjunction, so are fixed as well. For the empty core
the field automorphism preserves the two components whose signs
give the intertwiner in Lemma~\ref{bo:empty}. The inner
corrections of the field automorphisms on the global side
are given by special isometries, so multiplication by them
also preserves the two components.

In comparing $kK_j$ with the actual full normaliser one must
also account for the determinant on the factor on the fixed space.
If this factor is present, it is split. The matrix factor has
simple module induced from one of the two distinct modules of defect $0$ of $\mathrm{SO}(V_0)$ attached to the degenerate symbol.
Its restriction is their direct sum. The operator with signs
$1,-1$ on these two isotypic components intertwines the representation with its twist by the determinant on $\mathrm{O}(V_0)$,
since isometries of determinant $-1$ exchange them. Both isotypic
components are fixed by the split field automorphism. The two ordinary
characters of a degenerate symbol belong to the principal series,
since the difference of the row lengths is $0$ (Carter~\cite[p.~472]{Carter85}). The split field
automorphism preserves the relative position of every pair of rational
chambers. Thus it fixes pointwise the endomorphism algebra of
the ordinary permutation module on chambers, whose basis of orbit sums is
indexed by these positions. In particular it fixes every central
primitive idempotent of this algebra, hence every irreducible
constituent separately. In rank $2$ one can equally use the
products $1\boxtimes\mathrm{St}$ and $\mathrm{St}\boxtimes1$
for the two $\mathsf{A}_1$ factors. Reduction in defect $0$ gives the assertion
on the two isotypic components. Thus the field isomorphism commutes with
this operator. Together with
$\varepsilon_j$ on $kK_j$ this gives the asserted compatibility
on the actual local algebra.

Let $X$ be the two-sided tilting complex for the full groups just
obtained and $\delta$ its isomorphism with the complex obtained by
twisting both actions by the determinant. Its
square is a unit of $\End(X)$, the centre of the full global
block, and is fixed under conjugation by $\delta$ and by the
field isomorphism. Choose one of the two square roots of its image
in the residue field and lift it uniquely in this local algebra. Dividing $\delta$ by
the resulting fixed unit gives an involution. This makes $X$
a graded complex in the derived sense. Indeed the two eigenspaces
give precisely the grading on bimodules. In the derived category
take the sum of $X$ and its sign twist with the exchange action
and split the idempotent onto the graph of the involution, using
$1/2$. This is legitimate since morphisms in the graded derived
category are the invariant underlying morphisms, by a graded
projective resolution and averaging as in Lemma~\ref{lem:coherence}.
The same argument lifts the field isomorphism. The graded dual
gives the inverse since the symmetrising traces have degree $0$,
so the graded adjunction maps are isomorphisms upon forgetting
the grading. Taking the component of degree $1$ gives a two-sided tilting complex
for the identity components of the two algebras by strong grading.

Finally the quotient over $H$ is $C_2\times\Phi$. In the central
extension by $k^\times$ of Lemma~\ref{lem:coherence}, the graded
equivalence gives a splitting over $C_2$. It is preserved by
a lift of the field generator, since the field isomorphism is
graded and hence intertwines the actions given by multiplication
by homogeneous units. Thus the commutator is trivial. Rescaling
the lift gives a splitting on the product. Every character of a
subgroup of this abelian quotient extends to it, so apply
Lemmas~\ref{lem:coherence} and~\ref{lem:character}. The last
assertion follows from Lemma~\ref{lem:change}.
\end{proof}

\subsection{Change of the defining field}\label{bcnew:chamber}\label{gr:11.12}
For odd $q$ the assertions in \textup{(iii)} of Section~\ref{bcnew:inputs} follow from
Proposition~\ref{bo:full}. Consider first what happens on replacing
$q$ by a power of $r$ close to $-q$. If $d=2h>2$, then
$M_N=\operatorname{ord}_{p^N}(r)$ is even. Thus
$r^{f+M_N/2}\equiv-q\bmod p^N$ and
$v_p(f+M_N/2)=v_p(f)$ for sufficiently large $N$, since
$v_p(M_N)$ tends to infinity. This preserves $L$ and
$\langle q,-1\rangle$. The new order modulo $p$ is $h$ for
odd $h$ but still $2h$ for even $h$, since $-q\equiv q^{h+1}$
modulo $p$. For odd $d$ powers of $r$ need not approximate
$-q$, as $r=2$, $p=7$ shows.

For $q=2^f$ take instead an odd prime $P\equiv2\bmod pL$
sufficiently close to $2$ in $\mathbb{Z}_p$ by Dirichlet's theorem. Apply
Corollary~\ref{ta:sizes}(i) with $r=2$ and split adjoint root
datum of type $\mathsf{B}_n$. This gives the equivalence
compatible with field automorphisms in \textup{(iii)}, even
if $p\mid f$. The congruence preserves $d,h,L$ and the power
actions on the defect groups.

\begin{proof}[Proof of Theorem~\ref{bcnew:main}]
For $(n,q)=(2,2)$ apply Theorem~\ref{ta:main} to the simple
quotient $\mathfrak{A}_6\simeq\mathrm{PSL}_2(9)$ and its covers.
In the other cases the argument starts with the natural groups and their central quotients.
In defining characteristic every block of positive defect has
full defect by Humphreys~\cite[Section~8.5]{Humphreys}. This also holds
on the central quotient since the centre has order prime to
$r$. In rank at least $3$ two adjacent simple roots joined by
a single edge give a nonabelian unipotent subgroup of type $\mathsf{A}_2$.
In rank $2$ use the unipotent radical of the Siegel parabolic of $\mathrm{Sp}_4(q)$. On
the symmetric matrices the element $I+E_{12}$ of the Levi subgroup
moves $E_{22}$ by congruence. Together they generate a
nonabelian $r$-group.

For odd $q$ and $p=2$ take the block of the simply connected
group above $b$, with defect group $P$ and central kernel $Z_0$.
Then $Z_0\le P$ and $P/Z_0$ is abelian. By
Eaton--Kessar--K\"ulshammer--Sambale
\cite[Propositions~5.3 and~5.4]{ar13055778}, the connected
centraliser of the semisimple element is a torus and the full
centraliser is connected. Indeed neither list of exceptions
contains type $\mathsf{B}$ or $\mathsf{C}$. By \cite[Lemma~4.2]{ar13055778}
the block on the simply connected group is nilpotent, and by
\cite[Proposition~2.1]{ar13055778} so is $b$. Thus \textup{(i)}
applies.

By Hiss--Husen--Magaard \cite[Chapter~5, Table~1]{ar12116350},
the exceptional multipliers to consider are those of
$\mathrm{Sp}_4(2)'=\mathfrak{A}_6$, dealt with above,
$\mathrm{Sp}_6(2)$ and $\Omega_7(3)$. For the extra covers
of the latter two groups only the blocks with faithful
central character are needed. For each prime dividing the group order
and prime to the centre, determine the blocks from the
ordinary character table by \texttt{PrimeBlocks} in GAP~4.16.0
\cite[Reference Manual, 71.11-1]{GAP} with CTblLib~1.3.11~\cite{CTblLib}.
A block is excluded if one of its
characters takes its degree on a nonidentity central class.
Indeed all its characters have the same central character
on the $p'$-part of the centre. Among the remaining blocks
those of defect $e\ge2$ have the following indices. For each block
the last column gives the degree of one character of height $1$.
\[
 \begin{array}{c|c|c|c|r}
 \text{table}&p&\text{indices}&e&\chi(1)\\ \hline
 \texttt{2.S6(2)}&3&5&4&48\\
 \texttt{3.O7(3)}&2&6,7&9&378\\
 \texttt{3.O7(3)}&2&8,9&3&24192 .
 \end{array}
\]
To compute the ordinary tables from the generators in the
\emph{ATLAS of Finite Group Representations}, use the second action of
\href{https://brauer.maths.qmul.ac.uk/Atlas/clas/S62/}{$2.\mathrm{Sp}_6(2)$}
on $240$ points and the representation of
\href{https://brauer.maths.qmul.ac.uk/Atlas/clas/O73/}{$3.\Omega_7(3)$}
of degree $27$ over $\mathbb{F}_4$.
For the matrices $A,B'$ listed for the latter representation,
$(AB')^3$ has order $13$ and a fixed space of
dimension $3$. Compute the orbits of nonzero representatives
of its $21$ projective points, discarding an orbit as soon as its size exceeds $1134$. This gives an orbit of size $1134$
spanning the $27$-dimensional space over $\mathbb{F}_4$.
Here take the orbit on vectors, so a matrix fixing every
point fixes a spanning set. This gives a faithful
permutation representation. The two groups are perfect with
centres of orders $2$ and $3$ and simple quotients of orders
$1451520$ and $4585351680$. Computing their ordinary characters
and comparing the tables up to permutations of characters and classes recovers
all $43$ and $126$ characters and the degrees used to compute heights.

For \texttt{6.O7(3)} the primes not dividing the centre which divide the group order are $5,7,13$ and occur just once in that order. In each case in the table $v_p(\chi(1))-v_p(|G|)+e=1$, excluding abelian defect by Kessar--Malle~\cite[Theorem~1.1]{KM}. Defect at most $1$ is covered by (i).

Suppose $p$ odd and $p\nmid q$. For the natural quotient by a central involution work on the cover with the trivial character of the kernel. An odd-order defect group is the unique Sylow $p$-subgroup of its product with the kernel. Hence the normalisers correspond under the quotient. The central averaging idempotent is fixed by $\Br_D$. Inner, diagonal and field representatives induce automorphisms on the quotient, as does the exceptional isogeny when applicable. Thus an equivalence as in~\eqref{eq:brauercompat} for the quotient gives one on a stabilising extension of the cover by dividing out its characteristic central kernel, as in \cite[Lemma~3.1(i)--(iii)]{GradedReduction}. In the reverse direction one may use the split extensions for the lifted automorphisms and the isomorphism given by the central averaging idempotent. Indeed the universal cover maps onto the natural cover by a characteristic central kernel, also in the exceptional case $\Omega_7(3)$, where this kernel has order $3$.

In rank $2$ it suffices to work in $\mathrm{Sp}_4(q)$. If $p\mid q^2+1$,
then a torus of this order contains a cyclic Sylow subgroup and
\textup{(i)} applies.
Otherwise $p\mid q-1$ or $p\mid q+1$, since $D\ne1$. For cyclic
defect use \textup{(i)}. In the noncyclic case apply
Lemma~\ref{bcs:torus}\textup{(ii)}, which includes the exceptional
isogeny in characteristic $2$. This isogeny interchanges the two
simple generators and fixes the lift of opposition by the braid
relation of length $4$.

Consider now $q=2^f$, $n\ge3$. The special isogeny induces an isomorphism of the two rational groups compatible with their field automorphisms. For a unipotent
block with abelian defect first check the maximal pair $(D,e)$
in the symplectic group. The nontrivial weights of $D$ on the
natural space occur in reciprocal pairs. Thus the algebraic
centraliser is a Levi subgroup, and its fixed points are a symplectic
group on the fixed space times one factor
$\mathrm{GL}^{\epsilon_i}_{m_i}(q^{a_i})$ for each Frobenius
orbit of such pairs. Here $m_i$ is the weight multiplicity,
$a_i$ the orbit length and $\epsilon_i=1$ or $-1$ according
as the $a_i$th power of the Frobenius map preserves the weight or inverts it, with $-1$
denoting the unitary group. For the unipotent series the
Brauer image at $D$ is the sum of the idempotents of the
series mapping to it by Bonnaf\'e--Dat--Rouquier
\cite[Proposition~4.11 and Theorem~4.14]{ar151104714}.
Take a filtration of $D$ with cyclic quotients. At each step
the identity component of the normaliser of the subgroups so
far is their centraliser, a Levi subgroup of full rank. The map
therefore sends a maximal torus and its character to the same pair
in the larger group. Only the trivial character of the torus can
map to the unipotent series.
Thus $e$ is unipotent.

Since $p\mid q^{a_i}-\epsilon_i$, $\epsilon_i q^{a_i}\equiv1\bmod p$.
Thus the core is empty and the only unipotent block of each
linear or unitary factor is principal by \cite[(5D), (5E) and (6A)]{FS82}.
But $D$ is a central defect group of $e$, hence equals the
$p$-part of the centre of this centraliser. Independent diagonal
$p$-elements in the matrix factors therefore force $m_i=1$.
The symplectic factor contributes a block of defect $0$.
For a weight of order $p^u$ the number $a_i$ is the least
positive exponent giving $\pm1$ modulo $p^u$, hence $h$ times
a power of $p$. In a hyperbolic basis in which Frobenius permutes
the weight lines, permutation
matrices give a cyclic group of order $2a_i$ on the corresponding torus.
For $\epsilon_i=-1$ the $a_i$th power of the rotation acts by inversion.
For $\epsilon_i=1$ the rotation has odd order $a_i$ and commutes with inversion.
These permutations fix the principal block of the torus and act faithfully
on its $p$-part by the definition of $a_i$. Since
$\Norm_G(D,e)/\Cent_G(D)$ has order prime to $p$,
$a_i=h$. All signs now agree, and all permutations of the corresponding summands
also preserve $e$. Thus the number $j$ of such summands is less
than $p$ and $D\simeq C_L^j$.

Apply Corollary~\ref{ta:sizes}(i) with $Q=P^f$.
The corresponding block of
$\mathrm{SO}_{2n+1}(P^f)$ has weight $j$. Indeed the largest
elementary divisor of the Cartan matrix is the order of a defect
group and is preserved by the integral pairing on projective modules.
At weight $u$ this order is $L^u(u!)_p$ by~\cite[Theorem~22.9(ii)]{CE04}.
Indeed, the rational points of the connected centraliser of the
derived group of the Levi subgroup contain the product of the
$u$ tori and a group permuting their isometric summands as
$\mathfrak{S}_u$, since each summand has even dimension $2h$.
This gives the lower bound. If the remaining odd orthogonal
factor is nontrivial, the connected centraliser acts trivially
on its natural space, since that factor has only scalar
endomorphisms there. Otherwise the remaining space is a line.
Thus for $u>0$ an upper bound is given by the order of
$\mathrm{SO}_{2hu+1}(Q)$. Its $p$-part is $L^u(u!)_p$, by summing $v_p(Q^{2hi}-1)=v_p(L)+v_p(i)$ for
$1\le i\le u$. Thus the order is strictly increasing in $u$.
Here it is $L^j$. In particular the block of $\mathrm{Sp}_{2n}(q)$
is field-stable by Lemma~\ref{bo:field} and the
field-equivariant isomorphism of centres. The normaliser preserves the fixed
space, acts there by inner automorphisms and acts on the other
weight lines by the signed permutations centralising the signed permutation defining
the torus. Hence it fixes $e$. By conjugacy of maximal Brauer pairs
the field automorphism may be composed with an inner automorphism
so that it too fixes $(D,e)$. As in Lemma~\ref{bo:empty}
these signed permutations have field-fixed lifts, by permutation
matrices in characteristic $2$ and by hyperbolic permutations
with determinant correction on the fixed space of odd dimension over
$\mathbb{F}_{P^f}$. After projection onto the trivial character of the $p'$-part of the torus and removal
of the matrix factor of the block of defect $0$ both local algebras give $kK_j$.
The powers on $D$ agree since $P\equiv2\bmod L$. Composing
the equivalences for the unipotent blocks and the normalisers with the complex for the group over the
field of odd order gives a two-sided tilting complex with
invariant class. Since $n\ge3$ and $q$ is even, the outer
automorphism group is cyclic with generator the field automorphism
by Steinberg~\cite[3.2 and 3.4--3.6]{Stein60}.
Corollary~\ref{cor:cyclic} therefore gives~\eqref{eq:brauercompat}.

For a nonidentity semisimple element in characteristic $2$ argue by
induction on $n$. Use the simply connected datum of type $\mathsf{B}_n$.
In the dual symplectic model the geometric centre has trivial
group of points, and $1$ is the only self-inverse eigenvalue.
The reduced centraliser is the connected proper Levi subgroup obtained
by separating all distinct reciprocal pairs. Equivalently it
centralises the torus acting by independent inverse scalars
on those pairs and trivially on the fixed space. This construction
commutes with the action of field automorphisms on the semisimple element.
Since the block determines the rational series, its stabiliser preserves
the rational conjugacy class of the Levi subgroup with that series.
The quotient of the stabiliser of the series in the normaliser of the
Levi subgroup by the Levi subgroup is trivial by the centraliser
calculation preceding Lemma~\ref{dnew:angle}. Apply
Proposition~\ref{jm:levi} with $Z=1$, using only inner and field
automorphisms in rank at least $3$. The rational points of
the simply connected derived Levi are a product of special
linear or unitary groups over extension fields and at most
one smaller spin group. The latter has the same rational points
as the corresponding symplectic group. In passing to the last
term of the derived series omit solvable factors and replace
$\mathrm{Sp}_4(2)$ by its derived group
$\mathfrak{A}_6\simeq\mathrm{PSL}_2(9)$. The remaining quotient
is solvable, since the quotient by the rational derived Levi
is abelian. Now apply (i), induction and Lemmas~\ref{dnew:prod}
and~\ref{dnew:sol}.

Finally suppose that $q$ is odd and the rank is at least $3$. Proceed by induction on the rank, using Section~\ref{bcnew:levi} when the Levi subgroup is proper. In the symplectic case only the identity and involutions remain, so Section~\ref{bcnew:sp} applies. For the spin cover use Section~\ref{bcnew:paired} when $d=1$ or a pair with $\lambda^2=-\xi$ occurs. All remaining eigenvalues satisfy $\lambda^2=\xi$. Sections~\ref{bcnew:square} and~\ref{bcnew:nonsquare} treat square and nonsquare multipliers respectively.
\end{proof}

\section{The even orthogonal groups and triality}\label{dnew:sec}\label{gr:12}

Write $q=r^f$, where $r$ is a prime. Consider the quasisimple groups with
simple quotient
\[
 \mathrm{P}\Omega_{2n}^{\epsilon}(q)\quad(n\ge4,\ \epsilon=\pm1),
 \qquad {}^3D_4(q).
\]
For these groups this section verifies the condition of~\cite[Theorem~1.1(i)]{GradedReduction}
on blocks satisfying~\eqref{eq:sector}. The cases
admitting reduction to a proper Levi subgroup and the remaining semisimple
conjugacy classes are treated separately. In particular, the argument for a diagram automorphism of
order $3$ of the split group is different from that for the
group defined using this automorphism.

Let $G\trianglelefteq A$ with $p\nmid|A:G|$ and let $b$ be an $A$-invariant block of $kG$ with abelian defect group $D$ and Brauer correspondent $b'$.
For this extension the aim is to obtain an $A/G$-graded derived equivalence
between $kAb$ and $k\Norm_A(D)b'$ compatible with the Brauer map.
As in~\cite[(1.1)]{GradedReduction}, condition~\eqref{eq:brauercompat}
requires such an equivalence for every $A$. For Levi subgroups
and normalisers the argument also considers a single extension at a time.

\subsection{Normal subgroups with solvable quotient}\label{gr:12.1}

In applications of the following lemma to a Levi subgroup, $p$ may divide the order of the quotient by its derived subgroup.

\begin{lemma}\label{dnew:sol}
Let $K\le G$ be normal subgroups of $A$ with $p\nmid |A:G|$ and $G/K$ solvable, and let $b$ be an $A$-invariant block of $kG$ with abelian defect group $D$. Suppose that every block of $kK$ covered by $b$ satisfies~\eqref{eq:brauercompat}. Then there is a graded derived equivalence compatible with the Brauer map for $b$ and $A$.
\end{lemma}

\begin{proof}
Proceed by induction on $|G:K|$. It suffices to treat $K<G$. There is a
proper subgroup $C$ of $G$, normal in $A$ and containing $K$,
such that $G/C$ is a $p$-group or a $p'$-group. Indeed the
abelianisation of $G/K$ is nontrivial. Take for $C$ the inverse
image in $G$ of the kernel of the projection of this abelianisation
onto a nontrivial Sylow subgroup. This kernel is characteristic.
Fix a block $c$ of $kC$ covered by $b$. Its defect groups are
abelian. Indeed, as a $(kC,kC)$-bimodule, the nonzero $ckGb$
is a summand of $ckG$. The latter is the sum, over cosets,
of translates of the indecomposable block bimodule $ckC$,
since $C$ is normal. Each translate has vertex conjugate in
$G\times G$ to the diagonal of a defect group of $c$.
But $ckGb$ is also a summand of the restriction of $kGb$.
By Mackey decomposition for relative projectivity its
indecomposable summands have vertices contained, up to
conjugacy, in the diagonal of $D$. This gives the assertion.
Every block of $kK$ covered by $c$ is
covered by $b$. Indeed, let $a$ be such a block and $u$ the
sum of its distinct $G$-conjugates. Then $u$ is a central
idempotent in $kG$. Since $ca\ne0$, $cu=c$ and
hence $bcu=bc\ne0$. Thus $bu=b$ and $ba\ne0$ by conjugacy.

By~\cite[Lemma~2.10]{GradedReduction} it suffices to work with
$(G_c,A_c,cb)$ in place of $(G,A,b)$, where the subscripts denote
stabilisers. The new quotient $G_c/C$ is a subgroup of $G/C$,
and $|A_c:G_c|$ divides $|A:G|$. Keep the notation $G,A,b$
for the new triple, taking for $D$ a defect group of $cb$,
conjugate to the original $D$. Thus $c$ is $A$-invariant.
For $c$ it suffices to consider the extensions $H$ with
$C\le H\le A$ and $p\nmid |H:C|$.
The required equivalences follow by induction, since $K$ is normal in each of these
subgroups and $|C:K|$ is smaller than the original index.
If $p\nmid|G:C|$, then apply~\cite[Lemma~2.9]{GradedReduction}.

Suppose that $G/C$ is a $p$-group. Since $c$ is invariant,
$b=c$, $G=CD$ and $Q=D\cap C$ is a defect group of $c$
by~\cite[\S6, before Lemma~6.1]{GradedReduction}. Write
$J=\Norm_G(Q)$ and $I=\Norm_A(Q)$. Choose $K_0/C$ complementary
to $G/C$ in $A/C$ by the Schur--Zassenhaus theorem.
By~\cite[Lemma~6.2 and Proposition~6.4]{GradedReduction} it suffices to
obtain graded derived equivalences compatible with the Brauer
map for $c$ and $K_0$, and for the block $\Br_Q(c)$ of $kJ$
and the extension $I$. Here $I/J\simeq A/G$ and $p\nmid|K_0:C|$.
Induction gives the first equivalence.
The second block has defect group $D$. Let $H=\Cent_G(Q)$, so that
$D\le H\trianglelefteq I$. Take a block $a$ of $kH$ covered by
$\Br_Q(c)$, and reduce to its stabilisers $J_a,I_a$ by
\cite[Lemma~2.10]{GradedReduction}. By $J$-conjugacy $a$ may be chosen so
that $a\Br_Q(c)$ has defect group $D$. Thus $\Br_D(a)\ne0$.
As $D\le H$, a defect group of $a$ contains $D$. By the
bimodule argument at the beginning of the proof it has order
at most $|D|$. Hence $D$ is a defect group of $a$.

The claim is that $p\nmid|J_a:H|$. Indeed $\Cent_{J_a}(D)\le H$,
so a maximal pair $(D,u)$ for $a\Br_Q(c)$ is also a maximal
pair for $a$, since the centralisers of $D$ agree and
$\Br_D(a)u=u$. Since $a$ is $J_a$-invariant, conjugacy of its
maximal pairs under $H$ gives $J_a=H\Norm_{J_a}(D,u)$.
As $D\Cent_{J_a}(D)\le H$, the quotient $J_a/H$ is an image
of the inertial quotient of $a\Br_Q(c)$, proving the claim.
By~\cite[Lemma~2.9]{GradedReduction} it suffices to obtain a graded derived equivalence compatible with the Brauer map for $a$ and $I_a$.

As $Q\le\Zent(H)$ is normal in $I_a$, it can be factored out by
\cite[Theorem~5.6]{GradedReduction}. Write bars for images modulo $Q$.
The subgroup $\overline{H\cap C}$ is normal in $\overline{I_a}$.
Since $D\cap C=Q$, it intersects $\bar D$ and all its
$\bar H$-conjugates trivially. By the vertex argument above,
every block of this subgroup covered by $\bar a$ has defect $0$.
Take the stabilisers of one
such block and apply~\cite[Lemma~2.10 and Proposition~7.1]{GradedReduction}.
The new normal group is a central extension by a cyclic
$p'$-group of a subgroup of $H/(H\cap C)\simeq D/Q$,
since $D\le H$ and $G=CD$.
It is a direct product by Schur--Zassenhaus and centrality.
Its Sylow $p$-subgroup is characteristic and is the defect
group of every block. Thus both graded block algebras coincide.
On the quotient of their common centraliser by its graded radical
the Brauer map induces an idempotent automorphism
by~\cite[Lemma~2.8]{GradedReduction}, hence the identity.
The identity equivalence is therefore compatible with the Brauer map.
This proves the lemma.
\end{proof}

\begin{lemma}\label{dnew:prod}
Let $K$ be a direct product of finite quasisimple groups.
Suppose that for each factor and each of its central quotients
with cyclic centre of order prime to $p$, every block of the quotient satisfying~\eqref{eq:sector}
satisfies~\eqref{eq:brauercompat}. Then all blocks of $kK$ with
abelian defect group satisfy~\eqref{eq:brauercompat}.
\end{lemma}

\begin{proof}
First divide out $\Osub_p(\Zent(K))$ by
\cite[Theorem~5.6]{GradedReduction}. The remaining factors are quasisimple
with centres of order prime to $p$. For the block of each factor divide out the kernel
of its central character. Every automorphism of the factor stabilising
its block preserves the kernel by uniqueness of the central character. By~\cite[Lemma~3.1]{GradedReduction} the two block extensions are isomorphic to those for the quotient, compatibly with the Brauer maps. The centre of the quotient is the image of the centre, since the factor is perfect. This image is cyclic as the induced central character is faithful. Hence a nontrivial defect group cannot be central, and in positive defect the hypothesis applies. The defect
groups of the factors are abelian since their product is a defect
group of the tensor product block.

Continue to write $K$ for the product after factoring out
$\Osub_p(\Zent(K))$, before taking the individual quotients by the
kernels of the central characters. By~\cite[Theorem~1.3]{GradedReduction} it suffices to take $K\rtimes P$, where $P$ is a $p'$-subgroup of the automorphism group of $K$ stabilising the block. Conjugation permutes
the factors, which are the components, and carries each factor
block to the corresponding block. If the block of every factor has positive
defect, then apply~\cite[Proposition~3.2]{GradedReduction}. Otherwise let $R$
be the product of the factors having defect $0$. Write $K=R\times L$
and the block as $c\otimes a$. Then $P$ stabilises $R,L,c,a$.
Use the identity for $c$
on $R\rtimes P$ and the graded derived equivalence compatible with the Brauer map given by~\cite[Proposition~3.2]{GradedReduction}
for $a$ on $L\rtimes P$, with the identity if $L=1$. Restrict
the exterior tensor product to the diagonal subgroup of $P\times P$.
Indeed, for a defect group $D_a$ of $a$,
\[
 \Norm_{K\rtimes P}(1\times D_a)
  \cong (R\rtimes P)\times_P\Norm_{L\rtimes P}(D_a).
\]
The extension $K\rtimes P$ itself is $(R\rtimes P)\times_P(L\rtimes P)$.
Thus both block extensions are the sums of the corresponding
$(x,x)$-components, $x\in P$, in the tensor products.
The tensor evaluations for the complexes and their inverses
restrict to isomorphisms in the derived categories. Indeed, in
degree $1$ move a homogeneous unit of the middle algebra
across the tensor sign, reducing the tensor product to that of the
identity components over the identity component of the middle algebra.
Strong grading then gives the isomorphism in every degree.
In degree $(x,x)$ the centraliser of the identity component is
the tensor product of the two corresponding centraliser spaces,
by commuting with each tensor factor separately. The induced
maps on centralisers are tensor products of the corresponding
maps for the factors. The Brauer maps are likewise tensor products
since the defect group is $1\times D_a$.
By~\cite[Lemma~2.5]{GradedReduction} each homogeneous component of the
centraliser modulo its graded Jacobson radical has dimension at most $1$
and is spanned by the images of homogeneous units when nonzero.
If one of the centraliser spaces in degree $x$ has no unit, then it
lies in the graded radical, which is nilpotent. Tensoring that
ideal with the other centraliser and restricting to diagonal
degrees still gives a nilpotent graded ideal. Otherwise the
tensor of two such units is a unit of degree $(x,x)$, and each
of the two maps agrees with the Brauer map on its factor modulo
the graded radical. The same ideal argument then gives agreement
on their tensor product. This proves compatibility with the
Brauer map.
\end{proof}

\subsection{Compatibility with the Brauer map for a subgroup and the whole group}\label{gr:12.2}

\begin{lemma}\label{dnew:square}
Let $G\trianglelefteq A$ with $p\nmid|A:G|$, let $b$ be an $A$-invariant
block of $kG$ with abelian defect group $D$ and let $H\le A$ with
$A=GH$ and $J=G\cap H$. Suppose that $c$ is an $H$-invariant block
of $kJ$ with defect group $D$ and that there is
a splendid Rickard complex $X$ between $kGb$ and $kJc$ for
the diagonal of $D$, whose homotopy class as a bimodule
complex is invariant under simultaneous conjugation by $\Norm_H(D)$.
If there is a graded derived equivalence compatible with the Brauer map for $c$ and $H$, then there is such an equivalence for $b$ and $A$.
\end{lemma}

\begin{proof}
Inclusion induces an isomorphism $H/J\simeq A/G$. For a pair
$(a,h)\in\Norm_A(D)\times_{A/G}\Norm_H(D)$,
\[
             (a,h)=(ah^{-1},1)(h,h),\qquad ah^{-1}\in\Norm_G(D).
\]
The first factor acts by left multiplication on $X$, and the homotopy
class of $X$ is invariant under the second by hypothesis. Thus
Lemma~\ref{bcnew:leviinput} applies.
\end{proof}

In particular one may take $J=N=\Norm_G(D)$, $H=\Norm_A(D)$ and $c=b'$,
with the graded identity on $H$. Indeed $D$ is normal in $H$,
and each nonfixed $D$-orbit sum is $0$ modulo the ideal generated
by the augmentation ideal of $kD$. This ideal is nilpotent.
Thus the Brauer map induces the identity modulo the graded radicals.

\subsection{Covers, defining characteristic and characteristic $2$}\label{gr:12.3}

For the natural simply connected finite group $\widehat G$
of type $\mathsf{D}_n^\epsilon$ the centre for odd $q$ is as follows.
\[
\begin{array}{c|c}
 n\text{ even},\ \epsilon=+1&C_2\times C_2\\
 n\text{ even},\ \epsilon=-1&C_2\\
 n\text{ odd}&C_{\gcd(4,q-\epsilon)}
\end{array}
\]
For even $q$ it is trivial. Indeed, in type $\mathsf{D}_n$ the quotient
of the weight lattice by the root lattice is $C_2^2$ for even
$n$ and $C_4$ for odd $n$. The automorphism interchanging the
two end nodes corresponding to the half-spin representations interchanges their classes in the first case
and acts by inversion in the second. Taking fixed points on
the centre for the $q$-power map composed with the diagram
automorphism gives the table. In type $ {}^3\mathsf{D}_4$ the three
nonzero classes are permuted cyclically and the centre is trivial.

The only exceptional multiplier in these families is that of
$D_4(2)$ by Hiss, Husen and Magaard~\cite[Chapter~5, Table~1]{ar12116350}.
It is $C_2\times C_2$ by the \emph{Atlas of Finite Groups}~\cite[p.~85]{Atlas85}.
For automorphisms of the classical groups see Kleidman and
Liebeck~\cite[Sections~2.7--2.8]{KLei90}. In the nonsplit group in dimension~$8$ the
diagram automorphisms commuting with the twisting transposition
form a group of order $2$. For the triality group
$\Out({}^3D_4(q))$ is cyclic of order $3f$ by
Schulte~\cite[\S5.1, Proposition~5.4]{ar160305065}.

The small root systems $\mathsf{D}_2$ and $\mathsf{D}_3$ occurring
in Levi subgroups mean $\mathsf{A}_1\mathsf{A}_1$ and $\mathsf{A}_3$ respectively, with the
induced Frobenius, possibly interchanging the two $\mathsf{A}_1$'s. For
even $q$ the central isogenies between these orthogonal groups have trivial kernel
on geometric points. When $n$ is even, $q$ is odd and $\epsilon=+1$,
distinguish the kernels of the half-spin quotients. In rank $4$ the
three kernels of order $2$ are permuted transitively by triality.

Suppose $p$ is odd and $G$ in~\eqref{eq:sector} is a quotient
of $\widehat G$ by $Z$, excluding for now the exceptional
double cover. It suffices by Corollary~\ref{cor:hall} to consider
$G\rtimes P$ where $P$ is a $p'$-group of automorphisms inducing
the specified Hall subgroup, as in Theorem~\ref{thm:one}.
The proof of Theorem~\ref{thm:one} gives such a subgroup $P$.
The action lifts uniquely to the universal
central extension by perfectness, hence to $\widehat G$ in
the cases in question. For $D_4(2)$ itself no lift is needed.
Use the block of $k\widehat G$ in the summand obtained by
averaging over $Z$. By~\cite[Lemma~3.1]{GradedReduction} a graded derived equivalence compatible with the Brauer map for
$\widehat G\rtimes P$ descends to such an equivalence for $G\rtimes P$.
Indeed $Z$ is normal there and is central in $\widehat G$,
and in the inverse image of $D$ the Sylow $p$-subgroup is unique.
Only diagram automorphisms preserving $Z$ act on the quotient.

If $p=r$, then the blocks in defining characteristic have defect
$0$ or full defect by Humphreys~\cite[\S8.5]{Humphreys}.
The latter defect groups are nonabelian. In the split and minus cases two
adjacent fixed nodes give an $\mathsf{A}_2$ subgroup. In the triality
case use the roots $\alpha_2$ and
$\alpha_1+\alpha_2+\alpha_3+\alpha_4$, numbering the central
node $2$. They have inner product $-1$ and their root groups
and that of the sum are fixed by the diagram automorphism.
The signs on these fixed root groups are positive since the
automorphism has odd order. The commutator constant is $\pm1$,
also in characteristic $2$.

Suppose $p=2$ and $q$ is odd. In~\eqref{eq:sector} it suffices to treat
the simple group. Lift the block to $\widehat G$ and let
$P_0$ be a defect group over $D$. Thus $D=P_0/\Zent(\widehat G)$.
Let $s$ be a semisimple element of odd order in the dual group
corresponding to the block of $\widehat G$. The component group of
its algebraic centraliser injects into a $2$-group and has exponent
dividing the order of this element. Indeed, the commutator
of a lift of $s$ with lifts of elements of its centraliser gives
a homomorphism into the central kernel. Its kernel is the image of the
centraliser of the lift of $s$, which is connected since
the covering group is simply connected. Moreover each commutator raised
to the order of $s$ is trivial since the corresponding power
of the lift of $s$ is central. Thus the centraliser
is connected. If it is a torus, then the block and its quotient are
nilpotent by~\cite[Lemma~4.2 and Proposition~2.1]{ar13055778}.
In this case the hyperfocal subgroup is trivial, so
Theorem~\ref{hf:main} applies.
Otherwise, by Eaton, Kessar, K\"ulshammer and Sambale~\cite[Proposition~5.3(v) and its proof]{ar13055778},
$P_0$ can be taken to be a Sylow $2$-subgroup of the rational
Levi subgroup dual to that centraliser. This gives the split
case $n=2t$ with $t$ odd, $q\equiv\pm3\pmod8$ and
\[
 P_0\simeq C_{2^j}\times Q_8,\quad j\in\{1,2\},\qquad
 D\simeq C_2^{\,j+1}.
\]
The central subgroup of order $4$ is the product of the
unique subgroups of order $2$ in the two factors. In particular this
alternative does not occur for $ {}^3D_4(q)$.

In this case every element normalising $D$ lifts to an element
of the normaliser
of $P_0$, since $P_0$ is the entire inverse image. The odd part of
$|\Aut(P_0)|$ divides $3$. Indeed the action on
$P_0/\Phi(P_0)$ has $2$-group kernel and preserves the line
given by the centre. In fact $P_0/\Phi(P_0)$ has dimension
$3$, and the stabiliser of a line in $\mathrm{GL}_3(2)$ has order $24$. Thus the inertial quotient $E$ is trivial
or cyclic of order $3$. In the latter case a generator acts
nontrivially on $D$, of dimension $2$ or $3$ over $\mathbb{F}_2$.
Its nontrivial irreducible constituents have dimension $2$,
so $[D,E]$ has order $4$. Thus $[D,E]$ is trivial or a Klein
four group and Theorem~\ref{hf:main} applies.

\subsection{The torus calculation in dimension $8$}\label{gr:12.4}

For the remainder of this section $p$ is odd and $p\ne r$. Cyclic defect
may be omitted by Proposition~\ref{prop:cyclicdef}.
Write $G$ for the simply connected finite group, $\mathbf{G}$
for the algebraic group, $F$ for its Frobenius map and $d=\operatorname{ord}_p(q)$.

\begin{lemma}\label{dnew:tor}
Let $G\trianglelefteq A$ with $p\nmid|A:G|$, let $b$ be an
$A$-invariant block of $kG$ and let $(D,e)$ be a maximal
$b$-Brauer pair, with $T=\Cent_G(D)$,
$N=\Norm_G(D)$, $I=\Norm_G(D,e)$ and
$V=\Norm_A(D,e)$.
Suppose that $T$ is abelian, $D=T_p$ and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a splendid Rickard complex $C$ between $kGb$ and
$kIe$ for the diagonal $\Delta D$. Its Brauer construction
$C(\Delta D)$ is isomorphic up to shift to $kTe$ in the homotopy
category with its left and right $T$-actions and its simultaneous
$I$-action by conjugation.
\item The restriction of $C$ to $G\times T$ is invariant up to
homotopy under simultaneous conjugation by $V$.
\end{enumerate}
Then there is a graded derived equivalence compatible with the Brauer map for $b$ and $A$.
\end{lemma}

\begin{proof}
Write $C_T$ for the restriction. Tensoring with the inverse gives
\[
  \End_{\Kb(k[G\times T]\text{-}\mathrm{mod})}(C_T)
             \simeq \Cent_{kIe}(T)^{\mathrm{op}}.
\]
Indeed $C_T$ is the tensor of $C$ with the regular bimodule
restricted on the right to $T$. The endomorphism algebra is local.
Modulo the nilpotent ideal generated by the augmentation ideal of $kD$,
the centraliser has image $k e$. For an element supported on a
coset $iT$ with $i\notin T$, commuting with $D$ forces the
coefficient in $kTe\simeq kD$ to annihilate $d^i-d$ for some
$d\in D$ moved by $i$, so it is a nonunit. On the identity
coset the assertion follows from $kTe\simeq kD$.

For $v\in V$ take a semilinear homotopy isomorphism of $C_T$
as in (ii). On $C(\Delta D)$ its ratio to the natural action of
$v$ on $kTe$ is a unit in $kTe$. Rescale the map so that this
unit has residue $1$. Average the resulting chain map $u$ by
\[
      x\longmapsto |I:T|^{-1}\sum_{iT\in I/T}u(xi)\,({}^v i)^{-1}.
\]
Here $I/T$ is the inertial quotient, hence has order prime to $p$.
The summand is independent of the coset representative by right
$T$-semilinearity, so the average is semilinear also for the right
$I$-action. Writing $\kappa_i(x)=ixi^{-1}$, the summand for $iT$ is
$\kappa_{{}^v i}u\kappa_{i^{-1}}$ by left semilinearity.
Thus all the terms before division have residue $1$
on the shifted regular bimodule, by (i). The average is a homotopy
isomorphism on $C_T$, since its ratio to $u$ has nonzero residue
under a unital map from the local endomorphism algebra to $k$.
Take a homotopy inverse of this average on $C_T$. Averaging
the inverse with the inverse twist, and averaging the two homotopies, gives a homotopy inverse
over $I$, since the average of $u$ is already semilinear over $I$.

Tensor now with $e kN b'$. Since $b'$ is the sum of the distinct
$N$-conjugates of $e$, the idempotent $e$ is full in $kNb'$ and
$e kN e=kIe$. Thus this bimodule induces a Morita equivalence.
The tensor product amounts to induction on the right from $I$
to $N$, so its terms remain summands of permutation modules with
vertices contained up to conjugacy in $\Delta D$.
The semilinear isomorphisms extend by conjugation on $e kN b'$.
They suffice for $\Norm_A(D)=NV$ by conjugacy of the maximal
pairs. For the inner factor use the bimodule action. Apply
Lemma~\ref{dnew:square} with $J=N$.
\end{proof}

For split $\mathsf{D}_4$ with $d>2$ the only noncyclic possibility is
$d=4$. For the minus group all the Sylow $p$-subgroups with $d>2$
are cyclic. Indeed the factors away from $r$ are
$(q^4-\epsilon)(q^2-1)(q^4-1)(q^6-1)$. For $d=3,6$ a signed
cycle of length $3$, positive or negative respectively, and
a fixed coordinate of suitable sign give the entire $p$-part on one
cyclic factor. For $d=8$ use a negative cycle of length $4$ in the minus
group, and for $d=4$ in the minus group use two cycles of
length $2$ with opposite signs. The isogenies in passing to the spin
group have $2$-power kernel and cokernel on rational points.

The table gives the tori needed for $p\ge5$. Let $W$ be the
Weyl group of type $\mathsf{D}_4$, with central node $2$. Write $i$ for the
simple reflection $s_i$ in words, and set $a=s_1s_3s_4$ and $c=a s_2$. In the
triality group let $\sigma=(1\,3\,4)$, and for the split group let
$\sigma=1$. The finite part of the torus Frobenius is
$h=w\sigma$, and the rational Weyl group is
$W_w=\Cent_W(h)$ by Lang's theorem. Write $\Phi_i$ for the
$i$th cyclotomic polynomial.
\[
\begin{array}{ccclc}
\text{type}&d&w&\det(X-h)&|\Cent_W(h)|\\ \hline
 \mathsf{D}_4&4&121324&\Phi_4^2&16\\
 {}^3\mathsf{D}_4&1&\mathrm{id}&\Phi_1^2\Phi_3&12\\
 {}^3\mathsf{D}_4&2&c^3&\Phi_2^2\Phi_6&12\\
 {}^3\mathsf{D}_4&3&c^2&\Phi_3^2&24\\
 {}^3\mathsf{D}_4&6&c&\Phi_6^2&24\\
 {}^3\mathsf{D}_4&12&s_1s_2&\Phi_{12}&4
\end{array}
\]
Multiplication with $s_i=1-e_i A_{i,*}$ for the Cartan matrix
$A$ in the simple root basis gives the polynomials. The last
column counts the matrices commuting with $h$ amongst the
$192$ even signed permutations in the orthogonal coordinates.
The order of $ {}^3D_4(q)$ is
$q^{12}\Phi_1(q)^2\Phi_2(q)^2\Phi_3(q)^2\Phi_6(q)^2\Phi_{12}(q)$.
Consequently $T_p$ is Sylow in each case, cyclic for $d=12$,
and otherwise a product of two cyclic groups of order
$\Phi_d(q)_p$. Indeed on the $p$-power torsion of the torus
$F-1=qh-1$ on the cocharacter lattice tensored
with $\mathbb{Q}_p/\mathbb{Z}_p$. Since $qh-1$ is invertible
over $\mathbb{Q}_p$, its kernel on this torsion group is
isomorphic to its cokernel on the lattice over $\mathbb{Z}_p$.
The finite part $h$ has order prime to $p$,
and $q^{-1}$ modulo $p$ lifts uniquely to a root $\zeta$ of
$X^d-1$ in the ring of $p$-adic integers. The $\zeta$-eigenspace is a direct
summand of rank $1$ or $2$ and $qh-1$ is invertible on the
complementary summand. Now
$v_p(q\zeta-1)=v_p(\Phi_d(q))$ since $p\nmid d$ and $q$ has
order $d$ modulo $p$. In the order formula no index $dp^j$
with $j>0$ occurs among the cyclotomic factors.

Except for $d=12$, $\Cent_{\mathbf{G}}(T_p[p])=\mathbf{T}$,
where $T=\mathbf{T}^F$ and $T_p[p]$ denotes the elements of order
dividing $p$. Here are details of the regularity argument.
Over characteristic $0$ the corresponding eigenspace contains
a regular vector. For $d=1,2$ take a $\sigma$-fixed vector
in the open fundamental chamber, using $c^3=-1$. In the other cases the
two conjugate eigenspaces span the reflection representation,
so no root vanishes identically on either. The pointwise
stabiliser in $W$ of the reduced eigenspace is normalised by
$h$. Average over this stabiliser and apply the eigenprojection
of $h$. The two projections commute and are defined over
the $p$-adic integers since $p\nmid192$ and $h$ has order prime to $p$. Their product has the same rank before and
after reduction. Hence this stabiliser fixes the characteristic
$0$ eigenspace pointwise and is trivial. This rules out roots
in the connected centraliser by their reflections. Every further
centralising element normalises its identity component, so is
also in $\mathbf{T}$. This proves the assertion. A noncyclic
defect group $D\le T_p$ contains $T_p[p]$ since the elements of
order dividing $p$ in both groups form spaces of dimension $2$. Hence
$\Cent_G(D)=T$. In a maximal pair the block of $T$ has defect
group $\Zent(D)=D$. Thus $D=T_p$.

For $p=3\ne r$ in $ {}^3D_4(q)$ write $q\equiv\eta\bmod3$
with $\eta=\pm1$. By Schulte~\cite[Table~4 and
Proposition~5.26]{ar160305065}, for noncyclic abelian defect,
$\Cent_G(D)=T$ of type $T_\eta$ or $T_{2,\eta}$, $D=T_3$
and $\Norm_G(D)=\Norm_G(T)$. As proved in
Section~\ref{sm:small}, Theorem~\ref{hf:main} applies except
possibly for $T_\eta$ with
$E=\Norm_G(D,e)/T\simeq C_2^2$ for a maximal pair $(D,e)$.
In this case the character of $T$ defining $e$ is quadratic.

For the triality group in these remaining cases, it suffices by
Corollary~\ref{cor:cyclic} to construct a two-sided tilting
complex for $kGb$ and $kIe$ invariant in the derived bimodule
category under a lift fixing $(D,e)$ of a generator of the
Hall $p'$-subgroup of $\Out(G)_b$. Such lifts exist by conjugacy of maximal pairs.
As in Lemma~\ref{dnew:tor}, tensor with $e kN b'$.
Here only invariance of the isomorphism class is required. The
order of the stabiliser in the outer automorphism group divides $3f$.

For split $\mathsf{D}_4$ with $d=4$, take $w=121324$, so $w^2=-1$. Read each word in the second column from left to right, conjugating $w$ successively by the corresponding simple reflections.
\[
\begin{array}{c|l}
\text{conjugate of }w&\text{words}\\ \hline
w&13,\ 2342,\ 121324\\
(1\,3)(w)&1\\
(1\,3\,4)(w)&21
\end{array}
\]
At each step $v\mapsto s_iv s_i$ the length remains $6$ and
$\min(\ell(s_iv),\ell(vs_i))=5$. For verification, enumerate
the matrices above in order of increasing word length by right
multiplication by the generators. The three closed paths give
elements of $\Cent_W(w)$ which generate a subgroup of order $16$,
hence the full rational Weyl group. The two remaining conjugations
are by $s_1$ and $s_1s_2$. Thus the paths account for both diagram
generators, including those interchanging the half-spin kernels.
For the chosen character of the torus, homotopy isomorphisms are also needed
for the torus, the diagonal automorphisms and the absolute field automorphism.

\begin{proposition}\label{dnew:geomtor}
Let $G$ be a simply connected finite group of type $\mathsf{D}_n^\epsilon$
or $ {}^3\mathsf{D}_4$ or a central quotient of such a group, let $b$ be
a block of $kG$ with defect group $D$ and let $T$ be the image
in $G$ of a rational maximal torus. Suppose that $p$ is odd,
$p\nmid q$, $D=T_p$ and one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In $ {}^3D_4(q)$ the torus is the one in the table for
$d\in\{1,2,3,6\}$ if $p\ge5$, or $T_\eta$ if $p=3$.
\item In split $D_4(q)$ with $d=4$ the torus has type
$121324$, including $q=2$.
\item In type $\mathsf{D}_n^\epsilon$ the torus corresponds
to $1$ or to the longest element $w_0$.
\end{enumerate}
Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{proposition}

\begin{proof}
For cyclic defect apply Proposition~\ref{prop:cyclicdef}. In the
first two cases with $p\ge5$ the preceding calculation shows that
every noncyclic abelian defect group is conjugate to $T_p$.
By~\cite[Theorem~1.3]{GradedReduction} it suffices to consider the split
extensions by $p'$-subgroups of $\Aut(G)_b$. For a central
quotient lift each action and the block to the simply connected
group. The central kernel has order prime to $p$, and
the inverse image of $D$ has unique Sylow $p$-subgroup, the
$p$-part of the corresponding torus. First work on the simply
connected group.

For triality use Sections~\ref{sm:apply}
and~\ref{sm:small} with Corollary~\ref{cor:cyclic}.
The outer automorphism group is generated by the absolute field automorphism.
Its $f$-th power accounts for the inverse twisting diagram on
rational points. For $p=3$ the only case left on $T_\eta$ has $E=C_2^2$,
so the character is quadratic and $q$ is odd. The calculation
of the centraliser of $T_\eta[3]$ in Section~\ref{sm:small}
applies also in even characteristic, independently of the
character.
The order of the full rational Weyl group need not be prime to $p$.

Consider the even orthogonal families, writing $\sigma$ for the
twisting diagram. Apply Lemma~\ref{sm:toruscompat}. For $d=4$ the
centraliser assertion has already been proved. For $w=1,w_0$ the finite part $w\sigma$
in orthogonal coordinates has one sign $\eta$ on the first
$n-1$ coordinates, with $\eta=1,-1$, respectively. If
$p\nmid q-\eta$, then the torus has at most cyclic $p$-part.
Otherwise $T_p[p]$ contains the first $n-1$ coordinate
directions, since the coroot lattice has index $2$ in
$\mathbb{Z}^n$. No root vanishes on this space
and no nonidentity even signed permutation fixes it pointwise.
Thus $\Cent_{\mathbf{G}}(D)=\mathbf{T}$ as required.
A generic vector with last coordinate zero is a regular
$\eta$-eigenvector. Together with the preceding regularity
calculation for $d=4$ this allows the use of Lemma~\ref{reg:torus}.
The changes of chamber for the chosen words are as follows.

For a maximal pair $(D,e)$ let $C=R\Gamma_c(Y(\dot w),k)e$,
with the $p$-permutation representative in Section~\ref{sm:apply}.
Before projecting by $e$ use the full torus cover $Y(\dot w)$.
The proof of Lemma~\ref{sm:ordorth} applies since $dF=0$ and
the only condition on the word there is~\eqref{sm:bruhat},
as in the proof of Lemma~\ref{reg:torus}. For $w=1$ one
also has concentration in degree $0$ directly. For $1,w_0$
the first inequality compares equal lengths. In the case $d=4$
the calculation by successive descents in Section~\ref{sm:words} on the
$192$ matrices with $\sigma=1$ gives $16$ elements satisfying
both inequalities. This is the order of $\Cent_W(w)$. Since
commuting elements satisfy both inequalities, this proves
\eqref{sm:bruhat}. Parts \textup{(1)} and \textup{(2)}
of Lemma~\ref{sm:recognition}
follow from the scalar product of the ordinary torus induction and the
fixed points of the graph subgroups as in Section~\ref{sm:apply}.

The isomorphisms for $d=4$ are as follows. Take $F$-fixed
representatives of the simple reflections satisfying the braid
relations and let $z^{-1}F(z)=\dot w$.
For a cyclic shift $av\mapsto va$ of a reduced expression, change the solution of the Lang equation
from $z$ to $z\dot a$, since
\[
              (z\dot a)^{-1}F(z\dot a)=\dot v\dot a .
\]
In the reference coordinates the right twist on tori is
$t\mapsto\dot a^{-1}t\dot a$. Thus in the actual torus
$\mathbf{T}={}^z\mathbf{T}_0$ the resulting map is $T$-linear.
In the reverse move use $z\dot a^{-1}$ and the inverse homotopy
equivalence. This argument uses these representatives, with no
assumption that their squares are $1$. The maps for the forward
moves are the universal homeomorphisms of
Section~\ref{sm:apply}, giving homotopy equivalences with no
shift. Among these paths for $d=4$ only the last step in
$2342$ needs a reverse move if one uses a forward move whenever
available. The closed paths reach every chamber in the orbit of
$\Cent_W(w)$ by the generation calculation. Carrying the terminal chamber to the initial one by a rational normaliser element gives all right twists, since the rational normaliser
maps onto $\Cent_W(w)$. Explicitly, if $n$ carries the initial
radical $\mathbf{V}$ to the terminal radical, then right multiplication
by $n$ from the variety for the last chamber to that for the first twists $T$
by $n^{-1}$. After projecting by $e$ this gives \textup{(3)}
of Lemma~\ref{sm:recognition}, taking the inverse coset for
each required action on the right.

Every automorphism required on the simply connected group is
induced on rational points by an isogeny $\gamma$ commuting
with $F$ and bijective on geometric points. Indeed use positive
powers of the absolute field map, the diagram automorphisms
commuting with the twisting diagram and inner-diagonal maps.
For the latter a lift $x$ of a rational adjoint element satisfies
$x^{-1}F(x)\in\Zent(\mathbf{G})$, so its conjugation commutes with $F$. This description
also applies on the simple group at $q=2$ in split rank $4$.
For $\gamma$ preserving $(D,e)$,
$\gamma(\mathbf{T})=\mathbf{T}$ by the centraliser condition.
Suppose that its diagram is $\pi$, and that $\gamma$ takes the
chosen chamber to the chamber $v$ in the apartment of $\mathbf{T}$.
Comparing $F\gamma$ and $\gamma F$ there gives
\[
                    w\sigma(v)=v\pi(w).
\]
For $d=4$ the two open paths reach
$\pi(w)$ for the two diagram generators. Concatenating with
diagram translates of these paths gives such a path for every
$\pi$. The path ends in a chamber $v_0$ with
$wv_0=v_0\pi(w)$. All possibilities are
$\Cent_W(w)v_0$, so the actual chamber $v$ can be reached by
prepending a closed path. The action of $\gamma$ on the variety
\[
       \{g\mathbf{V}\mid g^{-1}F(g)\in\mathbf{V} F(\mathbf{V})\}
\]
is a universal homeomorphism to the variety for the new chamber,
semilinear on both sides. Follow it by the inverse of the
$G$- and $T$-linear homotopy equivalence along the path. This gives the simultaneous semilinear isomorphism required by Lemma~\ref{sm:toruscompat}.

For $w=1,w_0$ every diagram automorphism fixes $w$, so $v\in W_w$.
For $w_0$ all the necessary closed paths are given by left divisors
equal to the longest elements on orbits of simple roots under
$\operatorname{Int}(w_0)\sigma$. Indeed this automorphism has
fixed group $W_w$, and the left descents of any nonidentity
fixed element contain an orbit. The corresponding parabolic
subgroup has a fixed longest element. Removing it on the left
decreases the length in $W$, so induction gives the generators
of $W_w$. For such a left divisor
$a$ of $w_0$, $a^{-1}w_0\sigma(a)=w_0$. The preceding
proof works with the move $au\mapsto u\sigma(a)$.
For $w=1$ use the units corresponding to the simple reflections of the relative Weyl group in
Section~\ref{sm:apply}. Take $n$ above $v$, apply
$\operatorname{Int}(n^{-1})\gamma$ on the variety for the first chamber, then
compose with left multiplication by $n$ and the right twist
by conjugation by $n$ obtained from those units.

In constructing the semilinear maps, project by $e$ only
after the composite has the required action on the actual torus.
Lemma~\ref{sm:toruscompat} now gives the graded derived equivalence
compatible with the Brauer map for each lifted action.
Descent by~\cite[Lemma~3.1]{GradedReduction} preserves the degrees and
compatibility with the Brauer map. In particular, for a half-spin
quotient only the automorphisms preserving its kernel are used.
This proves~\eqref{eq:brauercompat} by~\cite[Theorem~1.3]{GradedReduction}.
\end{proof}

\subsection{The stabiliser of a Levi subgroup and the idempotent of a Lusztig series}\label{gr:12.5}

Suppose now that $G=\mathbf{G}^F$ is simply connected of type
$\mathsf{D}_n^\epsilon$. Let $s$ be a rational semisimple $p'$-element associated with the block
$b$ in the adjoint dual group $\mathbf{G}^*$, and write $F$
also for the dual Frobenius map. Let
\[
 B=\Cent_{\mathbf{G}^*}(s),\qquad
 \mathbf{S}=(\Zent(B^\circ)^{B^F})^\circ.
\]
For an $F$-stable Levi subgroup $\mathbf{L}^*$ containing $B^\circ$
and normalised by $B^F$, let $\mathbf{L}$ be a dual Levi subgroup,
$L=\mathbf{L}^F$, $e=e_s^L$ the idempotent of the corresponding series, and
$J=\Norm_G(\mathbf{L},e)$. Use the pair
$(\mathbf{L},e)$, with the conjugacy class of $s$ in the dual
Levi subgroup understood. The group $J/L$ is isomorphic to
$B^F/(B^F\cap\mathbf{L}^*)$ by rational duality, as in the argument for~\cite[(7.1)]{ar151104714}.
Indeed the relative Weyl groups correspond under duality,
and their fixed elements have rational representatives by
Lang's theorem for the connected Levi subgroups. An element
of the rational dual normaliser preserves the
$(\mathbf{L}^*)^F$-class of $s$ if and only if multiplication
by an element of $(\mathbf{L}^*)^F$ makes it centralise $s$.

Let $A=G\rtimes P$ be as in the reduction to the simply connected
group. An automorphism fixing $b$ preserves its rational
$p'$-series. For a bijective morphism $\sigma$ commuting with
$F$, the action on characters by composition with $\sigma^{-1}$
sends the series of $s$ to that of $(\sigma^*)^{-1}(s)$
for a dual isogeny $\sigma^*$ commuting with $F$ by the
discussion following~\cite[Lemma~2.23]{ar201004468}.
Suppose that $\mathbf{L}^*$ is chosen equivariantly for
rational conjugation and the dual diagram and field automorphisms.

It follows that $A$ preserves the $G$-class of $(\mathbf{L},e)$.
Indeed by~\cite[Lemma~2.10, Remark~2.12 and Corollary~2.13]{ar201004468}
the duality of rational Levi classes is given by Weyl group cosets. After
rational conjugation on the two sides it may be assumed that the
Levi subgroups are stable and the restricted isogenies are
dual. Any rational element conjugating $(\sigma^*)^{-1}(s)$ to $s$
for these choices normalises $\mathbf{L}^*$ by equivariance. The corresponding
element of the rational relative Weyl group on the original side
therefore carries the new idempotent to $e$, as in the first
part of the proof of~\cite[Proposition~4.8]{ar201004468}.
For a diagonal automorphism a representative may be chosen in
an $F$-stable maximal torus of $\mathbf{L}$. Indeed Lang's theorem
on this torus gives a representative $x$ with $x^{-1}F(x)$ equal
to any given element of $\Zent(\mathbf{G})$.
It stabilises $\mathbf{L}$ and preserves its rational series,
since its restriction is inner-diagonal on $L$.
Consequently the stabiliser $H$ of $(\mathbf{L},e)$ in $A$ satisfies
\[
                  A=GH,\qquad G\cap H=J.
\]
It suffices to use the maps on geometric points stabilising $(\mathbf{L},e)$
together with their degrees in $A$. Two such maps lifting
the same automorphism of $G$ differ by
a power of $F$, which fixes each rational pair. Indeed their
quotient fixes $\mathbf{G}^F$ pointwise, so this follows from
the argument on simple root coordinates in the proof of
Theorem~\ref{th:isolevi}, which uses only the pinning
and the action on rational points.

If $\mathbf{S}\ne1$, then take $\mathbf{L}^*=\Cent_{\mathbf{G}^*}(\mathbf{S})$.
It is a proper Levi subgroup, contains $B^F$ as well as $B^\circ$,
and is preserved by every automorphism commuting with $F$ and
fixing $s$. In particular $J=L$. For any Levi subgroup
$\mathbf{M}^*$ containing $B^\circ B^F$, its connected centre
centralises $B^\circ$. Since $B^\circ$ contains a maximal torus
of $\mathbf{G}^*$, its centraliser is contained in $B^\circ$.
Thus $\Zent^\circ(\mathbf{M}^*)\le\mathbf{S}$. Taking centralisers
gives $\mathbf{L}^*\le\mathbf{M}^*$.

\begin{lemma}\label{dnew:angle}
Let $\mathbf{G}$ be a connected reductive group with Frobenius
map $F$ over $\mathbb{F}_q$, possibly twisted by a diagram
automorphism, and let $\mathbf{L}$ be an $F$-stable Levi
subgroup with $L=\mathbf{L}^F$. Suppose $p\nmid q$. Then
there is a parabolic subgroup $\mathbf{L}\mathbf{U}$ with the
following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $p$-subgroup $Q$ of $L$ and every map $\sigma$
obtained by composing inner and diagram automorphisms of $\mathbf{G}$ with
powers of the split Frobenius map, such that $\sigma$ commutes with $F$
and preserves $\mathbf{L}$, the Deligne--Lusztig varieties
$Y_{\Cent_{\mathbf{U}}(Q)}^{\Cent_{\mathbf{G}}(Q)}$ and
$Y_{\Cent_{\sigma(\mathbf{U})}(Q)}^{\Cent_{\mathbf{G}}(Q)}$
have the same dimension.
\item Let $b$ be a block of $k\mathbf{G}^F$ in the series of a
rational semisimple $p'$-element $s$ of $\mathbf{G}^*$, and let
$B=\Cent_{\mathbf{G}^*}(s)$. Suppose the dual Levi subgroup
$\mathbf{L}^*$ is minimal among Levi subgroups containing
$B^\circ B^{F^*}$. Then each map in \textup{(i)} fixing $b$ and
$e_s^L$ preserves the corresponding block of $kL$ and the
bimodule homotopy class of the splendid Rickard complex for these blocks.
\end{enumerate}
\end{lemma}

\begin{proof}
On the real cocharacter space of $\Zent^\circ(\mathbf{L})$ let
$u=q^{-1}F_*$. Decompose this space into the real subspaces for
the pairs of eigenvalues $\exp(\pm i\theta)$ of the finite order
operator $u$, in order of increasing $\theta$ in $[0,\pi]$.
On each subspace choose a vector avoiding the kernels of all the
nonzero restrictions of the central weights of
$\mathfrak{g}=\operatorname{Lie}(\mathbf{G})$. Assign to each
nonzero weight the sign on the first vector on which it does
not vanish. These signs define a chamber, by taking successively
small positive perturbations. Choose an integral cocharacter
in it, using rational approximation and rescaling, and take
the resulting parabolic. Its Levi is $\mathbf{L}$.

On the nonzero weights let $u$ act by
$\alpha\mapsto\alpha\circ u^{-1}$. For each orbit let $\theta$
be the first angle for which the weights in this orbit have
nonzero restriction. The fraction of this orbit consisting
of positive weights whose predecessor under $u$ is negative is
$\theta/(2\pi)$. This holds for constant or alternating signs
for $\theta=0,\pi$ respectively. Otherwise write $\theta=2\pi a/b$ in lowest
terms. The values on the chosen vector are of the form
$A\cos(j\theta)+B\sin(j\theta)$, with no term $0$. The orbit
length is a multiple of $b$, and in each period exactly $a$ of
the $b$ equally spaced angles belong to the arc of length $2\pi a/b$ corresponding to this change of sign. Neither end of the arc is among these angles.

For $Q\le L$ a $p$-subgroup, write
$m_\alpha=\dim(\mathfrak{g}_\alpha)^Q$ for a nonzero central
weight $\alpha$. The $q$-semilinear map on $\mathfrak{g}$ from
the rational structure commutes with the action of $Q$ and
carries $\mathfrak{g}_\alpha$ to $\mathfrak{g}_{\alpha\circ u^{-1}}$.
Thus the multiplicities are constant on each orbit. The
dimension of the variety for $Q$ is
\[
 \dim\Cent_{\mathbf{U}}(Q)-
 \dim\Cent_{\mathbf{U}\cap F(\mathbf{U})}(Q)
 =\sum_O |O|m_{\alpha_O}\theta_O/(2\pi),
\]
where $\alpha_O\in O$ and the sum runs over the orbits of
nonzero weights. Indeed the Lang map on $\Cent^\circ_{\mathbf{G}}(Q)$
is surjective with finite fibres. For the local variety its
inverse image of
$\Cent_{\mathbf{U}}(Q)F(\Cent_{\mathbf{U}}(Q))$ is divided by
$\Cent_{\mathbf{U}}(Q)$. Each other contributing component is
a translate by a rational point, by Lang's theorem.
The fixed subgroups in the unipotent groups are
smooth since $|Q|$ is invertible in the defining field. For
connectedness one can filter each radical and the intersection
by the positive integer weights of a defining cocharacter,
using the sum of the two cocharacters for the intersection.
The root subgroups of a given weight give vector group
quotients. The action of $Q$ on each is linear since it is
additive and commutes with the cocharacter acting by a single
positive weight, hence with all scalars. The first cohomology
of $Q$ on each vector group vanishes by averaging. Thus fixed points
lift through each successive quotient, and the fixed subgroups
are connected by induction. Hence the difference counts
precisely the positive weights with
negative predecessor, with the stated multiplicities. For the
description of the local variety see~\cite[Proposition~3.4(e)]{ar151104714}.
Each $\sigma$ in the statement acts on cocharacters,
after division by the positive scalar from the field power,
by a linear map commuting with $u$ and permuting the weights
by duality. It preserves the first angle of nonzero restriction.
Thus for the image of the chamber the same fraction occurs
on each orbit, for the same subgroup $Q$.

In \textup{(ii)}, $B^\circ B^{F^*}$ is the group
denoted by $C(s)$ before \cite[Theorem~2.28]{ar201004468}.
That theorem gives a splendid Rickard equivalence for
the series over the valuation ring. Reducing the two homotopy
equivalences for the tensor products with the inverse gives
the equivalence over $k$. The dimensions agree also at $Q=1$. By
\cite[Lemma~2.23 and Corollary~3.4]{ar201004468} twisting the two
actions by $\sigma$ gives a complex homotopy equivalent to the
original complex without a shift.
The bijection between blocks induced by the equivalence for the series
takes $b$ to a block fixed by every such map fixing $b$ and
$e_s^L$. Multiplying by the two block idempotents gives the
required homotopy equivalence.
\end{proof}

\subsection{A cyclic quotient of the stabiliser by the Levi subgroup}\label{jm:sec}\label{gr:12.6}

The construction in Section~\ref{ja:sec} uses a simple
module fixed up to isomorphism by the stabiliser of its block
in the normaliser of the pair.
Allow all the characters giving the required action on
the Morita bimodule. The action on the relative Weyl group can
be nontrivial, as in the exceptional groups.

Use an action of $A$ on $\widehat G$ lifting the action on
$G=\widehat G/Z$ and inducing the usual inner action over $G$.
If $\widehat G$ is perfect, then two lifts of the same automorphism
differ by a homomorphism to the central kernel, so coincide.
Use the induced action on pairs $(\mathbf{L},e_s^L)$, with
the action over $G$ given by conjugation by representatives in
$\widehat G$. For inner-diagonal, diagram and field automorphisms
use representatives commuting with $F$. Powers of $F$ fix
the rational pairs. Thus
when $s$ determines the dual Levi subgroup equivariantly, the
rational conjugacy class of the pair is preserved by the
stabiliser of the rational class of $s$. The step concerning
the relative Weyl group uses only the first part of the proof
of \cite[Proposition~4.8]{ar201004468}.

\begin{proposition}\label{jm:levi}
Let $\mathbf{G}$ be simple and simply connected, with Frobenius
map $F$ over $\mathbb{F}_q$, possibly twisted by a diagram
automorphism, and let $\widehat G=\mathbf{G}^F$, $Z\le\Zent(\widehat G)$
and $G=\widehat G/Z$. Suppose that $G\lhd A$, $p\nmid q|A:G|$
and $b$ is an $A$-invariant block of $kG$ with abelian defect
group. Assume that the action of $A$ lifts to an action on
$\widehat G$ preserving $Z$ and inducing the usual inner
action over $G$, each lift being a composition
of inner-diagonal, diagram and field automorphisms. Suppose that
$\hat b$ is the block of $k\widehat G$ whose image in $kG$
is $b$, $s$ is a rational semisimple $p'$-element of $\mathbf{G}^*$ associated
with $\hat b$,
$\mathbf{C}=\Cent_{\mathbf{G}^*}(s)$ and $\mathbf{L}^*$ is
an $F^*$-stable proper Levi subgroup containing $\mathbf{C}^\circ$
and normalised by $\mathbf{C}^{F^*}$, with dual Levi subgroup
$\mathbf{L}$, where
\[
  L=\mathbf{L}^F,\qquad
  N^+=\Norm_{\widehat G}(\mathbf{L},e_s^L).
\]
Suppose that $N^+/L$ is cyclic of order prime to $p$ and that
$A$ preserves the rational conjugacy class of the pair
$(\mathbf{L},e_s^L)$, with the action of its stabiliser induced
by lifts of the indicated form commuting with $F$.
Then, to obtain the graded derived equivalence compatible with
the Brauer map for $b$ and $A$, it suffices to obtain one for a
block of $L/Z$ of abelian defect in an extension of index prime
to $p$ inducing on $L/Z$ only automorphisms from the stabiliser
of $(\mathbf{L},e_s^L)$ and inner automorphisms.
\end{proposition}
\begin{proof}
Choose the parabolic subgroup $\mathbf{L}\mathbf{U}$ of
Lemma~\ref{dnew:angle} and write $d=\dim Y_{\mathbf{U}}^{\mathbf{G}}$.
By the argument for~\cite[(7.1)]{ar151104714} and Ruhstorfer~\cite[Assumption~2.25 and
Theorems~2.26--2.27]{ar201004468}, the bimodule
$\mathrm{H}_c^d(Y_{\mathbf{U}}^{\mathbf{G}},k)e_s^L$ extends on the right
to $N^+$, giving a Morita equivalence on the series. Before
extension, this bimodule is independent of the parabolic
subgroup, with $d$ taken separately for each parabolic
subgroup. Thus its isomorphism class is fixed by the stabiliser
of $(\mathbf{L},e_s^L)$ by \cite[Lemma~2.23]{ar201004468}.
The lemma applies also to the bijective morphisms representing
field automorphisms, since they induce equivalences of the
\'etale sites.

More precisely, the extension in~\cite[Assumption~2.25]{ar201004468} includes
simultaneous conjugation by the rational points of the Levi in
a regular embedding. For the cyclic quotient the existence and
the Morita assertion in precisely this generality are also given
by Ruhstorfer~\cite[\S1.5 and Theorem~1.1]{Ruh22}. Reduction to
$k$ commutes with cohomology since the sole cohomology module
is a Morita bimodule, projective over the valuation ring.
Choose one such extension. Only its restriction to $L$ is compared under changes of the
parabolic subgroup.

For any $p$-subgroup $Q\le L$, by~\cite[Proposition~3.4(e)]{ar151104714}
the Brauer construction at $\Delta Q$ can be expressed by the complex for the
local variety multiplied by $\Br_Q(e_s^L)$. By
\cite[Proposition~4.11 and Theorem~4.14]{ar151104714}, every series in this Brauer
image is regular for the connected centralisers since
$\mathbf{C}^\circ\le\mathbf{L}^*$. Thus by Step~1 of the proof of
\cite[Theorem~7.6]{ar151104714} there is concentration in the dimension $d_Q$ of the
local variety, also for disconnected centralisers. This
argument does not require minimality of $\mathbf{L}^*$.
A lift $\sigma$ stabilising the pair carries the
local variety for $Q$ to that for $\sigma(Q)$ with radical
$\sigma(\mathbf{U})$. Apply Lemma~\ref{dnew:angle}\textup{(i)}
at $\sigma(Q)$ to replace $\sigma(\mathbf{U})$ by $\mathbf{U}$
without changing the dimension. Hence $d_{\sigma(Q)}=d_Q$.

Let $c^+$ be the block of $N^+$ corresponding to $\hat b$.
On multiplying the Morita bimodule by $\hat b$ on the left,
the blocks occurring on restriction on the right to $L$ are
exactly those covered by $c^+$, by faithfulness. They form a
single $N^+$-orbit. The stabiliser of $(\mathbf{L},e_s^L)$
permutes these blocks by the invariance before extension.
Choose one such block $e$ and let $N$ be its stabiliser
in $N^+$. Right multiplication by $e$ gives the Fong--Reynolds
correspondent $c=c^+e$ of $N$ and a Morita bimodule $Y$ for
$\hat b,c$. Writing bars for images modulo $Z$, let $T$ be
the stabiliser in $A$ of $(\mathbf{L},e_s^L)$ and $e$.
The orbit just described and the hypothesis on the conjugacy
class of the pair give
\[
 A=GT,\qquad T\cap G=\bar N,\qquad C=N/L=\bar N/\bar L .
\]
In particular the restriction of $Y$ to $\widehat G\times L$
is invariant under $T$. Apply the construction following
Lemma~\ref{ja:angle} with $\widehat G$ in place of $S_0$.
Indeed the reduced complex multiplied by $\hat b$ and $e$ has diagonal
vertices up to conjugacy by~\cite[Corollary~3.8]{ar151104714}. Its translates
on the right by $N$ have the same degrees $d_Q$, since
$\bar N\le T$. In fact a right twist by $n\in N$ sends
the diagonal at $Q$ to a graph conjugate on the left to
the diagonal at $ {}^nQ$. Thus the cohomology map on morphisms between
these translates is an isomorphism by the tensor calculation
in the proof of Lemma~\ref{ja:degrees}, as explained after Lemma~\ref{ja:angle}. Inducing from $L$ to $N$ and splitting
the idempotent for $Y$ gives $X$. Both tensor identities apply,
since $p\nmid|N:L|$ and $Y$ gives the Morita equivalence.
Hence $X$ is a splendid Rickard complex with sole cohomology $Y$.
Its vertices are contained up to conjugacy in $\Delta\hat D$
for a common defect group $\hat D$ of $\hat b,c,e$, by the
argument preceding Lemma~\ref{ja:transfer}.

Let $A_c=\mu_{|C|}(k)$ and let $T_1$ consist of the pairs
$(v,\chi)$, with $v\in T$ and $\chi\colon C\to A_c$ a character,
for which the automorphism of $\widehat G$ induced by $v$ and
the automorphism of $kN$ given by
\[
                       n\longmapsto\chi(nL)\,{}^v n
\]
preserve the isomorphism class of $Y$. The product is
\[
 (v,\chi)(v',\chi')=(vv',\chi''),\qquad
 \chi''(nL)=\chi({}^{v'}nL)\chi'(nL).
\]
Indeed this is composition of the two actions. Thus $T_1$ is
a group. Since $Y$ induces a Morita equivalence of blocks,
its bimodule endomorphism ring is isomorphic to the centre
of $kNc$, which is local. For $v\in T$, the translate of $Y$
by $v$ is therefore indecomposable and, by coprime index,
a summand of the induction of its restriction to $\widehat G\times L$. This restriction
is isomorphic to that of $Y$, whose induction is the direct
sum of the twists of $Y$ by the characters of $C$, since $C$
is cyclic of order prime to $p$. Hence by Krull--Schmidt some
character gives the required isomorphism, even if some twists
are isomorphic. Thus $T_1\to T$ is onto,
with kernel a subgroup of $\Hom(C,A_c)$.

The map $lZ\mapsto(lZ,1)$ embeds $\bar L$ as a normal
subgroup of $T_1$, since the actions of $l$ are inner and
the characters of $C$ are trivial on $L$. Indeed conjugating
$(lZ,1)$ by $(v,\chi)$ gives $({}^v lZ,1)$ by the product formula.
Each pair in
$T_1$ fixes $c$ under the modified action by faithfulness
of $Y$. The complex obtained by this action still has diagonal vertices,
since the character is trivial on $p$-subgroups. Every
$p$-subgroup of $N$ lies in $L$. On restriction to $\widehat G\times L$,
$X$ is a summand up to homotopy of the sum of the translates
considered above, so its Brauer construction at $\Delta Q$ has
cohomology only in degree $d_Q$. The same holds after applying
$(v,\chi)$ since $d_{{}^v Q}=d_Q$. Lemma~\ref{ja:degrees} now
gives an isomorphism in the homotopy category of bimodules for each pair.

As in the proof of Lemma~\ref{ja:transfer}, the central
$p'$-part of $Z$ acts trivially on $c$ and $e$, since its
actions on the two sides of the cohomology of the variety coincide.
For the Sylow $p$-subgroup $Z_p$ of $Z$ take the Brauer
construction at $\Delta Z_p$ and then coinvariants on one
side. The proof there applies to each pair since $\chi$ is
trivial on $Z\le L$. This gives an invariant splendid Rickard
complex $\bar X$ for $b,\bar c$, with common defect group
$D=\hat D Z/Z$, also a defect group of $\bar e$.
It is $D$ that is assumed abelian.

On $P=\bar N\times A_c$ the action of $T_1$ is
\[
          (nZ,a)\longmapsto({}^vnZ,a\chi(nL)).
\]
In particular $\bar L\times1$ is stable and the embedded
$\bar L$ in $T_1$ acts on $P$ by conjugation by the
corresponding elements of $\bar L\times1$.
Thus $\{(l^{-1},l):l\in\bar L\}$ centralises $P$
and is normalised by $T_1$, so is normal in $P\rtimes T_1$,
where $l$ in $P$ denotes $(l,1)$. Let
\[
 \mathcal{A}=(P\rtimes T_1)/\{(l^{-1},l):l\in\bar L\},
 \qquad W=T_1/\bar L,\qquad \Gamma=A/G .
\]
Then $P$ embeds in $\mathcal{A}$ with quotient $W$,
and $W\to\Gamma$ is surjective with $p'$-kernel, since
$T\cap G=\bar N$ and both $C$ and $\ker(T_1\to T)$ have
order prime to $p$.

Let $A_c$ act on the right of $\bar X$ by its inclusion
in $k^\times$ and let $e_{\mathrm{nat}}$ denote the corresponding
idempotent. This gives a splendid Rickard complex for $b$ and
$\bar c\otimes e_{\mathrm{nat}}$, since the one-dimensional
$kA_c$-module is a summand of the regular module. Use
$x\mapsto(x,1)$ for the defect group on the right.
The action of $({}^v nZ,\chi(nL))$ on the right is precisely
that of $\chi(nL){}^v nZ$. Hence $\bar c\otimes e_{\mathrm{nat}}$
is $\mathcal{A}$-invariant. It covers $\bar e$, which is also
$\mathcal{A}$-invariant, and $\bar L$ is normal of $p'$-index
in $\mathcal{A}$. By \cite[Lemma~2.9]{GradedReduction} the assumed
equivalence for $\bar e$ and $\mathcal{A}$ gives one for
$\bar c\otimes e_{\mathrm{nat}}$ and $\mathcal{A}$.

Apply Lemma~\ref{bcnew:leviinput} to $A^*=A\times_\Gamma W$
and $\mathcal{A}$ with grading group $W$. In the degree of
$u=(v,\chi)\in T_1$ take $(v,u\bar L)$ in $A^*$
and the image of $(1,u)$ in $\mathcal{A}$. This pair preserves
the homotopy class by construction, whether or not both elements
normalise $D$. All other pairs of that degree differ by inner
automorphisms on the two sides. Thus the hypothesis holds in
particular for all pairs in the defect normalisers. This gives
the graded derived equivalence compatible with the Brauer map
for $b$ and $A^*$.

Let $K=\ker(A^*\to A)$. This normal $p'$-subgroup centralises
$G$, so $GK=G\times K$. By \cite[Lemma~2.9]{GradedReduction} one may
take the block $b\otimes e_K$ of $GK$ for the trivial
character of $K$, with grading group $\Gamma$. Since every
$p$-subgroup of $GK$ lies in $G$, the required equivalence for
$b$ and $A$ follows by~\cite[Lemma~3.1(iii)]{GradedReduction}.
\end{proof}

\begin{lemma}\label{dnew:two}
Let $G=\mathbf{G}^F$ be simply connected of type $\mathsf{D}_n^\epsilon$ over
$\mathbb{F}_q$, let $A=G\rtimes P$ for a $p'$-group $P$ stabilising
a block $b$ of $kG$ of abelian defect, and let $s$ be a rational
semisimple $p'$-element of $\mathbf{G}^*$ associated with $b$.
Suppose that $p$ is odd, $p\nmid q$ and $\mathbf{L}^*$ is an
$F$-stable Levi subgroup containing $B^\circ$ and normalised
by $B^F$, where $B=\Cent_{\mathbf{G}^*}(s)$. For a dual Levi
subgroup $\mathbf{L}$ with $L=\mathbf{L}^F$ and $e=e_s^L$,
suppose that $A$ preserves the $G$-conjugacy class of $(\mathbf{L},e)$
and that $|\Norm_G(\mathbf{L},e):L|=2$. Then for $b$ and $A$ it suffices to obtain
a graded derived equivalence compatible with the Brauer map
for a block of $L$ with abelian defect group in a $p'$-extension
acting by stabilisers of the pair and inner automorphisms.
\end{lemma}

\begin{proof}
Work on the simply connected group with the lifted action.
The group $B^F$ normalises $\mathbf{L}^*$, which contains
$B^\circ$. Since $J=\Norm_G(\mathbf{L},e)\ne L$, the Levi subgroup is proper.
In Proposition~\ref{jm:levi} take $Z=1$. Then
$N^+/L=J/L$, cyclic of order prime to $p$, and the lifted
actions are induced by inner-diagonal, diagram and field automorphisms
commuting with $F$, as above. Thus the proposition applies.
\end{proof}

\subsection{The remaining semisimple conjugacy classes}\label{gr:12.7}

Assume $\mathbf{S}=1$. Suppose first that the image of $A$
on the Dynkin diagram contains no element of order $3$.
In split rank $4$ conjugate the action, if necessary, so that
this image fixes the node of the natural representation. This
changes the central quotient along with its kernel. Lift $s$
to a semisimple isometry $t$ on the natural orthogonal space,
over the algebraic closure of the defining field. Then
$F(t)=t$ or $-t$, since the kernel of the map from the
special orthogonal to the adjoint group consists of scalars.
Here $F$ on the special orthogonal group induces $F$ on the
adjoint group, since the diagram automorphism defining $F$
fixes the node of the natural representation. Each element above $B$ either centralises $t$ or sends
it to $-t\ne t$.

For a reciprocal pair $P=\{\lambda,\lambda^{-1}\}$ with
$\lambda\ne\pm1$ there is a one-dimensional torus acting by
reciprocal scalars on the two eigenspaces and trivially elsewhere.
It centralises the full centraliser of $t$ and lies in the
connected centre of the connected centraliser. Its image lies
in $\Zent^\circ(B^\circ)$, since the scalar by which a lift
conjugates $t$ is constant on each component of $B$.
If no element above $B^F$ sends $t$ to
$-t\ne t$, then this image is fixed by $B^F$, contrary to
$\mathbf{S}=1$. Otherwise let $g$ be one such element.
All elements sending $t$ to $-t$ act alike on these tori,
and $g^2$ centralises them. If $P\ne-P$, then the map
$x\mapsto xgxg^{-1}$ on the torus for $P$ has one-dimensional
image, since the two factors act on disjoint pairs of
eigenspaces. Its image in the adjoint group is fixed by
$B^F$, again a contradiction. This uses geometric tori,
so no rationality of the individual eigenspaces is needed.

Thus if a reciprocal pair $P$ with $\lambda\ne\pm1$ occurs, then the
characteristic is odd and $P=-P$. Hence $\lambda^2=-1$,
so the only such pair is $\{i,-i\}$ with $i^2=-1$. Since
some element above $B^F$ sends $t$ to $-t$, the eigenspaces
for $1$ and $-1$ have the same dimension. This dimension
is even since $\det t=1$. Write $2a$ for this dimension, possibly $0$, and
$c$ for the dimension of each of the two other eigenspaces.
Thus $2a+c=n$. The torus acting
by reciprocal scalars on the latter pair is $F$-stable and its
image is determined by $s$, independently of the sign of
the lift. The construction commutes with conjugation, diagram
automorphisms fixing the node of the natural representation and field automorphisms, even when they
interchange $i,-i$. Let $\mathbf{L}^*$ be the centraliser
of the image of the torus. It contains $B^\circ$ and is
normalised by $B^F$. Indeed elements centralising $t$
centralise the torus, and those sending $t$ to $-t$ act
by inversion on it. Thus $|J:L|=2$.

Before passage to the adjoint group the centraliser of this
torus is $\mathrm{SO}_{4a}\times\mathrm{GL}_c$, omitting the
first factor if $a=0$. Hence the derived types are $\mathsf{D}_{2a}$
if $a>0$ and $\mathsf{A}_{c-1}$ if $c>1$. The connected centre has
dimension $1$, so the two parabolic subgroups with this Levi
subgroup are interchanged by the nontrivial coset.
Lemma~\ref{dnew:two} applies, including when $a=0$.
This leaves $s=1$ and the case in which the eigenvalues are
$1,-1$ and both occur. In the latter case $F(t)=-t$ is
possible, and then $F$ interchanges the two eigenspaces.

Now suppose the image of $A$ on the Dynkin diagram contains a
cycle of length $3$. Thus $G$ is split of rank $4$, and $p\ge5$
since $p$ is odd and $p\nmid|A:G|$. An invariant central
character is trivial, since in odd characteristic triality
permutes the three nontrivial characters and in even
characteristic the centre is trivial. For $d>2$ the order calculation
preceding Proposition~\ref{dnew:geomtor}, that proposition and
Proposition~\ref{prop:cyclicdef} suffice.
Suppose $d=1,2$. If $s$ lay with its full centraliser in a
proper Levi subgroup, then the connected centre of that Levi
would be positive dimensional and contained in $\mathbf{S}$.
Thus $s$ is quasi-isolated in $\mathbf{G}^*$. The description by
Bonnaf\'e~\cite[Theorems~4.6 and~5.1]{ar0402276} in terms of the
fundamental alcove gives the following
list for odd $q$. The group $C_2^2$ acts regularly on the arms
$0,1,3,4$ and fixes the middle node $2$. The stabiliser must
act transitively on the support of the barycentric coordinates.
Thus a support consisting of arms has size $1$, $2$ or $4$.
The order of $s$ is the size of the support times the
coefficient in the highest root of any node in the support,
with coefficient $1$ for node $0$. Deleting the support gives the
type in the third column, and its stabiliser in $C_2^2$ gives
the last column.
\[
\begin{array}{c|c|c|c}
\text{support}&|s|&[B^\circ,B^\circ]\text{ of type}& B/B^\circ\\ \hline
\text{one arm}&1&\mathsf{D}_4&1\\
\{2\}&2&\mathsf{A}_1^4&C_2^2\\
\text{two arms}&2&\mathsf{A}_3&C_2\\
\text{four arms}&4&\mathsf{A}_1&C_2^2
\end{array}
\]
In even characteristic only the identity remains by
\cite[Example~4.8, p.~2329]{ar0402276}. The classes with support on two
arms correspond to the three partitions of the arms into
pairs. Every field power fixes each of these classes of
involutions, whereas a cycle of length $3$ permutes the three classes
transitively.

In odd characteristic take the following representatives
for the middle node and the four arms, in terms of fundamental
coweights, with $i^2=-1$.
\[
 s_{(2)}=\omega_2^\vee(-1),\qquad
 s_{(4)}=(\omega_1^\vee+\omega_3^\vee+\omega_4^\vee)(i).
\]
Choose the simple root homomorphisms over the prime field so
that the diagram automorphisms permute them. Both elements
are fixed by these automorphisms. Use the split
Frobenius $F_q$ for $s_{(2)}$ and also for $s_{(4)}$ if
$q\equiv1\bmod4$. When $q\equiv-1\bmod4$ use for $s_{(4)}$
$\operatorname{Int}(\dot w_0)F_q$, since $w_0=-1$.
The representative $\dot w_0$ obtained from the corresponding
simple reflection representatives is fixed by the diagram
automorphisms by the braid relations. Hence the corresponding
rational class is diagram invariant also in this case.
Indeed if $x^{-1}F_q(x)=\dot w_0$, then $ {}^x s_{(4)}$ is
$F_q$-fixed, and for each diagram automorphism $\pi$
the element $x\pi(x)^{-1}$ is rational and conjugates
$\pi({}^x s_{(4)})$ to $ {}^x s_{(4)}$.

For either representative the commutator of a lift of an
element of $B$ with a lift of $s$ gives a homomorphism to
the centre of the simply connected cover. The kernel is
$B^\circ$, since the centraliser of the lift of $s$ is connected
and the centre is finite. Thus $B/B^\circ$ maps isomorphically
onto the centre, both groups having order $4$. This is
equivariant for the diagram automorphisms and Frobenius, since different
choices of lifts differ by central elements. Frobenius acts
trivially on the centre, also after the inner twist. By Lang's
theorem the rational classes in the geometric class are
parametrised by $\mathrm{H}^1(F,B/B^\circ)=C_2^2$. The group of diagram automorphisms
fixes the base point and acts as the full symmetric group on
the three remaining points.
An absolute field automorphism preserves the geometric class, since
it sends the given torus element to itself or its inverse
and $w_0=-1$. On rational classes it commutes with the
diagram automorphisms, so it acts trivially since their centraliser
in the symmetric group on four points is trivial. Thus a
cycle of length $3$ fixes only the base point, even in combination
with a field automorphism. This also covers actions for which the
projection onto the diagram group does not split.

For the two base points apply Enguehard~\cite[Theorem~1.4(A), (B.4)
and Proposition~3.1.1(A)]{ar13120106} at the good prime
$p\ge5$ and odd $q$.
The Mackey formula holds in all the $F$-stable connected
reductive subgroups on both sides by
\cite[Theorem~3.9(3)]{ar10034922}, since $q>2$. In a regular
embedding the kernel of the dual map is a connected torus.
Lang's theorem gives a rational lift of $s$, and its
$p'$-part is still a lift of $s$.

The defect group is therefore isomorphic to a defect group
of a unipotent block of $\mathbf{G}(s)^F$ in Enguehard's
notation. Here $\mathbf{G}(s)^\circ$ is dual to $B^\circ$,
and the index of $(\mathbf{G}(s)^\circ)^F$ in $\mathbf{G}(s)^F$
divides $4$. Thus the defect group can be taken to be that of a covered
unipotent block of $(\mathbf{G}(s)^\circ)^F$. This block has
full defect, since the unipotent degrees are powers of $q$,
by central isogeny and the degrees $1,q$ for each split
factor of type $\mathsf{A}_1$. Let $\eta=1$ for $d=1$ and $\eta=-1$
for $d=2$.
For $s_{(2)}$ all four factors of type $\mathsf{A}_1$ are split, giving
$(C_{(q-\eta)_p})^4$. For $s_{(4)}$ the one factor of type
$\mathsf{A}_1$ is split, and on the cocharacters of the central torus
of dimension $3$ Frobenius acts by $q$ or $-q$ according as
$q\equiv1$ or $-1\bmod4$. Indeed the adjustment of the
positive roots by the reflection in the factor of rank $1$
fixes that torus pointwise. The central isogenies used in
these calculations have $2$-power kernel. Indeed the derived
group is a quotient of a product of copies of $\mathrm{SL}_2$,
and its intersection with the connected centre is contained
in the image of the centre of that product. On rational points
the cokernel also has $2$-power order by the cohomology exact
sequence of the central isogeny. Thus for $s_{(4)}$
defect is cyclic unless $q\equiv\eta\bmod4$, in which case the defect group
is again $(C_{(q-\eta)_p})^4$.

In the cyclic case use Proposition~\ref{prop:cyclicdef}.
In the other cases this group of rank $4$ is Sylow, since
$p\nmid |W|$ and the degrees in type $\mathsf{D}_4$ are $2,4,4,6$.
It is therefore conjugate to the $p$-part of the torus for
$w=1$ if $d=1$ or $w=w_0$ if $d=2$. Its centraliser is the
torus by the regularity argument above with finite part $\eta\,\mathrm{id}$.
Proposition~\ref{dnew:geomtor} gives the required graded
derived equivalence compatible with the Brauer map.

\subsection{Defect of maximal rank in the even orthogonal groups}\label{gr:12.8}

\begin{proposition}\label{dnew:top}
Let $n\ge4$, let $p$ be odd with $p\nmid q$, and let $G$ be the
simply connected group of type $\mathsf{D}_n^\epsilon$ or a quotient
by a subgroup of its centre. Write
\[
 d=\operatorname{ord}_p(q),\qquad e=d/(2,d),\qquad
 \eta=\begin{cases}1&d\text{ odd},\\-1&d\text{ even}.\end{cases}
\]
Write $n=me+t$ with $0\le t<e$, except that if $e\mid n$
and $\epsilon\ne\eta^{n/e}$, take $t=e$ and $m=n/e-1$.
Suppose that $b$ has abelian defect group of rank $m\ge2$.
Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{proposition}

\begin{proof}
Let $A$ be an extension as in \eqref{eq:brauercompat}. For a Sylow
$p$-subgroup $R$ of $G$, $A=G\Norm_A(R)$. A complement $P$
to $R$ in $\Norm_A(R)$ has order prime to $p$ and induces the same
outer action as $A$. By Lemma~\ref{lem:change} it suffices to treat
$G\rtimes P$. If $G$ is a proper quotient, then the simply
connected group is the universal cover of the simple quotient
by the multiplier calculation above. Thus the action lifts,
preserving the kernel of the quotient.
The trivial character of this kernel defines an invariant
idempotent. On this summand the quotient map induces isomorphisms
from the graded algebras of the lifted block and its Brauer correspondent to
the corresponding graded algebras for $G$. Indeed the kernel is central of $p'$-order in
the simply connected group, so the inverse image of a defect group
has a unique Sylow $p$-subgroup. The normalisers correspond, and an
element centralising its image centralises this Sylow subgroup by
injectivity on it. Hence these isomorphisms commute with the
Brauer maps. No faithfulness of the central character is needed.
The exceptional multiplier at $D_4(2)$ does not arise, since
the simply connected group then has trivial centre.

Now use $G$ for the simply connected group. Fix a maximal
Brauer pair $(D,f)$ for $b$.

\emph{The rational Levi subgroup.}
On the natural orthogonal space the elementary abelian group
$D[p]=\{x\in D\mid x^p=1\}$ acts faithfully, since the kernel
of the spin isogeny has order prime to $p$. In the weight decomposition for $D[p]$ over an
algebraic closure of $\mathbb{F}_q$ a nonzero
weight occurs with all its multiples by $\langle q,-1\rangle$
over $\mathbb{F}_p$. This $\langle q,-1\rangle$-orbit has size $2e$ and spans one
line of the character space. The subspace corresponding to an orbit of multiplicity $1$
has type $\eta$. Indeed for $d$ odd the orbit consists of
two dual Frobenius orbits, so gives a hyperbolic space. For
$d$ even the $e$-th power of the Frobenius map interchanges the weights of each reciprocal pair. This gives a negative $e$-cycle
on the hyperbolic pairs, hence minus type. Here one can read
the sign by the parity of the interchanges within the pairs,
using the two families of maximal totally singular subspaces,
also in characteristic $2$.

With multiplicity $h$ the sign is $\eta^h$, by the same argument
on weight spaces of dimension $h$ (interchanging two dual
$h$-spaces contributes parity $h$). The orbits of nonzero weights
must span a space of dimension $m$. There is room for exactly
$m$ of them, counting multiplicities, since when $t=e$ one
further orbit would give the wrong sign $\eta^{m+1}$.
Thus the $m$ orbits have independent representatives and
multiplicity $1$, and the remaining $2t$-space
is fixed, of sign $\epsilon\eta^m$ if $t>0$.

The algebraic centraliser $\mathbf{L}$ of $D[p]$ has a torus
on the pairs of nontrivial weights and the orthogonal factor on the
fixed space. Indeed reciprocal pairs give general linear factors,
here of dimension $1$. The special orthogonal condition applies
only on the fixed space, using the Dickson invariant in even
characteristic. The inverse image of this connected group under the
spin isogeny is connected, since its identity component maps onto
it and contains the kernel in a maximal torus. It centralises
$D[p]$ since commutators in the kernel are trivial on this
odd order group. The finite group $L=\mathbf{L}^F$ has a central
Sylow $p$-subgroup
\[
                      C_{(q^e-\eta)_p}^{\,m}.
\]
Indeed if $t\ge2$, then none of the order factors $q^{2i}-1$
for $1\le i<t$ and $q^t-\epsilon\eta^m$ on the fixed space
is divisible by $p$. For $t<e$ this follows from the definition
of $e$, and for $t=e$ from $\epsilon\eta^m=-\eta$ and $p$ odd.
The last factor also treats $t=1$. The central isogenies have
degree a power of $2$. Since $D$ is abelian it is contained in
$L$. Thus $D$ lies in this central Sylow subgroup,
which lies in $\Zent(\mathbf{L})^F$ since it comes from the torus
on the nontrivial weight spaces. It follows that
$\Cent_{\mathbf{G}}(D)=\Cent_{\mathbf{G}}(D[p])=\mathbf{L}$ and
$\Cent_G(D)=L$. The block $f$ of $L$ has defect group $D$ by
maximality, so $D$ contains every normal $p$-subgroup of $L$.
Thus $D$ is the Sylow $p$-subgroup of $L$. By Schur--Zassenhaus,
$L=D\times K$ with $K$ of order prime to $p$.

Choose an $F$-stable maximal torus with these orbits of weights, using an
$F$-stable Borel pair on the fixed space. On the real cocharacter space write the Frobenius map as
$q\omega$. The signed permutation $\omega$ has the cycles just specified,
and on the coordinates of the fixed space is the identity or changes
the last sign. For a primitive complex $d$-th root $\zeta$ a
generic $\zeta$-eigenvector on the coordinates for the nontrivial
weights has all entries nonzero and no two equal up to sign.
Indeed $e$ is least with $\zeta^e=\pm1$ and the
vectors on distinct cycles can be scaled independently. If $t\le1$, then
the centraliser is a torus. Apply Lemma~\ref{reg:torus},
taking the remaining coordinate $0$ if necessary. No root of
type $\mathsf{D}_n$ vanishes on this vector. This includes $e=1$.
Here every automorphism of $G$ in the lifted action is
induced by an isogeny commuting with $F$ and bijective on
geometric points, by the field, diagram and inner-diagonal
description. This includes triality for the split group of type $\mathsf{D}_4$.

\emph{Changing the parabolic subgroup.}
Suppose now that $t\ge2$, so $d>2$ and $n\ge6$. In a reference based
root system let $I$ be the set of simple roots of the final
subsystem of type $\mathsf{D}_t$ and let $\delta$ be the diagram automorphism
defining the twist, acting trivially or changing the last
sign. Use the Lang equation to choose a conjugate of $\mathbf{L}$ for which the Frobenius map acts by $q\omega$ with
$\omega=c\delta$, $cI=I$, where $c$ acts on the last $t$
coordinates by at most the last sign change. Thus the finite
Levi subgroup corresponding to $I$ has Frobenius map $\dot c F$ (conjugation
by $\dot c$ after $F$). This choice follows also by taking the
given signed permutation on the pairs of nontrivial weights and correcting
its parity on the fixed space. Use the notation
\[
       N_I=\{x\in W\mid xI=I\},\qquad
       V=\ker(\omega+\omega^{-1}-\zeta-\zeta^{-1})
                                \cap I^\perp .
\]
The group $N_I$ acts as the full group of signed permutations on the
coordinates for the nontrivial weights, with the parity
correction on the fixed space just described. Indeed $I$
spans the last $t$ coordinates and among signed permutations
on these coordinates only the identity and the last sign change
preserve $I$, also for $t=2$. The roots outside the Levi cut
out on $I^\perp$ the coordinate hyperplanes and those of
equality up to sign. Thus $N_I$ acts simply transitively on the
chambers of this arrangement.

Choose $\rho\in V$ by taking a generic real part as in
Lemma~\ref{reg:torus}, and use the positive chamber containing
it in this arrangement, changing coordinates by $N_I$.
Thus $\rho$ lies precisely on the walls corresponding to $I$ in the closed
chamber defined by the chosen simple roots. Use the corresponding parabolic with
unipotent radical $\mathbf{U}$ and write
\[
 Y=\{g\mathbf{U}\mid g^{-1}F(g)\in\mathbf{U} F(\mathbf{U})\},
 \qquad C=R\Gamma_c(Y,k).
\]
Here $\mathbf{L}$ and $\mathbf{U}$ are in the original group with
Frobenius $F$. Any two open chambers meeting $V$ give
$(G,L)$-linear homotopy equivalences between the complexes of direct summands of permutation modules representing the cohomology with compact support
of the two covers. Indeed the crossing argument of
Lemma~\ref{reg:torus} applies on $I^\perp$, restricting the
hyperplanes further to $V$. No such hyperplane contains $V$,
and none of the resulting hyperplanes in $V$ is $\omega$-stable
since $\omega$ has no real eigenvalue there. At a generic crossing
the longest element $y$ of the parabolic subgroup of the group of signed permutations
generated by the reflections in the crossed walls
has as inversions in the root system of type $\mathsf{D}_n$ exactly the
positive roots outside the Levi vanishing at the crossing
in the current coordinates. This follows by comparing signs on the
two consecutive chambers, since $y$ preserves $I$.
Write $x$ for the element of $N_I$ taking the initial chamber to
the first of these two and set $u=x^{-1}c\delta(x)$. With the
orientation of the crossing in Lemma~\ref{reg:torus}, the
inversions of $y$ are left inversions of $u$, and their
$\delta$-images are right inversions of $y^{-1}u\delta(y)$.
Thus $u=yv$ and $y^{-1}u\delta(y)=v\delta(y)$ are both length
additive in $W$. Both factors preserve $I$. By Digne and
Michel~\cite[Definition~7.21 and Lemma~7.22]{ar11104863}, cyclic conjugation
induces an equivalence of \'etale sites on the covers, with right
action twisted by conjugation by $\dot y^{-1}$. As in
Lemma~\ref{reg:torus}, use Lang's theorem on the reference torus
to arrange $h^{-1}F(h)=\dot y\dot v$ for $h$ taking the reference
pair to the one for the first chamber. Then
$(h\dot y)^{-1}F(h\dot y)=\dot v F(\dot y)$.
The change from $h$ to $h\dot y$ thus cancels the right twist on the
whole Levi. This gives the asserted homotopy equivalence without shift
by the argument of Section~\ref{sm:apply}.

Here $\Norm_G(D)/L=\Cent_{N_I}(\omega)$ by the algebraic
centraliser, the characteristic property of $D$ in $L$, and
Lang's theorem in $\mathbf{L}$. For an automorphism in the
lifted action preserving $D$, the isogeny described in the
torus case preserves $\mathbf{L}$. The induced map
on the real cocharacter space $I^\perp$ of the connected centre
commutes with $\omega$, hence preserves $V$. As in
Lemma~\ref{reg:torus}, this gives chain maps on the full complex,
simultaneously semilinear for these automorphisms on $G$ and $L$,
and also $G$-linear chain maps with right action twisted by
elements of $\Norm_G(D)$.
These maps are invertible up to homotopy. For a
primitive idempotent $j$ in $kKf$ use $Cj$ and correct a
semilinear isomorphism preserving $f$ by a unit of the matrix algebra to
conjugate the image of the idempotent back to $j$.

The terms and the fixed point sets for graphs of injections are as in
Section~\ref{sm:apply}. In detail, the left point stabilisers
are $r$-groups and the right point stabilisers are trivial. A fixed coset
for the graph of an injection $D\to G$ has a representative $g$ inducing
that injection, by conjugating away the cocycle in $\mathbf{U}$
using coprimality. Thus $g^{-1}F(g)$ belongs to
$\mathbf{L}\cap\mathbf{U} F(\mathbf{U})=1$, the intersection
being trivial since the parabolics have common Levi. Indeed
for $\mathbf{P}=\mathbf{L}\mathbf{U}$, $F(\mathbf{U})\cap\mathbf{P}\subseteq\mathbf{U}$ by the root
decomposition. Consequently the injection is $G$-conjugate
to inclusion and the fixed set at inclusion is $L$.
Rickard~\cite[Theorems~3.2 and~4.2]{Rick94} gives
the required direct summands of permutation modules and the formula for the fixed points.
For a point stabiliser in $G\times D$, a Sylow $p$-subgroup meets each factor trivially. The trivial module of the stabiliser splits off the module induced from this Sylow subgroup, so it suffices to use summands of permutation modules on sets free on both sides. For the fixed point formula restrict to $L\times L$ at $\Delta D$ and
extend scalars from $\mathbb{F}_p$. Since $j$ centralises $D$,
the Brauer construction of $Cj$ at $\Delta D$ is $kLj$ in
degree $0$.

\emph{A filtration.}
Let $V_a$ be the complex of cohomology with compact support
of the Deligne--Lusztig cover for a Borel subgroup of $\mathbf{L}$
at $a\in W_I$, with representative in the derived group.
Write $\mathcal{R}$ for induction by $C$ and $X=kLj$.
Apply Corollary~\ref{cor:mixmaximal}\textup{(i), (ii)} with
$W_H=W$, $W_0=W_I$, $v=c$, $b=a$ and $M=L$. Thus the operator
$v\delta$ there is $\omega$ and $X$ is projective over $kL$.
The vector $\rho$ lies in the open face of type $I$ and satisfies
$(\omega+\omega^{-1})\rho=(\zeta+\zeta^{-1})\rho$.

To check maximality, note that the complex eigenspace
\[
 V_\zeta=(\mathbb{C}^n)^{W_I}\cap\ker(\omega-\zeta)
\]
has dimension $m$ by the $m$ cycles of length $e$ and sign $\eta$.
Each cycle of a signed permutation contributes at most one
dimension to the $\zeta$-eigenspace and can do so only if
its length is at least $e$. For $t<e$ this proves maximality.
For $t=e$, dimension $m+1$ would require $m+1$ cycles of length
$e$ and sign $\eta$, contrary to $\epsilon\ne\eta^{m+1}$.

The shortest representatives in $\Norm_W(V_\zeta)/W_I$ form
$\Cent_{N_I}(\omega)$. In fact they preserve $I$ and satisfy
$zc=c\delta(z)$ by the proof of the corollary. Conversely any
such $z\in N_I$ preserves $V_\zeta$ and is shortest in $zW_I$.
Consequently the successive quotients for
$\operatorname{RHom}_G(\mathcal{R} X,\mathcal{R} V_a)$ are
\[
 \operatorname{RHom}_L(X,V_{z^{-1}az})
 \hs \operatorname{RHom}_L(X,{}^{n_z^{-1}}V_a)
 \qquad(z\in\Cent_{N_I}(\omega)).
\]
Here $n_z$ is a rational lift in $\Norm_G(D)$ preserving the
reference Borel pair in the Levi subgroup, which exists by
Lang's theorem on the torus.

\emph{The orbit of the block $f$.}
It is important that $f$ need not be fixed by the entire
normaliser. Let $E=\Norm_G(D,f)/L$. Write $X_g=kLj_g$ for
the indecomposable projective module corresponding to a block $g$ of $K$, using $j_f=j$, and let
$m_g$ be its total multiplicity in $V_a$, ignoring shifts.
To see the splitting of $V_a$ as a sum of shifts of these modules,
project each point of the cover to its image in the torus
$\mathbf{L}/[\mathbf{L},\mathbf{L}]$. This image is rational since the
representative of $a$ belongs to the derived group. Project further
to the $p$-part of the rational points of the torus. This map on $L$
restricts to an isomorphism on $D$ by Lang's theorem and
$p\nmid |[\mathbf{L},\mathbf{L}]^F|$. Translation by $D$ therefore
gives an isomorphism from $V_a$ to the tensor product of the
regular $kD$-module and the complex on the
fibre over $1$, as in the proof of~\eqref{ee:mixed}. The latter
complex splits since $p\nmid |K|$.
Choose $a$ so that $m_f>0$. Indeed, lift the irreducible
character of $K$ in $f$ to characteristic $0$ and extend
trivially on $D$. By Deligne and Lusztig~\cite[Corollary~7.7]{DL76},
it has nonzero scalar product with a virtual character obtained by Deligne--Lusztig induction from a torus, hence
occurs in the cohomology of a full cover. Project the integral
complex onto the lift of $f$. Its reduction is nonzero by Nakayama's
lemma applied to its highest nonzero cohomology group, so $m_f>0$.

Write $\mathcal{O}$ for the orbit of $f$ under $\Norm_G(D)$.
The following argument bounds the total cohomology dimension of
$\operatorname{RHom}_G(\mathcal{R} X,\mathcal{R} V_a)$. For each
$z\in\Cent_{N_I}(\omega)$ the corresponding contribution is $|D|m_{\,{}^{n_z}f}$ since
$\End_L(X)\simeq kD$ and distinct blocks are orthogonal. The sum is
\[
        |D|\sum_{z\in\Cent_{N_I}(\omega)}m_{\,{}^{n_z}f}
                =|D||E|\sum_{g\in\mathcal{O}}m_g .
\]
On the other hand, for $g\in\mathcal{O}$ the maps with twisted right action constructed
above give $\mathcal{R} X_g\simeq\mathcal{R} X$ as complexes of
left modules. Thus the second argument contains a direct sum of
$\sum_{g\in\mathcal{O}}m_g$ shifts of $\mathcal{R} X$.
The trace and socle argument in the proof of
Lemma~\ref{sm:toruscompat} gives
at least $|D||E|$ independent endomorphisms in degree $0$ of
$\mathcal{R} X$ using the semilinear maps. Indeed multiplication
by the socle generator $\sum_{d\in D}d$ of $kD$ gives independent
classes by the trace pairing with the inverse maps, before
using the dimension of the endomorphism algebra. Since $\sum_{g\in\mathcal{O}}m_g>0$,
the bound forces equality and vanishing in every other degree for
the endomorphism complex. The lemma now gives a graded derived
equivalence compatible with the Brauer map,
as claimed.
\end{proof}

\subsection{Blocks with \texorpdfstring{$s^2=1$ when $p\mid q-1$}{s squared equal to 1 when p divides q-1}}\label{gr:12.9}

\begin{proposition}\label{dnew:linear}
Let $p$ be an odd prime dividing $q-1$ and let $G$ be the simply
connected group of type $\mathsf{D}_n^\epsilon$ or a quotient by a subgroup
of its centre. Suppose that $b$ has abelian defect group
and that the semisimple $p'$-element associated with its lift to
the simply connected group has order dividing $2$. Then $b$
satisfies~\eqref{eq:brauercompat}.
\end{proposition}

\begin{proof}
As in Proposition~\ref{dnew:top} it suffices to work on the
simply connected group. Let $(D,f)$ be a maximal
pair and write $\mathbf{L}=\Cent_{\mathbf{G}}(D)$, $L=\mathbf{L}^F$.
For $D=1$ the identity equivalence suffices. Suppose $D\ne1$. The reciprocal weight pairs on the
orthogonal space give general linear factors and the fixed
space gives a special orthogonal factor. The inverse image in the
spin group is connected and centralises $D$, as in
Proposition~\ref{dnew:top}. It is a Levi subgroup, by taking
the centraliser of independent reciprocal scalars on the
pairs. Each nontrivial weight of $D$ has $p$-power order,
and $q\equiv1\bmod p$. Thus Frobenius orbits on nontrivial
weights have sizes $l$ that are powers of $p$, and the inverse
orbit is distinct. The rational general linear factors on the
orthogonal space therefore have the form
$\mathrm{GL}_a(Q)$, $Q=q^l$. The derived group of $\mathbf{L}$
is simply connected. Its rational points are a product of the
corresponding $\mathrm{SL}_a(Q)$ and the possibly trivial
spin group on the fixed space, with the orthogonal
factor in dimension $2$ regarded as a torus.

\emph{Cuspidality.}
Since $f$ has central defect group $D$ in $L$,
$D=\Zent(\mathbf{L})^F_p=\Zent(L)_p$. By Hiss's theorem in
\cite[Theorem~9.12(ii)]{CE04} choose
$\lambda\in\mathrm{Irr}(L,f)$ in an ordinary series associated
with a semisimple $p'$-element. Since $\Br_D(b)f=f$, by
Bonnaf\'e--Dat--Rouquier~\cite[Proposition~4.11 and Theorem~4.14]{ar151104714},
this series maps to the series of $b$. To see the effect on a
torus and its character, take successive centralisers of generators
of $D$. These centralisers are connected Levi subgroups by the same
weight calculation as above. The successive Brauer maps on $b$
give $\Br_D(b)$ since at each step one projects onto the terms centralising
the next generator. At every step a maximal torus of $\mathbf{L}$ remains
maximal and contains that generator, so the torus and its character
are unchanged in the map on series. Hence the semisimple element
belongs to the geometric class of the element associated with $b$
in the dual group. In particular it has
order dividing $2$. Thus $\lambda$ is trivial on $D$. Indeed the
character of a torus defining its series has order dividing $2$ and
gives its central character by
restriction. The resulting ordinary representation of $L/D$
has defect $0$ and admits a projective integral lattice.

For a proper rational parabolic subgroup of $\mathbf{L}$ with an
$F$-stable Levi subgroup $\mathbf{M}$, $D<\Zent(\mathbf{M})^F_p$.
On a general linear factor the smaller Levi subgroup has independent
scalars on at least two summands. On the orthogonal factor the
parabolic subgroup introduces at least one new split torus in the
centre of the Levi subgroup. These calculations are unaffected
by a central isogeny of degree a power of $2$. Lemma~\ref{bcs:cuspidal}
therefore gives Harish-Chandra cuspidality of both
$X=kLj$, for a primitive idempotent $j$ of $kLf$, and
$\lambda$. No direct product decomposition of $L$ is needed.

\emph{Restriction to the special linear groups.}
Each constituent of $\lambda$ on $\mathrm{SL}_a(Q)$ is
cuspidal, since a unipotent radical in this factor comes from
a rational parabolic of $\mathbf{L}$ acting only there. Moreover
the geometric semisimple class of the constituent in
$\mathrm{PGL}_a$ has order dividing $2$.

To see this, consider restriction to the derived group. For a connected
reductive group $\mathbf{H}$ with simply connected derived group write $H=\mathbf{H}^F$ and
$H_1=[\mathbf{H},\mathbf{H}]^F$. A Deligne--Lusztig character of
$H$ obtained from a maximal torus restricts on $H_1$ to the
Deligne--Lusztig character obtained by restricting the character of the torus.
Indeed choose the Weyl group representative in the derived group.
The fibre of the full cover over $1$ in the torus $\mathbf{H}/[\mathbf{H},\mathbf{H}]$
is the corresponding cover for the derived group. The rational points of the
inducing torus act transitively on the fibres by Lang's theorem on its intersection with the derived
group. That intersection is a maximal torus of the derived
group. For an irreducible constituent of a restriction one can
choose a Deligne--Lusztig character of $H_1$ in which it occurs with nonzero
coefficient by Deligne and Lusztig~\cite[Corollary~7.7]{DL76}.
All its $H$-conjugates have that same coefficient since
$H=H_1T$ for the corresponding maximal torus $T$ of $H$
and conjugation by $T$ preserves this Deligne--Lusztig character.
Extend the character of $T\cap H_1$ to $T$ and let $R$ be the resulting
Deligne--Lusztig character of $H$. For the original character $\mu$ of $H$,
\[
 \langle R|_{H_1},\mu|_{H_1}\rangle=
 \sum_{\xi\in\mathrm{Irr}(H/H_1)}\langle R,\mu\xi\rangle\ne0
\]
by the restriction formula and Clifford theory. Such twists
only multiply the corresponding semisimple element by a
central element, by~\cite[(8.19) and Proposition~8.26]{CE04}. By duality of tori and the disjointness of
geometric series the semisimple class for the derived group is therefore
the image of the original one. Indeed the dual homomorphism
to the dual of the derived group kills the centre, since that
dual group is adjoint. Apply this to $\mathbf{L}$
and to $\mathrm{GL}_a$ over $\mathbb{F}_Q$, using in both cases
the class for the same constituent on $\mathrm{SL}_a(Q)$.
For a cycle of factors permuted by Frobenius one reads the
class on a single factor with the power of Frobenius fixing it.

Consequently the dual semisimple element for an irreducible
character of $\mathrm{GL}_a(Q)$ lying above the constituent has
all eigenvalue ratios in $\{1,-1\}$. Such a character is cuspidal
because restriction to the special linear group gives just
conjugates of the specified constituent and the radicals agree.
In the dual centraliser take the product of the diagonal tori
in its factors $\mathrm{GL}_m(Q^d)$, one for each eigenvalue
orbit of size $d$ and multiplicity $m$. Every unipotent character
of each factor occurs in induction from the split torus over $\mathbb{F}_{Q^d}$ by
Digne and Michel~\cite[Lemma~11.7.1 and Theorem~11.7.2]{DM20},
since the coefficient at the identity of the Weyl group is
the degree of the corresponding irreducible character.
The centre of the algebraic general linear group is connected,
so by Cabanes and Enguehard~\cite[Theorem~15.8]{CE04}, the corresponding
Deligne--Lusztig character of $\mathrm{GL}_a(Q)$ has nonzero scalar product
with the cuspidal character lying above the constituent. This torus lies in a rational Levi subgroup
with $m$ blocks of size $d$ for each orbit. If there were
several orbits or any multiplicity greater than $1$, transitivity
through this proper rational Levi would contradict cuspidality.
Thus the eigenvalues form a single orbit of $a$ distinct elements
and $a\le2$. For $a=2$ the field has odd characteristic and the eigenvalues
are $z,-z$ with $z^Q=-z$.
The ratio of two choices of $z$ lies in $\mathbb{F}_Q^\times$.
The centraliser is a torus and its series has just one character,
so the characters for the different choices differ by multiplication by linear characters factoring through the determinant.
Their restrictions to $\mathrm{SL}_2(Q)$ have at most two
distinct constituents, since $\mathrm{SL}_2(Q)$ together with
the scalars generates a subgroup of index $2$ in $\mathrm{GL}_2(Q)$.

\emph{The lengths of the orbits.}
Suppose $l>1$ for one Frobenius orbit of pairs of weights. In the natural orthogonal group
rotate its $l$ factors by the $q$-Frobenius on the extension
field, with contragredient action on the dual space. This is
an isometry of order $l$, preserving the other factors
pointwise. Its unique lift $n$ of odd order to the spin group is rational,
since Frobenius preserves its image and its order and the kernel
has order at most $2$ on geometric points. It normalises $D$
and acts nontrivially there by permuting distinct $D$-weights.
The claim is that it fixes $f$.

Write $\mathbf{Z}=\Zent^\circ(\mathbf{L})$, $\mathbf{H}=[\mathbf{L},\mathbf{L}]$
and $L_0=\mathbf{Z}^F\mathbf{H}^F$. Each constituent of
$\lambda|_{L_0}$ is fixed by $n$. Indeed its character on
$\mathbf{Z}^F$ has order dividing $2$. On the character group
of $\mathbf{Z}^F$, $n$ fixes every element of order $2$. Indeed
the spin isogeny maps $\mathbf{Z}$ onto the product of the
scalar tori and a possible torus on a fixed plane. On the
subtorus $(n-1)\mathbf{Z}$ the Frobenius map is the $q$-power
map composed with $n$ or $n^{-1}$. This equality of maps can
be checked after the isogeny, since the subtorus is connected
and supported on this orbit. Thus $n$ acts trivially
on the $2$-part of its rational points, since its order is odd
and a power map on a finite abelian $2$-group has $2$-power
order if it is an automorphism. Thus $(n-1)^2=0$ on the
$2$-part of $\mathbf{Z}^F$. Since $n^l=1$,
$l(n-1)=0$ there and hence $n-1=0$ as $l$ is odd.
For even $q$ this part is
trivial. On $\mathbf{H}^F$ only the possible $\mathrm{SL}_2(Q)$
factor on this orbit is affected. The action there permutes
its at most two constituents just described, since raising $z$ to the $q$-th
power preserves the relation $z^Q=-z$.
Its odd order forces each constituent to be fixed.

Also $L/L_0$ is an abelian $2$-group, since
$\mathbf{Z}\cap\mathbf{H}$ is now a $2$-group, by $a\le2$
and the order of the centre of the spin group. Indeed the map
$\mathbf{Z}\times\mathbf{H}\to\mathbf{L}$ is a central isogeny
with kernel of order a power of $2$, and the cokernel on
rational points embeds in the first cohomology of $F$ on
this kernel. By Lang's theorem $L/L_0$ is a quotient
of $(\mathbf{L}/\mathbf{H})^F$. The preceding argument on
$(n-1)\mathbf{Z}$ applies also to its image in
$\mathbf{L}/\mathbf{H}$, so $n$ acts trivially on $L/L_0$.
By Clifford theory
$\lambda^n=\lambda\xi$ for a linear character $\xi$ of this
quotient. Hence $\lambda=\lambda^{n^l}=\lambda\xi^l$. Since
$\xi$ has $2$-power order and $l$ is odd, $\xi^l$ generates
$\langle\xi\rangle$, and $\lambda^n=\lambda$. Thus $n$ fixes $f$ and induces a nontrivial automorphism of $D$ of $p$-power order. This contradicts
the $p'$-order of $\Norm_G(D,f)/L$, proving $l=1$ for every
orbit of pairs of weights.

\emph{Harish-Chandra induction.}
It follows that $\mathbf{L}$ is a Levi subgroup of a rational parabolic subgroup $\mathbf{P}=\mathbf{L}\mathbf{U}$. Indeed, choose one weight space from each rational reciprocal pair and form the flag of their successive direct sums.
Any automorphism stabilising $(D,f)$ is induced by an isogeny
as in Proposition~\ref{dnew:top} and preserves $\mathbf{L}$.
For two rational parabolic subgroups with this Levi subgroup
and with radicals $U,V$ on rational points,
\[
                k[G/U]\simeq k[G/V]
\]
as $(G,L)$-bimodules by Howlett and
Lehrer~\cite[Theorem~1.1]{HowlettLehrer94} (see also~\cite[Theorem~3.10]{CE04}). Indeed $r$ is invertible in $k$
and averaging over each radical gives an isomorphism from the
permutation module to the corresponding left ideal of $kG$.

Now take $C=k[G/U]j$. An automorphism stabilising $(D,f)$ gives the
simultaneous semilinear map to the corresponding parabolic,
followed by the above isomorphism and correction of the
primitive idempotent by a unit of $kLf$. Similarly right
multiplication by $n^{-1}$ for $n\in\Norm_G(D,f)$, followed
by these corrections, gives a map with right action twisted by conjugation by $n$.
The fixed cosets at $\Delta D$ are $L$, and the only
injections giving fixed points are conjugates of inclusion,
as in Proposition~\ref{dnew:top}. The actions of $G$ and $D$
on $G/U$ have point stabilisers of order prime to $p$, so the
terms have the required form by the same splitting of induction.
By the decomposition into double cosets of $\mathbf{P}^F$
and cuspidality of $X$,
\[
 \dim\End_{kG}(C)=
 \sum_{n\in\Norm_G(\mathbf{L})/L}
             \dim\Hom_L(X,{}^n X)
          =|\Norm_G(D,f)/L|\,|D|.
\]
Indeed choose an $F$-stable maximal torus of $\mathbf{L}$ in an $F$-stable Borel subgroup of $\mathbf{L}$.
By the rational Bruhat decomposition each double coset has a representative normalising this torus. The
intersection of the first Levi with the conjugate parabolic
is parabolic in that Levi, with unipotent radical its
intersection with the conjugate radical. If this parabolic
is the whole first Levi, then the root subsystem of that Levi
lies in the root subsystem of the conjugate Levi, by considering
each root and its negative. The two subsystems have the same
size, so the representative normalises the Levi. Thus every
term outside the normaliser vanishes by cuspidality.
Here $\Norm_G(\mathbf{L})=\Norm_G(D)$ since $D=\Zent(L)_p$ and $\mathbf{L}=\Cent_{\mathbf{G}}(D)$.
The surviving terms use isomorphic indecomposable projective modules or distinct blocks,
and $\End_L(X)=kD$. Indeed $j(kL)j$ is projective over $kD$,
being a direct summand of $kL$ since $D$ is central in $L$.
Reduction modulo the augmentation ideal of $kD$ gives the
corner for the image of $j$ in the quotient block of defect $0$. This image
is primitive, so the corner has dimension $1$. By Nakayama's lemma $j$ generates the corner over
$kD$. As $kD$ is local and the corner is projective, $j$ is a basis. The module $C$
is projective on the left.
Lemma~\ref{sm:toruscompat} now applies, and descent is as
in Proposition~\ref{dnew:top}.
\end{proof}

\subsection{Unipotent blocks and diagonal automorphisms}\label{gr:12.10}

Assume that $p$ is odd and $p\nmid q$. This subsection reduces the remaining problem for unipotent blocks to the
adjoint group with the field and diagram automorphisms.
Write $S$ for the finite simple quotient and
$H=(\mathbf{G}_{\mathrm{ad}})^F$ for the group generated by inner and diagonal automorphisms of $S$.
Then $S\trianglelefteq H$ and $H/S$ is abelian, possibly noncyclic, of order
dividing $4$. Write $\Pi$ for the group generated on rational points by the absolute field automorphism
and the diagram automorphisms preserving the pinning and commuting with $F$. For the twisted
group $F_r^f$ acts as the inverse of the twisting diagram automorphism. Thus $\Aut(S)=H\rtimes\Pi$.

\begin{lemma}\label{dnew:free}
Let $p$ be odd with $p\nmid q$. Let $b_S$ be a unipotent block of $S$, $P$ a $p'$-subgroup of
$\Aut(S)_{b_S}$ and $P_0$ its image in $\Pi$. Then there is
a unique unipotent block $c$ of $H$ covering $b_S$. This block
is fixed by $P_0$, and a graded derived equivalence compatible
with the Brauer map for $c$ on $H\rtimes P_0$ implies such an
equivalence for $b_S$ on $S\rtimes P$.
\end{lemma}

\begin{proof}
Unipotent characters restrict bijectively under a central
isogeny by Deligne and Lusztig~\cite[Proposition~7.10]{DL76}
and Cabanes and Enguehard~\cite[Proposition~15.9]{CE04}.
By~\cite[(8.19) and Proposition~8.26]{CE04} the characters of $H/S$
correspond to the rational central elements of the dual simply
connected group and twisting multiplies the dual semisimple element by the
corresponding central element. A block in the series for $1$
contains a unipotent character by Hiss's theorem
in~\cite[Theorem~9.12(ii)]{CE04}, applied on the simply
connected group. Thus an ordinary unipotent character in $b_S$
gives a covering unipotent block $c$. All
these central elements have $p'$-order. By the separation of the
modular series~\cite[Theorem~9.12(i)]{CE04}, the twists $\chi c$ for
$\chi\in\Hom(H/S,k^\times)$ are distinct and only $c$ is
unipotent.

The sum of the twists lies in $kS$, by the character sum.
Multiplication by $c$ gives an isomorphism from the corresponding summand of $kS$ onto $kHc$. Indeed projecting a vector of $kHc$ to its
$S$-component and multiplying by $|H:S|$ gives the sum of
its twists, which recovers the vector on multiplication by
$c$. Injectivity follows by twisting a zero product and
summing. Thus the sum is a block, necessarily $b_S$, and
the asserted uniqueness follows. Conjugation by $P$ therefore
fixes $c$, since it preserves unipotence. Its projection
$P_0$ then fixes $c$ as the two actions differ by inner
automorphisms of $H$. Every $p$-subgroup $Q$ of $H$
lies in $S$. The images of the twists under $\Br_Q$ are
orthogonal idempotents and are either all $0$ or all nonzero,
since twisting commutes with $\Br_Q$. Hence the two blocks have
the same defect groups. Let $D$ be one of them. Then
$H=S\Norm_H(D)$ by conjugacy of defect groups in $S$. Hence the
characters of $H/S$ restrict to all the linear characters of
$\Norm_H(D)/\Norm_S(D)$. Taking $\Br_D$ of the sum shows that
multiplication by $c'=\Br_D(c)$ gives an isomorphism between
the two normaliser blocks. Indeed twisting commutes with $\Br_D$,
and the local twists are distinct by Brauer's first main theorem.

Now map $S\rtimes P$ to $H\rtimes P_0$ by multiplication
using $P\le H\rtimes P_0$. On each homogeneous component separately follow
this map by multiplication by $c$, and do the same on the
normalisers with $c'$. These are bijections onto the components
of the degrees in $P_0$, by the isomorphisms in degree $1$
and multiplication by normalising representatives. They
intertwine multiplication, since $c,c'$ are invariant under
the respective groups. They also intertwine the Brauer maps on the centralisers, by
$\Br_D(xc)=\Br_D(x)c'$ for $D$-fixed $x$. Here the group
map is injective on each coset and preserves the action on $D$
of the normalising representative, so the Brauer map can be computed in that coset. Keep a separate copy of each component
for every degree of $P$ over its degree in $P_0$. Applying the change of grading group along
$P\to P_0$ as in Lemma~\ref{lem:change} proves the claim.
\end{proof}

Unipotent blocks on the spin group have trivial central
character since the ordinary unipotent characters factor through $S$
and the centre has $p'$-order. Thus the quotient map induces an isomorphism
from each such block to a block of $S$, and likewise for the Brauer
correspondents. As in Proposition~\ref{dnew:top}, these are graded
isomorphisms for the corresponding split extensions and commute
with the Brauer map. The action on any intermediate quotient induces
an action on $S$ with the same kernel by perfectness. If the group
acting is larger than its image in $\Aut(S)$, change the grading group
along the map to this image as in Lemma~\ref{lem:change}. Thus an equivalence
for $S$ also gives one for the intermediate quotient.

\subsection{Unipotent blocks when \texorpdfstring{$p\mid q+1$}{p divides q+1}}\label{gr:12.11}

\begin{proposition}\label{dnew:quadratic}
Let $p$ be an odd prime dividing $q+1$ and let $G$ be the simply connected group of type $\mathsf{D}_n^\epsilon$ or a quotient by a subgroup of its centre. Then every unipotent block of $kG$ with abelian defect group satisfies~\eqref{eq:brauercompat}.
\end{proposition}

\begin{proof}
Use the group $H$ of Lemma~\ref{dnew:free}
and write $V=\mathrm{SO}_{2n}^{\epsilon}(q)$. The image of $V$
in $H$ contains $S$. The proof of Lemma~\ref{dnew:free} applies
to this intermediate image, using the characters of $H$ trivial
on it. The central
kernel of $V$ is of order prime to $p$ and the unipotent blocks
are trivial on it. This gives isomorphisms on the unipotent
blocks and on their normaliser blocks, with common defect groups.
They commute with the absolute field automorphism and the graph automorphism interchanging the two end nodes while fixing the vector node. Likewise
the simply connected group and $H$ are related via $S$.
Omit cyclic and trivial defect as before.

\emph{The defect calculation.}
The calculation uses the following facts for a prime power $v$ with
$p\mid v-\eta$, $\eta=\pm1$. Let $m=(v-\eta)_p$.
Suppose first that the unipotent block in the special orthogonal
group has abelian defect group $D$ of rank $w$. The block of
the centraliser in a maximal Brauer pair is unipotent by
Bonnaf\'e--Dat--Rouquier~\cite[Proposition~4.11 and Theorem~4.14]{ar151104714}.
Indeed the algebraic centraliser is a Levi subgroup by the
argument with reciprocal weights in Proposition~\ref{dnew:linear},
and only the class of $1$ maps to the class of $1$,
since the torus and its character are unchanged at each cyclic step
as in that proof.
The centraliser is a direct product, with one factor for each
Frobenius orbit of nontrivial reciprocal pairs of weights
and the special orthogonal group on the fixed space.
The former factors are $\mathrm{GL}_a(v^l)$ if $\eta=1$
and $\mathrm{GU}_a(v^l)$ if $\eta=-1$, with $l$ a power of
$p$. Indeed $l$ is the order of $\eta v$ modulo the order
of the weight. The $v^l$-power map fixes the weight for $\eta=1$ and inverts it for $\eta=-1$.

As this block has central defect it contains a unipotent
character of defect $0$ modulo $D$, by Hiss's theorem
in~\cite[Theorem~9.12(ii)]{CE04}. Indeed unipotent characters are trivial on $D$ and the block modulo $D$ has defect $0$.
For a factor $M=\mathrm{GL}_a(v^l)$ or $\mathrm{GU}_a(v^l)$ and its unipotent character
$\mu$, $(|M|/\mu(1))_p\ge(v^l-\eta)_p^a$. Indeed each
of the $a$ hooks, of length $j$ say, contributes a factor
$(v^{lj}-\eta^j)_p$ divisible by $(v^l-\eta)_p$ by the hook
formula in Larsen, Malle and Tiep~\cite[Sections~3.1 and~3.2]{ar10105628}.
Since $D$ is central, the defect group of the block of $M$ is the
Sylow $p$-subgroup of the centre of $M$, of order
$(v^l-\eta)_p$. Thus $a=1$.
Moreover $l=1$. Otherwise use the signed $l$-cycle on these
coordinates, squared in the negative case to give an even signed
permutation of order $l$. It commutes with Frobenius on the root
system and acts on the scalars by a power of order $l$ on their
$p$-part, since it permutes the $l$ distinct pairs of $D$-weights.
It lifts by Lang on the torus, taking the identity on the
fixed space. It fixes the principal block of the torus,
contradicting the $p'$-order of the inertial quotient.

It follows that
\[
 D\simeq C_m^{\,w},\qquad \Cent_V(D)=
          C_{v-\eta}^{\,w}\times H_0 ,
\]
where $V$ now denotes the special orthogonal group at $v$ and $H_0$
has rank $l_0=n-w$. If $l_0>0$, its sign is the sign of the
full space times $\eta^w$. The permutations of the $w$
planes preserve the block of the centraliser, so $w<p$.

If $l_0\ge2$, the block of the special orthogonal group on the
fixed space has defect $0$ and contains a unique unipotent
character. This character is fixed by the field and graph
automorphisms just described. To see uniqueness, use the formula
for the degree in terms of the symbol in
Larsen, Malle and Tiep~\cite[\S3.3]{ar10105628}.
Ranks $2$ and $3$ cannot occur here. In rank $2$
the factors on the simply connected group are two groups
$\mathrm{SL}_2(v)$ or one $\mathrm{SL}_2(v^2)$. Their unipotent
degrees are powers of $v$ and their orders are divisible by $p$.
In rank $3$ use $\mathrm{SL}_4(v)$ or $\mathrm{SU}_4(v)$.
By~\cite[Proposition~15.9]{CE04} unipotent degrees are unchanged
on passing to the general linear or general unitary group.
In the hook formula one must cancel the scalar factor
$(v\mp1)_p$ in calculating the defect on the special group.
If $p\mid v\mp1$, all four hooks contribute before cancellation.
Otherwise each partition of $4$ has a hook of even length, so
the defect is again positive. The central isogenies to the
orthogonal groups have degree a power of $2$.
A hook of length $1$ contributes $(v-1)_p$ to the defect and a cohook
of length $1$ contributes $(v+1)_p$. Choose a symbol $(X,Y)$ with
$0\notin X\cap Y$. For $\eta=1$ the absence of hooks of length $1$
forces each nonempty set to be an initial segment starting at $0$,
so one set is empty. For $\eta=-1$ the absence of cohooks of length
$1$ forces the predecessor of each positive entry to lie in the
other set. A common entry would force $0\in X\cap Y$.
Thus the entries form an initial segment alternating
between $X$ and $Y$. In both cases there are $2t$ entries since
the defect of the symbol is even. The rank is
$\binom{2t}{2}-t(t-1)=t^2$. There is only one symbol up to
interchanging $X$ and $Y$, and it is nondegenerate. Both automorphisms
preserve unipotence and defect.

A converse bound is also needed for $\eta=1$. A nonabelian defect
group $P$ of a unipotent block then has order at least $m^p$.
Take the subpair at $\Zent(P)$ of a maximal pair. Its block
on $\Cent_V(\Zent(P))$ has defect $P$, since $P$ centralises
$\Zent(P)$ and the pair at $P$ is still maximal there.
It is unipotent by the same Brauer formula.
On the sum of the nontrivial weight spaces of $\Zent(P)$
the action of $P$ is faithful. Indeed a nontrivial kernel
would meet $\Zent(P)$ nontrivially, whereas the centre acts
faithfully on this sum. Since $P$ is nonabelian, some weight space
contains an irreducible constituent of dimension greater than $1$.
Thus its dimension $a$ is at least $p$, since the irreducible
degrees of a $p$-group in cross characteristic are powers of $p$.
The corresponding general linear factor of the centraliser
has unipotent block of defect order at least $m^a$, again by
Hiss's theorem in~\cite[Theorem~9.12(ii)]{CE04} and the hook formula. This proves the bound.

\emph{Changing the field size.}
Now take $\eta=-1$ and $v=q$. It suffices to consider $l_0\ge2$
by Proposition~\ref{dnew:top}. Indeed, if $l_0=1$, the group on the fixed plane has order prime to $p$ and hence the sign of that plane is $-\eta$. Thus $l_0=0$ and $l_0=1$ both give maximal rank. Since $l_0$ is a square and $w\ge2$, $l_0\ge4$ and $n\ge6$. Write $\delta$ for
the diagram automorphism defining the twist. Choose a power $Q$
of $r$ sufficiently close to $-q$ in $\mathbb{Z}_p^\times$. Indeed,
if $u_j$ is the order of $q$ modulo $p^j$, then $u_j$ is even and
$q^{u_j/2+1}\equiv-q\pmod{p^j}$ since $-1$ is the unique involution
modulo $p^j$. Take $j>v_p(q+1)$ sufficiently large. By Corollary~\ref{ta:sizes}
the sums of unipotent blocks of the adjoint group at $(q,\delta)$ and $(Q,\delta(-w_0))$ are derived equivalent, compatibly with the absolute field and graph automorphisms. For the second field size
$v=Q$ the sign is $\eta=1$ and $m$ is unchanged. The corresponding block
has defect order $m^w$ since derived equivalence preserves the
integral Cartan elementary divisors and the largest elementary
divisor is the order of a defect group. By the bound just
proved, its defect is abelian, and it has the same $w,l_0$.

For this second block there is a derived equivalence with its Brauer correspondent invariant under the absolute field and graph automorphisms.
Indeed apply Proposition~\ref{dnew:linear} on the simply
connected group and use the projection through $S$ above.
Here the field and graph automorphisms preserve the block,
as is shown below using the maximal pair for either field size.
The construction of the two-sided tilting complex in the proof
of Lemma~\ref{sm:toruscompat} up to~\eqref{sm:coltrans} gives
invariance under each such automorphism. The averaging at
that step is over the inertial quotient, so the order of the
automorphism need not be prime to $p$. For either field size one may compose
any automorphism stabilising a block with an inner automorphism
so that it preserves the chosen maximal pair.

\emph{The two local actions.}
In the adjoint group let $\mathbf{C}$ be the algebraic
centraliser of $D$, $C=\mathbf{C}^F$, $N=\Norm_H(D)$.
As $p$ is odd, this is the connected Levi obtained by the
central isogeny from the centraliser in the special orthogonal group. Indeed the
commutators of lifts in the central kernel are trivial on $D$.
The normaliser quotient $N/C$ is the full group $W$ of signed permutations on $w$ letters. One can interchange the two weights of any reciprocal pair and compensate by a sign change on the fixed space. Conversely the weight decomposition gives this upper
bound and the signed operations commute with the Frobenius map
on the coordinates for the nontrivial weights. Lang gives the rational lifts.
Also $C$ splits as $D\times C_0$ by projecting onto the
$p$-part of the group of rational points
$(\mathbf{C}/[\mathbf{C},\mathbf{C}])^F$ of the quotient torus, since the central
isogenies have degree a power of $2$. This splitting is
preserved by the normaliser and the automorphisms stabilising the pair.

The block of $C$ in the maximal Brauer pair is unipotent. Its
unique ordinary irreducible character $\lambda$ trivial on $D$
is unipotent and has defect $0$ modulo $D$, since the block on
$C_0$ has defect $0$. Moreover $\lambda$ is the only unipotent
character of $C$ of defect $0$ modulo $D$. Indeed restriction
under the central isogeny~\cite[Proposition~15.9]{CE04} gives the trivial character on the torus
factors and the unique unipotent character of defect $0$ on the
fixed space. Extend
$H$ by the automorphisms in $\Pi$.
Every element of this extension that normalises $\mathbf{C}$ and preserves
$D$ therefore fixes $\lambda$ and its block. The block idempotent is thus
the block idempotent of the Brauer correspondent in the normaliser,
since its orbit under $N$ consists of that idempotent alone.
By Sp\"ath~\cite[Theorem~3.3]{Sp25}, $\lambda$ extends to the subgroup normalising
both $\mathbf{C}$ and $D$. Indeed $\mathbf{C}$ is a closed connected
$F$-stable reductive subgroup of the simple adjoint group. Reduction
of a stable lattice gives an extension of the simple module, since
the character on $C_0$ has defect $0$.

Thus tensoring with the extending module gives a Morita equivalence,
invariant under these automorphisms, with the following algebra
for either field size
\[
                    k[N/C_0]\simeq k[D\rtimes W].
\]
Indeed send $n\in N$ to the tensor product of its matrix on the
extending module with $nC_0$. On the block of $C_0$ this gives
an isomorphism onto the full matrix algebra and the other components
follow by multiplication. Since $|W|=2^w w!$ is prime to $p$,
Schur--Zassenhaus gives a complement to $D$ in $N/C_0$, unique up
to conjugation by $D$. Two automorphisms inducing the same maps on $D$ and $W$
therefore differ by an inner automorphism.

To compare the actions on $D$, choose coordinates by Lang's theorem.
In the Frobenius map interchange the two lines of every hyperbolic
pair on which $D$ acts nontrivially if $\eta=-1$, and fix them
if $\eta=1$. On the coordinates of the fixed space use the identity or
the final interchange giving the sign of the fixed space. The product
has the sign of the full space, so this Frobenius map is obtained
from the original one by a change of coordinates in the connected
orthogonal group. The absolute field acts by the $r$-power
map on $D$ and fixes $W$. The graph automorphism can be taken on the final
pair of the fixed space and centralises $D$, hence also acts trivially
on $W$ by faithfulness. Both maps commute with the Frobenius map in these coordinates. They represent the original operations up to inner
automorphisms in $H$, since the change of coordinates is inner over the
algebraic closure and a conjugation commuting with the Frobenius map
on the adjoint group is rational. They fix the maximal pair,
so also the block. This proves that the two local equivalences
intertwine the same operations. Composing gives an invariant
two-sided tilting complex for the block of $H$ and its normaliser at $q$.

\emph{The scalar obstruction.}
Let $\Gamma=P_0$ as in Lemma~\ref{dnew:free}. It is abelian,
and there is a simple module for the normaliser block extending
to $\Norm_{H\rtimes\Gamma}(D)$, by the extension of $\lambda$
above.
Its projective cover $P$ extends too. Indeed, by~\eqref{eq:crossedrad}
the projective cover of the extended simple restricts to $P$.

On the global block the ordinary unipotent characters give a
$\Gamma$-stable basic set by the theorem of Geck--Hiss and
Geck in~\cite[Theorem~14.4]{CE04}, since $p$ is good and
the algebraic centre is connected. Each extends to its inertia group
by Sp\"ath~\cite[Theorem~3.3]{Sp25} with the full algebraic group
in place of $\mathbf{C}$. For each orbit $O$ induce one such
extension to $H\rtimes\Gamma$ and reduce a stable lattice to
obtain a module $M_O$ whose restriction has class equal to
the sum of the classes in the basic set belonging to $O$.

Let $T$ denote the invariant tilting complex and let $Y$ be the image of $P$ under the equivalence.
As in the proof of Lemma~\ref{lem:coherence}, consider the pairs $(g,u)$ with $g\in\Gamma$ and $u\colon {}^gT\to T$ an isomorphism in the derived category of bimodules. They form a group with product
\[
                   (g,u)(h,v)=(gh,u\,{}^gv).
\]
The kernel of the projection to $\Gamma$ is the group of units in the centre of the global block. Factoring out the units of residue $1$ gives a central extension of $\Gamma$ by $k^\times$ representing the obstruction in that lemma. The group of pairs acts on
\[
               \Hom_{\Db(kH\text{-}\mathrm{mod})}
                          (Y,M_O[j]).
\]
Choose representatives of the degrees in $\Norm_{H\rtimes\Gamma}(D)$. They act on $M_O$ and on $P$ by the given extensions. Together with the chosen isomorphism on the tilting complex this gives an action on the morphisms by composition on the target and inverse composition on the source. Changing a representative by an element of $\Norm_H(D)$ has no effect, by balancing on the local side and $H$-linearity on the global side.
A scalar on the tilting complex acts inversely and the central
units of residue $1$ act unipotently, having $p$-power order. Thus alternating
determinants give characters of the central extension whose
exponents on $k^\times$ are minus the Euler
pairings of $Y$ with the orbit sums.

It suffices that the common divisor of these integers be prime
to $|\Gamma|$. Indeed the class of the central extension is
annihilated by $|\Gamma|$, and also by the exponent of the
restriction of each such character, by the factor set formula.
At a prime $\ell$ dividing $|\Gamma|$ localise the Grothendieck
groups of projective modules and of all modules at $\ell$. The
classes of the ordinary characters after reduction span the
latter for the global block, since the Gram matrix of the
columns of the decomposition matrix is the Cartan matrix and its
determinant is a power of $p$. Hence the basic set is a basis
there. The class
of $P$ is primitive in the coinvariants of the Grothendieck group of projective modules,
since the classes of the indecomposable projective modules form a basis
permuted by $\Gamma$, and $P$ is one of them. The equivariant isomorphism
of these Grothendieck groups gives the same assertion for $Y$.
Its coordinates in the coinvariants of the basis dual to the
basic set are exactly the pairings with the orbit sums. Hence
they cannot all lie in $\ell\mathbb{Z}_{(\ell)}$, as required.
The central extension therefore splits.

Lemmas~\ref{lem:coherence} and~\ref{lem:character}
give a graded derived equivalence compatible with the Brauer map since $\Gamma$ is abelian. Apply
Lemma~\ref{dnew:free} and descend to the specified quotient.
\end{proof}

\subsection{Unipotent blocks when \texorpdfstring{$d>2$}{d is greater than 2}}\label{gr:12.12}

\begin{proposition}\label{dnew:unipotent}
Suppose $p$ is odd, $p\nmid q$ and $d=\operatorname{ord}_p(q)>2$.
Then every unipotent block of abelian defect of type $\mathsf{D}_n^\epsilon$,
on the simply connected group or a quotient by a subgroup of
its centre, satisfies~\eqref{eq:brauercompat}.
\end{proposition}

\begin{proof}
Take the group $H$ and $\Gamma=P_0$ of
Lemma~\ref{dnew:free}. Omit cyclic defect and the cases of
Proposition~\ref{dnew:top}. In particular it suffices to consider $n>4$.
Indeed a noncyclic abelian defect group requires at least
$2h$ hyperbolic pairs over the algebraic closure, where
$h=d/(2,d)\ge2$, by the count of orbits of weights in that proposition.
Thus in rank $4$ the defect group already has maximal rank.
The group $\Gamma$ is abelian. Use the field and graph
automorphisms of Proposition~\ref{dnew:quadratic}, with their
relation in the nonsplit case.

For a prime power $v$ with $\operatorname{ord}_p(v)=d$ write
\[
 \eta=(-1)^{d+1},\qquad L=(v^h-\eta)_p,\qquad
 W=(C_{2h})^j\rtimes\mathfrak{S}_j,\qquad W^+=\ker\varepsilon_j ,
\]
where $j$ is the rank of the defect group and the cyclic group
acts through $\langle v,-1\rangle$ on a cyclic group of order $L$.
This subgroup of $(\mathbb{Z}/L)^\times$ has order $2h$ since
$v^h\equiv\eta\pmod L$ and the image modulo $p$ already has
order $2h$. As in Section~\ref{bo:sec}, $\varepsilon_j$ sends
each cyclic generator to $-1$ and is trivial on permutations.

\emph{The orbits of weights.}
Use the special orthogonal group and the corresponding unipotent
block as in Proposition~\ref{dnew:quadratic}. The following
calculation applies in odd and even defining characteristic.
An orbit on nontrivial weights of an abelian $p$-subgroup,
including inverses, has length $2hl$ for a power $l$ of $p$,
since the order of $v$ on a cyclic $p$-group of positive order
is $d$ times a power of $p$. Thus at multiplicity $a$ the
centraliser factor is $\mathrm{GL}_a(v^{hl})$ for $\eta=1$,
and $\mathrm{GU}_a(v^{hl})$ otherwise. For a maximal pair with
abelian defect the same Brauer formula and hook estimate as in
Proposition~\ref{dnew:quadratic} give
\[
           (v^{hl}-\eta)_p^a\le (v^{hl}-\eta)_p
\]
because the block of the centraliser is unipotent of central defect.
Hence $a=1$. A rational lift of the signed cycle on this orbit,
squared if necessary to give even parity, acts on the scalar
group with order divisible by $l$, since $l$ is odd and divides
the length $hl$ of the orbit on reciprocal pairs
and a scalar of full $p$-power order occurs on each factor. The lift can be taken trivial on
the fixed space and preserves the principal block on this torus.
Thus $l=1$ by the $p'$-order of the inertial quotient. The scalar
groups give the entire defect group $D=C_L^j$, and $j<p$ by
permuting the orbits of weights. For odd $v$, the defect order
and rank calculation in Section~\ref{bo:sec} shows that the block
has weight $j$.
The rank $n-hj$ is at least $2$, since rank $0$
or $1$ gives maximal rank.

Conversely a nonabelian defect group has order at least $L^p$.
Apply the same calculation at its centre as in
Proposition~\ref{dnew:quadratic}. Some nontrivial weight there
has multiplicity $a\ge p$, and the hook estimate gives
the lower bound $(v^{hl}-\eta)_p^a\ge L^p$ on the defect
order of the corresponding factor.

\emph{Odd defining characteristic.}
At $v=q$ odd apply Corollary~\ref{bo:so} to the special orthogonal group
with the projected subgroup $\Gamma$. Indeed the graph automorphism
is represented by the interchange on the last plane, and the
absolute field automorphism commutes with it. In the nonsplit case use the
actual relation between them, or change the grading group along the map to this action
as in Lemma~\ref{lem:change}. This gives a graded derived equivalence compatible with the Brauer map for
$H\rtimes\Gamma$. To see this explicitly, average over the
kernel of the map from the special orthogonal group and then project from its image on rational points to the unipotent block of $H$. These are the two
isomorphisms used at the start of
Proposition~\ref{dnew:quadratic}. They apply to the graded
algebras degree by degree, using exactly the same $\Gamma$ on
both sides. Each degree has a representative stabilising $D$
in the extension of the special orthogonal group, by conjugacy of defect groups there.
Thus the isomorphisms on the normaliser blocks also hold
degree by degree. They preserve compatibility with the Brauer map, by central
averaging and the last calculation in Lemma~\ref{dnew:free}.
That lemma and central descent prove the assertion in this case.

\emph{Passage to odd defining characteristic.}
Let $q=2^f$. By Dirichlet's theorem choose an odd prime $P$
sufficiently close to $2$ in $\mathbb{Z}_p^\times$. Taking
$P\equiv2\pmod{p(q^h-\eta)_p}$ ensures that $v=q$ and $v=P^f$ give
the same $d,h,L$. Use
Corollary~\ref{ta:sizes} on the adjoint root datum, with the same
diagram and exponent $f$. For the two blocks corresponding under this
equivalence the defect orders agree by the Cartan elementary
divisors. Consequently the calculation above gives abelian defect
of the same rank $j$ on both sides.
Indeed an order $L^j$ with $j<p$ excludes the nonabelian case. The field and graph automorphisms
correspond, so the second block is stable under the same
$\Gamma$. The following construction gives an equivalence between their Brauer correspondents compatible with the same automorphisms.

For either field size, take the corresponding group $H$ and a maximal pair
$(D,u)$. Write $C=\Cent_H(D)$, $N=\Norm_H(D)$,
$I=\Norm_H(D,u)$ and $E=I/C$. Solve the Lang equation with the rotations
on the orbits of nontrivial weights and the appropriate sign on the fixed
space. Then
\[
      C=D\times C_0,\qquad N/C=W,\qquad W^+\le E\le W .
\]
Indeed the algebraic centraliser $\mathbf{C}$ is connected as
in Proposition~\ref{dnew:quadratic}. For the splitting project
to the $p$-part of $(\mathbf{C}/[\mathbf{C},\mathbf{C}])^F$, using
the same central isogeny argument. The weights bound the action
of $N$ by $W$, and the signed operations of
Section~\ref{bo:sec} realise every element, correcting odd
parity on the fixed space. Indeed for $d$ odd a generator on one
orbit can be taken to be the product of the $h$-cycle with the
interchange of the lines in all $h$ pairs, where $h$ is odd.
For $d$ even use the negative $h$-cycle. Both have odd parity.
Permutations of the orbits have even parity. In characteristic $2$
use the Dickson invariant, with a single interchange odd. Thus for
$W^+$ the action on the fixed space can be taken trivial. These elements fix
the block of the centraliser, since its unipotent character is trivial on
the tori on the nontrivial weight spaces. This can be checked on the corresponding product in the special orthogonal group since
unipotent characters restrict bijectively under the central
isogeny of centralisers by~\cite[Proposition~15.9]{CE04}.

Let $\widehat N=\Norm_{H\rtimes\Gamma}(D)$ and
$\widehat I=\widehat N_u$. Then $\widehat N=N\widehat I$.
The unipotent character of $C$ in $u$ is the unique ordinary
irreducible character in $u$ trivial on $D$, since the block on
$C_0$ has defect $0$. Thus $\widehat I$ fixes it, and it extends
to $\widehat I$, which stabilises
the algebraic centraliser $\mathbf{C}$ of $D$, by Sp\"ath~\cite[Theorem~3.3]{Sp25}, as in
Proposition~\ref{dnew:quadratic}. Reducing a stable lattice gives
an extension $U$ of the simple module in $u$. The idempotent $u$ is full in the algebra of the Brauer correspondent and its corner is $kIu$, since $\Br_D(c)$ for the global block $c$
is the $N$-orbit sum of $u$.
Tensoring with $U$ gives a Morita equivalence of this corner with
$k[I/C_0]\simeq k[D\rtimes E]$, as in Proposition~\ref{dnew:quadratic}.
Since $U$ extends the simple module to $\widehat I$, the action of
each element of $\widehat I$ corresponds to the induced automorphism
of $I/C_0$, up to inner automorphisms of its group algebra. In
particular no extra linear character of $E$ occurs. This also gives
a simple module for the normaliser block extending to $\widehat N$.
Indeed $\operatorname{Ind}_{\widehat I}^{\widehat N} U$
restricts to $N$ with distinct $C$-constituents permuted
transitively, hence irreducibly.

For $\gamma\in\Gamma$ fix an expression as the $i$-th power of
the absolute field automorphism times a diagram automorphism,
using the same expression for both fields. The action on $D$
of a representative in $\widehat I$ is
\[
                           a^i w_\gamma,\qquad w_\gamma\in W ,
\]
where $a=2$ or $P$, respectively. In these coordinates the
field automorphism acts on each factor of $D$ by raising elements to the $a$-th power and the graph automorphism can be taken on the final pair of lines in the fixed space. These operations commute with the
Frobenius map and represent the required actions up to inner
automorphisms of $H$, as in Proposition~\ref{dnew:quadratic}.
Stabilising the block of the centraliser can require an additional element of
$N$. Only $w_\gamma E$ matters. In fact the action on $E$ is
determined by that on $D$ by faithfulness, and complements are
conjugate by $D$. A change by $E$ thus changes the operation
on $k[D\rtimes E]$ only by an inner automorphism.

\emph{The action on the cosets of $E$.}
Apply~\eqref{bcnew:hh} to the two global blocks. The invariant
equivalence between them induces a $\Gamma$-equivariant isomorphism
between their Hochschild cohomology rings modulo nilpotent elements,
which on each side have the form
$k[X_1,\ldots,X_j]^E$, $\deg X_i=2$. If $E=W^+$ this ring is the sum of the
$W$-invariants and
\[
          (X_1\cdots X_j)^h\, k[X_1,\ldots,X_j]^W .
\]
Indeed a monomial invariant under the diagonal subgroup of $W^+$
has all exponents congruent modulo $2h$ by applying a rotation
on one coordinate and its inverse on another. Squaring the rotation
on a single coordinate shows that the common residue is $0$ or $h$.
Permutations then impose symmetry. Thus the dimension in
degree $2hj$ distinguishes $W$ and $W^+$. In the second case
there is just one extra line in this degree. Each variable comes
from degree $2$ of a cyclic direct factor, so on the $W$-invariants
of degree $2hj$ the operation $\gamma$ acts by the scalar $a^{ihj}$
(or its inverse according to convention), identical at the
two fields. On the extra line this scalar is multiplied
by $\varepsilon_j(w_\gamma)$. Equality of the traces gives
the same sign since $p$ is odd. This proves equality of
the cosets $w_\gamma E$ without requiring a choice of names for
the two characters of a degenerate symbol.

Thus the Morita equivalences between the two normaliser blocks and
$k[D\rtimes E]$ intertwine all the required automorphisms. Composing
with the equivalence between the two global blocks and the complex
in odd defining characteristic gives an invariant two-sided tilting complex
at $q$. Apply the argument on the scalar obstruction at the end of
Proposition~\ref{dnew:quadratic}, using the simple module of $N$
extending to $\widehat N$ constructed above. The prime is good and
the group is adjoint, so the unipotent basic set again comes with
extensions to the inertia groups. Since $\Gamma$ is abelian, this
gives a graded derived equivalence compatible with the Brauer map,
and Lemma~\ref{dnew:free} proves the assertion.
\end{proof}

\subsection{The commutator of two lifts}\label{gr:12.13}

Here and below a linear character of an inertia group acts on a crossed
product by multiplying the corresponding components by its values.
The next result is a variant of Lemma~\ref{bcnew:commute}.

\begin{lemma}\label{dnew:deck}
Let $A/G$ have $p'$-order, $p$ odd, and let $b$ and $b'$ be
as in~\eqref{eq:brauercompat}, with $D$ abelian. Fix an invariant
two-sided tilting complex between their algebras. Suppose
$c,s\in A/G$ commute and $|c|=2$. Let $U$ be the inverse image
of $\langle c\rangle$ in $A$.
Then the lifts of $c$ and $s$ commute in the central extension of $A/G$ by $k^\times$ associated with the obstruction in Lemma~\ref{lem:coherence}
in either of the following cases.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The action of $c$ on the local block algebra is inner.
\item The local block algebra is derived equivalent to
$k[D\rtimes E]$, where $D=C_L^w$, $L$ is a power of $p$ and
$E$ is a $p'$-subgroup of $\Aut(D)$. Under this equivalence $c$
acts by twisting with a linear character $\chi$ of $E$ of
order $2$. On $\overline{\mathrm{HH}}^*(k\Norm_U(D)b')$,
either $s$ acts by a scalar in each degree,
possibly after composition with the twist by the nontrivial character of $U/G$,
or the $(-1)$-eigenspace of this twist has dimension $1$ in some
degree.
\end{enumerate}
Here actions are transported across a derived equivalence by tensoring the corresponding bimodules on the two sides with a two-sided tilting complex and its inverse. The resulting bimodules are taken up to isomorphism in the derived category. In \textup{(b)} the
condition concerning scalar actions holds, in particular, when $s$ acts on
$k[D\rtimes E]$ by raising all elements of $D$ to the same power and twisting by a linear
character of $E$.
\end{lemma}

\begin{proof}
The obstruction in Lemma~\ref{lem:coherence} vanishes on
$\langle c\rangle$ since this group is cyclic and $k^\times$ is
divisible. By Lemma~\ref{lem:character}
a graded lift compatible with the Brauer map may be chosen. Choose
a representative of $s$ normalising $D$. Since $s$ centralises $c$,
conjugation by this representative gives another such lift. As in the
proof of Lemma~\ref{bcnew:commute}, conjugating the splitting on
$\langle c\rangle$ multiplies it by the character sending $c$ to the commutator of the two lifts. In
\textup{(a)} the inner action gives a centralising unit of degree $c$
on the local side. Compatibility for both lifts forces the character
to be trivial on this degree, proving \textup{(a)}. In \textup{(b)}
the algebra $k\Norm_U(D)b'$ is derived equivalent to
$k[D\rtimes E_0]$, where $E_0=\ker\chi$. Indeed the cyclic group
$\langle c\rangle$ acts on $k[D\rtimes E]$ by the twist. The
equivalence in \textup{(b)} therefore lifts to a graded derived
equivalence with the corresponding crossed product, by the same
cyclic case of Lemma~\ref{lem:coherence}. Its proof applies to
these crossed products since both have homogeneous units and the
centre of the algebra in degree $1$ is local. Let $v$ be the
generator of order $2$ implementing the twist in the crossed
product. The calculation following Lemma~\ref{bcnew:commute}
applies to this crossed product. Thus $(1+v)/2$ is full,
its corner $k[D\rtimes E_0]$ has one block and the grading
character acts on the corner by conjugation by any
$g\in E\setminus E_0$, up to inner automorphisms. Thus
$k\Norm_U(D)b'$ and $kUb$ are each a single block algebra. Their
defect groups are still $D$ since $|U:G|=2$, and $\Br_D(b)=b'$
makes them Brauer correspondents. A representative
of $s$ fixing their common maximal pair can be chosen by left multiplication
by an element of $\Norm_U(D)$. As in the proof of
Lemma~\ref{bcnew:commute}, the two actions of $s$ on the Hochschild cohomology rings modulo nilpotent elements are isomorphic by~\eqref{bcnew:hh}.
A commutator of $-1$ would therefore make the local action
conjugate to its product with the twist by the nontrivial character of $U/G$. The two
operations commute since $s$ centralises $c$. This is
impossible in the one-dimensional case by the trace calculation
in that proof. In the scalar case it suffices to see
that $g$ acts nontrivially on $S^{E_0}$, where
$S=\mathrm{H}^*(D,k)/\sqrt0$, by~\eqref{bcnew:hh} for the corner.
Indeed the two operators would then be a
scalar and an operator different from that scalar in some
degree. The action of $E$ on the polynomial generators is
faithful since the kernel of reduction modulo $p$ is a
$p$-group. Now use the fixed field theorem and
$\operatorname{Frac}(S^{E_0})=\operatorname{Frac}(S)^{E_0}$,
the latter by clearing denominators with their orbit products.

Finally the stated action on $k[D\rtimes E]$ commutes strictly with
the twist by $\chi$ and extends by fixing $v$. Under the graded
equivalence above, the action of $s$ on $k\Norm_U(D)b'$ differs
from this lift at most by twisting by the nontrivial character of $U/G$. Indeed
twist the two actions on the graded equivalence by the
action of $s$ and this lift, respectively.
The resulting bimodule complex has the same isomorphism
class in degree $1$ by the hypothesis on the action of $s$.
Thus comparing
the two graded lifts
of the same two-sided tilting complex in degree $1$ gives a cocycle in central
units, reduced to a character as in
Lemma~\ref{bcnew:commute}. In the corner the indicated lift
acts by the power and the restricted character. Here the
linear twist acts trivially in~\eqref{bcnew:hh} since the
centraliser of $D$ in $D\rtimes E_0$ is $D$ and its block
is unique. More generally, the formula is natural for an
isomorphism followed by a linear twist if one uses the image
of the chosen maximal pair.
The twist fixes the group elements of $D$, commutes with
the Brauer map and carries the source idempotent and
the bimodule for the normalised transfer to the corresponding
ones. It preserves the symmetrising form given by the coefficient
of $1$, so also preserves the adjunction maps. Thus it carries
the homomorphism in Linckelmann~\cite[Theorem~5.6(iii)]{Linck99}
to the corresponding map for the image block. The
power acts by the same scalar on the degree-$2$ generators of
$S$ and hence by a scalar in each degree, as required.
\end{proof}

\subsection{Frobenius interchanges the two eigenspaces}\label{dx:sec}\label{gr:12.14}

\begin{proposition}\label{dx:main}
Let $G=\mathrm{Spin}_{4a}^\epsilon(q)$, $a\ge2$, with $p,q$ odd
and $p\nmid q$. Let $b$ be a block of $kG$ with defect group $D$.
Suppose the rational semisimple $p'$-element $s$ associated with $b$ has
a lift $t$ to the special orthogonal group with $F(t)=-t$ whose only eigenvalues are $1$ and $-1$.
If $D$ is abelian, then $b$ admits a graded derived equivalence compatible with the Brauer map for every extension $G\trianglelefteq A$ of index prime to $p$ stabilising $b$ whose outer automorphisms fix the node of the vector representation.
\end{proposition}

Throughout this subsection assume the hypotheses of
Proposition~\ref{dx:main}, with $D$ abelian of rank $w$. Let $z_v$
be the involution in the kernel of the vector representation.
Write $q=r^f$ as before. Use $Q=q^2$, $h=\operatorname{ord}_p(Q)$,
$L=(Q^h-1)_p$ and
\[
        e=h/(2,h),\qquad m=2e .
\]
Thus $Q$ has order $h$ modulo $L$. A weight of order $p$
has an orbit of size $2e$ under the $Q$-power map and inversion,
and of size $2h$ under the $q$-power map and inversion. Indeed
$h$ is the least positive $i$ for which $q^i\equiv\pm1\bmod p$.
The multiplicities of the nontrivial weights of $D$
on the natural orthogonal space are determined below.

\begin{lemma}\label{dx:physical}
Suppose $w>0$. Then the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $D\simeq C_L^w$ and $w<p$.
\item In suitable coordinates the inertial quotient is a subgroup of $E$, where
\begin{equation}\label{dx:E}
 \begin{split}
 W&=C_m\wr\mathfrak{S}_w,\qquad C_m=\langle Q,-1\rangle,\\
 E&=\begin{cases}
 W\langle u\rangle,\quad u=qI,& h\text{ even and }\epsilon=+1,\\
 W,&\text{otherwise}.
 \end{cases}
 \end{split}
\end{equation}
If $u$ is adjoined, then $u^2=QI$ and $|E:W|=2$.
\item Every nontrivial weight of $D$ on the natural orthogonal space has multiplicity $2$ for odd $h$ and $1$ for even $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a maximal Brauer pair $(D,c)$ and set
$\mathbf{M}=\Cent_{\mathbf{G}}(D)$, $M=\mathbf{M}^F$.
As in Proposition~\ref{dnew:linear}, $\mathbf{M}$ is a connected
Levi subgroup. The block $c$ of $M$ has defect group $D$,
which is central in $M$. Thus $D=\Zent(M)_p$. Group the nontrivial
weights of $D$ on the natural module in reciprocal pairs. The
centraliser has a general linear factor acting on each such pair
of spaces by dual representations, and a special orthogonal
factor on the fixed space.
Their inverse image in the spin group is connected, and
commutation lifts since $D$ has odd order. In the special
orthogonal group each Frobenius orbit of reciprocal pairs of weights gives a factor
$\mathrm{GL}_{b_0}(q^l)$ or $\mathrm{GU}_{b_0}(q^l)$, where
$l$ is the orbit length of a reciprocal pair and $b_0$ is the
weight multiplicity. If the weight has order $p^j$, then $l$
is the order of $Q$ modulo $p^j$. Hence $l=hp^\nu$ for
some $\nu\ge0$. The linear and unitary cases correspond to
$q^l\equiv1\bmod p^j$ and $q^l\equiv-1\bmod p^j$, respectively.
Since $(q^{2l}-1)_p=Lp^\nu$, the centre of this factor contributes
a cyclic group of order $Lp^\nu$. These $p$-subgroups lift uniquely
across the central isogeny of degree $2$ and remain central in $M$.
They form a direct product
equal to $D$, since $D$ embeds in the product of the groups
of scalars on the corresponding summands and contains its entire $p$-part. In particular the number of these orbits
is $w$.

By Hiss~\cite[Theorem~3.1]{Hiss90} and Cabanes and Enguehard~\cite[Theorem~9.12(ii)]{CE04}, there is an ordinary irreducible character $\lambda$ of $c$
in a rational $p'$-series. By
Bonnaf\'e, Dat and Rouquier~\cite[Proposition~4.11 and Theorem~4.14, pp.~631 and~633]{ar151104714},
the semisimple element of $\mathbf{M}^*$ for this series maps
to the geometric class of $s$. Use the same torus and
character at each cyclic step as in Proposition~\ref{dnew:linear}. In this proof write $s_M$ for
its image and $t_M$ for an isometry lifting $s_M$. Then
$F(t_M)=-t_M$. Indeed the Brauer map preserves the scalar by
which $z_v$ acts, since it deletes only coefficients outside $\Cent_G(D)$.
For a pair consisting of a maximal torus and a character $\theta$ of its group of rational points, $z_v$ acts on every constituent of the corresponding Deligne--Lusztig character by $\theta(z_v)$.
This scalar is $1$ exactly when $\theta$ is the composite of
the vector representation and a character of the corresponding
torus in the special orthogonal group. Indeed a character trivial on the kernel descends to the
image on rational points and extends to the full group of
rational points of the torus. By duality for rational tori, this
is equivalent to the existence of a rational lift in the dual
torus. The element $s$ has no such lift. Hence $s_M$ has no rational lift either, so $F(t_M)=-t_M$. Since $s_M$ has order $2$, so does the corresponding character of the torus
by Digne and Michel~\cite[Proposition~11.1.14]{DM20}. Hence its restriction to
$D$ is trivial. Thus $\lambda$ is trivial on $D$. It is the
unique ordinary irreducible character of $c$ trivial on $D$,
since the image of $c$ in $k[M/D]$ is a block of defect $0$.

On the corresponding summand of the dual space, $F^l$ interchanges the two eigenvalues of $t_M$ precisely when $l$ is odd. Passing to the dual of a weight
space in a negative cycle leaves the signs unchanged.
For odd $l$ the multiplicities are therefore $b_0/2,b_0/2$, and
the connected centraliser factor on rational points is, up to
central $2$-isogeny, $\mathrm{GL}_{b_0/2}(q^{2l})$. For even $l$
it is a product of two groups of the original linear or unitary
type, of degrees the two multiplicities, whose sum is $b_0$,
omitting any zero multiplicity.
The component groups are $2$-groups. Indeed the connected
centraliser in the dual Levi is the centraliser of a defining
torus of that Levi in the connected centraliser of $s_M$
in $\mathbf{G}^*$. Hence the component group for the Levi
embeds in the component group for $\mathbf{G}^*$, which is a Klein four-group as shown at the end of this proof.
By Digne and Michel~\cite[Theorem~11.5.1 and Proposition~11.5.6]{DM20},
the $p$-part of $|M|/\lambda(1)$ equals the $p$-part of the order
of the rational centraliser divided by the degree of the corresponding
unipotent character. It suffices to take an irreducible constituent on the
connected centraliser, since the component group has order a power of
$2$. Central isogenies of degree a power of $2$ preserve these
$p$-parts since composition with a central isogeny preserves irreducibility of unipotent characters
(Cabanes and Enguehard~\cite[Proposition~15.9]{CE04}). For each general linear or unitary factor
of degree $n_0$ write $v=q^{2l}$ for odd $l$ and $v=\pm q^l$
for even $l$, with the sign chosen so that $v\equiv1\bmod p$.
Each of the $n_0$ hooks of the partition contributes a factor
$(|v^i-1|)_p\ge Lp^\nu$, where $i$ is its length, by the degree
formulas for types $\mathsf{A}$ and ${}^2\mathsf{A}$ (Carter~\cite[p.~465]{Carter85}, Larsen, Malle and Tiep~\cite[\S\S3.1 and~3.2]{ar10105628}). Indeed for a bead at $a$ the factors
with $i=a-b$ for occupied positions $0\le b<a$ cancel in the
formula. The unoccupied positions give the hooks. Hence each
orbit contributes at least $Lp^\nu$. Since $\lambda$ has defect
$0$ modulo $D$,
equality holds for every orbit, and the unipotent character on the factor for the
fixed space has defect $0$. Thus each orbit gives exactly
one hook, forcing $b_0=2$ for odd $l$ and $b_0=1$ for even $l$.

A rotation stabilising a rational series may still permute
its irreducible characters. To analyse this action choose
coordinates on the dual torus adapted to $t_M$, using a pair of dual
lines for each sign occurring in a reciprocal pair. The Frobenius
permutation on the original lines raises each weight to its $q$th
power. On the dual lines the permutation is inverse, by transposition
on the lattices. In either direction the sign of $t_M$ changes
at each step. There is only one line for a given nontrivial weight
and sign. Take the $p$-part of a
cycle rotation, or a $p$-cycle of orbits of length $h$ when
there are at least $p$ such orbits. For the rotation use a
shift by $2h$ steps, which acts on the scalar group with order
$p^\nu$ since $(q^{2h}-1)_p=L$. For a $p$-cycle pair the initial
lines of the same sign in the $p$ orbits and extend the bijection by
Frobenius and duality. The resulting signed permutations have odd order,
so are even signed permutations. They commute with Frobenius on the
torus, preserve the signs of $t_M$ and act trivially on the fixed
space. They lift by Lang's theorem on the
torus in the group and its dual~\cite[Theorem~4.2.9]{DM20}. The resulting element of
$\Norm_G(D)/M$ has the indicated $p$-power order. Indeed
the shift acts on the cyclic group of order $Lp^\nu$ by
the $q^{2h}$th power or its inverse, and a permutation of
$p$ orbits permutes $p$ independent cyclic groups. Since
the dual representative preserves $t_M$, the element preserves
the rational series of $\lambda$.

For ordinary characters apply the equivalence for rational series of
Eteve~\cite[Theorems~5.10.1 and~5.12.5, Remark~5.10.2,
Proposition~5.11.1 and (25)]{ar250104113} to $\mathbf{M}$. Use the argument under \emph{Exactness} in Section~\ref{bcnew:levi}, with the coefficient prime chosen as in the paragraph immediately preceding it. On the connected
endoscopic group the permutation preserves the orbit of the
unipotent character under the component group. Indeed the
factors of the centraliser for the nontrivial weights are
tori, and the permutation fixes every root of the factor on the
fixed space. A different choice of rational isomorphism gives
the same orbit. Inner-diagonal automorphisms fix the unipotent
characters of the connected group, by the argument on central
isogenies in
the proof of Lemma~\ref{bcj:series}. To apply the theorem a rational
automorphism can first be made to preserve an $F$-stable Borel
subgroup and maximal torus by inner conjugation. The character group of the rational
component group acts transitively on the ordinary irreducible
characters over this orbit. Indeed the rational component group
is a subgroup of the Klein four-group. By Clifford theory the
characters over the orbit correspond to
the irreducible projective representations of the stabiliser
for one multiplier. Tensoring by linear characters is transitive
on these, as is seen by decomposing the tensor product of the
dual of one with another. Characters of the stabiliser extend.
The permutation acts trivially on the rational component group.
Indeed the dual normaliser element, after correction in the dual
Levi subgroup, centralises $s_M$. Its conjugation acts trivially
on the component group of the full centraliser, which is abelian,
and the Levi component group embeds in it. Thus on the characters
over the given orbit the permutation commutes with tensoring
by every linear character of the rational component group.
This holds also for the twist in~\cite[Theorem~5.12.5]{ar250104113}.
A permutation commuting with a transitive abelian group of
permutations belongs to that group, since its value at one point
determines it. Here the group has order a power of $2$, whereas
the normaliser element has $p$-power order modulo $M$.
It therefore fixes $\lambda$ and stabilises $c$.
A rotation or cycle acting nontrivially on $D$ would thus give a nontrivial $p$-element
in the inertial quotient of an abelian defect group. This is impossible by~\cite[Theorem~6.7.6(v)]{Linck}.
It follows first that
$\nu=0$ everywhere and then $w<p$.

The action on the nontrivial weights permutes the $w$ orbits and
on each is given by a power of $q$ and possibly inversion, since the
weights in that orbit are exactly the translates of one generator
by $\langle q,-1\rangle$. For odd $h$, $\langle q,-1\rangle=
\langle Q,-1\rangle$ on $C_L$, giving the required bound.
For even $h$ the multiplicity is $1$. Start each orbit at
a weight on which $t_M$ acts as $1$. Any element of
$\Norm_G(D,c)$ fixes $\lambda$, the unique ordinary character of $c$
trivial on $D$, and hence preserves its rational series. On
the dual side, after correction in the dual Levi, it belongs
to the rational centraliser of $s_M$ in $\mathbf{G}^*$. One
can represent the operation on the coordinates for the nontrivial weights by a
signed permutation, using the dual action of the Levi
normaliser, since these coordinates are tori. Thus the powers
of $q$ on different orbits must either all be even or all be
odd. The latter possibility exchanges the two eigenspaces of $t_M$.
The geometric centraliser in the adjoint group has four components.
An isometry lifting an element of this centraliser either preserves
both eigenspaces or interchanges them. In the first case the
determinants on the two spaces are equal, and the kernel of both
determinants is connected. Exchanging corresponding vectors of orthonormal bases
of the two spaces has determinant $(-1)^{2a}=1$. The commutator with a fixed lift of $s_M$
in the simply connected cover embeds the component group into the
centre of the cover, since the centraliser of the lift is connected
(Digne and Michel~\cite[Remark~11.2.2(ii)]{DM20}). Thus the components form a
Klein four-group. The component acting by isometries of determinant $-1$ on both
spaces gives the involution $z_v$, since the lifted commutator
projects to $1$. The two interchanging components give central
elements projecting to $-I$. In minus type these latter central
elements are interchanged by $F$, so the component corresponding
to $z_v$ is the only nonidentity rational component. This proves~\eqref{dx:E}.
\end{proof}

Let $\varepsilon$ be the linear character of $W$ taking the value $-1$ on a generator of each cyclic factor of the base group $C_m^w$ and $1$ on permutations, and let $W^+=\ker\varepsilon$.
In the rational Jordan decomposition below, let $b_K$ be a
unipotent block of $K=\Omega_{2a}^\epsilon(Q)$ covered by the
block corresponding to $b$ after factoring out the common image
of the kernels of the vector representations of the two spin
factors in the endoscopic group. For odd $h$ consider the core
of $b_K$ and for even $h$ its cocore as in
Section~\ref{bo:sec}. Let $W_c=W^+$ for a degenerate symbol,
including the empty symbol, and $W_c=W$ otherwise.
Write $B=k[D\rtimes E]$. The actions on $B$ are described below up to
isomorphism of the corresponding bimodules.

\begin{lemma}\label{dx:global}
Suppose $w\ge2$. Then for a suitable choice of $b$ in its orbit
under diagonal automorphisms there is a two-sided tilting complex
inducing a derived equivalence between $kGb$ and $B$ with the
following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Diagonal automorphisms stabilising $b$ act by linear
characters of $E$. These characters form the full dual of $E/W_c$.
\item Each power of $F_r$ that has order prime to $p$ and stabilises $b$
acts on $D$ by $x\mapsto x^v$ for some
$v\in(\mathbb{Z}/L)^\times$ and fixes the basis elements indexed by $E$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use Jordan decomposition for rational series as in the proof of
Lemma~\ref{bcj:series}. Since the dual root datum has no odd
torsion prime, apply Eteve~\cite[Corollary~5.9.2,
Theorem~5.10.1, Remark~5.10.2 and Proposition~5.11.1]{ar250104113}. For exactness use the projective generators constructed under \emph{Exactness} in Section~\ref{bcnew:levi}.
Thus the rational series is
Morita equivalent to the unipotent part of the rational
endoscopic group $J$. For an isogeny as in
\cite[Definition~5.12.1]{ar250104113} preserving the series,
choose an isomorphism taking the image of the rational component
back to that component. By \cite[Theorem~5.12.5]{ar250104113}
the action on $J$ so obtained must be composed with the twist by
the inverse of the character in \cite[(25)]{ar250104113}.
For powers of $F_r$ this character is trivial.
For diagonal automorphisms the characters exhaust the dual of
the rational component group $\Lambda$, by Lang's theorem for
the torus and the perfect pairing in \cite[\S5.12.2]{ar250104113}.
Evaluating the natural
isomorphism on the regular module, with its endomorphisms by
right multiplication, gives an isomorphism of bimodules. By
the commutator calculation in Lemma~\ref{dx:physical},
$\Lambda$ is generated by the component acting by isometries of determinant $-1$ on both eigenspaces
in minus type and is the Klein four-group in plus type.

\emph{The connected component of the endoscopic group.}
The two eigenspaces of $t$ have dimension $2a$ each. On the two
simply connected factors of type $\mathsf{D}_a$ the character lattice of
the connected endoscopic group consists of pairs of weights
which are both integral or both half-integral, by $P(\mathsf{D}_{2a})$.
Thus the product is divided by $\langle(z_v,z_v)\rangle$,
writing $z_v$ also for the nonidentity element of the kernel of the vector representation in each factor.
Write the Frobenius on the product as
$(x,y)\mapsto(F_1(y),F_2(x))$. On the first factor $F_1F_2$
is a Frobenius map over $\mathbb{F}_Q$ of sign $\epsilon$. Indeed interchanging the
two sets of axes is an even signed permutation. The product
of the two signs after one circuit of the orbit is therefore
the sign of the original group. The fixed points of the connected
component are
\[
 [x,F_2(x)z_v^i],\qquad F_1F_2(x)=x,\quad i=0,1.
\]
Indeed the two coordinates of an $F$-fixed class are carried to
themselves up to multiplication by $(z_v^i,z_v^i)$. Substitution
gives the stated condition on $x$. The element $[1,z_v]$ is central in $J$ since the components
permute the kernels of the two vector representations. The unipotent characters restrict to sums of unipotent characters of the group of fixed points of the connected component.
On these characters $[1,z_v]$ acts trivially, since it acts trivially in Deligne--Lusztig induction from the trivial character of each maximal torus. Factor out the
subgroup it generates and denote the quotient again by $J$.
Since $x$ and $xz_v$ give the same class for each $i$, the image
of the fixed points above is
$K=\Omega_{2a}^\epsilon(Q)$, with $J/K=\Lambda$. The formula
for the fixed points shows that the geometric automorphisms under consideration act
on $K$ by compositions of similarities with field automorphisms, with an additional $q$th
power map when the factors are interchanged. In particular the
component acting by isometries of determinant $-1$ on both eigenspaces induces an improper
similarity. The description follows on
the vector spaces by lifting the two factor isogenies, whose
based diagrams preserve the vector representation, and using
the defining form up to scalar. A similarity defined up to a
scalar over $Q$ has a rational representative by Lang on the
scalars. This also describes the two $\mathsf{D}_2$ factors by their
orthogonal realisation.

The unipotent blocks of $K$ correspond to those of the special
orthogonal group by the central isogeny argument in the proof of
Lemma~\ref{bcj:series}. If the weight is $j$, then the defect
order is at least $L^j$, with equality at $j<p$. Indeed in
the unipotent $h$-cuspidal pair the $j$ torus factors are
$\mathrm{GL}_1(Q^e)$ or $\mathrm{GU}_1(Q^e)$ for odd or
even $h$ respectively. Their central $p$-parts are contained
in a defect group by Cabanes and Enguehard~\cite[Theorem~22.9(ii)]{CE04}. Here $p$
is odd and good and there is no triality twist. For the equality
at $0<j<p$ use Section~\ref{bo:sec}. Weight $0$ gives defect
$0$. Passing to a covering block of $J$ preserves the defect order
since $|\Lambda|$ is prime to $p$. The largest Cartan elementary
divisor is preserved by the Morita equivalence and equals $L^w$.
Thus $j\le w<p$ and consequently $j=w$.

\emph{The normaliser in the endoscopic group.}
Choose a maximal Brauer pair $(P,\beta)$ in $K$ with
$P=C_L^w$ given by the orbits of nontrivial weights over $\mathbb{F}_Q$. The fixed space has rank
$a-ew$, with sign $\epsilon$ for odd $h$ and $\epsilon(-1)^w$
for even $h$. Write
$T'$ for the product of the Hall $p'$-subgroups of the $w$ tori and
$V_0$ for the fixed space. With $\operatorname{sn}$ denoting
spinor norm, $\Cent_K(P)=P\times C'$, where
\[
 C'=\{(t,g)\in T'\times\mathrm{SO}(V_0)
              \mid \operatorname{sn}(t)\operatorname{sn}(g)=1\}.
\]
The projection to $\mathrm{SO}(V_0)$ is onto, since the spinor
norm on $T'$ is surjective as shown below. Compose the
chosen unipotent character of defect $0$ on $\mathrm{SO}(V_0)$
with this projection. The resulting character is irreducible, of defect $0$ since the
kernel has order prime to $p$, and agrees with the restriction
of its product with the trivial character of $T'$. Together with
the trivial character of $P$ it belongs to $\beta$ by the maximal
pair calculation in Section~\ref{bo:sec} and central projection.
When the symbol on $V_0$ gives two characters, either may be used
in choosing the maximal pair.
They are conjugate in $\Norm_K(P)$ since a rotation of odd parity
compensates for an isometry of determinant $-1$ on $V_0$. The image of $\Norm_K(P,\beta)$
on $P$ is $W_c$ by the determinant calculation of
Section~\ref{bo:sec}. To adjust the spinor norm one may use the
Hall $p'$-subgroup of any of the $w$ tori. Indeed the inverse
image of the corresponding algebraic maximal torus in the spin
group of its orthogonal summand is a connected torus. Lang's theorem gives surjectivity
of the spinor norm, which is unchanged on passing to the
Hall $p'$-subgroup since $p$ is odd.

Every component stabilises the block of $K$. Indeed the field
automorphism $F_r$ fixes each unipotent character of the
full orthogonal group by Lemma~\ref{bo:field}. Hence it preserves
the orbit under the full group of each unipotent character of the
special orthogonal group.
Proper similarities fix the unipotent characters, which come
from the adjoint group. An isometry of determinant $-1$ preserves the block by the
determinant calculation above, including when the fixed space is zero.
Thus every component preserves the $K$-conjugacy class of $(P,\beta)$.
For $I=\Norm_J(P,\beta)$
the action on $P$ contains $W$. To realise an element of odd parity take
the component acting by isometries of determinant $-1$ on both eigenspaces
when $W_c=W^+$. A proper
similarity centralising the $w$ tori gives the required
multiplier by scaling one side of each summand of plus type or by using
the norm on each summand of minus type, and by the corresponding
construction plane by plane on the fixed space. The remaining
spinor norm is corrected as above. Proper similarities fix the
chosen character on the fixed space, since it comes from the
adjoint group and the similarity acts by an element of that group. Components preserving the two factors
have actions in $W$, and an exchanging one adds the common
$q$-power. For odd $h$ this belongs to $W$. For even $h$
it occurs only in the split case and gives the other coset in
\eqref{dx:E}. Consequently the image of $I$ is $E$ and
\[
          \Lambda_0=\operatorname{im}(\Cent_I(P)\to\Lambda)
              =\ker(\Lambda\longrightarrow E/W_c).
\]
In particular if $u$ is adjoined and $W_c=W^+$ then $w$
is even, as also follows from the positive sign of the fixed space for
a degenerate symbol.

The transformations under consideration normalising $P$ preserve $C'$ since they preserve $V_0$ and permute the tori on the other summands and hence their Hall $p'$-subgroups.
The representation of $C'$ just obtained extends to the semidirect
product of $I$ by those geometric automorphisms of $J$ described above which stabilise
$(P,\beta)$.
Indeed use the corresponding ordinary unipotent character of
the group of rational points of the adjoint group on the fixed
space. Its composite with the map from $\mathrm{SO}(V_0)$ gives
the chosen character by Cabanes and Enguehard~\cite[Proposition~15.9]{CE04}.
Extend to the stabiliser in the group with field and diagram operations
by Sp\"ath~\cite[Theorem~3.3]{Sp25}, with the connected
subgroup equal to the adjoint group itself. In split rank $2$ use the tensor products
of the extensions for the two groups of rank $1$, interchanging equal factors.
In nonsplit rank $2$ use the single group of rank $1$ over the
field $\mathbb{F}_{Q^2}$. In ranks $0$ and $1$ use the trivial
representation. In ranks at least $2$ the induced action
on the rational adjoint group is well defined. Indeed the
compositions of similarities with field automorphisms on $V_0$ induce field, diagram and
inner automorphisms of that group. Their action on the
image of $\mathrm{SO}(V_0)$ is determined by conjugation on
$C'$ and its surjection onto $\mathrm{SO}(V_0)$. It determines
the action on the adjoint group, since this image contains
the product of the simple groups of Lie type and its
centraliser in the rational adjoint group is trivial.
Here $Q=q^2\ge9$, so the rank-one groups in the cases above
are also simple modulo their centres. The induced action
stabilises the chosen character by the bijection on
unipotent characters under the central isogeny. Composing
the extension with this action gives the desired representation.
On $C'$ the action is by the image of its projection to
$\mathrm{SO}(V_0)$ in the adjoint group.
Reduction of an invariant lattice restricts to the specified simple
module of $C'$ by defect $0$.

The primitive central summands of $\Br_P(b_K)$ in $k\Cent_K(P)$ are the conjugates of
$\beta$ under $\Norm_K(P)$. Thus $\beta$ is a full idempotent in
$k\Norm_J(P)\Br_P(b_K)$, and the corner is $kI\beta$ since every
element of $\Norm_J(P)$ outside $I$ conjugates $\beta$ to an orthogonal idempotent.
Brauer correspondence pairs the blocks of $k\Norm_J(P)\Br_P(b_K)$
with the blocks of $J$ covering $b_K$, since $|J:K|$ is prime to $p$.
The group $\Cent_I(P)/C'$ has central
Sylow $p$-subgroup $P$, hence a characteristic Hall complement $Z_0$.
It maps isomorphically to $\Lambda_0$ and is central in $I/C'$
since $\Lambda$ is abelian and the map
on $Z_0$ is injective. On removing $Z_0$ one has
$P\rtimes E$, by Schur--Zassenhaus. More explicitly, the
extended representation $\rho$ gives an isomorphism from the
corner to a matrix algebra over $k[I/C']$, induced by
$i\mapsto\rho(i)\otimes iC'$ for $i\in I$. This is bijective
on every $C'$-coset by defect $0$. Thus the summand for the trivial
character of $Z_0$ is a matrix algebra over $B$, a single block
since $P$ is normal and self-centralising in $P\rtimes E$.
Here choose an isomorphism $P\simeq D$ by pairing the cyclic
factors in the order used in~\eqref{dx:E}.
The other summands are its translates by the characters of
$\Lambda$. Those stabilising it induce precisely the dual
of $E/W_c$ on the basis of $E$. A geometric automorphism preserving
$b_K$ can be composed with conjugation by an element of $K$
to stabilise $(P,\beta)$. To interchange the two
characters of the group on the fixed space, combine an isometry
of determinant $-1$ there with a rotation of odd parity and correct the
spinor norm as above. The automorphism preserves the summand for
the trivial character of $Z_0$ since it acts by $\rho$ on the matrix
factor and preserves $Z_0$. For a field automorphism raising coordinates
to the $r^d$th power the action on $P$ modulo $W$ is the scalar
$r^d$ or $r^dq$, according as the two factors are preserved or
interchanged. Indeed the semilinear map raises eigenvalues to this
power, up to the permutations, $Q$-powers and inversions of the
weights. After composing with an element of $E$, the action on $P$
is scalar. By Schur--Zassenhaus an element of $P$ conjugates
the image of the chosen complement to that complement. The action on that complement
is trivial since $E$ acts faithfully on $P$.

\emph{The equivalence for the covering blocks.}
The equivalence for $K$ intertwines these
actions. On the unipotent blocks factor out $\Zent(K)$
from both $K$ and $J$, so that $K$ is centreless. This subgroup
is normal in $J$ and acts trivially on the unipotent blocks. Every
element of odd order in the quotient of $K$ lifts uniquely to an
element of odd order in $K$ across this central $2$-kernel. Hence
the inverse image in $J$ of the normaliser of the image of $P$ is
$\Norm_J(P)$. Apply the result on graded derived equivalences
compatible with the Brauer map for $K$ to an extension containing $J$.
Include the geometric actions on $J$ of the diagonal automorphisms
and of the powers of $F_r$ of order prime to $p$ preserving the
rational series and $b_K$. For the diagonal automorphisms the
geometric action preserves $b_K$ and is trivial on $\Lambda$.
Indeed conjugation by a lift in the torus fixes the torus and
induces the identity on the Weyl group. In the construction
of the endoscopic group in~\cite[\S2.5]{ar250104113} it acts by
the same torus conjugation on the root groups and on the lifts
of the Weyl elements. The rational representative can be corrected
by an element of the connected component by Lang's theorem,
as in Lemma~\ref{bcj:series}. This gives a proper similarity on
$K$, which fixes the unipotent characters.
Let $\Sigma\le\Aut(J)$ be generated by these geometric
automorphisms and the inner automorphisms of $J$.
Take the extension
\[
 (J\rtimes\Sigma)/
     \{(x^{-1},\operatorname{Int}(x)):x\in K\}.
\]
The subgroup in the denominator is normal and meets $J$ trivially. The image in
$\Out(K)$ is generated by products of diagonal automorphisms,
diagram automorphisms preserving the vector representation and
field automorphisms of $p'$-order over $\mathbb{F}_Q$.
Indeed passing from $f$ to $2f$ or $4f$ multiplies the orders
of the field automorphisms by powers of $2$. This outer image
therefore has order prime to $p$, since the orders of the diagonal
group and the allowed diagram group are powers of $2$. The kernel
of restriction from $\Sigma$ to $\Aut(K)$ acts faithfully on
$\Lambda$. Indeed if $\gamma$ in this kernel
acts trivially on $\Lambda$, then
$j^{-1}\gamma(j)\in K\cap\Cent_J(K)=\Zent(K)=1$ for every
$j\in J$. Since the subgroup of $\Lambda$ corresponding to
$z_v$ is preserved, this kernel has order at most $2$. Indeed inner
automorphisms act trivially on $\Lambda$. The field automorphisms fix
$z_v$ on the simply connected cover of the dual group, and the
commutator map in Lemma~\ref{dx:physical} is equivariant for
these maps and unchanged under inner conjugation.
Thus $K$ has $p'$-index in the extension, this index being
$|J:K|\,|\Sigma:\operatorname{Int}(K)|$. Apply
Proposition~\ref{dnew:linear}, \ref{dnew:quadratic} or
\ref{dnew:unipotent} at $Q$. In rank $3$ the two types are $\mathsf{A}_3$
and ${}^2\mathsf{A}_3$, so use Section~\ref{ta:sec}. In rank $2$ the
nonsplit group modulo its centre is $\mathrm{PSL}_2(Q^2)$ and has
cyclic Sylow $p$-subgroups. In the split case the quotient is
$\mathrm{PSL}_2(Q)\times\mathrm{PSL}_2(Q)$. In this case apply
Proposition~\ref{prop:cyclicdef} and Lemma~\ref{dnew:prod}.

Restrict the grading to $J/K$. By compatibility with the Brauer
map, the equivalence carries each covering block idempotent to
its Brauer correspondent. Indeed their images agree modulo the
graded radical of the centraliser of the identity component. This
radical is nilpotent, and central idempotents congruent modulo
a nilpotent ideal coincide. For each
of the geometric automorphisms just considered choose a representative
in the extension normalising $(P,\beta)$, as above. Since $J$ is
normal, multiplication on the left by this representative and on
the right by its inverse preserves the restricted complex and
intertwines the two conjugation actions. In particular, since
the local summand for the trivial character of $Z_0$ is fixed,
so is the corresponding covering block. A character of $\Lambda$
acts on the restricted complex by multiplying the homogeneous
pieces by its values, intertwining the two character twists. Projecting onto the chosen
covering block intertwines every action stabilising it. Thus the
calculation for the normaliser applies to the covering blocks
of $J$. For a diagonal automorphism the geometric action on
$P$ belongs to $W$ after stabilising $(P,\beta)$, since there
is no field action or interchange of factors. The calculation
above with the complement therefore gives the identity on $B$
up to inner automorphisms. The twists in~\cite[(25)]{ar250104113}
give every character of $\Lambda$. Thus one may choose the block
corresponding to the trivial character of $Z_0$.
For powers of $F_r$ there
is no character twist. In split
type the graph automorphism fixing the vector node interchanges
the two central characters nontrivial on $z_v$, since
it fixes $z_v$ and interchanges the two other central
involutions, and $z_v$ acts by $-1$. Thus it cannot fix the block.
In minus type the graph automorphism is already a power of the
field automorphism.
This proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{dx:main}]
It suffices to assume $w\ge2$ by Proposition~\ref{prop:cyclicdef}.
Replace $b$ by the block chosen in Lemma~\ref{dx:global}
and conjugate the outer action by the same diagonal automorphism. This leaves the action
on the diagram unchanged. For the extension take first
\[
       G_1=\{x\in\mathbf{G}\mid x^{-1}F(x)\in \Zent(\mathbf{G})\}.
\]
The map $x\mapsto x^{-1}F(x)$ is a homomorphism on $G_1$ since
its values are central. It gives $G_1/G\simeq \Zent(\mathbf{G})$ by
Lang's theorem. Moreover $G_1$ maps onto the rational adjoint
group, so induces all diagonal automorphisms. Adjoin a cyclic
group of order $(4f)_{p'}$ whose generator acts by
$F_r^{f_p}$, where $f_p$ is the
$p$-part of $f$. This action may have a kernel. Indeed $F^2=F_r^{2f}$
sends $x$ to $xzF(z)$ for $z=x^{-1}F(x)$. As $\Zent(\mathbf{G})$
has exponent $2$, $F^4$ fixes $G_1$ pointwise. The powers of
$F_r$ fix the centre pointwise since $r$ is odd. Take the
stabiliser $A$ of $b$ in this extension,
after the choice in Lemma~\ref{dx:global}. The group $A/G$ is abelian,
generated by diagonal involutions and at most one field
automorphism. Indeed if the product of a diagonal and a field
automorphism fixes $b$, then the field automorphism preserves the
rational series since the diagonal automorphism does. It also
preserves $b_K$, since the diagonal automorphism only permutes
the covering blocks of $b_K$. Hence it fixes the chosen summand
for the trivial character of $Z_0$ by the proof of Lemma~\ref{dx:global}.
By Steinberg~\cite[3.2--3.6]{Stein60}, the automorphisms of the simple quotient are generated
by inner, diagonal, field and graph automorphisms. Their lifts
to $G$ are unique when they exist, since $G$ is perfect. The
graph calculation in Lemma~\ref{dx:global} leaves only diagonal
and field automorphisms modulo inner automorphisms for stabilisers
fixing the vector node. The field image of a group of order
prime to $p$ is contained in the subgroup generated by $F_r^{f_p}$.
Thus this extension suffices by Lemma~\ref{lem:change}.

\emph{The action on the Brauer correspondent.}
In the coordinates of Lemma~\ref{dx:physical} the inertial quotient $E'$ is
contained in $E$. Apply
\eqref{bcnew:hh} to the original block and, using the derived
equivalence, to $B$. The inclusion
$S^E\subseteq S^{E'}$ is an equality in every degree, by
equality of dimensions. Here $S=\mathrm{H}^*(D,k)/\sqrt0=k[X_1,\ldots,X_w]$,
where each $X_i$ has cohomological degree $2$ and comes from
the corresponding cyclic factor. By the fixed field argument
in the proof of Lemma~\ref{dnew:deck}, $E$ acts faithfully on
$S$ and equality of the invariant rings gives $E'=E$.

The centraliser $M$ splits as $D\times M_0$. Indeed project to
the linear and unitary factors on the nontrivial weight spaces
and take the $p$-parts of their determinants. On each corresponding
cyclic factor of $D$ this is the power $b_0$, equal to $1$ or $2$
by Lemma~\ref{dx:physical}. Raising to the inverse power modulo
$L$ therefore gives a retraction onto $D$. Its kernel $M_0$ is
invariant under $\Norm_A(D)$, since these automorphisms permute
the weight spaces, take
duals and apply field powers. The distinct conjugates of $c$ under $\Norm_G(D)$
sum to $b'$, so $c$ is full in $k\Norm_G(D)b'$. In its corner, removing the
matrix factor for the block of defect $0$ of $M_0$ leaves a
crossed product of $kD$ by $E$. Indeed in the component
of any element of $E$, multiply a representing unit by
a matrix implementing the inverse of its conjugation
on the matrix factor. The resulting unit centralises that
factor. Thus the centraliser of the matrix algebra has
a unit in every degree and identity component $kD$. Since $|E|$ is prime to $p$,
averaging on successive radical layers gives
$\mathrm{H}^2(E,1+J(kD))=0$. The multiplier can therefore be chosen with
values in $k^\times$. Each nonidentity rotation on one
coordinate and each transposition of two coordinates is a
reflection on $\Omega_1(D)$, since the rotations have the same
orders modulo $p$. These elements generate $W$, and the only
additional generator in~\eqref{dx:E} is a scalar. Thus
Proposition~\ref{prop:cartanpower}\textup{(i)} applies, since
$w\ge2$ and Lemma~\ref{dx:global} gives the untwisted group algebra for
the same action. The multiplier can be split by rescaling the
homogeneous units, preserving $kD$ pointwise and each component
of the $E$-grading as a subspace.

Compare the actions on the specified block $b$ of the spin
group. In particular $z_v$ must still act by $-1$. The
averaging in Lemma~\ref{dx:global} applies to the unipotent
blocks of the endoscopic group. For the spin group a subgroup of the centre may be
factored out only if it lies in the
kernel of the given central character. If such a subgroup
$Z$ is normal in the extension, then its averaging idempotent $e_Z$
acts as the identity on both $b$ and $b'$, since the Brauer map
at $D$ fixes $e_Z$. This gives graded isomorphisms
$xZ\mapsto xe_Z$ from the corresponding ideals in the two quotient group algebras
to the original ideals. Indeed $D$ is the unique Sylow $p$-subgroup
of $DZ$, and an element centralising $D$ modulo $Z$ centralises
$D$ since the commutator gives a homomorphism $D\to Z$. Thus the
isomorphisms also commute with the Brauer maps.

Each degree of $A/G$ has a representative stabilising $(D,c)$ by
conjugacy of maximal pairs in $G$. Its action on $D$ agrees modulo
$E$ with the power $x\mapsto x^v$ on $D$ induced on $B$ under
the equivalence of Lemma~\ref{dx:global}. Indeed a linear character of $E$ acting on $B$ fixes the image
of group cohomology under the diagonal embedding. The two
character values on $(g,g^{-1})$ cancel. Augmentation splits
the inclusion of the trivial summand in the conjugation module
$k[D\rtimes E]$, also as an algebra map. The induced map on
cohomology modulo nilpotents is therefore injective. It is
surjective by~\eqref{bcnew:hh} and equality of graded
dimensions, since restriction induces an isomorphism from the
group cohomology onto $\mathrm{H}^*(D,k)^E$ by the coprime index. On a
cyclic factor, restriction along the $v$th power map multiplies a
class in degree $2$ by $v$. Indeed if $x$ lifts a generator in the
central extension defining this class, then $x^L$ represents the
class in the additive group of $k$. A lift of the $v$th power of
the generator is $x^v$, with $L$th power $v x^L$. Thus a common power acts by a scalar in each
degree of $S^E$. A graded isomorphism preserves this scalar, so by
naturality of~\eqref{bcnew:hh} the action of the chosen representative
gives the same scalar on $S^E$. Dividing its action on $D/pD$ by the
specified power gives an element fixing $S^E$
pointwise, hence an element of $E$ by the fixed field theorem.
Here the degree-two generators can be read in
$\operatorname{Ext}^1_{\mathbb{Z}}(D,k)$, with $D$ written
additively. Indeed the classes of abelian extensions form
this subgroup of $\mathrm{H}^2(D,k)$ and the $L$th powers of lifts
of the generators give its coordinates. They transform
linearly under change of generators and give the polynomial
generators modulo nilpotents.
The equality lifts modulo $L$. The image of $\Norm_A(D,c)$ on
$D$ contains $E$ with index prime to $p$. The scalars above
also have order prime to $p$, since $r^{2hf}=Q^h\equiv1\bmod L$,
$p\nmid 2h$ and the exponents of $r$ are multiples of $f_p$,
even with the possible additional factor $q$. Thus adjoining
these scalars still gives a group of order prime to $p$. Reduction
modulo $p$ is injective on this group.

Multiply the representative by a suitable element of
$\Norm_G(D,c)$. Its action on $E$ is
now trivial by faithfulness. The matrix algebra of the block
of defect $0$ of $M_0$ is preserved. Conjugating by a unit of
this matrix algebra makes the action on it trivial and preserves
the action on $D$. On its centraliser in the corner this therefore
gives an automorphism which acts by $x\mapsto x^v$ on $D$
and preserves every $kD e$, $e\in E$. The coefficients
multiplying the $e$ form a cocycle with values in $(kD)^\times$.
Its image in $1+J(kD)$ is a coboundary by averaging on the
radical layers. Thus only a linear character of $E$ remains.
The image of the trivial module determines this character,
so it is unchanged by inner corrections. On the cyclic
subgroup generated by the field automorphism in $A/G$ the
action on $B$ obtained from $b$ fixes the elements of $E$ by
Lemma~\ref{dx:global}. Hence
Proposition~\ref{prop:cartanpower}\textup{(ii)} makes the
character arising from the normaliser block trivial. On degrees
represented by diagonal automorphisms, $v=1$. On each side
this therefore gives a homomorphism from this subgroup of $A/G$
to the group of linear characters of $E$. The characters have
order dividing $2$.

\emph{Characters induced by diagonal automorphisms.}
Take a degree of order $2$ represented by a diagonal automorphism
and let $I$ be the inverse
image of its cyclic subgroup in $A$. Write $\chi,\theta$ for
the characters arising from $b$ and $b'$, respectively. Compare
$kIb$ and $k\Norm_I(D)b'$. In each case induction of the tilting
generator gives a derived equivalence with the corresponding crossed
product over $B$ as in the proof of Proposition~\ref{prop:cartanpower}.
As in the calculation following Lemma~\ref{bcnew:commute}, one
can take a homogeneous unit $v$ implementing the twist with
$v^2=1$, since $\Zent(B)$ is local and $p$ is odd. For the
trivial character the crossed product is the direct product
of two copies of $B$. For a nontrivial character $\psi$ the
same calculation gives the full idempotent $(1+v)/2$ with
corner $k[D\rtimes\ker\psi]$.
By~\eqref{eq:classdiv} and faithfulness, $|D|$ occurs as an
elementary divisor of the Cartan matrix twice in the first case and
once in the second.
Lemma~\ref{lem:upperdivisors} gives
$\chi=1$ if and only if $\theta=1$.

For nontrivial $\chi$ each of $kIb$ and $k\Norm_I(D)b'$ is therefore a single block algebra, and the two blocks are Brauer correspondents.
Their Hochschild cohomology rings modulo nilpotent elements have the same graded dimensions by~\eqref{bcnew:hh},
so $S^{\ker\chi}$ and $S^{\ker\theta}$ do also. As $p$ is odd,
$S^{\ker\chi}$ is the direct sum of $S^E$ and the space of
relative invariants $f\in S$ satisfying $ef=\chi(e)f$ for every
$e\in E$, and similarly for $\theta$.
Thus the two spaces of relative invariants have equal dimensions
in each degree.

For $w=2$ reflections can also be counted. Write $s_0$ for the
transposition. The multiplicities of $L$
in the two Cartan matrices for the covering blocks agree by
Lemma~\ref{lem:upperdivisors}. By~\eqref{eq:classdiv} these
are the numbers of conjugacy classes of reflections in
$\ker\chi$ and $\ker\theta$, respectively. In a monomial
group on two coordinates, a diagonal reflection has just
one entry equal to $1$. A matrix interchanging the coordinates
is a reflection precisely when the product of its two nonzero
entries is $1$. Both criteria hold modulo $L$ since
the nonzero entries belong to a $p'$-subgroup of the unit group.

In computing polynomial degrees give each $X_i$ degree $1$.
First let $E=W$. A character of order dividing $2$ is determined
by its values on a generator of one cyclic factor and on a
transposition, since all cyclic factors are conjugate. The only
possible nontrivial character arising from $b$ is $\varepsilon$
by Lemma~\ref{dx:global}. The least degrees of nonzero relative
invariants for $\varepsilon$, the sign of the permutation and
their product are respectively
\[
           mw/2,\qquad m\binom w2,\qquad mw/2+m\binom w2 .
\]
Indeed the exponents are all congruent modulo $m$ to $m/2$
for either character nontrivial on the rotations and to $0$
for a character trivial on the rotations.
After removing the factor $(\prod X_i)^{m/2}$ in the first case,
the polynomial in the $X_i^m$ is symmetric or alternating. An
alternating polynomial is divisible by the Vandermonde determinant,
since it vanishes when two variables coincide.
Only when $w=2$ does another character, the sign of the
permutation, have the same least degree as $\varepsilon$. In that case write $\zeta$ for a generator
of $C_m$. In $\ker\varepsilon$
the two diagonal exponents have even sum. The diagonal
reflections give $m/2-1$ classes under interchange. The
reflections $\operatorname{diag}(\zeta^a,\zeta^{-a})s_0$
give two classes, since conjugation by the diagonals adds
all even residues to $a$ and $s_0$ negates it. This gives
$m/2+1$ classes, whereas the kernel of permutation sign
is diagonal and has $2(m-1)$ reflection classes. Thus for
$m>2$ the numbers of classes distinguish the two characters.
For $m=2$ the matrix $H=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
satisfies $H^2=2I$.
It is invertible modulo $L$, and conjugation by $H$ interchanges
$s_0$ and $\operatorname{diag}(1,-1)$. Thus $H$ normalises $W$
and exchanges the two characters. Since both homomorphisms on
the diagonal subgroup have the same kernel, this one change of
coordinates on the side of the Brauer correspondent suffices when required. It
commutes with every scalar.

Suppose now $E=W\langle u\rangle$ with $u\notin W$. Write
the values of a character of order dividing $2$ on a base
generator, a transposition and $u$ as $(-1)^i,(-1)^j,(-1)^l$,
where $i,j,l\in\{0,1\}$.
Thus $iw$ is even since $u^2=QI$ and $Q$ generates $C_m$.
Let $N=\binom w2$. The least polynomial degree of a nonzero
relative invariant for this character is
\begin{equation}\label{dx:degree}
      \frac{mw}2i+mNj+
        m\left(\left(l+\frac{wi}2+Nj\right)\bmod 2\right).
\end{equation}
Indeed $u$ negates the $X_i^m$ and contributes $(-1)^{wi/2}$
on $(\prod X_t)^{mi/2}$ and $(-1)^{Nj}$ on the $j$th power of
the Vandermonde determinant. If the resulting sign differs from $(-1)^l$, then an odd
degree in the $X_i^m$ is necessary, and their sum suffices.
The characters arising from $b$ have $j=0$ by Lemma~\ref{dx:global}.
For odd $w\ge3$ one has $i=0$ and $N>1$. For even $w\ge4$ the
degrees for $j=0$ divided by $m$ are $0,1,w/2,w/2+1$, all
distinct and less than $N$. Since the degrees for $j=1$ are at
least $mN$, formula~\eqref{dx:degree} distinguishes each
character with $j=0$ from all others for $w\ge3$.

Let $w=2$. The image of the diagonal group for $b$ is generated
by $\eta=(0,0,1)$ and, when $W_c=W^+$, also by $\xi=(1,0,1)$,
by Lemma~\ref{dx:global}. In the latter case $\eta\xi$ has least
degree $2m$, and its image is determined by those of the two
generators. The nontrivial characters of least degree $m$
in~\eqref{dx:degree} and the numbers of conjugacy classes of
reflections in their kernels are
\[
\begin{array}{c|ccc}
 \psi & \eta & \xi & \rho=(0,1,1)\\ \hline
 \text{reflection classes in }\ker\psi &m&m/2+1&m .
\end{array}
\]
Indeed $q$ has order $2m$ modulo $L$, and $Q=q^2$ generates
$C_m$. The kernel of $\eta$ is $W$, with $m-1$
diagonal classes and one class of reflections interchanging
the coordinates. Every element of $E$ has the form
$\operatorname{diag}(q^a,q^b)s_0^v$ with $a,b$ of the same parity
and $v=0,1$. Its value under $\xi$ is $(-1)^{(a+b)/2}$. Hence
the kernel of $\xi$ is given by $a+b\equiv0\bmod4$ and there
are $m/2-1$ diagonal classes. For
$b=-a$ and $v=1$ conjugation preserves the parity of $a$,
and conjugating by $\operatorname{diag}(q^c,q^{-c})$
adds $2c$ to $a$. This gives two classes. For $\rho$ the
exponents $a,b$ are both congruent to $v$ modulo $2$.
There are $m-1$ diagonal classes, since an element with $v=1$
interchanges the coordinates. There is one further class, since
conjugation by $\operatorname{diag}(q^{2c},1)$ adds $2c$ to $a$
on the reflections with $b=-a$, $a$ odd and $v=1$.

Conjugation by $\operatorname{diag}(q,1)$ normalises $E$.
It fixes the rotations and $u$ and takes $s_0$ to
$u\operatorname{diag}(1,Q^{-1})s_0$. On these three characters
it interchanges $\eta,\rho$ and fixes $\xi$. For $m>2$ the
counts distinguish $\xi$ already. For $m=2$ the matrix $H$
used for $W$ above also normalises $E$, fixes $u$, and
interchanges the rotation and permutation signs. Thus it
interchanges $\xi,\rho$ and fixes $\eta$. In this case every
permutation of the three characters is induced by a change
of coordinates. The two homomorphisms from the diagonal group
have the same kernel, so the images of the indicated generators
remain distinct and nontrivial on the normaliser side. For $m>2$
the counts force $\xi$ to correspond to itself whenever it occurs,
and $\eta$ can correspond to either $\eta$ or $\rho$.
For $m=2$ the permutation can be chosen to carry both generators to their counterparts
when both occur. Thus a single change of coordinates intertwines
the characters of $E$ arising from all diagonal automorphisms and
still commutes with every scalar on $D$.

Composing the two-sided tilting complex from $kGb$ to $B$
with the inverse of the equivalence from $k\Norm_G(D)b'$ to $B$
now gives an invariant two-sided tilting complex. Apply
Lemma~\ref{dnew:deck} to each generator of $A/G$ represented
by a diagonal automorphism and each other generator. Indeed the
former acts by a character of order dividing $2$, and each
generator acts on $B$ by a scalar on $D$ and a character on $E$.
Thus each such pair has commuting lifts. There is at most one field generator, so the
lifts of all the generators commute. Rescaling lifts of generators of the cyclic
direct factors of $A/G$ gives a splitting of the central extension
by $k^\times$. Lemma~\ref{lem:coherence} gives the graded derived
equivalence. Since $A/G$ is abelian and $k$ is algebraically
closed, every linear character of a subgroup extends to $A/G$.
Lemma~\ref{lem:character} therefore gives compatibility with the
Brauer map. This proves the proposition.
\end{proof}

\subsection{Both eigenspaces are rational}\label{dnew:dsigns}\label{gr:12.15}

Use the notation $W_i,K_i,\varepsilon_i,h,L$ from
Section~\ref{bcnew:inputs}, with $m=2h$, $W_0=1$ and
$\varepsilon_0=1$. Thus $\varepsilon_i$ is $-1$ on a generator of each
cyclic factor of $C_m^i$ and $1$ on permutations. A field automorphism is said to act by
a scalar if it raises each element of the defect
group $D$ to the corresponding power and fixes every element
of the complement.

\begin{proposition}\label{dnew:rational}
Let $p$ and $r$ be distinct odd primes, let $q=r^f$ with $f\ge1$, and suppose $d=\operatorname{ord}_p(q)>1$.
Let $G$ be a central quotient of $\mathrm{Spin}_{2n}^{\epsilon}(q)$ with $n\ge4$, and let $b$ be a block of $G$ with abelian defect group.
Suppose that the semisimple element of the dual group corresponding to the lift of $b$ to the spin group
has a rational lift to the special orthogonal group with eigenvalues
precisely $1$ and $-1$. Let $G\lhd\mathcal{A}$ with $p\nmid |\mathcal{A}:G|$.
Suppose $\mathcal{A}$ stabilises $b$ and its outer image fixes
the node of the vector representation. Then there
is a graded derived equivalence compatible with the Brauer map
for $b$ and $\mathcal{A}$.
\end{proposition}

Consider first the rational groups in the Jordan
equivalence. Use Eteve~\cite[\S2.5, Theorem~5.9.1,
Corollary~5.9.2, Proposition~5.11.1 and Theorem~5.12.5]{ar250104113}, as in
Lemma~\ref{bcj:series}. The dual groups of type $\mathsf{D}$ have no
odd torsion primes, so the proof under \emph{Exactness} in Section~\ref{bcnew:levi} applies here. Write
\[
       V=\mathrm{SO}_{2n}^\epsilon(q),\qquad
       S=\Omega_{2n}^\epsilon(q),\qquad
       \nu\colon V\longrightarrow\{1,-1\}
\]
for the special orthogonal group, the image of the spin group and the character given by the spinor norm, respectively. Denote the rational lift by $t$.
The kernel of the map from the spin group onto $S$ acts
trivially on the block. Indeed the semisimple element in the dual torus lifts to the dual special orthogonal group, so the corresponding character of the torus factors through the vector representation,
also after multiplication by commuting $p$-elements. In fact a
$p$-element has a unique lift of $p$-power order across the
central kernel of order $2$. This lift is rational and commutes
with $t$ since the commutator has order dividing both $2$ and a power of $p$.
Use the block $b$ on $S$ and a covering block $B$ on $V$.
The corresponding element of the dual special orthogonal group is the stated lift $t$ or $-t$, by restriction of characters of tori under the central isogeny and separation of
series. Indeed by Hiss~\cite[Theorem~3.1]{Hiss90} and Cabanes and Enguehard~\cite[Theorem~9.12(ii)]{CE04} the block of the spin group contains an ordinary
character in the $p'$-series. Choose a Deligne--Lusztig character in which it occurs.
The defining character of the maximal torus factors through the vector representation. Extend the resulting character to
the corresponding maximal torus of $V$ from its
intersection with $S$. This intersection is the image of
the rational points of the maximal torus in the spin group, since any rational
lift of an element in the intersection belongs to that
torus. The extended character
is still of order prime to $p$ since the index is $2$. The resulting Deligne--Lusztig
character composed with the vector representation is the given one, so a covering character
occurs in the induction to $V$. The two possible lifts differ by $-I$,
and all covering blocks are in one orbit under twisting by
$\nu$, which changes the signs.
Write $V_i=\mathrm{SO}(U_i)$, $\widehat V_i=\mathrm{O}(U_i)$
for the groups on the two eigenspaces $U_i$ of $t$. Both dimensions are
positive even numbers. Use the operations
\[
       c,\quad a,\quad \tau,\quad \phi
\]
of an element of $V\setminus S$, a proper similitude of
nonsquare multiplier, an isometry of determinant $-1$ and
the field automorphism $F_r$ preserving the pinning,
respectively. In the extensions under consideration replace
$\phi$ by a generator of the $p'$-part of $\langle\phi\rangle$.
For $a$ the two cosets modulo $S$ in a given coset modulo $V$
differ by $c$, and likewise for $\tau$.
Let $\tau_i$ be reflections on $U_i$, using identical bases and
corresponding reflections for isometric spaces. In that case let
$s$ interchange the spaces. Write
\[
 J=(V_1\times V_2)\rtimes\langle u\rangle,\qquad
 u=(\tau_1,\tau_2).
\]
When the spaces are isometric, the sign of the interchange is the
character of $J\rtimes\langle s\rangle$ with kernel $J$.
Otherwise take this sign to be trivial on $J$.
\begin{lemma}\label{dnew:DJ}
Let $t\in V$ be a semisimple element with eigenvalues precisely $1$ and $-1$.
Then the following hold for the Jordan equivalences for the rational
series of $V$ and $S$ corresponding to $t$ and its image in the adjoint group, respectively, with the actions for $S$ taken up to inner automorphisms.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $V$ the target is the sum of the blocks of $J$ covering
unipotent blocks of $V_1\times V_2$. For $S$ it is the same sum,
with $J$ replaced by $J\rtimes\langle s\rangle$ when the spaces are isometric.
\item The element $c$ acts by the sign of the interchange.
\item The automorphism $a$ acts by a character taking the value $-1$ on $u$, determined up to the sign of the interchange.
\item The graph automorphism $\tau$ acts by a reflection on one space, up to twisting by the sign of the interchange.
\item The field automorphism acts by the field automorphisms preserving
the two pinnings, fixing $u$ and also $s$ when present,
with the reflections chosen as the final interchanges of
the hyperbolic pairs.
\end{enumerate}
\end{lemma}

\begin{proof}
Take a hyperbolic basis over the algebraic closure, using on each space the
identity or a final interchange for the rational structure.
The root subsystem is the union of the two systems on the
separate sets of coordinates. The common torus in
the spin group has character lattice the integral coordinates
enlarged by the simultaneous half-sum. Consequently the
connected endoscopic group is the inverse image of the
product of the two connected groups in the algebraic spin cover. The same conclusion
holds for a plane factor with no roots. In fact the roots
within the two sets give a closed subsystem, so take
the corresponding root groups as the relative pinning. By the
normaliser construction of Eteve~\cite[\S2.5]{ar250104113}, the other
components are obtained by multiplying this connected group
by representatives in the torus normaliser of the spin group
which preserve the semisimple element and the positive subsystem. This gives
the inverse image of the isometries with equal determinants
on the two factors, including permutations preserving the image of $t$ in the adjoint group. Indeed the representatives act by conjugation
on these root groups and on the torus, and multiplication of
representatives gives the same torus factors as in the spin
group. No splitting in the spin group is needed. For the special orthogonal group the torus lattice is integral and this gives the isometries
with equal determinants preserving the ordered pair of spaces.

In the chosen basis the two eigenspaces of $t$ give the two
sets of signs on the torus. Frobenius acts by the $q$-power
map followed on each space of minus type by the interchange
of the last hyperbolic pair. The original Frobenius $F$
uses just the last pair of the whole space in minus type
and no interchange in plus type. Since the signs of the spaces
multiply to the sign of the whole space, the two Frobenius
maps differ by two simultaneous interchanges or by the
identity. This gives the representative of
the rational class. It acts on the connected group and on the
component cosets by the same conjugation construction.
Thus an interchange is rational precisely when the two spaces
are isometric. By Lang's theorem every rational component has
a rational point, since the connected component is stable
under the twisted Frobenius.
More explicitly, the image of the spin group consists of
the elements of this finite group with spinor norm $1$ on
the whole space. The character given by the spinor norm
restricts to $\nu_1\boxtimes\nu_2$ on $V_1\times V_2$, where $\nu_i$
is the corresponding character of $V_i$. The kernel of the vector representation acts
trivially in the unipotent sum. Multiplication by the sum
of the blocks over the unipotent blocks of $V_1\times V_2$
gives an isomorphism from the corresponding algebra of the
kernel of the spinor norm onto that block sum in the full extension.
Indeed twisting by the character given by the spinor norm gives a disjoint
sum on the base, so the argument for central isogenies and
orbits of length $2$ in Lemma~\ref{bcj:series} applies. This accounts also for the
possible spinor norm of the representative of $s$.

The correction in Eteve~\cite[Theorem~5.12.5 and (25)]{ar250104113}
can be read on these components. In the simply laced coordinates
the pairing on the two copies of the quotient of the weight lattice by the root lattice is
the scalar product modulo $\mathbb{Z}$, with Frobenius
coinvariants paired with fixed points. The kernel of the vector representation is generated by the element
represented by $e_1$. The simultaneous reflection $u$ has
commutator $e_1$ with a lift of the semisimple element, since it centralises
$t$ and is outside the identity component of the centraliser. Here injectivity
of the commutator on components follows by connectedness in
the simply connected dual. An interchange has commutator a
half-integral class since it sends $t$ to $-t$. The Lang
image of a lift of $c$ is $e_1$ and that of a lift of $a$ is half-integral,
as dividing the similitude by a square root of its multiplier
gives Lang image in the special orthogonal group equal to $-I$.
Now $e_1\cdot e_1=0$ modulo $\mathbb{Z}$, whereas the pairing
of $e_1$ with either half-integral class is $1/2$. The
character for $c$ takes the value $1$ on $u$ and $-1$ on $s$
if the spaces are isometric. The character for $a$ takes the value $-1$ on $u$. For field and diagram automorphisms preserving
the pinning the correction is trivial.

Represent $c$ by a torus element in one factor. It
acts by an inner automorphism after projection. For $a$
choose a common nonsquare multiplier of $2$-power order
and use proper similitudes with this multiplier, identical
on isometric spaces. The conjugation by these similitudes is
also inner after projection. Indeed for a factor of rank at
least $2$ divide the full isometry group by $\{\pm I\}$ and
project from the extension of the rational adjoint group by
the graph automorphism, as in Lemma~\ref{bcj:series}(c). The
nontrivial character of the quotient on the base separates the
unipotent sums. The rational adjoint element implementing the
similitude belongs to the identity component of the
grading by the determinant. Its projection is still a unit in
that component. A plane
factor uses a similitude centralising the special orthogonal group of the plane.
If the similitude has $2$-power order, then its commutator with the reflection inducing inversion is a $2$-element. This commutator acts trivially on
the principal block of the torus. Taking identical units in identical
factors preserves interchange.

Take $\tau$ on the last pair. Write $\dot w$ for a
lift to the spin group of the even signed permutation used to
change the Frobenius. Its image is defined over the prime field
and commutes with the last interchange. Here take
each $\tau_i$ to interchange the final two dual lines of
$U_i$. Thus the entrywise field automorphism fixes $u$
and the permutation $s$ of identical spaces whenever present. For $\gamma=\phi$ or
$\tau$ it is therefore possible to solve
\[
             z\,\gamma(\dot w) F(z)^{-1}=\dot w
\]
in the connected endoscopic group, by Lang's theorem for
$\operatorname{Ad}(\dot w)F$. Since $\gamma(\dot w)\dot w^{-1}$
is in the kernel of the vector representation, the image of $z$ is in the rational
base. Thus the correction on this side is inner. On the original
side the change of basis carries the entrywise field automorphism to
$\phi$ up to conjugation by an element of $V$.
In the isometric case the signed permutation is the identity
or two identical interchanges. In the second case the two
reflections have the same spinor norm over the prime field. Thus $\dot w$ may be
chosen over that field. In the change of basis one may then take $x$ in the spin
group with $x^{-1}F(x)=\dot w$. Since $\phi(\dot w)=\dot w$,
$\phi(x)x^{-1}$ is rational and the correction on the original
side lies in $S$. When the spaces are not isometric, $c$ acts trivially.
\end{proof}

\begin{lemma}\label{dnew:Qfield}
Let $\widehat V=\mathrm{O}_{2n}^\epsilon(q)$ and let $t\in V$ be a semisimple element with eigenvalues precisely $1$ and $-1$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The automorphism $\phi$ fixes every ordinary irreducible character in the rational series of $V$ corresponding to $t$ and every ordinary irreducible character of $\widehat V$ lying above that series.
\item It fixes every irreducible Brauer character of the corresponding blocks of $V$ and $\widehat V$.
\item If the eigenspaces are isometric, then $\phi$ fixes every ordinary
irreducible character of $S$ lying under that series.
\end{enumerate}
\end{lemma}

\begin{proof}
The field automorphism fixes each ordinary unipotent character
of each connected factor in Lemma~\ref{dnew:DJ}. Indeed restrict
a unipotent character of the full group and use
Lemma~\ref{bo:field}. If there is just one constituent, then it is fixed. If there
are two, then the character has a
degenerate symbol in split type, so each is fixed by the flag
argument in the proof of Corollary~\ref{bo:so}. If the graph
automorphism fixes the character, then both extensions to the full
factor are unipotent by the convention adopted here. Hence $\phi$ fixes
each of them by Lemma~\ref{bo:field}.
For $J$ an orbit of length $2$ gives one induced character.
For an invariant pair, restrict the tensor product of the two
extensions to $J$ and twist by the nontrivial character of
$J/(V_1\times V_2)$ to get the other extension. When adjoining $s$, use Clifford
theory on the product. For equal factors interchange of the
two tensor factors commutes with identical field intertwiners,
and with identical extensions to the full factors when they
exist. For a pair differing by the graph automorphism,
apply that automorphism in one
space to make them equal, interchanging $s$ and $us$.
All other stabilisers are contained in $\langle u\rangle$.
Induction from each stabiliser therefore gives individually
fixed characters. This proves the assertions for $V$ and $S$
by the ordinary Jordan equivalence of Lemma~\ref{dnew:DJ}.
For a central semisimple element $\pm I$ on $V$ the same conclusion
follows from the unipotent case by twisting with $\nu$.
For the full group the case of a semisimple element with square $1$
follows from Lemma~\ref{bo:field}.

For the modular assertion let $\mathcal{B}$ consist of the ordinary
characters of the rational series on $V$, including its conjugate
under $\tau$ if necessary. This is a basic set for the
corresponding union of blocks by Cabanes--Enguehard~\cite[Theorem~14.4]{CE04} (Geck--Hiss and Geck). Indeed the corresponding semisimple element is a $p'$-element,
$p$ is good and the component group of the algebraic centre
has order dividing $2$. Thus the decomposition matrix $d$
restricted to $\mathcal{B}$ is square and invertible modulo $2$.
Indeed, it has the same kernel modulo $2$ as the full decomposition
matrix, whose Gram matrix is the Cartan matrix of odd determinant.
Since $\phi$ fixes $\mathcal{B}$ pointwise, it also fixes the irreducible
Brauer characters of $V$ in question.

Let $\tau$ denote the action of $\widehat V/V$ on ordinary and Brauer characters.
The submatrix of $d$ on the individually $\tau$-fixed characters is
invertible modulo $2$. Indeed reduce the equivariant isomorphism
given by $d$ modulo $2$ and apply
$\ker(1+\tau)/\operatorname{im}(1+\tau)$. For a permutation
module this quotient has the fixed basis vectors as a basis.

The $\tau$-fixed ordinary characters $i$ of $\mathcal{B}$ and the
$\tau$-fixed Brauer characters $j$ of these blocks each have two extensions to
$\widehat V$, denoted by superscripts $+,-$, interchanged by
determinant. Let $\widehat d$ denote decomposition numbers there.
By restriction,
\[
  \widehat d_{i^+,j^+}+\widehat d_{i^+,j^-}=d_{ij}.
\]
Thus the matrix of differences
$\widehat d_{i^+,j^+}-\widehat d_{i^+,j^-}$ is invertible over
$\mathbb{Q}$, since its reduction modulo $2$ is the fixed
submatrix above. The differences of the reductions of the two
ordinary extensions consequently span over $\mathbb{Q}$ the
differences of the two modular extensions. Indeed determinant
fixes the induced characters from the orbits of length $2$, so these
cancel in each difference. Since $\phi$ fixes both ordinary
extensions, it fixes each difference of Brauer characters,
and hence both Brauer characters separately.
The induced characters are individually fixed as well. This
proves the assertion on $\widehat V$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{dnew:rational}]
By Propositions~\ref{prop:cyclicdef} and~\ref{dnew:top},
cyclic defect and the case of maximal rank may be omitted. The vector node is fixed by hypothesis.
Use the representatives with rational eigenspaces in these coordinates.

\emph{The inertial quotient and the normaliser block.}
Choose a common defect group $D$ for $B$ and $b$, as $|V:S|=2$.
As in Proposition~\ref{dnew:unipotent}, the orbits of
nontrivial weights under Frobenius and inversion have length $2hl$ for powers $l$ of $p$.
In the centraliser of $D$ in $V$ an orbit of
multiplicity $e$ gives a general linear or unitary factor
of the form $\mathrm{GL}_e(q^{hl})$ or $\mathrm{GU}_e(q^{hl})$ according as $d$ is odd or even.
By Hiss~\cite[Theorem~3.1]{Hiss90} the block of the centraliser in the maximal
pair contains an ordinary character in a $p'$-series. The
algebraic centraliser is a Levi subgroup, by pairing each nontrivial
weight with its inverse. By the Brauer formula of Bonnaf\'e--Dat--Rouquier~\cite[Proposition~4.11 and Theorem~4.14]{ar151104714}, as in the proof of
Proposition~\ref{dnew:quadratic}, the corresponding dual
semisimple element maps to the geometric class of the given
involution. On each linear or unitary
factor the two eigenspaces, possibly zero, have dimensions
summing to $e$. The centraliser block has central defect,
so this character has height $0$. By the Jordan degree
formula~\cite[Theorem~11.5.1 and Proposition~11.5.6]{DM20} the $p$-part of the ratio of group order to degree
on this factor is the product of the corresponding ratios of
$p$-parts for the two unipotent characters. There are $e$ hooks in their
two partitions, a hook of length $j$ contributing
$(q^{hlj}-(-1)^{(d+1)j})_p$ by~\cite[Sections~3.1 and~3.2]{ar10105628}. Thus the product is at least
$L_l^e$, where $L_l=(q^{hl}-(-1)^{d+1})_p$. The central
defect on the factor has order $L_l$,
whence $e=1$. Now the corresponding character is either trivial or
quadratic on that torus. A cyclic permutation of the weights,
squared if necessary for the determinant, preserves both
characters and induces on the scalar $p$-subgroup an
automorphism of order divisible by $l$. Since the inertial
quotient has order prime to $p$, $l=1$. The remaining special
orthogonal factor has centre of order prime to $p$ unless it is a plane.
In that case a central $p$-part would already act on a
nontrivial weight space.

Consequently
\[
 D=C_L^{\,w},\quad
 \Cent_V(D)=T\times V_0,\qquad
 T=(C_{q^h-(-1)^{d+1}})^w .
\]
Here $V_0$ has rank $n-hw\ge2$. Indeed $n-hw=0$ or
$0<n-hw<h$ gives maximal rank, a case already excluded. If
$n-hw=h=1$, then the remaining torus has order prime to $p$, giving
maximal rank also in this case. The character of the centraliser
in the maximal pair is the product of a linear character
$\theta$ of $T$ of order prime to $p$, trivial on $x$ torus
factors and quadratic on the other $y$, $x+y=w$, and a character of defect $0$
$\rho$ of $V_0$ in a rational series corresponding to a semisimple element of square $1$,
possibly central. The inertial quotient contains the permutations
within each set of torus factors, so $x,y<p$.
Write
\[
 A_0=W_x\times W_y,\quad
 \alpha=\varepsilon_x\boxtimes1,\quad \beta=1\boxtimes\varepsilon_y,\quad
 A_0^+=\ker(\alpha\beta).
\]
Use the section by signed permutations in Section~\ref{bo:sec}.
To obtain an element of $V$, multiply by a reflection $\tau_0$
on the fixed space when the determinant on the sum of the nontrivial weight spaces is $-1$. This gives a section since the reflection commutes with all the signed permutations and has order $2$. The Brauer correspondent in the normaliser in $V$ is Morita equivalent to $k[D\rtimes E]$,
where
\[
 E=A_0\quad(\rho^{\tau_0}=\rho),\qquad
 E=A_0^+\quad(\rho^{\tau_0}\ne\rho).
\]
Indeed the corner at the corresponding block idempotent of the centraliser is full. To remove the matrix
factor for $\rho$ extend $\rho$ across $\tau_0$ in the first
case and use the section on $A_0^+$ in the second. The crossed
product is untwisted since $\theta$ extends trivially on the
image of the section over its stabiliser. Faithfulness gives
a single block. For $\tau$ take a generator of the cyclic group on one
summand of dimension $2h$. It has determinant $-1$ and preserves
the fixed space pointwise. Its action on the algebra is inner
in the first case. The automorphism $\phi$ acts by a scalar by
Lemma~\ref{dnew:Qfield} applied to $\rho$ and, in the first
case, to its extensions. Here the absolute field automorphism on the fixed space
is taken in twisted hyperbolic coordinates as in
Section~\ref{bo:sec}. The change to this basis by Lang's
theorem requires a correction in $V$, since the quotient of
the signed permutation by the original diagram automorphism
is an even signed permutation defined over the prime field.
For a central semisimple element on the fixed space the same calculation
uses the unipotent character or its twist by the character given by the spinor norm
on the full group. The field assertion used here also holds in
ranks $2$ and $3$. The proof of Lemma~\ref{dnew:Qfield} allows
planes, and the argument with flags applies in these ranks as
well.

Represent $a$ by a similitude with nonsquare multiplier
$\lambda$ of $2$-power order. On the orthogonal summands use identical
similitudes of $2$-power order centralising $T$. Evaluating
$\theta$ on their commutators with the section gives $\beta$. In fact on a summand of plus type
multiply one of the dual spaces by $\lambda$, so the
interchange gives the nonsquare $\lambda$ in the field of
odd degree $h$. On a summand of minus type take multiplication by
$z$ of norm $\lambda$ from the field of order $q^{2h}$
to that of order $q^h$, choosing $z$ of $2$-power order by
surjectivity of the norm on Sylow $2$-subgroups. The commutator with the rotation has
quadratic value
\[
                (z^{1-q})^{(q^h+1)/2}=\lambda^{(1-q)/2}=-1 .
\]
Thus if $a$ fixes $B$, then in the first case it acts by
$\alpha$ or $\beta$, according as it interchanges the two
extensions of $\rho$ or fixes them. When the
extensions are interchanged, removing the matrix factor
contributes the character $\alpha\beta$. In the second
case the action is by $\alpha|_E=\beta|_E$, followed by
$\tau$ if $\tau_0$ must be applied to recover $\rho$.
Indeed correcting by $\tau_0$ in $V$ requires a simultaneous
rotation of odd parity, which represents the action of $\tau$
on this corner.

As in Section~\ref{bcnew:square}, $\nu$ is
nontrivial on each torus factor. Let $\nu_0$ be its restriction
to $V_0$. The restriction of $\theta\otimes\rho$ to $\Cent_S(D)$ is
irreducible modulo $D$ since $\Cent_S(D)$ still projects onto
$V_0$ and $T$ acts by scalars. It remains projective modulo $D$
by restriction. Its two extensions are $\theta\otimes\rho$ and
its twist by $\nu$. Every permutation of the summands
and rotation allowed in $V$ has a lift in $S$ by correction
in the Hall $p'$-subgroup of one torus. The inertial quotient on $S$ thus equals
$E$, except when
\begin{equation}\label{dnew:sswap}
            x=y,\qquad \nu_0\rho\in\{\rho,\rho^{\tau_0}\}.
\end{equation}
In that case the inertial quotient is the extension
$\widehat E$ of $E$ by an interchange of the two sets of
torus factors, possibly followed by rotations. Choose the
parity of the sum of their exponents so that the action on the fixed
space takes $\rho$ to $\nu_0\rho$. The interchange takes
$\theta$ to $\theta(\nu|_T)$, so the combined operation
fixes the restriction to $\Cent_S(D)$. Equivalently
\eqref{dnew:sswap} says $\nu B=B$, by conjugacy of the two
maximal pairs in $V$. Otherwise projection
to $B$ and its correspondent gives isomorphisms from the two
block algebras for $S$ to those for $V$ as in Lemma~\ref{dnew:free}. In either case
$b$ is $V$-invariant since the spinor coset is represented
in the torus centralising $D$ and fixing the restricted character.

\emph{The blocks under Jordan decomposition.}
Apply Lemma~\ref{dnew:DJ} to $S$. Let $i,j$ be the weights of
the two factors of a block of $V_1\times V_2$ covered by the
chosen block. The claim is that $i+j=w$ and $i,j<p$. Comparing
the largest elementary divisors of the Cartan matrices gives
\[
                     L^w=L^{i+j}(i!j!)_p .
\]
The index of $V_1\times V_2$ in $J$ or $J\rtimes\langle s\rangle$
is prime to $p$, so the defect orders are unchanged. This uses the calculation in
Section~\ref{bo:sec}. By Linckelmann's theorem
\cite[Theorem~1.1]{LinckHH} used in~\eqref{bcnew:hh}, the Krull
dimension of the Hochschild cohomology ring modulo nilpotent elements is the $p$-rank of a defect group.
Indeed the inclusion of block cohomology into the cohomology of the defect group induces a finite surjective morphism of varieties by~\cite[Theorem~2.1]{LinckQ}.
Apply~\cite[Theorem~4.2(i),(ii)]{LinckQ} to the trivial module of the defect group.
Indeed for this group all elementary abelian subgroups occur
in the stratification, and the stratum of a subgroup of rank
$a$ has dimension $a$ since its variety is affine $a$-space
and the union of the images of the proper subgroups has smaller
dimension. Each connected factor of weight
$j$ has defect group of $p$-rank $j$ even when $j\ge p$, by
the elementary abelian subgroup calculation in
Section~\ref{bo:sec}. The product has $p$-rank $i+j$,
unchanged on passing to a covering block in the extension of
index prime to $p$.
Thus $w=i+j$, and equality of orders gives $i,j<p$.

In the table, I and II mean that the rows of the core or cocore
are distinct and equal, respectively. The empty symbol belongs
to case II. At weight $0$, type I gives a character of defect
$0$ fixed by the reflection, and type II gives two such
characters interchanged by the reflection. Take type I for a
plane of weight $0$. Before adjoining $s$, the blocks of $J$
are derived equivalent to the group algebras of the semidirect
products of $C_L^{i+j}$ by the complements in the table, with
$A=W_i\times W_j$. The factors and their weights may be interchanged.
\[
\begin{array}{c|c|c|c}
 \text{types}& \text{complement}&
 \text{one reflection}&
 \text{twist by }u\mapsto-1\\ \hline
 \mathrm{I},\mathrm{I}&A&\text{inner}&\text{moves the block}\\
 \mathrm{I},\mathrm {II}&A&\text{inner}&\varepsilon_j\\
 \mathrm{II},\mathrm{II}&A^+&\text{conjugation by }r_1&
                  \varepsilon_i|_{A^+}
\end{array}
\]
Here $A^+=\ker(\varepsilon_i\varepsilon_j)$ and $r_1$ is a generator of one of the $i+j$ cyclic factors of $C_m^i\times C_m^j$. The last two
columns give the actions up to inner automorphisms. In all three cases $\phi$ acts by a scalar.

For positive weights use Corollary~\ref{bo:so}.
For a plane of positive weight the same description is direct.
Then $d=2$, the plane has minus type, the weight is $1$ and
the cocore is empty. Its full isometry group is the semidirect
product of the cyclic group of order $q+1$ by inversion.
Projecting to the principal block of the rotations gives
$k[C_L\rtimes C_2]$ with grading given by the reflection.
The entrywise field automorphism acts by a power on the
rotations and fixes the reflection in these coordinates. At weight $0$
use Morita equivalence for matrix algebras. For a fixed character
either extension across the reflection removes the matrix
factor. For an orbit of length $2$ use both matrix factors,
mapping the second to the first by the reflection. By
Lemma~\ref{bo:field} and the calculation for the connected
group above, $\phi$ preserves all these choices. At positive weight the local descriptions
of Section~\ref{bo:sec} give the following full graded
algebras, after removal of the matrix factors.
In type I they give $kK_i\otimes kC_2$ with the grading on
the second factor. The odd central unit can be taken as the
difference of the two block idempotents of the full group,
both fixed by $\phi$. In type II they give $kK_i$ graded by
$\varepsilon_i$. If a matrix factor occurs in type II, then the
two isotypic components for the connected group have opposite
degrees. The matrix factor can therefore be removed by the graded Morita equivalence given by a column of the matrix algebra as for the determinant in Corollary~\ref{bo:so}. In
each case a homogeneous unit of odd degree induces the action
of the reflection.

Take the tensor product of the graded equivalences and restrict
to degrees $(0,0),(1,1)$. In a balanced tensor product of total
degree in this subgroup, write a homogeneous tensor as
$x\otimes y=xv^{-1}\otimes vy$ for a unit $v$ in the
intermediate algebra of the same degree as $x$. Both degrees
on the right belong to the subgroup. This gives the tensor
identities for the restriction, with the inverse independent
of the unit by balancing over the algebra in these two degrees. For the orbits of weight $0$ take
the corners given by the corresponding full idempotents after this restriction.
Two type I factors give a central involution in degree
$(1,1)$ and the two summands on which it acts as $1$ and $-1$.
With just one type I factor the other factor determines the
degree. Two type II factors of positive weight give exactly
the subgroup $A^+$. If one type II factor has weight $0$,
then the corner at one of its two connected block idempotents suffices.
Conjugation by $u$ interchanges them, so the corner is full,
and only degree $(0,0)$ survives. This gives the block
algebra of the special orthogonal group on the other space,
and the twist by the character sending $u$ to $-1$ acts
trivially on the corner. The reflection may be taken on the
factor of positive weight. This proves the table, since in
the graded algebra in case II the element $r_1$
represents the reflection. Each indicated semidirect product with
faithful action on the normal Sylow $p$-subgroup gives one block.

If $s$ is present but moves the block of $J$, then use the corner
at that block. On the sum of the two blocks in this orbit the
difference of their idempotents commutes with the base and
anticommutes with $s$, so twisting by the character sending $s$
to $-1$ is inner. A character twist interchanging the
two summands in the case of two factors of type I still moves the covering block.
Indeed if the connected factors differ, then
interchange already changes the ordered pair. If they
agree, then the two summands are fixed separately,
as seen from the product of the identical odd central units.
An interchange cannot fix a block with one factor of each type.
For the interchange to preserve a block with two factors of type II the
positive-weight connected factors must coincide, since at
least one has positive weight. Hence $s$ stabilises the block
only for equal factors in the first or third case, with $i=j>0$.
Conversely, in these cases use the same equivalence on both
factors and extend it by the interchange
of the tensor factors with sign $(-1)^{ab}$ in cohomological
degrees $a,b$. This involution preserves the restriction to
equal group degrees, commutes with the isomorphism for the
field automorphism, and intertwines the two
actions of the reflections by exchanging them. It gives the equivalence
on adjoining interchange by the tensor identities, or
Lemma~\ref{lem:coherence}. Indeed the same complex
on the two factors gives the same field isomorphism on
each, so the signed interchange is natural for their
tensor product. The resulting complement is
\[
                    A\rtimes\langle s\rangle
       \quad\text{or}\quad A^+\rtimes\langle s\rangle ,
\]
where $s$ interchanges the factors. In the first case one
reflection acts by the identity or the sign of the interchange
according to the summand. In fact conjugation by the first central odd unit
multiplies $s$ by the product of the two such units.
In the third case the action is conjugation by $r_1$,
now also on $s$. The character taking $u$ to $-1$
extends there by either sign on $s$. In both cases $c$ acts by
twisting with the character trivial on the base and sending
$s$ to $-1$. This action is outer since it moves the trivial
module. Thus a single two-sided equivalence
intertwines all these actions.

\emph{Determining the complement.}
The operation $c$ is inner on the local block of $S$
exactly when \eqref{dnew:sswap} fails. Indeed in that case
this follows by projection. Otherwise there is just one
covering block $B$, since $|V:S|=2$, $b$ is $V$-invariant,
and twisting by $\nu$ is transitive on the covering blocks.
The same applies locally.
If the action of $c$ were inner, then a centralising unit of
nonidentity degree would have square a central unit of the base.
Since the centre of the base block algebra is local and $p$ is odd,
this central unit has a square root there. Rescaling the homogeneous unit
to have square $1$ would give two covering blocks, a contradiction.
The graded Brauer isomorphism
preserves the subgroup of degrees acting by inner automorphisms,
as in Lemma~\ref{lem:character}. Hence $s$ occurs in
the complement after Jordan decomposition precisely
in case~\eqref{dnew:sswap}.

If $s$ does not occur, then the action of $\tau$ determines whether
the complement is the kernel of the product of the two signs. The element $r_1$ outside the
complement acts nontrivially on the invariant ring by the
fixed field argument in Lemma~\ref{dnew:deck}. In the other
case the action of $\tau$ is inner. Thus the graded Brauer
isomorphism gives the same condition on rotations on both sides.
With polynomial degree $1$ for the generators of cohomological
degree $2$, write $X_1,\ldots,X_w$ for these generators.
The Hilbert series of the invariant ring for the
normaliser in~\eqref{bcnew:hh} is
\[
 \frac{(1+T^{hw})^e}
 {\prod_{l=1}^x(1-T^{ml})\prod_{l=1}^y(1-T^{ml})},
 \qquad
 e=\begin{cases}1&E=A_0^+,\\0&E=A_0.\end{cases}
\]
Indeed the rotations give the same congruences as in the
proof of Proposition~\ref{dnew:unipotent}, with $m=2h$.
For $A_0^+$ the extra monomials are $(X_1\cdots X_w)^h$
times monomials in the $m$-th powers. Here take symmetric
polynomials separately on the two sets of $m$-th powers.
For the series
after Jordan decomposition the numerator is the same. Hence
$\{x,y\}=\{i,j\}$, by comparing
the exponents of the factors $1-T^{ml}$ successively
from the least degree, with dimensions taken in $\mathbb{Z}$.

If $s$ occurs, then $x=y=i=j$. The leading
coefficient of the Hilbert series determines the order of
the group acting faithfully, hence also the condition on rotations.
Indeed for a finite group $E_1$ acting faithfully, the
polynomial ring is finite over the invariant ring by the orbit
polynomials. Its rank is $|E_1|$ by the fixed field theorem. Homogeneous elements forming a basis over the
fraction field span a graded submodule isomorphic to a sum of shifted copies of the invariant ring with quotient of smaller
Krull dimension. Thus the coefficient of $(1-T)^{-w}$ in the
Hilbert series of the invariant ring is $1/|E_1|$. In the
case $E=A_0^+$ an interchange followed by a rotation of odd exponent is
impossible. In degree $hw$ the additional monomial
$(X_1\cdots X_w)^h$ is fixed by $s$ and negated by the
composition with a rotation of odd exponent. Both operations agree on the
$A_0$-invariants, so the two fixed subspaces in this degree
differ in dimension by $1$. The composition would therefore
contradict \eqref{bcnew:hh}, since the interchange after Jordan
decomposition is the ordinary permutation. Thus when $s$ occurs
$\nu_0\rho=\rho$.

\emph{The actions when $\nu B\ne B$.}
First suppose $\nu B\ne B$. Both $\phi$ and $\tau$ preserve $B$
by the local calculation. Suppose that $a$ preserves $b$. If it
took $B$ to $\nu B$, then conjugating the resulting maximal pair
back to the chosen pair on $S$ would interchange the two sets
of torus factors. Indeed the similitude centralises $T$,
whereas multiplication by $\nu|_T$ exchanges the trivial and quadratic characters on each torus factor. Hence the two sets would be nonempty and of equal
size. Their separate sums of $m$-th powers would be interchanged
in~\eqref{bcnew:hh}. This contradicts the action after Jordan
decomposition, since a character twist acts trivially there
by Lemma~\ref{dnew:deck} and its proof. Thus $a$ fixes $B$.
Likewise, if $E=A_0^+$, then the possible extra rotation of odd exponent in
the action of $a$ is excluded by the invariant ring.
When $E=A_0$ it remains to determine which of $\alpha$ and
$\beta$ occurs when $a$ fixes $B$. A nontrivial character
twist moves the trivial module. By the graded Brauer isomorphism
the character is thus trivial on one side precisely when it is
trivial on the other. In the nontrivial case take at either end the extension over
$V$ by $a$ using
\[
  \{g\in\mathbf{SO}_{2n}\mid F(g)=\pm g\}.
\]
Here and below $F$ denotes the rational Frobenius of the original group.
Lift each equivalence with the corresponding group algebra to
the cyclic extension by Lemma~\ref{lem:coherence}, adjoining a
unit of square $1$ acting by the character on the group algebra.
As in the proof of Lemma~\ref{dnew:deck}, the idempotent
for the eigenvalue $1$ is full. Its corner is the group algebra with complement
the kernel of the character. The covering blocks correspond by
Brauer's first main theorem. For a
character taking the product of the rotation signs on $z$ factors the Hilbert series for a covering
block is the preceding series times $1+T^{hz}$, by the same
monomial calculation. Hence $z$ is the same on both sides. The two sets of torus factors
can be ordered so that the equivalence
intertwines all the operations
on $V$. For $E=A_0^+$ the two characters agree on $E$, and
a generator on either set, when present, gives the same class of bimodule.
This proves simultaneous invariance in this case.

\emph{The actions when $\nu B=B$.}
Now suppose $\nu B=B$. The action on $S$ is as follows. In the local algebra for $B$ adjoin the twist by
$\nu$ as an involution $v$. The corner at $(1+v)/2$ gives
the local algebra for $b$ by taking invariants, and is full
since a torus element of nonsquare spinor norm conjugates
$(1+v)/2$ to $(1-v)/2$. In the same crossed product take
instead the corner at $e$, the block idempotent of the
centraliser used above. This idempotent is again full. Let $s$ be the rational permutation of the two lists of torus factors.
Since $sv$ fixes $e$ by conjugation, $esv$ is a homogeneous unit of this corner
with square $\nu(s)e$. On the matrix algebra of the representation with character $\rho$
it acts by an intertwiner $R$ of $\rho$ with $\nu_0\rho$,
normalised to have square $1$. On the complement the action,
after removing $R$, is interchange times a character.
This character consists of the spinor norm of the section
and, for $E=A_0$, a possible factor $\alpha\beta$, according
to the commutator of $R$ with the intertwiner for $\tau_0$.
The commutator is a sign since $\tau_0$ fixes $\nu_0$ and
the intertwiner has square $1$.

In detail the spinor norm of the section is the same character
on the two factors, restricted to $E$. The rotations have a
common spinor norm, and so do the transpositions of torus factors.
For $E=A_0^+$ the total rotation contribution is $1$. Thus the
character multiplying interchange has the form
$(g_1,g_2)\mapsto\gamma(g_1)\gamma(g_2)$ for a character
$\gamma$ of $W_x$ with $\gamma^2=1$, including the possible
factor $\alpha\beta$. Rescaling $(g_1,g_2)$ by $\gamma(g_1)$
removes this character. The extra unit is normalised to square
$1$ by a scalar. This gives
$k[D\rtimes(E\rtimes\langle s\rangle)]$. This calculation
does not assume that the kernel of the spinor norm splits over the signed
permutations. Conjugation by a torus element of nonsquare spinor
norm sends $v$ to $-v$. Composing it with the automorphism fixing
the base and negating $v$ thus preserves the first corner and
induces $c$ there. On the second corner the conjugation is
inner, leaving the sign $\chi$ of $s$. Indeed the torus
element commutes with $e$ whereas negating $v$ negates
$esv$ and fixes the terms of the corner coming from $V$.

The automorphism $\phi$ acts by a scalar. Indeed for the
signed permutation over the prime field the two identical
lists of orthogonal summands contribute a square to the spinor norm.
The orthogonal sums for the two lists are isometric. Together
they have plus type, so the fixed space has the sign of the full
space and the diagram interchanges there cancel. Thus the correction for the
choice of basis belongs to $S$ by the application of Lang's theorem in
the spin group in Lemma~\ref{dnew:DJ}. On the representation space of $\rho$ the
two eigenspaces of $R$ have as their characters the two distinct constituents
on the image of the spin group. By Lemma~\ref{dnew:Qfield},
$\phi$ fixes both characters individually. Indeed stability of
$\rho$ under $\nu_0$ forces the two eigenspaces of the
semisimple element associated with $\rho$ to be isometric,
since otherwise the ordinary character of defect $0$ would
be sent to a disjoint series. Both constituents are of defect
$0$ and remain distinct on reduction. The
field intertwiner thus commutes with $R$, and all normalising
scalars are unchanged since the maps are $k$-linear.

For $E=A_0$ the operation $a$ moves $b$ as both factors
have type I, and $\tau$ acts as $1$ or $\chi$ on both
algebras. Indeed its restriction to the algebra of the Brauer correspondent of $B$ before adjoining the interchange is inner, induced by a generator on one summand.
Removing that action leaves a graded automorphism fixing
the base algebra pointwise. It multiplies the extra unit by a
central unit of the base, giving a $1$-cocycle for the
interchange. Modulo principal units only a sign remains, and
the cocycle in principal units is a coboundary by averaging as in
Lemma~\ref{dnew:deck}. The signs agree since $\tau$ is inner
on one side precisely when it is inner on the other.

For $E=A_0^+$ the operation $a$ preserves $b$ and $B$.
It acts on the algebra of the Brauer correspondent of $B$ before adjoining $s$ by $\alpha|_E$ with
no additional action of $\tau$, by~\eqref{bcnew:hh} applied to the algebra for $S$. Indeed a rotation of odd exponent would negate
$(X_1\cdots X_w)^h$, an invariant even after adjoining $s$.
After adjoining $s$ the possible actions of $a$ and
$\tau$ are therefore
\[
         \alpha\chi^e,\qquad \operatorname{Int}(r_1)\chi^{e'}
                     \qquad (e,e'\in\{0,1\}),
\]
where $\alpha|_E=\beta|_E$ is invariant under interchange and
is extended by $1$ on $s$, and $r_1$ is a generator of the cyclic group on one
summand. Again the action before adjoining $s$ determines the
extension up to the sign $\chi$. The same descriptions
hold globally. Conjugation by $r_1$ takes $\alpha$ to
$\alpha\chi$, since $r_1sr_1^{-1}s^{-1}$ has rotation sign $-1$
on each set of torus factors. Thus composing the equivalence on
one side with $\alpha$ or $\operatorname{Int}(r_1)$
adjusts $e'$ or $e$ independently, preserving the other
actions up to inner automorphisms. This gives simultaneous
invariance also in the interchange case.

\emph{The commutator of the field and graph automorphisms.}
Suppose first that there is an invariant equivalence for $V$
and that $E=A_0^+$. Then the lifts of $\tau$ and $\phi$ commute
in the central extension by $k^\times$ associated with the obstruction in
Lemma~\ref{lem:coherence}. A graded lift for $\langle\tau\rangle$
gives an equivalence between the summands of the group algebras of the full isometry
group and the normaliser of $D$ in it given by $B$ and its
Brauer correspondent, respectively. On the first side $\phi$ fixes every simple
module by Lemma~\ref{dnew:Qfield}.
For the full group the corresponding normaliser block is Morita equivalent to
$k[D\rtimes A_0]$. Indeed in the full group all rotations
are allowed without a correction on the fixed space,
and its reflection does not fix $\rho$. The character of the
grading is therefore $\alpha\beta$. Since $\phi$ acts by a
scalar on $D$ and fixes the section, it fixes each simple
module on this side too, as $D$ acts trivially on simples.
The character $\alpha\beta$ is nontrivial and
moves the trivial module. The two choices of graded lift differ
by that character up to isomorphism. If $\phi$ interchanged
them, the induced isomorphism of Grothendieck groups would
intertwine the identity with a nonidentity permutation of the
simple classes, a contradiction.

\emph{Extensions by the automorphisms stabilising the block.}
Use the stabiliser of the block in
\[
       \{g\in\mathbf{O}_{2n}\mid F(g)=\pm g\}
                     \rtimes\Phi ,
\]
where $\Phi$ is the Hall $p'$-subgroup of a cyclic group of order
$2f$. Let a generator of the whole cyclic group act by $F_r$ and restrict this action to $\Phi$.
The action need not be faithful. It is defined since $F^2(g)=g$ for
$F(g)=\pm g$ and $F^2$ is the $q^2$-power map. Modulo $V$ the first factor has two independent
signs, the determinant and the sign in $F(g)=\pm g$. An
isometry of determinant $-1$ defined over $\mathbb{F}_q$ gives
the first. Dividing a proper similitude of nonsquare multiplier
by a square root of its multiplier gives the second. Thus
the quotient of the stabiliser by $V$ is the product of
$\langle\tau\rangle$, $\langle a\rangle$ when $a$ fixes
the block, and $\Phi$. By the description of automorphisms
above this realises the required outer automorphisms of
$p'$-order, also in the twisted form where $\tau$ is induced
by a power of the field automorphism.

Suppose first that $\nu B\ne B$ and consider the extension of
$V$. When $E=A_0^+$ the preceding argument treats $\tau$ and
$\phi$. When $E=A_0$ the action of $\tau$ is inner, so all
commutators with $\tau$ vanish by Lemma~\ref{dnew:deck}(a).
If $a$ is present, then the same lemma applies to $a$ and $\phi$,
by (a) for a trivial twist and by (b) for a nontrivial one.
When $E=A_0^+$ and $xy=0$, $\alpha|_E=\beta|_E=1$,
so (a) treats $a$ and $\tau$ as well. Thus only the pair
$a,\tau$ with $a$ present, $E=A_0^+$ and $xy>0$ remains. On the
extension by $a$, the Hochschild cohomology ring modulo nilpotent elements is
the invariant ring for
$\ker\varepsilon_x\times\ker\varepsilon_y$.
A lift of $\tau$ is given by a generator of a cyclic factor in the first list
of torus factors, fixing the unit implementing the character
twist. The other lift is obtained by twisting by the nontrivial character of the quotient of order $2$, represented on the invariant ring by a generator on each
list. Thus the other lift acts there by a generator on
the second list. By the monomial
calculation, their $(-1)$-eigenspaces first occur in polynomial
degrees $hx$ and $hy$, respectively. Thus if $x\ne y$,
then equality of the actions on the covering blocks by~\eqref{bcnew:hh} excludes
a commutator of $-1$, just as in Lemma~\ref{dnew:deck}.

If $x=y$, then interchange of the coordinate sets is an
automorphism of $k[D\rtimes E]$ preserving $\phi$ and
$\alpha|_E$, and preserving $\tau$ up to inner automorphism. Composing with it at one end reverses
the commutator sign. In fact lift the interchange to the
cyclic extension by fixing the extra unit. It changes the
generator $r_1$ to the corresponding $r_2$ on the other
list of torus factors. Correcting by $r_1r_2^{-1}\in E$ changes the
extra unit to its negative, since
$\alpha(r_1r_2^{-1})=-1$. This computes the change on either
lift of $\tau$, since the twist by the character of the quotient commutes with
the interchange. Thus one choice has trivial commutator,
and the preceding argument for $\phi$ applies to it as well.

The lifts of the generators now commute. The abelian quotient gives
a graded derived equivalence compatible with the Brauer map by Lemmas~\ref{lem:coherence}
and~\ref{lem:character}, since characters of subgroups of a
finite abelian group extend over $k$. The stabilisers of $b$ and
$B$ coincide since $a$ fixes $B$ whenever it fixes $b$. Inflate
the grading along the map from the quotient by $S$ to the
quotient by $V$. As in the last paragraph of
Lemma~\ref{dnew:free}, multiplication by $B$ and by its
correspondent gives isomorphisms on each component and
preserves compatibility with the Brauer map.

Finally suppose $\nu B=B$ and consider the extension of $S$.
The two spaces of $t$ are isometric since the semisimple elements of
$B,\nu B$ are conjugate. Hence $n$ is even and the form is
split. Modulo $S$ the diagonal subgroup is isomorphic to the group of rational points
of the centre of the spin group of type $\mathsf{D}_n$, of order $4$. Indeed the two
Lang images of lifts under the spin covering give exactly
that group, since the split Frobenius fixes the centre.
The automorphism $\phi$ centralises this quotient, while $\tau$
fixes $c$ and takes $a$ to $ac$, by its action interchanging
the two half-spin classes. Thus the grading group is
$\langle c,\tau\rangle\times\Phi$ if $a$ is absent, or
a dihedral group of order $8$ times $\Phi$ otherwise.

If $E=A_0$, then one of $\tau,c\tau$ acts by an inner automorphism.
Its lift commutes with the other generators in the central
extension by $k^\times$ by Lemma~\ref{dnew:deck}(a). The lifts of $c$ and
$\phi$ commute by part (b) of that lemma, since $c$ acts by
$\chi$ and $\phi$ acts by a scalar. This gives a splitting
in the abelian case, after rescaling the lifts to their
respective orders. Suppose $E=A_0^+$. On adjoining $c$, the
twist by the nontrivial character of $\langle c\rangle$ acts on the invariant ring for $E$
by interchange. Its $(-1)$-eigenspace in polynomial degree
$m$ is the line given by the difference of the two sums
of $m$-th powers. Indeed any additional monomial in this
degree, when $x=y=1$, is fixed by the interchange. Thus
Lemma~\ref{dnew:deck}(b) applied to $c$ and each of $a,\tau,\phi$
shows that a lift of $c$ commutes with each of these lifts. Applying the
same lemma to $a$ and $\phi$ gives trivial commutator since
$a$ acts by $\alpha\chi^e$ and $\phi$ acts by a scalar.

Now compute the commutator of $\tau$ and $\phi$ over
$V$. Restrict the extension in Lemma~\ref{lem:coherence} to
$\langle c,\tau,\Phi\rangle$. Its cocycle with values in
central units may be taken scalar, since the subgroup of
principal units has vanishing second cohomology by averaging
on the successive radical quotients. Choose a lift of $c$ of
square $1$. The lifts of $\tau$ and $\phi$ commute with it, so
their isomorphisms preserve this splitting in the derived category.
Thus on the diagonal algebra for $\langle c\rangle$ they
give isomorphisms by the fixed morphism calculation
in Lemma~\ref{lem:coherence}. That calculation is compatible
with composition since it uses restriction.
Induction then extends the isomorphism on the identity
component to both components by homogeneous multiplication,
sending a scalar to the same scalar. The covering blocks are
$B$ and its correspondent, so the preceding commutator
calculation over $V$ applies.

Rescale lifts of the two involutions $a,\tau$ to have
square $1$. Their commutator is a central lift of $c$, and
each involution conjugates it to its inverse. Hence its
square is $1$. Taking
this commutator as lift of $c$ gives the dihedral relations.
The lift of $\phi$ commutes with both and can be rescaled to
have its specified order. This proves splitting. The subgroup
of degrees acting by inner automorphisms does not contain
$c$ since $\chi$ is outer, so it meets the derived subgroup
trivially. Every character of this subgroup of degrees
extends through the abelianisation, since $k$ is algebraically
closed. This proves compatibility with the Brauer map by
Lemma~\ref{lem:character}.

Finally let $P$ be a $p'$-subgroup of $\Aut(G)_b$ inducing
the same outer image as $\mathcal{A}$, chosen as in the proof of Corollary~\ref{cor:hall}. It lifts
to the spin group and preserves the kernel of the vector representation since it fixes
the vector node. Its image on $S$ is covered, up to inner
automorphisms, by the stabiliser considered above. Hence
Lemma~\ref{lem:change} gives the result for $S\rtimes P$.
The kernel of the vector representation acts trivially on the lifted block, so
averaging over it gives the same graded block algebras and
Brauer maps for the semidirect product on the spin group.
Averaging over the kernel of the specified central quotient
gives the result on that quotient in the same way. Apply
Lemma~\ref{lem:change} once more for $\mathcal{A}$.
\end{proof}

\subsection{Faithful blocks of the exceptional double cover}\label{gr:12.16}

It remains to treat the faithful blocks of the double
cover. Let $S=\Omega_8^+(2)$, $W=W(\mathsf{E}_8)$,
$G=W'\simeq 2.S$, and $Z=\Zent(G)=\langle z\rangle$, $z=-1$.
To see the quotient in this description, reduce the $\mathsf{E}_8$
root lattice modulo $2$, with quadratic form $x\mapsto (x,x)/2\bmod 2$.
For the Cartan matrix with edges $13,34,45,56,67,78,24$, of determinant $1$, there are $120$
vectors of value $1$ among the $256$ binary vectors, namely the
$120$ distinct images of the antipodal pairs of roots. The form
is thus of plus type. An element in the kernel acts by a sign on
each simple root and the signs agree by the edges of the diagram.
The root permutations give $|W|=696729600$, with $-1\in W'$, and
$W'$ perfect of index $2$. Thus the image of $W$ has the full
order of $\mathrm{O}_8^+(2)$ and $W'$ maps onto $S$. The outer
involution of $G$ realised by $W$ induces a diagram transposition
on $S$. Indeed it acts nontrivially on the ordinary
characters of $S$, as checked below, and $\Out(S)$ is the
diagram group of type $\mathsf{D}_4$. The four central classes of \texttt{2\^{}2.O8+(2)} in CTblLib~\cite{CTblLib} fuse to
$1,2,2,2$ in \texttt{2\^{}2.O8+(2).3}. Thus triality permutes the three
kernels of order $2$ transitively. Since $\Out(S)\simeq\mathfrak{S}_3$
and $G$ is perfect, $\Out(G)$ embeds in the stabiliser of one
of the three kernels. It is therefore generated by the involution
induced by $W$.
The cyclic centre condition excludes the full universal central extension.

Use the ordering of the ordinary character table
\texttt{2.O8+(2)} in GAP~\cite{GAP} with CTblLib~1.3.11~\cite{CTblLib}. The columns headed
$0$ and $1$ count faithful blocks of those defects. The last
column gives the number of each remaining faithful block in
the table, followed by its defect.
\[
\begin{array}{c|rr|l}
p&0&1&\text{other blocks and their defects}\\ \hline
3&0&1&7\ (5)\\
5&9&1&27\ (2)\\
7&23&1&\text{none}
\end{array}
\]
Use the partition of the ordinary irreducible characters into
$p$-blocks and the defects given by \texttt{PrimeBlocks} in GAP.
A block is faithful if and only if its first character takes the
negative of its degree at $z$. In block $7$ at
$3$ a character of degree $672$ has height $1$, since
$v_3(672)=1$ and $v_3(|G|)=5$. Thus the defect groups are
nonabelian by Kessar and Malle~\cite[Theorem~1.1]{KM}. In block $27$ at $5$ there are sixteen characters
and $D$ is an elementary abelian Sylow subgroup of order $25$.

Set $N=\Norm_G(D)$ and $\widetilde N=\Norm_W(D)$. Then
\[
 \Cent_G(D)=D\times\langle z\rangle,\quad
 |N|=800,\quad |\widetilde N|=1600,\quad
 \widetilde N/\widetilde N'\simeq C_4\times C_4,\quad
 z\notin\widetilde N'.
\]
To calculate the normalisers use the permutation action
of $W$ of degree $240$. With the Cartan matrix above, act by the eight simple reflections on
the orbit of the first simple root, and take $z$ to act by $-1$
on the orbit. Take $D$ to be a Sylow $5$-subgroup of $W'$.
Computing the normalisers in $W'$ and $W$ in this permutation
representation gives the orders above. Moreover,
$|\Cent_N(D)|=50$ and $z\notin\widetilde N'$.
Hence a linear character of $\widetilde N$ taking $z$ to $-1$
restricts to a character of $N$ invariant under conjugation
by $\widetilde N$. Twisting by it
carries the faithful block of $N$ to the summand on which
$z$ acts trivially. Since $D$ is a normal Sylow subgroup of
$N$, all blocks of $N$ have defect group $D$. Projection modulo
$Z$ gives an isomorphism of this summand onto the principal
block of $\Norm_S(DZ/Z)$. Indeed distinct blocks
would give distinct orbits of blocks of the centraliser,
which has only one in each central summand.

Let $\sigma$ be the involution induced on $2.S$ and $S$ by a reflection in $W$.
For a bimodule complex $X$ the condition
\begin{equation}\label{dnew:exc}
 {}^\sigma X\simeq X
\end{equation}
refers to the twist on both sides and to isomorphism in the derived category of bimodules.
\begin{lemma}\label{dnew:double}
Let $B_1$ be the faithful block $27$ of $2.S$ at $5$ and let $B_0$ be the principal block of $S$ at $5$. Then there exists a two-sided tilting complex $X$ from $B_1$ to $B_0$ satisfying~\eqref{dnew:exc}.
\end{lemma}

\begin{proof}
The calculation uses basic orders. Denote the two groups
$2.S$ and $S$ by $H_1$ and $H_0$, and the two blocks by $B_1$
and $B_0$ respectively. Use the decomposition matrices $d$
in the order of the GAP Character Table Library for block $27$
of \texttt{2.O8+(2)} and block $1$ of \texttt{O8+(2)} at $5$.
Both matrices can be verified using only ordinary characters. Compute
the character tables of the permutation groups on the roots and
on antipodal pairs of roots, respectively.
The GAP function \texttt{TransformingPermutationsCharacterTables}
gives permutations taking the resulting tables to the ordinary
tables above, with $83$ and $53$ irreducible characters respectively.
In those orderings write $(i,j)$ for the product of ordinary
characters $i,j$ of the full table, projected to the given block.
Take the following products in order.
\[
\begin{array}{c|l}
 B_1 &(6,60),\ (14,55),\ (6,62),\ (71,4),\ (71,5),\\
     &(10,56),\ (6,63),\ (6,64),\ (21,55),\ (6,61)\\
 B_0 &(6,6),\ (14,2),\ (6,7),\ (6,8),\ (6,9),\\
     &(6,17),\ (6,18),\ (6,19),\ (6,14),\ (6,15)
\end{array}
\]
In every pair the first factor has defect $0$, so the
projected product is projective. Ordinary scalar products
give the columns specified below, with entries $0$ or $1$.
For each column enumerate the subsets of its support and sum
the corresponding ordinary characters on the classes of
elements of order divisible by $5$. For each of the twenty
columns only the empty and full subsets give the zero vector.
Every projective summand vanishes on these classes, so each
projected product is indecomposable. In either block the sixteen
ordinary characters restricted to these classes have rank $6$, so
the space of projective characters has dimension at most $10$.
The ten columns have rank $10$ and the indecomposable projective
characters are linearly independent by nonsingularity of the
Cartan matrix. This exhausts them, proving the asserted matrices
by Brauer reciprocity.

The supports of the rows, with $a$ denoting the tenth column,
and the ordinary degrees in the same order are as follows.
\[
\begin{array}{c|l}
 1 &1,\ 2,\ 13,\ 24,\ 25,\ 36,\ 17,\ 18,\ 39,\ 68,\ 67,\
       2459,\ 58a,\ 47a,\ 3459a,\ 13678a\\
 0 &1,\ 2,\ 13,\ 14,\ 15,\ 26,\ 27,\ 28,\ 13459,\ 369,\
       479,\ 589,\ 6a,\ 7a,\ 8a,\ 26789a
\end{array}
\]
\[
\begin{array}{c|l}
 1&8,56,112,224,224,448,672,672,1008,1008,1008,1296,
                  3584,3584,4096,4536\\
 0&1,28,84,84,84,567,567,567,972,1344,1344,1344,
                  2268,2268,2268,4096 .
\end{array}
\]
The sixteen ordinary characters in each block all have conductor $1$
by \texttt{Conductor}. They are self-dual, so duality preserves
each column of $d$ since these columns are distinct. Hence the
irreducible Brauer characters are self-dual as well.
Choose a sufficiently large complete unramified extension
$\mathcal{O}$ of $\mathbb{Z}_5$ with residue field splitting the modular algebras.
The ordinary character values of these blocks lie in $\mathcal{O}$. The
simple components split over the fraction field since their
characters occur with multiplicity $1$ in lifted projectives. Write $u_r=25\chi_r(1)/|H_j|$ on row $r$
of the matrix for $B_j$, with $|H_0|=174182400$. Each $u_r$ is a unit.

\emph{Determination of the two orders.}
Let $\Lambda$ be the basic order obtained from primitive
idempotents $e_i$, one for each column, and let $S_i$ be the
support of column $i$. In the matrix algebra for row $r$ over
the fraction field each $e_i$ with $r\in S_i$ has rank $1$.
Thus $L_{ij}=e_i\Lambda e_j$ is a lattice in the coordinate
space on $S_i\cap S_j$. Multiplication of corners is
coordinatewise on common rows. The symmetrising form given by
the coefficient of $1$ in the group ring pairs opposite corners perfectly, with weights $u_r/25$.
Lemma~\ref{lem:orderpair} gives
\[
 L_{ii}=\mathcal{O}{\bf1}
    +5\{y\in\mathcal{O}^{S_i}\mid \sum_{r\in S_i}u_r y_r\in5\mathcal{O}\}.
\]
In particular $\sum_{r\in S_i}u_r\in25\mathcal{O}$.

Two distinct columns have at most two common rows. Write $a^r_{ij}$ for
the valuation of the coordinate projection of $L_{ij}$ at $r$.
By the same lemma $b_{ij}=2-a^r_{ij}-a^r_{ji}$ is independent
of the common row and vanishes if there is only one such row.
For two common rows, divide each coordinate by $5^{a^r_{ij}}$.
The resulting lattice is $\mathcal{O}^2$ for $b_{ij}=0$.
For $b_{ij}=1$ the two coordinates agree modulo $5$ up to a
fixed nonzero scalar.
Complete the $e_i$ to a full set of orthogonal primitive idempotents
of the block order. Inversion in the group takes these to
idempotents in the same respective conjugacy classes by
self-duality of the simple modules. Conjugating the whole set
back by a single unit gives an anti-automorphism fixing the $e_i$.
It preserves each ordinary component by self-duality. On the
corresponding component of the basic algebra over the fraction
field it is transposition
followed by diagonal conjugation. Thus $a^r_{ij}-a^r_{ji}$ is
a difference of integers assigned to the vertices of row $r$,
namely the valuations of the diagonal entries, with sign
depending on the convention for conjugation.
Summing round a triangle of vertices in a single row and reducing modulo $2$ gives
\[
                b_{ij}+b_{jk}+b_{ki}=0\bmod 2 .
\]

There are $17,15$ pairs of columns with two common rows in
$B_1,B_0$ respectively. The ranks of the equations over
$\mathbb{F}_2$ are $16,14$. The unique nonzero solution has
$b_{ij}=1$ on every such pair except $(4,5)$ for $B_1$,
and on every such pair for $B_0$.
To exclude the zero solution, observe that all vertex differences
would be even. Scaling the coordinate lines by powers of $5$
would give $a^r_{ij}=1$ for all $i\ne j$ with $r\in S_i\cap S_j$. In the product
$\Lambda_{\max}$ of the resulting full matrix algebras over $\mathcal{O}$
it would follow that
\[
          J(\Lambda)\subseteq 5\Lambda_{\max},\qquad
          25\Lambda_{\max}\subseteq\Lambda .
\]
Thus $J(\Lambda)^3\subseteq125\Lambda_{\max}\subseteq5\Lambda$.
The basic algebra modulo $5$ would have radical $J$ with $J^3=0$.
The least lengths $m$ of the indecomposable projectives are
$9,10$ by the column sums of $d^{\mathrm{t}}d$. For a simple
module let $t_j$ be the length of the head of its $j$-th
syzygy, with $t_{-1}=0$. Each positive
syzygy is in the radical of the preceding projective cover, so
its radical is in the socle of that projective, of length
$t_{j-1}$ by symmetry. Thus the $j$-th syzygy has length at
most $t_j+t_{j-1}$, also for $j=0$. Two consecutive syzygies
have total length at least $mt_j$, the lower bound on the
length of the intervening projective cover. Consequently
\[
                    t_{j+1}\ge(m-2)t_j-t_{j-1}.
\]
Since $m\ge9$ and $t_0=1$, the sequence grows exponentially.
On the other hand every module has a projective resolution
whose terms grow at most linearly. Indeed restrict to a Sylow
subgroup $C_5^2$ and take the total tensor product of the two periodic
resolutions of the trivial module. Tensor over the field with
the restricted module and induce. Before tensoring with this
module, the term in degree $j$ is a direct sum of $j+1$
copies of the regular module. The original module is a summand
of the induced module since the index is invertible. Its
minimal projective resolution is therefore a summand of this
resolution, by additivity and minimality. The bound persists
under Morita equivalence. This excludes the zero solution.

Take $h_i^r=0$ at the first vertex $i$ of a row $r$ and let
$h_j^r=b_{ij}$ at the others. By scaling with powers of $5$
one may now assume
\[
                 a^r_{ij}=(2-b_{ij}+h_j^r-h_i^r)/2 .
\]
Indeed the triangle congruences give $h_j^r-h_i^r\equiv b_{ij}\pmod2$.
The differences $a^r_{ij}-a^r_{ji}$ therefore have the form $h_j^r-h_i^r$ plus
twice a system of vertex differences, which can be removed by scaling.
For $i<j$ replace all the remaining proportionalities
by equalities modulo $5$, scaling each coordinate line
$(r,i)$ by a unit. To check this, form the integer matrix with
columns the incidences and one row for each $b_{ij}=1$. For its
two common rows $r,s$ use entries $1,-1,-1,1$ at
$(r,i),(r,j),(s,i),(s,j)$ and $0$ elsewhere. The Smith normal forms
have $16,15$ entries equal to $1$ on the diagonal respectively, in each case as many
as there are rows. Thus the multiplicative equations for the
units are solvable. Trace duality now gives $L_{ji}$ from
$L_{ij}$ for $i<j$, determining all products in both orders.

\emph{A tilting complex with two terms.}
Take the left projectives $P_i=\Lambda e_i$ for $B_1$ and
write maps in the order of application. Thus a map
$P_i\to P_j$ is right multiplication by an element of $L_{ij}$.
Take $P_9$ concentrated in degree $0$. For $i\ne9$ take $P_i$ in degree $-1$ with
target $P_9$ in degree $0$ if $i=2,3,4,5,10$, and zero
otherwise. For $i<9$ with nonzero target use as differential $d_i$ the vector
with entries $5^{a^r_{i9}}$ on the common rows. For $i=10$ use
$5/u_{15}$ on the unique common row.
These generate the indicated corners under the diagonal
order at $9$, since on two common rows they are generators
of the congruence lattice. Thus the maps are left
$\operatorname{add}(P_9)$-approximations also on reduction.
They are minimal since the nonzero targets are indecomposable
and the generators remain nonzero modulo $5$ in their corners.

The direct sum of these complexes and $P_9$ is tilting after
reduction. Indeed the approximation makes each map to the
shift by $1$ null-homotopic, and symmetry gives vanishing for
the opposite shift. The triangles recover every $P_i$, so
the complex generates. On the integral Hom complexes, reduction and
Nakayama's lemma then give vanishing outside degree $0$,
torsion freeness in degree $0$ and base change there. Hence
the endomorphism order, with multiplication in the order of
application, is the image of the integral chain maps on
cohomology over the fraction field. Over that field a common
constituent of the two terms of a summand cancels since the
differential on it is nonzero. On $S_9=\{9,12,15\}$ only the
constituents of the targets absent from the corresponding sources
survive, in degree $0$, including all of $P_9$ in the stalk
complex. Outside $S_9$ only the sources contribute, in degree
$-1$. Each surviving constituent has multiplicity $1$ in its summand.

To compare this image with the order for $B_0$, list first
the rows and then the summands for $B_1$ in the order
corresponding to $B_0$.
\[
 (2,1,15,4,5,3,7,8,9,12,14,13,6,11,10,16),\qquad
 (2,1,9,4,5,3,7,8,10,6).
\]
The incidences agree in this ordering. In the indexing for $B_0$, take
the scales $s_{ri}$ to be $1$ except for
\[
\begin{array}{c|rrrrrrrrr}
 (r,i)&(3,1)&(9,4)&(9,5)&(10,6)&(10,9)&(14,7)&(14,10)&(15,8)&(15,10)\\ \hline
 s_{ri}&2&5&5&40&5&8&5&8&5
\end{array}.
\]
Multiplying coordinate $r$ of a map from $i$ to $j$
by $s_{rj}/s_{ri}$ gives equality with the target lattices
on all $66$ nonzero corners indexed by ordered pairs. This is diagonal
conjugation, so also gives equality of products.

The $66$ lattice equalities can be checked over
$\mathbb{Z}_{(5)}$. For a diagonal corner, order the rows of
its support and let $s$ be the last. Write $e_r$ for the coordinate vectors.
Use the constant vector, $5(e_r-u_r e_s/u_s)$ for each
intermediate row $r$, and $25e_s$. For a corner with $i<j$ use
the coordinate basis after normalisation when $b_{ij}=0$,
and $(1,1),(0,5)$ when $b_{ij}=1$. Multiply the
projections by their powers of $5$. If $M$ has the resulting
basis of $L_{ij}$ as its rows, then a basis of $L_{ji}$ consists of the rows of
$(M^{-1})^{\mathrm{t}}\operatorname{diag}(25/u_r)$.
For each pair of source summands indexed by $i,j$ form a
matrix with one row for each basis map $a$ in degree $-1$
or $b$ in degree $0$, omitting absent terms. Its first
$16$ columns are the coefficients of
\[
                           a d_j-d_i b
\]
in the simple components over the fraction field, with zeros for absent entries. In the
remaining columns, one for each ordinary character occurring in both cohomology modules,
enter $a$ outside $S_9$ and $b$ on $S_9$. Use row elimination
on the first $16$ columns, always pivoting at an entry of least
$5$-valuation in the current column. The rows with first part
$0$ now give generators of the image in the remaining columns,
since these operations are unimodular over $\mathbb{Z}_{(5)}$.
Permute the indices and scale as above. Apply elimination to these
generators, to the target basis and to their union. In each
case all three ranks equal the number of common constituents and all
three sums of the valuations of the pivots agree. In order of increasing
positive rank $1,2,3,4,5$, the counts are $26,30,3,4,3$.
At rank $2$ the sums $1,2,3$ occur $6,18,6$ times,
respectively. At the other ranks the sum equals the rank.
Thus both lattices have index $1$ in their sum. They remain
equal after extension to $\mathcal{O}$.

\emph{The outer involution.}
The permutations of the ordinary characters in the two blocks are
\[
 (4\,5)(7\,8)(10\,11)(13\,14),\qquad
 (4\,5)(7\,8)(11\,12)(14\,15).
\]
These follow by inducing each ordinary character to the
corresponding table with suffix \texttt{.2} and restricting,
then subtracting the original character. One can also check
that a simple reflection acts nontrivially in both blocks
by conjugating the classes of the two permutation groups.
On the characters of degree $224$ in $B_1$ and on those of
degree $84$ in $B_0$ it interchanges two characters in each case. The action on the
columns for $B_1$ is $(4\,5)(7\,8)$, since the columns are
distinct. In particular column $9$ is fixed. By triality
the transposition for $S$ may be chosen to be the one induced
by the cover. Changing the order of characters of equal degree
only conjugates the permutation. Enumerating the permutations
of characters of equal degree preserving the set of columns gives
groups of orders $2,6$, the latter acting as the full symmetric
group on characters $3,4,5$. Each such permutation gives an order
isomorphism by the reconstruction above. Indeed the permutation
preserves the trace weights and the equations
for pairs of columns with two common rows. The unique nonzero solution and the changes of
basis by powers of $5$ and by units therefore apply in the
permuted coordinates too. Thus one may conjugate
the target involution to the indicated transposition.

Minimality of the approximations makes the tilting object
invariant under the involution. Indeed one can adjust the action on
the integral order by inner conjugation to permute the chosen
idempotents, and the maps to $P_9$ are minimal also over
$\mathcal{O}$ by reduction. The induced action on the ordinary characters of its endomorphism order is that on the ordinary characters of $B_1$.
The indicated bijection therefore makes the two actions agree
on ordinary characters.

Agreement on ordinary characters suffices up to an
inner automorphism of the order over $\mathcal{O}$.
An $\mathcal{O}$-algebra automorphism of the target order fixing each ordinary character
also fixes the distinct columns of the decomposition matrix. After inner adjustment
it fixes the idempotents, so acts by diagonal conjugation over
the fraction field. The diagonal scalars can be made units by
a common scaling in each row, by preservation of all the
valuations of the coordinate projections. Their residues have product $1$ with
the indicated alternating exponents on the four incidences of each pair of columns with two common rows.
The target incidence graph is connected with
$40-16-10+1=15$ independent cycles. The $15$ vectors of
the cycles of length $4$ span a direct summand of the free
abelian group on the edges, since all the nonzero diagonal entries of
the Smith normal form are $1$. As their rank is $15$,
they generate the group of integral cycles. The residues therefore factor into row and column
scalars, as is also seen by propagating them along a spanning
tree. Remove the row scalars by central units over the
fraction field and the column scalars by inner conjugation
over $\mathcal{O}$. The remaining scalars have the form $1+5z_{ri}$.

Multiplying all entries in row $r$ by $1+5x_r$ gives
an integral diagonal unit provided
\[
                 \sum_{r\in S_i} u_r(x_r+z_{ri})=0\bmod 5
                       \qquad(1\le i\le10).
\]
This system has a solution since the target $d$ has rank $10$
modulo $5$ and every $u_r$ is a unit. By the formula for the diagonal
corners, the resulting diagonal elements belong to those
corners and have residue $1$. They are thus units, so the
original automorphism is inner.

Thus the involution on the endomorphism order agrees with
the involution for $B_0$ up to an inner automorphism, also
after reduction. Now realise the chosen isomorphism of
endomorphism algebras by a two-sided tilting complex. Let $T$
be the left tilting complex obtained by reduction modulo $5$ over the source algebra
$A$ and set $R=\operatorname{End}_A^\bullet(T)^{\mathrm{op}}$,
with the graded opposite multiplication.
Thus multiplication in $\mathrm{H}^0R$ is in the order of application.
The maps
\[
                  R\longleftarrow \tau_{\le0}R
                         \longrightarrow \mathrm{H}^0R
\]
are quasi-isomorphisms of differential graded algebras since
$\mathrm{H}^iR=0$ for $i\ne0$. Restrict the right action on $T$ to
the truncation, extend scalars in the derived sense to $\mathrm{H}^0R$
and use the chosen isomorphism with the target. This preserves
$T$ as a complex of left modules in the derived category and
induces the required right action there. Tensoring with this
bimodule is fully faithful on the regular $\mathrm{H}^0R$-module and all its
shifts by construction, hence on perfect complexes, and its
image generates since $T$ is tilting. The derived $A$-dual
gives the inverse two-sided tilting complex by the unit and counit on generators.
Twisting both actions gives the same object on the left with the same
right action in the left derived category after inner adjustment.
Tensoring on the left with the inverse complex gives two
objects concentrated in degree $0$. The isomorphism of left
modules intertwines the right actions, so it is a bimodule
isomorphism. Tensoring back proves invariance. The Morita
equivalences with the basic algebras preserve this invariance
since the chosen idempotents are fixed up to conjugacy.
Extending scalars gives the assertion over $k$.
\end{proof}

Compose this equivalence with the graded derived equivalence
compatible with the Brauer map for the principal block of
$S$ given by Proposition~\ref{dnew:top} ($d=4$ and defect rank $2$) and
the inverse of the equivalence on the normalisers given by the linear character of $N$.
For the middle equivalence use its identity component,
invariant under the involution represented by an element
of $\widetilde N$. Indeed $W=G\widetilde N$ by conjugacy
of Sylow subgroups, so this representative and the reflection
in Lemma~\ref{dnew:double} differ by simultaneous inner
automorphisms on the two groups in that lemma. The composite is invariant under the
simultaneous action on $G$ and $N$, so Corollary~\ref{cor:cyclic}
applies.

\subsection{Conclusion for the orthogonal groups}\label{gr:12.17}

\begin{proposition}\label{dnew:result}
Let $b$ be a block in~\eqref{eq:sector} of type $\mathsf{D}_n^\epsilon$
or $ {}^3\mathsf{D}_4$. Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{proposition}

\begin{proof}
The defining prime, the prime $2$, the
triality groups and the specified tori have already been treated. Apply
Proposition~\ref{dnew:top} at maximal rank and
Proposition~\ref{dnew:linear} when $d=1$ for unipotent blocks
and for blocks whose semisimple element has a lift with
precisely the two eigenvalues $1$ and $-1$. Proceed by
induction on the absolute rank in the two even orthogonal
families. For a proper Levi subgroup apply
Lemmas~\ref{dnew:angle} and~\ref{dnew:square}
if $J=L$, and Lemma~\ref{dnew:two} if $|J:L|=2$. In either
case it remains to treat a block of $L$ of abelian defect
in a $p'$-extension. The group $[\mathbf{L},\mathbf{L}]^F$
is a direct product of simply connected finite groups, one for
each Frobenius orbit of components, since $\mathbf{G}$
is simply connected. A proper subdiagram gives type $\mathsf{A}$,
smaller $\mathsf{D}$, or a diagram twist of these, possibly triality.
The nonperfect factors in this list are solvable
($\mathrm{SL}_2(2)$, $\mathrm{SL}_2(3)$ and $\mathrm{SU}_3(2)$).
As $L/[\mathbf{L},\mathbf{L}]^F$ is abelian, the last term $K$
of the derived series of $L$ is obtained from this product by
discarding the solvable small factors. It is characteristic
in $L$. Apply induction and Lemmas~\ref{dnew:prod}
and~\ref{dnew:sol} to $K\lhd L$.

When $K=1$ the induction begins with the identity on the
trivial group.

It remains to consider $\mathbf{S}=1$. In split rank $4$, if
the diagram image contains a $3$-cycle, then the torus calculation
covers every remaining block of noncyclic defect associated with a nonidentity element.
Otherwise the vector node may be chosen to be fixed. For a
unipotent block apply Propositions~\ref{dnew:linear},
\ref{dnew:quadratic} and~\ref{dnew:unipotent} according to $d$.
With the vector node fixed and $\mathbf{S}=1$, the case of a reciprocal
pair $\{i,-i\}$ with $i^2=-1$ has already been treated by the
proper Levi subgroup with $|J:L|=2$ and Lemma~\ref{dnew:two},
even when both $1$ and $-1$ also occur. For a semisimple
element with a lift whose only eigenvalues are $1$ and $-1$,
use Proposition~\ref{dnew:linear} when $d=1$. For $d>1$ apply
Propositions~\ref{dnew:rational} and~\ref{dx:main} according
as Frobenius fixes each eigenspace or interchanges the two.
For a central quotient use the lift of the action and the
averaging idempotent as in Proposition~\ref{dnew:top}, then apply
Corollary~\ref{cor:hall} to the extension.
For the exceptional double cover use Lemma~\ref{dnew:double},
the equivalence for the simple quotient and the twist by the restriction
to $N$ of the chosen linear character of $\widetilde N$ taking $z$ to $-1$.
\end{proof}

\section{The groups of types \texorpdfstring{$\mathsf{G}_2$, $\,{}^3\mathsf{D}_4$, $\,{}^2\mathsf{B}_2$, $\,{}^2\mathsf{G}_2$ and $\,{}^2\mathsf{F}_4$}{G2, triality, Suzuki and Ree}}\label{sm:sec}\label{gr:13}

Assume~\eqref{eq:sector} and let $N=\Norm_G(D)$. Consider~\cite[(1.1)]{GradedReduction} in the form~\eqref{eq:brauercompat}.
Use Proposition~\ref{prop:cyclicdef} for cyclic defect and
Theorem~\ref{hf:main} when the hyperfocal subgroup is cyclic or
Klein four. For a maximal $b$-Brauer pair $(D,f)$ let
$E=\Norm_G(D,f)/\Cent_G(D)$. Since $D$ is abelian, $E$ is a
$p'$-group and the hyperfocal subgroup is $[D,E]$.
The required vanishing is discussed in Section~\ref{sm:van} and the case of~$2.G_2(4)$ in Section~\ref{sm:double}.

\subsection{The Suzuki groups and the Ree groups of type \texorpdfstring{$\,{}^2\mathsf{G}_2$}{2G2}}\label{sm:one}\label{gr:13.1}
For the Suzuki group with $q=2^{2i+1}>2$ the cyclic tori
have
orders $q-1,q\pm\sqrt{2q}+1$~\cite[\S\S2.1--2.2]{ar14045470}. They are pairwise coprime and
their product is $(q-1)(q^2+1)$, the odd part of the group
order. Thus every Sylow subgroup of odd order is cyclic.
Consequently the Schur multiplier is a $2$-group. Indeed for
each odd prime $\ell$ restriction to a Sylow $\ell$-subgroup
is injective on the $\ell$-part of $\mathrm{H}^2({}^2B_2(q),\mathbb{C}^\times)$
by corestriction, and the latter cohomology group for a cyclic
group is trivial. For the determination of the multiplier see
Alperin and Gorenstein~\cite{AG66}.
Thus the Sylow $p$-subgroups of every covering group are cyclic
for odd~$p$. In characteristic~$2$ only the simple quotient
occurs in~\eqref{eq:sector}. Its blocks have Sylow or trivial
defect by Humphreys~\cite[\S\S8.5 and~20.3]{Humphreys}.
The Sylow subgroup is nonabelian. In the notation of
Downs--Jones~\cite[Section~2.1]{ar14045470}, the second
coordinate of $(a,b)(c,d)$ contains the term $ac^{\sqrt{2q}}$.
For $a=1$ choose $c$ not fixed by $x\mapsto x^{\sqrt{2q}}$.

For the Ree group of type $\,{}^2\mathsf{G}_2$ with $q=3^{2i+1}>3$
the multiplier is trivial~\cite[Chapter~5, Table~1]{ar12116350}. The blocks in defining characteristic
again have trivial or Sylow defect by Humphreys~\cite[\S20.3]{Humphreys}.
By Jones~\cite[\S8]{ar13045450} the Sylow $3$-subgroups are nonabelian
and the cyclic Hall subgroups of orders
$(q-1)/2,(q+1)/4,q\pm\sqrt{3q}+1$ account for every
prime $p>3$ dividing the group order, since the product of
these orders is $(q-1)(q^3+1)/8$. The simple group
$\,{}^2G_2(3)'$ is $\mathrm{PSL}_2(8)$ and is covered by Theorem~\ref{ta:main}.

Let $p=2$. A Sylow $2$-subgroup $P$ is isomorphic to $C_2^3$,
all involutions are conjugate and for $1\ne t\in P$,
$\Cent_G(t)=\langle t\rangle\times\mathrm{PSL}_2(q)$
by Jones~\cite[Section~8]{ar13045450}. It follows that
$\Cent_G(P)=P$ and $|\Norm_G(P)/P|=21$.
The Klein four subgroup of $P$ in the second factor lifts to a quaternion
group in $\mathrm{SL}_2(q)$. Choose lifts $i,j$ of generators of the Klein four group.
They square to $-1$ and anticommute, since otherwise they would
lie in a cyclic torus. Thus $1,i,j,ij$ form a basis of $M_2(\mathbb{F}_q)$.
Conjugation fixing the two projective images can only change
the signs of $i,j$, and all four sign choices are inner in the
quaternion group. Thus the centraliser of the Klein four group
in $\mathrm{PSL}_2(q)$ is the group itself, and $\Cent_G(P)=P$.
The matrix $(1+i+j+ij)/2$ has determinant~$1$ and permutes
the three involutions of the Klein four group cyclically. Since
$|\mathrm{PSL}_2(q)|_2=4$, the normaliser of the Klein four
group has order~$12$. If $x,y\in P$ are involutions and
$gxg^{-1}=y$, then $gPg^{-1}$ and $P$ are Sylow $2$-subgroups
of $\Cent_G(y)$. Thus for some $c\in\Cent_G(y)$,
$cg\in\Norm_G(P)$. Hence $\Norm_G(P)$ acts transitively on the
seven involutions of $P$. The stabiliser of $t$ has order
$2\cdot12$, whence $|\Norm_G(P)/P|=7\cdot3=21$.
Since $\Cent_G(P)=P$ and $kP$ has a unique block, only the
principal block can have full defect.
For smaller defect groups the initial reductions apply.
For the principal block let $D=P$. By the result of
Landrock--Michler and Okuyama stated in
Koshitani, M\"uller and Noeske~\cite[Theorem~1.6]{KMN11},
the principal block and its Brauer correspondent are Rickard
equivalent. In Theorem~1.6 of Koshitani, M\"uller and Noeske one may use
the Witt vectors of $\overline{\mathbb{F}}_2$, since the Sylow
$2$-subgroups have exponent $2$ for every $q$ in the theorem,
including $q=3$, and the ring contains all roots of unity of
odd order. Reduce modulo $2$ and extend scalars to $k$.
Here $kN$ has a single block since $P$ is a normal Sylow subgroup
and is self-centralising.

In the notation of Section~\ref{sec:introduction} the image of $\Norm_A(P)$ on
$P$ is a $2'$-group of order divisible by $21=|\Aut(P)|_{2'}$.
Thus $A=G\Cent_A(P)$. Here $N=\Norm_G(P)$ and $\Br_P(b)=1$.
Every $a\in\Cent_A(P)$ can be adjusted by $P$ to centralise
$N$. Indeed $n\mapsto ana^{-1}n^{-1}$ takes values in
$\Cent_G(P)=P$, is a cocycle for conjugation and vanishes on $P$.
Since $N/P$ has odd order the cocycle is principal. Hence
$\Cent_A(N)\to\Gamma$ is surjective, so each component of
$\mathcal{C}(V)$ contains a unit. By~\cite[Lemmas~2.5(i) and~2.8]{GradedReduction}
the supports of $\overline{\mathcal{C}}(U)$ and
$\overline{\mathcal{C}}(V)$ are both $\Gamma$. Thus conjugation
by every element of $\Norm_A(P)$ induces inner automorphisms
of both block algebras. The two-sided tilting complex is therefore
invariant and Lemma~\ref{ta:inner} gives~\eqref{eq:brauercompat}.

\subsection{Determining the block and the action from a torus}\label{sm:torus}\label{gr:13.2}
To apply Corollary~\ref{cor:cyclic}, determine the block in the series and the factor set.

\begin{lemma}\label{sm:recognition}
Let $(D,f)$ be a maximal $b$-Brauer pair, $N=\Norm_G(D)$, $T=\Cent_G(D)$ and $E=\Norm_G(D,f)/T$. Suppose that $T=D\times K$ is abelian, $K$ is a $p'$-group and $f=e_\theta$ for a linear character $\theta$ of $K$.
Suppose that $C$ is a bounded complex of $(kG,kTf)$-bimodules whose terms
on $G\times D$ are summands of permutation modules on sets free on
each side. Suppose the following hold.
\begin{enumerate}
\item In $\Kb(kG\text{-}\proj)$, $\Hom(C,C[j])=0$ for every $j\ne0$ and $L=\End(C)$ has dimension $|D||E|$.
\item For every injection $\varphi:D\to G$, the complex of Brauer quotients $C(\Delta_\varphi)$ at the graph of $\varphi$ is contractible
unless $\varphi$ is $G$-conjugate to the inclusion. For the
inclusion the quotient is homotopy equivalent to $P=kTf$ in
degree $0$. These assertions are in the homotopy category
with $\Cent_G(\varphi(D))$ acting on the left and $D$ on the right.
\item For each $a\in E$ there is a homotopy equivalence $u_a$ of $C$ with both actions, $G$-linear on the left and $a$-semilinear on the right, with $u_1=1$.
\end{enumerate}
Then $kGb$ and $kNb'$ admit a two-sided tilting complex invariant in
the derived category under each automorphism $\alpha$ stabilising
$(D,f)$ for which $C$ admits a homotopy equivalence respecting both actions up to the twist by $\alpha$.
\end{lemma}

\begin{proof}
Set $R_0=kD$, $J=J(R_0)$ and $\tau=\sum_{d\in D}d$ acting on the
right. Use ordinary composition in $L$. For an endomorphism
of a projective left $kG$-module take the coefficient of $1$
in the trace of its matrix after adding a projective complement
and extending the endomorphism by zero. Write $t$ for the
alternating sum of these traces on the terms of the complex. Cyclicity
makes it independent of complements and homotopies. For a $(G,D)$-linear chain endomorphism $s$ let $s_0$ be the induced endomorphism
of $P$ at $\Delta D$, viewed as an element of $R_0$. Then
\[
 t(\tau s)=|K|^{-1}\operatorname{aug}(s_0).
\]
Indeed on a permutation set $Z$ the contribution at a left orbit
$Gz$ is $\sum_d s_{zd,z}$. This is constant on $D$-orbits of left
orbits, so only fixed orbits contribute. Write $zd=\varphi(d)z$.
For each conjugacy class of injections the orbits in question
correspond to $\Cent_G(\varphi(D))$-orbits on
$Z^{\Delta_\varphi}$. The corresponding submatrix on fixed points
is the Brauer construction. Extend maps by zero on complements to
obtain the same identity for summands and take alternating sums.
Only $P$ contributes, giving the coefficient of $1$ in $\tau f s_0$.

Let $r_d$ denote right multiplication by $d$. Conjugating
$r_du_au_c^{-1}$ by $r_x$ replaces $d$ by
$dx\bigl((ac^{-1})(x)\bigr)^{-1}$. Thus the terms of
$t(\tau u_a u_c^{-1})$ are constant on cosets of
$(1-ac^{-1})D$. This gives
$t(\tau u_a u_c^{-1})=|K|^{-1}\delta_{a,c}$ by faithfulness
of the action of $E$. The map $R_0^{|E|}\to L$ with columns
$u_a$ is injective on the socle by pairing with the $u_c^{-1}$ under $t$, hence injective and therefore
bijective. The same lower bound holds on $bC$ since
$\Br_D(b)f=f$. Thus $C$ is isomorphic to $bC$ in the homotopy
category of left modules. The algebra $S_0=\Cent_L(R_0)$
is local with radical
$S_0\cap JL$. Indeed a coefficient of $u_a$ for $a\ne1$ in the
centraliser annihilates a nonzero difference $d-a(d)$ and so lies
in $J$. Here $JL$ is a nilpotent two-sided ideal.

Set $I=\Norm_G(D,f)$ and
$H=\End_{kN}(kN\otimes_{kT}P)=(fkNf)^{\mathrm{op}}$.
Right multiplication embeds $R_0$ also in $H$. For a
$G$-linear, right $a$-semilinear chain map $v$ as in
\textup{(3)}, choose $n_a\in I$ over $a$ and set
\[
 \ell(v)(n\otimes z)=nn_a^{-1}\otimes
                      \mathrm{H}^0((n_av)(\Delta D))(z).
\]
Here $(n_av)(dxd^{-1})=a(d)(n_av)(x)a(d)^{-1}$
for $d\in D$. Replacing $n_a$ by $tn_a$ for $t\in T$ has no effect in the tensor product over $kT$,
and using $n_an_c$ for $ac$ gives multiplicativity. The formula
induces an isomorphism $\rho:L/JL\to H/JH$. Indeed if $v$ is
right $a$-semilinear, then $vu_a^{-1}$ belongs to $S_0$, so $\bar v$
is a scalar multiple of $\bar u_a$ in $L/JL$. These
lines are independent since the $u_a$ form an $R_0$-basis.
The same holds for $H$. For $a=1$ and $s=v$, the scalar of $\bar v$
is $|K|t(\tau s)=\operatorname{aug}(s_0)$, since $\tau J=0$.
This is also the scalar of $\overline{\ell(v)}$. For $m=|a|$,
apply this to $vu_a^{m-1}$ and $u_a^m$
to compare the coefficients of $v$ and $\ell(v)$ relative to the
corresponding units. This also proves independence of the choice of chain maps representing the same morphisms in the homotopy category of left modules.
The images of the $u_a$ and of the $\ell(u_a)$ form bases
of the two quotients, and the formula is multiplicative.

Choose the $n_a$ lifting a complement to $D$ in $I/K$.
Right multiplication by $n_a^{-1}f$ gives units $q_a$ in $H$ with
factor set in $k^\times$. In $L$, the units inducing elements of
$E$ by conjugation on $R_0$, modulo scalars, form an
extension of $E$ by $1+J(S_0)$. It splits by averaging on
successive quotients of the powers of $J(S_0)$ since
$p\nmid |E|$. Lift the section to units of $L$ and scale each so
its reduction maps to $\bar q_a$ under $\rho$. The two
factor sets now agree by reduction. Mapping these units to $q_a$
gives an algebra isomorphism $L\to H$ over $R_0$.

The following construction gives a tilting complex for the whole block. Set $B=fkNf$.
For the differential graded algebra
$\mathcal{A}=\Hom_{kG}^{\bullet}(bC,bC)^{\mathrm{op}}$ there are quasi-isomorphisms
$\mathcal{A}\leftarrow\tau_{\le0}\mathcal{A}\to \mathrm{H}^0(\mathcal{A})\simeq B$
over $R_0$ by \textup{(1)}. In degree $0$ the truncated complex has the cycles of $\mathcal{A}$. Restricting along the first map and taking the derived tensor product with $B$ along the second gives a $(kGb,B)$-complex $X$ isomorphic to $bC$ after
restriction in the derived category to $(kGb,R_0)$-bimodules. It is perfect on
the right since it is so over $R_0$ and $B/R_0$ is separable
(average $v^{-1}\otimes v$ over the units $v=n_a^{-1}f$).
Tensoring with $X$ is fully faithful on perfect complexes
by~\textup{(1)}, since the induced map on the endomorphism
algebra of the generator $B$ is the isomorphism constructed
above. Its right adjoint preserves perfect complexes since it
sends $kGb$ to the $k$-dual of $X$ by symmetry. The cone of the
counit on $kGb$ is therefore right orthogonal to the image,
and also left orthogonal by symmetry. Thus the triangle for the counit
splits. The projection onto the summand in the image gives a
central idempotent since there are no maps between the summands
in either direction. It is nonzero since the image contains
$X\ne0$ and $kGb$ generates. It must therefore equal $b$, so $X$ gives a
derived equivalence. The idempotent $f$ is full in $kNb'$ since
$b'=\Br_D(b)$ is the orbit sum of $f$, by conjugacy of maximal
pairs and normality of $D$ in $N$.

Let $h$ be the homotopy equivalence for $\alpha$. Conjugation by $h$ acts on $L$. On the
induced module use $n\otimes z\mapsto\alpha(n)\otimes h_\Delta(z)$,
where $h_\Delta$ is induced on $P$. This makes $\ell$ equivariant
on chain maps, using $\alpha(n_a)$ for the new lift. On $P$ the
map differs from the natural action of $\alpha$ by a unit of $R_0$, scalar
modulo $J$. Consequently the action on $H$ induced from $L$
and the natural action of $\alpha$ agree on $R_0$ and modulo $JH$. Their ratio
$\gamma$ is inner, since
\[
 |E|^{-1}\sum_a\gamma(q_a)q_a^{-1}\in 1+JH
\]
centralises $R_0$ and intertwines the two actions of the
$q_a$ by reindexing. After adjusting $h$ by the corresponding
unit of $L$, it intertwines the right
actions in the derived category of left modules. Compose the twisted complex on the left with the inverse of $X$. The resulting complex has cohomology only in degree $0$, where it is the regular bimodule. Truncation therefore gives an isomorphism with the regular bimodule in the derived category of bimodules. Finally, the equivalence induced by the full idempotent $f$ is $\alpha$-invariant.
\end{proof}

\begin{lemma}\label{sm:toruscompat}
Let $G\trianglelefteq A$ with $p\nmid |A:G|$, and let $(D,f)$ be
a maximal pair for an $A$-invariant block $b$, with $D$ abelian.
For $T=\Cent_G(D)$ and $E=\Norm_G(D,f)/T$,
suppose that $i$ is a primitive idempotent of $kTf$ and $C$ is a bounded
$(kG,kD)$-complex whose terms are summands of permutation
modules on sets on which both $G$ and $D$ act freely.
Suppose that \textup{(1)} and \textup{(2)} of Lemma~\ref{sm:recognition}
hold with $P=kTi$, with $T$ acting on the left and $D$ on the right.
Suppose further that the following chain maps on $C$ exist, each
invertible in the homotopy category of left $kG$-modules. In \textup{(2)}
give the target the action $g\cdot x=({}^hg)x$.
\begin{enumerate}
\item For each $a\in E$, a map $u_a$ that is $G$-linear on the left and $a$-semilinear on the right, with $u_1=1$.
\item For each $h\in\Norm_A(D,f)$, a map that is $h$-semilinear on both sides.
\end{enumerate}
Then there is a graded derived equivalence for $A$ compatible with the Brauer map.
\end{lemma}

\begin{proof}
Let $N=\Norm_G(D)$, $I=\Norm_G(D,f)$, $M=\Norm_A(D,f)$,
$E=I/T$ and $\Gamma=A/G$. Thus $E$ is a $p'$-group acting
faithfully on $D$, and $M/I=\Gamma$ by conjugacy of maximal pairs.
Write
\[
 R=kGb,\quad S=kNb',\quad W=kNi,\quad
 B=iSi,\quad H=\End_{kN}(W)=B^{\mathrm{op}}.
\]
Since $b'$ is the $N$-orbit sum of $f$, $i$ is full in $S$ and
$W=Si$. For $T$ as in Lemma~\ref{sm:recognition} one may take $i=f$.
In general $h$ need not fix $i$.

\emph{The complex in degree~$1$ of the grading.}
As in Lemma~\ref{sm:recognition} write $L$ for the endomorphism
algebra of $C$ in the homotopy category of left modules, $R_0=kD$,
$J=J(R_0)$ and $\tau=\sum_{d\in D}d$. Since $(D,f)$ is maximal
and $D$ is abelian, $f$ has defect $D$. As $D$ is central in
$T$, the image of $f$ in $k[T/D]$ is a block of defect $0$.
If $T=D\times K$, $i$ may therefore be taken in the block $kKf$ of defect $0$.
In all cases $kTf/JkTf$ is a matrix algebra. Each corner
$i(kT)i'$ for two primitive idempotents of this block algebra
$kTf$ is projective over $R_0$ as a summand of $kT$ and has
rank $1$ by reduction. In particular right multiplication
induces an isomorphism $R_0\simeq\End_{kT}(P)$. For any $(G,D)$-linear
chain endomorphism $s$, denote its effect on $\mathrm{H}^0(C(\Delta D))=P$
by $s_0\in R_0$. The same computation on fixed points of the permutation sets
as in Lemma~\ref{sm:recognition} gives the following formula for $t$
\[
               t(\tau s)=\kappa\operatorname{aug}(s_0),
             \qquad \kappa=[1]\bar i\ne0 ,
\]
where $\bar i$ is the image in $k[T/D]$.
Indeed the surviving trace is the coefficient of $1$ in
$\tau i s_0$. On the matrix summand of $k[T/D]$ the coefficient of $1$
is a nonzero multiple of matrix trace, since its product pairing
is perfect. In particular a $(G,D)$-linear chain endomorphism invertible on the
left acts invertibly on $P$. Take a polynomial in it giving the
inverse in $L$, and apply the formula to the product minus the
identity.

For $m=|a|$ choose a polynomial $P_a$ with $P_a(u_a^m)u_a^m=1$ in $L$.
Then $u_a^{m-1}P_a(u_a^m)$ represents the inverse of $u_a$ in $L$ and is $a^{-1}$-semilinear on the right. Thus the trace
calculation with $\tau u_a u_c^{-1}$ still gives
$\kappa\delta_{a,c}$. As before, the $u_a$ give an $R_0$-basis
of $L$, also after multiplication on the left by $b$, since
$\Br_D(b)f=f$. Henceforth use $C_b=bC$, which equals $C$ in
the homotopy category of left modules. Set $S_0=\Cent_L(R_0)$. The ideal
$JL$ is nilpotent and the image of $S_0$ in $L/JL$ consists
of scalars, by faithfulness on $D$.

A $G$-linear, right $a$-semilinear chain map $v$ on $C_b$
gives the following operator on $W=kN\otimes_{kT}P$.
\[
 \ell(v)(n\otimes z)=nn_a^{-1}\otimes
                  \mathrm{H}^0((n_a v)(\Delta D))(z),\qquad n_aT=a .
\]
It is well defined since the second factor is left semilinear
over $T$. It is independent of the lift and multiplicative on
these maps. Each $\ell(u_a)$ is a unit, by applying the trace
formula to $u_a^m$. For the coset $Tn_a^{-1}$ the corresponding summand of $H$
has rank $1$ over $R_0$, since $i(kT)n_a^{-1}i=i(kT)({}^{n_a^{-1}}i)n_a^{-1}$. All cosets outside
$I$ contribute $0$. Thus the $\ell(u_a)$ are an $R_0$-basis.
The formula for the residue for $a=1$ and its application to
$u_a^m$ and $vu_a^{m-1}$ as in Lemma~\ref{sm:recognition} give
an algebra isomorphism
\[
       \rho\colon L/JL\longrightarrow H/JH,\qquad
                       \bar v\longmapsto\overline{\ell(v)} .
\]
In particular for a $(G,D)$-linear chain map its scalar
residue is the augmentation of its effect on $P$. These statements
apply to $C_b$ by extending maps by zero on its complement.

The lifting of $\rho$ over $R_0$ in Lemma~\ref{sm:recognition}
works without change. Indeed on either side, conjugation
on $R_0$ maps the units inducing elements of $E$ onto $E$.
If $Z$ denotes the centraliser of $R_0$ in the respective algebra,
the kernel modulo scalars is $1+J(Z)$. Averaging is again possible on
$J(Z)^m/J(Z)^{m+1}$.
Take sections modulo scalars and choose
representatives whose reductions correspond under $\rho$, by rescaling.
Their factor sets agree since they have values in $k^\times$. Thus
fix an isomorphism $L\simeq H$ over $R_0$ lifting $\rho$.
The truncation and generation argument of Lemma~\ref{sm:recognition} gives
a two-sided tilting complex $X$ for $R,B$ realising this right
action on $C_b$ in the homotopy category of left modules. Here $B$ is symmetric, since it is Morita equivalent to $S$, and is a crossed product over $R_0$ by the units
just described. Thus $B$ is separable over $R_0$. Set
\[
         W^\vee=\Hom_S(W,S),\qquad Y=X\otimes_B W^\vee .
\]

\emph{Semilinear maps.}
For $h\in M$ let $v$ be the restriction to $C_b$ of a map as in \textup{(2)}, and write
\[
       m_v(n\otimes z)={}^h n\otimes \mathrm{H}^0(v(\Delta D))(z).
\]
This is $h$-semilinear on the left over $S$, and is multiplicative
under composition of the given maps. It is invertible by composing
with a map for $h^{-1}$ and applying the trace formula to
both composites. If $l$ denotes the map for $h^{-1}$, then for any $G$-linear,
right $a$-semilinear chain map $u$,
\[
       \ell(vul)=m_v\ell(u)m_l,\qquad \ell(vl)=m_vm_l
\]
by choosing $\,{}^h n_a$ as the lift of $\,{}^h a$. Under the isomorphism $L\simeq H$, conjugation by $v$ on $L$ agrees with conjugation by $m_v$ on $H$ on $R_0$ and modulo $JH$. Indeed, in the homotopy category of left
modules,
\[
       vuv^{-1}=(vul)(vl)^{-1}.
\]
Thus the map $l$ is needed only to form $vul$ and
the unit $vl$.

Correct $v$ by a unit of $1+JL$ centralising $R_0$ so that the
two actions agree exactly, by the average over $E$ in the last
paragraph of Lemma~\ref{sm:recognition}. The resulting isomorphism on the left lifts to an
isomorphism $u_v$ of $X$ in the derived category of bimodules
with twists $h$ on $R$ and conjugation by $m_v$ on $B$.
Indeed, viewing the map as linear from the twisted complex to
$X$, tensor with an inverse tilting complex on the left. Both objects obtained
are isomorphic to $B$ on the left, so are concentrated in degree
$0$ also as bimodule objects. The given map intertwines their
right actions there and hence is a bimodule isomorphism. Tensoring again with $X$ gives the required isomorphism. On $Y$ take the map
\begin{equation}\label{sm:coltrans}
      u_v\otimes\bigl(\xi\longmapsto
               \operatorname{Int}(h)\circ\xi\circ m_v^{-1}\bigr).
\end{equation}

Next compare products of maps for the elements of $M/I$.
For two choices $v,v'$ for the same $h$, let $q=m_{v'}^{-1}m_v$
in $H$ and denote by $b_q\in B$ the corresponding right
multiplier on $W$. The ratio of the two maps~\eqref{sm:coltrans},
in the same order as $q$, acts by $u_{v'}^{-1}u_v$ and by
$\xi\mapsto\xi\circ q^{-1}$. By balancing, its image on $X$
under the inverse Morita equivalence acts on the complex of left modules as
\[
                 x\longmapsto (u_{v'}^{-1}u_v)(x)b_q^{-1}.
\]
This has residue $1$ modulo $JL$. Indeed apply $\rho$ to
$lv'$ and $lv$ for a map $l$ associated with $h^{-1}$. The corrections
are in $1+JL$ and conjugation by each of these maps preserves $JL$ since it preserves $J$.
The ratio is a unit of $\Zent(R)$ by invertibility of $Y$, so
has residue $1$ there too, since the composite $\Zent(R)\to S_0\to S_0/J(S_0)\simeq k$ is the residue map.
For $v,v'$ associated with $h,h'\in M$, $m_{vv'}=m_vm_{v'}$.
As the corrections belong to $1+JL$, the same comparison holds for a composite and the map chosen for $hh'$.

For $n\in I$ compare~\eqref{sm:coltrans} with the conjugation map $y\mapsto nyn^{-1}$. Conjugation uses left multiplication
by $n$ on both $X$ and $W$. The tensor product over $B$ can again be used,
since $n^{-1}v$ is $G$-linear and right $(nT)$-semilinear and
$\ell(n^{-1}v)=n^{-1}m_v$ by taking $n$ itself as lift. Thus
the ratio again has residue $1$. Choose representatives $h_g$
of $g\in\Gamma$ with the identity map in degree $1$. The composition relations
in Lemma~\ref{lem:coherence} use precisely conjugation for
$h_gh_t h_{gt}^{-1}\in I$. The two composites therefore differ by elements of $1+J(\Zent(R))$. Correct them by central units of residue $1$
by averaging on $J(\Zent(R))^m/J(\Zent(R))^{m+1}$.

\emph{Compatibility with the Brauer map.}
For $g$ with $\overline{\mathcal{C}}(U)_g\ne0$ choose a unit
$z\in\mathcal{C}(U)_g$ by~\cite[Lemma~2.5(i)]{GradedReduction}. By multiplicativity and equivariance,
$w=\Br_D(z)$ is a unit in $\mathcal{C}(V)_g$.
A representative $h\in M$ centralising $D$ can be chosen in this
degree. Indeed $fwf=fw\ne0$. In the support of $w$, which lies
in $\Cent_A(D)$, some element $h$ has $fhf\ne0$ and thus fixes
$f$, since it normalises $T$ and distinct block idempotents are
orthogonal.

Take for $v$ left multiplication by $z^{-1}h$ on $C_b$. It is
$D$-linear on the right, with inverse given by $h^{-1}z$.
At $\Delta D$ it induces left multiplication by $w^{-1}h$.
Indeed the part of $z^{-1}h$ on any orbit of size greater than $1$, applied to a fixed vector,
is a relative trace from the proper stabiliser, and
$\Br_D(z^{-1}h)=w^{-1}h$. This element belongs to $kT$,
since it has degree $1$ and its support centralises $D$.
It therefore preserves $P=kTi$ by left multiplication.
Now $m_v$ is left multiplication by $w^{-1}h$ on $W$ since
$w$ centralises $S$. These maps act by left multiplication by elements of $R$ and $S$, respectively. Hence they commute with $L$ and $H$, respectively, and no correction is needed. Formula~\eqref{sm:coltrans} gives precisely
\[
                     y\longmapsto(z^{-1}h)y(h^{-1}w).
\]
Indeed $h^{-1}w\in S$ commutes with $w$, so $h$ commutes with $w$.
On $\xi$ the second factor is therefore right multiplication by
$h^{-1}w$. In the graded complex the action of $h$ corresponds
to $y\mapsto hyh^{-1}$. Thus left multiplication by $z$
corresponds to right multiplication by $w$.
The preceding choices of isomorphisms and their corrections by central units change
this only by a central unit of residue $1$. By
\cite[Lemma~2.5(i)]{GradedReduction} this verifies the required equality on
each homogeneous component modulo the graded radical.
\end{proof}

\subsection{Maximal tori and their normalisers in the finite group}\label{sm:words}\label{gr:13.3}
Let $\mathbf{G}$ be simply connected of type $\mathsf{G}_2$, $\mathsf{D}_4$ or $\mathsf{F}_4$, and let $G=\mathbf{G}^F$ be $G_2(q)$ with $q>2$, $\,{}^3D_4(q)$ or $\,{}^2F_4(q)$, respectively. Write $q=r^a$. In the last case $q=2s^2>2$, where $s=2^i$.
Choose an $F$-stable Borel pair and, for each simple root $\alpha$,
an isomorphism $x_\alpha$ from $\mathbb{G}_{\mathrm{a}}$ to the corresponding
root subgroup. Choose them so that $F$ permutes these maps up to
powers of $r$ on the parameter.
Let $\delta$ act on the Weyl group $W$ by $1,(134)$ and $(14)(23)$ respectively,
with $2$ central in $\mathsf{D}_4$. Thus on simple coroots the matrix of $F$
is $q\delta$ in the first two types and
$s\,\operatorname{antidiag}(1,1,2,2)$ in the third. Write
$c=1342$ in $\mathsf{D}_4$ and $n_\pm=q\pm 2s+1$ in $\mathsf{F}_4$, writing a word $i_1\cdots i_m$
for the product $s_{i_1}\cdots s_{i_m}$ of simple reflections.
For an $F$-stable maximal torus $\mathbf{T}$ of type $w$ let
$T=\mathbf{T}^F$. By Lang's theorem,
\[
 |T|=|\det(wF-1)|,\qquad
 \Norm_{\mathbf{G}}(\mathbf{T})^F/T\cong
 W_w=\{x\in W:xw=w\delta(x)\}.
\]
The group $W_w$ is called the rational Weyl group.
For noncyclic defect the following nonsplit tori are needed.
\[
\begin{array}{cclrl}
\toprule
 &w&|T|& |W_w|&\text{left divisors}\\
\midrule
\mathsf{G}_2&121212&(q+1)^2&12&1,\ 2\\
\mathsf{D}_4&c^3&(q+1)(q^3+1)&12&(134),\ 2\\
 &c^2&(q^2+q+1)^2&24&1342,\ 132142\\
 &c&(q^2-q+1)^2&24&1342,\ 132342\\
\mathsf{F}_4&124312&n_-^2&96&1243,\ 214323\\
 &(1243)^4 12&n_+^2&96&1243,\ 214323\\
 &121321324321&(q+1)^2&48&13,\ 213234\\
\bottomrule
\end{array}
\]
Each entry in the last column lists two sequences, both
starting at $w$. At each step write $u=av$ with
$\ell(u)=\ell(a)+\ell(v)$ and replace $u$ by $v\delta(a)$
of the same length. The left divisor $a$ is one letter at
a time, except that $(134)$ denotes a single step. Each
sequence ends at $w$. The two products of the successive
left divisors generate $W_w$. Moreover,
\begin{equation}\label{sm:bruhat}
 xw\le w\delta(x),\quad \delta(x)w^{-1}\le w^{-1}x
 \quad\Longrightarrow\quad x\in W_w .
\end{equation}

For the finite calculations use the simple coroots as a basis.
If $(a_{ij})$ is the Cartan matrix and $e_j$ the $j$th basis vector,
then $s_i(e_j)=e_j-a_{ij}e_i$. Here
$(a_{12},a_{21})=(-3,-1)$ in $\mathsf{G}_2$ and
$(a_{23},a_{32})=(-1,-2)$ in $\mathsf{F}_4$. Starting with the identity, append each
generator on the right in order of increasing length, keeping
the first word for each matrix. This gives $12,192,1152$
matrices. To decide whether $u\le v$, read a reduced word for
$v$ backwards, replacing $u$ by $us_i$ whenever the length
decreases. By the lifting property, $u\le v$ if and only if
the resulting element is $1$. For each of the seven words the number of
elements satisfying both inequalities in~\eqref{sm:bruhat},
the number satisfying $xw=w\delta(x)$ and the order of the
subgroup generated by the two products of left divisors
coincide. They are $12,12,24,24,96,96,48$ in the order of
the table. For each left divisor $a$,
$\ell(a^{-1}u)=\ell(u)-\ell(a)$ and
$\ell(a^{-1}u\delta(a))=\ell(u)$ at each step.
For $w=1$ the three tori have orders
$(q-1)^2,(q-1)(q^3-1),(q-1)^2$ respectively, and the
rational Weyl groups have orders $12,12,16$.

For $p\ge5$, $p\ne r$, compare with the prime-to-$r$ parts of
the group orders, respectively
\[
 (q^2-1)(q^6-1),\qquad
 \Phi_1^2\Phi_2^2\Phi_3^2\Phi_6^2\Phi_{12},\qquad
 (q^6+1)(q^4-1)(q^3+1)(q-1),
\]
where $\Phi_j=\Phi_j(q)$. In these products the indices of the
cyclotomic factors belong to $\{1,2,3,4,6,12\}$ and are prime to $p$.
Hence if $p\mid\Phi_j$,
then $j$ is the order of $q$ modulo $p$. In the last case
$\Phi_4=n_+n_-$ has coprime factors. Thus for each repeated
factor the corresponding torus contains a Sylow $p$-subgroup,
also when $w=1$. For the remaining factors the Sylow
$p$-subgroups are cyclic.
Indeed the words representing the remaining tori are $12,(12)^2$ in $\mathsf{G}_2$ for
$\Phi_6,\Phi_3$, $12$ in $\mathsf{D}_4$ for $\Phi_{12}$, and
$1232,12,1213214321$ in $\mathsf{F}_4$ for $\Phi_6$ and the two factors
$q^2+q+1\mp 2s(q+1)$ of $\Phi_{12}$. The relevant
cyclotomic polynomial divides $X^j-1$ with $p\nmid j$, so its
roots are simple modulo $p$. Substitution of $2s^2$ for $X$
in type $\mathsf{F}_4$ preserves simplicity since $4s\ne0$ modulo $p$.
Thus the relevant determinant has a simple zero. If $wF-1$
had nullity at least $2$, all its cofactors and hence the
derivative of its determinant would vanish there.

For the repeated factors the nullity is $2$. The claim is that
the centraliser of $T[p]=\{t\in T\mid t^p=1\}$ in $\mathbf{G}$ is the underlying
torus. Write $wF=tS$ with $t=q$ or $s$. The matrix $S$
normalises $W$. Choose a primitive $p$-th root of unity.
In this basis $T[p]$ is then the kernel of
$tS-1$ modulo $p$.
For the identity and opposition in types $\mathsf{G}_2,\mathsf{D}_4$ the fixed plane modulo
$p$ is the reduction of the $\delta$-fixed space, which contains a
vector in the interior of the fundamental chamber. In all other
cases, including $w=1$ in type $\mathsf{F}_4$, the characteristic polynomial of $S$ is the square
of an irreducible quadratic over $\mathbb{Q}$, with distinct roots
modulo $p$. These quadratics are $\Phi_3,\Phi_6$ in type $\mathsf{D}_4$ and
$X^2-2,X^2-2X+2,X^2+2X+2,X^2+2$ in type $\mathsf{F}_4$.
Here $S$ is semisimple since a power is scalar. In each case the
eigenspace in question lifts over $\mathbb{Z}_p$ by the coprime
factorisation of the minimal polynomial. The subgroup of $W$
fixing the plane pointwise is normalised by $S$ and has order
prime to $p$. The average of its elements commutes with $S$, so
it preserves this eigenspace over $\mathbb{Z}_p$. Its reduction on this
space is the identity, whence it is invertible there and
equals the identity. Thus the subgroup is trivial, in the
quadratic case by taking both algebraic conjugates and in the other
case by the interior point of the chamber. In particular no root is trivial on
$T[p]$, as its reflection would fix the plane. Thus the connected
centraliser is the torus, and every other component would yield a
nonidentity element of the pointwise stabiliser.

Every noncyclic subgroup of a Sylow $p$-subgroup of $T$ contains $T[p]$ and hence has centraliser $T$ in $G$. If $(D,f)$ is a maximal pair with such a defect group, then $D=T_p$, since every block of $T$ has defect group $T_p$. An element normalising $D$ also normalises $\Cent_{\mathbf{G}}(D)$. Thus $\Norm_G(D)/T=W_w$ for every choice of $\theta$ in Lemma~\ref{sm:recognition}.

\subsection{Vanishing of morphisms between distinct shifts of the cohomology complex}\label{sm:van}\label{gr:13.4}
For each nonsplit torus in the table the following vanishing is needed for
$Y(\dot w)$ before taking any summand for the right action of the torus.
\begin{equation}\label{sm:orth}
 \Hom_{\Kb(kG\text{-}\proj)}(R\Gamma_c(Y(\dot w),k),
                         R\Gamma_c(Y(\dot w),k)[j])=0\quad(j\ne0).
\end{equation}
The vanishing passes to the summand for each block idempotent of the torus acting on the right.
Use the complex of Rickard~\cite[Theorem~3.2]{Rick94},
whose terms are summands of permutation modules.
One may first take coefficients in a finite extension of
$\mathbb{F}_p$ splitting all the finite groups in the calculation,
then extend to $k$. For bounded complexes of finitely generated
projective left modules the formation of the total Hom-complex commutes with this extension.

\begin{lemma}\label{sm:ordorth}
Let $\mathbf{G}$ be connected reductive in characteristic $r\ne p$,
and let $F$ be an isogeny of which some positive power is a split
Frobenius endomorphism. Write $G=\mathbf{G}^F$ and let $\delta$
be the action of $F$ on the Weyl group $W$ relative to an $F$-stable
Borel pair. Let $w\in W$ satisfy \eqref{sm:bruhat} for every
$x\in W$, with $W_w=\{x\in W:xw=w\delta(x)\}$.
Then \eqref{sm:orth} holds. In particular this applies to the seven
words in the table in Section~\ref{sm:words}.
\end{lemma}

\begin{proof}
The proof adapts the argument with intertwining operators in
Eteve~\cite[Sections~2.1, 2.3 and~3.3 and the proof of Theorem~3.4.1]{ar261116017}
to finite coefficients. Use the regular representation of a finite torus
in the first argument of $\Hom$, so no change of coefficients is needed
in the free monodromic Hecke category.
Work with constructible complexes over the algebraic
closure of the defining field and omit Tate twists.
In this proof $(\mathbf{B},\mathbf{T})$ denotes the chosen
$F$-stable Borel pair. Apply Section~\ref{sec:mixproof} with
$\mathbf{H}=\mathbf{G}$, $\mathbf{P}=\mathbf{B}=\mathbf{T}\mathbf{U}$,
$I_0=\varnothing$ and $v=w$. For $\psi=\sigma F\tau$ on $\mathbf{T}$
with $\sigma,\tau\in W$ write
\[
 \mathcal{X}_\psi=
 [(\mathbf{U}\backslash\mathbf{G}/\mathbf{U})/
           \operatorname{Ad}_\psi(\mathbf{T})],\qquad
 t\cdot g=tg\psi(t)^{-1}.
\]
By Section~\ref{sec:mixproof} the stabiliser on the stratum of $y$
is an extension of $\mathbf{T}^{y\psi}$ by a connected unipotent group,
also when $dF\ne0$. Thus $\operatorname{RHom}$ on the stratum from the local
system of the regular representation of $\mathbf{T}^{y\psi}$ to
any local system is concentrated in degree $0$, by projectivity.

Take $A=D_w$ on $\mathcal{X}_F$, the extension by zero of this
local system for $y=w$ with shift $[\ell(w)]$. Then
\[
             \mathrm{ch}_B A=R\Gamma_c(Y(\dot w),k)[\ell(w)].
\]
This is the Borel case of the calculation of the associated
coefficient in Section~\ref{sec:mixproof}.
The point stabilisers on the left are $r$-groups, so by
\cite[Theorem~3.2]{Rick94} this is a bounded complex of
projective left modules up to isomorphism in the derived category.
Thus $\operatorname{RHom}_{kG}(\mathrm{ch}_B A,\mathrm{ch}_B A)$ is
\[
 \operatorname{RHom}_{\mathcal{X}_F}
        (\mathrm{hc}_B\mathrm{ch}_B A,A)
\]
by adjunction. In \eqref{eq:mixgeom} the functor
$\mathrm{hc}_{B,B}$ is the identity. Thus the first argument
has a filtration with successive quotients
\begin{equation}\label{sm:ordmackey}
 L_{\dot x}^! R_{F(\dot x)^{-1}}^! A
   \simeq R_{F(\dot x)^{-1}}^! L_{\dot x}^! A,\qquad x\in W .
\end{equation}
Here the subscripts give the representatives used in
the transforms of Section~\ref{sec:mixproof}. This filtration
holds for arbitrary $A$ on $\mathcal{X}_F$. In particular it
applies to each direct summand used below. Both transforms have
shift $[\ell(x)]$, even if $F$ acts on the parameters of the
root subgroups by different powers of $r$.

For $A=D_w$ the restrictions of $L_{\dot x}^! A$ and
$R_{\dot z}^* A$ to strata of indices $y$ can be nonzero only for
$y\ge xw$ and $y\le wz$, respectively, by the bounds in
Section~\ref{sec:mixproof}. The same bounds hold with left
and right interchanged and the products reversed.
At equality the shifts are $[\ell(xw)]$ and $[\ell(wz)]$,
respectively, and the isomorphisms of the finite quotients of the stabilisers
preserve the regular modules. For example, on the
left the isomorphism
$\mathbf{T}^{xwF x^{-1}}\to\mathbf{T}^{wF}$ is induced by $x^{-1}$.
Recall that $R_{(\dot z)^{-1}}^*$ is right adjoint and inverse
to $R_{\dot z}^!$, and similarly on the left. In rank $1$ the
calculation on lifts of the flags in Section~\ref{sec:mixproof}
uses the simple coroot applied to
$\det(v_d,v_b)/\det(v_a,v_b)$ for successive lines $a,b,d$.
The two extensions in the coordinates $b-a,d-b$ are taken
separately, one by zero and the other by derived direct image.
For a local system of rank $1$ the calculation applies whether
or not its pullback to the coroot is trivial. For the regular module one uses a composition series.

Finally apply adjunction to $R_{F(\dot x)^{-1}}^!$ or to $L_{\dot x}^!$
in \eqref{sm:ordmackey}. Nonvanishing
requires, respectively,
\[
 xw\le w\delta(x),\qquad
 w\delta(x)^{-1}\le x^{-1}w.
\]
Indeed the first argument is extended by zero from the open union
of strata above its lower bound, so the second may be restricted
to that open set. Inverting the second inequality gives exactly
the other inequality in~\eqref{sm:bruhat}. Hence $xw=w\delta(x)$.
In the first calculation the second argument on that open set is
supported on the single closed stratum $xw$. By adjunction for
its closed immersion take ordinary restriction of the first
argument there. The shifts are both $[\ell(xw)]$, and the fibre
of the first local system affords the regular representation of
the finite quotient. The resulting $\operatorname{RHom}$ is concentrated in degree
$0$ as proved above. This is true for every piece of the
filtration and proves~\eqref{sm:orth}.
\end{proof}

\subsection{Tilting complexes for the tori in the table}\label{sm:apply}\label{gr:13.5}
Assume $D=T_p$, $\Cent_{\mathbf{G}}(D)=\mathbf{T}$ and
$T=\mathbf{T}^F$ as above. Write $\mathbf{T}_0$ for the torus
in the chosen $F$-stable Borel pair. For the isomorphism $\mathbf{T}_0^{wF}\to T$
use conjugation by an element $z$ such that
$z^{-1}F(z)=\dot w$ and $z\mathbf{T}_0 z^{-1}=\mathbf{T}$. Use
\[
 C=R\Gamma_c(Y(\dot w),k)f
\]
before applying a block idempotent on the left. The point
stabilisers on the left are $r$-groups and those for the right
action of $T$ are trivial. Thus the Sylow $p$-subgroups of the point
stabilisers in $G\times D$ are graphs of injections from
subgroups of $D$ into $G$. Each permutation module on an
orbit is a summand of the permutation module induced from
such a Sylow subgroup, by averaging over the cosets in the
stabiliser. This gives the terms required in Lemma~\ref{sm:recognition}
by Rickard~\cite[Theorem~3.2]{Rick94}. In the proof of
\cite[Theorem~3.5]{Rick94} take the sum of the permutation lattices
for the point stabilisers in $G\times T$, one per conjugacy class.
They restrict to projective modules on both sides, by the same stabiliser
calculation. Use a splitting modular system to lift $C$, including
the idempotent $f$, to characteristic $0$. Let $(g,t)$ act on
the cover by $y\mapsto gyt^{-1}$. Thus on the summand where $T$
acts on the right by $\theta\lambda$, the second factor of
$G\times T$ acts by $(\theta\lambda)^{-1}$. As a character of $G$
the alternating character of the lift is
\[
           \sum_{\lambda\in\operatorname{Irr}(D)} R_T^G(\theta\lambda)
\]
by the definition of Deligne--Lusztig induction, using the ordinary
lift of $\theta$. Its scalar product with itself is $|D||E|$ by
Deligne and Lusztig~\cite[Theorem~6.8 and \S11]{DL76}. Indeed for
each $\lambda$ and each element of $(W_w)_\theta$ exactly one
second character contributes. In the Ree case the parameter in
\cite[\S11]{DL76} is $\sqrt q>2$. Formation of the total Hom-complex
of the lift with itself commutes with reduction by projectivity of
its terms on the left. Thus its Euler characteristic over $k$ is
also $|D||E|$. This proves \textup{(1)} by Lemma~\ref{sm:ordorth},
or directly by concentration in degree $0$ for $w=1$.

Conjugate the chosen $F$-stable Borel pair by $z$ and denote the
resulting unipotent radical by $\mathbf{V}$. The map
$g\mathbf{U}\mapsto gz^{-1}\mathbf{V}$ gives an isomorphism
from $Y(\dot w)$ to
$Y=\{g\mathbf{V}:g^{-1}F(g)\in\mathbf{V} F(\mathbf{V})\}$.
A point of $Y$ fixed by $\Delta_\varphi$ has
$g^{-1}\varphi(d)g\in d\mathbf{V}$.
By conjugacy of complements in $\mathbf{V} D$, choose a representative satisfying
$g^{-1}\varphi(d)g=d$ for all $d$, taking the
finite field of definition sufficiently large. Hence
$g^{-1}F(g)\in\mathbf{T}\cap\mathbf{V} F(\mathbf{V})=1$.
Indeed if $t=uv$ with $u,v$ in these two unipotent groups,
$v=u^{-1}t$ is unipotent in the first Borel subgroup, so its
projection $t$ to the torus is $1$. Hence $g\in G$ and
$\varphi$ is conjugate to the inclusion. For the inclusion the
fixed set is $\Cent_G(D)=T$. Apply
Rickard~\cite[Theorem~4.2]{Rick94} to $G\times T$ over $\mathbb{F}_p$.
Restrict the action to $\Cent_G(\varphi(D))\times T$, extend
scalars and take the right summand for $f$. This gives \textup{(2)}.

For $w=1$ use $k[G/U]$ with $U=\mathbf{U}^F$.
For each simple reflection $a$ of $W^\delta$ take a representative
$\dot a\in\Norm_G(T)$ and let $e_U$ be the average over $U$.
Right multiplication by $e_U\dot a e_U$ twists the action of $T$
by $t\mapsto\dot a^{-1}t\dot a$. This element is a unit of
$e_U kG e_U$. Indeed multiplication on the right by $e_U\dot a^{-1}e_U$ gives
$|U:U\cap{}^{\dot a}U|^{-1}e_U$ plus a linear combination of
$e_U\dot a e_U t$ for $t\in T$. This follows from the two Bruhat
cells in the parabolic subgroup of rank $1$, since
$\,{}^{\dot a}U\cap TU={}^{\dot a}U\cap U$.
Subtract the terms $e_U\dot a e_Ut$ with their coefficients to obtain a right inverse up to a
nonzero scalar.

For the nonsplit tori use the cyclic conjugations of reduced
words in Section~\ref{sm:words}. Write $u=av$, $u'=v\delta(a)$.
Use the $F$-equivariant Tits homomorphism given by the chosen
maps $x_\alpha$, as in Digne and Michel~\cite[Proposition~7.14]{ar11104863}.
For a simple reflection take the image of
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
under the corresponding homomorphism from $\mathrm{SL}_2$.
By \cite[Definition~7.21(ii) and Lemma~7.22]{ar11104863},
the resulting map of covers twists the right action by
conjugation by $\dot a^{-1}$. This map is a universal
homeomorphism.
Indeed on the pairs of lifts of flags in the decomposition
for $av$ the map is $(g_1\mathbf{U},g_2\mathbf{U})\mapsto
(g_2\mathbf{U},F(g_1)\mathbf{U})$. Write $d_a$ for this map and $d_v$ for the next map, moving $v$ to the right of $\delta(a)$.
Both $d_v d_a$ and $d_{\delta(a)} d_v$ act by $F$ on both lifts
and are universal homeomorphisms. Thus $d_a$ is radicial and
$d_v$ is injective on geometric points. Since $d_v d_a$ is surjective,
so is $d_a$. The map $d_a$ is proper, since $d_v$ is separated
and $d_v d_a$ is proper. Moreover
$\dot u F(\dot a)=\dot a\dot u'$ by the braid relations for
the old and new words. If $z'$ is the corresponding solution
of the Lang equation,
$z\dot a(z')^{-1}$ is rational. Thus the closed paths give the
right action twisted by $x^{-1}$ for each product $x$ in the
last column of the table. Taking compositions and inverses
realises every element of the rational Weyl group.
A universal homeomorphism respecting the actions of the finite groups up to the given twists induces a homotopy
equivalence of Rickard's complexes with these twists.
Indeed the induced map on the quotients by the finite group is
again a universal homeomorphism. Write $X\to Y$ for the given universal
homeomorphism and $H$ for the finite group, twisting one action
so that the map is equivariant. The map is finite since it is
integral and of finite type. Thus the composite
$X\to Y/H$ is finite. Over each affine open subset of $Y/H$ the
algebra for $X/H$ is the subalgebra of invariants, so $X/H\to Y/H$ is finite. On geometric points over
each algebraically closed field it is bijective, since the fibres
of the quotient maps are orbits. By topological invariance
\cite[Theorem~59.45.2 and Proposition~59.45.4]{Stacks04DY}
the inverse image along the induced map $a$ of quotients gives
an equivalence of the small \'etale sites. On derived categories
of sheaves the inverse functor is $Ra_*=Ra_!$ since $a$ is finite.
Thus the equivalence preserves $R\Gamma_c$. Pullback gives a map
between the direct images of the constant sheaves under the
quotient maps. On geometric stalks this is the equivariant map
of permutation modules given by the bijection of fibres, by
proper base change. In Rickard's construction
\cite[Definition~2.3, Propositions~2.4--2.5 and Definition~3.1]{Rick94} use the
same sum $M$ of permutation modules for the fibres on both sides.
Apply $\Hom(M,-)$ over the group algebra and apply the derived functor of
sections with compact support. The resulting bounded
complexes of projective modules over the endomorphism ring are
homotopy equivalent. Tensoring them with $M$ preserves the homotopy
equivalence. Use the inverse of pullback to obtain a map
from the complex of the source to that of the target, with the
same twist as the map of varieties. For the automorphisms of $T$ fixing $f$,
restriction to the summand for $f$ gives \textup{(3)}.

The group of outer automorphisms is cyclic. Except for $G_2(3^a)$
take as generator the $r$-power map $\sigma$ on the parameters of the maps
$x_\alpha$. It fixes the representatives of the simple
reflections since it fixes $1$ and $-1$. In $G_2(3^a)$ take
the exceptional isogeny $\sigma$ with $\sigma^2=F_3$. It interchanges
these representatives and hence fixes the representative of $w_0$
by the braid relation. Thus $\sigma(\dot w)=\dot w$ in the
cases under consideration. The same construction gives an
equivalence up to homotopy, semilinear on both sides for
$\operatorname{Int}(z\sigma(z)^{-1})\sigma$, which preserves $\mathbf{T}$.
On the original variety the map is
\[
       g\mathbf{U}\longmapsto z\sigma(z)^{-1}\sigma(g)\mathbf{U} .
\]
Here $z\sigma(z)^{-1}\in G$ since $\sigma(\dot w)=\dot w$.
The right action of $t\in\mathbf{T}_0^{wF}$ is twisted by
$t\mapsto\sigma(t)$, which on replacing $t$ by $ztz^{-1}$ gives
exactly the specified automorphism of the rational torus.
For $\,{}^3D_4(q)$, $\sigma^a$ induces the inverse of the triality automorphism. For
$G_2(3^a)$, $\sigma$ interchanges the two chosen representatives of
simple reflections and has order $2a$ on the finite group. These
descriptions follow from Schulte~\cite[Remark~4.6, Lemma~4.7 and Propositions~4.8 and~5.4]{ar160305065}.
For $\,{}^2F_4(q)$ the defining endomorphism is an odd power of
the exceptional isogeny whose square is $\sigma$. Thus $\sigma$
generates the same group of outer automorphisms by
Johansson~\cite[\S3.2, before Lemma~3.1]{Joh22}.

By conjugacy of maximal Brauer pairs choose a representative of
a generator of $\Omega$ preserving $(D,f)$. It differs from the
corresponding power of this automorphism by conjugation by some
$n\in N$. On the complex $R\Gamma_c(Y(\dot w),k)$ compose that power with left
multiplication by $n$ and the $G$-linear homotopy equivalence
twisting the right action by conjugation by $n$. The composite
preserves $f$ even when the separate maps do not.
Lemma~\ref{sm:recognition} and Corollary~\ref{cor:cyclic}
now prove~\eqref{eq:brauercompat}.

\subsection{Tori and regular eigenvectors}\label{reg:sec}\label{gr:13.6}

Choose a chamber in which the two inequalities in
\eqref{sm:bruhat} force equality, and then construct the
required changes of Borel subgroup.
Let $\mathbf{G}$ be connected reductive and $F$ a Steinberg
endomorphism with $dF=0$. Suppose some power of $F$ is a split
Frobenius in characteristic $r\ne p$. Let $G=\mathbf{G}^F$. For an $F$-stable maximal torus $\mathbf{T}$ write $T=\mathbf{T}^F$.
On the real reflection representation of the Weyl group $W$ of
$\mathbf{T}$ divide the action of $F$ on cocharacters by $Q^{1/m}$ to obtain $\omega$,
where $F^m$ is a split Frobenius endomorphism for $\mathbb{F}_Q$.
Thus $\omega$ normalises $W$ and $\omega^m=1$. Choose an inner
product invariant under $W$ and $\omega$ by averaging. For the
action on chambers of this and other isogenies use unit normals
to root hyperplanes, allowing interchanges of root lengths.
Equivalently, on choosing a chamber $\mathcal{C}$, write
$\omega=w\delta$, where $\omega\mathcal{C}=w\mathcal{C}$ and
$\delta$ is the corresponding automorphism of the Coxeter
diagram preserving $\mathcal{C}$.

\begin{lemma}\label{reg:torus}
Let $D=T_p$ and let $(D,f)$ be a maximal pair for $b$, with $f=e_\theta$
for a character $\theta$ of $T_{p'}$. Suppose that $\Cent_{\mathbf{G}}(D)=\mathbf{T}$
and that $\omega$ has a complex eigenvector lying on no root hyperplane.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The blocks $kGb$ and $k\Norm_G(D)b'$ admit a two-sided tilting complex
invariant in the derived category under the simultaneous action of every automorphism stabilising
$(D,f)$ induced by an isogeny of $\mathbf{G}$ bijective on geometric points
and commuting with $F$.
\item For each extension $A$ as in~\eqref{eq:brauercompat} in which all elements
of $\Norm_A(D,f)$ act on $G$ in this way, there is a graded derived
equivalence for $A$ compatible with the Brauer map.
\end{enumerate}
\end{lemma}

\begin{proof}
For the inequalities in~\eqref{sm:bruhat} follow Eteve~\cite[Lemmas~3.1.10--3.1.11]{ar261116017}.
Write $\lambda$ for the eigenvalue, set $a=\lambda+\lambda^{-1}$
and take the real space
\[
             V=\ker(\omega+\omega^{-1}-a).
\]
Multiply the eigenvector by a scalar whose argument avoids the
finitely many directions for which the real part lies on a root
hyperplane. The real part of the new eigenvector is a regular vector $\rho\in V$.
Take for $\mathcal{C}$ its chamber.
Apply the argument after \eqref{eq:mixineq} in the proof of
Lemma~\ref{lem:mixcells} with $I_0=\varnothing$, $c=\omega$,
$z=x$ and $b=a'=1$. The first inequality there and the inverse
of the second, after removing the diagram automorphisms, are the
two inequalities in \eqref{sm:bruhat}. The double cosets are
singletons, so $xw=w\delta(x)$.

Consider the covers attached to two chambers whose interiors intersect $V$. For a chamber $\mathcal{A}$ let
$\mathbf{U}_{\mathcal{A}}$ be the corresponding unipotent radical.
Use the variety
\[
 Y_{\mathcal{A}}=\{g\mathbf{U}_{\mathcal{A}}\mid
          g^{-1}F(g)\in\mathbf{U}_{\mathcal{A}}F(\mathbf{U}_{\mathcal{A}})\}
\]
with $G$ on the left and the same $T$ on the right for all chambers.
If $a=2$, then $\omega\rho=\rho$ and $w=1$. If $a=-2$,
then $\omega\rho=-\rho$ and $w=w_0$, the longest element.
In either case $W^\omega$ acts transitively on the chambers
in question. Indeed $\omega$ is $1$ or $-1$ on $V$,
respectively. If $x\mathcal{C}$ meets $V$ in its interior,
then $\omega x\mathcal{C}=xw\mathcal{C}$, giving $x\in W^\omega$.
In both cases $W^\omega$ is the fixed subgroup of the diagram
automorphism $\operatorname{Int}(w)\delta$. For each orbit of
this automorphism on the simple reflections, take the longest
element of the corresponding parabolic subgroup. These elements
generate $W^\omega$. Indeed if $x\in W^\omega$ and $x\ne1$, the set
$\{s\mid \ell(sx)<\ell(x),\ s\text{ simple}\}$ contains an entire orbit.
Thus the longest element of the corresponding parabolic subgroup divides $x$ on the left.
When $w=w_0$, each such generator $y$ divides $w_0$ on the left
and satisfies $y^{-1}w_0\delta(y)=w_0$.

For $-2<a<2$ consider the hyperplanes $V\cap K$ in $V$ for
root hyperplanes $K$. Join interior points of the two chambers
in $V$ by a piecewise linear path in $V$, crossing one such
hyperplane at a time away from intersections of distinct ones.
At each crossing $z$ with a hyperplane $H$ of this arrangement
one may require $\omega z\notin H$. Indeed $\omega$ preserves $V$
and has no real eigenvalue there, so $\omega^{-1}H\ne H$. All roots vanishing at $z$ restrict to
proportional nonzero forms on $V$, and their values at $\omega z$
and $\omega^{-1}z$ are opposite since their sum is $0$.

Write the two consecutive chambers as $x\mathcal{C}$ and
$xy\mathcal{C}$. Here $y$ is the longest element of the parabolic
subgroup generated by the reflections in the walls of $\mathcal{C}$
through $x^{-1}z$. Indeed the crossing changes the signs on precisely the
roots through $z$. Set
\[
 u=x^{-1}w\delta(x),\qquad
 u'=y^{-1}u\delta(y).
\]
After reversing this crossing if necessary, $\omega z$ is on
the side of the second chamber for every one of the walls
through $z$, and $\omega^{-1}z$ on the side of the first.
Thus for each simple generator $s$ of this parabolic subgroup
$\ell(su)<\ell(u)$, since $\omega x\mathcal{C}=xu\mathcal{C}$. Applying the
same argument to $\omega^{-1}$ in the second chamber gives
$\ell(s\delta^{-1}((u')^{-1}))<\ell(u')$, since
$\omega^{-1}xy\mathcal{C}=xy\delta^{-1}((u')^{-1})\mathcal{C}$.
Hence $\ell(u'\delta(s))<\ell(u')$. Consequently
\[
             u=yv,\qquad u'=v\delta(y)
\]
with lengths adding in both products. This gives a sequence of
cyclic conjugations of reduced expressions and their inverses, without
requiring that the conjugating elements be simple reflections.

The map induced by cyclic conjugation is linear for the right
action of $T$. Choose an $F$-stable Borel pair and
representatives from an $F$-equivariant Tits homomorphism as in
\cite[Proposition~7.14]{ar11104863}. By Lang's theorem on the torus,
choose $h$ conjugating this pair to the pair for the first of
the two chambers with $h^{-1}F(h)=\dot y\dot v$.
The element $h'=h\dot y$ has
$(h')^{-1}F(h')=\dot v F(\dot y)$. The twist by $\dot y^{-1}$
on the reference torus in Section~\ref{sm:apply} thus gives
conjugation by $h'\dot y^{-1}h^{-1}=1$ on $T$. This gives a
$(G,T)$-linear homotopy equivalence of the complexes of
cohomology with compact support. For $w=w_0$ the same argument
applies to the longest elements attached to the orbits above.
For $w=1$ use the elements attached to the $\delta$-orbits.
The units constructed in Section~\ref{sm:apply} in relative
rank $1$ give isomorphisms between the complexes $k[G/U_{\mathcal{A}}]$,
since the change of coordinates cancels the twist on the torus.
Here $U_{\mathcal{A}}=\mathbf{U}_{\mathcal{A}}^F$.

Now $\Norm_G(D)/T=W^\omega$ by Lang's theorem, since
$\Cent_{\mathbf{G}}(D)=\mathbf{T}$ and $D$ is characteristic in $T$.
For $n\in\Norm_G(D)$ right multiplication by $n^{-1}$ carries
$Y_{\mathcal{C}}$ to $Y_{n\mathcal{C}}$ and twists the right action
by conjugation by $n$. Both chambers intersect $V$ since $n$ acts
on the apartment by an element commuting with $\omega$. Compose
with the inverse of the homotopy equivalence just proved. This gives the twist by every element of
$W^\omega$ on $R\Gamma_c(Y_{\mathcal{C}},k)$. Similarly an isogeny
$\sigma$ as in the lemma preserves $\mathbf{T}=\Cent_{\mathbf{G}}(D)$
and acts on the
apartment commuting with $\omega$. Its map from $Y_{\mathcal{C}}$
to $Y_{\sigma\mathcal{C}}$ is a universal homeomorphism intertwining
the two actions with the actions twisted by the isogeny. Composing
as above gives a map semilinear for $\sigma$ on both sides.
Use the homotopy equivalences for universal homeomorphisms
from Section~\ref{sm:apply}.

Finally Lemma~\ref{sm:ordorth} gives~\eqref{sm:orth}, since
the implication~\eqref{sm:bruhat} has been proved. The calculation in rank $1$ applies whether or not the
local system of rank $1$ becomes trivial on the coroot.
In particular the coroot need not be primitive.
For the summand corresponding to $f$, the arguments of
Section~\ref{sm:apply} give terms which, on restriction to
$G\times D$, are summands of permutation modules on sets free
on both sides. They also give the endomorphism algebra of dimension $|D||E|$
and the description
of the fixed points. For a general Steinberg endomorphism
use the scalar product formula of Geck--Malle~\cite[Theorem~2.2.8]{GM20}.
Here $E=\Norm_G(D,f)/T=(W^\omega)_\theta$.
The semilinear maps restrict to this summand whenever the induced
action on the torus fixes $f$. Thus Lemma~\ref{sm:recognition}
applies. Indeed $p\nmid|E|$ for a maximal Brauer pair with abelian
defect group. For the extensions in \textup{(ii)} there is the
additional condition $p\nmid |A:G|$. Since $kTf\simeq kD$ is local,
take $i=f$ in Lemma~\ref{sm:toruscompat}. For each
$h\in\Norm_A(D,f)$ the map constructed for its action on $G$ is
a chain map semilinear on both sides and invertible up to homotopy.
Lemma~\ref{sm:toruscompat} gives \textup{(ii)}.
\end{proof}

\begin{corollary}\label{reg:fullcover}
Let $\mathbf{G}$ be a connected reductive group with nontrivial Weyl group $W$.
Let $F$ be a Steinberg endomorphism with $dF=0$ and with a power
which is a split Frobenius endomorphism in characteristic $r\ne p$.
Let $G=\mathbf{G}^F$, let $(\mathbf{B}_0,\mathbf{T}_0)$ be an
$F$-stable Borel pair and let $\delta$ denote the action of $F$
on $W$ and on its braid group. For $w\in W$ let $\mathbf{w}$ be its
positive lift, the unique positive braid mapping to $w$ with length
$\ell(w)$, as in Digne and Michel~\cite[\S1]{DM06}. Let
$\pi=\mathbf{w}_0^2$ be the full twist, where $w_0$ is the longest
element of $W$. Suppose that
\[
              (\mathbf{w}\delta)^d=\pi\delta^d,\qquad d>1.
\]
Let $T=\mathbf{T}_0^{wF}$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The vanishing \eqref{sm:orth} holds for $Y(\dot w)$ with coefficients in $k$.
\item For each $x\in W$ with $xw=w\delta(x)$ the complex
$R\Gamma_c(Y(\dot w),k)$ admits a $G$-linear homotopy equivalence
with the right action of $T$ twisted by $x$.
\end{enumerate}
\end{corollary}

\begin{proof}
Use an $F$-equivariant Tits homomorphism
\cite[Proposition~7.14]{ar11104863}. A change of representative
from $\dot w$ to $t^{-1}\dot w F(t)$, $t\in\mathbf{T}_0$, amounts to
right translation by $t$. This accounts for every choice by Lang's
theorem on $\mathbf{T}_0$ for $wF$.

Apply Theorem~\ref{bdm:roots} with $\phi=\delta$ and with the
exponent of $\pi$ equal to $1$ in \eqref{bdm:period}.
By part~\textup{(ii)}, $w\delta$ has a regular eigenvector for
$\exp(2\pi i/d)$. Multiply it by a scalar so that its real part
lies in the interior of a chamber. Conjugate by an element
of $W$ so that this chamber becomes the fundamental chamber.
Write $w'\delta$ for the conjugate of $w\delta$.
Since $2\le d$, Theorem~\ref{bdm:roots}\textup{(i)} shows that
the positive lift of $w'$ is a solution of \eqref{bdm:period}.
For $w'$ the proof of Lemma~\ref{reg:torus} gives~\eqref{sm:bruhat},
hence \eqref{sm:orth} by Lemma~\ref{sm:ordorth}.
Neither step uses a Brauer pair.

By Theorem~\ref{bdm:roots}\textup{(iii)} the two positive lifts
are related by cyclic conjugations in which every intermediate
braid is again the positive lift of an element of $W$.
The homotopy equivalences of
Section~\ref{sm:apply} therefore give~\eqref{sm:orth} also for $w$.

Now the isomorphism in Theorem~\ref{bdm:roots}\textup{(ii)}
commutes with projection to $\Cent_W(w\delta)$. Hence every element
$x$ of this group is the image of a braid centralising
$\mathbf{w}\delta$. Multiplication by a power of $\pi$ makes the
braid positive without changing its image. Part~\textup{(iii)}
of the theorem expresses this braid as a product of successive
cyclic conjugations of reduced expressions, this time ending at
$\mathbf{w}$. On each move by a left divisor with image $a$ in $W$,
the twist on the torus is by $a^{-1}$. The composite therefore
twists by $x^{-1}$. Taking a homotopy inverse gives
the required twist by $x$.
\end{proof}
\subsection{The primes \texorpdfstring{$2$ and $3$}{2 and 3}}\label{sm:small}\label{gr:13.7}
By the theorem on blocks in defining characteristic
(Humphreys~\cite[\S\S8.5 and~20.3]{Humphreys}), every such block of a group in
Section~\ref{sm:words} has trivial defect or a Sylow
subgroup as defect group. In $G_2(q)$ the subgroups for the positive long roots
generate a nonabelian group of upper unitriangular matrices of degree $3$.
Also $\,{}^3D_4(q)$ contains $G_2(q)$ by~\cite[Proposition~5.5]{ar160305065},
and $\,{}^2F_4(q)$ contains $\mathrm{Sz}(q)$ by
Himstedt~\cite[\S2.1]{ar09101991}. Thus the Sylow subgroups in
defining characteristic are nonabelian.
Consider the simple groups here. The only exceptional
multipliers are those of
\href{https://brauer.maths.qmul.ac.uk/Atlas/exc/G23/}{$G_2(3)$} and
\href{https://brauer.maths.qmul.ac.uk/Atlas/exc/G24/}{$G_2(4)$}
\cite[Chapter~5, Table~1]{ar12116350}, of orders $3$ and $2$
respectively.

Let $G=G_2(q)$ with $q\ge5$ odd and let $p=2$. The principal block has nonabelian defect. Indeed, in the subgroup $\mathrm{SL}_3(q)$ corresponding to the long roots, the group of diagonal matrices with entries $\pm1$ on the diagonal and of determinant~$1$ is normalised but not centralised by
the matrix interchanging the first two coordinates and negating
the third. By Schulte~\cite[Section~4.1.4, Lemma~2.3 and
Proposition~4.27]{ar160305065}, the nonprincipal blocks of
types $B_3,B_{1a},B_{1b},B_{2a},B_{2b}$ have weights whose
first components are nonisomorphic. Thus these blocks cannot
have abelian defect. Apart from blocks of cyclic defect,
there remain the types $B_{X_1},B_{X_2}$, each with one
conjugacy class of weights. Every elementary abelian $2$-subgroup has rank at most $3$.
Consider the Weyl module of dimension $7$ with weights $0$ and
the six short roots. On each involution its Brauer character in
defining characteristic has value $-1$. Indeed the three positive short
roots reduce to the three nonzero classes modulo twice the root lattice.
Thus on an elementary abelian
group of order $m$ the multiplicity of the trivial character
is $(7-(m-1))/m=8/m-1$. Consequently $|E|$ divides $21$
by the faithful action of the odd-order group $E$ on $D/2D$.
Let $\vartheta$ be the inflation to $\Cent_G(D)$ of the unique
ordinary irreducible character of the block of defect $0$ determined
by $f$ in $\Cent_G(D)/D$. Its stabiliser in $N$ is $\Norm_G(D,f)$.
By Clifford theory the irreducible characters $\psi$ of this stabiliser
above $\vartheta$ correspond to the simple modules of a twisted
group algebra of $E$ over $\mathbb{C}$, with
$\psi(1)/\vartheta(1)$ equal to the dimension of the corresponding module.
Taking determinants of the operators of left multiplication on
the twisted group algebra shows that
the $|E|$-th power of the factor set is a coboundary.
After rescaling, its values are $|E|$-th roots of unity.
Thus the degrees of these projective representations are ordinary
character degrees of a central extension of $E$ of odd order and hence odd.
Here $D$ is radical since $D\le\Osub_2(N)$ and the normal
$2$-subgroup $\Osub_2(N)$ is contained in the defect group $D$
of the Brauer correspondent.
By Schulte~\cite[Construction~2.2]{ar160305065} the characters $\psi$
therefore give distinct conjugacy classes of weights.
The twisted group algebra is consequently a single matrix algebra.
Its dimension $|E|$ is a square dividing $21$, so $E=1$.

For $\,{}^3D_4(q)$ with $q$ odd and $p=2$, suppose the defect group is noncyclic and abelian. By Schulte~\cite[Proposition~5.15(i), Table~4 and Lemma~5.1]{ar160305065}, $D=T_2$, $\Cent_G(D)=T=T_\epsilon$ and $\Norm_G(D)/T$ is dihedral of order~$12$. Here
$q\equiv\epsilon\bmod 4$. To determine the stabiliser on
characters, take coordinates in the basis of simple coroots
in the order $1,3,4,2$, using additive notation for roots of unity.
Thus
\[
 T_\epsilon=\{(u,\epsilon qu,q^2u,v)\mid
                  (q^3-\epsilon)u=(q-\epsilon)v=0\}.
\]
The rational Weyl group has a unique subgroup of order $3$,
generated by $c^2=(s_1s_3s_4s_2)^2$. Write $S=u_1+u_2+u_3$.
Then
\[
 (1-c^2)(u_1,u_2,u_3,v)=(v,v,v,3v-S),\qquad
 (1-s_2)(u_1,u_2,u_3,v)=(0,0,0,2v-S).
\]
As $(1+\epsilon q+q^2)u$ runs through the full group of
$(q-\epsilon)$-th roots, $(1-s_2)T\subseteq(1-c^2)T$.
Thus a character fixed by $c^2$ is fixed also by $s_2$.
Since $E$ has odd order, it is trivial.

Let $p=3$ and $3\nmid q$. Write $q\equiv\epsilon\bmod 3$,
$\epsilon=\pm1$. By Schulte~\cite[Proposition~4.28(iii)]{ar160305065},
noncyclic abelian defect for $G_2(q)$, $q\ge5$, gives $D=T_3$
for the torus corresponding to $1$ or $w_0$ according as
$\epsilon=1$ or $-1$. Its
$3$-torsion is the entire plane, with trivial pointwise stabiliser
since the kernel of reduction modulo $3$ in
$\mathrm{GL}_2(\mathbb{Z}_3)$ is torsion free. This gives $\Cent_{\mathbf{G}}(D)=\mathbf{T}$ as in Section~\ref{sm:words}.

For $\,{}^3D_4(q)$, $D=T_3$ and $T=\Cent_G(D)$ of type $T_\epsilon$ or $T_{2,\epsilon}$ by~\cite[Proposition~5.26(i) and Table~4]{ar160305065}. For $T_{2,\epsilon}$ $|T|=(q^2+\epsilon q+1)^2$
is odd and the rational Weyl group is $\mathrm{SL}_2(3)$.
Its unique involution acts by inversion, being represented by
$w_0=-1$. A nontrivial $3'$-subgroup must contain this involution.
If it fixed $\theta$, then $\theta=1$, with stabiliser
of order divisible by $3$. Thus $E=1$. For $T_\epsilon$
\[
 T=C_{q-\epsilon}\times C_{q^3-\epsilon},\quad
 D=C_{3^j}\times C_{3^{j+1}},\qquad j=v_3(q-\epsilon).
\]
Here again $w$ is $1$ or $w_0$. The dihedral
group of order $12$ gives $E=1,C_2$ or $C_2^2$. If $|E|=2$,
its generator is not inversion. Otherwise $\theta$ would have
order at most $2$ and orbit of length $6$, but there are at
most three nontrivial quadratic characters. The generator and
its product with inversion are both nonidentity involutions
in $\Norm_G(D)/T$. They act nontrivially on $D/3D$ by
faithfulness on $D$ and the Burnside basis theorem. Thus the
generator has both eigenvalues $1,-1$ on $D/3D$. The subgroup on which it acts by inversion is cyclic and equals $[D,E]$, so
Theorem~\ref{hf:main} applies. If $E=C_2^2$, it contains
inversion and $\theta$ is a nontrivial quadratic character.
In fact $\Cent_{\mathbf{G}}(D)=\mathbf{T}$ for $T_\epsilon$
for every $\theta$, whether $q$ is odd or even. In the
coroot coordinates above, $T_\epsilon[3]$ is the plane
$(a,a,a,b)$ over $\mathbb{F}_3$.
In the basis $e_1,e_2,e_3,e_4$ of the usual realisation of $\mathsf{D}_4$ it is
\[
                  (a,b-a,2a-b,0).
\]
Indeed the simple coroots $e_1-e_2,e_3-e_4,e_3+e_4,e_2-e_3$
are taken in this order, and the lattice index is prime to $3$.
The three nonzero forms are pairwise distinct up to sign, so the
only even signed permutation fixing this plane pointwise is the
identity. As in Section~\ref{sm:words}, this proves
$\Cent_{\mathbf{G}}(D)=\mathbf{T}$, as needed in
Section~\ref{sm:apply}.

For $\,{}^2F_4(q)$ with $q=2^{2i+1}>2$ and $p=3$, write $u^2=q$. Thus $u$ is denoted by $q$ in
\cite[Theorem~4.1 and Tables~A.1, C.5]{ar09101991}.
In the unipotent blocks of Table~C.5 the columns with indices
\[
        1,4,(5,1),7,15,18,21,8,10
\]
belong to the principal block. Indeed $\chi_4,\chi_{5,1}$
and $\chi_7$ link $1,4,(5,1),7$ by their nonzero decomposition numbers.
The character $\chi_{18}$ has nonzero entries in columns $7,15,18$
since $a\ge2$, and $\chi_{21}$ has nonzero entries in $4,7,21$.
The decomposition numbers of $\chi_{5,u^2(u^2-1)}$ in columns
$8,10,18$ are all $1$. Each of the remaining columns
$2,3,5,6,11,12,13,14,19,20$ has a single nonzero entry, equal to $1$,
and the corresponding ordinary character has no other constituent on restriction to $3$-regular elements,
so its block has Cartan matrix $(1)$ and defect $0$. But
$\chi_4(1)=u^2\Phi_{12}(u)\Phi_{24}(u)$ is divisible by $3$,
since $\Phi_{12}(u)=q^2-q+1$ and $q\equiv-1\bmod 3$.
Thus the principal block has a character of positive height
and its defect group is nonabelian by Kessar and Malle~\cite[Theorem~1.1]{KM}.

By Himstedt~\cite[Section~5.4]{ar09101991}, for each nonidentity semisimple
$3'$-element of the dual finite group the centraliser in the dual
algebraic group is a Levi subgroup. The exceptional class in that
calculation consists of elements of order $3$. In the corresponding
Levi subgroup on the original side the group of rational points
of the derived subgroup is $1$, $\mathrm{SL}_2(q)$ or $\mathrm{Sz}(q)$.
The group of rational points of the Levi
subgroup is the direct product of this group with the rational
points of the connected centre.
Indeed the kernel of multiplication from the product of the
derived subgroup and the connected centre has order a power of $2$ and is diagonalisable in characteristic $2$, so
multiplication is bijective on geometric points. Since the dual Levi
subgroup is the full centraliser of the semisimple element,
$N^F/L^F$ is trivial in the notation of
Bonnaf\'e--Dat--Rouquier~\cite[Theorem~7.7 and Example~7.9]{ar151104714}.
This gives a splendid Rickard equivalence with a block
of the finite Levi subgroup. Hence
the block fusion systems are isomorphic by
Ruhstorfer~\cite[Theorem~1.5]{ar201004468}.
In the group of rational points of this Levi subgroup each generator
$x^{-1}\varphi(x)$ of the hyperfocal subgroup is a commutator,
since $\varphi$ is induced by conjugation. It therefore belongs to
the group of rational points of the derived subgroup. Its Sylow
$3$-subgroups are cyclic, since $3\mid q+1$ and
$3\nmid|\mathrm{Sz}(q)|$. Thus the hyperfocal subgroup is
cyclic. Apply Theorem~\ref{hf:main} on $G$ itself.

\subsection{Small groups and their covering groups}\label{sm:finite}\label{gr:13.8}
For each group and prime $p$ the table lists the defects $d\ge2$ of the blocks. A dash means that $p$ divides the order of the centre. An empty entry means that no block has defect at least~$2$.
\[
\begin{array}{lccc}
\toprule
G&2&3&5\\
\midrule
G_2(2)'=\mathrm{PSU}_3(3)&5&3&\\
G_2(3)&6&6&\\
3.G_2(3)&6,6,6&-&\\
G_2(4)&12&3&2\\
2.G_2(4)&-&3,3&2,2\\
{}^2F_4(2)'&11&3&2\\
\bottomrule
\end{array}
\]
The calculation uses the ordinary character tables in GAP's Character Table Library~\cite{CTblLib}
(CTblLib 1.3.11), namely \texttt{U3(3)}, \texttt{G2(3)}, \texttt{3.G2(3)},
\texttt{G2(4)}, \texttt{2.G2(4)} and \texttt{2F4(2)'}.
For the table $t$, let $u=\texttt{PrimeBlocks}(t,p)$. For each block $i$ of defect $d=u.\mathrm{defect}[i]\ge2$, compute the maximum of $v_p(\chi(1))+d-v_p(|G|)$ over the characters $\chi$ in positions $j$ with $u.\mathrm{block}[j]=i$. In the columns for $p=2,3$ the maxima, in order down each column and omitting dashes, are
\[(2,3,3,1,1,6,6)\quad\text{and}\quad(1,2,1,1,1,1).\]
Thus the defect groups of the listed blocks for $p=2,3$ are nonabelian by Kessar and Malle~\cite[Theorem~1.1]{KM}. For $p>5$ the Sylow $p$-subgroups have order at most $p$. At $p=5$ the
tables have no element of order $25$. The quotient $G_2(4)$ has
already been treated in Section~\ref{sm:apply}. In $2.G_2(4)$ only the
faithful block, number $14$, is needed.

\subsection{The faithful block of \texorpdfstring{$2.G_2(4)$}{2.G2(4)} at \texorpdfstring{$5$}{5}}\label{sm:double}\label{gr:13.9}
Let $G=2.G_2(4)$, $Z=\langle z\rangle=\Zent(G)$,
$G^+$ the extension with CTblLib table \texttt{2.G2(4).2},
and $b$ the faithful block of defect $2$.
Let $D$ be a Sylow $5$-subgroup of $G$, $N=\Norm_G(D)$, $N^+=\Norm_{G^+}(D)$ and $b'$ the Brauer correspondent in $N$.
The image of $D$ in $G/Z$ is a torus of type $w_0$, of order $(4+1)^2$, with normaliser
$D\rtimes W$, where $W$ is dihedral of order $12$. Thus
$\Cent_G(D)=D\times Z$, $N/Z=D\rtimes W$ and $b'=(1-z)/2$ by
uniqueness of the maximal pair at $D$ on which $z$ acts by $-1$.
Let $S_{12}$ be the unique simple right $kG$-module of dimension
$12$ in the $5$-Brauer table of $G$. On the matrices of
Section~\ref{sm:witness}, the rows of $a-1$ and $b_0-1$ together
span a subspace of dimension $11$ containing the rows of
$c-1,s-1,t-2$. Thus the $D$-coinvariants of $S_{12}$ afford a linear
character $\lambda$ of $N$ with values $1,1,2$ on $c,s,t$.
It is faithful on $Z$ and invariant under $N^+$, since
$N^+$ preserves the isomorphism class of $S_{12}$ and normalises $D$.
It extends to $N^+$ since $N^+/N$ is cyclic.
Hence $nb'\mapsto\lambda(n)\bar n$ gives an $N^+$-equivariant
isomorphism $S=kNb'\simeq k[D\rtimes W]$.

The stable equivalence used here arises as follows. Let
$\Delta^+\le G^+\times N^+$ consist of pairs of the same degree
modulo $G,N$. For each line $Q<D$ the centralisers in $G,N$ have
orders $600,100$ and are unchanged in $G^+,N^+$. The normalisers of
$Q$ in $G$ and $N$ induce $\{\pm1\}$ on $Q$, and those in $G^+$ and
$N^+$ induce $\mathbb{F}_5^\times$. Indeed, the classes of elements of
order~$5$ in $G$ are in positions $14,16,18,20$. Inversion fixes each
position and squaring exchanges the first two and the last two.
Their images in $G^+$ are in positions $14,14,16,16$ with unchanged
centraliser order $600$. Any conjugation between elements of $D$ in
$G$ or $G^+$ is realised in $N$ or $N^+$, respectively, by Sylow
conjugacy in the centraliser of the image. Thus there are two orbits
of lines in each case. In $W$, inversion is central and no element of
order $3$ fixes a nonzero vector of $D$, since its characteristic
polynomial is $X^2+X+1$ modulo $5$. The six reflections therefore
have distinct fixed lines, exhausting the six lines of $D$. Each
nonzero vector has stabiliser of order $2$, giving the asserted
centraliser order in $N$. The subpairs at $Q$ are stable under $\Norm_G(Q)$ and $\Norm_{G^+}(Q)$,
since a conjugate of $D$ containing $Q$ is conjugate to $D$ under
the centraliser of $Q$ and the pair at $D$ is unique.

The fusion of conjugacy classes from $G$ to $G^+$ shows that precisely the characters of block $18$ of $G^+$ lie over $b$. This block has defect $2$.
Since $\Cent_{G^+}(D)=D\times Z$, the block at $D$ is $(1-z)/2$ for both groups and both normalisers. The Brauer pairs below it at each $Q$ are the same for $G$ and $G^+$, and likewise for $N$ and $N^+$.
Use the construction of Linckelmann~\cite[Theorem~A.1 and proof of Theorem~A.2]{Linck09} for $G^+$ and $N^+$. As there, first work over a complete discrete valuation ring of characteristic $0$ with residue field $k$, using the lifts of the blocks. For the source idempotents $i,j$, $\Br_D(i)=\Br_D(j)=(1-z)/2$ since the block of $D\times Z$ is local. The following formulas give the reductions to $k$.
For one representative $Q$ of each orbit of lines take the differential
$V_Q\to e_Q k\Cent_G(Q) f_Q$ of that construction, with $e_Q,f_Q$
the block idempotents of the two subpairs. The normalisers of $Q$ stabilise the
subpairs. Thus the group to which the differential extends in
\cite[proof of Theorem~A.2]{Linck09} is
$T_Q^+=\Norm_{G^+\times N^+}(\Delta Q)$.
Its quotient by $\Cent_G(Q)\times\Cent_N(Q)$ has order $4$.
An element of either normaliser acts on $Q$ by $\pm1$ precisely
when its degree is $1$. Thus $T_Q^+\le\Delta^+$ and
$\Delta^+=(G\times N)T_Q^+$. Induce the differentials to $\Delta^+$
and compose by adjunction with inclusion and projection into
$b kG b'$, with the action $(g,n)m=gmn^{-1}$. This gives
\[
 Y=\left[\bigoplus_Q\operatorname{Ind}_{T_Q^+}^{\Delta^+} V_Q
                   \longrightarrow b kG b'\right].
\]
Take the $(b,b')$-summand throughout. By Mackey's formula, restriction to $G\times N$ gives
one term per orbit induced from
$T_Q^+\cap(G\times N)$. This gives precisely the construction in the proof of Theorem~A.2 for $G$ and $N$. The two maximal pairs determine the same fusion system since $D$ is abelian and $N$ stabilises the block at $D$. The terms are sums of summands of $\mathcal{O}Gi\otimes_{\mathcal{O}Q}j\mathcal{O}N$ for $Q\le D$, as in the last paragraph of that proof, with $i,j$ now source idempotents for $G,N$. At a line $Q$ the Brauer construction followed by multiplication by $e_Q$ and $f_Q$ gives the Rickard complex for the two centralisers, and at $D$ it gives the regular bimodule of the block of $D\times Z$. Thus~\cite[Theorem~A.1]{Linck09} applies before reduction. Reducing the two tensor product decompositions shows that $Y$ induces a stable equivalence with an action of $\Delta^+$ on $Y$.

For block $14$ take columns $21,22,23,28,29,30$ of the decomposition matrix in the $5$-Brauer table of $G$. The corresponding simple right $kGb$-modules $S_i$, indexed by dimension, have $i=12,92,364,1924,2172,3276$, respectively.

For these six simple modules construct complexes $C_i$ of right $S$-modules. Use the complement
$F=\langle c,s\rangle\times\langle t\rangle\simeq
\mathfrak{S}_3\times C_4$ to $D$ specified in
Section~\ref{sm:witness}, with $t^2=z$. Write $A_\pm,B_\pm,V_\pm$
for the trivial representation, the sign representation and the standard representation
of $\mathfrak{S}_3$ of dimension $2$, respectively, extended by letting $t$ act as
$\pm2$. Write $P(U)$ for the projective cover of the inflation
of $U$ to $N$. For each $i$ take the nonprojective module of
dimension $m$ obtained at the last step of the calculation in
Proposition~\ref{sm:images} and denote it by $M_m$. In dimension
$1$ this gives $B_+$. The terms are in increasing order of degree.
\[
\begin{array}{rllc}
\toprule
 i&C_i&\text{degrees}&\text{ranks of the maps}\\
\midrule
12&P(V_+)\to M_{48}&-2,-1&47\\
92&P(V_+)\to M_{42}&-1,0&41\\
364&B_+&-3&-\\
1924&M_9&-2&-\\
2172&P(A_-)\to M_{58}\to P(B_-)&-4,-3,-2&22,24\\
3276&P(A_-)\to M_{26}&-3,-2&20\\
\bottomrule
\end{array}
\]
The required isomorphism is
\begin{equation}\label{sm:six}
 C_i\simeq S_i\otimes_{kGb}Y\quad
 \text{in }\Db(\mathrm{mod}\text{-}S)/\Kb(\proj\text{-}S)
\end{equation}
for all six simple modules with the same differential at each of the two representatives $Q$ in $Y$. Proposition~\ref{sm:images} establishes this simultaneously, in particular for the modules of dimensions $2172$ and $3276$.

To choose the differentials it suffices to work over $\mathbb{F}_5$.
For each arrow $L\to L'$ solve $L(x)u=uL'(x)$ for $x$ among $a,b_0,c,s,t$
of Section~\ref{sm:witness}. Among the linear combinations of
a basis of solutions use only maps of the indicated rank, and
for $2172$ only pairs with zero composite.
For each $i$ separately, choose the maps so that the cohomology
of the total Hom-complex from the corresponding summand of the tilting complex below
has dimension $1$ in degree $0$ and vanishes in all other degrees.
For the other five summands require vanishing in every degree.
Also compute the morphisms between the resulting $C_i$ directly.
In the source complex, replace $M_m$ by a projective resolution.
Lift the map from the preceding projective module, if present, through
the augmentation. For the map to the next term compose the augmentation
with the differential from $M_m$. For morphisms of nonpositive degree it suffices to resolve through one degree below the lowest term of the target. Indeed a map of degree $r\le0$ into a target starting in degree $l$ uses source degrees at least $l-r$ and its differential uses degrees at least $l-r-1$. To form each projective cover, induce the head from $F$ and lift by averaging over $F$. The dimensions of the morphism spaces in degree $0$ form the identity matrix, and all morphisms of negative degree vanish.

To prove generation, number the simple modules of the complement
$(A_+,B_+,V_+,A_-,B_-,V_-)$ from $0$. Start with their projective
covers. For each entry of the following list take the left mutation at the
direct sum of the indicated summands, using the remaining summands
for the approximations.
\[
 23,\ 15,\ 4,\ 0,\ 0,\ 1,\ 45,\ 0,\ 02,\ 45,\ 25 .
\]
These eleven operations suffice for the first
five objects in the order $12,92,364,1924,3276$. For the remaining
object three further operations are needed. Write $T_i$ for the
current summands, with their original indices. Three times
in succession replace the family by
\[
  T'_3=T_3[1],\qquad
  T'_i=\operatorname{Cone}(T_3^{m_i}\longrightarrow T_i)
       \quad(i\ne3),
\]
where all maps are minimal right approximations by
$\operatorname{add}(T_3)$ in the preceding family. This is right
mutation of the five summands other than $T_3$, followed by the
common shift $[1]$. All the generators are tilting by symmetry.
In the order $12,92,364,1924,2172,3276$ the new indices are
$4,0,5,1,3,2$. For $1924$ one can take the kernel of the
differential in $C_{92}$, placed in degree $-2$. Indeed, the
equations for the five generators of $N$ give a one-dimensional
space of intertwiners from this kernel to $M_9$, generated by a
map of rank~$9$.

In the order $12,92,364,1924,2172,3276$ the classes of the
summands of the tilting complex in $K_0(\Kb(\proj\text{-}S))$
are the rows of the following matrix in the basis of the six
projective covers.
\[
\begin{pmatrix}
0&0&1&0&0&-2\\
0&0&0&0&1&-1\\
0&-1&0&0&0&0\\
0&0&0&1&1&-1\\
0&0&0&1&0&-1\\
1&0&0&0&0&-1
\end{pmatrix}.
\]
In degree $0$ the dimensions of the cohomology of the total Hom-complexes from these summands to the six objects form the matrix $I_6$. In all other degrees the cohomology vanishes. Under the tilting equivalence these groups give the components of the cohomology modules at the six primitive idempotents. Thus each object goes to a distinct simple module in degree $0$, and the six objects generate the bounded derived category.
By Proposition~\ref{sm:images}, \eqref{sm:six} holds. The stable equivalence induced by $Y$ is of Morita type. Indeed, the tensor products $kGb\otimes S^{\mathrm{op}}$ and $S\otimes(kGb)^{\mathrm{op}}$ are symmetric. In their singularity categories $Y$ and its dual are therefore isomorphic to bimodules, since shifts can be absorbed by taking syzygies and cosyzygies. These bimodules are projective on either side since their restrictions are perfect. Taking the derived tensor product over the middle algebra preserves the isomorphisms modulo perfect complexes, so by Krull--Schmidt each product of the resulting bimodules is the direct sum of the regular bimodule and a projective bimodule. Tensoring on the left by each $S_i$ also preserves the isomorphism modulo perfect complexes. Thus Rickard~\cite[Theorem~6.1]{ar0201052} gives a derived equivalence between $kGb$ and $S$.

Any standard derived equivalence between these blocks can be made invariant by composing with an automorphism.
Write $d$ for the outer action on $S$. For the Frobenius $\operatorname{Int}(\dot w_0)F_4$
the field automorphism $F_2$ fixes the representatives of $W$ and acts by $2I$ on $D$.
Indeed these representatives have square $1$ for simple reflections
in characteristic $2$, and $\dot w_0$ is central among them.
The linear character used above extends, so this gives $d$.
Choose a $W\langle2I\rangle$-stable complement $V$ to $J(kD)^2$
in $J(kD)$. $kD=\operatorname{Sym}(V)/(v^5:v\in V)$ by
generation and dimension. Dilations on $V$ give a torus containing
$d$. The square of $d$ is inner, given by $w_0$, but $d$ multiplies a
nonzero $W$-invariant quadratic by $4$. Such a quadratic is central in $S$ and exists since $V$ is the
reflection representation of $\mathfrak{S}_3$ with the central involution acting
as $-1$. Hence $d$ is a nonidentity involution in $\Out^0(S)$.

In the basic algebra the arrows, by tensoring with $V$, run in
both directions along a tree with two trivalent vertices joined
by an edge and two leaves at each. At each trivalent vertex $U$
the quadratic relations among the three paths of length $2$ from $U$ to itself span the line
$\Hom_W(U,\bigwedge^2 V\otimes U)$, by commutativity. Every
coefficient is nonzero. Indeed for each projection $p_j:V\otimes
U\to U_j$ the component
$x\otimes p_j(y\otimes u)-y\otimes p_j(x\otimes u)$ cannot vanish
for all $u$ when $x,y$ form a basis of $V$. An automorphism fixing
primitive idempotents thus scales the arrows modulo the radical
square with equal products in opposite directions on all five edges.
There are ten scalars on the arrows and four independent equalities between the five products. The inner automorphisms given by units of the form $\sum_i t_i e_i$, where the $e_i$ are the primitive idempotents and $t_i\in k^\times$, account for a torus of dimension $5$, since the tree is connected. The kernel of the action on arrows for automorphisms fixing the idempotents acts trivially on all quotients of consecutive powers of the radical,
hence is unipotent. Elements of the identity component of the outer automorphism group admit representatives
fixing the idempotents by conjugacy of lifts. Thus the rank is at most $1$. The dilations act nontrivially on the centre, so by Morita invariance
$\Out^0(S)$ has rank $1$.

Neither block has a projective simple module since both have positive defect. By Rouquier~\cite[Lemma~4.14 and Theorem~4.15]{ar10081971}, conjugation by the stable equivalence gives an isomorphism of the identity components of the outer automorphism groups. The action of $\Delta^+$ on $Y$ gives an isomorphism between its two twists on opposite sides. Consequently this isomorphism of groups sends $d$ to the class $a$ of the corresponding automorphism of $kGb$.
Invertible bimodules here are indecomposable and nonprojective
since an inverse equivalence takes each to the regular bimodule of a block of positive defect.
Hence by Krull--Schmidt two such bimodules isomorphic in the stable category are isomorphic as bimodules.
By Rouquier~\cite[Theorem~4.6]{ar10081971} any standard derived equivalence $F$ from $S$ to $kGb$ also induces an isomorphism of these identity components.
Both $FdF^{-1}$ and $a$ are nonidentity involutions there. They
are conjugate since each is semisimple, maximal tori are conjugate, and a torus of rank $1$ in characteristic $5$ has one involution. Composing $F$
on the left with the corresponding automorphism gives $FdF^{-1}=a$ for the new equivalence, as classes of invertible complexes of bimodules. Thus twisting the two-sided tilting complex by the corresponding automorphisms on both sides gives an isomorphic object in the derived category of bimodules.
The simple quotient has outer automorphism group of order $2$
generated by the class of the field automorphism
\cite[3.2--3.6]{Stein60}. The same holds for the universal cover by
unique lifting. Apply Corollary~\ref{cor:cyclic}.

\subsection{The images of the six simple modules for \texorpdfstring{$2.G_2(4)$}{2.G2(4)}}\label{sm:witness}\label{gr:13.10}

\begin{proposition}\label{sm:images}
Let $Y$ be the complex constructed in Section~\ref{sm:double} using projective covers for cyclic defect groups. Then \eqref{sm:six} holds for all six simple modules.
\end{proposition}

\begin{proof}
Use the ATLAS standard generators acting on the right
in dimensions $12$ and $92$ over $\mathbb{F}_5$, and the ordinary
and $5$-Brauer tables of $2.G_2(4)$ in CTblLib.
The two representations are the ones listed under $2.G_2(4)$ in the \href{https://brauer.maths.qmul.ac.uk/Atlas/exc/G24/}{ATLAS of Group Representations}. All matrix calculations below are over $\mathbb{F}_5$, followed by
extension of scalars to $k$.

\smallskip
\noindent
{\it The lines.}
The two ATLAS representations have the same choice of lifts of
the standard generators $A,B$. Indeed $B$ and $AB$ have odd orders
$5,13$ in both, whereas changing the lift of $B$ or $AB$ by $z$ doubles its order.
Use the programs for maximal subgroups in that entry and the
\href{https://brauer.maths.qmul.ac.uk/Atlas/spor/J2/J2.html}{entry for $J_2$}, first for $J_2$ in $G_2(4)$ and then for $5^2\rtimes D_{12}$ in $J_2$. Number the resulting generators $1,2$ and
number $z$ by $3$. In these letters take
\[
 (a,b_0,c,s,t)=(12123,21213,223,121222221,222).
\]
The first two elements generate $D$ and the last three generate
$F=\langle c,s\rangle\times\langle t\rangle\simeq
\mathfrak{S}_3\times C_4$ normalising $D$, with $t^2=z$.
These checks on the $12$-space give $N=D\rtimes F$ by order.
Take $Q=\langle a\rangle,\langle ab_0\rangle$, in that order.
The stabilisers $F_0$ in $F$ are generated by $sc,t$ and by
$cs,t$ respectively. In each case set $N_Q=DF_0$.

Write $C=\Cent_G(Q)$ and $C'=\Cent_N(Q)$. The products for
$C$ are $Q\times K$ with $K=\mathrm{SL}_2(5)$, and
$Q\times Z\times K$ with $K=\mathfrak{A}_5$, respectively.
For example, in the inverse image of the subgroup given by the ATLAS program for
$\mathfrak{A}_5\times \mathfrak{A}_5$, enumerate the $7200$ elements, including the central involution $z$,
and take representatives of order $5$ whose centralisers in this subgroup have order $600$.
The two cases have Jordan types $1^2 5^2$ and $4^3$ on the $12$-space.
In each centraliser one obtains a subgroup $K$ of order $120$
or $60$ generated by $x,y$ with
$x^2=y^3=(xy)^5=z$ or $1$, respectively. These are the relations
in the presentations of $\mathrm{SL}_2(5)$ and $\mathfrak{A}_5$ by generators
of orders $4,6$ and $2,3$, respectively. The two direct products have
order $600$, so exhaust $C$. Elements of order $3$ in $K$ have
fixed spaces of dimensions $0,4$ respectively. The power maps on elements of order $15$
and the character of degree $12$ show that the orbits are $5A/B,5C/D$ and the commuting classes are $3A,3B$. For $C'=\Norm_C(D)$ replace $K$ by its Sylow $5$-normaliser.

\smallskip
\noindent
{\it The summand of the projective cover.}
Quotient by $Q$ and take the summands on which $z$ acts by $-1$.
For $\mathrm{SL}_2(5)$ and its Sylow $5$-normaliser take the faithful blocks.
For $\mathfrak{A}_5$ and its Sylow $5$-normaliser take the principal blocks. The dimensions of the simple modules are
$2,4$ and $1,3$. The simple modules of dimension $d$ are the symmetric powers of degree $d-1$ of the natural $\mathrm{SL}_2(5)$-module. On restriction to the normaliser each is
uniserial with alternating factors, as one sees on an upper
unitriangular element and the diagonal torus. Projective covers
there have length $5$. The restriction bimodule has no projective
bimodule summand, since such a summand would give a nonzero
projective on evaluation at some simple.

By Rouquier~\cite[Lemma~10.2.12, \S10.3.4 and Theorem~10.3]{Rouquier} and the description in Kessar and Linckelmann~\cite[\S7]{KL}, the left
term is a summand of the projective cover of this bimodule, with
the restriction of the map from the cover. Evaluating the cover at a simple gives
the projective cover of its restriction. Indeed quotienting out
the left radical and then the right radical gives precisely the
head of the bimodule. Thus there is one summand for each simple. For a
restriction of length $r$ its image is either this restriction concentrated in degree $0$ or
the shifted kernel of length $5-r$. A uniserial module with alternating composition factors of
length $l$ here has endomorphism algebra of dimension $\lceil l/2\rceil$,
by the possible images of a generator. The image of a simple must have endomorphism algebra of dimension $1$. Hence for $r=1,2$ the only choice is the restriction and for $r=3,4$ the shifted kernel. Thus the projective summands are precisely those for the simple modules of dimensions $4$ and $3$, respectively.

\smallskip
\noindent
{\it Evaluation in the stable category.}
Write $U$ for a simple $kGb$-module, $M$ for its restriction to $N$
with projectives removed, $q$ for the chosen generator of $Q$, and
$w=q-1$. Denote by $J_j$ the $kQ$-module $kQ/(w^j)$.
Suppose $U|_Q$ is the sum of $mJ_j$ and a projective module,
$j<5$. On $U$ and $M$, respectively, define
\[
 U_j=\ker w^j/(\ker w^{j-1}+(\ker w^{j+1})w),
 \qquad H_j(M)=\ker(w^j|_M)/Mw^{5-j}.
\]
On $J_j$ the quotient of $H_j$ by its multiples of $w$ is the head, and on $J_5$ it is zero. The natural quotient from $\ker w^j$ thus induces an isomorphism $H_j(M)/H_j(M)w\simeq U_j$ compatible with $N_Q$. Computing $U_j$ on $U$ gives the action of $K$.

The stabiliser of $\Delta Q$ in $G\times N$ is
$(C\times C')\Delta N_Q$. Balancing the induced term in $Y$
with $U$ thus gives induction from $N_Q$ to $N$ of the module obtained by evaluating $V_Q$ on $U$. Its map is adjoint to evaluation in $U|_{N_Q}$.
Indeed, on the identity coset it is multiplication and on another
coset it is followed by right translation. Here $b$ acts as the identity on $U$, and $b'=(1-z)/2$ acts as the identity on the summands under consideration.

On restriction to $D=Q\times P$, where $P=D\cap K$ is a Sylow $5$-subgroup of $K$, the module before induction from $N_Q$
becomes
$Ue\otimes_k kP$, where $e$ is a primitive idempotent for the
selected simple. In fact the lifted bimodule is projective over
the product modulo $\Delta Q$ and lifts the corresponding indecomposable projective summand, by \cite[proof of Theorem~A.2]{Linck09}. In the product
coordinates it is the scalar extension by $kQ$ of that summand,
by uniqueness of lifting projectives modulo the nilpotent ideal
generated by $w$. Consequently the map on $U_j$ is exactly
evaluation on $U_j$ of the map from the chosen summand of the projective cover over the quotient by $Q$. Taking kernels and
images commutes with projection by the idempotents and the terms in the
map containing positive powers of $w$ induce zero. Thus if $U_j$
is semisimple with the selected simple occurring once, then the image
on $U_j$ is the selected summand restricted to the local group.
In its absence $Ue$ is projective on $Q$, so the source is
projective on $D$ and hence on $N_Q$.

In every case below the selected simple occurs at most once. Suppose it occurs once. Remove projective
$D$-summands equivariantly. To see this, use the norm of $D$,
choose an $F_0$-stable section of its image and take its $D$-span.
The resulting induced module embeds since its socle embeds, and
splits by injectivity. The remaining summand restricts on $D$ to
$kD/(w^j)$, by Krull--Schmidt. Its head has an $F_0$-character
$\eta$. Averaging a generating vector onto this character gives
a presentation as the induction from $QF_0$ of a $J_j$ whose
generator transforms by $\eta$. Equivalently it is an
indecomposable projective for $kN_Q/(w^j)$.

By adjunction its maps to $M$ modulo projectives are represented
by the $\eta$-eigenvectors in $H_j(M)$. Indeed on $Q$ the maps
through projective modules have generator images exactly in $Mw^{5-j}$.
Averaging a factorisation, or inducing it and using the relative
trace divided by $|F_0|$, gives the assertion over $QF_0$, and
induction preserves projectives. Thus this space of morphisms in the stable category is naturally the space of homomorphisms from the remaining summand to $H_j(M)$ over $kN_Q/(w^j)$. Indeed a map to $M$ has image in $\ker w^j$, and passage to the quotient by $Mw^{5-j}$ commutes with precomposition. Every map to the quotient lifts by projectivity over $kN_Q/(w^j)$. The image in $H_j(M)$ determines the morphism in the stable category up to automorphism of its source, since two epimorphisms onto the same nonzero submodule are projective covers over $kN_Q/(w^j)$.
In particular if the selected simple is all of $U_j$, then the resulting
submodule is $H_j(M)$ by Nakayama's lemma. This argument allows
separate changes of generator on the two orbits.

\smallskip
\noindent
{\it The six restrictions.}
Take the lines in the order fixed above. The middle pair of columns gives the dimensions of the fixed spaces of the commuting elements of order~$3$. The last two columns give the dimensions of the composition factors of $U_j$.
\[
\begin{array}{r|r|cc|rr|cc}
\toprule
 \dim U&\dim M&\multicolumn{2}{c|}{U|_Q}&
  3A&3B&\multicolumn{2}{c}{U_j}\\
\midrule
12&12&2J_1&3J_4&0&4&2&3\\
92&42&2J_1&J_2&20&32&2&1\\
364&14&4J_1&J_4&112&124&4&1\\
1924&24&4J_1&J_4&652&644&4&1\\
2172&72&4J_3&3J_4&756&724&4&3\\
3276&76&6J_1&4J_4&1092&1088&2,4&1,3\\
\bottomrule
\end{array}
\]
Here $M$ is the restriction to $N$ with projectives removed,
and in the two columns for $U|_Q$ omit summands isomorphic to
$J_5$. For the commuting element $h$, the dimensions of the fixed spaces are
$(\dim U+2\varphi_U(h))/3$ and
$j\dim U_j^h\equiv\dim U^h\pmod5$. The dimensions of the fixed spaces on
the two possible simples are $0,2$ and $1,1$, respectively, by the eigenvalues of $h$ on the symmetric powers.
The Steinberg module in the second case has dimension $5$, whereas $\dim U_j\le4$ there.
These dimensions determine the last two columns uniquely.

Here are details for reproducing the first four columns. Use the
five words above, taking ranks of powers of $w$ and removing
projectives by the norm as above with $F$ in place of $F_0$.
For $364$ use $\operatorname{Sym}^3(S_{12})$, simple by the
Brauer table. For $2172$ use either factor of this dimension of
$\operatorname{Sym}^5(S_{12})$. Its Brauer character is
$2\varphi_{21}+2\varphi_{29}$. Factoring the two matrices of degree $4368$ with the MeatAxe gives two composition factors
of dimension $12$ and two of dimension $2172$ over $\mathbb{F}_5$. The norm on the restriction of a factor of dimension $2172$
has rank $84$, leaving $2172-25\cdot84=72$ dimensions. Both factors of dimension $2172$ have Brauer character $\varphi_{29}$. Hence by Krull--Schmidt the two resulting modules of dimension $72$ are isomorphic.

For $1924$ use the ATLAS program for the subgroup $\mathrm{U}_3(4)\rtimes C_2$ of index $2016$ and a
common eigenline of its two generators on $S_{92}$ with eigenvalues
$2,1$. Its orbit has length $2016$. The monomial module on these
lines maps onto $S_{92}$ by evaluation, and its kernel is simple
of dimension $1924$. Indeed the two linear characters of the
inverse image of the subgroup which are nontrivial on $Z$ are
characters $21,22$ of \texttt{Isoclinic(2xU3(4).2)}. Each induces
character $43$ of $G$, with reduction $\varphi_{22}+\varphi_{28}$.
The $N$-orbit
lengths are $1,15,25,50^2,75^5,150^6,300^2$ with exponents
denoting multiplicities. Only the first two stabilisers have
order divisible by $5$. From these two orbits evaluation to
the $42$-space has rank $15$ and its image in the head is $B_-$. The remaining summand of the head is $V_+$, so adding a map from the $50$-dimensional
projective cover of $V_+$ makes the map onto. The kernel gives
the restriction of $S_{1924}$ up to isomorphism in the stable category. Indeed, the other orbits give projective modules, and removing projective summands of the target and adjoining a projective cover does not change the cone there. The kernel has dimension $24$ and hence
has no projective summand.

For $3276$ let $W$ be the $378$-dimensional factor of
$S_{12}\otimes S_{92}$. The table gives
$\varphi_{21}\varphi_{22}=2\varphi_7+\varphi_9$ and
$\varphi_{21}\varphi_9=\varphi_{25}+\varphi_{30}$.
Thus $S_{12}\otimes W$ is the direct sum of the simple modules of dimensions $1260$ and
$3276$, in blocks $15,14$ respectively. The module of dimension $1260$ lifts to
the ordinary irreducible character $38$ with values $0,0,-5,-5$ on
elements of order $5$. It cannot be projective on the second line,
since then a basis over the group algebra would lift to a basis
of the restricted lattice, giving character value $0$. Its block
has defect $1$, so a vertex must be conjugate to the second line.
Mackey's formula therefore gives a projective restriction on the first.

The restriction of $W$ has norm map of rank $14$ and Jordan type $3J_1+75J_5$
on both lines. Tensor the remaining module of dimension $28$ with $S_{12}$.
The norm now has rank $8$, leaving a module of dimension~$136$. Applying \texttt{MTX.Indecomposition} to the module defined by the five matrices gives summands of dimensions $60$ and $76$. To verify the splitting and indecomposability,
compute maps out of a module by taking maps out of its projective cover constructed by inducing
the head and requiring the maps to vanish on the kernel. A map back from
the $76$-space gives a composite of rank $76$. For the kernel
of dimension $60$ and the quotient of dimension $76$ the endomorphism
algebras have dimensions $14,22$. Their images on the heads, of
dimensions $3,7$ respectively, both have dimension $1$. Thus both are indecomposable, since the
endomorphisms zero on the head form a nilpotent ideal. On the first
line the module of dimension $60$ is projective and that of dimension $76$ has type $6J_1+14J_5$. Both the simple module of dimension $1260$ and $S_{3276}$ have nonprojective restrictions by dimension, so
the module of dimension $76$ is the nonprojective summand of the restriction of the module of dimension $3276$. Here both block projections
are defined over $\mathbb{F}_5$, since Frobenius fixes the two
constituents of distinct dimensions. By Krull--Schmidt the
composite projection to the $76$ induces a stable isomorphism
on that summand. Indeed modulo the categorical radical the
change of decomposition is invertible on each of the two
distinct factors. This remains a stable isomorphism on extending
scalars. On the second line the two summands of dimensions $60,76$ have types $5J_4+8J_5$ and $4J_4+12J_5$, respectively.

\smallskip
\noindent
{\it The two images for the module of dimension $3276$.}
For $3276$ the $U_j$ in the table are semisimple as $K$-modules. In fact the
multiplicity space of $W$ on each line is the simple of degree
$3$. It factors through $\mathfrak{A}_5$. If it had only trivial factors,
then the multiplicity space for $S_{12}\otimes W$ would have only factors of degree $2$
on the first line or of degree $3$ on the second. This contradicts the occurrence of factors of degrees $4$ and $1$, respectively, in its direct summand for $3276$.
Indeed the tensor product of representatives induces an isomorphism
$(S_{12})_j\otimes W_1\to (S_{12}\otimes W)_j$ in the notation of $U_j$ above.
To see this, split off the free $kQ$-summands and use the fact that
the remaining summands of $W|_Q$ are trivial. On the first line the tensor factors
are therefore symmetric powers of degrees $1$ and $2$, on the
second of degrees $2$ and $2$. Since the sums of degrees are less than $5$, the Clebsch--Gordan decompositions give direct sums of symmetric powers of degrees $3,1$ and $4,2,0$, respectively. Passing to the block summand preserves semisimplicity.

For $j=1,4$, $H_j(M)\simeq U_j$ since $H_j(M)w=0$. On the first line, before
projection to $76$, take the fixed space of an element of order $3$ of $K$ on the multiplicity space for $S_{12}\otimes W$. To obtain
such an element, for ATLAS generators $A,B$ set $g=ABABB$. With $0,1,2,3$ denoting $A,B,A^{-1},B^{-1}$, respectively, the word
$h=03301010103211211211$ satisfies $h^{-1}g^6h\in\langle a\rangle$.
Then $h^{-1}g^{10}h$ has order $3$ and belongs to $K$. Its fixed space on the
multiplicity space is contained in the summand of dimension $4$,
since it has no fixed points in the natural simple. After projection
the space has dimension $2$ and its $b_0$-span dimension $4$.
Thus the image of the summand of the projective cover is this span.

On the second line let $v=b_0-1$. On $H_4(M)$ the only
$F_0$-weight spaces are those of weights $(1,3),(4,2)$ on
$cs,t$, with dimensions $2$ each. Their image dimensions under
$v,v^2,v^3$ are respectively $(1,1,0),(1,0,0)$.
The selected summand of dimension $3$ has length $3$ on
$D/Q$. Its top must have weight $(1,3)$. Its socle has the
same weight, since the action on $D/Q$ has order $2$. Hence
it contains that entire weight space, whose $D$-span is the
required image.

\smallskip
\noindent
{\it The cones of the evaluation maps.}
For each selected image take an eigenvector in $\ker w^j$ whose
class generates it. Induce its $Q$-span from $QF_0$ to $N$ and map by
evaluation into $M$. More explicitly use the vectors
$uq^i$ for $0\le i<j$ on each right coset representative $r$,
mapping them to $uq^i r$, where $u$ is the eigenvector.
Indeed $u$ projects nontrivially to $U_j$, since its class
generates the specified image, whose projection to $H_j(M)/H_j(M)w$
is nonzero.
Thus $uw^{j-1}\ne0$ and the $j$ vectors form a basis of its
$Q$-span.
The weights below are on $sc,t$ or $cs,t$ as appropriate.
The fourth column gives the ranks of the individual maps, then of
the map from the direct sum when both occur.
\[
\begin{array}{r|cc|l|l|r}
\toprule
\dim U&\eta_1&\eta_2&\text{ranks}&
 \text{successive dimensions}&\text{final rank}\\
\midrule
12&-& (1,2)&12&48&48\\
92&-&-&-&42&42\\
364&(1,3)&-&13&26,24,1&1\\
1924&(4,2)&-&14&41,9&9\\
2172&(1,3)&(1,3)&44,51,66&83,42,58&58\\
3276&(4,2)&(1,3)&14,50,62&74,26&26\\
\bottomrule
\end{array}
\]
These ranks can depend on the lifts. Take the common
eigenspace in $\ker w^j$ for the indicated weight, restricting on
the first line for $3276$ to the inverse image of the
span of dimension $4$ above. In the order of the nonzero maps
in the table these spaces have dimensions $4,3,3,13,16,4,16$.
Their images modulo $Mw^{5-j}$ all have dimension $2$. For
example, for $364$ and $1924$ respectively, $\ker w$ has
dimension $6$ and $8$, and $Mw^4$ has dimension $2$ and $4$.
In both cases the indicated eigenspace has dimension $3$ and
meets $Mw^4$ in dimension $1$. Choose vectors whose $D$-spans
in the quotient have dimensions $3,4,4,8,3,4,3$, respectively.
These dimensions ensure generation, and one can choose the
lifts with the ranks in the table. The preceding argument on
projective covers shows that all such choices of generators give
the same cone in the stable category.
The maps for the two subgroups of order $5$ use the same projection to $M$ in the stable category. Only the sources
are changed independently before taking their direct sum.
To compute the penultimate column adjoin the projective cover of
$M$ to make the sum onto, take the kernel and remove projectives.
Then take successive syzygies as indicated. For $92$ use $M$
itself. For each cover induce the head from $F$, lifting by
averaging. The last column is the rank of an intertwiner to the
unique nonprojective term of the corresponding $C_i$.
For the two modules $L,L'$ solve $L(x)u=uL'(x)$ for
$x=a,b_0,c,s,t$ and check that $u$ has full rank.
For each other term its dimension is $25$ times the rank of
$\sum_{d\in D}d$ on it, proving projectivity.

In the singularity category the cone of an epimorphism is its
kernel shifted by $1$. Adding maps from projective modules does not change
this cone there, and each further syzygy increases the required
shift by $1$. This gives the shifts $1,0,3,2,3,2$, exactly the
negatives of the degrees of the nonprojective terms. This proves
\eqref{sm:six}.
\end{proof}

\smallskip
\noindent
{\it The two representations of the covering group.}
It is possible to verify that the two representations in Proposition~\ref{sm:images} use the same generators and determine the module of dimension~$1924$ without the class fusion of the subgroup of index~$2016$.
Both pairs of matrices are absolutely irreducible.
Take the orbit of a nonzero vector on the indicated eigenline
on the $92$-space. Its $8064$ vectors span, so the permutation
action is faithful. The permutation group is perfect of order
$503193600$, with centre of order $2$ and simple quotient.
Mapping the two generating permutations to the corresponding
$12\times12$ matrices gives a homomorphism, sending the central involution
to $-I$. It is faithful by perfectness and simplicity of the
quotient. Thus the two modules are representations of the same group with the same ordered generators, as required for the tensor product.

Normalise the first nonzero entry of each vector to $1$ and
write $W$ for the $2016\times92$ matrix of the distinct
normalised vectors.
For each generator $g$ take the monomial matrix $m_g$ determined by
$m_gW=Wg$. Choose a set $I$ of indices of $92$ linearly
independent vectors, with complement $J$. Then the vectors
\[
 e_j-\sum_{i\in I}(W_JW_I^{-1})_{ji} e_i,\qquad j\in J,
\]
give a basis of the kernel of evaluation, with $W_I,W_J$ denoting
the submatrices on the indicated index sets. Applying $m_g$ on the right
and reading the coordinates in $J$ gives the matrices on this
kernel. Applying \texttt{MTX.IsAbsolutelyIrreducible} to the module given by these two matrices gives absolute irreducibility. Each of the six degrees occurs only once in the $5$-Brauer table. Hence the kernel is isomorphic to $S_{1924}$.

\subsection{The Tits group}\label{sm:tits}\label{gr:13.11}
Let $G=\,{}^2F_4(2)'$, $G^+=\Aut(G)=\,{}^2F_4(2)$ and
$D$ a Sylow $5$-subgroup, with $N=\Norm_G(D)$ and $N^+=\Norm_{G^+}(D)$. The \href{https://brauer.maths.qmul.ac.uk/Atlas/exc/TF42/}{ATLAS of Group Representations} gives the automorphism group and the trivial Schur multiplier. It remains to
consider the principal block $b$ at $5$ and its Brauer correspondent $b'$. The CTblLib table
\texttt{2F4(2)'} gives $|G|_5=25$ and no element of order $25$, so
$D\simeq C_5^2$. Distinct conjugates of $D$ intersect trivially since the
centraliser of every element of order $5$ has order $50$ and thus
contains a unique Sylow $5$-subgroup. The orders of elements in $G^+\setminus G$
are $4,8,12,16,20$, by the fusion of conjugacy classes from \texttt{2F4(2)'} into \texttt{2F4(2)}.
Thus the extension by the outer automorphism group is nonsplit.

For $G$ and $N$ use Robbins~\cite[\S3, Lemma~3.2, Corollary~3.6 and Appendices~A and~B]{ar08073105}.
Restriction of right $kGb$-modules to $N$ followed by multiplication by $b'$
induces a splendid stable equivalence. There is a simple-minded collection
$X_1,\ldots,X_{14}$ for $kNb'$ lifting the images of the simple $kGb$-modules,
numbered as in~\cite[\S3]{ar08073105}. The bimodule $bkGb'$ extends to
$\{(g,n)\in G^+\times N^+\mid gG=nG\}$ by
$(g,n)m=gmn^{-1}$. Inducing gives the graded stable equivalence of
Marcus~\cite[\S3.1 and Example~3.5(a)]{Marcus05}, applied to opposite algebras for right modules. Here $G^+/G\simeq N^+/N$ has order $2$, prime to $5$. The adjunction maps are equivariant, so the splittings can be averaged over the quotient of order $2$. The complementary summands remain projective since the index is prime to $5$. The extended bimodule is a summand of the permutation module on $G$, with point stabiliser $\Delta N^+$. Its vertices are thus contained up to conjugacy in $\Delta D$. Thus the graded stable equivalence is splendid, as required in Marcus~\cite[Corollary~3.4]{Marcus05}.

For $u\in N^+\setminus N$ let $\sigma$ denote its twisting action.
Its square is inner since $u^2\in N$. The action on simple $kGb$-modules is
\[
       (2\ 3)(7\ 8)(11\ 12)(13\ 14).
\]
Restrict all irreducible $5$-Brauer characters of \texttt{2F4(2)}
and decompose against those of \texttt{2F4(2)'}. The dimensions of the simple modules
in the principal block are, in order,
\[
1,26,26,27,27,78,109,109,351,351,460,460,593,593.
\]
The calculation of the order uses Robbins~\cite[Appendix~A]{ar08073105}.
There is one class of elements of order $5$ in $G$, so its
intersection with $D$ is an $N$-orbit by trivial intersection.
Thus $|N|=24\cdot50$ and $|N/D|=48$. Write $d_j$ for the
dimensions of the simple $kNb'$-modules in the order of Appendix~A. They are
positive integers with $\sum_j d_j^2\le48$ since these modules
are inflated from $N/D$. The projective covers have dimensions
$25d_j$ by induction from a complement.
For each tuple satisfying the bound, sum $d_j$ over the composition
factors in the layers of each Green correspondent and
add $25d_j$ for each copy of the corresponding projective in the
restriction. The first three dimensions $d_1,d_4+25d_6,d_6+25d_4$
force $d_1=d_4=d_6=1$. The only tuple giving the dimensions
of the principal block with their multiplicities has
$d_1=\cdots=d_6=1$, $d_7=\cdots=d_{12}=2$, $d_{13}=d_{14}=3$.
The sums then give the fourteen dimensions in the stated order.
Among restrictions above the principal block, the reducible ones have as constituents precisely the four indicated
pairs with multiplicities $1$. The additional pair of degree $1300$ is outside that block. Clifford theory gives the action.
On simple $kNb'$-modules the permutation is
\[
       (3\ 5)(4\ 6)(8\ 9)(10\ 12).
\]
Indeed the Green correspondents of the two simple $kGb$-modules of dimension $26$ are the simple $kNb'$-modules numbered
$4,6$. Those of the two simple $kGb$-modules of dimension $109$ have successive layers
$(3,10,13,8,5)$ and $(5,12,13,9,3)$. The fixed fourth Green
correspondent has head $14$, socle $2$ and penultimate layer $11$.
The trivial module is fixed, leaving just one other simple module, which is therefore fixed.

In the lists of Robbins~\cite[\S3, p.~5]{ar08073105} this permutation takes the projective terms of $X_i$ in negative degrees to those of $X_{\pi(i)}$ in the respective degrees, where $\pi=(2\ 3)(7\ 8)(11\ 12)(13\ 14)$. To verify the differentials, omit $X_6$
for now. In degree $-j<0$ none of the simple heads of the indicated
projectives $Q$ occurs in $\mathrm{H}^{-j+1}$, by Robbins~\cite[Appendix~B, pp.~18--19]{ar08073105}.
For $X_{11}$ the heads in degrees $-5,-6$ have indices $\{5,7,10\}$ and $\{13\}$, and the sets of indices of the composition factors of the cohomology in degrees $-4,-5$ are $\{2,8,11,14\}$ and $\{1,2,4,9,11,14\}$, respectively. Suppose by induction that there is an isomorphism of the complexes above degree $-j$. Let $V$ be the
kernel of the preceding map towards degree $0$, starting with the
whole Green correspondent. Then $\operatorname{im}(Q\to V)$ is
the sum of the images of all maps $Q\to V$, since all have zero
composite to $\mathrm{H}^{-j+1}$. Two epimorphisms onto this image differ
by an automorphism of $Q$ by splitting off a projective cover.
Induction thus gives isomorphisms of complexes for the thirteen twists.

For $X=X_6$ the preceding argument fails at $j=3$, since $2$ occurs in $\mathrm{H}^{-2}(X_6)$. Let $Y=\sigma X$ and consider the heart in which the fourteen objects are simple, given by the derived equivalence for $G$ and $N$. Since $\sigma$ permutes the other thirteen objects, all morphisms of nonpositive degree between $Y$ and any of them vanish in both directions.
If the highest nonzero cohomology of $Y$ in this heart is in degree
$m>0$, then a simple quotient there gives $Y\to X[-m]$ nonzero on top
cohomology. Twisting gives $X\to Y[-m]$, forcing the lowest degree
$n$ of $Y$ to be negative. Conversely if $n<0$, then a simple subobject
gives $X[-n]\to Y$ and twisting forces $m>0$. In that case compose
$Y\to X[-m]$ with the shift by $n-m$ of $X[-n]\to Y$.
On degree $m$ cohomology the composite is an epimorphism to $X$
followed by a monomorphism. This contradicts the vanishing of
morphisms from $Y$ to its negative shifts. Thus $Y$ is in the heart. Its head and
socle contain only $X$, so its endomorphism ring $k$ forces $Y=X$
up to isomorphism.

Thus condition~(2.4.a) of Marcus~\cite{Marcus05} holds for this extension. Conditions (2.3.a)--(2.3.c) are the orthogonality and generation properties of the fourteen objects. By Marcus~\cite[Corollary~3.4]{Marcus05}, there is a graded derived equivalence and hence a two-sided tilting complex on the components of degree~$1$ invariant up to isomorphism in the derived category under conjugation by $u$ on both sides.
Corollary~\ref{cor:cyclic} proves~\eqref{eq:brauercompat}.

\begin{proposition}\label{sm:result}
Let $G$ be one of the groups in this section, excluding $\,{}^2G_2(3)'=\mathrm{PSL}_2(8)$. Then the blocks of~\eqref{eq:sector} satisfy~\eqref{eq:brauercompat}.
\end{proposition}

\section{The groups of type \texorpdfstring{$\mathsf{F}_4$}{F4}}\label{ff:section}\label{gr:14}

Let $q=r^a$ be a power of a prime $r$. Consider the split
group $F_4(q)$ and its exceptional covering group. For geometric
types follow An, Hiss and L\"ubeck~\cite[Sections~4, 5, 8
and~9 and Tables~1--21]{ar210304597}, abbreviated to AHL.
Use the numbering of arXiv:2103.04597v3. For block numbers
of particular small groups follow the GAP Character Table
Library~\cite{CTblLib}. Write $C_n$ for a cyclic group of order
$n$ and $D_8$ for the dihedral group of order $8$.

\subsection{Statement and preliminary results}\label{ff:inputs}\label{gr:14.1}
Let $G$ be quasisimple with cyclic centre of order prime to $p$ and $G/\Zent(G)\cong F_4(q)$. Let $b$ be a block of $kG$ satisfying~\eqref{eq:sector}, with maximal $b$-Brauer pair $(D,f)$. The following list specifies the equivalences used in each case.

\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{ff:small} Use Proposition~\ref{prop:cyclicdef}
for cyclic defect and Theorem~\ref{hf:main} when $D$ is
noncyclic and $[D,E]$ is cyclic, where $E=\Norm_G(D,f)/\Cent_G(D)$.
Suppose that an automorphism $\alpha$ permutes $j$ direct factors transitively
and that $\alpha^j$ induces an outer automorphism of $p'$-order
on the first factor, allowing the trivial class. For a block
of cyclic defect on this factor fixed by $\alpha^j$, choose a
representative of the outer class fixing a maximal Brauer pair.
The $p$-part of this representative is inner, hence is conjugation
by an element normalising the pair. Apply Proposition~\ref{prop:cyclicdef}
to the semidirect product by the $p'$-part. Multiplication on the left by the group element inducing this part
and on the right by its inverse in the graded complex makes its identity component invariant under this $p'$-part.
Inner conjugation by an element normalising the pair gives the same
invariance for the $p$-part.

In the application to a Levi subgroup $M$ in
Section~\ref{ff:levi}\textup{(i)} take $\alpha$ preserving
$\mathbf{M}$ and the idempotent of the series of $M=\mathbf{M}^F$, with outer class of order $n$ prime to $p$
on $G$. Then $\alpha^n$ is conjugation by an element of $M$,
since $M$ is the stabiliser of $\mathbf{M}$ and this idempotent in $G$. Its image in
the rational adjoint group acts by inner automorphisms on the
rational factors. Hence $j\mid n$ and the outer class of $\alpha^j$ on the
first factor has order dividing $n/j$. The case of
the element of order $3$ of type~$4$ is checked separately in
Section~\ref{ff:quadratic}.
\item\label{ff:trace} For odd $p\mid q+1$ use
Lemma~\ref{ta:change} for the split adjoint groups of types
$\mathsf{F}_4,\mathsf{C}_4,\mathsf{B}_3\mathsf{A}_1$. Here $w_0=-1$, and $-q$ is a limit of
powers of $r$ since $\langle r\bmod p^n\rangle$ has even
order and contains the unique involution $-1$ for every
$n\ge1$ and odd $p$. For the elements of order $4$ at $p=3$
and $q\equiv5\pmod {12}$ use Proposition~\ref{ff:four}.
\end{enumerate}

Let $G=F_4(q)$ and let $p\nmid q$ be odd. Since $D$ is abelian,
the first component of every $b$-weight is a defect group
by~\cite[Lemma~2.3, p.~317]{ar160305065}. Indeed, for any centric
$b$-Brauer pair $(R,b_R)\le (D,f)$,
$D=\Cent_D(R)\le R$. Thus all centric pairs
contributing to the number of weights are conjugate to $(D,f)$.
By~\cite[Theorem~7.1(a)]{ar210304597} the total number of
classes of $b$-weights is $l(b)$. Hence the number at $(D,f)$
is $l(b)>0$, so the canonical character extends
by~\cite[Theorem~7.1(b)]{ar210304597}. Since
$E=\Norm_G(D,f)/\Cent_G(D)$ is a $p'$-group,
$l(b)=|\operatorname{Irr}(E)|$. In particular $l(b)=1$
implies $E=1$.

\begin{theorem}\label{ff:main}
Let $G$ be quasisimple with cyclic centre of order prime to $p$ and $G/\Zent(G)\cong F_4(q)$. Let $b$ be a block of $kG$ satisfying~\eqref{eq:sector}. Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{theorem}

For $G=2.F_4(2)$ the faithful blocks of noncyclic abelian defect are $17,18$ at $3$, $53$ at $5$ and $58$ at $7$ (AHL~\cite[Proposition~7.3 and Table~21]{ar210304597}, with the numbering in the GAP Character Table Library). The characters and decomposition numbers for these blocks are discussed in Sections~\ref{ff:three}--\ref{ff:seven}.

The Schur multiplier of $F_4(q)$ has order $1$ except for $q=2$, when it has order $2$. The outer automorphism group of the simple group is cyclic, generated by the field automorphism $F_r$ if $r$ is odd and by the exceptional isogeny $\tau$, $\tau^2=F_2$, otherwise (AHL~\cite[\S\S4.5, 5.11, 8.1 and~8.19]{ar210304597}). Automorphisms lift to the universal covering group, and an automorphism trivial on the quotient is trivial by perfectness. Thus Corollary~\ref{cor:cyclic} applies. It suffices to construct a two-sided tilting complex invariant in the derived category under a generator of the Hall $p'$-subgroup of $\Out(G)_b$. Choose a representative fixing $(D,f)$ by composing with an inner automorphism. Since the choices differ by conjugation by elements of $\Norm_G(D,f)$, the resulting twists are isomorphic as complexes of bimodules by multiplication on the left and right. Constructions over $\overline{\mathbb{F}}_p$ suffice, since scalar extension preserves the inverse tensor identities, the bimodule isomorphisms and the primitive block decompositions.

\subsection{Morita equivalences for normalisers and parabolic subgroups}\label{ff:transfer}\label{gr:14.2}
Write $L=\Cent_G(D)$, $I=\Norm_G(D,f)$, $N=\Norm_G(D)$ and $E=I/L$. First, suppose that $L=D\times L_0$ with $L_0$ invariant under $I$ and the chosen automorphism, and that the representation of defect $0$ of $L_0$ specified by $f$ extends, trivially on $D$, to a representation $\rho$ of $I$ on $V$. Then
\begin{equation}\label{ff:local}
 kIf\longrightarrow \End_k(V)\otimes_k k[I/L_0],\qquad
 hf\longmapsto \rho(h)\otimes hL_0
\end{equation}
is an isomorphism. This follows first on $L_0$ and then on each coset by invertibility of $\rho(h)$. $I/L_0\cong D\rtimes E$ by Schur--Zassenhaus. The idempotent $f$ is full in $kNb'$ since its distinct conjugates sum to $b'$. Since $fkNf=kIf$ and the chosen automorphism fixes $f$, the bimodule giving this Morita equivalence is invariant up to isomorphism. If $\rho$ is invariant, an intertwiner with its twist gives invariance also for the Morita equivalence given by the matrix factor in~\eqref{ff:local}. An invariant ordinary extension suffices. Indeed, a lattice in it restricts on $L_0$ to the lattice for a split matrix algebra of defect $0$, unique up to homothety. A scalar multiple of an intertwiner therefore induces the required isomorphism on reduction. Two actions on $D\rtimes E$ agreeing on $D$ and on the quotient $E$ agree up to $D$-conjugacy, since $\mathrm{H}^1(E,D)=0$.

Suppose that $L=\mathbf{L}^F$ for a Levi subgroup $\mathbf{L}$ and that $D=\Zent^\circ(\mathbf{L})^F_p$. If the isogeny from $\Zent^\circ(\mathbf{L})$ to $\mathbf{L}/[\mathbf{L},\mathbf{L}]$ has degree prime to $p$, it induces an isomorphism of the rational $p$-parts. Projection of $L$ to this latter $p$-part gives the required equivariant retraction. Since $D$ is central, $L_0$ induces on $[\mathbf{L},\mathbf{L}]^F$ the same automorphisms as $L$, including any diagonal automorphisms induced by $L$.

Second, suppose that a source algebra of $b$ over a splitting
complete discrete valuation ring $\mathcal{O}$ has rank $|D||E|$.
Then the Green correspondent of the regular block bimodule gives
a Morita equivalence and is invariant up to isomorphism. Write $d$ for the lift
of $f$ to $\mathcal{O}L$. For other blocks use the same letter
for a block and its lift when the ring is specified. Choose a
primitive idempotent $j$ of $\mathcal{O}Ld$. The source algebra of $b'$
$B=j\mathcal{O}Nj=j\mathcal{O}Ij$ is the possibly twisted group
algebra of $D\rtimes E$.

There is a primitive idempotent $u\in(\mathcal{O}Gb)^I$ with
$f\Br_D(u)\ne0$ such that $uj$ is a source idempotent and
\[
 B\longrightarrow uj\mathcal{O}Guj,\qquad x\longmapsto ux
\]
is a split embedding of interior $D$-algebras. See
Alperin, Linckelmann and Rouquier~\cite[Theorem~5, Remark~6, Corollary~7 and Theorem~13(iv)]{ALR01},
with $H=I$, $P=D$ and $e=d$, and
Linckelmann~\cite[Proposition~6.7.4 and Theorems~6.14.1, 6.15.1 and~9.7.4]{Linck}.
Since $d$ is fixed by $I$ and commutes with $u$, the nonzero
idempotent $ud$ equals $u$ by primitivity. Hence $\Br_D(u)=f$,
as it is a nonzero central idempotent of $kL$ under $f$.
The ranks make the embedding an isomorphism. Since $j$ is full
in $\mathcal{O}Id$, the implementing bimodule is
\[
 \mathcal{O}Gu\otimes_{\mathcal{O}Id}d\mathcal{O}N
 \cong \mathcal{O}G\sum_{x\in I\backslash N}x^{-1}ux .
\]
Indeed multiplication on each coset gives the summand $\mathcal{O}Gux$, on which $x^{-1}dx$ acts as the identity on the right. These idempotents are pairwise orthogonal. The sum of the conjugates of $u$ is an idempotent in $(\mathcal{O}Gb)^N$ whose Brauer image is the sum of the conjugates of $f$. Thus this summand of the restricted block bimodule has nonzero Brauer construction at $\Delta D$. It is indecomposable since it induces a Morita equivalence of blocks. Its vertex has order at most $|D|$ by restriction from $G\times G$, so $\Delta D$ is a vertex. Since $\Norm_{G\times G}(\Delta D)\le G\times N$, this summand is the Green correspondent. Its invariance follows from uniqueness.

For the parabolic subgroups used below, suppose that $\mathbf{L}=\Cent_{\mathbf{G}}(D)$ is a Levi subgroup of an $F$-stable parabolic subgroup with $F$-stable Levi decomposition. Write $U$ for the rational points of its unipotent radical. Suppose that $f$ has central defect and source algebra $\mathcal{O}D$ and that all its ordinary characters are cuspidal, that is, their Harish-Chandra restrictions to proper Levi subgroups of rational parabolic subgroups vanish. The following rank argument treats this case of Puig~\cite[Theorem~3.4 and Corollary~3.6]{Puig90}. For $e_U=|U|^{-1}\sum_{v\in U}v$, $\Br_D(e_U)=1$ since $\Cent_U(D)=1$. Thus $bje_U$ contains a source idempotent in $(\mathcal{O}Gb)^D$ since $\Br_D(bje_U)=\Br_D(j)\ne0$.

In the parabolic double coset decomposition of $de_U\mathcal{O}Gde_U$ take representatives in the rational normaliser of a maximal split torus of $\mathbf{L}$. For a representative $x$ outside the normaliser of $\mathbf{L}$, the group $L\cap{}^x U$ is the unipotent radical of a proper parabolic subgroup of $L$. Its average annihilates $d$ by cuspidality and fixes $xe_U$ on the left. For $x$ normalising $\mathbf{L}$ but moving $d$, the idempotents $d,{}^xd$ are orthogonal. Thus only representatives in $I$ contribute. Each corresponding summand of $je_U\mathcal{O}Gje_U$ is an image of $j\mathcal{O}L\,{}^xj$ by multiplication by $e_U$ on the left and $xe_U$ on the right. It has rank at most $|D|$, since the two primitive idempotents of $\mathcal{O}Ld$ are conjugate and $j\mathcal{O}Lj\cong\mathcal{O}D$. There are at most $|I:L|$ such double cosets. The rank of the source algebra is therefore at most $|D||E|$, and the embedding above gives the reverse inequality.

Third, let $G=F_4(q)$. For odd $q$ and $p=3$ with $q\equiv-1\pmod3$, the exponent $a$ in $q=r^a$ is odd. Suppose that
\[
 D=C_{3^c}^{\,j}\quad(c\ge1),\qquad\quad E=D_8,\ C_2^2\text{ or }D_8\times C_2,
\]
with the first two groups acting faithfully on a plane and trivially on at most one further coordinate, and the last acting faithfully in rank $3$. Then every two-sided tilting complex between $kGb$ and $kNb'$ is invariant under the required automorphisms. Indeed $\Norm_{\Aut(D)}(E)$ is a $\{2,3\}$-group. Reduction has $3$-group kernel. In rank $3$ the variant with a fixed line preserves both it and $[D,E]$. For $D_8\times C_2$ the representation over $\mathbb{F}_3$ has an irreducible plane and a line since a sum of linear characters would kill the commutator. The assertion follows from the orders of $\mathrm{GL}_2(3)$ and $\mathrm{GL}_1(3)$.

For any extension $A$ in~\eqref{eq:brauercompat}, the image of $A/G$ in $\Out(G)$ has order prime to $6$. The homomorphism into $\Norm_{\Aut(D)}(E)/E$ defined by representatives stabilising $(D,f)$ factors through this image, since inner automorphisms stabilising the pair come from $I$. It is therefore trivial. The representatives may be multiplied by elements of $I$ so that they centralise $D$. They then act trivially on $E$ by faithfulness. In the source algebra of $b'$ one may conjugate the image of the chosen primitive idempotent back to that idempotent by a unit of $kLf$. The change fixes $kD$ pointwise and the grading by $E$, hence is given on the homogeneous generators by a cocycle in $(kD)^\times$. Modulo inner automorphisms these changes form a quotient of
\[
 \mathrm{H}^1(E,(kD)^\times)=\Hom(E,k^\times),
\]
a $2$-group, since $1+J(kD)$ has bounded $3$-power exponent and $|E|$ is a power of $2$. Indeed, a coboundary is conjugation by a unit of $kD$. An automorphism fixing a full idempotent and acting by an inner automorphism on the corresponding corner is inner, by Morita equivalence. Consequently each induced outer automorphism of $kNb'$ has $2$-power order. Its order also divides the order of the corresponding element of $\Out(G)$, since representatives stabilising the pair differ by conjugation by elements of $I$. Thus it is trivial. For either crossed product in~\eqref{eq:brauercompat} the action in a given degree is inner precisely when that component contains a unit centralising the identity component. By the isomorphism induced by the Brauer map modulo the graded radicals in~\cite[Lemmas~2.5, 2.6(i) and~2.8]{GradedReduction}, this is the same on $kGb$. Apply this to an extension inducing the Hall $p'$-subgroup. Multiplication by the two units implementing the inner automorphisms gives the asserted invariance.

\subsection{Equivalences for blocks associated with tori}\label{ff:torusproof}\label{gr:14.3}

Construct the invariant tilting complex for the tori needed here. Write $H=\mathbf{H}^F$, with $\mathbf{H}$ connected reductive and $F$ a Frobenius
endomorphism defining a finite field structure in characteristic
$r\ne p$, possibly with nontrivial diagram action. Choose an
$F$-stable Borel pair $(\mathbf{B}_0,\mathbf{T}_0)$ and let $\delta$
be the action of $F$ on its Weyl group $W$. Choose parametrisations
of the simple root subgroups permuted by $F$ up to powers of $r$
on the parameter, and take the corresponding representatives
$\dot w$ of $w\in W$. Choose $z\in\mathbf{H}$ with
$z^{-1}F(z)=\dot w$ by Lang's theorem, and set
\[
 \mathbf{T}={}^z\mathbf{T}_0,\quad T=\mathbf{T}^F,\quad
 \mathbf{V}={}^z\mathrm{R}_u(\mathbf{B}_0).
\]
Write $D=T_p$, $K=T_{p'}$ and $f=e_\theta$ for $\theta\in\operatorname{Irr}(K)$,
using reduction to $k$.
Assume $\Cent_{\mathbf{H}}(D)=\mathbf{T}$. Since $D$ is characteristic
in $T$, $\Norm_H(D)=\Norm_{\mathbf{H}}(\mathbf{T})^F$.
For $E=\Norm_H(D,f)/T$,
Lang's theorem gives
\[
 \Norm_H(D)/T=W_w=\{v\in W\mid vw=w\delta(v)\},\qquad
 E=(W_w)_\theta .
\]

\begin{lemma}\label{ff:toruslemma}
Let $\mathbf{H}$ be connected reductive with Frobenius endomorphism
$F$ in characteristic $r\ne p$, and let $\mathbf{T}$ be an $F$-stable
maximal torus of type $w$. Let $H=\mathbf{H}^F$, $T=\mathbf{T}^F$,
$D=T_p$ and let $(D,f)$ be a maximal $b$-Brauer pair for a block
$b$ of $kH$. Suppose that $\Cent_{\mathbf{H}}(D)=\mathbf{T}$ and
$p\nmid|\Norm_H(D,f)/T|$. Then in each of the following cases
$b$ and its Brauer correspondent admit a two-sided tilting complex
invariant in the derived category under the simultaneous action of
the automorphisms stabilising $(D,f)$ induced by isogenies of
$\mathbf{H}$ commuting with $F$ and bijective on geometric points.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $w=1$ or $w=w_0$, the longest element.
\item $\mathbf{H}$ is split of type $\mathsf{F}_4$ and
$w=(s_1s_2s_3s_4)^{12/d}$ for $d=3,4,6$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $W=1$, then $H=T=\Norm_H(D)$ and the bimodule $kHb$
concentrated in degree $0$ gives the assertion. Otherwise
apply Lemma~\ref{reg:torus}.
The action on the chambers of $\mathbf{T}$ is given by $w\delta$.
In \textup{(i)} normalise the simple roots to have length $1$.
Choose the vector $y$ in the reflection representation such that
$(y,\alpha)=1$ for every simple root $\alpha$. It lies in the
open fundamental chamber. The diagram automorphism fixes $y$,
and $w_0$ negates it since $-w_0$ permutes these normalised roots.

In \textup{(ii)} let $c=s_1s_2s_3s_4$. The matrices of
Section~\ref{sm:words} give $c^6=-1=w_0$ and $\ell(w_0)=24$.
Thus the word for $c^6$ is reduced. For $w=c^{12/d}$ its positive
lift satisfies $\mathbf{w}^d=\pi$, the full twist.
By Theorem~\ref{bdm:roots}\textup{(ii)}, $w$ has a regular eigenvector.
In both cases Lemma~\ref{reg:torus} gives the complex and its invariance.
In particular it suffices that $p\nmid|E|$. The order of $W_w$
may be divisible by $p$, as for the Levi subgroups of rank $3$
below with $p=3$, $|W_w|=48$ and $|E|=16$ or $8$.
The argument also covers isogenies interchanging the root lengths,
since their actions on chambers commute with $F$.
For the orders used below, counting the matrices commuting with $w$
among the $1152$ matrices of Section~\ref{sm:words} gives
$|W_w|=72,96,72$ for $d=3,4,6$, respectively.
\end{proof}

\subsection{The regular and split cases}\label{ff:regular}\label{gr:14.4}
Let $G=F_4(q)$. In defining characteristic Humphreys's theorem~\cite[\S8.5]{Humphreys} gives Sylow defect groups for the blocks of positive defect. They are nonabelian, as is seen on the positive root subgroups of a subsystem of type $\mathsf{A}_2$ consisting of long roots. For $p=2$ and $q$ odd, Eaton, Kessar, K\"ulshammer and Sambale~\cite[Proposition~5.3]{ar13055778} show that each block of positive defect with abelian defect group corresponds to a regular semisimple element. The dual centraliser is connected, hence a torus. Thus the block is nilpotent by~\cite[Lemma~4.2]{ar13055778} and $E=1$. Hence part~\ref{ff:small} of Section~\ref{ff:inputs} applies. Henceforth take $p$ odd, $p\nmid q$, and omit cyclic defect.

Suppose first that $p\ge5$ and set $d=\operatorname{ord}_p(q)$.
The degrees $2,6,8,12$ show that for $d=8,12$ the $p$-part of $|G|$
is $\Phi_d(q)_p$. For $d=8$ use a signed $4$-cycle for which the
product of the signs is $-1$. For $d=12$ use a Coxeter element.
In either case the characteristic polynomial is $\Phi_d$.
Since $d\mid p-1$, the element $q^{-1}$ of $\mathbb{F}_p$ is a
simple root of this polynomial. Hence the elements of order dividing
$p$ in the corresponding torus form a group of order $p$.
Its Sylow $p$-subgroup is therefore cyclic and is Sylow in $G$.
For the other values of $d$ one obtains the following table of maximal tori containing a Sylow $p$-subgroup from
the order formula and the centralisers in the Weyl group calculated
in the proof of Lemma~\ref{ff:toruslemma}.
\[
\begin{array}{cccc}
\toprule
 d & |T| & T_p & |\Norm_G(T):T|\\
\midrule
1,2 &(q-\epsilon)^4 & C_m^4&1152\\
3,6 &\Phi_d(q)^2&C_m^2&72\\
4 &(q^2+1)^2&C_m^2&96\\
\bottomrule
\end{array}
\qquad m=\Phi_d(q)_p,\quad \epsilon=(-1)^{d-1}\ (d=1,2).
\]
For $d=3,4,6$ take $c=s_1s_2s_3s_4$ in chain order and $w=c^{12/d}$.
The characteristic polynomial of $w$ is $\Phi_d^2$, by the
exponents $1,5,7,11$. Since $p\nmid d$ and $d\mid p-1$, the
cocharacter lattice over $\mathbb{Z}_p$ splits into eigenspaces of $w$.
Exactly one eigenvalue $\zeta$ satisfies $q\zeta\equiv1\pmod p$,
and $v_p(q\zeta-1)=v_p(m)$ by the factorisation of $\Phi_d(q)$.
This gives $T_p\cong C_m^2$.

Use the invariant integral form on the cocharacter lattice with
squared coroot lengths $2$ and $4$. Its determinant in the simple
coroot basis is $4$. The $q^{-1}$-eigenspace modulo $p$ has
dimension $2$ and is totally isotropic since $q^2\not\equiv1\pmod p$.
It therefore equals its orthogonal complement. No coroot lies in
this plane, so no root vanishes on $T[p]$. A Weyl element fixing the
plane pointwise acts trivially on the quotient, which is dual to
the plane. Its reduction is therefore unipotent of order prime to
$p$, hence trivial. The element itself is trivial since the kernel
of reduction on the lattice is a pro-$p$ group. For $d=1,2$ the
corresponding eigenspace is the whole space, giving the same
conclusions about roots and the pointwise stabiliser.

Thus $\Cent_{\mathbf{G}}(T[p])=\mathbf{T}$ and
$\Norm_G(T)=\Norm_G(T_p)=\Norm_{\mathbf{G}}(\mathbf{T})^F$.
When $T_p$ has rank $2$, every noncyclic subgroup contains $T[p]$
and hence has centraliser $T$. If it is a defect group, the block
of its centraliser in a maximal Brauer pair must have that subgroup
as defect group. Hence it equals $T_p$.

For a block of full defect with $d=1,2,3,4,6$ take $w=1$ for $d=1$ and
$w=c^{12/d}$ otherwise, so that $w=w_0$ for $d=2$.
The stabiliser of the character of the torus has order prime to $p$,
since it is a subgroup of the Weyl group of order $1152$.
Lemma~\ref{ff:toruslemma} gives the complex with the invariance required in Corollary~\ref{cor:cyclic}.

Suppose that $p\ge5$ divides $q-1$. The following argument treats the
remaining blocks. By Cabanes and Enguehard~\cite[Theorems~4.1 and~4.2]{CE99},
$b$ corresponds to a $1$-cuspidal pair $(\mathbf{L},\lambda)$.
Here $\lambda$ belongs to a Lusztig series of $L=\mathbf{L}^F$
labelled by a semisimple $p'$-element. Write
$Z=\Zent^\circ(\mathbf{L})^F_p$. The claim is that $(Z,f)$,
with $f$ the block of $L$ containing $\lambda$, is a maximal
$b$-Brauer pair and that $\lambda$ is the canonical character of $f$.

In the notation of Cabanes and Enguehard~\cite[p.~213,
after Proposition~3.3, and Definition--Notation~4.3]{CE99},
$\mathbf{G}_b=\mathbf{G}$ since the type is $\mathsf{F}_4$.
By \cite[Proposition~3.2]{CE99}, $\mathbf{K}=\mathbf{L}$
and $Z=\Zent(\mathbf{L})^F_p$.
The component group of the centraliser of $Z$ is a $p$-group
by \cite[Proposition~3.1(i)]{CE99}. It is also a section of the
Weyl group of order $1152$. Indeed in each component there is
an element normalising a fixed maximal torus containing $Z$,
by conjugacy of maximal tori in the connected centraliser.
Thus $\Cent_{\mathbf{G}}(Z)=\mathbf{L}$.

Write $\mathbf{M}$ for the Levi subgroup of
\cite[Definition--Notation~4.3]{CE99}. By
\cite[Lemma~4.8 and Proposition~2.4]{CE99} it is $E_{q,p}$-split,
where $E_{q,p}=\{i\ge1\mid p\mid\Phi_i(q)\}$. Of the cyclotomic
factors in the order polynomial only $\Phi_1$ has index in
$E_{q,p}$, since $p\mid q-1$ and $p$ divides none of $2,6,8,12$.
Hence $\mathbf{M}$ is $1$-split. Now $\mathbf{M}=\mathbf{L}$ by
\cite[Lemma~4.4(iii)]{CE99}, so $\lambda_M=\lambda$ by
\cite[Definition~4.6]{CE99}. By \cite[Lemma~4.11 and Lemma~4.13
with its proof]{CE99} one obtains $\lambda(1)_p=|L:Z|_p$,
$Z\le\ker\lambda$ and the required subpair.
By \cite[Lemma~4.16]{CE99} one can choose a defect group containing
$Z$ whose quotient by $Z$ is isomorphic to a $p$-subgroup of a
relative Weyl group. This quotient is trivial since $p\nmid1152$.

It is therefore possible to take $D=Z$. In particular $\mathbf{L}$ is proper
since $D\ne1$ and $\mathbf{G}$ has trivial centre.
Since $\mathbf{L}$ is $1$-split, it is
a Levi subgroup of an $F$-stable parabolic subgroup with $F$-stable
Levi decomposition. The isogeny from the connected centre to the
quotient by the derived group has degree prime to $p$, since the
simple factors of the derived group of a proper Levi subgroup
have types $\mathsf{A}_i,\mathsf{B}_i,\mathsf{C}_i$ with $i\le3$. The retraction in
Section~\ref{ff:transfer} gives $L=D\times L_0$. Thus the
block algebra is the tensor product of $\mathcal{O}D$ and a matrix
algebra of defect $0$. Since $D$ is central, a diagonal matrix
unit gives a source idempotent with source algebra $\mathcal{O}D$.
The ordinary characters in the block are twists of $\lambda$ by
characters inflated from $D$ along this retraction. All are
cuspidal since the twisting characters are trivial
on unipotent radicals. The parabolic argument of
Section~\ref{ff:transfer} now applies.

\subsection{Field automorphisms when the dual centraliser is connected}\label{gr:14.5}
\label{geo:series}

The field automorphism may permute the characters of
the torus. Use the ring $R$ of Lemma~\ref{geo:trace} and
the decomposition of the trace into geometric series. This
will also give the equivalence in type $\mathsf{F}_4$ at $p=3$, where
the hypothesis on torsion primes in the categorical Jordan
decomposition theorem~\cite[\S5.9, Theorem~5.9.1]{ar250104113} fails.
Indeed, replace the long simple root of coefficient $3$ in the
highest root by the negative of the highest root. The resulting
closed subsystem of type $\mathsf{A}_2\mathsf{A}_2$ has coroot lattice of index $3$,
since the two roots have the same length.

\begin{lemma}\label{geo:jordan}
Let $\mathbf{G}$ be connected reductive with a pinning over $\mathbb{F}_r$,
and let $\varphi$ be the split $r$-power map. Consider maps
$h=\delta_h\varphi^j$ with $j\ge0$ and $\delta_h$ in a finite group
of pinned automorphisms defined over $\mathbb{F}_r$.
Suppose that $p$ is odd, $p\ne r$, and $F=\delta_F\varphi^a$ with $a>0$.
Write $Y$ for the cocharacter lattice of the maximal torus
in the pinning, $\Phi$ for the roots and $W$ for the Weyl group. The argument will
use the correspondence between the elements of order prime to $p$
in the dual torus and the tame characters in~\cite[\S2.1]{ar250104113}.
Write $\delta_h$ also for the induced map on $Y$. The action
of direct image on tame characters is
\[
       b\longmapsto h\cdot b=b\circ(r^j\delta_h)^{-1}.
\]
Here $r^{-j}$ is taken modulo the order of the character. On
$R$ set $d_h=\psi_{r^j}\delta_h$.

Let $\mathcal{O}=Ws$ be an $F$-stable orbit of semisimple
$p'$-elements of the dual torus with connected centraliser in the dual group. Write
\[
       \Phi_s=\{\alpha\in\Phi\mid s\circ\alpha^\vee=1\},
            \qquad \Phi_s^+=\Phi_s\cap\Phi^+ .
\]
Let $\mathbf{H}$ be the split group with cocharacter lattice $Y$,
root system $\Phi_s$ and the indicated positive system, dual
to the connected centraliser. For each $h$ preserving the orbit let
$u_h\in W$ be the unique element such that
\[
        u_h(h\cdot s)=s,\qquad
        u_h\delta_h(\Phi_s^+)=\Phi_s^+ .
\]
On $\mathbf{H}$ write $P_h$ for the pinned endomorphism with
cocharacter map $r^j u_h\delta_h$.

Then there is a two-sided tilting complex giving an equivalence
\[
       \Db(k\mathbf{G}^F e_s)\ \simeq\
                 \Db(k\mathbf{H}^{P_F} e_1),
\]
where $e_s$ and $e_1$ are the sums of the block idempotents in
the modular series of $s$ and $1$, respectively. For every $h$ preserving $\mathcal{O}$ and commuting with $F$,
the complex is invariant under the simultaneous action of
$h$ and $P_h$ in the derived category. The assertion also holds for a group related to $\mathbf{H}$ by a central isogeny of degree prime to $p$ intertwining the given endomorphisms $P_F,P_h$.
\end{lemma}

\begin{proof}
For $b\in\mathcal{O}$ define $\Phi_b,\Phi_b^+$ as for $s$. By
connectedness, $W_b$ is the Weyl group of $\Phi_b$. Since taking
a power coprime to the order of a character preserves its kernel,
$\delta_h$ carries $\Phi_b^+$ onto $\Phi_{h\cdot b}^+$. There is
a unique $v_b\in W$ taking $s$ to $b$ and $\Phi_s^+$ to
$\Phi_b^+$, since $W_b$ acts simply transitively on its chambers.
This gives the existence and uniqueness of $u_h$ and proves
\[
 \begin{split}
        v_{h\cdot b}&=\delta_h v_b\delta_h^{-1}u_h^{-1},\\
        u_{hg}&=u_h\delta_h u_g\delta_h^{-1}.
 \end{split}
\]
Indeed in both formulas the right hand side has the required
effect on the characters and the positive systems. The based maps
$u_h\delta_h$ thus multiply, including for iterates of one map.
They have finite order since the diagram group in use is finite
and normalises $W$. In particular $P_F$ is a Frobenius and
$P_h$ commutes with it when $h$ commutes with $F$.

Work over $\kappa=\overline{\mathbb{F}}_p$. Write
$\mathcal{D}=\operatorname{Ind}K^b(\mathcal{S}_\kappa)$ with
the enhancement of Lemma~\ref{geo:trace}, using the simple
reflections for $\Phi_s^+$ on $Y\otimes\mathbb{Z}_p$.

Write $\mathcal{C}_{b,c}$ for the component with left and right monodromy given by $b,c$ in
\cite[Definition~3.1.1]{ar250104113}. Convolution takes composable pairs of
components to their product and is zero on other pairs. Write
$\mathcal{C}_{\mathcal{O}}=\bigoplus_{b,c\in\mathcal{O}}
\mathcal{C}_{b,c}$. First determine the tensor products of
tilting objects in these components.

Let $\delta_b=\operatorname{Av}_{\psi}\mathbf1_b$, where
$\mathbf1_b$ is the unit of $\mathcal{C}_{b,b}$. For
$A\in\mathcal{C}_{b,c}$ set
\[
 V_{b,c}(A)=\operatorname{RHom}(\delta_c,\delta_b*A).
\]
Use the calculation for an arbitrary right character in the
proof of Lemma~\ref{geo:trace}. On the open cell $\delta_b$
corresponds up to shift to the free $R$-module of rank $1$ in
coordinates centred at $b$
(\cite[Lemma~3.5.1 and the description following it]{ar250104113}).
For $wc=b$, $\delta_b*\nabla_{w,c}\simeq\delta_c$.
Indeed convolution by $\nabla_{w,c}$ has inverse convolution by $\Delta_{w^{-1},b}$
by~\cite[Lemma~3.1.5(ii)]{ar250104113}, and the reduction by the
Koszul resolution and perverse exactness of averaging
(\cite[Lemma~3.5.3]{ar250104113}) apply to these characters.
By adjunction the projection $\mathcal{P}_{b,c}$ of
$\operatorname{Av}_U\delta_c$ represents $V_{b,c}$. Its standard
filtration calculated there has one term $\Delta_{w,c}$ for
each $w$ with $wc=b$.

Write $R_w$ for $R$ with ordinary left action and right action
$z\cdot x=z\,w(x)$. The relation $\dot w t=w(t)\dot w$ on
the stratum gives an isomorphism of $V_{b,c}(\nabla_{w,c})$ with $R_w$.
For $A'\in\mathcal{C}_{c,e}$ the map
\[
 V_{b,c}(A)\otimes_R^{\mathbf{L}}V_{c,e}(A')
          \longrightarrow V_{b,e}(A*A')
\]
is induced by $(f,g)\mapsto(f*1_{A'})\circ g$. With
$\delta_b*A$ replaced by a Whittaker object $M$, this map
is an isomorphism for $M=\delta_c$, hence for every compact
$M$ by generation. The unit and associativity constraints are
those of the action. Applying the formula to inverse objects
gives an isomorphism of $V_{b,c}(\Delta_{w,c})$ with $R_w$ as well. For
tilting objects the filtrations give modules free on both sides
in degree $0$, so the ordinary tensor product suffices.

The argument at the unit in Lemma~\ref{geo:trace} applies in
$\mathcal{C}_{b,b}$ with $W_b$ in place of $W$. Indeed the
kernel of the counit $\mathcal{P}_{b,b}\to\mathbf1_b$ has the
other standards in its filtration. Hence for tilting $A$ the
inclusion $\Hom(\mathbf1_b,A)\to V_{b,b}(A)$ has torsion-free
cokernel by~\cite[Lemma~3.1.6]{ar250104113}. As $R_w$ has no
nonzero element commuting with $R$ for $1\ne w\in W_b$, the
rank comparison with the costandard filtration gives
\[
 \Hom(\mathbf1_b,A)\simeq\Hom_{R\text{-}R}(R,V_{b,b}(A)).
\]
For tiltings $A,B$ in $\mathcal{C}_{b,c}$ the dual with evaluation
$A*A^\vee\to\mathbf1_b$ and co-evaluation $\mathbf1_c\to A^\vee*A$
interchanges standards and costandards in the two filtrations.
Thus $A^\vee$ is tilting in $\mathcal{C}_{c,b}$ and $A^\vee*B$
is tilting by~\cite[Theorem~3.1.7(ii)]{ar250104113}. Applying
the formula at $\mathbf1_c$ to this product proves full
faithfulness by tensor duality.

Let $d$ be a simple reflection with root $\alpha$. If $db\ne b$,
then $d$ has minimal length among the elements taking $b$ to $db$.
Thus $\Delta_{d,b}=\nabla_{d,b}$ by \cite[Lemma~3.2.1]{ar250104113}. This
invertible tilting object has image $R_d$. If $db=b$, then
$\alpha\in\Phi_b$ since $W_b=W(\Phi_b)$. It is simple for
$\Phi_b^+$, and $\alpha^\vee$ is primitive over $\mathbb{Z}_p$
since it pairs to $2$ with $\alpha$ and $p$ is odd. Thus the
calculation in the minimal Levi subgroup in Lemma~\ref{geo:trace}
applies, with trivial character on $\alpha^\vee$.
It gives an isomorphism of $\operatorname{Ext}^1(\mathbf1_b,\Delta_{d,b})$
with $R/(e^{\alpha^\vee}-1)$. The fibre product of the
costandard object with $\mathbf1_b$ over this quotient on
the closed stratum gives the indecomposable tilting object.

For $db=b$ the images of the two terms of the standard
filtration are $R_d$ and $R$, and the
costandard filtration embeds $R$ as a direct summand on the left.
Choose the coordinate $v$ negated by $d$ as in the proof of
Lemma~\ref{geo:trace}. By the calculation there for an
indecomposable tilting object, using full faithfulness, the image is
$B_d=R\otimes_{R^d}R$.

Follow a reduced expression from right to left starting at the
given character and convolve the corresponding tilting objects.
The standard indexed by the product occurs once and all other
terms have smaller length, by the two filtrations at each step
as in Lemma~\ref{geo:trace}. By \cite[Theorem~3.1.7(iv),(v)]{ar250104113},
the indecomposable tilting object for the product occurs as a
summand. Thus these convolutions generate under sums and summands.

The words that start and end at $s$ admit the following description.
A step $b\mapsto db$ that changes the character takes
$\Phi_b^+$ bijectively to $\Phi_{db}^+$, since the only
positive root made negative by $d$ is outside $\Phi_b$.
A step fixing the character uses a simple reflection of the positive
subsystem for that character. Move all factors $R_w$ to the right
using
\[
               R_w\otimes_R B_d\simeq
                         B_{wdw^{-1}}\otimes_R R_w .
\]
Each resulting reflection is simple for $\Phi_s^+$. The Weyl
element $w$ of the final factor $R_w$ belongs to $W_s$ and
preserves $\Phi_s^+$, so it is the identity.

Conversely, take any wall of the chamber for $\Phi_s^+$.
The chamber for the full root system lies inside this chamber. Choose a point on the given wall which lies on no other root hyperplane. A generic segment from the interior of the original chamber to this point gives a gallery crossing only hyperplanes outside $\Phi_s$ and ending in a chamber adjacent to the wall. Writing the successive chambers as $u$ times the original one, a step $u\mapsto ud$ in this gallery changes the character
$u^{-1}s$ because the hyperplane crossed is outside the subsystem.
At the last chamber the chosen wall gives a simple reflection
fixing the resulting character. The gallery, this reflection and
the reverse gallery give the required bimodule by conjugation.
Thus the image of the tilting objects of $\mathcal{C}_{s,s}$
is precisely $\mathcal{S}_\kappa$, up to isomorphism.
There is a monoidal equivalence
\[
       \mathcal{C}_{\mathcal{O}}
           \simeq \operatorname{Mat}_{\mathcal{O}}(\mathcal{D}),
\]
where the product on the right is matrix multiplication with
direct sums and tensor products over $R$.

For a tilting object $A$ in the component indexed by $b,c$, take
\[
     R_{v_b^{-1}}\otimes_R V_{b,c}(A)\otimes_R R_{v_c}
\]
in entry $(b,c)$. Here $R_v$ has ordinary left action and
right action twisted by $v$. The bimodules $R_{v_c}$
and $R_{v_c^{-1}}$ occur as the images of invertible
tiltings. Indeed one can follow a path of simple reflections
from $s$ to $c$ omitting the steps fixing the current character.
The resulting Weyl element preserves the positive systems, so
it is $v_c$. It follows by composition in either direction
that each entry gives precisely the additive category for
$\Phi_s^+$. For the tensor constraints use the maps
\[
          R_v\otimes_R R_w\longrightarrow R_{vw},
          \qquad z\otimes z'\longmapsto z\,v(z').
\]
Both ways of multiplying three such factors send $z\otimes z'\otimes z''$
to $z\,v(z')\,vw(z'')$. If $v=1$ or $w=1$ these maps
are the unit constraints. Thus the contractions
$R_{v_c}\otimes_R R_{v_c^{-1}}\to R$ at intermediate indices $c$ are compatible with
all products. By \cite[Theorem~3.1.7(i),(v),(vi)]{ar250104113}, the tilting
objects generate and their mapping complexes are concentrated
in degree $0$. The additive equivalence therefore extends by
the enriched Yoneda construction of Lemma~\ref{geo:trace}
to the stable categories generated by these objects under
finite colimits, shifts and direct summands, and then by all
colimits. Convolution is exact and preserves colimits in each
variable, so the tensor constraints extend
with it. This uses bounded complexes up to homotopy on the
bimodule side.

Before changing coordinates, the functor $h_*$
takes $(b,c)$ to $(h\cdot b,h\cdot c)$, and in the coordinates
centred at the respective characters its action is
$\mathrm{R}_{d_h^{-1}}$. Indeed for $n$ the order of $s$ use the
common Kummer cover $t\mapsto t^n$. The lift of $h$ carries deck
translations to those given by $r^j\delta_h$. The isomorphism
from the direct image of the line of character $b$ to the line
of character $h\cdot b$ is uniquely determined by sending the chosen
generator at $1$ to the chosen generator at $1$. These isomorphisms
compose. On the free factor one has the monodromy computation
of Lemma~\ref{geo:trace}. The pinned maps and field powers
give isomorphisms on the Whittaker sheaf compatible with
composition, as in the proof of Lemma~\ref{geo:trace}.
In particular these isomorphisms are compatible with the tensor constraints.

Applying $d_h$ to coefficients gives an isomorphism from $\mathrm{R}_{d_h^{-1}}(R_v)$ to $R_{\delta_hv\delta_h^{-1}}$, compatible with the maps
$R_v\otimes_R R_w\to R_{vw}$ above. By the formula for $v_{h\cdot b}$, after
the matrix equivalence the entry $Z$ maps to
\[
 R_{u_h}\otimes_R\mathrm{R}_{d_h^{-1}}(Z)\otimes_R R_{u_h^{-1}}
        \ \simeq\ \mathrm{R}_{d_h^{-1}u_h^{-1}}(Z).
\]
The last isomorphism sends $1\otimes z\otimes1$ to $z$.
Indeed moving $x\in R$ past either outer factor
towards the middle replaces it by $u_h^{-1}(x)$, on which the
middle restriction acts by $d_h^{-1}$. Thus the resulting restriction is
the one corresponding to $(P_h)_*$, since the cocharacter map of $P_h$
is $r^j u_h\delta_h$. The formulas for the $u_h$ and for
the maps $R_v\otimes_R R_w\to R_{vw}$ show that these isomorphisms are compatible with composition. In particular, for commuting maps the resulting square is the commutative square of restriction functors.

The Morita equivalence between $\operatorname{Mat}_{\mathcal{O}}(\mathcal{D})$
and $\mathcal{D}$ intertwines these
operators even though $h$ can permute the indices. Take the
column of copies of $\mathcal{D}$ as a left matrix module and
right $\mathcal{D}$-module, and the row in the other direction.
The column times the row over $\mathcal{D}$ gives the matrices
entry by entry. In the opposite order the diagonal idempotents annihilate all terms with unequal indices in the balanced product. The matrix units equate the terms with equal indices, leaving one copy of $\mathcal{D}$ by multiplication. Equivalently the
row and column are the corresponding retracts of the regular
matrix modules at any one index, and the product is that
diagonal corner. Act on the column and row by the same permutation
and entry functor as on matrices. Both multiplication equivalences
commute with these operations. Contracting the row and column cyclically in the $F_*$-twisted trace therefore gives an equivalence with the $(P_F)_*$-twisted trace of $\mathcal{D}$, compatible with the operations for $h$. In particular this contraction makes no
choice of an $F$-fixed index.

Consider the action on the trace. The proof of Lemma~\ref{geo:trace}
used \cite[Theorem~4.97(1)]{ar250407482} and the
description of the geometric series in \cite[Lemma~5.3.1]{ar250104113}.
The theorem applies to the whole monodromic category. The lemma
gives the summands for the chosen orbit in $\mathbf{G}$ and the
trivial orbit in $\mathbf{H}$. To see the compatibility with
$h$, apply $h$ to all the elements $g_i\in\mathbf{G}$ and
$u_i\in U$ in the flag correspondence there. Since
$h(U)=U$ and $hF=Fh$, the element
$y=g_0 F(g_1\cdots g_n)$ goes to $h(y)$. The first face uses
$h(g_0)F(h(g_1))$ and the last face gives the arrow $h(g_n)$
from $h(y)$ to $h(g_n)h(y)F(h(g_n))^{-1}$. The inner faces
and successive changes of representatives use multiplication. These
formulas commute with all face maps and their composites.
The maps induced by $h$ are universal homeomorphisms on the
presentations, so the base change isomorphisms commute with
these compositions. The action on $R$ preserves
the augmentation ideal, hence also the passage to objects with
torsion monodromy in Lemma~\ref{geo:trace}. On the stabiliser
at $1$ the direct image is restriction along the inverse of
$h|_{\mathbf{G}^F}$. The same calculation applies to $P_h$ and
$P_F$. Thus the equivalence of traces intertwines the stated
automorphisms. The geometric class of $s$ contains just one
rational class by connectedness of its centraliser and Lang's
theorem.

A compatible central isogeny of degree prime to $p$ induces an isomorphism between
the $p$-adic cocharacter lattices with their reflections and
the actions of $P_F,P_h$. It induces isomorphisms on $R$, on every
$R^d$ for a simple reflection $d$, and on the tensor products
defining the two categories. Hence it preserves the equivalence
of traces and the isomorphisms for the commuting endomorphisms.

Finally, a linear equivalence of the derived module categories preserving
colimits is given by tensoring with its value on the regular
module with the induced action of the other algebra. This follows
first on free modules and then by the bar resolution. The
inverse gives the two inverse derived tensor identities. The
bimodule complexes are perfect on both sides by compactness on one side
and duality with the inverse on the other. Indeed the inverse
is the derived dual over the left algebra, which is symmetric.
Applying this also to the inverse proves perfection on the right.
In particular the complexes have bounded finite-dimensional
cohomology, so belong to the bounded derived categories of finite
bimodules. Equivariance under the simultaneous action of $h$ and $P_h$ gives an isomorphism of
bimodule complexes in the derived category by the same
construction. Extension of scalars from $\kappa$ to $k$ preserves
all these assertions.
\end{proof}

\begin{remark}\label{geo:classical}
In types $\mathsf{B}$ and $\mathsf{C}$ with $p$ odd, a disconnected dual
centraliser or an inner-diagonal automorphism can be treated by
\cite[Theorems~5.9.1, 5.10.1 and~5.12.5]{ar250104113}. In these types only $2$ can be a torsion prime of the dual group
\cite[\S1.5]{ar250104113}.
Use the possibly disconnected endoscopic group of
\cite[\S2.5]{ar250104113}. Its group of components is
$\Gamma_s=W_s/W(\Phi_s)$. By linearity over the twisted
conjugacy quotient of $\Gamma_s$, projection to a rational
series gives the unipotent category for the corresponding
rational form of this extension
(\cite[Corollary~5.9.2 and Remark~5.10.2]{ar250104113}).
For $t$-exactness use the argument under \emph{Exactness} in
Section~\ref{bcnew:levi}, with the two filtrations of the
tilting objects. See also \cite[Proposition~5.11.1]{ar250104113}.
On a rational component the correction to the action of an automorphism
induced by an isogeny as in \cite[Definition~5.12.1 and Theorem~5.12.5]{ar250104113}
is the character of $\Gamma_s^F$ obtained from the change of pinning by (25)
there. It is trivial for a pinned field map. For an
inner-diagonal automorphism it is the restriction of the character
of the $F$-fixed points of the fundamental group of the dual derived group given by
the diagonal class. In particular when that fundamental
group and the component group both have order $2$ and the
diagonal class is nontrivial, the correction is the nontrivial
character of $\Gamma_s^F$. For each automorphism stabilising the rational series, evaluation on the regular module gives an isomorphism of the bimodule with its twist, including this character on the endoscopic side. Here the argument uses only the isomorphisms for individual automorphisms.
\end{remark}

\subsection{Semisimple elements with split centraliser}\label{ff:splitlabel}\label{gr:14.6}

\begin{lemma}\label{ff:invol}
Let $q=r^a$ be odd and let $p$ be odd and different from $r$.
Let $s$ be a semisimple element of the dual group of $F_4(q)$ of geometric type $2$, $5$ or~$3$ in the notation of AHL. In type~$3$ suppose also that $r\equiv1\pmod4$. Let $H$ be the split adjoint group over $\mathbb{F}_q$ of type $\mathsf{C}_4$, $\mathsf{B}_3\mathsf{A}_1$ or $\mathsf{A}_3\mathsf{A}_1$, respectively. Then there is a two-sided tilting complex between the sum of the blocks of $F_4(q)$ in the modular series of $s$ and the sum of the blocks of $H$ in the modular series of $1$. It is invariant in the derived category under the simultaneous action of the $r$-power field automorphisms.
\end{lemma}

\begin{proof}
In the dual group
of type $\mathsf{F}_4$ the centraliser of $s$ is connected by
Steinberg's theorem~\cite[Theorem~13.14]{CE04} since the dual
group is simply connected. In particular there is only one
rational class over the geometric class. In the three cases
the centralisers have root systems $\mathsf{B}_4,\mathsf{C}_3\mathsf{A}_1,\mathsf{A}_3\mathsf{A}_1$ and
centres of orders $2,2,4$, respectively
\cite[Tables~2, 5 and~3]{ar210304597}. The classes of types $2$
and $5$ meet the torus in $1152/384=3$ and $1152/96=12$
involutions, respectively, by the orders of the Weyl groups of
types $\mathsf{B}_4$ and $\mathsf{C}_3\mathsf{A}_1$. This accounts for all $2^4-1$
involutions in the torus. Hence $s$ has order $4$ in type~$3$.
Thus the order of $s$ divides $r-1$. Choose a representative in
the split dual torus. It is fixed by the $r$-power map $\varphi$
and its centraliser is split. In Lemma~\ref{geo:jordan} this gives
$u_\varphi=u_F=1$ since $\varphi$ fixes the corresponding tame
character and $F=\varphi^a$. The group $\mathbf{H}$ there has
type $\mathsf{C}_4$, $\mathsf{B}_3\mathsf{A}_1$ or $\mathsf{A}_3\mathsf{A}_1$, respectively. The isogeny to
its adjoint form has degree a power of $2$, since the indices
of the root lattices in the weight lattices are $2,4,8$,
respectively. It commutes with the split field maps. The
assertion now follows from the lemma since $p$ is odd.
\end{proof}

\subsection{Nonprincipal unipotent blocks and the series of involutions}\label{ff:b2}\label{gr:14.7}
Let $G=F_4(q)$ and suppose that the odd prime $p$ divides $q-\epsilon$ with $\epsilon\in\{1,-1\}$. Set $m=(q-\epsilon)_p$. The nonprincipal unipotent block of positive defect in AHL~\cite[Table~1]{ar210304597} has $D=C_m^2$ and $E=D_8$. At $3$ the principal block has nonabelian defect groups. On the Levi subgroup $\mathbf{L}$ of type $\mathsf{B}_2$ defined by the two middle nodes take the ordinary Frobenius for $\epsilon=1$ and its twist by a representative of the longest element as in AHL~\cite[Lemma~4.4]{ar210304597} for $\epsilon=-1$. Use the orthonormal coordinates in which the simple roots are $e_2-e_3,e_3-e_4,e_4,(e_1-e_2-e_3-e_4)/2$. Since $p$ is odd, $D$ is the $m$-torsion on the plane spanned by $e_1,e_2$. The only roots vanishing on it are the roots on the second plane. A Weyl element preserving the plane modulo $p$ preserves it over the rationals, since the possible images of $e_1,e_2$ are vectors $\pm e_i$ or roots $(\pm e_1\pm e_2\pm e_3\pm e_4)/2$. The pointwise stabiliser is the Weyl group on the second plane. Thus $\Cent_{\mathbf{G}}(D)=\mathbf{L}$ and $L=\Cent_G(D)$. All signed permutations on the first plane occur in $N/L$, since the Frobenius acts trivially on the Weyl group in both cases. The canonical character of the block of $L$ is unipotent and trivial on $Z=\Zent(\mathbf{L})^F$ by AHL~\cite[p.~100, proof of Proposition~8.18]{ar210304597}. Its degree has $p$-part $|L/Z|_p=m^2$. Of the six unipotent degrees of type $\mathsf{B}_2$ in Geck and Malle \cite[Table~2.8 and Proposition~2.3.15]{GM20}, only $q(q-\epsilon)^2/2$ has this property.

Let $\mathbf{H}=[\mathbf{L},\mathbf{L}]$ and $Y=\mathbf{H}_{\mathrm{ad}}^F$. Conjugation induces $N\to Y$, since the based root datum of type $\mathsf{B}_2$ has no nontrivial diagram automorphism. In fact the centraliser calculation shows that $N$ normalises $\mathbf{L}$ and hence $\mathbf{H}$. The restriction $L\to Y$ is onto by Lang's theorem on $\Zent(\mathbf{L})$, which is connected since the two simple roots extend to a basis of the character lattice of the maximal torus in type $\mathsf{F}_4$. The retraction gives $L=D\times L_0$ with $L_0/Z_{p'}\cong Y$. In $N/Z_{p'}$ the normal subgroup $L_0/Z_{p'}$ maps isomorphically onto $Y$. It and the kernel of the map onto $Y$ are therefore complementary normal factors. The latter is an extension of $D_8$ by $D$, which splits by the Schur--Zassenhaus theorem. Consequently
\[
 kNb'\cong \End_k(V_\lambda)\otimes_k k[D\rtimes D_8],
\]
where $V_\lambda$ is the indicated simple module of defect $0$ on $Y$. In particular for odd $q$ the construction uses the full rational adjoint group, including the diagonal coset. The field and exceptional automorphisms preserving this Levi subgroup preserve both factors, since the kernel is given by centralising $\mathbf{H}$ and the retraction is equivariant. They act on the matrix factor by inner automorphisms. For $\epsilon=1$ the canonical character does not occur in the principal series by~\cite[Table~2.8]{GM20}. It is cuspidal since a Levi subgroup of semisimple rank $1$ has no cuspidal unipotent character. Hence Section~\ref{ff:transfer} applies.

For $\epsilon=-1$ choose $n>v_p(m)$ sufficiently large and set
\[
 h=\operatorname{ord}_{p^n}(r),\qquad Q=r^{a+h/2}.
\]
Then $h$ is even, $Q\equiv-q\pmod {p^n}$ and $(Q-1)_p=m$. For each of $q$ and $Q$ the block under consideration is the unique unipotent block of defect order $m^2$ by AHL~\cite[Table~1]{ar210304597}. Indeed the other positive defect order is $9m^4$ for $p=3$ and $m^4$ otherwise. The largest elementary divisor of each block Cartan matrix is its defect group order. A derived equivalence induces an integral isometry on the projective Grothendieck groups, so Lemma~\ref{ta:change} gives an equivalence between these individual blocks. The two Morita equivalences for the normalisers just calculated commute with the field action $r$ on $D$ and the identity on $E$. When $r=2$ the additional operator on the two planes is, in compatible coordinates,
\[
 \begin{pmatrix}1&1\\1&-1\end{pmatrix}.
\]
Indeed this matrix on both planes sends the four simple roots in the stated order to $2\alpha_4,2\alpha_3,\alpha_2,\alpha_1$, where $\alpha_i$ is the $i$th simple root. On the simple coroots the images are $\alpha_4^\vee,\alpha_3^\vee,2\alpha_2^\vee,2\alpha_1^\vee$. Its square is $2$ and its conjugation on $E$ is the same for $q$ and $Q$. The pinned isogenies fix the lift of $-1$. Hence conjugating back by a solution of the Lang equation changes each automorphism only by conjugation by a rational point. This proves the required simultaneous invariance.

For the two involution types $2,5$ of AHL, necessarily $q$ is odd. The blocks of smaller positive defect have the same plane $D$, with $E=D_8,C_2^2$, respectively. Their dual centralisers are of types $\mathsf{B}_4,\mathsf{C}_3\mathsf{A}_1$. For $p>3$ each involution series also has a block of full defect, already treated in Section~\ref{ff:regular}. At $3$ its larger defect group is nonabelian. When $\epsilon=1$ and $p=3$, Kessar and Malle~\cite[Table~2, rows~4 and~6, Lemma~3.3, the observation immediately before Corollary~3.4 and Proposition~3.5]{KM} give the two cuspidal pairs of central defect with relative Weyl groups of types $\mathsf{B}_2$ and $\mathsf{A}_1\mathsf{A}_1$. The retraction and the description of the ordinary characters as twists in Section~\ref{ff:regular} apply since the derived Levi subgroup is of type $\mathsf{B}_2$. Thus Section~\ref{ff:transfer} applies. For both signs, the canonical character extends to its inertia group by AHL~\cite[Theorem~7.1(b)]{ar210304597}. Its hypothesis on weights holds by the counts $5,4$ in \cite[Tables~2 and~5]{ar210304597}. The same Levi retraction works, so~\eqref{ff:local} gives the local algebras.

For each of the two groups $E$ its faithful action on $C_m^2$ is unique up to change of basis and automorphism of $E$. Reduction modulo $p$ is still faithful since the kernel is a $p$-group. For the Klein four-group take the two independent sign characters. For $D_8$ the rotation has square $-1$ on the plane by faithfulness and irreducibility on reduction. It interchanges the two lines of the inverting involution. The sign projections lift over $\mathbb{Z}/m$ since $2$ is a unit.

Suppose that $\epsilon=-1$ and choose $Q$ as above. Use the same model of the root system separately for the
dual group, so that its cocharacter lattice is the even-sum lattice in $\mathbb{Z}^4$. The representatives $(1,0,0,0)$ and
$(1/2,1/2,0,0)$ modulo this lattice are fixed by the
$r$-power map. The roots taking integral values on the first
representative are the $24$ long roots and the $8$ coordinate
roots. On the second there are $8$ long roots, the $4$ coordinate
roots on the last plane and the $8$ roots of the form $(\pm e_1\pm e_2\pm e_3\pm e_4)/2$ with opposite
first two signs. These are the split centralisers of types
$\mathsf{B}_4,\mathsf{C}_3\mathsf{A}_1$, respectively.

At $q$ and $Q$ use Lemma~\ref{ff:invol}, which applies also
at $3$. Between the unipotent series of the two adjoint groups
of the same type use Lemma~\ref{ta:change}. In types $\mathsf{C}_4$
and $\mathsf{B}_3\mathsf{A}_1$ the longest element acts by $-1$, so both groups
are split. Take $n$ sufficiently large for both applications.
The composite intertwines the $r$-power maps.
In each involution series over each field the two positive
defect orders are $m^2,m^4$ for $p>3$ and $m^2,3m^4$ for
$p=3$, by AHL~\cite[Tables~2 and~5]{ar210304597}. Thus the largest elementary
divisor of the Cartan matrix distinguishes the desired block
at each end. The case of this block at $Q$ was treated above.
The local algebras are Morita equivalent by~\eqref{ff:local}
and the two actions on the plane calculated above. At $3$
the last argument of Section~\ref{ff:transfer} proves invariance
of the resulting complex at $q$.

For $p>3$ check the local actions explicitly. Use the
Frobenius endomorphisms $\operatorname{Int}(\dot w_0)F_q$
and $F_Q$ on the chosen torus and Levi subgroup. The
representative $\dot w_0$ in AHL~\cite[Lemma~4.4]{ar210304597} is defined over
the prime field. Thus $F_r$ commutes with both endomorphisms
and acts by $r$ on $D$ in both coordinates. Under Lang's
isomorphism for the first group it differs from the ordinary
field automorphism by rational conjugation, as above.

Choose maximal pairs in the two groups and check
invariance of the extensions directly. Compare
AHL~\cite[Propositions~8.10 and~8.13]{ar210304597}.
Impose $\operatorname{Int}(\dot w_0)F_q$ directly at $q$.
Indeed, the $a$th power of $\operatorname{Int}(\dot w_0)F_r$
would give $F_q$ for even $a$, since $\dot w_0$ has order $2$.
Write $F$ for either Frobenius and $\mathbf{T}$ for the standard
maximal torus. In the dual coordinates above, the two middle
nodes again define $\mathbf{L}^*$. The roots of $\mathbf{L}^*$
take value $1$ on both involutions $s$ above, and the dual
Frobenius on the torus acts by $-q$ or $Q$. Thus
$s\in\Zent(\mathbf{L}^*)^{F^*}$. Its geometric class determines
a unique rational class in $(\mathbf{G}^*)^{F^*}$ by
connectedness of its centraliser. Transport to the split model
therefore gives the required rational class.

Let $\lambda$ be the unipotent character of $L$ inflated from
the character of defect $0$ of $Y$ used above, for the field
in question. It is $F_r$-invariant by uniqueness of the degree
among the unipotent characters. Its restriction to $\mathbf{H}^F$
is irreducible by~\cite[Proposition~2.3.15(b)]{GM20}. The
linear character $\widehat s$ of $L$ corresponding to $s$ has
order $2$ and is trivial on the perfect group $\mathbf{H}^F$.
It is fixed by $F_r$, which acts by the $r$-power map on
$L/\mathbf{H}^F=(\mathbf{L}/\mathbf{H})^F$. By
\cite[Proposition~8.26]{CE04}, $\theta=\widehat s\lambda$
belongs to the series of $s$. Twisting by $\widehat s$ preserves
the defect group $D$ and triviality on $D$. Thus $\theta$ is
the canonical character of a block $f$ of $L$ of defect $D$.

The Brauer homomorphism at $D$ sends the modular series
idempotent of $s$ in $\mathbf{G}^F$ to a sum containing
the series idempotent of $s$ in $L$, by Bonnaf\'e, Dat and
Rouquier~\cite[Proposition~4.11 and Theorem~4.14]{ar151104714}.
Indeed the torus and character defining the local series can
be used unchanged in $\mathbf{G}^F$, since
$\Cent_{\mathbf{G}}(D)=\mathbf{L}$ has full rank. Hence $(D,f)$
belongs to a block in the required series. It is maximal.
Otherwise it lies below a pair on a $p$-group $R$ properly
containing $D$. Then $R_0=\Norm_R(D)>D$ lies in $L$ since
$|N/L|=8$. The intermediate Brauer pair on $R_0$ gives
$\Br_{R_0}^{L}(f)\ne0$, contrary to the defect of $f$.
Uniqueness of the block of defect order $m^2$ in the series
and conjugacy of maximal pairs therefore allow this choice at
both $q$ and $Q$. In particular $F_r$ stabilises the pair and
acts trivially on $E$ by faithfulness of the action on $D$.

Each coset in $E\le N/L$ is represented on the first plane by
a signed permutation $w$ fixing the second plane pointwise.
Lift $w$ to a product $n_w$ of the standard representatives of
the simple reflections. Each factor is fixed by $F_r$ and
commutes with the particular $\dot w_0$ by
AHL~\cite[Lemma~4.4]{ar210304597}. By the Chevalley relations
$n_w$ multiplies the parameters of the root subgroups for
$\pm\alpha_i$ by a sign $\eta_i$ for $i=2,3$. The signs for
opposite roots agree since $w$ fixes their coroots. As the
simple roots form a basis, there exists $t\in\mathbf{T}[2]$ with
\[
 \alpha_1(t)=\alpha_4(t)=1,\qquad
 \alpha_2(t)=\eta_2,\quad \alpha_3(t)=\eta_3 .
\]
Both $F_r$ and conjugation by $\dot w_0$ fix $t$, the latter
acting by inversion. Thus $tn_w$ is rational in both models,
is fixed by $F_r$ and centralises $\mathbf{H}$, which is
generated by the four indicated root subgroups. It belongs to
the given coset since it induces $w$ on $D$.

In any extension of $\theta$ to $I$ these representatives
act by scalars since the restriction to $\mathbf{H}^F$ is
irreducible. Hence an intertwiner for $\theta$ and its
$F_r$-twist intertwines the extension with its twist on all
of $I$. Thus the two Morita equivalences in~\eqref{ff:local}
intertwine the field actions up to inner automorphisms.
Composing with the inverse local equivalence proves the assertion.

\subsection{Reduction to a Levi subgroup}\label{ff:levi}\label{gr:14.8}
The following argument specifies how to choose the equivalences for the Levi subgroups and their normalisers compatibly with automorphisms.

\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $s$ be the semisimple $p'$-element defining the series, $\mathbf{J}^*=\Cent_{\mathbf{G}^*}(s)$ and $\mathbf{M}^*=\Cent_{\mathbf{G}^*}(\Zent^\circ(\mathbf{J}^*))$. In this paragraph $\mathbf{G}$ is simple of type $\mathsf{F}_4$, so that $\mathbf{J}^*$ is connected. Write $M=\mathbf{M}^F$ for the corresponding rational Levi subgroup. Since $\mathbf{J}^*\le\mathbf{M}^*$, Bonnaf\'e, Dat and Rouquier~\cite[Theorem~7.7]{ar151104714} give a splendid Rickard complex $C$ for $b$ and the corresponding block of $M$. Choose a maximal Brauer pair for $C$ as in Breland and Miller~\cite[Theorem~1.1]{ar231210258} (numbering of arXiv:2312.10258v2). Its subgroup is the graph of an isomorphism from a defect group in $M$ to one in $G$. The Brauer construction at this graph, multiplied by the corresponding block idempotents on the two sides, already carries the action of their simultaneous stabiliser preserving the graph. Induction to the product of the two inertia groups and the Morita equivalences given by these idempotents give a splendid Rickard equivalence of the normaliser blocks by~\cite[Theorem~1.2]{ar231210258}. An automorphism preserving $C$ up to homotopy takes a maximal Brauer pair for $C$ to another such pair, conjugate under $G\times M$ by~\cite[Theorem~1.1(b)]{ar231210258}. After this conjugation the Brauer construction, induction and idempotent summands commute with the automorphism. The choices of conjugating elements differ by elements of the corresponding normalisers and give isomorphic twists. In particular the equivalence for $M$ can be composed with the first complex and the inverse of its localisation.

It remains to prove the required invariance of $C$ up to homotopy. Let $c=F/q$ on the real cocharacter space of the connected centre of $\mathbf{M}$. Take the nonzero spaces $\ker(c+c^{-1}-2\cos\theta)$ in increasing order of $\theta$ for $0\le\theta\le\pi$. In each such space choose a vector on which every root nonzero on the space has nonzero value. The lexicographic signs are realised by a linear combination of these vectors with successive coefficients $1,t,t^2,\ldots$ for sufficiently small $t>0$. Let $U$ be the algebraic unipotent radical of the parabolic defined by this linear combination. For each $p$-subgroup $Q\le M$ the Deligne--Lusztig variety for $\Cent_{\mathbf{G}}(Q)$ and $\Cent_U(Q)$ has dimension
\[
 \dim\Cent_U(Q)-\dim(\Cent_U(Q)\cap F(\Cent_U(Q)))
 =\sum_O \operatorname{mult}(O)|O|\,\theta_O/(2\pi).
\]
Here $O$ runs over the orbits of the nonzero weights, $\operatorname{mult}(O)$ denotes the common multiplicity in the orbit and $\theta_O$ is the angle for the first space on which a weight in $O$ is nonzero. Indeed the nonzero weights of the connected centre on the Lie algebra of $\Cent^\circ_{\mathbf{G}}(Q)$ form orbits $O$ for the finite part of Frobenius. The fixed subgroup of $Q$ is smooth since $|Q|$ is prime to $r$. The left side therefore counts positive weights with negative predecessor, with multiplicities. On the first space on which the weight is nonzero the signs around the orbit are those of $\cos(j\theta_O+\beta)$ for some real $\beta$, with no zero terms. Since $|O|\theta_O$ is a multiple of $2\pi$ and $0\le\theta_O\le\pi$, there is one change from negative to positive per full turn. This gives $|O|\theta_O/(2\pi)$ changes, including the cases $0,\pi$. The resulting degrees are independent of the generic choices. An isogeny commuting with $F$ carries the chosen chamber to one of the same kind, since it induces an isomorphism on rational cocharacter spaces and preserves the sides of the root hyperplanes. This applies also to a purely inseparable isogeny. The latter assertion uses dimensions under the universal homeomorphism, without differentiating the isogeny.

The cohomology bimodule in degree $\dim Y_U$ is independent of the parabolic subgroup by Bonnaf\'e, Dat and Rouquier~\cite[Corollary~6.5, Remark~6.7 and Theorem~7.2]{ar151104714}. At each diagonal subgroup $\Delta Q$ the nonzero local complexes have cohomology concentrated in the corresponding local dimension, as in the proof of~\cite[Corollary~3.4]{ar201004468}. For the two choices of parabolic these dimensions agree for every $Q$, including $Q=1$. By~\cite[Corollary~3.8]{ar151104714} the vertices of the terms of the reduced complexes lie up to conjugacy in $\Delta M$. Thus Lemma~\ref{ja:degrees} gives a homotopy equivalence without a shift, as in~\cite[Corollary~3.4]{ar201004468}. An automorphism stabilising the block preserves the rational conjugacy class of $s$ by AHL~\cite[Proposition~5.13]{ar210304597}, and hence that of $(s,\mathbf{M}^*)$. After rational conjugation it preserves $\mathbf{M}$ and its series idempotent, as in the proof of~\cite[Proposition~4.8]{ar201004468}.
Indeed, first make the automorphism preserve $\mathbf{M}$ by
\cite[Corollary~2.13]{ar201004468} and take the dual map preserving $\mathbf{M}^*$ with dual restriction. The new label of the series of $M$ is still rationally conjugate to $s$ in the dual group, by the discussion following \cite[Lemma~2.23]{ar201004468}. Any such conjugating element normalises $\mathbf{M}^*$ by its definition from the centraliser of the label. The corresponding element of the rational relative Weyl group has a representative in $G$ normalising $\mathbf{M}$, by connectedness of $\mathbf{M}$ and Lang's theorem. Thus a further conjugation takes the new series back to the original series of $M$. By~\cite[Lemma~2.23]{ar201004468} twisting both actions on the complex gives the complex for the image parabolic subgroup up to homotopy. The preceding comparison therefore proves invariance. The stabiliser in $G$ of the Levi subgroup and its series idempotent is $M$ by the centraliser inclusion and~\cite[(7.1)]{ar151104714}. It therefore suffices to use the induced automorphism on $M$ up to inner automorphisms. If $\mathbf{J}^*=\mathbf{M}^*$, the twist by the linear character corresponding to the central element $s$ reduces to the unipotent case by~\cite[Example~7.9]{ar151104714}. The twist commutes with the automorphism stabilising $s$, and locally is given by restriction.

\item For an equivariant central isogeny with rational kernel and cokernel of $p'$-order use the correspondence between unipotent blocks. By Geck and Malle \cite[Proposition~2.3.15(b)]{GM20}, composition with the isogeny gives a bijection on ordinary unipotent characters. The rational kernel acts trivially on every unipotent block, since its idempotent for the trivial character is central and the block contains a unipotent character. If the image is $I_0\le H$ and $c$ is a unipotent block of $H$, the linear characters of $H/I_0$ have trivial stabiliser at $c$, since a nontrivial character corresponds to a nonidentity central semisimple $p'$-element in the dual group. Indeed $H/I_0$ is abelian by the fixed point sequence and every unipotent element lies in $I_0$. Apply Geck and Malle \cite[Propositions~2.5.20--2.5.21]{GM20} and the disjointness theorem of Brou\'e--Michel \cite[Theorem~9.12(i)]{CE04}. For the orbit sum $c_*$, projection gives an isomorphism
\[
 kI_0c_*=(kHc_*)^{\widehat{H/I_0}}\longrightarrow kHc
\]
by simple transitivity on factors. Thus $c_*$ is a block of $I_0$. The corresponding bimodules are block summands of the permutation bimodules $kH$ for $I_0\times H$ and $kI_0$ for the group mapping onto $I_0$ and $I_0$ itself. The stabilisers have Sylow $p$-subgroups that are graphs of isomorphisms, since the kernel has order prime to $p$. These equivalences are invariant under the automorphisms preserving the isogeny and the blocks. Localise as in \textup{(i)} whenever an equivalence between the normaliser blocks is required.

\item In the adjoint group, a Frobenius orbit of $j$ simple
factors gives one finite group over the field of order $u=q^j$ with
diagram automorphism $\delta$. In the cases below
$u\equiv\epsilon\pmod p$ with $\epsilon=\pm1$. Set
$m_0=(u-\epsilon)_p$. For the principal block take the torus
of $w=1$ for $\epsilon=1$ and of $w=w_0$ for $\epsilon=-1$.
It remains to verify the hypotheses of Lemma~\ref{ff:toruslemma}.

In types $\mathsf{B}_i,\mathsf{C}_i$, $i\le4$ and $p\ge5$. Each
$u^{2t}-1$, $1\le t\le i$, has $p$-part $m_0$.
Since $w\delta=\epsilon$ on the lattice, the $p$-part of
the torus has order $m_0^i$ and contains all coordinate lines
modulo $p$. No root vanishes on it and its pointwise stabiliser
in the signed permutation group is trivial.

In type $\mathsf{A}_{n-1}$, $n\le4$. Write $\eta=1$ for the
split group and $\eta=-1$ for the unitary group. For $p\ge5$
the factors $u^t-\eta^t$, $2\le t\le n$, have $p$-part $m_0$
for all $t$ if $\epsilon=\eta$, and only for even $t$ otherwise,
the remaining factors being prime to $p$. In the second case
this also holds for $n=4$ at $p=3$. For $n=2$ at $3$ the single factor $u^2-1$ has $p$-part $m_0$. These are all the cases
required. One may use the lattice of vectors with coordinate sum
$0$ since $p\nmid n$. The longest element reverses the
coordinates and the nontrivial diagram automorphism is $-w_0$.
Thus for $\epsilon=\eta$ the torus contains all the $m_0$-torsion.
Otherwise its $p$-part consists of $\lfloor n/2\rfloor$
independent pairs of opposite coordinates, with the middle
coordinate equal to $0$ for odd $n$. The coordinate characters are distinct
in both cases. Hence no root vanishes and no nonidentity
permutation fixes this subgroup pointwise.

In each case the order formula proves that the $p$-part of the
torus is Sylow. Its algebraic centraliser is the torus by the
root and stabiliser calculations. The trivial character of the torus
gives a maximal Brauer pair for the principal block, and the quotient of its
normaliser by the torus has order prime to $p$ by the Sylow
property.

For $w=1$ and $w=w_0$ apply Lemma~\ref{ff:toruslemma}\textup{(i)}. Use the identity on a central torus. For an orbit of length $j$ of rational factors under $\alpha$, choose a two-sided tilting complex on the first factor invariant under $\alpha^j$. A rational factor is the group of fixed points of a power of Frobenius on one simple component. Follow $\alpha^j$ by a power of Frobenius taking the image of this component back to it. This gives a commuting isogeny which induces the action of $\alpha^j$ on the rational factor. Now take the tensor product of the successive images of the complex under $1,\alpha,\ldots,\alpha^{j-1}$. The symmetry is the usual signed symmetry of complexes.
\end{enumerate}

\subsection{Other series when \texorpdfstring{$p\ge5$ divides $q+1$}{p at least 5 divides q+1}}\label{ff:quadratic}\label{gr:14.9}
Let $p\ge5$ divide $q+1$ and let $m=(q+1)_p$. The preceding arguments cover all blocks of full defect and the remaining blocks in the unipotent and involution series. By Section~\ref{ff:inputs}, if $l(b)=1$ then $E=1$ and Theorem~\ref{hf:main} applies. Thus it suffices to assume $l(b)>1$. Let $s$ and $\mathbf{J}^*$ be as in Section~\ref{ff:levi}\textup{(i)}. In type~$20$ the dual centraliser is a torus by AHL~\cite[\S4.9]{ar210304597}. The equivalence in Section~\ref{ff:levi}\textup{(i)} then gives $l(b)=1$, excluding this type.

Suppose that $q$ is odd and $|D|<|\mathbf{J}^{*F}|_p$. By AHL~\cite[\S8.7 and Tables~2--19]{ar210304597} only types $6,10,11$ remain. Here $D=C_m^2$, $E=C_2$, and by \cite[Tables~6, 10 and~11]{ar210304597} the connected centre of the minimal Levi subgroup contributes a subgroup of order $m$ in $D$. Indeed $\Zent^\circ(\mathbf{J}^*)=\Zent^\circ(\mathbf{M}^*)$ is a one-dimensional torus. The tables give $|\Zent(\mathbf{J}^*)^F|=q+1,q+1,2(q+1)$, respectively. The component group of the centre has order prime to $p$, since the centre of the simply connected covering group of the derived group has order dividing $4$. The torus therefore has $q+1$ rational points, since $p\nmid q-1$. The dual central torus has the same order on rational points and its $p$-part belongs to every defect group of the Levi block. The fusion systems correspond by AHL~\cite[p.~18, proof of Theorem~3.9(b)]{ar210304597} or by~\cite[Theorem~1.1(d)]{ar231210258}. Consequently $E$ fixes an element of order $m$ in $D$. This element spans a direct summand, and averaging a retraction over $E$ gives an invariant complement. Hence $[D,E]$ is cyclic and Theorem~\ref{hf:main} applies.

Consider the remaining blocks for odd $q$. They have $|D|=|\mathbf{J}^{*F}|_p$ by AHL~\cite[\S8.7]{ar210304597}. Since
$p\nmid q^2+1$, the field automorphisms stabilising the
block are precisely those stabilising the rational class
of $s$, by AHL~\cite[\S8.1]{ar210304597}. Take $\sigma=F_r^i$ with $i$ the least positive
exponent stabilising the class, so that $\sigma$ generates this stabiliser
in the group of field automorphisms. Replace $s$ by a rational
conjugate fixed by $\sigma$ using AHL~\cite[Lemma~5.12 and Proposition~5.13]{ar210304597}.
This keeps $\sigma$ a power of the pinned field endomorphism.
Choose a $\sigma$-stable Borel pair in $\mathbf{J}^*$ by Lang's
theorem. Its maximal torus contains $s$ and the pair is also
$F$-stable, since $i\mid a$. Take coordinates sending this torus
to the reference torus and the positive system of $\mathbf{J}^*$
to the one induced from the reference positive system. Write
$t$ for the image of $s$. In these coordinates $\sigma$ acts on
the dual torus by $w F_r^i$ for some $w\in W$. Thus
$w(t^{r^i})=t$ and $w$ preserves the positive subsystem.
In the notation of Lemma~\ref{geo:jordan} with $t$ as the base
point of the orbit, $\sigma\cdot t=t^{1/r^i}=w(t)$ and
$u_\sigma=w^{-1}$. This is the dual action on the based root
datum, since the action on characters is by pullback. The same
holds for the appropriate power giving $F$. Hence the lemma
gives a two-sided tilting complex invariant under the simultaneous
action of $\sigma$ and the corresponding pinned endomorphism of
the group dual to $\mathbf{J}^*$.

The group $\mathbf{H}$ dual to $\mathbf{J}^*$ has simple
components of types $\mathsf{A}_i$ with $i\le3$, or $\mathsf{B}_i,\mathsf{C}_i$ with
$i\le4$. The dual order formula gives
$|\mathbf{H}^F|_p=|\mathbf{J}^{*F}|_p$. In each of the rational
series under consideration the block of this defect order is
unique. Indeed by AHL~\cite[\S8.7 and Tables~2--19]{ar210304597}
equality of these orders is equivalent to the entry $1$ in
column~5 of those tables. In a fixed rational
series the other noncyclic entries for $p\ge5$ have defect
order $m^2$ against $m^4$ for the entry $1$
(types $2,5,6,10,11,15$). A cyclic subgroup has order at most
$m$ by Section~\ref{ff:regular}. The largest elementary
divisor of the Cartan matrix is preserved by the equivalence.
Consequently the principal block of $\mathbf{H}^F$ corresponds
to the desired block. Apply
Section~\ref{ff:levi}\textup{(ii),(iii)} to its principal
factors and central torus.

Compare the actions on the defect groups and on the inertial quotients, including the possible permutations in types $12,16$. In the second case considered in AHL~\cite[pp.~85--87, proof of Proposition~8.10, (i)--(v) and the two diagrams]{ar210304597}, use the dual tori $\mathbf{S},\mathbf{S}^\dagger$ and operators $\omega,\omega^\dagger$. By~\cite[\S4.12]{ar210304597} they are dual for both Frobenius and the composite of the field automorphism with inner conjugation. One has $\mathbf{S}^\dagger\subset\mathbf{J}^*$, $D=(\mathbf{S}^F)_p$ and, by the application there of \cite[Proposition~3.16(a)]{ar210304597},
\[
 E=W_{\mathbf{J}^*}(\mathbf{S}^\dagger)^F
\]
as groups acting on $D$ in these dual coordinates. Indeed the homomorphism in~\cite[p.~87]{ar210304597} takes values in the relative Weyl group of $\Cent_{\mathbf{G}}(D)$. Elements of the Weyl group of this centraliser act trivially on $D$. The torus in $\mathbf{H}$ dual to $\mathbf{S}^\dagger$ has the same cocharacter lattice as $\mathbf{S}$, with both operators and the indicated action of $E$. Its rational $p$-part has order $|D|=|\mathbf{H}^F|_p$. By Sylow conjugacy it is conjugate to the subgroup obtained from Section~\ref{ff:levi}\textup{(ii),(iii)}. The isogenies there have degree prime to $p$ since the component types have fundamental groups of orders dividing $2,3$ or $4$. Thus the algebraic centraliser is the torus. Indeed a commutator with a lift of a $p$-element that belongs to the central kernel has $p$-power order, hence is trivial. The rational Weyl group acting on this Sylow subgroup is therefore exactly the inertial quotient for the principal block.

Recall that $\sigma$ fixes the chosen representative $s$.
The dual operator $\omega^\dagger$ differs from $\sigma$ by
conjugation by an element of $\mathbf{J}^{*F}$. Indeed
$\omega^\dagger\sigma^{-1}$ on geometric points is inner by the
formula in AHL~\cite[p.~85, proof of Proposition~8.10, (ii)]{ar210304597}. It fixes $s$ and
commutes with $F$. Thus its conjugating element centralises $s$ and
is $F$-fixed, since the group of type $\mathsf{F}_4$ has trivial centre.
The same argument in $\mathbf{G}$ shows that $\omega$ differs
from $\sigma$ by rational inner conjugation.

Let $F_0,\sigma_0$ denote the commuting endomorphisms of $\mathbf{H}$ dual to the actions of $F,\sigma$ on $\mathbf{J}^*$, using the pinning of Lemma~\ref{geo:jordan}. Use coordinates in which the torus dual to $\mathbf{S}^\dagger$ is the reference torus. In these coordinates the Frobenius has the form $\operatorname{Int}(\dot t)F_0$ for a torus normaliser element $\dot t$. Since the change from $\sigma$ to $\omega^\dagger$ on $\mathbf{J}^*$ is inner, the required map of lattices differs from that of $\sigma_0$ by a Weyl element of $\mathbf{H}$. Choose a representative $v$ in the torus normaliser and consider $\operatorname{Int}(v)\sigma_0$. Then
\[
 v\sigma_0(\dot t)(\dot t F_0(v))^{-1}
\]
belongs to the torus by commutation on the lattice. If this element is $c$, choose $z$ in the torus with $z^{-1}\dot t F_0(z)\dot t^{-1}=c$ by Lang's theorem. Replacing $v$ by $zv$ makes the expression equal to~$1$. For $x^{-1}F_0(x)=\dot t$, the element $xv\sigma_0(x)^{-1}$ is now rational. The induced automorphism therefore differs from $\sigma_0$ by rational inner conjugation. In $G$ the centraliser of $D$ is the $2$-split Levi subgroup of AHL~\cite[\S5.1]{ar210304597}, of derived rank at most $2$, since the $(-q)$-eigenspace on the cocharacter space of $\mathbf{S}$ has dimension at least $2$. Its central isogeny has degree divisible only by $2$ and $3$. AHL~\cite[Proposition~8.13]{ar210304597} gives an $\omega$-invariant extension for the maximal pair, including in types $12,16$. Indeed that proposition uses the pair from \cite[Proposition~8.10]{ar210304597} for abelian defect, and the exceptions concern the action on all extensions. Use this extension in~\eqref{ff:local}. On the endoscopic side the canonical character of the local block is trivial. This compares the normalisers with the same simultaneous action.

For even $q$ the centralisers in types $6$--$20$ that occur are Levi subgroups by AHL~\cite[\S4.9]{ar210304597}. Indeed the exceptions $8,11,12,16$ require odd $q$. After Section~\ref{ff:levi}\textup{(i),(ii)} there are factors of type $\mathsf{A}_1,\mathsf{A}_2,\mathsf{B}_2,\mathsf{B}_3,\mathsf{C}_3$ and a central torus. For each rational factor over the field of order $Q=q^j$ the order $d$ of $Q$ modulo $p$ is $1$ or $2$. Since $p\ge5$, no $\Phi_{dp^i}$ with $i>0$ occurs in its order polynomial, by the factors $Q^{2a}-1$ and $Q^a-(\pm1)^a$ with $a\le3$. The orders of the Weyl groups of these factors and of the induced diagram automorphisms are prime to $p$, since their only prime divisors are $2$ and $3$. Thus by Brou\'e, Malle and Michel \cite[Theorem~5.24(1),(2)]{BMM93} and the core and cocore criteria of Geck--Malle \cite[Corollaries~4.6.5, 4.6.7 and~4.6.16]{GM20}, on each factor the nonprincipal unipotent blocks of positive defect have cyclic defect groups. Indeed, in types $\mathsf{B}$ and $\mathsf{C}$ of rank at most $3$ the nontrivial cuspidal datum has semisimple rank at least $2$, leaving a central torus of dimension at most $1$, and in type $\mathsf{A}_2$ the Sylow subgroup is cyclic if $Q\equiv-\eta\pmod p$, with $\eta$ as in Section~\ref{ff:levi}\textup{(iii)}. For $Q\equiv\eta\pmod p$ all partitions of $3$ have the same $1$-core, so there is only the principal unipotent block. Use part~\ref{ff:small} of Section~\ref{ff:inputs} for factors of cyclic defect and Section~\ref{ff:levi}\textup{(iii)} for principal factors. A factor of defect $0$ has its matrix equivalence. If the automorphism interchanges root lengths, use the induced permutation of factors or, in type $\mathsf{B}_2$, the pinned exceptional isogeny, which preserves the lift of the longest element.

For even $q$ there remains the element of order $3$ of type~$4$. If $q\equiv-1\pmod3$ the block of noncyclic defect has full defect by AHL~\cite[Table~4]{ar210304597}. Suppose then that $q\equiv1\pmod3$. The endoscopic group has split type $\mathsf{A}_2\widetilde {\mathsf{A}}_2$. After passage to the adjoint product only the product of the principal blocks in the unipotent series has defect order $m^2$. Indeed each factor has cyclic Sylow $p$-subgroups of order $m$, and among the three partitions of $3$ only $(2,1)$ is a $2$-core. The corresponding character has degree $q(q+1)$ and defect $0$. The equivalence for this series is invariant for $\tau$ by \cite[Theorems~5.9.1, 5.10.1 and~5.12.5]{ar250104113}, since $\tau$ has purely inseparable kernel, preserves the standard Borel pair and commutes with $F$. As before the largest elementary divisor of the Cartan matrix distinguishes the block.

Choose $s$ in the split dual torus. On the corresponding tame character of the common torus the direct image by $\tau$ acts by precomposition with the inverse of the induced map on tame inertia. Write $\tau\cdot s$ for this character. It belongs to the orbit of $s$. Indeed the exceptional isogeny interchanges long and short roots, with factors $1$ or $2$ on coroots. Both factors are units modulo $3$. Hence the new subsystem again has type $\mathsf{A}_2\widetilde {\mathsf{A}}_2$, and the two subsystems are Weyl conjugate by the description below. The centraliser of type~$4$ has centre of order $3$ and $w_0=-1$ interchanges the two nonidentity elements. Choose $v$ in the Weyl group carrying $\tau\cdot s$ and its positive subsystem back to $s$ and its positive subsystem. Such $v$ is unique since the stabiliser of $s$ is the Weyl group of its subsystem. Write $a_0=\operatorname{Int}(\dot v)\tau$. On the endoscopic group the resulting operator has the same torus map. Indeed the change of character uses the representative of $v$ preserving the positive systems in the construction of \cite[\S\S2.4--2.5]{ar250104113}. After the central isogeny of degree $3$ to the adjoint product any rescaling of the simple root homomorphisms is conjugation by a rational torus element, since the simple roots are a character basis.

Let $h$ be the product of the reflections in the two highest roots of this subsystem. After changing coordinates by the Weyl group, one may take the simple roots of the two factors to be $e_1-e_3,e_3-e_2$ and $(e_4+e_1+e_2+e_3)/2,(e_4-e_1-e_2-e_3)/2$, respectively. Indeed signed permutations take the long $\mathsf{A}_2$ to the differences of the first three coordinate vectors, and the six short roots perpendicular to this $\mathsf{A}_2$ form the second factor. Conjugating within the two factors gives the indicated bases. They give highest roots $e_1-e_2,e_4$. The two factors are exchanged and $a_0$ fixes the representative $\dot h$ obtained from the standard representatives of the simple reflections. In characteristic $2$ these representatives satisfy the Coxeter relations. For the Frobenius $\operatorname{Int}(\dot h)F$, $D$ comes from the two lines spanned by the highest coroots. Indeed $h$ acts by $-1$ on those lines and by $1$ on their orthogonal complement, and the coroot lattice of the subsystem has index $3$ in the cocharacter lattice. Thus the rational $p$-part of the torus is the product of the subgroups of order $m$ on the two lines. The square of $a_0$ is $F_2$ composed with a Weyl element preserving the base of the subsystem and fixing both highest coroots. Thus in generators $z,a_0(z)$ the matrix on $D$ and the action on $E$ are
\[
 \begin{pmatrix}0&2\\1&0\end{pmatrix},\qquad
 E=C_2\times C_2,\quad (x,y)\longmapsto(y,x).
\]
Under the isomorphism from the fixed points to the split group
given by Lang's theorem the induced automorphism differs from
$a_0$ by rational conjugation since $a_0(\dot h)=\dot h$.
The two split adjoint factors of type $\mathsf{A}_2$ have cyclic Sylow
$p$-subgroups normalised by elements acting by inversion. On
lifting each subgroup to a Sylow $p$-subgroup of $\mathrm{SL}_3(q)$,
the three weights of the natural module restrict to distinct characters.
Set $\beta=a_0^{a_p}$, where
$a_p$ is the $p$-part of $a$. Its class on $G$ generates the
Hall $p'$-subgroup of $\langle\tau\rangle$ modulo inner
automorphisms. Since $a_p$ is odd, $\beta$ still interchanges
the factors. On either adjoint factor $a_0^2$ acts modulo
inner automorphisms by $F_2$ times a diagram automorphism of
order dividing $2$. The two commute and $F_2^a$ is trivial on
the split rational group. Thus the outer order of $\beta^2$
divides $2a/a_p$. By part~\ref{ff:small} of
Section~\ref{ff:inputs} choose an equivalence invariant under
$\beta^2$ on one factor and its image under $\beta$ on the
other. The actions on $D$ and $E$ are the corresponding
$a_p$-th powers of the two actions above.

In $G$ the roots perpendicular to both $e_1-e_2$ and $e_4$ are $\pm(e_1+e_2),\pm e_3$. No additional root vanishes modulo $p$ on the two coroots since $p\ge5$. The centraliser $\mathbf{L}=\Cent_{\mathbf{G}}(D)$ and those of the elements of $D$ are Levi subgroups by Cabanes and Enguehard \cite[Proposition~3.1]{CE99}, since $p$ is good and the component groups have order dividing $1152$. The dual Levi subgroup has simply connected derived group, so the centraliser of $s$ in it is connected. It is a torus since on each $\mathsf{A}_2$ the line spanned by the highest coroot is regular. Here the dual torus has the same two reflections in its Frobenius action, and the three coordinate characters on each line are distinct. Thus Bonnaf\'e, Dat and Rouquier~\cite[Theorem~7.7]{ar151104714} give a unique block $f$ of $L$ in this series, with defect group $D$. By \cite[Theorem~9.12(ii)]{CE04}, $f$ contains an ordinary irreducible character of the series of $s$. Thus the block of $G$ determined by $(D,f)$ lies in the modular series of $s$ by AHL~\cite[Lemma~3.10]{ar210304597}. Its defect groups contain a conjugate of $D$. By the comparison with the adjoint product above the only block of defect order at least $m^2$ in this series is $b$, of defect order $m^2$. Hence $(D,f)$ is a maximal $b$-Brauer pair, as in AHL~\cite[Lemma~8.6 and proof of Proposition~8.22]{ar210304597}.

The chosen lifts of the two reflections commute and have order $2$. They are rational for $\operatorname{Int}(\dot h)F$, act by the two independent inversions on $D$ and fix the series of $f$, since they belong to the Weyl group of the subsystem. Thus they give a complement to $L$ in $I$ by AHL~\cite[Table~4]{ar210304597}. They centralise the perpendicular root groups since the Chevalley signs are trivial in characteristic $2$. The product of the connected centre and the derived group of $\mathbf{L}$ has isogeny kernel of $2$-power order, hence trivial on geometric points in this characteristic. The product is therefore also direct on rational points. The lifts preserve the central character of the canonical character and act trivially on the derived group. The corresponding representation can thus be extended by letting both lifts act as the identity. This extension is invariant under $a_0$, which fixes the pair by the choice of $v$ and interchanges the lifts. Formula~\eqref{ff:local} now gives the required equivalence of normaliser blocks.

\subsection{The isolated series of elements of order \texorpdfstring{$4$ at $p=3$}{4 at p=3}}\label{gr:14.10}
\label{ff:foursub}

\begin{proposition}\label{ff:four}
Let $G=F_4(q)$ with $q\equiv5\pmod {12}$, let $p=3$ and let $b$ be the block of type $3$ with abelian defect group of rank $3$ in~\cite[Table~3]{ar210304597}. Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{proposition}
\begin{proof}
Let $A$ be an extension as in~\eqref{eq:brauercompat} and let $(D,f)$ be a maximal $b$-Brauer pair. Use the notation of Section~\ref{ff:transfer} and set $m=(q+1)_3$.

\emph{The maximal pair.}
By~\cite[Lemmas~6.7 and~6.14(b), Proposition~6.18 and
Tables~3, 25 and~26]{ar210304597}, $D$ has class $R_{16}$, $D=C_m^3$,
$|N/L|=48$ and $E=D_8\times C_2$. Here $L=\mathbf{L}^F$
for a rational Levi subgroup of semisimple rank $1$, with
$[\mathbf{L},\mathbf{L}]^F=\mathrm{SL}_2(q)$ and
$|\Zent(\mathbf{L})^F|=(q+1)^3$. The centre is connected since
the root defining this Levi subgroup is primitive. Its rational
structure on cocharacters is $-q$ times the identity. Indeed each
of the three eigenvalues of the finite-order part has absolute
value $1$, so equality in the bound $(q+1)^3$ for the order
forces each to be $-1$. In particular $D=\Zent(\mathbf{L})^F_3$.

Choose a rational Borel pair of $\mathbf{L}$ with torus
$\mathbf{T}$. Write $T=\mathbf{T}^F$. In a chamber making the
positive root $\alpha$ of the Levi subgroup simple, the Weyl group
element defining $\mathbf{T}$ is
\[
             w=w_0s=-s,\qquad s=s_\alpha .
\]
Indeed the normalised Frobenius fixes $\alpha$ and acts as $-1$
on its perpendicular space. Thus $|T|=(q+1)^3(q-1)$ and
$T_3=D$. In coordinates for the standard split torus use the Tits representative $\dot w$
and $z^{-1}F(z)=\dot w$, adjusting $z$ by a torus element
if necessary by Lang's theorem. Thus
$\mathbf{T}={}^z\mathbf{T}_0$.

In fact $\Cent_{\mathbf{G}}(D)=\mathbf{L}$. On the cocharacter
lattice modulo $3$, $D[3]$ is the reflection hyperplane of
$s$. Indeed $wF=-qs$ acts as $s$ modulo $3$, and $D=T_3$.
The invariant integral form with squared
coroot lengths $2$ and $4$ is nondegenerate modulo $3$, as
is the coroot line. An element of the Weyl group fixing this
hyperplane pointwise therefore agrees modulo $3$ with $1$
or $s$. The congruence kernel in $\mathrm{GL}_4(\mathbb{Z}_3)$
is torsion-free. Hence the pointwise stabiliser is $\langle s\rangle$.
This gives the asserted centraliser, since each additional root
would give a further reflection and every component has a
representative normalising $\mathbf{T}$.

Let $U_0$ be the rational unipotent radical of the chosen Borel
of $\mathbf{L}$. Here and for the other sign in
Section~\ref{ff:bad}, the block $f$ contains a character in
an ordinary series with $3'$-label by~\cite[Theorem~9.12(ii)]{CE04}.
This character is trivial on $D$. Indeed the characters of the tori
defining that series have $3'$-order and restrict to its central
character on $D$. Since $f$ has central defect $D$, this is its
canonical character. In the present case it is
\[
             \lambda=\operatorname{Ind}_{TU_0}^{L}\theta,
         \qquad \theta\in\operatorname{Irr}(T_{3'}),\quad
                  {}^s\theta\ne\theta ,
\]
inflating trivially on $D U_0$. Indeed the dual torus in
\cite[Lemma~6.14(b)]{ar210304597} for $R_{16}$ and $\epsilon=-1$ is of type
$M_{20,18}$. It has order $(q+1)^3(q-1)$, hence is split on
the factor of rank $1$. The character is in general position there.
Its restriction to $\alpha^\vee(\mathbb{F}_q^\times)$ is
nontrivial, since $s(t)t^{-1}=\alpha^\vee(\alpha(t)^{-1})$
for $t\in T$.

The retraction in Section~\ref{ff:transfer} gives $L=D\times K$,
since the central isogeny has kernel of order dividing $2$.
The kernel $K$ of the retraction is characteristic in $L$,
as the derived group is perfect and the retraction is projection
to the $3$-part of the abelianisation. The character $\lambda$
on $K$ has defect $0$ since $\lambda(1)=q+1$ and $|K|_3=m$.
Write $u$ for the average of $U_0$ and $i=u e_\theta$, where
$e_\theta$ is the character idempotent of $T_{3'}$.
Then $i\in kKf$ is primitive. Indeed $TU_0\cap K=T_{3'}U_0$
and $L=D\times K$. Thus the ordinary lift of $kKi$ has character
$\operatorname{Res}^{L}_{K}\lambda$ and its reduction is simple projective.

\emph{Vanishing.}
Let $\mathbf{V}$ be the unipotent radical of the parabolic subgroup of type $\{s\}$ in the chosen chamber, and let
\[
 Y=\{g\mathbf{V}:g^{-1}F(g)\in\mathbf{V} F(\mathbf{V})\},\qquad
 C=R\Gamma_c(Y,k)i .
\]
Use the complex of $3$-permutation modules with left $G$ and right $D$ actions.
As a left complex it is isomorphic to
$R\Gamma_c(Y(\dot w),k)e_\theta$ for the Borel cover. Indeed
the latter variety is $Y/U_0$ by transitivity
(Digne and Michel~\cite[Proposition~7.19(i)]{ar11104863}, with
$J=\varnothing$ and $v=1$), since the cover for the rational Borel of
$\mathbf{L}$ is $L/U_0$. The quotient is free and $|U_0|=q$
is a unit, so taking this quotient amounts to applying $u$.

Use the proof of Lemma~\ref{sm:ordorth} for this summand.
Write $A_w$ for the shifted extension by zero of its local system
on the $w$-stratum. The first claim is that $L_{\dot s^{-1}}^* A_w$
is a shifted extension by zero from the longest stratum,
with shift $\ell(w_0)$. For this calculation work on
$\mathbf{U}\backslash\mathbf{G}$, with $\mathbf{U}$ the unipotent
radical of the standard split Borel, and filter the local system
in the torus coordinate by its Kummer factors of rank $1$. On
the coroot $\alpha^\vee$ each factor is nontrivial. In fact
$wF$ acts there by the power $q$, so the fibre product of the
Lang torsor for $t\mapsto t\,wF(t)^{-1}$ with $\alpha^\vee$ is the pushout
of $v\mapsto v^{1-q}$ by
$\alpha^\vee:\mathbb{F}_q^\times\to\mathbf{T}_0^{wF}$.
Since $3\nmid q-1$, each factor restricts on this subgroup
by $\theta$ or its inverse, both nontrivial there.

Consequently the transforms for the simple reflection with ordinary direct image and with compact support agree on $A_w$.
In the calculation in rank $1$ of Lemma~\ref{sm:ordorth} the
determinant of the two column vectors is a local coordinate transverse to the locus of
coincident flags. In local coordinates given by
the initial flag and the difference of the two flag coordinates, the original complex is independent of the difference. The other factor is the nontrivial Kummer system in that variable.
Its extension by zero agrees with its derived direct image. This proves
the assertion for each factor and hence for the filtration.
As $\ell(sw)=1+\ell(w)$, the transform with compact support gives the
claimed shifted extension by zero.

After moving the right transform in~\eqref{sm:ordmackey}
by adjunction, a contribution requires $xw\le wx$, that is,
$xs\ge sx$ since $w_0$ is central and reverses Bruhat order
by multiplication. Suppose the inequality is strict.
Then $x=sy$ with $\ell(y)=\ell(x)-1$ and
$\ell(xs)=\ell(x)+1$. Choose a reduced lift
$\dot x=\dot s\dot y$. The derived Hom for this stratum becomes
\[
 \operatorname{RHom}(L_{\dot x}^! A_w,R_{F(\dot x)}^* A_w)
   \simeq
 \operatorname{RHom}
   (L_{\dot y}^! A_w,R_{F(\dot x)}^*L_{\dot s^{-1}}^* A_w).
\]
Here adjunction moves the first letter. The transforms on
the left and on the right with ordinary direct image commute
by taking right adjoints of the commuting transforms with compact
support. The support bounds in the proof of Lemma~\ref{sm:ordorth}
now require
\[
                  yw\le w_0x,\qquad\text{that is,}\qquad ys\ge sy .
\]
Since $xs=sys$ has length $\ell(y)+2$, both $ys$ and $sy$
have length $\ell(x)$. Hence $ys=sy$ and $xs=y=sx$, a contradiction.
When $xw=wx$, the two support bounds meet only on the
$xw$-stratum. The restrictions there have the same shift
$[\ell(xw)]$. The fibre of the first local system is a summand
of the regular representation of the finite quotient. Thus the
derived Hom is concentrated in degree $0$.
This proves the vanishing for $C$.

\emph{Dimension and fixed points.}
The rational Weyl group $\Norm_{\mathbf{G}}(\mathbf{T})^F/T$ is
$W_w=\Cent_W(s)$, of order $96$, since the reflections of
a fixed root length form a class of size $12$.
The rational normaliser of $\mathbf{T}$ normalises $D=T_3$.
The resulting map $W_w\to N/L$ is onto since
$N$ normalises $\mathbf{L}=\Cent_{\mathbf{G}}(D)$
and the maximal split tori of the derived group of $\mathbf{L}$ are
$L$-conjugate. Indeed $\mathbf{T}$ is the product of the connected
centre and such a torus. Its Weyl group in $\mathbf{L}$ is
$\langle s\rangle$, the kernel of this map.
The stabiliser of $f$ is the stabiliser of its canonical character.
By the scalar product formula for Deligne--Lusztig induction in
$L$, this means that a lift to $W_w$ sends $\theta$ to $\theta$ or
$ {}^s\theta$. Since $ {}^s\theta\ne\theta$, exactly one of the two
lifts fixes $\theta$. Thus $(W_w)_\theta\to E$ is an isomorphism.
As in Section~\ref{sm:apply}, the squared norm of
$\sum_{\nu\in\operatorname{Irr}(D)}R_T^G(\theta\nu)$ is
$|D||E|$ by the same formula in $G$. The vanishing just
proved and the lift with projective terms for the Borel cover
show that this is the dimension of the endomorphism algebra
of $C$ in the homotopy category of left modules.

For the Brauer construction use the parabolic cover $Y$ itself.
As in Section~\ref{sm:apply}, the terms on $G\times D$ are
summands of permutation modules on sets free on both sides, and
a point fixed by the graph of an injection $\varphi:D\to G$
has a representative $g$ with
$g^{-1}\varphi(d)g=d$ for all $d$. Thus
\[
                 g^{-1}F(g)\in\mathbf{L}\cap
                         \mathbf{V} F(\mathbf{V})=1 ,
\]
since $w=-s$ takes all positive roots other than $\alpha$ to
negative roots other than $-\alpha$. Thus the two radicals are
opposite and their product meets the common Levi subgroup only
in $1$ by uniqueness of the factors in the open cell. Only the
inclusion and its $G$-conjugates occur and the fixed set at
inclusion is $L$. Apply Rickard~\cite[Theorem~4.2]{Rick94} to
$G\times L$ before taking the right summand for $i$. The fixed
set gives the regular $(kL,kL)$-bimodule in degree $0$. Hence
taking the summand gives $kLi$ with its left $L$ and
right $D$ actions, as required.

\emph{Actions.}
For each coset in $N/L$ choose the lift $x\in W_w$ fixing
the root $\alpha$. It need not fix $\theta$. Let $y=x^{-1}w$.
Then $xy=yx=w$ and
\[
             \ell(y)=24-\ell(x^{-1}s)=23-\ell(x).
\]
Both products are reduced, and both factors preserve the
simple system $\{\alpha\}$. Thus they give complementary cyclic
shifts of the parabolic cover with the same Levi subgroup.
The Tits representatives have products $\dot w$ in both orders and
are rational for $\operatorname{Int}(\dot w)F$.
By Digne and Michel~\cite[Definition~7.21(ii) and Lemma~7.22]{ar11104863},
these shifts act on the full cover with right action twisted
by the corresponding Levi conjugations. Taking inverse cosets
if necessary gives every required action modulo $L$. As in
Section~\ref{sm:apply}, the complementary maps compose to
Frobenius, giving homotopy equivalences on the complexes of $3$-permutation modules.
Right translations by $L$ adjust the representatives.

The field automorphism $\sigma=F_r$ fixes $\dot w$ and
acts in the coordinates determined by $z$ by $\operatorname{Int}(z\sigma(z)^{-1})\sigma$,
where $z\sigma(z)^{-1}\in G$. This acts simultaneously on
the left group and on the right Levi subgroup, preserving $D$.
Since $q$ is odd, all automorphisms of $G$ are products of
field and inner automorphisms. To realise an element of
$\Norm_A(D,f)$, the remaining inner conjugation therefore comes
from $N$. Use the preceding right operation and left multiplication
by its representative. Compose on the full cover before taking
the summand obtained by multiplication by $i$. If the resulting
right automorphism fixes $f$, then it sends $i$ to a primitive
idempotent $i'$ of the same matrix algebra $kKf$. Choose a unit
$v$ of $kKf$ with $i'v=vi$. Right multiplication by $v$ commutes
with $D$ and gives an isomorphism from $R\Gamma_c(Y,k)i'$ to $C$.

This gives the $G$-linear right semilinear maps for $E$, and
also the simultaneous maps for $\Norm_A(D,f)$.
Lemma~\ref{sm:toruscompat} now gives the assertion.
\end{proof}

\subsection{The remaining blocks at \texorpdfstring{$3$}{3}}\label{ff:bad}\label{gr:14.11}
Let $\epsilon\in\{1,-1\}$ satisfy $3\mid q-\epsilon$, and set $m=(q-\epsilon)_3$ and $e=\operatorname{ord}_3(q)$. Use the tables and signs of~\cite[Proposition~6.18, Section~9.1 and Tables~1--19]{ar210304597}. In column~9 take the first radical subgroup for the block. The other weight subgroups need not be defect groups. The preceding arguments cover types $1,2,5$. The elements of type $4$ have order~$3$. For type $3$ and noncyclic abelian defect the isolated element has order~$4$. In this case $q\equiv5,7\pmod {12}$, $D=C_m^3$ and $E=D_8\times C_2$. For $\epsilon=1$ the centre of the rational Levi subgroup of semisimple rank $1$ has $3$-part $D$. Its block has central defect and the canonical character is of degree $q-1$ and comes from a character in general position of a nonsplit maximal torus by~\cite[Lemma~6.14(b) and Tables~25--26]{ar210304597}. This is cuspidal, so Section~\ref{ff:transfer} applies. For $\epsilon=-1$ use Proposition~\ref{ff:four}.

Type $20$ has trivial inertial quotient. For the other types use the minimal Levi subgroup of Section~\ref{ff:levi}. Write $Z=\Zent^\circ(\mathbf{M})^F_3$. For the corresponding block of $M$, the defect group contains $Z$ and the normaliser of the maximal pair centralises $Z$. Use the isomorphism of defect groups given by the equivalence of fusion systems in the proof of~\cite[Theorem~3.9(b)]{ar210304597} to view $Z$ as a subgroup of $D$. Then $Z\le\Cent_D(E)$. For $E=C_2$ and noncyclic abelian defect the result is the following list from~\cite[Tables~6--19 and~25]{ar210304597}.
\[
\begin{array}{ccl}
\toprule
\text{table}&\text{entries in AHL}&D\text{ and }Z\\
\midrule
6,10,11&\mathsf{B}_2,\zeta_e&D=C_m^2,\quad Z=C_m\\
13,17&\mathsf{A}_2^{-\epsilon},\quad q^2-1&D=C_m^2,\quad Z=C_m\\
16&A_1(q^2)&D=C_m^j,\quad Z=C_m^{j-1}\\
18,19&\mathsf{A}_1&D=Z\times C_m\\
\bottomrule
\end{array}
\]
In the second line the two eigenspaces on the cocharacter lattice of the centre are separated by the idempotents $(1\pm F/q)/2$ over $\mathbb{Z}_3$. In the last two lines the derived subgroup of the minimal Levi subgroup has type $\mathsf{B}_2$ or $\mathsf{A}_1$, with central isogeny of $2$-power degree. In the exceptional cases of~\cite[Corollary~6.19]{ar210304597} the centre contributes $Z=C_{3m}$ since $(q^3-\epsilon)_3=3m$. In the homocyclic cases the inclusion of $C_m^{j-1}$ in $C_m^j$ splits by Smith normal form. Thus $D/Z$ is cyclic in every case. Since $E$ is a $3'$-group, $[D,E]$ is a direct summand disjoint from $\Cent_D(E)$ and embeds in $D/Z$. Hence part~\ref{ff:small} of Section~\ref{ff:inputs} applies.

For the remaining blocks with noncyclic abelian defect and $E\ne1$, the minimal Levi subgroup can have a larger root system than the centraliser of the semisimple element. Specify this change to determine the induced automorphism. In types $8,11,12,16$ the derived groups of $\mathbf{M}$ have types $\mathsf{C}_3,\mathsf{B}_3,\mathsf{C}_3,\mathsf{B}_2$, respectively. Indeed, count the positive long and short roots in the spans of the roots numbered $\{1,2,48\},\{2,3,48\},\{2,4,48\},\{2,48\}$ in~\cite[Tables~I and~23]{ar210304597} for the dual group. The respective counts are $(6,3),(3,6),(6,3),(2,2)$.

In~\cite[Tables~7 and~9]{ar210304597} one has $\mathsf{A}_2^{-\epsilon}\mathsf{A}_1$ and the connected centre of order $q+\epsilon$. The two factors each have cyclic Sylow subgroups. Even if the central isogeny from the simply connected factors times the centre has kernel of order divisible by $3$, its $3$-part lies in the $\mathsf{A}_2$ scalars, with Frobenius acting as $-\epsilon q\equiv-1\pmod3$. Both rational kernel and cokernel have $3'$-order. In~\cite[Table~14]{ar210304597} there are two factors of rank $1$ and a central isogeny of $2$-power degree. Use Section~\ref{ff:levi} and the equivalences for principal blocks of cyclic defect, allowing the interchange of the factors.

Consider Table~15 and the case of two separate $A_1(q)$ factors in Table~16 of~\cite{ar210304597}. In the Levi subgroup of type $\mathsf{B}_2$ take the torus on whose cocharacter lattice in the derived subgroup Frobenius acts by $\epsilon q$. In the dual group one can take this torus inside $\Cent_{\mathbf{M}^*}(s)$, since each separate factor admits both signs on its coroot space. Let $\theta$ be the character of the $3'$-part of the corresponding torus of $M$ dual to $s$. Its Weyl group stabiliser has order $8$ in Table~15 and $4$ in Table~16, since $\Cent_{\mathbf{M}^*}(s)$ is connected. The equality $|\mathrm{Sp}_4(q)|_3=m^2=|\mathrm{SL}_2(q)|_3^2$ shows that the required block has full defect there. The centraliser in $\mathbf{M}$ of the $m$-torsion in the intersection of this maximal torus with $[\mathbf{M},\mathbf{M}]$ is the maximal torus itself. The Weyl group has order $8$. The torus is split on the derived subgroup for $\epsilon=1$ and corresponds to the longest element for $\epsilon=-1$. The centralisers in $\mathbf{M}$ of individual elements of $D$ are Levi subgroups, by the decomposition into paired eigenspaces on the symplectic module. Semisimple centralisers in $\mathbf{M}^*$ are connected since its derived subgroup is simply connected. Thus~\cite[Lemma~3.10]{ar210304597} applied in $M$ places the pair $(D,e_\theta)$ in the series of $s$. In each of Tables~15 and~16 there is a unique block with the given series and defect. Apply Lemma~\ref{ff:toruslemma}. In even characteristic the exceptional isogeny defined by the chosen simple root homomorphisms fixes the representative of the longest element. This also applies to the automorphisms induced by $G$ at $q=2$.

For the entries $1$ in column~5 of~\cite[Tables~11 and~12]{ar210304597}, with three separate $\mathsf{A}_1$ factors in Table~12, the defect is $C_m^{3+t}$, with $t=0,1$ according as the connected centre contributes $1,C_m$.
In the dual Levi subgroup take a maximal torus in the centraliser
of $s$ such that Frobenius acts by $\epsilon q$ on the span of
the coroots of the Levi subgroup.
Indeed the subsystems $\mathsf{C}_2\mathsf{A}_1$ and $\mathsf{A}_1^3$ have full semisimple
rank there, all factors are separate, and both Weyl groups contain
$-1$. On the cocharacter space of the connected centre Frobenius acts by $\epsilon q$ if
$t=1$ and $-\epsilon q$ if $t=0$. This line affects the order of
the torus but neither the action on roots nor the action on the
Weyl group. The character stabiliser is just the Weyl group of this subsystem, of order $16,8$ respectively, since the centraliser is connected and the action of Frobenius on the Weyl group is trivial. For the corresponding torus $\mathbf{T}$ of $\mathbf{M}$, $\Cent_{\mathbf{M}}(T_3)=\mathbf{T}$. Indeed $T_3$ contains all the $m$-torsion of the maximal torus $\mathbf{T}\cap[\mathbf{M},\mathbf{M}]$ of the derived subgroup, on which no root vanishes and no nonidentity signed permutation acts trivially, since the change from the coordinate lattice has index a power of $2$. By~\cite[Lemma~3.10]{ar210304597}, using the Levi subgroups described below, the pair $(T_3,e_\theta)$ for the character dual to $s$ gives a block in the required series. Its defect group has order at least $|T_3|=m^{3+t}$. By~\cite[Tables~11 and~12 and Theorem~3.9(a)]{ar210304597} there is a unique such block, of defect group order $m^{3+t}$, so the pair is maximal.

For each $Q\le D$ the algebraic centraliser in $\mathbf{M}$ is connected and is a Levi subgroup. Indeed on the symplectic or odd orthogonal module the nontrivial weight spaces pair with their inverses and the trivial weight space gives the remaining symplectic or special orthogonal factor. These factors form the Levi subgroup preserving the decomposition into paired weight spaces and the trivial weight space. The same holds under $2$-isogenies since a homomorphism from $Q$ to their kernels is trivial. Thus at every diagonal subgroup one has the split or opposition case on centraliser roots. Apply Lemma~\ref{ff:toruslemma} with stabiliser of order prime to $3$, although the Weyl group has order $48$. In odd characteristic the outer automorphisms of $G$ are field automorphisms. Up to inner conjugation any diagonal automorphism of the Levi subgroup may be represented in its adjoint torus.

Finally, for $\mathsf{A}_3^{-\epsilon}$ and $A_1(q^2)A_1(q)$ in~\cite[Tables~8 and~12]{ar210304597}, $D=C_m^{2+t}$ and $E=D_8,C_2^2$, respectively. Here $q$ is odd. In the symplectic Levi subgroup of $\mathbf{G}$ split off the central $C_m^t$ by the $2$-isogeny. For $\epsilon=1$ the remaining plane lies in a split torus by simultaneous eigenspaces and the symplectic form. On its socle at most one root direction vanishes, since the directions of the $\mathsf{C}_3$ roots remain distinct modulo $3$.
At least one root is trivial on the entire plane. Otherwise the
centraliser of the plane in the derived group would be a maximal
split torus. Indeed one can use the paired weight spaces on the
symplectic module as above. Its rational $3$-part would have order
$m^3$ and would be central in the centraliser of $D$ after adjoining
the central factor. Every defect group of a block of the centraliser
contains its central $3$-subgroups, whereas here
the central torus contributes in addition a factor $m^t$, giving
at least $m^{3+t}>|D|$. Thus $\Cent_{\mathbf{M}}(D)$ has derived rank $1$ and is a Levi subgroup of a rational parabolic subgroup of $\mathbf{M}$. Indeed the root which vanishes on the plane can be made simple in the split derived group. The connected centre of $\mathbf{M}$ need not be split. As the block of $\Cent_M(D)$ has central defect, the canonical character has degree divisible by $3$. The same holds for each constituent of its restriction to $\mathrm{SL}_2(q)$, since the central isogeny has $2$-power degree and the diagonal automorphisms form a $2$-group. The noncuspidal degrees $1,q,q+1,(q+1)/2$ are prime to $3$. The other ordinary characters of the block of $\Cent_M(D)$ differ from the canonical one by linear characters of $D$, using the retraction of Section~\ref{ff:transfer}. They too are cuspidal. Apply the parabolic argument of that subsection in $M$.

For $\epsilon=-1$ apply~\cite[Theorem~5.9.1, Corollary~5.9.2 and Proposition~5.11.1]{ar250104113} in the minimal Levi subgroup, using the proof of exactness in Section~\ref{bcnew:levi}. Its dual derived type is $\mathsf{B}_3$, with only $2$ as a possible torsion prime. The dual centraliser is connected. This gives a Morita equivalence with the unipotent blocks of the connected endoscopic group, whose semisimple factors are of types $A_3(q)$ or $A_1(q^2)A_1(q)$ and whose central isogeny has $2$-power degree. The principal block is the only unipotent block. For this assertion apply the reduction to the simply connected factors and central torus in Section~\ref{ff:levi}\textup{(ii)}. The same argument applied to $\mathrm{SL}_n\times\mathbb{G}_{\mathrm{m}}\to\mathrm{GL}_n$ for $n=2,4$ reduces the assertion on the simple factors to the general linear groups. By Fong and Srinivasan~\cite[Theorems~(5D) and~(7A)]{FS82} the unipotent characters in each case lie in one block. Indeed for $n=2$ the two partitions have the same core for either order $1$ or $2$ of the field size modulo $3$, and every partition of $4$ has empty $2$-core. The two opposite pairs in type $\mathsf{A}_3$ can be inverted and interchanged, giving $C_2\wr \mathfrak{S}_2$. The norm for the extension of degree $2$ gives the determinant correction to realise these actions in the special linear group. The two factors of rank $1$ give independent inversions. Use Section~\ref{ff:levi}\textup{(ii),(iii)} or the equivalences for cyclic defect groups.

In both cases with $\epsilon=-1$ the number of weights associated with the maximal pair is nonzero by~\cite[Tables~8 and~12]{ar210304597}. Thus the canonical character of the block of $\Cent_G(D)$ extends by~\cite[Theorem~7.1(b)]{ar210304597}. Hence the local K\"ulshammer--Puig class is trivial, and remains so by~\cite[Theorem~3.9(b)]{ar210304597}. The local source algebra is $k[D\rtimes E]$ by~\cite[Theorems~6.14.1 and~6.14.2]{Linck}. These actions agree by the plane calculation of Section~\ref{ff:b2} after splitting off the central fixed summand by averaging. This gives a two-sided tilting complex with the Brauer correspondent. Its invariance follows from Section~\ref{ff:transfer}. This finishes the simple groups.

\subsection{The exceptional covering group at \texorpdfstring{$3$}{3}}\label{ff:three}\label{gr:14.12}
Let $G=2.F_4(2)$. The odd primes with noncyclic Sylow group are $3,5,7$ by the order formula. The faithful blocks of noncyclic defect are listed in~\cite[Table~21]{ar210304597}. By~\cite[Proposition~5.15]{ar210304597} and Sambale~\cite[Table~1]{Sam17}, the faithful $3$-blocks $17,18$ with noncyclic abelian defect have defect group $C_3^2$ and are exchanged by the outer involution. It suffices to treat block $b$ numbered $17$, whose stabiliser consists of inner automorphisms.

Let $H$ be the inverse image of the parabolic subgroup with class fusion \texttt{2.F4(2)M2} and let $c$ be its block numbered $89$. The isomorphic parabolic subgroup \texttt{2.F4(2)M1} has a different class fusion. Use ordinary indices
\[
 (104,111,114,120,141,145,153,160,162),\quad
 (216,220,225,229,234,244,253,257,258)
\]
and modular indices $(68,69,70,71,72)$ and $(149,152,156,166,173)$ in the GAP~\cite{GAP} character tables~\cite{CTblLib} for $G$ and $H$, respectively. The inner products of restrictions with the ordinary characters on the right give
\[
 W=P+uv^{\mathrm{t}},\quad P=(2\ 3),\quad
 u=e_2+e_4+e_7,\quad v=e_3+e_4+e_7.
\]
Here $P$ is a permutation matrix, and $u,v$ are columns of the respective decomposition matrices numbered $69,156$. In particular $WW^{\mathrm{t}}-1=5uu^{\mathrm{t}}$ and $W^{\mathrm{t}}W-1=5vv^{\mathrm{t}}$.

Take $M=b\mathcal{O}Gc$ and its dual $M^*=c\mathcal{O}Gb$. Multiplication splits off $\mathcal{O}Gb$ from $M\otimes_{\mathcal{O}Hc}M^*$. Indeed the reverse map sends $b$ to $\sum_{t\in G/H}btc\otimes ct^{-1}b$, and the central composite has value $69615\cdot36/55080=91/2$ at character $104$ of $G$. In the other direction the product is $c\mathcal{O}Gbc$. The inclusion $x\mapsto xb$ on $\mathcal{O}Hc$ followed by the projection which sends each element of $G$ outside $H$ to zero has central value $55080/(69615\cdot36)=2/91$ at character $216$ of $H$, by the central idempotent formula. Both composites are units by locality of the block centres. The complements are $3$-permutation lattices by the bisets $G\times_HG$ and $G$. By the two matrix identities their ordinary characters are $5$ times the exterior products of the corresponding projective characters with their duals. Hence they vanish on every nonidentity $3$-element of the product group. Such traces count fixed basis vectors on a Sylow subgroup. Hence the Sylow subgroup acts freely on each basis and both complements are projective. This proves stable equivalence of Morita type on reduction.

For decomposition matrices $D_G,D_H$, solve $D_GR=WD_H$, $D_HI=W^{\mathrm{t}}D_G$. The rows $1,3,4,5$ of $R$ are the unit vectors at $1,2,4,5$, respectively, and the corresponding rows of $I$ give the inverse correspondence. Thus restriction and induction followed by block projection send these four simple modules to simple modules. Take primitive idempotents for the two remaining simple modules, one in each block. The corresponding corner algebras are split symmetric local algebras of dimension $3$, since $u^{\mathrm{t}}u=v^{\mathrm{t}}v=3$. Their radicals cannot have square $0$ since their socles have dimension $1$, so both corners are $k[t]/(t^3)$. The two block algebras are symmetric with no semisimple direct factors and the semisimple quotients are split. Their idempotents are stable under the Nakayama functor. The images of the simple modules under restriction and induction give the hypotheses of Hu and Xi~\cite[Lemma~3.4]{ar14127301}. Thus the stable equivalence restricts to the two corners. Since the corners have finite representation type, the restriction lifts to a derived equivalence by~\cite[Corollary~5.7]{ar14127301}. Hence the original equivalence lifts by~\cite[Theorem~1.2]{ar14127301}.

For $U=\Osub_2(H)$ one has $|U|=2^{16}$ and $H/U=\mathrm{Sp}_6(2)$. Character $216$ of $H$ has degree $36$, and the scalar product of its restriction to $U$ with itself is $36$, by the class lengths in the table. If its $t$ constituents there have common degree $d$ and multiplicity $n$, then $tnd=tn^2=36$. Thus $n=d$ is a power of $2$ and $t=36$ or $9$. The only maximal subgroup indices of $\mathrm{Sp}_6(2)$ at most $36$ are $28$ and $36$ (GAP Character Table Library~\cite{CTblLib}, \texttt{S6(2)}). Only $36$ divides either possible index, and the subgroup is $\mathfrak{S}_8$. Thus $t=36$ and $n=d=1$. The Clifford correspondent is a linear extension of the chosen constituent. Passing to its idempotent in $kU$ and twisting by the inverse extension gives a Morita equivalence with the principal block of $\mathfrak{S}_8$, since character $216$ of $H$ then corresponds to the trivial character. By Chuang and Rouquier~\cite[Theorem~7.6]{ar0407205} this block is derived equivalent to its Brauer correspondent. The normaliser is $(C_3^2\rtimes D_8)\times \mathfrak{S}_2$, and its principal block is $k[C_3^2\rtimes D_8]$. By Sambale~\cite[Table~1 and the proof of Lemma~2]{Sam17}, $b'$ has inertial quotient $D_8$ and $5$ simple modules. By~\cite[Theorems~6.14.1 and~6.14.2]{Linck} the source algebra of $b'$ is a twisted group algebra of $D\rtimes D_8$ with cocycle on $D_8$. The twisted algebra of $D_8$ therefore has five simple modules. Since it is split semisimple of dimension $8$, at least one of these has dimension $1$. The multiplier is thus trivial. The action on $D$ is the signed permutation action as in Section~\ref{ff:b2}, giving the required derived equivalence.

\subsection{Two integral calculations}\label{ff:orders}\label{gr:14.13}
Reconstruct the basic orders at $5$ and $7$ and determine the automorphisms up to inner automorphisms. Number the characters and the projective indecomposables in their order within each block. Use the GAP decomposition matrices~\cite{GAP,CTblLib} for $2.F_4(2)$, blocks $53$ at $5$ and $58,1$ at $7$, and for $K=\Omega_8^+(2):\mathfrak{S}_3$ (\texttt{O8+(2).3.2}), block $1$ at $5$. In each case one may take $\mathcal{O}=\mathbb{Z}_p$. Indeed the ordinary characters in these blocks at $5$ are rational. At $7$ the conductors divide $3$ in the principal block and $8$ in the faithful block. The former values lie in $\mathbb{Q}_7$ since $7\equiv1\pmod3$, and the latter are real with $7\equiv-1\pmod8$. The Brauer characters in all four blocks are fixed by raising the roots of unity of order prime to $p$ to their $p$-th powers. Thus the simple modules are defined over $\mathbb{F}_p$. In all four decomposition matrices the nonzero entries are $1$. Lifting each projective indecomposable over $\mathbb{Z}_p$ therefore gives every ordinary constituent with multiplicity $1$ in some projective character. Thus the local Schur indices are $1$.

Let $S_i$ index the ordinary constituents of the projective $P_i$. Regard $L_{ij}=\Hom(P_i,P_j)$ as a lattice in the sum of the coordinates indexed by $S_i\cap S_j$. For each $s$ choose an isomorphism from each constituent of character $\chi_s$ over the fraction field to the same simple module. Write maps in order of application, so composition is coordinatewise multiplication on the common coordinates, with $0$ on the others. For $u_s=p^2\chi_s(1)/|G|$ (use $K$ in its case), the symmetrising trace has weights $u_s/p^2$ with all $u_s$ units. By Lemma~\ref{lem:orderpair},
\[
 L_{ii}=\{a{\bf1}+pz\mid a\in\mathcal{O},\ z\in\mathcal{O}^{S_i},\
                              \textstyle\sum_s u_sz_s\in p\mathcal{O}\}.
\]

In the principal block at $7$ first omit the contragredient pair $10,11$. Write $I$ for the set of the indices of the nineteen remaining indecomposable projectives. In this principal block rows $10,11$ of the decomposition matrix have supports $\{10\},\{11\}$ respectively, so they disappear on this restriction. In all four sets of columns, $|S_i\cap S_j|\le2$ for $i\ne j$, and the projective and ordinary characters in question are self-dual. If $|S_i\cap S_j|=2$, at least one of $S_i,S_j$ contains a further row. Write $p^{a^s_{ij}}\mathcal{O}$ for the projection of $L_{ij}$ to row $s$. By the same lemma, after scaling each projection to $\mathcal{O}$, the lattice at a double intersection contains $p\mathcal{O}^2$. Its image modulo $p\mathcal{O}^2$ is a line projecting onto each coordinate or the whole plane. By perfect duality
\[
 \delta_{ij}=a^s_{ij}+a^s_{ji}
 =\begin{cases}1&\text{for a line},\\2&\text{otherwise, including an intersection of size $1$}.\end{cases}
\]
Inversion on the group algebra preserves the isomorphism classes of the projectives in question. Compose it with an inner automorphism aligning their primitive idempotents. On each simple factor over the fraction field the resulting anti-automorphism is transpose followed by diagonal conjugation, since it fixes the factor and all its diagonal matrix units. Thus the differences $a^s_{ij}-a^s_{ji}$ have the form $b_i^s-b_j^s$ for integers $b_i^s$. For three different vertices on one row it follows that $a^s_{ij}+a^s_{jl}-a^s_{il}=(\delta_{ij}+\delta_{jl}-\delta_{il})/2$. For each such triple the sum $\delta_{ij}+\delta_{jl}+\delta_{il}$ is therefore even. The table gives the number of unordered pairs with double intersection and the rank over $\mathbb{F}_2$ of the resulting parity equations on these pairs. Each such pair and its two common rows form a $4$-cycle in the bipartite incidence graph of projectives and rows. The last column counts the unit elementary divisors of the matrix whose rows are the oriented boundaries of these $4$-cycles.
\[
\begin{array}{ccrrrr}
\toprule
 p&\text{block}&\text{rank of order}&\text{pairs}&\text{rank modulo $2$}&\text{units}\\
\midrule
5&53&205&24&23&24\\
5&K&183&20&19&20\\
7&58&287&34&33&34\\
7&I&267&32&31&32\\
\bottomrule
\end{array}
\]
The two constant choices for the double intersections solve the parity equations and the ranks exclude any other choices. If every double intersection gives the whole plane, then the exponent of a product through three different vertices exceeds the required projection exponent by $1$ on each common row. The product vanishes on reduction since the scaled lattices are full. Diagonal radicals kill off-diagonal maps and products of arrows in opposite directions lie in the socle. In the corner on $I$ this gives at least two loops at the trivial simple, since its diagonal radical has dimension $3$ and its projective cover has no ordinary constituents in common with either omitted projective. Yet $\operatorname{Ext}^1(k,k)=\Hom(G,k^+)=0$ by perfectness.

In the other three blocks the cube of the radical cannot be $0$. In fact the least length of an indecomposable projective module is at least $7$. For the lengths $t_n$ of the heads of successive syzygies of a simple, this would give $t_0=1,t_1\ge5$ and
\[
 7t_n\le(t_n+t_{n-1})+(t_{n+1}+t_n),
\]
since the radical of each syzygy lies in the preceding projective socle. Thus the lengths grow exponentially. On the other hand, the trivial module for $C_p^2$ has a resolution whose terms grow linearly. Tensor this resolution with the restriction of the module and induce. Since $C_p^2$ is Sylow in each case, the original module is a direct summand after induction. Its minimal resolution therefore has at most linear growth. Hence every double intersection gives a line.

Take the least vertex on each row as base vertex and take heights $h_i^s$ equal to $1$ at vertices sharing a double intersection with it and $0$ elsewhere. The parity equations make $(\delta_{ij}+h_j^s-h_i^s)/2$ integral. Its difference from $a^s_{ij}$ sums to $0$ around every triangle in that row, so these exponents can be obtained by diagonal powers of $p$. Orient each double intersection from the smaller to the larger index. Changing the basis at each incidence by a unit multiplies the slope of the corresponding line by the alternating product of the residues of these units around the $4$-cycle. The unit elementary divisors allow all the slopes in the chosen orientations to be made $1$. Take the opposite lattices by weighted trace duality. This constructs the orders, with bases $(1,1),(0,p)$ after scaling in the chosen orientations.

For later use an integral automorphism fixing each ordinary character and each isomorphism class of indecomposable projective modules is inner if the $4$-cycles just described generate the integral cycle lattice and the decomposition matrix has full column rank modulo $p$. Indeed, align the primitive idempotents by a unit. On a simple factor over the fraction field the automorphism is diagonal conjugation, with valuations constant on that row by preservation of projections. Remove the row scalar. The residues have alternating product $1$ around each of these $4$-cycles and so are products of row and vertex scalars. Remove them by central scalars and diagonal integral units. For the remaining entries $1+pb_{si}$ multiply each row by $1+px_s$ with
\[
            \sum_{s\in S_i}\bar u_s x_s=-\sum_{s\in S_i}\bar u_s\bar b_{si}.
\]
The rank assumption gives a solution, so the adjusted conjugating element belongs to the diagonal orders and is a unit. When an intersection has more than two coordinates, write a basis of the residue space in reduced echelon form. Use the $4$-cycle through the pivot of a row and a nonpivot column whenever the corresponding entry is nonzero. A diagonal scaling preserving the residue space has equal entries on these two columns, so the same argument applies.

In the calculations a left mutation keeps a specified sum $Q$ of projectives and replaces every other $P_i$ by $[P_i\to Q_i]$ in degrees $-1,0$, using a minimal left approximation by summands of sums of $Q$. Use a basis of the head of $\Hom(P_i,Q)$ over $\End(Q)$, taken separately at each primitive idempotent. By Nakayama's lemma lifts in the corresponding summands give a minimal left approximation. Use the dual rule on the right. The approximation implies vanishing of positive self-extensions. Symmetry gives vanishing in negative degrees over the residue field, and the triangles give generation. For the finite free Hom complex $X$ the sequence
\[
 0\longrightarrow \mathrm{H}^j(X)/p\mathrm{H}^j(X)\longrightarrow \mathrm{H}^j(X/pX)
 \longrightarrow \mathrm{H}^{j+1}(X)[p]\longrightarrow0
\]
gives vanishing in all nonzero degrees by Nakayama's lemma and torsion-freeness in degree $0$ by taking $j=-1$. Thus the complex over the order is tilting. Compute each Hom lattice by solving the integral chain-map equations and projecting the solutions to cohomology over the fraction field. The kernel is precisely the null-homotopic maps by torsion-freeness.

If an automorphism preserves the set of projectives in $Q$, minimality gives invariance of the triangles defined by the minimal approximations up to isomorphism and permutation. Under an isomorphism of the resulting orders, compose one induced automorphism with the inverse of the other. If this composite is inner, the two right actions on the tilting object agree up to isomorphism. Tensoring with the inverse complex as in the proof of Lemma~\ref{dnew:double} gives invariance of the two-sided tilting complex.

\subsection{The exceptional covering group at \texorpdfstring{$5$}{5}}\label{ff:five}\label{gr:14.14}
For block $53$ apply two left mutations, keeping first $P_{13}$ and then the projectives numbered $14,15$. For the principal block of $K$ apply one left mutation keeping the projectives numbered $4,5,16$. The two endomorphism orders have rank $223$. The two lists give the bijections from the projectives and ordinary components for $K$ to those for the faithful block, in that order.
\[
\begin{gathered}
 (3,2,1,12,11,4,6,5,15,14,10,9,13,8,7,16),\\
 (3,2,1,16,15,4,5,6,11,12,7,8,20,18,19,14,13,9,10,17).
\end{gathered}
\]
In both orders each ordinary constituent has multiplicity at most $1$ in each projective. In the numbering for $K$, write $z_{si}$ for the diagonal entry at the incidence of row $s$ and vertex $i$. Multiplication of the $s$-coordinate in $\Hom(P_i,P_j)$ by $z_{sj}/z_{si}$ takes the lattice from the faithful block, renumbered by the two lists, to the lattice for $K$. The same choice works for all $116$ ordered pairs with nonzero Hom space. To verify this, solve for the differences of valuations on each row, then express the slopes as powers of $2$ in $\mathbb{F}_5^\times$ and solve the resulting equations on the exponents modulo $4$. Multiply the scaled basis by the inverse of the target basis. All entries are $5$-integral and all determinants are units. This proves multiplicativity since composition is matrix multiplication over the fraction field. After reduction, the correspondence preserves the primitive idempotents and the products of all $223^2=49729$ ordered pairs of basis elements.

The graph involution acts on the indecomposable projectives of block $53$ by
\[
 (2,3)(5,6)(7,8)(9,10)(11,12)(14,15).
\] The sign twist on $K$ exchanges the same pairs with the first two replaced by $(1,2),(4,5)$. On ordinary characters the graph involution also exchanges $(13,14),(15,16),(18,19)$ in place of $(14,15)$, whereas the sign twist adds $(16,17),(18,19)$ to its permutation on projectives. These permutations follow by inducing to $2.F_4(2).2$ and restricting back, and by tensoring by sign, respectively. The two lists intertwine the actions.

The composite of one automorphism with the inverse of the other thus fixes each ordinary character and each isomorphism class of indecomposable projective modules of the common endomorphism order. Its incidence graph is connected with $61$ edges and $20+16$ vertices. The $26$ $4$-cycles from the intersections giving lines have $26$ unit elementary divisors and hence generate the integral cycle lattice. The decomposition matrix has rank $16$ modulo $5$. The argument of Section~\ref{ff:orders} applies since the symmetrising trace on the endomorphism order has the original weights with signs given by the cohomological degrees. Thus the composite is inner and the equivalence intertwines the graph involution with the sign twist.

Now compare the principal blocks of $K$ and $\Norm_K(D)$, including the determination of the images of the simple modules. Write $L=\Omega_8^+(2)$, $H=\Norm_L(D)=D\rtimes E_0$, with $D=C_5^2$. For the matrix calculations use right modules and let conjugation on $D$ be $v\mapsto g^{-1}vg$. With vectors written as rows, let $E_0$ act on $V=D\otimes_{\mathbb{F}_5}k$ by
\[
 d=\operatorname{diag}(-1,1),\quad w=\begin{pmatrix}0&1\\1&0\end{pmatrix},
 \quad a=2I,\qquad E_0=\langle d,w,a\rangle .
\]
Let $\delta=\det V$, and let $\chi_1,\chi_2$ be the linear characters taking the value $-1$ on $d,w$, respectively, and trivial on the other generators. Set $\chi_3=\chi_1\chi_2$. With the perversity function of Sannella~\cite[arXiv, Section~5.2]{ar181001467} the calculation below gives the following correspondence of simple modules
\[
\begin{array}{c|cccccc}
 i&1&j+1&9&10&j+4&8\\ \hline
 T_i&1&\delta\chi_j&V^*&V&\chi_j&\delta\\
 \pi(i)&0&3&4&5&5&6\\
 \dim S_i&1&83&722&28&539&1729
\end{array}
 \qquad (1\le j\le3).
\]
Write $83_j$ and $539_j$ for $S_{j+1}$ and $S_{j+4}$, respectively.
Choose the splitting field in characteristic $0$ to contain all $|L|$th roots of unity. Use the complex inducing the stable equivalence of Craven and Rouquier~\cite[Sections~3.3.1 and~3.3.2]{ar10101378}, applying at the three orbits of lines the equivalence between the principal blocks of $\mathfrak{A}_5$ and $D_{10}$. Here $D_{10}$ has order $10$. The maps require verification, since equality of terms alone does not determine a cone.

The following calculations are over $\mathbb{F}_5$. The calculation of the restrictions, the maps for the three orbits of lines and the isomorphisms of modules is independent of the correspondence between modules in Sannella~\cite[arXiv, Sections~5.3--5.5]{ar181001467}. Use the subgroup of the Weyl group of $\mathsf{E}_8$ consisting of the elements of determinant $1$. Number the vertices of the Dynkin diagram so that the edges are $13,34,42,45,56,67,78$. Let $A_0$ be the Cartan matrix for these edges. Use the products $s_1s_i$ for $2\le i\le8$ of the simple reflections. The $135$ nonzero vectors $v$ modulo $2$ with $vA_0v^{\mathrm{t}}\equiv0\pmod4$ span the space. The products preserve the quadratic form, have Dickson invariant $0$ and generate a permutation group of order $174182400$, hence give $L$. The kernel on the lattice is scalar, since two distinct congruent roots have difference of norm at least $8$, hence are opposite, and adjacency forces equal signs. On reduction modulo $5$ the matrices of the exterior square have entries given by the $2$ by $2$ minors of the products. The centre acts trivially and the module is absolutely irreducible, giving the unique simple module of dimension $28$. In the permutation group a Sylow $5$-subgroup $D$ has order $25$ and normaliser of order $400$. To choose coordinates, run through the ordered bases $(u,v)$ of $D$ until the conjugation matrices of a complement in that basis generate $\langle d,w,a\rangle$.

The permutation characters of the three actions of degree $135$ are $1+50+84_j$, with $50$ projective and $84_j$ reducing to $1+83_j$. Their fixed-point counts at order $5$ permute $(5,0,0)$. In the augmentation submodule modulo the constants the projective constituent of degree $50$ splits off, leaving $83_j$. Thus up to projectives the restrictions of the $83_j$ are the augmentation submodules modulo the constants of
\[
       \operatorname{Ind}_{F\times\langle s\rangle}^H k,\quad
       Q=\langle q_0\rangle,\quad F=Q\rtimes\langle a\rangle,
\]
where $Q$ runs through the lines on $(1,0),(1,1),(1,2)$ and $s$ is the reflection fixing $Q$ pointwise. No point is fixed by $D$, since some elements have no fixed points. The fixed-point counts thus give one orbit of length $5$ for each of the two lines in the chosen orbit of lines. All remaining $D$-orbits are free. The two shorter orbits are interchanged by $H$, and the stabiliser of a point is conjugate to $F\times\langle s\rangle$ by conjugacy of complements. Projective summands can be removed first from the augmentation and then from the constants by projectivity and injectivity, since the $D$-norm on the remaining permutation module is zero.

For these lines $\Cent_L(Q)=Q\times \mathfrak{A}_5$ and $\Cent_H(Q)=Q\times D_{10}$. To see the first equality, take the centraliser of $q_0$ in the permutation group $L$ on the $135$ points. It has order $300$ and its derived group is simple of order $60$, containing $s$ and the line of $D$ inverted by $s$. The second equality follows from the matrices of $E_0$. The principal block of $\mathfrak{A}_5$ has simple modules $1$ and the quotient of the augmentation submodule of the natural permutation module by the constants, of dimension $3$. The latter restricts to $\mathrm{sgn}/1/\mathrm{sgn}$ on $D_{10}$, as is seen on the augmentation ideal of the regular module for its cyclic subgroup of order $5$. By the proof of Proposition~\ref{sm:images} for the principal pair of blocks of $\mathfrak{A}_5$ and $D_{10}$ the restriction bimodule has no projective bimodule summand. The exceptional vertex of the Brauer tree with two edges is a leaf, as the two ordinary characters of degree $3$ both reduce to the simple module of dimension $3$. Hence the rule of Craven and Rouquier~\cite[Section~3.3.1]{ar10101378} selects just the simple module of dimension $3$, paired with $\mathrm{sgn}$.

Let $e=(1-s)/2$. The sign component of the simple module of dimension $3$ has a line in the socle and a one-dimensional quotient in the head on $D_{10}$. Conjugation by $a$ on $\mathfrak{A}_5$ is induced by a $4$-cycle whose square acts as $s$, since it centralises $s$ and acts by squaring on the cyclic subgroup of order $5$. The two lines have $a$-weights differing by the quadratic character. Indeed on the successive layers of this quotient the eigenvalues are successive powers of $2$, up to a common scalar. In the principal block of $k\mathfrak{A}_5$ choose a primitive idempotent $e_1$ under $e$ lifting the projection onto the line mapping onto the head affording the sign character. This lift may be taken $a$-invariant by averaging and idempotent lifting. For a right module $S$ in the principal block of $L$ the corresponding term of degree $-1$ is
\[
  \operatorname{Ind}_{F\times\langle s\rangle}^H
     (Se_1\boxtimes\mathrm{sgn}).
\]
Indeed the two projective factors of the local cover correspond to $e_1$ and the sign idempotent of $kD_{10}$, with diagonal action by $a$. More explicitly, use the multiplication map
$k\mathfrak{A}_5e_1\otimes_k e kD_{10}\to b_0(\mathfrak{A}_5)k\mathfrak{A}_5$
for right modules, where $b_0(\mathfrak{A}_5)$ is the principal block idempotent.
For the simple right $k\mathfrak{A}_5$-module $T$ of dimension $3$, the
composite $Te_1\hookrightarrow T\twoheadrightarrow\mathrm{sgn}$
with the projection to the head on restriction to $D_{10}$ is
nonzero by the choice of $e_1$. Thus the composite of the multiplication map
with projection onto the corresponding simple quotient of the
bimodule is nonzero, as required for this summand of the
projective cover. Tensoring over $k\mathfrak{A}_5$ gives $Se_1$ by the formula in~\cite[Section~3.3.2]{ar10101378}. In the principal block part of $Se$, the other summand is the quadratic twist of $Se_1$. A matrix unit from one line to the other lifts with this weight by averaging, and gives an isomorphism since it has an inverse modulo the radical.
For the nonprincipal block of $\Cent_L(Q)$ let $e'$ be its idempotent
and $b_0$ the principal block idempotent of $kL$. Then $e'b_0$
is $Q$-fixed and has zero Brauer image at $Q$. Since $|Q|=5$,
it is a relative trace from the trivial subgroup. On a principal
block module the projection onto the $e'$-summand is consequently a
relative trace, so that summand is free over $kQ$ by Higman's criterion.

Write $C$ for the restriction to $H$ with its projective summands removed. For each $Q$ let $Y_Q=\ker(q_0-1)/\operatorname{im}(q_0-1)^4$ on $C$. Restricting projectives to $Q$ gives free modules, so $Y_Q$ can also be computed on $S$, where it has an $\mathfrak{A}_5$-action. The last column gives the $a$-weight on the sign constituent in the $D_{10}$-head of $Y_Q$.
\[
\begin{array}{c|ccc}
 C&\operatorname{rank}((q_0-1)^j|_{C(1-s)}),\quad 0\le j\le4&\dim Y_Q&\text{weight}\\\hline
 83_j\text{ on its orbit}&2,0,0,0,0&3&2\\
 83_j\text{ elsewhere}&5,4,3,2,1&1&-\\
 28&12,8,6,4,2&3&3
\end{array}
\]
When the sign quotient is nonzero, the ranks give two Jordan blocks of size $1$ and otherwise only blocks of size $5$ on $Ce$. Thus $Se_1$ has just one nonprojective summand on $F$, a linear character. Indeed $Q$ is Sylow in $F$ and the two summands of the principal block part of $Se$ are quadratic twists. On $\mathfrak{A}_5$ the module $Y_Q$ must be the simple module of dimension $3$, since its sign component excludes a series of trivial factors. This gives the indicated weight on $Y_Qe_1$. In the other case $Ce$ is free on $Q$ and there is no nonprojective term.

For each nonzero sign quotient the resulting induced module has dimension $10$. The space of homomorphisms from it to $C$ in the stable category has dimension $1$ by adjunction and the two distinct weights. Each component of the differential is stably nonzero. Otherwise its suspension would split off the cone in the stable category. The induced module is nonprojective since $25\nmid10$, and the alternating sum of dimensions of the remaining terms is $3$ modulo $5$. This contradicts stable indecomposability of the image of a simple module. Thus independent scalings of the summands suffice to determine the differential up to stable isomorphism. Lift a generator of the sign quotient to a $Q$-fixed vector of the specified weights by averaging over $\langle s,a\rangle$, then induce. Its nonzero class in $Y_Q$ gives a stably nonzero map. Add a projective cover of $C$ and remove the projective summands of the kernel.

Independently form the perverse complexes of Craven and Rouquier~\cite[Section~3.1.2]{ar10101378}. In dual form start on $T_i^*$, and at $j=\pi(i),\ldots,1$ take the projective cover $P$ of the current module. In its kernel generate $L'$ from the $E_0$-types $T_l^*$ with $\pi(l)\ge j$. At the next step use $L'$ as the current module. At the last step, $j=1$, consider the module $(P/L')^*$. Dualising the last short exact sequence gives the term in degree $0$, $(L')^*$, as the suspension of $(P/L')^*$ in the stable category. For the line maps the suspension of the kernel gives the cone. For the three modules with $i=2,3,4$ the successive dimensions of $P$ are $25,50,75$ and those of $L'$ are $24,26,48$. For $i=10$ these lists are $50,75,100,125,150$ and $47,27,73,52,98$. Solving the equations for module homomorphisms on $u,v,d,w,a$ gives isomorphisms from these modules $(P/L')^*$ to the respective kernels with projective summands removed. Their dimensions are $27,27,27,52$. The modules $83_1,83_2,83_3$ correspond to the orbits of lines numbered $2,1,3$, respectively, in the order given above. The trivial module maps to the trivial module.

For the other $5$ simple modules compose the stable equivalence from $L$ to $H$ with the inverse of the perverse equivalence for $\min(h,\pi)$. Use a bimodule without projective bimodule summands for this stable equivalence of Morita type, as in~\cite[Section~3.2.1]{ar10101378}. For $\pi(i)\le h$ the complex constructed in~\cite[Section~3.1.2]{ar10101378} is unchanged because the subsets in the construction depend only on strictly lower values of $\pi$. Suppose the correspondence is known for all simple modules of perversity less than $h$. Omit their primitive idempotents on both sides, working in basic algebras. For each listed $i$ of perversity less than $h$, restrict its projective cover to the remaining idempotents. The table gives the resulting simple module on the $L$-side and the successive lengths and final simple module on the other side, where $T_i$ denotes also the corresponding simple module for the truncated perversity.
\[
 \begin{array}{c|c|c|c|c}
 h&i&\text{simple for $L$}&\text{lengths}&\text{simple at $h$}\\\hline
 4&1&722&19,34,36,1&T_9\\
 5&2,3,4&539_j&14,1&T_{j+4}\\
 6&10&1729&1&T_8
 \end{array}
\]
On the $L$-side use the indicated rows of the Cartan matrix. On the $H$-side start with the projective cover of $T_i$. For $j=\pi(i)+1,\ldots,h$ restrict to the idempotents with $\pi\ge j$ and take the minimal syzygy in that corner. Indeed, at step $j$ of the elementary equivalences of~\cite[Section~3.1.3]{ar10101378} these projectives are stalk complexes with a common shift. Applying Hom from their sum to the minimal right approximation gives a projective cover. Shifting the sum by $1$ and taking Hom to the cone therefore gives the kernel. For the multiplication in these corners one may use $kD=k[x,y]/(x^5,y^5)$ with an $E_0$-invariant lift of the first radical layer. In degree $d$ compose the $E_0$-maps $T_l\to T_j\otimes (kD)_d$ by multiplying the polynomial entries.

For the proof of this procedure use left modules, passing from a right group action to a left action by inversion. Write $N$ for the bimodule just chosen and $e,f$ for the sums of the remaining idempotents in the two basic algebras $A_1,A_2$. The functor $N\otimes_{A_1}-$ and its adjoint inverse on stable categories send simples to indecomposable modules with no projective summands by~\cite[Theorem~2.1(i)--(ii)]{hfLinck}. Since $fN$ kills the omitted simples and is projective on the right, it belongs to $\operatorname{add}(eA_1)$. The multiplication map $fNe\otimes_{eA_1e}eA_1\to fN$ is therefore an isomorphism. Thus $eP_i\cong eS$ gives $fN\otimes_{A_1}S\cong fN\otimes_{A_1}P_i$. By adjunction with the inverse on the known simples, $N\otimes_{A_1}P_i$ contains the projective cover of the corresponding simple once and no other projective with an omitted head. Hence its restriction is the simple in the table plus projectives for the remaining idempotents. The inclusion of such a projective would lift to a map from the corresponding full projective to $N\otimes_{A_1}S$, injective on its essential socle since that socle survives under $f$. It would split by self-injectivity, which is impossible. By adjunction in both directions neither the head nor the socle of $N\otimes_{A_1}S$ contains an omitted simple. Its restriction is simple. Hence only one composition factor survives restriction, and this factor occurs in both head and socle. Thus the module itself is simple. This proves the correspondence by induction on $h$.

Choose a complement $E$ to $D$ in $\Norm_K(D)$ with $E\cap H=E_0$, so $E/E_0\cong \mathfrak{S}_3$ by the Frattini argument. The perversity is $E$-invariant. The three $\chi_j$ are permuted, the determinant and the natural module are preserved, and $E$ permutes the three orbits of lines transitively, as shown below. The stable equivalence is equivariant for $(H\times L)\rtimes E$. Indeed the stabiliser of a line $Q$ in $E$ preserves the derived subgroups of the two centralisers, namely $\mathfrak{A}_5$ and the cyclic subgroup of order $5$, and preserves $s$, the unique involution in $\Cent_{E_0}(Q)$. Its action on $\mathfrak{A}_5$ therefore lies in the cyclic group of order $4$ normalising this cyclic subgroup and centralising $s$ in $\mathfrak{S}_5$. Thus $\Norm_E(Q)$ acts on the chosen summand of the local projective cover and its map through the action of $\langle a\rangle$, and on $kQ$ by conjugation. On $\Norm_{E_0}(Q)=\langle a,s\rangle$ the actions agree with the original diagonal action, since $s$ induces the same automorphism as $a^2$ on $\mathfrak{A}_5$. Moreover
\[
 \Norm_{(H\times L)\Delta\Norm_K(D)}(\Delta Q)
     =\Norm_{H\times L}(\Delta Q)\Delta\Norm_E(Q).
\]
Indeed the first coordinate of an element on the left belongs to $D\Norm_E(Q)$ and $D$ centralises $Q$. The two actions therefore give an action of this normaliser on the local term, compatible with the map into the group bimodule. Induce over the orbit of $Q$. On restriction to $H\times L$ this gives the terms for the three $H$-orbits, with their maps, by the double coset formula. Thus the kernel of order $16$ of the map from $(H\times L)\rtimes E$ onto $(H\times L)\Delta\Norm_K(D)$ acts trivially on the complex.

Apply Craven and Rouquier~\cite[Proposition~4.26 and Corollary~4.30]{ar10101378} to this equivariant stable equivalence and the correspondence just proved. Here $5\nmid |E|$ and the two block algebras are symmetric
with no simple direct factors. The following argument explains why the lift may be
taken isomorphic to the given complex in the singularity category
of bimodules with $E$-action. As in the proof of
\cite[Corollary~4.30]{ar10101378}, compose with the inverse of
the equivariant perverse equivalence. Take the inverse by
derived Hom so that the adjunction maps are $E$-equivariant.
Let $A$ be the tensor product of the target algebra of this
composite with the opposite of its source algebra. It is
symmetric, so $A\rtimes E$ is self-injective since induction
and coinduction agree. Choose an $A\rtimes E$-module without projective summands representing
the composite in the singularity category of $A\rtimes E$, by truncation and
syzygies as in Lemma~\ref{lem:recognition}. This module still
has no projective bimodule summand on restriction. Indeed the
radical of $A\rtimes E$ is generated by the radical of $A$,
since $5\nmid |E|$. Thus the socle of $A$ lies in the socle of
$A\rtimes E$. This latter socle annihilates every module without
projective summands.
On restriction the module is projective on each side and
induces a stable equivalence of Morita type by the truncation
argument of Lemma~\ref{lem:recognition}. As in that proof it
is indecomposable and takes simple modules to indecomposable
nonprojective modules by~\cite[Theorem~2.1(ii)]{hfLinck}.
By the correspondence just proved these images are stably
isomorphic to simple modules, hence are simple by
Krull--Schmidt. Thus the module induces a Morita equivalence
by~\cite[Theorem~2.1(iii)]{hfLinck}. Composing back preserves the
isomorphism in the singularity category, since tensoring with
the equivalence preserves perfect bimodule complexes and
projectivity is detected on restriction by averaging.
Consequently the averaging idempotent of the kernel splits
the resulting tilting complex and acts as the identity in
the singularity category. The restriction of the tilting complex to the two blocks is indecomposable in the derived category since its tensor product with its inverse is the regular block bimodule. The image of the idempotent is nonzero there, so it gives a tilting complex for the same blocks with an action of $(H\times L)\Delta\Norm_K(D)$. Induction from this subgroup gives the $\mathfrak{S}_3$-graded derived equivalence. On both sides this gives the principal block, since every covering block has full defect by the $5'$-index and the Sylow centraliser is $D$ on both sides, as shown below. Multiplying the component of degree $g\in \mathfrak{S}_3$ by $\operatorname{sgn}(g)$ intertwines the two sign twists.

Determine the two actions on the local blocks. The Frattini argument gives $|\Norm_K(D)/D|=16\cdot6=96$. The action on $D$ is faithful modulo $D$, since $E_0$ acts faithfully and triality permutes the three line orbits faithfully, as seen on the three degree-$135$ actions. Indeed the three classes of elements of order $5$ of \texttt{O8+(2)} fuse to classes $15,16,16$ in \texttt{O8+(2).2} and $12,12,12$ in \texttt{O8+(2).3}. In $F_4(2)$ the corresponding action is faithful of order $96$ by Section~\ref{ff:regular}, since $\Phi_4(2)=5$. The two matrix groups agree up to conjugacy. Indeed any subgroup of index $5$ in $\mathrm{GL}_2(5)$ contains the centre, since otherwise its image in $\mathrm{PGL}_2(5)$ would have order larger than $120$ or not dividing $120$. Its image is a point stabiliser $\mathfrak{S}_4$ in $\mathfrak{S}_5$, unique up to conjugacy and self-normalising. The commutator projects onto $\mathfrak{A}_4$ and lies in $\mathrm{SL}_2(5)$. It contains $-1$ since the inverse image of the Klein four-group there is quaternion. Thus the derived subgroup has order $24$. The determinant image contains all squares from scalar matrices and also a nonsquare since $\mathfrak{S}_4$ is not contained in $\mathrm{PSL}_2(5)$. Hence the determinant induces an isomorphism from the abelianisation to $C_4$.

For the double cover,~\cite[Table~21]{ar210304597} gives $C_2\times(\mathrm{SL}_2(3):C_4)$ modulo $D$. The central involution defining the cover splits off. Indeed the derived subgroup of $\Norm_G(D)/D$ maps onto the group of order $24$ just found, and lies in the factor $\mathrm{SL}_2(3)$ since the quotient by that subgroup is abelian. The involution therefore survives in the abelianisation $C_2\times C_4$, and cannot be a square there since its quotient is cyclic of order $4$. Consequently there is a linear character of order $2$ taking value $-1$ on the central involution. By Schur--Zassenhaus over $D$, the faithful local block is isomorphic to $k[D\rtimes E]$. By self-normalisation and $\mathrm{H}^1(E,D)=0$, one may compose the graph involution with inner conjugation so that it fixes $D$ pointwise and acts trivially on the normaliser modulo the central involution. On the faithful local block it therefore acts by twisting by a character of $E$ of order at most $2$. The graph involution moves simple $kGb$-modules, so its action on $kGb$ is outer. In the extension of index $2$ a degree acts by an inner automorphism precisely when the corresponding component of the centraliser of the block algebra contains a unit. By~\cite[Lemmas~2.5, 2.6(i) and~2.8]{GradedReduction} these degrees are the same for the block and its Brauer correspondent. Thus the character is nontrivial. The restriction of sign to the normaliser is nontrivial by the Frattini argument. Hence it is that same character. This proves the required invariance at $5$.

\subsection{The exceptional covering group at \texorpdfstring{$7$}{7}}\label{ff:seven}\label{gr:14.15}
Apply $36$ mutations to block $58$, each preserving the action of the graph involution. The argument below shows that the resulting endomorphism algebra is a basic algebra of the principal block. The proof uses the equivalence of the principal block with its Brauer correspondent to determine the action of derivations on the centre.

Number the projective indecomposables as in Section~\ref{ff:orders}
and set $J_0=\{1,\ldots,21\}$. At each step keep the indices of the
summands. At a step denoted by $L$ take a minimal left approximation
of each indicated summand by sums of the unlisted summands and
replace it by the cone. For $R$ use a minimal right approximation
and the cone shifted by $-1$. The replacements at each step are
simultaneous. To compute an approximation, take the head of the
space of homomorphisms as a module over the endomorphism ring
of the sum of the unchanged summands. Lift a basis of the head at each primitive idempotent.
\[
\begin{array}{rcl@{\qquad}rcl}
\toprule
\text{step}&&\text{indices}&\text{step}&&\text{indices}\\
\midrule
1&L&1,2,3,4,5,6,7,8,9,12,13,14,15,19&13&L&3,10\\
2&L&2,3,6,7,8,9,10,11,16&14&L&3,10\\
3&R&17,18&15&L&3\\
4&L&3,10&16&L&3\\
5&R&2,14,15,16,20&17&R&6,7\\
6&L&2,3,6,7,10,14,15,16,20,21&18&L&3\\
7&L&3,6,7,10&19&L&3,6,7,20\\
8&L&3,10&20&R&J_0\setminus\{8,9,11\}\\
9&L&1,3,6,7,8,9,10,14,15,16,21&21&R&J_0\setminus\{11\}\\
10&L&6,7,8,9&22&R&2,6,7,8,9\\
11&R&1,2,3,6,7,21&23&R&2\\
12&R&2,3&24&R&3,20\\
\bottomrule
\end{array}
\]
At each of steps $25$ to $36$ apply $R$ to the summand with index
$3$ alone. In the order of the projective indecomposables of
the principal block the corresponding final indices are
\[
 (2,9,8,20,3,18,17,7,6,1,21,4,5,11,19,12,13,16,14,15,10).
\]

Here $D=C_7^2$ and the normaliser in $F_4(2)$ is $D\rtimes E$ with $|E|=72$ by Section~\ref{ff:regular}. Its two orbits of nonzero vectors have size $24$. Indeed the ordinary tables give two classes, both with centraliser order $49\cdot24$. Conjugacy of elements of $D$ is induced by the normaliser. Indeed, if ${}^gv\in D$ for $v\in D$, then $D$ and ${}^gD$ are Sylow subgroups of the centraliser of ${}^gv$ and are conjugate there. For a nonzero vector $v$, the stabiliser $E_v$ acts faithfully on $D/\langle v\rangle$ since the kernel is a $7$-group. Thus $|E_v|$ divides $6$. The number of Sylow $7$-subgroups of $\Cent_{F_4(2)}(v)$ is $24/|E_v|$, congruent to $1$ modulo $7$. Hence $|E_v|=3$. Once it is shown that $E$ contains all the scalar matrices, it follows that the eight lines in $D$ form two orbits of size $4$. The group $E$ contains scalar cube roots by a Sylow $3$-subgroup of $\mathrm{GL}_2(7)$ and contains $-I$ since a nonscalar central involution in a subgroup of order $8$ would force this subgroup to lie in a diagonal group of order $36$. Its projective image has order $12$ and acts faithfully on an orbit of four lines, so is $\mathfrak{A}_4$. The projective image lies in $\mathrm{PSL}_2(7)$ since $\mathfrak{A}_4$ has no quotient of order $2$. Its inverse image in $\mathrm{SL}_2(7)$ is $\mathrm{SL}_2(3)$, since the group above the Klein four-group is quaternion and an element of order $3$ cycles its three subgroups of order $4$. Therefore $E=C_3\times\mathrm{SL}_2(3)$.

By~\cite[Table~21]{ar210304597}, $\Norm_G(D)/D$ has type $C_2\times\mathrm{SL}_2(3)\times C_3$. Its derived subgroup has order $8$, the same as that of $E$. The central involution defining the cover therefore survives in the abelianisation, whose Sylow $2$-subgroup has order $2$. A linear character of order $2$ takes value $-1$ on this involution. Hence $\Norm_G(D)=C_2\times(D\rtimes E)$, and the complement to the central involution is unique since $\Hom(E,C_2)=1$. On the local blocks corresponding to the two characters of $C_2$ the graph involution therefore induces the same action on $k[D\rtimes E]$.

\begin{lemma}\label{ff:hh}
Let $B$ be a basic algebra of the principal $7$-block of $F_4(2)$
and let $A=k[D\rtimes E]$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\dim_k\mathrm{HH}^1(A)=\dim_k\mathrm{HH}^2(A)=6$
and the action of $\mathrm{HH}^1(A)$ on the stable centre of $A$
is faithful.
\item The action of $\mathrm{HH}^1(B)$ on $\Zent(B)$ by
derivations is faithful.
\end{enumerate}
\end{lemma}
\begin{proof}
First compute the two dimensions. The regular bimodule of
$D\rtimes E$ is induced from the trivial module of the diagonal
subgroup. Thus Hochschild cohomology is group cohomology with
coefficients in $A$ under conjugation. Decomposing into conjugacy
classes and applying Shapiro's lemma gives the sum of the
cohomologies of the centralisers. Conjugation by translations
allows each representative to be chosen in the form $(v,g)$ with
$v\in D^g$, since $D=D^g\oplus(1-g)D$. Two such pairs are
conjugate precisely when they are in the same $E$-orbit.
The centraliser is $D^g\rtimes(\Cent_E(g)\cap E_v)$. Take
invariants under the complement of order prime to $7$ on
$(D^g)^*$ in degree $1$ and on the direct sum of its Bockstein
image and $\bigwedge^2(D^g)^*$ in degree $2$. Here one takes
cohomology over $\mathbb{F}_7$ and extends scalars to $k$.

For $v=0$ the scalar of order $3$ leaves no invariants in
either degree. For $v\ne0$, $|E_v|=3$ as shown above.
When $g=1$ the two orbits on nonzero vectors each contribute $1$
in each degree, since $E_v$ fixes one line pointwise and has
nontrivial determinant. For $g\ne1$, $E_v=\langle g\rangle$
and $D^g=\langle v\rangle$. There are $48\cdot2$ pairs, giving
four orbits of size $24$, each contributing $1$ in both degrees.

Write $R=kD=k[x,y]/(x^7,y^7)$ using an $E$-invariant lift $W$
of the first radical layer, obtained by averaging over
$\mathbb{F}_7$ before extending scalars. Write $R_i$ for the
part of degree $i$.

$R_6^E=k\phi$ with $\phi^2\ne0$. Indeed the scalars act
trivially on $R_6=S^6W$. On elements with images in $\mathfrak{A}_4$ of
orders $1,2,3$ the values of its Brauer character are $7,-1,1$.
For the last two values take lifts of orders $4,3$ in
$\mathrm{SL}_2(3)$ with reciprocal eigenvalues. The numbers
of elements in $\mathfrak{A}_4$ of these three orders are $1,3,8$.
This gives dimension $1$. The top monomial of $R$ transforms
by $\det^6=1$, as is seen on diagonal matrices and elementary
matrices. Multiplication into $R_{12}$ gives a perfect pairing
on $R_6$ and hence on its $E$-invariants by averaging.

There are four conjugacy classes of elements $g\ne1$ of $E$
fixing a line pointwise. The lines form two orbits and the
two generators of each pointwise stabiliser have different
determinants.

The Euler derivation, which is zero on $kE$ and sends $f\in R_i$ to $i\,f$, can be multiplied by $1,\phi$ and the four central elements
\[
 z_g=\sum_{h\in E/\Cent_E(g)} h(x^6g)h^{-1}
\]
where $g$ runs through representatives of these classes.
For each $g$ take a basis $x,y$ over $\mathbb{F}_7$ in which
$g$ is diagonal with nonidentity eigenvalue on $x$. Then $\Cent_E(g)$ fixes $x^6g$ since it acts on $x$ by scalars in
$\mathbb{F}_7^\times$. Moreover $x^6g$ commutes with $R$ since $x^7=0$
and $g$ fixes $y$. Evaluating on $\phi$ gives independent elements $6\phi,6\phi^2,6z_g\phi$. Indeed no rational linear factor divides $\phi$. Such a factor would contribute its orbit of size $4$ and leave an invariant divisor of degree $2$. Even over $k$ the point stabilisers of $\mathfrak{A}_4$ on the projective line are cyclic, since they are of order prime to $7$ and act faithfully on the tangent line. Thus every orbit has size at least $4$. Consequently the coefficient of $y^6$ in $\phi$ is nonzero for each of the four choices of $x$, so $x^6\phi\ne0$. The four conjugacy classes have disjoint supports.

These six values remain independent modulo the projective centre.
Indeed, restrict a bimodule map factoring through a projective
$A$-bimodule to $kD$ on both sides, precompose with the inclusion
of $kD$ and project to $(kD)g$. The resulting map factors through
a sum of copies of $kD\otimes_k kD$. Thus its value at $1$ lies
in the image of the norm for the diagonal $D$, since the restriction
of $kD\otimes_k kD$ to this subgroup is free. This norm is zero
if $g$ fixes a nonzero vector of $D$, since the subgroup generated
by that vector acts trivially on $(kD)g$. This applies to all
components used above, including $g=1$. Since $\dim_k\mathrm{HH}^1(A)=6$,
the action on the stable centre is faithful.

By the derived equivalence between the principal block and its Brauer correspondent in Lemma~\ref{ff:toruslemma} at $q=2$, $d=3$ and derived invariance of the Gerstenhaber bracket (Keller~\cite[\S\S2 and~3.2, Corollary]{KellerDI}), the action on the
centre of $B$ is faithful as well.
\end{proof}

Let $B$ be as in Lemma~\ref{ff:hh}. Let $x=10,y=11$ be the vertices omitted in Section~\ref{ff:orders}, let $I$ be the set of the other nineteen vertices and write $J=J(B)$. For a set $\mathcal{R}$ of unordered pairs of distinct vertices let $C_{\mathcal{R}}$ be the space of diagonal elements commuting with all corners except those pairs. Set $b_{ij}=\dim e_i(J/J^2)e_j$. Then
\begin{equation}\label{ff:bound}
 \sum_{\{i,j\}\in\mathcal{R}}b_{ij}b_{ji}
       \le\dim C_{\mathcal{R}}-\dim\Zent(B).
\end{equation}
Indeed, pair opposite arrow spaces arbitrarily on the chosen pairs and extend to an alternating form $\beta$ on $B$, $0$ on the diagonal, on $J^2$ and on all remaining pairs of arrow spaces. Define $\partial$ by $\langle\partial(a),b\rangle=\beta(a,b)$ for the symmetrising form. To prove the Leibniz rule it suffices to show that $\beta(ab,c)=\beta(a,bc)+\beta(b,ca)$. All three terms vanish for $a,b,c\in J$. When one argument is a primitive idempotent $e_i$, the equality follows from the left and right idempotents of the paired arrows and the alternating property. The derivation $\partial$ kills all diagonal elements, hence the centre. By Lemma~\ref{ff:hh} it is inner, say $\partial=[z,-]$. Since it vanishes on the idempotents and on the corners outside $\mathcal{R}$, $z$ belongs to $C_{\mathcal{R}}$. The kernel of $z\mapsto[z,-]$ is the centre, proving~\eqref{ff:bound}.

The eight rows shared by $x,y$ are $18,19,22,23,24,25,26,27$. Each of $x,y$ has one further row absent from the other. For $i\in I$ the lattice $L_{ix}$, after scaling its projections to be full, contains $7\mathcal{O}^{S_i\cap S_x}$ by the diagonal formula using the additional row at $x$. Write $C_i$ for its residue space and $a_{is}$ for its projection exponents. Define $d_{is}$ to be $2$ for the axes contained in $C_i$ and $1$ for the others. The reverse exponents are $d_{is}-a_{is}$ by trace duality. Indeed after extracting $7^{1-a_{is}}$ in each reverse coordinate the residue space is $C_i^\perp$ for the pairing with weights $\bar u_s$. Its projection at $s$ vanishes exactly when the $s$-axis lies in $C_i$, in which case one more factor of $7$ is extracted. Contragredience determines the lattices involving $y$, up to independent changes of basis at $y$. Indeed, two choices of isomorphism on the corner determined by $I$ differ by an automorphism fixing the ordinary characters and the isomorphism classes of the projectives. Its valuations are constant along each row and, after removing them, its residues are products of row and vertex scalars by the $32$ $4$-cycles. The resulting residue spaces therefore differ only by the allowed row scalings.

When the pairs outside $\mathcal{R}$ with nonzero corners connect all vertices, $\dim C_{\mathcal{R}}=73-h$, where $h$ is the rank modulo $7$ of the boundaries of the $4$-cycles from these pairs. For each pair, join two common rows by an edge if they occur together in a $4$-cycle obtained by row reduction as in Section~\ref{ff:orders}. Indeed write the nonscalar part of the diagonal as $7z_{is}$. For each remaining pair $i,j$ its commutation condition is
\[
                   z_{is}-z_{js}=z_{it}-z_{jt}
\]
for every edge $s,t$, by the calculation with a basis in reduced echelon form in Section~\ref{ff:orders}. There are $93$ incidence variables, one common scalar, $21$ trace conditions, $21$ vertex constants to divide out and $21$ socle coordinates. The trace conditions remain independent on the solution space of these equations, as is seen by taking $z_{is}$ constant for fixed $s$, since the weighted decomposition matrix has rank $21$ modulo $7$. Class sums give a basis of the centre of the group algebra over $\mathcal{O}$ and reduce to a basis over the residue field. Projecting by the block idempotent and using Morita invariance of the centre gives $\dim\Zent(B)=27$, the number of ordinary characters. Thus the boundaries for all pairs have rank $46$.

Modulo the $32$ cycles on $I$, a cycle is determined by its coefficients on the edges from $x,y$ to the shared rows. The two additional rows are leaves. For each vertex $x,y$ the eight coefficients sum to $0$, giving two copies of the space of dimension $7$ of vectors of sum $0$. These exhaust the quotient since $46-32=14$. The boundaries for $xy$ lie in the anti-diagonal. Contragredience fixes the shared rows and takes the subspace generated by the boundaries for $ix$, $i\in I$, to the corresponding subspace for $iy$. Adding the two copies therefore shows that the edges for $ix$ connect the eight rows. The same holds at $y$, so removing just $xy$ still gives rank $46$. By~\eqref{ff:bound}, $b_{xy}b_{yx}=0$.

There are no loops at $x,y$. Indeed the products $L_{xi}L_{ix}$ divided by $7$ modulo $7$ span the space of vectors with weighted sum $0$ on each connected component. After division the products for $i$ are coordinatewise products from $C_i$ and $C_i^\perp$. Their annihilator for the weighted pairing consists of the diagonal operators preserving $C_i$, exactly those constant on each component of its edges. Connectivity gives the whole space of dimension $7$ on the eight rows. A diagonal radical element satisfying the trace equation can be adjusted by a constant to vanish at the additional coordinate. The socle is generated by a product of total valuation $2$, obtained by multiplying a map supported on a single coordinate by a map in the opposite direction generating the projection onto that coordinate. In the quotient by the ideal generated by the $e_i$ with $i\in I$ there are therefore no loops and arrows in at most one direction between the two remaining vertices. The radical of this quotient has square $0$, so at least one of the two opposite corners vanishes. Lifting the factorisation to the order by Nakayama's lemma gives
\[
        L_{xy}=\sum_{i\in I}L_{xi}L_{iy}
          \quad\text{or}\quad L_{yx}=\sum_{i\in I}L_{yi}L_{ix}.
\]
The opposite lattice is its weighted trace dual.

In the corner corresponding to $I$, compare two systems of scalars in the fraction field taking each lattice to its image under the same permutation induced by the graph automorphism.
The valuations of their ratios are constant along each row by
preservation of the projections. Remove these row powers of $7$.
The remaining ratios have residues with alternating product $1$ on
every $4$-cycle. By the integral cycle calculation on $I$ these
residues are products of row and vertex scalars. This suffices for
adjoining $x,y$, since after normalisation each lattice between an omitted vertex and a vertex of $I$
contains $7$ times the full coordinate lattice. Hence one can
use either system of scalars in the residue calculation.

For distinct $i,j\in I$ and $s\in S_i\cap S_j\cap S_x$ let $c_{ijs}$ be the exponent of the projection of $L_{ij}$ at $s$. The bounds for $a_{is}-a_{js}$ are
\[
 \max(c_{ijs}-d_{js},-c_{jis})\le a_{is}-a_{js}
                 \le\min(c_{ijs},d_{is}-c_{jis}).
\]
Indeed $L_{ij}L_{jx}\subseteq L_{ix}$ gives the first upper bound. For the other use $L_{jx}L_{xi}\subseteq L_{ji}$, which gives $a_{js}+d_{is}-a_{is}\ge c_{jis}$. Reverse $i,j$ to obtain the lower bounds. For each $s$ set $a_{is}=0$ at the least $i\in I$ incident with $s$. The enumeration over $\mathbb{F}_7$ proceeds as follows.

Since the order is defined over $\mathbb{Z}_7$, the residue spaces can be taken over $\mathbb{F}_7$ before extending scalars. First choose $d_{is}\in\{1,2\}$ and the integers $a_{is}$ subject to these bounds. At a fixed $i$ the set of rows with $d_{is}=1$ cannot have size $1$, since the residue space projects onto every coordinate. Join any two rows in this set for each $i$ and require the resulting graph on the eight rows to be connected. This is necessary by the connectivity proved above. Multiplication by $L_{ij}$ induces maps between the scaled residue spaces, from $L_{jx}$ to $L_{ix}$ and from $L_{xi}$ to $L_{xj}$. Their possible nonzero coordinates are those for which, respectively,
\[
 c_{ijs}+a_{js}-a_{is}=0,\qquad
 c_{ijs}+d_{is}-a_{is}-d_{js}+a_{js}=0 .
\]
If one such coordinate has $d_{is}=1$ in the first target or $d_{js}=1$ in the second, then the corresponding map has two such coordinates, both with $d_{is}=d_{js}=1$. Indeed a single nonzero coordinate would give a forbidden axis by surjectivity of the source projection. With two such coordinates one can choose a multiplier nonzero on both, since two proper subspaces cannot cover a vector space. A source axis would give a target axis, and a target axis could be subtracted to give the other one. Here the same axis criterion applies to the reverse lattices by trace duality.

Let $\gamma$ denote the graph involution on the ordinary characters and projectives, obtained by inducing to $2.F_4(2).2$ and restricting back. It fixes $x,y$. For $i,j\in I$ solve for scalars $z_{si}$ so that the permutation followed by multiplication by $z_{sj}/z_{si}$ in the coordinate from row $s$ takes $L_{ij}$ onto $L_{\gamma i,\gamma j}$. As at $5$, use differences of valuations and ratios of residues. For $L_{ix}$ require $d_{\gamma i,\gamma s}=d_{is}$ and
\[
     a_{\gamma i,\gamma s}=a_{is}+\nu_7(z_{sx})-\nu_7(z_{si}),
\]
where $\nu_7$ is the $7$-adic valuation and $z_{sx}$ is common to all $i$ on row $s$. These conditions leave $1952$ lists of pairs $(a_{is},d_{is})$.

For each list enumerate the $C_i$ by reduced echelon matrices with full projections and exactly the indicated axes. Use increasing vertex order, taking the vertex $18$ with four common rows last. In each matrix take the pivot rows and the nonpivot columns in increasing order. Whenever a nonzero entry joins two previously separate components on the eight rows, scale it to $1$ by a new row scalar. This is possible along a forest and exhausts the changes of row scalars up to a common factor when the graph is connected. Require connectivity for the actual edges. For each basis vector $l$ of $L_{ij}$ require multiplication by the residues of $7^{a_{js}-a_{is}}l_s$, $0$ outside the intersection, to send $C_j$ into $C_i$. This also checks the reverse inclusions by trace duality. Finally require the permutation and the unit parts of $z_{sx}/z_{si}$ to take $C_i$ to $C_{\gamma i}$. After permuting the columns, compute its reduced echelon form again. Its pivots and the positions of its nonzero entries must agree with those for $C_{\gamma i}$. Each nonzero nonpivot entry then gives an equation on ratios of the eight unknown units modulo $7$. This leaves $63524$ choices of the spaces.

Of the $32$ pairs $i,j\in I$ with $|S_i\cap S_j|=2$, let $K_0$ consist of those with $S_i\cap S_j\subset S_x$ for which, on the first common row $s$,
\[
                 a_{is}+d_{js}-a_{js}=c_{ijs}
\]
or the reverse equality with $i,j$ interchanged holds. Every one of the other $32-|K_0|$ pairs has arrows in both directions. Indeed for a third vertex $l\in I$ incident with $s$ the difference $c_{ils}+c_{ljs}-c_{ijs}$ equals $(\delta_{il}+\delta_{lj}-1)/2$, a positive integer. A product attaining $c_{ijs}$ through $x$ requires both rows since the scaled residue space is a line with both projections nonzero. It gives the stated equality. Contragredience takes a product through $y$ to a product in the opposite direction through $x$. Multiplication by a diagonal radical raises the valuation. Take these $32-|K_0|$ pairs for $\mathcal{R}$ in~\eqref{ff:bound}. The pairs with one common row and those joining $I$ to $x,y$ ensure connectivity. If $h_0$ is the rank of the boundaries of $4$-cycles from $K_0$ and the edges at $x$, then the edges at $y$ add at least $7$ to the rank. Thus
\[
             32-|K_0|\le46-h_0-7,\qquad h_0\ge |K_0|+7 .
\]
The second inequality follows from independence of the cycles on $I$ and connectivity of the edges at $x$. Thus $h_0=|K_0|+7$. The counts before and after imposing this equality are
\[
\begin{array}{c|rrrrrrr}
 |K_0|&0&2&4&6&8&10&12\\\hline
 \text{before}&62608&264&368&270&8&4&2\\
 \text{after}&5888&144&100&70&4&4&2
\end{array}
\]
and $6212$ choices remain.

Let $S$ be the simple module numbered $4$ in the principal block, of dimension $1326$, and $U,V,W$ the faithful simple modules of dimensions $52,22100,46800$. The four Brauer characters are real, so the modules are self-dual. Brauer character multiplication gives $(U\otimes V)_1=S$, $(U\otimes S)_{58}=U\oplus V\oplus W$. For the second identity, the self-dual module $(U\otimes S)_{58}$ has each of the three self-dual composition factors with multiplicity $1$. Thus a simple submodule maps isomorphically onto the corresponding simple quotient, and splitting it off gives the assertion by induction. Tensor adjunction gives
\[
 \operatorname{Ext}^4(S,S)=\operatorname{Ext}^4(V,U\oplus V\oplus W)=0,
\]
since the heads of the first four syzygies of $V$ in the faithful block are, in order, the simples numbered $20,16,21$ and the direct sum of the simples numbered $17,18$. These follow from the projective covers computed below. Also $\mathrm{H}^7(F_4(2),k)=\mathrm{H}^8(F_4(2),k)=0$. Restriction embeds the cohomology into the $E$-invariants of the cohomology of $D$, and the exterior and polynomial degrees $(1,3),(0,4),(2,3)$ have scalar weights of exponents $-4,-4,-5$ modulo $6$, respectively, on taking the dual of the given action. To check these three vanishing conditions in order, compute the successive syzygies. For the current syzygy $M$ extend a basis of $MJ$ to a basis of $M$ at each vertex. The additional vectors give the projective cover. Gaussian elimination on the images of the projective bases gives a basis of the next kernel by keeping track of the linear dependencies. For each of the $6212$ choices form $L_{xy}$ by products through $I$ and $L_{yx}$ by trace duality, and then interchange the two directions. For the lattice formed by products the projection exponent on each row is the minimum of the sums of the two exponents. Divide the products of basis elements by the corresponding powers of $7$ and take their span modulo $7$. This suffices since the product lattice is stable under $L_{xx}$ and $L_{yy}$ and hence contains, after scaling, $7\mathcal{O}^8$. Use coordinatewise products in the resulting bases, reducing their coefficients modulo $7$. Requiring the absence of vertex $4$ in the head of the fourth syzygy of $S$ and of vertex $1$ in the heads of the seventh and eighth syzygies of $k$, in that order, gives
\[
            12424\longrightarrow 72\longrightarrow 48\longrightarrow 4 .
\]

The $36$ mutations of the faithful block give an endomorphism order of rank $437$. Number its vertices in the principal block order by the list above. In the original order of the ordinary characters of block $58$, the corresponding ordinary character indices in the principal block, with signs $(-1)^j$ for cohomological degree $j$, are
\[
\begin{gathered}
(-10,1,5,-25,-26,9,8,-12,-2,-3,-23,-24,-13,-14,\\
 -7,-6,17,16,-18,-19,22,15,20,21,4,-11,27).
\end{gathered}
\]
All $11631$ products of composable basis elements are integral. As at $5$, solve for one diagonal conjugation on $I$ and multiply each transformed basis matrix by the inverse of the corresponding principal block basis matrix. For all $147$ nonzero Hom lattices on $I$ the result is integral with unit determinant.

The four remaining choices give the two directions of factorisation for each of two systems of spaces $C_i$. Neither has a coordinate axis in any intersection of size greater than $1$. In order of vertices $12,13,15,16,17,18,19,20,21$ their dimensions are
\[
 (2,2,2,1,1,3,1,1,2),\qquad (1,1,1,2,2,1,2,2,1).
\]
Compare the lattices into $x$ with those into vertices $10$ and $11$, respectively, of the renumbered endomorphism order. Set the incoming projection exponent from the least vertex of $I$ on each shared row to $0$ by scaling at the omitted vertex. The projection exponents then agree in both cases. To compare the reduced echelon matrices, divide corresponding nonzero entries by one another and solve for the ratios of the eight row scalars as above. For one choice of bases the units multiplying the coordinates of the endomorphism order, on the eight shared rows in increasing order, are respectively
\[
            (1,1,5,1,6,5,5,3),\qquad (1,1,6,4,3,1,1,1).
\]
On the endomorphism order the symmetrising trace with the weights of the principal block pairs opposite lattices perfectly. Indeed the Gram matrices on opposite bases have integral entries and unit determinants. Transposition interchanging the two additional vertices and their two rows preserves the order after diagonal conjugation. To see this, solve for differences of valuations and ratios of units on the incidence graph. There are $344$ equations on valuations and $160$ on residues. Substitution on bases of all $211$ nonzero lattices gives equality. The reverse lattices are determined by trace duality, and those at the other vertex by contragredience, allowing independent row scalings there. In each direction the products through $I$ have rank $8$ after reduction in the corresponding Hom lattice, so they generate both $L_{xy}$ and $L_{yx}$. This determines all $211$ nonzero lattices up to interchanging the two vertices and their two additional rows.

Exchange the two classes in each fibre of size~$2$ in the
fusion into $2.F_4(2).2$. Applying this permutation to the
ordinary characters and comparing the columns of the decomposition
matrix gives the action of the graph automorphism on the
projectives of the faithful block. In its numbering this is
\[
 (4\,5)(6\,7)(8\,9)(12\,13)(14\,15)(17\,18).
\]
This permutation preserves the set of summands replaced at
each mutation.
The lists of ordinary characters and projectives for the $36$
mutations intertwine the graph automorphisms for either
correspondence, since $10,11$ and the two additional rows are
fixed separately in the principal block.

The boundaries of the $4$-cycles used in
Section~\ref{ff:orders} generate the integral cycle lattice.
On $I$ this follows from the $32$ elementary divisors equal to
$1$, since the rank is $75-19-25+1=32$. For each $j=x,y$ the
following pairs of rows give $4$-cycles with vertices $i,j$ by
row reduction of the residue spaces as in Section~\ref{ff:orders}.
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c|ccccccc}
i&15&16&12&17&13&18&20\\ \hline
 &(18,22)&(18,23)&(18,25)&(19,24)&(19,26)&(22,27)&(24,27)
\end{array}
\]
These pairs form a tree on the eight common rows. The differences
along the edges of this tree generate all integral vectors of
sum $0$ on the eight rows. Subtracting integral multiples of
the corresponding boundaries at $x$ and $y$ therefore leaves
a cycle on $I$, by the description of the coefficients above.
This gives $32+7+7=46$ generators. The decomposition matrix has
rank $21$ modulo $7$. Thus the actions of the graph automorphism
agree up to inner automorphisms by Section~\ref{ff:orders}.

Compose this equivalence with the invariant equivalence for the principal block at $q=2$ and with the isomorphism between the two local blocks given by the central characters of $C_2$. Corollary~\ref{cor:cyclic} now proves Theorem~\ref{ff:main}.

\section{Groups of types \texorpdfstring{$\mathsf{E}_6$, $^2\mathsf{E}_6$ and $\mathsf{E}_7$}{E6, twisted E6 and E7}}\label{e67:sec}\label{gr:15}

Write $q=r^a$ with $r$ prime. Let $\mathbf{G}_0$ be simple
and simply connected, with Frobenius map $F$, and write
$G_0=\mathbf{G}_0^F$. The table gives the value of $x$ for
which the part of $|G_0|$ prime to $r$ is
$\prod_m|x^m-1|$, the order of the centre and the fundamental
degrees $m$ of the Weyl group. See~\cite[Tables~1.2--1.3]{GM20}.
\[
\begin{array}{c|c|c|l}
 G_0&x&|\Zent(G_0)|&\text{degrees}\\\hline
 E_{6,\mathrm{sc}}^\epsilon(q)&\epsilon q&(3,q-\epsilon)&2,5,6,8,9,12\\
 E_{7,\mathrm{sc}}(q)&q&(2,q-1)&2,6,8,10,12,14,18
\end{array}
\]
Here $\epsilon=-1$ denotes the twisted group.

\begin{proposition}\label{e67:main}
Let $G,b$ satisfy~\eqref{eq:sector}, and suppose that $G/\Zent(G)$ is simple of type $\mathsf{E}_6$, $^2\mathsf{E}_6$ or $\mathsf{E}_7$. Then $b$ satisfies~\eqref{eq:brauercompat}, the condition in~\cite[(1.1)]{GradedReduction}.
\end{proposition}

\subsection{The obstruction to compatibility with the Brauer map}\label{gr:15.1}

Let $G\trianglelefteq A$ with $p\nmid|A:G|$, and let $b$ be
an $A$-invariant block with abelian defect group $D$. With
$U,V,R,S,\Gamma$ as in Section~\ref{sec:introduction} let
$K=\operatorname{supp}\overline{\mathcal{C}}(U)$. By
\cite[Lemmas~2.5 and~2.6]{GradedReduction} this is the normal subgroup
of degrees in which conjugation on $R$ by a homogeneous unit
of $U$ is inner. By \cite[Lemma~2.8]{GradedReduction} the Brauer map
induces an isomorphism
$\overline{\mathcal{C}}(U)\simeq\overline{\mathcal{C}}(V)$,
so the same description holds for $S$ and $V$. Let $T$ be a
two-sided tilting complex for $R$ and $S$ such that
$ {}^gT\cong T$ in the derived category of $(R,S)$-bimodules
for every $g\in\Gamma$.

\begin{lemma}\label{e67:quot}
There is a class in $\mathrm{H}^2(\Gamma/K,k^\times)$ which vanishes
if and only if $T$ is isomorphic to the identity component of
a graded derived equivalence compatible with the Brauer map.
Its inflation is the obstruction of Lemma~\ref{lem:coherence}.
In particular the class vanishes if $\Gamma/K$ is cyclic.
If $\Gamma$ is abelian, it suffices to check that lifts of
generators of $\Gamma$ commute in the central extension
representing the inflated class.
\end{lemma}
\begin{proof}
In degree $g$ consider the set of isomorphisms
\[
                 U_g\otimes_R T\longrightarrow T\otimes_S V_g
\]
in the derived category, modulo multiplication by
$1+J(\Zent(R))$. For two isomorphisms of degrees $g$ and $h$,
apply the second and then the first to
$U_g\otimes_R U_h\otimes_R T$ and use multiplication in $U$
and $V$. Tensoring on the right by $V_{g^{-1}}$ gives the
maps $ {}^gT\to T$ of Lemma~\ref{lem:coherence}, with the
same multiplication. Since $\End(T)=\Zent(R)$ in the derived
category of bimodules and the action on its residue field $k$ is
$k$-linear, this gives the central extension of $\Gamma$ by
$k^\times$ representing the obstruction in
that lemma.

For $i\in K$ choose a unit $u\in\mathcal{C}(U)_i$.
Both $u$ and $u^{-1}$ are fixed by $D$, so
$v=\Br_D(u)$ is a unit in $\mathcal{C}(V)_i$ by
multiplicativity and equivariance. Define $s_u$ by sending
$u\otimes t$ to $t\otimes v$. This is a bimodule isomorphism
since $u$ and $v$ centralise $R$ and $S$, respectively.
Another choice is $zu$ with $z\in\Zent(R)^\times$.
The left action of $z$ and the right action of $\Br_D(z)$
have equal residues, since the two resulting maps from the
local algebra $\Zent(R)$ to $k$ are unital $k$-algebra maps.
Hence the class of $s_u$ is independent of $u$, and
multiplicativity of $\Br_D$ gives a splitting over $K$.

To prove that its image is normal, write
$\psi_g$ for any of the isomorphisms in degree $g$.
Choose $a\in\Norm_A(D)$ representing $g$. Right multiplication
$m_u\colon U_g\to U_{gi}$ by $u$ is also left multiplication by
$ {}^a u$, since $U_g=R ab$ and $ {}^a u$ centralises $R$.
Likewise $m_v\colon V_g\to V_{gi}$ is left multiplication by
$ {}^a v=\Br_D({}^a u)$. Both are bimodule isomorphisms.
Write $\star$ for the product of these isomorphisms. Then in the
derived category
\[
 (\psi_g\star s_u)(m_u\otimes1)
    =(1\otimes m_v)\psi_g
    =(s_{{}^a u}\star\psi_g)(m_u\otimes1).
\]
Cancellation proves normality after reduction, also when $K$
is noncentral.

Quotienting by the image of the splitting gives a central
extension of $\Gamma/K$ by $k^\times$. The fibre product of this extension with $\Gamma$ over
$\Gamma/K$ is the original extension, by the map
given by the projections to $\Gamma$ and to the quotient
extension. Under this map the chosen lifts of $K$ have
second coordinate $1$. A splitting of the quotient extension
therefore gives a splitting over $\Gamma$ extending the
chosen one over $K$.

For representatives in the derived category the remaining
obstruction to the multiplication identities lies in
$\mathrm{H}^2(\Gamma,1+J(\Zent(R)))$. This group vanishes by the
radical filtration and averaging, since $p\nmid|\Gamma|$.
Adjusting the representatives by elements of $1+J(\Zent(R))$ preserves
their residues. Lemma~\ref{lem:coherence} gives a complex $X$
inducing the graded equivalence.

Compare the two maps on the centralisers. More
explicitly, for $i\in K$ write $v=\Br_D(u)$. Under the adjusted
isomorphism in degree $i$, the maps given by $u$ on the left and $v$
on the right differ on $T$ by an element of $1+J(\Zent(R))$.
The equivalence in degree~$1$ maps this group isomorphically onto $1+J(\Zent(S))$. Thus $\phi_X(u)v^{-1}$ has residue $1$, by
the defining equality for $\phi_X$ on the identity component.
The classes of the units $u$ span the nonzero homogeneous
components of $\overline{\mathcal{C}}(U)$ by
\cite[Lemma~2.5(i)]{GradedReduction}. Hence
$\overline\phi_X=\overline{\Br}_D$ as required. Conversely,
for a graded derived equivalence compatible with the Brauer
map, the identity $\overline\phi_X(u)=\overline{\Br}_D(u)$
on the classes of these units means that its splitting over
$\Gamma$ restricts to the class of $s_u$ at each $i\in K$.
It therefore induces a splitting over $\Gamma/K$.

For the last two assertions, a central extension of a finite cyclic group by $k^\times$ splits since a lift of a generator can be multiplied by a scalar to give it the order of the generator. If $\Gamma$ is abelian and the indicated lifts commute, the extension of $\Gamma$ is abelian. So is its quotient, the extension of $\Gamma/K$. Decompose $\Gamma/K$ as a direct product of cyclic groups and adjust a lift of each generator as above. The resulting commuting lifts give a splitting.
\end{proof}

\subsection{Blocks with abelian defect groups of maximal rank at good primes}\label{e67:full}\label{gr:15.2}

Let $p\ge5$ be different from $r$ and let $d=\operatorname{ord}_p(q)$.
Here the rank of an abelian defect group is its $p$-rank.
Consider $G=G_0/Z$ with $Z\leq\Zent(G_0)$.

\begin{proposition}\label{e67:regular}
For each entry in the column indexed by $d$ in the table,
every block with abelian defect group of the indicated rank
satisfies~\eqref{eq:brauercompat}.
\[
\begin{array}{c|ccccc}
 &1&2&3&4&6\\ \hline
 \mathsf{E}_6&6&4&3&2&2\\
 {}^2\mathsf{E}_6&4&6&2&2&3\\
 \mathsf{E}_7&7&7&3&-&3
\end{array}
\]
When the entry is $2$, every noncyclic defect group has this rank.
\end{proposition}

\begin{proof}
Use the chain $1,3,4,5,6$ extended by $7$ in type $\mathsf{E}_7$, with $2$
joined to $4$. Write $\sigma=(16)(35)$ in type $\mathsf{E}_6$. Set
\[
   c=146235\quad(\mathsf{E}_6),\qquad c=1462357\quad(\mathsf{E}_7),
\]
where a digit denotes the corresponding simple reflection. Write
$h=12,18$, respectively. For each entry of the table take the
torus of type $w=c^{h/d}$, so the action on its cocharacters
is $q\omega$ with $\omega=w\delta$, $\delta=\sigma$ in
twisted type and $1$ otherwise. The following are the characteristic
polynomials of $\omega$, with the same columns as above.
\[
\begin{array}{c|ccccc}
 \mathsf{E}_6&\Phi_1^6&\Phi_2^4\Phi_1^2&\Phi_3^3&
                  \Phi_4^2\Phi_1^2&\Phi_6^2\Phi_3\\
 {}^2\mathsf{E}_6&\Phi_1^4\Phi_2^2&\Phi_2^6&\Phi_3^2\Phi_6&
                  \Phi_4^2\Phi_2^2&\Phi_6^3\\
 \mathsf{E}_7&\Phi_1^7&\Phi_2^7&\Phi_3^3\Phi_1&-&\Phi_6^3\Phi_2
\end{array}
\]
Indeed the simple reflection $s_i$ subtracts the $i$th row of the
Cartan matrix from the $i$th row of the identity. Multiplication
gives $c^{h/2}=w_0$, equal to $-\sigma$ or $-1$, respectively.
The words for $c^{h/2}$ have lengths $36$ and $63$, the
numbers of positive roots. Thus the words for $d>1$ are
reduced, being initial segments of these words. For $d=1$
use the empty word.

For regularity, let $A_0$ be the adjacency matrix and let $\rho$
be a positive eigenvector of $A_0$ for its largest eigenvalue
$2\cos(\pi/h)$. The characteristic polynomials of $A_0$
in types $\mathsf{E}_6,\mathsf{E}_7$ are respectively
$X^6-5X^4+5X^2-1$ and $X^7-6X^5+9X^3-3X$.
The vector $\rho$ may be chosen with real algebraic coordinates. The simple root values on $\rho$ are the entries of
$(2-A_0)\rho$, all positive. Multiplication in the two colour
classes gives $c+c^{-1}=A_0^2-2$. Hence $c$ acts on the real
plane spanned by $\rho,c\rho$ with eigenvalues $\exp(\pm2\pi\mathrm{i}/h)$. The automorphism
$\delta$ preserves the unique positive eigenline of $A_0$ and
has finite order, so it fixes $\rho$. Since it commutes with $c$,
it fixes this plane pointwise. Consequently
for $d>2$ the vector
\[
 \rho-\frac{\mathrm{i}(c-c^{-1})\rho}{2\sin(2\pi/h)}
\]
is an eigenvector of $\omega$ for $\exp(2\pi\mathrm{i}/d)$.
Its real part is $\rho$. For $d=1,2$ take $\rho$ itself.
Every primitive $d$th eigenvalue has a regular vector by Galois conjugacy.

Write $T$ for the rational torus in $G_0$ and $P=T_p$.
Let $\xi\in\mathbb{Z}_p^\times$ be the $d$th root of unity
lifting $q^{-1}\bmod p$. Since $\omega$ has order prime to
$p$, the projector onto its $\xi$-eigenspace is integral over
$\mathbb{Z}_p$. Its rank $j$ is the entry in the table.
On the complementary summand $q\omega-1$ is invertible.
On the eigenspace,
$v_p(q\xi-1)=v_p(q^d-1)$, since $p\nmid d$ and $q\xi\equiv1\bmod p$.
Taking fixed points on the $p$-power torsion of the algebraic
torus gives $P=C_{(q^d-1)_p}^j$, and $P[p]$ corresponds to
the reduction of this eigenspace.

Its pointwise stabiliser $J$ in $W$ is trivial.
If $p\nmid|J|$, average over $J$. This projector commutes with
the eigenprojection since $\omega$ normalises $J$. Their product
has rank $j$ after reduction, hence also in characteristic $0$.
Thus $J$ fixes a regular vector and is trivial. If $j$ is the
absolute rank, use instead that the principal congruence subgroup
of $\mathrm{GL}_j(\mathbb{Z}_p)$ is torsion-free. In the other cases
the orders $51840,2903040$ of the two Weyl groups leave only the
following possibilities. At $5$ with $j=4$ in type $\mathsf{E}_6$, or at
$7$ with $j=3$ in type $\mathsf{E}_7$, an element of order $p$ has
precisely one nontrivial rational cyclotomic constituent. Its
intersection with the coroot lattice over $\mathbb{Z}_p$ is
saturated and free of rank $1$ over the discrete valuation
ring $\mathbb{Z}_p[\zeta_p]$. Modulo $p$ this lattice therefore
has fixed space of dimension $1$, since
$p\mathbb{Z}_p[\zeta_p]=(1-\zeta_p)^{p-1}\mathbb{Z}_p[\zeta_p]$.
The quotient lattice has rank $n-p+1$, with $n$ the absolute
rank. The dimension of the entire fixed space is thus at most
$n-p+2<j$.
For $d=4$, $p=5$ in type $\mathsf{E}_6$ the following short calculation
covers both forms. Start with the identity and adjoin all right
products by $s_i$, omitting repetitions, to obtain $51840$
integral matrices. For each $\delta=1,\sigma$ and $a=2,3$ form
$Q=\sum_{i=0}^3(a c^3\delta)^i$ modulo $5$. In each of the four
enumerations just one matrix $M$ satisfies $MQ=Q$. Here $Q/4$ is
the required projection for $q\equiv a$. This proves the claim.
Every root trivial on $P[p]$ would have its reflection in $J$,
so the connected centraliser of $P[p]$ is the underlying torus.
Any further component would give an element of $J$ by normalising
this torus. Thus the whole algebraic centraliser is the torus.

For a fundamental degree $m$ with $p\mid x^m-1$,
\[
 v_p(x^m-1)=v_p(q^d-1)+v_p(m).
\]
Indeed $\operatorname{ord}_p(x)$ divides $m$, and replacing $q$
by $-q$ leaves the valuation at the respective orders unchanged
by factoring $q^{2d}-1$ if $d$ is odd, or using
$q^{d/2}\equiv-1\bmod p$ if $d$ is even. There are $j$ such
degrees. By the table, $P$ is Sylow except when $j=n$ and
$p\mid |W|$. In these cases $q\omega$ acts by $q$ or $-q$,
and $|G_0|_p=|P||W|_p$ with $|W|_p=p$. The full Weyl group
occurs in the rational normaliser by Lang's theorem.
In a Sylow subgroup there, an elementary abelian subgroup
outside $P$ meets $P$ in a subspace of $P[p]$ fixed by a
Weyl group element of order $p$. Its rank is therefore at
most $n-p+3<n$. In every case an abelian defect group of
rank $j$ contains $P[p]$ up to conjugation, hence lies in $T$
and has centraliser $T$. In a maximal pair the block of the
centraliser then has the same defect group, necessarily $P$.
The rational Weyl group itself may have order divisible by
$p$, but the stabiliser of this block is the inertial
quotient, of order prime to $p$. When $j=2$ the group $P$
is Sylow, so every noncyclic defect group has rank $2$.

First apply Lemma~\ref{reg:torus} in $G_0$. The eigenvector
constructed above is regular also for $w=1,w_0$. The lemma
uses the summand for the individual $p'$-character of the
torus in the maximal pair. By
\cite[Definition~5.12.1 and Theorem~5.12.2]{ar250104113}
each outer class of $G_0$ has a representative induced by an
isogeny commuting with $F$ and having purely inseparable kernel.
Such an isogeny is bijective on geometric points. Composing with
inner conjugations gives every automorphism of $G_0$.
This proves~\eqref{eq:brauercompat} in $G_0$.

Now let $G=G_0/Z$. All automorphisms of $G$ lift uniquely
to $G_0$, by the universal central extension and perfection. For the list of groups with exceptional Schur multiplier see~\cite[Chapter~5, Table~1]{ar12116350}.
For $ {}^2E_6(2)$ the kernel from the universal central extension
to $G_0$ is the characteristic Sylow $2$-subgroup of the
multiplier $C_2^2\times C_3$, by the
\href{https://brauer.maths.qmul.ac.uk/Atlas/exc/TE62/}{\emph{Atlas} entry for $ {}^2E_6(2)$}.
In particular the lifts of a group of automorphisms form an action.

By \cite[Theorem~1.3]{GradedReduction} it suffices to consider $G\rtimes P_1$
for each maximal $p'$-subgroup $P_1$ of $\Aut(G)_b$. In $G_0\rtimes P_1$
take the block of $G_0$ corresponding to $b$ under the
idempotent $|Z|^{-1}\sum_{z\in Z}z$. Since $p\nmid |Z|$, a defect group of this
block maps isomorphically to a defect group of $b$. The result
for $G_0$ therefore applies. By \cite[Lemma~3.1]{GradedReduction} projection
on the group algebras of the extension and the normaliser gives the
required graded derived equivalence compatible with the Brauer
map for $b$ and $G\rtimes P_1$.
\end{proof}

\subsection{Sylow subgroups of \texorpdfstring{$\mathsf{E}_7$}{E7} when \texorpdfstring{$d=4$}{d = 4}}\label{gr:15.3}
\label{e67:quartic}

Let $p\ge5$ and $d=4$, the case omitted from the table.
The connected centraliser of the Sylow subgroup in the
algebraic group has derived group of type $\mathsf{A}_1^3$. Apply
the argument of Lemma~\ref{sm:ordorth} to summands of the
complex for a Borel subgroup, then use transitivity of induction
for the Levi subgroup.

Let $I=\{2,5,7\}$ and
\[
 v=1342546576,\quad c=v^3,\quad u=34254,\quad
 h=1342543165423456765423456 .
\]
Write $W_I=\langle s_i:i\in I\rangle$, $V_I$ for the span of
these simple roots and $N_I$ for the subgroup of $W$ permuting
these simple roots. The group $W_I$ is elementary abelian of order
$8$. Then
\[
 c=uh=hu,\quad c^2=w_0w_I,\quad
 (\ell(u),\ell(v),\ell(h),\ell(c))=(5,10,25,30),
\]
where $w_I$ is the longest element of $W_I$. The permutations of
$I$ by $u,v$ are $(2\,5),(2\,5\,7)$ respectively. Thus $c$ is
the identity on $V_I$ and its square is $-1$ on $V_I^\perp$.
Moreover
\begin{equation}\label{e67:ribbons}
        \Cent_{N_I}(c)=\langle u,v\rangle,\qquad
        |\langle u,v\rangle|=96 .
\end{equation}
To check these calculations start with the simple roots and close
under the seven reflection matrices to get $126$ roots. Count
positive roots sent to negative roots for the lengths. The $24$
roots perpendicular to $V_I$ form a system of type $\mathsf{D}_4$.
Indeed the positive roots of this system which are not sums
of two positive roots in it have coordinates
\[
\begin{array}{cc}
 (1,0,0,0,0,0,0), & (0,0,1,0,0,0,0),\\
 (0,1,1,2,1,0,0), & (0,1,1,2,2,2,1).
\end{array}
\]
The first has inner product $-1$ with each of the others,
which are mutually orthogonal. The action of $N_I$ on this
root system is faithful, since the pointwise stabiliser of
$V_I^\perp$ is $W_I$ and $N_I\cap W_I=1$. Thus
$|N_I|\le1152$. Closing the identity under right multiplication
by $u,v$ gives $96$ matrices. Including also the reflections in
the $24$ roots gives $1152$ matrices, of which $96$ commute with
$c$. This gives~\eqref{e67:ribbons}.

\begin{lemma}\label{e67:clean}
Let $a=\prod_{i\in J}s_i$ for $J\subseteq I$, and $w=ac$.
Let $\mathbf{T}$ be the reference maximal torus. On the cover
$Y(\dot w)$ take the summand of $R\Gamma_c(Y(\dot w),k)$
for a character of the $p'$-part of $\mathbf{T}^{wF}$ acting
on the right. Suppose that for each $i\in J$ its restriction
to $\alpha_i^\vee(\mu_{q+1})$ is nontrivial. Then this summand
has no self-morphisms of nonzero degree in the derived category
of left $kG_0$-modules.
\end{lemma}
\begin{proof}
Let $A$ be the extension by zero from the $w$-stratum in
the proof of Lemma~\ref{sm:ordorth}, with the chosen summand
of the regular local system and shift $[\ell(w)]$.
Here $\delta=1$. For the piece of~\eqref{sm:ordmackey}
indexed by $x$ to contribute, it is necessary that
\[
                xw\le wx,\qquad xw^{-1}\le w^{-1}x .
\]
Take $\rho$ in the relative interior of the dominant face for $I$.
Then $\rho\in V_I^\perp$ and $(w+w^{-1})\rho=0$. The two
decreases of $y\mapsto(\rho,y\rho)$ along these inequalities
are nonnegative and their sum is
$(\rho,(x(w+w^{-1})-(w+w^{-1})x)\rho)=0$.
At each increasing step $y\mapsto s_\beta y$
for a positive root $\beta$ the decrease is
$2(\rho,\beta)(\rho,y^{-1}\beta)/(\beta,\beta)$. Thus $\beta$ or
$y^{-1}\beta$ belongs to the subsystem on $I$. In particular
$xw$ and $wx$ are in the same $W_I$-double coset. Thus
$xw=b_1wx b_2$ for $b_1,b_2\in W_I$, and $x$ conjugates
$wb_2^{-1}$ to $b_1w$. Both belong to $cW_I$, all of whose
elements square to $c^2$ since $c$ centralises $W_I$.
Thus $x$ preserves the two eigenspaces $V_I,V_I^\perp$
of $c^2$. On $V_I$ the element $c$ is trivial, and on
$V_I^\perp$ both conjugate elements act as $c$. Hence $x$
commutes with $c$. The roots in
$V_I$ are precisely those of $I$ and their negatives, so write
\[
          x=\alpha n,\qquad \alpha\in W_I,\quad n\in\Cent_{N_I}(c).
\]
Let $t=nc=cn$. After applying adjunction on the right, the two
support bounds are
\begin{equation}\label{e67:interval}
       xw=\alpha\,{}^na\,t\ \le y\le\
                           a\alpha\,t=wx .
\end{equation}
The interval is in $W_I t$ since the projection onto minimal
left coset representatives is order preserving. Within this
coset the order is inclusion of subsets of $I$, since $t\in N_I$.
At equality of the ends, the proof of Lemma~\ref{sm:ordorth}
gives concentration in degree $0$. Indeed both shifts on the
stratum are $[\ell(xw)]$ and the first local system is a
summand of the regular one.

Suppose the ends differ. Then $nJ\ne J$. Since these sets
have equal size, choose $j\in nJ\setminus J$. Let $s=s_j$
and $s'=n^{-1}sn=t^{-1}st$, a simple reflection indexed by $J$.
By~\eqref{e67:interval}, $s$ occurs in $\alpha$, since otherwise
it would occur on the left of the inequality but not on the right.
As $xs'=sx$ and $n\in N_I$, $x=x's'$ with
$\ell(x')=\ell(x)-1$. Also $ws'$ has length $\ell(w)-1$.

The claim is that $R_{(\dot s')^{-1}}^!A$ is an extension by
zero from the stratum $ws'$, with shift $[\ell(ws')]$.
For this support calculation one may work on
$\mathbf{G}_0/\mathbf{U}$ and filter the local system on the torus by
Kummer local systems of rank $1$ as in Lemma~\ref{sm:ordorth}.
The corresponding characters of the torus acting on the right are nontrivial on the coroot of $s'$.
Indeed $wF$ acts there by the power $-q$. The fibre product of this
coroot with the torsor for $a\mapsto a\,wF(a)^{-1}$ is the pushout
of $v\mapsto v^{q+1}$ by the coroot homomorphism
$\mu_{q+1}\to\mathbf{T}^{wF}$. Passing from the left to the
right torus coordinate inverts the character on this coroot,
since $w$ negates it. In particular the character is still
nontrivial, of order dividing $q+1$, prime to $p$ and $r$.

Consequently the $!$- and $*$-transforms for the inverse lift
of $s'$ agree on $A$. Indeed, in the compactification in rank $1$
of Lemma~\ref{sm:ordorth}, take local affine coordinates $a_1,a_2$
on the projective line of flags, the first coordinate for the
initial flag. With $a_1$ fixed, the determinant is $a_2-a_1$
up to an invertible factor. The original complex depends
only on the initial flag in these coordinates, apart from
the torus factor. The nontrivial Kummer local system in the
difference has zero derived direct image on the diagonal,
so its extension is clean. By successive extensions this holds also for the original local system. For each character factor, length
additivity for $w=(ws')s'$ expresses the standard object for
$w$ as the right $!$-transform for $s'$ of the standard
object for $ws'$ with the character for the right action of the torus transformed by $s'$. The right
$*$-transform for $(\dot s')^{-1}$ cancels this last step by
the inversion formula in Lemma~\ref{sm:ordorth}. This proves
the claim on successive quotients and hence by extensions.

In the calculation of~\eqref{e67:interval}, write
$\dot x=\dot x'\dot s'$ using the split pinning, so
$F(\dot x)=\dot x$. Length additivity gives
$R_{\dot x}^*=R_{\dot s'}^*R_{\dot x'}^*$. Adjunction for
the last step and commutation of the $!$-transforms give
\[
 \operatorname{RHom}(L_{\dot x}^! A,R_{\dot x}^* A)
   \simeq
 \operatorname{RHom}(L_{\dot x}^!R_{(\dot s')^{-1}}^! A,
                              R_{\dot x'}^* A).
\]
The new support bounds require
\[
                      xws'\le wx' .
\]
But $s$ and $s'$ commute with $w$ and $xs'=sx$. Thus $xws'=s\,xw$
contains $s$ in its $W_I$-part, whereas $wx'=s\,wx$ does
not. This contradicts the order in $W_I t$ and proves
the lemma.
\end{proof}

\begin{proposition}\label{e67:four}
Let $G=E_{7,\mathrm{sc}}(q)/Z$ with $Z$ central, $p\ge5$ and
$\operatorname{ord}_p(q)=4$. Then every block of $kG$ satisfies~\eqref{eq:brauercompat}.
\end{proposition}
\begin{proof}
Work first in the simply connected group. Give the standard Levi subgroup $\mathbf{L}_I$ the rational structure $F_c=\operatorname{Int}(\dot c)F$. Choose $z$ with $z^{-1}F(z)=\dot c$ and let $\mathbf{L}=z\mathbf{L}_Iz^{-1}$. Set $L=\mathbf{L}^F$ and
$D=(\Zent^\circ(\mathbf{L})^F)_p$. Then
\[
 D=C_{(q^2+1)_p}^2,\qquad
 [\mathbf{L},\mathbf{L}]^F\simeq\mathrm{SL}_2(q)^3 .
\]
Indeed $c$ fixes $I$ pointwise and has characteristic
polynomial $\Phi_4^2$ on $V_I^\perp$. The root subgroups
for $I$ are stable, and conjugating by the geometric torus
removes the scalar factors in the action of $F_c$ on them, by
Lang's theorem. Of the fundamental degrees only $8$ and $12$
are divisible by $4$, and each contributes $(q^2+1)_p$ to
the $p$-part of the group order. Hence $D$ is Sylow.

The algebraic centraliser of $D[p]$ is $\mathbf{L}$. To verify this,
on $V_I^\perp$ the $q^{-1}$-eigenspace of $c$ modulo $p$
is a plane. Since $c$ preserves the form and $q^{-2}=-1$
modulo $p$, this plane is totally isotropic. The decomposition
is nondegenerate modulo $p$, since the determinants on the
full root lattice and on $I$ are $2$ and $8$. Thus the plane
is its own orthogonal complement in $V_I^\perp$.
The projection of a root outside the subsystem has squared length
\[
                   2-\tfrac12\sum_{i\in I}(\alpha,\alpha_i)^2,
\]
nonzero modulo $p$ since the sum is at most $3$. This gives
the connected centraliser. For components take a representative
normalising the reference torus, then adjust by $W_I$ to lie in
$N_I$. The pointwise stabiliser in $N_I$ of the reduced plane is
normalised by $c$ and has order prime to $p$ by the calculation
above. As in Proposition~\ref{e67:regular} it fixes the
lifted eigenspace pointwise. The matrices are rational
and the two eigenvalues are conjugate over $\mathbb{Q}$,
so it also fixes the other eigenspace. Thus it acts
trivially on $V_I^\perp$ and is trivial.

Consequently $L=\Cent_{G_0}(D)=D\times K_0$. Indeed the
central Sylow subgroup has a complement by Schur--Zassenhaus,
and the complement consists of all $p'$-elements, so is
characteristic. For $N=\Norm_{G_0}(D)$,
$N/L=\Cent_{N_I}(c)$ by Lang's theorem on $\mathbf{L}$.
Indeed $D$ is characteristic in $L$ and determines $\mathbf{L}$.
The algebraic normaliser modulo $\mathbf{L}$ is $N_I$, with
Frobenius acting by conjugation by $c$. Every noncyclic
subgroup of $D$ contains $D[p]$, so has centraliser $L$.
A maximal Brauer pair for such a defect group would give a
block of $L$ with that defect group. Every block of $L$ has
defect $D$, so every noncyclic defect group is conjugate to $D$.

Let $Y_P$ be the parabolic Deligne--Lusztig variety for $c$ and $\mathbf{P}_I$,
with $L$ acting on the right. After conjugation by $z$ it is
\[
 Y_P=\{g\mathbf{V}:g^{-1}F(g)\in\mathbf{V} F(\mathbf{V})\},
 \qquad \mathbf{V}={}^z\mathrm{R}_u(\mathbf{P}_I).
\]
Fix a maximal pair $(D,f)$ for a block of full defect
and let $i$ be a primitive idempotent of $kK_0f$. Thus
$kLi$ is the projective cover of the unique simple
$kLf$-module. Use Rickard's complex~\cite[Definitions~2.3 and~3.1, Theorem~3.2]{Rick94} for the action of $G_0\times L$ on $Y_P$, with the right action written using inverses. The claim is that $C=R\Gamma_c(Y_P,k)i$ satisfies
the hypotheses of Lemma~\ref{sm:toruscompat}.

\emph{Vanishing.}
For $a$ as in Lemma~\ref{e67:clean}, $c$ preserves $I$ and
$\ell(ac)=\ell(a)+\ell(c)$. Thus Digne--Michel
\cite[Proposition~7.19(i)]{ar11104863}, with the empty
subset of $I$ for the Borel subgroup, give
\[
 R\Gamma_c(Y(\dot a\dot c),k)\simeq
 R\Gamma_c(Y_P,k)\Ltensor_{kL}R\Gamma_c(Y_{\mathbf{L}_I}(\dot a,F_c),k).
\]
Indeed the variety on the left is the quotient of the product
by the diagonal action of $L$, which has trivial stabilisers. Push the constant sheaf
forward along this finite torsor and take derived coinvariants.
On each geometric fibre the module is regular, so the
augmentation gives the constant sheaf in degree $0$. A free
resolution of the trivial module, finite in each degree, computes
the tensor product also after taking cohomology with compact
support. This follows by the projection formula on finite
truncations, since finite cohomological dimension makes each
degree independent of sufficiently negative terms. The formula
now follows by K\"unneth.

In fact, $kLi$ is a direct summand, up to shift, of the
second complex for some $a$ and some character as in
Lemma~\ref{e67:clean}. Write $H=[\mathbf{L},\mathbf{L}]^F$.
In the coordinates for $F_c$, projection onto the quotient
torus by the derived subgroup partitions the Levi cover into
open and closed parts indexed by $L/H$, transitively permuted
by $L$. Indeed for each representative $g$ of a point on the cover, the image of $g^{-1}F_c(g)$ in this torus
is $1$, since $\dot a$ lies in the derived group. The part
above $1$ is the product of the three covers in rank $1$ since
the derived group is simply connected and contains the
unipotent radical of the Borel subgroup in the Levi.
Surjectivity onto the rational points of the quotient
torus follows from Lang's theorem. Thus the cohomology is induced
from $H$ and is projective over $kL$, as $p\nmid |H|$.
This holds also for a summand cut out by a character of the
$p'$-part of the right torus. The complex splits as the sum of its shifted
cohomology modules in the left derived category.

Choose a simple constituent on $H$ of the simple head of $kLi$.
For each of its three factors choose the split cover if the
factor is in the principal series, and otherwise the nonsplit
cover with a nontrivial right character. Let $J$ be the set
of positions with a nonsplit cover. This choice
also works for quadratic characters. In $\mathrm{SL}_2(q)$ the
character groups of the two tori
have orders $q-1,q+1$. By~\cite[Proposition~2.2.7]{GM20} split induction is ordinary induction
from the Borel subgroup. The nonsplit cover is the smooth connected affine
curve $\det(v,F_qv)=1$. In slope coordinates it is a Kummer cover
with equation $x^{q+1}(t^q-t)=1$, hence connected by a simple
zero of $t^q-t$. Its top cohomology with compact support is
trivial as a representation of the torus acting on the right,
and $\mathrm{H}_c^0=0$. Thus a nontrivial nonsplit character contributes
only in degree $1$. By torus orthogonality~\cite[Theorem~2.2.8]{GM20} a pair of distinct
mutually inverse characters contributes one irreducible,
and a self-inverse character contributes two distinct
irreducibles, since the squared norms are $1$ and $2$,
respectively.
Use all the split characters and all the nontrivial nonsplit
characters. Their distinct orbits under inversion give disjoint
sets of constituents, also across
the two tori. For odd $q$ the respective counts are
$4+(q-3)/2$ and $2+(q-1)/2$, totalling $q+4$.
For even $q$ they are $2+(q-2)/2$ and $q/2$, totalling $q+1$.
These are the class numbers of $\mathrm{SL}_2(q)$, by the
two semisimple tori and the unipotent classes. The counts
hold over $k$ since the group and both tori have order prime
to $p$. Indeed reduction gives a bijection on irreducibles,
and the same concentration in one degree holds over both
coefficient fields, so the Euler characters give the stated
multiplicities. After the torus conjugation used above to
make $F_c$ act on the derived group by split Frobenius, a
lift of a reflection may differ from the standard lift by an
element of the coroot torus. Lang's theorem for the torus
with the twisted Frobenius gives an isomorphism of the two
covers by right translation, commuting with the right torus action.

The three coroot tori act on the part above $1$ by the
actions in rank $1$. After projection to the chosen characters
of these tori, induction from $H$ and Frobenius reciprocity
therefore give a surjection from cohomology in the chosen
degree onto the simple head of $kLi$. On further decomposing
under the $p'$-part of the full right torus, at least one character
summand still maps onto this head. Since the summand is
projective it contains the projective cover $kLi$ as a direct
summand. Thus by transitivity $C$, up to shift, is a summand
of the complex for the Borel subgroup with this character
in the derived category of left modules. The restrictions
for $J$ are nontrivial by construction, so
Lemma~\ref{e67:clean} gives the required vanishing.

\emph{Dimension.}
Let $\lambda$ be the ordinary irreducible character of $K_0$
corresponding to $i$, inflated to $L$. Use the integral complex of Rickard~\cite[Theorem~3.5]{Rick94}. In a splitting modular
system a lift of $i$ cuts out one copy of the module for
$\lambda$ in the regular module of $K_0$. The factor $D$
contributes its regular character. Hence the ordinary Euler
character of a lift of $C$ is $\sum_{\theta\in\operatorname{Irr}(D)}
R_L^{G_0}(\lambda\theta)$. Its squared norm is
\[
                 |D|\,|\Norm_{G_0}(D,f)/L|.
\]
Indeed for $q>2$ apply the Mackey formula of
Bonnaf\'e--Michel \cite[Theorem~3.9(3)]{ar10034922}. Every
$g\in G_0$ for which $\mathbf{L}$ and $g\mathbf{L}g^{-1}$
contain a common maximal torus normalises $D$. Such a torus
contains the two connected centres, hence $D$ and $ {}^gD$.
These generate an abelian $p$-subgroup of $G_0$, so are
equal by the Sylow property. Thus the formula reduces to
summing the scalar products on $L$ over $N/L$. For $q=2$,
$L$ is the direct product
of its central torus and three copies of $\mathrm{SL}_2(2)$,
since the central isogeny has $2$-power kernel. All coefficients
are linear combinations of torus inductions by the
calculation in rank $1$, using also the sum and difference of the two
inductions of the trivial character by~\cite[Examples~2.2.26(a) and~2.2.27]{GM20}.
Expand and use transitivity and torus orthogonality by~\cite[Theorems~3.3.6 and~2.2.8]{GM20}. Every torus in this expansion contains
$D$, so each rational element conjugating one to another lies
in $N$. For a fixed coset $nL$ the conjugating elements in
$nL$ give precisely the scalar product in $L$ with one
torus and character conjugated by $n$, by torus orthogonality
in $L$. Thus the sum over $N/L$ holds also for $q=2$.
Each coset stabilising $\lambda$ contributes $|D|$ and the
others contribute $0$. The stabiliser of $\lambda$ in $N$
is $\Norm_{G_0}(D,f)$.

The terms of the lifted complex are projective on the left,
so reduction preserves the Euler characteristic of its
endomorphism complex. By the vanishing just proved this
characteristic is the dimension of the endomorphism algebra
in the homotopy category of left modules.

\emph{Fixed points and actions.}
The point stabilisers on the left are unipotent and the
action on the right has trivial stabilisers. By Rickard~\cite[Theorem~3.2]{Rick94}
the terms before multiplication by $i$ are summands of sums of permutation modules for point stabilisers. On restriction to $G_0\times D$ decompose each permutation set into orbits for this subgroup.
If $B$ is a point stabiliser in $G_0\times D$ and $B_p$ is a Sylow $p$-subgroup of $B$,
then $k$ is a summand of $k[B/B_p]$ since $p\nmid |B:B_p|$.
Inducing to $G_0\times D$ gives direct summands of permutation modules
on sets with both actions free, since $B_p$ meets each factor trivially. Let $g\mathbf{V}$ be fixed
by the graph of an injection $\varphi\colon D\to G_0$. Then
$g^{-1}\varphi(d)g\in d\mathbf{V}$ for all $d\in D$.
The complements $D$ and $g^{-1}\varphi(D)g$ lie in $\mathbf{V}^{F^m}D$ for some $m$ with $F^m(\mathbf{V})=\mathbf{V}$.
By conjugacy of complements in this finite group, there exists
$g$ with $g^{-1}\varphi(d)g=d$ for every $d$. Thus
$g^{-1}F(g)\in\mathbf{L}\cap\mathbf{V} F(\mathbf{V})=1$.
Indeed $F(\mathbf{V})\cap{}^z\mathbf{P}_I$ lies in $\mathbf{V}$,
since the two parabolic subgroups have common Levi subgroup
$\mathbf{L}$, as seen on the root groups. Hence $g\in G_0$.
Thus $\varphi$ is conjugate under $G_0$ to the inclusion, and for the inclusion
the fixed set is $L$. By Rickard~\cite[Theorem~4.2]{Rick94} and extension
of coefficients from $\mathbb{F}_p$ to $k$, the Brauer
construction after applying $i$ is therefore $kLi$ in degree
$0$, with the left $L$-action and the right $D$-action. Indeed the right action of $K_0$ commutes with the diagonal $D$, so the fixed point isomorphism commutes with the action of $i$.

By the length-additive factorisations $c=uh=hu=v^3$, the positive lifts of
$u,v$ are left divisors of the lift of $c$. Cyclic permutation of the factors preserves $c$ and the
type of the parabolic subgroup. The elements $u,v$ preserve the simple system $I$ as a set.
By Digne--Michel
\cite[Definition~7.21(ii) and Lemma~7.22]{ar11104863} the changes
of flags on the parabolic cover twist the right action of $L$.
The composites with the maps for the remaining factors give
Frobenius, in either order, so the maps are universal
homeomorphisms. As in Section~\ref{sm:apply} the
maps on the covers give homotopy equivalences between the complexes
of $p$-permutation modules. Indeed, on the finite group quotients the induced
universal homeomorphisms give isomorphisms of the direct image
sheaves, with the twists, on every geometric fibre. Using the
same direct sum of representatives of the stalk modules in
Rickard~\cite[Definitions~2.3 and~3.1]{Rick94} gives isomorphic derived
objects over the same endomorphism ring. Their bounded
projective representatives are homotopy equivalent, and
tensoring back preserves that equivalence.
The twists on the reference Levi subgroup are conjugations by
the inverses of the lifts of $u$ and $v$, commuting with $F_c$ by the braid
equalities. By~\eqref{e67:ribbons} they give all elements of $N/L$.
For a particular representative in $N$ correct the right action by
right translation by an element of $L$. Combining this with left
multiplication gives simultaneous conjugation.

The field automorphism $\varphi$ fixes the standard pinning and the
pinned representative of $c$. On the cover, after conjugation by $z$, its
action is given by $\operatorname{Int}(z\varphi(z)^{-1})\varphi$,
where $z\varphi(z)^{-1}\in G_0$. For a diagonal automorphism choose
a representative in the rational adjoint torus in these coordinates, by
Lang's theorem on the covering torus. Conjugation by a geometric
lift commutes with $F$ and preserves the unipotent radicals of both parabolic subgroups. These
operations act on both groups on the cover. Each preserves $D$,
so any remaining inner conjugation for a given element stabilising
the pair comes from $N$. Compose the maps on the full cover before taking the summand.
Whenever the composite fixes $f$ it sends $i$ to a primitive
idempotent $i'$ of the matrix algebra $kK_0 f$.
Choose $y\in i'kK_0 i$ inducing by right multiplication an
isomorphism $kK_0i'\to kK_0i$. The inverse is given by an
element of $ikK_0i'$, and both commute with $D$. This gives
maps which are semilinear on the right for the inertial quotient and
simultaneously semilinear on both sides for the stabiliser of the pair.
Lemma~\ref{sm:toruscompat} now applies.

Cyclic defect is covered by Proposition~\ref{prop:cyclicdef}.
For $G_0/Z$ the split actions lift to $G_0$ and the kernel
has order prime to $p$, so descent by
\cite[Theorem~1.3 and Lemma~3.1]{GradedReduction} applies exactly as
in the proof of Proposition~\ref{e67:regular}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{e67:main}]
Choose an extension $G\lhd A$ of index prime to $p$ inducing a
Hall $p'$-subgroup $\Omega$ of $\Out(G)_b$ as in
Corollary~\ref{cor:hall}. It suffices to obtain a graded derived
equivalence compatible with the Brauer map for one such extension.
When $\Omega$ is cyclic it suffices to have a two-sided tilting complex
invariant up to isomorphism under simultaneous conjugation by
a representative of a generator, by Corollary~\ref{cor:cyclic}.

By conjugacy of the maximal $b$-Brauer pairs one can choose
representatives in $\Norm_A(D,f)$ for a fixed maximal pair $(D,f)$.
The distinct $\Norm_G(D)$-conjugates of $f$ are orthogonal and sum
to $b'$. Thus $f$ is full in $B'=k\Norm_G(D)b'$ and
$fB'f=k\Norm_G(D,f)f$. In the cyclic case one may construct
the invariant complex with $fB'f$ on the right and tensor over
$fB'f$ with $fB'$. Conjugation by the representative acts on
$fB'$. Two representatives of the same degree in $\Norm_A(D,f)$
differ by an element of $\Norm_G(D,f)$, inducing inner
automorphisms on both sides.

It suffices to work over $\overline{\mathbb{F}}_p$. Every block
idempotent over this field remains primitive central after
extension to $k$, since the centre of the block algebra commutes
with extension of scalars by its linear defining equations.
The extended radical is nilpotent and the quotient is $k$. Thus all block idempotents, including those of the
intermediate groups, are obtained by extension of scalars.
The Brauer maps and the two inverse tensor identities commute
with extension of scalars. So do the equivariance isomorphisms
and the induced maps on centralisers, by their defining
equalities. Compatibility with the Brauer map follows over $k$
by applying~\cite[Lemma~2.8(iii)]{GradedReduction} to the covering blocks over
cyclic subgroups of $\Gamma=A/G$.

\subsection{Reduction to quasi-isolated series}\label{e67:input}\label{gr:15.4}

For $G=G_0/Z$ with $Z\le\Zent(G_0)$ and $p\ne r$ the argument uses the following results.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{e67:levi}
Let $s\in(\mathbf{G}_0^*)^{F^*}$ be a semisimple $p'$-element
such that the block of $G_0$ mapping onto $b$ is a summand of $e_s^{G_0}$, where $F^*$ is the
dual Frobenius. Write $C=\Cent_{\mathbf{G}_0^*}(s)$ and
$S=\Zent^\circ(C^\circ)$. For $\mathbf{L}^*$ take the
centraliser in $\mathbf{G}_0^*$ of either $(S^{C^{F^*}})^\circ$
or $S$. Both Levi subgroups are $F^*$-stable, contain $C^\circ$
and are normalised by $C^{F^*}$. The first also contains
$C^{F^*}$. Apply Proposition~\ref{jm:levi} when the chosen
torus is nontrivial, so its centraliser is proper.

In the notation of Proposition~\ref{jm:levi} this gives
\[
       N^+/L\simeq C^{F^*}/(C^{F^*}\cap\mathbf{L}^*).
\]
Indeed rational duality gives an isomorphism between the two relative Weyl groups
which intertwines their actions on the rational series, as in the argument for
\cite[(7.1)]{ar151104714}. The fixed cosets have rational
representatives by Lang's theorem for the connected Levi
subgroups. A rational representative in the dual normaliser
preserves the $\mathbf{L}^{*F^*}$-conjugacy class of $s$ precisely when
multiplication by an element of $\mathbf{L}^{*F^*}$ makes it
centralise $s$. This proves the formula for both choices,
including when the first Levi subgroup is larger than the
second. In particular the first quotient is trivial. The second
is a quotient of the image of $C^{F^*}$ in $C/C^\circ$.

For $x\in C$ lift $x,s$ to $\tilde x,\tilde s$ in the simply
connected covering group of the dual group. The commutator
$[\tilde x,\tilde s]$ is central, independent of the lifts
and multiplicative in $x$. The map is trivial on $C^\circ$,
and its kernel is the image of the centraliser of $\tilde s$,
which is connected by Steinberg's theorem~\cite[Theorem~13.14]{CE04}. Hence $C/C^\circ$
embeds in the centre of the covering group, of order dividing
$3$ in type $\mathsf{E}_6$ and $2$ in type $\mathsf{E}_7$. Also
$[\tilde x,\tilde s]^{|s|}=1$ since $\tilde s^{|s|}$ is central.
Thus $N^+/L$ is cyclic of order prime to $p$. In particular it
is trivial in type $\mathsf{E}_6$ at $3$ and in type $\mathsf{E}_7$ at $2$.

The lifting argument in the proof of Proposition~\ref{e67:regular}
applies to $G_0/Z$ for every $p$. Indeed the kernel from the
universal central extension to $G_0$ is characteristic in the
multiplier, and $G_0$ is perfect. Thus the action of $A$ lifts
uniquely on the finite group. The lifts can be represented
individually by compositions of inner-diagonal, diagram and field
automorphisms commuting with $F$, by~\cite[Theorem~5.12.2]{ar250104113}
and inner conjugation. They preserve the block
mapping onto $b$, hence its rational series. A lift $\sigma$
acts on the class of $s$ by $(\sigma^*)^{-1}$, as observed by
Ruhstorfer~\cite[discussion following Lemma~2.23]{ar201004468}.
Both constructions of
$\mathbf{L}^*$ commute with rational conjugation and with the
duals of the field and graph automorphisms. Thus the conjugacy class of the Levi
subgroup and its rational series is preserved, by the rational
duality preceding Proposition~\ref{jm:levi}.

For a proper Levi subgroup in type $\mathsf{E}_6$ or $^2\mathsf{E}_6$ the
components of the derived group have types $\mathsf{A},\mathsf{D}$. Use
Theorem~\ref{ta:main} and Proposition~\ref{dnew:result}
on their quasisimple central quotients satisfying~\eqref{eq:sector},
including the twisted groups and triality. A proper Levi
subgroup in type $\mathsf{E}_7$ may also have a component of type $\mathsf{E}_6$.
Treat both forms of $\mathsf{E}_6$ first. In the central product
argument below divide out the central $p$-subgroup before
applying Lemma~\ref{dnew:prod}. The solvable factors over small
fields are included in the quotient in Lemma~\ref{dnew:sol}.
\item\label{e67:series}
Let $p\ge5$. Then $p$ is not a torsion prime of $\mathbf{G}_0^*$,
since the only bad primes are $2,3$ and the fundamental group
has order $3$ or $2$ \cite[Definition~1.5.1 and Remarks~1.5.2]{ar250104113}.
Choose an $F^*$-stable maximal torus containing $s$ and dual
pinnings as in~\cite[\S5.10]{ar250104113}. By~\cite[Corollary~5.9.2,
Theorem~5.10.1 and Remark~5.10.2]{ar250104113} the rational series corresponds to the
unipotent series of the rational points of the endoscopic
group. The identity component of this algebraic group is
dual to $C^\circ$. On rational points the quotient by the
rational points of the identity component is
$(C/C^\circ)^{F^*}$ by Lang's theorem.

The argument under \emph{Exactness} in Section~\ref{bcnew:levi}
applies here. It uses the hypothesis on torsion primes and the
two filtrations of the tilting objects, independently of the
root system. Thus the equivalence is $t$-exact
(see also~\cite[Proposition~5.11.1]{ar250104113}). It
commutes with cohomology and reflects zero objects, so its
inverse is also $t$-exact. This gives an equivalence
of module categories, preserving modules of finite length.
Evaluating it on the regular left module
gives a bimodule $X$, with right action induced by right
multiplication. The equivalence preserves direct sums. Applying
it to presentations by free modules shows that it is tensor product
with $X$. The isomorphism of centres induces a bijection between
the sets of primitive central idempotents. For corresponding idempotents
$e,e'$, $Xe=e'X$, and restricting the inverse bimodule
to the same pair proves Morita equivalence of the two blocks.

For the isogenies of~\cite[Definition~5.12.1]{ar250104113} use
the isomorphism of functors in~\cite[Theorem~5.12.5]{ar250104113}. The character
in~(25) there occurs on the lower horizontal arrow in~(ii),
so moving it to the other side replaces it by its inverse.
It is trivial for pinned maps. Inner conjugations give
isomorphisms to the identity functor. These isomorphisms
intertwine the actions on the centres. Thus if $e$ is fixed,
then $e'$ is fixed under the corresponding action. Naturality
for right multiplication gives a bimodule
isomorphism on evaluation at the regular module, and this
restricts to $Xe$. No assumption is made that these isomorphisms are
compatible with multiplication of automorphisms.
Section~\ref{e67g:sec} distinguishes the blocks and considers
the actions of the field, diagonal and graph automorphisms.
The case $p=3$ is treated separately.
\item\label{e67:torus}
For $p\ge5$ use Proposition~\ref{e67:regular} at the ranks
in its table and Proposition~\ref{e67:four} in type $\mathsf{E}_7$
when $\operatorname{ord}_p(q)=4$. For $p\mid q-1$ use
Lemma~\ref{bcs:split} in the split cases where $\Cent_G(D)$
is a Levi subgroup of a rational parabolic, $D$ is a direct
factor and the centre condition of Lemma~\ref{bcs:cuspidal}
holds. The changes for twisted type are given below. For the
series of $1$ apply Lemma~\ref{ta:change} to opposition
when the hypotheses of Lemma~\ref{geo:trace} hold and $-q$
is a $p$-adic limit of powers of $r$.
\item\label{e67:divisors}
Suppose $D=C_m^j$ with $m>1$ a power of $p$ and $j\ge2$.
At $3$ it suffices to use the assertion of
Lemma~\ref{lem:upperdivisors} for $m^{j-1}$. For $p\ge5$ in
Section~\ref{e67g:sec}, all elementary divisors greater
than $1$ agree, with multiplicities, for
\[
                   kIb,\qquad k\Norm_I(D)b'
\]
whenever $I$ stabilises $b$ and contains $G$ as a normal subgroup
of $p'$-index, including $I=G$. In particular the Cartan determinants
agree. It remains to verify the additional hypothesis of the lemma.

Take $p\ge5$, $p\ne r$, and $G=G_0/Z$, where $Z$ is central
of order prime to $p$.
For $1\ne Q\le D$ let $Q_0$ be a Sylow $p$-subgroup of its
inverse image. This inverse image is $Q_0\times Z$, so $Q_0$ is unique
and maps isomorphically onto $Q$. Then
\[
 \Cent_G(Q)=\mathbf{L}^F/Z,\qquad
 \mathbf{L}=\Cent_{\mathbf{G}_0}(Q_0).
\]
Indeed every lift of an element of $\Cent_G(Q)$ normalises
$Q_0$ and induces the identity on its image, hence on $Q_0$.

Here $\mathbf{L}$ is an $F$-stable proper Levi subgroup. To see this,
centralise generators of the abelian group $Q_0$ successively.
In a Levi subgroup $\mathbf{M}$ the derived group is simply connected,
so the centraliser $\mathbf{C}$ of a semisimple $p$-element $x$
is connected by Steinberg's theorem~\cite[Theorem~13.14]{CE04}. If
$\Zent^\circ(\mathbf{C})$ is larger than $\Zent^\circ(\mathbf{M})$,
its centraliser is a proper Levi subgroup of $\mathbf{M}$ containing $x$
and $\mathbf{C}$. Computing the same centraliser there reduces the
semisimple rank. Otherwise the two connected centres coincide.
Relative to a maximal torus containing $x$, the roots trivial
on $x$ then span the root space of $\mathbf{M}$, since their
common kernel has identity component $\Zent^\circ(\mathbf{C})$.
On each irreducible component regard evaluation on $x$ as a
homomorphism of the root lattice to $\mathbb{Q}/\mathbb{Z}$,
using an embedding of the group of $|x|$th roots of unity.
Lift its values on the simple roots to rational numbers.
Move the point into the closure of the fundamental alcove by the affine
Weyl group. The values on simple roots still belong to $\mathbb{Z}[1/p]$.
The value on a positive root, if integral, is $0$ or $1$. In the first case
the root uses only simple roots of value $0$. In the second case
the highest root also has value $1$ and differs from this root by
a sum of simple roots of value $0$. Thus the span of the
roots taking integral values is contained in the span of the
highest root and the simple roots of value $0$. As the roots
taking integral values span the whole root space, at most one
simple root has positive value. If there is one, the highest
root must have value $1$ and the positive value is the
reciprocal of the corresponding coefficient of the highest root. These coefficients are prime to $p\ge5$
in types $\mathsf{A},\mathsf{D},\mathsf{E}_6,\mathsf{E}_7$, so the value is integral. Hence $x$ is
central in $\mathbf{M}$. This proves the Levi assertion by
descent on the semisimple rank for each successive centraliser.
Properness follows from the $p'$-centre of $\mathbf{G}_0$.

For a $b$-Brauer pair $(Q,e)$ choose a maximal pair $(D_1,f_1)$
above it. Then $D_1$ is conjugate to $D$ and abelian, so $Q$
is fully centralised in the fusion system on $D_1$. Hence
$e$ has defect group
$\Cent_{D_1}(Q)=D_1$ by~\cite[Proposition~8.5.3(i)]{Linck}. In fact every
block of $\Cent_G(Q)$ with abelian defect groups
satisfies~\eqref{eq:brauercompat}. Apply the central product
argument below to $L/Z$ with $L=\mathbf{L}^F$. The product $H$
of the images of the quasisimple factors of $[\mathbf{L},\mathbf{L}]^F$
is perfect with solvable quotient, hence is the last term of the
derived series of $L/Z$. In particular it is characteristic,
even for extensions which need not act on the algebraic Levi subgroup.
The multiplication map from the direct product of these images
to $H$ has central $p'$-kernel, since the product before
dividing by $Z$ is direct. As shown below, the action of a
$p'$-subgroup of the automorphism group of $H$ lifts by
permutation and isomorphisms of the factors. Thus one can use
Lemmas~\ref{dnew:prod} and~\ref{dnew:sol} for the required
extensions. For $H=1$ the identity equivalence suffices as
the starting case. First establish the assertions for both
forms of $\mathsf{E}_6$ and the central quotients of their simply
connected groups. Their proper Levi factors use only
Theorem~\ref{ta:main} and Proposition~\ref{dnew:result}, including
the diagram twists, since the proper subdiagrams have types $\mathsf{A},\mathsf{D}$.
Then in type $\mathsf{E}_7$ one may also use the result just proved for
the natural groups of type $\mathsf{E}_6$. This verifies precisely the
subpair hypothesis of Lemma~\ref{lem:upperdivisors}.

To determine the actions of field automorphisms and scalar commutators use
Hochschild cohomology modulo nilpotent elements as in~\eqref{bcnew:hh} and
Lemmas~\ref{bcnew:commute} and~\ref{dnew:deck}.

\end{enumerate}
The proof ends with the calculations for the exceptional covers.

\subsection{Central quotients of the simply connected groups}\label{gr:15.5}

By the list of exceptional Schur multipliers in
Hiss--Husen--Magaard~\cite[Chapter~5, Table~1]{ar12116350},
$G=G_0/Z$ for $Z\le\Zent(G_0)$ except possibly for $ {}^2E_6(2)$.
First take $G=G_0/Z$. If $Z$ has order prime to $p$,
averaging over $Z$ gives an isomorphism from $kG$ onto the
summand of $kG_0$ for the trivial character of $Z$. For a
defect group $D_0$ of the corresponding block of $G_0$, $D_0$ is
the unique Sylow $p$-subgroup of $D_0Z=D_0\times Z$. Thus
\[
   \Norm_{G_0/Z}(D_0Z/Z)=\Norm_{G_0}(D_0)/Z,
\]
and averaging over $Z$ commutes with $\Br_{D_0}$, by
\cite[Lemma~3.1]{GradedReduction}. Suppose that $Z$ is a $p$-group.
Only the defect group in the quotient is assumed abelian.
For completeness let $B=kG_0$, let $\pi:B\to k(G_0/Z)$ be the
quotient map and let $I$ be the augmentation ideal of $kZ$.
Then $\ker\pi=IB$ is nilpotent. A central idempotent of the quotient
lifts to an idempotent $e$ of $B$. Since $eB(1-e)\subseteq IB$ and
$I$ is central, $eB(1-e)=I eB(1-e)=0$ by nilpotence.
Likewise $(1-e)Be=0$, so $e$ is central. Two central lifts coincide
since the products of each with the complement of the other are
idempotents in $IB$. This gives a bijection of blocks.

For a block idempotent $b_0$ of $B$ and a $p$-subgroup
$P$ containing $Z$,
\[
 \Br_{P/Z}(\pi(b_0))=\pi(\Br_P(b_0)).
\]
Indeed on each coset fixed by $P$ the orbits of length greater
than $1$ contribute $0$, as in the proof of
\cite[Theorem~5.6(i)]{GradedReduction}. The right hand side is nonzero
precisely when $\Br_P(b_0)\ne0$, since $IB$ contains no nonzero
idempotent. Every defect group of $b_0$ contains $Z$. Maximality
therefore shows that its image is a defect group of $\pi(b_0)$.

If $p=r$, a block of positive defect has full defect by
Humphreys~\cite[\S8.5, p.~70]{Humphreys}. Indeed the central kernel then has order
prime to $p$, so one may apply the theorem to the blocks of $G_0$. The adjacent nodes $2,4$ are fixed
even in twisted type. For the corresponding root homomorphisms,
$[x_{\alpha_2}(1),x_{\alpha_4}(1)]=x_{\alpha_2+\alpha_4}(\pm1)$.
This commutator lies outside the
centre also when $r=2$. Thus the Sylow $p$-subgroups remain
nonabelian in $G$. It suffices to assume $p\ne r$ and, by
Proposition~\ref{prop:cyclicdef}, that $D$ is noncyclic.

If $p\ge5$, Proposition~\ref{e67:regular} settles the blocks of
each rank in its table. Proposition~\ref{e67:four} settles every
block of type $\mathsf{E}_7$ at $\operatorname{ord}_p(q)=4$.

Let $s$ be a rational semisimple $p'$-element of the adjoint
dual group such that the block of $G_0$ mapping onto $b$ is a summand of $e_s^{G_0}$. Set
\[
 C=\Cent_{\mathbf{G}_0^*}(s),\quad
 \mathbf{T}=\bigl(\Zent(C^\circ)^{C^{F^*}}\bigr)^\circ,\quad
 \mathbf{L}^*=\Cent_{\mathbf{G}_0^*}(\mathbf{T}).
\]
Every torus centralising $C^\circ C^{F^*}$ lies in $\mathbf{T}$,
since $C^\circ$ contains a maximal torus. Thus $\mathbf{L}^*$
is the minimal Levi subgroup containing $C^\circ C^{F^*}$.
It is proper if $\mathbf{T}\ne1$. In this case let $\mathbf{L}$
be the dual Levi subgroup and $L=\mathbf{L}^F$. Since
$C^{F^*}\le\mathbf{L}^*$, the stabiliser of the Levi subgroup
and its rational series in $G_0$ is $L$ by
part~\ref{e67:levi} of Section~\ref{e67:input}.
The action of $A$ lifts and preserves the conjugacy class
of this pair as in part~\ref{e67:levi}. Thus the stabiliser
$J$ of the pair in $A$ satisfies
\[
                      A=GJ,\qquad G\cap J=L/Z .
\]
Since $N^+=L$, the block mapping onto $b$ corresponds to a single block of $L$
under the Morita equivalence for the series, by
Ruhstorfer~\cite[Theorem~2.28]{ar201004468}. The two inverse Morita bimodules there remain inverse on reduction to $k$ by the tensor identities.
By the proof of Proposition~\ref{jm:levi} the cohomology bimodule
is invariant under $J$, so $J$ fixes the corresponding block.
In the notation of that proof $C=N/L=1$,
$T_1=J$ and $\mathcal{A}\simeq J$. Indeed the map
$(L/Z)\rtimes J\to J$ given by $(l,j)\mapsto lj$ has
kernel $\{(l^{-1},l):l\in L/Z\}$. Thus it suffices to obtain the
graded derived equivalence compatible with the Brauer map
for the corresponding block of $L/Z$ and the extension
$J/(L/Z)\simeq A/G$. This block has abelian defect by that
proposition.

The group $[\mathbf{L},\mathbf{L}]^F$ is a direct product of
simply connected finite groups, one for each orbit of
components, and the quotient of $L$ by this product is abelian
by Lang's theorem. Let $H$ be the product in $L/Z$ of the
images of the quasisimple factors. The remaining factors are solvable, since
each is $\mathrm{SL}_2(2)$, $\mathrm{SL}_2(3)$ or
$\mathrm{SU}_3(2)$. Thus $H$ is perfect with solvable quotient,
so it is characteristic in $L/Z$ and normal in $J$. Every
block of $kH$ covered by the block of $L/Z$ has abelian
defect by the vertex argument in the proof of
Lemma~\ref{dnew:sol}.

If $H=1$, Lemma~\ref{dnew:sol} applies at once. Otherwise
fix such a covered block $c$ and let $Q=\Osub_p(\Zent(H))$.
This subgroup is characteristic in $H$, and the defect groups
of $c$ are abelian and contain $Q$. By~\cite[Theorem~5.6(ii)]{GradedReduction}
it suffices to prove~\eqref{eq:brauercompat} for the image
$\bar c$ on $\bar H=H/Q$. If $xQ$ is central in $\bar H$,
commutation with $x$ gives a homomorphism $H\to Q$, which is
trivial by perfection. Thus $\bar H$ has $p'$-centre. Its
component images $H_i$ are quasisimple and the multiplication
map
\[
                \pi\colon\prod_i H_i\longrightarrow\bar H
\]
has central $p'$-kernel $Z_1$. Indeed each $\Zent(H_i)$ is contained in $\Zent(\bar H)$, and an element of the kernel has every entry central in its factor.

By~\cite[Theorem~1.3]{GradedReduction} it suffices to consider
$\bar H\rtimes P$ for $p'$-subgroups $P$ of
$\Aut(\bar H)_{\bar c}$. The images of the $H_i$ modulo the
centre are the simple direct factors, and $H_i$ is the derived
group of the inverse image of its factor. Hence $P$ permutes the
$H_i$ and acts on $\prod_i H_i$ by the restrictions, making
$\pi$ equivariant. The block corresponding to $\bar c$ under
$e_{Z_1}=|Z_1|^{-1}\sum_{z\in Z_1}z$ is $P$-invariant. A defect
group of this block maps isomorphically to a defect group of
$\bar c$. Lemma~\ref{dnew:prod} therefore gives a graded derived
equivalence compatible with the Brauer map for this block and
$(\prod_i H_i)\rtimes P$.

By the argument at the beginning of this subsection, applied to
the inverse image of a defect group of $\bar c$ under $\pi$,
the normalisers in the two split extensions correspond under
projection. On the summands cut out by $e_{Z_1}$ this gives graded algebra
isomorphisms commuting with the Brauer maps,
by~\cite[Lemma~3.1(iii)]{GradedReduction}. This proves the assertion
for $\bar c$, hence for $c$.

Lemma~\ref{dnew:sol} now gives the assertion for $L/Z$.
The argument applies also to a solvable extension of $L/Z$
normalising the components, for $H$ remains perfect with
solvable quotient and is therefore characteristic. For Lemma~\ref{dnew:prod} in type $\mathsf{E}_6$
use only the results for types $\mathsf{A},\mathsf{D}$. In type $\mathsf{E}_7$ an
additional simply connected factor of type $\mathsf{E}_6$ embeds
also after passage to the central quotient of order $2$,
since its centre has order dividing $3$. For this factor
and its central quotients use the result for the two
forms of $\mathsf{E}_6$ proved first. At $3$ start with abelian
defect in $H$ itself before dividing out $Q$. There is no
need to lift abelian defect through a central $3$-kernel.

It therefore suffices to assume $\mathbf{T}=1$. Then $s$ is
quasi-isolated, since the connected centre of any proper Levi
subgroup containing $C$ would give a nontrivial subtorus of
$\mathbf{T}$. Use Bonnaf\'e~\cite[Theorem~5.1 and Table~3, p.~2335]{ar0402276},
omitting the orders divisible by $r$ or $p$. At the bad primes
use Kessar--Malle~\cite[Tables~3, 4 and~10]{KM}, with
\S2 of the supplement to~\cite{KM} for disconnected centralisers.
In Table~4 for $\mathsf{E}_7$ at $3$, the unnumbered series for
$\Phi_1.E_6(q)$ with cuspidal characters $E_6[\theta^{\pm1}]$ belongs to
block~$8$, and likewise for its Ennola dual, by Kessar--Malle~\cite[Proposition~6.9 and Table~7]{KM25}.

Suppose $p=2$, so $q$ is odd. Write $b_0$ for the block of
$G_0$ mapping onto $b$. Since $s$ is quasi-isolated, one can
apply Eaton, Kessar, K\"ulshammer and Sambale~\cite[Lemma~5.2]{ar13055778}
to $b_0$. Its defect groups are nontrivial since $D$ is
noncyclic. If they were abelian, part~(a) of that lemma would
force $b_0$ to have defect $0$ in type $\mathsf{E}_6$ and would exclude
type $\mathsf{E}_7$. Thus they are nonabelian. Since $D$ is abelian,
$Z$ must have even order by the defect group comparison above.
Hence the type is $\mathsf{E}_7$ and $|Z|=2$. By part~(b)(ii) of the same
lemma $D$ is a Klein four group. Thus Theorem~\ref{hf:main} applies.

\subsection{Type \texorpdfstring{$\mathsf{E}_6$}{E6} at \texorpdfstring{$3$}{3}}\label{gr:15.6}

Let $p=3$. If $s\ne1$, then its unique $3'$-lift through the central isogeny is fixed by every lift of an element of $C$. Thus $C$ is connected by Steinberg's centraliser theorem~\cite[Theorem~13.14]{CE04}. The only remaining possibility for $s\ne1$ is an involution with centraliser of type $\mathsf{A}_5\mathsf{A}_1$. In Kessar--Malle~\cite[Table~3 and Proposition~4.3]{KM} use the Ennola rule with $x=\epsilon q$. In case~15 the defect group is the $3$-part of the centre of the Levi subgroup and is cyclic. In case~14 the defect group is nonabelian by Proposition~4.3 there, and $\Zent(G_0)=1$ since $x\equiv-1\bmod3$. In case~13 the index of the subsystem coroot lattice is $\sqrt{12/3}=2$, so the isogeny from the simply connected subsystem group induces an isomorphism on the $3$-parts of the tori. Number the six coordinates of the $\mathsf{A}_5$ factor so that the image of the defect group contains $(123)$. Take $(\omega,1,1,\omega^{-1},1,1)$, with $|\omega|=3$. Its commutator with an element of the defect group lifting $(123)$ is nonscalar, and hence has nontrivial image in the central quotient. Here the defect group contains the torus $3$-part and maps onto a Sylow $3$-subgroup of the relative Weyl group by \cite[Proposition~2.7 and the proof of Proposition~4.3]{KM}.

For $s=1$ use Kessar--Malle~\cite[Proposition~8.3 and Table~10]{KM},
including the Ennola duals. The entry with Levi subgroup
$\Phi_1.{}^2A_5(q)$ has cyclic defect, as noted in the proof
of their Proposition~8.4, and so does its dual. Thus only the
$\mathsf{D}_4$ cuspidal pair on $\Phi_e^2.D_4(q)$ remains, in split type
with $e=1$ or twisted type with $e=2$, where
$e=\operatorname{ord}_3(q)$. In this case Table~10 of
Kessar--Malle~\cite[Proposition~8.3]{KM} already requires
$G=G_0/\Zent(G_0)$ and $3\parallel q-\epsilon$. Let $D_0$ be a
defect group of the corresponding unipotent block on $G_0$.
By \cite[the paragraph preceding Proposition~8.3]{KM},
Theorem~1.2(b)--(d) there applies in the unipotent series with
central defect for the cuspidal character. Here the rational
relative Weyl group is $\mathfrak{S}_3$ and the $3$-part of the Levi
centre has order $(q-\epsilon)_3^2=9$ since the derived group
has type $\mathsf{D}_4$. See also Enguehard~\cite[pp.~353--354]{Eng00}, datum~8 for $E_6(q)$ and its Ennola dual,
datum~11 for $ {}^2E_6(q)$. Thus $D_0$ is nonabelian of order $27$.
Its centre and its commutator subgroup both equal $\Zent(G_0)$,
which is central of order $3$ and contained in $D_0$. The
central quotient therefore has defect group
$D=D_0/\Zent(G_0)\cong C_3^2$, with nondegenerate commutator
pairing induced from $D_0$.

\emph{The inertial quotient and the ordinary characters.}
Write $H$ for the group of rational points of the adjoint group,
$G=G_0/\Zent(G_0)$, $\Delta=H/G$ and $B=kGb$. Thus $\Delta$ is cyclic of order $3$. For the ordinary characters use Kessar--Malle~\cite[Table~10 and proof of Proposition~8.4, p.~374]{KM}, Enguehard~\cite[Th\'eor\`eme~A and pp.~351--354]{Eng00}, and Carter~\cite[pp.~480--481]{Carter85}. Composition with $G_0\to H$ gives a bijection on unipotent characters by~\cite[Proposition~2.3.15(b)]{GM20}. Among the blocks of $G$ obtained from the unipotent blocks of $G_0$ by passage to the central quotient, $b$ is the only nonprincipal block of positive defect. Its six ordinary characters are three unipotent characters $X,Y,Z$, fixed by $\Delta$, and one orbit $T_1,T_2,T_3$ of length $3$. For $t=q^4$,
\[
 (X(1),Y(1),Z(1))=X(1)(1,t(t+1),t^3),\qquad
 3T_i(1)=X(1)+2Y(1)+Z(1).
\]
Indeed in split type the three unipotent characters correspond to the characters of the relative Weyl group $\mathfrak{S}_3$ for the cuspidal $\mathsf{D}_4$ pair. In the numbering of the CHEVIE~\cite{GHLMP96,Michel15} tables for $\mathsf{E}_6$, $X,Y,Z$ have indices $26,28,27$, respectively, in increasing order of the valuations of their generic degrees at $0$. Both simple generators of the Hecke algebra satisfy $(T-t)(T+1)=0$. For the resulting Hecke algebra of type $\mathsf{A}_2$ write the generic degrees, relative to the trivial one, as $1,a,b$. On the representation of dimension $2$ the generators can be taken as $\left(\begin{smallmatrix}t&1\\0&-1\end{smallmatrix}\right)$ and $\left(\begin{smallmatrix}-1&0\\t&t\end{smallmatrix}\right)$. The trace given by the coefficient of the identity in the standard basis vanishes on a generator and on the product of the two distinct generators. Thus $t+(t-1)a-b=t^2-ta+b=0$, giving $a=t(t+1)$ and $b=t^3$. The multiplicities $1,2,1$ give $X(1)+2Y(1)+Z(1)$ as the degree of the Harish-Chandra induced character. By Jordan decomposition~\cite[Corollary~2.6.6]{GM20} it is also the degree of the irreducible character of $H$ whose restriction to $G$ has constituents $T_1,T_2,T_3$, since its dual centraliser has the Levi type of this pair and its Jordan correspondent is the cuspidal character. For twisted type the Ennola substitution $q\mapsto-q$ in these degrees preserves the ratios. For uniqueness one may also use Malle--Navarro~\cite[Table~1 and the proof of Theorem~7.6]{MN11}. In split type with $(p,d)=(3,1)$ the only listed nonprincipal pair of positive defect has type $\mathsf{D}_4$, with the Ennola dual for the other sign. Consider the unipotent blocks of $G_0$ modulo the central $3$-subgroup. By uniqueness $\Delta$ fixes $b$. In $H$ the covering block has idempotent $b$ and defect of order $27$ by~\cite[Proposition~6.8.11(i)]{Linck}. It is the unique block of that defect in the block sum for $1$. Indeed the principal block has larger defect and the blocks covering blocks of defect $0$ have defect at most $3$.

The restrictions $X^0,Y^0,Z^0$ to $3$-regular elements are independent. Their generic degrees have valuations $3,7,15$ at $0$. The corresponding unipotent characters of $H$ therefore belong to distinct families and have distinct unipotent supports by Geck--Malle~\cite[Proposition~4.2.7 and Theorem~4.2.4]{GM20}. Order these supports by dimension. By \cite[Theorem~2.7.15]{GM20}, the weighted average of each character on its support is nonzero and its average on every other $F$-stable unipotent class of at least that dimension vanishes. The resulting triangular matrix gives the assertion since all unipotent elements of $H$ belong to $G$. In particular if one uses only the upper bound on the ordinary characters from Kessar--Malle~\cite[proof of Proposition~8.4]{KM}, then the three extra characters must occur. Otherwise the three restrictions to $3$-regular elements already have rank equal to the number of ordinary irreducible characters of the block, leaving no nontrivial subsection for a block of positive defect.

Fix a maximal Brauer pair $(D,f)$ and let $T=\Cent_G(D)$, $I=\Norm_G(D,f)$, $E=I/T$. Commutation in the inverse image of $D$ in $G_0$ gives a nondegenerate alternating form on $D$ with values in $\Zent(G_0)$. Thus $E$ is a $3'$-subgroup of $\mathrm{SL}_2(3)$ and has trivial point stabilisers on $D-\{1\}$. By~\cite[Proposition~8.1.14]{Linck}, every morphism in the fusion system is induced by an element of $E$ since $D$ is abelian. For $1\ne x\in D$ the block of $\Cent_G(x)$ under the maximal pair has defect $D$ and trivial fusion by~\cite[Proposition~8.5.4(i)]{Linck}, hence is nilpotent, with one Brauer character and Cartan entry $9$. The subsection formula~\cite[Theorem~6.13.8]{Linck} gives $\ell(b)=6-8/|E|$. Independence excludes $|E|\le2$. If $|E|=4$, then both conjugacy classes of nontrivial subsections are fixed by $\Delta$. The generator of $\Delta$ has trace $3$ on the space spanned by the ordinary characters and trace $1$ on each of the two one-dimensional summands corresponding to the nontrivial subsections. The decomposition by subsections~\cite[Propositions~8.9.2--8.9.3]{Linck} is equivariant since its maps evaluate class functions at $xy$ for $3$-regular $y$ in the centraliser and project to the corresponding block. Thus the trace on the four Brauer characters is $1$, giving a fixed space of dimension $2$. This contradicts the independence of the three fixed restrictions $X^0,Y^0,Z^0$. Hence $E=Q_8$, and $\Delta$ fixes two of the five irreducible Brauer characters and cycles the other three.

There is now just one nontrivial subsection up to conjugacy. Its generalised decomposition column is integral, since its entries are in $\mathbb{Z}[\zeta_3]$ and inversion of $x$ preserves the subsection up to conjugacy. By column orthogonality~\cite[Theorem~6.13.8]{Linck} this column has squared norm $9$ and gives a relation among the six restrictions to $3$-regular elements. Its three entries on the $T_i$ agree by $\Delta$-invariance and are nonzero by independence. They have absolute value $1$ and the remaining absolute values are $1,1,2$. Give the relation the sign for which the coefficients of the $T_i^0$ are $-1$. On evaluation at the identity and division by $X(1)$ the other three coefficients express $1+2t(t+1)+t^3$ in terms of $1,t(t+1),t^3$. Since $t^3>4t(t+1)+3$ for $t\ge16$, the coefficient of $t^3$ is $1$, and then that of $t(t+1)$ is $2$. Thus
\begin{equation}\label{e67:relation}
 X^0+2Y^0+Z^0=T_1^0+T_2^0+T_3^0.
\end{equation}

\emph{The local algebra and the diagram automorphism.}
A primitive idempotent $i$ of $kTf$ is full in $kIf$, and $ikIi$ is isomorphic, as a $D$-interior algebra, to $kL$ for $L=D\rtimes Q_8$. Indeed $kTf$ is a matrix algebra over $kD$ since $kTf$ is projective over the local ring $kD$ and reduces modulo $J(kD)$ to a full matrix algebra, as in Lemma~\ref{sm:toruscompat}. Each homogeneous component of the corner contains a unit since the conjugates of $i$ in $kTf$ are conjugate by units there. The resulting cocycle with values in $(kD)^\times$ reduces to a scalar cocycle by averaging on the radical filtration. For quaternion generators choose lifts $u,v$ and rescale $u$ so that $vuv^{-1}=u^{-1}$. Since $v^2$ is a scalar times $u^2$, this forces $u^4=1$. Rescale $v$ to have $v^2=u^2$.

Let $\tau$ denote the pinned diagram automorphism. It preserves $b$ and may be adjusted by conjugation so that it preserves the pair, then by a unit of $kTf$ so that it preserves $i$. Its action on $D$ has determinant $-1$ since it inverts $\Zent(G_0)$. Its image in $\mathrm{GL}_2(3)/Q_8\simeq\mathfrak{S}_3$ is a transposition. On $kL$ it acts, up to inner automorphisms, by the induced group automorphism followed by a character of $Q_8$. Indeed the discrepancy on homogeneous units is a cocycle in $(kD)^\times$, so the part with values in $1+J(kD)$ can again be eliminated. The square is inner, hence the character lies in the kernel of $1+\tau$ on the character group $C_2^2$, since nontrivial characters move the trivial simple. This kernel equals the image of $1-\tau$ since $\tau$ interchanges two nontrivial characters. This character can therefore be removed by composing the isomorphism with a character twist. For two such actions choose bases of $D$ to make the transpositions agree, using conjugacy in $\mathfrak{S}_3$. The two matrices then differ by an element of $Q_8$, which acts on $kL$ by an inner automorphism. Thus the isomorphisms of the local algebras for any two such groups can be chosen to intertwine their diagram automorphisms modulo inner automorphisms.

\emph{The decomposition matrix in twisted type.}
Assume for now that $\epsilon=-1$. The characters $X,Y,Z$ belong to the principal series with relative Weyl characters of degrees $8,16,8$ respectively. Moreover
\[
 X(1)=q^3\Phi_2(q)^4\Phi_6(q)^2\Phi_{10}(q)\Phi_{18}(q)/2,
 \qquad Z(1)=q^{12}X(1).
\]
See Carter~\cite[p.~481]{Carter85}. In the CHEVIE~\cite{GHLMP96,Michel15} tables the unipotent characters numbered $13,28,14$ for $^2\mathsf{E}_6$ correspond to the principal series characters numbered $23,25,24$ for the Hecke algebra of type $\mathsf{F}_4$ with quadratic relations $(T_{s_j}-q_j)(T_{s_j}+1)=0$, where $(q_1,q_2,q_3,q_4)=(q,q,q^2,q^2)$. For a direct check of the degrees evaluate the corresponding Schur elements $s_i$ on $(q,-1,q^2,-1)$, permuting the four arguments in the orders $(3,4,1,2)$, $(1,2,3,4)$ and $(4,3,1,2)$ for these three entries. The generic degrees are $s_1/s_i$. Cancelling the cyclotomic factors gives $s_1/s_{23}=X(1)$, $s_{23}/s_{25}=q^4(q^4+1)$ and $s_{23}/s_{24}=q^{12}$. The principal series and the flag permutation modules are unchanged on restriction from $H$ to $G$, by transitivity of $G$ on the flags and irreducibility of the restrictions of the unipotent characters. The block is self-dual since its unipotent characters are fixed by complex conjugation (equivalently use the real Weyl characters and deformation of the Hecke algebra). Duality then fixes the $T_i$, as it commutes with the diagonal cycle. All simples are self-dual since the restrictions span the Brauer character space.

Write $s_1,\ldots,s_4$ for the simple reflections of the relative Weyl group $W$ of type $\mathsf{F}_4$, in chain order. Compute the dimensions of the spaces of fixed points under the subgroups $W_J$. The columns of degree $8$ are indexed by the traces of $s_1,s_4$. The last column is the unique character of degree $16$. The first column lists the subsets $J$.
\[
\begin{array}{c|rrrrr}
 J &(4,0)&(-4,0)&(0,4)&(0,-4)&16\\\hline
 234&0&0&1&0&0\\
 124&2&0&1&0&1
\end{array}
\]
For this calculation take the four reflections in $e_2-e_3,e_3-e_4,e_4,(e_1-e_2-e_3-e_4)/2$ in the rational orthonormal space of dimension $4$. Take the permutation action on the $48$ roots $\pm e_i,\ \pm e_i\pm e_j$ ($i<j$ for the pairs) and $(\pm e_1\pm e_2\pm e_3\pm e_4)/2$. For the characters of degrees $8$ and $16$ of $W$ sum the values on the subgroup generated by the indicated permutations and divide by its order. These are the required ordinary multiplicities in the coset actions on $G/P_J$ by the branching rule for Harish-Chandra induction (Geck--Malle~\cite[Theorem~3.2.7]{GM20}).

Distinguish the columns in characteristic $0$. Write $t_0$ for the coefficient of $T_1$ (the identity basis element) in the Hecke algebra acting on the permutation module on flags, and $\iota$ for the sign automorphism $T_s\mapsto-q_s T_s^{-1}$. For the longest element $w_0$,
\[
 t_0(\iota(h))=q^{-36}t_0(T_{w_0}^2 h).
\]
Indeed, evaluate on $T_v^{-1}$ and use $T_{w_0}T_v^{-1}=T_{w_0v^{-1}}$ and the standard dual basis formula. The trace $t_0$ is the trace on the permutation module divided by the number of flags, so the coefficient of an irreducible character of the Hecke algebra is the degree of the corresponding character of the group divided by this number. By~\cite[Theorem~3.4.8 and Proposition~3.4.21]{GM20} and the degree polynomials in~\cite[p.~481]{Carter85}, the Weyl characters corresponding to $X,Z$ differ by sign. Thus the central element $T_{w_0}^2$ acts by $q^{48}$ on the Hecke module corresponding to $X$. If the two reflection traces are $a_1,a_4$, then taking determinants gives
\[
    8\cdot48=12\big((8+a_1)+2(8+a_4)\big).
\]
Indeed the sixth power of $s_1s_3s_2s_4$ is a reduced expression for $w_0$, and the multiplicity of $q_j$ on $T_{s_j}$ is $(8+a_j)/2$ by deformation. Thus the trace pairs are $(0,4)$ for $X$ and $(0,-4)$ for $Z$.

Consequently the block summands of the permutation modules for $234,124$ have ordinary characters $X,X+Y$ respectively. Denote their reductions by $U,A_0$. Homomorphisms between these summands lift, since before applying the lifted block idempotent the matrices of homomorphisms are constant on the orbits on pairs of cosets. Thus $\dim\End(U)=\dim\Hom(U,A_0)=1$. In particular $U$ is simple, since otherwise a simple quotient, being self-dual, would also embed into the self-dual module $U$, giving a nonzero endomorphism with proper image. From $3\parallel q+1$ the order formula and the formula for $X(1)$ give $|G|_3=3^9$ and $X(1)_3=3^7$. By Green's theorem~\cite[Lemma~1.8]{KKW02} $D$ may therefore be taken as a vertex of $U$. The simple module $U$ is fixed by $\Delta$. Denote the other fixed simple module by $V$ and the remaining three by $W_i$. Set $W_*=\sum_iW_i$ in the character group. Write
\[
 Y^0=aU+b_1V+cW_*,\qquad Z^0=dU+eV+gW_*.
\]

Let $U_0$ be the unipotent radical of a Borel subgroup. Taking $U_0$-fixed vectors is exact. On lattices for $X,Y,Z$ the ranks are $8,16,8$. Indeed in characteristic $0$ the torus acts trivially on the fixed vectors since induction from a nontrivial character of the torus is disjoint from the unipotent series. The integral operators $q_j e_{U_0}\dot s_j e_{U_0}$, where $e_{U_0}=|U_0|^{-1}\sum_{u\in U_0}u$, act there by the ordinary double coset operators (sum over the $q_j$ cosets). Their characteristic polynomials reduce and multiply along composition series of the original modules. If $d>0$, then the eight fixed vectors for $Z$ are already accounted for by a single $U$. This is impossible since $T_{s_4}$ has multiplicities $6,2$ on $X$ and $2,6$ on $Z$ for the two eigenvalues $q^2,-1$, distinct modulo $3$. Thus $d=0$. $a\le2$ and $3\mid1+2a$ by~\eqref{e67:relation}, so $a=1$.

The five restrictions other than $Z^0$ form an integral basis. Indeed the decomposition map is onto by Brauer induction applied to the trivial character, followed by tensoring each term with the given Brauer character and using Fong--Swan on the elementary subgroups. Now use the coefficient $1$ of $Z$ in~\eqref{e67:relation}. These restrictions are permuted by $\Delta$ and their orbit sums therefore form a basis of the invariant lattice. In the basis $U,V,W_*$ these orbit sums are $X^0,Y^0,X^0+2Y^0+Z^0$. Hence
\[
                    |b_1g-ec|=1,\qquad 3\mid 2b_1+e.
\]
If either $b_1$ or $e$ vanishes, then the congruence makes both divisible by $3$, contrary to the determinant. Thus $b_1,e>0$. If $c>0$, then the two numbers $e/b_1,g/c$ differ by at most $1$. The ratio of the degrees of $Z^0$ and $Y^0-X^0$ is a weighted mean of these numbers, and so is the ratio of their $U_0$-fixed dimensions. The former is $t^3/(t(t+1)-1)>14$, whereas the latter is $1$. Thus $c=0$, forcing $b_1=g=1$. Now $\dim V^{U_0}=8$, so $e=1$. By~\eqref{e67:relation} the sum of the three $T_i^0$ is $3U+3V+W_*$. Transitivity of $\Delta$ gives equal multiplicities of $U$ and of $V$ in $T_1^0,T_2^0,T_3^0$, with a single $W_j$ in each. Numbering them accordingly gives
\[
 X^0=U,\quad Y^0=U+V,\quad T_i^0=U+V+W_i,\quad Z^0=V+W_*.
\]

\emph{The stable equivalence.}
For $Q=\langle x\rangle$ of order $3$ there is only one $b$-subsection at the specified element $x$. In fact conjugate any such subsection into the maximal pair and use $E$ to send its element back to $x$. The composite centralises $x$, hence fixes each block of $\Cent_G(x)$. The unique subpair at $Q$ therefore gives the whole of $\Br_Q(b)$.

$U$ is a trivial source module with $U(D)\ne0$. By transitivity of the Brauer construction, $U(Q)$ has nonzero Brauer quotient at $D/Q$. For a $3$-regular $y\in\Cent_G(Q)$ its Brauer character at $y$ is $X(xy)$. Indeed split the lift to a $3$-permutation lattice into $y$-eigenspaces, each still a permutation lattice for $Q$, and take the trace of $x$ on each. The entry at $X$ in the generalised decomposition column has absolute value $1$ and is the multiplicity of the unique simple module of the centraliser block, so it is $1$. Thus $U(Q)$ is simple, with vertex $D$ and trivial source. Puig's structure theorem for nilpotent blocks~\cite[1.6--1.7]{hfPuig} now gives a source algebra isomorphic to $kD$ as a $D$-interior algebra, since the matrix factor is the endomorphism algebra of a source of the simple (see Salminen~\cite[Theorem~2.1 and the sentence following it]{Sal08}). At $D$ itself this follows from the primitive corner of $kTf$.

These verify the hypotheses of Puig--Zhou~\cite[Theorem~1.10 and Corollary~4.6]{ar10041702}, at every nontrivial subpair. Indeed $\Cent_D(Q)=D$ and $\Cent_E(Q)=1$ for $1\ne Q\le D$. By the proof of that corollary the stable equivalence of Morita type is given by an indecomposable summand of $fkGb$ of vertex $\Delta D$ for $I\times G$. This summand is unique, since the Brauer quotient at $\Delta D$ is $kTf$, indecomposable already as a $(T,T)$-bimodule. Thus it is invariant under simultaneous automorphisms preserving the pair.

Compose with the functor given by multiplication by $i$ to obtain a stable functor $F_B$ to $kL$. This functor takes $3$-permutation modules to $3$-permutation modules since on $D$ it gives a direct summand of restriction, and $D$ is Sylow in $L$. The nonprojective image of $U$ has vertex $D$. In fact the inverse of the composite is a summand of $kGi\otimes_{kL}-$, and every $kL$-module projective relative to a subgroup of order $3$ is a summand of a module induced from that subgroup. For such a subgroup $Q$ the inverse therefore takes every relatively $Q$-projective module to a summand of $kGi\otimes_{kQ}M$ for some $kQ$-module $M$. Since $i$ commutes with $Q$, this in turn is a summand of $kG\otimes_{kQ}M$, which cannot have $U$ as a summand.

Consider the multiplicity at $D$. Applied to $U(Q)$, the correspondence for indecomposable $3$-permutation modules gives that $U(D)$ is indecomposable for $\Norm_{\Cent_G(Q)}(D)/D$. Its $f$-part is nonzero since all the blocks in $\Br_D(b)$ are conjugate in $\Norm_G(D)$ and $U(D)\ne0$. The stabiliser of $f$ in $\Norm_{\Cent_G(Q)}(D)$ is $T$ since $\Cent_E(Q)=1$. Thus $fU(D)$ is indecomposable for $T/D$, by the full idempotent for the orbit of $f$. It is simple since $f$ has defect $0$ modulo $D$. Hence $\dim iU(D)=1$. The indecomposable $3$-permutation modules for $L$ with vertex $D$ are inflated simple modules of $E$, and the Brauer quotient of $F_B(U)$ is a summand of $iU(D)$. Therefore $F_B(U)$ is stably isomorphic to a module of dimension $1$. Twist the isomorphism by the inverse character to obtain $F_B(U)=k$ stably. With this choice a representative of $\tau$ preserving the pair still acts on $kL$ by the given group action modulo inner automorphisms, since its character twist must fix the trivial module.

The $3$-permutation module $A_0$ has layers $U,V,U$ from head to socle. Indeed the simple $V$ cannot split off since it would lift as a direct summand of the permutation lattice, whereas the ordinary character $X+Y$ has no constituent reducing to $V$ alone. A summand $U$ would leave a self-dual complement of length $2$ with distinct self-dual factors, necessarily split. Now use $\dim\Hom(U,A_0)=1$ and self-duality. Neither $A_0$ nor $A_0/U$ is projective, by the Cartan entry $5$ at $U$. The image of $A_0$ has a nonzero stable homomorphism from $k$. Indeed a map from a simple which factors through a projective into a module without projective summands must vanish, by essentiality of the socle of an indecomposable projective. Hence the nonprojective summand has a vertex of order $3$, since a summand with vertex $D$ would have to be $k$. It is
\[
               T_0=k[L/(Q\rtimes\langle-1\rangle)].
\]
Indeed this module and its variant induced from the sign of the involution account for the two projective covers over $\Norm_L(Q)/Q\simeq\mathfrak{S}_3$ by their Brauer quotients. Their restrictions to $D$ have one orbit module for each line stabiliser, all permuted transitively, and only $T_0$ admits a map from $k$. The constant inclusion and augmentation span the two Hom spaces. Applying $F_B$ to the two short exact sequences for $U\subset A_0$ and $V\subset A_0/U$ therefore gives
\[
              F_B(V)\simeq \ker(T_0\longrightarrow k)/k
                    \quad\text{stably}.
\]
Here the quotient map $A_0/U\to U$ is stably nonzero by applying the same argument to the dual inclusion, and the augmentation kills the constants since $3\mid12$. In the first triangle the cone of the constant inclusion is $T_0/k$. Every map $T_0/k\to k$ comes from a multiple of the augmentation on $T_0$, so the induced epimorphism may be used in the second triangle. Its kernel is the indicated quotient.

\emph{Lifting the stable equivalence in twisted type.}
Compare with the principal block $B_0$ of $\mathrm{PSL}_3(4)$ as in Craven--Rouquier~\cite[\S5.4.1]{ar10101378}. The Sylow $3$-subgroup is $D$ with normaliser $L$, and distinct Sylow subgroups intersect trivially. Indeed one can take the projective images of $\operatorname{diag}(1,\omega,\omega^2)$ and the coordinate $3$-cycle, for $|\omega|=3$ in $\mathbb{F}_4^\times$. The first has centraliser $D$, by the permutations of its eigenvalues up to scaling, and every nonidentity element of $D$ has a lift with those three distinct eigenvalues. The diagonalising matrix may be chosen of determinant $1$. Hence the elements of $D-\{1\}$ are conjugate, and so are conjugate under the normaliser by Burnside's fusion theorem~\cite[Corollary~8.1.15]{Linck}. For $J=\mathrm{PSL}_3(4)$ and $g\in J\setminus L$ the intersection $L\cap{}^gL$ has order prime to $3$. Thus $kJ$ restricted to $L\times L$ is the sum of $kL$ and projective bimodules by the double coset decomposition. Multiplication $kJ\otimes_{kL}kJ\to kJ$ splits as a bimodule map since $3\nmid|J:L|$. Its kernel becomes projective on restriction to $L\times L$ by the same decomposition and cancellation, so is projective. The algebra $kL$ has only one block since $\Cent_L(D)=D$ and $D$ is normal. Thus restriction and induction followed by projection onto the principal block give inverse stable equivalences of Morita type. Denote the first by $F_0$. Write $U',V',W'_i$ for the simples of $B_0$ of dimensions $1,19,15$ respectively. Then
$F_B(U)=F_0(U')$ and $F_B(V)=F_0(V')$ stably. For the latter, the permutation module on the $21$ projective points has augmentation kernel modulo constants $V'$ by the decomposition matrix in \cite[\S5.4.1.2]{ar10101378}. The points fixed by the four lines of $D$, three per line, form a single orbit of length $12$ with permutation module $T_0$. The other nine points give a projective module since they form a regular $D$-orbit. The same two triangles as above give the assertion, since the inclusion and augmentation are stably nonzero on $T_0$.

The claim is that $F_0^{-1}F_B$ also induces a bijection between the remaining simple modules. Both blocks have self-dual simples and Cartan matrix
\[
 \begin{pmatrix}
 5&4&1&1&1\\
 4&5&2&2&2\\
 1&2&2&1&1\\
 1&2&1&2&1\\
 1&2&1&1&2
 \end{pmatrix}.
\]
For $B_0$ use the same decomposition table and the real ordinary characters in the block (complex conjugation fixes these characters in the character table \texttt{L3(4)} in CTblLib~\cite{CTblLib}). The hearts of the indecomposable projective modules are indecomposable by the Erdmann--Kawata criterion in Koshitani--Kunugi--Waki~\cite[Lemma~1.9]{KKW02}. Indeed the blocks are wild, and each simple with diagonal Cartan invariant $2$ has Cartan invariant $2$ with another simple. In the heart of an indecomposable projective module the multiplicities in the head and socle coincide, by duality, and their sum is bounded by the total multiplicity, since these hearts are indecomposable of length greater than $1$. For a projective cover of $S$ the multiplicity of $T$ in the head of the heart is $\dim\operatorname{Ext}^1(S,T)$. This gives
\[
 \dim\operatorname{Ext}^1(W_i,V)=1,\qquad
 \operatorname{Ext}^1(W_i,U)=\operatorname{Ext}^1(W_i,W_j)=0,\qquad
 \dim\operatorname{Ext}^1(V,U)\le2
\]
for all $i,j$, also with the arguments reversed and with primes. Thus the radical layers of the projective cover of $W'_i$ are
\[
 W'_i,\quad V',\quad U'\oplus W'_j\oplus W'_l,\quad V',\quad W'_i
 \qquad(\{i,j,l\}=\{1,2,3\}).
\]
Indeed the three intervening factors of the heart are distinct, with no extensions between different ones. They therefore form a single semisimple layer, since the head and socle of the heart are both $V'$.

Let $M$ represent the image of $W_i$ under $F_0^{-1}F_B$ without projective summands. Its head and socle contain only $W'_j$ since the stable homomorphisms to and from $U',V'$ vanish and homomorphisms to and from simple modules inject into the corresponding spaces of stable homomorphisms as above. It is indecomposable, since it has stable endomorphism ring $k$ and no projective summand. Suppose $M$ is nonsimple. Write $J=J(B_0)$, let $P_M$ be its projective cover with kernel $L_M$, and set $h=\ell(M/JM)$ where $\ell$ denotes composition length. The cover kills its socle, so $J^4M=0$ and $J^3M$ is a sum of copies of $V'$ in the socle, hence zero. Thus $JM/J^2M=(V')^v$ for $v\ge1$ and $J^2M=\operatorname{soc}M$. Since stable equivalences preserve $\operatorname{Ext}^1$ here, $\dim\Hom(L_M,V')=1$ and $\Hom(L_M,U')=0$. Hence
\[
 (L_M+J^2P_M)/J^2P_M=(V')^{h-v},\qquad h-v\le1.
\]
All $h$ copies of $U'$ in $J^2P_M/J^3P_M$ come from $L_M\cap J^2P_M$ and therefore from $JL_M$, since $L_M/JL_M$ has none. Multiplying the layer $(L_M+J^2P_M)/J^2P_M$ by $J/J^2$ bounds their number by $2(h-v)$. Consequently $h=2,v=1$. The argument applied to $M^*$ gives socle length $2$, using the equalities for $\operatorname{Ext}^1$ with arguments reversed. Thus $\dim M=79$. But in the stable Grothendieck group the Cartan columns give $[W_i]=6[U]$, since multiplication of the matrix above by $(-5,6,-1,-2,-2)^{\mathrm{t}}$ gives $(-6,0,1,0,0)^{\mathrm{t}}$, and the last three indices are interchangeable. The image $M$ must have dimension $6$ modulo $9$ since projectives have dimension divisible by $9$. This contradiction proves that the three images are precisely the three remaining simples in some order.

Take a $2$-element of $\Norm_{G\rtimes\langle\tau\rangle}(D,f)$ representing $\tau$ modulo $G$, and let its cyclic group act on $kL$ through the induced matrices on $D$. The bimodule inducing $F_B$ is invariant by the uniqueness and corner calculations above. For an intertwiner $u$ and cyclic order $n$, multiply $u$ by an $n$th root of $u^{-n}$ in $k[u^n]$, which exists since $3\nmid n$. This gives a simultaneous action on the bimodule, and both block algebras are symmetric without simple direct factors. Apply Craven--Rouquier~\cite[Proposition~4.26 and Corollary~4.30]{ar10101378}, with $A=kL$ and $B$ as above. Their perversity on $kL$ is $0$ on the trivial character, $3$ on the other linear characters and $2$ on the character of degree $2$. It is invariant. For this increasing perversity the images of the
simples are determined up to permutation by the construction in
\cite[\S\S3.1.2 and~3.2.1]{ar10101378}. In the complexes of
\cite[\S5.4.1.2]{ar10101378} the negative terms are projective
and the terms of degree $0$ are the Green correspondents.
The five stable classes therefore agree with those of $F_0$ on
the simples, hence with those of $F_B$. The corollary therefore gives a two-sided tilting complex invariant under the diagram automorphism, after composition with the Morita equivalences for the full idempotents $f$ and $i$ in the Brauer correspondent and in $kIf$, respectively.

\emph{Opposition and the grading by the diagonal quotient.}
For the split group the argument requires a stronger form of Corollary~\ref{ta:sizes}. Choose a prime power $Q$ sufficiently close to $-q$ in $\mathbb{Z}_3^\times$, so $3\parallel Q+1$. For the adjoint groups compare the sums of blocks for $1$ in split type at $q$ and twisted type at $Q$, with the two gradings by the respective quotients of order $3$. The details are needed since the action on characters with values in $k^\times$ does not detect these gradings.

Use the cocharacter lattice $Y_0$ of the adjoint group and denote its quotient by the coroot lattice by $C\simeq\mathbb{Z}/3$. Over a coefficient ring $A$ in characteristic~$3$ set
\[
             \Lambda_A=A[C]=A[z]/(z^3-1),\qquad
             \Delta(z)=z\otimes z.
\]
A coaction is exactly a $C$-grading, as one sees by comparing coefficients of $1,z,z^2$. On the completed group algebra $R$ of Lemma~\ref{ta:family} use the substitution
\[
                    \rho_z(e^\lambda)=e^\lambda z^{[\lambda]} .
\]
This is an automorphism after extension to $\Lambda_A$. Indeed the augmentation ideal goes into its sum with $(z-1)$, and $(z-1)^3=0$. The inverse uses $z^{-1}$. Every Weyl element acts trivially on $C$, hence the substitution preserves each subring $R^s$ of invariants under a reflection $s$, and applying it on every factor of a Bott--Samelson bimodule gives a compatible isomorphism. Over $\Lambda_A^{\otimes n}$ one has $\rho_z\rho_{z'}=\rho_{zz'}$ and $\rho_1=1$. The right twist $\mathrm{R}_{\psi_t\sigma}$ commutes with this substitution whenever $t\sigma$ acts trivially on $C$, as happens for $t=q^{-1},\sigma=1$ and for $t=Q^{-1},\sigma=\tau$. Here $\tau=-w_0$. The identity for $t$ varying on a set which is both open and closed with fixed residue follows by continuity of the powers and $z^3=1$. Thus the action extends to the twisted bar construction and commutes with its last face. The diagram automorphism normalises it by $z\mapsto z^{-1}$.

For the Frobenius endomorphisms of the two groups the coaction is the quotient grading. To see this, use the isomorphism from the geometric kernel of the simply connected covering to $C$ given by the choice of torus monodromy generators in Lemma~\ref{geo:trace}. The covering is an \'etale torsor. Take its $\Lambda_\kappa$-local system $\mathcal{L}_z$ of rank $1$ for $c\mapsto z^c$. Multiplication of lifts gives a normalised multiplicative structure, with the trivialisation induced by the unique lifts of the unipotent subgroups. Frobenius fixes the kernel and its lift gives the normalised Frobenius isomorphism. On the open Whittaker cell tensoring with $\mathcal{L}_z$ is exactly the torus substitution, since the monodromy of the covering there is the quotient $Y_0\to C$. For the functor of convolution on Whittaker sheaves in Lemma~\ref{geo:trace}, the projection formula gives
\[
 (N*M)\otimes\mathcal{L}_z
      \simeq (N\otimes\mathcal{L}_z)*(M\otimes\mathcal{L}_z).
\]
Hence the representing bimodule changes by restriction of both actions along the substitution. These isomorphisms commute with composition by multiplicativity. These computations are valid after extension of coefficients to $\Lambda_\kappa^{\otimes n}$, by regarding the objects as carrying the extra coefficient action. In particular on the additive generators scalar extension just extends the morphisms by tensoring with the same coefficient ring, and the isomorphisms extend to complexes and colimits. On each successive quotient for the powers of $(z_1-1,\ldots,z_n-1)$ the monodromy of each of these local systems is trivial. The monomials in the $z_j-1$ of fixed total degree, with individual exponents at most $2$, give a basis of the quotient over $\kappa$. Thus tensoring with $\mathcal{L}_z$ preserves the parts of the monodromy characters of order prime to $3$.

As in the proof of Lemma~\ref{geo:trace} for a multiplicative local system over a finite-dimensional local algebra, in bar degree $n$ let $m$ be multiplication on the $n+1$ factors. $m^*\mathcal{L}_z\simeq\mathcal{L}_z^{\boxtimes(n+1)}$. Multiplicativity cancels the intermediate unipotent and torus actions, and the normalised Frobenius isomorphism gives the last face and twisted conjugation descent. Thus the same projection formula, also on the correspondences defining the trace functor, gives tensoring on the twisted conjugation quotient. At the unit the element $h\in H$ acts there by
\[
             z^{\delta_F(h)},\qquad
             \delta_F(h)=\widetilde h^{-1}F(\widetilde h)\in C
\]
up to inversion in $C$, as is seen by applying twisted conjugation to a lift of the unit. Here $\widetilde h$ is any geometric lift of $h$. Lang's theorem~\cite[Theorem~7.1(i)]{CE04} gives surjectivity with kernel $G$. The isomorphism on the bar augmentation uses the trivialisation at the unit. It is multiplicative in $z,z'$ by multiplication of lifts, and hence determines the full coaction, including its nilpotent coefficients. An inversion just reindexes the weights by $c\mapsto-c$.

The change of twist in Lemma~\ref{ta:change} commutes with this action. For a simple coroot $\alpha^\vee$ take the anti-invariant element
$v=e^{\alpha^\vee}-e^{-\alpha^\vee}$. Its linear part
$2\alpha^\vee$ is nonzero modulo $3$ by the Cartan matrix.
The two exponents have class $0$ in $C$. Thus multiplication
$B_s\to R$ is homogeneous and the generator
$1\otimes v-v\otimes1$ of its kernel has degree $0$. The
isomorphism from $R_s$ to this kernel commutes with the
coaction. Thus the tensor product $T_{\mathrm{long}}$ of the
complexes $\Delta_s$ along a reduced expression for $w_0$ has
the same property under the isomorphism with $R_{w_0}$ in the
derived category of bimodules. On its inverse use the dual coaction,
for which evaluation and co-evaluation are homogeneous.

The diagram automorphism takes the product to the product for another
reduced expression. Choose the braid isomorphism inducing the
given map on $R_{w_0}$. Indeed, by invertibility,
$\End(T_{\mathrm{long}})=R$ maps isomorphically to the endomorphism
ring of $R_{w_0}$, and the negative self-extensions vanish.
Thus any braid isomorphism can be adjusted uniquely by a unit of
$R$. This holds also over each $\Lambda_\kappa^{\otimes n}$.
The relations between the diagram automorphism and the substitutions
on $R_{w_0}$ therefore hold on the product. For the monoidal
isomorphism in Lemma~\ref{ta:change}, both functors still take the
additive generators to objects isomorphic to stalk complexes after
these extensions. On stalks the maps in degree $0$ are unchanged
by passage to the derived category of bimodules and the mapping
spaces are discrete. Hence the diagrams for naturality, tensor
products and the coaction lift together. Extension to complexes,
direct summands and colimits gives the equivariance of the change
of twist on the trace.

Take $\sigma=\tau$ in Lemma~\ref{ta:family} on an open and closed
neighbourhood $X$ of $-q^{-1}$ with constant residue and containing
no root of unity. At reciprocals of primes in $X$ the endomorphisms
of $\operatorname{tr}(B)$ are concentrated in degree $0$ by
Lemma~\ref{geo:trace} after faithful scalar extension. These points
are dense by Dirichlet's theorem. Thus $\mathcal{E}_X$ is concentrated
in degree $0$. To see how its coaction specialises, use $E,M$ of
\eqref{ta:ordinaryhh}. Apply the substitution to every factor of
$B$ and the induced map to ${}^\vee B$. Conjugating maps by
these isomorphisms acts on $E$ and $M$ over $\Lambda_A$. Both
actions of $E$ on $M$ are equivariant since the substitution
commutes with the twist on the middle factor. In bar degree $n$ this therefore
gives a map on $M\otimes_A E^{\otimes_A n}$ after extension to
$\Lambda_A$, commuting with all faces and degeneracies. The maps
commute with composition in the trace by the evaluation and co-evaluation
formula in the proof of Lemma~\ref{ta:family}.

Since $\Lambda_A$ has basis $1,z,z^2$ over $A$, extension of
scalars commutes with the bar construction and with cohomology.
At $z=1$ this gives the identity, and the composite for $z,z'$
is the substitution in $zz'$. Consequently, if the map on
$\mathrm{H}^0(\mathcal{E}_X)$ is $\sum_{i=0}^2\pi_i z^i$, then
comparing coefficients gives
\[
 \sum_i\pi_i=1,\qquad \pi_i\pi_j=\delta_{ij}\pi_i,\qquad
 \pi_l(xy)=\sum_{i+j=l}\pi_i(x)\pi_j(y)
 \quad (i,j,l\in C).
\]
The maps commute with evaluation at each point of $X$ by the
bar formula. In a local basis of the finite projective module
$\mathrm{H}^0(\mathcal{E}_X)$ the entries of the three projections,
multiplication and the diagram automorphism are locally constant.
Shrink $X$ to make all these entries constant. The two fibres at
$-q^{-1}$ and $Q^{-1}$ thus have isomorphic graded endomorphism
algebras with diagram automorphism acting by inversion on the
degrees. Extension from the finite coefficient field to $\kappa$
gives the two quotient gradings computed above.

The passage to graded modules proceeds as follows. In either geometric
fibre write $A'$ for the series algebra over $\kappa$ and $P$
for the compact generator corresponding to $\operatorname{tr}(B)$,
using the change of twist in the split fibre. Write $\rho_z$
also for the substitution $a\mapsto az^j$ on $A'_j$. Over
$\Lambda_\kappa$ the isomorphisms on $B$ above give, on
applying the trace,
\[
 \theta_z:P\otimes\Lambda_\kappa
       \longrightarrow \rho_z^*(P\otimes\Lambda_\kappa),
\]
where the star denotes restriction of scalars. Use the
direction in which $\theta_z$ is semilinear for $\rho_z$.
Composing the maps for $z$ and $z'$ gives the map for $zz'$.
The coaction on $\End(P)$ is conjugation by these isomorphisms,
up to the simultaneous inversion of degrees.

For an ungraded complex $M$ let $\mathcal{I}(M)$ have a copy of
$M$ in every degree, with $a\in A'_j$ sending $m$ in degree
$i$ to $am$ in degree $i+j$. This is both left and right
adjoint to forgetting the grading, and when $\mathcal{I}$ is the right adjoint,
the counit is given by summation. All these functors are exact.
Thus $\mathcal{I}(P)$ is a compact generator of the graded
derived category. Its underlying complex is
$\rho_z^*(P\otimes\Lambda_\kappa)$, by writing $z^i$ for
the copy of degree $i$. Hence its self-extensions in nonzero
degrees vanish by adjunction and $\theta_z$.

With $w^3=1$ the substitution $z\mapsto wz$
maps $\mathcal{I}(P)$ to $\mathcal{I}(\rho_w^*P)$, where
extension of coefficients to $\kappa[w]/(w^3-1)$ is understood.
Follow this by $\mathcal{I}(\theta_w^{-1})$ and denote the
result by $S_w$. By the composition law its coefficients
$e_i$ in $\sum_i e_iw^i$ are orthogonal idempotents of sum $1$.
Conjugation by $S_w$ takes $\mathcal{I}(f)$ to
$\mathcal{I}(\theta_w^{-1}\rho_w^*(f)\theta_w)$ for $f\in\End(P)$.
Every graded endomorphism has a unique expression
$\sum_i\mathcal{I}(f_i)e_i$. Indeed under the right adjunction
$\mathcal{I}(f_i)e_i$ corresponds to
\[
 \rho_z^*(P\otimes\Lambda_\kappa)
 \xrightarrow{\theta_z^{-1}}P\otimes\Lambda_\kappa
 \xrightarrow{[z^i]}P\xrightarrow{f_i}P ,
\]
by setting $z=1$ after applying $S_w$ and taking the
coefficient of $w^i$. This proves the assertion and shows
that multiplication is determined by the coaction on
$\End(P)$. The diagram automorphism takes $e_i$ to $e_{-i}$.
Consequently the isomorphism of the endomorphism algebras
with coaction gives an isomorphism of the endomorphism rings in
the graded categories, commuting with the diagram action. Derived
Morita equivalence gives the desired equivalence. It commutes
with forgetting the grading by the left adjunction, since
restriction along $\mathcal{I}:\End(P)\to\End(\mathcal{I}(P))$
on the complexes of maps out of the generators is exactly
that adjunction. Here one can use functorial truncation as
in Lemma~\ref{ta:change}, since both endomorphism algebras
are concentrated in cohomological degree $0$.

The ungraded equivalence takes one covering block to the other.
Indeed the Cartan matrices of corresponding blocks are congruent
over $\mathbb{Z}$ by the equivalence on perfect complexes, and the
largest elementary divisor is the defect group order
by~\cite[\S1.3, p.~16]{Sam14}. Only one block in each sum has
defect group of order $27$. The covering idempotents lie in
degree $0$ by~\cite[Proposition~6.8.11]{Linck}. Hence the graded
equivalence restricts to these blocks. In either covering block
algebra $A'$ multiplication by the image of a coset representative
maps the component of degree $0$ of a graded module $V$
isomorphically onto the component of the corresponding degree.
Thus $A'\otimes_{A'_0} V_0\to V$ is an isomorphism. Taking degree
$0$ and induction are inverse equivalences and commute with the
diagram automorphism. The invariant two-sided complexes are obtained
by evaluation on the regular module with its right multiplications
as in Lemma~\ref{ta:change}. Composition with the equivalence for
twisted type and the isomorphism between the local algebras above
gives the required invariant complex in split type.

\emph{Field automorphisms.}
Write $\varphi=F_r$. For each of the two Frobenius endomorphisms the substitutions $\mathrm{R}_{\psi_{u^{-1}}}$, $u\in1+3\mathbb{Z}_3$, give a group action on the endomorphism algebra of the image under the trace functor of the generator of Lemma~\ref{geo:trace} over the finite field. Indeed they commute with the twist and preserve each Bott--Samelson bimodule by applying $\psi_u$ on every tensor factor, compatibly with products. The image is finite, hence a $3$-group since raising to any power prime to $3$ is surjective on this abelian group. By the equivalence given by this generator, the isomorphism classes of the induced functors after scalar extension thus form a quotient of a finite $3$-group. Let $e_1$ be the sum of the block idempotents of $H$ in the series of the semisimple $3'$-element $1$. If a group automorphism induces a functor isomorphic to the identity, then evaluation on the regular module and its right multiplications shows that the induced automorphism of $kHe_1$ is inner.

By lifting the exponent, $3\nmid a$. In twisted type $a$ is odd, $\varphi^a=\tau$, and $\varphi^2$ is inner on $kHe_1$ by the preceding argument, since $r^2\equiv1\bmod3$ and the order of its functor divides $a$. Thus $\varphi\tau=(\varphi^2)^{(a+1)/2}$ is inner. In split type with $r\equiv1\bmod3$, $\varphi$ is inner. In split type with $r\equiv-1\bmod3$ choose $Q=r^j$ arbitrarily close to $-q$. This is possible since $\langle r\rangle$ contains $-1$ modulo every power of $3$. Necessarily $j$ is odd and $3\nmid j$ by reduction modulo $9$. By Corollary~\ref{ta:sizes} the equivalence for the adjoint groups intertwines the two field automorphisms and the two diagram automorphisms, so $\varphi\tau$ is inner also in this case.

The indicated inner action preserves each degree of $kHb$. If $v$ implements it and the $v_i$ are its homogeneous components, then the $v^{-1}v_i$ commute with every homogeneous element, hence are central, and sum to $1$. One of the $v_i$ is therefore a unit by locality of the centre. Dividing it by a group unit of the same degree gives a unit of $B$. Hence modulo inner automorphisms the action on $B$ has order dividing $3$, and is trivial since its order also divides $2a$. The action is also inner on the Brauer correspondent by equality of the supports before Lemma~\ref{e67:quot}. By~\cite[Theorem~5.12.2]{ar250104113} and the lifting argument in~\ref{e67:levi}, the field and diagram automorphisms preserving the pinning generate a subgroup of index dividing $3$ in the outer automorphism group, since the diagonal outer automorphisms form a normal subgroup of order $3$. The field and diagram automorphisms commute and their orders divide $2a$, so their images generate a Hall $3'$-subgroup. For this subgroup the complex is thus invariant and the quotient by the support has order at most $2$. Lemma~\ref{e67:quot} proves~\eqref{eq:brauercompat}.

\subsection{Type \texorpdfstring{$\mathsf{E}_7$}{E7} at \texorpdfstring{$3$}{3}}\label{gr:15.7}

Let $p=3$. There is no nontrivial abelian defect in the unipotent series by Kessar--Malle~\cite[Proposition~8.3]{KM}. In the other series the quasi-isolated $3'$-elements have order $2$ or $4$ by~\cite[Table~3, p.~2335]{ar0402276}. Thus $q$ is odd. In cases~11, 16 and~18 of Kessar--Malle~\cite[Table~4]{KM} and their Ennola duals, $\operatorname{rank}([C^\circ,C^\circ])=6$. Here $(S^{C^{F^*}})^\circ$ in~\ref{e67:levi} may be trivial since the nonidentity component can act by inversion on the central torus. Take the centraliser of $S=\Zent^\circ(C^\circ)$, which is normalised by $C^{F^*}$. The Levi subgroup is determined by $s$ and hence is preserved together with its rational class. Since the Levi subgroup contains $C^\circ$, its connected centre is exactly $\Zent^\circ(C^\circ)$. There are just two parabolic subgroups with this Levi subgroup, and they are opposite. The stabiliser modulo the Levi subgroup therefore has order at most $2$, since a parabolic subgroup is self-normalising. Apply Proposition~\ref{jm:levi} for this stabiliser, whose Levi subgroup has derived type $\mathsf{D}_6$ or $\mathsf{E}_6$. Indeed, its semisimple rank is $6$, and the determinant of its Cartan matrix divides that of the subsystem of type $\mathsf{D}_4\mathsf{A}_1^2$ or $\mathsf{E}_6$ with square quotient. The determinants of these subsystems are $16$ and $3$, respectively. Among the diagrams obtained by deleting one node from $\mathsf{E}_7$, only $\mathsf{D}_6$ and $\mathsf{E}_6$, respectively, satisfy these conditions. Case~7 has cyclic defect since the Levi subgroup has derived type $\mathsf{D}_6$ and one-dimensional connected centre with $2$-primary component group. By Kessar--Malle~\cite[Table~4 and Proposition~5.3]{KM}, the remaining possibilities are cases~4 and~13 and their Ennola duals. Here also use Kessar--Malle~\cite[Remark~6.8 and Proposition~6.9]{KM25}. The two pairs in each of cases~7 and~11 are treated separately by the same argument, and the correction for the unnumbered series in the case $\Phi_1.E_6(q).2$ concerns two blocks of nonabelian defect.

For $q\equiv1\bmod3$ the blocks of the centralisers in the maximal Brauer pairs in Kessar--Malle~\cite[Lemma~5.2 and Proposition~5.3]{KM} have central defect $D$ in split Levi subgroups $L=\Cent_G(D)$ with derived types $\mathsf{D}_4,\mathsf{A}_1^2$ respectively. Their connected centres are split and the component groups of the centres are $2$-groups. Thus Lemma~\ref{bcs:split} applies. Indeed projection onto the torus quotient of the Levi subgroup maps $D$ isomorphically onto its rational $3$-part, since the centre of the derived group has order a power of $2$. This gives a retraction onto $D$. The centre condition in Lemma~\ref{bcs:cuspidal} follows since a proper rational parabolic subgroup of the Levi subgroup adds a split torus of positive dimension to the connected centre.

For a quotient $G=G_0/Z$ the split calculation is made on
$G_0$. The inverse image of $D$ is $D_0\times Z$, where $D_0$
is its unique Sylow $3$-subgroup. Hence normalisers and centralisers lift. Averaging over $Z$ gives isomorphisms of the block algebras of the group and its normaliser with the corresponding block algebras of the quotients. On the block bimodule and its Green correspondent, $Z$ acts trivially on both sides, since the two central actions on the
regular bimodule coincide. The Brauer construction at
$\Delta D_0$ is unchanged upon deflation to $\Delta D$,
since the actions and the relative traces correspond under $D_0\simeq D$. Thus the Green correspondent gives the required equivalence for the quotient. Average its projection in the given extension of $G$.

The Green correspondent is invariant under simultaneous automorphisms preserving the block and $D$, by uniqueness. The subgroup of the outer automorphism group generated by diagonal and field automorphisms here need not be cyclic. For any extension $G\trianglelefteq A$ of $3'$-index stabilising $b$, $\Norm_A(D)$ acts by conjugation on the bimodule $b kG b'$ and $\Norm_G(D)$ acts by its usual left and right actions. The action on bimodule endomorphisms therefore factors through $A/G$. By Green correspondence this summand has multiplicity one in the restriction of the regular block bimodule. Its projection modulo the radical of the bimodule endomorphism algebra is invariant and lifts equivariantly, by averaging lifts and lifting idempotents through nilpotent ideals. Hence the resulting action gives a splitting of the extension in Lemma~\ref{e67:quot}.

On a degree in the support, the composite with the inverse of the map defined by the Brauer homomorphism is multiplication by the centralising unit $u$ on the global side and $\Br_D(u)^{-1}$ on the local side. Since $\Br_D(u)$ is a unit, the coset contains a representative centralising $D$. Writing $u$ as a block element times this representative recovers the conjugation action in this product. On the regular bimodule this composite induces the identity on the Brauer construction at $\Delta D$, since there the two multipliers become the inverse Brauer images, which commute with $k\Cent_G(D)\Br_D(b)$. The summand has nonzero Brauer construction there. The composite on this summand therefore has residue $1$ in its local endomorphism algebra, since its difference from the identity is noninvertible. Thus the splitting has the required values and Lemma~\ref{e67:quot} proves the split case.

Suppose $q\equiv-1\bmod3$. Write $m=(q+1)_3$ and $W=C_2\wr\mathfrak{S}_2$. Compare the series for the adjoint group $\widehat S$ with simple normal subgroup $S$ of index $2$. The semisimple elements in the adjoint dual have alcove representatives $\omega_1^\vee/2,\omega_4^\vee/4$, in Bourbaki numbering, by Bonnaf\'e~\cite[Theorem~5.1 and Table~3, p.~2335]{ar0402276} and Kessar--Malle~\cite[p.~345 and Table~4]{KM}. The two coweights have coordinates $(2,2,3,4,3,2,1)$ and $(4,6,8,12,9,6,3)$ in the basis of simple coroots by the Cartan matrix. Thus these representatives lift to elements $t$ of orders $2$ and $4$, respectively, in the geometric torus of the simply connected dual of $\widehat S$. The first lift is rational in the split torus since $q$ is odd. In the Ennola dual of case~13 the two $\mathsf{A}_3$ factors are separate
and split. This forces $q\equiv1\bmod4$. Indeed if $q\equiv-1\bmod4$,
then the split Frobenius takes the element of order $4$ to its inverse.
Conjugation by $w_0=-1$ preserves the two factors separately
but induces opposition on each, which is outer in type $\mathsf{A}_3$.
The only other choice modulo the connected Weyl stabiliser differs
by the nontrivial component and exchanges the two chains, as seen
on the extended diagram with node four deleted. Neither choice
gives the required rational type. For $q\equiv1\bmod4$ the split
representative works, and the other rational class exchanges the
chains. Thus both in case~4 and in the Ennola dual of case~13 there is a rational lift in the split torus. Write $z$ for the central involution of the simply connected dual. The lifts $t,zt$ are nonconjugate in case~4 and conjugate in case~13. Indeed the stabiliser of the lift in the adjoint centraliser is its identity component by connectedness of the centraliser upstairs. Its index is respectively $1$ and $2$, and geometric conjugacy of the lifts implies rational conjugacy by that same connectedness.

The block sum for $t$ in $\widehat S$ contains a block covering the chosen block of $S$. Indeed, by Hiss~\cite[Theorem~3.1]{Hiss90} the block on $G_0$ contains a character in the ordinary series of $s$. Choose a Deligne--Lusztig character in which it occurs, with dual torus containing $s$. The inverse image of this torus under the dual isogeny contains $t$. By duality of tori the corresponding character of the torus on the adjoint side restricts along the isogeny to the one on the simply connected side. The same holds for the Deligne--Lusztig characters by Digne--Michel~\cite[Proposition~11.3.10]{DM20}, applied to a regular embedding of $\mathbf{G}_0$ and to the projection of the larger group onto its adjoint group, both with connected kernel. Thus some irreducible constituent on the adjoint side lies over the chosen character. In particular the character on $G_0$ is trivial on the central involution, so the block belongs to the summand for the trivial character of the centre.

Apply Lemma~\ref{geo:jordan} to $\widehat S$ and the orbit of
$t$. The dual group is simply connected, hence the centraliser
of $t$ is connected. Since $r^a\equiv-1\bmod3$, $a$ is odd.
In case~13 the congruence $r^a\equiv1\bmod4$ then gives
$r\equiv1\bmod4$. Thus both the absolute field map and the
defining Frobenius fix each element of the orbit in either case.
They preserve the positive system of the centraliser, whence
$u_\varphi=u_F=1$ in that lemma. In particular, for each element
$b$ the element $v_b$ taking the positive system at $t$ to the
one at $b$ is unchanged by both maps. The bimodules
$R_{v_b}$ and their multiplication therefore commute with the two
field automorphisms. Taking the corner at $t$ gives
the split Frobenius on the category for the root subsystem.

The subsystems have types $\mathsf{D}_6\mathsf{A}_1$ and $\mathsf{A}_3^2\mathsf{A}_1$. The centres of
their simply connected groups have orders $4\cdot2$ and
$4\cdot4\cdot2$, respectively. The isogeny to the product of the
adjoint factors thus induces an isomorphism of the $3$-adic
cocharacter lattices commuting with the reflections. By the last
assertion of Lemma~\ref{geo:jordan} one obtains the equivalence of
the series of $t$ with the block sum for $1$ in this split product,
with the indicated field action.

Tensoring by the nontrivial character of $\widehat S/S$ interchanges the two series in case~4. In case~13 the argument requires its action in the single series. The multiplicative local system of rank $1$ from the double covering, with the nontrivial character of its kernel, takes the tame character $t$ to $zt$. These characters remain distinct even after reduction. In applying the
argument of Lemma~\ref{geo:trace} on torsion objects one takes
the direct sum over the two characters, or their Weyl orbits.
Translation by the Kummer character maps one augmentation ideal onto the other in the translated coordinates. Thus it intertwines the functors $j\Gamma$ constructed in the proof of Lemma~\ref{geo:trace} for the two characters. It takes the ordinary generator on each
stratum to the generator for the translated character.
The same inversion, duality and projection formula argument
applies, now with the finite character in place of the
nilpotent deformation of the identity. On the twisted trace it gives tensoring by the nontrivial character of $\widehat S/S$, by the stabiliser calculation above with the covering of degree $2$. More explicitly, multiplication of lifts and the two trivialisations on the unipotent subgroups give an isomorphism between the Whittaker generators at $t$ and $zt$ after this tensor operation. The projection formula on convolution induces the translation between the two representing bimodules and commutes with composition. In the translated torus coordinates it is the identity on the completed ring and on the maps between the tensor products, since it multiplies the tame character alone.

To obtain an equivalence between the corners at $zt$ and $t$, use the unique element $w$ of the Weyl group taking $zt$ to $t$ and the positive subsystem at $zt$ to that at $t$. It is obtained by a path of simple reflections changing the successive characters, as in the proof of Lemma~\ref{geo:jordan}. Convolving the invertible standard objects for these steps gives an invertible tilting object. The corresponding bimodules for this object and its inverse are $R_w$ and $R_{w^{-1}}$, respectively. Thus on tensor products of the generating bimodules and their morphisms the equivalence is conjugation by $R_w$. The isomorphism between the columns indexed by $t$ and $zt$
is given by convolution with the corresponding invertible object. Choose its Frobenius isomorphism using $R_w$. Indeed the Frobenius isomorphism on each Whittaker generator is already fixed, and full
faithfulness on the tiltings in the off-diagonal entry lifts
the usual isomorphism on $R_w$ to an isomorphism on the
tilting object. On the inverse tilting object use the isomorphism
determined by evaluation. Here $F$ fixes both characters and
commutes with $w$. Thus the resulting isomorphism on the
conjugation functor is induced by the usual maps on $R_w$ and $R_{w^{-1}}$
and is natural in the bimodule being conjugated.

To check independence, changing the Frobenius isomorphism
on the intertwiner by a unit $u$ in the endomorphisms of
$R_w$, read on the left, changes the isomorphism on
conjugation by
\[
                    y\longmapsto u\,y\,u^{-1}
\]
on its values, or by its inverse for the reverse isomorphism.
This is a monoidal automorphism of the identity that induces
a functor naturally isomorphic to the identity on the twisted
trace in this change of isomorphism. In fact write $M$ for
the distinguished coefficient factor and $A$ for the next factor.
With the changed right constraint
$1_M\otimes(u\,{-}\,u^{-1})_{F_*A}$, from the image of the
right product to the product of the images, right
multiplication by $u^{-1}$ on $M$ gives the isomorphism to the old
constraint. On $M\otimes F_*A$ the two adjacent factors
$u^{-1},u$ cancel by balancing, leaving $u^{-1}$ on the last
right end. This map commutes with the left constraint as well.
It is therefore an isomorphism of the maps of coefficient
bimodules and gives the assertion on the whole bar diagram.
In particular the choice of Frobenius isomorphism on the tilting object does not affect the resulting functor up to isomorphism.

On the extended $\mathsf{E}_7$ diagram with node four deleted, the nonidentity component exchanges the two $\mathsf{A}_3$ chains and fixes $\mathsf{A}_1$. Moreover $w^2$ belongs to the connected Weyl stabiliser and preserves its chamber, hence is the identity. Use the pinned isomorphism induced by $w$ from the first $\mathsf{A}_3$ factor to the second. The isomorphism in the reverse direction is its inverse. Thus the nontrivial character of $\widehat S/S$ acts on the product exactly by interchanging the two factors.

In case~4 apply Corollary~\ref{ta:sizes} to the adjoint factors at an odd prime power $Q$ sufficiently close to $-q$ in $\mathbb{Z}_3^\times$. Opposition is trivial on both diagrams. For $\mathsf{D}_6$ there are two ordinary unipotent cuspidal supports, the torus and the proper support with derived type $\mathsf{D}_4$, by Geck--Malle~\cite[Theorem~4.4.28 and Table~4.8]{GM20}. By the unipotent block theorem of Cabanes--Enguehard~\cite[Theorem~(i)--(ii), p.~149]{CE94} (see also Kessar--Malle~\cite[pp.~98--99, Theorem~3.18(a)--(c), (e) and the subsequent statement for good primes]{KM19}), at $3\mid Q-1$ these give the principal block and the block for the Levi subgroup with connected centre of order $(Q-1)^2$, respectively. The prime $3$ is good for $\mathsf{D}_6$ and no component gives a triality group. In type $\mathsf{A}_1$ the only unipotent block is principal. The covering block has defect group of order $m^3$ by~\cite[Proposition~5.3 and Table~4]{KM} and~\cite[Theorem~6.8.9(i)]{Linck}, since $|\widehat S:S|=2$. This order is the largest elementary divisor of the Cartan matrix by~\cite[\S1.3, p.~16]{Sam14} and distinguishes the product involving the cuspidal support of type $\mathsf{D}_4$. For this product Lemma~\ref{bcs:split} applies as in the split case above. The Levi subgroup centralises the full split $3$-part of its centre and is its full centraliser, as the two pairs of mutually inverse nontrivial weights and the trivial weight on the remaining space of dimension $8$ are distinct. Central isogenies here have $2$-power degree. Its relative Weyl group is $W\times C_2$, since the sign on just one of the two $\mathsf{D}_6$ coordinates on which the torus acts nontrivially may be compensated on the four remaining coordinates, preserving the unique cuspidal unipotent character. The multiplier is trivial. Indeed modulo the connected centre of this adjoint Levi subgroup the cuspidal representation is on the adjoint group of type $\mathsf{D}_4$. The projection on rational points is onto by Lang's theorem~\cite[Theorem~7.1(i)]{CE04}. The normaliser acts on this factor through inner automorphisms by rational points of the adjoint group and at most one pinned graph involution, as seen from the compensating sign. The representation extends across the latter by rescaling an intertwiner, so composition with the conjugation homomorphism gives an extension to the normaliser. Reduction on a stable lattice restricts to the unique simple module on the Levi subgroup by defect $0$ modulo $D$. Hence a primitive corner, by the same calculation with homogeneous units used in type $\mathsf{E}_6$, gives $k[D\rtimes E]$, where $D=C_m^3$ and $E=W\times C_2$. The sum of the two covering block idempotents interchanged by the nontrivial character of $\widehat S/S$ lies in $kS$. The fixed algebra of this character in the sum of the two blocks projects isomorphically onto either block, so the sum is a block idempotent of $kS$. Under this projection the diagonal automorphism is conjugation by the image of a representative of the nonidentity coset of $S$ in $\widehat S$, hence is inner.

In case~13 the only $2$-core for partitions of $4$ or $2$ is
empty, since the sizes of $2$-cores are triangular numbers.
By Fong--Srinivasan~\cite[(5D), (5E), (7A)]{FS82}, the unipotent blocks of $\mathrm{GL}_4(q)$
and $\mathrm{GL}_2(q)$ are therefore the principal blocks, of
weights $2$ and $1$. Their defect groups are abelian since these
weights are less than $3$. In each group the average over the
scalar subgroup of order $q-1$ acts as the identity on the principal
block and its Brauer correspondent. Projection to the adjoint
group gives isomorphisms on both blocks, since the scalars have
order prime to $3$ and the inverse image of the image of the defect
group has a unique Sylow $3$-subgroup. Thus the series of $t$
contains one block.

Choose complexes $X,Y$ from Proposition~\ref{ta:factors} for
$\mathrm{GL}_4(q)$ and $\mathrm{GL}_2(q)$, respectively. The two
cyclic factors of order $m$ for $X$ may be interchanged and
each may be inverted, since $q\equiv-1\bmod m$. For $Y$ there
is one such factor with inversion. Indeed, for $d=2,1$ respectively,
the normaliser of $C_m^d$ permutes the $d$ pairs of inverse
eigencharacters. Its kernel on these characters is the torus
$(\mathbb{F}_{q^2}^\times)^d$, and permutation of the summands
and the maps $x\mapsto x^q$ on individual summands realise all
signed permutations. Averaging over the $3'$-part of the torus
therefore gives the principal block of the normaliser, since the
quotient has a self-centralising normal Sylow $3$-subgroup.
Compose the preceding equivalence with $X\otimes X\otimes Y$. Its target algebra is
$k[D\rtimes(W^2\times C_2)]$, where $D=C_m^5$. On the first
two factors the map
\[
 x\otimes x'\longmapsto(-1)^{ij}x'\otimes x,\qquad
 x\in X^i,\quad x'\in X^j,
\]
is a chain map with square $1$, intertwining the interchanges
on the two algebras. Thus the composite takes the nontrivial character of $\widehat S/S$ to the interchange of the first two factors. Since $\mathrm{H}^2(C_2,k^\times)=1$,
Lemma~\ref{lem:coherence} gives an equivalence of the crossed products
intertwining their dual actions.

Write $A$ for the covering block algebra and $c$ for the automorphism of $A$
given by the nontrivial character of $\widehat S/S$. In $A\rtimes\langle c\rangle$
let $e=(1+c)/2$. Then $eae=(a+c(a))e/2$, whence the map
$a\mapsto ae$ takes $A^{\langle c\rangle}$
isomorphically onto this corner. The image $u$ in $A$ of a group element of nonidentity
degree interchanges $e$ and $1-e$ by conjugation, hence the
corner is full. The other crossed product is the group algebra
of $D\rtimes((W\wr\mathfrak{S}_2)\times C_2)$. Every defect group contains the normal Sylow subgroup $D$,
whose centraliser is $D$. Hence the block idempotents have
nonzero orthogonal Brauer images in the local algebra $kD$,
so there is only one block. The derived equivalence and fullness of
$e$ imply that $A^{\langle c\rangle}$ is indecomposable.
As the covering idempotent is fixed by $c$, it lies in $kS$,
and this fixed algebra is precisely the block algebra of $S$.
The dual involution fixes $A$ and sends $c$ to
$-c$. Conjugating back by $u$ gives the diagonal action on the
corner. On the other crossed product the dual involution is the
character nontrivial on the interchange alone. This proves the
assertion for $k[D\rtimes E]$ with
$E=(W\wr\mathfrak{S}_2)\times C_2$.

Consider the local algebras and the diagonal action. Let $j=3,5$
in cases~4, 13 respectively. On the simply connected group take
the Ennola dual of the indicated pair $(\mathbf{L},\lambda)$ in
Kessar--Malle~\cite[p.~345 and Table~4]{KM}. By \cite[Propositions~2.7(a), 2.17,
Lemma~5.2 and Proposition~5.3]{KM}, the block in the maximal Brauer pair is that of
$\lambda$ on $\mathbf{L}^F$, the centraliser of the defect
group $\Zent(\mathbf{L})^F_3$. The defect group is $C_m^j$,
since the connected centre has order polynomial $\Phi_2^j$
and the remaining centre has $2$-power order. The inertial
quotient is the indicated relative Weyl group $E$. As in the split
case, central projection gives the same assertions for $S$.
Write $D$ for the defect group on $S$, $f$ for the block of
$C=\Cent_S(D)$ and $N=\Norm_S(D,f)$.

In either abstract group $E$ the subgroup of independent signs
has rank $j$ and is its own centraliser. Its action on
$\Omega_1(D)$ is faithful, since the kernel of reduction on
$\Aut(D)$ is a $3$-group. Its weights are therefore a basis of
the character group, each occurring once. In this basis the image
is the full group of signs with a permutation group of order
$2$ or $8$, respectively. These permutation groups are
Sylow $2$-subgroups of $\mathfrak{S}_j$. This gives precisely the
signed actions above, also over $\mathbb{Z}/m$ by lifting an
intertwiner and averaging over $E$.

The Brauer correspondent is Morita equivalent to
$k_\alpha[D\rtimes E]$ for a scalar $2$-cocycle $\alpha$ on $E$.
Indeed $kCf$ is projective over the local ring $kD$ and reduces modulo the augmentation
ideal of $kD$ to a matrix algebra of defect $0$. Lifting matrix
units and comparing ranks gives a matrix algebra over $kD$.
A primitive idempotent $i$ of $kCf$ is therefore full
in the Brauer correspondent by the decomposition into conjugates of $f$. The algebra $ikNi$ has
units in every $E$-degree, since the conjugates of $i$ in $kCf$
are conjugate by units there. The multiplier may be taken scalar
by averaging on the radical filtration of $1+J(kD)$.

By Lemma~\ref{lem:upperdivisors} the multiplicity of
$m^{j-1}$ agrees with that of the global block, hence with that
of the untwisted algebra by the derived equivalence above.
By~\eqref{eq:classdiv} and the observation before Lemma~\ref{lem:upperdivisors},
the multiplicity for the twisted algebra counts the conjugacy classes
of $\alpha$-regular reflections, whereas for the untwisted algebra
it counts all conjugacy classes of reflections. Neither count requires
that $E$ be generated by reflections.
Thus every reflection has a lift commuting with all lifts of
its centraliser. In each copy of $W$ take involutory lifts
$u,v$ of two generating reflections. The element $(uv)^2$
commutes with $u$ by regularity and is inverted by $u$, hence
$(uv)^4=1$. This gives a section on the first copy. In case~13
conjugate it by an involutory lift of the interchange to get
the second section. The sections commute by regularity of the
generators. The final independent sign is itself a reflection,
so its involutory lift commutes with all of these lifts.
This splits the multiplier in both cases.

In case~4 the diagonal action on the correspondent is inner by
equality of the two supports $K$. In case~13 let
$\pi:\mathbf{G}_0\to\mathbf{G}_{\mathrm{ad}}$ be the central isogeny.
The dual centraliser in the Levi subgroup in this case is a torus of
order polynomial $\Phi_2^5\Phi_1^2$. Hence the rational series
of $\lambda$ is a singleton. Indeed there is only one dual torus
containing the semisimple element and the rational Weyl stabiliser is trivial,
so the corresponding Deligne--Lusztig character has norm $1$.
For the dual torus pair write $\mathbf{T}$ for the torus on the
original side. Take $u_0\in\mathbf{T}$ with $u_0^{-1}F(u_0)$ the
central involution, by Lang's theorem~\cite[Theorem~7.1(i)]{CE04}. Then $h=\pi(u_0)$ represents
the nontrivial coset of $\widehat S/S$, centralises $D$ and
fixes $f$. In fact conjugation by $u_0$ commutes with $F$ and fixes
the torus pair defining the character.

Let $\widehat N=\Norm_{\widehat S}(D,f)=N\langle h\rangle$.
The unique covering block has the same idempotent as the lower
block, and the same holds for their correspondents by the formula for the Brauer map on the group basis.
Both have defect group $D$ by~\cite[Theorem~6.8.9(i)]{Linck}, since the index is prime to $3$. Thus $i$
is full in the upper correspondent. Correct $h$ by a
unit of $kCf$ to preserve $i$, and take the resulting homogeneous
unit in this corner. It acts trivially on $kD$ and on the set
of $E$-degrees, since $E$ acts faithfully on $D$. Hence on
$ikNi=k[D\rtimes E]$ it multiplies the group lifts by a
$1$-cocycle in $(kD)^\times$. Correcting by a unit of $kD$ removes
the factor with values in $1+J(kD)$ by averaging. The remaining character
$\chi$ of $E$ has square $1$. Indeed the square of the
lift belongs to $(ikNi)^\times$, so twisting by $\chi^2$
fixes the trivial simple module. The square of the corrected lift
is now central in $ikNi$, and is fixed by that lift. It has a
fixed central square root by lifting a square root of its residue,
since $2$ is invertible. An involutory lift may thus be used.
If $\chi=1$, then the upper corner splits into two blocks, which is
impossible. For the corrected lift $v$ the idempotent
$e=(i+v)/2$ is full in $ik\widehat N i$, since an element on
which $\chi=-1$ interchanges $e$ and $i-e$. Multiplication by $e$
maps $k[D\rtimes\ker\chi]$ isomorphically onto $e k\widehat N e$.
Indeed $e$ commutes with this subalgebra, while $ege=0$ for
$g\in(D\rtimes E)\setminus(D\rtimes\ker\chi)$. Since $ve=e$
and $ik\widehat N i=ikNi\oplus (ikNi)v$, this proves surjectivity.
Injectivity follows by taking the component in $ikNi$.

Determine $\ker\chi$ by counting conjugacy classes of reflections.
Indeed the covering block of $\widehat S$ is derived equivalent to
$k[D\rtimes(W^2\times C_2)]$, and its Brauer correspondent is
Morita equivalent to $k[D\rtimes\ker\chi]$ by the preceding paragraph.
Thus the multiplicities of $m^4$ as elementary divisors of the Cartan matrices
in these two group algebras agree by Lemma~\ref{lem:upperdivisors}.
By~\eqref{eq:classdiv} these are the respective numbers of classes
of reflections. The group $W^2\times C_2$ has five
reflection classes, two on each plane and the last sign.
In $E$ the first four give just two classes, each of which
can split into at most two in a subgroup of index $2$. The last
sign is central and an element interchanging the planes fixes
a subspace of codimension at least $2$. To obtain five classes
the kernel must contain every reflection. These generate
$W^2\times C_2$, which has index $2$ in $E$. Hence $\chi$ is
the character with kernel $W^2\times C_2$ which takes the value $-1$ on the interchange.

Finally $a$ is odd since $q\equiv-1\bmod3$. The field automorphisms of order prime to $3$ act by inner automorphisms on the Brauer correspondent. Choose a representative preserving $(D,f)$ and correct it by a unit of $kCf$ to preserve $i$. Conjugation on $E$ is induced by the resulting element of $\Norm_{\Aut(D)}(E)$, whose class modulo $E$ has order dividing the order of the field automorphism. The kernel of reduction on $\Aut(D)$ is a $3$-group. Modulo $3$ the centraliser of $E$ preserves every one-dimensional weight space of the group of signs and hence is a $2$-group. The Frattini quotients of the two possible inertial quotients $E$ have dimensions $3$ and $4$ over $\mathbb{F}_2$, respectively. In the second case the centre maps to a line in the Frattini quotient, since the diagonal central involution of $W^2$ lies in the commutator subgroup and the last $C_2$ maps injectively. The images of the automorphism groups on these quotients therefore have no odd prime divisors except $3$ and $7$, and $7$ divides neither $|\mathrm{GL}_3(3)|$ nor $|\mathrm{GL}_5(3)|$. By the Burnside basis theorem the kernel of the action on the Frattini quotient is a $2$-group. Hence the normaliser in $\Aut(D)$ has order divisible only by $2$ and $3$. After conjugation by a lift of an element of $E$, the action therefore fixes $D$ pointwise and every $E$-degree. As above it differs from the identity, modulo inner automorphisms, by a linear character of $E$. Such characters have $2$-power order, whereas the given class has odd order. Thus the field automorphisms in question act trivially modulo inner automorphisms, and equality of supports gives the same assertion on $kGb$. Since the subgroup generated by the field and diagonal outer automorphisms is cyclic here, Corollary~\ref{cor:cyclic} applies.

\subsection{The split case and the unipotent blocks at good primes}\label{gr:15.8}

Let $p\ge5$ with $p\ne r$. There are two orders to distinguish, $d=\operatorname{ord}_p(q)$ and $e=\operatorname{ord}_p(x)$. Only $e=1,2,3,4,6$ need be considered. Indeed $p\mid |G_0|$ forces $e$ to divide some degree in the appropriate list. Outside the indicated orders there is only one such degree $i$. Since $e\mid p-1$, $p\ge11$, and the lists give $p\nmid i/e$. Thus $|G_0|_p=|\Phi_e(x)|_p$. A rational maximal torus containing an element of order $p$ must have one copy of this cyclotomic factor. The alternatives $\Phi_{ep^j}$ for $j>0$ have degree exceeding the rank. Writing Frobenius on the cocharacter lattice as $x\omega$ with $\omega$ of finite order, the eigenvalue $x^{-1}$ of $\omega$ modulo $p$ has multiplicity $1$, since $p\nmid e$. Hence the torus contains a cyclic Sylow subgroup.
\emph{The case $d=1$.}
This case covers all the remaining semisimple elements at this order.
Work on $G_0$ and denote the block above $b$ by $b_0$.
The central kernel has order prime to $p$.
Let $\mathbf{H}=\Cent_{\mathbf{G}_0^*}^{\circ}(s)$.
By Kessar--Malle~\cite[Theorem~A(a),(c) and Definitions~2.1 and~2.12]{KM15}, there is a $1$-Jordan quasicentral
cuspidal pair $(\mathbf{L},\lambda)$ for $b_0$.
Thus $\mathbf{L}$ is a Levi subgroup of a rational parabolic subgroup,
$\lambda\in\mathcal{E}(L,s)$, where $L=\mathbf{L}^F$, and all the
constituents of Harish-Chandra induction of $\lambda$ belong
to $b_0$. Here the dual pair has been conjugated, using
preservation of rational series under induction and uniqueness
of the semisimple $p'$-class associated with $b_0$.

The claim is that $\lambda$ has central defect. Set
$\mathbf{H}_L=\mathbf{H}\cap\mathbf{L}^*$. This is the centraliser
in $\mathbf{H}$ of $\Zent^\circ(\mathbf{L}^*)$, hence is connected
and is a Levi subgroup of a rational parabolic subgroup in $\mathbf{H}$.
By (J1) the connected centres of $\mathbf{H}_L$ and
$\mathbf{L}^*$ have the same split part. In this assertion one
can replace the split parts by the Sylow $p$-subgroups of the
groups of rational points. Indeed take a rational Borel subgroup
and maximal torus of $\mathbf{H}$ adapted to this parabolic subgroup and
Levi subgroup. On the rational cocharacter space of this torus
the finite order part of Frobenius has order prime to $p$.
To see this, recall that $s$ is quasi-isolated. By
Bonnaf\'e~\cite[Table~3, p.~2335]{ar0402276}, the connected centraliser, including the case $s=1$,
has semisimple type among
\[
\begin{array}{c|l}
 \mathsf{E}_6 & \mathsf{E}_6,\ \mathsf{A}_5\mathsf{A}_1,\ \mathsf{A}_2^3,\ \mathsf{D}_4,\ \mathsf{A}_1^4\\
 \mathsf{E}_7 & \mathsf{E}_7,\ \mathsf{D}_6\mathsf{A}_1,\ \mathsf{A}_7,\ \mathsf{A}_5\mathsf{A}_2,\ \mathsf{A}_3^2\mathsf{A}_1,\
        \mathsf{E}_6,\ \mathsf{D}_4\mathsf{A}_1^2,\ \mathsf{A}_2^3 .
\end{array}
\]
The diagram permutation on the derived part has order prime to
$p$, and the central space has dimension at most $2$. A rational
representation of $C_p$ of dimension less than $p-1$ is trivial.
Consequently on the quotient of the two connected centres the
finite order part has no eigenvalue $1$ even modulo $p$, since
it has none in characteristic $0$. As $q\equiv1\bmod p$, the
quotient torus has rational order prime to $p$. Thus the two
connected centres have the same rational $p$-part.

The unipotent characters of $\mathbf{H}_L^{F^*}$ in the Jordan
decomposition of $\lambda$ are ordinary cuspidal by (J2) and of
quasicentral defect. The centre of the derived group of
$\mathbf{H}_L$ has order prime to $p$. Only factors of type $\mathsf{A}_4$ at $5$ or $\mathsf{A}_6$ at $7$ could contribute to the $p$-part of the centre. Neither the split nor the unitary groups of these types have cuspidal unipotent characters, even over an extension field corresponding to an orbit of factors, since neither $5$ nor $7$ is triangular
(Geck--Malle~\cite[pp.~299--300]{GM20}).
Thus on the rational derived group the constituents have
defect $0$. The product of this group with the rational
connected centre has index prime to $p$ by the central isogeny.
Also $\Cent_{\mathbf{L}^*}(s)/\mathbf{H}_L$ embeds in
$\Cent_{\mathbf{G}_0^*}(s)/\mathbf{H}$, of order dividing the
connection index. Hence by the Jordan degree formula
(Digne--Michel~\cite[Theorem~11.5.1 and Proposition~11.5.6]{DM20})
\[
   \lambda(1)_p
    =\frac{|L|_p}{|\Zent^\circ(\mathbf{L}^*)^{F^*}|_p}
    =\frac{|L|_p}{|D_0|},\qquad D_0=\Zent(\mathbf{L})^F_p .
\]
Here the connected centres on the two sides have the same
rational order by duality up to isogeny. The component group
of $\Zent(\mathbf{L})$ is a quotient of the corresponding
component group for $\mathbf{G}_0$. Since $s$ has
$p'$-order, $\lambda$ is trivial on $D_0$, and its block $f$
has defect $D_0$ by considering the quotient $L/D_0$.

In fact $\Cent_{\mathbf{G}_0}(D_0)=\mathbf{L}$. Take
$\mathbf{L}$ standard of type $I$. The isogeny to the adjoint
group induces an isomorphism on the $p$-torsion of the two maximal tori. In
adjoint coordinates $D_0[p]$ is spanned modulo $p$ by
\[
      v_{\mathcal{O}}=\sum_{i\in\mathcal{O}}\omega_i^\vee ,
\]
where $\mathcal{O}$ runs over the diagram orbits outside $I$.
With squared root length $2$ these vectors have squared length
at most $12$, by the inverse Cartan matrix (the nonsingleton
orbits are $\{1,6\}$ and $\{3,5\}$ in twisted type).
If $w v_{\mathcal{O}}\equiv v_{\mathcal{O}}\pmod p$, then the difference
is in $p$ times the coroot lattice since the connection index
is prime to $p$. If the difference is nonzero, then it has squared length at least
$2p^2>48$, which is impossible. The simultaneous stabiliser is
therefore $W_I$, by the faces of the fundamental chamber.
The reflections give precisely the roots of $\mathbf{L}$ in the
centraliser, and there are no further components since every
component has a representative normalising the maximal torus.

Let $a_V$ be the average over the rational unipotent radical $V$
of the parabolic subgroup. The reduction of $\lambda$ is the unique
simple $kLf$-module, by defect $0$ on $L/D_0$. Tensoring
$kG_0a_V f$ over $kLf$ with this simple gives a module in $b_0$
by the ordinary induction assertion. Nakayama's lemma on the
right gives $b_0 a_V f=a_V f$. As $\Cent_V(D_0)=1$, the $D_0$-orbits on $V-\{1\}$
have order divisible by $p$. Hence $|V|\equiv1\bmod p$ and
$\Br_{D_0}(a_V)=1$. Thus $(D_0,f)$ is a $b_0$-Brauer pair.
In a maximal pair containing it the defect group is abelian,
so its intersection with $L$ is the whole defect group.
By~\cite[Proposition~8.5.4(i)]{Linck} this intersection is a defect group of $f$, whence $D=D_0$
up to conjugacy.

The proof of Lemma~\ref{bcs:split} now applies with two
minor changes. First, for a rational Levi complement $\mathbf{K}$ of a
proper rational parabolic subgroup of $\mathbf{L}$, the split
rank of $\Zent^\circ(\mathbf{K})$ exceeds that of
$\Zent^\circ(\mathbf{L})$. Thus Lemma~\ref{bcs:cuspidal} applies since
$p\mid q-1$ and $|\Zent(\mathbf{L})/\Zent^\circ(\mathbf{L})|$
is prime to $p$. For the double cosets use the maximal torus of
a rational Borel subgroup in the parabolic subgroup and rational
representatives of the relative Weyl group by~\cite[Proposition~4.4.1(i)--(ii)]{DM20}.
Restrict the $w$-conjugate of the rational cocharacter to the roots
of $\mathbf{L}$. As in that proof $L\cap{}^w V$ is the
unipotent radical on rational points of a proper rational
parabolic subgroup in $\mathbf{L}$ unless $w$ normalises $\mathbf{L}$.
This proves the same dimension bound in twisted type.
Secondly, $kLf$ is a matrix algebra over $kD_0$ without any
direct product assumption on $L$. Indeed it is projective over
the local ring $kD_0$ and its reduction modulo the augmentation
ideal is a full matrix algebra. Lift the matrix units. Each diagonal
corner has rank $1$ over $kD_0$ with basis its identity by
Nakayama's lemma. The remainder of the proof
uses only this matrix algebra with the central action of
$D_0$. Hence the Green correspondent induces a splendid
Morita equivalence. Averaging over the central kernel gives the same Green
correspondent on the quotient, since the normaliser maps onto the
quotient normaliser and the Brauer construction at $\Delta D$
is nonzero after projection. The argument for the Green
correspondent in type $\mathsf{E}_7$ at $3$ above applies to
$G\trianglelefteq A$. Uniqueness gives the simultaneous
conjugation action up to isomorphism, and on the support
the composite of left multiplication by $u$ and the inverse of right multiplication by $\Br_D(u)$ acts trivially
on the nonzero Brauer construction. This gives the required
splitting in Lemma~\ref{e67:quot}.

\emph{The remaining unipotent blocks.}
Suppose $s=1$ and $d>1$. For $d=4$ the preceding argument already used
Propositions~\ref{e67:regular} and~\ref{e67:four}. For the
other orders recall exactly which proper supports can occur.
By Brou\'e--Michel~\cite[Definitions~1.11, 1.14 and Theorem~2.1]{BM93}, the centraliser of the
abelian defect group is a rational Levi subgroup. The defect group
is the full rational $p$-part of its connected centre. In particular,
if this Levi subgroup is the whole group, then the block has
defect $0$. The prime is excellent in the sense of that theorem
since it is good, differs from $r$ and divides neither connection
index. For a proper Levi subgroup, the unique irreducible character of the
local block trivial on the defect group is a unipotent $d'$-cuspidal character of this
$d'$-split Levi subgroup for some $d'$ with $p\mid\Phi_{d'}(q)$,
and the defect group is contained in the $\Phi_{d'}$-torus of
its connected centre. Here $d'=d$. Indeed the other possibilities
are $dp^i$ with
$i>0$. Each copy of $\Phi_{dp^i}$ contributes just $p$ to
the order and has degree at least $p-1$. The multiplicity is at
most $1$ in rank at most $7$, so these possibilities give
cyclic defect.

When the Levi subgroup is a torus, the order $d$ is regular and the
$\Phi_d$-multiplicity is the full one in
Proposition~\ref{e67:regular}. A generic vector
in the primitive eigenspace avoids the root hyperplanes, since
a root vanishing on that eigenspace vanishes on all its Galois
conjugates and is therefore trivial on the $\Phi_d$-torus containing the defect
group. Its root subgroup would centralise the defect group, contrary to the choice of the torus. For the multiplicity use~\cite[Corollary~5.12(1)]{BrRef10}.
Indeed, at such a regular vector $x$
with $wF_0x=\zeta x$, the differentials of homogeneous basic
invariants form a basis by the Jacobian formula~\cite[Proposition~4.4]{BrRef10}.
Here $F_0$ is the diagram operation and $\zeta$ a primitive
$d$-th root. Choose the invariants to be eigenvectors of $F_0$.
For one of degree $a$ with $f\circ F_0=\eta f$, differentiation
gives $df_x\circ wF_0=\eta\zeta^{1-a}df_x$. Thus the
$\zeta$-multiplicity counts precisely the factors for which
$\zeta^a=\eta$ in the order formula, since here $\eta=\pm1$.
For a proper Levi subgroup other than a torus
the relevant entries of Brou\'e--Malle--Michel~\cite[pp.~54--55 and Table~1 on p.~83]{BMM93} are as
follows. The table lists the cases and the multiplicity in the connected
centre, omitting orders already settled by the
assertion in rank $2$ of Proposition~\ref{e67:regular}.
\[
\begin{array}{c|c|c|c}
  &d&\text{cases}&\text{multiplicity}\\\hline
 \mathsf{E}_6&2,3&4,5&1\\
 {}^2\mathsf{E}_6&6&11&1\\
 \mathsf{E}_7&3,6&17\text{--}19,\ 27\text{--}29&1\\
 \mathsf{E}_7&2&15,16&1\\
 {}^2\mathsf{E}_6,\ \mathsf{E}_7&2&9,\ 14&2,\ 3
\end{array}
\]
Multiplicity $1$ gives cyclic defect, since the primitive
$d$-th roots are distinct modulo $p$ and just one of them
is $q^{-1}$ modulo $p$. Thus only the last line needs consideration.

\emph{Unipotent blocks of the adjoint group.}
Let $H$ be the rational adjoint group and $S$ the image of
the simply connected group in $H$. The following argument applies at both field sizes. The central kernel
and $\Delta=H/S$ have order prime to $p$. The unipotent
characters correspond under the central isogeny
(Digne--Michel~\cite[Proposition~11.3.8]{DM20}), and every unipotent block contains
one by Hiss~\cite[Theorem~3.1]{Hiss90} (Brou\'e--Michel~\cite[Lemma~2.2]{BM93}). On the simply connected side the central
kernel acts trivially. On the adjoint side twists by the
characters of $\Delta$ take the sum of the unipotent blocks to pairwise
disjoint sums, since the dual twists have distinct central
semisimple elements of order prime to $p$ by~\cite[Propositions~2.5.20--2.5.21]{GM20}. For a unipotent block $c$ of $H$, its orbit sum
$c_*$ is in $kS$, and
\[
                    kS c_*\ \longrightarrow\ kHc,\qquad
                           y\longmapsto yc
\]
is an isomorphism. Indeed the fixed algebra of the character
group in the sum of the translates projects isomorphically onto
one summand, by simple transitivity. Thus $c_*$ is a block, and
this accounts for each unipotent block of $S$ exactly once.
The defect orders agree. In fact every $p$-subgroup lies in
$S$ and the Brauer image of the sum is nonzero precisely
when that of $c$ is nonzero, since twists commute with the
Brauer maps and the summands are orthogonal.
For a common defect group the same proof applies to the
Brauer correspondents, since $\Norm_H(D)$ maps onto $\Delta$
by conjugacy of defect groups in $S$ and the first main
theorem commutes with twisting. Their orbit sum is the
correspondent of $c_*$ by the Brauer map. These projections
commute with automorphisms preserving the indicated blocks.
In particular the diagonal automorphisms given by simultaneous
normalising representatives act by inner automorphisms on
both algebras.

\emph{The two cases of type $\mathsf{D}_4$ for $d=2$.}
In $H$ let $j=2$ in twisted type $\mathsf{E}_6$, $j=3$ in
type $\mathsf{E}_7$, and $m=(q+1)_p$. In either case the diagram
automorphism in Frobenius is opposition $-w_0$. The order of
$r$ modulo $p^n$ is even for every $n$, so $-1$ is a power
of $r$ there. Take $Q$, a power of $r$ sufficiently close to
$-q$ in $\mathbb{Z}_p^\times$, with $(Q-1)_p=m$.
Lemma~\ref{ta:change} gives a two-sided derived equivalence
between the sums of the unipotent blocks of the adjoint groups
intertwining the field automorphisms induced by $F_r$.
The block at $q$ has a Levi subgroup of type
$\Phi_2^j\mathsf{D}_4$ with $2$-cuspidal character
$\phi_{13,02}$ in the notation of Brou\'e--Malle--Michel~\cite[Table~1]{BMM93} and has
defect group $C_m^j$. Its image at $Q$ has defect order $m^j$
since a derived equivalence preserves the elementary divisors and the largest is the defect group order by~\cite[\S1.3, p.~16]{Sam14}.

Determine the image of the block by its defect order. At $Q$ apply the
argument for $d=1$ on the simply connected group up to the
construction of $(D_0,f)$, which did not use abelian defect.
By Geck--Malle~\cite[Theorem~4.4.28 and Table~4.8]{GM20},
the possible supports are the torus, the Levi subgroups of types
$\mathsf{D}_4$ and $\mathsf{E}_6$ and the whole group. Indeed no nonempty component
of split type $\mathsf{A}$ is possible, and among the standard $\mathsf{D}$
components of rank at most $6$ only $\mathsf{D}_4$ admits such a
character. The torus gives a subgroup $D_0$ of order greater
than $m^j$, and the whole group gives defect $0$. For the two
possible proper Levi subgroups other than tori the relative Weyl group has
order prime to $p$. For $\mathsf{E}_6$ inside $\mathsf{E}_7$ it has order at
most $2$. For $\mathsf{D}_4$ it has order at most $6$ or $48$,
respectively, and divides this bound. Indeed the stabiliser
of the simple system acts through its diagram, with kernel
the Weyl group of the perpendicular roots by the pointwise
stabiliser theorem~\cite[Theorem~4.7]{BrRef10}. For $\mathsf{D}_4$ on $I=\{2,3,4,5\}$ these roots
form the empty system or $\mathsf{A}_1^3$, respectively, and for $\mathsf{E}_6$
in $\mathsf{E}_7$ there are none. Indeed, starting with the simple roots, close under
$v\mapsto v-\langle v,\alpha_i^\vee\rangle\alpha_i$ for all $i$,
giving $72$ and $126$ roots respectively. There are no roots
orthogonal to $I$ in $\mathsf{E}_6$. In $\mathsf{E}_7$ they are, up to sign,
\[
 (0,0,0,0,0,0,1),\quad (0,1,1,2,2,2,1),\quad
 (2,2,3,4,3,2,1)
\]
in simple root coordinates in $\mathsf{E}_7$. They are mutually
orthogonal and none is orthogonal to the first six nodes.

Consequently these proper pairs are maximal, by Brauer's first
main theorem as in Brou\'e--Michel~\cite[(2.3)]{BM93}, since $D_0$ is the
defect group in the centraliser and the stabiliser modulo the
centraliser has order prime to $p$. The Levi subgroup of type $\mathsf{E}_6$ in $\mathsf{E}_7$
gives order $m$. Hence the image is the block with the unique
cuspidal unipotent character of $D_4(Q)$. On the adjoint
group this gives the same pair with the corresponding
unipotent character. Indeed on the two Levi subgroups the
central isogeny gives the same projection on unipotent blocks
as above, and the projection on blocks commutes with taking
the Brauer image of the orbit sum. In this calculation the
Levi subgroup maps onto $\Delta$, since it contains a rational maximal
torus and one can apply Lang's theorem~\cite[Theorem~7.1(i)]{CE04} to
the inverse image of that torus in $\mathbf{G}_0$. In particular the split block on the adjoint group
has abelian defect, and Lemma~\ref{bcs:split} gives the Green
Morita equivalence there. The proof of the required splitting of the
Levi subgroup is given below.

\emph{The action on the local algebras.}
Use the standard Levi subgroup on $I$ at $Q$ and the same root datum
with Frobenius twisted by $w_0w_I$ at $q$, where $w_I$ is the
longest element of $W_I$. This realises the Levi subgroup in case~9
or~14. Indeed opposition preserves $I$, so $w_0$ commutes with
$w_I$. Hence the operator
\[
               (w_0 w_I)(-w_0)=-w_I
\]
acts trivially on the $\mathsf{D}_4$ span and by $-1$ on the central
space. This determines the rational conjugacy class of the Levi subgroup. Indeed $I$ is the only subdiagram of type $\mathsf{D}_4$, and $\Norm_W(W_I)/W_I$ acts faithfully on the central space by~\cite[Theorem~4.7]{BrRef10}. Since the centre has order polynomial $\Phi_2^j$, the finite order part of Frobenius must act there by $-1$. Thus the possible Weyl group representatives differ by elements of $W_I$ and give rationally conjugate Levi subgroups by Lang's theorem~\cite[Theorem~7.1(i)]{CE04}. For both field sizes the defect group is isomorphic to $Y(\Zent^\circ(\mathbf{L}))\otimes\mu_m$.
The norm argument above with the individual coweights outside
$I$ shows that its full algebraic centraliser is $\mathbf{L}$.
Write $L$ for the rational Levi and $N$ for the normaliser
of $D$ in the rational adjoint group at either field size.
The representatives of $\Norm_W(W_I)/W_I$ preserving the
simple system of $\mathsf{D}_4$ commute with $w_I$ and lift rationally
by Lang's theorem~\cite[Theorem~7.1(i)]{CE04} for $\mathbf{L}$. Thus
\[
              E=N/L=\Norm_W(W_I)/W_I
\]
with the same faithful action on $D$ at both field sizes. The
orders of the relative Weyl groups in cases~9 and~14 are $6$ and
$48$, respectively. These attain the bounds just proved,
so the $2$-cuspidal character is $N$-invariant. The ordinary
cuspidal character at $Q$ is invariant by uniqueness.

Choose a prime-field Tits representative $n$ of $w_0w_I$
and $z$ with $z^{-1}F(z)=n$ at $q$. For the Frobenius map
$\varphi=F_r$ preserving the pinning, the element $z\varphi(z)^{-1}$ is rational
since $F(z)=zn$ and $\varphi(n)=n$.
Correcting $\varphi$ by conjugation by this element makes it
act in the chosen coordinates as the prime-field Frobenius.
At $Q$ no correction is needed. These operations act by the
scalar $r$ on $D$ and trivially on $E$, since the field automorphisms
fix the Weyl group. At $Q$ the cuspidal character is unique.
At $q$ the symbol $\binom{13}{02}$ has defect $0$ as a
symbol, so its character belongs to the ordinary principal series
of split $\mathsf{D}_4$ by Geck--Malle~\cite[Proposition~4.4.29]{GM20}.
The automorphism induced by $F_r$
fixes each standard double coset operator on the flag module,
hence every irreducible constituent. The same holds for a
diagonal automorphism, represented by an element of the
adjoint torus. Thus the corrected field automorphisms preserve the
indicated characters.

Projection to the rational $p$-part of the torus quotient
by the derived group splits $L=D\times L_0$ compatibly with
the normaliser and field actions. Indeed the map from the
connected centre to this torus has kernel contained in the
$\mathsf{D}_4$ centre of order at most $4$ and induces an isomorphism
on rational $p$-parts. Thus on $L_0$ the unipotent character
has defect $0$ and its block algebra is a full matrix algebra.
By Sp\"ath~\cite[Theorem~3.3]{Sp25} applied to the
closed connected $F$-stable reductive subgroup $\mathbf{L}$
of the simple adjoint group,
this unipotent character of $L$ extends to its stabiliser in
the rational adjoint group with the field automorphisms. In
particular the same extension works for $N$ and the corrected
field automorphism. On reducing a stable lattice its restriction to
$L_0$ remains simple by defect $0$. Write $\rho$ for the
resulting representation and $f$ for the idempotent on $L$.
Then $nf\mapsto\rho(n)\otimes nL_0$ for $n\in N$ induces an isomorphism from $kNf$ to
\[
                 \End_k(V_\rho)\otimes_k k[N/L_0].
\]
Indeed the first factor is given by $kL_0f$, and the
cosets then give surjectivity and equality of dimensions.
Here $f$ is the Brauer correspondent, since it is
$N$-invariant and $D$ is normal in $N$. The extension
shows that removing the matrix factor intertwines the field
automorphisms with their actions on $N/L_0$, without a twist by a linear
character. Finally $N/L_0\simeq D\rtimes E$ by
Schur--Zassenhaus. After composing with conjugation by an element of
$D$, the field automorphism fixes the chosen complement pointwise,
by conjugacy of complements and its trivial action on $E$.
Thus the local equivalence intertwines the two
field automorphisms.

The Green correspondent at $Q$ is invariant under simultaneous
conjugation by the field automorphism by uniqueness. Composing with
the global and local equivalences therefore gives an invariant
two-sided complex at $q$. Apply the projections to $S$ above
and average over the central kernel for $G$. Every stabilising automorphism
is, by~\cite[Theorem~5.12.2]{ar250104113} and~\ref{e67:levi}, a product of an inner-diagonal and a field automorphism,
since for twisted type $\mathsf{E}_6$ the diagram involution is a power
of the field automorphism induced by $F_r$. Adjusting the representative to stabilise the chosen defect group changes it only by the indicated inner-diagonal automorphisms.
These act by inner automorphisms on both algebras. Thus the
complex is invariant for every simultaneous stabiliser, and
$\Gamma/K$ in Lemma~\ref{e67:quot} is cyclic. This proves
\eqref{eq:brauercompat} in the last two unipotent cases.

\subsection{Centralisers of \texorpdfstring{the same semisimple rank as $\mathbf{G}_0^*$}{the same semisimple rank as the dual group} at good primes}\label{e67g:sec}\label{gr:15.9}

Let $p\ge5$ and $p\ne r$. Consider the remaining rational
series of $G_0$ which contain blocks trivial on $Z$ and
correspond to nonidentity semisimple elements.
Write $d=\operatorname{ord}_p(q)$ and $m=(q^d-1)_p$.
By the preceding subsection it suffices to assume $d=2,3,4,6$.
It is also possible to omit $d=4$ by Proposition~\ref{e67:four} in type
$\mathsf{E}_7$ and Proposition~\ref{e67:regular} in both forms of type $\mathsf{E}_6$.
The calculations include the maximal ranks at $d=2,3,6$
to distinguish the blocks in each series.

Let $s$ be the rational semisimple $p'$-element corresponding to the
series, $C=\Cent_{\mathbf{G}_0^*}(s)$ and $S=\Zent^\circ(C^\circ)$.
For $S\ne1$ the centraliser of $S$ is a proper Levi subgroup
normalised by $C$. Apply Proposition~\ref{jm:levi} as in~\ref{e67:levi}.
In particular the stabiliser modulo the Levi subgroup is a quotient
of the image of $C^{F^*}$ in $C/C^\circ$, of order dividing $3$
in type $\mathsf{E}_6$ and $2$ in type $\mathsf{E}_7$. Among the cases in Bonnaf\'e
\cite[Theorem~5.1 and Table~3]{ar0402276} this deals with
$\mathsf{D}_4,\mathsf{A}_1^4$ in type $\mathsf{E}_6$ and $\mathsf{E}_6,\mathsf{D}_4\mathsf{A}_1^2,\mathsf{A}_2^3$ in type $\mathsf{E}_7$. By the same
table the remaining types of $C^\circ$ are
\[
 \begin{array}{c|l}
 \mathsf{E}_6&\mathsf{A}_5\mathsf{A}_1,\ \mathsf{A}_2^3\\
 \mathsf{E}_7&\mathsf{D}_6\mathsf{A}_1,\ \mathsf{A}_5\mathsf{A}_2,\ \mathsf{A}_7,\ \mathsf{A}_3^2\mathsf{A}_1.
 \end{array}
\]
The orders of $s$ are $2,3$ in type $\mathsf{E}_6$ and $2,3,2,4$ in type $\mathsf{E}_7$, respectively. Exclude orders divisible by $r$.

\emph{Jordan decomposition of blocks.}
Use Eteve \cite[Theorem~5.9.1 and
Corollary~5.9.2]{ar250104113} as in~\ref{e67:series}.
The torsion primes of the dual groups are at most $3$.
By the same exactness argument as in~\ref{e67:series}
the equivalence is $t$-exact. Hence for each rational series
there is a Morita equivalence between the category of
representations in that series and the category
of unipotent representations of a group $J$ with normal subgroup
$J_0$ corresponding to the identity component, dual to the
connected centraliser.
Take rational points for the specified rational form.
Unipotence on $J$ is defined on restriction to $J_0$ by
\cite[Definition~5.7.4]{ar250104113}. Write
$\Pi=J/J_0\simeq(C/C^\circ)^{F^*}$, by Lang's theorem for
the connected component. By \cite[Theorem~5.12.5]{ar250104113}
an automorphism preserving the series acts on the category for
$J$ by the automorphism induced by the corresponding isogeny followed by tensoring
with a character of $\Pi$, as in Remark~\ref{geo:classical},
using now the fundamental group of the appropriate exceptional
type. In particular for $\Pi\ne1$ the pairing with the group of
diagonal automorphisms is perfect by \cite[(25)]{ar250104113}, since the
component group then exhausts the fundamental group and is fixed
by Frobenius. In the notation of
\cite[Theorem~5.12.5(ii)]{ar250104113}, transporting $\tau^*$ to the unipotent category gives $\mathcal{L}_\tau^{-1}\otimes\tau^*$. Only the group of characters so obtained is needed. These are functor isomorphisms on the chosen
equivalence, hence bimodule isomorphisms by evaluation on the
regular module. They are not assumed to satisfy group relations.

For $q>2$ also use Enguehard's theorem
\cite[Theorem~1.4(A), (B.4)]{ar13120106} for the defect groups
and their fusion.
The prime $p\ge5$ is good and divides neither the order of the
fundamental group nor that of $C/C^\circ$. In a regular embedding
the dual map has connected central kernel. Lang's theorem gives a
rational lift of $s$, whose $p'$-part is again a lift. For $q>2$
the Mackey formula holds also in the required connected reductive
subgroups on both sides by \cite[Theorem~3.9(3)]{ar10034922}.
The case $q=2$ is treated separately below.
For an abelian defect group $Y$ the argument requires the action of the
inertial quotient on $Y$. Such a $Y$ lies in a rational
maximal torus of $G_0$ by the successive centraliser argument
in~\ref{e67:divisors}. In the proof of
\cite[Proposition~4.2.4, pp.~82--83]{ar13120106} both normalisers act on
the same $Y$ in a common torus. In passing to the inertial
quotients one divides out the elements centralising $Y$. The action on $Y$ can be computed with representatives normalising the torus over the algebraic closure. Indeed its image under a normalising element is another maximal torus of the connected centraliser of $Y$, and conjugating it back in that centraliser does not change the action on $Y$.
The actions on dual tori are contragredient by
\cite[Proposition~1.2.6(c)]{ar13120106}. Applying this twice
gives the original action, and the components act by the
corresponding automorphisms of the same torus by
\cite[(4.2.4.3)--(4.2.4.4)]{ar13120106}.

Both constructions use the root datum dual to that of the same
rational connected centraliser, with the same component action on
the based root datum. The argument requires neither an isomorphism of the
extensions nor agreement of the two block correspondences.

Let $H$ be the group of rational points of the adjoint group of
the connected component, with one factor for each Frobenius orbit.
The map $J_0\to H$ has central kernel and abelian cokernel, both
of order prime to $p$. Indeed the simply connected factors have
centres of orders dividing $2,3,4,6$ or $8$. Write $H_1$ for the
image. As in the proof of Lemma~\ref{bcj:series}, the kernel acts
trivially on the unipotent blocks, and on dual tori a $p$-element
has a unique lift of $p$-power order. If $c$ is the unipotent block
sum in $kH$, its twists by the characters of $H/H_1$ are pairwise
orthogonal since the corresponding central semisimple elements in the dual group are
distinct. The fixed algebra in the sum of the twists of $kHc$
projects isomorphically onto $kHc$. By~\cite[Proposition~15.9]{CE04}, restriction gives a bijection of unipotent characters under the central isogeny. Each unipotent block contains such a character by~\cite[Theorem~9.12(ii)]{CE04}. Thus, as in Lemma~\ref{bcj:series}, the fixed algebra in $kH_1$ is precisely the image of the sum of the unipotent blocks of $kJ_0$. Projection gives the required
isomorphism also for a noncyclic cokernel.

For the abelian defect groups $P$ used below, a rational maximal
torus containing $P$ maps onto $H/H_1$ by Lang's theorem for the
covering torus. Thus $\Cent_H(P)$ maps onto $H/H_1$. Let $f$ be
the block of $\Cent_H(P)$ in a maximal pair of a unipotent block
$b_H$ of $H$. Its twists by the characters of $H/H_1$ are distinct,
since a pair determines its block and the twists of $b_H$ are
distinct. Their sum is a single block of $\Cent_{H_1}(P)$, by the
same fixed algebra argument. This is the block in the corresponding
pair, since the Brauer map commutes with the twists. An element of
$\Norm_{H_1}(P)$ fixing this sum fixes $f$, the only summand
belonging to $b_H$. Conversely any element of $\Norm_H(P,f)$ can
be multiplied by an element of $\Cent_H(P)$ to lie in $H_1$. Thus
the inertial quotients have the same action on $P$.

For the disconnected groups choose a pinning of the adjoint
group for which the defining map is the product of a diagram
automorphism and $F_q$.
The component group acts faithfully on the diagram in every
disconnected case below. Conjugation on the adjoint algebraic group
therefore embeds the rational extension modulo the rational points of the centre
of the identity component in $H\rtimes\Pi$, with surjective projection onto $\Pi$.
Indeed an automorphism of the based root datum commuting with
the defining map lifts to an automorphism preserving the pinning
and commuting with this map. The remaining conjugation is by
an element of $H$ since the adjoint group has trivial centre.
Surjectivity follows by Lang on the connected group. The same
description applies to an automorphism induced by an isogeny commuting with the defining map, allowing also a power
of $F_r$. Conjugation by an element of the adjoint torus of the original group acts trivially on the based root datum, after adjusting by an element of the connected group to preserve the chosen rational coordinates as in Lemma~\ref{bcj:series}.
Consequently the induced group automorphism is inner after projection.

Projection onto $c$ gives an isomorphism of the sum of the
unipotent block algebras of $J$ with $k[H\rtimes\Pi]c$.
In fact it is an isomorphism in the identity
component, and each degree has a unit from $J$. This proof also
works when the image of $J$ is not normal. The isomorphism
commutes with twists by characters of $\Pi$ and with the induced
automorphisms. Thus the crossed product can be formed without
choosing a lift in $J$ of the same order as a generator of $\Pi$.

For fusion write $E_0$ for the inertial quotient of a block of the
identity component. A component preserving the block has a
representative stabilising a chosen maximal pair $(P,f)$, by
conjugacy of maximal pairs. If it acts on $P$ outside $E_0$, no
representative can centralise $P$ and fix $f$. Since $\Pi$ has
prime order when nontrivial, the stabiliser of $f$ in the full
centraliser of $P$ is then the centraliser in the identity
component. This also holds if the block has trivial stabiliser in
$\Pi$. By Clifford theory the orbit sum of $f$ under the full
centraliser is a block, and its stabiliser in the normaliser is
the product of this centraliser with the stabiliser of $f$. Hence
the inertial quotient is generated by $E_0$ and the actions of
the components preserving the block. When a nonidentity component
preserves the block and acts through $E_0$, the blocks
of the full centraliser are considered separately below.

\emph{Connected factors.}
Consider a factor of type $\mathsf{A}_{l-1}$ in $H$, of degree
$l\in\{2,3,4,6,8\}$. Set $v=q^j$ in the linear case and $v=-q^j$ in the unitary case. Write
$h=\operatorname{ord}_p(v)$. Suppose first that $h>1$.
By \cite[(5D) and (7A)]{FS82}, a unipotent block
of weight $w$ has an $h$-core of size $l-wh$. As $l\le8$ and $j\in\{1,2,3\}$,
$w\leq4<p$. Moreover $d$ divides $2jh$ and $p$ does not divide
$2jh$, since $h$ divides $p-1$. As $p$ divides $v^h-1$,
\[
 (v^h-1)_p=(v^{2h}-1)_p=(q^{2jh}-1)_p=(q^d-1)_p=m.
\]
The scalars and the determinant quotient have order $|v-1|$,
prime to $p$. The projections above can therefore be used.

For the local calculation use the algebraic general linear group.
Take the $q^j$-power map on entries, followed for $v<0$ by
inverse transpose, and compose with conjugation by a permutation
matrix for $w$ disjoint $h$-cycles. This changes the rational
group only by conjugacy, by Lang's theorem. On each cycle the
fixed diagonal elements have coordinates
\[
                     z,z^v,\ldots,z^{v^{h-1}},\qquad z^{v^h-1}=1 .
\]
Their $p$-parts give $D=C_m^w$. The weights on the subgroup
of elements of order dividing $p$ are distinct on these lines,
and trivial on the remaining space of dimension $l-wh$.
Thus a normalising element permutes the lines, and its
permutation commutes with the product of cycles. Conversely all
these permutations have fixed permutation matrices. They give
$C_h\wr\mathfrak{S}_w$, with the direction of each rotation
chosen to act by $v$.

By \cite[proof of (5D)]{FS82}, the block of the
centraliser has the trivial character on the $p'$-part of
the torus and the block of defect $0$ for the core on the
remaining space. For $w>0$ apply \cite[(5E)]{FS82} only on the space of dimension
$wh$, where the core is empty. There $D$ is Sylow since
$\prod_{i=1}^w(v^{hi}-1)_p=m^w$. The permutation matrices
act trivially on the remaining space, so removing its matrix
algebra leaves $k[D\rtimes(C_h\wr\mathfrak{S}_w)]$. At weight $0$
only the matrix algebra occurs.

The Frobenius map $F_r$ and inverse transpose fix the permutation
matrices. They act on $D$ by a common field power and by
inversion, respectively. If $F'$ denotes the original defining
map, write $a_0^{-1}F'(a_0)$ for the permutation matrix used in
the change of Frobenius. For either operation $\beta$,
$F'(\beta(a_0)a_0^{-1})=\beta(a_0)a_0^{-1}$, so the change in the
operation is inner. Its action on the matrix algebra of the
core is also inner.
For the block of the full linear or unitary group apply Proposition~\ref{ta:factors}
in the linear case and in the unitary case with $h$ even,
and Proposition~\ref{ta:local} in the unitary case with $h$
odd. Apply each proposition to the extension by the full
$p'$-part of the field and graph automorphism group to obtain
one complex for all these operations.

At $h=1$ the same calculation gives $(v-1)_p=m$. There is
a single unipotent block. Indeed the full linear or unitary
group has just one by \cite[(5D) and (6A)]{FS82}.
Since $p\nmid l$, the scalar $p$-subgroup splits off by the
determinant, and passage to the adjoint group gives the principal
block as in the proof of Proposition~\ref{ta:local}. The
diagonal subgroup of determinant $1$ gives the module of vectors with
coordinate sum $0$ in $l$ coordinates over $\mathbb{Z}/m$,
with group $\mathfrak{S}_l$. The defect is
abelian just for $l<p$ in the degrees used here. Indeed for
$l\ge p$ a $p$-cycle acts nontrivially on the diagonal. For
$l<p$ use Lemma~\ref{ta:torus} or Proposition~\ref{ta:local}
on the special linear or special unitary group, then use the projection onto the unipotent block for the
rational adjoint group. This gives
the indicated group algebra, with the actions given by common powers and inversion.
For each $\mathsf{A}_1$ factor in the list, $j=1$. At $d=2$ the Weyl group already contains
inversion, and at $d=3,6$ the group has order prime to $p$.
In the latter case the two unipotent modules, the trivial
and Steinberg modules, give matrix factors. The augmentation
module on the Borel subgroups realises Steinberg with all
these automorphisms.

Consider $\mathsf{D}_6^+$, with $q$ odd and $d=2$. In a reduced
symbol from which no $1$-cohook can be removed, each positive
entry forces its predecessor in the opposite row. Since $0$
cannot occur in both rows, the entries are consecutive from
$0$ and alternate between the rows. This uses the $d=2$
criterion for removing cohooks in Section~\ref{bo:sec}.
For $2t$ entries the rank is
$\sum_{i=0}^{2t-1}i-t(t-1)=t^2$. The remaining symbol has
rows of equal length and hence split type. Each
plane of minus type changes the sign of the form. Thus $6-t^2$ is even.
Consequently $t=0,2$ and the weights are $6,2$, respectively. The
first block is principal and its defect group at $5$ is
nonabelian since a $5$-cycle permutes the torus factors.

At weight $2$ the split factor of type $\mathsf{D}_4$ has
symbol with rows $\{0,2\}$ and $\{1,3\}$. Since the rows are
distinct, the character of defect $0$ is fixed by an
improper isometry, by Section~\ref{bo:sec}. Its two
extensions to the full orthogonal group are interchanged
by the determinant. The two planes of minus type contribute
$C_m^2$, with trivial character on the $p'$-part of their
torus. The interchange of the planes has determinant $1$.
For each inversion multiply its representative by the same
reflection on the fixed space to obtain determinant $1$.
The relative Weyl group is therefore $C_2\wr\mathfrak{S}_2$.

In the full normaliser either extension of the unipotent
character gives a matrix algebra over
$k[C_m^2\rtimes(C_2\wr\mathfrak{S}_2)]$ by the direct product
in Section~\ref{bo:sec}. Thus there are two local blocks
interchanged by the determinant and, by Brauer correspondence,
two such covering blocks. The field automorphism fixes each block by
Lemma~\ref{bo:field} and Brauer correspondence. Projection
onto either block as in \eqref{bo:projection} commutes with
this map on both sides. Proposition~\ref{bo:full} gives
the equivalence with the indicated group algebra, with the
field automorphism acting by a common power on the two coordinates.
For $d=3,6$ the Sylow subgroup comes from two cycles
of length $3$, both positive or both negative, respectively.
Indeed the degrees of $\mathsf{D}_6$ are $2,4,6,6,8,10$. The six
weights on each cycle are distinct on the subgroup of
order $p$, so the centraliser of this elementary abelian
group of rank $2$ is the torus. Any abelian defect group of
rank $2$ contains, up to conjugacy, this elementary abelian
group, since it lies in a Sylow subgroup $C_m^2$. Its
centraliser is therefore the torus, whose full $p$-part
belongs to the defect group by maximality of the pair.
The block of the torus is principal by the description of
maximal pairs in Section~\ref{bo:sec}. The two rotation exponents in
$C_6\wr\mathfrak{S}_2$ must have even sum, since an odd power on a cycle changes an odd number of signs. Thus
\[
                    G(6,2,2)=(C_3\wr\mathfrak{S}_2)\times C_2 .
\]
The extra $C_2$ acts by $-I$. Use Proposition~\ref{dnew:top}
on the simple quotient with the group of field automorphisms
of order prime to $p$. The projections in the proof of
Lemma~\ref{dnew:free} are isomorphisms on both the block and
its Brauer correspondent and commute with these automorphisms.
In coordinates with the indicated signed cycles the field automorphism induced by $F_r$ acts by a common power on the torus and fixes the Weyl group. The change of coordinates by Lang's theorem alters this automorphism only by inner conjugation in the adjoint group. In the normaliser modulo the Hall $p'$-subgroup of the torus any two complements to the defect group are conjugate by an element of the defect group.

For Enguehard's correspondence the same adjustment by the torus
gives the ranks and actions on central quotients. The extra
diagonal representatives preserve the unipotent block on the
remaining space. The argument requires only field and diagram automorphisms
of order prime to $p$. Restriction to one rational factor can
introduce only the primes $2,3$ from signs and orbits of
length $2$ or $3$.

\emph{Adding the components.}
For a block of the product take the corner at its idempotent in the
crossed product for its $\Pi$-orbit. This idempotent is full there. If the stabiliser of the block is
trivial, the corner is the product block algebra. After applying
an automorphism induced by an isogeny, compose with the unique component
taking the image back to the chosen block. Characters of $\Pi$
are then trivial on the corner. Otherwise the orbit is a singleton.
Write $E_0$ for the inertial quotient in the identity component and $P$ for the defect group.
In the list below a generator of $\Pi$ acts on the algebra
$A_0=k[P\rtimes E_0]$ by a matrix $c$ normalising $E_0$,
of order dividing $|\Pi|$, chosen modulo $E_0$. This
uses identical complexes on repeated factors, with the usual signs
for permutations of complexes. It uses the isomorphisms for field and graph
automorphisms just described on an orbit of factors. Choose
$c=1$ when the action is inner. Lemma~\ref{lem:coherence}
applies since $\mathrm{H}^2(\Pi,k^\times)=1$ for cyclic $\Pi$. The
graded equivalence gives $A_0\rtimes\Pi$ and intertwines the
actions of characters of $\Pi$ by its grading.
If $c=1$ this has $|\Pi|$ blocks permuted regularly by the
characters, each with algebra $A_0$. Otherwise, in every
case $E=\langle E_0,c\rangle$ acts faithfully and the
group algebra consists of the single block $k[P\rtimes E]$. Indeed the
centraliser of $P$ in the group is $P$, giving just one
block of the centraliser at the normal Sylow subgroup.

An automorphism induced by an isogeny stabilising the block and acting on $A_0$ as above extends to the stated action on the crossed product up to a character of $\Pi$ and an inner automorphism. Indeed, apply the automorphism to the graded equivalence and compose with the inverse of the chosen automorphism of the crossed product, with the same action on the grading group. The resulting
graded two-sided tilting complex has the regular $A_0$-bimodule
as its identity component. It is therefore regular on the left by induction
from the identity component, and is concentrated in degree
$0$. Its right action fixes $A_0$ and multiplies homogeneous
units by a $1$-cocycle in $\Zent(A_0)^\times$. On principal
units this is a coboundary by the radical filtration and
averaging. The residue is a character of $\Pi$. If $c=1$,
the character twist and the action on $\Pi$ merely permute
the summands of $A_0\otimes k\Pi$. On a fixed summand the
induced action is therefore the one on $A_0$.
If $c\ne1$, the diagonal automorphisms give all
these characters by \cite[(25)]{ar250104113},
since the group automorphism they induce is inner. Thus one
can multiply a stabilising generator by a diagonal automorphism
to cancel its character, provided one also compares the actions
of the diagonal automorphisms.

\emph{Centralisers and inertial quotients in type $\mathsf{E}_6$.}
For $\mathsf{A}_5\mathsf{A}_1$ use the highest coroot at $-1$, fixed by the
field and diagram automorphisms. The roots perpendicular to the highest
root give $\mathsf{A}_5$, with the diagram automorphism of $\mathsf{E}_6$ inducing opposition.
Thus $v=x=\epsilon q$ for $\mathsf{A}_5$ and $v=q$ for $\mathsf{A}_1$. The noncyclic
abelian defect groups for $d>1$ have the following ranks
and inertial quotients.
\[
\begin{array}{c|c|c}
(\epsilon,d)&\text{rank}&E\\ \hline
 (+,3),(-,6)&2&C_3\wr\mathfrak{S}_2\\
 (+,2)&4&(C_2\wr\mathfrak{S}_3)\times C_2\\
 (-,2),\ p\ge7&6&\mathfrak{S}_6\times C_2 .
\end{array}
\]
For $\operatorname{ord}_p(x)=3$ a positive weight in degree $6$ must be
$2$, since there is no $3$-core of size $3$. At order $2$ the
possible $2$-cores are the staircases of sizes $0$ and $6$.
At order $1$ the degree-$6$
factor has abelian defect only for $p\ge7$. At the other
orders $4,6$ the weight is at most $1$ and the
$\mathsf{A}_1$ factor has defect $0$. Whenever the $\mathsf{A}_1$ factor
contributes, its Weyl group contains inversion. Thus the
induced automorphisms act by common powers modulo $E$.

For $\mathsf{A}_2^3$ delete the middle vertex of the affine diagram.
The component cycles the arms. The diagram automorphism $\gamma$ of $\mathsf{E}_6$
interchanges two arms. It fixes the alcove representative
and $w_0=-\gamma$ maps its inverse back to it. In the latter case
composing with the three subsystem longest elements gives
opposition on all three factors as well as the transposition.
With this choice of representative, Frobenius acts on the
arms by a transposition if
$x\equiv-1\bmod3$ and trivially if $x\equiv1\bmod3$, with
sign $\epsilon$ on each arm in the latter case and $-\epsilon$
in the former. On the geometric component group $C_3$ it acts
by $x$ via the injection into the covering centre. By Lang's
theorem for $C^\circ$ the rational classes in the geometric
class are parametrised by $C_3/(F^*-1)C_3$. For
$x\equiv1\bmod3$ this gives $1,(123),(132)$ and $\Pi=C_3$.
For $x\equiv-1\bmod3$ there is just the transposition and
$\Pi=1$. The table gives the values of $v$ and the ranks for
$e=\operatorname{ord}_p(x)$.
\[
\begin{array}{c|c|ccccc}
 & &1&2&3&4&6\\ \hline
 1&(x,x,x)&6&0,1,2,3&3&0&0\\
 (123)^{\pm1}&x^3&2&0,1&2&0&0,1\\
 (12)&q^2,-x&2,3&4&1&0,1&2
\end{array}
\]
In degree $3$ the ranks at orders $1,2,3$ are respectively
$2$, $0$ or $1$, and $1$. At order $2$ the partition
$(2,1)$ gives rank $0$. In degree $3$ each block of
positive defect in the unipotent series is principal. Thus
one obtains the ranks for a cycle of length $3$ by taking the order of $x^3$,
and those for a transposition by adding the contributions for $x^2$ and $-x$.
An automorphism of the full root system preserving the
based subsystem acts on the three factors with the same sign, apart from permuting them. Indeed
the coroot lattice of the subsystem has index
$\sqrt{27/3}=3$ in the full coroot lattice. The quotient of the
full lattice by the subsystem lattice gives a line in the product of the three
discriminant groups. Each nonzero coordinate contributes $2/3$
to the norm modulo $2\mathbb{Z}$, and the full lattice is even.
Thus all three coordinates of a generator are nonzero. Orienting
by the cycle makes the line spanned by $(1,1,1)$, since the
cycle has no nontrivial eigenvalue in $\mathbb{F}_3$. Hence the
line is preserved only by simultaneous signs, apart from
permutation.

In the transposition case a stabilising automorphism commutes with the
transposition on the arms. After composing with the defining
Frobenius if necessary it fixes the arms and gives a common
power. For the $3$-cycle the permutation of a stabilising
automorphism must commute with the cycle. It is a power of the
cycle and can be removed by component conjugation.
On the single rational factor the component itself acts
by $x$ or $x^{-1}$ modulo $\mathfrak{S}_3$ on the Sylow
$p$-subgroup of the torus of triples of product $1$ at $e=1,3$.
This follows by projection on one arm of the Frobenius-fixed
triples. At $e=1$ the component acts trivially modulo
$\mathfrak{S}_3$ and the principal block of the identity
component gives three
blocks with inertial quotient $\mathfrak{S}_3$. At $e=3$ choose the
direction giving $x$. Then
\[
                  E=\mathfrak{S}_3\times\langle xI\rangle .
\]
Here $x$ has order $3$ modulo $m$ and $xI\notin\mathfrak{S}_3$,
since $\mathfrak{S}_3$ acts faithfully and has trivial centre.
At $e=1$ the component acts through $\mathfrak{S}_3$ on the
Sylow group $P$. Thus the full centraliser maps onto $\Pi$.
The centraliser in the identity component is the torus, so
modulo $P$ the full centraliser has order prime to $p$. The
extensions of the trivial character of the torus are inflated
from $\Pi$ and are fixed by the normaliser. This gives the
same inertial quotient for the three blocks. At $e=3$ no
nonidentity component centralises $P$.

For fixed arms only $e=2$ with two or three arms contributing to the defect group
remains by Proposition~\ref{e67:regular}. Thus the original
group is split, $q\equiv1\bmod3$ and $p\mid q+1$. For two
such arms the product block has trivial stabiliser in $\Pi$,
giving $E=C_2^2$. The diagonal automorphism acts by an inner automorphism of the block algebra. Compose
$\gamma$ with the unique rotation taking the image of the chosen
product block back to that block. The composite interchanges
the two arms of positive defect. For three arms
$E=C_2^3\rtimes C_3$, and $\gamma$ induces a transposition
inverting the $3$-cycle. A field power $F_{r^i}$ preserving the
pinning fixes the representative for $r^i\equiv1\bmod3$ and takes
it to its inverse otherwise. In the latter case $w_0$ takes the inverse
back and can be represented over the split field. The permutation
is then odd. Multiplication by $\gamma$ if necessary leaves at
most a rotation, removable by component conjugation. Since the
inversions on the separate factors belong to $E$, the resulting field
automorphism acts by a scalar on $P$. For three arms use
$\gamma$ itself and the field automorphism chosen in this way.
To see this, allow a character of $\Pi$ in
each such action as above. Write $\delta$ for the twist by a generator
of $\Hom(\Pi,k^\times)$. Its class has order $3$ modulo inner
automorphisms, since it moves the trivial module of the group algebra.
On the repeated factors take the tensor cube of one tilting
complex. The permutations of the factors with the usual signs
on complexes conjugate the cycle as in $\mathfrak{S}_3$.
Consequently the graph automorphism has class
$\delta^i\tau$ with $\tau$ the interchange, and the adjusted
field generator has class $\delta^j\sigma$ with $\sigma$ a common
power. Here $\tau$ inverts $\delta$, and $\sigma$ commutes with
both $\tau$ and $\delta$. Conjugating by $\delta^l$ changes $i$ to $i+2l$, so one may take $i=0$.
The original two operations commute on the group. They still
commute as classes of invertible bimodules under one
fixed equivalence. Thus $\delta^j=\delta^{-j}$ modulo inner
automorphisms and $j=0$. Thus there is no need to choose the
pinnings to make all the characters in~\cite[(25)]{ar250104113} trivial at once.

\emph{Centralisers and inertial quotients in type $\mathsf{E}_7$.}
The connected centralisers have types $\mathsf{D}_6\mathsf{A}_1$ and $\mathsf{A}_5\mathsf{A}_2$.
In the first case the highest coroot at $-1$ gives the split
datum with all field automorphisms. In the second case the two signs
are both $\lambda$ with $\lambda\equiv q\bmod3$. Indeed
the Weyl group element $-1$ takes the inverse of the element of order~$3$ back to that element. Choosing positive roots again gives opposition on each component. Thus at $d=2$ this gives
\[
 \begin{array}{c|c|c}
 &\text{rank}&E\ \text{below full rank}\\\hline
 \mathsf{D}_6\mathsf{A}_1&3,\ 7\ (p\ge7)&(C_2\wr\mathfrak{S}_2)\times C_2\\
 \mathsf{A}_5\mathsf{A}_2,\ \lambda=1&3,4&
   (C_2\wr\mathfrak{S}_3)\times C_2^{\,j-3}\\
 \mathsf{A}_5\mathsf{A}_2,\ \lambda=-1&7\ (p\ge7)&
 \end{array}
\]
Here $j$ denotes the rank, and the table includes only noncyclic
abelian defect groups. The rank $3$ for $\mathsf{D}_6\mathsf{A}_1$ occurs
also at $p=5$. In the split $\mathsf{A}_5\mathsf{A}_2$ case the degree-$6$
factor must have weight $3$, and the degree-$3$ factor has
weight $0$ or $1$. At $d=3,6$ noncyclic defect gives rank $2$
with group $G(6,2,2)$ for $\mathsf{D}_6\mathsf{A}_1$, and full rank $3$ for
$\mathsf{A}_5\mathsf{A}_2$, since the value of $v$ on both factors of $\mathsf{A}_5\mathsf{A}_2$ has order $3$
or $6$. In both
connected cases a diagonal automorphism acts by an inner automorphism of the block algebra and field automorphisms stabilising the class act by common powers, possibly including the common inversion just described.

For $\mathsf{A}_7$ the two rational classes give the linear and
unitary factors. The component is opposition, by reflection
of the extended diagram. At $d=2$ the unitary group gives
full rank $7$ only for $p>7$, and otherwise has nonabelian
defect. The linear case at noncyclic defect has empty
$2$-core and weight $4$, with inertial quotient $C_2\wr\mathfrak{S}_4$.
Inversion belongs to this group, giving two blocks exchanged by
the diagonal automorphism. Here the character of the torus containing the Sylow subgroup has two extensions with
the same inertial quotient as in the $3$-cycle case at $e=1$.
At $d=3,6$ set $\delta=1,-1$, respectively. Only the form
with sign $\delta$ contributes at noncyclic defect, since the
other value of $v$ has order $6$. At weight $2$ the
$3$-core has size $2$, so it is $(2)$ or $(1,1)$.
Inversion lies outside $C_3\wr\mathfrak{S}_2$, giving in both cases
\[
                E=(C_3\wr\mathfrak{S}_2)\times\langle-I\rangle .
\]
The component fixes the core indexing the block of the identity component and the diagonal automorphism
gives the character of the last factor.

For $\mathsf{A}_3^2\mathsf{A}_1$ the component interchanges the two chains
left by removing node $4$ of the extended diagram.
Use this interchange to number the vertices of the two chains
in the same order. If $q\equiv1\bmod4$
use the split map, and if $q\equiv-1\bmod4$ use opposition
on both chains, again by $-1$ times the subsystem longest
element. In either case the other rational form is obtained
by interchange. With $W=C_2\wr\mathfrak{S}_2$ the table
at $d=2$ is
\[
\begin{array}{c|c|c|c|c}
 q\bmod4 &\text{chains}&j& E&\text{number}\\\hline
 1&\text{fixed}&5&(W\wr\mathfrak{S}_2)\times C_2&1\\
 -1&\text{fixed}&7&(\mathfrak{S}_4\wr\mathfrak{S}_2)\times C_2&1\\
 1&\text{exchanged}&4&\mathfrak{S}_4\times\langle-I_3\rangle\times C_2&1\\
 -1&\text{exchanged}&4&\mathfrak{S}_4\times C_2&2 .
\end{array}
\]
The last column counts the blocks in the rational series. For
$h=2$ the only $2$-core in degree $4$ is empty,
while for $h=1$ the torus has rank $3$. All
unipotent blocks of the identity component here are principal. With the chains
exchanged the rational factor is linear over $q^2$.
Projection to one chain shows that interchange acts by
$q$ or $-q$ on its deleted permutation module, respectively,
modulo $\mathfrak{S}_4$. Thus when $q\equiv-1\bmod4$ and the chains are exchanged the component
centralises the Sylow group modulo the inertial quotient in the identity component. The
two invariant extensions of the trivial character of the torus have the
same inertial quotient there. At $d=3,6$ take $\delta=1,-1$, respectively, as above. The exchanged chains
give a degree-$4$ group with $v=q^2$ of order $3$
modulo $p$, hence weight at most $1$. For fixed chains
noncyclic defect requires $\delta q\equiv1\bmod4$, since
the opposite sign gives order $6$. Each chain must then
have $3$-core $(1)$ and weight $1$. Thus
\[
                     E=C_3\wr\mathfrak{S}_2 ,
\]
and both choices on the $\mathsf{A}_1$ factor of defect $0$ give the same action.
Here and for rank $5$ the diagonal automorphism gives the character
which takes the value $-1$ on the interchange and is trivial on the two groups interchanged and on the factor from $\mathsf{A}_1$. At rank $4$ with a single block it gives the
character which is trivial on $\mathfrak{S}_4\times C_2$ and takes the value $-1$ on $-I_3$. In these cases the automorphisms induced by isogenies stabilising the class act by common powers modulo the inertial quotient. Indeed, the operation taking the inverse of the element of order~$4$ back to that element induces simultaneous opposition. The extra interchange of chains is a component action.
The Weyl group on the $\mathsf{A}_1$ coordinate contains inversion.

It suffices to use the rational series on the simply connected group
throughout. Whether a block factors through a central quotient
is determined by restriction of a character of the torus to the centre
on the original side. The calculations apply to every quotient
through which the block factors, without comparing central
characters across the two correspondences.

\emph{The inertial quotient and the Brauer correspondent.}
At $q=2$ use only the categorical correspondence. In split
$\mathsf{E}_6$ the product of simply connected groups for $\mathsf{A}_2^3$ is
$\mathrm{SL}_3(4)\times\mathrm{SU}_3(2)$, and in $ {}^2\mathsf{E}_6$
it is $\mathrm{SU}_3(2)^3$ or $\mathrm{SU}_3(8)$. In $\mathsf{E}_7$
only $\mathsf{A}_5\mathsf{A}_2$ occurs, with product
$\mathrm{SU}_6(2)\times\mathrm{SU}_3(2)$. On removing the
$2$- and $3$-parts, the respective orders are $5\cdot7$,
$1$, $7\cdot19$ and $5\cdot7\cdot11$, unchanged by the central
isogenies and components. The largest Cartan elementary divisor on
the categorical side gives the defect order, so that
Proposition~\ref{prop:cyclicdef} suffices.

For $q>2$ the computations show that the two Jordan
correspondences give the same faithful action of the inertial quotient for
each noncyclic abelian defect group of less than full rank. Indeed the
corresponding block under the Morita equivalence has the same defect order by the Cartan
elementary divisors. For an abelian defect group of rank $j$
the order is $m^j$. At $h=1$ a factor of degree
$l\ge p$ has nonabelian Sylow defect. In each such rational
series all the other factors have only the principal unipotent
block. The only other nonabelian case is $\mathsf{D}_6$ of weight $6$
at $p=5$, where the order strictly exceeds that at weight $2$.
Thus no nonabelian possibility has the required order. Among
the abelian possibilities repeated orders of noncyclic defect
within a rational series give the same action. In type $\mathsf{E}_6$
the choices of two arms form one orbit, and the three extensions
at $e=1$ when Frobenius cycles the arms have the same action.
In type $\mathsf{E}_7$ neither the choice of extension when the component
acts through $E_0$, nor the choice of core of size $2$ in
degree $8$, nor a choice on a factor of defect $0$ changes
the action. The central kernels, cokernels and component groups
all have order prime to $p$.
This determines the action without assuming that Enguehard's
bijection and the categorical equivalence induce the same map on blocks.

Use an isomorphism $D\simeq P$ intertwining the actions just
determined to regard $P$ as the defect group of $b$. Write $A_0'=k[P\rtimes E]$ for the algebra derived equivalent
to $kGb$. Fix the block $f$ of the centraliser in a maximal
pair. Its conjugates under the normaliser sum to the Brauer
correspondent, so $f$ is a full idempotent in the algebra of the Brauer correspondent and its corner is graded by $E$.
The identity component $k\Cent_G(P)f$ is free over $kP$,
being a direct summand of a free module over this local ring.
Modulo the radical of $kP$ it is a matrix algebra, since $P$
is central in its centraliser and the quotient block has defect $0$.
Lifting matrix units and comparing ranks thus gives a matrix
algebra over $kP$. Take the corner at the first diagonal
matrix unit. This corner has a unit in each degree, since the
conjugates of that idempotent under homogeneous units are
conjugate to it in the identity component. This gives a crossed
product of $kP$ by $E$. Its $2$-cocycle can be taken scalar,
since the positive cohomology of $E$ on $1+J(kP)$ vanishes by
the radical filtration.

By~\ref{e67:divisors} the crossed product and $A_0'$ have equal Cartan determinants,
since standard derived equivalences preserve the Cartan form on
the group of perfect complexes in integral bases. The action on
$P$ is the same in the two algebras. Applying
Lemma~\ref{ap:cartan:l:det} of Appendix~\ref{app:cartan}
with $F=E$ shows that all commuting
pairs have commuting lifts. In particular every class is regular,
so the number of simple modules on either side is the number of
conjugacy classes of $E$.

For the symmetric groups and wreath products $C_d\wr\mathfrak{S}_r$
use the construction of a section in the proof of
Proposition~\ref{prop:cartanpower}\textup{(i)}, with $d=1$ for a
symmetric group. It uses only the commutation of lifts proved
above. The same argument applies to the two copies of
$W$ in rank $5$ by conjugating the first section
by an involutory interchange. For $C_2^3\rtimes C_3$
conjugate a single involutory sign by a lift of order $3$.
Direct products use commuting sections. The construction gives
the same $A_0'$ on both sides.

Next compare the actions on the two copies of $A_0'$. In
each degree of the extension choose a representative fixing
$(P,f)$, possible by conjugacy of maximal pairs. It induces
an automorphism of $P$ normalising $E$, determined modulo $E$.
After conjugating the matrix units back by a unit of the
identity component, the action on the corner is given up to
inner automorphisms by this matrix and a linear character of
$E$. Indeed faithfulness on $P$ determines the permutation of
degrees in $E$. After removing the matrix action, the factors
multiplying the homogeneous units form a $1$-cocycle in
$(kP)^\times$. Its component in $1+J(kP)$ is a coboundary, since
$\mathrm{H}^1(E,1+J(kP))=0$.

Use \eqref{bcnew:hh} with the induced map on cohomology. On the
group algebra a twist by a linear character of $E$ acts trivially on
$\overline{\mathrm{HH}}^*(A_0')$. To see this directly write
\[
  \mathrm{HH}^*(A_0')=\mathrm{H}^*(P,A_0')^E
\]
with conjugation coefficients, by restriction and the
$p'$-index. The coefficient inclusion $k\to A_0'$ has
augmentation retraction, so the map on $E$-invariants remains
injective modulo nilpotents. It is surjective there by
\eqref{bcnew:hh} and equality of dimensions in each degree.
On restriction of Hochschild cochains to $kP$ a character twist acts only on the coefficients, since it fixes $kP$ pointwise. Hence it fixes the image of $k\to A_0'$ on cohomology. For $P=C_m^j$ the ring
$\mathrm{H}^*(P,k)/\sqrt{0}$ is polynomial on the dual of $\Omega_1(P)$ over $k$
in cohomological degree $2$. Indeed the classes of degree $2$
of a cyclic factor restrict isomorphically to those of its
subgroup of order $p$, by taking the $m$th power of a lift
of a generator in a central extension. The product formula
then gives the assertion modulo nilpotents. On both sides
use the contravariant action on cohomology, so that a scalar $u$ gives $\bar u^i$ in
polynomial degree $i$.

It follows that a scalar action on one algebra, even when
composed with twisting by a linear character, gives the same scalar
modulo $E$ on the other. Indeed the graded isomorphisms on
the reduced rings preserve scalar actions. Invariants of
the finite group $E$ separate its orbits over the infinite
field $k$. A linear map trivial on the invariant ring
therefore agrees on every vector with some element of
$E$, and so belongs to $E$ by the finite union of subspaces
argument. This proves the assertion modulo $p$.
The kernel of reduction on $\Norm_{\Aut(P)}(E)/E$ is
a $p$-group since $E$ acts faithfully already modulo $p$.
The two elements compared commute and have $p'$-order in
this quotient, proving equality there.

Suppose a degree acts globally on $A_0'$ by a common power
$u$, fixing $E$ elementwise. The local
representative can now be chosen with the same scalar $u$. Its automorphism
therefore preserves each $kP e$, $e\in E$, and sends $e$ to
$\chi(e)e$ up to inner automorphisms. Part~\textup{(ii)} of
Proposition~\ref{prop:cartanpower} and the subpair argument
in~\ref{e67:divisors} give equality of the bimodule classes.
Thus $\chi=1$, since a nontrivial character moves the trivial
simple module. This also applies when the reflections and
scalars do not generate $E$.

Suppose that on the global algebra an automorphism acts by a nontrivial character alone. It moves the trivial simple module, so its degree lies outside $K$. The supports of the centralisers modulo their graded radicals are equal. Hence the automorphism is also outer on the local algebra. By the argument with the invariant ring it acts there by a character alone, necessarily nontrivial.

Now consider extensions.
Let $T$ give a standard derived equivalence between the
identity component $R$ of $U$ and an algebra $A$, with inverse
$T^\vee$. For $g\in\Gamma$ consider the complex
\[
              T^\vee\otimes_R^{\mathbf{L}}U_g
                     \otimes_R^{\mathbf{L}}T .
\]
Suppose each such complex is isomorphic in the derived
category to an $A$-bimodule $M_g$ in degree $0$, obtained
from $A$ by twisting one action by an automorphism. Contracting $T\otimes_A^{\mathbf{L}}T^\vee$ in
the products gives a crossed product $M=\bigoplus_g M_g$ with
$M_1=A$. Indeed the unit and counit can be chosen to
satisfy the triangle identities. Thus the isomorphisms
$U_g\otimes_R T\simeq T\otimes_A M_g$ commute with multiplication.
By the proof of Lemma~\ref{lem:coherence} they give a graded
derived equivalence. Indeed $p\nmid|\Gamma|$ and the construction
by induction from the diagonal subalgebra in
Section~\ref{alt:diagonal} applies to arbitrary crossed products.
Compatibility with the Brauer map requires a separate argument.
The same argument applies on the local side.
Suppose that in each degree the two bimodules obtained in this way are isomorphic to the same invertible bimodule $M_g$ over a common algebra. Write $\mu_{g,h}$ and
$\nu_{g,h}$ for the products on the global and local sides.
Use the fixed equivalence in the identity component and its inverse, with unit and counit satisfying the triangle identities. Under these isomorphisms the maps in Lemma~\ref{e67:quot} are
$f_g\colon M_g\to M_g$. Their product is
\[
       \nu_{g,h}(f_g\otimes f_h)\mu_{g,h}^{-1}.
\]
Indeed one first undoes global multiplication and then performs
local multiplication. Thus taking $f_g=1$ gives the cocycle
$\nu_{g,h}\mu_{g,h}^{-1}$, read as a central unit by left
multiplication on $M_{gh}$. Its residue represents the
inflated class in Lemma~\ref{e67:quot}. Detecting the
class on the quotient requires in addition the chosen section
on $K$ or an injectivity argument.
For a normal subgroup $N$ of degrees, restriction of this
graded equivalence to $N$ intertwines conjugation by the
remaining degrees. Indeed if $X$ is the graded complex above,
with $X_N=\bigoplus_{h\in N}X_h$ and similarly for $U,M$,
multiplication gives
\[
 U_{gN}\otimes_{U_N} X_N\simeq X_{gN}
                 \simeq X_N\otimes_{M_N} M_{gN}.
\]
These are isomorphisms since $U$ and $M$ have units in every degree.
For two commuting degrees choose common representatives of
their actions on the two sides. If these representatives
commute, the commutators of the corresponding homogeneous
units are central units of $A$. The commutator of the
intertwiners modulo principal units is the ratio of their
residues, with the local residue in the numerator. This
can also be seen by composing the isomorphisms of
Lemma~\ref{lem:coherence} in the two orders. In each case
principal units can be removed by averaging as in
Lemma~\ref{e67:quot}.

In particular whenever the only remaining operators are
common powers modulo the inertial quotient, the equivalence on the
identity component intertwines all these actions. The quotient by the
degrees acting by inner automorphisms is cyclic, being a quotient of a subgroup
of $(\mathbb{Z}/m)^\times$. Lemma~\ref{e67:quot} applies.
This includes the connected cases, the transposition case,
and a block in a regular orbit of covering blocks under the
diagonal characters. In the last case projection onto that
block removes the action on the summands. The same argument
applies at $e=1$ when Frobenius cycles the arms.

\emph{Two or three factors of positive defect.}
Here $G_0$ is split, $p\mid q+1$, and $3\mid q-1$.
Let $a_{p'}$ be the $p'$-part of $a$. Use the extension
\[
        ((\mathbf{G}_0\times\mathbb{G}_{\mathrm{m}})/\Delta\mu_3)^F
                   \rtimes(\langle\gamma\rangle\times C_{a_{p'}}),
\]
where $\Delta\mu_3$ denotes the antidiagonal subgroup, $\gamma$ acts by inversion
on the extra torus and $C_{a_{p'}}$ is generated by $F_{r^{a/a_{p'}}}$.
The quotient of the first factor by $G_0$ has order $q-1$
by Lang's theorem applied to the map induced by cubing on the
extra torus. This order is prime to $p$. The projection to
the adjoint group has connected kernel $\mathbb{G}_{\mathrm{m}}$, so it
induces the full diagonal group. Divide by $\Zent(G_0)$ for
the simple quotient. The graph and field automorphisms preserve the
block in both cases, since they preserve the orbit of the
product block. Multiplying the field generator by $\gamma$
if necessary gives a scalar on $P$ modulo $E$.

In fact the character of $\Zent(G_0)$ is trivial in these cases.
The orbit with two factors of positive defect gives a single block, and the
three factors of positive defect give a single block by faithful action on $P$.
The graph automorphism preserving the pinning stabilises the corresponding orbit of product blocks and hence the block, even allowing a component character.
It inverts $\Zent(G_0)$ of order $3$, so the central character
equals its inverse and is trivial. Thus the simple quotient is obtained by taking the summand for the trivial central character.
The subgroup generated by the graph and field automorphisms still maps injectively to
the group of degrees. The connected factor gives the full
diagonal image, and adjoining the graph and field automorphisms
gives a Hall $p'$-subgroup of the outer stabiliser.

If $j\in\{2,3\}$ factors have positive defect, then $P=C_m^j$.
For a twisted algebra of $P\rtimes F$ as in~\eqref{eq:classdiv}
the multiplicity of $m^{j-1}$ counts the regular reflection
classes. By Lemma~\ref{lem:upperdivisors} these multiplicities
agree in the two extensions. The subgroup of independent signs in $E$ is
characteristic, being $\Osub_2(E)$. Thus the local normaliser is
monomial, since the simultaneous weight spaces for the signs are
the distinct coordinate lines also over $\mathbb{Z}/m$.

For two arms the diagonal acts by inner automorphisms on both
sides by equality of the supports of the quotients of the graded
centralisers by their graded radicals, as observed before
Lemma~\ref{e67:quot}. Let $v$ be the matrix of the graph
automorphism on the local algebra. Its square acts by an
inner automorphism, so $v^2\in E$. Indeed write a unit inducing
this automorphism as $\sum_{e\in E}a_e e$, with $a_e\in kP$.
Some $a_e$ is a unit by reduction modulo $J(kP)$. Comparing the
coefficients at $e$ in the intertwining relations with $P$ gives $v^2=e$.
Suppose that $v$ is diagonal.
The global interchange has trace $0$ on the polynomial degree
$2$ invariants, spanned by $X_1^2,X_2^2$. For diagonal $v$
the trace on this space is $\operatorname{tr}(v^2)$ modulo
$p$, hence $0$ by~\eqref{bcnew:hh}. Thus the two signs
of $v^2$ are opposite. The group generated by $E$ and $v$ is therefore
$C_4\times C_2$, acting by fourth roots on one coordinate and
signs on the other.

Consider the extension by the diagram automorphism alone. On the global side the group acting is
$C_2\wr\mathfrak{S}_2$ on $P$, with no twist by the cyclic
case of Lemma~\ref{ap:cartan:l:cross} of Appendix~\ref{app:cartan}. There are two
reflection classes, represented by one sign and by interchange.
The local action gives a crossed product by
$C_4\times C_2$. Indeed a unit implementing the diagonal $v$
with its character twist has square $v^2$ times a central unit
of the identity component. Since the unit commutes with its square,
reduction on the centre forces the character to be trivial on
$v^2$. The central factor is then fixed and has a fixed square
root, as in Lemma~\ref{ap:cartan:l:cross} of Appendix~\ref{app:cartan}. After normalisation
the relations are those of $C_4\times C_2$ up to scalars.
The untwisted group has four reflection classes, three on the
first coordinate and one on the second. For generators of
orders $4$ and $2$ a nontrivial alternating commutator takes
value $-1$ on this pair. Its radical is generated by the
square of the first generator, so just one reflection is
regular. Neither count gives $2$. This excludes the diagonal
matrix. Rescaling one axis makes the
operator the interchange modulo the signs. Its character
twist has norm $1$ under interchange, since the square is inner
and a nontrivial character moves the trivial simple. It is
therefore a coboundary on the two sign characters, and is removed
by conjugating the isomorphism by a character twist.

For three arms the diagonal automorphism acts by a character of order $3$ on the global
algebra. It is outer, and so is the corresponding local operation
by the same equality of supports. Its local matrix belongs to $E$ by the
invariant ring argument. Its remaining character has order $3$,
so interchange two axes if necessary to make it the same
as the global character. The graph automorphism inverts this character,
so the permutation it induces is odd. Its nonzero matrix entries
agree up to signs since it normalises the cycle modulo signs.
Write $u$ for the common factor. The invariant quadratics are
spanned by the sum of squares, fixed by the graph automorphism
on the global algebra.
Thus $\bar u^2=1$ by~\eqref{bcnew:hh}. Since the square of the
graph automorphism is inner, $u^2I$ belongs to the signs, and hence $u^2=1$
modulo $m$. Therefore $u$ is a sign, and the matrix of the graph automorphism is
the interchange modulo $E$.

Again consider the extension by the diagram automorphism alone. On the global side the result is
the untwisted group $F=E\rtimes\langle\tau\rangle$, with $\tau$
the transposition. On the local side the graph automorphism can
still have a character twist $\chi$. Its norm under $\tau$ is
$1$ since the square is inner. Thus the square of the corresponding
automorphism is the identity, and by
Lemma~\ref{ap:cartan:l:cross} of Appendix~\ref{app:cartan} the local algebra has the same $F$
with the relations
\[
                \widetilde\tau\,e\,\widetilde\tau^{-1}
                 =\chi(e)\,{}^\tau e,\qquad
                   \widetilde\tau^2=1\quad(e\in E).
\]
By equality of the multiplicities of $m^2$ every reflection of
$F$ is regular in this algebra. The sign on the axis fixed by
$\tau$ is a reflection commuting with $\tau$, so $\chi$ is
trivial on this sign, hence on all three. Its restriction to
$C_3$ is removed by conjugating by a character of order
dividing $3$, since interchange inverts these characters.

An adjusted field generator acting by a common power has
the same action on both sides by Proposition~\ref{prop:cartanpower}\textup{(ii)}.
The changes of isomorphism just made preserve common powers.

The same calculation gives the products in both cases. In the notation
of Lemma~\ref{e67:quot} this gives
\[
 \Gamma/K=J_1\times C_1,\qquad
 J_1=\begin{cases}
 C_2&\text{for two factors of positive defect},\\
 \mathfrak{S}_3&\text{for three factors of positive defect},
 \end{cases}
\]
where $C_1$ is the cyclic group of common powers induced by
the adjusted field automorphisms, modulo the signs. Indeed for
two arms the interchange swaps the two coordinate characters
of $C_2^2$. For three arms tensoring by the character
of order $3$ acts regularly on
the three characters inflated from $C_3$, and interchange acts
by inversion on them. Thus $J_1$ acts faithfully on the simple
modules up to isomorphism. Common powers commute with $J_1$
and fix every simple module, since $P$ acts trivially on each.
A common power acts by an inner automorphism precisely when
it belongs to $E$, by the invariant ring argument and
conjugation in the group algebra.

The class of Lemma~\ref{e67:quot} is trivial on each factor.
For $\mathfrak{S}_3$ this follows by restriction to the cyclic Sylow
subgroups and corestriction. Choosing sections on the factors
leaves only their mutual commutator, a bicharacter on
$J_1^{\mathrm{ab}}\times C_1$. Thus it remains to consider even
$|C_1|$. Let $n=2^{v_2(a)}$ and $h=r^{a/n}$. Here $n\ge2$
since $|C_1|$ divides $a_{p'}$. As $h^n=q\equiv-1\bmod m$
and $n$ is a power of $2$, the order of $h$ modulo $m$ is
$2n$. Let $g$ be the graph automorphism and let $s$ be $F_h$ or $gF_h$,
chosen to remove the permutation of the arms modulo $E$. Then $g$ and $s$ generate an actual subgroup
$B=\langle g\rangle\times\langle s\rangle\simeq C_2\times C_n$
of the group of degrees. Indeed $n$ is even, $F_h$ has order
$n$ and the graph automorphism commutes with it. A possible sign of the
common power does not change its $n$th power. The images generate
$J_1^{\mathrm{ab}}$ and the Sylow $2$-subgroup of $C_1$, respectively.
Thus the commutator is detected on $B$, even though inflation
from $\Gamma/K$ to $\Gamma$ need not in general be injective.

Use the inverse image of $B$ in the given extension. Set
\[
 F=\big((E\rtimes\langle\tau\rangle)\times\langle t\rangle\big)/
                   \langle(-I,t^n)\rangle ,
 \qquad |\tau|=2,\qquad |t|=2n ,
\]
where $\tau$ is the interchange and $t$ acts on $P$ by the
common power of $s$. This action descends since the $n$th
power acts by $-I$. In particular $E$ embeds in $F$ and
$F/E=B$. In $k[P\rtimes F]$ conjugation by $\tau$ gives the
graph automorphism and conjugation by $t$ the scalar, with
$t^n=-I$ central in $E$ and acting by inversion on $P$.

The crossed products obtained from the two equivalences have the same
homogeneous bimodules as $k[P\rtimes F]$ in the grading by $B$. Their
multiplications differ from it by scalar classes on $B$, by
averaging on the principal units of the centre of the identity component as above.
Thus the crossed products are twisted by inflations of these classes to
$F$. There are only two classes on $B$, distinguished by the
commutator of $g,s$. In the untwisted group algebra all reflection classes
contribute to the multiplicity of $m^{j-1}$. For the nontrivial
class the lift of $\tau$ fails to commute with the lift of $t$,
so the reflection $\tau$ does not contribute, and no class can
be added. The two multiplicities must agree by
Lemma~\ref{lem:upperdivisors} on the covering blocks.
Consequently the two scalar classes on $B$ agree. Their ratio
determines the commutator between the two factors, so the class on
$\Gamma/K$ vanishes. Lemma~\ref{e67:quot} and
Corollary~\ref{cor:hall} give~\eqref{eq:brauercompat}.

\emph{The case $e=3$ with Frobenius permuting the arms cyclically.}
Write $c=xI$ on $P$, the Sylow $p$-subgroup of the torus of
triples with product $1$. The
graph and field automorphisms preserving the rational class act
trivially on the geometric component group. Indeed their
permutations of the arms commute with the $3$-cycle in the
defining map, hence with the rotation generating the component
group. These automorphisms preserving the pinning form a cyclic group. In split
type the graph automorphism alone inverts the component, so projection to
the group of field automorphisms is injective. In twisted type
the graph automorphism is already a power of $F_r$. Take a generator of the
$p'$-part of this cyclic group. Let
$Z_0=\Zent(\mathbf{G}_0)$ on geometric points
and $M=\{y\in\mathbf{G}_0\mid y^{-1}F(y)\in Z_0\}$. Here
$|Z_0|=3$, and $F$ fixes $Z_0$ since $x\equiv1\bmod3$.
The Lang map induces an isomorphism $M/G_0\simeq Z_0$
equivariant for the automorphisms preserving the pinning and commuting with $F$.
The action of the chosen generator on $Z_0$ is trivial. Indeed the
commutator embedding of the component group in the covering
centre of the dual group intertwines the diagram actions,
and replacing $s$ by a power raises the commutator to the same power.
On the two centres of order $3$ the graph automorphism acts by inversion,
and a field power acts by its exponent, which is equal to
its inverse modulo $3$. Thus the generator centralises
$M/G_0$. If its order on $M/Z_0$ is $l$,
its $l$th power $\alpha$ on $M$ satisfies
$y^{-1}\alpha(y)\in Z_0$. This difference is a homomorphism
from $M$ to $Z_0$, trivial on the perfect group $G_0$ and
hence on $Z_0$. Thus $\alpha^3=1$. Since $M/Z_0$ is the
inner-diagonal group, the order $l$ equals that on $G_0/Z_0$
by faithfulness of the inner-diagonal action. Hence adjoining
the generator to $M$ in a semidirect product with its order
on $M$ gives an extension of $p'$-index. The grading group
is abelian even if this order increases. Divide by $Z_0$ for
the simple quotient. The outer image is a Hall $p'$-subgroup
since the full diagonal stabilises the block.

On $k[P\rtimes E]$ a generator of the diagonal group acts by
a character of order $3$. The character on the local algebra is
nontrivial
by equality of supports, and its cube is trivial since the
cube of the action is inner. Both characters are therefore
trivial on $\mathfrak{S}_3$. Choose a primitive cube root
$\omega$ in $k$. In each algebra extended by the diagonal
choose a homogeneous unit $t$ for this generator such that
$t^3=1$ and
\[
                        tct^{-1}=\omega^i c,\qquad i=\pm1 .
\]
To normalise $t$, choose a cube root of the residue of $t^3$
and lift it to a cube root of $t^3$ in the centre of the
identity component. The lift is unique with that residue,
hence fixed by $t$. The idempotent $(1+t+t^2)/3$ is full
since $c$ cycles the three idempotents. Its corner is
$k[P\rtimes\mathfrak{S}_3]$, since the terms in $c,c^2$ have
zero projection to this corner. The corner has only one block
as $P$ is self-centralising in $P\rtimes\mathfrak{S}_3$. To
compare $i$ on the two sides use the twist $t\mapsto\omega t$.
Conjugation by $c^i$ takes $\omega t$ back to $t$, since
$c^itc^{-i}=\omega^{-i^2}t$. On the corner this gives the
scalar $x^i$ on $P$, hence $\bar x^{2i}$ on the invariant
quadratics. These are spanned by the second elementary
symmetric polynomial on the module of triples with sum $0$.

The twist comes from a group automorphism. Take the direct product of the
diagonal extension with a central $C_3$ and multiply the
extra coordinate by the image of the diagonal degree in
$C_3$, choosing the map so that the central character takes
the diagonal generator to $\omega$. On the summand defined by the idempotent of $kC_3$
associated with this character, this is the required twist. The graded equivalences
intertwine it on each side. The unique covering block and
its correspondent remain paired after tensoring with this
central character, since the extra factor is central of
order prime to $p$. Thus \eqref{bcnew:hh} gives the same
eigenvalue on both sides. The values for $i=\pm1$ are
distinct because $\bar x$ has order $3$.

Choose the diagonal generator so that $i=1$. Multiply the
generator preserving the pinning by a diagonal automorphism if necessary to cancel the
global character. By Proposition~\ref{prop:cartanpower}
\textup{(ii)} as applied above it acts by a common power
$u$ without a character on both sides. Choose the same
representative $u$ in the two algebras. On the diagonal
extension this degree carries $t$ to $\omega^j t$ up
to principal units. Indeed both degrees commute and their
specified automorphisms commute, so the discrepancy is
central in the identity component and has norm $1$ under
the diagonal action by $t^3=1$. The factor of residue $1$ is a
coboundary by averaging and can be removed by conjugation by
a central unit of the identity component. Conjugating next
by $c^j$ fixes the original idempotent after this action
and gives the eigenvalue
$\bar u^2\bar x^{2j}$. By \eqref{bcnew:hh} and the formulas for
conjugation on the diagonal extension, $j$ agrees modulo
$3$. Thus the ratio of the two commutators is trivial. Since
the grading group is abelian, Lemma~\ref{e67:quot} and
Corollary~\ref{cor:hall} finish type $\mathsf{E}_6$.

\emph{The diagonal involution in type $\mathsf{E}_7$.}
It remains to compare two operators for odd $q$ with
$\Pi=C_2$ and the diagonal fixing the block.
Let $z$ generate the centre of $G_0$ and set
\[
 M=\{y\in\mathbf{G}_0\mid y^{-1}F_q(y)\in\langle z\rangle\}.
\]
Then $M/G_0$ has order $2$ by Lang's theorem. Write
$\varphi=F_r$ on $M$ and take the semidirect product of
$M$ with the $p'$-part of the stabiliser of the block in
$\langle\varphi\rangle$. Indeed $\varphi^a(y)=zy$ outside
$G_0$, so the order on $M$ divides $2a$, and on the summand defined by $(1-z)/2$
the automorphism $\varphi^a$ acts by the nontrivial character
of $M/G_0$. Divide by $\langle z\rangle$ for the simple
quotient. The grading group is abelian since $M/G_0$ has
order $2$. The diagonal fixes the block, so this extension
induces a Hall $p'$-subgroup of the outer stabiliser.

On both algebras the diagonal automorphism acts by a nontrivial quadratic
character $\eta$ of $E$, by the arguments with invariant rings and supports.
Write $t$ for the homogeneous unit representing the diagonal
automorphism, normalised by $t^2=1$.
The corner at $(1+t)/2$ is $k[P\rtimes\ker\eta]$ and is full,
since an element outside $\ker\eta$ interchanges the two idempotents.
There is only one covering block on each side. Indeed in
$P\rtimes\ker\eta$ the normal Sylow subgroup $P$ is self-centralising
by faithfulness, so there is a unique block by Brauer's first main
theorem. The actual covering blocks correspond by $\Br_D$.
Applying~\eqref{bcnew:hh} to them shows that the two invariant
rings for the respective kernels have equal dimensions in each
degree. Subtracting the dimensions of the $E$-invariants
compares the spaces of $\eta$-relative invariants on the two sides.

For $d=3,6$ set $E_1=C_3\wr\mathfrak{S}_2$. Its only nontrivial
quadratic character is interchange. On
$E_1\times\langle-I\rangle$ the global character is nontrivial
on $-I$ and admits a cubic relative invariant. Indeed the
cubics fixed by the two rotations are spanned by $X^3,Y^3$,
with both interchange eigenvalues and inversion acting by $-1$.
Thus the corresponding character on the local algebra also has to be nontrivial on $-I$.
The two choices are conjugate by $\operatorname{diag}(1,-1)$,
which changes interchange to its negative and commutes with
common powers.

In rank $5$ the global character is the sign of the permutation
of the two planes and admits the quadratic relative invariant
$Q_1-Q_2$, where $Q_i$ is the sum of the squares on plane $i$.
Inversion of either plane is the commutator in its copy of $W$
of a coordinate sign and the interchange of the coordinates,
so any quadratic relative invariant has even degree in each
plane. It cannot involve the last sign nontrivially. Moreover
the two restrictions of a character to $W$ agree, and if
nontrivial would require positive degree in both planes.
Thus interchange is the only nontrivial possibility locally.

In rank $4$ with a single block write a quadratic character
of $\mathfrak{S}_4\times\langle-I_3\rangle\times C_2$
using exponents $a_1,a_2,a_3\in\{0,1\}$ on the permutation
sign, the inversion character and the last sign. Its
relative invariants have least polynomial degree
$6a_1+3a_2+a_3$. Indeed $p\ge5$, so the invariant and
alternating polynomials on the hyperplane of coordinate sum
$0$ lift to polynomials of the same type by averaging over
$\mathfrak{S}_4$. Alternating polynomials are divisible by the
Vandermonde, which has degree $6$ and does not vanish
identically on this hyperplane. The quotient is symmetric.
The symmetric polynomials on the hyperplane are generated by
$e_2,e_3,e_4$. Inversion on the hyperplane negates only $e_3$ among these generators. Thus each monomial in $e_2,e_3,e_4,Z$ after division by the Vandermonde to the power $a_1$ contains $e_3^{a_2}Z^{a_3}$, with $Z$ the last coordinate, and the resulting least degree is attained.

In this case the global character has a relative invariant
first in polynomial degree $3$. Applying \eqref{bcnew:hh} to
the covering blocks gives the same least degree locally. Thus
$(a_1,a_2,a_3)=(0,1,0)$.

Multiply the field generator by the diagonal if necessary
to cancel the global character. The resulting scalar $u$
gives the local action as well by
Proposition~\ref{prop:cartanpower}\textup{(ii)}. Its lift
takes $t$ to $\pm t$ after removal of principal units as
above. For the minus sign conjugate by $g$ to preserve the
corner, where $\eta(g)=-1$. For $j=4$ only the case of one
block in the rational series occurs here.
The traces on the indicated homogeneous components of
the invariant ring for $\ker\eta$ are as follows, with
$u$ reduced modulo $p$.
\[
\begin{array}{l|c|c|cc}
 &g&\text{component}&\operatorname{tr}_{+}&\operatorname{tr}_{-}\\ \hline
 \mathsf{A}_7,\ d=3,6&-I& k(X^3+Y^3)&u^3&-u^3\\
 \mathsf{A}_3^2\mathsf{A}_1,\ d=3,6&\text{interchange}& kX^3+kY^3&2u^3&0\\
 \mathsf{A}_3^2\mathsf{A}_1,\ j=5&\text{interchange}& kQ_1+kQ_2+kZ^2&3u^2&u^2\\
 \mathsf{A}_3^2\mathsf{A}_1,\ j=4&-I_3& k e_3&u^3&-u^3
\end{array}
\]
For $d=3,6$ the two rotations of order $3$ give
the span of the two cubes, with interchange imposed for
$\mathsf{A}_7$. In rank $5$ the two planes give $Q_1,Q_2$ and the
last coordinate has its independent sign. In rank $4$ the
generators above give only $e_3$
in degree $3$. Thus these are entire homogeneous
components. The two traces in each case are distinct since
$p\ge5$. The actions on the Hochschild cohomology of the covering blocks modulo nilpotent elements correspond by~\eqref{bcnew:hh}, so the signs agree. The ratio of the signs is the commutator of the lifts
of the two generators of the abelian group of degrees. This proves the
required assertion by Lemma~\ref{e67:quot} and
Corollary~\ref{cor:hall}.

\subsection{The exceptional covering groups of \texorpdfstring{$\,{}^2E_6(2)$}{2E6(2)}}\label{gr:15.10}

Let $L={}^2E_6(2)$. By the \emph{Atlas of Finite Groups}~\cite[Table~5 and p.~191]{Atlas85}, its Schur multiplier is $C_2^2\times C_3$, and $\Out(L)\simeq\mathfrak{S}_3$ permutes the three double covers transitively. A linear character of the multiplier nontrivial on $C_2^2$ has kernel of order $2$ on this factor. According as it is trivial or faithful on $C_3$, condition~\eqref{eq:sector} gives $2.L$ or $6.L$, with the latter excluded at $3$. The stabiliser of a double cover in $\Out(L)$ has order $2$, and its nonidentity element inverts the $3$-part of the centre on $6.L$. These two actions can be checked directly from the class fusions in the GAP Character Table Library~\cite{CTblLib}. The classes at positions $11,12,13$ of \texttt{2E6(2)} fuse to one class of \texttt{2E6(2).3}, but have respectively $2,1,1$ classes over them in \texttt{2.2E6(2)}. An automorphism lifting to this double cover must preserve these counts. Thus the outer subgroup of order $3$ moves the kernel defining this cover, and hence cycles all three possible kernels. The two central classes of order $3$ at positions $3,5$ of \texttt{6.2E6(2)} fuse in \texttt{6.2E6(2).2}, proving inversion. An automorphism of a cover inducing the identity on $L$ is trivial by perfection.

The numbering follows the \href{https://www.math.rwth-aachen.de/~Thomas.Breuer/ctbllib/ctbltoc/data/2.2E6(2).html}{GAP Character Table Library}. In each ordinary table take the block numbers and defects from \texttt{PrimeBlocks}, keeping an irreducible character $\chi$ only if $\chi(z)\ne\chi(1)$ for every nonidentity central element $z$. The blocks of defect at least $2$ with abelian defect groups are
\[
\begin{array}{c|c|c|c}
 &p=3&p=5&p=7\\\hline
 2.L&17,\ 18&78,\ 79&73\\
 6.L& &257,\ 258&231,\ 232
\end{array}
\]
All have $D=C_p^2$. Indeed a Sylow subgroup at $5$ or $7$ has order $p^2$ and there is no element of order $p^2$, by the orders of the class representatives. The other good primes $11,13,17,19$ divide the group order only to the first power. At $3$ the faithful blocks of $2.L$ numbered $16$ to $21$ have defects $9,2,2,0,0,0$, respectively, by the ordinary character table. The Sylow $3$-subgroups are nonabelian, already in the subgroup $2.F_4(2)$, which contains a central cover of $\mathrm{Sp}_8(2)$ with a subgroup $C_3^4\rtimes\mathfrak{S}_4$ in the quotient permuting four symplectic planes. By Sambale~\cite[Table~1]{Sam17}, the defect groups of blocks $17$ and $18$ are elementary abelian of order $9$ and their inertial quotients are $D_8$ and $C_4$, respectively. The nonidentity outer automorphism of $6.L$ interchanges $257$ and $258$, and also $231$ and $232$. Thus each of these four blocks has trivial outer stabiliser.

For the extension of $2.L$ by the outer involution, restrict the ordinary characters along the class fusion to \texttt{2.2E6(2).2} and take scalar products with the characters of each block of $2.L$. The covering blocks of $17,79,73$ form the pairs $(20,21),(106,107),(102,103)$, respectively. The nontrivial character of the quotient of order $2$ interchanges the blocks in each pair. If $c_+,c_-$ are the two covering idempotents, then $c_+-c_-$ is a central unit of the nonidentity degree with square $b$. Its Brauer image has square $b'$. Thus the involution acts by inner automorphisms on both $R$ and $S$, and every two-sided tilting complex for these algebras is invariant. The blocks $18$ and $78$ have unique covering blocks $22$ and $105$, respectively. For these blocks the complex must be shown to be invariant.

The construction of the required equivalences uses the Green correspondents at $3$ and the calculations at $5$ and $7$ in Appendices~\ref{app:covera}--\ref{app:coverh}. For block~$79$ the construction also uses
Proposition~\ref{bf:main} for block~$8$ of the Baby Monster at~$5$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $3$ the Brauer correspondents of blocks $17$ and $18$ have $5$ and $4$ simple modules, respectively, by Sambale~\cite[Theorem~1 and Table~1]{Sam17}. Indeed the isotypy preserves the number of simple modules, given in that table. K\"ulshammer's theorem~\cite[Theorem~A]{Ku85} gives Morita equivalences with twisted group algebras of $D\rtimes D_8$ and $D\rtimes C_4$, with cocycles on the inertial quotients. The cocycle on $C_4$ splits. The twisted group algebra of $D_8$ is semisimple of dimension $8$ with $5$ simple modules, so one has dimension $1$ and this cocycle also splits.

The following argument describes the centraliser blocks for subgroups $Q$ of order
$3$ in $D$. The normaliser of a maximal Brauer pair controls
fusion. In $17$ the group $D_8$ acts by signed permutation
matrices, with two orbits on the four lines. The values of
$\chi_{135}$ on $3A,3B$ are $7776,1701$. Thus a subsection occurs
at each of these classes by the generalised decomposition formula.
The respective centralisers in $2.L$ are
\[
 Q\times 2.\mathrm{U}_6(2),\qquad
 Q\times C_2\times(\Omega_8^+(2)\rtimes C_3).
\]
For the first see Breuer~\cite[Sections~4.13 and~5.3]{Breuer16}.
For the second use An, Dietrich and Huang~\cite[proof of Proposition~5.5]{ADH18}. At $q=2$ the torus of order $9$
in the triple cover contains the central $3$. Modulo this centre
the triality element acts trivially on the torus, since the
quotient has order $3$. Together with $\Omega_8^+(2)$ this
gives $Q\times(\Omega_8^+(2)\rtimes C_3)$ of the full centraliser
order in $L$. The double cover splits over this group. Indeed,
triality permutes the three nonidentity elements of the multiplier
$C_2^2$ of $\Omega_8^+(2)$ transitively, as the fusion of the
central classes of \texttt{2\^{}2.O8+(2)} to \texttt{2\^{}2.O8+(2).3}
is $(1,2,2,2)$. Thus there is no nonzero
invariant homomorphism to $C_2$. The complement over this perfect
factor is unique and the subgroup $Q\times C_3$ lifts by coprimeness.

The pointwise stabiliser of $Q$ in $D_8$ has order $2$ and inverts
a complementary line. Removing $Q$ and taking the faithful central
character therefore gives cyclic blocks of defect $1$ and inertial
index $2$. In the tables \texttt{2.U6(2)} and \texttt{O8+(2).3}
the unique such blocks have ordinary character positions
$(60,66,69)$ and $(25,42,43)$, respectively. Both triples have
values $(81,81,-81)$ on the unique class of elements of order $3$
where they are nonzero. The last character in each triple has degree
the sum of the other two, so the first two are the leaves of the
Brauer tree. Both simples have trivial source by Hiss and Lassueur~\cite[Theorem~5.3(b)(1)]{ar190807833}. Indeed the two leaves are positive and the
endo-permutation module there is trivial for defect group of order
$3$. The fusion is controlled by the inertial group, and at the
only nonidentity subgroup the centraliser block has central defect.
Its simples are trivial on the defect group and relatively projective
for that group, so have trivial source. By Puig and Zhou~\cite[Theorem~1.8]{ar10041702}, the cyclic block has source algebra $k\mathfrak{S}_3$.
The scalar cocycle splits since the inertial quotient is cyclic.
Tensoring with $kQ$ gives the source algebra $k[Q\times\mathfrak{S}_3]$.

For $18$ the group $C_4$ acts with trivial stabilisers on $D-\{1\}$, giving two
nontrivial subsections up to conjugacy with nilpotent centraliser blocks. Both
have type $3B$. Indeed all characters of $18$ vanish on $3A$ and
$3C$. At a class admitting a subsection the vector of character
values cannot vanish, since the generalised decomposition columns
for the subsections there are linearly independent and their
coefficients are the degrees of the irreducible Brauer characters,
which are positive. After removing
$Q\times C_2$ the two blocks of $\Omega_8^+(2)\rtimes C_3$ of
defect $1$ and inertial index $1$ have ordinary character positions
$(31,32,33)$ and $(53,54,55)$ and simple modules of degrees $972$ and $6075$, respectively.
Each triple consists of extensions of a character of defect $0$ of
$\Omega_8^+(2)$, at position $27$ or $53$, respectively. Hence the
block algebra is a matrix algebra over $kC_3$, by extending the
representation across the cyclic quotient.

At a triality element with centraliser $C_3\times G_2(2)$ the
values in either triple are $27$ times the three cube roots of
unity. All three characters vanish on the other class of subgroups of order
$3$ outside the normal subgroup. Take an indecomposable trivial source module
of full vertex in the block. Its vertex meets $\Omega_8^+(2)$
trivially and the trace of a generator on the lift is the positive
dimension of its Brauer quotient. Thus the vertex is generated by
such a triality element. Its normaliser equals its centraliser since
conjugation acts trivially on the quotient $C_3$. Hence the Brauer
quotient has dimension $27$, the degree of either character
of defect $0$ of $G_2(2)$. The module has length at most $2$ since it
is nonprojective. At length $2$ the only real sums of two of the
indicated values, allowing repetitions, are $54$ and $-27$. Thus
the simple module has trivial source. Applying Puig and
Zhou~\cite[Theorem~1.8]{ar10041702} to the cyclic block as above gives
source algebra $kC_3$, since the inertial quotient is trivial.
Tensoring with $kQ$ gives source algebra $kD$ for the corresponding block of the centraliser of $Q$.

Write $G=2.L$. At $D$ itself the source algebra is $kD$ by central defect.
The algebras just obtained are the source algebras of the
centralisers of the same subgroups of $D$ in the two semidirect
products, with their given embeddings of $D$. Puig and
Zhou~\cite[Theorem~1.10 and Corollary~4.6]{ar10041702} therefore give stable equivalences
of Morita type. For a maximal pair $(D,e_D)$ the bimodule in
that corollary has vertex $\Delta D$ and is a summand of
$e_D kG b$ on the left over $\Norm_G(D,e_D)$. Induction on the
left to $\Norm_G(D)$ is the Morita equivalence for the orbit of
$e_D$, so preserves indecomposability. The induced summand still
has vertex $\Delta D$, by restriction and the vertex bound for
induction. It is the Green correspondent, since the normaliser
of $\Delta D$ in $G\times G$ is contained in $\Norm_G(D)\times G$.

The following construction specifies the Morita equivalences at the normaliser. In the two
cases $\Cent_G(D)=D\times K$ with $K=C_2\times\mathrm{U}_4(2)$
and $K=C_2\times G_2(2)$, respectively. For $17$ use the fusion
from \texttt{2xS3xU4(2)} to \texttt{2.U6(2)}. A $3$-cycle in
the middle factor maps to $3A$ of $2.\mathrm{U}_6(2)$ and its
centraliser has order $155520$ in both groups. For $18$ use
the centraliser of the triality element above. In each case $K$ is generated
by the elements of order prime to $3$ in the centraliser,
so is characteristic. The simple module of $K$ of defect $0$ belonging
to $e_D$ extends to $\Norm_G(D,e_D)/D$ by the splitting of the
scalar cocycle. Taking its multiplicity space after multiplication
by $e_D$ gives the stated Morita equivalence. Indeed the quotient
of $\Norm_G(D,e_D)$ by $K$ is the split extension of $D$ by the
inertial quotient, and the extended representation is trivial on
$D$. Thus if the restriction to $D$ has a permutation basis, so does the restriction of its image. Indeed every direct summand of a permutation module for the $3$-group $D$ is a permutation module.
The Green bimodule and its dual preserve relative projectivity
for subgroups of $D$ up to conjugation, by their diagonal vertices
and trivial sources. In particular the image in the stable category
of a trivial source module with vertex $D$ is isomorphic to a simple module.
Indeed, after removing projective summands its image is an indecomposable
trivial source module with vertex $D$, since the inverse equivalence
also preserves relative projectivity. It is a summand of the module induced
from the trivial module of $D$ in the semidirect product,
which is semisimple since the quotient has order prime to $3$.

\emph{Simple modules in block $17$.}
Write $R_i=\chi_i^\circ$ for restriction to $3$-regular classes.
The indices of the ordinary irreducible characters in this block are
$135,144,146,150,159,160,195,197,198$.
The restrictions $R_{135},R_{144},R_{146},R_{159},R_{195}$ are
independent and the remaining ones satisfy
\[
 \begin{aligned}
 R_{150}&=R_{146}-R_{135}+R_{144},&
 R_{160}&=R_{159}-R_{135}+R_{144},\\
 R_{197}&=R_{195}-R_{146}+R_{159},&
 R_{198}&=R_{195}+R_{159}+R_{144}.
 \end{aligned}
\]
These five restrictions form an integral basis by surjectivity of the
decomposition map. The projective character calculation is included
since the ordinary restrictions alone do not specify the simples.
Let $F_i,H_i$ denote the projective characters obtained by inducing
column $i$ of the $3$-decomposition matrices of \texttt{2xF4(2)}
and \texttt{2.2E6(2)M5}, respectively. For $T_i$ induce column
$i$ for \texttt{F4(2)} to $L$, project to block $2$, inflate to
$2.L$ and multiply by $\chi_{127}$. Inflation preserves projectivity
since the kernel has order $2$. The following are the scalar
products with the five chosen characters, calculated by restriction along
the class fusions. In particular the intermediate projections for
$T_{39},T_{43}$ on the characters $7,38,60,61,62,68$ are respectively
$(0,0,6,4,4,14)$ and $(1,2,2,2,2,1)$.
\[
\begin{array}{c|rrrrr}
 &135&144&146&159&195\\\hline
 F_{91}&0&0&0&1&1\\
 F_{93}&0&1&0&1&3\\
 F_{94}&1&0&4&1&19\\
 F_{95}&0&7&1&17&118\\
 F_{96}&2&0&15&6&178\\
 H_{84}&0&5&0&23&99\\
 T_{39}&20&0&76&20&336\\
 T_{43}&3&0&12&3&54
\end{array}
\]
The projective characters annihilating $R_{135}$ and those annihilating $R_{144}$
have rank $4$ in each case. By positivity all constituents of
either restriction are in the same one-dimensional annihilator.
The multiplicities $1$ on $F_{94},F_{93}$ show that
$U=R_{135}$ and $V=R_{144}$ are simple. The three independent
projective characters $F_{91},F_{93},H_{84}$ annihilate $U,R_{146}$.
Hence $R_{146}=aU+W$ for a further simple $W$, with multiplicity
$1$ by $F_{95}$. $a\ge1$ by $R_{150}$. In the extension
by the outer involution the characters $206,226$ of block $20$ restrict
to characters $135,146$, respectively. By the central unit above, restriction gives a bijection
between the simple modules of the two blocks.
In block $7$ of the Baby Monster the characters $73,85,86$ have defect
$1$ and $R_{86}=R_{73}+R_{85}$ in that table, so the Brauer tree
gives the projective character $\chi_{85}+\chi_{86}$. On restriction
to the extension the two summands have scalar products $(2,1)$
and $(1,4)$ with $206,226$. Thus $5-3a\ge0$, giving $a=1$.

Likewise $F_{94},T_{39},T_{43}$ are independent and annihilate
$V,R_{160}$. Thus $R_{160}=(1+y)V+X$ for a further simple $X$,
with multiplicity $1$ by $F_{91}$. From $R_{159}=U+yV+X$ and
$F_{93}$ it follows that $0\le y\le1$. All four simples are self-dual
since their Brauer characters are real. The fifth simple $Y$
occurs once in $R_{195}$ by the integral basis assertion. Thus
its Cartan diagonal entry is $3$, and its entry with $U$ is
$1+3i$, where $i=[R_{195}:U]$.

\emph{The sources of modules induced from the two subgroups over
$F_4(2)$.}
An elementary abelian subgroup $P$ of order $9$ in $F_4(2)$
with two lines each of types $3A,3B$ is unique up to conjugacy.
Indeed in $\mathrm{Sp}_8(2)$ an element $x$ of order $3$ for which
the rank of $x-1$ is $2r$ has centraliser
$\mathrm{GU}_r(2)\times\mathrm{Sp}_{8-2r}(2)$, by the orthogonal
decomposition into its nontrivial primary space and its fixed
space. For $r=1,2,3,4$ the classes fuse to $3A,3B,3C,3A$,
respectively. For $r=1$ the centraliser order $4354560$ is also
the order in $F_4(2)$. Thus, fixing a $3A$-line of rank $2$, the
other generator can be taken in the complementary $\mathrm{Sp}_6(2)$.
If its rank is $2r$, the four ranks are $2,2r,2r+2,2r+2$.
Only $r=1$ gives the specified types. The odd-order subgroup lifts
uniquely through the central double cover. The class fusions of
both subgroups over $F_4(2)$ into $2.L$ preserve the types
$3A,3B,3C$. Thus every intersection with a conjugate of $D$ in
either subgroup lies in a conjugate of such a $P$.

Compute the multiplicities of the transitive permutation modules on restriction to $P$. For any
$kP$-module $M$, the multiplicity of $k[P/Q]$ as a direct summand
is the rank of the pairing
\[
 M^Q\times(M^*)^Q\longrightarrow k,\qquad
 (v,f)\longmapsto \sum_{g\in P/Q} f(gv).
\]
Indeed these are the maps from and to $k[P/Q]$ by reciprocity,
and the pairing composes them modulo the radical of
$\End_{kP}(k[P/Q])=k[P/Q]$. Compositions through a different
indecomposable module are in the radical.

Take the standard generators $a,b$ in the \emph{Atlas of Group
Representations} in degrees
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/matrep/2F42G1-f3r52B0}{$52$}
and \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/matrep/2F42G1-f3r2380B0}{$2380$}
over $\mathbb{F}_3$ for $2.F_4(2)$. With $u^v=v^{-1}uv$ take
\[
 c=ab^2,\qquad d=(ab)^2,\qquad
 s=((cd)^{15})^{d^2},\qquad t=((dab^2)^6)^c,\qquad
 x=(st^2)^7,\qquad z=x^{tst^2s}.
\]
Change the sign of $x$ before forming $z$ if necessary to give
$x$ order $3$. In the quotient, $s,t$ are the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/subgroup/F42G1-max3W1}{standard generators of the subgroup $\mathrm{Sp}_8(2)$}. In its
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/matrep/S82G1-f2r8B0}{natural representation} the ranks for $x,z,xz,xz^{-1}$ after subtracting the
identity are $2,2,4,4$. The two lifts commute. For
$Q=P,\langle x\rangle,\langle z\rangle,\langle xz\rangle,
\langle xz^{-1}\rangle,1$ the ranks of the pairing are
\[
 (4,1,1,1,1,4),\qquad (7,5,5,14,14,251).
\]
For example for a line use the fixed spaces of its generator
on the module and dual and the matrix $(g-1)^2$ for a generator
of a complementary line. For $Q=1$ use $(x-1)^2(z-1)^2$.
The resulting summands exhaust the dimensions. The ordinary characters
$96,97,98$ reduce to the sole simple of degree $52$ and the two
simples of degree $2380$. The latter are interchanged by the
outer automorphism of $2.F_4(2)$, which interchanges $3A,3B$.
The module computed in degree $2380$ comes from $98$, since
the fixed dimension on $\langle x\rangle$ is $808$, whereas
the ordinary character at position $97$ gives fixed dimension $826$. For all three characters
the ordinary fixed dimensions on every subgroup equal those on
reduction, by averaging the character values $(7,7),(49,22),(22,49)$
on the two types. Hence the permutation bases lift to the integral
lattices. Indeed taking fixed points and then reducing gives an
injection into the modular fixed points, now an isomorphism, so
one can lift one basis vector from each orbit, fixed by its
stabiliser and take its translates.

The argument also requires the simple of degree $833$ for $F_4(2)$.
Its rational character occurs once in the permutation character
on the cosets of $\mathrm{L}_4(3).2_2$. Hence it has a rational
realisation, by projection onto its isotypic component. Its
reduction at $3$ is simple by the decomposition matrix. An
invariant $\mathbb{Z}_3$-lattice has a unimodular invariant symmetric
form, obtained by scaling an invariant rational positive definite
form to have integral entries, one of them a unit, and using simplicity
to exclude a nonzero radical on reduction.

In the Siegel subgroup of $\mathrm{Sp}_8(2)$ let $B$ run over the
additive group of symmetric $4\times4$ matrices over $\mathbb{F}_2$,
and take $P$ generated by the two rotations of order $3$ on
complementary planes in $\mathrm{GL}_4(2)$. The symplectic ranks
are $4,4,8,8$, as required. For each linear form $\ell$ on the
matrix group let $P_\ell$ stabilise $\ell$ under the action
$B\mapsto uBu^{\mathrm{t}}$. For $u\in P_\ell$ the trace on
the $\ell$-eigenspace is
\[
                 2^{-10}\sum_B(-1)^{\ell(B)}\chi(Bu),
\]
where $\chi$ has degree $833$. Here are the nonzero eigenspaces
up to $P$, with repetitions in the trace column indicated by
exponents.
\[
\begin{array}{c|c|c|c}
 |P:P_\ell|&\dim&\text{traces on }P_\ell-\{1\}&
                  \text{number of orbits}\\\hline
 1&1&1^8&1\\
 1&3&0^6,3^2&2\\
 1&7&1^4,4^4&1\\
 3&1&1^2&8\\
 3&2&2^2&2\\
 3&3&0^2&2\\
 9&1,2,3&\varnothing&40,18,3
\end{array}
\]
To evaluate the sum, the square of $Bu$ is conjugate to $u^2$
by coprime conjugacy of complements. Its cube corresponds to
$B+uBu^{\mathrm{t}}+u^2B(u^2)^{\mathrm{t}}$. For ranks and types
$0,1,2_{\mathrm{alt}},2_{\mathrm{nonalt}},3,4_{\mathrm{alt}},4_{\mathrm{nonalt}}$
the classes of this cube in \texttt{S8(2)} are respectively
$1A,2A,2B,2C,2E,2D,2F$. Indeed the image of an involution
minus the identity is totally isotropic, and the induced
isomorphism from the dual of the image onto the image gives the
nonsingular symmetric form there. Counting these subspaces and
forms gives centraliser orders $185794560,8847360,2949120,147456,
737280,49152$ for the six nonidentity classes. The classes with
the specified square and cube have the same value of $\chi$
by the fusion to \texttt{F4(2)}.

The sign eigenspaces are orthogonal summands of the lattice.
Those of rank $3$ with trace $0$ at some element have cyclic
image of order $3$. This image stays nontrivial modulo $3$
since $(1+3^a X)^3\equiv 1+3^{a+1}X\pmod {3^{a+2}}$
for $a\ge1$ and any integral matrix $X$. An isometry of order
$3$ in a nonsingular ternary space in characteristic $3$ has
one Jordan block. Indeed if $N=g-1$ had rank $1$ then $N^2=0$
and $N^*=-N$, giving an alternating form of rank $1$. Thus these
reductions are permutation modules. The eigenspace of rank $7$
is for $\ell=0$. It is the deleted permutation representation
of $\mathrm{GL}_4(2)\simeq\mathfrak{A}_8$, the only nontrivial
ordinary irreducible of degree at most $7$. It has simple
reduction, and $P$ fixes a letter, so the differences with that
letter give a permutation basis. On the other eigenspaces the
stabilisers act trivially. Inducing from the stabilisers therefore
gives a permutation module on $P$. These bases lift integrally
as well, by lifting a cyclic generator in the regular case and
using uniqueness of the lattice up to homothety for the simple
reduction in rank $7$.

\emph{The equivalence for block $17$.}
Mackey's formula now gives permutation lattices on $D$ for
the inductions of $96,97,98$ from $2.F_4(2)$ and of the character
of degree $833$ with nontrivial central character from
$C_2\times F_4(2)$. Their projections to $17$ are $3$-permutation
lattices by relative $D$-projectivity. By restriction and scalar
products their ordinary characters are respectively
\[
 \chi_{135},\qquad 2\chi_{135}+\chi_{146},\qquad
 \chi_{144},\qquad\chi_{144}+\chi_{160}.
\]
Thus $U,V$ have trivial source and vertex $D$, since both
degrees have $3$-part $3^7$. Their simple images in
$k[D\rtimes D_8]$ are linear and differ by the determinant.
Indeed let $M$ be the $9\times5$ matrix of the restrictions
in the basis above, in order of increasing character index.
The $(135,144)$ entry of $(M^{\mathrm{t}}M)^{-1}$ is $2/9$.
By~\eqref{eq:stablecartan} this pairing modulo $\mathbb{Z}$
is preserved by stable equivalences of Morita type.
On the normaliser side the pairing is
\[
       \frac18\sum_{g\in D_8}
        \frac{\overline{\chi(g)}\psi(g)}{|\Cent_D(g)|}
\]
on characters $\chi,\psi$, since the Cartan transformation is
multiplication by the permutation character on $D$. For a linear
character and the character of degree $2$ the value is $-2/9$.
For distinct linear characters it is $2/9$ if their quotient is
the determinant and $-1/9$ otherwise. Twisting by a linear
character, one may take the two images to be $1$ and the determinant.

The second induction above has factors $3U+W$ in the block and
endomorphism dimension at least $5$ by reduction of integral
endomorphisms. Its unique indecomposable summand containing $W$
is self-dual. Indeed character $97$ of $2.F_4(2)$ is real,
and its reduction is simple. Thus both the induction and the
summand cut out by this self-dual block are self-dual.
Every direct summand in the block lifts. Indeed the endomorphism
algebra of a permutation lattice maps onto that of its reduction
by the orbit basis. The same holds for the corner corresponding
to the block summand, and idempotents lift over the complete
valuation ring. The summand containing $W$ cannot be $W$,
since a lift of a simple module is irreducible and no ordinary irreducible
lifts $W$. Its head and socle consist of copies of $U$, of the
same multiplicity by duality, hence are simple. If it were the
whole module its endomorphism dimension would be at most $3$
by mapping from the projective cover of $U$. Thus $U$ splits
off and the remaining summand has layers $U,W,U$ and lift
$\chi_{135}+\chi_{146}$. The last induction in the block is
indecomposable since $\chi_{160}(3B)=-6804$ excludes a $3$-permutation
lattice with that character. Its factors are $(2+y)V+X$ and it is
self-dual. Again the head and socle must both be $V$. The two
indecomposable modules have vertices of type $3A$, since the
traces on $3A$ are positive and those on $3B$ vanish.

Choose an isomorphism from $D$ to the subgroup of $\mathfrak{S}_6$
generated by two disjoint $3$-cycles taking the $3A$-lines to
the coordinate lines. The stabiliser of this pair of lines in
$\mathrm{GL}_2(3)$ is the signed permutation group, so this
also gives the required action of $D_8$. The determinant is
the restriction of the sign. Restriction to the normaliser
and induction back give inverse stable equivalences of Morita
type on the principal blocks. Indeed each nonidentity element
of $D$ lies in a unique Sylow $3$-subgroup, by the centralisers
of a single and of a double $3$-cycle. Thus the intersections
of distinct conjugates of the normaliser have order prime to
$3$. Mackey decomposition gives one composite, and the other
uses the splitting of the coset permutation module into the
trivial module and a projective, as is seen on restriction to $D$.

In the normaliser the image of each of the two summands is
determined by the orbit of its vertex and its quotient $1$ or sign.
Indeed for a coordinate line $Q$, its normaliser modulo $Q$
is $\mathfrak{S}_3\times C_2$. A trivial source module
with vertex $Q$ is obtained by inducing the inflation of a
projective indecomposable of this quotient. Its restriction to
$D$ is the sum of the two nonisomorphic transitive modules for
the two lines, interchanged by the normaliser of $D$, so it is
indecomposable. Reciprocity specifies the projective cover from
the given one-dimensional quotient. The images are thus the restriction
of the permutation module on $6$ letters and its sign twist.

Under the composite stable equivalence the socle inclusions and
the maps to the simple heads correspond to the constant inclusions
and the augmentations, with the appropriate sign twist. Indeed
each such map is nonzero modulo projectives and unique up to
scalar. Taking the quotient by the socle and then the kernel
of the induced map to the head gives the corresponding hearts by the
two triangles. The induced map to the head is still nonzero modulo
projectives since otherwise the original one would factor through
a projective. On the permutation module modulo the constants
the space of maps to the trivial module has dimension $1$,
since all maps from the permutation module to the trivial module
are multiples of the augmentation and this vanishes on the
constants. The same holds after twisting by the sign. Thus
the second triangle uses the required map up to a scalar.
The deleted permutation module is simple since
subtracting a transposition from a vector with unequal entries
produces a nonzero multiple of a difference of basis vectors.
It differs from its sign twist by the value at a transposition.
Consequently $y=0$. Otherwise the second heart, self-dual with
two distinct self-dual factors $V,X$, would be their direct sum,
contradicting stable indecomposability. Thus the four simple
modules $U,V,W,X$ correspond to the trivial module, the sign,
the deleted permutation module and its sign twist.

The head and socle of the projective-free image of $Y$ are
supported at the remaining vertex of the quiver, since maps to
or from a simple module of a projective-free module are detected
in the stable category. For the corresponding primitive idempotent
$e$ the corner is $k[t]/(t^3)$ by symmetry and the Cartan entry $3$.
Indeed a local algebra of dimension $3$ whose radical has square $0$
would have socle dimension at least $2$.

For the principal block of $\mathfrak{S}_6$ the degrees of the
simples and the Cartan matrix, from the decomposition matrix at
$3$ in the GAP Character Table Library~\cite{CTblLib}, are
\[
 (1,1,6,4,4),\qquad
 \begin{pmatrix}
 4&1&1&2&2\\
 1&4&1&2&2\\
 1&1&3&2&2\\
 2&2&2&4&1\\
 2&2&2&1&4
 \end{pmatrix}.
\]
Here $e$ corresponds to the simple module of dimension $6$. If the head
and socle of a module are supported on $e$, the natural map from
induction of its $e$-part to coinduction of that part factors through
the module by a surjection followed by an injection. Its image
therefore recovers the module and the construction commutes with direct
sums. Hence for an indecomposable the $e$-part is indecomposable.
The free module of rank $1$ gives the projective cover, by symmetry.
Thus for the image of $Y$ the length $s$ of this part is $1$ or $2$.

Remove the projective bimodule summands of the composite equivalence
and its adjoint. Both functors now take simples to indecomposables by
Linckelmann~\cite[Theorem~2.1]{hfLinck}.
For their matrices $F,G'$ on composition factors, with images in
columns, adjunction gives $F C_{17}=C_{\mathfrak{S}_6}(G')^{\mathrm{t}}$,
since the matrix on projectives is the transpose of the adjoint
matrix on simples. At the simple module of dimension $6$ and $U$ this gives
\[
                          s(1+3i)=1+3j,
\]
where $j$ is the multiplicity of $U$ in the adjoint image of the
simple module of dimension $6$. Thus $s=1$, giving the simple module.
Linckelmann's theorem~\cite[Theorem~2.1(iii)]{hfLinck} gives a Morita equivalence. The theorem of
Chuang and Rouquier~\cite[Theorem~7.6]{ar0407205}, applied to the principal block of $\mathfrak{S}_6$ and
extended to $k$, now gives the derived equivalence with the Brauer
correspondent.

\emph{Simple modules in block $18$.}
Write $a,b,c,d$ for the restrictions of $145,164,186,187$ to
the regular classes. They are independent, the first two real
and the last two conjugate. The other two characters, $165,201$, give
$b,a+b+c+d$, again giving an integral basis. Duality on this
basis has trace $2$, hence fixes two simples and interchanges the
other two. The multiplicities of the fixed simples in $a,b$ form
an invertible matrix modulo $2$. Indeed the determinant modulo $2$ is the determinant on the
fixed simples times the square of the sum of the multiplicities of the
interchanged simples in $c$. The scalar products of $F_{91}$ with
$a,b,c,d$ are $0,0,2,2$. By positivity $F_{91}$ annihilates both
fixed simples. Neither $a$ nor $b$ involves an exchanged simple,
since otherwise it would involve both. Unimodularity now shows
that the matrix on the fixed simples in $a,b$ has determinant $\pm1$ and that
$c,d$ each involve just one of the exchanged simples, once.

The projective character $\chi_{103}\chi_{127}$, where $\chi_{103}$
has defect $0$, has scalar products $0,10,42,42$ with the four
restrictions. Hence $a$ is a simple $A$, and $b=nA+B$ with $B$ the other
fixed simple. Since the scalar products with $F_{93}$ are
$3,4,2,2$, $0\le n\le1$. For the remaining two simples
$X',Y'$ the Cartan submatrix is
$\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$,
by the six restrictions above.

Let $H$ be the subgroup with table \texttt{F4(2)M2} in the
$F_4(2)$ factor of $C_2\times F_4(2)$. Taking fixed dimensions
on $H$ gives $1,1,0,0,0,0$ on characters $145,164,165,186,187,201$.
Thus the summand of $k[G/H]$ in the block lifts to
$\chi_{145}+\chi_{164}$. It is indecomposable since
$\chi_{164}(3B)=-4131$. It is self-dual, so the factor $B$,
of multiplicity $1$, is neither in its head nor in its socle.
Consequently $n=1$ and the layers are $A,B,A$. Its vertex has
order $3$. Indeed the trace on $3B$ is $2916$, excluding
projectivity, and its dimension $14291012736$ has $3$-part $3^8$.
For a trivial source module with vertex $D$ in this block the
dimension has $3$-part $3^7$. Its Green correspondent comes from
a linear character of $C_4$ and the degree-$27$ module of $K$,
so induction from $\Norm_G(D,e_D)$ to $G$ gives this $3$-part.
All the other summands of the induction have smaller vertices,
so have dimensions divisible by $3^8$.

The next claim is that $A$ has trivial source. Take the simple module of
degree $352$ of $2.\mathrm{Fi}_{22}{:}2$ in characteristic $3$.
The two ordinary characters $113,114$ lifting it restrict to $66$ of
$2.\mathrm{Fi}_{22}$. By Clifford theory and the decomposition
matrix the restriction is a sum of simples $28,29$ of dimension
$176$. Inducing $28$ to $G$ and projecting to $18$ gives $A$.
Indeed the decomposition matrix of $2.\mathrm{Fi}_{22}$ shows that
$28$ is the reduction of the virtual character
\[
 \chi_{66}-\chi_{68}+\chi_{73}+\chi_{76}-\chi_{85}
        -\chi_{87}+\chi_{99}+\chi_{106}-\chi_{108}.
\]
Its scalar products against the restrictions of the six characters
above are $3,-1,3,2,2,-2$. Substitution of the regular restrictions
gives $a$, since induction on regular classes uses only regular
elements.

The four classes $3A,3B,3C,3D$ of $2.\mathrm{Fi}_{22}$ fuse to
$3A,3C,3B,3C$. Thus intersections with conjugates of $D$ can
contain only elements of type $3C$ besides the identity. Use the
standard generators $u,v$ in the \emph{Atlas of Group Representations}
in the actions of degrees
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/permrep/F22d2G1-p3510B0}{$3510$}
and \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/matrep/2F22d2G1-f3r352B0}{$352$}
of $\mathrm{Fi}_{22}{:}2$ and its double cover, respectively. Take
\[
           x=(uv^8uv^{16}uv^7)^8,\qquad
           z=(v^2uv^2uv^{10}uv^9)^8 .
\]
On the letters, only $3C$ has $36$ fixed points among the
classes of elements of order $3$. The commuting elements $x,z$ generate a
group $P$ of order $9$ with all eight nonidentity elements of
this type. To enumerate such subgroups containing $x$, take a
Sylow $3$-subgroup of its centraliser of order $279936$. This
Sylow subgroup has order $2187$ and $171$ conjugacy classes.
For each representative $y$ of order $3$ outside $\langle x\rangle$
for which $y,xy,x^2y$ each fix $36$ letters, form
$\langle x,y\rangle$. Under conjugation by the centraliser this
gives one orbit. The enumeration suffices since $x$ is central
there. Conjugacy in the extension suffices as the module extends.
The same words on the matrices commute and have order $3$, giving
the unique odd-order lifts. On the module of degree $352$ the
pairing used for $2.F_4(2)$ has ranks $4,2,2,2,2,36$ in the same
order of subgroups. Since $4+4\cdot2\cdot3+36\cdot9=352$, the
restriction to $P$ is a permutation module. The case of subgroups of order $3$
follows by restriction to a line. Mackey's formula and relative
$D$-projectivity as before show that $A$ has trivial source,
and the $3$-part $3^7$ of its dimension gives vertex $D$.

\emph{The Green correspondence for block $18$.}
Index the linear characters $L_i$ of $C_4$ by the powers of a
faithful one, modulo $4$. The equivalence can be chosen to commute
with duality. Indeed the Green bimodule is self-dual as a group
module by uniqueness, since the block is self-dual. In the tensor
product over $G$ the norm from coinvariants to invariants is an
isomorphism, by projectivity on the $G$-side. This gives commutation
with duality. The character of degree $27$ of $K$ is real, so $e_D$
is self-dual. The multiplicity space for its extension sends the
Green correspondent of $A$ to a linear character. Twist the
extension by that character, so that taking the multiplicity space
now sends it to $L_0$. The extension is then self-dual, since it is the
$e_D$-part of the self-dual Green correspondent of $A$.

The image without projective summands of the module with layers
$A,B,A$ is induced from the stabiliser of a line, by inflating
a projective indecomposable for $C_3\rtimes C_2$ as in block $17$.
Since it has quotient $L_0$, the projective indecomposable
for $C_3\rtimes C_2$ must cover the trivial module. The successive radical layers are
$L_0+L_2,L_1+L_3,L_0+L_2$ by induction from $C_2$ to $C_4$,
since the radical is generated by the augmentation ideal of $kD$.
Taking the kernel of the map to $L_0$ and then dividing by the
socle copy of $L_0$ gives the image of $B$ by the two triangles
as above. In fact the map onto $L_0$ and the inclusion
of $L_0$ into its kernel are unique up to scalars by the
descriptions of the head and socle. Neither map factors through a projective,
since the induced module and the kernel have dimensions $6$ and
$5$, respectively, and so have no projective summands. The image of $B$ has layers $L_2,L_1+L_3,L_2$. Indeed on restriction
to $D$ the two transitive modules are for distinct lines.
A generator of the $L_2$ in the head projects nontrivially to
both heads, and the augmentation ideal generates both middle
factors from it since the two kernels in $D$ are distinct.
The same argument on the dual gives the socle assertion.

The inverse images of $L_1,L_3$ without projective summands are
nonisomorphic dual modules. Their heads and socles involve only
$X',Y'$, by the vanishing of stable homomorphisms to and from the images
of $A,B$. Take the corner for a sum of primitive idempotents,
one for each of $X',Y'$. Its two off-diagonal spaces are
one-dimensional and pair perfectly under the symmetrising form.
The products in both orders therefore span the two diagonal
radicals and are in the socle. The two arrows thus give a cyclic
Nakayama algebra with projectives of length $3$. As for block $17$,
the modules are recovered from their restrictions to the corner
by taking the image of the map from induction to coinduction.
Duality interchanges induction and coinduction and exchanges
the two simples of the corner, so both indecomposables of length
$2$ give self-dual modules. Length $3$ gives projectives.
Consequently the inverse images are simple.

Now construct an invariant equivalence for block~$18$. Denote the module of dimension $4$ by $V$ and set $U=\ker(P_2\twoheadrightarrow V)$ where $P_2$ covers $L_2$. The images of the simple modules in the singularity category are represented by
\[
                     L_0,\quad L_1,\quad L_3,\quad U[1].
\]
Indeed $C_4$ acts on $D$ with one fixed point and two regular
orbits. Thus $[P_2:L_2]=3$ and $[U:L_2]=1$. The socle of $U$
is $L_2$, since it is a nonzero submodule of $P_2$ with this
simple socle. The inclusion $\End(U)\subseteq\Hom(U,P_2)$
therefore gives $\dim\End(U)=1$. For $i\ne2$,
$\Hom(L_i,U)=0$ and $\operatorname{Ext}^1(L_i,U)=0$ by the
cover sequence and the socle of $V$. These equalities give
the Hom conditions for a simple-minded collection. Since
$U/\operatorname{soc}(U)$ has only $L_0,L_1,L_3$ as composition
factors, the subcategory generated by the four objects
contains $L_2$ as well.

The Green bimodule with vertex $\Delta D$ is invariant by
uniqueness of the Green correspondent. Conjugating the involution
at the normaliser by the local Morita equivalence gives a Morita
autoequivalence of $k[D\rtimes C_4]$. This algebra is basic, so
the autoequivalence fixes the regular module up to isomorphism
and comes from an algebra automorphism. It permutes all four images in the stable category
and preserves simplicity and absence of projective summands. Thus
it permutes $L_0,L_1,L_3$ and fixes the isomorphism class of $V$.
An isomorphism on $V$
lifts to its projective cover, and restricting the lift to
the kernel gives the isomorphism on $U$. By
Lemma~\ref{spthree:kernel}, applied to the opposite algebras for left modules, the two-sided tilting complex is invariant.

\item For block $78$ take the bimodule $M^\vee$ of
Appendix~\ref{app:coverb}. Both the differential and the
embedding in the injective module there commute with the
action of $\mathcal{D}\le J\times N^+$. In particular the
transposition in the $\mathfrak{S}_3$ factor of $N^+$ gives
the simultaneous outer action on the two blocks.
Appendix~\ref{app:covera} gives the ten pairs of simple
modules omitted in successive restrictions. The modules
in each pair correspond in both directions. The shifts
and mutations preserve the action. At the last restriction,
the common summand of the two modules obtained from the new
projectives over $9,12$ gives $S_2\mapsto S_8$. The restriction
of the projective over $7$ then gives $S_7\mapsto S_2$,
and those over $10,11$ give the two remaining simples.

Appendix~\ref{app:coverc} now gives the invariant two-sided
lift. In particular one can remove projective bimodule
summands equivariantly. After this removal the last stable
equivalence is a Morita equivalence by Hu and Xi~\cite[Proposition~3.3]{ar14127301}.
To reverse a restriction, let $F$ be the given lift on
the corners. The two completions in the proof of
\cite[Proposition~4.5]{ar14127301} are invariant under the
involution. Up to Morita equivalence they induce $[m]F$
and $[-m]$ on the corners for some $m<0$. One can thus
apply \cite[Proposition~3.5]{ar14127301} at each step.

\item For block $79$ use the last theorem of Appendix~\ref{app:coverd}.
The calculation of projective characters in Section~\ref{bf:sec}
gives the two possible lists of characters of projective covers
for $79$ before any use of the stable equivalence with block $8$
of the Baby Monster. To exclude $a=1$, Appendix~\ref{app:coverd}
uses the common order on the first fifteen projectives and the
assertions on images of modules proved for both lists. Thus the
calculations there for $a=0$ use the actual Cartan matrices.

The stable equivalence is projection onto block $107$ followed
by the stable equivalence with block $8$. After fifteen pairs of
simple modules have been omitted, both basic algebras are isomorphic
to $k[t]/(t^2)$. Its only nonprojective indecomposable module is
simple. Hence the last stable equivalence lifts to a Morita
equivalence. Reversing the restrictions by Hu and
Xi~\cite[Theorem~1.2]{ar14127301} lifts the specified stable
equivalence between the original blocks to a derived equivalence.

Apply Proposition~\ref{bf:main}\textup{(iii)} to block $8$ of the Baby Monster.
As proved in Appendix~\ref{app:coverd}, the normaliser
block corresponding to $107$ is $k[D\rtimes 4.\mathfrak{S}_4]$,
and the one corresponding to block $8$ is a matrix algebra of
size $5$ over this algebra. Projection onto the first of these
blocks induces an isomorphism from the normaliser block for
$79$. Composition gives the required two-sided complex for
$R$ and $S$.

\item For $257$ use the theorem of Appendix~\ref{app:covere}.
The two undetermined decomposition numbers are $0$.
For the basic algebra of dimension $178$, take the tilting
complex of right modules which keeps $P_5$ in degree $0$.
Its endomorphism algebra is the basic algebra of dimension $171$
of the principal block of $\mathrm{GO}_8^+(2)$.
The appendix applies Proposition~\ref{dnew:top} with
$e=m=2$, $t=0$ to $\Omega_8^+(2)$ and its extension of
index $2$. The resulting local algebra is
$k[D\rtimes(C_4\wr C_2)]$, with independent powers on the
two coordinates and their interchange. The Brauer correspondent
of $257$ is the matrix algebra of size $3$ over this algebra.

\item At $7$ use Appendices~\ref{app:coverf}--\ref{app:coverh}.
The tilting complexes and the comparison of the multiplication
tables give a standard derived equivalence between the basic
algebra of block $73$ of
dimension $296$ and that of dimension $287$ of the faithful
block $58$ of $2.F_4(2)$. For $231$, seven mutations on the
basic algebra of dimension $280$ and one on that of $58$ give
isomorphic algebras of dimension $292$. In both cases these
appendices give the Brauer correspondent as
$k[D\rtimes(C_3\times\mathrm{SL}_2(3))]$ with the action on $D$
occurring for $58$. It is therefore possible to compose with the equivalence
of Section~\ref{ff:seven}.
\end{enumerate}
Applying the outer automorphism of $6.L$ to the equivalences for $257$ and $231$ gives those for $258$ and $232$. Corollary~\ref{cor:cyclic} now applies to each of the nine blocks. This proves the proposition.
\end{proof}

\section{Groups of type \texorpdfstring{$\mathsf{E}_8$}{E8}}\label{ee:sec}\label{gr:16}

Let $\mathbf{G}$ be simple of type $\mathsf{E}_8$ and let $G=\mathbf{G}^{F_q}$,
where $q=r^f$ is a power of the prime $r$. The simply connected and
adjoint forms coincide. There is no exceptional multiplier by the \emph{Atlas of Finite Groups}~\cite[Table~5]{Atlas85}. The outer
automorphisms are generated by the field automorphism $F_r$,
by Steinberg~\cite[3.2--3.6]{Stein60}.

Take $b,D,b'$ as in~\eqref{eq:sector}. In defining characteristic the
positive defect blocks have full defect by Humphreys~\cite[\S8.5]{Humphreys}. A
Sylow $r$-subgroup contains the positive root groups for a subsystem
of type $\mathsf{A}_2$, so is nonabelian even for $r=2$. Take $p\ne r$ and, by
Proposition~\ref{prop:cyclicdef}, $D$ noncyclic. For odd $p$ set
\[
                 d=\operatorname{ord}_p(q),\qquad m=(q^d-1)_p.
\]
To express elements of a torus in lattice coordinates choose compatible roots of unity of orders prime to $r$ in $\overline{\mathbb{F}}_r$.
Take a representative of a generator of the Hall $p'$-subgroup $\Omega$ of
$\Out(G)_b$ in the form $\operatorname{Int}(g)F_r^j$, stabilising a
maximal pair $(D,c)$ of $b$. Such a representative exists by conjugacy
of maximal pairs. Changing the representative amounts to conjugating both block algebras by the same element of $\Norm_G(D)$. By Corollary~\ref{cor:cyclic} it suffices to prove that the chosen representative fixes the isomorphism class of the two-sided complex in the derived category. The field automorphisms act on the groups and extend $k$-linearly to the group algebras. Constructions over
$\overline{\mathbb{F}}_p$ extend to $k$, since the block centres have
split residue fields and the two tensor identities extend by flatness.

Write $C=\Cent_G(D)$, $I=\Norm_G(D,c)$ and $E=I/C$. Thus $E$ is a
faithful $p'$-group of automorphisms of $D$.

\subsection{The series and the split cases}\label{gr:16.1}

Let $s$ be a semisimple $p'$-element of the dual group such that $b$ lies in the series of $s$. Its algebraic centraliser $\mathbf{H}^*$ is connected by Steinberg's theorem~\cite[Theorem~2.2.14]{GM20}. Suppose that $\mathbf{S}=\Zent^\circ(\mathbf{H}^*)\ne1$. Then $\Cent_{\mathbf{G}^*}(\mathbf{S})$ is a proper rational Levi subgroup. It is the smallest Levi subgroup containing $\mathbf{H}^*$, since the connected centre of every such subgroup lies in $\mathbf{S}$. An automorphism stabilising the rational class of $s$ can be composed with an inner automorphism to fix $s$, and then preserves $\Cent_{\mathbf{G}^*}(\mathbf{S})$. Moreover, if an element of the normaliser stabilises the class of $s$ in this Levi subgroup, multiplication by an element of the latter gives an element of $\mathbf{H}^*$. Thus the original element already belongs to the Levi subgroup.

Write $\mathbf{L}$ for the dual Levi subgroup and
$L=\mathbf{L}^{F_q}$. For an extension $A$ as in~\eqref{eq:brauercompat}
let $H$ be the stabiliser of $\mathbf{L}$ and the series of $s$
in $L$. Since $A$ fixes $b$, it preserves the class of $s$.
The preceding argument gives $A=GH$ and $G\cap H=L$.
The lifts are products of inner and field automorphisms.
Lemma~\ref{dnew:angle}\textup{(ii)} gives an $H$-invariant
block $b_L$ of $kL$ and a splendid Rickard complex for $b,b_L$
invariant up to homotopy under simultaneous conjugation by $H$.
As in the proof of Proposition~\ref{jm:levi}, the Brauer
construction on the two tensor identities gives a common defect
group, which may be taken to be $D$ after conjugacy.
Since $H/L\simeq A/G$, Lemma~\ref{dnew:square} reduces the
assertion to the graded derived equivalence compatible with
the Brauer map for $b_L$ and $H$.

It therefore suffices to suppose that $s$ is isolated. The nonidentity cases
are as follows, omitting $t$ divisible by $p$ or $r$.
\[
\begin{array}{c|ccccc}
 t=|s|&2&3&4&5&6\\ \hline
 \mathbf{H}^*&\mathsf{E}_7\mathsf{A}_1,\ \mathsf{D}_8&\mathsf{E}_6\mathsf{A}_2,\ \mathsf{A}_8&\mathsf{D}_5\mathsf{A}_3,\ \mathsf{A}_7\mathsf{A}_1&\mathsf{A}_4^2&\mathsf{A}_5\mathsf{A}_2\mathsf{A}_1
\end{array}
\]
These are obtained by deleting a node of coefficient $t$ in the
extended diagram, by Bonnaf\'e~\cite[Corollary~4.3 and Theorem~5.1]{ar0402276}. Prime-to-$t$ powers of the same
element have the same centraliser, hence the same geometric class
by this list, and the rational class is unique by Lang's theorem.

For $p=2$ none of the blocks in the series for these elements
$s$, including $s=1$, has a noncyclic abelian defect group. The results needed here are due to
Kessar--Malle~\cite[Propositions~6.4 and~8.3, Table~10]{KM} and
Eaton--Kessar--K\"ulshammer--Sambale~\cite[Lemma~5.2]{ar13055778}.
For $p=3,5$ use the subpairs of
Kessar--Malle~\cite[Theorem~1.2, \S\S6 and~8, in particular
Tables~6--7 and Propositions~6.5--6.11]{KM}, with the corrections
in~\cite[\S\S6.2--6.3, Theorem~6.5 and Proposition~6.9]{KM25}.
For $p=5$ include the elements of order $6$ in Tables~5--6 of the latter paper. For the moment suppose that $d=1$. For $p=3$ and $s\ne1$ the cases with abelian defect groups are precisely $5,11,13,14,15,16,17$ of Table~6 of~\cite{KM} whenever the corresponding centraliser occurs. The correction to Table~6 places the
unnumbered $\mathsf{E}_6$ series for $\mathsf{E}_7\mathsf{A}_1$ in the first block for that
centraliser. It does not change the list of abelian defect groups. For $p=5$ omit cases $1,3,7,10,13,16$ of Table~7 of~\cite{KM} and case~$1$ of Table~5 of~\cite{KM25}. For $s=1$ the nontrivial abelian defect groups are cyclic if $p=3$. If $p=5$, the blocks in this series with nontrivial abelian defect groups of less than full defect have Levi subgroups of derived type $\mathsf{D}_4,\mathsf{E}_6,\mathsf{E}_7$.
For good primes the subpair statements for $s=1$ follow from
Cabanes--Enguehard~\cite[Theorem~22.9 and Lemma~22.18]{CE04}.
For $p\ge7$, $d=1$ and arbitrary isolated $s$ use Cabanes--Enguehard~\cite[Theorems~4.1 and~4.2]{CE99}. Take the corresponding cuspidal pair
$(\mathbf{L},\lambda)$ with $s\in\mathbf{L}^*$.
Write $\mathbf{J}^*=\Cent_{\mathbf{L}^*}(s)$. It is the
centraliser in $\mathbf{H}^*$ of the split centre of $\mathbf{L}^*$.
In particular it is a Levi complement of a rational parabolic
subgroup of $\mathbf{H}^*$. By condition (J1) in that paper the
maximal split subtorus of $\Zent^\circ(\mathbf{J}^*)$ is
$\Zent(\mathbf{L}^*)$.

For $s\ne1$ the diagram automorphism group of each root system
in the list has order prime to $p$, including the permutations
of isomorphic factors. The same holds for $s=1$. In a rational
Borel subgroup and maximal torus of $\mathbf{H}^*$ adapted to the
parabolic, the normalised Frobenius on the root lattice is a
diagram automorphism. Thus on the rational cocharacters of the
centre of $\mathbf{J}^*$ it has order prime to $p$, since
$\mathbf{H}^*$ is semisimple. The component group of this centre
has order prime to $p$ as well, since it is a quotient of the
centre of $\mathbf{H}^*$, whose order divides $|s|$ by the index
of the root lattice obtained by deleting the node.
As $q\equiv1\bmod p$, only the fixed subspace of the normalised
Frobenius contributes to the rational $p$-part. This follows by
averaging over the cyclic group on the cocharacters over
$\mathbb{Z}_p$. Consequently
\[
                 \Zent(\mathbf{J}^*)^F_p=\Zent(\mathbf{L}^*)^F_p .
\]
The centraliser of $\Zent(\mathbf{L})^F_p$ in $\mathbf{G}$ is
$\mathbf{L}$. Indeed a root outside the standard Levi subsystem
has a nonzero coefficient at an omitted node, of absolute value
at most $6$, so does not vanish on the $p$-torsion of the centre.
A Weyl element fixing that torsion normalises the Levi subgroup
and acts trivially on its central lattice modulo $p$, hence
trivially on the lattice. Indeed for $p$ odd the kernel of reduction
on $\mathrm{GL}_n(\mathbb{Z}_p)$ has no nonidentity element of finite order,
since $(1+p^a X)^p\equiv1+p^{a+1}X\bmod p^{a+2}$ for $a\ge1$ and the
kernel is a pro-$p$ group. The same holds in the dual group.

Thus the groups $\mathbf{M},\mathbf{K}$ of
Cabanes--Enguehard~\cite[Definition~4.3]{CE99} are both $\mathbf{L}$.
By~\cite[Lemmas~4.7 and~4.13]{CE99} there is a self-centralising
Brauer pair with subgroup $\Zent(\mathbf{L})^F_p$ and canonical
character $\lambda$.
A self-centralising pair in a block of abelian defect is maximal,
since in a maximal pair above it the defect group centralises
this subgroup and is therefore a defect group of its centraliser block.

\paragraph{Brauer pairs at the bad primes.}
Particular attention is needed in the case $q\equiv-1\pmod p$, since Proposition~6.10 of~\cite{KM} does not list $q\equiv-1\pmod5$. For $p=3,5$ let $(\mathbf{L},\lambda)$ be one of the pairs under consideration. Set $D_0=\Zent(\mathbf{L})^F_p$ and let $e$ be the block of $\lambda$.
It remains to verify the inclusion
\[
                   (1,b)\le (D_0,e).
\]
Here the block parametrisation and the $d$-Harish-Chandra
theory are those of Kessar--Malle~\cite[Theorems~1.2 and~1.4,
the introductions to \S\S6.2 and~6.3, Proposition~6.11 for
$q=2$, and the paragraph preceding Proposition~8.3 for the
unipotent series]{KM}, with the corrections cited above.
For the additional cases of order $6$ the inclusion is explicit
in the proof of Kessar--Malle~\cite[Theorem~6.5]{KM25}.

For the other cases it suffices by
Kessar--Malle~\cite[Propositions~2.12, 2.13 and~2.15]{KM} to have
$\Cent_{\mathbf{G}}^{\circ}(D_0)=\mathbf{L}$ and generators of
$D_0$ for which the successive connected centralisers are
$d$-split Levi subgroups. Indeed the $d$-Harish-Chandra theory gives
the first condition of Proposition~2.12 along this chain,
and the last connected centraliser gives the second.
At $d=1,4$ use their Lemmas~6.6 and~6.9. The proper Levi types
in the unipotent cases of noncyclic abelian defect occur there as well. In
particular for $d=4$ the Levi subgroup of type $\mathsf{D}_4$ with trivial diagram action
and characteristic polynomial on the connected centre $\Phi_4^2$ is the type in case~$26$.
There is only one such class. The standard $\mathsf{D}_4$ is unique
in the diagram, and its pointwise Weyl stabiliser is the Weyl
group of the perpendicular $\mathsf{D}_4$, by the stabiliser theorem
applied to a generic vector in the span of the roots of the first $\mathsf{D}_4$. In the
second $\mathsf{D}_4$ the element has square $-1$, hence consists of
two negative $2$-cycles. Their signed permutation class stays
one class under even sign changes since one of the two cycles
centralises the product and has odd sign change.

For $d=2$ consider the split case corresponding by Ennola duality. By Dirichlet's theorem choose a prime $q_0>2$ with $q_0\equiv-q$ modulo $p^{1+v_p(q+1)}|s|$. This residue is prime to the modulus. The sign change gives the corresponding split case, including the congruence modulo $|s|$ which determines the rational form of the centraliser. In the coordinates given by the cocharacter lattice, the rational $p$-parts of the two centres coincide. Indeed for the standard Levi subgroup of type $\mathcal{I}$ the operator for $d=2$ is $-w_{\mathcal{I}}$, where $w_{\mathcal{I}}$ is the longest element of the Weyl group of the Levi subgroup. The element $w_{\mathcal{I}}$ fixes the connected centre pointwise and sends the simple system of the Levi subgroup to
its negative. Thus $-w_{\mathcal{I}}$ acts by $-1$ on the
central lattice. Use the generators from the split case in the same
order. At each stage the roots trivial on the generators
already used are unchanged. The connected centraliser has
the same Levi root system as in the split case and contains
$\mathbf{L}$. Its connected centre is therefore contained in
$\Zent(\mathbf{L})$, so its normalised Frobenius is $-1$.
It is the centraliser of this $\Phi_2$-torus, as required.
In particular the last connected centraliser is $\mathbf{L}$.
For $d=1,2$ the full centraliser at the last stage is
$\mathbf{L}$ as well, since a component fixes the central
cocharacter lattice modulo $p$, hence pointwise by the congruence
argument above, and the pointwise stabiliser is
the Levi Weyl group. Here every Levi subgroup has connected centre.
Indeed, after conjugation its simple roots form a subset of a basis
of the character lattice since $\mathbf{G}$ is adjoint.
For $d=4$ the equality
for the full centraliser is part of Kessar--Malle~\cite[Lemma~6.9]{KM}. This proves the inclusion. Since
$|D_0|$ is the defect group order in the abelian entries,
the pair is maximal.

\paragraph{The split case.}
For $d=1$ the pairs with abelian defect give a rational parabolic subgroup $\mathbf{L}\mathbf{U}$ with $L=\Cent_G(D)$. The block $c$ of $L$ has central defect group $D$ and cuspidal canonical character. The reduction of this character is the inflation of the simple module of a block of defect $0$ of $L/D$. For each proper parabolic subgroup of $L$ the average over its unipotent radical annihilates this module, since the average is an integral idempotent acting as $0$ in characteristic $0$. By exactness it annihilates $kLc$. Let $j$ be a primitive idempotent of $kLc$ and $a$ the average of $U=\mathbf{U}^{F_q}$.
Then $\Br_D(ja)=j$, since $\Cent_U(D)=1$ and $|U|\equiv1\bmod p$.
A summand $i$ of $bja$ in the fixed algebra with image $j$ is a
source idempotent. In the decomposition of $ja\,kG\,ja$ over parabolic double cosets, every term for a representative not normalising $\mathbf{L}$ vanishes. Indeed take a representative $x$ in the rational normaliser of a maximal split torus of $\mathbf{L}$. Then $\mathbf{L}\cap {}^x(\mathbf{L}\mathbf{U})$ is a proper parabolic subgroup of $\mathbf{L}$ with unipotent radical $\mathbf{L}\cap{}^x\mathbf{U}$, as is seen on the roots. The average over $L\cap{}^xU$ fixes $xa$ on the left and annihilates $kLc$.
For a representative $x$ normalising $\mathbf{L}$, the term is a
quotient of the space $j kL\,{}^xj$, by moving the two $L$-factors
past the averages and across $x$. It vanishes unless $c={}^xc$.
In this case $j$ and ${}^xj$ are conjugate in the block, since it
has one simple module, and $\dim j k L j=|D|$.
The surviving cosets lie in $I/L$ since $D$ is the defect group
of $c$. Two representatives in $I$ in the same $L$-coset give the same
parabolic double coset. Thus $\dim i kG i\le |D||E|$. Write $N=\Norm_G(D)$. The idempotent $j$ is primitive
also in $(kN)^D$. Indeed the kernel of $\Br_D$ on $(kN)^D$ is
spanned by sums of nontrivial $D$-orbits, which vanish under
$kN\to k[N/D]$, and the latter map has nilpotent kernel.
Thus $j$ is a source idempotent of the Brauer correspondent.
Similarly it is a source idempotent of $kIc$.
Orthogonality of the distinct conjugates of $c$ gives
$j kN j=j kI j$. The source algebra of the Brauer correspondent
embeds with this same dimension by Linckelmann~\cite[Theorems~6.14.1 and~6.15.1]{Linck}.
Indeed choose $f$ primitive in $(kGb)^I$ with $\Br_D(f)=c$.
Then $fc=f$, since $c$ commutes with $f$ and $fc$ has
nonzero Brauer image. The source idempotent $fj$ is conjugate to $i$ in the fixed
algebra since both have Brauer image $j$. Hence multiplication
by $f$ maps $j kI j$ isomorphically onto $fj kG fj$. The resulting
Morita bimodule is $kGf$ over $kIc$ on the right, since $j$ is
full in $kIc$ and multiplication induces an isomorphism
from its $j$-part onto $kGfj$. By~\cite[Proposition~6.7.4]{Linck} it is indecomposable of vertex
$\Delta D$. Inducing on the right to $\Norm_G(D)$ gives the Morita
equivalence for the orbit of $c$ and preserves this vertex. The result is
the Green correspondent, being a summand of $kG$ as a bimodule
over $G$ and $\Norm_G(D)$ by the orthogonality of the conjugates
of $c$. Uniqueness of the Green correspondent gives
simultaneous invariance for the original block.

\subsection{The proper Levi subgroups in the unipotent series}\label{gr:16.2}
Let $p\ge7$ and $d=3,4,6$. By Cabanes--Enguehard~\cite[Theorem~4.4(ii) and Lemma~4.5]{CE94},
the unipotent blocks correspond to $d$-cuspidal pairs $(\mathbf{L},\lambda)$,
and a Sylow $p$-subgroup of $\mathbf{J}^{F_q}$ for
$\mathbf{J}=\Cent_{\mathbf{G}}^{\circ}([\mathbf{L},\mathbf{L}])$ is a defect group.
For $\mathbf{L}$ a torus the defect is full, and for $\mathbf{L}=\mathbf{G}$ it is $0$.
For the remaining pairs see Brou\'e--Malle--Michel~\cite[pp.~54--55 and Table~1]{BMM93}.
The derived type is $\mathsf{D}_4$ in cases~44, 48--51 and~54, with triality for 44 and 54,
and $\mathsf{E}_6$ in cases~45--47 and~55--57. The connected centre $\mathbf{Z}=\Zent(\mathbf{L})$
has type $\Phi_d^2$ and $\Phi_d$, respectively.

In both cases $\mathbf{Z}$ is a maximal torus of $\mathbf{J}$.
Indeed a torus in $\mathbf{J}$ and a maximal torus of $[\mathbf{L},\mathbf{L}]$
commute and have finite intersection. Thus the rank of $\mathbf{J}$ is at most
$8-\operatorname{rank}[\mathbf{L},\mathbf{L}]=\dim\mathbf{Z}\le4$.
In particular $\mathbf{Z}$ is a maximal $\Phi_d$-torus of $\mathbf{J}$.
By the argument preceding Lemma~4.5 of~\cite{CE94},
$\Norm_{\mathbf{J}^{F_q}}(\mathbf{Z})$ contains a Sylow $p$-subgroup of $\mathbf{J}^{F_q}$.
The quotient of this normaliser by $\mathbf{Z}^{F_q}$ embeds in the Weyl group of $\mathbf{J}$,
whose order is prime to $p$ by the rank bound. Hence $D=\mathbf{Z}^{F_q}_p$
up to conjugacy. The primitive $d$-th roots of unity are distinct modulo $p$
and lift to $\mathbb{Z}_p$, so $D$ is $C_m^2$ for $\mathsf{D}_4$ and $C_m$ for $\mathsf{E}_6$.
In the noncyclic cases $\Cent_G(D)=L$ by Cabanes--Enguehard~\cite[Proposition~3.3(ii)]{CE94},
and the block of the maximal pair at $D$ contains the $d$-cuspidal character $\lambda$ of central defect.
At $p=5$, $d=4$, the same
description holds for $48$--$51$ by
Kessar--Malle~\cite[Proposition~8.3 and Table~10]{KM}, and these four pairs exhaust
the noncyclic abelian cases for $s=1$. For $d=2$ treat $s=1$ together with the other isolated elements.

\subsection{The regular tori of type \texorpdfstring{$\mathsf{E}_8$}{E8}}\label{ee:regular}\label{gr:16.3}

Write $W=W(\mathsf{E}_8)$ and $Y$ for the cocharacter lattice of a split
maximal torus. This is the unimodular root lattice, with roots of
squared length $2$.

\begin{lemma}\label{ee:fulltor}
Let $p$ be an odd prime with $p\nmid q$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose $p\ge7$ and $d=3,4,5,6,8,10,12$, or $p>7$ and $d=1,2$.
Then~\eqref{eq:brauercompat} holds for every block of full defect,
and a Sylow $p$-subgroup $D$ lies in a maximal torus $\mathbf{T}$
of type $w$ as in the table below, with
\[
 D\simeq C_m^a,\qquad \Cent_{\mathbf{G}}(D[p])=\mathbf{T},\qquad
 \Norm_G(D)/T=\Cent_W(w),\quad T=\mathbf{T}^{F_q}.
\]
\item Suppose $p=5$, $d=4$ and a maximal pair for $b$ has
$D=T_5$ for a torus of type $w$ with $w^2=-1$. Then
$D\simeq C_m^4$, $\Cent_{\mathbf{G}}(D[p])=\mathbf{T}$ and
$\Norm_G(D)/T=\Cent_W(w)$. Furthermore~\eqref{eq:brauercompat}
holds for $b$, and $D$ is not a Sylow subgroup of $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take the following types. The entry in the third column is the
characteristic polynomial on $Y$.
\[
\begin{array}{c|c|c|r}
 d&a&\det(X-w)&|\Cent_W(w)|\\ \hline
 1,2&8&\Phi_d^8&696729600\\
 3,6&4&\Phi_d^4&155520\\
 4&4&\Phi_d^4&46080\\
 5,10&2&\Phi_d^2&600\\
 8&2&\Phi_d^2&192\\
 12&2&\Phi_d^2&288
\end{array}
\]
For $d\mid30$ take the $(30/d)$-th power of a Coxeter element,
whose eigenvalue exponents are $1,7,11,13,17,19,23,29$ modulo
$30$. For $d=4,8$ use respectively four negative $2$-cycles and
two negative $4$-cycles in $W(\mathsf{D}_8)$. For $d=12$ let
$L=\{x\in\mathbb{Z}^4\mid\sum x_i\in2\mathbb{Z}\}$. Realise $Y$
as the pairs in $L^*\oplus L^*$ equal modulo $L$, where $L^*$ is
the dual lattice. Act on both summands by
\[
 \frac12\begin{pmatrix}
 1&-1&1&-1\\
 1&1&1&1\\
 1&1&-1&-1\\
 -1&1&1&-1
 \end{pmatrix}.
\]
The columns are orthonormal and their pairwise sums and differences
belong to $L$. Hence this is an isometry of $L$. Its square $A$
satisfies $A^2-A+1=0$, giving characteristic polynomial
$X^4-X^2+1$. The two actions agree on $L^*/L$, so their direct sum preserves $Y$, hence
the roots, and belongs to $W$ since the diagram has no symmetry.

No root vanishes identically on the eigenspace $V_\zeta$ for
a primitive $d$-th root $\zeta$. Otherwise it would vanish on
every eigenspace by Galois conjugacy. Hence $V_\zeta$ contains
regular vectors. To check the orders in the last column, restrict
the eight basic complex polynomial invariants to $V_\zeta$.
Only those of degree divisible by $d$ can survive. There are
exactly $a$ such invariants by the degrees
$2,8,12,14,18,20,24,30$. They have no common zero except $0$
since the quotient by $W$ is finite. The resulting finite map to
affine $a$-space therefore has degree the product of those degrees,
by the homogeneous complete intersection formula. Its general
fibre consists of the points of a single $W$-orbit in $V_\zeta$.
An element carrying a regular vector of $V_\zeta$ into that
space commutes with $w$, since the stabiliser of the vector is
trivial. This gives the claimed orders.

By Lang's theorem take the torus with rational operator $qw$.
Since $d\mid p-1$, the primitive $d$-th roots are distinct modulo
$p$ and lift to $\mathbb{Z}_p$. The eigenspaces split over
$\mathbb{Z}_p$, and only the eigenvalue congruent to $q^{-1}$
contributes to $T_p$, giving $C_m^a$. Except at $5$ this is the
full $p$-part of $|G|$ by the degree formula, since no degree
is divisible by $dp$. For $p=5$, $d=4$, $|G|_5=5m^4$,
since $(q^{20}-1)_5=5m$ and the degrees $8,12,24$ contribute $m$ each.
In $Y/pY$ the subgroup $D[p]$ is the $q^{-1}$-eigenspace.

Consider the algebraic centraliser, including its components.
For $d=1,2$ this is immediate from the full lattice modulo $p$.
For $d=3,4,6$ the eigenspace is totally isotropic of dimension
$4$, hence equals its orthogonal complement. If $x\in W$ fixes
it pointwise then $(x-1)^2Y\subseteq pY$, by duality on the
quotient. For every root $\alpha$,
\[
              \|(x-1)^2\alpha\|^2\le32<2p^2.
\]
Thus $(x-1)^2=0$ in characteristic $0$, so $x=1$. This also
works for the quartic case at $5$. In all these cases no root
vanishes on $D[p]$, since its reflection would fix $D[p]$
pointwise.

For $d=5,8,10,12$, $p>7$. For each root $\alpha$ the
four vectors $\alpha,w\alpha,w^2\alpha,w^3\alpha$ are independent
since $\Phi_d$ is irreducible of degree $4$. Their Gram determinant
is positive and at most $16$ by Hadamard's inequality, so they
remain independent modulo $p$. Indeed dependence would give
an index divisible by $p$ in the saturated span and hence a
determinant divisible by $p^2$. It follows that the projection
of $\alpha$ on every eigenspace modulo $p$ is nonzero. Pairing
the reciprocal eigenspaces shows that no root vanishes on $D[p]$.
If $x\ne1$ in $W$ fixes $D[p]$ pointwise, its rational fixed
space lies in some root hyperplane, since otherwise it would
contain a regular vector. But $p\nmid |W|$ here, so averaging
lifts all the fixed vectors modulo $p$ to fixed vectors over
$\mathbb{Z}_p$. This contradicts the root calculation.

Consequently the connected centraliser is $\mathbf{T}$ and its
component group is trivial by the pointwise stabiliser calculation.
Lang's theorem now gives the formula for the normaliser. For a maximal pair $(D,e_\theta)$ the inertial quotient is $\Cent_W(w)_\theta$. For $p=5$ the maximality of the pair gives $5\nmid|\Cent_W(w)_\theta|$, although $5\mid|\Cent_W(w)|$.

Apply Lemma~\ref{reg:torus}. Explicitly, take the chamber of a
generic real part of a regular vector in $V_\zeta$ and any reduced
expression in that chamber. If the chamber is $x\mathcal{C}$
relative to an initial chamber, the word in the original simple
reflections represents $x^{-1}wx$. Use the unshifted cover
complex. The common shift by the length in the proof of
Lemma~\ref{sm:ordorth} cancels in the endomorphism complex. The changes of
chamber in Lemma~\ref{reg:torus} realise the whole rational
Weyl group before projecting onto the character summand.
For $h^{-1}F_q(h)=\dot w$ in the chosen coordinates, with $\dot w$
the product of the standard representatives of the simple reflections
in the reduced expression, $hF_r^j(h)^{-1}$ is rational. The corresponding
inner correction of $F_r^j$ acts by $r^j$ on $T$ and trivially
on the Weyl quotient. A representative stabilising the pair
differs from this map by conjugation by an element of $\Norm_G(D)$.
The lemma therefore applies to the simultaneous action on the
two block algebras. If $\theta$ is trivial, necessarily $p\ne5$, and the local algebra is
$k[\Norm_G(D)/T_{p'}]$. Choosing a complement to $D$ in this quotient gives an isomorphism of the algebra with $k[D\rtimes\Cent_W(w)]$. Any two complements are conjugate by Schur--Zassenhaus.
\end{proof}

\subsection{Proper Levi subgroups for \texorpdfstring{$d=3,4,6$}{d=3,4,6}}\label{ee:proper}\label{gr:16.4}

\begin{proposition}\label{ee:quarter}
Suppose $b$ belongs to one of the six unipotent cases
$44,48$--$51,54$ above, including the cases with $p=5$, $d=4$,
or to the series of a nonidentity isolated element for $p=5$, $d=4$.
Then~\eqref{eq:brauercompat} holds.
\end{proposition}

\begin{proof}
First consider the nonidentity isolated series.
Here $p=5$ and $d=4$. By Kessar--Malle~\cite[Table~8, Proposition~6.8, Lemma~6.9 and Propositions~6.10--6.11]{KM}
and~\cite[Theorem~6.5 and Table~6]{KM25} for the elements of order $6$,
the noncyclic abelian entries have the following Levi subgroups
up to central product. The list specifies the derived root system and
the action on its diagram, and the characteristic polynomial
on the connected centre.
\[
\begin{array}{c|c|c|c}
\text{case}&\text{type}&\text{action}&\text{centre}\\ \hline
25&\varnothing&1&\Phi_4^4\\
26,28,29,32,33,36,42&\mathsf{D}_4&1&\Phi_4^2\\
31&\mathsf{A}_1^2&(12)&\Phi_4^3\\
39&\mathsf{A}_1^4&(12)(34)&\Phi_4^2
\end{array}
\]
In type $\mathsf{A}_5 \mathsf{A}_2 \mathsf{A}_1$ there is no such case.
The defect group is the rational $p$-part of the centre, and
the block of the Levi subgroup is of central defect with $4$-cuspidal
canonical character. In case~$25$ the rational operator on the
lattice is $qw$ with $w^2=-1$, so Lemma~\ref{ee:fulltor} applies.

For the other cases in the table and for the six unipotent cases let $F=F_q$ and choose simple roots for the split group. Here write $I$ for the simple system of the standard Levi subgroup $\mathbf{L}$ of the pair and $R$ for its real span. For $\mathsf{D}_4$ in Bourbaki numbering $I=\{2,3,4,5\}$, so $R$ is spanned by the first four coordinate vectors in the usual eight coordinates. Set $A=R^\perp$. Write $W_I$ for the corresponding parabolic subgroup of the Weyl group and $\mathbf{P}=\mathbf{L}\mathbf{U}$ for the standard parabolic subgroup of $\mathbf{G}$. The Frobenius endomorphism on $\mathbf{L}$ is $\dot c F$, the composite of $F$ with conjugation by $\dot c$, where $cI=I$. Write $L=\mathbf{L}^{\dot c F}$ and use Lang's theorem to conjugate $L$ into $G$.
The characteristic polynomial of $c$ on $A$ is a power of
$\Phi_d$. In particular on $A$
\[
            c+c^{-1}=\kappa,\qquad
        \kappa=-1,0,1\quad\text{for }d=3,4,6
        \text{ respectively}.
\]
Write $\tau$ for the action of $c$ on $R$, also using it for
the induced automorphism of $W_I$. On $\mathsf{D}_4$ it is triality for
$d=3,6$ and the identity for $d=4$.

Let $e$ be the chosen block of $L$. $L=D\times L_0$
by projecting the rational quotient by the derived group onto its
$p$-part. Indeed the map from the connected centre to that quotient
torus has kernel of $2$-power order, so is an isomorphism on rational
$p$-parts. Take $L_0$ to be the kernel of the resulting retraction.
The retraction commutes with the normaliser and with field automorphisms
preserving the Levi subgroup. Here $e$ comes from a block of defect
$0$ of $L_0$. Denote its ordinary character, inflated
to $L$, by $\lambda$. Write $j$ for a primitive idempotent of this
block of $kL_0$, $X=kLj$ and $\mathcal{R}$ for induction by the unshifted
parabolic Deligne--Lusztig variety. It is given on $X$ by
$R\Gamma_c(Y(I,\dot c),k)j$. The point stabilisers on the left
are $r$-groups, and the right action has trivial point stabilisers. Thus, as in Section~\ref{sm:apply}, the terms are direct summands of
permutation modules for $G\times D$ on sets on which both groups act freely.

The assertion about the centraliser follows directly. Since the determinant of the
lattice on $I$ is a power of $2$, the orthogonal decomposition
into $R$ and $A$ is integral at $p$. In the reduction of the
second summand $D[p]$ is the $q^{-1}$-eigenspace, totally
isotropic of half dimension and hence equal to its perpendicular
there. For $\mathsf{D}_4$ each root outside the subsystem of $\mathbf{L}$ projects onto $A$
with squared length $1$ or $2$ by the coordinate description.
For $\mathsf{A}_1^i$ the squared length is $2-t/2$, with $t$ the number of
simple roots in $I$ not perpendicular to the given root. Since
the root is outside $R$, $0\le t\le3$. These lengths are units
at $p$, so no such root vanishes on $D[p]$. Thus the connected
centraliser is $\mathbf{L}$. An element of the full centraliser
normalises $\mathbf{L}$ and, after multiplication by an element of $\mathbf{L}$, acts on
the two lattices. For the induced isometry $x$ on $A$,
$(x-1)^2\equiv0\bmod p$ since $D[p]$ and its dual quotient are
fixed pointwise. Thus $x^p\equiv1\bmod p$, whence $x^p=1$ by
the congruence argument above. But
$x^p\equiv1+p(x-1)\bmod p^2$ by the binomial expansion since
$p\ge5$ and $(x-1)^p$ is divisible by $p^2$. Hence
$x\equiv1\bmod p$ and the same argument gives $x=1$.
The pointwise stabiliser of $A$ is $W_I$,
proving $\Cent_{\mathbf{G}}(D)=\mathbf{L}$.

Each coset of $\mathbf{L}$ in its normaliser has a representative stabilising a fixed Borel pair of $\mathbf{L}$. Thus the quotient is isomorphic to the subgroup of $W$ preserving $I$. Frobenius acts there
by conjugation by $c$. Lang's theorem in $\mathbf{L}$ gives
\[
   N/L=\{x\in W\mid xI=I,\ xc=cx\},\qquad
   N=\Norm_G(D),\qquad E=(N/L)_e .
\]
For $\mathsf{D}_4$ the group preserving $I$ is $W(\mathsf{F}_4)$ on
$A$. Indeed the nonzero restrictions are the long roots $\pm e_i\pm e_j$,
the short roots $\pm e_i$ and the sixteen vectors $(\pm e_5\pm e_6\pm e_7\pm e_8)/2$. The even
signed permutations extend by the identity on $R$, and the diagram
permutations by the same diagram permutation on the two $\mathsf{D}_4$
lattices using their gluing. This gives all the automorphisms
of the $\mathsf{F}_4$ root system, and the action on $A$ is faithful
since its pointwise stabiliser in $W$ is $W_I$. Restricting invariants of degrees
$2,6,8,12$ as in Lemma~\ref{ee:fulltor} gives $|N/L|=72$ for
$d=3,6$ and $96$ for $d=4$. Here $N$ is allowed to move $e$.

As in Lemma~\ref{reg:torus}, with $A$ in place of $V$, compare parabolic subgroups with common Levi subgroup $\mathbf{L}$. Their types may vary. At a wall in
the closure of the current face of type $I$, enlarge $I$ by the
one extra simple root through the wall, giving $I^+$. Write
$w_S$ for the longest element on a set $S$ and set
\[
 y=w_Iw_{I^+},\qquad I'=-w_{I^+}I.
\]
Then $y I'=I$ and its left inversions are the positive roots on
$I^+$ outside the subsystem on $I$. Moving from the face of type
$I$ to the translate by $y$ of the face of type $I'$ crosses
precisely these walls. Choose the crossing point $\rho$ away
from the other restricted hyperplanes with $c\rho$ off the wall.
This is possible since $c$ has no real eigenvalue on $A$. At
$\rho$ the restricted roots just listed are positive multiples
of one another. Their values on $c\rho$ and $c^{-1}\rho$ are
opposite. Thus the sign argument
with $c+c^{-1}=\kappa$ on $A$ shows, after choosing the direction,
that these roots are all left inversions of the current word $c$.
On the other side all the right inversions of $y$ are right
inversions of $y^{-1}cy$. Thus
\[
  c=yv,\qquad c'=vy=y^{-1}cy
\]
with both products reduced, $v I=I'$ and $c'I'=I'$.
The correspondence of Digne--Michel~\cite[Definition~7.21 and Lemma~7.22]{ar11104863} for the initial factor $y$ gives a homotopy equivalence of the complexes by the equivalence of étale sites and the argument in Section~\ref{sm:apply}. By the change of coordinates in Lemma~\ref{reg:torus} it is linear for the same rational Levi subgroup. Indeed the positive
lifts intertwine the corresponding simple generators by the
braid relations, since the products with one more Levi generator
on either side are reduced. If $h^{-1}F(h)=\dot y\dot v$, use
$h'=h\dot y$ for the next parabolic subgroup. Twisting the right
action of the reference Levi subgroup by conjugation by $\dot y^{-1}$ then gives
conjugation by $h'\dot y^{-1}h^{-1}=1$ on the rational Levi subgroup.

In particular for every $n\in N$ right multiplication by $n^{-1}$
in rational coordinates, followed by the preceding change of parabolic subgroup,
gives
\begin{equation}\label{ee:conj}
       \mathcal{R}({}^n X)\simeq\mathcal{R} X.
\end{equation}
For $n$ over $E$, one obtains invertible maps semilinear for the right action on $\mathcal{R} X$
by conjugating the image of $j$ under $n$ back by a unit
of $kL_0e$. The same construction works for $F_r^a$ with
any inner correction preserving the maximal pair. In fact for
$h^{-1}F(h)=\dot c$ with $\dot c$ chosen as for $\dot w$ above, the correction by
$h F_r^a(h)^{-1}$ for $F_r^a$ is rational as before. Any difference is in
$N$ since $\mathbf{L}$ is the centraliser of $D$. Apply this field automorphism and compare the parabolic subgroups on the full complex, then correct the primitive idempotent for the final action,
which preserves $e$. This gives semilinear chain maps for both
actions and homotopy equivalences on the left.

Use coordinates with Frobenius $F'=\dot c F$. For a graph
of an injection $D\to G$ fixing $g\mathbf{U}$, the conjugacy of
complements argument in Section~\ref{sm:apply} gives a
representative $g$ intertwining the injection with the inclusion.
Thus $g^{-1}F'(g)$ centralises $D$. The argument uses
$\mathbf{L}\cap\mathbf{U} F'(\mathbf{U})=1$,
since the two parabolic subgroups have common Levi subgroup $\mathbf{L}$ and
$F'(\mathbf{U})\cap\mathbf{P}\subseteq\mathbf{U}$ by the root
decomposition. Hence $g$ is rational and the injection is
conjugate to the inclusion. For $\Delta D$ the fixed set is $L$.
After multiplication by $j$ the complex of fixed points is $X$
in degree $0$. Multiplication by $b$ leaves it unchanged since
$\Br_D(b)e=e$.

The proof of Lemma~\ref{sm:toruscompat} shows that it suffices
to prove
\begin{equation}\label{ee:estimate}
 \sum_i\dim\Hom_{\Db(kG\text{-}\mathrm{mod})}
     (\mathcal{R} X,\mathcal{R} X[i])\le |D||E|.
\end{equation}
With $t$ as in the proof of Lemma~\ref{sm:recognition}, the trace of $\sum_{d\in D}d$
on $\mathcal{R} X$ is the coefficient of $1$ in
$(\sum_{d\in D}d)j$ on $kL$, by the fixed set calculation and
the trace proof there. This is nonzero since the coefficient
functional on the matrix summand of $kL_0$ is a nonzero multiple
of matrix trace. Pair the maps after multiplication by
$\sum_{d\in D}d$ with their inverses under this trace. The
off-diagonal entries are $0$ by the faithful action on $D$,
as in Lemma~\ref{sm:toruscompat}. This gives independence on
the socle and therefore injectivity on the free $kD$-module. Thus the $|E|$ invertible semilinear maps and their
$kD$-multiples give the lower bound $|D||E|$ in degree $0$.
Equality in~\eqref{ee:estimate} gives both self-orthogonality and
the required dimension. The lower bound and this deduction use neither maximality of the
pair nor projection onto $b$ on the left.

\paragraph{A bound from the cohomology of a Deligne--Lusztig cover for a Borel subgroup.}
As in Lemma~\ref{sm:ordorth}, work with constructible complexes with coefficients in $k$. For $b_0\in W_I$ write
$V_{b_0}$ for the complex of the Deligne--Lusztig cover at $b_0$ for the Borel subgroup of $\mathbf{L}$, with its full torus action.
Choose $b_0$ with $eV_{b_0}\ne0$. Indeed every ordinary irreducible
character occurs with nonzero multiplicity in some virtual
Deligne--Lusztig character. To see this, the regular character is
uniform by Geck--Malle~\cite[Example~2.2.26(b)]{GM20},
and its scalar product with an irreducible
character is its degree. Since the Deligne--Lusztig characters
for linear characters of the finite torus are obtained from the full
cover by projection in characteristic $0$, some full cover
contains $\lambda$ in its cohomology. Lift the block idempotent $e$
over a splitting modular system. By Nakayama's lemma the complex
cut out by this idempotent cannot be acyclic modulo $p$.

Choose the lift of $b_0$ in the derived group. Let $\mathbf{U}_L$
be the unipotent radical of the Borel subgroup of $\mathbf{L}$.
The map taking
a point $g\mathbf{U}_L$ of the cover to the class of $g$ modulo the derived group has image in
the rational points of the torus obtained by factoring out the derived subgroup, by the defining
equation of the cover. Projection onto its $p$-part gives an
$L$-equivariant map to $D$ on which $L$ acts via the retraction.
Thus $V_{b_0}$ is the exterior tensor product of the regular $kD$-module and the complex on the fibre over $1$ for $L_0$. Indeed the elements of $D$ map this fibre
isomorphically to all the others. Each $e'$ conjugate to $e$ cuts
out a matrix algebra on $L_0$, so the projected complex on this
fibre splits into its cohomology modules. Let $\mathcal{O}_e$ be the orbit of $e$ under $N$. Then
\[
   e' V_{b_0}\simeq\bigoplus_i X_{e'}[-i]^{m_i(e')},
   \qquad m_*=\sum_{e'\in\mathcal{O}_e}\sum_i m_i(e')>0 ,
\]
where $X_{e'}$ is the corresponding indecomposable projective module. It suffices to bound the total dimension of the cohomology of
\begin{equation}\label{ee:mixed}
 \operatorname{RHom}_{G}(\mathcal{R} X,\mathcal{R} V_{b_0})
\end{equation}
by $m_*|D||E|$, since by~\eqref{ee:conj} it contains $m_*$
shifted copies of the derived endomorphism complex in~\eqref{ee:estimate}.
By transitivity, as in Bonnaf\'e--Rouquier~\cite[(10.1)--(10.2)]{ar0201146},
$\mathcal{R} V_{b_0}$ is the complex of the Deligne--Lusztig cover for the Borel subgroup of $\mathbf{G}$ at $b_0c$,
without shift, since $cI=I$ gives $\ell(b_0c)=\ell(b_0)+\ell(c)$.

The complexes of the varieties and the actions of the groups
are obtained by extension of coefficients from
$\overline{\mathbb{F}}_p$. For the filtration of~\eqref{ee:mixed}
use
Section~\ref{sec:mixproof} with $\mathbf{H}=\mathbf{G}$,
$\mathbf{M}=\mathbf{L}$, $I_0=I$, $v=c$, $\delta=1$ and
$X=kLj$. In the notation of that section write $\Delta_y$ for
$D_y$, the extension by zero of the regular local system on
the stratum at $y$ with shift $[\ell(y)]$, and let $i$ denote
the inclusion of the cell $\mathbf{P}\dot c\mathbf{P}$.
By~\eqref{eq:mixgeom} the successive quotients for
$\mathrm{hc}_B\mathrm{ch}_P$ are
\begin{equation}\label{ee:mfil}
     L_z^! R_{z^{-1}}^!\mathrm{hc}_{B,P}
      \qquad(z\text{ of minimal length in }zW_I).
\end{equation}
Here the change of coordinates on the group is
$g\mapsto\dot z g F(\dot z)^{-1}$, and a split lift may be chosen.
By~\eqref{eq:mixpieces} the corresponding terms of~\eqref{ee:mixed}
are
\begin{equation}\label{ee:mterm}
  \operatorname{RHom}_{L}
   (X,\mathrm{ch}_{B,P}\,i^! Q_z)[-\ell(b_0 c)],
  \qquad Q_z=L_{z^{-1}}^*R_z^*\Delta_{b_0 c}.
\end{equation}

\paragraph{The common double coset.}
Take $\rho$ in the open $I$-face of the fundamental chamber.
As $(c+c^{-1})\rho=\kappa\rho$, Lemma~\ref{lem:mixcells} applies.
Write $z=\alpha w$ with $\alpha\in W_I$ and $w$ shortest in
$W_I z W_I$. If $i^!Q_z\ne0$, then the two inequalities
\eqref{eq:mixineq} hold with $b=b_0$, and
$W_IwcW_I=W_IcwW_I$ by part~\textup{(i)} of the lemma.
For $t$ shortest in this double coset write
\[
   wc=rt,\qquad cw=th,\qquad r,h\in W_I,\qquad
   J=I\cap w^{-1}I,\qquad u=chc^{-1}.
\]
Here $r$ denotes a Weyl group element. The action $u\tau$ permutes
the simple roots in $J$. By the lemma the terms in the second argument of
\eqref{ee:mterm} come, up to shifts, from Borel subgroups of
$\mathbf{L}$ at $au$, $a\in W_J$, with coefficients in modules for the corresponding
finite tori. Since $\ell(au)=\ell(a)+\ell(u)$, they are induced
from the Levi subgroup on $J$ for the word $u$ and the action
$u\tau$, by transitivity~\cite[(10.1)--(10.2)]{ar0201146}.

If $w$ normalises $W_I$, the only possible contributions are
for $z=w$ and $wc=cw$. For each such $w$ the lemma gives
$V_{w^{-1}b_0w}$ in the second argument, with the shift cancelled.
Choose a $\dot c F$-fixed representative of $w$ by Lang's theorem
on the reference torus. Conjugation by its inverse preserves the
Borel subgroup of the Levi subgroup and takes $b_0$ to
$w^{-1}b_0w$. Thus the summand for $e$ of the new cover comes
from the summand for $ {}^w e$ of the original one. As
$\dim\End_L(X)=|D|$, the total dimension at $w$ is
$\sum_i m_i({}^w e)|D|$. Each conjugate occurs for $|E|$
elements of $N/L$, giving $m_*|D||E|$ in total.

The same calculation applies with $\mathbf{G}$ replaced by a Levi
subgroup. The retraction onto the full central $p$-part still
exists when the centre of the derived group of the inducing Levi
subgroup has order prime to $p$. For a diagram automorphism
$\delta$ preserving $I$ use $v=c$ and the operator $c\delta$
in Section~\ref{sec:mixproof}. The right transform
in~\eqref{ee:mfil} becomes $R_{\delta(z)^{-1}}^!$.
If $(c\delta+(c\delta)^{-1})\rho=\kappa\rho$ for some $\rho$ in
the open face, the same normaliser calculation holds with
$wc=c\delta(w)$ in place of $wc=cw$. The same total bound
for these terms follows whenever~\eqref{ee:conj} holds.
If $W_I$ is normal in the Weyl group, these are the only terms.

\paragraph{Double cosets outside the normaliser.}
Suppose $w$ does not normalise $W_I$. Consider the subspace
$U=\operatorname{pr}_R(w^{-1}A)$ in the root space of $\mathbf{L}$.
Since $wc h=r c w$, the map $ch$ on $R$, namely $u\tau$,
satisfies
\[
              ((u\tau)+(u\tau)^{-1})|_U=\kappa.
\]
Indeed $rc$ acts by $c$ on $A$, and orthogonal projection onto
$R$ commutes with $ch$. Thus $U$ is nonzero of even dimension,
and $U^\perp$ within $R$ is $R\cap w^{-1}R$, whose roots are
precisely $\Phi_J$. Choose a word $v\in W_J$ for which
\begin{equation}\label{ee:resangle}
           vu\tau+(vu\tau)^{-1}=\kappa\quad\text{on }R.
\end{equation}

For $I$ of type $\mathsf{A}_1^i$, $i=2,4$, the operator $u\tau$ permutes
the orthogonal simple roots with signs in cycles of length $2$.
On every cycle to which $U$ has nonzero projection it is
a quarter turn by the restriction to $U$ with $\kappa=0$.
The other cycles consist precisely of simple roots in $J$, since
$J$ is the set of simple roots perpendicular to $U$. On these
$u\tau$ interchanges the two roots with positive signs. There
is at most one such cycle, as $U\ne0$. For $v$ take one simple
reflection in this last cycle if it occurs and $1$ otherwise.
Then~\eqref{ee:resangle} holds.

Now let $I$ have type $\mathsf{D}_4$. If $\dim U=4$, take $v=1$. If $\dim U=2$, then $U$ contains
a short root of $\mathsf{F}_4$. In fact the projections onto $R$ of
the roots in $w^{-1}A$ are $0$, long or short roots. If none
were short then all the roots of that $\mathsf{D}_4$ would lie in
$A\cup R$ and hence in one summand by irreducibility.
Take such a short root and its image by $u\tau$. They have
inner product $\kappa/2$. Up to automorphisms of $\mathsf{D}_4$ they
are $e_1,e_2$ when $d=4$ and
\[
             e_1,\quad (\kappa e_1+e_2+e_3+e_4)/2
\]
otherwise. Indeed the Weyl group of $\mathsf{F}_4$ acts transitively
on short roots and the stabiliser of $e_1$ contains all signed
permutations on the remaining coordinates.

For $d=4$ the perpendicular system is $\mathsf{A}_1^2$. The quarter turn
on $U$ uses one sign change. Since $u\tau$ is in the even signed
permutation group, its action on the perpendicular coordinate
plane has an odd number of sign changes. As it preserves the
two simple roots of $J$ as a set, it
interchanges them. For $d=3,6$ the perpendicular system is
$\mathsf{A}_2$. On its space of dimension $2$ the action is respectively
the identity and the diagram involution. To verify the signs,
the $\mathsf{A}_2$ root lattice has determinant $3$ and its perpendicular
in the $\mathsf{D}_4$ root lattice is
\[
       \{(x,y,y,y)\mid x,y\in\mathbb{Z},\ x+y\in2\mathbb{Z}\}
\]
of determinant $12$. Their direct sum has index $3$ in
the $\mathsf{D}_4$ lattice. Both are saturated so the subgroup of order $3$
giving the overlattice projects isomorphically to the $3$-parts
of both discriminant groups. The rotation on $U$ acts trivially
on its $3$-part for $d=3$, and by inversion for $d=6$, since
its cube is $-1$ in that case. The same must hold on the
$\mathsf{A}_2$ discriminant, proving the assertion since $u\tau$ preserves
the simple system $J$.

Now take $v$ to be the product of the two simple generators of
$W_J$ when $d=3$, and one simple generator when $d=4,6$.
This gives~\eqref{ee:resangle} on both planes.
On $\mathsf{A}_2$ the product of the two reflections is
a rotation of order $3$. The diagram involution is the negative
of the longest element, so composing with one simple reflection
gives the negative of a rotation of order $3$. On $\mathsf{A}_1^2$ one
sign change followed by the interchange is a quarter turn. Write $\mathbf{M}$ for the Levi subgroup of $\mathbf{L}$ corresponding to
$J$ with Frobenius $\dot u\dot c F$ and $M$ for its finite
group. If $J=\varnothing$ use the corresponding torus. Let
$\mathcal{S}$ denote induction from $M$ to $L$ by the parabolic
cover at $u$, and let $V$ be the complex of the Deligne--Lusztig cover of $\mathbf{M}$ at $v$.
By transitivity~\cite[(10.1)--(10.2)]{ar0201146} $\mathcal{S} V$ is the complex of the Deligne--Lusztig cover for a Borel subgroup of $\mathbf{L}$
at $vu$.

$e\mathcal{S} V=0$. In fact~\eqref{ee:resangle} allows
any chamber in the proof of Lemma~\ref{reg:torus}. Indeed the
kernel of $vu\tau+(vu\tau)^{-1}-\kappa$ is the entire root
space, so the argument with the two Bruhat inequalities works
for any interior point of the given chamber.
Thus the full cover of $L$ at this particular word is
self-orthogonal by the proof of Lemma~\ref{sm:ordorth} as
applied in Lemma~\ref{reg:torus}. This part of that proof does
not require a maximal pair. The alternating sum of the characters of its cohomology in characteristic $0$ has zero projection
on $e$. To see this, the ordinary characters of $e$ are precisely
the twists of $\lambda$ by characters of $D$ via the central
retraction. Such a twist may be moved to the torus in
Deligne--Lusztig induction. Indeed, choosing the lift of the
word in the derived group, projection of a point of the cover
to the quotient by the derived group has rational image, as
for $V_{b_0}$. Multiplication by the character of this image
intertwines the twists on the left and on the right. Thus the
contribution of each twist is zero by $d$-cuspidality.
Indeed this torus is $d$-split
by~\eqref{ee:resangle}, since this gives a maximal
$\Phi_d$-torus on the derived group and the whole connected
centre has the same cyclotomic type. The Euler characteristic of the endomorphism complex
after projection is therefore zero also over
$k$. Indeed lift the idempotent $e$ over the valuation ring. The
lifted complex consists of projectives on the left, so the
Euler characteristic of its endomorphism complex is unchanged
by reduction. In characteristic $0$ it is the squared norm of
the projected Euler character. Since this
summand is self-orthogonal, the endomorphism space in degree $0$ vanishes as
well. This proves the vanishing.

For every ordinary irreducible character of $M$, its Deligne--Lusztig induction to $L$ has zero projection onto $e$. Indeed
the connected centre of $\mathbf{M}$ is of type $\Phi_d$ on
each summand, since $v$ fixes it pointwise and
\eqref{ee:resangle} holds. Thus $\mathbf{M}$ is a proper $d$-split
Levi subgroup of $\mathbf{L}$. The ordinary characters in $e$ are all
$d$-cuspidal by the same twisting argument, now projecting the
parabolic cover to the quotient by the derived group.

$e\mathcal{S}$ vanishes on the regular module of
$M$. This is immediate for $J=\varnothing$, when $V=kM$.
Otherwise $J$ has type $\mathsf{A}_2,\mathsf{A}_1^2,\mathsf{A}_2$ for $d=3,4,6$, respectively, with
the actions just determined. Thus the rational points of the
adjoint quotient of $\mathbf{M}$ are,
in the same order,
\[
            \mathrm{PGL}_3(q),\quad
            \mathrm{PGL}_2(q^2),\quad
            \mathrm{PGU}_3(q)
                \qquad(d=3,4,6).
\]
The algebraic centre of $\mathbf{M}$ is connected since it is
a Levi subgroup of adjoint $\mathsf{E}_8$. Its map to the quotient torus by the derived subgroup
has kernel of order prime to $p$, dividing $3$ or $4$.
Thus $M$ is a direct product of $\Zent(M)_p$ and a complement, and maps onto the rational adjoint quotient by Lang's theorem. The torus of $v$ contains
an abelian Sylow $p$-subgroup of $M$, with cyclic image of
order $m$ in the adjoint group. Indeed the $p$-part of the
order of the latter comes from the single factor $q^2+q+1$,
$q^2+1$ or $q^2-q+1$, respectively. Each is the order of the
cyclic torus in the adjoint group, and the central isogenies
induce isomorphisms on the $p$-parts of the tori.
Lift the cyclic $p$-group to the simply connected covering group
of the derived group. In degree $3$ the three weights of its
natural representation on a nonidentity element are distinct,
since $q$ has order $3$ modulo $p$ in the split case, as does
$-q$ in the unitary case.
In degree $2$ over $\mathbb{F}_{q^2}$ the nonsplit torus similarly
separates the two weights. Thus passage through the central isogenies
of $p'$-degree shows that the centraliser in $\mathbf{M}$ is this torus, since
commutators with the $p$-group in the finite kernel vanish.
By~\eqref{ee:resangle} the torus is regular also in $\mathbf{M}$.
Thus $V$ contains a generator of the perfect complexes of every
block of full defect
by the proof of Lemma~\ref{reg:torus}, applied in this chamber.
Conversely every projection of $V$ to a smaller defect is zero.
Indeed decompose on the right over all the blocks of this torus.
Each such block gives a maximal pair since its defect is Sylow,
and the corresponding summand on the left is supported on the
associated block by the same proof. Hence $e\mathcal{S}$ vanishes
on the perfect complexes of every block of full defect of $M$.

For $d=3,6$ the block $e$ is unipotent and the ordinary characters
of the principal block of $M$ are precisely those in the Lusztig series
for $p$-elements of the dual group. To check the
latter assertion, first note that their union consists of whole
blocks and contains the trivial character, hence contains the
principal block. Let $m_0=|\Zent(M)|_p$.
After removing the central $p$-factor the principal block has
cyclic defect group of order $m$ with inertial index $3$ by the torus
normaliser. Indeed the rational Weyl group is the centraliser
in $\mathfrak{S}_3$ of a $3$-cycle in the split case and of
its negative on the root space in the unitary case. Its action on the cyclic group is generated by
the power maps with exponents $q$ and $-q$, respectively. The
action is faithful even on the subgroup of order $p$. The number of ordinary characters in the principal block of the complement is
$3+(m-1)/3$ by the cyclic defect formula~\cite[Theorem~8.6]{Sam14}. The union of these series
has exactly $m_0$ times this number, as does the principal block
before removing that factor. In fact in the dual group the
central isogenies again have $p'$-degree and the central torus
has the same order as its dual. Each of the $m_0$ central $p$-elements gives three unipotent characters in the Jordan decomposition, since all three irreducible characters of $\mathfrak{S}_3$ are invariant under the diagram action~\cite[Example~2.4.18]{GM20}. Every nontrivial $p$-element of the derived factor has distinct natural weights as above, hence a torus as centraliser. The rational torus normaliser controls fusion, with its quotient by the torus acting with trivial stabilisers on the nonidentity elements of the cyclic $p$-subgroup in the derived factor. This gives $m_0(m-1)/3$ further characters by ordinary Jordan decomposition~\cite[Theorem~2.6.4]{GM20}.
This count uses the description of this union of Lusztig series
by Brou\'e--Michel, also in Bonnaf\'e--Rouquier~\cite[Remark~11.3]{ar0201146}.
By Bonnaf\'e--Rouquier~\cite[Theorem~11.4]{ar0201146}, the other series have zero projection onto $e$, since a nonidentity semisimple $p'$-element of the dual Levi subgroup remains nonidentity in the dual group.

\paragraph{Blocks of smaller defect for \texorpdfstring{$d=4$}{d=4}.}
Suppose $d=4$ and $J\ne\varnothing$. Let $D_M=\Zent(M)_p$.
Every block $e_M$ of smaller defect has defect $D_M$. Indeed any
defect group contains $D_M$. If it contains a noncentral element,
its centraliser in $M$ is the Sylow torus by the two distinct
weights above. Every block of that torus has full defect, forcing
full defect in $M$ as well. Indeed, in a maximal pair for an
abelian defect group, the block of its centraliser has that same
defect group. All Sylow $p$-subgroups here are abelian. In particular $e_M V=0$, and $e_M$
comes from a block of defect $0$ after splitting off $D_M$.
Let $X_M$ be the corresponding indecomposable projective.

To prove that $\mathcal{S} X_M$ is self-orthogonal, repeat the calculation of the cohomology of the derived Hom complex in $\mathbf{L}$. Choose a word in $W_J$ for
which the full cover of $M$ has nonzero projection onto $e_M$,
again using uniformity of the regular character. In the root space $R$ let $A'=R\cap(\mathbb{R} J)^\perp$. Then
$u\tau$ acts on $A'$ by a quarter turn, since $v$ fixes $A'$.
Also $\Cent_{\mathbf{L}}(D_M)=\mathbf{M}$. Indeed the root
projections on $A'$ have nonzero squared lengths $1,3/2$ or
$2$ outside $\mathbb{R} J$ by the same calculation for two
orthogonal simple roots. The proof with the isotropic eigenspace
and the congruence kernel above therefore applies on $A'$. The
central torus of $\mathbf{L}$ introduces no additional roots or
Weyl action.
Consequently the fixed point and trace calculations
for~\eqref{ee:estimate} apply to $\mathcal{S} X_M$.

If $I$ has type $\mathsf{A}_1^4$, the two simple roots of $J$ are a
$\tau$-orbit and $W_J$ is normal in $W_I$. The element $u$ fixes $J$ pointwise, and $u\tau$ acts on
$A'$ by a quarter turn. Hence every interior point of the
$J$-face of the fundamental chamber satisfies the required equation with
$\kappa=0$. Thus for every position satisfying the two inequalities
the term is the one already calculated for the normaliser. To compare the parabolic subgroups, note that $u$ acts on the remaining interchanged pair by one sign change and on $J$ by the identity. Interchanging
which of the two simple reflections occurs in this word is a
cyclic shift twisted by $\tau$. The four chambers on $A'$ are joined by
these shifts, first using the chosen initial factor, then its image by
$\tau$, and so on. The change of coordinates uses $F$ of the first
lift at the right end of the new word, exactly as in
Lemma~\ref{reg:torus}.

If $I$ has type $\mathsf{D}_4$, the diagram automorphism is trivial. The argument with chambers for $c$ applies to $u$ on $A'$,
since $u$ is a quarter turn there. Now let $y\in W_I$ have minimal length in its $W_J$-double coset and suppose that it does not normalise $W_J$. If $y$ satisfies the two inequalities, the analogue of $U$ is a nonzero subspace of $\mathbb{R} J$ on which the corresponding operator is a quarter turn. This subspace is therefore all of $\mathbb{R} J$. Hence the Levi subgroup obtained inside $\mathbf{M}$ is a torus, and the word acts as the interchange of the two simple roots with one change of sign, of square $-1$. Both choices of the sign change
are related by a twisted cyclic shift, so the resulting full cover
complex in $M$ is $V$ up to isomorphism on the left. It is killed
by $e_M$. The same holds after tensoring with any finite
torus module, since the projected cover is acyclic and perfect
on the right. This eliminates every position outside the normaliser.

This proves the analogue of~\eqref{ee:estimate} and hence
self-orthogonality in either case. Since $\mathbf{M}$ is a proper
$d$-split Levi subgroup, the alternating sum of the ordinary characters of
the terms of a projective lift of $e\mathcal{S} X_M$ is $0$, as above.
Self-orthogonality again implies $e\mathcal{S} X_M=0$.

This proves that $e\mathcal{S}$ vanishes on the regular module of $M$. Thus the projected bimodule complex is acyclic. Since the induction complex is perfect on the right, $e\mathcal{S}$ vanishes on all coefficients. All contributions to
\eqref{ee:mterm} outside the normaliser are therefore zero.
The normalising terms have total dimension $m_*|D||E|$.
The filtration gives the desired upper bound
in~\eqref{ee:mixed}. Thus~\eqref{ee:estimate} holds, and
Lemma~\ref{sm:toruscompat} gives the claimed equivalence.
\end{proof}

\subsection{Opposition on a Levi subgroup}\label{ee:geometry}\label{gr:16.5}

For $d=2$ the proper Levi subgroups in~\eqref{ee:mterm} may have several unipotent blocks. The following argument proves vanishing for all their blocks at once.

Let $\mathbf{H}$ be a standard Levi subgroup of $\mathbf{G}$, allowing
$\mathbf{G}$ itself. Fix a pinning of $\mathbf{H}$, that is, simple root
homomorphisms for a Borel pair, as
in~\cite[\S1.5.4]{ar250104113} and write $w_H$
for the longest element of its Weyl group. Let $F$ be the Frobenius of
size $q$ with normalised action $-w_H$ on the based root datum, including the
cocharacter lattice of the connected centre. Write $H=\mathbf{H}^F$. If necessary conjugate by the torus to use
the pinned endomorphism. Write $\mathbf{T}\subseteq\mathbf{B}$ for the standard torus and Borel subgroup of $\mathbf{H}$. For a standard Levi subgroup $\mathbf{M}$ of
$\mathbf{H}$ with Weyl group $W_M$ and longest element $w_M$, let
\[
                    u=w_M w_H.
\]
Then $u$ carries the simple roots of $F(\mathbf{M})$ to those of $\mathbf{M}$, since $u(-w_H)=-w_M$. Choose the lift $\dot u$ so that $\dot u F$ preserves the induced pinning of $\mathbf{M}$ and write $M=\mathbf{M}^{\dot u F}$. For any other lift $\dot u'$ there is $t\in\mathbf{T}$ with $t^{-1}\dot u F(t)=\dot u'$ by Lang's theorem on the standard torus. Right multiplication by $t$ gives an isomorphism between the two covers, with the corresponding conjugation on $M$. Let $\mathcal{S}$ be the unshifted
Deligne--Lusztig induction functor from $M$ to $H$ for the standard parabolic subgroup and $u$.

\begin{lemma}\label{ee:long}
Let $\mathbf{H}$ be a standard Levi subgroup in type $\mathsf{E}_8$,
let $\mathbf{M}$ be a standard Levi subgroup of $\mathbf{H}$,
and let $F$ be the Frobenius of size $q$ acting on the based
root datum of $\mathbf{H}$ by $-w_H$ after division by $q$.
Suppose that $p$ is odd, $p\nmid q$ and $\mathcal{S}$ is
the unshifted Deligne--Lusztig induction functor for $u=w_M w_H$
from $M=\mathbf{M}^{\dot u F}$ to $H=\mathbf{H}^F$.
Then there is a generator $Y_M$ of $\Kb(kM\text{-}\proj)$
such that $\mathcal{S} Y_M$ is self-orthogonal. In particular, if
$\mathbf{M}$ is proper in $\mathbf{H}$, $d=2$ and all ordinary
characters of a block $e$ of $H$ are $2$-cuspidal, then
$e\mathcal{S}=0$.
\end{lemma}

\begin{proof}
First work over the algebraic closure of $\mathbb{F}_p$.
Let $I$ be the set of simple roots of $\mathbf{M}$. The based
action $\delta=-w_H$ satisfies $u\delta(I)=I$, since $-w_M$
permutes $I$. Apply Theorem~\ref{th:longest}, whose functor
$\mathcal{R}_I$ is the unshifted functor $\mathcal{S}$. Take
$Y_M=T_M$ in that theorem. Then $\mathcal{S} Y_M[\ell(u)]$
is a summand of a finite direct sum of copies of the
self-orthogonal generator $T_H$, giving the first assertion.

If $d=2$, the connected centre of $\mathbf{M}$ is a $\Phi_2$-torus since $-w_M$ acts on it by $-1$. Its centraliser in $\mathbf{H}$ is $\mathbf{M}$, so $\mathbf{M}$ is $2$-split. On the Grothendieck group
of projective $kM$-modules, $e\mathcal{S}$ is zero under the stated
cuspidality hypothesis. Indeed lift the induction complex and
the projectives to a splitting modular system and take ordinary
characters, using injectivity for projective characters. The complex $e\mathcal{S} Y_M$ is perfect since the stabilisers for the left action on the Deligne--Lusztig variety are $r$-groups. Its class is zero, so the Euler characteristic of its derived endomorphisms is $0$. By self-orthogonality this is the dimension of its endomorphism space. Hence $e\mathcal{S} Y_M=0$. Since $Y_M$ generates $\Kb(kM\text{-}\proj)$, this gives the vanishing on the regular module and hence on all coefficients as in
Proposition~\ref{ee:quarter}. Extension of scalars to $k$
preserves the generator, its self-orthogonality and the vanishing.
Indeed tensoring with $k$ preserves summands and triangles, and
the Hom complexes of bounded complexes of finitely generated
projectives commute with extension of scalars.
\end{proof}

\begin{proposition}\label{ee:quadratic}
Let $G=E_8(q)$ and let $b$ be a block of $kG$ with abelian defect group $D$.
Suppose that $p$ is odd, $p\nmid q$, $\operatorname{ord}_p(q)=2$
and $b$ belongs to an isolated series, including the series for $1$.
Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:cyclicdef} it suffices to suppose that $D$ is
noncyclic. First specify the subpairs used here and at good primes
below. For $p\ge7$ choose a $d$-Jordan quasi-central cuspidal pair $(\mathbf{L},\lambda)$ such that the constituents of $R_{\mathbf{L}}^{\mathbf{G}}(\lambda)$ lie in $b$, by Kessar--Malle~\cite[Theorem~3.2(b),(d)]{KM25}. Thus $\mathbf{L}$ is $d$-split and $\lambda$ is in a $p'$-series. Since $p$ is good and $p\ge5$, $\lambda$ is $d$-cuspidal by Kessar--Malle~\cite[Remark~2.2(3)]{KM15}. The argument uses the following consequence, for
$d=1,2,3,4,6$, writing $L$ for the rational group and
$D_0=\Zent(\mathbf{L})^F_p$.
\begin{equation}\label{ee:subpair}
  D=D_0,\qquad \mathbf{L}=\Cent_{\mathbf{G}}(D),\qquad
  (D,e)\text{ is a maximal pair for }b ,
\end{equation}
after conjugacy, where $e$ is the block of $\lambda$. Here
$\Zent(\mathbf{L})$ is connected, as for every Levi subgroup of $\mathbf{G}$.

The assertion about the centraliser has a direct proof.
Use $I,R,A$ as in Proposition~\ref{ee:quarter}. If $\mathbf{L}=\mathbf{G}$, then $D_0=1$,
so suppose the defining $\Phi_d$-torus is nontrivial.
For $d=1,2$ the normalised operator preserving $I$ in the standard coordinates is respectively $1,-w_I$. Indeed the operator or its negative, respectively, fixes the defining torus pointwise. Both are in $W$ since $-1\in W(\mathsf{E}_8)$. The pointwise stabiliser is $W_I$, and the unique elements of $W_I$ sending $I$ to $I$ and to $-I$ are $1$ and $w_I$.
The $p$-torsion of the rational centre is therefore spanned
modulo $p$ by the fundamental coweights outside $I$. No root
outside $\Phi_I$ vanishes on it since all simple root
coefficients have absolute value at most $6$.

For $d=3,4,6$ the defining torus lies in a Sylow $\Phi_d$-torus,
a maximal torus of $\mathbf{G}$ by Lemma~\ref{ee:fulltor}.
This maximal torus centralises the defining torus, so lies in
$\mathbf{L}$. In coordinates for this maximal torus the normalised
operator has characteristic polynomial $\Phi_d^4$. The operator has finite order, so $\Phi_d$ annihilates it on both $R$ and $A$. Here $|I|\le6$ since the defining torus has dimension at least $2$.
For $d=3,6$ the restriction to $R$ up to sign has order dividing
$3$ and has no nonzero fixed vector. Thus there is no orbit of
size $3$ on the components, as summing translates of a root would give a
fixed vector. All components have even rank and types
$\mathsf{A}_2,\mathsf{D}_4,\mathsf{E}_6$ only. Indeed on $\mathsf{A}_n$ an automorphism of order $3$ acts by a permutation on $n+1$ letters, and a permutation with more than one orbit fixes a nonzero vector in the reflection representation. On $\mathsf{D}_6$ an element of order $3$ is a signed permutation, each of whose cycles has a fixed vector.
The inverse Cartan matrices show that $3$ times the squared length of
each projected root is integral (the weight lattice of $\mathsf{D}_4$ has integral
squared lengths).
For $d=4$ the square is $-1$ and $p\ge13$. The components
are preserved or paired. Among components of type $\mathsf{A}_n$ only pairs with $n\le3$ are possible. On a single $\mathsf{A}_1$ the square is $1$, and for $n\ge2$ the square of an automorphism belongs to $W(\mathsf{A}_n)$, which does not contain $-1$.
Unpaired components therefore have types $\mathsf{D}_4,\mathsf{D}_6$ or $\mathsf{E}_6$,
since their ranks are even. For the projections on $\mathsf{D}_4,\mathsf{D}_6$ twice
the squared length is integral, and for $\mathsf{E}_6$, $3$ times the squared
length is integral. On a pair of components of type $\mathsf{A}_n$ the same
holds with multiplier $n+1$. Since the total rank is at most $6$,
there exists a positive integer $m_1\le6$ divisible by each of these factors.
If $a$ is the squared length of the projection on $A$ of a root outside $\Phi_I$, then $0<a\le2$. For $d=3,6$, $3a\in\{1,\ldots,6\}$, and for $d=4$, $m_1a\in\{1,\ldots,12\}$. Thus $a$ is a unit at $p$. The determinant of the Cartan matrix on $I$ is prime
to $p$ in each case.
The isotropic eigenspace argument of
Proposition~\ref{ee:quarter} shows that no root outside
$\Phi_I$ vanishes on $D_0[p]$.
This proves $\Cent_{\mathbf{G}}^{\circ}(D_0)=\mathbf{L}$ for all five
orders. Connectedness follows from Kessar--Malle~\cite[Lemma~7.2]{KM}.

Since $p$ is good, the result of Cabanes--Enguehard~\cite[Theorem~2.5]{CE99} gives the inclusion of connected subpairs at $1$ and $D_0$. Indeed $p\mid\Phi_d(q)$, so $\mathbf{L}$ is an $E_{q,p}$-split Levi subgroup for $E_{q,p}=\{i\ge1\mid\Phi_i(q)\equiv0\bmod p\}$, and the preceding argument gives $\Cent_{\mathbf{G}}(D_0)=\mathbf{L}$. The induced block is $b$ by the choice of $\lambda$, since $R_{\mathbf{L}}^{\mathbf{G}}(\lambda)$ has nonzero degree by \cite[Proposition~10.2.9]{DM20}. The centraliser is connected, so \cite[Proposition~2.2(v)]{CE99} gives $(1,b)\le (D_0,e)$.

To verify that $e$ has defect group $D_0$, apply the condition
on quasi-central defect to the Jordan correspondent of $\lambda$ as in Kessar--Malle~\cite[Definitions~2.1 and~2.12]{KM15}.
Let $s_L$ index the series of $\lambda$ in the dual group and
write $t=|s|$. By~\cite[Remark~11.3 and Theorem~11.4]{ar0201146},
$s_L$ is conjugate to $s$ in the rational dual group of $\mathbf{G}$,
so $|s_L|=t\le6$. The group
$\mathbf{C}=\Cent_{\mathbf{L}^*}(s_L)$ is connected by
Steinberg's theorem, see~\cite[Remark~11.2.2(ii)]{DM20}. The claim is that
\[
              \Zent(\mathbf{C})^F_p=\Zent(\mathbf{L}^*)^F_p .
\]
First every element $z$ of the group on the left belongs to the
connected centre of $\mathbf{C}$. Indeed
$\Cent_{\mathbf{L}^*}(z)$ is a Levi subgroup by Kessar--Malle~\cite[Lemma~7.2]{KM},
and has connected centre as a Levi subgroup of
adjoint $\mathsf{E}_8$. It contains $\mathbf{C}$, so its centre contains
$z$, commutes with $s_L$ and is central in $\mathbf{C}$.
On connected centres the $\Phi_d$-tori agree by Jordan
cuspidality. The only cyclotomic factors contributing to the $p$-part of the order of a rational torus are $\Phi_{dp^i}(q)$ for $i\ge0$. For $i>0$ their degrees exceed $8$ unless $p=7$ and $d=1,2$.
In these two orders the lattice operator in standard coordinates
for the $d$-split Levi subgroup is respectively $1,-w_I$, as proved above. In coordinates for a rational maximal torus containing $s_L$ the operator is therefore $\pm x$ with
$x\in W_I$. Thus $x$ acts on $\langle s_L\rangle$ by a power,
and $x^{\varphi(t)}$ fixes $s_L$. Here $\varphi$ denotes
Euler's function. Its value is prime to $7$ since $t\le6$, and the stabiliser
of $s_L$ is $W(\mathbf{C})$ by connectedness. Hence the operator
on the connected centre of $\mathbf{C}$ has order prime to $7$,
so neither $\Phi_7$ nor $\Phi_{14}$ occurs. This proves the claim.

The centres of the derived groups of $\mathbf{L}$ and $\mathbf{L}^*$ have rational order prime to $p$. The only possible obstruction is
$p=7$ with a factor $\mathsf{A}_6$ in the Levi subgroup. This factor could occur
only once and the diagram acts by a sign on its centre. Thus
a rational $7$-part would require $d=1,2$.
Lift the projective image of $s_L$ on this factor to $\mathrm{GL}_7$. It has at most $t$ distinct eigenvalues since its $t$-th power is scalar. Frobenius permutes the eigenvalues by the $q$-power for $d=1$ and the $(-q)$-power for $d=2$, up to a common scalar. There must be just one orbit. Otherwise the torus of scalars on the eigenspaces, modulo common scalars, contributes at least one extra $\Phi_d$ to the connected centre of $\mathbf{C}$. On its cocharacters the normalised
Frobenius is the permutation with sign $+$ for $d=1$, $-$ for $d=2$. The multiplicity of this sign as an eigenvalue is the number of orbits minus $1$, by taking vectors constant on each orbit modulo the constant vectors. This contradicts the centre condition in Jordan cuspidality. These multiplicities are preserved by central isogenies since the calculation takes place on cocharacter lattices tensored with $\mathbb{Q}$.
The eigenvalues thus have equal multiplicities, and $7$ is prime,
so the lift is scalar, since there are fewer than $7$ distinct eigenvalues. Hence $\mathbf{C}$ contains the entire $\mathsf{A}_6$ factor. But $\mathbf{C}^F$ then has no unipotent $d$-cuspidal character. Indeed in $\mathrm{GL}_7(q)$ and $\mathrm{GU}_7(q)$ take respectively the tori of Weyl group types $1$ and $w_0$, where $w_0$ is the longest element of the symmetric group. Their images in the adjoint factor have type $\Phi_d^6$. In each case the coefficient of the unipotent character indexed by $\chi\in\mathrm{Irr}(\mathfrak{S}_7)$ in Deligne--Lusztig induction of the trivial character of the torus is $\pm\chi(1)$, by Digne--Michel~\cite[Lemma~11.7.1 and Theorem~11.7.2]{DM20}. The corresponding coefficient is nonzero both for the adjoint factor and for its inverse image in $\mathbf{C}$ by~\cite[Proposition~11.3.8 and its proof]{DM20}, using the same flag varieties. On the other factors choose tori giving the required unipotent constituents. The resulting maximal torus lies in the proper $d$-split Levi subgroup centralising its $\Phi_d$-torus. Transitivity therefore contradicts $d$-cuspidality.

Consequently the centre of the derived group of $\mathbf{C}$
also has rational order prime to $p$, since its rational
$p$-part would lie in
$\Zent(\mathbf{L}^*)^F_p\cap [\mathbf{L}^*,\mathbf{L}^*]^F$ by
the claim. Now $\mathbf{C}^F$ splits off its central $p$-part.
Indeed use the isogeny from $\Zent^\circ(\mathbf{C})$ to
$\mathbf{C}/[\mathbf{C},\mathbf{C}]$. Its kernel on rational points
has order prime to $p$ by the preceding argument, and its cokernel
on rational points has the same order since the two isogenous
tori have the same number of rational points. As already
seen, $\Zent(\mathbf{C})^F_p$ lies in the connected centre.
Thus projection to the $p$-part of $(\mathbf{C}/[\mathbf{C},\mathbf{C}])^F$ followed by the inverse on $p$-parts is a retraction. The subgroup $[\mathbf{C},\mathbf{C}]^F$ has index prime to $p$ in its kernel. The unipotent Jordan correspondent of $\lambda$ has
constituents of central defect on this derived subgroup. Thus
those constituents have defect $0$ and the irreducible character on the
complementary factor has defect $0$ by Clifford theory.
The Jordan degree formula~\cite[Proposition~11.5.6]{DM20} now gives
\[
        |L|_p/\lambda(1)_p=|\Zent(\mathbf{C})^F|_p=|D_0|,
\]
since the cocharacter lattices of the two Levi centres become dual over $\mathbb{Q}$ and hence give the same order polynomial. The same splitting gives $L=D_0\times L_0$, where $L_0$ is the kernel of the retraction. Thus the factor of $\lambda$ on $L_0$ has defect $0$, so $e$ has defect group $D_0$. Choose a maximal pair containing $(D_0,e)$ with first component $D$. As $D$ is abelian, it centralises $D_0$, and the inclusion of pairs then gives a Brauer pair of $e$ at $D$ in $L=\Cent_G(D_0)$. Thus $D=D_0$. This proves~\eqref{ee:subpair}. The ordinary characters in $e$ are all $d$-cuspidal. Indeed they are twists of $\lambda$ by characters of $D_0$ inflated along the retraction. These characters factor through the rational points of
$\mathbf{L}/[\mathbf{L},\mathbf{L}]$. As in the proof of
Proposition~\ref{ee:quarter}, projection of the parabolic cover
to this torus shows that twisting commutes with Deligne--Lusztig
induction upon restriction of the character to the inducing subgroup.

Take now $d=2$. For $p=3,5$ use the Brauer pairs obtained
above from the Ennola duals of the split cases in Kessar--Malle~\cite[\S\S6.2--6.3, Tables~6 and~7, Propositions~6.7, 6.10 and~6.11]{KM}, with \cite[Proposition~6.9 and Table~8]{KM25} at $3$ and \cite[Table~5 and Theorem~6.5]{KM25} for $t=6$ at $5$. In the cases of noncyclic abelian defect the $2$-cuspidal character has central defect. The numbering follows that of the split tables whenever the semisimple class in question occurs.
For $p=3$ and $s\ne1$ the blocks of noncyclic abelian defect
occur in cases $11,13,15,16,17$ of Table~6. The derived
types are $\mathsf{D}_6,\mathsf{A}_3^2,\mathsf{A}_1^4,\mathsf{D}_4\mathsf{A}_1,\mathsf{D}_6$, respectively.
For $p=5$ the corresponding cases are $2,4,5,8,9,11,12,14,15$ and $17$--$21$ of Table~7 and $2$--$4$ of the supplementary Table~5. Their derived types are among $\mathsf{A}_1^i$ $(2\le i\le4)$, $\mathsf{D}_4,\mathsf{D}_4\mathsf{A}_1,\mathsf{D}_6,\mathsf{E}_6$.
In the identity series there is no such case at $3$. At $5$ one obtains the pair of type $\mathsf{D}_4$ and the two pairs of type $ {}^2\mathsf{E}_6$, by Kessar--Malle~\cite[Proposition~8.3 and Table~10]{KM} and Brou\'e--Malle--Michel~\cite[Table~1, cases~39--41]{BMM93}.
Thus the centre of the derived group again has order prime to $p$, and the same splitting and cuspidality assertions hold. In particular~\eqref{ee:subpair} holds by the argument for Brauer pairs at the bad primes above. The sign change does not affect the centraliser calculation of Kessar--Malle~\cite[Lemmas~6.6 and~6.9]{KM}. In both cases the fundamental coweights outside $I$ span the rational $p$-torsion of the centre modulo $p$. The Levi types for the unipotent cases also occur in~\cite[Table~7]{KM}.

In the notation of Proposition~\ref{ee:quarter} this gives
$c=-w_I$ for every $p$ by the pointwise stabiliser argument
above, and $\kappa=-2$. Every wall change in the proof of
\eqref{ee:conj} is allowed. Indeed $c$ has every positive root
outside $\Phi_I$ as a left inversion, so $y=w_I w_{I^+}$ is an initial factor in a reduced expression for $c$. After crossing the wall, $y^{-1}cy=-w_{I'}$ has the same length since $y I'=I$. Thus moving $y$ to the right gives another reduced expression.
The formula for $N/L$ in terms of $I$ and $c$, the fixed
point argument and the calculation through~\eqref{ee:mterm},
including its terms from the normaliser, still apply. If $I=\varnothing$ one can
also apply Lemma~\ref{reg:torus} directly.

For a term outside the normaliser there is the relation $wc h=r c w$, hence
\[
                w_I h=w^{-1}r w_I w
                   \ \in\ W_I\cap w^{-1}W_Iw=W_J.
\]
Now $ch=-w_Ih$ permutes the simple roots in $J$, so $w_Ih$ carries $J$ to $-J$. Thus $w_Ih=w_J$, $ch=-w_J$ and $u=chc^{-1}=w_Jw_I$. Since $w$ does not normalise $W_I$, $J$ is a proper subset of $I$. Every ordinary character of $e$ is $2$-cuspidal. Lemma~\ref{ee:long} therefore gives $e\mathcal{S}=0$ for induction from the Levi subgroup corresponding to $J$ to that corresponding to $I$.
The estimate~\eqref{ee:estimate} and Lemma~\ref{sm:toruscompat}
prove the proposition.
\end{proof}

\subsection{The remaining isolated series at good primes}\label{gr:16.6}

Suppose $p\ge7$. The invariant degrees of $W$ are
$2,8,12,14,18,20,24,30$. Thus it suffices to consider
\[
                      d=1,2,3,4,5,6,8,10,12.
\]
For any other order at most one degree is divisible by $d$, and none is divisible by $dp$. Indeed $d\mid p-1$, and among the degrees only $14$ has a prime divisor at least $7$, and $7d\mid14$ forces $d=1,2$. If $p\mid |G|$, then $|G|_p=\Phi_d(q)_p$. Choose $z\in G$ of order $p$. By Kessar--Malle~\cite[Lemma~7.2]{KM}, $\Cent_{\mathbf{G}}(z)$ is a Levi subgroup. Its centre is a torus containing $z$, so the order polynomial of this torus has a factor $\Phi_{dp^i}$ with $i\ge0$. For $i>0$ the degree exceeds $8$. The $\Phi_d$-subtorus thus has order $\Phi_d(q)$ on rational points, since even one such factor accounts for $|G|_p$. Its rational $p$-part is a Sylow subgroup. Here the $q^{-1}$-eigenspace of the normalised Frobenius on the cocharacter lattice modulo $p$ has dimension $1$, so the Sylow group is cyclic.

For $d=5,8,10,12$ choose a Sylow $p$-subgroup $P$ containing $D$. By Lemma~\ref{ee:fulltor} it is abelian of rank $2$. Thus $D[p]=P[p]$ by noncyclicity, so $\Cent_G(D)$ is the same torus as $\Cent_G(P[p])$. Every block of this torus has defect group $P$. Since the block in a maximal pair at the abelian group $D$ has defect group $D$, $D=P$. This settles these four
orders for all semisimple classes. The cases $d=1,2$ have been treated.

Let $d=3,4,6$ and suppose that $s\ne1$ is isolated.
Use~\eqref{ee:subpair}. Since $\Zent(\mathbf{G})=1$ and $D\ne1$, the pair $(\mathbf{L},\lambda)$ is proper. Thus $d$ is relevant in the sense of Hollenbach~\cite[Definition~2.9]{ar190510754}. Use~\cite[Theorem~3.9, Table~7 and Proposition~3.11]{ar190510754}, including $q=2$, with the numbering of arXiv:1905.10754v2. The numbers refer to the parts of Table~7 for $d=3$ and $d=4$ respectively. For $d=6$ use the Ennola duals of the cases for $d=3$ with the same numbering, as in~\cite[p.~10]{ar190510754}. The third column gives the type of $I$.
\[
\begin{array}{c|l|c|c}
 d&\text{cases in Table~7}& I &\text{action on }I\\ \hline
 3,6&5&\varnothing&1\\
    &1,21,30&\mathsf{A}_2&1\text{ or opposition}\\
    &6,8&\mathsf{D}_4&\text{triality}\\
    &10,11,18,25,35,36&\mathsf{A}_2^2&1\text{ or opposition}\\ \hline
 4&28,45&\varnothing&1\\
    &1,2,4,7,11,12,17,18,33,36,46&\mathsf{D}_4&1\\
    &10,16&\mathsf{A}_1^2&(12)\\
    &22,25,39,42&\mathsf{A}_1^4&(12)(34)
\end{array}
\]
For $\mathsf{A}_2$ and $\mathsf{A}_2^2$ the actions for $d=3$ and $d=6$ are respectively the identity and opposition on each component. Calculate the multiplicities of $\Phi_d$ independently of the exponents in the table. The defining $\Phi_d$-torus of $\mathbf{L}$ lies in a Sylow $\Phi_d$-torus,
which is a maximal torus of $\mathbf{G}$ by the degree calculation
of Lemma~\ref{ee:fulltor}. This torus lies in $\mathbf{L}$ and
its rational cocharacter space has only primitive $d$-eigenvalues
for normalised Frobenius. Thus so does the connected centre of
$\mathbf{L}$, of dimension $8-|I|$. In particular the exponent
is $(8-|I|)/2$, giving $4$ in case~45 at $d=4$, and $2$ for
$\mathsf{A}_2^2$ also in cases~10 and~11 at $d=3$. In case~40 at $d=4$ the derived type $\mathsf{D}_6$ leaves only one factor $\Phi_4$. Each factor $\Phi_d$ contributes one dimension to the $q^{-1}$-eigenspace modulo $p$ since $d\mid p-1$. By~\eqref{ee:subpair} this eigenspace is $D[p]$, so all cases omitted from the above list for these orders give cyclic or trivial defect.

The cases where $\mathbf{L}$ is a torus follow from Lemma~\ref{ee:fulltor}. For $d=4$
the remaining types are exactly those of Proposition~\ref{ee:quarter}. The proof there uses the centraliser of $D$, the action on the simple roots and the centre, central defect and $4$-cuspidality. These hypotheses hold by~\eqref{ee:subpair}, its proof and the table, and $p\ge13$. Hence the same proof applies.

For $d=3,6$ use the same calculation through~\eqref{ee:mterm}.
Again $c+c^{-1}=\kappa$ on $A$ and the centraliser assertion
is in~\eqref{ee:subpair}. In the $\mathsf{A}_2^i$ cases the calculation with roots is particularly short. By the inverse Cartan matrix the projection onto $A$ of a root outside $\Phi_I$ has squared length a positive multiple of $1/3$ at most $2$, hence a unit at $p$.

For a position $w$ outside the normaliser use
$U=\operatorname{pr}_R(w^{-1}A)$ as in
Proposition~\ref{ee:quarter}. The normalised operator on the
Levi subgroup $\mathbf{M}$ corresponding to $J$ is $ch$ in these coordinates. Write $M=\mathbf{M}^{\dot u\dot c F}$ with $u=chc^{-1}$ as there. The operator $ch$ acts as $c$ on $A$ and preserves $U$, which is defined over $\mathbb{Q}$ by the
projection formula and is nonzero and perpendicular to $J$ in $R$. On $U$ the sum of this operator and its inverse is $\kappa$, by $wch=rcw$ and orthogonal projection as in Proposition~\ref{ee:quarter}. Thus $A\oplus U$ lies in the cocharacter space of the connected centre of $\mathbf{M}$, with at least one more factor $\Phi_d$ than on $A$ alone. Let $s_L$ be the semisimple element indexing the series of the cuspidal character. Except in case~6 one has
\[
                 |\Cent_{\mathbf{L}^*}(s_L)^F|_p=|D|
\]
in the corresponding rational coordinates. Indeed at $d=3$ the table
gives in addition to the central factors just split tori and
split $\mathsf{A}_1$ factors in the $\mathsf{A}_2^i$ cases, and $\Phi_6$ with
a unitary factor of degree $3$ in case~8. The latter contributes only factors of $q$, $q^2-1$ and $q^3+1$ to the order. For $d=6$ the extra tori have types $\Phi_2$ or $\Phi_3$ and the unitary factor becomes split, with $q^3-1$ in place of $q^3+1$. None of these additional factors is divisible by $p$.

Use Lang's theorem in $\mathbf{L}$ to realise $M$ as a rational Levi subgroup of $L$. The rational points of the connected centre of the dual Levi subgroup $\mathbf{M}^*$ have the same order as those for $\mathbf{M}$, so their $p$-part is larger than $|D|$. The centraliser of each rational semisimple element of
$\mathbf{M}^*$ contains $\Zent(\mathbf{M}^*)^F$. Hence no such
element is conjugate to $s_L$ under $(\mathbf{L}^*)^F$. By Bonnaf\'e--Rouquier~\cite[Remark~11.3 and Theorem~11.4]{ar0201146}, Deligne--Lusztig induction from each sum of blocks of $M$ associated with a semisimple $p'$-class has zero projection onto $e$. This gives $e\mathcal{S}=0$ on all coefficients.

In case~6 of Table~7, $\Cent_{\mathbf{L}^*}(s_L)=\mathbf{L}^*$. By Digne--Michel~\cite[Proposition~11.4.8]{DM20}, $\lambda$ is the twist of a unipotent $d$-cuspidal character for the corresponding triality group by the linear character $\xi$ associated with $s_L$. The argument uses the $d$-cuspidal characters in cases~44 and~54 of Brou\'e--Malle--Michel~\cite[Table~1]{BMM93} for $d=3$ and $6$, respectively. Since $s_L$ has order prime to $p$, so does $\xi$. It factors through $(\mathbf{L}/[\mathbf{L},\mathbf{L}])^{\dot c F}$ by duality of this torus with $\Zent(\mathbf{L}^*)$. Write $\xi_M$ for the character of $M$ obtained by composition with the map to this rational torus, and use the same notation after reduction modulo $p$.

Choose $\dot u$ in the derived group of $\mathbf{L}$. Write $\mathbf{V}$ for the unipotent radical of the standard parabolic subgroup of $\mathbf{L}$ with Levi subgroup $\mathbf{M}$. The two Frobenius endomorphisms agree on the quotient torus. For $g\mathbf{V}$ on the cover for $\mathcal{S}$ the condition $g^{-1}(\dot c F)(g)\in\mathbf{V}\dot u(\dot c F)(\mathbf{V})$ gives a rational image $\bar g$ in this torus. Multiplication by $\xi(\bar g)$ intertwines left multiplication by $l\in L$ with $\xi(l)l$ and right multiplication by $m\in M$ with $\xi_M(m)m$. Balancing over $kM$ gives
\[
   \mathcal{S}(\xi_M\otimes Z)\simeq \xi\otimes\mathcal{S}(Z)
\]
for every bounded complex $Z$ of $kM$-modules. This reduces the vanishing to the triality calculation in Proposition~\ref{ee:quarter}.

This proves~\eqref{ee:estimate}. Apply
Lemma~\ref{sm:toruscompat}, with the simultaneous isomorphisms
of~\eqref{ee:conj} for composites of field and inner automorphisms which preserve the maximal pair. This includes a semisimple element of order $5$ preserved by a field automorphism only up to Weyl conjugacy. The isomorphism is semilinear on the right for the action of the composite on $D$.

\begin{proposition}\label{ee:conclusion}
Let $G=E_8(q)$ and let $b$ be a block of $kG$ satisfying~\eqref{eq:sector}.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b$ belongs to an isolated series, then $b$ satisfies~\eqref{eq:brauercompat}.
\item In every other series it suffices to prove~\eqref{eq:brauercompat}
for the corresponding block $b_L$ of $L=\mathbf{L}^{F_q}$, where
$\mathbf{L}$ is dual to the smallest Levi subgroup containing
the centraliser of the semisimple element of the series.
The blocks $b,b_L$ have a common defect group up to conjugacy.
\end{enumerate}
\end{proposition}

\begin{proof}
The assertion is the condition of~\cite[(1.1)]{GradedReduction}. The isolated elements include the identity. For $p=2$ all blocks in isolated series with abelian defect have cyclic defect, so Proposition~\ref{prop:cyclicdef} applies. For $p=3$, $d=1,2$, and for $p=5$, $d=1,2,4$. Apply the split argument, Propositions~\ref{ee:quarter} and~\ref{ee:quadratic} and, for the remaining orders at good primes, Lemma~\ref{ee:fulltor} and the preceding calculation. The simultaneous action is on the two blocks themselves, as required by Corollary~\ref{cor:cyclic}. For the nonisolated series use Lemmas~\ref{dnew:angle} and~\ref{dnew:square} as at the beginning of this section.
\end{proof}

\section{The sporadic simple quotients}\label{sec:sporadic}\label{gr:17}
Write $\mathbb{B}$ and $\mathbb{M}$ for the Baby Monster and the Monster, respectively, and $m.S$ for the cover of $S$ with centre of order~$m$. The block numbers follow the ordinary character tables of the GAP Character Table Library~\cite{CTblLib}. Let $k(b)$ be the number of ordinary irreducible characters in $b$ and let $\ell(b)$ be the number of isomorphism classes of simple $kGb$-modules.
The complexes constructed over $\overline{\mathbb{F}}_p$ extend to $k$. The blocks and the simple modules correspond under extension of scalars since the ground fields are algebraically closed. Extension of scalars preserves the identities for a tilting complex and its inverse and commutes with the projections defining the Brauer maps.

\subsection{The groups and the blocks}\label{gr:17.1}
Every perfect central extension of a nonabelian simple group is a quotient of its universal central extension. The Schur multipliers of the sporadic simple groups are cyclic. Thus each divisor of the order of the multiplier determines a unique quotient with centre of that order. By the list of multipliers in the ATLAS~\cite[Table~1, The sporadic groups]{Atlas85} there are $47$ possibilities for $G$, including the $26$ simple groups. For each $G$ take the primes dividing $|G|$ but not $|\Zent(G)|$. The resulting $272$ pairs $(G,p)$ give $12998$ blocks.

Since $p$ does not divide $|\Zent(G)|$, the ordinary irreducible characters in a block lie over the same linear character of $\Zent(G)$. Compute its kernel from the character values on the classes of length~$1$. The requirement of faithfulness in~\eqref{eq:sector} excludes $4276$ blocks. A further $8550$ have defect groups of order at most~$p$, so Proposition~\ref{prop:cyclicdef} applies. For each remaining block of defect $d$ compute the height $v_p(\chi(1))-v_p(|G|)+d$ of every ordinary irreducible character $\chi$ in the block. In $108$ blocks at least one height is positive. By Kessar and Malle~\cite[Theorem~1.1]{KM}, the defect groups of these blocks are nonabelian. This leaves $12998-4276-8550-108=64$ blocks.

\begin{center}
\begin{tabular}{crrrrrr}
\toprule
$p$&$G$ simple&$\Zent(G)\ne1$&equivalence alone&invariance required&$\sum k(b)$&$\sum\ell(b)$\\
\midrule
$2$&$7$&$0$&$7$&$0$&$36$&$25$\\
$3$&$16$&$4$&$11$&$9$&$168$&$124$\\
$5$&$13$&$15$&$22$&$6$&$512$&$392$\\
$7$&$6$&$2$&$8$&$0$&$216$&$183$\\
$11$&$1$&$0$&$1$&$0$&$50$&$45$\\
\midrule
Total&$43$&$21$&$49$&$15$&$982$&$769$\\
\bottomrule
\end{tabular}
\end{center}
The middle columns distinguish the blocks for which a two-sided tilting complex suffices from those for which the complex must also be invariant under the action of an outer automorphism on both algebras.

\begin{proposition}\label{prop:sporadic}
Let $G$ be quasisimple with sporadic simple quotient and centre of order prime to $p$, and let $b$ satisfy~\eqref{eq:sector}. If $p=2$, then $b$ satisfies~\eqref{eq:brauercompat}. For $p$ odd it suffices to construct a two-sided tilting complex between $kGb$ and $k\Norm_G(D)b'$ for each block in the list. For a block with an asterisk the additional condition is invariance in the derived category under conjugation on both groups by a representative of the nontrivial outer automorphism that stabilises $D$.
\end{proposition}
\begin{proof}
By Lyons~\cite[Theorem~1.1 and Table~1]{Lyons}, the outer automorphism group of a sporadic simple group has order at most~$2$. By the injection in the proof of Corollary~\ref{cor:hall}, the same bound holds for the covers. For $p=2$ every action of odd order is therefore inner. After the cases of cyclic defect, the seven blocks listed for $p=2$ have defect groups of order at most~$8$. When the defect group is abelian, apply Eaton~\cite[Corollary~1.2]{Eaton}. For Klein four defect groups one can also apply Huang~\cite[Theorem~3]{Huang}.
If the equivalence is defined over a splitting complete discrete valuation ring, then reduce a tilting complex and its inverse modulo the maximal ideal. The identities for the inverse complexes hold after reduction since the terms are projective on both sides. By Corollary~\ref{cor:cyclic}, an equivalence without any further invariance condition suffices.

Suppose that $p$ is odd. In $22$ cases the outer automorphism group is trivial. In another $14$ the nontrivial outer automorphism interchanges $b$ with a different block. In both cases the stabiliser of $b$ acts by inner automorphisms. For each group with a nontrivial outer automorphism determine its action on blocks as follows. Induce each $\chi\in\mathrm{Irr}(G)$ to the extension in which $G$ has index~$2$ and restrict back to $G$. The restriction is $\chi+{}^t\chi$ for any $t$ outside $G$. This determines the conjugate of $\chi$ and hence the image of the block containing $\chi$. The groups and the fusions of conjugacy classes are specified in Appendix~\ref{app:outer}.

Of the remaining $21$ blocks, six have two covering blocks in the extension of index $2$. At $3$ these are block $2$ of $\mathrm{HN}$ and the principal
block of $\mathrm{HS}$. At $5$ they are the principal blocks of
$\mathrm{Fi}_{22}$, $\mathrm{Fi}_{24}'$ and $\mathrm{Suz}$, and
block $3$ of $\mathrm{Fi}_{24}'$. Write $c_+,c_-$ for the
idempotents of the two covering blocks. The nontrivial linear
character of the quotient interchanges them, since otherwise
they would both lie in $kG$, contrary to the primitivity of $b$.
Thus $v=c_+-c_-$ is central of nonidentity degree with $v^2=b$.
Its Brauer image is central in the group algebra of the
normaliser of $D$ in the extension and has square $b'$.
As in Section~\ref{gr:15.10}, the action on both block
algebras is inner. Thus every two-sided tilting complex is
invariant. For these six blocks and the last $15$ now apply
Corollary~\ref{cor:cyclic}.
\end{proof}

\subsection{The list of blocks}\label{gr:17.2}
Write $G[i]$ for block $i$ of $G$. An asterisk indicates that invariance is also required as in Proposition~\ref{prop:sporadic}.
\begin{center}\small
\begin{tabular}{@{}c p{.89\linewidth}@{}}
\toprule
$p$ & Blocks\\\midrule
$2$ & $\mathrm{Co}_3[2]$, $\mathrm{Fi}_{24}'[2]$, $\mathrm{HS}[2]$, $J_1[1]$, $J_2[2]$, $M_{12}[2]$, $\mathrm{Ru}[2]$.\\[3pt]
$3$ & $2.\mathrm{HS}[7]^*$, $2.M_{22}[6]^*$, $4.M_{22}[10,11]$, $\mathbb{B}[2,3,6]$, $\mathrm{Co}_1[3]$, $\mathrm{Fi}_{24}'[2]^*$, $\mathrm{HN}[2]$, $\mathrm{HS}[1,2^*]$, $\mathrm{He}[2]^*$, $J_4[6]$, $M_{11}[1]$, $M_{22}[1]^*$, $M_{23}[1]$, $\mathrm{O'N}[1^*,2^*]$, $\mathrm{Suz}[2]^*$.\\[3pt]
$5$ & $2.\mathrm{Fi}_{22}[39]^*$, $2.J_2[6]^*$, $2.\mathrm{Suz}[19]^*$, $3.\mathrm{Fi}_{22}[39,40]$, $3.\mathrm{Fi}_{24}'[45,46,47,48]$, $3.\mathrm{Suz}[18,19]$, $6.\mathrm{Fi}_{22}[107,108]$, $6.\mathrm{Suz}[59,60]$, $\mathbb{B}[2,8]$, $\mathrm{Co}_1[3]$, $\mathrm{Fi}_{22}[1]$, $\mathrm{Fi}_{23}[1,2]$,
$\mathrm{Fi}_{24}'[1,2^*,3]$, $\mathrm{He}[1]^*$, $J_2[1]^*$, $\mathbb{M}[4]$, $\mathrm{Suz}[1]$.\\[3pt]
$7$ & $2.\mathbb{B}[73]$, $2.\mathrm{Co}_1[46]$, $\mathbb{B}[1,2,4]$, $\mathrm{Co}_1[1]$, $\mathbb{M}[2]$, $\mathrm{Th}[1]$.\\[3pt]
$11$ & $\mathbb{M}[1]$.\\
\bottomrule
\end{tabular}
\end{center}

There are $61$ blocks of defect $2$. For a block with cyclic
defect group the bound $\ell(b)\le p-1$ would follow by
\cite[Theorem~8.6]{Sam14}, whereas $\ell(b)>p-1$ in each of
the $61$ cases. Thus $D\cong C_p\times C_p$. Let $E$ be the
inertial quotient acting on $D$. For $1\ne x\in D$ the
stabiliser $E_x$ acts faithfully on $D/\langle x\rangle$,
since the kernel is a $p$-group and $E$ is a $p'$-group.
Fix a maximal Brauer pair with first component $D$. As shown in Appendix~\ref{app:ordinary}, the block of $k\Cent_G(x)$ in the corresponding subsection
at $x$ has $|E_x|$ simple modules up to isomorphism. Thus
Brauer's formula~\cite[Theorem~1.37]{Sam14} gives
\[
                  k(b)-\ell(b)=\sum_{x\in(D-\{1\})/E}|E_x|.
\]
The calculation also gives the multiplicity of $p$ as an elementary divisor of the Cartan matrix in Appendix~\ref{app:ordinary}. This multiplicity and the formula for $k(b)-\ell(b)$ determine the subgroup $E$ up to conjugacy in $53$ of the $61$ cases. Appendix~\ref{app:planes} distinguishes the remaining eight cases. These calculations concern the possible algebras of the Brauer correspondents. It remains to construct complexes for the blocks of $G$.

\subsection{From stable equivalences to derived equivalences}\label{gr:17.3}
Suppose that a bimodule induces a stable equivalence of Morita type between two blocks of positive defect. Pass to basic algebras $R,S$ and remove the direct summands of both bimodules which are projective as bimodules. The algebras are symmetric with separable semisimple quotients and no semisimple summands. By Hu and Xi~\cite[Lemma~3.1(5),(6)]{ar14127301} applied to the opposite algebras, the image of a simple module is indecomposable. Thus if it is isomorphic in the stable category to a simple module, the two modules are isomorphic. Choose pairs of simple modules corresponding in this way. They correspond also under the inverse equivalence. Let $e$ and $f$ be the sums of the primitive idempotents for the remaining simple modules on the two sides. When $e,f\ne0$, by Hu and Xi~\cite[Lemma~3.4]{ar14127301} there is a stable equivalence of Morita type between $eRe$ and $fSf$. If both algebras are changed by derived equivalences, compose first with the inverse equivalence on the source and last with the equivalence on the target.

For symmetric algebras the Nakayama functor is isomorphic to the identity. Thus the idempotents satisfy the stability hypothesis of Hu and Xi~\cite[Theorem~1.2]{ar14127301}. By this theorem the original stable equivalence lifts to a derived equivalence if the induced equivalence between $eRe$ and $fSf$ does. Let $\Xi$ be a stable equivalence of Morita type from $eRe$ to a self-injective algebra, induced by a derived equivalence. By Hu and Xi~\cite[Proposition~4.5]{ar14127301} there are an algebra $R'$ derived equivalent to $R$ and an idempotent $e'\in R'$ such that the induced stable equivalence from $e'R'e'$ to $eRe$ followed by $\Xi$ lifts to a Morita equivalence. Appendix~\ref{app:lifting} extends the derived equivalences given by tilting complexes for $eRe$ and $fSf$ without changing the correspondences between the simple modules already paired. In a minimal complex for each such extension, the terms in nonzero degrees are projective bimodules supported on the corresponding idempotents on both sides, by the argument in that appendix.

Before restricting a module, remove its projective summands, since a projective module belonging to an omitted idempotent need not remain projective on restriction. If the image of a module without projective summands under the tensor functor had a projective summand belonging to an omitted idempotent, projection onto the top of that summand would give by adjunction~\cite[Lemma~3.1(1)]{ar14127301} a nonzero map to the corresponding simple module factoring through a projective. Indeed, the adjoint map factors through the image of the projective summand under the adjoint functor, which is projective. It therefore lifts to a map to the projective cover of the corresponding simple module. This lift is surjective by Nakayama's lemma and splits, a contradiction. Projective summands belonging to $e$ or $f$ may therefore be left in the image. Before discarding a perfect complex check that its restriction is still perfect.

Write $\underline{\Hom}(X,Y)$ for the space of module maps
modulo maps through projectives. To restrict a morphism given in
this quotient, one must check that the discarded maps still factor
through projectives after restriction. Suppose the images of $X,Y$
under the given stable equivalence have already been determined.
If $\dim_k\underline{\Hom}(X,Y)=1$, any two nonzero morphisms
between the corresponding objects in the stable category differ by a scalar. Rescaling
the target gives an isomorphism of triangles, hence of the cones.

For a map between direct sums there is a further condition.
Join a source summand to a target summand for each nonzero entry.
Suppose that the two matrices have the same support and that each
of the spaces for these entries has dimension $1$. Write $c_{ji}$
for the ratio of the second entry to the first at $(j,i)$ after
applying the equivalence. Rescaling summands takes the first map to
the second precisely when there are nonzero scalars $s_i,t_j$ with
$c_{ji}=t_j/s_i$. In each connected component set one scalar equal
to $1$ and determine the others along a spanning tree. Each remaining
edge gives one equation, namely that the products of the ratios
on alternate edges of the resulting cycle are equal. In particular, for a forest
there is no further condition. This applies to a pair of nonzero
maps from one summand to two others. This argument gives an isomorphism
of cones but does not specify the images of subsequent maps out of them.

A module with no omitted simple module in its head or socle is determined up to isomorphism by its restriction. Indeed it is the image of the natural map from induction to coinduction of that restriction, since the counit is surjective and the unit injective. In each new module category the images of the remaining simple modules have no maps to or from the simple modules already paired, by the two adjunctions. Once the tensor functor sends every simple module to a simple module, it induces a Morita equivalence by Hu and Xi~\cite[Proposition~3.3]{ar14127301}.
Composing with the derived equivalences induced by the tilting
complexes gives a standard derived equivalence. Its inverse is the
composite of the inverses in reverse order.

Several calculations of stable homomorphisms use the following fact.

\begin{lemma}\label{lem:linehom}
Let $G$ be a finite group. Let $M$ be a $p$-permutation $kG$-module
whose indecomposable summands have vertices of order at most $p$.
Let $V$ be a $kG$-module. Then the Brauer construction induces an isomorphism
\[
 \underline{\Hom}_{kG}(M,V)\ \longrightarrow\
 \bigoplus_Q\Hom_{k[\Norm_G(Q)/Q]}(M(Q),V(Q)),
\]
where $Q$ runs through representatives of the conjugacy classes
of subgroups of order $p$. If the restriction of $V$ to each such $Q$
is a permutation module, the same assertion holds with $M,V$
interchanged.
\end{lemma}
\begin{proof}
Both sides vanish for $M$ projective. For $M=k[G/Q]$, with $Q$ as
in the statement, evaluation at the coset $Q$ gives an isomorphism
$\Hom_{kG}(M,V)\simeq V^Q$. Maps through projectives give
precisely $(\sum_{x\in Q}x)V$. Indeed the fixed points of a free
module are the image of this sum, and every element of $V$ is the
image of $1$ under some map $kG\to V$. Thus the left hand side
is isomorphic to $V(Q)$, since $|Q|=p$. On the right only the
summand for $Q$ can be nonzero and $M(Q)=k[\Norm_G(Q)/Q]$ by the
description of the fixed cosets. Evaluation at $Q$ again gives
$V(Q)$ and the map becomes the identity.
Taking sums and summands proves the first assertion.
For the second apply the first assertion to the duals.
The pairing at $Q$ is perfect since the fixed elements of a
permutation basis and those of its dual give dual bases there.
\end{proof}

In particular, let $T$ be an indecomposable projective
$k[\Norm_G(Q)/Q]$-module. Induce its inflation from $\Norm_G(Q)$ to $G$.
The result is a summand of a sum of copies of $k[G/Q]$ and
its Brauer quotient at $Q$ is $T$. Indeed only the coset
$\Norm_G(Q)$ contributes, since $Q$ fixes $gQ$ only for $g\in \Norm_G(Q)$.
Thus the induction has just one nonprojective indecomposable
summand by Lemma~\ref{lem:linehom}, since its stable endomorphism
ring is local. This is the summand corresponding to $T$
by Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85}.

\subsection{The prime $3$}\label{spor:three}\label{gr:17.4}
Except for the principal block of $\mathrm{O'N}$, the blocks at $p=3$ have defect groups of order~$9$. Eleven blocks require no invariance condition. Consider eight of them first.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the principal blocks of $\mathrm{HS}$, $M_{11}$ and $M_{23}$, the defect group $D$ is an abelian Sylow $3$-subgroup of order~$9$. Apply Koshitani and Kunugi~\cite[Theorem~(0.2)]{KK9}. For the block of $\mathrm{HN}$ apply Koshitani and Müller~\cite[Theorem~1.3]{ar09065124}. For $\mathrm{HS}$ and $\mathrm{HN}$ obtain the equivalence for the extension using $c_+-c_-$ as in the proof of Proposition~\ref{prop:sporadic}.
\item The two faithful blocks of $4.M_{22}$ have defect~$2$, and the outer involution interchanges them. Apply Müller and Schaps~\cite[(3.6)]{MS} to one block and conjugate the equivalence to obtain the other.
\item For $\mathrm{Co}_1$ apply Koshitani, Müller and Noeske~\cite[Theorem~1.3]{ar13097153}. For $J_4$ the same authors constructed Puig equivalences from the block and its Brauer correspondent to the principal block of $\mathfrak{A}_8$ and its Brauer correspondent, respectively, by~\cite[Theorem~1.2]{ar12122775} and the paragraph following it. Apply Koshitani and Kunugi~\cite[Theorem~(0.2)]{KK9} to the principal block of $\mathfrak{A}_8$, since two disjoint $3$-cycles generate a Sylow $3$-subgroup of order~$9$.
\end{enumerate}
In each case a two-sided tilting complex exists. Given a tilting complex whose endomorphism algebra is the other block algebra, this follows by~\cite[Theorem~6.4]{Rick89} and~\cite[Theorem~3.3 and Corollary~3.5]{Rick91}. For integral equivalences reduce modulo the maximal ideal as in the proof of Proposition~\ref{prop:sporadic}. The three blocks of $\mathbb{B}$ are treated in Proposition~\ref{bthree:main}.

\subsection{Invariance of the complexes at $p=3$}\label{spthree:section}\label{gr:17.5}

Let $B=kGb$, $N=\Norm_G(D)$ and $L=kNb'$. Consider the action of
$t\in\Norm_A(D)$ on both $B$ and $L$. By Proposition~\ref{prop:sporadic}
and Corollary~\ref{cor:cyclic} it suffices to prove invariance in the
derived category of bimodules for one representative of the nontrivial
outer automorphism in each of the nine cases with an asterisk. The element $t$ may be multiplied by an element
of $N$, for instance to fix a maximal Brauer pair. No condition on the
order of this representative is imposed.

\begin{proposition}\label{spthree:plane}
Let $p=3$ and let $b$ be one of the eight blocks of defect~$2$ with an asterisk in the list for Proposition~\ref{prop:sporadic}. Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{proposition}

The calculations use the ordinary and Brauer character tables and the fusions of conjugacy classes in the GAP Character Table Library~\cite{CTblLib}.

\subsubsection{A criterion for invariance}\label{gr:17.5.1}
Use right modules and write products of functors in the order of
application. For the group algebras below pass from the left modules of Craven and Rouquier~\cite[\S2.1.1]{ar10101378} to right modules by $xg=g^{-1}x$. This convention preserves the order of the layers, commutes with restriction and carries the principal blocks and the nonprincipal block of $\mathrm{HS}$ of defect $2$ to themselves. For a symmetric algebra $R$ set
$D_{\mathrm{sg}}(R)=\Db(R)/\Kb(\proj R)$. By~\cite[Theorem~2.1]{hfRickard} this is equivalent to the
stable module category of $R$. This assertion applies also to tensor
products of symmetric algebras.

The application of Lemma~\ref{spthree:kernel} requires a simple-minded collection whose objects are isomorphic in the singularity category to the images of the simple modules. Suppose that after removing the direct summands projective as bimodules, the tensor functor and its adjoint take certain simple modules to simple modules. By adjunction the image $U$ of any other simple module has none of the latter simple modules in its head or socle. Let $R$ be the basic algebra on the target side
and $e$ the sum of the remaining idempotents. The counit of
induction surjects onto $U$ and the unit of coinduction embeds $U$.
Thus $U$ is the image of the natural map
\[
        Ue\otimes_{eRe}eR\longrightarrow\Hom_{eRe}(Re,Ue).
\]
\enlargethispage{3pt}
This construction is additive, and the restriction of its image to $eRe$ is isomorphic to $Ue$. Applied to the restriction of a remaining projective or simple module it gives back that module. Hence $Ue$ is indecomposable and nonprojective. If $Ue$ is simple, then so is $U$.

Suppose the Green correspondent of the regular $(B,B)$-bimodule for
$(G\times G,\Delta D,G\times N)$ gives the stable equivalence.
Then it is invariant under $t$. Indeed, conjugation by $t$ on both groups preserves
the restriction of $B$ to $G\times N$ and the subgroup $\Delta D$,
and the Green correspondent occurs with multiplicity $1$.

\enlargethispage{5pt}
\paragraph{The Brauer construction at subgroups of order $3$.}
For $\mathrm{HS}[2]$ and $\mathrm{O'N}[2]$ the following local calculation shows that the Green correspondent induces a stable equivalence. For $\mathrm{HS}[2]$ at a line $Q$ take the Brauer construction at $\Delta Q$. The proof of~\cite[Lemma~5.4]{KKW02} has $\Delta D$ there.
Let $(D,e)$ be a maximal pair. In the two cases below $N$ fixes $e$.
For $1\ne Q\le D$ write $e_Q,f_Q$ for the blocks of $\Cent_G(Q)$
and $\Cent_N(Q)$ determined by this pair. By Koshitani, Müller and
Noeske~\cite[Lemma~2.2]{KMN11},
applying the Brauer construction at $\Delta Q$ to the Green correspondent
and multiplying on the left by $e_Q$ and on the right by $f_Q$
gives the Green correspondent of the regular bimodule of $k\Cent_G(Q)e_Q$
on restriction to $\Cent_G(Q)\times\Cent_N(Q)$.
It suffices that these projected bimodules induce Morita equivalences.
Indeed the two fusion systems agree since $D$ is abelian, so
apply Linckelmann's local criterion to the specified subpairs.
The hypothesis of~\cite[Lemma~2.2]{KMN11} that $\Norm_G(D,e)=N$ holds here. Apply Linckelmann~\cite[Theorem~A.1]{Linck09} to the lift of the Green correspondent over a splitting complete discrete valuation ring and reduce the two bimodule identities modulo its maximal ideal. This avoids the uniqueness hypotheses in~\cite[Lemma~2.3]{KMN11}. To check the hypothesis on sources, choose source idempotents on the two sides with the same image in $k\Cent_G(D)e$. On the integral group algebra of the centraliser the Brauer map is reduction of coefficients. Choose a primitive idempotent in the block of the
centraliser over $k$ and lift it to each of the two fixed
algebras. In a primitive decomposition of either lift just one
summand has nonzero image, equal to the chosen idempotent.
The common image generates the regular bimodule of the block of the centraliser since the
block has central defect and hence just one simple module.
Let $i,j$ be these source idempotents, let $\mathcal{O}$ be the
coefficient ring and let $\widehat b,\widehat b'$ be the block lifts.
Multiplication
\[
 \mathcal{O} G i\otimes_{\mathcal{O} D}j\mathcal{O} N
       \longrightarrow \widehat b\,\mathcal{O} G\,\widehat b'
\]
is surjective on Brauer quotients at $\Delta D$. Indeed the images
of $xi\otimes jy$ for $x,y\in\Cent_G(D)$ give the products of the
common idempotent with $x$ on the left and $y$ on the right.
Here $\Br_D(b)=\Br_D(b')=e$ since $N$ fixes $e$.
Composing with the projection onto the Brauer quotient of the Green
correspondent gives a split surjection, since this quotient is projective
over $k[\Norm_{G\times N}(\Delta D)/\Delta D]$. The tensor product is a
direct summand of the permutation lattice on $(G\times N)/\Delta D$.
Thus the integral Green correspondent is a direct summand of this
tensor product by Broué~\cite[Theorem~(3.2)(2)--(4)]{Broue85}.

For $Q=D$ the two centralisers coincide and the projected
bimodule is the regular bimodule of $k\Cent_G(D)e$.

For $\mathrm{HS}$ take $D=\langle(123),(456)\rangle$ in
the subgroup $\mathfrak{S}_8$ of $G$ listed in the ATLAS~\cite[pp.~80--81]{Atlas85}. It is a Sylow $3$-subgroup of $G$. The centraliser of $D$ is
$D\times\langle(78)\rangle$, since the centraliser of $(123)$
has order $360$ both in this subgroup and in $G$. Thus $N$ fixes both
blocks of $\Cent_G(D)$. There is just one class of elements of
order $3$, so since the normaliser of the abelian Sylow subgroup controls fusion, it suffices to consider the line
$Q=\langle(123)\rangle$. The centralisers are
\[
 Q\times\mathfrak{S}_5,\qquad
 Q\times\bigl(\mathfrak{S}_3\times\langle(78)\rangle\bigr).
\]
The principal block of $\mathrm{HS}$ has the principal block
of $\Cent_G(D)$ in its maximal pair. Thus for $\mathrm{HS}[2]$
take the other block, on which $(78)$ acts as $-1$.
Consequently $e_Q$ is nonprincipal, since the principal block
of $\Cent_G(Q)$ has principal Brauer correspondent at $D$.
Tensoring with the sign character interchanges the two blocks of defect~$1$ of $\mathfrak{S}_5$. The simple modules in the nonprincipal block are the sign module and the deleted permutation module of dimension~$4$. Indeed the characters of degrees $1,4,5$ have
decomposition numbers $(1,0),(0,1),(1,1)$, respectively, and the sum
of the transpositions acts on the deleted permutation module by
$10\cdot2/4\equiv-1\pmod3$, as on the sign. Restriction to $\mathfrak{S}_3\times\langle(78)\rangle$
followed by projection to the required block takes the $(-1)$-eigenspace of $(78)$. On the deleted permutation
module this is the line of the difference of the two letters,
trivial on $\mathfrak{S}_3$. On the sign it is the sign of
$\mathfrak{S}_3$. These are the two simple modules of the target block. Both Cartan matrices have diagonal entries~$2$ and off-diagonal entries~$1$. The images of the projective covers surject onto the corresponding
simple modules and hence contain their projective covers as summands. Equality of the Cartan matrices excludes any further summands. The functor is faithful by exactness and nonvanishing on simple modules, and equality of the dimensions of the Hom spaces gives fullness on projective modules. This gives a Morita equivalence.
Tensoring with $kQ$ gives the assertion for the two centralisers,
since the bimodule giving the resulting Morita equivalence is indecomposable and contains the Green correspondent as a direct summand.

For $\mathrm{O'N}$ take the normal elementary abelian subgroup $D$ in the fifth maximal
subgroup of $G$ in the ATLAS~\cite{Atlas85}. This subgroup has order $25920$. Its character table \texttt{ONM5} in CTblLib~\cite{CTblLib} shows that its normal subgroups of orders $9$ and $360$ have trivial intersection. They commute. The subgroup of order $360$ is a union of classes
of lengths $1,45,80,90,144$. No proper nontrivial union containing
the identity has order dividing $360$, so this subgroup is
minimal normal. It is thus a direct product of isomorphic simple
groups, hence isomorphic to $\mathfrak{A}_6$ by its order~\cite[list of simple groups by order]{Atlas85}. Their product has order $3240$, and each nonidentity element of $D$ has
centraliser of order $3240$ in $G$. Hence
$\Cent_G(Q)=\Cent_N(Q)=D\times\mathfrak{A}_6$ for every line $Q$
and for $Q=D$. The unique block of defect $0$ of $\mathfrak{A}_6$
gives a block $e$ with central defect group $D$. It is fixed by
$N$, the indicated maximal subgroup, with $|N:\Cent_G(D)|=8$.
Since $N/\Cent_G(D)$ has order prime to $3$, a block of $N$
covering $e$ has defect group $D$. By Brauer's first main theorem
$(D,e)$ is therefore a maximal pair for the unique block of defect
$2$ of $G$.
For each such $Q$ in $\mathrm{O'N}$ the bimodule on the two centralisers is the regular bimodule of $k\Cent_G(D)e$.

\subsubsection{The two Higman--Sims blocks}\label{gr:17.5.2}
\enlargethispage{3pt}
For $\mathrm{HS}[2]$ use~\cite[5.1 and Lemmas~5.4 and~5.7]{KKW02}, in the notation
of Craven and Rouquier~\cite[\S5.6.4.3]{ar10101378}. In~\cite[Lemma~5.7(i)]{KKW02} read $77$ for $70$, as in Lemma~5.6(ii) there. For
$2.\mathrm{HS}[7]$ use Koshitani, Müller and Noeske~\cite[Lemmas~4.6, 4.9, 5.6 and 6.5--6.7]{KMN13}.
Take their $\mathcal{F}_N$ with target $A_N$, including the Fong--Reynolds correspondence.
In each case the Green correspondent induces a stable equivalence. After removal of the projective summands, the images for $\mathrm{HS}[2]$ are the five simple modules other than $T_1,T_3$, and
\[
 C_1=T_1/T_7/T_3,\qquad C_3=T_3/T_6/T_1.
\]
For $2.\mathrm{HS}[7]$ the images are $2\alpha,2\beta,2\delta,4$ and
$C_c=c/4/c$ where $c=2\gamma$. The factors in these expressions
are written from the head to the socle.

Keep the images which are simple modules in degree $0$ and replace each $C_i$ by
$[P_i\to C_i]$ in degrees $-1,0$, with $P_i$ its projective cover.
Let $K_i=\ker(P_i\to C_i)$. The only composition factor of $K_i$ among the omitted simple modules is its socle, with multiplicity~$1$. In the second
case $[P_c:c]=3$ by the decomposition matrix in~\cite[Lemma~4.6]{KMN13}. In the first case the block algebra of the normaliser is
$k[D\rtimes \mathrm{SD}_{16}]$ by evaluation at the nontrivial character of the direct factor $C_2$. On the
complement the cover of a linear character is its tensor product with
$kD$ under conjugation. There are two orbits of lengths $1,8$, so the
linear character itself occurs twice and any other linear character at most once. The other omitted linear character occurs in $C_i$.

Now $\Hom(K_i,K_j)$ embeds in $\Hom(K_i,P_j)$ of dimension
$\delta_{ij}$. For each of the simple modules $T$ in degree~$0$,
$\Hom(T,K_i)=\operatorname{Ext}^1(T,K_i)=0$ by the cover sequence
and the socle of $C_i$. This gives the required Hom conditions in negative degrees
and in degree $0$ for the $K_i[1]$ and $T$. They generate
since each $K_i/\operatorname{soc}(K_i)$ is filtered by the $T$.
Twisting by $t$ takes projective covers to projective covers and permutes those images which are simple modules, hence also the remaining modules $C_i$. Lemma~\ref{spthree:kernel} applies.

\subsubsection{The blocks of $\mathrm{O'N}$ and $\mathrm{Suz}$ with inertial quotient $Q_8$}\label{gr:17.5.3}
For $\mathrm{O'N}[2]$ the Green correspondent of the regular bimodule gives the stable equivalence by the centraliser calculation above. For $\mathrm{Suz}[2]$ this follows from~\cite[Lemma~3.13(vii)]{KKW04}. By \cite[Corollary~0.3]{KKW02} and \cite[Theorem~(ii)]{KKW04}, respectively,
each of the two blocks of $G$ is Puig equivalent to the principal block of
$G_0=\mathrm{PSL}_3(4)$. The following argument shows why no equivariance of the Puig
equivalence has to be assumed.

The group algebra of the Sylow normaliser in $G_0$ is $L_0=k[D\rtimes Q_8]$ by~\cite[\S\S5.4, 5.4.1]{ar10101378}.
Restriction from the principal block gives a stable equivalence of
Morita type. Indeed $G_0$ has just one class of elements of
order $3$ and the centraliser of such an element has order $9$
by~\cite{CTblLib}. Two distinct Sylow $3$-subgroups thus
intersect trivially, since each is abelian. The nonidentity
double cosets give projectives on the normaliser
side, and on the group side the augmentation submodule of the permutation
module on cosets of the Sylow normaliser is projective by restriction to $D$, which fixes the identity coset and acts freely on the remaining cosets. All other blocks have
defect $0$. Indeed, any nontrivial defect group would contain a subgroup of order $3$, whose centraliser has only one block. The corresponding Brauer pair is therefore a Brauer pair for the principal block. These are bimodule
identities, the tensor product of the augmentation submodule with the regular module being induced from the diagonal.

Compose the inverse of the stable equivalence induced by the Green correspondent with the Puig equivalence and the restriction to the Sylow normaliser of $G_0$. After removal of the direct summands which are projective as bimodules the composite $L\longrightarrow L_0$ is a Morita equivalence. In fact a simple
$L$-module is trivial on the normal subgroup $D$ and, since $D$ is a defect group, is relatively
$D$-projective, hence a summand of a direct sum of copies of
$k[N/D]$. Its vertex has order $|D|$ by restriction to $D$. The
three bimodules and their inverses are $3$-permutation bimodules with
vertices in graphs of isomorphisms between subgroups. Thus images of
$3$-permutation modules are $3$-permutation modules and the order of a vertex
cannot increase, by the double coset formula. Applying this also to
the inverse shows that the unique nonprojective summand of the image
has vertex of order $|D|$. On the $L_0$-side such a trivial source
module is simple, since $L_0$ is the group algebra of a group with
normal Sylow subgroup $D$ and quotient $Q_8$. Indeed this summand occurs in the permutation module on the cosets of $D$, which is inflated from the semisimple algebra $kQ_8$. The Morita assertion now follows by Hu and Xi~\cite[Proposition~3.3]{ar14127301}.

Use this Morita equivalence to take the collection of complexes for the normaliser constructed by
Craven and Rouquier~\cite[\S\S3.1.2, 5.4.1]{ar10101378} back to
$L$. Its terms in degree $0$ are the Green correspondents for $G_0$
and its other terms are projective. Thus it represents the required
images in the stable category. Only the trivial module is simple among these images. Thus the automorphism of $L$ acts through the Morita equivalence by an autoequivalence fixing the trivial module. It also fixes the simple module $V$ of dimension~$2$, since the corresponding diagonal entry of the Cartan matrix is $5$ and the other diagonal entries are $2$. Indeed $Q_8$ acts regularly on
$D-\{1\}$. The perversities are $0$ on the trivial module, $2$ on
$V$ and $3$ on the other three linear characters. The construction by injective
envelopes and largest submodules with specified composition factors
commutes with any exact equivalence preserving these strata. Hence
the collection is invariant and Lemma~\ref{spthree:kernel} applies.

\subsubsection{The Held group}\label{gr:17.5.4}
For $\mathrm{He}[2]$ one can use the bimodule in the proof of
\cite[Theorem~(i), p.~656]{KKW04}. Let $(D,e)$ be the maximal pair and
$H=\Norm_G(D,e)$. In~\cite[Lemma~1.7 and \S2]{KKW04} the authors first work with the block of $H$. The functor to the normaliser block in Theorem~(i) is the composite of tensoring with the unique indecomposable direct summand of $b kG e$ for $G\times H$ of vertex $\Delta D$ and induction to $N$. Choose $t$ fixing $e$. Uniqueness implies that $t$ fixes the isomorphism class of the first summand. Since the induction bimodule is also invariant, the composite has the required invariance with target $L$.

\subsubsection{The faithful block of $2.M_{22}$}\label{gr:17.5.5}
Let $G=2.M_{22}$, let $b$ be block~$6$ and write $Z=\Zent(G)$.
The Sylow group $D$ has order $9$ and all elements of order $3$
are conjugate. The subgroup $2\times\mathfrak{A}_7$ gives the whole
centraliser $Z\times Q\times\mathfrak{A}_4$ of a $3$-cycle generating
$Q$, by the order $72$. Thus $D$ is elementary abelian,
$\Cent_G(D)=Z\times D$ and for each line $Q$ of $D$,
$\Cent_N(Q)=Z\times D$ by the Sylow normaliser in $\mathfrak{A}_4$.
Since $D$ is an abelian Sylow subgroup, its normaliser controls fusion. Thus $N/ZD$ acts regularly on
$D-\{1\}$. The idempotent of $kZ$ corresponding to the nontrivial character of $Z$ is $b'$ by
Brauer's first main theorem, since every block of $N$ has
defect group $D$ and $\Cent_G(D)=ZD$.

The following calculation shows that $B$ as a $(B,L)$-bimodule gives a stable equivalence
of Morita type. For $1\ne Q\le D$ the map
\[
 k\Cent_N(Q)b'\longrightarrow k\Cent_G(Q)\Br_Q(b)
\]
given by multiplication by $\Br_Q(b)$ is an isomorphism. At $D$
this is clear. At a line every block in $\Br_Q(b)$ has defect $D$
up to conjugacy in $\Cent_G(Q)$, by extending the pair to a maximal
Brauer pair with abelian defect group. Hence one takes the faithful character
on $Z$ and the principal block on $\mathfrak{A}_4$. The latter is
obtained by averaging the normal Klein four-group.

Indeed the bimodule products with the dual are $B$ restricted to
$N\times N$ and $b(kG\otimes_{kN} kG)b$. Their vertices are contained
up to conjugacy in $\Delta D$. For the first product the normaliser controls
fusion, so any graph arising on restriction is conjugate to a diagonal.
At $\Delta Q$ their Brauer quotients are the local products for
the isomorphism induced by multiplication by $\Br_Q(b)$. For the tensor product a $\Delta Q$-fixed coset
represented by $(g,h)$ satisfies $g^{-1}xg=hxh^{-1}\in N$ for
$x\in Q$. The image is in $D$, and by the same fusion argument one can
replace $(g,h)$ by $(gn^{-1},nh)$ with both components centralising
$Q$, uniquely up to $\Cent_N(Q)$. This gives the assertion on the
permutation basis before applying the block idempotents. In particular
at $\Delta D$ the isomorphisms with the Brauer quotients of the regular bimodules are equivariant for the diagonal normalisers, since they are induced by multiplication and the algebra map at $D$. The correspondence of Broué~\cite[Theorem~(3.2)]{Broue85}
for trivial source modules at their vertices therefore
gives the regular bimodule as a summand on either side. Equality of
dimensions at each $\Delta Q$ leaves only projectives.

The ordinary irreducible characters in $b$ have degrees $10,10,56,154,154,440$ and the
decomposition matrix consists of $I_5$ followed by $(1,1,2,1,1)$.
Inducing linear characters from $2\times\mathfrak{A}_7$ and
$(2\times\mathfrak{A}_6).2_3$ gives, after block projection, the
single character of degree $56$ and, separately, each character of degree $154$.
The abelianisations of the two subgroups have orders $2$ and $4$, respectively. Thus each inducing character is trivial on a Sylow $3$-subgroup, so the lattice affording each such character is a direct summand of the permutation lattice on the cosets of its kernel. The three simple modules obtained by induction and projection are therefore trivial source modules. They have vertex
$D$ by their dimensions. Their images under restriction, after
removing projective summands, are again trivial source modules with vertex $D$, by applying
the vertex argument above in both directions. They are simple
because $N/D$ is a $3'$-group. Their degrees are $2,1,1$, by
reduction modulo $9$ and $|N/D|=16$. For the irreducible characters
of $N/D$ lying over the nontrivial character of $Z$ the sum of the
squares of the degrees is $8$. The unused sum of squares is $8-4-1-1=2$, giving two more linear characters.
On the normaliser side the Cartan matrix is $I_5+dd^{\mathrm{t}}$
with $d=(1,1,2,1,1)^{\mathrm{t}}$, as on the group side. Indeed
$kD$ on the complement is the sum of the trivial module and the
regular module of $N/ZD$ inflated to the complement.

Pass to basic algebras and remove any direct summands which are projective as bimodules. Let $S$ be the basic algebra of $L$ and $f$ the sum of the primitive idempotents for the two remaining simple $S$-modules. Then $fSf$ has Cartan matrix
$\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$.
The algebra $fSf$ is symmetric. A symmetrising form pairs the spaces of maps between its two indecomposable projectives in opposite directions nondegenerately, so the products of the
two opposite arrows are nonzero. They span the radicals of the respective endomorphism rings,
and these radicals annihilate the one-dimensional spaces of maps between the two projectives. Thus $fSf$ is the path algebra of the oriented $2$-cycle with paths of length $3$
zero. Its nonprojective indecomposables have length $1$ or $2$.
The images of the two remaining simples restrict to nonprojective
indecomposables, of lengths $a_1,a_2$, by the argument above on restriction and
reconstruction from the restricted module. The image of the projective cover of
either $154$ contains just the corresponding projective among
projective covers of the simple modules already considered, by adjunction with the normalised inverse equivalence. In both Cartan matrices its entries at the two remaining
vertices are $(1,1)$. Every projective cover at a remaining vertex
restricts to a projective of length $3$ over $fSf$. Comparing
the length of the restricted image of the cover of $154$
computed from its composition factors with the length computed
from its projective summands gives
$a_1+a_2\equiv2\pmod3$, hence $a_1=a_2=1$. Both images are therefore simple before restriction to $fSf$, by the reconstruction above. Thus the bimodule giving restriction from $B$ to $L$, after removal of its direct summands projective as bimodules, induces a Morita equivalence by Hu and Xi~\cite[Proposition~3.3]{ar14127301}. Its invariance follows from the Krull--Schmidt theorem.

\enlargethispage{3pt}

\subsubsection{The principal block of $M_{22}$}\label{gr:17.5.6}
By Lemma~\ref{alt:nine} applied to $\mathfrak{A}_6=\mathrm{PSL}_2(9)$ and its full automorphism group, there are inverse graded complexes for the grading by $\Aut(\mathfrak{A}_6)/\mathfrak{A}_6$, with identity components giving an equivalence for the principal block and $k[D\rtimes C_4]$. To obtain a complex for the principal block of $M_{10}$ and $k[D\rtimes Q_8]$ invariant under the remaining outer action, restrict the grading of the two inverse complexes to $M_{10}/\mathfrak{A}_6$. The inverse identities
restrict by strong grading and the two multiplications by
homogeneous units give invariance under the remaining coset,
since the subgroup is normal. The blocks of $M_{10}$ and
its Sylow normaliser covering the respective principal blocks of $\mathfrak{A}_6$ and its Sylow normaliser are precisely the principal blocks.
All covering blocks have defect $D$, and $D$ is self-centralising.

For $M_{22}[1]$ use the splendid Morita equivalence with the principal block of $M_{10}$ stated by Craven and Rouquier~\cite[\S5.4.3]{ar10101378} and proved in Appendix~\ref{app:three}. For $M_{22}$ and $M_{10}$ the groups induced
on $D$ by the Sylow normalisers are both $Q_8$. In $\Aut(M_{22})$ and $\Aut(\mathfrak{A}_6)$ they are both $\mathrm{SD}_{16}$. On the Mathieu side
see Appendix~\ref{app:outer} and on the alternating side use
$\Gamma\mathrm{L}_1(9)$ on $\mathbb{F}_9^+$. More explicitly, if
$a$ is multiplication by a generator of $\mathbb{F}_9^\times$ and
$\sigma$ is cubing, then the subgroup induced by
$M_{10}=\mathfrak{A}_6.2_3$ is $\langle a^2,a\sigma\rangle$,
since this extension combines the diagonal and field automorphisms.
$(a\sigma)^2=a^4$ and $a\sigma$ inverts $a^2$. Choose an isomorphism of the two planes under which the two groups of order $16$ coincide and denote their common image by $E$. The Sylow normalisers in $M_{22}$ and $M_{10}$ are then $D\rtimes Q_8$.

The vertex of the Morita bimodule may be the graph of a different isomorphism $\varphi$ of the planes. Graphs compose
modulo $Q_8$, normal in $\mathrm{GL}_2(3)$. Indeed by the biset
product formula, for the vertex to have the same order the conjugating
element in the middle group must normalise the plane. The
indecomposable tensor product inducing the Morita equivalence has a vertex of order $9$ since the inverse
product gives the regular bimodule of the block. The self-equivalences on the
Mathieu side obtained from group automorphisms and by conjugating
those on the other side through the Morita equivalence therefore
realise the images of $E$ and $\varphi^{-1}E\varphi$ modulo $Q_8$.
Either $\varphi\in E$ or these two groups generate
$\mathrm{GL}_2(3)$, since $E$ is self-normalising of index $3$.
By precomposition the vertex may thus be taken to be $\Delta D$.

The image of $k$ is a simple trivial source module. On restriction to
$\mathfrak{A}_6$ it is semisimple by Clifford theory and its
constituents are trivial source modules. The principal block of $\mathfrak{A}_6$ has simple modules of dimensions $1,3,3,4$ by~\cite{CTblLib}. Only the trivial module can have trivial source, since every nontrivial simple module is faithful and $D$ cannot act faithfully on at most four letters. Tensoring with the
nontrivial linear character of $M_{10}/\mathfrak{A}_6$ if necessary ensures that $k$ maps to $k$.
Thus the bimodule has a trivial quotient by tensor adjunction.
Being a trivial source module of vertex $\Delta D$,
it is the Scott module by~\cite[(2.1)]{Broue85}, so is invariant under any pair of
automorphisms with the same action on $D$. For the two copies of $D\rtimes Q_8$
a difference of actions fixing $D$ pointwise is inner, by
faithfulness and $\mathrm{H}^1(Q_8,D)=0$. Composition now gives precisely the
simultaneous action on the two Mathieu blocks.

\subsubsection{Block $2$ of $\mathrm{Fi}_{24}'$}\label{gr:17.5.7}
Let $G=\mathrm{Fi}_{24}'$ and let $b$ be block~$2$. Determining the equivalence requires the images of modules as well as the decomposition matrices. The ordinary irreducible characters in $b$ are
\[
 59,\ 76,\ 88,\ 89,\ 91,\ 92.
\]
They are real-valued and their restrictions to the $3$-regular
classes have rank $4$. In particular there are four simple modules
and each is self-dual, by the full column rank of the decomposition
matrix. The calculation uses the maximal subgroups of the ATLAS~\cite{Atlas85}, with the fusions
in the table \texttt{F3+} of CTblLib~\cite{CTblLib}. For the block and local subgroups
see also~\cite[Proposition~4.1 and Lemma~4.2(c)]{ACOU08}.

Let $K=G_2(3)$. Take the normal elementary abelian group $D$ of
order $9$ in the maximal subgroup $(3^2:2\times K).2$. This
subgroup is $N$. The only classes of order $3$ in $N$ with
centraliser order at least $9|K|$ have centraliser order exactly
$9|K|$ and fuse to $3A,3E$. Each of the two classes in $N$ has length $4$. Thus they are the two orbits on
$D-\{1\}$. The centraliser of a $3E$ element in $G$ also has order
$9|K|$. Hence
\[
 C=\Cent_G(D)=D\times K,\qquad N/C=C_4.
\]
Indeed the stabiliser of every nonzero vector is trivial and the only fixed-point-free
involution on $D$ is $-1$. The Steinberg block of $K$ gives a
maximal pair, since it has defect $0$ and $N/C$ has order prime
to $3$. Thus $D$ is a defect group of $b$, the unique
block of defect $2$.

Write $x=\chi_{59}$ and $h=\chi_{88}$. Project the coset modules for
$3^7.\mathrm{O}_7(3)$ and the subgroup \texttt{F3+M7} onto $b$,
obtaining $X,Y$. The two ordinary characters are $x,x+h$.
Moreover
\[
 \begin{array}{c|rr}
      &3A&3E\\ \hline
 x&3^{12}&3^6\\
 h&-3^{12}&2\cdot3^6
 \end{array}
 \qquad
 v_3(x(1))=14,\qquad v_3(|G|)=16 .
\]
For the permutation lattices and their summands the formation of
homomorphism spaces commutes with reduction by the argument in
the proof of Theorem~\ref{th:criterion}.
It follows that $\dim\End(X)=1$, $\dim\End(Y)=2$ and both $\Hom(X,Y)$ and $\Hom(Y,X)$
have dimension $1$. Both modules are self-dual. A simple
quotient of $X$ also embeds in $X$, so $X$ is simple, and its vertex
is $D$ by divisibility of its dimension. The module $Y$ is
indecomposable. Otherwise lifting a splitting would give a $3$-permutation
lattice of character $h$, contrary to its negative value on $3A$.
The values of $x+h$ show that $Y$ has a vertex of order $3$ of type $3E$.
The value of the lift of a $3$-permutation module at a $3$-element equals the dimension of the Brauer quotient at the cyclic subgroup it generates.

Let $W=X(D)$, a module for $N/D$. Its restriction to $K$ is
Steinberg. Indeed $0<\dim W\le 3^6$ by a $D$-stable permutation
basis and the value at $3E$, and $\Br_D(b)$ acts as the identity on $W$. This is the Steinberg idempotent of $kK$, since $N$ fixes the block in the maximal pair.
Let $\rho_W(n)$ be the left action on the dual $W^*$ given by $(\rho_W(n)\lambda)(w)=\lambda(wn)$. $K=[C,C]\trianglelefteq N$. Write $J=N/K=D\rtimes C_4$. The map
\[
                nb'\longmapsto\rho_W(n)\otimes nK
\]
induces an isomorphism from $L$ onto $\End_k(W^*)\otimes kJ$. Indeed~\eqref{eq:extends} applies since $b'$ is the $N$-invariant Steinberg idempotent of $kK$ and $W^*$ extends the corresponding simple module. The algebra $kJ$ has just one block since every block has
defect group $D$ and $\Cent_J(D)=D$. Under the resulting Morita equivalence $W$ corresponds to the trivial $kJ$-module, by the definition of $\rho_W$.

The Green correspondent of the regular $(B,B)$-bimodule gives the stable equivalence.
Apply the local criterion of Koshitani, Müller and Noeske~\cite[Lemmas~2.2--2.4]{KMN11}, with reduction modulo the maximal ideal as in the argument for $\mathrm{HS}[2]$. For $1\ne Q\le D$, $\Cent_N(Q)=C$. At $D$ and the lines of type $3E$
the two centralisers agree. They have a unique block of defect $D$
since $K$ has just two blocks, of defects $6,0$. For a line of type $3A$ the centraliser is
\[
 G_Q=\Cent_G(Q)=C_3\times(\mathrm{O}_8^+(3):3)
\]
with $\mathrm{O}_8^+(3)$ denoting the simple group $K_1$. Indeed
the subgroup $(3\times\mathrm{O}_8^+(3):3):2$ gives this whole
centraliser by its order $9|K_1|$. A block of $G_Q$ with defect
$D$ must cover the Steinberg block of $K_1$ since the two block
defects of $K_1$ are $12,0$. Thus $D\cap K_1=1$ and
the quotient map induces an isomorphism $D\to G_Q/K_1$. Its restriction to $C$ is the projection onto $D$ under this isomorphism, since $K$ is perfect.

Set $V=X(Q)$ on $G_Q$. By transitivity $V(D)=W$ on $C$, so the
component at the block of the centraliser in the subpair is nonzero. Its
restriction to $K_1$ in this component is a sum of Steinberg modules. Since
$\dim V=3^{12}$ it is the whole module and contains one copy.
As above the ideal generated by the Steinberg idempotent of $kK_1$ in $kG_Q$ is $\End_k(V^*)\otimes kD$ and is
one block. Its Morita bimodule to the block of $C$ is
\[
V^*\otimes_k kD\otimes_k W,
\]
with translation on the middle factor through the two projections.
It is indecomposable by Morita equivalence. It is a $3$-permutation module since $V$ and $W$ are Brauer quotients of $3$-permutation modules and the middle factor is a permutation module. A vertex lies in
$D\times D$ by the block defects, and on this group the middle
factor is induced from $\Delta D$. Hence a vertex is contained up
to conjugacy in $\Delta D$. Its Brauer quotient there is
$W^*\otimes kD\otimes W$, the regular bimodule of $kC b'$. Thus the bimodule is the Green correspondent, since
$\Norm_{G_Q\times C}(\Delta D)=C\times C$ (the second
factor centralises $D$) and the regular bimodule of the block of
$G_Q$ has the same Brauer quotient there. Thus the uniqueness and
local Morita hypotheses of the criterion hold.

Follow the functor induced by the Green correspondent by the Morita equivalence to $kJ$.
The image of $X$ under the first functor has a summand of vertex $D$ by the vertex argument for $\mathrm{O'N}[2]$. This is the Green correspondent of $X$, the inflation of $X(D)$ since $D\trianglelefteq N$. Thus the image of $X$ is isomorphic to $k$ in the stable category. The image of $Y$ is isomorphic in that category to a trivial
source module with a vertex of order $3$. Indeed the first functor is a
summand of restriction and on $D$ the Morita equivalence from $L$ to $kJ$ takes a
direct summand, since $D$ acts trivially on $W$. The vertex is
therefore of order at most $3$, and the image is nonprojective. For a line
$R$ the two possibilities are
\[
       \operatorname{Ind}_{R\rtimes C_2}^{J}\lambda,\qquad
                     \lambda=1,\ \mathrm{sgn}.
\]
Their quotients at $R$ are the two projective indecomposables for
$\Norm_J(R)/R\simeq\mathfrak{S}_3$, by the double coset formula.
Each induced module has dimension $6$.
Every summand of vertex properly smaller than $R$ is projective,
hence has dimension divisible by $9$. Thus there is no additional
summand. If the injection $X\to Y$ factored through a projective, the map into that projective would extend to the injective hull of $X$. The composite to $Y$ would be injective on its essential socle, so the hull would split off the indecomposable nonprojective module $Y$. Thus the injection is nonzero in the stable category. Frobenius reciprocity
therefore gives $\lambda=1$.

Choose an isomorphism of $J$ with the Sylow normaliser in $\mathfrak{A}_6$ under which this module is the restriction of the permutation module $Y_0$ on six points. In fact the point stabiliser in the normaliser is
$R_0\rtimes C_2$ for a line $R_0$, and the scalars of $\mathbb{F}_9$
centralising $C_4$ are transitive on lines. Compose with
induction to $\mathfrak{A}_6$ followed by projection to the principal block. This gives the inverse equivalence to
restriction on the stable categories. The Sylow groups here have trivial intersections and
the augmentation submodule of the permutation module on the ten cosets is projective. The
composite $F$ commutes with duality. The regular bimodule of $B$ is
self-dual as a $k[G\times G]$-module and so is its Green correspondent by uniqueness.
In dualising a tensor product over the group algebra of the intermediate group, use the norm map from coinvariants to invariants. This is an isomorphism since the tensor product over $k$ with the diagonal action is projective for this group, one factor being projective on restriction to it. Also $W$ is self-dual by the Brauer
construction. These facts give the assertion for all three factors.

Both head and socle of $Y$ are $X$. Indeed the maps through the
head into the socle span a space of dimension the sum of squares
of the head multiplicities, and the identity lies outside it.
The same holds for $Y_0$ with $k$ in place of $X$. The heart of
$Y_0$ is the simple $S_4$ of dimension $4$ by the decomposition
matrix. Under $F$, the inclusion $X\to Y$ and the induced quotient
$Y/X\to X$ correspond up to scalar to $k\to Y_0$ and $Y_0/k\to k$,
respectively. Indeed the first maps are nonzero in the stable category and give
isomorphic quotients in the stable category by their triangles. The latter maps
also survive since the quotients have simple head and are not
projective, as otherwise the original socle would split off.
Taking the second triangle gives $F(U)\simeq S_4$ in the stable category for
$U=\operatorname{rad}(Y)/\operatorname{soc}(Y)$.

Every endomorphism of $U$ through a projective vanishes. For a
factorisation $U\to P\to U$ with $P$ projective, extend the first
map, composed with $\operatorname{rad}(Y)\twoheadrightarrow U$,
to a map from $Y$ and lift the second to the
radical. This gives an endomorphism of $Y$ with image in the
radical, necessarily a multiple of the map from head to socle.
Thus $\End(U)=k$ by the isomorphism of stable endomorphism rings. The module $U$ is
self-dual, whence simple as for $X$.

After determining the images of $X$ and $U$, restrict to the two primitive idempotents corresponding to the simple $\mathfrak{A}_6$-modules of dimension~$3$. The corner of the basic algebra has Cartan matrix $\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$, as in the case of $2.M_{22}$. The remaining images without projective summands are self-dual. Their heads and socles are supported on the two simple modules of dimension~$3$, each self-dual. To see that restriction preserves heads, write $A$ for the basic algebra, $e$ for the sum of the two idempotents and $M$ for either module. Then $M=MeA$ by the assertion on heads. Thus $(M\operatorname{rad}(A))e=Me\operatorname{rad}(eAe)$, giving preservation of heads. Duality gives preservation of socles. An indecomposable module of length~$2$
over this corner has distinct head and socle. Hence
the two restrictions are simple. By reconstruction from the restrictions and the criterion of Hu and Xi~\cite[Proposition~3.3]{ar14127301}, $F$ gives a Morita equivalence after removing those direct summands of its bimodule which are
projective as bimodules.

Finally $t$ fixes $X$ since the ordinary character $59$ is fixed
by its degree in the block. Hence $t$ fixes $W$ up
to isomorphism. The Morita equivalence from $L$ to $kJ$ intertwines $t$ with its
action on $J$ by the formula above. Every automorphism of $J$
is induced, up to inner automorphisms, by an automorphism of
$\mathfrak{A}_6$ normalising $D$. Indeed the normaliser in
$\mathrm{GL}_2(3)$ of $C_4$ is $\Gamma\mathrm{L}_1(9)$, realised
by the diagonal and field automorphisms together with the inner
normaliser in $\mathrm{PSL}_2(9)$. The kernel of the action of
$\Aut(J)$ on $D$ is inner by faithfulness and $\mathrm{H}^1(C_4,D)=0$.
Consequently induction followed by projection to the principal block intertwines the actions as well.
The unique nonprojective bimodule summand of $F$ is invariant under
the corresponding pair. Compose with the invariant two-sided tilting complex given by
Lemma~\ref{alt:nine} and the inverse of the Morita equivalence $L\to kJ$, using the chosen isomorphism of $J$ with the Sylow normaliser in $\mathfrak{A}_6$. This
proves Proposition~\ref{spthree:plane}.

\subsubsection{The principal block of $\mathrm{O'N}$}\label{gr:17.5.8}
For this block $|D|=81$. Let $X$ be
the complex of bimodules inducing the stable equivalence of Appendix~\ref{app:onan}, \S\S1--3,
from $B$ to $L$. Use the simultaneous action on the complex for $\mathfrak{A}_6$ in which the term of degree~$0$ is restriction. For one of the ten planes $U$ in $D$ the negative terms
are induced from the stabiliser of $\Delta U$. Compose the induced
differential into degree $0$ with the adjoint of the inclusion of the
local term in degree $0$ and then with block projection. This map is equivariant for the fibre product of the two
overgroups. At $\Delta Q$ for $1\ne Q\le U$, only the plane $U$ contributes to the negative terms of the Brauer construction, since distinct planes intersect trivially. For $1\ne Q\le D$ contained in no plane the Brauer quotient is the regular bimodule. The last map of $X$ must be fixed when comparing the two projective covers before induction. A map factoring through a projective bimodule for the factor $\mathfrak{A}_6$ need not factor through a projective bimodule after tensoring with $kU$.

For the complex $X$ of Appendix~\ref{app:onan} the following two assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item After the standard derived equivalence on the normaliser side
constructed in Appendix~\ref{app:onnine}, the heart is invariant
under the outer automorphism and the induced stable equivalence
and its inverse pair the following simple modules in both directions.
\[
 1,\ 154,\ 342a,\ 342b,\ 495a,\ 495b,\ 6138,\ 7238a,\ 7238b .
\]
After deleting the first six simple modules the eight remaining simple modules on
the two sides are ordered as
\[
 6138,\ t,\ z_1,\ z_2,\ 7238b,\ 7238a,\ v,\ u,
\]
where $t=25606$, $z_1,z_2$ have degree $25761$, $v=31249$ and
$u=104346$. In both Cartan matrices the entries for $7238a$ against $(z_1,z_2,u)$ are $(0,0,1)$ and those for $u$ against $(z_1,z_2)$ are $(1,1)$.
\item The images of $154\otimes342a$ and $\bigwedge^2 342a$
under this equivalence, after the first six deletions, have
representatives without projective summands, with the following multiplicities of composition factors
\[
 (2,1,0,0,1,1,0,0),\qquad (2,0,0,0,1,1,1,0).
\]
In both cases compute the vector over the opposite algebra, taking the last syzygy before applying duality.
\end{enumerate}
\paragraph{The images under $X$.}
These calculations relate to $X$ as follows. The notation for the local simple modules in what follows is that of Appendices~\ref{app:onfirst}--\ref{app:onlast}. In particular $P_i$ is the indecomposable projective $kN$-module indexed by $i$, where $N$ is the normaliser, with $P_2$ the cover of the trivial module. All modules here are right modules. Take the ATLAS representations~\cite{AtlasRep} of $\mathrm{O'N}$ on
$154,342a,495$ and on $122760$ points. Denote the given
module of degree $495$ by $495b$ and its outer conjugate by
$495a$. Obtain generators of the fifth and sixth maximal subgroups
from the ATLAS words. In the fifth subgroup take the normal
subgroup of order $9$ for $U$ and the derived subgroup of its
centraliser for $S$. Choose a Sylow $3$-subgroup $V$ of $S$ and
conjugate the normal subgroup of order $81$ in the sixth maximal
subgroup to $U\times V$, using the same conjugating element
in each representation. Matrices can be taken over $\mathbb{F}_{81}$
and scalar extension preserves the ranks in the argument.

Write $\Cent_G(U)=U\times S$, $S\simeq\mathfrak{A}_6$, $D=U\times V$ and $\Norm_S(V)=V\rtimes H$, $H=C_4$. Thus $H$ here denotes the complement of $V$ in the group denoted by $H$ in Appendix~\ref{app:onan}. The four simple modules in the principal block of $S$ have dimensions $1,3,3,4$. To evaluate at $Y$, take one primitive idempotent $f$ for each simple module and form $Yf$ as a $kU$-module. The term of degree $0$ is restriction to $N$. For degree $-1$ use the three nontrivial simple modules and for degree $-2$ the two simple modules of dimension $3$. For each such simple module the contribution at $U$ is obtained by tensoring $Yf$ with a regular $kV$-module. In degree $-1$ its $H$-character on the head is the character on the $V$-coinvariants of the corresponding simple module, the two faithful characters and the character of order $2$, respectively. In degree $-2$ use the character of order $2$ for both contributions. The map to degree $0$ is given on each summand by
multiplication, followed
by addition of the contributions from the ten planes. These formulas follow from the two equivariant projective covers in Appendix~\ref{app:onan}, \S2. Induction from the stabiliser of the plane sends free $kU$-summands in this calculation to projectives, since the resulting $D$-modules are free and $|N:D|=320$.

For the four simple modules of the principal block of $S$ the cohomology of the local complex has dimensions $1,3,3,5$ in degrees $0,-2,-2,-1$, respectively. Indeed for the trivial module no negative term remains. For either simple module of dimension $3$ the complex has the projective cover of the restriction in degree $-1$ and the projective cover of its kernel in degree $-2$. Both projectives have dimension $9$, and the second map surjects onto the head of the kernel by the calculation of the two lifts in that appendix. For the simple module of dimension $4$ only the first cover remains. By uniqueness of the successive projective covers in Appendix~\ref{app:onan}, \S2, the two differentials are determined up to an equivariant isomorphism equal to the identity in degree $0$.

Two elementary observations suffice. Given a morphism in the stable category, choose a representative $g:A\to R$. Lift a projective cover of $\operatorname{coker}(g)$ to a map $h:P\to R$. Then $(g,h):A\oplus P\to R$ is onto and its kernel represents the fibre. Dually one may embed the source into a projective and take the quotient by the graph to represent the cone. For a complex $C\to A\to R$ in degrees $-2,-1,0$, the induced morphism from $C$ to the fibre of $A\to R$ is unique if
\[
 \underline{\Hom}_N(C[1],A)\longrightarrow\underline{\Hom}_N(C[1],R)
\]
is surjective. This follows from the exact sequence obtained by applying $\underline{\Hom}_N(C,-)$ to the triangle of the fibre. In this case either construction with the two given arrows gives the required object, by taking the cone of the resulting map from $C$ to the fibre and shifting by $[1]$. When the approximation property holds, it will also determine the lift directly.
For a map between modules without projective summands, the
induced maps on heads and on socles depend only on the
class in the stable category. Indeed a map from the source to an indecomposable
projective has image in the radical, as otherwise it is a
split surjection. A map from that projective to the target
kills the socle, as otherwise it is a split injection. Thus
the head of the cokernel and the socle of the kernel are
independent of the representative, although its rank can vary.

\paragraph{The first six modules.}
For the trivial module the three primitive idempotents corresponding to nontrivial simple modules act as zero. Write $Y=154$. For the primitive idempotent $f$ corresponding to the simple module of dimension $4$ the space $Yf$ has dimension $22$. Removing the free $kU$-summands of $Yf$ leaves a module $L$ of dimension $4$, with radical layers of dimensions $1,2,1$. At this plane only the summand induced from $L$ contributes to the negative terms after removing the free $kD$-summands. To determine the map from this summand, choose a generator $h$ of $H$ and set
\[
 q=(1-h+h^2-h^3)/4,\qquad C=L\uparrow_U^D,\qquad
 a_g:L\longrightarrow Y,\quad v\longmapsto vgq\quad(g\in S).
\]
Denote by $\lambda_g$ the scalar of $fgq$ from the image of $f$ on the simple module of dimension $4$ to its $V$-coinvariants, in fixed bases. Choose $f$ so that $\lambda_1\ne0$. This is possible by conjugating $f$ by an element of $S$, since the image of $f$ generates the simple module of dimension $4$. The actual differential is given by an element of $fkSq$ and its scalar is nonzero by the local projective cover.

By adjunction in the stable categories the maps from $C$ can be calculated on $L$. The $a_g$ span a space of dimension $6$ in $\Hom_U(L,Y)$.
To compute the stable homomorphisms remove fourteen free summands of
$Y|_U$ and quotient the maps into the remaining space of dimension
$28$ by the image of the relative trace from the identity.
The images of the $a_g$ span a space of dimension $2$ in this quotient. Write $J$ for the augmentation ideal of $kD$. In $\underline{\Hom}_U(L,Y)$, with $U$ acting on the source and $V$ on the target, this gives
\[
 \dim kD[a_1]=14,\qquad \dim J[a_1]=13,\qquad
 \lambda_1\ne0,\quad [a_g]-(\lambda_g/\lambda_1)[a_1]\in J[a_1]
                    \quad(g\in S).
\]
The last congruence holds for all $360$ elements of $S$. By linearity every such map to the term of degree $0$ with nonzero scalar thus differs in the stable category from $v\otimes w\mapsto vqw$ for $w\in V$ by an automorphism of the source.

One can compute the scalars without computing the relative traces
or choosing a retraction of the free summands.
Over $\mathbb{F}_3$ use the deleted
permutation module on six letters,
quotienting the augmentation submodule by the constants, to obtain
the simple of dimension $4$. On a Sylow $2$-subgroup of $S$ take the
idempotent for the linear character with value $-1$ on a generating
rotation and $1$ on the chosen reflection, conjugating the Sylow subgroup and its generators together to ensure $\lambda_1\ne0$. It has rank $1$ on the
simple of dimension $4$ and rank $22$ on $Y$. The factors of
$Y|_S$ over $\mathbb{F}_3$ have dimensions $1,4,6$ with multiplicities
$12,22,9$. Thus no other factor occurring on $Y$ contributes.
The projection to the principal block is a primitive idempotent
of the required type.

Write $A=kU=k[x,y]/(x^3,y^3)$, with $x=u-1$ and $y=v-1$ for generators $u,v$ of $U$.
The quadratic relations below depend on the ordered generators.
To choose the generators, examine the $48$ ordered bases $(u,v)$ of $U$. Let $W=\{z\in Yf:z\operatorname{rad}(A)^3=0\}$ and use a basis for which
\[
 \ker\bigl(k^3\longrightarrow\Hom_k(W,Y/Yx^2y^2),
 (a,b,c)\longmapsto [z\mapsto z(ax^2+bxy+cy^2)]\bigr)
 =\langle(0,1,0),(-1,0,1)\rangle .
\]
The norm $x^2y^2$ is independent of the basis, but an arbitrary ordered basis need not satisfy the quadratic relations. To obtain the action on six letters, take the action on the cosets of a subgroup of order~$60$ generated by the chosen reflection and an element of order~$3$.
There is a vector $w\in Yf$ annihilated by
$I=(xy,y^2-x^2)$ with $wx^2\notin Yx^2y^2$.
As $A/I$ has simple socle spanned by $x^2$, $wA\simeq A/I$.
Moreover $wA$ has zero intersection with the free summands, since their socles lie in
$Yx^2y^2$. The norm on $Yf$ has rank $2$, giving $wA$ as a
complement to the sum of the free summands by dimension. Evaluation at $w$ gives
\[
 \underline{\Hom}_{U}(wA,Y)=\{v\in Y:vI=0\}/Y\operatorname{ann}_A(I).
\]
Indeed a map from $A/I$ into $A$ takes the generator into the
annihilator of $I$, and all these choices are possible. The subspace factored out
has dimension $64$. In this quotient the $360$ vectors $wgq$
span a plane, and adjoining $wq$ to $Y\operatorname{ann}_A(I)$ and closing under
$D$ gives dimension $64+14$. Multiplication by the augmentation
ideal on the quotient gives dimension $13$.
Using the coinvariants of the module of dimension $4$ in the same
basis verifies all the scalar congruences above. There are $144$
zero scalars and $108$ of each sign.

For the stabiliser of $U$ of order $32$ in the complement the action on $C$ must also be determined. The module $C$ is cyclic, and its annihilator is stable since its isomorphism class is stable. Fix a generator and extend the action by conjugation on its translates. Any other extension differs, up to isomorphism, by a character. Indeed, set $J_0=\operatorname{rad}\End_D(C)$. The quotient of $\End_D(C)$ by $J_0$ is $k$, and the successive quotients $(1+J_0^i)/(1+J_0^{i+1})$ for $i\ge1$ have vanishing first cohomology by averaging. The requisite character is that on $kD[a_1]/J[a_1]$ for the action on maps using this first extension. On the $32$ elements the two signs occur $16$ times each. Averaging with this character preserves the nonzero head of the map. The isomorphism between the two maps over $D$ can now also be averaged, since its residue is a nonzero scalar. Maps through projectives over $D$ average to maps through induced projectives. Thus the two maps are isomorphic in the stable category of the whole stabiliser.

For a separate check take a Sylow $2$-subgroup of the normaliser
of $D$ in the fifth maximal subgroup. It has order $32$ and
preserves $U,V$. For each of its elements $t$ both conjugated
relations $x^ty^t,(y^t)^2-(x^t)^2$ kill $w$, so conjugation on
the translates of the generator indeed gives the first extension.
Modulo $Y\operatorname{ann}_A(I)$ and the radical, the class of $wqt$ is a multiple of the class of $wq$. These multiples define a character, and each sign occurs $16$ times.

For the construction over $N$ translate the averaged map to the ten planes. For one choice of representative the result is a map of rank $145$ on a source of dimension $360$. Each copy of $C$ embeds into $kD$ since it has simple socle. Multiply the conjugation action on $kD$ by the character of the stabiliser on the socle of $C$. Averaging the embedding now preserves its restriction to the socle, so it remains injective. Induce to $N$. Taking the quotient of the sum of $Y|_N$ and this $810$-dimensional projective by the graph gives the module $Z$ of dimension $604$.

For $342a$ and $495b$ the following description specifies both differentials. Write $kU=k[x,y]/(x^3,y^3)$ with $x,y$ the chosen generators minus $1$, and set
\[
 T=kU/(f),\qquad f=y-\alpha x-\beta x^2,\qquad C_T=T\uparrow_U^D .
\]
The following table lists the pairs of exponents of $(\alpha,\beta)$ to the base given by the GAP generator~\cite{GAP} of the multiplicative group of the indicated field. The entries are obtained by decomposing the restrictions to $U$ after removing the free summands. For each summand the three vectors $w,wx,wx^2$ are independent and $wf=0$.
\[
\begin{array}{c|c|c|c}
Y&\text{field}&\text{dimension $3$}&\text{dimension $4$}\\ \hline
342a&\mathbb{F}_{81}&(12,61),(28,69),(44,35),(76,75)&-\\
495b&\mathbb{F}_9&(2,7),(6,5)&(5,7),(7,5)
\end{array}
\]
For each restriction choose an ordered basis of $U$ giving these relations. Among the $48$ ordered bases, solve $wf=0$ for each pair of exponents and compute the ranks of the triples $w,wx,wx^2$. For each calculation separately the basis of $D$ can be taken so that the two generators of $U$ have the following coordinates, since the two vectors in each pair are independent.
\[
\begin{array}{c|cc}
342a&(2,0,2,2)&(2,2,2,1)\\
495b&(2,1,2,2)&(2,0,2,1).
\end{array}
\]
In particular the exponents do depend on a choice of coordinates. In the first case the norm on $U$ splits off $34$ free summands. On the remaining space of dimension $36$ one may take for each of the four values of $\alpha$ three vectors in $\ker f$ with independent images under $x^2$. The twelve resulting triples together have rank $36$. This checks all four values of $\alpha$ in the same basis.

The first two entries in the first line belong to one simple module of dimension $3$ and the last two to the other. For $342a$ the dimensions of $Ye$ for primitive idempotents $e$ corresponding to the simple modules $1,3,3',4,9$ are $27,15,15,36,9$, with $U$-norm ranks $3,1,1,4,1$. Thus, on removing the free summands, each simple module of dimension $3$ contributes a space of dimension $6$ and the other simple modules contribute nothing. Both $Y$ and the two simple modules of degree $3$ are defined over $\mathbb{F}_9$. For the latter use the symmetric square for $\mathrm{SL}_2(9)$ and its field conjugate. Consequently the ninth power map on coefficients preserves the isomorphism class of each of the two $kU$-modules so obtained. Indeed it takes a primitive idempotent to a conjugate idempotent. On the four pairs of exponents it acts by multiplication by $9$ modulo $80$, interchanging the first two and the last two. The four cyclic modules have distinct annihilators and are indecomposable. By the Krull--Schmidt theorem each of the two spaces of dimension $6$ therefore contains one whole pair. Their order is immaterial. The second line of the table concerns only the simple modules contributing to negative degrees.

For a fixed module $Y$ the $C_T$ on all ten planes are mutually orthogonal in the stable category for distinct choices in the table and their translates. For distinct planes use Mackey's formula, and for distinct values of $\alpha$ on one plane use the periodic resolution with maps $f,f^2$, since on a module with a different value of $\alpha$, $f$ acts as $x$ times a unit. Also
\[
 \underline{\End}_D(C_T)=(k[x]/(x^3))[V],\qquad
 \underline{\Hom}_D(C_T,Y|_D)=\ker(f|_Y)/Yf^2 .
\]
Indeed, the first formula follows by induction and restriction, and the second follows from the same resolution. Thus the endomorphism algebra is local. By orthogonality the contribution from each summand is the image of its endomorphism algebra under composition with the first arrow. Two generators of this nonzero cyclic module differ by a unit, since their residues in its head are nonzero and the endomorphism algebra is local. For the action of the stabiliser in the complement take the character on the head of this image. Two generators agreeing on the head are related by a unit which may be averaged over the stabiliser, since its residue is $1$. Induce over the orbit.

For $342a$ both maps, going first to the restriction and then to the fibre of the first map, are minimal right approximations by summands induced from the four $T$. To see this, restrict to $U$ and remove the free summands. The two local mutations give a complex homotopy equivalent to one concentrated in degree $-2$. For fixed $\alpha$ the corresponding direct summand in each term is a sum of copies of $T$, so it suffices to split the complex after reduction modulo the radical of $\underline{\End}_U(T)$. Indeed, the multiplicity space of $T$ in $Y|_U$ modulo the radical is an $S$-module. By the primitive idempotent calculation for $342a$ it has dimension $3$ and only the corresponding simple module of dimension $3$ as a composition factor. Applying the local complex to it gives the two epimorphisms verified above. Lifting the splittings follows by invertibility modulo the radical. Thus the map into degree $0$ and the induced map to its kernel are split epimorphisms in the stable category of $kU$-modules. Frobenius reciprocity gives the approximation property. The first splitting also gives surjectivity after applying $\underline{\Hom}_U(T[1],-)$, hence after applying $\underline{\Hom}_D(C_T[1],-)$. Passing to stabiliser invariants is exact, so the lift to the fibre is unique by the preceding triangle. For minimality, the targets have respectively $3$ and $6$ copies of each $T$ for the indicated value of $\alpha$, and the source has just one corresponding $C_T$ on $D$. Orthogonality and the fact that the endomorphism rings are local now give minimality on $D$, hence on $N$. The two approximations over $N$ each have source of dimension $40\cdot27=1080$. The resulting representatives have ranks $258,828$, respectively. The heads of their cokernels have dimensions $6,36$. Adjoining projective covers therefore gives kernels of dimensions
\[
      1080+6\cdot81-342=1224,\qquad 1080+36\cdot81-1224=2772 .
\]
For the second map the added summand is a direct sum of $81$ spaces permuted regularly by $D$, each of dimension $36$. For each of the six generators of $N$ the restriction of its matrix to the kernel gives its action there. Use these restrictions for both kernels. If $K$ denotes the second kernel, then the image is $K[2]$.

For $495b$ the dimensions of $\underline{\Hom}_D(C_T,Y|_D)$ are $9$ and $16$ for the summands associated with simple modules of dimensions $3$ and $4$, respectively. Applying $\underline{\Hom}_U(T,-)$ to the terms of the complex for $495b$ and their differentials gives cokernel dimensions $0,1$ in degree $0$. In the second case the image lies in the product of the multiplicity space with the augmentation ideal of $kS$, since the incoming term uses only the primitive idempotent for the simple module of dimension $4$. This product has codimension $1$, so it is the required image. The four images have simple heads over their local endomorphism algebras. Compute these multiplicity spaces as kernels modulo images using the formula for $\underline{\Hom}_D(C_T,Y|_D)$, and check both arrows below. The two orbits have length $20$ each, and for one choice of lifts the first maps have ranks $375,380$. The sum of their images has dimension $450$, and the head of the cokernel has dimension $5$. Adjoining the corresponding projective cover gives a first kernel of dimension $1080+5\cdot81-495=990$.
Only the first two values of $\alpha$ occur in degree $-2$. There the preceding calculation gives zero cohomology also in degree $-1$ after applying $\underline{\Hom}_U(T,-)$. For uniqueness of the lift to the fibre one needs surjectivity
also for the shifted source $C[1]$. This follows from the
calculation for $n=2$ below. The terms for $T$ are free over $\underline{\End}_U(T)$ for these values of $\alpha$ and the two epimorphisms split successively. Thus the second arrow is again the minimal right approximation for the two corresponding modules, since the spaces of stable homomorphisms from these modules to the first kernel have dimension $27-9=18$. Its source $C$ has dimension $540$ and for the chosen representative the map has rank $399$. To obtain the stabiliser character on one summand take the kernel of the first epimorphism obtained by applying $\underline{\Hom}_D(C_T,-)$. This is an ideal of dimension $18$ in $\underline{\End}_D(C_T)$, with radical of dimension $17$ as a module. Indeed the map on this algebra sends an endomorphism to its composite with the chosen first arrow, and the other summands are orthogonal in the stable category. In the stabiliser action on the head of this ideal one must include the character of the source of that first arrow. This gives the character for the second source. Embedding $C$ into its injective hull of dimension $1620$ and taking the quotient by the graph gives a module $R$ of dimension $2070$. The image is $R[1]$.

\paragraph{The images of the maps on spaces of stable homomorphisms.}
One can recover the images without expressing the vector defining the differential in coordinates
from a different set of standard generators. For a nonfree cyclic
summand $T$ on $U$ set $M_T=\underline{\Hom}_U(T,Y)$, considered as
a right $kS$-module. Work at one plane. Other planes contribute only
free modules on restriction to $U$. Applying $\underline{\Hom}_U(T,-)$ to the
first arrow gives precisely the tensor of $M_T$ with the first
local cover followed by inclusion in the term in degree $0$.
Let $A_S$ be the principal block algebra of $kS$ and let $C_S=k[V\rtimes H]$. For each nontrivial simple module of $A_S$ let $e_i$ be a corresponding primitive idempotent and $q_i\in kH$ the idempotent for the character on its $V$-coinvariants. The assertion holds on each summand $A_Se_i\otimes_k q_iC_S$, since taking the
image of an idempotent commutes with taking stable homomorphisms. On the principal block
summand its image is therefore $M_T I_S$ by right exactness, with $I_S$
the augmentation ideal of $kS$. In the applications here $M_T$ has
no constituent of defect $0$.

In particular, if the only nontrivial simple module occurring has
dimension $4$, this image is exactly
\[
                       M_T q_4\,kV.
\]
The inclusion from right to left follows from $q_4\in I_S$. The
opposite inclusion follows from the domain of the first cover. This
also determines the image over the endomorphism ring on $D$, by
adjunction, since $M_Tq_4$ is stable under precomposition.

For $154$ use the ordered generators of $U$ in the calculation for $342a$. The three
possibilities for the annihilator of the summand of dimension $4$
are $(xy_b,y_b^2-x^2)$, where $1+y_b=(1+x)^b(1+y)$ and $b=0,1,2$.
Indeed the symmetric form defined by multiplication on the radical
modulo its square is anisotropic over $\mathbb{F}_3$. Up to a scalar,
the three anisotropic forms are represented by these changes, as
one sees by normalising the value at the first basis vector and
completing the square. Modulo the images of maps through free modules
the calculation is
\[
 M_T=\{v:vxy_b=v(y_b^2-x^2)=0\}/Y(x^2+y_b^2).
\]
For the three choices its dimension is respectively $16,18,18$.
The images of $q_4$ all have dimension $6$. The spaces they generate
have dimension $14$ and head dimensions $1,2,2$ over $kD$.
Since the actual image is generated by a single map on a cyclic
summand, this forces $b=0$ in these coordinates.

For the exponent pairs for $495b$, one can check the correspondence
between the summands and the primitive idempotents independently of a change
of basis between the fifth and sixth maximal subgroups. On the
fifth subgroup the multiplicities on $Y$ of the types $1,3,3',4,9$
are $39,21,21,42,18$, and on its $U$-norm image are $3,2,2,4,2$.
Use any fixed basis of $U$ and examine all $54$ choices
$\alpha\in\mathbb{F}_9\setminus\mathbb{F}_3$, $\beta\in\mathbb{F}_9$.
This set is preserved by every change of basis, since the image of
the new first generator minus $1$ has nonzero linear coefficient
modulo $f$. The dimensions of $M_T$ are $0,6,9,12,16$ with counts
$18,16,2,16,2$. For dimension $9$ there are $3$ copies of a single
simple of dimension $3$, with one copy modulo $x$, and the two
values of $\alpha$ correspond to different simple modules. For dimension $16$ the multiplicities
on $M_T$ and on $M_T/M_Tx$ are respectively $(4,0,0,3,0)$ and
$(2,0,0,1,0)$.

Thus in each of the four indicated cases the relevant nontrivial
image of the primitive idempotent on $M_T$ is free of rank $1$ over $k[x]/(x^3)$.
A generator represented by $w$ gives $wx^2\notin Yf^2$, in particular
outside the norm image. For each of the distinct values of $\alpha$, reduction modulo $Yf^2$ kills the norm and the other socle vectors, since $f$ acts on their summands as $x$ times a unit. The socles are therefore independent modulo the norm. This accounts for all the summands remaining after removal of the free summands at each of the
three primitive idempotents for the nontrivial simple modules,
since $21-9\cdot2=3$ for each module of dimension $3$ and
$42-9\cdot4=6$ for the module of dimension $4$. On the two
summands for which $M_T$ has dimension $16$ the head as a $kD$-module has dimension $2$, with
the two characters of $H$ of orders $1$ and $2$. The inverse image of the line affording the latter character
has dimension $15$ and is generated by a vector affording that character, so equals
$M_Tq_4 kV$ by the preceding formula.

Use the following bounded complexes, whose first terms have the degrees in the middle column. For $342b$ apply the cube map to the coefficients of the complex for $342a$. Indeed, precomposing the Brauer characters in~\cite{CTblLib} with $g\mapsto g^3$ interchanges the two characters of degree $342$. Applying the cube map to coefficients preserves $X$ up to isomorphism. In Appendix~\ref{app:onan}, \S2, the augmentation and the sum defining $J_2$ are preserved, since both simple modules of dimension $3$ occur in this sum. Uniqueness of the successive projective covers gives isomorphisms fixing the term of degree $0$, which are preserved on inducing and projecting to the principal block. For $495a$ apply the outer automorphism to the complex for $495b$.
\[
\begin{array}{c|c|l}
154&-4&P_1\oplus P_6\longrightarrow P_8\oplus P_{12}
                       \longrightarrow\Omega^2 Z\\
342a&-10&P_1\longrightarrow\Omega^7 K
                       \longrightarrow P_2\oplus P_{10}\\
495b&-7&P_1\longrightarrow P_{12}\oplus P_1
               \longrightarrow\Omega^4 R\longrightarrow P_2
\end{array}
\]
On passing to the singularity category the projective terms disappear, leaving $\Omega^2 Z[2]$, $\Omega^7 K[9]$ and $\Omega^4 R[5]$, hence $Z,K[2],R[1]$, respectively. The arrows of the complex for $495b$ have ranks $71,365,80$ between terms of dimensions $81,486,531,81$. Their products in successive degrees are zero. For $154$ the ranks are $364,359$.

Choose the arrows as follows. Write
$a,b$ or $a,b,c$ for the arrows in order, composing maps from left to right. Compute
each space of maps by intertwining the two generators. For the first
complex choose $b$ and solve $ab=0$ for $a$, requiring the map
$a\mapsto ab$ to have rank $5$. For the second choose $a$ and solve
$ab=0$ for $b$, requiring $b\mapsto ab$ to have rank $1$. These
are the dimensions of the respective spaces of maps from the first
term to the third. For the third complex choose $a$ in the radical
and $c$ arbitrary, and solve $ab=bc=0$ for $b$, requiring the map
$b\mapsto(ab,bc)$ to have rank $2$. In all three cases take a
solution for which the differentials from degrees $0$ and $1$ in
the endomorphism complex, defined below, have ranks
$(25,5),(14,1),(15,3)$, respectively. Thus one can vary the coefficients in
the chosen bases of the spaces and kernels over $\mathbb{F}_{81}$
and compute the ranks.

These choices suffice up to chain isomorphism over $k$.
In the third complex the three spaces of maps have dimensions
$4,11,3$, respectively. The radical in the first has dimension $3$,
since the component from $P_1$ to itself must vanish on the head.
The products of its three basis maps with the eleven basis maps
for $b$ span a line, by taking the rank of these $33$ products as
vectors. Also $\dim\Hom_N(P_{12}\oplus P_1,P_2)=1$. Hence $2$ is
an upper bound on the rank in the equations for $b$.
For each of the three complexes the rank condition on the equations
therefore defines an open set of initial choices. The kernels form
a vector bundle there, by elimination on each nonzero minor of full
rank. Its total space is irreducible, of dimension
$30-5=25$, $15-1=14$, $3+3+11-2=15$, respectively. Let $M$ be a solution with the stated
ranks. For another solution $L$ in a neighbourhood of $M$, the ranks
of the two differentials in the complex $\Hom^\bullet_N(M,L)$ defined below
are at least the ranks for $L=M$, by the nonvanishing of minors.
Their sum cannot exceed the dimension in degree $1$, which is
$30,15,18$, respectively. Thus the ranks are constant there.
By elimination the identity of $M$ extends to chain maps from $M$
to $L$ on this neighbourhood, by fixing the free coordinates.
These maps are invertible on a possibly smaller open neighbourhood.
Any two such open neighbourhoods intersect, proving uniqueness.

One can also recover the nonprojective terms of the bounded complexes by
starting again from the two ATLAS generators in each representation.
The character of the stabiliser is determined by its action
on the head of the image in the space of stable homomorphisms. Lift a generator
by averaging with this character and check equivariance under the two generators
on the induced map. In particular for the second arrow the character is
read on maps to the actual first kernel, so that the character on the
first source is already included. To obtain the projective modules to be adjoined, proceed
as follows. Take the $D$-coinvariants of the cokernel, lift by a
section equivariant under a complement $E$ to $D$ in $N$ and use all $81$ translates. The table lists the dimensions of the kernels. The number following each dimension is the dimension of the added projective module divided by $81$.
\[
\begin{array}{c|r|r|l}
 &\text{first}&\text{second}&\text{subsequent ordinary syzygies}\\ \hline
154&530(4)&-&361\\
342a&1224(6)&2772(36)&2412,2124,1764,1476,1116,828,549\\
495b&990(5)&1980(30)&1260,1170,531
\end{array}
\]
The first kernel for $154$ and the second for $495b$ represent
$\Omega Z$ and $\Omega R$, respectively, since the construction used fibres instead
of the quotients by graphs. Simultaneous intertwiners on the two
ordered generators from the final modules to the indicated terms of
the bounded complexes have ranks $361,549,531$, respectively.
For each projective term the action of the two generators on the
$D$-coinvariants gives the simple constituents of its head. These
determine the indecomposable summands with their multiplicities as in
the table of bounded complexes. The ordered $D$-translates of an $E$-equivariant lift of a
basis of the head form a basis, on which both generator actions are checked.
The two ranks in the complex for $342a$ are $76,400$.

\paragraph{Morphisms between the six objects.}
First verify the assertion about morphisms in nonpositive degrees in the bounded derived category. Write $X_1,Y_1,Q$ for the three complexes in order, $Y_2$ for the result of cubing the coefficients of $Y_1$ and $Q'$ for the twist of $Q$ by the outer automorphism. For complexes $M,L$ write $\Hom_N^\bullet(M,L)$ for the complex with terms $\bigoplus_i\Hom_N(M^i,L^{i+j})$ with differential given by the graded commutator. The table gives the dimensions and the ranks of the successive differentials. In the third line $\widetilde X_1$ denotes the complex obtained below by using a projective cover of $\Omega^2 Z$.
\[
\begin{array}{c|r|l|l}
 M,L& j&\text{dimensions}&\text{ranks}\\ \hline
 X_1,X_1&-2,\ldots,2&5,30,51,30,5&5,25,25,5\\
 X_1,Y_i&-8,\ldots,-4&1,12,28,25,7&1,11,17,7\\
 \widetilde X_1,Y_i&-8,\ldots,-4&4,29,55,37,7&4,25,30,7\\
 Q,Q&-3,\ldots,3&0,3,18,31,18,3,0&0,3,15,15,3,0\\
 Q,Q'&-3,\ldots,3&0,3,18,30,18,3,0&0,3,15,15,3,0\\
 Q,Y_i&-6,\ldots,-1&0,4,18,24,11,1&0,4,14,10,1\\
 X_1,Q&-5,\ldots,0&1,12,33,32,10,0&1,11,22,10,0
\end{array}
\]
For each pair of terms solve the equations expressing commutation with the actions of the two generators of $N$. Then compute the rank of the graded commutator on the resulting direct sums. In the calculations for $Q$ one can interchange $Q,Q'$, since this twist fixes $X_1$ up to a chain isomorphism of ranks $405,810,361$. The same ranks give a chain isomorphism of $X_1$ with the complex obtained by cubing its coefficients.

Write $\sigma$ for the cube map on coefficients and $\theta$ for
twisting by an automorphism of $N$ whose restriction to the
$\mathbb{F}_3$-space $D$ of dimension $4$ belongs to the linear
normaliser of $E$ outside $E$. This determines the action
up to an inner automorphism of $N$. Indeed by Appendix~\ref{app:onan}
the actual outer coset has the same property, and after adjusting by
an inner automorphism the difference fixes $D$ pointwise. Conjugating
a complement back by an element of $D$ then leaves an automorphism
fixing both $D$ and $E$ pointwise by faithfulness. The following
are isomorphisms of bounded complexes.
\[
 X_1^\theta\simeq X_1\simeq X_1^\sigma,\qquad
 Y_1^\theta\simeq Y_1^\sigma,\qquad
 Y_1^{\sigma^2}\simeq Y_1,\qquad Q^\sigma\simeq Q .
\]
For the two isomorphisms involving $Y_1$ the spaces of $kN$-homomorphisms on
the three terms have dimensions $2,15,12$. Imposing the two
conditions for commutation with the differentials leaves dimension $15$, with a solution of
component ranks $81,549,486$ in each case. Thus the action on these
six objects agrees with the global action, including the choice of
the two conjugate $342$'s. No descent of a chosen basis of the
space of homomorphisms is required here.

For $(X_1,Y_i)$ the cohomology of $\Hom^\bullet_N(X_1,Y_i)$ in degree $-5$ has dimension $1$. To deal with the contribution of positive Ext take a projective cover $P\to\Omega^2Z$ with kernel $\Omega^3Z$, of dimensions $972,611$ respectively for $P$ and the kernel. Replace the last two terms of $X_1$ by
\[
 (P_8\oplus P_{12})\oplus\Omega^3Z\longrightarrow P .
\]
Use a lift of the old arrow and the inclusion on the two summands, correcting the first arrow by the negative of the composite into the kernel. Projection gives a quasi-isomorphism $\widetilde X_1\to X_1$ whose kernel is the contractible complex given by the identity of $\Omega^3Z$. The only column with nonzero extension groups of positive degree between terms now has horizontal degree $-6$.

Let $V=\Omega^3Z$ and $W=\Omega^7 K$, so that their dimensions are
$611,549$. The extension groups in that column admit a direct verification,
starting from the two pairs of generator matrices for $\Omega^2 Z$ and $W$. Write $N=D\rtimes E$,
where $|E|=320$, and denote contragredients by $(-)^\vee$. Set
$F_0=W^\vee$, $T=V^\vee$ and take covers $P_i\to F_i$ with kernels
$F_{i+1}$. Write $h_i=\dim\Hom_N(P_i,T)$ and let $r_i$ be the rank of
restriction from this space to $\Hom_N(F_{i+1},T)$. The calculation
over $\mathbb{F}_{81}$ gives
\[
\begin{array}{c|rrrrr}
i&0&1&2&3&4\\ \hline
\dim F_i&549&828&1116&1476&1764\\
\dim\operatorname{hd} F_i&17&24&32&40&48\\
h_i&35&48&61&74&92\\
r_i&20&28&33&41&51 .
\end{array}
\]
Indeed, for $H_i=(F_i)_D$ the cover is $\operatorname{Ind}_E^N H_i$,
mapping to $F_i$ by the $D$-translates of an $E$-section. This is a
projective cover since $kE$ is semisimple and the augmentation ideal
of $kD$ generates the radical of $kN$. Solve the two
equations for $E$-homomorphisms from $H_i$ to $T|_E$, using a decomposition of the latter
verified by an invertible change of basis. Extending the maps by
$D$-translation and evaluating on two vectors of $F_{i+1}$ already
gives the lower bounds in the table for $r_i$. For $i=0$ the fifteen
independent combinations vanishing on these vectors are checked on
the entire kernel. Thus $r_0=20$ and $\dim\Hom_N(V,W)=15$. For $i>0$
precomposing the preceding restrictions with the cover gives independent maps on $P_i$
vanishing on $F_{i+1}$, proving $r_i\le h_i-r_{i-1}$. Equality holds
at every step. Hence for $1\le i\le4$
\[
 \dim\operatorname{Ext}^i_N(V,W)
 =\dim\operatorname{Ext}^i_N(F_0,T)=h_i-r_i-r_{i-1}=0.
\]

For completeness compute $\underline{\Hom}_N(V,W)$.
Choose an $E$-section $s$ of $W\to W_D$. For a basis of the
$24$-dimensional space $\Hom_E(V,W_D)$ form the maps
\[
              v\longmapsto\sum_{d\in D}s\bigl(f(vd^{-1})\bigr)d.
\]
These span precisely the maps through projectives, by adjunction
with the cover $\operatorname{Ind}_E^N W_D\to W$. Evaluation on
eighteen lifts generating $V$ gives rank $14$, and hence
$\dim\underline{\Hom}_N(V,W)=1$.

Under the stable equivalence already constructed, $V,W$ are the
images of $154[-3],342a[-9]$, respectively. Consequently
\[
 \widehat{\operatorname{Ext}}^i_N(V,W)
 \simeq\widehat{\operatorname{Ext}}^{i-6}_G(154,342a)
 \simeq\widehat{\operatorname{Ext}}^{5-i}_G(342a,154)^* .
\]
In particular the first positive degree from $342a$ to $154$ is $5$.
Cubing coefficients gives the other $342$, and contragredience
gives the reverse orders, since it preserves the pair and fixes
$154$. For $i=5,6$ the same spaces vanish, since there are no nonzero maps
between distinct simple modules and Tate duality applies. Thus the
column of extension groups of positive degree vanishes in total degrees $-5,\ldots,0$. The complex $\Hom_N^\bullet(\widetilde X_1,Y_i)$ is acyclic by the table.

For the ordered pairs $(Q,Q')$ and $(Q,Y_i)$ all extension groups of positive degree between terms vanish. Indeed, for distinct simple modules among $342a,342b,495a,495b$, the Brauer table in~\cite{CTblLib} shows that no constituent of the principal block occurs in the tensor product of the dual of one simple module with the other. Its Tate cohomology therefore vanishes in every degree. For $X_1,Q$ the column of extension groups of positive degree has horizontal degree $-3$, and the entries in total degrees $-2,-1,0$ vanish by the calculations of Hom and $\operatorname{Ext}^1$ in both directions. For the reverse pair degree $0$ reduces to maps from $\mathrm{H}^{-4}Q=k$ into $\mathrm{H}^{-4}X_1$, whose socle omits $k$. Negative degrees are excluded by the cohomological bounds, as are nonpositive degrees for $Y_i,X_1$. For $(Y_i,Y_j)$ the complex $\Hom_N^\bullet(Y_i,Y_j)$ in degrees $-2$ to $2$ has dimensions $1,15,28+\delta_{ij},15,1$ and differential ranks $1,14,14,1$. Thus its cohomology in degree $0$ has dimension $\delta_{ij}$ and its negative cohomology vanishes. For these pairs and for the pairs consisting of two copies of the same object in the table the higher terms occur only in horizontal degree $0$.

The complex $\Hom_N^\bullet(k,X_1)$ is zero. For $Y_i,Q,Q'$ in place of $X_1$ it consists of an isomorphism of one-dimensional spaces in the last two positions. The columns of extension groups of positive degree are at $-2,-9,-5$ respectively. Up to total degree $0$ they vanish by Tate duality and the computation below of extensions into $k$ in degrees $1$ to $7$ for $342$ and $1$ to $3$ for $495$. The reverse assertions follow from the degrees of the terms.

The following gives independent checks of the extension groups of positive degree involving
$k$ or a $495$. For the first extension to $k$ from the $154$ and
$342$ modules use cocycles on their contragredients. Impose on the
two generator values the relations $w^{o(w)}=1$, computing the
orders on the permutation representation. Besides the generators
take words of at most four factors chosen from $ab,ab^2$, with $a,b$
the standard pair. The dimensions left by these linear equations
are $154,342$, already the dimensions of the coboundaries.
In fact, in order of increasing length and then lexicographic
order on the alphabet $ab,ab^2$, it suffices to take the first
$16$ and $10$ words, respectively. For $495$ the first kernel has no trivial quotient, and the source of the second approximation has no trivial submodule. Indeed, for the six generators $g_i$ the sum of the images of $g_i-1$ on the first kernel has dimension $990$, and the map $v\mapsto(v(g_i-1))_{1\le i\le6}$ on the second source has rank $540$. Its injective hull therefore has no trivial quotient by
symmetry. Hence the quotient $R$ by the graph has no trivial quotient,
so the first extension group vanishes also in this case.

For $342$ and $495$, the second kernels in the
calculation using projective covers represent the second syzygies of the images in the stable category. Counting
trivial quotients at these kernels and their successive syzygies,
up to and including the terms of dimensions $549,531$, gives
respectively
\[
                 (0,0,0,0,0,0,1,0),\qquad(0,0,1,0).
\]
These counts are obtained by taking coinvariants on the heads of
the projective covers. In particular the zero entries give the
vanishings required on the right up to degrees $7$ and $3$.
Duality and the action of the outer automorphism also give them in the reverse direction.

Finally let $W$ be the term of dimension $531$. The projective
cover of $\Omega^2 Z$ has $24$ independent maps into $W$. Their
restrictions span all fourteen maps from $\Omega^3 Z$. Thus
$\operatorname{Ext}^1_N(\Omega^2 Z,W)=0$. This is Tate cohomology in degree
$-2$ with coefficients in $\Hom_k(154,495)$, dual to the first extension in the
opposite order, as required.

For bounded complexes over a symmetric algebra there is an exact sequence
\[
 \Hom(L,M[-j])^*\longrightarrow\Hom(M,L[j])
 \longrightarrow\underline{\Hom}(\overline M,\overline L[j])
 \longrightarrow\Hom(L,M[-j-1])^* ,
\]
where bars denote images in the singularity category and the other morphisms are derived. Indeed truncate a projective resolution of $L$ to obtain a triangle $P\to L\to T[r]\to P[1]$ with $P$ perfect, $T$ a module and $r$ sufficiently large. Then $\Hom(M,T[r+j])$ computes the morphisms to $\overline L[j]$ in the singularity category by dimension shifting. For $i=j,j+1$ symmetry gives $\Hom(M,P[i])\simeq\Hom(P,M[-i])^*$, and the latter space is $\Hom(L,M[-i])^*$ since $\Hom(T[r],M[-i])$ and $\Hom(T[r],M[1-i])$ vanish. Applying $\Hom(M,-)$ gives the sequence. For the acyclic pairs involving $Q$ and $Q'$ or $Y_i$ this gives acyclicity also in the reverse direction. Thus the six objects have scalar endomorphisms, zero mixed morphisms in degree $0$ and no negative morphisms. For $j>0$ the middle arrow is now an isomorphism for every pair.

To obtain a heart containing all six objects use Appendix~\ref{app:onfirst}. Recall the intermediate representatives since the shifts in this step concern the six simples together. Shift the five nontrivial objects by $[-1]$, then those at $342,495$ once more, and those at $342$ three times more. The groups in degree $1$ which would change the other objects are zero, by the preceding computations for the six bounded complexes. Indeed, for the pairs $(1,154)$, $(154,495)$, $(154,342)$, $(1,495)$ and $(1,342)$, the positive Hom groups vanish in both directions in degrees strictly less than $2,2,5,4,8$, respectively. The absolute differences between the shifts of the two objects in each pair are at most $1,1,4,2,5$ for these pairs. The distinct simple modules among $342a,342b,495a,495b$ have vanishing Tate extension groups between them in all degrees. The three successive tilts at the current shift of the trivial module and the tilt at the current $154$ give, after shifting all the objects as in Appendix~\ref{app:onfirst}, the following complexes besides the trivial module.
\[
\begin{array}{c|c|c|c}
\text{original degree}&\text{degrees of terms}&\text{dimensions}&\text{rank}\\\hline
154&-1,0&405,449&364\\
342&-2,-1&81,108&76\\
495&-2,-1&81,80&71
\end{array}
\]
When tilting at a rigid simple $S$ the object replacing another simple $M$ is the fibre of the evaluation to copies of $S[1]$. Thus one computes the differentials by restricting to the kernels of the indicated quotient maps or by forming the corresponding cones. The resulting differentials can be computed in the bases of the two generator matrices as follows.

The five two-term complexes arise as follows. In an evaluation at a shift of $k$ in the highest
cohomological degree, take the common kernel of the maps onto trivial
quotients annihilating the preceding differential. If the highest
cohomology thereby disappears, the last arrow is now onto and can be
replaced by its kernel in the preceding degree. For $154$
the first such evaluation removes two copies of $k$, leaving a term of
dimension $451$. The second removes two further copies and gives
\[
             T_2=[A_0\xrightarrow{a}M_0],\qquad
             (\dim A_0,\dim M_0)=(405,449),
\]
in degrees $-1,0$ after shifting all objects by $[-2]$. On $495$ the second
evaluation removes the terminal copy of $k$ and again gives a term of
dimension $451$. The other evaluations in the first two steps are
zero by the degrees of the cohomology.

In this normalisation the third evaluation is into $k[1]$.
Neither $A_0$ nor $\Omega M_0$ has a trivial quotient, so it is
zero on $T_2$. On each of the other four complexes it removes one trivial quotient
from the last term. Write the resulting complex as
$[P\xrightarrow{u}W\xrightarrow{v}B]$ in degrees $-3,-2,-1$.
For $342$ the three dimensions are $81,549,485$, and for $495$ they
are $81,486,450$. Moreover $T_2$ is rigid. The differential onto
$\Hom_N(A_0,M_0)$ in degree $1$ of $\Hom^\bullet_N(T_2,T_2)$ has full rank $11$.
The cover of $M_0$ has dimension $810$ and the restriction of maps
from the cover to its kernel spans all nine maps to $M_0$. Thus
$\operatorname{Ext}^1_N(M_0,M_0)=0$. This exhausts total degree $1$
since $A_0$ is projective and injective.

For the tilt at $T_2$ compute maps into $T_2[1]$, choosing the sign
of its differential to be $a$ by changing the sign on one term. The degree $0$ cohomology of the complex of homomorphisms
suffices since the only negative horizontal column has injective
target. With maps acting on the right, solve
\[
 f:W\longrightarrow A_0,\qquad g:B\longrightarrow M_0,\qquad
 uf=0,\qquad fa=vg.
\]
The solution dimensions for $342,495$ are $8,9$, and the subspaces
$(vh,ha)$ for $h:B\to A_0$ have dimensions $7,8$. In each case
there is a solution with
\[
       \dim((\ker v)f)=41,\qquad \dim((Bg+A_0a)/A_0a)=85.
\]
Thus it gives the evaluation map to a single copy of $T_2[1]$, surjective in the penultimate cohomology
and invertible in the last. Its fibre is represented by
$P\to\ker v\cap\ker f$, by truncating the complex for the fibre in the last two degrees, where it is exact.
The right term has dimension $108$ or $80$. Computing the kernels
in the three original bounded complexes gives three differentials.
Cubing the coefficients for $342$ and applying the outer automorphism for
$495$ give the other two. Compare these five differentials with
those obtained after the tilts by solving the two
equations for $kN$-homomorphisms on each term with the additional equation that the square
of differentials commutes. In each case the solution space contains
a pair of invertible maps, giving a chain isomorphism.
After the shift $[-1]$ the complexes have the stated degrees.

To reverse the tilt at one simple object $B$, consider the triangle
\[
 B^m\longrightarrow F\longrightarrow L\longrightarrow B[1]^m
\]
for a different simple object $L$. Since $\Hom(B,L[-1])=\Hom(B,L)=0$, $\Hom(B,F)=k^m$ with basis the components of the first map. The right tilt at $B[1]$ therefore recovers $L$ also in the completed heart of Appendix~\ref{app:onfirst}. Applying this successively and reversing the shifts recovers all six original objects. This last operation is essential since the objects in the table are in general different from the original six.

\paragraph{The simple modules of dimensions $7238$ and $6138$.}
Let $A=154$, $B_1=342a$ and let $K_0$ be the stabiliser of
the plane $U$ in the complement of order $320$. By
Appendix~\ref{app:onsoc} the socle of $A\otimes B_1$ is
simple of dimension $7238$. Cubing the coefficients gives
the other simple module of this dimension. In the notation
of Appendix~\ref{app:onwong} the plane is $Q$. Of the three
primitive idempotents for the first projective cover only
$e_4$ contributes after removal of the free $kU$-summands.
It gives a module of dimension $16$. Inducing over the ten
planes gives the differential from dimension
$10\cdot9\cdot16=1440$ to dimension $596$. The kernel has
socle of dimension $26$. Thus the construction with its
injective hull in that appendix gives the module of dimension
$596+26\cdot81-1440=1262$ used in Appendix~\ref{app:oneight}.

The simple module of dimension $6138$ is the principal block
summand of $\bigwedge^2 A$. Write
\[
 C\xrightarrow{a}A'\xrightarrow{b}R'
\]
for the maps after removal of projective summands in degrees
$-2,-1,0$, denoted by $A'\to B'\to R$ in
Appendix~\ref{app:onsource}. The dimensions are $180,1260,792$.
On one plane the ranks of the two maps and their composite
are $18,110,4$. Write $W$ for the space of $D$-coinvariants of
the summand of $C$ for this plane, the sum of the two
lines in the calculation of Appendix~\ref{app:onsource}.
Use the action of $K_0$ specified below. The calculation checks the multiplication law on $W$
for all $32^2$ pairs of elements. The maps commute with both
normaliser generators and the four generators of $D$.

As proved in Appendix~\ref{app:onsource}, the composite
factors through the projective $W\uparrow_{K_0}^N$ by means of
the norm $\nu_U=\sum_{u\in U}u$. The equality holds on all
$180$ basis vectors. The calculation of Tate cohomology
there shows that adjoining this projective to the middle term
gives the required object in the singularity category.
The resulting module of dimension $1656$ is represented by
the same six matrices in both calculations. The calculation in Appendix~\ref{app:onsource} includes the shift $[2]$ also used for the two simple modules of dimension $7238$ and gives $\Omega q$ with $q$ of length $12$. Appendices~\ref{app:oneight}, \ref{app:onsource} and~\ref{app:onnine} together give (i).

\paragraph{The local maps for $495b$, $6138$ and $7238a$.}
Compare the maps themselves, since the dimensions of the terms need not determine the differential. Write $T_0$ for the group of order
$4$ in the plane stabiliser $K_0$ which lies in $S$, so that
$\Norm_S(V)=V\rtimes T_0$. Use the indices $2,6,4$ of
Appendix~\ref{app:onan}, \S2, in the order of the three nontrivial
simple modules of the principal block. For $6138$ compare the maps obtained from the equivariant projective covers with those on restriction to the normaliser.

Use primitive idempotents $e_i$ in the principal block of $kS$.
They are permuted by $K_0$, have rank $1$ on the indicated simple
and zero on the others, and satisfy
$te_i=e_it=\chi_i(t)e_i$ for $t\in T_0$, with $\chi_i$ the
character on the space of $V$-coinvariants. To obtain such idempotents, work
first modulo the radical. For a representative $i$ of an orbit
choose in the $\chi_i$-space of the simple module a section of
the map to its space of $V$-coinvariants. Use the resulting projection onto the
image of this section, zero on the other weight spaces and on
the other simples. Average this projection under the stabiliser
of $i$ in $K_0$. Each conjugate has the same kernel, namely the
radical on restriction to $V$ in the indicated simple module,
and induces the identity on its space of $V$-coinvariants. Thus the average is
again a projection of rank $1$. Lift it in $q_i kS q_i$ in the
principal block, where $q_i$ is the idempotent for $\chi_i$ in
$kT_0$. Average the lift under the same stabiliser and take its
$729$th power. This is an idempotent since the radical of $kS$
has nilpotence index at most $360$. Take conjugates for the
other indices in the orbit.

The first map is multiplication in the
basis $q_i v$ of the right projective, for $v\in V$.
Its image in $kS$ has dimension
$278=360-9^2-1$. It is the augmentation kernel in the principal
block and the three distinct tops survive. In particular this is a
choice of the first cover.

Denote by $x_i$ the image of the generator of type $i=2,6$ under
the second map. Write $x_i$ in terms of the $27$ basis vectors of the right projectives in the first source, indexed by the pairs $(j,v)$. Each coefficient is an element of $e_i kS e_j$, given by its $360$ coordinates in the group basis. The sum of the right translates of these coefficients by the corresponding $v$ is zero.
On applying $e_i$ on the left, the first source, its kernel and the
image of the second map have dimensions $45,27,24$, respectively.
For the last dimension take all left products of the two $x_l$ by
a basis of $e_i kS e_l$ and all nine right translates. Projection
onto the quadratic $T_0$-character gives rank $8$ both on the
kernel and on this image. Thus the image contains the images of all the maps
defining $J_2$ in Appendix~\ref{app:onan}. Both generators hit the
respective heads of the kernels on the simples of dimension $3$, so this
is the second cover.

For right conjugation by $u\in K_0$ these coefficients satisfy
\[
 x_i^u=\lambda_i(u)x_{i^u},\qquad
 \lambda_i(uw)=\lambda_i(u)\lambda_{i^u}(w).
\]
Here the conjugation also permutes the indices $(j,v)$. On $T_0$,
$\lambda_i\chi_i$ is the quadratic character. Consequently ordinary
conjugation on the first source and conjugation times $\lambda_i$
on the corresponding second source agree on the intersection with
the action on the bimodule. Indeed the left factor
$(ae_i)^t=\chi_i(t)t^{-1}ae_i$ accounts for $\chi_i(t)$.
An element acting trivially on $S$ has $\lambda_i=1$ by the first
identity. If the action on $S$ is inner, the conjugating element in
$S$ normalises both $V$ and $T_0$, so belongs to $T_0$.
This proves compatibility for the whole image of the stabiliser.
The uniqueness of the covers up to isomorphism in Appendix~\ref{app:onan} now applies with
degree $0$ fixed.

For $6138$ one may evaluate these negative terms on the full exterior
square of $154$. In fact for every $1\ne Q\le U$ the Brauer image of
the principal block is the principal idempotent $e$ of $k[U\times S]$.
Thus $(1-b)kG e$ is projective as a $(kG,kU)$-bimodule. It is a
$3$-permutation module with possible vertices conjugate into $\Delta U$,
and all the specified nontrivial diagonal Brauer quotients vanish.
Tensoring on the left by the other constituent of the exterior square
therefore gives only projective $kU$-modules at the three primitive
idempotents. After removing the free summands, compose the
inclusions of the remaining summands with the respective primitive
idempotents. Composing with the corresponding projections gives the
identity on these summands. In the stable category these
maps induce isomorphisms of the summands, since discarding free summands preserves products there. In the same bases the two resulting arrows, the twelve generator matrices on their negative terms and the six on the term of dimension $792$ agree entry by entry with the matrices used for the normaliser. The surjectivity proved using Tate cohomology in degree $-1$ now determines the resulting object.

One can check the Tate computation and the added projective directly
in these same coordinates. Let $X_b$ be the image under $b$ of the summand of dimension $126$ for the chosen plane, $K=\ker(\nu_U\mid R')$ and $R'_0=R'\operatorname{rad}(kU)$. Both the
$126$-dimensional source on this plane and $X_b$ are annihilated by
$\nu_U$. For a generator $h$ of $T_0$ and $\iota$ the square of the standard generator of $\mathbb{F}_9^\times$,
the dimensions of
\[
 K/(R'_0+K(h-\iota^j)),\qquad K/(R'_0+K(h-\iota^j)+X_b)
 \quad(0\leq j<4)
\]
are respectively $(8,6,8,6)$ and $(6,0,0,0)$. Here $K$ is the
direct sum of its $h$-eigenspaces. Thus this checks the map from
the stated source, without changing Sylow coordinates.

For the monomial matrices of degree $1620$ take the permutation
action on the eight nonzero vectors of each coordinate line over
$\mathbb{F}_9$. The group generated in parallel with the six
permutations giving the affine action of $N$ has order $25920=|N|$,
so these matrices give a representation of $N$. There are twenty
regular $D$-orbits of lines. The setwise stabiliser of the two
coordinate lines numbered $1,82$ has order $32$ and normalises
$U$. Choose the conjugate of the complement containing this
stabiliser. Such a conjugate exists by Schur--Zassenhaus applied
to the product of $D$ and the stabiliser. The two coordinate
vectors span a copy of $W$, as one sees by comparing the $32$
matrices with those on coordinates $1,10$ in degree $-2$.
The two $U$-orbits of lines have indices $1$ to $9$ and
$82$ to $90$, respectively.
The $N$-orbit of the first line has length $1620$. Thus induction
from $W$ gives a surjection, hence an isomorphism by dimension,
and the two sums used in the embedding are precisely the two
norms.

For $7238a$ use the faithful representation of degree $154$,
conjugating its Sylow subgroup to the one used above. Starting
with the identity and closing under right multiplication by the two
generators of $S$ gives all $360$ elements. Use the same ordering in both calculations, comparing the elements by their matrices of degree $154$. The $360$ coefficients
of the projection in the group basis are those of $e_4$.
In both cases check equivariance on the induced modules for
the ten right coset representatives and the six generators. For each
of the $60$ products write the product as a stabiliser element
times a coset representative and check that the map commutes with
this action. Thus multiplication on the image of the invariant idempotent $e_4$
gives the required map for the same complex.

For $495b$ the maps can be checked directly. For $n=1,2$ let $C_n=kD/(f^n)$ for one of the pairs of exponents in the table for $495b$.
Then $C_1=C_T$ and $C_2\simeq C_T[1]$ in the stable category of $kD$-modules. By adjunction
the three terms obtained by applying $\underline{\Hom}_D(C_n,-)$ are computed by
evaluating the local complex on the right $S$-module
\[
 M_n=\ker(f^n\mid Y)/Yf^{3-n}.
\]
Indeed $M_n=\underline{\Hom}_U(kU/(f^n),Y)$ by the periodic resolution, and
terms from different planes are free on $U$. In the first negative
term use $(M_ne_j)\otimes kV$ and multiply by $v$ on the $v$-th
copy. In the second map use the group algebra coefficients of $x_i$ acting
on $M_ne_i$, and extend by right $V$-translation. The results for
both values of $n$ are
\[
\begin{array}{c|c|c|c|c}
\text{exponents}&n&\text{dimensions}&
\text{ranks}&\dim M_n\ker(kS\to k)\\ \hline
(2,7),(6,5)&1,2&27,27,9&18,9&9\\
(5,7),(7,5)&1&0,27,16&0,15&15\\
(5,7),(7,5)&2&0,27,16&0,13&13 .
\end{array}
\]
In each case the final image equals the indicated augmentation
subspace. Each nonzero image has head of dimension $1$ over
$k[x]/(x^3)\otimes kV$. This verifies the assertions about generators for the two arrows. For the first two pairs of exponents the calculation for $n=2$
also gives the surjectivity from the shifted source in the fibre
triangle. Taking the relevant stabiliser invariants is exact, so
there is no further choice of the lift. The last line of the table
is not needed for this conclusion, since the second source has no
summand for either of those pairs.

\paragraph{The images of $154\otimes342a$ and $\bigwedge^2 342a$.}
For (ii) use the same evaluation at the ten planes. The first calculation gives a map from dimension $2160$ to $2448$, of rank $1950$ for the chosen representative. For the exterior square the last map is from dimension $3240$ to $2016$. After adjoining projectives its kernel has dimension $3816$ and the map to this kernel has source of dimension $2160$. In this case one must determine the second map even after its image on the head has been specified. Appendix~\ref{app:ontensor}, \S4, computes the action on the possible choices by automorphisms inducing the identity on the head, and checks the remaining ambiguity by the same exact sequence of spaces of stable homomorphisms.
The representatives without projective summands have dimensions
$3528$ and $9360$. By the two calculations in
Appendix~\ref{app:onlast}, the shifts after the changes on
the $13$ vertices are $0,-4$, respectively. The last seven
changes on the eight vertices leave the shift $[-1]$ in each
case. Taking one syzygy and then applying duality gives the
vectors in \textup{(ii)} for the equivalence in \textup{(i)}.

For the first six objects compare the five complexes with their images under the basic algebra functor. For the modules of dimensions $1262,1656$ compare the actions of all the generators. The tensor calculations start with the matrices on $A,B_1$ and include the verification of the actions on the modules after the first deletion. Extension of scalars to $k$ preserves the inverse identities, the simple modules of the split algebras and the isomorphisms with the twists.

\begin{proposition}\label{spthree:onan}
Let $p=3$ and let $b$ be the principal block of $\mathrm{O'N}$. Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{proposition}
\begin{proof}
The simultaneous action on $X$ is constructed in
Appendix~\ref{app:onan}, \S3. Use \textup{(i)} and \textup{(ii)}
for the standard equivalence of Appendix~\ref{app:onnine}.
For $j=t,v$, respectively, the classes of $154\otimes342a$ and
$\bigwedge^2 342a$ in the principal block before any deletions are given by
\[
 2[k]+2[154]+2[6138]+[7238a]+[7238b]+[j].
\]
These two modules have no projective summands since every projective indecomposable
of the block contains a $342a$. These facts and the indicated Cartan entries on the global side in (i) follow directly from the Brauer table in~\cite{CTblLib}.

Apply the argument of Appendix~\ref{app:onan}, \S4, to the
composite of $X$ with the equivalence in \textup{(i)}.
After the nine corresponding pairs in \textup{(i)} have been
removed, the two vectors in \textup{(ii)} give the pairs for
$t$ and $v$. The Cartan entries in \textup{(i)} give the pair
for $u$ and then the two remaining pairs, as proved there.
Thus the simple objects of the invariant heart represent the
images of all the simple modules under $X$ in the stable category.

The simultaneous action preserves the isomorphism class of the bimodule representing $X$ in the stable category and the set of simple objects of the heart in (i). Lemma~\ref{spthree:kernel} now gives invariance
of the isomorphism class of the two-sided tilting complex.
Corollary~\ref{cor:cyclic} requires only a representative of the
nontrivial outer class in the normaliser of $D$. The class fusion in Appendix~\ref{app:onan}, \S1, gives orders $8$ and $24$ for the elements of $\Norm_{\mathrm{O'N}.2}(D)\setminus\Norm_{\mathrm{O'N}}(D)$.
\end{proof}

\subsection{Blocks $2$, $3$ and $6$ of the Baby Monster at $p=3$}\label{bthree:sec}\label{gr:17.6}

\begin{proposition}\label{bthree:main}
Let $G=\mathbb{B}$, $p=3$ and let $b$ be block $2$, $3$ or $6$,
with defect group $D$ and Brauer correspondent $b'$ in $\Norm_G(D)$.
Then $kGb$ and $k\Norm_G(D)b'$ admit a two-sided tilting complex.
\end{proposition}

The following argument relates blocks $2$ and $3$ to the principal block of $\mathrm{HS}$ and block $6$ to the principal block of $\mathfrak{S}_6$. In each case a particular stable equivalence must be lifted. The character values alone do not determine the images of the modules under this equivalence.

The calculations use the subgroup structures in the \textit{Atlas of Finite Groups}~\cite[pp.~80, 154, 163 and~217]{Atlas85}, and the ordinary and modular tables and subgroup fusions of the GAP Character Table Library~\cite{CTblLib}. Numbers of characters and blocks refer to that library. By Frobenius reciprocity, compute the multiplicities in the induced characters below by taking scalar products on the subgroup. Write $M(R)$ for the Brauer construction on a $3$-permutation module $M$ at a $3$-subgroup $R$.

\subsubsection{The centralisers of the subgroups of $D$}\label{gr:17.6.1}
The three blocks have defect $2$ and nine real-valued ordinary irreducible characters each. The ranks of their restrictions to the $3$-regular classes are $7,7,5$, respectively, so $D$ is elementary abelian, since a cyclic defect group would give at most two irreducible Brauer characters. The only $3$-singular sections on which any of these characters is nonzero have $3$-part of type $3A$. For each nonidentity element of $D$ a subsection is obtained by taking the subpair of a maximal pair, and its generalised decomposition matrix has a nonzero column. Thus every nonidentity element of $D$ belongs to class $3A$.

Let $Q=\langle u\rangle$ be a line in $D$. Then
\[
 \Norm_G(Q)=\mathfrak{S}_3\times F,\qquad
 \Cent_G(Q)=Q\times F,\qquad F=\mathrm{Fi}_{22}.2.
\]
The order of the maximal subgroup shows that it contains the full centraliser of $u$, and some element of the subgroup inverts $u$. For the four classes of elements $v$ of order $3$ in $F$, the pairs of classes of $v,uv$ in $G$ are $(A,A),(B,A),(A,B),(B,B)$, where $A$ and $B$ stand for $3A$ and $3B$. Only the first choice gives a plane in which all nonidentity elements are of type $3A$, since the involution inverting $u$ centralises $F$. Thus all such planes through $u$ are conjugate under $\Cent_G(u)$. Write $D=Q\times\langle v\rangle$ for the first choice. In $F$ the maximal subgroup $\mathfrak{S}_3\times K$, with $K=\mathrm{U}_4(3).(2^2)_{122}$ of order $13063680$, gives the full normaliser of $\langle v\rangle$, again by the centraliser order. Hence
\[
 C=\Cent_G(D)=D\times K,\qquad N=\Norm_G(D),\qquad
 N/C\simeq\mathrm{SD}_{16}.
\]
In fact $N$ is transitive on $D-\{1\}$ by the uniqueness through $u$, with point stabiliser modulo $C$ of order $2$. This gives a Sylow $2$-subgroup of $\mathrm{GL}_2(3)$. Also $K=\Osub^3(C)$ is characteristic in $C$.

For a subpair on $Q$ the block of $\Cent_G(Q)$ has defect $D$ by abelian defect. Its factor in $F$ must have defect $1$. All possibilities, in order $\mathrm{I},\mathrm{II},\mathrm{III},\mathrm{IV}$, have ordinary and Brauer indices
\[
\begin{array}{c|cccc}
 &\mathrm{I}&\mathrm{II}&\mathrm{III}&\mathrm{IV}\\\hline
 \text{ordinary}&54,66,82&55,67,83&80,97,111&81,98,112\\
 \text{Brauer}&33,35&34,36&37,41&38,42 .
\end{array}
\]
In each case the three ordinary characters have decomposition numbers $(1,0),(0,1),(1,1)$ and the values at $v$ are $729,729,-729$. The characters vanish on the other three classes of elements of order $3$. The two simple modules are hooks at the leaves of the Brauer tree, and the corresponding ordinary characters take positive values at $v$. The simple modules have trivial source by Hiss and Lassueur~\cite[Corollary~5.2(c)]{ar190807833}, since the module $W$ of that corollary is trivial for a defect group of prime order. The decomposition matrix shows that their lifts to trivial source lattices have these ordinary characters. Their Brauer constructions at $\langle v\rangle$ are the two nonisomorphic indecomposable projectives in the corresponding block of $k[C_2\times K]$ by the correspondence for trivial source modules. They have dimension $729$ by the values at $v$. More explicitly, the block at the centraliser has a factor of defect $0$ in $K$, fixed under the inverting element of $\mathfrak{S}_3$. The two projectives are a single simple projective of $K$ with the two different signs of $C_2$. The four pairs give distinct factors by Brauer correspondence in $F$.

By Puig and Zhou~\cite[Theorem~1.8]{ar10041702}, each of the four blocks of $F$ has source algebra $k\mathfrak{S}_3$. Indeed the defect group is abelian, so all fusion is induced by the inertial quotient. This quotient is cyclic of order $2$, hence the twist is trivial. The simple modules have trivial sources for both subgroups of the defect group. At the trivial subgroup this follows from the hook calculation, and at full defect it follows from central defect. Tensoring with $kQ$ gives the source algebra of the centraliser block as a $D$-interior algebra. The pointwise stabiliser of $Q$ in the inertial quotient is precisely the group of order $2$ inverting $v$, since this element centralises $K$. Thus this source algebra is the required centraliser algebra in~\cite[Theorem~1.10]{ar10041702}. Any central extension of the inertial quotient by $k^\times$ splits on that cyclic group. At $D$ the algebra is $kD$ by central defect. This checks every nontrivial subpair.

Let $I$ be the stabiliser in $N$ of the chosen block of $C$ with idempotent $e$. Take a primitive idempotent $\ell$ in the point of $I$ on $kG$ determined by $e$. Then $e\ell=\ell e=\ell$, since $\ell$ commutes with $I$ and $\Br_D(\ell)e\ne0$. First use left modules. By~\cite[Theorem~1.10, \S4.3 and the proof of Corollary~4.6]{ar10041702}, the bimodule $\ell(kG)$ induces a stable equivalence of Morita type from $kGb$ to $kIe$. It has vertex $\Delta D$ and trivial source. Induce to $N$ by the Morita equivalence for the orbit of the centraliser idempotent. The resulting bimodule is still a summand of the restricted regular bimodule, since its translates lie under orthogonal idempotents. It is indecomposable by the Morita equivalence, and is the Green correspondent of the regular bimodule of $kGb$ since $\Norm_{G\times G}(\Delta D)\le N\times G$. In particular it is self-dual by the trace form, the reality of the block and uniqueness. On an indecomposable trivial source module $M$ with vertex $D$ the image, omitting projectives, is its Green correspondent. Indeed after projection onto $b'$ every vertex on the normaliser side lies in $D$. A vertex of order $9$ of a bimodule summand is conjugate to $\Delta D$ in $G\times G$, hence also in $N\times G$ since its first projection is $D$. Only this Green correspondent has such a vertex, and smaller vertices cannot give the correspondent of $M$. It is the inflation of the module $M(D)$, since an indecomposable of trivial source and vertex $D$ in $N$ is a summand of $k[N/D]$. The restriction of $M(D)$ to $K$ belongs to the sum of the indicated blocks of defect $0$. This sum of block algebras is semisimple and $|N/D:C/D|=16$ is prime to $3$. Averaging a $K$-linear splitting over coset representatives of $C/D$ in $N/D$ shows that the indecomposable projective $M(D)$ is simple. By Mackey decomposition, an indecomposable trivial source module with a vertex of order $3$ has a nonprojective image with a vertex of the same order, since its image in the stable category is nonzero.

The same argument gives a stable equivalence of Morita type induced by the Green correspondent of the regular bimodule for the principal block of $\mathrm{HS}$. There is just one class of elements of order $3$. The subgroup $\mathfrak{S}_8$ gives the full centraliser $Q\times\mathfrak{S}_5$ of order $360$, with $\Cent_{\mathrm{HS}}(D)=D\times C_2$ for a Sylow subgroup $D$. The normaliser induces all fusion on this abelian Sylow subgroup, so again the group of automorphisms induced by the normaliser has order $16$, since the stabiliser of a nonzero vector has order $2$. The principal block of $\mathfrak{S}_5$ has the same tree with two edges, with values $1,1,-1$ at order $3$. Thus the same hypotheses on the source algebras hold for the principal block of $\mathrm{HS}$. On the principal block of the Sylow normaliser the centralising $C_2$ acts trivially. Factoring out $C_2$ gives $k[D\rtimes\mathrm{SD}_{16}]$ by Schur--Zassenhaus.

\subsubsection{$3$-permutation modules}\label{gr:17.6.2}
Work with the lifts of $3$-permutation modules to $3$-permutation lattices over a splitting complete discrete valuation ring. The dimensions of the spaces of homomorphisms after reduction are the scalar products of the ordinary characters, by the proof of Theorem~\ref{th:criterion}. By relative $D$-projectivity, a lattice in the block is a $3$-permutation lattice if its restriction to $D$ is a permutation lattice. Specify a summand by the ordinary character of its lift whenever its construction has been given. In the following table an integer in the last column denotes an ordinary irreducible character of $G$. Write $A_0=2^{1+22}.\mathrm{Co}_2$.
\[
\begin{array}{c|l|l}
 b& \text{module before block projection}&\text{characters}\\\hline
 2&\mathrm{Fi}_{23}\text{ or }A_0\text{ cosets}&30\\
 2&A_0\text{ character }2\text{ induced}&33\\
 2&2^{2+10+20}.(M_{22}.2\times\mathfrak{S}_3)\text{ character }22\text{ induced}&30+79\\
 2&2^{9+16}.\mathrm{Sp}_8(2)\text{ cosets}&30+79+97\\
 3&\chi_2\chi_{30}&43+43\\
 3&A_0\text{ character }389\text{ induced}&43+43+109+111\\
 3&\mathrm{U}_6(2).2\text{ sign induced via }\mathrm{Co}_2&43+109\\
 3&2^{2+10+20}.(M_{22}.2\times\mathfrak{S}_3)\text{ character }22\text{ induced}&64+96\\
 6&\mathrm{Fi}_{23}\text{ cosets}&63\\
 6&\chi_2\chi_{33}&76\\
 6&\bigwedge^5\chi_2&63+105\\
 6&\chi_2\chi_{43}&63+76+100
\end{array}
\]
Induction via $\mathrm{Co}_2$ includes inflation to $A_0$. The linear characters used for induction have order at most~$2$. For the other inductions, including that of the spin constituent, it suffices to show that the inducing lattices are permutation lattices on restriction to the intersections with conjugates of $D$. Mackey's formula and relative $D$-projectivity then apply after block projection.

Let $T=2^{1+22}$ be the normal extraspecial subgroup of $A_0$. The intersections with conjugates of $D$ project to subgroups all of whose nonidentity elements belong to class $3B$ of $\mathrm{Co}_2$. These lie up to conjugacy in $M_{23}$. Indeed a $3B$ centraliser is $C_3\times\mathrm{U}_4(2).2$ by its order and the subgroup $\mathfrak{S}_3\times\mathrm{U}_4(2).2$. Of the three classes of order $3$ in the second factor, the types of a representative and its product with the central generator are $(A,B),(B,A),(B,B)$. A Sylow subgroup of $M_{23}$ gives such a subgroup of order $9$. Moreover $D$ itself can be taken inside $A_0$. The summand with character $30$ on the cosets of $A_0$ has vertex $D$. Indeed the calculation of $\chi_{30}(us)$ below, for $3$-regular $s\in F$, uses only the fusion of $\mathfrak{S}_3\times F$ in $G$. It shows that the Brauer quotient at $Q$ restricts to a nonprojective simple module of $F$, excluding both a trivial vertex and a vertex of order $3$. A vertex of a summand of this coset module is conjugate into $A_0$.

Character $2$ of $\mathrm{Co}_2$ has degree $23$ and occurs once in induction of the sign from $\mathrm{U}_6(2).2$. Its character is rational, so it is realised over $\mathbb{Q}_3$ by multiplicity $1$. On $M_{23}$ it is the character of the $23$-point representation $1+22$. The augmentation summand has irreducible reduction. Every lattice for this representation of $M_{23}$ is a permutation lattice on restriction to a Sylow $3$-subgroup of $M_{23}$. To see this, the two constituents have unique lattices up to homothety by absolute irreducibility on reduction. There is no extension between their reductions in either direction, by self-duality and Shapiro's lemma applied to the permutation module on the $23$ points, since $M_{22}$ is perfect. Hence the extension from intersecting a lattice with the fixed line splits also over the valuation ring, by reduction and Nakayama's lemma for $\operatorname{Ext}^1$. The constants split off the point lattice since $23$ is a unit.

The rational character $\chi_2$ of degree $4371$ is realised over $\mathbb{Q}_3$ by multiplicity $1$ in induction of that $23$. On $A_0$ its constituents have indices $2,62,389$, degrees $23,2300,2048$, values $5,41,32$ on the elements of $A_0$ lying in $3A$ of $G$ and norms on $T$ equal to $23^2,2300,1$. Choose a $G$-stable lattice over $\mathbb{Z}_3$. After extension to the ring of integers of the unramified quadratic extension, which contains the fourth roots of unity, the central idempotents for the three $T$-constituent orbits split this lattice accordingly. In the middle constituent there are $2300$ distinct linear weights by the norm and Clifford theory. The last constituent restricts to the faithful irreducible of $T$.

For the last constituent the matrices of a transversal of $\Zent(T)$ in $T$ give a basis of the endomorphism space in characteristic $0$ by trace orthogonality. The group $D$ permutes this basis up to sign. An element of order $3$ acts with sign $+1$ on each basis line that it fixes. Thus the symplectic space $T/\Zent(T)$ has fixed dimension $\log_2(32^2)=10$ under each line. If $f$ is its $D$-fixed dimension and $m_L$ the multiplicity of the irreducible plane of kernel $L$ over $\mathbb{F}_2$, then $f+2m_L=10$ for each of the four lines and $f+2\sum_Lm_L=22$. Hence $f=6$ and all $m_L=2$. Construct a $D$-invariant Lagrangian subspace. In each nontrivial isotypic space take an isotropic irreducible plane if possible, and otherwise the graph of an isomorphism between two orthogonal irreducible planes, necessarily an isometry. Add a Lagrangian subspace of the fixed space. The abelian inverse image in $T$ of the resulting Lagrangian subspace gives $2048$ distinct weight lines, since the faithful character vanishes off the centre. In both weight constructions the idempotents for the weights are integral since $|T|$ is a unit. The orbit stabilisers in $D$ act trivially on the lines, since the unramified field contains no primitive cube root of unity. Choosing a lattice generator on one line of each orbit and translating it gives a permutation basis. This also applies to the smaller intersections by conjugacy of complements. Mackey's formula gives it for the indicated inductions. Tensor products preserve this property, as do exterior powers since stabilisers in an odd order group act with positive sign on stabilised subsets of a permutation basis.

The modules in the table are self-dual. For $\chi_2$ the reduction is simple, since the restrictions to $5^3.\mathrm{L}_3(5)$ and $\mathrm{HN}.2$ have composition factors of degrees
\[
 (31,620,1240,2480),\qquad(1,266,760,3344).
\]
Only the empty and full subsums of the latter are divisible by $31$. For character $389$ use the self-dual summand on the faithful central character of $T$ in the restriction of this module. The character of degree $23$ of $\mathrm{Co}_2$ reduces to the self-dual Brauer character $2$. In each block at issue all simples are self-dual, since the real ordinary characters on $3$-regular classes span the space of Brauer characters. Thus if the character of the lift of a $3$-permutation module is a sum of distinct real ordinary characters, then a direct summand corresponding to just one of those characters is simple. Indeed its dual is the same summand by uniqueness, and its endomorphism algebra is $k$ by reduction of $\Hom$. Composing a simple quotient with its dual inclusion proves simplicity. This already gives the simples $30,33,63,76$.

To split $2\chi_{43}$, induce the characters of defect $0$ with
indices $22,27,37,51,57,130,125$ in $A_0$ and project to block~$3$.
The multiplicities of $43,64,96,109,111,150,171$, in this order, in
the seven projective characters, obtained from the ordinary
tables and class fusion in~\cite{CTblLib,GAP}, are
\[
 \begin{pmatrix}
  0&0&0&0&0&3&2\\
  0&0&0&0&0&3&1\\
  0&0&1&1&1&11&10\\
  0&1&5&4&6&20&28\\
  0&1&8&3&4&47&43\\
  0&0&5&4&4&46&49\\
  1&7&165&412&478&1480&2593
 \end{pmatrix}.
\]
The determinant is $-3$, so the seven projective characters
are linearly independent on the $3$-regular elements, since
they vanish elsewhere. For the other two ordinary characters
in this block, the ordinary table gives
\[
\begin{aligned}
 \chi_{173}^0&=(\chi_{64}+\chi_{96}+\chi_{109}-\chi_{111}
                      +\chi_{171})^0,\\
 \chi_{181}^0&=(\chi_{64}-\chi_{43}-\chi_{111}+\chi_{150}
                      +\chi_{171})^0 .
\end{aligned}
\]
Hence the block has seven simple modules.
The minor obtained by deleting the last row and the first column
is $-3$. Thus the first six projectives are linearly independent
and pair to zero with $\chi_{43}$. By nonnegativity in the basis
of the seven projective covers, $\chi_{43}^0$ has only one simple
constituent. Its multiplicity is $1$ by the last row. The integral
image on a lattice for character $43$ is the full matrix ring by
density on reduction and Nakayama's lemma. Consequently a lattice
with character $2\chi_{43}$ splits into two copies, by the matrix
units. This gives the simple trivial source module $43$ needed in
the last tensor product.

\subsubsection{The Brauer constructions at $Q$ and $D$}\label{gr:17.6.3}
For a $3$-permutation module $M$ whose lift to a $3$-permutation lattice has character $\chi$, the character of $M(Q)$ on $3$-regular elements $s$ of $F$ is $\chi(us)$. This follows by taking the fixed basis at $Q$ in the Brauer construction, or by the character formula for trivial source lattices. For each character $\chi$ in the table express $s\mapsto\chi(us)$ in the basis of irreducible Brauer characters of $F$. Only the four pairs of columns above occur. Individual ordinary characters can have negative coefficients, so add all contributions to the lift before interpreting the sum as a Brauer character. Write $a=(1,0)$ and $d=(0,1)$.
\[
\begin{array}{c|cccc}
 &\mathrm{I}&\mathrm{II}&\mathrm{III}&\mathrm{IV}\\\hline
30,79&a&0&0&0\\
33,97&d&0&0&0\\
43&0&0&a&0\\
 64&0&0&d&0\\
96,109&0&0&a+d&0\\
111&0&0&-d&0\\
63&0&a&0&a\\
76&0&d&0&d\\
100&0&-d&0&a+d\\
105&0&-a&0&a+d
\end{array}
\]
All lines that occur as vertices are conjugate. For an indecomposable summand of one of these modules with vertex $Q$ the Brauer quotient at $Q$ is an indecomposable projective module for $C_2\times F$. Its vector is therefore $2a+d$ or $a+2d$ in one pair. A projective $kG$-module has zero Brauer quotient at $Q$.

In particular the modules $30,43,63$ have vertex $D$. In each case the restriction of $M(Q)$ to $F$ is a sum of simples in distinct blocks, with one simple in each indicated pair. Now take the Brauer construction at $\langle v\rangle$. By transitivity this computes $M(D)$ on $C_2\times K$ with the involution inverting $v$. Thus on $K$ the three modules give respectively the factors $\mathrm{I}$, $\mathrm{III}$, $\mathrm{II}+\mathrm{IV}$, each constituent of degree $729$ occurring once.  Since $M(D)$ is simple for $N/D$, each such list is one $N$-orbit of factors. For a constituent $\theta$ write $e$ for its idempotent and $I$ for its stabiliser in $N$. Its component in $M(D)$ gives a representation $W$ of $I$ extending $\theta$ and trivial on $D$.

Let $c$ be the sum of the distinct $N$-conjugates of $e$. Projection to $e$ gives a Morita equivalence from $kNc$ to $ekI$. With $\rho$ denoting the extending representation, there is an isomorphism
\[
 ekI\longrightarrow\End_k(W)\otimes_k k[I/K],\qquad
 eg\longmapsto \rho(g)\otimes gK .
\]
The isomorphism follows from~\eqref{eq:extends} since
$ekK$ is the block of defect $0$ for the constituent $\theta$.
Also $I/K=D\rtimes E$ with $E=I/C$ by Schur--Zassenhaus. The algebra $k[D\rtimes E]$ has one block. For example its first radical layer joins the simples of $E$ by tensoring with the faithful module $k\otimes_{\mathbb{F}_3}D$. Its tensor powers together with the trivial module contain all simples, since the matrix coefficients generate the functions on $E$ by separation of points. This gives precisely the Brauer correspondent in each case. For blocks $2,3$, $E=\mathrm{SD}_{16}$ and for block $6$, $E=D_8$, since the involution inverting $v$ centralises $K$ and is noncentral in $\mathrm{SD}_{16}$, and the only subgroup of index $2$ containing such an involution is dihedral. The Morita equivalence from $ekI$ to $k[D\rtimes E]$ takes modules whose restriction to $D$ is a permutation module to modules with the same property, and in the first two cases commutes with duality since $W=M(D)$ is self-dual. This gives the required stable equivalences of Morita type with the untwisted group algebras.

In particular, taking representatives $g_i$ of the left cosets of $I$ in $N$ gives matrix units $g_i e g_j^{-1}$ in $kNc$. Thus $kNc$ is a full matrix algebra over $k[D\rtimes E]$ of size $729,729,1458$, respectively. For a $3$-permutation module the projection by $e$ on restriction to $D$ is a direct summand, and taking one matrix coordinate for $W$ is again a direct summand. Thus a module with vertex of order $3$ can have only summands with vertices of order at most $3$ after these operations. For the semidihedral cases the two actions on $D$ are conjugate since any two Sylow $2$-subgroups of $\mathrm{GL}_2(3)$ are conjugate. For the dihedral case the action is conjugate to that of the signed permutation matrices, since its central involution acts as $-1$ and the eigenspaces of a reflection are interchanged by an element of order $4$.

\subsubsection{The images of $3$-permutation modules}\label{gr:17.6.4}
Let $Q$ represent an $E$-orbit of lines in $D$. The indecomposable trivial source $k[D\rtimes E]$-modules with vertex $Q$ are
\[
 \operatorname{Ind}_{Q\rtimes E_Q}^{D\rtimes E}\lambda ,
 \qquad E_Q=\Norm_E(Q),
\]
where $\lambda$ runs over the linear characters of the Klein four-group $E_Q$. Restriction to $D$ gives the transitive permutation modules with point stabilisers the distinct conjugates of $Q$, each once. The Brauer quotient at $Q$ is $\operatorname{Ind}_{E_Q}^{(D/Q)\rtimes E_Q}\lambda$, the projective cover of $\lambda$. Every indecomposable summand has a vertex conjugate to $Q$ by the restriction to $D$, so the induced module is indecomposable. This gives the full list by the correspondence for trivial source modules. For a fixed orbit, a quotient of dimension $1$ determines $\lambda$ by reciprocity. For $\mathrm{SD}_{16}$ the four linear characters occur in pairs according to restriction to $E_Q$, equivalently according to their values on the involution centralising $Q$, since $-1$ is a commutator. Tensoring with a module of dimension $1$ permutes these characters and preserves duality.

Let $M$ be an indecomposable trivial source module with vertex $D$ and let $S$ be a simple trivial source module with the same vertex. If the character of the lift of $S$ occurs in that of the lift of $M$, then $M\simeq S$. Indeed there is a quotient map by reduction of $\Hom$, and it is nonzero in the stable category, since a factorisation through a projective would split off the projective cover. Both images under the stable equivalence given by the Green correspondent of the regular bimodule are simple. For $\mathrm{HS}$ the simple image of an indecomposable trivial source module with vertex $D$ has dimension $1$ or $2$, congruent modulo $3$ to the original dimension by counting the nonfixed orbits on restriction to $D$.

In either block suppose that a nonprojective nonsimple self-dual indecomposable $Z$ with self-dual composition factors has $h$ known distinct simple quotients and $\dim\End(Z)=1+h$. Then the head and socle both equal their sum. In fact factoring through the head and socle already accounts for $\sum m_i^2$ independent nonunits for the head multiplicities $m_i$. Every endomorphism of the heart $\operatorname{rad}(Z)/\operatorname{soc}(Z)$ factoring through a projective is zero. Indeed compose the first map with the quotient from the radical and extend it over $Z$ by injectivity of the projective module. Lift the second map into the radical by projectivity. This gives a nonunit of $Z$, hence a map through its head and socle. Its restriction to the radical is zero, and passing back to the heart gives the original endomorphism. Suppose that two such modules correspond under a stable equivalence of Morita type, as do the simple summands of their heads. Compare first the socle inclusions and then the head projections after quotienting by the socle. On each simple component the relevant space of homomorphisms is one-dimensional and the map is nonzero in the stable category, by the projective cover argument and its dual. Since the socle lies in the radical, the quotient by it has the same head. This quotient has no projective summand since such a summand would split back. Hence the two successive triangles compare the hearts, with independent nonzero scalars absorbed on the simple summands. In particular a self-dual heart corresponding to a simple module has endomorphism algebra $k$ and is therefore simple.

For the principal block of $\mathrm{HS}$ denote the characters by their degrees. The simples $1,22,154$ have images of dimension $1$. Indeed induction of the trivial module from $M_{22}$ and $\mathfrak{S}_8$ gives $1+22$ and $1+154$ after projection, and the constants split off by the indices. The summands are simple by the calculation of their endomorphism algebras. Their dimensions are prime to $3$, and reduction of the dimensions modulo $3$ determines the dimensions of their images. The projections of the trivial induction from $4.2^4.\mathfrak{S}_5$ and sign induction from $\mathfrak{S}_8$ give $1+154+1408$ and $22+770$. These are indecomposable. The characters of degrees $1408,770$ have reducible reductions, and in the first case the subgroup has $3$-part $3$, excluding summands with vertex $D$. In the second case the map to $22$ excludes vertex $D$. Their values $6,9$ on elements of order $3$ exclude projectivity. Thus they have vertices of order $3$, with layers from head to socle
\[
 (1+154)/1253/(1+154),\qquad 22/748/22
\]
by the calculation of the $\Hom$ spaces and the decomposition matrix. In particular $1,154$ form one pair.

Sign induction from $2^4.\mathfrak{S}_6$ gives $22+770+1925$. Its degree is $2$ modulo $3$, so indecomposability would force vertex $D$. Its map to $22$ excludes this possibility. Neither $770$ nor $1925$ can split off alone, since both reductions are reducible. A summand $22+770$ or $22+1925$ would leave the other character as a summand. Thus $22$ splits off and the remaining summand $770+1925$ has vertex $D$ and gives the fourth linear character, paired with $22$. Its endomorphism algebra has dimension $2$ and its factors are $748^2,1,22,1176$. Thus the head and socle are both $748$, and its heart is semisimple since there are no extensions between $1,22,1176$. The argument uses the $\operatorname{Ext}^1$ quiver given by Benson~\cite[Example~7.1]{ar220803787}, who cites Waki, \S2. With $i=321$, $o=1253$, $j=154$, $w=1176$, $z=748$, the edges are
\[
 o\text{ joined to }i,j,1,22,w,\qquad z\text{ joined to }1,22,w,
\]
each once in either direction and with no other arrows.

\subsubsection{Block $2$ of $\mathbb{B}$ and the principal block of $\mathrm{HS}$}\label{gr:17.6.5}
The sum $30+79$ must split since its vector $2a$ would force the vertex to be $D$, contrary to the quotient $30$. Thus $79$ too is simple. All three of $30,33,79$ have images of dimension $1$ by the calculation at $D$.

In the coset module for $H=2^{9+16}.\mathrm{Sp}_8(2)$ every nonempty proper part of $30+79+97$ would give a summand with vertex $D$ if indecomposable, by the vectors above. The following argument bounds the fixed cosets of $D$. A plane in $H$ conjugate to $D$ projects into $\mathrm{Sp}_8(2)$ with nonidentity elements whose fixed spaces have codimension $2$ or $4$. These are read from the fusion and centraliser orders $|\mathrm{Sp}_{8-2r}(2)|\,|\mathrm{GU}_r(2)|$ for a fixed space of codimension $2r$, by the orthogonal decomposition into the fixed space and the nontrivial unitary space. For the four multiplicities $m_L$ on the natural space write $s=\sum m_L\le4$. Then $s-m_L\in\{1,2\}$ for each $L$, so $4\le3s\le8$ and hence $s=2$, giving $0,0,1,1$ up to order. Thus there is at most one class of planes, the two nontrivial spaces being orthogonal symplectic planes, and complements being conjugate. The normaliser in the quotient has order $9\cdot720\cdot8$, by the action on the two planes and the fixed space of dimension $4$. In the normal $2$-group the centraliser orders for the lines are $557383680/4354560=2^7$ and $106168320/12960=2^{13}$, each occurring twice. Counting the fixed dimensions on elementary abelian sections gives the exponent $(2(7+13)-25)/3=5$ for the plane. Indeed each nontrivial irreducible is fixed by exactly one line, and the centralisers lift by coprime action. Hence the number of fixed cosets is at most
\[
 |N|/(2^5\cdot9\cdot720\cdot8)=1134 .
\]
Two summands with vertex $D$ require at least $2\cdot729$ fixed points. Thus the projection is indecomposable. The maps to $30,79$ and the vector $2a+d$ show that the vertex is a line. Twist by a linear character so that the missing linear character corresponds to the missing one for $\mathrm{HS}$. The images of $30,79$ form a pair by their common restriction at $Q$ and transitivity of the Brauer construction. Among the three linear characters on the $\mathrm{HS}$ side the only complete pair is that for $1,154$. For $\mathrm{SD}_{16}$ the lines form one orbit, so a common quotient of dimension $1$ determines the same module with vertex a line. Thus $30+79+97$ corresponds to $1+154+1408$. Its endomorphism algebra has dimension $3$ and it has the two simple quotients $30,79$, so the two triangles for the hearts apply. This gives a fourth simple module, corresponding to $1253$.

\subsubsection{Block $3$ of $\mathbb{B}$ and the principal block of $\mathrm{HS}$}\label{gr:17.6.6}
Inducing character $389$ of $A_0$ gives total vector $3a$ in pair $\mathrm{III}$. No nonempty part has zero vector. A summand with a vertex of order $3$ is also impossible since both coordinates of a projective cover in that pair are positive. Every summand therefore has vertex $D$. By the argument with simple quotients both copies of $43$ split off, leaving $V=109+111$ indecomposable by the negative coordinate of $111$. Its image and that of $43$ are distinct modules of dimension $1$ forming a pair. Indeed their constructions at $Q$ restrict to the same simple of $F$, so transitivity gives the same sign on the involution centralising $Q$ after removing the common matrix factor.

The sign induction $Z=43+109$ cannot split. A separate $109$ would be simple with vertex $D$ by its vector $a+d$, and would be a quotient of $V$ by reduction of $\Hom$, forcing $V$ to be simple. But $\dim\End(V)=2$. Thus $Z$ has a vertex of order $3$ by its map to $43$ and vector $2a+d$. Twist by a linear character so that $43$ corresponds to $22$. Then $V$ corresponds to $770+1925$. Comparing $Z$ with the second module with a vertex of order $3$ of $\mathrm{HS}$ gives a simple heart $S$ corresponding to $748$. As $109$ occurs in both lifts, there is a nonzero map $V\to Z$. This map lands in the radical and cannot have image in the socle since $\Hom(V,43)=0$. Hence $V$ has quotient $S$ and its head and socle are both $S$ by the dimension of its endomorphism algebra. Its heart now corresponds to $1+22+1176$. The endomorphism algebra of this heart is $k^3$ since every endomorphism of the heart factoring through a projective module is zero. Each summand is self-dual, since the equivalence commutes with duality, the three target simples are self-dual and there are no projective summands. Indeed duality commutes with tensoring by the self-dual Green correspondent of the regular bimodule. The norm from coinvariants to invariants is an isomorphism here, since the bimodule is projective on the side over which the tensor product is taken. The linear characters used for tensoring have order dividing $2$. Thus these summands are simple and together with $S$ give four pairs of corresponding simple modules.

Write $S_{64}$ for the simple summand of the heart of $V$ corresponding
to $1$. The image of $1$ over $k[D\rtimes E]$ has dimension $1$. Inserting the matrix factor for
block $3$ gives a simple on $N$ trivial on $D$. Its Green correspondent
in $G$ is a trivial source module with vertex $D$ and has to be $S_{64}$
by the stable equivalence. Its lift has irreducible character since
the reduction is simple. The head and socle of $Z$ are both $43$,
so $\dim S=\chi_{109}(1)-\chi_{43}(1)$. The heart of $V$ also
contains the simple $43$ corresponding to $22$. Consequently
\[
 \dim S_{64}\leq\dim V-2\dim S-\chi_{43}(1)
 =\chi_{111}(1)-\chi_{109}(1)+\chi_{43}(1).
\]
The three degrees on the right are $1679281227336960$,
$1458928219297500$ and $7331420799495$, respectively.
The bound is $227684428838955$. In this block only $43$ and
$64$ have degree at most this bound, since
$\chi_{64}(1)=38658236225625$ and the next degree is
$\chi_{96}(1)=718889622405120$. As $43$ corresponds to $22$,
the lift of $S_{64}$ has character $64$.

Let $X$ be the summand with character $64+96$ in the table.
Suppose that it splits. Then $96$ gives a simple trivial source module
$M$ with vertex $D$, by the vector $a+d$. Its Brauer quotient at $Q$
restricts to the direct sum of the two simples of $F$ in pair $\mathrm{III}$.
Indeed it is self-dual, and the two factors are distinct and self-dual.
By transitivity $M(D)$ restricts to two copies of the simple of $K$
of dimension $729$ belonging to this pair. Thus the image of $M$
over $k[D\rtimes E]$ is a self-dual simple of dimension $2$.

Write $E=\langle r,t\rangle$ with $r$ of order $8$, $t$ an involution
and $trt=r^3$, where $E_Q=\langle r^4,t\rangle$.
In a simple module of dimension $2$ the eigenvalues of $r$ are distinct
and of the form $\xi,\xi^3$. Self-duality forces $\xi$ to have order
$4$. Thus $r^4$ acts trivially and $t$ interchanges the eigenspaces.
In particular both linear characters of $E_Q$ trivial on $r^4$
occur. The image of $Z$ with projective summands omitted is induced
from such a character inflated to $Q\rtimes E_Q$, since it has a
quotient of dimension $1$ from $43$. By reciprocity it maps onto the image of $M$.
This epimorphism survives in the stable category by the projective
cover argument, whereas $\Hom(Z,M)=0$ by reduction of $\Hom$.
This contradiction proves that $X$ is indecomposable.

The quotient $S_{64}$ and the vector $a+2d$ now show that $X$ has
a vertex of order $3$. Since $\dim\End(X)=2$, its head and socle
are both $S_{64}$. The corresponding module for $\mathrm{HS}$ has
character $1+154+1408$, since the common quotient of dimension $1$ determines
the induced module. In this module divide out the copy of $1$ in the
socle and take the kernel of the projection onto $1$ in the head.
The result $Y$ has successive layers $j/o/j$. Indeed, after division
by the entire socle, the extension of $j$ by $o$ is nonsplit.
Otherwise the inverse image of a simple submodule $j$ would be
semisimple since there are no extensions between $j$ and either
socle constituent. Dually the extension at the other end is nonsplit.
Comparing just the inclusions and projections for $S_{64}$ and $1$
in the two triangles shows that
\[
 R=\operatorname{rad}(X)/\operatorname{soc}(X)
 \quad\text{corresponds in the stable category to}\quad Y .
\]

The stable endomorphism algebra of $Y$ is $k$. In fact
$\dim\End(Y)=2$ since $Y$ is uniserial with two factors $j$,
and the map from head to socle factors through the projective
cover $P_j$. To see this, use the basic algebra $H$ of the
principal block of $\mathrm{HS}$. By the Cartan matrix $e_jHe_j$
is symmetric local of dimension $3$, hence isomorphic to
$k[t]/(t^3)$ since its socle has dimension $1$.
On multiplication by $e_j$ an embedding $Y\to P_j$ and a cover
$P_j\to Y$ become an injection onto the radical and a surjection
with kernel the socle of this local algebra. Their composite on $Y$
is therefore nonzero. As no nonzero endomorphism of $R$ factors
through a projective, $\End(R)=k$. Self-duality of $R$ and of its
composition factors proves that $R$ is simple. It differs from the
four simples already considered, since $Y$ is indecomposable,
nonprojective and nonsimple.

\subsubsection{Block $6$ of $\mathbb{B}$ and the principal block of $\mathfrak{S}_6$}\label{gr:17.6.7}
The two simples $63,76$ give linear characters after projection to the factor $\mathrm{II}$ and removal of $W$. Their ratio is the determinant on $E=D_8$. Indeed in both $\mathrm{II}$ and $\mathrm{IV}$ they have opposite signs at the involution centralising $Q$, by the two different simple modules of the block of cyclic defect and transitivity of the Brauer construction. Conjugate this involution by an element taking $\mathrm{IV}$ to $\mathrm{II}$, whose image lies in $\mathrm{SD}_{16}-E$. These involutions represent the two reflection classes of $E$ and generate it. For example if $r$ generates the cyclic group of order $8$ and $t$ is the involution centralising $Q$, then $trt=r^3$ and $E=\langle r^2,t\rangle$.

Tensor with a module of dimension $1$ to obtain $1,\operatorname{sgn}$ on $\Norm_{\mathfrak{S}_6}(D)=D\rtimes D_8$, where a transposition in a triple and the interchange of the triples give the two negative signs. Restriction gives a stable equivalence of Morita type for the principal block here since distinct Sylow subgroups meet trivially. Indeed a nonidentity element determines its partition into triples. Equivalently the permutation module on Sylow subgroups has just the fixed coset and regular orbits on restriction to $D$, and the other double cosets in Mackey's formula give projectives.

The negative coordinate makes $63+105$ indecomposable. The projection $63+76+100$ cannot be indecomposable. A vertex $D$ would contradict the conclusion for simple quotients and a vertex of order~$3$ would give a projective indecomposable supported in just one pair, whereas both pairs occur. Negativity forces the splitting $63$ and $76+100$. The two summands with characters $63+105$ and $76+100$ have vertices of order $3$ by their nonzero vectors and simple quotients. They correspond to the permutation modules on six points of $\mathfrak{S}_6$, tensored with the sign representation when necessary, in the natural or exceptional action. Indeed the restriction to $D$ has two transitive summands whose kernels form one line orbit, and the exceptional automorphism interchanges the two orbits by interchanging the cycle types. Indeed embed $\mathrm{PGL}_2(5)$ in $\mathfrak{S}_6$ by its action on the projective line. The action of $\mathfrak{S}_6$ on the six cosets is faithful, since no nontrivial normal subgroup lies in this subgroup of order $120$. An element of order $3$ in the subgroup has no fixed point on the projective line, since a point stabiliser has order $20$, but fixes a coset. Hence the two cycle types are interchanged. The quotient of dimension $1$ fixes the choice for that orbit. On restriction to the normaliser the two transitive $D$-summands are interchanged by $E$, so the restriction is indecomposable. Indeed each summand occurs once and the two kernels differ. In each action the untwisted permutation module has trivial head and socle, endomorphism algebra of dimension $2$ and simple heart of dimension $4$ by the decomposition matrix. Both $63+105$ and $76+100$ have endomorphism algebra of dimension $2$ by reduction of $\Hom$. The two triangles therefore give simple hearts for these summands. They are different since their Brauer characters are $\chi_{105}^0-\chi_{63}^0$ and $\chi_{100}^0-\chi_{76}^0=\chi_{91}^0-\chi_{63}^0$ with $\chi_{105}(1)\ne\chi_{91}(1)$. This again gives four pairs of corresponding simple modules.

\subsubsection{The algebras after restriction to the remaining idempotents}\label{gr:17.6.8}
Compose the stable equivalences through the common group algebras $k[D\rtimes E]$, tensoring with the modules of dimension $1$ specified above. Use basic algebras and remove projective bimodule summands. The four correspondences between simple modules in each case hold in both directions. The images are simple as modules, since the remaining bimodules send simples to indecomposable nonprojective modules by \S\ref{ap:lifting:stable} of Appendix~\ref{app:lifting}. By Hu and Xi~\cite[Lemma~3.4 and Theorem~1.2]{ar14127301} it suffices to lift the resulting stable equivalence of Morita type between the algebras obtained by restriction to the remaining idempotents. The algebras are symmetric, the idempotents are Nakayama-stable and the semisimple quotients separable. There are no semisimple direct summands in the corners, since for each primitive idempotent still present the map from the head of the corresponding projective module to its socle is a nonzero radical endomorphism.

For block $6$ only the vertex for the simple of degree $6$ remains. The corresponding Cartan entry is $3$, so the corner is $k[t]/(t^3)$. In the other two cases write $H$ for the basic algebra of the principal block of $\mathrm{HS}$ and write paths from left to right. The following multiplication checks distinguish the corners from other algebras with the same Cartan matrix. Use a symmetrising trace on $H$, which pairs opposite spaces perfectly. At a vertex $a$ the local algebra $H_a=e_aHe_a$ is symmetric with one-dimensional socle. Such a local algebra of dimension $2$ or $3$ is generated by one nilpotent element.

For block $2$ the remaining vertices $i,w,z$ have Cartan matrix
\[
 \begin{pmatrix}2&1&0\\1&3&2\\0&2&3\end{pmatrix}.
\]
By the trace pairing the products of the two opposite arrows between $i$ and $w$ in this corner span the socles at $i$ and $w$, since the local radicals annihilate both arrows. There are $r:w\to z$, $s:z\to w$ with $rs$ outside the socle of $H_w$. Suppose otherwise. Then all reverse products are in the socle too, since $(sr)^3=0$ and $(sr)^2=s(rs)r=0$ (the spaces of dimension $2$ between the distinct vertices $w,z$ are killed by the square of a local radical). In $H$ the space from $z$ to $w$ has dimension $2$ and just one arrow, so choose a nonzero longer path and pair it with a map $r:w\to z$ to give nonzero trace. The last arrow into $w$ comes from $z$ or $o$. If it comes from $z$, then cyclic permutation under the trace gives a socle product times a radical loop, which is zero. Otherwise write the path as $y t$ with $y:z\to o$ and $t:o\to w$. Then $tr:o\to z$ is a nonzero map from $o$ to $z$. Duality fixes the simple modules and their projective covers, so it gives a nonzero map from $z$ to $o$ through $w$. Since this space has dimension $1$ by the full Cartan matrix, $y$ factors through $w$. Again the trace vanishes by a socle product times a radical loop. This contradiction proves the assertion.

Now $(rs)^2$ and $(sr)^2$ are nonzero by trace symmetry. It follows that $r,rsr$ and $s,srs$ span the two mixed spaces. The two paths spanning the socle at $w$ agree after rescaling and all cross paths vanish. These bases give the Brauer tree algebra of a path of length $3$, with multiplicity $2$ between $w$ and $z$. Thus the targets for both blocks $2$ and $6$ are representation-finite. The algebras stably equivalent to these corners are representation-finite as well. These symmetric algebras are therefore Frobenius-finite. Hu and Xi~\cite[Theorem~1.1]{ar14127301} give the required lifts.

For block $3$ the target $L$ on $i,o,j$ has Cartan matrix
\[
 \begin{pmatrix}2&2&1\\2&4&2\\1&2&3\end{pmatrix}.
\]
Write $A$ for the basic algebra of block $3$ and $e,f$ for the
idempotents of $A,H$, respectively, complementary to the four pairs of corresponding simple modules, so $L=fHf$. Use right modules via inversion and let $B$
be the $A$-$H$-bimodule inducing the equivalence after removal of projective bimodule summands. It sends
$R$ to $Y$ as a module, by indecomposability of the image of a simple.
The kernel and cokernel of the multiplication map
$Re\otimes_{eAe}eA\to R$ are killed by $e$. All their composition
factors therefore belong to the four pairs removed. The exact functor
$-\otimes_A Bf$ kills these factors. Hence
\[
 Re\otimes_{eAe} eBf\simeq Yf .
\]
The module $Re$ is simple and $Yf$ is still uniserial with layers
$j/o/j$, since $Y$ is supported on these vertices.

Write $P_a=e_aL$. Every path of positive length in $H$ ending at
$i$ ends in the arrow $\gamma:o\to i$, and every such path ending
at $j$ ends in the arrow from $o$ to $j$. Since $o$ is still present,
these are also the only arrows into $i$ and $j$ in $L$. The same
argument applies to arrows out of the two vertices. In particular
there is no extension between $i$ and $j$.

By the Cartan matrix $\Omega(Yf)\subset P_j$ has composition
factors $i,o,j$ once each and simple socle $j$. Every nonzero
submodule contains this socle. A proper submodule having $i$ as
a composition factor would therefore be a nonsplit extension of
$i$ by $j$. Hence the radical has no factor $i$, and the head
contains $i$. It is simple, since otherwise the inverse image of
$i$ in $\Omega(Yf)$ would again be such a proper submodule.
Subtracting these three factors from those of $P_i$ shows that
$\Omega^2(Yf)$ has just two factors $o,i$. Its socle is $i$, the
socle of $P_i$, so $\gamma$ acts nontrivially.
Compose on the target with the shift $[-2]$, which induces
$\Omega^2$ on the stable category, and then with the equivalence
given by the tilting complex
\[
 T=[P_i\xrightarrow{\gamma}P_o]\oplus P_o\oplus P_j ,
\]
where $P_i$ is in degree $-1$ and the other terms are in degree $0$.
Every map from $P_i$ to $P_o$ or $P_j$ factors through $\gamma$,
since every nonconstant path ending at $i$ ends in $\gamma$.
Thus $\Hom(T,T[1])=0$ in the homotopy category. Symmetry gives
vanishing for the opposite shift. The terms lie in two consecutive
degrees, and the triangle for $\gamma$ gives generation. Apply
$\operatorname{RHom}_L(T,-)$ to $\Omega^2(Yf)$. On the first
summand the map between the two one-dimensional spaces is an
isomorphism, by the action of $\gamma$. The only cohomology is
one-dimensional in degree $0$ at the summand $P_o$.

Consequently the composite stable equivalence of Morita type
sends $Re$ to this simple module in the stable category. The argument uses \S\S\ref{ap:lifting:stable} and~\ref{ap:lifting:tilt} of Appendix~\ref{app:lifting}
for the standard equivalence and the functor it induces on the stable category.
After omission of projective bimodule summands the correspondence
holds on modules in both directions. Apply Hu and Xi~\cite[Lemma~3.4 and Theorem~1.2]{ar14127301} again. On the remaining two summands
the Cartan matrix, calculated from $[P_o]-[P_i]$ and $[P_j]$, is
\[
 \begin{pmatrix}2&1\\1&3\end{pmatrix}.
\]
This corner is symmetric. The mixed spaces are one-dimensional
and the local radicals annihilate them. Thus the products of
opposite generators span the two socles by the trace pairing.
The local algebras are truncated polynomial rings of dimensions
$2$ and $3$. These products give the Brauer tree algebra with two edges
and exceptional multiplicity $2$ at the outer end of $j$.
As for block $2$, representation-finiteness on both sides gives
the lift by~\cite[Theorem~1.1]{ar14127301}.

Undo the derived equivalence and the shift, applying Hu and Xi~\cite[Theorem~1.2]{ar14127301} at each restriction. Both $\mathrm{HS}$ and $\mathfrak{S}_6$ have abelian Sylow $3$-subgroups of order~$9$. By Koshitani and Kunugi~\cite[Theorem~(0.2)]{KK9}, each principal block is splendidly Rickard equivalent to its Brauer correspondent. Composing the three lifts with these equivalences and passing back to the full matrix algebras on the normaliser side gives the two-sided tilting complexes of Proposition~\ref{bthree:main}.

\subsection{The prime $5$}\label{gr:17.7}
There are $28$ blocks in the table. The six requiring invariance are the two Hall--Janko blocks and the indicated blocks of $\mathrm{He}$, $2.\mathrm{Suz}$, $2.\mathrm{Fi}_{22}$ and $\mathrm{Fi}_{24}'$.

\subsubsection{Invariance of the complexes at $p=5$}\label{spfive:section}\label{gr:17.7.1}
All modules here are right modules. By Corollary~\ref{cor:cyclic}, it suffices in each of the six cases to construct a two-sided tilting complex invariant under the simultaneous action on the two blocks. For the Fischer groups determine the images of the simple modules by calculations on one side. For $2.\mathrm{Suz}$ the argument also requires the equivalence for $2.G_2(4)$.

In the notation of
Appendix~\ref{app:lifting}, let $M$ give the initial stable equivalence
of Morita type, invariant as a bimodule modulo projective bimodules.
Suppose that all changes by tilting complexes are on one side and that eventually all simple modules correspond. At each step suppose that the action preserves the additive category generated by the summands of the tilting complex and the sets of simple modules to be deleted on the two sides. The lift may be chosen invariant. After passage to basic algebras an action preserving the
additive category generated by the summands of a basic tilting complex preserves the complex
up to isomorphism. Conjugate the action by the standard derived
equivalence. The resulting autoequivalence takes the regular
module to itself up to isomorphism, and so does its inverse.
Taking cohomology in degree $0$ of the two complexes of bimodules gives inverse Morita bimodules, with
the action on morphisms of projective modules induced by the action on chain maps
modulo homotopy. The choice of an isomorphism of the two sums affects
the induced automorphism of the endomorphism algebra only by an
inner automorphism. By Section~\ref{ap:lifting:stable}, tensoring
with the two-sided tilting complex preserves isomorphisms in the
singularity categories of bimodules. In this category the composite
is therefore invariant under the original action on the unchanged
side and the transported action on the new algebra.

At each deletion the action takes the sum of the remaining primitive idempotents to a conjugate idempotent, since the corresponding projectives are permuted. The automorphism can therefore be composed with an inner automorphism so that it fixes this sum on either side. A stable isomorphism between the bimodule with the two actions twisted and the given bimodule is an isomorphism
after deleting from each bimodule its summands that are projective as bimodules.
Consequently it restricts to an isomorphism on the two corners.
By Proposition~\ref{ap:lifting:prop:cuts} of Appendix~\ref{app:lifting}, the projective summands in composites of the normalised bimodules are supported on the remaining idempotents.
Conversely the extension of projective complexes from a corner
commutes with the action, by multiplication with the corresponding
idempotent. In Proposition~\ref{ap:lifting:prop:complete} of Appendix~\ref{app:lifting} choose
minimal approximations, treating the highest positive degrees first
and then the lowest negative degrees. The action preserves these
degrees, the approximation triangles up to isomorphism and the
summands split off at the end. This proves invariance of the full
tilting complex at each stage.

The resulting heart on the changed side is therefore invariant.
Its simple objects represent precisely the images in the stable category from the
unchanged side by the theorem of
Appendix~\ref{app:lifting}. Apply Lemma~\ref{spthree:kernel} to
the original stable bimodule, taking its inverse if the changed side
was the source. This last step uses invariance of the bimodule
in the singularity category of bimodules. The permutations on the
two sets of simples alone would not determine the two-sided action.

For the second observation let $D\cong C_5^2$ be a Sylow $5$-subgroup of $G$. Let $b$ be a block of $kG$ with defect group $D$ and
$c$ its correspondent in $N=\Norm_G(D)$. Assume that
$\Br_D(b)=\Br_D(c)$ is a single block of $k\Cent_G(D)$, with
block algebra isomorphic to $kD$. Suppose that an automorphism $y$ of $G$ of order prime to $5$ stabilises the maximal pair and fixes a representative of each $N$-orbit of lines of $D$.
In the cases below $y$ fixes all the lines or there is only one orbit.
In the latter case take the representative to be fixed by $y$.
The stable equivalence with the full normaliser can be made invariant
under $y$. The following choices of equivariant maps apply to the construction of Linckelmann~\cite[Theorem~A.2]{Linck09}.

Let $Y=\langle y\rangle$. Since $D$ is abelian, it is a Sylow $5$-subgroup of $\Cent_G(Q)$ for every $Q\le D$. For any line $Q\le D$ there is a unique
$b$-pair on $Q$. Indeed extend such a pair to a maximal pair.
Its defect group lies in $\Cent_G(Q)$ by abelianness and is conjugate
to $D$ there. The maximal pair on $D$ is unique, and conjugation
inside $\Cent_G(Q)$ fixes the original pair. The same argument applies
to $c$. For the chosen line $Q$ let
$e_Q=\Br_Q(b)$ and $f_Q=\Br_Q(c)$. Set
\[
 C=\Cent_G(Q),\quad C_0=\Cent_N(Q),\quad
 L=\Norm_G(Q,e_Q),\quad L_0=\Norm_N(Q,f_Q).
\]
Then $C_0=\Norm_C(D)$ and $f_Q$ is the correspondent of $e_Q$.
By conjugacy of the maximal pairs above $(Q,e_Q)$ under $C$ it follows that
$L=CL_0$, with $L_0=\Norm_L(D)$. The blocks $e_Q,f_Q$ are $Y$-stable.
Take the fibre product of $L\rtimes Y$ and $L_0\rtimes Y$ over their
common quotient by $C$ and $C_0$, respectively, of order prime to $5$.
Denote it by $F$. The quotient blocks of $C/Q$ and $C_0/Q$ have defect group $D/Q$ of order $5$. Moreover
$\Norm_{C/Q}(D/Q)=C_0/Q$ and $\Norm_{(L\rtimes Y)/Q}(D/Q)=(L_0\rtimes Y)/Q$.
Use the construction in the proof of Proposition~\ref{prop:cyclicdef}
for $C/Q$ inside $(L\rtimes Y)/Q$. If $D/Q$ is normal in $C/Q$, then $C=C_0$. In this case take the regular block bimodule in degree $0$, with zero term in degree $-1$. Otherwise the projective cover and the selected summands
of that construction give the map with action of $F/(Q\times Q)$.
Adjoin the omitted projective summands of the restriction bimodule
by identity maps. The domain of this differential is projective over
$F/(Q\times Q)$ by the index. Lift it to a projective for $F/\Delta Q$
and lift the differential into $e_Q kC f_Q$. The first lift exists by
idempotent lifting since the kernel is a normal $5$-group, and the
second by projectivity.

Consider the effect of the lift. Both terms are projective on each
side and the two actions of $kQ$ coincide. The two adjunction units
are quasi-isomorphisms after reduction by the augmentation ideal of
$kQ$. Indeed the one-sided Hom complexes commute with reduction by
projectivity, and modulo $Q$ the result is the equivalence for blocks with cyclic defect groups. The
cones are bounded complexes of finitely generated projective $kQ$-modules, so are acyclic
already over $kQ$, by splitting off the invertible entries of the
differentials. They are even contractible as bimodule complexes.
For instance on the $C$ side every product involving the lifted
projective or its dual is projective over $k[(C\times C)/\Delta Q]$.
Indeed it suffices to treat $kC\otimes_{kQ} kC_0$ in place of
the lifted projective, using one-sided
projectivity of the other factor. The same holds on the $C_0$ side.
In either cone all terms outside degrees $-1,0$ are therefore
projective and injective over the indicated quotient algebra. Splitting
them off leaves an acyclic complex in degrees $-1,0$.

Write $P_Q$ for the lifted projective. Its restriction to
$C\times C_0$ lies in the summand cut out by $e_Q$ and $f_Q$.
Indeed this holds on reducing modulo $(Q\times Q)/\Delta Q$, so
the complementary summand vanishes by Nakayama's lemma. Use in
degree $-1$ the direct sum over the chosen lines of
\[
 b\,\operatorname{Ind}_{F}^{(G\times N)\rtimes Y}(P_Q)\,c .
\]
The differential is induced by the map just constructed followed by
inclusion in $kG$ and projection into $b kG c$. As $F$ contains the
diagonal $Y$, forgetting $Y$ gives one such summand per orbit, induced from
$\Norm_{G\times N}(\Delta Q)=F\cap(G\times N)$. Denote the resulting
complex by $X$, with $b kG c$ in degree $0$. At $\Delta Q$
a contribution from the induction for a line $R$ requires conjugacy
of $\Delta Q$ and $\Delta R$, by projectivity modulo $\Delta R$.
The second component then gives $N$-conjugacy of the two lines.
For $R=Q$ only the identity coset of the normaliser contributes.
The Brauer construction on the differential gives exactly the lifted
map, since the two block projections at $Q$ are $e_Q,f_Q$ and the map has image in $e_Q kC f_Q$. At
$\Delta D$ the result is the regular bimodule of $k\Cent_G(D)\Br_D(b)$.

To deduce the stable equivalence, argue as in~\cite[proof of Theorem~A.1]{Linck09}. The cones of both adjunction maps have terms which are summands of
permutation modules induced from diagonal subgroups of $D$, up to
conjugacy. Indeed $b kG c$ is a summand of $kG$, the permutation module on $(G\times N)/\Delta N$ with $\Delta D$ a Sylow $5$-subgroup of $\Delta N$, and the other term
is obtained by induction from modules projective modulo the diagonal
lines. In forming the products, any conjugation between subgroups of
$D$ in $G$ is realised in $N$, by Sylow conjugacy in the centraliser
of the image. For $1\ne R\le D$ this gives
\[
 (X\otimes_{kN}X^\vee)(\Delta R)
 \cong X(\Delta R)\otimes_{k\Cent_N(R)}X^\vee(\Delta R)
\]
and likewise in the opposite order. Indeed by the preceding fusion
argument every embedding contributing to~\eqref{eq:fixedtensor}
is conjugate to the inclusion in the intermediate group.
Under the one-sided endomorphism
description the identity induces the identity on the Brauer quotient,
giving the asserted correspondence between the adjunction units.

Consequently the cones at $\Delta R$ are contractible over the
centralisers. A contraction may be averaged over the normaliser,
since the index of the product of the centralisers in the normaliser of $\Delta R$ is prime to $5$. Indeed the quotient acts faithfully on $R$ and, by the conjugacy argument above, its action is induced by $\Norm_N(R)$. The latter has normal Sylow subgroup $D$ centralising $R$. At all other nontrivial $5$-subgroups not conjugate to such a diagonal, the Brauer quotients vanish by the description of the terms. Bouc's criterion, as used in~\cite[proof of Theorem~A.1]{Linck09}, gives perfection of both
cones as bimodule complexes. Thus $X$ gives the required stable
equivalence. By Appendix~\ref{app:lifting}, \S\ref{ap:lifting:stable}, its image in the singularity category of bimodules has a representative projective on both sides which gives a stable equivalence of Morita type. Removing projective bimodule summands preserves invariance under $Y$ by Krull--Schmidt.

\subsubsection{The principal block of $\mathrm{He}$ at $p=5$}\label{spfive:held}\label{gr:17.7.2}
Once the images of the first ten simple modules are known, the only information needed from the block of $\mathrm{He}$ for the last four consists of its Cartan matrix and the actions of duality and of the outer automorphism on the simple modules. In particular no source need be chosen for either simple module of dimension~$925$.

Use the normalisers calculated at the beginning of Appendix~\ref{app:heldouter}, with matrices
for the right action $v^g=g^{-1}vg$ on $D$ as in Appendix~\ref{app:heldimages}. Write
$N=D\rtimes E$, where $E=4.\mathfrak{A}_4$ acts on its natural
module $V$. In a suitable basis its generators are
\[
 i=\operatorname{diag}(2,3),\qquad
 j=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 3(1+i+j+ij),\qquad 2I .
\]
In the larger normaliser take $y=\operatorname{diag}(1,2)$ in
$4.\mathfrak{S}_4$. Its square belongs to $E$. The six lines form
one orbit. Take for $Q$ the first coordinate line and denote the
second by $Q'$. The centralisers are $Q\times\mathfrak{A}_5$ and
$Q\times D_{10}$, where $D_{10}=Q'\rtimes\langle y^2\rangle$.
The complementary factors $\mathfrak{A}_5$ and $D_{10}$ are characteristic in the two centralisers, the former as the derived subgroup and the latter as the subgroup generated by the involutions. In the construction above one can therefore tensor the differential for the quotient groups with
$kQ$. This is the map of Appendix~\ref{app:heldimages}. Indeed, on
restriction to $D_{10}$ the simple module of dimension $3$ in the principal block has
a single Jordan block on $Q'$ and its head affords the sign
character. The other simple module in the principal block is
trivial. Thus neither restriction has a projective summand.
A projective bimodule summand would give a nonzero projective summand on restriction of some simple module, so there is none. The exceptional vertex of the Brauer tree is the leaf incident with the edge of the $3$-dimensional simple. The distances of the two edges from this vertex differ by $1$, so the parity condition in~\cite[\S3.3.1]{ar10101378} selects the $3$-dimensional simple and its sign quotient.

The map on the chosen summand requires further specification. Uniqueness of the whole projective cover need not determine the restriction of the map to a summand when the target is fixed. Let $a=2I$, $s=y^2$, $e_-=(1-s)/2$ and let $b_0$ be
the idempotent of the principal block of $k\mathfrak{A}_5$. Take the $a$-fixed
primitive idempotent $e_1$ of $e_-k\mathfrak{A}_5 b_0e_-$ selecting
the line over the sign head, as in Appendix~\ref{app:heldimages}.
The element $ay^{-1}$ centralises $D_{10}$, since it fixes $Q'$
pointwise and commutes with $s$. It acts trivially on
$\mathfrak{A}_5$, since the centraliser of a $5$-cycle in
$\Aut(\mathfrak{A}_5)=\mathfrak{S}_5$ is its cyclic group and $s$
inverts this group. Thus $e_1$ is fixed by $y$ as well.
Use multiplication
\[
 k\mathfrak{A}_5 e_1\otimes_k e_- kD_{10}
 \longrightarrow k\mathfrak{A}_5 b_0 .
\]
It is nonzero on the indicated head, of multiplicity $1$, and hence
is the restriction of a projective cover obtained by adjoining
the other head component. It commutes with simultaneous conjugation
by $a,y$. For $s$ this action agrees with the bimodule action of
$(s,s)$ since $s e_1=-e_1$ and $s e_-=-e_-$. The line stabiliser
in $E$ is $\langle a,s\rangle$ and the full line normaliser is
generated by the centraliser and this stabiliser. Tensoring with
$kQ$ with its natural action therefore gives the required map for
the fibre product. This gives the differential in Appendix~\ref{app:heldimages} with the chosen action.

Let $\eta$ be a linear character of order $3$ of $E$,
$\delta=\det V$ and $W=\operatorname{Sym}^2 V$. For each simple module $T_h$ of the normaliser the table lists the perversity and, when known at this stage, the dimension of the simple module $S_h$ corresponding to $T_h$ in the bijection induced by the inverse perverse equivalence. Each exponent $\pm1$ stands for two choices.
\[
\begin{array}{c|rrrrrrrrrr}
 h&1&2&3&4&5&6&7&8&9&10\\ \hline
 T_h&1&\delta&\eta^{\pm1}&\delta\eta^{\pm1}&\delta V&V&W&\delta W&
 V\eta^{\pm1}&\delta V\eta^{\pm1}\\
 \pi&0&7&0&8&8&5&3&8&5&4\\
 \dim S_h&1&10860&51&-&-&6528&4249&-&153&3197
\end{array}
\]
The indices $h$ refer to the normaliser. The first ten correspondences follow from Appendix~\ref{app:heldimages}. The permutation
characters of degrees $2058,8330$ give the two simples of degree $51$
and the restriction calculation for $4249$. The calculation also uses the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/He/}{ATLAS representation} of degree $153$ and its conjugate. For
$h=7,6,9_a,9_b$ the kernels after adjoining a projective cover to
the map just described, with projective summands removed, are
isomorphic to the kernels from the perverse construction by
intertwiners of ranks $81,52,52,52$, respectively. For the two projectives at $3_a,3_b$ the successive lengths after restriction and passage to the syzygy are $13,22,22,1$, giving the simples at $10_a,10_b$. For the projective at $7$ the lengths are $32,15,6,1$, giving the simple at $2$. The calculation uses the stable functor,
including the map for the chosen subgroup of order $5$. The action of $y$ inverts $\eta$ and fixes
$V,\delta,W$ up to isomorphism. Hence the sets of simple modules
of perversity at least $j$ are invariant for every $j$.
In each of the three orbits of length~$2$ among the first ten pairs,
the outer action interchanges the two modules on both sides.
For the block of $\mathrm{He}$ this follows by restriction from $\mathrm{He}.2$.

Delete these ten pairs. On the global side denote the original
projectives by $P_i$ in the numbering of the Brauer table, with
simples $S(i)$. The remaining indices are $4,8,9,17$, of degrees
$104,925,925,4116$. In this order the Cartan matrix and the
restrictions of $P_1,P_{19}$ are
\[
 \begin{pmatrix}4&2&2&1\\2&3&2&2\\2&2&3&2\\1&2&2&3\end{pmatrix},
 \qquad S(4),\qquad S(4)\oplus S(17).
\]
Indeed $19$ denotes the simple of degree $6528$. The simples with indices
$4,8,9,17,19$ are self-dual. The corner inherits duality since the
set of remaining projective modules is closed under duality, and two
distinct self-dual simple factors in a self-dual module of length $2$
force splitting. The outer action interchanges $S(8)$ and $S(9)$.

On the local side the four projectives at perversity $8$ are
obtained from the original projectives by the same shift.
After tensoring all four characters with $\delta$, write the
projectives as
$Q_W,Q_\lambda,Q_{\bar\lambda},Q_V$, with
$\lambda=\eta,\bar\lambda=\eta^{-1}$. Denote by $(i,j)_d$ the maps
$Q_i\to Q_j$ of polynomial degree $d$. They are the spaces
\[
 \Hom_E(i,R_d\otimes j),\qquad R=k[X,Y]/(X^5,Y^5),
\]
with composition by multiplication of polynomials. Indeed choose a
$\langle E,y\rangle$-invariant section of the first radical layer in
$kD$. The two lifts satisfy $X^5=Y^5=0$ and generate, giving this
presentation. The lists of degrees, with repetitions, are
\[
\begin{pmatrix}
 (0,4,4,4,4,8)&(2,6)&(2,6)&(1,5,5)\\
 (2,6)&(0,8)&(4)&(3)\\
 (2,6)&(4)&(0,8)&(3)\\
 (3,3,7)&(5)&(5)&(0,4,8)
\end{pmatrix}.
\]
Take two cosyzygies on this side. By the rule for restricted
projectives in Appendix~\ref{app:lifting}, the images of the two
restrictions of $P_1$ and $P_{19}$ are stably the corresponding
second cosyzygies $M_1,M_6$ of the restrictions of the
projectives at $h=1,6$ after the perverse equivalence.
Their composition multiplicities in the order just given are
\[
             (1,0,0,0),\qquad(3,1,1,1).
\]
For the calculation use the multiplication of truncated
polynomials as in Appendix~\ref{app:heldimages}. Start with
the original projective at $h$. For each $j=\pi(h)+1,\ldots,8$
restrict to the idempotents of perversity at least $j$ and take
the syzygy using the projective cover over that corner.
Indeed, applying $\Hom$ from the sum of the stalk complexes at
these idempotents to the minimal right approximation gives the
projective cover. Its kernel gives the next restriction.
Take the last two cosyzygies by the dual calculation
over the opposite algebra. All these computations are over
$\mathbb{F}_{25}$ and commute with extension to $k$.
For $h=1,6$ the vectors in the $4$ remaining positions after the last syzygy are, respectively, $(5,3,3,5)$ and $(10,5,5,9)$. After the first cosyzygy they are $(5,2,2,3)$ and $(7,4,4,4)$.

Use products of maps in the order of application. For
$i=\lambda,\bar\lambda$ take generators
$a_i\in(W,i)_2$ and $b_i\in(V,i)_5$. Take the tilting complex with the following summands
in degrees $0,1$, with the stalk in degree $0$,
\[
 T(4)=[Q_W\xrightarrow{(a_i)}\textstyle\bigoplus_i Q_i],
 \qquad T(i)=[Q_V\xrightarrow{b_i}Q_i],\qquad T(17)=Q_V .
\]
Matrices act on vectors on the right as in Appendix~\ref{app:heldimages}, with $X^2,XY,Y^2$ in this order for $W$. Let $g$ be the third generator of $E$ above. For $i=\lambda,\bar\lambda$ write $c_i=i(g)-i(g)^{-1}$. Thus $c_i^2=2$ and $c_\lambda=-c_{\bar\lambda}$. With $c=c_i$ one may take
\[
 a_i=\begin{pmatrix}X^2+cY^2\\3XY\\cX^2+Y^2\end{pmatrix},
 \qquad b_i=\begin{pmatrix}X^3Y^2+cXY^4\\cX^4Y+X^2Y^3\end{pmatrix}.
\]
A basis of $(V,W)_3$ is
\[
 U_1=\begin{pmatrix}XY^2&3X^2Y&X^3\\Y^3&3XY^2&X^2Y\end{pmatrix},
 \qquad
 U_2=\begin{pmatrix}X^3&3Y^3&2XY^2\\2X^2Y&3X^3&Y^3\end{pmatrix}.
\]
Indeed for a map from $Q_h$ to $Q_l$ with matrix $A(X,Y)$ the equations for the four generators $s$ are
\[
 h(s)A(X,Y)=A\bigl(s(X,Y)^{\mathrm{t}}\bigr)l(s),
\]
where in $A$ the variables $X,Y$ are replaced by $s_{11}X+s_{12}Y,s_{21}X+s_{22}Y$, respectively. These equations in each degree give the preceding dimension table. Multiplication gives $U_1a_i=b_i$ and $U_2a_i=3c_i b_i$. Hence the map
\[
 (V,W)_3\longrightarrow (V,\lambda)_5\oplus(V,\bar\lambda)_5,
 \qquad u\longmapsto (ua_i)_i
\]
is bijective. For $j\ne i$ among the two linear characters the polynomial $X^4+2c_i X^2Y^2+Y^4$ belongs to $(j,i)_4$. In the first entry of its product with $a_j$ the coefficient of $X^4Y^2$ is $c_i$, so $(W,j)_2(j,i)_4\ne0$. Thus every map from a term in degree $0$ to a term in degree $1$ is a sum of maps through the differentials. For a source
$Q_W$ use $a_i$ and $a_j(j,i)_4$, and for a source $Q_V$ use the
target differential, using bijectivity above when the target is $T(4)$.
Thus there are no nonzero maps in the homotopy category from
the complex to any of its positive shifts. By symmetry the same
holds for the negative shifts. Generation follows first for
$Q_i$ and then for $Q_W$ from the triangles. The tilting complex is invariant
since the action preserves polynomial degrees and permutes the two
linear characters. The matrix of alternating sums of the projective terms, in the order $T(4),T(\lambda),T(\bar\lambda),T(17)$, is
\[
 A=\begin{pmatrix}
 1&-1&-1&0\\0&-1&0&1\\0&0&-1&1\\0&0&0&1
 \end{pmatrix}.
\]
If $C$ is the matrix of dimensions obtained by counting the degrees above, then the matrix $ACA^{\mathrm{t}}$ is the indicated Cartan matrix for $\mathrm{He}$. For $T(4)$ a chain endomorphism acts
by a common scalar on the tops since both $a_i$ are nonzero of degree
$2$. The same holds for $T(i)$ by $b_i\ne0$. The kernel on these
scalars is nilpotent since its maps have positive polynomial degree. The summands are pairwise nonisomorphic by their distinct classes.

On $M_6$ the precomposition maps induced by $(a_i)$ and by the
two $b_i$ have ranks $2,1,1$, respectively. Thus applying derived
$\Hom$ from this tilting complex gives modules in degree $0$ with vectors of composition multiplicities
$(1,0,0,0)$ and $(1,0,0,1)$ for $M_1$ and $M_6$. The first is the
simple at $4$. The splitting on the global side forces the second
to be its direct sum with the simple at $17$, since the diagonal
entries $4,3,3,3$ of the Cartan matrix exclude a projective summand
in length $2$. Delete these two pairs.

It remains to compare the two simple modules on each side.
By Appendix~\ref{app:lifting} the stable equivalence of Morita
type obtained by restriction to the two remaining vertices
takes the restriction $K$ of the global projective $P_4$ to
the restriction $K'$ of the projective at $T(4)$, up to stable
isomorphism. Use the basic algebras of the two corners.
Both Cartan matrices are
$\left(\begin{smallmatrix}3&2\\2&3\end{smallmatrix}\right)$,
and both $K$ and $K'$ have composition multiplicities $(2,2)$.
The outer automorphism interchanges the two simple modules on
each side, preserves $K'$ up to isomorphism and commutes with
the stable equivalence. Indeed the pairs removed form invariant
sets and $y$ interchanges $T(\lambda)$ and $T(\bar\lambda)$
and preserves $T(4)$.

Let $B$ be the basic algebra on the local side and let $J$
be its radical. Then $J^3=0$. In fact the degree lists show
that in a chain map between the two complexes $T(i)$ the
components have polynomial degrees $0,4,8$ only. For an
endomorphism the scalar terms agree by the chain condition
and $b_i\ne0$. For a map between distinct summands the scalar on
the common term $Q_V$ vanishes by the same condition, since the
other component has positive degree. Every radical map thus has
components of degree at least $4$. Three such maps compose to
zero in $R$. The radical square of either indecomposable
projective is nonzero since its radical has length $4$ and
its socle is simple. Hence $J^2=\operatorname{soc}B$.

Let $M,M'$ be the indecomposable nonprojective images of the two
global simples. The outer automorphism interchanges them, so
they have equal length $l$. Each indecomposable projective
has length $5$. Applying the exact functor inducing the stable
equivalence to a composition series of $K$ gives
$4l\equiv4\pmod5$. Suppose that $l>1$. The socle of $B$ kills
$M$, since otherwise an indecomposable projective would split
off. Thus the radical of $M$ equals its socle, since a simple
submodule outside the radical would be a direct summand. Write
$t,s$ for the lengths of the head and socle of $M$, respectively.

The spaces of stable homomorphisms between $M$ and $K'$ in both directions
have dimension at most $2$, by the multiplicities in $K$.
If $K'$ is semisimple these dimensions are $2t,2s$, since
a map between a simple module and $M$ in either direction
factoring through a projective is zero. Otherwise the head and
socle of $K'$ each have multiplicities $(1,1)$. Indeed their
lengths are positive and even by invariance and less than $4$.
The maps from its head to the socle of $M$ span
a space of dimension $s$. Maps $K'\to M$ factoring through a
projective span a space of dimension at most $t$. Indeed they
factor through the projective cover of $M$, and for each of its
$t$ indecomposable summands $Q$, $\dim\Hom_B(K',Q)=2$
by symmetry, with the line of maps into the socle killed by the
projection. Dually use the injective hull of $M$.
In both cases $|t-s|\le2$.

Regard the maps from head to radical as a representation of the
quiver with two sources and two sinks and incidence matrix
$\left(\begin{smallmatrix}1&2\\2&1\end{smallmatrix}\right)$.
First extensions of these representations inject into first extensions
over $B$. Indeed the direct sums at the corresponding vertices define
an exact functor to $B/J^2$-modules, and in such an extension the sink
spaces are still generated by the arrows. A module splitting therefore
induces a splitting on heads and radicals. The Euler form of this quiver
gives
\[
 3\ \ge\ \dim_k\operatorname{Ext}^1_B(M,M\oplus M')
       \ \ge\ 1+3ts-t^2-s^2 .
\]
Here the upper bound follows by stable equivalence from the global
projectives of length $5$, whose simple socles lie in the radical
square. Indeed the radical square is nonzero, since the radical has length $4$ and the socle is simple. It therefore contains the socle. For the lower bound the sum of the multiplicity vectors of the two heads is $(t,t)$
and that of the multiplicity vectors of the two socles is $(s,s)$, and the identity contributes
$1$. Since $3ts-t^2-s^2=ts-(t-s)^2$ and $|t-s|\le2$, $ts\le6$. Hence
$l^2=(t-s)^2+4ts\le28$, contrary to $l>1$ and $l\equiv1\pmod5$.
Thus both images are simple.
The observations at the start of this subsection give the required
invariant two-sided tilting complex.

\subsubsection{The scalar action}\label{spfive:scalar}\label{gr:17.7.3}
Let $E=C_2\times\mathfrak{S}_3$, acting on $D$ by $-I$ and the
reflection representation, respectively. Write $A_E=k[D\rtimes E]$.
Let $d$ denote the class of the automorphism acting by $2I$ on $D$
and trivially on $E$. The calculation of Appendix~\ref{app:returns}
can be used without choosing the images of the simple modules of the global block.

In fact $d$ is in the identity component $\Out^0(A_E)$ and represents
its unique conjugacy class of nonidentity involutions. To see this
let $J$ be the augmentation ideal of $kD$. Choose a
$\langle 2I,E\rangle$-equivariant section of $J\to V=J/J^2$.
Write $X,Y$ for the images of a basis of $V$. Then
$kD=k[X,Y]/(X^5,Y^5)$. Simultaneously multiplying $X$ and $Y$
by a scalar in $k^\times$ gives an automorphism of $A_E$ fixing
$E$ pointwise. The reflection representation has a nonzero invariant quadratic, for instance the sum of the squares of the three coordinates on the plane with coordinate sum $0$. This quadratic is central in $A_E$. Multiplication of both generators by $2$ multiplies it by $4$, and the square of this automorphism is
inner. In the basic algebra the quiver is the double of a tree with
two adjacent vertices of valency $3$ and two leaves attached to
each. Indeed the arrows are given by tensoring with $V$.
At a vertex $U$ of valency $3$ the relation among the three
paths of length~$2$ from $U$ to itself comes from $\bigwedge^2 V\otimes U\simeq U$, since the sign twist of the $2$-dimensional simple of $\mathfrak{S}_3$ is isomorphic to itself.
Every component is nonzero. For a projection $q:V\otimes U\to T$
onto a neighbour the corresponding component is
\[
 u\longmapsto X\otimes q(Y\otimes u)-Y\otimes q(X\otimes u).
\]
An automorphism fixing the primitive idempotents acts by a scalar
on each arrow modulo the square of the radical. Hence the product
of the two scalars for opposite arrows is the same for all five
edges. This gives $4$ independent conditions on $10$ scalars.
Conjugation by diagonal units accounts for $5$ of the remaining
$6$ dimensions since the quiver is connected. After inner conjugation
it is possible to fix the primitive idempotents, and the kernel of the action
on the arrows is unipotent by the radical filtration. Thus
$\Out^0(A_E)$ has rank at most $1$. The scalar automorphisms above
give equality. Conjugacy of maximal tori and semisimplicity of elements
of order $2$ give the claim.

Suppose that a block has normaliser block Morita equivalent to
$A_E$, that $y$ acts there by $d$, and that there is a
two-sided derived equivalence. Suppose also that there is a stable
equivalence of Morita type invariant under the simultaneous action
of $y$. By invariance and Rouquier~\cite[Lemma~4.14 and Theorem~4.15]{ar10081971}, this stable equivalence takes $d$ to the class of $y$ on the global block. Indeed
the induced map is conjugation by tensor product modulo projective
bimodules. The two invertible bimodules to be compared are
indecomposable nonprojective, so stable isomorphism implies
isomorphism. Thus the global class has order $2$ and belongs to the
identity component of the outer automorphism group of the global block.
Applying the derived
equivalence in the reverse direction gives a nonidentity involution
of $\Out^0(A_E)$ by~\cite[Theorem~4.6]{ar10081971}. Composing with a
Morita equivalence induced by an automorphism representing a
conjugating element gives exactly $d$. Thus the two composites
are isomorphic in the derived category of bimodules.

For $J_2[1]$ and $2.J_2[6]$ the derived equivalences are due to
Holloway~\cite[Theorem~1.2 and \S2]{Holl03}.
By the \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/J2/}{ATLAS lists of maximal subgroups} the normalisers of Sylow $5$-subgroups in $\Aut(J_2)$ and $J_2$ are
$D\rtimes(C_4\times\mathfrak{S}_3)$ and $D\rtimes E$, of orders $600$ and $300$. In the larger normaliser the centralisers of the nonidentity elements of $D$ have order $50$ and the centre is trivial, by the ordinary table \texttt{J2.2N5} in the GAP Character Table Library~\cite{CTblLib}. The kernel of the action of the complement therefore has order at most $2$. A normal subgroup of order $2$ would be central in the complement and would centralise $D$, so the action is faithful. In particular the $\mathfrak{S}_3$-module is irreducible, since a sum of linear characters kills the $3$-cycles. The central $C_4$ acts by all the scalars. Its generator inducing $2I$ is outside the smaller complement, which has no element of order $4$. On the double cover the centraliser of $D$
is $D\times C_2$ and there is a unique block of this centraliser faithful on $C_2$. Character $23$
of \texttt{2.J2.2N5} is linear with value $-1$ on the central involution.
For the class fusion in the GAP Character Table Library~\cite{CTblLib}
it restricts to character $2$ of \texttt{2.J2M8}. It suffices
that its restriction is faithful on the centre. Rescaling by the reduction of this character
gives isomorphisms from the two faithful block algebras to the corresponding algebras for the quotients by the central involution. These isomorphisms commute with inclusion. Hence on each block
a lift of the scalar, of order dividing $8$, has precisely the
required action. The second observation applies on each of the
two smaller groups since the lift acts as a scalar on $D$ and
the maximal pair on $D$ is unique. This proves invariance of both
two-sided tilting complexes.

\subsubsection{The faithful block of $2.\mathrm{Suz}$}\label{spfive:suz}\label{gr:17.7.4}
First compare block $26$ of $\widehat G=2.\mathrm{Suz}.2$ with $2.G_2(4)[14]$. Proposition~\ref{sm:images} proves~\eqref{sm:six} for the six simple modules with the same complex $Y$. Thus the images used in Section~\ref{ap:suz:g} are those of a single stable equivalence. There the calculation for block $26$ gives a lift on the last corner $k[x,y]/(xy,x^4-y^2)$ and hence a standard derived equivalence with $2.G_2(4)[14]$. This calculation is needed only up to the lift, before descent by the sign character. Composition with the equivalence of Proposition~\ref{sm:result} for the faithful block gives a derived equivalence with $A_E$. Determine the Brauer correspondent of block $26$ and deduce the assertion for $2.\mathrm{Suz}[19]$.

Let $\Sigma=\mathrm{Suz}$, $G=2.\Sigma$, $Z=\langle z\rangle=\Zent(G)$
and let $D$ be a common Sylow $5$-subgroup, also denoted by $D$
in the quotients by central subgroups of order prime to $5$.
First determine the action on $D$. Use the inclusion
$G_2(4).2\leq\Sigma.2$ meeting $\Sigma$ in $G_2(4)$, and the
product subgroups and character tables in~\cite{CTblLib}.
The groups $G_2(4),G_2(4).2,\Sigma$ have respectively $4,2,2$
classes of elements of order $5$. For $Q$ generated by such an
element the centralisers in the first two groups are
$Q\times\mathfrak{A}_5$. In $\Sigma$ they are
$Q\times\mathfrak{A}_6,Q\times\mathfrak{A}_5$ for $5A,5B$,
respectively. The factors of
$\mathfrak{A}_5\times\mathfrak{A}_5$ and
$\mathfrak{A}_6\times\mathfrak{A}_5$ give subgroups of the
tabulated orders. In particular $D=C_5^2$ is self-centralising
in each group. The Sylow $5$-subgroups containing a given
$1\ne q\in D$ are exactly those of $\Cent(q)$, numbering $6$
or $36$, in either case $|\Cent(q)|/50$. Thus each class in a
group $X$ contributes $|X|/50$ pairs consisting of a Sylow
subgroup and a nonidentity element of it. Each Sylow subgroup
contributes $24$ pairs, giving normaliser orders $300,600,600$.

In $G_2(4)$ the torus of type $w_0=-I$ has order $(4+1)^2=25$.
No root is divisible by $5$ in the character lattice, so the
identity component of the algebraic centraliser of $D$ is the torus.
The simple reflections have standard representatives over
$\mathbb{F}_2$ generating a complement $E$ in characteristic $2$.
Its action is faithful, and the $\mathfrak{S}_3$ factor acts
irreducibly since otherwise the $3$-cycles would act trivially.
With rational structure $\operatorname{Int}(\dot w_0)F_4$, the
commuting $F_2$ fixes the representatives and acts by $2I$ on $D$.
Choose $y$ with $y^{-1}F_4(y)=\dot w_0$ by
Lang--Steinberg~\cite[Theorem~4.2.9]{DM20}. Conjugation by $y$
takes the fixed points of $\operatorname{Int}(\dot w_0)F_4$ to $G_2(4)$ and $F_2$ to
$\operatorname{Int}(yF_2(y)^{-1})F_2$, where $yF_2(y)^{-1}$ is fixed
by $F_4$ since $F_2(\dot w_0)=\dot w_0$. On these fixed points
of $\operatorname{Int}(\dot w_0)F_4$ the square $F_2^2$ acts by conjugation by $\dot w_0$. Thus
$G_2(4).2$ induces $W=\langle 2I\rangle\times\mathfrak{S}_3$.

The ordinary table gives two blocks of $\Sigma.2$ covering the
principal block $b$ of $\Sigma$, interchanged by tensoring with
the sign character. Write $c_+,c_-$ for their idempotents,
with $c_+$ principal. Then $v=c_+-c_-$ is a central homogeneous
unit of nonidentity degree over $b$ and $v^2=b$.
For $Q\le D$ let $e_Q$ be the principal block idempotent of
$\Cent_\Sigma(Q)$. $e_Q\Br_Q(b)=e_Q$ by primitivity
and augmentation. Thus $e_Q\Br_Q(v)$ has square $e_Q$ and
augmentation one, so $\Cent_{\Sigma.2}(Q)$ meets the outer coset.
The algebra over $e_Q$ is the direct sum of its identity
component and its translate by this central unit. Its two blocks
correspond to the two signs. Multiplication by $e_Q\Br_Q(c_+)$
therefore gives an isomorphism of the principal block algebras
from $\Cent_\Sigma(Q)$ to $\Cent_{\Sigma.2}(Q)$.
In particular at $Q=D$ the two normalisers induce the same
group on $D$. By the inclusion of $G_2(4).2$ and the order
calculation it is $W$. Thus $\Norm_\Sigma(D)\simeq D\rtimes W$
by Schur--Zassenhaus, and $\Norm_{\Sigma.2}(D)$ has order $1200$
by the Frattini argument.

Write $\Norm_{\widehat G}(D)=D\rtimes K$, $K_0=K\cap G$ and
$K_c=\Cent_K(D)$. Since the inverse image of $D$ has a unique
Sylow $5$-subgroup, the normalisers and centralisers lift.
Thus
\[
 K_0/Z\simeq K/K_c\simeq W,\qquad |K_c|=4,\qquad K_c\cap K_0=Z.
\]
There is a linear character
$\beta$ of $K_0$ faithful on $Z$. Indeed, if $x\in K_0$ lifts $2I$, then
$[x,K_0]\le Z$. This commutator is trivial on the scalar and
lifts of $3$-cycles. For a reflection use the centraliser of a line
$Q\times Z\times\mathfrak{A}_6$ from the subgroup
$\mathfrak{A}_6\times2.\mathfrak{A}_5$. Its derived subgroup is normalised
by $x$, as is the line $D\cap\mathfrak{A}_6$ complementary to $Q$. The normaliser of that line in $\mathfrak{A}_6$ has order $10$ and its image in $\Norm_G(D)/D\simeq K_0$ has order $2$. Thus $x$ fixes its generator, which acts on $D$ as a transposition of $\mathfrak{S}_3$ times a possible $-I$. Hence $x$ is central in $K_0$. A lift
of order $3$ of a $3$-cycle is inverted by a lift of a
transposition, by uniqueness in its coset. Consequently $K_0'$ has
order $3$, which gives $\beta$.

The two characters of $K_c$ faithful on $Z$ form one orbit, since
there is only one faithful block of full defect in $\widehat G$.
The pointwise stabilisers of lines in $W$ fix both characters.
Indeed the centralisers of the lines in $G$ are
$Q\times2.\mathfrak{A}_5$ and $Q\times Z\times\mathfrak{A}_6$.
An element of $K_c\setminus Z$ centralises the derived subgroup
$2.\mathfrak{A}_5$ of the first. On its simple quotient it fixes
the subgroup of order $5$ in $D$ belonging to that factor pointwise, so acts by a
$5$-element of $\Aut(\mathfrak{A}_5)=\mathfrak{S}_5$.
Its order divides $4$ and the kernel on the perfect cover is
trivial. In the second case $\mathfrak{A}_6$ is normal in
$\Cent_{\widehat G}(Q)$. An element of this factor inverting the
subgroup $D\cap\mathfrak{A}_6$ normalises $D$ and hence $K_c$, the unique
complement to $D$ in $\Cent_{\widehat G}(D)$. Its commutator with
$K_c$ lies in $\mathfrak{A}_6\cap K_c=1$. These involutions on
$D$ are the six reflections, the three transpositions and their
products by $-I$. They generate $E$, which is therefore the
stabiliser of either character by index.
In particular $x$ exchanges the two characters. For either character $\theta$ the full
idempotent $e_\theta$ gives the corner $A_E$, by using lifts of
$E$ in $K_0$ and multiplying them by the inverse values of $\beta$.
The two conjugate idempotents give a matrix algebra of degree $2$ over $A_E$ for the Brauer correspondent of block $26$. In particular this correspondent is Morita equivalent to $A_E$.

Consider the automorphism $s:g\mapsto z^{[g\notin G]}g$ of
$\widehat G$. On block $26$ and its Brauer correspondent it
multiplies each homogeneous element by the sign of its degree.
It too exchanges the two characters. Hence
$y=\operatorname{Int}(x)s$ fixes $\theta$, has order prime to $5$
and acts by $d$ on the corner just constructed, since $x$ centralises
$K_0$.

The argument requires an invariant stable equivalence of Morita type for the
two blocks of the larger groups in order to apply the scalar argument. Here it is
important that there are two characters of $K_c$ faithful on $Z$, so the hypothesis of a single block at $D$ fails. Apply the second observation of Section~\ref{spfive:section} to block $b$ of $G$ with number $19$ and its correspondent $c$ in $N=\Norm_G(D)$. Indeed $\Cent_G(D)=D\times Z$ and the unique block of this centraliser faithful on $Z$ has algebra $kD$.
Choose $u\in K_c\setminus Z$. Since $u^2\in Z$, conjugation by $u$
has order dividing $2$ and fixes $D$ pointwise. This gives an invariant
stable equivalence of Morita type between $B=kGb$ and $L=kNc$.

Let $M$ be its representative without projective bimodule summands.
It is indecomposable as in Lemma~\ref{spthree:kernel}. Invariance
gives an actual semilinear isomorphism $h$ for conjugation by $u$,
by Krull--Schmidt. Its square is an invertible bimodule endomorphism.
In the local endomorphism algebra it differs from a nonzero scalar
by a nilpotent element. Since $\operatorname{char}(k)=5$, the inverse of $h^2$ has a square root in $k[h^2]$ by lifting a root of its nonzero residue scalar. This root commutes with $h$, so multiplying $h$ by it gives $h^2=1$.

The algebras of block $26$ and its Brauer correspondent are $k\widehat G b$ and
$k\Norm_{\widehat G}(D)c$. Indeed every covering block has full
defect by the index, and the characters of $K_c$ faithful on $Z$ form one orbit. On both
sides $u^2$ acts by the same scalar. Rescaling the two units
representing $u$ by the same factor thus gives skew group algebras
for a group of order $2$. Induce $M$ with diagonal action $h$ to
a graded bimodule for these algebras. It gives a stable equivalence
of Morita type. To see this, induce its dual with contragredient
action in the same way. Multiplication of the homogeneous units
gives an isomorphism from the tensor product of the induced bimodules to the induction of the tensor product with diagonal action. The evaluation to the regular bimodule on each side is equivariant, since conjugation preserves the group algebra trace, and is a stable isomorphism
after restriction to the original algebras, by adjunction. Its inverse modulo projectives can be
averaged over the involution. The errors in the two inverse identities
still factor through projectives over the diagonal algebra, since an
equivariant map factoring through a projective after restriction
factors through its induction by taking the trace and dividing by
$2$. Induction now gives both stable identities on the covering blocks.

Twisting both actions by the sign character preserves this bimodule.
The isomorphism multiplies each homogeneous component by
the sign of its degree. The same invariance holds for
$y$, since the additional conjugations are inner.

Apply the scalar argument to block $26$ and its Brauer correspondent.
Removing inner conjugation by $x$ on both algebras gives invariance
under twisting both actions by the sign character.
This is sufficient for the equivalence for the subgroup. Indeed the semilinear
isomorphism may be made to square to $1$ by multiplying by the inverse
of an invariant square root of its square in the local centre of the
block. Such a root is unique for a fixed choice of residue root.
As in Lemma~\ref{lem:coherence}, averaging realises the action in
the derived category of the diagonal skew group algebra. Its two
eigenspaces give a graded complex of bimodules for the original crossed products of index $2$, since multiplication on either side by a homogeneous unit of nonidentity degree interchanges the eigenspaces. The graded adjunction maps are quasi-isomorphisms since they are so after forgetting the grading. Multiplication by homogeneous units gives the tensor identities on the identity components as in the proof of Lemma~\ref{lem:coherence}. These components give the equivalence for the subgroup, invariant under simultaneous conjugation by $u$.

\subsubsection{Triality and the local actions}\label{spfive:trial}\label{gr:17.7.5}
For $q=2,3$ write
\[
 L_q=\mathrm{P}\Omega_8^+(q),\qquad
 H_q=L_q\rtimes\mathfrak{S}_3,\qquad H_q^+=L_q\rtimes\mathfrak{A}_3 ,
\]
where $\mathfrak{S}_3$ acts by diagram automorphisms. The following argument describes the
isomorphisms between the group algebras of the normalisers and the two actions on them.
It suffices to use any subgroup of the outer automorphism group mapping
isomorphically onto the group of diagram automorphisms.
For $q=3$ the extra diagonal group is a normal Klein four-group
and all complements in $\mathfrak{S}_4$ are conjugate, since
subgroups of order $6$ in $\mathfrak{S}_4$ fix a letter.

The rational torus of two negative cycles of length $2$ has order
$(q^2+1)^2$ in the simply connected group and image of order $25$
in $L_q$. On the natural orthogonal space its two
summands of dimension $4$ have weights $u,u^q,u^{-1},u^{-q}$ on the two
cyclic factors of order $5$. They are distinct within a factor
and the factors are independent. Hence the centraliser in the
special orthogonal group is the torus, also in even characteristic. Indeed a commuting isometry acts by scalars on the weight lines and by inverse scalars on paired lines.
Passing to the covering group and then to the simple group gives
$\Cent_{L_q}(D)=D$, since a commutator from $D$ into the central
kernel is trivial. The rational centre of the simply connected group has order $1$ for $q=2$ and $4$ for $q=3$. Every element normalising $D$ normalises its algebraic centraliser, and conversely the rational torus normaliser preserves the Sylow $5$-subgroup of the torus. The Weyl centraliser on this torus gives
\[
 E_0=\Norm_{L_q}(D)/D
   =\langle\,\operatorname{diag}(2^i,2^j)\ (i+j\text{ even}),
                      \begin{pmatrix}0&1\\1&0\end{pmatrix}\,\rangle .
\]
Indeed rotations of the two cycles act by $q$ on their own factors,
and the total number of sign changes has to be even. Exchanging
the two cycles requires no sign changes. The rational torus
normaliser maps onto this Weyl centraliser by Lang's theorem.
Here $3=2^{-1}$ modulo $5$, so the same formula works for both
values of $q$.

The normaliser in $H_q$ maps onto the diagram quotient by Sylow
conjugacy. Its action on $D$ is transitive on the $24$ nonidentity
elements, since the ordinary tables of $\mathrm{O}_8^+(2).3.2$ and $\mathrm{O}_8^+(3).3.2$ in the GAP Character Table Library~\cite{CTblLib} each have a single class of elements of order $5$ and fusion in
an abelian Sylow subgroup is induced by its normaliser. If the
centraliser of $D$ were larger than $D$, then its image in $\mathfrak{S}_3$
would contain a $3$-cycle by normality. The induced group of
automorphisms of $D$ would have order dividing $32$, which is impossible.
Thus $\Cent_{H_q}(D)=D$. In particular the automorphism group on $D$
has order $96$ and normalises $E_0$. Enumerating the $480$
invertible matrices gives
\[
 E_1=\Norm_{\mathrm{GL}_2(5)}(E_0),\quad |E_1|=96,\quad
 E_1/E_0\simeq\mathfrak{S}_3,\qquad
 E_+=\{u\in E_1\mid u^3\in E_0\},\quad |E_+|=48 .
\]
For the enumeration take the eight diagonal matrices above and
their products by the exchange matrix, check preservation of the
set by conjugation and count the matrices whose square or cube belongs to $E_0$. Of the $96$ matrices in $E_1$, there are $64$ whose square belongs to $E_0$ and $48$ whose cube belongs to $E_0$. The quotient of order $6$ therefore has $3$ involutions and is isomorphic to $\mathfrak{S}_3$. The subgroup $E_+$ is the inverse image
of the alternating group. A splitting of the Sylow normaliser of
$H_q$ over $D$ restricts to splittings for both subgroups. Hence both triples of local algebras, with their inclusions, are isomorphic to
\[
 k[D\rtimes E_0]\ \subseteq\ k[D\rtimes E_+]\
                  \subseteq\ k[D\rtimes E_1].
\]
Each of these group algebras has a single block since $D$ is
a normal self-centralising Sylow subgroup. The gradings by the quotient agree,
up to an inner automorphism of $\mathfrak{S}_3$. Choices of complements
are conjugate by $D$. Thus these isomorphisms intertwine the twists
of $k[D\rtimes E_1]$ by the sign character. They also intertwine the
actions on $k[D\rtimes E_+]$ by conjugation by a lift of a transposition,
up to inner automorphisms.

For $L_q$ use Propositions~\ref{dnew:geomtor} and~\ref{dnew:top}
with the extension $H_q$. $\operatorname{ord}_5(q)=4$
and the principal block has the required maximal rank $2$.
The graded ideals over the principal block on both sides are
the principal blocks, also on restriction to $\mathfrak{A}_3$.
Indeed every covering block has full defect and the centraliser
calculation gives uniqueness by Brauer correspondence. For $q=2$
forget the grading. Multiplication by the sign in each degree
intertwines the two sign twists of the kernel. For $q=3$ take only
the degrees in $\mathfrak{A}_3$. This is the identity component
for the coarsened grading by $\mathfrak{S}_3/\mathfrak{A}_3$.
Multiplication by homogeneous units gives simultaneous invariance
under the transposition action. This gives the two equivalences with the normaliser blocks without having to relate simple modules for different values of $q$.

\subsubsection{Block $39$ of $2.\mathrm{Fi}_{22}$}\label{spfive:fi22}\label{gr:17.7.6}
Up to conjugacy $\mathrm{Fi}_{22}$ contains just one subgroup
isomorphic to $H_2$. Indeed the only
maximal subgroup order divisible by $|H_2|=1045094400$ is $|H_2|$
itself, occurring once, for $\mathrm{O}_8^+(2).3.2$. In the notation
of the GAP Character Table Library~\cite{CTblLib} this is entry $4$ in the list of maximal subgroups of \texttt{Fi22}. Use the two fusions of
\texttt{O8+(2):S3x2} into \texttt{2.Fi22} and \texttt{Fi22.2}.
The central involution maps to class number $2$ in the first
table and to class number $60$ in the second. The former is
central and the latter lies outside the image of the fusion from
\texttt{Fi22}. Thus the first subgroup projects onto a copy of
$H_2$ with kernel the central involution. In the second subgroup
the intersection with $\mathrm{Fi}_{22}$ projects isomorphically
onto the quotient by the central involution of the subgroup.
Conjugation allows the use of the same copy of $H_2$ in both cases.
In particular its inverse image in $2.\mathrm{Fi}_{22}$ is
$C_2\times H_2$ and the outer involution centralising the copy
of $H_2$ in the simple group lifts to an element normalising this
inverse image, with square in $C_2$. The index at both levels is
$61776$.

Inducing the trivial character along each of the two fusions gives value $1$ at every element of order $5$. The same holds for $H_2\le\mathrm{Fi}_{22}$ by projection from the double cover.
Consequently $C_2\times H_2$ is strongly $5$-embedded in $2.\mathrm{Fi}_{22}$, contains the
full Sylow normaliser, and restriction is a stable equivalence of
Morita type. Indeed all other summands in the Mackey formula
come from stabilisers of order prime to $5$. In the reverse
product the kernel of the augmentation of the permutation module is projective, since the
index is prime to $5$ and its Brauer quotients at nonidentity
$5$-subgroups vanish. Inducing from the diagonal proves the
bimodule assertion. Project to block $39$ and remove the faithful
central character on the subgroup by the extension trivial on
$H_2$. To check the block projection, the image of a block bimodule under
the stable equivalence has local stable endomorphism ring, a quotient
of the block centre, by tensoring with the inverse. Hence its
nonprojective part is supported on a single target block. For
block $39$ this part is detected at $\Delta D$. Indeed the Brauer
quotient there of the bimodule giving restriction is the regular
bimodule of the common centraliser $D\times C_2$, and the left projection
selects its faithful summand. By Brauer correspondence the block on
the right is the tensor product of the block of $C_2$ for its nontrivial
character and the principal block of $H_2$. This gives the stable
equivalence of these blocks without using the simple restrictions.

The outer coset has a lift centralising $H_2$ modulo $C_2$, with
square in $C_2$. Conjugation on the subgroup is
$(z,h)\mapsto(z\epsilon(h),h)$ for a homomorphism
$\epsilon:H_2\to C_2$. Suppose that $\epsilon$ is trivial.
The lift then centralises the Sylow normaliser in $2.\mathrm{Fi}_{22}$
and its square acts as a scalar on the faithful block. Rescale it
to have square $1$ there. The extension of the block of the normaliser
would be its tensor product with $kC_2$, so would have two blocks.
Both have defect group $D$ and would give distinct covering blocks
in $2.\mathrm{Fi}_{22}.2$ by Brauer correspondence. Indeed the
Brauer image at $D$ of the idempotent of block $39$ is the idempotent
of the nontrivial character of $C_2$, which is also the idempotent
of the corresponding block of the normaliser in $2.\mathrm{Fi}_{22}$.
Thus both block idempotents of $2.\mathrm{Fi}_{22}.2$ would have
nonzero product with the idempotent of block $39$. But ordinary
restriction gives just block $59$ covering block $39$. Thus $\epsilon$ is
the sign of the induced diagram permutation. The bimodule giving
restriction followed by projection onto the indicated block admits
simultaneous conjugation by this lift. Once the central
character is removed, the action is tensoring by the sign character, also on the
Sylow normaliser.

Now apply the argument for changes of tilting complexes on one side. For $G=2.\mathrm{Fi}_{22}$ use the following images of projected restriction, with the maps determined in Section~\ref{spfi:sec} and used in Appendix~\ref{app:fischer}. Number the simple modules for $G$ in the full Brauer table and those for $H_2$ within its principal block.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The images of $60$ and $71$ are the simple modules $3$ and $6$, respectively.
In the order $63,64,65,66$ the other four images in the first
calculation are
$\Omega^d T_2,\Omega^d T_1,\Omega^{-d}T_1,\Omega^{-d}T_2$,
where $d=5$ or $-5$. The images of $67,68$ are the uniserial modules
$1/7/1,2/8/2$. Those of $69,70$ have layers
$9/(6+11+14+16)/9$ and $10/(6+12+15+16)/10$, with the maps
determined as in Section~\ref{spfi:sec}. Here $T_i$ denotes simple module $i$.
\item Use the representative of $72$ with layers
\[
  (2T_{13}+T_{16})/(T_7+T_8+2T_9+2T_{10})/(2T_{13}+T_{16})
\]
for projected restriction. The restrictions of the projective covers at $60,71$ and, at rank $6$, those at $69,70$ in Section~\ref{spfi:sec} determine the remaining five images. In particular both choices of $d$ give
the same final five simple modules.
\end{enumerate}
These assertions concern projected restriction with the projective summands removed. Use the indicated isomorphisms of modules. The composition multiplicities alone would not suffice.

Tensoring by the sign character permutes the simple modules of the principal block of $H_2$ by
$(1\,2)(4\,5)(7\,8)(9\,10)(11\,12)(14\,15)$.
The following table gives the operations on this side in order.
The integer in the second column denotes the power of $\Omega$
before the mutations, and each pair in braces is used simultaneously
for left approximation into its complement. The last column gives
the indices in the successive corners for $H_2$ of the simple modules corresponding to simple modules on the other side.
\[
\begin{array}{c|r|l|l}
 \text{rank}&\text{exponent}&\text{mutated summands}&\text{simple modules}\\ \hline
16&0& &3,6\\
14&1&\{1,2\},\{7,8\}&11,12\\
12&3&\{1,2\}&7,8\\
10&-2&\{4,5\},\{9,10\}&1,2\\
8&-2& &9,10\\
6&3& &13\\
5&0&\{4,5\},\{4,5\}&\\
5&-1& &5,4,14,15,16
\end{array}
\]
The last five entries are in the order $75,76,92,93,96$. The nontrivial orbits on the simple modules for $G$, by restriction from $2.\mathrm{Fi}_{22}.2$, are
\[
 (63\,64),\ (65\,66),\ (67\,68),\ (69\,70),\ (75\,76),\ (92\,93).
\]
The pairs removed at ranks $12$ and $8$ come respectively from $\{65,66\}$ and $\{63,64\}$ for $d=5$, and in the opposite order for $d=-5$.

To see why the mutations in each pair can be made simultaneously, consider the targets of the left approximations. In the next table the second column lists the mutations already made at that rank. The last two columns give the source and target of each of the two approximations, with projectives denoted by their indices.
\[
\begin{array}{c|c|ll}
 \text{rank}&\text{preceding mutations}&\multicolumn{2}{c}{\text{approximations}}\\ \hline
 14& &1\to7&2\to8\\
 14&1&7\to1+11&2\to8\\
 14&1,2&7\to1+11&8\to2+12\\
 12& &2\to8+13&1\to7+13\\
 10& &4\to9&5\to10\\
 10&4&9\to1+4+14&5\to10\\
 10&4,5&9\to1+4+14&10\to2+5+15\\
 5& &4\to16&5\to16\\
 5&4&4\to15&5\to16\\
 5&4,5&4\to15&5\to14
\end{array}
\]
For mutation of a single summand $P$ the multiplicity of a target $Q$ is the dimension of $\Hom(P,Q)$ modulo the sum of the images of
\[
 \Hom(P,R)\otimes_k \operatorname{rad}(R,Q)\longrightarrow\Hom(P,Q)
\]
over the indecomposable projectives $R$ in the complement. Use composition in the successive endomorphism algebras modulo homotopy. For each pair the target of either approximation excludes the source of the other. Thus in either order the second approximation remains minimal after the first mutation. Indeed every map from its stalk to the new cone factors through the target of the first approximation in degree $0$, which belongs to the common complement. Minimality depends only on endomorphisms of the target, unchanged on this complement.
This proves the regrouping and the invariance of each change and
each deletion. The lift therefore intertwines the specified action
with sign. Composing with Section~\ref{spfive:trial} gives the
desired invariant complex of bimodules.

\subsubsection{Block $2$ of $\mathrm{Fi}_{24}'$ at $p=5$}\label{spfive:fi24}\label{gr:17.7.7}
Let $G=\mathrm{Fi}_{24}'$. In the GAP Character Table Library~\cite{CTblLib} take the subgroup with table
\texttt{S3xO8+(3):S3} of $\mathrm{Fi}_{24}'.2$. The subgroup $Z$
of order $3$ in the first factor is generated by an element of
class $3A$. The subgroup normalises $Z$ and has order twice that
of the centraliser of its generator. It is therefore the full
normaliser $\widehat H=\mathfrak{S}_3\times H_3$. To determine
$H=\Norm_G(Z)$, use the projections to the tables
\texttt{Dihedral(6)} and \texttt{O8+(3).3.2} and compose each with
the nontrivial linear character of its target. On all $375$ classes their
product equals the restriction of the nontrivial linear character
of $\mathrm{Fi}_{24}'.2$. Hence $H$ is the fibre product over the
two signs, with table \texttt{(3xO8+(3):3):2}.
Take $D\in\operatorname{Syl}_5(L_3)$, with $L_3,H_3$ as in Section~\ref{spfive:trial}. The centralisers of $D$
in $G,H$ are $D\times\mathfrak{A}_4,D\times Z$.
Indeed $G$ has one class of elements of order $5$. For a line $Q\leq D$,
the subgroup $(\mathfrak{A}_5\times\mathfrak{A}_9){:}2$ gives $Q\times\mathfrak{A}_9$ in $\Cent_G(Q)$, of the full order $907200$.
The centraliser of $Q$ in $H$ has order $10800$.
Hence $Z$ has normaliser of order $2160$ in $\mathfrak{A}_9$.
The orders of the normalisers of the cyclic groups generated by
products of one, two and three disjoint $3$-cycles are $2160,108,162$,
respectively. Thus $Z$ is generated by a $3$-cycle.
The $5$-cycle in the complementary subgroup leaves four letters fixed,
giving the two stated centralisers. The coefficient of the identity
in the idempotent of a block $b$ of a group $U$ is the reduction of
$\sum_{\chi\in b}\chi(1)^2/|U|$, and is unchanged by the Brauer
map. For the three blocks of $G$ of full defect these residues are
$3,1,2$, respectively. On $\mathfrak{A}_4$ the contributions are
$1/12,2/12,9/12$. The trivial character is fixed and the nontrivial
linear characters are exchanged, already by the element of
$(\mathfrak{S}_3\times\mathfrak{S}_6)\cap\mathfrak{A}_9$ inverting
the $3$-cycle and squaring the $5$-cycle. Thus block $2$ has
the two nontrivial linear characters of $\mathfrak{A}_4$ in its maximal Brauer pairs. On $H$ the residues for blocks
$1,83$ are $2,4$, respectively, so the corresponding characters for
block $83$ are the two nontrivial characters of $Z$.

Write $V$ for the normal Klein four subgroup of $\mathfrak{A}_4$.
It is characteristic in $\Cent_G(D)$ and acts regularly on the
four Sylow $3$-subgroups there. Thus
\[
 \Norm_G(D)=V\rtimes\Norm_H(D),\qquad
 \Norm_{\Aut(G)}(D)=V\rtimes\Norm_{\widehat H}(D).
\]
Both nontrivial linear characters of $\mathfrak{A}_4$ are trivial on $V$. Multiplication by $|V|^{-1}\sum_{v\in V}v$ induces graded isomorphisms from the two subgroup algebras onto the corresponding ideals of the group algebras of the larger normalisers. At $D$ the two nontrivial characters of $Z$ correspond to their inflations to $\mathfrak{A}_4$. Hence the isomorphisms restrict to the required blocks by Brauer correspondence.
For a fixed nontrivial character $\omega$ of $Z$, the idempotent
$e_\omega$ has image a full idempotent in $kH[83]$, since $H$ exchanges
the two characters and $e_\omega+e_{\omega^{-1}}$ acts as the identity
on this block. The inertia groups of $\omega$ are
$Z\times H_3^+$ and $Z\times H_3$ in the subgroup and its extension, respectively.
The same holds with their Sylow normalisers. Removing the scalar
$\omega$ gives exactly the principal blocks in
Section~\ref{spfive:trial}. In particular one may represent
the outer action on this corner by $(1,u)$ for
$u\in\Norm_{H_3}(D)$ inducing an odd permutation of the diagram. It differs from
$(s,1)$, with $s$ a transposition, by an element of $\Norm_H(D)$.
This checks the action on the full local algebra, including the
choice of the map back after passing to the corner.

Construct the stable equivalence with block $83$ of $H$. For $Q\leq D$ of order $5$ the
centraliser in $H$ is $Q\times K$, with
$K=(\mathfrak{S}_3\times\mathfrak{S}_6)\cap\mathfrak{A}_9$.
Passing to $e_\omega$ gives the projection from
$\mathfrak{A}_9[3]$ to $\omega\otimes\mathfrak{A}_6[1]$ in
$Z\times\mathfrak{A}_6$. These blocks are determined by the characters
just computed. The restriction matrix between the simples of degrees
$21,27$ and $1,8$, respectively, and the two Cartan matrices are
\[
 R=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 C_1=\begin{pmatrix}3&1\\1&2\end{pmatrix},\qquad
 C_2=\begin{pmatrix}2&1\\1&3\end{pmatrix}.
\]
Determine the fusion of the $5$-regular classes using the cycle
types on the two disjoint sets of letters. The split types $9$ and $(5,3,1)$ give no
ambiguity since one does not occur and the other is singular.
Biadjunction gives the reverse matrix $(C_1 R C_2^{-1})^{\mathrm{t}}=R$.
The unit and counit are isomorphisms on simples by the triangle
identities, hence on all modules. Tensoring with $kQ$ gives the
Morita equivalence for the centralisers of $Q$. The Brauer quotient at $\Delta D$ of the bimodule
of projected restriction gives $2$ copies of the regular
$kD$-bimodule corresponding to the two pairs of characters at $D$. They are exchanged
simultaneously. Thus there is just one indecomposable summand
with vertex $\Delta D$. Here the two regular summands at $\Delta D$ are nonisomorphic
indecomposables on the product of the centralisers, as the
characters on the right copy of $Z$ differ. Their interchange makes the sum
indecomposable for the normaliser of $\Delta D$. At each line
$Q$ the two characters of $Z$ are already interchanged in $\Cent_H(Q)$.
Indeed $(2\,3)(5\,6\,8\,7)$ in $\mathfrak{A}_9$ inverts $(1\,2\,3)$ and squares $(4\,5\,6\,7\,8)$, and centralises the direct factor $Q$. Thus the
Brauer images on each side at $Q$ consist of single blocks,
by extending pairs and conjugating the Sylow subgroup back by
the centraliser of $Q$. The Morita equivalence for the centralisers of $Q$ makes
the Brauer quotient there indecomposable, since the image of
$e_\omega$ is a full idempotent in the block on the right.
The summand with vertex
$\Delta D$ contributes at every such line by transitivity of the
Brauer construction. Finally every nontrivial vertex of a
summand is conjugate to one of the diagonal subgroups considered, since
$kG$ for $G\times H$ is induced from the diagonal of $H$ and
$D$ is Sylow in $H$. This excludes all other nonprojective
summands. At $D$ choose a nontrivial character of $Z$ and
its inflation to $\mathfrak{A}_4$. Projection to this pair of
idempotents leaves a single regular $kD$-bimodule. The two fusion
systems of the blocks coincide since $D$ is abelian and by the
normaliser calculation the stabilisers of the two characters induce
the same automorphisms of $D$.
By Rouquier~\cite[Theorem~2.8]{Rouq06} the indecomposable summand with vertex $\Delta D$ gives a stable equivalence of Morita type. The other summands are projective bimodules, so the same holds for projected restriction. The group $\widehat H$ acts on this bimodule by conjugation.

The following calculation gives the decomposition numbers needed for
Appendix~\ref{app:fischer}. In block $2$ the ordinary irreducible characters have indices
\[
 2,3,16,38,46,47,52,64,65,77,78,82,88,91,92,104.
\]
The outer involution exchanges $46,47$, $64,65$, $77,78$ and $91,92$
in pairs. Both relations on restriction to the $5$-regular classes
are invariant. Thus the involution also exchanges four pairs among
the fourteen simple modules, by the dimension of its $(-1)$-eigenspace.
All fourteen are self-dual since the ordinary characters are real.

Use the following characters, projected to block $2$.
For projective characters take the products of the characters
of defect $0$ with all ordinary irreducibles. Add $\chi_{52}+\chi_{78}$,
the projection of the product of characters $132$ and $109$ of
$3.\mathrm{Fi}_{24}'$, of which $132$ has defect $0$. The centre
of order $3$ acts trivially on this product. For Brauer characters
take the restrictions of all ordinary irreducible characters to the regular classes.
For each maximal subgroup in the library with a class fusion into $G$, add
the induced projective indecomposable and irreducible Brauer
characters, respectively, when the Brauer table is available.
Otherwise use its characters of defect $0$ and its ordinary irreducibles
on regular classes, respectively.

In the projective
list replace each noninvariant character by its orbit sum. Keep
one coordinate for each orbit of ordinary characters. For each
Brauer character choose a virtual ordinary character restricting
to it on $5$-regular elements and sum the coefficients in each
orbit. The pairing is then the dot product. The lattice of
invariant projective characters has basis the ten orbit sums of indecomposable
projective characters, dual to one irreducible Brauer character
from each orbit modulo differences of conjugates.
Choose ten characters of each list with nonsingular pairing
matrix $M$, with Brauer characters indexing the rows. For each
dual pair to be found let $u$ be the column of pairings with the ten
Brauer characters and $v$ the row of pairings with the ten projective
characters. Enumerate nonzero nonnegative integral $u,v$ with
\[
                 uv\le M,\qquad vM^{-1}u=1.
\]
Indeed $u$ is bounded by a column and $v$ by a row of $M$.
The projective character has coefficients $M^{-1}u$ in the chosen
basis and the Brauer character has coefficients $vM^{-1}$. Require
nonnegative integral pairings with both full lists and take ten
pairs with $\sum uv=M$. For example take, modulo differences of conjugates,
the restrictions to regular classes of
\[
 \chi_2,\ \chi_3,\ \chi_{46},\ \chi_{38}-\chi_2,\ \chi_{16},\
 \chi_{64},\ \chi_{77},\ \chi_{52},\ \chi_{88},\ \chi_{91}
\]
and the ten projective characters from the list giving
\[
 M=\begin{pmatrix}
 0&0&0&0&0&0&0&0&0&1\\
 0&0&1&0&0&0&0&0&1&0\\
 0&0&0&0&0&1&1&1&0&0\\
 0&0&0&1&0&1&1&0&0&1\\
 0&0&1&0&0&0&1&1&1&0\\
 0&0&0&1&0&1&1&1&0&1\\
 0&1&0&0&2&0&0&1&1&1\\
 0&2&1&0&1&0&0&0&2&1\\
 0&0&0&1&1&1&1&2&1&2\\
 1&0&0&1&1&1&1&1&1&2
 \end{pmatrix}.
\]
For the fourth row, the difference of ordinary characters $20$
and $3$ of $\mathrm{Fi}_{23}$ restricts to its irreducible
$5$-Brauer character $20$. Inducing the difference to $G$ and
projecting to block $2$ gives $\chi_{38}-\chi_2$.
Here $|\det M|=2$ and $148$ pairs remain before imposing the sum.
For ten pairs $(u_i,v_i)$ this last condition is equivalent to
$v_i M^{-1}u_j=0$ for $i\ne j$. Indeed the matrices with columns
$u_j$ and rows $v_i M^{-1}$ must be inverse to each other.
This gives six sets of projective characters.
Choose four of the ten characters to be sums of two conjugates.
Halve their entries on fixed ordinary characters and try every division of their
multiplicities on pairs of exchanged characters between the two conjugates.
Require independence and nonnegative integral pairings of the columns
and their duals with the original Brauer and projective lists,
respectively. Each of the six sets gives eight possibilities, leaving $48$ matrices up to column permutation.

Number the simple modules for $G$ from $0$ in increasing order of
degree, allowing interchange within pairs of equal degree. In all
$48$ cases $S_0,S_1,S_2$ have Brauer characters
$\chi_2,\chi_3,\chi_{16}-\chi_3$ on regular classes. After omitting
column $0$, the indices of the ordinary constituents in the successive columns, up to interchanges
within the four pairs of ordinary characters, are
\[
\begin{array}{r|l@{\qquad}r|l}
1&3,16,52,82,104&2&16,46,47,82\\
3&52,78&4&52,77\\
5&38,64,65,88&6&47,82,91\\
7&46,82,92&8&52,77,78,88,104\\
9&78,91,104&10&77,92,104\\
11&65,77,88&12&64,78,88\\
13&82,91,92,104&&
\end{array}
\]
All these entries have multiplicity $1$. To compute restriction
of the simple modules followed by projection to block $83$, restrict
the ordinary characters, multiply by the decomposition matrix
of block $83$ and solve
for the multiplicities for the simple modules. The first two restrictions are
\[
                 \chi_2\longmapsto129,\qquad \chi_3\longmapsto116 .
\]
The reverse matrix is obtained as in the calculation for
$\mathfrak{A}_9$ above. Write $T_j$ for simple module $j$ of $H[83]$.
Induction of $T_{117},T_{118}$ followed by projection to block $2$ gives modules with composition
factors $2S_2+S_1+S_7$ and $2S_2+S_1+S_6$, respectively, with this
numbering. Neither module has enough composition factors to contain a nonzero projective summand.
Thus both modules are indecomposable by the stable equivalence.
They are self-dual, since the two inducing characters are real.
Only the repeated factor can occur in the head and socle.
The two distinct self-dual factors in each middle section give
a direct sum. Thus omitting vertices $0,1$ gives modules
with layers $2/7/2$, $2/6/2$ in the algebra with $12$ vertices.

For the multiplication after omitting $0$ use the trace pairing
and the triangle equations of Section~\ref{suzfive:conway}.
The ordinary character fields are unramified at $5$ (the conductors
divide $21$ or $29$). For the seventeen pairs of columns with two
common constituents, $\delta_{ij}=1$. Indeed $\delta_{2,7}=1$
by the nonzero product through $7$ on $2/7/2$, as for $L/J/L$ in that subsection.
On omitting $1$ the projective cover and injective envelope at $2$
restrict to the projective cover and injective envelope there.
Thus the restricted module still has simple head and socle.
The triangle equations have rank $16$ over $\mathbb{F}_2$, increasing
to $17$ with this condition, and the vector with all entries $1$ satisfies them.
The seventeen signed incidence vectors for changes of units are independent
over $\mathbb{Q}$. The resulting algebra has dimension $154$.
To obtain the two induced modules before omitting $1$, take
endomorphisms of $P_2$ vanishing at vertices outside $\{1,2,j\}$,
for $j=7,6$, respectively. In each case the linear equations give
dimension $2$, including the socle. The cover and hull realise
the required module as the image of an endomorphism in this space
outside the socle. All such images coincide, since the radical
of $P_2$ already maps onto a submodule containing its socle.

The calculation also uses the composition multiplicities
$2T_{117}+2T_{118}+T_{124}$ for the normalised restriction of
$S_2$. To bound its dimension, take the block component $X$ of
the permutation module on the cosets of $3^{1+10}{:}\mathrm{U}_5(2){:}2$.
Its character is $\chi_3+\chi_{16}$. The projected induction of
$T_{116}$ is $S_1$ by the reverse matrix. Thus $S_1$ is a
$5$-permutation module, since $T_{116}$ is induced from a linear
character of a subgroup of index $2$. By its decomposition row
and degree the trivial source module $T_{116}$ lifts to ordinary character $126$
of $H$. Its induction to $G$ projected to block $2$ has
character $\chi_3$, giving the lift of $S_1$.
Homomorphisms between $5$-permutation modules lift, so the ordinary scalar
product gives one map up to scalars in each direction between
$S_1$ and $X$. If $S_1$ split off, the remaining module of length
$2$ with factors $S_1,S_2$ would have no map to or from $S_1$.
Nor can $S_2$ split off. As a trivial source module it would lift to an ordinary summand of $\chi_3+\chi_{16}$, whereas its Brauer character $\chi_{16}-\chi_3$ on the regular classes is the restriction of none of these summands. Thus $X$ has layers $S_1/S_2/S_1$. Its dimension is divisible
by $5$ and its composition multiplicities exclude any nonzero projective summand. A
trivial source module with vertex $D$ would have dimension prime
to $5$, since its Green correspondent is inflated from a simple
module for the $5'$-group $\Norm_G(D)/D$ and the summands of smaller
vertex have dimensions divisible by $5$. Thus $X$ has vertex a line.

In the principal block of $H_3^+$ the image of $S_1$ is linear,
say $\lambda$. The projective-free part of the image of $X$ is
indecomposable with trivial source and vertex a line, since restriction
and projection preserve $5$-permutation modules and cannot increase
the vertex. It has quotient $\lambda$, so twisting by $\lambda^{-1}$
gives the Scott module for a line, by Brou\'e~\cite[Theorem~2.5]{Broue85}. There is just one class of elements
of order $5$. The coset action for $3^6{:}\mathrm{L}_4(3)$ contains this
Scott module, since a Sylow subgroup of the stabiliser is a line
and its index in the stabiliser is prime to $5$. The principal
component has constituent degrees $1,1,1,2457$. To bound the dimension of the image of $S_2$, take the kernel of the surjection from the projective-free image of $X$ onto $\lambda$, then factor out the image of $\lambda$ in this kernel. Indeed the maps $X\to S_1$ and $S_1\to\operatorname{rad} X$ are nonzero stably. The first kernel has no projective summand by self-injectivity, so the second nonzero morphism in the stable category is represented by an injection. The two exact sequences therefore give a stable representative of dimension at most $2460-2=2458$, or $2\cdot2458$ in $H$.
In the order
\[
 116,117,118,124,129,130,131,147,148,149,159,193,194,195
\]
the projected restriction of $S_2$ has multiplicities
$(0,2,2,2,3,3,3,3,3,3,12,6,6,6)$. In subtracting the Cartan
rows the coefficients at $116,117,118$ vanish by adjunction.
Indeed after removing the summands of the bimodule which
are projective as bimodules, each simple has an indecomposable
image which is not projective. A projective bimodule summand
contributing a projective at one of these three indices would
give a projective summand on inducing the corresponding simple.
After subtraction the only nonnegative vector within the bound has multiplicities $2,2,1$ at $117,118,124$ and $0$ elsewhere. Determine the inverse image of $124$ by
removing the four known factors. For each projective on the $H$
side used subsequently the table gives the composition factors of its
restriction after omitting the corresponding set of vertices. The two restricted projective covers of a pair of omitted simples correspond stably. Indeed by adjunction the normalised functor sends each such cover to the corresponding cover plus projectives at the remaining vertices. These last projectives remain projective on restriction. The assertion now follows by
the multiplication isomorphism in Proposition~\ref{ap:lifting:prop:cuts}
in Appendix~\ref{app:lifting}.
\[
\begin{array}{c|l@{\qquad}c|l}
116&117+118+2(124)+147&147&2(159)+193\\
 117&2(124)+148&193&2(159)+194+195\\
118&2(124)+149&194&130\\
124&2(147)+159&195&131
\end{array}
\]
At every removal the composition multiplicities on the $H$ side exclude a nonzero projective summand in the current algebra. Thus maps to or from a simple do not factor through
projectives unless zero, since otherwise a projective cover or
injective hull would split off. At each step take a known factor
with a one-dimensional space of stable homomorphisms in one direction, and use
a nonzero map in this space. For a head quotient take the kernel after adjoining a projective cover of the target to the map. For a socle inclusion take the cokernel after adjoining an embedding of the source into its injective hull. In each case remove projective summands. These constructions give the cone shifted by $[-1]$ and the cone, respectively, in the stable category. To specify the maps, write $h_i$ for removal of a head $T_i$ and $s_i$ for removal of a socle $T_i$.
In the order of application the result is
\[
\begin{array}{c|l|l}
\text{module on the side of }H&\text{removals}&\text{remaining factors}\\ \hline
\text{image of }S_2&h_{117},s_{117},h_{118},s_{118}&124\\
P_{116}&h_{124},h_{117},h_{118},s_{124}&147\\
P_{117}&h_{124},s_{124}&148\\
P_{118}&h_{124},s_{124}&149\\
P_{124}&h_{147},s_{147}&159\\
P_{147}&h_{159},s_{159}&193\\
P_{193}&h_{159},s_{159}&194,195
\end{array}
\]
Here the projectives in the first column are restricted as above.
For the calculation on the other side, use the simple at $2$ and
the restricted projective at $1$ for the first two rows. After
each deletion take the corresponding restricted projectives in the
new algebra. Compute the maps by commuting with the action of a basis,
modulo the maps through the projective cover of the target.
The indicated spaces all have dimension $1$. For the last row
the resulting module on the other side has multiplicities
$(4,4,4,4,4)$ in the five remaining positions. The endomorphism algebra and its stable quotient have dimensions
$10$ and $2$, respectively. To split the module, choose representatives
for a basis of the stable quotient over $\mathbb{F}_5$. Add each scalar
in $\mathbb{F}_5$ to each representative. For at least one of the
resulting endomorphisms $f$, both $\operatorname{im}(f^{32})$ and $\ker(f^{32})$ are
of dimension $10$. By Fitting's lemma these are complementary,
and both have multiplicities $(2,2,2,2,2)$ and stable endomorphism
rings $k$. Thus for $193$
after removing the two copies of $159$ the result on the other
side has two nonprojective indecomposable summands. The remaining
module of length $2$ therefore splits, giving $194,195$ in some
order.

The action on the simple modules for $H$ is
$(117\,118)(130\,131)(148\,149)(194\,195)$.
Indeed restrict the ordinary characters of the direct product to
the fibre product. Two ordinary irreducible characters of the latter are interchanged
exactly when their inductions coincide. Acting on the columns of
the decomposition matrix gives the assertion. The action on the twelve
vertices of the other algebra, calculated on the ordinary constituents
of the projective characters with $117,118$ distinguished by their
inverse images, is
$(3\,4)(6\,7)(9\,10)(11\,12)$. Keep all twelve projectives until
after the shift by $2$ and the four left mutations at $9,13,10,9$.
The targets are the sums of the projectives with indices $(8,13),(6,9),(8,9),(7,10)$
after the preceding mutations. Both $117\mapsto6$ and $118\mapsto7$ then
hold. To see invariance, write $X_9$ for the first cone. It maps
to the third cone $X_{10}$ by inclusion of the target summand
$X_9$ and this map factors through the last approximation.
In degree $-1$ the inclusion is split on $P_9$. Homotopic maps
of minimal complexes agree modulo the radical in each degree, so
the last cone cancels its only copy of $P_9$ in degree $-2$.
Thus all summands are two-term and the classes of the three summands with nonzero terms in both degrees are
\[
 p_6+p_8-p_9,\qquad p_7+p_8-p_{10},\qquad
 2p_8+p_{13}-p_9-p_{10},
\]
where $p_i=[P_i]$. For a minimal rigid two-term complex the terms
have disjoint supports by vanishing of first self-extensions. The
vector then determines the terms, and the differential has open
orbit in the space of all differentials by the same vanishing.
This proves uniqueness, hence invariance. The new permutation
replaces $(9\,10)$ by $(9\,13)$.

Apply the shift $[a]$
(that is, $\Omega^{-a}$) to all current images before the indicated
left mutations. Braces in the mutation column mean simultaneous
mutation. The last column gives the indices of the resulting simple
modules, in the order of the first column.
\[
\begin{array}{c|r|l|l}
 H&a&\text{vertices}&\text{images}\\ \hline
117,118& 2&9,13,10,9&6,7\\
148,149&-1&10&9,13\\
124&1&10&2\\
147&-2&\{3,4\},10&8\\
193&3&\{3,4\},10&5\\
159&-1&&10\\
194,195&-1&&4,3\\
130,131&1&&11,12
\end{array}
\]
Interchanging $194,195$ in the splitting above reverses both of
the last two pairs of images. Each set omitted is invariant, and
after the four mutations at $9,13,10,9$ every mutation is at an invariant set.
Reversing the reductions as in Appendix~\ref{app:lifting} gives a lift, invariant by Section~\ref{spfive:section}. Compose with the equivalence of Section~\ref{spfive:trial} on the algebra $e_\omega kH[83]e_\omega$. The isomorphisms induced by averaging over $V$ then give the result for the full normaliser.

\subsubsection{The other blocks at $5$}\label{gr:17.7.8}
Divide the remaining blocks into three groups.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the principal Suzuki block, the covers with central character of order $3$ or $6$ and the Conway block use the calculations below and in Appendices~\ref{app:suz} and~\ref{app:conwayfive}. The case of $6.\mathrm{Suz}$ uses the faithful block of $2.G_2(4)$ through Section~\ref{spfive:suz}.
\item For the Fischer groups and their covers use Section~\ref{spfi:sec} and Appendix~\ref{app:fischer}. The blocks $3.\mathrm{Fi}_{24}'[47,48]$ have inertial index $32$ and use the twisted orthogonal subgroup of Appendix~\ref{app:orthogonal}.
\item By Proposition~\ref{bf:main}, the equivalences for $\mathbb{B}[2]$ and $\mathbb{B}[8]$ are with $\mathrm{Fi}_{22}[1]$ and $\mathrm{Fi}_{23}[2]$, respectively. For $\mathbb{M}[4]$ use the equivalence with $\mathbb{B}[2]$ on the summand for the trivial central character of the double cover. Since $D$ centralises the central involution $z$ of the double cover, the Brauer map at $D$ fixes $(1+z)/2$. The restriction to cyclic subgroups used for $\mathbb{M}[4]$ follows from the ordinary restriction to the involution centraliser as in Appendix~\ref{app:fiveres}.
\end{enumerate}
These three parts account for $6$, $13$ and $3$ blocks, respectively.

\subsubsection{The remaining Suzuki and Conway blocks at $5$}\label{suzfive:cases}\label{gr:17.7.9}
Let $\Sigma=\mathrm{Suz}$ and $\widetilde\Sigma=6.\Sigma$. Consider
\[
 \Sigma[1],\qquad 3.\Sigma[18,19],\qquad
 \widetilde\Sigma[59,60],\qquad \mathrm{Co}_1[3].
\]
Only two-sided derived equivalences to the correspondents are
needed here, by Proposition~\ref{prop:sporadic}. Use
Proposition~\ref{sm:result} for $G_2(4)$. The argument below specifies the
instance of \eqref{sm:orth} used in the equivalence for the principal block.
The equivalence for the cover of degree $6$ uses the equivalence for the faithful block
of Section~\ref{spfive:suz}, hence \eqref{sm:six}.
The indices on simples are their positions in the full Brauer tables in~\cite{CTblLib}, except where degrees are used. In a matrix of images of simples each row gives the multiplicities for one simple. The layers are listed starting with the head.

The following argument relates the calculations over the integers and finite fields in Appendices~\ref{app:suz} and~\ref{app:conwayfive} to the modules of the two groups.

Use the common Sylow $5$-subgroup $D$ and the action
$W=\langle2I\rangle\times\mathfrak{S}_3$ of
Section~\ref{spfive:suz}. That calculation gave
$\Norm_\Sigma(D)\simeq D\rtimes W$ and the isomorphisms of principal
block algebras for the centralisers of all $Q\le D$ in $\Sigma$
and $\Sigma.2$, including $Q=1$.

In a central cover with kernel of order prime to $5$ the inverse
image of $D$ has a unique Sylow $5$-subgroup, again denoted by $D$.
The normaliser and the centraliser lift onto the corresponding
groups. On the double cover the central character extends to the
normaliser by Section~\ref{spfive:suz}. For the triple cover
a central extension of $W$ by $C_3$ splits. Take lifts of orders
$4$ and $2$ of $2I$ and a transposition and a lift $a$ of a
$3$-cycle. Inversion modulo the central kernel gives $a^3=a^{-3}$,
so $a^3=1$, and multiplying $a$ by a central element makes the lift of the transposition invert it. The scalar lift commutes with both lifts since its
central commutators have orders dividing both $4$ and $3$.
Use the fibre product of the two covers for $\widetilde\Sigma$.
Write $N$ for the normaliser of $D$ in any of these covers.
For each central character $\lambda$ the algebra $kNe_\lambda$
is isomorphic to
$k[D\rtimes W]$ by~\eqref{eq:extends}, with
$ne_\lambda\mapsto\widetilde\lambda(n)\bar n$, for a linear
extension $\widetilde\lambda$. It is a single block since the
Sylow $5$-subgroup of the quotient is normal and self-centralising.
For each central character there is just one block of the centraliser of $D$ with this character. It determines the block of full defect. In $\widetilde\Sigma$ the block numbers for central characters of orders $1,2,3,6$ are $1,19,(29,30),(59,60)$.

\subsubsection{The principal block of $\mathrm{Suz}$ at $p=5$}\label{suzfive:principal}\label{gr:17.7.10}
Use the principal blocks $A,B$ of $\Sigma.2,G_2(4).2$, respectively.
Here \eqref{sm:orth} follows from Lemma~\ref{sm:ordorth} for the
first torus in the table of Section~\ref{sm:words}, with $q=4$ and $p=5$.
The word $121212$ represents $w_0=-I$ in $W(\mathsf{G}_2)$.
In particular $\delta=1$ and $W_{w_0}=W(\mathsf{G}_2)$, so
\eqref{sm:bruhat} holds for all $x$.
For $B$, forgetting the grading in the equivalence for the extension of $G_2(4)$ by the field automorphism gives the equivalence to $k[D\rtimes W]$.
On either side there is just one covering block since $\Cent_{G_2(4).2}(D)=D$. For $A$ use the isomorphism at $Q=1$.

The Scott module for the diagonal subgroup $\Delta D$, a direct summand
of the bimodule giving restriction from $A$ followed by projection to $B$,
gives a stable equivalence of Morita type. Indeed, the fusion systems
agree by the common action on $D$. At $D$ the comparison is the
regular bimodule under the isomorphism induced by the principal idempotent. At a line $Q$ this isomorphism gives the tensor product
with $kQ$ of the identity or of projected restriction from
$\mathfrak{A}_6$ to $\mathfrak{A}_5$. For all four possible
fusions the latter sends the simple modules of degrees $1,8$
to those of degrees $1,3$, respectively. The common Cartan matrix
is $\left(\begin{smallmatrix}2&1\\1&3\end{smallmatrix}\right)$.
The images of the projective covers contain the corresponding
covers and hence equal them by the Cartan matrix. By adjunction
with these covers the exact adjoint sends each simple back to
the corresponding simple. Thus the unit and counit are isomorphisms
on simples and then on all modules.
On the permutation bimodule giving restriction, the Brauer
construction amounts to taking the fixed points of $\Delta Q$
on the permutation basis. At each nontrivial $Q$ the projection
to the principal blocks is indecomposable by the preceding Morita
equivalence. It occurs on the Scott module by transitivity from
$D$. Thus all other summands are projective.
The criterion of Koshitani and Lassueur~\cite[Lemma~4.1(i)--(iii)]{KL20} now applies.

Use left modules during this comparison. Write $F$ for the functor
induced by the Scott module, $U$ for its adjoint, $S_i,T_j$ for the simple modules, $P_j$ for the
cover of $T_j$, and $W_i=F(S_i)$. The following formulas specify the differentials used
in the calculation of Appendix~\ref{app:suz}. In particular the construction lifts
the functor $F$ itself. For the projective bimodule summands removed
from the bimodule giving restriction followed by projection,
an entry $(i,j)$ subtracts a copy of the
multiplicity vector of $P_j$ at $i$ and of the cover of $S_i$ at $j$ in
the two directions. Applying both componentwise bounds for the $144$
pairs leaves only the four positions given below, each with
multiplicity at most $1$. Projected restriction gives the first
five simple images in the table, and projected induction sends
$T_{13}$ to $S_{27}$. Since the Scott module is indecomposable,
its images of simples in both directions are indecomposable by Linckelmann~\cite[Theorem~2.1(ii)]{hfLinck}.
This gives the last simple image, forces the correction at $(27,14)$
in restriction and that at $(48,25)$ in induction, and yields
\[
\begin{array}{c|rrrrrr}
 i&1&3&5&10&24&27\\ \hline
 W_i&T_1&T_5&T_{15}&T_2&T_{25}&T_{13}
\end{array}
\]
and projective bimodule summands $(27,14),(48,25),(42,26)^u,(44,26)^v$ with $u,v\leq1$.
For the matrices $R,J$ of $F,U$, respectively, the dimensions
of $\Hom(W_i,W_j)$ are the entries of
$I+(RJ-I)C_A^{-1}$ by adjunction. Indeed $UF$ is the sum of the identity and a functor induced by a projective bimodule with multiplicity matrix $(RJ-I)C_A^{-1}$. In particular for the six objects in the table and $W_{48}$
there are only scalar identities. The functors $F,U$ commute with
contragredience, which fixes all $S_i$ and exchanges just $T_{17}$
and $T_{18}$.

The inverse images of $T_{14},T_{16}$
have factors $S_3+2S_i+S_{42}$ for $i=12,18$, respectively.
Their simple heads and socles are $S_i$ by self-duality. Thus the
only possible head and socle of $W_{42}$ are each $mT_{26}$ by
adjunction. For $u=0,1$ respectively the triples
\[
 (\operatorname{length}W_{42},[W_{42}:T_{26}],\dim_k\End W_{42})
                =(26,5,9),\ (7,2,2)
\]
follow from the same matrices. Let $Q=P_{26}$ of length $19$,
with three factors $T_{26}$. For $u=0$, the multiplicity of
$T_{26}$ gives $2m\leq 5$ and a single copy of $Q$ is too short.
Thus $m=2$. The kernel of the
cover from $Q^2$ would contain its two socle factors but have
only one such composition factor. Thus $u=1$ and $m=1$.
For the remaining heads use the following bounds. Let $N$ be the
matrix of head multiplicities for the six remaining rows and
columns, and $N'$ the corresponding matrix for the adjoint.
If $E$ exchanges the two dual simple modules on the $B$ side, adjunction
and duality give $N'=E N^{\mathrm{t}}$. Both matrices have nonzero
rows. All other entries in these rows are $0$, by adjunction
with the six pairs of corresponding simple modules. None of the remaining images
is simple, as follows from their composition factors.
For each remaining image the sum of the multiplicity vectors of its head and socle is bounded by its composition multiplicities. These in turn are bounded by the composition multiplicities of the projective cover modulo its socle, since the image has no
projective summand. Finally $N E N^{\mathrm{t}}$ and
$N'N$ are bounded by the respective Hom matrices
minus the identity, by composition through the heads and socles.
Here the matrix products use only the six remaining columns.
Enumerating the nonnegative rows within these bounds gives
\[
\begin{array}{c|ccccc}
 i&12&18&34&44&48\\ \hline
 \operatorname{hd} W_i&T_{14}&T_{16}&T_6+T_{26}
 &T_{35-t}+(1-v)T_{26}&T_t
\end{array}
\]
for some $t\in\{17,18\}$. The value of $v$ is not needed.

Use the six simple images in the table and $W_{48}$ as stalk
complexes, together with the following four complexes,
ending in degree $0$. Write $J_{12}=P_{14}, J_{18}=P_{16}$,
$P=P_6$ and $J_0=J_{12}\oplus J_{18}$.
\[
 \begin{split}
 X_{42}&=[Q\longrightarrow W_{42}],\\
 X_i&=[Q\xrightarrow{g_i}J_i\longrightarrow W_i]\quad(i=12,18),\\
 X_{34}&=[Q\xrightarrow{(g_i)}J_0\xrightarrow{(f_i)}P\oplus Q
                       \longrightarrow W_{34}].
 \end{split}
\]
All last maps are covers. Let $K=\ker(P\oplus Q\to W_{34})$.
The composite $x$ of the cover of $W_{42}$ and its dual embedding
generates the radical of $\End Q=k[x]/(x^3)$, since this local
symmetric algebra has dimension $3$ with one-dimensional socle
and the image of $x$ is
larger than the simple socle. The space $\Hom(Q,J_i)$ is cyclic
of length $2$ over this ring, since restriction to the embedded
$W_{42}$ has rank $1$. Take $g_i$ to be a generator. It is killed
by the cover of $W_i$ since $[W_i:T_{26}]=0$. Take $f_i$ into $K$
so that $f_{12}g_{12}=-f_{18}g_{18}$ generates $\Hom(Q,K)$.

To prove existence, compute compositions. For each pair $Q,J_i$ and $J_i,P$ there are two common ordinary constituents, with just one, character $16$ in
the principal block and $35$ in the full table, common to the three. The sets of constituents of
$Q,J_{12},J_{18},P$ in block order are
\[
 \{13,14,16\},\quad\{6,11,13,16\},\quad\{8,12,14,16\},\quad\{4,11,12,16\}.
\]
The constituents are rational with multiplicity $1$ and degree prime
to $5$. Thus the corresponding simple components split over the
fraction field of the Witt ring. The Hom lattices after normalising
their coordinate ideals have the form $z_2\equiv uz_1\bmod 5^h$,
$u$ a unit, since the quotients of the two projections by the
respective coordinate kernels are isomorphic. In each case $h\geq1$ since for $h=0$
the diagonal radicals act by zero after reduction, whereas
radical action is nonzero, by $x$ for the first pair and the
endomorphism through $W_i$ on the second. In the latter case use
$[W_i:T_6]=1$ and injectivity of $P$. Trace duality gives the sum
$2-h$ of the two opposite minimum valuations at character $16$. The
pair $Q,P$ has sum $2$. Composing both ways gives
$4-h_1-h_2\geq2$, so both exponents are $1$ and products attain the
minimum in each direction. Thus a map $J_i\to P$ can be chosen
whose product with $g_i$ generates $\Hom(Q,P)$. Indeed the maps
with both normalised coordinates divisible by $5$ reduce to the
one-dimensional radical of each of the two cyclic modules.

Write $p=(p_P,p_Q)$ for the cover of $W_{34}$ and
$d:Q\to P$, $\beta:P\to Q$ for the off-diagonal entries of the
cover followed by its dual embedding. Choose a symmetric or
alternating self-duality of $W_{34}$. Indeed, after fixing an
isomorphism with the dual, the symmetric and skew parts of a
self-duality sum to a unit in the local endomorphism ring, so
one is a unit. Then $d,\beta$ are adjoint up to sign. If one
vanished, both would vanish and the image would split since
the cover uses both summands. By trace duality
$\beta d$ spans $kx^2$. Hence $p_Pd\ne0$. Also $\Hom(Q,W_{34})$
is cyclic of length $2$ over $\End Q$. Indeed composition with
$x$ has rank $1$ since the one-dimensional space of maps from
$W_{42}$ to $W_{34}$ consists of projective factorisations, which
extend across the embedding into $Q$. The map $p_Q$ is nonzero on
the head, so it generates. Since $p_Pd$ is killed by $x$, it is
a nonzero multiple of $p_Qx$. Thus $\Hom(Q,K)$ has dimension $2$ and is generated over
$\End Q$ by
$\eta=(d,cx)$ for some $c\ne0$.

Choose $h_i:J_i\to Q$ with $h_i g_i=x$. Indeed composition with
$g_i$ embeds $\Hom(J_i,Q)$ onto the radical of $\End Q$ by trace
duality and cyclicity. Since $(g_i h_i)g_i=g_i x$,
$g_i$ also generates $\Hom(Q,J_i)$ over $\End(J_i)$ on the left.
Thus $p_Qh_i g_i\ne0$, so $p_Qh_i$ spans
$\Hom(J_i,W_{34})$. Adding a suitable scalar multiple of $h_i$ in the $Q$ component gives a
map $f_i$ into $K$ with the chosen component in $P$. Its product with $g_i$ generates $\Hom(Q,K)$
by its $P$ component. Scaling and adding a multiple of $f_i y_i$,
where $y_i=g_i h_i$, gives the required products $\eta,-\eta$.

In the order $i=12,18,34,42$, the matrix of multiplicities
of $T_{14},T_{16},T_6,T_{26}$ in $W_i$ and the matrix with entries
$\dim\Hom(W_i,W_j)$ are, respectively,
\[
 \begin{pmatrix}2&0&1&0\\0&2&1&0\\1&1&2&2\\1&1&0&2\end{pmatrix},
 \qquad
 \begin{pmatrix}2&0&0&0\\0&2&0&0\\0&0&3&1\\0&0&1&2\end{pmatrix}.
\]
To compute morphisms let $L=\Omega W_{42}$,
$K_i=\Omega W_i$, $Y_i=[Q\to K_i]$, $T'=[Q\to J_0]$ and
$C'=\operatorname{Cone}(T'\to K)$, with the two-term complexes
ending in degree $0$. Removing the common shift $[1]$ leaves
$L,Y_i,C'$. Between different syzygies every map factors through
a projective and hence extends across the inclusion into the
projective cover. To count such maps subtract the dimension of
the maps from the quotient. For instance
$\dim\Hom(K_i,K)=3-1=2$ and $\dim\Hom(K,K_i)=3-1=2$,
using $\Hom(W_i,W_{34})=\Hom(W_{34},W_i)=0$.

Write $z_i$ for the endomorphism of $J_i$ through the cover of
$W_i$ and its dual. Then $z_i g_i=0$ and $f_i z_i\ne0$, by the
nonzero radical action on $\Hom(J_i,P)$. Also $y_i^2\ne0$
by cyclicity of the trace. Indeed $y_i^2=(g_i h_i)^2$ and
$x^2=(h_i g_i)^2$ have the same trace for the symmetrising form.
This trace is nonzero since $x^2$ spans the socle of $\End Q$. Moreover, for $i\ne m$ the map $g_m h_i$ spans
$\Hom(J_i,J_m)$ since $h_m g_m h_i g_i=x^2$. The ordinary Hom
complex from $Y_i$ to $Y_m$ has dimensions
$2,3+\dim\Hom(K_i,K_m),2$ and ranks $2,2$ by composition with
$g_i,g_m$. The middle Hom between the kernels has dimension
$1$ for $i\ne m$ by extension, and at most $2$ for $i=m$ since
the socle map of $J_i$ restricts to zero and the stable endomorphisms
are scalar. The identity survives, giving equality on the diagonal.
Also $\End L=k$. Indeed $[L:T_{26}]=1$, so $\Hom(Q,L)$ is spanned by the socle map, which kills $L\subseteq\operatorname{rad}Q$. Every endomorphism of $L$ factoring through a projective extends across $L\subset Q$, hence vanishes. The stable endomorphisms are scalar.
For $L,Y_i$ the maps
$\Hom(L,Q)\to\Hom(L,K_i)$ and $\Hom(K_i,L)\to\Hom(Q,L)$
are isomorphisms of lines. Indeed $g_i$ cannot vanish on $L$ since $h_i g_i=x$ would then give an embedding of $W_{42}$ into $J_i$, which has a different socle. Conversely $xh_i$ has image in $L=\ker x$ since $x^2$ kills the radical of $Q$, and $(xh_i)g_i=x^2\ne0$.

For $T'$ there are no self-maps of nonzero degree up to homotopy.
Indeed composition with $(g_i)$ is injective on $\Hom(J_0,Q)$
by independence of $y_i,y_i^2$ and the diagonal endomorphisms
of $J_0$ generate $\Hom(Q,J_0)$ on $(g_i)$. Thus
$\dim\End T'=3+10-4-4=5$. Evaluation on $(g_i)$ maps
$\Hom(J_0,K)$ onto $\Hom(Q,K)$, of dimensions $6$ and $2$.
Hence $\Hom(T',K)$ has dimension $4$ and is concentrated in
degree $0$, as is $\Hom(K,T')$ by trace duality. The map
$f=(f_i)$ generates $\Hom(T',K)$ as a right $\End(T')$-module. Indeed the
endomorphism with components $x$ and $\operatorname{diag}(y_i)$
gives the second value $\eta x$ on the first summand, and $f_i z_i$
spans the kernel of evaluation on each $g_i$. Thus $t\mapsto tf$
on $\Hom(K,T')$ is injective by trace duality. Moreover
$\dim\End K=1+5-(4-2)=4$. Here the five maps from $P\oplus Q$
to $K$ give the projective factorisations upon restriction, with
kernel $\Hom(W_{34},K)$ of dimension $4-2$ since the maps from
$W_{34}$ to $P\oplus Q$ give the space of dimension $2$ of
projective factorisations on $W_{34}$. Thus the cone has no
negative self-maps and its endomorphism dimension is $5+4-4-4=1$.

For $L,C'$ the ordinary Hom complexes have dimensions $1,2,1$
in both orders. $\eta|_L\ne0$, since $d|_L=0$ would give a nonzero map $W_{42}\to P$, whereas $[W_{42}:T_6]=0$. In the other direction $(\beta,0)$ maps $K$ into $L$, since
$x\beta=0$ on the one-dimensional space of maps from $P$ to $Q$.
Its composite with $\eta$ is nonzero by $\beta d\ne0$.
These products give rank $1$ at the end of each complex involving
$K$. The other ranks are $1$ by the composition isomorphisms
for $L,Y_i$.
From $Y_i$ to $C'$ the dimensions in degrees $-2$ to $1$ are
$2,6,6,2$. The first map is injective by composition with $g_i$
and the last is onto by $f_i g_i$. For a cycle of degree $-1$
write $b g_i=(g_m)_m a$ with $a\in\End Q$ and $b:K_i\to J_0$,
absorbing the sign in $b$. The components of $b$ extend to $J_i$.
Composition with $g_i$ determines them. Indeed on the $i$th summand
the restrictions of $1,y_i$ give $g_i,g_i x$ and on the other
summand the restriction of $g_m h_i$
gives $g_m x$, spanning the image on that summand. Thus $a$ is radical, leaving
a space of dimension at most $2$. The boundaries already span
a space of dimension $2$.

In reverse the dimensions are $2,6,6,2$ in degrees $-1$ to $2$.
Composition with $\eta$ embeds $\Hom(K,Q)$ onto the radical of
$\End Q$ by projection and $(\beta,0)$. A cycle of degree $0$
has components $a:J_0\to Q$, $b:K\to K_i$ with
$a(g_m)_m=0$, $bf=g_i a$. The first condition leaves a space of dimension $2$,
exhausted by boundaries by the preceding injection.
After subtracting a boundary, $bf=0$, hence $b\eta=0$.
The latter kernel is spanned by the restriction of $(g_i\beta,0)$,
since $(0,g_i)\eta=cg_i x\ne0$. But if $m_i$ is the $P$ component
of $f_i$, then $\beta m_i$ is a nonzero multiple of $xh_i$
by composition with $g_i$. Thus $g_i\beta m_i\ne0$ by $y_i^2\ne0$,
forcing $b=0$.

Between any of the seven stalk complexes and any added projective
the Hom spaces vanish in both directions. The matrix of dimensions
of $\Hom(W_i,W_j)$ gives the vanishing in degree $0$ between distinct
objects of which at least one is a stalk complex. For the shifted
complexes just compared, only the terms in degree $0$ can be
nonprojective. Thus in degrees at most $0$ the morphisms in the
homotopy category agree with those in the derived category, as
in the proof of Theorem~\ref{th:ends}. This proves
\[
 \Hom(X_i,X_j[n])=0\quad(n<0),\qquad
 \Hom(X_i,X_j)=\delta_{ij}k
\]
for the eleven objects in the derived category. Modulo perfect
complexes they are precisely the $W_i$.

It remains to construct $X_{44}$. Let $T=T_t$ and $V=U(T)$.
By the calculation of heads and by adjunction, $V$ has head
$S_{44}$, socle $S_{48}$ and the four factors
$S_{44},S_{48},S_1,S_{34}$, each once. In particular $\End V=k$,
since any nonzero quotient contains $S_{44}$.
Write $V_0=\operatorname{rad}V$. By the last assertion of
Proposition~\ref{prop:genorth}, a composition series of $V_0$
gives an object $U_0$ in the extension closure $\mathcal{U}$ of
the eleven objects, with $qU_0\simeq qF(V_0)$, where $q$ denotes
passage to the singularity category.

For $i\ne44$ the cone of $W_i\to X_i$ is made up of projectives
with indices different from $t$. Thus the Hom spaces between
$T$ and $X_i$ in either direction vanish in negative degrees and
map isomorphically to those in the singularity category in degree
$0$. Indeed a nonzero map from $W_i$ to the simple $T$ factoring
through a projective would lift to a surjection onto its projective
cover, contradicting indecomposability and nonprojectivity of $W_i$.
The dual argument applies to maps from $T$. Also $\Hom(T,X_i)=0$
by the head of $V$. These vanishings extend to $\mathcal{U}$.
By~\eqref{eq:pos}, passage to the singularity category on maps
between $T$ and objects of $\mathcal{U}$ in either direction is
therefore surjective in degree $0$ and bijective in positive degrees.

Using $qF(V)\simeq qT$, lift the inclusion $V_0\to V$ to a map
$U_0\to T$ and let $X_{44}$ be its cone. Then $qX_{44}\simeq qW_{44}$.
For $i\ne44$ the map
$\Hom(X_i,U_0)\to\Hom(X_i,T)$ is surjective by~\eqref{eq:pos}
and surjectivity of $\Hom(S_i,V_0)\to\Hom(S_i,V)$.
It is bijective by~\eqref{eq:genorthhead}, since maps $S_i\to V$
cannot factor nontrivially through projectives. In degree $1$ the
map is injective by $\Hom(S_i,S_{44})=0$ and the comparison in
positive degrees. The triangle now gives
\[
   \Hom(X_i,X_{44}[n])=\Hom(X_{44},X_i[n])=0\quad(n\leq0),
\]
where the second equality uses $\Hom(T,X_i)=0$.

Since $\End V\to\Hom(V,S_{44})$ is surjective,
$\operatorname{Ext}^1(V,V_0)\to\operatorname{Ext}^1(V,V)$
is injective. Thus the same holds for
$\Hom(T,U_0[1])\to\Hom(T,T[1])$. Together with $\Hom(T,U_0)=0$
this gives $\Hom(T,X_{44}[n])=0$ for $n<0$ and dimension $1$ for
$n=0$. The corresponding endomorphism spaces of $X_{44}$ inject
there since $\Hom(U_0,X_{44}[n-1])=0$ for $n\leq0$, and the
identity survives. Proposition~\ref{prop:genorth} now gives a
simple-minded collection lifting all twelve stable images.
Lemma~\ref{lem:recognition} gives a standard derived equivalence
from $A$ to $B$. This proves the assertion for the principal block.

\subsubsection{Blocks of the covers of $\mathrm{Suz}$ with central characters of orders $3$ and $6$}\label{suzfive:central}\label{gr:17.7.11}
In $\widetilde\Sigma$ compare $1$ with $29$ and $19$ with $59$.
Duality will give the conjugate cases. Use tensor product with the
simple $V$ of degree $66$ and index $62$, projected to the indicated
blocks. This section gives the stable calculation, the bounds on the actual
images and the remaining changes of projective generators.

Use the \href{https://brauer.maths.qmul.ac.uk/Atlas/spor/Suz/}{ATLAS generators}
$a,b$ in the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/matrep/6SuzG1-f25r12aB0}{representation of degree $12$ over $\mathbb{F}_{25}$}.
They generate a matrix algebra of dimension $144$.
With $s^t=t^{-1}st$ write
\[
\begin{gathered}
 x=a^{(ab)^4},\qquad y=((ababb)^3)^{(abb)^6},\\
 w=(xy^4)^2(xy^2)(xy^3)(xy)^3x,\qquad z=wyw^{-1}.
\end{gathered}
\]
The two matrices $y,z$ commute, have order $5$ and generate
distinct subgroups, so one may take $D=\langle y,z\rangle$.
The two Brauer characters of degree $12$ are the reductions
of $\chi_{153},\chi_{154}$. Their exterior squares in
characteristic $0$ are $\chi_{78},\chi_{77}$, respectively,
reducing to the characters of the mutually dual simple modules
numbered $63,62$ in this order. Thus one may use the exterior
square of the given matrices and its dual.
On $D$ the multiplicities of $kD$, the six $k[D/Q]$ for lines $Q$,
and $k$ in $V$ are respectively
\[
                2,\quad 1,1,1,0,0,0,\quad 1
\]
up to permutation of the lines. For the six lines take $\langle yz^i\rangle$, $0\leq i\leq 4$,
and $\langle z\rangle$. Use the exterior square matrices, whose
entries are the $2\times2$ minors. To compute each multiplicity take
fixed vectors $f,g$
on the module and its dual under $Q$, allowing $Q=1,D$. The rank of
$(f,g)\mapsto g(\sum_{d\in D/Q}df)$ counts the summands. Indeed this
pairs maps from and to $k[D/Q]$ by composition followed by the residue
of its local endomorphism ring, the augmentation. The ranks account
for all $66$ dimensions, proving that $V$ is a trivial source module
and $\dim V(D)=1$. Its lift as a $5$-permutation lattice has character $\chi_{77}$, the only ordinary irreducible character whose restriction to $5$-regular classes is the Brauer character numbered $62$.

The bimodule inducing tensor product with $V$ followed by block
projection is relatively $\Delta D$-projective. At $\Delta Q$ its
Brauer quotient induces tensor product with $V(Q)$ followed by
projection, by taking fixed points on a permutation basis. At $D$ this
gives one regular $kD$-bimodule with the chosen central characters,
so there is one indecomposable summand with vertex $\Delta D$. The subgroup
$3.\mathfrak{A}_6\times2.\mathfrak{A}_5$ gives the two centralisers of lines
\[
 Q\times C_3\times2.\mathfrak{A}_5,\qquad
 Q\times3.\mathfrak{A}_6\times C_2.
\]
For $q$ generating $Q$ the Brauer character of $V(Q)$ at $t$ of
order prime to $5$ in the centraliser is $\chi_{77}(qt)$.
For each of the eight possible class fusions, restrict these values to the two perfect factors. The resulting characters
are those of the trivial module and a faithful simple module of degree $6$, respectively. The first gives the identity functor on that factor. In the second case tensor product followed by block projection and its adjoint have respective matrices
\[
 \begin{pmatrix}0&1\\2&2\end{pmatrix},\qquad
 \begin{pmatrix}0&1\\2&3\end{pmatrix}
\]
with the simples ordered by degrees $1,8$ and $3,6$. The summand with
vertex $\Delta(D/Q)$ gives a stable equivalence by
\cite[Theorem~2.8]{Rouq06}. Indeed the fusion systems on $D/Q$
are both given by inversion, and transitivity at $D/Q$ gives the
regular bimodule with the chosen central characters and hence
the corresponding vertex-subpair. The simple images $1\mapsto6$
and $3\mapsto8$ in opposite directions therefore give
corresponding pairs. After removal of projective bimodule summands
both functors send simples to indecomposable nonprojective modules.
Thus this summand gives a Morita equivalence by
Linckelmann~\cite[Theorem~2.1(ii)--(iii)]{hfLinck}
or~\cite[Proposition~3.3]{ar14127301}. Subtracting its permutation
matrix leaves $P_6\otimes P_8^*$ by the two Cartan rows, indexing
the projectives by simple degrees and taking left modules.

Use the local criterion for stable equivalence
of Morita type of Rouquier~\cite[Theorem~2.8]{Rouq06}. The fusion systems of the two blocks agree
by control of fusion for abelian defect groups and the common action
at $D$. At a line the extra terms, projective on the indicated perfect factors, become projective modulo $\Delta Q$ after tensoring with $kQ$.
They cannot belong to the Brauer quotient of the summand with vertex $\Delta D$. Indeed the centraliser product is normal of index dividing
$4$ in the diagonal normaliser. Restricting an indecomposable
therefore gives a sum of conjugate indecomposables, by inducing
one summand back and using relative projectivity. Projectivity
modulo $\Delta Q$ is preserved, and a projective summand over this
quotient would give a global summand of vertex $\Delta Q$ by
Brou\'e's correspondence~\cite[Theorem~3.2(4)]{Broue85}. Transitivity from $D$ gives the required
nonzero summand inducing a Morita equivalence. This verifies the local criterion at every nontrivial subgroup.

For the source condition in Linckelmann~\cite[Theorem~A.1]{Linck09} one may also argue directly. For source idempotents
$i,j$ the Brauer images at $D$ are the block idempotents of the
respective centralisers since the two block algebras there are local.
Choose $v_0\in V^D$ nonzero in $V(D)$.
Multiplication using $i(v_0\otimes 1)j$ from the two source summands
tensored over $kD$ induces a surjection onto the regular bimodule
on taking Brauer quotients at $\Delta D$.
Indeed one central character is the product of the other with the character
of $V(D)$. This surjection splits over the quotient normaliser,
since it splits over the product of the centralisers modulo $\Delta D$ and the index is prime to $5$. Brou\'e's correspondence~\cite[Theorem~3.2(4)]{Broue85} therefore gives
the required summand. The same argument applies to the blocks with cyclic defect groups.

Let $K,L$ be the source and target Cartan matrices, and let
$R,V'$ be the matrices of composition multiplicities for the
functor induced by the summand with vertex $\Delta D$ and for
its adjoint. Thus $KR=(V')^{\mathrm{t}}L$. In each of the following
pairs tensor product with $V$ followed by projection to the target
block, or the adjoint functor, sends one simple module to the other.
\[
\begin{array}{c|l}
1\to29&1\to62,\quad2\to64,\quad3\to94,\quad5\to70,\quad15\to66\\
19\to59&38\to130,\quad39\to144,\quad40\to126,\quad44\to148
\end{array}
\]
The images under tensor product with $V$ followed by projection
have length $1$ at $1,3,5$ and $38,44$ in the respective comparisons.
The images under the adjoint have length
$1$ on $64,66$ and $144,126$, respectively. Thus these are pairs
of corresponding simples for the stable equivalence. Their
source classes generate the stable Grothendieck group in both
comparisons. Indeed $\det K=625$ in each case. Adjoining to $K$ the rows of
the identity matrix indexed by these simple modules of the source
block gives rank $12$ modulo $5$.

For explicit integral representatives write $D_s,D_t$ for the
source and target decomposition matrices in increasing order of
character indices in the respective blocks. Use the following
signed permutations $U$, listing the signed column positions of
the nonzero entries in successive rows, first for $1\to29$ and
then for $19\to59$.
\[
\begin{gathered}
 (1,2,9,4,-13,10,3,8,-15,-11,12,14,-6,16,7,-5),\\
 (-14,2,7,1,4,-16,10,12,13,-6,-5,-8,15,-11,9,-3).
\end{gathered}
\]
Direct multiplication gives
\[
 F=K^{-1}D_s^{\mathrm{t}}UD_t\in\mathrm{GL}_{12}(\mathbb{Z}),
 \qquad D_sF=UD_t
\]
with the indicated unit rows. Hence $KF=(F^{-1})^{\mathrm{t}}L$,
so $F$ induces a map on the stable Grothendieck group which agrees
with that of $R$ on the generators. Therefore
\[
                R=F+XL,\qquad V'=F^{-1}+X^{\mathrm{t}}K
\]
for an integral $X$. The matrices $F^{-1},V'$ have the corresponding
unit rows as well, so the corresponding rows and columns of
$X$ vanish.

In both orders bound each entry between
$0$ and the corresponding entry before removing projective
summands. For each row choose independent columns in the submatrix
of the Cartan matrix formed by the remaining rows, enumerate
the bounded entries and solve for $X$ on that minor. Take only integral
solutions satisfying all bounds and intersect the two lists.
The counts for the two comparisons are $224,5$.
The matrices $(RV'-I)K^{-1},(V'R-I)L^{-1}$ count the projective
bimodules of the composites and must be nonnegative. Adding $1$ to
a diagonal entry gives the dimension of the endomorphism algebra of the
image of the corresponding simple module, hence $1$ for a module of length $2$
with distinct factors. Impose the correspondence of simple modules
in both directions and compatibility with contragredience followed
by the outer involution. This duality fixes $V$ up to isomorphism,
since both operations interchange $62,63$, and hence preserves
the unique summand with vertex $\Delta D$. This leaves $41,2$
possibilities, respectively.

At each deletion use Appendix~\ref{app:lifting}. For the
restriction, the Morita equivalence when all simples correspond,
and the reversal of the reductions, see Hu and Xi~\cite[Theorem~1.2, Lemma~3.1, Proposition~3.3, Lemma~3.4 and Proposition~4.5]{ar14127301}. The algebras are split symmetric, and
at each step the remaining diagonal entries of the Cartan matrix are at least $2$.
If the normalised bimodule is $_B M_A$ and $e,f$ correspond to the remaining
projectives, $fM$ belongs on the right to $\operatorname{add}(eA)$
since its tensors with the deleted simples vanish. Thus
$fMe\otimes_{eAe}eA\simeq fM$. On the remaining simples
restrict the images by $f$. No projective summand can occur
on restriction. Indeed for a primitive summand $h$ of $f$, an
embedding of $fBh$ into $fX$ comes from a map $Bh\to X$.
The simple socle of $Bh$ is supported at $h$ by symmetry, so
the map is injective and splits. This is impossible for a
projective-free image $X$. The same argument applies to the
adjoint. It therefore suffices to delete the indicated rows and
columns. Apply the same conditions on nonnegativity and on simple images. A head multiplicity
at $(i,j)$ is bounded by both opposite entries, by adjunction.
The image is a quotient of its projective cover modulo the socle of that cover. For a
self-dual nonsimple image the head and its dual socle together
must satisfy the given multiplicity bounds and maps between them give independent
noninvertible endomorphisms. Write $X_i,Y_j$ for the two
projective-free images in the current corners.

\emph{Central character of order $3$.}
All $41$ cases give $11\mapsto96$. After deleting the six pairs of corresponding simple modules, $X_{14}$
is simple $114$ or has class $[114]+[P_{114}]$.
In the latter case the only possible constituents of the head and socle
are $110,114$ by the multiplicities for the inverse functor. Both are fixed by the indicated
duality, which fixes $14$. The multiplicities are $1,3$, so the
head would be just $114$, contradicting the size of its cover.
Delete this pair. The next alternatives for $X_{27}$ are $110$
and $[110]+[P_{110}]$. In the latter case adjunction allows only $88,110$ in
the head and socle. The factor $88$ occurs just once and is
fixed by the duality. Thus only $110$ occurs in the head and the
socle, with multiplicity at most $2$
at each end. For $e=e_{110}$ the restriction to $eCe$ of this
module for the basic algebra $C$ would be indecomposable of length
$5$. Indeed a module generated and cogenerated at $e$ is recovered
by inducing its restriction and factoring out the largest submodule
annihilated by $e$, an additive construction. Its cover and hull
give the same bounds of $2$ after restriction. The local symmetric
algebra $eCe$ has dimension $4$. Its socle is the socle of $eC$,
since this simple socle is supported at $e$ and is annihilated by
the radical of $eCe$. Thus this socle annihilates the restriction
since the module has no projective summand.
In the uniserial case length $5$ is impossible. Otherwise
the radical square equals the socle and the module has length
at most the sum of its head and socle lengths, at most $4$.
This proves $27\mapsto110$.

In the corner with $4$ vertices the rows for the inverse functor on $6,20,28,32$ are
\[
\begin{array}{c|rrrr}
78&1&2&0&0\\82&0&1&1&1\\84&0&1&1&1\\88&2&0&0&0 .
\end{array}
\]
By the formula for the composite functor the Hom spaces in both directions
between $Y_{78}$ and $Y_{82},Y_{84}$ are zero. The first has
head and socle $20$ by duality, so the next two have $20$ in the middle.
Duality exchanges them. Up to interchanging $82$ and $84$ the
images are thus
\[
       20/6/20,\qquad32/20/28,\qquad28/20/32,\qquad6/6 .
\]
Now $P_{28}$ has multiplicity vector $(0,2,2,1)$, surjects onto $Y_{84}$ with
kernel $20/28$ and contains $Y_{82}$. Its radical has no quotient
$32$, by the kernel and the quotient $20/32$, and none at $28$
since that would split the simple socle. One $20$ already lies
in the radical square by the embedding. Thus the unique arrow
at $28$ in each direction is with $20$, using duality.
Consequently the arrow $P_{28}\to P_{20}$ is a minimal left
approximation by the remaining projectives, since there is no
loop at $28$. Apply $\Omega$ followed by left mutation at $P_{28}\to P_{20}$.
The arrow acts nontrivially on $20/28$, hence gives the
simple $20$ for $84$. Before taking $\Omega$, the mutation sends
$Y_{82}$ to $32/20$, since the same arrow induces an isomorphism
and the quotient $32$ survives. Its cover avoids $20$, so after
deleting $20$ the image with the shift is $\Omega(32)$.
Apply $\Omega^{-1}$ and delete $82,32$. The shifts cancel on
the other two modules, since their covers after mutation omit
$20$. Indeed $20/28$ corresponds to the simple $20$ under
this mutation, and $\Hom(Y_i,20/28)=0$, $i=78,88$. Their multiplicity vectors on $6$ and
the new $28$ are $(1,2),(2,0)$. Both Cartan matrices are
$\left(\begin{smallmatrix}4&2\\2&3\end{smallmatrix}\right)$.
Write $C$ for this Cartan matrix and $R$ for the matrix
of the two multiplicity vectors. The matrix of the adjoint
functor is $(CRC^{-1})^{\mathrm{t}}=R$. The matrix of Hom
dimensions between the images is
$I+(R^2-I)C^{-1}=2I$ by adjunction.
Since the second image has both a quotient and a submodule $6$,
the first has neither and its layers are $28/6/28$.

\emph{Central character of order $6$.}
The alternatives for $X_{52},X_{53}$ have lengths $2$ or $25$.
Use the following tensor identities, writing indices for simple modules,
\[
 52=126\otimes83,\quad53=126\otimes85,\quad
 62\otimes126=127\oplus129 .
\]
Here the two terms in the sum belong to different blocks and the
block at $129$ has defect $1$. Both $52,53$ have degree $61236$,
prime to $5$. The summand with vertex $\Delta D$ sends these modules to modules with vertex $D$ since
the two bimodules are relatively $\Delta D$-projective and preserve
relative projectivity for proper subgroups and their conjugates
by Mackey decomposition. Hence the images must come from $127$.
The full products of $127$ with $83,85$ have factors $140+158,142+160$,
respectively. This forces length $2$, fixing both
matrices.

Delete the four pairs of corresponding simple modules. The composition multiplicities after restriction exclude nonzero projective summands. In one orientation
$Y_{160}=53/55$, so $X_{53}=142/160$ by adjunction.
Applying the functor gives
\[
                0\to X_{55}\to P_{142}\oplus160\to X_{53}\to0 ,
\]
since the middle term is $160$ plus projectives, and on subtracting $160$ its composition multiplicities are those of $P_{142}$. The component at $160$ must be nonzero or the kernel splits.
Projection onto $P_{142}$ therefore induces an isomorphism from the kernel to
$\Omega(142)$. The indicated duality gives $X_{56}=\Omega^{-1}(140)$
and $X_{52}=158/140$. In the opposite orientation interchange
the indices in each of the pairs $52,53$, $55,56$, $140,142$
and $158,160$. By Serre duality in the stable category, with Serre functor
$\Omega$, the vanishing of stable homomorphisms from $X_{56}$ to $X_{55}$
gives $\underline{\Hom}(\Omega(142),140)=\operatorname{Ext}^1(142,140)=0$.
Apply $\Omega$ and delete
$56,140$. Both covers in computing $\Omega^2(142)$ survive.
Apply $\Omega^{-2}$ and delete $55,142$. For $52,53$ the first
covers are at $158,142$ and the subsequent hulls at $158,160$.
Thus applying $\Omega$ now gives $52\mapsto158$, $53\mapsto160$.
Indeed deleting $140$ and undoing the first shift
leaves the modules $158$ and $142/160$, respectively. The inverse syzygies
therefore restrict on deleting $142$ to the inverse syzygies
of $158$ and $160$.

For $37$ the head and socle are $136$ by the multiplicities for the inverse functor and duality.
For $41,42$ the only possible constituents of the head and socle are $134,150$, once each, with
opposite orientations and middle $158$ or $160$. Thus their
covers and hulls survive the first two deletions and the three
shifts cancel. After the vertices $158,160$ are removed, the
opposite modules of length $2$ are the radical and the quotient by
the socle of $P_{150}=150/134/150$. Apply $\Omega$ and delete
the pair of corresponding simple modules at $150$, then $\Omega^{-1}$ and delete that
at $134$, using the projective cover $P_{134}$ of the radical.
This leaves $136/132/136$ for $37$, again with both Cartan matrices
$\left(\begin{smallmatrix}4&2\\2&3\end{smallmatrix}\right)$.

In either case denote the two vertices on the side of the module with three factors by $u,v$ in the order of the Cartan matrix
and use right modules. On the image $v/u/v$ take consecutive
arrows $a\in e_vCe_u$, $b\in e_uCe_v$ with $ab$ nonzero from
head to socle. The local symmetric corner $e_vCe_v$ is
$k[t]/(t^3)$ and its socle kills this image. Thus $ab$ generates
the radical and $(ab)^2\ne0$. Hence $b,bab$ are independent by
nilpotence of $ba$ and span $e_uCe_v$, so $b:P_v\to P_u$ is a
minimal left approximation. The syzygy has one copy of each
simple and lies in $P_v$, hence is $u/v$. Since its radical is
nonzero and $e_uCe_v$ is generated by $b$ on the left, composition
with $b$ is an isomorphism between the two one-dimensional Hom
spaces into this syzygy. Thus $\Omega$ followed by this mutation gives the
simple $u$. The two remaining local algebras have dimension $3$
by the Euler form and are $k[t]/(t^3)$. Up to shift the last
stable equivalence sends simple to simple and hence lifts.
Undo the deletions and derived changes. Inflation through the
central kernels of order prime to $5$ and duality give the
four assertions.

\subsubsection{Block $3$ of $\mathrm{Co}_1$ at $p=5$}\label{suzfive:conway}\label{gr:17.7.12}
Let $G=\mathrm{Co}_1$ and $H=3.\Sigma\leq G$, of index $2$ in
$H^+=3.\Sigma.2$. Compare block $3$ of $G$ with the principal
block of $H$. The comparison uses the character values of S.~Hensing
(Heidelberg Diplomarbeit, 1993) in the
\href{https://www.math.rwth-aachen.de/homes/MOC/data/2Co1mod5part.g}{RWTH Modular ATLAS partial table of $2.\mathrm{Co}_1$ modulo $5$}. From the $107$ known irreducible Brauer characters
in that table take those of degrees
\[
\begin{gathered}
27300,\ 44275,\ 286650,\ 1777325,\ 3566125,\ 9177575,\\
16320525,\ 22396825,\ 37157350,\ 80179450,\ 183224625,\ 204065775 .
\end{gathered}
\]
Each occurs once and has trivial central character. On the
$5$-regular classes the sixteen ordinary restrictions lie in their
span and have rank $12$.
In particular these characters are the complete list for this block.

First consider the structure of the local groups. For
$D\in\operatorname{Syl}_5(H)$, the induction of the trivial module
of $H$ projected onto block $3$ has ordinary character $\chi_7$,
of degree $27300$, with irreducible reduction by the table just considered. Its $5$-part is $25=|G:D|_5$. Since the module
is relatively $D$-projective it has vertex $D$, by the vertex
divisibility theorem. The block has defect $2$, so $D$ is a defect
group. Two $H$-conjugacy classes meet $D-\{1\}$, mapping respectively
to $5A,5B$ in $G$. For $Q$ generated by an element in either class
the centralisers are as follows.
\[
\begin{array}{c|cc}
  &\Cent_G(Q)&\Cent_H(Q)\\ \hline
 5A&Q\times J_2&Q\times3.\mathfrak{A}_6\\
 5B&Q\times K&Q\times\mathfrak{A}_5\times C_3
\end{array}
\qquad K=(\mathfrak{A}_5\times\mathfrak{A}_5).2 .
\]
Indeed the subgroups $(\mathfrak{A}_5\times J_2).2$ and
$(D_{10}\times K).2$ in the list of maximal subgroups~\cite{CTblLib} give the indicated
centralisers of orders $3024000,36000$ by taking a $5$-cycle in
the first factor, and the earlier product subgroup gives the
centralisers of orders $5400,900$ in $H$.

For $5A$ the perfect $3.\mathfrak{A}_6$ lies in $J_2$.
A subgroup $L$ of order $5$ there complementary to the line in
$D$ centralises $C_3$. In particular $|\Cent_{J_2}(L)|\ne 50$.
The four conjugacy classes of elements of order $5$ in $J_2$ have centraliser
orders $300,300,50,50$, and the first two are represented in
the $D_{10}$ of $\mathfrak{A}_5\times D_{10}$. Hence the
centraliser of $L$ in $J_2$ is $L\times\mathfrak{A}_5$.
It follows that $\Cent_G(D)=D\times\mathfrak{A}_5$.
The action of $\Norm_G(D)$ contains $W$. The two $W$-orbits of
lines have size $3$ and cannot be fused in $G$. Indeed $W$ contains
the scalars and acts as $\mathfrak{S}_3$ on the lines, with the two
orbits given by the two $H$-conjugacy classes. A $3$-cycle has no eigenline
over $\mathbb{F}_5$. A projective linear transformation of a plane
is determined by its images on three distinct lines. Hence the
action has order at most $4\cdot6$ and equals $W$.
The block of $\Cent_G(D)$ in a maximal Brauer pair must use the
unique block of $\mathfrak{A}_5$ of defect $0$, with simple module
$\rho$ of degree $5$. Thus $\Norm_G(D)$ stabilises this pair. Inclusion gives
\[
  \Norm_H(D)/C_3\simeq\Norm_G(D)/\mathfrak{A}_5\simeq D\rtimes W
\]
since the intersection with $\mathfrak{A}_5$ is precisely $C_3$.
The factor $\mathfrak{A}_5$ is characteristic in $\Cent_G(D)$.
The simple $\rho$ extends to $\Aut(\mathfrak{A}_5)=\mathfrak{S}_5$,
by the character of defect $0$ of partition $(3,2)$. Compose
this extension with the conjugation action of $\Norm_G(D)$.
Write $e_\rho$ for the corresponding block idempotent of
$k\mathfrak{A}_5$. By~\eqref{eq:extends} it follows that
\[
 k\Norm_G(D)e_\rho\simeq\operatorname{Mat}_5(k[D\rtimes W]).
\]
This is the desired Brauer correspondent.

The bimodule giving restriction followed by block projection has a
unique indecomposable summand with vertex $\Delta D$. Indeed its
Brauer quotient at $\Delta D$ gives a Morita equivalence via the
$5$-dimensional module $\rho$ tensored with $kD$, since $\dim\rho^{C_3}=1$, from the character values
$5,-1,-1$. The two actions of $W$ agree, and for each line the
subordinate block is unique on either side. To see uniqueness,
extend the line pair to a maximal one and conjugate its subgroup to $D$. The
images of the generator in $D$ under two such conjugations are
conjugate by the normaliser of the maximal pair by the two distinct
classes computed above. Conjugating one of the two images by an
element of this normaliser makes the images of the generator equal.
The two subordinate blocks are therefore conjugate under the centraliser
of the line, which fixes its blocks.

For $5A$ use the unique block of defect $1$ of $J_2$, numbered $2$. For both fusions the restriction
and induction matrices after projection, on degrees $70,90$ and
$1,8$, are
\[
        \begin{pmatrix}0&1\\2&3\end{pmatrix},\qquad
        \begin{pmatrix}0&1\\2&2\end{pmatrix}.
\]
At $L$ the Brauer quotient of the summand with vertex $\Delta L$ gives the Morita equivalence via $\rho$ tensored with $kL$. Both actions on $L$ contain inversion from $3.\mathfrak{A}_6$
and the action in $J_2$ has order only $2$, since the generators
of $L$ meet two classes there. Thus the summand gives a stable
equivalence by Rouquier~\cite[Theorem~2.8]{Rouq06}. Restriction takes $70$ to $8$ and induction takes $1$ to $90$ after projection. Both simples therefore correspond to simples under this stable equivalence, which is Morita by Linckelmann~\cite[Theorem~2.1(iii)]{hfLinck}.

For $5B$ write $K_0=\mathfrak{A}_5\times\mathfrak{A}_5$.
The subgroup $\mathfrak{A}_5\times C_3$ lies in $K_0$ and the
perfect factor is one factor, since a diagonal copy would have
trivial centraliser there. Thus $C_3$ is in the other.
In fact $K$ interchanges the factors. Otherwise an element in
$K-K_0$ normalising the complementary $5$-subgroup in the first factor
either centralises it after adjustment in that factor, or induces
an automorphism of order $4$ on it. The first is impossible
by $\Cent_G(D)=D\times\mathfrak{A}_5$, already attained in the
product, and the second by the pointwise line stabiliser of order
$2$ in $W$. On $K_0$ take the principal block of the first factor
tensored with $\rho$ on the second. Its conjugate is distinct,
so induction gives a Morita equivalence with its covering block.
The conjugate term projects to zero under restriction since its
first factor has defect $0$. On the indicated block the idempotent
of the trivial character of $C_3$ projects $\rho$ onto its
one-dimensional fixed space. Thus this line too gives the required Morita equivalence.
The additional projectives for the direct factors separate as in
Section~\ref{suzfive:central}. The two maximal pairs give the
same fusion system on $D$. Together with
the diagonal vertex and these local comparisons this verifies the
hypotheses of Rouquier~\cite[Theorem~2.8]{Rouq06}. Hence the indecomposable summand with vertex $\Delta D$
gives a stable equivalence of Morita type.

Four pairs of corresponding simple modules in increasing order of degree for $G$ are
\[
\begin{array}{c|rrrr}
 G&27300&44275&286650&1777325\\
 H&1&143&18953&11869 .
\end{array}
\]
Indeed the four source Brauer characters are the restrictions
to regular classes of $\chi_7,\chi_9,\chi_{12}-\chi_7,\chi_{24}-\chi_9$.
The first is the simple module obtained by induction already noted, and the last
three give simple modules by projected restriction.

The calculation also requires the inverse image of the simple $T$ of degree $1001$.
In $\Sigma$ the permutation character on the $1782$ cosets of
$G_2(4)$ is $1+\chi_4+\chi_5$, with $\chi_4$ of degree $780$
in block $2$ and $\chi_5$ reducing to the simple module of
degree $1001$ in the principal block. The trivial module
splits since the index is prime to $5$. This proves directly
that $T$ is a trivial source module with lift $\chi_5$ inflated
to $H$. Its two extensions to $H^+$ are still $5$-permutation
modules, since the Sylow $5$-subgroup is unchanged. Their lifts as
$5$-permutation lattices restrict to the lift of $T$ by uniqueness.
Their ordinary characters are the two extensions to $H^+$ of the
inflation of $\chi_5$ to $H$. Inducing to $G$ and projecting to
block $3$ gives the two characters
\[
            \chi_{44}+\chi_{48},\qquad
            \chi_{44}+\chi_{48}+\chi_{64}+\chi_{66}.
\]
On $5A,5B,5C$ the four characters have values
$(70,-20,0)$, $(20,30,0)$, $(70,30,0)$ and $(-160,-40,0)$.
The first induction is indecomposable since $\chi_{44}$ alone
cannot be the character of a $5$-permutation lattice, having negative value on $5B$.
The degree of $\chi_{44}+\chi_{48}$ has $5$-part $25$, so this
summand has vertex $D$. The second induction is projective since the
traces on elements of order $5$ all vanish, so a basis permuted
by a Sylow $5$-subgroup has trivial point stabilisers. Together they exhaust projected induction
of $T$ from $H$. A bimodule of smaller diagonal vertex cannot
give a summand of vertex $D$. The indecomposable bimodule summand with vertex $\Delta D$ takes $T$ to an indecomposable module by Linckelmann~\cite[Theorem~2.1(ii)]{hfLinck}. Its image of $T$ is therefore the first module.

This module is self-dual. Indeed $T$ is self-dual and the
bimodule giving restriction followed by projection has a unique indecomposable summand with vertex $\Delta D$. The factors of the inverse image
are $1777325,J,L,L$ with $J=9177575$, $L=22396825$.
Every simple in the block is self-dual by the reality of the
ordinary irreducible characters and the rank of the decomposition matrix. Thus its
head and socle are both $L$. Their cover and hull survive the
four deletions, giving the uniserial module $L/J/L$.

Here are details on determining the two basic algebras for the
last calculation. Use eleven Conway projectives, omitting $286650$,
and all twelve Suzuki projective modules. By inflation the
isomorphism for $Q=1$ of Section~\ref{spfive:suz} gives
the principal block algebra of $H^+$ from that of $H$ by
multiplication by its idempotent. The eleven
and twelve columns, respectively, are multiplicity-free,
with overlaps of size at most $2$. All the ordinary characters in these two blocks are rational-valued. Multiplicity $1$ in a projective character gives Schur index $1$ over the fraction field of the Witt ring.
Lift over the Witt ring $\mathcal{O}$ and set
$w_c=25\chi_c(1)/|G|$ on the Conway side and likewise for $H^+$
on the other side. These are units. On the set of ordinary constituents of
each projective the diagonal order is, by Lemma~\ref{lem:orderpair},
\[
 \mathcal{O}\mathbf{1}+
 \{5z\mid z\in\mathcal{O}^{\operatorname{supp}},\
                      \textstyle\sum_c w_c z_c\equiv0\bmod5\}.
\]

For columns with two common constituents set $\delta_{ij}=h$ in the congruence description
used in Section~\ref{suzfive:principal}. By the same lemma
$\delta_{ij}$ is $0$ or $1$.
Set $\delta_{ij}=0$ for columns with one common constituent. Write $v_{ij,c}$ for the
minimum valuation of the projection at the common coordinate $c$.
$v_{ij,c}+v_{ji,c}=2-\delta_{ij}$. Self-duality of the
projectives gives an adjoint between opposite Hom lattices.
On a given ordinary constituent the forms are scalar multiples
of one fixed form, so $v_{ij,c}-v_{ji,c}$ is a difference of
valuations attached to the vertices. Hence the sum of the $\delta$ on each triangle
on this constituent is even. Moreover $\delta_{JL}=1$, since
otherwise every product from $L$ through $J$ to $L$ is a sum
of vectors supported at one constituent each, of valuation at least $2$. Such vectors reduce
into the socle by the trace pairing with the radical, and the
socle annihilates the nonprojective module $L/J/L$ on which some
such product acts nontrivially.

For the eleven projective modules the equations on triangles have rank $15$ in $16$ unknowns. Together with $\delta_{JL}=1$ they force all the unknowns to be $1$. For the Suzuki group the rank is $18$ in $19$ unknowns. Either every entry is $1$ except the entry at $(1,41822)$, or all entries are $0$. In the latter case the centre would have dimension $34$, whereas its dimension is $16$. Indeed for split
pairs all diagonal radicals are central modulo $5$, since they
act by multiples of $5$ separately on each coordinate, and
all diagonal residues must agree by connectedness. The dimension
would be $1$ plus the sum of the twelve diagonal radical dimensions.
For the actual block it is the number of ordinary irreducible characters in the block.

On each constituent choose parities at the vertices $h_{i,c}\in\{0,1\}$
with $h_{i,c}+h_{j,c}\equiv\delta_{ij}\pmod2$.
Changing bases by powers of $5$ normalises $v_{ij,c}$ to
$(2-\delta_{ij}+h_{j,c}-h_{i,c})/2$ by the adjoint formula.
A change of coordinate units acts on the residue of the unit in the congruence for a pair with $\delta_{ij}=1$ by the signed incidence vector of the four positions
in its two rows and two columns. These vectors have ranks $16,18$
even modulo $2$, and the parities satisfy the triangle equations. Thus the corresponding torus
maps are surjective over $k$, and the residue of each such unit in one direction can be
taken to be $1$. The residue for the reverse direction on $c,d$ is then $-w_c/w_d$
by trace duality. This determines the multiplications by coordinate
products followed by expansion and reduction. In the corner with eight indecomposable projectives, the radical endomorphisms of $P_L$ whose images are supported at $J,L$ form a space of dimension $2$ containing the socle. The image of any element outside the
socle is the required module, since the cover and hull exhibit
it as one such image and adding a socle multiple does not change
this ideal. Indeed the image contains the simple socle of $P_L$,
and a generator of the socle is the image of an element in the radical.

To finish the comparison in Appendix~\ref{app:conwayfive}, let $T_i$ denote left mutation at the
projective module with index $i$. Use the same index after mutation. Apply
$T_{183224625},T_{204065775},\Omega^2$ on the Conway side.
The module just found becomes the simple at $204065775$, which
corresponds to $1001$. Restrict the projective covers of the first, second and fourth pairs in the table of four pairs to the algebras on eight vertices. Apply the same two mutations and $\Omega^2$ to these restrictions on the Conway side. Delete $204065775$ and $1001$ and write $M_0,M_1,M_2$ for the resulting pairs of modules in that order. Let $M_3$ be the pair of cosyzygies of the restrictions of the covers of $204065775$ and $1001$ to the algebras on seven vertices.
Use the following list of further pairs, on both sides, by taking
\[
 M_i=\Omega^t\operatorname{Cone}(\Omega^s M_a\to M_b).
 \qquad
 \begin{array}{r|rrrrrrr}
 i&9&11&14&16&43&45&51\\ \hline
 a&3&9&3&9&14&16&45\\
 b&0&3&11&2&1&43&9\\
 s&-1&1&-1&-1&-1&0&0\\
 t&0&-1&-1&0&2&2&-2
 \end{array}
\]
In each case the space of stable homomorphisms from $\Omega^s M_a$
to $M_b$ has dimension $1$. Thus taking a nonzero stable
homomorphism gives the same correspondence, independently of the scalar.
The operations and resulting correspondences between simple modules are as follows,
restricting to the remaining projectives each time a pair is found.
\[
\begin{array}{c|r|ll|r@{\quad}r}
\text{rank}&i&\text{Conway}&\text{Suzuki}&G&H\\\hline
7&51&&T_{363},\Omega&16320525&363\\
6&14&T_{37157350}&T_{41822},\Omega&183224625&85293\\
5&9&\Omega^{-2}&\Omega^{-2}&37157350&41822\\
4&45&T_{80179450}&\Omega^{-1}&3566125&116127\\
3&201&&\Omega&80179450&16785\\
2&101&&T_{3289},\Omega^{-1}&22396825&75582\\
1&3&&&J&3289
\end{array}
\]
The common shift at rank $5$ applies just to the chosen pair,
since the triangle equivalence commutes with the shift.
Here $M_{101}$ is obtained by restricting the projective covers
of $183224625$ and $85293$ after the deletion at rank $6$,
and $M_{201}=\operatorname{Cone}(M_{101}\to\Omega M_3)$ at
rank $3$, again using a one-dimensional space of stable homomorphisms.

To verify the operations, compute Hom spaces by linear equations and
divide out the maps extending across the injective hull. For a
cone take the cokernel after adjoining this hull to the target
and discard projectives. For a mutation take the endomorphism
algebra of the direct sum of the two-term complexes of projectives
in the homotopy category and apply derived Hom from their direct sum
to the modules, as in Section~\ref{ap:lifting:tilt}.
At every restriction the representatives without projective summands can be used. Indeed for
corresponding modules $X,Y$ and corresponding simple modules $S,T$,
the normalised functors take $S,T$ to one another as modules. Thus
adjunction gives $\dim\Hom(X,S)\geq\dim\Hom(Y,T)$ by writing
the image of $X$ as $Y$ plus projectives. Applying the inverse gives
equality, excluding a discarded projective at the deleted vertex.
For the covers of deleted simples, adjunction gives
$\dim\Hom(F(P_S),T')=\dim\Hom(P_S,S')=\delta_{S,S'}$
for every deleted pair $(S',T')$, where $F$ is the normalised
functor taking $S$ to $T$. Hence $F(P_S)$ is $P_T$ plus
projectives at the remaining vertices, which are still projective
on restriction. Thus the restricted covers too correspond
by the tensor identity of Section~\ref{suzfive:central}.
This verifies passage of the pairs as in Appendix~\ref{app:lifting}.
All the equations are over $\mathbb{F}_5$ in the bases chosen above.
At rank $1$ both modules in $M_3$ are simple, so the last equivalence is Morita.
Reversing the operations proves the desired lift. Inflate the principal Suzuki equivalence of Section~\ref{suzfive:principal} to $H$. Composing with this equivalence and the Morita equivalence between the normaliser blocks gives a two-sided tilting complex for $G[3]$ and its Brauer correspondent.

\subsubsection{Blocks of the Fischer groups and their covers at $p=5$}\label{spfi:sec}\label{gr:17.7.13}
This section gives the group and module calculations for Appendix~\ref{app:fischer}. For $\mathrm{Fi}_{23}[2]$ use the equivalence for $2.\mathrm{Fi}_{22}[39]$ without its equivariance. Write $P=C_5^2$,
$H=\Omega_8^+(2){:}\mathfrak{S}_3$. Use the numbering in the full tables of the GAP Character Table Library~\cite{CTblLib}
for the simple modules, except that the $T_i$ of $H$ are
numbered within the principal block.

\emph{Two restrictions.}
For each $m\mid6$ the inverse image of $H$ in
$m.\mathrm{Fi}_{22}$ is $C_m\times H$. For the splitting in the
triple and sixfold covers see Appendix~\ref{app:fischer}.
Use the subgroup tables and class fusions for these direct products. The coset
action of degree $61776$ has one fixed point at every element
of order $5$. Hence the subgroup is strongly $5$-embedded,
and contains the full Sylow normaliser. As in
Section~\ref{spfive:fi22}, restriction and induction give inverse
stable equivalences of Morita type. This remains true after
projection to corresponding blocks, without discarding projective
bimodule summands. Tensor with the inverse of the central
character extended trivially on $H$. The principal block of
$\mathrm{Fi}_{22}$ and the
blocks $39,39,107$ of $2.\mathrm{Fi}_{22}$, $3.\mathrm{Fi}_{22}$ and $6.\mathrm{Fi}_{22}$,
respectively, correspond to the principal block of $H$.
Indeed the nonprojective part of the restriction bimodule
of each block is supported on a single block of the subgroup,
as in Section~\ref{spfive:fi22}. Projecting the restrictions
of simples $1,60,60,191$, respectively, and removing the
central character gives the simples $T_1,T_3,T_1,T_4$.
None is projective.
By the inverse stable equivalence, restriction followed by this
projection takes modules in other blocks with the same central
character to projectives. Since restriction
before projection is a tensor functor, one may compute products
there and then take the required block and central character.
The equivalence for the normaliser for $H$ is that of
Section~\ref{spfive:trial}.

The second restriction is from $G=\mathrm{Fi}_{23}$ to
$H'=2.\mathrm{Fi}_{22}=\Cent_G(z)$ for a Fischer transposition
$z$ centralising $P$. Here $|G:H'|=31671$. For a line $Q\le P$
the centralisers are
\[
 \Cent_G(Q)=Q\times\mathfrak{S}_7,\qquad
 \Cent_{H'}(Q)=Q\times(\mathfrak{S}_5\times\langle z\rangle),
 \qquad \Cent_G(P)=P\times\langle z\rangle .
\]
For the first equality see Rouquier~\cite[Section~3.4.4]{Rou94}.
One can also use the maximal subgroup $\mathfrak{S}_{12}$,
listed as \texttt{A12.2} in~\cite{CTblLib}. There is a single
class of elements of order $5$ in $G$, with centraliser of
order $25200$. The centraliser of a $5$-cycle in this subgroup
already has this order.
A complement to $Q$ in $P$ acts as a $5$-cycle on the seven
letters and $z$ interchanges the two remaining letters. In particular
$\Norm_G(P)=\Norm_{H'}(P)$ since $z$ is the unique involution
in $\Cent_G(P)$. In either group the Brauer images at $P$
of the two blocks of full defect are the two idempotents
$e_\pm=(1\pm z)/2$ in $k\Cent_G(P)$. Indeed these images are
nonzero and orthogonal, and the principal block has augmentation
$1$. Thus $e_+,e_-$ give respectively the pairs of blocks
$(1,1)$ and $(2,39)$ of $G,H'$. The fusion systems agree since
$P$ is abelian and the normaliser fixes both idempotents.

This case also requires the whole projected bimodule.
Its Brauer quotient at $\Delta P$ is the regular bimodule of
$k\Cent_G(P)e_\pm$. At $\Delta Q$ the Brauer construction on $kG$ gives
$k\Cent_G(Q)$, with both projections given by the Brauer
images of the blocks. On each side the Brauer image at $Q$
of the chosen block is a single block idempotent. Indeed any
Brauer pair at $Q$ for this block is contained in a maximal
pair whose group is an abelian Sylow $5$-subgroup. This subgroup
is conjugate to $P$ in the centraliser of $Q$. The conjugation
fixes the block of that centraliser. There is just one maximal
pair at $P$ for the block, and it has a unique subpair at $Q$.
On $\mathfrak{S}_7$ the two
positive-defect blocks are principal and its sign twist. The
sign restricts nontrivially to $\langle z\rangle$. For each
choice the block on the five letters is principal.
Thus the bimodule at the line is the tensor product with
$kQ$ of projected restriction between the indicated symmetric
group blocks. Order the simple modules by dimension, $1,6,8,13$
in the source and $1,1,3,3$ in the target, with ties resolved
by the order in the Brauer table. For the two blocks, projection
after restriction gives the simple modules with indices
$(1,2,4,3)$ and $(2,1,3,4)$ in this target list, respectively.
For a $5$-regular $h\in\mathfrak{S}_5$ decompose the functions
$(\varphi(h)\pm\varphi(hz))/2$ in the Brauer table of
$\mathfrak{S}_5$ and take the constituents in the principal block. The Cartan matrices coincide
under these permutations. By adjunction induction takes the
projective covers back to the covers of the original simple modules. Nonsingularity
of the Cartan matrices then gives the inverse permutation on simples.
The adjunction maps are isomorphisms on simples, since they
correspond to identities, and hence on every module by exactness.
This proves the Morita equivalences at the lines.

Let $b,c$ be the two blocks and set $X=bkGc$.  There is exactly
one summand $X_0$ of vertex $\Delta P$, since $X(\Delta P)$ is
the regular bimodule of $k\Cent_G(P)e_\pm\simeq kP$. Moreover
$X_0(\Delta Q)\ne0$ at each line, by transitivity of the Brauer
construction.  The whole bimodule $X(\Delta Q)$ is indecomposable,
as it gives a Morita equivalence between blocks.  Thus all summands
of $X$ other than $X_0$ are projective bimodules, since their
vertices are conjugate into $\Delta P$.

For the source idempotents $i,j$ of $b,c$ at the chosen pairs,
$\Br_P(i)=\Br_P(j)$ is the chosen block idempotent in
$k[P\times\langle z\rangle]$, since its block algebra is local.
Multiplication
\[
 kGi\otimes_{kP}jkH'\longrightarrow X
\]
is surjective on Brauer quotients at $\Delta P$, since the fixed tensor $i\otimes j$ maps to the
identity of $k\Cent_G(P)e_\pm$ there. The surjection at
$\Delta P$ splits over the quotient normaliser by projectivity
of the Brauer quotient at a vertex. The correspondence for
trivial source modules therefore realises $X_0$ as a summand of
this tensor product. Lift the source idempotents to the fixed
algebras over $\mathcal{O}$, and then lift the idempotent defining
the summand in the lifted tensor product. Reduction on the fixed spaces
and endomorphism rings in question is surjective by the orbit
bases for permutation modules and passage to direct summands.
The Brauer quotients are unchanged. Equality of fusion and the
Morita equivalences at $P$ and its lines therefore make it possible to
apply Linckelmann~\cite[Theorem~A.1]{Linck09} to the lift of $X_0$.
Reducing the two bimodule isomorphisms gives the required
identities over $k$. Adding back projective bimodules preserves the stable
equivalence of Morita type.

\emph{Matrices and sections.}
Write $C,D_0$ for the source and target Cartan matrices and $R$ for
the matrix of the projected functor on the classes of simple modules before removing projective bimodule summands,
with row vectors. By adjunction on projective modules the reverse
functor has matrix $D_0^{-1}R^{\mathrm{t}} C$. The matrix of dimensions of the Hom spaces
between the images of simples is
\[
                     I+R D_0^{-1}R^{\mathrm{t}}-C^{-1}.
\]
In fact the composite is the identity plus projective
bimodules. Their multiplicities are the entries of the matrix
obtained by subtracting $I$ from the matrix of the composite
and multiplying on the right by $C^{-1}$.
Indeed on a simple the extra summands are projectives,
and maps from these projectives to a second simple count
the multiplicity of its projective cover. Now use adjunction.
The same formula applies to the normalised pair. Removing
projective bimodules subtracts $U D_0$ and $U^{\mathrm{t}} C$ from the
two matrices for one nonnegative integral matrix $U$. Corresponding
simples therefore determine the rows and columns of $U$ at
their indices. After deletion these corrections must be made
before taking classes modulo the lattice spanned by the rows
of the new Cartan matrix.

For deletion of corresponding simple modules and lifting
back to the original algebras use Appendix~\ref{app:lifting}.
In particular the projective covers of a deleted pair correspond
stably on restriction to the complementary idempotents, by
Proposition~\ref{ap:lifting:prop:cuts} and the argument following it.
For a module without projective summands all maps to or from
a simple represent distinct stable homomorphisms, since
a nonzero factorisation would split off a projective cover
or an injective hull. Hence a simple head quotient or socle
inclusion with multiplicity $1$ can be removed on the other
side using a generator of the one-dimensional space of stable
homomorphisms. For a kernel
adjoin a projective cover of the target to the source, and
for a cokernel adjoin the injective hull of the source to
the target. These give the corresponding triangles. In the
calculations with several distinct simple quotients or submodules
the component maps to or from their direct sum can be used
simultaneously. Suppose a module without projective summands contains just
one unknown simple factor, with multiplicity $1$, and that
for each indecomposable projective some multiplicity is
smaller than in that projective. Every subquotient satisfies this inequality as well. Until
only the unknown simple remains, some known simple occurs
in the head or socle. Otherwise the head and socle would both
be the unknown simple and the composite from
socle to head would be nonzero by multiplicity $1$. This
would split off the whole simple head, forcing length $1$. When the corresponding Hom space has dimension
greater than $1$, any nonzero map suffices for this argument,
since the remaining multiplicities are independent of the choice.
Distinguish direct summands by the Fitting decomposition
and isomorphism with known modules or by their distinct classes
modulo the classes of projectives after removing the indicated
projective bimodule summands.
Composition factors alone need not determine a module.

\emph{Multiplication in the three basic algebras.}
The algebras needed first are the principal blocks of $H$ and
$\mathrm{Fi}_{22}$ and block $2$ of $\mathrm{Fi}_{23}$. The following calculations
give the multiplication in each corner, including products
of maps through a common vertex.
The character tables give $16$ irreducible Brauer characters and $20$ rational ordinary irreducible characters in each block. The decomposition
numbers are $0$ or $1$, all ordinary degrees are prime to $5$,
and the simple modules are self-dual. Pairs
of distinct columns, and likewise pairs of distinct rows,
intersect in at most two positions. Work over the ring of Witt vectors $\mathcal{O}=W(k)$, with $k$ algebraically closed of characteristic $5$. Over its fraction field
all simple components are split. Indeed the characters are
rational and in each component some lifted primitive idempotent
has rank $1$ over an algebraic closure, by the decomposition
numbers. The symmetrising form given by the coefficient of the
identity restricts to the sum of the matrix traces with weights
$u_\chi/25$, where $u_\chi=25\chi(1)/|G|$ for the group in question.

By Lemma~\ref{lem:orderpair}, at a vertex belonging to $l$
ordinary components the endomorphism ring of the lifted
projective consists of the vectors $x\in\mathcal{O}^l$
with equal residues, say $z\bmod 5$ for $z\in\mathcal{O}$, and
$\sum_\chi u_\chi(x_\chi-z)/5\equiv0\bmod5$. The congruence
is independent of the lift since $\sum_\chi u_\chi\in25\mathcal{O}$,
where the sum is over the components at this vertex.

For distinct vertices $i,j$ let $L_{ij}$ be the lattice of
maps between the corresponding lifted projectives, from $i$
to $j$. In a common component $\chi$ let $a_{ij}^\chi,b_{ij}^\chi$
be the valuations of its projection and of its intersection
with that axis, respectively. By the same lemma
\[
 b_{ij}^\chi+a_{ji}^\chi=2,\qquad
        0\le b_{ij}^\chi-a_{ij}^\chi=\delta_{ij}\le1 .
\]
Here $\delta_{ij}=0$ for a single common constituent and the
two values agree for a double intersection. For distinct $i,j,h$ on $\chi$
the only common coordinate is $\chi$, since two ordinary
rows cannot share three columns. Thus the least valuation of
a product through $j$ minus $b_{ih}^\chi$ is
\[
  n_{ijh}=a_{ij}^\chi+a_{jh}^\chi+a_{hi}^\chi-2,\qquad
  n_{ijh}+n_{hji}=2-\delta_{ij}-\delta_{jh}-\delta_{hi}.
\]
Both numbers are nonnegative. Some product through $j$ from $i$
to $h$ is nonzero after reduction precisely when $n_{ijh}=0$,
since the lattice on the $\chi$-axis intersects $5L_{ih}$ in
$5$ times itself.
Contragredience fixes the three projectives up to isomorphism.
After reduction all composites from $i$ through $j$ to $h$
vanish if and only if all composites from $h$ through $j$ to $i$
vanish. Thus $n_{ijh},n_{hji}$
either both vanish or are both positive. Their sum is at most
$2$, so it is $0$ or $2$. This gives an even sum of the three
differences.

The required nonzero differences follow from the following
modules, in the same order of algebras, with slashes separating
radical layers from the head.
\[
       3/7/3,\qquad 3/(1+14)/3,\qquad 9/51/9 .
\]
These modules are obtained, respectively, by restricting the
$428$-dimensional simple module, inducing $T_3$ and inducing simple
module $68$ of block $39$ of $H'$, in each case followed by projection
onto the corresponding block. Their composition multiplicities exclude projective summands.
They are indecomposable by Linckelmann~\cite[Theorem~2.1(ii)]{hfLinck}, applied after removing projective bimodule summands, and self-dual
since restriction, induction and these block projections
commute with taking duals. A self-dual factor of multiplicity
$1$ cannot occur at either end of a self-dual indecomposable
module of length greater than $1$, since it would split off.
For the same reason a self-dual section with distinct self-dual
composition factors is semisimple. This proves the layers.
For each indicated middle constituent, a product from the head
through this constituent to the socle acts nontrivially. Indeed
the single copy there is generated from the head and is not
in the socle. If $\delta_{ij}=0$ for the two vertices, then all
these products would have every diagonal coordinate in $25\mathcal{O}$,
hence would lie in the socle after reduction. Indeed multiplication
by a radical endomorphism at $i$ gives coordinates in $125\mathcal{O}$.
For $i\ne j$, multiplication of a map from $i$ to $j$ by such
a product gives valuations at least $a_{ij}^\chi+2>b_{ij}^\chi$.
The socle annihilates every module without projective summands,
since an indecomposable projective has essential socle and is injective.
This proves $\delta_{3,7}=\delta_{3,14}=\delta_{9,51}=1$
in the respective algebras.

For each algebra take the $\delta_{ij}$ for pairs of columns with
two common constituents as unknowns. Impose
$\delta_{ij}+\delta_{jh}+\delta_{hi}=0$ over $\mathbb{F}_2$
for each triple on one component, with $\delta=0$ for pairs
with only one common constituent.
Before adjoining the equation fixing the nonzero value the matrices
for $H$ and $\mathrm{Fi}_{22}$ have sizes $38\times20,53\times23$,
respectively. The three ranks over $\mathbb{F}_2$ are $19,22,23$.
Adjoin the equation fixing the nonzero value just proved.
The first two numerical columns give the number of unknowns and
the resulting rank. For a second matrix take columns indexed by
the nonzero entries of the decomposition matrix and one row
for each unknown. On the four entries in the two columns and
two common rows write $1,-1,-1,1$ in row order, and $0$ elsewhere.
The last two columns give its rank over $\mathbb{Q}$ and its number
of columns. The same ranks are attained modulo $2$.
\[
\begin{array}{c|rr|rr}
 &\text{unknowns}&\text{rank over }\mathbb{F}_2
   &\text{rank over }\mathbb{Q}&\text{columns}\\\hline
 H&20&20&20&55\\
 \mathrm{Fi}_{22}&23&23&23&58\\
 \mathrm{Fi}_{23}[2]&24&24&24&59
\end{array}
\]
Setting all the unknowns equal to $1$ satisfies the equations
and hence gives the unique solution. This fixes the
$n_{ijh}$, so any two choices of the $a_{ij}^\chi$ differ on
each component by differences of integers attached to the vertices, removable by diagonal
conjugation by powers of $5$. For a pair with two common constituents
the scaled lattice is the inverse image modulo $5$ of a line of
nonzero slope. The perfect pairing determines the slope in the reverse
direction. Conjugating by diagonal matrices of units changes one
slope for each pair by a homomorphism of tori whose matrix of
exponents is the second matrix above, up to signs of rows.
It is onto on $k$-points by Smith normal form since $k$ is algebraically
closed. Lifting the units gives a single conjugation
carrying the lattices to those for the chosen slopes. To compute the multiplication, choose the first
vertex $r$ on each ordinary component and take $c_r=0$,
$c_i=\delta_{ri}$ for $i\ne r$. The triangle equations give
$\delta_{ij}=|c_i-c_j|$ for distinct vertices on the component.
Thus $a_{ij}^\chi=(2-\delta_{ij}+c_j-c_i)/2$ gives integral
exponents with the required cyclic sums. Scale the projections by
$5^{-a_{ij}^\chi}$. For one common constituent take $1$ in the
scaled coordinate. For $i<j$ with two common constituents use
$(1,1),(0,5)$ in increasing order of ordinary character indices, and for
the reverse direction replace $(1,1)$ by $(1,-u_\chi/u_\psi)$
for the two rows $\chi,\psi$, lifting the second coordinate
from its residue. For arrows take the first basis vectors
independent modulo the radical square. Use the diagonal
congruences above, multiply the basis elements coordinatewise
on the common components and reduce the resulting coefficients
modulo $5$. This gives the basic algebra with its numbered
idempotents. For $H$ and $\mathrm{Fi}_{22}$ the dimensions
are $183,206$, respectively.

\emph{Restriction from $\mathrm{Fi}_{22}$ and its covers.}
For the principal block of $\mathrm{Fi}_{22}$ start with
\[
        (1,1),(2,5),(4,2),(6,4),(27,15).
\]
The first four follow by restriction, the last by taking the
component in the principal block of $S_{62}\otimes S_{60}^*$ on the triple cover,
as in Appendix~\ref{app:fischer}. Indeed the product has constituents
$19,27,34$ with only $27$ in the principal block, and the restrictions
of $62,60$ give $T_{15},T_1$ after projection and removal of the
central character. The following argument details the reduction to the $9$ remaining
projectives. After deleting these pairs, the simple at $3$ on
the Fischer side has image $3/7/3$, and that at $3$ on the other
side has inverse image $3/14/3$. The socle
inclusion into $3/14/3$ corresponds to the head quotient
of $3/7/3$, up to a scalar, since each spans its Hom space in
the stable category. The cones therefore correspond, so $3/14$
corresponds to $(7/3)[1]$.
Indeed, the map from the uniserial module to the simple module has kernel $7/3$. On the other side the map from the simple module to the uniserial module has cokernel $3/14$. The Hom space between the projectives of either
pair is cyclic over the endomorphism rings of the two projectives. A generator
of the line defined by the congruence and its product with a
radical endomorphism span it modulo $5$. Indeed one may choose distinct residues after division by $5$ on the two components
and solve the congruence on a third. Use left and right mutations
of tilting complexes. On the left replace a projective by the
complex of its minimal left approximation in degrees $-1,0$,
and on the right use the dual construction.
The minimal left approximation at $14$ has target the sum of
the projectives at $3,31,54$, and the minimal right approximation
at $7$ has source the sum at $3,11,13$. In each case the
component at $3$ acts nontrivially on the corresponding module
of length $2$ by the cyclicity just proved. Thus the corresponding
Hom complex is acyclic. Hence $3/14$ and $(7/3)[1]$ are the new simples at $3$
after translating the second heart by $[1]$. Delete this pair.

The projected restriction at $14$ has layers $8/(2+3+13)/8$
by self-duality and the multiplicities in its row. After the first five
deletions it gives $W=8/(3+13)/8$, since the maps to and from
the middle factors $3,13$ survive. In the complex
$Q_{12}\to Q_8\to W$ take a generator over the endomorphism
ring of $Q_{12}$ and a projective cover. The composite vanishes
since $W$ has no $12$. By multiplication in the chosen bases
the kernel at $Q_{12}$ is $10/12$ and the homology at $Q_8$
is $7/3$. Write $I$ for the image of the first map and
$K$ for the kernel of the second. The shifted modules $(10/12)[1]$,
$I[1]$ and $W[1]$ belong to the new heart since the unshifted
modules omit $7$. Moreover $K[1]$ is an extension of $(7/3)[1]$ by $I[1]$, so it also belongs to the new heart. The shifted $Q_{12},Q_8$ are still projective there.
After deletion of $3$, the objects $K[1]$ and $I[1]$ are isomorphic
since $(7/3)[1]$ is the removed simple.
Thus the second syzygy of $W[1]$ after deletion has
representative $(10/12)[1]$. By the same cyclicity argument,
$10/12$ becomes the simple at $10$ under left mutation at $12$
through $8,10$, before accounting for the shift $[1]$.
Translate the resulting heart by a further $[2]$ to obtain
the pair $(14,10)$.

The following calculations use maps of modules
over these basic algebras. For a minimal left approximation take
generators of the maps to the other projectives modulo postcomposition
with radical morphisms among them. For a right approximation use
precomposition instead. Endomorphisms of the resulting complexes
are taken modulo homotopy. To evaluate an object on these projectives
one applies the Hom complexes and takes cohomology. To concentrate the
cohomology one may first take cones of evaluation maps from complexes
of projectives or use the dual construction.
This changes no stable class. See Appendix~\ref{app:lifting}
for the precise rule. For instance, at a fixed vertex the
columns of the radical images span the radical of a module.
A basis modulo this span gives the projective cover, and
linear relations among the images of the projective bases
give the kernel. The following list gives the successive changes of tilting
complexes. An index used again after mutation denotes the
replacement projective.
\begin{itemize}
\item Let $U$ be the inverse image of $T_6$ in the original
blocks. Its row, obtained by adjunction, has repeated
constituents $11,38$ and single constituents $2,6,20,45,49$.
No row of the Cartan matrix is bounded entrywise by this row.
Both repeated constituents must occur in the head and socle,
since the cover at $11$ has no factor $20$ and that at $38$
has no factor $2$. The middle is semisimple by self-duality.

At the first tilt $U$ has zero spaces at $14,3,31,54$.
The terms of the right approximation at $7$ miss $6$,
so the new simple at $6$ is $T_6[1]$. Deletion of $3$
preserves the syzygy of this simple since its cover remains
projective. At the next tilt $12,8,10$ again miss $6$.
The translation by $[2]$ on the triality side therefore
adds two syzygies to the image of $U$. To see that these shifts persist
after restriction, consider the first two injectives for $U$ on
the other side. The first is $P_{11}+P_{38}$ and has zero
space at $3$. Its quotient by $U$ has no socle at the new
$14$, since the first extension group from the new simple
$S_{14}[1]$ to $U$ is $\Hom(S_{14},U)=0$. These facts
persist after deletion of $3$, since modules with zero
space there are modules over the quotient by the ideal of
that idempotent. Thus both injectives survive deletion of $14$.

At nine vertices the restriction of $U$ is $\Omega^4S_{20}$.
Indeed, the successive covers, starting at $S_{20}$, have indices
\[
 20,\quad 38+54,\quad 26+45+49+52,\quad 11+38,\quad
 11+38,\quad 26+45+49+52,\quad 38+54,\quad 20 .
\]
The eighth kernel is $S_{20}$. Thus the fourth is self-dual
and has the indicated head and socle and middle $20+45+49$.
Here the layers determine the restriction. In both modules
the possible arrows from $38$ lead to $20,45,49$, and from
$11$ to $45,49$, with one reverse arrow in each case.
Modulo paths through vertices outside $\{11,20,38,45,49\}$, the three paths of length $2$
from $38$ to itself are nonzero multiples of one another, and the two
paths from $11$ to $38$ are proportional with nonzero ratio,
as are their reverses, by multiplication in the chosen bases.
The path $38,20,38$ acts nontrivially since $20$ has only
the neighbour $38$. Some path through $45$ or $49$ must also
act nontrivially between $11$ and $38$ by indecomposability.
For $U$ before restriction the additional factors $2,6$ in the
middle have only the neighbours $11,38$, respectively, in the
head. Thus the same argument applies before restriction and the
nonzero path remains after restriction.
Duality gives both directions. Choose bases first using the
arrows from $38$, then the path $38,45,38$, and finally
the two arrows at $11$ through $45$. The proportionalities
fix the remaining maps.

Write $F_9$ for the resulting equivalence. Then
$F_9(\Omega^4 S_{20})\simeq\Omega^3 T_6$ stably.
Hence $\Omega F_9(S_{20})\simeq T_6$, giving the next deletion.
\item The component of $S_2\otimes S_3$ in the principal block is $S_{11}$.
On the triality side $T_5\otimes T_3=T_6$ and the component in the principal
block of $T_5\otimes T_7$ is $T_{10}$. Thus after removing projective
summands the image at $11$ is $6/10/6$. The component in the principal block of
$S_6\otimes S_3$ has row $3+2(20)+38$ and corresponds to
the sign twist $6/9/6$, since $T_4$ is the sign twist of $T_5$.
The two Cartan matrices exclude projective summands on either side. Self-duality therefore
gives $20/(3+38)/20$ on the first side.
Remove the socle and then the head of $6/9/6$ using the
inverse at $6$ in the algebra with $11$ vertices. The same removals
from $6/10/6$ give the inverse at $10$. Each space of stable
homomorphisms has dimension $1$. Follow the inverse at $9$ through
the tilts at $14,7,12$, taking $1$, $2$ and $1$ cosyzygies before
deleting $3,14,20$, respectively. At rank $8$ three successive
left approximations at $31$ through $45$, then $38$, then
$38+52$ give the simple at $38$. The next pair is $(38,9)$.
\item In the algebra with $11$ vertices the restrictions of
$Q_4,Q_5$ have layers $9/(6+11+14)/9$ and $10/(6+12)/10$.
They correspond stably to the restrictions of $P_6,P_2$, respectively.
Removing the outer factors gives the inverses at $11,14$
and $12$ after separating the known summand at $6$. Here
the two summands at $11,14$ can be distinguished by their
classes modulo the classes of projectives. The hearts of $Q_{14},Q_{11}$
have layers $9/(11+16)/9$ and $(7+9)/(11+13+14)/(7+9)$.
For a projective cover with simple head $T$, its heart is the
kernel of the head map $\Omega^{-1}T\to T$. This map spans
its Hom space in the stable category. This gives $16,13$
after removal of the known constituents. The tilted simples
at $11,13$ for the right approximation at $7$ are the
nontrivial extensions $7/11,7/13$ shifted by $[1]$.
For the pair at $7$ the right tilt gives $T_7[-1]$ before the
translation by $[1]$, so the translated simple is $T_7$ itself.
At the next step the left tilt at $12$ gives the former simple
at $12$ shifted by $[1]$, hence by $[3]$ after the translation
by $[2]$. In following that pair through deletion of $14$ use
this same shift of its inverse image.

At rank $7$ the inverse at $14$ embeds in $P_{52}$ with
cokernel $S_{52}$. Translate the triality heart by $[1]$
and delete $(52,14)$. At rank $6$ the inverse at $16$ has
head $26$ and socle $31$. The left approximation at $31$
through $26+45+49$ gives $(26,16)$. At rank $5$ the inverses
at $7,12$ have rows $(1,1,1,1,0),(2,3,3,1,1)$ in order
$11,31,45,49,54$. Make the following successive left approximations
on this side,
\[
  45\to31,\qquad31\to11+45+54,\qquad11\to31+49 .
\]
The first inverse and the syzygy of the second give simple
modules at $49,54$. The pairs in order are
$(49,7),(54,12),(11,11),(31,13)$, with successive translations
$[-1],[1],[-1]$ of the triality heart before the last three.
Indeed at rank $3$ the inverse at $11$ has row $(4,3,2)$
and cosyzygy $S_{11}$, and at rank $2$ the inverse at $13$
has row $(3,2)$ and syzygy $S_{31}$.
\end{itemize}
The last projective has length $4$ with simple socle
and zero radical cube. After removing projective summands, the
image of the simple module has odd length by the stable
Grothendieck group. In a
nonsimple indecomposable nonprojective module for this algebra the radical square
acts by zero and the radical is the socle. If the head
and socle lengths are $s,t$, then the syzygy and cosyzygy have
lengths $4s-(s+t)$ and $4t-(s+t)$. One is strictly shorter
since $s+t$ is odd. Thus a shift gives the last simple.

For block $39$ of the double cover the following calculation gives
the list in Section~\ref{spfive:fi22}. By
Craven~\cite[Table~2 and Proposition~5.1]{Cra21}, the four
$5824$-dimensional simples are endotrivial with sources
$\Omega^{\pm5}k$ at $P$. Restricting to $H$, removing
the central character and applying the inverse power of $\Omega$
gives trivial source endotrivial modules on $H$ up to
projective summands. Indeed restriction
to $P$ does not change on removing the central character, and
projectivity is detected on $P$. Restriction from $\mathrm{Fi}_{22}$
to $H$ before block projection preserves tensor products and
gives a stable equivalence with inverse induction. It induces
a bijection on endotrivial classes restricting stably to $k$ on $P$,
since the restriction to $P$ of a module and of its image
under induction agree stably. By
Craven~\cite[Section~5.1.7]{Cra21} this group has order $2$ for
$\mathrm{Fi}_{22}$. The two one-dimensional $H$-modules
exhaust the possibilities.
Thus at
$63,64,65,66$ the corresponding linear characters are given by
$(R_i+e_j)D_0^{-1}$ being integral. This gives $2,1,1,2$,
respectively, since $(e_1-e_2)D_0^{-1}$ is nonintegral.
Distinct simples give distinct stable objects, and the outer
action interchanges the first pair by the sign twist, so
the exponents are $d,d,-d,-d$. Consider both choices.
The simple restrictions at $60,71$ and the rows at $67$ to
$70$ follow by decomposition. For $67$ to $70$ use
self-duality to determine the head and socle. At $9$ the endomorphism
ring modulo the span of the identity and the socle has dimension
$3$. The two paths through $4,13$, which do not occur in the
module, span a plane there. Thus the action of the radical
from head to socle is given by a unique nonzero functional
up to scaling. Each middle factor has multiplicity $1$,
so the two maps through it are determined up to a basis change.
The calculation at $10$ is the sign twist. At $1,2$ there is
only one arrow in each required direction.

At $72$ the row is $4(13)+2(16)+7+8+2(9)+2(10)$.
No row of the Cartan matrix is bounded entrywise by it. The formula
for the dimensions of Hom spaces gives an endomorphism ring of dimension
$6$ and no nonzero maps in either direction between this module
and the images at $60$ and $63$ to $71$. A head at $9$ or
$10$ would map onto the socle in the image at $69$ or $70$,
respectively. Duality excludes the same socle factors.
In the quotient by the ideal of the absent vertices the
projectives at $13,16$ have layers
\[
 13/(7+8+9+10)/(2(13)+16),\qquad 16/(9+10)/(13+16).
\]
The head and socle are both $2(13)+16$. Indeed the head
must contain $13$ to reach $7$. Without $16$ in the head,
both copies of $16$ would come from the socle of the cover,
contrary to self-duality. With one of each in the head
the kernel is a single $16$, leaving $3$ copies of $13$ in
the socle, again impossible. The middle is therefore
$7+8+2(9)+2(10)$. Take the head and socle bases in order
$13,13,16$. The paths from $13$ to itself through $7,8$ give matrices
$A,B$ of rank $1$. Through $9,10$ the products have rank $2$,
since the combined incoming maps are surjective onto the
respective middle spaces and the combined outgoing maps are
injective there. Multiplication modulo products through
the absent vertices gives
\[
 \begin{pmatrix}4A+2B&u\\v&t\end{pmatrix},\qquad
 \begin{pmatrix}2A+4B&u\\v&-t\end{pmatrix}.
\]
By duality the row spaces of $A,B$ coincide if and only if
their column spaces do, as each path through its specified
vertex reverses to a multiple of itself. In this case take
$A=E_{11}$ and $B=cE_{11}$. Then $u_2v_2\ne0$ since otherwise
one of the two head vectors at $13$ would be killed by every
product of length $2$, or their images would fail to span the socle at $13$.
Indeed the middle spaces inject into the sum of their images in the
socle and are generated from the head. Both $4+2c$ and $2+4c$
would vanish since both matrices have rank $2$. Thus take $A=E_{11}$ and $B=E_{22}$.
The determinants give $u_1v_1=t$, $u_2v_2=-t$.
The duality isomorphisms are now diagonal on the two
lines, so $u_i=0$ if and only if $v_i=0$. Vanishing of $t$
would force $u=v=0$, excluding $16$ from the radical square.
Rescale to $t=1$, $u=(1,1)^{\mathrm{t}}$, $v=(1,-1)$.
The factorisation through each middle space by a surjection
followed by an injection is unique up to change of basis there.

After deleting $(60,3),(71,6)$ the restrictions of the two
projective covers on the first side have rows
\[
   2(67)+2(68)+96,\qquad 2(72)+75+76 .
\]
Neither row dominates a row of the remaining Cartan matrix.
The corresponding modules on the triality side have layers
$(7+8)/(1+2+13)/(7+8)$ and
$(9+10)/(4+5+13+16)/(9+10)$.
The first of these modules has stable endomorphism ring $k$,
and the Hom spaces in the stable category from it to the images of $67,68$
both have dimension $1$. Thus the corresponding module on the
first side is indecomposable. Its two quotients at $67,68$ do
not split, so both socle copies lie in the kernel of the map
to their direct sum. The spaces of stable homomorphisms from the two images
to the corresponding kernel also have dimension $1$. Removing
both socle factors gives the image at $96$. For the second row the endomorphism space modulo projective
factorisations and the two successive spaces of stable
homomorphisms used to remove $72$ have dimension $1$,
by the same calculation on the
triality side. Thus the second module on the first side is
indecomposable. Using $72$ at
both ends of the second row gives the direct sum at $75,76$
by self-duality and multiplicity $1$. After correcting for
projectives at the deleted indices, the classes modulo the
rows of the remaining Cartan matrix distinguish the summands.

At rank $6$ the restricted covers at $69,70$ have rows
$2(72)+75+92$ and $2(72)+76+93$. Neither dominates a row of
the remaining Cartan matrix. For the corresponding modules on
the triality side, take the covers at $1,2$ when these vertices
are deleted, restrict them, take two cosyzygies and then
restrict again on deleting $9,10$, discarding projective
summands at each step. The stable endomorphism
rings and the successive spaces of stable homomorphisms for removing $72$
all have dimension $1$. Removing $72$ at both
ends gives self-dual sections again. Separate the known
summands at $75,76$ to obtain $92,93$. In the order
$75,76,92,93,96$ the five images after the two final
simultaneous mutations at $4,5$ have rows
\[
 (0,2,1,0,0),\ (2,0,0,1,0),\ (0,1,1,0,1),\
 (1,0,0,1,1),\ (0,0,1,1,2)
\]
on $4,5,14,15,16$. The common cosyzygy gives the simples
$5,4,14,15,16$ as in Section~\ref{spfive:fi22}.

For the triple cover and its conjugate block use the full
calculation of Appendix~\ref{app:fischer}. For block $107$ of
$6.\mathrm{Fi}_{22}$ the rows of the initial six pairs are
\[
   (191,193,199,201,207,233)\longmapsto(4,5,1,2,3,16).
\]
Restriction gives the first two pairs and induction the
next three. For the last use $60\otimes62$ from the double
and triple covers. The images at $209,211$ are the hearts of the
projectives at $1,2$. For $217,219,221,223$ the respective
layers are $11/9/14$, $12/10/15$, $15/10/12$, $14/9/11$.
The modules at
$225,227$ have layers $6/9/6$ and $6/10/6$.
There is a simultaneous choice of indices, interchanging
$217,223$ and $219,221$ and also $229,231$. Both choices
give the same calculation with the source indices permuted.
For removal of projective summands and the two remaining
modules use Appendix~\ref{app:fischer} and the products
at $13$. The following operations are on the triality side.
The power of $\Omega$ precedes the successive left mutations
in the third column. Delete the indicated simple pairs after
each row except the last.
\[
\begin{array}{c|r|l|l}
 \text{rank}&\text{power}&\text{mutations}&\text{pairs}\\ \hline
10&0&14,9&(217,11),(223,9)\\
8&0&15,10&(219,12),(221,10)\\
6&2&& (229,6)\\
5&1&& (209,15),(211,14)\\
3&-1&13&(225,8),(227,7)\\
1&-1&& (231,13)
\end{array}
\]
The targets of the five left approximations have indices
$9,11+14,10,12+15,7+8$.
The last representative has length $5$ with simple socle
and injective hull of length $6$. A cosyzygy gives the last simple module. Conjugation gives block $108$.

\emph{The two blocks of $\mathrm{Fi}_{23}$.}
Use restriction
for the principal block and induction for the second block.
In the respective directions the first lists are
\[
 \begin{array}{rcl}
 (1,3,4,5,20,66)&\longmapsto&(1,2,6,4,11,27),\\
 (60,67,71,92,70)&\longmapsto&(2,6,7,32,55).
 \end{array}
\]
These are simple images under the functor or its adjoint after removal of projective summands. In particular the principal pair at $66$
is read in the induction direction. In the second row use
restriction at $32$ giving $92$, and induction at $70$ giving $55$. For $10,26,35$ and for
$68,69,72$, respectively, the repeated simple indices $j$ are
$3,20,38$ and $9,73,63$, in the indicated order.
Each occurs twice and all other factors occur once. The
constituents are self-dual. The multiplicities exclude projective
summands. By indecomposability and self-duality the head and socle are both $j$. To find
the image take
an endomorphism of the projective at $j$, using the cover and
hull. The subspace acting as zero at the vertices outside the
support has dimension $2$ in each of the six calculations. It
includes the composite $s$ of the projection onto the head with
the inclusion of the socle. If $v$ gives the desired image,
then $s$ factors through the surjection onto $\operatorname{im}v$
by projectivity, since this image contains the socle.
Thus $s=vh$ in the usual composition of endomorphisms, with
$h$ radical since $v$ has image of length greater than $1$.
Hence $v+cs=v(1+ch)$ gives the same
image. This proves uniqueness. The dual pairs $28,29$,
respectively $63,66$ and $64,65$, have one-dimensional
spaces at the vertices of the following paths with arrows in both directions
\[
        (26,38,52),\qquad(8,12,27),\qquad(40,37,59).
\]
For each edge exactly one of the two arrows acts nontrivially by indecomposability
and nilpotence. If both arrows pointed inwards or both pointed
outwards, the two simple modules at the ends would give at least
two independent maps in one direction between the dual modules.
But the spaces of homomorphisms between the two modules of each pair all have dimension
$1$. Thus the two modules are uniserial with factors in opposite orders.

In the principal calculation at $30$ the inverse image at $14$
has head and socle $30$ by self-duality. Thus the image at $30$
has $14$ at each end, once. The projective at $14$ contains a
single $20$ whereas two are required, so $20$ is the other
constituent of the head and socle. The middle consists of
$3,31,54$. All arrows on this support join a middle vertex
to an end vertex. Every such edge has one arrow each way
except that $31$ and $20$ are not adjacent. On the end
coordinates in order $14,20$ the products through $3,31,54$
give the matrices of rank $1$
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix},\quad
 -aE_{11},\quad
 \begin{pmatrix}e&3b\\c&d\end{pmatrix}.
\]
Indeed take the functionals on the three paths annihilating
relations modulo the radical cube and products through the
absent vertices. In order $(14,14),(14,20),(20,14),(20,20)$
Gaussian elimination gives the following bases
\[
 \{(1,4,0),(0,0,1)\},\quad\{(1,0,3)\},\quad
 \{(1,0,1)\},\quad\{(1,0,1)\}.
\]
The path of length $2$ through $31$ gives $a\ne0$. If $d=0$, then $bc=0$,
and all products either out of the top or into the socle
at $20$ vanish. This contradicts the indicated layers since
there are no arrows between the end vertices. Thus $bc=ad\ne0$
and $e=3a$. Scaling the lines makes the first matrix all
ones, determining the module.

Consider the following rows after restriction to the complementary
idempotents. For each deleted vertex use the restriction of the
corresponding projective cover on the other side to compute the triangles.
\[
\begin{array}{c|l}
 \text{principal}&
 P_{20}:2(35)+45,\quad P_3:35+2(45)+48,\quad
 P_{66}:2(45)+48+50\\
 &\text{inverse at }14:10+2(30)+46\\ \hline
 \text{second}&P_{60}:2(68)+96,\quad P_{71}:2(72)+75+76\\
 &P_{70}:2(64)+2(65)+2(68)+69+2(72)+76+93 .
\end{array}
\]
In each row with a unique repeated simple $S$, the multiplicities exclude
projective summands, and the spaces of stable homomorphisms in both
directions between the module and $S$ have dimension $1$, computed on the other
side. Hence $S$ occurs once in the head and once in the socle.
The inclusion followed by the quotient is zero. Otherwise
$S$ would split off, leaving a self-dual multiplicity-free
complement containing $S$, hence a second copy in the head.
The kernel of the quotient modulo this socle copy is therefore
self-dual, since the two maps are dual up to a scalar.
In the principal case remove $35$ at both ends of the
first row to obtain $45$. In $P_3$ remove $45$ at both ends
and separate $35$ to obtain $48$. Now $P_{66}$ determines
$50$ in the same way, and removal of $30$ at both ends of
the inverse image at $14$ followed by separation of $10$
gives $46$. The middle sections split by self-duality and
multiplicity $1$. In the second case the self-dual middle sections of
$P_{60},P_{71}$ give $96$ and $75+76$. The corrected
classes modulo the rows of the remaining Cartan matrix distinguish $75,76$.
In $P_{70}$ take the successive head quotients and socle
inclusions at the following indices, using $h,s$ as subscripts
for the head and socle, respectively,
\[
 64_h,65_s,68_h,65_h,68_s,64_s,72_h,69_h,72_s,76_h .
\]
This leaves $93$.

For the indicated orientations take $28,63,64$ to the
uniserial modules with the paths above read from head to
socle. For the reverse orientations interchange $28,29$,
$63,66$ or $64,65$, respectively, also in the list of
removals. The following two tables give the successive
operations on the target for each block. The shift $[r]$
precedes the listed left mutations, taken from left to right.
Delete each new pair before the next row.
\[
\begin{array}{c|r|l|l}
 \text{rank}&r&\text{mutations}&\text{principal block}\\\hline
10&0&52,38&(28,26)\\
9&-1&& (29,49)\\
8&0&20,52,20,38,45,20&(35,54)\\
7&0&3,20,52&(26,14)\\
6&0&20&(10,52)\\
5&-1&3&(45,20),(48,3)\\
3&0&38&(50,31)\\
2&1&38&(30,45)\\
1&-1&& (46,38)
\end{array}
\]
\[
\begin{array}{c|r|l|l}
 \text{rank}&r&\text{mutations}&\text{second block}\\\hline
11&0&27,12&(63,8)\\
10&0&59,37&(64,40),(65,37)\\
8&1&51&(68,9)\\
7&1&59,63,73,27,12&(96,51)\\
6&1&12&(93,59)\\
5&0&12&(72,63)\\
4&1&& (76,41)\\
3&0&27&(69,12)\\
2&1&& (66,27),(75,73)
\end{array}
\]
In the first calculation the last simple has image of
length $2$ before the shift in the local algebra of length
$3$. In the second both images in the last row are simple.
Thus the reductions lift for the
specified functors. Since $\Norm_G(P)=\Norm_{H'}(P)$,
the equivalences for the principal block and the block of the double cover give the required
Brauer correspondents, with trivial and faithful character
on $\langle z\rangle$, respectively.

\emph{The simple Fischer group of largest order.}
Let $G=\mathrm{Fi}_{24}'$ and $H'=\mathrm{Fi}_{23}$.
The normalisers in $G,H'$ have the same image $E$ on $P$.
Indeed the centralisers of a line $Q$ are $Q\times\mathfrak{A}_9$ and
$Q\times\mathfrak{S}_7$ by Section~\ref{spfive:fi24} and the calculation
for $\mathrm{Fi}_{23}$ above. See also Rouquier~\cite[Section~3.4.4]{Rou94}.
On restriction to $\mathfrak{A}_7$, the action on the nine
letters has one orbit of length $7$ and two fixed points,
by the indices of subgroups of $\mathfrak{A}_7$. Thus
$\mathfrak{S}_7$ uses the seven letters and interchanges
the remaining two for odd permutations. A complementary
$5$-cycle gives
$\Cent_G(P)=P\times\mathfrak{A}_4$ and
$\Cent_{H'}(P)=P\times C_2$. Each group has just one class
of elements of order $5$. Counting pairs of such an element
and a Sylow $5$-subgroup containing it gives the normaliser orders
$24\cdot5\cdot240$ and $24\cdot5\cdot40$, respectively.
Here $240,40$ are the orders of the normalisers of a
$5$-cycle subgroup on the nine and seven letters.
Both actions thus have order $96$. The factor $\mathfrak{A}_4$
is characteristic in $\Cent_G(P)$, so by Schur--Zassenhaus
$\Norm_G(P)/\mathfrak{A}_4\simeq P\rtimes E$ with this action.
The block of $\Cent_G(P)$ in the maximal pair for block $3$
corresponds to the character $\rho$ of degree $3$ of
$\mathfrak{A}_4$. In fact
$\sum_\chi\chi(1)^2/|G|$ over the ordinary characters of block $3$,
the coefficient of $1$ in the block idempotent, reduces to
$2$. The Brauer map preserves this coefficient. The character of degree $3$
contributes $9/12$ and an orbit of linear characters
would contribute $1/12$ or $2/12$, since the trivial character
is fixed. Only $9/12$ reduces to $2$. The representation
$\rho$ extends to the normaliser via its conjugation action on
$\mathfrak{A}_4$, using the augmentation representation of
$\operatorname{Aut}(\mathfrak{A}_4)\simeq\mathfrak{S}_4$ on
four letters. Write $\widetilde\rho$ for this extension.
Send $g$ in the group basis to
$\widetilde\rho(g)\otimes\overline g$. The resulting map from the $\rho$-component to $\operatorname{Mat}_3(k)\otimes k[P\rtimes E]$ is an isomorphism by surjectivity on every coset and equality of dimensions.
The principal component gives $k[P\rtimes E]$ itself.
In $H'$ the normaliser of $P$ is contained in
$2.\mathrm{Fi}_{22}$ and hence in $C_2\times H$ by the two restrictions above.
It therefore splits as $C_2\times\Norm_H(P)$, with
$\Norm_H(P)\simeq P\rtimes E$. Thus the two components for
$\rho$ and the trivial character are Morita equivalent to the
blocks of $\Norm_{H'}(P)$ for the nontrivial and trivial characters
of $C_2$, respectively.

Compute the decomposition numbers for these two blocks independently.
Use products of each ordinary character of $3.G$ of defect $0$
with all ordinary irreducibles of $3.G$, projecting to the required
block. For induction take all the subgroup tables with a
fusion to $3.G$ in the GAP Character Table Library~\cite{CTblLib}. When
there is a Brauer table, induce each simple module and its
projective cover. Otherwise use the ordinary irreducibles,
taking those of defect $0$ also as projective characters.
The characters under consideration in blocks $1$ and $3$ of
$3.G$ are inflated from $G$. For the three additional subgroups
$\Omega^-_{10}(2)$, $2.\mathrm{Fi}_{22}.2$ and $\mathrm{He}.2$
use the fusions directly into $G$. Thus these three calculations
do not depend on the choice of classes above them.
Represent Brauer characters by integral linear combinations of
ordinary characters on the $5$-regular elements. Compute induction
of a simple module by inducing such a virtual character and
restricting to the $5$-regular elements. For a projective cover,
decompose the restrictions of the ordinary characters on the
$5$-regular classes of the subgroup and use Brauer reciprocity.
Thus all the modules and projectives used for inequalities
are genuine. In each block number the $20$ ordinary irreducible characters
in increasing table order. Sort the distinct projected
projective rows lexicographically, including the zero row.
There are $3710$ rows for block $1$ and $3712$ for block $3$.

Take the following sixteen rows for $Y$ and sixteen projective
rows for $X$, with indices starting at $1$. In $Y$ the
indices denote ordinary characters restricted to $5$-regular classes.
\[
\begin{array}{c|l}
 1&Y\colon 2,1,8,5,4,3,6,13,10,7,11,16,19,9,12,15\\
  &X\colon 5,3,99,28,2,456,296,7,6,4,3660,10,32,459,8,652\\
 3&Y\colon 7,3,1,6,2,17,5,4,14,*,19,18,13,11,8,9\\
  &X\colon 28,73,29,49,2,85,50,122,308,5,696,697,95,68,184,837
\end{array}
\]
Here $*$ is $2[2]-[4]+[5]-[9]+[10]$, where brackets
denote ordinary characters restricted to $5$-regular elements. It is among the induced
Brauer characters. The matrix $W=YX^{\mathrm{t}}$ is nonsingular.
This gives the full rank since
blocks $1$ and $3$ each have $20$ ordinary characters and the
matrix of their values on the singular classes has rank $4$ in
each case. Write $p$ for the column of an indecomposable
projective character and $s$ for a row representing the Brauer
character of its simple head in the same way. Set $u=Yp$, $v=sX^{\mathrm{t}}$. Then
\[
  uv\le W,\quad vW^{-1}u=1,\quad
  p=X^{\mathrm{t}}W^{-1}u,\quad s=vW^{-1}Y.
\]
The last equality holds on $5$-regular elements.
The outer products sum to $W$ and distinct pairs satisfy
$v_i W^{-1}u_j=0$. Both vectors are nonzero, so one can
bound $u$ entrywise by successive columns of $W$ and then $v$ subject
to the entrywise bound. Require nonnegative integral
coefficients of $p$ and nonnegative integral pairings with
all the indicated modules and projectives. Among the outer products satisfying these conditions subtract one meeting a chosen nonzero entry and
repeat, discarding nonorthogonal choices. Ordering those
products meeting the chosen entry avoids repetitions. This
gives the following counts, counting each unordered
set of projective columns once.
\[
\begin{array}{c|rrr}
 \text{block}&|\det W|&\text{pairs before summation}&
                 \text{complete possibilities}\\\hline
 1&2&1303&30\\
 3&1&279&1
\end{array}
\]
Thus the enumeration for these two blocks is independent of the faithful blocks.

For the principal block the projected restriction to $H'$
is a stable equivalence of Morita type by
\cite[Theorem~A.1]{Linck09}. At a line the projected images from
$\mathfrak{A}_9$ to $\mathfrak{S}_7$ have degrees
$1,6,13,8$ for the simples of degrees $1,56,83,133$,
with equal Cartan matrices under this permutation. For this
restriction and the one from $\mathfrak{A}_9[2]$ below,
determine the cycle type on nine letters by adding two fixed
points for an even permutation and one transposition for an
odd permutation. The character values used here agree on
any two classes of the same cycle type. At $P$ both subpairs
are principal. The block idempotents in the centralisers
are the averages over $\mathfrak{A}_4$ and its subgroup $C_2$,
respectively. Their product is the average over $\mathfrak{A}_4$.
Both block algebras are copies of $kP$. As in the comparison of
$\mathrm{Fi}_{23}$ with $2.\mathrm{Fi}_{22}$ above, multiplication
on the tensor product defined using source idempotents therefore
maps the Brauer quotient at $\Delta P$ onto the regular bimodule
of $kP$. At a line only principal subpairs occur. The summand
with vertex $\Delta P$ thus gives the Morita equivalence there,
and all other summands are projective.
Compose with the equivalence for the principal block of $H'$.
First consider the successive images
\[
 (1,8,9,10,26-8)\longmapsto(1,3,5,4,20)
                       \longmapsto(1,2,4,6,11),
\]
where the first entries now denote ordinary characters of $G$
in full table order, restricted to $5$-regular classes.
The first four are simple in all thirty possibilities, and
the images follow by restriction and block projection.
For the fifth extend to the principal block of
$G.2$. Restricting the ordinary irreducibles shows that there
are two covering blocks, interchanged by tensoring with
sign. The block algebra of $G$ is the fixed algebra of
this interchange in their direct product. Thus projection
onto the principal factor is an isomorphism, compatible
with duality since this factor is self-dual. A Fischer
transposition centralising $H'$ now splits the bimodule into
its two eigenspaces. The $(-1)$-eigenspace is projective as a
bimodule, since the $1$-eigenspace takes the trivial simple to
itself and there is only one nonprojective indecomposable
bimodule summand. Indeed the stable bimodule endomorphism ring
is that of the identity by composition with an inverse and
is a quotient of the local block centre. The ordinary characters
$8,26$ have extensions numbered $16,49$ in the principal
block. Restrict these to $\langle t\rangle\times H'$ for the
transposition $t$, averaging the values at $h,th$ to obtain
the positive part. After principal projection and reduction
the two classes are $T_3$ and $T_3+T_{20}$, where $T_i$ denotes simple module $i$ of $H'$. If $26$ were
simple, then its positive eigenspace would split by
self-duality, giving two nonprojective summands in the
stable image of a simple module. This rules out twelve
possibilities. In every other case $26-8$ is simple.

In all eighteen cases the eleven remaining projective
columns form the same unordered set of ordinary character
vectors. The indices for the corresponding pairs of
simple and projective characters need not be the same.
The eleven columns, taken in increasing order of the
degrees of the corresponding simples in each case, give the
same array on fifteen ordinary components with forty
incidences. All the ordinary characters in the principal
block are rational. Thus the simple modules are self-dual.
For this array the equations over
$\mathbb{F}_2$ have rank $14$ on $15$ variables.
The zero solution is impossible since the inverse image of
$T_{10}$ under the functor given by the positive eigenspace,
after deleting the five pairs, has layers $1/3/1$.
Indeed the reverse row before deletion is
$[9]+2([27]-[9])+([9]-[27]+[45])$, with brackets denoting
restrictions to $5$-regular elements. In all eighteen cases
the three terms are simples with multiplicities $1,2,1$,
and no projective column of the Cartan matrix is bounded
entrywise by this vector. The same argument by self-duality
gives the two ends, which survive deletion of $[9]$.
Some product through $3$ acts nontrivially, whereas if
$\delta_{1,3}=0$ all such products lie in the socle.
The matrix of exponents for diagonal conjugation has a minor
of order $15$ and determinant $-1$. Thus the multiplication in
the algebra for $G$, of dimension $126$, is determined. The lower
one of dimension $128$ is the corresponding corner of
$\mathrm{Fi}_{22}$.

For the modules coming from the two deleted projectives at
$5,20$ of $H'$, include temporarily the upper columns
of $[9]$ and $[26]-[8]$. Their ordinary constituents have indices
$\{9,27,76,95\}$ and $\{26,68,84\}$, respectively, in every
one of the eighteen cases. The enlarged array has seventeen
nonzero rows and $47$ incidences, all with multiplicity
$1$. Two columns share at most two rows, and three share at
most one. The eighteen pairs of columns with two common constituents give equations on triangles of rank $17$ over $\mathbb{F}_2$, with the constant solution $1$.
Including the equation for the path from the head to the socle on $1/3/1$
raises the rank to $18$. The eighteen alternating incidence
rows have rank $18$ even modulo $2$. Thus the preceding
argument determines the enlarged basic algebra of dimension
$155$ and the two projectives restricted to the eleven vertices.
These counts can be checked by adjoining the two indicated
sets of indices to the eleven columns,
forming the equation over $\mathbb{F}_2$ for each triple with a common constituent and the alternating row on four positions
for each pair with two common constituents.

For the $1$-eigenspace let $R$ denote the restriction matrix
before deleting the five pairs. By adjunction the reverse matrix is
$D_0^{-1}R^{\mathrm{t}}C$, with $D_0,C$ the Cartan matrices of the blocks of
$H',G$, respectively. In each of the eighteen cases the five
pairs give unit rows in both matrices, so no correction at these
indices is needed. The resulting restricted
rows at $10,30$ are $2e_1+e_3$ and $e_1+2e_9+e_{11}$ in all
eighteen cases. Both rows exclude projective summands.
For the pair at $5$, the restricted
$H'$-projective has row $10+2(30)+48$, again excluding any projective summand. The corresponding module has stable endomorphism dimension $1$. Hence this self-dual module
is indecomposable, with head and socle $30$ and semisimple
middle $10+48$. Indeed the three simples are self-dual. Each
head factor must occur again in the socle, which is contained
in the radical. Only $30$ occurs twice. The self-dual middle
section with two distinct simple constituents must split.

Use the modules corresponding on both sides to
$10,30,48$ of $H'$ and to the restricted projective at $20$.
For $10,30$ the upper representatives are $1/3/1$ and
$9/(1+11)/9$. Indeed the spaces of endomorphisms of the
respective projective covers vanishing outside the support
both have dimension $2$. The argument using the projection onto
the head and the inclusion of the socle for $\mathrm{Fi}_{23}$
above thus determines each image. For $48$
remove the two end copies of $30$
and the summand $10$ in the middle of the restricted projective
at $5$. On the lower side the images of $10,30,35$ are
obtained by restriction to the eleven vertices from the
modules determined above. It remains to delete
the pair $66,27$, so the image of $66$ is still simple. The restricted projective at $20$
of $H'$ has layers $35/45/35$ and corresponds to the
restriction of the cover at $11$. This determines $45$.
Now remove $45$ at the ends of the restricted projective at
$3$. Each space of stable homomorphisms has dimension $1$. The quotient
map kills the socle copy, since otherwise the self-dual
complement would be multiplicity-free and split off another
$45$. The self-dual middle has constituents $35,48,66$,
each once. Removing the known summands gives $48$.
For each deleted pair $X$ write $cX$ for the pair obtained by
restricting its projective covers to the remaining idempotents.
The first six pairs
are obtained from
$10,30,c10,c^2 10,48,c30$, in that order. Their new
indices are
\[
 (4,45),(3,38),(1,52),(11,26),(7,3),(6,31).
\]
The operations producing these pairs are as follows. In the next
table $[r]$ denotes translation of the module by $r$ and
$L_I,R_I$ denote simultaneous left and right mutation of the
projectives with indices in $I$ through the complementary
projectives. Read each row from left to right and keep the
indices of replacement projectives. A blank means that the
algebra on that side is unchanged.
\[
\begin{array}{c|l|l}
 \text{rank}&\text{upper}&\text{lower}\\\hline
 11&[-4]L_8&[-5]L_{49}L_{38}\\
 10&[3]L_1&[1]L_{49}\\
 9&[1]&[7]\\
 8&[-5]L_6&L_{49}\\
 7&[1]L_{\{2,5\}}&
 R_{49}[-1]R_{\{3,14,31,49\}}L_{\{3,20,49\}}\\
 &&[1]R_{\{14,20,27,31,49,54\}}\\
 6&[-1]R_{\{5,9\}}&R_{\{14,27,49,54\}}L_{27}[-2]R_{\{20,27,49,54\}}\\
 &&[-1]R_{\{20,27,49\}}[-1]R_{\{27,49,54\}}
\end{array}
\]
At rank $5$ apply $R_{\{2,8,9\}}R_{\{2,9\}}$ on the upper
side and $L_{\{27,49,54\}}R_{\{20,27,49\}}R_{14}L_{49}$
on the lower side. Both algebras now have dimension $45$.
Take the cone of a nonzero stable homomorphism from the restricted
projective at $20$ translated by $[1]$ to $c^2 30$.
The Hom space in the stable category has dimension $1$ on both sides.
The two cones have representatives without projective summands
with rows $(2,3,0,5,3)$ and
$(0,0,5,3,3)$ in increasing order of the indices. Applying
$[-1]L_{\{8,9\}}[1]L_{\{5,9\}}$ and
$R_{\{14,49,54\}}[-1]R_{\{14,49,54\}}[-1]R_{\{49,54\}}$
respectively gives $(10,27)$.

At rank $4$ the two summands of $c^3 10$ have upper rows
$(0,0,0,1),(2,3,1,3)$ in order $2,5,8,9$. The lower
summands are the simples $49,54$. Only $49$ agrees with
the class of the first summand modulo the classes of projectives.
To compute these classes through the mutations, let $T,U$ have
as rows the classes of the new projectives in terms of the old
ones on the upper and lower sides, respectively. By the Euler
pairing the matrix $R$ on simple classes becomes
$(T^{\mathrm{t}})^{-1}RU^{\mathrm{t}}$. At a deletion use the
corrections described above, allowing integral coefficients of
either sign. Indeed two matrices inducing the same map on the
stable Grothendieck groups differ by $XD_0$ for an integral
matrix $X$, where $D_0$ is
the current lower Cartan matrix. Their adjoints differ by
$X^{\mathrm{t}}C$ for the upper Cartan matrix $C$. Correcting
the rows for the corresponding simple modules in both directions therefore removes just
the ambiguity in the rows and columns of $X$ at those indices.
The remaining difference is still a combination of projective
rows after deletion. Delete $(9,49)$.
Translation by $[1]$ on the upper side gives $(5,54)$.
At rank $2$ the rows of $c^2 30$ are $(3,2)$ and $(4,7)$.
Translations by $[1]$ and $[4]$, respectively, give $(2,20)$.
The determinants from rank $7$ down are
$168,104,64,32,12,4,2$ and the last algebras are the dual
numbers. This calculation follows the given stable
equivalence throughout.

For block $3$ construct a derived equivalence with
$\mathrm{Fi}_{23}[2]$. The first algebra has dimension $200$.
The equations over $\mathbb{F}_2$ have rank $22$ on $23$ variables.
If every $\delta_{ij}$ were zero, then all diagonal radical elements
would annihilate the spaces of maps between distinct projectives after reduction and hence be
central. This would give centre dimension at least
$1+58-16=43$ whereas the centre has dimension $20$, by lifting
class sums and projecting by the block idempotent. The constant choice $1$ satisfies all the equations on triples. Thus
each pair of columns with two common constituents gives a nontrivial
congruence. The matrix of exponents for diagonal conjugation has
a minor of order $23$ and determinant $\pm1$.
For the second algebra use the multiplication computed for $\mathrm{Fi}_{23}[2]$ in dimension~$203$.
Apply left mutation twice at $8$ on the first side, using
increasing degree order, and once simultaneously at the
complement of $\{12,32,41\}$ on the second. The two endomorphism
algebras have dimension $206$ and the idempotent images are
\[
 (9,2,7,51,40,37,59,41,6,8,55,27,32,12,63,73).
\]
To construct the isomorphism, choose bases of the arrow
spaces by Gaussian elimination modulo the radical square. There
are $45$ arrows, each alone at its ordered pair of vertices.
For each such pair allow the corresponding arrow multiplied
by a nonzero scalar and a linear combination of longer
paths. Take bases of paths by extending paths by one arrow
at a time until the radical power is zero, taking independent
paths of greater length first. This gives $534$ relations
from right multiplication of basis paths by arrows with
nonzero target Hom space. To find the scalars multiplying the
arrows, compare coefficients in the corresponding radical layers
and take exponents to base $2$ modulo $4$ in
$\mathbb{F}_5^\times$. For a choice of these scalars find
the $45$ further coefficients on longer paths as follows.
For each coefficient
in turn add its path to the corresponding arrow image and
subtract the values before this addition. Use these
differences as columns of a linear system with right side
the negatives of the original values. Check the resulting
solutions by direct substitution in all the relations.
There is a solution giving full rank on every vertex pair.
Multiplying in the two bases agrees under these maps for
all $16^3$ triples of vertices, proving the isomorphism.
For block $2$ and its covering extension see
Section~\ref{spfive:fi24}.

\emph{The blocks over the nontrivial characters of the centre.}
Now let $G=3.\mathrm{Fi}_{24}'$ and $Z=\Zent(G)$.
The centraliser of $P$ is $P\times Z\times\mathfrak{A}_4$,
since the cover splits on the line centraliser
$Q\times\mathfrak{A}_9$. Indeed $\mathfrak{A}_9$ is perfect
with Schur multiplier of order $2$~\cite[p.~37]{Atlas85} and $|Q|$ is prime to
$3$. Fix a nontrivial character $\lambda$ of
$Z$. The coefficients of $1$ in the block idempotents
are $4,3$ modulo $5$ for $45,47$ respectively, with the
same values on $46,48$ over the other character. These are
the reductions of $9/36,3/36$. Under the Brauer map at
$P$, block $45$ gives the block of $\Cent_G(P)$ corresponding
to $\lambda\otimes\rho$, and block $47$ gives the sum over
the orbit of the three linear characters over $\lambda$.
In fact an orbit of $r$ linear
characters contributes $r/36$, for $1\le r\le3$. Only the
character of degree $3$ gives $4$ and only $r=3$ gives $3$.
In particular the three linear characters form a single orbit.

For $45,46$ compare with $Z\times\mathrm{Fi}_{23}$ in
the tensor product of $\lambda$ with the principal block of $\mathrm{Fi}_{23}$. Only the summand
with vertex $\Delta P$ is used. At $P$ the projection on
the $C_2$-fixed subspace of $\rho$ has rank $1$,
since the involution has eigenvalues $1,-1,-1$.
Thus the Brauer quotient is the bimodule of columns of height $3$
for $\operatorname{Mat}_3(kP)$ on the left and $kP$ on the
right, inducing a Morita equivalence. To check the hypothesis
on source idempotents in~\cite[Theorem~A.1]{Linck09}, note that the Brauer image
of a source idempotent on the left is primitive in this
matrix algebra. A unit can conjugate
it to the projection on the fixed line. Such a unit lifts
in the fixed algebra on the left, since the Brauer map
there is surjective onto the corresponding component and
units lift through a quotient of a finite-dimensional
algebra. The product with the source idempotent on the
right then generates the bimodule of columns. As for
$\mathrm{Fi}_{23}$ and $2.\mathrm{Fi}_{22}$, multiplication
on the tensor product defined by these source idempotents
is therefore surjective at $\Delta P$. The Brauer quotient
there is indecomposable, so the same argument gives the required
summand. For two linear characters, one restricting to the
other, the corresponding product generates the regular
$kP$-bimodule.

At a line the block of $\mathfrak{A}_9$ must correspond at $P/Q$
to the character of degree $3$ on the remaining four letters. The coefficient
of the identity in block $2$ of $\mathfrak{A}_9$ is the reduction of
$1427/4536$, hence of $9/12$. The
other two blocks of positive defect use the trivial and
the two conjugate nontrivial linear characters, respectively.
Thus one tensors $kQ$ with the bimodule for the two blocks
$\mathfrak{A}_9[2]$ and $\mathfrak{S}_7[1]$. Order the simple modules
by degrees $8,28,34,134$ and $1,6,8,13$, respectively.
The first three rows for projected restriction are
$e_1,e_2,e_4$ and the row for projected induction at degree $8$
is the unit vector at $134$. Both inertial quotients at $P/Q$
have order $4$. Indeed on the nine letters
the full group of automorphisms of a $5$-cycle is realised
by composing, if necessary, with a transposition on the remaining four letters. The
character of degree $3$ is invariant. On the seven letters one uses
the remaining two letters. At $P/Q$ the two block idempotents give
the projection of rank $1$ just computed. Thus by
\cite[Theorem~A.1]{Linck09} the summand of vertex
$\Delta(P/Q)$ gives a stable equivalence of Morita type.
It sends the first three simples to simples and its adjoint sends
the simple of degree $8$ to that of degree $134$, since
the four rows above have sum $1$. Hence this summand
gives a Morita equivalence by
Linckelmann~\cite[Theorem~2.1(iii)]{hfLinck}.

Every other summand in this bimodule for the cyclic defect groups is projective.
After tensoring with $kQ$ these summands are projective
modulo $\Delta Q$. They cannot occur in the Brauer construction
at $\Delta Q$ of an indecomposable summand of vertex
$\Delta P$ of the bimodule for $G$. Indeed the quotient of the normaliser of $\Delta Q$
by the product of the centralisers is cyclic of order dividing
$4$. If restriction to the product of centralisers gave a
projective summand modulo $\Delta Q$, then induction back
would give one too. But the induced restriction is a sum of
linear twists, and a projective summand of the Brauer quotient
would give a global summand of vertex $\Delta Q$. Thus the
summand at $\Delta P$ gives just the required Morita
bimodule at each line. Both fusion systems are determined
by the common action of order $96$ at the maximal pairs.
This proves the stable equivalence for $45,46$.
Omitting $Z$ in the argument with $\rho$ and the trivial
character of $C_2$ gives a stable equivalence for block
$3$ of $\mathrm{Fi}_{24}'$ and the principal block of
$\mathrm{Fi}_{23}$. Projected restriction sends the reduction of
ordinary character $5$ to the simple $T_{10}$ of $\mathrm{Fi}_{23}$.
The product $\chi_{109}\chi_{110}$ below proves that $T_{10}$ is
a summand of a permutation module. The tilting complex for block $3$
used block $2$ of $\mathrm{Fi}_{23}$.

The following discussion specifies the order of the character computations since
characters of $5$-permutation lattices are also needed in
the proof for $47,48$.
For the ordinary characters $109,110$, projected restriction
to $Z\times\mathrm{Fi}_{23}$ gives the trivial character of
$\mathrm{Fi}_{23}$ tensored with the central character. For
$113,114$ the corresponding assertion holds on
$Z\times\Omega^-_{10}(2)$, where the argument uses only the stable equivalence proved below at $P$ and the lines for $47,48$. To check the restrictions remove the central character on $Z$. Use the fusion of $\mathrm{Fi}_{23}$ into $G$ and, for the orthogonal subgroup, the fusion into $\mathrm{Fi}_{24}'$ in~\cite{CTblLib}. For the latter fusion take the inverse images of the classes in $G$ as the initial choices in \texttt{PossibleClassFusions}. There is one possible fusion. In each of the four ordinary restrictions the only constituent in the principal block of the simple subgroup is the trivial character with multiplicity $1$.
In particular each of these characters reduces to a simple. Indeed every
composition factor has nonzero image under the exact
functor given by the summand inducing the stable equivalence, since these blocks
have no projective simples. The inverse bimodule, a summand
of a permutation bimodule, takes the trivial simple with
the specified central character back to the given simple
up to projective summands. Thus the four simples have trivial
source. The corresponding $5$-permutation lattices have the
indicated ordinary characters, each of which is the unique
character of least degree among the ordinary irreducible
characters in its block.

In particular the only nontrivial ordinary irreducible characters of
$3.\mathrm{Fi}_{24}'$ of degree at most $783$ are $\chi_{109}$
and $\chi_{110}$, in blocks $45$ and $46$, respectively.
Projection of their restrictions to the principal block of
$\mathrm{Fi}_{23}$ gives the trivial module in both cases.
The character table gives
\[
 \chi_{109}\chi_{110}=\chi_1+\chi_3+\chi_5,
 \qquad \chi_1\in B_1,\quad \chi_3\in B_2,\quad \chi_5\in B_3,
\]
where $B_i$ denotes block $i$ of the triple cover. Tensor the
two $5$-permutation lattices and project to $B_3$. The resulting
lattice has character $\chi_5$. On restriction
to $\mathrm{Fi}_{23}$ and projection to the principal block, its
Brauer character is the irreducible character of degree $274482$
number $10$. Hence $T_{10}$ is itself a summand of a permutation
module.

By Craven~\cite[Section~5.1.5 and Table~2]{Cra21}, the simple
module of degree $111826$ for $\mathrm{Fi}_{23}$ has trivial
source. Its lift as a $5$-permutation lattice has irreducible
character since the reduction is simple. The only ordinary
irreducible character of this degree in its block is number $9$.
Induction from linear characters of order
prime to $5$, block projection, tensor products and exterior
and symmetric powers of degree less than $5$
all give $5$-permutation lattices. Those whose characters
vanish on all elements of order $5$ are projective.
Indeed the character values count fixed
basis elements at each line, so the Brauer quotients vanish.

Calculate the possible decomposition matrices for block $47$
and the first four columns for block $45$ independently of one
another. Write $[i]$ for the restriction of $\chi_i$ to the
$5$-regular classes, now using the ordinary character numbers
of $G$. In each block there are twenty ordinary irreducible
characters. Their restrictions to the $5$-regular classes have
rank $14$ for $47$ and $16$ for $45$.

In each block take these twenty restrictions as Brauer
characters. The inverse images of
$\Omega^-_{10}(2)$, $2.\mathrm{Fi}_{22}.2$ and $\mathrm{He}.2$ split.
The Held and orthogonal simple groups are perfect
with trivial multipliers~\cite[pp.~104, 147]{Atlas85}. Restriction to $\mathrm{He}$
is injective on the second cohomology of $\mathrm{He}.2$
with trivial coefficients of order $3$, since corestriction
after restriction is multiplication by $2$. The same
injectivity holds on restriction from $2.\mathrm{Fi}_{22}.2$
to $2.\mathrm{Fi}_{22}$. The outer involution inverts the
subgroup of order $3$ of the Schur multiplier of this
perfect subgroup. Indeed, in the fusion from $6.\mathrm{Fi}_{22}$ to $6.\mathrm{Fi}_{22}.2$
the two central elements of order $3$ are conjugate~\cite{CTblLib}.
Thus no nonzero invariant class occurs.

For the projective characters project the products of ordinary characters of defect $0$ with ordinary irreducible characters. Also project the characters induced from the
projective indecomposable characters of the subgroups with
fusions to $G$ in \cite{CTblLib}, using the ordinary
characters of defect zero when there is no Brauer table.
Include $\mathrm{Fi}_{23}$, $\Omega^-_{10}(2)$,
$2.\mathrm{Fi}_{22}.2$ and $\mathrm{He}.2$. For a fusion
into $\mathrm{Fi}_{24}'$ with several possible lifts to $G$,
take the intersection of the sets of rows obtained for the
different lifts. Keep the distinct nonzero rows with sum
of entries at most $1000$. There are $180$ for block $47$
and $206$ for block $45$.

For block $47$ add the projections of
\[
 (\chi_{140}+\chi_{142}+\chi_{164})\chi_{110},\qquad
 (\chi_4+\chi_{17}+\chi_{19})\chi_{109},\qquad
 (\chi_{11}+\chi_{32})\chi_{109}.
\]
The first factors in the first and third products occur among
the projections of the induced projective characters to blocks
$56$ and $6$, respectively. The first factor in the second
product is a column of the decomposition matrix found above
for block $3$ of the quotient. Order the $183$ projective
characters by increasing sum of entries, breaking ties
lexicographically in increasing order of the ordinary indices.
In the calculation with $W=YX^{\mathrm{t}}$ take the following rows of
$Y$ by ordinary index and of $X$ by position, starting at $1$.
\[
\begin{array}{c|l}
Y&113,123,129,135,175,151,189,121,203,199,161,219,217,247\\
X&1,2,3,5,9,12,4,7,8,14,13,17,16,18
\end{array}
\]
Then $\det W=-1$. There are $635$ nonzero nonnegative
integral columns $u$ bounded by some column of $W$. In
addition to the conditions on $u,v$ used for the quotient
blocks, require
\[
                 (yp)(sx^{\mathrm{t}})\le yx^{\mathrm{t}}
\]
for each of the twenty rows $y$ and each of the $183$ rows $x$.
Indeed the left-hand side counts the contribution of the
simple character $s$ and its cover $p$ to this pairing.
The $51$ possible pairs give $228$ distinct sets of columns.

For block $45$ add two projective characters and three Brauer
characters by multiplying the following factors by $\chi_{109}$
and projecting to the block. The two projective characters
used as factors are
\[
 \chi_{11}+\chi_{32},\qquad
 \chi_{20}+\chi_{23}+\chi_{33}+\chi_{55}+\chi_{85}.
\]
The first occurs by induction in block $6$ and the second
is a column of the decomposition matrix for block $3$ of
the quotient. For the Brauer characters take the factors
\[
 [17]-[4]-[5],\qquad [5]-[17]+[19],\qquad
 [13]+[17]+[23]-[5]-[19]-[20].
\]
In each case the row of pairings with the projective
indecomposable characters of block $3$ is a unit vector.

This gives four irreducible Brauer characters and their
projective covers. The characters are
\[
\begin{gathered}
 {}[115],\quad [109]+[115]+[125]-[157]-[165]+[191],\\
 {}[165]-[115]-[125],\qquad [157]-[109]-[125].
\end{gathered}
\]
All constituents of the covers have multiplicity $1$. Their supports are
\[
 \{115,165,197\},\quad\{191,215,231,249\},\quad
 \{165,187,191,197,215\},\quad\{157,191,231\}.
\]
In the order $1,3,4,2$ of the lists take the
following Brauer character $y$ and projective character $x$
after subtracting the earlier pairs. The second column gives the ordinary
constituents of $x$, repeated according to multiplicity.
\[
\begin{array}{c|l}
 y& x\\ \hline
 [115]&115,165,197\\
 {[157]+[165]-[109]-[115]-2[125]}&165,187,191,197,215,231,239,249\\
 {[157]-[109]-[125]}&157,191,197,197,215,215,227,227,231\\
 {[109]+[115]+[125]-[157]-[165]+[191]}&191,215,231,249
\end{array}
\]
In each case $yx^{\mathrm{t}}=1$, so exactly one simple constituent $s$
of $y$ has its cover $p$ in $x$. Subtract $s$ from each Brauer
character and $p$ from each projective character with
multiplicities given by pairing with $p$ and $s$, respectively,
before passing to the next line.

To determine the pairs take
$p$ integral in the span of the remaining projective characters
with $0\le p\le x^{\mathrm{t}}$ and $yp=1$. There are $1,4,5,1$ choices,
respectively. A basis chosen in increasing order of the pairings
with $y$ has $16,15,14,13$ rows, respectively, so it spans the
space of all remaining projective characters. For the pairings
of $s$ with the basis rows take the integers between zero and
the corresponding pairings of $y$. This gives $2,4,2,4$ choices.
Together with the zero pairings with the covers already found,
these values determine $s$ on $5$-regular classes. Require
$sp=sx^{\mathrm{t}}=1$ and, for all remaining Brauer characters $v$ and
projective characters $w$, require $vp,sw^{\mathrm{t}}$ to be nonnegative
integers with
\[
                   (vp)(sw^{\mathrm{t}})\le vw^{\mathrm{t}} .
\]
At each step only the indicated pair remains.

For the subsequent columns use the successive ranks of
the submatrices in Appendix~\ref{app:fischer}. The calculations there
determine the summands with vertex a line, compute the
multiplication in the corner with $8$ simple modules and
complete the proof for $45$. In particular the calculation
of the quiver uses the equivalence already proved for the
principal block of $\mathrm{Fi}_{23}$.
Let $e$ be the block idempotent of $\Cent_G(P)$ for
$\lambda\otimes\rho$ and $f$ the average over the subgroup $C_2$
of $\Cent_{\mathrm{Fi}_{23}}(P)$. The idempotent $ef$ has rank $1$
in $k\Cent_G(P)e\simeq\operatorname{Mat}_3(kP)$ and is therefore
full in $k\Norm_G(P)e$. The normaliser in $Z\times\mathrm{Fi}_{23}$
represents the entire quotient of order $96$ on $P$ and commutes
with $ef$. Multiplication by $e$ maps the corresponding block
algebra of this smaller normaliser isomorphically onto
$ef\,k\Norm_G(P)ef$. Indeed on the components of degree $1$ the map
is an isomorphism between two copies of $kP$. It takes units representing each of
the other degrees to units of the corner.

For block $47$ write $D_0=\Omega^-_{10}(2)$ for the subgroup. Take $Z\times D_0$ over the orthogonal subgroup and use the principal block of $D_0$. The natural space is an orthogonal sum of two spaces of dimension $4$ and minus type on which $P$ acts and a remaining plane of minus type. Thus $\Cent_{D_0}(P)=P\times C_3$ and the normaliser acts as $C_4\wr C_2$. The independent
field automorphisms and interchange are realised by isometries, using
the fixed plane to correct the Dickson invariant. Conversely
a normalising element permutes the two nontrivial irreducible
constituents of the natural module, hence also their kernels
on $P$. The stabiliser of this pair of lines has order $32$.
Exactly one of the three linear characters over $\lambda$,
say $\alpha$, is trivial on this $C_3$. Indeed $C_3$ projects
isomorphically onto $\mathfrak{A}_4^{\mathrm{ab}}$, for any
choice of the splitting over $\mathfrak{A}_4$. Thus the normaliser
in the subgroup stabilises $\alpha$. Its action on $P$ equals
that of the stabiliser of $\alpha$ in $\Norm_G(P)$, of order
$96/3$. The Brauer quotient of projected restriction at
$\Delta P$ is the regular $kP$-bimodule for the corresponding
blocks of the two centralisers. Hence the
summand with vertex $\Delta P$ is unique.

The two coordinate lines give
$\mathfrak{A}_8<\mathfrak{A}_9$ modulo $Q\times Z$.
At each line use the splitting over $\mathfrak{A}_9$
in its centraliser. For a coordinate line this agrees with
the splitting over $D_0$ on the perfect $\mathfrak{A}_8$.
For the other four lines the two summands of dimension $4$ on which the line acts nontrivially are
isomorphic on the line, with unitary centraliser
$\mathrm{GU}_2(4)=C_5\times\mathrm{SL}_2(4)$. This gives
$\mathfrak{A}_5\times C_3<\mathfrak{A}_9$. In $C_4\wr C_2$
the pointwise stabiliser of a coordinate line has order $4$
and that of any other line has order $2$.
They act faithfully on $P/Q$, since the kernel would be
a $5$-group. These are the inertial quotients in the centralisers,
by taking the stabiliser of the same maximal pair there.
For a coordinate line $\alpha$ is trivial on the $C_3$
on the remaining three letters by agreement of the splittings.
Hence it is trivial on $\mathfrak{A}_4$. Projected restriction
between the principal blocks with cyclic defect groups gives
\[
                (1,56,83,133)\longmapsto(1,21,13,43)
\]
in terms of the dimensions of the simple modules. Projected
induction gives the inverse permutation, so the adjunction
argument used for the symmetric groups gives a Morita
equivalence. For any other line the inertial index is $2$.
The corresponding block is therefore $\mathfrak{A}_9[3]$,
and $\alpha$ is nontrivial on $\mathfrak{A}_4$ in the
splitting for this line. An odd permutation of the four
remaining letters interchanges the two nontrivial linear
characters of $\mathfrak{A}_4$. Combine it with an odd permutation
normalising the group generated by a $5$-cycle on the other letters.
The two characters restrict distinctly to $C_3$. Use the one
specified by the splitting over $D_0$. The nontrivial orbit of $\mathfrak{A}_5$
has size $5$ or $6$, by the possible small indices. For
these embeddings the matrices of projected restriction with
rows $21,27$ and columns $1,3$ are as follows. Use the cosets
of $\mathfrak{A}_4$ and of the normaliser of a $5$-cycle in
$\mathfrak{A}_5$, respectively, and take the character average
on $C_3$.
\[
 \begin{pmatrix}0&1\\3&1\end{pmatrix},\qquad
 \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
For either embedding the common action at $P/Q$ and the
projection of rank $1$ there make it possible to apply
\cite[Theorem~A.1]{Linck09}. The summand with vertex
$\Delta(P/Q)$ gives a stable equivalence of Morita type and pairs
$21$ with $3$. In the first matrix the projective covers
on the right have rows $(2,1),(1,3)$, so that after removing
projective summands the second row is $(1,0)$ or $(3,1)$.
For $(3,1)$ the image would be indecomposable with
neither head nor socle containing the simple of degree $3$,
by adjunction in the stable category. Indeed, if a module has
no projective summand, no nonzero map to or from a simple
module factors through a projective. Both head and
socle would have length at least $2$, since the cover and
injective hull of the trivial module have length $3$.
They would therefore require four trivial factors. This
proves simplicity in both cases, hence Morita equivalence
by~\cite[Theorem~2.1(iii)]{hfLinck}. If another block idempotent
of $\Cent_G(Q)$ occurs in the Brauer image of block $47$,
its Brauer image at $P$ is orthogonal to the chosen block
idempotent of the smaller centraliser, since only $\alpha$
restricts to the specified character. Thus the corresponding
bimodule for the cyclic defect groups has zero Brauer quotient
at $\Delta(P/Q)$ and is projective. After tensoring with $kQ$
all summands other than the indicated Morita bimodule are
therefore projective modulo $\Delta Q$. As for blocks $45,46$,
only the Morita bimodule occurs at the line for the summand of
vertex $\Delta P$. By~\cite[Theorem~A.1]{Linck09} this summand
gives a stable equivalence of Morita type. The projected
restriction at $113$ is the trivial simple, as required.

For block $47$ determine the following six simple
modules and their images in the stable category. Write $T_i$
for simple module $i$ of $D_0$, omitting the common
central character. A number in the first row denotes the
restriction of the corresponding ordinary character to
$5$-regular elements. The last row gives the subscripts of
the simple images.
\[
\begin{array}{c|rrrrrr}
 \text{character}&113&121-113&123&127-121+113&129-123&199-113\\
 \text{simple}&A&B&C&E&J&M\\
 \text{image}&1&8&7&18&17&2
\end{array}
\]
The first five characters are simple in all $228$ possibilities,
and $[135]=E+J$ in all of them. Consider the following four
$5$-permutation modules. In the last column $P_d$ is the
projective cover of the simple of degree $d$ on
$\mathfrak{A}_9$ and the common central character is omitted.
\[
\begin{array}{c|c|c|c}
 &\text{ordinary characters}&\text{layers}&\text{Brauer character at }Q\\\hline
 X&113+121&A/B/A&P_{27}\\
 U&121+127&B/(A+E)/B&56+27\\
 R&127+135&E/(B+J)/E&P_{56}\\
 Y&123+129&C/J/C&P_{83}
\end{array}
\]
For $X$ induce the sign of $2.\mathrm{Fi}_{22}.2$ and
for $U$ take the exterior square of the simple lifting to
ordinary character $114$, in each case projecting to block $47$.
The product $\chi_{109}\chi_{110}$ above gives the
summand of degree $57477$ in block $2$. Its exterior square
gives a summand of degree $4864431$ in block $1$.
Tensor this summand with the simple lifting to $\chi_{109}$
and project to obtain $R$.
Induction from $Z\times D_0$ of the trivial module with
central character $\lambda$ gives the characters $113+123+129$ after
projection. The inverse stable equivalence splits off $A$,
leaving $Y$. Evaluate the lifted characters at $us$ for
$Q=\langle u\rangle$ and $s$ regular in the centraliser
to obtain the last column. The two possible classes for
each ambiguous fusion give the same values.

For a summand of vertex $P$, the Brauer quotient at $P$
contains all three conjugate linear characters over $\lambda$.
By transitivity of the Brauer construction the quotient at
$Q$ therefore meets both the principal block and block $3$
of $\mathfrak{A}_9$. This excludes such a summand
for $X,R,Y$. Their Brauer quotients are therefore projective
modulo $Q$, and each restricts to just one indecomposable
projective on $\mathfrak{A}_9$. For $U$ neither simple
constituent at $Q$ allows a projective summand. At $P$ the
Brauer quotient of the simple lifting to $114$ has three
one-dimensional eigenspaces for $\Cent_G(P)$. Indeed the inverse
equivalence applied to the trivial module up to the central
character gives multiplicity $1$ for the compatible character,
hence for all three by conjugacy. In the exterior square
the three pairwise products again form one orbit with
multiplicity $1$. Indeed a $P$-invariant subset of size $2$ of a
permutation basis is fixed pointwise. Finally none of
the $228$ matrices has a projective column supported
on the two ordinary constituents of any one of these four
characters or on a subset of them. This proves indecomposability.

Taking the dual and then applying the outer automorphism
fixes the $20$ ordinary characters of this block and hence its simple
modules. Indeed the involution interchanging the two classes in
each fibre of size $2$ of the fusion into $3.\mathrm{Fi}_{24}'.2$
and fixing the remaining classes takes each of these characters
and each of $\chi_{109},\chi_{110},\chi_{114}$ to its complex
conjugate. The resulting duality fixes $U,R$ by the exterior and tensor
constructions, since the simples lifting to $109,110,114$
are fixed by the corresponding duality and so are the
blocks used in these constructions. A simple in the head of
a nonsimple self-dual indecomposable must occur again
in its socle. Hence $U,R$ have the asserted heads and
socles. Their self-dual middle sections with two distinct
simple factors split. For $X,Y$ there are nonzero maps
in both directions to $A,C$, respectively, by the common
ordinary constituents $113,123$. Indeed reduction of maps of lattices
induces an injection of the reduction of the Hom lattice into the
Hom space of the reduced modules.
This proves the layers in the table.

Now determine the action of the normaliser of a line $Q$.
Let $H$ denote either $G$ or $D_0$ and let $M$ be an indecomposable
trivial source $kH$-module of vertex $Q$.
Its Brauer quotient $M(Q)$ is an indecomposable projective module
for $\Norm_H(Q)/Q$. By Lemma~\ref{lem:linehom}, for any $5$-permutation
$kH$-module $L$, there is an isomorphism
\[
 \underline{\Hom}_{kH}(L,M)\simeq\Hom_{k[\Norm_H(Q)/Q]}(L(Q),M(Q)).
\]
Thus a homomorphism from $L$ that is nonzero in the stable category
induces an isomorphism from $L(Q)$ onto the socle of the projective module for the
quotient whenever $L(Q)$ is simple.

For the image of $X$ the Brauer quotient is zero at a coordinate
line. At any other line it restricts to the projective
cover of the trivial module of $\mathfrak{A}_5$. The map from
$A$ is nonzero in the stable category, so the preceding
argument shows that the image of $X$ is isomorphic to the Scott module
for this line.
The stabiliser of a maximal totally singular space of dimension $4$ has
a normal $2$-subgroup with a Levi factor whose Sylow
$5$-subgroup lies in $\mathrm{GL}_4(2)$. It acts nontrivially
on the space of dimension $4$ and its dual, giving a noncoordinate line.
The Scott module occurs in the permutation module on these
spaces, of degree $5\cdot9\cdot17\cdot33=25245$ by counting
totally singular flags. Within this bound the restriction of $X$
allows only ordinary characters $1,8,20,24$ with multiplicities bounded
by $(1,2,2,1)$. Their respective values at generators of
a coordinate line and of any other line are
\[
       (1,1),\quad(-1,4),\quad(22,-3),\quad(63,3).
\]
The required pair $(0,5)$ thus gives the sum $1+8$ and
layers $T_1/T_8/T_1$.

Remove the simple head and socle when the
corresponding simple module on the other side is known. The two maps
remain nonzero in the stable category. After applying the
exact functor, split off the projective summands of the
middle module. The inclusion of the simple can be made
the inclusion of the socle
in the nonprojective summand by extending maps to projective
summands by injectivity. The quotient map can then be made
the projection onto the head by lifting maps out of the
projective summands. This does not change the inclusion.
Thus the quotients of the radicals by the socles correspond
in the stable category. For $X$ this gives $B\mapsto T_8$.

The eigenspace of $U(P)$ on which $C_3$ acts trivially is
the exterior product of the two eigenspaces on which it acts
nontrivially in the Brauer quotient of the simple lifting to
$114$. This simple is also obtained by inducing the trivial
module of $\mathrm{Fi}_{23}$ with central character $\lambda^{-1}$
on $Z$ and projecting, as one sees from the induced character.
For each of the three linear characters of $\Cent_G(P)$,
the stabiliser acts on the corresponding line by a character
trivial on the elements of $2$-power order. Indeed at $P$
one induces from $Z\times\Norm_{\mathrm{Fi}_{23}}(P)$.
The normaliser in $\mathrm{Fi}_{23}$ acts transitively on
the three characters. The stabiliser of each in this normaliser
acts trivially on the corresponding line, since the character
is trivial on the common $C_2$ and one is inducing the trivial
module up to the central character. The full stabiliser is the
product of this stabiliser with $\Cent_G(P)$, which acts on
that space through a character of order $3$.
For a $2$-element interchanging the two lines the product
of its scalars is the scalar of its square, again $1$.
The character on $\Norm_{D_0}(P)$ is consequently
the sign of the permutation of these lines, that is, of
the action on the two nonidentity elements of $C_3$.
This is the restriction of the sign character of the stabiliser
$(3\times\Omega_8^+(2)){:}2$ of the fixed plane, which
contains the normaliser. Thus the image of $U$ occurs in
the induction of this sign character, by the correspondence
at $P$. Its projection to the principal block has character
$8+20$. The images of $56$ and $27$ under the equivalences at
the lines give the pair $(21,1)$, requiring
both constituents. Self-duality gives layers
$T_8/(T_1+T_{18})/T_8$, so $E\mapsto T_{18}$.

For the image of $R$ induce the sign of $\mathfrak{A}_{10}.2$
to $\mathfrak{A}_{12}$ and take block $2$, giving ordinary
character $4$ of degree $55$. Induce to $D_0$ and project to its
principal block. The resulting $5$-permutation module has
character $20+24$ and is indecomposable since $20$ has
negative value at a generator of a line other than a coordinate
line. It has values
$(85,0)$ and, by self-duality, layers
$T_{18}/(T_8+T_{17})/T_{18}$.
On both sides the Hom space from $U$ or its image, respectively, to
the corresponding module with character
$\chi_{127}+\chi_{135}$ or $20+24$ has dimension $1$, by
lifting maps of $5$-permutation modules and taking the ordinary
scalar product. No nonzero map in this space factors through a
projective. Indeed $U$ embeds in the radical
of its injective hull with head $B$, and every map from
the hull to $R$ has image in the radical since $B\ne E$.
A map factoring through a projective would thus send $U$
into the socle of $R$, impossible for a nonzero map since
$U$ has head $B$. The radical and socle argument applies to the two
orthogonal modules.

The image of $U$ at a coordinate line is simple of degree
$21$ on $\mathfrak{A}_8$, hence simple on the normaliser
as well. Thus the nonzero homomorphism in the stable category
forces the projective cover of this simple for the normaliser
modulo the line. Its restriction to $\mathfrak{A}_8$ is
the projective cover at $21$, by~\eqref{eq:crossedrad}, since the centraliser
has index prime to $5$ in the normaliser and the simple
restricts to a simple. This cover has degree $85$, exhausting
the Brauer quotient. The module with character $20+24$ gives
the same cover, since the map from the image of $U$ to this
module is also nonzero in the stable category. This determines
the image of $R$.
Removing the ends now gives
$J\mapsto T_{17}$.

For $C$ compare the modules with vertex $P$. Write $V$ for the
simple $L$-module of dimension $3588$, where $L=\mathrm{Fi}_{23}$.
It lifts to ordinary character $3$, whose induction from
$Z\times L$ with central character $\lambda$ gives
$\chi_{123}$ after projection.
For $K_1=\mathrm{Sp}_8(2)<L$ the projection of $V|_{K_1}$
to the principal block has factors $2S_1+2S_3+S_7+S_{11}$.
The Cartan entries from
$7$ to $1,3,11$ vanish, so $S_7$ splits off. Its degree $238$
is prime to $5$, so its vertex is $P$. For
$K_2=\mathrm{Sp}_8(2)<D_0$ the projection of $T_7|_{K_2}$
to the principal block is the same $S_7$.
Work modulo summands relatively projective for proper subgroups
of $P$. In restricting the induction to the normaliser,
a double coset can survive only if the conjugate of $Z\times L$ contains
$P$, in which case Sylow conjugacy gives a representative in
$\Norm_G(P)$. The block projections select the Brauer
correspondents for the modules of vertex $P$. The image
of $\Norm_L(P)$ on $P$ is the full group of order $96$,
transitive on the three linear characters over $\lambda$. Write
$I=\Norm_G(P,\alpha)$ and $I_1=I\cap\Norm_L(P)$.
Since $I=\Cent_G(P)I_1$ and $I_1\cap\Cent_G(P)=P\times C_2$,
projection of the induced module to $\alpha$ amounts to
restriction to $I_1$ and extension by the scalar action
of the centralising $5'$-group. Here the $C_2$ acts
trivially on the Green correspondent of $V$ in the principal
block as well as on $\alpha$.

In each $K_i$ the normaliser of $P$ has the form
$P\rtimes(C_4\wr C_2)$. Indeed two orthogonal nondegenerate
spaces of dimension $4$ give independent normalisers $C_5\rtimes C_4$
in $\mathrm{Sp}_4(2)\simeq\mathfrak{S}_6$ and the
interchange. Conversely the
kernels on these spaces have to be permuted. Thus the
image of $\Norm_{K_1}(P)$ is a Sylow $2$-subgroup of
the group of order $96$. After conjugating $K_1$ under
$\Norm_L(P)$ one can take this image to be the stabiliser
of $\alpha$. Then $I_1/C_2$ is isomorphic to $\Norm_{K_1}(P)$.
Likewise $\Norm_{D_0}(P)/C_3$ is isomorphic to
$\Norm_{K_2}(P)$. Both have the same action on $P$.
This group of order $32$ is self-normalising in $\mathrm{GL}_2(5)$
since its unique abelian subgroup of order $16$ determines
the two coordinate lines. Indeed a subgroup containing
an interchange can have at most four diagonal elements
commuting with it. Thus an isomorphism $K_1\to K_2$ preserving
$P$ can be adjusted by conjugation in $\Norm_{K_2}(P)$ to
induce the identity on $P$. Under this isomorphism the two modules
$S_7$ correspond by their degree in the principal block.
In the restriction of the Green correspondent of $V$ to
$\Norm_{K_1}(P)$ the Green correspondent of $S_7$ occurs, since
the other summands of $V$ on $\Norm_L(P)$ have smaller vertices.
This summand belongs to the component at $\alpha$ by the calculation
with $I_1$. The same argument with $K_2$ applies to $T_7$.
More explicitly, the projection onto $\alpha$ followed by
restriction to $\Norm_{D_0}(P)$ takes the action of $I_1/C_2$
to that of $\Norm_{D_0}(P)/C_3$ via the common quotient
$I/(Z\times\mathfrak{A}_4)$. To compare the actions, extend the
linear character of $Z\times\mathfrak{A}_4$ at $\alpha$ to $I$
by taking it trivial on $I_1$. This is well defined since
$I$ fixes $\alpha$ and $\alpha$ is trivial on the intersection
$C_2$. Its restriction to
$\Norm_{D_0}(P)$ is trivial since it is trivial on $C_3$ and has
order $3$, whereas $\Norm_{D_0}(P)/C_3$ has order prime to $3$.
Tensoring with its inverse therefore gives the indicated
comparison over the common quotient. Complements to $P$ there
are conjugate. One can also check the absence of a linear twist
by the trivial module. Indeed induction of the
trivial module of $L$ with central character $\lambda$ gives
$A$ after projection, and $A$ corresponds to the trivial module.
All other summands of the subgroup bimodule have vertex
properly contained in $\Delta P$ up to conjugacy and
so do not contribute here. Thus on both sides the Green
correspondent of $S_7$ occurs. By uniqueness of Green
correspondence the image of $C$ is $T_7$, since it is
indecomposable after removing projective summands.

To obtain the last pair induce the trivial character of
$2.\mathrm{Fi}_{22}.2$ and take block $3$, giving ordinary constituents
$4+5+17$. Tensor with the simple lifting to $\chi_{109}$
and project to block $47$. The resulting $5$-permutation
lattice has character
\[
             2\chi_{113}+2\chi_{121}+\chi_{127}
                          +\chi_{161}+\chi_{199}.
\]
At $Q$ evaluation at $us$ gives $P_1+P_{27}$ on
$\mathfrak{A}_9$. The projection to the principal block has
degree $85$ and just three composition factors $1,83,1$.
Any nonprojective trivial source module in this principal
block has dimension $1$ modulo $5$. Indeed its Brauer quotient
at a Sylow subgroup of order $5$ lies over the trivial
$\mathfrak{A}_4$-character and is simple for the cyclic
quotient of order $4$, hence one-dimensional. Thus
the number of such summands in this block is
divisible by $5$ and so is $0$. This excludes a summand
of vertex $P$ as above. There is one summand of vertex a
line for each projective. Indeed their two blocks are
invariant under the line normaliser and neither projective
splits.

There are two independent maps from $A$ by the ordinary
scalar product. No projective with socle $A$ can occur
since its character contains $\chi_{213}$ in all possibilities.
By the calculation of stable homomorphisms using the normaliser
of $Q$, the space of stable homomorphisms from $A$ to each
summand of vertex a line has dimension at most $1$, since
$A(Q)$ has just the factors $1,27$. Thus both spaces have
dimension $1$. Write $W$ for the summand corresponding to $P_1$.
For $D_0$ the projection to the principal block of the
permutation module on the cosets of the singular point stabiliser
$2^8{:}\Omega^-_8(2)$ of index $495$~\cite[p.~147]{Atlas85}
has a lift of character $1+2$ with values $(15,0)$.
The second constituent alone is
negative on the second class, so this part is indecomposable,
with layers $T_1/T_2/T_1$. Its Brauer quotient at a
coordinate line has degree $15$ and restricts to the
projective cover of the trivial module of $\mathfrak{A}_8$.
The map from $T_1$ specifies the action of the normaliser,
so this is the image of $W$.

Since the inverse bimodule is a summand of the bimodule for
projected induction, the induced character from $1+2$, with
central character $\lambda$, bounds the multiplicities in
the lift of $W$. It gives $(1,0,0,0,2)$ on
$113,121,127,161,199$. Intersecting these bounds with
those from the tensor product leaves $113,199$, each
at most once. The respective values $28,57$ must sum
to $85$, so both occur. Now $W$ has one map in each
direction to $A$. Taking the dual and applying the outer
automorphism gives the same projective cover on $\mathfrak{A}_9$
after conjugating the line back to $Q$. The map from $A$
again specifies the action of the normaliser, so this duality
fixes $W$ up to isomorphism. Removing the two copies of $A$
gives a self-dual subquotient corresponding to $T_2$ in
the stable category.
Its character $[199]-[113]$ is multiplicity-free
in all $228$ possibilities, with lengths $1,2,3,4,5$
of frequencies $15,60,87,54,12$. Thus it is semisimple,
since a simple in the head occurs in the socle and must
split off. All its simple summands survive stably, so
it is simple. This proves the pair at $M$ and leaves
$15$ possibilities.

For the lower basic order the system over $\mathbb{F}_2$
has rank $21$ on $22$ variables and the matrix of alternating
rows on the incidences has rank $22$. The constant choice
$1$ on the double intersections is a solution.
Let $\mathfrak{r}$ denote the radical of the basic algebra over $k$ and
$e$ the idempotent at the trivial module. If every $\delta_{ij}$
were $0$, all products contributing to $e\mathfrak{r}^2e$ would lie in
the socle. Thus $\dim e\mathfrak{r}^2e\le1$ whereas $\dim e\mathfrak{r}e=3$.
This gives a self-extension of the
trivial module, contrary to perfectness of $D_0$.

For the upper order the ordinary characters have conductor $3$
and degrees prime to $5$. Every row has an entry $1$ in each
of the $15$ matrices. Thus the integral calculation above
applies over $W(k)$. Write $\mathcal{S}_i$ for the set of ordinary constituents
of column $i$. Use $\delta_{ij}$ for two columns with entries in
$\{0,1\}$ and at most two common constituents. Impose the
equation over $\mathbb{F}_2$ above on triples of these columns with one
common constituent and all three pairwise intersections of
size at most $2$. For all fifteen possibilities the columns at
$A,B$ have entries in $\{0,1\}$ and intersect in two positions.
The module $X$ with layers $A/B/A$ gives a product from $A$
through $B$ to $A$ acting nontrivially on $X$. If $\delta_{AB}=0$,
every ordinary coordinate of the product belongs to $25\mathcal{O}$,
as in the calculation for the three basic algebras above.
It then pairs to zero modulo $5$ with the whole radical under
the symmetrising form. Indeed only the diagonal corner at $A$
contributes to the trace, and its radical has all coordinates
in $5\mathcal{O}$. Thus the product belongs to the socle after
reduction, which annihilates the nonprojective indecomposable $X$.
This proves $\delta_{AB}=1$ without using the off-diagonal corners
at any other vertex. For the equations on triples use the
duality given by taking the dual and applying the outer automorphism.

For clarity, let $n$ be the number of unknowns and let $r$ be
the rank of the homogeneous equations on triples. Form a row
for each triple by entering a $1$ at each of its double
intersections and $0$ elsewhere. The following table counts the
matrices by $n$ and $r$.
\[
\begin{array}{c|rrrrrrr}
  n&14&15&17&18&19&20&21\\ \hline
  r=n&1&0&0&0&1&1&0\\
  r=n-1&1&3&1&1&3&1&2
\end{array}
\]
The first row is impossible by $\delta_{AB}=1$. In every case
of the second row the constant choice $1$ satisfies all the
equations, so it is the unique solution with $\delta_{AB}=1$.
Thus twelve matrices remain.
Among the ten common columns there are eleven pairs with two
common constituents. All have $\delta_{ij}=1$, and the matrix
of alternating rows on their incidences has rank $11$.
The integral argument above therefore determines the
multiplication after reduction in the algebra of dimension $101$
and in its corner of dimension $50$ with $6$ vertices,
without requiring the unknown columns.

Number the ten common columns from $1$ to $10$ in
lexicographic order of their multiplicity vectors on the
$20$ ordinary characters taken in increasing order. Number
the covers of $C,J$ by $13,14$, respectively, and, of
the other two projectives, the one containing ordinary
character $175$ by $12$ and the other by $11$. Write $S_i$
now for the corresponding upper simple module and $F$
for the equivalence after deleting the six pairs. The
restrictions of the upper projectives at $9,10,4$ have
layers $6,6/3/6,3/(5+6)/3$. They are supported on the
known vertices $1,2,3,5,6,7$. The corresponding lower
modules have layers $40/46/40,40,(9+40)/77/(9+40)$.
For the second upper module first take the quotient by its
socle $S_6$, then take the kernel of the head map to $S_6$.
On the lower side take the cone of the corresponding morphism
$F(S_6)\to T_{40}$ in the stable category. Then take the
cone of the morphism from this object to $F(S_6)$ corresponding
to projection onto the head, and shift it by $[-1]$.
This gives $F(S_3)$. The same operations with $S_3$ on the third
module give $F(S_5)\oplus F(S_6)$. In both calculations the
spaces of stable homomorphisms used for the two maps have dimension $1$,
by the simple socle of the upper module and the simple head
of its quotient by that socle. Split off $F(S_6)$. The
resulting layers, including the next calculation, are
\[
\begin{array}{c|l}
 i& F(S_i)\\\hline
 6&40/46/40\\
 3&77/(9+27+38+40)/77\\
 5&(9+72)/(26+77)/(9+72)\\
 1&(46+77)/(9+2\cdot27+38+40)/(46+77).
\end{array}
\]
For the last row the restricted projective at $8$ has
factors $2S_6+S_1+\delta S_{11}$ with $\delta=1$ in
four cases and $0$ otherwise. On the six known vertices
its layers are $6/1/6$. The corresponding lower module has layers
$46/(27+40)/46$ and the space of stable homomorphisms to
$F(S_6)$ has dimension $1$. Both rows exclude projective summands.
Thus the upper module has one map to $S_6$ up to scalars, and
one from $S_6$ by the duality fixing the simples and the
projective covers.
Their composite on $S_6$ is zero since it is zero on
the six known vertices and restriction keeps the whole
space at $6$. Hence the projection onto $S_6$ factors through
the quotient by this copy of $S_6$ in the socle and spans the space
of maps from the quotient to $S_6$. The middle quotient is self-dual.
For $\delta=1$ it would split as a sum of two nonprojective simples,
whereas the stable endomorphism algebra after the corresponding
removals on the lower side has dimension $1$. This excludes the
four cases.

The following table gives the shifts and subsequent
mutations on the lower side before each deletion.
\[
\begin{array}{c|rrrrrrr}
 \text{rank}&8&7&6&5&4&3&2\\
 \text{power of }\Omega&-3&2&3&1&-2&-1&2\\
 \text{left mutation after the shift}&26&46&38&-&-&-&-\\
 \text{upper}&6&3&5&1&11&12&2\\
 \text{lower}&72&40&46&9&27&38&26 .
\end{array}
\]
At rank $4$ the remaining upper indices are $2,7,11,12$
and the lower indices $26,27,38,77$. The successive
restrictions of the upper cover at $6$ have rows
\[
   (2,0,2,0,0,1,0),\quad(2,0,0,0,1,0),\quad
   (2,0,0,1,0),\quad(0,0,1,0)
\]
in increasing order of the remaining indices. Each row
excludes projective summands. The corresponding lower module, obtained
from the cover at $72$, has row $(14,4,22,10)$.
The restricted upper cover at $1$ has class
$2S_{11}+S_{12}$. The corresponding lower module from the cover at $9$
has row $(4,0,5,2)$ and its stable endomorphism ring has dimension $1$.
The upper module is thus indecomposable since the Cartan matrix
excludes a projective summand, and self-duality gives $11/12/11$. Take two cosyzygies
of each lower module. The first becomes $T_{27}$. Remove this simple
at both ends of the second,
giving $(11,4,18,8)$. After deleting the pair $(11,27)$
the row is $(11,18,8)$ with simple socle $T_{38}$ and
injective hull of row $(11,19,8)$. This gives the next
pair.

In orders $2,7$ and $26,77$ the Cartan matrices are now
\[
 \begin{pmatrix}3&1\\1&4\end{pmatrix},\qquad
 \begin{pmatrix}9&5\\5&4\end{pmatrix}.
\]
After removing projective summands the restriction of the
lower cover at $38$ has row $(11,8)$, a stable endomorphism
ring of dimension $1$ and second syzygy $T_{26}$.
The corresponding upper module from the cover
at $12$ has row $(1,0)$ or $(4,1)$. Suppose its row is $(4,1)$.
The restriction of the omitted projective has no projective summand,
since the socles of the projectives at $2,7$ survive in the corner
and annihilate the projective at $12$. Thus the restricted upper cover
is indecomposable since its stable endomorphism ring has dimension $1$.
The upper projectives have layers $2/(2+7)/2$ and
$7/(2+7+7)/7$ by the multiplication on the known vertices.
Thus the radical square equals the socle of this algebra,
which annihilates every module with no projective summand.
Hence the radical and socle of the module would agree, and
self-duality would force both multiplicities to be even. Thus
the restricted upper cover is $S_2$ and the last row applies. The remaining local
algebras have layers $1,2,1$. The forms given by
multiplication into the socle have matrices
$\left(\begin{smallmatrix}1&3\\3&0\end{smallmatrix}\right)$
and $\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)$.
Both are nonsingular. As for the last projective of the
principal block of $\mathrm{Fi}_{22}$, at each step choose
the syzygy or the cosyzygy of smaller odd length until
a simple module is reached.
This finishes the lift.

Finally let $K=\Norm_{Z\times D_0}(P)$ and
$I=\Norm_G(P,\alpha)$. The Klein four group
$V=\Cent_G(P)'$ is normal in $I$ and $I=V\rtimes K$ by
the centraliser and inertial orders, since $K\cap V$ lies
in $P\times Z\times C_3$. The block idempotent of
$\Cent_G(P)$ corresponding to $\alpha$ is the product
of the average over $V$ and the block idempotent of
$\Cent_{Z\times D_0}(P)$ corresponding to $\lambda$ and
the trivial character of $C_3$. Its conjugates by elements
of $\Norm_G(P)$ outside $I$ are orthogonal to it. Hence
its corner in the Brauer correspondent in $\Norm_G(P)$
is isomorphic to the corresponding block algebra of $K$,
and the idempotent is full by transitivity on the three
linear characters over $\lambda$.
For $D_0$ apply Proposition~\ref{dnew:top}
with $q=2,d=4,e=m=2,t=1$ and negative sign, as in
Appendix~\ref{app:orthogonal}. Conjugation gives the two remaining faithful blocks $46,48$.
\begin{proposition}\label{spfive:twentyfive}
At $p=5$ each block in the list of Section~\ref{gr:17.2}
other than $\mathbb{B}[2,8]$ and $\mathbb{M}[4]$
satisfies~\eqref{eq:brauercompat}.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{prop:sporadic}. First consider the six
blocks with an asterisk. For $J_2[1]$ and $2.J_2[6]$ use
Holloway~\cite[Theorem~1.2]{Holl03} and the scalar action of
Section~\ref{spfive:scalar}. For $\mathrm{He}[1]$ the lift in
Section~\ref{spfive:held} is invariant by the calculation there.
For $2.\mathrm{Suz}[19]$ the lift for block $26$ of the extension
and the induced stable equivalence in Section~\ref{spfive:suz}
give invariance under simultaneous tensoring with the two
sign characters. Taking the homogeneous component of degree $1$
gives the required invariant equivalence for the subgroup.

For $2.\mathrm{Fi}_{22}[39]$ and $\mathrm{Fi}_{24}'[2]$ use
Sections~\ref{spfive:fi22} and~\ref{spfive:fi24}, respectively.
The actions on the intermediate blocks of $H_2$ and $H_3^+$
are tensoring with the sign character and conjugation by a transposition, respectively.
The lifts are invariant by Section~\ref{spfive:section},
using the whole tilting complex for the four successive mutations
at $9,13,10,9$ in the second case.
On the normaliser side these are precisely the actions obtained
from the graded equivalences for type $\mathsf{D}_4$ in
Section~\ref{spfive:trial}. Hence composition gives invariance
on both sides in these two cases as well.

For the remaining blocks it suffices to give the derived equivalences.
Section~\ref{suzfive:principal} gives the equivalence for
the principal block of $\mathrm{Suz}$. The two comparisons of
Section~\ref{suzfive:central}
reduce the cases of $3.\mathrm{Suz}$ and $6.\mathrm{Suz}$ to the principal
block of $\mathrm{Suz}$ and the faithful block of $2.\mathrm{Suz}$, respectively. Section~\ref{suzfive:conway}
reduces $\mathrm{Co}_1[3]$ to the principal block of $\mathrm{Suz}$.
This accounts for six further blocks.

For the thirteen Fischer blocks use the preceding calculations
and Appendix~\ref{app:fischer}. The five blocks
$\mathrm{Fi}_{22}[1]$, $3.\mathrm{Fi}_{22}[39,40]$ and
$6.\mathrm{Fi}_{22}[107,108]$ use the principal block of $H_2$.
The two blocks $\mathrm{Fi}_{23}[1,2]$ use
$\mathrm{Fi}_{22}[1]$ and $2.\mathrm{Fi}_{22}[39]$, respectively.
In turn $\mathrm{Fi}_{24}'[1,3]$ use $\mathrm{Fi}_{23}[1,2]$
in this order. Finally $3.\mathrm{Fi}_{24}'[45,46]$ use the
principal block of $\mathrm{Fi}_{23}$ and
$3.\mathrm{Fi}_{24}'[47,48]$ use the principal block of
$\Omega^-_{10}(2)$. The equivalence for the latter block follows
directly from Proposition~\ref{dnew:top}. In each case the
isomorphisms or Morita equivalences at the normalisers give
the required Brauer correspondent.
\end{proof}
\subsection{Blocks $2$ and $8$ of the Baby Monster and block $4$ of the Monster at $p=5$}\label{gr:17.8}
\label{bf:sec}

Use the ordinary and modular character numbers of the GAP Character Table Library~\cite{GAP,CTblLib}. Write $B_i$ for block $i$ of $\mathbb{B}$ and $M_4$ for block $4$ of $\mathbb{M}$, all at $p=5$.

\begin{proposition}\label{bf:main}
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are standard derived equivalences
\[
    B_8 \sim \mathrm{Fi}_{23}[2],\qquad
    B_2 \sim \mathrm{Fi}_{22}[1].
\]
\item There is a standard derived equivalence $M_4\sim B_2$.
\item The blocks $B_8,B_2,M_4$ satisfy~\eqref{eq:brauercompat}.
\end{enumerate}
\end{proposition}

\begin{proof}
In this proof write the functors on left modules, with
$W\mapsto N\otimes_A W$ for a $(B,A)$-bimodule $N$.
\emph{The normalisers.}
Let $D=C_5^2$ and let $E$ be the inverse image in
$\mathrm{GL}_2(5)$ of the stabiliser of a letter in the action
of $\mathrm{PGL}_2(5)\simeq\mathfrak{S}_5$ on five letters.
Let $F=D\rtimes E$.
All subgroups of order $96$ in $\mathrm{GL}_2(5)$ are conjugate.
Indeed the intersection with the scalars has order $4$, since
the projective image has order dividing $120$. A subgroup of
order $24$ in $\mathfrak{S}_5$ is a point stabiliser. The action
on its five cosets is faithful, since no nontrivial normal
subgroup has order dividing $24$, and all automorphisms of
$\mathfrak{S}_5$ are inner. On the six points of the projective
line over $\mathbb{F}_5$ the stabilisers in this subgroup have
order dividing both $24$ and $20$. Thus the orbit has length
$6$ and the scalars give transitivity on $D-\{1\}$.

For the defect groups and normalisers use An and
Wilson~\cite[Table~2 and Lemma~5.2(b)]{AW04} for the Baby Monster
and~\cite[Table~1, Lemma~4.3(d) and Theorem~6.1, Case~4]{AW10}
for the Monster. The blocks $B_2,B_8$ are their blocks
$B_1,B_2$, respectively, and $M_4$ is their $B_1$.
Let $N$ be this Monster normaliser, of order $302400000$, with
commuting normal subgroups $D$ and $K=\mathrm{PSU}_3(5)$. The following
details verify the two actions, since the orders of the factors
of a semidirect product alone do not specify them. In the ordinary
table \texttt{(5\textasciicircum{}2:[2\textasciicircum{}4]xU3(5)).S3} the normal subgroups of
orders $25$ and $126000$ are unique. The orders of the normal
subgroups intersecting $K$ trivially are
\[
                       1,25,50,100,200,400.
\]
For those intersecting $D$ trivially they are $1,126000$.
These orders follow by intersecting kernels of ordinary
characters.
Since $K$ is centreless, $|\Cent_N(K)|\le 400$. As
$|\Aut(K)|=756000$ by the \href{https://brauer.maths.qmul.ac.uk/Atlas/clas/U35/}{ATLAS entry for $K$}, conjugation induces the full group $\Aut(K)$
on $K$. On the other hand $N/K$ splits over the image of $D$ by coprimality.
The kernel of the action of a complement on this image is normal
in $N/K$, because it centralises the image. Its inverse image is disjoint
from $D$ and so equals $K$. It follows that $\Cent_N(D)=D\times K$
and $N/K\simeq F$. The two homomorphisms therefore give
\[
                       N\simeq F\times_{\mathfrak{S}_3}\Aut(K).
\]
Indeed the common quotient is $N/(K\Cent_N(K))$, and the orders
agree. The surjection $F\to\mathfrak{S}_3$ kills $D$ by
coprimality and then the scalars since $\mathfrak{S}_3$ has
trivial centre. It is therefore the quotient of $\mathfrak{S}_4$
by its normal Klein four group up to an inner
automorphism of $\mathfrak{S}_3$. The single involution class in $K$ fuses to $2A$ in the
Monster, by the same tables. Thus for an involution $z\in K$,
$\Cent_{\mathbb{M}}(z)=2.\mathbb{B}$.
Since the involutions of $K$ form one class, $N=K\Cent_N(z)$.
Moreover $\Cent_K(z)/\langle z\rangle\simeq\mathfrak{S}_5$,
as in the unitary action below. This group is complete.
Consequently $\Cent_{\Aut(K)}(z)/\langle z\rangle$ is
$\mathfrak{S}_5\times\mathfrak{S}_3$, by splitting off the inner
action. Thus the normaliser in the Baby Monster is $F\times\mathfrak{S}_5$.
Passage to the quotient is onto on normalisers because $D$ is
characteristic in $D\times\langle z\rangle$. In particular the
map from the factor $F$ onto $\mathfrak{S}_3$ includes the coset
outside $\mathfrak{A}_3$ on restriction of the action.

The following ordinary characters of the normalisers restrict to the
characters of defect $0$ on the indicated factors of the centralisers,
with $D$ in their kernels.
\[
\begin{array}{c|ccc}
  & B_2 & B_8 & M_4\\ \hline
 \text{ordinary character of the normaliser}&6&7&18\\
 \text{degree on the centraliser factor (defect $0$)}&5&5&125
\end{array}
\]
In the order of the table take the permutation modules on
the cosets of $2.{}^2E_6(2).2$, $\mathrm{Fi}_{23}$ and $2.\mathbb{B}$.
Their block projections have ordinary characters $5,27,21$,
respectively, by restriction of the ordinary characters to these
subgroups and scalar product with the trivial character.
Endomorphisms lift by the orbit bases for permutation modules
and passage to direct summands. Thus each reduction has
endomorphism algebra of dimension $1$. All three modules are
self-dual, as are all the simple modules in the three blocks,
since the ordinary restrictions to $5$-regular elements are
real and span the spaces of Brauer characters. A simple
quotient embeds by duality, so each reduction is simple.
The $5$-parts of the degrees are $5^4,5^4,5^7$, respectively,
forcing vertex $D$ by divisibility.

Restrict each lattice to the normaliser and project onto a
block under consideration there. Divide the ordinary value
at $1\ne u\in D$ by the degree of the corresponding character
of defect $0$ in the table, before reduction. This is the
trace of $u$ on the image of a primitive idempotent of the
matrix algebra of that
factor. Modulo $5$ it gives the dimension of the Brauer quotient
of this image at $D$, since the restriction to $D$ is a
permutation lattice and every nonsingleton orbit contributes
$0$ or a multiple of $5$. The values before reduction are
$(11,5)$ and $(85,92)$ for the two Baby Monster characters in
local block order $2,3$, and $691$ for the Monster character
in local block $2$. In each case a nonzero residue gives a
nonzero Brauer quotient, hence singles out the Brauer
correspondent. The resulting local block numbers are $2,3,2$.

The Green correspondents lift to ordinary characters $6,70,18$,
respectively. Indeed the Brauer quotients are direct summands
of permutation modules on the $D$-fixed cosets. The Green
correspondents are trivial source modules of vertex $D$
on the normaliser, hence summands of its permutation
module on cosets of $D$. They are therefore trivial on
$D$, equal to their Brauer quotients, and simple since
the local block modulo the augmentation ideal of $kD$
is semisimple. For the first two
subgroups $D$ is Sylow, so the normaliser acts transitively
on these cosets. In the first case the subgroup centralises
a $2A$-involution in $\mathbb{B}$. A transposition of the
$\mathfrak{S}_5$ factor has this class by the fusion to
$\mathbb{B}$. Its stabiliser in the normaliser is
$F\times\mathfrak{S}_2\times\mathfrak{S}_3$, which gives the
character $6$ with trivial $F$-action by the permutation character
on subsets of size $2$. In the second case take the class
fusions from \texttt{2xFi22N5} to
\texttt{5\textasciicircum{}2:4S4xS5} compatible with both
fusions to $\mathbb{B}$. For each of the two resulting maps
the only irreducible character in block $3$ of the normaliser
that is trivial on $D$ and whose restriction contains the
trivial character is $70$. It has degree $10$ and restricts
on $\mathfrak{S}_5$ to twice the restriction of character $7$.
For the Monster the fixed cosets are the
involutions in $\Cent_{\mathbb{M}}(D)$, a single $K$-orbit.
The two orbits of $\Cent_K(z)$ on the unitary points, of
sizes $6,120$ as shown below, are preserved by
$\Cent_N(z)$. Thus the augmentation character has a
one-dimensional space of $\Cent_K(z)$-invariants fixed by
$\Cent_N(z)$. This extension factors through $\Aut(K)$.
Of the characters of $N$ of degree $125$, precisely $18,19$
have the normal subgroup of order $400$ in their kernels. On the elements
of order $4$ mapping to transpositions of $\mathfrak{S}_3$ their
values are $5,-5$, respectively, by the ordinary table. Such
elements exist and their $F$ components have order $4$. The image in $E$
cannot have order $2$, since an involution in $\mathrm{GL}_2(5)$
has square determinant and hence maps into $\mathfrak{A}_5$ in
$\mathrm{PGL}_2(5)$. One may keep such an $F$ component and lift its
transposition by a conjugate of the field involution. In an orthonormal basis the field involution
fixes the points of a nonsingular conic over $\mathbb{F}_5$, hence
six points. This gives character $18$.

In $M_4$ the Steinberg module of $K$ extends to $\Aut(K)$
by the augmentation summand on the $126$ isotropic points.
In general let $L$ be the direct factor of $\Cent_N(D)$ carrying
the character of defect $0$. Given an extension $\rho$ to
its inertia group $N$, and writing $\bar x=xL$, the map
\[
     x\longmapsto \rho(x)\otimes\bar x\qquad (x\in N)
\]
induces an isomorphism from $kNe$ to a matrix algebra over
$k[N/L]$, where $e$ is the block idempotent of $kL$ corresponding
to the character of defect $0$. Indeed the image of $kLe$ is
the full matrix algebra, and the cosets then give all
the homogeneous components with the stated
multiplication. This proves that the three local blocks are
matrix algebras over $kF$. The same holds for the two Fischer
blocks, whose normalisers are $F$ and $F\times C_2$ respectively
for $\mathrm{Fi}_{22}$ and $\mathrm{Fi}_{23}$, the latter with
the negative central character. There is no further decomposition into blocks of
$kF$, since $D$ is normal and self-centralising in $F$.

\emph{The summands of the restriction bimodules.}
The following argument determines these summands. Using the entire restriction
matrix can change the resulting character. For
$\mathrm{Fi}_{23}\le\mathbb{B}$ the Brauer quotient of the
projected restriction bimodule at $\Delta D$ is the projection of
$k[D\times\mathfrak{S}_5]$ by the block idempotents of the
two centralisers. Remove the factor $kD$ and the matrix
algebras of the blocks of defect $0$. What remains, up to
duality, is the specified $C_2$-eigenspace in the module of
dimension $5$ for $\mathfrak{S}_5$, with the simultaneous
action of the normalisers inducing the same automorphism of $D$.
The two compatible fusions give the same restriction,
tabulated below with ordinary character numbers in
\texttt{2xFi22N5}.
\[
 \begin{array}{c|cc}
 &+&-\\ \hline
 6&1+19&20\\
 7&19&4+20
 \end{array}
\]
Characters $1,4$ are linear and characters $19,20$ have degree $2$.
The central involution has values $1,-1,2,-2$ in the order
$1,4,19,20$.
Indeed, modulo $\Delta D$, the group acting on this Brauer
quotient has normal $5$-subgroup $(D\times D)/\Delta D$.
Using the extensions of the two characters of defect $0$ as
above removes the matrix algebras and leaves the semidirect
product of this $5$-subgroup by $E$. On restriction to $(D\times D)/\Delta D$
the module is a sum of copies of the regular module, hence is projective
over the semidirect product by coprimality.
Its indecomposable summands are determined by their heads,
obtained by factoring out the augmentation ideal of this
normal subgroup.
Thus by Brou\'e~\cite[Theorem~3.2]{Broue85} there is a unique
summand of vertex $\Delta D$ whose Brauer quotient restricts
to a single copy of the Morita bimodule for the centralisers,
for $B_2$ with the principal block of $\mathrm{Fi}_{23}$ and
for $B_8$ with its second block. The summand is self-dual,
since taking duals preserves the projected permutation
bimodule and this multiplicity.

Here are details at a line $Q<D$. Write $X$ for the chosen
summand. Its Brauer quotient at $\Delta Q$, restricted to
the centralisers, is a sum of modules $kQ\boxtimes U$. Here
$kQ$ is the regular bimodule and $U$ is an indecomposable
summand of the restriction bimodule for the corresponding
blocks of the complementary factors $\mathrm{HS}.2$ and
$\mathfrak{S}_7$. Such a tensor product is indecomposable
since the two endomorphism algebras are local with residue
field $k$.
Indeed the fixed elements in the group basis are the elements
of the centraliser. The $\mathfrak{S}_7$ factor maps trivially
to $Q$ by abelianisation. The blocks of the complementary
factors have defect group $D/Q$, since the Brauer pairs
under the maximal pairs at $D$ have centraliser defect group
$D$. At $Q$ these are the only pairs for the respective
blocks. Indeed every such pair lies under a conjugate of
a maximal pair, and the normaliser of the maximal pair is
transitive on the nonidentity elements of $D$. Two elements
conjugating a specified generator to the same element differ
on the source side by an element of its centraliser.

No projective $U$ occurs. Otherwise the restriction would
have a projective summand modulo $\Delta Q$. Inducing back
would give a projective summand in a sum of twists of
$X(\Delta Q)$ by linear characters, since the common group of
automorphisms of $Q$ is cyclic of order $4$. This contradicts
Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85}, since $X$ is indecomposable of
vertex $\Delta D$. Each remaining $U$ has vertex
$\Delta(D/Q)$ up to conjugacy. In fact projectivity on each
side gives injective projections of the vertex to both factors,
and the normalisers induce all four automorphisms of $D/Q$
on both sides. The latter follows
also from the stabiliser in $E$ of a generator of $Q$,
of order $4$, acting faithfully on $D/Q$ by coprimality.
Transitivity of Brauer quotients and the multiplicity $1$
at $\Delta D$ now leave just one $U$. Its Brauer quotient at
$\Delta(D/Q)$ induces a Morita equivalence, since adjoining
the regular $kQ$-bimodule gives the single copy of the
equivalence between the centraliser blocks at $D$.
In particular $U$ is self-dual.

The tensor argument applies first to $U$, then to $X$.
In either case write $Y$ for the bimodule and $P$ for the
common defect group. At $\Delta R$, $1\ne R\le P$, the Brauer
quotient of $Y\otimes Y^\vee$, with tensor product over the
middle block, is the tensor product of the two Brauer quotients
over the middle centraliser block. Indeed in
Boltje--Perepelitsky~\cite[Theorem~7.5(b)--(d), (10)--(11)]{BP} there is just one contributing
orbit under the middle group. A contributing graph is conjugate
to a subgroup of $\Delta P$ by the vertex condition.
For $R=P$ both normalisers give the same automorphisms, and
for $|R|=5$ both are transitive on generators of subgroups
of order $5$ in $P$. Thus the conjugation on the first side
can also be realised on the middle side. The centraliser blocks
are unique as above. If $Y(\Delta R)$ gives a Morita equivalence,
then evaluation gives the regular bimodule of the corresponding
block of the centraliser. For $R=P$ this is an isomorphism also for the
normaliser of $\Delta P$. In the simultaneous action choose
a middle element giving the same automorphism of $P$.
It cancels in evaluation, which uses the conjugation-invariant
symmetrising form on the group algebra.

By Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85} at $\Delta P$ this gives the regular
block bimodule as a summand of $Y\otimes Y^\vee$. Once the
Morita equivalence holds at every nontrivial $R$, every other
summand is projective. Indeed a nontrivial vertex would be
conjugate to some $\Delta R$ by the same argument on graphs
and would contribute further to that Brauer quotient.
The argument applies in reverse as well. This proves stable
equivalence of Morita type for $U$.

In fact $U$ gives a Morita equivalence. For the blocks with
cyclic defect group here and in the Monster calculation below,
the Brauer tables give four self-dual simple modules. Multiplying
the transpose of each decomposition matrix by the matrix gives
diagonal entries $2$ and off-diagonal entries $1$ along a path
on four vertices and $0$ elsewhere. In the basic algebra
the radical of each diagonal corner therefore equals its
socle. Products of radical maps through three distinct vertices
vanish, since there is no triangle. Thus the radical square
lies in the socle. An indecomposable nonprojective module is
annihilated by the socle, since otherwise a map from an
indecomposable projective is injective on its simple socle
and splits. For a nonsimple such module the radical equals
the socle, as a simple submodule outside the radical splits
off. The top and socle have opposite parities along the path.
Indeed lifts of the even part of the top generate a module
with radical supported on odd vertices and conversely, giving
a direct sum. This excludes self-duality. Since $U$ is
self-dual and projective on each side, its tensor functor
commutes with duality. Thus each simple module has image
isomorphic to a simple module in the stable category.
Both blocks have positive defect, and $U,U^\vee$ are
indecomposable with nontrivial vertex. Since $k$ is algebraically
closed, Hu--Xi~\cite[Proposition~3.3(4),(1)]{ar14127301}
gives a Morita equivalence. This gives the equivalence at
each line for $X$, completing the tensor argument for $X$.

\emph{Projective characters.}
The intermediate character computations separate
the determination of the multiplication from the choice of a
derived functor. An ordinary character number in square brackets denotes a
lift with that character, lists denoting sums. Use
projective characters obtained by induction and tensor products,
and Brauer characters. When the rank of the pairing matrix
$W$ is the number of simple modules, write $W=\sum_i u_i v_i$
in the dual simple and projective bases, with $u_i$ a column
and $v_i$ a row. Each $u_i$ is bounded by a column and each $v_i$
by a row of $W$. Thus it suffices to enumerate all nonnegative
integral vectors within those bounds. Require nonnegative
integral ordinary multiplicities for the projective characters,
nonnegative integral pairings with the given lists, and
pairing $\delta_{ij}$ of the proposed simple character at
$i$ with the proposed projective character at $j$. This includes every possible decomposition matrix. The following argument gives the enumeration for
$2.{}^2E_6(2)[79]$ explicitly to make clear that the determination
of the possible characters precedes any use of the equivalence
with $B_8$ in Appendix~\ref{app:coverd}.

Use the twenty ordinary restrictions and the following
projective characters, always projecting onto $79$. First
tensor the ordinary character numbered $j$ with each character of defect $0$ in the
second column.
\[
\begin{array}{r|l}
 j&\text{characters of defect $0$}\\ \hline
2&138,143,148,151,156\\
127&5,18,30,31,34,35,36,40,41,44,46,47,50,51,53,54,56,58\\
128&5,14,17,18,25,27,28\\
129&5,13\\
130,131&5
\end{array}
\]
Next use the library fusions to induce the projective covers of
the simple modules numbered $91,93$ for $2.F_4(2)$ and
$89,96,97,98,99,100,105,109,111,114$ for $2\times F_4(2)$. The resulting $46$ projective
characters have rank $16$, as do the twenty ordinary restrictions
to the $5$-regular classes.

At rank $m$ a nonzero character on either list orthogonal
to $m-1$ independent characters on the opposite list is a
multiple of a single basis character. Indeed the
coordinates on the two sides are nonnegative in dual bases.
It is a basis character if the pairings have greatest common
divisor $1$, or, on the projective side, if the ordinary
coefficients have greatest common divisor $1$. For every
distinct pair so obtained with pairing $1$, subtract these
two characters from the respective lists
with multiplicities obtained by pairing with the character
on the other side. Omit zeros and repetitions. Iteration removes
$1,1,1,2,2$ pairs, leaving rank $9$ with three further
indecomposable projectives known.

Choose nine independent remaining projectives in order of
increasing squared norm, resolving ties by the above order.
Their squared norms are $3,3,3,9,10,13,28,29,45$.
For each, enumerate the nonzero integral vectors bounded below
by zero and above by its ordinary multiplicities, vanishing
on $5$-singular elements and orthogonal to the seven removed
simple characters.
Require nonnegative pairings with the remaining Brauer
characters, at most $1$ with those already known to be
simple. Discard vectors dependent on the three known
projectives unless equal to one of them. This gives $165$
distinct vectors. Express each of the nine chosen projectives
as a sum of these vectors, allowing repetitions. Take unions
of the sets of summands, including the three known projectives,
discarding dependent sets and sets of size greater than $9$.
Every required column must occur since the nine characters
span. Requiring all remaining projectives to be nonnegative
integral combinations leaves four matrices up to column
order. These are the two lists in Appendix~\ref{app:coverd}
and the same lists with $153,164$ omitted from column $10$.
Tensoring each column by ordinary character $2$ and projecting
back must again give a nonnegative integral combination of
columns. With either omission the product of the shortened
column $10$ by character $2$ has coefficient $-1$ on column
$11$, supported on $137,160,194$. This excludes both omissions.

The change of projectives between the two possibilities is
$P_{16}\mapsto P_{16}+P_2$ and the dual change is
$S_2\mapsto S_2-S_{16}$. Thus the larger projective and
the original $S_2$ are genuine in either case.
For $2.{}^2E_6(2).2$ the quotient character interchanges
the covering blocks $106,107$ and both sets of ordinary
characters restrict bijectively to those of $79$. Projection
onto $107$ is an algebra isomorphism from $79$, since $79$ is
the fixed algebra of the twist $\alpha$ by the quotient
character on the sum of the covering blocks. The inverse
is $y\mapsto y+\alpha(y)$.

Further restrictions on these lists are as follows. Denote by
$V_i^\pm$ the trivial source modules with vertex $Q$ corresponding
to the $i$th indecomposable projective module of $\mathrm{HS}.2$
tensored with the trivial or quadratic character of the $C_4$
in $\Norm_{\mathbb{B}}(Q)/Q$, respectively.
The indices $i$ are taken separately in the two blocks.
$\Omega^4 V_i^-\simeq V_i^+$ and conversely. On $5{:}4$
the second syzygy twists a simple module by a faithful character
of $C_4$, by the five
layers of each indecomposable projective. Tensor with the
projective for the complementary factor. Restriction
commutes with syzygies up to projectives and Green
correspondence singles out the summand of vertex $Q$.
The fourth minimal integral syzygy is also the unique
lift of the other summand as a $5$-permutation lattice. Indeed
$\Omega^2_{\mathcal{O} Q}\mathcal{O}\simeq\mathcal{O}$,
and induction commutes with syzygies up to projectives.
Thus four syzygies preserve $\mathcal{O}[\mathbb{B}/Q]$
up to projective summands. Minimality excludes projective
summands in the fourth syzygy, and $5$-permutation modules
lift uniquely as $5$-permutation lattices.
Hence for the first four minimal covers $Q_0,\ldots,Q_3$
from $V$ to $V'=\Omega^4 V$ there is
the ordinary character identity
\begin{equation}\label{bf:line}
                   Q_2-Q_1=V-V'+Q_3-Q_0 .
\end{equation}
Let $e$ be the sum of the remaining primitive idempotents
in a basic algebra $A$. For a simple $S$ with $eS\ne0$,
restriction gives an injection
$\Hom_A(W,S)\to\Hom_{eAe}(eW,eS)$, since $eS=S$.
This bounds each such head multiplicity from above.
If $e$ supports the whole head, then a minimal projective cover
restricts to a minimal projective cover since
$e\operatorname{rad}(A)e=\operatorname{rad}(eAe)$.

The stable equivalences on corners enter the calculation as follows.
For symmetric algebras $A,B$ write $N$ for the
$(B,A)$-bimodule and $M$ for its inverse in the stable
category, removing projective bimodule summands. To delete
pairs of corresponding simples take the complementary
idempotents $e,f$. The resulting equivalence of Morita
type is given by $fNe$ and $eMf$, by
Hu--Xi~\cite[Lemma~3.4]{ar14127301}. The hypotheses on simples hold in both
directions. The algebras are split with no semisimple
summand. For corners this follows also from the nonzero
radical endomorphism of each projective given by projection
to its head followed by inclusion of its socle.

To apply this equivalence to restrictions of modules, note
first that by Hu--Xi~\cite[Lemma~3.1(5),(6)]{ar14127301} the
deleted simples correspond as modules. Thus $fN$ belongs to
$\operatorname{add}(eA)$ on the right, since tensoring
with any deleted simple gives zero. Consequently
\[
       fNe\otimes_{eAe} eW\simeq f(N\otimes_A W)
\]
by multiplication. If $W$ has no projective summand, then any
projective summand of $N\otimes_A W$ belongs to
$\operatorname{add}(Bf)$. Indeed a projection onto a
deleted simple through such a summand would correspond
under adjunction to a nonzero map from $W$ to the corresponding simple $A$-module
factoring through a projective. Such a map would split off
a projective cover from $W$. For a deleted projective
$P_i$, adjunction against the deleted simples gives
$N\otimes_A P_i\simeq P'_i\oplus R$ with $P'_i$ the
corresponding projective and $R\in\operatorname{add}(Bf)$.
Hence $eP_i$ and $fP'_i$ correspond in the stable categories.

Determine the following correspondences of simple modules
and the characters of certain $5$-permutation lattices.
For the first five pairs in $B_2$ and the
subsequent restriction to a corner use the functor through $\mathrm{Fi}_{23}$
to $\mathrm{Fi}_{22}$ of Section~\ref{spfi:sec}. On the
$\mathrm{Fi}_{22}$ side the first five simple modules are $1,2,3,4,11$.
They correspond in order to $5,9,40-5,18,54-9$ for $\mathbb{B}$,
where the differences denote restrictions to $5$-regular elements.
For the two stable equivalences with
$\mathrm{Fi}_{23}$, the first two pairs in each case are as follows. The table gives ordinary lifts for $\mathbb{B}$ and Brauer character numbers for $\mathrm{Fi}_{23}$.
\[
\begin{array}{c|cc}
 B_2&5\mapsto1&18\mapsto5\\
 B_8&27\mapsto2&44\mapsto9
\end{array}
\]

\emph{The first two pairs in each Fischer comparison.}
The following calculation verifies the table independently of the decomposition matrices of the Baby Monster
blocks. It uses the ordinary and Brauer tables, decomposition matrices and class fusions
in~\cite{CTblLib}. Write $J=2.\mathrm{Fi}_{22}$, $H=\mathrm{Fi}_{23}$ and
$L=2.{}^2E_6(2).2$. Use $J$ as a subgroup of $H$ and of the subgroup $2.{}^2E_6(2)$
of $L$. In each inclusion the two groups have a common Sylow $5$-subgroup $D$.

For the simples of $H$ numbered $2,5$ restriction and projection to blocks $39,1$ of $J$
give respectively the simples $60,4$ of dimensions $352,1001$. Indeed the full rows of
composition factors, with repetitions, are
\[
              (1,1,3,60),\qquad (4,8,60,60,68).
\]
On restriction of these two $J$-simples to $C_2\times(\Omega_8^+(2){:}\mathfrak{S}_3)$
the respective rows in the full Brauer table are $(6,32)$ and $(3,29,39,51)$. Only $6,3$
survive the projections of Section~\ref{spfi:sec}, respectively. These are the
standard module for $\mathfrak{S}_3$ with nontrivial central character and the sign
module with trivial central character. Both are trivial source modules.
The inverse equivalences of stable categories in that subsection
are induced by direct summands of induction, so all four simples
are trivial source modules. At $\Delta D$ the Brauer quotients
of the bimodules are the regular bimodules of the corresponding
blocks of the common centraliser. Thus the comparisons preserve
the action of the common normaliser on the Brauer quotients.
The simples $2,5$ for $H$ therefore have Brauer quotients with characters $20,3$ of
\texttt{2xFi22N5}, by restriction from the triality subgroup.

For the simple numbered $9$ for $H$ take $U=\mathrm{O}_8^+(3).3.2\le H$. Induction of its
nontrivial linear character and projection to block $2$ give ordinary character $9$ by
Frobenius reciprocity, with irreducible reduction numbered $9$. Take $D\le U$. The group
$U$ has a single class of elements of order $5$, so $\Norm_U(D)$ is transitive on the
nonidentity elements of $D$ by Sylow fusion. Its order divided by $25$ divides $192$, is
divisible by $24$ and is congruent to $|U|/25$ modulo $5$ by the Sylow congruence. This
gives $96$. The central involution of $\Norm_H(D)$ does not lie in $U$, since the only
conjugacy class of $U$ over $2A$ has centraliser order $9\,170\,703\,360$, which is not
divisible by $25$. Hence $\Norm_U(D)$ is the graph of a homomorphism $F\to C_2$ in
$F\times C_2$. In the order trivial, nontrivial, the two graphs give $1,0$ possible
class fusions from \texttt{Fi22N5} to $U$ compatible with the maps into $H$. Use
\texttt{PossibleClassFusions}, allowing for each class only those classes of $U$ with
the same image in $H$. Along the first graph the linear character of $U$ agrees with
character $4$ of $\Norm_H(D)$. Taking the $D$-fixed cosets in induction gives induction
from the graph, since $D$ is Sylow in $U$. Its component with nontrivial central
character is therefore $4$.

Next construct the modules for $\mathbb{B}$ with characters $18,44$. Restriction of
ordinary character $\theta$ numbered $190$ of $L$ to $J$ gives characters $66,68$ of
degrees $352,2080$, in blocks $39,41$, respectively. Both have irreducible reductions
and are the only ordinary lifts of these reductions, by the decomposition matrix. The
first reduction is the simple $60$ just treated. The second belongs to a block with
cyclic defect group $Q$. The normaliser of $Q$ in $J$ is $5{:}4\times\mathfrak{S}_5\times
C_2$ by Section~\ref{spfi:sec}. In the four blocks of defect $1$ numbered $3,4,5,6$
the restriction of this second reduction has composition rows
\[
  (0,0,0,0),\quad(14,13,16,13),\quad(0,0,0,0),\quad(32,29,30,29).
\]
Every nonprojective indecomposable in these blocks has vertex $Q$, since $Q$ is normal
and has order $5$. There is at most one such summand in the restriction by Green
correspondence. After removal of the matrix factor, each block
is the algebra of $5{:}4$, whose indecomposable projectives
are uniserial of length $5$. As the sum of the entries in
the second row is $56$, this row must contain the
nonprojective summand. Its length is less than $5$ and
congruent to $56$ modulo $5$, hence is $1$. Its source is
therefore trivial, as is that of the simple of dimension $2080$.

A lattice for $\theta$ over a splitting complete discrete valuation ring restricts to
the sum of the two lattices given by the two block projections. Each is the
$5$-permutation lattice lifting its reduction. Indeed this lift has the unique ordinary character above, and two
lattices with the same irreducible ordinary character and simple reduction are
isomorphic by scaling an inclusion to be nonzero on reduction. Thus the lattice for
$\theta$ is a permutation lattice on $D$ and hence a $5$-permutation lattice for $L$. Its
exterior square tensored with the nontrivial linear character of $L$ has character $21$
by the exterior square formula. This too is a $5$-permutation lattice, since the stabiliser
in a $5$-group of an unordered pair fixes its entries individually.

On induction from $L$ the projections of $\theta$ to $B_2,B_8$ have characters $5,44$,
and the projection of character $21$ to $B_2$ has character $18$, all by ordinary
reciprocity. Let $A$ be the Brauer quotient at $D$ of the reduction of the lattice for
$\theta$. It is irreducible of dimension $2$ on $\Norm_J(D)$ by the calculation for
$352$, since the other summand has smaller vertex. The projection with character $5$
reduces to the simple already found. Its quotient at $D$ has character $6$ in the Baby
Monster normaliser. As before induction on fixed cosets is induction from
$\Norm_L(D)=F\times\mathfrak{S}_2\times\mathfrak{S}_3$. Reciprocity now gives $A$ as a
constituent of the restriction of character $6$. In particular $F$ acts trivially on
$A$, and $A$ is self-dual since all simples of $\mathfrak{S}_2\times\mathfrak{S}_3$ are
self-dual. The reduction for $\theta$ is indecomposable since endomorphisms lift for
$5$-permutation modules and $\theta$ is irreducible. Thus it is self-dual by Brou\'e
correspondence~\cite[Theorem~3.2]{Broue85}. Its exterior square and the twist are
self-dual as well. Consequently the reductions with characters $18,44$ are self-dual
with endomorphism algebra $k$ and are simple by the argument for character $5$ above.

Both have vertex $D$ by their degrees. At $D$ the quotient for character $44$ has
trivial $F$-action by induction from $A$, so has character $7$. For $18$ the exterior
square on the quotient is $\bigwedge^2 A$ by the same argument on unordered pairs. Hence
the $F$-action on the quotient for $18$ is through a real linear character. It is
nontrivial by uniqueness in Brou\'e correspondence, since $5$ already gives the trivial
action in $B_2$. There is just one nontrivial real linear character of $F$, by the table
of \texttt{Fi22N5}.

Finally, for trivial source modules of vertex $D$, the formula above for the
Brauer construction of a tensor product gives the tensor product of their quotients
at $D$ with the chosen bimodule quotient at $\Delta D$ over the
corresponding centraliser. After removal of the matrix factors the selected characters
are $1,4$ of $\Norm_H(D)$ for $B_2,B_8$ respectively, by the table of restrictions of
the roots. In particular the two $B_2$ quotients give $1,3$, and the quotient for $44$
gives $4$. For $27$ the quotient has character $70$, the product of $7$ with $64$ in the
Baby Monster normaliser. Under either compatible fusion the latter factor restricts to
$19$ and its product with $4$ is $20$. This gives all four pairs by Brou\'e
correspondence, since the image of a simple under the indecomposable bimodule is
indecomposable and nonprojective by Hu--Xi~\cite[Lemma~3.1(5),(6)]{ar14127301}.

It is also possible to determine the pair involving $40-5$ without a decomposition matrix for
$B_2$. Write $G=\mathrm{Fi}_{22}$, $\psi_i$ for its ordinary characters and $\chi_i$ for
those of $\mathbb{B}$. Let $\mathcal{T}$ be the functor from the principal block of $G$ to
$B_2$ inverse stably to the comparison through $H$, omitting all projective bimodule
summands from the composite. The functor and its adjoint preserve $5$-permutation modules
and do not increase the orders of vertices, by induction and restriction, with inflation
across the central group of order $2$. They commute with duality. Indeed the bimodules
are self-dual as modules for the direct products and deleting projective summands
preserves this property. $\mathcal{T} k=S$ with character $\chi_5^\circ$, by the
first pair and projected restriction to $J$.

The projection $W$ of $k[\mathbb{B}/(2^{1+22}.\mathrm{Co}_2)]$ to $B_2$ has character
$\chi_5+\chi_{40}$ on its lift as a $5$-permutation lattice, by the ordinary fusion. The subgroup
contains no conjugate of $D$, as shown below using the character of degree $23$. Thus
$W$ has no summand of vertex $D$. A proper splitting would lift and give a summand with
character $\chi_5$, whose reduction is $S$ of vertex $D$. Moreover the value of the sum
at $5A$ is $1000$, so $W$ is nonprojective. It has a line $Q$ as vertex. Reduction of
homomorphisms between $5$-permutation lattices gives $\dim\Hom(W,S)=1$.
This map is nonzero in the stable category, since a map onto a simple factoring
through projectives would split off its projective cover.

Consequently the nonprojective part of the image of $W$ under the adjoint functor
is an indecomposable trivial source module with vertex a line and with quotient $k$. All lines are conjugate in $G$.
In $k[G/Q]$ there is a unique summand $V$ with quotient $k$ by reciprocity, so this is
the image under the adjoint functor up to projectives. Take $Q$ Sylow in $2.\mathrm{U}_6(2)\le G$.
As $|2.\mathrm{U}_6(2):Q|$ is prime to $5$, the permutation module on
the cosets of $2.\mathrm{U}_6(2)$ is a direct summand of
$k[G/Q]$. It has a trivial quotient, so contains $V$. The
principal block part of its ordinary character is $\psi_1+\psi_3$ by the fusion
in~\cite{CTblLib}. The lift of $V$ contains $\psi_1$ by reduction of Hom and cannot have
character $\psi_1$ alone by its vertex. Hence it has character $\psi_1+\psi_3$ and is
self-dual by uniqueness of the summand containing $\psi_1$. The third ordinary row
reduces to the sum of Brauer characters $1,3$. Thus $V$ has layers $k/T_3/k$, where
$T_3$ is the simple numbered $3$. Indeed the simple of multiplicity $1$ could occur in
the head only if it also occurred in the socle and split off.

$\mathcal{T} V\simeq W$ in the stable category. The argument for modules
with three semisimple layers in the comparison with the Monster below excludes
any projective summand of $\mathcal{T} V$. It uses only the stable equivalence
of Morita type, the absence of projective bimodule summands and the simplicity
of the image of the head and socle. On lifting the $5$-permutation modules
and bimodule to $5$-permutation lattices, the image of
$\psi_3-\psi_1$ is therefore $\chi_{40}-\chi_5$, by subtracting twice the trivial
character from the character of $V$ before applying the functor. Both virtual characters
have squared norm $2$. The formula obtained by adjunction and proved below for the same class of
functors gives $\dim\End(\mathcal{T} T_3)=1$. Since this module and all its simple
quotients are self-dual, it is simple.

\emph{The simple with character $\chi_9^\circ$.}
The reductions of $\chi_9,\chi_{14}$ are simple. For a short verification induce the
following characters of defect $0$ to $\mathbb{B}$ and take their $B_2$ parts.
\[
\begin{array}{c|l}
 L&10,24,25,30,31,32,40,41,44,45,46,50,57,77\\
 2^{1+22}.\mathrm{Co}_2&312\\
 2^{2+10+20}.(M_{22}.2\times\mathfrak{S}_3)&9
\end{array}
\]
The $16$ rows of ordinary multiplicities have rank $16$, the rank of the ordinary
restrictions to $5$-regular classes. In the columns of $\chi_9,\chi_{14}$ they are zero
except for a single $1$, in rows $312,57$ of the indicated subgroups respectively. Hence
the assertion follows by the dual basis argument above.

Write $\eta_i$ for the ordinary characters of $H$ and $T_i$ for its simple modules. Let
$\mathcal{X}$ denote the functor from $B_2$ to the principal block of $H$. Compute
the character on a $5$-section, allowing arbitrary lattices as arguments of the functor.
Let $\mu$ be the character of the $5$-permutation lattice lifting the bimodule,
with $(h,g)$ acting by $m\mapsto hmg^{-1}$. For an ordinary character $\chi$ of $B_2$,
the character of its image at $ux$,
where $1\ne u\in Q$ and $x$ is $5$-regular in $\mathfrak{S}_7$, is
\[
 \frac{1}{|\mathbb{B}|}\sum_{g\in\mathbb{B}}\mu(ux,g)\chi(g).
\]
The $5$-part of $g$ must be conjugate to $u$ for a nonzero contribution, by the vertex
and the fusion of the nonidentity elements of $D$. Conjugating this part to $u$ replaces
the denominator by $|\Cent_{\mathbb{B}}(Q)|$. For $g=uy$ the value of $\mu$ is
the value at $(x,y)$ of the Brauer character of the quotient at $\Delta Q$.
The regular $kQ$ factor cancels $|Q|$ in the denominator. Thus the remaining sum
applies the Morita equivalence of the two blocks with cyclic defect groups to the
section $y\mapsto\chi(uy)$. Indeed the trace of the bimodule for fixed $x$ on the second
factor is a linear combination of projective characters, by splitting into
$x$-eigenspaces. Its pairing over the $5$-regular elements with an irreducible Brauer
character computes the trace on the tensor product by projective character duality.

In the respective table orders for $\mathrm{HS}.2[2]$ and $\mathfrak{S}_7[1]$ the
sections of $\chi_5,\eta_1$ are both $(1,0,0,0)$. The unique permutation respecting
these rows and the Cartan matrices is $v\mapsto(v_1,v_4,v_3,v_2)$. Use the fusions
from \texttt{5:4xHS.2} and \texttt{5:4xS7}. The section of $\chi_9$ is $(0,1,0,0)$. For
$Y=\mathcal{X}(\chi_9^\circ)$ the ordinary character of its lift is bounded by the
principal block part of restriction. Its coefficients at $1,5$ are zero by adjunction
against the corresponding simples, since the reduction of the space of lattice homomorphisms embeds in the space of homomorphisms after reduction. The
remaining upper bounds $b_i$ and sections are as follows.
\[
\begin{array}{c|rrrrrr}
i&3&10&20&26&30&35\\\hline
b_i&3&2&3&1&1&1\\
 &0&1&1&0&-1&-1\\
 &0&1&0&-1&0&0\\
 &0&0&1&0&1&0\\
 &1&0&1&1&0&0
\end{array}
\]
Requiring section $(0,0,0,1)$ leaves $\eta_3$ and $\eta_{10}+\eta_{26}+\eta_{35}$.

To exclude the sum, note that $\mathcal{X} W$ is the summand of $k[H/Q]$ with trivial
quotient, by the same reasoning as for $V$. Here $W$ has layers
$S/(\chi_{40}-\chi_5)^\circ/S$ by exactness, so the argument for three semisimple layers
again excludes projective summands in the image. The coset character for $\mathfrak
{S}_3\times\mathrm{O}_7(3)\le H$, with Sylow subgroup $Q$ at $5$, bounds its character by
$\eta_1+\eta_{10}+\eta_{26}$. All three are needed since the section of
$\chi_5+\chi_{40}$ is $(2,1,0,0)$ before the permutation. Thus $K=\mathcal{X}((\chi_{40}-\chi_5)^\circ)$ has Brauer character
$(\eta_{10}+\eta_{26}-\eta_1)^\circ$ and composition factors $2T_{10}+T_{26}$.
It is self-dual and indecomposable, so its head and socle are $T_{10}$. Here
and in the alternative for $Y$ below, all the composition factors in question
are self-dual by the Brauer table.

If the sum occurs for $Y$, its factors are $2T_{10}+T_1+T_{20}+T_{26}+T_{35}$. Again the
head and socle are $T_{10}$. Applying the formula obtained below by adjunction with two different
simples in the two variables gives
\[
 \dim\Hom(Y,K)
 =\langle\eta_{10}+\eta_{26}+\eta_{35},\eta_{10}+\eta_{26}-\eta_1\rangle
    -\langle\chi_9,\chi_{40}-\chi_5\rangle=2.
\]
Every such map factors through projectives, since the two source simples are
distinct. Hence its image lies in the radical of $K$, since otherwise a projective cover
would split off $Y$. The head of this radical is $T_{26}$, so in fact every such map has
image in the socle of $K$. This gives dimension at most $1$. Consequently $Y=T_3$.
Projected restriction to the principal block of $J$ gives the simple numbered $2$, by
the Brauer tables. This proves the second pair for $G$, and projected restriction of
$T_5$ to $J$ proves the fourth.

\emph{The fifth pair for $G$.}
Recall a consequence of the path with four edges used above. In a $5$-block of
defect $1$ with this tree and inertial index $4$, suppose the simple at an end is
a trivial source module. The lifts of the nonprojective indecomposable trivial
source modules as $5$-permutation lattices have characters supported on the two
end vertices and the middle vertex of the tree. To see this, take the even
syzygies of the given simple. On the normaliser of the defect group they run
through the four extensions of the simple in the corresponding block of
defect $0$ of the centraliser modulo the defect group, since two syzygies
twist by a faithful character of the inertial quotient. These are all the
possibilities by Green correspondence. As for \eqref{bf:line}, the minimal even
syzygies of the lattice are $5$-permutation lattices.
Number the five ordinary vertices consecutively from the given
end. The characters for syzygies of orders $0,2,4,6$ are the vertices $1,3,5,3$,
respectively. Indeed the successive projective covers are those for edges $1,2,3,4,4,3$
in path order, by the radical layers of the projectives. Subtracting from the sum of the
two adjacent ordinary vertices gives the next syzygy at each step.

Apply this observation to $\mathrm{HS}.2[2]$, where the first simple occurs as $S(Q)$ on
the centraliser by the section of $\chi_5$. In particular the character of its lift as a $5$-permutation lattice is the
first ordinary vertex by the decomposition matrix. On taking the Brauer quotient of
$k[\mathbb{B}/H]$ at $Q$ the fixed cosets form one orbit under $\Norm_{\mathbb{B}}(Q)$,
since the subgroups of order $5$ of $H$ are conjugate. For either of the two class
fusions from $\Norm_H(Q)$ to $\Norm_{\mathbb{B}}(Q)$ compatible with the maps to $\mathbb
{B}$, project the permutation character of the normalisers to $\mathrm{HS}.2[2]$. In path
order the trivial and quadratic characters of the $C_4$ factor give ordinary
multiplicities
\[
                        (2,0,0,0,0),\qquad(0,1,1,0,1)
\]
and the other characters give zero. Here the path uses positions $1,2,3,5,4$ in ordinary
table order. The second vertex in the quadratic part thus belongs to a projective
summand, necessarily the projective for edge $2$. This leaves just the last vertex in
that part. Since $S$ is a summand of the coset module by the first pair, the $C_4$
action on $S(Q)$ is trivial.

By Brou\'e correspondence this projective gives $V_2^-$ as a summand of the coset
module. After removal of $S$ the available ordinary characters in $B_2$ are
$9,32,40,54,81$, each once. Their section rows are
\[
 (0,1,0,0),\ (0,0,1,1),\ (1,1,0,0),\ (1,1,1,0),\ (0,-1,-1,0).
\]
Only $9,54$ together give the required row $(1,2,1,0)$.

For $G$ induce the linear character numbered $2$ of $\mathfrak{S}_3\times\mathrm
{U}_4(3).2_2$ and take the principal block. The result has ordinary character
$\psi_2+\psi_{11}$ and composition factors twice the simple numbered $2$ and once that
numbered $11$. The subgroup has Sylow group $Q$ at $5$. Its section is $(1,0,2,1)$, the
projective for simple $3$ in the principal block of $\mathfrak{S}_5$ in table order. Thus
this $5$-permutation module has just one summand of vertex $Q$, and no projective summand
since $\psi_2,\psi_{11}$ have nonzero sections. It is self-dual since the inducing
character has order $2$. Thus it has layers $2/11/2$ in the numbering of the simples.

The centraliser of $Q$ in the subgroup has order $60$ and all generators of $Q$ are
fused. Its normaliser in the unitary factor therefore has order $40$. It centralises the
direct $\mathfrak{S}_3$, which embeds in the $\mathfrak{S}_5$ factor of
$\Norm_G(Q)=5{:}4\times\mathfrak{S}_5$, since its projection to $5{:}4$ centralises $Q$
and thus lies in $Q$. The centraliser of that copy in $\mathfrak{S}_5$ has order $2$.
Hence the normaliser in the unitary factor contains $5{:}4\times1$. An element of order
$4$ there has class $4B$ of $G$, with only class $4D$ above it in the subgroup. The
inducing character takes value $-1$ on this class. Thus the $C_4$ character at $Q$ is
quadratic.

The two normaliser characters correspond. On the centralisers the two permutations
already computed, first to $\mathfrak{S}_7$ and then to $\mathfrak{S}_5$ in
Section~\ref{spfi:sec}, take $(1,2,1,0)$ to $(1,0,2,1)$. The action of the
simultaneous $C_4$ can introduce only a common twist by a linear character.
Indeed, in each comparison use generators giving the same automorphism of $Q$.
On the quotient of the bimodule at $\Delta Q$ by the augmentation ideal of $kQ$
their simultaneous action commutes with both
complementary factors. Its eigenspaces split the indecomposable Morita bimodule, so
there is just one eigenvalue. These actions determine the tensor product on Brauer
quotients since $Q$ acts trivially there. The pair $S\leftrightarrow k$ shows the
composite twist is trivial. Therefore $\mathcal{T}$ takes the module with layers $2/11/2$
to $V_2^-$ up to projectives. The argument for three semisimple layers again excludes
projectives. On the ordinary characters the lift of $\mathcal{T}$
takes $\psi_2$ to $\chi_9$. Indeed its image reduces to a simple,
so has irreducible ordinary character, and $\chi_9$ is the only
character of this degree in $B_2$. Subtracting twice these characters
on the two sides gives the image of $\psi_{11}-\psi_2$ as
$\chi_{54}-\chi_9$. Both differences have
squared norm $2$, so simplicity follows by adjunction and self-duality as before.

For $B_8$ fix $1\ne u\in Q$. Express $x\mapsto\chi(ux)$ on
$5$-regular $x$ of the complementary factor in its Brauer basis.
For characters $27,44$ the vectors in block $3$ of
$\mathrm{HS}.2$ are $(1,0,0,1),(1,0,0,0)$ in the order
$11,18,20,24$. The corresponding ordinary characters $2,9$
of $\mathrm{Fi}_{23}$ give $(1,1,0,0),(1,0,0,0)$ on
$\mathfrak{S}_7$ in the order $2,3,5,9$. These values follow by
the fusions from \texttt{5:4xHS.2} and \texttt{5:4xS7}.
For $5$-permutation modules these sections give the Brauer characters
at $Q$ by taking a $Q$-permutation basis on each eigenspace
of $x$. The equivalence at $Q$ therefore permutes the
coordinates by the tensor formula above. The two permutations
allowed by the Cartan matrices take a vector $v$ to
$(v_1,v_4,v_3,v_2)$ or $(v_4,v_1,v_2,v_3)$. Only the first
gives both required vectors.
For both Baby Monster blocks use the following inductions.
Start on $\mathrm{Co}_2$ with the trivial lattice, the
lattice of degree $23$ and the $d$th symmetric and exterior powers
of the latter for $d=2,3,4$. Take the projections to blocks of positive defect.
Inflate to $2^{1+22}.\mathrm{Co}_2$, induce to the Baby Monster
and project to the chosen block. Use the
characters for which the sum of the resulting multiplicities
is between $1$ and $10^7$. For sums at most $300$ use the
corresponding $\mathrm{Co}_2$-characters also in the next step.
In each of three steps use the characters obtained so far.
Take all tensor products of two of them, allowing equal factors,
for which the product of the degrees is at most $2\cdot10^7$. For each
character of degree less than $500$ take also the same symmetric and
exterior powers when the degree of the resulting character is at most $10^8$,
again taking the block projections. Count equal $\mathrm{Co}_2$
characters with the same $C_4$-action only once. This gives
$338$ choices for $B_2$ and $44$ for $B_8$.

Determine the characters and signs used for $B_2$. The assertion that
the lattice of degree $23$ restricts to a permutation lattice on $Q$, and
the scalar action of $C_4$ on the Brauer quotient, are proved below, independently of the
signs. Let $A$ be its reduction and write $A^{(d)}$ for its $d$th symmetric power. The
scalar character is real by self-duality, hence trivial or quadratic. It is raised to
the $d$th power on symmetric and exterior powers for $d\le4$, since the symmetrisers
split and the Brauer construction commutes with tensor products of $5$-permutation modules.

In the following table take the stated block of $\mathrm{Co}_2$ before inflation and
induction. The ordinary numbers are listed with repetitions. The last column gives
multiplicities of the indecomposable projectives in the block of
$\mathrm{HS}.2$, obtained from the section by multiplying by the
inverse of its Cartan matrix.
\[
\begin{array}{c|c|l|c}
 & &B_2&\\\hline
 k&1&5,40&(1,0,0,0)\\
 A&1&9,18,32,54&(0,1,0,1)\\
 \bigwedge^2 A&1&14,56&(0,0,1,0)\\
 A^{(2)}&2&5,14,40,40,56,56,81,93,97&(1,0,1,1)\\
 A^{(4)}&1&5,5,40,40,40,40,56,56,81,93,97,97,115&(2,1,0,1)\\
 A^{(3)}&1&9,9,18,18,32,32,32,54,54,54,54,105,130,135&(1,2,1,2)
\end{array}
\]
The first row gives $W=V_1^+$. In the second row the only subcharacter with the section
of projective $2$ is $[9,54]$, and the only one for projective $4$ is $[18,32]$. The summand with character
$[9,54]$ is $V_2^-$. Indeed it has the same composition factors as $V_2^-$ and must have
the same three simple layers by self-duality and indecomposability. Hom from $V_2^-$ has
dimension $2$ by reduction of Hom. If the modules were nonisomorphic every map would
land in the socle, allowing dimension at most $1$. This proves the quadratic action for
$A$ and gives $[18,32]$ for $V_4^-$. The third row gives $V_3^+$ since both characters are
required by the section.

For $Z=V_i^+$ with $i=2,4$ one has
\[
          \dim\Hom(W,Z)\le
          \begin{cases}1&i=2,\\0&i=4.\end{cases}
\]
Indeed, $Z$ has vertex $Q$ of order $5$. By Lemma~\ref{lem:linehom},
for any module $T$ it follows that
\[
   \underline{\Hom}_{k\mathbb{B}}(Z,T)
     \simeq \Hom_{k[\Norm_{\mathbb{B}}(Q)/Q]}(Z(Q),T(Q)).
\]
More generally all Tate cohomology
groups from $Z$ to $S$ vanish, since $S(Q)$ is the first simple in
the indicated block of $\mathrm{HS}.2$ and $i\ne1$. To see this
in every degree, replace $T$ by a syzygy of $S$ in reciprocity modulo traces.
Its invariants modulo traces at $Q$ give the corresponding Tate cohomology of $Q$ on
$S$, with a possible twist of the $C_4$ character only. Indeed restriction to $Q$ is
permutation, and for $Q=\langle u\rangle$ inclusion of invariants induces an isomorphism
from the even quotient to $\ker(\sum_{x\in Q}x)/(u-1)S$ on both trivial and free summands,
equivariantly for the centraliser. This calculation applies to the chosen summand of
$k[\mathbb{B}/Q]$ since an endomorphism acts on invariants modulo traces by its map on
the Brauer quotient. On a double coset outside the normaliser the corresponding sum is a
trace.

By duality the Tate cohomology groups from $S$ to $Z$ vanish as well.
For the middle simple $U$ of $W$ the two exact sequences removing $S$
at the ends therefore give an isomorphism between the spaces of stable
homomorphisms from $U$ and from $W$ to $Z$. The latter dimension is the
Cartan entry at $(1,i)$ for the block of $\mathrm{HS}.2$.
Maps from a simple to $Z$ do not factor nontrivially through projectives. Since
$\Hom(S,Z)=0$, maps from $W$ to $Z$ factor through $W/S$ and are determined by
restriction to $U$. This proves the bound.

Now subtract the known summands from each remaining row of the table. In the fourth row
the remainder $[40,56,81,93,97]$ must contain $V_4^+$, whose character is orthogonal to
$[5,40]$ by the bound. The sole subcharacter with the required section and this
orthogonality is $[56,93]$. In the fifth row the remainder is $[40,40,56,81,97,97,115]$.
The only subcharacter with section $(1,2,1,0)$ containing at most one $40$ is
$[40,56,97,115]$, giving $V_2^+$. In the last row the remainder is
$[32,54,54,105,130,135]$. For each of projectives $1,3$ there is a unique
subcharacter with its section, giving $[54,130,135]$ and $[32,54,105]$
for $V_1^-,V_3^-$ respectively.

For later use list the ordinary constituents of these eight characters in the following order.
\[
\begin{gathered}
 (5,40),\ (9,54),\ (14,56),\ (18,32),\\
 (56,93),\ (40,56,97,115),\ (54,130,135),\ (32,54,105).
\end{gathered}
\]
The characters of $V_i^+$ in order of $i$ are the first,
sixth, third and fifth in this list. Those of $V_2^-,V_4^-$
are the second and fourth.

\emph{The possible projective characters for $B_2$.}
From each of the $338$ induced characters subtract the characters of the $V_i^\pm$
with the multiplicities just described. The remainders are projective, since
no other nontrivial vertices are possible.
Omitting zero and repetitions gives $263$ projective characters. Add the following
twelve projective characters, taking the $B_2$ part throughout. First induce these
characters of defect $0$.
\[
\begin{array}{c|l}
 L&24,25,30\\
 2^{1+22}.\mathrm{Co}_2&10,16,22\\
 2^{2+10+20}.(M_{22}.2\times\mathfrak{S}_3)&10
\end{array}
\]
Next take the two products $\chi_{21}\chi_5,\chi_{68}\chi_2$ with first factor of defect
$0$. Induce also the projective character $[5,85]$ of $L$. The projective character
corresponds to the first edge of the first tree in Lübeck~\cite[\S3.1.8]{Lu17}. The two
numbers are unchanged on inflation by the table maps from
\texttt{(2\textasciicircum{}2x3).2E6(2).2} and the kernel has order prime to $5$.

Finally induce the trivial character of \texttt{[2\textasciicircum{}30].L5(2)} and
character $82$ of $2^{9+16}.\mathrm{Sp}_8(2)$. The first subgroup has no element of
class $5A$. In the second subgroup the ordinary characters of the block of $82$ are
$82,86,90,103,104$. All five vanish on the sections whose $5$-part generates a subgroup
conjugate in $\mathbb{B}$ to $Q$, by the ordinary table and the class fusion. Thus that
block has no Brauer pair on such a subgroup by column orthogonality of the generalised
decomposition numbers. In either induction the restriction bimodule
projected to the two blocks is projective. Indeed a nontrivial vertex
would give a nonzero Brauer quotient for a
diagonal subgroup of order $5$, with nonzero Brauer images of both block idempotents.

On the other side use the $20$ ordinary restrictions and the four differences
$40-5,54-9,56-14,32-18$ on $5$-regular elements. All are genuine Brauer characters. For
the last two differences take the modules $V_3^+,V_4^-$ with characters
$[14,56],[18,32]$. For each of the respective simples $14,18$ choose maps
in both directions between the lattices, nonzero on reduction. This is possible
since the reduction of the space of lattice homomorphisms embeds in the space
of homomorphisms of the reductions. The composite on the simple is zero by
indecomposability of $V_3^+,V_4^-$, giving the stated differences as subquotients.

The two projective characters $[40,81,97]$ and $[54,105,130]$ occur among the
remainders. They are indecomposable since no nonzero proper subcharacter has zero section
at $Q$. They pair respectively with the first two differences, already proved simple.
Remove these two pairs on both sides by subtraction as for block $79$. The remaining
rank is $14$. Three further indecomposable projective characters on the resulting list
are
\[
             [151,153,159,177],\quad[130,135,144,177],\quad[105,130,153,177],
\]
again by restriction to the section. The known simple modules include $5,9,14,18$ and now also
$32-18$. Indeed this difference is orthogonal to $13$ independent remaining projectives
and the greatest common divisor of its pairings is $1$.

Here are details to reproduce the enumeration. Use ordinary coordinates in increasing
table order, representing a Brauer character by a row of coefficients of ordinary
restrictions. Write $X$ for the matrix of $14$ independent remaining projectives taken
in increasing order of coordinate sum, breaking ties lexicographically and checking
independence modulo $1009$. For $Y$ take the rows
\[
\begin{gathered}
  9,\ 5,\ 18,\ 14,\ 32-18,\ 56-14,\ 5-40+81,\ 5-40+97,\\
  93,\ 9-54+105,\ 115,\ 135,\ 151,\ 9-54+130 .
\end{gathered}
\]
The matrix $W=YX^{\mathrm{t}}$ has determinant $2$ and sum of entries $114$.

Enumerate the nonzero nonnegative integral columns $u$ bounded entrywise by a
column of $W$, and similarly the nonzero nonnegative integral rows $v$ bounded
by a row of $W$. Recover the possible projective $P$ and simple
$\varphi$ by
\[
            P^{\mathrm{t}}=X^{\mathrm{t}}W^{-1}u,\qquad \varphi=vW^{-1}Y.
\]
These formulas follow from $u=YP^{\mathrm{t}}$ and $v=\varphi X^{\mathrm{t}}$ since the two spaces pair
perfectly over the rationals. Require $P$ to be integral and nonnegative and bounded by
the corresponding row of $X$. Require positive degrees divisible respectively by $5^6$
and $5^4$, by projectivity and the bound $|D|$ on the order of a vertex. Pair against the entire opposite
list after the two subtractions. Require nonnegative integral results bounded above by
the pairings of the corresponding row of $X$ or $Y$. On the five known simples or the
three known indecomposable projectives require also that the sum of these pairings be at
most $1$. All these bounds hold for an actual constituent of the row used. Every basis
character occurs as such a constituent by independence. Omitting repetitions gives
$12378$ columns $u$ and $4671$ rows $v$.

For each pair require $uv\le W$ entrywise and $vW^{-1}u=1$. If the projective pairs to $1$ with a known simple,
require the simple in the pair to be that simple. Impose the dual condition
for each known indecomposable projective,
comparing Brauer characters by their evaluations on $X$. This leaves $1205$ pairs.
Select $14$ distinct pairs with
\[
             \sum_i u_i v_i=W,\qquad v_i W^{-1}u_j=\delta_{ij},
\]
including all the known basis characters. For example, subtract one outer product at a
time. Among the known characters still required and the positive entries of
the remainder choose one admitting the fewest pairs. Try these pairs in turn,
omitting those already tried at this step.
Discard any pair violating nonnegativity of the remainder or orthogonality in either
direction to a chosen pair.

This gives $1824$ distinct sets of projective characters on adjoining the two omitted
pairs. All have the twelve columns in the next table. The four missing covers are those
of $5,32-18,18,9$. The covers of $5,32-18$ have respectively the two and three
possibilities given below. Neither $40$ nor $97$ occurs in the covers of $18,9$.
Moreover $56-14$ pairs to $1$ with the column $[56,93,115,144]$ and to zero with every
other column. Thus it too is simple. By self-duality and indecomposability $V_3^+,V_4^-$
have three simple layers with equal head and socle and middle layers $56-14,32-18$,
respectively.
\emph{The projective covers in $B_2$.}
Write $S_a=\chi_a^\circ$ for $a=5,9,14,18$ and
$S'=(\chi_{32}-\chi_{18})^\circ$, using the same letters for
the simple modules. Let $e$ be the sum of the primitive idempotents
in the basic algebra for the following twelve projectives.
\[
\begin{array}{c|l@{\qquad}c|l}
 i& P_i&i&P_i\\ \hline
 1&151,153,159,177&7&93,135,144\\
 2&135,151,177&8&81,97,153,159\\
 3&130,135,144,177&9&56,93,115,144\\
 4&115,144,159,177&10&54,105,130\\
 5&105,130,153,177&11&40,81,97\\
 6&97,115,159&13&14,56,115,151,159
\end{array}
\]
The omitted covers are those of $S_5,S',S_{18},S_9$, in this
order numbered $12,14,15,16$.

For $i=2,4$ write $Z_i=V_i^+$ and $W_i=V_i^-$. The first claim is
\begin{equation}\label{bf:fourheads}
 \underline{\Hom}(\Omega^j Z_i,T)=0
 \qquad (0\le j\le2,\ T=S_5,S',S_{18},S_9).
\end{equation}
Use the stable equivalence with the principal block of
$G=\mathrm{Fi}_{22}$. Denote its simples by $Y_a$ with the
Brauer table numbers as subscripts. The images of $S_5,S_9,S_{18}$
are $Y_1,Y_2,Y_4$, respectively. The image of $W_2$ is the module
with layers $Y_2/Y_{11}/Y_2$. In the basic algebra of the principal block of $G$ there is
one arrow in each direction between $2$ and $11$ and no loop
at either vertex. Both maps between successive layers can
thus be taken to have coefficient $1$.

The nonprojective part of the image of $W_4$ is the principal block summand of the induction
of linear character $36$ of
$\mathfrak{S}_3\times\mathrm{U}_4(3).2_2$ to $G$.
In fact the induction in this block has character $[4,14,30]$,
and it contains no nonzero projective character. Its section at a generator
of $Q$ in the principal block of $\mathfrak{S}_5$ is $(0,2,0,1)$
in Brauer table order, the projective cover of the second simple.
Thus this $5$-permutation module has just one indecomposable summand
of vertex $Q$ and no other summands. The simple $Y_4$ is a trivial
source module since $S_{18}$ is, and its ordinary lift is $[4]$ by the
decomposition matrix. This gives section $(0,1,0,0)$. Consequently
there is just one isomorphism class of indecomposable trivial source
modules of vertex $Q$ admitting a nonzero homomorphism to $Y_4$ in
the stable category, by the formula above for stable homomorphisms
at $Q$. The nonprojective part of the image of $W_4$ has these properties.
The bimodules preserve $5$-permutation modules and cannot increase the
orders of vertices, and
$W_4$ has simple head $S_{18}$, simple socle $S_{18}$ and middle
factor $S'$, by its character $[18,32]$ and self-duality.
In particular the image of $S'$ in the stable category is obtained from the
induced module in the principal block by taking the kernel of the projection
to $Y_4$ in the head and dividing by the copy of $Y_4$ in the socle.
Denote the resulting module by $U'$. In fact both maps are unique
up to scalar by the calculation of the head and socle that follows.
They are nonzero in the stable category, as the
module and the kernel have no projective summands. Thus the
triangles for the quotient and the inclusion give the assertion.

Use the multiplication in the basic algebra of the principal block of $G$ from
Section~\ref{spfi:sec}. On the support of $[4,14,30]$ the
multiplicities at $4,31,14,3$ are $2,1,2,1$, respectively.
The arrows on these vertices form the path
$4,31,14,3$ with one arrow in each direction on each edge. Both
head and socle contain $Y_4$ by reduction of the maps to and from
its lift. They cannot contain $Y_{31}$ or $Y_3$ by self-duality
and indecomposability. If only $Y_4$ occurred in the head and
socle, a nonzero vector at $14$ generated from $4$ would generate
a submodule meeting the socle at $4$. But every path from $4$
through $14$ back to $4$ visits $31$ twice, and the radical at
$31$ acts as zero on its space of dimension $1$. Thus the head
and socle are each $Y_4\oplus Y_{14}$. The middle layer is
$Y_{31}\oplus Y_3$. All six arrows act nontrivially. The outer
edges are forced by the layers, and on the middle edge if either
arrow vanished then both would vanish by duality, disconnecting
the module.

Take bases in the head, middle layer and socle. Five of the six
nonzero coefficients can be made $1$, leaving that for
$3\to14$. For the paths $14\to31\to14$ and $14\to3\to14$,
consider the subspace of the corner at $14$ spanned by products
through vertices outside the support. It has dimension $2$.
Adjoining either path or both gives dimension $3$ in each case,
by multiplication in this basic algebra. Thus the two paths
are proportional modulo that subspace with nonzero ratio, which
determines the remaining coefficient. Removing the two copies of
$Y_4$ gives $U'$.

Write $N_i$ for the nonprojective part of the image of $W_i$ in
the principal block of $G$. Compute
syzygies by taking the kernel of the map from the projectives on
a basis of the head, lifting the basis vectors to the module.
The table gives the indices in the head of $\Omega^n N_i$
and two dimensions for maps from $\Omega^n N_i$ to $U'$. The first
is the dimension of the space of homomorphisms, found by commuting
with each arrow, and the second is the dimension of the span of
composites through the indecomposable projectives.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{i=2}&\multicolumn{2}{c}{i=4}\\
 n&\text{head}&\text{dimensions}&\text{head}&\text{dimensions}\\ \hline
 4&3&0,0&38&0,0\\
 5&14&1,1&26,45&0,0\\
 6&31&1,1&31,54&0,0
\end{array}
\]
As $Z_i=\Omega^4 W_i$, this proves~\eqref{bf:fourheads}.
A map to a simple from a module without a projective summand
cannot factor nontrivially through a projective. Hence the first
three covers of $Z_i$ use only the twelve projectives of $e$.

\emph{Calculation in the corner.}
Apply Lemma~\ref{lem:orderpair} and extend its calculation to pairs
involving one projective and one $Z_i$. Write $\mathcal{O}=W(k)$ and
$w_h=\chi_h(1)/625$. Each ordinary
constituent used in the corner occurs with multiplicity $1$ in
some projective, so the rational components split over the
fraction field, since the characters are rational. The symmetrising form
given by the coefficient of the identity has coefficients $w_h/25$ on the
matrix traces, up to a common unit. Lift $Z_i$ as a $5$-permutation lattice.
The spaces of lattice homomorphisms in the two directions between a
projective and $Z_i$ are perfectly paired by this form. For the regular
module this is the evaluation pairing by symmetry of the order, and one
may then pass to a projective summand. Composites through $Z_i$ belong
to the radical of the endomorphism ring of the indecomposable projective,
since the reduction of $Z_i$ has no projective summand. Thus the argument
of the lemma for projections and intersections with the axes still applies.
Taking adjoints as under \emph{The two multiplications} below gives, on
each common constituent $h$,
\[
  g_{abh}=2-a_{abh}-a_{bah}\in\{0,1\},\qquad
  g_{abh}\equiv s_{ah}+s_{bh}\pmod2 ,
\]
where $a_{abh}$ is the least valuation in the projection of
maps from $b$ to $a$, and $s_{ah}$ is the valuation of the form
at $h$ in $a$. The $Z_i$ are self-dual by their Brauer quotients,
and so are their lifts by uniqueness.

Any two supports here have at most two common constituents. Equate
$g_{abh}$ to zero for a single common constituent and equate the
two values for two common constituents. Fix one $s_{ah}=0$ at each $h$. The numbers
of variables, ranks over $\mathbb{F}_2$ and numbers of pairs with
$g_{abh}=1$ for the nonzero solution are
\[
\begin{array}{c|rrr}
 &\text{variables}&\text{rank}&\text{pairs}\\ \hline
 e&28&27&17\\
 e,\ Z_4&30&29&18\\
 e,\ Z_2&32&31&20
\end{array}
\]
In each extension the nonzero solution restricts to the nonzero
solution on $e$. The zero solution is impossible. Otherwise
all spaces of lattice homomorphisms between the twelve projectives and
$Z_4$ would split into their coordinate lines, as would those between
distinct projectives. After normalising the valuations of the forms
to $0$, all the $a_{abh}$ for $a\ne b$ are then $1$. Every radical map
therefore acts by zero on $eZ_4$, including diagonal radical maps
whose entries are divisible by $5$. By~\eqref{bf:fourheads} the
head of $Z_4$ restricts to the head of $eZ_4$. As $Z_4=[56,93]$,
the simple $S_{14}$, with projective cover $P_{13}$, occurs once in $eZ_4$ and hence in the head
of $Z_4$. It would split off by self-duality, a contradiction.

For the nonzero solution the ranks over $\mathbb{Q}$ of the
matrices of exponents for rescaling the slopes are $17,18,20$
in the same order. Thus one may use slope $1$ in the forward
direction, ordering $Z_i$ last. The only new pair for $Z_4$
is with $9$ at $56,93$. The new pairs for $Z_2$ are $6$ at $97,115$, $9$ at
$56,115$ and $11$ at $40,97$. Multiply in the ordinary coordinates
and reduce in the lattice bases, as under \emph{The two multiplications}.
This gives $eAe$ of dimension $146$, where $A$ is the basic algebra
of $B_2$, and its action on each $eZ_i$. Equivalently, pass to right
modules by group inversion and use the spaces of maps from the right
projectives to $Z_i$, with the action by composition. Under this change
of sides the simple modules and the $Z_i$ become their duals
by self-duality. Taking covers on the heads and
then kernels gives the following projectives. By~\eqref{bf:fourheads}
these are also the first three covers in the full algebra.
\[
\begin{array}{c|ccc|c}
 &Q_0&Q_1&Q_2&\Omega^4 Z_i\\ \hline
 Z_4&9&4&1&[18,32]\\
 Z_2&6+9+11&4+7+8&1+3&[9,54]
\end{array}
\]
By minimality $Q_3$ is the injective envelope of $W_i$. Its
simple socle and~\eqref{bf:line} give
\[
            P_{15}=[18,32,151,153],\qquad
            P_{16}=[9,54,130,151,177].
\]

\emph{The last two columns.}
In the remaining possibilities write
\[
\begin{aligned}
 P_{12}&=[5,40,97,151,159]+bP_7,\qquad b=0,1,\\
 P_{14}&=[32,81,135,144]\quad\text{or}\quad
          [32,81,105,153]+cP_3,\qquad c=0,1 .
\end{aligned}
\]
Let $I_i$ be the set of indices of the ordinary constituents of $P_i$.
All columns are multiplicity-free. For intersections of arbitrary
size the parity condition is $\sum_h g_{ijh}=0\bmod2$ over the
common constituents. By Lemma~\ref{lem:orderpair} the axes with
$g_{ijh}=0$ split off. After dividing on the other $m$ axes by
$5^{a_{ijh}}$ and similarly in the reverse direction, both lattices
contain $5\mathcal{O}^m$ and their images modulo $5$ are orthogonal
complements for the weights $w_h$. Taking adjoints maps one image
onto the other by multiplying the coordinates by units. Hence each
has dimension $m/2$.
Let $t_{ij}=m/2$.

Solve the parity equations on all $16$ columns as for $e$.
For $P_{14}=[32,81,135,144]$ only the zero solution occurs for
either $b$, contrary to the restriction to $e$. In the other
cases the solution space has dimension $1$. For the nonzero
solution the counts are
\[
\begin{array}{cc|r|rr|r}
 b&c&\sum_i |I_i|&\#\{i<j:t_{ij}=1\}&\#\{i<j:t_{ij}=2\}&
         \sum_{i<j}t_{ij}^2\\ \hline
 0&0&62&27&0&27\\
 1&0&65&29&0&29\\
 0&1&66&30&1&34\\
 1&1&69&33&1&37
\end{array}
\]
There are no larger values. For $b=1,c=0$ the radicals of the
endomorphism rings of the projectives have total dimension $65-16$.
Commuting with the maps between distinct projectives
imposes at most $29$ conditions on them, since at each pair with
$t_{ij}=1$ the two differences of diagonal entries divided by $5$
need only agree modulo $5$. This preserves both residue lines.
The centre has dimension at least $1+65-16-29=21$, whereas the
centre of the block has dimension $20$.

To rule out $c=1$ use the dimension of
$\mathrm{HH}^1(A)$ for the basic algebra $A$ of $B_2$.
It is $4$. Indeed $A$ and the basic algebra of the principal block
of $\mathrm{Fi}_{22}$ are symmetric and stably equivalent of Morita
type. By Lemma~\ref{lem:stablehh} they have first Hochschild
cohomology of the same dimension. For the latter algebra compute
derivations zero on the primitive idempotents. Every derivation
has this form modulo inner derivations, by subtracting the
commutator with $\sum_i d(e_i)e_i$. Give every other basis
element an arbitrary image in its corner. In the multiplication
of Section~\ref{spfi:sec} there are $400$ coefficients, and
the $4810$ scalar equations for the Leibniz rule on composable
basis elements have rank $358$ over $\mathbb{F}_5$. The inner
derivations of this form have dimension $58-20$, the sum of
the diagonal dimensions less the centre dimension. This gives
$400-358-(58-20)=4$.

Let $N=\sum_i|I_i|$. Give $A$ a grading. In the endomorphism
ring at $i$ the identity has degree $0$, the image of $25\mathcal{O}^{I_i}$ has
degree $4$, and the images of $5x$ with $x\in\mathcal{O}^{I_i}$ and
$\sum_h w_h x_h=0$ in $\mathcal{O}$ have degree $2$. The diagonal
congruences give a direct sum of dimensions $1,1,|I_i|-2$,
respectively. For the directness, if $5x=25y+5u$ with $u$ in the
diagonal order and $\sum_h w_hx_h=0$, then $\sum_h w_hy_h=0\bmod5$
by trace integrality on $u$. Thus $25y$ vanishes on reduction.
For maps from $j$ to $i$ with $i\ne j$, give the axes with
$g_{ijh}=0$ degree $2$. On the other axes divide the coordinates by
$5^{a_{ijh}}$ as above. Lift the image modulo $5$ to a direct summand
of $\mathcal{O}^m$ and use its orthogonal complement for the form with
weights $w_h$ over $\mathcal{O}$ for maps in the reverse direction.
In each direction the image of the chosen summand has degree $1$,
and that of $5\mathcal{O}^m$ has degree $3$.

To check multiplication, the value $2v_5(y)+s_{ih}-s_{jh}$
on a coordinate $y$ of a map from $j$ to $i$ adds on products,
taking the form valuations to be $0$ or $1$. For the chosen
representatives it is at least the indicated degree and has
that parity. For $i\ne j$ an even value at least $4$ or an odd
value at least $5$ gives zero on reduction, by the formula for
intersection with an axis. On the diagonal a value at least $6$
gives zero. Products of opposite elements of degree $1$ have
degree $2$ by the exact orthogonality of the lifts. This proves
the grading. The radical is the sum of the parts of positive
degree, since this ideal is nilpotent with semisimple quotient.

There are at least $\sum_{i<j} t_{ij}^2$ independent derivations
of degree $2$ vanishing on the centre. For each $i<j$ choose an
arbitrary bilinear form on the degree-$1$ parts of the spaces of maps
from $j$ to $i$ and from $i$ to $j$, extend by skew symmetry in the
reverse order and by zero elsewhere, and denote their sum by $\beta$.
For the symmetrising form $\tau$ set $\tau(d(x)y)=\beta(x,y)$. Degree
$3$ pairs only with degree $1$ in the reverse direction, and these
spaces have the same dimension $t_{ij}$. Thus the pairing is perfect
by nondegeneracy, and $d$ maps degree $1$ to degree $3$ and vanishes
elsewhere. It preserves each space of maps and kills the diagonal,
hence the centre. For radical
$x,y$ the pairing of $d(x)y+xd(y)$ with $z$ is
$\beta(x,yz)+\beta(y,zx)$. It vanishes for radical $z$ and the
two terms cancel for a primitive idempotent by skew symmetry
on opposite corners. This proves the Leibniz rule on the radical. For products involving a primitive idempotent it follows since $d$ kills the idempotents and preserves the spaces of maps.

If $d=[v,-]$ then $v$ is diagonal since $d$ kills the primitive
idempotents. As $d$ has degree $2$, it suffices to take the component
of $v$ of degree $2$. The centre is graded, of dimension $1$ in
degree $0$ by connectedness, and $16$ in degree $4$ since
degree $4$ is diagonal and annihilates the radical. Since the centre is diagonal, it
has dimension $3$ in degree $2$. The space of these inner
derivations therefore has dimension at most $N-32-3$.
For $c=1$ the table gives at least $3$ independent classes
annihilating the centre in either case.

Finally take the central element $z$ given by $5r_h$ on each
ordinary component, with
\[
 r=(1,3,2,4,0,0,3,2,0,0,0,1,3,0,0,0,0,2,4,0)
\]
in increasing ordinary order. For every $i$ the sum
$\sum_{h\in I_i}w_hr_h$ vanishes modulo $5$, so the tuple
belongs to the order. Its reduction has nonzero square, since
$\sum_{h\in I_1}w_hr_h^2\equiv2\pmod5$. The derivation $D$
acting as multiplication by $j$ on degree $j$ and the derivation
$zD$ have independent actions on the centre. In fact
$D(z^2)=4z^2$, $zD(z^2)=0$ and $zD(z)=2z^2$.
Since inner derivations kill the centre, this gives $\dim\mathrm{HH}^1(A)\ge5$, a contradiction.
It follows that $b=c=0$.
\paragraph{The projective characters of $B_8$.}
For the enumeration with $W=YX^{\mathrm{t}}$ use the ordinary
restrictions with the following numbers for $Y$, in order.
\[
   44,27,34,29,55,101,64,85,74,67,82,92,109,80,136,162 .
\]
Use the following $16$ projective characters for $X$, in order,
always taking the $B_8$ part. Here $(a,b)$ denotes the tensor
product of characters $a,b$ of $\mathbb{B}$. Write $L_i,H_i,K_i$
for induction of ordinary character $i$ from $2.{}^2E_6(2).2$,
$2^{1+22}.\mathrm{Co}_2$, $2^{9+16}.\mathrm{Sp}_8(2)$, respectively.
\[
\begin{gathered}
 (25,4),(21,3),L_{24},H_{10},L_9,H_{22},H_{17},H_{16},\\
 L_{25},(58,3),L_{41},(47,3),L_{48},(77,2),H_{41},K_{13}.
\end{gathered}
\]
For the calculation of the Brauer characters adjoin
\[
 K_{10},L_{81},\operatorname{Ind}_{\mathrm{Th}}^{\mathbb{B}}1,
 (68,2),K_{29},L_{31},(83,2),(108,2),L_{72},H_{49}.
\]
The first factor of each product and every inducing character
except the trivial character of $\mathrm{Th}$ and the one for
$K_{10}$ have defect $0$. No element of $\mathrm{Th}$ has class
$5A$ in $\mathbb{B}$. Character $10$ belongs to block $6$ of
defect $1$ in $2^{9+16}.\mathrm{Sp}_8(2)$. Its five ordinary
characters vanish on all $40$ classes whose $5$-part has image
in $5A$. Thus its defect group has no generator of that class,
by Brauer's second main theorem. In both cases the projection of
the induced module is projective. A vertex of an indecomposable
summand would have to lie up to conjugacy both in a defect group of
the block of the inducing character and in $D$, whose
nonidentity elements have class $5A$.

The restrictions of all $20$ ordinary characters of $B_8$ to the
$5$-regular classes have rank $16$ by row reduction of the ordinary
table. Hence $B_8$ has $16$ simple modules. Here $|\det W|=2$, with sum of entries $131$.
Take nonzero nonnegative integral columns $u$ and rows $v$ bounded entrywise
by columns and rows of $W$, respectively,
omitting repetitions. As for $B_2$, take $P^{\mathrm{t}}=X^{\mathrm{t}}W^{-1}u$ and
$\varphi=vW^{-1}Y$. For $P$ require nonnegative integral ordinary
coefficients and degree divisible by $5^6$. For $\varphi$ require
positive integral degree and nonnegative integral pairings
with the ten further projective characters. This gives
$42814$ choices of $u$ and $26279$ of $v$. The conditions
$uv\le W$ entrywise and $vW^{-1}u=1$ leave $4564$ pairs.
Subtract such terms successively, each time choosing a positive
entry of the remainder and trying all terms positive there,
with nonnegative remainder and zero pairings in both directions with the
previous pairs. For a fixed entry discard previously tried
terms on passing to the next choice. There are $756$ unordered
sets of $16$ mutually dual pairs with zero remainder.

Use the numbering of the table of fifteen projectives below
for the common columns
\[
 \begin{array}{c|l@{\qquad}c|l}
 11&85,91,134,156,176&13&44,85,91\\
 14&34,55,92,156,162&15&27,34,85,156 .
 \end{array}
\]
All ordinary characters of $B_8$ are rational with indicator
$+1$, and every ordinary row in each matrix has an entry $1$.
Thus over $W(k)$ the ordinary components split,
and all simples are self-dual since ordinary restrictions span
the Brauer characters. Take isomorphisms of the projective lattices
with their duals as under \emph{The two multiplications} below.

Write $d_{ih}$ for the ordinary multiplicity in $P_i$, and
$s_{ih}$ for the valuation of the determinant of the form on that
multiplicity space relative to a fixed invariant form at $h$.
The spaces of lattice homomorphisms between $P_i,P_j$ in the two
directions are perfectly paired by the symmetrising form given by
the coefficient of the identity, by passage from the regular module
to summands. Each matrix trace has coefficient of valuation $-2$.
Thus the valuations of the determinants of bases of the two lattices
in matrix coordinates sum to $2\sum_h d_{ih}d_{jh}$. Their difference
is the valuation of the determinant of the adjoint map, up to sign.
This map transposes a matrix and multiplies by the two form matrices,
one inverted. Since the difference is even, it follows that
\[
  \sum_h(d_{ih}s_{jh}+d_{jh}s_{ih})=0\pmod2 .
\]
On a common constituent of multiplicity $1$ in both columns
write $g$ for the length of the projected lattice modulo its
intersection with the coordinate axis. Then $g\in\{0,1\}$
and $g\equiv s_{ih}+s_{jh}\pmod2$ for distinct $i,j$.
Indeed the argument of Lemma~\ref{lem:orderpair} applies on this
axis even when other multiplicities exceed $1$. Each of the two
endomorphism rings projects here to scalars integral over $W(k)$,
and the residue homomorphism kills the radical. The bound on $g$
now follows by pairing the axis with the reverse projection, and
the congruence by taking adjoints on this axis.

For the cover $P_{13}$ at $44$ all shared constituents have
multiplicity $1$ wherever they occur. Only $P_{11}$ meets
$P_{13}$ twice. The two lengths for this pair are both $1$.
Indeed, if both were zero, every space of lattice homomorphisms
between $P_{13}$ and a different indecomposable projective would split
into its coordinates. Every
product through another projective would then have coefficients
divisible by $25$ on $P_{13}$, by trace duality. This holds
also for products of two diagonal radical elements by locality.
On reduction these products lie in the socle, since their trace
pairings with the radical vanish modulo $5$. The endomorphism
ring of $P_{13}$ after reduction has dimension $3$ and its radical
has dimension $2$, whereas the socle has dimension $1$.
Thus the radical modulo the radical
square of the full algebra would have a nonzero component at
$(13,13)$. But $\operatorname{Ext}^1(\chi_{44}^\circ,\chi_{44}^\circ)=0$,
since the corresponding simple $9$ for $\mathrm{Fi}_{23}$ does
not occur in the head of the heart of its projective cover,
computed below independently of the other pairs.

Thus impose $s_{13,85}+s_{11,85}=1$ modulo $2$.
Normalise one valuation at an entry $1$ in each ordinary row
to be zero. The homogeneous determinant equations then have
nullity $0$ in $252$ cases and $1$ in $504$. Exactly the latter
admit a solution to the additional equation. Moreover the
lengths at $85$ for $P_{11},P_{15}$ and at $34$ for $P_{14},P_{15}$
are $1$. In fact $P_{13},P_{15}$ meet only at $85$, and
$P_{11},P_{14}$ meet only at $156$. The three lengths at a
common constituent sum to zero modulo $2$, and for a pair with
two common constituents the lengths agree.

The next step is to verify the $5$-permutation property used in the inductions and
tensor products. Write $H=2^{1+22}.\mathrm{Co}_2$ and $R=\Osub_2(H)$.
Choose a conjugate of $Q$ contained in $H$ and continue to denote it
by $Q$. All nonidentity
elements of $D$ have class $5A$ in $\mathbb{B}$. By the two class
fusions from $H$, such elements in $H$ have class $5B$ in
$\mathrm{Co}_2$, where the character of degree $23$ takes value
$3$. Thus $H$ contains no conjugate of $D$, since
$(23+24\cdot3)/25$ is not an integer. For the
\href{https://brauer.maths.qmul.ac.uk/Atlas/spor/Co2/}{ATLAS generators
$a,b$ of degree $23$ over $\mathbb{F}_5$}, set $x=(ababab^2)^6$.
It has order $5$ and the ranks of $(x-1)^j$, $0\le j\le5$, are
$23,16,12,8,4,0$. The word $ababab^2$ has order $30$ and
trace $3$ modulo $5$, distinguishing $30A$ from $30B,30C$,
whose traces are $-1$ modulo $5$. Its sixth power is in $5B$.
Thus on this line the reduction has four regular summands and
three trivial ones. By the Brauer table the only simple modules
of dimension at most $23$ are the trivial module and the reduction
of the ordinary character of degree $23$. These matrices
give the latter, since a module with only trivial composition factors
could not have an element acting with order $30$. The regular summands
lift by lifting generators and splitting by relative injectivity
of the group ring on lattices. The remaining lattice of rank $3$ is
trivial by its ordinary character. The tensor constructions above
preserve this permutation property, since the symmetrisers and
antisymmetrisers split. Restricting the induction to $D$ and
applying Mackey's formula therefore gives a permutation lattice
on $D$. The block projections are relatively $D$-projective,
so they are $5$-permutation lattices. Their indecomposable summands
have vertices of order at most $5$ by the same intersection bound.

For the character of degree $4371$ it suffices to work over $W(k)$.
Indeed the rational character of degree $23$ occurs once in the
character of the projective cover of its reduction, so it is defined
over the fraction field of $W(k)$. Its inflation occurs once on
restriction of $\chi_2$ to $H$. By reciprocity and rationality of
$\chi_2$ the same assertion follows for $\chi_2$.
The constituents there have degrees $23,2300,2048$, values
$3,10,8$ at a lift of $x$ of order $5$, and squared norms $529,2300,1$ on restriction
to $R$, by the character table. The constituents of their restrictions
to $R$ lie in distinct orbits under $H$, so the lattice splits accordingly. The constituent
of degree $2300$ restricts to distinct linear characters of $R$
by Clifford theory and the norm. Its lines are permuted by $Q$,
and a fixed line has trivial action since the coefficient field
has no primitive fifth root of unity.

On the constituent of degree $2048$ the matrices of representatives
of $R/\Zent(R)$ form a basis of the endomorphism lattice by trace
duality, since their pairwise products have trace $0$ except on
inverse cosets, where the trace is a unit. Conjugation by $Q$
permutes this basis up to signs, removable on each orbit since
$|Q|$ is odd. There are $8^2$ fixed basis elements by the character.
Write $J_r$ for the indecomposable $kQ$-module of dimension $r$.
Neither $J_2$ nor $J_3$ can occur on reduction, since
$J_2\otimes J_2=J_1\oplus J_3$ and $J_3=\Omega J_2$ give a
direct summand $J_3$ in each of the two endomorphism modules,
which is impossible in a permutation module for $Q$.
Nor can $J_1,J_4$ both occur. Since $J_4=\Omega J_1$, the number
of nonprojective summands has square $8^2$. As $2048\equiv8$
but $2048\not\equiv4\cdot8\pmod5$, these are $8$ copies of
$J_1$. Again lifting the regular summands leaves a trivial lattice
by the ordinary character. Finally, an indecomposable $5$-permutation
lattice of vertex $Q$ is a summand of $\mathcal{O}[\mathbb{B}/Q]$.
The tensor identity now shows that its tensor product with the lattice
of degree $4371$ is again a $5$-permutation lattice.

For the scalar actions use the section of the $23$
at $Q$ on the $5$-regular classes of the $\mathfrak{S}_5$ factor
of $\Norm_{\mathrm{Co}_2}(\overline Q)\simeq(5{:}4)\times\mathfrak{S}_5$,
where $\overline Q=QR/R$. Its values are $(3,-1,0,1,-1,-2)$ by
the fusion from \texttt{5:4xS5}. This is the third irreducible
Brauer character of $\mathfrak{S}_5$. The centraliser in $H$ of
$Q$ maps onto $\Cent_{\mathrm{Co}_2}(\overline Q)$ since
complements of $R$ in $QR$ are conjugate by $R$. Also $H$ is the
centraliser of a $2B$-involution. This involution lies in the
$\mathrm{HS}.2$ factor of $\Cent_{\mathbb{B}}(Q)$, so the
$5{:}4$ factor of $\Norm_{\mathbb{B}}(Q)$ lies in $H$. Its
$C_4$ centralises $\Cent_H(Q)/Q$ and therefore acts by scalars
on the irreducible quotient for the $23$. This action remains
scalar after induction at $Q$, since the factor $C_4$ commutes
with $\mathrm{HS}.2$ and all subgroups in $H$ conjugate to $Q$ in $\mathbb{B}$
are conjugate in $H$. Likewise the section of the $4371$ on
$\mathrm{HS}.2$ is its third irreducible Brauer character, of degree
$21$. The $C_4$ action on this quotient is therefore scalar.
The $23$ is a direct summand on restriction to $H$ as shown above,
so its quotient of dimension $3$ is a summand on restriction at $Q$.
Consequently the action on the quotient of the $4371$ is quadratic
as well.

\paragraph{Six trivial source modules of $B_8$.}
Use the numbering $1,2,3,4$ of the local projectives of
$\mathrm{HS}.2[3]$ in the order $11,18,20,24$ of the simples,
and the signs $+,-$ for the trivial and quadratic characters
of $C_4$. Write $V_i^\pm$ for the corresponding summands
of vertex $Q$ in $B_8$. For the multiplicities of these
summands with a fixed sign, express the section at a generator
of $Q$ in the rows of the local Cartan matrix
\[
 \begin{pmatrix}2&1&0&0\\1&2&1&0\\0&1&2&1\\0&0&1&2\end{pmatrix}.
\]
The necessary inductions are as follows. Let $A,C,E$ be
the principal block parts for $\mathrm{Co}_2$ of the exterior
square and the third and fourth symmetric powers, respectively,
of the lattice of degree $23$. For a tensor product write
a subscript for the block projection in $\mathrm{Co}_2$.
Inflating to $H$, inducing and taking the $B_8$ component gives
the following ordinary characters. The last column gives the
summands of vertex $Q$.
\[
\begin{array}{c|l|c}
 A&64,67&V_4^+\\
 C&27,34,74,82,92,109&V_4^-\\
 (C\otimes E)_3&34,74,92,92,109,162&V_3^-\\
 (C\otimes A)_2&34,55,3\chi_{74},3\chi_{82},5\chi_{92},
                 4\chi_{109},156,2\chi_{162}&0
\end{array}
\]
The last row is projective. Requiring its coefficients in the
projective basis to be nonnegative integers leaves $360$ cases.
The first row gives $V_4^+=[64,67]$, since both ordinary
constituents are needed for its section.

In the second row the subcharacters with the required section
are $[27,34]$ and the full row. Suppose $V=V_4^-$ has the
full row. The same calculation of $g$ applies to
$\Hom(P_i,V)$ at a common constituent of multiplicity $1$
on both sides. Indeed $V$ is self-dual by self-duality of its Brauer quotient,
trace duality holds since $P_i$ is projective, and the
composites through $V$ are radical on $P_i$. Now $P_{15}$
meets $V$ only at $27,34$. The lengths there must both
be $1$. Otherwise projection onto $27$ preserves
$\Hom(P_{15},V)$ and every $\Hom(P_i,V)$, since no other
$P_i$ contains $27$. This would split $V$. In fact, taking
the sum of the projectives with the multiplicities of the
regular module shows that the ordinary projection preserves
the lattice $V$ itself. At $34$ the parity rule for the triple
$P_{14},P_{15},V$ therefore gives length $0$ for $P_{14},V$.
Only these two projectives contain $34$. Consequently the
projection onto $27,34$ preserves every $\Hom(P_i,V)$, again
a contradiction. Thus $V_4^-=[27,34]$.

Write $U$ for the lattice of degree $4371$. The following
tensor products, projected onto $B_8$, use the indicated
summands of $B_2$ with signs $-,+,-$, respectively.
\[
\begin{array}{c|l|c}
 &\text{ordinary character}&\text{summands of vertex }Q\\\hline
 U\otimes[18,32]&2\chi_{29}+3\chi_{64}+\chi_{67}
      &2V_3^++V_4^+\\
 U\otimes[14,56]&2\chi_{27}+3\chi_{34}+4\chi_{74}
          +3\chi_{82}+4\chi_{92}+3\chi_{109}&V_3^-+2V_4^-\\
 U\otimes[9,54]&\chi_{44}+2\chi_{64}+2\chi_{67}+\chi_{80}
       +\chi_{85}+\chi_{91}+\chi_{134}+\chi_{136}&V_4^+
\end{array}
\]
Subtract $V_4^+$ in the first row. Both $29,64$ are needed for
the third local projective, so $V_3^+=[29,64]$. After subtraction
of $2V_4^-$ in the second row, comparison with $(C\otimes E)_3$
bounds $V_3^-$ by $\chi_{34}+\chi_{74}+2\chi_{92}+\chi_{109}$.
Only $[34,74,92]$ has the required section. The projective
remainder in the last row leaves $200$ cases.

The $B_8$ part of $U\otimes V_4^-$ has character
\[
  \chi_{27}+3\chi_{29}+\chi_{44}+4\chi_{64}+\chi_{67}+\chi_{85}
\]
and summands $V_1^+,3V_3^+,V_4^+$ of vertex $Q$. Subtracting
the last two terms leaves $[27,44,85]$, all of which is needed
for the section of $V_1^+$. Also tensor $V_4^-$ with the
principal block part of $\operatorname{Sym}^2 U$. It has
character $\chi_1+\chi_3$ by the symmetric square formula and
trivial $C_4$-action on its Brauer quotient. Indeed the
symmetriser splits and the action on $U(Q)$ is quadratic.
Taking the $B_8$ part gives $5V_2^-,2V_3^-,10V_4^-$ and
projectives. The ordinary coefficients after subtracting
$2V_3^-+10V_4^-$ give
\[
 5\chi_{29}+\chi_{34}+\chi_{55}+9\chi_{74}+4\chi_{82}
  +5\chi_{92}+4\chi_{109}+\chi_{156}+\chi_{162}.
\]
Hence $V_2^-$ is bounded by $[29,74,92]$. Its section forces
$[29,74]$.

\paragraph{The third and fourth pairs.}
Write $T_i$ for simple $i$ of $\mathrm{Fi}_{23}$. Under the
stable equivalence the nonprojective parts of the images of $V_4^-,V_1^+$
are trivial source modules of vertex $Q$. Their Brauer quotients
correspond to local projectives $2,1$, respectively, by the
permutation determined above. Each admits a nonzero homomorphism
to $T_2$ in the stable category, by the pair at $27$. Indeed any
nonzero map from a module without projective summands onto a simple
is nonzero in the stable category, and homomorphisms between
$5$-permutation modules lift. This determines the character of
$C_4$ in both cases. By Lemma~\ref{lem:linehom}, stable homomorphisms
from a summand of $k[\mathrm{Fi}_{23}/Q]$ to $T_2$ correspond to homomorphisms
of their Brauer quotients over the normaliser modulo $Q$.
The two local simples $1,2$ each occur
once in $T_2(Q)$, so for each local projective precisely one
choice of $C_4$-character gives a nonzero map.

Induce the linear characters numbered $59$ in
\texttt{2xO7(3)} and \texttt{2.Fi22M3}, respectively, through
$2.\mathrm{Fi}_{22}$ to $\mathrm{Fi}_{23}$ and project to its
second block. The inducing groups have Sylow $5$-subgroups
of order $5$. The ordinary results are $[2,6]$ and $[2,9,48]$
in the table of $\mathrm{Fi}_{23}$, with sections the local projectives
$2,1$ respectively. Neither character contains an indecomposable projective character.
Both have quotient $T_2$ by reduction of homomorphisms of $5$-permutation lattices. They therefore give
the indicated images, by Brou\'e correspondence.

In all $200$ matrices $V_4^-$ has factors twice
$\chi_{27}^\circ$ and once $(\chi_{34}-\chi_{27})^\circ$.
The factors of $V_1^+$ are twice each of
$\chi_{27}^\circ,\chi_{44}^\circ$ and once
$(\chi_{85}-\chi_{27}-\chi_{44})^\circ$. On the Fischer side
the two rows give $2T_2+T_6$ and $2T_2+2T_9+T_{51}$.
In each case the repeated simples occur once each in the
head and socle by lifting Hom. These occurrences are disjoint
by indecomposability, and the remaining simple lies in the
middle by self-duality. Take first the triangle of the socle
inclusion and then that of the projection from the quotient
onto its head. The quotient has unchanged head and no projective
summand, since such a summand would split from the original
module. The component maps to and from the repeated simples
are unique up to scalars and are nonzero in the stable category. Thus rescaling the
summands gives isomorphisms of triangles and hence the pairs
\[
 (\chi_{34}-\chi_{27})^\circ\longleftrightarrow T_6,\qquad
 (\chi_{85}-\chi_{27}-\chi_{44})^\circ\longleftrightarrow T_{51}.
\]
The fifth pair, involving $T_{40}$, reduces the count to $100$. Write $S$
for the simple with character $\chi_{44}^\circ$ and $H(S)=\operatorname{rad}P(S)/
\operatorname{soc}P(S)$. The indecomposable projective $P(S)$ is injective
and has length greater than $2$, since $S$ itself occurs three times.
The almost split sequence~\cite[Proposition~V.5.5]{ARS95}
\[
0\to\operatorname{rad}P(S)\to P(S)\oplus H(S)
  \to P(S)/\operatorname{soc}P(S)\to0
\]
ends in $\Omega^{-1}S$. The equivalence preserves almost split triangles
and takes $S$ to $T_9$, so the two hearts correspond in the stable category.
For $\mathrm{Fi}_{23}$ the layers of
the heart are $51/(2+9+40)/51$ and its stable endomorphism
algebra has dimension $1$. In detail, use the multiplication from
Section~\ref{spfi:sec}, take the radical of the projective at
$9$ and divide by its socle. Solving the equations for maps
commuting with the arrows gives an endomorphism space of
dimension $2$. The composites through the projective cover
of the heart span a space of dimension $1$. Both hearts have no projective
summands since the algebra socle annihilates them. Thus both
are indecomposable. On the Baby Monster side the only
repeated constituent of the heart is the fourth simple,
with multiplicity $2$. By self-duality it is the head and
socle, since a simple of multiplicity $1$ in the head
would split off. For the same reason the self-dual
multiplicity-free middle is semisimple. The inclusion of
the socle and the projection of the quotient by the socle
onto its head are unique up to scalars and remain nonzero in
the stable category. Their triangles therefore give corresponding middle
terms. Cancelling the first two pairs leaves the single
simple $40$ on the Fischer side. The remaining constituents
on the Baby Monster side are either one simple of degree
$240\,290\,761\,764\,375$ or two simples of degrees
$6\,018\,073\,822\,500$ and $234\,272\,687\,941\,875$.
The Krull--Schmidt theorem in the stable category excludes the $100$ cases with two
remaining simple factors. The single remaining simple in the
other cases therefore corresponds to $40$.

After deleting these five pairs, restrict the first deleted
projective to the remaining vertices. For $\mathrm{Fi}_{23}$
the restriction of the cover at $2$ has layers $41/(32+63)/41$
and stable endomorphism algebra of dimension $1$. The same
dimension holds for the corresponding restriction for $B_8$.
Indeed the restricted projectives correspond by the corner
calculation above. They have no projective summand since
$\operatorname{soc}(eAe)=e\operatorname{soc}(A)e$ by
symmetry and this ideal annihilates $eA(1-e)$.
Compute the multiplicities of the composition factors of the restricted projective
by omitting the five coordinates in its Cartan column. In
$20,30,20,5$ cases it is multiplicity-free of length $2,3,4,5$,
respectively. Since it is self-dual with self-dual factors, it
would be a direct sum of simples and its stable endomorphism
algebra would have dimension at least $2$. This excludes these $75$
cases, leaving $25$, of which five give length $1$.

Next use \eqref{bf:line} for $V_3^-=[34,74,92]$ with
$V_3^+=[29,64]$. Here and below, a list of indices in a
cover denotes a direct sum of the corresponding projectives.
Use the following numbering.
\[
\begin{array}{c|l@{\qquad}c|l}
 i&P_i&i&P_i\\ \hline
 1&156,162,176&9&101,109,136,162,176\\
 2&134,136,176&10&29,64,74,109,136\\
 3&92,109,162&11&85,91,134,156,176\\
 4&74,82,92,109&12&80,91,134\\
 5&64,67,80,134,136&13&44,85,91\\
 6&55,82,92&14&34,55,92,156,162\\
 7&82,101,109&15&27,34,85,156\\
 8&67,80&&
\end{array}
\]
At first omit $9,10$. The other thirteen projectives occur in
all $25$ matrices. Write $S_i$ for the head of $P_i$.
The only repeated composition factors of $V_3^-$ in each case
are $S_4,S_{14}$, each twice. Thus the head is supported on
these two simples by self-duality and indecomposability.
For $V_3^+$ the sole repeated factor is the one with projective
containing $\chi_{29}$, with multiplicity $2$ in $V_3^+$.
Hence this projective is $Q_3$, the injective envelope of $V_3^+$.

The calculation uses these thirteen projectives and also
the fifteen in the table once they have been obtained. As for $B_2$,
adjoin the support of one trivial source module at a time. Any two
supports have at most two common constituents. The columns in the
following table give the number of valuations of the forms after
fixing one at each ordinary constituent, the rank over $\mathbb{F}_2$
of the equations on them, and the number of pairs with nonzero
difference for the nonzero solution. In each row the last number
is also the rank over $\mathbb{Q}$ of the exponent vectors for
changes of slope.
\[
\begin{array}{c|c|rrr}
 \text{projectives}&\text{summand}&\text{variables}&\text{rank}&
 \text{pairs}\\ \hline
 13&\text{none}&27&26&15\\
 13&V_3^-&30&29&17\\
 15&\text{none}&36&35&22\\
 15&V_3^-&39&38&24\\
 15&V_4^-=[27,34]&38&37&23\\
 15&V_2^-=[29,74]&38&37&23
\end{array}
\]
Each nonzero solution restricts to the nonzero solution on the
thirteen projectives. If the solution on them were zero, their
corner would act semisimply on the restriction of $V_3^-$ as
for the zero solution in $B_2$. Since the head of $V_3^-$ is supported
in the corner, it would then contain $S_3$, a contradiction.

Compute the actions by multiplication and reduction, then
take successive covers in the corner. With thirteen projectives
the dimension of the algebra is $132$ and the first two covers
of the restriction of $V_3^-$ are $4+14,1+3+6+7$. Thus the
full $Q_0$ is $4+14$. Restriction by the idempotent is exact,
and the head of the restricted kernel maps onto the restriction
of the head of the kernel. Thus the multiplicity of $P_1$ in $Q_1$
is at most $1$. Expanding $V_3^--V_3^++Q_3-Q_0$ in each
projective basis gives coefficient $-3,-2,-1$ at $P_1$ in
$10,10,5$ cases, respectively. By \eqref{bf:line} only the
last five remain. These have the fifteen projectives listed
above and
\[
             P_*=[67,101,136]+cP_2,\qquad 0\le c\le4 .
\]

With fifteen projectives the algebra obtained by restriction to
these idempotents has dimension $184$.
The first three covers in this corner are as follows.
\[
\begin{array}{c|ccc}
 &0&1&2\\ \hline
 V_3^-&4+14&1+3+6+7&4+9\\
 V_4^-&15&11&2+12\\
 V_2^-&10&5+9&1+2+8+9+12
\end{array}
\]
For the first two rows the heads of the original modules are
supported in the corner by the repeated factors, and their
first kernels have no $S_*$ by subtraction. Hence the first
two covers agree with the full ones. The simple socles of
$V_3^+=[29,64]$ and $V_4^+=[64,67]$ are $S_{10}$ and $S_5$
by the same multiplicity argument. Thus $Q_3$ is $P_{10}$
and $P_5$, respectively, and \eqref{bf:line} gives precisely
the indicated third covers in the full algebra.

Let $W=V_2^-$ and $W'=V_2^+$. The head of $W$ is $S_{10}$
by its multiplicities. To exclude $P_*$ from the second cover
compare the kernels of the covers from $P_{10}$ onto $W$
and onto $V_3^+$. Take the minimal covers of the corresponding
$5$-permutation lattices. Every map of lattices from $P_*$ to
$P_{10}$ is supported at $136$ and lands in both kernels. The
cover of the latter kernel is $P_4\oplus P_9$, by dualising the
resolution from $V_3^-$ to $V_3^+$. Thus all maps from $P_*$
to $P_{10}$ factor through this cover. The component through
$P_4$ gives zero since it lacks $136$. The map from $P_9$
lands in the first kernel since it has neither $29$ nor $74$.
This factorisation persists on reduction. Every map from $P_*$
to the first kernel is accounted for, since its composite with
the inclusion into $P_{10}$ lifts by projectivity of $P_*$.
Since maps from $P_*$ to $P_9$ are radical, no such map to
the kernel reaches its head. Thus $Q_1=P_5\oplus P_9$.

Write $m,a,b,d$ for the multiplicity vectors of the four
covers starting at $W$. The table now gives $b_5=b_{11}=0$
by restriction of the second kernel. To determine $d_5,d_{11}$,
tensor $V_3^+$ with the principal block summand of the symmetric
square of the lattice of degree $4371$. This summand has character
$\chi_1+\chi_3$ and trivial $C_4$-action on its Brauer quotient
at $Q$. In $B_8$ the multiplicities of $V_1^+,\ldots,V_4^+$
are $1,3,7,6$ by the section at a generator of $Q$. Subtract
the terms for $1,3,4$, using $V_1^+=[27,44,85]$. The coefficients
in increasing ordinary order are
\[
  (2,1,2,1,0,9,5,1,5,0,9,4,0,0,1,18,13,7,2,12).
\]
Of the $67200$ nonnegative integral vectors whose triples are
bounded by this vector, $110$ have section $(1,2,1,0)$.
Require the remainder after subtracting the triple to be a
nonnegative integral sum of the projective columns. For each
$c$ this leaves $24$ choices for $W'$. Compute $d-b$ by
\eqref{bf:line}. The values of $(d_5,d_{11})$ are
$(1,1),(1,2),(2,1),(2,2)$ in $3,3,6,12$ cases, respectively.

For $i=5,11,2$ restrict $S_i$ to $(5{:}4)\times\mathrm{HS}.2$
and apply a primitive idempotent for the second indecomposable projective of the indicated block
of $\mathrm{HS}.2$. The dimensions of the resulting $5{:}4$-modules
are congruent, respectively, to
\[
                  4,\quad 1,\quad 3-3c\pmod5 .
\]
Indeed use the fusion from \texttt{5:4xHS.2} on the second
factor and take the coefficient of Brauer character $18$ on
restriction. On the ordinary rows in increasing order these
coefficients modulo $5$ are
\[
 (0,1,0,0,0,0,0,1,0,0,1,4,0,1,4,1,4,4,1,0).
\]
The decomposition matrix gives the stated residues.

Number the four linear characters of $5{:}4$ cyclically from
the quadratic one, in the order of the layers of a projective.
The nonprojective indecomposable summands of the module just
obtained have multiplicities $(m_i,a_i,d_i,b_i)$ in their combined
head and $(m_i,b_i,d_i,a_i)$ in their combined socle. Indeed induction of the quadratic
character tensored with the second local projective gives
$W$ up to projective summands. Its Brauer quotient at $Q$ is
the given projective for the normaliser modulo $Q$, since the
conjugates of $Q$ other than $Q$ intersect it trivially.
By adjunction in the stable categories the multiplicities of $S_i$
in the heads of successive syzygies of $W$ are the dimensions
of the spaces of stable homomorphisms from the corresponding
syzygies of the quadratic character to the $5{:}4$-module.
The eight multiplicities are
$(m_i,a_i,b_i,d_i,d_i,b_i,a_i,m_i)$ by duality and periodicity,
since the socle of a syzygy is the socle of its projective cover
in the preceding step. The even syzygies of the linear character
are the four successive linear characters, so count socles.
The odd syzygies are the radicals of those projectives. Each radical
has the next linear character in its head. They count heads since a map
to a nonprojective uniserial summand with image in its radical
lifts to its projective cover, whereas a surjection does not.
Here the radical of the cover has length $4$, and the
nonprojective summands have length at most $4$.

For $i=11$ all nonprojective summands have length $1$.
For $i=5$ the multiplicities in the head are $(0,1,d_5,0)$
and those in the socle are $(0,0,d_5,1)$. Thus the total length is $d_5+3$,
whether the summand starting at the second character has
length $2$ or $3$. As projectives have length $5$, the two
residues force $d_{11}=d_5=1$. The three choices left are
\[
 W'=[64,85,134]+jP_2,\qquad 0\le j\le2,\qquad
 d_2-b_2=c-1+j .
\]
The last equality follows from \eqref{bf:line}.
The self-dual indecomposable $W'$ is nonsimple by its composition
multiplicities, so $2d_2\le1+3j$. This excludes $c=3,4$.
For $c=2$ it gives $j=1,2$ and $b_2=0$. Thus at $i=2$ all
nonprojective summands have length $1$ and
$d_2=j+1\equiv2\pmod5$. Consequently $j=1$ and $d_2=2$.
For $c>0$ consider the integral resolution from $V_4^-$ to
$V_4^+$. As proved above, its four projective terms in order
from $V_4^-$ are $P_{15},P_{11},P_2\oplus P_{12},P_5$.
Apply $\Hom(P_*,-)$ to this resolution.
$\Hom(P_*,P_{15})=0$. Thus the differential from
$P_2\oplus P_{12}$ to $P_{11}$ induces a surjection after
applying $\Hom(P_*,-)$ and projecting onto the component for
$\chi_{176}$. Only $P_2$ contributes in the domain after projection.

Write $L_i$ for the projection at $176$ of
$\Hom(P_*,P_i)$, $i=2,11$, and $g_i$ for its length
modulo the intersection of the Hom lattice with that axis.
Use perfect symmetric forms on these projectives. Indeed
the symmetric or alternating part of a duality is invertible
by locality, and an ordinary constituent of multiplicity
$1$ and indicator $+1$ excludes the alternating case.
The pairing on the component at $176$ is given by composing
one map with the adjoint of the other and applying the symmetrising
form. The valuation of its Gram determinant on $L_i$ is $-g_i$
since its dual is the intersection with
the axis. Moreover $0\le g_i\le c$. In fact $25$ times
the ordinary coordinate idempotent on $P_i$ acts through
the socle modulo $5$ as above. On $\Hom(P_*,P_i)$
its image is therefore divisible by $5$, so
$5L_i$ lies in the intersection, and $L_i$ has rank $c$.

On this component the differential is a scalar $x$ taking
$L_2$ onto $L_{11}$. The composite with its adjoint
has positive valuation, being radical on $P_2$. Comparing
the Gram determinants gives
$g_2=c\,v_5(x^*x)+g_{11}$, hence $g_2=c$.
The only common constituent of $P_1$ with each of $P_*,P_2$
is $176$. Applying the determinant congruence to these
two pairs gives $s_{*,176}=c\,s_{1,176}$ and
$s_{2,176}=s_{1,176}$ modulo $2$. The valuation of the determinant on
$L_2$ for the pairing above is congruent to $c\,s_{2,176}-s_{*,176}$ modulo $2$,
since the coefficient of the matrix trace has valuation $-2$ and a change of lattice
basis contributes an even integer. Hence $g_2=c$ is even.

For $c=2$ the remaining $V_2^+$ has character
$[64,85,134,134,136,176]$ with two copies of $S_2$ in its head.
It has a perfect symmetric form by the same argument using $\chi_{64}$.
On the quotient $S_2\oplus S_2$ take a nondegenerate invariant alternating
form, choosing on the multiplicity space a form of type opposite to that
of the simple. Compose with the quotient in both variables and use the
symmetric form on $V_2^+$. This gives a skew-adjoint
endomorphism with image a sum of two copies of the simple in the
socle. It has square $0$ since the socle lies in the radical.
Lift to the $5$-permutation lattice and replace the lift $f$ by
$(f-f^*)/2$.
The lift vanishes on all ordinary components of multiplicity $1$.

In $\Hom(P_2,V_2^+)$ both $176$ and $136$ split off.
Indeed $P_1$ meets each module only at $176$, so their
form valuations there agree modulo $2$. The common
constituents with $P_9$ in each case are precisely $176,136$,
each of multiplicity $1$. The determinant congruence
gives agreement also at $136$. On either of these two axes
the difference between the valuations for intersection and
projection is $0$ or $1$ and is congruent modulo $2$ to the
difference of the valuations of the forms. Indeed the argument
above for a single axis of multiplicity $1$ applies since one
module is projective and composites through $V_2^+$ are radical
on $P_2$. Thus both differences vanish. On the
remaining lattice of rank $2$ at $134$ the endomorphism
would have rank $2$ on reduction by exactness of
$\Hom(P_2,-)$, contradicting square $0$. Thus $c=0$.

\emph{The two multiplications.}
The lists of ordinary constituents give a common verification.
For $B_2$ keep the numbering above. For $B_8$ take the projectives in the order
\[
 1,2,3,11,12,4,5,6,9,7,*,8,10,13,14,15,
\]
where $*$ denotes $P_*$. All the
columns have multiplicity $1$ on their supports $I_i$.
Work over $W(k)$, taking $k=\overline{\mathbb{F}}_5$ first.
All the ordinary components split over the fraction field,
since the characters are rational and each occurs with
multiplicity $1$ in a projective. The simples are self-dual.
Choose isomorphisms of the projective lattices with their duals and a
fixed invariant form in each ordinary component. Up to a common unit,
the symmetrising form given by the coefficient of the identity has
coefficients $w_h/25$ on the matrix traces, where $w_h=\chi_h(1)/625$.
By Lemma~\ref{lem:orderpair} the endomorphism ring of the lattice
$P_i$ consists precisely of the tuples in $\mathcal{O}^{I_i}$ satisfying
\[
  z_h\equiv z_l\pmod5,\qquad
        \sum_{h\in I_i}w_hz_h\equiv0\pmod{25}.
\]
For $i\ne j$ write $a_{ijh}$ for the least valuation of the
projection of $\Hom(P_j,P_i)$ at $h\in I_i\cap I_j$. By the
same lemma the least valuation in the intersection with the axis
is $2-a_{jih}$ and the difference is $0$ or $1$. Taking adjoints gives
$a_{jih}=a_{ijh}+s_{ih}-s_{jh}$, with $s_{ih},s_{jh}$
the valuations of the two forms on the multiplicity
spaces at $h$. Thus the difference $2-a_{jih}-a_{ijh}$
is congruent to $s_{ih}+s_{jh}$ modulo $2$. There are at
most two coordinates. By Lemma~\ref{lem:orderpair} the difference
is zero for one common constituent, and the two differences are
equal for two common constituents.
Take these differences modulo $2$. For each ordinary constituent the three differences for any three columns containing it sum to $0$ in $\mathbb{F}_2$.

The zero solution is impossible. In that case each space of maps
between distinct projectives splits into its coordinate lines.
The radicals of the endomorphism rings therefore annihilate these
spaces on reduction. The centre would have dimension at least
$1+\sum_i(|I_i|-1)>20$, whereas the centre of the block has dimension
$20$ by projecting the basis of class sums by the integral block idempotent.
The variables correspond to pairs of columns with two common
constituents. The table gives the rank $r$ over $\mathbb{F}_2$ of the
equations on triples above and the rank $s$ over $\mathbb{Q}$
of the matrix of exponents below. The last
column counts composable pairs of basis elements, namely
$\sum_j(\sum_i |I_i\cap I_j|)^2$.
\[
\begin{array}{c|rrrr|rr}
 &\sum |I_i|&\text{column pairs}&r&s&
      \dim&\text{products}\\ \hline
 B_2&62&32&31&27&248&4122\\
 B_8&59&24&23&24&203&2821
\end{array}
\]
Thus each system has just one nonzero solution. There are respectively $27,24$
pairs with nonzero difference. Scale the invariant form on each
ordinary simple and change bases in the multiplicity spaces so
that $s_{ih}$ is $0$ or $1$, taking the first incidence of each
ordinary character to have $s_{ih}=0$. For a difference $g$ the projected valuation is
\[
                  a_{ijh}=(2-g+s_{jh}-s_{ih})/2.
\]
After division by these powers of $5$, a lattice on two coordinates
$h,l$ with nonzero difference is the inverse image of the line spanned by
$(1,u_{ij})$ modulo $5$. For $i<j$ the four changes of basis
by units in the multiplicity spaces $(i,h),(i,l),(j,h),(j,l)$
change $u_{ij}$ by a monomial with exponents $1,-1,-1,1$
up to simultaneous change of sign. The ranks $s$ give independence
of these exponent vectors over $\mathbb{Q}$. By Smith normal form the
changes of units induce a surjection on the residues, since $k$ is
algebraically closed. Take $u_{ij}=1$ for $i<j$.
The orthogonality in Lemma~\ref{lem:orderpair} then gives
$u_{ji}=-w_h/w_l$ in $k$.

For example, write $e_h$ for the coordinate vector at $h$ and order
the coordinates increasingly. On the diagonal use the all-ones vector,
$5(e_h+r_{hl}e_l)$ for each intermediate coordinate $h$, and $25e_l$,
where $l$ is last and $r_{hl}$ lifts $-w_h/w_l$ modulo $5$.
In the scaled coordinates on a pair with nonzero difference use
$(1,\tilde u_{ij}),(0,5)$, with $\tilde u_{ij}$ a lift of $u_{ij}$.
For zero difference use the separate coordinate vectors after scaling.
Undo the scaling, multiply in the ordinary coordinates, expand in
these bases over $W(k)$ and reduce modulo $5$. This gives the two
multiplication tables.

For use in Appendix~\ref{app:coverd} the following calculation determines $V_2^+$.
For this calculation use the numbering $1,\ldots,15,*$
of the projectives of $B_8$ before the permutation above.
Adjoin $V_2^-=[29,74]$ to these projectives. Only $P_{10}$
and $P_4$ meet its support. The difference of valuations
for $P_4,V_2^-$ at $74$ is $0$, since there is just one
common constituent. For $P_4,P_{10}$ it is $1$, as for
every pair of projectives with two common constituents in
this block. Adding parities at $74$ gives difference $1$
for $P_{10},V_2^-$ and hence also at $29$. A change of
basis by a unit at $29$ in $V_2^-$ normalises the one new
slope. This determines the spaces of maps from the projectives
to $V_2^-$ and the action by composition.
Reducing as above, take the quotient by the radical at each
step and then the kernel of the corresponding projective cover.
The successive covers and the composition lengths of their
kernels are
\[
\begin{array}{c|cccc}
 i&0&1&2&3\\ \hline
 Q_i&10&5+9&1+2+8+12+{*}&5+11\\
 \text{length}&12&26&26&9 .
\end{array}
\]
Thus \eqref{bf:line} gives $V_2^+=[64,85,134]$.

\emph{The endomorphism algebras.}
Take the projective left modules $Ae_i$ and use the usual
composition of maps in the endomorphism algebra. Thus a map
$Ae_i\to Ae_j$ is right multiplication by an element of $e_iAe_j$.
In the second
mutation for $B_2$ take left projectives over the opposite of the
first endomorphism algebra. Thus if the first tilting complex has
summands $T_i$, the maps between the new projectives from $i$ to
$j$ are the maps from $T_i$ to $T_j$ in the homotopy category.

For the left mutation fixing the projectives in a set $J$, replace
every other $P$ by $[P\longrightarrow L]$ in degrees $-1,0$ for
a minimal left approximation in $\operatorname{add} J$.
The approximation triangles give generation. Any map to a shift
by $1$ is null-homotopic by the approximation property, and the
same holds for $-1$ by symmetry. Larger shifts have disjoint terms,
so the complexes are tilting. The following table
gives the calculations. For $\mathrm{Fi}_{22}[1]$ and $\mathrm{Fi}_{23}[2]$ use the basic orders determined in Section~\ref{spfi:sec} under \emph{Multiplication in the three basic algebras}.
\[
\begin{array}{c|c|r|r}
&J&\text{dimension before mutation}&\text{dimension after mutation}\\ \hline
 \mathrm{Fi}_{23}[2]&41&203&203\\
 B_2&1,4,9,10,11&248&284\\
 \text{second mutation of } B_2&1,5,7,8&284&340\\
 \mathrm{Fi}_{22}[1]&1,26,27,49,54&206&340
\end{array}
\]
For each approximation take bases modulo maps with a
final radical factor through a projective in $J$. Nakayama's
lemma gives minimality. Take cycles in degree $0$ in the
complexes of homomorphisms modulo boundaries and multiply representatives.
The first result is isomorphic to the basic algebra of $B_8$.
The two results of dimension $340$ are opposite algebras.
Use the order of the projectives in the multiplication
calculation, namely $1,2,3,11,12,4,5,6,9,7,*,8,10,13,14,15$
for $B_8$ and $1,\ldots,16$ for $B_2$. The corresponding
vertices on the Fischer side are respectively
\[
\begin{gathered}
 (41,63,32,51,40,12,37,8,73,27,55,59,7,9,6,2),\\
 (54,52,38,45,27,31,49,26,11,20,14,4,2,3,1,6).
\end{gathered}
\]
Consider the two isomorphisms over
$\mathbb{F}_5$. Take bases of the radical modulo its
square in each corner. Starting with the idempotents,
extend to a basis of each algebra by successive products
with lifts of these bases. For each arrow try images
in the radical of its corner, requiring independence
modulo the square in each corner. Products determine
the images of all basis elements. Reject a choice as
soon as a determined product disagrees with the image
of its expansion. For the second calculation reverse
multiplication on the Fischer side. The resulting maps
are invertible on $112$ and $212$ nonzero corners,
respectively, and satisfy
$\Phi_{ih}(xy)=\Phi_{ij}(x)\Phi_{jh}(y)$ for all
$16^3$ triples of indices. This involves $2821$ and $7668$
products of basis elements, respectively. For left modules
Rickard's tilting theorem~\cite[Theorem~6.4]{Rick89}
and~\cite[Theorem~3.3 and Corollary~3.5]{Rick91} give a standard
derived equivalence with the opposite of each endomorphism algebra.
Thus $\mathrm{Fi}_{23}[2]$ is derived equivalent to $B_8^{\mathrm{op}}$,
and the two mutations for $B_2$ give a derived equivalence with the
endomorphism algebra obtained for $\mathrm{Fi}_{22}[1]$, hence
with $\mathrm{Fi}_{22}[1]^{\mathrm{op}}$. Group inversion fixes
$B_8$ by self-duality of its simple modules and fixes the principal
block of $\mathrm{Fi}_{22}$. This gives the first two equivalences
of the proposition.

\emph{The Monster.}
Use the trivial central character of $2.\mathbb{B}$. The central
idempotent $(1+z)/2$ is fixed under $\Br_D$, and the corresponding
summand of the group algebra is the algebra of the quotient.
Again choose the summand whose Brauer quotient at $\Delta D$
has multiplicity $1$ on the centralisers. For the root of
$B_2$ the multiplicity space is the sum of the trivial representation and the
representation of dimension $2$ of $\mathfrak{S}_3$ inflated
to $E$.

Indeed write the unitary space as $W\perp\langle e\rangle$
with $(e,e)=1$ and $z$ represented by $(-I_W,1)$. Its
centraliser in $K$ acts on the affine points $[w+e]$ by
the group
\[
 L=\{g\in\mathrm{U}(W):\det(g)=\pm1\}.
\]
The special unitary lifts act there by $g\mapsto(\det g)g$
for $g\in\mathrm{U}(W)$, with scalar kernel of order $3$
and image $L$. In particular $L/\{\pm I\}\simeq
\mathrm{PGL}_2(5)\simeq\mathfrak{S}_5$. The involution $z$ fixes
the six isotropic points in $W$. On the $120$ others, $(w,w)=-1$.
The latter form a regular orbit of $\mathrm{SU}(W)$,
since the stabiliser of $w$ in $\mathrm{U}(W)$ maps
bijectively by the determinant onto the scalars of norm $1$.
On the sixty pairs $\{w,-w\}$ the stabiliser in
$\mathfrak{S}_5$ has order $2$ and is generated by the
image of $(1,-1)$ on $\langle w\rangle\perp w^\perp$.
Its determinant is $-1$, so it lies outside the image of
$\mathrm{SU}(W)$, which has index $2$. Thus this involution
is a transposition.

The commuting $\mathfrak{S}_3$ acts trivially on the six
points by double transitivity and acts on the sixty pairs
through the normaliser of this transposition subgroup
modulo the subgroup. The latter quotient is $\mathfrak{S}_3$
on the remaining letters. The action is faithful since
an outer diagonal automorphism multiplying $W$ by a scalar
of order $3$ and fixing $e$ commutes with $L$ and moves
the pairs. Indeed the kernel is normal in $\mathfrak{S}_3$
and does not contain its subgroup of order $3$. By the Pieri rule,
removing a horizontal strip of two boxes from $(3,2)$ gives $(3)$
or $(2,1)$. Thus the invariants of the transposition on the module
for $(3,2)$ afford the sum of the trivial character and the
character of degree $2$ on the remaining letters.
The augmentation for the action on six points gives the other character of
degree $5$, since the transposition fixes no isotropic
line in $W$ and hence has trace $-1$ on the augmentation.
This proves the assertion about the simultaneous action. On a
line the factors complementary to the common cyclic factor are $\mathrm{HN}$
and $2.\mathrm{HS}.2$. On the latter factor take the block
with trivial central character, so it suffices to pass to $\mathrm{HS}.2$.
The blocks with cyclic defect groups again have four self-dual
simples and inertial quotient of order $4$, so the same
argument on Brauer quotients applies. Thus the specified functor
is a stable equivalence of Morita type.

Let $\mathcal{F}$ denote the functor from $B_2$ to $M_4$ given
by this summand. In particular $\mathcal{F}$ sends the simple with character $5$ to that with character
$21$. Indeed the former is a trivial source module. By the formula
for the Brauer construction of a tensor product its quotient at $D$
is tensored with the bimodule quotient at $\Delta D$. The character $6$ on the
Baby Monster normaliser has trivial action of $F$. The chosen summand uses the trivial
character of $\mathfrak{S}_3$ on the multiplicity space, so the result is the extension
of the Steinberg module given by the augmentation on the unitary points. This is
precisely character $18$ found above for the quotient of the simple with character $21$.
Thus the assertion follows by Brou\'e correspondence~\cite[Theorem~3.2]{Broue85} and
indecomposability of the image of a simple module~\cite[Lemma~3.1(5),(6)]{ar14127301}.

In the numbering of the projectives of
$B_2$ the first eight corresponding simple modules have
indices $12,11,16,10,13,9,15,14$. On each side take
successively the first character in each pair and the difference
of the second and the first, restricted to $5$-regular elements.
The four pairs of ordinary characters are
\[
 \begin{array}{c|rrrr}
 B_2&(5,40)&(9,54)&(14,56)&(18,32)\\
 M_4&(21,79)&(28,63)&(30,67)&(31,58).
 \end{array}
\]
For the next four indices $7,5,3,2$ use the characters
of the Brauer quotients at the lines. In determining the
ordinary characters on the Monster side one tensors by the
character of degree $196883$, using the multiplicities of
the projectives for the cyclic blocks at a line before
subtracting projectives. In Appendix~\ref{app:fiveres} use
\emph{The choice of extension at $p=5$} and the calculation
through the determination of $P_{63}$ under \emph{The other four
trivial source modules}. Only the first eight pairs of
simple modules enter that calculation. The expressions
for the four additional Baby Monster characters are
\[
 14-56+93,\quad 9+18-32-54+105,\quad
 -9-18+32-105+130,\quad
 9-14+18-32+56-93+105-130+135 .
\]
The corresponding expressions on the Monster side use the
substitutions in the table and
$(93,105,130,135)\mapsto(92,104,155,161)$.
The following argument explains the passage from these ordinary calculations
to simple modules. Let $s^\circ$ be the character of a simple
module, also denoted by $s^\circ$, and let $s$ be a virtual
ordinary character with this restriction to the $5$-regular elements.
Write $r$ for its image under the functor given by the lifted bimodule.
If the composite with the adjoint is $1\oplus L$ with $L$
projective as a bimodule, then
\[
 \dim\End(\mathcal{F} s^\circ)-1=\dim\Hom(s^\circ,Ls^\circ)
             =\langle r,r\rangle-\langle s,s\rangle .
\]
Indeed the first equality is adjunction. For the second,
the decomposition of the composite lifts by uniqueness of
lifts as $5$-permutation lattices. Each indecomposable
summand of $L$ is a tensor product of a projective module
and the dual of a projective module. Its action on $s$ thus
gives a projective character with multiplicity determined by
$s^\circ$, by duality between simple and projective characters.
More generally, for two such simples $s^\circ,t^\circ$ with
images $r_s,r_t$ of $s,t$ one obtains
\[
 \dim\Hom(\mathcal{F} s^\circ,\mathcal{F} t^\circ)
 -\dim\Hom(s^\circ,t^\circ)
 =\langle r_s,r_t\rangle-\langle s,t\rangle .
\]
In both formulae it suffices that the bimodules are
$p$-permutation modules defining a stable equivalence of Morita type and the
inverse is the adjoint, as in the earlier applications.
Here the images and all simple quotients are self-dual, so equality
of the two squared norms gives simplicity as above. The bimodules
have no projective bimodule summands. Thus on corresponding simples
the two functors carry the simples to one another as modules
by Hu--Xi~\cite[Lemma~3.1(5),(6)]{ar14127301}, so $L$ vanishes on
these simples.

Here are details to exclude projective summands in this
argument. Suppose a module without projective summands has three semisimple layers
$A/B/A$ with $A$ a sum of distinct corresponding simples.
Write the actual image as $Y\oplus R$, where $Y$ has no
projective summand and $R$ is projective.
Each simple component of the socle inclusion remains nonzero
in the stable category, so the component into $Y$ is injective, as the summands of $A$ are distinct. By injectivity
of $R$ one may make the component into $R$ zero. In the
quotient by this socle the projection onto the head is still
nonzero in the stable category on each simple component. Indeed a projective
summand of the quotient would lift and split off in the
original module. The component from the quotient of $Y$
is therefore onto since the simples are distinct, and projectivity of $R$ allows the
component from $R$ to be made zero. Hence $R$ is a summand
of $\mathcal{F}(B)$. This is impossible for $R\ne0$, since the
bimodule has no projective summand and each simple has
indecomposable nonprojective image by Hu--Xi~\cite[Lemma~3.1(5),(6)]{ar14127301}.
\emph{The first difference for the Monster.}
In this comparison write $\rho_i$ for the ordinary Monster characters and again let $W$
be the module with character $\chi_5+\chi_{40}$. The image $\mathcal{F} W$ has no
projective summand by the preceding argument. It is an indecomposable
trivial source module with vertex $Q$ and has the simple quotient $S'$
of character $\rho_{21}^\circ$. Indeed the vertex cannot be $D$ by
the formula for the Brauer construction of a tensor product.
A nonzero map onto $S'$ is nonzero in the stable category, hence
also on Brauer quotients at $Q$ by Lemma~\ref{lem:linehom}.
By Brou\'e correspondence $(\mathcal{F}W)(Q)$ is therefore the
projective cover of $S'(Q)$ for $\Norm_{\mathbb{M}}(Q)/Q$
once the simplicity of $S'(Q)$ is established.

By the normaliser calculation under \emph{The choice of extension
at $p=5$} in Appendix~\ref{app:fiveres}, $\Norm_{\mathbb
{M}}(Q)/Q=C_4\times_{C_2}(\mathrm{HN}.2)$. Use only modules inflated from
$\mathrm{HN}.2$. Its blocks $2,3$ restrict to $\mathrm{HN}[2]$ with the same four simple
modules in table order, numbered $16,20,22,23$ for $\mathrm{HN}$,
by the character tables. The decomposition matrices in table
order have rows~\cite{CTblLib}
\[
                 e_1,\ e_1+e_2,\ e_4,\ e_2+e_3,\ e_3+e_4 .
\]
The only block of $\mathrm{HN}$ of defect $1$ is block $2$.
As the defect group of the centraliser block at $Q$ is $D$,
the projection at $Q$ takes this block on the complementary
factor. On modules inflated from $\mathrm{HN}.2$ it therefore
takes both covering blocks $2,3$.
Consider the permutation modules on the two classes of involutions $2A,2B$ of $\mathbb
{M}$. The fixed points of $Q$ are the respective classes of involutions in $\mathrm{HN}$,
by the fusions from \texttt{(D10xHN).2}. Thus the action on
each fixed point set factors through $\mathrm{HN}.2$. Each is one orbit under $\mathrm{HN}.2$. The
stabilisers are $4.\mathrm{HS}.2$ and $2^{1+8}_+.(\mathfrak{A}_5\times\mathfrak
{A}_5).2^2$. Indeed their central involutions fuse as indicated and their orders equal the
two centraliser orders. Inducing the trivial characters gives the following ordinary
rows on the two blocks.
\[
\begin{array}{c|cc}
   &2&3\\\hline
 2A&(1,0,0,0,0)&(0,0,0,0,0)\\
 2B&(2,2,0,0,0)&(0,1,0,1,0)
\end{array}
\]
The global $2A$ part in $M_4$ is $S'$. Its section on $\mathrm{HN}$ is $e_1$, so $S'(Q)$
is the first simple of block $2$ of $\mathrm{HN}.2$. No conjugate of $D$ fixes a $2B$
involution by the calculation in $\Cent_{\mathbb{M}}(D)$ above. Hence the second row
consists of projectives, twice the first projective in block $2$ and once the second in
block $3$. By Brou\'e correspondence the $2B$ part in $M_4$ contains $\mathcal{F} W$
twice.

To obtain a second bound take the whole projected induction $Z$ of $S$ from $2.\mathbb
{B}$. The fixed cosets of $Q$ give one orbit under its normaliser since among the two
classes of elements of order $5$ of $2.\mathbb{B}$ only $5A$ fuses to $5A$ in $\mathbb
{M}$. Thus the Brauer quotient is computed by induction of $S(Q)$ from the stabiliser over
$4.\mathrm{HS}.2$, followed by block projection. As shown above, $S(Q)$ is the first simple
in $\mathrm{HS}.2[2]$ with trivial action of the $C_4$ factor. It therefore factors
through $4.\mathrm{HS}.2$. Indeed the kernel of the projection to $\mathrm{HN}.2$ is
central in the normaliser quotient, so its image in $C_4\times\mathrm{HS}.2$ lies in
$C_4$.

On $4.\mathrm{HS}.2\cap\mathrm{HN}$ the character is the inflation of ordinary character
$10$ of $\mathrm{HS}.2$ of degree $175$ on the lift as a $5$-permutation lattice. The quotient used here
has kernel the central involution. Indeed the map in the character table library
$4.\mathrm{HS}.2\to\mathrm{HS}.2$ is onto on this intersection with this kernel, and two isomorphisms from the quotient onto $\mathrm{HS}.2$ differ by an inner automorphism, since it is
the full automorphism group of the simple group $\mathrm{HS}$. The two extensions to
$4.\mathrm{HS}.2$ differ by the sign of $\mathrm{HN}.2/\mathrm{HN}$. Inducing the
two extensions gives
\[
                     (4,2,0,1,1),\qquad(0,3,2,3,1)
\]
on blocks $2,3$ in this order. The other choice interchanges them and is impossible
since $S'$ splits off $Z$ and its quotient has the first ordinary character in block
$2$. The argument uses uniqueness of lifts as $5$-permutation lattices
for the normaliser quotient.

The observation on the path with four edges applies again,
starting at $S'(Q)$ and its sign twist. The ordinary vertices in
path order have positions $1,2,4,5,3$ in the two rows above.
In the first row the zero at position $3$ forces the copy at
position $5$ into the third projective, using up position $4$.
The two copies at position $2$ must therefore occur in two
copies of the first projective. In the second row the zero at
position $1$ forces three copies of the second projective.

Write $A$ for the projection of the $2B$ coset character and keep $Z$ for the character
of the whole projected induction above. In increasing ordinary order in $M_4$ they are
\[
\begin{aligned}
 A&=(2,1,0,0,0,1,0,3,0,0,1,2,3,1,1,0,1,0,2,0),\\
 Z&=(3,3,1,1,2,3,1,4,0,0,1,1,2,0,0,0,0,0,0,0).
\end{aligned}
\]
The character of $\mathcal{F} W$ is bounded by half each row. Its section on
$\mathrm{HN}$ is $(2,1,0,0)$. Enumerating subvectors of $\lfloor A/2\rfloor$ with this
section using the fusions in Appendix~\ref{app:fiveres} gives $[21,79]$ and
$[21,79,144,151,189]$. The zero at $189$ in $Z$ rules out the latter. After subtracting
two copies of $[21,79]$ from both rows, the summand for the second projective of block
$3$ occurs once in the first row and three times in the second. The only available
characters are $28,63$, each once, and both are required by its section $(1,2,1,0)$.
This determines the two trivial source modules. Since
$\chi_{40}-\chi_5$ is the character of the lift of $W$ minus
$2\chi_5$, its image is $\rho_{79}-\rho_{21}$.
The adjunction identity gives the second pair of simple modules.
For the first eight simple modules apply this argument to the
four trivial source modules whose characters are the sums in
the respective pairs. For the first character in each pair and
the corresponding trivial source modules see \emph{The first characters
in the four pairs} in Appendix~\ref{app:fiveres}.
For the other four modules the
first column gives the Baby Monster module, the middle
columns its head and socle and its middle layer, and the
last the ordinary character of the corresponding Monster
module. For the heart in the third case the table gives the character of the whole projective.
\[
\begin{array}{c|c|c|c}
 &\text{head and socle}&\text{middle}&\\\hline
 [56,93]&9&7+13&[67,92]\\
 {[32,54,105]}&10+14&5+15+16&[58,63,104]\\
 H(S_{10})&5+16&3+10+14&[63,104,155]\\
 {[54,130,135]}&3+10&2+5+7+16+16&[63,155,161]
\end{array}
\]
Here $S_i$ denotes the head of $P_i$ in $B_2$.
To obtain the layers, adjoin to the sixteen projectives of
$B_2$ one of $V_1^+,V_2^-,V_3^+,V_4^-$ as in
the corner calculation above. In each case the $44$ valuations
of the forms after normalisation satisfy equations of rank $43$
over $\mathbb{F}_2$. The nonzero solution has one further pair
with nonzero difference, involving the projective at $12,16,13,15$,
respectively. The $28$ exponent vectors are independent. Thus multiplication
and reduction give the module in each case. Taking four
successive kernels of projective covers gives the three
trivial source modules in the table and $V_2^+$, the latter
with layers
\[
      (6+9+11)/(4+8+12+12+13+13)/(6+9+11).
\]
The almost split sequence shows that $\mathcal{F}(H(S_{10}))$
is isomorphic in the stable category to the heart at $63$.
The argument for three semisimple layers excludes
a projective summand in its image since the pairs for $5,16$
are already known. By exactness $\mathcal{F}(P_{10})$ therefore
has the composition factors of the projective cover at $63$,
including its head and socle. As $\mathcal{F}(P_{10})$ is itself
projective, nonsingularity of the Cartan matrix gives an isomorphism.
The character $[63,104,155]$ of this cover is calculated in
Appendix~\ref{app:fiveres} from the first eight pairs. The other
three cases use uniqueness of lifts as $5$-permutation lattices.
Subtracting the already corresponding characters
gives the four substitutions above with squared norms
$3,5,5,9$ on either side. Thus the norm argument applies
successively.

Delete the twelve pairs. On $1,4,6,8$ the restrictions
of $V_2^+=[40,56,97,115]$ and of the projectives at
$9,11$ have respective layers
\[
         X=6/(4+8)/6,\quad Y=4/6/4,\quad Z=8/6/8.
\]
In the stable category they correspond to the restrictions of
$[67,79,140]$ and the projectives at $67,79$. The latter
projectives have supports $[67,92,140,167]$ and
$[79,140,151]$, respectively. Indeed $V_2^+=\Omega^4 V_2^-$
corresponds to $W_2^+=[67,79,140]$ in the stable category by
Appendix~\ref{app:fiveres}. Any projective summands in the
image of $V_2^+$ restrict to projectives by the argument above.

A short calculation gives the four remaining columns.
The expressions for the twelve corresponding simples are
triangular on the ordinary characters
\[
21,28,30,31,58,63,67,79,92,104,155,161.
\]
Thus none of these characters occurs in the four remaining columns. The other eight
characters $140$, $144$, $151$, $167$, $178$, $184$, $189$, $194$
have rank $4$ on the $5$-singular classes.
The following four characters vanish there and are independent.
\[
\begin{array}{ll}
 A_0=[140,151,167,189,194],& A_1=[167,178,194],\\
 A_2=[144,151,189],& A_3=[184,189,194].
\end{array}
\]
The coefficients in this basis are the entries at
$140,178,144,184$, respectively, hence are nonnegative
integers for the remaining columns. Write $L=[155,161,178]$.
Tensor products with the characters of defect $0$ numbered $16,74,70$
give the following projective characters on projection
to $M_4$, by ordinary scalar products.
\[
\begin{array}{c|l}
\text{characters tensored}&\text{projection}\\\hline
16,7&A_3\\
74,2&L+A_1+3A_3\\
70,2&L+A_0+A_1+2A_2
\end{array}
\]

One more projective character is needed. The permutation
character on cosets of the centraliser of a $2B$-involution
projects to
\[
 2[21,79]+[28,63]+[79,140,151]+2A_2+L .
\]
As proved under \emph{The first difference for the Monster},
there is no summand of vertex $D$. At $Q$ the two composition
vectors in blocks $2,3$ of $\mathrm{HN}.2$ are $(4,2,0,0)$
and $(1,2,1,0)$ by the decomposition matrix and the
involution stabiliser calculation. These are twice the first
and once the second projective, respectively. The corresponding
summands have characters $[21,79]$ and $[28,63]$, so the first
two terms account for all summands of vertex $Q$.
Pairing the projective remainder with $(79-21)^\circ$
gives the projective at $79$ with multiplicity $1$, leaving
$2A_2+L$ projective.

Pair both $2A_2+L$ and $L+A_1+3A_3$ with the last two
simple expressions. Each contains the projective at $155$
with multiplicity $1$ and the projective at $161$ with multiplicity $0$. The former
must contain $155,161$ once each. In the intersection
of the two characters only $178$ and $2$ copies of $189$
are also available. Vanishing on $5$-singular elements
forces the projective to be $L$. Thus $2A_2$ is projective.
The column $2A_2$ cannot itself be indecomposable since
the Cartan determinant is a power of $5$ and an even
column would make it even. By the nonnegative basis coordinates, $2A_2$ must
therefore be the sum of $2$ copies of the projective
$A_2$, and $A_3$ is indecomposable as well.

The remaining projective character $A_1+3A_3$ gives
a column $A_1+jA_3$ with $0\le j\le3$. The character
$A_0+A_1+2A_2$ gives the last column
$A_0+aA_2+bA_1$, $0\le a\le2$, $0\le b\le1$.
If $b=0$ then $j=0$, by nonnegativity at $184$.
Write $T,U,V$ for the simples under the columns at
$140,167,144$, respectively, where the column at $167$
means $A_1+jA_3$. Taking scalar products gives $T$ for
the restriction of $[67,79,140]$. The two restricted
projectives have classes $mT+U,nT+V$ with
$m=2+b$ and $n=2+a$.

In the Baby Monster corner one obtains
$\operatorname{Ext}^1(X,X)=0$. The spaces of stable homomorphisms
in both directions between $X$ and each of $Y,Z$ have dimension $1$.
For instance, the layers of $P_6$ in this corner are
$6/(4+8)/(1+6)/(4+8)/6$. The kernel of $P_6\to X$
has head $1$, whereas $X$ has no composition factor $1$.
To compute the homomorphisms solve the commutation equations
for the arrows in both directions along the square $1,4,6,8,1$.
The spaces of homomorphisms have dimension
$1$ and the subspaces of maps extending to the injective
envelope of the source have dimension $0$.
Thus $\operatorname{Ext}^1(T,T)=0$. As above, the socle of the
corner algebra annihilates the restrictions of the two omitted
projectives. Hence they have no projective summands and are
indecomposable by the stable equivalence and indecomposability of
$Y,Z$. Since $T$ is simple, the corresponding spaces of homomorphisms
on the Monster side also have dimension $1$ before passing to the
stable category. Hence each of the restrictions
has $T$ in both head and socle. In a composition series
of the first module the sections before and after the
sole $U$ are semisimple sums of $T$ by the Ext vanishing.
Each has length at most $1$ by the Hom bounds. Thus
$m=2$ and the layers are $T/U/T$. Likewise $n=2$ and
the other layers are $T/V/T$. Consequently $a=b=j=0$.

In the stable category take the cone of a nonzero map $X\to Y$
and then the cone of a nonzero map from this cone to $X$.
The second map is unique up to scalar. Apply $\Omega$.
On the Monster
side the first map includes the socle of $T/U/T$.
The second is the quotient onto $T$ with kernel $U$,
so the result is $U$. Similarly $Z$ gives $V$.
For the Baby Monster calculation a cone of $f:C\to D'$
is represented by the cokernel of $(f,\iota)$ into
$D'\oplus I(C)$, with $\iota$ the injective envelope.
Remove projective summands after each cokernel.
For $Y,Z$, respectively, the first cones have successive
layers, from the head downwards,
\[
 (4+6)/(4+8)/(1+6)/4,\qquad
 (6+8)/(4+8)/(1+6)/8 .
\]
The two spaces of maps from these cones to $X$ have dimension
$2$ each. The maps extending to the injective envelope of the
source span a subspace of dimension $1$ in each. Taking the
kernel of a projective cover after the second cone gives
$4/1/4$ and $8/1/8$, respectively.

Apply the shift $[1]$, inducing $\Omega^{-1}$ on the
Baby Monster side, and mutate
to the left fixing $6$. Each of $P_1,P_4,P_8$ has left
approximation with target a single copy of $P_6$, by the
multiplication in the corner. The module $\Omega^{-1}X$
has layers $6/(4+8)/1$. Applying $\Hom(-,\Omega^{-1}X)$
to each approximation gives an isomorphism between
one-dimensional spaces. Thus only the stalk at $6$
contributes, and the image is the simple at $6$.
On either module $4/1/4,8/1/8$ the change has a simpler
description. Since the module is zero at $6$, applying
the tilting functor gives cohomology in degree $1$
alone, cancelling the shift. The action is given by the
degree $-1$ components of the chain maps. Every map
between the corresponding old projectives extends to a
chain map by the approximation property, and a homotopy
changes that component by a map through $P_6$.
Thus the same endomorphisms act as before.
Hence after deleting the pair at $6,140$ these modules
still have layers $4/1/4,8/1/8$.

On $1,4,8$ the Cartan matrix is
\[
       \begin{pmatrix}5&2&2\\2&3&0\\2&0&3\end{pmatrix}.
\]
For $i=4,8$ the projective $P_i$ has a quotient with layers
$i/1/i$ as just proved. The algebra $\End(P_i)$ is local
symmetric of dimension $3$, hence isomorphic to $k[t]/(t^3)$.
A product of two radical maps through $P_1$ acts nontrivially
on this quotient. It cannot belong to the socle of $\End(P_i)$,
since the quotient kills the socle of $P_i$. Its square is
therefore nonzero. Thus $P_i$ has radical length at least $5$,
and its length is $5$ by the Cartan matrix. The successive
layers are $i/1/i/1/i$.
Thus the shift $[-1]$, inducing $\Omega$, takes $i/1/i$
to $1/i$ in the stable category.
Mutate to the right at $1$, using
$[P_4\oplus P_8\longrightarrow P_1]$ in degrees $0,1$.
Indeed take $f_i:P_i\to P_1$ and $g_i:P_1\to P_i$ such
that $(g_if_i)^2\ne0$, as above. Then $f_i$ and $f_ig_if_i$
are linearly independent, since $g_if_i$ and $(g_if_i)^2$
are. They span $\Hom(P_i,P_1)$ by the Cartan matrix, and
$\Hom(P_4,P_8)=\Hom(P_8,P_4)=0$. Thus the two $f_i$ give
a minimal right approximation. The nonzero map from $P_i$ onto
the socle of $1/i$ lifts through the cover $P_1\to 1/i$.
Since $f_i$ generates $\Hom(P_i,P_1)$ over $\End(P_i)$,
its composite with the cover is nonzero.
Applying $\Hom(-,1/i)$ to this approximation again gives
an isomorphism of one-dimensional spaces. The stalks
therefore give the simples at $4,8$. Delete these pairs.
The remaining diagonal entry is
$5+3+3-2(2+2)=3$ by the Euler form. On the Monster
side it is $3$ by the support $[184,189,194]$.
A split local symmetric algebra of dimension $3$ has
one-dimensional socle, so the square of its radical
is nonzero and the algebra is $k[t]/(t^3)$. Its two
nonprojective indecomposables are syzygies of one another.
A shift therefore gives the last pair of corresponding
simple modules.

Use Hu--Xi~\cite[Proposition~3.3]{ar14127301} to lift this last stable
equivalence to a Morita equivalence. Undo each shift
and mutation and reverse each restriction in turn.
All changes of projectives give standard equivalences,
so their stable functors are of Morita type by
\cite[Corollary~5.5]{Rick91} and~\cite[p.~66]{ar14127301}.
All algebras
are symmetric with split semisimple quotients and without
semisimple summands, as is also seen from the diagonal
Cartan entries at the mutations. The idempotents are
therefore stable under the Nakayama functor and the
specified stable equivalence pairs the deleted simples
in both directions at each step. Hence Hu--Xi~\cite[Theorem~1.2, p.~62]{ar14127301}
applies to the equivalence on the corner from
\cite[Lemma~3.4]{ar14127301}. In its proof
\cite[Proposition~4.5, pp.~85--87]{ar14127301} is applied on
p.~88 only after the corner equivalence has a derived lift. The proof of the theorem on pp.~88--89 combines the
standard equivalences of that proposition with a Morita equivalence. This gives the
third standard equivalence.

Finally the \href{https://brauer.maths.qmul.ac.uk/Atlas/spor/B/}{Baby Monster}
and the \href{https://brauer.maths.qmul.ac.uk/Atlas/spor/M/}{Monster}
are centreless with trivial outer automorphism group
by Lyons~\cite[Theorem~1.1 and Table~1, entries $F_2,F_1$]{Lyons}.
For either group $G$ an extension $A$ as in
\eqref{eq:brauercompat} is $G\times C$ with $C=\Cent_A(G)$,
since the action on $G$ is inner and $G\cap C=1$.
Compose the standard equivalences above with those for
the Fischer blocks in Proposition~\ref{spfive:twentyfive} and the matrix Morita equivalences
through $kF$ at the normalisers. Tensor a resulting
two-sided complex with the regular $kC$-bimodule graded
by the elements of $C$. For each $c\in C$ the induced
map sends the homogeneous unit $1\otimes c$ to $1\otimes c$
on the other side, exactly as the Brauer map does since
$c$ centralises $D$. These units span the homogeneous
components modulo the graded radical since the centres
of the blocks have residue field $k$. This gives
\eqref{eq:brauercompat} without requiring that the two
tilting equivalences for the Baby Monster induce the
preceding subgroup functors.
\end{proof}

\subsection{The prime $7$}\label{spor:seven}\label{gr:17.9}
In each of the eight blocks considered in this subsection the defect group $D$ is elementary abelian of order~$49$. The inertial quotient has order~$72$ in three cases and order~$144$ in the other five. From $2.F_4(2)[58]$ one reaches $\mathrm{Co}_1[1]$ by nine mutations in Appendix~\ref{app:conway} and the principal block of $F_4(2)$ by $36$ mutations in Section~\ref{ff:seven}. Appendix~\ref{app:conway} relates $\mathrm{Co}_1[1]$ to the opposite of a basic algebra of $2.\mathrm{Co}_1[46]$ by six mutations. The ordinary characters of $2.\mathrm{Co}_1[46]$ are closed under
complex conjugation, as one sees in the character table~\cite{CTblLib}.
Hence inversion induces an isomorphism from this block to its
opposite. The latter basic algebra is therefore Morita equivalent to
$2.\mathrm{Co}_1[46]$, from which five mutations give $\mathbb{B}[4]$.

For the other five blocks let $E=\Norm_{\mathrm{GL}_2(7)}(Q_8)$ and $A=k[D\rtimes E]$. Use the principal block of $F_4(2){:}2$. For this extension use the isomorphism of the complex in Appendix~\ref{app:torus} with the complex obtained by twisting both actions by a representative of the outer automorphism in the Sylow normaliser, with the isomorphism chosen there. The Brauer correspondents in the normalisers of $D$ for
\[
 \mathrm{Th}[1],\quad \mathbb{B}[1],\quad 2.\mathbb{B}[73],\quad
 \mathbb{M}[2],\quad \mathbb{B}[2]
\]
are isomorphic, in this order, to
\[
 A,\qquad A,\qquad\operatorname{Mat}_2(A),\qquad
 \operatorname{Mat}_7(A),\qquad A .
\]
The proof of these assertions about the normalisers follows below. Appendices~\ref{app:stable}, \ref{app:bm}, \ref{app:inclusion} and~\ref{app:th} give the stable equivalences and the first images of simple modules. For the four blocks of groups with trivial centre, Appendices~\ref{app:sevten}--\ref{app:endbsec} continue the calculation of the images under the equivalences of \S\ref{sev:start}.

\begin{lemma}\label{seven:large}
Let $P$ be a Sylow $7$-subgroup of $\mathrm{Th}\le 2.\mathbb{B}\le\mathbb{M}$, and denote its image in $\mathbb{B}$ also by $P$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each indecomposable summand of vertex $\Delta P$ of the bimodules for restriction and induction in Appendices~\ref{app:inclusion} and~\ref{app:bm} gives a stable equivalence of Morita type. These equivalences connect the five blocks $\mathrm{Th}[1],\mathbb{B}[1],2.\mathbb{B}[73],\mathbb{M}[2],\mathbb{B}[2]$.
\item For $\mathrm{Th}$ and $F_4(2){:}2$ the normalisers of $P$ are isomorphic over the normaliser in a common subgroup $\,{}^3D_4(2){:}3$ containing $P$. For some subgroup $Q\le P$ of order~$7$, the local maps at $Q$ inducing the differentials in Appendix~\ref{app:stable} can be chosen equal.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $T=\mathrm{Th}$ and $J=F_4(2){:}2$. Take embeddings of
$U={}^3D_4(2){:}3$ in $T$ and $F_4(2)$ as in Appendix~\ref{app:th},
conjugating in $T$ so that $P\le U$. Choose $Q=\langle q\rangle\le P$ of order $7$ with $|\Cent_U(Q)|=1176$ as there.
By the calculation of the normalisers in that appendix, $P$ is
self-centralising in $T$ and $J$. Its normalisers are isomorphic
over $\Norm_U(P)=P{:}E_0$, where $E_0=3\times\mathrm{SL}_2(3)$.
In each case the group induced on $P$ has order $144$ and
normalises $E_0$, hence its characteristic quaternion subgroup.
The latter acts absolutely irreducibly since a sum of linear
characters cannot be faithful. Its normaliser in $\mathrm{GL}(P)$
therefore has order at most $6|\Aut(Q_8)|=144$, giving precisely $E$.

The normalisers of $Q$ coincide, as do their intersections with
the normalisers of $P$. Thus the construction in
Section~\ref{ap:stable:seven} gives the same local map at $Q$
for both groups. This proves \textup{(ii)}. Write $\mathcal{C}_T,\mathcal{C}_J$
for the two complexes of Appendix~\ref{app:stable} for right modules.
The stable equivalence from $T$ to $J$ is induced by
$\mathcal{C}_T\otimes_{k[P{:}E]}\mathcal{C}_J^\vee$, with the second
factor in degrees $0,1$.

Next let $H=2.\mathbb{B}=\Cent_{\mathbb{M}}(z)$ for a $2A$ involution,
with $\langle z\rangle\times T\le H$ as in Appendix~\ref{app:inclusion}.
By An and Wilson~\cite[\S3, Table~1, pp.~123--124]{AW04} and~\cite[Proposition~4.1, Table~1, Lemma~4.3(c) and proof of Theorem~4.4]{AW10},
the elementary abelian group of order $49$ whose nonidentity elements lie in $7A$ is a defect group of $\mathbb{M}[2]$ and one may take
$z$ in the factor $K=\mathrm{PSL}_2(7)$ of its centraliser.
This defect group is a Sylow $7$-subgroup of $H$, so it is conjugate to $P$ in $H$.
By the calculation of the normalisers and centralisers of $P$ in
Appendices~\ref{app:bm} and~\ref{app:inclusion}, the centralisers in
$\mathbb{M},H$ are $P\times K,P\times D_8$, respectively, with $D_8$
dihedral of order $8$. The quotients of the two normalisers by
$K,D_8$, respectively, are both isomorphic to $P{:}E$.
For the corresponding blocks of defect $0$ of $K$ and $D_8$ take
the simple modules $V$ and their extensions $\widehat V$ to the
normalisers as in Appendix~\ref{app:bm}. Their degrees are $7$
for $\mathbb{M}[2]$ and $1,1,2$ for the inflations of $\mathbb{B}[1]$ and
$\mathbb{B}[2]$ and for the faithful block $H[73]$, respectively.
With $K_1=K$ or $D_8$, write $e_V$ for the central idempotent of the block of defect $0$ of $kK_1$ containing $V$. It is invariant under the normaliser. The map
\[
 e_V n\longmapsto \widehat V(n)\otimes nK_1
\]
induces an isomorphism from $kNe_V$ onto $\End_k(V)\otimes_k k[P{:}E]$
by~\eqref{eq:extends}, where $N$ denotes the respective normaliser
of $P$. This is
one block by faithfulness on $P$ (Appendix~\ref{app:stable}), hence
is the Brauer correspondent. Since $P$ is characteristic in $P\langle z\rangle$, the normaliser in $\mathbb{B}$ is $\Norm_H(P)/\langle z\rangle$. Its group algebra is isomorphic to the summand for the trivial central character of $\Norm_H(P)$, giving the asserted algebras for the two Baby Monster blocks.

For \textup{(i)} apply the theorem of Appendix~\ref{app:inclusion}
to the restriction from $H[73]$ to $T[1]$ and part~(1) of the claim
in Appendix~\ref{app:bm} to the other inclusions. The latter gives
restriction from both Baby Monster blocks to $T[1]$, induction
from the inflation of $\mathbb{B}[2]$ to $\mathbb{M}[2]$ and restriction
from $\mathbb{M}[2]$ to $H[73]$. For the Monster the proof there
uses (3) of Appendix~\ref{app:inclusion}
on direct summands of the permutation bimodules
induced from the diagonal vertices, since $P$ is not Sylow in the Monster.
After removing the $kQ$ factor at $\Delta Q$, the bimodule $J_0$ of
Appendix~\ref{app:bm} and its dual give a stable equivalence of Morita
type between the blocks of cyclic defect. They have no projective
summands. In each direction the image of a simple module is
isomorphic in the stable category to a simple module. Both blocks have positive defect and $k$ is algebraically
closed. Hence $J_0$ induces a Morita equivalence
by Hu and Xi~\cite[Proposition~3.3(4)]{ar14127301}.
\end{proof}

Fix the choices of the summands in Lemma~\ref{seven:large}.
Write $T=\mathrm{Th}$ and $H=2.\mathbb{B}$, with $\Zent(H)=\langle z\rangle$. Use the numbering
$b_i,m_i,\chi_i,\theta_i$ of the ordinary irreducible characters
of $\mathbb{B},\mathbb{M},H,T$ in Appendix~\ref{app:bm}.
Superscript $0$ denotes restriction to the $7$-regular elements.
In lists of images denote a simple module by its Brauer
character. Write $s_i$ for a reduction of a lattice affording
$\chi_i$ at the indicated indices. Denote by $Y,Y'$ the two
indecomposable summands of vertex $\Delta P$ of restriction from $H[73]$
to $\langle z\rangle\times T$, projected to $T[1]$ and viewed as
functors to $T[1]$ since $z$ acts as $-1$, by $R_i$ the corresponding summand of restriction from
$\mathbb{B}[i]$ to $T[1]$ for $i=1,2$, and by $I$ the corresponding
summand of induction from $\mathbb{B}[2]$ to $\mathbb{M}[2]$.
For induction inflate through $H$. All functors are projected
to the blocks under consideration.

\begin{lemma}\label{seven:input}
Let $X,X'$ denote the two indecomposable summands of vertex $\Delta P$ of restriction from $\mathbb{M}[2]$ to $H[73]$. Then $Y,Y'$ and $X,X'$ can be ordered so that
\[
\begin{aligned}
 R_1(1,b_6^0,b_3^0)&=(1,\theta_6^0,\theta_7^0),\\
 Y(s_{187},s_{185},s_{186})&=(1,\theta_6^0,\theta_7^0),\\
 I(b_{10}^0,b_2^0,b_4^0)&=(m_{13}^0,m_{10}^0,m_{15}^0),\\
 X(m_{13}^0,m_{10}^0,m_{15}^0)&=(s_{187},s_{185},s_{186}).
\end{aligned}
\]
\end{lemma}
\begin{proof}
Order the two summands as in the theorem of Appendix~\ref{app:inclusion},
so that the lifts of $Y^\vee(1)$ and $(Y')^\vee(1)$ have characters
$\chi_{187}$ and $\chi_{188}+\chi_{201}$, respectively.
In particular $Y^\vee(1)=s_{187}$. Let $q$ generate $Q$.
On the lifts of the images of $s_{185}$ and $s_{186}$ under either
summand the traces of $q$ are $3$ and $5$, respectively.
The two possible pairs of images, before ordering
the summands, are $\{\theta_2,\theta_6\}$ and
$\{\theta_7,\theta_{11}\}$ on ordinary characters.
The tensor product with constituents $185,186,187$ in
Appendix~\ref{app:th} gives $\theta_6,\theta_7$ for $Y$.
The argument there for simplicity of the reduction of $\theta_{11}$
uses the endomorphisms of $Y'(s_{186})$ and is independent of
restriction from the Monster.

By the calculation of the simultaneous choices in
Appendix~\ref{app:bm}, the exterior square of a lattice affording
$b_3$ distinguishes $\theta_6$ from $\theta_2$ in the first row.
The same calculation gives
\[
 R_2(b_{10}^0,b_2^0,b_4^0)=(W,\theta_2^0,\theta_{11}^0)
                    =Y'(s_{187},s_{185},s_{186}),
\]
where $W$ is the Green correspondent of the nontrivial linear
character of $E/E_0$. The choice of $W$ uses the Brauer quotient
at $P$. In particular it is not determined by the trace at $q$ alone.

The first two columns of (2) in Appendix~\ref{app:bm} give the
third row of the lemma, including $I(b_4^0)=m_{15}^0$ by the
calculation there with the character of degree $238$.

Finally, choose $X$ by (1) in Appendix~\ref{app:bm}, so that
$XI\simeq (Y')^\vee R_2$ modulo projective bimodules. Composing
the preceding equality for $R_2$ with $(Y')^\vee$ gives the last
row in the stable category. The images of the three simple modules
under $X$ have no projective summands, by the argument with
the heads of right projectives in Appendix~\ref{app:inclusion}
applied to the indecomposable nonprojective bimodule $X$.
This gives the asserted
isomorphisms of modules.
\end{proof}

For Appendix~\ref{app:start} use the following results of Appendix~\ref{app:th}. With $Y$ fixed as in
Lemma~\ref{seven:input}, follow it by the stable equivalence for the Thompson group of
Lemma~\ref{seven:large}. The first six spin modules
\[
 s_{185},\quad s_{186},\quad s_{187},\quad
 (\chi_{188}-\chi_{187})^0,\quad s_{195},\quad
 (\chi_{201}-\chi_{188}+\chi_{187})^0
\]
then have images $4,6,1,2/3/2,5,16$ for $F_4(2){:}2$, in that order, with layers
written from the head. The two differences of characters are the
Brauer characters of the head and the additional constituent of
the middle layer of $N_*=Y'^\vee(k)$, respectively. A lift of $N_*$
has character $\chi_{188}+\chi_{201}$ by Appendix~\ref{app:inclusion}. For the layer calculation that appendix tensors $\chi_{185}$ with the inflations of the projective characters
$b_7+b_9+b_{90}+b_{91}$ and $b_9+b_{43}+b_{74}+b_{90}$ of $\mathbb{B}[4]$. These
columns are the same in the two matrices $D_1$ and $D_2$ of
Appendix~\ref{app:conway}.
The representative $D_*$ of $Y^\vee(\theta_{11}^0)$ without projective summands has image $7$ in the stable category for $F_4(2){:}2$.
Only for its additional ordinary lift $\chi_{194}+\chi_{209}$ are
the restrictions from the Monster needed. They appear at the end of
Appendix~\ref{app:th}. The equality $I(b_4^0)=m_{15}^0$ was proved
before either restriction from the Monster was evaluated.
Thus the first four restrictions in Appendix~\ref{app:start}
do not require the proof in \S\ref{sev:principal} that the
Thompson module corresponding to $16$ is simple.
At the stage with twelve simple modules use the
changes of the basic algebra on the $F_4(2){:}2$ side from dimension $592$ to $422$ in
Appendix~\ref{app:integral}. Check duality there using the restricted projective modules before determining which of their spin composition factors correspond to $13,14$.

\subsubsection{Images in the stable category at $p=7$}\label{sev:start}\label{gr:17.9.1}
The following calculation uses the four equivalences for the groups with trivial centre. Write
$J=F_4(2){:}2$ and use the numbering of the primitive idempotents of
its principal block as in Appendix~\ref{app:th}. With the notation of Appendices~\ref{app:bm}
and~\ref{app:th}, the table gives the simple modules sent to the
simples for $J$ numbered $1,4,6$.
\[
\begin{array}{c|c|ccc}
 &\text{functor}&1&4&6\\\hline
 \mathrm{Th}[1]&\mathcal{F}&1&\theta_6^0&\theta_7^0\\
 \mathbb{B}[1]&\mathcal{F} R_1&1&b_6^0&b_3^0\\
 \mathbb{M}[2]&\mathcal{F} YX&m_{13}^0&m_{10}^0&m_{15}^0\\
 \mathbb{B}[2]&\mathcal{F} YXI&b_{10}^0&b_2^0&b_4^0
\end{array}
\]
The bimodule inducing $R_1$ is the Scott module for the inclusion of $T$ in $\mathbb{B}$. By Lemma~\ref{seven:input}
the last two lines use the same $X$. Indeed $XI\simeq(Y')^\vee R_2$
modulo projective bimodules, and the intermediate images in the
faithful block in both lines are $s_{187},s_{185},s_{186}$.
The other restriction summand $X'$ would send $m_{13}^0$ to $N_*$.

Here $\mathcal{F}$ is the stable equivalence from $T$ to $J$ in
the proof of Lemma~\ref{seven:large}. Write $N$ and $L$ for the common
normalisers of $P$ and $Q$, respectively, and $D_0=N\cap L$.
By Section~\ref{ap:stable:seven}, stable isomorphisms on $N,L$
which agree stably on $D_0$ give corresponding images whenever the
summands outside the principal blocks are projective.
In the calculation of the exterior and symmetric squares in
Appendix~\ref{app:th}, $T_6,T_7,T_9$ are $4,5,6$, respectively.
Thus the simple of degree $248$ corresponds to $5$, its exterior
square to $4$ and the complement of the trivial summand in its
symmetric square to $6$.

For all four functors use the following two observations. Set
\[
 h(U,V)=\dim_k\Hom(U,V),\qquad
 q(U,V)=[U]^{\mathrm{t}}C^{-1}[V]
\]
in a split basic symmetric algebra with nonsingular Cartan matrix
$C$, using columns of composition multiplicities. Let the exact
functor $F$ and its biadjoint $F^*$ induce mutually inverse stable
equivalences of Morita type between such algebras, as in
Appendix~\ref{app:lifting}. Both $h$ and $q$ satisfy adjunction,
the latter by the calculation of~\eqref{eq:stablecartan}.
Since $q(P_i,V)=h(P_i,V)=[V]_i$ for a projective cover $P_i$,
the difference $h-q$ vanishes if either argument is projective,
by symmetry. As $F^*FV$ differs from $V$ by projectives,
$h-q$ is invariant on applying $F$ to both variables. In
particular projective summands may be removed on either side of this
identity. For an integral corner the value of $q$ can be computed by
orthogonal projection of integral linear combinations of ordinary characters representing the classes onto the span of
the remaining projective characters. Their Gram matrix is $C$, and
the pairings with them are precisely the multiplicities on the corner.

Before restricting to complementary idempotents remove the projective
bimodule summands from the bimodule and its dual. By
Section~\ref{ap:lifting:cuts}, the restricted projective covers
of the simples to be deleted correspond stably. When applying either
functor to a module without projective summands, one may remove the
projective summands of its image before restriction. Indeed none of
them belongs to a vertex to be deleted, by the same subsection.
By Lemma~\ref{ap:lifting:lem:proj}, the restriction of a module
without projective summands still has none.
Temporary syzygies used to compute a change are undone before
deletion unless their projective terms are known to stay projective.

Cones in these calculations can be compared as follows.
Fix the stable equivalence at the current step, including the
equivalences induced by the mutations on both sides. For each object
choose an isomorphism from its image to the representative used on
the other side. Conjugation induces isomorphisms on the spaces of
maps in the stable category and preserves composition. In particular, a
nonzero map in a one-dimensional space is determined up to an
automorphism of its source. More generally, let $u:V\to W$
induce an isomorphism
\[
 \underline{\End}(V)\longrightarrow\underline{\Hom}(V,W),
 \qquad x\longmapsto ux .
\]
Any other such map is $uy$ for a unit $y$, since left
multiplication by $y$ is bijective on $\underline{\End}(V)$.
Likewise, if $\dim_k\underline{\Hom}(V,W)=d$, the map $V^{\oplus d}\to W$
given by a basis of this space is determined up to an
automorphism of $V^{\oplus d}$. In each case the triangles
are isomorphic. Their cones therefore correspond under the
given equivalence. For a summand of a cone one can then use
Krull--Schmidt and the dimensions of $\underline{\Hom}$ and
$\operatorname{Ext}^1$ when these distinguish the summand. At a deletion apply the
preceding restriction rule to the resulting objects. Do
not restrict an arbitrary representative of a stable homomorphism.

The next lemma gives a lower bound for the number of
indecomposable summands in the bounded derived category from
a decomposition in the stable category. Write $\overline Z$ for
the image of a bounded complex $Z$ there, with $[1]=\Omega^{-1}$.

\begin{lemma}\label{sev:split}
Let $k$ be an algebraically closed field, let $A$ be a finite-dimensional self-injective $k$-algebra and let $Z$ be a bounded complex of finite-dimensional $A$-modules. Suppose
$\Hom_A(Z^i,Z^{i+1})\to\underline{\Hom}_A(Z^i,Z^{i+1})$ is injective
for each $i$ and that $\overline Z$ is a sum of $r$ pairwise nonisomorphic
indecomposables. Then $Z$ has at least $r$ indecomposable summands
in $\Db(A)$, counted with multiplicity.
\end{lemma}
\begin{proof}
Take additive functorial projective resolutions of the terms of
$Z$, for example by the bar construction, and totalise to $P$.
In the differential graded algebra $C=\Hom^\bullet(P,P)$ quotient
by the ideal of maps zero in all sufficiently negative degrees of
the source. Write $C'$ for this quotient. Then $\mathrm{H}^0(C')$ is the
stable endomorphism ring of $\overline Z$. Indeed a cocycle in
the quotient is a chain map in all sufficiently negative degrees. At a sufficiently
negative degree it induces a stable homomorphism of the cokernels of the
incoming differentials. Passing one degree further left applies
$\Omega$, an autoequivalence of the stable category since
$A$ is self-injective. Maps of cokernels lift to chain maps in these degrees by
projectivity and the lifts are unique up to homotopy. A map
factoring through a projective has a lift zero below the chosen degree, and a homotopy in sufficiently negative degrees induces a map through a projective
on the cokernels. This proves the assertion by the description in
Appendix~\ref{app:lifting}. The same argument applies in every
degree with shifted target.

Filter both algebras by the difference of column indices, target
minus source, taking differences at least $j$ in $F^j$. This is a
finite multiplicative filtration. The map on cohomology of
the graded pieces, in degree $m$, is the sum over $i$ of
\[
 \Hom_{\Db(A)}(Z^i,Z^{i+j}[m-j])
 \longrightarrow
 \underline{\Hom}_A(Z^i,Z^{i+j}[m-j]).
\]
It is an isomorphism for $m-j>0$, is onto for $m-j=0$, and has zero
source for $m-j<0$. In particular for $m=1$ it is injective in
every column, using the hypothesis at $j=1$.

Given $y\in C'^0$ with $dy=0$, start with $x=0$ in $C^0$ and proceed in increasing order of $j$. At stage $j$ suppose
$dx\in F^j$ and $y-\bar x\in F^{\min(j,1)}$, allowing replacement
of $y$ by a cohomologous cocycle. In the graded piece $dx$ is a
cocycle. For $j\le1$ it maps to a boundary, and for $j>1$ the
first cohomology of this graded piece of $C$ is zero. Thus in
either case an addition to $x$ in $F^j$ makes $dx$ lie in
$F^{j+1}$. For $j\le0$, surjectivity in degree $0$
allows a further addition, closed in the graded piece, so that
$y-\bar x$ lies in $F^{j+1}$ after subtracting a boundary. For
$j>0$ maintain just $y-\bar x\in F^1$. This gives a cocycle of
$C$ lifting $y$ modulo $F^1$. Every cocycle of degree $0$ in $F^1C'$ is nilpotent by
boundedness and multiplicativity. Since the $r$ indecomposables
are pairwise nonisomorphic and $k$ is algebraically closed, the
semisimple quotient of $\mathrm{H}^0(C')$ is $k^r$. It contains no nonzero
nilpotent elements. Thus the classes of $x$ and $y$ have the
same image in this quotient.
Consequently $\End_{\Db(A)}(Z)$ maps onto $k^r$. The assertion
follows by Krull--Schmidt.
\end{proof}

Use the lemma when $Z$ has only two nonzero cohomology modules
and the total number of their indecomposable summands is $r$.
Each nonzero summand in the derived category has nonzero cohomology. Thus there are exactly $r$ such indecomposable summands, each with just one indecomposable cohomology module, and $Z\simeq\bigoplus_i \mathrm{H}^i(Z)[-i]$.
To determine $\overline Z$ inductively, shift each initial segment to place its last
term in degree~$0$. Its map to the next term given by the last
differential is nonzero in the stable category if its composite with the inclusion of the last term
is nonzero there. When the space of stable homomorphisms from the initial segment
has dimension $1$, taking the cone therefore gives the next
initial segment on both sides.

\subsubsection{The principal blocks of $\mathrm{Th}$ and $\mathbb{B}$}\label{sev:principal}\label{gr:17.9.2}
In the Thompson calculation write $S_i$ for the original simple at $i$ for $J$ and $W$ for the component of the exterior cube in the principal block in Appendix~\ref{app:th}. First determine the two syzygies used in Appendix~\ref{app:sevten}.

\paragraph{The two modules of degree $27\,000$.}
The reductions $D,D^\vee$ of $\theta_4,\theta_5$ are simple. Indeed among the principal projections of products of characters of defect $0$ with ordinary irreducibles and of projectives induced from maximal subgroups, those orthogonal to $\theta_i$ have rank $23$ and the pairings of the full list with $\theta_i$ have gcd $1$, for $i=4,5$. Here one can use the characters of defect $0$ of the subgroups and the columns of the decomposition matrices available in CTblLib~\cite{CTblLib}. As in Appendix~\ref{app:th}, positivity proves simplicity.

Let $K=\,{}^3D_4(2){:}3$. The components of the two restrictions in the principal block of $K$ have ordinary constituents $(17,22,36,41)$ and $(18,21,36,41)$, of total degree $15\,534$, and the remaining constituent in either case has defect $0$. The following calculation shows that these two components are $\Omega_K^4 k$ and $\Omega_K^{-4}k$ in some order. Work over an unramified $7$-adic ring containing the roots of unity of order prime to $7$ needed for the characters. In particular the Thompson characters have conductor $3$ and simple reduction, so the lattices can be taken over such a ring by lifting a primitive idempotent for their reduction and projecting to their ordinary constituent of multiplicity $1$.

Take incident point and line parabolics $P_0,P_1$ in $K$ and let $D_i=\Osub_2(P_i)$, $U=\Osub_2(P_0\cap P_1)$. The orders of $D_0,D_1,U$ are $512,2048,4096$ and $D_0D_1=U$. The quotients of the parabolics are $\mathrm{L}_2(8){:}3$ and $\mathfrak{S}_3\times(7{:}3)$. Here $\Zent(U)=\Zent(D_0)=\langle z\rangle$ has order $2$, and $D_1$ is the only one of the fifteen maximal subgroups of $U$ with centre of order $4$. These calculations can be made in the sixth primitive permutation group of degree $819$ in GAP~\cite{GAP}. Take the stabiliser of a point, a second point in the orbit of length $18$, and the setwise stabiliser of the triple formed by these two points and their unique common neighbour. On the three nonidentity elements of $\Zent(D_1)$ the images of $P_1,U$ have orders $6,2$.

In $H=\Cent_{\mathrm{Th}}(z)=2^{1+8}.\mathfrak{A}_9$, $D_0=\Osub_2(H)$. Indeed $P_0$ centralises $z$. Write $R$ for the image of $D_0$ in $\mathfrak{A}_9$. As the kernel of $P_0\to \mathfrak{A}_9$ is a normal $2$-subgroup, the kernel lies in $D_0$, so the image modulo $R$ is $\mathrm{L}_2(8){:}3$. Thus $|R|$ divides $|\mathfrak{A}_9|/1512=120$, giving $|R|\le8$. The subgroup $\mathrm{L}_2(8)$ of this quotient acts trivially on $\Zent(R)$ since it is simple of order $504$ and $|\operatorname{Aut}(\Zent(R))|\le168$. Thus an element of order $7$ in $\mathfrak{A}_9$ centralises $\Zent(R)$. Its centraliser has odd order, whence $R=1$. The image $U/D_0$ is a Sylow $2$-subgroup of $\mathrm{L}_2(8)$. Its normaliser contains an element of order $7$ acting transitively on its nonidentity elements. These involutions therefore all fix $1$ or all fix $5$ of the nine letters. Averaging the numbers of fixed letters excludes $5$. Since the involutions commute, their unique fixed letter is common to them all. Thus $U/D_0$ acts regularly on the other eight letters. Number these by $\mathbb{F}_8$ so that $U/D_0$ acts by translations. Its normaliser in $\mathfrak{A}_9$ is the full affine group on $\mathbb{F}_2^3$, since the translations and the transvections are even. Thus $\Norm_{\mathrm{Th}}(U)/U=\mathrm{GL}_3(2)$. The stabiliser of $z$ in $\Norm_{\mathrm{Th}}(D_1)$ is $\Norm_{\mathrm{Th}}(U)$ since $D_1$ is characteristic in $U$ and $D_1D_0=U$. It follows that $\Norm_{\mathrm{Th}}(D_1)/D_1$ is the direct product of $\mathrm{GL}_3(2)$ with $\mathfrak{S}_3$. Indeed the kernel on the three involutions has order $168$ and maps isomorphically to $\Norm_{\mathrm{Th}}(U)/U$ since $U/D_1$ acts faithfully. This transposition centralises the kernel since $U/D_1$ is normal in the stabiliser. Its conjugates generate the $\mathfrak{S}_3$ of $P_1/D_1$, giving the direct product.

On taking $D_0$-fixed points in either Thompson lattice the character on $\mathfrak{A}_9$ is the irreducible of degree $120$, by restriction to $H$ and averaging. The reduction has factors of degrees $19,101$ by the decomposition matrix of $\mathfrak{A}_9$ in CTblLib~\cite{CTblLib}, and is nonsplit. Otherwise in a lift of a basis adapted to the two summands every off-diagonal block would be divisible by $7$. For indices $i,j$ in different summands, matrix coefficient orthogonality gives $\sum_{h\in \mathfrak{A}_9} h_{ij}(h^{-1})_{ji}=|\mathfrak{A}_9|/120$, of valuation $1$. There is one nonsplit extension in either direction up to isomorphism by the Brauer tree. They are obtained from the Specht lattice for $(5,2,2)$ and its dual restricted to $\mathfrak{A}_9$.

Let $e$ average over $U$. The $U$-fixed space has dimension $22$, with contributions $2,2,12,6$ from the four principal constituents and $0$ from the other constituent. For the two simple reflections the operators on this space are $t=8ewe$ for $w:x\mapsto1/x$ on the nine letters and $s=3p-1$, where $p$ projects onto the trivial $\mathfrak{S}_3$-summand of the $D_1$-fixed space by averaging. In fact the sum over the two nontrivial cosets of the subgroup of order $2$ of $\mathfrak{S}_3$ gives $3p-1$ on its fixed vectors. The $D_1$-fixed space has dimension $36$ and trace $-6$ on a $3$-cycle of $\mathfrak{S}_3$, by averaging the four characters over $D_1$ and over its coset at that element. Take an element of order $3$ in $P_1'$ acting nontrivially on $\Zent(D_1)$. For the average on its coset use the classes in $K'$ only. The orders and the numbers of fixed points of each element and its square on the $819$ points suffice there. The four contributions are $0,0,0,-6$. Thus the multiplicities of the trivial representation, the sign representation and the representation of dimension $2$ are $8,0,14$ since the transposition fixes a space of dimension $22$. In particular $p$ has rank $8$ and commutes with $\mathrm{GL}_3(2)$ by the direct product above.

Here are details of the calculation in $e kK e$. Take $h,g$ to be multiplication by a generator of $\mathbb{F}_8^\times$ and the field automorphism, with $g^{-1}hg=h^2$. Together with $s,t$ they generate the algebra by the Bruhat decomposition and the product formula when lengths add. Indeed the $12$ Weyl group elements and the $21$ elements of $7{:}3$ give the $252$ double cosets of $U$. One can choose representatives of the two simple reflections among the translates of the double cosets consisting of $2,8$ right cosets respectively by requiring $s$ to commute with $h,g$ and $t$ to invert $h$ and commute with $g$ in the sense that $hth=t$ and $gt=tg$. These conditions determine the translates since the centre of $7{:}3$ is trivial.

For each Specht module above average the polytabloids of the standard tableaux over $U/D_0$ and use their span. The centraliser of the linear group has dimension $5$. Of its $7^5$ elements over $\mathbb{F}_7$, $49$ are idempotents of rank $8$ and three of these give $(st)^3=(ts)^3$. It suffices to enumerate over $\mathbb{F}_7$ since the two simple Thompson characters are fixed by Frobenius and the representations descend to $\mathbb{F}_7$. In each direction the nonsplit extension on $\mathfrak{A}_9$ is also defined and unique up to isomorphism over this field.

Take successive kernels of projective covers from the trivial module of $K$. In degrees $3,4$ the covers are each sums of two indecomposable projectives, all summands of $k[U\backslash K]$ up to isomorphism. The fourth syzygy has the first of these two characters in one numbering of the dual characters. For a projective generator take the components in the principal block of two modules induced from $U$. Use the trivial character and a character of degree $4$ whose multiplicities in the restrictions of the seven triples of simples, in increasing order of degree, are $(0,0,1,0,0,1,1)$. Such a character is found by scalar products in $U$, using the fixed points of an element and its square in the action on $819$ points for the fusion. The trivial character gives $(1,1,0,1,1,0,0)$. Thus the sum contains each cover once. Multiply the intertwiners on the double cosets by composition, project to the principal block of dimension $708$ in this endomorphism algebra and split the identity into primitive idempotents. At each step take the cover given by the head of the preceding kernel and subtract that kernel's ordinary character from the lifted cover character. The matrices on its $e$-part can be computed by the double cosets of $U$ acting on the projectives. For each candidate for $p$ solve the four intertwining equations for $h,g,s,t$ from this syzygy or its dual. The dimensions of the three solution spaces, in increasing order, are respectively $(2,2,3),(3,3,4)$ on the Specht module and $(2,3,4),(2,2,3)$ on its dual, for either choice $h$ or $h^{-1}$. In every space of dimension $4$ the maximum rank among the $7^4$ linear combinations of a basis is $22$. The endomorphism space on the $e$-part of the syzygy has dimension $4$.

When the two ordinary characters agree, the module of homomorphisms between the lattices of $U$-fixed points over $e\mathcal{O}Ke$ has rank $4$ over the valuation ring $\mathcal{O}$, since all four distinct constituents have nonzero $U$-fixed points. Its reduction is injective by saturation, so only the cases of dimension $4$ are possible and the isomorphism lifts. This also gives an isomorphism before taking fixed spaces. Indeed take the fourth syzygy of $k$ and the component in the principal block of the restriction from the Thompson group with that ordinary character, with their lifts as above. Precompose the integral isomorphism on fixed spaces with the cover of the syzygy. Since the cover belongs to the additive closure of the permutation lattice on the cosets of $U$, the composite comes from a map of $K$-lattices. This map kills the kernel of the cover over the fraction field since all constituents of the target survive $e$, and hence kills it integrally. The induced map on the syzygy is injective on reduction since the socle embeds into the projective in degree $3$, all of whose simple socle constituents survive $e$. Equality of dimensions proves the assertion.

Consequently $\Omega_{\mathrm{Th}}^{-4}D$, for the choice with positive syzygy on $K$, restricts to $P$ as $k$ plus copies of $kP$. Its indecomposable nonprojective summand has trivial source by induction from a Sylow subgroup, and its Green correspondent is linear since the restriction has just one nonprojective indecomposable summand. Its restriction to $K$ is trivial modulo projectives, so this linear character is trivial on $\Norm_K(P)$ by restriction and cancellation. Thus the only possibilities are the two characters of $E/E_0$. To exclude the trivial sign observe that the component of the symmetric square of $D$ in the principal block has ordinary constituents $\theta_5,\theta_{25},\theta_{33},\theta_{41},\theta_{44}$, up to complex conjugation, with traces $1,4,3,-9,2$ on $7A$. A primitive integral map onto a lattice for the dual character reduces to a surjection onto $D^\vee$. It cannot factor through projectives since this would split off the cover, and no subsum containing the first trace vanishes. Thus there is a nonzero stable homomorphism $D^{\otimes3}\to k$. But $\mathrm{H}^{12}(\mathrm{Th},k)=0$ by restriction to $P$. Indeed for $V=(k\otimes_{\mathbb{F}_7}P)^*$ the fixed spaces under $E$ in $\operatorname{Sym}^6 V$ and $\bigwedge^2 V\otimes\operatorname{Sym}^5 V$ are zero, by averaging over the $144$ matrices normalising $Q_8$. Both traces of the averaging operators are $0$ modulo $7$, and the symmetric power of dimension $7$ has nontrivial action. This excludes $\Omega^4 k$. Thus by Green correspondence and Appendix~\ref{app:th} the two modules are $D_\pm=\Omega^{\pm4}W$.

The equivalence in Appendix~\ref{app:sevten} on the side of $J$ starts with right mutations at
\[
 2,2,2,2,20,24,12,9,12,13,13,13 .
\]
Writing $L_i,R_i$ for left and right mutation at $i$, continue with
\[
 L_{13},L_{12},R_3,L_{12},R_5,L_{16},R_4,L_{19},L_1,L_{13},L_5,L_4
\]
and a single right mutation at $\{1,9,16\}$. Taking the minimal approximations in this order gives an algebra of dimension $805$. On applying the resulting equivalence to $\Omega^4S_2,\Omega^{-4}S_2,2/3/2$ and removing projective summands one obtains the simples $2,13,9$, respectively. The simples at $1,4,5,6,7,8,16$ keep their numbers. In particular $D_+,D_-$ correspond to $2,13$, respectively.

\paragraph{The inverse image at $8$.}
Write $J_0$ for the projective-free inverse image of $S_8$. Its character is
$(\theta_{25}-\theta_7-\theta_{11})^0$. To see this, denote by $V$ the module of degree $248$ and write $u=\theta_7^0$, $v=\theta_{11}^0$, using also $u,v$ for the corresponding simples. First compute the characters of the three trivial source modules of vertex $Q$ used here. Write them temporarily as $R_1,R_3,R_5$, according as their Brauer quotients cover $k,V(Q),u(Q)$ on $L/Q$. By Appendix~\ref{app:th}, $V$ restricts to $Q$ as three trivial summands and copies of $kQ$. On the regular classes of $\Cent_L(Q)/Q$ of orders $1,2,3,4$ the values of $V(Q)$ are $3,-1,0,1$, obtained by evaluating $\theta_2$ on the corresponding classes of orders $7,14,21,28$. Hence it is simple on this subgroup. Its form is orthogonal and its determinant is trivial. Indeed $\bigwedge^3 V$ has quotient $W(Q)$, and $W$ restricts to the sign modulo projectives on $L$. This sign is trivial on $L$, since $L$ is contained in $F_4(2)$ by Appendix~\ref{app:th}. The symmetric square of this module of dimension $3$ is the direct sum of the trivial module and the simple $u(Q)$ of dimension $5$, by restriction to $\mathrm{PSL}_2(7)$. Also $v(Q)=u(Q)$ since $W\otimes u$ is isomorphic to $v$ modulo projectives and $W(Q)$ is trivial. These Brauer constructions use permutation bases on $Q$, which also give permutation bases on the symmetric powers. The exterior powers have the same property since $Q$ has odd order.

The Scott module $R_1$ has character $\theta_1+\theta_8$. Tensoring it with $V$ and projecting to the principal block gives $R_3$ of character $2+6+16$. Tensoring $R_3$ with $V$ gives $R_1+R_3+R_5$ up to projectives in that block. Indeed on the quotient of dimension $3$ the tensor square has the three constituents just listed, each once. More explicitly, tensoring the projective covers of the simples of dimensions $1$ and $3$ by the simple of dimension $3$ gives, in the principal block of $\mathrm{PSL}_2(7)$, first the cover of the simple of dimension $3$, then the sum of the three covers by Brauer reciprocity. Their extensions to $L/Q$ are determined by the maps onto the indicated simple modules. For the first product all three ordinary constituents have positive trace on $7A$, so no projective occurs.

After subtracting the first two summands from the second product the ordinary constituents left are $7,8,11,16,19,25,43,44$, each once. The characters $\theta_7,\theta_{11}$ both occur in $R_5$. In fact the quotient onto $u(Q)=v(Q)$ gives maps to $u,v$ by adjunction from the permutation module on the cosets of $Q$, and these lift integrally since their restrictions are permutation lattices on $Q$. The regular summands of the reductions on $Q$ split off integrally, and the remaining ranks equal the traces at a generator of $Q$. Moreover $R_1\otimes v$ contains $R_5$ by the quotient of its Brauer construction onto $v(Q)$, and does not contain $\theta_{19}$. The projective part therefore contains the constituent $19$. Among the listed constituents avoiding $7,11$ the only nonempty subsum vanishing on all $7$-singular classes is $8+16+19+43+44$. Thus this is projective and $R_5$ has character $\theta_7+\theta_{11}+\theta_{25}$.

The functor $\mathcal{F}$ of \S\ref{sev:start} takes $R_5$ to the indecomposable summand with layers $(6+7)/8/(6+7)$ used in Appendix~\ref{app:sevhand}. By the calculation of stable homomorphisms between summands of permutation modules on cosets of subgroups of order $7$ in Appendix~\ref{app:th} (the two Scott modules), an isomorphism of the Brauer quotients as $L/Q$-modules gives stable isomorphisms on $N,L$ agreeing on $D_0$. This uses only the given isomorphism at $Q$, so applies to $R_5$ as well. On the $J$ side remove the Scott summand of character $1+2+5$ from the component in the principal block of the permutation module on the cosets in $J$ of the first parabolic of $F_4(2)$ in CTblLib~\cite{CTblLib}. The constituents left are $8,9,15$, of degrees $5,5,4$ modulo $7$, so no nonempty proper subsum can belong to a summand of this module with vertices of order at most $7$. Its trace is $14$ on $7A$. The two simple reductions of characters $8,9$ embed by intersection with each ordinary subspace and occur in the head by duality. By restriction to $F_4(2)$ and its decomposition matrix, character $15$ reduces to $S_6+S_7+S_8$ in the Grothendieck group. Indeed its restriction has ordinary constituents $11,12$ and the reduction has multiplicities $2,1,1$ at positions $5,6,7$ within the principal block. The two extensions over position $5$ are interchanged by the sign, which fixes character $15$. The remaining factor $S_8$ occurs only once, so cannot be in either end by self-duality. This gives the stated layers. The map to $S_6$ survives stably. By Lemma~\ref{lem:linehom}, on the Thompson side a homomorphism to $u$ from such a trivial source module is nonzero in the stable category precisely when the induced homomorphism at $Q$ is nonzero. Take the corresponding trivial source module for the Thompson group by the Brou\'e correspondence, with the same Brauer quotient at $Q$. It belongs to the principal block by Brauer's third main theorem since the centraliser and its principal block are common to the two groups. Its nonzero map to $u$ in the stable category forces its quotient at $Q$ to cover $u(Q)$. Hence it is $R_5$.

Apply the normalised inverse functor to these layers. Maps to and from $u,v$ each have dimension $1$ by adjunction and already occur on $R_5$. Thus any projective summand would remain on removing the head and socle, whereas the image of $S_8$ has no projective summand. Removing $u+v$ at each end gives the claimed character of $J_0$. The uniqueness of the four maps also gives self-duality. The values of $q$ on the diagonal for $S_8$ and $J_0$ are both $93/49$, by the Cartan matrix of the original algebra of dimension $502$ and the scalar product on regular classes, respectively. Thus $J_0$ has endomorphism ring $k$.

Use principal projections of the products $\theta_i\theta_j$ for
\[
\begin{gathered}
 i=9,\ j=3,4,9,10,11,\qquad i=14,\ j=3,4,6,7,\\
 i=21,26,\ j=2,3,\qquad i=31,37,38,\ j=2.
\end{gathered}
\]
In each case the first character has defect $0$. Add the inductions of characters $10,5,6$ of the first three maximal subgroups respectively, all of defect $0$, again projecting to the principal block. Also use the sum of the two exterior squares of the modules of degree $27\,000$. They are projective since the modules are endotrivial of dimension $1$ modulo $7$. Indeed the trace of interchange is the dimension, whereas the trace of the identity on the tensor square is its square. These traces agree and are nonzero modulo $7$. The tensor square is endotrivial, so interchange acts as the identity stably, proving the assertion. For $\theta_4,\theta_5$ the components of the exterior squares in the principal block have characters $28+43+48$ and $27+43+48$, respectively. After projection to the principal block replace each nonreal character on the list by its sum with its dual.

If a self-dual module with endomorphism ring $k$ is nonsimple, then any simple quotient $B$ is nonisomorphic to its dual, which embeds in the socle. Thus $B+B^\vee$ annihilates each of the self-dual projectives pairing at most once with the module. The self-dual character space on regular classes in this block has dimension $18$, by taking the rank of the sums of ordinary irreducible characters with their duals. For $J_0$ the indicated projectives have rank $16$ and vanish on $4,5,12,13$, by ordinary scalar products. For the module of character $(1-\theta_8+\theta_{19})^0$ in Appendix~\ref{app:th} they have rank $17$ and vanish on $4,5$. This latter module is self-dual by removal of the two dual outer layers of $W$ and cancellation of the trivial summand. The value of $q$ on the diagonal is $123/49$ for both this module and $S_{16}$, so it too has endomorphism ring $k$. In either case $B$ cannot be $D_+$ or $D_-$ since, in the heart of Appendix~\ref{app:sevten}, $D_+,D_-$ correspond to the simples at $2,13$ and there are no nonzero stable homomorphisms from $8$ or $16$ to either of them. This proves simplicity at $16$ and leaves for $J_0$ only
\[
 [B]+[B^\vee]=x(\theta_{12}+\theta_{13})^0+y(\theta_4+\theta_5)^0
\]
with $x\ne0$. These two vectors are independent since the first survives the idempotent below and the second does not.
Let $b$ be the central idempotent for the character $\phi$ of
degree $35$ numbered $7$ for $H=2^{1+8}.\mathfrak{A}_9$. The multiplicities on restriction of $J_0,\theta_{12}^0,\theta_{13}^0,\theta_4^0,\theta_5^0$ at this character of defect $0$ are $2,1,1,0,0$, respectively. Since $\phi$ is real, $B$ and $B^\vee$ have equal multiplicity at $\phi$. Thus $x$ is a positive integer, equal to this common multiplicity, and $x=1$ since $B,B^\vee$ both occur in $J_0$. It follows that $y$ is integral by the independence of the irreducible Brauer characters. The two factors $B,B^\vee$ exhaust the image of $b$ in a composition series of $J_0$. All other factors are killed by $b$, as are the two modules of degree $27\,000$.
Additivity of trace would then give
\[
 (\theta_{25}-\theta_7-\theta_{11}-\theta_{12}-\theta_{13})(ba)
 \equiv0\pmod7
\]
for every group element $a$, using the integral lift of $b$.
Here is an element giving a nonzero trace. Use the \href{https://brauer.maths.qmul.ac.uk/Atlas/spor/Th/}{ATLAS} generators $a_0,b_0$ on the $248$-dimensional module over $\mathbb{F}_7$ and the generators $c,d$ in the indicated order from the program for maximal subgroup $3$, taking this subgroup for $H$. With $x^y=y^{-1}xy$ let
\[
\begin{aligned}
 u_0&=(c^2d^7cd^2c^3d^2c)^9,\qquad z=u_0^2,\\
 p&=u_0u_0^d,\qquad q=u_0u_0^{cd},\qquad
 w=a_0b_0^2a_0^2b_0^2a_0^3b_0^4a_0^3b_0,\\
 g&=q^{w(p^w z)^7},\qquad t=cd^4cd^2cd^3cd^4cdcdc,\qquad a=tg .
\end{aligned}
\]
Write $\eta=\theta_{25}-\theta_7-\theta_{11}-\theta_{12}-\theta_{13}$, $Q_0=\Osub_2(H)$ and $\pi:H\to \mathfrak{A}_9$ for the quotient. For $\alpha=\pi(h)$ define $f(\alpha)=\sum_{x\in Q_0}\eta(xhg)$ modulo $7$. This is independent of the lift and invariant under $\alpha\mapsto\pi(y)^{-1}\alpha\pi(gyg^{-1})$ for $y\in H\cap g^{-1}Hg$ by conjugation. Here $z$ generates $\Zent(H)$, so $H=\Cent_{\mathrm{Th}}(z)$ by the order of the involution centraliser. The element $g$ is an involution and $z^g\in Q_0$ has an orbit of size $270$ under $H$. Thus $H\cap g^{-1}Hg=\Cent_H(z^g)$ has order $|H|/270$. The kernel of $y\mapsto(\pi(y),\pi(gyg^{-1}))$ on this intersection is $Q_0\cap g^{-1}Q_0g$, of order $32$ by counting the $x\in Q_0$ for which $gxg\in Q_0$. The group of pairs therefore has order $10752$. Its action on $\mathfrak{A}_9$ has $33$ orbits. On their representatives the $33\cdot512$ values are determined by the traces on the $248$ of the powers $1,2,3,4,5,6,8,9,10,13$. Indeed the power maps give $33$ distinct tuples on the $48$ classes and $\eta$ modulo $7$ is constant on each fibre. For the two characters $\psi$ of degree $35$ of $\mathfrak{A}_9$ the sums of $\psi(\alpha^{-1}) f(\alpha\pi(t))$ over $\mathfrak{A}_9$ are $5$ and $6$ modulo $7$, in some order. Since $35/|H|\equiv2\pmod7$, the trace for $\phi$ is $3$ or $5$ modulo $7$, a contradiction in either case.

\paragraph{The two simple modules of degree $432497$.}
After the ten pairs of Appendix~\ref{app:sevten}, make the restriction and the right mutation on the
side of $J$ in Appendix~\ref{app:sevhand}. The modules $E,F$ of that
appendix, with dual simple factors of degree $432497$, have images
$19/15,15/19$, respectively, with the head written first.
The argument with the complex in six consecutive degrees there shows
that the socle of $E$ corresponds to $15$ and its head to $19$.

\paragraph{The module of degree $46\,896\,616$.}
The construction of $M$ starts in the original Thompson block. The projective cover of $u$ has character $7+25+41$. Indeed $W\otimes V$ is $\theta_6^0$ up to projectives by Appendix~\ref{app:th}. The exterior square of $W$ is projective by the interchange argument above and its symmetric square is trivial modulo projectives by self-duality. Hence $\operatorname{Sym}^2(\theta_6^0)$ is $k\oplus u$ modulo projectives. In the symmetric square of the exterior square of the lattice for $V$, split off the projective summands integrally. The invariant symmetric form splits off the trivial summand too since $7\nmid\theta_6(1)$. The remaining lattice reduces to the simple module $u$, so its ordinary character is irreducible. By its degree $30\,875$ it is $\theta_7$. Subtracting $1+\theta_7$ from the sum of the constituents in the principal block gives $\theta_7+\theta_{25}+\theta_{41}$. Only the whole sum vanishes on the singular classes, and it pairs once with $u$.

Write $G$ for the normalised inverse equivalence from $J$ to the Thompson group. The layers of $P(S_6)$ in the original basic algebra are $6/8/(6+7+17)/8/6$. $G(P(S_6))=P(u)$. Indeed any extra projective has neither $u$ nor $J_0$ in its head by adjunction, so would survive removal of the outer two layers at each end and split from $u\oplus v\oplus G(S_{17})$, which is projective-free. The two removals are dual to one another at each step. For the second pair this follows since $\dim\operatorname{Ext}^1(u,J_0)=\dim\operatorname{Ext}^1(J_0,u)=1$ by these layers and the stable equivalence. Thus $G(S_{17})$ is self-dual by cancellation. Its class is $(\theta_{41}-\theta_{25}+\theta_{11})^0$.

The spaces of maps from $D_+,D_-$ to $G(S_{17})$ have dimensions $1,0$ respectively, and in the reverse direction $0,1$. Indeed these are the multiplicities of $17$ in the heads and socles of $\Omega^{\pm4}S_2$ by adjunction in the stable category and the absence of projective summands. Let $M$ be the quotient of the kernel of the map onto $D_-$ by the image of $D_+$. This is self-dual, and projective-free since any projective summand would split back through both steps. To compute its image in the stable category take the inverse image of $S_{17}$ in the projective cover of $\Omega^{-4}S_2$ using the nonzero map $S_{17}\to\Omega^{-4}S_2$. This module has length $26$. The Hom space to it from $\Omega^4S_2$ has dimension $2$, and its quotient by the maps through projectives has dimension $1$. The composite to $S_{17}$ of a representative of a nonzero stable homomorphism is nonzero. Thus the cone of this generator gives the image of $M$. Taking the cokernel after adjoining an embedding of the source in its injective hull and removing projective summands gives radical layers of lengths $4,13,16,8,6,4$, endomorphism dimension $15$ and $q$ on the diagonal equal to $823/49$. The corresponding value for $M$ is $137/49$ by the scalar product on regular classes. Thus $\dim\End(M)=15+(137-823)/49=1$. The same calculation gives no nonzero maps in the stable category to either $\Omega^{\pm4}S_2$.

The argument will use one further projective character, $19+33+44$.
Let $T_0=(\theta_{19}-\theta_8+1)^0$, already proved simple,
and write $D(X)$ for the projection of $V\otimes X$ to the block
with cyclic defect group containing $\theta_3$.
For the Brauer characters in this block see
\href{https://www.math.rwth-aachen.de/homes/MOC/data/Thmod7part.g}{Hiss's partial Brauer table for the Thompson group at $p=7$}.
Only the following consequences of the ordinary table are needed.
The seven characters $3,20,24,32,39,45,47$ have rank $6$ on regular
classes. Thus the exceptional multiplicity is one and each
indecomposable projective character is the sum of the two characters
at the ends of an edge of the Brauer tree.
Now $D(W)$ is projective since $W\otimes V$ is $\theta_6^0$
modulo projectives. Its ordinary character is $3+20+24+45$.
Let $P_0$ be the indecomposable projective summand whose character
contains $20$. It does not contain $3$, since $3$ and $20$ both
have value $7$ at $7A$.

$D(k)=0$, and $D$ takes the module with character
$(\theta_8-1)^0$ to a module with character $\theta_3^0$.
The Hom spaces between this latter module and $P_0$ vanish in
both directions by Brauer reciprocity and symmetry. Removing the
two outer copies of $(\theta_8-1)^0$ from $W$ leaves $k\oplus T_0$
as in Appendix~\ref{app:th}. Hence $P_0$ remains a summand of
$D(T_0)$. On the other hand $D(u)$ has character $\theta_{20}^0$,
so there is a nonzero map $D(u)\to P_0$. Composing with the inclusion
into $V\otimes T_0$ and using $V\simeq V^\vee$ gives a nonzero map
$V\otimes D(u)\to T_0$ through the projective $V\otimes P_0$.
Since $T_0$ is simple, this splits its cover from $V\otimes D(u)$.
Now $\operatorname{Sym}^2 V\simeq k\oplus u$ by its character
$1+\theta_7$ and the invariant form, since $7\nmid 248$.
Thus $D(u)$ is a summand of $V^{\otimes3}$ and $P(T_0)$
is a summand of $V^{\otimes4}$.

The multiplicity of $\theta_{19}$ in $V^{\otimes4}$ on ordinary
lifts is one. It occurs in the fourth symmetric power, whose component in the principal block
is $1+7+11+19+25+33+44$. This power splits off integrally since
$7\nmid4!$. The cover must contain $19$ by reciprocity and
cannot contain $1,7,11$. Thus it is a summand of the symmetric
power, since a projective summand lifts and splits off integrally.
The only subsum satisfying these conditions and vanishing on the
singular classes is $19+33+44$.

To prove simplicity of $M$ use the following permutation representation.
In the permutation module on the cosets of $\,{}^3D_4(2){:}3$,
the idempotent for the nontrivial linear character of $3^5{:}2\mathfrak{S}_6$
has rank $420$. The ranks on the ordinary constituents are at most
$113$ except for $\theta_{41}$, of rank $149$. In
\[
 \theta_{41}^0=[M]+J_0+\theta_7^0+D_++D_-
\]
the ranks are $136,13,0,0,0$, respectively.

Write $e$ for this idempotent and $a,b$ for the two standard ATLAS generators of $\mathrm{Th}$, acting on the right on the cosets. On the image of $e$ let $B_w$ be the matrix of $ewe$ for $w=a,b,ab,ba,bab,abb$. To compute it take the signed sums on the subgroup orbits $O_i$ whose point stabilisers lie in the kernel of the linear character. If $\epsilon(x)$ is the sign of a group element taking a fixed representative of its orbit to $x$, then
\[
 (B_w)_{ij}=|O_j|^{-1}\sum_{\substack{x\in O_i\\xw\in O_j}}\epsilon(x)\epsilon(xw).
\]
In the unital algebra $A$ generated by the six matrices of degree $420$ the element
\[
 2I+5B_b+B_{ab}+4B_{ba}+4B_{bab}+4B_{abb}
\]
has rank $419$. Choose a row $r$ spanning the left kernel and a column $c$ spanning the right kernel. Their product is nonzero. Scale them so that $rc=3$. Thus $cr/3\in A$,
since projection onto the kernel along the image is a polynomial
in the element. Applying all products of at most three of the six matrices to $r$ and $c$ gives spans of dimension $149$ each, closed under the six generators. Thus the two spans are $rA,Ac$, and their pairing has rank $136$. The quotient of $rA$ by the
annihilator of $Ac$ is simple. Indeed for $v$ outside the
annihilator choose $h\in A$ with $vhc\ne0$. Then $vh(cr/3)$
generates $rA$. Hence the entire dimension $136$ must come
from $M$, since the other summands of the ordinary permutation character and the other factors of $\theta_{41}^0$ all have smaller rank. More precisely, taking the image of the idempotent and restricting to the algebra generated by the six matrices are exact. To see that one may compare composition factors in this
way, intersect an integral permutation lattice successively with
the partial sums of its ordinary irreducible constituents. The
quotients are lattices and reduction preserves this filtration.
The six operators act on all the resulting images of $e$. Every
factor of dimension $136$ must come from a constituent of
rank at least $136$, hence from $\theta_{41}$. The decomposition
on $7$-regular elements above now shows that this
simple subquotient exhausts the image of $M$.

Suppose $M$ is nonsimple and $B$ is a simple quotient. Then $B\not\simeq B^\vee$ since $M$ is self-dual with endomorphism ring $k$. Both have the same rank under $e$, so this rank must be $0$. The following contradiction requires no decomposition matrix for the whole block. Use the principal projections of the six products with index pairs
\[
 (9,3),\ (9,4),\ (14,3),\ (21,2),\ (26,2),\ (31,2)
\]
and add the dual of each projection that is nonreal. Take also the sum of the two projective exterior squares used above and the four projective characters
\[
 6+16+42+43+48,\quad 7+25+41,\quad 8+16+19+43+44,\quad 19+33+44 .
\]
The first of these comes from $W\otimes V$ by removing one copy of $\theta_6$. All eleven characters are independent and pair with $M$ at most once, so they annihilate $[B]+[B^\vee]$. In the self-dual character space their common annihilator is spanned by the following seven independent characters, as is seen by taking scalar products and restricting the characters to the regular classes,
\[
\begin{gathered}
 1,\quad \theta_2^0,\quad (\theta_4+\theta_5)^0,\quad
 (\theta_{16}+1-\theta_2-\theta_6-\theta_8)^0,\\
 (\theta_{12}+\theta_{13})^0,\quad
 (\theta_{17}+\theta_{18})^0,\quad
 (\theta_{22}+\theta_{23})^0 .
\end{gathered}
\]
Write $x,y,z$ for the last three coefficients of $[B]+[B^\vee]$. The induction of character $7$ of $2^{1+8}.\mathfrak{A}_9$ and the products $\theta_9^2,\theta_9\theta_{11}$, projected to the principal block, give $2(x+z),2y,2z$ respectively by scalar products. These are nonnegative by projectivity. The rank under $e$ gives $4x+14y+18z=0$. Hence $x=y=z=0$.

The fourth character in the list is the sum of the two simple characters of degree $432497$ by Appendix~\ref{app:sevhand}. Since $\theta_1^0,\theta_2^0$ are self-dual simples, $B$ belongs either to that pair or to the pair of degree $27\,000$. The latter is excluded by the Hom calculation above. For the former, restrict after the ten pairs and apply the right mutation at $\{3,10,12,19,22,23\}$ of Appendix~\ref{app:sevhand}. On the side of $J$ the representative of $M$ has layers $17/12/19/3/10$, by starting with $S_{17}$ as the two removed end factors disappear on restriction. It has no quotient at $15$ or $19$. A quotient of $M$ of degree $432497$ would remain a quotient on restriction and would survive stably since the restriction has no projective summand. This contradiction proves simplicity.

The cover of $M$ has character $41+48$. The cover of $\theta_7^0$
has character $7+25+41$. On restriction to the remaining
idempotents $\theta_7^0,\theta_{25}^0$ vanish and $\theta_{41}^0$ gives $M$
by the preceding equality. For the asserted cover of $M$ take the component $41+48$ of $\theta_9\theta_3$ in the principal block. It pairs once with $M$ and neither constituent alone vanishes on the singular classes. Of the two modules reaching vertices $14,10$ at the end of Appendix~\ref{app:sevhand}, use first only $M$ at $10$. Indeed after the twelve original Thompson pairs the restriction of $P(u)$ is the restriction of $M$, since the other sections of its filtration vanish. Thus the calculation starting at $S_{17}$ gives the thirteenth pair in the original heart for the Thompson group. On the side of $J$, deleting just $10$ from the algebra
of dimension $244$ gives the corner of dimension $198$ and
Cartan determinant $584$. The corresponding corner for the
Thompson group has dimension $163$ and the same Cartan determinant,
by the eleven projective characters below.

\paragraph{The projective cover of the trivial module.}
Its character is $1+8+27+28+43$. The following two
calculations of multiplicities will also specify the
permutation actions used here. Use the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/matrep/ThG1-f2r248B0}{ATLAS matrices
of degree $248$ over $\mathbb{F}_2$} and the standard generators
$a,b$ as above. Write
\[
 K_1=\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/subgroup/ThG1-max1W1}{{}^3D_4(2){:}3},
 \quad
 K_2=\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/subgroup/ThG1-max2W1}{2^5.\mathrm{L}_5(2)},
\]
and take
$H_1=\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/subgroup/ThG1-max8W1}{3^5{:}2.\mathfrak{S}_6}$
and
$H_2=\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/subgroup/ThG1-max7W1}{3^2.3^3.3^2.3^2{:}2\mathfrak{S}_4}$
of orders $349920$ and $944784$ respectively, with the generators
given in the ATLAS. Write $x,y$ for the two indicated generators of
$K_1$. Induce the nontrivial linear character of
$K_1$ whose reduction modulo $7$ takes $x$ to $1$ and $y$ to $2$,
and the trivial character of $K_2$. By the subgroup fusions
the components of these induced characters in the principal block are
\[
 25+33+44,\qquad 1+8+17+18+25+42 .
\]

In characteristic $7$ take $H_i$-fixed points in the module $M_i$
induced from $K_i$. For $w=a,b,ab,ba,bab,abb$ in this order let
$B_w$ denote the action of $w$ followed by averaging over $H_i$.
Write $R_i=\sum_w r_w(B_w-I)$. The ranks over $\mathbb{F}_7$ are
as follows.
\[
\begin{array}{c|r|r|c|ccc}
 i&|\mathrm{Th}:K_i|&\dim M_i^{H_i}&(r_w)&
 \operatorname{rank} R_i&\operatorname{rank} R_i^2&
 \operatorname{rank} R_i^3\\\hline
 1&143127000&440&(2,1,5,4,0,0)&440&440&440\\
 2&283599225&325&(0,3,2,6,3,6)&324&323&323
\end{array}
\]
For the computation use the action on subspaces of the binary
representation. For $K_1$ use the plane defined by
the equations
\[
 v(x-1)=vy(x-1)=v(1+y+y^2)=0.
\]
This plane is stabilised by $K_1$. For $K_2$ use the span of the
orbit of the vector with hexadecimal expansion
\[
 \mathtt{157a3e93cdc9f419f61239ad2de85e7c2c69a2a0d0f15a20c937a3e3df8d11},
\]
where the coefficient of $2^{j-1}$ is the $j$th coordinate.
Its $K_2$-orbit has length $31$ and spans a space of dimension
$5$. The stabilisers are the indicated maximal subgroups since
the binary module is irreducible.
Enumerate the subspaces by applying $a,b$ to reduced echelon bases.
Give the three nonzero vectors of each plane the cyclic order induced
from the order $(v,vy,vy^2)$ on the first plane for any nonzero $v$ in it. This is well defined since $x$ acts trivially
and $y$ acts by a $3$-cycle. Choose the first vector at each
plane arbitrarily. If $w$ takes it to position $j$ in the target
plane, numbered from $0$, then set $\alpha(z,w)=2^j$ in $\mathbb{F}_7$,
where $z$ is the source plane. Reversing the cyclic orders gives the
other character. For the action on spaces of dimension $5$ set
$\alpha(z,w)=1$. Thus the induced action sends the basis vector
at $z$ to $\alpha(z,w)$ times the basis vector at $zw$.

On each $H_i$-orbit take $\epsilon(z)=1$ at one point and extend
by $\epsilon(zh)=\epsilon(z)\alpha(z,h)$ for the two generators.
Omit orbits on which this is inconsistent. The corresponding sums
with coefficients $\epsilon(z)$ form a basis of the fixed space
on the remaining orbits. For two such orbits $P,Q$ the entry is
\[
 (B_w)_{PQ}=\frac1{|Q|}
 \sum_{\substack{z\in P\\zw\in Q}}
        \epsilon(z)\alpha(z,w)\epsilon(zw)^{-1}.
\]
This gives the matrices in the rank calculation by summing once
over each orbit and reducing modulo $7$.

Taking fixed points is exact since $7\nmid |H_i|$. On each trivial
composition factor $R_i$ acts by zero. Hence the multiplicity of
this factor in $M_i$ is bounded by the algebraic multiplicity of
$0$ for $R_i$. The ranks give bounds $0$ and $2$ respectively,
since the kernels of the square and cube coincide. In the second
case $1$ and $8$ already account for $2$ copies of the trivial
module. The two induced characters give nonnegative bounds on
the decomposition numbers in their respective supports. Thus
the cover of the trivial module has coefficients $0$
at $25,33,42,44$. It also has coefficient $0$ at $41$ by the
decomposition of $\theta_{41}^0$ above.

The product $\theta_9\overline{\theta_9}$ is projective since
$\theta_9$ has defect $0$, and contains the trivial character
once. Its constituents in the principal block are
\[
 1+8+25+27+28+29+30+2(33)+5(41)+7(42)+6(43)+6(44)+15(48).
\]
By self-duality the cover therefore has character
$1+8+r(27+28)+s(29+30)+t(43)+u(48)$, with $0\le r,s\le1$.
Vanishing on class number $31$ gives $1-2r+t=0$, so $r=t=1$.
Vanishing on $7A$ then gives $6s+9u=0$, as required.

\paragraph{The eleven remaining vertices.}
For the Thompson group Appendix~\ref{app:sevjoint} gives the
following ordinary characters of the projective covers at these
vertices. Each constituent occurs once.
\[
\begin{array}{c|l@{\qquad}c|l}
 H&h,43,48&O&o,43,48\\
 C&43,44,48&I&42,48\\
 U&22,30,33,42,44,48&u&23,29,33,42,44,48\\
 V&12,23,33,44&v&13,22,33,44\\
 T&17,30,42&t&18,29,42\\
 Z&29,30,33,42&&
\end{array}
\]
Here $\{h,o\}=\{27,28\}$ and $u,v,t$ denote the duals of
$U,V,T$ respectively. The simples $H,O$ are dual. In this
corner $V,v$ denote simples, and $F_0$ denotes the restriction
of the projective cover of the trivial module. Its ordinary
constituents are $h,o,43$ by the preceding calculation.

In this corner write $D$ for the restriction of the projective
cover of $\theta_6^0$. It is self-dual. By Appendix~\ref{app:sevjoint},
with $H$ denoting the head of $D$,
it follows that
\[
 D=H/C/O,\qquad X=Z/T/U,\qquad \operatorname{Ext}^1(U,O)=0.
\]
Here $X$ is the restriction of the tensor product of $D_-$ with
the simple of degree $248$. The modules $D,X$ give the pairs
at $11,14$, respectively. The remaining corner for $J$ has
dimension $201$ and Cartan determinant $309$. The subsequent
mutations are described below and in
Appendices~\ref{app:seveighteen}, \ref{app:sevV} and~\ref{app:endth}.

\paragraph{The multiplicity at $I$.}
First establish $\delta=\dim\operatorname{Ext}^1(H,I)=1$, needed for Appendix~\ref{app:sevV}. Write $A$ for the restriction of the projective cover of $(\theta_8-1)^0$, as in Appendix~\ref{app:sevjoint}. It is self-dual and indecomposable with ordinary constituents $43,44$. Take the restrictions of the covers at $1,9$ for $J$ corresponding to $F_0,A$. In the stable category the endomorphism ring of the first has dimension $2$. The spaces of maps in both directions have dimension $1$ and the composite on the first module is nonzero. These numbers are obtained on the algebra of dimension $198$ by adjoining a composite to the span of maps through the injective hull. In the module category for the Thompson group the two spaces of homomorphisms have dimension $1$ by \S\ref{sev:start}. Indeed the dimension on the side of $J$ is $6$ and the two values of $q$ for the Thompson group and $J$ are $50/73$ and $415/73$, respectively. Intersecting a lattice for $F_0$ with the rational spaces at $h,o$ gives submodules $H,O$ on reduction. Neither can be a quotient of $A$, since then $A\to F_0$ would have simple image and its dual $F_0\to A$ would have the other simple as image, contradicting the nonzero product. Neither embeds in $A$ by duality. By the Hom dimensions in Appendix~\ref{app:sevjoint} there are nonzero maps $D\to A\to D$. An injection $D\to A$ and its dual surjection would compose to an isomorphism on the head $H$ since $[A:H]=1$, splitting $D$ from $A$. Thus the images are $H/C,C/O$ respectively. In $A$ the coordinate at $C$ generates the coordinates at $H,O$. Indeed it generates the latter by the surjection to $C/O$. As $H$ is not a quotient, the coordinate at $H$ is generated by the others. Those apart from $C,O$ occur only in constituent $44$, so every map from one of them to the coordinate at $H$ acts as zero by lifting to the lattice. In the submodule $H/C$ the radical takes the coordinate at $H$ onto the one at $C$. Hence a product through $H$ acts nontrivially at $C$ in $A$.

Use the integral projectives over the unramified ring with uniformiser $7$. The ordinary characters here have conductors prime to $7$, and their occurrences with multiplicity $1$ in the projectives give representations over its fraction field. For distinct indices $i,j$ and a common ordinary component write $a_{ij}$ for the minimum projected valuation for maps from $P_i$ to $P_j$, using $F_0$ also as an index for the original projective. By trace duality with weights of valuation $-2$, the lattice supported on that component alone has minimum $2-a_{ji}$. Also opposite products are radical, so $d(i,j)=a_{ij}+a_{ji}$ is $1$ or $2$. For a single common component it is $2$. For two common components it is $2$ on both if the Hom lattice is the direct sum of its projections, and $1$ on both otherwise. In a diagonal corner, $49$ times each coordinate idempotent lies in the socle on reduction since diagonal radicals are divisible by $7$ in every coordinate. Indeed products with off-diagonal maps also vanish on reduction since $2+a_{ij}\ge 1+(2-a_{ji})$. The socle acts by zero on a projective-free module. Hence $d(H,C)=1$ by the product on $A$, and $d(O,C)=1$ by duality. Conversely the product through $C$ at $H$ of minimum valuation on $43$ lies outside the socle. Its coordinates divided by $7$ differ modulo $7$ at $43,h$, whereas the diagonal order has equal residues by locality. The symmetric local endomorphism ring has dimension $3$, hence is $k[z]/(z^3)$, so this product generates its radical. Thus there is no loop at $H$.

In component $43$ one has $d(F_0,C)=2$ and $d(F_0,H)=d(F_0,O)=1$. Otherwise projection to $h$ or $o$ preserves the lattice for $F_0$, splitting off $H$ or $O$ and hence both by duality. This would give at least three linearly independent endomorphisms in the stable category since the restriction is projective-free. The inequalities for products through $H$ between $F_0,C$ in both directions must therefore be equalities, and likewise through $O$. Products from $F_0$ to $P_O$ through $P_H$ are supported on $43$ alone, so
\[
 a_{F_0O}+1\le a_{F_0H}+a_{HO}\le a_{F_0H}+a_{HC}+a_{CO}=a_{F_0O}+1 .
\]
Interchanging $H,O$ and adding gives $d(H,O)=2$ at $43$
and hence also at $48$. Apply $\Hom(-,j)$ for each simple $j$ to $C/O\hookrightarrow D\twoheadrightarrow H$. By the calculation of $\operatorname{Ext}^1(D,j)$ in Appendix~\ref{app:sevjoint} and duality, the only possible factors of the head of the radical of $P_H$ are $C,I$, with $C$ occurring once. Indeed $\operatorname{Ext}^1(H,u)=0$ follows from $\operatorname{Ext}^1(U,O)=0$. If $\delta=0$, then a surjection from $P_C$ onto this radical induces a surjection on applying $\Hom(P_O,-)$. Lift the composite $P_C\to\operatorname{rad}P_H\to P_H$
to the projective lattices. Since $O\ne H$, every map
$P_O\to P_H$ has image in the radical. Composition with the
lift therefore gives a surjection on reduction between the two
lattices of homomorphisms from $P_O$. By Nakayama's lemma it
gives an isomorphism of these lattices, both of rank $2$.
This is impossible. The map acts separately on components $43,48$,
but the target is the direct sum of its projections and the source
is not. The multiplicity of $I$ in $P_H$ is $1$, proving the claim.

\paragraph{The nine vertices.}
For the Thompson group first use left mutation at $O$, writing $O',C',I'$ for the new simples at these vertices. Use left mutation at $\{C',O',T,U,v\}$, delete $D,X$ at $H,Z$ and then use right mutation at that same set in the corner. Write $\Phi$ for the composite from the first changed heart. By Appendix~\ref{app:seveighteen}, to compute the changed components of $\Phi$ apply $\mathbf{R}\Hom$ from the complexes
\[
 [P_{C'}\oplus P_{I'}\to P_H],\qquad
 [P_j\oplus P_u\to P_Z]\quad(j=T,U)
\]
in degrees $0,1$, with the unchanged stalks elsewhere, the map on $P_u$ covering $\Omega X$. In the original basis the four changed classes are then
\[
 P_C+P_I-P_H,\qquad P_C+P_I-P_O,\qquad P_j+P_u-P_Z\quad(j=T,U).
\]
Their scalar products with one another and the other classes give the Cartan matrix in Appendix~\ref{app:seveighteen}.

More precisely, let $N$ be the restriction of $\Omega^6 R_3$. For $J$ take the summand of length $15$ of $\operatorname{Cone}(\operatorname{Cone}(N\to A)\to N)$ using nonzero maps in the stable category on eleven vertices, with the same letters for the corresponding objects. Each of the two spaces of maps has dimension $1$ in that category, the two cones have lengths $37,41$ and the latter splits into summands of lengths $15,26$ with stable endomorphism rings $k$ and no nonzero maps between them in the stable category. Let $B$ be the restriction of the cover at $D_-$ and take $\Omega B$ before the first mutation. Appendix~\ref{app:seveighteen} gives in the first changed Thompson heart the layers $U/(v+O')$ for the counterpart $K_+$ of the summand of length $15$ and $v/U$ for the image of $\Omega B$. After the changes and shifts below these give $K=U/(v+O)$ and $E=v/U$, respectively, suppressing primes in the heart with $9$ vertices. The layers of these images do not follow from their classes alone.

Apply the shift $[1]$ on both sides, before $\Phi$ for the Thompson group and before the four changes for $D,X$ and their deletion for $J$. Apply $[-1]$ after $\Phi$ on the Thompson side. Thus for $J$ start with the unshifted restriction of the cover at $13$ for $E$ and the summand of length $15$ shifted by $[1]$ for $K$. Starting with the corner of dimension $201$, the following further changes on the side of $J$ give the stated layers there. As in Appendix~\ref{app:sevhand}, $\widehat L,\widehat R$ mean mutation at the complement of the listed vertices followed by $[1],[-1]$, respectively. The final $R$ denotes ordinary right mutation at $24$ alone.
\[
\begin{array}{l|r|rr}
 &\dim&\ell(K)&\ell(E)\\ \midrule
 \widehat R(3,12,17,18,20,24)&238&36&8\\
 \widehat L(12,18,20,21,22,24)&313&2&12\\
 \widehat R(24)&241&2&3\\
 \widehat R(22)&217&2&3\\
 \widehat R(3,12,17,18,20,22)&218&2&3\\
 \widehat R(18)&186&2&3\\
 \widehat L(3,12,18,20,22,24)&138&2&22\\
 \widehat R(3,12,17,20,22,24)&218&2&3\\
 R(24)&208&3&2
\end{array}
\]
In $K\to E\to K$ the cohomology modules are $v\oplus O$
and $U/O$, the latter indecomposable. All four Hom spaces between
$K,E$ are one-dimensional and map injectively to the corresponding spaces in the stable category. The three summands for $J$
have residues $194,239,107$ for $309q$ modulo $309$.
Lemma~\ref{sev:split} now separates the three modules for the Thompson group.
The residues give $v,O$ at $23,24$ respectively, and the kernel
of $E\to v$ gives $U$ at $21$.

\paragraph{The six vertices.}
Write $F$ for the restriction of the cover at $147\,250$ on the eleven vertices. By Appendix~\ref{app:sevjoint} its only ordinary constituent is $42$, with multiplicity $1$. For the restriction $B$ of the cover at $D_-$, Appendix~\ref{app:seveighteen} gives $\Omega B=v/U$ before the first mutation. Hence its lift, obtained by taking the kernel of a lifted cover, has sole constituent $22$ since $P_U$ covers $B$ and the constituents of $B$ are $30,33,42,44,48$ by Appendix~\ref{app:seveighteen}. By Appendix~\ref{app:sevjoint}, $u\subset N$, $T/U\subset X$. In the stable category the spaces of maps from $F$ to $\Omega B,N,X$ have dimensions $0,0,1$ and $\operatorname{Ext}^1(F,F)=0$ by taking the corresponding objects on the side of $J$ at $7,13$ and the two objects $N,X$ above. The spaces of module homomorphisms have the same dimensions, since both maps in a factorisation through a projective lift by projectivity and symmetry and the ordinary supports are disjoint. The extension vanishing lifts all endomorphisms of $F$ by successive reduction modulo powers of $7$. Since the lift has just one ordinary constituent of multiplicity $1$, $\End(F)=k$. Also $F$ is self-dual, being the restriction of the cover of a self-dual simple module. Its factors are $I,Z,U,u,T,t$. Neither $U$ nor $u$ is a quotient since $U\subset\Omega B$, $u\subset N$ and both spaces of maps from $F$ vanish, and neither self-dual factor $I,Z$ can be a quotient of this nonsimple module with endomorphism ring $k$. The map to $X$ therefore has image $T/U$, so $T$ is a quotient and $t$ is a submodule by duality.
Each occurs only once, and $t$ cannot also be a quotient since
it would split off. Thus $F$ has simple head $T$ and simple socle $t$.

The two lattices of homomorphisms between $P_T$ and $P_U$ cannot split into their projections on components $30,42$. Indeed $X$ lifts with sole constituent $30$. If both lattices split, the nonsplit quotient $T/U$ of $F$ occurring in $X$ would have nonzero action by an element supported on $30$ alone. But that element acts as zero on $F$, which lifts with sole constituent $42$. Thus the opposite minima sum to $1$ on both components, and dually between $P_t,P_u$ at $29,42$. As at $H$ above, a product along $t\to u\to t$ generates the diagonal radical at $t$. Both projectives remain fixed, so this excludes a loop at $t$ also on six vertices.

The inclusion $F\hookrightarrow P_t$ stays injective after the first mutation. Indeed its cokernel has no quotient $O$, so is concentrated in degree $0$ in the new heart. To prove injectivity after $\Phi$ and the three further deletions use the complexes above. On the stalks injectivity is immediate. At $C$ a nonzero map to $F$ stays nonzero since $\Hom(P_H,P_t)=0$. At $T$ write the differential as $(a,b):P_T\oplus P_u\to P_Z$. Take the map to $F$ generating it on the first summand, zero on the second. There is $r:P_{I'}\to P_T$ with nonzero composite to $F$, since the original summands of both projectives are unchanged. Then $ar$ lands in $\Omega X$ since $X$ has no $I'$ factor. Hence $ar+bs=0$ for some $s:P_{I'}\to P_u$. Even after composition into $P_t$ the map is nonzero on $(r,s)$, so is not null-homotopic. The $T$-coordinate has dimension $1$, proving injectivity there. The quotient $F\to T$ still induces a nonzero map at $T$, since $\Hom(P_Z,T)=0$ and $\Phi(T)$ is the simple at $T$ by evaluation on the same complexes. Thus $T$ remains a quotient. Projection of the two-term complex at $C$ onto $P_{I'}$ gives a nonzero action from $I$ to $C$ since $\Hom(P_H,F)=0$. The image of $F$ is concentrated in degree $0$ since $\Hom(X,F)=0$ and $b$ covers $\Omega X$. Here the latter Hom vanishing follows by lifting maps using $\operatorname{Ext}^1(X,F)=0$ on the side of $J$ and the disjoint supports. As $\Hom(D,F)=0$ as well, the argument for $Y[1]$ in Appendix~\ref{app:sevV} applies to $F[1]$. Thus one may restrict the complex term by term and undo this shift after the right mutation.

Thus the resulting module $F_6$ embeds into $P_t$ with class $I+C+T+u+t$. The quotient has class $2t+u$ and simple head $t$. Since $t$ has no loop its layers are $t/u/t$. Hence $\operatorname{Ext}^1(j,F_6)=0$ for $j\ne t$ by the socle of the quotient. For $J$ the corresponding module has layers $18/3/12/20/22$ and its first cosyzygy has layers $22/20/22$, giving the same vanishing away from $22$.
Apply ordinary right mutation to the two unshifted modules at all vertices except $t$ and $22$, respectively. Indeed $F_6$ has simple socle $t$, with $[F_6:t]=1$. For each minimal right approximation $P_t^m\to P_j$ with $j\ne t$, the kernel lies in the radical and the cokernel has no factor $t$. Every map $P_t^m\to F_6$ kills the radical and so factors through the image of the approximation. The extension vanishing gives an extension to $P_j$, unique since the cokernel has no map to $F_6$. Thus evaluation on each changed summand is acyclic. The stalk at $t$ gives the corresponding simple, and the same argument at $22$ gives the pair.

Appendix~\ref{app:sevV} uses the cover at $248$ for the module $Y$ with class $[P_V]-V$. To prove that the head is simple, use $F=F_6$ and $L,M,J$ in the notation of that appendix. In addition to the dimensions of the spaces of homomorphisms and extensions given there, $\operatorname{Ext}^2(Y,F)=0$ by applying the same calculation to the first syzygy on the side of $F_4(2){:}2$, the simple at $17$. That appendix proves on the six vertices the exact sequences for $M,J$ with common kernel $S=C/u/T$, and the inclusions $T,t\subset L$. The latter give $\Hom(Y,T)=\Hom(Y,t)=0$. Let $A_0=\operatorname{rad}(P_t/F)=u/t$. Extend the inclusion of its socle in $P_t$ to $A_0$ by injectivity. This embeds $A_0$ into $F$, since the composite to $P_t/F$ kills $t$ and $u$ does not embed there. Now $\operatorname{Ext}^1(Y,P_t/F)=0$ by dimension shifting. The quotient by $A_0$ is $t$, so $\operatorname{Ext}^1(Y,A_0)=0$ and $\Hom(Y,F/A_0)=0$. In $F/A_0$ the factors are $I,C,T$. The quotient $T$ rules out a radical action from $C$ to $T$, and the nonzero action from $I$ to $C$ rules out an action from $C$ to $I$ by nilpotence, since both multiplicities are $1$. Thus $C$ embeds and $\Hom(Y,C)=0$.

The class of $L/(T\oplus t)$ is $I+C+T+t+u$ by the projective classes above and the ordinary constituents $17,18,42$ of $L$. Of these factors only $u$ is still possible as a quotient of $Y$. Since $u=A_0/t$ embeds into $F/t$,
\[
 \dim\Hom(Y,L/(T\oplus t))\le\dim\Hom(Y,u)\le\dim\Hom(Y,F/t).
\]
The outer dimensions are $\dim\operatorname{Ext}^1(Y,T\oplus t)$ and $\dim\operatorname{Ext}^1(Y,t)$ respectively. Thus $\operatorname{Ext}^1(Y,T)=0$ and every map to $u$ lifts to the submodule $u/T$ of $M$. Since $\Hom(Y,M)=0$, this excludes $u$. Consequently $Y$ has simple head $V$, so $\Omega Y=V$. The kernel of $J\twoheadrightarrow V$ now gives $S$, and the quotient of $M$ by the same $S$ gives $I$. The right
mutation for $F_6$ makes the shifts $[-1]$ of all the simples away from $t$
simple in the new heart, so these two pairs persist. In particular the products used in
Appendix~\ref{app:endth} are calculated with these same functors. In the notation
there $G$ comes from the cover at $v$ and $J$ from the module with ordinary character $44$.
The maps $a:J\to G$ and $b:G\to J$ satisfy $ba=0$, and the composite
$G\to J\to V$ survives. As shown in Appendix~\ref{app:endth}, the nonzero actions from $V$ to $u$ and from $u$ to $T$ on $J$ give $[\operatorname{im} b]=V+u+T$. The complex $J\to G\to J$ satisfies the
hypothesis of Lemma~\ref{sev:split} even though
$\End(G)\to\underline{\End}(G)$ has a kernel. Its cohomologies
are $T,C$ in degrees $-2,0$, giving $18,12$ by the residues $29,31$ modulo $50$. The kernel of $S\to C$ is $u/T$, and dividing out its socle gives $u$ at $20$. Thus all five remaining simples correspond. The theorem of Appendix~\ref{app:lifting} gives the lift for the principal Thompson block.

For $\mathbb{B}[1]$ the following description specifies which modules are used in Appendix~\ref{app:endb}.
In the notation of Appendix~\ref{app:sevb9},
the original representatives for $J$ of $D,H,C$ are
\[
              7/8/7,\qquad 3,\qquad
              (5+9)/(3+19)/(5+9).
\]
Appendix~\ref{app:sevb9} determines $H$ from the inverse image of
$2/3/2$ by removing $W=b_{15}^0$ from the head and the socle.
It gives $H=(b_{40}-1-b_{15})^0$ corresponding to $3$. For $C$ the
restriction after deletion of the first eight pairs has layers $(5+9)/19/(5+9)$. The sixth syzygy followed by right mutation at $\{8,10,11,12,13,14,19\}$ gives the ninth pair, with $17$. The basic algebra for $J$ has dimension
$2368$ and the remaining corner dimension $422$.

\paragraph{The projectives for the Baby Monster.}
For use in Appendix~\ref{app:sevbchain} the following calculation determines the projective indecomposable characters in the principal block, including the cover at $S=b_3^0$ needed below. Write $\{\ell,u\}=\{137,138\}$. The following are the ordinary supports, each with multiplicity $1$. The numbering from $1$ to $15$ is that of the remaining vertices, with heads $J,K$ of Appendix~\ref{app:sevb9} at $1,2$.
\[
\begin{array}{c|l@{\quad}c|l}
 S&3,13,84,97,146& 5&111,144,146\\
 B&6,24,84,124,173&6&84,111\\
 C&24,60,93,124&7&\ell,144\\
 D&13,60,66,97&8&141,150,165\\
 W&15,40,79&9&164,173,175,177\\
 H&40,79,93,u&10&84,111,146,164,173\\
 U&79,131,u&11&93,124,u,175\\
 L&66,97,\ell&12&97,\ell,141,144,146,165\\
 1&124,150,165,173,175&13&131,u,175,177\\
 2&60,97,124,165&14&\ell,141\\
 3&164,177&15&146,165,173\\
 4&131,150,175&&
\end{array}
\]
First specify the projective characters used in the inequalities of Appendix~\ref{app:sevb9}. Use CTblLib~\cite{CTblLib} and project throughout onto the principal block. As in Appendix~\ref{app:conway}, take all proper subgroup fusions with trivial kernel. Induce the projective characters given by decomposition matrices at $7$ where available and otherwise the characters of defect $0$. Also induce linear characters along one or two subgroup inclusions, requiring triviality on elements of order $7$ and vanishing of the projected induction on the class of order $7$. Vanishing on that class suffices by the permutation basis argument there. Include products of the projectives of $\mathbb{B}[4]$ with all ordinary irreducibles, and products of characters of defect $0$ with ordinary irreducibles and with integral linear combinations of ordinary characters representing the simples in $\mathbb{B}[4]$. For both the projectives and the representatives in $\mathbb{B}[4]$ use the matrix $D_2$ of Appendix~\ref{app:conway}, where $D_1$ was excluded before the last five mutations. For the representatives take integral solutions of the decomposition equations. The projected product with a projective is independent of the solution. Finally multiply each projective so obtained of total multiplicity less than $70$ once by each of the same ordinary irreducibles and representatives. This gives $30\,994$ different vectors including zero. Keep vectors with entries below $10^{11}$. Add the inductions of the projectives inflated from $\mathrm{Co}_2$ and $\mathrm{Sp}_8(2)$ to $2^{1+22}.\mathrm{Co}_2$ and $2^{9+16}.\mathrm{Sp}_8(2)$, and $b_2(b_{42}+b_{73})$. Here $b_{42}+b_{73}$ is the projection onto $\mathbb{B}[2]$ of the induction of character $5$ of the former subgroup, of degree $1771$ and defect $0$.

Take $P_D,P_C$ from Appendix~\ref{app:sevb9}. After subtracting the corresponding projectives with their known multiplicities in the list, apply the coordinate bounds there at $W,U,L$ and require pairing $1$ with the chosen simple, $0$ with the other eight and vanishing on all singular classes. The numbers of vectors within the bounds before imposing the pairing and vanishing conditions are $8,16,16$ respectively. This gives the supports in the table with initially independent choices of $u,\ell$. Subtracting also these three covers gives $256$ possible vectors for $P_B$. The possibilities are the stated support, alone or with $164,177$ or $165,177$ added. At this stage the bounds in Appendix~\ref{app:sevb9} give
constituents $40,79,93,275-\ell$ for the cover at $H$, as well as
the alternatives there for $J,K$. Use the parameter
$\epsilon\in\{0,1\}$ in the expression $K=b_{60}^0-C-D-\epsilon k$
of that appendix.

\paragraph{Restrictions on the valuation sums.}
Write $\mathcal{O}=W(k)$ and let $\mathcal{A}$ be the integral basic order. Use the same trace argument as for the Thompson projectives. The weights $b_a(1)/|\mathbb{B}|$ all have valuation $-2$ for the ordinary constituents in the table, which are real and have conductors $1,8$. The occurrences with multiplicity $1$ give representations over the unramified field. Lift the projective self-dualities by projectivity and choose symmetric or alternating forms by taking the corresponding part of each lift. At a constituent of multiplicity $1$ the valuation of the scalar relating the form to a fixed invariant form is well defined modulo $2$. For a common constituent of multiplicity $1$ at both ends, the sum $d$ of opposite minima is $1$ for different parities and $2$ for equal parities, by adjunction. If all common constituents have multiplicity $1$, then just one difference is impossible since a product attaining both minima there would have a trace with a unique term of valuation $-1$.

The products through $H,L,C$ from $W,D,B$ to themselves, respectively, act nontrivially in the equivalent Serre subcategories of Appendix~\ref{app:sevb9}. Indeed on the side of $F_4(2){:}2$, adding the products through $3,18,17$ at $2,7,4$ to the spans of products through the fifteen omitted vertices increases the dimensions from $0,5,63$ to $2,6,64$ respectively. At $W$ this increase is $2$, whereas the socle has dimension $1$. At $D,B$ the socles vanish in the quotient, since each projective has a nonzero map to $P_K$ and the pairing with maps back is nondegenerate. The resulting nonzero ideal in each diagonal algebra contains its simple socle. Thus in all three cases the products are not confined to the socle. Equal parities on both common constituents would give products divisible by $49$ on each and so in the socle. Since a single difference is impossible, the parities differ at both constituents. As $W,U$ meet only at $79$, the projections for $H,U$ have different parities at $79$ and must have a second common constituent. Thus $u=275-\ell$.

For the columns below require independence of the distinct columns and consistency of all these parity conditions. Assign a parity to each occurrence. Require zero or at least two differences at each intersection, omitting this condition if any common constituent has higher multiplicity. For intersections of size at most $2$ these are linear equations over $\mathbb{F}_2$. For the others, try both values of each undetermined difference.

\paragraph{Determination of the fifteen columns.}
The entries $3$--$6$ in the table occur in the projective list and have no proper nonempty subsum vanishing on the singular classes. Denote the proposed characters at $6,7,8,9,10$ by $q,t,x,y,a$ respectively. After adjoining the remainders on subtracting the known copies of $P_B,P_C,P_D,P_W,P_H,P_U,P_L$, the list contains
\[
                    t,\quad t+x,\quad q+y,\quad x+y,\quad a .
\]
No proper nonempty subsum of $t$ vanishes on the singular classes, so $t$ is indecomposable. The coefficient of this cover in the virtual projective $y$ is $0$ since $q+y,q$ omit $\ell$. Thus $x+y$ gives nonnegative coefficient at $t$ in $x$, and $t+x$ gives nonnegative coefficients elsewhere. This proves $x$ projective, hence indecomposable by the same argument. Since $q,x$ are distinct covers, $q+y,x+y$ imply that $y$ is projective.

In the case of the extra $165,177$ at $B$ include also $141+150+164$, present in that list and indecomposable since no proper nonempty subsum vanishes on the singular classes. The parity and independence conditions for these covers, the seven subtracted covers and the alternatives for $J,K$ exclude this case and force the longer cover at $J$. The only proper decompositions of $y,a$ into parts vanishing on all singular classes are
\[
 (164+177)+(173+175),\qquad (84+111)+(146+164+173)
\]
respectively. Of the four combinations the parity and independence conditions allow only those in which $y$ remains indecomposable. They allow the second decomposition only if $P_B$ contains $164,177$.

From the original list subtract known multiplicities of the same seven covers and of the covers at $J,K$, trying both values of $\epsilon$ at $K$. Include these covers and the covers through $10$, with $146+164+173$ at $10$ if $a$ splits. Keep those pairing to $0$ with the nine earlier simples and $J,K$. They have rank $13$. Among these projective characters the vectors with coefficient $0$ at $93,97,124,150$ have ranks $12,12,12,11$ respectively, taking one coordinate at a time. For $93,97$ the gcd of the positive entries is $1$. Hence among the thirteen unknown simples each of $b_{93}^0,b_{97}^0$ has just one constituent, once. Indeed its constituents annihilate the subspace of rank $12$ and the gcd bounds the multiplicity. For $i=93,97$ in turn consider every integral vector between $0$ and the componentwise minimum of $\lfloor p/p_i\rfloor$ for the remaining projectives $p$ with $p_i>0$. Require coefficient $1$ at $i$, vanishing on the singular classes, parity and independence. At $97$ the split case of $a$ has no solution. Otherwise the only possibilities are the columns at $11,12$ in the table.

Subtract the copies of $11,12$ counted at $93,97$, and restrict the list to vectors vanishing at $150$. The rank is now $9$. The covers at $4,8$ account for the two additional dimensions lost on imposing vanishing at $150$. At each of $131,141,165$ the rank with coefficient $0$ is $8$ and the gcd $1$. The three coordinate functions have joint rank $3$, so give distinct covers. Imposing the same conditions and requiring $0$ on the other two of these coordinates gives respectively $4,2,5$ possibilities. Among the triples satisfying parity and independence, only the columns at $13,14,15$ in the table, together with $3$--$12$, express every vector after subtracting $11,12$, including those nonzero at $150$, as a nonnegative integral combination. Ranks used as lower bounds here can be computed modulo $1009$, and the final combinations by taking the thirteen vectors as columns and inverting the submatrix on the first thirteen independent coordinates.

\paragraph{The cover at $K$.}
Suppose it has also $\ell,144$. Let $N$ be the simple at $12$. The restriction of the inverse image $Z$ of $S_8$ in Appendix~\ref{app:sevb9} has layers $K/N/K$. Indeed the class follows by the supports, and the simple head and socle persist by restriction of the cover and injective hull. The corresponding module on the other side after $\Omega^{-5}$ is simple at $8$, with no self-extension, by applying the sixth syzygy, right mutation and deletion of $17$ to $S_8$ before applying $\Omega^{-5}$. Hence $K/N/K$ is rigid. There is no loop at $K$. Otherwise a nonzero linear form on $e_K\mathfrak{r}e_K/e_K\mathfrak{r}^2 e_K$, where $\mathfrak{r}$ is the radical of the algebra on the fifteen vertices, defines a self-extension of this module by acting off the diagonal from its head to its socle, zero on all other corners. The product rule holds since the functional kills radical squares. A splitting would express this action as a commutator. The nonzero radical square through $N$ acting from head to socle would have to commute with the splitting matrix at $K$, so every diagonal radical action there would commute too, a contradiction.

The parity conditions force opposite minima summing to $1$ at all four ordinary components $97,\ell,144,165$ shared with $N$. Among the other thirteen vertices of the corner, only $J$ has opposite minima summing to $1$ with $K$, at $124,165$. For an indecomposable projective with set $E$ of ordinary constituents, each occurring once, the diagonal integral order is
\[
 \{(x_a)\in\mathcal{O}^E:x_a\equiv x_b\bmod 7,\quad
                   \textstyle\sum_{a\in E} b_a(1)x_a\equiv0\bmod49\}.
\]
Locality and trace integrality give containment and self-duality gives equality since the index has length $|E|$. Dividing a diagonal radical element by $7$ and reducing modulo $7$ and constant vectors therefore gives, at $K$, a space of dimension $4$ with kernel the socle on reduction. Diagonal radical products vanish there, and products from $K$ to itself through vertices other than $N$ give at most the line through $J$ by the trace condition.

In each direction between $K,N$ divide the four projections by their minimum powers of $7$ and reduce. The two images are orthogonal complements under the trace pairing with unit weights since both lattices contain $7\mathcal{O}^4$ after scaling. They have the same dimension by adjunction, so have dimension $2$. The adjoint gives an isomorphism between them. The kernel of projection to the plane lies in the square of the radical. Indeed the diagonal radical at $K$ contains a vector with coordinate $7$ at any one of the four common components and $0$ at the other three, using the component at $60$ to satisfy the trace congruence. Multiplying in either direction by an element attaining the minimum there gives, after scaling, the corresponding generator of $7\mathcal{O}^4$ up to a unit. Modulo the socle, products from $K$ to itself through $N$ now factor through the symmetric square of this plane by coordinatewise multiplication with fixed unit weights. Since there is no loop, the resulting map from the symmetric square must be injective with image complementary to the line through $J$.

It now follows that the projections kill all radical squares. A radical endomorphism at either end contributes an extra factor $7$. For a product through a third vertex, compose with an arbitrary map in the opposite direction to obtain an endomorphism at $K$. Modulo the socle its image belongs both to the line through $J$ and to the complementary space just obtained. Thus it is zero. By injectivity on the symmetric square, the projection of the original product is zero.

On $K/N/K$ the two arrow actions factor through the plane since radical squares act trivially between the two coordinates. Their linear forms are proportional by symmetry of the product from $K$ to itself. After rescaling write both as $\lambda$. Replace them over the dual numbers by $\mu=\lambda+\varepsilon\lambda'$ with $\lambda'$ independent and $\varepsilon^2=0$. Make the diagonal radical act from head to socle by the functional zero on the line through $J$ and given by $\mu\otimes\mu$ on the symmetric square. This gives a module since a product of radical actions can be nonzero only along $K\to N\to K$. It gives a nonsplit extension since an arrow killed by $\lambda$ but not by $\lambda'$ has zero original action and so admits no such commutator. This contradiction proves the shorter support.

\paragraph{Multiplication and the cover at $B$.}
In the order $B,C,D,W,H,U,L,1,\ldots,15$, first use the shorter $P_B$. The parity equations force two differences at every double intersection and all other intersections of distinct supports have size at most $1$. To compute the corner $e_i\mathcal{A} e_j$ in the integral basic order, at each ordinary constituent $a$ choose the parity $c_i(a)$ of the form at $i$, with the common additive choice giving $0$ at the first occurrence. Normalise the form valuations by rescaling the bases to give $-c_i(a)$. Then the minimum exponent in this corner is $(d+c_i(a)-c_j(a))/2$ by adjunction. A single common constituent gives $7\mathcal{O}$. At a double intersection $a<b$, after division by the indicated powers the lattice is the inverse image of a line modulo $7$ by trace duality. Both projections are nonzero. Take the slope $1$ for $i<j$ and $-b_a(1)/b_b(1)$ for the reverse direction. Indeed rescaling occurrence bases by units changes the slopes by the exponent vectors
\[
 (i,a)-(i,b)-(j,a)+(j,b)
\]
of the incidence matrix on occurrences, up to sign. In vertex order and increasing order of the ordinary constituents within a vertex, the first $32$ independent columns of this matrix have determinant of absolute value $1$. Hence all the forward slopes can be set to $1$ by rescaling the bases by units. Products are then taken coordinatewise in the common components of these lattices before reduction.

With the extra constituents $164,177$ at $B$, the parity conditions give the same paired projections at $B$ with $C,1,10$ on $(24,124),(124,173),(84,173)$ respectively and just one new pair, at $9$ on $(164,177)$. At $9$ the projection on $173$ splits off, and at $10$ that on $164$ splits off, since $d=2$ on these coordinates. The projections at all other intersections with $B$ apart from the four pairs are direct summands as well. Thus on restriction to the fifteen vertices the extra constituents split off as a nonzero summand, leaving the same module as for the shorter support. The latter has layers
\[
 (1+10)/(2+6+9+11+15)/(1+10)
\]
and its stable endomorphism algebra has dimension $3-1=2$, after subtraction of the dimension of the space of maps through the injective hull. For the corresponding restriction at $4$ on the other side the stable endomorphism algebra has dimension $63-61=2$. There is no room for the additional summand since the restriction is projective-free. This proves the asserted $P_B$.

\paragraph{The possible covers at $S$.}
Write $X_S,X_C$ for the restrictions of the projectives at $S,C$ to the fifteen vertices. Use
\[
 \underline{\End}(X_S)\simeq k[\varepsilon]/(\varepsilon^2),
 \quad \operatorname{Ext}^1(X_S,X_C)=0,\qquad
 \operatorname{Ext}^1(S,Z)=\delta_{Z,D},\quad
 \operatorname{Ext}^2(S,S)=0
\]
where the last two assertions are in the full block and $Z$ ranges over the nine earlier simples. Indeed on the other side the restricted cover at $6$ has endomorphism dimension $26$, with $24$ dimensions factoring through projectives. Modulo this subspace solving the intertwining equations gives the identity and an independent element of square $0$. If $P$ is the projective cover of that restriction, then the Hom dimensions from the restriction, $P$ and the kernel of the cover to the restriction at $17$ are $2,4,2$ respectively. In the full algebra of dimension $2368$ the first two syzygies at $6$ have lengths $219,252$. Among the nine simples only $7$ occurs in the first head, once, and $6$ is absent from the second. This proves the formulas by stable equivalence, and $X_S$ is indecomposable since it has no projective summand by the restriction argument in Appendix~\ref{app:lifting}, Section~\ref{ap:lifting:cuts}.

Subtract the known multiplicities of the covers at $B,C,D,W,H,U,L,J,K$ from the original projective list. The coordinate bounds for $P_S$ give $576$ vectors for each choice of $\ell,\epsilon$. After imposing the pairing conditions, vanishing on singular classes and parity, the possibilities all have $3,13,97$ once with additional constituents
\[
 \begin{array}{c|l}
 \mathrm{I}&84,146\\
 \mathrm {II}&144,146,146\\
 \mathrm {III}&84,\ell,144,146\\
 \mathrm {IV}&\ell,144,144,146,146 .
 \end{array}
\]
Paths of length $2$ from $S$ to itself are independent modulo the cube of the radical $\mathfrak{r}$ of the full basic algebra. Indeed the kernel of a minimal cover of the radical of $P_S$ lies in the radical of that cover and its head omits $S$ by the second extension vanishing. Its $S$-coordinate lies therefore in the second radical power of the cover. If $a_i$ counts the arrows from $S$ to $i$, then duality gives
\[
                   \sum_i a_i^2\le [P_S:S]-2 .
\]
Indeed there is no loop at $S$, so the diagonal radical lies
in $\mathfrak{r}^2$. Its square is nonzero since the diagonal
algebra is symmetric and local of dimension greater than $2$.
Thus at least one dimension besides the identity is unavailable
to the paths of length $2$ modulo $\mathfrak{r}^3$.

In III the four common projections at $12$ have $d=1$ by parity. Their image after scaling to the minimum valuations and reducing has dimension $2$ by adjunction. All products through a third vertex vanish on these
projections. Indeed, since the first radical factor can be
chosen to represent an arrow, it suffices to consider $D$ and
the remaining vertices. In a common component the excess of
the sum of the two minima over the minimum from $S$ to $12$ is
\[
                 \frac{d(S,j)+d(j,12)-1}{2}
\]
for an intermediate vertex $j$. This is an integer and both
summands in the numerator before subtraction are positive,
so the excess is at least $1$. Composing with a radical endomorphism at either end also gives zero. Hence there are two independent arrows $x,y$ from $S$ to $12$. But $xy^*=yx^*$ by scalar multiplication in each component, where $*$ denotes the adjoint. This contradicts independence of the paths of length $2$ from $S$ to itself.

\paragraph{The repeated constituents.}
The following integral calculation excludes II and IV. The forms used here are symmetric. Indeed symmetry is forced at $S$ by the odd degree of $b_3$ and propagates along the connected set of shared constituents of multiplicity $1$, starting with $13$ at $D$. Write $p=7$, $Y_i=e_S\mathcal{A} e_i$ and use a common basis for the coordinates in the same ordinary component in the different $Y_i$. On each $Y_i$ the trace of $xy^*$ gives a perfect form, orthogonal across different components. In a single component these forms are proportional, with ratios given by the adjunction of the entries between the corresponding vertices. In particular opposite minima $0,1$ for the action from $i$ to $j$ and back increase the form valuation by $1$ from $i$ to $j$.

Use the lattices $A=pY_2$ at $97$, $B'=Y_{14}$ at $\ell$ (zero in II), the projection $T$ of $Y_7$ at $144$, and $G=Y_{15}$, $Q=Y_{10}$ at $146$. Thus $A$ has rank $1$, $T$ rank $1$ or $2$, and $G,Q$ rank $2$. The other possible vertices are $5,12$. In IV the column at $14$ meets those at $S,7$ only at $\ell$. Thus the parities at $S,7$ agree there, so the projection on $\ell$ at $7$ splits off and equals $B'$ by equality of the form valuations at $7,14$. Likewise in II the column at $7$ meets those at $S,5$ only at $144$, so the projection on $144$ at $5$ splits off. Thus $Y_7=B'\oplus T$. For clarity the relevant entries of the first generators are as follows, showing only the coordinates occurring in the modules in question.
\[
\begin{array}{c|c|c|c}
 i\to j&\text{coordinates}&\text{forward}&\text{reverse}\\ \midrule
 2\to12&97&p&1\\
 14\to12&\ell&1&p\\
 7\to12&\ell,144&(1,1)&(p,p)\\
 15\to12&146&1&p\\
 10\to12&146&p&p\\
 5\to12&144,146&(1,1)&(p,3p)\\
 5\to10&146&1&5p
\end{array}
\]
The entries between $15,10$ at $146$ are $1,p$ respectively, so $pQ\subset G\subset Q$ and $Q/G$ has length $1$ by comparing the determinants of the perfect forms on these
two lattices of rank $2$. Let $D_0=A\oplus B'\oplus T\oplus G$, $V_0=T\oplus G$, and write bars for reduction of lattices. The products in the table give $D_0\subset Y_{12}$. The form at $12$ on $D_0$ is $p$ times a perfect form, hence
\[
 Y_{12}\subset p^{-1}D_0,\qquad
 U_0=pY_{12}/pD_0=U_0^\perp\subset\overline D_0
\]
for the reduced form after division by $p$. The form at $5$ is perfect on $V_0$, and $Y_5\subset Y_{12}$, so $pV_0\subset Y_5\subset p^{-1}V_0$ by duality. Let
\[
 L_0=(pY_5+pV_0)/pV_0\subset U_0\cap\overline V_0 .
\]
Then $(Y_5\cap V_0)/pV_0=L_0^\perp$ for the form at $5$.

If $L_0=0$, then $Y_5=V_0$. The table gives zero image in $U_0$ for all products through the remaining vertices. Products through $D$ are supported at $97$ and belong to $A$ since $D,12$ have only one common constituent and the minima from $S$ to $D,2$ at $97$ agree.
Indeed at this constituent the parities at $D,2,S$, in that
order, are $0,1,1$ in this normalisation. The sums of opposite
minima from $S$ are $1,2$, respectively, giving minimum $1$
in both directions out of $S$. Since there is no loop at $S$, the first arrow of any longer path goes to $D$ or to one of the fifteen remaining vertices. At $12$ the diagonal radical acts by multiples of $p$ in all components, sending $Y_{12}$ into $D_0$. Thus $a_{12}\ge\dim U_0$. In IV also $a_{10}\ge1$ by projection to $Q/G$, since $Y_5=V_0$ and $pY_{12}$ projects into $G$. Thus IV would imply $\sum_i a_i^2\ge 1+3^2+1>12-2$, a contradiction.

In II a nonzero $L_0$ lies in $\overline G$. If $U_0$ meets $\overline G$ nontrivially, then its projection there equals the isotropic line of intersection by orthogonality. All the lattices then split between component $146$ and its complement, contradicting indecomposability. Thus $Y_5=V_0$ and $U_0$ is the graph of an isomorphism from $\overline A\oplus\overline T$ to $\overline G$ which changes the sign of the form. In the latter plane choose $g,v_0$ on the two isotropic lines with $g$ spanning $pQ/pG$, isotropic by perfectness on $Q$ and equality of the form valuations at $10,12$. The images of the scalar axes are perpendicular and have nonzero norms. They can be written $g+v_0,-g+v_0$ by rescaling the bases. Indeed both coefficients are nonzero, and their ratios opposite. With lifts of these bases and generators $x,t$ of $A,T$ this determines
\[
 Y_{12}=\langle(x+g+v_0)/p,(t-g+v_0)/p,g,v_0\rangle_{\mathcal{O}},
 \qquad Q=\langle v_0,g/p\rangle_{\mathcal{O}}.
\]

In IV, if $U_0\cap\overline V_0$ had dimension $2$, it would equal its own orthogonal complement there. This splits all lattices between the two scalar axes together and the two planes together, again impossible. Therefore $U_0\cap\overline V_0=L_0$ is a line generated by $t+g$ on the two planes. Neither component vanishes, since otherwise $U_0$ splits by that plane and so does $Y_5$. Indeed $Y_5\cap V_0$ contains the whole lattice on the other plane by the formula for $L_0^\perp$, so the component on that plane of any generator lifting $L_0$ can be subtracted. The entry from $5$ to $10$ implies that $g$ lies on $pQ/pG$. Thus $g$ is isotropic and so is $t$ by orthogonality. Choose complementary isotropic vectors $u_0,v_0$ in the planes so that $u_0+v_0$ is perpendicular to $t+g$ for the form from $12$. Modulo $L_0$ the classes of $t,u_0+v_0$ form a hyperbolic pair up to scaling in $(L_0^\perp\cap\overline V_0)/L_0$ for that form. The projection to the scalar axes is onto. Applying the same argument with the form on this quotient gives, for generators $x,y$ of $A,B'$ and suitable lifts,
\[
\begin{aligned}
 Y_{12}&=\langle(t+g)/p,(x+t+u_0+v_0)/p,(y-t+u_0+v_0)/p,t,u_0,v_0\rangle_{\mathcal{O}},\\
 Y_5&=\langle(t+g)/p,g,u_0+3v_0,pv_0\rangle_{\mathcal{O}},\qquad
 Q=\langle v_0,g/p\rangle_{\mathcal{O}}.
\end{aligned}
\]
Indeed $Y_5\cap V_0$ modulo $pV_0$ contains $t,g$ by isotropy and $u_0+3v_0$ by the reverse action from $12$, giving all three dimensions. For the remaining generator absorb the possible correction in $V_0$ into the lift of $t$ by adding a multiple of $p$, since the intersection projects onto $G$.

Now reduce the action on these bases, multiplying by the entries of the order with $15$ vertices. In II and IV the heads are respectively $10+2\cdot12$ and $5+2\cdot12$. The dimensions of maps to $X_C$ from the module, its projective cover and the kernel of the cover are $0,0,1$ in both cases, by solving the intertwining equations. This gives first extension dimension $1$, a contradiction. Thus I holds. On placing $S$ first and again taking parity $0$ at the first occurrence of each constituent, the parity equations and the same incidence calculation give $35$ slopes, with determinant of absolute value $1$ for the first $35$ independent columns. On multiplying the $4711$ composable basis pairs, $1648$ products remain nonzero on reduction. Take all unit residues in $\{1,\ldots,6\}$. This last count uses the identity on each diagonal, a vector with entries $7$ and the required trace correction at the last coordinate for each intermediate coordinate, and $49$ on the last coordinate alone. On double intersections use the slope generator and the generator supported on the second coordinate alone. The restricted cover $X_S$ has layers $(10+12)/(2+5+6+15)/(10+12)$.

\paragraph{Pairs $14$ to $16$.}
Apply $\Omega^{-5}$ on the side of $F_4(2){:}2$ as in Appendix~\ref{app:sevbchain}. Pairs $10$ through $13$ use the restrictions at $D,H,L$ and then the restricted covers of the twelfth pair. The seven pairs starting at the tenth are
\[
 (4,8),\ (7,20),\ (15,14),\ (14,23),\,
 (5,15),\ (6,24),\ (9,11).
\]
The determinants after these deletions are respectively
$402,306,231,156,120,91,68$. Here are the changes for the last three. For each cone use a nonzero stable homomorphism, remove projective summands and apply to the resulting modules all subsequent changes and deletions. Write $\rho,\sigma$ for the restricted covers of the tenth and eleventh pairs. On thirteen vertices let
\[
 A=\operatorname{Cone}(U\to\sigma),\qquad
 Y=\operatorname{Cone}(\sigma\to\Omega^2\rho),
\]
where $U$ comes from the cover at the original $U$. For the map defining $A$, subtracting the dimensions of the spaces of maps through injective hulls gives spaces of stable homomorphisms of dimensions $3-2=1$ for the Baby Monster and $4-3=1$ for $F_4(2){:}2$. The lengths are $12,25$, then $18,86$ after the twelfth deletion and $8,162$ after the thirteenth. Use $A$ for pair $14$.

On ten vertices let $P$ be the restriction of the fourteenth cover, and $S',C'$ the images of the restrictions at $S,C$ from fifteen vertices. On the side of $F_4(2){:}2$ begin with the covers at $6,17$. The lengths of $P,S',C',Y$ are respectively $15,93,37,39$ and $55,30,98,440$. Form
\[
\begin{aligned}
 T&=\Omega\operatorname{Cone}(\Omega^{-1}P\to S'),\\
 V&=\operatorname{Cone}(\Omega^{-1}Y\to T),\\
 M'&=\Omega\operatorname{Cone}(\Omega^{-3}C'\to V).
\end{aligned}
\]
Use $M'$ for pair $15$. After its deletion let $Z$ be the restriction of its cover. The lengths of $Y,Z$ are now $107,17$ and $1271,75$. Use $N'=\operatorname{Cone}(Y\to Z)$ for pair $16$. For the computation of the dimensions of the spaces of stable homomorphisms, the table gives the shift exponent $s$ applied to both arguments of the defining map, the ordinary dimension $h$ and the dimension $f$ of maps through projectives. The dimensions are obtained by solving for module maps and restricting the maps from an injective hull.
\[
\begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{\mathbb{B}}&\multicolumn{3}{c}{F_4(2){:}2}\\
 &s&h&f&s&h&f\\ \midrule
 Y&0&2&1&0&5&4\\
 T&0&5&4&0&4&3\\
 V&0&6&5&1&59&58\\
 M'&0&2&1&4&3&2\\
 N'&-1&4&3&0&95&94
\end{array}
\]
Here the shift is $\Omega^s$, so $h-f=1$ suffices independently of $s$. For $N'$ on the second side one can use the dual map over the opposite algebra.

Use the convention for mutations in Appendix~\ref{app:sevbchain}. To specify the sets concisely write $L_m,R_m$ for left and right mutation fixing the vertices in positions $i$ for which the coefficient of $2^{i-1}$ in the binary expansion of $m$ is $1$. Count from $1$ in increasing order of the surviving vertices. Read from left to right, applying the indicated syzygies to all modules on that side.
\[
\begin{array}{c|l|l}
 &\mathbb{B}&F_4(2){:}2\\ \midrule
 14&\Omega^4 L_{1527}&
 \Omega^{-5}R_{1914} R_{1887}\Omega^{-1} L_{520}\Omega^2R_{2004}L_{1822}L_{368}\\
 15& L_{639}&
 \Omega^2 L_{972}L_{1018}\Omega R_{128}\Omega^{-1} L_{16}\Omega R_{828}L_{1021}R_{751}\\
 &&\Omega^{-1} L_{320}L_{32}R_{96}R_{175}R_{927}L_{895}L_{1017}\\
 16&R_{18}R_{18}L_{383}&\Omega^{-2} R_{113}L_{25}L_{223}R_{473}L_{399}L_{472}
\end{array}
\]
For $A$ the successive lengths after mutation are $1$ and $16,17,17,12,8,1$. For $M'$ they are $1$ and $21,17,17,17,17,15,13,12,11,8,5,4,3,1$. For $N'$ they are $6,2,1$ and $78,13,11,7,4,1$. The three deletions leave algebras of dimensions $296,294,227$ and $644,1029,662$, respectively.

\paragraph{The remaining pairs.}
Thus $P,Z,W$ on eight vertices denote the images of the restricted covers of the fourteenth, fifteenth and sixteenth pairs. The stable homomorphism
$P\to W$ defining $X=\operatorname{Cone}(P\to W)$ is chosen to generate $\underline{\Hom}(P,W)$ over $\underline{\End}(P)$ by precomposition. Both spaces have dimension $2$ and the map given by precomposition has rank $2$. Hence any two generators differ by a unit. For the Baby Monster the lengths of $P,C,Z,W$ are $11,34,34,15$. Here $C$ is the image of the restriction at $C$ from fifteen vertices. There is an injective representative with cokernel $(2+11)/8/12$. Form $B_L$ first, choose its summand $L$ by the rule below, and then form $B_M$, using
\[
 B_L=\Omega\operatorname{Cone}(\Omega^{-1}Z\to\Omega^2 C),
 \qquad
 B_M=\Omega\operatorname{Cone}(\Omega^{-2}L\to X).
\]
For the Baby Monster the dimensions of the spaces of stable homomorphisms defining these cones are $9-8=1$ and $1-0=1$. The following table gives the lengths and the dimensions of the ordinary and stable endomorphism rings of the summands. The last column gives the dimension of the space of stable homomorphisms into $P$ for $B_L$ and into $Z$ for $B_M$.
\[
\begin{array}{c|r|rr|r}
 &\ell&\dim\End&\dim\underline{\End}&\dim\underline{\Hom}\\ \midrule
 B_L&6&1&1&2\\
 &19&4&1&1\\
 &40&8&1&0\\ \midrule
 B_M&5&1&1&1\\
 &8&2&1&0\\
 &35&10&3&1
\end{array}
\]
To obtain the decompositions split off kernels and images of powers of endomorphisms minus scalars. A module with no projective summand and one-dimensional stable endomorphism ring is indecomposable. For the summand of length $35$, take the action of its endomorphism ring on a one-dimensional head coordinate. The kernel has dimension $9$ and is nilpotent. Indeed starting with the whole module, replace each vertex space by the sum of its images under a basis of this kernel. The sum of the dimensions decreases strictly until all the spaces are zero. This proves locality also after scalar extension. Among the three summands of $B_L$ the dimensions of the spaces of stable
homomorphisms into $P$ are $2,1,0$, selecting $L,R$ by $2,1$.
Among those of $B_M$ take the one with one-dimensional stable endomorphism ring and a
one-dimensional space of stable homomorphisms into $Z$. Denote it by $M$. For $F_4(2){:}2$ shift both arguments equally in these calculations. The cones
\[
 MX=\operatorname{Cone}(\Omega M\to X),\qquad
 ML=\Omega^{-2}\operatorname{Cone}(\Omega M\to L)
\]
use one-dimensional Hom spaces on the Baby Monster side with no nonzero map factoring through a projective. They give the seventeenth and eighteenth pairs $(2,10),(12,5)$ of Appendix~\ref{app:sevlinks}. In Appendix~\ref{app:sev19} apply the same changes to $\Omega C,R$ from eight vertices. At six vertices the unique rigid summand of the first has lengths $42,47$ and gives the nineteenth pair $(10,21)$. That of the second is $R_0$, of lengths $41,38$, before the net syzygy exponents $-1,-2$ for the Baby Monster and $F_4(2){:}2$, respectively.

For the calculation with $5$ vertices let $D_3$ be the restriction
from this nineteenth pair. The fibre on the Baby Monster side of
$\Omega^{-1}D_3\to\Omega D_3$ is the cone of
$D_3\to\Omega^2D_3$, as for $F_4(2){:}2$. The dimensions of the spaces of stable homomorphisms
are $13-12=12-11=1$. The cone is a sum of three indecomposable modules with one-dimensional stable endomorphism rings. The
two rigid ones are distinguished by the dimensions $0,1$ of the spaces of stable homomorphisms into $R_0$, giving $(13,12)$ and $(8,13)$ respectively. Apply the changes for these pairs also to the third summand $H$ and to $M,R_0$, including $\Omega$ on the Baby Monster side before deleting $8$.
On three vertices apply $\Omega^{-1}$ after the equivalence from the Baby Monster side to the side of $F_4(2){:}2$ as in Appendix~\ref{app:endb}. Thus
$M,H,\Omega R_0$ correspond to $\Omega^{-1}M,\Omega^{-1}H,R_0$, respectively. Taking the cone of the evaluation by a basis of
a two-dimensional space of stable homomorphisms is independent of the basis.
The three resulting pairs $(3,19),(1,9),(11,22)$ are simultaneous.

\subsubsection{Block $2$ of the Baby Monster and block $2$ of the Monster}\label{sev:second}\label{gr:17.9.3}
Write $X,Y,U$ for the pairs of simple modules $(b_2^0,m_{10}^0),(b_4^0,m_{15}^0),(b_{10}^0,m_{13}^0)$ of Lemma~\ref{seven:input}, corresponding to $4,6,1$ for $J=F_4(2){:}2$. For the functor $I$ of Appendix~\ref{app:bm}, the nine pairs of simple modules in Appendix~\ref{app:sevm9} include the pairs denoted by $R,Z,H$. Their Brauer characters are obtained by subtracting those of $X,Y,U$, respectively, from the reductions of
\[
 (b_{17},b_{20},b_{27}),\qquad(m_{38},m_{24},m_{37}).
\]
The vertices for $J$ at the successive deletions are
\[
\begin{array}{c|rrrrrrrrr}
 &X&Y&U&H&j&l&R&D&F\\\hline
 &4&6&1&2&7&8&9&3&15 .
\end{array}
\]
The modules $j,l$ are $Z,A$ for the Monster, and $F$ is the last
simple denoted by $E$ in Appendix~\ref{app:sevm9}.
After these deletions the Cartan determinant is $586$. First determine the next two pairs for $\mathbb{M}[2]$.

In $\mathbb{M}[2]$ write $J,K$ for the simple modules first occurring at $93,111$, respectively, distinguishing the simple $J$ from the group by the context. The numbers in sums of characters refer to the ordinary character table of $\mathbb{M}$ in the GAP Character Table Library~\cite{CTblLib}. The claim is that
\[
 P_J=93+111+133+142,\qquad P_K=111+115+139+142+165 .
\]
Write $\mathcal{L}_u$ for the trivial source module of vertex $Q$ in Appendix~\ref{app:sevm9}, where $Q$ has order $7$. Up to simultaneous tensoring with the outer sign character, the six simple modules in the corresponding block of $\mathrm{He}.2$ are numbered $24,28,23,25,29,22$ in the order $a,b,c,a',b',c'$. Use the respective ordinary characters
\[
 10+38,\quad 15+24,\quad 13+37,\quad 24+38+93,\quad 37+38+67,\quad 24+49,
\]
where the fourth entry is initially a lower bound. Indeed, in the block component of $m_2\otimes\mathcal{L}_{c'}$ the multiplicities of the six modules are $(1,2,1,1,3,3)$ by adjunction on Brauer quotients. Subtracting the five known terms leaves
\[
 24+38+93+P_R+P_H,\qquad P_R=38+67+93+111,\quad P_H=37+67+78.
\]
Both $38$ and $24$ occur in $\mathcal{L}_{a'}$. The spaces of stable homomorphisms from $\mathcal{L}_a,\mathcal{L}_b$ are nonzero by the Cartan matrix in Appendix~\ref{app:sevm9}, every homomorphism between the reductions of $7$-permutation lattices lifts, and $10,15$ are absent. In the projective remainder the entries at $38,37$ count $P_R,P_H$ and are at most $1$ each since $38$ already occurs in $\mathcal{L}_{a'}$. After removing these covers no nonzero subcharacter of $2(67)+78+2(93)+111$ vanishes on the $7$-singular classes. Thus the fourth character is
\[
                 24+38+93+\alpha P_R+\beta P_H,\qquad
                 \alpha,\beta\in\{0,1\}.
\]

A lattice with character $m_3$ splits on restriction to $2.\mathbb{B}$ into lattices with characters $2,4,6,185,186$. Their reductions are distinct simples by Lemma~\ref{seven:input} and Appendices~\ref{app:bm} and~\ref{app:th}, so the projections onto any one constituent and its complement have no common nonzero finite quotient. For $2,4$ the restrictions to $Q$ are permutation lattices by Appendix~\ref{app:sevm9}. For $6=\bigwedge^2(2)$ this follows from the exterior basis, since $Q$ has odd order. For $185,186$ use the restriction summands of the lifts of $m_{10}^0,m_{15}^0$ from Lemma~\ref{seven:input}, as for $185$ in Appendix~\ref{app:sevm9}. The lattices are unique up to homothety since the reductions are simple. The Brauer quotients have dimensions $10,26,45,20,52$ and no linear composition factors, using the calculation of the irreducible Brauer characters of degrees $20,52$ in Appendix~\ref{app:inclusion}. For $45$ the exterior square of each local simple of degree $10$ is simple by the Brauer table of $2^2.\mathrm{L}_3(4).2^2$. The simple degrees at most $153$ for $\mathrm{He}.2$ are $1,1,50,50,153,153$. Thus the quotient of dimension $153$ is the simple module numbered $5$ or $6$. Its $C_3$-character is trivial. Indeed the $C_3$ in the smaller normaliser acts trivially on all five summands and projects onto this factor by its action on $Q$. Its projection to $\mathrm{He}.2$ lies in $\mathrm{He}$ and can act as a scalar only if trivial, by simplicity and faithfulness on $\mathrm{He}$.

Project the tensors of $m_3$ with the six lattices to block $2$. They are summands of permutation lattices induced from $Q$ by the tensor identity, and their nonprojective summands are among the six $\mathcal{L}_u$ by conjugacy of the local pairs. The simple module numbered $5$ would require $9$ copies of $\mathcal{L}_{a'}$ in the product with $\mathcal{L}_b$, whereas $93$ occurs only $6$ times. Thus the Brauer quotient is the simple module numbered $6$. In the product with $\mathcal{L}_a$ the multiplicities are $(7,10,4,5,10,4)$, obtained by taking the multiplicity of the simple at $24$ in the tensor of the simple at $6$ with each local simple. Subtract the six terms using the lower bound at $a'$. The remainder $T_a$ is projective since this substitution adds projective characters.

Write
\[
\begin{array}{ll}
 Z_0=24+49+93+133,& D_0=67+78+111+139,\\
 J_0=93+111+133+142,& F_0=78+91+139+161+175 .
\end{array}
\]
By Appendix~\ref{app:sevm9}, $P_Z=Z_0+zJ_0$, $z=0,1$. In the projection of $m_2$ times the block $8$ part of $m_{16}^2$ used there, removal of the known copies of $P_R,P_H,P_Z$ leaves $2D_0+F_0+(5-4z)J_0$. This contains $2P_D$ and $P_F$. Divide the bound by $2$, round down and impose vanishing on the $7$-singular classes and the occurrence of $67,78$. For $z=1$ only $D_0$ remains. For $z=0$ the possibilities are
\[
 D_0,\ D_0+J_0,\ D_0+2J_0,\ C,\ C+J_0,\qquad
 C=67+78+111+133+142 .
\]
Now
\[
 T_a=17P_R+13P_H+3Z_0+4D_0+7J_0+(139+165+175).
\]
Pairing with $R,H,Z,D$ gives multiplicities $17,13,3,4$ of
$P_R,P_H,P_Z,P_D$, respectively. Subtract these projectives. The choices $D_0+2J_0,C+J_0$ give negative entries. For $C$ the remainder contains $7$ copies of $P_J$ by the entry at $93$, since it pairs to $0$ with all earlier simples. This bounds $P_J$ by $93+111$, contrary to vanishing on the singular classes. Hence $P_D=D_0+dJ_0$, with $(z,d)=(0,0),(1,0),(0,1)$. The respective remainders are
\[
              hJ_0+(139+165+175),\qquad h=7,4,3.
\]
Again $h$ counts the copies of $P_J$, so $P_J\le J_0$ coefficientwise. The only subcharacter of $J_0$ containing $93$ and vanishing on the singular classes is $J_0$. The remainder $139+165+175$ has no proper nonzero subcharacter vanishing there, so it is one cover $P_V$. The block component of $m_{181}m_2$ is projective, contains $P_F$ once and omits $93$. Thus in $F_0+(5-4z-2d)J_0$ the coefficient at $93$ counts $P_J$, leaving $P_F=F_0$ by the same vanishing criterion.

Now determine $\alpha,\beta,z,d$ using the inverse Cartan
pairing $q$ of Appendix~\ref{app:sevm13}. Use the images
of $X,Y,U,H,\mathcal{L}_a,\mathcal{L}_b$ given there in the
original algebra of dimension $502$ for $F_4(2){:}2$. For
the first four pairs the derived equivalence and deletion in
that appendix give dimension $452$. For each of the next
five pairs make the indicated changes and then delete the
vertex in the first column. Write $R,L$ for the shifted
mutations of Appendix~\ref{app:lifting},
Section~\ref{ap:lifting:applications}, and $\rho,\lambda$ for
right and left mutation at the listed vertices without a
shift. For $\mathcal{L}_{a'}$ take the sixth syzygy of the
image of $\mathcal{L}_a$ as in Appendix~\ref{app:sevm13}.
The last column gives its length just before deletion.
\[
\begin{array}{c|l|r}
 7&R(5,7)&22\\
 8&R(17),R(8)&23\\
 9&R(19,20),R(19,20,22,24),R(20,22,24),L(22),R(9)&102\\
 3&L(10,12,20),R(10,12,15,19,23),R(3)&86\\
 15&R(16),L(12,14,19),R(12,14,17,24),L(15,24),\rho(C')&77
\end{array}
\]
Here $C'$ is the complement of $\{5,12,15,17,19,24\}$
among the vertices then present.

After eight deletions the algebra has dimension $856$ and
Cartan determinant $815$. In increasing vertex order the
composition vector for $\mathcal{L}_{a'}$ is
\[
             (3,3,8,4,14,6,5,0,9,10,3,2,5,7,1,5).
\]
Its value of $815q$ on the diagonal is $9666$.
On the Monster side project the four possible ordinary
representatives orthogonally onto the subspace vanishing
on the singular classes with coefficients $0$ at
\[
                   10,13,15,24,37,38,49,67 .
\]
This space has dimension $16$ and is spanned by the
remaining projective characters, as in
Appendix~\ref{app:sevm13}. Indeed the eight reductions
in the list have triangular decomposition matrix with
diagonal entries $1$ on the omitted vertices. For the calculation
let $P$ be the Gram matrix of the ordinary characters in
the block on regular classes and let $I$ be the list of
zero coordinates. The projection matrix is
\[
               P-P_{*,I}(P_{I,I})^{-1}P_{I,*},
\]
since $P$ is the orthogonal projection onto the space
vanishing on singular classes. For $(\alpha,\beta)$ in the
order $(0,0),(0,1),(1,0),(1,1)$ the squared norms multiplied
by $815$ are
\[
                     701,\quad1019,\quad3746,\quad4044 .
\]
Only $701$ is congruent to $9666$ modulo $815$.
Thus $\alpha=\beta=0$.

To bound the multiplicity of $A$ use the block component
of the permutation character on the cosets of $2^{1+24}.\mathrm{Co}_1$. It is
\[
 49+2(133)+142+2(144)+2(156)+161+3(163)+165+2(175)+187+2(188).
\]
It vanishes at elements of order $7$, so the corresponding $7$-permutation module is
projective. Indeed its Brauer quotient at every subgroup of order
$7$ is zero. It contains $P_A$ once by pairing with $A$, so $P_A$
omits $93$ and $111$.

Neither nonreal simple occurs in $93$ or $111$ since
$m_{16}m_{10}$ contains both covers but omits these
characters. By the order of the ordinary characters and
the ranks in Appendix~\ref{app:sevm9}, the only remaining
constituent of $93$ after the nine deletions is $J$,
with multiplicity $1$. Thus $\mathcal{L}_{a'}$ now
restricts to $J$. Its image has length $74$, then
successively $24,15,6,1$ under
\[
     \Omega,\ R(12,13,16,17,21,23,24),\ L(22),\ \lambda(5,14,20,21,22).
\]
The resulting simple is at $17$. After its deletion the
Cartan determinant is $482$.

Restrict the original covers $P_Z,P_D$ to these fourteen
vertices. On the other side take $P_7,P_3$ at the respective
deletions and apply all subsequent changes and restrictions.
Use the calculation by chain maps and cohomology in
Appendix~\ref{app:lifting}, Section~\ref{ap:lifting:applications}.
In increasing vertex order the two composition vectors are
\[
 \begin{gathered}
          (32,15,15,6,8,23,7,7,9,35,27,29,3,5),\\
          (14,6,8,3,4,11,2,3,3,16,11,14,1,2).
 \end{gathered}
\]
The two values of $482q$ on the diagonal are $20173,5198$.
On the Monster side adjoin $78,93$ to $I$ in the projection
above. The two additional reductions introduce $F,J$
with multiplicity $1$, so the image is spanned by the
fourteen remaining projective characters. For
$Z_0,Z_0+J_0,D_0,D_0+J_0$, respectively, the squared norms
multiplied by $482$ are
\[
                         411,\quad2797,\quad860,\quad2958 .
\]
Comparing residues modulo $482$ gives $z=d=0$.

For $P_K$ remove the copies of $P_R,P_H,P_Z,P_D,P_F$ by pairing with their simple heads, then those of $P_J$ by the entry at $93$. In block $2$ the projective products $m_{65}m_2,m_{73}m_2$ give respectively
\[
 111+115+2(139)+142+2(165)+175
 \quad\text{and entries }2,3\text{ at }111,139.
\]
The other earlier simples have multiplicity $0$ in the heads. Thus $P_K$ is bounded by the first sum with the coefficient of $139$ reduced to $1$. Vanishing on the singular classes leaves the asserted choice and $111+115+139$.

For two nonisomorphic self-dual indecomposable projectives $P_i,P_j$ let $s$ be a real ordinary constituent occurring once in each. Write $d_{ij}(s)$ for the sum of the least valuations of the two opposite Hom lattices projected onto this constituent, using mutually inverse isomorphisms. The ordinary irreducible characters in this block have height $0$ and conductors $1$ or $31$. Take valuations over the unramified splitting ring with $v(7)=1$. The trace pairing has coefficient $\chi_s(1)/|\mathbb{M}|$ of valuation $-2$, so the dual of either projection is the intersection of the opposite lattice with the constituent. Hence $d_{ij}(s)\le2$, with equality for a single common constituent. A product of radical maps is nilpotent modulo $7$, so its scalar on $s$ is divisible by $7$. Thus $d_{ij}(s)\ge1$. Taking adjoints for integral self-dualities shows that its parity is the difference of the valuations of the two forms on the multiplicity spaces. With just two common constituents of multiplicity $1$, $d_{ij}(s)=1$ for one constituent implies the same for the other. Indeed for maps attaining the minima at $s$ the two trace contributions must cancel modulo the valuation ring.

On $\mathcal{L}_{b'}$ the radical layers in Appendix~\ref{app:sevm9} give a nonzero product through $D$ from at least one of $H,R$ back to itself. Indeed some element from one of these vertices reaches the one-dimensional space at $D$, and duality gives a nonzero action in the reverse direction. Such a product cannot lie in the socle of the endomorphism ring of the corresponding projective, since $\mathcal{L}_{b'}$ has no projective summand. In fact the socle of this local symmetric endomorphism ring is spanned by the map from the head onto the socle of the projective. If this map acted nontrivially, the projective would embed and split off. On either projective, whose ordinary constituents have multiplicity $1$, an endomorphism divisible by $49$ on each constituent reduces into this socle. Each separate multiple of $49$ belongs to the order by trace duality and composition with a radical endomorphism multiplies each entry by a multiple of $7$. Consequently $d_{HD}(67)=1$ or $d_{RD}(67)=1$, since the two intersections with $P_D$ are $\{67,78\}$ and $\{67,111\}$. As $d_{RH}(67)=2$, the determinant parities for $R,H$ at $67$ agree, so both sums are $1$. It follows that $d_{HD}(78)=1$. Since $H,F$ meet only at $78$, $d_{DF}(78)=d_{DF}(139)=1$. At $139$, $d_{DV}=d_{KF}=2$, so $d_{KV}=1$. Thus $K,V$ also meet at $165$.

After nine deletions the restriction of $P_R$ has class
$2J+K$ by the entries at $93,111$. Hence after deleting
$J$ it gives $K$. On the other side the corresponding
module has length $240$ and successive lengths
$92,56,23,8,8,4,15,6,1$ under
\[
\begin{gathered}
 L(5,10,11,12,13,16,18,19,21),\ L(16),\ R(12,16,19,23),\ L(12,16),\ L(23),\\
 \rho(5,16,22),\ \Omega^{-1},\ L(22),\ \lambda(5,19,20,22,23).
\end{gathered}
\]
The resulting simple is $14$. Deleting it leaves dimension $524$ and Cartan determinant $370$. For $P_L$ apply the subtractions used for $P_K$ to the projection of $m_2$ times the block $8$ part of $m_{39}m_7$, and subtract one $P_K$. The remainder $91+115+2(139)+165+175$ contains $P_L$ once. The two possibilities are
\[
                  P_L=91+115+139+\delta P_V,\qquad
                  P_V=139+165+175,\qquad \delta=0,1 .
\]
The shorter candidate already meets $P_F$ at $91$ as well as
at $139$. Adding $P_V$ to the shorter column preserves the lattice spanned by the remaining columns as long as $P_V$ remains. In Appendix~\ref{app:sevm13}, under \emph{Recognition of the summand}, the comparison of the restriction of $P_D$ with $20\oplus23$ gives the pair $L\leftrightarrow20$. It uses the bound $0\le s\le3$ on the common multiplicity of the two nonreal simples in that restriction, allowing $s=0$. After deleting this pair, the restriction of $P_L$ corresponds to $23\oplus(22/5)$. The calculation there at the ordinary constituent $115$ gives $\delta=0$ and left mutation at $5$ gives the thirteenth pair, at $115$ and $22$.

\paragraph{The pair at $144$.}
The argument uses the eleven vertices left by Appendix~\ref{app:sevm13}. Use right modules in this calculation. Let $M_i$ be the restriction of the omitted cover $P_i$, and set $S=M_{115}$, $N=M_Z$, $T=T_{133}$. Such restrictions have no projective summand. Indeed maps to and from a projective of the corner extend to the full projectives by symmetric duality and evaluation at the idempotent, respectively. In fact a pair of maps giving a splitting on the corner
extends to maps whose composite is the identity on the full
remaining projective, since restriction is faithful on its
endomorphism ring. This would split it off the omitted one. Here $T_j$ denotes the real simple first occurring in character $j$ in the order of the calculation. Write $H,O=H^*$ in this corner for the nonreal simples over $105,106$, and $r_j$ for their common multiplicity in a real character $j$. In module classes an ordinary character denotes its reduction and restriction.

Use the indecomposable projectives
\[
  P_T=133+142+144+163,\qquad P_{165}=165+175+187+188 .
\]
The block components of $m_{51}m_2$ and $m_{41}m_3$ are $115+142+144$ and $165+175+187+188$, respectively. The first factor in each product has defect $0$. Neither component has a proper nonzero subcharacter vanishing on the singular classes. The first component has entry $1$ at $115$ and vanishes
at every preceding position of the list in
Appendix~\ref{app:sevm9}. Thus it is $P_{115}$. Denote the second projective by $P_{165}$.

To bound $P_T$, take the block components of the following products of ordinary characters and remove the known covers through $115$ by pairing with their simple heads. Here and in the subsequent bounds for the last eight covers the entries at $10,13,15,49,105,106$ are zero in all fourteen products of ordinary irreducible characters listed in Appendix~\ref{app:sevm13} for these bounds. Thus the other multiplicities to subtract can be read successively at $24,37,38,67,78,93,111,91,115$ after each preceding subtraction. This calculation may be made for both proposed columns at $L$, before deciding between them. The pairs
\[
 (16,5),(16,7),(41,3),(44,3),(88,2),(87,2)
\]
together with $139+165+175$ and $161+175+188$ give eight independent projectives missing $133$, out of the nine remaining self-dual covers. For the cover $161+175+188$ take $m_3\mathcal{L}_c$ instead of $m_3\mathcal{L}_a$, with multiplicities $(4,8,4,3,7,3)$. Subtracting $13P_R+14(37+67+78)+4P_Z+2P_D+4P_J$ from the projective remainder gives $161+175+188$, with no proper nonzero subcharacter vanishing on the singular classes. All eight characters miss $105,106$. Since they have
nonnegative coefficients in the projective basis, at least
eight of the nine self-dual covers miss $133$. The product at
$(51,3)$ gives entry $1$ at $133$, and at $(73,2)$ the entry
is $3$, after the same subtractions. Thus the remaining
self-dual cover has multiplicity $1$ at $133$. Dividing the character from $(73,2)$ by $3$ and rounding down bounds $P_T$ by $133+142+144+163+175$. The only other candidate is $133+175$. But $d_{KV}(165)=1$ by the two common constituents of $P_K,P_V$, and $P_K$ meets $P_{165}$ only there. Thus $P_{165},P_V$ have odd difference also at $175$. The shorter candidate meets each only there, which is impossible. Next, after omission of the cover at $133$, there is just one remaining self-dual cover at each of $144,142$, with entry $1$, and each misses the other constituent. Adjoin the products at
\[
 (94,2),(51,3),(89,2),(83,2),(16,8),(55,3),(99,2)
\]
to the eight projectives and remove also $P_T$. The characters missing $144$ have rank $7$, and those missing $144,142$ have rank $6$. Thus only one of the eight self-dual covers can contain $144$, and at most one further cover can contain $142$. The product at $(51,3)$ has entry $1$ at both $142$ and $144$, giving multiplicity $1$ at $144$. The remaining product at $(88,2)$ has entries $1,2$ at $142,144$, so the cover at $144$ misses $142$. Thus the entry $1$ at $142$ in the product at $(51,3)$ comes from the further cover. The product at $(94,2)$ has entries $2,0$, excluding $144$ from the cover at $142$.

Write $P=P_H+P_O$ in the corner. $[N]=T+r_{133}(H+O)$ with $r_{133}\le2$ since $m_{16}m_{12}$ has entries $3,3,16$ at $105,106,133$. The restrictions $N,M_U,M_D$ correspond to $12,21,23$. They are self-dual bricks. Indeed the respective values of $182q$ on both sides are $137,128,148$, and $\dim\End-q$ is preserved on the representatives without projective summands. Also $\operatorname{Ext}^1(N,N)=0$ since the corresponding group for $12$ vanishes. If $N$ is nonsimple its head is supported on one nonreal simple, say $H$, and its socle on $O$. Otherwise a simple quotient would embed back and give a nonzero noninvertible endomorphism. Likewise a nonsimple $M_U$ has no real simple quotient and cannot have both nonreal simples as quotients. If $M_U$ is nonsimple choose $H$ in its head. The two choices agree when both are nonsimple, since $\Hom(M_U,N)=0$ by the mixed pairing calculation ($182q=-34$ on both sides).

For $M=M_J,S,M_A$ choose $p:M\to N$ nonzero in the stable category. Use also $M=M_F$ with target $M_U$. For each of these four choices write $N'$ for the target. In both directions the space of stable homomorphisms has dimension $1$. Since $N'$ is a brick and the simple corresponding to $N'$ is not a summand of the module corresponding to $M$, $pp^*=0$, where the adjoints are taken with respect to self-dualities on these modules. To make $p$ onto, lift the projective cover of its cokernel to $v:P_H^c\to N'$, taking $c=0$ if $N'$ is simple. Indeed every nonsimple target has head supported at $H$. Take the homology at the middle term of
\[
 N'\xrightarrow{(p^*,0,v^*)} M\oplus P_H^c\oplus P_O^c
       \xrightarrow{(p,v,0)} N'.
\]
The maps are injective and surjective respectively. The homology at the middle term is self-dual and has class $[M]-2[N']+cP$. Indeed one may take a symmetric or alternating form on the indecomposable $M$ by locality in odd characteristic and pair the extra projectives with one another. The first image is then the annihilator of the second kernel. Moreover $\ker(p,v)$ has no projective summand. Its projection to $P_H^c$ lies in the radical by minimality, so a projective summand would split off $M$. Dually the cokernel of the injection into $\ker(p,v)\oplus P_O^c$ has none, since the image of $\ker p^*$ under $v^*$ contains the socle of $P_O^c$.

Denote the four values of $c$ by $a,b,c_A,c_F$. The homology modules at the four middle terms are respectively
\[
               B,\qquad B\oplus W,\qquad W\oplus E,\qquad G .
\]
In the algebra of dimension $96$ for $F_4(2){:}2$, the four sources have lengths $18,20,10,15$ and one-dimensional stable endomorphism rings. For each, take the kernel of its map onto the corresponding simple $12$ or $21$, and divide by the image of that simple in the kernel. The spaces of ordinary and stable homomorphisms from the simple to the kernel both have dimension $1$. The two triangles therefore give the indicated modules, since the map to $\ker(p,v)$ is stably nonzero by composition with the projection to $M$. The four quotients have lengths $16,18,8,13$. Between the first and second, products of maps in opposite directions give an automorphism of the first. The kernel of the retraction has layers $18/10$ and corresponds to $W$. This module splits off the third quotient in the same way, leaving the module corresponding to $E$ with layers $10/12/(16+18)/24/11$ from the head. These calculations use intertwiners of the module actions, taking the kernel of the reverse map when the product has full rank at every vertex. In particular $W$ is indecomposable and self-dual by cancellation. Since $[M_J]=133+142$ and $[S]=142+144$,
\[
               [B]=142-133+aP,\qquad [W]=144-133+(b-a)P.
\]

\paragraph{Surjectivity for $M_J$.}
First the map $M_J\to N$ is nonzero at $T$. The spaces of ordinary and stable homomorphisms both have dimension $1$, by the corresponding calculation for $F_4(2){:}2$ and $182q(M_J,N)=166$ on both sides. From $d_{RD}(67)=1$ it follows that $d_{RD}(111)=1$. The single intersections of $D,J$ at $111$ and $R,Z$ at $93$ give successively
\[
 d_{RJ}(111)=d_{RJ}(93)=d_{JZ}(93)=d_{JZ}(133)=1.
\]
Since $Z,T$ meet only at $133$, $d_{JT}(133)=1$ too. Evaluate opposite maps between the full $P_J,P_Z$ attaining the minima at $133$ on $\Hom(P_T,-)$ over the valuation ring. For $P_Z$ only the component at $133$ occurs. For $P_J$ the intersection with that component is $7$ times its projection by trace duality. The composite on the first lattice is $7$ times a unit. Thus the map to the second lattice reaches its full intersection with that component, and the reverse map carries its projection onto the first lattice. Both are nonzero on reduction by saturation.

If $N$ is simple then $a=0$. Otherwise $M_J$ has no quotient $O$, since composition with $O\hookrightarrow N$ would give a second map missing $T$. In either case choose a map $M_K\to M_J$ nonzero in the stable category. Since $\Hom(M_K,N)=0$, it induces $k:M_K\to B$. Indeed $\underline{\Hom}(M_K,N)=0$ and the ordinary constituents $139+142+165$ and $133$ are disjoint. Both factors of a map through a projective lift by symmetry and projectivity, so all such maps vanish. If $k$ factored through a projective, this factorisation could be lifted through the surjection $\ker(p,v)\oplus P_O^a\to B$. The difference from the original lift would factor through $N$, hence vanish. Projection onto $M_J$ would then contradict the choice of the stable homomorphism.

Make $k$ onto by adding the projective cover $Q_1$ of its cokernel. Map $B$ into this new kernel by a map nonzero in the stable category and add the injective envelope $Q_2$ of its kernel to the target. The cokernel is $N\oplus G$. Indeed on the other side apply
\[
            R(5,10,19,21,24),\quad L(5,10,16,21),\quad\lambda(19).
\]
The images of $B,N$ become $16,12$. The map from the image of $M_K$ onto $16$ and the inclusion of $16$ in its kernel are each bases of the corresponding spaces of ordinary and stable homomorphisms. The successive lengths are $21,20,19$, and the final quotient splits as the image of $G$ of length $18$ and $12$ by the same retraction calculation. The projection of the new kernel into $Q_1$ lies in its radical. If $g$ is the map from $B$ to this kernel, then the image of $\ker g$ in $Q_2$ contains its socle. This excludes projective summands in both steps. Now
\[
 [M_K]-2(142-133)=[N]+[M_F]-2[M_U]
\]
since $133-142+165+161-175$ pairs to $0$ with every remaining cover. Comparing classes gives $[Q_1]+[Q_2]=(2a+c_F)P$. The Cartan determinant is $182$, so the projective classes are independent. In particular $\operatorname{coker}k$ has no real simple quotient.

If $a>0$, projection onto the added $P_H^a$ gives a surjection from $\operatorname{coker}k$ onto $v^{-1}(\operatorname{im}p)\subseteq\operatorname{rad}P_H^a$ for $p:M_J\to N$. This submodule contains the full $T$-space since $p$ is nonzero at $T$. An arrow $H\to T$ would give a nonzero $T$-coordinate modulo $\operatorname{rad}^2 P_H^a$, hence a quotient $T$, which is impossible. Otherwise duality excludes $T\to O$ too. A path from the head reaching the unique $T$ must enter from $O$ and can be continued to $H$ and then further, since the socle is supported on $O$. A loop at $T$ acts by zero by nilpotence. This gives four nonzero radical steps in length at most $5$, forcing layers $H/O/T/H/O$. Now $a=1$, $v$ is onto, and the proper image of $p$ contains $T$ and has no quotient $O$, so its head is $T$. This again gives a quotient $T$ of $v^{-1}(\operatorname{im}p)$. Thus $a=0$.

\paragraph{The map from $S$.}
Take $p:S\to N$ nonzero in the stable category and compose it with the dual inclusion $N\hookrightarrow M_J$. The result is nonzero and factors through projectives, since $\underline{\Hom}(S,M_J)=0$ on the other side. Both this composite and its dual lift to maps of the full projectives. Indeed maps to the regular module of the corner lift by symmetric duality and maps from it by evaluation at the idempotent. These descriptions also extend the factors to the full projectives. The only common constituent of $P_{115},P_J$ is $142$, so the two lifted maps attain their minima and the product of their scalars has valuation $2$. Now $d_{JT}(142)=d_{115,T}(142)=1$ by the value at $133$ and $d_{115,J}(142)=2$. On applying $\Hom(P_T,-)$ the two intersections with the component at $142$ are therefore $7$ times the respective projections. Each lifted map takes the projection into the other intersection, hence onto it since the product has valuation $2$. The intersections are saturated, so $p$ is nonzero at $T$. Also $\dim\Hom(S,N)=1$ since on the other side the dimension is $1$ and the scaled mixed pairing is $40$ on both sides. For nonsimple $N$ this excludes an $O$ quotient of $S$.

This proves $[B]=142-133$ and
\[
                  [W]=144-133+b(P_H+P_O).
\]

\paragraph{The projective summands at $T$.}
Write $w=18/10$ and let $E'$ correspond to $E$. Over the algebra of dimension $96$ there are exact sequences
\[
\begin{gathered}
 0\to18\to\Omega w\to12\to0,\qquad
 0\to12\to\Omega^{-1}w\to C\to0,\\
 0\to18\to E'\to C\to0,\qquad C=\Omega(11).
\end{gathered}
\]
Indeed $\Omega w=12/18$, the quotient of $\Omega^{-1}w$ by $12$ has layers $10/12/16/24/11$, and dividing $E'$ by its simple submodule $18$ gives the same module. From each quotient the Hom space to $C$ has dimension $1$ with generator of full rank. The maps involving $12$ span the corresponding one-dimensional spaces of stable homomorphisms.

Let $A_0$ correspond to $18$. Take a map $\Omega W\to N$ nonzero in the stable category and make it surjective by adding the cover $P_H^f$ of its cokernel, with $f=0$ for simple $N$. Its kernel is $A_0$ by the first triangle and minimality. Duality and the second triangle show that $A_0^*$ corresponds to $C$. Representing the last extension on the Monster side by a short exact sequence gives
\[
 \begin{gathered}
 A_0\subseteq\Omega W\oplus P_H^f\subseteq I=P_{\operatorname{hd}W}\oplus P_H^f,\\
 0\longrightarrow A_0\longrightarrow X=E\oplus Y
               \longrightarrow A_0^*\longrightarrow0 ,
 \end{gathered}
\]
where $Y$ is projective by cancellation in the stable category. For a real simple $T_i$ let $d_i,y_i$ count the copies of $P_{T_i}$ in $I,Y$. Each projective summand of $Y$ has its socle in $A_0$, since otherwise it would embed and split in $A_0^*$. Thus $0\le y_i\le d_i$.

The bounds on $2d_i-y_i$ follow from
\[
 [A_0]=[I]-144-bP,\qquad [E]=[M_A]-133-144+(c_A-b)P .
\]
Since $[X]=[A_0]+[A_0^*]=[E]+[Y]$, it follows that
\[
 [I]+[I^*]-[Y]=[M_A]-133+144+(c_A+b)P.
\]
Thus $2d_i-y_i$ is the coefficient of $P_{T_i}$ in
$[M_A]-133+144$. The generalised character $P_A-49-133+144$ vanishes on the singular classes and has coefficients $0$ at the thirteen omitted characters, so belongs to the rational span of the remaining projectives by the rank calculation of Appendix~\ref{app:sevm13}.
By the bound on $P_A$ from the permutation character on the cosets of $2^{1+24}.\mathrm{Co}_1$ above, the coefficient at $P_T$ is $[P_A:133]-1\le1$, where the bracket denotes an ordinary multiplicity. The coefficient at $P_{142}$ is $[P_A:142]-[P_A:133]+1$. It is at most $0$. Indeed the coset character has coefficients
$0$ at $105,106$, excluding the two nonreal covers.
After subtracting $P_A$ once, only $P_T$ can contribute to
$133$ among the remaining summands, and it contributes equally
to $142$. Thus
\[
  2-[P_A:133]\le 1-[P_A:142].
\]
Since $2d_{142}-y_{142}\ge0$, equality holds.

The coefficient at $P_{144}$ is positive. Otherwise $[P_A:144]=[P_A:133]-2$ gives the entries $2,1,0$ at $133,142,144$. For two self-dual covers with multiplicities $m_{it}$ and determinant valuations $h_{it}$ of the forms on the multiplicity spaces, the parity formula on common real constituents is
\[
                     \sum_t(m_{it}h_{jt}+m_{jt}h_{it})\equiv0\pmod2.
\]
Indeed the trace pairing composed with adjunction is unimodular on the Hom lattice. On the matrix space at $t$, adjunction takes the transpose and multiplies on the two sides by the multiplicity forms, one inverted. The remaining trace weights have even valuation, and a basis change changes the determinant valuation by an even integer. Both $P_A,P_J$ would meet $P_{115}$ only at $142$, giving even difference there. The contribution for $P_A,P_J$ at $133$ is then even and is unchanged on replacing $P_J$ by $P_Z$, since $[P_A:133]=2$. The only other common constituent of $P_A,P_Z$ is $49$, with multiplicity $1$ in each. Hence $d_{AZ}(49)=2$. In every product on $P_Z$ through $P_A$ the scalar at $49$ is then divisible by $49$, and so is that at $133$ by trace integrality. The product therefore reduces into the socle. This contradicts the nonzero product through $A$ on $\mathcal{L}_{c'}$ with layers $Z/(Y\oplus A)/Z$. Thus $2d_{144}-y_{144}\ge1$, giving a quotient $T_{144}$ of $W$.

\paragraph{Exclusion of $b>0$.}
Suppose $b>0$, and use $p:S\to N$ and $v:P_H^b\to N$ as in the construction of $B\oplus W$. Then $N$ is nonsimple. Projection gives a surjection
\[
 B\oplus W\longrightarrow v^{-1}(\operatorname{im}p)
                          \subseteq\operatorname{rad}P_H^b .
\]
The target contains the entire $T$-space and $B$ omits $T$. Compose $I\to W$, zero on $P_H^f$, with the component on $W$ to obtain
\[
 \kappa:I\longrightarrow P_H^b,\qquad
 \kappa(A_0)=0,\quad
 \operatorname{im}\kappa\subseteq\operatorname{rad}P_H^b,\quad
 (\operatorname{im}\kappa)_T=(P_H^b)_T.
\]
The argument requires a map $z:P_H^b\to N$ such that $z\kappa$ has image in a submodule $L$ with quotient $T$ and maps onto that quotient. A further requirement is that only $T$ contribute to the pairing on $L$ induced by self-duality of $N$.

Work over the basic algebra $\Lambda$ of the corner. If $\operatorname{Ext}^1(H,O)=0$, let $L$ be generated by $N_T$. Its radical is filtered by $O$. Indeed it omits $T$ and has no submodule $H$, so a first factor $H$ above an $O$-filtered submodule would give a split extension. Dually $N/L$ is filtered by $H$. Take a nonzero $x$ in the socle of $N_H$ over $e_H\Lambda e_H$. It generates a submodule containing $N_T$, since otherwise that submodule too would be filtered by $O$. Send one generator of $P_H^b$ to $x$ and the others to zero. The image of $z\kappa$ contains $N_T$ and has zero $H$-space since $x$ annihilates $e_H(\operatorname{rad}\Lambda)e_H$. It therefore lies in $L$. The $O$-space pairs only with $H$, as required.

Suppose $\operatorname{Ext}^1(H,O)\ne0$. Determine the submodule $L$ in this case. Let $K$ be the common kernel on $N_H$ of all actions to $N_T$ and $D'$ the sum of the images in $N_O$ of all actions from $N_T$. Then $\dim K\le1$ since $\dim N_H\le2$ and $N_H$ generates $N$. By duality $\operatorname{codim}D'=\dim K$. With $J'=\operatorname{rad}\Lambda$, any linear map
\[
 e_HJ'e_O/e_H(J')^2e_O\longrightarrow
      \Hom_k((\operatorname{hd}N)_H,(\operatorname{soc}N)_O)
\]
gives a self-extension by adding these actions off the diagonal on $N\oplus N$. The relations hold since products with radical actions on either side vanish. Rigidity gives a splitting, so the change is a commutator with vertex endomorphisms $b_i$. Subtracting a scalar makes it possible to take $b_T=0$. Then $\operatorname{im}b_H\subseteq K$ and $b_O(D')=0$. A nonzero change requires $K\ne0$ or $D'\ne N_O$.
Since $\operatorname{codim}D'=\dim K$, both conditions hold.
The bound on $\dim N_H$ and the nonzero action to $T$ now
show that $K,D'$ are lines. If the head had dimension $2$, for a fixed nonzero arrow class with action $F:N_H\to N_O$ every linear map from $N_H$ to $N_O$ would send $F^{-1}(D')$ into $F(K)$, by the commutator formula. This is impossible since $F^{-1}(D')$ is nonzero and $F(K)$ has dimension at most $1$.

Thus the head is $H$, $b=1$, and $v$ is surjective. Choose bases $(u,x)$ and $(o,y)$ at $H,O$ with $u$ a head generator, $x$ in the radical and $o$ in the socle. Then $K=kx$ and $D'=ko$. Indeed any vector outside the radical generates $N$, and duality gives the second equality. Since $u$ generates the module, a diagonal radical action takes $u$ to $x$ and kills $x$, and dually one takes $y$ to $o$ and kills $o$. Commutation with these forces $b_H(u)\in kx$, $b_H(x)=0$, $b_O(y)\in ko$, $b_O(o)=0$. If any action from $H$ to $O$ took $x$ outside $ko$, the commutator, which kills $x$ and has image in $ko$, would force both endomorphisms to vanish, contradicting a nonzero change. Hence the spaces $kx,N_T,ko$ form a submodule $L$. It has a quotient $T$ since neither $kx$ nor $ko$ acts into $N_T$, and $N/L$ has layers $H/O$. The proper image of $p$ lies in $L$, since $S$ has no quotient $O$. Take $z=v$. Only $T$ contributes to the pairing on $L$ since the socle pairs trivially with the radical.

In either case the composite $I\to L\to T$ is nonzero, so $d_{133}\ge1$. The bounds $0\le y_{133}\le d_{133}$ and $2d_{133}-y_{133}\le1$ imply $d_{133}=y_{133}=1$. Lift $I^*\to A_0^*$ through $X$ and extend $A_0\hookrightarrow I$ over $X$. Their composite $\theta:I^*\to X\to I$ satisfies $\kappa\theta\kappa^*=0$, since the lift sends the image of $\kappa^*$ into $A_0$. The component of $\theta$ between the two copies of $P_T$ is invertible. The lift together with $A_0$ generates $X$, and $A_0$ cannot map onto the summand $P_T$ since it has no projective summand. Thus the lift reaches its head. Its socle lies in $A_0$, so the extension is nonzero there. All composites through the other summands of $X$ are radical at $P_T$.

For a projective $I$ symmetry and self-duality of $N$ give a natural perfect pairing of $\Hom(I,N)$ with $\Hom(I^*,N)$. By adjunction
\[
                 \langle z\kappa,z\kappa\theta\rangle_I
                  =\langle z,z\kappa\theta\kappa^*\rangle_{P_H^b}=0.
\]
Both maps on the left have image in $L$. Only their components at $P_T$ contribute and both are nonzero, as seen by composing with $L\to T$, which kills contributions through radical maps between projectives. The two spaces being paired there have dimension $1$. This contradiction proves $b=0$. The quotient $T_{144}$ of $W$ occurs once and embeds by duality, so it splits off. Thus $W=T_{144}$ and $r_{144}=r_{133}$. Left mutation at $10$ takes $18/10$ to $18$.

For the rest of the Monster calculation write $D=M_D$ and $U=M_U$. After deletion of $T_{144}$ the multiplicities of either nonreal simple in $N,D,B,U$ are respectively
\[
 n=r_{133},\qquad m=r_{139},\qquad t=r_{142}-r_{133},\qquad u=r_{161}.
\]
The module $B$ is the homology at the middle term of the complex for $M_J$. Use the correspondence
of modules at the beginning of Appendix~\ref{app:sevm17}.
Write $H,O$ for the two nonreal simples, with $O$ dual to $H$.
On passing to six vertices let $e$ be the sum of the six
remaining idempotents and let $X=M_F e$, where $M_F$ is
the restriction of the original projective cover at $F$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose $m>0$ and choose $H$ in the head of $D$.
There are no loops at $H,O$ by Appendix~\ref{app:sevm17}.
Appendix~\ref{app:endm} proves that
$\operatorname{Ext}^1(H,O)=0$ on eleven vertices. The
finiteness argument in Appendix~\ref{app:sevm17} then gives
$\operatorname{Ext}^2(H,O)=0$.
After the two mutations and restriction, the ordinary
character $175$ represents $X$. The module $P_{139}e$ has class
$2[X]$ and has the nonreal quotient $H[-1]$. This excludes
$X\simeq T_{165}$. On the other hand, if $X$ is nonsimple,
the rank inequalities in Appendix~\ref{app:sevm17} force
a direct summand at $19$ in the module corresponding to
the largest quotient of $X$ with only nonreal factors,
contrary to the socle calculation. Hence this case is
impossible.
\item Suppose $m=0$ and $n+t>0$. Choose $H$ in the head of
a nonsimple one of $N,B$. On the eleven vertices
$\operatorname{Ext}^1(H,T_{144})=0$ by Appendix~\ref{app:sevm17}.
If $\operatorname{Ext}^1(H,O)=\operatorname{Ext}^2(H,O)=0$
on eleven vertices, the two mutations there make $N,D,B,U$
simple and leave $M_F,M_Y$ concentrated in degree $0$.
The calculation on six vertices then gives $X=M_F e\simeq T_{165}$.
Appendix~\ref{app:endm} proves that both extension groups vanish,
using the actions on eleven vertices given in
Appendix~\ref{app:sevm17}.
\item For $m=n=t=u=0$ the unshifted calculation uses
$z=-[Q:H]-[Q:O]$ for the largest quotient $Q$ of
$X=M_F e$ with only nonreal factors. For $Q\ne0$, in the table for
$37q(Q,T)/z$ of Appendix~\ref{app:sevm17}, twice the vector
for $S$ plus $5$ times that for $X$ has last entry
$2\cdot5-5\cdot2=0$. Twice the vector for $U_0$ plus $7$
times that for $X$ also has last entry $0$. Hence the
same rank inequalities apply, independently of the sign of
$z$, and exclude $Q\ne0$. Thus $X\simeq T_{165}$.
\end{enumerate}
In the last two cases the simple $X$ corresponds to $16$. The restriction $S$ of the cover at $133$ is either simple at $163$ or has a simple head corresponding to $11$, as in Appendix~\ref{app:sevm17}.

For $m=n=t=0$, $u>0$, work on the ten vertices before deleting the three pairs at the end of Appendix~\ref{app:sevm17}. Choose $H$ in the head of $U$. Use the notation of Appendix~\ref{app:endm}, in particular $R$ for the middle of $G$ between the two copies of $D$ and $Y$ for the restriction of the original cover at $Y$. Write $x_2,x_3$ for the multiplicities of $T_{142},T_{163}$ in $U$. Appendix~\ref{app:sevm17} gives seventeen pairs on deleting the three vertices.
The two nonreal vertices have no loops by Appendix~\ref{app:sevm17}.
From the correspondence at dimension $96$ in Appendix~\ref{app:sevm17},
Appendix~\ref{app:endm} deduces that $\operatorname{Ext}^1(H,O)=0$, that
$a=\dim\operatorname{Ext}^2(H,O)\le1$ and that $Y$ has no
submodule $H$ or quotient $O$.

First calculate the Hom spaces for arbitrary $a$, since their dimensions are used in Appendix~\ref{app:endm} to bound $a$. After right mutation at $H$ the subcategory filtered by $A=H[-1],O$ is the category of representations of the quiver with $a$ arrows from $A$ to $O$. Indeed the two simple modules have no self-extensions, $\operatorname{Ext}^1(O,A)=\Hom(O,H)=0$ and $\operatorname{Ext}^1(A,O)=\operatorname{Ext}^2(H,O)$, with the groups on the right taken before mutation. There are no paths of length $2$. Write $V_Z$ for the largest submodule of $Z$ in this subcategory and $T_Z=Z/V_Z$, and use $V^\vee=\mathbb{D} V[-1]$ for the old duality $\mathbb{D}$. For $Z=B,U$ the formulas are
\[
 V_B=A^s,\qquad su=x_2,\qquad
 \dim\Hom(V_U^\vee,V_U)=x_2+x_3 .
\]
For the first two equalities see the first mutation in Appendix~\ref{app:endm}.
There $s=\dim\operatorname{Ext}^1(H,B)$ before mutation and $[V_U:O]=u$.
It remains to prove the third equality and the assertion about transposes used in that appendix.
To compute $\Hom(V_U^\vee,V_U)$, use the sequences
\[
 \begin{gathered}
 V_U\xrightarrow{i}U\xrightarrow{p}T_U\xrightarrow{\partial} V_U[1],\\
 V_U^\vee\xrightarrow{j}\mathbb{D} T_U\xrightarrow{q}U\xrightarrow{\epsilon}V_U^\vee[1].
 \end{gathered}
\]
By the first mutation calculation in Appendix~\ref{app:endm}, the quotient $T_U$ is a semisimple sum of distinct real simples. Since $\mathbb{D} T_U$ has no maps or first extensions to the pair, and $U$ is a rigid brick with no quotient on the pair, the connecting maps give
\[
 \Hom(V_U^\vee,V_U)\simeq\operatorname{Ext}^1(U,V_U)
                      \simeq\End(T_U)/k1_{T_U}.
\]
For $b\in\End(T_U)$, $pq\,\mathbb{D} b=bpq$ by restriction to the real vertices, since $b$ acts diagonally and any difference with image supported on $A,O$ is zero in $T_U$. Thus the morphism from the second sequence to the first with middle map $q(\mathbb{D} b)$ and right map $bp$ gives the map $f$ corresponding to $b$ by
\[
           i\circ f=q(\mathbb{D} b)j,\qquad f[1]\epsilon=\partial bp .
\]
Dualising the first equality gives $f^\vee[1]\epsilon$ proportional to $\partial bp$, since the self-duality of the brick $U$ and its transpose are proportional. The connecting map given by $\epsilon$ is injective
and $b$ runs over all endomorphisms of $T_U$. Hence
$f^\vee$ is proportional to $f$ for every such $f$.
This argument applies to any of the rigid self-dual bricks
in the first mutation of Appendix~\ref{app:endm} for which
the two sequences above have the stated properties.
If $V_U$ had a submodule $A$, it would split since $A$ is injective in the subcategory. A nonzero map from $V_U^\vee$ onto this summand exists since $[V_U:O]=u>0$. Its composite with the inclusion is supported at $A$, whereas the transpose is supported at $O$, a contradiction. Thus the maps along the arrows give an injection $(V_U)_A\to (V_U)_O^a$.

For $x_2=0$, $s=0$, so $\operatorname{Ext}^1(B,V_R)=0$ and $\Hom(B,T_R)=0$ by $\Hom(B,R)=0$. Suppose $a=1$. If $x_3=0$, a nonzero arrow on $V_U$ would give a summand $A/O$ fixed by $\vee$, contrary to $\Hom(V_U^\vee,V_U)=0$. Hence in this case $V_U$ is supported on $O$. Appendix~\ref{app:endm} excludes $x_3=0$ by calculating the dimension of the stable endomorphism ring of $A/O$ and that of the corresponding module. It excludes $x_3=1$ by the rank at $5$. With $a=0$ injectivity makes $V_U$ supported on $O$, hence $x_3=0$.

For $x_2=1$, $s=u=1$. The case $a=0$ is impossible by the same injectivity and $\Hom(V_U^\vee,V_U)\ne0$. For $a=1$, $V_U$ has one copy of $O$ and no summand $A$. Support on $O$ alone would again give $\Hom(V_U^\vee,V_U)=0$, so $V_U=A/O$. Thus $\dim\End(V_U)=1$ and $x_3=0$.
In this case first delete $B$ in the old heart. On the nine remaining vertices the required extension groups vanish. It is therefore possible to make the two shifts without assuming that the omitted projective at $142$ stays projective under these changes.

In both cases use (1) of Appendix~\ref{app:endm}. For $x_2=0$, the congruence for the restriction of $Y$ is
$57-(20-8i)\equiv0\pmod {37}$, whence $i=0$ for $0\le i\le3$.
Pairing with $X$ gives $-8=-8+37j$, so $j=0$. Indeed maps from a simple into a module without projective summands survive stably, so the dimensions of the spaces of maps through projectives vanish on both sides. For $x_2=1$ the projective restrictions are calculated after deletion of $B$. In particular for nonsimple $S$ the calculation of its head on five vertices uses the restriction of $Y$ together with the ordinary characters $163,188,187+188$ in Appendix~\ref{app:endm}. This avoids using the original action of the cover at $142$.

For $\mathbb{B}[2]$ the next two vertices for $J$ after the first nine are
$13,14$ for $T_{10},T_4$. Determining the next pair requires
the action of the sign character on the functor.
Let $\epsilon$ be the nontrivial character of $E/E_0$.
By Appendix~\ref{app:sevsign} tensoring with the endotrivial
module of character $b_{15}$ and projecting to the second block
corresponds to tensoring with the sign character of $J$, as in
\eqref{ap:sevsign:eq:sign}. Before applying $\mathcal{F}$ the
comparison uses the inflation of $\epsilon$ at $\Delta P$.
For $\mathcal{F}$ it uses compatible stable isomorphisms on
$N,L$ as in \S\ref{sev:start}.

The Green correspondent $K$ of Appendix~\ref{app:sevsign} has ordinary character $27+77+85$. Its reduction has class $2U+2H+D+2F+T_8$, leaving just $T_8$ after the first eleven deletions. Its image for $J$ becomes $19$. Projecting the tensors of $b_{15}^0$ with
$b_2^0,b_4^0$ to the block gives the representatives $17+55$
and $20+88+103$ respectively. The corresponding modules for $J$ start at
$5,7$. The first gives $T_5$ at $5$ and the second gives the
module $Z$ used in Appendix~\ref{app:sevsyzygy}. This uses the
original heart for the Baby Monster throughout. The calculation by syzygies at $14$ applies to these two modules, which omit $T_4$. For the restriction $M_F$ of the cover at $F$, however, the module for $J$ before the extra syzygy has length $83$, with $14$ occurring once in the head. Its projective cover need not restrict to a projective. Therefore undo the extra syzygy, restrict and then take the syzygy on the smaller corner. After deletion of $19$, a syzygy and deletion of $5$ the resulting module has length $37$ on eleven vertices.

To verify the hypothesis of Appendix~\ref{app:sevbranch},
use the notation there for the entries $b_i,w_i$ at $106,121$
in the cover at $i=V,W$. Let $H=W$ and $O=W^*$, ordered as
in Appendix~\ref{app:sevsyzygy} so that the restriction of the
cover at $j$ has layers $H/N/O$, with $N=T_9$. On the eleven
remaining vertices that appendix proves
\[
 \dim\operatorname{Ext}^1(H,N)=1,\qquad
 \operatorname{Ext}^1(O,N)=0,
\]
and excludes $b_W=1$. Thus $b_W=0$.
The projective obtained from the cover of the simple module numbered $21$ for $\mathrm{Co}_2$ by inflation to $2^{1+22}.\mathrm{Co}_2$, induction to $\mathbb{B}$ and projection to block $2$ is $C_{21}$ of Appendix~\ref{app:sevsign}. It contains both pairs of nonreal covers and has coefficient $2$ at $121$. Hence $w_V+w_W\le1$. The real covers give
\[
        [M_F]=T_7+w_W(H+O)+w_V(V+V^*).
\]
For $D=M_F$ and $L=M_X$, Appendix~\ref{app:endbsec} gives
$w_W=w_V=0$. The first exclusion uses maps to $D$ from the
restricted cover of $j$ and from the first syzygy of the
restricted cover of $T_5$. The second uses the composite
$L\to D\to L$, which is nonzero in the stable category.

The four deletions at $16,17,24,21$ of Appendix~\ref{app:sevbranch}
can now be made. For $h=H$ and $o=O$ the complex with terms
$h/o,o/h,h/o,o/h$ in that appendix corresponds stably to
$11\oplus11[3]$. The splitting argument there gives
$o\leftrightarrow11$ and then $h\leftrightarrow22$.
Removing both leaves the five vertices of Appendix~\ref{app:endbsec}.
Its successive calculations use the covers at
$T_9,T_3,T_6$ with surviving constituents $166,161,176$, in that order.
The first two calculations give $r=a=0$, and the third gives $c=1$
in the notation there. The restriction from $T_7$ then has just
$V,V^*$, once each, and splits since its image under the stable equivalence is isomorphic to
$12\oplus23$. No orientation of the characters $45,46$ is required.

\paragraph{The equivalences used in the comparisons.}
For the second blocks of the Monster and the Baby Monster,
Appendix~\ref{app:sevm13} gives the same six images in
dimension $502$ for $\mathcal{F} YX$ and $\mathcal{F} YXI$,
respectively. Here $X$ is the restriction summand of
Lemma~\ref{seven:input} and $I$ gives the correspondences
of Appendix~\ref{app:sevm9}.
The changes through the ninth pair are common to the two
calculations. For the Monster, at dimension $96$ the modules
of Appendix~\ref{app:sevm17} come from the covers restricted
at their respective deletions. The maps in the complexes for
$M_J,S,M_A,M_F$ whose homology is taken at the middle term
are determined up to scalars in the stable category by the
one-dimensional spaces of stable homomorphisms computed above.
Thus the comparisons after omitting $T_{144}$ in
Appendix~\ref{app:endm} use the same equivalence, including
for $G$ and the restrictions of the covers at $T_{144}$
and the original $Y$. For the Baby Monster, the calculation with
the sign in Appendix~\ref{app:sevsign} uses the common
differential of Lemma~\ref{seven:large}.

For the principal block of the Baby Monster the first nine
pairs in Appendix~\ref{app:sevb9} use $\mathcal{F} R_1$.
The images for the Thompson group needed there are proved
in Appendix~\ref{app:th} and in the calculation of the first
ten pairs in Appendix~\ref{app:sevten}. In the calculation
of $L$ the two maps between $7$ and $7/8/7$ and the lift
to the fibre are determined up to scalars in the stable
category. For $C$ the action
before the first mutation is obtained by removing the two
end factors at $4$ from the module in Appendix~\ref{app:sevhand}.
Hence the derived equivalence in Appendix~\ref{app:sevb9}
applies to all nine pairs.

Let $e$ be the sum of the remaining fifteen primitive
idempotents. On the Baby Monster side the order computed
above with $S$ adjoined gives the actions on
$e_i A e$ by multiplication in its reduction $A$, for
$i=D,H,U,L,C,S$. On the other side take the same restrictions
at $7,3,16,18,17,6$ in the algebra of dimension $2368$.
These restrictions correspond by \S\ref{sev:start}.
After the equivalence of the corners apply $\Omega^{-5}$
on the side of $F_4(2){:}2$ to all six modules. This gives the
starting modules for pairs $10$ through $13$ in
Appendix~\ref{app:sevbchain} and for the subsequent
calculations with $S,C,U$. For pairs $14$ through $16$
all the defining maps span one-dimensional spaces of stable
homomorphisms. On eight vertices the maps $P\to W$ on both sides
induce isomorphisms by precomposition as in \S\ref{sev:start}.
The dimensions for $B_L,B_M$ in Appendix~\ref{app:sevlinks}
then determine the images $L,R,M$ under the same equivalence. The cones
for pairs $17,18$ again use one-dimensional spaces, and
rigidity distinguishes the summands in Appendix~\ref{app:sev19}.
Thus all the objects used in Appendix~\ref{app:endb}
correspond before its last five pairs are determined.

Consequently, for each of $\mathbb{B}[1],\mathbb{B}[2]$ and
$\mathbb{M}[2]$, all the simple modules are paired under a
single stable equivalence after the indicated derived equivalences. For the Thompson group this follows from
the projective characters and the successive derived equivalences in
\S\ref{sev:principal}. Appendix~\ref{app:lifting} now gives
standard derived equivalences. Composing with the equivalence
for $J$ and the isomorphisms of matrix algebras gives the
equivalences with the Brauer correspondents in the normalisers.

\subsubsection{The faithful block of the double cover of the Baby Monster}\label{gr:17.9.4}

For $2.\mathbb{B}[73]$ take $\mathcal{F} Y$, with $Y$ as in
Lemma~\ref{seven:input}. The table in Appendix~\ref{app:th}
and the calculation for the two trivial source modules
$\mathcal{L}_a,\mathcal{L}_b$ in Appendix~\ref{app:start}
use this same $Y$. In fact $X_{\mathrm{M}}I$ in the latter appendix
takes these modules for the Baby Monster to
$L_a,L_b$ of the faithful block up to projective summands. Thus their images for
$F_4(2){:}2$, including the arrow maps, also give the images
of $L_a,L_b$ under $\mathcal{F} Y$. In the first twelve pairs
the successive kernels and quotients in Appendix~\ref{app:start}
are computed by taking triangles at the stated nonzero stable
maps. The spaces there have dimension $1$, including those
for the successive initial segments of the complex with six
terms. The restriction rule of \S\ref{sev:start} therefore
gives all twelve pairs for this functor.

For the construction take $k=\overline{\mathbb{F}}_7$ as in Appendix~\ref{app:start}. Scalars can be extended at the end by Appendix~\ref{app:ascent}. Work on the twelve vertices left after the first twelve deletions. Use left modules for the faithful block $H[73]$ as in Appendix~\ref{app:integral}, and write the action by paths on the right for the algebra of $F_4(2){:}2$, passing to the opposite algebra for this convention. The simple modules $B,C$ correspond to $13,14$ by Appendix~\ref{app:start}. Postpone the deletion of their idempotents. Write $\mathcal{O}=W(k)$ and let $\widehat T=eP_{187^0}$ in the notation of Appendices~\ref{app:integral} and~\ref{app:index}. Denote its projections on the ordinary characters numbered $240,231$ by $\widehat Q,\widehat Q'$ respectively, and denote reduction by omission of the hat. For $F_4(2){:}2$ let $\Lambda$ be the basic algebra of dimension $422$. Let $M$ be the module without projective summands corresponding to the uniserial $\Lambda$-module $D_3$ with successive factors $20,19,15,10$ from the head. Use the lifts and the duality $\mathbb{D}$ of Appendix~\ref{app:integral}.

\paragraph{The modules before deletion of $B$ and $C$.}
The following argument verifies the hypotheses on the modules used in Appendix~\ref{app:index}. Let $M_i=eP_i$ on the block side, where $e$ is the sum of the idempotents remaining after the first twelve deletions. In the notation of that appendix set
\[
 T=M_{U_0},\quad Y=M_{Y_0},\quad N=M_H,\quad I=e\Omega^6 L_a,
 \qquad U_0=187^0,\quad Y_0=186^0,\quad H=(188-187)^0.
\]
In the definition of $L_a$ the letter $Q$ denotes the subgroup of order $7$. The module $L_a$ is the indecomposable summand of the permutation module on the cosets of $Q$ whose Brauer quotient at $Q$ is the projective cover of the local simple $a$ of degree $20$. This syzygy is taken in the full block.

At each deletion the restricted projective covers correspond up to projectives. Apply this to $4,6,1,2$ together and then to $5,16,7,18,8,24,9,3$ in the order of Appendix~\ref{app:start}. For subsequent restrictions remove projective summands as in Section~\ref{sev:start}. The basic algebra on the $J$ side now has dimension $592$. By Appendix~\ref{app:spinmarks}, $\operatorname{Ext}^1(M_i,M_j)=0$ for all the deleted indices. By the integral lifting argument in that appendix, reduction induces
\[
 k\otimes_{\mathcal{O}}\Hom(\widehat M_i,\widehat M_j)
                \simeq\Hom(M_i,M_j).
\]
In particular the dimension on the right is computed by taking the scalar product of the two projective characters after omitting the constituents which vanish on restriction.

The subsequent changes on the $J$ side in Appendix~\ref{app:integral} end in dimension $422$. The modules corresponding to $M_j,M_l$ there are $13$ and $13/14/13$ in order from the head. On the spin side, Appendix~\ref{app:start} gives $M_j=B$ and $[M_l]=2B+C$. The nonzero stable homomorphisms in both directions between $13$ and $13/14/13$ give an inclusion $B\to M_l$ and a surjection $M_l\to B$. The restricted cover $M_l$ is indecomposable and self-dual. The factor $C$ cannot occur in its head or socle, since it would then split off by duality and multiplicity $1$. The inclusion of $B$ has image in the radical, since otherwise it would split, and dually the surjection kills the socle. Thus the layers are $B/C/B$.

The two local complexes have a single differential each and their terms are $7$-permutation bimodules. Between permutation modules a homomorphism is given by a matrix whose entries are constant on each orbit of the group on pairs of basis elements. It is possible to lift these entries and then compose on both sides with lifts of the idempotents defining the summands. Thus the differentials lift. There is no further relation between consecutive differentials to lift. Appendix~\ref{app:integral} gives the cancellation of projective bimodules, the subsequent restrictions and the lift of the composite to the stable categories of lattices. The same appendix determines the duality on the $J$ side induced by contragredient duality, first on simple modules and then on the orders. In particular the same duality applies to both projection sequences for $T$.

The ordinary constituents of the restricted lattices are
\[
\begin{array}{c|l}
 T&231+240\\
 Y&221+240+241\\
 N&231\\
 I&221+231+241 .
\end{array}
\]
For the first three use Appendix~\ref{app:start} and the cover at $186$ in Appendix~\ref{app:spincover}. For the last use Appendix~\ref{app:spinline}. Indeed $\Omega^6 L_a\simeq L_{a'}$ by the normaliser calculation at the beginning of Appendix~\ref{app:spinmid}, since $\omega^3$ is the quadratic character used to define $a'$ in Appendix~\ref{app:spinline}. The values of the quadratic form given by the inverse Cartan matrix after deleting $j$ and $l$, respectively, are $717/266$ and $857/323$ on the $J$ side. Agreement modulo $\mathbb{Z}$ in the first calculation leaves five possibilities. In the second the only integral difference is $1$, for $(r,p,t)=(1,2,0)$ in that appendix. This gives $194+196+221+231+241$ before restriction. Since $L_a$ is self-dual of period $12$, $(\Omega^6L_a)^*\simeq\Omega^{-6}L_a\simeq\Omega^6L_a$ on representatives without projective summands.

The three restricted covers are self-dual. The head and socle of $T$ are both $E$, and those of $Y$ are both $B+E$. For $T$ use the summand corresponding to the simple module of degree $128$ as in Appendix~\ref{app:spinmid}. The cover of its first syzygy has character $231+240+241+245$ and restricts to the cover of $T$. The head of $\Omega T$ is the simple module with projective character $223+\rho+241+245$, or its dual, where $\rho$ is $238$ or $239$. It occurs in neither $Q$ nor $Q'$, since its cover omits $231,240$. Thus every map from $\Omega T$ to either projection is zero and $\operatorname{Ext}^1(T,Q)=\operatorname{Ext}^1(T,Q')=0$, as used in (15) of Appendix~\ref{app:index}. The cover characters for $B,C$ omit both $231$ and $240$. Finally $N$ is a brick by the scalar product calculation, contains $E$ once and is nonsimple by Appendix~\ref{app:spinpivot}. It has neither head nor socle constituent $E$, since otherwise self-duality would give an endomorphism of rank strictly between $0$ and the dimension of $N$.

\paragraph{The two components of the cover.}
Consider the hypotheses used in (13) of Appendix~\ref{app:index}. Write
$B_i=\Omega^iL_\beta$ for the summand corresponding to the simple module of degree $52$,
taking syzygies in the full block. The modules denoted by $N,H'$
in Appendix~\ref{app:spineta} are $Y,N$ here.
By Appendices~\ref{app:spinodd} and~\ref{app:spineta}, $B_6$
has only composition factors corresponding to deleted vertices and its cover is $P_H$. Hence $eB_7=N$.
The head of $B_7$ is $U+W$, and the head of $B_8$ has no deleted
constituent, by Appendix~\ref{app:spineta}. In the notation of
that appendix let $J$ be the indicated simple over $210,211$,
$q=[P_U:231]$, $d_J=[231^0:J]$ and $s=[\operatorname{hd}B_3:E]$.
The calculation there with (3) and (5) and the lengths on
restriction to $Q$ gives
\[
 q=d_J=1,\qquad [\operatorname{hd}B_8:E]=s=0.
\]
The cover of $B_8$ remains minimal on restriction. Indeed every
summand has its head at a remaining vertex, so restriction preserves
its simple head and takes the radical of the cover onto the radical
of the restricted cover. Consequently
\[
 0\longrightarrow eB_8\longrightarrow M_U\oplus M_W
      \longrightarrow N\longrightarrow0,\qquad \Hom(eB_8,E)=0 .
\]

The calculation immediately following (13) of Appendix~\ref{app:index}
applies to this cover of $B_7$. Indeed $\widehat B_7$
has constituents $201,204,231$, and the two covering projectives
meet $\widehat P_H$ on $201,231$ and $204,231$, respectively,
each with multiplicity $1$. Their maps attain the minimum
valuation at $231$. This remains so after restriction, since
a composite which is a unit on $N$ would split it off
$M_i$ for $i=U$ or $W$, contrary to the distinct indecomposable
modules in Appendix~\ref{app:spinmarks}. By that appendix
$\dim_k\Hom(M_i,N)=d_{231,i}=1$ and the space of stable
homomorphisms also has dimension $1$. Thus both components
of the epimorphism are nonzero in the stable category.

\paragraph{The projection on $240$.}

Take $\widehat M$ without projective summands under the inverse stable equivalence of lattices, using the lift of $D_3$ on ordinary component $8$ in Appendix~\ref{app:index}. Let $I^+=\Hom(\widehat Q,\widehat M)$ and $I^-=\Hom(\widehat M,\mathbb{D}\widehat Q)$ over the order on the $2.\mathbb{B}$ side. Write $\pi_T:\widehat T\to\widehat Q$ for the projection and $i_T:\mathbb{D}\widehat Q\to\widehat T$ for its dual using the self-duality of $\widehat T$. Define $\pi_Y,i_Y$ likewise using the projection of $\widehat Y$ onto $\widehat Q$. Use $\pi_Ti_T$ for the coordinates at $240$. With $\#$ denoting the dual for the weighted trace pairing of Appendix~\ref{app:index}, set
\[
                  b_0=\operatorname{length}_{\mathcal{O}}
                               (I^+/(I^-)^\#).
\]
This is the integer denoted by $b$ in that appendix.

\begin{lemma}\label{lem:zero}
Let $\pi_T$ be the projection onto the constituent numbered $240$. Then $b_0=1$.
\end{lemma}
\begin{proof}
Apply the theorem of Appendix~\ref{app:seven}, before deleting
$B,C$. Its hypotheses concern the equivalence of stable categories
of lattices and the four restrictions in Appendix~\ref{app:index}.
The lift and the duality are those of Appendix~\ref{app:integral}.
In particular the two projection sequences come from the same
$\widehat T$, and both use its chosen self-duality. The preceding calculations
give the characters and the modules $T,Y,N,I$. Both components
of the epimorphism onto $N$ satisfy (13) of Appendix~\ref{app:index}.
The projection used to define $I^+$ is onto the image lattice
on $240$, and for $I^-$ use $\pi_T i_T$.
Thus (5) of Appendix~\ref{app:index} gives exactly $b_0$.
The theorem excludes $b_0=0$ for this equivalence and proves the assertion.
\end{proof}

For $b_0=1$ the proposition on the two cases for $b$ in
Appendix~\ref{app:index} gives $M\cong Q$ for the
representatives without projective summands. For the invariance of the pairing see Appendix~\ref{app:integral}, \S\S5--6.
The isomorphisms between the spaces of stable homomorphisms
admitting lifts preserve composition and reduction, and the
two sequences use one stable self-duality of $\widehat T_g$.
The images are determined in Sections~1--3 of
Appendix~\ref{app:end} on the algebra of dimension $422$ before
removing the idempotents for $B,C$. For the subsequent
calculation Appendix~\ref{app:end}, \S4, determines the duals of
$K_g$ and $\Omega^2 X$ using the permutation of the vertices in
Appendix~\ref{app:integral}, \S4. They are the largest submodules
of the respective injective envelopes annihilated by the indicated
ideals. Two syzygies of the second submodule give the dual of $X$,
since the duality interchanges syzygies and cosyzygies.
Thus the ten further pairs of
Appendix~\ref{app:end} and the first fourteen pairs of
Appendix~\ref{app:start} refer to a single stable equivalence. The lifting argument of Appendix~\ref{app:lifting} and the matrix algebra isomorphism in Appendix~\ref{app:ascent} then give the required equivalence.

\subsection{The principal block of the Monster at $p=11$}\label{gr:17.10}
Let $G=\mathbb{M}$, $\mathcal{O}=W(\overline{\mathbb{F}}_{11})$,
$\pi=11$, and let $\Lambda$ be the principal block of $\mathcal{O}G$.
Write $k$ for the residue field. Consider
the products of the ordinary irreducible characters of defect $0$
with all ordinary irreducible characters, projected to $\Lambda$.
Use the character numbers of CTblLib~\cite{CTblLib}.
For each $j=1,2,3,4,6$ the products with coefficient $0$ at $j$ have rank $44$. Indeed the $50$ ordinary characters of the block have rank $45$ on the $181$ regular classes, so there are $45$ indecomposable projective characters. The condition at $j$ cuts out a hyperplane in their span by Brauer reciprocity.
Here is one way to check the lower bound. For $i=1,\ldots,89$ and
all $86$ indices $h$ of defect $0$ form the vectors
\[
 \bigl(\langle\chi_i\chi_h,\chi_l\rangle\bigr)_{\chi_l\in\operatorname{Irr}(\Lambda)}.
\]
Discard vectors with nonzero coefficient at $\chi_j$ before reducing
modulo $101$. The ranks for all five choices of $j$ are $41,42,43,44$
when $i$ runs up to $20,50,80,89$, respectively. The greatest
common divisor of the coefficients at $j$ before discarding any
vectors is already $1$ at $i=16$.
By the rank and greatest common divisor argument under
\emph{The five restrictions to subgroups of order $11$} in
Appendix~\ref{app:mfirst}, the reduction $D_j$ of a lattice
for $\chi_j$ is simple. These characters are rational of distinct
degrees, so the modules are self-dual and pairwise nonisomorphic.
For realisation over $\operatorname{Frac}\mathcal{O}$ see
Appendix~\ref{app:low}.

Let $Q$ be a subgroup of order $11$. The first theorem of
Appendix~\ref{app:fiveres} gives
$D_2|_Q\simeq k^{16}\oplus(kQ)^{17897}$.
For another proof using the moonshine module see
Appendix~\ref{app:mfirst}. The calculation with the tensor
square under \emph{Restriction to $Q$} in
Appendix~\ref{app:period} gives the other four restrictions.
The restriction to a
shifted cyclic subgroup is used only after the multiplication
of the basic algebra has been determined.

The restrictions of ordinary characters and the discriminant
calculation in Appendix~\ref{app:low} determine eighteen
indecomposable projective characters. Obtain nineteen more
from the blocks with cyclic defect groups in Appendix~\ref{app:period}
and then $J_{96}$ in Appendix~\ref{app:last}. For $T,t$ over
$71,72$ use the resolutions at $16$ and $29$ in that appendix
and Section~\ref{minp:sec}. Determine the two pairs over
$44,45$ and $89,90$ after Lemma~\ref{lem:am}, and $J_1$ last.
Use the numbering of Appendix~\ref{app:mat}.

Let $V_0$ be the self-dual direct summand $D_{16}^+$ of the
permutation lattice of Appendix~\ref{app:last}, with ordinary
constituents $2,14$. Write $V_i=\Omega^iV_0$ and $B_i=P(V_i)$
in its minimal complete resolution, with differential
$d_i:B_i\to B_{i-1}$. Indices may be taken modulo $20$.
Indeed, under \emph{Trivial source lattices} in
Appendix~\ref{app:last} the resolution over $\Norm_G(Q)$ gives
$\Omega^{10}V_0\simeq D_{16}^-$ and $\Omega^{20}V_0\simeq V_0$.
The character of the action on $Q$ giving the twist at each
second syzygy has order $10$.
Dualising the cover sequence for $V_i$ gives the minimal cover
sequence for $V_{-i-1}$. Hence $B_{19-i}\cong B_i^\vee$,
where $\vee$ denotes contragredient duality. One can use dual
sequences in degrees $10$ to $19$ in reverse order, joining the
two halves by the self-dualities of $V_{10}=D_{16}^-$ and $V_0$.
In particular one may take $d_{20-i}=d_i^\vee$ for $1\le i\le9$.
Let $a$ and $m$
count, in $B_2$ and $B_{13}$ respectively, the two projectives
over $89,90$ together. For a projective $F$ write $F_j$ for
its ordinary multiplicity at $j$, and for an indecomposable
projective $F$ write $s(F)$ for its simple head.

\subsection{The terms $B_2$ and $B_{13}$ of the resolution for the Monster}\label{minp:sec}\label{gr:17.11}
The next argument reduces the case $m>0$ of Lemma~\ref{lem:am} to the two possibilities treated in its proof.
It uses the numbering and the maps of Appendix~\ref{app:last}
through (8). First establish the bounds needed there to determine
$T,t$. In (4) of that appendix the entries in round brackets
give upper bounds. In particular, the argument with maps from
$P_2,P_{18}$ into $V_2$ does not assume that either is a
summand of $B_2$. In this subsection
$Q,B,I,A,D,E,Y,W,H,G_0,J,N,J'$ denote the projectives numbered
$2,18,3,21,23,24,25,26,31,35,37,36,38$, respectively, and
$F_0=P_{30}$. Thus $G_0=[73,119,148,168]$,
$F_0=[148,168,174,189]$. Write $P[S]$ for the intersection
of a lattice $P$ with the sum of the isotypic components indexed by $S$ over the fraction field, and $\operatorname{pr}_S$
for ordinary projection. As in Appendix~\ref{app:period}, for each row of the decomposition matrix project the lattice of maps onto the corresponding isotypic component and take the quotient by the sublattice of maps supported on this component alone. The relevant quantity is the length of this quotient. When there are just two common constituents, each of multiplicity $1$ in both projectives and with quotient of length $1$, use maps attaining the least possible valuation on both components. Such a map can
be changed independently on either component by a multiple of $\pi$
times the projected ideal.

Let $\mathcal{L}=\{J_1,R,r,T,t,X,x\}$. A $kG$-module is supported on $\mathcal{L}$ if its composition factors are among the $s(F)$ for $F\in\mathcal{L}$. The argument will use projectivity in this full subcategory. More explicitly, write $\overline\Lambda=k\otimes_{\mathcal{O}}\Lambda$ and let $e$ be a sum of mutually orthogonal primitive idempotents, one for each simple in the block outside this set. Then the subcategory is the module category of
\[
           \overline\Lambda/\overline\Lambda e\overline\Lambda.
\]
Indeed $e$ acts as zero precisely on the modules in question, by exactness of the functor given by $e$. In particular the projective cover of $s(X)$ in this category is the largest quotient of $X/\pi X$ supported on $\mathcal{L}$.

Determining the last five projective characters requires the following multiplicities.
\begin{enumerate}
\item Green's walks on the two Brauer trees and tensor--Hom adjunction
will verify the counts of Appendix~\ref{app:same} used here.
Suppose $m>0$ and choose $X$ occurring in $B_{13}$. For each of
$B_2,B_3,B_4,B_5,B_6$ take the sum of the summands belonging to $\mathcal{L}$.
These sums are respectively
\[
 T+aX,\quad T+(a+u)X+(v+\sigma)x,\quad
 R+uX+vx,\quad R+(m-\sigma)x,\quad mx.
\]
Here $x=X^\vee$, $r=R^\vee$, $t=T^\vee$, $\xi$ is the unique index in
$\{89,90\}$ of a constituent of $X$, $R_\xi=0$, $\sigma=R_{179-\xi}$,
$u+v=1+a-m$, $a\le1$. In the other degrees except those obtained by duality
no summands in $\mathcal{L}$ occur. Write $\tau\in\{71,72\}$ and $\rho\in\{44,45\}$ for the nonreal constituents distinguishing $T$ from $t$ and $R$ from $r$, respectively.
\item The argument will use $(V_5)_{119}\le1$, from the ordinary tensor
product at position $5$ of Green's walk in block $2$, and the exclusions
in low degrees in (4)--(7) of Appendix~\ref{app:last}.
\end{enumerate}

\begin{proposition}\label{minp:positive}
Suppose that $m>0$. Let $M$ be the projective cover of $s(X)$ in the subcategory supported on $\mathcal{L}$, and $T_0$ the quotient of $V_{13}$ by the images of the summands $Q,B,Y,W,N,J'$ of $B_{13}$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $v=\sigma=0$.
\item If $a=1$, then $R_{119}=1$, $R=[\rho,73,93,119,162,168,175]$ and $T_0\cong M^m$.
\item If $a=0$, then $R_{119}\ne1$.
\end{enumerate}
\end{proposition}

\subsubsection*{The bounds on the character of $T$ over $71,72$}
The following argument establishes the bounds on $T$ used at the end of (8) in Appendix~\ref{app:last}. The notation distinguishes $T$ and $t$ only by (5). Let
$L_i=\Omega^i[3,18]$ with covers $C_i$, and $d:C_6\to C_5$.
By the $29$ calculation there,
\[
 C_6=Q+B+S,\quad S=Y+\delta W+\mathcal{Z},\quad
 \delta=\mathbf1_{X_{131}=0},\quad
 L_7=[68,73,78,93,112,131,158,162],
\]
where $\mathcal{Z}$ denotes an arbitrary sum over $89,90$.
Either projective over $89,90$ may be used for $X$ in the subscript.
For $U=Q,B$ take $j=168,175$ respectively. Then
\[
 V_2=[93,112,162,168,174,175,183,189]
\]
by subtraction from $B_1=I+D+A$ and $B_0=J_2$.
Use
$\phi_U:U\to V_2$ as in the argument for (7), attaining both minima on $93,162$ into
$I$ and on $162,j$ into $D$. For every map $U\to V_2$ the three
ratios of its coefficients to those of $\phi_U$ are integral and
congruent modulo $\pi$, since the two quotients have length $1$
and the two composites at $162$ cancel.
The extra columns of $C_{13}$ may be taken to have
only $131,158$ in $P_7$. Indeed their $162$ entry
in $I$ lifts through $Y$ by the period on $53$ and
can be subtracted through the fixed $Y$ column. Dualising shows
that $\operatorname{pr}_{\mathcal{Z}} L_7$ is supported
on $131,158$.

By the Tate cohomology calculation in Appendix~\ref{app:last}
every map $L_5\to V_3$ or $L_6\to V_2$ factors through
projective modules. Indeed shifting by $-5,-6$, respectively,
and dualising gives the spaces of morphisms in the stable category from $V_2,V_4$ to $L_0$.
By the Cartan multiplicities $(0,0,0,1,3)$ for the simple module of dimension $16$ over $M_{12}$, in the order $1,53,91,29,16$, such maps from
$V_i$ to $L_0$ can be nonzero only for $i=0,9,10,19$. Projective factorisations lift from the
residue field by projectivity and relative injectivity,
so the assertion holds integrally by Nakayama, since a map
zero modulo $\pi$ is divisible by $\pi$ in the lattice of maps.
Let the valuations at $\tau$ of
$B_3\to B_2$ and $C_5\to C_4$ be $c,c'$.
The two maps are nonzero on the single copy of $T$
since $V_2,L_6$ miss $\tau$, and $c,c'\ge1$ by minimality.
A reverse map $L_5\to V_3$ in the coordinates of $C_4,B_2$
has valuation at least $c$ there by extending and lifting.
Thus the rational map supported just on $\tau$ in the
other direction with coefficient $\pi^{2-c}$ is itself
a map factoring through a projective lattice. Indeed, under ordinary
trace divided by $|G|$ the dual lattice of equivariant maps is
the image of relative trace on integral linear maps. The
equivariant maps form a saturated sublattice, so a functional
on them extends to the full matrix space. Ordinary trace represents
the extension, and summing the conjugates of the representing
matrix multiplies its trace against each equivariant map by $|G|$. Such sums
factor through a sum of copies of $\mathcal{O}G$. Extending and lifting gives
$g:B_2\to C_5$ whose component $T\to T$ has valuation $2-c-c'$ on $\tau$.
This valuation is nonnegative and $c,c'\ge1$, so $c=c'=1$.
The map $g$ sends $V_3$ into $L_6$ away from $\tau$.

In the opposite direction use a map $C_6\to V_2$ zero
on $S$ and given on $Q,B$ by the $\phi_U$ preceded by
diagonal units. It can be chosen to kill $L_7$. On that
kernel only $93,162$ contribute to the map. Each occurs once in
$L_7$. Dualising the presentation at $C_{13}$ gives a map
$I\to L_7$ nonzero on both. Thus it suffices to precompose
with this map.
The two composites $I\to U\to I$ have valuation $1$ on
both coordinates and satisfy the same weighted trace
relation after division by $\pi$. Scale one to cancel
residues, then adjust both coordinates by relative
multiples of $\pi$, balancing on another constituent of $U$
in (1). Here one can balance at $68$ for $Q$ and at
$78$ for $B$, both absent from $V_2$. The resulting map
descends to $L_6$ and extends
by the second vanishing to $u:C_5\to V_2$. Lift it to
$\ell:C_5\to B_2$. The minimum valuation at $93$ attained by $ud|_Q$ requires a unit on $T$ in $\ell$, since $B_2,C_5$
have only $T$ at $93$ and $Q\to T\to I$ already has
least possible valuation by (5).

Let $P=g\ell$, with nonzero residue $\lambda$ at $T$.
For an endomorphism of a sum of projectives the characteristic
polynomial on the multiplicity space at $j$ modulo $\pi$ is the product over
types $U$ of the characteristic polynomials of its
residue matrices on the copies of $U$, raised to the
powers $U_j$. Indeed a lattice on that multiplicity
space stable under the endomorphism order reduces to
a module in which the coordinate idempotent of one copy
has rank $U_j$. This is the multiplicity of the corresponding
simple module for the endomorphism algebra modulo its radical.
For invariant subspaces and quotients use
intersection and projection of the lattice.

$Pd|_S=dh$ for some $h:S\to C_6$, since
$ud|_S=0$ and $S$ misses $\tau$. For a type $Z$ in
$\mathcal{Z}$ let $p_Z$ be the characteristic polynomial on its
multiplicity space modulo the radical for the endomorphism
$\operatorname{pr}_S h$. At the constituent of $Z$ in $\{89,90\}$ the map $d$ is injective,
and $Z$ alone can contain this constituent in $C_6,C_5$.
Thus $p_Z$ divides the corresponding polynomial of $P$ on the $Z$
copies of $C_5$. In particular the reduced polynomial
of $P$ at any $j$ contains the product
\[
              (z-\lambda)^{T_j}\prod_Z p_Z(z)^{Z_j}.
\]
For $j\ne\tau$ missing $Q,B$, $P$ on $(L_6)_j$ is
a quotient of $(\operatorname{pr}_S h)_j$. On $(C_5/L_6)_j$
its rank is at most $(V_2)_j$, since $g$ carries $(V_3)_j$
into $(L_6)_j$. Counting nonzero roots with multiplicity, the
upper bound from $S$ and $V_2$ and the lower bound above
both include the contribution of $\prod_Zp_Z(z)^{Z_j}$.
Subtracting it gives $T_j\le(Y+\delta W+V_2)_j$. In particular $T_{131}=0$,
since if $\delta=1$ then $L_6,V_2$ both miss $131$.
Indeed in that case the only contribution at $131$ in $C_6$
comes from $W$, and $L_7$ already contains it.

At $j=168,175$ take $U=Q,B$ respectively. The map
$\operatorname{pr}_U h|_{\mathcal{Z}}
\operatorname{pr}_{\mathcal{Z}}$ kills $L_7$ by the
support above. Descend and extend it to $r_0:C_5\to U$.
Write $d_U=d|_U$. Subtract $d_Ur_0$ from $P$. This leaves
the residue matrices on $T,Z$ unchanged, and makes
$D_0=\operatorname{im}(d|_{\mathcal{Z}})_j$ invariant
with action given by the $\mathcal{Z}$ part of $h$.
Since $d$ is injective there, passage to the quotient by $D_0$
removes precisely the factors $\prod_Zp_Z(z)^{Z_j}$. Thus $\lambda$
still has multiplicity at least $T_j$ in the characteristic polynomial modulo $\pi$.

For a generator $v$ of $\operatorname{im}(d_U)_j$ it follows that
$uv\ne0$. Compare $uPd_U$ and $ud_U$ as maps to $V_2$.
At $93$ the ratio is congruent to $\lambda$ since $\ell g$ acts
on the single $T$ in $B_2$ by that residue. The congruence of
the three ratios gives $uPv=suv$ with $\bar s=\lambda$.
At $j$, $\ell v$ spans the rational quotient by $V_3$.
As $g(V_3)_j$ lies in $(L_6)_j=D_0+\langle v\rangle$,
the image of the corrected map modulo $D_0$ lies in
$\langle v,Pv\rangle$. Since $r_0v=0$, the image of $v$ is $Pv$.
Also $\ell Pv-s\ell v$ belongs to $(V_3)_j$, so the image of $Pv$
is $sPv$ modulo $v,D_0$.
If $T_j\ge2$, then the span must have dimension $2$ with
trace $2\lambda$ modulo $\pi$, whereas the trace just
computed reduces to $\lambda$. This proves
$T_{168}=T_{175}=1$ by (7). The five section equations
and the purity argument following (8) there now give
$T=[\tau,93,162,168,175]$, independently of the
shapes and occurrences of $X,x$.

\subsubsection*{The quotient $C$ of $Y^0$ and the surjection onto $T_0$}
Let $Y^0=Y[158,162,183,189]$ and
\[
 C=Y^0/\operatorname{im}(H+D+A\to Y^0)
    \cong P_7[158]/\pi\operatorname{pr}_{158}H
    \cong I[162]/\pi\operatorname{pr}_{162}D .
\]
Indeed the kernels of the two projections of $Y^0$ given by
$Y\to P_7,I$ have covers $D+A,H+A$, respectively. For $D+A$
see degree $4$ over $91^-$ in (2) of Appendix~\ref{app:last}.
For $H+A$ see degree $4$ under \emph{The resolution of $X'_0$}
in Appendix~\ref{app:period}, where $H$ is denoted by $H_5$.
These projections are onto the
indicated intersections. At $158$ only the composite $H\to Y\to P_7$
remains, and at $162$ only $D\to Y\to I$. Both have valuation $1$.
The quotient is killed by $\pi$. For instance
the endomorphism of $Y$ with value $\pi$ at $158$, balanced at
$112$ by (1) of Appendix~\ref{app:last}, acts by $\pi$ on the first quotient and by
zero on the second. Only $Y$ among the first $38$ projectives meets both
axes, and its map to $I$ supported only on $162$ has exponent $1$, attained
through $D$. Thus $C$ is supported on $\mathcal{L}$.
Here the action of the indicated endomorphism of $Y$ on $C$
is well defined since it preserves $Y^0$ and the kernel of
the projection to $P_7[158]/\pi\operatorname{pr}_{158}H$. By the calculation
of the two quotients leading to (8) there, writing
$C_L=\dim\Hom_\Lambda(L,C)$ for projective $L$, one obtains
\[
 C_L+C_{L^\vee}=L_{162}-L_{93}=L_{158}-L_{131}
       \qquad(L=R,T,X).
\]
In particular $C_T=C_t=0$.

Let $P'=Q+B+Y+W+N+J'$. To construct $p':P'\to V_{13}$ take maps
on the following pairs attaining both minimum valuations and scale
them by units so that the composites into $B_{11}$ cancel.
\[
\begin{array}{c|cccc}
 &P_{11}&I&P_7&J_{32}\\\hline
 Q&68,93&93,162&&\\
 B&78,93&93,162&&\\
 Y&&112,162&112,158&\\
 W&&&131,158&131,172\\
 N&&&&91,172\\
 J'&&&&96,172
\end{array}
\]
They can be chosen as the indicated part of the cover. For each source the lattice of maps into $V_{13}$ is generated over the endomorphism ring of the source
by the corresponding map. Indeed one may realise the congruent ratios
by balancing on another constituent of the source in (1). The constituents $68,78,112,91,96$
force all but $W$. On $131$ a factorisation of the $W$ column
through $X$ or $x$ increases the valuation by at least $1$. Indeed the $J_{32}$ projection of a
map from either source is supported on $131,172$ and lifts through
$W+N$ in the $53$ period, with only $W$ at $131$. A composite from $W$ to itself through
a different projective on this constituent of multiplicity $1$ is radical. This also
proves that the column from $W$ is required. This uses the upper
bound (4) in Appendix~\ref{app:last}.

The image of $P_7[158]\subset V_{13}$ induces a surjection
$C\to T_0=V_{13}/p'P'$.
Indeed the composite $H\to Y\to P_7$ has image $\pi\operatorname{pr}_{158}H$ and the component into $I$ is zero.
It suffices to generate on each remaining summand of the cover,
of type $X$ or $x$. First subtract its component into $J_{32}$
by $W+N$ as above.
This leaves zero on $131$ by cancellation, a component supported only on $158$ in $P_7$
and a component supported only on $162$ in $I$. The latter can be changed to $158$
by the $Y$ column using the full kernel on $112,162$.
Hence one may take all $m$ extra columns on $158$ alone. The head
of $T_0$ is the sum of the heads of these columns, by minimality
of the cover of $V_{13}$.

\subsubsection*{The projectives over $89,90$ in $B_{13}$}
The following argument verifies the part of Appendix~\ref{app:same} concerning the choice of $X$. The construction of $C\to T_0$ applies to either projective over $89,90$. Choose such an $X$ occurring in $B_{13}$.
In the following extension calculation omit the trivial simple, since the constituents of $J_1$ are not yet all known. Let $f\in\overline\Lambda$ be an idempotent whose image modulo the radical is the sum of the identity elements of all simple factors except the trivial one. The idempotent $f$ may be chosen fixed by the anti-involution induced by inversion in $G$. Indeed average a lift with its image under the anti-involution and iterate $z\mapsto3z^2-2z^3$. For $w=3z^2-2z^3$, $w^2-w=(z^2-z)^2(2z-3)(2z+1)$, and the radical is nilpotent.
Let $\Gamma=f\overline\Lambda f$. Then $f(-)$ is exact and commutes with contragredient duality. For every indecomposable projective $P\ne J_1$ the reduction $\bar P$ is a summand of $\overline\Lambda f$, up to isomorphism. Thus $f\bar P$ is the projective cover of $fs(P)$ and for every $\overline\Lambda$-module $Z$ the following holds
\[
 \Hom_{\overline\Lambda}(\bar P,Z)\cong\Hom_\Gamma(f\bar P,fZ).
\]
In particular the radical maps between these projectives are the same on both sides.
Composition with $Y^0\to C$ gives an injection
\[
 \Hom_\Lambda(C,s(X))\longrightarrow
       \operatorname{Ext}^1_\Gamma(fs(Y),fs(X)).
\]
Indeed all maps $X\to Y$ land in $Y^0$. Maps from $f\bar X$ to
$\operatorname{rad}^2(f\bar Y)$ are sums of products of two radical maps
between projectives, by covering $\operatorname{rad}(f\bar Y)$ and
using the radical of that cover. Each product lifts to
$X\to F\to Y$ with $F$ indecomposable and $F\ne J_1$, by
projectivity and the Hom isomorphism. In such a product
through a projective missing $112$, the second map lands in $Y^0$ and
the first is radical, so the composite to $s(X)$ vanishes.
Through $P_{12}$ the first map is zero and through
$P_7$ the product misses $162$. Through $I$ its $162$ component
lies in $\pi\operatorname{pr}_{162}\Hom(X,D)$ by the inclusion
$A_I\subseteq A_D$ in the proof of (8) and the exponent $1$ of
$I\to Y$. The same holds through $Y$ since a radical diagonal
entry is divisible by $\pi$. Thus each functional so obtained on
$\Hom(X,Y^0)=\Hom(X,Y)$ factors through the multiplicity space
of $fs(X)$ in $\operatorname{rad}(f\bar Y)/\operatorname{rad}^2(f\bar Y)$, since $Y^0$ is saturated in $Y$.
Its dual is the asserted extension space, since $X\ne Y$.
The map is injective since every map $X\to C$ lifts through $Y^0$.

For each of $B_2,B_{13},C_2,C_{13}$ there is a unique
$Y$ column. Here $C_i$ is the projective term in the resolution of $D_{29}^+$. Its pairs into the previous term are
\[
\begin{array}{c|ccc}
 B_2 & I(112,162)&D(162,189)&A(183,189)\\
 B_{13},C_{13}&I(112,162)&P_7(112,158)&\\
 C_2&P_7(112,158)&H(158,183)&
\end{array}
\]
The maps attaining both minimum valuations can be chosen by
cancelling the composites on common constituents. In each case the
resulting map generates the lattice of maps from $Y$ to the
syzygy over $\End(Y)$ by adjusting the entry on a further constituent.
In the first two lines the occurrence is forced at $112$.
In the last line the composite of the two maps
$I\to P_{12}\to P_7$ attaining the minima at $112$ in degrees $3$ and $2$
of the resolution for $29$ in Appendix~\ref{app:last}
requires a second nonzero composite, necessarily through $Y$.

In each case the next term omits $Y$. First consider $C_3$.
If $Y$ occurs there, then take a generator $P_{12}\to Y$ supported on
$112$ and apply $\Hom_\Lambda(P_{12},-)$ modulo $\pi$. Its image
in the earlier $Y$ is zero by minimality. The only other possible
component is in $P_{12}$, with valuation at least $2$ since each
map between $P_{12}$ and $Y$ has exponent at least $1$.
Cancel this component by a map supported on $112$ into $I$ followed
by $I\to P_{12}$, of exponents $1$ and $1$. The correction into
$Y$ has exponent at least $2$, above the minimum $1$.
The cycle is not a boundary. At $112$ only $Y$ can occur in degree
$4$, and its radical endomorphisms act by zero on this line.
This contradicts exactness, so $C_3$ omits $Y$.
Ordinary subtraction then gives no $112$ in the fourth
syzygy. In degrees $4,5,6$ only $Y$ can contribute to $112$.
Radical differentials between copies of $Y$ act by zero on the
line from $P_{12}$, excluding $Y$ at $4,5$ by exactness. For
$D_{16}^+$ only $Y$ can contribute there in degrees $2$ to $6$,
so the same argument excludes $Y$ at $3,4,5$. Duality now gives
both assertions in degree $14$.

Let $U$ be the quotient of the covered module by the image of $Y$.
Then $\Hom_\Lambda(Y,U)=0$ by projectivity and the generation just proved.
Thus $f(U/\pi U)$ has no composition factor $fs(Y)$.
Its presentation on the remaining projectives has kernel a quotient
of the next projective term after reduction and application of $f$,
by right exactness. All these terms omit $J_1$ by the Tate calculation
in Appendix~\ref{app:last}, and the next term also omits $Y$.
Hence the kernel has no map to $fs(Y)$ and
$\operatorname{Ext}^1_\Gamma(f(U/\pi U),fs(Y))=0$.
For each simple quotient $U'$ of $f(U/\pi U)$ it follows likewise that
$\operatorname{Ext}^1_\Gamma(U',fs(Y))=0$, since the kernel of the
quotient map has no nonzero map to $fs(Y)$.
An occurrence of $x$ in any of the four covers would give the
simple quotient $fs(x)$ by minimality. But $C$ maps onto $s(X)$
via $T_0$, so the injection above and duality give
$\operatorname{Ext}^1_\Gamma(fs(x),fs(Y))\ne0$.
Thus $T_0$ has head $s(X)^m$ and $C_X\ge m$.

Compute the multiplicities in the two resolutions by means of
the Brauer trees of blocks $2$ and $4$. In each tree let $A_0$ be
the lattice corresponding to the leaf numbered $5$ or $8$,
respectively, and let $A_i=\Omega^i A_0$. Use the paths of
Appendix~\ref{app:period} and Green's walk as in
Hiss and Lassueur~\cite[\S 3.5]{ar190807833}. The leaf is nonexceptional in both
trees. Write $\bar A_i$ for the reduction of $A_i$, omitting
the bar over $k$.
Every indecomposable nonprojective $\mathcal{O} G$-lattice
in the block is isomorphic to some $A_i$. Moreover, with indices modulo $20$,
\[
 \dim_k\underline{\Hom}_{kG}(\bar A_i,\bar A_j)
      =\mathbf1_{i=j}+\mathbf1_{i=j-1}.
\]

To prove the assertion about lattices, let $U$
have order $11$. A lattice over $\mathcal{O}U$ is a sum of
regular, trivial and augmentation lattices. Indeed its two
rational projections are free over $\mathcal{O}$ and
$\mathcal{O}[\zeta_{11}]$ respectively.
The image of $\mathcal{O}U$ in this product is the fibre
product over the common residue field. Thus the lattice contains
the two maximal ideals times the projections, and modulo
these is a subspace projecting onto both factors.
Choosing bases on the axis intersections and then on the
corresponding quotients gives the three stated summands.
Relative projectivity for a defect group consequently
realises each indecomposable nonprojective lattice in
$\mathcal{O}[G/U]$ or its first syzygy.

Let $L$ and $L'$ be nonprojective indecomposable summands
of $\mathcal{O}[G/U]$ in one of the two blocks. The space of morphisms
between their reductions in the stable category is zero unless $L\simeq L'$,
and has dimension $1$ if $L\simeq L'$. Indeed, by the description
of the fixed cosets in Appendix~\ref{app:last}, this is the
space of maps between the corresponding indecomposable
projective modules for $k[\Norm_G(U)/U]$. By Brauer correspondence
their restrictions to $\Cent_G(U)/U$ belong to blocks of defect $0$.
Every splitting over this subgroup can be averaged over the
quotient of order $10$. Thus these indecomposable projectives are simple.
An isomorphism on reduction lifts since maps between permutation
modules lift by orbit sums. The values $66,176$ of the leaf
characters on $11{\mathrm{A}}$ imply that $A_0$ is a summand of
$\mathcal{O}[G/U]$. Indeed all nonprojective summands on restriction
to $U$ are conjugate to a source, by Mackey decomposition,
and an augmentation source would give a negative value.
The same permutation module contains each even syzygy up to
isomorphism, by the period of the trivial $\mathcal{O}U$-lattice.
For even $i$ compare morphisms in the stable category from $\bar A_{i-1}$
and $\bar A_i$ to $\bar L$. These correspond to degrees
$-1,0$ for the trivial source lattice $A_i$. Use
the corresponding summand of Tate cohomology over $U$ as
in Appendix~\ref{app:last}. For a direct sum of trivial and
free $kU$-modules the map from invariants to coinvariants
induces the natural isomorphism in degrees $0,-1$, equivariantly
for the normaliser. It is the identity on the trivial summands
and both Tate groups vanish on the free summands. Thus the two
spaces selected by the same idempotent have equal dimension.
Some $\bar A_i$ admits a nonzero morphism
to $\bar L$ in the stable category. Indeed the $\bar A_i$ generate the stable category.
Along the path of real vertices one obtains the next simple
module by removing the known composition factors of the
successive uniserial modules. At the branch the other two
simple modules already occur in the walk. Consequently
$L\simeq A_i$ for some even $i$. Taking first syzygies accounts
for the other nonprojective lattices.

For the dimension formula apply $\Omega^{-j}$ to both arguments.
The simple module $\bar A_0$ occurs as the head of $\bar A_{i-j}$
precisely when $i-j=0$ or $-1$ modulo $20$, since Green's walk
traverses the edge at the starting leaf once in each direction.
A surjection to $\bar A_0$ through a projective would split off
its projective cover. This proves the formula independently of the
order of the two nonreal leaves.

Projecting $\chi_2\chi_\xi$ to blocks $2$ and $4$ gives,
respectively,
\[
           [134,137^2,130^2],\qquad
           [133,155^4,157^4,145^2,140].
\]
The reduction of a lattice for $\chi_\xi$ has $s(X)$ once and
$s(R),s(r)$ with multiplicities $R_\xi,R_{179-\xi}$. All its
other composition factors are trivial and contribute nothing to
either projection. The products of $\chi_2$ with $\chi_{44}$ and
$\chi_{45}$ have projections $\chi_{99}$ and $\chi_{100}$,
respectively, in block $2$ and zero in block $4$. By tensor
adjunction the dimensions of the spaces of morphisms in the stable category from the
successive syzygies to the image of $s(X)$ are $[B_i:X]$ and
$[C_i:X]$, respectively. Indeed tensoring the leaf $5$ with the
lattice for $\chi_2$ gives $D_{16}^++D_{53}^++D_{91}^+$ in the
principal block. For $8$ the principal component has ordinary constituents
$[3,4,6^2,9^2,10^2,18^2,22]$. It is a summand of a permutation
lattice. Indeed $A_0$ is a summand of $\mathcal{O}[G/U]$, and the lattice for
$\chi_2$ restricts to a permutation lattice on $U$. Its section is the sum of those
of $D_{29}^+,D_{53}^+,2D_{91}^+,D_{91}^-$ by the table in
Appendix~\ref{app:last}. Thus there is just one summand over $29$.
It is self-dual and cannot be $D_{29}^-$ since $14$ is absent.
The other nonprojective summands are even syzygies of the modules
over $53,91$. Neither resolution for $53,91$
contains any of $X,x,R,r$.

At vertex $130$ contragredient duality reverses the cyclic
ordering of the edges, since it reverses the composition series
of the uniserial modules in the projective covers. It fixes the
edges to $137,117$ and interchanges those to $99,100$.
Hence the two fixed edges are opposite. Denote by $\alpha$ the
first of $99,100$ reached from $5$ and by $\bar\alpha$ the other.
Green's walk in block $2$ is
\[
 5,116,134,137,130,\alpha,130,117,92,30,23,
 30,92,117,130,\bar\alpha,130,137,134,116,5 .
\]
By the choice of $R$ in $B_4$ in the paragraph on $44,45$
in Appendix~\ref{app:last}, there is a nonzero morphism in the stable category
from $A_4$ to the image of $s(R)$. The dimension formula
therefore gives $A_5$ for $s(R)$ and $A_{15}$ for $s(r)$.
Thus $(\alpha,\rho)$ is $(99,44)$ or $(100,45)$.
Since there are no nonzero morphisms in the stable category from $A_1,A_{18}$
to the image of $s(X)$, the constituent $134$ must occur with $137$ in a
projective summand. Indeed $116$ is absent, and either $A_2$ or $A_{18}$
would survive the removal of any factors corresponding to $99,100$.
The other $137$ occurs either with $130$ in a projective
summand or in $A_3$ or $A_{17}$.
Write $p,q,d,e$ for the edges from $130$ to $137,117,
\alpha,\bar\alpha$, respectively. At $130$ the reductions
from head to socle at $4,6,14,16$ are
\[
         [d,q,e,p],\quad[q,e,p,d],\quad
         [e,p,d,q],\quad[p,d,q,e].
\]
Choose a composition series of the reduction of a lattice for
$\chi_\xi$ and tensor it with the reduction of a lattice for
$\chi_2$. To obtain the image of $s(X)$ in block $2$, remove
the submodule and the quotient corresponding to the factors
before and after $s(X)$. Their composition factors are $d,e$
and both are semisimple, since neither edge follows itself
or the other in the cyclic ordering. No projective summand here has
head or socle $d$ or $e$ since $99,100$ are absent. For each of
$d,e$ only one of the four types has that head and only one has
that socle. A change of basis among isomorphic summands therefore
leaves just two possibilities for a proper nonzero subquotient
of a summand at $130$. Removing $d$ leaves
$[q,e,p]$, and removing $e$ leaves $[p,d,q]$. In either case
the new head and socle are different from $d,e$.

For the first module use the exact sequence
$0\to[q,e,p]\to A_4\to A_5\to0$. The head map induces an
isomorphism on the spaces of morphisms from $A_4$ in the stable category, since its
class is nonzero and both spaces have dimension $1$.
The long exact sequence gives dimension $1$ at $3,6$ and $0$
elsewhere for the kernel. The sequence with $A_{14},A_{15}$
gives dimension $1$ at $13,16$ for $[p,d,q]$ and $0$ elsewhere.
Since $X$ occurs in neither $B_6$ nor $B_{17}$, no $d$ is
removed and neither $A_6$ nor $A_{17}$ occurs. Thus $R_\xi=0$.
Write $u,v$ for the multiplicities of $A_4,A_{16}$. The multiplicity
of $A_3$ is $a\le1$, by the remaining $137$. Removing $e$ gives
$\sigma$ copies of $[p,d,q]$, so $A_{14}$ has multiplicity $m-\sigma$
by degree $13$. There are $1-a$ projective summands on $137,130$.
Counting $130$ gives $u+m+v=1+a$, as in Appendix~\ref{app:same}.
Adding the contributions in each degree and using duality gives
the asserted multiplicities in $B_2,\ldots,B_6$.
In block $4$ the walk follows the path
$8,64,97,133,155,157,145,140,65,37,15$ and back.
Here the product for $\chi_\xi$ reduces to the image of $s(X)$,
since $s(R),s(r)$ and the trivial module have zero image.
The single $133$ and the absence of $97$ give $[C_2:X]\le1$.
The single $140$ occurs in a projective summand with $145$
by absence at $7,12$. The remaining $145$ gives $[C_{13}:X]\le1$.

The claim is that $R_{73}=1$. Suppose that $R_{73}=0$.
Write $b_S:r\to S$ for the components of $d_{14}|_r$ with
$S=Q,B,Y,W$, and write $g:r\to X^m$ for its other component
outside the six fixed summands. Let $u_0:X^m\to P_7[158]$ be the
restriction of $d_{13}$.

Compare the presentation of $L_{13}$ with that of $V_{13}$, as
in the argument for $R_{73}=1$ in Appendix~\ref{app:last}. The argument uses
neither $a=0$ nor the characters in (9). Choose the columns
on $Q,B,Y,W$, adjoining $W$ to the cover if necessary. Keep the three entries
into $I$ and the entry from $W$ into $P_7$ unchanged. For
$Q,B$ multiply the maps attaining both minimum valuations into $P_{11}$ by units so
that for each source the two composites at $93$ cancel. Add a map $Q\to P_1$ attaining the minimum valuations at $68,73$ and scale it to cancel at $68$ into $P_{13}$. For $Y$ multiply the
map attaining both minimum valuations into $P_7$ by a unit $c$ determined by
cancellation at $112$. These scalars are units since the two
composites at each common constituent have equal valuation.

Let $l:X^m\to C_{13}$ lift the map $u_0$ into $L_{13}$. Such a
lift exists by projectivity, since $P_7[158]\subseteq L_{13}$.
In the enlarged presentation take the sum of $clg$ and the
map with entries
\[
                 b_Q,\quad b_B,\quad b_Y,\quad c b_W
\]
on the four indicated summands and zero elsewhere.
Its composite to $I$ vanishes, and the component in $P_{11}$
at $93$ vanishes too, since on this component the projection of $L_{13}$
to $I$ is injective. The source $r$ misses $68,73,78,112$.
At $131$ the original $W$ component was zero since only $W$
contributed to $P_7$ there. At $158$ the new sum is $c$ times
the old sum, hence zero. Thus the map takes values in the kernel.

This kernel is $L_{14}$ with at most one extra summand $W$.
Indeed a map from the added $W$ lifts through the cover and can
be subtracted from its inclusion. At $93$ the $Q$ component
still has valuation $0$ by adjunction from $Q\to R$ in the
proof of (7), since $X$ misses $93$. Only $t$ contributes at
$93$ in the cover of this kernel. Every map $r\to t$ has
positive valuation there, since the map $t\to r$ adjoint to
$R\to T$ has valuation $0$ and the composite is radical.
By (5) every map $t\to Q$ has nonnegative valuation there.
This contradiction proves the assertion by the upper bound
$R_{73}\le1$.

Write $E^i(Z)=\mathrm{H}^i\Hom_\Lambda(B_\bullet,Z)$ and $c_i=\dim E^i(C)$.
The argument uses the vanishing in degrees $16$ and $17$,
\[
                        c_{16}=c_{17}=0.                         \tag{*}
\]
To determine the multiplicities also compute the cohomology at the other end of the resolution. Set
$L=\operatorname{pr}_{112}Y$, $U=P_{19}$, $Z=\pi\operatorname{pr}_{158}H$,
$N_0=P_7[158]$, $U^0=U[158]$, $U^*=\operatorname{pr}_{158}U$.
On $112$ the only nonzero terms in degrees $0$ to $9$ are
$I,Y$ in degrees $1,2$ and $Y,I+P_7,P_{12}$ in degrees $6,7,8$.
Indeed $Y$ is forced at $2,6$ since each contribution comes from a unique summand, and
$B_5$ misses $112$ by the walk and subtraction at $6$.
At $3,4$ a copy of $Y$ would have to be the source or target of a nonradical map between two copies on applying $\Hom_\Lambda(P_{12},-)$ at $112$.
The sequences in the dual degrees follow by duality. Each adjacent component
attains its minimum valuation by the maps at $2,12,13$ and their duals.
For $I,P_7,P_{12},Y$ the maps into $L$ have exponents $1,1,1,0$.
Indeed these are the projections of the maps to $Y$. In the
two-term complex precomposition with $Y\to I$ has exponent $1$,
and in the dual degrees precomposition with $I\to Y$ has exponent
$0$. In degrees $6,7,8$ both differentials have a unit entry,
and in degrees $11,12,13$ both have minimum exponent $1$.
By rational exactness this gives length $1$ at $2,12,13$ for
$E^i(L)$ and $0$ elsewhere.

The map $Y^0\to N_0$ induces an isomorphism on $E^i$ since its
kernel is in the periodic resolution of $D_{91}^-$, orthogonal to that of $D_{16}^+$ by
the Cartan entry $0$ at $(91,16)$ for $M_{12}$. Write $r_i$ for the rank of
$E^i(N_0)\to E^i(C)$, the same as the boundary rank in
Lemma~\ref{lem:am}. Indeed the sequence with terms $Y^0,Y,L$ gives
$E^i(N_0)\cong E^i(Y^0)\cong E^{i-1}(L)$. Applying the long exact
sequence to $0\to Z\to N_0\to C\to0$ gives the length $e_i$ of $E^i(Z)$,
\[
             e_i=c_{i-1}+\mathbf1_{i\in\{3,13,14\}}-r_i-r_{i-1}.
\]
All groups are killed by $\pi$ since $\pi$ times the identity on
$V_0$ factors through a projective by its cyclic vertex.

The cochain complexes with coefficients in $U^0,Z,U^*$ are nested.
Indeed, compare their terms inside the rational cochain complex
on $158$. By the equalities between projections preceding (8)
the complexes agree on all
nonreal summands. For $Y,W$ the three exponents are $(1,1,1)$,
for $H$ they are $(2,1,1)$, and for $P_7$ they are $(2,2,1)$.
No other summand contributes, since $U,J_1$ are absent.
Set $p_i=\operatorname{length}E^i(U^*)$ and $g_i=[B_i:P_7]$.
The quotient of the largest complex by the smallest has zero differential,
since radical endomorphisms of $H,P_7$ and the maps between them
have positive valuation at $158$. The inclusion of the smallest
in the largest complex factors through the acyclic complex for $U$.
By duality $U^0=(U^*)^\vee$. For projective $B_i$ the $\mathcal{O}$-dual
of $\Hom_\Lambda(B_i,U^*)$ is $\Hom_\Lambda(B_i^\vee,U^0)$, as follows
first for $\mathcal{O}G$ and then by taking direct sums and summands. Thus the
complex for $U^0$ is dual to that for $U^*$ reversed at $19-i$.
Its cohomology in degree $i+1$ has length $p_{19-i}$, by the shift
by $1$ for the dual of a complex with torsion cohomology.
Consequently
\[
 [B_i:H]+g_i=p_i+p_{19-i},\qquad
 p_i=e_i+g_i-t_i-t_{i-1},
\]
where $t_i$ is the rank of the connecting map from degree $i$ in
the quotient of the complex for $U^*$ by that for $Z$ to degree $i+1$ for $Z$. The quotient
comes only from $P_7$, once in degrees $7,12$. Thus $t_i\le1$ and
is $0$ elsewhere. The terms of degrees $8,7,6,2$ omit $H$. Since
$c_i$ vanishes outside degrees $2$ to $6$ and $13$ to $17$,
substitution in this order gives
\[
  t_7=0,\quad t_7+t_{12}=1+c_6,\quad
  t_{12}=1+c_5-r_{13},\quad c_{16}=0 .
\]
Since $t_{12}\le e_{13}=1-r_{13}$ this also gives $c_5=c_6=r_{13}=0$.
The cochains into $C$ in degrees $2$ to $6$ have alternating
sum of dimensions $0$ by the multiplicities of $R,X,x$ above.
The same holds in degrees $13$ to $17$ by the dual multiplicities.
Thus $c_3=c_2+c_4$ and $c_{14}=c_{13}+c_{15}+c_{17}$. Now
\[
 \begin{aligned}
 [B_3:H]&=1+c_2+c_{15}-r_3,\\
 [B_4:H]&=c_3+c_{14}-r_3-r_{14},\\
 [B_5:H]&=1+c_4+c_{13}-r_{14}.
 \end{aligned}                                                   \tag{**}
\]
The first minus the second plus the third equals $2$. Indeed
$B_2-B_3+B_4-B_5+B_6=V_2+V_7$ and the coefficient of $H$
in the projective basis is $-2$. Adding the ordinary constituents
of the known columns gives the following equality, where
$V_7$ has character $[68,78,91,93,96,112,131,158,162,172]$
by dualising $V_{13}$ and using $B_{10},B_{11},B_{12}$.
\[
\begin{split}
 V_2+V_7={}&P_2+P_8-2P_9+P_{18}-2A+P_{22}-2D+2E+2Y+W\\
            &+P_{27}-P_{28}-P_{29}+2P_{30}-2H+N+J'-G_0+J.
\end{split}
\]
Thus $(**)$ gives $2=2-c_{17}$, proving $(*)$. The equalities
$(**)$ also hold with $D$ in place of $H$. Use $I,D,J_2$ at
$162$ in place of $P_7,H,U$ and the quotient of $I[162]$ by
$\pi\operatorname{pr}_{162}D$. The kernel of the projection from $Y^0$
is now in the $53$ period. At $162$, $I,D$ have weight $1$ and
$J_2$ weight $0$. The inclusions of cochain complexes hold in
degrees $3,4,5,14,15,16$ and their neighbours, since none of these
terms contains $I,J_2$. In particular the quotient for the last
inclusion vanishes in these degrees and the analogue of $p_i=e_i$ holds.

\subsubsection*{The equalities $v=\sigma=0$}
If $a=0$, then the kernel of $C\to s(X)$ has zero cochain space in
degree $17$ since $C_t=0$. By $(*)$ it follows that $E^{16}(s(X))=0$.
By minimality its dimension is $v+\sigma$, so $v=\sigma=0$.
Suppose $a=1$ and $v+\sigma>0$. For a chosen copy of $X$ in
$B_{16}$ take the map $V_3\to V_{16}$ given on $\xi$ by
projecting from $B_2$ to $X$, including in this copy and applying
$d_{16}$, and zero on all other isotypic components. It factors through
a projective integrally. Indeed every integral reverse map factors
through projectives since there are no nonzero morphisms from $V_{13}$
to $V_0$ in the stable category in the $16$ period. Reduction suffices by Nakayama.
Thus such a reverse map has the form $d_3h|_{V_{16}}$ with
$h:B_{15}\to B_3$, by extending and lifting. On $\xi$ both
$d_3$ and $h d_{16}$ from the chosen
copy are divisible by $\pi$, since the entries are radical and the constituent occurs once in $X$. Hence the trace of the product is divisible by $|G|$
in $\mathcal{O}$. This suffices by the trace duality used above
for the maps between $L_5$ and $V_3$.

Extend and lift the two maps in the factorisation of $V_3\to V_{16}$.
This gives $\ell_0:B_2\to B_{16}$ with $d_{16}\ell_0|_{V_3}$ equal to
the map. Since $V_2$ misses $\xi$ and $V_{17}=V_3^\vee$
misses $\xi$, $d_{16}$ is injective there and $\ell_0|_X$ has
residue $1$ in the chosen copy. It is a split inclusion. Choose
$j:x\to B_3$ with $(\ell_0|_X)^\vee j=1$. Let $b=d_3j$,
$f=\operatorname{pr}_X b$. By $(*)$ the map
\[
               \Hom(X,C)\longrightarrow\Hom(x,C),\qquad
                       w\longmapsto wf^\vee
\]
is injective. In fact extend a cochain by zero off the split
inclusion, using $j^\vee$ as retraction. Its coboundary has only
the component $wf^\vee$ on $x$ in degree $17$, since $d_{17}=d_3^\vee$
and $C_t=0$. Every boundary in degree $16$ vanishes on the inclusion.
Indeed a cochain on $B_{15}$ lifts through $P_7[158]$ and $V_2$
misses $158$, so the composite with $d_{16}\ell_0$ vanishes on
$V_3$ and then on $B_2$.

But $d_{16}\ell_0 b=0$ since $x$ misses $\xi$, so write $\ell_0 b=d_{17}k_0$.
At $179-\xi$ the left hand side is zero since $B_2$ misses
this constituent. Also $d_{17}$ is injective there since $d_3$ is
onto at $\xi$. Hence $w_0=k_0^\vee|_X$ is radical. Dualise
the equality, precompose with $j$ and postcompose with $w$.
Since $(\ell_0|_X)^\vee j=1$ and there are no nonzero maps to $C$ from the
other summands of $B_2$ or their duals, $wf^\vee=ww_0 f$.
This makes precomposition by $w_0$
injective on the nonzero space $\Hom(X,C)$. This is impossible since the radical acts nilpotently on this space over the residue field. Thus
$v=\sigma=0$. Moreover $C_x=0$ when $a=1$. Indeed every cochain
on $B_{17}$ is a cycle since $B_{18}$ has no summand contributing
to $C$. In $B_{16}$ only copies of $x$ can now contribute, so
exactness in degree $17$ gives $\Hom(x,C)=\Hom(x,C)\operatorname{rad}\End(x)$.
Nakayama's lemma gives the assertion.

\subsubsection*{The multiplicities at $119$}
Let $j_i=[B_i:J]$ and $\epsilon=R_{119}$. First allow both
values of $a$. Neither $X$ nor $x$ meets $73$ or $119$, by the
product $\chi_{26}\chi_7$ and the induction excluding $119$ in
Appendix~\ref{app:last}, before (4). At $73$ the terms
contain $G_0$ once in degree $3$ and not at all in degrees $4$ and $5$.
Indeed $V_3$ misses $73$ by (4) and the exclusion of $Q$ from $B_2$ by Tate cohomology in Appendix~\ref{app:last}. Also $V_5$ misses $73$ by the walk from $5$, so $d_4$ is an isomorphism there
over the fraction field. Apply $\Hom_\Lambda(P_1,-)$ modulo $\pi$.
In degrees $3,4$ the only possible contributions are $G_0$ and
the single $R$ in degree $4$, each giving a line on $73$.
The map between these spaces is bijective by exactness. Radical
endomorphisms of $G_0$ act as zero, so only $R$ contributes in
degree $4$, and $G_0$ occurs once in degree $3$. At degree $5$
the single $73$ from $V_6$ is accounted for by $R$.
For $J$ in degree $2$ use the composite $J\to T\to D$ attaining both minima in
Section~2 of Appendix~\ref{app:positive}. Its proof uses only
(7), the character $[\tau,93,162,168,175]$ and the $91$ period. The composite to $V_2$
generates the lattice of maps from $J$ and factors through $T$,
so $j_2=0$ by minimality. On $119$ the first half of the resolution
therefore has only
\[
     G_0+j_3 J,\qquad j_4J+\epsilon R,\qquad j_5J+\epsilon R
\]
in degrees $3,4,5$. Since $V_6$ misses $119$ and $(V_5)_{119}\le1$,
$\epsilon+j_5\le1$ and
$j_4=1+j_3+j_5$ by ordinary subtraction.

Compute the signed sum at $119$, including the case $\epsilon=0$.
Write $P=\operatorname{pr}_{119}J$, $P^\vee=J[119]$ and $t'_i$
for the rank from degree $i-1$ to $i$ on cochains with values
in $\bar P$, where a bar denotes reduction. In block $2$
Green's walk gives
\[
     \sum_{i=0}^{19}(-1)^i i\dim E^i(\bar P)=-1 .
\]
Indeed tensoring $\chi_{119}$ with $\chi_2$ and projecting gives
$[99,100,116^2,117^4,130^8,134^9,137^9]$ with alternating sum
$-1-1-2-4+8+9-9=0$ on the Brauer tree. Projective summands
contribute $0$, since the two ends of each edge have opposite signs. As in Appendix~\ref{app:cyclicp}, the reduction of
each nonprojective summand $A_j$ contributes $1$ at $j-1,j$ and
hence $(-1)^j$ to the sum. There is no $A_0$ since $5$ is absent.
By adjunction the relevant summands are $D_{16}^+,D_{53}^+,D_{91}^+$.
The $53$ contribution vanishes, and
the $91$ contribution is $1$. Indeed the $91$ terms are
$G_0,J,J,G_0$ at $3,4,15,16$. A map $J\to G_0$ attaining both minima on
$119,168$ can be completed by $J\to D$ on $168,175$, cancelling
at $168$ into $Q$. Thus it occurs in the cover since only $J$
contributes $119$. The other map is its adjoint. At $119$ take
the valuations of the forms on $J,G_0$ to be $0$ and $1$,
respectively. The maps from $J$ to $G_0$ and back have exponents
$0$ and $1$. Composing the former with the generator from $G_0$
to $P$ gives exponent $1$, above the minimum $0$ from $J$ to $P$.
In the reverse direction the composite attains the minimum $1$
from $G_0$ to $P$. Thus only the differential into degree $16$
has rank $1$, giving signed contribution $13-11-1=1$.

Only $t'_4,t'_5,t'_{16}$ can be positive. Indeed a map to $P$
lifts on projectives through $J$, so radical entries from $J$
induce zero, as do radical endomorphisms of $R$ or $r$ when this
constituent occurs once. A contribution from $r$ in degree $15$
would require $j_5>0$ and $\epsilon=1$, which are incompatible.
$t'_4\le\epsilon$, $t'_{16}\le1$, and $t'_5$ is $1$ exactly
when a component $R\to J$ of $d_5$ attains the projected minimum.
The paired cochain spaces contribute
$13(1+j_3)-11(j_4+\epsilon)+9(j_5+\epsilon)$ before subtraction
of the ranks. Each rank $t'_i$ must be subtracted with sign $(-1)^i$.
Using $j_4=1+j_3+j_5$ gives
\[
          3+2j_3+t'_5=2(j_5+\epsilon)+t'_4+t'_{16}.
\]
Thus $j_3=0$, $j_5+\epsilon=1$, and if $\epsilon=0$ then
$t'_{16}=1$. Only that case requires this last rank.

Suppose now that $a=1$ and $\epsilon=0$. Let $\Sigma=\{168,175\}$,
let $\alpha:J\to D$ attain both minimum valuations, and set
$Z'=D[\Sigma]/\alpha J$. This module has finite length, and all
its composition factors are among the $s(F)$ for $F\in\mathcal{L}$.
For each of $Q,F_0,B,P_{27}$ the lengths of the quotients for maps to $J$, from $J$ to $D$ and directly to $D$ are $0,1,1$, respectively,
at the common constituent. For $G_0$ these lengths are $1,1,0$. In both
cases the composite attains the minimum for maps into $D$ supported
on this component. For $D$ the composites through $J$ span the diagonals
supported on $\Sigma$, by the weighted trace equation after division
by $\pi$ and independent changes by multiples of $\pi^2$. For $J$
the map $\alpha$ attaining both minimum valuations generates by (1), using $119$. This accounts for
all sources among the first $38$ projectives.
The claim is that
\[
                       \Hom_\Lambda(T_0,Z')\ne0 .
\]
In fact the kernel of $p'$ has no nonzero map to $\overline{P^\vee}$.
The inclusions $\ker p'\subseteq P'$ and $P^\vee\subseteq J$ are saturated
over $\mathcal{O}$. Reduce the inclusions and extend any
such map to a map $\bar P'\to\bar J$ by injectivity. The only possible entries come
from $Q,B$, on $168,175$ respectively. In $\ker p'$ use the
relations from $D$ into $Q+Y,B+Y$, attaining both minima in each
pair and cancelling at $162$ into $I$. The composites into $\bar J$
must vanish since $D$ misses $119$. But $D\to Q\to J$ and
$D\to B\to J$ attain the minimum for a map supported on the one
common constituent, since the lengths for the factors and the direct maps
are $1,0,1$. Each generates its intersection with that axis and
is nonzero modulo $\pi$. Thus both entries vanish. The sequence with terms
$\ker p',V_{14},\ker(X^m\to T_0)$ now gives
\[
 \operatorname{Ext}^1_\Lambda(T_0,\overline{P^\vee})
        \cong E^{14}(\overline{P^\vee}).
\]
Indeed $B_{13}$ misses $119$, so both sides give the maps
from $V_{14}$ to $\overline{P^\vee}$. Multiplication by $\pi$ on
the middle term of such an extension induces a map $T_0\to\overline{P^\vee}$,
zero since $\overline{P^\vee}\subseteq\bar J$ has simple socle $s(J)$ and $T_0$ has no such composition factor. Thus these extensions are
over the residue field. Let $K=\operatorname{Frac}\mathcal{O}$ and
write $(-)^*$ for the contragredient dual into $K/\mathcal{O}$
on modules of finite length, using $\pi^{-1}\mathcal{O}/\mathcal{O}\simeq k$.
Dualising the extensions and reducing $0\to J[\Sigma]\to J\to P\to0$
gives $\Hom_\Lambda(J[\Sigma],T_0^*)$ since $\Hom_\Lambda(J,T_0^*)=0$.
All these maps kill $\alpha^\vee D$ since $\Hom_\Lambda(D,T_0^*)=0$.
The dual of $J[\Sigma]/\alpha^\vee D$ is $Z'$. Indeed pair
$y\in D[\Sigma]$ with $z\in J[\Sigma]$ by pairing
$\alpha^{-1}y$ with $z$ on $J$, modulo $\mathcal{O}$, using the
rational inverse on $\Sigma$. The lattice dual to $\alpha^\vee D$
for this pairing is $D[\Sigma]$, and that dual to $J[\Sigma]$
is $\alpha J$, by projection and intersection duality. Hence the
extension group is isomorphic to $\Hom_\Lambda(T_0,Z')$. Its dimension
is $\dim E^5(\bar P)=1$ since duality of the reduced cochain
complexes pairs degree $14$ with degree $5$, where $j_5=1$ and
$t'_5=t'_6=0$.

On the other hand every map $V_2\to Z'$ killing its $T$ column
is zero. First lift it to $D[\Sigma]$. The obstruction group is
$\operatorname{Ext}^1_\Lambda(V_2,\operatorname{pr}_\Sigma J)
=E^4(P^\vee)=0$, by $0\to P^\vee\to J\to\operatorname{pr}_\Sigma J\to0$.
For the vanishing, the integral cochain ranks
in degrees $3,4,5$ are $1,2,1$ with rational exactness.
The first map has saturated image since its reduction has
rank $t'_{16}=1$ by duality. Extend the lift into $D$ over
$B_1=I+D+A$ by relative injectivity. On $\Sigma$ it has form
$b_0d$, with $b_0\in\End(D)$ and $d:V_2\to D$ projection.
For the covering column $f:T\to V_2$ write the lift on $T$
as $\alpha w$ with $w:T\to J$, using projectivity of $T$.
Choose $q:J\to T$ with $dfq$ attaining both minima as above.
Then $b_0dfq=\alpha wq$. The diagonal $wq$ misses $119$ and
therefore factors through $dfq$. Indeed the composites with maps
$D\to J$ give the entire line of solutions of the weighted trace
equation on $168,175$ after division by $\pi$, and allow arbitrary
changes by multiples of $\pi^2$. Hence $b_0$ agrees on $\Sigma$
with a map through $\alpha$, proving the vanishing.

To finish, let $N'$ be the image of a nonzero map $T_0\to Z'$.
Its head has a factor $s(X)$ since $T_0$ has head $s(X)^m$.
Choose the largest $n$ for which $\operatorname{rad}^n N'/\operatorname{rad}^{n+1}N'$
contains $s(X)$, and lift one such inclusion to a map
$X\to\operatorname{rad}^nN'$. Its image has simple head $s(X)$
and its radical has factors only $s(R),s(r),k$, since $N'$ is a
quotient of $C$ and $C_x=C_T=C_t=0$. For each of
$s(R),s(r),k$ the first extension group from $V_2$ over $\Lambda$
vanishes since $B_3$ omits its cover. Successive lifting along the radical
series therefore lifts the epimorphism $V_2\to s(X)$ to the
image. This gives a nonzero map to $Z'$ killing $f$, since that
image has no factor $s(T)$. This contradicts the vanishing.
Thus $a=1$ implies $\epsilon=1$.

\subsubsection*{A split projection and the projective cover of $s(X)$}
Again allow both values of $a$. Suppose first that $R_{119}=1$. Thus $B_5$ has just $R$
on $119$, and $B_4$ has $R,J$. Construct a split
projection $p:B_4\to R$ with $pd_5$ supported on $\rho,119$.
On $\rho$ the entry of $d_5$ has valuation $1$. It is radical,
and if divisible by $\pi^2$ it could be realised on that
component alone by the trace pairing divided by $|G|$. The ordinary projection
onto $\rho$ would then preserve $V_5$, since $B_5\to V_5$
is onto and $V_5\subset B_4$ is saturated. This would split
the indecomposable lattice $V_5$, which also contains $119$.

In the dual presentation $B_4^\vee\to V_5^\vee\subset B_5^\vee$
let $r'$ be the intersection of $r$ with the sum of all constituents
except $119$. Take the rational map $r'\to V_5^\vee$ given
by $\pi$ times the identity at $\bar\rho$ in the copy of $r$
in $B_5^\vee$, and zero elsewhere. Any reverse map followed
by inclusion into $r$ extends over $B_5^\vee$ by relative
injectivity. The entry on $r$ is radical since $V_5^\vee$
contains its whole $119$ line and the extension kills that
line. Thus its coefficient at $\bar\rho$ is divisible by
$\pi$. The trace argument for $d_{16}$ gives an integral
factorisation of the map through a projective lattice.
Extend the first factor over $r$ and lift the second. This
gives a split inclusion of $r$ in $B_4^\vee$ by the valuation at $\bar\rho$. Dualise to obtain
$p$. Take a section $i:R\to B_4$. Then $d_4i$ is injective on
every component except possibly $\rho,119$ since $i$ followed by $p$
is the identity and $pd_5$ misses all other components.

Choose the $m$ summands $X$ of $B_{14}$ simultaneously.
Let $X'\subset X$ be the inverse image of a rational hyperplane in
the multiplicity space at $162$. This space is nonzero since
$X_{162}\ge C_X\ge m$. For a map $V_{14}\to X'$
extend its composite into $X$ over $B_{13}$ by relative
injectivity. Since $d_{13}|_{X^m}$ is supported on $158$,
$V_{14}$ contains the whole space at $162$ of each such
summand. Hence each component $X\to X$ of the extension
is singular at $162$. It belongs to the radical and has
coefficient divisible by $\pi$ at $\xi$.

For each copy of $X$ in $B_{13}$ take the rational map
$X'\to V_{14}$ given by $\pi$ times the inclusion at $\xi$
and zero elsewhere. Its trace pairing with every reverse map
is integral since $v_\pi(|G|)=2$. Thus it factors through
a projective lattice by the trace argument used for $d_{16}$.
Extend the first map of the factorisation over $X$ and lift
the second to $B_{14}$. The sum gives $l:X^m\to B_{14}$
with $d_{14}l$ supported on $\xi,162$ and
$(d_{14}l)_\xi=\pi\,1_m$. Since $v=\sigma=0$, only the $m$
copies of $X$ contribute at $\xi$ in either projective term.
Minimality gives $(d_{14})_\xi=\pi D_0$ with $D_0$ integral.
Thus $D_0 l_\xi=1_m$. On the endomorphism ring of $X$,
reduction of the scalar at $\xi$ gives the quotient by
the radical, by locality. Hence $l$ induces an isomorphism on
the copies of $s(X)$ in the heads and splits.

Every cochain $B_{13}\to C$ lifts to $N_0=P_7[158]$, so
its composite with $d_{14}l$ is zero. Likewise $d_{15}p^\vee$
vanishes at $158$ by the support of $pd_5$. Every map
$B_{14}\to C$ lifts to $P_7[158]$. Its composite with
$d_{15}p^\vee$ is therefore zero. Thus the component
of the differential with target $\Hom_\Lambda(r,C)$ in
degree $15$ is zero for the summand $p^\vee(r)$.

If $a=0$ then $m=1$, $u=0$. Thus all cochains of degree $14$
are cocycles. The cochains on the summand $l(X)$ alone inject
into $E^{14}(C)$ and their image meets that of $E^{14}(N_0)$
in zero, since a cocycle to $N_0$ descends to $V_{14}$ and
kills $d_{14}l(X)$ by support. Hence
$[B_4:H]\ge c_{14}-r_{14}\ge C_X>0$ by $(**)$, as
$c_3\ge r_3$. This uses only the calculations with $T$ and the
first $38$ projectives in Sections~2--4 of Appendix~\ref{app:positive}.
Write $\phi$ for the four columns there. Every map to $V_2$ from
the first $38$ projectives factors through $\phi$. Among the
seven remaining projectives only $T$ occurs in $B_2$, and its
covering column belongs to $\phi$. Thus $\phi$ is onto and
$K=\ker\phi$ is $V_3$ plus projectives among the first $38$.
The cokernel of the eight maps $\delta:P_8'\to K$ is supported
on $\mathcal{L}$ and has no factor $s(T)$ by Section~3 there.
Since only $T$ among the seven occurs in $B_3$, this cokernel
is zero. By Section~4 every map from $H$ to $\ker\delta$ factors
through $E+P_{22}$, so $\Hom_\Lambda(\ker\delta,s(H))=0$.
The presentation of $K$ therefore gives
\[
  [B_4:H]=\dim_k\operatorname{Ext}^1_\Lambda(K,s(H))=0 .
\]
This contradicts the lower bound and excludes $a=0$ when $R_{119}=1$.

Now $a=1$. Since $C_x=0$, every cochain of degree $15$ vanishes on
the complement of $p^\vee(r)$ in $B_{15}$.
Thus all cochains of degree $14$ are again cocycles. In degree $16$
there are no cochains, so $c_{15}=C_r$. Next, $c_{13}=m C_X$.
Tensor $C$ with the reduction of a lattice for $\chi_2$
and project to block $2$. In the stable category the simple
factors $k,s(R),s(r),s(X)$ have respective images
\[
  0,\quad A_5,\quad A_{15},\quad A_3+A_4^u+A_{14}^m
\]
where $A_i$ denotes the reduction of the $i$th syzygy of
the leaf numbered $5$. This follows from the calculation for block $2$ above,
since $v=\sigma=0$. By adjunction
the spaces of morphisms in the stable category from the successive syzygies to the
image of $C$ give $E^i(C)$ since the periods over $53,91$
omit the covers of these four simple modules. The parts with indices $3,4,5$ and
$14,15$ remain a direct sum in the stable category. Indeed
$\dim\operatorname{Ext}^1(A_i,A_j)=\mathbf1_{j=i+1}+
\mathbf1_{j=i+2}$ modulo $20$ and the vanishings between the two groups of summands
extend to their successive extensions by the two long exact
sequences. There are no nonzero morphisms in the stable category from $A_{13}$
or $A_{15}$ to the first part, again by exactness. In the second part
every nonsplit extension of $A_{14}$ by $A_{15}$ has projective
middle term, since its class is a nonzero multiple of the class of the projective cover sequence. For several copies reduce the
coefficient matrix to rank form. This removes the same number
of copies of $A_{14}$ and $A_{15}$. Thus the difference of the
dimensions at $13,15$ is $m C_X-C_r$, as required.

Consequently every map $B_{13}\to C$ kills $d_{14}$, since
the entire cochain space has dimension $m C_X$. One
can take the $r$ column of $d_{14}$ with zero projection
on $X^m$. Indeed write this column $(b,g)$ into $P'+X^m$.
Then $p'b=-d_{13}g$ is supported only on $158$ with zero class in
$C$, since the map from each $X$ to $C$ induced by $d_{13}$ kills the corresponding component of $g$.
Its image thus lies in $\pi\operatorname{pr}_{158}H$. Since
$r$ is projective it lifts through $H\to Y\to P_7$ whose
image is precisely this lattice. Subtract the lift in
$P'$ and replace the $X^m$ component by zero. The resulting
map to $V_{14}$ is unchanged at $93$. It lifts through
$d_{14}$ to a section on $r$ since only $r$ in $B_{14}$
meets $93$, once, and the original map is nonzero there.
Indeed $Q,B$ each have this constituent once and $V_{13}$ has it
once. Together with $l$ this section splits, since the two
heads are distinct.

This gives a presentation $B_{14}\to X^m\to T_0$ in which the only relations from projectives indexed by $\mathcal{L}$ come from $mX$. If $N_1$ is the kernel of the second
arrow, then $\pi X^m\subseteq N_1$ and
$\operatorname{pr}_\xi N_1=\pi\operatorname{pr}_\xi X^m$
by minimality. Project to this component, divide by $\pi$ and
take the head. This gives $m$ independent maps to $s(X)$
already on $\pi X^m$, since $\operatorname{pr}_\xi X$ is
a nonzero quotient of $X$. The presentation bounds the multiplicity of $s(X)$ in the
head of $N_1$ by $m$ and excludes $s(F)$ for $F\in\mathcal{L}\setminus\{X\}$.
Thus $N_1/\pi X^m$ has no simple quotient
indexed by $\mathcal{L}$. Hence every map from $X^m/\pi X^m$ to a module supported on $\mathcal{L}$ kills $N_1/\pi X^m$, since otherwise its image on this submodule would have such a simple quotient. Thus $T_0$ is the largest quotient with this support and $T_0=M^m$.

By projectivity in the subcategory supported on $\mathcal{L}$,
the quotient $C\to T_0=M^m$ splits. Apply the radical
argument in Section~1 of Appendix~\ref{app:positive}. Indeed
every cochain from $l(X^m)$ to $C$ extends to $B_{14}$,
and the extension annihilates the image of $d_{15}$. Let $z$ be an endomorphism of $X$ zero at $\xi$ and
singular at $162$. In the construction of $l$ take the
hyperplane to contain the image of $z$ at $162$.
Then $z$ takes values in $X'$, so the composite of $lz$
on the chosen summand with $d_{14}$ vanishes. Thus $lz$
has image in $\operatorname{im}d_{15}$, proving that $z$
acts by zero on $\Hom(X,C)$.
The change by a map through $D$ in that argument uses only
the equality $w_D=X_{162}$ proved before (8) of Appendix~\ref{app:last} and $\Hom(D,C)=0$. It follows that
$\Hom(X,C)\operatorname{rad}\End(X)=0$, and likewise on
$\Hom(X,M)$. Lifting to the cover $X\to M$ gives
$[M:s(X)]=1$. The radical of $M$ may still have $s(R),s(r)$
as well as trivial factors.
In particular the four columns $\phi$ in Section~2 of Appendix~\ref{app:positive} give
\[
                 V_2/\operatorname{im}\phi\simeq M .
\]
Indeed the quotient has simple head $s(X)$, is killed by
$\pi$ and is supported on $\mathcal{L}$ by the calculation
of maps from the first $38$ projectives and the factorisation
of $\pi\,1_{V_2}$ there. The epimorphism
$V_2\to s(X)$ lifts to $M$ since $\operatorname{Ext}^1_\Lambda(V_2,\operatorname{rad} M)=0$.
Indeed $B_3$ has no summand $J_1,R,r$, so $\Hom_\Lambda(B_3,\operatorname{rad} M)=0$.
The lift is onto by Nakayama's lemma and kills
the four columns. On the quotient it splits by projectivity
of $M$. The complementary summand is zero
since the quotient has simple head.

\subsubsection*{The projections of $G_0$ on $73$ and $119$}
Continue with $a=1$ and $R_{119}=1$. The next step requires
\[
       E^4(\operatorname{pr}_{73,119}G_0)=0.                 \tag{a}
\]
For a constituent occurring once in each of two nonisomorphic
indecomposable projectives, the least valuations for maps supported on this
component and for projections of arbitrary maps differ by at most
$1$. Indeed opposite projected exponents sum to at least $1$
by radicality of the composites and the minimum for maps supported on the component plus the opposite
projected exponent is $2$ by trace duality.

The entry of $d_5$ from $R$ to $J$ on $119$ cannot be
realised on that component alone. Suppose it could. For
$j=\rho,119$ consider the ordinary projections $e_j$ on $V_5$.
It suffices to decide integrality after composing on the right
with $B_5\to V_5$ and on the left with $V_5\hookrightarrow B_4$
by surjectivity and saturation. For each $j$ the diagonal
entry from $R$ to $R$ has valuation $1$, since it is radical
and valuation at least $2$ would make $e_j$ integral and
split $V_5$. Both $\pi e_j$ are then integral on $V_5$,
and their reductions after these compositions are proportional and
nonzero. Indeed on $R$ each $\pi^2e_j$ reduces to a nonzero
element of the one-dimensional socle of $\End(\bar R)$,
since it pairs nontrivially with the identity under the pairing induced
by ordinary trace divided by $|G|$ and annihilates the radical, which has
positive valuation on each constituent of multiplicity $1$.
The entry in $J$
after multiplying by $\pi$ vanishes modulo $\pi$ by the
assumption that the map can be realised on this component alone. It follows that
$y=e_{119}-c e_\rho$ is integral for a unit $c$. Thus
$1-(1-y)(1+c^{-1}y)=e_{119}+e_\rho$ is an idempotent on
the indecomposable $V_5$, impossible as these two constituents give
$59$ on $11{\mathrm{A}}$ and $V_5$ gives $-77$. Indeed $V_0=[2,14]$ has value $77$, and each syzygy changes the sign at $11{\mathrm{A}}$.

Hence the map to $J$ attains the minimum valuation, and the
quotient of the projected lattice by the maps supported only
on this component has length $1$. By the signed sum for $119$,
$t'_5=t'_4=t'_{16}=1$. For the proof of (a) only, changing the $R$ projection of
$B_4$ by adding a composite $B_4\to J\to R$ makes the diagonal of $d_5$ zero at $119$, as
opposite projected exponents sum to $1$. Then $d_4$ on $J$
is zero at $119$. Choose weights $1$ on $G_0$ and $0$ on
$J$ at $119$, and normalise $R\to G_0$ to minimum $0$.
At $119$ composition with $G_0\to J$ and $J\to G_0$ bounds
the minimum from $R$ to $J$ between $0$ and $1$. Since the
$J$ entry of $d_4$ is $0$ on that component, $t'_4=1$ means that
$R\to G_0\to J$ attains the minimum to $J$. Thus this minimum
is $1$ and $R\to G_0$ in $d_4$ has exponent $0$.
This lattice of maps has a quotient of length $1$ at $119$. Otherwise its
minimum valuation can be realised on that component alone and
$e_{119}$ splits $V_4$ by the same criterion for integrality,
since $V_3$ misses $119$ and $V_4$ also contains $73$.

At $73$ applying $\Hom_\Lambda(P_1,-)$ in degrees $3$ to $6$ gives
maps $R\to G_0$ in $d_4$ and $Q\to R$ in $d_6$ attaining
the respective minima.
Indeed on $73$ the only contributions in degrees $3$ to $6$
are $G_0,R,R,Q$ in turn. The middle differential is zero
there and the two outside maps between the lines of maps
from $P_1$ are isomorphisms by exactness. Give $P_1,G_0$
weight $0$ and $Q$ weight $1$ and normalise $P_1\to R$
to have exponent $1$. The exponents from $R$ to $G_0$ and
from $Q$ to $R$ are then $0$ and $1$. Again the length of
the quotient from $R$ to
$G_0$ is $1$ since $e_{73}$ cannot split $V_4$.

Take dual bases on $r,R$ at both components. The projected exponents
from $r$ to $G_0$ are $1,0$ at $73,119$, by adjunction and
the lengths of the quotients. The corresponding least valuations for maps supported on the respective components are $2,1$.
The generator of the lattice of maps supported on $119$ from $r$ in $B_{14}$ to $G_0$ kills
$d_{15}$ after reduction. Indeed the only other possible
contribution besides the radical entry on $r$ comes from $J$.
The map $J\to r$ has valuation $1$ there by adjunction from
$d_5$. In each case the composite has valuation at least $2$,
$1$ beyond the minimum for maps supported on this component. This gives a map from
$\bar V_{14}$ extending by injectivity to
$\bar B_{13}\to\bar G_0$. On the corrected $r$ column
this uses only $Q$ since the $X^m$ entry is $0$.
Lift the reduced map from $Q$ to an integral map into
$G_0$ by projectivity. It does not attain the minimum on the pair
$73,168$. Otherwise its composite would attain the minimum at
$73$ since $r\to Q$ has valuation $0$ there by adjunction
from $d_6$. This is impossible since the original map is zero
on $73$. Modulo $\pi$ the maps attaining neither minimum on the pair form
a line, generated by a map supported only on $73$. Indeed
by the congruence on the pair, the reductions of the two
generators supported on separate components are proportional. Thus
the nonzero reductions of the maps supported on $73$ and on
$119$ from $r$ to $G_0$ span the same line.
Pairing with the adjoints of maps $R\to G_0$ using ordinary trace
divided by $|G|$ shows that the two functionals given by reduction at
the respective minimum valuations are proportional. Indeed
the minimum for maps supported on either component and the
opposite projected exponent sum to $2$, and both character degrees are units.

A cocycle in degree $4$ to $\operatorname{pr}_{73,119}G_0$
lifts on $B_4$ to $G_0$ by projectivity. It vanishes on $J$
by the chosen form of $d_5$, and on $R$
is a pair of integral multiples of the entries of $d_4$,
congruent modulo $\pi$. Each pair is attained by postcomposing
$d_4$ with an endomorphism of $G_0$, balancing on a further component by (1) of Appendix~\ref{app:last}. This proves (a).
Use the original coordinates in what follows.

\subsubsection*{A decomposition of $B_3$}
Write $\Delta=\{148,168\}$ and $\Sigma'=\{174,189\}$.
For a map $\gamma:G_0\to F_0$ attaining both minimum valuations the following holds
\[
                 \Hom(G_0,X)=\Hom(F_0,X)\gamma.               \tag{b}
\]
In fact every map $G_0\to X^m$ lifts through the presentation
of $T_0$ by $B_{14}$ since $\Hom(G_0,T_0)=0$. The corrected
$r$ column has zero $X^m$ projection
and the $X$ columns miss $\Delta$. Among the fixed columns of
$B_{14}$ only $F_0,P_{29},D$ can contribute. Every map
$G_0\to F_0$ is a multiple of $\gamma$ by an endomorphism
of $F_0$, using a further component in (1). The maps from $G_0$
to $P_{29},D$ are supported only on $148,168$ respectively.
They factor through $\gamma$ since the lengths of the
quotients for the two factors are $1,1$ and for the direct
maps $0$, giving no increase in the minimum valuation.
By the perfect trace pairing for projective lattices, (b) also says that every map
$X\to F_0$ supported on $\Delta$ factors through $\gamma$.
Indeed precomposition by $\gamma$ in (b) is surjective. Its
transpose under trace is postcomposition by $\gamma$ on
$\Hom(X,G_0)$, with saturated image spanning all the rational
maps supported on $\Delta$.

Choose coordinates
\[
 B_3=G_0+U+U',\qquad d_4 i(R)\subset G_0+U,\qquad
                      d_4(\ker p)\subset G_0+U'.              \tag{c}
\]
For each projection $q$ to an indecomposable summand other than $G_0$, extend
$q d_4 i p$ along $d_4$ to $q_0$. Indeed $q d_4 i$ misses
$\rho,119$ and so $q d_4 i p$ kills $d_5$. Now use relative
injectivity and choose from $q_0,q-q_0$ a basis modulo the
radical for each isomorphism class of summands. These projections give $U,U'$
respectively. On $93$ the summand $T$ belongs to $U$ by (7).
Since $d_4$ is injective on $\xi$ and $R$ misses that component,
$U'$ contains at least $u$ copies of $X$.

If $C_R=0$, then $U'$ can be chosen to contain all copies of $X$. In fact every
$f:R\to X$ may be changed through $D$ to vanish at $162$.
Let $A_S=\operatorname{pr}_{162}\Hom(S,D)$ for $S=X,R$.
For maps supported on $162$ into $I$ the corresponding lattices are
$A_X,\pi A_R$ respectively. Indeed these lattices lie between
$A_S$ and $\pi A_S$ by the computation preceding (8), and their quotients by $\pi A_S$
have dimensions $C_X=X_{162}$ and $C_R=0$ respectively.
Thus $f$ induces $A_X\to\pi A_R$, and all such matrices
are realised via $D$, by the reverse lattice $\pi A_X^\sharp$
computed before (8) in Appendix~\ref{app:last}, where $\sharp$ denotes ordinary linear dual.
This change alters the extension of $fp$ over $B_3$ only
by radical entries. Indeed the component to $D$ extends
since $D$ misses $\rho,119$, and any difference between
extensions factors through $d_3$ by relative injectivity.

Use a section $s:X\to B_3$ with $d_3s$ supported on
$\xi,158$ with exponent $1$ at $\xi$. Apply the argument
for $d_{14}$ to a rational hyperplane on $158$, which is
possible as $X_{158}\ge C_X>0$. The whole $X$ space on
$158$ in $B_2$ lies in $V_3$ since $V_2$ misses $158$.
Thus every reverse map into the intersection with that
hyperplane extends into $X$ with radical $X$ entry. As
before this gives a lift of $\pi$ times the inclusion on
$\xi$, and the lift splits since every entry of $d_3$ there
is divisible by $\pi$. The extension of $fp$ composed with
$s$ vanishes on
$162$ since $d_3s$ is zero there and $f$ was changed to
vanish there. Hence the composite is a nonunit. At $\xi$ the extension annihilates
$V_4$, hence is a rational multiple of $d_3$ there.
Evaluation on $s$ makes the scalar integral since the
composite has coefficient in $\pi\mathcal{O}$ at $\xi$. Thus
every entry on $X$ is radical and the projections $q-q_0$ may
all be used there.

If $C_R>0$, then $u=1$, since $c_5=0$ and the cochains
on $B_4$ via $p$ have zero differential by lifting to
$N_0$. Indeed $R$ is the only summand of $B_5$ admitting a nonzero map to $C$ and $B_6$
has no nonzero map to $C$. Hence the $u$ copies of $X$ in
$\ker p$ induce a surjection onto $\Hom(R,C)$ by
precomposition with $d_5$. This forces $u=1$ since
$u=2-m\le1$. Also precomposition with $d_4 i$ maps
$\Hom(U,C)$ onto $\Hom(R,C)$. For every cochain via $p$
lift to $N_0$, obtaining a cocycle since $pd_5$ misses $158$.
Now $E^4(N_0)=0$, so choose a cochain with this coboundary and
project to $C$. Therefore there is one $X$ in each of
$U,U'$. In this case the one-dimensional kernel of
$(d_3)_\xi$ equals $(d_4\ker p)_\xi$ and is the line in
$U'$. If $C_R=0$, all the copies are in $U'$. Thus in
either case exactly one of the two sums contributes $\xi$
to $B_2$.

Let $U_+$ be the one of $U,U'$ on which $d_3$ is
nonzero at $\xi$, and let $U_-$ be the other sum.
Choose the decompositions so that $d_3(G_0+U_-)$ lies
in $K=\ker\phi$, where
$\phi:T+Y+F_0+E\to V_2$ is the map of
Appendix~\ref{app:positive}.
In weights $0$ on $Q,F_0,J$ and $1$ on $G_0,D$ at $168$
take $T\to D$ with exponent $0$. On that component the entry
of $d_3|_{G_0}$ into $T$ has exponent $1$. To see this,
lift the $F_0$ column of $\phi$ into $B_2$, precompose with
$\gamma$ and cancel its entry to $V_2$ at $168$ by
$G_0\to Q\to T$ with a unit scaling. The composite through $Q$ has
exponent $1$. This is the minimum since $T,G_0$ share just
$168$ and $T\to D\to G_0$ has exponent $1$ in reverse, so
trace duality gives the lower bound. Likewise $F_0\to T$
has valuation at least $1$ by $T\to D\to F_0$ in reverse,
and $D\to T$ has valuation at least $1$ by radicality.
Thus after lifting the relation to $B_3$ only $G_0$ can
give the minimum valuation. Indeed a composite through $X$
factors through $F_0$ by (b), a composite through $T$ has a
radical endomorphism, and one through $D$ has valuation at
least $2$ since $G_0,D$ have only this common constituent.
If $F_0$ occurs in $B_2$, the lift of its column has a unit
component on $F_0$, since the column generates all maps
from $F_0$ into $V_2$ over $\End(F_0)$. The relation thus
also forces the $F_0$ entry of $d_3|_{G_0}$ to attain both
minima. Indeed the composite through $X$ uses a radical
endomorphism at $F_0$ by (b), and the other composites
either have a radical endomorphism or miss a constituent of the pair.

If $F_0$ is absent from $B_2$, adjoin the complex
$F_0\xrightarrow{1}F_0$ in degrees $3,2$. On the original
$B_3$ let $q=\gamma\operatorname{pr}_{G_0}$. Since $F_0$
misses $\rho,119$, the map $qd_4ip$ kills $d_5$ and extends
along $d_4$ to $q_0:B_3\to F_0$, as in (c).
At least one of $q_0,q-q_0$ attains both minima on $G_0$, since their sum
does so. Denote it by $a_0$. Replace the new
coordinate $z$ at degree $3$ by $z-a_0(y)$, where $y$ is
the old $B_3$ coordinate. If $a_0=q_0$ include the new
summand in $U$, since $q_0d_4$ kills $\ker p$. Otherwise
include it in $U'$, since $(q-q_0)d_4i=0$. Thus (c) still
holds and the component from $G_0$ to $F_0$ attains both minima.
Continue to denote this component by $\gamma$.

By (b) choose $a_1:F_0\to X$ such that
$q_X=\operatorname{pr}_X-a_1\operatorname{pr}_{F_0}$ on
$B_2$ satisfies $q_Xd_3|_{G_0}=0$. Define $w:B_3\to X$
by $q_Xd_3$ on $U_+$ and zero on $G_0+U_-$.
Then $wd_4=0$. Indeed on each of $i(R)$ and $\ker p$,
(c) gives either $wd_4=q_Xd_3d_4$ or $wd_4=0$.
By relative injectivity $w=\widetilde q d_3$ for a map
$\widetilde q:B_2\to X$. At $\xi$, $w=q_Xd_3$ and
$d_3$ is onto, so $\widetilde q$ is the identity there.
Its restriction to $X$ is a unit. Replace the $X$ projection
by $\widetilde q$ and leave the other projections unchanged.

The $T$ column still attains the minimum at $93$ since $X$
misses that component. As in (7) it also attains the minimum at
$168$ into $D$. Cancellation against the component of $d_3$
from $G_0$ to $T$ now forces the $F_0$ column into $V_2$
to attain the minimum valuation at $168$. An added $F_0$ at degree $3$
must belong to $U_+$. Otherwise its image under $d_3$ has
zero $X$ component and only its identity component into
$F_0$, contradicting the valuation just obtained.
If $E$ was absent, adjoin $E\xrightarrow{1}E$ to the
sum $U_+$ and add a lift of the $E$ column of $\phi$ to its inclusion
at degree $2$. This does not change the image of $G_0+U_-$
in the old terms. For each of $Y,E,F_0$ already in the cover,
the column must generate the corresponding space of maps
over the endomorphism ring of its source, by minimality and
the generation in Section~2 of
Appendix~\ref{app:positive}. Use the present $T$ column for $\phi$.
After automorphisms of the other three summands the four
columns are those of $\phi$. All additional
summands at degree
$3$ belong to $U_+$. Keep the notation $B_2,B_3,d_3$ for
the enlarged terms and differential.

\subsubsection*{Proof that $C_R=0$}
Suppose that $C_R>0$. Then $U=U_+$ and $U'=U_-$ each
contain one copy of $X$.
$d_3(G_0+U')\subseteq K$. Off the constituents of $G_0$
the images from $U,U'$ are rationally disjoint. Indeed,
a relation between them lifts rationally through $d_4$,
and (c) separates it into two relations there. Moreover,
for a vector of $K$ the projection of a lift to $U$ still
maps into $K$ since only $U$ contributes to the $X$
coordinate. Subtracting $V_2$ from $T+Y+F_0+E$ gives
\[
 K=[\tau,148,158,162,168,169,174,183,189,192,194].
\]
Each line of $K$ off the constituents of $G_0$ therefore
belongs to one sum. All these lines except
$\tau$ belong to the same sum. Indeed any map into $K$
from a projective lifts to $B_3$, and projecting to either
sum and applying $d_3$ still gives a map into $K$. For the generators
from $D,A,P_{29},H,P_{28},P_9$ in turn
the projected coefficients agree modulo $\pi$ on
\[
  \{162,189\},\ \{174,183,189\},\ \{169,174\},\
  \{158,183,194\},\ \{169,192\},\ \{192,194\}
\]
respectively, by the six calculations in Section~3 of
Appendix~\ref{app:positive}. Indeed on each line the projected
coefficient relative to the generator is either $0$ or $1$.
Since these sets form a connected family, the choices coincide
throughout. If these lines belonged to $U$, then
the $X$ column in $U'$ would be supported only on
$\Delta$ and its $F_0$ component would factor through
$\gamma$ by (b). This projection is injective on those
lines of $K$, so the column would factor through $G_0$.
Its image in the head of the third syzygy would be zero,
whereas this copy of $X$ belongs to the minimal cover, since
all added summands are in $U$. Thus the lines belong to $U'$.

Write $\alpha:B_2\to V_2$, $q:B_2\to X$ for the current
projection and $h:F_0\to A$ for the $A$ entry of $\alpha$.
One may take the $Y,E$ components of $d_3|_U$ to be zero.
Indeed the image of $U$ projects onto $X$ over the fraction field, since
$\operatorname{coker}\phi$ is finite and $qd_3$ vanishes on $G_0+U'$.
The kernel of this projection lies in $K$, hence is supported
on $\{\tau\}\cup\Delta$ by the preceding argument. For $S=Y,E$ take the $S$ component
of the rational inverse outside $\{\tau\}\cup\Delta$, which is defined on every
constituent of $S$. This map $X\to S$ is integral. For any
integral $f:S\to X$, the composite $\alpha_X f$ factors
through $\alpha_S$ by the choice of generators of $\Hom(S,V_2)$ over $\End(S)$. Thus $f$
lifts to $\ker\alpha$ by taking the negative of this
factorisation in the $S$ component, then to $B_3$. Projecting the
lift to $U$ proves that the rational map composed with
$f$ is integral as an endomorphism of $S$. Its trace is
thus divisible by $|G|$, proving integrality of $X\to S$ by
duality under the same trace pairing. Add these two maps to the inclusion
of $X$ in $B_2$. The $A$ component
$x_A$ of $\alpha_X$ is now supported on $\Sigma'$ since
$\alpha d_3|_U=0$, the $T$ component misses $A$ and the
$F_0$ component misses $183$. The map $q d_3|_U$ is onto
rationally at $183$, and $\operatorname{im}\alpha$ misses $181$. The same
relation shows $x_A q d_3 U\subset hF_0$. Thus
\[
             M=X/q d_3 U\longrightarrow
                       \Theta=A[\Sigma']/hF_0 .
\]
The source is obtained by dividing
$B_2$ by $T+Y+F_0+E$ and $\operatorname{im}d_3$.

This map is nonzero. Choose the $T$ inclusion in
$U$ so that its column $b:T\to T+F_0$ has support
$\tau,168$ and its $T$ entry has valuation $1$ on both.
Lift the generator from $T$ into $K$ to $B_3$
and project to $U$. This is a section at $T$ by the
multiplicity $1$ at $\tau$. Its $X$ projection is zero since
the original generator lies in $K$ and only $U$ contributes
to $X$. The $Y,E$ entries are $0$ by construction. Thus
cancellation with $F_0$ leaves only $\tau,168$ on $T$. The
valuation at $\tau$ is $1$ by the chosen generator, and the
trace on $T$ gives the same valuation at $168$.
Let $b_0$ be the $F_0$ entry and $c=d_3|_{G_0}$.
There do not exist $f:R\to T$, $s:R\to G_0$ with $f$
attaining the minimum at $93$ and
\[
                        b_0 f+\gamma s=0 .
\]
Otherwise $bf+cs=0$ by the support and injective projection
to $F_0$ on $\Delta$. Lift the pair through $d_4$.
The lift is a section of $R$. Indeed only $R$ contributes
$93$ in $B_4$ and $f$ attains the minimum there, forcing
a unit on $R$. On $162$ the image of this
section under $d_4$ has rank at most $1$. But $d_4$ is injective
there on the image of the section, since the section followed
by $p$ is an automorphism and $pd_5$ misses $162$. This contradicts $R_{162}\ge1+C_R$.

On $\Hom(R,T)$ divide the coefficient at $93$ by a generator
of the projected ideal and reduce modulo $\pi$. Represent
the resulting functional by a rational
map $a_0:T\to R$ on that component alone under trace divided by
$|G|$ modulo $\mathcal{O}$, viewing $k$ as
$\pi^{-1}\mathcal{O}/\mathcal{O}$. The nonexistence of such a pair $(f,s)$
says exactly that this functional kills the kernel of
$(f,s)\mapsto b_0 f+\gamma s$. Represent the negative of the
induced functional on the image by a rational $y:F_0\to R$
supported on $\Delta$. For this, lift the values on a lattice
basis to the fraction field and extend linearly, using the
nondegenerate rational trace pairing. The perfect trace pairing between maps of projective lattices
gives integral maps
\[
                   a_0+y b_0,\qquad d=y\gamma .
\]
Write $U=T+U_0$ and let $f,s,l$ be the entries of
$d_4i$ into $T,G_0,U_0$. The entry $f$ attains the minimum at $93$ by (7).
Then $l d=u_0\gamma$ with $u_0:F_0\to U_0$ integral.
On $X$ this follows from (b). Among the first $38$ projectives occurring in
$U_0$ only $F_0,P_{29},D$ can meet $\Delta$, so the same
factorisations as in the proof of (b) apply. Set
$P=\operatorname{pr}_{F_0}d_3u_0$
and $\beta=q d_3u_0$. $\beta\gamma=q d_3 l d=0$
since $q b=q c=0$ and $d_3d_4i=0$. Thus $\beta$
is supported on $\Sigma'$. The $F_0$ component of the same
relation gives $P\gamma=-(b_0 f+\gamma s)y\gamma$, hence
$P=-b_0 f y-\gamma s y$ on $\Delta$. Taking ordinary traces
with the character degrees as weights gives
\[
              \operatorname{Tr}_{\Delta} P
                     \equiv\operatorname{Tr}(fa_0)
                                    \pmod{\pi^2},
\]
since $s y\gamma$ and $f(a_0+y b_0)$ are integral
endomorphisms of projectives. The right side has valuation
$1$ by the choice of the functional and $f$. Since the total
trace of $P$ is divisible by $\pi^2$, its trace on $\Sigma'$
has valuation $1$ as well. On those components $hP=-x_A\beta$ by
$\alpha d_3u_0=0$. If $x_A$ lifted through
$h$, the lift composed with $\beta$ would give an integral
endomorphism supported on $\Sigma'$ with trace of valuation
$1$. This proves nonvanishing.

Since $M$ is a quotient of $V_{13}$ and $B_{12}$ misses
$\Sigma'$, it follows that $E^{13}(\Theta)\ne0$. Indeed any map
$B_{12}\to\Theta$ lifts to $A[\Sigma']$ and hence is zero.
Duality into the fraction field modulo $\mathcal{O}$ reverses
degrees at $19$. Dualising the injection
$\operatorname{pr}_{\Sigma'}F_0\xrightarrow{h}A[\Sigma']$
gives $\operatorname{pr}_{\Sigma'}A\to F_0[\Sigma']$ with
cokernel dual to $\Theta$, so
$E^6(F_0[\Sigma']/h^\vee A)\ne0$.
But $E^7(\operatorname{pr}_{\Sigma'} A)=E^8(A[181,183])=0$
as $B_8$ misses both constituents. Thus
$E^5(\operatorname{pr}_{\Delta} F_0)=E^6(F_0[\Sigma'])\ne0$.
For $\delta:F_0\to G_0$ attaining both minima write
$N_G=G_0[\Delta]/\delta F_0$. Since $\delta$ induces an isomorphism
from $\operatorname{pr}_{\Delta}F_0$ onto its image, and (a) gives
$E^5(G_0[\Delta])=0$ by the projectivity of $G_0$, the
cohomology sequence of this quotient yields
\[
                              E^4(N_G)\ne0.
\]

$\Hom(P,N_G)=0$ for each $P$ among the first $38$ projectives. Indeed
$P_{29},D$ have lengths $1,0$ into $F_0,G_0$, and $Q,J$
have lengths $0,1$, so every map supported on a single coordinate is attained
through $\delta$. For $G_0,F_0$ use the balanced composite
and generation by the pair. This exhausts the fixed
sources. Also every cochain in degree $4$ via $p$
is a coboundary. Lift it to $G_0[\Delta]$ and extend along
$d_4$ into $G_0$, possible since $pd_5$ misses $\Delta$.
The extension still takes values in the intersection since
$V_4$ contains the whole $73,119$ spaces of $B_3$.

Take the projection $\lambda:B_4\to X$ from $\ker p$
using $B_4=i(R)+\ker p$. A nonzero class is therefore
represented by $f_0\lambda$ with $0\ne f_0:X\to N_G$.
Indeed $u=1$ and the component via $p$ is a coboundary.
Thus $f_0 t_0=0$ where $t_0=\lambda d_5|_R$.
Let $\theta:X\to M$ denote the quotient. Then
$f_0=\psi\theta$ for some $\psi:M\to N_G$.
Indeed the relations $q d_3 U$ are generated by the fixed
sources and one $X$ relation supported on $\xi,158$.
The chosen $T$ generator has zero projection. For $X$ use
the section constructed with the hyperplane on $158$. This
construction used only $a=1$ and $X_{158}>0$. The projection of
this map to $U$ is still a section by the coefficient at $\xi$,
and its $q d_3$ component is unchanged. Since $f_0$
lifts to $G_0[\Delta]$ it kills this relation as well.

Write $q_3:B_3\to X$ for projection to this summand of $U$
and $l_X=q_3d_4i$. Precomposition with each of $l_X,t_0$
maps $\Hom(X,C)$ onto $\Hom(R,C)$ by the two surjections
used in placing $X$ in (c). Since $M$ splits off $C$
by projectivity in the subcategory supported on $\mathcal{L}$, the same holds with $M$ as target.
As $\dim\Hom(X,M)=1$, the two maps $\theta t_0,\theta l_X$
are proportional with nonzero ratio or both zero. Thus
$f_0 l_X=\psi\theta l_X=0$ since $f_0 t_0=0$.
Lift $f_0$ to $f:X\to G_0[\Delta]$, and write
$f l_X=\delta z_0$ with $z_0:R\to F_0$. Extend $z_0p$
along $d_4$ to $z_1:B_3\to F_0$. Then
$q_3d_4=l_Xp$ by (c), whence $(f q_3-\delta z_1)d_4=0$.
This difference therefore extends
along $d_3$ to $B_2\to G_0$. Restrict to the chosen $X$
summand of $U$. The $X$ term vanishes since $\xi,158$ are absent from $G_0$, the
$Y,E$ terms miss $G_0$, and the other two terms factor
through $\delta$. For $T$ this last fact follows by
precomposing the composite $T\to D\to F_0\to G_0$ with
$J\to T$ from Section~2 of Appendix~\ref{app:positive}. At $168$ the successive exponents from
$J$ to $D$, from $D$ to $F_0$ and from $F_0$ to $G_0$ are
$0,1,0$. Thus the composite attains the minimum for maps
$J\to G_0$ supported only on $168$. Every map $T\to G_0$
is supported there. Precomposition with $J\to T$ is
injective and the preceding composite generates the entire
intersection at $168$ in $\Hom(J,G_0)$. Thus the map
through $D,F_0$ already generates $\Hom(T,G_0)$. It follows that $f$ factors
through $\delta$, contradicting $f_0\ne0$.

\subsubsection*{The character of $R$}
Now $C_R=0$ and $U$ in (c) has no $X$. It maps to $K$.
By the fixed generators in Section~3 of
Appendix~\ref{app:positive} it consists of $T$ and a
subset of $D,A,P_{29},H,P_{28},P_9$. Indeed $U=U_-$
has no added summands, so each column contributes to the
head of $\operatorname{im}d_3$. Every such column factors through the
eight generators of maps to $K$ from these projectives,
which in turn lift to $B_3$. Reducing in the head thus
bounds each multiplicity by $1$ and requires a unit on the
corresponding generator. For the six fixed sources the
coefficients at the indicated constituents are therefore nonzero by
the congruences in Section~3. For $P_{29}$ the additional
correction on $148$ does not change the leading coefficient.
Off $\rho,73,119,148,168$ the kernel on $U$ has precisely
the multiplicities of $R$ by (c). In particular
$R_{162}=1$ by (7), since only $T,D$ meet it and $D$
maps onto the line if present.

Let $d,b,e,v',w,o\in\{0,1\}$ indicate which of these six summands occur, in the given order.
The remaining entries besides the five units at
$\rho,73,93,119,162$ are
\[
\begin{array}{c|rrrrrr}
j&159&169&172&173&174&175\\\hline
R_j&w&ew&o&v'&be&1+d\\
j&181&183&187&189&192&194\\\hline
R_j&b&bv'&o&bd&wo&v'o
\end{array}
\quad
 0\le R_{148}\le1+e,\qquad 1\le R_{168}\le2+d .
\]
The last two bounds follow from $G_0+U$ in (c). Here the
single value on $11{\mathrm{A}}$ suffices. The sum of the seven
characters on $\rho,73,93,119,162,168,175$ vanishes there.
Writing $l=R_{148}$ and $z=R_{168}-1$, the vanishing of the
projective character on this class gives
\[
\begin{aligned}
 0={}&120l-90z-8w+54ew+70o-30v'-174be+16d\\
    &{}-160b+190bv'+144bd-46wo-24v'o .
\end{aligned}
\]
For each of the $64$ choices of the six indicators let $h$
be the constant term in $l,z$. It must be a multiple of
$30$. Solving $4l-3z=-h/30$
with $0\le l\le 1+e$, $0\le z\le1+d$ gives $w=o=0$
and the following possibilities for $(d,b,e,v',l,z)$,
where $*$ denotes either $0$ or $1$,
\[
 (0,0,*,0,0,0),\quad(0,0,*,1,1,1),\quad
 (0,1,0,1,0,0),\quad(1,1,0,0,0,0).
\]
Thus $R$ is $[\rho,73,93,119,162,168,175]$ with one of
\[
             0,\quad[148,168,173],\quad[173,181,183],
                                      \quad[175,181,189]
\]
added. Suppose that $[148,168,173]$ occurs. Both $R$ and
$r$ meet $P_{19}$ and $H$ only at $173$, with multiplicity
$1$. Consequently every map from either of them to $P_{19}$
factors through the summand $H$ of $C_1$. Indeed it maps
into $L_1$ since $L_0$ misses $173$, and lifts to $C_1$,
where only $H$ contributes at
$173$. By duality every map from $P_{19}$ to $R$ factors
through $H$ as well.

By the perfect trace pairing the composite of generators of
the two spaces of maps between $R$ and $P_{19}$ has
valuation $2$ at $173$. Here $\chi_{173}(1)$ is prime to
$11$. But in the factorisation
\[
           R\longrightarrow H\longrightarrow P_{19}
            \longrightarrow H\longrightarrow R
\]
the two outside maps already give valuation at least $2$,
by the same pairing for $R,H$. The endomorphism of $H$
through $P_{19}$ belongs to the radical and contributes at
least $1$ more. This is impossible. The remaining possibilities
all have $R_{148}=0$ and $R_{168}=1$.

Lift the relation on $T$ supported on $\tau,168$ to
$\tilde b:T\to B_3$. Its $T$ component is a unit by the
coefficient at $\tau$. Choose $f:R\to T$ and $s:R\to G_0$
attaining the minima at $93$ and $73$, respectively.
Then $d_3\tilde b f$ and $d_3|_{G_0}s$ have image in the same
line at $168$ and vanish elsewhere. To compare their coefficients
precompose both with the component $Q\to R$ of $d_6$, which
attains the minima at $73,93$. By the two congruences used
in (7), the minimum at $93$ into $I$ forces the minimum
at $162$ into $I$ and then, by cancellation, both minima
into $D$ on $162,168$. The composite to $G_0$ attains
the minimum at $73$ by the calculation preceding (b),
hence also at $168$ by the congruence for $Q,G_0$. At
$168$ the resulting maps from $Q$ to $T$ and to $G_0$ have
exponent $0$ in the weights used after (c). Both further
steps into the $T$ coordinate of $B_2$ have exponent $1$.

Multiplying $s$ by a unit therefore makes it possible to lift the sum
$\tilde b f+\iota_{G_0}s$ through $d_4$ to $l:R\to B_4$.
The endomorphism $pl$ is a unit by its coefficient at $93$.
Both nonzero additions still under consideration contain $181$.
But $d_4l$ is zero there, so the image of $l$ at $181$ lies
in the image of $d_5$. Since $pd_5$ is supported on $\rho,119$,
this contradicts invertibility of $pl$ and proves
Proposition~\ref{minp:positive}.

\subsubsection*{The case $a=0$, $m>0$ and $R_{119}=0$}
Here $m=1$, $u=0$. By Proposition~\ref{minp:positive} it follows that
$\epsilon\ne1$. Since $j_5+\epsilon=1$ and $j_3=0$,
$\epsilon=0$, $j_5=1$, $j_4=2$ and $B_{14}$ contains $J$ once.
Both $F_0,E$ are necessary in $B_2$. Only these two of the
four columns meet $174$ and each has a component to $A$
attaining the minimum there. A map through the other has
valuation at least $1$ higher, since the lengths for the
two factors and the direct maps are $0,1,1$. As $T,Y$ are
already forced by $93,112$ and $a=0$, the four columns form
the cover and $V_3=K$ without enlargement.
The eight columns in Section~3 of Appendix~\ref{app:positive}
give an epimorphism $F_3\to K$ and $[B_4:H]=0$ by the same
argument as for $a=0$, $R_{119}=1$. Write $K_4$ for the kernel
of this epimorphism, stably isomorphic to $V_4$.

By $(**)$ and Appendix~\ref{app:cyclicp} the only possible
cohomology of $C$ is in degrees $13$ and $14$, with
\[
  c_{13}=c_{14}=r_{14}=C_X-C_r,\qquad C_R=C_x .
\]
Indeed $c_2=c_3=0$ since the cochain spaces vanish. Thus
$r_3=c_4=0$. The bound $[B_3:H]\le1$ from $F_3$ gives
$c_{15}=0$ by $(**)$. Now $c_{13}=c_{14}$ by the Euler
sum and $(*)$, and $c_{14}=r_{14}$ by $[B_4:H]=0$. In
the second block the four nonzero images of possible simple
factors of $C$ in the stable category are
$A_5,A_6,A_{14},A_{15}$ for $R,x,X,r$, respectively.
Only the pairs $(A_5,A_6),(A_{14},A_{15})$ can cancel by
the extension calculation in Appendix~\ref{app:cyclicp}.
Thus $C_R-C_x=c_4-c_6=0$ and $C_X-C_r=c_{13}-c_{15}=c_{13}$.
This calculation does not use the value of $R_{119}$.

Keep the extra column of $B_{13}$ supported only on $158$.
Take the section at $X$ in $B_{14}$ with image under
$d_{14}$ supported on $\xi,162$, as in the construction of $l$. In degree
$14$ every class on $C$ comes from $N_0$, and both
its representatives from $N_0$ and all boundaries vanish
on this section by support. Extend a map $X\to C$ by zero
on a complement. If its composite with $d_{15}$ vanishes,
the extension is a cocycle and hence vanishes on the section.
Since only $r$ contributes in degree $15$, precomposition
with the $r\to X$ entry of $d_{15}$ therefore embeds
$\Hom(X,C)$ in $\Hom(r,C)$.
Consequently $C_X=C_r$ and $c_{13}=c_{14}=0$.
In particular $R_{162}=1+X_{162}$ and $R_{158}>0$ by (8).
Now let $g:r\to X$ be the entry of $d_{14}$ from $r$ in
$B_{14}$ to $X$ in $B_{13}$.
Precomposition gives two isomorphisms,
\[
 \Hom(X,C)\xrightarrow{g^*}\Hom(r,C),\qquad
 \Hom(R,C)\xrightarrow{(g^\vee)^*}\Hom(x,C).
                                                               \tag{d}
\]
Indeed there are no cochains in degree $12$, so $c_{13}=0$
gives injectivity of the differential from degree $13$. Its
component on the chosen $X$ section is zero by support,
leaving only $g^*$. There are no cochains in degree $7$, so $c_6=0$ gives surjectivity from
degree $5$. The component through $x$ in $B_5$ is zero by
the adjoint section, since its composite with $d_6$ misses
$158$ and the cochains lift to $N_0$. Only $(g^\vee)^*$
remains. Equality of dimensions gives both isomorphisms.

\subsubsection*{The multiplicity of $X$ in $C_{13}$}
Write $\partial$ for the differentials of $C_i=P(L_i)$,
$L_i=\Omega^i[3,18]$, and $b=[C_2:X], n=[C_{13}:X]$.
Use the syzygies $A_i$ of the leaf numbered $8$ in block $4$.
Here $s(X)$ has the image computed from $\chi_2\chi_\xi$,
since $R,r$ miss $\xi$ and trivial factors have zero image.
Each nonprojective summand $A_j$ contributes one copy of
$X$ in degrees $j-1,j$ of $C_\bullet$. The terms $C_1,C_{18}$
omit $X$, excluding $A_2,A_{18}$, so $b\le1$ by the single
$133$ at position $3$ or $17$. Likewise $C_7,C_{12}$ omit
$X$ by (4) and duality. Thus $140$ pairs with $145$ in a
projective summand, leaving at most one $A_{14}$ and $n\le1$.

For $i=5,16,15,3$ suppose that $C_i$ contains $X$ and
$C_{i+1}$ misses $\xi$. Let $a:X\to C_i$ be the inclusion
of one copy and $q:B_{13}\to X$ the projection. Write
$\theta_i:V_{14}\to L_i$ for the rational map equal to
$\partial_i a q|_{V_{14}}$ at $\xi$ and zero elsewhere.
The claim is that $\theta_i$ factors through a projective lattice.

Every map $L_i\to V_{14}$ factors through projectives.
For odd $i$ shift to the two trivial source lattices and use
the vanishing of integral Tate cohomology in odd degrees
for permutation lattices on the cyclic vertex. Indeed they
restrict there to direct sums of copies of the regular and trivial lattices, both with zero
odd integral Tate cohomology. For $i=16$ shifting gives
$L_0\to V_{-2}$ and dualising gives $V_2\to L_0$. The space of
morphisms in the stable category vanishes by the calculation with the Mathieu Cartan matrix in Appendix~\ref{app:last}. Thus the reverse map has the form
$d_{14}h|_{L_i}$ with $h:C_{i-1}\to B_{14}$.
By cyclic invariance of trace it suffices to evaluate
$q d_{14}h\partial_i a$ on the $\xi$ line of $X$. Only
copies of $X$ contribute at $\xi$ in $B_{14}$. Both
$d_{14}$ and $h\partial_i$ are radical, so every summand
is divisible by $\pi^2$. The trace pairing is therefore
integral, proving the factorisation as at degree $16$.

Extend the first map of this factorisation over $B_{13}$
and lift the second through $C_i$. This gives
$j:B_{13}\to C_i$ with $\partial_i j|_{V_{14}}=\theta_i$.
Since $V_{14}$ contains the whole space at $\xi$ and
$\partial_i$ is injective there, the component of $j$
between the two copies of $X$ has coefficient $1$ at
$\xi$, and hence is a unit.

Let $l=d_{14}|_r$. As $r$ misses $\xi$, $jl$ lifts
through $C_{i+1}$. For the projection to the chosen
$X$ this gives a map $g':r\to X$ factoring through
$C_{i+1}$. Both isomorphisms in (d) still hold for $g'$,
since $j$ acts on the chosen copy of $X$ by a unit and all
other terms factor through $Q,B,Y,W,N,J'$. These projectives are
self-dual and have no maps to $C$.

For $i=5,16$ the part of $C_{i+1}$ indexed by $\mathcal{L}$
is respectively $nx,bx$ by duality and the absence of $x$
from $C_{13},C_2$. In particular $C_{i+1}$ misses $\xi$.
The first isomorphism therefore gives $C_X\le C_x$.
By the second $C_x\le C_X-1$, since
maps $R\to C$ have zero composite to a fixed simple quotient
$s(X)$ of $C$. Thus the induced maps from the intervening
copy of $X$ lie in the kernel of the surjection
$\Hom(X,C)\to\Hom(X,s(X))$, of codimension $1$. There is
at most one such $X$ and the other terms give zero. This
contradiction
excludes $X$ in $C_5,C_{16}$.

Suppose $n=1$. The claim is that $\Hom(x,T_0)=0$.
First $\Hom(\bar L_{13},T_0^\vee)=0$. Indeed a map gives
a $G$-invariant bilinear form on $\bar V_{13},\bar L_{13}$
vanishing on the fixed columns on the first side. Every
invariant form on these two reductions lifts. The morphisms in the stable category
from $\bar V_{13}$ to $\bar L_{13}^\vee$ are zero,
since shifting gives degree $26\equiv6\bmod 20$ from
$\bar V_0$ to $\bar L_0$, outside $0,9,10,19$. Maps through
projectives lift by projectivity and relative injectivity.
The lattice $\Hom(V_{13},L_{13}^\vee)$ is saturated, and by (6) its rank
is $7$, one for each common constituent $68,78,93,112,131,158,162$.

Restrict each form along the columns on $Q,B,Y,W$ on both
sides. On the $L_{13}$ side use the map $W\to P_7$ on
$131,158$ even if $W$ is absent from the cover, as in the
proof of $R_{73}=1$. Self-duality of the sources
gives four endomorphisms after reduction. The three
forms induced
by the common summands $P_{11},I,P_7$ give independent
restrictions of valuation $1$ at $(Q,68),(Q,162),(Y,158)$,
respectively. Indeed at each specified entry just the indicated
common summand contributes, by a pair of opposite maps of
total exponent $1$. All restrictions on $Q$ miss $73$ and
all on $Y$ miss $183$. Thus by (1) none of these three
entries can be removed by adding $\pi$ times an integral
endomorphism vanishing on the unused component.
Four further forms come from the radical diagonal of
a shared summand on $68,78,112,131$ separately, with
coefficient $\pi$, balancing at a component outside the
common support, namely $62,62,77,76$ respectively.
Each restriction is supported on one component with valuation $2$
on $Q,B,Y,W$, respectively, and is zero on the other three
summands. These are nonzero socle elements by the trace pairing divided by $|G|$
and are independent. Their entries have valuation at least $2$,
so the preceding three restrictions remain independent modulo
their span. Thus restriction detects all seven dimensions and
the form obtained from $T_0$ is zero.

It follows that $\mathrm{H}^{13}\Hom(C_\bullet,T_0^\vee)=0$. By
finite duality, reversing degrees at $19$, this gives
$\mathrm{H}^6\Hom(C_\bullet,T_0)=0$.
Since $C_7$ has no summand indexed by $\mathcal{L}$, and $C_5$ has no $X$,
the cochains on the single $x$ in $C_6$ can be boundaries
only through radical endomorphisms of $x$. Indeed the only
other possible summands indexed by $\mathcal{L}$ in $C_5$
are $T,t$, neither of which maps to $T_0$. Hence
$\Hom(x,T_0)=0$ by Nakayama's lemma.

The projection of $\chi_2\chi_\xi$ to block $4$ is
$[133,155^4,157^4,145^2,140]$. The walk follows the path
\[
                 8,64,97,133,155,157,145,140,65,37,15
\]
and then follows it in reverse.
Only positions $3,4,14,15$ can now occur nonprojectively.
Indeed $C_7,C_{12}$ exclude $140$. The absence of $x$
from $C_{13},C_2$ excludes $X$ from $C_6,C_{17}$ by
duality. Together with the exclusion of $X$ from $C_5,C_{16}$
this leaves precisely the indicated possible positions.
Write the remaining positions as $A_3^b+A_4^u+
A_{14}+A_{15}^w$ using $u$ locally for this walk.
The copy of $140$ pairs with $145$, and the $1-b$
remaining $133$ pairs with $155$. The remaining multiplicities
at $155,157$ must be equal, so $4-u-(1-b)=4-w$. Hence
$w=u+1-b$. If $w>0$ take $i=15$. Otherwise $u=0,b=1$ and
take $i=3$. Then $C_i$ contains $X$ and $C_{i+1}$ misses
$\xi$. The only possible summands of $C_{i+1}$ admitting
nonzero maps into $C$ are copies of $x$, absent also in the
second case by duality with $C_{15}$.

Use again the factorisation of $g'$ through $C_{i+1}$. For a nonzero
$f:X\to C$ write $D_f=fX$. The quotient $D_f/fg(r)$ is a
quotient of $T_0$. Indeed project the relations from $B_{14}$
onto $X$ in $B_{13}$. The fixed terms are killed by $f$
since their sources have no maps to $C$, and the $X$ section
is killed since it misses $158$ and $f$ lifts to $N_0$.
Only the $r$ column remains. In particular
$\Hom(x,D_f/fg(r))=0$. But $fg'$ and $fg$ have the
same image if the $X$ coefficient acts by a scalar on
$f$. One may ensure this by taking $f$ in the nonzero
socle of $\Hom(X,C)$ over the local ring $\End(X)$.
Their images then coincide and are nonzero by (d).
By the factorisation through $C_{i+1}$ this image lies in
the sum of the images of maps $x\to D_f$. All such maps
land in $fg(r)$ since $D_f/fg(r)$ is a quotient of $T_0$
and $x$ is projective. This would generate $fg(r)$ by images
of $x$, impossible since the nonzero quotient $fg(r)$ of $r$
has simple head $s(r)$ and $\Hom(x,s(r))=0$. This
proves $n=0$. In particular $C_{13}=Q+B+Y+W$ since
$W$ is then forced at $131$.

\subsubsection*{A map attaining both minimum valuations in the resolution of $[6,10]$}
Use the resolution of $D_{91}^+$ with $O_i=\Omega^i[6,10]$,
$P'_i$ and differentials $e_i$. Then
\[
 P'_3=G_0+D,\qquad P'_4=J+F_0+H_1,\qquad
              H_1=P_{27}=[175,181,189].
\]
These are the $91^+$ terms in (2) of Appendix~\ref{app:last}.
The maps are as follows. Ordinary subtraction gives
$O_3=[73,162,168]\subset Q$. The maps from $G_0,D$ to $Q$
on $73,168$ and $162,168$ attain the two minima in each
case. Indeed the pairs land in $O_3$ by support, generate
$\Hom(G_0,O_3)$ and $\Hom(D,O_3)$, respectively, by (1), and are required at
$73,162$.

Now take the pairs from $J$ into $G_0,D$ on $119,168$ and
$168,175$, and from $F_0$ into $G_0,D$ on $148,168$ and
$168,189$. For either source the two composites into $Q$
meet on $168$ with the same valuation, since the lengths
for each path and the direct maps are $1,1,0$. Cancel
by a unit scaling. The pair from $H_1$ to $D$ on $175,189$
already lies in the kernel. These maps can be chosen as
the columns of $e_4$. Indeed the first two have unit lifts
at $J,F_0$ by the unique contributions to $119,148$.
The last generates all maps from $H_1$ into $O_4$ over
$\End(H_1)$, since $H_1$ misses $G_0$ and $181$ is unused.
As $H_1$ occurs in the cover its lift also has a unit
component. Thus $\eta=\operatorname{pr}_D e_4$ attains
both minima on each of the three summands.

On $119$ use weights $1$ on $G_0$, $0$ on $J$, so
$e_{16}=e_4^\vee$ has exponent $1$. Every map
$V_5\to O_{16}$ factors through
a projective lattice, since shifting both syzygies gives the
odd degree $5-16$ between trivial source lattices. On the $119$ line, with
coordinates from $B_5$ on the source and $P'_{15}$
on the target, each such map has exponent at least $2$.
Indeed it extends and lifts through
$d_5$, then $B_4\to P'_{16}$, then $e_{16}$.
The first step is radical between copies of $J$ there,
and the middle step from $J$ to $G_0$ has minimum $0$.
Thus the rational map $O_{16}\to V_5$ equal to $1$ at $119$
in these coordinates and $0$ elsewhere pairs integrally
with every reverse map under trace divided by $|G|$. As
before it factors through a projective lattice. Extending
and lifting gives $P'_{15}\to B_5$ with unit component at
$J$ since just $J$ occurs on $119$ on each side. Taking
adjoints gives $b_0:B_{14}\to P'_4$ with unit component
at $J$ and $e_4 b_0d_{15}$ supported only on $119$. Hence there
is $v:B_{13}\to D$ with
\[
                       v d_{14}=\eta b_0 .
\]
Indeed $\eta b_0$ kills $d_{15}$ and $D$ is relatively
injective. The map $v_X=v|_X$ vanishes at $162$ since
this part of $X$ lies in $V_{14}$ and $P'_4$ misses $162$. Moreover with
$q=\operatorname{pr}_X d_{14}|_J$ the map $v_X q$ attains both
minimum valuations on $168,175$. Indeed the unit on $J$ gives a map
attaining both minima in $\eta b_0|_J$. Every other composite
through $F_0,H_1$ on the right or $Q,B$ on the left misses
one of the two constituents. Its nonzero entry has valuation at least
$1$ above the projected minimum since the quotient for
$J\to D$ has length $1$. The remaining fixed summands on
the left miss both constituents.

For no map $X\to V_2$ does the $D$ component
attain both minima after precomposition by $q$. Such a map lifts
through $B_2=T+Y+F_0+E$, where only the composite through $T$ can
contribute $175$. Write $l_T:T\to D$ for that component and
$f:X\to T$ for the lift to this summand. Thus $l_T f q$
would attain both minima.
The map $f$ can be altered through $Q,B$ so that its $I$ image
at $162$ agrees with that of a map $y:X\to Y$ whose $158$ image
agrees, up to a unit, with that of some $w:X\to W$.
Indeed $X$ misses $93$, so the $I$ component of the $T$
column composed with $f$ is supported on $162$ alone. It
lies in $L_{13}\subset C_{12}$ since the preceding step
to $C_{11}$ misses $162$. Lift it through the four
columns of $C_{13}$ just proved. The $Q,B$ entries
from $X$ miss $93$, and can be subtracted through the
maps $Q,B\to T$ of (7), rescaling so that the coefficients
agree at $162$. This is possible since the composites to $I$
attain the same minima as the $I$ entries of $C_{13}$. The
remaining $Y,W$ entries cancel at $158$ in $P_7$. Rescale
$y$ by a unit if necessary to use the $I$ entry of $\phi$
at $162$, leaving the agreement up to a unit at $158$. The change
in $l_T f q$ through $Q$ or $B$ misses one of $168,175$ and
so cannot affect the common leading coefficient of the pair.

Now construct a map $X\to K_4\subset F_3$. Its entries
in $T,D,A,H,P_9$ are, up to separate units,
\[
 f,\quad l_T f-(Y\to D)y,\quad (Y\to A)y,\quad
        (Y\to H)y-c(W\to H)w,\quad (W\to P_9)w .
\]
The arrows out of $Y,W$ attain both minima on their respective
pairs. Use the $D,A$ entries of $\phi$ for the first two
arrows from $Y$. The difference into $D$ vanishes at $162$
because the $I$ coordinate detects the single line of $V_2$
there. Cancellation is possible at $158$ by a unit $c$, since both
$Y,W$ have the same minimum to $H$ as to $P_7$ at $158$
in the weights of (8).

Only $168,189,183,194$ remain in the image in $K$. In the
$T$ coordinate at $168$ the paths from $T$ via its diagonal
and via $l_T$ followed by $D\to T$ both have exponent $1$.
In the $Y$ coordinate at $189$ use the two paths from $Y$
back to $Y$ via $D,A$, and at $183$ those via $A,H$. Each
has exponent $1$ on the indicated component. At $194$ both paths
from $W$ to $E$ via $H,P_9$ attain the minimum
by the lengths $1,1,0$. Thus the five entries can be scaled
successively by units, in the order $T,D,A,H,P_9$, to cancel
on these four components. If a common factor vanishes on one of
them no adjustment is required there. Since $K$ has only
one line on each component, this gives the desired map. Its $D$
component after precomposition with $q$ still attains both minima
because $Y$ misses $168,175$.

But no map $J\to K_4$ whose $D$ component attains both minima
can factor through $X$. Indeed the only components in $F_3$
are in $T,D,G_0$. For the first, postcomposition by $l_T$
gives an isomorphism from $\Hom(J,T)$ to $\Hom(J,D)$. It is injective
on the two common constituents and the image contains a map
attaining both minimum valuations by Section~2 of Appendix~\ref{app:positive}, hence the
whole lattice by (1) using $119$. Each of the three Hom
lattices thus has one congruence on a pair. Only $168$
has to cancel in $K$. In the $T$ coordinate the three
composites have exponent $1$ for maps attaining the minima,
so the three leading coefficients satisfy one equation with
unit coefficients after division by $\pi$. They fill its
solution space of dimension $2$ over $k$. Indeed one can cancel $T$
against $D$ and $T$ against $G_0$ separately by unit scalings.

If the three leading coefficients vanish, subtract multiples
of these two solutions by scalars in $\pi\mathcal{O}$ to make
all entries at $168$ equal to $0$. The remaining entries at $175$
into $D$ and at $119$ into $G_0$ can be removed separately by
precomposing the respective solutions with radical diagonals
of $J$ zero on $168$ and balanced on the two other components.
Any remaining entry into $T$ supported on $175$ factors
through $B\to T$ in $K_4$. Indeed $B$ misses $\tau,168$,
and $J\to B\to T$ attains the required minimum on this component
since after composition with $l_T$ the lengths are $0,1,1$.
All these corrections induce zero on the head.

Now $s(J)$ occurs twice in the head of $K_4$ since $j_4=2$
and $F_3$ has no $J$. The map from $\Hom(J,K_4)$ to
$\Hom(J,K_4/\operatorname{rad}K_4)$ is onto by projectivity.
Its kernel contains the kernel of the map taking the three leading
coefficients. Both kernels have colength $2$, so they coincide. Every map
through $X$ belongs to this space, whereas the $D$ component of the map
just constructed attains both minima after precomposition
with $q$.

\subsubsection*{The vanishing of $E^6(A[S])$ for $S=\{181,189\}$}
The required equality is
\[
              E^6(L)=0,\qquad
 L=A[S],\quad S=\{181,189\},\quad U_*=\{174,183\}.             \tag{e}
\]
Write $P=\operatorname{pr}_S A$, $P'=\operatorname{pr}_{U_*} A$,
$L_1=H_1[S]$, $L_2=E[U_*]$. Choose maps
\[
                    H_1\to L,\quad A\to L_1,\quad A\to L_2
\]
attaining both minimum valuations in each case. Each induces a surjection on applying $\Hom(P_0,-)$ for each projective $P_0$
among the first $38$ except possibly $J_2$. Indeed, at the source use
the chosen map and endomorphisms of the source. At the
other end compose with a reverse map attaining both minima. This gives
valuation $1$ at both constituents, and the trace congruence in (1) of
Appendix~\ref{app:last} gives the entire lattice of diagonals
supported there. For the other projectives meeting the support of
the image, the lengths of the quotients for maps to the two ends
are as follows.
\[
\begin{array}{c|cc}
 & (0,1)&(1,0)\\\hline
 H_1\to A & P_8,Y,F_0&D\\
 A\to H_1 &D&P_8,Y,F_0\\
 A\to E &P_{29},H&F_0,Y,P_8
\end{array}
\]
Composition attains the minimum valuation for maps supported on the common constituent. Indeed, for an entry $(l,l')$ in this table, the two opposite composites are supported there and their valuations sum to $(2-l)+1$. The two minima for maps supported there sum to $2+l'$ by trace duality. These sums agree since $l+l'=1$.

By the table following (3) of Appendix~\ref{app:last}, the resolution of $D_{53}^+$ uses only
projectives among the first $38$, omits $J_2$ and has no term
meeting $175$.
Thus on this resolution $H_1\to L$ gives an isomorphism of cochain
complexes. For $D_{91}^+$ the terms miss $169,192,194$. Hence
$A\to E$ gives an isomorphism on cochains with coefficients in
$P'$ and $E$ via $L_2$. The sequence
$0\to L\to A\to P'\to0$ now gives acyclicity also for the complex of maps
with values in $L$ on this second resolution, since those with
projective coefficients are acyclic.

The calculation on the Brauer tree used for $119$ gives
$\sum_i(-1)^i\dim_k E^i(L)=-1$ over one period.
The ordinary multiplicities after tensoring by $\chi_2$ are
\[
\begin{array}{c|rrrrrrrrrrr}
 &5&23&30&92&99&100&116&117&130&134&137\\\hline
 \text{sign}&+&+&-&+&-&-&-&-&+&+&-\\
 181&0&0&0&3&23&23&87&82&208&235&234\\
 189&0&0&0&15&29&29&170&187&411&496&505
\end{array}
\]
with signed sums $-3,2$. Indeed, let $l_i=\dim_k E^i(L)$.
The cohomology is killed by $\pi$ since $V_0$ has cyclic vertex.
Thus the dimensions for $\overline L$ are $l_i+l_{i+1}$ by the
coefficient sequence. Since $V_0$ misses $S$, $l_0=0$, so periodicity
gives
\[
 \sum_{i=0}^{19}(-1)^i i(l_i+l_{i+1})
   =\sum_{i=0}^{19}(-1)^i l_i .
\]
The two other resolutions contribute $0$ by the preceding
calculation.

The claim is that $E^i(L)=0$ for odd $i$ with $1\le i<19$ and that $E^{19}(L)$ has length at most $1$. In degree $1$ extend
a map into $A$ across $B_0$. The extension lands in $L$
since $V_0$ misses $U_*$. At degrees $3$ and $5$ it
suffices to check $E^2(P')=E^4(P')=0$. Each of $V_2,K_4$
has multiplicity $1$ at $174$ and $183$, and there is a
map from $E$ to it whose $A$ component attains both minima. For $V_2$
use the component $E\to A$ in Section~2 of Appendix~\ref{app:positive}. For $K_4$ use the cycle
of reverse pairs from $E$ to
\[
                 P_{29},P_{28},P_9,H,A
\]
on the successive pairs in $174,169,192,194,183,174$.
The composites into $E$ have valuation $1$ at both ends
of each pair. Scale their weighted residues to $-1,1$
after division by $\pi$. At each constituent adjust one of the
two incoming coefficients by a unit congruent to $1$ modulo
$\pi$ to make the cancellation exact. The adjustments are
independent since the quotient on each pair has length $1$.
The projection $K\to E$ is injective on the sum of these ordinary constituents, so the map has image in $K_4$. Thus for either
$V_2$ or $K_4$ a map to $P'$ has two scalar ratios to the $A$
projection. Precomposing with the map from $E$ and lifting the
result to $A$ gives a map in $\Hom(E,A)$. The projection of
the chosen map from $E$ attains both minima on $174,183$, so the ratios
are integral and congruent modulo $\pi$. A diagonal of $A$
realises them, balancing at $181$. This extends the given map to
the containing projective.
The terms $B_7,\ldots,B_{12}$ and $V_{13}$ miss $S$, which gives
vanishing in degrees $7,9,11,13$.

For the opposite end first observe
$E^4(\operatorname{pr}_{175}H_1)=0$. Indeed $K_4$ has
both multiplicity spaces at $175$ in $T,D$, since $K$ misses $175$. Precompose with the two maps from $J$ given by the cancellations of $T,G_0$ and $D,G_0$ at $168$ as
above. For the second, choose the same $T$ entry attaining both minima in the cancellations with $D$ and $G_0$ and subtract. Both coefficients into $\operatorname{pr}_{175}H_1$
must have valuation at least $1$ by the map supported at $175$ from
$J$ to $H_1$. Here the weights at $175$ are $0$ on
$J,H_1$ and $1$ on $D$, with $l_T$ of exponent $0$.
Both coefficients extend independently through $F_3$
using $D\to H_1$ and $l_T$. Hence $E^5(L_1)=0$.
Regard $P$ as a submodule of $L_1$ via the chosen map
from $A$, whose kernel is $A[U_*]$. In degrees $3$ through $7$
the only possible nonzero cochains into $L_1/P$ come from
$R,R+x,x$ in degrees $4,5,6$, respectively, since $T$ misses $S$
and the table above excludes the fixed projectives occurring here.
Their lengths are therefore $\alpha,\alpha+\gamma,\gamma$ for
some $\alpha,\gamma\geq0$. The fifth cohomology vanishes since
$E^5(L_1)=0$ and $E^6(P)\cong E^7(A[U_*])=0$, as $B_7$ misses $U_*$. Hence the fourth
and sixth cohomology vanish by the alternating sum of lengths.
It follows that $E^5(P)=0$. Also $E^3(P)=0$. Maps from $K$ to $P$
are supported at $189$ alone. Precompose with the $D$ column of $F_3\to K$. The composite $D\to Y\to A$ attains the minimum at $189$ by the lengths $1,1,0$. Every map $D\to P$ lifts to $A$, so the composite $K\to Y\to P$ attains the minimum and generates $\Hom(K,P)$. Since $P^\vee\simeq L$, lattice duality gives $E^{15}(L)=E^{17}(L)=0$.
In degree $19$ the cochain space is $\Hom(J_2,L)=\Hom(J_2,A)$
since $B_{19}=J_2$ meets $A$ only on $S$. Among the boundaries,
the minimum for maps supported only on $189$ is attained via
$D$ in $B_{18}$, and
the minimum for maps supported only on $181$ is attained by
following the adjoint into $A$ with a diagonal of valuation $1$
at $181$ balanced at $189$, and subtracting the $189$ component.
The quotient of the lattice of maps by the sum of the two axes
has length $1$. Thus the length at $19$ is at most $1$.
As the alternating sum is $-1$, all even terms vanish, proving (e).

\subsubsection*{The multiplicities of $H_1$ in $B_4$ and $B_{14}$}
The projection of $v_X$ at $189$ agrees with that of a map
from $X$ to $A$, up to the fixed unit that gives
cancellation into $J_2$. Indeed $D\to Y$ sends $v_X$
to a map supported only on $189$ since $(v_X)_{162}=0$. Lift this
map via $H+A\to Y[158,183,189]$ and use that $H$
misses $189$. The scalings for cancellation into $Y$
and $J_2$ differ by a unit by the weights at $189$.

In $\operatorname{pr}_{189}\Hom(X,A)$ divide out by
both the projections of maps zero at $181$ and the
projections through the chosen map $H_1\to A$. The
common value is nonzero in this quotient. Otherwise
subtract the corresponding composite through $H_1\to D$
from $v_X$ with a unit scaling. It still vanishes on
$162$ and still attains both minima after precomposition with $q$ since $H_1$
misses $168$. The map to $A$ with the same projection and zero
$181$ then completes this new map to a map into
$V_2$, which has just been excluded.

A diagonal of $A$ with value $\pi$ at $189$, balanced at $174$, shows that $\pi$ kills this quotient. Choose a functional to $\pi^{-1}\mathcal{O}/\mathcal{O}$ nonzero on the common value. The functional on $\Hom(X,A)$ factors
through projection to $189$ by definition, and through projection
to $181$ since it kills the maps zero there. Under the trace pairing divided by $|G|$ represent the first
functional by a rational map in the reverse direction at $189$ and the negative
of the second by such a map at $181$.
Their sum $\beta:A\to X$ is integral by perfect trace duality,
since its pairing with every integral map lies in $\mathcal{O}$.
By construction $\beta$ is supported on $S$. This gives
\[
 v_\pi((v_X\beta)_{189})=1,\qquad
       z\beta\ \text{attains neither minimum for any }z:X\to H_1 .
\]
Indeed the first trace has weight of valuation $-2$
and is nonzero modulo the valuation ring. The second
assertion follows because a map attaining both minimum valuations followed
by its reverse has valuation $1$ at $189$, whereas
the functional kills the composites through $H_1$.

Place $\beta$ on $X$ alone in $B_{13}$. The adjoint
is a cocycle in degree $6$ into $L$, since the $X$ column
of $d_{13}$ is supported only on $158$. By (e) and duality
there is $f:A\to B_{14}$ supported on $S$ with
$d_{14}f=\beta$. Write $b_1=\operatorname{pr}_{H_1} b_0$.
Then $b_1 f$ attains both minima. In fact
$\eta b_0 f=v_X\beta$, $J$ misses $S$, and the
composite through $F_0$ has valuation at least $2$ at $189$
since $A\to F_0$ vanishes at $174$ and the quotient at $189$ has length $1$.

Construct a retraction $p_0:B_{14}\to r$ such that
$p_0d_{15}$ is supported on $\bar\rho,158$. Choose a
hyperplane over the fraction field in the multiplicity space of $R$ at $158$ and
let $R'$ be its inverse image in $R$. Since $V_4$ misses
$158,\rho$, the kernel $V_5$ contains both spaces of $B_4$.
Any map $V_5\to R'$ followed by inclusion in $R$ extends
over $B_4$. Its restriction to $R$ is singular at $158$,
hence radical, and is divisible by $\pi$ at $\rho$.

The rational map $R'\to V_5$ equal to $\pi$ times the
inclusion at $\rho$ and zero elsewhere thus pairs integrally
with every reverse map. Factor it through a projective
lattice by the description of the dual lattice under the trace pairing divided by $|G|$. Extend the first factor
over $R$ and lift the second through $B_5$. This is possible
since $R'$ is saturated in $R$. The resulting map $l:R\to B_5$
satisfies $(d_5l)_\rho=\pi$ and $d_5l$ vanishes off $\rho,158$.
Only $R$ contributes at $\rho$ in $B_4,B_5$, with multiplicity
$1$. Since $d_5$ is radical, its entry there is divisible by $\pi$,
so the component of $l$ into $R$ is a unit. Dualising gives $p_0$.

Choose a section $i_0$ of $p_0$. The map $b_1i_0p_0$ kills
$d_{15}$ since $H_1$ misses $\bar\rho,158$. It therefore
has the form $z d_{14}$ by relative injectivity of $H_1$.
Its composite with $f$ is $z|_X\beta$, which attains neither minimum.
Thus $b_1-b_1i_0p_0$ kills $i_0$ and its composite with $f$
still attains both minima.

Let $i_X$ be the inclusion of $X$ with $d_{14}i_X$ supported on $\xi,162$. The two
inclusions split simultaneously since they are independent on
the heads. Write $f_X$ for the component of $f$ into this $X$.
Then $d_{14}i_X f_X=0$ by the disjoint supports $\{\xi,162\}$
and $S$. Hence $\eta b_0 i_X f_X=0$. As for $b_1f$, the composite through $J$ is zero and the one through $F_0$ has valuation
at least $2$ at $189$. Thus $b_1 i_X f_X$ attains neither minimum,
and subtraction of $z d_{14}$ does not change it.
Among the other possible summands of $B_{14}$ only $A,H_1$
contain both constituents of $S$. The component of $f$ into any $A$ is
radical by support. A composite into $H_1$ supported on a single
constituent of $S$ cannot attain either minimum on this pair. Thus the
composite attaining both minima forces $H_1$ to occur in $B_{14}$.

Finally $[B_4:H_1]\le1$. Indeed from $H_1$ to $K_4$
only the entries in $T,D,A$ are possible. A map attaining both minimum valuations into $D$ and a map into $A$ cancel at $189$ after
unit scaling since both composites to $Y$ attain the
minimum valuation for maps supported at $189$. They give one generator. The $T$ entry
and any remaining entry supported only on $175$ to $D$ are attained
via the two relations from $J$ above, precomposed with
$H_1\to J$ of exponent $1$. They give zero on the
$H_1$ head. To prove generation, choose the diagonal of $H_1$ with the two required entries at $181,189$, balancing at $175$. Cancellation then determines the $D$
coefficient at $189$ as well.

Write $K_4=V_4+F'$ up to isomorphism, with $F'$ a
summand of $F_3$, so $H_1$ does not occur in $F'$. Using $K_4=F_3-K$ and $V_6=B_{13}^\vee-V_{13}^\vee$ in the group of ordinary characters gives
\[
 B_5-B_4-F'=V_6-K_4
 =x+P_9+A+D+H-P_8-P_{22}-E-H_1-F_0-J .
\]
Independence of projective characters gives
$[B_4:H_1]=1+[B_5:H_1]$. The upper bound just proved implies
$[B_5:H_1]=0$, whereas duality gives
$[B_5:H_1]=[B_{14}:H_1]\geq1$.
Consequently the entire case $a=0,m>0$ is excluded.

\subsubsection*{Multiplicities in the head when $m>0$}
To summarise, $m>0$ forces $a=1$, $u=2-m$,
$v=\sigma=0$ and $R=[\rho,73,93,119,162,168,175]$.
In particular $C_R=C_r=C_T=C_t=C_x=0$,
$C_X=X_{162}=z\ge m$. For $T_0=M^m$ it follows that
$[M:s(X)]=1$. Since $M$ is a quotient of $C$ and only the trivial module and $s(X)$ can occur in $C$, the $kG$-module $\operatorname{rad}M$ has only trivial composition factors. It is a direct sum of trivial modules since $G$ is perfect.
The only possible nonzero cochains into $C$ are on
the $X$ summands. All differentials between them vanish
by minimality and the radical calculation above. Therefore
\[
 c_2=z,\qquad c_3=(1+u)z,\qquad c_4=uz,\qquad
 c_{13}=c_{14}=mz,\qquad c_{15}=r_{14}=0 .
\]
For the last rank use the chosen $X$ columns of
$d_{14}$ supported on $\xi,162$, which vanish on
projection into $N_0$. These facts and $(**)$ give
the multiplicities used in Lemma~\ref{lem:am}
without any hypothesis on the final five projectives.

\subsubsection*{Eleven products for $m=0$}
To exclude $a=1$ when $m=0$, compute the eleven products in the proof of (11) of Appendix~\ref{app:last}. Write $Q,B$ as above for $Q',B'$ of that appendix. Here $K$ is the kernel of the six columns $Q+B+Y+F_0+E+J\to V_2$ in that proof. For each self-dual projective $S$ in the following table take all products $vu^\vee$ through $S$. The entries are
lists of the nonzero components of $u:S\to V_{14}$
in $Q+B+Y+W+N+J'$ and of $v:S\to K$ in
$Q+B+Y+F_0+E+J$. Within each product use one map attaining both minimum valuations for each indicated component. Take all combinations of the two lists for each $S$. In the last column for $D$, the two unused constituents correspond in order to the two choices of $u$.
\[
\begin{array}{c|cc|c}
 S&u&v&\text{unused constituent for }u\\ \hline
 D& QB,QY& QBJ,QYF_0&189,175\\
 A&Y&YF_0E&174\\
 G_0&Q&QJ,F_0J&148\\
 I&QB&QB&77\\
 H&YW&YE&173\\
 P_{28}&N&E&169\\
 P_9&WJ'&E&192
\end{array}
\]
The maps in the two lists take values in
the indicated kernels. For $I$ project the composites in
both calculations onto $I$. In each list the two paths
through $Q,B$ have valuation $1$ at $93,162$. Their leading
coefficients after division by $\pi$ satisfy the same
weighted trace equation by (1) of Appendix~\ref{app:last},
so the two vectors are proportional. Cancellation on $I$
suffices, since the projection onto $I$ detects the lines
at $93,162$ of both syzygies $V_{13},V_2$.

For the two choices of $v$ in the row $D$, project onto
$D$ in $B_1$. The three paths are supported on the three
pairs in $\{162,168,175\}$ or $\{162,168,189\}$, respectively.
For $v$ in the row $A$, project onto $A$ in $B_1$.
The paths through $Y,F_0,E$ have respective supports
\[
             \{183,189\},\qquad\{174,189\},\qquad\{174,183\}.
\]
In each of these three calculations the two entries of every
path have valuation $1$, since they are composites of opposite
maps attaining their minima. After division by $\pi$ any two
of the three residue vectors are independent by their supports.
All three satisfy the same weighted trace equation. A linear
dependence therefore has three nonzero coefficients. Lift
them to units. The remaining errors are divisible by $\pi^2$.
Both here and for $I$ they can be removed separately, since
the incoming maps may be adjusted independently on either
constituent one power above the projected minimum.

In the row $D$ only the components into $I$ at $162$ and
into $A$ at $189$ could remain. In the row $A$ only the
component into $D$ at $189$ could remain. These components
are zero since the image lies in $V_2$ and the corresponding
maps to $J_2$ are nonzero. The other cancellations for $u$
are at $162$ into $I$ in the row $D$, at $158$ into $P_7$
in the row $H$, and at $172$ into $J_{32}$ in the row
$P_9$. For $v$ they are at $168$ into $D$ in the row $G_0$
and at $183$ into $A$ in the row $H$. Each uses two paths
of equal valuation, since the lengths for the two successive
maps and the direct map are $1,1,0$. All other composites
vanish by support.

For the rows $I,D,G_0,A,H,P_{28},P_9$ prove independence
by considering the constituents $93$, $162$, $168$, $189$,
$158$, $192$ and $194$ in this order.
In fact the supports of the products, with repetitions for the
different choices in the table, are
\[
\begin{array}{c|l}
 I&\{93,162\}\\
 D&\{162,168,175\},\ \{162,168\},\ \{162,168\},\ \{162,168,189\}\\
 G_0&\{73,168\},\ \{168\}\\
 A&\{183,189\}\\
 H&\{158,183,194\}\\
 P_{28}&\{192\}\\
 P_9&\{194\}
\end{array}
\]
At $162$ the two choices on each side for $D$ have nonzero
coordinates on $QB,QY$, respectively, and hence form bases of
the kernels of dimension $2$. The four outer products are
therefore independent there. At $168$ the $Q$ and $F_0$
coordinates distinguish the two vectors for $G_0$. Each remaining
step separates one product by a nonzero entry. Thus after division
by $\pi$ eleven independent residues remain. At
$73,175,183$ use $G_0,D,A$, respectively. Insert a diagonal on
$S$ with value $\pi$ at a chosen constituent, balancing at
the unused constituent indicated for $u$. The resulting product
is supported at the chosen constituent alone since $u$ vanishes
at the other one. By Nakayama's lemma these products generate
$\pi^2$ times each of the separate lattices in the proof of (11).
Together with the bound of $11$ on the dimension modulo those
lattices in Appendix~\ref{app:last}, this proves the projective
factorisation required in (11).

\begin{lemma}\label{lem:am}
With this notation $a=m=0$.
\end{lemma}
\begin{proof}
Suppose $m>0$. The argument above excludes $a=0$. Thus $a=1$ and
$u=2-m\ge0$. By Proposition~\ref{minp:positive},
$v=\sigma=0$, $R=[\rho,73,93,119,162,168,175]$ and $T_0=M^m$.
The table in Appendix~\ref{app:same} now gives precisely the
summands in $(*)$ of Appendix~\ref{app:positive}.

Write $P=\operatorname{im}(H+D+A\to Y^0)$, so that $C=Y^0/P$.
Part~(i) of the theorem in Appendix~\ref{app:count} excludes
$m=1$. In fact, in that case the map induced by the surjection
$\bar V_2=k\otimes_{\mathcal{O}}V_2\to M$,
\[
  \operatorname{Ext}^1_{kG}(M,s(H))\longrightarrow
  \operatorname{Ext}^1_{kG}(\bar V_2,s(H)),
\]
would be an isomorphism. As shown at the end of that appendix,
the relation between the columns $Y,E$ is killed by every
class in the image. To detect it one takes the $Y$ component of
$V_3\subset B_2$ and composes with the projection of $P$ to
$158$ and the quotient map onto the head of this projection.

Thus $m=2$. The two descriptions of $C$ above give $\pi C=0$.
By part~(ii) of the same theorem, $C$ has head $s(X)^z$,
where $z=X_{162}$, and its radical is a sum of trivial modules.
Since $C$ maps onto $M^m$, $z\ge m$.
Hence the claim in Appendix~\ref{app:positive} applies.
Indeed, the two applications of the connecting homomorphism
in Section~6 there
give $[B_{15}:H]\le1$, whereas (1) there gives
$[B_{15}:H]\ge 2z\ge4$. This proves $m=0$.

The count at $137$ in block $2$ at the beginning of the proof
in Appendix~\ref{app:count} gives $a\le1$. For $a=1$ the rank
comparison following (11) in Appendix~\ref{app:last} gives $2b_X\le b_R-1\le b_X$
with $b_X>0$ in the notation of that appendix. Thus $a=0$.
\end{proof}

With $a=m=0$, (1)--(8) of Appendix~\ref{app:last} and the characters of the first $38$ projectives and of $T,t$ give (9) there, determining the pairs over $44,45$ and $89,90$. The corner on these $44$ projectives then gives $J_1=[1,34,73,119]$. Thus the decomposition matrix of Appendix~\ref{app:mat} has size $50\times45$. All $185$ nonzero entries are $1$.

For the corner on the $39$ self-dual simple modules use this
matrix and duality. For the short parts of the resolutions in
Appendix~\ref{app:syzygy} also use the local structure at a
subgroup of order $11$, the restrictions of the five lattices to
this subgroup and the Brauer trees of Appendix~\ref{app:period}.
These parts of the resolutions and two calculations in Tate
cohomology give necessary conditions on the remaining spaces
of maps. In addition to the inequalities and conditions on
cycles in Appendix~\ref{app:order},
use ten conditions on paths, the relation at $119$ and two
bounds on ranks to determine the exponents. Fix the bases on the $94$ edges of a spanning tree of the incidence
graph. Scaling the bases at the other $91$ incidences makes
$91$ chosen ratios equal to $1$. Products on triangles determine
the other $30$ ratios in two steps, first $26$ and then $4$.
Compositions through the self-dual projectives and weighted
orthogonality then determine the remaining lattices $L_{ij}$ of Appendix~\ref{app:order} up to
choice of bases. The resulting algebra has dimension $947$ over
$k$ after reduction. Compare the four complete periods of
$20$ terms only after computing the multiplication.
In Appendix~\ref{app:pencil} the ordinary characters, duality
and the diagonals of the Cartan matrix and its inverse locate
the five simple modules $D_j$. In particular the value $116$
on the diagonal of $121C^{-1}$ occurs at $J_2,X,x$, where $C$
is the Cartan matrix. Only $J_2$ is self-dual, so it covers
$D_2$ of dimension $196883$.

From now on let $D\in\operatorname{Syl}_{11}(G)$ and let
$Q\le D$ have order $11$. Use the character tables and local
structure in Appendix~\ref{app:mfirst}. The following argument shows why the
multiplication in Appendix~\ref{app:order} is that of a basic
order of $\Lambda$. Take one projective cover of each simple module
and lift these covers over $\mathcal{O}$. Their characters and
the permutation under duality are those of Appendix~\ref{app:mat}
by the preceding argument. Thus their actual lattices of maps
satisfy (1) and the parity equations of Appendix~\ref{app:order}.
The growth argument in Appendix~\ref{app:syzygy} excludes the zero
solution. The calculation on the $39$ self-dual projectives in
that appendix, together with the restrictions to $Q$ and the
Brauer trees of Appendix~\ref{app:period}, therefore applies to
these covers. It gives the path, length and rank conditions used
in Appendix~\ref{app:order} before the four periods are completed.

Consequently the projected ideals of the actual lattices have the
exponents found there, with $R,T,X$ distinguished by degrees
$5,2,3$, respectively, of the resolution at $16$. After the
changes of bases on the ordinary constituents, the spaces of
residues agree by (2), the products through self-dual projectives
and weighted orthogonality. On each component the lattice already
contains the maps supported there of valuation at least
$2-b_{ji}$ in position $ij$, for $i\ne j$. Thus equality of the
projected ideals and the spaces of residues gives equality of the
lattices themselves. Composition in both descriptions is
coordinatewise. This proves the assertion about the order, and
reduction gives the basic algebra used in
Theorem~\ref{ap:pencil:answer} of Appendix~\ref{app:pencil}.
Resolve the trivial module over this reduction. The projective cover of $D_2$ first occurs in
degree $43$. Appendix~\ref{app:pencil} gives the first terms and
a second calculation on the opposite side, including the products
for the trivial module through degree $120$. By minimality and
Tate duality, using $D_2^\vee\cong D_2$,
\[
               \widehat{\mathrm{H}}^i(G,D_2)=0\qquad(-43\le i\le42).
\]
Choose generators $q,h$ of $D\simeq C_{11}^2$ with $Q=\langle q\rangle$.
For $X=\log q$ and $Y=\log h$ write $kD=k[X,Y]/(X^{11},Y^{11})$.
At $[a:b]$ restrict to the subalgebra generated by $u=aX+bY$.
This defines a $\pi$-point of $D$, since $u$ extends to a pair
of linear coordinates and $kD$ is therefore free over $k[u]$. Denote a Jordan block of length $j$ by $[j]$ and omit free summands.

Now apply Theorem~\ref{ap:pencil:answer} of
Appendix~\ref{app:pencil}. The vanishing above includes the
interval $-29\le i\le30$ required in
Theorem~\ref{ap:pencil:criterion}. The calculation of the
generic Jordan type of $D_2$ and the restriction of its tensor
square in that appendix give the following stable Jordan types.
\[
\begin{array}{c|ccccc}
 &D_1&D_4&D_6&D_3&D_2\\ \hline
 \mathbb{F}_{11}\text{-rational line}&[1]&[1]^{53}&[1]^{91}&[1]^{29}&[1]^{16}\\
 \text{other line}&[1]&[9]&[3]&[7]&[5].
\end{array}
\]

Let $F$ be the stable equivalence of Morita type from the principal block to $k\Norm_G(D)$ in Appendix~\ref{app:stable}, with projective summands removed from its bimodule.
By Theorem~\ref{ap:pencil:answer} the lengths $1,9,3,7,5$ also give the stable Jordan
types of $F(D_j)$ at all nonrational points.
For $j=1,4,6,3,2$ take $r=0,1,2,3,4$, respectively. At each
nonrational point
$\Omega^{r\bmod 2}F(D_j)$ has a single nonfree block of
length $r+1$, since a syzygy replaces length $d<11$ by $11-d$.
On a rational line (7) of Appendix~\ref{app:stable} and the cup
product calculation there give $r+1$ trivial summands besides the
free ones. On Tate cohomology in degree $0$ the action of a linear form in $X,Y$ independent of $u$
has a single Jordan block of size $r+1$ with top of character
$\kappa^{-\lfloor r/2\rfloor}$, where $\kappa$ is the restriction
of the determinant $\delta$ to the pointwise stabiliser of the line.
By Appendix~\ref{app:lines} the representatives without projective
summands admit gradings and the restrictions with this character
determine the modules up to an even syzygy.
Comparing the coefficients of $(s-1)^{-1}$ in the generating series for the dimensions of Tate cohomology in positive degrees
for the module and its dual, as in \S\ref{ap:stable:eleven} and
Appendix~\ref{app:mfirst}, fixes the shift. With $X_0$ as in Appendix~\ref{app:lines} the following isomorphism holds
stably
\[
     F(D_j)\cong\Omega^{-r-12(r\bmod2)}
          \bigl(\operatorname{Sym}^r X_0\otimes k_{\delta^{-\lfloor r/2\rfloor}}\bigr).
\]
For these symmetric powers use the coproduct of
Appendix~\ref{app:lines}. The two averaged logarithmic coordinates
are primitive and the complement acts diagonally on tensor
products. Averaging does
not change the Jordan types above. Indeed the change in $u$ lies
in $(X,Y)^{11}\subset u(X,Y)$, so it multiplies $u$ by a unit.

For the lifting argument use the equivalences obtained from $F$
by the changes of projectives and restrictions of bimodules in
Appendix~\ref{app:lifting}. Always remove the projective
bimodule summands before restriction. Appendix~\ref{app:mfirst}
uses $F$ itself to obtain the first thirteen pairs. For the
remaining steps it is important that one can follow several
modules at once. Let $\Phi$ be the current normalised functor,
and let $V,W$ have no projective summands and correspond stably.
Then $\Phi V$ is the direct sum of $W$ and a projective module
by Krull--Schmidt. No summand of this projective module can
be at a position about to be deleted, by the adjunction after
Proposition~\ref{ap:lifting:prop:cuts}. Thus (1) of
Appendix~\ref{app:lifting} shows that the restrictions of $V,W$
correspond stably. For a newly deleted pair the same holds
for the restrictions of their projective covers, by applying
this argument to the two radicals.

Apply this observation after each change of projectives.
When using the cone of a morphism between corresponding
objects in the stable category, determine its image before restricting. The argument below explains
this order of operations. The calculations of
Appendix~\ref{app:mmiddle} now give the next $26$ pairs.
By Appendix~\ref{app:mcheck}, restricting the
projectives at $x$ and $\mathrm{B2}$ gives the fortieth pair
$(29,17)$, with cumulative shifts $[6],[-1]$ of the projectives.
In the notation of that appendix form the cones of
\[
              D_{29}[1]\longrightarrow D_{22},\qquad
              D_{17}[1]\longrightarrow D_{48}.
\]
Here the $D_i$ denote the restricted modules of Appendix~\ref{app:mcheck}.
Take maps nonzero in the stable category. On the Monster side, and on the normaliser side after applying $\Omega$ to both arguments, the Hom space has dimension $4$ and the subspace of maps through projectives has dimension $3$. Thus each space of morphisms in the stable category is one-dimensional. The cones of
these maps split stably as $H\oplus K$ and
$(H'\oplus K')[2]$. On the normaliser side the calculation with
$\Omega$ on both arguments gives a cone whose syzygy is $H'\oplus K'$.
The quadratic form given by the inverse Cartan matrix takes the values $65/111,266/111$ on
$H,K$ and $65/111,44/111$ on $H',K'$. It is preserved modulo
integers by the adjunction in Appendix~\ref{app:mcheck}.
Since the summands are stably indecomposable, they therefore
correspond in the indicated order, with the indicated shift. The shift $[2]$ of the projectives on the normaliser side cancels the shift of the images on that side since $\mathbf{R}\Hom(T[h],-) = \mathbf{R}\Hom(T,-)[-h]$. This gives $(J_{119},\mathrm{B0})$ as pair $41$ from $H,H'$. For these restrictions the ranks of the actions of the projective socles and, for $K'$, the multiplicities exclude projective summands, as in Appendix~\ref{app:mcheck}.

Denote the images of the restricted projectives at $22,48$ by $M_s,M_g$ and those of $K,K'$ by $K_s,K_g$. A further shift $[-1]$ on the projectives on the normaliser side acts by $\Omega^{-1}$ on the images. Thus the cumulative shifts are $[6],[0]$ and the two pairs to use simultaneously in Appendix~\ref{app:mlast} are
\[
         (\Omega^{-3}M_s,\Omega^{-4}M_g),\qquad
         (\Omega K_s,K_g).
\]
Use the vertex orders $(9,26,30,32)$ and
$(\mathrm{C4},57,33,35)$, respectively. Composing the chain maps
at steps $40$ and $41$ and pairing the paths as in
Appendix~\ref{app:mcheck} gives $(P/I_s)^{\mathrm{op}}$ and
$(P/I_g)^{\mathrm{op}}$ in the notation of Appendix~\ref{app:mlast}.
The successive injective envelopes give $(X_s,X_g)$ for the
first pair. For the second, the action at $57$ on $K'$ gives
$K_g\simeq L_g$. Applying the inverse equivalence to a nonzero
morphism $\Omega^{-4}X_g\to L_g$ in the stable category now gives
$\Omega K_s\simeq L_s$ by Appendix~\ref{app:mlast}.

Write $X,L$ for the two modules on either side, in this order.
For each of the eight maps of Appendix~\ref{app:mlast}
the space of module homomorphisms and the space of morphisms in the stable category are both one-dimensional.
First split the syzygy of the cone of a nonzero map
$\Omega^{-4}X\to L$. On its three summands the quadratic
form given by the inverse Cartan matrix takes values congruent to $44/65,20/65,20/65$ modulo integers. For the two summands with residue $20/65$ the spaces of morphisms
from their syzygies to $L$ in the stable category have dimensions $0,1$, respectively,
on both sides. With $R$ the syzygy giving dimension $0$, the
syzygy of the cone of a nonzero map $\Omega^{-2}L\to R$ has
three summands with distinct residues $44/65,19/65,26/65$. The remaining cones and their indicated shifts in
Appendix~\ref{app:mlast} therefore pair $9,26,30,32$ with
$\mathrm{C4},57,33,35$, respectively. Thus all $45$ pairs arise
successively from $F$, so Appendix~\ref{app:lifting} applies.
By Appendix~\ref{app:stable} the normaliser algebra is
\[
             k[(C_{11}\times C_{11})\rtimes(C_5\times\mathrm{SL}_2(5))].
\]

The lift gives the specified $F$ for the following reason.
Start with the bimodule for $F$ without projective summands. At each change
compose the inverse change on the source, the current
equivalence and the change on the target, in this order.
By Lemma~\ref{ap:lifting:lem:roof} and the argument following it in Appendix~\ref{app:lifting}, each change is represented by a bimodule inducing the corresponding stable functors both on the full algebras and on the corners.
When a pair is deleted, Proposition~\ref{ap:lifting:prop:cuts} of Appendix~\ref{app:lifting}
gives the natural isomorphism
\[
          (Ze)\otimes_{eAe}eMf\simeq(Z\otimes_A M)f
\]
for the current $A$-$B$-bimodule $M$ and every right
$A$-module $Z$. In particular this isomorphism commutes
with module homomorphisms. Normalise before each deletion. For a composite which, together with its dual, sends the previously selected simple modules to the corresponding simples up to isomorphism of modules, the projective bimodule summands have both indices among the remaining positions by Proposition~\ref{ap:lifting:prop:cuts}. Their restrictions are
therefore projective bimodules, and the comparison of stable
functors on the corners is unchanged. A difference through a
deleted projective need not be zero stably after restriction.
For this reason form the cones in the current category.
An isomorphism of the resulting objects in the stable category
gives an isomorphism of their representatives without projective
summands. This suffices for restriction, by the argument above.

With these representatives and shifts $[6],[0]$, the functor
takes $X_s,L_s$ to $X_g,L_g$, respectively, in the stable category. At each of the eight
steps it therefore takes the chosen nonzero morphism in the stable category to a
nonzero scalar multiple of the corresponding map. Multiplication by the inverse
scalar on one argument gives an isomorphism of the cones.
The two dimensions $0,1$ determine the order of the two
summands with equal residue for this same functor. All four
remaining pairs therefore lift together by
Appendix~\ref{app:lifting}. Cancelling the inverse changes
gives a two-sided tilting complex $Y$ isomorphic to the initial
bimodule for $F$ in the singularity category of bimodules.

It remains to verify the condition in~\eqref{eq:brauercompat} for this complex.
By Lyons~\cite[Theorem~1.1 and Table~1, entry $F_1$]{Lyons},
$\Out(\mathbb{M})=1$. Since $\mathbb{M}$ is centreless, any group
$A$ as in~\eqref{eq:brauercompat} is $\mathbb{M}\times \Cent_A(\mathbb{M})$.
Take $\Gamma$ as the second factor. The normaliser is likewise
$\Norm_{\mathbb{M}}(D)\times\Gamma$. The complex $Y\otimes_k k\Gamma$
with its second factor graded by $\Gamma$ gives the graded
equivalence, with inverse obtained in the same way. In degree $g$
the source centraliser is $\Zent(k\mathbb{M} b)\otimes kg$, with the
analogous formula on the target. Both maps on the graded residue
algebras send the class of $b\otimes g$ to that of $b'\otimes g$.
For the map induced by the complex this follows by multiplying its
identity component on the two sides, and for the Brauer map it follows
because $g$ centralises $D$. These classes span, since the block
centres have residue field $k$. Indeed, tensoring their radicals with
$k\Gamma$ gives nilpotent graded ideals with quotients $k\Gamma$,
in which every nonzero homogeneous element is invertible.

\subsubsection*{Multiplication in the order and images under restriction}
\label{mend:check}
In calculating the products write $44,45,71,72,89,90$ for
the six ordinary constituents distinguishing $R,r,T,t,X,x$,
respectively. Within a pair this convention may interchange the
two ordinary indices of Appendix~\ref{app:mat}. Each of these
constituents occurs in just one projective and the two degrees
agree. Hence renaming them has no effect on the lattices of maps
or their products.

Let $d_h=\chi_h(1)$. For two projectives $i,j$ let $S_i,S_j$
be their sets of ordinary constituents. On $S_i\cap S_j$ write
$u_a^{ij}$ for the vectors of a basis of $L_{ij}=\Hom(i,j)$ as in Appendix~\ref{app:order}, extended by zero outside the intersection.
With the normalisation of Appendix~\ref{app:order} write
\[
       [u_1,\ldots,u_s]=
       \frac{1}{121}\sum_h d_h\prod_{\nu=1}^s u_\nu(h)
\]
for a composable cycle. This is the coefficient of the identity
in the corresponding product in the group ring multiplied by
$|\mathbb{M}|/121$, which
is a unit independent of the cycle. Use the exponents of
Appendix~\ref{app:order}. Under \emph{Determination of the
spaces of residues} there the $121$ ratios determine the
lines in the chosen directions for pairs with at least one
self-dual projective. Products through self-dual projectives
and weighted orthogonality determine the remaining spaces.
Use either set of bases under \emph{Bases of the lattices}
in that appendix. After the fifteen changes of incidence
bases all $511$ pairing matrices are integral with unit
determinant, as proved there.

For instance, the coefficients $x_c$ modulo $11$ of the product of the $a$-th and $b$-th maps in $L_{ij},L_{jl}$ are determined by
\[
  \sum_c x_c[u_c^{il},u_e^{li}]
       \equiv [u_a^{ij},u_b^{jl},u_e^{li}]\pmod {11}
                    \qquad\text{for all }e.
\]
Here division by $121$ takes place on the sum before reduction.
The pairing matrix is nonsingular by integral duality.
The calculation checks these equations for each pair of basis maps with $S_i\cap S_j\cap S_l\ne\varnothing$, including the pairs for which the product computed above is zero. The other products vanish rationally. The numbers of nonzero lattices $L_{ij}$, basis elements, products considered and nonzero products are, respectively,
\[
                   511,\quad947,\quad19835,\quad7928 .
\]
For a second calculation, express the coordinatewise product
over the fraction field in the basis of $L_{il}$
and reduce the coefficients modulo $11$. This gives the same
$7928$ nonzero products out of $23949$ composable pairs. Associativity holds on all $665700$ composable
triples of basis elements, including those with zero target Hom space.
Quotienting the radical by the span of products of radical
maps gives $144$ arrows and no loops. Of the projective covers in the four periods only the initial
ones are used in determining the exponents. Compare the four complete periods after determining the multiplication.

To compute images represent a map into a direct sum by its components and write a path in the order of its arrows. For a sum $U$ of projectives and a module $M$ use the spaces $\Hom(U_i,M)$ with the action by precomposition. For a deleted
projective $P$ the matrix of a basis arrow on the restriction
of $P$ is obtained by multiplying into the column with
target $P$. For a complex $Z$ the corresponding calculation
in degree $q$ has columns
\[
 \bigoplus_j\Hom(U_i^j,Z^{j+q}),\qquad
 f\longmapsto d_Zf-(-1)^q f d_{U_i}.
\]
Direct calculation gives $d_{U_i}^2=d_Z^2=0$. Thus this differential
also squares to zero, as the two mixed terms cancel. Subtracting the ranks of this differential in degrees $q-1,q$ from the dimension in degree $q$ gives the dimension of the cohomology. To compute the induced maps lift to cycles and reduce modulo boundaries. If the only nonzero cohomology is one-dimensional at position $i$ in degree $q$, the result is the corresponding simple module shifted by $[-q]$, since the algebras are split and basic. For longer modules repeated multiplication by the radical gives the radical layers.

After changing projectives, a map from a sum of the remaining summands is a right
approximation by their additive closure if applying
$\Hom(U_i,-)$ gives a surjection for every remaining summand $U_i$. Use the dual procedure for a left approximation. To compute the space of morphisms in the stable category, solve the module equations and take the quotient by the span of all composites through indecomposable projectives. If the quotient has dimension $1$, choose a representative outside this span. To form its cone, adjoin an embedding of the domain in its injective envelope and take the cokernel of the combined map. This gives the defining triangle in the stable category.
To split off projective summands before restriction compute, for each projective, the rank of the action of a generator of its socle. A nonzero image gives a map from the projective into the module which is nonzero on the simple essential socle. This map is therefore a split injection. Removing its image decreases the corresponding rank by $1$ and leaves all other ranks unchanged. At a remaining vertex the same socle generator spans the
socle of the corresponding projective over the corner, since
the corner is symmetric and its radical is the corner of the
radical. Thus the restriction of a module without projective
summands has none either. A projective at an omitted vertex,
however, may restrict to a nonprojective module.
To carry a shift across a deletion by the exact sequences for
syzygies or cosyzygies, verify that the intervening covers
or envelopes omit the deleted position, as in
Appendix~\ref{app:mmiddle}. Restriction then preserves the
sequences and their projective middle terms.

The table begins after the first thirteen pairs treated simultaneously in Appendix~\ref{app:mfirst}. On the Monster side use the number $i$ of the original projective $P_i$ also for its successive replacements. Write $J_i$ explicitly. The last two columns in each half of the table give the cumulative shifts of the projectives, excluding any shift of the modules used at that step.
\[
\begin{array}{c|cc|rr@{\qquad}c|cc|rr}
i&\mathbb{M}&\text{local}& & &i&\mathbb{M}&\text{local}& &\\ \hline
14&11&04&0&1&28&23&06&2&3\\
15&J_{32}&53&0&2&29&T&\mathrm{A9}&2&1\\
16&2&\mathrm{B8}&0&3&30&X&15&2&-6\\
17&6&02&0&5&31&31&\mathrm{C8}&2&2\\
18&18&\mathrm{B4}&0&2&32&27&\mathrm{A3}&2&-4\\
19&J_{91}&\mathrm{A1}&0&1&33&r&42&2&1\\
20&12&\mathrm{A7}&0&8&34&8&55&7&2\\
21&7&\mathrm{C6}&0&8&35&21&U&6&1\\
22&3&26&0&5&36&J_{73}&13&6&1\\
23&J_{96}&24&0&-2&37&24&\mathrm{B6}&6&1\\
24&t&59&1&-2&38&22&48&6&1\\
25&25&37&1&4&39&x&\mathrm{B2}&6&-1\\
26&R&\mathrm{C0}&2&4&40&29&17&6&-1\\
27&28&08&2&3&41&J_{119}&\mathrm{B0}&6&1
\end{array}
\]
For example, before $24$ the restriction of $J_1$
has the local image $S_{59}[3]$. On the Monster side
let $e$ be the sum of the remaining idempotents after step $23$
and use the complex in degrees $-4,\ldots,0$
\[
       P_8e\longrightarrow P_{21}e\longrightarrow P_{30}e
       \longrightarrow J_{73}e\longrightarrow J_1e
\]
with the restriction of the first basis map at each arrow.
Consecutive arrows compose to zero since the first and last terms of each
path of length $2$ have no common ordinary constituent. In the complex of maps from the new projective at $t$,
the term of degree $-4$ has dimension $14$ and the incoming and outgoing differentials
have ranks $4,9$. This gives the only nonzero cohomology, of
dimension $1$, before shifting the projectives. Shifting the projectives by $[1]$ therefore gives $s_t[3]$. Similarly
at $32$ the complex $P_{27}\to J_{32}\to P_{24}$
has degrees $-1,0,1$, with arrows of indices $1,15$ in the table after $30$, numbering from $0$. Restrict all three terms
to the positions remaining after $31$. For the new projective
at $27$ the space of cochains in degree $-1$ has dimension $3$
and the two ranks are $0,2$. Again this gives the only
nonzero cohomology.
On the other side the module of Loewy length $3$ for $J_{32}$
had shift $[3]$ at $30$. The intervening change of
projectives by $[8]$ gives $3-8=-5$ and all five right approximations
omit $\mathrm{C8}$. The first uses $\mathrm{C4}$ and the other four are projective covers, as in Appendix~\ref{app:mmiddle}. Thus the relative change at $32$
is $[-6]$, giving the cumulative shift $[-4]$.
These computations use the successive functors induced from $F$.

A further check uses the action of the functor of
Appendix~\ref{app:stable} on the stable Grothendieck groups.
Compute it from the five Brauer characters of the Mathieu
block and follow it through each change of projectives and
each deletion in Appendix~\ref{app:mmiddle}. This checks the
parity of the relative shift for all $45$ pairs. Indeed, each
class being compared has order at least $4$ by the calculation
following (10) in Appendix~\ref{app:mmiddle}. Changing the parity
at the first discrepant step would negate a class distinct from
its negative.
An even shift does not change the class, and two
nonisomorphic modules can have the same class. Therefore
use the isomorphisms of modules and complexes above in the proof.

With the projective characters of Appendix~\ref{app:mat}
determined above, use the same multiplication for the resolutions
and the restrictions after the first thirteen pairs of
Appendix~\ref{app:mfirst}. For the intermediate steps take the
ordered projective terms and maps of Appendix~\ref{app:mmiddle},
including their shifts. Use the differential above to check that
the chosen maps of degree $0$ are cycles giving a basis modulo
boundaries. Compose these representatives and reduce modulo
boundaries. On deletion of an idempotent keep the products
whose three indices lie in the complement.

The comparisons use maps as follows. All the changes of
projectives and the corrections by projectives are made within
one algebra at a time. At steps $19$ and $20$ the two periodic
objects are obtained from the images in Appendix~\ref{app:mfirst}
by applying $\Omega^{10}$. At $20,21$ the maps to remove the
socle and then the head from the module of length $3$ span
the respective one-dimensional spaces of morphisms in the stable category.
For $28$ use the two components of
$D_3\to D_{25}\oplus D_4$ on the nineteen positions after
step $26$. Each spans the corresponding one-dimensional space of morphisms in the stable category. Independent
rescalings are absorbed on the two summands. For $31$
use $D_R\to\Omega D_T$ after step $29$. For $32$ use
$D_{25}\to\Omega^2D_{J_{91}}$ and the inclusion of $s_{23}$
in its cone on the eighteen positions after step $27$.
In each calculation the first map spans the corresponding one-dimensional space
of morphisms in the stable category. The same holds for the inclusion by the socle calculation.
Thus at each of these steps the cone is determined up to
stable isomorphism before the next deletion. For $37$ the
quadratic form given by the inverse Cartan matrix distinguishes the two summands, as it
does at $41$. The calculation at $41$ uses the one-dimensional space
of morphisms in the stable category after step $40$. All the maps for the last four pairs
are taken on the four remaining positions.

In particular no comparison requires a morphism in the stable category
to have a well-defined restriction. At steps $26$, $28$ to
$35$ and $38$ the changes of bases for calculating products and
actions can be made simultaneously as in
Appendix~\ref{app:mmiddle}. At steps $40$ and $41$,
Appendix~\ref{app:mcheck} calculates the two products and
the actions from the same complexes of maps on each side.

\Needspace{15\baselineskip}
\begin{corollary}\label{cor:sporadic}
Let $G$ be quasisimple with $G/\Zent(G)$ sporadic, and let $b$
satisfy~\eqref{eq:sector}. Then $b$ satisfies~\eqref{eq:brauercompat}.
\end{corollary}
\begin{proof}
For $p=2$ apply Proposition~\ref{prop:sporadic}. At $p=3$ the
eight cases in Section~\ref{spor:three} and the three cases of
Proposition~\ref{bthree:main} give the required complexes for the
eleven blocks without an asterisk. Propositions~\ref{spthree:plane}
and~\ref{spthree:onan} treat the other nine blocks, including the
action of the outer automorphism. At $p=5$,
Proposition~\ref{spfive:twentyfive} treats $25$ blocks, including
the six with an asterisk, and Proposition~\ref{bf:main} treats
the other three. At $p=7$ apply Section~\ref{spor:seven} to
the eight blocks. For the principal $11$-block of $\mathbb{M}$
apply Appendix~\ref{app:lifting} to the $45$ pairs obtained
above. Thus the requirements of Proposition~\ref{prop:sporadic}
hold. Blocks of smaller defect excluded from the list were treated
in the reduction to that proposition.
\end{proof}

\clearpage

\part{Splendid Rickard equivalences and automorphisms}

\section{Free actions of cyclic groups and the groups \texorpdfstring{$\mathrm{SL}_2(q)$}{SL(2,q)}}\label{sec:singer}

In the lifting question of Section~\ref{sec:reduction} let $Q<P$ and write $V=P/Q$ and $E_0=\Cent_E(Q)$. By the proof of Theorem~\ref{th:remove}, the inertial quotient of $\bar B_Q$ is the image of $E_0$ on $V$. This action is faithful, since an automorphism of $P$ of order prime to $p$ fixing $Q$ and $P/Q$ pointwise is the identity. When $\Cent_V(E_0)=1$, Theorem~\ref{th:cyclicstep} need no longer apply.

\begin{thm}\label{th:singer}
Let $Q,V,E_0$ be as above and suppose that $E_0$ is cyclic and acts freely on $V\setminus\{1\}$. Then the lifting question has a positive answer for every $\Gamma_Q$-invariant stable equivalence of Morita type in each of the following cases.
\begin{enumerate}
\item[\textup{(i)}] The blocks $\bar A_Q$ and $\bar B_Q$ are Morita equivalent, or $p=2$.
\item[\textup{(ii)}] $V$ is elementary abelian of order $q=p^r$, $r\ge2$, $|E_0|=(q-1)/\gcd(2,q-1)$ and $\bar A_Q$ is Morita equivalent to a block of full defect of $\mathrm{SL}_2(q)$.
\end{enumerate}
In particular, suppose that $E$ is cyclic and acts freely on $[P,E]\setminus\{1\}$. Then the Kessar--Linckelmann refinement holds for $p=2$. For odd $p$ it holds if $\Cent_P(E)=P$ or if one of \textup{(i)}, \textup{(ii)} holds with $Q=\Cent_P(E)<P$.
\end{thm}

\subsection{Complexes for the upper triangular subgroup}
Let $q=p^r$ with $r\ge2$ and $e=q-1$. The following construction gives complexes over the blocks of
\[
 k[x_0,\ldots,x_{r-1}]/(x_i^p)\rtimes C_e ,
 \qquad x_i\text{ of character }2p^i\bmod e.
\]
For odd $p$ fix the parity of the characters of $C_e$. For $p=2$ there is a single block. Index the complexes by tuples of digits $s\in\{0,\ldots,p-1\}^r$ other than $(p-1,\ldots,p-1)$. Set
\[
 w_h(a)=e^{-1}\sum_i p^{(i-h)\bmod r}a_i,\qquad
 A_d(j)=p\lfloor j/2\rfloor+(d+1)(j\bmod 2).
\]
Let $W_s$ be the cyclic module with a generator on which $C_e$ acts by the character $-e w_0(s)$ and with relations $x_i^{s_i+1}=0$. Restrict attention to the tuples for which the character belongs to the chosen block. Write $A_s(n)_i=A_{s_i}(n_i)$.

Tensor the periodic projective resolutions for the indices $i$ with $s_i<p-1$ and the modules $k[x_i]/(x_i^p)$ in degree $0$ for the remaining indices. The resulting resolution of $W_s$ has a projective summand for each $n\ge0$ with $n_i=0$ whenever $s_i=p-1$. This summand is in degree $-\sum n_i$ with a generator on which $C_e$ acts by $e w_0(2A_s(n)-s)$. Each component of the differential decreases one index $n_i$ by $1$ and multiplies by $x_i^{A_{s_i}(n_i)-A_{s_i}(n_i-1)}$, with the sign for the tensor product of complexes. Splice this resolution with an injective resolution to obtain a complete resolution $P_s$. For the injective resolution the indices satisfy $n_i\le-1$ when $s_i<p-1$ and $n_i=0$ otherwise. The summand is then in degree $1+\sum_{s_i<p-1}(-1-n_i)$. The same character formula applies, since $A_d(-1)=-(p-1-d)$ and the map joining the two resolutions is multiplication by $\prod x_i^{p-1-s_i}$.

Let $c=\lfloor(p-1)/2\rfloor$. Write $x\succ a$ for $x>a$ at odd primes and $x\ge a$ for $p=2$. Let $L_s$ be the quotient of $P_s$ with summands indexed by
\begin{equation}\label{eq:cut}
      n\ge0,\qquad \alpha_h(n)=w_h(2A_s(n)-s+c\one)\succ 0
                   \quad\text{for every }h .
\end{equation}
Among the indices of the projective resolution, the set defined by~\eqref{eq:cut} is closed under increasing any of the variable indices and has finite complement. Thus $L_s$ represents a bounded object $X_s$ whose image in the stable category is isomorphic to $W_s$. Write $K_s$ for the kernel of $P_s\to L_s$. Since $P_s$ is acyclic, the connecting morphism gives a quasi-isomorphism $L_s\to K_s[1]$. In particular $K_s[1]$ is a bounded below complex of injectives representing $X_s$. For each index of $K_s$, including those of the injective resolution, the inequality in~\eqref{eq:cut} fails for some $h$.

\begin{prop}\label{prop:binary}
Let $X_s,X_t$ be two of the objects constructed above in the chosen block. Then $\Hom(X_s,X_t[j])=0$ for $j<0$ and $\dim_k\Hom(X_s,X_t)=\delta_{st}$.
\end{prop}
\begin{proof}
In computing morphisms from $X_s$ to shifts of $X_t$, write $\beta_h(m)=w_h(2A_t(m)-t+c\one)$. For a map given by multiplication by the monomial $x^v$ from the summand indexed by $n$ to that indexed by $m$, set
\[
 \delta=A_s(n)-A_t(m)-v,\qquad H_h=1+w_h(2\delta-s+t)\in\Z .
\]
The equality of characters gives integrality for $h=0$ and hence, by cyclic permutation, for all $h$. The differential on the complex of homomorphisms preserves $\delta$. The heights satisfy
\begin{equation}\label{eq:heights}
 \alpha_h-\beta_h=H_h-1+2w_h(v),\qquad
 pH_{i+1}-H_i=2\delta_i-s_i+t_i+p-1 .
\end{equation}

First consider a multidegree $\delta$ for which there is a nonzero morphism from $W_s$ to $W_t[j]$ in the stable category for some $j\ge0$. Then $H_h\ge1$ for all $h$. Before taking invariants one can compute the cohomology variable by variable, using the tensor product. For a monomial representing a basis class of this cohomology in the complex of maps from the resolution to $W_t$, let $b_i=s_i-t_i+2v_i-2A_{s_i}(n_i)$. At $n_i=0$, $|s_i-t_i|\le b_i\le s_i+t_i$. At $n_i>0$, $0\le b_i+pn_i\le p-2$. To see the latter bounds, omit subscripts. At positive even indices the bounds on $v$ are $\max(0,t-s)$ and $\min(t,p-2-s)$, and at odd indices they are $\max(0,t+s+2-p)$ and $\min(t,s)$, by taking kernel modulo image for the alternating powers.

Thus $w_h(b)=1-H_h$ is an integer less than $2$. If it equals $1$, reduction modulo $p$ of the expansion of $e$ forces the lowest coefficient to be $p-1$, with $n_h=0$. Subtract this coefficient and divide by $p$, and repeat the argument for the remaining digits. The resulting map factors through the projective cover of $W_t$, since $2v_i=p-1+t_i-s_i$ and $s_i+t_i\ge p-1$ give $v_i\ge p-1-s_i$. When $n=0$ the only other possibility is $w_h(b)=0$, which forces $s=t$ and $v=0$. For a nonzero morphism in the stable category in degree $j<0$, Tate duality gives $H_h\le-1$ for all $h$. Indeed, take as symmetrising form the coefficient of $\prod_i x_i^{p-1}$ in the identity component of the crossed product. This monomial has trivial $C_e$-character. The form pairs complementary monomials, and pairs the complexes of homomorphisms from $P_s$ to $W_t$ and from $W_t$ to $P_s$ in opposite degrees. The cycles of $P_s$ in degree $-j$ represent $W_s[-1-j]$, so on cohomology this pairs degree $j$ with degree $-1-j$ in the reverse direction. It replaces $\delta$ by $-(p-1)\one-\delta$, hence $H_h$ by $-H_h$.

If all $H_h<0$, then $\Hom^\bullet(L_s,K_t)_\delta=0$ by~\eqref{eq:heights}, so the corresponding morphisms in the derived category vanish. If all $H_h>0$ then $\Hom^\bullet(K_s,L_t)_\delta=0$ and
\[
 \Hom^\bullet(L_s,L_t)_\delta=\Hom^\bullet(P_s,L_t)_\delta
                         \hs\Hom^\bullet(P_s,P_t)_\delta .
\]
Indeed $K_t$ is a bounded below complex of injectives and $P_s$ is acyclic. The last complex computes the morphisms between the $W_s,W_t$ and their shifts in the stable category. The complexes of homomorphisms are products over the multidegrees $\delta$. The comparison maps preserve these multidegrees by homogeneous lifting on complete resolutions, provided one assigns $x_i$ degree the $i$th unit vector and generators degree $A_s(n)$. More precisely, the map from $\Hom^\bullet(L_s,L_t)$ to $\Hom^\bullet(P_s,L_t)$ induced by the quotient $P_s\to L_s$, followed on cohomology by the inverse of the comparison with $\Hom^\bullet(P_s,P_t)$, gives passage to the stable category. Indeed, both quotients $P_s\to L_s$ and $P_t\to L_t$ are the identity in all sufficiently negative degrees. A map and a lift to the complete resolutions therefore agree there up to homotopy, hence induce the same morphism on the corresponding syzygies modulo maps through projectives.

In all remaining multidegrees the morphism spaces in nonpositive degrees in the stable category vanish. Hence a class in question in $\Hom^\bullet(L_s,L_t)_\delta$ has a representative of finite support. Indeed its image in the singularity category is zero. Precomposition with a morphism whose cone is perfect therefore kills it in the derived category. By the exact sequence of morphisms for the corresponding triangle it factors through this cone, hence through a bounded complex of projectives. Both maps in this factorisation are realised by chain maps since their sources are bounded above complexes of projectives. Projection onto the multidegree $\delta$ preserves finite support.

Filter the complex by the integer $\sum_{H_i>0} n_i-\sum_{H_i<0}m_i$. The differential increases $n_i$ or decreases $m_i$ by one. For fixed value of this integer it varies only $n_i$ for $H_i<0$, only $m_i$ for $H_i>0$, and both for $H_i=0$. It suffices to prove acyclicity of each successive quotient. Indeed, starting with a cocycle of finite support, eliminate the terms for the least value of this integer by subtracting a coboundary of finite support, and repeat. The resulting sum of cochains is defined component by component in the product complex.

Before imposing~\eqref{eq:cut}, each successive quotient is a product of complexes indexed by finite rectangles with one or two consecutive choices for each coordinate on each side. The inequalities only remove terms from these rectangles. Thus, once acyclicity is proved on each rectangle after imposing the inequalities, a cocycle of finite support can be written as the differential of a cochain supported on the finitely many rectangles it meets. To see the description of the rectangles, note that for fixed $m_i$ the condition
\[
          0\le A_{s_i}(n_i)-A_{t_i}(m_i)-\delta_i\le p-1
\]
gives such a choice since $A_d(j+2)=A_d(j)+p$ for $d<p-1$, and similarly for fixed $n_i$. For $H_i=0$ and $s_i,t_i<p-1$, extend the indices first to $\Z$. The two possible $m_i$ for a given $n_i$ end at the last $m_i$ with $A_{t_i}(m_i)\le A_{s_i}(n_i)-\delta_i$. This last index has constant parity. Indeed the two residues of the right hand side sum to $t_i$ modulo $p$ by~\eqref{eq:heights}, and reflection $x\mapsto t_i-x\bmod p$ preserves each interval $[0,t_i]$, $[t_i+1,p-1]$. Thus the pairs are identical or disjoint. Restricting back to nonnegative indices preserves rectangles. The conditions $s_i=p-1$ and $t_i=p-1$ force the corresponding indices to be $0$.

Call an index variable if it has two choices in the rectangle. If $H_i\le0$ and $n_i$ is fixed, then $n_i=0$ and $v_i\ge p-1-s_i$, by exclusion of the next index or by $s_i=p-1$. Dually if $H_i\ge0$ and $m_i$ is fixed, then $m_i=0$ and $v_i\le t_i$. The inequalities~\eqref{eq:cut} restrict the two sides independently. If for one variable index the inequalities always admit both choices or neither for fixed values of the other indices, the corresponding complex is contractible. A contracting homotopy is given by reversing that differential with its sign, since all nonzero components have coefficients $\pm1$ and the squares anticommute.

Consider a rectangle for which the resulting complex is nonzero and has no such contraction. Let $[x]$ denote the largest integer $j$ with $x\succ j$. Denote the minima and maxima of $[\alpha_i]$ and $[\beta_i]$ on the original rectangle by $a_i,A_i$ and $b_i,B_i$, respectively, using $A_i$ without argument for the maximum. Then $A_i,B_i\ge0$ and
\begin{equation}\label{eq:bands}
        a_i-B_i\ge H_i-1,\qquad A_i-b_i\le H_i+1
\end{equation}
by independence and~\eqref{eq:heights}. Define sets $S_i$ of nonnegative integers $u$ with $a_i<u\le A_i$ as follows. A pair $(i,u)$ with these properties is allowed to be followed by $(i+1,u')$ for $u>0$ if $u'\ge0$ and, for some choice of $n_i$,
\[
 pu'=u+D_i(n_i),\qquad D_i(j)=2A_{s_i}(j)-s_i+c ,
 \qquad a_{i+1}<u'\le A_{i+1}.
\]
Indices are taken modulo $r$. Let $S_i$ consist of the $u$ for which there is a finite sequence of such steps from $(i,u)$ to a pair $(h,0)$, allowing a sequence of length $0$. The rule comes from $p\alpha_{i+1}=\alpha_i+D_i(n_i)$. Define $T_i$ in the same way using $\beta,t$ and $m$.

If $n_i$ is variable, then $S_{i+1}\ne\varnothing$. Indeed for some fixed values of the other indices the larger choice satisfies~\eqref{eq:cut} and the smaller one does not, since otherwise the complex would be contractible. Starting at $i+1$ let $h$ be the first index where the inequality fails. Starting with $0$ at $h$, compute the preceding integers successively by $u=pu'-D_j(n_j)$ up to $i+1$. They separate the two values and are nonnegative since the smaller choice satisfied the preceding inequalities.

In fact $S_i\ne\varnothing$ whenever $H_i>0$. Indeed, if $H_j\le0<H_{j+1}$, then $n_j$ is variable, since otherwise~\eqref{eq:heights} and $v_j\ge p-1-s_j$ give $pH_{j+1}\le H_j+s_j+t_j-(p-1)<p$. Whenever $H_i>0$, $a_i\ge0$ by~\eqref{eq:bands}, so any $u\in S_i$ gives a successor in $S_{i+1}$. Dually $T_i\ne\varnothing$ whenever $H_i<0$. Neither family consists entirely of empty sets. Indeed, if every $S_i$ were empty, then $H_i\le0$ for all $i$ and $H_h=0$ for some $h$. All $n_i$ would then be fixed at $0$ with $v_i\ge p-1-s_i$, giving $\alpha_h+\beta_h\le 2c/(p-1)-1$ by~\eqref{eq:heights}, contrary to~\eqref{eq:cut}. The argument for the $T_i$ is symmetric.

In fact $S_i,T_i$ are nonempty for all $i$. To prove that $S_i\ne\varnothing$ implies $S_{i+1}\ne\varnothing$, it remains to consider $0\in S_i$ with $n_i$ fixed. Here $H_i\le0$, $n_i=0$ and $B_i\le-H_i$ by~\eqref{eq:bands}. If $s_i\ge c$, failure of $\alpha_i\succ0$ implies failure of $\alpha_{i+1}\succ0$, whence $0\in S_{i+1}$. Otherwise $p$ is odd and for every choice
\[
 p(\beta_{i+1}+H_{i+1})
 =\beta_i+H_i+c-s_i+p-1-2v_i
 \le 1+s_i-c\le0 .
\]
Thus $H_{i+1}<0$ since some tuple satisfies~\eqref{eq:cut}. But then $B_{i+1}\ge b_{i+1}+1\ge -H_{i+1}$ since $T_{i+1}\ne\varnothing$ and by~\eqref{eq:bands}, a contradiction. The proof for the $T_i$ exchanges the two sides, replacing $v$ by $(p-1)\one-v$ and $H$ by $-H$.

Now~\eqref{eq:bands} forces $A_i-a_i=B_i-b_i=1$ and $A_i-B_i=H_i$. Thus $S_i=\{A_i\}$ and $T_i=\{B_i\}$. For each choice of $n_i$ let
\[
     \lambda_i=A_i+D_i(n_i)-pA_{i+1}.
\]
The smaller value is nonpositive and the larger nonnegative. Indeed take all indices minimal, then all maximal, in the recurrence for $\alpha$, noting that $[p^{-1}(x+d)]=\lfloor([x]+d)/p\rfloor$ for integral $d$. The same holds for the $m_i$. In particular a fixed choice gives $0$. If $A_i>0$, some choice gives $0$ since $A_i\in S_i$ and $S_{i+1}=\{A_{i+1}\}$.

Suppose $A_i=0$. A fixed $n_i$ is then $0$ and $A_{i+1}=0$ since $D_i(0)<p$. For two choices with higher index $j$ let $\ell=A_{s_i}(j)-A_{s_i}(j-1)$. The two values of $\lambda_i$ are $-x\pm\ell$ with
\[
                x=p(A_{i+1}-j)+p-1-c .
\]
Thus $|x|\le\ell$. Interpolate linearly between the exponents $A_{t_i}(m_i)$ so that the analogue of $\lambda_i$ for $m_i$ vanishes. For either source choice,~\eqref{eq:heights} gives $\lambda_i=2v_i-(p-1)$ with the interpolated $v_i$ still in $[0,p-1]$. Hence $|x|+\ell\le p-1$. This is impossible for $p=2$, and for odd $p$ forces $x=\ell=c$ by the residue of $x$. Thus when $A_i=0$ and $n_i$ is variable the larger choice gives $\lambda_i=0$.

For each tuple let $d_i=[\alpha_i]-A_i$. Then $d_i\in\{0,-1\}$. By the recurrence, if $\lambda_i=0$ then $d_{i+1}=d_i$, if $\lambda_i>0$ then $d_{i+1}=0$, and if $\lambda_i<0$ then $d_{i+1}=-1$. The inequalities~\eqref{eq:cut} on $n$ require $d_i=0$ at all $i$ with $A_i=0$ and impose no condition elsewhere. Such $i$ exist by the finiteness condition in the definition of $S_i$.

If $n_i$ is variable, then the two values of $\lambda_i$ are therefore either negative and zero, or zero and positive. Filter further by the set of indices with $\lambda_i>0$, which can only increase under the differential on the first variable. For odd $p$ this set must be nonempty, since otherwise $p(\alpha_{i+1}-A_{i+1})=\alpha_i-A_i+\lambda_i$ forces $\alpha_i\le A_i$ everywhere. For $p=2$, starting at $A_i=0$ and following fixed indices gives only zero values of $A_j$. There can be no first variable index by the preceding argument for $p=2$. This contradicts $A_i-a_i=1$.

In a nonzero successive quotient take an index $j$ with $\lambda_j>0$ and let $i$ be the last index before $j$ in cyclic order with $A_i=0$. The first variable $n_h$ starting at $i$ has values of $\lambda_h$ negative and zero, since $A_h=0$. Thus $h<j$ in this order. Its two choices can be exchanged freely. Indeed there is no further condition on $d$ until after $j$, and $\lambda_j>0$ gives $d_{j+1}=0$, determining all subsequent values up to $h$. Reversing the differential at $n_h$ therefore gives a contracting homotopy. This proves the required acyclicity.
\end{proof}

\subsection{Application to blocks}
\begin{proof}[Proof of Theorem~\ref{th:singer}]
Since $E_0$ is cyclic and $k$ is algebraically closed, $\HH^2(E_0,k^\times)=0$. Thus it follows from~\cite[Theorem~6.14.1]{Linck} that $\bar B_Q$ is Morita equivalent to $k[V\rtimes E_0]$. If $E_0=1$, Theorem~\ref{th:cyclicstep} applies since $Q<P$.
Assume $E_0\ne1$. For $p=2$, by Ardito and McKernon~\cite[Theorem~1.2]{AM}, either the two blocks are Morita equivalent or \textup{(ii)} holds. Indeed in the latter case the action is transitive on
$V\setminus\{1\}$ and $|V|\ge4$ since $E_0\ne1$. The argument treats the latter in all characteristics. For $\mathrm{SL}_2(q)$ itself the Kessar--Linckelmann refinement was proved in~\cite[Theorem~1.1]{HLZ}. It remains to lift an arbitrary invariant stable equivalence of Morita type.

Let $G_0=\mathrm{SL}_2(q)$, with upper triangular subgroup $H_0$. Every eigenvalue of a generator of $E_0$ on $V$ has order $|E_0|>p^{r-1}-1$ by freeness. Hence the action is multiplication by the subgroup of squares of $\FF_q^\times$. Each block of $kH_0$ is isomorphic to $k[V\rtimes E_0]$, since the central kernel of the torus action has order $\gcd(2,e)$ and the characters of the torus inflate to $H_0$.

By Lemma~\ref{alt:induction}, restriction from each block of
full defect to the block of $kH_0$ with the same central
character induces a stable equivalence of Morita type.
Indeed restriction is given by the dual of the bimodule in that
lemma.

For upper translations $u(a)$ set
\[
                   x_i=-\sum_{a\in\FF_q^\times}a^{-p^i}u(a).
\]
On the tensor product of the $p^i$-Frobenius twists of the $s_i$th symmetric powers of the natural module these act as the respective raising operators. Indeed summation selects the exponent $p^i$ in the expansion by base-$p$ digits. The tuple $(p-1,\ldots,p-1)$ gives the regular module on $V$, since the successive nonzero powers of the operator on each factor take the lowest weight vector to distinct basis vectors multiplied by the nonzero scalars $(p-1)!/(p-1-j)!$ for $1\le j<p$. This verifies the presentation of $kH_0$ used above. The arrows of character $2$ connect all characters of a given parity for odd $p$ and all characters for $p=2$. Thus these are precisely the blocks.

By Lemma~\ref{alt:digit} these tensor products give all simple
$kG_0$-modules. The tuple $(p-1,\ldots,p-1)$ gives the projective
Steinberg module, and for each central character the other
simples with that character form one block of full defect.
For such a tuple $s$ the lowest weight vector has character
$-\sum_i s_i p^i=-e w_0(s)$. The monomials in the raising
operators with exponents at most $s_i$ in each position take
this vector to a basis. Thus the restriction is $W_s$.

By Carlson and Rouquier~\cite[Theorem~3.2]{CaR}, any stable equivalence of Morita type in the statement differs from restriction in case \textup{(ii)}, or from a Morita equivalence when the blocks are Morita equivalent, by a Morita self-equivalence of $\bar B_Q$ and a common power of the syzygy functor. It therefore suffices to lift the stable images of the simple modules under restriction or under the Morita equivalence, invariantly under all semilinear Morita self-equivalences preserving that set of images. Indeed, one can then apply the Morita self-equivalence of $\bar B_Q$ and shift the complexes, conjugating the action by the same self-equivalence. In the Morita case take the simple modules themselves.

In case \textup{(ii)} the block of $kH_0$ is basic. Thus a semilinear Morita self-equivalence is induced by a semilinear automorphism. In the presentation by the vertex idempotents and the arrows corresponding to the $x_i$, both the relations and the differentials of the complexes are defined over $\FF_p$. After composing with an automorphism on coefficients and an inner automorphism, suppose that the automorphism is $k$-linear and permutes the chosen primitive idempotents. In the associated graded algebra for the radical filtration the arrows $a\to a+2p^i$ end at distinct vertices. The permutation of the indices $i$ of these arrows is independent of $a$. Indeed for each pair of distinct indices the two paths of length $2$ obtained by taking the corresponding arrows in either order are equal and nonzero in the algebra. Independence of monomials forces the images of opposite sides to have the same index. For each $i$ there is a $j\ne i$ and translation by $2p^j$ generates the group of translations of the block. The vertex map is therefore $a\mapsto b+p^j a$ with directions rotated by $j$. Conjugating by a unit in the span of the vertex idempotents makes the scalars for the arrows of index $0$ constant by taking a root of their product. The relations with the arrows of index $0$ then force the scalars to be constant for each other index as well.

Each $W_s$ has simple head and dimension below $q$, so preservation of the set of stable images means preservation up to actual isomorphism. In the associated graded module the least positive exponent of $x_i$ annihilating the generator is $s_i+1$, since the relations are homogeneous. This forces the same rotation of the tuples. The characters of the generators then give $b=0$. Rotating the indices permutes the factors of each complex with the usual signs. Multiplying the variables by nonzero scalars gives isomorphic complexes by rescaling the summands using the monomials in those scalars with exponents $A_s(n)$.

Finally an automorphism inducing the identity on the associated graded algebra can be joined to the identity by conjugating by $x_i\mapsto z x_i$ for all $i$ and extending the family to $z=0$. It fixes each lift up to isomorphism. Indeed by Proposition~\ref{prop:binary} and Proposition~\ref{prop:genorth} these objects are the images of simple modules of a derived equivalence as in Section~\ref{sec:realize}. The associated one-sided tilting complex is rigid, so its isomorphism class is constant along this connected family by openness of its orbit on fixed terms, as in the tangent space calculation of Section~\ref{sec:ends}. Here each term stays fixed since the idempotents do, and a degree-$d$ correction to an arrow acquires the factor $z^{d-1}$ under scaling by $z$. The same rigidity argument applies to each summand. Conjugating by the derived equivalence therefore gives an equivalence fixing each indecomposable projective, hence also each simple module, as is seen by taking morphisms from all shifts of the indecomposable projectives. This proves the required invariance.

For the global assertion apply Theorem~\ref{th:remove}. On $P/Z\iso[P,E]$ the induced inertial quotient is $E$, which acts faithfully there. Each nontrivial proper subgroup of this defect group has trivial pointwise stabiliser, so Theorem~\ref{th:cyclicstep} treats all intermediate steps there. The lifting result just proved applies at the trivial subgroup. The case $[P,E]=1$ already follows from Theorem~\ref{th:remove}.
\end{proof}

\section{Blocks in characteristic \texorpdfstring{$2$}{2}}\label{sec:two}
\begin{thm}\label{th:two}
Suppose that $p=2$. Then condition~\eqref{eq:strong} holds for all blocks with abelian defect groups. In particular the Kessar--Linckelmann refinement holds for these blocks.
\end{thm}

Apply the classification of Eaton, Kessar, K\"ulshammer and Sambale~\cite[Theorem~6.1]{ar13055778}. The condition $P=[P,E]$ will be used in comparing the cohomology rings in case \textup{(iv)}. For the Ree and Conway groups the argument requires invariance under the simultaneous action of automorphisms of the group and of the field.

\subsection{The Ree and Conway groups}
Write $L=\mathrm{SL}_2(8)$ and $R=L\rtimes C_3$ where $C_3$ acts by field automorphisms. Then $R\simeq{}^2G_2(3)$. For $P$ the upper unipotent group one has
\[
 N=\Norm_R(P)=P\rtimes E,\qquad \Cent_R(P)=P,\qquad
 E=\FF_8^\times\rtimes\operatorname{Gal}(\FF_8/\FF_2).
\]
The same group $N$ occurs as the Sylow normaliser in $J_1$~\cite[Section~6.2.3]{ar10101378}. Its group algebra is a single block, since $\Cent_N(P)=P$.

\begin{lem}\label{lem:model}
Let $D$ be the principal block of $kR$. Then there is a normalised splendid Rickard complex $Y$ from $kN$ to $D$ whose isomorphism class is fixed by $\Frob$ and by twisting the actions by any linear character of $R/L$ on the left and its restriction to $N$ on the right.
\end{lem}
\begin{proof}
For $L$, the proof of Theorem~\ref{th:singer} gives a complex invariant under both the field automorphism of $L$ and $\Frob$ on coefficients. Indeed the inertial quotient has order $7$ and acts freely on $P\setminus\{1\}$. At the trivial subgroup that theorem gives an invariant lift. The other proper subgroups have trivial pointwise stabiliser in the inertial quotient. Thus Theorem~\ref{th:reduce} gives a normalised complex. Since $|R:L|=3$, one can extend the action and induce as in Section~\ref{sec:extension}. By Lemma~\ref{lem:action} the extension with this action on $kP$ is unique up to isomorphism and is invariant under $\Frob$. The calculation of the Brauer construction in that section gives the required normalisation on the principal block. In the induction from
$(L\times \Norm_L(P))\DD N$ the product of the character on the left and its inverse on the right is trivial on this subgroup. Thus the induced complex is unchanged on twisting the two actions in this way. The characters preserve the principal block, since both blocks have maximal Brauer pair $(P,1)$. Both invariances therefore hold after multiplication by the block idempotents and removal of contractible summands.
\end{proof}

\begin{lem}\label{lem:Rmodel}
Let $b$ be a block of $kG$ Puig equivalent to $D$. Then $b$ satisfies~\eqref{eq:strong} with a single complex invariant under $\mathcal{A}(G,b,P)$.
\end{lem}
\begin{proof}
First consider a splendid Morita self-equivalence of $D$. By~\cite[Corollary~8.8]{ar231210258}, its indecomposable bimodule $U$ has vertex $\DD_\varphi P$ for an automorphism $\varphi$ of $P$ normalising $E$. But $E$ is self-normalising in $\mathrm{GL}_3(2)$, since its characteristic subgroup of order $7$ acts by field multiplication and has normaliser $E$. Thus the vertex may be taken to be $\DD P$.

The Brauer quotient $U(\DD P)$ is an indecomposable projective for
$\Norm_{R\times R}(\DD P)/\DD P\iso P\rtimes E$.
Over $kP$ it has rank~$1$, since it induces a Morita self-equivalence of the local basic algebra $kP$ by~\cite[Theorem~8.5]{ar231210258}. Its head is consequently a linear character of $E$. All such characters extend to $R$, since $[E,E]=C_7$ and $E/C_7\simeq R/L$. The regular bimodule twisted on the right by an appropriate linear character has the same Brauer quotient at $\DD P$. By the Brou\'e correspondence $U$ is isomorphic to this twist.

Now let $M$ induce a Puig equivalence from $D$ to $A=kGb$. Choose the isomorphism between the two defect groups given by a vertex of $M$. Denote by $M_P$ the bimodule inducing the resulting equivalence of the Brauer correspondents as in Lemma~\ref{lem:top}. Consider the complex
\[
                       M\otimes_D Y\otimes_{kN} M_P\dual .
\]
After removal of contractible summands the complex is normalised by~\eqref{eq:comp}. Let $\gamma\in\mathcal{A}(G,b,P)$ act on $A$ and let only its field automorphism act on $D$. Then $\via{\gamma}{M}$ is isomorphic to $M\otimes_D U$ for the splendid Morita self-equivalence $U=M\dual\otimes_A\via{\gamma}{M}$ of $D$. Thus $\via{\gamma}{M}$ is obtained from $M$ by multiplying the right action by a linear character $\lambda$ of $R/L$. The Brauer construction and induction to the normalisers then give the right action on $M_P$ multiplied by $\lambda|_N$. Here conjugating the chosen maximal Brauer pair for $M$ gives an isomorphic induced module. In the tensor product these changes amount to multiplying the two actions on $Y$ by $\lambda^{-1}$ and $\lambda^{-1}|_N$, respectively. Lemma~\ref{lem:model} gives invariance under this change and under the field automorphism.
\end{proof}

\subsection{Nilpotent covers and products involving blocks with Klein four defect groups}

\begin{prop}\label{prop:two-structural}
Let $p=2$ and suppose that $G,b,P$ satisfy conditions \textup{(i)}--\textup{(iii)} of Theorem~\ref{th:main}.
In cases \textup{(iii)} and \textup{(iv)} of Eaton, Kessar, K\"ulshammer and
Sambale~\cite[Theorem~6.1]{ar13055778}, the block $b$ satisfies~\eqref{eq:strong}.
In case \textup{(iv)} $P\iso C_2\times C_2$.
\end{prop}
\begin{proof}
Apply the classification to the lift of $b$ over the complete discrete
valuation ring of a splitting $2$-modular system with residue field $k$. Morita equivalences there reduce to
Morita equivalences over $k$ by reducing the bimodules and their tensor identities.

In case \textup{(iii)} the lift is covered by a nilpotent block of a group containing
$G$ as a normal subgroup. This is precisely the normal sub-block hypothesis
of Puig~\cite[\S3.1, Corollary~4.3]{Puig11}. It requires only nonzero product
of the block idempotents. Thus the lift is inertial. By
\cite[\S\S2.12, 2.16]{Puig11} this gives a basic Morita equivalence with
the block lifting $e$ of $I=\Norm_G(P,e)$. It gives a Morita bimodule with
endopermutation source over $k$ as well. Indeed reduction preserves the
direct summand decomposition of the induced module and the source stays indecomposable since its endomorphism
lattice is a permutation lattice. In fact orbit sums show that the endomorphism algebra of the source over the vertex reduces onto the corresponding algebra over $k$, so the latter is local.
The vertex still has order $|P|$ by the Morita tensor identity and the vertex
of the regular bimodule of $kGb$. Here $e(kHc)e=kIe$, and $e$ is a full idempotent of $kHc$ since the
distinct $H$-conjugates of $e$ are orthogonal with sum $c$. Applying the Morita equivalence given by
this idempotent amounts to induction on the right and preserves the source by the same
vertex argument. Now Lemma~\ref{lem:inertial} gives condition~\eqref{eq:criterion}
of Theorem~\ref{th:criterion} for $\mathcal{A}(G,b,P)$.

In case \textup{(iv)} the Morita equivalent block is a product on $L_0\times L_1$, with
$L_0$ abelian and the second block having a Klein four defect group. The classification
gives an isomorphism $P\iso U\times C_2^2$, where $U$ is the Sylow $2$-subgroup
of $L_0$. To prove that $U=1$, compare cohomology in degrees $1$ and $2$.

Write $R(P)=\HH^*(P,k)_{\mathrm{red}}$, where the subscript denotes quotient by
the nilradical. Linckelmann~\cite[Theorem~1.1]{LinckHH} gives a graded isomorphism
\[
              \operatorname{HH}^*(kGb)_{\mathrm{red}}\iso R(P)^E .
\]
Indeed the block cohomology is $\HH^*(P,k)^E$ since all fusion maps between
subgroups of the abelian group $P$ extend to automorphisms of $P$ by saturation.
Taking invariants is exact since $|E|$ is odd. The left side is Morita
invariant since the induced equivalence on bimodules preserves the regular bimodule and Yoneda products.

Let $W=R(P)_1$. By the cohomology of cyclic groups and the K\"unneth formula, $W$ has an
$\FF_2$-form and its dimension is the number of cyclic direct factors of order
$2$ in a decomposition of $P$ into cyclic factors. The factors of higher order
contribute polynomial generators in degree $2$, their generators of degree $1$
being nilpotent. In particular
\[
 R(P)_2=W\cdot W+
       \operatorname{im}\bigl(\operatorname{Ext}^1_{\Z}(P,k)\longrightarrow R(P)_2\bigr).
\]
Here the natural map takes abelian extensions to their cohomology classes.
On a cyclic factor of order $2^n$ the extension by $C_2$ with middle group
$C_{2^{n+1}}$ gives a generator of degree $2$ after extending coefficients,
as it remains nonsplit on the involution.

Since $P=[P,E]$, the norm $\sum_{s\in E}s$ is zero on $P$ by coprime action.
By additivity it is zero on $\Hom(P,k)$ and $\operatorname{Ext}^1_{\Z}(P,k)$.
Exactness of invariants therefore gives
\[
                 W^E=0,\qquad R(P)_2^E=(W\cdot W)^E .
\]
For the product block the inertial quotient acts trivially on $U$ and has
order $1$ or $3$ on $C_2^2$. Equality in degree $1$ forces order $3$
and excludes cyclic factors of order $2$ in $U$. Hence $\dim W=2$.
The image of $E$ on its $\FF_2$-form is then the subgroup of order $3$
of $\mathrm{GL}_2(2)$, up to conjugacy. Its two eigencharacters are nontrivial
and inverse to one another. Hence $\dim_k(W\cdot W)^E=1$. For the product block the
Klein four factor already gives an invariant quadratic form, and every
cyclic factor of $U$ gives a further independent invariant of degree $2$.
Thus $U=1$. The Klein four argument of Section~\ref{sec:cyclic} and
Theorem~\ref{th:criterion} prove~\eqref{eq:strong}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:two}]
Apply Theorem~\ref{th:main}. By~\cite[Theorem~6.1]{ar13055778} and Proposition~\ref{prop:two-structural} it suffices to treat cases \textup{(i)} and \textup{(ii)} of that classification. In \textup{(i)} the central character of the principal block is faithful, whence $G$ is simple. For $G=\mathrm{SL}_2(2^a)$ the proof of Theorem~\ref{th:singer} gives a complex invariant under $\mathcal{A}(G,b,P)$. For $G={}^2G_2(3^{2m+1})$, $m\ge1$, the principal block is Puig equivalent to $D$ by the result of Landrock--Michler and Okuyama in~\cite[Theorem~1.6]{KMN11}. In \textup{(ii)} the nonprincipal block of $\mathrm{Co}_3$ with defect group of order $8$ is also Puig equivalent to $D$ by~\cite[Corollary~1.7]{KMN11}. Apply Lemma~\ref{lem:Rmodel} in both cases.

It remains to treat $J_1$. Here $\operatorname{Out}(J_1)=1$~\cite[Table~5.3f]{GLS98}, so it suffices to give a complex invariant up to isomorphism under $\Frob$. Craven and Rouquier~\cite[Theorem~4.36(a), preprint Theorem~4.33, and Section~6.2.3]{ar10101378} give a splendid Rickard equivalence for the principal block over $\Z_2$. Their $B_0(G)$ is the principal block of $\Z_\ell G$ by~\cite[Section~2.3]{ar10101378}, and for $J_1$ they use two perverse equivalences over $\FF_2$. Reduce and extend scalars to $k$. The isomorphism class of the resulting complex is fixed by $\Frob$, also after removal of contractible summands and the normalisation of Lemma~\ref{lem:top}. This proves~\eqref{eq:strong} in the last case.
\end{proof}

\section{Some simple quotients at odd primes}\label{sec:odd}

\begin{thm}\label{th:rankone}
Let $p$ be odd and let $G$ be a quasisimple group with $p'$-centre and simple quotient $\mathrm{PSL}_2(q)$, $\vphantom{G}{}^2B_2(q)$ or $\vphantom{G}{}^2G_2(q)$. Let $b$ be a block of $kG$ with abelian defect group $P$. Then~\eqref{eq:strong} holds with a single complex invariant under $\mathcal{A}(G,b,P)$.
\end{thm}
\begin{proof}
By Section~\ref{sec:cyclic} the assertion holds for cyclic defect groups. A quotient by a central $p'$-subgroup induces an isomorphism on Sylow $p$-subgroups.

First take $\mathrm{PSL}_2(q)$. For odd $p$ not dividing $q$ a split or nonsplit cyclic torus contains a Sylow $p$-subgroup, by the order formula. If $q$ is a power of $p$, $G$ is $\mathrm{SL}_2(q)$ or its central quotient. Indeed the factor of order $3$ in the Schur multiplier at $q=9$ is excluded by the hypothesis on the centre~\cite[Theorem~6.1.4 and Tables~6.1.2 and~6.1.3]{GLS98}. By Lemma~\ref{alt:digit}, every block of positive defect in this special linear group has full defect.

The normaliser of the upper unitriangular subgroup consists of the upper triangular matrices and acts on that subgroup by squares, and the centraliser is the product of the unipotent group and the scalar matrices. Thus the inertial quotient has order $(q-1)/2$ and acts freely on nonzero elements. For $q=p$ use cyclicity. Otherwise Theorems~\ref{th:reduce} and~\ref{th:singer} give a complex invariant under $\mathcal{A}(G,b,P)$. In the projective quotient the block algebra is the corresponding block of $\mathrm{SL}_2(q)$ with trivial central character. Thus the Morita equivalence hypothesis is unchanged.

For the Suzuki groups all Sylow subgroups of odd order are
cyclic by Section~\ref{sm:one}. For $\,{}^2G_2(q)$ with
$q\ge27$ the same subsection gives cyclicity for $p>3$.
For $p=3$ the multiplier is trivial, and every block of positive
defect has a nonabelian Sylow subgroup as defect group. This
excludes the remaining case. The derived subgroup at $q=3$ is
$\mathrm{PSL}_2(8)$, treated above.
\end{proof}

\begin{cor}
The Kessar--Linckelmann refinement holds for every block with an abelian defect group of a finite group all of whose nonabelian simple sections belong to the families in Theorem~\ref{th:rankone}.
\end{cor}
\begin{proof}
Combine Corollary~\ref{cor:sections} with Theorems~\ref{th:two} and~\ref{th:rankone}.
\end{proof}

\subsection{Principal blocks with a Sylow subgroup of order \texorpdfstring{$9$}{9}}
Let $p=3$. Puig equivalences give~\eqref{eq:strong} for several blocks from the corresponding result for principal blocks. In each case the argument proves invariance under the field automorphisms without requiring the Puig equivalence to be defined over the prime field.

\begin{prop}\label{prop:sd}
Let $G$ be $M_{11}$, $M_{23}$ or $\mathrm{HS}$ and let $b$ be its principal block. Then~\eqref{eq:strong} holds with a single complex invariant under $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
The Sylow $3$-subgroup $P$ is elementary abelian of order $9$ and the group $E$ induced on $P$ by $H$ is semidihedral of order $16$~\cite[Sections~5.1 and 5.6]{ar10101378}. This is a self-normalising subgroup of $\mathrm{GL}_2(3)$. Indeed its unique cyclic subgroup of order $8$ acts by field multiplication and has normaliser $\Gamma\mathrm{L}_1(9)$ of order $16$. Thus any automorphism stabilising $P$ can be composed with conjugation by a suitable element of $H$ so that it fixes $P$ pointwise.

Such an automorphism $\alpha$ acts by inner automorphisms on both principal block algebras. For the first take
\[
                  z=\sum_{gP\in G/P}\alpha(g)g^{-1}b.
\]
The sum is well defined and $\alpha(x)z=zx$ for $x\in G$. Multiplication by the element $\sum_{gP}g\alpha(g)^{-1}b$ gives a central element of augmentation $|G:P|^2\ne0$, hence a unit since the centre is local. The same proof works in $H$. Consequently twisting by these group automorphisms preserves the isomorphism class of any complex of bimodules. As for $J_1$, use the splendid Rickard equivalence over $\Z_3$ given in~\cite[Sections~2.3 and~4.4, Theorem~4.36(a)]{ar10101378}. Reduce, extend scalars and normalise by Lemma~\ref{lem:top}.
\end{proof}

\subsection{Principal blocks with inertial quotient \texorpdfstring{$Q_8$}{Q8}}
Let $R$ be $M_{10}$ or $\mathrm{PSL}_3(4)$, $D$ its principal block algebra over $k$, and
\[
             N=\Norm_R(P)=P\rtimes E,\qquad \Cent_R(P)=P,\qquad E=Q_8 .
\]
Here $P$ is again an elementary abelian Sylow $3$-subgroup of order $9$~\cite[Sections~5.1 and 5.4]{ar10101378}. The Sylow subgroups intersect trivially in pairs. In $M_{10}$ these are the Sylow subgroups of $L=\mathfrak{A}_6=\mathrm{PSL}_2(9)$, and the assertion follows from the unique fixed point on the projective line. In $\mathrm{PSL}_3(4)$ use the images of $\operatorname{diag}(1,\omega,\omega^2)$ and a $3$-cycle of the coordinates, where $\omega$ has order $3$. These generate $P$. The centraliser in $R$ of the image of the diagonal matrix has order $9$, by allowing cyclic permutation of its three eigenlines and dividing the torus in $\mathrm{SL}_3(4)$ by the centre. The free action of $E$ is transitive on the nonzero vectors, so every nonidentity element of $P$ has centraliser $P$.

Write $U_P$ for the bimodule for the normaliser obtained from a bimodule $U$ inducing a Puig equivalence from $D$ to itself, as in Lemma~\ref{lem:top}. It is a Morita self-equivalence of $kN$.

\begin{lem}\label{lem:TI}
Modulo projective bimodules,
\[
                         \Res_{N\times N}^{R\times R} U\iso U_P .
\]
As a functor on $kN$-modules, $U_P$ acts by twisting by an automorphism of $N$ induced by some $\varphi\in \Norm_{\mathrm{GL}(P)}(E)$ followed by tensoring with a linear character $\chi$ of $E$. For every $D$-module $T$ one has
\[
             \Res_N^R (U\otimes_D T)\iso U_P\otimes_{kN}\Res_N^R T
                      \quad\text{in the stable category}.
\]
\end{lem}
\begin{proof}
A vertex of $U$ is $\DD_\varphi P$ with $\varphi$ as stated by~\cite[Corollary~8.8]{ar231210258}. In the Mackey decomposition of the restriction of the permutation module induced from $\DD_\varphi P$ all terms outside $N\times N$ are projective, by trivial intersections. The remaining term is induced from $\DD_\varphi P$ to $N\times N$. On restriction to $P\times P$ it is a sum of transitive permutation modules with stabilisers the conjugates of $\DD_\varphi P$. These modules are indecomposable since $P\times P$ is a $p$-group and their fixed spaces have dimension $1$. Thus every nonprojective summand has a vertex of order $|P|$. The normaliser of $\DD_\varphi P$ in $R\times R$ lies in $N\times N$. Thus the direct sum of the nonprojective summands is isomorphic to $U_P$ by the Brou\'e correspondence and the induction argument in Lemma~\ref{lem:top}.

Extend $\varphi$ by conjugation on $E$ to an automorphism of $N$. After twisting the right action on $U_P$ by the inverse automorphism, the vertex is $\DD P$ and the Brauer quotient there is projective over $k[P\rtimes E]$, free of rank~$1$ over $kP$, just as in Lemma~\ref{lem:Rmodel}. Its head gives the character $\chi$. Indeed the regular bimodule with the left action multiplied by $\chi$ has the same Brauer quotient, so the Brou\'e correspondence applies. Finally the augmentation kernel of $k[R/N]$ is projective, since $P$ has one fixed point and acts freely elsewhere. Hence $\Ind_N^R\Res_N^R T$ is $T$ plus projectives. Tensoring the restriction formula with $\Res_N^R T$ gives the last assertion.
\end{proof}

As in Lemma~\ref{lem:Rmodel}, it suffices to construct a normalised splendid Rickard complex fixed up to isomorphism by $\Frob$, say $Y$ from $kN$ to $D$ satisfying
\begin{equation}\label{eq:puig}
                    U\otimes_D Y\hs Y\otimes_{kN} U_P
                        \quad\text{for every such } U .
\end{equation}
Indeed, for a Puig equivalence $M$ from $D$ to $A$ take $M\otimes_D Y\otimes_{kN} M_P\dual$. The twist of $M$ by any $\gamma\in\mathcal{A}(G,b,P)$ acting on $A$ and by its field automorphism on $D$ is isomorphic to $M\otimes_D U$, for some $U$, and the corresponding bimodule for the normalisers is isomorphic to $M_P\otimes_{kN} U_P$, by~\eqref{eq:comp} and the induction in Lemma~\ref{lem:top}, using the two isomorphisms in the maximal pairs to view the three defect groups as copies of $P$. Equation~\eqref{eq:puig} gives cancellation.

\begin{lem}\label{lem:mten}
Let $b$ be a block of $kG$ Puig equivalent to the principal block of $M_{10}$. Then~\eqref{eq:strong} holds for $b$ with a single complex invariant under $\mathcal{A}(G,b,P)$. In particular this holds for the principal block of $M_{22}$.
\end{lem}
\begin{proof}
The Puig equivalence for $M_{22}$ is stated by Craven and Rouquier~\cite[Section~5.4.3]{ar10101378} and proved in Appendix~\ref{app:three}. Let $R=M_{10}=L.2_3$. The two linear characters $1,\varepsilon$ of $R/L$ lie in $D$, since $\Cent_R(P)=P$ gives only one block of full defect. The simples in $D$ have dimension at most $8$. Indeed the simples of the principal block of $L$ have dimensions $1,3,3,4$~\cite[Section~5.3.2.1]{ar10101378}, and induction from $L$ gives the bound by Clifford theory.

Apply Lemma~\ref{lem:TI} to $1$ and $\varepsilon$. Both images under $U$ are simple and have dimension congruent to $1$ modulo $9$, since their restrictions are isomorphic in the stable category to linear characters. They must therefore be the two linear characters, in some order. Consequently $\chi$ extends to $R$, and taking the ratio of the two characters on $E$ shows that $\varphi$ preserves the kernel $C_4$ of $\varepsilon|_E$. Its normaliser in $\mathrm{GL}_2(3)$ is $\Gamma\mathrm{L}_1(9)$, since this $C_4$ generates the field algebra. Every element of this normaliser is induced by an automorphism of $L$ preserving $P$, using projective diagonal and field automorphisms. These normalise $R$ in $\Aut(L)$ since $\operatorname{Out}(L)$ is a Klein four group~\cite[Section~5.3.2.3]{ar10101378}. Hence $U$ is obtained by twisting by a group automorphism and tensoring with a linear character of $R$. Indeed these give a bimodule with the same vertex and Brauer quotient there, which determine $U$ up to isomorphism.

For $L$ take the complex from the proof of Theorem~\ref{th:rankone}, invariant under $\Aut(L)_P$ and $\Frob$. Extend across $R/L$ by Section~\ref{sec:extension}. Every element of $\Aut(L)_P$ normalises $R$ and $N$.
It carries the extension in Lemma~\ref{lem:action} to an
extension with the same natural action on $kP$. Here the argument uses
the isomorphism between the original complex and its twist
as in the proof of that lemma. Uniqueness there gives
invariance of the extension, also under $\Frob$. Induction
and projection therefore preserve both invariances and give invariance under twisting the two actions by $\varepsilon$ and $\varepsilon|_N$, respectively, by the same induction argument as in Lemma~\ref{lem:model}. This is~\eqref{eq:puig}.
\end{proof}

\begin{lem}\label{lem:psl34}
Let $b$ be a block of $kG$ Puig equivalent to the principal block of $\mathrm{PSL}_3(4)$ in characteristic $3$. Then~\eqref{eq:strong} holds for $b$ with a single complex invariant under $\mathcal{A}(G,b,P)$.
\end{lem}
\begin{proof}
Now $R=\mathrm{PSL}_3(4)$. Restriction $F={}_{kN}D_D$ gives a stable equivalence of Morita type. Indeed $F\otimes_D F\dual$ is $kN$ modulo projectives by Lemma~\ref{lem:TI} with $U=D$. For the other product multiply $kR\otimes_{kN}kR$ on both sides by the principal block idempotent. This tensor product is induced from the module $k[R/N]$ for the diagonal copy of $R$. Hence projectivity of the augmentation kernel gives $D$ modulo projectives.

Use the perverse equivalence of~\cite[Sections~3.1.2 and 5.4.1]{ar10101378}. The images of the five simple $D$-modules in $D^b(kN\text{-}\mathrm{mod})$ form a simple-minded collection. They represent the Green correspondents since their terms outside degree $0$ are projective. These are the stable images under $F$, by trivial intersections. Among the five correspondents only the trivial module is simple. Indeed the other four have radical layers, in the notation of that calculation,
\[
                  5/(1\oplus i)/5\quad(i=2,3,4),\qquad
                  (2\oplus3\oplus4)/5^{\oplus2}/(2\oplus3\oplus4).
\]
The perversity is $0$ on the trivial module, $2$ on the unique simple module of dimension $2$, labelled $5$, and $3$ on the other linear characters. Any semilinear exact equivalence preserving these strata preserves the collection. The construction uses injective hulls and largest submodules with composition factors in specified sets, which commute up to isomorphism with such an equivalence.

Apply Corollary~\ref{cor:green} to $F$ with $\Frob$ acting on coefficients. Take $Y$ minimal with inverse giving this collection. It is already normalised, since $F(\DD P)$ is $kP$ with the action of $\Norm_{N\times R}(\DD P)$ given by multiplication and diagonal conjugation. By Lemma~\ref{lem:TI}, $U_P$ preserves the set of stable images of simples, and hence fixes the trivial module by the list. It thus preserves the three strata and the collection. Moreover
\[
                   F\otimes_D U\iso U_P\otimes_{kN} F
                   \qquad\text{modulo projective bimodules}.
\]
Indeed tensor the first isomorphism in Lemma~\ref{lem:TI} on the right with $F$ and use $F\dual\otimes_{kN}F\iso D$ modulo projectives. The two complexes in~\eqref{eq:puig} now are isomorphic modulo projective bimodules and their inverses send the simples of $D$ onto the same set. Composing the first with the inverse of the second gives the regular bimodule in degree $0$ modulo projectives and sends simples to simples. The splitting argument at the end of Proposition~\ref{prop:realize} gives the regular bimodule up to homotopy. This proves~\eqref{eq:puig}.
\end{proof}

\begin{cor}\label{cor:kkw}
The nonprincipal blocks of defect $2$ of $\mathrm{O'N}$, $\mathrm{Suz}$ and $\mathrm{He}$ at $3$ satisfy~\eqref{eq:strong}.
\end{cor}
\begin{proof}
By Section~\ref{sec:cyclic} it suffices to assume that the defect group is elementary abelian of order $9$. For the cited Puig equivalences take a splitting $3$-modular system with residue field $k$ and reduce the bimodules and their tensor identities to $k$. For the first two groups apply Lemma~\ref{lem:psl34} to the Puig equivalences in~\cite[Corollary~0.3 and pp.~201--203]{KKW02} and~\cite[Theorem (ii)]{KKW04}, respectively. For $\mathrm{He}$ use the Puig equivalence with its own correspondent in~\cite[Theorem (i)]{KKW04}, then Lemma~\ref{lem:inertial} and Theorem~\ref{th:criterion}.
\end{proof}

\section{Alternating groups and their covers at odd primes}\label{sec:alternating}

\providecommand{\altCl}{\mathrm{Cl}}
\providecommand{\altst}{\mathbin{\widehat\otimes}}
\providecommand{\altcont}{\operatorname{cont}}
\providecommand{\altev}{\bar 0}
\providecommand{\altod}{\bar 1}

\begin{thm}\label{th:alternating}
Let $p$ be odd. Then the sufficient condition at the end of Theorem~\ref{th:main} holds for all simple quotients isomorphic to an alternating group.
\end{thm}

Huang~\cite[Theorem~1.1]{AltH} proves the refined conjecture for blocks of alternating groups with nontrivial abelian defect groups. Du and Huang~\cite[Theorem~1.10]{AltDH} do so for RoCK blocks of the double covers of weight $d$ with $0<d<p$. For spin blocks, Brundan and Kleshchev~\cite[Section~16]{ar220314149} give equivalences over an algebraically closed field which allow a change of core. The argument requires splendid Rickard complexes invariant under both Frobenius and conjugation by an odd permutation. For the alternating groups use the complexes of Lemma~\ref{lem:alt-fold}. For the double covers the first step is to determine the action of Frobenius on the bimodules which give the change of core.

Write $\ell=(p-1)/2$. By Section~\ref{sec:cyclic} it suffices to suppose that the defect group $P$ is noncyclic. The Schur multiplier of $\mathfrak{A}_n$, $n\ge5$, is cyclic of order $2$ except in degrees $6$ and $7$, where it has order $6$~\cite[Definition~6.1.1, Table~6.1.3 and Theorem~6.1.4]{GLS98}. In these two degrees necessarily $p=3$. Since $\Zent(G)$ is a $p'$-group, it still has order at most $2$. Theorem~\ref{th:rankone} applies to $\mathfrak{A}_6\iso\mathrm{PSL}_2(9)$. Hence it suffices to take $G=\mathfrak{A}_n$ or $2.\mathfrak{A}_n$ with $n\ne6$. In the second case $b$ is faithful on the central involution. Write $\tG$ for $\mathfrak{S}_n$ or its double cover in which transpositions lift to involutions, respectively, with the convention of~\cite[(5.1.1)]{ar220106870}. An automorphism of $G$ trivial modulo $\Zent(G)$ differs from the identity by a homomorphism to $\Zent(G)$ and hence is trivial by perfectness. Since $\Aut(\mathfrak{A}_n)=\mathfrak{S}_n$ for $n\ne6$, every automorphism of $G$ is induced by conjugation in $\tG$.

In both cases $b$ has weight $d>0$ and $P$ projects isomorphically onto a Sylow $p$-subgroup of $\mathfrak{S}_{pd}$ by~\cite[Section~3]{CK02} and~\cite[Theorems~5.2.7--5.2.8]{ar220106870}. If $d\ge p$, such a Sylow subgroup contains $C_p\wr C_p$. Hence $d<p$ and one may write $P=P_1\times\cdots\times P_d$, where the $P_i$ are cyclic of order $p$ and act on disjoint sets of $p$ letters. In the double cover the inverse image of a $p$-group has a unique Sylow $p$-subgroup, used throughout. Multiplication by a generator of $\FF_p^\times$ on one of these sets gives an odd element of $\Norm_{\tG}(P)$. The argument below shows that $b$ is fixed by $\Frob$ and by $\tG$. For invariance under $\mathcal{A}(G,b,P)$ it will then suffice to prove invariance under $\Frob$ and under simultaneous conjugation on the two groups by one odd element of $\Norm_{\tG}(P)$.

\subsection{Restriction to the subgroup of even permutations}

In the next two lemmas the grading by $\Z/2$ is given by a homomorphism to $\{1,-1\}$. Call its kernel the subgroup of even elements and write $\operatorname{sgn}$ for the homomorphism. For the symmetric groups, their double covers and their subgroups take the sign of the underlying permutation. If $a$ is an even central idempotent and $u$ is an odd group element, then $ua$ is a unit of degree $\altod$ of the summand with identity $a$. The differentials of graded complexes have degree $\altev$ for this grading. A grading shift by $\altod$ interchanges the components and leaves the cochain degree unchanged.

\begin{lem}\label{lem:alt-transfer}
Let $p$ be odd. For $i=1,2$ let $G_i$ be the subgroup of even elements of index $2$ in $\widehat G_i$. Let $a_i$ be a block of $kG_i$ fixed by $\widehat G_i$ and by $\Frob$, with abelian defect group $P_i'$. Set $H_i=\Norm_{G_i}(P_i')$, $A_i=kG_i a_i$, $B_i=kH_i\br_{P_i'}(a_i)$, and $\widehat A_i=k\widehat G_i a_i$. Choose odd $u_i\in \Norm_{\widehat G_i}(P_i')$.

Suppose that $K$ is a Rickard complex of graded bimodules between $\widehat A_1$ and $\widehat A_2$ with the two inverse identities holding by maps and homotopies of degree $\altev$ for the grading. Suppose that the terms of $K$ are $p$-permutation bimodules whose indecomposable summands have vertices of the form $\DD_\varphi Q$, and that $\Frob(K_{\altev})$ is homotopy equivalent to $K_{\altev}$ or $K_{\altod}$ as a complex of $A_1$-$A_2$-bimodules. If $A_2,B_2$ admit a normalised splendid Rickard complex invariant under $\Frob$ and conjugation by $u_2$ on both sides, then $A_1,B_1$ admit one invariant under $\Frob$ and conjugation by $u_1$ on both sides.
\end{lem}

\begin{proof}
For a tensor product of graded bimodules over $\widehat A_i$,
\[
 (V\otimes_{\widehat A_i}W)_{\altev}
     \iso V_{\altev}\otimes_{A_i} W_{\altev}.
\]
Indeed, send $v\otimes w$ with both factors odd to $vu_i^{-1}\otimes u_iw$ and leave the tensors of even elements unchanged. The result is independent of the choice of unit of degree $\altod$ by the relations over $A_i$ and the inverse is induced by inclusion. Applying this to $K$ and its inverse with the dual grading shows that $T=K_{\altev}$ is a Rickard complex. It is splendid by restriction and passage to a summand. Multiplication $x\mapsto u_1 x u_2^{-1}$ gives invariance under simultaneous conjugation. Also $x\mapsto xu_2$ gives an isomorphism from $T_{\operatorname{Ad}(u_2)}$ to $K_{\altod}$, where a subscript denotes precomposition of the right action.

Replace $T$ by a minimal representative. Choose a maximal Brauer pair $(D,e_1\otimes e_2^*)$ of $T$ with projections $P_1',P_2'$, and let $J$ be its stabiliser in $H_1\times H_2$. As in Lemma~\ref{lem:top} and~\cite[Corollary~8.9]{ar231210258}, set
\[
       U=e_1 T(D)e_2,\qquad T_P=\Ind_J^{H_1\times H_2}U .
\]
Then $T_P$ gives a splendid Rickard equivalence between $B_1$ and $B_2$. Indeed the Morita equivalences given by the full idempotents in~\cite[Corollary~8.9]{ar231210258} amount to induction from the stabilisers of $e_i$ to $H_i$. Moreover $e_1T_P(D)e_2\iso U$ with its $J$-action. The maximality of the pair implies that the terms of $U$ are projective over $k[J/D]$. Thus only cosets represented by elements normalising $D$ contribute to the Brauer construction and, after multiplication by $e_1,e_2$, only the coset $J$ remains.

By~\cite[Corollary~8.8(b)]{ar231210258} all maximal Brauer pairs with the given projections are conjugate under $H_1\times H_2$. Thus the isomorphism class of $T_P$ is independent of the choice. Applying Frobenius or automorphisms of the $G_i$ preserving $P_i'$ commutes with the construction, since one can apply the same maps to the chosen pair.

Let $X$ be the given normalised splendid Rickard complex for $A_2,B_2$. Consider
\begin{equation}\label{eq:alt-transfer}
                  T\otimes_{A_2}X\otimes_{B_2}T_P\dual .
\end{equation}
Set $C_i=\Cent_{G_i}(P_i')$. The two isomorphisms of defect groups given by the outer factors are inverse. By~\eqref{eq:comp} the Brauer construction at $\DD P'_1$, multiplied on both sides by $e_1$, is
\[
 U\otimes_{kC_2e_2} kC_2e_2\otimes_{kC_2e_2} U\dual\hs kC_1e_1 .
\]
The middle factor uses the normalisation of $X$. By~\cite[Corollary~8.8(d)]{ar231210258} the isomorphism of defect groups intertwines the actions of the inertial quotients. For an element of $G_1\times H_1$ stabilising the diagonal pair, the two conjugations on $P_1'$ agree. Under the isomorphism of defect groups their common action is induced by an element of $\Norm_{G_2}(P_2',e_2)$. Use this element for both intermediate actions, on the $G_2$ side and on the $H_2$ side. Evaluation is equivariant by~\cite[Theorems~6.7(c) and~8.5]{ar231210258}. Summing over the conjugates of $e_1$ gives the regular bimodule with the action in~\eqref{eq:normal}, as in Lemma~\ref{lem:top}. Thus a minimal representative is normalised.

If $\Frob$ twists $T$ on the right by $\alpha=\operatorname{Ad}(u_2)$, then it twists $T_P$ on the right by $\alpha|_{H_2}$. Duality gives the corresponding twist on the left. By the tensor product relations the effect on~\eqref{eq:alt-transfer} is to replace $X$ by $ {}_{\alpha^{-1}}X_{\alpha^{-1}|_{H_2}}$, which is isomorphic to $X$ up to homotopy. If $\Frob$ preserves $T$, the assertion follows directly. To prove invariance under conjugation by $u_1$, insert conjugation by $u_2$ on both intermediate algebras and use the invariance of $T,X,T_P$.
\end{proof}

Write $\tau(g)=\operatorname{sgn}(g)g$ on either group algebra $k\widehat G_i$.

\begin{lem}\label{lem:alt-grade}
Let $p$ be odd. For $i=1,2$ let $G_i$ be the subgroup of even
elements of index $2$ in $\widehat G_i$ and let $\widehat A_i$
be a block of $k\widehat G_i$ whose idempotent $a_i$ is fixed
by $\tau$. Set $A_i=kG_i a_i$, possibly a sum of blocks. Let
$K$ be a splendid Rickard complex between the $\widehat A_i$
invariant up to homotopy under twisting both actions by $\tau$.
Then its minimal representative admits a grading as in
Lemma~\ref{lem:alt-transfer}, unique up to isomorphism and
interchange of the components. The even component gives a
splendid Rickard equivalence between $A_1$ and $A_2$. Suppose that a
pair of automorphisms of the $\widehat G_i$ preserving the
two sign characters, combined with a power of $\Frob$ and
twists by linear characters, preserves $K$ up to homotopy.
Then it preserves the even component up to isomorphism and
a possible further conjugation on the target by an odd element.
\end{lem}

\begin{proof}
The algebra of chain endomorphisms of the minimal representative is local with residue field $k$. Indeed its quotient by the ideal of null-homotopic endomorphisms is the centre of a block, and this ideal lies in the radical by minimality. Choose a chain isomorphism from the complex with both actions twisted by $\tau$ to $K$ and regard it as a linear operator $q$. Then $q^2$ is a chain automorphism of bimodules. Its residue has a nonzero square root which lifts to $k[q^2]$ since $p$ is odd. Dividing $q$ by this root makes it an involution. Its eigenspaces give the grading.

The symmetrising forms taking the coefficient of the identity have degree $\altev$. Thus for the dual grading the adjunction maps have degree $\altev$. They are homotopy equivalences since the ungraded tensor functors are inverse. Taking the degree $\altev$ components of contractions of their cones gives contractions preserving the grading.

The inverse identities restrict to the even components
by the tensor formula in the proof of Lemma~\ref{lem:alt-transfer}.
In fact for a graded algebra $A$ with a unit in each degree
and graded modules $Y,Z$ on the right and left respectively,
inclusion gives
\[
       Y_0\otimes_{A_0} Z_0\simeq (Y\otimes_A Z)_0 .
\]
Indeed multiplication gives $Y_0\otimes_{A_0} A\simeq Y$,
as one sees in each degree by multiplying by a homogeneous
unit. Here the even components of the graded duals are the
duals of the even components. The terms remain
$p$-permutation bimodules with twisted diagonal vertices by
restriction and passage to summands.

Given another such involution $q'$, conjugation by $q$ takes $q'q$
to its inverse and acts trivially on the residue field of the
endomorphism ring. Thus the residue of $q'q$ is $1$ or $-1$.
After a change of sign if necessary, $1+q'q$ is a unit and
intertwines $q$ and $q'$. The twists by linear characters commute with
$\tau$, as do the group and coefficient automorphisms in the
statement. Transporting the grading by an
isomorphism with any of the twists in the statement therefore
preserves or interchanges the two components up to isomorphism.
In the latter case multiplication by any odd element of the
target group gives the required isomorphism after conjugation.
\end{proof}

\subsection{Blocks of alternating groups}

Let $a$ be a block of $k\mathfrak{S}_n$ covering $b$, and let $c$ be the Brauer correspondent of $a$ in $\Norm_{\mathfrak{S}_n}(P)$. By~\cite[(2.3) and Lemma~2.2]{AltH}, either $b=a+\tau(a)$ with $a\ne\tau(a)$ or $b=a=\tau(a)$. Applying $\br_P$ gives the corresponding alternatives for the normalisers. In particular $b$ is invariant under $\mathfrak{S}_n$ and $\Frob$, since the blocks of $\mathfrak{S}_n$ are defined over $\FF_p$.

In the first case projection to $a$ induces $k\mathfrak{A}_n b\iso k\mathfrak{S}_n a$. Indeed $\tau$ interchanges the two summands and the fixed algebra projects isomorphically onto either of them. The same applies to $c$ in the normaliser. Restrict the splendid Rickard complex obtained by extension of scalars from~\cite[Theorem~7.6]{ar0407205} along these isomorphisms. It is invariant under Frobenius and, by multiplication on both sides, under conjugation by an odd element of $\Norm_{\mathfrak{S}_n}(P)$. Apply Lemma~\ref{lem:top}, whose construction preserves both invariances as in the proof of Lemma~\ref{lem:alt-transfer}.

\begin{prop}\label{prop:alt-ordinary}
Let $G=\mathfrak{A}_n$ with $n\ge5$ and let $p$ be odd. Then the assertion of Theorem~\ref{th:alternating} for $G$ holds.
\end{prop}

\begin{proof}
Suppose that $\tau(a)=a$. Take the self-conjugate Rouquier core
$\sigma$ with levels $c_i=(d-1)(i-\ell)$ as in
Section~\ref{alt:alternating}. Set $r=|\sigma|$ and
\[
                J=(\mathfrak{S}_p\wr \mathfrak{S}_d)\times \mathfrak{S}_r,\qquad J_0=J\cap \mathfrak{A}_{pd+r}.
\]
Apply Lemma~\ref{lem:alt-fold} and then the Morita equivalence given by Green correspondence in~\cite[Sections~3--4, Lemma~5 and the proof of Theorem~2]{CK02}. The block of $J$ is given by the product of the principal blocks on the sets of $p$ letters and the block of $\mathfrak{S}_r$ of defect $0$ with core $\sigma$. The bimodule is the unique indecomposable summand with vertex $\DD P$ of the corresponding block of $\mathfrak{S}_{pd+r}$ regarded as an $\mathfrak{S}_{pd+r}$-$J$-bimodule, up to isomorphism. See also~\cite[Lemma~3.1]{AltH}. Both Frobenius and twisting the two actions by sign preserve this restriction of the regular bimodule and the vertices of its summands. Hence they preserve the composite equivalence. The block of $J$ is fixed by sign.

In $W=\mathfrak{S}_p\wr \mathfrak{S}_d$ every block covering the product of the principal blocks of the $\mathfrak{A}_p$ has defect group $P$ since $|W:\mathfrak{A}_p^d|$ is prime to $p$. Since $\Cent_W(P)=P$, only one block has this defect group. Thus the product idempotent is primitive in $kW$, and likewise in $k\Norm_W(P)$.

For $J$ and $\Norm_J(P)$ the product with the block of $\mathfrak{S}_r$ gives a single block also in each subgroup of even elements. Indeed each covered block has a maximal Brauer pair over $P$ after conjugation by an even element, since an odd element normalises $P$. The centraliser in the subgroup of even elements is $P\times \mathfrak{A}_r$. An odd element normalising $P$ and supported on one set of $p$ letters fixes all block idempotents of $k[P\times \mathfrak{A}_r]$ since $kP$ is local. It therefore fixes each covered block by its nonzero image under $\br_P$. Since the covered blocks are conjugate in the full group there is just one. Now apply Lemma~\ref{lem:alt-grade} to the composite.

Applying Lemma~\ref{lem:alt-transfer} requires a complex for $J_0$ and $\Norm_{J_0}(P)$. Take the normalised invariant splendid Rickard complex for the principal block of $\mathfrak{A}_p$ from Section~\ref{sec:cyclic}, using the identity for $\mathfrak{A}_3$. Its $d$-fold external tensor product is invariant under Frobenius, conjugation by odd elements in the individual factors and permutation of the factors with the usual signs for complexes. Apply Lemmas~\ref{lem:action} and~\ref{lem:ind} to
\[
              \mathfrak{A}_p^d\lhd \mathfrak{S}_p\wr \mathfrak{S}_d,\qquad
              (\mathfrak{S}_p\wr \mathfrak{S}_d)/\mathfrak{A}_p^d\iso C_2^d\rtimes \mathfrak{S}_d.
\]
The quotient has order prime to $p$. The principal block idempotents of $\mathfrak{A}_p$ and $\mathfrak{S}_p$ coincide since the empty core is self-conjugate. The induced complex is graded by the quotient, with $[g,h,x]$ of degree $\bar g\bar h^{-1}$, as in Proposition~\ref{prop:graded}. Taking the components of contractions which preserve the grading gives the inverse identities in the graded homotopy category. Frobenius preserves the graded isomorphism class by uniqueness of the extension in Lemma~\ref{lem:action}. Coarsen the grading by the sign homomorphism. This uses both the signs on the factors and the sign of the permutation of the factors since an interchange of two sets of $p$ letters is odd. Tensor with the regular bimodule of the block of $\mathfrak{S}_r$ with core $\sigma$, graded by sign. Its idempotent is even since $\sigma$ is self-conjugate. Frobenius still preserves the graded isomorphism class.

The even component gives the required splendid Rickard complex for $J_0$. Indeed the normaliser of $P$ permutes the nontrivial $P$-orbits and the idempotents for the normalisers in $J$ and $J_0$ are given by $\br_P$ as above. Multiplication on both sides gives invariance under simultaneous conjugation by an odd element. Apply Lemmas~\ref{lem:top} and~\ref{lem:alt-transfer}.
\end{proof}

\subsection{Spin blocks and the choice of a Rouquier core}

Use $z$ for the central involution. Give the twisted group algebra $k\tG(1-z)/2$ the sign grading. Its odd generators $t_j$ satisfy $t_j^2=1$. Write
\[
 T_\theta=B^{\rho,d},\qquad A_\theta=(T_\theta)_{\altev},
 \qquad \theta=\altcont(\rho)+d\delta,\quad n=\operatorname{ht}\theta
\]
in the notation of~\cite[Sections~5.2--5.3]{ar220106870}. Here $\rho$ is a $\bar p$-core and $n=|\rho|+pd$. By~\cite[Theorems~5.2.4, 5.2.7, 5.2.8 and 5.2.10]{ar220106870}, for $d>0$ both algebras are blocks, with $A_\theta=kGb$ in the case under consideration. Their Brauer correspondents have the same idempotent, namely that of the superblock with core $\rho$ and weight $0$ on the letters fixed by $P$. The block idempotent of $T_\theta$ is even and fixed by Frobenius. Indeed it is the sum, over the words of content $\theta$, of the idempotents projecting onto the simultaneous generalised eigenspaces of the squares of the spin Jucys--Murphy elements. Their possible eigenvalues $i(i+1)/2$, $0\le i\le\ell$, belong to $\FF_p$, and the elements themselves are defined over $\FF_p$ by~\cite[\S5.3a, (5.3.1)--(5.3.5) and Lemma~5.3.6]{ar220106870}. Hence $b$ is fixed by $\Frob$ and by $\tG$.

Choose a $d$-Rouquier $\bar p$-core $\sigma$ with $|\sigma|\ge2$ and
\begin{equation}\label{eq:alt-core}
             |\sigma|-h(\sigma)\equiv|\rho|-h(\rho)\pmod 2,
\end{equation}
where $h$ is the number of parts. Indeed take the parts $j+ap$, $1\le j\le\ell$, $0\le a<b_j$, with $b_1\ge d$ and $b_j-b_{j-1}\ge d-1$ for $2\le j\le\ell$, as in~\cite[Section~4.1a]{ar220106870}. Increasing $b_\ell$ by $2$ adds two parts of opposite parity and changes the parity of $|\sigma|-h(\sigma)$. Set $\theta'=\altcont(\sigma)+d\delta$. The two weights $\theta-\Lambda_0$ and $\theta'-\Lambda_0$ belong to one Weyl group orbit by~\cite[Lemma~3.1.39(ii)]{ar220106870}, since $\delta$ is fixed. If $m_\theta$ denotes the coefficient of $\alpha_0$ in $\theta$, then
\begin{equation}\label{eq:alt-rank}
        n+m_\theta\equiv|\rho|-h(\rho)+d\pmod2
\end{equation}
by the calculation preceding~\cite[(5.4.9)]{ar220106870}. Thus $n+m_\theta$ and $|\sigma|+pd+m_{\theta'}$ have the same parity.

\begin{prop}\label{prop:alt-rock}
Let $\theta'$ be as in~\eqref{eq:alt-core} and the paragraph following it. Then the block $A_{\theta'}$ and its Brauer correspondent admit a normalised splendid Rickard complex invariant under Frobenius and simultaneous conjugation by an odd element of the normaliser of $P$.
\end{prop}

\begin{proof}
Write $L$ for the double cover of $\mathfrak{S}_{|\sigma|+pd}$ and $J=N^{\sigma,d}$ for the subgroup in~\cite[Section~6]{AltDH} which permutes the sets of $p$ letters and preserves the set of letters fixed by $P$. Write $L_0,J_0$ for the subgroups of even elements. Here $\Norm_L(P)\le J$. Choose the $P_a$ and the Brauer correspondent in $J_0$ as in~\cite[6.10 and Lemma~6.14(ii)]{AltDH}. Let $M$ be the even part of the bimodule of~\cite[Theorem~9.4 and Corollary~9.5]{AltDH}, extended from $\FF_p$ to $k$. It induces a Morita equivalence between the blocks of $L_0,J_0$ and is invariant under Frobenius and simultaneous conjugation by an odd element of $J$.

A lift $v$ of a transposition of two letters fixed by $P$ lies in $J$ and centralises $P$ by uniqueness of the Sylow $p$-subgroup in the inverse image of its projection. In the Mackey decomposition in the proof of~\cite[Corollary~9.5]{AltDH} it suffices to take representatives from $\{1,v\}\times\{1,v\}$. Thus $M$ is a summand of four copies of the same induced module. Its endomorphism ring is local since it is the centre of a block. Krull--Schmidt now gives
\[
 M\mid\Ind_{\DD P}^{L_0\times J_0}U,\qquad
 U=\boxtimes_{a=1}^d\Omega^\ell_{kP_a}(k).
\]
Here $P$ acts as $\DD P$ by the diagonal embedding.

As in the proof of~\cite[Theorem~9.7]{AltDH}, if $\ell$ is even take $Y=k[0]$. Otherwise take for $Y$ the external tensor product of the complexes $kP_a\longrightarrow k$ given by the augmentations in degrees $0,1$. By periodicity for cyclic groups its homology is $U[0]$. Moreover $Y$ is endosplit, that is,
\[
                  Y\otimes_k Y\dual\hs (U\otimes_k U\dual)[0]
\]
as complexes of $kP$-modules. For one factor the two outer terms of its tensor product with its dual are projective. The monomorphism at one end and the epimorphism at the other therefore split by self-injectivity. Tensoring the splittings proves the assertion. The complex $Y$ is invariant under Frobenius and all automorphisms of $P$ permuting the $P_a$.

Set $D=\Ind_{\DD P}^{L_0\times J_0}Y$. Both $D\otimes_{kJ_0}D\dual$ and $D\dual\otimes_{kL_0}D$ are homotopy equivalent as complexes of bimodules to their homology in degree $0$. First, each map $\varphi:Q\to P$, $Q\le P$, induced by conjugation in either group extends to an automorphism of $P$ permuting the $P_a$. Indeed each nontrivial $Q$-orbit is the support of some $P_a$. The conjugating permutation maps it to the support of another such factor and conjugates one cyclic group to the other. Extend this bijection arbitrarily to the remaining factors and use uniqueness of the Sylow $p$-subgroup over the image of $P$ to obtain the assertion in the double cover.

Use $D\iso kL_0\otimes_{kP}(Y\otimes_k kJ_0)$ with diagonal left $P$-action on $Y\otimes_k kJ_0$ and likewise for $D\dual$ with sides exchanged and $Y$ dualised. In the first product decompose the middle $kJ_0$ into $P$-$P$ double cosets. For $PhP$ set $Q=P\cap h^{-1}Ph$, $\varphi(x)=hxh^{-1}$. The summand is induced from $\DD_\varphi Q$ to $L_0\times L_0$ from the complex $\varphi^*Y\otimes_k\Res^P_QY\dual$. Explicitly the isomorphism sends
\[
          (g,g')\otimes(y\otimes w)\longmapsto
                     g\otimes y\otimes h\otimes w\otimes(g')^{-1}.
\]
The map is well defined since $\varphi(x)h=hx$. It is surjective and the dimensions in each degree agree. Since $\varphi$ extends to an automorphism of $P$ permuting the $P_a$, $\varphi^*Y\iso\Res^P_QY$. Thus the complex being induced is homotopy equivalent to its homology in degree $0$ by the endosplit property. Induction preserves this equivalence. The same argument for the double cosets in $L_0$ proves the assertion for the second product.

The terms and homology of $D$ are projective on each side. The claim is that taking homology induces an isomorphism
\[
  \End_{K^b(kL_0\text{-}kJ_0)}(D)
                  \ \xrightarrow{\ \sim\ }\ \End_{kL_0\text{-}kJ_0}(\HH^0 D).
\]
Indeed by adjunction and symmetry the left side is computed by maps from the regular $kL_0$-bimodule to $D\otimes_{kJ_0}D\dual$. By the preceding argument, the latter complex can be replaced by its homology. Taking homology commutes with this tensor product since the complexes split on either side separately by projectivity of their terms and homology. Adjunction now gives the right side.

Lift the idempotent with image $M$ through this isomorphism and split it in the homotopy category. For instance, take a minimal representative of $D$ and lift modulo the nilpotent ideal of null-homotopic endomorphisms. Let $D_M$ be the resulting summand. Both tensor products of $D_M$ with its dual are summands of complexes homotopy equivalent to their homology. Thus they too are homotopy equivalent to their homology, which consists of the regular bimodules by the Morita equivalence. The terms are $p$-permutation bimodules with vertices contained in $\DD P$ up to conjugacy. The projections of $D_M$ to other blocks vanish since they have zero homology and the isomorphism above applies also to endomorphisms of summands. Similarly the isomorphism restricts to the spaces of maps between any two summands. The invariance of $D$ and $M$ under Frobenius and simultaneous conjugation by $v$ therefore gives the same invariance for $D_M$.

For $J_0$ and $\Norm_{L_0}(P)$ take the even component of the splendid Rickard complex over $\FF_p$ in the proof of~\cite[Theorem~7.6]{AltDH}. The construction coarsens the $C_2\wr \mathfrak{S}_d$-grading by sign and tensors with the regular bimodule of the superblock with core $\sigma$ and weight $0$, graded by sign. Thus Frobenius and simultaneous conjugation by $v$ preserve the isomorphism class, the latter by multiplication on both sides. Compose the two equivalences and apply Lemma~\ref{lem:top}.
\end{proof}

\subsection{Rickard complexes for simple reflections}

Write $\altst$ for the tensor product of superalgebras or the external tensor product of their modules with the usual signs. Let $\altCl_s$ denote the Clifford superalgebra on $s$ anticommuting odd generators of square $1$. The $\Z/2$-grading, the internal $\Z$-grading and the cochain degree are independent. Write $\otimes$ for tensor products of superbimodules over a superalgebra. With this convention, restricting to the even morphisms and forgetting the grading gives the usual tensor products of bimodules.

For a content $\beta$ of height $n_\beta$ set $m_\beta=[\alpha_0]\beta$. Let $R_\beta$ be the cyclotomic quiver Hecke superalgebra of level $1$ at $\Lambda_0$ of type $\mathsf{A}^{(2)}_{p-1}$, with $0$ the only odd node. Use the parameters of~\cite[(3.17), (4.11), (4.12) and Section~5.2]{AltKKT} on the representatives chosen below. In particular the substitution on the odd variable is $y^2=-x^2$ when the quiver Hecke dot $x$ is $cy$. For example choosing $\widetilde Q_{01}(s,t)=s^2-t$ for $\ell>1$ gives $Q_{01}(u,v)=-u^2-v$. For $\ell=1$ take $Q_{01}(u,v)=u^4-v$. Use these parameters throughout, in particular in the isomorphism~\eqref{eq:alt-corner} below. These are parameters over $\FF_p$ allowed by~\cite[Sections~8.1, 8.3]{AltKKO2}. The off-diagonal polynomials are homogeneous with invertible leading coefficients, symmetric on exchanging variables and indices together, and even in an odd variable. This includes the fourth power at the short end for $p=3$.

\begin{lem}\label{lem:alt-spin-Y}
Let $\theta,\theta'$ be as above. Then there exists a complex $Y$ of $R_\theta$-$R_{\theta'}$ superbimodules with even differential, defined over $\FF_p$ in these presentations and invertible up to homotopy. After forgetting the internal $\Z$-grading each term is a summand of a sum of tensor products of induction and restriction bimodules up to parity shifts.
\end{lem}

\begin{proof}
Join the two weights by a word of simple reflections. Each intermediate weight occurs in the integrable module of lowest weight $-\Lambda_0$, since the starting weight occurs by~\cite[Corollary~3.1.38 and Lemma~3.1.39(i)]{ar220106870} and the weight set is invariant under the Weyl group. For each $i$ use induction $E_i$ and shifted restriction $F_i$ as in~\cite[Section~16, before Theorem~16.1]{ar220314149}. Their bimodules are projective on both sides by~\cite[Theorems~8.7, 8.9 and the proof of Theorem~8.9]{AltKKO1}. For an even node use the complex of~\cite[Section~5.3.2 and Theorem~5.18]{AltR2}. Its differential on the divided powers is induced by $F_i^{l+r}\eta E_i^r$, where $\eta:1\to F_iE_i$ is the unit of adjunction and $l$ is the pairing of the simple coroot with the initial weight. Terms with a negative exponent of a divided power are zero. For the odd node use~\cite[Section~15, Lemma~15.1 and Theorem~15.5]{ar220314149}. Here the differential is induced by the inclusions of divided powers followed by the counit $E_iF_i\to1$.

Both complexes are defined over $\FF_p$. The idempotents and inclusions come from the ordinary or odd nil Hecke formulae in the dots and crossings and the corresponding maps under adjunction. The unit is inclusion into the summand given by the idempotent on the added strand and the counit is multiplication. These maps are defined over $\FF_p$, including the signs in~\cite[(13.2), (13.32)--(13.35)]{ar220314149}. The orientations may be chosen separately for different nodes since no braid relation is needed here.

To obtain homotopy equivalences of superbimodules, fix a finite dimensional graded superalgebra $D$ and use the action of~\cite[Theorems~16.1--16.2]{ar220314149} by tensoring on the left on the category of all finite dimensional graded $R_\beta$-$D$ superbimodules at each weight. For $D=R_\beta$ this includes the regular bimodule. The structural maps preserve the right action even for odd operators. In fact for homogeneous $d\in D$ the map $r_d(x)=(-1)^{|x||d|}xd$ on the underlying left supermodule is a homogeneous endomorphism. A homogeneous supernatural transformation $s:F\to F'$ satisfies
\[
                  s_X F(r_d)=(-1)^{|s||d|}F'(r_d)s_X .
\]
For the tensor functors $F(r_d)$ is signed right multiplication by $d$, which gives $s_X(xd)=s_X(x)d$. This also applies to the maps obtained by adjunction and to inverse matrices. All relations and integrability are detected on forgetting the right action. The categories admit grading and parity shifts and split even degree-zero idempotents. Thus the homotopy theorems just cited apply, as in the proof of~\cite[Theorem~16.2]{ar220314149} before localisation. For an even node apply~\cite[Theorem~5.18]{AltR2} to the ordinary category of all finite dimensional superbimodules with even maps, omitting the internal $\Z$-grading. The action there satisfies the same relations since the graded identities hold on the regular bimodules and hence after tensoring with any module. Integrability follows from that on the regular modules by right exactness.

Let $V$ denote the resulting complex for one simple reflection between $R$ and $R'$, oriented with $R'$ on the left. It is bounded by integrability on the regular module. Its right adjoint is tensor with $V^*=\underline{\Hom}_{R'}(V,R')$, with the usual differential on the Hom complex, since the terms of $V$ are finitely generated projective left $R'$-modules. This description is independent of $D$. Taking $D=R$ and evaluating the unit on $R$ gives a homotopy equivalence $R\to V^*\otimes_{R'}V$ of bimodules. Taking $D=R'$ and evaluating the counit on $R'$ gives the other homotopy equivalence $V\otimes_R V^*\to R'$. All contractions are even and right linear. Forget the internal grading and compose the complexes. Each divided power splits off the corresponding iterated induction or restriction. This proves the assertion about the terms.
\end{proof}

Set
\begin{equation}\label{eq:alt-corner}
 \mathcal{S}_\beta=T_\beta\altst\altCl_{n_\beta},\qquad
 E_\beta=f_\beta\mathcal{S}_\beta f_\beta
                   \iso R_\beta\altst\altCl_{m_\beta}.
\end{equation}
Here $T_\beta$ denotes the whole superblock of the twisted group algebra at content $\beta$, even if it splits as an ordinary algebra. At height $0$ take $T_0=R_0=k$. By~\cite[Proposition~5.1.3, (5.3.16) and Lemma~5.3.17]{ar220106870} the superalgebra $\mathcal{S}_\beta$ is the corresponding summand of the Sergeev algebra. For each $0\le i\le\ell$ choose a square root $a_i$ of $i(i+1)$. For a word $\mathbf{i}$ of content $\beta$ let $e_{\mathbf{i}}$ project onto the simultaneous generalised eigenspace of the commuting elements of the Sergeev algebra $x_j$ for the eigenvalues $a_{i_j}$. Set $f_\beta=\sum_{\mathbf{i}}e_{\mathbf{i}}$. This idempotent is full since the Clifford generators change the signs of the nonzero roots independently.

The isomorphism in~\eqref{eq:alt-corner} follows from~\cite[Theorems~3.13 and~5.4]{AltKKT} with the cyclotomic specialisation of~\cite[Lemma~5.3.26, Proposition~5.3.27 and Theorem~5.3.28]{ar220106870}. The relation at level $1$ is preserved. Indeed for first residue $0$ the two first dots differ by a unit and an invertible Clifford generator. The idempotents for other first residues vanish. Use the same series for each residue and each ordered pair of residues at every height, with the choices in Lemma~\ref{lem:alt-spin-F}.

Choose $N\ge\max(m_\theta,m_{\theta'})$ of the common parity in~\eqref{eq:alt-rank}. For $\beta\in\{\theta,\theta'\}$ set
\begin{align}
 \mathcal{B}_\beta&=\mathcal{S}_\beta\altst\altCl_{N-m_\beta}
         =T_\beta\altst\altCl_{n_\beta+N-m_\beta},\notag\\
 f_\beta\mathcal{B}_\beta f_\beta
         &=E_\beta\altst\altCl_{N-m_\beta}
                  \iso R_\beta\altst\altCl_N .\label{eq:alt-large}
\end{align}
Since $n_\beta+N-m_\beta$ is even, the Clifford algebra in the first line is a graded matrix algebra by~\cite[Lemma~2.2.19]{ar220106870}. Choose an even primitive idempotent $h_\beta$ projecting onto a homogeneous line in its defining superspace. Then $T_\beta\iso h_\beta\mathcal{B}_\beta h_\beta$ via $t\mapsto th_\beta$. Set
\begin{equation}\label{eq:alt-K}
 K=h_\theta\mathcal{B}_\theta f_\theta
 \otimes_{R_\theta\altst\altCl_N}(Y\altst\altCl_N)
 \otimes_{R_{\theta'}\altst\altCl_N}f_{\theta'}\mathcal{B}_{\theta'}h_{\theta'} .
\end{equation}
Here $\altCl_N$ in the middle is the regular bimodule. This uses the construction in~\cite[Theorem~5.3.31]{ar220106870} with the same $N$ for both blocks. Since $f_\beta,h_\beta$ are full idempotents, Lemma~\ref{lem:alt-spin-Y} implies that $K$ is invertible up to homotopy as a complex of graded bimodules. The symmetrising forms given by the coefficient of the identity are even. Thus the dual with its induced grading gives the inverse up to homotopy by uniqueness of adjoints.

\subsection{The terms of the complex for the double covers}

\begin{lem}\label{lem:alt-spin-pp}
As bimodules for the two double covers, the terms of~\eqref{eq:alt-K} are $p$-permutation bimodules whose indecomposable summands have vertices of the form $\DD_\varphi Q$.
\end{lem}

\begin{proof}
For an $R_\beta$-$R_\gamma$ superbimodule $V$ set
\[
 \mathcal{P}(V)=\Res_{T_\beta,T_\gamma}
       \bigl(\mathcal{S}_\beta f_\beta\otimes_{R_\beta}V
                     \otimes_{R_\gamma}f_\gamma\mathcal{S}_\gamma\bigr).
\]
First consider the assertion for $\mathcal{P}(V)$ for each term $V$ in Lemma~\ref{lem:alt-spin-Y}. Twisting either group action by sign preserves the assertion, since sign is trivial on $p$-subgroups and the twist preserves relative projectivity. The parity automorphism of $\mathcal{S}_\beta$ fixes $f_\beta$ and restricts to the parity automorphism on $R_\beta$ and to sign on $T_\beta$. Thus twisting an $R_\beta$-action by parity in $V$ amounts to twisting the $T_\beta$-action by sign in $\mathcal{P}(V)$, and similarly for $\gamma$. This also accounts for parity shifts.

The assertion for $\mathcal{P}$ is preserved by taking sums and summands. For tensor products, note that $B=A\altst\altCl_s$ is a crossed product of $A$ by $V_s=(C_2)^s$. The ordered Clifford monomials are homogeneous units $u_g$, $g\in V_s$. The element
\[
           |V_s|^{-1}\sum_{g\in V_s}u_g\otimes_A u_g^{-1}
\]
is even, centralises $B$ by the crossed product relations and has image $1$ under multiplication. Apply this splitting to $T_\gamma\subset\mathcal{S}_\gamma$ and multiply on both sides by $f_\gamma$. The middle product
\[
        f_\gamma\mathcal{S}_\gamma\otimes_{T_\gamma}
                    \mathcal{S}_\gamma f_\gamma
\]
therefore contains $E_\gamma$ as a bimodule summand. Taking the coefficient of $1$ in the Clifford algebra splits off $R_\gamma$ as an $R_\gamma$-bimodule summand of $E_\gamma$. Thus $\mathcal{P}(V\otimes_{R_\gamma}W)$ is a summand of $\mathcal{P}(V)\otimes_{T_\gamma}\mathcal{P}(W)$. The tensor product over $T_\gamma$ is the same as that over the group algebra, and the tensor product of two bisets free on both sides is again free on both sides. This proves the assertion for tensor products.

For induction write $\beta=\gamma+\alpha_i$ and $n_\beta=m$. Let $b_\gamma$ be the idempotent of the superblock at content $\gamma$ and let $q_i$ be the projection onto the generalised eigenspace of $x_m$ for $a_i$. Set
\[
                  L=\mathcal{S}_\beta b_\gamma q_i,\qquad
                  M=f_\beta L f_\gamma .
\]
Since $x_m$ commutes with the Sergeev algebra on the first $m-1$ letters, $L$ is a summand of $\mathcal{S}_\beta b_\gamma$ as an $(\mathcal{S}_\beta,\mathcal{S}_\gamma)$-bimodule. Restricted to the two double covers, $\mathcal{S}_\beta b_\gamma$ is a sum of copies of $T_\beta b_\gamma$ up to twists by sign. Indeed the $t_j$ for $j<m-1$ are the same in both algebras by~\cite[Proposition~5.1.3 and Lemma~5.3.17]{ar220106870} and one can use the basis of Clifford monomials. The group algebra is a permutation bimodule free on both sides, and multiplication by the idempotents of the two superblocks gives a summand. This proves the desired assertion for the restriction of $L$.

By construction $f_\gamma q_i$ is the idempotent $e(\gamma,i)\le f_\beta$ for words obtained by appending $i$. Hence $M=E_\beta e(\gamma,i)$ as an $E_\beta$-$E_\gamma$-bimodule. The formulae for dots and crossings in~\cite[Theorems~3.13 and~5.4]{AltKKT} involve only the positions in question, and the generators of $\altCl_{m_\gamma}$ are numbered by successive occurrences of $0$. Appending a letter does not change these positions. Thus $R_\gamma$ acts through the factor $R_\beta$. Taking the coefficient of $1$ in the Clifford algebra splits $R_\beta e(\gamma,i)$ off $\Res_{R_\beta,R_\gamma}M$. Interchanging left and right gives $e(\gamma,i)R_\beta$ in the same way.

To induce on the two sides separately, let $\chi,\psi$ range over the characters of $V_{m_\beta},V_{m_\gamma}$. Denote by the same letters the automorphisms multiplying each Clifford monomial by the corresponding character value and fixing $R_\beta,R_\gamma$, respectively. There is an even bimodule isomorphism
\[
 \begin{split}
 E_\beta\otimes_{R_\beta}\Res M\otimes_{R_\gamma}E_\gamma
            &\longrightarrow\bigoplus_{\chi,\psi}{}_\chi M_\psi,\\
 a\otimes x\otimes b&\longmapsto(\chi(a)x\psi(b))_{\chi,\psi}.
 \end{split}
\]
On summands indexed by monomials on the two sides this is the tensor product of the two character tables after multiplying by the respective units. The matrices are invertible since $p$ is odd. A change of sign of a single Clifford generator $c_j$ is conjugation by $c_j$ composed with the parity automorphism. After forgetting the grading, remove the inner automorphism by multiplication. The parity automorphism extends to the Sergeev algebra and acts by sign on the twisted group algebra. Since the idempotents are full,
\[
 \mathcal{S}_\beta f_\beta\otimes_{E_\beta} M
          \otimes_{E_\gamma} f_\gamma\mathcal{S}_\gamma\iso L
\]
by multiplication. Consequently $\mathcal{P}(R_\beta e(\gamma,i))$ is a summand of a sum of copies of the restriction of $L$ up to twists by sign. The same proof works for restriction and for the identity, using $L=\mathcal{S}_\beta$ in the latter case. This proves the assertion for the terms in Lemma~\ref{lem:alt-spin-Y}.

Finally, $Y^j\altst\altCl_N$ in~\eqref{eq:alt-K} restricts to the two $R$-algebras as a sum of copies of $Y^j$ up to parity shifts and twists by parity. By the separability elements for the two extensions $R_\beta\subset R_\beta\altst\altCl_N$, it splits off the induction of this restriction on both sides. Tensoring the induced module with the outer factors in~\eqref{eq:alt-K} before applying $h_\theta,h_{\theta'}$ gives, on restriction to the double covers, a sum of copies of $\mathcal{P}(Y^j)$ up to twists by sign. Indeed one can use the monomial bases of the factors $\altCl_{N-m_\beta}$ in~\eqref{eq:alt-large}. The even idempotents $h_\theta,h_{\theta'}$ commute with the actions of the double covers and hence give a bimodule summand.
\end{proof}

\subsection{Frobenius on the complexes for the double covers}

The roots defining $f_\beta$ need not belong to $\FF_p$. It remains to determine the effect of their conjugates on~\eqref{eq:alt-K}.

\begin{lem}\label{lem:alt-spin-F}
Let $K$ be as in~\eqref{eq:alt-K}. Then the choices in~\eqref{eq:alt-corner} can be made so that $\Frob(K_{\altev})$ is isomorphic to $K_{\altev}$ or $K_{\altod}$ as a complex of bimodules for the two subgroups of even elements.
\end{lem}

\begin{proof}
Fix $\beta\in\{\theta,\theta'\}$. Extend Frobenius on $T_\beta$ semilinearly to $\mathcal{B}_\beta$ by
\[
    c_j\longmapsto\epsilon c_j,\qquad \epsilon=(\sqrt{-2})^{p-1}\in\{1,-1\}
\]
on all the Clifford generators, including those of $\altCl_{N-m_\beta}$ in~\eqref{eq:alt-large}. Denote this map by $F_0$. The images $t_j$ of the lifts of adjacent transpositions in the twisted group algebra are fixed. Thus the Sergeev transpositions $s_j=t_j(c_j-c_{j+1})/\sqrt{-2}$ are fixed by~\cite[Proposition~5.1.3]{ar220106870}, and the commuting $x_j$ are fixed by the recursion of~\cite[Lemma~5.3.17]{ar220106870} starting with $x_1=0$.

Specify the series in~\cite[(5.7)--(5.12)]{AltKKT}. Set $h_i=i+\frac12$ and $X=x^2-a_i^2$. At $a_i$ for $i\ne0$ and $h_i\ne0$ take $y$ solving
\[
                    y^2+2h_i y=X,\qquad y(0)=0
\]
as a series in $X$. At $h_i=0$ take $y=X$. At $i=0$ take the odd series $y=x+\cdots$ satisfying $x^2=y^2+y^4$. Thus in the notation $x^2=\lambda^2-\frac14$ this last case uses $y^2=\lambda-\frac12$, where the subtraction of $\frac12$ is necessary in the
choice of $y$ in~\cite[Section~5.3.2]{AltKKT}. Indeed
$\lambda-\frac12=x^2+\cdots$ has order $2$ in $x$,
and $y$ must have order $1$ by~\cite[(5.10)]{AltKKT}. All three series are defined over $\FF_p$ by uniqueness since $p$ is odd. For $i\ne0$ write $y_{a_i}$ for the series just chosen at $a_i$. At $-a_i$ take $y_{-a_i}(x)=-y_{a_i}(-x)$, as in the formula following~\cite[(5.10)]{AltKKT}.

Let $B$ be the set of nonzero residues for which $a_i^p=-a_i$. For a word $\mathbf{i}$ of content $\beta$ let $J_{\mathbf{i}}$ be the set of positions with residues in $B$. Its cardinality $r$ depends only on $\beta$. Let $b(\mathbf{i})$ be the number of inversions in the subword of these residues, ordered by their indices. Set
\[
 w_{\mathbf{i}}=(-1)^{b(\mathbf{i})}
             \prod_{j\in J_{\mathbf{i}}}^{\longrightarrow} c_j,\qquad
 w=\sum_{\mathbf{i}}w_{\mathbf{i}}F_0(e_{\mathbf{i}}),\qquad
 w'=\sum_{\mathbf{i}}F_0(e_{\mathbf{i}})w_{\mathbf{i}}^{-1},
\]
where the product is in increasing order of the positions. The Clifford factors change the signs of precisely the roots negated by Frobenius. Thus $ww'=f_\beta$ and $w'w=F_0(f_\beta)$. Both elements are homogeneous of parity $r\bmod2$. On $f_\beta\mathcal{B}_\beta f_\beta$ the map
\[
                        F_1(a)=wF_0(a)w'
\]
fixes the $e_{\mathbf{i}}$ and the dots $y$. Indeed for $i\in B$ the series $y_{a_i}$ is in $x^2-a_i^2$ with coefficients in $\FF_p$. Thus $F_0$ takes the dot at $a_i$ to the negative of the dot at $-a_i$. Conjugating by the corresponding Clifford generator changes the sign again by~\cite[(5.8)(ii)]{AltKKT}.

Consider the generators $\sigma_a$ of the quiver Hecke--Clifford superalgebra. The prescription $s_j\mapsto s_j$, $x_j\mapsto x_j$, $c_j\mapsto\epsilon c_j$ also defines the semilinear map in the affine presentation by~\cite[Definition~5.1]{AltKKT}, so it suffices to make the calculation before imposing the level-one relation. In the localisation of the completion used in~\cite[Sections~5.1, 5.3]{AltKKT} the crossing for residues $i,j$ in positions $a,a+1$ has the form
\[
              \sigma_a=\varphi_a G_{ij}+f_{a,a+1}
\]
on that word, with the correction of~\cite[(3.12)]{AltKKT}. Here $\varphi_a$ is the rational intertwiner, fixed by $F_0$, satisfying $\varphi_a c_j=c_{s_a(j)}\varphi_a$. For the term with intertwiner the left multiplier is $w_{s_a\mathbf{i}}$ and the right one $w_{\mathbf{i}}^{-1}$ on the corresponding words. Moving the Clifford factors across $\varphi_a$ gives the sign
\[
 (-1)^{b(s_a\mathbf{i})-b(\mathbf{i})+
                 \mathbf{1}_{\{a,a+1\}\subseteq J_{\mathbf{i}}}}.
\]
Indeed exchanging two positions in $J_{\mathbf{i}}$ introduces one Clifford interchange. The inversion count changes parity precisely when both positions belong to $J_{\mathbf{i}}$ and the residues are distinct. Thus the sign is negative precisely for $i=j\in B$.

Set $F(x_1,x_2)=\varphi_a^2$ in local variables and use $R_{ij}$ of~\cite[(3.9) and Section~5.3.3]{AltKKT}. To treat the ends of the diagram, including the case $p=3$, recall that at $0$, $y^2=\lambda-\frac12$ and $x^2=y^2+y^4$. By~\cite[Remark~5.2]{AltKKT},
\[
 \begin{aligned}
 (x_1^2-x_2^2)^2F
  &=(x_1^2-x_2^2)^2-2(x_1^2+x_2^2)\\
  &=\bigl((\lambda_1+1)^2-\lambda_2^2\bigr)
    \bigl((\lambda_1-1)^2-\lambda_2^2\bigr).
 \end{aligned}
\]
At the pair $(0,1)$ with $p>3$, the only vanishing factor
after splitting the two differences of squares is
$\lambda_1+1-\lambda_2=y_1^2-y_2$. At $p=3$ the first
difference of squares is $y_1^4-y_2$ and the second is a unit,
since $\lambda_2^2=y_2$ at the last node and
$\frac12+1=0$. For two zeros, set $u=y_1^2$, $v=y_2^2$ and
$s=u+v$. Direct substitution gives
\[
 (x_1^2-x_2^2)^2 F=s(2+s)((u-v)^2-1),\qquad
 F^{-1}R_{00}=\frac{2(1+s)^2}{(2+s)(1-(u-v)^2)} .
\]
In particular, in the notation of~\cite[pp.~47--48]{AltKKT}, the numerator $(\lambda_1+\lambda_2)^2$ in the first formula on p.~48 must be multiplied by $-2$, as follows from the last formula on p.~47. The last series in this calculation is even in each variable and has constant term $1$
in every odd characteristic. On the diagonal its square root
with constant term $1$ is $(1+2u)/\sqrt{1+u}=dx_1/dy_1$, as required
in~\cite[(5.11)]{AltKKT}. Evenness gives the corresponding
condition on the opposite diagonal.

For the units $G_{ij}$ of~\cite[(5.11)]{AltKKT} make the following choices. For $i<j$ take $G_{ij}=1$ and $G_{ji}=s_{12}(F^{-1}R_{ij})$, where $s_{12}$ interchanges the variables. This is a unit by~\cite[Lemma~5.5]{AltKKT}. It is fixed by $F_1$ since $F$ depends only on the squares, the dots are fixed and the variable for residue $0$ occurs to even powers in $R_{ij}$. The correction term vanishes.

For $i=j\ne0$ take the symmetric square root of $F^{-1}R_{ii}$ with
\[
                 G_{ii}\equiv\frac{x_1-x_2}{y_1-y_2}
                                  \pmod{x_1-x_2}.
\]
The quotient is a unit and~\cite[Lemma~5.5(ii)]{AltKKT} gives its square on the diagonal. Hensel lifting in the complete local ring gives a unique square root with this diagonal value. Its square is fixed by $F_1$. If $i\in B$, the diagonal value changes sign since each $x$ changes sign and the $y$'s are unchanged. This negates $G_{ii}$ and cancels the sign from the intertwiner. Otherwise $G_{ii}$ is fixed. The correction involves only the difference of the dots and is unchanged.

For $i=j=0$,
\[
             R_{00}=-2(y_1^2+y_2^2)/(y_1^2-y_2^2)^2 .
\]
As proved above, $F^{-1}R_{00}$ is even in each variable with constant term $1$. Its square root with constant term $1$ is even in each variable and defined over $\FF_p$. Neither position belongs to $J_{\mathbf{i}}$ and the two signs on $c_a c_{a+1}$ in the correction cancel.

Extend to the other choices of roots by~\cite[(5.11)(c)]{AltKKT}. Evenness in each variable for residue $0$ ensures consistency. This proves that $F_1$ fixes the $\sigma_a$ on the chosen idempotents. The calculation used denominators in the localisation of the completion. The crossings belong to the completion by~\cite[(5.8)(vi), (5.12)]{AltKKT}. Hence equality holds there and also in the cyclotomic quotient.

Each Clifford generator at a position of residue $0$ acquires the sign $\kappa_\beta=\epsilon(-1)^r$ since it anticommutes with every Clifford factor in $w_{\mathbf{i}}$. By~\cite[(3.19) and the proof of Theorem~3.13]{AltKKT} the odd quiver Hecke generators are exactly $c_a y_a$ at residue $0$ and $(c_a-c_{a+1})\sigma_a/2$ at two successive zeros. The generators of $\altCl_{m_\beta}$ are the $c$'s at the successive occurrences of $0$. All acquire the same sign. The generators of $\altCl_{N-m_\beta}$ also acquire it by the parity of $w$. All even generators are fixed. On $R_\beta\altst\altCl_N$ the map $F_1$ is therefore Frobenius on the coefficients followed by $a\mapsto\kappa_\beta^{|a|}a$ on homogeneous elements.

The signs $\kappa_\theta,\kappa_{\theta'}$ need not be the same. In the Clifford matrix algebra in $\mathcal{B}_\beta$ choose homogeneous elements $v,v'$ with $vv'=h_\beta$, $v'v=F_0(h_\beta)$. Take inverse homogeneous maps between the two lines and extend them by zero on the complementary summands. On the leftmost bimodule in~\eqref{eq:alt-K} use
\[
                 x\longmapsto vF_0(x)w'
\]
and on the rightmost bimodule use $x\mapsto wF_0(x)v'$, in each case with the corresponding $\beta$. These are homogeneous semilinear bijections. The identities for $v,v',w,w'$ show that they intertwine the actions of $R_\beta\altst\altCl_N$ with $F_1$. On $T_\beta$ they induce Frobenius possibly composed with the parity automorphism, since a homogeneous Clifford element supercommutes with the generators of $T_\beta$. When $\kappa_\beta=-1$, follow the corresponding map by $x\mapsto(-1)^{|x|}x$. This removes the parity automorphism on $R_\beta\altst\altCl_N$ and changes the action on $T_\beta$ only by parity.

Tensor these maps with Frobenius on $Y\altst\altCl_N$ from Lemma~\ref{lem:alt-spin-Y}, using the ordinary tensor of maps on elementary tensors. The resulting map is well defined since the same scalar automorphism and the same action on the intermediate algebra occur on both sides of each tensor product. It commutes with the differential since all differentials are even. On the subgroups of even elements the parity automorphisms are trivial. Depending on its parity, the bijection takes $K_{\altev}$ to $K_{\altev}$ or to $K_{\altod}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:alternating}]
By Proposition~\ref{prop:alt-ordinary} and the reduction at the beginning of this section it remains to treat the faithful spin blocks. Choose $\sigma$ as in~\eqref{eq:alt-core}. The Rickard complex of graded bimodules~\eqref{eq:alt-K} satisfies the hypotheses of Lemma~\ref{lem:alt-transfer} by Lemmas~\ref{lem:alt-spin-pp} and~\ref{lem:alt-spin-F}. Apply Lemma~\ref{lem:alt-transfer} with the complex of Proposition~\ref{prop:alt-rock} for the block with core $\sigma$. This gives a normalised splendid Rickard complex for the original block invariant under $\mathcal{A}(G,b,P)$.
\end{proof}

\section{The double cover of \texorpdfstring{$\mathfrak{A}_8$}{A8} in characteristic \texorpdfstring{$3$}{3}}
\label{sec:a8}

\begin{thm}\label{th:a8}
Let $p=3$, $G=2.\mathfrak{A}_8$ and $P\in\operatorname{Syl}_3(G)$.
Then the faithful block $b$ of full defect and its Brauer correspondent
admit a normalised splendid Rickard complex fixed up to isomorphism by $\mathcal{A}(G,b,P)$.
\end{thm}

The following direct proof also determines the images of the two simple modules in the derived category of the Brauer correspondent.

\subsection{The restriction of the simple module of dimension \texorpdfstring{$8$}{8}}
After conjugating $P$, write $z$ for the central involution and $g,h$ for the lifts of order $3$
of $(123),(456)$. Set
\[
 P=\langle g,h\rangle,\qquad H=\Norm_G(P),\qquad
 c=(1-z)/2,\qquad A=kGb,\qquad B=kHc ,
\]
where $b$ is the block of the theorem. Here $P\iso C_3^2$ and
$\Cent_G(P)=P\times\langle z\rangle$. Thus $c$ is the only faithful block
of $kH$, since $P$ is a normal Sylow subgroup, and Brauer correspondence gives
uniqueness of $b$ and $\br_P(b)=c$.

The simple $A$-modules $S,S'$ have dimensions $8,48$, respectively,
and the Cartan matrix in this order is
$\left(\begin{smallmatrix}9&6\\6&5\end{smallmatrix}\right)$.
The faithful block of positive defect of $2.\mathfrak{A}_5$ has two simple modules of dimension $2$.
Indeed in the $3$-modular decomposition matrices of~\cite{CTblLib,GAP} the nonzero rows on columns $9,12$ for $2.\mathfrak{A}_8$ are $(1,0)$, four copies of $(1,1)$, and $(2,1)$. For $2.\mathfrak{A}_5$ take columns $5,6$, with rows $(1,0),(0,1),(1,1)$. These rows are zero in the other columns.
The degrees and the values at $z$ determine the pair of columns in the Brauer tables. In each case the block has full defect since it contains a simple module of dimension prime to $3$.

The group $H=P\rtimes F$ has $|F|=16$. Modulo $z$ the complement
acts by independent inversions and interchange. Choose lifts $a,a',d$
of $(12)(78),(45)(78),(14)(25)(36)(78)$, with $a'=dad^{-1}$.
In $kFc$,
\[
             a^2=(a')^2=-1,\qquad aa'=-a'a,\qquad d^2=1.
\]
Indeed in the Clifford algebra of the permutation module $k^8$ with
orthonormal basis $(v_i)$, lift $(ij)$ by $(v_i-v_j)/\sqrt{2}$.
Disjoint transpositions have anticommuting lifts. The even products
map onto $\mathfrak{A}_8$ by conjugation, with kernel
$\{1,-1\}$, since the Clifford algebra has scalar centre and reversal
inverts products of unit vectors. The anticommuting lifts give the
nonsplit cover. The lifts $a,a',d$ generate $F$.
The algebra generated by $a,a'$ in $kFc$ is a full matrix algebra of degree $2$. The automorphism interchanging the generators is inner and it is possible to scale a matrix inducing it to have square $1$. Hence $kFc$ is the direct sum of two such matrix algebras. Its two simple modules inflate to the simple $B$-modules.

For a cyclic group $U$ of order $3$ set $V_U=\ker(kU\to k)$, using
the augmentation. Let
\[
                   V=V_{\langle g\rangle}\boxtimes V_{\langle h\rangle}.
\]
Let $a$ and $a'$ act on $V$ by the maps induced by inversion on the first and second cyclic factors, respectively, and let $d$ interchange the factors. This extends $V$ to $H$
with $z$ acting trivially. The claim is that for one of the two simple modules $T$
of $B$,
\begin{equation}\label{a8:restriction}
                         \Res^G_H S\iso V\otimes_k T .
\end{equation}
Indeed either half-spin module of the space $k^8$ restricts irreducibly to $G$. The differences $v_i-v_j$ span the nondegenerate orthogonal complement of the constant vector. Their even products span its even Clifford algebra, a full matrix algebra of degree $8$. This gives $S$. The even Clifford algebras of the orthogonal subspaces on the first and second triples of coordinates are commuting matrix algebras of degree $2$. On each triple the cycle acts nontrivially on the matrix algebra, as one sees on products of basis vectors. Thus on the corresponding simple module it has a single Jordan block of size $2$. Restricting to the tensor product of the two matrix algebras gives $\Res^G_P S\iso V^{\oplus2}$.

The algebra $\End_{kP}(V)$ is local, since $V$ is the regular module
of the quotient of $kP$ by $((g-1)^2,(h-1)^2)$. The top of
$\Hom_{kP}(V,S)$ as a right module over this algebra is a
module of dimension $2$ for $F$ on which $z$ acts as $-1$, hence a simple module $T$. Choose an $F$-equivariant linear section of the projection onto the top. The images of a basis of $T$ form a basis over the local algebra by Nakayama's lemma. Evaluation now gives~\eqref{a8:restriction}. Write $T'$ for the other simple $B$-module.

The group $\mathcal{A}(G,b,P)$ fixes the four simple modules up to isomorphism. For $S,S'$ use their dimensions. For $T,T'$ use the description of $T$ above. Indeed $\Aut(\mathfrak{A}_8)=\mathfrak{S}_8$ and an automorphism of the perfect group $G$ inducing the identity modulo its centre is trivial. Modulo inner automorphisms from $H$ it suffices to consider Frobenius and conjugation by a lift of $(78)$. The latter fixes $P$ pointwise and preserves $F$, acting trivially on $F/\langle z\rangle$. Thus it preserves $V$, which is defined over $\FF_3$.

\subsection{The complex obtained from the two augmentations}
Set $D_U=[kU\to k]$ with the augmentation as differential in degrees $0,1$, and set
\[
 D=D_{\langle g\rangle}\boxtimes D_{\langle h\rangle},\qquad
 W=b(kG\otimes_k D)c,\qquad (x\otimes v)t=xt\otimes t^{-1}v
 \quad(t\in H).
\]
The action of $F$ on $D$ uses the usual sign for interchange of the factors of a tensor product of complexes. Left multiplication gives the $G$-action. Before multiplication by $b,c$ the complex is induced from $\DD H$ to $J=G\times H$. On restriction to $P$ the terms of $D$ are permutation modules. Hence $W$ has $p$-permutation terms with vertices contained up to conjugacy in $\DD P$. It is invariant under $\mathcal{A}(G,b,P)$. Its only homology is $b(kG\otimes_k V)c$ in degree $0$, projective on each side. For projectivity on the right use that a free $kH$-module tensored over $k$ with any $kH$-module is free for the diagonal action.

The endomorphism complex $\End_k^\bullet(W)$ with conjugation action
splits equivariantly onto its homology. For $D_U$ the endomorphism
complex has free terms in degrees $-1,1$ and homology only in degree $0$. Split off the acyclic summands by injectivity and projectivity. Tensor the splittings for the two cyclic groups and average the sections of the sequences for boundaries and homology over $F$. Tensoring with $\End_k(kG)$ and applying the two block idempotents gives the assertion. It holds for any summand of $W$ since a summand of a stalk complex in the homotopy category is isomorphic there to a stalk complex.

Taking invariants of this splitting gives an isomorphism of the endomorphism ring
of $W$ in the bimodule homotopy category with
$\End_{kJ}(\HH^0 W)$. At $\DD P$ only the term of $D$ in degree $2$ survives.
Thus $W(\DD P)$ is $k\Cent_G(P)c$ in degree $2$, with the natural action of $\Norm_J(\DD P)$ twisted by the sign of the permutation of the two factors of $P$. This bimodule is indecomposable even on restriction to the two centralisers. Hence in the homotopy category $W$ has a unique indecomposable summand with nonzero Brauer construction at $\DD P$. Take a minimal representative $X$ of this summand and set $M=\HH^0 X$. The endomorphism ring isomorphism shows that $M$ is indecomposable. Both $X$ and $M$ are invariant and $X$ is concentrated in degrees $0,1,2$.

For $1\ne Q\le P$ the following holds on the centralisers
\begin{equation}\label{a8:local}
 W(\DD Q)=\br_Q(b)\bigl(k\Cent_G(Q)\otimes_k D(Q)\bigr)c .
\end{equation}
Here and below the right action is diagonal. If both projections
of $Q$ are nontrivial, $D(Q)$ is one-dimensional in degree $2$.
The action of $\Cent_H(Q)$ on this term is the sign of the permutation
of the two factors of $P$, since both tensor factors are in degree $1$. For $Q=\langle g\rangle$ or $\langle h\rangle$ the corresponding factor reduces to $k$ in degree $1$ and the other factor is unchanged. Hence $X(\DD Q)$ has homology in at most one degree. Denote this homology by $U_Q$.

\begin{lem}\label{a8:trace}
Let $Q$ be a subgroup of $P$ of order $3$. Then $U_Q$ has no nonzero projective summand over $(\Cent_G(Q)\times \Cent_H(Q))/\DD Q$.
\end{lem}
\begin{proof}
Set $R=\DD Q$, $L=\Norm_J(R)/R$ and $L_0=\Cent_J(R)/R$. There is an
isomorphism of $L$-algebras
\begin{equation}\label{a8:end}
                    \End_k(M)(R)\iso\End_k(U_Q).
\end{equation}
Indeed the boundary and homology sequences of $\End_k^\bullet(X)$
split as $kJ$-modules by the preceding argument. In particular $\End_k(M)$ is a $p$-permutation module, since it is a summand of $\End_k^0(X)$. Homology of the complex $\End_k^\bullet(X)$ thus
commutes with the Brauer construction. This isomorphism preserves
multiplication, since invariant homology classes lift to invariant
cycles and their products are represented by products of cycles.
Brauer construction on the terms of $X$ commutes with tensor, dual
and evaluation, so the resulting endomorphism complex is that of
$X(R)$. This proves~\eqref{a8:end}, also for $Q=P$.

In particular $\End_k(M)(\DD P)\ne0$. Thus $M$ is not relatively
$R$-projective, since then $M\otimes M\dual$ would be relatively
$R$-projective and have zero Brauer quotient at the larger group
$\DD P$. Given $w\in\End_k(U_Q)$ lift it using~\eqref{a8:end} to
$v\in\End_{kR}(M)$. The double coset formula gives
\[
             \br_R\bigl(\Tr_R^J(v)\bigr)=\Tr_1^L(w).
\]
Indeed cosets outside $\Norm_J(R)$ contribute traces from proper
subgroups of $R$. By Higman's criterion $\Tr_R^J(v)$ cannot be a
unit, since the trace image is an ideal of $\End_{kJ}(M)$.
This ring is local and hence the trace is nilpotent. The Brauer map on
invariant endomorphisms is multiplicative. Consequently every element
of $\Tr_1^L\End_k(U_Q)$ is nilpotent.

Suppose that $\Res^L_{L_0}U_Q$ has a nonzero projective summand. Let $q$ project onto the sum of all projective summands in a Krull--Schmidt decomposition of this restriction. By Higman's criterion on that sum, $q$ belongs to $\Tr_1^{L_0}\End_k(U_Q)$. Modulo the radical of $\End_{kL_0}(U_Q)$ its class is the sum of the identities of the matrix algebras corresponding to the indecomposable projective summands up to isomorphism. Conjugation by $L$ fixes this sum since it preserves projectivity. Thus $\Tr_{L_0}^L(q)$ has class $|L:L_0|\bar q$. This is nonnilpotent since $L/L_0$ embeds in $\Aut(Q)$ of order $2$. By transitivity $\Tr_{L_0}^L(q)$ lies in $\Tr_1^L\End_k(U_Q)$, a contradiction.
\end{proof}

\subsection{Morita equivalences for the centralisers}
\begin{lem}\label{a8:centralizers}
Let $1\ne Q\le P$. Then $U_Q$ induces a Morita equivalence
between $k\Cent_G(Q)\br_Q(b)$ and $k\Cent_H(Q)c$.
\end{lem}
\begin{proof}
For $Q=P$ the assertion follows from the description of $W(\DD P)$.
Suppose that $|Q|=3$ and that both projections are nontrivial. Any permutation centralising a product of two disjoint $3$-cycles permutes the two supports and normalises $P$. Hence $\Cent_G(Q)=\Cent_H(Q)$. Here $c$ is a block idempotent since $P$ is a normal Sylow subgroup and $k\Cent_G(P)c$ has only one block. By transitivity of the Brauer homomorphism,
$\br_Q(b)=c$. Hence~\eqref{a8:local} is the regular bimodule
of this block in degree $2$ with its right action twisted by
the sign just described. This character is trivial on $z$ and
thus the twist induces an automorphism of the block. The twisted bimodule is indecomposable and $X(\DD Q)$ is nonzero up to homotopy by transitivity of the Brauer construction from $\DD Q$ to $\DD P$. This proves the assertion in this case.

Take $Q=\langle g\rangle$, $U=\langle h\rangle$. On the five
remaining letters set $K=2.\mathfrak{A}_5$, $L=\Norm_K(U)=C_3\rtimes C_4$,
where a generator of $C_4$ acts by inversion and squares to $z$.
Then
\[
                 \Cent_G(Q)=Q\times K,\qquad \Cent_H(Q)=Q\times L .
\]
Let $a_0$ denote the faithful block of positive defect of $kK$.
The two local algebras are $kQ\otimes kKa_0$ and $kQ\otimes kLc$.
Indeed each Brauer pair at $Q$ for $b$ extends to a maximal pair whose defect group is abelian and hence centralises $Q$. The corresponding block of $\Cent_G(Q)$ therefore has a defect group of order $9$, which excludes the blocks of $K$ of defect $0$.

First note that
\[
                 Y_0=a_0(kK\otimes_k V_U)c
\]
is the sum of a bimodule inducing a Morita equivalence between $kKa_0,kLc$ and a projective bimodule. First consider $a_0 kKc$. Its tensor product with its dual over $kLc$ is $a_0(kK\otimes_{kL}kK)a_0$, since $c$ is central in $kK$ and $ca_0=a_0$. Multiplication splits since $|K:L|=10$ is prime to $3$. Before applying $a_0$ the permutation basis is in bijection with
$K\times K/L$ by $[x,y]\mapsto(xy,xL)$. The only $U$-fixed coset
is $L$, since $U$ is the unique Sylow $3$-subgroup of $L$ and $\Norm_K(U)=L$. Thus multiplication induces an isomorphism at $\DD U$. All nontrivial vertices are conjugate to $\DD U$. Hence the remaining summands are projective. For the tensor product in the other order the double cosets other than $L$ in $L\backslash K/L$ have stabilisers of order prime to $3$ by the same Sylow argument. The bimodule $kK(c-a_0)$ is projective since the corresponding blocks have defect $0$. This proves that $a_0 kKc$ induces a stable equivalence of Morita type.

The twist in $Y_0$ is composition on the $L$ side with
$(kL\otimes_k V_U)c$. Here $V_U=\Omega_L k$, since $kU$ with the
natural inversion action is the projective cover of $k$ over $kL$.
The two tensor products with its dual give $k$ plus a projective
module, as one sees on $U$ from the cyclic resolution, splitting
off scalars by the normalised trace. Thus $(kL\otimes_k V_U)c$ also induces a stable equivalence of Morita type since induction from $\DD L$ takes projectives to projectives.

Each faithful simple $kK$-module of dimension $2$ restricts to an indecomposable module of length $2$ on $L$. Indeed an element of order $3$ acts nontrivially since it normally generates $K$. Thus it has one Jordan block. The two faithful simple $kL$-modules are linear. Their projective covers are uniserial of length $3$, with the two simple modules alternating in their composition series, as one sees by filtering $kU$ by powers of the augmentation ideal. Hence each restriction is a syzygy of a simple module. Tensoring with $V_U\dual$ therefore gives a module isomorphic in the stable category to a simple module. Thus for each simple $kKa_0$-module its image under $Y_0\dual$ is isomorphic in the stable category to a simple $kLc$-module.
By~\cite[Theorem~2.1(i)--(iii)]{hfLinck}, after removing projective bimodule summands the remaining indecomposable summand of $Y_0\dual$ sends simple modules to indecomposable nonprojective modules. These images are therefore simple. Hence this summand induces a Morita equivalence by the same theorem.

By~\eqref{a8:local}, the homology of $W(\DD Q)$ is $kQ\boxtimes Y_0$
in degree $1$. Tensoring the summand inducing a Morita equivalence with the regular $kQ$-bimodule gives an indecomposable bimodule inducing a Morita equivalence. All remaining summands are projective over the quotient by $\DD Q$ since $kQ$ is regular over $(Q\times Q)/\DD Q$. Lemma~\ref{a8:trace} excludes them from $U_Q$. The latter is nonzero by~\eqref{a8:end}. Indeed the $p$-permutation module $\End_k(M)$ has nonzero Brauer quotient at $\DD P$ and hence also at $\DD Q$. This proves the result for $Q=\langle g\rangle$ and $d$ interchanges $\langle g\rangle,\langle h\rangle$.
\end{proof}

\begin{prop}\label{a8:stable}
Let $X$ and $M$ be as above. Then $X$ is invertible modulo projective bimodules, and $M$
induces a stable equivalence of Morita type.
\end{prop}
\begin{proof}
Consider $X\otimes_B X\dual$ and $X\dual\otimes_A X$. All vertices of the terms are contained up to conjugacy in $\DD P$. Indeed $H$ controls fusion in $P$ since $P$ is an abelian Sylow subgroup. For $1\ne Q\le P$ the Brauer construction at $\DD Q$ gives the product of $X(\DD Q)$ and its dual over the block of the intermediate centraliser in the respective order, by~\cite[Theorem~6.7]{ar231210258}. There is just one intermediate embedding up to conjugation by the same control of fusion. The terms are projective on each side and so is the homology of $X(\DD Q)$ by Lemma~\ref{a8:centralizers}. Hence the homology of each product at $\DD Q$ is the regular bimodule of the corresponding block of the centraliser in degree $0$. For the subgroups of order $3$ with both projections nontrivial,
the twist on one bimodule is cancelled by the inverse twist
on its dual. At $\DD P$ the two signs cancel and give the natural action of the normaliser of $\DD P$.

At the trivial subgroup the projectivity of $M$ on both sides gives the two products of $M$ and $M\dual$ as homology in degree $0$. The Brauer constructions vanish at all other subgroups up to conjugacy. By Lemma~\ref{lem:split} both complexes are homotopy equivalent to their homology. By the correspondence for indecomposable $p$-permutation modules at $\DD P$ these homology bimodules contain the regular bimodules of $A$ and $B$, respectively. At each $\DD Q$ with $1\ne Q\le P$ the Brauer construction of this summand already has the full dimension computed above. Thus all remaining summands are projective. This proves both assertions.
\end{proof}

\subsection{A simple-minded collection for the Brauer correspondent}
Set $N=M\dual$, a bimodule from $A$ to $B$. It is indecomposable
and nonprojective as a bimodule by~\eqref{a8:end} at $P$.
Thus $N$ and $M$ carry simples to indecomposable nonprojective
modules by~\cite[Theorem~2.1(ii)]{hfLinck}. The first step is to prove
\[
                     N\otimes_A S\iso T,\qquad M\otimes_B T\iso S .
\]
The first image is a summand of
$V\dual\otimes_k\Res^G_H S\iso\End_k(V)\otimes_k T$ by
\eqref{a8:restriction}. The scalar submodule of $\End_k(V)$ splits
over $H$ by the normalised trace. On $P$ its complement is a sum of
modules with proper vertices, since
$\End_k(V_U)\iso k\oplus kU$ on each factor $U$ of order $3$.
Consequently $T$ is the only indecomposable summand of this tensor product with vertex $P$. The image of $S$ must have vertex $P$. Indeed $M$ is a summand of $\Ind_{\DD H}^{G\times H}V$. Tensoring with $M$ therefore cannot increase the order of a vertex, since it is a summand of the composite of tensoring with $V$ and inducing. The composite with $N$ contains $S$, which has vertex $P$ since $3\nmid\dim S$. This proves the first isomorphism. The second follows from the stable equivalence and indecomposability.

Let $e\in A$, $f\in B$ be primitive idempotents for $S',T'$
respectively. A calculation gives
\begin{equation}\label{a8:corner}
                         fBf\iso k[u]/(u^5).
\end{equation}
The projective cover of $T'$ is $kP\otimes_k T'$ with the natural
$F$-action. Its endomorphism algebra is
$(kP\otimes_k\End_k(T'))^F$, using commutativity of $kP$.
Set $x=g-g^{-1}$, $y=h-h^{-1}$. Then $kP=k[x,y]/(x^3,y^3)$. Let $C,D'$ be the matrices of $a,a'$ on $T'$.
For a monomial $x^iy^j$, invariance under the two inversions selects
the coefficient line spanned by $(D')^{i\bmod 2} C^{j\bmod 2}$.
Interchange gives three invariant lines from off-diagonal pairs and
fixes the lines for $(0,0),(2,2)$, acting by $-1$ at $(1,1)$.
Thus the algebra has dimension $5$. Its invariant element
$u=x\otimes D'+y\otimes C$ satisfies
$u^2=-(x^2+y^2)\otimes1$, $u^4=2x^2y^2\otimes1\ne0$ and $u^5=0$.
This proves~\eqref{a8:corner}, also on taking the opposite algebra.

Set $Y=N\otimes_A S'$. By adjunction and the two isomorphisms for $S,T$,
\[
             Ne\in\add(Bf),\qquad Mf\in\add(Ae),
             \qquad eM\in\add(fB),\qquad fN\in\add(eA).
\]
For example $\Hom_B(Ne,T)\iso\Hom_A(Ae,S)=0$, and duality gives
the assertions for right modules. The projective summand $R$ in
$M\otimes_B N\iso A\oplus R$ satisfies $R\otimes_A S=0$. Also
$R\iso R\dual$ by symmetry and cancellation. Hence
$R\in\add(Ae\otimes_k eA)$, by decomposing into indecomposable
projective bimodules. Similarly the projective summand in $N\otimes_A M$ belongs to
$\add(Bf\otimes_k fB)$. It follows that $fNe$ and $eMf$ induce a
stable equivalence of Morita type between $eAe$ and $fBf$. Indeed
the containments above give projectivity on the two sides and allow
inserting the idempotents in the middle of the tensor products.
For instance
\[
           fNe\otimes_{eAe} eMf\iso f(N\otimes_A M)f,\qquad
           fNe\otimes_{eAe}eS'\iso fY .
\]
The local algebra $eAe$ has dimension $5$ by the Cartan matrix.
Thus its simple $eS'$ is nonprojective and $fY$ has stable
endomorphism algebra $k$.

In the stable category there are no nonzero morphisms between $T$ and $Y$ in either direction. Hence the top and socle of $Y$ consist of copies of $T'$. Indeed a nonzero
map to $T$ through a projective would split the projective cover
of $T$ off $Y$, and dually for maps from $T$. By symmetry $Y$ is
therefore the image of a map between sums of $Bf$, using a projective
cover and an injective envelope. Diagonalise its matrix over
$\End_B(Bf)\iso k[u]/(u^5)$ by row and column operations.
Indecomposability leaves exactly one nonzero diagonal entry, a power
of $u$ up to a unit. Thus $fY$ is indecomposable. For a module of
length $j$ over $fBf$ the stable endomorphism algebra has dimension $\min(j,5-j)$ if the module is indecomposable. Indeed on
$k[u]/(u^j)$ the maps factoring through a free module are the
multiplications by elements of $(u^{5-j})$. Consequently $j=1$ or $4$.

If $j=1$, then $Y\iso T'$ since $u^4$ has image the simple socle
of $Bf$. In that case $N$ would induce a Morita equivalence by
\cite[Theorem~2.1(iii)]{hfLinck}. But the calculation of~\eqref{a8:corner}
applies equally to $T$. Thus both diagonal Cartan entries of $B$ are $5$, whereas $A$ has an entry $9$. Hence $j=4$ and $Y\iso(Bf)u$. Set
\[
                      L=Bf/(Bf)u .
\]
This is the quotient by the sum of the images of all endomorphisms in the radical of $\End_B(Bf)$. Hence it is fixed up to isomorphism by $\mathcal{A}(G,b,P)$. In the singularity category $Y\iso L[-1]$.

The claim is that $T,L[-1]$ form a simple-minded collection. The top
of $L$ is $T'$ and $\dim fL=1$. Thus $\End_B(L)=k$ and
$\Hom_B(L,T)=0$. Applying $\Hom_B(-,T)$ to
$0\to Y\to Bf\to L\to0$ gives $\operatorname{Ext}^1_B(L,T)=0$,
since $\Hom_B(Y,T)=0$. The other required vanishings are in negative degrees between modules. Finally $\rad L$ has only composition factors isomorphic to $T$. Hence $T,L$ generate $T'$ and thus the bounded derived category.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:a8}]
Apply Proposition~\ref{prop:realize} as in Corollary~\ref{cor:green}, using $X$ in place of a stalk complex. Take $Z=1$ and the image of $X$ in the additive quotient by projective bimodules. This image is invertible by Proposition~\ref{a8:stable} and invariant. For the acyclic complex of Proposition~\ref{prop:diff} attach a projective bimodule resolution of $M$ in negative degrees to the inclusion $M=\ker(X^0\to X^1)\hookrightarrow X^0$. Truncating below degree $0$ recovers $X$ with homology $M$. Truncating below any negative degree gives the corresponding syzygy as homology. Thus the identities of Proposition~\ref{prop:diff} hold for $n=0$, where the construction requires lifts of the images of the simple modules under $N=M\dual$. The invariant simple-minded collection just constructed gives such lifts. Proposition~\ref{prop:realize} gives an invariant splendid Rickard complex. Normalisation as in Corollary~\ref{cor:green} preserves invariance.

To specify the images of the simples after normalisation, let
$\chi$ be the sign of the permutation of the two factors of $P$
by $H$. These factors are distinguished among the subgroups
of order $3$ in $P$ by the orders of their centralisers in $G$.
Thus $\chi$ is invariant under $\Aut(G)_P$ and is defined
over $\FF_3$. The Brauer construction at $\DD P$ is still that of $X$
up to homotopy. The normaliser of $\DD P$ in $G\times H$ is
$(\Cent_G(P)\times \Cent_G(P))\DD H$. Thus the complex induced in the proof
of Lemma~\ref{lem:top} is homotopy equivalent to the regular bimodule of $B$ with its left
action twisted by $\chi$, in degree $2$. Indeed its summand on
$k\Cent_G(P)c$ has the required action and its translates give the
direct sum on the cosets of $\Cent_G(P)$ in $H$. Hence the inverse of
the normalised equivalence takes $S,S'$ to
$(\chi\otimes_k T)[-2]$ and $(\chi\otimes_k L)[-3]$, respectively.
\end{proof}

\section{Jordan decomposition for special linear groups}\label{sec:jasplit}

Let $q$ be a power of the prime $r$ and let $p$ be an odd prime different from $r$. In this section all complexes are over $k=\kk$. Invariance means invariance of the isomorphism class. Unless otherwise specified the complexes are between a block and its Brauer correspondent.

\begin{thm}\label{th:jasplit}
Let $S=\mathrm{SL}_n(q)$, $n\ge3$, with $S/\Zent(S)$ nonabelian simple. Let $Z\le \Zent(S)$ contain $\Osub_p(\Zent(S))$ and set $G=S/Z$. Then every block $b$ of $kG$ with abelian defect group $P$ has a normalised splendid Rickard complex invariant under $\mathcal{A}(G,b,P)$.
\end{thm}

The proof uses the structure of the blocks described in Sections~\ref{gr:10.5}--\ref{gr:10.9}. The proof of invariance must allow pairs consisting of a group automorphism and a power of Frobenius such that neither fixes the block separately. First consider the quotients in Theorem~\ref{th:jasplit}. Their Jordan decomposition involves only general linear groups. The exceptional covers are treated separately.

\subsection{Two operations on complexes}
Regard a bimodule as a module for the product of the two groups by $(g,h)x=gxh^{-1}$. For linear characters $\chi,\psi$ of the two groups twist this action by $(g,h)\mapsto\chi(g)\psi(h)^{-1}$. Thus the block idempotent on the left changes by the algebra automorphism $g\mapsto\chi(g)^{-1}g$ and that on the right by $h\mapsto\psi(h)^{-1}h$. In a tensor product of bimodules the twists on the intermediate group cancel if the same character is used in both places. All these characters take values in $k^\times$ and are trivial on $p$-subgroups.

\begin{lem}\label{lem:jatop}
Let $A$ and $B$ be blocks of $K$ and $J$ with abelian defect groups $D$ and $D'$, respectively. Let $T$ be a splendid Rickard complex from $B$ to $A$ and $V$ a splendid Rickard complex from the Brauer correspondent $B'$ of $B$ to $B$. Let $\Gamma\le\mathcal{A}(K,A,D)$. Suppose that for each $(\sigma,\Frob^a)\in\Gamma$ there are an automorphism $\beta$ of $J$ preserving $D'$ and a linear character $\psi$ of $J$ with the following property. The actions of $\sigma$ on $K$, $\beta$ on $J$ and $\Frob^a$ on coefficients, followed by twisting by $\psi$ on $J$, preserve $T$ and $V$ up to isomorphism, where on $\Norm_J(D')$ the action uses the restrictions of $\beta$ and $\psi$. Then $A$ admits a $\Gamma$-invariant normalised splendid Rickard complex.
\end{lem}
\begin{proof}
Choose a maximal Brauer pair of $T$ with projections $D,D'$. As in Lemma~\ref{lem:alt-transfer}, multiply the Brauer construction by the two block idempotents and induce from the stabiliser of the pair to $\Norm_K(D)\times \Norm_J(D')$. By~\cite[Corollaries~8.8--8.9]{ar231210258} the resulting complex $T_*$ gives a splendid Rickard equivalence between the Brauer correspondents and the choices of pairs are conjugate under the product of the normalisers. Thus the construction on isomorphism classes commutes with automorphisms and Frobenius. Twisting by a character also commutes with the Brauer construction, since the character is trivial on $p$-subgroups, and with induction by the tensor identity. Thus
\[
             T\otimes_B V\otimes_{B'} T_*^\vee
\]
is $\Gamma$-invariant. Indeed the twists cancel, using duality on the last factor. In normalising this complex by Lemma~\ref{lem:top} again use pairs conjugate under the product of the normalisers. Thus the minimal representative remains invariant, since homotopy equivalent minimal complexes are isomorphic. No compatibility is needed between the choices of $\beta$ and $\psi$ for different elements of $\Gamma$.
\end{proof}

\begin{lem}\label{lem:jaup}
Let $L\lhd J$ have index prime to $p$. Let $c$ be a block of $J$ covering a $J$-stable block $e$ of $L$ with common abelian defect group $D$. Consider a family of automorphisms of $J$ preserving $L,D$, each composed with a power of Frobenius and followed by a twist by a linear character of $J/L$. Suppose that each such composite fixes $c$. If $e$ admits a normalised splendid Rickard complex invariant under $\Norm_J(D)$ and the restrictions of these maps, then the complex for $c$ constructed in the proof of Proposition~\ref{prop:up} is normalised and invariant under all the composites.
\end{lem}
\begin{proof}
The unique covered block $e$ is preserved before twisting. Extend the minimal complex for $e$ to $(L\times \Norm_L(D))\DD \Norm_J(D)$ by Lemma~\ref{lem:action}. Its proof uses only invariance under $\Norm_J(D)$ for the extension. Uniqueness for the given action at $\DD D$ gives invariance under each automorphism together with its power of Frobenius, by the adjustment by a central unit in that lemma. The character on $J$ and its inverse on $\Norm_J(D)$ cancel on this subgroup. Hence induction gives invariance under the composite including the twist. Both $c$ and $\br_D(c)$ are fixed since twisting commutes with the Brauer map. Normalisation follows as in Proposition~\ref{prop:up}.
\end{proof}

\subsection{The complex for Jordan decomposition}
Write $Z_p=\Osub_p(\Zent(S))$ and $\hat b$ for the block of $S$ dominating $b$. Let $\mathbf{G}=\mathrm{SL}_n$ with Frobenius endomorphism $F$ such that $\mathbf{G}^F=S$. Write $\Frob$ for the Frobenius automorphism of $k$. Choose a semisimple $p'$-element $s$ of $(\mathbf{G}^*)^{F^*}=\mathrm{PGL}_n(q)$ indexing the modular series of $\hat b$. By Lang's theorem for the centre of $\mathrm{GL}_n$ and passage to the $p'$-part, $s$ lifts to a $p'$-element of $\mathrm{GL}_n(q)$. The subgroup of $\mathrm{GL}_n$ preserving every eigenspace of the lift maps onto the Levi subgroup $\mathbf{L}^*=\Cent^\circ_{\mathbf{G}^*}(s)$. Take the dual $F$-stable Levi subgroup $\mathbf{L}$ and set
\[
 M=\prod_i\mathrm{GL}_{m_i}(q^{d_i}),\qquad
 L=\mathbf{L}^F=\ker\bigl(\det:M\longrightarrow\FF_q^\times\bigr).
\]
Here $d_i$ is a cycle length of the eigenvalues under the $q$th power, $m_i$ their common multiplicity on that cycle and the determinant is the product of the norms of the determinants. Set
\[
                 N^+=\Norm_S(\mathbf{L},e_s^L).
\]
By~\cite[(7.1)]{ar151104714}, $N^+/L$ is isomorphic to the group of $F^*$-fixed points of $\Cent_{\mathbf{G}^*}(s)/\mathbf{L}^*$. Taking commutators with the chosen lift of $s$ embeds this group in the scalars preserving the set of eigenvalues by multiplication. Such scalars are ratios of $p'$-roots of unity. Thus $N^+/L$ is cyclic of order prime to $p$.

\begin{lem}\label{lem:jalabel}
Let $(\sigma,\Frob^a)\in\mathcal{A}(G,b,P)$. After composition with an inner automorphism, $\sigma$ lifts to an automorphism of $S$ preserving $\mathbf{L}$. It acts on $L$ by restriction of an automorphism of $M$ given by a permutation of isomorphic factors, inner automorphisms, field automorphisms and possibly inverse transpose. Together with $\Frob^a$ it fixes $e_s^L$ and the linear character $\theta$ of $L$ corresponding to the central element $s$ of $\mathbf{L}^*$.
\end{lem}
\begin{proof}
First, for $K=S,L$,
\[
               \Frob^a(e_s^K)=e_{s^{p^a}}^K.
\]
For negative $a$ take $p^a$ modulo the order of $s$, using the inverse of $p$. Embed $S$ in the general linear group and $L$ in the corresponding Levi subgroup. These are regular embeddings. For the groups with connected centre apply~\cite[Lemmas~3.1--3.2]{JaSV}. Over $\mathbb{Q}_p$ adjoin roots of unity of order the exponent of the group. There exists an automorphism raising the roots of order prime to $p$ to the power $p^a$ and fixing those of $p$-power order, since the extensions generated by the two sets are unramified and totally ramified, respectively. It induces $\Frob^a$ on the residue field and carries each Lusztig series of ordinary characters to the series indexed by the corresponding power of the semisimple element. Summing over the $p$-elements commuting with $s$ and reducing proves the formula for the general linear group and its Levi subgroup, with a lift in place of $s$.

Now apply the first identity of~\cite[Lemma~7.4]{ar151104714} to each of the regular embeddings. Raising $p'$-elements to $p^a$ gives a bijection between the conjugacy classes of lifts of $s$ of order prime to $p$ in the rational points of the larger dual group and those of $s^{p^a}$. Indeed $p$ is invertible modulo the $p'$-part of the exponent of this group. Distinct conjugacy classes in the rational points of the smaller dual group give disjoint sets of classes of lifts, hence disjoint modular series.

By Steinberg~\cite[Theorem~3.2]{Stein60} and perfectness, $\sigma$ lifts to a product of a conjugation by an element of the full linear group, a field automorphism and possibly inverse transpose on $S$, as in the proof of Proposition~\ref{ta:special}. The lift preserves every subgroup of the cyclic centre. Represent field automorphisms by nonnegative powers of the automorphism raising entries to the power $r$. The resulting algebraic maps are bijective morphisms commuting with $F$. The induced map on semisimple elements is the inverse on points of the dual isogeny by~\cite[Lemma~2.23 and the formula following it]{ar201004468}. Taking a power prime to the order of $s$ leaves its centraliser unchanged. Since the pair fixes $\hat b$, the image of $s$ in $\mathrm{PGL}_n(q)$ under the combined action is rationally conjugate to $s$.

Use the determinant calculation preceding~Lemma~\ref{ja:angle}. Conjugate the image of the Levi subgroup back using the cycle lengths and multiplicities. The two tuples of eigenvalues agree up to permutation and a common scalar in $\FF_q^\times$, since a conjugating element in $\mathrm{PGL}_n(q)$ lifts to $\mathrm{GL}_n(q)$. Thus it is possible to permute the eigenspaces over $\overline{\FF}_q$ by a permutation $\pi$ commuting with the permutation $f$ induced by $F$. The permutation has a rational representative in the special linear group by Lang's theorem for the connected Levi subgroup. Inside each factor of $M$ the remaining change of basis is inner by Lang's theorem for the scalar centre.

Let $\kappa=(-1)^\delta r^h$ where $\delta$ is the exponent of inverse transpose and $r^h$ is the exponent of the power map defining the field automorphism. For the determinants $z_j$ on the eigenspaces and the coordinates $t_j$ on the dual torus the formulae are
\[
           z'_{\pi j}=z_j^\kappa,\qquad
           t'_{\pi j}=t_j^{\,p^a\kappa^{-1}} .
\]
Here $\kappa^{-1}$ comes from precomposition with the inverse automorphism and is taken modulo the relevant orders, which are prime to $r$. Indeed on the cocharacter lattice $F_Y=qf$ and on the character lattice $F_X=qf^{-1}$. Thus on a cycle of length $d$ the determinant coordinates advance by $q$ and the dual ones by $q^{-1}$, with pairing $AB/(q^d-1)$ modulo $\Z$ for initial coordinates $A/(q^d-1),B/(q^d-1)$ in additive notation. In particular $(\pi,\kappa)=(f,q)$ with $a=0$ acts trivially on both rational tuples. The common rational scalar has $p'$-order. It contributes a character pulled back along the product of the norms of the determinants and hence trivial on $L$. This proves the assertion for $\theta$, also after further conjugation by elements of $N^+$.
\end{proof}

\begin{prop}\label{prop:jatransfer}
Let $S,b,s,L$ and $N^+$ be as above. Then there exist a block $e$ of $L$ with $ee_s^L=e$, a block $c$ of $N=(N^+)_e$ covering $e$ and a splendid Rickard complex $X$ from $kNc$ to $kS\hat b$ with the following properties. The blocks $\hat b,e,c$ have a common defect group $\widehat P\le L$ with image $P$ after conjugation. For each $(\sigma,\Frob^a)\in\mathcal{A}(G,b,P)$ one may compose $\sigma$ with conjugation by an element of $\Norm_G(P)$ so that its lift preserves $L,N,\widehat P$. Together with $\Frob^a$ the lift fixes $e$ and, after twisting the right action by a linear character of $N/L$, fixes $X$ up to isomorphism and fixes $c$. The complex induces a splendid Rickard equivalence for the corresponding blocks of $G$ and $N/Z$ invariant under the induced maps and twists.
\end{prop}
\begin{proof}
Use the parabolic subgroup and the extension of the cohomology in the construction of Lemma~\ref{ja:angle} with no extension of $G$. For the parabolic subgroup of upper block triangular matrices, take one block per eigenspace and order the eigenspaces by listing the cycles of $f$ consecutively, each in cyclic order. Denote its unipotent radical by $\mathbf{U}$ and set $d=\dim Y_{\mathbf{U}}$ for the corresponding Deligne--Lusztig variety. The Morita equivalence of~\cite[Theorem~7.5]{ar151104714} applies in the form of~\cite[Assumption~2.25 and Theorem~2.26]{ar201004468}, since $N^+/L$ is cyclic. Multiplication by $\hat b$ on the left of the cohomology in degree $d$ with its action of $N^+$ gives a Morita equivalence with a block $c^+$ of $N^+$. Choose a block $e$ of $L$ covered by $c^+$ and set $N=(N^+)_e$. Multiplication by $e$ on the right gives a Morita bimodule $Y$ for $\hat b,c$ with $c=c^+e$, by the Fong--Reynolds correspondence.

The construction gives a splendid Rickard complex $X$ with $\HH^d X\iso Y$, vertices of its terms contained up to conjugacy in $\DD L$, and a common defect group $\widehat P$ of $\hat b,e,c$. It uses the summand for $\hat b,e$ of the reduced complex for $S\times L$, induced on the right to $N$. The idempotent projecting onto $Y$ on homology lifts in the homotopy category by the calculation of the endomorphism algebra following Lemma~\ref{ja:angle}. Conjugate the groups and blocks so that $\widehat P$ maps to $P$.

The argument requires the invariance of the degrees of the Brauer constructions also for automorphisms of order divisible by $p$. Every $p$-subgroup $Q$ of $N$ lies in $L$. By the proof of Lemma~\ref{ja:angle}, the homology of $X(\DD Q)$ is concentrated in degree
\[
 d_Q=\sum_{\substack{i<j\\ f(i)>f(j)}}\dim\Hom_Q(V_j,V_i),
\]
where the $V_i$ are the geometric eigenspaces. Indeed the restriction of $X$ to $S\times L$ is homotopy equivalent to the summand for $\hat b,e$. On each cycle the sum consists of the terms pairing a chosen position with all other positions in that cycle. It is independent of the choice of position since rotating both indices by one step preserves each dimension. Since $Q$ acts semisimply in characteristic $r$, the dimensions are symmetric in $i,j$. Thus permutations of cycles, field automorphisms and passage to the dual on every space preserve $d_Q$ after relabelling. This calculation imposes no restriction on the order of the automorphism.

Use the lift in Lemma~\ref{lem:jalabel}. For Frobenius,
\[
 \HH_c^d(Y_{\mathbf{U}},k)=
 k\otimes_{\FF_p}\HH_c^d(Y_{\mathbf{U}},\FF_p)
 \qquad(d=\dim Y_{\mathbf{U}})
\]
with its two group actions by extension of constant coefficients. Thus $\Frob^a$ acts on the block idempotents multiplying the cohomology. For $\sigma$ use~\cite[Lemma~2.23 and Theorem~2.27]{ar201004468} to compare the varieties and then their cohomology in the respective dimensions. Together these maps preserve the restriction to $S\times L$ of the Morita bimodule for $\hat b,c^+$. By faithfulness the blocks of $L$ acting nontrivially on the right form precisely the orbit of $e$ under $N^+$. Further conjugation by an element of $N^+$ therefore fixes $e$ and preserves $N$.

Write $Y'$ for the image of $Y$ under the resulting maps. Its restriction to $S\times L$ is isomorphic to that of $Y$. Since $N/L$ is cyclic of order prime to $p$, induction of this restriction back to $S\times N$ gives the direct sum of the twists of $Y$ on the right by the characters of $N/L$, by tensoring with the regular module of $N/L$. The indecomposable $Y'$ is a summand since $|N:L|$ is prime to $p$. Thus twisting by some character $\lambda$ on the right gives back $Y$ and hence its block $c$. Neither Frobenius nor $\lambda$ changes the degrees $d_Q$. Consequently the two complexes have isomorphic cohomology in degree $d$ as bimodules and their Brauer constructions at each $\DD Q$ have homology in the same degree. They are homotopy equivalent by Lemma~\ref{ja:degrees}. Taking minimal representatives gives an isomorphism.

A final conjugation in $N$ arranges that $\widehat P$ is fixed, since character twists preserve defect groups. The product of the conjugating elements maps into $\Norm_G(P)$ because both the initial and the final automorphisms preserve $P$.

At $\DD Z_p$ take the Brauer construction of $X$ and its inverse. In each tensor product only the inclusion of $Z_p$ into the group over which the tensor product is taken can give a nonzero summand of the Brauer construction, since a conjugate of a subgroup of $\DD L$ projecting to a central element of $Z_p$ on one side projects to that same element on the other. The centraliser in this group is the whole group. Thus $X_0=X(\DD Z_p)$ and its dual still satisfy both identities. The left and right $Z_p$-actions coincide on their terms. For terms $V,W$ of $X_0$ and its dual, respectively, the map on pure tensors gives
\[
           (V\otimes_{kN}W)_{Z_p}\iso
           V_{Z_p}\otimes_{k[N/Z_p]} W_{Z_p},
\]
since the two $Z_p$-actions on each term coincide. The reverse product uses $S$ in place of $N$. Taking coinvariants preserves homotopies by additivity and commutes with duality by the norm isomorphism on the free $kZ_p$-modules. For a permutation module each coset fixed by $\DD Z_p$ has stabiliser containing $\DD Z_p$. The stabiliser of its $Z_p$-orbit in the quotient is therefore contained up to conjugacy in the image of the diagonal whenever the original stabiliser was contained up to conjugacy in the diagonal.

Finally $Z_{p'}$, the $p'$-part of $Z$, acts equally on the two sides of $Y$ and trivially on the left. By faithfulness the blocks $c,e$ have trivial central character there too. Projection to the quotient then induces an isomorphism from each block algebra to its image, and similarly for the Brauer correspondents by the Brauer map. These constructions commute with the automorphisms, Frobenius and the twist since $\lambda$ is trivial on $L$. See also the proof of Lemma~\ref{ja:transfer}.
\end{proof}

\begin{cor}\label{cor:jalower}
Let $e,N,\widehat P$ be as in Proposition~\ref{prop:jatransfer}. Suppose that the block of $L/Z_p$ obtained from $e$ by removing the twist by $\theta$ and factoring out $Z_p$ admits a normalised splendid Rickard complex invariant under the maps in Lemma~\ref{lem:jalabel} preserving $e,\widehat P$ and under $\Norm_N(\widehat P)$. Then $b$ admits a normalised splendid Rickard complex invariant under $\mathcal{A}(G,b,P)$ as in Theorem~\ref{th:jasplit}.
\end{cor}
\begin{proof}
Since $\theta$ is trivial on $Z_p$, twist back by $\theta$ on the group and its restriction on the normaliser. The image of $\Norm_N(\widehat P)$ in $N/Z_p$ is the normaliser of $\widehat P/Z_p$ since $Z_p\le\widehat P$. Now $Z_{p'}$ acts trivially, so one may use the corresponding blocks of the quotient by $Z_{p'}$. The normalisers correspond since the inverse image of a $p$-subgroup under a central $p'$-quotient has a unique Sylow $p$-subgroup. Apply Lemma~\ref{lem:top} if necessary and then Lemma~\ref{lem:jaup} to $L/Z\lhd N/Z$ with the characters of Proposition~\ref{prop:jatransfer}. Use Lemma~\ref{lem:jatop} with the complex for $G,N/Z$ obtained from $X$. Conjugation by an element of $\Norm_G(P)$ on both sides preserves the isomorphism class of the resulting complex.
\end{proof}

\subsection{Unipotent blocks of the general linear factors}
Call the automorphisms generated by inner automorphisms, field automorphisms and inverse transpose standard. On a special linear group also allow conjugation by elements of the full linear group.

\begin{prop}\label{prop:jafactor}
Let $t$ be a power of $r$ and let $B$ be a unipotent block of $\mathrm{GL}_m(t)$ with abelian defect group $D$. Then $B$ admits a normalised splendid Rickard complex invariant under all pairs of a standard automorphism and a power of Frobenius preserving $B,D$. If $p\mid t-1$ and $m<p$, then this also holds for the principal block of $\mathrm{SL}_m(t)$.
\end{prop}
\begin{proof}
For weight $0$ use the identity, taking the group in dimension $0$ to be trivial. Suppose $p\mid t-1$. By~\cite[(5D), (5E) and (6A)]{FS82} the unipotent block is principal and abelian defect in the general linear group forces $m<p$. Write $K$ for either matrix group in the statement. In the proof of Lemma~\ref{ta:torus} the summand of $B kK\br_D(B)$ with vertex $\DD D$ induces a splendid Morita equivalence. Indeed for the diagonal torus $T$ and $D=T_p$ the isomorphism of source algebras in that proof is an isomorphism of $D$-interior algebras with $k[D\rtimes\mathfrak{S}_m]$. Here $B$ denotes the principal block idempotent of $K$. Apply Lemma~\ref{lem:inertial} and Theorem~\ref{th:criterion}.

Suppose $e=\operatorname{ord}_p(t)>1$. The weight $w$ satisfies $0<w<p$, by the proof of~\cite[(5D)]{FS82} and by~\cite[(5E)]{FS82} for the block with empty core in dimension $ew$. Indeed, for $w\ge p$ a defect group contains a $p$-cycle permuting $p$ copies of the cyclic Sylow $p$-subgroup of $\mathrm{GL}_e(t)$ nontrivially. Use the construction for the general linear group in the proof of Proposition~\ref{ta:factors}. Change the $e$-core by affine simple reflections to a Rouquier core $\rho$ with each successive runner having at least $w-1$ more beads than its predecessor. This uses~\cite[Sections~6.1 and~7.3.1, Theorems~6.4 and~7.18]{ar0407205}. It remains to verify that the complexes in that construction are invariant also under arbitrary powers of Frobenius on the coefficients.
Work first over a splitting field of characteristic $0$. Each simple module affording a unipotent character is a summand of the permutation module on complete flags. Harish-Chandra induction with the trivial character on the last coordinate takes the module on flags in dimension $i-1$ to that in dimension $i$. On this module the endomorphism of induction is the image of $X_i$ in the quotient of the affine Hecke algebra by $X_1-1$. Its eigenvalues are powers of $t$ by~\cite[Sections~7.2.2 and~7.3.1]{ar0407205}. A monic polynomial with these roots annihilating the operator gives an annihilating polynomial after reduction on a stable lattice. By the proof of~\cite[Lemma~7.16]{ar0407205}, the reductions of ordinary unipotent characters span the Grothendieck group of the unipotent blocks. Taking a generalised eigenspace for any other eigenvalue is exact and gives zero in the Grothendieck group on every module. Hence it gives zero. In particular Frobenius fixes every eigenvalue used in the reflections. By the branching rule in characteristic $0$ the corresponding functor adds or removes a box of the given residue. After reduction the generalised eigenspace incorporates all the eigenvalues with the given residue, since the factors of the annihilating polynomial belonging to different residues are coprime over the valuation ring. The numbers of boxes of each residue determine the block in each rank. Thus all terms of a reflection have the same target block by~\cite[Remark~7.17 and the proof of Theorem~7.18]{ar0407205}.

Frobenius fixes the unipotent block idempotents. Indeed each such block contains a unipotent character. In type $\mathsf{A}$ these characters are rational linear combinations of Deligne--Lusztig inductions of the trivial character from tori, as recalled in the proof of Lemma~\ref{ja:blocks}. These inductions are Galois invariant. The averages over the unipotent radicals and the scalar group of the last coordinate, the Hecke operators and the adjunctions are defined over $\FF_p$. Hence Frobenius preserves the divided powers and the counits giving the differentials.

The proof of Proposition~\ref{ta:factors} gives the comparison for inverse transpose by right multiplication by the idempotent $e_i^-$ for the opposite parabolic subgroup, and for restriction by the inverse of the adjoint map. It applies to each standard automorphism, irrespective of its order. Indeed the comparison for inverse transpose is invertible on the generalised eigenspaces for all nonzero eigenvalues and intertwines both Hecke generators. Field automorphisms of the group fix the averages and the permutation matrices. To obtain inverse equivalences in the homotopy categories of bimodules as in the proof of Proposition~\ref{ta:factors}, apply~\cite[Theorem~6.4]{ar0407205} to modules with a commuting right action of each of the two blocks in turn. Before taking direct summands, the bimodules for induction are permutation modules projective on each side, since the groups over which the averages are taken have order prime to $p$. This gives splendid Rickard complexes to which Lemma~\ref{lem:jatop} applies. On both sides one may compose the automorphism with an inner automorphism preserving the chosen block to arrange that it fixes the chosen defect group.

In rank $ew+|\rho|$ set $H=\mathrm{GL}_e(t)$, $K_0=\mathrm{GL}_{|\rho|}(t)$ and
\[
                   J=(H\wr\mathfrak{S}_w)\times K_0 .
\]
The Green correspondent of the regular bimodule of the block with core $\rho$ and weight $w$, obtained by restricting its right action to $J$, induces a Morita equivalence with the product of the principal block of $H\wr\mathfrak{S}_w$ and the block of $K_0$ of defect $0$ with core $\rho$, by~\cite[Theorem~1 and proof in Section~2]{Turner02} and~\cite[Section~A, p.~82 and Theorem~A.1]{HM10}. In the proof by Turner $f=b_w$ has factor $f_0$ on $K_0$, the idempotent of the block with core $\rho$. Reduction preserves the bimodule isomorphisms giving the Morita equivalence, and the summand remains indecomposable with the same vertex. Indeed the orbit sums of the matrix units for a permutation basis span the endomorphism ring over either coefficient ring. Thus reduction is surjective on endomorphisms, also after multiplication by an idempotent on both sides. Thus the endomorphism algebra of the reduction of an indecomposable summand is local. The vertex is preserved by the description of the Brauer construction in terms of fixed basis elements.

Write $K$ for the general linear group of this rank. The common defect group is $D_0^w$ for a cyclic Sylow $p$-subgroup $D_0$ of $H$. The subgroup of order $p$ in $D_0$ acts irreducibly in dimension $e$ since $e=\operatorname{ord}_p(t)$. The kernels on the $w$ summands distinguish them up to permutation. The common fixed space is the summand of dimension $|\rho|$. Thus $\Norm_K(D_0^w)\le J$ and the normaliser of $\DD(D_0^w)$ in $K\times K$ lies in $K\times J$. Up to an inner automorphism each standard automorphism is a product of a field automorphism and a power of inverse transpose. For such a product it is possible to conjugate the image of $D_0$ back to $D_0$ by the same element of $H$ in each factor. The resulting automorphism preserves $J$, $D_0^w$ and both block idempotents. Uniqueness of the summand with vertex $\DD(D_0^w)$ gives invariance under this automorphism and under $\Frob$ on coefficients. Any other representative of the same outer automorphism preserving $D_0^w$ differs by conjugation by an element of $\Norm_K(D_0^w)\le J$. Simultaneous conjugation by this element gives an isomorphic bimodule.

Use the same normalised complex of Section~\ref{sec:cyclic} on each copy of $H$ and the identity for the block of $K_0$. Their tensor product is normalised, since at $\DD(D_0^w)$ the Brauer construction gives the tensor product of the corresponding regular bimodules in degree $0$ by the description with fixed basis elements. It is invariant under the indicated automorphisms and $\Frob$. It is invariant under permutations of the $w$ copies, using the usual signs for tensor products of complexes. As $\Norm_J(D_0^w)=(\Norm_H(D_0)\wr\mathfrak{S}_w)\times K_0$, this includes invariance under $\Norm_J(D_0^w)$. Apply Lemma~\ref{lem:jaup} to $H^w\times K_0\lhd J$ with trivial character, since $p\nmid w!$. The resulting complex for the indicated block of $J$ is invariant under all these maps. Lemma~\ref{lem:jatop} applied first to the Morita equivalence and then to the product of the reflections proves the proposition.
\end{proof}

\subsection{The kernel of the determinant}
\begin{proof}[Proof of Theorem~\ref{th:jasplit}]
Let $e_0$ be the block of $L$ obtained by removing the twist by $\theta$ from $e$. Apply Lemma~\ref{ja:blocks}\textup{(i)} and \textup{(ii)} with trivial extension. In its proof the idempotent of the series of $1$ of $L$ is the sum of the twists by characters of $M/L$ of the idempotent of the series of $1$ of $M$. The twisting characters are trivial on $L$. Thus some unipotent block of $M$ covers $e_0$.

First let $p\nmid q-1$. Here $Z_p=1$. By the same lemma the unipotent block $B$ of $M$ covering $e_0$ is unique and has abelian defect group $\widehat P$. If $\Omega=\Hom(M/L,k^\times)$, the twists $\chi B$ for $\chi\in\Omega$ are pairwise distinct with sum $e_0$. In particular $e_0$ is $M$-stable. Conjugacy of defect groups in $L$ gives
\[
        M=L \Norm_M(\widehat P),\qquad
        \Norm_M(\widehat P)/\Norm_L(\widehat P)\iso M/L .
\]
The images $\br_{\widehat P}(\chi B)$ are nonzero and orthogonal since the Brauer map is multiplicative and commutes with twisting by a linear character. They sum to $\br_{\widehat P}(e_0)$. The action of $\Omega$ permutes the corresponding summands regularly. Hence the argument with the algebra of $\Omega$-fixed points in the proof of Lemma~\ref{ja:blocks} applies also to the normalisers. This gives the two isomorphisms
\[
 \begin{split}
          kLe_0&\longrightarrow kMB,\qquad x\longmapsto xB,\\
 k\Norm_L(\widehat P)\br_{\widehat P}(e_0)&\longrightarrow
 k\Norm_M(\widehat P)\br_{\widehat P}(B),\qquad
 y\longmapsto y\br_{\widehat P}(B).
 \end{split}
\]
These isomorphisms commute with the maps in Corollary~\ref{cor:jalower} since they preserve the unique unipotent block covering $e_0$. Choose the complex of Proposition~\ref{prop:jafactor} on one factor of $M$ in each orbit and carry it to the others by these maps. The stabiliser of the factor preserves the choice up to isomorphism. Thus the external tensor product is invariant, including under permutations of factors. Pulling it back by the two isomorphisms restricts the group actions on the terms. Hence the terms remain $p$-permutation bimodules projective on both sides, with twisted diagonal vertices since a subgroup of a twisted diagonal subgroup is again of that form. The dual restricts as well, and the two homotopy equivalences in the definition of a splendid Rickard complex still hold. Apply Lemma~\ref{lem:top} and Corollary~\ref{cor:jalower}.

Now suppose $p\mid q-1$. By Lemma~\ref{ja:blocks}\textup{(ii)}
the block $e_0$ is principal and $\widehat P$ is Sylow in $L$.
Thus $L/Z_p$ has abelian Sylow $p$-subgroups. Apply
Proposition~\ref{prop:uoppproduct} with $K_i=\mathrm{GL}_{m_i}(q^{d_i})$
and central subgroup $Z_p$. Indeed $p\mid q^{d_i}-1$ for each $i$,
and the product of the special linear groups lies in the kernel
of the product of the norms of the determinants. The maps of
Lemma~\ref{lem:jalabel} on $M$ permute factors with the same
$d_i,m_i$ and use standard automorphisms and powers of $\Frob$.
This includes conjugation by $\Norm_N(\widehat P)$, since its elements
permute the eigenspaces compatibly with the cycles.
The maps needed in Corollary~\ref{cor:jalower} preserve $L,Z_p$
and $\widehat P/Z_p$. This proves the required
invariance. In the proof of Proposition~\ref{prop:uoppproduct} for general linear groups
use Proposition~\ref{prop:jafactor} and Lemma~\ref{lem:jaup}, independently of Theorem~\ref{th:jasplit}.
Now apply Corollary~\ref{cor:jalower}.
\end{proof}

\subsection{Exceptional covers of the split groups}\label{sec:jaexceptional}

\begin{prop}\label{prop:ja34covers}
Let $p=3$ and let $G$ be a perfect central cover of $\mathrm{PSL}_3(4)$ whose centre is a nontrivial cyclic $2$-group. Let $b$ be a block with nontrivial defect group $P$ such that the central character of $b$ on $\Zent(G)$ is faithful. Then $b$ admits a normalised splendid Rickard complex invariant under $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
Write $H=\Norm_G(P)$, $A=kGb$ and $C=kHc$ for the Brauer correspondent. By~Lemma~\ref{ta:finite} there are three covers up to isomorphism, denoted by $2,4_1,4_2$. For each faithful central character there is one block of positive defect, with Sylow defect group $P\iso C_3^2$. The bimodule $M=c\,kG b$ induces a stable equivalence of Morita type from $A$ to $C$ by restriction and projection. It is a summand of the permutation module on $G$ for $H\times G$, projective on both sides and invariant under $\mathcal{A}(G,b,P)$.

The point stabilisers on $G$ for $H\times G$ are conjugate to
$\DD H$, so $M$ has twisted diagonal vertices.
By Lemma~\ref{ta:three} the images of the simple $A$-modules in the stable category
of $C$ under this equivalence lift to an $\mathcal{A}(G,b,P)$-invariant
simple-minded collection. Apply Corollary~\ref{cor:green} to $M$.
\end{proof}

\begin{thm}\label{th:jaall}
Let $p$ be odd. Then the sufficient condition at the end of Theorem~\ref{th:main} holds for every nonabelian simple group $\mathrm{PSL}_n(q)$.
\end{thm}
\begin{proof}
Now allow $p=r$ as well. Let $(G,b)$ satisfy \textup{(i)}--\textup{(iii)} of Theorem~\ref{th:main} with $G/\Zent(G)\iso\mathrm{PSL}_n(q)$. Use Theorem~\ref{th:rankone} for $n=2$, including the exceptional multipliers at $q=4,9$. For $n\ge3$ the universal cover is the special linear group except at $(n,q)=(3,2),(4,2),(3,4)$ by~\cite{GLS98,Atlas85}. See also~\cite[Chapter~5, Table~1]{ar12116350}. The first two simple groups are $\mathrm{PSL}_2(7)$ and $\mathfrak{A}_8$, covered by Theorems~\ref{th:rankone} and~\ref{th:alternating}. For $\mathrm{PSL}_3(4)$ the multiplier is $C_3\times C_4^2$ and the simple group has order $2^6 3^2\cdot5\cdot7$. If $p\ne3$ the defect groups are cyclic since the centre is a $p'$-group. Apply Section~\ref{sec:cyclic}. If $p=3$ the centre is cyclic of order $1,2$ or $4$. Apply Theorem~\ref{th:jasplit} to the simple group and Proposition~\ref{prop:ja34covers} when the centre has order $2$ or $4$.

In all remaining cases $G$ is a quotient of $\mathrm{SL}_n(q)$ and the kernel contains the $p$-part of its centre. In nondefining characteristic use Theorem~\ref{th:jasplit}. If $p\mid q$, the central kernel has order prime to $p$ and the blocks of the quotient correspond to the blocks of the special linear group having trivial character on the kernel. Blocks of positive defect have full defect by~\cite[Section~8.5]{Humphreys}. The upper unitriangular group contains the noncommuting transvections $1+e_{12},1+e_{23}$ and embeds in the central quotient. Thus no block of positive defect has abelian defect groups in this case.
\end{proof}

\section{Further blocks in characteristic \texorpdfstring{$3$}{3}}\label{sec:morethree}

Continue to write $U_P$ for the bimodule for the normaliser obtained from a bimodule $U$ inducing a Puig equivalence from a block to itself and use~\eqref{eq:puig} to obtain invariant complexes. Two observations will be needed for groups where distinct Sylow subgroups can have nontrivial intersection.

\subsection{The Green correspondent of the block algebra}
Suppose that $D$ is the principal block algebra of $kR$ for a group $R$ with an abelian Sylow $p$-subgroup $P$. Let $N=\Norm_R(P)$ and let $B$ be its principal block algebra. The indecomposable summand $F$ of the restriction of $D$ to $N\times R$ belonging to $B$ on the left and having vertex $\DD P$ is unique. Indeed the Brauer quotient of the restriction there is the regular bimodule of the principal block of $\Cent_R(P)$, which is indecomposable. Thus $F$ is the Green correspondent of $D$.

For a bimodule $U$ inducing a Puig equivalence from $D$ to itself,
\begin{equation}\label{eq:greeninter}
                  F\otimes_D U\iso U_P\otimes_B F.
\end{equation}
Indeed both sides are indecomposable by Morita equivalence. Let $\DD_\varphi P$ be a vertex of $U$. Any subgroup of $N\times R$ of order $|P|$ conjugate in $R\times R$ to this vertex is already conjugate to it in $N\times R$, since $P$ is the unique Sylow $p$-subgroup of $N$. The same holds for $\DD P$. The first product is the summand of the restriction of $U$ with vertex $\DD_\varphi P$, since the remaining summands of the restriction of $D$ have smaller vertices. In the second product the same Brauer quotient at $\DD_\varphi P$ occurs by~\cite[Theorem~6.7(b),(c)]{ar231210258}, as in the proof of~\eqref{eq:comp}. To see uniqueness of the contributing factorisation, the twisted diagonal vertices of order $|P|$ in $F$ come from the regular bimodule by restriction, hence act on $P$ through $N$. They all give the factorisation through $\DD P$ up to conjugation in the intermediate $N$, with principal blocks of the centralisers. The action of the normaliser is the one in Section~\ref{sec:top}. The Brou\'e correspondence proves~\eqref{eq:greeninter}.

Suppose $\Cent_R(P)=P\times Z$ for a central $p'$-subgroup $Z$ of $N$. Then $B\iso k[N/Z]$ with $N/Z\iso P\rtimes E$ and $E=N/\Cent_R(P)$. In particular, as in Lemma~\ref{lem:TI}, on passing to $N/Z$ the functor induced by $U_P$ acts by twisting by an automorphism of $P\rtimes E$ induced by an automorphism of $P$ normalising $E$, followed by tensoring with a linear character of $E$. It permutes the Green correspondents of the simple trivial source $D$-modules with vertex $P$. Indeed $U$ takes these modules to modules of the same kind. The tensor product of $p$-permutation bimodules is again a $p$-permutation bimodule by the formula for the product of bisets. The order of a vertex cannot increase in either direction. In restriction to $N$ the only summand with vertex $P$ is the Green correspondent, and it occurs in $F$ applied to the module, since the other bimodule summands have smaller vertices. Its block is principal by Brauer correspondence. Now apply~\eqref{eq:greeninter}.

\begin{prop}\label{prop:HSsix}
Let $b$ be a block of $kG$ Puig equivalent in characteristic $3$ to the principal block of $\mathfrak{A}_6$, $\mathfrak{S}_6$ or $\mathrm{HS}$. Then~\eqref{eq:strong} holds for $b$ with a single complex invariant under $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
For the two groups of degree $6$ take $P$ generated by two disjoint $3$-cycles, so $Z=1$. In $\mathfrak{A}_6$ the only simple trivial source module in the principal block is trivial. A nontrivial simple is faithful and has dimension at most $4$~\cite[Section~5.3.2.1]{ar10101378}, while $P$ cannot permute a basis of this size faithfully. In $\mathfrak{S}_6$ restriction to $\mathfrak{A}_6$ is semisimple by Clifford theory, with constituents in the principal block, and each constituent is again a $p$-permutation module. Hence the only possibilities are the trivial and sign modules, and both occur, as $P$ is self-centralising. In particular the character in $U_P$ extends to $R$, by considering the image of the trivial module.

Here $E$ is $C_4$ or $D_8$, respectively. Its normaliser in $\mathrm{GL}_2(3)$ is $\Gamma\mathrm{L}_1(9)$ in both cases, since $C_4$ is characteristic in $D_8$ and $D_8$ has index $2$ in the normaliser of $C_4$. As for $M_{10}$ this entire group is induced by $\Aut(\mathfrak{A}_6)_P$, also acting on $\mathfrak{S}_6$. Thus the vertex and the Brauer quotient there show that the functor given by $U$ acts by twisting by an automorphism of the group and tensoring with a linear character. Use the complex for $\mathfrak{A}_6$ of Theorem~\ref{th:rankone} and its extension to $\mathfrak{S}_6$, as in Lemma~\ref{lem:mten}, to obtain~\eqref{eq:puig}.

For $\mathrm{HS}$ the centraliser is $P\times C_2$ and $E=\mathrm{SD}_{16}$~\cite[Sections~5.1 and 5.6.4]{ar10101378}. Three of the four linear characters of $E$ occur as the Green correspondents just considered. Indeed the complete list in~\cite[Section~5.6.4.1]{ar10101378} contains the linear characters numbered $1,3,4$ and four nonsimple modules. Every simple of $B$ is a $p$-permutation module with vertex $P$ by inflation from $E$, and its Green correspondent has the same source. Thus these are precisely the linear characters among the Green correspondents in question. Since $E$ is self-normalising the vertex may be taken to be $\DD P$. Tensoring with a linear character can preserve a subset of size $3$ of the four linear characters only if the tensor factor is trivial. Thus $U$ is the regular bimodule by its Brauer quotient at $\DD P$. Proposition~\ref{prop:sd} now suffices.
\end{proof}

\begin{cor}\label{cor:hnco}
Let $p=3$ and let $b$ be block $2$ of $\mathrm{HN}$ or block $3$ of $\mathrm{Co}_1$ in the numbering of Section~\ref{gr:17.2}. Then $b$ satisfies~\eqref{eq:strong}.
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:HSsix} to the reductions to $k$ of the Puig equivalences with the principal blocks of $\mathrm{HS}$ and $\mathfrak{S}_6$ in~\cite[Theorem~1.4]{ar09065124} and~\cite[Theorem~1.5]{ar13097153}, respectively.
\end{proof}

\subsection{Two-term complexes}
Use the calculation in Section~\ref{gr:17.5.2} in the following form. Suppose that an invariant splendid stable equivalence of Morita type as in Corollary~\ref{cor:green} sends the simple modules, modulo projectives, to a set $\mathcal{T}$ of simple modules and modules $C_i$ with simple heads $T_i$ indexed by the remaining simple modules. Suppose that each $C_i$ is nonsimple with socle among the $T_j$, and that the only composition factor of the kernel $K_i$ of the projective cover $P_i\to C_i$ among the $T_j$ is its socle $T_i$, with multiplicity $1$. Take the modules in $\mathcal{T}$ in degree $0$ and replace $C_i$ by
\[
                       [P_i\longrightarrow C_i]\iso K_i[1]
\]
in the derived category, with $C_i$ in degree $0$. This set of isomorphism classes is invariant, since twisting preserves simplicity of the representatives without projective summands and takes projective covers to projective covers.

The calculation with the exact sequences of the projective covers in
Section~\ref{gr:17.5.2} applies here. It uses only the stated
socles and the multiplicities of the $T_j$ in the $K_i$.
Thus these objects form a simple-minded collection, and
Corollary~\ref{cor:green} applies.

When the bimodule is $F$ above, this procedure also gives~\eqref{eq:puig}. By~\eqref{eq:greeninter} the functor $U_P$ permutes the images without projective summands and thus preserves the constructed collection. The products in~\eqref{eq:puig} are isomorphic modulo projective bimodules by dualising the same identity and tensoring on the left by $U$ and on the right by $U_P$, so the final argument of Lemma~\ref{lem:psl34} applies. The normalisation at $\DD P$ follows from the Brauer quotient of $F$ there.

\begin{prop}\label{prop:a8green}
Let $b$ be a block of $kG$ Puig equivalent to the principal block of $\mathfrak{A}_8$ in characteristic $3$. Then~\eqref{eq:strong} holds for $b$ with a single complex invariant under $\mathcal{A}(G,b,P)$. In particular this holds for block $7$ of $2.\mathrm{HS}$ and block $6$ of $J_4$.
\end{prop}
\begin{proof}
By~\cite[Lemmas~2.6, 3.7 and 3.8]{KMN13}, on passing from right to left modules by inversion, the Green correspondent $F$ induces a splendid stable equivalence of Morita type. For the normaliser $P\rtimes D_8$ the images without projective summands are four of its five simples and a uniserial module $1c/2/1c$ whose head and socle are both the remaining simple module $1c$. Here $2$ denotes the simple module of dimension $2$. The diagonal Cartan entry at $1c$ is $3$, by counting the orbits on $P$ in $kP\otimes 1c$ restricted to $D_8$. In the action by signed permutation matrices the orbits consist of the zero vector, the four nonzero vectors on the coordinate axes and the four remaining vectors. Thus the kernel of the projective cover of $1c/2/1c$ contains $1c$ with multiplicity $1$ as required. The last assertion uses the Puig equivalences of~\cite[Theorem~1.5]{KMN13} and~\cite[Theorem~1.2]{ar12122775}.
\end{proof}

\begin{prop}\label{prop:hssecond}
Let $p=3$ and let $b$ be block $2$ of $\mathrm{HS}$. Then $b$ satisfies~\eqref{eq:strong}.
\end{prop}
\begin{proof}
Let $F$ be the Green correspondent of the block algebra in $ckGb$. By Sections~\ref{gr:17.5.1} and~\ref{gr:17.5.2} it induces a stable equivalence of Morita type, with the two nonsimple images
\[
                    T_1/T_7/T_3,\qquad T_3/T_6/T_1
\]
in the notation of~\cite[Section~5.6.4.3]{ar10101378}. In particular the argument for $Q$ of order $3$ uses the Brauer construction at $\DD Q$, and the kernels of the two projective covers satisfy the multiplicity condition above. The bimodule $F$ is a $3$-permutation bimodule with vertex $\DD P$ and is invariant up to isomorphism under $\mathcal{A}(G,b,P)$. Indeed every such pair preserves $ckGb$ and the unique summand with vertex $\DD P$. Therefore the construction of the two-term complexes above gives the required invariant collection. Apply Corollary~\ref{cor:green}.
\end{proof}

\subsection{Block \texorpdfstring{$2$ of $\mathrm{Fi}_{24}'$}{2 of Fi24'}}\label{sec:fithree}

\begin{prop}\label{prop:fithree}
Let $p=3$, $G=\mathrm{Fi}_{24}'$ and let $b$ be block $2$ of $G$. Then $b$ is Puig equivalent to the principal block of $\mathfrak{A}_6$. In particular~\eqref{eq:strong} holds for $b$ with a single complex invariant under $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
Section~\ref{gr:17.5.7} proves that the composite of three specified functors induces a Morita equivalence on removing projective bimodule summands. The next step is to show that the bimodule giving this equivalence is a $3$-permutation module. Right modules may be changed to left modules by inversion without changing this property.

Write $P\iso C_3^2$ for the defect group denoted by $D$ there. Thus $N=\Norm_G(P)$, $K=G_2(3)$ and $J=N/K\iso P\rtimes C_4$. The first functor is induced by the Green correspondent of the regular bimodule of the block, a summand of the bimodule giving restriction. The second comes from the matrix algebra over $kJ$. Here $W=X(P)$ is projective over $k[N/P]$. Indeed its restriction to $K$ is the Steinberg module and $K$ has index $4$ in $N/P$. Hence $W$ and its dual inflated to $N$ are $3$-permutation modules. For right modules, the bimodule inducing this Morita equivalence is $W^*\otimes_k kJ$, with $N$ acting diagonally on the left and $J$ by right multiplication on the second factor. It is therefore a $3$-permutation bimodule. The last functor is induced by a summand of the bimodule giving induction from a Sylow normaliser to $\mathfrak{A}_6$.

All three bimodules are projective on each side. Their tensor product over the two intervening group algebras is a $3$-permutation module by the formula for the tensor product of bisets. Thus the summand giving the Morita equivalence has trivial source and a twisted diagonal vertex. This proves the first assertion. For the second apply Proposition~\ref{prop:HSsix}.
\end{proof}

\subsection{The faithful blocks of defect \texorpdfstring{$2$}{2} of the covers of \texorpdfstring{$M_{22}$}{M22}}

\begin{prop}\label{prop:m22covers}
In characteristic $3$, let $b$ be block $6$ of $G=2.M_{22}$ or one of the two blocks $10,11$ of $G=4.M_{22}$ in the numbering of Section~\ref{gr:17.2}. Then~\eqref{eq:strong} holds for $b$ with a single complex invariant under $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
Write $G$ for the cover, $Z=\Zent(G)$, $P\in\operatorname{Syl}_3(G)$, $N=\Norm_G(P)$ and $C=\Cent_G(P)$. Let $A=kGb$ be one of the indicated blocks and $B=kNc$ its Brauer correspondent. By~\cite[Sections~2.1--2.2]{MS},
\[
 P\iso C_3^2,\qquad C=P\times Z,\qquad E=N/C\iso Q_8,
\]
with $E$ regular on the nonzero vectors. Here $c$ is the idempotent of $kZ$ corresponding to the central character of $b$. The assertions for the double cover follow by factoring out the central involution of $4.M_{22}$. Centralisers and normalisers lift since each element of order $3$ in the quotient has a unique lift of order $3$.

For the double cover, restriction to $N$ followed by projection onto $B$ induces a Morita equivalence after removal of projective bimodule summands, by Section~\ref{gr:17.5.5}. The bimodule $ckGb$ giving this functor is a $3$-permutation bimodule projective on each side and is invariant under $\mathcal{A}(G,b,P)$. Its summand inducing the Morita equivalence is the unique nonprojective indecomposable summand as a bimodule, up to isomorphism, and is therefore invariant as well. Apply Lemma~\ref{lem:top} to normalise this equivalence. The bimodule used in that lemma is invariant since conjugate maximal Brauer pairs give isomorphic induced bimodules.

For $4.M_{22}$ the outer involution interchanges the two faithful blocks of defect $2$ by~\cite[Section~2.1]{MS}. So does $\Frob$, since it interchanges the two primitive fourth roots of unity. Fix one block $b$ and consider $\mathcal{A}(G,b,P)$. The construction uses the exact functor of M\"uller and Schaps~\cite[Sections~2.3--2.4]{MS} inducing a stable equivalence and their module computations in~\cite[Section~3.1]{MS}. The aim is to construct a complex of $3$-permutation bimodules and determine the action on the images of the simple modules.

Write $M$ for the $(B,A)$-bimodule of their functor after removing projective bimodule summands. It is projective on each side by exactness and preservation of projectives. First note that it induces a stable equivalence of Morita type. By symmetry the functor given by $M\dual$ is both left and right adjoint to that given by $M$, also in the stable categories. Tensoring the unit $A\to M\dual\otimes_B M$ with any simple gives an isomorphism in the stable category. A left inverse there is a left inverse already on modules since the simple is nonprojective. Thus this map is injective with projective cokernel. In particular the unit remains injective after tensoring on the right with $A/\rad A$. The unit is a split injection on the right between projectives. Its cokernel $U$ is right projective and $U\otimes_A S$ is projective for every simple $S$. Hence $U$ is projective as a bimodule by
\[
 \operatorname{Ext}^1_{A\otimes A^{\op}}(U,\Hom_k(S,S'))
    \iso\operatorname{Ext}^1_A(U\otimes_A S,S')=0
\]
for all simples $S,S'$. These $\Hom_k(S,S')$ exhaust the simple bimodules. The other unit gives the reverse identity. Tensoring with $M\dual$ therefore gives an isomorphism from the endomorphism ring of $M$ modulo maps through projectives to the stable centre of $A$. The latter is local as a quotient of the centre of $A$. Thus $M$ is indecomposable since its projective summands have been removed. It takes simple modules to indecomposable nonprojective modules by~\cite[Theorem~2.1(ii)]{hfLinck}.

Let $W$ be the tensor-induced module in~\cite[Section~2.3]{MS}. Its restriction to $P$ is
\[
 W_P\iso\bigotimes_{|Q|=3,\ Q<P}
       \operatorname{Inf}_{P/Q}^P\Omega_{k[P/Q]}k.
\]
Indeed each factor is the Jordan block of size $2$ on its quotient and the four kernels are distinct. On $P\times G$ the two idempotents in the formula for the functor in~\cite[Section~2.4]{MS} split $M$ off $W_P\otimes_k kG$ with $P$ acting diagonally on the left and $G$ by right multiplication on the second factor. Only the action of $P$ on the left is needed here. This module is induced from $W_P$ on $\DD P$. Inducing back and using $3\nmid|N:P|$ gives
\begin{equation}\label{eq:m22ind}
                  M\mid\Ind_{\DD P}^{N\times G} W_P .
\end{equation}

Form the complexes
\[
 Y=\bigotimes_{|Q|=3,\ Q<P}[\,k[P/Q]\longrightarrow k\,],
       \qquad L=\Ind_{\DD P}^{N\times G}Y
\]
with augmentations in degrees $0$ and $1$. Then $\HH^0 Y=W_P$ with no other homology. Permuting the factors with the signs for interchanging factors in a tensor product of complexes gives isomorphisms with the twists by all automorphisms of $P$, and the complex is defined over $\FF_3$. The complex $Y\otimes_k Y\dual$ is homotopy equivalent over $kP$ to its homology in degree $0$. For a single factor before inflation the two extreme terms of its tensor with its dual are free over the cyclic quotient, so the acyclic ends split. Inflate and tensor the splittings.

Both $L\otimes_{kG}L\dual$ and $L\dual\otimes_{kN}L$ are likewise homotopy equivalent as complexes of bimodules to their homology in degree $0$. Use the double coset decomposition in the proof of Proposition~\ref{prop:alt-rock}. For a representative $g$ the summand in the first product is induced from $\DD_\varphi Q$, where $Q=P\cap g^{-1}Pg$ and $\varphi(x)=gxg^{-1}$. The complex on $Q$ is $\varphi^*Y\otimes_k\Res^P_Q Y\dual$. Since $P$ is elementary abelian, $\varphi$ extends to an automorphism of $P$, so the preceding splitting applies before induction. The argument for the second product interchanges $Y$ and $Y\dual$. Terms and homology of $L$ are projective on each side. As in that proof, use adjunction to take maps from the regular bimodule to $L\otimes_{kG}L\dual$ and obtain
\[
          \End_{K^b(k[N\times G]\text{-}\mathrm{mod})}(L)
                \xrightarrow[\HH^0]{\ \sim\ }\End_{k[N\times G]}(\HH^0L).
\]
Lift the summand~\eqref{eq:m22ind} to an indecomposable summand $T$ of $L$ in the homotopy category. It is a complex of $(B,A)$-bimodules by the same isomorphism. Choose a representative of $T$ which is a direct summand as a complex, as in the proof of Proposition~\ref{prop:alt-rock}. Its tensor products with its dual are summands of the preceding tensor products, hence are homotopy equivalent to the respective regular bimodules plus projective bimodules, all in degree $0$. Thus $T$ is invertible modulo projective bimodules and has $3$-permutation terms with vertices subconjugate to $\DD P$.

Let $J=\Norm_{N\times G}(\DD P)=(C\times C)\DD N$. The complex $L(\DD P)$ is the regular $k[J/\DD P]$-module in degree $4$, since only the cosets in the normaliser are fixed and $Y(P)$ is $k$ in that degree. The Brauer construction induces a surjection $\End(L)\to\End(L(\DD P))$. Indeed each right translation of the cosets by an element of $J$ lifts to a chain map from $L$ to itself by using the isomorphism for $Y$ under the induced automorphism of $P$. Rescaling removes the scalar on $Y(P)$. Multiplication by the idempotents of two summands gives surjectivity on homomorphisms between the summands. Hence indecomposable summands with isomorphic nonzero Brauer quotients at $\DD P$ are isomorphic. Indeed lift mutually inverse maps of these quotients. Both composites are units since the endomorphism rings are local and a nilpotent cannot induce the identity on a nonzero quotient.

Applying~\cite[Theorem~6.7(b)]{ar231210258} to the terms of the tensor product at $\DD P$ gives
\[
          T(\DD P)\otimes_{kCc}T(\DD P)\dual\iso kCc
\]
and the reverse identity. Indeed projective bimodule summands disappear and there is one intermediate conjugacy class of embeddings by the bound on the vertices and control of fusion. Thus $T(\DD P)$ has rank~$1$ on either side over $kCc\iso kP$. As a projective $k[J/\DD P]$-module its head modulo $(P\times P)/\DD P$ is one-dimensional. On $Z\times Z$ the two central characters are determined by $c$ and $b$, so the head differs from that of $kCc$ only by a character of $E$. Tensor on the $N$-side with the inverse of this character, inflated to $N$. This preserves $L$ up to isomorphism by the tensor identity since the twist is trivial on $P$. After twisting, $T(\DD P)$ is the regular bimodule $kCc$ in degree $4$, with its action by diagonal conjugation, by uniqueness of projective covers. Each element of $\mathcal{A}(G,b,P)$ preserves $L$ and this Brauer quotient up to isomorphism. Thus it preserves $T$ by the preceding uniqueness. Denote the homology of the twist again by $M$.

For the images of the simple modules use~\cite[Section~3.1, Tables~2 and~3]{MS}. For a simple $S$ of $A$, restriction of $M\otimes_A S$ to $P$ is a summand of $W_P\otimes_k S|_P$. Every indecomposable summand of this restriction of $M\otimes_A S$ has vertex $P$. Indeed $\dim S$ is prime to $3$, so $S$ has vertex $P$. The inverse functor cannot increase the order of a vertex since by~\eqref{eq:m22ind} it is a summand of restriction to $P$, tensor with $W_P\dual$ and induction from $P$. An indecomposable $N$-module with vertex $P$ restricts to a sum of conjugates of its source since $P\lhd N$.

Table 2 gives $S|_N=S'\oplus(\text{projective})$. In Table 3 the summands of $W\otimes S'$ other than the one with vertex $P$ are projective or have vertices of order $3$. In order of dimensions $56,56,64,160,160$ the indicated summands are a cosyzygy of a one-dimensional module, a syzygy of a one-dimensional module, a module with three simple radical layers of dimensions $1,2,1$, and two one-dimensional modules. Each restricts indecomposably to $P$. For the syzygies this follows by restricting the projective covers of dimension $9$, and for the module with three layers by its simple one-dimensional head since $\rad(kN)=(\rad kP)kN$. Thus in each case $W_P\otimes_k S|_P$ has just one indecomposable summand with vertex $P$, up to isomorphism, and it occurs once. It must give the restriction of $M\otimes_A S$ to $P$.

Two extensions to $N$ of an indecomposable $P$-module with the same central character differ by a linear character of $E$. Indeed the space of $P$-maps modulo its radical is a line on which $N/P$ acts. After twisting to fix that line, average a lift of a generator over $N/P$ to obtain an isomorphism. This argument allows the two actions of $N$ discussed in~\cite[Sections~2.4--2.5]{MS} to differ. It even allows a separate twist for each module.

Write $V_2$ for the unique simple $B$-module of dimension $2$. The five images must have the form
\[
          \Omega^{-1}a,\quad \Omega b_1,\quad V,\quad c_1,\quad d,
             \qquad V=b_1/V_2/a
\]
with layers written from head to socle and $a,b_1,c_1,d$ the four distinct one-dimensional simple modules. Indeed a homomorphism in either direction between a simple module and a module without projective summands vanishes if it factors through a projective. There are no nonzero morphisms between distinct images in the stable category. This excludes $c_1,d$ from the heads and socles of the other images. Also $a\ne b_1$ since
otherwise there would be a nonzero morphism from $\Omega b_1$ to $\Omega^{-1}a$ in the stable category, since $\operatorname{Ext}^2_B(a,a)\ne0$. Indeed $B\iso k[P\rtimes Q_8]$ by~\cite[Section~2.1]{MS} and the exterior square of $\HH^1(P,k)$ in $\HH^2(P,k)$ is fixed by $Q_8$, which acts with determinant $1$. Since $3\nmid |Q_8|$, this gives a nonzero element of $\operatorname{Ext}^2_B(a,a)$. If $V$ had head $a$, the projective cover map would factor through $\Omega^{-1}a$ and give a nonzero morphism to $V$ in the stable category. It kills the socle since $V$ is nonprojective, and a factorisation through a projective would lift to the cover, impossible on the head. Dually its socle cannot be $b_1$. This proves the assertion.

Take the collection
\[
                a[1],\quad b_1[-1],\quad V,\quad c_1,\quad d.
\]
In degree $0$ the positive Ext groups that occur vanish since they are spaces of morphisms between the images of distinct simple modules in the stable category. The unshifted modules have endomorphism ring $k$ and no nonzero homomorphisms between distinct ones by their heads and socles and the multiplicity $1$ of the head of $V$. In negative degrees the other spaces to consider are the spaces of homomorphisms between distinct one-dimensional modules, $\Hom(V,a)$, $\Hom(b_1,V)$ and $\operatorname{Ext}^1_B(b_1,a)$. These vanish by the layers and the second radical layer $V_2$ of the projective cover of $b_1$~\cite[Section~3.1]{MS}. The four one-dimensional modules and the layers of $V$ give generation. By invariance of $T$, the group $\mathcal{A}(G,b,P)$ permutes the images without projective summands. The two modules of dimension $8$ are distinguished by their heads of dimensions $1$ and $2$, and $V$ is the unique image of dimension $4$. Thus the collection is invariant.

Apply Proposition~\ref{prop:realize} with $Z=1$ to $T\dual$
modulo projective bimodules. By the argument following
Corollary~\ref{cor:green}, $M_n\langle n\rangle$ represents
$T\dual\iso M\dual$ in the singularity category of bimodules
for sufficiently small $n$. Thus for $M_n\dual$ use the collection
translated by $\langle n\rangle$. The resulting invariant splendid
equivalence can be normalised by Lemma~\ref{lem:top}. The other
faithful block is obtained by applying $\Frob$.
\end{proof}

\subsection{Stable equivalences for three blocks of the Baby Monster}
\label{sec:bthreestable}

Now consider the three stable equivalences used in Section~\ref{gr:17.6}. The argument requires the action of $\Frob$ on the bimodules themselves, including the modules inducing the Morita equivalences between the matrix algebras and the group algebras. To treat the Green correspondents directly, apply the Brauer construction at the subgroups of order $3$. Use the groups of Section~\ref{gr:17.6.1}, the subgroup structures in~\cite[pp.~80, 163 and 217]{Atlas85} and the character tables and class fusions in~\cite{CTblLib,GAP}.

\begin{prop}\label{prop:bthreestable}
Let $b$ be one of the blocks $2,3,6$ of $\mathbb{B}$ in characteristic $3$ with defect group $P$, normaliser $N$, inertial quotient $E$ and Brauer correspondent $c$. Then $P\iso C_3^2$ and
\[
 \begin{array}{c|ccc}
 b&2&3&6\\ \hline
 E&\mathrm{SD}_{16}&\mathrm{SD}_{16}&D_8\\
 kNc&\operatorname{Mat}_{729}(k[P\rtimes E])&
 \operatorname{Mat}_{729}(k[P\rtimes E])&
 \operatorname{Mat}_{1458}(k[P\rtimes E]).
 \end{array}
\]
The last row gives the isomorphism type of $kNc$. The Green correspondent of the regular bimodule of $k\mathbb{B}b$ induces a stable equivalence of Morita type with $kNc$. By composition through $k[P\rtimes E]$ there are stable equivalences of Morita type with the principal block of $\mathrm{HS}$ in the first two cases and of $\mathfrak{S}_6$ in the last. The equivalences use the Green correspondent for $\mathrm{HS}$ and restriction and its adjoint for $\mathfrak{S}_6$. The bimodules are $3$-permutation bimodules with twisted diagonal vertices, invariant up to isomorphism under $\Frob$. The equivalences commute with duality, also after composition with tensoring over $k$ by any linear character of $E$ inflated to $P\rtimes E$.
\end{prop}

\begin{proof}
Let $G=\mathbb{B}$. By Section~\ref{gr:17.6.1}, $P\iso C_3^2$ and every nonidentity element of $P$ is in class $3A$. Write $P=Q\times V$ with $Q=\langle u\rangle$ and $V=\langle v\rangle$. Use the notation
\[
 F=\mathrm{Fi}_{22}.2,\qquad K=\mathrm{U}_4(3).(2^2)_{122},\qquad C=\Cent_G(P).
\]
Then
\[
 \begin{aligned}
 \Norm_G(Q)&=\mathfrak{S}_3\times F,& \Cent_G(Q)&=Q\times F,\\
 \Norm_F(V)&=\mathfrak{S}_3\times K,& \Cent_F(V)&=V\times K,\\
 C&=P\times K,& \Cent_N(Q)&=Q\times \Norm_F(V).
 \end{aligned}
\]
Here take $V=P\cap F$, so that $P=Q\times V$ by the description of $\Cent_G(Q)$. The orders of $\Cent_G(Q)$ and $\Cent_F(V)$ are $387370509926400$ and $39191040$. The group $N/C\iso \mathrm{SD}_{16}$ acts transitively on $P-\{1\}$, and $K=\Osub^3(C)$ is characteristic in $C$.

The blocks in $\br_Q(b)$ have defect group $P$ up to $\Cent_G(Q)$-conjugacy. Indeed their pairs extend to maximal pairs and the elementary abelian subgroups of order $9$ containing $Q$ with all nonidentity elements of type $3A$ are conjugate under $\Cent_G(Q)$. Thus the factors on $F$ belong to the four blocks $f_i$ of defect $1$ numbered $\mathrm{I},\mathrm{II},\mathrm{III},\mathrm{IV}$ in Section~\ref{gr:17.6.1}. Their three ordinary characters have values $729,729,-729$ at $v$ and vanish on the other classes of elements of order $3$. In particular $V$ is a defect group
in each case. Write $e_i=\br_V(f_i)$. This is a single block idempotent of $k[V\times K]$, given by a block of $K$ of defect $0$, since $\Norm_F(V)$ fixes the blocks of $\Cent_F(V)$ and $V$ is a defect group of $f_i$. These four blocks of $K$ are distinct by
Brauer correspondence.

Three ordinary characters suffice to determine which $f_i$ occur.
For each $3$-regular $s\in F$ the class fusion gives
\[
 \chi_{30}(us)=\varphi_{33}(s),\qquad
 \chi_{43}(us)=\varphi_{37}(s),\qquad
 \chi_{63}(us)=\varphi_{34}(s)+\varphi_{38}(s)
\]
for the indicated Brauer characters of $F$. These equalities are checked
by evaluating on the classes $(u,s)$ of the direct product. By
Brauer's second main theorem the blocks of the Brauer characters on the right occur in the corresponding $\br_Q(b)$. The three blocks $b$ are distinct, so their Brauer images are orthogonal. This accounts for all four $f_i$. Writing $\mathcal{O}$ for
$\{\mathrm{I}\},\{\mathrm{III}\},\{\mathrm{II},\mathrm{IV}\}$,
respectively, one obtains
\[
  \br_Q(b)=\sum_{i\in\mathcal{O}} f_i,\qquad
  c=\br_P(b)=\sum_{i\in\mathcal{O}} e_i
\]
by transitivity of the Brauer construction. Each set of $e_i$ is one $N$-orbit by conjugacy of
maximal pairs. The stabiliser of $u$ modulo $C$ has a generator which inverts $v$
and has a representative centralising $K$. Thus in the last
case the stabiliser of $e_i$ modulo $C$ has index $2$ in $\mathrm{SD}_{16}$ and
contains a noncentral involution, giving $D_8$. This proves the
assertions about $E$.

For the principal block of $G=\mathrm{HS}$ the same description holds with $F=\mathfrak{S}_5$, $K=C_2$ and just the principal blocks, as in Section~\ref{gr:17.6.1}. The three ordinary characters of the principal block of $F$ have degrees $1,4,5$ and values $1,1,-1$ at $v$.

For either group the claim is that the Green correspondent $X_i$ from
$k\Norm_F(V)e_i$ to $kFf_i$ gives a Morita equivalence. Let
$J=\Norm_F(V)$. The restricted regular bimodule $f_i kF e_i$ has
just one nonprojective summand $X_i$. Indeed its vertices are
twisted diagonals given by conjugation, with right projection in $V$ up to
conjugacy by the defect bound. Every nontrivial such subgroup is
conjugate to $\DD V$ in $F\times J$. At $\DD V$ the Brauer
construction is the regular bimodule of $k\Cent_F(V)e_i$, indecomposable already
with the two centraliser actions. The same computation on
$X_i\otimes_{kJ}X_i\dual$ and $X_i\dual\otimes_{kF}X_i$ gives
the regular bimodules of the two blocks up to projective summands. In detail,
all nontrivial vertices are again conjugate to $\DD V$, since an
element conjugating $V$ to itself belongs to $J$. At $\DD V$ the
formula for the Brauer construction of a tensor product~\cite[Theorem~6.5, Corollary~6.6(b) and Theorem~6.7(b),(c)]{ar231210258} has one intermediate
orbit and gives $k\Cent_F(V)e_i$ with simultaneous $J$-conjugation.
The Brou\'e correspondence now gives the
assertion. This proves a stable equivalence of Morita type.

Let $S$ be a simple $kFf_i$-module. After removal of projective summands its image under $X_i\dual\otimes_{kF}-$ is its
Green correspondent in $kJe_i$, by the preceding decomposition
and the Green correspondence for $V$. On restriction to $V$ all
remaining summands of $\Res^F_J S$ are free. Indeed their vertices
are trivial or of order $3$ different from the normal subgroup
$V$ of $J$, and the unique summand of vertex $V$ already occurs
in $e_i\Res^F_J S$. The unique simple $kKe_i$-module has dimension $m=729$ for
the Baby Monster and $m=1$ for $\mathrm{HS}$. For $K$ in the first
case the four degrees of characters of defect $0$ are all $729$ by the ordinary
table. Since $J=\mathfrak{S}_3\times K$, the possible nonprojective
images restrict to $V$ as $m$ copies of an indecomposable module of dimension $1$ or $2$. Indeed $k\mathfrak{S}_3$ in characteristic $3$ has two simple modules and the indecomposable projectives are uniserial of length $3$.

For $F=\mathrm{Fi}_{22}.2$ the decomposition matrix in Section~\ref{gr:17.6.1} gives a lift of $S$ with character value $m$ at $v$. The same holds for $\mathfrak{S}_5$ by its decomposition matrix. This excludes the second possibility. In the
restriction of a lattice lifting $S$ to $V$ split off all free summands
seen modulo the uniformiser. The maps from copies of the regular lattice lift by freeness and the projections back lift since maps to the regular lattice correspond to linear forms. The composite is
invertible by reduction. The remaining rank would be $2m$ with
a space of $V$-fixed vectors of dimension $m$ on reduction and of dimension at most $m$ in
characteristic $0$. But its trace at both $v$ and $v^{-1}$ is
$m$, so averaging gives $4m/3$ for the dimension in characteristic $0$, a
contradiction. The nonprojective images are therefore simple,
and applying~\cite[Theorem~2.1(ii),(iii)]{hfLinck} to the indecomposable
bimodule gives the claimed Morita equivalence. This calculation
also shows that the two simple $kFf_i$-modules have trivial source.
Their Brauer constructions at $V$ are the two simple projectives
of $k[J/V]e_i$ of degree $m$, differing by the sign on $J/(V\times K)$.
Indeed a module with vertex $V$ whose restriction to $V$ is a permutation module is a
$3$-permutation module by relative projectivity. Its source and
Brauer construction are those of the Green correspondent.

Let $A=kGb$ and $B=kNc$ for the Baby Monster or $\mathrm{HS}$.
The bimodule $b kG c$ has a unique summand $M$ of vertex $\DD P$.
Indeed its Brauer construction there is $kCc$ with both
centraliser actions and simultaneous $N$-conjugation. It is
indecomposable for this stabiliser since the summands $kCe_i$
for the two centraliser actions are pairwise nonisomorphic and
are permuted transitively. All vertices of order $|P|$ are conjugate to
$\DD P$ in $G\times N$, since they come from conjugation in $G$
and their second projection is $P$ by the defect group of $c$ and normality of $P$ in $N$. Thus $M$ is the Green
correspondent of the regular bimodule of $A$. The claim is
\begin{equation}\label{eq:bthreecut}
 M(\DD Q)\iso
       \bigoplus_{i\in\mathcal{O}} kQ\boxtimes X_i
       \quad\text{over } \Cent_G(Q)\times \Cent_N(Q),
\end{equation}
with the regular bimodule on $Q$.

First $M(\DD Q)$ has no projective summand as a module for
$\Norm_{G\times N}(\DD Q)/\DD Q$. To see this for an indecomposable
$3$-permutation module $Z$ of a group $L$ and a proper subgroup $R$
of a vertex, a projective summand of $Z(R)$ over $\Norm_L(R)/R$
would give a nonzero idempotent factoring through free modules.
The two maps lift to maps to and from copies of $k[L/R]$, since
$Z^R\to Z(R)$ and the corresponding map for the dual are onto.
Their composite on $Z$ cannot be nilpotent and so is invertible,
contradicting the vertex. The absence of projective summands
persists on restriction to $(\Cent_G(Q)\times \Cent_N(Q))/\DD Q$ here. The index
is at most $2$, and induction back of the restriction gives the
original module and, for index $2$, its tensor product with the sign character of the quotient of order $2$.

Consequently each vertex after inflation to $\Cent_G(Q)\times \Cent_N(Q)$ strictly contains
$\DD Q$, since the latter acts trivially. By transitivity of the
Brauer construction such a vertex is a twisted diagonal subgroup of order $|P|$ arising from the
restricted regular bimodule. Its second projection is $P$, and
its conjugating element fixes $Q$ pointwise. Hence it is conjugate
to $\DD P$ under the two centralisers. At $\DD P$ the normaliser
in their product is $(C\times C)\DD \Cent_N(Q)$. Here $kCc$ splits
as the distinct $kCe_i$ because $\Cent_N(Q)=Q\times J$ fixes each
$e_i$. These are precisely the Brauer quotients of $kQ\boxtimes X_i$
with the indicated normaliser action. The Brou\'e correspondence
proves~\eqref{eq:bthreecut}.

Apply~\cite[Theorem~6.5 and Corollary~6.6(b)]{ar231210258} to $M\otimes_B M\dual$ and
$M\dual\otimes_A M$. At $\DD P$ the only intermediate orbit is
the inclusion, so one obtains $kCc$ equivariantly, by multiplying
the two regular centraliser factors. This accounts for exactly
one copy of $A$ and $B$, respectively, by the Brou\'e
correspondence. All other nontrivial vertices can be taken to be
$\DD Q$. In fact the twisted diagonal subgroups arise from composites of conjugations
in $G$ on subgroups of $P$, up to conjugacy of their projections.
On the normaliser side use transitivity of $N$ on the nonzero
vectors, and for vertices of order $|P|$ use $N=\Norm_G(P)$. At $\DD Q$ there
is again just one intermediate orbit by this transitivity. With
intermediate group $G$ every injection giving a nonzero summand is conjugate to
the inclusion since it is induced by conjugation, and with intermediate group
$N$ its image is in $P$. Formula~\eqref{eq:bthreecut} and the
Morita identities for $X_i$ give precisely
\[
   k\Cent_G(Q)\br_Q(b),\qquad k\Cent_N(Q)c
\]
respectively. Cross terms vanish by orthogonality of the block idempotents.
The copies of $A,B$ already contribute these dimensions. Thus no
summands of vertex $\DD Q$ remain, proving the two required bimodule
identities.

For the Baby Monster let $U=\mathrm{U}_4(3)=[K,K]$. Use
$U\le K\le\Aut(U)$, $K/U=C_2^2$ and
$\operatorname{Out}(U)=D_8$ from~\cite[p.~52]{Atlas85} and the entry for $\mathrm{U}_4(3)$ in~\cite{AtlasRep}.
The projective simple module $W_i$ of $kKe_i$ restricts to the unique
simple module of defect $0$ of $U$. Indeed restriction is projective and
semisimple, and this simple has degree $729$ by the ordinary
table. Thus Frobenius and duality preserve this module up to isomorphism.
The extensions to $K$ are distinguished by determinant. Two such
extensions differ by a character of $K/U$, and raising to $729$
preserves that character. The determinant factors through $K/U$
and is therefore fixed by Frobenius and inversion. Hence each
$W_i$ is itself fixed by Frobenius and duality. This also fixes
$e_i,c,b$ by Brauer correspondence.

Let $I=\Norm_G(P,e_i)$ and map $I$ by conjugation into $\Aut(U)$.
Its image $J_0$ contains $K$ and the map kills $P$. If $J_0>K$
then $J_0/U=D_8$, with $K/U$ a Klein four group. Choose $t$ outside
$K$ mapping to an involution modulo $U$. Since $W_i$ is invariant,
an intertwiner for $t$ can be scaled to have square $\rho_i(t^2)$
by Schur's lemma. This gives an extension to $J_0$. The two
extensions are distinguished by their determinants at $t$, which
are $1,-1$ since $t^2\in U$. Each extension is therefore fixed by
duality and Frobenius. If $J_0=K$ use $W_i$ itself. Pulling back
gives an extension $W$ to $I$ trivial on $P$. Any other such
extension differs by a linear character of $I/C=E$, hence has
the same invariances. In particular one may later choose $W$
using the Brauer quotient of a $kG$-module.

With $\rho$ denoting this representation,
\[
 e_i kI\longrightarrow\End_k(W)\otimes_k k[I/K],\qquad
 e_i g\longmapsto\rho(g)\otimes gK .
\]
This is an isomorphism since $e_i kK$ acts as the full matrix
algebra on each coset component. Also $I/K\iso P\rtimes E$ by
Schur--Zassenhaus. The idempotents conjugate to $e_i$ are orthogonal with sum $c$. Hence $kNc$ is a matrix algebra of degree $|N:I|$ over $e_ikI$, giving the two matrix sizes in the statement. The
bimodule $W\otimes_k k[I/K]$ with $I$ acting diagonally on the left and
$I/K$ acting by right multiplication on the second factor is a $3$-permutation
module. Indeed $W$ is inflated from a projective $k[I/P]$-module
by projectivity on $K$ and the index prime to $3$. The other
factor is a permutation bimodule. The equivalence between $e_ikI$ and $kNc$ uses a summand
of the restricted regular bimodule.

For $\mathrm{HS}$ take the summand for the
trivial character of the factor $C_2$, again giving $k[P\rtimes \mathrm{SD}_{16}]$. For
$\mathfrak{S}_6$ use the Sylow subgroup generated by two disjoint
$3$-cycles. Its normaliser is $P\rtimes D_8$, acting by signed
permutations. Both types of elements of order $3$ of $P$ have
centraliser inside this normaliser, so distinct Sylow subgroups
intersect trivially. Restriction and induction give the stable
equivalence. Indeed restriction after induction is the identity
up to projective bimodules by Mackey, and induction after
restriction contains the identity by the index prime to $3$.
The remaining bimodule is projective, since restricting it on
the left gives a projective bimodule by the first identity and
cancellation, and the index is prime to $3$. All other blocks
of $\mathfrak{S}_6$ have defect $0$ by the ordinary table. The
normaliser has one block by its self-centralising normal Sylow
subgroup.

The actions of $\mathrm{SD}_{16}$ are conjugate in $\mathrm{GL}_2(3)$ by
Sylow conjugacy. Each $D_8$ is conjugate to the signed permutation
group, by conjugating a containing Sylow $2$-subgroup and using
uniqueness of its dihedral subgroup of order $8$. The Green
correspondents of the regular bimodules of the blocks are fixed by Frobenius and self-dual as group modules by
uniqueness and the invariant bilinear form for which the group elements are orthonormal. This form restricts nondegenerately to each block under consideration, since the block is fixed by inversion. The same holds for the bimodules for the matrix algebras, restriction and induction by the preceding choices. The assertions are preserved under tensor products,
since projectivity over the intermediate group algebra makes the norm map from coinvariants to invariants an isomorphism upon dualising. All these bimodules
are $3$-permutation bimodules projective on both sides and therefore have twisted diagonal vertices.
Linear characters of either complement have values in
$\{1,-1\}$, proving the last assertion.
\end{proof}

\begin{lem}\label{lem:bthreelines}
Let $X$ be an indecomposable $3$-permutation module for one of the blocks in Proposition~\ref{prop:bthreestable}, and use the stable equivalence with $k[P\rtimes E]$ specified there. If $X$ has vertex $P$, then its image in the stable category is isomorphic to a simple module, obtained by applying the Morita equivalence for the normaliser to its Brauer quotient at $P$. If $X$ has a vertex of order $3$, then its image in the stable category is isomorphic to one of the modules
\[
        \Ind_{Q\rtimes E_Q}^{P\rtimes E}\lambda,\qquad
        E_Q=\Norm_E(Q),
\]
where $Q$ represents an $E$-orbit of lines and $\lambda$ is a
linear character of the Klein four group $E_Q$, inflated across $Q$.
For a fixed orbit a one-dimensional quotient determines $\lambda$ by
restriction. In $\mathrm{SD}_{16}$ the four linear characters form two
pairs by equality of restriction to $E_Q$.
\end{lem}
\begin{proof}
For vertex $P$, the only bimodule summand contributing to the Green correspondent is the one with vertex $\DD P$, since the tensor product cannot increase the order of a vertex. As $P$ is normal in $N$, this correspondent is the inflation of its Brauer quotient at $P$ and is simple since in the matrix algebras of Proposition~\ref{prop:bthreestable} the quotient imposing the trivial action of $P$ is a matrix algebra over the semisimple algebra $kE$. The corresponding assertion for $\mathfrak{S}_6$ follows by restriction. For a vertex of order $3$, the product of the $3$-permutation bimodules in that proposition preserves the bound on the order of a vertex. Its image in the stable category is indecomposable and nonzero. The assertion now follows from the classification and restriction of the induced modules in Section~\ref{gr:17.6.4}.
\end{proof}

\subsection{\texorpdfstring{$3$}{3}-permutation modules for the Baby Monster at \texorpdfstring{$3$}{3}}
\label{sec:b3two}

Using the module calculations of Sections~\ref{gr:17.6.2}--\ref{gr:17.6.8}, check that the choices of equivalences in Proposition~\ref{prop:bthreestable} give the same images and that the required twists preserve invariance under $\Frob$. Use $P$ for the group denoted by $D$ there. The passage from right modules to left modules may be made by inversion, which commutes with twisting by $\Frob$ and takes the induced modules of Lemma~\ref{lem:bthreelines} to the corresponding modules with the same characters of order dividing $2$. Write $Q=\langle u\rangle$, $P=Q\times\langle v\rangle$ as in Proposition~\ref{prop:bthreestable}.

Use the character indices and subgroup fusions of
\cite{CTblLib,GAP}, and the subgroup structures in~\cite[pp.~80, 154, 163 and 217]{Atlas85}.
For the Baby Monster an integer in a character sum means the
ordinary character at that index. Work with the lifts of
$3$-permutation modules over a splitting complete discrete valuation ring of residue characteristic $3$. Formation of the space of homomorphisms between two such lattices commutes with reduction, as in the proof of Theorem~\ref{th:criterion}, by considering the orbits on the product of the two permutation bases and then taking direct summands. Thus its dimension after reduction is the scalar product of the ordinary characters. The argument uses the self-duality of all
simples in these blocks. Indeed the ordinary characters in each
block are real and their restrictions span the space of Brauer
characters.

\begin{lem}\label{lem:b3lattices}
Let $A_0=2^{1+22}.\mathrm{Co}_2$, $A_1=2^{2+10+20}.(M_{22}.2\times\mathfrak{S}_3)$ and $A_2=2^{9+16}.\mathrm{Sp}_8(2)$. Then the modules constructed in the table of Section~\ref{gr:17.6.2} are self-dual $3$-permutation modules, and the projections with characters $30,33,63,76$ are simple. For these modules the multiplicities in the restriction to $F$ of the Brauer quotient at $Q$ are obtained by adding the rows for the constituents of the lift in the table of Section~\ref{gr:17.6.3}.
\end{lem}
\begin{proof}
The character calculations for these two tables proceed as follows. For a class fusion $\varphi$ from $L$ to $G=\mathbb{B}$, take scalar products of the inducing character with $\chi_i\circ\varphi$ for $i$ in the indicated block. In the induction of the sign from $\mathrm{U}_6(2).2$ the intermediate character is the sum of characters $2$ and $7$ of $\mathrm{Co}_2$. For $A_1$ induce the linear character numbered $22$. For the exterior power use the coefficient of $t^5$ in
\[
 \exp\left(\sum_{j=1}^5(-1)^{j-1}\chi_2(g^j)t^j/j\right).
\]
The lattice and self-duality arguments of Section~\ref{gr:17.6.2} apply to these constructions. In particular the splitting over $\Z_3$ used there follows also from
\[
 \operatorname{Ext}^1_{\Z_3M_{23}}(\Z_3[M_{23}/M_{22}],\Z_3)
     =\Hom(M_{22},\Z_3)=0,
\]
since the augmentation lattice is a direct summand. For the second table restrict $\chi_i$ along the fusion from $\mathfrak{S}_3\times F$ and evaluate on $(u,s)$ for each $3$-regular class $s$ in $F$. Multiplication of the matrix of coefficients in that table by the eight rows of the Brauer character table of $F$ with indices $33,35,34,36,37,41,38,42$, in this order, gives exactly these values. Addition of the rows for the lift now gives the assertion by the character formula for the Brauer quotient.
\end{proof}

\begin{lem}\label{lem:b3heart}
Let $X,S$ be indecomposable $3$-permutation modules with vertex $P$ in the same block in Proposition~\ref{prop:bthreestable}, with $S$ simple. If the character of the lift of $S$ occurs in the character of the lift of $X$, then $X\iso S$.
Suppose that $Z$ is an indecomposable nonprojective, nonsimple and self-dual module with
self-dual composition factors. If $Z$ has at least $h$ pairwise nonisomorphic
simple quotients and $\dim\End(Z)=1+h$, then its head and socle both
equal their sum $L$. No nonzero endomorphism of
$U=\rad(Z)/\operatorname{soc}(Z)$ factors through a projective.
Suppose that a stable equivalence of Morita type takes $Z$ in the stable category to a module with the same properties and the simple summands of $L$ to those of its head. Then the two hearts correspond in the stable category. If the image of $U$ is isomorphic to a simple module in the stable category, then $U$ is simple.
\end{lem}
\begin{proof}
For the first assertion apply the argument of Section~\ref{gr:17.6.4} with Lemma~\ref{lem:bthreelines}. The quotient map $X\to S$ obtained by reduction of homomorphisms cannot factor through a projective, since this would split off the projective cover of $S$. Its image under the equivalence is therefore an isomorphism between simple modules in the stable category. Both $X$ and $S$ are indecomposable nonprojective modules, whence $X\iso S$.

For the assertions on the heart use the two short exact sequences of Section~\ref{gr:17.6.4},
\[
 0\to L\to Z\to Z/L\to0,\qquad
 0\to U\to Z/L\to L\to0.
\]
The dimension condition makes every nonunit of $\End(Z)$ a map from the head to the socle. Hence a map $U\to U$ factoring through a projective is zero by extension to $Z$ and lifting to $\rad Z$ as there. Each component of the first injection and of the last surjection spans the corresponding one-dimensional space of stable homomorphisms. Thus the two triangles give an isomorphism of the hearts in the stable category after applying the equivalence, by rescaling on the simple summands of $L$. In the last assertion $\End(U)=k$ and self-duality implies simplicity.
\end{proof}

\begin{lem}\label{lem:b3hs}
In the principal block of $\mathrm{HS}$ let $i=321$, $j=154$, $o=1253$, $w=1176$ and $z=748$, denoting simple modules by their dimensions. Then the four indecomposable $3$-permutation modules whose images over $k[P\rtimes E]$ have dimension $1$ after removal of projective summands are $1,22,j$ and the module with lift of character $770+1925$. The pairs for which the linear characters restrict equally to $E_Q$ are $\{1,j\}$ and $\{22,770+1925\}$. The two indecomposable $3$-permutation modules with lift characters $1+154+1408$ and $22+770$ have vertices of order $3$ and radical layers
\[
 (1+j)/o/(1+j),\qquad 22/z/22.
\]
The module with lift of character $770+1925$ has layers $z/(1+22+w)/z$.
\end{lem}
\begin{proof}
In the order $1,22,j,i,z,w,o$ the decomposition matrix, in
increasing order of the ordinary degrees
$1,22,154,770,1408,1750,1925,2750,3200$, is
\[
 \begin{pmatrix}
 1&0&0&0&0&0&0\\0&1&0&0&0&0&0\\0&0&1&0&0&0&0\\
 0&1&0&0&1&0&0\\1&0&1&0&0&0&1\\0&1&1&1&0&0&1\\
 1&0&0&0&1&1&0\\0&0&0&1&0&1&1\\1&1&0&0&1&1&1
 \end{pmatrix}.
\]
The Ext quiver has single arrows both ways from $o$ to
$i,j,1,22,w$ and from $z$ to $1,22,w$, with no further arrows
by Benson~\cite[Example~7.1]{ar220803787}, who cites Waki~\cite[\S2]{B3TwoWaki}. Extension of scalars from the finite splitting field preserves these dimensions of first extension groups.
The inductions in Section~\ref{gr:17.6.4} now give exactly the stated modules and their radical layers. Indeed Lemma~\ref{lem:bthreelines} gives one-dimensional images after removal of projective summands for the four modules in question, since the dimensions $1,22,154,770+1925$ are all congruent to $1$ modulo $3$. The quotients onto $1$ and $j$ of the module with character $1+154+1408$ are nonzero in the stable category by the projective cover argument of Lemma~\ref{lem:b3heart}. Thus their images have equal restriction to $E_Q$. This determines both pairs.
\end{proof}

\begin{prop}\label{prop:b3two}
Let $j,o,w,z,i$ be as in Lemma~\ref{lem:b3hs}. Then the linear characters can be chosen in Proposition~\ref{prop:bthreestable} so that four simple modules of block $2$ correspond in the stable category to $1,22,j,o$ of $\mathrm{HS}$ and four simple modules of block $6$ to the two simple modules of dimension $1$ and the two of dimension $4$ of $\mathfrak{S}_6$. For the principal blocks of $\mathrm{HS}$ and $\mathfrak{S}_6$, let $e$ be the sum of the remaining primitive idempotents in the basic algebra $H$. Then $eHe$ is symmetric of finite representation type in both cases.
\end{prop}
\begin{proof}
Sections~\ref{gr:17.6.5} and~\ref{gr:17.6.7} use the Green correspondents, followed by projection onto the same factor $e_i$ as in Proposition~\ref{prop:bthreestable} and the equivalence for the matrix algebra afforded by an extension $W$ of $W_i$. The Green correspondents are unique, and all choices of $W$ differ by linear characters of $E$. Thus the same functors may be used here. The two actions of $E$ on $P$ are conjugate by Proposition~\ref{prop:bthreestable}, so one may choose the same isomorphism between the two defect groups. All these choices preserve invariance under $\Frob$.

For block $2$ the characters $30,79$ give a pair as in Lemma~\ref{lem:bthreelines}, and $33$ gives one further linear character. Tensor with the linear character taking the missing character to the character missing from the images of $1,22,j$. Then the pair corresponds to $1,j$ by Lemma~\ref{lem:b3hs}. The module with character $30+79+97$ was proved indecomposable in Section~\ref{gr:17.6.5} by the bound of $1134$ on the number of fixed cosets. Either of its one-dimensional quotients after applying the equivalence determines its image by Lemma~\ref{lem:bthreelines}, since $E$ is transitive on the lines. It corresponds to the module with character $1+154+1408$, and Lemma~\ref{lem:b3heart} gives the correspondence with $o$.

For block $6$ tensor with the linear character sending the images of $63,76$ to the trivial and sign characters, respectively. This is possible by the calculation on the two reflection classes in Section~\ref{gr:17.6.7}. The two actions on six points of $\mathfrak{S}_6$ account for both orbits of lines. In each orbit the image is determined by a one-dimensional quotient, and the two hearts are distinct by their Brauer characters as proved there. This gives the two different simple modules of dimension $4$. The construction involving $\chi_{43}$ uses Section~\ref{gr:17.6.2}.

The last assertion follows from the multiplication in Section~\ref{gr:17.6.8}. For $\mathfrak{S}_6$ the algebra is $k[t]/(t^3)$, and for $\mathrm{HS}$ it is the Brauer tree algebra of a path of length $3$ with multiplicity $2$ at the vertex between $w$ and $z$.
\end{proof}

\begin{cor}\label{cor:b3two}
Let the two equivalences be as in Proposition~\ref{prop:b3two}. Then the
images of the simple modules in the stable category lift to $\Frob$-invariant
simple-minded collections on the respective principal blocks.
\end{cor}
\begin{proof}
Use basic algebras and remove projective bimodule summands. By~\cite[Theorem~2.1(i),(ii)]{hfLinck} the four pairs of simple modules correspond in both directions before taking the stable category. The algebras obtained by restriction to the complementary idempotents are symmetric without simple projectives, since for each remaining vertex the nonzero radical map from the head of its projective cover to the socle is still nonzero. The semisimple quotients are separable and the
idempotents are Nakayama-stable. Thus the corners are stably
equivalent of Morita type by~\cite[Lemma~3.4]{ar14127301}.
Both are of finite representation type, since the stable equivalence
induces a bijection on the isomorphism classes of nonprojective indecomposable modules. Both are indecomposable,
since $eHe$ is connected and the stable category of a
connected symmetric algebra without simple projectives is
indecomposable as a triangulated category. Indeed first extensions connect the simples,
and every indecomposable nonprojective admits a nonzero morphism in the stable category to a simple
quotient.

These algebras are Frobenius-finite in the sense of
\cite[Theorem~1.1]{ar14127301}. That theorem gives a derived equivalence
inducing the specified stable equivalence between the two idempotent subalgebras.
In the principal blocks each original simple is fixed by Frobenius
by distinct degrees for $\mathrm{HS}$ and splitness over $\FF_3$
for $\mathfrak{S}_6$. Thus the indecomposable projectives of $eHe$ are
fixed individually. This remains true for the summands of every
basic tilting complex there. Indeed $\Kb(\proj eHe)$ is tilting-connected
by~\cite[Theorem~5.2]{B3TwoAihara}, and each irreducible mutation
preserves the assertion by uniqueness of minimal approximations.
Apply this to the images of the source projectives. Conjugating
the action of $\Frob$ back by the derived equivalence gives a functor
fixing the projectives. It preserves the module category, since
cohomological degrees are detected by maps from projectives.
Thus the images of the source simples give an invariant
simple-minded collection for $eHe$. Lemma~\ref{lem:jacorner}
gives the result on the principal block.
\end{proof}

\subsubsection{The third block of the Baby Monster}\label{sec:b3third}

Keep the notation introduced at the beginning of this subsection.

\begin{lem}\label{lem:b3third43}
Let $b$ be block $3$ of the Baby Monster. Then $\chi_{43}$ is the character of the lift of a simple $3$-permutation module in $b$.
\end{lem}
\begin{proof}
By Lemma~\ref{lem:b3lattices} the projection with character
$2\chi_{43}$ is a $3$-permutation lattice. The calculation with
the seven projective characters in Section~\ref{gr:17.6.2}
shows that $\chi_{43}^0$ is irreducible and that this lattice
splits as two copies of a lattice with character $\chi_{43}$.
Either summand gives the required lift.
\end{proof}

\begin{lem}\label{lem:b3thirdimages}
Let $b$ be block $3$ of the Baby Monster. Then in the equivalence of Proposition~\ref{prop:bthreestable} with
the principal block of $\mathrm{HS}$ one can choose the linear
character so that four distinct simple modules of $b$ correspond in the stable category
to $22,z,1,w$. A fifth simple module $R$ corresponds to a uniserial
module $Y$ with radical layers $j/o/j$.
\end{lem}
\begin{proof}
As in the proof of Proposition~\ref{prop:b3two}, choose the equivalences of Proposition~\ref{prop:bthreestable} with the same modules $W$ and the same action of $E$ as in Section~\ref{gr:17.6.6}. In particular one may tensor with a linear character of $E$ to send the image of the simple module $U$ with character $43$ to that of $22$. For the summand $V$ with lift of character $109+111$, its Brauer quotient at $Q$ restricts to the same simple module of $F$ as $U(Q)$. Thus the two images form a pair, and $V$ corresponds to the module with character $770+1925$. The module with character $43+109$ corresponds to $22/z/22$ since it has a quotient $U$ and vertex of order $3$. The first comparison of hearts in Section~\ref{gr:17.6.6} therefore gives the simple module $S$ corresponding to $z$. The second gives the three simple summands of the heart of $V$, corresponding to $1,22,w$ by Lemma~\ref{lem:b3hs}.

In particular the dimension of the summand corresponding to $1$ is at most
\[
 \dim V-2\dim S-\dim U
   =\chi_{111}(1)-\chi_{109}(1)+\chi_{43}(1)
   =227684428838955,
\]
since $U$ is another summand and $\dim S=\chi_{109}(1)-\chi_{43}(1)$. This is the bound used to determine its lift of character $64$. The remaining comparison in Section~\ref{gr:17.6.6} uses the quotient onto this module to show that the indecomposable module with character $64+96$ corresponds to the module with character $1+154+1408$. The two triangles there compare the socle inclusions and head projections for $64$ and $1$. They give the stated module $Y$ and the simple module $R$.
\end{proof}

\begin{lem}\label{lem:b3thirdterminal}
Let $\Lambda$ be a split basic symmetric algebra with Cartan matrix
$\left(\begin{smallmatrix}2&1\\1&3\end{smallmatrix}\right)$.
Let $X,Y$ be indecomposable nonprojective modules with no nonzero morphisms between them in either direction in the stable category. Then $X,Y$ lift to a simple-minded collection whose two objects are fixed up to isomorphism by all semilinear exact self-equivalences of the module category fixing the simple modules.
\end{lem}
\begin{proof}
Use right modules and denote the simples in order by $A,B$.
Write $x:A\to B$, $y:B\to A$ for generators of the two
off-diagonal spaces. The local radicals kill these spaces by
dimension, and $xy,yx$ span the respective socles by the
symmetrising pairing. The local algebra at $B$ is $k[t]/(t^3)$
and after rescaling $yx=t^2$. Thus $P_A$ has layers $A/B/A$
and $P_B$ has layers $B/(A+B)/B$.

Every indecomposable nonprojective is annihilated by the algebra
socle, since a map from a projective indecomposable nonzero on
its socle would be a split injection. Modulo the socle all
products of two radical elements vanish. Thus a module over
this quotient is specified by the maps from its top to its
radical in the diagram
\[
 T_A\longrightarrow D_B\longleftarrow T_B\longrightarrow D_A .
\]
Here $D_A,D_B$ are generated by the incoming images. Decomposing
this diagram of type $\mathsf{A}_4$ into intervals gives at most eight
indecomposables, since the two intervals supported on a single sink are excluded.
Indeed choose a basis of the middle image adapted to its
intersection with the left image and to the image of the
kernel of the right arrow. Lift it in $T_B$ compatibly with
that kernel and extend to adapted bases at all four spaces.
The resulting chains of basis vectors give the intervals.

The following are eight pairwise nonisomorphic indecomposable modules.
\[
 A,\quad \Omega A=B/A,\quad \Omega^2 A=B/B,\quad
 \Omega^3 A=A/B,\qquad
 B,\quad \Omega B,\quad \Omega^{-1}B,\quad\Omega^2 B .
\]
The first four follow from the radical layers of $P_A$ and $P_B$.
The radical and socle quotient of $P_B$ have different heads,
and $\Omega^2B$ has length $4$ by the cover $P_A\oplus P_B$
of $\Omega B$. These syzygies are indecomposable by stable
equivalence and minimality.

After a common shift one of the two modules is $A$ or $B$.
The other has this simple in neither head nor socle, since
nonzero homomorphisms to or from simples remain nonzero in the stable category for
modules without projective summands. With Loewy length at most $2$ this leaves the two
simples, or the pair $A,B/B$. In the second case use
\[
                 A,\qquad (B/A)[-1].
\]
Indeed the second object is isomorphic to $\Omega^2 A$ in the singularity category.
It remains to verify $\Hom(B/A,A)=0$ and
$\operatorname{Ext}^1(B/A,A)=0$, the latter from
$\Omega(B/A)=B/B$. The nonsplit extension recovers $B$, and
$B/A$ is fixed by uniqueness of that extension. Undo the
common shift.
\end{proof}

\begin{prop}\label{prop:b3third}
Let the equivalence be as in Lemma~\ref{lem:b3thirdimages}. Then the
images of the simples of block $3$ in the stable category lift to a $\Frob$-invariant
simple-minded collection over the principal block of $\mathrm{HS}$.
\end{prop}
\begin{proof}
Use right modules and basic algebras $A,H$ for block $3$ and
the principal block of $\mathrm{HS}$, respectively. Apply
Lemma~\ref{lem:jacorner} to opposite algebras. Take $e,f$ to
correspond to the remaining vertices after removing the four
pairs of simple modules. At this restriction and the next, the
Cartan matrices below show that the algebras obtained from $H$
are connected. As in the proof of Corollary~\ref{cor:b3two},
the corners are symmetric without simple projectives, and
the stable equivalence of~\cite[Lemma~3.4]{ar14127301}
therefore gives indecomposable corners on the $A$-side as well.

The induced equivalence takes $Re$ to a module isomorphic to $Yf$ in the stable category. Indeed
take the bimodule $M$ of the original stable equivalence with projective
bimodule summands removed. It is indecomposable by invertibility
modulo projectives and the fact that the stable endomorphism algebra
of the regular bimodule of $A$ is local. By~\cite[Theorem~2.1(ii)]{hfLinck} its
images of simples are indecomposable nonprojectives, so the four
pairs and $R\mapsto Y$ correspond before taking the stable category. The kernel and cokernel
of $Re\otimes_{eAe}eA\to R$ are annihilated by $e$, hence killed
by the exact functor $-\otimes_A Mf$. This proves the assertion
with the bimodule $eMf$.

On $i=321,o=1253,j=154$ the algebra $L=fHf$ has Cartan matrix
\[
 \begin{pmatrix}2&2&1\\2&4&2\\1&2&3\end{pmatrix}.
\]
As proved in Section~\ref{gr:17.6.8}, $\Omega^2(Yf)$ has layers $o/i$ with nonzero action of the arrow $\gamma:o\to i$, and every path of positive length ending at $i$ ends in $\gamma$.

Apply the shift $[-2]$ followed by the standard equivalence
given by derived Hom from
\[
 T=[P_i\xrightarrow{\gamma}P_o]\oplus P_o\oplus P_j ,
\]
with $P_i$ in degree $-1$. The arrow is a minimal left
$\add(P_o\oplus P_j)$-approximation by the path description.
Hence $\Hom(T,T[1])=0$ up to homotopy, symmetry gives the
opposite vanishing, and the triangle associated with $\gamma$ gives generation.
On $\Omega^2(Yf)$ the first summand gives an isomorphism
between one-dimensional spaces. The only cohomology is the
simple at $P_o$ in degree $0$. The composite therefore sends
$Re$ to that simple module in the stable category, by the description
of shifts and standard equivalences in the proof of
Lemma~\ref{lem:recognition}.

The isomorphism classes of the indecomposable projectives of the principal block of $\mathrm{HS}$ are individually fixed by $\Frob$, since the simple modules have distinct dimensions. This remains true on restriction and for the three new projectives by uniqueness of minimal approximations. Thus after applying the derived equivalence, $\Frob$ preserves the heart and fixes each simple module, as is seen by taking morphisms from shifts of these projectives. Remove the additional pair. The remaining algebra on the $\mathrm{HS}$ side has Cartan matrix
$\left(\begin{smallmatrix}2&1\\1&3\end{smallmatrix}\right)$ by
the Euler pairing on $[P_o]-[P_i],[P_j]$. There are two
simple modules left on the Baby Monster side. There are no nonzero morphisms between their images in the stable category in either
direction, so Lemma~\ref{lem:b3thirdterminal} gives the
invariant collection. The action induced by $\Frob$ on the new module category preserves the sum of the two remaining projectives, so one can apply Lemma~\ref{lem:jacorner}, undo
the standard equivalence and shift, and apply that lemma
again. This gives the asserted collection.
\end{proof}

\subsection{The three blocks of the Baby Monster in characteristic \texorpdfstring{$3$}{3}}\label{sec:bthree}

\begin{prop}\label{prop:bthree}
Let $b$ be one of the blocks $2,3,6$ of $G=\mathbb{B}$ at $p=3$. Then~\eqref{eq:strong} holds for $b$ with a single complex invariant under $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
Use the $\Frob$-invariant stable equivalences of Proposition~\ref{prop:bthreestable}. The required simple-minded collections for the principal blocks are given by Proposition~\ref{prop:b3third} for block $3$ and by Corollary~\ref{cor:b3two} for blocks $2,6$.

Apply Corollary~\ref{cor:green} to each of these equivalences. Its proof for $Z=1$ uses only the bimodule giving the stable equivalence and the two symmetric algebras, and applies to the two different groups. Let $T$ be the resulting invariant splendid Rickard complex from the principal block of $\mathrm{HS}$ or $\mathfrak{S}_6$ to $b$. For the invariant normalised complex $X'$ of Proposition~\ref{prop:HSsix}, take $T\otimes X'\otimes T_*\dual$ as in Lemma~\ref{lem:jatop}. The maximal Brauer pairs for $T$ with the given projections are conjugate by the normalisers, so the complex $T_*$ induced for the normalisers is invariant. Normalise by Lemma~\ref{lem:top}. Since $\operatorname{Out}(\mathbb{B})=1$ by~\cite[p.~viii]{Atlas85}, invariance under inner automorphisms and $\Frob$ gives the assertion.
\end{proof}

\section{The principal block of the O'Nan group at \texorpdfstring{$p=3$}{p=3}}\label{sec:on-principal}

Let $G=\mathrm{O'N}$, $p=3$, $P\in\operatorname{Syl}_3(G)$,
$H=\Norm_G(P)$, $A=kGb_0(G)$ and $B=kH$. Use right modules. The
complex $X$ of $(A,B)$-bimodules in
Section~3 of Appendix~\ref{app:onan} induces a stable
equivalence. To lift it to an invariant splendid Rickard complex,
determine the action of $\Frob$ on $X$ and on the heart in
$D^b(\mathrm{mod}\text{-}B)$ used in
Section~\ref{gr:17.5.8}. In particular the permutations
of the simple $B$-modules induced by $\Frob$ and by an outer
automorphism of $G$ differ.

First consider the two projective covers in Section~2 of Appendix~\ref{app:onan}. Here $P=C_3^4$. For $1\ne x\in P$, $\Cent_G(x)=U\times S$, where $U=\Zent(\Cent_G(x))$ has order $9$ and $S=\mathfrak{A}_6$. Write $V=P\cap S$, $H_S=\Norm_S(V)$, $D=kSb_0(S)$ and $C=kH_S$. The complex $W$ for the principal blocks of $S,H_S$ has term $M={}_D D_C$ in degree $0$, with its natural action of
\[
 \mathcal{F}=\Aut(S)\times_{\operatorname{Out}(S)}\Norm_{\Aut(S)}(V).
\]

\begin{prop}\label{prop:onlocal}
The complex $X$ is invariant up to chain isomorphism under $\mathcal{A}(G,b_0(G),P)$. The cones of both adjunction maps are homotopy equivalent to bounded complexes of projective bimodules. Moreover $X(\DD P)$ is the regular $kP$-bimodule in degree $0$ with the natural action of the normaliser.
\end{prop}
\begin{proof}
By Section~3 of Appendix~\ref{app:onan}, $X$ extends to the fibre product of $\Aut(G)$ and $\Norm_{\Aut(G)}(P)$ over $\operatorname{Out}(G)$. The argument there with maximal vertices shows that the minimal representatives of the cones of both adjunction maps have only projective terms. At $\DD P$ the terms in negative degrees vanish, and $b_0(G)kG$ gives $kP$ with the natural action since $\Cent_G(P)=P$.

It remains to consider Frobenius. The augmentation $M\to k$ is defined over $\FF_3$. Write $I$ for its kernel and $K_1$ for the kernel of the projective cover of $I$ over $k\mathcal{F}$. An isomorphism over $I$ from the Frobenius twist of this cover to the original one induces an isomorphism on $K_1$. The image $J_2$ of the second differential is the sum of the images of all bimodule maps to $K_1$ from the projective bimodules corresponding to the two simple $D$-modules of dimension $3$ and the character of order $2$ of $H_S/V$. Frobenius permutes those two modules and fixes the character. Hence the isomorphism on kernels carries the twist of $J_2$ to $J_2$ and lifts to an isomorphism of the two projective covers of $J_2$. This gives an isomorphism $\via{\Frob}{W}\iso W$ which in degree $0$ is the natural one from the $\FF_3$-form of $M$. After tensoring with $kU$ it commutes with the action used for induction, since the isomorphism on $W$ respects $\mathcal{F}$. The inclusion and the projection defining the differential into $b_0(G)kG$ after induction are defined over $\FF_3$. Thus $\via{\Frob}{X}\iso X$.
\end{proof}

Let $U_0$ be the standard derived equivalence in the proof of the theorem in Appendix~\ref{app:onnine}, with source $D^b(\mathrm{mod}\text{-}B)$. Recall the successive tilting complexes defining $U_0$.
After omitting the trivial module, take duals over $k$ to work over
the opposite algebra. On these $13$ vertices apply the shift $[4]$,
steps $0$ to $10$ of Section~2 of Appendix~\ref{app:oneight}
and the five right mutations there. On the eight vertices whose
projectives are unchanged by these mutations apply the shift $[2]$,
the three changes in Section~5 of Appendix~\ref{app:oneight}
and the four changes in Appendix~\ref{app:onnine}. Lift this
equivalence across the other five simple objects, fixing them in
degree $0$. Take duals on both sides and lift across the trivial
simple module, again fixing it in degree $0$. Denote the inverse
image of the category of modules in degree $0$ under $U_0$ by
$\mathcal{H}\subset D^b(\mathrm{mod}\text{-}B)$.

\begin{prop}\label{prop:on-principal}
Let $G=\mathrm{O'N}$ and $p=3$. Then $\mathcal{A}(G,b_0(G),P)$
preserves $\mathcal{H}$. Moreover, if the simple objects of
$\mathcal{H}$ represent the images of the simple $A$-modules under
$-\otimes_A X$ in the stable category, then the principal block
satisfies~\eqref{eq:strong} for $\mathcal{A}(G,b_0(G),P)$.
\end{prop}

\begin{proof}
The group $\mathcal{A}(G,b_0(G),P)$ is generated by $\mathcal{I}(G,P)$,
an element of $\Aut(G)_P$ representing the nontrivial class in
$\operatorname{Out}(G)$, and $\Frob$. Indeed the principal block
is fixed by both actions and $|\operatorname{Out}(G)|=2$~\cite[p.~132]{Atlas85}. A representative of the nontrivial class may be chosen to normalise $P$ by Sylow conjugacy.
By Proposition~\ref{prop:onlocal}, $X$ is invariant and is invertible in the homotopy category of the additive quotient by projective bimodules. Indeed the cones of both adjunction maps become contractible there.

Now determine the action on $\mathcal{H}$ without any choice of
bases for the differentials. In the numbering of the simple
$B$-modules in Section~1 of Appendix~\ref{app:onan} the
permutations induced by the outer automorphism and by $\Frob$ are
respectively
\[
 (3\,4)(8\,12)(9\,11)(13\,14),\qquad (3\,4)(13\,14).
\]
For the second permutation, cube the four traces in each column of
the table of traces. The only entries outside $\FF_3$ are
$\zeta^7,\zeta^5,\zeta,\zeta^3$ in the row for $y$, where $\zeta$
has order $8$. The columns within each degree are distinct. Both
permutations fix the trivial module at $2$.

In a minimal two-term tilting complex no indecomposable projective can occur in both terms. Otherwise the identity on such a summand would give a map to the shift $[1]$ which is not null homotopic, since both components of a null homotopy contribute only radical maps. Thus for each summand of the complexes with two terms used below the
positive and negative entries of its row specify the terms in
the two degrees. By the argument with open orbits in
Section~\ref{sec:tests}, two such complexes with the same terms and with no nonzero morphisms to their shifts by $[1]$ up to homotopy are isomorphic. Thus the permutation of the terms
determines the permutation of the summands up to chain isomorphism,
also for a semilinear action. At each step an action preserving the
tilting complex induces a semilinear equivalence of the new
module category, since cohomological degrees are detected by
maps from the projectives. At a mutation it suffices to preserve
the set of mutation indices, by uniqueness of minimal
approximations.

After omission of the trivial module and the first change of basis
$(a_i)_{0\le i\le12}$ in Section~2 of Appendix~\ref{app:oneight},
the permutations become
\[
 (2\,3)(5\,6)(7\,8)(9\,10),\qquad (7\,8)(9\,10).
\]
Indeed $\Frob$ interchanges $a_7,a_8$ and $a_9,a_{10}$ and fixes the
other rows. Both permutations preserve the sets of indices for
all mutations through step $10$. In $B_1$ the rows $2,3$ have
the added terms $b_5,b_6$, respectively, and row $11$ has their sum.
The automorphism $\Frob$ fixes both $b_5,b_6$, whereas the outer
automorphism interchanges them. In $B_2$ the rows at $7,8,9,10$
are negative unit vectors, and rows $2,3$ are $e_4-e_i$ for
$i=2,3$, respectively. Thus neither permutation changes. The five
right mutations are at $\{7,8\}$ three times, then at
$\{5,6,7,8\}$ and $\{0,5,6,7,8\}$. The simple objects at
$0,5,6,7,8$ are shifted by $-1,-2,-2,-5,-5$, respectively.

On the eight remaining indices $(1,2,3,4,9,10,11,12)$, renumbered
from zero, the permutations are $(1\,2)(4\,5)$ and $(4\,5)$.
They preserve all three changes, including $B_3$, in
Section~5 of Appendix~\ref{app:oneight}. During the four changes
of Appendix~\ref{app:onnine} the permutation induced by the
outer automorphism successively becomes
\[
 (1\,2)(4\,5),\quad (4\,5)(6\,7),\quad
 (4\,5)(6\,7),\quad (2\,3)(4\,5).
\]
The permutation induced by $\Frob$ remains $(4\,5)$ throughout.
In each of these four matrices the other six rows have zero entries in these two columns. Subtracting the corresponding standard basis vectors from the two exceptional rows gives the same vector.

In both lifts the omitted simple objects form an invariant set.
They and the collection on the quotient determine the full
simple-minded collection uniquely by
\cite[Theorem~3.1 and Propositions~3.7 and~3.9(1)]{Jin23}.
Indeed the algebras are finite dimensional and the omitted objects
are part of a simple-minded collection. Shifting these objects
does not change the thick subcategory they generate. Restriction
to the complementary idempotent realises the quotient as in
Section~1 of Appendix~\ref{app:oneight}. The shifts and
duality over $k$ commute with the two actions. This proves
invariance of $\mathcal{H}$.

Suppose now that the simple objects of $\mathcal{H}$ represent
the images under $X$ of the simple $A$-modules. Apply
Propositions~\ref{prop:diff} and~\ref{prop:realize} with $Z=1$.
By the argument following Corollary~\ref{cor:green}, for
sufficiently small $n$, $X\iso M_n[-n]$ in the
singularity category of bimodules. As $Y$ ranges over the simple
objects of $\mathcal{H}$, the $Y\dual[-n]$ therefore give the
required invariant simple-minded collection of complexes of
left $B$-modules for $M_n\dual$.
Proposition~\ref{prop:realize} gives an invariant
splendid Rickard complex whose Brauer construction at $\DD P$
is homotopy equivalent to that of $X$. This is $kP$ in degree $0$ with its natural
action. Taking the minimal representative proves~\eqref{eq:strong}.
\end{proof}

\begin{cor}\label{cor:oncomplete}
Let $G=\mathrm{O'N}$ and $p=3$. Then the principal block of $G$
satisfies~\eqref{eq:strong} for $\mathcal{A}(G,b_0(G),P)$.
\end{cor}
\begin{proof}
Consider the hypothesis on the simple objects in
Proposition~\ref{prop:on-principal}. The isomorphisms of the two
projective covers in Appendix~\ref{app:onan} fix the term of
degree $0$ and so respect the map into $b_0(G)kG$ after induction.
Thus the complex used in Proposition~\ref{spthree:onan} is $X$.
The two lifts in Appendix~\ref{app:onnine} give $U_0$ for the
first nine simple modules. Section~4 of Appendix~\ref{app:onan}
uses this same $U_0$ for the other five, with the two tensor
calculations in Appendix~\ref{app:onlast}. Thus the hypothesis
holds for all $14$ simple objects.
\end{proof}

\section{Splendid Rickard equivalences for blocks associated with maximal tori}\label{sec:dltorus}

Let $Y$ be a Deligne--Lusztig variety with a right action of the group of rational points of a maximal torus. In the situation of Section~\ref{gr:13.2} this action must be extended to the stabiliser of a maximal Brauer pair. The aim is to construct the action on a complex of bimodules and prove the two identities for a Rickard equivalence in the homotopy categories of bimodules. Both steps use the splitting of the endomorphism complex in \eqref{eq:dlsplit}.

\subsection{The criterion}
Let $\mathbf{G}$ be connected reductive in characteristic $r\ne p$, $F$ a Steinberg endomorphism, $G=\mathbf{G}^F$ and $\mathbf{T}$ an $F$-stable maximal torus. Write $T=\mathbf{T}^F$ and $P=T_p$. Suppose that
\[
 \Cent_{\mathbf{G}}(P)=\mathbf{T},\qquad
 \mathbf{G}_R=\Cent_{\mathbf{G}}(R)\text{ is connected for all }R\le P .
\]
Write $G_R=\mathbf{G}_R^F$. Use the scalar product formula for Deligne--Lusztig characters
for Steinberg endomorphisms \cite[Theorem~2.2.8]{GM20}, including
the exceptional isogenies giving the Suzuki and Ree groups.
Fix a Borel subgroup containing $\mathbf{T}$ with unipotent radical $\mathbf{U}$
and write $\mathbf{U}_R=\mathbf{U}\cap\mathbf{G}_R$. Consider the varieties
$Y_R$ and the corresponding Rickard complexes $D_R$ given by
\[
 Y_R=\{g\mathbf{U}_R\in\mathbf{G}_R/\mathbf{U}_R:
      g^{-1}F(g)\in\mathbf{U}_R F(\mathbf{U}_R)\},\qquad
 D_R=R\Gamma_c(Y_R,k).
\]
Write $D=D_1$. The right action is by $T$. Let $b$ be a block of $G$ with maximal Brauer pair $(P,e)$. Then $e$ is the idempotent of a character of $T_{p'}$. Let $c$ be the Brauer correspondent of $b$ in $H=\Norm_G(P)$. Write $I=H_e$, $E=I/T$, $A=kGb$, $B=kHc$ and $S=eBe=kIe$ as in \eqref{eq:corner}. In particular $E$ is a $p'$-group.

\begin{thm}\label{th:dlsplendid}
Let $\Gamma\le\mathcal{A}(G,b,P)$. Suppose that the following conditions hold.
\begin{enumerate}
\item Every $G$-conjugation between subgroups of $P$ is the restriction of an element of $H$.
\item For each $n\in H$, $D$ is homotopy equivalent as a bimodule complex to the complex obtained by twisting its right action by $\operatorname{int}(n)$.
\item For all $R\le P$, including $1$,
\begin{equation}\label{eq:dlorth}
  \Hom_{K^b(kG_R\text{-}\proj)}(D_R,D_R[j])=0\qquad (j\ne0).
\end{equation}
\item For each $\gamma\in\Gamma$ there exists $h\in H$ such that $\operatorname{int}(h)\gamma$ fixes $e$ and preserves the homotopy class of the bimodule complex $D$.
\end{enumerate}
Then there is a normalised splendid Rickard complex for $A$ and $B$ invariant under $\Gamma$.
\end{thm}

\begin{proof}
\emph{Fixed points.}
By \cite[Theorems~3.2 and 4.2]{Rick94}, after extending scalars from $\FF_p$ to $k$, one may use direct summands of permutation modules on cosets of point stabilisers, and compute Brauer constructions by fixed points. Point stabilisers for the left action are $r$-groups and the right action is free. Thus the terms are projective on both sides and their vertices are twisted diagonal subgroups. For an injection $\xi:R\to G$ a fixed point at $\DD_\xi R$ has a representative $g$ with $g^{-1}\xi(x)g=x$ for every $x\in R$. Indeed any representative satisfies $g^{-1}\xi(x)g\in x\mathbf{U}$, so $g^{-1}\xi(R)g$ and $R$ are complements to $\mathbf{U}$ in $R\mathbf{U}$. They are conjugate by $\mathbf{U}$ by Schur--Zassenhaus applied over a sufficiently large finite extension. Then $g^{-1}F(g)\in\mathbf{G}_R$. By Lang's theorem in $\mathbf{G}_R$ one may multiply $g$ on the right by an element of $\mathbf{G}_R$ to obtain an element of $G$ inducing $\xi$. Thus the vertices are contained in conjugates of $\DD P$.

For the inclusion this gives $Y_1^{\DD R}=Y_R$. The representatives just chosen lie in $\mathbf{G}_R$ and differ by $\mathbf{U}_R$. Moreover
\[
  \mathbf{G}_R\cap\mathbf{U} F(\mathbf{U})=\mathbf{U}_R F(\mathbf{U}_R).
\]
Indeed the set of factorisations of a fixed element is a torsor under $\mathbf{U}\cap F(\mathbf{U})$, so has an $R$-fixed factorisation by Schur--Zassenhaus over a sufficiently large finite extension. This gives the equality of the reduced varieties. The orbit map from $\mathbf{G}_R/\mathbf{U}_R$ into $\mathbf{G}/\mathbf{U}$ is a locally closed immersion, since the stabiliser is smooth, being the fixed subgroup in $\mathbf{U}$ of the group $R$ of order prime to $r$. On geometric points its image is the fixed locus. In particular $D(\DD R)\hs D_R$ with $G_R,T$ acting, and $D(\DD P)\hs kT[0]$.

\emph{Splitting the endomorphism complex.}
Let $C$ be the minimal representative of $bDe$ as a complex with both actions. Write $L=kP=kTe$ via multiplication by $e$. Then $C(\DD P)\hs kTe[0]$ since $\br_P(b)e=e$. Consider
\[
               M=C\dual\otimes_A C\iso\Hom_A^\bullet(C,C).
\]
This uses symmetry and projectivity on the left. The claim is that
\begin{equation}\label{eq:dlsplit}
            M\hs \HH^0(M)[0]\quad\text{over }k[P\times P].
\end{equation}
Indeed the terms are $p$-permutation bimodules with twisted diagonal vertices. At a graph $(\varphi(x),x)$, $x\in R$, in $P\times P$, sum by \cite[Theorem~6.5 and Proposition~8.2]{ar231210258} over injections $\xi:R\to G$ up to $G$-conjugacy. By the bound on the vertices of $C$, the second factor is zero unless $\xi$ is conjugate to the inclusion. With $\xi$ the inclusion, the first factor shows that $\varphi$ must be induced by $G$-conjugation for the term to be nonzero. In that case the term is
\[
 C(\{(x,\varphi(x)):x\in R\})\dual\otimes_{kG_R} C(\DD R).
\]
As left $kG_R$-complexes before dualising, both factors are summands up to homotopy of $D_R$. For the first use conditions (1) and (2) on the full cover, before applying the idempotents. Thus \eqref{eq:dlorth} gives the asserted concentration at every graph. At subgroups which are not graphs the Brauer constructions vanish. Now \eqref{eq:dlsplit} follows by Lemma~\ref{lem:split}.

Write $V=\HH^0(M)=\End_{K^b(A\text{-}\proj)}(C)$ with ordinary composition, and $r_t$ for right multiplication by $t\in T$. For the calculation on $V$ reindex $P\times P$ by $(u,v)\mapsto(v^{-1},u^{-1})$. Then $(u,v)$ acts by $s\mapsto r_u s r_{v^{-1}}$, and the diagonal subgroup is unchanged. More precisely,
\begin{equation}\label{eq:dldim}
                    \dim_k V\le |P|\,|E|.
\end{equation}
Indeed $De$ has no maps to its nonzero shifts by (3). The dimension of its endomorphism algebra in the homotopy category equals the Euler characteristic of the endomorphism complex. Lift the complex of the cover by \cite[Theorem~3.5]{Rick94}, extending
scalars to the valuation ring of a splitting system, and lift $e$
by lifting its $p'$-character. The terms remain projective as left modules, so this Euler characteristic is the squared norm of the virtual character $\sum_{\lambda\in\operatorname{Irr}(P)}R_T^G(\theta\lambda)$, where $\theta$ lifts the character of $e$. Here one may use the cover in
\cite[1.17 and 1.20]{DL76} or the Lang map in
\cite[2.2.4 and Definition~2.2.6]{GM20}. To compare them,
write $\mathcal{L}(g)=g^{-1}F(g)$. Then $F$ induces an equivariant
universal homeomorphism from $\mathcal{L}^{-1}(\mathbf{U})$ to
$\mathcal{L}^{-1}(F(\mathbf{U}))$. The variety $\mathcal{L}^{-1}(F(\mathbf{U}))$ maps to $Y_1$ by
$g\mapsto g\mathbf{U}$ and is a torsor for
$\mathbf{U}\cap F(\mathbf{U})$. Indeed, if $\mathcal{L}(g)=u F(v)$
with $u,v\in\mathbf{U}$, replace $g$ by $gu$. Such a choice of
$u$ can be made locally by taking representatives of
$\mathbf{U}/(\mathbf{U}\cap F(\mathbf{U}))$ in the product of the root subgroups.
The fibres are affine spaces of constant dimension, so the trace
isomorphism changes neither the alternating sum nor the actions.
By the scalar product formula
\cite[Theorem~2.2.8]{GM20}
the norm squared is $|P|\,|E|$. See also~\cite[Theorem~6.8 and Section~11]{DL76} for Frobenius endomorphisms and the extension there to Suzuki and Ree groups with parameter greater than $2$. Indeed an element of $H$ normalises $\Cent_{\mathbf{G}}(P)=\mathbf{T}$,
and an element of $\Norm_G(\mathbf{T})$ preserves the unique Sylow
$p$-subgroup of $T$. Thus $H=\Norm_G(\mathbf{T})$. For each $\lambda$ and each element of the rational Weyl group fixing $\theta$ exactly one second character contributes. Taking the summand $bDe$ gives the bound.

For $a\in E$ choose an $A$-linear isomorphism $u_a$ of the complex $C$ such that $u_a(xt)=u_a(x)a(t)$ for $t\in T$, using (2) and minimality. Take $u_1=1$. Then
\begin{equation}\label{eq:dlbasis}
                      V=\bigoplus_{a\in E} L u_a ,
\end{equation}
where $L$ acts by postcomposition with right multiplications. To prove independence, use the convention $(u,v)s=r_u s r_{v^{-1}}$. At $\DD P$ the tensor formula gives $M(\DD P)\hs kTe[0]$ as a $P\times P$-complex. Thus $V(\DD P)\iso kP$ by \eqref{eq:dlsplit}. In particular $L\to V$ is injective, since the first copy of $L$ acts faithfully on this Brauer construction.

Also $V$ is a permutation module for the $p$-group $P\times P$ whose point stabilisers are twisted diagonal subgroups. Indeed its summands come from the terms of $M$, and transitive permutation modules for a $p$-group are indecomposable. The nonzero Brauer construction at $\DD P$ gives a summand with stabiliser $\DD P$. Right composition by $u_a^{\pm1}$ twists one action, so there is a summand isomorphic to $k[(P\times P)/\DD_a P]$ for each $a\in E$. These are distinct, each of dimension $|P|$. By \eqref{eq:dldim} they exhaust $V$. In a summand with stabiliser $\DD_d P$, $d\ne a$, the vectors fixed by $\DD_a P$ are killed by $\tau=\sum_{x\in P}r_x$. Indeed they are invariant under the nontrivial subgroup $(a-d)P$ of the regular first action, in additive notation. Since $u_a$ is fixed by $\DD_a P$ and $\tau u_a\ne0$, the $\tau u_a$ are independent. Thus the map from the direct sum in \eqref{eq:dlbasis} to $V$ is injective on the socle and hence injective. Equality of dimensions gives \eqref{eq:dlbasis}.

\emph{Extending the action to $I$.}
Let $J=\rad L$. The centraliser of $L$ in $V$ is local with residue $k$. In \eqref{eq:dlbasis} each coefficient at $a\ne1$ of a centralising element annihilates a nonzero difference $x-a(x)$ in $L$ and so belongs to $J$. Also $JV=VJ$ is nilpotent. By \eqref{eq:dlsplit}, taking $\DD P$-invariants of $M$ commutes with taking its cohomology. Consequently
\[
 \End_{K^b(A\otimes L^{\op}\text{-}\mathrm{mod})}(C)
             \iso V^{\DD P}=\Cent_V(L).
\]
In particular the endomorphism ring $U$ of $C$ as a complex of bimodules is local with residue $k$, since endomorphisms of a minimal complex that are homotopic to zero lie in its radical. The residue map can be taken to be the action on the head of $\HH^0(C(\DD P))=kTe$.

Form the group of pairs $(n,u)$ where $n\in I$, $u$ is a left $A$-linear chain isomorphism of $C$ twisting the right $T$-action by $n$, and $nu$ acts trivially on this head of dimension $1$. This action is defined since $nu$ normalises the diagonal
action. Indeed $u$ commutes with left multiplication and
conjugates right multiplication by $x\in P$ to right
multiplication by $nxn^{-1}$. Projection to $I$ is onto by rescaling, with kernel $1+\rad U$. The pairs $(t,r_{t^{-1}})$ for $t\in T$ form a normal subgroup mapping identically onto $T$. Dividing out gives an extension of $E$ by $1+\rad U$. It splits, uniquely up to conjugacy by the kernel, since the cohomology of $E$ in degrees $2$ and $1$ vanishes on successive quotients of the filtration of $1+\rad U$ by $1+(\rad U)^i$. The inverse image of a complement projects isomorphically onto $I$. Writing its elements as $(n,u_n)$ gives the right action $x n=u_{n^{-1}}(x)$, extending the given $T$-action. This gives a complex $X$ over $A,S$. Its terms are $p$-permutation bimodules projective on both sides, with vertices contained up to conjugacy in $\DD P$. Indeed this holds after restriction to $G\times P$, which has index prime to $p$ in $G\times I$.

\emph{The two identities.}
The unit $S\to X\dual\otimes_A X$ is an isomorphism on homology by \eqref{eq:dlbasis}, applied with the chosen lifts. It is a homotopy equivalence on restriction to $P\times P$ by \eqref{eq:dlsplit}, since the two complexes are then homotopy equivalent to stalks. Average a contraction of its cone over $(I\times I)/(P\times P)$ to obtain a homotopy equivalence of bimodule complexes. On bounded homotopy categories of bimodules with right action by $A$, the functor $X\otimes_S-$ is therefore fully faithful. By symmetry $X\dual\otimes_A-$ is both adjoints. Hence the cone of the counit $X\otimes_S X\dual\to A$ maps to zero under this adjoint. It is therefore orthogonal to the image of $X\otimes_S-$ in both directions. The triangle splits. Since $A$ is indecomposable as a bimodule and the first term is nonzero, the counit is a homotopy equivalence as well.

\emph{Invariance.}
For each $\gamma\in\Gamma$ choose $h$ as in (4). By minimality, $\operatorname{int}(h)\gamma$ preserves $C$ up to isomorphism with both actions. The condition on the head is invariant under any semilinear isomorphism on that line. Since the complements are conjugate, $\operatorname{int}(h)\gamma$ preserves the isomorphism class of $X$. Tensoring on the right with $eB$ gives a splendid Rickard complex for $A$ and $B$ with maximal Brauer pair $(\DD P,e\otimes e^*)$. Indeed multiplying on the right by $e$ gives back $X$, whose Brauer construction at $\DD P$ has nonzero cohomology $kTe$ in degree $0$. Conjugation by $h$ on both sides preserves its isomorphism class, so $\gamma$ preserves it as well. For normalisation in Lemma~\ref{lem:top} use the complex
at this diagonal pair with the action of its stabiliser.
It is invariant under $\operatorname{int}(h)\gamma$, hence its
induction to $H\times H$ is invariant under $\gamma$. Thus normalisation preserves invariance. Take a minimal representative.
\end{proof}

\subsection{Split and opposite Borel subgroups}
For each Borel subgroup containing $\mathbf{T}$ with unipotent
radical $\mathbf{U}$, write $D(\mathbf{U})$ for the complex
$D=R\Gamma_c(Y_1,k)$ of the preceding subsection.

\begin{lem}\label{lem:dlchamber}
Suppose that $F$ acts on the cocharacter lattice of $\mathbf{T}$
as $q$ or $-q$ for a power $q$ of $r$. Then the complexes $D(\mathbf{U})$
for all Borel subgroups containing $\mathbf{T}$ are homotopy
equivalent as complexes of $(kG,kT)$-bimodules.
\end{lem}
\begin{proof}
It suffices to change to an adjacent chamber, with unipotent
radical $\mathbf{U}'$. In the positive case the complexes are
the permutation modules $k[G/U]$ and $k[G/U']$, where
$U=\mathbf{U}^F$ and $U'=(\mathbf{U}')^F$. The map is right
multiplication by $e_{U'}$ on $kG e_U$, where $e_V=|V|^{-1}\sum_{v\in V}v$ for $V=U,U'$.
To see invertibility, choose a rational representative $s$ of the
simple reflection. The element $e_U s e_U$ is a unit in $e_U kG e_U$.
Indeed its product with $e_U s^{-1}e_U$ is $|U:U\cap U'|^{-1}e_U$
plus a linear combination of $e_U s e_U t$, $t\in T$, by the two
Bruhat cells in the minimal parabolic subgroup. In fact, in
$e_Ue_{U'}e_U$ the elements of $U'$ in the first cell are precisely
$U'\cap U$, since their images in the quotient of the Borel subgroup by $U$
are trivial. The second cell is $UsUT$. Subtracting these multiples of $e_U s e_U t$ from the product and dividing by the coefficient of $e_U$ gives a right inverse of $e_U s e_U$. Since right multiplication by $s$ maps $kGe_{U'}$ isomorphically onto $kGe_U$, the original map is invertible.

In the negative case the action on the real reflection
representation is $-1$. In the proof of Lemma~\ref{reg:torus}
it follows that $a=-2$ and $V$ is the whole representation.
All chambers occur there. In particular, $\omega=w_0\delta=-1$
gives $\operatorname{Int}(w_0)\delta=1$ on the simple reflections.
For adjacent chambers the conjugating element $y$ in that proof
is just the corresponding simple reflection. The change from
$h$ to $h\dot y$ cancels the twist on the torus, so the homotopy
equivalence there is linear for both actions. This part of the proof
uses neither a Brauer pair nor any hypothesis on the centraliser.
If there are no roots there is only one Borel subgroup.
\end{proof}

\begin{lem}\label{lem:finiteposition}
Let $\mathbf{H}$ be connected reductive in characteristic $r\ne p$
and let $F$ be a Steinberg endomorphism. Suppose that $dF=0$ and
some positive power of $F$ is a split Frobenius. Let $\delta$
denote the action of $F$ on the Weyl group relative to an $F$-stable
Borel pair. Let $w$ be an element of this Weyl group.
Suppose that for every $x$ in that group
\[
   xw\le w\delta(x),\qquad \delta(x)w^{-1}\le w^{-1}x
                 \quad\Longrightarrow\quad xw=w\delta(x).
\]
Then the compactly supported cohomology complex of the
Deligne--Lusztig variety $Y(\dot w)$ over $k$ is self-orthogonal
as a complex of left $k\mathbf{H}^F$-modules.
\end{lem}
\begin{proof}
The hypothesis on $w$ is \eqref{sm:bruhat}. Hence
Lemma~\ref{sm:ordorth} applies to $\mathbf{H}$, including when
$F$ acts on the root subgroups by different powers of $r$.
\end{proof}

\begin{cor}\label{cor:dlopposition}
Let $\mathbf{T}$ and $\mathbf{G}_R$ satisfy the hypotheses preceding Theorem~\ref{th:dlsplendid} and let $\Gamma\le\mathcal{A}(G,b,P)$. Suppose $F$ is a Frobenius endomorphism acting on the cocharacters of $\mathbf{T}$ as $q$ or $-q$. Suppose also that the group automorphisms in $\Gamma$, up to inner automorphisms by $H$, are induced by isogenies commuting with $F$ and bijective on geometric points. Then there is a normalised splendid Rickard complex for $A$ and $B$ invariant under $\Gamma$.
\end{cor}
\begin{proof}
If $gRg^{-1}\le P$ then $\mathbf{T}$ and $g^{-1}\mathbf{T} g$ are maximal tori in $\mathbf{G}_R$. They are rationally conjugate there. Indeed if $y\in\mathbf{G}_R$ conjugates $\mathbf{T}$ to $g^{-1}\mathbf{T} g$, the induced map on cocharacters commutes with the two scalar actions of $F$. Thus $y^{-1}F(y)$ centralises $\mathbf{T}$. By Lang's theorem one may multiply $y$ on the right by an element of $\mathbf{T}$ so that $F(y)=y$. Then $gy$ normalises $\mathbf{T}$ and hence belongs to $H$. It induces the same conjugation as $g$ on $R$, proving \textup{(1)}.

For $n\in H$ right multiplication by $n^{-1}$ carries the cover
to the one for $n\mathbf{U} n^{-1}$ and twists the right action by
conjugation by $n$. Apply Lemma~\ref{lem:dlchamber} for \textup{(2)}.
For \textup{(4)} let $\gamma=(\alpha,\Frob^j)\in\Gamma$.
An isogeny inducing $\alpha$ up to conjugation by $H$ preserves
$\mathbf{T}=\Cent_{\mathbf{G}}(P)$ and induces a universal homeomorphism
of the covers with both actions twisted. By Lemma~\ref{lem:dlchamber}
and Section~\ref{sm:apply} it preserves the homotopy class
of $D$. For an inner automorphism by $n\in H$ use left multiplication
by $n$ and \textup{(2)}. Since $D$ is defined over $\FF_p$, the
power $\Frob^j$ may act at the same time. The pair $\gamma$
fixes $b$ and $P$. By conjugacy of maximal Brauer pairs, some
$h\in H$ therefore makes $\operatorname{int}(h)\gamma$ fix $e$.
Neither component of $\gamma$ need fix $e$ separately.

For the positive sign each $D_R$ is a stalk. For the
negative sign the position in each $\mathbf{G}_R$ is its
longest element $w_0$, by the action on roots. Choosing
an $F$-stable Borel pair gives the Deligne--Lusztig variety
$Y(\dot w_0)$ by conjugation and Lang's theorem in the
torus. Apply Lemma~\ref{lem:finiteposition}. Indeed
$xw_0$ and $w_0\delta(x)$ have the same length, so their
comparability forces equality. This proves \eqref{eq:dlorth}
in every connected centraliser. For a torus alone the
cover already gives a stalk.
\end{proof}

\subsection{Regular eigenvectors and changes of Borel subgroup}
Suppose $dF=0$ and $F^a$ is a split Frobenius for a field of
order $Q$. On the cocharacter lattice of $\mathbf{T}$ tensored with $\mathbb{R}$ write $\omega=Q^{-1/a}F$.
Take an inner product invariant under the Weyl group and $\omega$, which
exists by averaging since $\omega$ has finite order and normalises
the Weyl group.

\begin{cor}\label{cor:dlregular}
Let $\mathbf{T}$ and $\mathbf{G}_R$ satisfy the hypotheses preceding Theorem~\ref{th:dlsplendid} and let $\Gamma\le\mathcal{A}(G,b,P)$ satisfy the assumption on isogenies in Corollary~\ref{cor:dlopposition}. Suppose that on the complexification $\omega$ has an eigenvector lying on no root hyperplane, with eigenvalue $\lambda$. Assume either that $P$ is a Sylow subgroup of $G$ or that $\lambda=\pm1$. Then there is a normalised splendid Rickard complex for $A$ and $B$ invariant under $\Gamma$.
\end{cor}

\begin{proof}
Set $V_0=\ker(\omega+\omega^{-1}-(\lambda+\lambda^{-1})1)$
in the real space. Choose a chamber $\mathcal{C}$ containing
a regular vector $\rho$ of $V_0$ in its interior. For $\rho$ take the real part of a scalar multiple of the eigenvector, avoiding the finitely many directions of the scalar for which this real part lies on a root hyperplane. The chamber determines
$\mathbf{U}$.

Let $R\le P$ and $g\in G$ with $gRg^{-1}\le P$. If $P$ is Sylow,
then $P$ and $g^{-1}Pg$ are Sylow subgroups of $G_R$ since $P$
is abelian. Hence some $y\in G_R$ conjugates $P$ to $g^{-1}Pg$.
For $\lambda=\pm1$ the chamber is carried to itself or to its
opposite. This also holds for its restriction to the roots of
$\mathbf{G}_R$ and for its restriction to the roots of
$\mathbf{G}_{gRg^{-1}}$. Conjugating this last chamber by $g^{-1}$
shows that $\mathbf{T}$ and $g^{-1}\mathbf{T}g$ in $\mathbf{G}_R$
have the same type, given by the identity or the longest element of the Weyl group.
By the parametrisation of $F$-stable maximal tori up to $G_R$-conjugacy some $y\in G_R$
conjugates $\mathbf{T}$ to $g^{-1}\mathbf{T}g$, hence $P$ to
$g^{-1}Pg$. In either case $gy\in H$ induces the same conjugation
as $g$ on $R$. This proves \textup{(1)}.

Write $\delta$ for the diagram automorphism induced by $F$
relative to an $F$-stable Borel pair. Projecting $V_0$ to the span
of the roots preserves regularity and the equation defining $V_0$.
Use the changes of chamber in the proof of Lemma~\ref{reg:torus},
which give homotopy equivalences linear for both actions.
For $\lambda=-1$ one uses the orbits of $\operatorname{Int}(w_0)\delta$,
and for $\lambda=1$ right multiplication by the averages over $U'$ as in
Section~\ref{sm:apply} for the longest elements corresponding
to the $\delta$-orbits. For an orbit $J$ the rational points of
the parabolic subgroup of type $J$ have just two Bruhat cells,
of indices $1$ and $w_J$. Indeed these are the only
$\delta$-fixed elements of $W_J$, by the argument with left
descents in Lemma~\ref{reg:torus}. Let $U,U'$ be the groups of
rational points of the unipotent radicals of the two Borel
subgroups. Then $U\cap U'$ has index a power of $r$ in each group.

Elements of the rational Weyl group and the indicated isogenies preserve $V_0$
since they commute with $F$ on the cocharacter space. Thus the
comparisons with both actions give \textup{(2)} of
Theorem~\ref{th:dlsplendid}. For \textup{(4)} argue as in
Corollary~\ref{cor:dlopposition}. The full complex is defined
over $\FF_p$, so one may apply the power of $\Frob$ on coefficients
at the same time. Take the summand for $e$ only after adjusting
by $h\in H$ so that the composite fixes $e$.

Finally $\rho$ lies in the chamber defining $\mathbf{U}_R$ for
each $\mathbf{G}_R$. The roots of this subsystem are those
trivial on $R$, and $F$ fixes $R$ pointwise. Hence the subsystem
is $\omega$-stable, so the orthogonal projection of $\rho$ to
its span remains regular there and satisfies the same equation
defining $V_0$. With $w$ and $\delta$ now denoting the relative
position and the action of $F$ on the Coxeter diagram for $\mathbf{G}_R$, the argument with the Bruhat order
at the start of the proof of Lemma~\ref{reg:torus} gives
\[
 xw\le w\delta(x),\qquad \delta(x)w^{-1}\le w^{-1}x
 \quad\Longrightarrow\quad xw=w\delta(x)
\]
in its Weyl group. The assertion is immediate for an empty
subsystem. The restriction of $F$ to $\mathbf{G}_R$ has zero
differential, and one may replace $F^a$ by a power over whose defining field
$\mathbf{T}$ splits and all the root subgroups of
$\mathbf{G}_R$ are defined. Thus Lemma~\ref{lem:finiteposition} gives
\eqref{eq:dlorth} in each $\mathbf{G}_R$, including $\mathbf{G}$,
also when $F$ acts on the root subgroups by different powers of $r$.
Theorem~\ref{th:dlsplendid} now applies.
\end{proof}

\subsection{The groups of type \texorpdfstring{$\mathsf{G}_2$}{G2} and triality}

\begin{thm}\label{th:g2}
Let $p$ be odd and let $G$ be $G_2(q)$ with $q>2$ or $\vphantom{G}{}^3D_4(q)$. Let $b$ be a block of $G$ with abelian defect group $P$. Then the complex in \eqref{eq:strong} can be chosen invariant under $\mathcal{A}(G,b,P)$.
\end{thm}
\begin{proof}
Apply Corollaries~\ref{cor:dlopposition} and~\ref{cor:dlregular} using the torus calculations in Sections~\ref{gr:13.3}, \ref{gr:13.5} and~\ref{gr:13.7}. Defect zero and cyclic defect are already covered by Section~\ref{sec:cyclic}. In defining characteristic the blocks of positive defect have Sylow defect by \cite[Section~8.5]{Humphreys}. The Sylow subgroups are nonabelian by the positive roots in the subsystem of long roots of type $\mathsf{A}_2$ in $\mathsf{G}_2$ and the subgroup $G_2(q)$ in $\vphantom{G}{}^3D_4(q)$. The hypothesis on automorphisms in the two corollaries holds throughout. The outer automorphisms are generated by the field automorphism raising the parameters of the root subgroups to the defining prime, except that in $G_2(3^a)$ one uses the exceptional isogeny whose square raises these parameters to the third power. In $\vphantom{G}{}^3D_4(q)$ the $q$-power map gives the inverse of the triality automorphism. See \cite[Remark~4.6, Lemma~4.7 and Propositions~4.8 and 5.4--5.5]{ar160305065}. To fix a maximal Brauer pair one may also conjugate by an element of the finite group.

\emph{The case $p\ge5$.}
By Section~\ref{sm:words} it suffices to consider the cyclotomic polynomials occurring with multiplicity greater than $1$ in the order formula. In $\mathsf{G}_2$ they give the tori of type $1$ and $w_0$. In triality write $\delta=(134)$ with central node $2$ and $c_0=s_1s_3s_4s_2$. The possible actions $\omega$ are $\pm\delta,c_0^2\delta,c_0\delta$. In each case $T_p$ is Sylow, $T[p]$ is a plane and $\Cent_{\mathbf{G}}(T[p])=\mathbf{T}$. For $\pm\delta$ the average over $\langle\delta\rangle$ of a vector in the interior of the fundamental chamber is a regular eigenvector. In the other two triality cases the characteristic polynomials are $\Phi_3^2,\Phi_6^2$ respectively. No root hyperplane contains an eigenspace, since it would contain its conjugate as well. Thus each eigenspace contains a regular vector, since a finite union of proper subspaces cannot cover a complex vector space.

Consequently a noncyclic defect group, conjugated into $T$, is $P=T_p$ since a block of its centraliser $T$ has defect $T_p$. Every noncyclic $R\le P$ has the same centraliser in $\mathbf{G}$. For cyclic $R$ apply Steinberg's theorem~\cite[Theorem~13.14]{CE04} to a generator. Take both algebraic groups simply connected. In type $\mathsf{D}_4$ triality permutes the three nonidentity elements of the centre when $q$ is odd, and in characteristic $2$ the centre has no nonidentity geometric points. This verifies the hypotheses of the two corollaries.

\emph{The case $p=3$.}
Take $\epsilon=\pm1$ with $q\equiv\epsilon\bmod 3$. For $G_2(4)$ the only block of defect at least $2$ has nonabelian defect by Section~\ref{sm:finite}. For the other groups use the determination of the tori and centralisers in Section~\ref{sm:small} from \cite[Propositions~4.28(iii), 5.26(i) and Table~4]{ar160305065}. For $G_2(q)$ with $q\ge5$ noncyclic abelian defect gives $P=T_3$ of type $1$ or $w_0$, with $\Cent_{\mathbf{G}}(P)=\mathbf{T}$. Thus Corollary~\ref{cor:dlopposition} applies even though $P$ need not be Sylow.

In triality the torus $T_{2,\epsilon}$ gives $E=1$ by Section~\ref{sm:small}, so take $Z=P$ in Theorem~\ref{th:remove}. The two quotient
blocks are the same and the construction uses the regular bimodule.
Here take the stabiliser of $(P,e)$ in $\mathcal{A}(G,b,P)$.
Invariance under the whole group follows since every image of
$(P,e)$ is conjugate to it under $H$ and conjugation by any element of $H$ on both
sides gives an isomorphic complex.
For $T_\epsilon$, $P=T_3$ and $\omega=\epsilon\delta$.
The calculation of the pointwise stabiliser of $T[3]$ in
Section~\ref{sm:small} gives $\Cent_{\mathbf{G}}(P)=\mathbf{T}$.
Every noncyclic subgroup of $P$ contains $T[3]$, and for cyclic
subgroups connectedness follows as above. The eigenvalue
$\epsilon$ is regular, so Corollary~\ref{cor:dlregular} applies
without a Sylow hypothesis.
\end{proof}

\begin{rem}
The ordinary character tables in \cite{CTblLib,GAP} give the following
blocks of defect at least $2$ at odd primes, in the numbering of
those tables. For $p=3$ the table also gives the degree of a character of
positive height in each block (cf.~Section~\ref{gr:13.8}).
\[
\begin{array}{c|c|c}
 &3&5\\\hline
 G_2(3)&1\ (819)&-\\
 G_2(4)&1\ (78)&1\\
 2.G_2(4)&1\ (78),\ 10\ (12)&1,\ 14
\end{array}
\]
All these blocks have full defect. One obtains the entries
by comparing the central characters modulo $p$ and taking, for each
block, the largest $p$-part of $|G|/\chi(1)$ for $\chi$ in the block.
In the last row the central involution acts by $-1$ in block $10$
at $3$ and in block $14$ at $5$. By \cite[Theorem~1.1]{KM}
none of the listed blocks at $3$ has abelian defect groups.
For $3.G_2(3)$, $p\ne3$ by the condition on the centre.
The Sylow subgroups for all remaining odd primes in these groups
have order at most $p$. Thus it remains to consider block $14$
of $2.G_2(4)$.
\end{rem}

\subsection{Invariance for the faithful block of \texorpdfstring{$2.G_2(4)$}{2.G2(4)}}

\begin{prop}\label{prop:g2double}
Let $G=2.G_2(4)$ and let $b$ be its faithful block of full defect at $p=5$. Let $P\in\operatorname{Syl}_5(G)$, $H=\Norm_G(P)$, and let $c$ be the Brauer correspondent in $H$. Then there is a splendid Rickard complex for $A=kGb$ and $B=kHc$, invariant up to isomorphism under $\mathcal{A}(G,b,P)$, whose image in $K^b(\underline{\mathcal{P}}_1(A,B))$ is isomorphic to the image of the complex $Y$ of Section~\ref{sm:double}.
\end{prop}
\begin{proof}
In the notation of Section~\ref{sm:double}, $P=D$, $H=N$ and $B=S$. Recall that $P=C_5^2$, $\Cent_G(P)=P\times \Zent(G)$ and $H/\Zent(G)=P\rtimes W$ with $W=C_2\times\mathfrak{S}_3$. The linear character $\lambda$ there is faithful on $\Zent(G)$ and extends to the normaliser of $P$ in $2.G_2(4).2$. On $H$ it takes values in $\FF_5$ since $H/P\simeq\mathfrak{S}_3\times C_4$. Thus $B\simeq k[P\rtimes W]$ compatibly with $\Frob$ on coefficients and with a representative of the generator of $\Out(G)$ acting by $2I$ on $P$ and trivially on $W$. Indeed, as in Section~\ref{sm:double}, use
$\operatorname{Int}(\dot w_0)F_4$ to define the finite group
modulo $\Zent(G)$. Then $F_2$ squares elements of the torus and fixes
the representatives of the simple reflections. Each simple $B$-module is therefore invariant, since the simple modules for $W$ are defined over $\FF_5$. The same holds for the six simple $A$-modules, which have distinct dimensions.

The first step is to show that $Y$ is invariant in the homotopy category of the additive quotient by projective bimodules. Apply Theorem~\ref{th:glue} with the trivial subgroup in place of the central $p$-subgroup. The term $bkGc$ in degree $0$ has the natural action at $\Delta P$ in \eqref{eq:normal}. Write $e$ for the unique block in the maximal Brauer pair at $P$. The Brauer pairs of this term lie under $(\DD P,e\otimes e^*)$ up to conjugacy. Indeed at a subgroup $Q\le P$ of order $5$ the Brauer construction is
\[
 \operatorname{Br}_Q(b)\,k\Cent_G(Q)\,\operatorname{Br}_Q(c).
\]
Every subpair at $Q$ extends to a maximal pair. Sylow conjugacy in $\Cent_G(Q)$, respectively $\Cent_H(Q)$, and uniqueness of the pair at $P$ give just one subpair on each side. The assertion for the term in degree $-1$ follows by induction from the summands of the projective covers for the two representatives of orbits of lines in Section~\ref{sm:double}. Its vertices are contained in conjugates of the corresponding $\Delta Q$.

The two orbits of lines are distinguished by the derived groups of their centralisers, namely $\mathrm{SL}_2(5)$ and $\mathfrak{A}_5$. At a line $Q$ the terms of the Rickard complex for the centralisers are the tensor products of the regular $kQ$-bimodule with the terms of the two-term complex for the blocks of defect $1$ after passage to the quotient by $Q$. Indeed the term in degree $0$ is the restriction of the block algebra, and in degree $-1$ use uniqueness of the lift of the projective bimodule, as in Section~\ref{sm:witness}. Take the nontrivial character of $\Zent(G)$ in both terms. The summands of the projective covers used in degree $-1$ correspond on the left to the simple modules of dimensions $4$ and $3$, respectively, for the two derived groups and on the right to the heads of their restrictions. The derived groups are characteristic in their respective centralisers, and intersecting with $H$ gives the normalisers of their Sylow $5$-subgroups. The simple modules on the left are determined by dimension and central character. Thus the action carries both terms for $Q$ to isomorphic terms for its image. In fact the differentials are determined up to
isomorphism by their terms. For either complex $J=[U\to V]$,
tensoring with its dual gives
$\Hom_{K^b}(J,J[1])=0$ in the homotopy category of bimodules,
since the regular bimodule is concentrated in degree $0$.
Thus for its differential $d$,
\[
 \Hom(U,V)=\End(V)d+d\End(U)
\]
with both actions understood. The orbit map for
$\operatorname{Aut}(V)\times\operatorname{Aut}(U)$ on this
affine space has surjective differential at the identity.
Its orbit is open and hence unique among open orbits.
For any $\gamma\in\mathcal{A}(G,b,P)$, the image of the differential for $Q$ lies in the open orbit for $\gamma Q$, since the image complex again gives a Rickard equivalence.
Thus~\eqref{eq:equivloc} holds. The subgroup $\Delta Q$ acts trivially on both terms. At $\Delta P$ the term induced from the lines vanishes
and the result is the regular bimodule with its natural action. This also
gives \eqref{eq:transloc} for each inclusion of a line in $P$.
The uniqueness assertion of Theorem~\ref{th:glue} proves the claim for $Y$.

Index the simple right $A$-modules $S_i$ by dimension as in Section~\ref{sm:double}, and use the complexes $C_i$ of right $B$-modules defined there. The summands of the tilting complex constructed there are fixed individually. Indeed the construction starts with the projective covers of the six invariant simple modules of $B$, and minimal approximations at each of the $14$ mutations are unique up to isomorphism. The three common shifts also preserve invariance. If $T_i$ is the summand corresponding to $i$, Section~\ref{sm:double} gives
\[
 \dim_k\Hom(T_i,C_j[m])=\delta_{ij}\delta_{m0}.
\]
Under the tilting equivalence these conditions determine the simple at the corresponding vertex in degree $0$. Thus each $C_i$ in the simple-minded collection is invariant. Proposition~\ref{sm:images} gives \eqref{sm:six} for all six modules with the same differentials for the two orbits of lines in $Y$.

By the argument following Corollary~\ref{cor:green}, with $Z=1$
and $Y$ representing the complex in Proposition~\ref{prop:diff},
$Y\iso M_n[-n]$ in $D^b((A\otimes_k B^{\op})\text{-}\mathrm{mod})/K^b((A\otimes_k B^{\op})\text{-}\proj)$ for
all sufficiently negative $n$. Dualising \eqref{sm:six} therefore gives
\[
    C_i\dual\simeq (M_n\dual\otimes_A S_i\dual)[n]
\]
in the singularity category of left $B$-modules. Thus the $C_i\dual[-n]$ form an invariant simple-minded collection of complexes of left $B$-modules lifting the images of the simple left $A$-modules under $M_n\dual$. Proposition~\ref{prop:realize} now gives the assertion.
\end{proof}

\begin{cor}\label{cor:g2replay}
The faithful block of full defect of $2.G_2(4)$ at $5$ satisfies \eqref{eq:strong}.
\end{cor}

\begin{proof}
Take a minimal representative of the complex of
Proposition~\ref{prop:g2double}. In the additive quotient its
minimal representative is obtained by deleting the direct summands that are projective
bimodules, since the quotient functor preserves the radical.
The same holds for the minimal representative of $Y$.
These two images are isomorphic as complexes and an isomorphism
lifts termwise on modules without projective summands.
Thus all vertices lie in $\Delta P$ up to conjugation.
At $\Delta P$ the deleted summands vanish and the result is the Brauer
construction of $Y$ with its normaliser action, giving
\eqref{eq:normal}.
\end{proof}

\subsection{Maximal rank and the groups of type \texorpdfstring{$\mathsf{C}_2$}{C2}}
\begin{prop}\label{prop:sprank}
Let $p$ be odd, $p\nmid q$, $h=\operatorname{ord}_p(q^2)$ and $n=hw$, where $1\le w<p$. Suppose that $\mathrm{PSp}_{2n}(q)$ is simple. Let $G$ be $\mathrm{Sp}_{2n}(q)$ or a central quotient, and let $b$ be a block of $G$ with abelian defect group $D$ of rank $w$. Then the complex in \eqref{eq:strong} can be chosen invariant under $\mathcal{A}(G,b,D)$.
\end{prop}
\begin{proof}
If $w=1$, the defect group is cyclic, so Section~\ref{sec:cyclic} applies. Suppose that $w\ge2$.
It suffices to work in the symplectic group. For the central quotient the kernel has order prime to $p$, so multiplication by the average of its elements induces isomorphisms of both block algebras with the corresponding block algebras for the symplectic group and its normaliser. The normaliser maps onto the normaliser in the quotient by Sylow conjugacy in the product with the kernel. An automorphism of the simple group lifts, since for odd $q$ the symplectic group is its universal cover and for even $q$ it is simple. Use the multiplier and automorphism descriptions of \cite{GLS98} as in the proof of Theorem~\ref{bcnew:main} in Section~\ref{gr:11.12}. The fixed points of the kernel on a permutation module form a permutation module on the orbits of the kernel. The images of the vertices are twisted diagonal subgroups and the Brauer construction at $\Delta P$ commutes with averaging over the kernel.

Take a torus corresponding to $w$ signed cycles of length $h$, each of sign $\epsilon$ where $q^h\equiv\epsilon\bmod p$, $\epsilon=\pm1$. Then $T$ is a product of $w$ cyclic groups of order $q^h-\epsilon$. Its $p$-part $P$ is Sylow. Indeed among the factors $q^{2i}-1$ in the order formula only $i$ divisible by $h$ contribute, and
\[
 v_p(q^{2hj}-1)=v_p(q^h-\epsilon)\qquad(1\le j\le w).
\]
A defect group $D\le P$ of rank $w$ contains $P[p]$.
The weights on this elementary abelian subgroup have exponents $\pm q^i$ on one coordinate, $0\le i<h$. These are distinct, since $h$ is the least positive integer with $q^h\equiv\pm1\pmod p$. The centraliser in the algebraic group is therefore the torus, so $D=P$ since every block of $T$ has defect group $P$. Every subgroup of $P$ has connected centraliser in the algebraic group. Its trivial weight gives a symplectic factor and pairs of opposite nontrivial weights give general linear factors, since $p$ is odd.

For $h=1$ apply Corollary~\ref{cor:dlopposition}. Otherwise the signed permutation admits a regular eigenvector. When $\epsilon=1$, $h$ is odd, so use a primitive $h$th root of unity. When $\epsilon=-1$ use a primitive $2h$th root. In each cycle take successive powers, with the sign change placed at the end and the order of powers chosen for the cycle orientation. Within a cycle no two entries agree up to sign, and one may multiply the entries of each cycle by a nonzero scalar to make all entries distinct up to sign. Thus Corollary~\ref{cor:dlregular} applies. In both cases the automorphisms are induced by isogenies commuting with the defining Frobenius. Inner-diagonal automorphisms act by conjugation by rational points of the adjoint group, field automorphisms commute with the defining Frobenius and in rank $2$ in characteristic $2$ there is also the exceptional isogeny whose square is the squaring map, as in Section~\ref{gr:11.5}.
\end{proof}

\begin{cor}\label{cor:spfour}
Let $G$ be quasisimple with $p'$-centre and $G/\Zent(G)\iso\mathrm{PSp}_4(q)$, $q>2$.
Then condition~\eqref{eq:strong} holds for every block of $G$ with abelian defect groups.
\end{cor}
\begin{proof}
For $p=2$ use Theorem~\ref{th:two}. For $q>2$ the universal cover is $\mathrm{Sp}_4(q)$ by~\cite{GLS98}. See also~\cite[Chapter~5, Table~1]{ar12116350}. In defining characteristic the blocks of positive defect have full defect by \cite[Section~8.5]{Humphreys}, and the Sylow subgroup is nonabelian. For odd $p\nmid q$ the order formula leaves $h=1,2$ if the defect is nontrivial. For $h=2$ the Sylow group is cyclic. For $h=1$ apply Proposition~\ref{prop:sprank} when the defect group is noncyclic, hence of rank $2$, and Section~\ref{sec:cyclic} otherwise.
\end{proof}

\subsection{The large Ree groups}\label{sec:reelarge}
\begin{prop}\label{prop:reelarge}
Let $G={}^2F_4(q)$, where $q=2^{2i+1}>2$, and let $b$ be a block of
$G$ with abelian defect group $P$ at an odd prime $p$. Then the
complex in \eqref{eq:strong} can be chosen invariant under $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
By~\cite[arXiv version, Sections~3.1 and~3.2]{ReeJoh} the
Schur multiplier is trivial and the outer automorphism group
is generated by the field automorphism induced by the split
Frobenius over $\FF_2$. This Frobenius commutes with $F$,
since it is the square of the exceptional isogeny and $F$ is
the $(2i+1)$st power of that isogeny.
In particular $dF=0$ and
$F^2$ is split Frobenius. Inner automorphisms are also induced by
isogenies commuting with $F$.

\emph{Jordan decomposition.}
First consider the series of a semisimple $p'$-element other
than $1$ or an isolated element of type $g_5$ of order $3$.
By \cite[Section~5.4]{ar09101991} its centraliser in the dual group
is a connected Levi subgroup. Let $\mathbf{L}$ be the corresponding
Levi subgroup of $\mathbf{G}$, and let $\mathbf{L}'$ be its derived
group. Then $(\mathbf{L}')^F$ is $1$, $\mathrm{SL}_2(q)$ or $\mathrm{Sz}(q)$.
Here $F$ interchanges the orthogonal roots at the two ends of the
diagram in the first nontrivial case, and $F^2$ has parameter $q$.
In the second case $F$ acts on the subgroup of type $\mathsf{B}_2$ defined
by the two middle nodes as for $\mathrm{Sz}(q)$. Since the kernel
of the multiplication map from $\Zent^\circ(\mathbf{L})\times\mathbf{L}'$
to $\mathbf{L}$ is diagonalisable of $2$-power order, it is trivial
on geometric points. Hence $\mathbf{L}^F=(\Zent^\circ(\mathbf{L}))^F
\times(\mathbf{L}')^F$.

In \cite[Section~2.D, Theorem~7.7 and Example~7.9]{ar151104714} the quotient
of the normaliser by the Levi subgroup is trivial since the dual Levi
subgroup is the full centraliser. The assumption on $F$ there
is that some power is Frobenius. By \cite[Theorem~1.5]{ar201004468} the
fusion system of $b$ is isomorphic to that of a block of $\mathbf{L}^F$.
Every commutator defining the hyperfocal subgroup of this block
belongs to $(\mathbf{L}')^F$. This group has cyclic Sylow
$p$-subgroups, by the two torus orders $q\pm1$ in
$\mathrm{SL}_2(q)$ and the Suzuki tori in the proof of
Theorem~\ref{th:rankone}. Since $P$ is abelian, its fusion is controlled by $E$,
which has order prime to $p$. Thus the hyperfocal subgroup
is $[P,E]$ and is cyclic. Apply Theorem~\ref{th:remove}
and Section~\ref{sec:cyclic} to $b$, since the defect group
$P/\Cent_P(E)$ of the quotient block is isomorphic to $[P,E]$
by coprime action. Apply the theorem for the stabiliser of
the maximal Brauer pair and use conjugacy under $\Norm_G(P)$ as in
the proof of Theorem~\ref{th:g2}.

\emph{The tori.}
Write $s=2^i$, so $q=2s^2$. In the notation of Section~\ref{sm:words} write $S=w\operatorname{antidiag}(1,1,2,2)$ in the basis of simple coroots.
The four repeated factors give the following table, with
$\det(X-S)=h(X)^2$.
\[
\begin{array}{c|c|c|c}
 w&|T|&h(X)&|\Cent_W(S)|\\ \hline
 1&(q-1)^2&X^2-2&16\\
 121321324321&(q+1)^2&X^2+2&48\\
 124312&(q-2s+1)^2&X^2-2X+2&96\\
 (1243)^4 12&(q+2s+1)^2&X^2+2X+2&96
\end{array}
\]

The action of $\Cent_W(S)$ on $T[3]$ in the second row gives the full
$\mathrm{GL}_2(3)$. Indeed $S$ is semisimple since a power is
scalar, and $X^2+2$ splits with distinct roots over $\Z_3$.
Fix an isomorphism from the group of $3^j$th roots of unity to
$\Z/3^j$, for $j\ge1$. Then $T[3^j]$ is the kernel of $sS-1$ modulo $3^j$.
Only the direct summand of rank $2$ for the root congruent to $s^{-1}$
contributes to this kernel. On it $sS-1$ is scalar of valuation $v_3(q+1)$.
Thus $T_3$ is homocyclic and $T[3]$ is the reduction of this
direct summand. The rational Weyl group acts faithfully
on this summand, since fixing it pointwise forces the same on the
conjugate eigenspace by irreducibility over $\mathbb{Q}$. Reduction
is still faithful since the kernel of reduction in
$\mathrm{GL}_2(\Z_3)$ is torsion free. The orders agree. In
particular a Sylow $3$-subgroup of the torus normaliser acts
nontrivially on $T[3]$, so the principal $3$-block has nonabelian
defect.

At $p=3$ the element $g_5$ is excluded since it has order $3$. Among unipotent blocks only the principal block has positive defect, by the calculation with the decomposition numbers in Section~\ref{sm:small}. This completes the case $p=3$.

Suppose now $p\ge5$. By Section~\ref{sm:words}, primes dividing $\Phi_6(q)\Phi_{12}(q)$ give cyclic Sylow subgroups, so apply Section~\ref{sec:cyclic}. It suffices to assume that $P$ is noncyclic, so $p$ divides one of the four torus orders in the table. By Section~\ref{sm:words} $T_p$ is Sylow, $T[p]$ is a plane with centraliser in $\mathbf{G}$ equal to $\mathbf{T}$, and noncyclic defect forces $P=T_p$ after conjugation. For every noncyclic $R\le P$ $\Cent_{\mathbf{G}}(R)$ is also $\mathbf{T}$ since $R$ contains $T[p]$. For cyclic $R$ it is connected by Steinberg's theorem~\cite[Theorem~13.14]{CE04}, since $\mathbf{G}$ is simply connected.

\emph{The principal block and the series of \texorpdfstring{$g_5$}{g5}.}
By \cite[Proposition~4.11 and Theorem~4.14]{ar151104714}, the semisimple
element of the dual group associated with $b$ corresponds to
$(\mathbf{T},\theta)$, where $e=e_\theta$ is the block of $T$ in the
maximal Brauer pair and $\theta$ is a character of $T_{p'}$ inflated to $T$.
Indeed in the map on series at $P$ the
torus is already maximal in $\mathbf{G}$ and each element of $P$
centralises it. At each step with cyclic kernel, deflation
and inflation preserve the $p'$-character of the torus, so one can
use the same pair throughout. The unipotent case gives $\theta=1$
and hence only the principal block. For $g_5$ the character $\theta$
must have order $3$, possible only in the second row.
All such characters form one orbit, since the action
on $T/T^3$ is also $\mathrm{GL}_2(3)$ by the calculation on
the summand of rank $2$ over $\Z_3$. The stabiliser of one character is $\mathfrak{S}_3$. This orbit gives
one block by Brauer correspondence. The action of its inertial
quotient $E$ on $P/P^p$ is faithful by coprime action, hence
irreducible since a sum of linear characters would be trivial on the
commutator subgroup. Thus $[P,E]=P$ is noncyclic. By the
first part of the proof this block belongs to the series of $g_5$.

Apply Corollary~\ref{cor:dlregular} to all four rows.
In the first row $\omega=S/\sqrt2$ is an involution preserving
the fundamental chamber. If $v$ lies in its interior, so is $v+\omega v$,
a regular eigenvector of eigenvalue $1$. In each other row
$\omega$ has two nonreal eigenvalues conjugate to one another. A root
hyperplane containing one eigenspace would also contain its
conjugate, hence the entire space. Thus neither eigenspace
is covered by the union of the root hyperplanes. The preceding argument has already
checked that $P$ is Sylow and that the centralisers are connected. Lemma~\ref{lem:finiteposition} applies in
each connected centraliser for the defining endomorphism $F$,
since $dF=0$ and a power of $F^2$ is split on the centraliser.
Indeed the centraliser and a splitting over the algebraic closure
are defined over a finite extension of the field with $q$ elements.
This gives all the required vanishings for the tori
of Section~\ref{gr:13.3}.
\end{proof}

\section{Unitary groups at linear primes}\label{sec:gueven}

Let $p$ be odd, $k=\kk$, and $t$ a power of a prime $r\ne p$. Write $G_i=\mathrm{GU}_i(t)$ for the full isometry group over $\FF_{t^2}$, $G_0=1$ and $e=\operatorname{ord}_p(-t)$. Take the Hermitian form with matrix the permutation matrix reversing the basis. The standard automorphisms are those generated by conjugations, the automorphism induced by raising entries to the $r$th power and inverse transpose. On $G_i$ inverse transpose is the map raising each entry to the $t$th power followed by conjugation by the permutation matrix reversing the basis. Thus on groups of different degrees one can use the same field automorphism followed by an inner automorphism chosen separately in each group. Any power of $\Frob$ is allowed on the coefficients.

Each unipotent block is invariant under the resulting pairs of automorphisms. Indeed the ordinary unipotent characters are rational linear combinations of the Deligne--Lusztig inductions of the trivial character of a torus by the formula for type $\mathsf{A}$ \cite[(4.2)]{DVV}. In applying this formula in characteristic $0$, one can use any prime not dividing $t(t^2-1)$. The inductions are Galois invariant by \cite[Lemma~3.1]{JaSV}. The field automorphisms commute with the defining Frobenius and fix the Weyl group, so preserve each rational conjugacy class of maximal tori and its induction of $1$. Each block in question contains a unipotent character. Lift the action of $\Frob$ on a finite splitting field to the Frobenius automorphism of the corresponding unramified extension of $\mathbb{Q}_p$ and extend it to a splitting field of characteristic $0$. The assertion for the block idempotents follows by reduction.

\subsection{The complexes for simple reflections}

\begin{lem}\label{lem:gureflect}
Let $B$ and $B'$ be unipotent blocks of $G_i$ and $G_j$, respectively. Suppose that $e>2$ and that their weights are conjugate under the Weyl group for the action in \cite[Sections~4.5--4.6]{DVV}. If $e$ is even, suppose that the blocks have the same $2$-core. Then there is a splendid Rickard complex between the blocks invariant under each field automorphism acting on both groups, under inner automorphisms acting separately and under $\Frob$ on coefficients.
\end{lem}
\begin{proof}
Here $p\nmid t(t^2-1)$. Use \cite[Definitions~1.3 and 1.5, Proposition~4.20, Theorem~4.25, Proposition~4.28 and Corollary~4.30]{DVV}. For odd $e$ take the category of unipotent blocks, and for
even $e$ its summand for the given $2$-core. In this category
each nonzero weight space is a single block. For a simple reflection choose the corresponding eigenvalue
\[
                        a\in\langle -t\rangle\le\FF_p^\times .
\]
Take the summand of the induction functor for the generalised $a$-eigenspace as $E$ of \cite[Section~5.2]{ar0407205} and its right adjoint as $F$. This exchanges the two root operators of \cite{DVV} and reverses the sign of the $\mathfrak{sl}_2$-weight. The parameter of the Hecke algebra is $t^2$ in $k$, different from $1$. On the composite of two such inductions the generator $T$ preserves the intersection of the generalised $a$-eigenspaces of $1_E X$ and $X1_E$, since it commutes with the symmetric polynomials in these two endomorphisms. The relations in \cite[Section~4.2]{DVV} therefore give the required $\mathfrak{sl}_2$-categorification, including when $t^2$ has order $2$.

Explicitly, in the step from $G_i$ to $G_{i+2}$ let $u_{i+2,i}$ be the average of the unipotent radical of the parabolic of the first isotropic line together with the factor $\FF_{t^2}^{\times}$ in its Levi. Set $u_{i+4,i}=u_{i+4,i+2}u_{i+2,i}$ using the inclusions on the middle coordinates. On the bimodules inducing these functors the two operators are right multiplications by
\[
 (-t)^i u_{i+2,i}(1,i+2)u_{i+2,i},\qquad
 t^2u_{i+4,i}(1,2)(i+3,i+4)u_{i+4,i}.
\]
The averages are over groups of order prime to $p$. The field automorphisms and $\Frob$ preserve these bimodules, the two operators and the counit given by multiplication for the adjunction between induction and restriction. In particular they preserve the chosen generalised eigenspace, the adjoint operators on restriction and the images defining the divided powers in \cite[Section~5.2.2]{ar0407205}. For the $\mathfrak{sl}_2$-weight change $-\lambda$ to $\lambda$, the term in degree $-h$ is
\[
 E^{(\mathrm{sgn},\lambda+h)}F^{(1,h)}
               \qquad(h\ge0,\ \lambda+h\ge0).
\]
The differential is induced by the counit on an adjacent pair \cite[Section~6.1]{ar0407205}. Here the divided powers are
images of endomorphisms of iterated functors. They are direct
summands by~\cite[Lemma~5.13]{ar0407205} and adjunction,
even when the parameter has order $2$. Thus the complexes are invariant up to isomorphism. All terms take values in the weight space corresponding to the reflected weight, since the change of weight is $\lambda$ times the root for induction. On each block the complex is bounded, since $F^h$ vanishes on every simple module in the block for all sufficiently large $h$ and $F$ is exact.

To prove the homotopy equivalences of bimodule complexes, consider the same category with a commuting right action of either of the two block algebras $C$. Since $k$ is algebraically closed, its simple objects are external products, so the Grothendieck group is a sum of copies of the original integrable representation, and the classes of simple objects remain weight vectors. The Hecke operators and adjunctions are bimodule maps. Hence \cite[Theorem~6.4 and proof]{ar0407205} applies in this category. The bimodule $kG_{i+2}u_{i+2,i}$ is a permutation module on a set on which $G_{i+2}$ has stabilisers of order prime to $p$ and $G_i$ acts freely. Thus the bimodules obtained from the induction bimodules and their duals by tensor products over intermediate groups and taking direct summands are $p$-permutation bimodules projective on both sides. Their vertices are twisted diagonal subgroups. For the complex $Y$ from $B$ to $B'$ associated with the reflection, symmetry gives $Y^\vee$ as right adjoint. The adjunction restricts to the two weight spaces since the change of weight for $Y^\vee$ is the negative of that for $Y$. Evaluating the unit for $C=B$ and the counit for $C=B'$ on the bimodules $B$ and $B'$, respectively, gives the homotopy isomorphisms
\[
           B\longrightarrow Y^\vee\otimes_{B'}Y,\qquad
           Y\otimes_B Y^\vee\longrightarrow B'.
\]
Composition along an expression in simple reflections proves the assertion. For inner automorphisms the bimodule isomorphisms are given by multiplication.
\end{proof}

\subsection{A choice of \texorpdfstring{$e$}{e}-core}

\begin{prop}\label{prop:gueven}
Let $B$ be a unipotent block of $G_m$ with abelian defect group $D$. Suppose that $e=2d$ is even. Then there is a normalised splendid Rickard complex for $B$ and its Brauer correspondent invariant under all pairs consisting of a standard automorphism and a power of $\Frob$ which preserve $B$ and $D$.
\end{prop}
\begin{proof}
Write $w$ for the $e$-weight. If $w=0$ take the identity. Otherwise $0<w<p$ by the proof of~\cite[(5D)]{FS82} and by~\cite[(5E)]{FS82}. Indeed the defect group is Sylow on the summand of dimension $ew$ with empty core, and for $w\ge p$ that group contains a nonabelian $p$-subgroup from the Sylow $p$-subgroups of $p$ tori and a $p$-cycle permuting them.

Choose the core as in the proof of Proposition~\ref{ta:factors}. Thus the new $e$-core $\rho$ has the same $2$-core, its first $w$ rows on the abacus are full, and runner $i+2$ has at least $w-1$ more beads than runner $i$ for $0\le i\le 2d-3$. Write $s=|\rho|$, $K=G_{s+2dw}$, and let $B'$ have core $\rho$ and weight $w$. If $d=1$ there are no inequalities between the numbers of beads and $B'=B$. Otherwise, by \cite[Proposition~4.33, Proposition~4.29 in the journal version]{DVV} and Lemma~\ref{lem:gureflect} there is a splendid Rickard complex between $B$ and $B'$. For each standard automorphism of $G_m$ use the same
field automorphism on $K$ and then conjugate the image of the
chosen defect group of $B'$ back to that group. By Lemma~\ref{lem:jatop} it suffices to prove the assertion for $B'$.

In $K$ consider the subgroups
\[
 A=\mathrm{GL}_d(t^2),\qquad L=A^w\times G_s,\qquad
 J=\big((A\rtimes C_2)\wr\mathfrak{S}_w\big)\times G_s.
\]
Use $w$ pairs of totally isotropic subspaces of dimension $d$ spanned by coordinate vectors. The Hermitian form pairs the spaces in each pair nondegenerately, and distinct pairs are orthogonal. The orthogonal complement of their sum has dimension $s$. In bases of coordinate vectors dual under the form, $a\in A$ acts on a pair by $a$ and the inverse transpose of the matrix obtained from $a$ by raising each entry to the $t$th power. The involution interchanges the two bases. Each field automorphism preserves $L$ and $J$. Let $P$ be a Sylow $p$-subgroup of $A$. Since $d=\operatorname{ord}_p(t^2)$, the order formula shows that the torus $\FF_{t^{2d}}^\times$ contains such a $P$, which is cyclic. Write $D'=P^w$ in these coordinates.

Use Livesey~\cite[Section~9, case 1, Theorem~9.1.1, Lemma~9.1.2 and the paragraph following that lemma]{ar12102225}. The field size denoted by $q$ there is $t^2$. The unitary case allows either parity for $t$ and the hypotheses on the numbers of beads hold also for $d=1$. The group $D'$ is a defect group of $B'$. Let $f$ be the product of the principal block idempotents on the $w$ factors $A$ and the idempotent of the defect zero block corresponding to $\rho$ on $G_s$. Then $f$ is a block idempotent also in $J$ and the Green correspondent of $B'$ as a bimodule on restriction to $K\times J$ gives a Morita equivalence with $kJf$.

Here the Green correspondent is characterised by vertex $\DD D'$. Indeed $\Norm_K(D')\le J$ as in \cite[Section~9]{ar12102225}. Over $\FF_{t^2}$ the group $P$ acts irreducibly on the
first space, since an eigenvalue of order $p$ has degree $d$.
The weights on the first space form an orbit under raising to the power $t^2$.
Those on the second space are their $(-t)$-powers. The two irreducible constituents on a pair
are distinct since $-t\notin\langle t^2\rangle$ modulo $p$. Their common kernel distinguishes the pair from all others, and the fixed space is precisely the space of dimension $s$. Hence a normalising isometry can only permute pairs and interchange the two spaces in each pair, with the action on the second determined by that on the first. This proves the containment and thus $\Norm_{K\times K}(\DD D')\le K\times J$. The Green correspondent over $\OO$ in the proof of~\cite[Theorem~9.1.1]{ar12102225} reduces to this summand over $k$. On a permutation lattice reduction is surjective on endomorphisms, since their matrices are constant on each orbit of pairs of basis vectors. Multiplying on both sides by an idempotent gives surjectivity for each direct summand. Thus the endomorphism ring remains local upon reduction modulo the maximal ideal of $\OO$. It also preserves the vertex by the description of the Brauer construction on a permutation basis. The two bimodule isomorphisms for the Morita equivalence reduce as well. In particular this is a splendid Morita equivalence.

For each field automorphism conjugate its image of $P$ back to $P$ in every copy of $A$. This preserves $L,J,D'$ and $f$. By uniqueness the Green correspondent is invariant under the resulting automorphism and under $\Frob$. Any standard automorphism of $K$ stabilising $D'$ with the same field automorphism differs from this one by an inner automorphism of $K$. It is therefore possible to use the same automorphism of $J$ in both cases.

On $L$ take the external tensor product of copies of the normalised complex for the principal block of $A$ from Section~\ref{sec:cyclic} and the regular bimodule of the block of $G_s$. It is normalised and invariant under these automorphisms, $\Frob$ and $\Norm_J(D')$. Indeed the maps on the cyclic factors are group isomorphisms preserving the principal block and the chosen Sylow subgroup, and the factors of the tensor product are permuted with the usual signs for complexes. Since $|J:L|=2^w w!$ is prime to $p$, Lemma~\ref{lem:jaup} gives the required invariant normalised complex for $kJf$. Applying Lemma~\ref{lem:jatop} to the Morita equivalence induced by the Green correspondent proves the assertion for $B'$ and completes the proof.
\end{proof}

\section{Unitary groups when \texorpdfstring{$p\mid q+1$}{p divides q+1}}\label{sec:guone}

Let $q$ be a prime power and $p$ an odd prime dividing $q+1$.
Take the identity matrix for the Hermitian form. Here allow
conjugations by elements of the full unitary group, field automorphisms and inverse
transpose as standard automorphisms of both unitary groups.

\begin{prop}\label{prop:unitaryone}
Let $m$ be a positive integer. If $m<p$, then the principal block of $\mathrm{GU}_m(q)$ or
$\mathrm{SU}_m(q)$ admits a normalised splendid Rickard complex
with its Brauer correspondent invariant under all standard
automorphisms preserving the Sylow subgroup and under $\Frob$.
Conversely, if a unipotent block of $\mathrm{GU}_m(q)$ has abelian defect groups, then it is the principal block and $m<p$.
\end{prop}
\begin{proof}
The full group has a single unipotent block, the principal one,
by \cite[(5D), (5E) and (6A)]{FS82}. For $m\ge p$ the matrix
of a $p$-cycle normalises the Sylow $p$-subgroup of the diagonal torus and acts nontrivially on it. For $m=1$
use the identity complex.

Suppose $2\le m<p$. Take the diagonal torus $\mathbf{T}$ in the
indicated algebraic group and write $P=(\mathbf{T}^F)_p$. This is
Sylow since $1+(-q)+\cdots+(-q)^{j-1}\equiv j\bmod p$ for
$1\le j\le m$, removing one factor $q+1$ on both sides for the
special group. The coordinate characters on $P$ are distinct,
as is seen by taking $u,u^{-1}$ in any two positions for $u$ of
order $p$. Thus $\Cent_{\mathbf{G}}(P)=\mathbf{T}$. Frobenius acts by
$-q$ on its cocharacters. The centraliser in $\mathbf{G}$ of a subgroup
of $P$ is a product of general linear groups on the weight spaces,
with the product of the determinants equal to $1$ in the special case. It is
connected, since the kernel of the product of the determinants
is an extension of a torus by a product of special linear groups.
The standard automorphisms come from isogenies commuting with $F$,
since inverse transpose on the rational group is the $q$th power
on entries. Corollary~\ref{cor:dlopposition} applies.
\end{proof}

\subsection{Determinants and permutations of factors}
Permutations of isomorphic factors in the following proposition may
have order divisible by $p$. Distinguish them from the permutation
matrices in a defect group.

\begin{prop}\label{prop:uoppproduct}
Let $p$ be odd and $M=\prod_i K_i$, where each $K_i$ is either
$\mathrm{GL}_{m_i}(t_i)$ with $p\mid t_i-1$ or
$\mathrm{GU}_{m_i}(t_i)$ with $p\mid t_i+1$. Write $K_i^1$ for its
subgroup of determinant $1$. Suppose
\[
          J=\prod_i K_i^1\ \le L\le M,\qquad Z\le \Zent(L).
\]
Suppose that $L/Z$ has abelian Sylow $p$-subgroups.
Then its principal block has a normalised splendid Rickard complex invariant under all
products of standard automorphisms of the factors, permutations of
isomorphic factors and powers of $\Frob$ preserving $L,Z$ and
the chosen Sylow subgroup in the quotient.
Here a permutation exchanges copies of the same matrix group
by the chosen coordinates.
\end{prop}
\begin{proof}
It suffices to suppose that $Z$ is a $p$-group. Indeed one can take
fixed points of the remaining central $p'$-subgroup, since the
quotient map induces isomorphisms on Sylow subgroups and maps
their normalisers onto the normalisers of their images.
Taking these fixed points preserves $p$-permutation bimodules, the diagonal
vertices and the normalisation in \eqref{eq:normal}.

Every element of $\Zent(L)$ acts by scalars on the factors. Indeed in each
factor of degree at least $2$ the diagonal matrices of determinant $1$
and $p$-power order separate the coordinates. The monomial
matrices of determinant $1$ permute them transitively. If $m_i\ge p$, take a
$p$-cycle on the first $p$
coordinates and $\operatorname{diag}(u,u^{-1},1,\ldots,1)$,
where $u$ generates the Sylow $p$-subgroup of the image of $\det$ on $K_i$.
Both elements lie in $J$ and belong to a common
$p$-subgroup. Their commutator, supported on this factor, has
entries $u,u^{-2},u$ up to order and inversion and ones elsewhere.
It lies in $Z$. Hence necessarily
\[
                p=m_i=3,\qquad |u|=3,\qquad
                C_i=\Zent(K_i^1)\le Z .
\]
Here $C_i$ denotes the scalar group of order $3$ supported on
this factor. Moreover the image of $L$ under the $i$th determinant has order prime to $p$.
Otherwise one can take a $p$-element in the image of $L$ under all the determinants with
nontrivial $i$th entry and lift each entry onto the first coordinate
of its factor. This gives a diagonal $p$-element of $L$ since
$J\le L$. Its commutator with the same cycle is nonscalar, yet
the two again lie in a common $p$-subgroup.

Let $C=\prod_{m_i\ge p}C_i$ and
\[
Z_0=L\cap\prod_{m_i<p}\Osub_p(\Zent(K_i)),\qquad
 L_0=\{g\in L\mid\det(g_i)\text{ has }p'\text{-order for all }i\}.
\]
Then $L=Z_0\times L_0$ and $Z=(Z\cap Z_0)\times C$.
Indeed for $m_i<p$ raising scalar $p$-elements to the $m_i$th
power is bijective. Taking the $m_i$th roots of the $p$-parts
of the component determinants gives an element of $L$ since
the tuple of determinants belongs to the image of $L$.
The remaining central $p$-elements lie in $C$. All the
automorphisms in the statement preserve these decompositions.

The subgroup $J/C$ is normal of $p'$-index in $L_0/C$. For its
factors with $m_i<p$ use Propositions~\ref{prop:jafactor}
and~\ref{prop:unitaryone}. The remaining factors $K_i^1/C_i$
have Sylow subgroups of order $9$. Indeed the three factors of the
order polynomial of $K_i$ have $3$-valuations $1,1,2$, and the
determinant and the centre each remove one power of $3$.
Write $t=t_i$. In the split case $t\equiv4,7\pmod9$, so use
\cite[Theorem~1.2]{Ku00} and Lemma~\ref{lem:psl34}. See also
\cite[Section~5.1.4]{ar10101378}. In the unitary case
$t\equiv2,5\pmod9$. Its principal block is Puig equivalent
to that of $\mathrm{PSU}_3(2)=C_3^2\rtimes Q_8$
by \cite[Theorem~0.2 and Proposition~8.1(iii)]{KK01},
using the identity when $t=2$. In fact the Morita bimodule in
\cite[Proposition~8.1(iii)]{KK01} with the principal block
of the Sylow normaliser is a summand of the block algebra
on restriction of one action to the normaliser. It is therefore
a $p$-permutation bimodule with diagonal vertices up to conjugacy.
Applying Lemma~\ref{lem:inertial} and Theorem~\ref{th:criterion}
gives a normalised complex invariant under the full stabiliser,
since an automorphism takes the additive closure of the regular module
at each subpair to that at its image.
Choose a complex for one factor in each orbit and take its images
under the automorphisms in the statement for the other factors. The
stabilisers preserve their isomorphism classes, so the external
tensor product is invariant, using the usual signs when permuting factors.
This includes conjugations by the normaliser in $L_0/C$.
Lemma~\ref{lem:jaup} applies to the principal block there.
Tensor with the identity on $Z_0/(Z\cap Z_0)$ and normalise.
The extension uses only that the index of $J/C$ in $L_0/C$ is prime to $p$.
\end{proof}

\section{Jordan decomposition for unitary groups}\label{sec:ujordan}

Let $k=\kk$, let $p$ be odd and let $q$ be a power of $r\ne p$. Write
\[
 S=\mathrm{SU}_n(q),\quad Z_p=\Osub_p(\Zent(S)),\quad
 Z_p\le Z\le \Zent(S),\quad G=S/Z .
\]
Assume $n\ge3$ and $S/\Zent(S)$ nonabelian simple. Fix a block $b$ of $G$ with abelian defect group $P$, and write $\hat b$ for the dominating block of $S$. For a full linear or unitary group, the standard automorphisms are conjugations by the full group, field automorphisms and inverse transpose, using a form with identity matrix in the unitary case. On the special and projective groups include all the automorphisms induced by these. Any power of $\Frob$ on coefficients is allowed. Invariance always concerns the isomorphism class of the complex for the block and its Brauer correspondent under the pairs of automorphisms preserving the block and chosen defect group.

\subsection{The cycles on eigenvalues}
Write $F$ for the defining Frobenius and $\nu=-q$. Let $s$ be a rational semisimple $p'$-element of the dual group corresponding to the modular series of $\hat b$. By Lang's theorem for the scalar torus $s$ lifts to a rational element of the group dual to the full unitary group and take its $p'$-part. The cycles of its eigenvalues under the $\nu$-power map have lengths $d_i$ and multiplicities $m_i$, so $n=\sum_i d_i m_i$. As in Section~\ref{sec:jasplit}, use the Levi subgroup $\mathbf{L}$ dual to the connected centraliser of $s$. Set
\[
 \begin{split}
 t_i&=q^{d_i},\qquad
 K_i=\begin{cases}
 \mathrm{GU}_{m_i}(t_i)&d_i\text{ odd},\\
 \mathrm{GL}_{m_i}(t_i)&d_i\text{ even},
 \end{cases}\\
 M&=\prod_i K_i,\qquad
 L=\mathbf{L}^F=\ker(\det:M\longrightarrow\mu_{q+1}),\\
 a&=\operatorname{ord}_p(-q),\qquad
 a_i=\operatorname{ord}_p(\nu^{d_i})=a/\gcd(a,d_i).
 \end{split}
\]
Here $\mu_j$ denotes the group of $j$th roots of unity in $\overline{\FF}_r^\times$. On the summands over $\overline{\FF}_r$ the defining Frobenius permutes the labels by a permutation $f$ with these cycle lengths and acts by raising entries to the $q$th power and taking the contragredient. Thus the determinants $z_j$ on the summands satisfy $z_{f(j)}=z_j^\nu$. In particular the contribution of a cycle of length $d$ to $\det$ is
\[
     z_j\longmapsto z_j^{1+\nu+\cdots+\nu^{d-1}},
     \qquad z_j\in\mu_{|\nu^d-1|}.
\]
It maps onto $\mu_{q+1}$, including for even $d$ when the exponent is negative. These descriptions result from iterating $F$ starting at one summand of a cycle, as in Sections~\ref{gr:10.7}--\ref{gr:10.9}.

\begin{lem}\label{lem:ujlabel}
Let $(\alpha,\Frob^\ell)\in\mathcal{A}(G,b,P)$. Then $\alpha$ lifts to $S$ and, after composition with an inner automorphism, preserves $\mathbf{L}$. The resulting pair fixes $e_s^L$ and the character $\theta$ of $L$ associated with the central element $s$ of $\mathbf{L}^*$. The automorphism of $L$ extends to a product of standard automorphisms of the $K_i$ and a permutation of isomorphic factors of $M$.
\end{lem}
\begin{proof}
The lift to $S$ exists by Steinberg~\cite[3.2]{Stein60} and perfectness, as in the proof of Proposition~\ref{ta:special}. On the full unitary group in these coordinates the inverse transpose agrees with the $q$th power on entries. Both descriptions are useful because the factor for a cycle of even length is split.

The proof of Lemma~\ref{lem:jalabel} gives
$\Frob^\ell(e_s^K)=e_{s^{p^\ell}}^K$ for $K=S,L$, taking a negative power of $p$ modulo
the order of $s$ if $\ell<0$. Indeed \cite[Lemmas~3.1--3.2]{JaSV} applies to both groups with connected centre for this $F$. On each regular embedding the first identity of \cite[Lemma~7.4]{ar151104714} sums the idempotents for rational conjugacy classes of lifts, and raising $p'$-elements to the $p^\ell$th power gives a bijection onto the classes lifting $s^{p^\ell}$. Thus distinct rational series are still disjoint. The lift of $\alpha$ acts by the inverse of the dual isogeny by \cite[Lemma~2.23 and the formula following it]{ar201004468}. Since the pair fixes $\hat b$, the resulting element in the projective group is rationally conjugate to $s$. The connected centraliser is unchanged by raising $s$ to powers prime to its order.

Conjugate the image of $\mathbf{L}$ back to $\mathbf{L}$, pairing cycles of equal length and multiplicity. The conjugating element in the projective group lifts to a rational element, so the two tuples of eigenvalues agree up to a common scalar in $\mu_{q+1}$ and a permutation $\pi$ commuting with $f$. Such a permutation of summands has a rational representative in the special group by Lang's theorem for the connected Levi. The remaining changes of basis in the factors of $M$ are inner by Lang's theorem for their scalar tori. A change of origin of a cycle acts by a power of the product of a field automorphism and inverse transpose, hence by a standard automorphism.

More explicitly, let $\kappa=(-1)^\delta r^h$, where $\delta$ is the exponent of inverse transpose and $r^h$ the exponent of the power map on entries. The determinants $z_j$ and the parameters $\tau_j$ of the dual element transform by
\[
           z'_{\pi j}=z_j^\kappa,\qquad
           \tau'_{\pi j}=\tau_j^{\,p^\ell\kappa^{-1}} .
\]
Take $\kappa^{-1}$ modulo the orders of the roots of unity in question. To check the sign, the two maps of lattices of Lemma~\ref{lem:jalabel} are now $F_Y=\nu f$ and $F_X=\nu f^{-1}$. For a cycle of length $d$ set $D=|\nu^d-1|$, write $\tau_j$ and $z_j$ additively as $(a_0)_j=A/D$ and
$x_j=B/D$. Since $\tau_{f(j)}^\nu=\tau_j$, one can take $(a_0)_{f^u(j)}=\nu^{d-u}(a_0)_j$ for $0<u<d$. On this cycle $(F_X-1)a_0$ vanishes away from $j$
and has entry $(\nu^d-1)A/D$ at $j$. The pairing
$\langle(F_X-1)a_0,x\rangle$ is $AB/(\nu^d-1)$ modulo $\Z$. The two exponents in the transformation thus multiply to
$p^\ell$, as required for the action on the character values.
In particular $(\pi,\kappa)=(f,\nu)$ acts trivially on both tuples when the coefficients are fixed. The common scalar in $\mu_{q+1}$ has $p'$-order and its character is pulled back through $\det$, so disappears on $L$. This proves the assertion for $\theta$.
\end{proof}

\begin{prop}\label{prop:ujtransfer}
Let $G,b,P,L$ be as above. Then the conclusions of Proposition~\ref{prop:jatransfer} and Corollary~\ref{cor:jalower} hold for these unitary groups and the pairs of Lemma~\ref{lem:ujlabel}. In particular there is a block $e$ of $L$ in $e_s^L$ with defect group $\widehat P$ projecting to $P$. For $e_0=\theta^{-1}e$, the twist by $\theta^{-1}$, it suffices to construct a normalised splendid Rickard complex for the image of $e_0$ in $L/Z_p$ and its Brauer correspondent, invariant under the pairs in Lemma~\ref{lem:ujlabel} stabilising $e,\widehat P$ after conjugation and under the normaliser of $\widehat P$ in $\Norm_S(\mathbf{L},e_s^L)_e$.
\end{prop}
\begin{proof}
Write $N^+=\Norm_S(\mathbf{L},e_s^L)$. By~\cite[(7.1)]{ar151104714} the quotient $N^+/L$ embeds by commutators into the scalar group, and its image consists of ratios of eigenvalues of $p'$-order. Thus $N^+/L$ is cyclic of order prime to $p$. By \cite[Theorem~7.5]{ar151104714} and \cite[Assumption~2.25 and Theorem~2.26]{ar201004468} the cohomology of the Deligne--Lusztig variety in its dimension extends to a bimodule inducing a Morita equivalence. Let $e$ be a block of $L$ covered by the block of $N^+$ corresponding to $\hat b$. Multiplication by $\hat b$ on the left and $e$ on the right gives a Morita bimodule $Y$ for $S$ and $N=(N^+)_e$, as in Proposition~\ref{prop:jatransfer}. Let $U$ be the summand for $\hat b,e$ of the reduced complex of this variety with the actions of $S$ and $L$.

Compute the degree of the cohomology after the Brauer construction. Let $\mathbf{U}$ be the unipotent radical of the parabolic subgroup for which the cycles occur consecutively, each in cyclic order. For $Q\le L$ a $p$-subgroup, write $w_{ij}=\dim_{\overline{\FF}_r}\Hom_Q(V_j,V_i)$ for the summands $V_i,V_j$ over $\overline{\FF}_r$. Then $w_{ij}=w_{ji}$ by semisimplicity and $w_{f(i)f(j)}=w_{ij}$ since both spaces are transformed by the same field automorphism followed by duality. By \cite[proof of Theorem~7.6, Step 1]{ar151104714}, the only possible degree of nonzero cohomology at $\DD Q$ is
\[
 \begin{split}
 d_Q&=\dim \Cent_{\mathbf{U}}(Q)-
          \dim\bigl(\Cent_{\mathbf{U}}(Q)\cap F(\Cent_{\mathbf{U}}(Q))\bigr)\\
    &=\sum_{i<j}w_{ij}-\sum_{\substack{u<v\\ f(u)>f(v)}}w_{uv}.
 \end{split}
\]
Indeed $F$ takes $\mathbf{U}$ to the opposite unipotent radical followed by the permutation $f$ of the summands. The positions in the intersection $\mathbf{U}\cap F(\mathbf{U})$ are $i<j$ with $f^{-1}(i)>f^{-1}(j)$, and the matrix entry at $(i,j)$ must be a $Q$-homomorphism from $V_j$ to $V_i$ to centralise $Q$. In the second sum each cycle of length $d$ contributes $\sum_{v=1}^{d-1}w_{j,f^v(j)}$ for any origin $j$, with no cross terms. The first sum is independent of the ordering. This verifies invariance of the degrees under the pairs of Lemma~\ref{lem:ujlabel} and under $N$, including for nonabelian $Q$. See also Lemma~\ref{ja:angle}.

By \cite[Corollary~3.8]{ar151104714} the vertices lie in conjugates of diagonal subgroups. Thus the formula for $d_Q$, the tensor product argument following Lemma~\ref{ja:angle} and the tensor--Hom adjunction show that taking homology induces an isomorphism on the spaces of morphisms between right translates of $U$. Indeed, in a summand of the Brauer construction on
$U_1\otimes_{kL}U_2^\vee$ for two right translates,
both degrees before duality are $d_Q$ for the image $Q$ of
the same embedding into $L$, by the argument of
Lemma~\ref{ja:degrees}. This part of the argument does not require
a Rickard equivalence for $U$. By reciprocity the isomorphism holds on endomorphisms of the induction to $S\times N$.
The idempotent for $Y$ splits there, giving a complex $X$.
On restriction to $S\times L$, $X$ is a summand of the sum
of the right translates of $U$, with homology isomorphic to
that of $U$. The isomorphism on morphism spaces just proved
extends to summands. Thus the homology isomorphism and its
inverse lift, giving a homotopy equivalence with $U$. The two homotopy equivalences for the tensor products follow as in Proposition~\ref{prop:jatransfer}, first by the degree comparison for $X$ with itself, then by splitting off the unit on the other side and cancelling by Krull--Schmidt. This gives common defect groups $\widehat P$ for $\hat b,e$ and the block of $N$, chosen over $P$.

Constant coefficients give a form of the cohomology over the prime field before projection to blocks. For the action of group automorphisms and the change of parabolic use \cite[Lemma~2.23 and Theorem~2.27]{ar201004468}. Thus by Lemma~\ref{lem:ujlabel} the summand for $\hat b$ is invariant up to isomorphism as a bimodule for $S$ and $L$. The blocks of $L$ occurring in it form the orbit of $e$, so one may compose with conjugation by an element of $N^+$ to fix $e$. Inducing the restriction of $Y$ gives the sum of the twists of its right action by the characters of $N/L$. The image of $Y$ under the pair of automorphisms is an indecomposable summand, hence isomorphic to one of these twists. By the calculation of $d_Q$ and Lemma~\ref{ja:degrees}
the corresponding isomorphism holds for $X$ in the homotopy
category. Here all $p$-subgroups of $N$ lie in $L$ and the twist
is trivial on $L$. After a final conjugation in $N$ the automorphism fixes $\widehat P$, so the product of the conjugating elements projects into $\Norm_G(P)$.

The argument of Proposition~\ref{prop:jatransfer} with the Brauer construction at $\DD Z_p$ followed by $Z_p$-coinvariants uses only centrality and the condition on vertices. The $p'$-part of $Z$ acts trivially in both blocks of $X$ since its two actions on $Y$ agree. As in Corollary~\ref{cor:jalower} twist back by $\theta$ before taking the quotient by this $p'$-group. Apply Lemma~\ref{lem:jaup} to $L/Z\lhd N/Z$ and Lemma~\ref{lem:jatop} to the resulting complex. The character of $N/L$ cancels.
\end{proof}

\subsection{Blocks of the full, special and projective unitary groups}

\begin{lem}\label{lem:ujfactors}
Let $K=\mathrm{GU}_m(t)$ and $K'=\mathrm{SU}_m(t)$, with $t$ a power of $r$. Let $B$ be a unipotent block of $K$ with abelian defect. Suppose $p\nmid t+1$, or $p\mid t+1$ and $m<p$. Then $B$ covers a unique block of $K'$ with trivial central character on $\Zent(K')$, giving a block of $\mathrm{PSU}_m(t)$. Existence of a normalised splendid Rickard complex invariant under standard automorphisms and $\Frob$ is equivalent for these three blocks.
\end{lem}
\begin{proof}
Let $C=\Osub_p(\Zent(K))$, and let $H$ consist of the elements of $K$ with determinant of $p'$-order. If $p\nmid t+1$ then $C=1$ and $H=K$. Otherwise the $m$th power is bijective on $C$, so $K=C\times H$, and $B$ is principal by \cite[(5D), (5E) and (6A)]{FS82}. These decompositions are preserved by all these automorphisms. In both cases $K'\lhd H$ has $p'$-index. Write $B_H$ for the block on $H$.

To go from $H$ to $K$ use the identity complex of $C$ as a tensor factor. Conversely, take the Brauer construction of a normalised complex for $K$ at $\DD C$. The two blocks remain unchanged since $C$ is central in both groups. In the tensor product formula for the Brauer construction at $\DD C$ only the inclusion of $C$ can occur as the intermediate map, since the vertices are contained in conjugates of the diagonal and $C$ is central. Thus there is still a splendid Rickard equivalence of these blocks, now with equal actions of $C$ on the terms. As in the proof of Proposition~\ref{prop:jatransfer}, coinvariants by $C$ preserve the homotopy equivalences for both tensor products, duality and $p$-permutation bimodules with twisted diagonal vertices. Here a defect group is $C\times D$ for a defect group $D$ of $B_H$ and its normaliser is $C\times \Norm_H(D)$. This gives the required complex on $H$ after normalisation.

The twists of $B_H$ by the characters of $H/K'$ are pairwise
orthogonal. Indeed these characters extend trivially across $C$,
and the calculation on determinant fibres in the proof of
Lemma~\ref{ja:blocks} with $\epsilon=-1$ shows that the twists of $B$
lie in series for distinct scalars.

The sum of this orbit is a block $B'$ of $K'$. Indeed projection to
$B_H$ induces an isomorphism from the fixed algebra of the product of the blocks in this orbit
to $kHB_H$, while the fixed algebra in $kH$ under the character
twists is $kK'$. Thus the sum is primitive, and $B'$ is the only
block covered. The common defect group $D$ lies in $K'$, and
$H=K'\Norm_H(D)$ by conjugacy of defect groups. As in the case
$p\nmid q-1$ in the proof of Theorem~\ref{th:jasplit}, the same
argument applies to the normalisers, since the Brauer images of
the blocks in the orbit remain nonzero and orthogonal. Thus projection
gives isomorphisms $kK'B'\to kHB_H$ and
$k\Norm_{K'}(D)\br_D(B')\to k\Norm_H(D)\br_D(B_H)$.
They are equivariant since the unipotent block is fixed by all standard automorphisms and $\Frob$ as in Section~\ref{sec:gueven}. Restriction along these maps preserves the homotopies of bimodule complexes.
It is restriction of the group actions on each $p$-permutation bimodule
and thus gives a splendid Rickard complex for $K'$.
Normalise by Lemma~\ref{lem:top}. In the reverse direction apply Lemma~\ref{lem:jaup} since conjugations by $\Norm_H(D)$ are among the automorphisms considered on $K'$.

Finally $\Zent(K')$ has order prime to $p$ in both cases. Its character is trivial on $B'$ by restriction of an ordinary unipotent constituent, since the centre acts trivially in every Deligne--Lusztig induction of $1$ from a torus. The quotient map induces isomorphisms of the block algebras both for $K'$ and for $\Norm_{K'}(D)$. Indeed the inverse image of a $p$-subgroup in the quotient has a unique Sylow $p$-subgroup and the averaging idempotent projects onto the summand where $\Zent(K')$ acts trivially. Inflation and taking $\Zent(K')$-fixed points preserve $p$-permutation modules and commute with the automorphisms in question.
\end{proof}

\subsection{Reduction to unipotent blocks}
For the block $e_0$ of Proposition~\ref{prop:ujtransfer} choose a unipotent covering block $B=\bigotimes_i B_i$ of $M$. Such a choice exists by \cite[Lemma~7.4]{ar151104714} and the determinant calculation of Lemma~\ref{ja:blocks}. Indeed the lifts of the identity element are common scalars, and by the calculation on determinant fibres in $M$ and the determinant formula their series are twists of the unipotent series by characters pulled back along $\det$. When $p\nmid q+1$ the unipotent block of $M$ covering $e_0$ is unique by the orbit argument of Lemma~\ref{lem:ujfactors} applied to $M/L$. When $p\mid q+1$ all $a_i=1$ and all $B_i$ are principal. Write $w_i$ for the weight of $B_i$ when $a_i>1$.

\begin{thm}\label{th:ujordan}
For each $i$ with $d_i$ odd, $a_i>1$ odd and $2\le w_i<p$, assume
that $B_i$ has a normalised splendid Rickard complex invariant
under all pairs of standard automorphisms and powers of $\Frob$
preserving the block and its defect group.
By Lemma~\ref{lem:ujfactors} one can equivalently make this
assumption for the corresponding block of
$\mathrm{PSU}_{m_i}(t_i)$.
Then $b$ has a normalised splendid Rickard complex invariant
under $\mathcal{A}(G,b,P)$.
\end{thm}
\begin{proof}

First suppose $p\nmid q+1$, so $Z_p=1$. As in the proof of
Lemma~\ref{lem:ujfactors}, applied to $M/L$, the blocks have
common abelian defect group $\widehat P$. Multiplication by $B$
and by $\br_{\widehat P}(B)$ gives the two isomorphisms in the
case $p\nmid q-1$ of the proof of Theorem~\ref{th:jasplit}.
The pairs of Proposition~\ref{prop:ujtransfer} fix $B$ by uniqueness.
As in that proof choose a complex on one factor in each orbit,
transport it to the other factors and restrict the external tensor
product along these isomorphisms. Invariance follows from invariance
under the stabilisers of the factors, using the usual signs when
permuting complexes. Normalise by Lemma~\ref{lem:top}.

For even $d_i$ use Proposition~\ref{prop:jafactor}. For odd $d_i$
with $a_i$ even use Proposition~\ref{prop:gueven}. If $d_i$ is odd
and $a_i=1$, the block of $K_i$ is principal and abelianness
forces $m_i<p$. Apply Proposition~\ref{prop:unitaryone}. For odd
$d_i$ with $a_i>1$ odd, the proof of~\cite[(5D)]{FS82} and~\cite[(5E)]{FS82} give
$w_i<p$ as at the start of the proof of Proposition~\ref{prop:gueven}. For $w_i\le1$ use Section~\ref{sec:cyclic}.
The remaining factors are exactly those in the hypothesis.

Suppose now that $p\mid q+1$. Each $a_i=1$, and the principal
block of $M$ covers only the principal block of $L$ by conjugacy
and the trivial module. Thus $\widehat P$ is Sylow in $L$ and
$L/Z_p$ has abelian Sylow $p$-subgroups. Apply
Proposition~\ref{prop:uoppproduct} to $L$ and $Z_p$.
By Lemma~\ref{lem:ujlabel} this includes all the automorphisms in
Proposition~\ref{prop:ujtransfer}. Here $Z_p$ consists of
common scalars on the original space. A nontrivial scalar supported
on a single factor is possible only when there is just one cycle.
Consequently if some $m_i\ge p$, this is the only factor, $p=m_i=3$,
and $L/Z_p$ has Sylow $3$-subgroups of order $9$. In both cases
twist back by $\theta$ and apply Proposition~\ref{prop:ujtransfer}
to obtain the required equivalence.
\end{proof}

\begin{cor}\label{cor:ufamilies}\label{cor:unitaryopp}
The conclusion of Theorem~\ref{th:ujordan} holds without the additional
unipotent hypothesis if $a=1$, if $a$ is even, or if $n<2a$. This includes all
$p\mid q+1$, even for $p\mid n$, and all $p=3$ in nondefining
characteristic. More generally it holds without this hypothesis
whenever there is no odd cycle with $a_i>1$ odd and $2\le w_i<p$.
If $s\ne1$, all unitary groups in the hypothesis have degree
strictly smaller than $n$.
\end{cor}
\begin{proof}
If $a=1$, all $a_i=1$. If $a$ is even, $a_i$ is even on every
odd cycle. For $p=3$ the order is $1$ or $2$. The weight condition
would give
\[
 n\ge d_i m_i\ge2d_i a_i\ge2a .
\]
Finally $m_i=n$ forces a single eigenvalue and hence $s=1$.
\end{proof}

\subsection{Defining characteristic and exceptional Schur multipliers of unitary groups}\label{sec:uexceptional}

\begin{prop}\label{prop:uexceptional}
Let $p$ be odd and $G$ quasisimple with $p'$-centre and simple quotient $S=\mathrm{PSU}_n(q)$, $n\ge3$. Suppose $p\mid q$ or
\[
                 (n,q)\in\{(4,2),(4,3),(6,2)\}.
\]
Then every block $b$ of $kG$ with abelian defect group $P$ has cyclic defect. In particular the complex in \eqref{eq:strong} can be chosen invariant under $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
For $n\ge3$ these are exactly the pairs for which the simple group $\mathrm{PSU}_n(q)$ has exceptional Schur multiplier \cite[Chapter~5, Table~1]{ar12116350}. Write $U$ for the universal cover. For the multipliers use \cite{GLS98,Atlas85}. Away from these three pairs $U=\mathrm{SU}_n(q)$. For $\mathrm{PSU}_4(3)$ the multiplier is $C_3^2\times C_4$ and $U/\Osub_3(\Zent(U))=\mathrm{SU}_4(3)$. Thus in odd defining characteristic $G$ is always a quotient of the special unitary group by a central $p'$-subgroup. Inflation gives a bijection from its blocks to the blocks with trivial character on that kernel, preserving defect groups up to isomorphism. Every block of positive defect has full defect by \cite[Section~8.5]{Humphreys}.

The Sylow subgroup in this case is nonabelian. On a nondegenerate space of dimension $3$ with antidiagonal Hermitian form, write $\bar a=a^q$ for $a\in\FF_{q^2}$. The upper unitriangular group in the special unitary group contains
\[
            1+a e_{12}-\bar a e_{23}-\tfrac12 a\bar a e_{13}.
\]
The elements with parameters $1$ and $a\notin\FF_q$ do not commute. Extend them by the identity on the orthogonal complement. The central quotient is injective on this $p$-group.

For the three exceptional pairs compute the defects for all central quotients as in Section~\ref{gr:10.10}. The only odd prime whose square divides $|S|$ in these rows is $3$. At this prime let $T=U/\Osub_3(\Zent(U))$. Every $G$ under consideration is a quotient of $T$ by a central $3'$-subgroup. Thus it suffices to examine \emph{all} blocks of $T$, without choosing a central character. In the last column $(d,m)$ means that $m$ blocks have defect $d$.
\[
\begin{array}{c|c|c|c|l}
 (n,q)& |S|_{2'} & \Zent(U)&\text{table of }T&(d,m)\\ \hline
 (4,2)&3^4\cdot5 & C_2 &\texttt{2.U4(2)}&(0,1),(4,2)\\
 (4,3)&3^6\cdot5\cdot7 & C_3^2\times C_4 &\texttt{4.U4(3)}&(0,1),(6,4)\\
 (6,2)&3^6\cdot5\cdot7\cdot11 & C_2^2\times C_3 &
          \texttt{2\string^2.U6(2)}&(0,3),(1,4),(6,4)
\end{array}
\]
Compute the blocks from the ordinary tables in \cite{CTblLib,GAP}
by grouping the irreducible characters with equal central characters
modulo $3$. For each such set $\mathcal{X}$ the defect is
$\max_{\chi\in\mathcal{X}}v_3(|T|/\chi(1))$.
Every defect greater than $1$ is full. In $\mathrm{SU}_4(2)$ and $\mathrm{SU}_6(2)$ take the identity matrix for the Hermitian form. For $\omega$ of order $3$ the diagonal matrix with entries $\omega,\omega^{-1},1,\ldots,1$ and the permutation matrix of $(1\,2\,3)$ lie in the $3$-group generated by the diagonal subgroup of determinant $1$ and that cycle. Their commutator is nontrivial and supported on the first three coordinates, hence nonscalar. Thus a Sylow $3$-subgroup of $S$, and therefore of $G$, is nonabelian here as well. This leaves only cyclic defect, so the assertion follows from Section~\ref{sec:cyclic}, including invariance under $\mathcal{A}(G,b,P)$.
\end{proof}

\begin{cor}\label{cor:uall}
Let $p$ be odd and let $G$ be quasisimple with $p'$-centre
and simple quotient $\mathrm{PSU}_n(q)$. Then for every block of $G$
with abelian defect group, \eqref{eq:strong} holds in defining
characteristic and for the three exceptional quotients of
Proposition~\ref{prop:uexceptional}. In nondefining characteristic
the conclusions of Theorem~\ref{th:ujordan} and
Corollary~\ref{cor:ufamilies} extend to these quasisimple groups
under the respective hypotheses on the parameters and blocks.
\end{cor}
\begin{proof}
Use Proposition~\ref{prop:uexceptional} in the stated cases. In all remaining degrees $n\ge3$ the group is a quotient of $\mathrm{SU}_n(q)$ by a central subgroup containing the $p$-part of its centre. This is the hypothesis on the group in Theorem~\ref{th:ujordan}. Degree $2$ is covered by Theorem~\ref{th:rankone} since $\mathrm{PSU}_2(q)\iso\mathrm{PSL}_2(q)$.
\end{proof}

\section{Splendid Rickard complexes and induction functors}\label{sec:liftfunctor}

The following is a sufficient condition for a two-sided tilting complex to be isomorphic in the derived category to a splendid Rickard complex. The condition involves the composite with a single induction functor. A twisted diagonal subgroup is the graph of an isomorphism between subgroups.

\begin{lem}\label{lem:functorlift}
Let $A,A'$ be blocks, $D$ a sum of blocks and $T$ a two-sided tilting complex from $A$ to $A'$ in the derived category. Let $H$ be a $p$-permutation $(A,D)$-bimodule projective on both sides with twisted diagonal vertices. Suppose that
\begin{enumerate}
\item $A$ is a summand of $H\otimes_D H\dual$ as a bimodule,
\item $T\otimes_A H$ is represented in the derived category of bimodules by a bounded complex $C$ of $p$-permutation bimodules with twisted diagonal vertices,
\item for every nontrivial twisted diagonal subgroup $R$, the Brauer construction
\[
                  (C\dual\otimes_{A'}C)(R)
\]
has homology only in degree $0$, allowing zero homology.
\end{enumerate}
Then $T$ is represented by a splendid Rickard complex $X$ which is a summand of $W=C\otimes_D H\dual$ in the homotopy category. If $\gamma$ consists of automorphisms of the two groups and of $k$ which together preserve $A$, $A'$ and the isomorphism class of $W$ in the homotopy category, then $X\dual\otimes_{A'}\via{\gamma}{X}$ is a $p$-permutation bimodule in degree $0$ up to homotopy.
\end{lem}
\begin{proof}
For the trivial subgroup the homology assertion follows from
\[
           C\dual\otimes_{A'} C \iso H\dual\otimes_A H
                     \quad\text{in the derived category}.
\]
The inverse is the $k$-dual by symmetry. The Brauer construction vanishes at subgroups which are not twisted diagonal. By Lemma~\ref{lem:split}, the left side is homotopy equivalent to a bimodule in degree $0$. Therefore $W\dual\otimes_{A'}W$ is also concentrated in degree $0$ up to homotopy. The map
\[
 \End_{K^b(A'\otimes A^\op)}(W)
       \longrightarrow \End_{D^b(A'\otimes A^\op)}(W)
\]
is an isomorphism. Indeed by adjunction it is the comparison on maps from $A$ to $W\dual\otimes_{A'}W$, hence an isomorphism since both complexes are concentrated in degree $0$ up to homotopy. In the derived category $W$ contains $T$ by the first hypothesis. Split the corresponding idempotent in the homotopy category to obtain $X$.

The product $X\dual\otimes_{A'}X$ is a direct summand of a bimodule in degree $0$ up to homotopy and therefore homotopy equivalent to $A$ by its image in the derived category. The unit $A\to X\dual\otimes X$ is invertible by this same comparison. In the homotopy category the adjunction
\[
 \End(X\otimes X\dual)\iso\Hom(X,X\otimes X\dual\otimes X)
\]
sends a map to its tensor with $X$ precomposed with the invertible unit tensored on the left by $X$. Thus tensoring with $X$ followed by conjugation gives a ring isomorphism to $\End(X)\iso \Zent(A)$. Indeed adjunction and the first unit give $\End(X)\iso\End(A)$. The other unit from $A'$ to $X\otimes X\dual$ followed by the counit back to $A'$ is an isomorphism in the derived category and therefore an isomorphism of bimodules. Thus $A'$ is a summand and is the whole product since $\Zent(A)$ is local. This proves both homotopy equivalences. The last assertion follows since $X$ and $\via{\gamma}{X}$ are both summands of $W$.
\end{proof}

\begin{lem}\label{lem:columnproduct}
Let $U$ be the unipotent radical of a rational parabolic subgroup of $G$ with Levi subgroup $L$, and let $b,c$ be blocks of $G,L$, respectively.
Suppose $p\nmid |U|$. Let $e_U=|U|^{-1}\sum_{u\in U}u$ and let $K=bkGe_U c$ be the corresponding bimodule for Harish-Chandra induction.
Suppose that $b$ and $c$ have a common defect group $P$,
$\Cent_G(P)=\Cent_L(P)$, $\Cent_U(P)=1$ and $(P,e)$ is a maximal
Brauer pair for both blocks. Then $kGb$ is a summand of
$K\otimes_{kLc}K^\vee$ as a bimodule.
\end{lem}
\begin{proof}
Since $\Cent_U(P)=1$, counting $P$-orbits gives
$|U|\equiv1\bmod p$ and $\br_P(e_U)=1$. Thus the Brauer
constructions of $K$ and $K^\vee$ at $\DD P$ both contain
$k\Cent_G(P)e$. On this summand of the tensor product formula
the Brauer construction of the multiplication map is multiplication
in $k\Cent_G(P)e$, hence surjective onto this block.
Conjugating by $\Norm_G(P)$ gives all the maximal pairs of $b$
with subgroup $P$. Thus the map onto $(kGb)(\DD P)$ is
surjective. Its target is projective over
$\Norm_{G\times G}(\DD P)/\DD P$ since $\DD P$ is a vertex.
The map therefore splits after the Brauer construction.
Every vertex in the source has order at most $|P|$, since
it is twisted diagonal and its first projection lies in
a defect group of $b$. Thus any indecomposable summand of the source with nonzero
Brauer construction at $\DD P$ has vertex $\DD P$ up to conjugacy.
The correspondence for indecomposable $p$-permutation modules of
this vertex now gives the assertion.
\end{proof}

\section{A parabolic criterion with a central defect group}\label{sec:levicriterion}

The following result extends the argument of Theorem~\ref{th:dlsplendid} to the case with a matrix algebra on the fixed space. This is useful when the order of the group on the fixed space is divisible by $p$. In particular, the full centraliser of the defect group need not have a normal Sylow $p$-subgroup.

Let $(P,e)$ be a maximal pair of $b$, with $P$ abelian. Write
\[
 M=\Cent_G(P),\quad R=kMe,\quad I=\Norm_G(P,e),\quad
 E=I/M,\quad S=kIe,\quad A=kGb .
\]
Thus $E$ is a $p'$-group acting faithfully on $P$ and $S$ is the corner \eqref{eq:corner} of the Brauer correspondent. Assume
\[
                  R\simeq\operatorname{Mat}_m(kP)
                 \quad\text{as a $kP$-algebra}.
\]
In applications this follows directly from the product with a defect zero block. The inclusion of $kP$ is $x\mapsto xe$.

\begin{thm}\label{th:matrixdl}
Let $\Gamma\le\mathcal{A}(G,b,P)$ fix $e$. Let $C$ be a bounded complex of $p$-permutation $(A,R)$-bimodules with vertices contained in conjugates of $\DD P$. Suppose that $\Gamma$ preserves $C$ up to homotopy as a complex of bimodules and that the following conditions hold.
\begin{enumerate}
\item $C(\DD P)\hs R$ in degree $0$ as a bimodule over $R$.
\item For each $n\in I$ there is a homotopy equivalence from $C$ to the complex obtained by twisting its right action by conjugation by $n$, in the homotopy category of $(A,R)$-bimodules.
\item The complex $C\dual\otimes_A C$ restricted to $P\times P$ has homology concentrated in degree $0$ after every Brauer construction, including that at the identity. For a primitive idempotent $a$ of $R$,
\[
            \dim_k\End_{K^b(A\text{-}\proj)}(Ca)\le |P|\,|E|.
\]
\end{enumerate}
Then $b$ admits a normalised splendid Rickard equivalence with its Brauer correspondent invariant under $\Gamma$. The same conclusion holds for a subgroup of $\mathcal{A}(G,b,P)$ whose elements preserve $e$ and the isomorphism class of $C$ in the homotopy category after composition with conjugation by suitable elements of $\Norm_G(P)$.
\end{thm}
\begin{proof}
Take $C$ minimal and write $L=kP$ and $D=Ca$. The Morita equivalence given by multiplication by $a$ on the right replaces right $R$-modules by right $L$-modules without changing the left action. By Lemma~\ref{lem:split},
\[
 D\dual\otimes_A D\hs V[0]\quad\text{over }P\times P,\qquad
 V=\End_{K^b(A\text{-}\proj)}(D)
\]
with the two actions coming from composition with right multiplications as in Theorem~\ref{th:dlsplendid}. Indeed the factors obtained by multiplication by $a$ are summands on restriction to $P\times P$, as $P$ is central in $M$.

At $\DD P$ the embedding of $P$ in $G$ in the tensor product formula is unique up to conjugacy. To see this for $D$ restricted to $G\times P$, a twisted diagonal subgroup of order $|P|$ occurring as a vertex in a term of $C$ must be conjugate to $\DD P$ by $G\times M$, and $M$ acts trivially on $P$. Thus
\[
                V(\DD P)\simeq (Ra)\dual\otimes_R Ra\simeq L.
\]
For $n\in I$ let $\alpha$ be the automorphism of $P$ induced by $n$. Condition (2) and minimality give an $A$-linear isomorphism $u_\alpha$ of $D$ satisfying $u_\alpha(vx)=u_\alpha(v)\alpha(x)$ for $x\in P$. To obtain it, conjugate the image of $a$ back to $a$ by a unit of $R$. As $aRa=La$, the correction does not alter the action on the corner. The argument for \eqref{eq:dlbasis} gives
\[
                V=\bigoplus_{\alpha\in E} L u_\alpha .
\]
Indeed, for each $\alpha\in E$ the permutation module $V$ has a summand isomorphic to $k[(P\times P)/\DD_\alpha P]$, by twisting the summand detected at $\DD P$. These account for the entire dimension. Multiplication by $\sum_{x\in P}x$ proves that the sum of the socles of the copies of $L$ is direct, as in \eqref{eq:dlbasis}. The same argument shows that $\Cent_V(L)$ is local with residue $k$.

By the splitting in the homotopy category, taking $\DD P$-invariants of the endomorphism complex of $D$ gives $\Cent_V(L)$ on cohomology in degree $0$. By Morita equivalence on the right this is isomorphic to the endomorphism ring of $C$ in the homotopy category of bimodules. Hence the endomorphism ring $U$ of $C$ as a complex of bimodules is local with residue $k$, as the endomorphisms of a minimal complex homotopic to zero belong to its radical. The residue of an endomorphism can be read on $\HH^0(C(\DD P))\simeq R$ by taking its scalar on $R/\rad R$ as an $R$-bimodule.

Consider pairs $(n,u)$ with $n\in I$ and $u$ an $A$-linear isomorphism twisting the right action by $n$. Impose the further condition that $nu$ act on this last quotient by the conjugation action of $n$ on $R/\rad R$. Indeed $nu$ induces conjugation on the two actions, so the condition is achieved by rescaling. It is independent of the chosen isomorphism with $R$, since a change multiplies by a central unit and is scalar on the quotient. These pairs form an extension of $I$ by $1+\rad U$. For $x\in M$ the pairs $(x,r_{x^{-1}})$ form a normal subgroup splitting the extension over $M$. As in Theorem~\ref{th:dlsplendid}, divide by this subgroup and split over $E$, uniquely up to conjugation by the kernel. Writing the lifts as $(n,u_n)$ gives a complex $X$ with right $S$-action given by $vn=u_{n^{-1}}(v)$. Restriction to $G\times M$ recovers $C$. Since $|I:M|$ is prime to $p$, the terms are $p$-permutation bimodules with twisted diagonal vertices and are projective on both sides.

The unit $S\to X\dual\otimes_A X$ is an isomorphism on homology. After multiplying on both sides by $a$ this follows from the decomposition $V=\bigoplus_{\alpha\in E}Lu_\alpha$. Indeed in each $I/M$-component multiply a representative by a unit of $R$ so that the product centralises $a$ in $S$. Its corner is a homogeneous unit of $aSa$ and the induced map on $Ca$ gives one of the $u_\alpha$, using inverses if necessary. The remaining corners follow by the matrix units. On restriction to $P\times P$ the unit is now a homotopy equivalence since both complexes are then homotopy equivalent to
complexes concentrated in degree $0$, by Lemma~\ref{lem:split}.
It is also one over $R\otimes R^\op$. Apply $a$ on each side to a contraction of the cone over $P\times P$ by restricting and projecting. This gives a contraction over $aRa\otimes(aRa)^\op$, hence over $R\otimes R^\op$ by Morita equivalence. Average over $E\times E$ to obtain the homotopy equivalence over $S\otimes S^\op$. The other identity follows by the splitting of the counit as in Theorem~\ref{th:dlsplendid}.

The pairs in $\Gamma$ preserve the condition on $R/\rad R$, since any semilinear isomorphism on $R/\rad R$ intertwining both actions differs from the induced algebra map by a scalar. The uniqueness of the splitting therefore gives invariance of $X$. Pass from $S$ to the Brauer correspondent $B$ by tensoring with $eB$, since $e$ is a full idempotent of $B$. Normalise by Lemma~\ref{lem:top}. As in the proof of Theorem~\ref{th:dlsplendid}, conjugating on both sides by an element of $\Norm_G(P)$ does not change the resulting isomorphism class.
\end{proof}

\begin{cor}\label{cor:parabolic}
With $A,R,I,E$ as in Theorem~\ref{th:matrixdl}, let $a$ be a primitive idempotent of $R$ and let $\Gamma\le\mathcal{A}(G,b,P)$ fix $e$. Suppose that $G=\mathbf{G}^F$ for a connected reductive group with Frobenius $F$ in characteristic different from $p$, and $\mathbf{M}=\Cent_{\mathbf{G}}(P)$ is a Levi subgroup. Write $M=\mathbf{M}^F$ and let $\mathbf{U}$ be the unipotent radical of a parabolic with Levi complement $\mathbf{M}$. Let $Y$ be Rickard's complex for the compactly supported cohomology of the cover
\[
       \{g\mathbf{U}:g^{-1}F(g)\in\mathbf{U} F(\mathbf{U})\}
\]
and denote its analogue in $\mathbf{G}_Q=\Cent_{\mathbf{G}}(Q)$ by $Y_Q$, using $\mathbf{U}_Q=\mathbf{U}\cap\mathbf{G}_Q$. Suppose that the following conditions hold.
\begin{enumerate}
\item For every $Q\le P$, $\mathbf{G}_Q$ is connected. Every $G$-conjugation between subgroups of $P$ is induced by $I$.
\item The complex $Ye$ is invariant up to homotopy under the twists of its right action by conjugation by elements of $I$ and under the action of $\Gamma$ in Theorem~\ref{th:matrixdl}.
\item For all $Q\le P$, the complex $Y_Q e$ is self-orthogonal as a complex of left $k\mathbf{G}_Q^F$-modules. At $Q=1$ the following also holds
\[
        \dim_k\End_{K^b(kG\text{-}\proj)}(Ya)\le |P||E|.
\]
\end{enumerate}
Then $b$ admits a normalised splendid Rickard complex with its Brauer correspondent, invariant under $\Gamma$.
\end{cor}
\begin{proof}
Take $C=bYe$. By the fixed point argument of Theorem~\ref{th:dlsplendid}, $Y(\DD Q)\hs Y_Q$, and the graph of an injection of $Q$ into $G$ contributes only if this injection is $G$-conjugate to the inclusion. Since $Q$ is central in $M$, right multiplication by $e$ commutes with the Brauer construction. At $P$ the fixed variety is the finite set $M$, since $\mathbf{M}\cap\mathbf{U} F(\mathbf{U})=1$.
Indeed if $uv\in\mathbf{M}$ with $u\in\mathbf{U}$ and
$v\in F(\mathbf{U})$, then $v$ belongs to the parabolic
$\mathbf{M}\mathbf{U}$. Under the projection from
$\mathbf{M}\mathbf{U}$ to $\mathbf{M}$, the group
$F(\mathbf{U})\cap\mathbf{M}\mathbf{U}$ has trivial image.
For it is unipotent and normalised by $\mathbf{M}$,
so its image is a normal unipotent subgroup of the reductive
group $\mathbf{M}$. Such a subgroup is finite and hence
central by connectedness, and the centre has no nontrivial
unipotent elements. Hence $C(\DD P)\hs R$.
Each term of $Y$ is a $p$-permutation bimodule with twisted diagonal vertices. For the terms of $Ye$ these vertices project into $P$ up to $M$-conjugacy, by relative projectivity of $R$ with respect to $\DD P$. The terms in Rickard's construction are summands of permutation modules on cosets of point stabilisers. Each graph in such a stabiliser over a subgroup of $P$ has a fixed point on the variety. The fixed point calculation thus shows that the vertices are contained in conjugates of $\DD P$.

For the endomorphism complex apply the tensor product formula on $P\times P$. As in \eqref{eq:dlsplit} the second factor forces the embedding into $G$ to be the inclusion up to conjugacy. For the first factor a graph can contribute only if its isomorphism is induced by an element of $I$, so (2) gives a homotopy equivalence of the two complexes of left modules, before multiplying by $b$. The Hom complex therefore has cohomology concentrated in degree $0$ by the last assumption. Multiplication by $b$ takes a direct summand and cannot increase the dimension of the endomorphism algebra. Theorem~\ref{th:matrixdl} applies.
\end{proof}

\section{Classical groups and cuspidal unipotent characters}\label{sec:bccusp}
Let $p$ be odd, $p\nmid q$, $d=\operatorname{ord}_p(q)$,
$h=\operatorname{ord}_p(q^2)$, $\eta=1$ for $d$ odd and $\eta=-1$ otherwise. Let $0<j<p$. Take $j$ mutually orthogonal subspaces of dimension $2h$ corresponding to cycles of length $h$ and sign $\eta$ in
\[
 \mathrm{Sp}_{2n}(q),\qquad \mathrm{SO}_{2n+1}(q),\qquad
 \mathrm{SO}_{2n}^{\pm}(q),\qquad n=jh+l .
\]
Allow all $q$ for the symplectic groups and odd $q$ for the orthogonal groups. In even dimension use $+$ and $-$ for the split and nonsplit orthogonal groups respectively, writing $1$ and $-1$ for the signs in formulas. Write
\[
 T=(C_{q^h-\eta})^j,\qquad P=T_p,\qquad
 W_j=C_{2h}\wr\mathfrak{S}_j .
\]
Each factor $C_{2h}$ of the base group of $W_j$ acts as $\langle q,-1\rangle$ on the corresponding cyclic factor of $P$. For $w\in W_j$, write $\varepsilon_j(w)$ for the product of the signs of the cycles of $w$ as a signed permutation of the $jh$ coordinates. Thus $\varepsilon_j$ is trivial on permutations of summands and sends a generator of each $C_{2h}$ to $-1$. Consider pairs $(\alpha,\Frob^u)$ preserving the block and the defect group, where $\alpha$ belongs to the group generated by field automorphisms, conjugation by rational elements of the adjoint group and conjugation by rational isometries, including improper isometries. This convention excludes triality and exceptional graph isogenies.

\begin{prop}\label{prop:bcempty}
Suppose $l=0$, or in even orthogonal type $l=1$ with the special orthogonal group of the last plane of order prime to $p$. Then there is a normalised splendid Rickard equivalence between the principal block and its Brauer correspondent invariant under these pairs.
For $l=0$ in even orthogonal type the same assertion holds for the principal block of the full orthogonal group, including invariance under twisting both actions by the determinant.
\end{prop}

\begin{proof}
Apply the weight calculation and the construction of a regular
eigenvector in the proof of Lemma~\ref{bo:empty}, with $P$ in
place of $D$. They apply also to the symplectic group in even
characteristic, since $h$ is still the least positive exponent
giving either sign modulo $p$ and the nontrivial weights occur
on distinct lines paired by the form. Thus $\Cent_{\mathbf{G}}(P)$
is a maximal torus and $P$ is Sylow. Moreover for every $Q\le P$
the group $\mathbf{G}_Q$ is connected. It is the product of the
connected classical group on the trivial weight space and general
linear groups on pairs of opposite nontrivial weight spaces,
since on each pair the action on one space determines that on
the other and the combined determinant is $1$. The group
automorphisms in the statement are induced by isogenies commuting
with Frobenius and bijective on geometric points. Thus
Corollary~\ref{cor:dlregular} applies. If the group itself is
the special orthogonal group of a plane, take the identity.

For the full group at $l=0$ the centraliser of $P$ is unchanged. Hence there is just one covering block by the principal pair and the first main theorem. Lemma~\ref{lem:jaup} applies.
The determinant on the normaliser is $\varepsilon_j$ by counting
interchanges within hyperbolic pairs. As in the proof of
Lemma~\ref{bo:empty}, rational signed permutations give a
complement modulo $T_{p'}$, so the Brauer correspondent of the
principal block of the full group is $k[P\rtimes W_j]$. With the
inner correction there, the field automorphism fixes this
complement and raises elements of $P$ to the characteristic power.
\end{proof}

\subsection{The negative cycles with a cuspidal factor}
Apply Sections~\ref{gr:11.10} and~\ref{gr:16.4}. Suppose
$d=2h>2$ and take $G,l,H,t$ from the table in
Lemma~\ref{bc:cuspidal}, allowing also even $q$ for the
symplectic group. Thus $H$ is the group of rational points of
the connected classical group on the fixed space. Let $M=T\times H$.
The cuspidal unipotent block of $H$ has defect $0$ by the symbol
calculation in that lemma. Indeed the largest entry is less than
$h$ also for even $q$, so there is no removable $h$-cohook.
Let $e$ be the product of this block and the principal block
of $T$, and let $a$ be a primitive idempotent of $kMe$.
Field automorphisms, improper isometries where applicable
and $\Frob$ preserve $e$, since they preserve the unipotent
series and Harish-Chandra cuspidality and the character is unique.

Let $\omega$ be the finite part of Frobenius on the cocharacter space. Take a $\zeta$-eigenvector supported on the coordinates of the $j$ cycles, where $\zeta=\exp(\pi\sqrt{-1}/h)$. Choose it so that its real part $\rho$ lies on no root hyperplane except those for $\mathbf{H}$. Use the parabolic defined by the face containing $\rho$, with Levi $\mathbf{M}$. Denote the cover in Corollary~\ref{cor:parabolic} by $Y$. Consider the inequality
\begin{equation}\label{eq:bcmixed}
 \sum_i\dim_k\Hom_{K^b(kG\text{-}\proj)}(Ya,Ya[i])
                           \ \le\ |P|\,|W_j|.
\end{equation}
Here the complex has been multiplied by $a$ on the right and has not been projected to a block on the left. This bound is also needed for $1\le j'<j$, with $H$ unchanged and the sign in type $\mathsf{D}$ adjusted accordingly.

\begin{prop}\label{prop:bccusp}
Suppose $(P,e)$ is a maximal Brauer pair of a block $b$ of $G$. Assume \eqref{eq:bcmixed} for all $1\le j'\le j$, with $H$ fixed. Then there is a normalised splendid Rickard equivalence between $b$ and its Brauer correspondent invariant under the pairs specified at the start of this section. For $\mathrm{Sp}_{2n}(q)$ this implication includes even $q$.
\end{prop}
\begin{proof}
The weights as in Proposition~\ref{prop:bcempty} give
$\Cent_{\mathbf{G}}(P)=\mathbf{M}$, and every $\mathbf{G}_Q$ is
connected. Here $I=\Norm_G(P)$ and $I/M=W_j$ by the rotations,
permutations and determinant corrections in the proof of
Lemma~\ref{bc:cuspidal}. The same symplectic interchange has
square $1$ in characteristic $2$. These representatives preserve
$e$ by uniqueness on $H$. Moreover, if an injection $Q\to P$
is induced by conjugation then the two multisets of weights
on $Q$ agree. Each nonzero coordinate restriction still has
orbit of size $2h$ under $q$-th powers. Pair these orbits
with multiplicities, choose the rotations and pair the remaining
trivial coordinates. This realises the injection by $I$.

The face of $\rho$ is regular off the roots of $\mathbf{M}$, and
$(\omega+\omega^{-1})\rho=(\zeta+\zeta^{-1})\rho$.
As in the proof of Lemma~\ref{bc:cuspidal}, the action on the right by $I$ and the automorphisms of the statement preserve this real eigenspace in the span of the coordinates of the $j$ cycles. For the latter automorphisms one may conjugate the image of the reference torus and chamber in $\mathbf{H}$ back by an element of $\mathbf{H}$. On the connected centre of $\mathbf{M}$ the normalised action already commutes with $\omega$. The complex before projection to blocks is defined over $\mathbb{F}_p$, hence fixed by $\Frob$.

Use the crossings in the proof of Lemma~\ref{bc:cuspidal}.
The root systems and the finite part $\omega=c\delta$ of
Frobenius, with diagram action $\delta$, are unchanged for
the symplectic group in even characteristic. In particular at
a generic crossing orient the step towards the image of the
crossing point under $\omega$. For the set $I_0$ of simple
roots of the Levi subgroup and $J_0$ of the wall stabiliser,
let $y=w_{J_0}w_{I_0}$, with $w_K$ the longest element on $K$.
The inversion calculation in Proposition~\ref{dnew:top}
used in that lemma gives the reduced products
$c=yv$ and $y^{-1}c\delta(y)=v\delta(y)$. Thus by the change
of parabolic in Section~\ref{gr:16.4} there are equivariant
universal homeomorphisms between the covers. The Rickard
representatives are homotopy equivalent as in
Corollary~\ref{cor:dlregular}. This proves (2) of
Corollary~\ref{cor:parabolic}.

For $Q=1$ use the trace on projective modules as in Section~\ref{gr:16.4}. The following argument shows why it applies to $Ya$ even when $p$ divides $|H|$. The alternating symmetrising trace of $\sum_{x\in P}x$ acting on the right of $Ya$ equals the coefficient of $1$ in $(\sum_{x\in P}x)a$ in $kM$, since the fixed point set for $\DD P$ is $M$.
The following trace identity allows multiplication by idempotents
on both sides. Let $H'$ denote the left group, with $P\le H'$, let $M'=\Cent_{H'}(P)$ and let
$\tau=\sum_{x\in P}x$. For a projective left module use the
matrix trace evaluated at the coefficient of $1$ in the group
algebra, extending to summands by cyclicity. On a permutation
$(H',P)$-biset $\Omega$ with stabilisers conjugate into $\DD P$,
and for any bimodule endomorphism $a'$, this trace is
\[
 \operatorname{tr}_{H'}(a'r_\tau)
 =\sum_{z\in H'\backslash\Omega}\ \sum_{x\in P}[z]\,a'(zx)
 =\operatorname{tr}_{M'}(a'(\DD P)r_\tau),
\]
where $z$ denotes a representative, $[z]$ takes its coefficient
and $r_\tau$ is right multiplication. Indeed the left action is
free and the inner sum is constant on right $P$-orbits of left
orbits. Only fixed left orbits survive. Each contains a point
$z$ fixed by $\DD P$, since the stabiliser has full order and is
conjugate to $\DD P$. Its other diagonal fixed points form with
$z$ precisely $M'z$. All $zx$ are fixed since $P$ is abelian,
so the coefficients used are unchanged by Brauer construction.
This proves the second equality. Taking $a'$ to be a projector
proves the formula for direct summands of permutation modules. It applies termwise
since the condition on vertices gives summands of these permutation
modules. The alternating trace is homotopy invariant by cyclicity.
Hence when the Brauer construction is homotopy equivalent to
$kM'a$ in degree $0$, where $a$ is an idempotent of $kM'$, the trace is the coefficient of $1$ in $\tau a$.
The formula still holds after projecting to any block on the left
which acts as the identity on $kM'a$.

After conjugation, $a$ may be taken to be the average over $T_{p'}$ times an idempotent of rank $1$ in the block algebra of $H$ of defect $0$. On that algebra taking the coefficient of $1$ is a nonzero multiple of the matrix trace by nondegeneracy. The trace is therefore nonzero. Twisting the right action as in the calculation with faces gives
$|W_j|$ maps on $Ya$ which are semilinear for the right $kP$-action.
Here conjugate the image of $a$ back to $a$ in this matrix algebra,
without altering the action of $P$. Now pair their products with $\tau$ against the inverse maps. The off-diagonal traces vanish. Indeed if the resulting twist acts on $P$ by $\alpha\ne1$, by cyclicity its multiples by $x$ and $x\alpha(y)y^{-1}$ have the same trace for every $y\in P$. Choose $y$ with $\alpha(y)\ne y$. Each orbit of
multiplication by $\alpha(y)y^{-1}$ on $P$ has size divisible
by $p$. The diagonal traces are nonzero, giving linear independence on the socle of $(kP)^{|W_j|}$, hence injectivity. Thus \eqref{eq:bcmixed} gives self-orthogonality, also for $Ye$ since it is a direct sum of copies of $Ya$.

It remains to prove self-orthogonality after the Brauer construction at $\DD Q$ for each $Q\le P$. Let $s$ of the $j$ coordinate restrictions to $Q$ be trivial. On the fixed space of $Q$ this gives the same groups with $j$ replaced by $s$. The parabolic is precisely the one obtained by deleting the nontrivial coordinates from $\rho$ in whole cycles. The preceding argument applies when $s>0$, and at $s=0$ the result is the regular bimodule of the block of $H$ of defect $0$. For a nontrivial orbit of weights of multiplicity $m$, the corresponding geometric centraliser is a product of $h$ copies of $\mathrm{GL}_m$, one for each pair of opposite weights. Frobenius cycles the factors and interchanges a weight with its inverse after $h$ steps. The restriction of the parabolic here is a Borel, since the eigenvector is off all its root hyperplanes. Its real part is in the interior of the restricted chamber and obeys the same eigenvalue identity.
For this rational factor the required vanishing follows from the last paragraph of the proof of Corollary~\ref{cor:dlregular}. This uses the full cover with its actual Frobenius on the product of geometric factors. Multiplication by a torus idempotent takes a direct summand. The centraliser and the cover are products of the indicated pieces, so the tensor product formula for Hom complexes gives self-orthogonality for $Y_Qe$. This proves (3) of Corollary~\ref{cor:parabolic} and finishes the proof.
\end{proof}

\begin{rem}\label{rem:bcmixed}
For odd $q$ the proof of Lemma~\ref{bc:cuspidal} gives
\eqref{eq:bcmixed} for every $j$. The same proof of the bound
works for the symplectic group in even characteristic. Indeed
the filtration \eqref{ee:mfil}, \eqref{ee:mterm} and
Lemma~\ref{lem:mixcells} apply to the same Borel cover in $M$.
Its projection onto $e$ is a sum of $m_*>0$ shifted copies of
$kMa$ by the argument there using defect $0$ and reduction modulo $p$.
The $|W_j|$ normalising positions contribute $m_*|P|$ each.
For every other position the argument with signed permutations
and paths in the proof of Lemma~\ref{bc:cuspidal} uses only the
root system of type $\mathsf{C}$ with its Frobenius action. Throughout
the lower interval it gives a positive cycle or a negative
cycle of length at least $h$. The ordinary scalar product with
the cuspidal character vanishes in the first case by
Harish-Chandra restriction and in the second by Asai's formula
\cite[Theorem~1(b)]{Mal20}, which allows even $q$ in symplectic
type. There is no cohook of the required length. As in that
proof, minimality in Bruhat order
\cite[Proposition~3.5(a)--(c)]{ar170107097} gives vanishing
for the flags. For the full cover use the filtration of the regular
module of the principal block of the torus by trivial modules
and separation of semisimple $p'$-series
\cite[Theorem~11.4]{ar0201146} for the other blocks.
This gives the required bound after division by $m_*$.
\end{rem}

\section{The proper Levi reduction in types \texorpdfstring{$\mathsf{B}$ and $\mathsf{C}$}{B and C}}\label{sec:bcjordan}

Let $p$ be odd, $k=\kk$ and $q$ a power of $r\ne p$. Work with
\[
 S=\mathrm{Sp}_{2n}(q),\qquad\text{or}\qquad
 S=\mathrm{Spin}_{2n+1}(q)\quad(q\text{ odd}),
 \qquad n\ge3.
\]
In even characteristic the two finite groups are isomorphic by the special isogeny and the symplectic realisation is used here. Write $\mathbf{G}$ for the simply connected group, $F$ for its split Frobenius and $S=\mathbf{G}^F$. A semisimple element in the dual group is called quasi-isolated if its full algebraic centraliser lies in no proper Levi subgroup. On a classical factor the standard automorphisms are inner-diagonal and field automorphisms, with inverse transpose also allowed on the linear and unitary factors. Consider pairs of these automorphisms with arbitrary powers of $\Frob$ on the coefficients.

\begin{thm}\label{th:bcjordan}
Let $b$ be a block of $kS$ with abelian defect group $P$ in the series of a rational semisimple $p'$-element $s$ which is not quasi-isolated. Then \eqref{eq:strong} for $b$ reduces to \eqref{eq:strong} for at most one block of a smaller simply connected group of the same type over the same field, with the admissible subgroups restricted to standard automorphisms and powers of $\Frob$. This block has abelian defect group of order at most $|P|$ and belongs to the series of a quasi-isolated element. If its complex is invariant under all pairs of standard automorphisms and powers of $\Frob$ stabilising the block and its defect group, the complex for $b$ can be chosen invariant under $\mathcal{A}(S,b,P)$.

The rank $m$ and, for $m>0$, the semisimple element are given by restriction to the following subspaces, taking the projective class in the second case.
\begin{enumerate}
\item For $S$ symplectic the dual is odd special orthogonal. Take the sum of the eigenspaces for $1$ and $-1$, of dimension $2m+1$. In even characteristic take only the $1$-eigenspace and the resulting element is $1$.
\item For $S$ spin let $\widetilde s$ be a rational $p'$-lift in the conformal symplectic group, of multiplier $\xi$. Take the spaces for $\lambda^2=\xi$. Also take the spaces for $\lambda^2=-\xi$ exactly when $\widetilde s$ is conjugate to $-\widetilde s$ in the algebraic conformal symplectic group. Their combined dimension is $2m$.
\end{enumerate}
There is no further type $\mathsf{B}$ or $\mathsf{C}$ hypothesis in ranks $m\le2$. The same reduction applies to blocks of central quotients by inflating the block. The block in rank $m$ is the covered block constructed in the proof. No uniqueness in its series is asserted.
\end{thm}

The description of the dual centraliser for odd $q$ comes from the final part of Section~\ref{gr:11.4}. For the linear and unitary groups use Theorem~\ref{th:jasplit} and the proof of Corollary~\ref{cor:gudirect}. In the finite Levi subgroup the image of the determinant may have order divisible by $p$.

\subsection{Subgroups defined by determinant conditions}

\begin{lem}\label{lem:bcdeterminants}
Let $M=\prod_i M_i$ be a product of groups $\mathrm{GL}_{a_i}(t_i)$ or $\mathrm{GU}_{a_i}(t_i)$ for powers $t_i$ of $r$, and let $M_i^1$ denote the subgroup of determinant $1$. Suppose
\[
                  J=\prod_i M_i^1\ \le A\le M .
\]
Let $a$ be a block of $A$ with abelian defect group $D$. Then there is a normalised splendid Rickard complex for $a$ and its Brauer correspondent invariant under all pairs $(\alpha,\Frob^u)$ preserving $a,D$, where $\alpha$ is a product of standard automorphisms of the $M_i$ and permutations of copies of the same matrix group such that $\alpha(A)=A$.
\end{lem}
\begin{proof}
Only the composite automorphism of $M$ needs to preserve $A$. Set $Z_J=\Osub_p(\Zent(J))$. The assertion for $J/Z_J$ follows by external products. Indeed each factor is a special linear or special unitary group modulo the $p$-part of its centre. In degrees at least $3$ with simple projective quotient use Theorem~\ref{th:jasplit} in the split case, and Theorem~\ref{th:ujordan} in the unitary case, using Corollary~\ref{cor:ufamilies} whenever possible and otherwise Theorem~\ref{th:gudirect} for the factors in its hypothesis. In these cases invariance holds for the entire stabiliser of the block and defect group. In degree $2$ the Sylow $p$-group is cyclic since the special group is $\mathrm{SL}_2(t_i)$. Degree $1$ is trivial. In $\mathrm{SU}_3(2)$ the only odd prime dividing the order is $3$, and the quotient by the centre is $3^2\rtimes Q_8$, as in \cite[Section~5.1.4]{ar10101378}. Its Sylow $3$-subgroup is normal and contained in every defect group for $p=3$, so use the identity complex. For the external products choose one complex in each orbit of factors and use its images on the other factors, with the signed symmetry of complexes. Lemma~\ref{lem:centrallift} now gives the assertion for $J$, first for the stabiliser of a maximal Brauer pair and then for all the required pairs by conjugacy of the pairs with given defect group under its normaliser.

For general $A$ use induction on $|A|$, over all presentations in the lemma. Write $a$ for the block, $D$ for its defect group and $\Gamma$ for the pairs in the statement. The quotient $A/J$ is abelian. If $R$ is the inverse image of its Sylow $p$-subgroup and $R<A$, take a covered block of $R$. If it is not invariant under $A$, its inertia group is proper, contains $J$ and is preserved by the stabiliser of that block in $\Gamma$. Apply induction there and the construction with a full idempotent in the proof of Proposition~\ref{prop:fong}. If it is invariant, apply induction in $R$ and then Lemma~\ref{lem:jaup}. In both arguments the required restrictions of the automorphisms are available, including conjugations by the normaliser of the defect group. The construction with a full idempotent uses just the invariance for the stabiliser after choosing the covered block so that $D$ is a defect group of the corresponding block of the inertia group. It does not require a bound on the order of that stabiliser in an outer automorphism group.

Thus it remains to consider the case where $A/J$ is a $p$-group. The same inertia argument with $J$ reduces to the case where the covered block of $J$ is invariant. Then $A=JD$ by \cite[Proposition~6.8.11]{Linck}. Choose a maximal Brauer pair $(D,e)$, let $E$ be the inertial quotient of $a$ and write $V=\Cent_D(E)$. Since
\[
                D=V\times[D,E],\qquad [D,E]\le J,
\]
it follows that $A=JV$. The inclusion uses the abelian quotient $A/J$. If $V$ is central in $A$, then $V\cap J=Z_J$. Indeed $Z_J$ consists of scalars in the matrix factors and lies in $\Osub_p(\Zent(A))\le V$. Conversely $V\cap J$ is central in $J$. Therefore $A/V\iso J/Z_J$ equivariantly for the stabiliser of $e$. Apply the product assertion and Lemma~\ref{lem:centrallift}. Invariance under this stabiliser suffices, since $\Norm_A(D)$ is transitive on the maximal pairs at $D$ and simultaneous inner conjugations act trivially on classes.

Otherwise $A_0=\Cent_A(V)$ is proper. The group $M_0=\Cent_M(V)$ is again a product of full linear and unitary groups. To see this, diagonalise the abelian group $V$ over $\overline{\FF}_r$ in each natural representation. The geometric centraliser is the product of the general linear groups on the weight spaces of $V$. The defining map cycles the spaces by the $t_i$-power in a linear factor and by the $(-t_i)$-power in a unitary factor. A cycle of length $d$ on spaces of dimension $a$ gives $\mathrm{GU}_a(t_i^d)$ for an odd cycle in a unitary group and $\mathrm{GL}_a(t_i^d)$ otherwise. Its contribution to the determinant in $M_i$ is its determinant raised to the power $1+\nu+\cdots+\nu^{d-1}$ with $\nu=t_i$ or $-t_i$ respectively. Thus $A_0=A\cap M_0$ contains all the new subgroups of determinant $1$. The stabiliser of $e$ preserves $V$ and acts on the new factors by the automorphisms in the statement. Indeed it carries weight spaces to weight spaces, and changing the initial space of a cycle applies a field automorphism with possible contragredience. Changes of rational bases are inner in the full groups, by Lang's theorem for their scalar centres.

Apply induction to the block of $A_0$ at the subpair on $V$, of defect $D$. To obtain the complex modulo $V$, first take its Brauer construction at $\DD V$. By normalisation and the local equivalence theorem this still gives an equivalence of the same blocks, with the two $V$-actions equal. Then take $V$-coinvariants. As in Proposition~\ref{prop:jatransfer}, this operation preserves the two tensor identities because it commutes with these balanced products, and with duality by the norm on terms free over $kV$. $p$-permutation bimodules with twisted diagonal vertices descend, since the surviving stabilisers contain $\DD V$. The inverse image of $D/V$ in $A_0$ is $D$, so the normaliser also descends. The images of the two blocks are Brauer correspondents. These operations and normalisation by Lemma~\ref{lem:top} are invariant under the stabiliser of $e$. Here the stabiliser of $e$ contains conjugation by $\Norm_A(D,e)$,
since $A\le M$ and these conjugations are induced by inner
automorphisms of the factors of $M$. Thus Theorem~\ref{th:remove}
applies with this stabiliser, and conjugacy of the maximal pairs
at $D$ gives the assertion for $\Gamma$.
\end{proof}

\subsection{The dual centraliser and the group of rank \texorpdfstring{$m$}{m}}
Let $\mathbf{C}=\Cent_{\mathbf{G}^*}(s)$, and write
\[
 \mathbf{L}^*=\Cent_{\mathbf{G}^*}(\Zent^\circ(\mathbf{C})).
\]
Here take the identity component in the Zariski topology on
geometric points. As in Section~\ref{gr:11.4}, $\mathbf{L}^*$ is
the smallest Levi subgroup containing $\mathbf{C}$, since a torus
centralising $\mathbf{C}$ centralises $s$ and hence lies in
$\mathbf{C}$. Let $\mathbf{L}$ be a dual $F$-stable Levi subgroup
with $H=\mathbf{L}^F$.

For $S$ symplectic in odd characteristic the calculation there
gives precisely the subspace in \textup{(1)} of Theorem~\ref{th:bcjordan},
including a $(-1)$-space of dimension $2$. In characteristic $2$ the centraliser is connected. Indeed the simply connected covering of the odd orthogonal group is bijective on geometric points, so this follows by lifting $s$ and using the connected centraliser theorem there. Equivalently, in type $\mathsf{B}_n$ the roots $\pm e_i$ and $\pm e_i\pm e_j$ taking value $1$ give a factor of type $\mathsf{B}_m$ on the coordinates with eigenvalue $1$ and full linear groups on all the other reciprocal pairs, since $-1=1$. This gives the same Levi description.

For $S$ spin take the rational $p'$-lift $\widetilde s$ of
multiplier $\xi$ as in Section~\ref{gr:11.4}. The centraliser
of the lift is connected, and a projective centraliser element
takes the lift to $\pm\widetilde s$. The spaces for
$\lambda^2=\xi$ give symplectic groups. Modulo scalars, the
connected centre of the centraliser of the lift consists of
independent reciprocal scalars on the other pairs
$\{\lambda,\xi/\lambda\}$. If $\widetilde s$ is conjugate to
$-\widetilde s$, take the connected fixed torus of a conjugating
element. On the pair with $\lambda^2=-\xi$ this element acts by
inversion, whereas on two distinct pairs exchanged by $\lambda\mapsto-\lambda$
the fixed scalars have the form $(z,z,z^{-1},z^{-1})$ in the
order of Section~\ref{gr:11.4}. This proves the second description
in the theorem. The two elements are conjugate precisely when the
multiplicities are invariant under $\lambda\mapsto-\lambda$, by
the symplectic pairing of the spaces. No individual eigenvalue
need be rational.

In each case $\mathbf{C}/\mathbf{C}^\circ$ has order at most $2$. Lang's theorem gives $\mathbf{C}=\mathbf{C}^\circ\mathbf{C}^{F^*}$. Thus the minimal Levi just described is also the minimal one for the rational centraliser condition of \cite[Theorem~2.28]{ar201004468}. A proper Levi has $m<n$. For $m>0$ the resulting element in the dual of the group of rank $m$ is quasi-isolated by the same calculation. In the spin case, if any pair with $\lambda^2=-\xi$ remains, the restriction is still conjugate to its negative. In particular for the original spin group $s$ is quasi-isolated if and only if all eigenvalues satisfy $\lambda^2=\pm\xi$ and, when the negative sign occurs, the two multiplicities for $\lambda^2=\xi$ coincide. The latter condition includes two zero multiplicities.

\subsection{Invariance of the splendid Rickard complex for a Levi subgroup}
\begin{prop}\label{prop:bccomparison}
There is a block $c$ of $H$ in $e_s^H$ and a splendid Rickard complex $X$ between $kSb$ and $kHc$ with a common defect group $P$, after conjugating the Levi subgroup. For any $\Lambda\le\mathcal{A}(S,b,P)$ containing $\mathcal{I}(S,P)$ let $\Lambda_0$ be the stabiliser in $\Lambda$ of $(\mathbf{L},e_s^H)$. Then
\[
       \Lambda=\mathcal{I}(S,P)\Lambda_0 .
\]
The restrictions of $\Lambda_0$ preserve $c$, and $X$ is invariant in the bimodule homotopy category under $\Lambda_0$ acting on $S$ and by restriction on $H$. If $\Lambda$ is admissible then the restricted group on $H$ is admissible.
\end{prop}
\begin{proof}
By the automorphism theorem \cite[Theorem~12.5.1]{Carter72} and perfectness, the automorphisms of $S$ are products of inner-diagonal and field automorphisms. They act on rational Levi subgroups, since changing the exponent of a field automorphism by the degree of $q$ leaves these subgroups unchanged. For $K=S,H$,
\[
                    \Frob^j(e_s^K)=e_{s^{p^j}}^K .
\]
For negative $j$ use inverse powers on $p'$-elements. To verify the formula use a regular embedding into the conformal symplectic or general spin group, and into the corresponding Levi subgroup in that larger group, respectively. The centres of the larger groups are connected. As in Lemma~\ref{lem:jalabel}, the ordinary action of \cite[Lemmas~3.1--3.2]{JaSV} uses a cyclotomic Galois lift acting by $p^j$ on the $p'$-roots and fixing the $p$-power roots. Summing over commuting $p$-parts and reducing gives the action on series in the larger groups. The first equality of \cite[Lemma~7.4]{ar151104714} sums over rational lift classes in each embedding. The power map gives a bijection on the sets of lifts and the assertion follows for $S$ and $H$.

The group automorphism acts by the inverse dual isogeny
\cite[Lemma~2.23 and Section~2.9]{ar201004468}. Since the pair
preserves $b$, it preserves the rational conjugacy class of $s$.
Moreover $s^{p^j}$ and $s$ have the same centraliser. Thus
the construction of $\mathbf{L}^*$ is still functorial for
the action on this class. The stabiliser calculation of
Section~\ref{gr:11.4} now applies. The same rational conjugation
and lift of a relative Weyl group element by Lang's theorem
give a pair preserving both $\mathbf{L}$ and $e_s^H$, and
\[
                       \Norm_S(\mathbf{L},e_s^H)=H .
\]

Choose a parabolic with Levi $\mathbf{L}$ and unipotent radical $\mathbf{U}$. For the series take a reduced representative of the complex
\[
                   X_s=G\Gamma_c(Y_{\mathbf{U}},k)e_s^H .
\]
By \cite[Theorems~2.27--2.28 and the proof of Corollary~3.4]{ar201004468} it is a splendid Rickard equivalence and its unique cohomology bimodule induces a Morita equivalence. Use the homotopy identities after reduction of the integral complex. The cohomology in degree $\dim Y_{\mathbf{U}}$ is independent of the parabolic. Before projecting to blocks this cohomology is defined over the prime field by extension of constant coefficients on $Y_{\mathbf{U}}$. Thus $\Frob^j$ changes only the block idempotents. The group automorphism relates the variety to the variety for the image parabolic subgroup by \cite[Lemma~2.23]{ar201004468}. Thus a group automorphism together with a power of $\Frob$
stabilising $(\mathbf{L},e_s^H)$ preserves the isomorphism
class of the Morita bimodule. Hence $b$ corresponds to a single block $c$ of $H$ invariant under every such pair preserving $b$. The direct summand $X=bX_sc$ is a splendid Rickard equivalence of the two blocks. Indeed the tensor identities give the correspondence of block summands determined by the cohomology. For a pair of blocks which do not correspond the resulting summand is contractible by the argument in the proof of Lemma~\ref{ja:degrees}.
Indeed for such a summand $Z$ both factors in
$Z\otimes_{kH} Z\dual$ have equal degrees before duality
at each middle embedding by the concentration assertion below.
Thus this product is homotopy equivalent to its cohomology
in degree $0$, which is zero by the block correspondence.
By tensor adjunction $\End_{K^b}(Z)=0$.

Take the parabolic $\mathbf{L}\mathbf{U}$ of
Lemma~\ref{dnew:angle}\textup{(i)}. For each $p$-subgroup
$R\le H$, the Brauer construction of $X_s$ at $\DD R$ has
cohomology concentrated, if nonzero, in degree
\[
 d_R=\dim \Cent_{\mathbf{U}}(R)
       -\dim(\Cent_{\mathbf{U}}(R)\cap F(\Cent_{\mathbf{U}}(R)))
\]
by \cite[Proposition~3.4]{ar151104714}, the dimension calculation
in that lemma and the concentration in the proof of
\cite[Corollary~3.4]{ar201004468}. The group automorphisms under
consideration preserving $\mathbf{L}$ are induced by products
of inner automorphisms of $\mathbf{G}$ and powers of the split
Frobenius map commuting with $F$. Thus the lemma gives the
same degree at $R$ for $\mathbf{U}$ and its image, also in
even characteristic and including $R=1$.

Neither the action of $\Frob^j$ nor multiplication by block idempotents introduces a new degree. The isomorphisms on cohomology as bimodules and these equalities of degrees therefore give invariance of $X$ in the homotopy category by Lemma~\ref{ja:degrees}. By \cite[Corollary~3.8]{ar151104714} the vertices of the terms of its minimal representative are contained in conjugates of $\DD H$. Thus the two projections of the subgroup in a maximal Brauer pair for $X$ are conjugate in $S$. They are defect groups of $b$ and $c$ by \cite[Corollary~8.8]{ar231210258}. Conjugate to take this defect group to be $P$. After the corrections above, a final conjugation in $H$ fixes $P$ by conjugacy of defect groups of $c$. The total correction is in $\Norm_S(P)$, giving $\Lambda=\mathcal{I}(S,P)\Lambda_0$. The restrictions contain $\mathcal{I}(H,P)$. For the purely linear subgroup the restriction to $\operatorname{Out}(H)$ is trivial on the inner automorphisms of $S$ in $\Lambda_0$ since $\Norm_S(\mathbf{L},e_s^H)=H$. Its image is therefore a quotient of a subgroup of the original outer image, proving admissibility.
\end{proof}

\subsection{Splitting off the smaller group}
Use the natural space of the symplectic group or, in the spin case, that of its orthogonal image. Let $V_0$ be the fixed space of the connected centre of $\mathbf{L}$ on this space. It has dimension $2m$ in the symplectic case and $2m+1$ in the spin case. The other summands come in pairs of mutually dual spaces. Each cycle of Frobenius of length $d$ on pairs of $a$-dimensional spaces contributes a group $\mathrm{GL}_a(q^d)$ or $\mathrm{GU}_a(q^d)$ according as the cycle is positive or negative. Denote their product by $M$. Indeed, going round a positive cycle gives a field automorphism, and going round a negative cycle adds contragredience by the perfect pairing of opposite spaces. Inner changes of the defining map can be removed by Lang's theorem. The same description shows that a group automorphism stabilising the Levi subgroup induces standard automorphisms and permutations on these factors. Changing the origin or orientation gives field automorphisms and possibly contragredience. A remaining rational change of basis acts by an inner automorphism of the factor, by Lang's theorem for its scalar torus. On $V_0$ the automorphism is a product of inner-diagonal and field automorphisms. The possible multiplier of a similitude on the natural space disappears on conjugating the paired factors.

\begin{lem}\label{lem:bcspinproduct}
There is a normal subgroup $H_0=A\times K$ of $H$, of index a power of $2$, preserved together with its two factors by the automorphisms in $\Lambda_0$. Here $A$ satisfies the hypotheses of Lemma~\ref{lem:bcdeterminants} in $M$, and $K$ is the symplectic or spin group of rank $m$. In rank $0$ use $1$ or the spin kernel of order $2$, respectively. For $m>0$ the blocks of $K$ covered by $c$ have the semisimple element given in Theorem~\ref{th:bcjordan}.
\end{lem}
\begin{proof}
For the symplectic group, $H=M\times\mathrm{Sp}_{2m}(q)$ and one can take $H_0=H$. In the spin group project by the covering $\pi$ onto the odd orthogonal group. The geometric Levi projects onto the corresponding orthogonal Levi and contains the covering kernel. The orthogonal Levi has rational points
\[
                         M\times\mathrm{SO}_{2m+1}(q).
\]
The paired factors act with determinant $1$ on their paired spaces. The rational image of $H$ has index at most $2$ by the central kernel of $\pi$. Over the second factor its inverse image in $H$ is $K=\mathrm{Spin}_{2m+1}(q)$ including that kernel. Indeed the spin subgroup on the nondegenerate space $V_0$ covers its special orthogonal group with the same central kernel. For $m=0$ just take the kernel.

In $M$ let $A$ consist of elements with determinant of odd order in every component. Its subgroup $J$ of elements with determinant $1$ in every component has odd index in $A$. There is no nontrivial homomorphism $J\to C_2$, since the groups $M_i^1$ of Lemma~\ref{lem:bcdeterminants} are generated by unipotent elements in odd characteristic. This includes $\mathrm{SL}_2(3)$ and $\mathrm{SU}_2(3)$. Consequently $A$ also has no such homomorphism. The connecting map on rational points for the central covering has values in $\mathrm{H}^1(F,\mu_2)$ of order $2$, so $A$ lifts into the rational image. The inverse image of $A$ splits for the following reason.

The algebraic derived group of the simply connected group's Levi is simply connected. Its factors of type $\mathsf{A}$ map isomorphically to the special linear groups on the paired spaces. On the derived root groups the covering is the standard Levi map between the simply connected groups of these types. On rational points this gives a lift $J_1\iso J$. It is unique since $\Hom(J,C_2)=1$ and hence is normal in $\pi^{-1}(A)\cap H$. Modulo $J_1$ the inverse image is a central extension of the group $A/J$ of odd order by the group of order $2$. Its unique complement of odd order lifts back to a subgroup mapping isomorphically to $A$. This lift too is unique by $\Hom(A,C_2)=1$. It commutes with $K$ because commutators with a fixed element of $K$ would give a homomorphism $A\to\ker\pi$. The intersection is trivial. The index of their product in $H$ is a power of $2$ by the determinant condition and the index at most $2$ of $\pi(K)$ in the special orthogonal group on $V_0$. The construction by uniqueness gives normality and invariance.

To determine the series of the covered blocks let $\mathbf{J}=[\mathbf{L},\mathbf{L}]$, with rational points the product of the groups of determinant $1$ in the factors of $M$ and $K$ for $m>0$. The dual map $\mathbf{L}^*\to\mathbf{J}^*$ projects to the adjoint factors. On the factor dual to $K$ for $m>0$ it is the restriction in the theorem, modulo scalars for the conformal matrix. This follows on a maximal torus by restricting to the corresponding coordinates, with the common multiplier in the conformal case. The subspace in Theorem~\ref{th:bcjordan} is rational, and the odd orthogonal and symplectic groups on it have the indicated rational types.

More precisely, write $\bar s$ for the image in $\mathbf{J}^*$. Use regular embeddings of $\mathbf{L}$ and $\mathbf{J}$ into the corresponding Levi subgroup in the conformal symplectic or general spin group. Its centre is connected and its derived group is $\mathbf{J}$. The first equality of \cite[Lemma~7.4]{ar151104714}, applied successively to the two regular embeddings, gives
\[
                         e_s^H e_{\bar s}^{\mathbf{J}^F}=e_s^H .
\]
Indeed every rational lift class for $s$ is a lift class for $\bar s$ by composition of the dual maps. Distinct series of the larger group are orthogonal. The factorisation of the series idempotent on $\mathbf{J}^F$ proves the assertion for all covered blocks of $K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:bcjordan}]
Use Proposition~\ref{prop:bccomparison} and restrict $\Lambda_0$ to $H$. Choose a block $c_0$ of $H_0$ covered by $c$ and write $H_1=H_{c_0}$. By conjugacy choose it so that the block $c c_0$ of $H_1$ has defect $P$. Since $H_0$ has index prime to $p$, $c_0$ has the same defect. Write $c_0=a\otimes v$ on $A\times K$ and $P=P_A\times P_K$ accordingly. This $v$ is the block of $K$ used in the theorem.

The stabiliser of $c_0$ in $\Lambda_0$ acts by standard automorphisms on both factors. Include conjugations by $\Norm_{H_1}(P)$. On $K$ the resulting group contains $\mathcal{I}(K,P_K)$ and is admissible whenever the initial group is. Indeed the purely linear outer image on $H$ has $p'$-order by Proposition~\ref{prop:bccomparison}. An inner automorphism of $H$ induces an outer automorphism class on $K$ from a subgroup of $H/H_0$, since $H_0$ acts by inner automorphisms there. This contributes only a $2$-group. The coefficient exponent remains unchanged at each restriction. If invariance for all pairs of standard automorphisms and powers of $\Frob$ on $K$ is assumed, the argument needs no order condition on the initial group.

For $m=0$ the remaining factor has order prime to $p$. In rank $1$ use cyclic Sylow $p$-subgroups. In rank $2$ use $\mathrm{Spin}_5(q)\iso\mathrm{Sp}_4(q)$ and the proof of Corollary~\ref{cor:spfour}. For $q>2$ the noncyclic case has $\operatorname{ord}_p(q^2)=1$ and Proposition~\ref{prop:sprank} gives full invariance. In $\mathrm{Sp}_4(2)\iso\mathfrak{S}_6$ a noncyclic defect requires $p=3$ and a Sylow subgroup of order $9$. Its centraliser is itself, so the block is principal and Proposition~\ref{prop:HSsix} applies.

Take the external tensor product of the complex from Lemma~\ref{lem:bcdeterminants} with the complex for $v$. Its Brauer construction at $\DD P$ is the tensor product of the corresponding regular bimodules. Use Lemma~\ref{lem:jaup} for $H_0\lhd H_1$ and then the construction with full idempotents in the proof of Proposition~\ref{prop:fong} from $H_1$ to $H$. This gives a normalised complex for $c$ invariant under all the required restrictions. Apply Lemma~\ref{lem:jatop} to $X$ and this complex. The inner corrections on $S$ in Proposition~\ref{prop:bccomparison} leave the final isomorphism class unchanged.

Finally the centre of $S$ has order at most $2$. The automorphism theorem and perfectness give lifts of the automorphisms of each projective quotient. Purely linear outer orders are preserved since a lift trivial modulo the centre differs from the identity by a homomorphism from the perfect group to its centre. Inflation and taking fixed points of the central kernel preserve the block correspondence, $p$-permutation bimodules and normalisation as in Section~\ref{sec:min}. This proves the quotient assertion.
\end{proof}

\begin{cor}\label{cor:bcjordanfree}
For a negative cycle of length $d$ on paired spaces of dimension $a$
write $e=\operatorname{ord}_p(-q^d)$. The appeal to Theorem~\ref{th:gudirect}
in Theorem~\ref{th:bcjordan} can be omitted if every negative cycle
satisfies at least one of
\[
               e=1,\qquad e\text{ even},\qquad a<2e .
\]
In particular this applies if $p\mid q^2-1$, including $p=3$ in
nondefining characteristic, or if there are only positive cycles.
\end{cor}
\begin{proof}
Use Corollary~\ref{cor:ufamilies} in Lemma~\ref{lem:bcdeterminants}.
In the centraliser step of that lemma a split factor gives only
split factors. A unitary factor of degree $a$ gives another unitary
factor only on an odd cycle of length $j$, with degree $a'\le a/j$
and $e'=\operatorname{ord}_p((-q^d)^j)=e/\gcd(e,j)$. Both $e=1$ and evenness are
preserved, and $a<2e$ implies $a'<2e'$. These conditions therefore
suffice at every recursive application. If $p\mid q^2-1$ then
$e\in\{1,2\}$ on every negative cycle.
\end{proof}

\begin{cor}\label{cor:bcjordanminimal}
Let $b$ be a minimal counterexample to \eqref{eq:strong} in the sense of Theorem~\ref{th:main} for one of these matrix groups or its central quotient. Then $b$ belongs to the series of a quasi-isolated element. This conclusion does not require the results in type $\mathsf{A}$.
\end{cor}
\begin{proof}
For a proper Levi, $H$ contains $\Zent(S)$ and $|H:\Zent(H)|<|S:\Zent(S)|$. Thus minimality gives the required complex for $c$ invariant under the restricted group in Proposition~\ref{prop:bccomparison}. Lemma~\ref{lem:jatop} and the same central quotient argument conclude the proof.
\end{proof}

\section{Unipotent blocks in types \texorpdfstring{$\mathsf{B}$, $\mathsf{C}$ and $\mathsf{D}$}{B, C and D} over odd fields}\label{sec:bcdlinear}

Let $q=r^f$ be odd and let $p$ be odd with $p\nmid q$. Write
\[
 d=\operatorname{ord}_p(q),\qquad h=\operatorname{ord}_p(q^2),
 \qquad L=(q^{2h}-1)_p .
\]
Use the towers $\mathrm{Sp}_{2n}(q)$, $\mathrm{SO}_{2n+1}(q)$,
$\mathrm{SO}_{2n}^{\pm}(q)$ and both full orthogonal groups. In a full
group include all blocks covering unipotent blocks of the special orthogonal group.
Use the field automorphism $\phi=F_r$ on hyperbolic coordinates as in
Section~\ref{gr:11.11}. In the nonsplit tower the defining
map includes an interchange of two lines, so $\phi^f$ can induce the
graph action on the special group. Consider conjugation by
similitudes, including isometries of either determinant, powers of $\phi$
and powers of Frobenius $\Frob^a$. In the full groups also allow the
twist by the determinant, with the convention of Section~\ref{sec:jasplit}.
No assertion is made here about an additional triality action.

\begin{prop}\label{prop:bcdlinear}
For these groups let $b$ be a unipotent block of weight $0\le j<p$.
For even $d>2$ suppose \eqref{eq:bcmixed} holds in the cases of
Proposition~\ref{prop:bccusp} occurring in the proof. Then $b$ admits a
normalised splendid Rickard equivalence with its Brauer correspondent
invariant under the products of the indicated automorphisms and
twists preserving the block and the defect group. This includes
all unipotent blocks of abelian defect.
\end{prop}

Corollary~\ref{cor:r5cuspidal} below proves the required estimates
\eqref{eq:bcmixed}, including those for the smaller numbers of cycles.
For odd $d$ use both versions of Livesey's Green correspondence
and the split torus case. For $d=2$ use Corollary~\ref{cor:dlopposition}.
The reflections work for every $d>1$, including $d=2$.
For invariance in the homotopy category the argument requires the bimodules
and maps in Section~\ref{gr:11.11}.

\subsection{Symbols and the action of Frobenius on coefficients}

Use the description of blocks leading to \eqref{bo:projection} in Section~\ref{gr:11.11}, based on \cite[Theorem~22.9 and Lemma~22.18]{CE04}.
The symbol of the connected block is the $h$-core for odd $d$ and the $h$-cocore for
even $d$, up to row interchange, and $j$ counts the removed hooks or
cohooks. At positive weight the two copies for equal rows in type $\mathsf{D}$
belong together. For $j<p$ use $D=C_L^j$ supported on $j$ spaces
of dimension $2h$ with positive cycles for odd $d$ and negative
cycles for even $d$. In the centraliser of $D$ take the product
of the principal blocks of the tori and a unipotent block of defect
$0$ on the fixed space $V_0$. For a full orthogonal group use the corresponding covering block on $V_0$. If $j\ge p$, a defect group contains
the semidirect product of these toral $p$-subgroups by a $p$-cycle
permuting factors, so is nonabelian. The defect groups are unchanged
on passing to the full group since the index is prime to $p$.

For the special and full even orthogonal groups $H,\widehat H$,
respectively, let $a$ be the block of $H$ at $j>0$.
By Section~\ref{gr:11.11}, $a$ is fixed by $\widehat H$.
For equal rows there is one covering block $b=a$, including
the case $V_0=0$. For unequal rows there are two covering blocks
$b,\det b$, and \eqref{bo:projection} gives the algebra isomorphism
\begin{equation}\label{eq:bcdprojection}
             kHa \longrightarrow k\widehat H b,\qquad x\longmapsto xb .
\end{equation}
In odd dimension use $\widehat H=H\times\langle-I\rangle$.

\begin{lem}\label{lem:bcdcoeff}
The individual unipotent blocks of the symplectic and full orthogonal
groups are fixed by $\phi$ and $\Frob$. So are the special
orthogonal blocks of positive weight.
\end{lem}
\begin{proof}
For $\phi$ use Lemma~\ref{bo:field}. For the action on
coefficients lift $\Frob$ to the local Galois group at $p$. It preserves the
set of ordinary unipotent characters of each connected group. Indeed the virtual
characters obtained by inducing the trivial characters of the tori are defined
over $\mathbb{Q}_p$ by the cohomology with constant coefficients of the
Deligne--Lusztig varieties \cite[Section~1]{DL76}. The assertion
for the characters of the full groups above this set follows by restriction. In odd dimension the
central sign is rational.

Individual characters in the symplectic and full
orthogonal towers are fixed. Use ordinary Harish-Chandra induction
with the trivial character on the factor $\mathrm{GL}_1(q)$. Denote
by $X$ the endomorphism in the proof of \eqref{lsalt:charge},
called the dot in \cite[Sections~1--2]{ar231115229}. The bimodule, the adjunctions and $X$ are defined over $\mathbb{Q}$. In a
unipotent series the possible successors correspond to adding one
box $(a,b)$ in one of the two partitions. The corresponding eigenvalues of $X$ are
\[
                q^{s_1+b-a},\qquad -q^{s_2+b-a},
\]
up to a common sign for the series. Use here only the
calculation in characteristic $0$, valid also when $p\mid q-1$,
since the averaging idempotents still exist in characteristic $0$.

The cuspidal unipotent character at rank $t(t+1)$ in types $\mathsf{B}$ and $\mathsf{C}$
is unique for its rank among the cuspidal unipotent characters,
with fixed central sign in odd orthogonal type. In type $\mathsf{D}$
at rank $t^2>0$ the two cuspidal characters of the full group are exchanged by
determinant. On the first induction the two eigenvalues have
absolute values $q^t,q^{-t}$, since the charges are $t,-t$ up to
interchange. Tensoring with determinant negates the dot, hence the
two spectra are different. A Galois automorphism fixes these rational
eigenvalues and preserves the initial vertices by compatibility with
restriction. It therefore fixes both vertices separately. At rank~$0$ there is a single vertex. Now from each fixed vertex the
eigenvalues distinguish all outgoing edges, by opposite signs for the
rows and distinct contents for addable boxes in each partition.
Induction proves the assertion for every vertex. The block of an
ordinary character is sent to that of its Galois image. Each
full block in question contains an ordinary character above a
unipotent character of the connected group. Indeed, induce such a unipotent character to the full group.
This induction is fixed by tensoring with the determinant.
It has a constituent in each covering block, since this twist
permutes the covering blocks transitively. At weight $0$ this
last assertion follows from Clifford theory for the character of defect $0$
of the block of the special orthogonal group.
For positive weight the block of the special orthogonal group covered by a full orthogonal block is unique,
giving the last assertion.
\end{proof}

\subsection{Complexes inducing the reflections}

\begin{lem}\label{lem:bcdreflection}
Let $d>1$ and $0<j<p$. From a unipotent block of weight $j$ in a
symplectic, odd special orthogonal or full even orthogonal tower there
is a splendid Rickard equivalence to a unipotent block of weight $j$
in the same tower, invariant under $\phi$ on both groups and
$\Frob$ on the coefficients. The following choices are possible.
\begin{enumerate}
\item For odd $d$ one can reach a nondegenerate core of positive
rank satisfying the inequalities on the numbers of beads in \cite[Section~9]{ar12102225}.
\item For $d=2h$ one can reach a cocore with rows initial intervals,
of rank $t(t+1)$, $0\le 2t<h$, in types $\mathsf{B}$ and $\mathsf{C}$, and of rank $t^2$
and sign $(-1)^t$, $2|t|\le h$, in even orthogonal type.
\item If the full even orthogonal block is fixed by the determinant character, one
can instead reach the empty core or cocore, with the equivalence
invariant also under twisting both actions by the determinant. For odd $d$
one can likewise reach a core of positive rank with equal rows satisfying
the inequalities on the numbers of beads in \cite[Section~9]{ar12102225}.
\end{enumerate}
\end{lem}
\begin{proof}
Use the operators of \cite[Sections~2--5]{ar231115229} with
the notation and normalisation of \emph{Harish-Chandra induction
and restriction} in Section~\ref{gr:11.11}, over $k$. Thus
$A_n=kG_n$, $F=A_{n+1}a_n$, $E=a_n A_{n+1}$ and $X=X_{n+1}$
on this step. Use the full group in each orthogonal tower
and take the trivial central sign in odd dimension. This sign
is preserved since the factor $\mathrm{GL}_1(q)$ acts trivially on the
module being induced. The averaging idempotents, $X$, $T$ and
both adjunctions there are preserved by $\phi$ and defined
over $\FF_p$. The eigenvalues of $X$ on unipotent characters
reduce into $\langle q,-1\rangle\subset\FF_p^\times$.

By the calculation for a single residue preceding Lemma~\ref{bo:two}, on modules supported on finitely many ranks of the tower the primary parts $F_i,E_i$ for a residue $i$ of the dot and its mate are exact biadjoints. The affine Hecke relations on a repeated
residue hold with normalised dot $X/i$ and crossing $T$, including
when $q=-1$ in $k$. On the rationalised Grothendieck group they give
an integrable $\mathfrak{sl}_2$ action, with $F_i$ raising. The
weight is constant on each block. These last two assertions use
reduction of the ordinary disjoint bead pairs and the order at $i$
of the reduced central rational function in that calculation.
Thus they apply on the whole tower before projection to individual
blocks. On weight $-\ell$ the term in degree $-b$ is
\[
       F_i^{(\mathrm{sgn},\ell+b)} E_i^{(1,b)},\qquad
                 b\ge0,\quad \ell+b\ge0 ,
\]
with the restricted counit differential. On a fixed rank $n$ the
target rank is $n+\ell$ and $b\le n$ for a nonzero term.

Both $F,E$ are summands of regular bimodules restricted along
the inclusion of the smaller group. Their products are summands of
permutation bimodules free on each side, by taking balanced products
of the corresponding bisets. The same is true of the primary parts
and of the images of the Hecke sums for the sign and trivial characters above.
Indeed \cite[Lemma~5.13]{ar0407205} and adjunction give functor
splittings, hence bimodule splittings by naturality for right
multiplications on the regular module. This avoids any division
by a factorial.

To prove the two tensor identities up to bimodule homotopy, allow
a commuting right action of a fixed finite-dimensional $k$-algebra
$C$ throughout. In each rank the category of finite
$(A_n,C)$-bimodules has simple objects given by external products.
Its Grothendieck group gives copies of the same action, and the
adjunctions and relations still hold. The adjoint bimodule is the
dual by symmetry and one-sided projectivity. Apply
\cite[Theorem~6.4 and its proof]{ar0407205} on the bounded homotopy
category with this right action. For the unit take $C$ to be the algebra at the source
rank and weight and evaluate at its regular bimodule.
For the counit use the target algebra in the same way. This proves
the two tensor identities as bimodule homotopy equivalences.
The rank and weight restrictions are legitimate since the reflection
and its adjoint reverse the weight and shift the rank by opposite
amounts. It induces an isomorphism between the endomorphism rings of the
regular bimodules in the homotopy categories, hence between their centres.
Multiplication by corresponding primitive central idempotents now gives
the asserted identities on blocks. The other summands are contractible
since the corresponding products of projectors vanish up to
homotopy. The correspondence of blocks is the same as in the derived
category. As in Lemma~\ref{bo:two} and the preceding calculation,
one may follow a single ordinary character, since its nonzero
decomposition class transforms up to sign by the bead interchange.
All reflections used on this path have $i\in\FF_p^\times$.
The operators, their primary projections and the differential are
therefore preserved by $\phi$ and $\Frob$, as are the block idempotents by
Lemma~\ref{lem:bcdcoeff}. In odd dimension projection to the trivial
central character gives the block algebras for the special group and
preserves $p$-permutation bimodules.

For (1) and (2) use the sequences of reflections in the proof of Lemma~\ref{bo:two}(a),(b). There the reflections permute whole runners with shifts of level, preserving $j$. In particular for $d=2h$ the reflection at residue $1$ in the notation of that proof interchanges the heights $B_0$ and $B_{2h-1}$
of the two end runners and adds $2$ to the new first height
and $-2$ to the new last height, also when there are only two runners.

For equal rows and $h>1$ use paired reflections at $i,-i$.
These are nonadjacent and determinant exchanges them since it
negates $X$ and fixes $T$ and the adjunctions. The commutation
calculation immediately before Lemma~\ref{bo:two}
is an isomorphism of complexes of bimodules, including
the sign $(-1)^{ab}$ in degrees $a,b$ when interchanging
the two reflections.
Thus the paired word is invariant under determinant already up to
chain isomorphism before projection to the blocks on either side. It is therefore possible to use the pairs of reflections in Lemma~\ref{bo:two}(c) to reach the empty symbol. When $h=1$ no reflection is needed in (3). For odd $d>1$, the pairs give the same translations of sum zero on both rows. Translating both by
\[
 \big(M(a-(h-1)/2)\big)_{0\le a<h}
\]
for a sufficiently large integer $M$ gives equal rows of positive rank with consecutive runner heights increasing by at least $j-1$. A common shift by a multiple of $h$ fills the first $j$ levels.
\end{proof}

\begin{cor}\label{cor:bcdtower}
Suppose there are two-sided derived equivalences at each rank from
the tower of blocks to another tower of finite sums of blocks.
Suppose also that conjugating induction and restriction by these
equivalences gives, in the derived categories of bimodules,
$p$-permutation bimodules in degree $0$ with twisted diagonal vertices.
Then the corresponding
reflections are splendid Rickard equivalences between the corresponding
blocks. This holds also on a union of blocks closed under the functors
in use. Automorphisms of the groups and coefficients preserving the
operators and adjunctions, or permuting them by a permutation of the
residues with the same normalised operators, carry each complex inducing
a reflection to the complex for the corresponding residue. The commutation
isomorphisms for nonadjacent residues carry over as well.
\end{cor}
\begin{proof}
Conjugate each bimodule by the equivalences in the two ranks
and their inverses. Choose the unit and counit of each adjoint
equivalence so that the isomorphisms on composites are compatible
with composition. Each composite is represented by an ordinary
tensor product, by projectivity on both sides. Degree-zero
maps between these bimodules in the derived category are precisely
bimodule maps. Consequently the dots, crossings, adjunctions,
projectors, mixed interchanges and all their equations hold on
the bimodules themselves. The equivalences in each rank induce isomorphisms of centres,
so the new weight spaces still correspond to
unions of blocks. Their isomorphisms on Grothendieck groups transfer
integrability and the action of the reflections, which determines the
correspondence of blocks. The argument with a commuting right action in
Lemma~\ref{lem:bcdreflection} applies afresh and proves the bimodule
homotopies. Images of Hecke sums and the counit maps are natural for
the indicated automorphisms. Thus for invariance it suffices to
verify the identities on the resulting bimodules in the derived
category. This does not require invariance of the equivalences
at each rank.
\end{proof}

\subsection{Green correspondence for odd \texorpdfstring{$d$}{d}}

\begin{lem}\label{lem:bcdliv}
Let $d$ be odd, $0<j<p$, and suppose the symplectic or special
orthogonal block has core of positive rank satisfying
the hypotheses of \cite[Section~9, cases 2--4]{ar12102225}. Then there is
a normalised splendid Rickard equivalence with its Brauer correspondent
invariant under $\Frob$, powers of $\phi$ and conjugation
by isometries, with the defect group preserved.
\end{lem}
\begin{proof}
Let $G$ be the connected group and $G_0$ the connected group on
the fixed space $V_0$. Use Livesey's intermediate group $N$, with
\[
     M=\mathrm{GL}_d(q)^j\times G_0\ \lhd\ N,\qquad
     N/M\iso C_2\wr\mathfrak{S}_j .
\]
On each pair of mutually dual $d$-dimensional spaces the factor $\mathrm{GL}_d(q)$ acts by
$\operatorname{diag}(g,g^{-\mathrm{t}})$. Permute the pairs and
interchange the two spaces of a pair. In type $\mathsf{C}$ take the interchange
$(x,y)\mapsto(y,-x)$, squaring to $-I$ and inducing inverse
transpose, as clarified in Lemma~\ref{bo:linear}. In the
orthogonal groups correct the determinant on $V_0$.
Choose a block $f$ of $M$ given by the principal blocks of the
factors $\mathrm{GL}_d(q)$ and the block $b_0$ of $G_0$ of defect $0$ corresponding to the core. Write
$f_*$ for its $N$-orbit sum. It is $f$ in the nondegenerate
case and $f+f'$ for a degenerate core. In the latter case
the two blocks of defect $0$ are interchanged by an improper
isometry on $V_0$ together with an interchange of the spaces in one pair.
Take $D=P^j$, where $P$ is the Sylow $p$-subgroup of
$\FF_{q^d}^{\times}$ acting by multiplication on $\FF_{q^d}$.
It is a cyclic Sylow $p$-subgroup of $\mathrm{GL}_d(q)$ since $d=\operatorname{ord}_p(q)$.
Here $\Norm_G(D)\le N$. Indeed the two dual irreducible
$\FF_qD$-summands on each pair are nonisomorphic since $d$
is odd, with different pairs distinguished by their kernels.
An element normalising $D$ must permute the pairs of dual
summands and preserve the fixed space.

By \cite[Theorems~9.1.1, 9.2.1 and Corollary~9.3.1]{ar12102225}, $f_*$
is a block of $N$ and the Green correspondent for $G\times N$
of the regular bimodule of the given block is a Morita equivalence.
The construction is in \cite[Lemmas~9.1.2, 9.2.2 and Propositions~9.1.3, 9.2.3
of Sections~9.1--9.2]{ar12102225}, with the same
proof in the corollary. In the degenerate case the sum involving the two
idempotents of $kG_0$ in \cite[p.~34, Lemma~9.2.2(2)]{ar12102225}
is $\br_D(f+f')$, as used in the proof of part~(4) there.
Indeed $\br_D(f)$ and $\br_D(f')$ are orthogonal, each with
its own idempotent on $G_0$ since $D$ acts trivially on $V_0$.
The Green correspondent is the summand
of the restriction with diagonal vertex $\DD D$. Reduction preserves
the two tensor identities and gives a $p$-permutation bimodule with
twisted diagonal vertices. For a field automorphism use a common
change of basis on each pair carrying the image of $P$ back to $P$, and the
inverse transpose on the dual. This preserves $M,N,f_*$.
An improper isometry in type $\mathsf{D}$ can be represented on $V_0$ since
that space has positive dimension. It too preserves $M,N,f_*$.
The orbit sum of core blocks is fixed by $\Frob$ by
Lemma~\ref{lem:bcdcoeff} and restriction.
Thus the Green correspondent is invariant by uniqueness, also
under $\Frob$. Equivalently one may apply uniqueness before
reduction over a sufficiently large splitting valuation ring.

Let $N_f=\Stab_N(f)$. Use the complexes for cyclic defect groups in
Section~\ref{sec:cyclic} on the factors $\mathrm{GL}_d(q)$ and the
identity on $b_0$. Their external product is
invariant under $\Norm_{N_f}(D)$, including the allowed signed permutations of
the pairs, by naturality of the cyclic construction and the usual
signs for permutations of complexes. If a pair of automorphisms
interchanges $f,f'$, compose it on this side with conjugation by
an element of $\Norm_N(D)$ interchanging them. Such an element exists
since one can compose the above interchange with an element of $M$
to normalise $D$. Thus the resulting pair preserves $f$ and the
complex by the cyclic case and the identity on the block of $G_0$.
Normalise by Lemma~\ref{lem:top} if necessary.
As $2^j j!$ is prime to $p$, Lemma~\ref{lem:jaup} applies to
$M\lhd N_f$. The idempotent $f$ is full in $kNf_*$ with corner
$kN_f f$, since $f$ annihilates its other translates. Thus the
corner is a block. Its Morita bimodule $kNf$ is a $p$-permutation
bimodule with twisted diagonal vertices. Right multiplication
implements the extra conjugation on the side of $N_f$.
Lemma~\ref{lem:jatop} gives the complex for $kNf_*$ with
the original automorphisms. Apply Lemma~\ref{lem:jatop} again
with the Green correspondent. Other choices preserving $D$ differ
by simultaneous inner automorphisms from the normaliser.
\end{proof}

\subsection{Diagonal automorphisms and the full orthogonal groups}

\begin{lem}\label{lem:bcddiagonal}
For a unipotent block of a connected group in these towers and its
Brauer correspondent, conjugation by a proper similitude preserving the defect group
acts by inner algebra automorphisms.
\end{lem}
\begin{proof}
Odd orthogonal similitudes are scalars times isometries, and proper
similitudes of a plane centralise its special group. For the other
cases use the argument of Lemma~\ref{dnew:free} for the
central isogeny from the connected group to its adjoint group.
Write $J$ for the rational points of the latter and $S$ for the image
of the connected finite group. The rational kernel and the abelian
quotient $J/S$ are $2$-groups. A proper similitude acts by an element
of $J$, by dividing it over the algebraic closure by a square root
of its multiplier and taking the adjoint image.

Restriction and inflation give a bijection between the unipotent characters
by~\cite[Proposition~7.10]{DL76} and~\cite[Proposition~15.9]{CE04}.
The kernel is therefore trivial on the block, giving a block $b_S$
on $S$. The quotient map also induces an isomorphism between
the Brauer correspondents since the inverse image of the defect
group in this central extension has a unique Sylow $p$-subgroup
and the Brauer map fixes the averaging idempotent of the kernel.
Take a unipotent block $c$ of $J$ covering $b_S$ by the ordinary
character correspondence. Twisting $c$ by the different characters
of $J/S$ gives distinct blocks. Indeed $S$ contains
the image of the rational points of the simply connected
cover, so \cite[(8.19)]{CE04} applies to all these characters. The corresponding
elements of the rational centre of the dual group are distinct $p'$-elements. Hence the assertion follows by separation
of modular series \cite[Proposition~8.26 and
Theorem~9.12(i)]{CE04}.

The sum of these twists belongs to $kS$, and multiplication by $c$
induces an isomorphism from its summand in $kS$ to $kJc$. The inverse is projection to the
$S$-component times $|J:S|$, by summing the twists. Thus the sum
is a single block $b_S$. For a defect group $D$ in $S$,
$J=S \Norm_J(D)$ by conjugacy in $S$. The twists remain distinct
on the normaliser blocks by Brauer correspondence, and the same
sum after $\br_D$ gives the local isomorphism. Both isomorphisms
commute with conjugation by $\Norm_J(D)$, which acts by inner algebra
automorphisms on $kJc$ and on $k\Norm_J(D)\br_D(c)$. This proves the
claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bcdlinear}]
At weight $0$ use the identity, also for twists. Suppose $j>0$.
First consider $\phi$, $\Frob$ and all isometries. If a power of
$\phi$ on two groups moves a chosen defect group, one can compose
with inner automorphisms separately on the two sides by
Lemma~\ref{lem:bcdcoeff}. These inner corrections preserve the
isomorphism class of
an equivalence between the blocks. In applying Lemma~\ref{lem:jatop}
to obtain the complex for the normaliser, there is no need for a prior
choice of isomorphism between defect groups along a sequence of
reflections.

For odd $d>1$ use
Lemma~\ref{lem:bcdreflection}(1) and Lemma~\ref{lem:bcdliv}.
For $d=1$ each row of the core is already an initial interval.
A core of positive rank is nondegenerate. The inequalities for adjacent runners
are vacuous, and a common shift fills the first $j$ levels.
Thus Lemma~\ref{lem:bcdliv} again applies. For even $d=2h$ use
Lemma~\ref{lem:bcdreflection}(2). At positive rank the initial
intervals give the cuspidal unipotent character of the group on the fixed space.
When the fixed space is not an orthogonal plane use
Proposition~\ref{prop:bccusp} for this character and $j$ negative cycles,
with parameter $|t|$ and sign $(-1)^{j+t}$ in type $\mathsf{D}$, since each cohook changes the form.
For even $d>2$ with a fixed orthogonal plane or a core or cocore of rank $0$
use Proposition~\ref{prop:bcempty}. For $d=2$ the bounds with $h=1$
give rank $0$ in all three towers. At rank $0$ with $d=1,2$
the torus and connectedness check of Proposition~\ref{prop:bcempty}
applies with scalar action $q$ or $-q$ on cocharacters, respectively.
Use Corollary~\ref{cor:dlopposition} directly, with a complex in degree $0$ for $d=1$.
For the connected groups these arguments apply with powers of $\Frob$ and $\phi$
and, for special even orthogonal groups, with improper isometries.

In types $\mathsf{B}$ and $\mathsf{C}$ apply Lemma~\ref{lem:jatop} to the equivalence given
by the reflections. In type $\mathsf{D}$ consider the block projections and the graph
action. If the original core or cocore has unequal rows, take either
full block over the original connected one. Use the corresponding
sequence of reflections in the full tower, with no determinant
condition along the sequence. At its end apply
Lemma~\ref{lem:jaup} to the special group of index $2$ to obtain
the result for the full block, even if it is fixed by determinant.
Then transfer the result back to the original full block.
Finally use \eqref{eq:bcdprojection}. Its Morita bimodule is the
regular bimodule of the full block restricted on the left to the special
group, hence a $p$-permutation bimodule with twisted diagonal vertices.
The projection commutes with $\phi$ and $\Frob$. An improper isometry
acts by conjugation in the full group. Lemma~\ref{lem:jatop}
therefore gives the assertion for the special group including
invariance under the graph automorphism.

For equal rows in type $\mathsf{D}$ use Lemma~\ref{lem:bcdreflection}(3)
to reach a core of positive rank with equal rows as in Lemma~\ref{lem:bcdliv} if $d>1$ is odd,
and the empty cocore if $d$ is even. When $d=1$ the core is
already empty.
At both ends the full block idempotent is that of the special group.
Apply Lemma~\ref{lem:alt-grade} with the determinant on both full
groups. The even component of the minimal complex $K$ gives
a splendid Rickard equivalence of the special blocks. Choose improper
isometries $u_1,u_2$ in the respective normalisers of the defect
groups, using conjugacy of defect groups in the special groups.
For each power of $\phi$ or $\Frob$ one may take the extra
conjugation in the lemma, if required, to be conjugation by $u_2$
on the second group. Multiplication by $u_1$ on the left and
$u_2^{-1}$ on the right gives invariance under simultaneous
conjugation by these isometries.
Apply Lemma~\ref{lem:jatop} to this component and the equivalence
for the special group at the end of the sequence.
For odd $d>1$ the latter is the complex of Lemma~\ref{lem:bcdliv}.
At the empty core or cocore use Proposition~\ref{prop:bcempty}.

Lemma~\ref{lem:bcddiagonal} now adds all proper similitudes on
blocks of the connected groups, since independent inner algebra automorphisms
on the two sides preserve every bimodule complex up to isomorphism.
For an improper similitude first separate off an improper isometry
normalising the defect group. Finally apply Lemma~\ref{lem:jaup}
to the special subgroup of each full group, using the connected
conclusion just proved. A product of these automorphisms and twists fixing a full block
preserves the unique block of the special group covered by that full block, and the
determinant is trivial on the special group. This gives the stated
simultaneous invariance including twists by the determinant.
\end{proof}

\section{Symplectic groups in even defining characteristic}\label{sec:bceven}

The following is a direct argument for the unipotent blocks. It uses the
operators of Section~\ref{gr:11.11} on symplectic spaces in characteristic $2$. Choose the reflections on the fixed space of the
defect group. For odd $d$ adapt the argument of
\cite[Section~9]{ar12102225} by using ordinary characters to obtain a bound. The
result there for symplectic groups assumes that $q$ is odd.

\begin{prop}\label{prop:bceven}
Let $q=2^f$, $p$ odd, $d=\operatorname{ord}_p(q)$,
$h=d/(d,2)$ and $\eta=(-1)^{d+1}$. For even $d$ assume the
bounds \eqref{eq:bcmixed} in Proposition~\ref{prop:bccusp} whenever
the proof gives a cuspidal unipotent character of positive rank.
Then each unipotent block of $\mathrm{Sp}_{2n}(q)$ with abelian defect
admits a normalised splendid Rickard equivalence with its Brauer correspondent
invariant under inner and field automorphisms preserving the defect group
and under $\Frob$.
\end{prop}

\subsection{The fixed space}
Write $G_n=\mathrm{Sp}_{2n}(q)$, including $G_0=1$. For a maximal
Brauer pair $(P,e)$ of such a block $b$, as in the proof of Theorem~\ref{bcnew:main} in Section~\ref{gr:11.12},
\[
 P=(C_{(q^h-\eta)_p})^j,\qquad \Cent_{G_n}(P)=T\times G_m,\qquad
 T=(C_{q^h-\eta})^j,\qquad n=hj+m,\quad j<p .
\]
The block $e$ is the principal block on $T$ times a unipotent
block of defect $0$ on $G_m$. The calculation of the maximal
pair there also applies in ranks below $3$. Indeed the argument
using central defect and rotations of the weight spaces requires only the reciprocal
pairs of weight spaces, the general linear and unitary factors of the centraliser
and the $p'$-order of the inertial quotient. The normaliser acts by inner
automorphisms on $G_m$, so it preserves $e$ and
$\br_P(b)=e$.

Write $\rho$ for the unipotent character of the
block of $G_m$, which exists by \cite[Theorem~9.12(ii)]{CE04}.
Use the ordinary symbol and degree formula for type $\mathsf{C}$
\cite[pp.~466--467]{Carter85}. The symbol of $\rho$
has no removable $h$-hook for odd $d$, or $h$-cohook for even
$d$. Indeed an entry $r+ha$ with $0\le r<h$ contributes
$(q^h-\eta)_p^a(a!)_p$ to the denominator of the degree
divided by $|G_m|_{2'}$. In the numerator the positions
$r+hb$ with $0\le b<a$ on its runner contribute
$(q^h-\eta)_p(a-b)_p$ precisely when occupied. These are
all contributions, by lifting the exponent, using the same row
for odd $d$ and changing rows at each step for even $d$. Thus
no gap is possible. If $d=1$ the rows are initial intervals
and the formula for a single hook in \cite[Theorem~1(a)]{Mal20} gives
zero Harish-Chandra restriction for the stabiliser of a line. This implies
Harish-Chandra cuspidality. Indeed any nonzero proper
Harish-Chandra restriction would have a unipotent constituent
on a factor $\mathrm{GL}_a(q)$ with $a>0$, and every such constituent
lies in the principal series.

\subsection{Reflections at the maximal pair}\label{sec:bcereflect}
Suppose $d>1$. The next step is to check that the calculations of
Section~\ref{gr:11.11} apply here, including those for
ordinary characters. Denote by $F$ the
Harish-Chandra induction adjoining a hyperbolic plane with
trivial character on $\mathrm{GL}_1(q)$, and by $E$ its
biadjoint. In rank $a$ the inducing bimodule has basis the
pairs of a line in the new space and an isometry of the old
space onto the quotient $L^\perp/L$ for that line $L$. The dot
$X$ sums over lines $L'$ opposite $L$ using the canonical isometries
of these quotients with $(L+L')^\perp$, with coefficient
$q^{-a-1}$. The crossing $S$ sums over the other lines of the
same isotropic plane. These maps and the adjunctions are
defined over $\FF_p$ and lift integrally, since $p\nmid q(q-1)$.

The proofs under \emph{Harish-Chandra induction and restriction}
and \emph{A Laurent series with central coefficients} of that subsection use only the
following symplectic calculations. The unipotent radical of the stabiliser of a line has order
$q^{2a+1}$ and acts regularly on the opposite lines, by writing
the last coordinate as one. Distinct perpendicular lines extend
to a symplectic basis, with stabiliser acting on either
quotient as in the stabiliser of a line in the smaller group. The
three relative positions of two lines thus give
$EF=1\oplus1\oplus FE$, using the identity, dot and crossing,
respectively. In a gallery with initial flag $L\subset U$ and
final line $L'$ opposite $L$, the intermediate line of the
product $SX_aS$ is $U\cap(L')^\perp$. This line, together with
$L'$, spans the final plane. The isometry of the perpendicular
quotients is the one for $X_{a+1}$, since in either construction
a vector of $U^\perp$ is changed by an element of $L$ to make
it perpendicular to $L'$. The coefficients are $q^{-a-1}$ and
$q^{-a-2}$, respectively.
Consequently $SX_aS=qX_{a+1}$ for the consecutive dots, and
$(S+1)(S-q)=0$ by counting lines. The braid relation is the
usual relation on flags in dimension $3$. The alternating form in
characteristic $2$ changes only the sign in the representative
interchanging a hyperbolic pair, which still has square in the
averaged group. In particular all these computations hold also
for $q=2$.

Use the following consequences of those calculations.
\begin{enumerate}
\item In characteristic $0$, starting at any irreducible killed
by $E$, the branching graph for iterated induction by $F$ consists of
bipartitions, with each edge adding one box. The first two eigenvalues $\alpha,\beta$ of $X$ have opposite
signs and product $-q^{-1}$. The dot on adding a box of content
$c$ is $\alpha q^c$ or $\beta q^c$ according to the partition. On the first induction the coefficient at the initial line
in $X^2$ is $q^{2a+1}q^{-2a-2}=q^{-1}$, and that in $X$
is zero. Thus the two eigenvalues have product $-q^{-1}$.
Over $\mathbb{C}$ they are real since the isometries for a pair of opposite
lines in the two orders are inverse to each other, so that
$X$ is self-adjoint for the invariant Hermitian form obtained
by taking an orthogonal sum over the lines. The
splitting above gives endomorphism dimension $2^u u!$ on the
$u$th induction. The first two summands give the preceding
endomorphisms and their products with the last dot, the third
their products on either side of the last crossing by
adjunction. As in Section~\ref{gr:11.11}, this gives the Ariki--Koike algebra of level $2$.
Since $\alpha/\beta<0$ and $q>1$, the seminormal rule applies
\cite[(2.4), Theorem~3.14 and Corollary~3.15]{Mathas04}.
\item Write $B_\chi(z)$ for the product of $z$ minus the eigenvalues of the dot
for the addable boxes of the bipartition of an ordinary irreducible $\chi$,
divided by the analogous product for the removable boxes. Its Laurent
coefficients at infinity are integral central characters. More
precisely the component at equal lines of $(z-X)^{-1}$ is
\[
                \frac{1+q^{-1}/B_\chi(z)}{z}.
\]
This is the Schur complement calculation giving \eqref{lsalt:series}, using $q^{2a}/q^{2a+1}=q^{-1}$. Equivalently,
the coefficients on the left are sums over paths ending at the
initial line, weighted by the composite isometry. They are central since
the operator commutes with the old group. The residue at each
addable value is the degree of the constituent divided by the
degree of $F\chi$, by taking normalised trace. In particular
the two proportions on the first induction determine the roots
to simultaneous sign, since they are
$-\beta/(\alpha-\beta),\alpha/(\alpha-\beta)$.
\item In a unipotent series from the cuspidal character of rank $t(t+1)$,
the roots are $q^{s_1},-q^{s_2}$ up to simultaneous sign,
where $\{s_1,s_2\}=\{t,-1-t\}$. Use the computation under
\emph{The rows of a unipotent symbol} in Section~\ref{gr:11.11}.
It requires only the formula for a single hook and the degrees of unipotent characters,
both valid here. The charges are chosen to give ordered row
difference $1$ modulo $4$. The residue formula in (2) first
determines the two roots, and the ratio of the horizontal
to vertical degree at the next step, for first eigenvalue $\alpha$, is
$q^{-1}(q^{-1}\alpha-\beta)/(q\alpha-\beta)<1$,
fixing the orientation of that Young graph. Write $\nu_i$ for
the two partitions, use a sufficiently large common shift $c$,
and take entries $r_{ia}=(\nu_i)_a+s_i+c-a$ for $1\le a\le s_i+c$.
Writing $z_{ia}=(-1)^{i-1}q^{r_{ia}}$, cancellation gives
\begin{equation}\label{eq:bcepoles}
 B_\chi(z)=(z^2-q^{-2c})
     \prod_{i,a}\frac{z-q^{1-c}z_{ia}}{z-q^{-c}z_{ia}}
\end{equation}
up to replacing $z$ by $-z$.
\end{enumerate}

The same argument as under \emph{Reduction and reflection} in
Section~\ref{gr:11.11} now gives the categorifications
for each residue $i\in k^\times$. Indeed all ordinary eigenvalues of the dot
are units by integrality and $\alpha\beta=-q^{-1}$.
The primary summands $F_i,E_i$ lift integrally by grouping
ordinary roots. On each row with sites $\nu_a-a$, the moves
for one residue use disjoint pairs of neighbouring sites since
$d>1$. Each singly occupied pair gives the natural
$\mathfrak{sl}_2$-module. This gives the relations and local
finiteness on reduction by surjectivity of the decomposition map
over $\mathbb{Q}$. The weight, removable minus addable, is minus
the order of the reduced $B_\chi$ at $i$, constant in the block
by (2). Take the dot $X/i$ and crossing $S$ in
\cite[Section~5.2 and Theorem~6.4]{ar0407205}. The reflection on
weight $-\ell$ has term
\[
                  F_i^{(\mathrm{sgn},\ell+a)} E_i^{(1,a)}
                 \quad\text{in degree }-a,\qquad a,\ell+a\ge0 .
\]
The terms are $p$-permutation bimodules with twisted diagonal vertices
by the basis of pairs and \cite[Lemma~5.13]{ar0407205}. Apply
\cite[Theorem~6.4]{ar0407205} also with a commuting right action of
either of the two algebras, as in the proof of Lemma~\ref{lem:bcdreflection}.
This gives the two bimodule homotopies. The isomorphism of centres given
by the equivalence pairs the block summands. For a fixed
source block the summands for the other blocks on the left are contractible
as bimodule complexes. On ordinary characters followed
by decomposition, the reflection acts by the ordinary Weyl
operator. Up to sign it replaces the occupied site in each singly
occupied pair under consideration by the other site of the pair.
The chosen reflections have
$i\in\FF_p^\times$ by (3), so the formulas for the operators and
adjunctions show invariance under $\Frob$ and field automorphisms.

\emph{Restriction to the fixed space.}
Let $s=hj$ and keep $P$ acting on the same summand of dimension $2s$
in every rank at least $s$. Write $\overline B_b$ for the common reduction
of $B_\chi$ for the ordinary characters in $b$. Then
$\overline B_b(z)=\overline B_\rho(q^s z)$ in $k(z)$.
To see this, use the paths ending at the initial line in (2)
to compute the Brauer image of each central
coefficient. Paths not fixed by $P$ contribute zero, by orbit
sums. Every $P$-stable rational line lies in the fixed space,
since $p\nmid q-1$. Thus only the paths ending at the initial line on that space
survive, acting as the identity on the summand of dimension $2s$. Each dot
has the extra scalar $q^{-s}=\pm1$ in $k$. In the resolvent
this replaces $z$ by $q^s z$ and multiplies by $q^s$, giving
the assertion. Here the scalar of a central element modulo
the radical is read on $e$ by the Brauer map, since the
block centre maps unitally to the centre of the centraliser block after
multiplication by $e$. The same argument applies to any number
of the torus factors in place of $j$.

A reflection at $i$ on the fixed space can consequently be
made at $q^{-s}i$ in the tower of the groups $G_n$ with the same $\ell$.
At the maximal pair it replaces $e$ by the product of the same block of the torus
with the reflected block of defect $0$. The proof of this assertion takes place in the
split Grothendieck group of $p$-permutation bimodules. In the Brauer tensor
formula at $\DD P$ the fixed points on the basis for induction
give a line fixed pointwise by $P$ and an intertwining
isometry of the quotient. The embedding in the smaller group
is therefore determined up to conjugacy, with the same orthogonal complement
of the fixed space. Conversely adding a trivial plane determines the larger
embedding. This holds at each step, in either direction.
The fixed basis gives the regular $kT$ tensored with the
induction bimodule on the fixed space, and the dot is the smaller dot times $q^{-s}$.
Thus the primary projectors give precisely the desired
smaller primary parts. A restriction below the rank $s$
gives zero.

For divided powers, in the split Grothendieck group over
$\mathbb{Q}$ divide the ordinary power class by the factorial,
by \cite[Proposition~3.5 and Lemma~5.13]{ar0407205} and adjunction.
This avoids needing exactness of the Brauer construction on
images of maps. After multiplication by the idempotent $e$ on the source, the alternating sum at
$\DD P$ is therefore the regular bimodule of the principal block of $T$ tensored with
the alternating sum for the reflection on the block
of defect $0$. The latter is nonzero at the reflected block, since it
is a shifted equivalence of matrix algebras. Thus the reflected
block of the larger group has the indicated centraliser block at $P$. The order of
a defect group is unchanged by a splendid Rickard equivalence, so this is a maximal pair.

The field automorphism and the Galois action on coefficients fix $\rho$
and every unipotent character occurring in $F^a\rho$ for $a\ge0$.
Indeed the cuspidal unipotent character in its rank is unique,
and unipotence and cuspidality are preserved, by induction of the trivial
characters of tori and Harish-Chandra
restriction. From there the ordinary eigenvalues of the dot distinguish
the additions at each step and are rational. This argument
uses the ordinary operators even when $d=1$. Thus $e$
is preserved after composing the field automorphism with a conjugation,
and the block is fixed by uniqueness. The conjugations may be chosen
separately on the two sides of a reflection since inner automorphisms
preserve the isomorphism class of a bimodule.

\subsection{Choice of the symbol on the fixed space}
It suffices to consider $j\ge2$ by Section~\ref{sec:cyclic}.
Apply the argument with runners in the proof of Lemma~\ref{bo:two} to $\rho$ alone. For $d>1$, after each reflection the new character is unipotent of defect $0$ by the ordinary action and preservation of the order of a defect group. For $d=2h$ the calculation in part (b) of that lemma uses just the cocore. The $2h$ runners have fixed total height and a fixed number $M$ of odd heights. These determine the orbit, so the procedure gives initial intervals of length difference $M-h$, giving the cuspidal symbol of rank $t(t+1)$ with $2t+1=|M-h|$.
For $t=0$ use Proposition~\ref{prop:bcempty}, and otherwise
Proposition~\ref{prop:bccusp} since $2t<h$. Lemma~\ref{lem:jatop}
transfers the assertion back along the reflections.

For $d=h>1$ odd the two rows have disjoint residues. On each
row independently the reflections give adjacent interchanges
and the end interchange with opposite shifts by one. Thus one
may translate its $h$ runner counts by any integral vector
of sum zero. For runner $a$, $0\le a<h$, translate by
$M(a-(h-1)/2)$ on row $1$ and twice this on row $2$, with
$M$ sufficiently large. Choose the common shift $c$ a large
multiple of $h$. The resulting unipotent character of defect $0$,
still denoted $\rho$, has a symbol in which successive counts
increase by at least $j-1$ on each row, with at least $j$ beads per runner.
The differences between the counts on rows $1$ and $2$ have
range (maximum minus minimum) greater than $4jh$. Now use the reflected
block of the larger group and the corresponding new $m$.

\subsection{A bound on the dimension of the endomorphism algebra for odd \texorpdfstring{$d$}{d}}\label{sec:bcebound}
Let $d=h$ be odd, including $h=1$, in which case the construction uses the original maximal pair.
In $K=G_{m+hj}$ consider
\[
 A=\mathrm{GL}_h(q),\qquad L=A^j\times G_m,\qquad
 J=((A\rtimes C_2)\wr\mathfrak{S}_j)\times G_m.
\]
Each copy of $A$ acts on a pair of mutually dual totally isotropic spaces.
Interchanging them acts by inverse transpose and preserves the form in
characteristic $2$. The weights of $P$ on a pair form
two distinct Frobenius orbits since $-1\notin\langle q\rangle$ modulo
$p$. The kernel common to the weights on a pair distinguishes it.
Consequently $\Norm_K(P)\le J$. Let $f$ denote the product of the
principal blocks of the copies of $A$ and the block of $\rho$.
Then $kJf$ is one block. Indeed $kJf$ restricted to $L\times L$
is the sum of the bimodules $kLf\,x$ for $x\in J/L$, where one may
choose a representative of each coset in $\Norm_J(P)$ since $J=L \Norm_J(P)$.
These are indecomposable and pairwise nonisomorphic by their vertices.
Indeed $\Cent_J(P)\le L$, so if the graphs of two such representatives
are conjugate under $L\times L$ the representatives lie in the same
coset. The left action of $J$ permutes the summands transitively.
Any decomposition as a $J\times J$-module would therefore partition
these isomorphism classes into invariant subsets by Krull--Schmidt.
Thus $kJf$ is indecomposable.
This is the Brauer correspondent at $J$, since
$\br_P(f)=e$ and the index of $L$ is prime to $p$.

Let $Y$ be the bimodule for Harish-Chandra induction from $kLf$
to $kKb$, adding one $A$ at a time. After $u$ steps project
on $G_{m+hu}$ to the block $b_u$ whose Brauer image contains
the product of the principal blocks of the $u$ tori and
the block of $\rho$. Such a block exists uniquely by
orthogonality and the sum of the Brauer images. In particular
$b_j=b$. The claim is
\begin{equation}\label{eq:bcebound}
                    \dim\End_{kK}(Y)\le 2^j j!\dim kLf .
\end{equation}
Lift to a splitting modular system. The bimodule is a summand
of the group algebra by multiplication by the commuting block
idempotents and unipotent averages as in \cite[Section~9.1]{ar12102225}.
The dimension of the endomorphism algebra on the left is therefore the squared
norm of the ordinary character induced from the regular character
of the block of $L$, with these block projections.
For $h=1$ all initial constituents are cuspidal, including
$\rho$. Omitting the intermediate and final projections can only increase
multiplicities, and the Harish-Chandra Mackey formula
then gives exactly the right side. Only the $2^j j!$ relative
signed permutations contribute and each fixes the regular
character of the block of $L$. This proves \eqref{eq:bcebound} for $d=1$.

Suppose $h>1$. The principal block of $A$ has unipotent
characters labelled by the $h$ hooks, of degrees $v_a$ for
$0\le a<h$ in the order $(a+1,1^{h-a-1})$. The other
characters are cuspidal and occur in distinct dual pairs of
common degree $v_\tau$, indexing the pairs by $\tau$.
Use \cite[Theorems~(5D) and~(7A)]{FS82}, as in \cite[Section~8]{ar12102225}.
The unipotent characters here have empty $h$-core. Every nontrivial
$p$-element in the dual group acts irreducibly since $q$ has order $h$
modulo $p$, and its inverse has a different orbit since $h$ is odd.
The corresponding character of the torus is in general position, and
the torus stabilises no proper nonzero rational subspace. Thus the
Deligne--Lusztig character is irreducible up to sign and gives a cuspidal
character by \cite[Corollary~5.18 and Theorems~6.8 and~8.3]{DL76}.

\emph{The cuspidal characters of $A$.}
Choose one character of each dual pair. On ordinary characters one
can replace any occurrence of the other by this one, since
Harish-Chandra induction is independent of the parabolic with
the given Levi and the two spaces may be interchanged. Combine
the chosen cuspidal factors by ordinary Harish-Chandra induction
in a single linear group $\mathrm{GL}_{ah}(q)$, where $a$ counts
these factors. For an irreducible constituent $\xi$ there and
a unipotent character $\lambda$ of $G_u$, the character
\[
             [\xi,\lambda]=
 R^{G_{u+ah}}_{\mathrm{GL}_{ah}(q)\times G_u}(\xi\boxtimes\lambda)
\]
is irreducible and these labels are orthogonal. In the
Harish-Chandra Mackey formula a nonidentity double coset
would move some of the cuspidal characters from the general linear
group to the symplectic factor, or replace them by their duals.
The first is excluded by disjoint cuspidal supports, the second by the choice of only one character
of each dual pair. More explicitly, on the two flags a linear
space in the common refinement either stays in the linear
space, meets its dual, or enters the remaining symplectic
quotient. In the second case the constituents on a nonzero
subquotient must be contragredient. In the third case a constituent
of the Harish-Chandra restriction of a unipotent character to a general linear factor
would have to occur in the induction of some of the chosen cuspidal
characters. Both scalar products vanish.
The same argument shows orthogonality for different numbers
or multisets of the chosen cuspidal characters. Thus in an induction
path one may group these factors at every step. By transitivity,
adjoining a hook acts on $\lambda$ alone, and adjoining a
cuspidal character acts by Harish-Chandra induction on $\xi$ alone.

The rational function for $[\xi,\lambda]$ equals $B_\lambda(z)$
up to $z\mapsto-z$. Indeed fixing $\xi$ commutes with adjoining
a trivial line and gives the same branching graph. At its
initial cuspidal symbol the combined character is killed by
$E$, by Mackey since the additional cuspidal characters are
characters of $\mathrm{GL}_h(q)$ with $h>1$. The proportions of the ordinary degrees in
each branching are unchanged. In fact
\[
 \frac{[\xi,\lambda](1)}{|G_{u+ah}|_{2'}}
    =\frac{\xi(1)}{|\mathrm{GL}_{ah}(q)|_{2'}}
             \frac{\lambda(1)}{|G_u|_{2'}}
\]
by the parabolic index. The two roots are consequently the
same up to common sign by (2) of Section~\ref{sec:bcereflect}.
The ratio of the degrees for horizontal and vertical additions is also
unchanged, so the labelling agrees for the first two steps.
This determines all later labels. In the order by inclusion on pairs of
partitions the nonempty diagrams with a unique predecessor are
rectangles in a single component. They form two disjoint copies of
the product of two chains, with the two directions distinguished
by the second step. Every pair of diagrams is the union of the
rectangles it contains.

\emph{The unipotent paths.}
The unipotent symbols $\lambda$ along a path are obtained from
$\rho$ by adding boxes on its two partitions. Use the
following branching rule. Adjoining a unipotent hook uses the
multiplicity space of that hook in the induction of $h$
trivial lines. On the last $h$ steps the type $\mathsf{A}$ Hecke
subalgebra is generated by the operators $S$ on consecutive steps, since varying
the intermediate flags of the added space is precisely the
action of the Hecke algebra on the flags of that space. Restriction to the tensor product of
the Ariki--Koike algebra on the preceding steps with this
Hecke algebra has the same multiplicities as restriction from
the wreath product at parameter $1$. Indeed deform
the two roots to $1,-1$ and the Hecke parameter to $1$, keeping
the roots real of opposite signs and the Hecke parameter positive.
By \cite[(2.4)]{Mathas04} the algebras remain split semisimple,
so the Tits deformation theorem preserves the multiplicities on restriction
at every rank. The labels agree at $1$ since the two signs distinguish the
first boxes and the crossing acts by $q$ in a row and $-1$ in a column,
so the argument with rectangles fixes the other labels. The same argument
with one partition gives the ordinary branching rule for the symmetric group.
For the wreath product, separate the two signs of the
base group. When $h_1+h_2=h$ boxes are added, the added
symmetric group character is induced from the two skew
characters on $h_1,h_2$ letters, by the ordinary branching
rule on the two sign spaces.

After projection to $b_u$ the reduction of the rational function
must equal that of $\rho$ by the calculation with paths ending at
the initial line, since $q^h=1$ in $k$. Use the same shift $c$ throughout. By
\eqref{eq:bcepoles}, the divisor of this function depends on the numbers
of beads on the runners through their cyclic first differences. The two residue cycles
are disjoint. Thus each row has the same counts as for $\rho$
up to an additive constant, possibly after interchanging the
two rows because of the common sign. The interchange is
impossible, since at most $jh$ moves of one box each were made and
the initial difference vector had range greater than $4jh$.
Indeed a single move changes each runner count by at most $1$.
If the first row had reached the initial counts of the second
row up to a constant, the initial difference vector would have
range at most $2jh$.
Without interchange the constants vanish by the common row
lengths. Thus every unipotent step adds all $h$ boxes in
one row, since the number added in each is a multiple of $h$.
Consider the bead move of \cite[Lemma~9.1.5]{ar12102225}
in this situation. Number the runners by the finite entries
modulo $h$ and the levels on a runner from $0$.
Before the step every bead on a runner $a<h-1$ has level
strictly less than the first vacant level on runner $a+1$.
Indeed initially the two counts differ by
at least $j-1$, and at most $j-1$ preceding moves of a bead
by $h$ have been made in total. Each such move increases the
last occupied level or decreases the first vacant level
on the relevant runner by at most one.

Order the $h$ box additions along a path. The initial and final
runner counts agree, so there is one move from
each runner to its successor. The first goes from $h-1$ to
$0$, say from level $v$ to level $v+1$. For any other move,
if its source was originally vacant, the preceding runner
must already have sent a bead at that level. If its source
was originally occupied, the bead on the next runner must already have
moved away from that level. Thus the moves proceed from the two ends,
at level $v+1$ from the left and level $v$ from the right.
The net effect is a single move from level $v$ to level $v+1$
on one runner $a$. This proves the induction. Between the two
sites precisely the $h-1-a$ sites on the higher numbered runners
were occupied, by the same separation of levels. The skew
diagram is a hook with leg $h-1-a$ and arm $a$, giving
multiplicity $1$ for hook $a$ and zero for the others.
Indeed the occupied intervening sites come first and are
consecutive, followed by the $a$ vacant sites. In the ordered
list of entries the increases are therefore $a+1$ followed
by $h-1-a$ increases of $1$.

Let $l_a,n_\tau$ count the hooks and the chosen cuspidal characters
in a tuple of inducing characters, with sum $j$. The constituents
after induction determine these counts by the sizes of the quotient
partitions on the runners and the cuspidal support in the general linear group. For a fixed order of the factors
the sum of squares of the path multiplicities on runner $a$
is at most $2^{l_a}l_a!$. Indeed if $u$ bead steps occur
on one row and $l_a-u$ on the other, the paths give standard
tableaux on the two resulting partitions with an interleaving.
Hence the sum without block projections is
\[
           \sum_{u=0}^{l_a}\binom{l_a}{u}^2u!(l_a-u)!
                    =2^{l_a}l_a!.
\]
On the cuspidal part omitting the block projections gives squared norm
$\prod_\tau n_\tau!$ by the Harish-Chandra Mackey formula for the general linear group.
The number of orderings including the two dual choices is
$j!2^{\sum n_\tau}/(\prod l_a!\prod n_\tau!)$. All these
orders are bounded coefficientwise by allowing all such moves
on the runners and omitting the projections in the general linear group. In the regular character
the multiplicity of the inducing character for each choice is
$\rho(1)\prod_a v_a^{l_a}\prod_\tau v_\tau^{n_\tau}$.
Multiply this by the number of orderings before taking
the square. Thus the total squared norm
is at most
\[
 \rho(1)^2(j!)^2
 \sum_{\sum l_a+\sum n_\tau=j}
       \prod_a\frac{(2v_a^2)^{l_a}}{l_a!}
       \prod_\tau\frac{(4v_\tau^2)^{n_\tau}}{n_\tau!}
              =2^j j!\dim kLf .
\]
This proves \eqref{eq:bcebound}.

\subsection{The Green correspondent}
\begin{proof}[Proof of Proposition~\ref{prop:bceven}]
Suppose $d$ is odd. Take the Green correspondent $X$ of
$kKb$ on $K\times J$ at $\DD P$. The normaliser of this
graph in $K\times K$ is contained in $J\times J$.
The regular bimodule $kJf$ is a summand of $kK$ on restriction
to $J\times J$. It has vertex $\DD P$ and Brauer construction
$k\Cent_K(P)e$ there, since $\Cent_K(P)\le L$. It can therefore occur
only in the restriction of $kKb$, by orthogonality of the Brauer
images of the blocks of $K$. Green correspondence through
$K\times J$ now shows that $kJf$ is a summand of the restriction
of $X$ to $J\times J$. Thus $Xf=X$ and the action of $kJf$ on
$X$ is faithful. Moreover $X$ generates the projective left
$kKb$-modules since $kKb$ is a summand of its induction back
to $K\times K$.

The restriction of $X$ to $K\times L$ is indecomposable.
Indeed its indecomposable summands are conjugate up to
isomorphism by normality and the fact that $|J:L|$ is prime to $p$. To see this,
induce the restriction back. The result contains $X$ as a summand
since the index is prime to $p$. By Krull--Schmidt the induction
of one indecomposable summand already contains $X$. Restricting
this induction gives
a sum of translates, containing the restriction of $X$. Since $J=L \Norm_J(P)$,
the translates of a summand with vertex $\DD P$ again have
that vertex up to $K\times L$-conjugacy, by using the same
conjugation in the first factor. But the entire restriction
of $kKb$ has at $\DD P$ the indecomposable centraliser
bimodule $k\Cent_K(P)e$, so there is only one such summand.
The bimodule $Y$ also contains it. Indeed the averages over the
unipotent radicals have Brauer image $1$, since each has trivial intersection
with $\Cent_K(P)\le L$ and hence order congruent to $1$ modulo $p$,
and all intermediate block idempotents have Brauer images acting as
the identity on $e$. Hence the restriction of
$X$ is a summand of $Y$. This gives
\[
      \dim kJf\le \dim\End_{kK}(X)\le\dim\End_{kK}(Y)
                   \le 2^j j!\dim kLf=\dim kJf .
\]
Thus $X$ gives a splendid Morita equivalence.

Compose field automorphisms with conjugations in each $A$
to preserve the chosen cyclic Sylow subgroup. This preserves $L,J,f$ and
stabilises $X$ up to isomorphism by uniqueness, as does
$\Frob$. On $L$ use the same invariant complex for cyclic defect
on each copy of $A$ and the regular bimodule of the block
of defect $0$ on the fixed space. This tensor product is normalised
and invariant also under $\Norm_J(P)$, using signed permutations
of complexes and invariance under inverse transpose on the
copies of $A$ followed by suitable conjugations.
Apply Lemma~\ref{lem:jaup} since $|J:L|=2^j j!$ is prime to
$p$, and then Lemma~\ref{lem:jatop} to $X$ and the preceding
reflections. This completes the proof.
\end{proof}

\subsection{Rank \texorpdfstring{$2$}{2} and the exceptional multiplier}
In rank $2$ with $q>2$ Corollary~\ref{cor:spfour}
includes the exceptional graph automorphism. For $q=2$
use $\mathrm{Sp}_4(2)\iso\mathfrak{S}_6$ as in the proof of
Theorem~\ref{th:bcjordan}.

The exceptional multiplier in ranks at least $3$ occurs at
$\mathrm{Sp}_6(2)$ \cite[Chapter 5, Table 1]{ar12116350}.
By the calculation with \texttt{2.S6(2)} in
Section~\ref{gr:11.12} using \cite{CTblLib,GAP}, the only
faithful block of defect at least $2$ at an odd prime is
block $5$ at $p=3$, of defect $4$, with nonabelian defect
groups. All remaining faithful cases have cyclic defect.

\subsection{Consequences for minimal counterexamples}\label{sec:bccombine}

\begin{lem}\label{lem:bcspinunip}
Let $q$ be odd, $p\nmid 2q$ and $n\ge3$. Then Proposition~\ref{prop:bcdlinear} applies also to unipotent blocks of $\mathrm{Spin}_{2n+1}(q)$ and its simple quotient, with the same hypotheses.
\end{lem}
\begin{proof}
Let $J=\mathrm{SO}_{2n+1}(q)$ and $L=\Omega_{2n+1}(q)$. In the unipotent case of the calculation of the spinor norm in Section~\ref{gr:11.8}, the spin kernel acts trivially. The block $b$ on $L$ has a covering unipotent block $c$ on $J$. Indeed a unipotent character in the spin block has trivial central character and descends to a constituent of the restriction of a unipotent character on $J$, by compatibility of the unipotent series with central isogenies \cite[Proposition~15.9]{CE04}. The nontrivial character $\theta$ of $J/L$ sends $c$ to a different block. The two labels in the dual symplectic group are $1,-1$, distinct semisimple $p'$-elements.

Consider the subgroup of index $2$. The sum $c+\theta(c)$ is an idempotent of $kL$ fixed by $J$, primitive among $J$-invariant central idempotents of $kL$, by primitivity of $c$ and the interchange. It is a single block of $L$. Otherwise $b$ and its distinct conjugate would give a single covering block by Fong--Reynolds correspondence with inertia subgroup $L$. Hence $b=c+\theta(c)$ and
\[
            kLb\longrightarrow kJc,\qquad x\longmapsto xc
\]
is an isomorphism. Indeed the fixed algebra of $\theta$ on the two summands interchanged by it projects isomorphically onto the first.

The corresponding Morita bimodule is the regular block bimodule restricted on one side to $L$, hence splendid. Every automorphism of $L$ extends to $J$ by inner-diagonal and field automorphisms. If a pair of group and coefficient automorphisms fixes $b$, it fixes $c$, since it preserves the unipotent series and the other covering block is in the series of $-1$. Thus the isomorphism commutes with the action of this pair. The blocks have common defect by the construction for index $2$. Apply Lemma~\ref{lem:jatop} with Proposition~\ref{prop:bcdlinear} on $J$, and inflate through the spin kernel when required.
\end{proof}

\begin{cor}\label{cor:bcevenall}
Let $q$ be even. For the simple quotients $\mathrm{Sp}_{2n}(q)$ in rank $n\ge3$ the following assertions hold.
\begin{enumerate}
\item At odd primes condition~\eqref{eq:strong} holds for all blocks with
abelian defect groups of quasisimple groups with this simple
quotient and $p'$-centre.
\item For odd $p$, a minimal counterexample to \eqref{eq:strong} in the sense of Theorem~\ref{th:main} with this simple quotient is excluded for $d=\operatorname{ord}_p(q)$ odd or $d=2$, independently of the results on type $\mathsf{A}$. For even $d>2$ the same exclusion follows from the bound of Proposition~\ref{prop:bceven} alone.
\end{enumerate}
\end{cor}
\begin{proof}
For $p=2$ use Theorem~\ref{th:two}. The exceptional multiplier was considered above. For odd $p$ any nonidentity semisimple element of the dual group is contained with its algebraic centraliser in a proper Levi, by the first case of Theorem~\ref{th:bcjordan}. The resulting element in the smaller group there is the identity.
For the unitary factors use Theorem~\ref{th:gudirect} where
necessary, as in the proof of Lemma~\ref{lem:bcdeterminants}.
The estimate for even $d>2$ in Proposition~\ref{prop:bceven}
is proved in Corollary~\ref{cor:r5cuspidal}.
For (1) use Theorem~\ref{th:bcjordan} and, when $p=3$, Corollary~\ref{cor:bcjordanfree}. For (2) use Corollary~\ref{cor:bcjordanminimal} directly. Thus one needs only the unipotent result, given by Proposition~\ref{prop:bceven}. When $d=2$, $h=1$, so $2t<h$ allows only $t=0$. For the empty cocore Frobenius acts by opposition, so use Corollary~\ref{cor:dlopposition}. For $p=3$ the only orders are $1,2$.
\end{proof}

For odd $q$ the same reasoning excludes the unipotent case for a minimal counterexample in types $\mathsf{B},\mathsf{C}$ under the hypotheses of Proposition~\ref{prop:bcdlinear}, by Lemma~\ref{lem:bcspinunip} in type $\mathsf{B}$. The extra multiplier at $\Omega_7(3)$ introduces no noncyclic faithful case for odd $p$. In fact when $3$ divides the order of the centre the eligible primes dividing the order are $5,7,13$, each to the first power. In defining characteristic for the usual covers the blocks of positive defect have full defect \cite[Section~8.5]{Humphreys} and the Sylow groups are nonabelian. Thus, in the remaining cases in nondefining characteristic, Corollary~\ref{cor:bcjordanminimal} leaves the nonidentity quasi-isolated elements of Theorem~\ref{th:bcjordan}.

\section{Reduction to isolated semisimple elements}\label{sec:isolevi}
The following is a version of the reduction to proper Levi subgroups for arbitrary root systems, using the choice of parabolic subgroup in Lemma~\ref{dnew:angle}(i). For a minimal counterexample the hypothesis on smaller groups applies directly to a block of the Levi subgroup.

Let $\mathbf{G}$ be simple and simply connected with Frobenius $F$ over $\FF_q$, allowing a diagram automorphism. Write $S=\mathbf{G}^F$ and assume that $S$ is perfect, $S/\Zent(S)$ is nonabelian simple and $\Zent(S)=\Zent(\mathbf{G})^F$. Fix $Z\le \Zent(S)$, write $G=S/Z$ and let $p\nmid q$. Let $b$ be a block of $G$ with abelian defect group $P$, and fix an admissible subgroup of $\mathcal{A}(G,b,P)$. Suppose that its group automorphisms lift to $S$, preserving $Z$, as compositions of inner-diagonal, diagram and field automorphisms commuting with $F$. In particular no assertion is made here about an exceptional graph automorphism interchanging root lengths.

Let $\hat b$ be the block dominating $b$. Let $s$ be a rational semisimple $p'$-element of the dual group corresponding to $\hat b$ and write
\[
 B=\Cent_{\mathbf{G}^*}(s),\quad
 \mathbf{L}_0^*=\Cent_{\mathbf{G}^*}(\Zent^\circ(B^\circ)).
\]
The element $s$ is isolated if $\mathbf{L}_0^*=\mathbf{G}^*$. This is equivalent to $B^\circ$ lying in no proper Levi. Indeed a Levi containing $B^\circ$ has connected centre centralising $B^\circ$, hence contained in it by considering a maximal torus of $B^\circ$. Thus this Levi contains $\mathbf{L}_0^*$.

\begin{thm}\label{th:isolevi}
Assume \eqref{eq:strong} for all blocks of abelian defect of order at most $|P|$ in groups of index over their centre strictly less than $|G:\Zent(G)|$. Suppose $\mathbf{L}^*$ is a proper $F^*$-stable Levi containing $B^\circ$, normalised by $B^{F^*}$.
Assume its choice is equivariant under rational conjugacy, the induced dual automorphisms and $s\mapsto s^p$. Let $\mathbf{L}$ be a dual Levi subgroup and write
\[
 L=\mathbf{L}^F,\qquad N^+=\Norm_S(\mathbf{L},e_s^L),\qquad D=N^+/L .
\]
Then a normalised splendid Rickard complex for $b$ and its Brauer correspondent invariant under the given admissible subgroup exists in each of the following cases.
\begin{enumerate}
\item $D$ is cyclic.
\item $\mathbf{L}^*=\mathbf{L}_0^*$ and $p\nmid q^2-1$.
\end{enumerate}
In particular, for the choice $\mathbf{L}_0^*$ a minimal counterexample to \eqref{eq:strong} in the sense of Theorem~\ref{th:main} for which $s$ is not isolated requires type $\mathsf{D}_{2m}$, $m\ge2$, with noncyclic $D$ and $p\mid q^2-1$.
\end{thm}

\begin{proof}
The dual relative Weyl group calculation, as in \cite[Section~2.10]{ar201004468}, extending \cite[(7.1)]{ar151104714} to this choice of Levi subgroup, gives
\[
                 D\simeq B^{F^*}/(B^{F^*}\cap\mathbf{L}^*).
\]
In particular $D$ is abelian of order prime to $p$. Indeed, lift $s$ to a semisimple $p'$-element in the simply connected cover of $\mathbf{G}^*$ and take the commutator with a lift of an element of $B$. This gives a homomorphism into the finite centre, with image of exponent dividing the order of the lift of $s$. Its kernel is $B^\circ$ by connectedness of the centraliser of the lift. The centres of simple simply connected groups are cyclic on geometric points except possibly in type $\mathsf{D}_{2m}$.

By the regular embedding argument of Proposition~\ref{prop:bccomparison} the automorphism $\Frob^a$ takes the rational series of $s$ to that of $s^{p^a}$ for exponent $a$. The argument there only uses the connected centre of the target of the embedding, the corresponding Levi subgroup in that group and the sum over rational lift classes.
The group automorphism acts by the inverse dual isogeny on
rational classes \cite[Section~2.9]{ar201004468}, with
inner-diagonal automorphisms preserving them. Since the pair
preserves $\hat b$, apply the rational conjugacy argument of
Section~\ref{gr:12.5} to the image of $s^{p^a}$. By equivariance of
$\mathbf{L}^*$ the same corrections can be made by rational conjugation
and a lift of the relative Weyl element. The resulting pair fixes
$\mathbf{L}$ and $e_s^L$. For $\mathbf{L}_0^*$ equivariance follows
from $\Cent_{\mathbf{G}^*}(s^{p^a})=B$.

\emph{The choice of parabolic subgroup.}
Choose the parabolic $\mathbf{L}\mathbf{U}$ of Lemma~\ref{dnew:angle}(i). For a $p$-subgroup $Q\le L$ and a nonzero weight $\alpha$ of $\Zent^\circ(\mathbf{L})$ write $m_\alpha=\dim(\operatorname{Lie}(\mathbf{G})_\alpha)^Q$. Let $u=q^{-1}F_*$ on the real cocharacter space of $\Zent^\circ(\mathbf{L})$. For each orbit $O$ of such weights under $\alpha\mapsto\alpha\circ u^{-1}$ choose $\alpha_O\in O$ and let $\theta_O$ be the least $\theta\in[0,\pi]$ for which $\alpha_O$ is nonzero on the $2\cos\theta$-eigenspace of $u+u^{-1}$. The calculation in the proof of that lemma gives
\begin{equation}\label{eq:isodeg}
 d_Q=\dim \Cent_{\mathbf{U}}(Q)-\dim \Cent_{\mathbf{U}\cap F(\mathbf{U})}(Q)
        =\sum_O m_{\alpha_O}|O|\,\frac{\theta_O}{2\pi}.
\end{equation}
In particular replacing $\mathbf{U}$ by its image under any of the group automorphisms just obtained preserves $d_Q$ for the same $Q$. This includes conjugation by $N^+$. The coefficient automorphism leaves the degrees unchanged.

\emph{Extending the action to the normaliser.}
For cyclic $D$ use \cite[Assumption~2.25 and Theorem~2.26]{ar201004468}. For the second case with noncyclic $D$ use \cite[Theorem~2]{IsoRuh}, which requires precisely the minimal Levi containing $B^\circ$ and $p\nmid q^2-1$ here. In each case the cohomology in the dimension of the variety extends to a bimodule inducing a Morita equivalence on the series. Take the block $c^+$ corresponding to $\hat b$, a block $e$ of $L$ covered by $c^+$, $N=(N^+)_e$ and $c=c^+e$. As in Proposition~\ref{prop:jatransfer}, multiplication by $e$ gives the Morita bimodule $Y$ for $\hat b,c$.

Let $U$ be the summand for $\hat b,e$ of the reduced complex of the cover on $S\times L$. For $Q\le L$ a $p$-group, the Brauer construction $U(\DD Q)$ has cohomology concentrated, as in the proof of Proposition~\ref{prop:jatransfer}, in degree \eqref{eq:isodeg}.
The result used there is \cite[proof of Theorem~7.6, Step 1]{ar151104714} on the complex before extending the right action. It only uses regularity for the series in the centralisers. The condition on vertices and equality of degrees give full faithfulness of cohomology in degree $d_1$ on direct sums and summands of the right translates by $N$, by the tensor and adjunction argument there. Induce to $N$ and split off the summand with cohomology $Y$. The two identities follow as in Proposition~\ref{prop:jatransfer} using $p\nmid|N:L|$. This gives a splendid complex $X$ with restriction homotopy equivalent to $U$ and a common defect group $\widehat P\le L$ of $\hat b,c,e$. Conjugating the Levi subgroup if necessary, one can arrange that its image is $P$.

Before projecting to the series and blocks one may take the cohomology over the prime field and extend scalars. After conjugation to preserve the series and the Levi subgroup, the summand for $\hat b$ is invariant by independence of the parabolic \cite[Theorem~2.27]{ar201004468}. The blocks of $L$ occurring in it form the $N^+$-orbit of $e$. Compose with conjugation by an element of $N^+$ to preserve $e$. The two images of $Y$, before and after applying this pair of automorphisms, now have isomorphic restrictions to $S\times L$. Inducing this restriction back gives the sum of the twists of $Y$ by characters of $N/L$ since this group is abelian of order prime to $p$. By indecomposability and Krull--Schmidt, the image of $Y$ is therefore isomorphic to $Y$ with the right action twisted by a character of $N/L$, with $c$ twisted accordingly. Full faithfulness gives the corresponding homotopy equivalence for $X$. Here include the translates for both unipotent radicals in the full faithfulness argument since \eqref{eq:isodeg} holds for both. The twist is trivial on $L$, so the pair still fixes $e$. As $\widehat P$ is a defect group of $e$, a final conjugation in $L$ fixes $\widehat P$. As in Proposition~\ref{prop:jatransfer}, apply the Brauer construction at $\DD \Osub_p(Z)$ followed by coinvariants and take fixed points of the $p'$-part of $Z$. This gives a splendid Rickard complex for the two blocks of $G$ and $N/Z$ with the same twists on the right. This does not require $\widehat P$ to be abelian.

\emph{Minimality.}
The claim is that if a lift of the indicated form induces an inner
automorphism of $S$, then its action on rational Levi subgroups
is that of this inner automorphism. In a pinning write $F=\delta F_q$
with $\delta$ a diagram automorphism and $q=\ell^a$. Work on
geometric points, allowing inverse powers of field automorphisms.
Composing with the inverse inner automorphism gives an automorphism
$\psi$ fixing $S$ pointwise. It stabilises both pinned opposite Borels.
Indeed in either rational unipotent radical the coordinates for all the simple roots can
be $1$, by Lang's theorem on the connected subgroup generated by
the nonsimple root groups. Such an element lies in only that
Borel. By Bruhat decomposition a different Borel would, after
conjugation by the first Borel, omit a simple root by a descent
of a nonidentity Weyl element, whereas conjugation by the first
Borel leaves all these coordinates nonzero.

Thus $\psi$ preserves the pinned torus. For split $F_4(q)$
with $q$ even, the same argument also excludes a lift involving
an odd power of the special isogeny. Indeed this would permute
the independent rational coordinates for the simple roots nontrivially.
For the isogenies in the hypothesis, $\psi$ permutes these coordinates,
multiplying by nonzero constants and raising to a common
$\ell^j$-power. For an orbit of
$\delta$ of length $r$, Lang's theorem as above realises all
rational coordinate tuples
$(x,x^q,\ldots,x^{q^{r-1}})$, $x\in\FF_{q^r}$, independently of
the other orbits. Hence $\psi$ preserves each orbit. If a coordinate
moves $t$ steps forward, then $c x^{\ell^j}=x^{q^t}$ on this
field, so $c=1$ and $j\equiv at\bmod ar$. It follows that
$j=am$ and the permutation is $\delta^m$ on every orbit.
Now $\psi F^{-m}$ is inner by a torus element trivial on all
simple roots, hence is the identity.

On $L/Z$ take the subgroup generated by the pairs obtained after these conjugations, $\mathcal{I}(L/Z,P)$ and conjugations by $\Norm_{N/Z}(P)$. The characters of $N/L$ are trivial on $L$. This subgroup is admissible. Indeed the generators lift, before the character twist, to pairs preserving $\mathbf{L},e_s^L$ with image on $G$ in the original admissible group. The image in $\operatorname{Out}(G)$ of the products acting trivially on coefficients has order prime to $p$. In the kernel of the map to this outer automorphism group the lift on $S$
is inner by perfectness. By the preceding observation the lift
on geometric points is this inner automorphism times a power of $F$.
Since $F$ preserves $\mathbf{L}$ and is the identity on $S$, the
conjugating element belongs to $N^+$. Thus the image of this kernel
in $\operatorname{Out}(L/Z)$ has order dividing $|D|$.
This proves admissibility, including for products for which the individual coefficient exponents were nonzero.

The subgroup $L$ is proper in $S$. Otherwise every element
of $\Zent^\circ(\mathbf{L})$ centralises $S$. The preceding argument
for $\psi$ with $j=0$ would imply $\Zent^\circ(\mathbf{L})\le \Zent(\mathbf{G})$,
which is impossible by dimension. Since $L$ contains $\Zent(S)$, $|L/Z:\Zent(L/Z)|<|G:\Zent(G)|$. The block of $L/Z$ dominated by $e$ has defect $P$. Thus the hypothesis gives a normalised invariant complex for this block. Use Lemma~\ref{lem:jaup} for $N/Z$ with the twists just obtained, then Lemma~\ref{lem:jatop} for $G$. The conjugating elements on $G$ have product in $\Norm_G(P)$, so these conjugations preserve the isomorphism class of the resulting complex.
\end{proof}

\subsection{The case of noncyclic \texorpdfstring{$D$}{D} in even orthogonal type}

\begin{cor}\label{cor:isod}
With the notation and hypotheses on $G$ and the automorphisms preceding Theorem~\ref{th:isolevi}, a minimal counterexample to \eqref{eq:strong} as in Theorem~\ref{th:main} at an odd prime must belong to the series of an isolated element. This includes the case where triality occurs only in a pair with a nontrivial power of $\Frob$.
\end{cor}
\begin{proof}
Assume the exception in the theorem, with $\mathbf{L}_0^*$ proper. Then $q$ is odd and the component group of $B$ is a Klein four group acting faithfully on the connected centre of $B^\circ$. Indeed $D$ is its quotient of order $4$ and the kernel of the action belongs to $\mathbf{L}_0^*$. The embedding by commutators into the centre of the simply connected covering group is equivariant for $F^*$ and surjective, so $F^*$ fixes all three nontrivial central elements. The group is split. Here $p\mid q-\eta$ for $\eta=1$ or $-1$. Use the eigenvalue and rational class calculations in Section~\ref{gr:12.7}, including now the coefficient action.

If $(\Zent(B^\circ)^{B^{F^*}})^\circ$ is positive dimensional, take its centraliser. This gives an equivariant proper Levi with $D=1$. Otherwise $s$ is geometrically quasi-isolated, since the connected centre of any proper Levi containing $B$ would give a fixed torus. Suppose first that the image of the given admissible subgroup on the diagram contains no element of order $3$. Relabel the diagram so it fixes the vector node. It is then possible to work with a lift $t$ of $s$ in the even special orthogonal group, unique up to sign. Every element over $B$ conjugates $t$ either to $t$ or to $-t$. A reciprocal pair of eigenvalues $\{\lambda,\lambda^{-1}\}$ with $\lambda\ne\pm1$ gives a central torus of $B^\circ$ acting by reciprocal scalars. If the pair is different from its negative, this torus or its diagonal product with the conjugate torus provides a fixed torus of positive dimension, impossible.
If there are only the eigenvalues $\pm1$, both must have the same multiplicity. Indeed, if no element over $B$ conjugates $t$ to $-t$, then the component group has order at most $2$ by the determinant condition on orthogonal isometries. These equal multiplicities are at least $4$, making $B^\circ$ semisimple, contrary to the choice of $\mathbf{L}_0^*$. Thus the pair $\lambda^2=-1$ occurs. Its torus is preserved by rational conjugation of $s$, the diagram automorphisms fixing the vector node, the field automorphisms and raising $s$ to the $p$th power. Its centraliser gives a proper Levi as in the theorem with $|D|\le2$, since the torus action factors through the sign of $t$. Thus the choice of Levi subgroup is equivariant under these automorphisms and conjugation.

There remains split $\mathsf{D}_4$ with a $3$-cycle acting on the diagram. In the extended diagram the component group of order $4$ acts regularly on the four arms and fixes the central node. By Bonnaf\'e~\cite[Theorems~4.6 and~5.1]{ar0402276} its action is transitive on the nodes with nonzero coordinates in the fundamental alcove. Support at the central node gives a semisimple connected centraliser, so the support consists of the four arms. Thus $s$ has order $4$, $[B^\circ,B^\circ]$ has type $\mathsf{A}_1$, and the connected centre has dimension $3$. A representative is
\[
                (\omega_1^\vee+\omega_3^\vee+\omega_4^\vee)(i),
                   \qquad i^2=-1 .
\]
It is stable under $F_q$ when $q\equiv1\pmod4$ and under $\operatorname{Int}(\dot w_0)F_q$ otherwise, since $w_0=-1$. The representative of $w_0$ given by the pinning is diagram invariant. After untwisting by Lang this defines a rational class fixed by all diagram automorphisms. The four rational classes are a torsor for $\mathrm{H}^1(F^*,B/B^\circ)=C_2^2$. With this origin the diagram group acts by the full permutation group on the other three, by the commutator description.
Both field automorphisms and powers of $\Frob$ preserve the geometric class, since on a representative they act by the identity or inversion up to conjugacy. Each commutes with the diagram group on the rational classes. They therefore act trivially there, since the indicated symmetric group has trivial centraliser in the permutation group of four points. A pair involving triality can fix only the specified rational class.

By \cite[Theorem~1.4(A), (B.4)]{ar13120106} a defect group is isomorphic to a defect group of a unipotent block in a group whose identity component is dual to $B^\circ$ and whose component group has order $4$. Here $p$ is odd, $\mathbf{G}$ is split of type $\mathsf{D}_4$, and $q>2$ gives the required Mackey formula also in the connected reductive subgroups stable under Frobenius on both sides of duality, by \cite[Theorem~3.9(3)]{ar10034922}. For a regular embedding take a rational lift of $s$ by Lang in the dual kernel and then its $p'$-part. The index of the connected rational group divides $4$. Up to a central isogeny of $2$-power degree that connected group has a split factor of rank $1$ and a torus of dimension $3$ with Frobenius acting by $\epsilon q$, where $\epsilon$ is the sign of $q$ modulo $4$. Indeed the chamber correction on the $\mathsf{A}_1$ factor fixes the central torus. The unipotent degrees on the connected group are $1,q$. Thus its unipotent blocks have full defect, as do the blocks covering them since the index is prime to $p$. This gives cyclic defect for $\eta\ne\epsilon$ and otherwise
\[
                     \widehat P\simeq (C_{(q-\eta)_p})^4 .
\]

In the latter case $\widehat P$ need not be Sylow. Its image on the orthogonal space of dimension $8$ is faithful since the kernel has order $2$. Four characters are required to generate its character group, so four pairs of reciprocal weights occur, each once, and their chosen representatives form a basis over $\Z/(q-\eta)_p\Z$. Frobenius acts on each by the sign $\eta$. Thus its algebraic centraliser in the special group is a maximal torus on whose cocharacters Frobenius acts as $\eta q$.
The centralisers of all subgroups are connected by the description using pairs of reciprocal weights. The same holds on the spin group. A lift of an element centralising the image commutes with the group of odd order since the commutators give a homomorphism into the kernel. The inverse image of each connected centraliser is connected since it contains the full inverse image of a maximal torus, which is a torus containing the kernel. Frobenius is still scalar on the maximal torus upstairs. Its rational $p$-part has exactly the indicated order. Apply Corollary~\ref{cor:dlopposition}, which allows diagram automorphisms including triality, and take $Z$-fixed points. The cyclic case follows from Section~\ref{sec:cyclic}. This excludes the remaining possibility.
\end{proof}

\section{Isolated series of types \texorpdfstring{$\mathsf{B}$ and $\mathsf{C}$}{B and C} over odd fields}
\label{sec:bcisolated}

Here $p,q$ are odd, $q=r^f$, $p\nmid q$, and
\[
 d=\operatorname{ord}_p(q),\qquad h=\operatorname{ord}_p(q^2),
 \qquad L=(q^{2h}-1)_p .
\]
Write $G$ for $\mathrm{Sp}_{2n}(q)$ or $\mathrm{Spin}_{2n+1}(q)$.
Allow standard automorphisms of the groups and arbitrary
powers of $\Frob$ on the coefficients. Their orders on different
groups need not agree.

\begin{thm}\label{th:bcisolated}
Let $s$ be a rational semisimple $p'$-element of the dual group.
If $G$ is symplectic, suppose $s^2=1$. If $G$ is spin, suppose
$s$ has a lift $\tilde s\in\mathrm{CSp}_{2n}(q)$ of multiplier $\xi$
with $\tilde s^2=\xi I$. Then all blocks of abelian defect in
the series of $s$ satisfy \eqref{eq:strong}, also for central quotients.
\end{thm}
\begin{proof}
In rank $1$ the Sylow $p$-subgroups are cyclic, so use
Section~\ref{sec:cyclic}. Suppose that the rank is at least $2$.
For $d=1,2$ use Corollary~\ref{cor:bcpositive} and Proposition~\ref{prop:bcnegative}.
For $d>2$ the following theorems apply, with the square class
taken in $\FF_q^\times$.
\[
\begin{array}{c|ccc}
  & \mathsf{C}_n & \mathsf{B}_n,\ \xi\text{ square} & \mathsf{B}_n,\ \xi\text{ nonsquare}\\\hline
 d\text{ even} &\ref{th:bccolor} &\ref{th:bccolorb}&\ref{th:bcns}\\
 d\text{ odd} &\ref{th:bcoddcolor}&\ref{th:bcoddb}&\ref{th:bcns}
\end{array}
\]
The calculations with the two Deligne--Lusztig varieties in these proofs
use Theorems~\ref{th:mixedgraph} and~\ref{th:bcdirect}.
\end{proof}

\subsection{Quasisimple groups of types \texorpdfstring{$\mathsf{B}$ and $\mathsf{C}$}{B and C}}

\begin{cor}\label{cor:bcall}
Let $p$ be any prime, and let $G$ be a quasisimple group with
$p'$-centre and simple quotient of type $\mathsf{B}_n$ or $\mathsf{C}_n$ over a
field of arbitrary characteristic. Then condition~\eqref{eq:strong}
holds for all blocks of $G$ with abelian defect groups.
\end{cor}
\begin{proof}
Use Theorem~\ref{th:two}, Theorem~\ref{th:rankone}, Corollaries~\ref{cor:spfour} and~\ref{cor:bcevenall}, and Section~\ref{sec:bccombine} for the defining characteristic and exceptional multipliers. The claims left concern odd $q$ and rank at least $3$. In each case lift to the usual simply connected cover and take fixed points of the central kernel as in Theorem~\ref{th:bcjordan}.

In the symplectic case an isolated element is an involution or the identity. Indeed any other reciprocal eigenvalue pair gives a connected centre of positive dimension of the connected centraliser. In the odd spin case the connected projective centraliser is the image of the connected centraliser of a lift to the conformal symplectic group. Each eigenvalue pair $\lambda,\xi/\lambda$ with distinct entries contributes a central torus acting by reciprocal scalars on the paired spaces. Its image remains of positive dimension modulo common scalars.
Thus in the isolated case $\tilde s^2=\xi I$. Theorem~\ref{th:bcisolated} applies. To exclude a minimal counterexample to \eqref{eq:strong}
this suffices, by Corollary~\ref{cor:isod}.

Now treat the other blocks in the statement. By Theorem~\ref{th:bcjordan} it suffices to assume that the semisimple element is quasi-isolated. The only additional case is in the spin group, with a pair $\lambda^2=-\xi$ and the other eigenvalues, if present, satisfying $\lambda^2=\xi$. Use the proper Levi centralising the torus of this pair. It is the minimal Levi containing the connected centraliser, since the residual symplectic factors have finite centres. The choice is unaffected by multiplying the lift by a scalar. The quotient of the stabiliser of the series in the normaliser by the Levi subgroup has order at most $2$.

Apply the construction of Theorem~\ref{th:isolevi} up to the step called \emph{Minimality}. It remains to construct the invariant complex on $L$ for the block $e$ there. The algebraic image of the Levi subgroup in the odd orthogonal group has rational points
\[
        M\times\mathrm{SO}_{2m+1}(q),\qquad
        M=\mathrm{GL}_a(q)\ \text{or}\ \mathrm{GU}_a(q),
\]
where $a$ is the multiplicity of $\lambda$ and $m=n-a$. The unitary case occurs if Frobenius interchanges the pair. The lift and splitting in Lemma~\ref{lem:bcspinproduct} use only this Levi description. On the product subgroup of $2$-power index take a covered block with the given defect. For $m>0$ the label on the spin factor is the restriction of
the conformal matrix modulo scalars by the series projection
in that lemma. It thus satisfies the square condition already
treated. If $m=0$ the remaining factor is the kernel of order
$2$, so use the identity bimodule. The other factor is handled by Lemma~\ref{lem:bcdeterminants},
which uses Theorem~\ref{th:gudirect} in the unitary cases
left open by Corollary~\ref{cor:bcjordanfree}.

The normaliser also acts by standard automorphisms on these factors. On the pair it can interchange the two spaces, giving inverse transpose, and on the residual space it acts by an orthogonal conjugation. The lift of the subgroup of elements with determinants of odd order is unique as in Lemma~\ref{lem:bcspinproduct}. The subgroup generated by these pairs of group and coefficient automorphisms on $L$ is admissible by the admissibility argument in the proof of Theorem~\ref{th:isolevi}. Its restriction to a stabilised product block has admissible projection on the spin factor by the index calculation of Theorem~\ref{th:bcjordan}. This gives the complex on $L$ required by Theorem~\ref{th:isolevi} by taking the external tensor product, extending to the inertia subgroup and applying the Morita equivalence given by the full idempotent. Applying Lemmas~\ref{lem:jaup} and~\ref{lem:jatop} as at the end of that proof gives the assertion.
\end{proof}

\section{Harish-Chandra induction and the even orthogonal groups}\label{sec:dlinear}

\begin{prop}\label{prop:splitpar}
Let $G=\mathbf{G}^F$ for a connected reductive group $\mathbf{G}$ with Frobenius $F$ in characteristic prime to $p$, $b$ a block with abelian defect $P$, and $(P,e)$ a maximal pair. Suppose the algebraic centraliser $\mathbf{M}$ of $P$ is a Levi complement in a rational parabolic subgroup, and $P=\Zent(M)_p$ for $M=\mathbf{M}^F$. Suppose the indecomposable projective module of $kMe$ is Harish-Chandra cuspidal. Then the block has a splendid Morita equivalence with its Brauer correspondent, invariant up to isomorphism under the pairs of automorphisms preserving $b,P$ and induced by isogenies as in Corollary~\ref{cor:dlopposition} and by coefficient automorphisms.
\end{prop}
\begin{proof}
The block $R=kMe$ has central defect $P$, so
$R/(\rad kP)R$ is a matrix algebra. For a primitive idempotent
$a$ of $R$ the map $x\mapsto xa$ gives $kP\simeq aRa$ by
the primitive corner calculation at the end of the proof
of Proposition~\ref{dnew:linear}, which uses only central
defect. All primitive columns are isomorphic, so $R$ is a
matrix algebra over $kP$.

Write $U$ for the group of rational points of the unipotent radical of the parabolic subgroup and $Y=k[G/U]$. Take $C=bYe$ in degree $0$. The condition on vertices follows by projecting to $P$ on the right and conjugating complements to $U$ in $UP$, as in Corollary~\ref{cor:parabolic}. At $\DD P$ the fixed cosets have representatives in $M$, unique since $M\cap U=1$. Thus $C(\DD P)=R$. The group $\Norm_G(P)$ is $\Norm_G(\mathbf{M})$ since $P=\Zent(M)_p$.
Right multiplication using an element of $\Norm_G(P,e)$ replaces the unipotent radical by a conjugate, and the group automorphisms also give rational parabolics with the same Levi after conjugation to fix $(P,e)$. All the resulting $Y$ are isomorphic with both actions by
\cite[Theorem~1.1]{HowlettLehrer94}. Indeed the coset modules are
the left ideals given by the averages over the respective unipotent radicals.
Right multiplication by the second average is such an isomorphism
by \cite[Theorem~3.10]{CE04}. Before projection to blocks the permutation bimodule is defined over $\FF_p$, so the isomorphisms hold also for the pairs including coefficient automorphisms. Finally the Mackey formula for Harish-Chandra induction gives
\[
 \dim_k\End_{kG}(Ya)=
 \sum_{n\in \Norm_G(P)/M}\dim_k\Hom_{kM}(Ra,{}^n(Ra))
       = |\Norm_G(P,e):M|\,|P|.
\]
Here the double coset argument at the end of the proof of
Proposition~\ref{dnew:linear} applies to any rational parabolic
with the indicated cuspidality. Projection by $b$ can only
decrease dimension. All degree conditions on Brauer constructions
in Theorem~\ref{th:matrixdl} hold since the complex is concentrated
in degree $0$. The construction preserves degree $0$, including
the final normalisation by Lemma~\ref{lem:top} since the Brauer
construction at $\DD P$ is already the regular bimodule in that
degree, giving the assertion.
\end{proof}

\begin{prop}\label{prop:dlinear}
Let $p$ be an odd prime dividing $q-1$ and let $S=\mathrm{Spin}_{2n}^\epsilon(q)$ with $n\ge4$. Let $s$ be a rational semisimple element of the dual group with $s^2=1$. Then every block of abelian defect in this series has an invariant splendid Morita equivalence with its Brauer correspondent, including invariance under products of field, diagram, diagonal and coefficient automorphisms. The same holds for the central quotients and automorphisms lifting through $S$.
\end{prop}
\begin{proof}
Work first on $S$. For $P=1$ use the identity equivalence. Take a maximal pair $(P,e)$ for the block in question and let $\mathbf{M}$ be the algebraic centraliser of $P$, with $M=\mathbf{M}^F$. Use three facts from the proof of Proposition~\ref{dnew:linear}, whose hypotheses on $p,q$ and the semisimple element hold here. First $\mathbf{M}$ is a Levi subgroup and $P=\Zent(M)_p$. Secondly the indecomposable projective of $kMe$ is Harish-Chandra cuspidal, by the strict increase of the central $p$-part on passing to a proper rational Levi subgroup and Lemma~\ref{bcs:cuspidal}. Thirdly every nontrivial weight of $P$ on the orthogonal space is rational. Indeed the orbit length $l$ is a power of $p$, and for $l>1$ the rotation used in that proof induces a nonidentity element of $p$-power order in $\Norm_S(P,e)/M$.

Taking successive sums of one space from each reciprocal pair now gives a rational flag and hence a rational parabolic with Levi subgroup $\mathbf{M}$. The group automorphisms are induced by isogenies as in the proof of Proposition~\ref{dnew:top}, including triality. After conjugation to fix $(P,e)$, Proposition~\ref{prop:splitpar} applies to the pairs of group and coefficient automorphisms. Taking fixed points of the central kernel proves the assertion for the quotient, since the kernel has order prime to $p$.
\end{proof}

\begin{cor}\label{cor:dtrialinv}
Suppose that the simple quotient is split of type $\mathsf{D}_4$,
$p$ is odd and $p\nmid q$. Let $b$ be a block of
$\mathrm{Spin}_8^+(q)$ with abelian defect group $P$. Suppose that $b$ is associated with an
isolated semisimple $p'$-element $s\ne1$ in the adjoint dual group.
Suppose that the image in the diagram group of the stabiliser of $b,P$
in the product of the group and coefficient automorphism groups
contains a $3$-cycle. Then \eqref{eq:strong} holds for $b$
and the blocks it dominates on central quotients.
\end{cor}
\begin{proof}
In the vector representation a lift of $s$ has only eigenvalues $\pm1$. Any other reciprocal pair would give a central torus of positive dimension in the connected centraliser of $s$. Thus $q$ is odd and both signs occur, each with multiplicity at least $4$ since multiplicity $2$ also gives a central torus. Both have multiplicity $4$. This is the case of the central node of \cite[Theorems~4.6 and 5.1]{ar0402276}, with connected centraliser of type $\mathsf{A}_1^4$.
A rational representative $\omega_2^\vee(-1)$ is fixed by the full diagram group. The commutator with a lift gives an isomorphism from the component group to the Klein four group in the simply connected centre. Hence the rational class argument of Corollary~\ref{cor:isod} applies. A pair involving a $3$-cycle therefore fixes only the class of this representative. The connected factors are split. By the same application of \cite[Theorem~1.4]{ar13120106}, using \cite[Theorem~3.9(3)]{ar10034922}, the defect is trivial if $p\nmid q^2-1$, and otherwise is $(C_{(q-\eta)_p})^4$ for the sign $\eta$ with $p\mid q-\eta$. For nontrivial defect apply the argument with the four reciprocal pairs of weights at the end of the proof of Corollary~\ref{cor:isod}. This includes $p=3$.
\end{proof}

\section{Unipotent blocks of even spin groups and triality}\label{sec:doddq}

Let $n\ge4$, let $q=r^f$ be a prime power and let $p$ be an odd
prime with $p\nmid q$. Write
\[
 A=\mathrm{Spin}_{2n}^{\epsilon}(q),\qquad
 R=\mathrm{SO}_{2n}^{\epsilon}(q),\qquad
 L=\Omega_{2n}^{\epsilon}(q),\qquad
 S=\mathrm{P}\Omega_{2n}^{\epsilon}(q).
\]
The triality calculation also covers even $q$. Consider
$G=A/Z$ with $Z\le \Zent(A)$, including $A$ and $S$. A unipotent block
on a quotient means one whose lift to $A$ is unipotent. Write
$d=\operatorname{ord}_p(q)$ and $h=\operatorname{ord}_p(q^2)$.

\subsection{The vector representation and the two covering blocks}

For a central $p'$-kernel the quotient induces isomorphisms on
the block algebras on which the kernel acts trivially and on
their Brauer correspondents. Indeed the inverse image of a
$p$-subgroup has a unique Sylow $p$-subgroup since the kernel
is central. Its normaliser and centraliser are the full inverse
images of the corresponding subgroups in the quotient. Averaging
over the kernel commutes with the Brauer map and gives the inverse
algebra isomorphisms. Sylow subgroups map isomorphically and the
trace criterion for relative projectivity is unchanged by the
invertible kernel order. Thus $p$-permutation bimodules with
twisted diagonal vertices correspond, and the actions on the Brauer
quotients agree via the quotient map, preserving \eqref{eq:normal}.
Use this also for $A\to L\to S$.

The groups $A,G$ are perfect with simple quotient $S$. An
automorphism of $G$ induces one of $S$ and is determined by it.
The automorphism theorem gives inner-diagonal, field and diagram
automorphisms on $S$, including the full diagram group in split
type $\mathsf{D}_4$, as in Section~\ref{gr:12.3} (see \cite[Theorem~2.5.12]{GLS98}). All have
standard lifts to $A$. Diagonal automorphisms use conjugation by a
geometric lift of a rational adjoint element, whose Frobenius
discrepancy is central. Field automorphisms in a pinned realisation and the
diagram automorphisms in question commute with the defining Frobenius.
These automorphisms are induced on rational points by isogenies
bijective on geometric points, using nonnegative powers for
field automorphisms. For the quotient map $\pi:A\to G$, an automorphism
$\alpha$ of $G$ and a standard lift $\hat\alpha$ of its action
on $S$, the maps $\pi\hat\alpha,\alpha\pi$ agree. Their pointwise
difference gives a homomorphism $A\to \Zent(G)$, trivial by perfectness.
In particular the lift preserves $Z$. Thus for a normalised complex
on $A$ invariant under the pairs stabilising the block and defect group,
taking $Z$-fixed points gives such a complex on $G$.

\begin{lem}\label{lem:doddprojection}
Let $q$ be odd and let $a$ be the block of $L$ from a unipotent
block of $A$. Then there is a unique unipotent block $c$ of $R$ over
$a$. The two covering blocks are $c$ and $\theta c$, where
$\theta$ is the linear character of $R$ with kernel $L$ given by the spinor norm. For a common
defect group $P$, multiplication by $c$ and by $c'=\br_P(c)$
gives isomorphisms
\[
        kLa\longrightarrow kRc,\qquad
        k\Norm_L(P)\br_P(a)\longrightarrow k\Norm_R(P)c'.
\]
Restriction of the actions via the two maps carries normalised splendid
Rickard complexes to normalised splendid Rickard complexes. The isomorphisms
are equivariant for pairs of group and coefficient automorphisms
of the unipotent block on $S$ preserving the defect group, provided
the diagram automorphisms fix the vector node.
\end{lem}

\begin{proof}
The ordinary unipotent characters correspond by pullback under
central isogenies \cite[Proposition~7.10]{DL76},
\cite[Proposition~15.9]{CE04}. Thus the whole centre of $A$
acts trivially on its unipotent block, since it is a $p'$-group.
The block comes from $S$ and gives $a$ on $L$. Taking a corresponding
ordinary unipotent character on $R$ gives a covering block $c$.
Here $|R:L|=2$, and $\theta$ multiplies the dual label by the
nonidentity central element $-I$. This follows from the
correspondence of linear characters for the dual central isogeny
\cite[Propositions~2.5.20--2.5.21]{GM20}. Thus $c,\theta c$
are distinct by separation of modular series
\cite[Theorem~9.12(i)]{CE04}.

The sum $c+\theta c$ lies in $kL$. The fixed algebra of the
twist on the two interchanged summands projects isomorphically
onto $kRc$. Consequently the sum is a single block of $L$ and
must be $a$, since $ca\ne0$. This proves the covering and
uniqueness assertions. The inverse to multiplication by $c$ is
twice the projection to the $L$-component. The common defect
groups follow since $|R:L|$ is prime to $p$ and $a$ is stable.
For the normalisers apply $\br_P$ in the sum. Twisting
restricts to the normaliser and the images of the two blocks
are distinct by Brauer correspondence. In particular
$\theta$ is nontrivial already on $\Cent_R(P)$, since $c'\in k\Cent_R(P)$
and otherwise the images would coincide. Thus
\[
 R=L \Cent_R(P),\qquad \Norm_R(P)=\Norm_L(P) \Cent_R(P).
\]
Applying the argument with fixed algebras to the normalisers and to
the centralisers gives the stated local isomorphism and an
$\Norm_L(P)$-equivariant isomorphism
\[
 k\Cent_L(P)\br_P(a)\iso k\Cent_R(P)c'.
\]

Restriction uses the two algebra isomorphisms, hence preserves
the inverse tensor identities and minimality. It preserves
$p$-permutation bimodules. By the Mackey formula the vertices on
restriction are contained in conjugates of the original vertices.
Since $R=L \Cent_R(P)$ and
$\Norm_R(P)=\Norm_L(P)\Cent_R(P)$, every conjugate of $\DD P$ under
$R\times \Norm_R(P)$ is a conjugate under $L\times \Norm_L(P)$,
so the condition on vertices holds on restriction. At $\DD P$ the centraliser isomorphism
just proved gives precisely \eqref{eq:normal}.

For the group automorphisms let $J$ be the rational adjoint group.
Conjugation by $J$ on $S$ is realised on $R$ by proper similitudes.
Indeed the algebraic group of proper similitudes maps onto the
adjoint group with connected scalar kernel, so this holds on
rational points by Lang's theorem. This accounts also for the
case $J/S\iso C_2^2$. The graph automorphism fixing the vector node and
interchanging the two spin nodes is realised by an improper
isometry. Use the field automorphism $\phi$ of Section~\ref{sec:bcdlinear},
with $\phi^f$ inducing this graph automorphism in the nonsplit case.
Consequently each of the group automorphisms in the statement extends to
$R$ preserving $L$, and its action on $L$ is determined by its
action on $S$ by perfectness. The unique lift of the defect group
from $S$ to $L$ is preserved.

For a pair stabilising the block on $S$ the extension to $R$
preserves $a$ and the set of unipotent blocks. For group
automorphisms this follows by equivariance of Deligne--Lusztig induction
of the trivial character of a torus, and for coefficients
by the argument with constant coefficients of Lemma~\ref{lem:bcdcoeff}.
Hence it fixes $c$ by uniqueness and fixes $c'$ as well.
The two maps are therefore equivariant. No section of the
diagonal quotient compatible with the graph automorphism is required.
Here the two covering blocks are exchanged by the spinor norm on
the special orthogonal group. The two covering blocks of $\widehat H$ in the argument for \eqref{eq:bcdprojection}
are exchanged by the determinant on the full isometry group.
\end{proof}

\subsection{The split group in rank \texorpdfstring{$4$}{4}}

\begin{lem}\label{lem:dfourunip}
Let $n=4$, $\epsilon=+1$ and allow both odd and even $q$.
Let $b$ be a unipotent block of $G$ with abelian defect group $P$.
Then the complex in \eqref{eq:strong} can be chosen invariant under
$\mathcal{A}(G,b,P)$, including triality. If $d>2$ this holds for
every block of abelian defect.
\end{lem}
\begin{proof}
By the argument for central quotients above it suffices to work on $A$. Cyclic and
trivial defect are covered by Section~\ref{sec:cyclic}. Let $P$
be abelian of rank at least $2$. The claim is that it is the full
$p$-part of a maximal torus with no fixed space on the orthogonal
module. Use the weight calculation of
Sections~\ref{gr:12.8} and~\ref{gr:12.10}.

Suppose $d>2$. By the count in the proof of
Proposition~\ref{dnew:top} each independent nonzero weight
of $P[p]=\{x\in P:x^p=1\}$ requires $2h$ dimensions.
Thus $4h\le8$, so $h=2$ and $d=4$. There are two negative
cycles of length $2$ with multiplicity $1$ and no fixed space.
As in that proof, $P[p]$ and $P$ have the same centraliser, a maximal torus.
By maximality $P$ is its full rational $p$-part.

For $d=1,2$ let $\eta=1,-1$, respectively, and take a unipotent
block. Its defect group can be calculated in $R$ by
Lemma~\ref{lem:doddprojection} when $q$ is odd. For even $q$
the spin isogeny is bijective on geometric and rational points.
Use \emph{The defect calculation} in the proof of
Proposition~\ref{dnew:quadratic}, with $v=q$. That calculation
allows either sign $\eta$ and either defining characteristic.
The centraliser block of a maximal pair is unipotent by
\cite[Proposition~4.11 and Theorem~4.14]{ar151104714}.
For a weight orbit of length $l$ up to inversion, the linear
or unitary factor over $\FF_{q^l}$ has just one unipotent block,
the principal block, by \cite[(5D) and (7A)]{FS82} since $p\mid q^l-\eta$.
Thus central defect forces multiplicity $1$, and the signed
rotation argument there gives $l=1$. Consequently $P$ is the
product of the Sylow $p$-subgroups of the tori, and the block of
the special orthogonal group on the fixed space has defect $0$.

Write $j$ for the number of planes on which $P$ acts nontrivially.
If $j=3$ the fixed plane has sign $\eta$ since the whole space has sign $+$.
Its special orthogonal group has order $q-\eta$, so none of its blocks has defect $0$.
If $j=2$ the fixed group is $\mathrm{SO}_4^+(q)$. Its unipotent
degrees are $1,q,q,q^2$ by the central isogeny from two
groups of rank $1$. Since $p\mid q^2-1$, none has defect $0$.
This excludes the block by \cite[Theorem~9.12(ii)]{CE04}.
Thus $j=4$, and the torus has Frobenius acting as $\eta q$
on cocharacters.

For every subgroup of $P$ the reciprocal weights give a
connected algebraic centraliser in the special group. The
argument at the end of the proof of Corollary~\ref{cor:isod}
gives connectedness in the spin group too, since the kernel
on geometric points has order dividing $2$ and $P$ has odd
order. In the scalar cases apply Corollary~\ref{cor:dlopposition}.

It remains to check the torus with the two negative cycles at
$d=4$. Its $p$-part has order $(q^2+1)_p^2$, the full
$p$-part of the group order by the degrees $2,4,4,6$.
In the even signed permutation group $W$ of degree $4$ take
\[
 w=(2,-1,4,-3)
\]
in image notation. Then $w^2=-1$ and
$(1,-\mathrm{i},2,-2\mathrm{i})$ is an eigenvector for $\mathrm{i}$.
It lies on no root hyperplane, since no two coordinates agree up to sign.
Since $P$ is Sylow, Corollary~\ref{cor:dlregular} gives the
assertion. This includes nonprincipal blocks of the torus.
Indeed by conjugacy of maximal pairs over $P$ one can compose
each pair of automorphisms with conjugation in the normaliser
to fix the block of the torus.
Throughout, the automorphisms on the spin group are induced
by the isogenies described at the start of the section,
including diagram $3$-cycles, also when paired with a
power of $\Frob$. Taking $Z$-fixed points gives the assertion.
\end{proof}

\begin{prop}\label{prop:doddq}
Let $q$ be odd. If $d>2$ is even and $(n,\epsilon)\ne(4,+)$, assume
the bounds in Proposition~\ref{prop:bcdlinear}. Let $b$ be a unipotent
block of $G$ with abelian defect group $P$. Then there is a normalised
splendid Rickard equivalence between $b$ and its Brauer correspondent
invariant under $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
Use Lemma~\ref{lem:dfourunip} in split rank $4$. Otherwise all
diagram automorphisms fix the vector node. Take the unipotent
covering block $c$ of Lemma~\ref{lem:doddprojection}.
Its defect group is abelian, so Proposition~\ref{prop:bcdlinear}
applies. By Lemma~\ref{lem:doddprojection} one can restrict the normalised
complex to $L$. Then take fixed points of the kernel of $L\to S$
and inflate along $G\to S$. Every pair stabilising the block and
defect group on $G$ induces such a pair on $S$, proving the invariance.
\end{proof}

\section{Unipotent blocks of type \texorpdfstring{$\mathsf{D}$}{D} in even defining characteristic}\label{sec:deven}

Write $q=2^f$, $p$ odd, $d=\operatorname{ord}_p(q)$,
$h=d/(d,2)$, $\eta=(-1)^{d+1}$ and $L=(q^h-\eta)_p$.
For a nonsingular quadratic space $V$ of even dimension $2n$
write $K=\mathrm{O}(V)$ and $G=\mathrm{SO}(V)$ for the full
isometry group and the rational points of the identity component.
Write $\tau(g)=(-1)^{\operatorname{rank}(1-g)}$ for the linear
character given by the Dickson invariant, so $G=\ker\tau$. Include the
zero space with both groups trivial.
The central isogenies from the spin group to the special and
adjoint groups are bijective on geometric points here and induce
isomorphisms on rational points. Every similitude is a scalar times an
isometry, since every element of $\mathbb{F}_q$ is a square.

\begin{prop}\label{prop:deven}
Let $d>1$. For even $d>2$ assume \eqref{eq:bcmixed} in even
defining characteristic at the ranks occurring in the proof when
the final cuspidal factor has rank at least $4$.
Then a unipotent block of $G$ with abelian defect admits a
normalised splendid Rickard equivalence with its Brauer correspondent
invariant under products of conjugations by isometries, field
automorphisms and powers of $\Frob$ preserving the block and the
defect group. For a covering block of $K$ the same holds, allowing
also the simultaneous twist of both actions by $\tau$, provided
the product preserves the covering block and the defect group.
This assertion excludes triality.
\end{prop}

The argument replaces the field comparison in
Sections~\ref{gr:12.11}--\ref{gr:12.12} by the full orthogonal
tower. The calculation includes maximal Brauer pairs at $d=1$ as well.

\begin{lem}\label{lem:devenpair}
Let $a$ be a unipotent block of $G$ with nontrivial abelian
defect group $P$. Then for some $j$ with $0<j<p$,
\[
 P=C_L^j,\qquad \Cent_G(P)=T\times\mathrm{SO}(V_0),\qquad
 T=(C_{q^h-\eta})^j,\qquad \dim V_0=2m=2(n-hj).
\]
On the orthogonal complement of the fixed space $V_0$ there are
$j$ signed $h$-cycles of sign $\eta$. The block in a maximal
Brauer pair with subgroup $P$ is the product of the principal block
of $T$ and a unipotent block of $\mathrm{SO}(V_0)$ of defect $0$. The block $a$
is $K$-stable. Its covering blocks correspond to the blocks of
defect $0$ of $\mathrm{O}(V_0)$ covering the block on the fixed space.
There is one covering block if the corresponding block of
$\mathrm{O}(V_0)$ is $\tau$-fixed, and otherwise there are two,
interchanged by $\tau$.
\end{lem}
\begin{proof}
Use the reciprocal weights of Sections~\ref{gr:12.11}--\ref{gr:12.12}.
In characteristic $2$ a nontrivial weight space is totally
singular, since the square of its weight is nontrivial. The polar
form pairs it perfectly with its inverse. The linear group on
a weight space acts on the space of inverse weight by the inverse transpose and
lies in the identity component. Thus the algebraic centraliser
in the connected group is a connected Levi subgroup, with the
special group on the fixed space. This holds for every subgroup
of $P$. By \cite[Proposition~4.11 and Theorem~4.14]{ar151104714} the
block of the centraliser in the maximal pair is unipotent, as only the trivial semisimple class
maps to the trivial class. Its defect is central, equal to $P$.

For nontrivial reciprocal pairs apply the orbit calculations
in the proofs of Propositions~\ref{dnew:quadratic}
and~\ref{dnew:unipotent}. The orbit length is $hl$ with $l$
a power of $p$. At multiplicity $v$ the factor is
$\mathrm{GL}_v(q^{hl})$ or $\mathrm{GU}_v(q^{hl})$ according
to $\eta$. Its unipotent block is principal by
\cite[(5D) and (7A)]{FS82} since $p\mid q^{hl}-\eta$.
As above, central defect gives $v=1$, and the signed rotations
and permutations give $l=1$ and $j<p$. The Sylow $p$-subgroup of
$T$ lies in $P$, and $P$ acts faithfully on $V_0^\perp$. Hence
$P$ is this Sylow subgroup, and the block of $\mathrm{SO}(V_0)$
has defect $0$.

More precisely
\[
 \Cent_K(P)=T\times\mathrm{O}(V_0),\qquad
 \Norm_K(P)=(T\rtimes W_j)\times\mathrm{O}(V_0),\qquad
 W_j=C_{2h}\wr\mathfrak{S}_j .
\]
In coordinates with rational structure given by the signed
cycles, the permutations of hyperbolic vectors commuting with
this structure give the indicated section. A swap within one
hyperbolic pair has odd Dickson invariant, whereas permutations
of pairs have even invariant. Thus on $W_j$ the sign is
$\varepsilon_j$ of Section~\ref{sec:bccusp}. Use a negative
cycle or, for odd $d$, the interchange of the two dual
$h$-spaces. In particular an improper isometry stabilises the
maximal pair by acting only on the orthogonal complement of $V_0$. This gives
$K$-stability of $a$. All conjugates of the block on $V_0$
are obtained already under $\Norm_G(P)$ by correcting the parity on the complement.

Since $|K:G|=2$ is prime to $p$, the covering blocks have the same defect groups
up to conjugacy. The corresponding blocks of $\Cent_K(P)$ are the products
of the principal block of $T$ with the blocks of $\mathrm{O}(V_0)$
covering that orbit of blocks of defect $0$. Each is invariant under $\Norm_K(P)$,
so the orbit of each such block gives a single covering block of $K$ by Brauer correspondence,
and the list exhausts them by applying $\br_P$ to $a$.
Clifford theory on the factor of defect $0$ gives either a pair
of extensions or one induced character, with just the trivial
character when $V_0=0$. This proves the assertion.
\end{proof}

\subsection{The full orthogonal groups and the fixed space}
Use the two towers obtained by adjoining hyperbolic planes,
starting at zero and at an anisotropic plane respectively.
Consider the irreducible characters of the full orthogonal group
lying over unipotent characters of the special orthogonal group. The following are the changes to
Sections~\ref{sec:bcereflect} and~\ref{sec:bcdlinear} needed
to apply Section~\ref{gr:11.11} in characteristic $2$.

Use singular lines for the functors $F,E$ of
Lemma~\ref{lem:bcdreflection}. In rank $u$ the opposite lines
to the first line of a new hyperbolic pair $e,f$ are generated by
\[
                     f+v+Q(v)e
\]
with $v$ in the old space of quadratic form $Q$. Indeed
the coefficient of $e$ is forced by singularity. The maps
fixing $e$, taking $f$ to this vector and $w$ in the old
space to $w+(w,v)e$ for the polar form $(\ ,\ )$ constitute
the unipotent radical, of order $q^{2u}$. They permute the opposite
lines regularly. A totally singular plane extends to
hyperbolic pairs by Witt decomposition. Consequently the three
relative positions of two singular lines and the galleries of flags of
Section~\ref{sec:bcereflect} give the same splitting and
relations, with coefficient $q^{-u}$ in the dot. In the smallest rank
there are no distinct perpendicular singular lines. In the splitting
the coefficient of the initial line in the square of the dot is obtained by summing $q^{-2u}$ over $q^{2u}$ opposite lines, so it equals
$1$. Thus the calculation with the Laurent series in that section gives
\[
  \alpha\beta=-1,\qquad
\text{diagonal entry of }(z-X)^{-1}
       =\frac{1+1/B_\chi(z)}{z}
\]
in the notation of that section. Twisting simultaneously by
$\tau$ negates the dot and preserves the crossings, averages
and adjunctions, by the hyperbolic swaps just described.

The argument of Lemma~\ref{lem:bcdreflection} for a single residue
therefore applies to the tower of full groups when $d>1$, including
the commuting right actions used for the bimodule homotopies. The argument will
also use the interchange for nonadjacent residues there. Indeed
the intertwining operators in the affine Hecke algebra and
their mates under adjunction, constructed just before
Lemma~\ref{bo:two}, use the same three relative positions of two lines, with the identity and dot on the
first two summands and the crossing on the third. The generators
of the corresponding stabilisers act through the old quotient
isometries as before, since a hyperbolic pair has a nonsingular
perpendicular complement. In particular the difference of left
and right multiplication by the new dot on $EF$ is zero
except for the $FE$-entry, where it is the difference of
the two old dots. Thus for unequal residues the map obtained
from the crossing by adjunction is an isomorphism. Use the
reflections at $i,-i$ together only for $h>1$, so $q\ne-1$ in $k$.

\emph{Charges and ordinary degrees.}
Label the two rows by calculating the eigenvalues of the dot on ordinary characters.
Above rank $1$ the cuspidal unipotent characters of the special
orthogonal groups occur at rank $t^2$ of sign $(-1)^t$, with symbol given by
the interval $[0,2t-1]$ and an empty row
\cite[Table~1]{DevenCusp}. Include the trivial characters at rank $0$
and on the nonsplit torus $\mathrm{SO}_2^-(q)$, with $t=0,1$ respectively.
Each cuspidal unipotent character of positive rank is unique in
the special orthogonal group, hence has two extensions to the full
orthogonal group. All the irreducible characters under consideration
are reached from these extensions and the character at rank $0$
by iterating $F$ in characteristic $0$. Indeed for induction from
positive rank, restriction to the special orthogonal group commutes
with $F$ since the stabiliser of the line meets both components.
If a constituent of the restriction of an irreducible character of the
full group occurs in Harish-Chandra induction along a line in the
special group, Harish-Chandra restriction of the original character
along the same line is nonzero. Indeed one takes invariants under
the same unipotent radical and the same linear group of rank $1$.
Such restrictions detect all noncuspidal unipotent characters,
since every unipotent character of a general linear group belongs
to its principal series. At split rank $1$ induction from zero
gives the trivial and sign characters.

For $t>0$ the first induction has two constituents, one of degree
$q^{2t}$ times the other. For $t>1$ this follows on the special
orthogonal group by the rule for adding one hook in \cite[Theorem~1(a)]{Mal20}
and the degree formula for symbols in \cite[pp.~471, 476]{Carter85},
as in the proof of \eqref{lsalt:charge}.
For $t=1$ these are the trivial and Steinberg degrees $1,q^2$
at connected nonsplit rank $2$. The unequal degrees distinguish
the two directions already on the connected group. By the resolvent formula the
residues at the two eigenvalues $\alpha,\beta$ are
$-\beta/(\alpha-\beta)$ and $\alpha/(\alpha-\beta)$.
Their ratio and $\alpha\beta=-1$ give
the eigenvalues $q^t,-q^{-t}$ up to simultaneous sign. At rank $0$ the
eigenvalues are $1,-1$. The seminormal rule at level $2$ labels the
successors by bipartitions, with these two initial eigenvalues times
$q^{\text{content}}$. In particular the irreducible characters of
the full group above unipotent characters are fixed individually by
the field automorphism and a lift of $\Frob$.
As in Lemma~\ref{lem:bcdcoeff}, both automorphisms preserve unipotence
and cuspidality, and the spectra on first induction distinguish
the two extensions of a cuspidal character of positive rank. All
subsequent additions are distinguished by rational eigenvalues.
In the series starting in rank $0$ the sign twist interchanges the two
partitions, since the dot changes sign. It exchanges distinct series
for $t>0$. This proves the assertions about the sign twist and invariance
without choosing extensions of the connected characters along
the tower.

Use charges $s_1=t,s_2=-t$ and entries $r_l$ on the two
rows as in \eqref{eq:bcepoles}, with the corresponding choice of signs for
$z_l=\pm q^{r_l}$. Equation~\eqref{eq:bcepoles} holds with
these charges by telescoping. The $p$-part of
the degree divided by the group order is the $p$-part of
\[
           \frac{\prod_{l<b}|z_l-z_b|}
                {\prod_l\prod_{a=1}^{r_l}(q^{2a}-1)} .
\]
At the initial vertex this is the degree formula for a cuspidal unipotent character,
with factors which are powers of two omitted. It persists along
every path. Indeed the degree of the constituent obtained by raising
$r_l$ by one, divided by the degree of $F\chi$, is the residue of
$1/(z B_\chi(z))$ at $z=q^{1-c}z_l$, namely
\[
       \frac{q-1}{q^{2r_l+2}-1}
                  \prod_{b\ne l}\frac{qz_l-z_b}{z_l-z_b}.
\]
Dividing by $q-1$ gives exactly the change of the preceding
quotient, and also that of the normalised degree up to a
$p'$-factor by the parabolic index. This includes the step from
zero, where the full group has order $2(q-1)$ and the index is $2$. Thus a
character of defect $0$ of the full group has no gap on an $h$-runner for odd
$d$, or on a runner changing rows at each step of size $h$ for
even $d$, by the valuation calculation of Section~\ref{sec:bceven}.

\emph{Reflections at a maximal Brauer pair.}
Choose a block $b$ of $K$ over $a$ as in
Lemma~\ref{lem:devenpair}. Write $\rho$ for the unique ordinary
irreducible character of the corresponding block of $\mathrm{O}(V_0)$
of defect $0$. It lies over a unipotent character by
\cite[Theorem~9.12(ii)]{CE04} on the special orthogonal group and
Clifford theory. Each covering block and the block $a$ are fixed
individually by field automorphisms and $\Frob$.
Indeed in cycle coordinates one may compose a field automorphism
with conjugation to preserve $P$. On the fixed space it acts
by a field automorphism up to isometry. Hence the preceding
character calculation gives invariance of the maximal pair and of the block.

Apply the calculation with paths ending at the initial line and the Brauer construction on tensor products of
Section~\ref{sec:bcereflect} at $P$. Every rational line stable
under $P$ is fixed pointwise since $d>1$. Splitting off one
hyperbolic pair in the fixed space leaves its orthogonal complement
outside $V_0$ unchanged, with centraliser $T$ there. Thus the
Brauer construction gives the induction bimodule for the fixed
space tensored with $kT$, including in the smallest rank.
The dot is again multiplied by $q^{-hj}$, and the diagonal
coefficient of its square remains $1$ in $k$. Thus the reflections
at $i$ on the fixed space and at $q^{-hj}i$ on the whole space
correspond on maximal pairs, leaving the principal block of $T$
unchanged. As before,
one uses ordinary powers divided by factorials in the rational
split Grothendieck group after the Brauer construction. The
reflected block on the fixed space still covers a unipotent block
and has defect $0$ by the action on characters and preservation
of defect orders. Its charges stay fixed. These reflections are invariant
under field automorphisms on both sides and $\Frob$. In the
nonsplit tower use the field automorphism on hyperbolic coordinates with
the interchange in the defining rational structure on the last
plane, as in Section~\ref{sec:bcdlinear}.

For $d=2h$ the runner permutations and even translations in
Lemma~\ref{lem:bcdreflection} take $\rho$ to the initial vertex
of the series, with $2t\le h$. For $d=h>1$ odd take the large
increasing translations of Section~\ref{sec:bceven} with the
two different slopes there. In either case, when $b$ is fixed
by $\tau$, use instead the sequence of reflections in
Lemma~\ref{lem:bcdreflection}(3). Indeed then $t=0$ and the two
rows are equal. The sequence reaches zero for even $d$, and for
odd $d$ it uses the same increasing translation on both rows,
giving equal rows of positive rank. For $h=1$ equal rows
already give the empty symbol. When $\tau$ fixes $b$, the reflection
complex between the blocks of the full groups is invariant also under
twisting both actions by the sign character, by the interchange above.

\subsection{The positive cycles}
Suppose $d=h>1$ is odd. Continue to write $K,b,m,\rho$ for the
full group, block, rank of the fixed space and character after
the translations. Thus $m>0$. Write
\[
 A=\mathrm{GL}_h(q),\qquad
 M=A^j\times\mathrm{O}(V_0),\qquad
 J=((A\rtimes C_2)\wr\mathfrak{S}_j)\times\mathrm{O}(V_0).
\]
Use the interchanges of hyperbolic pairs. Let $f$ be the product of
the principal blocks of the linear factors and the block of $\rho$.
The normaliser of $P$ is contained in $J$. The algebra $kJf$ is a
single block by the argument with the distinct vertices of the
summands on $M\times M$ in Section~\ref{sec:bcebound}. The claim is
that the Green correspondent of $kKb$ on $K\times J$ induces a
splendid Morita equivalence.

Let $Y$ be the bimodule for induction from $M$ to $K$ with the
successive block projections of Section~\ref{sec:bcebound}. In fact,
\[
                      \dim\End_{kK}(Y)\le 2^j j!\dim kMf.
\]
Here are the details that concern the full group. For a
parabolic stabilising a totally singular space, the Levi
quotient is the general linear group on that space times the
full isometry group on its perpendicular quotient. The double
cosets for two such spaces are given by the same refinement
as for the symplectic group. Indeed split out the common
space, the pieces in mutual perfect duality and the remaining
perpendicular pieces, and complete to hyperbolic pairs. Witt's
lemma gives transitivity for each such choice of dimensions, since either component
of the isometry group is allowed. The corresponding Mackey
terms use Harish-Chandra restriction for the flags on these pieces.
Indeed in a basis adapted to both spaces the common Levi subgroup
acts by block diagonal matrices, and one averages over the
unipotent radicals on either side. In particular the constituents
on the general linear factors obtained from a character of the full
group above a unipotent character are unipotent, by restriction
to the special orthogonal group.

Consequently the induced characters $[\xi,\lambda]$ of
Section~\ref{sec:bcebound} are again irreducible with distinct
labels. For a contribution from a nonidentity double coset some
chosen cuspidal character of a general linear group would have to occur
in the cuspidal support of a unipotent character or be dual to another
chosen character. One can replace one cuspidal character by its dual by moving
that linear factor next to the fixed space and interchanging
its two dual spaces. Indeed, with the other factor unipotent,
the two resulting inductions are irreducible by the same
argument and have nonzero scalar product from the double coset
of the interchange. One may do this at each induction step by
transitivity, permuting linear factors inside a general
linear group. On adjoining a line with trivial character to
$[\xi,\lambda]$, the proportions of the degrees of the constituents
agree with those for $\lambda$ by the index calculation there. This requires the comparison
all the way back to the first vertex, which can have rank
$0$ even though the translated $m$ is positive. Write
$\kappa_u=|K_u|/q^{u(u-1)}$ for the full isometry group of
rank $u$ in the tower, with $K_0=1$ in the split case.
This includes the factor $2$ from the two components at positive rank.
For a linear factor of rank $b$ the unipotent radical has order
$q^{2bu+b(b-1)/2}$, so
\[
 \frac{[\xi,\lambda](1)}{\kappa_{u+b}}
 =\frac{\xi(1)}{|\mathrm{GL}_b(q)|_{2'}}
    \frac{\lambda(1)}{\kappa_u}.
\]
At $u=0$ the two families of maximal singular spaces together
form one orbit, with Levi quotient $\mathrm{GL}_b(q)$. The
first induction from rank $0$ gives the two extensions of the
trivial character of $\mathrm{SO}_2^+(q)$, of equal degree. Restriction along a
line cannot use the cuspidal support of $\xi$ since $h>1$. Thus in
this case the series with fixed $\xi$ begins at $[\xi,1]$ and
the first two proportions still agree.
It follows that the initial eigenvalues of the dot agree up to common sign.
The two Young graphs have the same orientation
by the ratio of the horizontal to the vertical degree
$q^{-1}(q^{-1}\alpha-\beta)/(q\alpha-\beta)$, also when
$\alpha=-\beta$.

After projection to blocks, \eqref{eq:bcepoles} again determines
the bead counts on the runners of each row up to additive constants
and interchange of the rows. With different slopes use the range
bound of Section~\ref{sec:bcebound} to exclude interchange.
With equal rows interchange has no effect on the initial
counts. Thus the counts agree in either case. The crossings on
flags in the added linear space give exactly the same Hecke
subalgebra of type $\mathsf{A}$ on the last $h$ steps. Hence the calculation
with skew characters and bead moves in Section~\ref{sec:bcebound}
applies to the two \emph{ordered} partitions for the full group.
The hook on runner $a$ gives a single bead move on either
row with multiplicity $1$. With $l_a$ such hooks the squared
path multiplicities sum to at most $2^{l_a}l_a!$ as before.
The calculation for the cuspidal characters of the linear groups
and the number of orderings are unchanged. Thus the multinomial sum
of Section~\ref{sec:bcebound} gives the claimed bound with the
degree $\rho(1)$ on the full group.

The proof of Proposition~\ref{prop:bceven} using the Green
correspondent now proves the claim. In particular the Brauer
construction at $\DD P$ gives the indecomposable regular bimodule
of the block of $\Cent_K(P)$, and $J=M \Norm_J(P)$.
The Green correspondent is invariant under field automorphisms
and $\Frob$, after conjugation on each linear factor as in that proof.
When $\rho$ is fixed by $\tau$ it is also invariant under
twisting both actions by the sign character. Indeed $g\mapsto\tau(g)g$ gives an
isomorphism between the restrictions of the regular bimodule of
$kKb$ before and after twisting and preserves the isomorphism
class of the summand with vertex $\DD P$.

\subsection{Restriction to the special orthogonal group}

\begin{proof}[Proof of Proposition~\ref{prop:deven}]
At defect $0$ use the identity for both groups. If $|P|>1$
and $P$ is cyclic, use Section~\ref{sec:cyclic} for $G$
and then Lemma~\ref{lem:jaup} for $K$, since $a$ is $K$-stable
by Lemma~\ref{lem:devenpair}. Thus it suffices to assume
$j\ge2$. First specify the groups to which the equivalence is transferred.

For even $d$ first work in the special group obtained after the reflections.
The proofs of Propositions~\ref{prop:bcempty}
and~\ref{prop:bccusp} apply with the Dickson invariant.
Indeed all the required algebraic centralisers are connected
by the weight calculation of Lemma~\ref{lem:devenpair}.
In the normaliser calculation parity can be corrected on
any nonzero fixed space by the interchange in the last pair
commuting with the rational structure. The group automorphisms in
the statement come from isogenies commuting with Frobenius.
Thus for $t=0,1$ the same argument with a regular eigenvector applies,
allowing one zero coordinate when $t=1$. The torus on this fixed plane
has order $q+1$ prime to $p$ since $2\le h$.
At $d=2$, $t=0$ and Frobenius acts as $-q$ on
cocharacters, so use Corollary~\ref{cor:dlopposition} directly.
For $t\ge2$ the fixed group is
$\mathrm{SO}_{2t^2}^{(-1)^t}(q)$ with its unique cuspidal
unipotent character. The choice of a face and the argument with
chambers in Proposition~\ref{prop:bccusp} use the same root
system and Frobenius, with sign of the whole space $(-1)^{j+t}$.
The trace calculation uses the same matrix algebra of the block
of defect $0$. For each $Q\le P$ the Brauer construction at $\DD Q$
has the same product description by reciprocal weights. Thus the bound
in the statement suffices
also in even characteristic.

For odd $d$ compose the reflection equivalence of the full
groups with the Green correspondence to obtain the block $kJf$.
It has the required normalised equivalence invariant under field
automorphisms and $\Frob$ by the product of cyclic complexes on
$M$ and Lemma~\ref{lem:jaup}. If $\tau$ fixes the block, the argument
also needs the subgroup $J^+=J\cap G$. Write $M^+=M\cap G$.
Then $f=f_0+f_1$ is the sum of two $M^+$-blocks interchanged
by $J^+$, since $m>0$ and an improper isometry on the fixed space
can be paired with an interchange of dual spaces.
The corner at $f_0$ of $kJ^+f$ is the block of
$\Stab_{J^+}(f_0)$ with idempotent $f_0$. Indeed the argument
with distinct vertices for $M$ applies to this stabiliser over $M^+$,
since it contains $M^+$, has index over $M^+$ prime to $p$ and
$\Cent_{J^+}(P)\le M^+$. The corner is full. The construction in
the proof of Lemma~\ref{lem:bcdliv} for the stabiliser of an idempotent
therefore gives the normalised equivalence for $kJ^+f$,
including conjugation by elements of $\Norm_J(P)$ outside $G$.
If a pair exchanges $f_0,f_1$, compose it with conjugation by
an element of $\Norm_{J^+}(P)$ exchanging them. The interchange of
dual spaces followed by a change of basis on the linear factor
can be chosen to preserve $P$. The product of the cyclic complexes
and the identity on the fixed space is invariant under the resulting
pairs. Apply
Lemma~\ref{lem:jaup} on the stabiliser and
Lemma~\ref{lem:jatop} to the Morita equivalence given by the full idempotent $f_0$.

For the original $G$ and $K$, suppose first $a=b+\tau b$ with
$b\ne\tau b$. For even $d$ first extend from the special group
after reflection to the full group by Lemma~\ref{lem:jaup}, using
the subgroup of index $2$. For odd $d$ use $kJf$. Apply
Lemma~\ref{lem:jatop} to obtain the result for $b$ and then for
$a$ by projection $x\mapsto xb$ as in \eqref{eq:bcdprojection}.
This projection commutes with field automorphisms and $\Frob$,
and conjugation by an improper isometry on the special group
extends to an inner automorphism on the full group.

If $a=b$, the composite equivalence between the blocks of the full
groups is invariant under twisting both actions by the sign
character. Both block idempotents belong to the group algebras
of the subgroups of index $2$. By Lemma~\ref{lem:alt-grade}
the even component gives a splendid Rickard equivalence to the
block of the special group or of $J^+$. As at the end of the proof
of Proposition~\ref{prop:bcdlinear}, for the field and coefficient
automorphisms it may be necessary to compose the action on the second group with
conjugation by an improper isometry. The normalised complex for
that group is invariant under this conjugation. Simultaneous
conjugation by improper isometries preserves the even component.
This proves the assertion for $G$ by
Lemma~\ref{lem:jatop}. Finally for each covering block use
Lemma~\ref{lem:jaup} from the special group, since the sign
is trivial there.
\end{proof}

\section{The two even orthogonal eigenspaces}
\label{sec:disolated}

Work at odd $p$ with $q=r^f$ odd, $p\nmid q$,
$d=\operatorname{ord}_p(q)>1$, $h=\operatorname{ord}_p(q^2)$
and $L=(q^{2h}-1)_p$. Write $G=\mathrm{Spin}_{2n}^\epsilon(q)$.
In the following theorem consider only diagram automorphisms
preserving the vector node. In rank $4$ one may choose this node
by relabelling if the image of the group of automorphisms on the
diagram has no element of order $3$.

\begin{thm}\label{th:disolated}
Let $n\ge4$. Let $s$ be a rational semisimple $p'$-element of
the adjoint dual group whose lift $t$ to the special orthogonal group has
eigenvalues $+1,-1$ with multiplicities $2a,2b\ge4$.
Assume $F(t)=t$ or $F(t)=-t$. In the second case $a=b$.
Then a block in this series with abelian defect admits a normalised
splendid Rickard equivalence with its Brauer correspondent,
invariant under all pairs of standard automorphisms preserving the
vector node and powers of $\Frob$ which together preserve the block
and defect group. This holds
also for central quotients and the induced automorphisms.
\end{thm}
\begin{proof}
The case $d=2$ is Proposition~\ref{prop:bcnegative}.
For $d>2$ use Theorem~\ref{th:dns} if the eigenspaces are
interchanged and Theorem~\ref{th:dsq} if they are rational.
These proofs use Theorems~\ref{th:mixedgraph}
and~\ref{th:bcdirect}(1) for even $h$ in the first case
and for even $d$ in the second.
\end{proof}

\begin{cor}\label{cor:dall}
Let $p$ be any prime and $q$ any prime power. Then a minimal
counterexample to \eqref{eq:strong} in the sense of Theorem~\ref{th:main}
cannot occur on a central quotient of $\mathrm{Spin}_{2n}^{\epsilon}(q)$,
$n\ge4$, for automorphisms lifting through the spin group.
\end{cor}
\begin{proof}
For $p=2$ use Theorem~\ref{th:two}. In defining characteristic
the root subsystem of type $\mathsf{A}_2$ and \cite[Theorem in \S8.5]{Humphreys}
exclude positive abelian defect. In cross characteristic
apply Corollary~\ref{cor:isod}. An isolated element lifts to a
matrix with only eigenvalues $\pm1$, since every other
reciprocal pair gives a central torus of the connected
centraliser. Each nonzero multiplicity is even and at least
four, since an orthogonal summand of dimension $2$ would also
give a central torus. In even characteristic the element must be
the identity. For the identity in any characteristic, and
for rank $4$ when $d>2$, use Corollary~\ref{cor:dufinal}
below, since $4<ph$ for $d>2$. For $d=1,2$ use
Corollary~\ref{cor:bcpositive} and Proposition~\ref{prop:bcnegative}.
In the remaining ranks the diagram automorphisms preserve the
vector node. Rationality in the adjoint group gives $F(t)=\pm t$
on the lift. Thus Theorem~\ref{th:disolated} applies.
\end{proof}

\subsection{The exceptional multiplier in even orthogonal type}\label{sec:dex}
\begin{prop}\label{prop:dexceptional}
Let $p$ be odd and let the simple quotient be of type
$D_n(q),{}^2D_n(q)$ for $n\ge4$, or $\vphantom{D}{}^3D_4(q)$.
Then all quasisimple covers have centre of order prime to $p$.
In defining characteristic no block has positive abelian defect.
The only exceptional multiplier is that of $D_4(2)$. For this
simple group and all its perfect central covers $G$, any block $b$
with abelian defect group $P$ has a complex as in \eqref{eq:strong}
invariant under $\mathcal{A}(G,b,P)$. For the triality groups
\eqref{eq:strong} holds by Theorem~\ref{th:g2}.
\end{prop}
\begin{proof}
By \cite[Chapter~5, Table~1]{ar12116350} and \cite{GLS98} the
only exception to the usual simply connected cover is
$S=\Omega_8^+(2)$, with Schur multiplier $C_2^2$ by
\cite[p.~85]{Atlas85}. The usual centre
has order dividing $4$ by the weight lattice, and is trivial
for triality since the three nonidentity central elements in
odd characteristic are cycled. In defining characteristic lift
through the central $p'$-kernel to the simply connected group.
Positive defect is full by \cite[Theorem in \S8.5]{Humphreys}.
The root groups of the subsystem of type $\mathsf{A}_2$ in
Section~\ref{gr:12.3} give a nonabelian Sylow subgroup in
all three cases, including triality.

For $S$ it suffices to work on $S$ and one double cover $G=2.S$.
Indeed triality permutes the three kernels of order $2$
transitively by the fusion of central classes in \cite{CTblLib,GAP}
given in Section~\ref{gr:12.16}. The pairs stabilising
the block and defect group preserve the kernel of the central
character since its values are signs. Inflation from the quotient
by this kernel induces isomorphisms on the block algebras and
their Brauer correspondents, preserving $p$-permutation bimodules
and twisted diagonal vertices since the kernel has order prime to $p$.
The pairs act on the quotient. Normalisation is again possible by Lemma~\ref{lem:top}.

The odd part of $|G|$ is $3^5 5^2 7$. For faithful blocks
of defect at least $2$ the possibilities are block $7$ at $3$ and block $27$
at $5$ by Section~\ref{gr:12.16}. The same calculation of blocks
from the ordinary table \texttt{2.O8+(2)} in \cite{CTblLib,GAP}
gives only block $1$ at each of $3,5$ among the nonfaithful
blocks of defect at least $2$. At $3$, blocks $1$ and $7$ have
full defect and contain characters of positive height of degrees
$210$ and $672$, respectively. Their defect groups are therefore nonabelian by
\cite[Theorem~1.1]{KM}. For cyclic defect use Section~\ref{sec:cyclic}.

Hence take $p=5$. For the principal block of $S$ use
Lemma~\ref{lem:dfourunip} at $q=2$, $d=4$, which includes
triality and all the required coefficient automorphisms.

It remains to compare block $27$ of $G$ with its principal block.
Construct a complex of $p$-permutation bimodules inducing a stable
equivalence and lift the images of the simple modules. For a
two-sided tilting complex between these blocks, apply
Lemma~\ref{dnew:double} and inflate the principal block of $S$.

\smallskip\noindent
\emph{Restriction to a Sylow $5$-subgroup.}
Realise $G=W(\mathsf{E}_8)'$ on the root lattice as in Section~\ref{gr:12.16}.
Let $V$ be the third exterior power of the reduction of this
lattice. The character of the reflection representation restricted to $G$
is character $54$, the unique irreducible character of degree $8$.
Its third exterior power is character $55$ of degree $56$. Indeed
the third exterior power of a character
$\chi$ takes at $x$ the value
\[
  \bigl(\chi(x)^3-3\chi(x)\chi(x^2)+2\chi(x^3)\bigr)/6 .
\]
In the Brauer table the restriction of character $55$ to the
$5$-regular classes is irreducible, with number $46$
in block $27$. Let $z$ be the central involution. In the
$\mathsf{A}_4\oplus \mathsf{A}_4$ model write
\[
 \mathsf{A}_4=\{a\in\Z^5:\textstyle\sum a_i=0\},\qquad
 w=(4,-1,-1,-1,-1)/5 .
\]
Adjoining $(w,2w)$ gives the $\mathsf{E}_8$ lattice, since the extension
is even unimodular of rank $8$. Take as generators $g,h$ of $P$
a $5$-cycle on each copy. The two coordinate lines of $P$
are distinguished from the other four, denoted by $\mathcal{L}$,
by the values $3,-2$ of the reflection character. In particular
fusion preserves this distinction, and so do all automorphisms
stabilising $P$ since the character of degree $8$ is unique.
Write
\[
  Y=\bigotimes_{L\in\mathcal{L}}
       [\,k[P/L]\longrightarrow k\,],\qquad W=\HH^0(Y)
\]
with augmentations in degrees $0$ and $1$. The claim is
\begin{equation}\label{eq:dexsource}
               W\iso V|_P\oplus(kP)^8 .
\end{equation}

The verification of~\eqref{eq:dexsource} uses row vectors over $\FF_5$,
with exterior and tensor bases in lexicographic order.
Let $x=g-1,y=h-1$. On the lattice modulo $5$ a cyclic vector
$v$ is the class of $(w,2w)$, with basis
\[
           v,\ xv,\ x^2v,\ x^3v,\ x^4v,\ yv,\ y^2v,\ y^3v .
\]
Indeed the first differences generate the two root sublattices
under the cycles. Here $xy=0$ and $x^4v+y^4v=0$ by summing
the five translates on each factor and using $5(w,2w)=0$
in the reduction. The minors of order $3$ of $1+x,1+y$ give the matrices
on $V$. For $W$ take the tensor product over $i=1,2,3,4$ of the
pairs $(J,J^i)$, where $J$ is the upper Jordan block of size $4$
with eigenvalue $1$. On $W$ the rank of $x^4y^4$ is $8$.
Take the first $8$ independent rows in order. The corresponding
standard vectors generate a free summand of dimension $200$,
by injectivity on the socle. This summand is spanned by the $x^a y^b$
translates with $0\le a,b<5$, and take the first independent
standard vectors modulo this span as quotient basis.
The equations $g_V D=Dg_{\mathrm{quot}}$ and $h_V D=Dh_{\mathrm{quot}}$
have a solution space of dimension $136$. Writing the entries
of $D$ row by row, take the basis of this space in reduced row echelon form.
Its first vector gives a matrix of rank $56$. Thus the
quotient is isomorphic to $V|_P$, proving \eqref{eq:dexsource}.

\smallskip\noindent
\emph{Resolving the tensor factor.}
The product $Y\otimes_k Y^\vee$ is homotopy equivalent to its homology
in degree $0$. For each factor before inflation the two ends of the
product are free over the cyclic quotient, so they split off.
The same statement holds for $D=\Ind_P^G Y$ by the double coset
formula. Each intersection involves a restriction and a conjugate
restriction of $Y$ that agree, since fusion is controlled by
$\Norm_G(P)$ and it preserves $\mathcal{L}$. In particular
\[
            \End_{K^b(kG)}(D)\ \xrightarrow{\HH^0}\
                          \End_{kG}(\HH^0 D)
\]
is an isomorphism, by taking invariants in the splitting of $D\otimes_k D^\vee$.
By \eqref{eq:dexsource} and since $p\nmid |G:P|$, $V$ is a direct summand of
$\HH^0 D$. Lift this summand to a minimal complex $L$ with
$\HH^0 L=V$. By uniqueness its class is invariant under the pairs
stabilising $P$, since they preserve $D$ and $V$. The complex
$L\otimes_k L^\vee$ is homotopy equivalent to $\End_k V$.

For $1\ne Q\le P$ the complex $L(Q)$ has homology only in degree
$j=3$ if $Q\in\mathcal{L}$ and $j=4$ otherwise. This follows on
$D$ from the same assertion on $Y$, by taking the fixed cosets
and using fusion. The dimension of $\HH^j L(Q)$ is $4$ in
the first case and $1$ otherwise. Indeed its endomorphism
space is $(\End_k V)(Q)$ by the splitting of $L\otimes_k L^\vee$. Compute this
quotient using \eqref{eq:dexsource}, since the added free terms
give zero after the endomorphism construction at $Q$. On $Y(Q)$
there is just one augmentation left for $Q\in\mathcal{L}$, and
none otherwise.

For a $5'$-element $s\in \Cent_G(Q)$ and $Q=\langle u\rangle$ a
line, the Brauer character of this homology at $s$ is
$(-1)^j\chi_{55}(us)$. To construct the lift, form $D$
over a sufficiently large complete unramified discrete valuation
ring. Its endomorphism complex of group maps reduces to the
one over $k$ termwise by permutation bases. The latter has
vanishing first cohomology by the splitting just proved.
For the integral endomorphism complex the cohomology sequence
of multiplication by $5$ therefore gives surjectivity of
multiplication by $5$ on its first cohomology. This cohomology
vanishes by Nakayama's lemma. The same sequence gives
surjectivity on degree-zero cohomology under reduction. Since
homotopies lift termwise, the chain endomorphisms lift as well.
An idempotent chain map selecting $L$ then lifts by completeness.
The lifted summand has free homology concentrated in degree $0$
by the same assertion modulo $5$ and splitting over the
valuation ring. Its character must be $\chi_{55}$, by the
simple reduction and the decomposition matrix. Indeed $\chi_{55}$
is the only ordinary irreducible character reducing to character $46$. On each lifted
$p$-permutation lattice the trace of $us$ equals the Brauer
character at $s$ of the Brauer construction at $Q$. Indeed restrict to
$Q\times\langle s\rangle$ and take the eigenspaces of $s$,
where only trivial $Q$-summands contribute. Take alternating
sums to obtain the formula.

\smallskip\noindent
\emph{Brauer constructions at nonidentity subgroups.}
Let $b_0,b_1$ be the principal and faithful blocks of full defect of
$G$ respectively. Write
\[
     U=b_1(L\otimes_k kG)b_0
\]
with diagonal left action and regular right action. Its terms are
$p$-permutation bimodules with vertices conjugate into $\DD P$, and
$U(\DD Q)$ is the same construction on $L(Q)$ and $\Cent_G(Q)$
with the Brauer images of the idempotents. At $P$,
$\Cent_G(P)=P\times\langle z\rangle$ by Section~\ref{gr:12.16}, so the homology of the latter complex is
the regular $kP$-bimodule with opposite characters of $\langle z\rangle$
on its two sides, in degree $4$. Here $z$ acts by $-1$ on $L$, since
one may project to this central character when lifting $V$.
In fact the homology at $\DD P$ is projective over
$k[\Norm_{G\times G}(\DD P)/\DD P]$. Its restriction to the Sylow subgroup
$(P\times P)/\DD P$ is regular. The terms there are projective
as well, since $\DD P$ is maximal among possible vertices.
Thus the complex is homotopy equivalent to this indecomposable module
in degree $4$. There is a unique indecomposable summand $T$ of $U$
in the homotopy category nonzero at $\DD P$. Its isomorphism
class is invariant under the pairs stabilising $P$, by uniqueness
and the invariance of the two blocks of full defect with their
respective central characters.
Write $M=\HH^0 T$.

At a line the centraliser in $S$ is $Q\times\mathfrak{A}_5$.
In fact in the torus description an element of order $5$ acts
on one or both of the two orthogonal spaces of dimension $4$ of minus type.
The first centraliser is $C_5\times\Omega_4^-(2)$ and the second
is $\mathrm{GU}_2(4)$, both of the stated shape. For the latter,
the two equivalent irreducible modules of dimension $4$ give a Hermitian
multiplicity space over $\FF_{16}/\FF_4$ and the scalar centre
splits off the special unitary group. Equivalently the factors
so obtained have order $300$, the centraliser order in
\texttt{O8+(2)} in \cite{CTblLib}.
Centralisers lift through the central involution since the
elements of order $5$ have unique lifts of order $5$.
Consequently $\Cent_G(Q)=Q\times K$ with
\[
 K=\begin{cases}
     C_2\times\mathfrak{A}_5& Q\notin\mathcal{L},\\
     \mathrm{SL}_2(5)& Q\in\mathcal{L}.
   \end{cases}
\]
Indeed the Schur multiplier of $\mathfrak{A}_5$ has order $2$,
so its central extensions by $C_2$ are the split extension and
$\mathrm{SL}_2(5)$. For $Q\notin\mathcal{L}$ the reflection representation
has nontrivial eigenspaces of dimension $1$ for $u$ on which
$z$ acts negatively, excluding a perfect $K$. In the second case
all eigenspaces have dimension $2$, excluding a faithful
$\mathfrak{A}_5$-action. Indeed $\mathfrak{A}_5$ has no
nontrivial ordinary irreducible character of degree at most $2$,
and the reflection representation is faithful. Each $\br_Q(b_i)$ is the unique block
of full defect with its central character. No block of smaller defect
can occur since a Brauer pair with subgroup $Q$ extends to a maximal
one with abelian defect.

If $Q\notin\mathcal{L}$ the homology of $L(Q)$ therefore gives
the nontrivial character on the central involution. If $Q\in\mathcal{L}$
it is the faithful simple $kK$-module of dimension $4$. Indeed at
an element of order $3$ its Brauer character is $1$, since $j=3$ and $\chi_{55}$
takes the value $-1$ on $15B,15C$ above $5B,5C$. The faithful
simple $kK$-modules have dimensions $2$ and $4$ and respective
values $-1,1$ at order $3$, by the Brauer table of \texttt{2.A5}
in \cite{CTblLib}. Here $Q$ acts trivially on the Brauer construction.
Tensoring with the simple module of dimension $4$ gives a stable equivalence
between the two blocks of full defect of $K$. Its restriction to a
Sylow subgroup is the single Jordan block of size $4$ by the
symmetric cube description, so its tensor square is trivial plus
projectives by restriction and splitting off the scalar line.
Projection removes only a block of defect $0$. After removing
the projective bimodule summands one obtains a Morita equivalence by
\cite[Theorem~2.1]{hfLinck}. Indeed, denoting the simple modules
by their dimensions, $1$ maps to $4$, and $2$ maps back to $3$
since $2\otimes4=3\oplus5$ and $5$ has defect $0$. This tensor
formula follows by splitting multiplication onto the fourth
symmetric power.
Thus the homology of $U(\DD Q)$ is the regular $kQ$-bimodule
tensored with a Morita bimodule and possibly projective
$K$-bimodules.

It remains to show that at every line $T$ gives exactly the summand inducing the Morita equivalence.
Let $J=G\times G$ act as usual on the bimodules. The complex
$\End_k^\bullet(T)$ splits over $J$ to $E=\End_k(M)$ in
degree $0$, since the corresponding splitting on
$L\otimes_k kG$ follows by tensoring the splitting on $L$ with
$\End_k(kG)$. Thus $E$ is a $p$-permutation module and
\[
  E(\DD Q)\iso\End_k(\HH^j T(\DD Q)),\qquad
  E^J\iso\End_{K^b(kJ)}(T)
\]
as algebras by the natural maps on homology. In the first formula
one can take cycles of the split complex, apply the Brauer
construction and take homology. The cycles and boundaries split
as modules, and composition induces the algebra map on homology.
In particular the local homology cannot vanish, by transitivity
to $\DD P$ on $E$.

Let $R=\DD Q$, $\bar J=\Norm_J(R)/R$. A projective summand of this
local homology over $\Cent_J(R)/R$ would give one over $\bar J$.
Indeed the remaining quotient is cyclic of order dividing $4$,
so induction of the restriction is the sum of the character
twists. Projection onto a nonzero projective summand would give
a nonzero idempotent of $E(R)$ of the form $\Tr_1^{\bar J}(a)$.
Lift $a$ to $E^R$ and transfer to $E^J$. Its image at $R$ is
that idempotent. Indeed by the Mackey formula the terms from
elements outside $\Norm_J(R)$ are traces from proper subgroups of $R$. The image of the transferred element at
$\DD P$ is zero since $|R|<|\DD P|$.
This contradicts locality of $E^J$, since the lift would be
nonnilpotent and hence a unit. Thus no projective contribution
remains. The regular $kQ$-bimodule tensored with the Morita part
is indecomposable, since the two endomorphism algebras are local.
This proves the assertion.

Both tensor products of $T$ with its dual over the middle block
are homotopy equivalent to their homology as bimodule complexes.
Indeed before projection to summands, the two products for
tensoring with $L$ are given by tensoring with $L\otimes_k L^\vee$
and $L^\vee\otimes_k L$, so the assertion follows from the splitting for $L$.
Their homology consists of the corresponding tensor products
for $M$ by projectivity on each side. At each $\DD Q$,
$1\ne Q\le P$, the formula for the Brauer construction of a tensor
product \cite[Theorem~6.7 and the sentence following Proposition~8.2]{ar231210258}
has just the diagonal factorisation up to intermediate
conjugation, since both complexes have vertices conjugate into
$\DD P$ inside $G\times G$. Indeed every contributing injection
is a conjugation in $G$, and the intermediate centraliser block
is unique by the preceding calculation. The local homology of either
product is therefore the regular centraliser block, by the
Morita calculation and one-sided projectivity of its local
homology. At $P$ the intermediate action can use the same element of
$\Norm_G(P)$ on both sides of the tensor product. Thus this is
equivariant for $\Norm_J(\DD P)$ since
the additional scalar action on the Brauer construction cancels
against its dual. The correspondence for indecomposable
$p$-permutation modules gives the regular block summand from $P$,
and the dimensions at the lines exclude any further
nonprojective summand. Hence $T$ is invertible modulo projective
bimodules and $M$ gives a stable equivalence of Morita type.

Moreover $M$ is self-dual as a $kJ$-module. Indeed it is the
unique summand of vertex $\DD P$ up to conjugacy in the self-dual
$b_1(V\otimes_k kG)b_0$. Here $V$ is self-dual by the
unimodular form on the lattice and its exterior cube, and
both blocks are self-dual. The bimodule is relatively
$\DD P$-projective since $V\otimes_k kG$ is induced from
$\DD G$. The splitting of the endomorphism complex above
gives a bijection between the summands of $U$ in the homotopy
category and those of its homology.
For a module summand $M'$ relative to $\DD P$, the identity
is a transfer from $\DD P$. If $\End_k(M')(\DD P)=0$, it is
therefore a sum of transfers from proper subgroups, excluding
this vertex. Conversely a smaller vertex forces this quotient
to vanish by relative projectivity. This proves the uniqueness
by the calculation of $U(\DD P)$. In particular tensor by
$M$ commutes with contragredient duality. Indeed the dual of
a tensor over a group algebra uses invariants in place of
coinvariants, which are isomorphic by the norm since the bimodule is
one-sided projective.

\smallskip\noindent
\emph{Images of the simple modules.}
Number the simple modules in each block from $1$ to $10$.
For $b_0$ and $b_1$, respectively, use the following orders of
the irreducible Brauer characters of \texttt{2.O8+(2)} in \cite{CTblLib}.
\[
 (1,2,7,8,9,17,18,19,24,35),\qquad
 (45,46,47,49,50,51,54,55,57,62).
\]
Row $i$ of $R$ gives the composition multiplicities in
the image of simple module $i$ of $b_0$ under tensoring with
$M$, and in row $i$ of $V'$ those for simple module $i$ of
$b_1$ under the adjoint functor. These are bounded by the
corresponding multiplicities for tensoring with $V$ followed
by projection to the block.
The table gives these bounds and the Cartan matrices $C_0,C_1$
in the same orders, with the entries of each row concatenated.
\[
\begin{array}{c|cccc}
 &\text{bound on }R&\text{bound on }V'&C_0&C_1\\\hline
1&0100000000&0100000000&5022200010&5020012201\\
2&1401100000&1400001100&0500022211&0402200010\\
3&0011100020&0000010000&2031110020&2051121122\\
4&1001012000&0101022011&2013101020&0214201022\\
5&1000110200&0100120211&2011300120&0212400122\\
6&0134400051&0000000001&0210041122&1020042201\\
7&3013037112&1303017132&0201014122&2011024102\\
8&3010331712&1300311732&0200111422&2010121402\\
9&0021101105&1230041132&1122222251&0122200031\\
10&1043323318&0121144468&0100022214&1022212214
\end{array}
\]
To obtain the bounds, multiply the Brauer characters by
character $46$ and expand in all the irreducible Brauer characters,
taking only constituents in the other block. Equivalently, use
the basic sets for the two decomposition matrices and multiply
the ordinary characters by character $55$ before reduction.
The Cartan matrices are the products of the transposed decomposition
matrices with the decomposition matrices. All these simple modules
are self-dual, as follows also from rationality of the ordinary
characters of the two blocks and full column rank.

The bounds in the two directions already give the following
images of simple modules.
\[
                  1\to2,\quad 2\to1,\quad 6\to3,\quad 10\to6.
\]
By \cite[Theorem~2.1(ii)]{hfLinck} the images in both directions
are indecomposable and nonprojective. Thus the reverse stable
images are also simple as modules, giving rows of the identity
matrix in both directions. The remaining entries satisfy
\[
                     C_0 R=(V')^{\mathrm{t}} C_1.
\]
Indeed by adjunction the multiplicity of the projective
cover of simple module $j$ in the image of the projective
cover of simple module $i$ is $V'_{ji}$. Taking composition
multiplicities gives this equation. Set the
entries with zero bound to zero, order the remaining unknowns
row by row in $R$ and then $V'$, and reduce these $100$
equations over the rationals. There are $79$ unknowns and rank
$77$. The free entries are $V'_{7,10},V'_{8,10}$. Substituting
$0,1,2$ for each shows that only the
four pairs of even values satisfy integrality and the bounds. All give
$4\to4,5\to5,9\to10$. For $i=7,8$ the row of $R$ is
\[
              e_i+\tfrac12 V'_{i,10}(C_1)_{i,*},
\]
where $e_i$ is the $i$th row of the identity matrix.

Suppose the second summand occurs. The image $X$ is self-dual
and its head and socle can involve only label $i$. Indeed the
seven target simple modules already determined are excluded by stable orthogonality to
$X$. A map between a simple module and one with no projective
summands cannot factor nontrivially through projectives. Simple module $9$
does not occur, and the other of $7,8$ occurs only once.
If this last simple occurred in the head, by self-duality
it would occur also in the socle. Since $X$ is indecomposable
and nonsimple, its socle is contained in its radical, a contradiction. The
head and socle each have length at most $2$ since the multiplicity
at $i$ is five. Take the basic algebra $C$ and let $e$ now
be the primitive idempotent for $i$. Then $eX$ has length $5$
and its head and socle have length at most $2$ by restriction
of the cover and hull. Apply the argument for
$27\mapsto110$ in the proof under \emph{Central character of order $3$}
in Section~\ref{suzfive:central}.
Indeed $X$ is generated and cogenerated at $e$, is indecomposable
and has no projective summand. As there, $eX$ is indecomposable
and annihilated by the socle of the local symmetric algebra
$eCe$ of dimension $4$. In the uniserial case this excludes
length $5$, and otherwise the radical square is the socle,
giving length at most $4$. This proves $7\to7,8\to8$.

After deleting these $9$ pairs the complementary corners at $3$
and $9$ both have dimension $3$ and are isomorphic to $k[t]/(t^3)$.
Indeed each is local symmetric with one-dimensional socle,
so the radical has one generator. Its two indecomposable
nonprojective modules are the simple and its syzygy.
The image of the remaining simple module in the stable category
of the corner is therefore simple up to shift, giving an invariant
simple-minded collection. Apply Lemma~\ref{lem:jacorner}. The
sets of nine simple modules are invariant since $M$ is invariant and
the only nonsimple image has length $5$ by row $3$ of $R$.

Finally apply Proposition~\ref{prop:realize} at $Z=1$ to
$T^\vee$ modulo projective bimodules. By the argument following
Corollary~\ref{cor:green}, $M_n\langle n\rangle\iso T^\vee$
in the singularity category of bimodules for sufficiently
small $n$.
In the present notation this says $M_n\langle n\rangle\iso M^\vee$
there, since $T$ has its only homology $M$ in degree $0$.
Hence $M_n^\vee$ is isomorphic there to $M\langle n\rangle$.
Tensoring with a simple module takes perfect bimodule complexes
to perfect complexes. Thus translating the collection by $\langle n\rangle$
gives the required lifts, hence an invariant splendid Rickard equivalence. Now
conclude by Lemma~\ref{lem:jatop} with the inflated equivalence
for the principal block.
\end{proof}

\section{The filtration for induction from a Levi subgroup and a torus}\label{sec:mixedlocal}
The next step is to bound the dimensions of endomorphism spaces in the
centralisers of subgroups of the defect group. The bound determines
the block of the induced complex. This makes it possible to compare
the complexes induced from conjugate modules without assuming
that every conjugation between subgroups of the defect group
is induced by an element stabilising a given maximal Brauer pair.

Let $\mathbf{G}$ be a connected reductive group with Frobenius
endomorphism $F$ in characteristic different from $p$. Let
$G=\mathbf{G}^F$ and let $\mathbf{M}$ be an $F$-stable Levi
subgroup, which need not be a Levi subgroup of an $F$-stable
parabolic subgroup. Write $M=\mathbf{M}^F$. Use the notation
of Theorem~\ref{th:matrixdl}. Suppose
\[
 \Cent_{\mathbf{G}}(P)=\mathbf{M},\qquad P=\Zent(M)_p,\qquad
 M=P\times M_0 ,
\]
where the projection on $P$ factors through the rational points
of $\mathbf{M}/[\mathbf{M},\mathbf{M}]$. Assume
$P\le \Zent^\circ(\mathbf{M})^F$ and let $e$ be obtained from a
block of defect $0$ of $M_0$. Let $N=\Norm_G(\mathbf{M})=\Norm_G(P)$.
Choose coordinates as in Section~\ref{sec:mixproof} with
$\mathbf{M}$ standard of type $I_0$. Let $\mathbf{U}$ be the
unipotent radical of the standard parabolic subgroup of this type.
For its cover let $Y$ be the complex of Corollary~\ref{cor:parabolic}.
Let $W$ be the Weyl group of
$\mathbf{G}$ and $\delta$ the automorphism of its Coxeter system
induced by $F$ relative to an $F$-stable Borel pair. In the chosen coordinates
write $c\in W\delta$ for the action of $F$ on the cocharacter
lattice tensored with $\mathbb{R}$ divided by the size of the defining
field, so $cI_0=I_0$. On $W\delta$ use length and Bruhat order after
removing $\delta$ on the right. For an invariant inner product
let $A=I_0^\perp$. Assume that for some $\kappa$ the space
\begin{equation}\label{eq:mixangle}
 A_\kappa=A\cap\ker(c+c^{-1}-\kappa\,1),\qquad -2<\kappa<2,
\end{equation}
meets the open face of type $I_0$. In particular this holds
when the characteristic polynomial of $c$ on $A$ is a power of
$\Phi_d$ for $d=3,4$ or $6$.

The next hypothesis concerns the Weyl group and the covers for $M$ in the filtration of Section~\ref{sec:mixproof}. Write $W_0=W_{I_0}$.
For $w\in W$ shortest in $W_0wW_0$, consider the condition
\[
                  W_0wcW_0=W_0cwW_0 .
\]
For $t$ shortest in the common double coset write $wc=rt$, $cw=th$, $r,h\in W_0$. These factorisations exist since $wc$ is shortest in $wcW_0$ and $cw$ is shortest in $W_0cw$. Set $J=I_0\cap w^{-1}I_0$ and $u=chc^{-1}$. For $x\in W_0$ write $V_x$ for the complex of the full cover
for a Borel subgroup of $\mathbf{M}$ in position $x$, as in
Section~\ref{sec:mixproof}. The hypothesis is
\begin{equation}\label{eq:mixkill}
          eV_{au}=0\quad\text{in the derived category for all }a\in W_J
          \quad\text{if }wW_0w^{-1}\ne W_0 .
\end{equation}
The argument requires \eqref{eq:mixkill} only for $w$ satisfying
$W_0wcW_0=W_0cwW_0$. The vanishing persists after derived
tensor product over the finite torus with any module for that
torus.

In particular let $\zeta$ be a root of unity such that
$\zeta+\zeta^{-1}=\kappa$. Suppose that
the $\zeta$-eigenspace of $c$ on the fixed space of $W_0$ in
the complexification of the real reflection representation is maximal for
$W\delta$. Then \eqref{eq:mixkill} is vacuous by
Corollary~\ref{cor:mixmaximal}\textup{(i)}.

Let $(P,e)$ be a maximal Brauer pair of a block $b$ of $G$ and let $I=\Norm_G(P,e)$.
For $Q\le P$ write
\[
 \mathbf{H}_Q=\Cent^\circ_{\mathbf{G}}(Q),\qquad
 H_Q=\mathbf{H}_Q^F,\qquad E_Q=(I\cap H_Q)/M .
\]
Write $Y_Q$ for the complex of the cover in $\mathbf{H}_Q$ and
$D_Q=Y_Qa$ for a primitive idempotent $a$ of $kMe$.

\begin{lem}\label{lem:mixblock}
Let $\Gamma\le\mathcal{A}(G,b,P)$ fix $e$. Suppose that $Ye$
satisfies condition \textup{(2)} of Corollary~\ref{cor:parabolic}
for this $\Gamma$ and that, for $g\in I$, conjugation
by $g$ takes $Y_Qe$ to $Y_{{}^gQ}e$ up to homotopy of bimodule
complexes. Suppose that
\begin{equation}\label{eq:singlelocal}
  \sum_i\dim_k\Hom_{K^b(kH_Q\text{-}\proj)}(D_Q,D_Q[i])
                    \ \le\ |P||E_Q|\qquad(Q\le P).
\end{equation}
Then $b$ admits a normalised splendid Rickard complex
with its Brauer correspondent invariant under $\Gamma$,
as in Theorem~\ref{th:matrixdl}.
\end{lem}
\begin{proof}
The centralisers need not all be connected.

Since $\mathbf{M}$ is connected, $M\le H_Q$ and $\Cent_{H_Q}(P)=M$. There is a unique block $f_Q$ of $H_Q$ with $\br_P(f_Q)e=e$, since the Brauer images of block idempotents are orthogonal central idempotents summing to one. The pair $(P,e)$ is maximal also for $f_Q$. Otherwise take a maximal pair for $f_Q$ containing $(P,e)$ with group $D>P$. Then $R=\Norm_D(P)>P$ and $(P,e)$ is normal in the subpair on $R$, since each element of $R$ preserves the unique subpair on $P$. In particular $R\le I$. Since $I/M$ has order prime to $p$, $R\le M$, and the normal inclusion gives $\br_R^M(e)\ne0$, contradicting the defect of $e$.

Construct $|P||E_Q|$ linearly independent endomorphisms
of $f_QD_Q$ in degree $0$. Its Brauer construction at $\DD P$
is $kMa$ since $\br_P(f_Q)e=e$. For a point of the cover fixed
by the graph of an injection $P\to H_Q$, Schur--Zassenhaus
as in the proof of Theorem~\ref{th:dlsplendid} gives a representative $g$ inducing
the injection by conjugation. Then $g^{-1}F(g)$ centralises $P$
and lies in $\mathbf{M}\cap\mathbf{U}_QF(\mathbf{U}_Q)=1$,
where $\mathbf{U}_Q=\mathbf{U}\cap\mathbf{H}_Q$. Thus the
representative belongs to $H_Q$, and only the inclusion
contributes up to $H_Q$-conjugacy.
For $n\in I\cap H_Q$, ${}^nQ=Q$. Use the assumed
isomorphism on $Y_Q e$ and multiply on the left by $n^{-1}$. Conjugate
the image of $a$ back to $a$ by a unit as in
Theorem~\ref{th:matrixdl}. This gives an automorphism in the
homotopy category twisting the right action of $P$.
Let $\tau=\sum_{x\in P}x$. Use the alternating sum of the traces on projective $kH_Q$-modules evaluated at the coefficient of $1$ as in the proof of Proposition~\ref{prop:bccusp}, applied to $f_QD_Q$. Only the inclusion contributes, as just proved, and
$\br_P(f_Q)$ acts as the identity on $kMa$. Hence the alternating
trace of right multiplication by $\tau$ is the coefficient of $1$
in $\tau a$. Taking $a$ in the factor of defect $0$ of $M_0$
gives a nonzero multiple of the matrix trace of an idempotent
of rank $1$. Since $\Cent_{H_Q}(P)=M$, the action of $E_Q$ on $P$
is faithful. Thus pairing the products with $\tau$ against the
inverse automorphisms as in that proof gives zero off the diagonal
and the indicated nonzero trace on the diagonal. This proves
independence on the socle of $(kP)^{|E_Q|}$, hence injectivity
on this module. By \eqref{eq:singlelocal}, $D_Q$ is
self-orthogonal and the identity of $(1-f_Q)D_Q$ is zero
in the homotopy category. Hence
\[
                         D_Q\hs f_QD_Q .
\]

The group $Q$ acts by conjugation, normalises the parabolic subgroup
and its Levi subgroup and commutes with $F$. It is abelian of order
prime to the defining characteristic. By Bonnaf\'e, Dat and
Rouquier~\cite[Proposition~3.4(b)--(e) and (3.1)]{ar151104714},
the fixed point variety of $\DD Q$ on the cover is induced from
the cover in $\mathbf{H}_Q$ to $\Cent_G(Q)$. In particular
\[
             Y(\DD Q)a\hs
             \operatorname{Ind}_{H_Q}^{\Cent_G(Q)}D_Q
\]
as complexes of left modules. Indeed the translations in the
induction commute with the right action of $M\le H_Q$.
For the graph of an injection from $Q$ to $G$, a fixed point
has a representative $g$ inducing the injection by conjugation,
as above. Then $g^{-1}F(g)$ lies in
$\Cent_{\mathbf{U}}(Q)F(\Cent_{\mathbf{U}}(Q))$ by
\cite[Proposition~3.4(d)]{ar151104714}. Both radicals are
connected, so $g^{-1}F(g)\in\mathbf{H}_Q$. The Lang argument
in the proof of Theorem~\ref{th:dlsplendid}, now in $\mathbf{H}_Q$,
gives a rational representative of the same injection, as in
\cite[proof of Lemma~3.7]{ar151104714}. This also bounds the vertices
of the terms as in Corollary~\ref{cor:parabolic}.

In the Brauer construction of the endomorphism complex at a graph in $P\times P$ the embedding into $G$ in the tensor product formula is consequently unique up to $G$-conjugacy if it occurs. For an isomorphism $Q_1\to Q_2$ between subgroups of $P$ the tensor formula, induction and Mackey decomposition now compare
\[
                 {}^gD_{Q_1}\quad\text{and}\quad D_{Q_2}
                      \quad\text{over } kH_{Q_2},
\]
where $g$ runs over representatives modulo $H_{Q_2}$ of the elements inducing the injection. Here $gH_{Q_1}g^{-1}=H_{Q_2}$ by conjugacy of the centralisers in $\mathbf{G}$. Indeed before multiplication by $b$ the two complexes over the
full centraliser are induced from the corresponding $D_{Q_i}$. Adjunction applies since $H_{Q_2}$ is normal in $\Cent_G(Q_2)$. By projectivity and symmetry, tensoring with the dual computes $\operatorname{RHom}$ over the group algebra.

When $\via{g}{f_{Q_1}}\ne f_{Q_2}$ all morphisms to any shift vanish in the homotopy category by~\eqref{eq:singlelocal} and the block decomposition of $D_{Q_i}$ just proved. Otherwise the maximal pairs of these two blocks are conjugate in $H_{Q_2}$. Hence $hg\in I$ for some $h\in H_{Q_2}$. Replacing $g$ by $hg$ gives an isomorphic complex of homomorphisms, since $h$ centralises $Q_2$.
The hypothesis for $hg$ gives an isomorphism of the two complexes
in the homotopy category, so only degree $0$ contributes. This
proves the condition on graphs. The summands at all primitive
idempotents of $kMe$ are isomorphic. Multiplication on the left
by $b$ takes a direct summand, preserves the Brauer construction
at $\DD P$ and cannot increase the dimensions at $Q=1$.
Apply Theorem~\ref{th:matrixdl}.
\end{proof}

\subsection{Application of the filtration}

\begin{thm}\label{th:mixedgraph}
Let $(P,e)$ be a maximal Brauer pair of $b$ and let
$\Gamma\le\mathcal{A}(G,b,P)$ satisfy the hypothesis on
isogenies of Corollary~\ref{cor:dlopposition}. Suppose that
\eqref{eq:mixangle} and \eqref{eq:mixkill} hold. Then $b$ admits
a normalised splendid Rickard complex with its Brauer correspondent
invariant under $\Gamma$. Moreover, as a complex of left modules,
$bYe$ generates $K^b(kGb\text{-}\proj)$.
\end{thm}

\begin{proof}
Use the parabolic subgroups with Levi $\mathbf{M}$ whose faces meet
$A_\kappa$ in a relatively open set of points on which precisely the
roots of $\mathbf{M}$ vanish. Every element of $N$ permutes
these faces. The same holds for the isogenies inducing the group
automorphisms in the indicated pairs, up to inner automorphisms
by elements of $N$.
Indeed their actions on the real vector space of cocharacters of
$\Zent^\circ(\mathbf{M})$ commute with $c$ and permute the hyperplanes
obtained by restriction to $A_\kappa$. Join two such points by a
path in $A_\kappa$ crossing the distinct hyperplanes one at a time,
away from their pairwise intersections.

At a wall with enlarged set of simple roots $I^+$ the element
$w_{I_0}w_{I^+}$ has as its left inversions exactly the positive roots vanishing on
the wall outside the Levi. Write $\rho$ for the crossing point
and $y=w_{I_0}w_{I^+}$. $\rho$ can be chosen so that neither
$c\rho$ nor $c^{-1}\rho$ lies on this wall. Indeed a
$c$-invariant real hyperplane in $A_\kappa$ would give a real
eigenvalue of $c$, contrary to $-2<\kappa<2$. For each root
through the wall its values at $c\rho$ and $c^{-1}\rho$ sum
to zero by $(c+c^{-1})\rho=\kappa\rho$.
Orient the crossing towards $c\rho$. For every root
$\alpha\in\Phi_{I^+}^+\setminus\Phi_{I_0}^+$ the signs of
$\alpha(c\rho)$ and $\alpha(c^{-1}\rho)$ are then negative and
positive respectively. Indeed the restrictions of these roots to
$A_\kappa$ are positive multiples of one another. Thus
$c^{-1}\alpha$ is negative, and $c\alpha$ is positive and outside
$\Phi_{I^+}$. Hence $y^{-1}c\alpha$ is positive.
Counting inversions gives
\[
 \ell(c)=\ell(y)+\ell(y^{-1}c),\qquad
 \ell(y^{-1}cy)=\ell(y^{-1}c)+\ell(y).
\]
This gives the required cyclic permutation of factors in a reduced
expression, allowing the type of the parabolic subgroup to change to $-w_{I^+}I_0$.
Apply Digne and Michel~\cite[Definition~7.21 and Lemma~7.22]{ar11104863}
to the two parabolic subgroups. On the covers the map sends
$(a,b)$ to $(b,Fa)$, where $a,b$ are the two flags with their lifts.
Moving the complementary factor gives $F$ on both flags in either
composite. As in Section~\ref{sm:apply}, this gives a universal
homeomorphism and a homotopy equivalence of Rickard's complexes.
In the coordinates for the original chamber write $c=yv\delta$.
If $h^{-1}F(h)=\dot y\dot v$, then
$(h\dot y)^{-1}F(h\dot y)=\dot v F(\dot y)$.
The right action of $m$ in the old coordinates becomes that
of $\dot y^{-1}m\dot y$ in the new ones. Both represent
$hmh^{-1}$ in the rational Levi subgroup. This works with
the action of $\delta$ on $y$ and also inside
each connected centraliser containing $\mathbf{M}$, using the
same space $A$ of cocharacters of $\Zent^\circ(\mathbf{M})$ over $\mathbb{R}$.
For $n\in N$, right multiplication by $n^{-1}$ takes the cover
to that for $n\mathbf{U}n^{-1}$ and conjugates the right action
by $n$. The comparison of parabolic subgroups thus gives all
these twists before multiplication by $e$. An isogeny as in
Corollary~\ref{cor:dlopposition} takes the cover to that for
the image of the parabolic subgroup and acts on both groups.
The complex before multiplication by $e$ is defined over $\FF_p$,
so one can also apply the power of $\Frob$ on coefficients.
Then take the summand for $e$ if the pair fixes $e$.
For $g\in I$, conjugation takes $\mathbf{H}_Q$ to
$\mathbf{H}_{{}^gQ}$. The same comparison applies in $\mathbf{H}_{{}^gQ}$, with
the same $A_\kappa$ and a subset of the hyperplanes. This gives
the isomorphisms required in Lemma~\ref{lem:mixblock} for the stabiliser of $e$ in $\mathcal{I}(G,P)\Gamma$. Each element of $\Gamma$ belongs to this stabiliser after composition with conjugation by an element of $N$. As in Theorem~\ref{th:matrixdl}, this suffices for invariance under $\Gamma$.

\emph{The bound for $H_Q$.}
For $Q\le P$ write $\mathbf{H}=\mathbf{H}_Q$ and $H=H_Q$ as in
Lemma~\ref{lem:mixblock}
and let $\mathcal{R}$ denote induction from $M$ to $H$.
With the positive roots inherited from $\mathbf{G}$, the Weyl
group $W_H$ of $\mathbf{H}$ contains $W_0$ as a standard
parabolic subgroup. Using the same maximal torus, one still
obtain $c$ on dividing the action of $F$ by the size of the
defining field. Now write it as a product of an element of
$W_H$ and the automorphism preserving the simple roots of this subsystem. Let $X=kMa$.
Choose $b_0\in W_0$ with $eV_{b_0}\ne0$. Such a cover exists by
Bonnaf\'e and Rouquier~\cite[Theorem~A, third family, p.~41]{ar0201146}.
Indeed the summands for the idempotents of the group algebras of the finite tori in that family
generate the perfect complexes for each rational series and
the idempotents for these series sum to $1$.
Take $\rho\in A_\kappa$ in the open face of type $I_0$ for $\mathbf{G}$.
The simple roots of $\mathbf{H}$ vanishing on $\rho$ still
form $I_0$. Apply Lemma~\ref{lem:mixcells} in $\mathbf{H}$ and~\eqref{eq:mixpieces} with $b_0$ in place of $b$. For each position that contributes, $w$ is shortest in its double coset also in $W$.
Indeed $w$ and $w^{-1}$ take $I_0$ to positive roots for $\mathbf{H}$,
hence to positive roots for $\mathbf{G}$. This applies also to $t$.
Consequently $r,h,J$ in \eqref{eq:mixkill} are the same in both groups.
Thus \eqref{eq:mixkill} eliminates all terms outside
the normaliser of $W_0$. In the normaliser the lemma gives
the cover at $w^{-1}b_0w$ without shift.

Let $N_Q=N\cap H$ and let $\mathcal{O}$ be its orbit on $e$.
For $f\in\mathcal{O}$ the complex $fV_{b_0}$ is a sum of shifts
of the unique indecomposable projective module in $f$.
Indeed choose a representative of $b_0$ in the derived group.
Projection to the quotient torus takes the cover to its rational
points. For $f=e$, composition with the retraction to $P$ gives
a map $\eta$ to $P$ satisfying $\eta(mx)=\operatorname{pr}_P(m)\eta(x)$
for $m\in M$. Thus $x\mapsto(\eta(x),\eta(x)^{-1}x)$ gives an
$M$-equivariant isomorphism of the cover with $P\times\eta^{-1}(1)$,
where $P$ acts on the first factor and $M_0$ on the second.
After multiplication by $e$ the second factor gives a complex
over a matrix algebra. For a conjugate block use the conjugate
retraction, which still factors through the rational points of
the quotient torus. Let $m_f$ count all the shifted copies.
This gives
\begin{equation}\label{eq:mixbudget}
 \sum_i\dim\Hom_{D^b(kH)}(\mathcal{R} X,\mathcal{R} V_{b_0}[i])
         \ \le\ |P||E_Q|\sum_{f\in\mathcal{O}}m_f .
\end{equation}
Indeed the sum of the cohomology dimensions is at most the sum for the successive quotients of the filtration, by the long exact sequences. The possible positions correspond to $N_Q/M$.
A contributing representative $w$ in the normaliser preserves
$I_0$ and commutes with $c$ by Lemma~\ref{lem:mixcells}\textup{(iii)}.
Conversely for a representative with these two properties
the same lemma gives the indicated cover, whose summand at $e$
may be zero.
The representatives preserving $I_0$ represent the elements of
$\Norm_{\mathbf{H}}(\mathbf{M})/\mathbf{M}$. The fixed cosets
are precisely those commuting with $c$, and Lang's theorem in
the chosen torus gives rational lifts. Conjugation by such a
lift of $w$ preserving the chosen Borel subgroup of $\mathbf{M}$
takes the cover at $w^{-1}b_0w$ to the one at $b_0$,
and its summand at $e$ to that at $\via{w}{e}$.
Any change of the torus part of a representative of $b_0$
is absorbed by Lang's theorem.
Thus the contribution is $|P|m_{{}^w e}$ by $\End_{kM}(X)\iso kP$. Each $f$ in the orbit occurs $|E_Q|$ times by the orbit-stabiliser formula.

The indecomposable projective modules in the blocks $f\in\mathcal{O}$
all induce to isomorphic complexes by the change of face above. Thus the left side of \eqref{eq:mixbudget} is at least
\[
 \left(\sum_{f\in\mathcal{O}}m_f\right)
 \sum_i\dim\Hom_{D^b(kH)}(\mathcal{R} X,\mathcal{R} X[i]).
\] The first factor is positive by choice of $b_0$. Since $\mathcal{R} X=D_Q$ is a bounded complex of projective left $kH$-modules, these morphism spaces can be computed in the homotopy category. Division proves \eqref{eq:singlelocal}. Apply Lemma~\ref{lem:mixblock}.
In applying Theorem~\ref{th:matrixdl} in the proof of Lemma~\ref{lem:mixblock},
extend the right action on a minimal representative of $bYe$ to
give a splendid Rickard complex between $kGb$ and $kIe$.
The equivalence sends the regular module of $kIe$ to this complex
of left $kGb$-modules. This gives the assertion on generation.
\end{proof}

\begin{cor}\label{cor:mixsupport}
Let $\mathbf{M},P,e$ satisfy the hypotheses at the start of Section~\ref{sec:mixedlocal}, and let $f$ be the unique block of $G$ with $\br_P(f)e=e$. Suppose that \eqref{eq:mixangle} and \eqref{eq:mixkill} hold. Then
$Ye\simeq fYe$ in the homotopy category of left modules,
even when $(P,e)$ is not maximal for $f$.
\end{cor}
\begin{proof}
For $Q=1$ the proof of \eqref{eq:singlelocal} in
Theorem~\ref{th:mixedgraph} uses only the stated hypotheses.
The calculation with right multiplication by $\sum_{x\in P}x$
in Lemma~\ref{lem:mixblock} accounts for all endomorphisms in
degree $0$ on the summand for $f$, without requiring that $I/M$
have order prime to $p$. Thus $(1-f)Ye$ is zero in the homotopy
category of left $kG$-modules.
\end{proof}

\begin{cor}\label{cor:mixopp}
Let $c=-w_{I_0}$ on the real vector space of cocharacters and
let $\kappa=-2$. Suppose that the other hypotheses of
Theorem~\ref{th:mixedgraph} or Corollary~\ref{cor:mixsupport}
hold, respectively. Then the corresponding conclusion holds.
\end{cor}
\begin{proof}
Use $A_{-2}=A$. Only the comparison of parabolic subgroups needs
modification. Every positive root outside the Levi is now inverted,
both in the root system of $\mathbf{G}$ and in that of each
$\mathbf{H}_Q$. Indeed $w_{I_0}$ preserves the set of these positive
roots. Hence the element $w_{I_0}w_{I^+}$ for a wall is always
an initial factor in a reduced expression. In the new chamber
the action is $-w_{I'}$ with $I'=-w_{I^+}I_0$, so it inverts
exactly as many positive roots. Moving the factor to the right
therefore still gives a reduced word.
\end{proof}

\subsection{Vanishing and central characters}\label{sec:morecenter}
Restricting a projective character gives a vanishing criterion for induction.

\begin{lem}\label{lem:morecenter}
Let $\mathbf{M}$ be connected reductive with Frobenius $F$ and let $M=\mathbf{M}^F$ in defining characteristic different from $p$. Let $\mathbf{D}$ be a rational Levi subgroup with rational points $D$. Let $\mathcal{S}$ denote Deligne--Lusztig induction from $D$ to $M$
for any parabolic subgroup with Levi subgroup $\mathbf{D}$. Suppose a block $e$ of $M$ has central defect $P$, with a retraction $\pi:M\to P$ factoring through the rational points of $\mathbf{M}/[\mathbf{M},\mathbf{M}]$. If
\[
                         |\Zent(D)_p|>|P|,
\]
then $e\mathcal{S}$ acts by zero on the Grothendieck group of perfect complexes. Suppose in addition that $Y$ generates $K^b(kD\text{-}\proj)$ and that $e\mathcal{S} Y$ is self-orthogonal. Then $e\mathcal{S}=0$ on perfect complexes, in particular on the regular module.
\end{lem}
\begin{proof}
Use a splitting modular system. The block is the product of the group algebra of $P$ with a block of defect $0$ of $\ker\pi$. By~\cite[Theorem~9.12(ii)]{CE04} there is an ordinary character $\lambda$ in the block in a series of a semisimple $p'$-element. The character $\lambda$ is trivial on $P$, since $P\le \Zent(\mathbf{M})^F$ by the argument below and the corresponding character of a torus has order prime to $p$. The ordinary character of the unique projective indecomposable module in the block is
\[
                    \Psi=\sum_{\nu\in\operatorname{Irr}(P)}
                                  \lambda\,(\nu\circ\pi).
\]
Let $U=\Zent(D)_p\cap\ker\pi$, which is nontrivial. A central
element of $D$ belongs to $\Zent(\mathbf{D})^F$. Indeed take
two opposite $F$-stable Borel subgroups with common maximal torus
$\mathbf{T}$. For either Borel subgroup $\mathbf{B}$ choose a
rational point of its unipotent radical with every simple root
coordinate nonzero. In the quotient by the subgroup generated by
the root subgroups for nonsimple positive roots one can make this
choice separately on each Frobenius
orbit. The point lifts by Lang's theorem on the connected
kernel. Write $u$ for a lift. If $g^{-1}ug\in\mathbf{B}$ and
$g\in\mathbf{B}\dot w\mathbf{B}$, then $w^{-1}$ takes every
simple root to a positive root. Indeed conjugation by
$\mathbf{B}$ preserves the nonvanishing of these coordinates,
whereas $\mathbf{B}\cap{}^{\dot w}\mathbf{B}$ is generated by
$\mathbf{T}$ and the root subgroups for the positive roots
whose images under $w^{-1}$ are positive.
Thus $w=1$. A central element of $D$ therefore belongs to both
Borel subgroups, hence to $\mathbf{T}$. Since it centralises $u$,
every simple root is trivial on it.

In $\vphantom R{}^*R_D^M\lambda$ every constituent is
trivial on $U$. By~\cite[Remark~11.3 and Theorem~11.4]{ar0201146} over the splitting field of characteristic $0$, induction
from a rational series has its image in the corresponding
series of $M$, for any choice of the parabolic. Hence by
adjunction every constituent of the restriction belongs to a series parametrised by a
semisimple $p'$-element. Each such irreducible occurs with nonzero
coefficient in a Deligne--Lusztig induction from a maximal torus
of $\mathbf{D}$ for that series. The character of the torus has order
prime to $p$, so is trivial on $U$. Since the left and right actions
of each element of $U$ on the cover agree, every such constituent
is trivial on $U$.

Twisting by $\nu\circ\pi$ commutes with restriction, using
its restriction to $D$ on the other side. One sees this
on the cover by projection to the quotient torus, since
both unipotent radicals map to the identity. Consequently
\[
               ({}^*R_D^M\Psi)(ux)=({}^*R_D^M\Psi)(x)
                  \qquad(u\in U,\ x\in D).
\]
But $\vphantom R{}^*R_D^M\Psi$ is a virtual projective character. The dual over $\OO$ of Rickard's complex for the cover takes projectives to perfect complexes, since its terms are projective on each side. Thus this character vanishes on $p$-singular elements. For $p$-regular $x$, take $u\ne1$. This proves $\vphantom R{}^*R_D^M\Psi=0$. Pairing with $\Psi$ detects the coefficient of the projective indecomposable character in $e$, as $(\Psi,\Psi)=|P|$. This proves the first assertion.

A nonzero self-orthogonal bounded complex of projectives over a matrix algebra over $kP$ is homotopy equivalent to a shift of a projective module. Indeed in a minimal representative with more than one nonzero term one can map an indecomposable summand of the first term isomorphically to one of the last. This gives a map to a nonzero shift and its reduction modulo the radical excludes a homotopy to zero. The first assertion now forces $e\mathcal{S} Y=0$. Generation gives the last assertion.
\end{proof}

\begin{cor}\label{cor:morecenter}
Let $p$ be odd. Assume the hypotheses on the centraliser, the retraction and the defect group at the start of Section~\ref{sec:mixedlocal}. Then the following hold.
\begin{enumerate}
\item If the Levi is split in the sense of Proposition~\ref{prop:splitpar}, $p\mid q-1$ and $F$ is split on its based root datum, then the cuspidality hypothesis of Proposition~\ref{prop:splitpar} holds.
\item If $p\mid q+1$ and $c=-w_{I_0}$, then \eqref{eq:mixkill} holds.
\end{enumerate}
\end{cor}
\begin{proof}
In the first case take a proper $F$-stable standard Levi subgroup of $\mathbf{M}$. In the second case when $w$ does not normalise $W_0$ use the notation of \eqref{eq:mixkill}. In fact,
\[
      w_{I_0}h=w^{-1}rw_{I_0}w\in W_0\cap w^{-1}W_0w=W_J.
\]
For $\alpha\in J$, $w\alpha\in I_0$, so $cw\alpha\in I_0$. Since $t$ is shortest in $W_0t$, $h\alpha=t^{-1}cw\alpha$ is positive. Thus $w_{I_0}h\in W_J$ takes every element of $J$ to a negative root. Hence $w_{I_0}h=w_J$, $u=w_Jw_{I_0}$ and $uc=-w_J$. Take the proper Levi subgroup of type $J$ with this action. In either case the rational points of its connected centre have strictly larger $p$-part than $P$. Indeed on the cocharacters of both connected centres $F$ acts by the same scalar, $q$ in the first case and $-q$ in the second, and the dimension has increased. For Harish-Chandra induction take the regular module as generator, since its image is projective in degree $0$. In the second case take the generator of Theorem~\ref{th:longest} for the subsystem on $J$ inside the one on $I_0$. Its image under induction is self-orthogonal by that theorem, so the same holds after projection to $e$. By Lemma~\ref{lem:morecenter}, induction followed by projection to $e$ vanishes. In the second case the covers at $au$ factor through this induction by length additivity and transitivity, giving the claim.
\end{proof}

\subsection{Opposite parabolic subgroups and the ordinary Mackey formula}

\begin{thm}\label{th:oppdirect}
Let $\mathbf{G}$ be connected reductive with Frobenius of size $q$, $G=\mathbf{G}^F$ and $p$ odd dividing $q+1$. Take a rational Levi $\mathbf{M}$ and a block $e$ of $M=\mathbf{M}^F$ with central defect $P$. Suppose
\[
  \Cent_{\mathbf{G}}(P)=\mathbf{M},\qquad
  P\le \mathbf{S}^F,\quad \mathbf{S}\le \Zent^\circ(\mathbf{M})
                \text{ a }\Phi_2\text{-torus}.
\]
Suppose there is a retraction $M\to P$ through the rational points
of $\mathbf{M}/[\mathbf{M},\mathbf{M}]$. Let $\mathbf{P}_0$ be a
parabolic subgroup with Levi complement $\mathbf{M}$ defined by
a cocharacter of $\Zent^\circ(\mathbf{M})$ on which $F$ acts as $-q$.
For each $Q\le P$ assume the ordinary Mackey formula in
$\mathbf{H}_Q=\Cent^\circ_{\mathbf{G}}(Q)$ for induction from
$\mathbf{M}$ and the adjoint restriction to $\mathbf{M}$,
using $\mathbf{P}_0\cap\mathbf{H}_Q$. Let $b$ be a block of $G$
with abelian defect groups. Suppose that one of the following holds.
\begin{enumerate}
\item $(P,e)$ is a maximal $b$-Brauer pair.
\item For some parabolic subgroup with Levi complement $\mathbf{M}$ defined by a cocharacter on which $F$ acts as $-q$, Deligne--Lusztig induction of an ordinary character in $e$ has a constituent in $b$ with nonzero coefficient.
\end{enumerate}
Then $(P,e)$ is a maximal $b$-Brauer pair and $b$ admits a
normalised splendid Rickard complex with its Brauer correspondent
invariant under any subgroup of $\mathcal{A}(G,b,P)$ satisfying the
hypothesis on isogenies of Corollary~\ref{cor:dlopposition}.
\end{thm}
\begin{proof}
By \cite[Theorem~3.9]{ar10034922}, the Mackey
formula holds for $q>2$. For $q=2$ it suffices that for each
$Q$ either $\mathbf{M}$ is a maximal torus, $\mathbf{P}_0\cap\mathbf{H}_Q$
is rational, or $\mathbf{H}_Q$ has no $F$-stable
quasisimple component of type $\vphantom{G}{}^2\mathsf{E}_6,\mathsf{E}_7,\mathsf{E}_8$. The last
condition holds in rank at most $4$ and for groups with
components of classical type.

\emph{Faces.}
Since $\Cent_{\mathbf{G}}(\mathbf{S})=\mathbf{M}$, a cocharacter of $\mathbf{S}$ on which all roots outside $\mathbf{M}$ are nonzero gives such a parabolic subgroup. Choose an $F$-stable Borel pair in $\mathbf{M}$. Take the chamber for $\mathbf{P}_0$ and this Borel subgroup, so the simple roots $I$ of $\mathbf{M}$ are standard. Use the unipotent radical of $\mathbf{P}_0$ for $Y$. The open face of type $I$ meets the $(-1)$-eigenspace of $\omega=F/q$ on the real vector space of cocharacters of the connected centre. Then
\[
               \omega=-w_I\gamma ,
\]
for an automorphism $\gamma$ of the root datum preserving the simple roots and $I$. Indeed $-\omega$ fixes the chosen point of the face, so its component in the Weyl group belongs to $W_I$ by uniqueness of the dominant representative. It reverses the positive roots of $\mathbf{M}$, giving the formula. The same calculation applies to the inherited chamber in $\mathbf{H}_Q=\Cent^\circ_{\mathbf{G}}(Q)$, since $-\omega$ and $w_I$ both fix the cocharacters of $\mathbf{S}$ pointwise, hence $\gamma$ preserves this subsystem. With longest element $w_H$ there, $\omega$ has position $w_I w_H$ for the action on the simple roots given by $-w_H\gamma$.

All these choices give isomorphic complexes with both actions in the homotopy category. Join two points of the open faces in the $(-1)$-eigenspace by a path crossing the distinct hyperplanes in this space one at a time. For the enlarged set of simple roots $I^+$ vanishing at a crossing, $y=w_Iw_{I^+}$ is an initial factor of $w_Iw_H$ by length additivity. Both sets of simple roots are $\gamma$-stable. With $I'=-w_{I^+}I$ and $\delta_H=-w_H\gamma$,
\[
               y^{-1}w_Iw_H\delta_H(y)=w_{I'}w_H .
\]
The two positions have the same length. Thus moving $y$ to the right as $\delta_H(y)$ again gives a reduced expression, even if several roots give the same hyperplane in the eigenspace. The maps on the covers in~\cite[Definition~7.21 and Lemma~7.22]{ar11104863} are universal homeomorphisms. They induce isomorphisms of Rickard's complexes
in the homotopy category respecting the action of $M$, since one
may replace $h$ by $h\dot y$ in the change of coordinates, as in Corollary~\ref{cor:dlregular}. The argument uses the same eigenspace in the real vector space of cocharacters of the connected centre for all $Q$. The normaliser of $P$ is $\Norm_G(\mathbf{M})$ since $P=\Zent(M)_p$. Its elements, as well as the indicated isogenies after conjugation to fix $(P,e)$, preserve this set of faces. This gives the local and global isomorphisms of Lemma~\ref{lem:mixblock}, including the action on coefficients since the full complex is
defined over the prime field.

\emph{One induction.}
Use $H=H_Q$ of Lemma~\ref{lem:mixblock} and let $X=kMa$ be a projective indecomposable module in $e$. By Theorem~\ref{th:longest}, $eT_M$ is a nonzero self-orthogonal generator of $K^b(kMe\text{-}\proj)$. It is a sum of copies of one shift of $X$, by the argument on minimal complexes in Lemma~\ref{lem:morecenter}. By Theorem~\ref{th:longest} $\mathcal{R}_I(eT_M)$ is self-orthogonal, since up to shift it belongs to $\add T_H$. Hence $D_Q=\mathcal{R}_I X$ is self-orthogonal. Neither the shift on $X$ nor any naturality of $T_M$ under automorphisms is needed.

The dimension of its endomorphism algebra is the squared norm of the Deligne--Lusztig induction of the projective character $\Psi$ of $X$, by lifting the cover and the projective indecomposable module. Each term of the Mackey formula uses $g\in H$ such that $\mathbf{M}$ and $\via{g}{\mathbf{M}}$ contain a common maximal torus. Their intersection $\mathbf{D}$ is a rational Levi in each and contains both centres. Thus $\Zent(\mathbf{D}^F)_p$ contains both $P$ and $\via{g}{P}$. Unless $g$ normalises $P$, it has order strictly greater than $|P|$. The adjoint restriction of $\Psi$ is then zero by the proof of Lemma~\ref{lem:morecenter}, using the nontrivial central subgroup $(P\,{}^g P)\cap\ker\pi$ in $\mathbf{D}^F$ for the retraction $\pi$. In the remaining terms conjugation must preserve $e$ by block orthogonality, and each such coset contributes $(\Psi,\Psi)=|P|$. This proves equality in \eqref{eq:singlelocal}.

\emph{The block of the induced complex.}
For a maximal pair apply Lemma~\ref{lem:mixblock}. The parabolic subgroup in the second hypothesis gives an isomorphic complex by the comparison of faces. In this case take $Q=1$ and the unique block $f$ with $\br_P(f)e=e$. The trace computation in Lemma~\ref{lem:mixblock} applies before knowing maximality. Indeed it only uses the Brauer construction of $fYa$ at $\DD P$, the twists of the right action and the faithful action of $\Norm_G(P,e)/M$, with no averaging over this quotient. Thus $Ya\hs fYa$ as complexes of left $kG$-modules. Since the ordinary induction in the hypothesis is nonzero on $b$, $bYe$ is nonzero as a complex of left modules in the homotopy category. Otherwise the integral lift would be acyclic by Nakayama's lemma and the induction would be zero on this block even after projecting to each ordinary character in characteristic $0$. It follows that $b=f$. An abelian defect group containing this pair centralises $P$ and so lies in $M$. It gives a subpair for $e$ and cannot exceed $P$. This proves maximality and finishes the proof.
\end{proof}

\subsection{Classical groups when \texorpdfstring{$p$ divides $q+1$}{p divides q+1}}

\begin{prop}\label{prop:bcnegative}
Let $p$ be odd dividing $q+1$ and let $b$ be a block of one of the groups
\[
 G=\mathrm{Sp}_{2n}(q),\quad \mathrm{Spin}_{2n+1}(q)
 \quad(n\ge2),\qquad\text{or}\qquad
 G=\mathrm{Spin}_{2n}^{\epsilon}(q)\quad(n\ge4).
\]
Suppose that $b$ has abelian defect group $P$ and the semisimple $p'$-element associated with $b$
$s$ has order a power of $2$ in the dual group. Then $b$ admits
a normalised splendid Rickard equivalence with its Brauer
correspondent invariant under the pairs in $\mathcal{A}(G,b,P)$ satisfying the hypothesis on isogenies of
Corollary~\ref{cor:dlopposition}, including diagonal automorphisms
and triality in split type $\mathsf{D}_4$. This holds in particular for
all quasi-isolated $s$, and also for central quotients under the
automorphisms lifting through $G$.
\end{prop}
\begin{proof}
For the assertion about quasi-isolation lift $s$ to the orthogonal or symplectic group over the algebraic closure, rescaling a similitude first. The inverse image of the full centraliser conjugates this lift to itself or its negative. If a nonzero eigenspace has eigenvalue $z$ with $z^4\ne1$, take the sum of the spaces for $\{z,-z\}$ and the sum for $\{z^{-1},-z^{-1}\}$. These spaces are disjoint, in perfect duality and separately preserved by that inverse image. The torus acting by reciprocal scalars on them and trivially elsewhere has noncentral image commuting with the full centraliser. The full centraliser then lies in a proper Levi subgroup. Hence quasi-isolation implies $s^4=1$. In even characteristic the spin group of odd dimension may equivalently be treated on the symplectic space by the exceptional isogeny, bijective on geometric points.

\emph{Weight spaces.}
Adapt the calculations of Sections~\ref{gr:11.4} and~\ref{gr:12.11} and Proposition~\ref{prop:dlinear}. Let $(P,e)$ be a maximal pair. In type $\mathsf{B}$ in even characteristic use the symplectic space as above. For $Q\le P$ decompose the natural space into its fixed space and pairs of weight spaces for mutually inverse nontrivial characters of $Q$. The two spaces in each pair are in perfect duality and the fixed space is nondegenerate. Over the algebraic closure the centraliser in the matrix group is the product of the general linear groups on the pairs and the symplectic or special orthogonal group on the fixed space. This product is a Levi subgroup. In the spin case its inverse image is connected since it contains the inverse image of a maximal torus, a torus containing the kernel. Indeed the identity component maps onto the connected centraliser by dimension. It centralises $Q$ since commutators with a lift give a homomorphism from $Q$ to the covering kernel. Thus $\Cent_{\mathbf{G}}(Q)$ is a connected Levi in all cases. Write $\mathbf{M}=\Cent_{\mathbf{G}}(P)$ and $M=\mathbf{M}^F$. The block $e$ has central defect $P$, so $P=\Zent(M)_p$.

On a nontrivial weight of $P$ the operation of raising to $-q$ has orbit length $l_i$ a power of $p$, since $-q\equiv1\bmod p$. This orbit is disjoint from its inverse. Thus the $q$-power orbit has length $2l_i$, and the two inverse weights are interchanged after $l_i$ steps. Index the orbits for the $q$-power map by $i$, let $Q_i=q^{l_i}$ and write $a_i$ for the weight multiplicity. The pairs of spaces give the following factors of the centraliser in the finite matrix group.
\[
        U_i=\mathrm{GU}_{a_i}(Q_i),\qquad
        P_i=\Zent(U_i)_p,\qquad |P_i|=(Q_i+1)_p.
\]
After $l_i$ steps the two dual spaces are interchanged, so the
induced Frobenius endomorphism is unitary. Projection maps $P$
isomorphically onto $\prod_i P_i$. Its image is contained there since $P$ acts by scalars on each weight space and trivially on the fixed space. Conversely these scalar $p$-groups have unique lifts of odd order through the covering, rational and central in $M$, hence belong to $P$.

\emph{Restriction to the factors.}
Let $A_i\le U_i$ consist of matrices with determinant of odd order. As in Lemma~\ref{lem:bcspinproduct} there is a normal subgroup
\[
 H=K\times\prod_i A_i\ \le M,\qquad
 M/H\ \hookrightarrow\ \prod_i U_i/A_i,
\]
where $K$ is the inverse image in $M$ of the group of rational points of the symplectic or special orthogonal group on the fixed space of $P$, including the kernel of the covering if this space is zero. In odd characteristic the corresponding factors of the derived group of the Levi subgroup in the spin group map isomorphically onto the product of the special unitary groups on rational points. These groups have no quotient of order $2$, being generated by unipotents. The same holds for $\prod_i A_i$ since $\prod_i\mathrm{SU}_{a_i}(Q_i)$ has odd index in it. Thus $\prod_i A_i$ lies in the image of the covering on rational points, which has index at most $2$. Modulo the lift of $\prod_i\mathrm{SU}_{a_i}(Q_i)$ its inverse image is a central extension of a group of odd order by the covering kernel. The inverse image of the unique complement of odd order gives a unique lift of $\prod_i A_i$, commuting with $K$ by the same absence of a quotient of order $2$. Taking determinants now gives the indicated injection, also in even orthogonal dimension. The matrix cases are immediate.

Choose $\chi\in\operatorname{Irr}(M,e)$ in a series parametrised by a semisimple $p'$-element $s_e$ by \cite[Theorem~9.12(ii)]{CE04}. By \cite[Proposition~4.11 and Theorem~4.14]{ar151104714} applied successively inside $P$, the geometric class of $s_e$ maps to that of $s$. Indeed the same maximal torus and the same character of this torus occur at each step. Hence $s_e$ has $2$-power order. In particular $\chi$ is trivial on all elements of odd order of $\Zent(\mathbf{M})^F$ by restriction of the character of the torus. These include $P$ and the scalars of odd order of the $U_i$ in the indicated lifts. Since $e$ has central defect, $\chi$ factors through a block of defect $0$ of $M/P$, so
\[
                         (|M|/\chi(1))_p=|P|.
\]
Take a constituent $\theta_K\boxtimes\theta_1\boxtimes\cdots\boxtimes\theta_t$ on $H$, where $t$ is the number of orbits indexed by $i$, and choose $\widetilde\theta_i\in\operatorname{Irr}(U_i)$ over $\theta_i$. The quotients in the restrictions are abelian $2$-groups, so Clifford theory gives the same $p$-part of the degree before and after restriction. Each $\widetilde\theta_i$ is trivial on $P_i$, hence
\[
 |P|=(|K|/\theta_K(1))_p
        \prod_i (|U_i|/\widetilde\theta_i(1))_p
       \ \ge\ \prod_i |P_i|=|P|.
\]
Thus each $\widetilde\theta_i$ has defect $0$ modulo $P_i$. It belongs to a block of central defect $P_i$ and is its unique ordinary irreducible character trivial on $P_i$. Applying \cite[Theorem~9.12(ii)]{CE04} to that block shows its label $t_i$ is a $p'$-element, since a character with such a label is trivial on $P_i$.

The image of $t_i$ modulo scalars has $2$-power order. Indeed $\chi$ and $\widetilde\theta_i$ share a constituent on the special unitary factor. As in Lemma~\ref{lem:bcspinproduct}, the idempotent for the series of a semisimple $p'$-element lies under the idempotent for its projection to the dual of the derived group. To see this for $\mathbf{M}$ and $[\mathbf{M},\mathbf{M}]$, use a common regular embedding into a group with connected centre, obtained by adjoining a torus. Apply the first equality of \cite[Lemma~7.4]{ar151104714} to both subgroups. Each lift of the label of $\mathbf{M}$ lifts its projection as well. Projecting to the special unitary group and using the same argument for $U_i$ proves the claim by orthogonality. Here projection on an orbit of algebraic factors permuted by Frobenius is read on one factor with the power of Frobenius stabilising that factor.

\emph{The multiplicities.}
In the spectrum of $t_i$ take an orbit under raising to $-Q_i$ of length $j$ and multiplicity $c$. The corresponding factor of the centraliser is unitary for odd $j$ and general linear for even $j$, over $Q_i^j$. For Jordan decomposition of ordinary characters see Lusztig~\cite[Theorem~4.23]{E67IJordan} and Geck and Malle~\cite[Theorem~2.6.4]{GM20}. By the degree formula~\cite[Corollary~2.6.6]{GM20} and the hook formula~\cite[(1.15)]{FS82}, the contribution of this orbit to $(|U_i|/\widetilde\theta_i(1))_p$ for the partition $\beta$ of $c$ labelling the unipotent character is
\[
      \prod_{B\in\beta}\big(Q_i^{j h_B}-(-1)^{j h_B}\big)_p
                   \ \ge\ (Q_i+1)_p^c,
\]
where $h_B$ is the hook length. The total is $(Q_i+1)_p$, so there is just one orbit, with $c=1$. In particular the centraliser of $t_i$ is a torus and the series contains only $\widetilde\theta_i$.

All ratios of eigenvalues have $2$-power order. The claim is that $a_i$ is a power of $2$. In even characteristic there is just one distinct eigenvalue, so $a_i=1$. Otherwise choose one eigenvalue $z$ and a group $\mu$ of roots of unity of $2$-power order containing all ratios. On $z\mu$ the $(-Q_i)$-power map in coordinates relative to $z$ is
\[
                   u\longmapsto z^{-Q_i-1}u^{-Q_i}.
\]
This lies in $\mu\rtimes\Aut(\mu)$, a $2$-group. Thus the single orbit has $2$-power length $a_i$, as claimed. Moreover $\det(t_i)$ has $2$-power order since $\widetilde\theta_i$ is trivial on the scalars of odd order. Indeed restriction to the scalars of the character of the torus used for induction is dual to the determinant on the dual torus, by summing the diagonal coordinates. Since the eigenvalues have the same odd part and $a_i$ is a power of $2$, the eigenvalues themselves have $2$-power order.

\emph{Rotations.}
Suppose $l_i>1$. Choose a unitary basis over $\FF_{Q_i^2}$ on this summand and raise its coordinates to the power $q^2$, acting identically elsewhere. This is a rational isometry of order $l_i$. Indeed over $L=\FF_{Q_i^2}$ the form can be written
\[
      \operatorname{Tr}_{L/\FF_q}\Big(c\sum_j v_jw_j^{Q_i}\Big)
\]
with $c=1$ in the orthogonal case in odd characteristic and $c\in\FF_{q^2}^\times$, $c^q=-c$, in the alternating case. This follows from nondegeneracy of the trace pairing, since on the field generated by the values of the weight the adjoint is the $Q_i$-power map, and from equivalence of nondegenerate Hermitian forms over finite fields. For the orthogonal group in characteristic $2$ use the quadratic form
$\operatorname{Tr}_{\FF_{Q_i}/\FF_q}\sum_j v_jv_j^{Q_i}$.
It has the required polar form and is uniquely determined by it and $P$-invariance on this summand, which has no trivial weight. Odd order gives an element of the special orthogonal group when required and a unique rational lift $x$ of odd order. It normalises $P$ and acts nontrivially on $P_i$, since $(Q_i+1)_p=(q+1)_p l_i$ and the $q^2$-power map on $P_i$ has order $l_i$.

The element $x$ fixes the chosen constituent on $H$. It centralises the other factors, including $K$ since commutators there are in the covering kernel and $x$ has odd order. On $U_i$ the field automorphism raises the label to the power $q^2$ or applies the inverse of that map, by its action on the character of the torus used for induction. This fixes the spectrum as a set. Indeed its $l_i$th power preserves the spectrum since $Q_i^2=(-Q_i)^2$, whereas its order on the group generated by the eigenvalues is a power of $2$. In even characteristic the spectrum is just $\{1\}$. Thus the series is fixed, and so is its only character $\widetilde\theta_i$. The constituents of $\widetilde\theta_i$ on $A_i$ form a transitive set for the cyclic $2$-group $U_i/A_i$. The field automorphism of odd order acts trivially on this cyclic quotient, so its permutation of the constituents commutes with that transitive action. It is therefore a translation of $2$-power order and fixes each constituent.

On $M/H$ the action is trivial, since on the cyclic $2$-groups $U_i/A_i$ an automorphism of odd order is trivial. As $\chi$ and $\chi^x$ share a constituent on $H$, the nonzero space of $H$-intertwiners contains an eigenline for the abelian quotient $M/H$. Hence $\chi^x=\chi\nu$ for a linear character $\nu$ of this quotient. Iterating gives $\chi=\chi\nu^{l_i}$ and therefore $\chi^x=\chi$ since $l_i$ is odd and $\nu$ has $2$-power order. Consequently $x$ belongs to $\Norm_G(P,e)$, contradicting the $p'$-order of $\Norm_G(P,e)/M$.

\emph{Application of opposition.}
Thus $l_i=1$ for every $i$. The scalar tori of the nontrivial pairs give a $\Phi_2$-torus in $\Zent^\circ(\mathbf{M})$ containing $P$ on rational points. In the spin group take the connected inverse image, isogenous by a map of $2$-power degree. On each $U_i$ the determinant is obtained by a map on $(\mathbf{M}/[\mathbf{M},\mathbf{M}])^F$. Taking the $p$-parts of these determinants gives on each $P_i$ the $a_i$th power, invertible since $p$ is odd. Inverting these powers gives the required retraction. The ordinary Mackey formula holds in every $\Cent_{\mathbf{G}}(Q)$ above by \cite[Theorem~3.9]{ar10034922}, including $q=2$ since the components are classical.

Apply Theorem~\ref{th:oppdirect} to $(P,e)$. The hypotheses depend on $(P,e)$, so the construction applies also to a triality automorphism that permutes the three outer nodes. Conjugations by rational points of the adjoint group commute with Frobenius on the group, giving the diagonal automorphisms. The central kernels have $2$-power order, so the result for quotients follows by projecting on both sides
onto the summand on which the central kernel acts trivially as in Theorem~\ref{th:bcjordan}. The groups $\vphantom{G}{}^3D_4(q)$ are treated separately in Theorem~\ref{th:g2}.
\end{proof}

\begin{cor}\label{cor:bcpositive}
For the groups, quotients and actions of Proposition~\ref{prop:bcnegative}, suppose instead that $p$ is odd dividing $q-1$. Let $b$ be a block with abelian defect group. If the associated semisimple $p'$-element has $2$-power order, then $b$ admits an invariant splendid Morita equivalence with its Brauer correspondent. In particular this holds whenever the semisimple element is quasi-isolated.
\end{cor}
\begin{proof}
In the weight calculation use the $q$-power orbits, of $p$-power length $l_i$, paired with their distinct inverse orbits. The proof of Proposition~\ref{prop:bcnegative} changes as follows. With $Q_i=q^{l_i}$ the factors are now $U_i=\mathrm{GL}_{a_i}(Q_i)$ and $|P_i|=(Q_i-1)_p$. The construction with determinants of odd order and the projection of the semisimple element modulo scalars apply with special linear in place of special unitary groups. In particular $|U_i|/\widetilde\theta_i(1)$ has $p$-part $(Q_i-1)_p$, and the ratios of eigenvalues have $2$-power order. An orbit of length $j$ under raising to $Q_i$, with multiplicity $c$ and partition $\beta$, contributes
\[
        \prod_{B\in\beta}(Q_i^{j h_B}-1)_p\ \ge\ (Q_i-1)_p^c.
\]
Again there is a single orbit with $c=1$. The affine action on the ratios is now $u\mapsto z^{Q_i-1}u^{Q_i}$, proving that $a_i$ and then the orders of all the eigenvalues are powers of $2$ by the same determinant argument.

For $l_i>1$ take the $q$-power map on the space over $\FF_{Q_i}$ and the contragredient map on its dual. This rational isometry has order $l_i$ and acts nontrivially on $P_i$, since $(Q_i-1)_p=(q-1)_p l_i$. On the eigenvalues the $q$-power operation has $2$-power order and its $l_i$th power preserves the spectrum. The only character in this series is thus fixed. The argument on $A_i$ and $M/H$ shows that the lift of odd order belongs to $\Norm_G(P,e)$, again impossible.

Thus each weight space is rational. Taking one from each pair, the flag of successive sums defines a rational parabolic with Levi $\mathbf{M}$. The determinants give a retraction as before. For a Levi $\mathbf{D}$ of any proper rational parabolic of $\mathbf{M}$ one has $|\Zent(\mathbf{D}^F)_p|>|P|$. In the matrix group a proper flag in a general linear factor gives an extra split torus of dimension at least $1$ acting by scalars on the successive quotients. An isotropic flag on the fixed space also gives such a torus. The covering has $2$-power degree, so the strict increase persists. This also holds when the orthogonal group on the fixed space of $P$ is nonsplit.

Apply Lemma~\ref{lem:morecenter} to Harish-Chandra induction from $\mathbf{D}^F$. The regular module generates $K^b(k\mathbf{D}^F\text{-}\proj)$. Its image after projection to $e$ is a projective module in
degree $0$, hence is zero. By adjunction the projective indecomposable module in $e$ is Harish-Chandra cuspidal. Apply Proposition~\ref{prop:splitpar}. For a quotient use the
summand on which the central kernel acts trivially.
\end{proof}

\section{Type \texorpdfstring{$\mathsf{F}_4$}{F4}}\label{sec:ffour}

For the simple group $F_4(q)$ the maximal Brauer pair suffices
at good primes dividing $q^2-1$. At $3$ also use the list of
isolated semisimple elements.

\begin{lem}\label{lem:ffs}
Suppose $G=F_4(q)$, $p\ge5$, $p\mid q-\epsilon$, $\epsilon=\pm1$, and $(P,e)$ is a maximal pair with $P$ abelian and noncyclic. Then $\Cent_{\mathbf{G}}(P)=\mathbf{M}$ is a rational Levi subgroup of semisimple rank at most two. The action of $q^{-1}F$ on the cocharacter space for an $F$-stable Borel pair of $\mathbf{M}$ is $1$ for $\epsilon=1$ and $-w_{I_0}$ for $\epsilon=-1$, where $I_0$ is its simple system. The retraction and defect hypotheses of Lemma~\ref{lem:morecenter} hold.
\end{lem}
\begin{proof}
Use a torus on which $F$ acts as $\epsilon q$ on cocharacters, available since $-1$ belongs to the Weyl group $W$. It contains a Sylow $p$-subgroup by the degrees $2,6,8,12$. Take $P$ in the torus. Write $H$ for its pointwise stabiliser in $W$. Since $|W|=1152$ is prime to $p$, each generator of $P$ lifts to an $H$-fixed vector in the cocharacter lattice tensored with $\mathbb{Z}_{(p)}$, as follows. Represent the generator using a primitive $p^a$-th root of unity and an integral cocharacter, and average the cocharacter over $H$. This average is integral at $p$ and reduces to the same element modulo $p^a$. Thus $H$ is precisely the pointwise stabiliser of the resulting vectors. They span a space of dimension at least two, by taking independent generators of the cyclic direct factors, whose reductions modulo $p$ are independent by independence of their order-$p$ powers.

Consequently $H$ is parabolic, generated by the reflections fixing those vectors, by taking a generic linear combination. These correspond precisely to the roots trivial on $P$, since the coroots are primitive. Every component of the centraliser has a representative normalising the torus. Thus the centraliser is connected and is a Levi, of semisimple rank at most two. Choose a chamber making the subsystem standard. To obtain a rational Borel pair inside this Levi subgroup use the identity or the longest element in the subsystem, respectively, by Lang's theorem. This gives the stated operators.

The algebraic centre of the Levi is connected since the simple roots are a basis of the character lattice of the maximal torus. The defect of $e$ is $P$ and $\Zent(M)_p=P$, by maximality. The central isogeny from the connected centre to the quotient by the algebraic derived group has degree prime to $p$, since the derived group has semisimple rank at most two. Hence its rational map is an isomorphism on $p$-parts. Projection on this part defines $\pi$.
\end{proof}

\begin{lem}\label{lem:ffgraph}
If $q$ is even, then Theorem~\ref{th:isolevi} holds for $F_4(q)$
also for actions involving the exceptional graph automorphism.
\end{lem}
\begin{proof}
The dual centraliser is connected and $D=1$ in Theorem~\ref{th:isolevi}. Use the pinned exceptional isogeny $\tau$ with square the $2$-power map. The series are permuted by the inverse of the dual map. This follows also from the action on the torus covers, which gives the pullback of a character by the inverse map on rational torus points and hence the inverse dual action on the labels. See \cite[Sections~4.5, 5.11 and 8.1, in particular Proposition~5.13, (14)]{ar210304597}. Taking powers prime to the order of the label leaves its algebraic centraliser unchanged. It is therefore possible to arrange by inner conjugation that the combined
operation fixes the Levi subgroup and the series. The universal
homeomorphism on the varieties induces the required isomorphism of complexes.

For clarity, one need not take a differential of $\tau$ in \eqref{eq:isodeg}. After this conjugation the map on the real cocharacters of the connected centre is invertible and commutes with $u$. It pulls back each nonzero restricted root to a \emph{positive multiple} of a restricted root. It therefore takes a sequence of generic vectors in the ordered angle spaces to another such sequence and carries their choice of parabolic to the corresponding choice. For a fixed $Q$ the formula \eqref{eq:isodeg} is independent of the generic vectors, with multiplicities computed in the original centraliser of $Q$. Thus the dimensions agree. This is the only chamber check required for the full faithfulness argument. The rest of the proof of Theorem~\ref{th:isolevi} applies.
\end{proof}

\begin{prop}\label{prop:ffsimple}
In a minimal counterexample $(G,b)$ to \eqref{eq:strong} as in Theorem~\ref{th:main}, $G\not\simeq F_4(q)$.
\end{prop}
\begin{proof}
It suffices to take $p$ odd and $P$ noncyclic. In defining characteristic a nontrivial defect group is Sylow by \cite[Section 8.5]{Humphreys}, hence nonabelian on a long $\mathsf{A}_2$. Suppose therefore that $p\nmid q$ and write $d=\operatorname{ord}_p(q)$.

For $p\ge5$ and $d=1,2$ use Lemma~\ref{lem:ffs}. In the split case use Corollary~\ref{cor:morecenter} and Proposition~\ref{prop:splitpar}. For the negative sign use Theorem~\ref{th:oppdirect}. Even at $q=2$ the ordinary Mackey formula applies since all connected centralisers have semisimple rank at most four.
The isogenies in these assertions include $\tau$ when $q$ is even.

For $d>2$ the degrees above leave $3,4,6,8,12$. For $8$ and $12$ there is only one cyclotomic factor, realised on a negative cycle of length $4$ and a Coxeter element, respectively. In each case a Sylow $p$-subgroup is cyclic since $q^{-1}$ is a simple root modulo $p$ of the characteristic polynomial and $p\nmid d$. For $3,4,6$ use the $(12/d)$-th power of a Coxeter element. By the exponents $1,5,7,11$ its polynomial is $\Phi_d^2$. This is a regular element, using the Coxeter eigenvector. The torus contains a Sylow $p$-subgroup $C_m^2$, $m=\Phi_d(q)_p$, by diagonalisation over $\Z_p$ and the degrees. Every noncyclic subgroup contains the whole plane of elements of order dividing $p$. This plane is totally isotropic for the invariant form since it is the $q^{-1}$-eigenspace modulo $p$. It equals its annihilator and contains no root direction, since both squared root lengths are units. Thus no root vanishes on it. By the averaging argument of Lemma~\ref{lem:ffs}, $\Cent_{\mathbf{G}}(R)$ is connected for all $R\le P$, and $\Cent_{\mathbf{G}}(P)$ is the torus. Maximality gives $P=C_m^2$ and Corollary~\ref{cor:dlregular} applies.

Finally take $p=3$. By Lemma~\ref{lem:ffgraph} it suffices to consider blocks associated with isolated semisimple elements. Use \cite[Sections 4.9 and 9, Proposition 6.18 and Tables 1--5, 25 and 26]{ar210304597} with the first radical subgroup for each block as in Sections~\ref{gr:14.7} and~\ref{gr:14.10}. Omit type $4$ since the associated element has order $3$. With $m=(q-\epsilon)_3$, $3\mid q-\epsilon$, the possibilities for noncyclic abelian defect are as follows.
\[
\begin{array}{c|c|c|c}
 \text{type}&P&\text{Levi type}&\text{condition}\\\hline
 1,2,5&C_m^2&\mathsf{B}_2& q\text{ odd for }2,5\\
 3&C_m^3&\mathsf{A}_1&q\equiv5,7\bmod 12
\end{array}
\]
The embeddings are needed for the action of automorphisms on the complexes.
By the first entries in column $9$ in
\cite[Proposition~6.18 and Tables~1--5]{ar210304597}
the two lines require $R_{10}$ and $R_{16}$, respectively.
Work in a torus on whose cocharacters $F$ acts as $\epsilon q$. For the first line take the $m$-torsion $S$
on the first coordinate plane of Section~\ref{gr:14.7}.
By the calculation there for odd $p$, the vanishing roots are
those on the second plane and the pointwise stabiliser of $S$
is their Weyl group.

For the second line form two candidates $S$, the $m$-torsion
on the reflection hyperplane of a long or a short root
$\alpha$. In either case $S[3]$ is the full hyperplane
modulo $3$. The coroot lattice form with squared lengths
two and four is nondegenerate modulo $3$, as is the
coroot line. Thus the pointwise stabiliser reduces to
$1$ or $s_\alpha$, and reduction is faithful since the
principal congruence kernel at $3$ is torsion free.
In all three constructions the full algebraic centraliser
$\mathbf{M}$ is therefore the indicated Levi. Indeed a
component has a representative in the normaliser of the
torus, and the pointwise stabiliser is generated by the
reflections of the vanishing roots.

In each case $\Norm_G(S)/M$ is the setwise stabiliser of the
Levi root system in $W$ modulo its Weyl group. To see
surjectivity, all Weyl elements lift rationally by the
scalar action of $F$ and Lang's theorem. Conversely an
element normalising $S$ normalises $\mathbf{M}$ and one
can correct its action on the torus in $\mathbf{M}$ over
the algebraic closure. The quotient acts on $S$ with
kernel already computed. On the first plane this quotient
is the group of permutations and independent changes of sign of the two coordinates. In each
hyperplane case it is $W_\alpha$, the stabiliser of the
root, since $s_\alpha$ interchanges its signs. This group
is the Weyl group of the perpendicular roots, of type
$\mathsf{B}_3$ or $\mathsf{C}_3$, and is isomorphic to
$C_2\times\mathfrak{S}_4$.

In particular $\Osub_3(\Norm_G(S)/M)=1$. Also $\Osub_3(M)=S$.
Indeed the adjoint projection of $M$ on its derived type
contains the image of $\mathrm{Sp}_4(q)$ or $\mathrm{SL}_2(q)$
with index dividing two. This image has trivial normal
$3$-subgroup, including $\mathrm{Sp}_4(2)\simeq\mathfrak{S}_6$
in the first case and $q\ge5$ in the second. The kernel is
the rational centre and its $3$-part is $S$.
Thus $S$ is radical. In \cite[Table~26]{ar210304597} the homocyclic subgroup of rank $2$ with outer automorphism group
in $G$ of order $8$
is $R_{10}$, and the homocyclic subgroups of rank $3$ with outer automorphism
group in $G$ of order $48$ are $R_{16},R_{17}$. The two
hyperplanes are not conjugate since their centraliser root
systems have distinct root lengths. Hence they exhaust these
two entries and either gives the required calculation.

In both lines the centre is connected, the central isogeny has degree a power of $2$ and the retraction of Lemma~\ref{lem:ffs} applies. The action of $q^{-1}F$ for an $F$-stable Borel pair of $\mathbf{M}$ is $1$ or $-w_{I_0}$. Thus the split and opposition arguments apply for $p=3$ as well.
\end{proof}

\section{Groups of type \texorpdfstring{$\mathsf{E}$}{E} in cross characteristic}\label{sec:e67unip}

Let $\mathbf{G}$ be simple simply connected, $G=\mathbf{G}^F$ of
type $\mathsf{E}_6,{}^2\mathsf{E}_6,\mathsf{E}_7$ or $\mathsf{E}_8$ over the field of size $q$.
Until Section~\ref{sec:e67mixed} take $p\ge5$ ($p\ge7$ for $\mathsf{E}_8$)
prime to $q$. Set $d=\operatorname{ord}_p(q)$ and consider
blocks with abelian defect. Throughout this section the conclusion is
\eqref{eq:strong} for the whole group $\mathcal{A}(G,b,P)$, also on any
central quotient through which the block factors. The group automorphisms
are induced by isogenies as in Corollary~\ref{cor:dlopposition}, by the
automorphism theorem \cite[Theorem~2.5.12]{GLS98}. An $F$-fixed element of the adjoint group
lifts to $g\in\mathbf{G}$ with $g^{-1}F(g)\in \Zent(\mathbf{G})$, and inverse
field automorphisms of finite groups can be replaced by positive powers. For a
quotient, lift the automorphism of the simple group in this fashion. The
two maps from $G$ to the quotient agree modulo its centre and therefore
agree by perfection. The kernel has order prime to $p$. Averaging over the central kernel gives isomorphisms on the block algebras and
on the block algebras of the normalisers, since the inverse image of a $p$-subgroup has a unique Sylow
$p$-subgroup. It preserves the diagonal vertices and their Brauer
constructions by this same uniqueness and the projection on permutation
modules. This includes the natural groups at $q=2$. The statement excludes
blocks faithful on the extra multiplier of $\,{}^2E_6(2)$.

By \cite[Lemma 7.2]{KM} the algebraic centraliser of every abelian
$p$-subgroup here is a Levi subgroup. In particular it is connected.

\subsection{The cases \texorpdfstring{$d=1,2$}{d=1,2}}
This subsection treats both orders for blocks associated with a semisimple $p'$-element $s$ of order
$t$ satisfying $p\nmid\varphi(t)$. In particular this includes all
quasi-isolated semisimple elements of order prime to $p$, since their orders lie in $\{1,2,3,4,6\}$
with the additional possibility $5$ for $\mathsf{E}_8$ by
\cite[Theorem 5.1 and Tables 1 and 3]{ar0402276}. In $\mathsf{E}_8$
the centre is trivial, so the support in the affine diagram
is a singleton and the order is a coefficient of the highest root. Write $\epsilon=1$ for $d=1$ and
$\epsilon=-1$ for $d=2$.

\begin{lem}\label{lem:e67pair}
Let $b$ be a block with abelian defect group. Suppose that $b$ is associated with a semisimple $p'$-element
$s$ of order $t$, with $p\nmid\varphi(t)$ and $d=1,2$. Then
there is a $d$-split
Levi subgroup $\mathbf{M}$ and a $d$-cuspidal character $\lambda$ of $M=\mathbf{M}^F$
in a $p'$-series such that $R_{\mathbf{M}}^{\mathbf{G}}(\lambda)$
has all its constituents in $b$. Let $P=\Zent(\mathbf{M})^F_p$ and $e$ be the block of $\lambda$. Then
\[
 \Cent_{\mathbf{G}}(P)=\mathbf{M},\qquad
 M=P\times M_0,\qquad kMe\iso\operatorname{Mat}_a(kP)
\]
as $kP$-algebras, with every ordinary character of $e$ $d$-cuspidal.
The subgroup $P$ lies in the $\Phi_d$-torus of the connected centre.
\end{lem}
\begin{proof}
Take a $d$-Jordan quasi-central cuspidal pair by
\cite[Theorem A(a),(c), Definitions 2.1 and 2.12, Remark 2.2(3)]{KM15}.
Its character has the required properties by goodness and $p\ge5$.
Take $s\in\mathbf{M}^*$ by preservation of series. Consider the details
of the central defect argument, adapting Sections~\ref{gr:15.8} and~\ref{gr:16.5}.

Choose a generic vector of the $\epsilon$-eigenspace of $q^{-1}F$ on the cocharacter space of the connected
centre, in the open face for $I$ in suitable coordinates. Take the
torus and Borel in $\mathbf{M}$ rational. In these coordinates the normalised
Frobenius operator is
\[
 \omega=\gamma\quad(d=1),\qquad
 \omega=-w_I\gamma\quad(d=2),\qquad
 \gamma=\begin{cases}\delta&d=1,\\-w_0\delta&d=2,\end{cases}
\]
where $\delta$ is the diagram automorphism of $\mathbf{G}$. Indeed $\epsilon\omega$
fixes the vector and is in $W\gamma$. Each $W$-orbit has a unique
dominant representative, so $\gamma$ fixes it and preserves $I$.
The factor in $W_I$ then follows from the action on positive Levi
roots. In particular $\gamma^2=1$, and $P$ lies in the indicated
torus since the order of the component group of the centre divides the connection
index. In adjoint coordinates $P[p]$ is spanned by the reductions
of the sums of fundamental coweights on $\gamma$-orbits outside $I$.
No positive root outside the Levi vanishes on all of them. In type $\mathsf{E}_8$
$\gamma=1$, so this follows from the calculation
for $d=1,2$ in the proof of Proposition~\ref{ee:quadratic},
since $p\ge7$. In the remaining types each
such sum has squared length at most twelve by the inverse Cartan matrices,
with roots of squared length $2$. A reflection fixing its reduction
would move the sum by an element of $p$ times the coroot lattice,
of squared length at least $2p^2>48$ if nonzero. Thus a root
vanishing on all reductions would vanish on the chosen vector in the face.
Connectedness proves the centraliser assertion.

Set $\mathbf{C}=\Cent^\circ_{\mathbf{M}^*}(s)$. In fact,
\[
          \Zent(\mathbf{C})^F_p=\Zent(\mathbf{M}^*)^F_p .
\]
Indeed the centraliser in $\mathbf{M}^*$ of $z\in \Zent(\mathbf{C})^F_p$
is a Levi with connected centre. The element $z$ has a unique
$p$-element lift in the simply connected covering of $\mathbf{G}^*$.
Apply \cite[Lemma 7.2]{KM} in the inverse image of $\mathbf{M}^*$,
which is a Levi subgroup of the covering group. The centraliser
of the lift maps onto the centraliser of $z$ by uniqueness.
The quotient Levi has
connected centre as a Levi of an adjoint group. Its centre commutes
with $s$ and centralises $\mathbf{C}$, so $z\in \Zent^\circ(\mathbf{C})$.
On connected centres the $\Phi_d$-tori coincide by Jordan
cuspidality. In a rational torus containing $s$ the normalised
operator has the form $\epsilon x\gamma$ for $x\in W_I$, using
the dual coordinates. The power $(x\gamma)^{2\varphi(t)}$ belongs to
$W_I$ and fixes $s$ since $x\gamma$ acts on it by a power.
The component group of $\Cent_{\mathbf{M}^*}(s)$ embeds in that of
$\Cent_{\mathbf{G}^*}(s)$, since its intersection with the connected
centraliser there is a torus centraliser in that group. Thus its
order divides the connection index. A further power prime to $p$
belongs to $W(\mathbf{C})$. Hence the operator on $\Zent^\circ(\mathbf{C})$
has order prime to $p$, excluding any extra $\Phi_{dp^i}$, $i>0$.
This proves the equality.

The groups $\Zent([\mathbf{M},\mathbf{M}])^F$ and
$\Zent([\mathbf{M}^*,\mathbf{M}^*])^F$ have order prime to $p$. By the rank bound and the orders of the centres,
the only factor which could contribute is $A_{p-1}$, occurring
once. On this chain $\gamma$ is trivial. Indeed, the nontrivial
diagram automorphism of $\mathsf{E}_6$ would have to interchange the ends of
the middle edge to act nontrivially, and it inverts no edge.
Thus the factor is split if $d=1$ and unitary if $d=2$.
Lift the projection of $s$ on this adjoint factor to a matrix.
Its eigenvalues differ by $t$-th roots of unity and are permuted
by the $\epsilon q$-power up to common scalar. They form just one
orbit, since the scalar torus on these eigenspaces modulo common
scalars would otherwise contribute an extra $\Phi_d$ to
$\Zent^\circ(\mathbf{C})$, one for each orbit after the first.
The permutation has order dividing $t\varphi(t)$ by writing the
eigenvalues relative to one of them and using affine maps on
$\Z/t$. As their multiplicities are equal, there can be only one
eigenvalue. This would leave the whole factor in $\mathbf{C}$.
It has no unipotent $d$-cuspidal character. In fact for the torus
of type $1$ or $w_0$ respectively the coefficient of the unipotent
character indexed by $\chi\in\operatorname{Irr}(\mathfrak{S}_p)$
in induction of the trivial character is $\pm\chi(1)$ by
\cite[Lemma 11.7.1 and Theorem 11.7.2]{DM20}. Central isogenies preserve this calculation on the flag varieties
by \cite[Proposition 11.3.8]{DM20}. Using tori giving nonzero
coefficients in the other factors contradicts $d$-cuspidality
of the unipotent Jordan correspondent by transitivity.

The group $\Zent([\mathbf{C},\mathbf{C}])^F$ also has order prime
to $p$ by the equality of the two central $p$-subgroups and the inclusion in $\mathbf{M}^*$.
For $\mathbf{H}=\mathbf{C},\mathbf{M}^*,\mathbf{M}$ the map
$\Zent^\circ(\mathbf{H})\to\mathbf{H}/[\mathbf{H},\mathbf{H}]$
is therefore an isomorphism on the $p$-parts of the rational
points, by equality of the orders of isogenous tori.
Projection to the $p$-part of the quotient gives a retraction. On the complementary
factor in $C=\mathbf{C}^F$ the unipotent Jordan correspondent
has defect $0$, by quasi-central defect on the rational derived
subgroup and its index in the complement, which is prime to $p$. The Jordan
degree formula \cite[Theorem 11.5.1 and Proposition 11.5.6]{DM20}
now gives $|M|_p/\lambda(1)_p=|P|$, using the component group
bound and duality of the two Levi centres up to isogeny.
Since $\lambda$ belongs to a series parametrised by a semisimple $p'$-element, it is trivial on $P$ and affords a character of defect $0$ on $M_0$. The other characters of $e$ are
twists by characters of $P$ inflated through
$(\mathbf{M}/[\mathbf{M},\mathbf{M}])^F$. These preserve
$d$-cuspidality by compatibility of
Deligne--Lusztig induction with these twists. Indeed for a parabolic inside $\mathbf{M}$ take the position
representative in $[\mathbf{M},\mathbf{M}]$. Projection to
$\mathbf{M}/[\mathbf{M},\mathbf{M}]$ takes its cover into
the rational points of this torus, equivariantly for the
left and right translations. Weighting these fibres by
a quotient character intertwines the corresponding twists
on induction and hence on restriction.
\end{proof}

\begin{prop}\label{prop:e67split}
If $d=1$ and $p\nmid\varphi(t)$, then $b$ satisfies
\eqref{eq:strong} by a splendid Morita equivalence.
\end{prop}
\begin{proof}
In Lemma~\ref{lem:e67pair} let $U$ be the group of rational points of the unipotent radical of the
rational parabolic with Levi subgroup $\mathbf{M}$. Induction of the unique simple of $kMe$ lies
in $b$ by reduction of $\lambda$. With $a_U$ the average of $U$,
Nakayama's lemma yields $ba_U e=a_Ue$. Since $\Cent_U(P)=1$, the Brauer
image of $a_U$ is $1$ by the orbit count, giving $(P,e)$ as a
$b$-pair. Any containing maximal pair has abelian first component,
hence lies in $M$ and its first component occurs in a pair for
$e$. Thus $(P,e)$ is maximal. All ordinary characters of $e$ are
cuspidal, so averaging over the rational points of the unipotent radical of any proper rational parabolic
in $\mathbf{M}$ kills $e$ by lifting to characteristic $0$. Now apply
Proposition~\ref{prop:splitpar}.
\end{proof}

\begin{prop}\label{prop:e67opp}
If $d=2$ and $p\nmid\varphi(t)$, then $b$ satisfies \eqref{eq:strong}.
\end{prop}
\begin{proof}
The retraction of Lemma~\ref{lem:e67pair} factors through $(\mathbf{M}/[\mathbf{M},\mathbf{M}])^F$. The defect of $e$ lies in the rational points of a $\Phi_2$-torus of the centre. Since $p\ge5$ and $p\mid q+1$, $q>2$. Thus the ordinary Mackey formula holds in all the connected centralisers. Apply the second case of Theorem~\ref{th:oppdirect}, since the ordinary induction of $\lambda$ has a nonzero
constituent in $b$ by the degree formula
\cite[Proposition~10.2.9]{DM20} and Lemma~\ref{lem:e67pair}. The conclusion holds before taking any central quotient, giving the assertion by averaging over the central kernel.
\end{proof}

\subsection{Vanishing by induction on the semisimple rank}
\label{sec:e67mixed}

Use Theorem~\ref{th:mixedgraph} a second time, inside the inducing
Levi. The extra cyclotomic factor in the calculation of Section~\ref{gr:16.4} then measures an increase in defect.
This avoids deciding which cuspidal characters occur, even when
the Levi has a factor with triality.

\begin{lem}\label{lem:e67extra}
Use the notation of \eqref{eq:mixkill}. Let $\xi$ be a primitive
complex $d$th root of unity with $d=\operatorname{ord}_p(q)>2$,
and suppose $c\nu=\xi\nu$ for some $\nu\in A_{\mathbb{C}}$ with
vanishing roots exactly $\Phi_{I_0}$. For $w$ in \eqref{eq:mixkill} which does not normalise $W_0$, take the Levi subgroup $\mathbf{L}$ of type $J$ in
$\mathbf{M}$ with $q^{-1}F$ acting as $uc$ on the cocharacter space. Then $\Phi_d$ occurs with greater multiplicity in the characteristic polynomial of normalised Frobenius on the cocharacter space of $\Zent^\circ(\mathbf{L})$ than on that of $\Zent^\circ(\mathbf{M})$.
In particular every torus in position $au$, $a\in W_J$, has order divisible by
\[
                    |(\Zent^\circ(\mathbf{M}))^F|\,\Phi_d(q).
\]
If $\rho$ satisfies \eqref{eq:mixangle} in the open $I_0$-face for
$\kappa=\xi+\xi^{-1}$, then $w^{-1}\rho$ satisfies the same equation
in the open $J$-face for induction from $\mathbf{L}$ to $\mathbf{M}$.
\end{lem}
\begin{proof}
The factorisations $wc=rt$, $cw=th$, $u=chc^{-1}$ give
\[
                       wuc=wch=rcw .
\]
The group $W_0$ fixes $A$ pointwise. Thus $w^{-1}\nu$ is a
$\xi$-eigenvector of $uc$ on the cocharacter space of the connected centre corresponding to $J$, since
$wJ\subseteq I_0$. It lies outside $A_{\mathbb{C}}$, for otherwise
$wI_0\subseteq\Phi_{I_0}$ and $w$ normalises $W_0$.
On $A$ the action of $uc$ is $c$. This proves the strict increase
and the divisibility, as $W_J$ fixes the new centre pointwise.
Similarly
\[
 ((uc)+(uc)^{-1})w^{-1}\rho=w^{-1}(c+c^{-1})\rho .
\]
For $i\in I_0$, $wi$ is positive and belongs to $\Phi_{I_0}$
exactly for $i\in J$, since $w$ has minimal length in $W_0wW_0$. This proves the
assertion on faces. Here $uc$ preserves $J$ as a simple system,
as in the proof of Theorem~\ref{th:mixedgraph}.
\end{proof}

\begin{prop}\label{prop:e67mixed}\label{prop:e8mixed}
Let $\mathbf{G}$ be simply connected of type $\mathsf{E}_6,\mathsf{E}_7$ or $\mathsf{E}_8$,
including either rational form of $\mathsf{E}_6$. Let $p\nmid q$ with
$d=\operatorname{ord}_p(q)>2$. For $G=\mathbf{G}^F$ and its central
quotients, every block with abelian defect satisfies
\eqref{eq:strong} with invariance under the full group $\mathcal{A}(G,b,P)$ in each case.
\end{prop}

\begin{proof}
Here $p\ge5$. Work on $G$ with a maximal pair $(P,e)$ and $P$
abelian noncyclic, using Section~\ref{sec:cyclic} otherwise.
Write $n$ for the rank of $\mathbf{G}$, and $m=(q^d-1)_p$.

\emph{Tori and centralisers.}
Suppose $\mathbf{T}$ is an $F$-stable torus of dimension at most $8$ and $(\mathbf{T}^F)_p$ is noncyclic. Then $(\mathbf{T}^F)_p$ is isomorphic to $(C_m)^j$, with $j$ the multiplicity of
$\Phi_d$ for normalised Frobenius. Indeed any other contributing
factor is $\Phi_{dp^i}$ with $i>0$. Its degree is at least $8$,
with equality only for $(p,d,i)=(5,4,1)$, when
$\Phi_{20}(q)_5=5$ and there is no room for another factor. On the
$\Phi_d$-summand the normalised action $c$ has $c^d=1$.
This summand splits off over $\mathbb{Z}_p$ by coprimality with
all other factors present. Since $d\mid p-1$, only the eigenvalue
reducing to $q^{-1}$ contributes to the kernel of $qc-1$ on the
cocharacter lattice tensored with $\mathbb{Q}_p/\mathbb{Z}_p$,
giving the assertion. In particular a root vanishing on the whole
complex $\xi$-eigenspace, for any primitive $d$th root $\xi$,
is trivial on this $p$-part, by Galois conjugacy. For $p=7$ the orders $d>2$ are $3,6$, and $\varphi(7d)=12$.
This argument needs no coprimality with the order of the
Weyl group.

Let $B$ be a toral $p$-subgroup. If the roots trivial on $B$ generate a lattice saturated at $p$ in the character lattice, every root in their rational span is trivial on $B$. Indeed a multiple
prime to $p$ of each root in the span then vanishes on $B$.
Consequently the connected centraliser is a Levi, by taking a
generic cocharacter annihilated by that span. Failure of saturation
would require the determinant of the root subsystem to be divisible
by $p^2$, since the weight lattice of $\mathbf{G}$ is integral at $p$
for roots of squared length $2$. Among products of simply laced
Cartan determinants in total rank at most $8$ this can only be
$\mathsf{A}_4^2$ in $\mathsf{E}_8$ at $p=5$. In that case the lattice has index $5$
in the weight lattice of $\mathsf{E}_8$, forcing $|B|\le5$.

Outside this exception one can adjoin generators one at a time.
The preceding centraliser is a Levi with simply connected derived
group. A maximal torus containing the next generator also contains
the preceding central subgroup, and the new centraliser is connected
by Steinberg's theorem. The same argument works inside any Levi
when the roots in question have rank less than $8$.

\emph{The exception in $\mathsf{E}_8$ at $p=5$.}
For $\mathsf{E}_8$ at $p=5$, $d=4$. Choose
$B=\langle x,y\rangle\iso C_5^2$ in $P$. It is toral, since
$\mathbf{H}=\Cent_{\mathbf{G}}(x)$ is connected and a maximal torus of
$\mathbf{H}$ containing $y$ contains $x$. Thus
$\Cent^\circ_{\mathbf{G}}(B)$ is a Levi by the preceding argument.
If $\mathbf{H}$ is a Levi then $\Cent_{\mathbf{G}}(B)$ is connected.
Otherwise $\mathbf{H}$ has type $\mathsf{A}_4^2$, with simply connected cover
$\widehat{\mathbf{H}}=\mathrm{SL}_5^2$ and central kernel $K$ of
order $5$. Commutation with a lift of $y$ embeds the component
group of $\Cent_{\mathbf{H}}(y)$ equivariantly into $K$. Indeed its
kernel on the centraliser is the image of the connected centraliser
of that lift.

On $\Zent(\widehat{\mathbf{H}})\iso\mathbb{F}_5^2$ Frobenius acts by
$q$ times a signed permutation. It acts trivially on the quotient
by $K$ since $x$ generates $\Zent(\mathbf{H})$. Thus the signed
permutation has eigenvalue $q^{-1}$ of order $4$. It interchanges
the factors and has other eigenvalue $-q^{-1}$. Frobenius acts by
$-1$ on $K$, so all rational centraliser elements are in the
identity component.

If the algebraic centraliser of $B$ is disconnected, a nontrivial
component multiplies the lift of $y$ by a generator of $K$ under
conjugation. Both projections of $K$ are nontrivial since the
factors are interchanged. In each factor the five eigenvalues are
therefore distinct and cyclically permuted. The connected centraliser
is a torus $\mathbf{T}$ and $\Cent_G(B)=T=\mathbf{T}^F$. Hence
$P\le T$, $\Cent_G(P)=T$ and $P=T_p$ by maximality of the pair.
The $\xi$-eigenspace on this torus contains a regular vector by
the torus calculation above, since no root vanishes on $P$.
Thus $-c^2$ fixes a regular vector. It belongs to $W(\mathsf{E}_8)$,
which contains $-1$, so $c^2=-1$ by taking a generic real part
and using freeness on chambers. In particular $P$ has rank $4$.
A nontrivial component acts on $\mathbf{T}$ by a $5$-cycle in
each $\mathsf{A}_4$, so for its action $w$, $\det(1-w)=25$.
It cannot fix $P$ pointwise. Thus $\Cent_{\mathbf{G}}(P)=\mathbf{T}$.
When $\Cent_{\mathbf{G}}(B)$ is connected, continue adjoining generators of $P$ to $B$. Thus in all cases $\Cent_{\mathbf{G}}(P)$ is a Levi subgroup.

\emph{The initial pair.}
Set $\mathbf{M}=\Cent_{\mathbf{G}}(P)$ and $M=\mathbf{M}^F$.
The block $e$ of $M$ has defect $P$,
so $P=(\Zent^\circ(\mathbf{M})^F)_p=\Zent(M)_p$. Indeed $P$ lies in the
algebraic centre, whose component group has order prime to $p$
by saturation, and the rational central $p$-subgroup lies in every
defect group. Hence $\Norm_G(P)=\Norm_G(\mathbf{M})$.
The centre has dimension at least $j\varphi(d)$ with $j\ge2$.
Thus $\mathbf{M}$ has semisimple rank at most $4$. The isogeny
from its connected centre to its quotient by the derived group
induces an isomorphism on rational $p$-parts. The kernel has order
prime to $p$ except possibly in type $\mathsf{A}_4$ at $p=5$, when Frobenius
on the $5$-part acts by $q$ or $-q$ and has neither invariants nor
coinvariants. Projection to the $p$-part of the quotient gives
the retraction and $M=P\times M_0$, with defect $0$ on $M_0$.

Choose a rational Borel pair of $\mathbf{M}$. By the torus calculation
on its connected centre, a generic $\xi$-eigenvector $\nu$ there
vanishes on exactly the Levi roots. A generic real part of a complex
multiple gives $\rho$ satisfying \eqref{eq:mixangle}. Take the roots positive on this vector together with the positive roots of the chosen Borel subgroup.
If $\varphi(d)\ge4$ then $\mathbf{M}$ is a torus and
\eqref{eq:mixkill} is empty. In the remaining cases $d=3,4,6$.

\emph{Induction on the rank of the inducing Levi.}
The aim is to prove \eqref{eq:mixkill} with $\mathbf{G}$ replaced, if necessary, by any rational Levi subgroup with its own Frobenius. Assume as above that $P$ is noncyclic abelian, $\mathbf{M}$ is its algebraic centraliser, $M$ admits the stated retraction, and $\nu,\rho$ satisfy the conditions just given. The hypothesis is that $e$ has central defect $P$ in $M$, but $(P,e)$ need not be a maximal pair in the larger group. Recall from Corollary~\ref{cor:mixsupport} that once \eqref{eq:mixkill} holds,
the entire inducing complex with right block $e$ is supported in
the derived category on the block whose Brauer image contains $e$.
In particular its defect groups have order at least $|P|$.
If $\mathbf{M}$ is a torus there is nothing to prove. For $w$ as in \eqref{eq:mixkill} take $\mathbf{L}$ as in
Lemma~\ref{lem:e67extra}, using Lang's theorem to realise it
rationally inside $\mathbf{M}$. Let $\mathcal{S}$ be the complex for Deligne--Lusztig
induction at $u$ from $L$ to $M$. It suffices to show
$e\mathcal{S}=0$ in the derived category. In fact the covers at
$au$ are obtained by applying $\mathcal{S}$ to the full covers
for Borel subgroups of $\mathbf{L}$ in position $a$ by \cite[(10.1)--(10.2)]{ar0201146}.
Here $uc$ preserves $J$ positively and the multiplication is
length additive.

Let $D=(\Zent^\circ(\mathbf{L})^F)_p$ in the rational realisation.
Before conjugation by Lang's theorem, with Frobenius given by $uc$ after normalisation, $D$
contains $P$ and $w^{-1}P$. For the second inclusion use
$wuc=rcw$, the fact that $r$ fixes $P$ and
$w^{-1}\Zent^\circ(\mathbf{M})\subseteq \Zent^\circ(\mathbf{L})$.
With this convention
\[
 \Cent_{\mathbf{M}}(w^{-1}P)
  =\mathbf{M}\cap w^{-1}\mathbf{M} w
  =\Cent_{\mathbf{M}}(w^{-1}\Zent^\circ(\mathbf{M}))=\mathbf{L}.
\]
The last centraliser is connected and has root system $\Phi_J$
since $w$ is shortest in $W_0wW_0$. Thus $\Cent_{\mathbf{M}}(D)=\mathbf{L}$.
The vector $w^{-1}\nu$ vanishes among the roots of $\mathbf{M}$
exactly on $\Phi_J$, and $w^{-1}\rho$ gives the required face.
The rank of $D$ is at least $j+1$ by Lemma~\ref{lem:e67extra}
and the torus calculation. Hence $|D|>|P|$ and $\mathbf{L}$
has semisimple rank at most $2$. The same retraction as above
gives $L=D\times L_0$.

Let $f$ be a block of $L$ with defect $D$. The inducing Levi
$\mathbf{L}$ has strictly smaller semisimple rank than $\mathbf{M}$,
so induction gives \eqref{eq:mixkill} for $\mathcal{S} f$.
By the support assertion this complex is carried by a block of
$M$ whose defect groups have order at least $|D|$. Therefore
$e\mathcal{S} f=0$.

\emph{Larger defects in the smaller Levi.}
The Sylow $p$-subgroups of $L$ are abelian. Indeed the connected
centre and the simply connected derived group multiply onto
$\mathbf{L}$ by an isogeny of degree prime to $p$. On the derived
group of rank at most $2$ the Sylow subgroup is cyclic or trivial.
The only nontrivial possibilities come from the cyclic tori of
orders $q^2+q+1$ in $\mathrm{SL}_3(q)$ or $q^2-q+1$ in
$\mathrm{SU}_3(q)$ and from the nonsplit torus
in $\mathrm{SL}_2(q^2)$ for two interchanged $\mathsf{A}_1$ factors.
This follows from $p\nmid q^2-1$ and the order formulas.

If $f$ has defect group $D'>D$, then
$D'=D\times(D'\cap L_0)$ has rank at least $4$. Its centraliser in $\mathbf{L}$
is a connected Levi by the successive centraliser argument, with
$D'$ contained in its connected centre. The torus calculation
forces the latter to have dimension at least $8$. Thus $n=8$,
the centraliser is a torus $\mathbf{T}$ and the characteristic
polynomial of normalised Frobenius on it is $\Phi_d^4$.
Moreover $\Cent_{\mathbf{M}}(D')=\mathbf{T}$ since
$\Cent_{\mathbf{M}}(D)=\mathbf{L}$. Choose a maximal pair $(D',h)$ of
$f$, so $h$ is a block of $T$ and $D'=T_p$.

Let $V$ be the full cover complex for this torus in $\mathbf{L}$.
Every chamber satisfies \eqref{eq:mixangle}, since
$\Phi_d(X)=X^2-\kappa X+1$. For a torus, \eqref{eq:mixkill} is vacuous. By Theorem~\ref{th:mixedgraph}, $fVh$ generates the
perfect complexes of $kLf$. Indeed the construction in the proof of Theorem~\ref{th:matrixdl} extends the right
action on $fVh$ to give a Rickard equivalence with the corner of the corresponding normaliser block cut out by the full idempotent $h$. Extend the Borel of $\mathbf{L}$ containing
$\mathbf{T}$ by the radical used in $\mathcal{S}$.
Transitivity \cite[(10.1)--(10.2)]{ar0201146}
gives an isomorphism from $\mathcal{S} V$ to the full cover for the same torus
in $\mathbf{M}$, respecting the right torus action and hence $h$. Its chamber again satisfies \eqref{eq:mixangle}.
The support assertion in $\mathbf{M}$ gives $e\mathcal{S} Vh=0$
because $|D'|>|P|$. The summand $fVh$ is therefore killed by
$e\mathcal{S}$, and generation implies $e\mathcal{S} f=0$.
This treats all blocks of $L$ and completes the induction.

Theorem~\ref{th:mixedgraph} now applies to the initial maximal
pair. The diagonal, field and diagram automorphisms come from
isogenies as in Corollary~\ref{cor:dlopposition} and together with
inner automorphisms generate all group automorphisms \cite[Theorem~2.5.12]{GLS98}.
They may be combined with any power of Frobenius on the coefficients.
For central quotients the lifting and averaging argument at the
beginning of Section~\ref{sec:e67unip} applies since $p\ge5$ and
the kernel has order prime to $p$. On a permutation module its
fixed points form the permutation module on its orbits, so the
graph and Brauer conditions descend. This assertion does not
include the additional exceptional covers of $\,{}^2E_6(2)$.
\end{proof}

\subsection{The two small odd primes in \texorpdfstring{$\mathsf{E}_8$}{E8}}

\begin{prop}\label{prop:eight}
In a minimal counterexample $(G,b)$ to \eqref{eq:strong} as in Theorem~\ref{th:main}, the group $G$ is not of type $\mathsf{E}_8$.
\end{prop}
\begin{proof}
There is no exceptional multiplier or diagram action. Use
Theorem~\ref{th:two} for $p=2$. In defining characteristic a block
of positive defect has full defect \cite[Section 8.5]{Humphreys}, with
a nonabelian subgroup from an $\mathsf{A}_2$ subsystem. Now suppose $p$
odd and $p\nmid q$, and suppose the defect is abelian noncyclic.
First treat a proper Levi subgroup, allowing the group automorphism and the power of $\Frob$ to act together as in Theorem~\ref{th:isolevi}. Compare Section~\ref{gr:16.1} and Proposition~\ref{ee:conclusion}(ii).
Write $\mathbf{B}=\Cent_{\mathbf{G}^*}(s)$, which is connected
since $\mathbf{G}^*$ is simply connected. If $s$ is nonisolated
then $\mathbf{L}^*=\Cent_{\mathbf{G}^*}(\Zent^\circ(\mathbf{B}))$ is
proper. Any $(\alpha,\Frob^a)\in\mathcal{A}(G,b,P)$ preserves
the rational class of $s$ under the resulting action on the dual group. Indeed the coefficient action on the series is
$p^a$-powering, with inverse powers taken on the finite
$p'$-group generated by the label. This leaves $\mathbf{B}$
unchanged. Thus after inner conjugation one may assume that both the Levi subgroup and its series are invariant as in Theorem~\ref{th:isolevi}.
In its notation $D=1$ by connectedness, so there is only one
corresponding block $b_L$ of $L$ and no need to twist by a character.
The local degree calculation \eqref{eq:isodeg} and the form over the prime field before projection onto the blocks give the invariance asserted there, extending the invariance under group automorphisms
in Lemma~\ref{dnew:angle}(ii). The two blocks have
a common defect group by applying the Brauer construction to the two tensor identities.
After this conjugation any product acting trivially on the coefficients and by an inner automorphism on $G$ also acts by an inner automorphism on $L$, since $\Norm_G(\mathbf{L},e_s^L)=L$.
Thus the induced subgroup is admissible on $L$, and
$|L:\Zent(L)|\le |L|<|G|=|G:\Zent(G)|$. Theorem~\ref{th:isolevi}
therefore excludes this case in a minimal counterexample. Take $s$
isolated.
For $d>2$ use Proposition~\ref{prop:e8mixed}. If $p\ge7$ and
$d=1,2$ apply Propositions~\ref{prop:e67split} and~\ref{prop:e67opp}.
It remains to consider $p=3,5$ with $d=1,2$.

\emph{The ordinary characters.}
For the list in Section~\ref{gr:16.1} use the following results. For $s\ne1$ use
\cite[Theorems 1.2 and 1.4, Sections 6.2--6.4]{KM} with
\cite[Theorem 6.5, Remark 6.8 and Proposition 6.9]{KM25}.
For $s=1$ use the unipotent parametrisation of
\cite[Theorem A]{Eng00} as recalled in
\cite[Section 8.2, Proposition 8.3 and Table 10]{KM}.
Take a $d$-split Levi $\mathbf{M}$ and a $d$-cuspidal $\lambda$
of $M=\mathbf{M}^F$ in the indicated $p'$-series, of quasi-central
defect, with $R_{\mathbf{M}}^{\mathbf{G}}\lambda$ nonzero on the
given block $b$. For $s\ne 1$, the following rows give noncyclic abelian defect whenever the indicated rational centralisers occur.
Use the numbering for $d=1$, reading the Ennola duals for $d=2$.
\[
\begin{array}{c|l|l|l}
p&\text{source}&\text{rows}&
    \text{geometric derived types}\\ \hline
3&\text{Table 6 of \cite{KM}}&11,13,15,16,17&
     \mathsf{D}_6,\mathsf{A}_3^2,\mathsf{A}_1^4,\mathsf{D}_4 \mathsf{A}_1\\
5&\text{Table 7 of \cite{KM}}&2,4,5,8,9,11,12,14,15,17\text{--}21&
     \mathsf{D}_4,\mathsf{E}_6,\mathsf{A}_1^i\ (2\le i\le4),\mathsf{D}_6,\mathsf{D}_4 \mathsf{A}_1\\
5&\text{Table 5 of \cite{KM25}}&2,3,4&\mathsf{A}_1^3,\mathsf{D}_4,\mathsf{D}_6
\end{array}
\]
The following observations explain the omissions from the lists for abelian defect in Section~\ref{gr:16.1}.
In Table~6 of \cite{KM} the two omitted rows $5,14$ have
derived Levi types $\mathsf{E}_7,\mathsf{D}_7$. In Table~7 the omitted abelian
rows $6,22,23$ have type $\mathsf{E}_7$ and row $24$ has type $\mathsf{E}_8$.
In Table~5 of \cite{KM25} the omitted abelian row $5$ has
type $\mathsf{E}_7$. Thus in each omitted case the central torus has
dimension at most one, and the derived centre has order
prime to $p$. For the rows in the table the derived types in
row order are
\[
\begin{array}{c|l}
6 & \mathsf{D}_6,\ \mathsf{A}_3^2,\ \mathsf{A}_1^4,\ \mathsf{D}_4\mathsf{A}_1,\ \mathsf{D}_6\\
7 & \mathsf{D}_4,\ \mathsf{D}_4,\ \mathsf{E}_6,\ \mathsf{D}_4,\ \mathsf{A}_1^2,\ \mathsf{A}_1^3,\ \mathsf{D}_6,\ \mathsf{A}_1^4,\
       \mathsf{D}_4\mathsf{A}_1,\ \mathsf{D}_4,\ \mathsf{E}_6,\ \mathsf{A}_1^3,\ \mathsf{D}_4,\ \mathsf{D}_6\\
5 & \mathsf{A}_1^3,\ \mathsf{D}_4,\ \mathsf{D}_6 .
\end{array}
\]
These checks involve the geometric Levi types, so are unchanged
under the Ennola convention. At $p=5$ and $d=4$ the argument
of Proposition~\ref{prop:e8mixed} covers every label without
using a list of subpairs.

Table~5 accounts for the elements of order $6$. In all three tables take the numbered pairs with relative Weyl group of
order prime to $p$ and centre of dimension at least two. Indeed
in the abelian rows the quotient of $M$ by the product of the
rational derived subgroup and the rational centre has order prime
to $p$ by the listed types, including the cases of types $\mathsf{D}_7,\mathsf{E}_7$ with centre of dimension $1$, and the case of dimension $0$. Thus the normal
series in \cite[Theorem 1.2(b)]{KM} gives only the central
$p$-part in those rows. The correction to the unnumbered $\mathsf{E}_6$
line for $\mathsf{E}_7\mathsf{A}_1$ at $p=3$ gives no abelian row. For the identity
label nothing remains at $p=3$, and at $p=5$ the derived types
are $\mathsf{D}_4,\mathsf{E}_6$. In particular use the sign convention in the
introductions of Sections 6.2 and 6.3 and the general theorems
of \cite{KM} for the block and character lists. Proposition
6.10 there does not state the congruence $q\equiv-1\bmod 5$.
In this congruence class the Brauer pair is determined below. In the case $q=2$ at $p=3$ the nontrivial
labels have order $5$ and the calculation of the ordinary
induction uses uniformity as in \cite[Proposition 6.11]{KM}.

\emph{The centre.}
Write $P=\Zent(\mathbf{M})^F_p$ and $e=b_M(\lambda)$.
The centre is connected since $\mathbf{G}$ is adjoint. Its map
to $\mathbf{M}/[\mathbf{M},\mathbf{M}]$ is an isogeny of degree prime to $p$
because all the derived groups in the table and the two for $s=1$ have centre of order prime
to $p$. This gives $M=P\times M_0$ by projection onto the
rational $p$-part of the quotient torus. Since the rational
derived subgroup has index prime to $p$ in $M_0$, quasi-central
defect gives a character of defect $0$ on $M_0$. Thus $e$ comes
from a block of defect $0$ there, and $\Zent(M)_p=P$. The calculation
of the face in Lemma~\ref{lem:e67pair} gives normalised operator
$1$ or $-w_I$, where $I$ is the set of Levi nodes. In particular
$P$ contains the full $p$-torsion of the algebraic centre.

The claim is that $\Cent_{\mathbf{G}}(P)=\mathbf{M}$ for both signs. Suppose a root $\beta$ outside the Levi is trivial on
$P$. In the basis of simple roots all its coefficients outside
$I$ are divisible by $p$, by evaluation on the fundamental
coweights. Thus the lattice generated by $I$ and $\beta$ has
index divisible by $p$ in its saturation in the $\mathsf{E}_8$ lattice.
As the latter lattice is integral, the determinant of the
generated lattice is divisible by $p^2$. It is the root lattice
of the system generated by the reflections in $I$ and $\beta$,
since applying those reflections introduces no new lattice
generators. Each component away from $\beta$ is an unchanged
Levi component, with determinant prime to $p$. The one containing
$\beta$ has rank at most $7$ and determinant at most $8$
by the simply laced list. This is impossible for $p\ge3$.
Hence $\Cent^\circ_{\mathbf{G}}(P)=\mathbf{M}$. A component has a
Weyl representative preserving the Levi subsystem and fixing
the $p$-torsion of its centre pointwise. It acts trivially on
the central lattice since a finite order integral matrix congruent
to the identity modulo an odd prime is the identity. Indeed
taking a prime order power and expanding at the first nonzero
$p$-adic digit excludes every prime order, including $p$.
The pointwise stabiliser of the central space is $W_I$, proving
$\Cent_{\mathbf{G}}(P)=\mathbf{M}$.

\emph{The block of $G$.}
For $d=1$ the character $\lambda$ is also $1$-Jordan cuspidal.
By \cite[Theorem~A(a) and Remark~2.2(1)]{KM15} all constituents
of $R_{\mathbf{M}}^{\mathbf{G}}\lambda$ belong to a single block,
necessarily $b$ by the choice of $\lambda$. Reduction and averaging over the rational points of the unipotent
radical as in Proposition~\ref{prop:e67split} now give a maximal
pair. Cuspidality follows also from Corollary~\ref{cor:morecenter}.
Apply Proposition~\ref{prop:splitpar}. For $d=2$ and $q>2$ the
second case of Theorem~\ref{th:oppdirect} applies immediately.
For $q=2$ use Corollary~\ref{cor:morecenter} to verify
\eqref{eq:mixkill} with $c=-w_I$. The support assertion at the
end of the proof of Theorem~\ref{th:mixedgraph}, in the form of
Corollary~\ref{cor:mixopp}, shows that the whole induction from $e$ belongs to the unique block $f$ with $\br_P(f)e=e$. The nonzero ordinary
constituent gives $f=b$ by integral lifting as in the proof of
Theorem~\ref{th:oppdirect}. Since the defect is abelian,
$(P,e)$ is now maximal by the same argument there.
Corollary~\ref{cor:mixopp} proves the assertion. The complexes are invariant under $\mathcal{A}(G,b,P)$ because every outer automorphism comes from a field automorphism.
\end{proof}

\section{Vanishing for classical groups}\label{sec:bcdirect}

For the blocks obtained at the end of the reductions in Sections~\ref{sec:bcisolated} and~\ref{sec:disolated}, apply Theorem~\ref{th:mixedgraph} both in the group itself and in rational Levi subgroups. It remains to verify \eqref{eq:mixangle} and \eqref{eq:mixkill} in each such group. The argument applies to even and odd $d>2$.

Let $p,q$ be odd, $p\nmid q$, and write
\[
 d=\operatorname{ord}_p(q)>2,\qquad h=\operatorname{ord}_p(q^2),
 \qquad L=(q^{2h}-1)_p,\qquad \epsilon=q^h\bmod p\in\{1,-1\}.
\]
Here $p\ge5$ and $p\nmid 2h$. Let $\mathbf{G}$ be symplectic or
simply connected of type $\mathsf{B}$ or $\mathsf{D}$, with the usual rational
structure, allowing also the nonsplit form $ {}^2\mathsf{D}_n$. For the spin
groups use the natural module of the special orthogonal group
via the central isogeny. Denote groups of rational points by
the corresponding Roman letters. Let $(P,e)$ be a maximal Brauer
pair of a block of $G$ with abelian defect group $P$, and let
$\mathbf{M}=\Cent_{\mathbf{G}}(P)$. Write $l$ for half the dimension
of the fixed space of $P$, rounded down. Consider the orbits of
the $q$-power map on the nontrivial weights of $P$ modulo inversion.
The multiplicity of an orbit is the dimension of any one of its
weight spaces over the algebraic closure.

\begin{thm}\label{th:bcdirect}
Suppose that each such orbit has length $h$ and multiplicity less
than $p$. Then the block satisfies \eqref{eq:strong} under all pairs consisting of a standard group automorphism and a power of $\Frob$ which stabilise the block and $P$, provided one of the following conditions holds.
\begin{enumerate}
\item $M$ has abelian Sylow $p$-subgroups. In particular $l<ph$
suffices.
\item All multiplicities are $1$ and $l<(p+1)h$.
\item The group is symplectic and the semisimple $p'$-element
associated with the block has square $1$. On the symplectic
factor of $M$ acting on the fixed space of $P$, suppose that the
semisimple element labelling $e$ has eigenspaces of dimensions
$2a+1,2b$ for $1,-1$, respectively, on the natural module of the
dual group, with $a<ph$ and $b<ph$.
\end{enumerate}
The assertion also holds in the natural central quotients for automorphisms lifting as indicated.
\end{thm}

In the third case the orbits automatically have length $h$ and
multiplicity $1$ by Lemma~\ref{bcalt:root}(a).
In particular $a+b=l$ can be at least $(p+1)h$. Use the Jordan
decomposition of blocks to determine defect groups. Only the two
ranks for $e$ enter the bound, so there is no need for compatibility of a
derived equivalence with the two weights.

\subsection{Levi subgroups and the choice of a parabolic subgroup}

Use rational Levi subgroups $\mathbf{H}=\Cent_{\mathbf{G}}(S)$ for abelian
$p$-subgroups $S$ of $G$ whose orbits of nontrivial weights modulo
inversion have length $h$ and multiplicities $m_i<p$. Allow $S=1$. Write
$P_H=\Zent(H)_p$. Then
\begin{equation}\label{eq:bcdict}
 S\le P_H,\qquad \Cent_{\mathbf{G}}(P_H)=\mathbf{H},\qquad
 H=P_H\times H_0,\qquad P_H\iso \prod_i C_L .
\end{equation}
Indeed weights occur in dual pairs. The centraliser in the matrix
group is the product of the group on the fixed space with general
linear groups on one weight from each pair. In the orthogonal case
take determinant $1$ on the fixed space. This is a connected Levi,
by centralising the torus of independent reciprocal scalars on the
pairs. In the spin case take the full inverse image, again a Levi.
A lift centralises $S$ since its
commutators with $S$ are central of order dividing two and the
elements of $S$ have odd order. The projection of $S$ is injective.
On rational points the factors corresponding to nontrivial weights in the matrix group are
$\mathrm{GL}_{m_i}(q^h)$ or $\mathrm{GU}_{m_i}(q^h)$ according as
$\epsilon=1$ or $-1$. Their central $p$-parts have order $L$.
A fixed orthogonal plane contributes a torus of order $q\pm1$,
prime to $p$. Thus the central $p$-subgroups just described lie in
the connected centre. For the central isogeny from the spin group,
the map on the cocharacter lattices of the corresponding maximal
tori is an isomorphism over $\Z_p$ or $\mathbb{R}$. The
index $2$ on integral cocharacters disappears on geometric
$p$-primary torsion, hence also on its rational points. The image
on the full finite group can have index $2$.

There are no extra central $p$-elements of the finite group.
For example, the image in the matrix group contains the commutator
subgroups of these factors, and the full $p$-parts of the
diagonal tori in the linear or unitary factors. Centralising the
latter forces diagonality on these factors, and the determinant-one
monomial matrices force equal entries. To treat the fixed space,
take a central $p$-element of $H$ in a rational maximal torus
of $\mathbf{H}$. On the fixed space
write $c_0$ for the signed permutation giving the finite part of
Frobenius on this torus. Then $c_0^2$, extended by the identity on
the other factors, belongs to the Weyl group of $\mathbf{H}$ and
commutes with Frobenius. Indeed in type $\mathsf{D}$ the square has even
sign parity. By Lang's theorem on the torus this element has a
representative in $H$. It must centralise the given element, but
on the rational points of the torus on the fixed space it acts by
the inverse of the $q^2$-power map. Since $p\nmid q^2-1$ the
component on the fixed space is trivial.
The determinants on the paired spaces define a morphism
through the algebraic abelianisation, equivariant for Frobenius
with inversion when Frobenius interchanges the two weights in a pair.
Projection onto their rational $p$-parts restricts to the powers
$m_i$ on the central scalars. Inverting those powers gives
the retraction in \eqref{eq:bcdict} through the rational points of the
algebraic abelianisation. Enlarging $S$ to $P_H$ does not change the
weight decomposition, since the extra scalars are constant on each
weight space. In particular $\Norm_G(\mathbf{H})=\Norm_G(P_H)$.

Write $\xi=\exp(2\pi\mathrm{i}/d)$ and $\kappa=\xi+\xi^{-1}$.
For an inclusion $\mathbf{K}\le\mathbf{H}$ of such Levi subgroups
use a parabolic subgroup of $\mathbf{H}$ with Levi subgroup
$\mathbf{K}$ defined by a vector $\rho$ in the real space of
cocharacters of $\Zent^\circ(\mathbf{K})$, regular outside the roots
of $\mathbf{K}$ in $\mathbf{H}$ and satisfying
\[
             (c+c^{-1})\rho=\kappa\rho ,
\]
where $c$ is the finite part of Frobenius. For such a choice of parabolic subgroup write $\mathcal{R}_K^H$ for the corresponding
Deligne--Lusztig induction on perfect complexes. Such choices exist.
On the coordinates of each orbit of nontrivial weights the finite action is a
signed $h$-cycle of sign $\epsilon$, with equal coordinates on each
weight space. A $\xi$-eigenvector has values on the successive axes
given, up to signs, by the successive powers of $\xi$ times an arbitrary scalar. No two of the first $h$ powers coincide up to sign. Choose
the scalars and the real part generically. Take all coordinates on the fixed space to be zero. Thus precisely the required roots vanish.
This gives the required open face after choosing a rational
Borel subgroup of the Levi subgroup to order the roots vanishing on the
vector, as in Theorem~\ref{th:mixedgraph}.

Two such inductions along $\mathbf{K}\le\mathbf{D}\le\mathbf{H}$
compose to an induction of the same kind. If $\rho,\rho'$ give the
outer and inner parabolic subgroups respectively, take $\rho+\eta\rho'$ for
small $\eta>0$. Indeed $\Zent^\circ(\mathbf{D})\le \Zent^\circ(\mathbf{K})$,
since a maximal torus of $\mathbf{K}$ is maximal in $\mathbf{D}$.
The normalised actions of Frobenius on the two real spaces of
cocharacters agree on the smaller space. The signs of the roots on
$\rho+\eta\rho'$ are those on $\rho$ outside $\mathbf{D}$ and
those on $\rho'$ in $\mathbf{D}$. Now use transitivity of the
covers, since the unipotent radical of the resulting parabolic
subgroup is the product of the two unipotent radicals.
Here apply transitivity in the derived category before projecting onto any block of $D$.

\begin{lem}\label{lem:bcdipos}
Consider \eqref{eq:mixkill} for such an induction from
$\mathbf{K}$ to $\mathbf{H}$. Let $w$ have minimal length in $W_0wW_0$
and satisfy $W_0wcW_0=W_0cwW_0$ and $wW_0w^{-1}\ne W_0$.
Then each $V_{au}$ in that formula is obtained by induction
$\mathcal{R}_D^K$ from a proper rational Levi subgroup $\mathbf{D}$
of the same kind, with the same condition on the parabolic subgroup
and with $P_K<P_D$. The multiplicities of nontrivial weights for
$P_D$ do not exceed the maximum for $P_K$. If all the latter
multiplicities are $1$, half the dimension of the fixed space
decreases by a positive multiple of $h$ on replacing $P_K$ by $P_D$.
\end{lem}
\begin{proof}
In the common torus take the coordinates of
Theorem~\ref{th:mixedgraph}, now with $I_0$ for $\mathbf{K}$.
By the identities used in Lemma~\ref{lem:e67extra},
\[
          wuc=rcw,\qquad r\in W_0 .
\]
Work in $\mathbf{K}$ with the Frobenius changed by a representative
of $u$ in its torus normaliser. The group
\[
                       S=\langle P_K,{}^{w^{-1}}P_K\rangle
\]
is fixed pointwise by the new Frobenius. Indeed $W_0$ fixes $P_K$
pointwise, and on the $p$-primary torsion the new Frobenius acts
by $quc$. The algebraic centraliser of $S$ in $\mathbf{G}$ is the intersection
of $\mathbf{K}$ with $w^{-1}\mathbf{K} w$, with notation for conjugation
by any lift of $w$. It is connected by the description using
reciprocal weights. Its root system has simple roots
$J=I_0\cap w^{-1}I_0$, since $w$ has minimal length in its double coset.
It is proper in $\mathbf{K}$, and $S>P_K$ since otherwise $w$
normalises $W_0$.

Each new weight has order dividing $L$. Every nontrivial such weight
has orbit length $h$ modulo inversion since $q^h\equiv\epsilon\bmod L$
and the order on pairs modulo $p$ already equals $h$. Its weight
space is contained in a nontrivial weight space of at least one
of $P_K,{}^{w^{-1}}P_K$. This gives the multiplicity bound. If all
multiplicities were one, a proper refinement must involve the
fixed space. Each new orbit there accounts for $2h$ dimensions.

By the calculation at the end of the proof of
Lemma~\ref{lem:e67extra}, $w^{-1}\rho$ belongs to the open
$J$-face in $\mathbf{K}$ and satisfies the same eigenvalue
identity for $uc$. Thus the parabolic subgroup in $\mathbf{K}$
satisfies the stated condition. As in the proof of Lemma~\ref{lem:e67extra},
$uc$ permutes $J$, and $\ell(au)=\ell(a)+\ell(u)$ for $a\in W_J$.
Transitivity therefore gives the required factorisation of the
complexes $V_{au}$. By Lang's theorem, conjugate in $\mathbf{K}$ to
recover the original Frobenius. This conjugation fixes $P_K$ pointwise.
The conjugate centraliser is the asserted $\mathbf{D}$, and
\eqref{eq:bcdict} gives $P_D\ge S$ in the new coordinates.
\end{proof}

\begin{lem}\label{lem:bcdismall}
Let $\mathbf{D}$ be a Levi subgroup as above, and suppose that
$D$ has abelian Sylow $p$-subgroups. Let $Q$ be a $p$-subgroup of
$D$ containing $P_D$. Then $\mathbf{K}=\Cent_{\mathbf{D}}(Q)$ is
again of the same kind. If $(Q,g)$ is a maximal Brauer pair for
a block of $D$, then $P_K=Q$.
\end{lem}
\begin{proof}
Since $Q\ge P_D$, $\Cent_{\mathbf{D}}(Q)=\Cent_{\mathbf{G}}(Q)$.
In the linear or unitary factors of $D$ the diagonal $p$-parts
form a Sylow subgroup, since $m_i<p$ and $p\mid q^h-\epsilon$.
For the classical group of rank $t$ on the fixed space, let $j=\lfloor t/h\rfloor$,
subtracting one in even orthogonal type if $t=jh>0$ and the
sign of the form differs from $\epsilon^j$. A Sylow $p$-subgroup is
the product of $j$ cyclic groups of order $L$ in these tori extended
by a Sylow $p$-subgroup of the symmetric group on the $j$ summands.
Indeed take the cyclic groups on $j$ mutually orthogonal $2h$-spaces
of sign $\epsilon$ in the orthogonal case and permute these
spaces. The order $L^j(j!)_p$ follows from the degree factors
$q^{2i}-1$, using $(q^{2hi}-1)_p=L(i)_p$, and in type $\mathsf{D}$ the
replacement of the last factor by $q^t$ minus the sign of the form.
The central isogeny of degree $2$ does not change the Sylow
group. Thus the hypothesis on Sylow subgroups forces $j<p$. This proves that $Q$
has exponent dividing $L$. The centraliser description now gives
orbits of length $h$ as above. A multiplicity at least $p$
would give a linear or unitary factor with nonabelian $p$-subgroup,
using $p$ diagonal coordinates and a cyclic permutation, impossible
inside $D$. Finally a maximal pair has $Q$ as defect group of
$g$ in $K$, so $Q=\Zent(K)_p$.
\end{proof}

\subsection{Vanishing by induction on the rank}

Consider the inductions just defined from a proper Levi subgroup $\mathbf{D}$ to $\mathbf{H}$. Let $e_0$ be a block of $H$ of central defect $P_H$. The claim in each of the two cases below is that
\begin{equation}\label{eq:bcdivanish}
                      e_0\mathcal{R}_D^H(kD)=0
                \quad\text{in the derived category}.
\end{equation}
\begin{enumerate}
\item $D$ has abelian Sylow $p$-subgroups.
\item The group $\mathbf{G}$ is symplectic, all nontrivial weight spaces for $P_H,P_D$ have dimension $1$, and on the symplectic factor of $H$
the label of $e_0$ has square $1$ with ranks $a,b<ph$ as in
Theorem~\ref{th:bcdirect}. There is no condition on the characters
of the tori.
\end{enumerate}

Consider a block $f$ of $D$. In the second situation it suffices to
consider labels mapping to the geometric class of the label of $e_0$
in the dual of $\mathbf{H}$. Indeed the category of perfect
complexes of a rational series is generated by the complexes for
the covers associated to Borel subgroups, projected onto the
blocks of the rational tori containing the specified characters,
by \cite[Theorem~4.12]{ar151104714}. By transitivity their
inductions are again complexes of such covers, with the same
projections for the tori. Thus series with distinct geometric
classes give zero after projection onto $e_0$.
The symplectic part of $D$ therefore has a label of square $1$,
with ranks bounded separately by $a,b$. More explicitly, removing a
cycle from the old fixed space subtracts $h$ from one of the ranks.
The signs are constant on each cycle, since the eigenvalues
$1,-1$ are fixed both by inversion and by $q$-power.

For both situations the block $f$ under consideration has abelian
defect. In the second, $D$ is a product of tori and a symplectic
group. If the two remaining ranks are $a',b'$, the connected dual
centraliser on this last factor is of types $\mathsf{B}_{a'}\mathsf{D}_{b'}$,
allowing a torus for the plane and omitting zero spaces. Its
dual has abelian Sylow $p$-subgroups by the order calculation in
Lemma~\ref{lem:bcdismall}, since $a',b'<ph$. Central isogenies
of $2$-power degree and a component group of order at most $2$
do not affect this. By \cite[Theorem~1.4(A), (B.4)]{ar13120106}
the defect group is isomorphic to that of a unipotent block in
the corresponding group. Here $p\ge5$ and the root system is
classical. A rational lift of the label through the morphism
dual to a regular embedding exists by Lang's theorem in its
central torus kernel. Take the $p'$-part of the lift. Since
$q>2$, \cite[Theorem~3.9(3)]{ar10034922} gives the required
Mackey formula also in the connected reductive subgroups stable
under Frobenius on both sides of duality.

Take a maximal pair $(Q,g)$ of $f$ and set
$\mathbf{K}=\Cent_{\mathbf{D}}(Q)$. Since $P_D\le Q$, this equals
$\Cent_{\mathbf{G}}(Q)$ and $Q=P_K$. In the first situation
Lemma~\ref{lem:bcdismall} applies. In the second apply
Lemma~\ref{bcalt:root}(a)
on the symplectic factor. Thus $\mathbf{K}$ is again of the
required kind with multiplicities one in the second situation.
The label of $g$ on the remaining symplectic group still has
square $1$ with the same two bounds, by the Brauer map on series
\cite[Proposition~4.11 and Theorem~4.14]{ar151104714}, using the common
torus and the same two eigenvalues. Notice that the first situation
makes no demand on the size of a Sylow subgroup of $H$.

Now prove \eqref{eq:bcdivanish} by strong induction on the
semisimple rank of $\mathbf{D}$, simultaneously for all $\mathbf{H}$.
It remains to verify \eqref{eq:mixkill} for an induction as above from $\mathbf{K}$
to $\mathbf{D}$ if $\mathbf{K}\ne\mathbf{D}$, and for one from
$\mathbf{K}$ to $\mathbf{H}$. In each case Lemma~\ref{lem:bcdipos}
expresses the complexes $V_{au}$ required in \eqref{eq:mixkill}
as inductions from a proper Levi subgroup $\mathbf{U}$ of
$\mathbf{K}$. Its semisimple rank is strictly smaller than that
of $\mathbf{D}$. In the first situation $U$ is a subgroup of $D$.
In the second it has multiplicities one and the semisimple element labelling $g$
has the two required bounds. Thus in either case the inductive
assertion for $(\mathbf{K},\mathbf{U},g)$ gives zero on the regular
module of $U$. The same vanishing holds for all these $V_{au}$ since
the regular module generates the category of perfect complexes and
the complexes induced from $U$ in this calculation are perfect as
$kU$-complexes before induction. This also starts the induction when
$\mathbf{D}$ is a torus, as no such $\mathbf{U}$ exists.

Choose such an induction $\mathcal{R}_K^D$. The object
\[
                        f\mathcal{R}_K^D(kKg)
\]
generates the category of perfect complexes of $kDf$. If $\mathbf{K}=\mathbf{D}$
this is immediate. Otherwise apply Theorem~\ref{th:mixedgraph}
to $(Q,g)$ in $D$, using \eqref{eq:bcdict} and the vanishing
just proved. As in the proof of Proposition~\ref{prop:e67mixed},
the extension of the right action in the proof of
Theorem~\ref{th:matrixdl} gives a splendid Rickard complex
without changing the underlying complex of left modules up to
homotopy. Hence that complex generates.

Compose with $\mathcal{R}_D^H$, first omitting the projection onto $f$. The composite $\mathcal{R}_K^H$ again satisfies the condition on parabolic subgroups.
By Corollary~\ref{cor:mixsupport}, its value on $kKg$ is supported on the unique block $b'$ of $H$
with $\br_Q(b')g=g$. Here $\Cent_H(Q)=K$ and \eqref{eq:mixkill} has already been proved. This support statement does not require
$(Q,g)$ to be maximal in $H$. Since
\[
                          P_H<P_D\le Q,
\]
the block $e_0$ cannot be $b'$. Indeed $P_H$ lies in the connected
centre of $\mathbf{H}$, hence in every maximal torus of $\mathbf{D}$,
so $P_H\le P_D$. Equality would give $\mathbf{H}=\mathbf{D}$ by
\eqref{eq:bcdict}. Hence $e_0$ kills the
whole composite, and in particular its summand obtained by inserting
$f$. Generation proves \eqref{eq:bcdivanish} on $kDf$ and concludes
the induction.

\begin{proof}[Proof of Theorem~\ref{th:bcdirect}]
Take $S=P$ in \eqref{eq:bcdict}. Here $P=P_M$ by maximality.
Choose a face as above for induction from $\mathbf{M}$ to $\mathbf{G}$.
Lemma~\ref{lem:bcdipos} reduces \eqref{eq:mixkill} to the vanishing
in \eqref{eq:bcdivanish} with target $\mathbf{M}$ and block $e$.
In case (1) the smaller rational group is a subgroup of $M$.
In case (2) every such group has a classical factor of rank less than $ph$ and
only torus factors off the fixed space, so again its Sylow $p$-subgroup
is abelian. In case (3) use the second situation of the vanishing
argument. Thus Theorem~\ref{th:mixedgraph} applies. It allows a diagonal, field or diagram automorphism induced by an isogeny to act together with a power of $\Frob$, even when it is necessary to compose with an inner automorphism to fix the maximal pair. For the natural central quotients the kernel has order prime to $p$. In the group and the normaliser the summands on which the kernel acts trivially are the block algebras of the quotients. As in the proof of Proposition~\ref{prop:e8mixed}, taking fixed points of the central kernel preserves the condition on vertices and commutes with these automorphisms.
\end{proof}

\begin{cor}\label{cor:r5cuspidal}
The estimate \eqref{eq:bcmixed} holds in all cases of
Section~\ref{sec:bccusp}, including every indicated smaller positive
number of cycles. This includes the calculation for special
orthogonal groups of even dimension in characteristic $2$ in
Section~\ref{sec:deven}.
\end{cor}
\begin{proof}
As in Lemma~\ref{bc:cuspidal}, bound the endomorphisms of
$Ya$ before projecting onto a block on the left. Use the bound deduced from Lemma~\ref{lem:mixcells}.
Write $j$ for the number of cycles in the calculation at hand.
Here $2h=d>2$ divides $p-1$. The rank $l$ of the group on the fixed space is $t(t+1)$
with $2t<h$, or $t^2$ with $2t\le h$. In either case $l<ph$.
There are $j$ orbits of nontrivial weights modulo inversion,
each of length $h$ and multiplicity $1$. Thus $M=T\times H$ has abelian
Sylow $p$-subgroups by the order calculation in
Lemma~\ref{lem:bcdismall}. The projection to $T_p=P$ gives the
required retraction. The chosen real part of the eigenvector
defines a parabolic subgroup as above since its eigenvalue before taking
real parts is $\exp(2\pi\mathrm{i}/d)$.

The first case of \eqref{eq:bcdivanish} works
directly for these matrix groups. In \eqref{eq:bcdict} the
paired spaces give general linear factors over the algebraic
closure, each contained in the identity component. On the fixed
space one takes the connected isometry group, in the orthogonal case imposing determinant $1$ in odd characteristic and Dickson invariant $0$ in even characteristic. A fixed orthogonal plane
contributes a torus of order $q\pm1$, prime to $p$. The
determinants on the paired spaces give the same retractions,
as all multiplicities are less than $p$. The argument on a rational
maximal torus in the proof of \eqref{eq:bcdict} still excludes central
$p$-elements on the fixed space, since $p\nmid q^2-1$.
The signed cycles, the centralisers of subgroups of the Sylow
$p$-subgroups and the orders of the Sylow $p$-subgroups in
Lemmas~\ref{lem:bcdipos} and~\ref{lem:bcdismall} are consequently
unchanged. These are all the group properties used in the induction
proving the first case of \eqref{eq:bcdivanish}. Thus it suffices to work
entirely in the matrix groups.

For $w$ as in \eqref{eq:mixkill} not normalising $W_0$,
Lemma~\ref{lem:bcdipos} expresses the complexes $V_{au}$ as
inductions from a proper Levi subgroup of $\mathbf{M}$. Its group
of rational points is a subgroup of $M$, so it too has abelian
Sylow $p$-subgroups. Apply \eqref{eq:bcdivanish} with target
$M$ and block $e$ of central defect. This gives $eV_{au}=0$, proving
\eqref{eq:mixkill}. Now take $Q=1$ in \eqref{eq:singlelocal},
as proved from \eqref{eq:mixbudget} in
Theorem~\ref{th:mixedgraph}. This step uses no maximality
hypothesis. The bound is $|P||\Norm_G(P,e)/M|$. The quotient
embeds in $W_j$ by the weight calculation in the proof of
Proposition~\ref{prop:bccusp}. For this inclusion one uses
only the action on the $j$ orbits of length $2h$, so it also
holds in even orthogonal type in characteristic $2$. This
proves the bound for the original $Ya$.
\end{proof}

\begin{cor}\label{cor:bcdisizes}
Let $d>2$ in Theorem~\ref{th:bcisolated} and let $w$ be the
rank of the defect group. For the symplectic group and the spin
group with square multiplier, Theorem~\ref{th:bcdirect}(2)
applies if $n-hw<(p+1)h$. For the spin group with nonsquare
multiplier the same holds for even $h$. For odd $h$ in the
nonsquare case, Theorem~\ref{th:bcdirect}(1) applies if $n-2hw<ph$.
\end{cor}
\begin{proof}
Use the calculation of maximal pairs of
Lemma~\ref{bcalt:root} and Section~\ref{gr:11.9}. For the square multiplier take a covering block in
$J=\operatorname{GSpin}_{2n+1}(q)$ by
\cite[Lemma~7.4]{ar151104714}. Twist by a linear character of $J/G$ to
make the rational lift of the label have multiplier $1$. Indeed
multiplication by a scalar changes the multiplier by its square,
and the calculation uses a scalar of order prime to $p$. The equality
$\tilde s^2=\xi I$ in Theorem~\ref{th:bcisolated} is unchanged
when both $\tilde s$ and its multiplier are replaced in this way.
The new label has square $1$ and projects trivially to the dual
of the scalar centre. Hence that centre acts trivially, also on
the block since $p\nmid q-1$. Lang's theorem gives a surjection
$J\to\mathrm{SO}_{2n+1}(q)$ with this scalar kernel. The block
descends with a label of square $1$. Passage to a covering block
of a group of index $q-1$ over $G$ and to the central quotient
preserves, up to conjugacy, the action of a defect group on the
natural module. Thus apply Lemma~\ref{bcalt:root}(a).
For a nonsquare multiplier apply Lemma~\ref{bcalt:root}(c) in
the general spin group, where $|J:G|=q-1$ is prime to $p$. On the
natural module the multiplicity is $1$ for even $h$ and $2$ for
odd $h$. The orbit length is $h$ in both cases, giving the stated
bounds on the rank on the fixed space.
\end{proof}

\section{Harish-Chandra induction for two characters in symplectic groups}\label{sec:bccolor}

The rank restriction for symplectic groups in Theorem~\ref{th:bcdirect}
can be removed when $d$ is even. Apply the reflections to the character of defect $0$ at a maximal Brauer pair. Thus the two symbols are needed only for this character, without having to determine a block of the symplectic group from two symbols.

\begin{thm}\label{th:bccolor}
Let $p$ be an odd prime and $q$ an odd prime power with
$d=\operatorname{ord}_p(q)=2h>2$. Let $b$ be a block of
$G=\mathrm{Sp}_{2n}(q)$ with abelian defect group $P$ and semisimple
$p'$-label of square $1$. Then \eqref{eq:strong} holds with invariance
under $\mathcal{A}(G,b,P)$. The same applies to the dominated blocks
on the central quotient.
\end{thm}

Apply Theorem~\ref{th:bcdirect}(1) after the reflections.
Use $G_r=\mathrm{Sp}_{2r}(q)$, starting with $G_0=1$.
The following additional details are needed for the quadratic character in the
calculation of Section~\ref{gr:11.11}.
Use the ordinary Harish-Chandra rule of
\cite[Proposition~4.1, Theorem~4.4, \S4.1.8 and Lemma~4.5]{ar231115229}. In particular, on
ordinary characters with label of square $1$, induction with trivial
or quadratic character on the added $\mathrm{GL}_1(q)$ changes the
first or second factor in the Jordan decomposition, respectively,
by the rule for adding a $1$-hook.
Use only the branching and ordinary degree statements from this
source. The normalisation of the endomorphism corresponding to the quadratic character is specified below, independently of (2.7) there.
For an ordinary character of defect $0$ on the factor acting on the fixed space with parameter
$su$, where $u$ is the $p$-part, $u$ is central in the finite
dual centraliser of $su$. If it were nontrivial that centraliser
would admit no character of defect $0$, contrary to the Jordan
degree formula. The component index divides $2$. Thus if $s$ has
square $1$, so does the full parameter.
Compute the degrees of the two factors from the symbols for an odd orthogonal group and a full even orthogonal group, respectively. Their ranks are half the corresponding
eigenspace dimensions rounded down. At rank $0$ the empty factor
has degree $1$. The symbol rule is needed only at the start of a series obtained by repeated induction with one fixed character of $\mathrm{GL}_1(q)$. The degree ratios are then determined from endomorphisms of the induction functors.

\subsection{Integral operators and ordinary degree ratios}

Let $\chi$ be either the trivial character of $\FF_q^\times$ or its quadratic character $\zeta$. As in Section~\ref{gr:11.11}, use a complete splitting discrete valuation ring with residue characteristic $p$, its fraction field or its residue field. Let $a_r$ be the product of the average over the unipotent radical of the stabiliser of a line and the idempotent for $\chi$ in its $\mathrm{GL}_1(q)$ factor. The induction and restriction bimodules
are $F=A_{r+1}a_r$, $E=a_rA_{r+1}$ for the corresponding group
algebras $A_r$. This notation suppresses $\chi$. They are biadjoint
by insertion and multiplication for one adjunction, and parabolic
projection and the sum over dual bases for the other, as in
Section~\ref{gr:11.11}. The scalar part in the projection is
evaluated at $\chi$. Set
\[
 X_{r+1}=\beta q^r a_r x a_r,\qquad
 T=q a_r s a_r,\qquad
 \begin{array}{c|cc}
                &\chi=1&\chi=\zeta\\ \hline
 \beta          &1&\beta^2=\zeta(-1)q\\
 u=\beta^2\chi(-1)/q &q^{-1}&1 .
 \end{array}
\]
In the quadratic case take the valuation ring large enough to
contain a square root and choose either sign. The element $x$ interchanges
the two axes of the new plane with one minus sign. On two added
planes $s$ interchanges the two new isotropic axes with one minus
sign and acts dually on the corresponding dual basis vectors.
Its determinant on the two
isotropic axes is $1$.
For $T$ the middle rank is $r$. Then
$a_rsa_r=a_ra_{r-1}sa_ra_{r-1}$, since $a_r$ commutes with
$a_{r-1}$ and conjugation by either $s$ or $s^{-1}$ carries the
averaging subgroup for $a_{r-1}$ into that for $a_r$, preserving
its character.
Following the diagrammatic terminology of \cite[Sections~1.5 and~2.2]{ar231115229}, call the endomorphisms $X$ and $T$ the dot and crossing, respectively. Use the above normalisation for $\chi=1,\zeta$.

As in Section~\ref{gr:11.11}, both mates of the dot are left
multiplication by $X$ on the restriction bimodule. For the
projection adjunction the argument by cyclicity still applies.
Indeed even for $\zeta(-1)=-1$ the projection followed by
coefficient at $1$ is $q^{2r+1}(q-1)$ times the group algebra
trace on this corner, since the scalar idempotent has coefficient
$1/(q-1)$ at $1$.

Consider the relations, including the sign in the crossing and the power of $q$ in the dot. For a line $U$, use the
free module of rank $1$ generated by $[v]$ for $0\ne v\in U$
with $[cv]=\chi(c)[v]$. Tensor it with the free module on
isometries of the original space onto $U^\perp/U$. Their direct sum over the lines $U$ gives $F$. For a line $U$ in an isotropic plane $W$, the tensor product
of the coefficient spaces for $U$ and $W/U$ is the coefficient
space for $\bigwedge^2 W$ via $v\otimes(w+U)\mapsto v\wedge w$
on the underlying lines. The crossing sums over the other lines in $W$ preserving this determinant. Indeed the representative $s$ preserves it and the
radical is transitive on the other lines. The dot sums over
the lines opposite to $U$, that is, those not in $U^\perp$, with
coefficient $\beta q^r/q^{2r+1}$, using the common perpendicular
for the two perpendicular quotients.
The new vector is scaled to have pairing $1$ with the original
vector, using that convention for $x$. This rule is well-defined
since $\chi=\chi^{-1}$.

Consequently $(T+1)(T-q)=0$ and the braid relation on flags in dimension $3$ holds. To check $T X_r T=q X_{r+1}$, start at $U\subset W$,
finish with new line $U'$ opposite $U$, and note that the intermediate line must be $W\cap(U')^\perp$ as in Section~\ref{gr:11.11}. If $v,c$ are vectors
on the first and intermediate lines, the ordered determinant
$v\wedge c$ is $c\wedge(-v)$. For the move opposite $-v$
take $-v'$ when $\langle v,v'\rangle=1$. The last crossing
therefore gives $v'\wedge c$. Thus both paths use exactly the
same coefficient map. The ratio of the dot coefficients is $q$.
Dots on different steps commute because each centralises the preceding group algebra. These formulas apply over
the valuation ring since $p\nmid q(q-1)$.

The splitting $EF=1\oplus1\oplus FE$ again uses $a_r,X_{r+1},T$
in the equal, opposite and distinct perpendicular positions. In the
opposite position the inverse scalar on the second line has the same
character. In the perpendicular position the stabiliser on the
further quotient gives the same scalar characters on the two old
line factors, so the map
$aa_{r-1}\otimes a_{r-1}b\mapsto aTb$ gives the third summand.
Thus the double cosets of Section~\ref{gr:11.11} give a basis with coefficients in the modules for the lines, and all nonzero coefficients are still units. On going to an opposite line and then back, the original vector changes to its negative. Hence the diagonal entry
of $X_{r+1}^2$ is $u$ as claimed.

For a series starting at an ordinary irreducible character killed by $E$ the endomorphism dimension on
the $m$th induction is $2^m m!$, and the dots and crossings generate
by the two adjunctions and the splitting, as in Section~\ref{gr:11.11}, \emph{Harish-Chandra induction and restriction}. The first two
roots $\alpha_1,\alpha_2$ have product $-u$, by the first two
columns of multiplication by $X_{r+1}$ at the starting module.
They are real and have opposite signs. Indeed in a complex realisation
the dot is self-adjoint, since $x^{-1}$ differs from $x$ by the
scalar $-1$ on the new plane and
$\overline{\beta}=\chi(-1)\beta$. They are units at $p$ by
integrality and the product formula. The seminormal form used in
Section~\ref{gr:11.11} gives two Young
graphs, with dots $\alpha_i q^{b-a}$ on adding a box in row $a$,
column $b$ of partition $i$ \cite[(2.2), (2.4), Proposition~3.4,
Corollary~3.11, Theorem~3.14 and Corollary~3.15]{Mathas04}.

Let $\lambda$ be an ordinary irreducible character of $G_r$ in
this series and let $P_r$ be the stabiliser of a line in
$G_{r+1}$. For a successor $\lambda_z$ of $\lambda$ with
eigenvalue $z$ for $X_{r+1}$, this gives
\begin{equation}\label{eq:bccratio}
 B_\lambda(X)=
 \frac{\prod_{\mathrm{addable}}(X-\text{dot})}
      {\prod_{\mathrm{removable}}(X-\text{dot})},\qquad
 \frac{\lambda_z(1)}{|G_{r+1}:P_r|\lambda(1)}
       =\operatorname*{Res}_{X=z}\frac{u}{X B_\lambda(X)} .
\end{equation}
Here the two products run over the addable and removable boxes
of the bipartition of $\lambda$. The functions $B_\lambda(X)$
give the scalars on $\lambda$ of a series $B(X)$ with coefficients
in the centre of the group algebra $A_r$ over the valuation ring.
Indeed the calculation of the Schur complement under
\emph{A Laurent series with central coefficients} in
Section~\ref{gr:11.11} works with the present value of $u$. On the third summand the diagonal entry
is the old dot on induction, and the component into the second
summand is $q-1$ times multiplication, by
$T X_{r+1}=X_r T+(q-1)a_{r-1}X_{r+1}$ on the two steps.
Taking $\Hom(\lambda,-)$ gives the determinant quotient in
\eqref{eq:bccratio} by the two adjunctions. For the trace argument work in characteristic $0$. Only
the central Laurent coefficients and the projections onto the
primary summands have to be reduced modulo the maximal ideal.
The diagonal entry
of the resolvent is $(1+u/B_\lambda(X))/X$ and is the normalised
trace since the diagonal entries are conjugate. This proves the
residue formula.

\subsection{Defect zero for a fixed character of the linear group}

Take a series with label of square $1$. By
\cite[Lemma~4.5]{ar231115229} the factor in the Jordan
decomposition affected by induction with $\chi$ starts at a
cuspidal symbol, since restriction with $\chi$ is zero there.
Write its initial rank as $t(t+1)$ for $\chi=1$ or $t^2$ for
$\chi=\zeta$, $t\ge0$. Use charges $(s_1,s_2)$ equal to
$(t,-1-t)$ or $(t,-t)$ respectively, so $q^{s_1+s_2}=u$.
The initial rows are intervals of lengths $c+s_i$ after common
shift by a large $c$, taking the longer row first. For an arbitrary vertex of the two Young
graphs with partitions $\mu^{(i)}$ form the rows
\[
 r_{ia}=\mu^{(i)}_a+s_i+c-a,\qquad 1\le a\le c+s_i .
\]
Use a single index $j$ for the entries, take $z_j=q^{r_j}$ on the first row and $z_j=-q^{r_j}$ on the second, and define
\[
 \mathcal{D}(\mu)=
 \frac{\prod_{j<k}|z_j-z_k|}
      {\prod_j\prod_{m=1}^{r_j}(q^{2m}-1)} .
\]
As in Section~\ref{gr:11.11}, the degree given by a symbol divided by the part of the group order prime to the defining characteristic has this form up to powers of two
and $q$, with a factor independent of the entries for fixed row
lengths \cite[pp.~466--467, 471--472, 475--476]{Carter85}.
Here and below the two orderings of the rows of an even orthogonal symbol are
read in the full group. For equal rows the induced degree
compensates the half-degree on the connected group.

The claim is that with a suitable numbering of the two initial
directions and up to simultaneous sign, the roots are
$q^{s_1},-q^{s_2}$. For these values the calculation of
\eqref{lsalt:ratio} and the telescoping product following it
applies since there are $2c+s_1+s_2$ entries and $u=q^{s_1+s_2}$.
Thus for large $c$ the function $B_\lambda(X)$ in
\eqref{eq:bccratio} becomes
\begin{equation}\label{eq:bccpoles}
       (X^2-q^{-2c})\prod_j\frac{X-q^{1-c}z_j}{X-q^{-c}z_j}.
\end{equation}
For the move increasing $r_j$ the residue of $u/(XB_\lambda(X))$
at $q^{1-c}z_j$ is $(q-1)\mathcal{D}(\mu')/\mathcal{D}(\mu)$.
For the first two additions the ratio of these residues is
the actual degree ratio by ordinary Jordan decomposition and
the rule for adding a $1$-hook, since the other factor in the Jordan decomposition
is unchanged. For an empty even factor the two extensions on
the split plane have equal degree. As in the proof of
\eqref{lsalt:charge}, the first ratio and the product $-u$
determine the two roots up to simultaneous sign. The formula
now applies to every move in the two Young graphs, with $X$
replaced by $-X$ in \eqref{eq:bccpoles} if the two roots have
the opposite signs to those chosen above.

In particular for $\lambda$ of rank $r$ in this series there is
a constant $b\le0$ such that
\begin{equation}\label{eq:bccdegree}
 v_p\left(\frac{\lambda(1)}{|G_r|}\right)
                      = b+v_p(\mathcal{D}(\mu)).
\end{equation}
Indeed at the start this is the ordinary Jordan degree formula, since
the omitted term is the valuation of degree divided by order for
the unchanged factor in the Jordan decomposition, up to $p$-units.
The index of the identity component of the centraliser
index divides $2$. At every subsequent step the order ratio is
$(q-1)|G_{r+1}:P_r|$ up to a power of $q$, so the formula propagates
by the residue calculation. After the first step no further choice of row order is needed.

For the valuation of $\mathcal{D}$, cancel each difference from
two entries in decreasing order against the denominator at the
larger entry. Up to $p$-units this uses $q^m-1$ for two entries
of difference $m>0$ in the same row and $q^m+1$ for entries in
opposite rows. Equal entries in opposite rows give a unit.
The remaining valuation is nonpositive. A bead at position $r_j$
with $r_j\ge h$ and an empty position $r_j-h$ in the opposite row
leaves an uncancelled $q^h+1$. Consequently for a character
of defect $0$ the rows defining $\mathcal{D}(\mu)$ have no removable $h$-cohook.
This conclusion holds separately for $\chi=1$ and $\chi=\zeta$.

\subsection{Reflections and the action on a maximal pair}

For each $\chi$ take the primary parts $F_i,E_i$ at a residue $i$
of the dot and its mate. The argument of
Section~\ref{sec:bcereflect} applies on the whole symplectic tower.
Indeed the ordinary roots for any series are units. The projections
onto the primary summands lift by grouping ordinary roots. For a single
residue the neighbouring pairs of sites acted on in a row are disjoint.
This gives integrable $\mathfrak{sl}_2$ actions after decomposition,
since decomposition is rationally onto. The Laurent series with integral central coefficients
above makes the weight, the negative order at $i$ of the reduced
$B_\lambda$, constant on each block. Use $X/i$ and $T$ for
\cite[\S5.2, Lemma~5.13 and Theorem~6.4]{ar0407205}. As in
Lemma~\ref{lem:bcdreflection}, the divided powers are summands
and the argument allowing a commuting right action gives bimodule homotopies.
The terms of the complexes are direct summands of permutation
bimodules with vertices contained in graphs of isomorphisms of
$p$-subgroups. This also holds for $\zeta$, by splitting off
its summand on the $\mathrm{GL}_1(q)$ factor of order prime to $p$.
Thus the equivalences between blocks
are splendid Rickard equivalences. On ordinary classes followed by
decomposition the reflection at $i$ acts, up to sign, as follows. For each
pair $x-1,x$ in a row with residue $i$ at $x$, if just one site
carries a bead, move it to the other site. Pairs with zero or two
beads are unchanged.
In particular an ordinary character of defect $0$ goes to the corresponding ordinary character of defect $0$. Indeed the new block
has defect $0$ by splendidness, hence a unique ordinary character,
and the Weyl operator on the reduced class is nonzero.

For fixed $\chi$ the commutation argument of
Lemma~\ref{lem:bcdreflection} applies to nonadjacent residues.
Indeed the affine Hecke intertwiner $T+(q-1)X'/(X-X')$ for
successive dots $X,X'$ and the mate calculation immediately
before Lemma~\ref{bo:two} use the splitting of $EF$ proved
above. For the quadratic character too, left and right
multiplication by the new dot agree in the first two columns
and their components into the second summand from $FE$ are
both $q-1$ times multiplication by the crossing relation and
its reverse. Thus the difference is supported on the $FE$
diagonal entry, where it is the difference of the old dots.
The same proof gives invertibility of the mate interchanging induction and restriction on the
exchanged parts and the isomorphism of complexes before
projection onto either block.

Take a maximal pair of the given block. By
Lemma~\ref{bcalt:root}(a)
the perpendicular complement $V_1$ of the fixed space has
dimension $2s$ with $s=hw$ for $P=C_L^w$, in the notation of
Section~\ref{sec:bcdirect}. The cyclic factors act independently
by scalars on the respective orbits of nontrivial weights.
The centraliser of $P$ is the direct product of a torus on $V_1$
and $G_{n-s}$. The block on this last factor has defect $0$.
Its unique ordinary character $\rho$ has label of square $1$ by the
Brauer map on series, as in the proof of that lemma.
Keep the action on $V_1$ unchanged throughout.

A reflection at $i$ for $\rho$ lifts to the reflection at
$q^{-s}i$ for the block of $G_n$ with the same weight. Consider
the details for $\chi=\zeta$. In the calculation with paths beginning and ending at the same line in Section~\ref{sec:bcereflect}, the coefficient on
each edge of a path is multiplied by the linear character of its
change of coordinates on its line and, for a dot, by $\beta$. The product
on such a path is independent of the intermediate choices
of vectors. Hence nonfixed paths still cancel in the Brauer map.
Every $P$-stable rational line is pointwise fixed since
$p\nmid q-1$. The surviving paths are exactly those of the fixed
space, with the same line coefficients and quotient isometries
extended by the identity on $V_1$. The dot coefficient
$\beta q^r/q^{2r+1}$ is multiplied by $q^{-s}=\pm1$ in $k$ on
increasing the rank by $s$. The diagonal entry $f(X)=(1+u/B(X))/X$
of the resolvent on the fixed space therefore becomes $q^sf(q^sX)$.
Thus the reduced series of the block of $G_n$ equals that of the
block on the fixed space at $q^sX$. Here the central character
is obtained by the unital map of block centres given by the
Brauer map followed by projection onto the block of the centraliser. This gives equality of the
two weights.

Likewise at the graph of $P$ the description by lines gives the
regular bimodule of the torus on $V_1$ tensored with the induction
bimodule on the fixed space. In fact the fixed pairs consist of a fixed line and an
intertwining isometry of its perpendicular quotient, so the
embedding on the other side is determined up to conjugacy and
has the same action on $V_1$. The coefficient on that line is
unchanged. An orbit of other lines or pairs contributes zero
to the Brauer construction, since the stabiliser in the graph
acts trivially on its coefficient line. The induced dot is again
scaled by $q^{-s}$, giving the primary parts just specified.
The same holds on restriction by duality. A restriction below
the rank $s$ contributes zero at this graph since no such
intertwining isometry exists. In the rationalised
split Grothendieck group the class of a divided power is the
class of the power divided by its factorial, by
\cite[Proposition 3.5 and Lemma 5.13]{ar0407205}. The Brauer tensor
formula thus gives the following equality for the alternating
sum of the reflection on the whole space projected onto the given
block of the centraliser. It is the tensor product of the regular
bimodule of the block of the torus with the alternating sum on the
block on the fixed space. This uses only the additive Brauer
construction on summands. The latter sum is nonzero after projection
onto the block of the reflected character since it is the class of a shifted equivalence of matrix
algebras. No division by a factorial in the coefficient field occurs.
It follows that at a Brauer pair of the new block the characters
of the torus factors are unchanged and the character of defect $0$
is the reflected one. The defect groups have the same order, so
the pair is maximal. The argument uses only the fixed space and
its perpendicular complement and can be repeated after each reflection.

For the group automorphisms take the field automorphisms and compatible
similitudes at all ranks, with multiplier $m$ and action by $m,1$
on the two axes of each added plane. Inner automorphisms do not affect the isomorphism class. Field automorphisms preserve the averages, the
operators and the adjunctions. The similitude preserves $T$ and
the adjunctions, and scales the dot by $\chi(m)$, by the rule for
pairings on opposite lines. When the coefficients are also acted on by $\sigma$, the dot is therefore multiplied by
\[
                         \omega=\chi(m)\frac{\sigma(\beta)}{\beta}
                         \ \in\ \{1,-1\}.
\]
The residues in the two series of $\rho$ belong to $\FF_p^\times$,
since the two eigenvalues at the start of each series are signed powers of $q$. The normalised operators and
counit differentials at $i$ are consequently sent to those at $\omega i$.
For $\chi=1$ the equality $\omega=1$ always holds.

Suppose an element of $\mathcal{A}(G,b,P)$ gives $\omega=-1$ for $\chi=\zeta$. Compose with an inner automorphism to stabilise the maximal pair. Its restriction to the fixed
space has the same multiplier modulo squares and stabilises
$\rho$ with the given action on coefficients. On this space
one can take a semilinear similitude compatible with all ranks,
with the same field automorphism and the same multiplier modulo
squares, since this changes the action only by an inner automorphism.
Indeed the normaliser preserves
the fixed space and $\rho$ is the unique ordinary lift in its block
of defect $0$. Lift the action on coefficients to a Galois
automorphism inducing the given power of Frobenius on
roots of unity of order prime to $p$. The square root $\beta$
is unramified at $p$ by Hensel's lemma, so the sign $\omega$
is still $-1$. The eigenvalues of the dot for addable and removable boxes of $\rho$
are rational numbers by the same formula for the two eigenvalues at the start of the series and the seminormal rule. They are
therefore carried into themselves as multisets by multiplication by $-1$,
using induction and restriction, respectively. In particular
$B_\rho(X)=B_\rho(-X)$ in characteristic $0$. Formula
\eqref{eq:bccpoles} forces the two rows to be equal. Indeed the
quotient
\[
             \prod_j\frac{X-q^{-c}z_j}{X+q^{-c}z_j}
\]
is invariant under $X\mapsto qX$, so is constant by finiteness of
its zeros and poles, and equals $1$ at infinity. This proves the
assertion with either choice of the simultaneous sign.

\begin{proof}[Proof of Theorem~\ref{th:bccolor}]
First take $\chi=\zeta$. By \eqref{eq:bccdegree} the rows
of $\rho$ form an $h$-cocore. Use Lemma~\ref{lem:bcdreflection}
and the calculation for $d=2h$ in the proof of
Lemma~\ref{bo:two} on this symbol. After subtracting the shift
$c$, the rows have total charge $s_1+s_2=0$ and the
residues are those of that calculation up to a common sign.
Thus the first empty levels of the runners have sum $-h$, and the number of
odd heights minus $h$ is the difference of the row lengths.
The reflections therefore reach initial intervals of the same
lengths, of rank $t^2$ with $2t\le h$.

If an element of $\mathcal{A}(G,b,P)$ negates the dot, the rows
are equal as proved above. In this case use the paired
reflections at $i,-i$ in the proof of Lemma~\ref{bo:two}(c)
to reach the empty symbol. These residues are nonadjacent
since $h>1$, and are still opposite after multiplication by
$q^{-s}$. Thus the commutation isomorphism makes the composite
invariant under $\mathcal{A}(G,b,P)$. In either case apply
the reflections to the whole block as above. The induced
bijection of blocks ensures that the stabiliser of the initial
block fixes the resulting block, using the composite for each
pair of reflections.

Next take $\chi=1$ for the resulting character of defect $0$
on the fixed space. The rank of the second factor in the Jordan
decomposition stays unchanged by the ordinary rule for adding a
$1$-hook. The same calculation on the runners, with total charge
$-1$, reaches rank $t'(t'+1)$ with $2t'+1\le h$.
There is no sign condition for $\chi=1$. The resulting rank on the fixed space is
therefore at most
\[
                       \frac{h^2}{4}+\frac{h^2-1}{4}<ph .
\]
The orbits of nontrivial weights still have length $h$ and multiplicity $1$,
so Theorem~\ref{th:bcdirect}(1) applies. Compose with the inverse splendid equivalences by Lemma~\ref{lem:jatop}. At each rank one may compose the group automorphisms with inner automorphisms
to preserve the chosen defect group. The $p'$ central quotient
follows by averaging over the kernel, as in
Theorem~\ref{th:bcdirect}.
\end{proof}

This proof uses $q^h=-1$ in $k$ in combining the two rows into
one set of runners. At odd order it does not give a bound on
the difference of the two row lengths.

\section{Unitary groups when the order of \texorpdfstring{$-q$}{−q} is odd}\label{sec:gudirect}

\begin{thm}\label{th:gudirect}
Let $q$ be a prime power and let $p\nmid q$ be an odd prime with $a=\operatorname{ord}_p(-q)>1$ odd. Let $b$ be a unipotent block of $\mathrm{GU}_n(q)$ with abelian defect group $P$. Then there is a normalised splendid Rickard complex from the Brauer correspondent of $b$ to $b$, invariant under all pairs of a standard automorphism and a power of $\Frob$ preserving $b$ and $P$.
\end{thm}

Use Theorem~\ref{th:mixedgraph} at the given field size.
By Lemma~\ref{lem:gureflect} there is a core of size $r<pa$ in the same orbit. In the centraliser of the resulting defect group the unitary factor on its fixed space has degree $r$ and hence has abelian Sylow $p$-subgroups. This suffices for the induction on Levi subgroups.

\subsection{Reducing the size of the core}

Write $w$ for the $a$-weight. For $w=0$ the identity complex suffices. By~\cite[proof of (5D) and (8.3)--(8.4)]{FS82} it therefore suffices to suppose that $0<w<p$. Indeed, for $w\ge p$ the defect group contains a product of $p$ nontrivial cyclic $p$-groups together with a cycle of length $p$ permuting the factors.
In the notation of~\cite[Section~2.1.3]{DVV} let
$s=(s_1,\ldots,s_a)$, $\sum_j s_j=0$, correspond to the $a$-core.
The set of $\beta$-numbers of this core is
\[
          \bigcup_{j=1}^{a}\{j-a+ai:i\le s_j\}.
\]
The number of odd entries in $s$ is even, say $2b$. Replacing the
first $b$ odd entries by $1$, the last $b$ odd entries by $-1$
and every even entry by $0$ gives $s'$ with $\sum_j s'_j=0$.
Thus $s'$ corresponds to an $a$-core. Since $s'-s\in2\mathbb{Z}^a$, the block of weight $w$ with this core lies in the same Weyl group orbit by~\cite[Proposition~4.34]{DVV}, taking the permutation to be the identity.

Let $J_\pm=\{j:s'_j=\pm1\}$. Relative to the empty partition,
a bead at $j$ is added for $j\in J_+$ and one at $j-a$ is removed
for $j\in J_-$. Therefore the new core size $r$ satisfies
\[
         r=ab+\sum_{j\in J_+}j-\sum_{j\in J_-}j
              \ \le\ ab\ \le\ a(a-1)/2 <pa .
\]
Here $a\mid p-1$. By Lemmas~\ref{lem:gureflect} and~\ref{lem:jatop}
it suffices to prove the theorem for this block in degree $aw+r$.
Indeed, one can use the same field automorphism in both degrees and the same power of $\Frob$ on the coefficients, correcting by an inner automorphism in degree $aw+r$ to preserve the chosen defect group. Inverse transpose is a field automorphism up to an inner automorphism as in Section~\ref{sec:gueven}.

\subsection{Centralisers in the unitary group}

Fix $G=\mathrm{GU}_{aw+r}(q)=\mathbf{G}^F$ and let $L=(q^a+1)_p$.
Adapt the induction of Section~\ref{sec:bcdirect} to unitary groups. Consider Levi subgroups
$\mathbf{H}=\Cent_{\mathbf{G}}(S)$ with $S\le G$ an abelian $p$-group
of exponent dividing $L$ and every nontrivial weight of $S$ on
the natural space of multiplicity less than $p$. Allow $S=1$.
The centraliser in $\mathbf{G}$ is connected, a product of general
linear groups on the weight spaces. Frobenius permutes
the weights by raising them to the power $-q$. Each nontrivial orbit has
length $a$, since $(-q)^a=1$ modulo $L$ and the order is already
$a$ modulo $p$. The $a$th power of Frobenius on a factor involves inverse transpose
since $a$ is odd. Thus, writing $t$ for the dimension of the fixed
space and $m_i$ for the multiplicities, one obtains
\[
 H=\mathbf{H}^F\simeq\mathrm{GU}_t(q)\times
                   \prod_i\mathrm{GU}_{m_i}(q^a),
 \qquad P_H=\Zent(H)_p\simeq\prod_i C_L .
\]
Indeed $P_H$ is the product of the Sylow $p$-subgroups of the groups of scalars on the nontrivial orbits, since $p\nmid q+1$.
It lies in $\Zent^\circ(\mathbf{H})$ and contains $S$. Hence
$\Cent_{\mathbf{G}}(P_H)=\mathbf{H}$. On each factor of degree $m_i$ take the $p$-part of the determinant and raise it to an exponent inverse to $m_i$ modulo $L$. This gives a retraction through the rational points of $\mathbf{H}/[\mathbf{H},\mathbf{H}]$. Thus $H=P_H\times H_0$ and a block of central defect $P_H$ has the form required in Section~\ref{sec:mixedlocal}.

If $t<pa$, the Sylow $p$-subgroups of $H$ are abelian of exponent
dividing $L$. Indeed the order formula on the first factor has
$p$-part $L^j(j!)_p$ for $j=\lfloor t/a\rfloor$, from the factors
$q^{ai}-(-1)^{ai}$, and $j<p$. On each of $j$ mutually orthogonal spaces of dimension $a$ take a cyclic torus of order $q^a+1$, corresponding to a cycle of length $a$. The product of their Sylow $p$-subgroups has order $L^j$. On each other factor a Sylow $p$-subgroup of the diagonal torus is a Sylow $p$-subgroup of the factor since $m_i<p$ and $p\mid q^a+1$.

For such an $H$ and any $p$-subgroup $Q$ of $H$ containing $P_H$,
\[
                  \Cent_{\mathbf{H}}(Q)=\Cent_{\mathbf{G}}(Q)
\]
belongs to the same family of Levi subgroups. Indeed $Q$ is abelian of
exponent dividing $L$. A nontrivial weight of multiplicity at least $p$ would give a
factor $\mathrm{GU}_m(q^a)$ with $m\ge p$, and hence a nonabelian subgroup of $H$ of $p$-power order, generated by diagonal matrices of $p$-power order and a cycle on $p$ coordinates.
The dimension of the fixed space cannot increase. More generally for any
inclusion $\mathbf{K}\le\mathbf{H}$ in the family, $P_H\le P_K$
since $\Zent(\mathbf{H})\le \Zent(\mathbf{K})$. Indeed $\mathbf{K}$ contains a maximal torus of $\mathbf{H}$. For a proper inclusion, $P_H<P_K$ by taking centralisers in $\mathbf{G}$.

\subsection{Faces and vanishing}

Let $\zeta$ be a primitive $a$th root of unity over $\mathbb{C}$
and take $\kappa=-(\zeta+\zeta^{-1})$. For any inclusion
$\mathbf{K}\le\mathbf{H}$ as above use a parabolic subgroup of $\mathbf{H}$
with Levi subgroup $\mathbf{K}$ given by a vector $\rho$ in the real vector space of cocharacters of the
connected centre of $\mathbf{K}$ satisfying
\[
                (c+c^{-1})\rho=\kappa\rho ,
\]
where $c$ is the action of Frobenius divided by $q$. Require that the roots of $\mathbf{H}$ vanishing on $\rho$ be precisely those of $\mathbf{K}$, and denote the corresponding induction by $\mathcal{R}_K^H$. On each orbit of nontrivial weights of $P_K$, $c$ acts by the negative of a cyclic permutation. On the $i$th orbit take the entries $\operatorname{Re}(z_i\zeta^j)$, $0\le j<a$, for $z_i\in\mathbb{C}$, and take $0$ on the fixed space. Equalities of entries for distinct weights exclude only finitely many proper real hyperplanes in the space of choices of $(z_i)_i$. This proves \eqref{eq:mixangle}, since $a>2$.
As in Section~\ref{sec:bcdirect}, the composite of two such inductions is again of this form, by transitivity. Indeed for $\mathbf{D}\le\mathbf{K}\le\mathbf{H}$ add to the vector for $\mathbf{K}\le\mathbf{H}$ a sufficiently small positive multiple of that for $\mathbf{D}\le\mathbf{K}$. The actions of Frobenius agree on the cocharacters of the smaller centre.

For each $w$ not normalising $W_0$ in \eqref{eq:mixkill} for $\mathcal{R}_K^H$, the covers for Borel subgroups of $\mathbf{K}$ in that formula factor through
an induction $\mathcal{R}_U^K$ of this kind with $\mathbf{U}$ a
proper Levi subgroup in the family. Adapt the proof of
Lemma~\ref{lem:bcdipos}. With $w,c,r,u$
as in \eqref{eq:mixkill}, use the Frobenius twisted by a lift of $u$
inside $\mathbf{K}$. The identity $wuc=rcw$, with $r$ in the Weyl
group of $\mathbf{K}$, shows that
\[
                         S=\langle P_K,{}^{w^{-1}}P_K\rangle
\]
in the common torus is fixed pointwise by this new Frobenius.
Indeed this Frobenius acts on the $p$-primary torsion by $quc$ and the Weyl
group of $\mathbf{K}$ fixes $P_K$ pointwise. The centraliser of
$S$ in $\mathbf{G}$ is the intersection of $\mathbf{K}$ and
$w^{-1}\mathbf{K} w$, a proper Levi subgroup of $\mathbf{K}$ since $w$ does not normalise $W_0$.
Its simple roots are $J=I_0\cap w^{-1}I_0$ since $w$ is shortest in $W_0wW_0$. Every nontrivial
weight space of $S$ lies in a nontrivial weight space for at
least one of the two groups generating $S$. Hence its multiplicity
is less than $p$ and the exponent still divides $L$.

By the calculation in the proof of Lemma~\ref{lem:e67extra}
using $wuc=rcw$ and the minimality of $w$, the vector $w^{-1}\rho$ belongs to the open face of type $J$ in $\mathbf{K}$ and satisfies
\[
 (uc+(uc)^{-1})w^{-1}\rho=\kappa w^{-1}\rho .
\]
By the proof of Lemma~\ref{lem:mixcells}, $ucJ=J$ and $\ell(xu)=\ell(x)+\ell(u)$ for $x\in W_J$. Thus the covers
in \eqref{eq:mixkill} factor through this parabolic induction by transitivity. Conjugating in $\mathbf{K}$ by Lang's theorem fixes $P_K$ pointwise and gives $\mathbf{U}$ for the original Frobenius.

The claim is that for any proper inclusion $\mathbf{D}<\mathbf{H}$ of this
family with the dimension of the fixed space of $P_D$ less than $pa$, and any
block $e_0$ of $H$ of central defect $P_H$,
\begin{equation}\label{eq:gudirectvanish}
                     e_0\mathcal{R}_D^H(kD)=0
                    \quad\text{in the derived category}.
\end{equation}
Argue by induction on the semisimple rank of $\mathbf{D}$ simultaneously for
all $\mathbf{H}$. Take any block $f$ of $D$ with maximal Brauer pair $(Q,g)$.
Since $P_D\le Q$ and the Sylow $p$-subgroups of $D$ are abelian, $Q$ is abelian and
$\mathbf{K}=\Cent_{\mathbf{G}}(Q)\le\mathbf{D}$ is a Levi subgroup in the
family. Here $Q=P_K$ since $g$ has central defect $Q$. Choose
an induction $\mathcal{R}_K^D$ as above, using the identity for
equality. Both for this induction and for its composite
$\mathcal{R}_K^H$ with $\mathcal{R}_D^H$, the covers at $g$ in \eqref{eq:mixkill} factor through proper Levi subgroups $\mathbf{U}<\mathbf{K}$. The fixed space of $P_U$ is contained in that of $P_D$, and the semisimple rank of $\mathbf{U}$ is smaller than that of $\mathbf{D}$. The assertion for $(\mathbf{U},\mathbf{K},g)$ therefore gives the required vanishing by induction. Indeed the complexes of the covers for Borel subgroups of $\mathbf{U}$ are perfect over $kU$ and hence belong to the thick subcategory generated by $kU$. For $\mathbf{K}$ a torus \eqref{eq:mixkill} is vacuous.

As in the proof of \eqref{eq:bcdivanish}, now apply Theorem~\ref{th:mixedgraph} to $(Q,g)$ in $D$. The complex
$f\mathcal{R}_K^D(kKg)$ generates $\Kb(kDf\text{-}\proj)$, since the extension of the right action in Theorem~\ref{th:matrixdl} leaves the complex of left modules unchanged up to homotopy. For $\mathbf{K}=\mathbf{D}$ this generation is immediate.
By Corollary~\ref{cor:mixsupport}, $\mathcal{R}_K^H(kKg)$ is supported on the block of $H$ determined by $(Q,g)$, even if this pair is not maximal in $H$.
Since $P_H<P_D\le Q$, the block differs from $e_0$. Thus $e_0$ kills the composite, in particular its direct summand obtained by inserting $f$. This proves \eqref{eq:gudirectvanish} on $kDf$ and finishes the induction.

\begin{proof}[Proof of Theorem~\ref{th:gudirect}]
For the block in degree $aw+r$ take a maximal Brauer pair $(P,e)$.
By~\cite[proof of (5D) and (8.3)--(8.4)]{FS82} the defect group is a Sylow $p$-subgroup of the unitary group on a space of dimension $aw$ and acts trivially on the orthogonal complement of dimension $r$. Since $w<p$, take the product of $w$ cyclic groups of order $L$, one on each of $w$ mutually orthogonal spaces of dimension $a$. All nontrivial weights have multiplicity $1$.
Thus $\mathbf{M}=\Cent_{\mathbf{G}}(P)$ belongs to the family, with
$P=P_M$ and fixed space of dimension $r<pa$. For induction from
$\mathbf{M}$ to $\mathbf{G}$ the factorisation of the covers above
and \eqref{eq:gudirectvanish} with target $\mathbf{M}$ give
\eqref{eq:mixkill}. Apply Theorem~\ref{th:mixedgraph}. The standard automorphisms are induced by isogenies commuting with the Frobenius endomorphism defining $G$, and each may be combined with any power of $\Frob$. This proves the assertion for the block in degree $aw+r$, hence for the original one by Lemmas~\ref{lem:gureflect} and~\ref{lem:jatop}.
\end{proof}

\begin{cor}\label{cor:gudirect}
Let $G$ be quasisimple with $p'$-centre and simple quotient
$\mathrm{PSU}_n(q)$. Then \eqref{eq:strong} holds for every block
of $G$ with abelian defect group.
\end{cor}
\begin{proof}
Use Theorem~\ref{th:two} for $p=2$ and Corollary~\ref{cor:uall} for odd $p$. In the hypothesis of Theorem~\ref{th:ujordan} apply Theorem~\ref{th:gudirect} at $t_i=q^{d_i}$ for each odd $d_i$ with $a_i>1$ odd and $2\le w_i<p$.
\end{proof}

\section{Symplectic groups when the order of \texorpdfstring{$q$}{q} is odd}\label{sec:bcoddcolor}

\begin{thm}\label{th:bcoddcolor}
Let $p$ be an odd prime and $q$ an odd prime power such that
$h=\operatorname{ord}_p(q)>1$ is odd. Let $b$ be a block of
$\mathrm{Sp}_{2n}(q)$ with abelian defect group $P$ and
semisimple $p'$-label of square $1$. Then \eqref{eq:strong} holds
with invariance under $\mathcal{A}(\mathrm{Sp}_{2n}(q),b,P)$. The same holds for the
dominated blocks of the central quotient.
\end{thm}

Use the two ordinary branching graphs and the reflections of
Section~\ref{sec:bccolor}. For each of the two factors in the
Jordan decomposition choose the numbers of beads on the
runners so as to apply the estimate in Section~\ref{sec:bcebound}.
Count signed permutations separately for each of the two characters of $\mathrm{GL}_1(q)$. The index of their product in the full group of signed
permutations can be divisible by $p$.

\subsection{The reflected pair}

Write $G_r=\mathrm{Sp}_{2r}(q)$ and use the two characters
$\chi=1,\zeta$ as in Section~\ref{sec:bccolor}. Let
$L_p=(q^h-1)_p$. For a maximal pair $(P,e)$ the perpendicular
complement of the fixed space of $P$ is a direct sum of
$j=j_1+j_\zeta$ pairs of dual isotropic spaces of dimension $h$.
The independent scalars give $P\iso C_{L_p}^{\,j}$ and
\[
              \Cent_{G_n}(P)=T^j\times G_m,\qquad
              T=\mathbb{F}_{q^h}^{\times},\quad m=n-hj .
\]
For $\chi=1,\zeta$, the linear character
$\chi\circ \mathrm{N}_{\mathbb{F}_{q^h}/\mathbb{F}_q}$ determines the
block of $T$ on $j_\chi<p$ factors. The remaining ordinary
character $\rho$ on $G_m$ has defect $0$, with
semisimple label of square $1$. This follows from Lemma~\ref{bcalt:root}(a) and the Brauer map on series as in Section~\ref{sec:bccolor}.
It suffices to take $j\ge2$ by the construction for cyclic defect
groups in Section~\ref{sec:cyclic}.

First compare the labellings of the ordinary characters
obtained with $\chi=1,\zeta$. For characters with label of
square $1$ the rules for adding a $1$-hook in
\cite[Theorem~4.4 and \S4.1.8]{ar231115229} give a product
of two branching graphs, one for each factor in the Jordan
decomposition. Starting at the initial symbol in either graph,
its two rows give a product of two copies of the graph of
partitions. The other factor stays fixed. For any fixed value
of that factor the operators for $\chi$ in Section~\ref{sec:bccolor}
give the same product in the seminormal basis, up to the initial
choice of ordering the rows. Indeed the argument in
Section~\ref{gr:11.11} with rectangles in a single component leaves
only transposition in each graph of partitions once the first
additions have been ordered. For initial
roots $\alpha,\beta$ of opposite signs the ratio of the degrees
for horizontal and vertical additions after adding at $\alpha$ is
$q^{-1}(\alpha/q-\beta)/(q\alpha-\beta)<1$, as in the proof of
\eqref{lsalt:charge}. Here \eqref{eq:bccratio} and
\eqref{eq:bccpoles} give this ratio in the same order for
the dots and the symbols, so transposition is excluded. The first
ratio determines the order unless the initial lengths agree.
In that case interchanging the rows just negates all dots.
Thus in fixed symbol coordinates
the function $B_\lambda$ for either $\chi$ is the one in
\eqref{eq:bccpoles} up to $X\mapsto-X$, even when the other
factor varies. All assertions below about the numbers of beads
on the runners are independent of this possible change of convention.

Use a common finite shift $c$ divisible by $h$ and as large as
necessary. For either $\chi$ a character of defect $0$ has an
$h$-core in each row. Indeed the cancellation preceding the
reflection argument in Section~\ref{sec:bccolor}, now with
$q^h=1$ in $k$, leaves an uncancelled factor $q^h-1$ in the
denominator for a bead with a vacant predecessor $h$ sites
earlier in the same row. This contradicts \eqref{eq:bccdegree}.
The two cycles $\langle q\rangle$ and $-\langle q\rangle$
of residues in $k$ are disjoint. Thus the proof of
By Lemma~\ref{bo:two}(a) it is possible, independently for each row,
to add any vector of sum zero to the vector giving the numbers
of beads on the $h$ runners.
Use the infinite occupied tails and enlarge $c$ by
multiples of $h$ afterwards.

All the integral operator, weight and Brauer computations of
Section~\ref{sec:bccolor} apply here. They use $p\nmid q(q-1)$,
disjoint neighbouring pairs for a single residue and the fact
that the dot is multiplied by $q^{-hj}=1$ in $k$ upon adjoining
the $j$ pairs of spaces. In particular the reflections for the
whole group preserve the characters of the tori on these pairs
and induce the indicated reflections on $\rho$, without changing
the order of the defect group. This argument does not invert $j!$.
First use $\chi=\zeta$.
If an element of the stabiliser negates this dot, the two rows are equal by the argument with poles in characteristic $0$ in Section~\ref{sec:bccolor}. Use
identical translations on these rows, pairing opposite residues
throughout. They are nonadjacent, so the commutation of the
two reflection complexes gives invariance under the interchange.
Otherwise no pairing is necessary. Next use $\chi=1$, for which the stabiliser fixes the dot. By the product rule above its
reflections leave the second symbol unchanged.

More precisely, for $0\le a<h$ translate runner $a$ by
$M(a-(h-1)/2)$ on one row and twice that amount on the other,
using the same translation on both rows in the paired case.
Take $M$ sufficiently large for each $\chi$. For the resulting
$\rho$ there are at least $j$ beads per runner after increasing
$c$ if necessary, and the numbers on successive runners increase
by at least $j-1$ on each row. For either $\chi$ the two vectors
of these numbers agree or their difference has range greater than
$4jh$. Keep the notation $m,n,b$ for the new ranks and block.
The composite of the reflections is splendid and invariant under
the stabiliser of the original block, by the same argument as for
Theorem~\ref{th:bccolor}.

\subsection{An endomorphism bound for two blocks of the general linear group}

Let $K=G_n$, $A=\mathrm{GL}_h(q)$ and $L=A^j\times G_m$.
Let $f_\chi$ be the twist of the principal block of $A$ by
$\chi\circ\det$. Take $f$ on $L$ to be the ordered product of
these blocks according to the characters of the $j$ torus
factors and of the block of $\rho$. The determinant on $T$
in $A$ is the norm. Since a Sylow $p$-subgroup of $A$ has
centraliser $T$ and the principal block of $T$ is invariant
under its normaliser, $\br_P(f)=e$. The two blocks of $A$
are distinct, as are the corresponding characters of $T$.

Form the $(kKb,kLf)$-bimodule $Y$ by Harish-Chandra induction of
the factors $A$ in the given order. At step $v$ project onto
the block $b_v$ of $G_{m+hv}$ whose Brauer image at the product
of the first $v$ cyclic factors of $P$ contains the chosen
blocks of $T^v$ and the block of $\rho$. It exists uniquely since Brauer images of the blocks
are orthogonal and sum to $1$. In particular $b_j=b$. The claim is
\begin{equation}\label{eq:bcoddbound}
                 \dim_k\End_{kK}(Y)
               \le 2^j j_1!j_\zeta!\dim_k kLf .
\end{equation}
As in Section~\ref{sec:bcebound}, the block idempotents at
successive ranks and the averages over unipotent radicals
commute on the group algebra. Thus $Y$ lifts to a projective
left module over the group algebra of $K$ over a splitting
valuation ring, so the dimension is the squared norm of the corresponding
ordinary induction with these projections, starting from the regular character
of the block of $L$.

\emph{Ordinary constituents.}
The ordinary characters of $f_\chi$ are the unipotent
characters indexed by the $h$ hooks, twisted by $\chi\circ\det$,
of degrees $v_{\chi,a}$ in the order $(a+1,1^{h-a-1})$,
$0\le a<h$, and pairs of dual cuspidal characters with common
degrees $v_{\chi,\tau}$. This follows by twisting the
description in Section~\ref{sec:bcebound}. Each nontrivial
$p$-element in the corresponding torus of the dual group acts
irreducibly and its inverse is in a different orbit, since $h$
is odd. The two sets of cuspidal characters are disjoint since
the $p'$-parts of their semisimple labels are $I$ and $-I$.

As there, choose one character from each dual pair. When inducing
ordinary characters one may substitute this character for its dual
by interchanging the two isotropic spaces. At every stage group
the chosen cuspidal characters by Harish-Chandra induction in
the general linear group. Write $\xi$ for an irreducible
constituent on $\mathrm{GL}_{rh}(q)$ for $r$ such characters. For a character
$\lambda$ on $G_u$ with label of square $1$ write
\[
 [\xi,\lambda]=
 R_{\mathrm{GL}_{rh}(q)\times G_u}^{G_{u+rh}}
                         (\xi\boxtimes\lambda)
\]
for ordinary Harish-Chandra induction. This is irreducible,
and distinct labels are orthogonal. In the Mackey calculation of
Section~\ref{sec:bcebound}, a nonzero subquotient of the linear
space carried into its dual would require a contragredient among
the chosen cuspidal characters. A subquotient entering
the symplectic space would require one of those cuspidal characters in
a linear factor of the restriction of $\lambda$. This too is
excluded, since that factor has label of square $1$ by
Harish-Chandra restriction, while the semisimple labels of the
chosen cuspidal characters have nontrivial $p$-part. Only the identical positions
remain. The same argument separates different numbers or multisets of the cuspidal characters. Thus adjoining a hook acts on
$\lambda$ and adjoining a cuspidal character acts by induction in the general linear group on
$\xi$, by ordinary transitivity and independence of the parabolic.

For each $\chi$ the series $B$ on $[\xi,\lambda]$ agrees up to
a change of sign of the argument with that on $\lambda$. In fact the
branching graph for induction with $\chi$ on $\mathrm{GL}_1(q)$ is unchanged by fixing $\xi$.
Restriction has no further edges, by Mackey since the cuspidal characters are on $\mathrm{GL}_h(q)$ with $h>1$. If $r_0$ denotes the
defining characteristic then
\[
 \frac{[\xi,\lambda](1)}{|G_{u+rh}|_{r_0'}}
   =\frac{\xi(1)}{|\mathrm{GL}_{rh}(q)|_{r_0'}}
                       \frac{\lambda(1)}{|G_u|_{r_0'}} .
\]
Consequently the two proportions at the first step are unchanged. The product of the roots of the dot there
is the same by the calculation at the initial line of
Section~\ref{sec:bccolor}. The ratio at the first step and the
ratio for horizontal and vertical additions above give the assertion
throughout the graph.

\emph{Projection onto the blocks.}
On every block $b_v$ the reduction of $B$ for each $\chi$
must coincide with that of $\rho$, by the calculation with paths
beginning and ending at the same line in Section~\ref{sec:bccolor}
applied to the $v$ pairs of dual spaces. This uses only the nonzero
Brauer image at the indicated pair and $q^{hv}=1$ in $k$.
Therefore for a constituent $[\xi,\lambda]$ surviving the
projection, the numbers of beads on the runners of either row
for each $\chi$ agree with those for $\rho$ up to a constant
on each row and a possible interchange. Indeed the divisor
in \eqref{eq:bccpoles} gives the cyclic first differences on
the two disjoint residue cycles. The initial factor is unchanged.
An interchange when the initial vectors of these numbers differ
is impossible, since at most $jh$ boxes have been added and
the initial difference had range greater than $4jh$. When they
coincide it makes no difference. The constants without interchange
are zero by the fixed row lengths.

At a step corresponding to a hook all $h$ boxes are added to one
row for the corresponding $\chi$. Indeed the sum of the entries
on each row is unchanged modulo $h$. Now apply the
calculation for hooks in Section~\ref{sec:bcebound}, using
\cite[Lemma~9.1.5]{ar12102225}.
The subalgebra of type $\mathsf{A}$ acting on the last $h$ steps has the
same generators on flags also for $\chi=\zeta$. The coefficient
on the whole added space is $\chi$ of the determinant, and the
representatives of the crossings have determinant $1$. Thus
the multiplicities are computed by the same restriction from
the Ariki--Koike algebra of level $2$, whose two cyclotomic
parameters still have opposite signs. The deformation to the
group of signed permutations and the rule for skew characters
in that section apply unchanged. By the inequalities on the
numbers of beads, each contributing hook $a$ moves one bead down
one level on runner $a$ of the
chosen row with multiplicity $1$. The rows for the other character are unchanged.

\emph{Counting.}
Let $l_{\chi,a},n_{\chi,\tau}$ count the occurrences of the hook $a$ and of the chosen cuspidal character $\tau$ for each $\chi$, respectively. For each
$\chi$ their sum is $j_\chi$. The final labels determine all
counts, by the cuspidal support in the general linear group and
the partitions read on the runners of the two ordered
pairs of rows. Apply the bounds from tableaux and the Mackey
formula at the end of Section~\ref{sec:bcebound} separately
for each $\chi$. The two cuspidal supports are
disjoint. Thus for a fixed order the sum of squares is bounded
by the product of $2^{l_{\chi,a}}l_{\chi,a}!$ over the runners
and $n_{\chi,\tau}!$ over the cuspidal characters, using the
same unrestricted multiplicities for each order. There are at most
\[
    \prod_{\chi}
       \frac{j_\chi!\,2^{\sum_\tau n_{\chi,\tau}}}
       {\prod_a l_{\chi,a}!\prod_\tau n_{\chi,\tau}!}
\]
such choices, since the positions for $\chi=1,\zeta$ are fixed in $Y$.
Including the initial degrees gives the upper bound
\[
 \rho(1)^2\prod_\chi\left[
   (j_\chi!)^2
   \sum_{\sum_a l_a+\sum_\tau n_\tau=j_\chi}
   \prod_a\frac{(2v_{\chi,a}^2)^{l_a}}{l_a!}
   \prod_\tau\frac{(4v_{\chi,\tau}^2)^{n_\tau}}{n_\tau!}
                    \right].
\]
Each bracket equals $2^{j_\chi}j_\chi!(\dim kAf_\chi)^{j_\chi}$
by the multinomial theorem. This proves \eqref{eq:bcoddbound}.

\subsection{The stabiliser of the block of the Levi subgroup}

\begin{proof}[Proof of Theorem~\ref{th:bcoddcolor}]
Let $J$ be generated by $L$, the permutations of the $j$ pairs
of spaces, and the symplectic interchanges of the two halves of
each pair. An interchange acts by inverse transpose on its linear
group and can have square $-I$ on the pair. Use only the
quotient $J/L\iso C_2\wr\mathfrak{S}_j$. Indeed,
$\Norm_K(P)\le J$ by the distinct orbits of nontrivial weights,
paired by inversion, and the fixed space. Write $I=J_f$. Then
\[
        I/L\iso (C_2\wr\mathfrak{S}_{j_1})\times
                     (C_2\wr\mathfrak{S}_{j_\zeta})
\]
has order prime to $p$. Here $I=L \Norm_I(P)$ by conjugacy
of the Sylow subgroups in each linear factor.

As in Section~\ref{sec:bcebound}, $kIf$ is a block.
Indeed $I=L \Norm_I(P)$ and $\Cent_I(P)\le L$, so the vertices
distinguish its summands on $L\times L$ and $I$ permutes
them transitively on the left. The defect group is $P$ by
the index prime to $p$.
For $\widehat f$ the sum of the distinct $J$-translates of $f$,
\[
    kJ\widehat f\iso
       \operatorname{Mat}_{|J:I|}(kIf),\qquad f(kJ)f=kIf .
\]
Indeed for representatives $x_i$ of the left cosets of $I$
in $J$ the elements $x_i f x_j^{-1}$ are matrix units, by
orthogonality of the distinct conjugates of $f$. This uses no
division by $|J:I|$.
This is the Brauer correspondent in $J$. To see the defect
assertion directly, the $(kJ,kJ)$-bimodule $kJ\widehat f$
is induced from $kIf$ on $I\times I$ to $J\times J$ by the
same matrix description.
Thus its vertices are at most $\DD P$, and its Brauer image
contains $e$ since $\br_P(f)=e$. Brauer correspondence applies
as $\Norm_K(P)\le J$.

Use the Green correspondent $X$ of $kKb$ on $K\times J$ at
$\DD P$. The normaliser of the graph in $K\times K$ lies in
$J\times J$. Thus $kJ\widehat f$ is a summand of the restriction
of $X$ to $J\times J$, by transitivity of Green correspondence.
In particular $X\widehat f=X$. Multiplication on the right by
the full idempotent $f$ of $kJ\widehat f$ gives an indecomposable
$(kKb,kIf)$-bimodule
$Xf$, faithful on the right since its restriction contains $kJf$ as a right $kIf$-module. As a left module it generates the
projectives, since $X$ is in its additive closure and $kKb$ is a
summand of the induction of $X$ back to $K\times K$.

Consider the restriction to $K\times L$. At $\DD P$ the Brauer
construction of $kKb$ after right multiplication by $f$ is precisely
$k\Cent_K(P)e$, indecomposable as a bimodule, since $\Cent_K(P)\le L$.
It comes from $Xf$ since the other summands at $K\times J$
have zero construction at this graph. The restriction of $Xf$
to $K\times L$ is indecomposable by the argument in the proof
of Proposition~\ref{prop:bceven}, applied to $L\lhd I$.
Indeed $|I:L|$ is prime to $p$, so the indecomposable summands
are conjugate. Since $I=L \Norm_I(P)$, they all have vertex $\DD P$
up to $K\times L$-conjugacy. Since the Brauer
construction is indecomposable, there is only one summand.

The bimodule $Y$ contains this restriction. Indeed $Y$ is a summand
of the restriction of $kKb$ to $K\times L$. The averages over
the successive unipotent radicals have Brauer image $1$ since
the added spaces have no trivial weights and the centraliser
on the already added spaces is
in the corresponding Levi. More explicitly at the step adding a
pair, the corresponding cyclic factor of $P$ acts without
nonzero fixed vectors on the off-diagonal coordinates to the
preceding space. In the symmetric square of the new isotropic
space no weight is trivial since no two weights on that space
are inverse. Hence the centraliser in the radical is trivial and its order
is one modulo $p$. By definition the Brauer images of the successive block idempotents contain $e$, so the construction at $\DD P$ is nonzero. Consequently
\[
 \dim kIf\le\dim\End_{kK}(Xf)
      \le\dim\End_{kK}(Y)
      \le 2^j j_1!j_\zeta!\dim kLf=\dim kIf .
\]
Thus the right action gives an isomorphism
$(kIf)^{\mathrm{op}}\iso\End_{kK}(Xf)$. Since $Xf$ is a
projective generator on the left, this proves a Morita
equivalence. It is splendid by the vertex $\DD P$ on
restriction and the index $|I:L|$ prime to $p$.

For the action of the stabiliser, compose field automorphisms with conjugations by elements
of the individual linear groups to preserve $P$. Take compatible
similitudes on the fixed space and on the $j$ pairs of dual
spaces, acting on the first half by the multiplier and on the
dual half by the identity.
They preserve $J$ since an interchange changes only by an
element of the linear group. These representatives preserve
the characters of the $j$ torus factors, also when combined
with Frobenius on coefficients. They preserve the block on
the fixed space since the pair of automorphisms preserves
$b$ and $\Norm_K(P)$ acts on the fixed space by inner automorphisms.
Thus they preserve $L,f,I$ and $Xf$ up to isomorphism by
uniqueness of the Green correspondent. Composing on $K$ with
an inner automorphism leaves the isomorphism class of $Xf$
unchanged. In Lemma~\ref{lem:jatop} one can use the chosen
automorphism of $I$ on the other side.

On $L$ take identical normalised complexes for the factors
with the same $\chi$ and the regular bimodule of the block of
defect $0$ on the fixed space. These complexes are invariant
under the indicated automorphisms and $\Norm_I(P)$, using the
construction for cyclic defect groups in Section~\ref{sec:cyclic}
also for inverse transpose followed by an inner automorphism.
Permute tensor factors with the usual signs for complexes.
Apply Lemma~\ref{lem:jaup} only to $L\lhd I$. Then
Lemma~\ref{lem:jatop} for $Xf$ and for the reflections gives
the required normalised invariant complex. The central quotient
follows by the same averaging over the kernel as in
Theorem~\ref{th:bccolor}.
\end{proof}

\section{Odd orthogonal groups and square multipliers}
\label{sec:bccolorb}

\begin{thm}\label{th:bccolorb}
Let $p$ be an odd prime and $q$ an odd prime power with
$\operatorname{ord}_p(q)=2h>2$. Then Theorem~\ref{th:bcisolated}
holds in type $\mathsf{B}$ when the multiplier is a square.
The assertion includes the simple quotients and invariance under the entire group $\mathcal{A}(G,b,P)$ in each case. It also holds on $\mathrm{SO}_{2n+1}(q)$
for labels of square $1$, with field and inner automorphisms acting together with powers of $\Frob$.
\end{thm}

Apply Theorem~\ref{th:bcdirect}(1) after the reflections.
Write $J_r=\mathrm{SO}_{2r+1}(q)$,
$L_r=\Omega_{2r+1}(q)$, $\widetilde J_r=\mathrm{O}_{2r+1}(q)$.
Use the tower formed by adjoining hyperbolic planes to a line of
square norm. Write $\theta$ for the quadratic character given by
the spinor norm and also for the automorphism $g\mapsto\theta(g)g$
of a group algebra.
It is compatible with orthogonal sums and restricts to the quadratic
character on the scalar factor of a hyperbolic plane. It generates
the dual of $J_r/L_r$ for $r>0$. First work with the full groups,
where $\widetilde J_r=J_r\times\langle-1\rangle$ and
\[
                 \theta(-1)=\zeta(-1)^r
\]
with $\zeta$ the quadratic character of $\FF_q^\times$.
Use the full groups to keep the line operators compatible across
ranks. Once the character on $\langle-1\rangle$ at each end of a sequence of reflections is fixed, the complex may be restricted to the special groups.

\subsection{Commutation of the reflections for the two characters}

Use the induction $F^+$, restriction $E^+$, dot $X^+$ and
crossing $T^+$ of Section~\ref{gr:11.11}, with
trivial scalar character, on the entire tower. Twist all these functors and maps, including the adjunctions, by $\theta$ at every rank to define $F^-,E^-,X^-,T^-$. Thus $F^-$ uses $\zeta$ on
the scalar factor. In the formula for $X^+$ the element $x$
exchanges the axes of the new plane and fixes its perpendicular.
For $X^-$ there is the additional scalar $\theta(x)$, independent
of the rank, and the line coefficients for $\zeta$ as in
Section~\ref{sec:bccolor}. The crossing $T^-$ has the extra
factor $\theta(s)=\zeta(-1)$ when $s$ is the unsigned plane
interchange. Thus the calculation of Section~\ref{gr:11.11}
applies to the second family by twisting. Write the value of
the central character at $-I$ as a sign. On adjoining a plane
this sign is multiplied by the value of the scalar character at
$-1$, by writing the central involution in the Levi subgroup.
The two signs give the two blocks of $\widetilde J_r$ covering
a given block of $J_r$.

The next step is to verify that a reflection for $F^+$ commutes with a reflection for $F^-$ for any pair of residues.
Use the intertwiner $C$ of the two inductions which sums over the
other lines in the singular plane. More precisely write $v$ for
a first vector and $w$ for a lift of a nonzero vector of the
quotient line. Send the flag with these vectors to the sum of flags with
vectors
\[
                         (w+t v,v),\qquad t\in\FF_q ,
\]
interchanging the two characters. Use the unchanged isometry
on the final perpendicular quotient. The sum is unchanged under
altering the lift and transforms with the required characters
on rescaling either vector. The two successive exchanges give
$q$ times the identity. The coefficient at the initial line is $q$.
For any other line, the second move gives a
vector $v+u(w+tv)$ on it for one $t$ per $u\ne0$, and the second quotient vector
is $-u^{-1}v$ modulo that output line. As $u$ ranges over the
nonzero scalars the first and second coefficients give the
product of distinct characters on $u$ times a constant. Hence
this sum is zero.

On three lines the exchange respects crossings between two copies of the same functor. Indeed the two reduced exchanges to a reversed flag
give the same flags with their chosen vectors. For a given opposite flag
the gallery is unique in either word, and the new vectors can
be taken in reverse order with their original leading
coefficients and additions of earlier vectors. This also proves
the braid identity with two equal characters, since the internal
crossing is this same flag sum multiplied by a scalar depending
only on that character. The map $C$ intertwines a dot in one
position with the same dot in the other position. To check this,
apply the inner dot between the two exchanges. The initial line
and the final opposite line force the intermediate line as in
Section~\ref{sec:bccolor}.
Choose its vector $w$ for the lift above. The exchanges are
then the unsigned swaps $(v,w)\mapsto(w,v)$ and
$(w,v')\mapsto(v',w)$ with $\langle v,v'\rangle=1$.
The inner dot and the outer dot use the same map on vectors and, for $X^-$, the same factor $\theta(x)$.
The ratio of dot coefficients is $q$ and $C$ followed by the
reverse exchange is $q$. This gives the assertion in either
direction.

The mate
\[
                    F^- E^+\longrightarrow E^+ F^-
\]
is invertible, as is the corresponding mate with the two characters interchanged.
Indeed use insertion and multiplication for the adjunction, as
immediately before Lemma~\ref{bo:two}.
In the three relative positions of the lines the equal and
opposite summands are zero, because the two scalar characters,
also after inversion, are different. For two distinct perpendicular
lines the stabiliser acts on each line by the same scalar as
on its image in the perpendicular quotient for the other line.
Hence the characters on the source and target agree on the
common stabiliser. More explicitly the mate inserts the exchange
between the two parabolic averages. In the notation of the splitting
$EF=1\oplus1\oplus FE$ of Section~\ref{gr:11.11} this gives the same map on the third
summand with the two distinct characters, taking a pair of
induced lines with a common further quotient to the orbit of
the two perpendicular lines. Its coefficient on the representative
$s$ is nonzero and a unit. Indeed in the product of the left
and right averages each term at $s$ has the same sign, by
the stabiliser calculation, and the orders in the numerator
and denominator are those of subgroups of the averaging
groups, prime to $p$ (with the extra factor $q$). By transitivity this gives an isomorphism onto the whole summand. The reverse exchange divided
by $q$ gives the same assertion for the inverse.

These maps and their mates preserve the dots for the corresponding characters. Thus ordinary induction or restriction with either character preserves all eigenvalues of the other dot on addable and removable boxes. Indeed, select an edge in characteristic $0$ by projection onto the eigenspace of its dot. Induction and restriction with the other character, projected to any eigenspace of its dot, commute with the functor giving this edge. Hence a value
absent before the edge is absent after it. Reversing the edge
proves equality. The values are individually distinct on each
list by the seminormal rule. This proves preservation of the
other weight after decomposition as well, by the Laurent series with central coefficients
and the rational surjectivity of decomposition block by block.
Now use the four mate identities immediately before
Lemma~\ref{bo:two}.
They commute the divided summands and the counit differentials.
With the sign of the interchange of complexes this proves
commutation of the two reflection complexes up to isomorphism.
As in that argument this is before projection onto the blocks at the two ends.

\subsection{The sequence of reflections at a maximal pair}

Let $b$ be a block of $J_n$ with label of square $1$ and
abelian defect group. Take either covering block of $\widetilde J_n$.
The case of defect $0$ is immediate. By
Lemma~\ref{bcalt:root}(a)
there are $w$ orbits of nontrivial weights modulo inversion,
of length $h$ and multiplicity $1$. In $J_n$ the centraliser
of the defect group $P$ is the product of the corresponding
tori with $J_{n-s}$, $s=hw$. In $\widetilde J_n$ it has instead
the full odd orthogonal group of the fixed space. As in
Section~\ref{sec:bccolor}, the ordinary character $\rho$ of
the block on the fixed space has defect $0$, with label of
square $1$ on the special group. On this
fixed space use its own quadratic form, adjoining the same
hyperbolic planes. The spinor norm used there is the restriction
of the one on the whole space.

For each of the two characters the ordinary argument of Section~\ref{sec:bccolor}
applies with $u=q^{-1}$ and charges $(t,-1-t)$. In fact
\cite[Theorem~4.4(1) and (4.21)--(4.22)]{ar231115229}
gives two unipotent characters of symplectic groups with the
ordinary rule for adding a $1$-hook. For $F^+$ the calculation
of the initial eigenvalues is unchanged since the degrees given
by the symbols agree with those in odd orthogonal type, and
$F^-$ is its twist by $\theta$. The choice of character on
$\langle-I\rangle$ makes no change to the degree ratios. Thus
\eqref{eq:bccdegree} proves that both pairs of rows for $\rho$
are $h$-cocores. In these series the eigenvalues of the dots
in characteristic $0$ are rational and integral at $p$, with
residues in $\FF_p^\times$.

The reflection complexes, the vertices of their terms and their effect on
the maximal pair are as in Section~\ref{sec:bccolor}, with the
following details. For $F^+$ the basis consists of pairs formed by
singular lines and isometries from the old space onto the
perpendicular quotient. On taking the Brauer construction at
the graph of $P$, a $P$-stable line is fixed pointwise and the
surviving isometries intertwine the actions on the perpendicular
complements of the fixed spaces. For induction from rank $r$
the dot takes a singular line to the sum over its opposite lines with coefficient $q^{-r-1}$
on each. Thus the resolvent calculation
and the tensor calculation on the alternating sums give the
same multiplier $q^{-s}$ from the residue on the fixed space to
that on the whole space, and the characters of the tori are
unchanged. For $F^-$ twist the entire calculation by $\theta$.
On each centraliser the twist is by the restricted character.
The twists on the torus factors therefore cancel and on the
group of the fixed space the result is $X^-$. In both cases the new
block of the centraliser has the reflected character of defect
$0$ on the fixed space. The complexes for the full groups are
splendid by the same argument with pairs of lines and isometries
and their permutation modules. On the indicated residues they
are invariant under field automorphisms acting together with
powers of $\Frob$.

For invariance under the indicated elements of
$\mathcal{A}(J_n,b,P)$ it suffices to reduce to the initial rows
successively for the two characters, as in
Theorem~\ref{th:bccolor}. Each reduction leaves the rank of
the other factor in the Jordan decomposition unchanged.
At the end the rank on the fixed space is at most
$2(h^2-1)/4<ph$.

Specify the choice more precisely for descent to a subgroup of index $2$. Suppose
a product $\pi$ of field and inner automorphisms and a power of $\Frob$ has
$\pi b=\theta b$, possibly $b=\theta b$. Then the eigenspaces
for $1,-1$ of the semisimple label have equal dimension.
Indeed field automorphisms and powers of $\Frob$ preserve these
dimensions, whereas tensoring with $\theta$ interchanges them.
In particular $n$ is even and $\theta\pi$ fixes the chosen
character of $\langle-I\rangle$ as well. Compose with a conjugation
to fix the maximal pair. It follows that $\theta\pi$ on the fixed
space preserves $\rho$, since the character of defect $0$ is unique. Here any
extra isometry of the fixed space is inner on its full group,
and the group part is semilinear with the given field automorphism. The dot operators use rational coefficients, and their
ordinary eigenvalues on $\rho$ are rational. Taking a Galois
lift of the power of $\Frob$, one sees that the lists of
eigenvalues on addable boxes for $X^+$ and $X^-$ agree, and
likewise those on removable boxes, since $\theta$ interchanges
the two operators.

It follows that the same residues may be used for the two characters.
Indeed their two ordinary functions \eqref{eq:bccpoles} coincide.
Use the argument with poles in Section~\ref{sec:bccolor} for the
quotient of the two products $\prod_j(X-q^{-c}z_j)$ with the
same large $c$. It is invariant under $X\mapsto qX$ and both
products are monic of degree $2c-1$, so it is $1$. Thus the
occupied positions coincide, including their residues, with
the simultaneous sign absorbed into the $z_j$. Perform each
reflection for $F^+$ together with that for $F^-$ at the same residue. The
residue change $q^{-s}$ is common. The preceding commutation
calculation shows that the first reflection preserves the occupied positions for the other character and the composite commutes up to isomorphism
with $\theta$. More explicitly each edge in the ordinary graph for one character
preserves the other two lists, hence so does the ordinary
vertex selected by its Weyl operator. Both ranks change by
the same amount, so the total rank stays even after each
pair. The reflections give the same bound on the final rank as above.
This also proves invariance of the composite of the paired reflections under
$\theta\pi$ at the two ends whenever $\pi b=\theta b$.

Now restrict to the special groups. In each term of a
reflection the number of inductions minus the number of
restrictions is constant, and all use the same character.
Thus the sign on the target is determined by the sign on
the source. Multiplication by the idempotent of
$k\langle-I\rangle$ for the chosen sign maps the group algebra
of the special group isomorphically onto the corresponding
summand for the full group. Restriction preserves the condition
on vertices. This constructs
a splendid complex $X$ from $b$ to a block $c$ of $J_m$ with
rank on the fixed space less than $ph$. In the paired case
\[
              \pi b=\theta b\quad\Longrightarrow\quad
                \pi c=\theta c,\qquad
                \pi X\simeq\theta X\theta ,
\]
where the two twists on $X$ are on its two actions. In
particular if $b=\theta b$ then $c=\theta c$. If $b\ne\theta b$
and such a $\pi$ exists, then $c\ne\theta c$ as well.
Indeed $\pi$ preserves the residues of every reflection. Thus
reflection equivalences on the categories of a given weight
apply to the two starting blocks and carry them to distinct
blocks. The central characters of $\langle-I\rangle$ agree
between the two paths at each end, so the distinction remains
on the special groups.

Theorem~\ref{th:bcdirect}(1) applies directly on $J_m$.
Although stated there for the simply connected group of
type $\mathsf{B}$, the proof of (1) also works on the special orthogonal
group. The centralisers of the abelian $p$-subgroups are the
Levi subgroups in the matrix group described in
\eqref{eq:bcdict}, with no lifting through the vector isogeny.
The same order and determinant
calculations give Lemmas~\ref{lem:bcdipos} and
\ref{lem:bcdismall}. The mixed theorem applies to the
connected algebraic special group and these Levi subgroups.
Lemma~\ref{lem:jatop} now proves the assertion for $J_n$.

\subsection{Descent through the spinor norm}

\begin{proof}[Proof of Theorem~\ref{th:bccolorb} in the spin case]
By Section~\ref{sec:cyclic} it suffices to assume that the defect group
is not cyclic. As in Corollary~\ref{cor:bcdisizes}, twist a
covering block of the general spin group so that the multiplier
is $1$ and descend along the scalar centre to a block $b$ of
$J_n$. In particular the kernel of the vector isogeny acts
trivially on the given block, and the resulting
block $a$ of $L_n$ is covered by $b$. The label of $b$ has
square $1$. Use the complex constructed above. The required automorphisms of $L_n$ extend to $J_n$ by conjugation and field automorphisms, with the same power of $\Frob$ on coefficients.
They take $b$ to $b$ or $\theta b$, since the blocks over
the orbit of $a$ form one orbit under the two characters.
Indeed the sum over any such character orbit is an idempotent
of $kL_n$ primitive among the $J_n$-invariant central idempotents
there.

If $b\ne\theta b$ then $a=b+\theta b$ and projection gives
$kL_n a\iso kJ_n b$ as in the proof of Lemma~\ref{lem:bcspinunip}. Indeed two conjugate blocks on $L_n$ with inertia group $L_n$ would have only one covering block on $J_n$.
If no such pair of automorphisms takes $b$ to $\theta b$, the
assertion follows by that same proof from the assertion on
$J_n$ just proved. Otherwise the construction used the paired reflections and
$c\ne\theta c$. Apply the two projection isomorphisms at the
ends of $X$. Equivalently restrict its two actions to
$L_m,L_n$. Since $\theta$ is trivial on both subgroups, twisting
both actions by $\theta$ has no effect on restriction. Thus the
complex is invariant under all the required automorphisms and
gives an equivalence with the block $c+\theta c$ of $L_m$.

If $b=\theta b$, apply Lemma~\ref{lem:alt-grade} to $X$.
The subalgebras fixed by $\theta$ are $kL_n b$ and $kL_m c$,
possibly sums of blocks. The equivalence pairs their blocks by the centre
isomorphism. Project onto $a$ and the corresponding block. For every pair of automorphisms stabilising $a$, the lemma gives a pair stabilising the other block with the same power of $\Frob$, since the
extra conjugation affects only the target. This argument
allows either one or two covered blocks.

In each case where the resulting block is on $L_m$, its defect is
that of $c$ up to conjugacy by the construction for subgroups of index $2$.
Inflate to the spin group. The orbits of nontrivial weights
and their multiplicities are unchanged and the rank on the
fixed space is less than $ph$. Thus Theorem~\ref{th:bcdirect}(1) applies, including
all required conjugations on $L_m$, which lift to
inner-diagonal automorphisms. Apply Lemma~\ref{lem:jatop} to
compose the equivalences, using inner automorphisms to preserve the selected defect group. Inflation
through the central kernel of order $2$ gives the assertion
on the spin group as well.
\end{proof}

\section{Odd orthogonal groups when the order of \texorpdfstring{$q$}{q} is odd}\label{sec:bcoddb}

\begin{thm}\label{th:bcoddb}
Let $p$ be an odd prime and $q$ an odd prime power such that
$h=\operatorname{ord}_p(q)>1$ is odd. Then
Theorem~\ref{th:bcisolated} holds in type $\mathsf{B}$ when the multiplier
is a square, with invariance under $\mathcal{A}(G,b,P)$ in each
case, including on the simple quotients. The conclusion holds also on
$\mathrm{SO}_{2n+1}(q)$ for semisimple $p'$-labels of square
$1$, with inner and field automorphisms acting together with powers of $\Frob$.
\end{thm}

The argument uses the ordinary argument of Section~\ref{sec:bcoddcolor}
and the commuting reflection functors of Section~\ref{sec:bccolorb}.
The vanishing in \eqref{eq:mixkill} is not needed. Keep
$J_r,L_r,\widetilde J_r,\theta$ of the latter section.
A superscript $0$ on a subgroup of $J_r$ will denote its
intersection with $L_r$.

\subsection{Choice of reflections}

Let $b$ be a block of $J_n$ with abelian defect group and label
of square $1$. It suffices to suppose that the defect group is not
cyclic by Section~\ref{sec:cyclic}, also on passage to the
spin group. By
Lemma~\ref{bcalt:root}(a)
for a maximal pair $(P,e)$ the perpendicular complement of the
fixed space is the direct sum of $j=j_1+j_\zeta$ pairs of dual
isotropic spaces of dimension $h$ with $j_\chi<p$. Here
\[
 P\iso C_{(q^h-1)_p}^{\,j},\qquad
 \Cent_{J_n}(P)=T^j\times J_m,\qquad
 T=\FF_{q^h}^\times,\qquad m=n-hj .
\]
For $\chi=1,\zeta$, there are $j_\chi$ factors $T$ on which
the block is given by $\chi\circ \mathrm{N}_{\FF_{q^h}/\FF_q}$.
On $J_m$ write $\rho$ for the character of defect $0$, with
label of square $1$. Take either covering block of the full
orthogonal group and use the resulting sign on the factor
acting on the fixed space.

For each character $\chi$ both rows for $\rho$ now give $h$-cores, by the
cancellation in \eqref{eq:bccdegree} with $q^h=1$ in $k$
as in Section~\ref{sec:bcoddcolor}. All the dot, commutation
and Brauer calculations in Section~\ref{sec:bccolorb} apply.
In particular the factor by which the dot changes on adjoining
the $j$ pairs of dual spaces is $q^{-hj}=1$ in $k$. Use the two
different translations in Section~\ref{sec:bcoddcolor} on the
two rows for each $\chi$. After shifting, there are at least
$j$ beads on every runner and the numbers on successive runners
increase by at least $j-1$. The difference of the vectors of
these numbers for the two rows has range greater than $4jh$.

If $\pi b=\theta b$ for some product $\pi$ of inner and field automorphisms and a power of $\Frob$, take the same translations for both characters, pairing each reflection with that for the other character at the same residue.
Indeed the equality of the lists of eigenvalues and hence of
the occupied positions in Section~\ref{sec:bccolorb} was proved in characteristic $0$ and holds here. The two rows for each $\chi$ have
different lengths and there is no operation requiring their
interchange. The descent argument of that section therefore applies to the composite of the reflections. In
particular for $b=\theta b$ the resulting block is fixed by
$\theta$. If $b\ne\theta b$ but $\pi b=\theta b$ occurs,
the resulting block differs from its twist as well. Suppress the
characters of $\langle-I\rangle$ and keep $n,m,b,\rho$ for the new ranks and labels.

\subsection{The induction bimodule on the special orthogonal group}

Write
\[
 K=J_n,\qquad A=\mathrm{GL}_h(q),\qquad D=A^j\times J_m.
\]
Let $f$ be the product of the blocks $f_\chi$ of $A$ in the
given order and the block of $\rho$, where $f_\chi$ is the
twist of the principal block by $\chi\circ\det$.
In particular $\br_P(f)=e$. Form the bimodule $Y$ by successive
Harish-Chandra inductions from $kDf$, projecting after each step onto
the block specified by the characters of the torus factors already present and by $\rho$,
as in Section~\ref{sec:bcoddcolor}. Then
\begin{equation}\label{eq:bcoddbbound}
        \dim_k\End_{kK}(Y)\le 2^j j_1!j_\zeta!\dim_k kDf .
\end{equation}
Consider the application of \eqref{eq:bcoddbound} to this tower.

\begin{enumerate}
\item At each step one may lift to the full group. Its parabolic
subgroup is the product of the parabolic subgroup of the
special group with $\langle-I\rangle$. Thus restriction of
the induced representation gives exactly the induction on
the special group. The central character of $f_\chi$ at
$-I_h$ is $\chi((-1)^h)$ on all its ordinary constituents.
The signs on the successive full groups are consequently
determined once the sign on the group of the fixed space
is chosen. At the Brauer pair the same sign is obtained by
evaluating the characters of the tori on $-1$ and multiplying
by the sign on the group of the fixed space. Dimensions and
scalar products in the estimate are unaffected by this lift.

\item For either $\chi$, with the other factor of the Jordan
decomposition fixed, the two graphs of partitions for the
varying symbol have the labelling by eigenvalues of the dot
in characteristic $0$ of Section~\ref{sec:bcoddcolor}, up
to simultaneous sign. Use
\cite[Theorem~4.4(1) and (4.21)--(4.22)]{ar231115229},
$u=q^{-1}$ in \eqref{eq:bccratio}, and the same ratio for the
horizontal and vertical second additions. Both symbols give
degrees of unipotent characters of symplectic groups. The
other symbol is unchanged by a hook for $\chi$. The value of
the central character at $-I$ was determined above.

\item For labels with nontrivial $p$-part use exactly
the same cuspidal characters of $\mathrm{GL}_h(q)$. In $K$
realise inverse transpose on such a factor by interchanging
the two isotropic spaces and correcting the determinant by
$-I$ on the odd fixed space. This acts trivially by conjugation
on the group of the fixed space.
The Mackey and degree arguments for $[\xi,\lambda]$ in
Section~\ref{sec:bcoddcolor} therefore apply. In fact the
general linear factors of a Harish-Chandra restriction of
$\lambda$ still have labels of square $1$, and restriction
by a single line leaves the chosen cuspidal characters
untouched since $h>1$. The same multiplicativity of the degree
divided by the part of the group order prime to the defining
characteristic gives, for each $\chi$, the same series $B$ on
$[\xi,\lambda]$ and on $\lambda$ up to a change of sign of the argument.

\item After projection onto the block the two Laurent series
reduce to those of $\rho$ by paths with the same initial and
final line, with $v$ pairs of dual spaces at step $v$.
Thus \eqref{eq:bccpoles} gives the same cyclic differences
of the numbers of beads on the runners. The range condition excludes an
interchange of the rows for a fixed $\chi$, and fixed row lengths exclude
additive constants. Hence a contributing hook uses just one row.
Restriction to the Hecke algebra of type $\mathsf{A}$ on the last $h$
steps gives the usual action on flags also for $F^-$. Indeed
its generators are obtained by twisting by $\theta$, which
restricts to $\zeta\circ\det$ on $\mathrm{GL}_h(q)$ as used to
define the characters labelled by hooks. In particular the factor
$\theta(s)$ for an unsigned interchange in
Section~\ref{sec:bccolorb} is included. The calculation with
skew characters and the moves on the runners using
\cite[Lemma~9.1.5]{ar12102225} in Section~\ref{sec:bcoddcolor}
therefore gives the same moves of a single bead. The final labels
determine the counts, by the two ordered pairs of rows and the
cuspidal support in the general linear group.
\end{enumerate}
The two multinomial sums in the proof of \eqref{eq:bcoddbound}
now give \eqref{eq:bcoddbbound}, since the positions for each
$\chi$ are fixed here too.

Let $W$ be generated by $D$ and the permutations and interchanges
of the pairs, correcting determinants as above. Then
\[
 \Norm_K(P)\le W,\qquad W/D\iso C_2\wr\mathfrak{S}_j,\qquad
 I=W_f,\qquad |I:D|=2^j j_1!j_\zeta! .
\]
Indeed the orbits of nontrivial weights and their inverses give
the pairs, and either choice of half preserves the respective
block of $A$. Also $W=D \Norm_W(P)$ by conjugacy of Sylow
subgroups in the factors $A$. Let $\widehat f$ be the
sum of the distinct $W$-conjugates of $f$. The argument under
\emph{The stabiliser of the block of the Levi subgroup} in
Section~\ref{sec:bcoddcolor} gives a splendid Morita equivalence
$Z$ between $kKb$ and $kW\widehat f$ by the Green correspondent of
$kKb$. Indeed $\Cent_K(P)\le D$, $I=D \Norm_I(P)$ and $|I:D|$
is prime to $p$. Thus the same proof gives the block $kIf$,
the matrix algebra $kW\widehat f$ and the indecomposable
restriction of $Zf$ to $K\times D$. To check that this
restriction occurs in $Y$, note that each average over a
unipotent radical again has Brauer image $1$. The new cyclic
factor of $P$ fixes no nonzero vector in the off-diagonal
coordinates to the old space, and the exterior square of the
new isotropic space has no trivial weight since no two weights
on that space are inverse. Hence the construction
at $\DD P$ gives the same summand $k\Cent_K(P)e$. With
\eqref{eq:bcoddbbound} the dimension comparison there applies,
since $\dim kIf=2^j j_1!j_\zeta!\dim kDf$. This proves the
equivalence, passing from $f$ to the full matrix algebra on
the right.

For $b$ use field automorphisms in the chosen coordinates,
composed with inner automorphisms and acting together with
powers of $\Frob$. Also allow twisting by $\theta$ when
the combined operation fixes $b$. After conjugating so that
the combined operation stabilises $P$ and $e$, the group automorphisms
preserve $W,D$ by the weight decomposition. On $D$ they act
by field and inner automorphisms, permutations and inverse transpose
on the factors $A$, and by a field automorphism up to conjugation
on $J_m$. To see this, take field automorphisms preserving the
hyperbolic decomposition and adjust inside the factors $A$ to
preserve $P$. Any further conjugating element belongs
to $\Norm_K(P)$. These actions, including the possible twist,
preserve $f$ since $\theta$ restricts to $\zeta\circ\det$ on
each factor $A$ and the two characters of $T$ distinguish
the two blocks. They preserve $\widehat f$ and $Z$ by
uniqueness of the Green correspondent, since twisting both
actions on $kKb$ by $\theta$ gives the regular bimodule
of $kK\theta(b)$. An inner automorphism on the $K$ side
has no effect on the isomorphism class, giving the compatibility needed for
Lemma~\ref{lem:jatop}.

On $D$ use identical normalised complexes for the blocks with
cyclic defect groups for $\chi=1$. For $\chi=\zeta$ twist both
actions on these complexes by $\zeta\circ\det$, restricted to
the normaliser on its side. Take the regular bimodule of the
block of $J_m$. This gives a normalised complex invariant also
when a permutation is combined with twisting by $\theta$,
provided the combined operation fixes $f$. Indeed the twist
interchanges the two choices on the factors $A$. Field
automorphisms, inverse transpose and powers of $\Frob$ preserve
the choices by Section~\ref{sec:cyclic}. Twisting both actions
on a regular bimodule gives the regular bimodule of the twisted
block. The same holds on applying the Brauer construction at
$\DD P$, by restriction of the character. In particular
there is invariance for $\Norm_I(P)$. Without the extra twist, the
assertion for $K$ follows from Lemma~\ref{lem:jaup} on $D\lhd I$
and Lemma~\ref{lem:jatop} applied to $Zf$. The latter lemma
applies also to the composite with the reflections. In what follows,
use the choices on $D$ also with the extra twist.

\subsection{The block of the inertia group after descent}

\begin{proof}[Proof of Theorem~\ref{th:bcoddb} in the spin case]
As in the last proof of Section~\ref{sec:bccolorb} take
the given block of $L_n$ and a covering block on $J_n$.
If no extension of an element of the stabiliser takes this covering block to its
twist, the projection of Lemma~\ref{lem:bcspinunip} and the
result just proved on $J_n$ suffice. Otherwise descend the
composite of the paired reflections by the same argument as in
Theorem~\ref{th:bccolorb}. When the block differs from its
twist by $\theta$, restrict using the two projection
isomorphisms. When $\theta$ fixes the block, use
Lemma~\ref{lem:alt-grade}. Thus the result is needed for a
block $a$ of $K^0$ covered by the resulting block $b$.

The character $\theta$ is nontrivial on $\Cent_K(P)\le D$ by
surjectivity of the field norm on any factor $T$. Hence
$W=D W^0$ and $K=K^0 \Cent_K(P)$. In particular each
$K$-conjugate of $P$ is a $K^0$-conjugate, so $P$ is a
defect group of $a$. For an extension to $K$ of an element of
the stabiliser on $K^0$, the element conjugating the image of
$(P,e)$ back to $(P,e)$ after any required
character twist may be taken in $K^0$. Indeed one may multiply
the conjugating element on the left by an element of $\Cent_K(P)$
of either spinor norm without changing $(P,e)$.
By Brauer correspondence and
compatibility with character twists, $\widehat f$ is fixed
by $\theta$ exactly when $b$ is. In that case $Z$ is invariant
under twisting both actions by $\theta$, by uniqueness of the Green correspondent.
Apply Lemma~\ref{lem:alt-grade} and take the summand corresponding to
$a$. Otherwise restrict $Z$ along the projection isomorphisms
for $b,\widehat f$ when the blocks differ from their twists.
In either case this gives a splendid equivalence of $a$ with a
block $c$ of $W^0$ covered by $\widehat f$. Each required action on $a$ induces one on
$c$ preserving this equivalence, since $\theta$ restricts trivially
to both $K^0$ and $W^0$.
The possible extra conjugation in Lemma~\ref{lem:alt-grade}
can be taken in $\Cent_K(P)\le D$, by the norm observation above.
Thus the resulting group automorphisms on $W^0$ extend to $W$
preserving $D$ and $P$ and acting on $D$ as just described.

Determine the block of the inertia group corresponding to $c$. One always
has $f\ne\theta f$, since the two blocks differ on every
factor $A$ and $j>0$. Thus
\[
 f_0=f+\theta f,\qquad kD^0 f_0\ \iso\ kDf,\qquad
 U=(W^0)_{f_0}
\]
give a block of $D^0$, its projection isomorphism and its
inertia group, as in Lemma~\ref{lem:bcspinunip}. The block
$c$ covers $f_0$. Indeed the sum of the $W^0$-conjugates of
$f_0$, without repetition, is $\widehat f$ when the latter
is fixed by $\theta$ and $\widehat f+\theta\widehat f$ otherwise.
This follows by $W=D W^0$ and by taking the character orbits.
Also
\[
                  |U:D^0|\ \mid\ 2|I:D| .
\]
The image in $W/D$ is the stabiliser of the unordered pair
$\{f,\theta f\}$, whose subgroup fixing both is $I/D$.
In particular $|U:D^0|$ is prime to $p$ even if $p\mid j!$.
The idempotent $f_0c$ is full in $kW^0 c$ since its distinct
conjugates sum to $c$. By the matrix units for the orbit of
$f_0$, the algebra $f_0 kW^0 c f_0$ is the corresponding block
$kU f_0c$ of $U$ covering $f_0$. The resulting equivalence
is splendid since its bimodule is a direct summand of the
restriction of the regular bimodule of $kW^0c$.

The actions on $c$ above may be composed with inner automorphisms
of $W^0$ to preserve $f_0$ and $P$. Indeed $W^0=D^0\Norm_{W^0}(P)$,
since for $dn\in W^0$ with $d\in D$, $n\in \Norm_W(P)$, one can
write $dn=(dx^{-1})(xn)$ with $x\in \Cent_K(P)$ of the same
spinor norm as $d$. Thus the normaliser in $W^0$ already
acts transitively on the orbit of $f_0$. Under
these actions, and under $\Norm_U(P)$, the action on
$D$ either preserves $f$ or takes it to $\theta f$. Follow it
in the latter case by twisting by $\theta$. The projection
isomorphism now intertwines the actions on $D^0$ with these
combined operations on $D$, since $\theta$ is trivial on $D^0$.
The bimodule giving this isomorphism is splendid by restriction
of the regular bimodule of $kDf$ on one side. The choices
on $D$ made above and Lemma~\ref{lem:jatop} give a normalised
complex on $D^0$ invariant for all these operations. Apply
Lemma~\ref{lem:jaup} to $D^0\lhd U$ and the block $f_0c$.
Lemma~\ref{lem:jatop} applies successively to the equivalence
given by $f_0c$, the Green correspondent after descent and the
reflections after descent.
This proves the assertion for the simple quotient, and inflation
through the central kernel of order $2$ proves it for the spin
group.
\end{proof}

\section{Induction with a cuspidal character of \texorpdfstring{$\mathrm{GL}_2(q)$}{GL2(q)} for nonsquare multipliers}\label{sec:bcns}

\begin{thm}\label{th:bcns}
Let $p$ be an odd prime and $q$ an odd prime power with
$d=\operatorname{ord}_p(q)>2$. Then Theorem~\ref{th:bcisolated}
holds in type $\mathsf{B}$ when the multiplier is not a square, with
invariance under $\mathcal{A}(G,b,P)$.
\end{thm}

Use Theorem~\ref{th:bcdirect}(1) only for even
$h=\operatorname{ord}_p(q^2)$. Let $Q=q^2$, $L=(q^{2h}-1)_p$,
and in this section write
$J_r=\mathrm{GSpin}_{2r+1}(q)$, $G_r=\mathrm{Spin}_{2r+1}(q)$,
with Clifford norm $\nu$ on $J_r$. Take $J_0=\FF_q^\times$
with norm the square. Use $J_r$ at even $r$. Take a covering
block with the rational label $\widetilde s$ of square
$\xi I$ and multiplier $\xi$, as in Corollary~\ref{cor:bcdisizes}.
Use the corresponding central character $\chi$ on the scalar torus.
In the duality of the split tori $\chi$ corresponds to $\xi$.
The two eigenvalues $\lambda,-\lambda$ with $\lambda^2=\xi$
are interchanged by the $q$-power map. The corresponding
eigenspaces are mutually orthogonal and nondegenerate, hence
have even dimension. Their dimensions are equal. Use one
induction, adjoining a totally isotropic plane with the
cuspidal character $\tau$ of $\mathrm{GL}_2(q)$ for this pair.
Its degree is $q-1$, and
\[
               \tau^\vee\otimes(\chi\circ\det)\iso\tau .
\]
Indeed inversion followed by multiplication by $\xi$ preserves
the pair. Write $\omega$ for the central character of $\tau$.

\subsection{Endomorphisms of induction}

Work integrally. Use the canonical copy of $\mathrm{GL}(V)$ over the hyperbolic space
$V\oplus V^*$, with norm the determinant. For example in the
Clifford algebra of this hyperbolic space, represented on
$\bigwedge V$, take $\bigwedge g$ for $g\in\mathrm{GL}(V)$.
This gives compatible embeddings on direct sums. The norm formula
follows on diagonal matrices from one hyperbolic pair and on the
elementary matrices from unipotence. These even Clifford elements
commute with those of the orthogonal complement. Take now
$\dim V=2$. A lift $x$ interchanging $V$ and $V^*$ and acting
trivially off the hyperbolic space $V\oplus V^*$ is the product
of the two orthogonal vectors $v_i-v_i^*$ in dual bases.
In the convention with
quadratic value $-1$ on each of these, $x^2=-1$. Conjugation
by $x$ sends $g$ in $\mathrm{GL}(V)$ to the lift of
$g^{-\mathrm{t}}$ times the scalar $\det g$. This follows on
the exterior algebra by interchanging exterior multiplication
and contraction and evaluating on $1\in\bigwedge^0 V$, or on
diagonal matrices and the elementary root groups. In particular
on the summand for $\chi$ the induced automorphism of the
group algebra of $\mathrm{GL}(V)$ is
$g\mapsto\chi(\det g)g^{-\mathrm{t}}$.

Use a splitting valuation ring as in Section~\ref{sec:bccolor}.
Since $p\nmid|\mathrm{GL}_2(q)|$, the summand of the group algebra for $\tau$ is a split
matrix algebra. Its automorphism just described is inner. After adjoining the square root of a unit, one can realise this automorphism by conjugation by an involution.
Indeed the intertwiners of the two integral lattices can be
chosen invertible over the valuation ring by the matrix algebra
description, and the square is scalar. Choose a primitive
idempotent $a$ projecting onto one vector of a basis
diagonalising this involution. On adjoining the isotropic
plane to rank $r$, let $a_r=a e_{U_r}$, where $U_r$ is the
unipotent radical of the stabiliser of the plane. Throughout
take the summand for the central character $\chi$.
Thus $x$ commutes with $a$ on this summand. Write
$F,E$ for induction and restriction with this idempotent. They
are biadjoint, using insertion and multiplication in one direction
and projection to the summand for equal planes and the dual basis in
the other. In fact the projection onto the summand for equal planes is parabolic projection followed by the isomorphism
$a\,\mathcal{O}\mathrm{GL}_2(q)a=\mathcal{O} a$. Its composite with the
coefficient at $1$ on the group at the preceding rank is a
unit multiple of the coefficient at $1$ on the corner. Indeed
the coefficients at $1$ of $a$ and $e_{U_r}$ are
$\tau(1)/|\mathrm{GL}_2(q)|$ and $1/|U_r|$, respectively.
This gives a perfect pairing and the
same two mates for a dot. All the formulas commute with reduction.

Use $s$ for the unsigned interchange of the two planes in
the canonical $\mathrm{GL}_4$. For $\gamma^2=q/\chi(x^2)$ take
\[
 X_{r+2}=\gamma q^{2r}a_r x a_r,\qquad
 T=q^3\omega(-1)a_r s a_r .
\]
In $T$ the previous idempotent $a_{r-2}$ can be included on both
sides of $s$. Indeed conjugation by $s$ takes the previous
idempotent in the general linear group algebra to the new one
and the previous unipotent radical into the new radical. To
describe the maps on flags use cosets with coefficients in the
module of rank $q-1$ affording $\tau$ on each added plane. The
crossing sums over all $q^4$
complements of the first plane in the singular space of dimension $4$,
using projection in reverse order on the two coefficient spaces. Its coefficient is $\omega(-1)/q$. The dot sums over
opposite planes with coefficient $\gamma q^{2r}/q^{4r+3}$.
Here the radical acts regularly on the opposite planes.
The exponent is $2(2r+1)+1$, the last coordinate being an
alternating form on a plane. The dot uses the chosen intertwiner
on dual bases, with its eigenvalue on $a$ divided out. On the original space one uses the common perpendicular. These descriptions
follow by expanding the two averages, using the linear groups on the bases. Work with lifts to $J_{r+2}$, taking cosets modulo the radical and tensoring with $\tau$ over the linear factor.

Consider the Hecke parameter. For the sum over complements, before multiplication by $\omega(-1)/q$,
the coefficient at the original plane after two moves is $q^4$. Only the
equal and complementary positions can contribute. The
position with intersection a line gives zero by cuspidality,
since the unipotent radical of the stabiliser of a line in
$\mathrm{GL}_2(q)$ acts on one copy of $\tau$ and trivially
on the graded spaces of the other flag. For a given complementary
plane take it as the second summand of the original direct sum. The intermediate
complements are the graphs of invertible matrices $B$ between
the summands. Projection along the original, intermediate and
final summands gives the two coefficient maps $B,-B^{-1}$
up to exchanging the notation for the summands. Thus
orthogonality of matrix coefficients gives the coefficient
of the unscaled crossing as
\[
     \omega(-1)\frac{|\mathrm{GL}_2(q)|}{q-1}
                      =\omega(-1)q(Q-1).
\]
More precisely, on the two copies of the space of $\tau$ the
sum of $\tau(B)\otimes\tau(-B^{-1})$ over invertible $B$ is
this scalar times the interchange of the tensor factors.
Consequently $(T+1)(T-Q)=0$. The braid follows from the unique
gallery for each reduced word to an opposite flag with three successive
quotients of dimension $2$, with the same maps on the graded spaces.
Equivalently one uses triangular block matrices with identity
diagonal and the permutation of the three blocks in the linear
group.

As in the line calculation, on an initial flag $V\subset W$
the move crossing, taking the inner dot and crossing again
has an opposite output $V'$ to $V$. The intermediate plane is
forced to be $W\cap(V')^\perp$, and the final space of dimension $4$ is
its sum with $V'$. Conversely for every opposite $V'$ these
three moves exist uniquely. In bases adapted to this
intermediate plane the two swaps are unsigned and the dot
uses the same dual bases as the outer dot. The lift agrees
as well, since conjugation by $s$ takes the ordered product
of the two reflection vectors on one summand to the same
ordered product on the other. One may check in these coordinates
by transitivity, using the common perpendicular of $V+V'$.
The ratio of the inner and outer dot coefficients is $q^4$,
and the two crossing coefficients multiply to $q^{-2}$. Thus
\[
                    T X_r T=Q X_{r+2}.
\]
Dots at different steps commute since each centralises the preceding group algebra. Twice taking opposite
planes has diagonal entry
$\gamma^2 q^{4r}\chi(x^2)/q^{4r+3}=Q^{-1}$.

Finally $EF=1\oplus1\oplus FE$ with embeddings by $a_r$,
$X_{r+2}$ and $a a_{r-2}\otimes a_{r-2}b\mapsto aTb$
(here $a,b$ in the last formula denote old group algebra
elements). Indeed in parabolic Mackey decomposition the plane
is filtered by its intersection with the other plane and with
the other's perpendicular. If it splits into smaller graded
pieces, Harish-Chandra restriction of $\tau$ to the
corresponding proper Levi subgroup is zero. This holds
integrally by the averaging idempotents. The three surviving positions are
equal, opposite, and disjoint perpendicular. In the first two
the space of intertwining maps for $\tau$ has rank $1$. In
the third the two general linear factors occur separately on the two
old spaces with the common further quotient. This is $FE$,
and the exchange map gives its Mackey inclusion up to a unit.
Indeed in the double coset of $s$ the two idempotents
from the general linear groups are interchanged, and the
averages over the unipotent radicals give the orbit sum
divided by the orbit length, a power of $q$. Thus the map
acts by the identity on the two copies of the module afforded
by the chosen primitive idempotent, up to a unit. This description includes
the bottom rank with the third position absent.

\subsection{Ordinary characters and reflections}

The arguments for generation and for the Laurent series with central coefficients under
\emph{Harish-Chandra induction and restriction} and
\emph{A Laurent series with central coefficients} in
Section~\ref{gr:11.11} now apply with parameter $Q$.
Indeed the embeddings of the three Mackey summands are the
same ones, and $T X_{r+2}=X_r T+(Q-1)a_{r-2}X_{r+2}$
gives the third column of the resolvent calculation. The
dot is self-adjoint over $\mathbb{C}$. Choose a Hermitian form
invariant under the finite linear group and the involution
intertwining its representations. Take $a$ to be the orthogonal
projection onto an eigenline of that involution. Then
$x^{-1}=x(x^2)^{-1}$ and
$\overline{\gamma}=\chi(x^2)\gamma$ give the assertion.
Changing the line within the same eigenspace gives an
isomorphic induction functor, and using the other eigenspace
negates the dot. Thus the two first roots have opposite signs,
product $-Q^{-1}$ and are units at $p$.
The ordinary graph from any starting character killed by $E$
is a product of two copies of the graph of partitions, with
parameter $Q$ in the formula for the content. In
\eqref{eq:bccratio} take $u=Q^{-1}$ and replace the denominator
on the left by
\[
          |J_{r+2}:\mathcal{P}_r|\,(q-1)\,\lambda_0(1)
\]
for the stabiliser $\mathcal{P}_r$ of the plane and the
character $\lambda_0$ of $J_r$. Indeed the diagonal entry
gives the scalar on the distinguished copy of
$\tau\boxtimes\lambda_0$ by Schur's lemma. The trace on
all planes introduces the indicated
degree $q-1$.

For the series labelled by the two eigenvalues $\lambda,-\lambda$
the claim is that the charges over $Q$ are $(t,-1-t)$, up to
interchanging the two directions and changing both signs of
the eigenvalues of the dot. Use the ordinary degree formula
for Jordan decomposition in
\cite[Theorem~11.5.1 and Proposition~11.5.6]{DM20}. At rank
$r=2a$ both eigenvalues $\lambda,-\lambda$ have multiplicity
$2a$ and the multiplier is $\xi$. There is one rational class
by connectedness of the dual centraliser.
The ordinary list of degrees divided by $|J_{2a}|_{\ell'}$,
where $\ell$ is the defining characteristic, is the list of
unipotent degrees of $\mathrm{Sp}_{2a}(Q)$ divided by
\[
                     (q-1)|\mathrm{Sp}_{2a}(Q)|_{\ell'} .
\]
For $a>0$ the two symplectic spaces are interchanged by
Frobenius. The kernel of the multiplier on the centraliser
is connected with group of rational points
$\mathrm{Sp}_{2a}(Q)$, so the multiplier maps onto
$\FF_q^\times$ by Lang's theorem. Use the central isogeny
from the product of the scalar torus and this kernel, as in
the proof of Lemma~\ref{bcalt:root}, and
\cite[Proposition~15.9]{CE04}. At $a=0$ use the scalar
torus alone. The argument with the projection of the regular
character in the proof of Lemma~\ref{bcs:cuspidal} applies
to each geometric series. Thus induction with $\tau$ stays
in the indicated series, and any edge ending there starts
in it. Indeed the two dual linear factors in the Levi subgroup
account for two copies of each eigenvalue.

Compare with the ordinary unipotent tower in type $\mathsf{B}$ over $Q$
obtained by adjoining one isotropic line at a time, using
equality of the degrees given by the symbols. After division by
the parts of the group orders prime to $\ell$ the successive
ratios are the residues in \eqref{eq:bccratio} divided by
$Q-1$ in both towers, since
$\tau(1)/|\mathrm{GL}_2(q)|_{\ell'}=1/(Q-1)$.
At each rank subtract from this multiset of ratios of degrees
to orders prime to $\ell$ the contributions of all series
whose first two roots have already been determined.
The number of new initial vertices is the same as in the
unipotent tower by induction on rank and the description of
the branching graph.
It is $1$ at $a=t(t+1)$ and $0$ elsewhere. These starting ranks
are never consecutive. Thus at a starting rank the remaining
degree belongs to its one initial vertex, and at the next
rank the two remaining degrees give its first two successors.
Their ratio and the product of the roots determine the roots
up to the stated choices, as in Section~\ref{sec:bccolor}.
The residue formula then determines all later degrees of
this series. This proves the induction and gives
\eqref{eq:bccpoles} and \eqref{eq:bccdegree} with $Q$ in place
of $q$. The scalar torus contributes no $p$-part since
$p\nmid q-1$.

Use the reflections at individual residues of Section~\ref{sec:bccolor}.
All the operator identities needed for the categorification
hold on the entire summand for $\chi$. In particular integrability
on ordinary characters follows by the disjoint neighbouring
pairs for one residue, and the Laurent series with central coefficients makes
the weight constant on each block after decomposition.
The bimodules are direct summands of permutation bimodules
with twisted diagonal vertices, since the unipotent radical
and the factor $\mathrm{GL}_2(q)$ have order prime to $p$.
Thus the arguments there for lifting the idempotents, taking
divided powers and obtaining homotopies of bimodules give
splendid Rickard equivalences.

Let $(P,e)$ be a maximal pair of the covering block. Assume
positive defect. Take $b_*=1$ for $h$ even and $b_*=2$ for $h$
odd. By Lemma~\ref{bcalt:root}(c)
the perpendicular complement $V_1$ of the fixed space has
dimension $2s$, where $s=hb_*w$, $P=C_L^w$ and $w<p$.
Write $m=n-s$. In $\Cent_{J_n}(P)$ one may treat the factors on
$V_1$ and $J_m$ separately with the same central character
$\chi$. Indeed take the inverse images of the factors of the
centraliser in the special orthogonal group in the even Clifford
groups of the corresponding nondegenerate subspaces. They commute
and multiplication gives the full centraliser, since projection
is surjective on rational points by Lang's theorem for the
scalar torus. The kernel consists of scalar tuples of product
$1$. Thus the summand for $\chi$ is the tensor product of the
corresponding summands. The block $e$ has central defect and on
$J_m$ gives one character $\rho$ of defect $0$ in the indicated
series by the Brauer map on series. Use the same blocks on
$V_1$ throughout.
At $m=0$ take $\rho=\chi$.

The calculations with graphs and with paths beginning and
ending at the same subspace in Section~\ref{sec:bccolor}
work with planes. Every $P$-stable plane is fixed pointwise
by $P$ since $p\nmid|\mathrm{GL}_2(q)|$. Keep $V_1$ unchanged
and embed $P$ in the group at the preceding rank, acting
trivially on the new hyperbolic space of dimension $4$.
First regard the induction bimodule as a summand of $kJ_{r+2}$
on $J_{r+2}\times J_r$, before projection onto the old block.
At the graph of the inclusion the group basis gives
$k\Cent_{J_{r+2}}(P)$. The idempotents and $x$ are $P$-invariant,
so the maps induced by right multiplication are given by right
multiplication by their images under the Brauer map. In particular
\[
 \operatorname{Br}_P(e_{U_r})=e_{\Cent_{U_r}(P)},\qquad
 \operatorname{Br}_P(a)=a,\qquad
 \operatorname{Br}_P(x)=x.
\]
The first equality uses $|U_r|\equiv |\Cent_{U_r}(P)|\pmod p$.
The group $\Cent_{U_r}(P)$ is the unipotent radical for the
fixed space, since the coordinates are a map from the old
space to the plane and an alternating form on the plane.
The projection argument works also for the idempotent of
$kZ$ associated with $\chi$, where $Z=\FF_q^\times$ and
$e_\chi=|Z|^{-1}\sum_z\chi(z)^{-1}z$. Multiplication gives an
isomorphism from the tensor product of the summands for $\chi$
to the summand for $\chi$ in the central product. The scalar
tuples of product $1$ act trivially and the idempotents in the
individual factors all map to $e_\chi$. Thus their product
introduces no factor of $|Z|$.

For the resolvent, projection onto the summand for equal
planes on $a_r kJ_{r+2}a_r$ is projection onto the parabolic
subgroup in the group basis, followed by projection onto the
Levi subgroup and $a\,k\mathrm{GL}_2(q)a\simeq k a$. The
first projection commutes with restriction to the centraliser
since the parabolic subgroup is $P$-stable. For the second,
the nonfixed terms of a $P$-invariant sum over a fixed Levi
element occur in orbits of size divisible by $p$, so they
contribute zero. Taking fixed points recovers the
calculation on the fixed space with no change on $V_1$.
The image of the dot under the Brauer map is $q^{2s}$ times
the smaller dot. The calculation with paths gives the factor $q^{-2s}$.
Both factors are $1$ in $k$ since $h\mid s$. This proves
compatibility for each power and hence for the diagonal entry
of the formal resolvent and the projections onto the primary
summands. On centres follow the Brauer map by projection onto
$e$ as in Section~\ref{sec:bccolor}.
There is only one intermediate embedding up to conjugacy whenever
the graph contributes. Indeed its action on $V_1$
must be isometric to the original one, since removing a pointwise
fixed hyperbolic space of dimension $4$ does not change this representation.
The fixed complement has the resulting dimension and discriminant.
An isometry on this summand therefore extends to an isometry
of the whole space, which can be made special by a reflection
on the odd fixed complement. Lift this special isometry through the
scalar kernel by Lang's theorem. The lift conjugates the given
$p$-subgroups as required since the kernel has order prime to $p$.
Applying the Brauer tensor formula
to the divided powers on rationalised split Grothendieck
groups as in Section~\ref{sec:bccolor} shows that each
reflection for the whole group preserves the blocks on $V_1$
and reflects $\rho$ to the corresponding character of defect
$0$. The resulting pair is maximal since the defect groups
have the same order.

Allow inner and field automorphisms on $J_n$, powers of $\Frob$
and twists by linear characters through $\nu$, provided their
product stabilises the block. This product fixes $\chi$.
Indeed the scalar group has order prime to $p$. A twist
through $\nu$ with parameter $z$ multiplies the parameter
on the scalar group by $z^2$ and those on the plane by $z$,
since $\nu$ is the square on scalars and the determinant
on the general linear factor. Thus the combined operation
preserves the pair of square roots $\lambda,-\lambda$, and
hence the cuspidal character of the plane. It preserves the
crossing and may change the normalised dot only by a sign.
Indeed compare the two maps on opposite planes using an
intertwiner on the spaces affording $\tau$. By irreducibility
they are scalar multiples and their squares have equal
diagonal entries.
The scalar is independent of rank by the formulas for $x$
and $\gamma$. The adjunctions are preserved under the same isomorphisms. After conjugating to fix the maximal pair, the product fixes $\rho$ on the fixed factor, since its
ordinary lift is unique. The ordinary calculation uses a Galois lift of the coefficient power. Here $\gamma$ is unramified at $p$ since $\gamma^2=\pm q$ and $p\nmid 2q$. The conjugation on the factor is inner, using surjectivity onto the special group
and the fact that odd-dimensional orthogonal conjugation is
special orthogonal conjugation. Thus a negative sign would
negate the lists of eigenvalues on the addable and removable
boxes of $\rho$, which are rational. The argument with poles
in Section~\ref{sec:bccolor} would force equal row lengths,
impossible for charges $(t,-1-t)$. All these actions therefore
preserve the sequence of reflections. In particular this holds
for tensoring with the quadratic character $\theta=\zeta\circ\nu$.

Here is a direct check that this twist fixes the covering
block. Let $\zeta$ be quadratic on $\FF_q^\times$.
Here $\omega=\chi\zeta$ since $\lambda^{q+1}=-\xi$.
An involution $A$ implementing the twist by $\zeta\circ\det$
on $\tau$ commutes with the operator realising the exchange.
In fact for $j=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
the latter is proportional to $\tau(j)A$, by
$g^{-\mathrm{t}}=jgj^{-1}/\det g$ and $\det j=1$.
Take the primitive idempotent in a simultaneous eigenbasis,
possible over the valuation ring since $p$ is odd. Then
$\nu(x)=1$ gives invariance of the dot at every rank.
Multiplication by $-1$ preserves the ordinary series in question since it
preserves the geometric class and the dual centraliser is
connected. At each starting rank $a=t(t+1)$ the unique initial
vertex is fixed, as the
twist commutes with restriction. At subsequent vertices the
eigenvalues of the dot on the successors in characteristic $0$ are distinct. Induction along
paths fixes every character of the series, in particular
the character on the fixed space, including the scalar
character at rank $0$.

For each factor on $V_1$ the single orbit of multiplicity
$1$ in the proof of Lemma~\ref{bcalt:root} gives a torus
as dual centraliser, hence just one character for
the specified label with central character $\chi$. Multiplication by $-1$ preserves
that orbit for odd $h$. For even $h$ applying the $q$-power
map once to the weights on each summand takes the new label
back to the original one, since $\lambda^q=-\lambda$ and
$\xi/\lambda=\lambda$. The corresponding permutations lift
as in the same lemma, correcting the determinant on the odd fixed space
and using Lang on the scalar torus. On the fixed factor the
correction acts by inner conjugation. Thus the Brauer pair is fixed up to conjugacy, which suffices.

If $h$ is even the cocore calculation of Section~\ref{sec:bccolor}
over $Q$ takes the symbol to initial rows with $2t+1\le h/2$.
This includes $h=2$, when the two reflections on the two
runners are the ordinary interchange and the interchange with
shifts $2,-2$. No commutation of these two reflections is needed.
The resulting rank on the fixed space in the original group is
$2t(t+1)<ph$. If $h$ is odd the two residue cycles are
disjoint. Use the translations of Section~\ref{sec:bcoddcolor}
over $Q$ with the $w$ summands of $V_1$. After a large common
shift one can arrange that the numbers of beads on successive
runners in each row are at least $w$ and increase by at least
$w-1$, and that the difference of the two vectors of these
numbers has range greater than $4wh$. The rows have different lengths so no pairing
of the translations is required.

\subsection{The induction bimodule for odd \texorpdfstring{$h$}{h}}

Suppose $h$ is odd, so $h>1$, and use $n,m,b,\rho$ for the
ranks, block and character obtained after the reflections,
with $n=m+2hw$. In each of the $w$ summands of $V_1$ take a
pair of dual isotropic spaces of dimension $2h$ stable under
$P$. For $d=h$ take the spaces corresponding to the two
orbits of weights, each of multiplicity $2$.
For $d=2h$ use two isotropic lines in the Hermitian plane
over $\FF_{q^{2h}}$ for the centraliser, paired by its form.
Indeed the finite Hermitian plane is split, and the two lines
are totally singular for the trace form. Each is irreducible
for the corresponding cyclic factor of $P$. Let
\[
 K=J_n,\quad A=\mathrm{GL}_{2h}(q),\quad
 D=A^w\times J_m,\quad M=\Cent_K(P),\quad M_0=\Cent_D(P).
\]
Use the canonical embeddings of the general linear groups.
Then $D$ is a Levi subgroup of the parabolic subgroup stabilising
the flag given by the ordered isotropic spaces. The lifts of
odd order of the independent scalars lie in $D$.

For $d=h$, $M=M_0$ with factors $\mathrm{GL}_2(q^h)$ on
$V_1$. For $d=2h$ the corresponding factors of $M$ modulo
the scalar kernel are $\mathrm{GU}_2(q^h)$, and those of $M_0$
are $\FF_{q^{2h}}^\times$. Then $M_0$ is a Levi subgroup of
$M$ for the chosen isotropic lines. Let $e_0$ denote the
following block of $M_0$.
Use $\rho$ on $J_m$. In the first case take $e_0=e$, with
the cuspidal character labelled by $\{\lambda,-\lambda\}$
on each factor $\mathrm{GL}_2(q^h)$. In the second take
$\lambda$ on each torus $\FF_{q^{2h}}^\times$ in the dual
coordinates of the chosen isotropic spaces. These
are the labels in the proof of
Lemma~\ref{bcalt:root}(c).
In the second case the two possible labels are exchanged by
the nontrivial relative Weyl group element in $M$, which acts by
$\lambda\mapsto\xi/\lambda^{q^h}=-\lambda$. Both give the same
pair on the centraliser of $P$ in $K$.

Write $V$ for the unipotent radical of this parabolic subgroup
of $M$, trivial in the first case. Then
\[
 R=kMe,\qquad R_0=kM_0e_0,\qquad S=e\,kM e_V e_0
\]
are two matrix algebras over $kP$ and a bimodule inducing a Morita equivalence for which the two central actions of $kP$ agree. To see this, split
$P$ off $M$ by taking the determinants on the summands of
$V_1$ as in \eqref{eq:bcdict}, projecting to the $p$-parts and
inverting the square on them. This retraction restricts to $M_0$ and
kills $V$. The remaining blocks are of defect $0$. In the
unitary case, modulo $P$, the ordinary induction on each
factor of rank $1$ is irreducible by Mackey, since the opposite
label is distinct. It has the label of $e$ and degree
$q^h+1$ on that factor. It has defect $0$ modulo the scalar
$p$-part, and is the only character with that ordinary label
by the torus centraliser in the dual. These statements apply
with the common scalar character as above, since the central
torus belongs to the Levi subgroup. Lifting the induction
with the average over the unipotent radical and reducing gives
the simple bimodule between the two matrix algebras. Tensoring
back with $kP$ proves the claim.

For equivariance, observe that changing any of the chosen
lines to the paired line in the unitary factors, keeping the
same $M_0$ and $e_0$, gives an isomorphic $S$ by multiplying on
the right by the average over the new unipotent radical. Indeed the two
successive projections back and forth give the scalar
$1/q^h$ for one factor. The coefficient of the initial flag is this scalar
by expansion of the two averages. The other summand in the
Mackey formula vanishes since the two characters of the torus
are distinct even on the $p'$-part. This also proves the assertion
before projection onto $e$ on the left. The maps commute with the
simultaneous conjugation action of $\Norm_D(P,e_0)$, which
normalises both radicals. The latter assertion follows also
from the two preserved halves of each hyperbolic summand.

On each $A$ take the unique block $f_A$ whose image under the Brauer map at
the corresponding cyclic factor of $P$ contains the block of
the centraliser specified by $e_0$. By the Brauer map on series
the semisimple $p'$-label has one orbit $\{\lambda,-\lambda\}$
with multiplicity $h$. By \cite[Theorems~(5D) and~(7A)]{FS82}
the only block of positive defect for this label is the block
of weight $1$ for $\operatorname{ord}_p(q^2)=h$. Indeed only
the empty $h$-core gives positive weight. The defect group
centralises the label and $|\mathrm{GL}_h(Q)|_p=L$. The cyclic
factor already has order $L$, so the indicated Brauer pair
is maximal. The ordinary characters in this block whose
semisimple labels have nontrivial $p$-part are cuspidal.
In fact the product of $\lambda$ with a nontrivial $p$-element
of $\FF_{q^{2h}}^\times$ has orbit length
$\operatorname{lcm}(2,d)=2h$. Conversely a nontrivial $p$-element
of the dual centraliser $\mathrm{GL}_h(Q)$ acts irreducibly,
by the order of $Q$. These characters come in distinct
pairs under inverse transpose with the twist $\chi\circ\det$.
Indeed a power of $q$ sending one to the other would be even on
account of $\lambda$ and invert the nontrivial $p$-part, which
is impossible since $\langle Q\rangle$ there has odd order.

In the series with semisimple label of order prime to $p$ the
characters in $f_A$ correspond to the $h$ hooks under the
labelling by partitions for the Hecke algebra on the induction of $h$ copies
of $\tau$. To see this, ordinary
Mackey leaves only permutations of whole planes by
cuspidality, each with one intertwiner. The crossings above
give the type $\mathsf{A}$ Hecke algebra with parameter $Q$, since
reduced products on flags have the indicated distinct double
cosets. This accounts for the full series by the partition
count from ordinary Jordan decomposition. The normalised
ordinary trace on this endomorphism algebra is the coefficient
of the identity in the Hecke basis, since all other basis
operators have zero diagonal. This is the same trace as for
the complete flag representation of $\mathrm{GL}_h(Q)$.
Evaluating on a primitive idempotent in each simple component
of the ordinary Hecke algebra therefore gives the same
proportions of degrees. Dividing degrees by the respective
parts of the group orders prime to the defining characteristic
gives equality, since
$\tau(1)/|\mathrm{GL}_2(q)|_{\ell'}=1/(Q-1)$. By the degree
formula \cite[(1.15)]{FS82} for $\mathrm{GL}_h(Q)$ the
characters of positive defect are precisely those indexed by
hooks. Indeed a diagram of size $h$ has a hook of length
divisible by $h$ exactly when the diagram is a hook.
This proves the assertion independently of choices in Jordan
decomposition.

Take $f$ on $D$ to be the product of these $w$ identical
blocks with the block of $\rho$, and write $B=kDf$. Form the
$(kKb,B)$-bimodule $Y$ by successive Harish-Chandra inductions
from the factors $A$, using the averages over the unipotent radicals.
At step $i$ project on $J_{m+2hi}$ onto the block whose Brauer
image at the first $i$ scalar factors contains the corresponding
parts of $e$ and the block of $\rho$. This specifies a unique
block by orthogonality and the last is $b$. As in
Section~\ref{sec:bcoddcolor}, these block projections and averages commute. Since $Y$ lifts to a projective left module, its endomorphism algebra has dimension the squared norm of the ordinary character obtained with the same projections. The claim is
\begin{equation}\label{eq:bcnsbound}
             \dim_k\End_{kK}Y\ \le\ 2^w w!\dim_k B .
\end{equation}

Use the count of Section~\ref{sec:bcoddcolor} for the single
cuspidal character $\tau$, with parameter $Q$. Choose one
character of each pair of cuspidal characters above. The two
choices give the same ordinary induction by independence of
the parabolic subgroup and conjugation by a lift of the
interchange of the two halves, which contributes
$\chi\circ\det$. Combine the chosen cuspidal characters by
ordinary Harish-Chandra induction in the general linear group.
For an irreducible constituent $\beta$ and a character $\alpha$
in the series with eigenvalues $\lambda,-\lambda$, ordinary
Harish-Chandra induction of $\beta\boxtimes\alpha$ to the
general spin group gives an irreducible character $[\beta,\alpha]$,
distinct for distinct pairs $(\beta,\alpha)$. In the Mackey
calculation on the summand for $\chi$, taking a subquotient
of the linear space to its dual replaces a character by its
contragredient tensored with $\chi\circ\det$. Such terms
vanish by the choice of representatives. None of these
cuspidal characters can occur on restriction of $\alpha$,
since their semisimple labels have nontrivial $p$-part.
By transitivity, adjoining a hook thus acts on $\alpha$ and
adjoining a cuspidal character acts on $\beta$. Likewise fixing
$\beta$ gives the same branching graph on adjoining a plane
with $\tau$. There are no extra edges on restriction since
$2h>2$. Dividing each degree by the part of its group order
prime to $\ell$ gives the common factor
$\beta(1)/|\mathrm{GL}_{2hj}(q)|_{\ell'}$ for $j$ chosen
cuspidal characters. Thus the two initial proportions and the
coefficient at the initial plane are unchanged. As in
Section~\ref{sec:bcoddcolor} the series $B_{[\beta,\alpha]}$
and $B_\alpha$ agree up to a change of sign of the argument.
The two first additions determine the order of the rows, and
the horizontal and vertical second additions are distinguished
by their degree ratio there with $Q$ in place of $q$.

At each projection the calculation at the initial plane gives
the reduced Laurent series of $\rho$ since the first $i$
summands of $V_1$ have dimension $4hi$ in all. Apply the
argument under \emph{Projection
onto the blocks} in Section~\ref{sec:bcoddcolor} over $Q$.
At most $wh$ boxes are added, so the range condition excludes
an interchange and the counts agree. A hook therefore adds
all $h$ boxes to one row. The type $\mathsf{A}$ generators on the last $h$ steps are
the same crossings used to label $f_A$. Thus the calculation
of restriction to the Hecke subalgebra and of skew characters
in Section~\ref{sec:bcebound}, using
\cite[Lemma~9.1.5]{ar12102225}, applies unchanged.
A contributing hook $(a+1,1^{h-a-1})$
slides one bead down one level on runner $a$ of that row
with multiplicity $1$.

The final label determines the counts of the hooks and the
chosen cuspidal characters. Apply the counting argument of
Section~\ref{sec:bcoddcolor} with one set of $w$ positions.
For hook degrees $v_a$ and degrees $v_\beta$ of representatives
of the pairs of cuspidal characters, this gives the bound
\[
       \rho(1)^2 w!\left(2\sum_a v_a^2+
                               4\sum_\beta v_\beta^2\right)^w
                     =2^w w!\dim_k B
\]
by the multinomial theorem. This proves \eqref{eq:bcnsbound}.

\subsection{The summand over the two centralisers}

For $d=2h$ the centraliser $M$ need not lie in $D$. Use
the $(R,R_0)$-bimodule $S$ throughout the argument.

Let $I=\Norm_K(P,e)$, $I_0=\Norm_D(P,e_0)$,
$E=I/M$, $E_0=I_0/M_0$. Then
\[
        E=C_{2h}\wr\mathfrak{S}_w,\qquad E_0=C_h^w .
\]
For the first equality use Lemma~\ref{bcalt:root}(c), and
for the second use the normalisers in the factors $A$. Each
acts on the corresponding cyclic group by powers of $q$.
For $d=h$ all these powers preserve the label, and for
$d=2h$ precisely the even powers do. Also $I_0$ preserves
$e$ by its action on $S$, so $E_0$ embeds in $E$ as the
product of the subgroups of order $h$ in the cyclic factors.
In particular $E_0$ is normal in $E$. The quotient $E/E_0$
has representatives $v$
in $I$ normalising $D,f,M_0,e_0$. Use permutations of the
paired spaces and the exchanges of the two halves. Indeed
view one half as a space over the extension field and use the
trace pairing for the dual. Interchange acts by inversion on
the scalar. On the summand for $\chi$ it acts on representations
of $A$ by inverse transpose followed by tensoring with
$\chi\circ\det$. It preserves the label since $\xi/\lambda=\lambda$,
and induces $-1$ on the corresponding cyclic factor.
For $d=2h$ this exchange acts on the torus by $a\mapsto a^{-1}$
with scalar correction $\mathrm{N}_{\FF_{q^{2h}}/\FF_q}(a)$.
Composing it with the $q^h$-power map on the chosen half gives
the earlier interchange centralising $P$, acting by
$a\mapsto a^{-q^h}$. The two actions preserve and interchange
the labels, respectively. Each half has even dimension $2h$,
so the interchanges have determinant $1$ and lift to $K$ by
Lang's theorem. This gives all the required
cosets also when $d=2h$, since $-1=q^h$ on that factor
and $h$ is odd.

The bimodule $Y$ is a summand of $kK$ on $K\times D$ and
\begin{equation}\label{eq:bcnstop}
                        Y(\DD P)e_0=S .
\end{equation}
Indeed the fixed group elements are the elements of $M$.
The Brauer map sends each average over a unipotent radical
to the average over the fixed points of $P$ in that radical, by counting orbits.
For $d=h$ these centralisers are trivial. For $d=2h$ they
are the successive unipotent radicals on the Hermitian planes.
Indeed take the stabiliser of each isotropic half in $M$,
with projection to the Levi subgroup given by its actions on
the half and on the perpendicular quotient. There are no
$P$-equivariant maps other than zero between distinct summands,
since their weights are distinct. The product of the fixed
subgroups of the radicals is therefore $V$. At every intermediate
stage after projection on the right onto the corresponding
factors of $e_0$, induction in the centraliser gives precisely
the corresponding factors of $e$ on the left. Thus the successive
block idempotents leave this product of averages unchanged. This proves
\eqref{eq:bcnstop} with its simultaneous conjugation action by
$I_0$. The blocks in $\br_P(f)$ form one orbit of
$\Norm_D(P)$, by conjugacy of maximal pairs.

It follows that $Y$ has a unique indecomposable summand $U$
with vertex $\DD P$, with multiplicity $1$. Indeed the normaliser of $\DD P$ in $K\times D$ is
$(M\times M_0)\DD \Norm_D(P)$, and the summand for $e_0$ on the right is
indecomposable already over $M\times M_0$. Its translates
constitute the entire Brauer construction. Since the translates
correspond to distinct orthogonal idempotents on the right,
transitivity implies indecomposability over the normaliser.
The vertices of $Y$ are twisted diagonal with projections
contained in conjugates of the two defect groups. Thus
$\DD P$ is maximal. Apply \cite[Theorem~3.2]{Broue85} at
this vertex.

Simultaneous conjugation by any of the above $v$ preserves
$U$ up to isomorphism. To see this it suffices by that
correspondence to consider the Brauer constructions at $\DD P$. On the summand for $e_0$ on the right these are $S$ and the corresponding product
with some opposite radicals. The isomorphism by averaging
proved above respects $I_0$ and hence gives the isomorphism
on the whole normaliser of $\DD P$ by induction. The left
conjugation is inner. Thus $U$ is isomorphic also to each of
its right twists by $v$.

The same argument gives invariance under the actions on $K,b,P$ considered earlier, after conjugating by $\Norm_K(P)$ to preserve $e,D,e_0$. First conjugate to fix the maximal pair. Field and inner automorphisms take the summands with their paired halves
to such summands. For $d=2h$ the unitary factors of $M$ act
transitively on ordered hyperbolic pairs of lines, by choice
of dual bases. For $d=h$ the two halves are intrinsic up to
exchange. Thus one can preserve the decomposition with
unordered halves. For $d=2h$ the two labels on a torus
$\FF_{q^{2h}}^\times$ are interchanged by the $q$-power
map in $\Norm_D(P)$, which preserves $e$ by
Lemma~\ref{bcalt:root}(c). Conjugating by such an element
if necessary fixes $e_0$. On $D$ the automorphisms are field automorphisms,
conjugations, permutations and possible inverse transposes,
with the twists by $\chi\circ\det$ above on the summand for
$\chi$ and the restriction of the given character through
$\nu$. On $J_m$ they are the corresponding standard
automorphisms. The combined action preserves the specified
product block since it preserves its maximal pair. Twisting
both actions by a character through $\nu$ rescales the group
basis on applying the Brauer construction at $\DD P$. The
character is trivial on the unipotent radicals and on $P$.
Hence the isomorphism given by averaging still applies.

For a chosen representative $v$ let $B_v$ be the regular
bimodule with right action twisted by conjugation by $v$.
In fact,
\begin{equation}\label{eq:bcnsunit}
           U^\vee\otimes_{kKb}U\ \iso\
                         \bigoplus_{v\in E/E_0} B_v .
\end{equation}
First $B$ is a summand on the left. Indeed the right action
map from $B$ is injective on the Brauer construction at
$\DD P$. On the summand for $e_0$ it acts on $S$ by the
faithful right action of $R_0$. Use the isomorphism
of $B$-bimodules
$U^\vee\otimes_{kKb}U\iso\End_{kK}(U)$ from symmetry and
left projectivity. With composition in its usual order right
multiplication gives an algebra homomorphism from $B^{\mathrm{op}}$.
A relative trace from a proper subgroup of $\DD P$ acts
by zero on $U(\DD P)$, since its value on a fixed vector is
a trace. Thus the action factors through the Brauer construction
of the endomorphisms. Conjugation proves injectivity on the
other summands on the right. The injection splits since
$B(\DD P)$ is projective, hence injective, over the normaliser
of $\DD P$ in $D\times D$ modulo $\DD P$. All vertices on
the left of \eqref{eq:bcnsunit} have order at most $|P|$, since
the two factors have twisted diagonal vertices projecting
into conjugates of $P$. Theorem~3.2(2),(4) of \cite{Broue85}
now gives the assertion, as $B$ is indecomposable of vertex
$\DD P$.

Right twisting gives all the indicated summands. They are
pairwise nonisomorphic. Apply the Brauer construction at graphs of automorphisms of $P$, projecting onto $e_0$ on both sides. In the regular block the automorphisms
of $P$ giving nonzero constructions with these labels are
precisely $E_0$. Indeed a fixed group element must induce
that automorphism and the projections require it to preserve
$e_0$. For $B_v$ this set becomes the corresponding coset of
$E_0$. This distinguishes the summands even when the
unlabelled graphs are conjugate. Their dimensions exhaust
\eqref{eq:bcnsbound} since $U$ is a summand of $Y$. This
proves \eqref{eq:bcnsunit}.

Let $B'$ be the Brauer correspondent of $B$ in $\Norm_D(P)$.
Take the splendid complex $T$ from $B'$ to $B$ obtained by
using the same normalised complex for each factor $A$ with
cyclic defect group, as in Section~\ref{sec:cyclic}, and the
regular bimodule of the block of defect $0$ on $J_m$.
In particular the above $v$ and all the actions obtained after
conjugation preserve $T$ with the indicated actions at both
ends. The argument uses the assertion there about linear characters
for the twists by $\chi\circ\det$, and the usual signs when
interchanging tensor factors of complexes.
Its terms have vertices under conjugates of $\DD P$, and
at $\DD P$ its summand for $e_0$ on the right is $R_0$ in degree $0$.
Indeed at each cyclic step the extra term has smaller
vertex and the maximal summand is that of the regular
bimodule restricted to the next group. The intermediate
groups contain the normaliser, so the Brauer constructions at
$\DD P$ compose by the tensor formula with only the inclusion
as intermediate embedding up to conjugacy.

Now let
\[
                C=U\otimes_B T e_0\otimes_{R_0}S^\vee .
\]
This is a complex for $kKb$ and $R$. Its terms are
$p$-permutation bimodules with vertices contained in conjugates
of $\DD P$. Indeed $S$ is a summand of $kM$ on $M\times M_0$
with defect group $P$ on both sides, and $U$ is a summand of
the group algebra as above. In composing at a smaller
subgroup, conjugations from the successive groups
$M_0\le D\le K$ can all be absorbed on the $K$ side.
At the full graph the tensor formula gives
\[
       C(\DD P)\hs S\otimes_{R_0}R_0\otimes_{R_0}S^\vee
                                  \iso R .
\]
Here $S(\DD P)=S$ since the two central $P$-actions agree.
Thus the last tensor product forces the inclusion into $M_0$,
since a graph of order $|P|$ contributing to $S^\vee$ must
be conjugate to $\DD P$ and $P$ is central on both sides.
In $T e_0$ the vertices of order $|P|$ are conjugate to
$\DD P$ under $D\times \Norm_D(P)$. Thus the intermediate
embedding into $D$ is again the inclusion up to conjugacy.

The right twists by $I$ preserve $C$. Indeed for representatives
of $E_0$ in $I_0$ and for the indicated $v$ use simultaneous
conjugation on the three factors, which is inner on the left
end. The remaining elements of $M$ act by inner conjugation
on the right. The same construction gives invariance under
the actions described above after conjugation, including
twisting by the characters through $\nu$.
By \eqref{eq:bcnsunit} and invariance of $T$ under the $v$,
\[
 C^\vee\otimes_{kKb} C\ \hs\
 S\otimes_{R_0}
     \left(\bigoplus_{v\in E/E_0} e_0 B'_v e_0\right)
                     \otimes_{R_0} S^\vee
\]
in degree $0$, where $B'_v$ denotes the corresponding right
twist. This is a bimodule homotopy equivalence, so it remains a homotopy equivalence after each Brauer construction in Theorem~\ref{th:matrixdl}. Each summand $e_0 B'_v e_0$ is a sum of $|E_0|$
regular $R_0$-bimodules with right action twisted by
automorphisms. Indeed $e_0 B'e_0=kI_0e_0$, and $v$
preserves $e_0$. Tensoring with $S$ and $S^\vee$ gives
invertible $R$-bimodules. Passing to a primitive idempotent
on both sides gives invertible bimodules over $kP$, hence of
dimension $|P|$ since $kP$ is local. Thus the bound on the
dimension of the endomorphism algebra in that theorem holds
with equality $|P||E|$.

Apply Theorem~\ref{th:matrixdl} to give a splendid Rickard equivalence
of $b$ with its normaliser block. It suffices to stop before the
final normalisation at $\DD P$. The proof there also gives invariance
when both actions are twisted by a character as follows. In the notation
of its proof, let $H$ be an intertwiner on the minimal complex
for an automorphism $\alpha$, a power of $\Frob$ on the coefficients
and a linear character $\eta$ of $K$. Use the convention
that the semilinear algebra map sends $g$ to $\eta(g)\alpha(g)$.
Thus after applying the group and coefficient automorphisms
the corresponding twist on left modules is tensoring with
$\eta^{-1}\circ\alpha^{-1}$. In particular,
$H(gxm)=\eta(g)\eta(m)\alpha(g)H(x)\alpha(m)$ for $g\in K,m\in M$.
Then
\[
      (n,u)\longmapsto
       (\alpha(n),\,\eta(n) HuH^{-1})
\]
preserves the condition on the regular bimodule of
$R/\rad R$. Indeed the product of the two new operators is
$H(nu)H^{-1}$, and the induced intertwiner on that bimodule
differs from the induced algebra isomorphism by a scalar.
The factor $\eta(m)$ also cancels the factor $\eta(m^{-1})$
from right multiplication by $m^{-1}$ in the specified splitting
over $M$. Hence uniqueness up to conjugacy gives invariance on
extending to $I$, with the character restricted to $I$ on the right.
The same applies on passing to the normaliser block.
This includes $\theta$.

\subsection{Descent to the spin group}

\begin{proof}[Completion of the proof of Theorem~\ref{th:bcns}]
The scalar subgroup $Z$ has order prime to $p$, and at each
positive rank $r$ the kernel of $\theta$ is $ZG_r$ of index
$2$ in $J_r$. Multiplication by the idempotent $e_\chi$ of
$kZ$ gives an isomorphism from the summand of $kG_r$ for
$\chi|_{Z\cap G_r}$ onto the summand of $k[ZG_r]$ for
$\chi$. This follows from $Z\cap G_r=\{\pm1\}$. The same
assertion holds for the normalisers of $P$. Indeed
$\nu$ is onto already on $\Cent_{J_r}(P)$, by taking a rational
maximal torus containing $P$ and using Lang on the connected
kernel of the norm there, as in
Section~\ref{gr:11.9}.

Every required standard automorphism on the spin group extends to the general spin group, with the same power of $\Frob$ on coefficients. Diagonal automorphisms extend by inner conjugation. After a twist
through $\nu$ it preserves the chosen covering block. Indeed
the blocks above the orbit of the spin block are a single
orbit under the characters of the cyclic quotient of order prime to $p$.
The sum of any character orbit is a central idempotent in the
subgroup algebra primitive among the invariant central
idempotents there. These twists disappear on $G_r$.

Apply Lemma~\ref{lem:alt-grade} to the composite of the
reflections, which is invariant under twisting both actions
by $\theta$ as proved above. The additional twists by linear
characters through $\nu$ are allowed in the lemma. Restrict
the summands for $\chi$ to the spin groups via the isomorphisms
above and project onto the given block and its corresponding
block. This gives a splendid equivalence with a block of the
spin group at the resulting rank. Each element of the stabiliser
preserves this equivalence up to isomorphism, possibly with the
additional diagonal automorphism on the target. The action of the
defect group on the natural space is unchanged up to conjugacy
since the index is prime to $p$.

If $h$ is even, all nontrivial weights have multiplicity $1$
and the rank on the fixed space is less than $ph$. Apply
Theorem~\ref{th:bcdirect}(1) directly to this block of the
spin group. If $h$ is odd, descend the equivalence with the
normaliser just constructed in the same way. Its block on the
normaliser is fixed by $\theta$ by Brauer correspondence.
Projection onto blocks after descent gives an equivalence
to a block on $\Norm_{G_r}(P)$ with normal defect group $P$,
using conjugate defect groups if necessary. All the resulting
automorphisms preserve the regular bimodule there. Thus
Lemma~\ref{lem:jatop} applies, first to this equivalence when
needed and then to the reflections after descent. Choose
the required defect groups by inner conjugation. This gives
the required normalised complex with the stated invariance.
For blocks trivial on the central kernel, averaging over that
kernel of order prime to $p$ gives the assertion for the quotient.
\end{proof}

\subsection{Groups of types \texorpdfstring{$\mathsf{B}$ and $\mathsf{C}$}{B and C}}

\begin{cor}\label{cor:bcfull}
Condition~\eqref{eq:strong} holds for blocks with abelian defect
groups satisfying \textup{(i)}--\textup{(iii)} of Theorem~\ref{th:main}
when the simple quotient is symplectic or of type $\mathsf{B}$.
\end{cor}
\begin{proof}
By hypothesis \textup{(i)}, $G$ is quasisimple with $p'$-centre.
Apply Theorem~\ref{th:two} at $p=2$. For odd $p$ use
Theorem~\ref{th:rankone} in rank $1$ and
Corollary~\ref{cor:bcall} in the remaining ranks.
\end{proof}

\subsection{Even orthogonal groups with a unipotent label}

\begin{cor}\label{cor:dufinal}
Let $G$ be a natural central quotient of
$\mathrm{Spin}_{2n}^\epsilon(q)$ with $n\ge4$. For $p=2$
condition~\eqref{eq:strong} holds for all blocks of $G$ with
abelian defect groups. For odd $p$ in defining characteristic
no block of $G$ has positive abelian defect.
Let $p$ be odd with $p\nmid q$, $d=\operatorname{ord}_p(q)$
and $h=\operatorname{ord}_p(q^2)$. Then the unipotent assertions
of Propositions~\ref{prop:doddq} and~\ref{prop:deven} hold
without a further vanishing hypothesis. The invariance includes
standard automorphisms acting together with powers of $\Frob$
and, in split rank $4$, triality whenever it induces an
automorphism of $G$, subject to stabilising the block and
defect group. For $d>2$ the conclusion for $G$ holds for
every block with abelian defect group if a Sylow $p$-subgroup
is abelian, in particular if $n<ph$.
\end{cor}
\begin{proof}
For the exceptional multiplier use Proposition~\ref{prop:dexceptional}.
Use Theorem~\ref{th:two} at $p=2$ and the defining characteristic
assertion of that proposition when applicable. For $d=1,2$ the unipotent conclusion follows from
Corollary~\ref{cor:bcpositive} and Proposition~\ref{prop:bcnegative}.
Use Lemma~\ref{lem:dfourunip} for split rank $4$. Therefore
take $d>2$ and use the usual vector representation.

Theorem~\ref{th:bcdirect}(1) applies also to the connected
even orthogonal groups in even characteristic. Indeed the proof
of Corollary~\ref{cor:r5cuspidal} verifies \eqref{eq:bcdict},
the determinant retractions, the Sylow calculation and the first
case of \eqref{eq:bcdivanish} for these groups, imposing Dickson
invariant zero on the fixed space. The spin isogeny is bijective
on geometric points. The mixed calculation uses the same root
system and action of Frobenius and requires no ordinary Mackey
formula. Thus the proof applies also at $q=2$.

If a Sylow $p$-subgroup of $G$ is abelian, the same holds
before passage to the central quotient since the kernel has
order prime to $p$. Apply Lemma~\ref{lem:bcdismall} there
with $\mathbf{D}=\mathbf{G}$ and $S=1$ to obtain the orbit
and multiplicity hypotheses on a defect group $P$. Its
centraliser also has abelian Sylow $p$-subgroups, so
Theorem~\ref{th:bcdirect}(1) gives the assertion for all
blocks in this case, including passage to the quotient.

For unipotent labels apply Propositions~\ref{prop:doddq}
and~\ref{prop:deven}. At even $d>2$ the required bounds in
Proposition~\ref{prop:bcdlinear} and in the connected even
orthogonal groups in even characteristic both follow from
Corollary~\ref{cor:r5cuspidal}.
\end{proof}

\section{The interchanged eigenspaces in type \texorpdfstring{$\mathsf{D}$}{D}}\label{sec:dns}

\begin{thm}\label{th:dns}
Assume the hypotheses of Theorem~\ref{th:disolated} with
$F(t)=-t$ and $d>2$. Then its conclusion holds. As there,
the diagram automorphisms preserve the node of the vector
representation.
\end{thm}

The proof uses Theorem~\ref{th:bcdirect}(1) only for even
$h=\operatorname{ord}_p(q^2)$. Write $Q=q^2$, $L=(Q^h-1)_p$,
and use the notation for induction with a cuspidal character
of $\mathrm{GL}_2(q)$ in Section~\ref{sec:bcns}. This subsection describes
the changes needed for the even orthogonal groups. The argument uses
two subgroups of index $2$, one defined by the determinant
and the other by the Clifford norm modulo squares. For the
first, the proof gives an explicit matrix algebra isomorphism.

\subsection{The two blocks of the even Clifford group}

Write $J_r=\mathrm{GSpin}_{2r}^{\epsilon}(q)$ and let
$\widehat J_r$ be the full Clifford group of the same space,
using the twisted adjoint action on vectors. Explicitly use
scalars and products of nonsingular rational vectors, graded according as the number of vectors is even or odd. The image is the full
orthogonal group by reflections, with kernel the scalars
$Z=\FF_q^\times$, and the even part is $J_r$. Use reversion
times the element for the norm $\nu$. Start at an even rank
$r$ and increase it by $2$ at every step. In dimension
$0$ use $J_0=\widehat J_0=Z$ with norm the square.

Take a covering block of $J_n$ for the given block of the
spin group, with rational lift $\lambda t$ of multiplier
$\xi=\lambda^2$, $\lambda^q=-\lambda$. Indeed first take
a regular embedding of $J_n$ into a group with connected
centre by adjoining a torus. Apply the first identity of
\cite[Lemma~7.4]{ar151104714} to the spin
group and to $J_n$ in this common overgroup. Project the same
semisimple $p'$-lift to the two dual groups. A rational
element of the adjoint group effecting the conjugation lifts
to the group of proper similitudes by Lang's theorem for
the scalar torus. Thus the image there can be taken to be
a scalar multiple of $t$. Rationality forces $\lambda^q=-\lambda$,
and twisting by a character through $\nu$ allows any such
scalar.
Here $n=2a$. The scalar character $\chi$
of this block corresponds to $\xi$, so $\chi(-1)=-1$.
Work throughout on the summands for the scalar character $\chi$. At any positive
rank let $z_r$ be a product of an orthogonal basis. It lifts
$-I$ and is central in $J_r$. It anticommutes with every odd
element in the Clifford algebra. Thus there are two possible
eigenvalues of $z_r$ on these summands, exchanged by
conjugation by an odd element. In particular a block $b$ of $J_r$
with scalar character $\chi$ and its conjugate by an odd
element are distinct. Their sum $\widehat b$ is a block of
$\widehat J_r$ and
\[
      b k\widehat J_r b=kJ_r b,\qquad
      k\widehat J_r\widehat b\iso\operatorname{Mat}_2(kJ_r b).
\]
Indeed for an odd element $u$ take $ub$ and $bu^{-1}$ as
the off-diagonal matrix units. The same argument applies in
characteristic $0$.
The resulting Morita equivalences are splendid because the bimodules are direct summands of restrictions of the regular bimodules.

Use the whole tower $\widehat J_r$ for the reflections.
For an isotropic plane the parabolic quotient is
$\mathrm{GL}_2(q)\times\widehat J_r$ in rank $r+2$.
Indeed the linear lift of Section~\ref{sec:bcns} is even and
commutes with the full old Clifford group. The radical lifts
uniquely by its unipotent subgroups, or by the unique complement
to the scalar kernel over that radical. This description
includes the split first step from zero, where the full group
allows both families of maximal isotropic spaces.

Use the cuspidal character $\tau$ for the pair
$\{\lambda,-\lambda\}$, its central character $\omega$,
and the same primitive idempotent, interchange $x$, crossing
and dot as in Section~\ref{sec:bcns}. Thus
\[
    T=q^3\omega(-1)a_r s a_r,\qquad
    X_{r+2}=\gamma q^{2r}a_r x a_r,\qquad
    \gamma^2=q/\chi(-1).
\]
The unipotent radical now has order $q^{4r+1}$ since the
original space has dimension $2r$. The coefficient of the
square of the dot at the initial plane is consequently
$u=\gamma^2\chi(-1)/q=1$. The ratio of the coefficients
of successive dots is still $q^4$. The plane
calculation of Section~\ref{sec:bcns} gives the Hecke
parameter $Q$, the same affine relations and
$EF=1\oplus1\oplus FE$. Indeed $x$ and the linear lifts
commute with the odd elements on the original space as well.
The positions in Mackey decomposition are those of the
full orthogonal group, since the scalar kernel lies in
the parabolic subgroups. In the perpendicular position the further
quotient uses the full old group, with just $Z$ in dimension
$0$. In particular there is a single such orbit even when
the two planes span a maximal isotropic space. At a bottom
rank with no isotropic plane in the original space it is absent. All
positions splitting a plane are killed by cuspidality.
This verifies the splitting also for the first steps of
both signs.

\subsection{The ordinary degree lists}

For $r=2a>0$ take all ordinary characters of $J_{2a}$ in the
rational series for the two eigenvalues $\lambda,-\lambda$
and multiplier $\xi$. There are two rational semisimple
classes. In the dual group of proper similitudes the
eigenspaces both have dimension $2a$ and are interchanged
by Frobenius. The centraliser consists of two similitudes
with common multiplier and equal determinant signs. Its
identity component consists of pairs of proper similitudes,
and the other component acts by improper similitudes on both spaces. The rational classes therefore
correspond to the two elements of the component group by
Lang's theorem. In both classes the form on the first space
over $\FF_Q$ has sign $\epsilon$. Indeed in orthonormal bases
Frobenius interchanges two even-dimensional spaces, so the
determinant of its orthogonal matrix equals the product of
the signs of the two transition matrices. This is the sign
of the matrix of its square on one space, read relative to
the split reference form over $\FF_Q$. Equivalently use
hyperbolic bases over the algebraic closure on the two
summands and their union on the whole space. Twisting
both transitions by improper isometries preserves that
product.

By ordinary Jordan decomposition with the full centraliser
\cite[Theorem~11.5.1 and Proposition~11.5.6]{DM20}, in
each rational class the degrees divided by
$|J_{2a}|_{\ell'}$, with $\ell$ the defining characteristic,
are exactly the unipotent degrees of
$\mathrm{O}_{2a}^{\epsilon}(Q)$ divided by
\[
                 (q-1)|\mathrm{O}_{2a}^{\epsilon}(Q)|_{\ell'} .
\]
Indeed the connected centraliser has multiplier quotient
$\mathbb{G}_{\mathrm{m}}$, and the kernel of the multiplier has rational points
$\mathrm{SO}_{2a}^{\epsilon}(Q)$. The unipotent characters of the connected centraliser
have the degrees of this special group by central isogeny
from scalars times the kernel of the multiplier
\cite[Proposition 15.9]{CE04}. The other component acts
by an improper isometry there, using a reflection on one
space and its Frobenius image on the other. Thus on passing
to the full centraliser a fixed unipotent character has two
extensions of the same degree and a moved pair gives a
single character of twice the degree. This is exactly the
list for the full orthogonal group, including the case
$a=1$, when $\mathrm{SO}_{2}^{\epsilon}(Q)$ is a torus.

Conjugation by an odd element interchanges the two series of
$J_{2a}$. Indeed it permutes these series, and all characters
in a rational series have the same central character,
as follows on the inducing torus. The value on $z_r$ is
changed to its negative. Hence in $\widehat J_{2a}$ there
is just one copy of the list above, since induction
doubles both degrees and group order. At $a=0$ take the
single scalar character and use order $1$ for the empty
orthogonal group. The list is closed in both directions
under induction and restriction with $\tau$. For positive
initial rank this follows by restriction to $J_r$, since
the parabolic subgroup meets both components, and by the
compatibility of ordinary series with parabolic induction.
The parameter of $\tau$ and its dual times the multiplier
add two copies of each eigenvalue.
At the first step in the split case restrict to the two
parabolic subgroups of the even Clifford group, one for
each family of maximal totally singular planes, with the
same character of $\mathrm{GL}_2(q)$.

For each ordinary character killed by $E$ the branching
graph is the product of two copies of the graph of partitions.
The proportions are given by \eqref{eq:bccratio} with $u=1$
and with the factor $\tau(1)=q-1$ in the degree of the
induction. Thus the comparison of degrees in
Section~\ref{sec:bcns} applies with the list for the full
even orthogonal group over $Q$. Consider
the case of repeated initial degrees. By the unipotent
calculation under \emph{The rows of a unipotent symbol}
in Section~\ref{gr:11.11} the initial ranks for
that list are $a=t^2$ with $(-1)^t=\epsilon$, $t\ge0$.
There is one initial vertex for $t=0$ and two of equal
degree for $t>0$, with the two orders of the initial rows.
Their two successor degrees are the same unordered pair
for each initial vertex. No two initial ranks for the same
sign are consecutive. Subtract all previously determined
series at these two successive ranks as in
Section~\ref{sec:bcns}. The new starting degrees are equal.
The sum of the two successor degrees for each vertex is its
induction degree, also equal for both vertices. Consequently
if the two remaining values differ each vertex must use
one of each, since each value occurs twice. This determines
the first proportions. The root product $-1$ and the
residue calculation now give charges $(t,-t)$ up to
interchange and simultaneous sign. This proves the induction
on rank, including equality of the subsequent degrees after
division by the parts of the group orders prime to $\ell$.
In particular \eqref{eq:bccpoles} and
\eqref{eq:bccdegree} hold over $Q$ with these charges.

\subsection{The fixed space and the action of similarities}

Take a maximal pair of the covering block on $J_n$ and
write its defect group as $P$. It suffices to consider positive
defect. Since $J_n$ contains the spin group with index
$q-1$ prime to $p$, $P$ is also a defect group of the given
block of the spin group, up to conjugacy. Thus by
Lemma~\ref{dx:physical}
\[
 P=C_L^w,\quad w<p,\qquad
 s=hb_*w,\quad b_*=
 \begin{cases}1& h\text{ even},\\2& h\text{ odd},\end{cases}
 \qquad m=n-s ,
\]
where $2m$ is the dimension of the fixed space of $P$ and
$2s$ that of its orthogonal complement. To check the
assertions for $J_n$ directly and determine the characters
of the centraliser, consider the action of $P$ on the
orthogonal space. For an orbit
of reciprocal pairs of weights of length $l=hp^v$ and
multiplicity $b_0$ there is a factor
$\mathrm{GL}_{b_0}(q^l)$ or $\mathrm{GU}_{b_0}(q^l)$
according as $q^l$ fixes or inverts the weight. The
inverse images of these factors and of the special orthogonal
group of the fixed space commute and give the centraliser
as a central product over the scalars as in
Section~\ref{sec:bcns}. In particular on the summand
for $\chi$ the blocks are products. Central defect
forces all scalar $p$-parts of order $Lp^v$ independently
into $P$, and these exhaust it by the weight description.

As in the proof of Lemma~\ref{dx:physical}, the ordinary
irreducible character of the block of the centraliser
trivial on $P$ has the given geometric label. Indeed the
character in a rational $p'$-series obtained there is
trivial on $P$, and the block of the quotient by $P$ has
defect $0$. On a factor corresponding to a nontrivial
weight the eigenvalues belong to $\{\lambda,-\lambda\}$.
For odd $l$ the
signs are exchanged and have equal multiplicity, giving
one connected linear centraliser factor of degree $b_0/2$
over $q^{2l}$. For even $l$ they give two factors with
multiplicities summing to $b_0$ over $q^l$, of the same
linear or unitary type as the original factor. Here the
dual operation on a paired space is inversion times $\xi$,
fixing each of $\lambda,-\lambda$. These statements can
be seen in the dual Levi subgroup in the group of proper
similitudes by choosing one space from each reciprocal
pair. For a given common multiplier the centralisers on
these spaces are products of general linear groups over
the algebraic closure. As in the proof of
Lemma~\ref{dx:physical}, by the hook formula each box
of these factors contributes at least $Lp^v$ to the
$p$-part of order divided by degree. Central defect
therefore gives just one box per orbit. This forces the
stated multiplicities. For each such label the
centraliser in the corresponding dual factor is a torus,
so the character on that factor is unique. The character
on $J_m$ has defect $0$.

A rotation by $2h$ steps when $v>0$ preserves the
labels on the orbit and acts with order $p^v$ on its
scalar factor.
Likewise a cycle of $p$ equal orbits preserves their
labels after choosing the first signs to agree. One may conjugate the cycle by signed rotations to make these choices. This does not alter its determinant or its order. These permutations of odd order have determinant $1$, can be taken trivial on the
fixed space, and lift through the scalar torus. For example
use the signed permutation of dual weight bases commuting
with the rational structure and lift by Lang on the torus,
as in the proof of Lemma~\ref{dx:physical}. They
preserve the block of the centraliser by the uniqueness
just proved and since they centralise $J_m$. This contradicts
the fact that the inertial quotient has order prime to $p$
unless $v=0$ throughout and $w<p$, since all the lengths are then $h$ and all the multiplicities are $b_*$.
It suffices to consider $w\ge2$ by Section~\ref{sec:cyclic}.
Thus $2s\ge8$.

In the full Clifford group the factors for nontrivial
weights are unchanged, since they have determinant $1$.
The factor on the fixed space is $\widehat J_m$ with
the sign of that space. For $m>0$ the chosen character of
$J_m$ and its conjugate by an odd element are distinct. Write $\rho$ for
the character of defect $0$ they induce on $\widehat J_m$.
For $m=0$ take $\rho=\chi$. This gives a maximal pair
of $\widehat b$ by the product description and the index
prime to $p$. The rank $m$ is even. For $m>0$ the
eigenvalues of the semisimple label are $\lambda,-\lambda$.

The argument with graphs in Section~\ref{sec:bcns} now
applies to the full Clifford groups. Every $P$-stable
plane is fixed pointwise since $p\nmid|\mathrm{GL}_2(q)|$.
The isometries in the pairs fixed by the graph intertwine
the actions on the orthogonal complements of the fixed
spaces. All isometries of the quotients lift in the full
Clifford group, including when the fixed space in the
quotient is zero. The kernel in the product consists of
scalar tuples of product $1$. The lifts on the orthogonal
complement of the fixed space are even
and commute with $\widehat J_m$. The paths with equal initial and final planes
give the dot on the fixed space with multiplier $q^{-2s}=1$
in $k$. Thus as there the reflections give splendid
equivalences. They preserve the labels on factors
for nontrivial weights and send $\rho$ to the corresponding
character of defect $0$ on the factor for the new fixed
space. The fixed spaces have the same sign throughout.

For the full Clifford groups it suffices to have automorphisms
of the summand of the group algebra for $\chi$. On $J_r$
take a semisimilarity $g$ with field automorphism $\phi$,
a power $\sigma$ of $\Frob$ and a linear character through
$\nu$, together preserving this summand. Such semisimilarities
give the standard automorphisms preserving the node of
the vector representation, by the argument of
Lemma~\ref{lem:doddprojection}. Write $c$ for the multiplier,
so $g$ multiplies the form by $c$ after applying $\phi$.
Choose $g$ compatibly
across ranks by acting as $c,1$ on the two halves of every
added space, after applying $\phi$. A similarity
of given multiplier between the field transform and
the given even-dimensional form exists by the discriminant
classification. Composing with an isometry acts by an inner automorphism on this summand of the full group algebra, as shown below.

Extend the action to the full Clifford group algebra as follows. On
the Clifford algebra over the algebraic closure the map
$c^{-1/2}g$ on vectors preserves the form up to application
of $\phi$, and induces a map $\Phi$. For a homogeneous Clifford group
element $y$ of degree $i\in\{0,1\}$ let
$f(y)=c^{i/2}\Phi(y)$, which is rational by the product
description. Then $f(y)f(y')=c^{ii'}f(yy')$. Write $\psi$
for the character of $\FF_q^\times$ giving the factor
$\psi\circ\nu$ in the algebra automorphism, so that
$\sigma(\chi(z))=\psi(z^2)\chi(\phi(z))$ on scalars.
The map
\[
                y\longmapsto b_0^i\psi(\nu(y))f(y),
                \qquad b_0^2=\chi(c)^{-1}
\]
with coefficient action $\sigma$ is a semilinear algebra automorphism of the summand for $\chi$. Indeed $b_0^2\chi(c)=1$ cancels the
multiplicative discrepancy and the scalar relations are
respected. It is invertible on the basis indexed by cosets
of $Z$. Use the same square root in all ranks and lift
the formula to the ordinary splitting rings. The two
choices differ by the twist by $(-1)^i$, given on this summand by conjugation with $z_r$ at positive rank. For the same
reason any isometry gives an inner automorphism here, since
the twisted adjoint and ordinary conjugation by an odd
element differ on odd vectors by a minus sign.

These maps preserve the cuspidal character on the plane, the crossings
and the adjunctions, and take the dot to itself up to a
common sign. Indeed on the added linear group the action
is the field automorphism together with the twist by
a character through the determinant. The scalar condition
preserves the pair of eigenvalues. On
the two steps the interchange has determinant $1$ and
commutes with the common similarity. The
intertwiner for opposite planes again spans a line, the coefficient at the original plane is fixed, and the lift on that space of dimension $4$ is independent
of the preceding rank. These verifications use the group basis
of the radical and the same intertwiners on the linear groups as
in Section~\ref{sec:bcns}. The scalar on odd elements is
identical on the two copies of the group at the preceding rank. Thus the
parabolic projection and dual pairing are preserved.
These automorphisms commute with the Brauer construction at the graph and the projection onto the block of the centraliser, provided the corresponding automorphisms are applied there.
On a $p$-subgroup the map on group elements is the original group isomorphism, and relative traces commute
with it. For an action fixing $\widehat b$, conjugate to
fix the given maximal pair. The action on $\widehat J_m$
is then the same construction up to isometry and twisting
by $(-1)^i$. In particular it fixes $\rho$.

The twist by the quadratic character $\theta=\zeta\circ\nu$ preserves the dot, even
if it moves the block. Indeed the calculation in
Section~\ref{sec:bcns} for the action on $\tau$ applies
unchanged. Here $\omega=\chi\zeta$ with $\zeta$ quadratic
on $\FF_q^\times$, and the involution implementing the twist
by $\zeta\circ\det$ commutes with the operator for the exchange.
Use the same primitive idempotent in a simultaneous eigenbasis.
It is fixed by $\theta$ and $\nu(x)=1$, as required.

\subsection{Reflections and projection onto the two blocks}

Suppose one of these actions fixes $\widehat b$ and
negates the dot. Then the two rows of $\rho$ are equal.
Indeed the ordinary eigenvalues for addition and removal
are rational and the action fixes $\rho$,
so the pole argument of Section~\ref{sec:bccolor} applies
over $Q$. These values reduce to the prime field. Choose
a single sequence of reflections for the whole stabiliser.

If $h$ is even let $H=h/2$. By \eqref{eq:bccdegree} the
rows have no removable $H$-cohook. Apply the argument
of Section~\ref{sec:bccolor} for a single symbol at order $2H$
with total charge zero. It gives initial rows of rank $t^2$
with $2t\le H$, so the rank on the new fixed space for the
Clifford group is $2t^2<ph$. If the signs are interchanged, use
paired reflections at opposite residues as there. For
$H>1$ these are nonadjacent and commute up to isomorphism.
For $H=1$ equal rows with no removable $1$-cohook are
already initial, so in this case no reflection is needed.

If $h$ is odd use the translations of
Section~\ref{sec:bcoddcolor} over $Q$. The rows are both
$h$-cores. Arrange at least $w$ beads per runner with
successive counts increasing by at least $w-1$ on each
row. Make the range of the difference of the two vectors
of counts greater than $4wh$, except that if the signs
are interchanged, use identical translations and keep the
vectors equal. The residues in each pair lie in disjoint
cycles. In either case take the translations sufficiently
large that the new rank on the fixed space is positive.

The composite gives a splendid Rickard equivalence of
$\widehat b$ with a block $\widehat c$ of the resulting
Clifford group. It is invariant under the stabiliser above
and intertwines $\theta$ whenever $\theta\widehat b=\widehat b$. Moreover
\[
                 \theta\widehat c=\widehat c
                   \quad\Longleftrightarrow\quad
                 \theta\widehat b=\widehat b .
\]
Indeed the same reflections act on $\theta\widehat b$ since
$\theta$ preserves the dots, and at each step the
equivalence of weight categories pairs blocks bijectively.
Both ranks are positive since $s>0$.

Choose the original block $b$ and either block $c$ of the
even Clifford group covered by $\widehat c$. Multiply the
complex on the two sides by these idempotents. The matrix
algebra isomorphisms give a splendid equivalence $X$ between
$b$ and $c$. Each combined action fixing $b$ induces one on
$c$ preserving $X$ up to isomorphism. Indeed on the target
it is possible to conjugate by an odd element before projection if
necessary, since this acts by an inner automorphism of the
full Clifford group. On the even Clifford groups the algebra
automorphisms restrict to the indicated group automorphisms
acting together with powers of $\Frob$ and twists by
characters through $\nu$.

The twist by $\theta$ multiplies the eigenvalue of $z_r$
by $\zeta(\nu(z_r))$. This sign is constant throughout the
sequence of groups, since adding two hyperbolic planes
multiplies the discriminant by a square. If it is negative
neither $b$ nor $c$ is fixed by $\theta$. If it is positive
and $\theta$ fixes the covering block, it fixes each of the
two blocks covered by it. Thus $\theta$ fixes $b$ exactly
when it fixes $c$, and in that case $X$ intertwines the two
twists without conjugation by an odd element.

\subsection{The normaliser for odd \texorpdfstring{$h$}{h}}

Suppose $h$ is odd. Write $n,m,\rho$ for the new ranks
and character. It remains to verify the equivalence for $c$ and its
Brauer correspondent in $\Norm_{J_n}(P)$, with invariance under
all standard automorphisms acting together with powers of
$\Frob$ and twists by characters through $\nu$ stabilising $c$
and $P$. Here $m>0$. Choose a maximal pair for $c$ with
the specified labels on the factors for nontrivial weights.
Use the constituent $\rho_0$ of $\rho|_{J_m}$ occurring
at that pair, so that $\rho_0$ induces $\rho$. Take $K=J_n$,
$D=\mathrm{GL}_{2h}(q)^w\times J_m$ and use the pairs of
dual isotropic spaces and the notation $M,M_0,e,e_0,S,B$
of Section~\ref{sec:bcns}, with $\rho_0$ throughout.
The factors for nontrivial weights are the same as there.
In particular averaging over the unipotent radical gives
the same bimodule inducing a Morita equivalence, with the
factor of defect $0$ replaced. The choices of dual spaces, even
rotations, permutations and exchanges can be realised
by isometries of determinant $1$ on the orthogonal
complement of the fixed space. They can be chosen to
centralise $J_m$. Thus they give $E=C_{2h}\wr\mathfrak{S}_w$
and $E_0=C_h^w$ in $J_n$. Conversely the weight orbits give the first
upper bound and the linear label gives the second.

Consider the bimodule $Y$ with the successive block projections
of Section~\ref{sec:bcns} on the even Clifford groups. The claim is that
\[
                   \dim_k\End_{kK}Y\le 2^w w!\dim_k B .
\]
In the ordinary character calculation one can induce
at each stage from $J_{m+2hi}$ to $\widehat J_{m+2hi}$.
This preserves the scalar product of characters on which
$z_{m+2hi}$ acts by the same scalar, since their conjugates
by odd elements have the opposite scalar. At each stage
all constituents have the same scalar. Indeed the central lift of $-I$
is the product of the initial lift with the canonical lift
of $-I$ on the linear factor, up to a common scalar.
The latter central element acts by a fixed scalar on the
block of the linear factor since it has order $2$. All
ranks considered are positive. Induction to the full
Clifford group commutes with the parabolic steps by
transitivity, since the parabolic subgroup is generated by
its intersection with the even Clifford group and
$\widehat J_{m+2h(i-1)}$. The covering block idempotent
is the sum of the block idempotent of the even Clifford
group and its conjugate by an odd element. Exactly one of
these idempotents has this scalar. This is also
the scalar at the chosen Brauer pair, by the Brauer map on
the central lift. Thus the ordinary norm can be calculated
on the full Clifford groups with initial character $\rho$ of multiplicity
$\rho_0(1)$, and all multiplicities of characters of the linear factors unchanged.

Now the proof of \eqref{eq:bcnsbound} applies with charges
$(t,-t)$. Indeed the characters of the linear factors and Hecke generators
are unchanged. The full Clifford groups exhibit the
same vanishing in the Mackey formula for cuspidal characters,
since inverse transpose again entails twisting by
$\chi\circ\det$ and a cuspidal character with nontrivial
semisimple $p$-part cannot occur in the old geometric series.
For the latter assertion restrict to the even Clifford
group and use ordinary parabolic restriction. Conjugation
by an isometry of determinant $-1$ on the remaining space, if present,
is inner on the full Clifford group. For a fixed choice of
cuspidal characters, the degrees on the graph after division
by the parts of the group orders prime to $\ell$ change by
the same common factor as there. The preceding rank stays positive on
the added paths, and the ordinary graph extends back to
its initial vertex by the same Mackey calculation, since
Harish-Chandra restriction of a cuspidal character of $\mathrm{GL}_{2h}(q)$ to a Levi subgroup with factor $\mathrm{GL}_2(q)$ gives zero. This applies also at an
initial space of dimension $0$, using the parabolic
subgroup with preceding group $Z$. In this case the factor
$2$ in the order of the full Clifford group also occurs in
the parabolic index, so it cancels in the ratio of the
degree to the part of the group order prime to $\ell$.
Hence the same calculation of initial proportions and ratios
for horizontal and vertical moves determines the poles up
to a simultaneous change of sign. As in
Section~\ref{sec:bcoddcolor} an interchange of rows after
block projection is impossible when the range of the
difference exceeds $4wh$ and has no effect for equal vectors.
The same hook rule on each runner
and tableau bound therefore give the claimed inequality,
with initial squared multiplicity $\rho_0(1)^2$.

The proof from \eqref{eq:bcnstop} through
\eqref{eq:bcnsunit} now applies on the even Clifford
groups. In particular the isomorphism on $S$ obtained on
interchanging two dual isotropic spaces commutes with
simultaneous conjugation by $I_0$. After conjugation the
action on the fixed space may involve a similitude and an
isometry of determinant $-1$. These give
standard automorphisms there. On the linear factors one
still has conjugations, field automorphisms, permutations
and inverse transpose with the same twist by $\chi\circ\det$.
Indeed on a pair of halves a similarity preserving the
halves acts by a linear map and its inverse transpose
times the multiplier. On the canonical linear lift it
acts by conjugation by the first map, as is seen on
the diagonal and elementary generators. The exchange
of halves has the earlier Clifford formula. The elements
of the centraliser used to change the isotropic lines in
the Hermitian planes have determinant $1$ on the orthogonal
space and the required rotations are in the linear groups.
Thus the complex $U\otimes_B T e_0\otimes_{R_0}S^\vee$
constructed there satisfies Theorem~\ref{th:matrixdl}
with all these operations. This proves the claimed
invariant equivalence for $c$ in $J_n$.

\begin{proof}[Completion of the proof of Theorem~\ref{th:dns}]
For both positive ranks the kernel of $\theta$ on $J_r$ is
$Z\,\mathrm{Spin}_{2r}^{\epsilon}(q)$ of index $2$.
Apply the argument for the scalar summands and covering
blocks in \emph{Descent to the spin group} in
Section~\ref{sec:bcns}. Here too the norm is onto on the
centraliser of $P$ by Lang's theorem for its connected
kernel in a rational maximal torus containing $P$. Thus
the isomorphism on the summands for $\chi$ holds also on
normalisers. Each required action on the initial block
of the spin group extends to the even Clifford group of the initial rank
by the semisimilarities
above and can be made to fix $b$ by twisting by a linear
character through $\nu$.

If $b,c$ are moved by $\theta$, projection of each orbit
sum to the chosen block is an algebra isomorphism on the
subgroup of index $2$, as in the proof of
Lemma~\ref{lem:doddprojection}. Restrict $X$ through
these isomorphisms and the summands for $\chi$ to the spin
groups. If $b,c$ are fixed, apply Lemma~\ref{lem:alt-grade}
to $X$ and use the same summands for $\chi$, including the
twists by linear characters as in Section~\ref{sec:bcns}.
Project onto the given block of the spin group and the
corresponding block. The extra conjugation allowed by the
lemma is inner-diagonal on the spin group. In either case
the twists through $\nu$ disappear, and all the required
actions on the initial block induce actions on the other
block preserving the equivalence.

For even $h$ the resulting block of the spin group satisfies
Theorem~\ref{th:bcdirect}(1) by the bound on the rank of the
fixed space and the unchanged multiplicities. For odd $h$
apply the same projection or Lemma~\ref{lem:alt-grade} to
the equivalence with the normaliser just proved in $J_n$.
By Brauer correspondence $\theta$ fixes both blocks or
moves both, and the target
after descent has normal defect group. Apply
Lemma~\ref{lem:jatop} there with the regular bimodule
and then to the descended reflections, using conjugation to preserve the chosen defect groups. This gives the normalised
simultaneous assertion. The central quotients follow as
in Section~\ref{sec:doddq}.
\end{proof}

\section{The determinant and the spinor norm for even-dimensional orthogonal groups}\label{sec:dsq}

\begin{thm}\label{th:dsq}
Assume the hypotheses of Theorem~\ref{th:disolated} with
$F(t)=t$ and $d>2$. Then its conclusion holds. As there,
the diagram automorphisms preserve the node of the vector
representation.
\end{thm}

The argument uses Theorem~\ref{th:bcdirect}(1) only for even $d$.
By Section~\ref{sec:cyclic} it suffices to assume that the defect
group has rank $j\ge2$, so $hj\ge4$ throughout, where
$h=\operatorname{ord}_p(q^2)$. Work in the full orthogonal
group with twists by the determinant and the character
given by the spinor norm. The stabiliser of a block of this
group under these twists can change during a sequence of
reflections. Descend only after constructing the
equivalence with the normaliser and normalising it at $\DD P$.

\subsection{Twisting a normalised splendid complex by characters}

Recall the following consequences of Section~\ref{sec:top}.
This subsection allows a group automorphism and a
power of $\Frob$ followed by a twist by a linear character
$\chi$. On left modules the twist is tensoring with $\chi$.
The corresponding automorphism of the group algebra, in
particular its action on the block idempotents, is given
by $g\mapsto\chi(g)^{-1}g$. On a bimodule complex use a
character on each side with the convention preceding
Lemma~\ref{lem:jatop}. For an equivalence with a normaliser
use the restriction of the same character.

\begin{lem}\label{lem:dsqtwists}
The following extensions of Lemmas~\ref{lem:jatop} and~\ref{lem:jaup}
hold for twists by linear characters.
\begin{enumerate}
\item Lemma~\ref{lem:jatop} allows a character also on the
starting group, provided the stated invariance of the complex includes twisting by this character on that side. The conclusion
uses it on the starting group and its normaliser.
\item In Lemma~\ref{lem:jaup} one can use a character of
the larger group with arbitrary restriction to the smaller
group, given invariance of the normalised complex for the
smaller group with that restriction. The combined operations
must fix the respective blocks. The same holds for the
equivalence with the block of the inertia group in
Proposition~\ref{prop:fong}.
\end{enumerate}
\end{lem}
\begin{proof}
For (1) a character is trivial on a graph of $p$-groups,
so a twist induces the twist by the restricted character on each block summand of the Brauer construction. It commutes with induction by the tensor
identity. In the composite with the dual of the complex for the normaliser in Lemma~\ref{lem:jatop} the two intermediate
characters cancel and the starting character remains on
both outside groups. This argument also gives naturality
of the final normalisation in Lemma~\ref{lem:top}.

For (2) extend the complex for the smaller group by the action
of the diagonal copy of the normaliser as in Lemma~\ref{lem:action}. A
character on the larger group with its inverse on the
normaliser is trivial on this diagonal. On the subgroup
used for extending the action it therefore acts by the
restricted characters on the two factors and trivially
on the diagonal. This is compatible with the action on the
Brauer construction at $\DD P$, since on the group algebra
of the smaller centraliser the automorphism given by the
character commutes with conjugation by the larger normaliser.
A group automorphism sends conjugation by an element to conjugation by its image. The isomorphism at $\DD P$ is adjusted by a central unit exactly as in that lemma.
Uniqueness of the extension and the tensor identity for
induction now prove the assertion after projection onto the two blocks. In the inertia argument an action fixing the larger block takes a covered block to one in its orbit.
Conjugate this block to the chosen one in the normaliser,
using the conjugacy of defect groups in the inertia group
as in Proposition~\ref{prop:fong}. The group part then
preserves the inertia group since the twisting character
is invariant under conjugation. These actions preserve the
corresponding full idempotents. The automorphism of the
group algebra given by the character preserves the regular
bimodule. Part (1) therefore applies.
\end{proof}

\begin{lem}\label{lem:dsqdown}
Let $N\lhd K$ with quotient an elementary abelian $2$-group
and $p$ odd. Let a block $b$ of $K$ cover a block $a$ of
$N$ with common abelian defect group $P$. Suppose that
$K=N \Norm_K(P)$. Take a normalised splendid Rickard complex
$X$ for $b$ and its Brauer correspondent $b'$. Assume $X$ is invariant
under twisting both actions by any character of $K/N$
fixing $b$. Let $\Lambda\le\mathcal{A}(N,a,P)$. Suppose each element of $\Lambda$ extends to a group automorphism of $K$ together with the same power of $\Frob$ which,
followed by a character of $K/N$, preserves $b$ and the
class of $X$. Then $a$ admits a $\Lambda$-invariant
normalised splendid Rickard complex with its Brauer correspondent.
\end{lem}
\begin{proof}
Let $J=\Norm_K(P)$, $C=\Cent_K(P)$, $A=(K/N)^\wedge$ and
$H=A_b$. Restriction maps $A$ isomorphically onto the
group of linear characters of $J/\Norm_N(P)$, and $H$ onto
the stabiliser of $b'$ in this group by Brauer correspondence.
Invariance under each twist separately does not yet give an
action of $H$ on the complex.

Take $X$ minimal with a fixed isomorphism
$X(\DD P)\iso kCb'$ in degree $0$ as in
\eqref{eq:normal}. For each $\eta\in H$ choose a chain
isomorphism implementing the two twists. Require its action
at $\DD P$ to be the restriction to $kCb'$ of
$x\mapsto\eta(x)x$ on the group basis of $kC$. Here
$\eta=\eta^{-1}$. This is possible. The discrepancy, after
undoing this map, is multiplication by a unit in
$\Zent(kCb')^J$, by the two centraliser actions and the
simultaneous $J$-action. Such a unit lies in $\Zent(kJb')$
and can be removed by right multiplication on $X$, as
in Lemma~\ref{lem:action}.

The group of pairs of a character and an implementing map
with this action at $\DD P$ is now an extension of $H$ by
$1+\mathfrak{a}$, where $\mathfrak{a}$ is the kernel of
the homomorphism from the algebra of bimodule chain
endomorphisms of $X$ to the endomorphism algebra of
$X(\DD P)$. This ideal is nilpotent since the former algebra
is local and the kernel is proper, as in the proof of
Lemma~\ref{lem:action}. The extension splits uniquely up to
conjugation by this kernel, by successive averaging on the
additive quotients for the powers of $\mathfrak{a}$. This
gives an action of $H$. For any of the combined operations
above fixing $b$ and preserving the isomorphism class of $X$,
the group automorphism normalises $H$ on characters. The
induced map on $kCb'$ transports the chosen maps there to
those for the images of the characters, since powers of
$\Frob$ fix signs and the additional character commutes
with all the twists. Adjust an implementing isomorphism
at $\DD P$ as before. By uniqueness of the splitting up to
conjugation the isomorphism can be composed with an element
of $1+\mathfrak{a}$ so that it intertwines the two $H$-actions.

Let $V=\bigcap_{\eta\in H}\ker\eta$ and $V'=J\cap V$.
The subcomplex fixed by $H$ gives a splendid equivalence between
$kVb$ and $kV'b'$. Indeed $kKb$ and $kJb'$ are strongly graded
by $H^\wedge$ and each degree contains a unit, by $K=NJ$.
Thus the tensor formula in the proof of
Lemma~\ref{lem:alt-grade} applies in degree $0$. Evaluation
with the graded dual is again equivariant and it is possible to average
the inverses and homotopies over $H$ since $p$ is odd.
On restriction and passage to direct summands the terms
remain $p$-permutation modules with vertices contained in
graphs.

Finally let $b^\circ$ be the sum of the distinct $A$-twists
of $b$, and define $(b')^\circ$ similarly. Then
\[
       kN b^\circ\iso kVb,\qquad
       k\Norm_N(P)(b')^\circ\iso kV'b'
\]
by multiplication by the chosen block idempotents. Indeed
$b\in kV$ since $H$ fixes $b$. The group $A/H$, the group
of linear characters of $V/N$, permutes the summands of
$kVb^\circ$ given by the translates of $b$ freely and
transitively. Hence projection onto $kVb$ gives an
isomorphism from the fixed algebra $kNb^\circ$. The same
argument applies to $V'$ and $b'$. Restrict the homogeneous
component of degree $0$ through these isomorphisms. Twists
by characters of $K/N$ become trivial. Since $ab\ne0$,
$ab^\circ=a$. Project onto $a$ and the corresponding block. The latter has normal
defect group $P$, since $P$ is normal there and the
defect orders agree. By construction each element of $\Lambda$ acts on the resulting equivalence with the corresponding action on the second block. Apply Lemma~\ref{lem:jatop} with the regular bimodule of that block.
\end{proof}

\subsection{The residues for the two characters}

Use $K_r=\mathrm{O}_{2r}^{\epsilon}(q)$, increasing the rank
by adjoining hyperbolic planes. Write $\delta$ for the
determinant, $\zeta$ for the quadratic character of
$\FF_q^\times$ and $\theta$ for the character of $K_r$
given by the spinor norm. Thus on a reflection in a vector
$v$, $\theta$ is $\zeta$ evaluated at the value of the
quadratic form on $v$, so it is compatible with orthogonal
sums. On the general linear group acting on a totally
isotropic space and its dual it is $\zeta\circ\det$.
At rank $0$ use the trivial group.
Keep $h=\operatorname{ord}_p(q^2)$ and $L=(q^{2h}-1)_p$.

First consider a block $b$ of $K_n$ with nontrivial
abelian defect group covering a block of the special
orthogonal group whose semisimple label has square $1$.
Consider all operations fixing $b$, composing
with an inner automorphism to fix its defect group as well.
Allow products of field automorphisms, similarities, powers
of $\Frob$ and twists by $\delta$ and $\theta$. For the
trivial character on the scalar factor of the stabiliser
of a singular line use the functors of
Section~\ref{gr:11.11}. For the quadratic character
twist by $\theta$ at both ranks, including the
adjunctions, as in Section~\ref{sec:bccolorb}. Denote the two families of functors
by superscripts $+,-$ corresponding to $1,\zeta$, respectively.
The crossing $T^-$ includes
$\theta(s)=\zeta(-1)$ on the permutation matrix
interchanging the two axes and their duals. At rank $r$
before induction the unipotent radical has order $q^{2r}$.
With $X_{r+1}=q^r a_r x a_r$ for the trivial character
this gives $u=1$ in \eqref{eq:bccratio}. The second
dot is obtained by twisting and includes $\theta(x)$.

Apply the commutation argument at the start of
Section~\ref{sec:bccolorb}. The ratio of successive dot
coefficients is still $q$ and the factor $\theta(x)$ occurs
for $X^-$. The exchange on a singular plane and its reverse
therefore intertwine the dots and the internal crossings
as there. In the mate for distinct characters the two
linear characters again exclude equal and opposite lines.
Distinct perpendicular lines give a single orbit under
the full group even when they span a maximal totally
singular plane. For a quotient of dimension $0$ the
group is trivial. Thus the same arguments with mates and
divided powers give commutation before projection onto the blocks.
An ordinary edge for one character preserves all the eigenvalues
of the other dot on addable and removable boxes.

For the ordinary characters with label of square $1$ use
Li, Shan and Zhang~\cite[Proposition~4.1, Theorem~4.4(3) and
\S4.1.8]{ar231115229}. There are two symbols for full
even-dimensional orthogonal groups, with the empty symbol
allowed. For $\chi\in\{1,\zeta\}$ induction with $\chi$ adds
a $1$-hook to the corresponding symbol. Use the degrees for
the full groups, with the two orders of a nondegenerate
symbol and the induced degree for a nonempty degenerate
symbol. For each $\chi$ the ordinary calculation of
Section~\ref{sec:bccolor} gives charges $(t,-t)$ up to
numbering the two directions and simultaneous change of sign.
Indeed this is the even orthogonal case with $u=1$ and the other symbol
fixed. By the degree formula in Jordan decomposition for
the full group, after division by the parts of the group
orders prime to the defining characteristic the other
factor cancels in the ratio. This includes the first step
from an empty symbol, for which the order and degree are $1$.
Consequently \eqref{eq:bccpoles} and \eqref{eq:bccdegree}
hold separately for both symbols. For each symbol the
branching graph is the product of two copies of the graph
of partitions. As in Section~\ref{sec:bcoddcolor}, the
horizontal and vertical second additions distinguish a
partition from its transpose. Interchanging the initial
directions where their lengths agree just negates the dots.

Take a maximal pair $(P,e)$ of $b$. The calculation under
\emph{The inertial quotient and the normaliser block}
in Section~\ref{gr:12.15} gives
\[
 \begin{split}
 &j=j_1+j_\zeta,\quad j_1,j_\zeta<p,\quad P=C_L^j,\quad
                  m=n-hj,\\
 &\Cent_{K_n}(P)=T^j\times K_m,\qquad
                   |T|=q^h-(-1)^{d+1}.
 \end{split}
\]
Use the actual sign on the fixed space for $K_m$.
On the factors $T$ the characters are trivial on $j_1$
factors and quadratic on $j_\zeta$ factors. There is a
character $\rho$ of defect $0$ on $K_m$ with label of
square $1$ on restriction to the special orthogonal
group. In that group the hook bound and the rotation
argument of the cited calculation apply to any label of
square $1$, with zero dimensions allowed for either
eigenspace. In the full group only the factor on the
fixed space changes since each $T$ has determinant $1$.
Use the index prime to $p$ to relate the maximal pairs, or
project the image under the Brauer map of the sum of the covered blocks
onto the chosen block. Permutations of factors $T$ with
the same character fix the block of the centraliser.
This gives the two separate bounds since the inertial
quotient has order prime to $p$. These arguments require no lower
bound on $m$, and at $m=0$ take $\rho=1$.

The argument with graphs in Section~\ref{sec:bccolorb}
applies for both characters. Every $P$-stable line is
fixed pointwise. The isometries of the perpendicular
quotients fixed by the graph intertwine the actions on
the orthogonal complement of the fixed space. All
isometries are available in the full group.
In the sum over opposite lines for $X^+$ the coefficient
is $q^r/q^{2r}=q^{-r}$. Thus increasing the rank by $hj$
multiplies this coefficient by $q^{-hj}$. The same holds for
$X^-$ by twisting, since the twists on $T^j$ cancel on the
two sides of the bimodule. The arguments there with paths
from a line to itself and with divided powers give the
reflections in the whole group with this common change of
residue. They preserve the characters on $T^j$ and send
$\rho$ to the corresponding character of defect $0$ on
the new fixed space. The equivalences are splendid by the
argument with permutation modules on lines and their
integral direct summands.

\subsection{An invariant sequence of reflections}

Represent a field automorphism by a semisimilarity,
using the same multiplier $c$ at all ranks, and acting
on the two axes of each added plane by $c,1$ after
the field automorphism. The even-dimensional form and its scaled
field transform have the same discriminant, so such
choices exist also for the successive fixed spaces. Changing
a choice by an isometry changes the group automorphism by
an inner automorphism. The actions on pairs of a sign and a residue are
\[
 \begin{array}{c|cc}
   & (+,i)&(-,i)\\ \hline
 \delta & (+,-i)&(-,-i)\\
 \theta & (-,i)&(+,i)\\
 \text{similarity of multiplier }c &(+,i)&(-,\zeta(c)i).
 \end{array}
\]
Indeed the exchange $x$ of opposite lines has determinant $-1$,
the crossing has determinant $1$, and a similarity
changes $\theta$ by $\delta$ for nonsquare multiplier,
by its action on reflecting vectors. From the description by lines, $X^+$ and $T^+$ are unchanged by a similarity. These formulas preserve the adjunctions,
normalised dots and repeated crossings at the corresponding residues. The ordinary values in question are rational,
and their residues are in $\FF_p^\times$. Thus powers of $\Frob$ do not alter this table.

Take the subgroup of signed permutations of $\{+,-\}$
induced by all the combined operations fixing $b$.
After composition with an inner automorphism each such operation fixes
the maximal pair, hence preserves $\rho$ on the fixed space
with the indicated restricted characters and power of $\Frob$.
In fact the centraliser splits as above, and the lift of
defect $0$ on the fixed factor is unique. Up to an isometry,
the semisimilarity there has the same multiplier and field
automorphism.
Consequently the two functions $B_\rho$ in characteristic $0$ transform according to the table. For
an empty fixed space the same statement follows from
the two empty symbols. By the pole argument in
Section~\ref{sec:bccolorb}, the occupied positions with signs
transform by the same rule. Indeed after absorbing the sign
into the entries, both applications of \eqref{eq:bccpoles} use
$2c$ entries for the same large shift $c$, since both total
charges are zero. In particular if a signed permutation fixes
one character and negates its dot, the two rows coincide.

For even $d=2h$, both pairs of rows have no removable
$h$-cohook by \eqref{eq:bccdegree}. For each orbit on the two characters choose a sequence taking a representative to
initial rows by the even orthogonal calculation in
Section~\ref{sec:bccolor}. When the stabiliser can
negate its dots use the sequence for equal rows with paired
residues $i,-i$. These are nonadjacent since $h>1$.
For a second character in that orbit use the same
reflections, with the change of sign if required. At each
step apply the reflections for an entire orbit of pairs
of signs and residues. They commute up to isomorphism by
nonadjacency for a fixed character and commutation between the two families.
This procedure is well defined independently of the
chosen signed permutation to the second character. Indeed
two choices differing by a sign use the same paired
step. By preservation of the eigenvalues of the other dot, each step has the required effect on occupied positions for both characters. The common factor $q^{-hj}$ on residues in the larger group does not change the permutation rule. At the
end the two symbol ranks are $t_i^2$ with $2t_i\le h$.
Thus the new rank on the fixed space is at most $h^2/2<ph$.

For odd $d=h$ the rows for both characters are $h$-cores.
On a representative of each orbit use the translations of
Section~\ref{sec:bcoddcolor}, with $j$ factors $T$, and
transport the reflections as above. Pair opposite residues
when necessary. They now lie on disjoint cycles. Thus after
a common shift each runner has at least $j$ beads and successive
counts increase by at least $j-1$ along each row. The difference
of the two count vectors has range greater than $4jh$, except
when a required sign symmetry gives equal vectors. Choose the
translations large enough for positive rank on the fixed space.

In both cases this gives a splendid equivalence from $b$ to a block $c$ of a full orthogonal group, invariant under all the specified actions and the corresponding actions on $c$. Indeed each action permutes the reflections within each simultaneous step. The isomorphisms
interchanging them apply before projection onto the blocks at the two ends, and the bijection of blocks is unique. This is
an assertion on the isomorphism class only. In
particular there is no need for compatibility among the chosen
isomorphisms interchanging reflections for different characters.

\subsection{The blocks of the resulting orthogonal groups}

Keep $n,m$ for the new ranks. First suppose $d=2h$.
Take a block of $\Omega_{2n}^{\epsilon}(q)$ under $c$
with the same defect group. Its lift to the spin group
has the same orbits of nontrivial weights and the same rank on the fixed space. Apply
Theorem~\ref{th:bcdirect}(1) and take the quotient by the central kernel of order $2$. All the group automorphisms
needed on this block are standard, including conjugation
by an arbitrary isometry and the action of a similarity.
For $c$ use the equivalence for the inertia group and
Lemma~\ref{lem:dsqtwists}(2). The index divides $4$
and the characters $\delta,\theta$ are trivial on the
smaller group. This gives the normalised splendid equivalence
for $c$ invariant under every combined operation fixing
$c$ and its defect group.

Now suppose $d=h$ odd. Let
\[
 K=K_n,\qquad A=\mathrm{GL}_h(q),\qquad
 D=A^j\times K_m .
\]
Take the ordered product $f$ of the linear blocks
$f_\chi$ of Section~\ref{sec:bcoddcolor} with the block
of defect $0$ containing the new $\rho$. Thus
$\br_P(f)=e$ for the resulting block $e$ of the centraliser.
In particular $\Cent_K(P)\le D$. Use the bimodule $Y$ obtained
by the successive inductions of that section, with each
intermediate block projection determined by the chosen
characters on the tori and $\rho$. Then
\begin{equation}\label{eq:dsqbound}
          \dim_k\End_{kK}Y\le
                   2^j j_1! j_\zeta!\dim_k kDf .
\end{equation}
To apply \eqref{eq:bcoddbound}, note that the ordinary characters on the linear factors are the same hooks and the same pairs of dual cuspidal characters as there.
Interchanging the two halves of one pair is possible
in the full orthogonal group without acting on the fixed
space. Hence in ordinary induction it suffices to choose one
representative of each pair of dual cuspidal characters.
Grouping these characters by induction in the general linear group gives the
irreducible labels $[\xi,\lambda]$ of that section,
now with $\lambda$ on the full even-dimensional orthogonal
group. The same Mackey argument applies. Inverting a
factor requires a dual among the chosen characters. A cuspidal character occurring on the group at the preceding rank requires a nontrivial
semisimple $p$-part in a linear factor of a restriction
of $\lambda$, excluded by the label of square $1$. This
last check can also be made by restriction to the
special orthogonal group, using both orbits of maximal
totally singular spaces if the remaining space is zero.
The parabolic subgroup of the full orthogonal group
contains the entire isometry group of the original space.
Thus no second orbit contributes to the term for the
identity double coset.

For fixed $\xi$ the branching graphs for induction on a
line have no extra edges on restriction since $h>1$ and the cuspidal
characters of $\mathrm{GL}_h(q)$ have zero restriction to
any proper Levi subgroup in Harish-Chandra theory. The degrees
after division by the parts of the group orders prime
to the defining characteristic acquire a common factor
from induction in the general linear group. This holds also
for a preceding space of dimension $0$, by the order of the
parabolic subgroup in the full orthogonal group. Hence
the functions $B$ on these graphs are the same up to a
simultaneous change of sign for each $\chi$, by the initial
proportions, $u=1$ and the relative degrees for
the two second additions. At step $v$ the paths from a line
to itself give the two reduced series of $\rho$, since
$q^{hv}=1$ in $k$. The argument under \emph{Projection onto
the blocks} in Section~\ref{sec:bcoddcolor} now gives the same
runner counts, including when the two initial vectors agree.

Consequently a contributing hook adds all $h$ boxes on one row for its character $\chi$. The crossings on the last $h$ steps
are the flag operators of the type $\mathsf{A}$ Hecke algebra,
with the twist by $\zeta\circ\det$ for $\chi=\zeta$.
In particular the factor $\theta(s)$ is the one
used in Section~\ref{sec:bcoddb}. The restriction and
skew character calculation of Section~\ref{sec:bcebound}
with \cite[Lemma~9.1.5]{ar12102225} gives one bead move
on the specified runner with multiplicity $1$. Indeed the
weight is at most $j$ and successive runner counts differ
by at least $j-1$. The two ordered pairs of rows and the
cuspidal support on the linear factors recover the
multiplicities of the inducing characters from the final label. Thus
the two multinomial sums of Section~\ref{sec:bcoddcolor}
give \eqref{eq:dsqbound}.

Let $W$ be generated by $D$ and permutations and
exchanges of the pairs of dual spaces, and $I=W_f$.
The Frobenius orbit of each nontrivial weight is
distinct from that of its inverse since $h$ is odd. Thus
\[
 \Norm_K(P)\le W,\qquad W/D=C_2\wr\mathfrak{S}_j,\qquad
 W=D \Norm_W(P),\qquad |I:D|=2^j j_1!j_\zeta! .
\]
The product formula for $W$ follows by conjugacy of the
Sylow $p$-subgroups in each linear factor. Indeed
$p$ divides $q^i-1$ for $1\le i\le h$ only at $i=h$.
Each exchange can be chosen to be the identity on the
remaining space. Its determinant is unrestricted. The
argument by Green correspondence under \emph{The stabiliser
of the block of the Levi subgroup} in
Section~\ref{sec:bcoddcolor} now
gives a splendid Morita equivalence between $kKc$ and
$kW\widehat f$, where $\widehat f$ is the sum of
the distinct conjugates of $f$. Indeed $\Cent_W(P)\le D$,
$I=D \Norm_I(P)$ and $|I:D|$ is prime to $p$. The idempotent
$f$ is full in $kW\widehat f$ with corner $kIf$, without
any division by $|W:I|$. Each average over a unipotent
radical has image $1$ under the Brauer map since no two
weights on a new half are mutual inverses and the other
summands have distinct weights. Thus the argument there
for the restriction to $K\times D$ gives the same indecomposable
summand of $Y$, with Brauer construction $k\Cent_K(P)e$ at $\DD P$. Finally
\eqref{eq:dsqbound} gives the required dimension bound
$\dim kIf$, since $|I:D|=2^j j_1!j_\zeta!$.

For each combined operation fixing $c$, compose with an
inner automorphism to preserve $(P,e)$. The decomposition
into weight spaces then shows that the group automorphism
preserves $D,W$, and the combined action fixes $f$.
On $D$ the group automorphisms act on the linear factors
by field automorphisms, conjugations, permutations and possible
inverse transposes, and on the fixed space by
semisimilarities. The determinant is trivial on the linear
factors and $\theta$ restricts to $\zeta\circ\det$ there,
as required by the characters of the tori. Both twists
preserve the Green correspondent in combination with the
group automorphisms and powers of $\Frob$ whenever the
block is preserved. This follows from the induced
isomorphism of the regular block bimodule and uniqueness
of its Green correspondent.

On $D$ use identical normalised complexes for the blocks
of cyclic defect on the linear factors for $\chi=1$ and
their twists by $\zeta\circ\det$ for $\chi=\zeta$. Use the
regular bimodule of the block of $K_m$. These choices are
invariant under the indicated combined operations preserving
$f$, by Section~\ref{sec:cyclic}, including permutations
composed with twisting by $\theta$. They are invariant
also under $\Norm_I(P)$. Apply Lemma~\ref{lem:dsqtwists}(2)
to $D\lhd I$ and to the equivalence for the inertia group
in $W$. This requires the lemma with nontrivial restriction
to $D$ because of $\theta$. Part~(1) applied to the Green
correspondent now gives the normalised splendid equivalence
for $c$. Only the separate factorials $j_1!$ and $j_\zeta!$
occur in the index $|I:D|$ prime to $p$.

\begin{proof}[Proof of Theorem~\ref{th:dsq}]
In both cases apply Lemma~\ref{lem:dsqtwists}(1)
to the composite of the reflections. This gives a normalised
complex on the original full orthogonal group invariant under
all simultaneous operations stabilising the block and defect group, allowing the two
twists. At each intermediate equivalence the automorphisms may be composed with inner automorphisms to preserve the chosen defect groups.

The choice of covering block and the descent proceed as follows.
The kernel of the vector representation acts trivially on
the original block of the spin group, since its dual label
lifts to the rational special orthogonal group. Indeed
on an inducing torus the character factors through the
vector representation by duality of rational tori, as in
Section~\ref{gr:12.15}. The kernel has order $2$ so the
same holds throughout the block. This gives a block $a$
of $N=\Omega_{2n}^{\epsilon}(q)$. Take a covering block of
the special orthogonal group with the corresponding lift
$t$ or $-t$, and then a covering block $b$ of
$K=\mathrm{O}_{2n}^{\epsilon}(q)$. Both indices are prime
to $p$, so these steps preserve the action of the defect
group up to conjugacy as in that calculation.
The blocks may therefore be taken to have a common defect group $P$. Cyclic and
trivial defect already follow from Section~\ref{sec:cyclic}.

The group of linear characters of $K/N$ is generated by
$\delta,\theta$, and $\Norm_K(P)$ maps onto $K/N$. Indeed
the spinor norm is nontrivial on any one of the factors
$T$. This is a rational maximal torus on the corresponding
$2h$-space and its inverse image under the spin isogeny is a
connected torus. By Lang's theorem the image of its
rational points has index $2$ in $T$. The spinor norm is
the restriction of that on the whole space. For the other
generator take an element of determinant $-1$ normalising
$P$ on this space. At odd $d=h$ exchange the two dual
$h$-spaces by the trace pairing. At even $d=2h$ take
the $q$-power map on $\FF_{q^{2h}}$ with quadratic form
$x\mapsto\Tr_{\FF_{q^h}/\FF_q}(x^{q^h+1})$ and let $T$
act by multiplication by scalars of norm $1$ over
$\FF_{q^h}$. The $q$-power map is an isometry of
determinant $-1$ by the normal basis theorem.

Every required automorphism for $a$ extends to the full
orthogonal group by a field automorphism and a similarity,
including the graph automorphism fixing the node of the
vector representation as in the proof of
Lemma~\ref{lem:doddprojection}. Together with the power
of $\Frob$ it carries $b$ into
its orbit under $\langle\delta,\theta\rangle$. Indeed
the sum of this character orbit is in $kN$ and is
primitive among $K$-invariant central idempotents
there, since a further splitting would separate a
transitive set of blocks of $K$ into character-stable
subsets. It is therefore exactly the sum of the
$K$-conjugates of $a$. Twist by a character to fix
$b$. Lemma~\ref{lem:dsqdown} gives the assertion on
$N$. Inflation through the kernel of the vector
representation and passage to the other central quotients
for blocks trivial on the corresponding kernels are as in
Section~\ref{sec:doddq}.
\end{proof}

\section{Isolated elements for types \texorpdfstring{$\mathsf{E}_6,{}^2\mathsf{E}_6,\mathsf{E}_7$}{E6, twisted E6 and E7} at \texorpdfstring{$p=3$}{p=3}}\label{sec:e67three}

Take $p=3$ and $3\nmid q$. Consider the usual simply connected
groups and their central quotients. For these groups an
automorphism of the simple quotient lifts through the natural
cover as an inner-diagonal, field or diagram automorphism, with
products allowed. Throughout this section the exceptional
multipliers are left aside.

\begin{prop}\label{prop:e67three}
Let $b$ be a block of abelian defect in one of these groups.
If the semisimple $3'$-element of the dual group associated
with $b$ is isolated, then $b$ satisfies \eqref{eq:strong}.
\end{prop}

In type $\mathsf{E}_6$ this section determines the six ordinary characters and
their relation on $3$-regular elements using only an upper
bound on their number. The argument uses the stable equivalence
of Section~\ref{gr:15.6} in twisted type. For split type it uses
Harish-Chandra induction and a criterion for endotriviality.
In both cases the stable equivalence must be lifted to a
splendid Rickard complex whose isomorphism class is
fixed by the group $\Lambda$ in \eqref{eq:strong}.

\subsection{The lists and type \texorpdfstring{$\mathsf{E}_7$}{E7}}
The proof uses \cite[Tables 3, 4 and 10, Propositions 4.3, 5.3 and 8.3]{KM}
with the corrections of \cite[Remark 6.8 and Proposition 6.9]{KM25}. It suffices to
consider noncyclic abelian defect. In $\mathsf{E}_7$ a central kernel
has order prime to $3$. One works on the simply connected
group and takes the summand trivial on the kernel for a quotient. The same passage works in the normaliser, since
the inverse image of a defect group has a unique Sylow $3$-subgroup.
Averaging over the central kernel preserves direct summands of permutation modules, the two inverse identities and normalisation at the defect group.

In $\mathsf{E}_7$ there is no unipotent case. In cases $11,16,18$
the connected centraliser has semisimple rank $6$,
so the elements are not isolated. Case $7$ has cyclic defect. The remaining
possibilities are $4,13$ and their Ennola duals. These require
$q$ odd. Indeed the root lattices of $\mathsf{D}_6\mathsf{A}_1$ and $\mathsf{A}_3^2\mathsf{A}_1$
have indices $2$ and $4$ in the character lattice of the
adjoint dual torus, by their Cartan determinants. The semisimple element
annihilates the subsystem lattice and is nonidentity. Take $\eta=1$ if $3\mid q-1$ and $\eta=-1$ otherwise.
For either sign use the pairs of \cite[Theorems 1.2 and 1.4,
Table 4 and the Ennola convention of Section 5]{KM},
with the correction just noted. Let $b$ be one of the blocks
in question. Write $\mathbf{M},\lambda$
for the corresponding $d$-split Levi and $d$-cuspidal
character of quasi-central defect, where $d$ is the order of
$q$ modulo $3$. Let $M=\mathbf{M}^F$ and $e=b_M(\lambda)$.
The ordinary induction of $\lambda$ has nonzero degree by
\cite[Proposition~10.2.9]{DM20}, hence has a constituent
in $b$, and the two Levi subgroups are as follows.
\[
 \begin{array}{c|cc}
       &4&13\\\hline
  [\mathbf{M},\mathbf{M}]&\mathsf{D}_4&\mathsf{A}_1^2\\
  j=\dim \Zent^\circ(\mathbf{M})&3&5
 \end{array}
 \qquad P=\Zent(M)_3=(C_{(q-\eta)_3})^j .
\]
The choice of coordinates in the proof of
Lemma~\ref{lem:e67pair} is independent of the prime.
As $-w_0=1$, the action of $q^{-1}F$ on the rational
cocharacter space in these coordinates is $1$ or $-w_I$
according to the sign, so Frobenius acts on the connected
centre by $\eta q$. The component group of
the centre has order dividing two and the centre of
$[\mathbf{M},\mathbf{M}]$ is a $2$-group. Thus $P=\Zent(\mathbf{M})^F_3$ and projection
to the $3$-part of $(\mathbf{M}/[\mathbf{M},\mathbf{M}])^F$
gives a retraction onto $P$.
In the resulting product $M=P\times M_0$ the subgroup
$[\mathbf{M},\mathbf{M}]^F$ has index prime to $3$ in $M_0$.
Quasi-central defect therefore gives defect $0$ on $M_0$
by Clifford theory, and $e$ has central defect $P$.

In adjoint torus coordinates $P[3]$ represents the full
$3$-torsion of the connected Levi centre since the
connection index is $2$. Were a root $\beta$ outside the
Levi trivial on $P$, its coefficients off $I$ would all
be multiples of $3$. The lattice generated by $I,\beta$
would have index divisible by $3$ in its saturation in
the root lattice, and hence Gram determinant divisible by $9$. But in the root system generated by these roots the
components away from $\beta$ are unchanged Levi components
of determinant a power of $2$. The component containing
$\beta$ has rank at most $5$ and determinant at most $6$.
This contradicts the determinant divisibility. Thus the
connected centraliser is $\mathbf{M}$. A Weyl representative
of any further component normalises $\mathbf{M}$ and fixes
its connected centre lattice modulo $3$. A finite-order
integral matrix congruent to the identity modulo $3$ is
the identity. The pointwise stabiliser of this centre space
is $W_I$, so $\Cent_{\mathbf{G}}(P)=\mathbf{M}$.

For $\eta=1$ the Levi is split. The Harish-Chandra
series of $\lambda$ lies in $b$. Reduction and averaging over the rational
points of the unipotent radical as in Proposition~\ref{prop:e67split} give the
maximal pair $(P,e)$. Apply Corollary~\ref{cor:morecenter}
and Proposition~\ref{prop:splitpar}.
For $\eta=-1$ take $\mathbf{S}=\Zent^\circ(\mathbf{M})$ in the
second case of Theorem~\ref{th:oppdirect}. This is a
$\Phi_2$-torus, its rational points contain $P$, and the
required Mackey formula holds since $q>2$. Here the
ordinary induction determines the block, without assuming a
calculation of a maximal Brauer pair for the opposite sign. Both
arguments include diagonal and field automorphisms combined with powers of $\Frob$.

\subsection{The central quotient in type \texorpdfstring{$\mathsf{E}_6$}{E6}}
Write $\epsilon=1$ for split and $-1$ for twisted type.
By the first two paragraphs of Section~\ref{gr:15.6}, for a
nonidentity isolated semisimple $3'$-element the only centraliser type to
consider is $\mathsf{A}_5\mathsf{A}_1$. The commutator in the $\mathsf{A}_5$ factor
in case $13$ remains nontrivial in the central quotient, so no
case of noncyclic abelian defect arises. In the unipotent
series this leaves the $\mathsf{D}_4$-cuspidal pair when
$3\parallel q-\epsilon$, on the quotient $G$ by the centre
of order $3$. The defect group of the simply connected group is nonabelian of
order $27$ with centre the covering kernel. Thus the defect
group of the block $b$ on $G$ is $P=C_3^2$.

\subsection{The six ordinary characters}

Write $H$ for the rational points of the adjoint group. Then
$G\lhd H$, $\Delta=H/G=C_3$, and the unipotent characters
restrict irreducibly from $H$ to $G$. They agree on $G$ with
the descents of the unipotent characters of the simply connected
group. Composition with the central isogeny gives
the bijection on unipotent characters by \cite[Proposition~2.3.15(b)]{GM20}. The block $b$ of $G$ is fixed by
$\Delta$ since it contains such a character.

Only the following upper bound is needed from
\cite[proof of Proposition~8.4, p.~374, type $\mathsf{E}_6$, including the
Ennola dual]{KM}. Besides unipotent characters there is
at most one orbit of three constituents of the restriction
of a character of $H$. Indeed the covering block is unipotent,
and by Jordan decomposition the corresponding $3$-element
of the simply connected dual group must centralise a Levi of
type $\mathsf{D}_4$. For central elements the characters of $H$ in
the series restrict to $G$ as unipotent characters. For
noncentral elements the calculation there gives a single possible class
and a single Jordan correspondent, with three conjugate
constituents on restriction. In particular there is no need to assume that this last character occurs.

The order formula gives $|G|_3=3^9$. By
\cite[Theorem 1.1]{KM} every character in $b$ has degree
with $3$-part $3^7$. Let $t=q^4$. The unipotent degree tables
\cite[pp.~480--481]{Carter85}, also given with series labels
in \cite[Appendices~G and~H]{CEII}, leave
just the following candidates $X,Y,Z$, in order.
\[
\begin{array}{c|ccc}
 & X&Y&Z\\\hline
 \epsilon=1 &\mathsf{D}_4;1 &\mathsf{D}_4;r &\mathsf{D}_4;\mathrm{sgn}\\
 \epsilon=-1 &\phi_{8,3}'&\phi_{16,5}&\phi_{8,9}''
\end{array}
\]
Their degrees $x,y,z$ satisfy
\[
 x=\tfrac12 q^3(q-\epsilon)^4
        (q^2+\epsilon q+1)^2
        \Phi_5(\epsilon q)\Phi_9(\epsilon q),
 \qquad y=t(t+1)x,\qquad z=t^3x.
\]
For the check on the table, at $\epsilon q$ the only
cyclotomic factors present with nontrivial $3$-part are
$\Phi_1,\Phi_3,\Phi_9$, each contributing one power.
The three indicated degrees have exponents $4,2,1$.
All other degrees have valuation at most $5$, taking account
of the denominators.

\subsection{Duality on the ordinary characters}

The first ingredients are two ordinary branching computations and the
permutation of the three candidates under duality.
On ordinary characters use the alternating sum of
Harish-Chandra restriction followed by induction, over the
standard parabolic subgroups with sign $(-1)^{|J|}$ for the subset $J$
of relative simple roots. This operator preserves the kernel of restriction to $3$-regular elements. Indeed on ordinary class functions
the average over the unipotent radical at a $3$-regular
element of the Levi uses only $3$-regular elements since
the radical has order prime to $3$, and induction preserves
this vanishing.
The operator is self-adjoint. On the series in the table above
it tensors the characters of the relative Weyl group with the sign character.
Here are details of the two applications.

In split type the three characters form the ordinary series
of the cuspidal $\mathsf{D}_4$ pair. The only contributing standard
Levi subgroups contain the four nodes of this $\mathsf{D}_4$, by cuspidality
and Mackey, since there is a unique standard subsystem of
this type. The relative group is $\mathfrak{S}_3$, with the
two intermediate Levi subgroups giving the two standard subgroups
of order $2$. In twisted type the three characters belong
to the ordinary principal series, with relative group $W$
of type $\mathsf{F}_4$. In each case by the comparison theorem for Harish-Chandra induction \cite[Theorem 3.2.7]{GM20} the terms of the alternating sum on this series are restriction and induction for standard parabolic subgroups of the relative group. One can work with the simply connected group here.
For representations trivial on the central subgroup,
passage to the quotient commutes with induction and with
taking invariants under the unipotent radical. The alternating sum on the relative group is tensor
product with sign by the Coxeter complex formula. In particular
the operator interchanges $X,Z$ and fixes $Y$ in split type.

In twisted type use the ordinary calculations under
\emph{The decomposition matrix in twisted type} in
Section~\ref{gr:15.6}. These apply to the three candidates
independently of their occurrence in $b$. Number the simple
reflections $s_1,\ldots,s_4$ in chain order with parameters
$q,q,q^2,q^2$. The sign character interchanges the labels
of $X,Z$, with traces $(0,4)$ and $(0,-4)$ on $s_1,s_4$,
respectively. It fixes the unique label of degree $16$, that
of $Y$, whose values on the reflections are therefore zero.
Reading these three columns in the order $X,Y,Z$ in the
table of fixed spaces there gives dimensions $(1,0,0)$ for
$W_{234}$ and $(1,1,0)$ for $W_{124}$, where the subscripts
specify the generating simple reflections.

\subsection{Independence and the nontrivial subsection}

To check that $X^0,Y^0,Z^0$, the restrictions to $3$-regular
elements, are independent, use invariants under unipotent radicals.
For each rational parabolic the dimension of invariants of
its radical is an additive function on the Brauer character
group, since the radical has order prime to $3$. On a
reduction its value is the dimension of the ordinary space of invariants.

In split type use the parabolic with Levi of type $\mathsf{D}_4$
and either intermediate parabolic of type $\mathsf{D}_5$. In order
$X,Y,Z$, the two triples of dimensions are proportional to
\[
                     (1,2,1),\qquad(1,1+t,t).
\]
Indeed the first is given by the dimensions of the relative
Weyl characters. In the ordinary type $\mathsf{A}_2$ Hecke algebra
the common parameter $v$ of the simple generators satisfies
$vx+(v-1)y-z=0$, since the intertwining operator is
supported on a double coset other than that of $1$ and
hence has trace zero on the induced module. Here the
trivial character of the relative Weyl group corresponds
to the positive eigenvalue. Thus $v=(y+z)/(x+y)=t$.
By transitivity of induction the endomorphism algebra
for the intermediate Levi subgroup embeds in the full
endomorphism algebra, with image spanned by the identity
and this generator since the two double cosets lie in the
intermediate parabolic subgroup. The same trace
calculation in rank $1$ gives the ratio $1:t$ of the two degrees for
$\mathsf{D}_5$. Branching to this subgroup of rank $1$ gives the second
triple.

In twisted type let $R_0$ be the unipotent radical of a Borel
subgroup and $e_{R_0}$ the averaging idempotent. By the
calculation with $U_0$ in Section~\ref{gr:15.6},
$q^2 e_{R_0}\dot s_4 e_{R_0}$ acts on the ordinary invariants
as $T_{s_4}$. Its characteristic polynomial reduces and is
multiplicative in short exact sequences by exactness of
invariants. Thus the dimension of the invariants and that of the
generalised $1$-eigenspace there are additive. Their values are
\begin{equation}\label{eq:e3ranks}
                         (8,16,8),\qquad (6,8,2).
\end{equation}
Indeed $q^2$ reduces to $1$ and $-1$ stays distinct, so use
the character values $4,0,-4$ on $s_4$.
In both types the common kernel
of the two rows is spanned by $(1,-1,1)$ and $x-y+z>0$.
The total dimensions therefore prove independence.

Write $m\le3$ for the number of unipotent characters in $b$.
The orbit $T_1,T_2,T_3$ must occur. Otherwise the independent
restrictions already give $\ell(b)=k(b)$ despite positive
defect. By the commutator pairing and the subsection calculation
preceding~\eqref{e67:relation}, the inertial quotient $E\le\mathrm{SL}_2(3)$
controls fusion and acts freely on the nonzero elements of $P$.
For every nontrivial subsection the corresponding block has
one simple module and Cartan entry $9$.
Here $k(b)=m+3$, so $\ell(b)=m+3-8/|E|$.
Independence excludes $|E|\le2$.
If $|E|=4$, the two conjugacy classes of nontrivial
subsections are fixed by $\Delta$. Its generator has trace $m$
on the ordinary character space and trace $1$ on each of the
two summands corresponding to these subsections. As in
Section~\ref{gr:15.6} the decomposition into subsection spaces
is equivariant. This would give trace $m-2$ on $m+1$ Brauer
characters and fixed space of dimension $m-1$, contradicting
the $m$ fixed independent restrictions. Hence $E=Q_8$.

As in the proof of~\eqref{e67:relation}, the generalised
decomposition column for a representative of the unique
conjugacy class of nontrivial subsections is integral, has
squared norm $9$ and gives a relation on the restrictions
to $3$-regular elements. Its entries
at the $T_i$ are equal by $\Delta$-invariance and nonzero by
independence, so they have absolute value $1$. The remaining
squares sum to $6$, forcing $m=3$ and absolute values $1,1,2$.
This gives $\ell(b)=5$ and trace $2$ on the Brauer characters, so
$\Delta$ fixes two simples and cycles the other three.

In either type apply the alternating sum of Harish-Chandra restrictions followed by inductions to the column
relation and project back to the block. Projection preserves
vanishing on regular classes by the direct sum decomposition
of the Brauer character space. By self-adjointness the new
coefficients on $X,Y,Z$ are the old ones on $Z,Y,X$. Since
the relation space is a line and the coefficient at $Y$ is
nonzero, the coefficients at $X,Z$ are equal. Thus their
absolute values are $1$, and that at $Y$ is $2$. Choose the
sign with coefficient $1$ at $X$. Evaluating at the identity,
dividing by $x$ and reducing modulo $3$ shows that the coefficient
at $Y$ is $+2$, since $y/x\equiv-1$, $z/x\equiv1$ and the
three equal degrees $T_i(1)$ have the same $3$-part as $x$.
Positivity now gives
\begin{equation}\label{eq:e3relation}
                       X^0+2Y^0+Z^0=\sum_i T_i^0 .
\end{equation}
The three unipotent characters are real by their distinct
generic degrees and ordinary series. Thus the block is
self-dual. Conjugation commutes with the diagonal cycle on
the $T_i$ and fixes them too. As the restrictions span the
Brauer character space, all simple modules are self-dual.

\subsection{A full idempotent in the normaliser block}

Let $B=kGb$, $N=\Norm_G(P)$ and choose a maximal pair $(P,f)$,
with $T=\Cent_G(P)$ and $I=\Norm_G(P,f)$. In the normaliser block
a primitive idempotent $i$ of $kTf$ is full and the resulting algebra is isomorphic as a $P$-interior algebra to
\[
                      kL,\qquad L=P\rtimes Q_8 .
\]
Indeed multiplication on both sides by $f$ gives $kIf$ by
the orbit of $f$. Now use the calculation with quaternion
generators under \emph{The local algebra and the diagram
automorphism} in Section~\ref{gr:15.6}.
An element of $\mathcal{A}(G,b,P)$ preserving $(P,f)$ acts on this algebra by a semilinear automorphism, after conjugation by a unit to fix $i$. In particular it preserves dimensions
of the simple modules in these coordinates.

\subsection{A criterion for a module to be endotrivial}

\begin{lem}\label{lem:e3rigid}
Let $W$ be a $kL$-module with stable endomorphism ring $k$.
Suppose that on each subgroup of order $3$ it is a single
nonprojective indecomposable plus free modules. If
\[
             \operatorname{Ext}^1_L(W,W)=0,\qquad
             \dim\operatorname{Ext}^2_L(W,W)\le1 ,
\]
then $W$ is isomorphic in the stable category to $\Omega^a\chi$
for an integer $a$ and a linear character $\chi$ of $Q_8$.
\end{lem}

\begin{proof}
The trace splits off the scalars in $\End_k(W)$ since
$3\nmid\dim W$. Write the complement as $Y$, with the conjugation
action. It is self-dual under the trace pairing, and free on
every subgroup of order $3$ since both nonprojective
indecomposables there are endotrivial. Write $\mathrm{H}^j=\widehat{\HH}^j(P,Y)$, using Tate cohomology. By
restriction and averaging, Tate duality and the tensor identity,
\[
               (\mathrm{H}^j)^{Q_8}=0\qquad (j=0,1,2,-2).
\]
Indeed in degree $2$ the scalar summand already accounts for
one dimension, the exterior square of the natural dual in
$\HH^2(P,k)$, since $Q_8\le\mathrm{SL}_2(3)$. Degree $-2$ is
dual to degree $1$.

For an $\FF_3$-basis of $\Hom(P,\FF_3)$ let $b_1,b_2$ be
the Bocksteins in degree $2$. Every nonzero $\FF_3$-linear
combination acts invertibly from $\mathrm{H}^j$ to $\mathrm{H}^{j+2}$. Indeed
for a form with kernel $Q$ the class is represented up to
scalar by inflation of the cyclic $2$-extension with both
middle terms $k[P/Q]$. Tensoring with $Y$ makes both middle
terms projective by freeness on $Q$. The operators commute, so
decompose $\mathrm{H}^0$ into generalised eigenspaces for $b_1^{-1}b_2$.
Their eigenvalues lie outside $\FF_3$. The quaternion group
permutes these spaces by the projective action on the ratios
of the two operators. Explicitly replacing the operators by
$a b_1+b b_2,c b_1+d b_2$ replaces the ratio $R$ by
$(c+dR)/(a+bR)$.

The claim is that $-1\in Q_8$ acts trivially on $\mathrm{H}^0$. The
stabiliser of an eigenvalue contains $-1$ and is cyclic of
order $2$ or $4$. Indeed in this group of order prime to $3$, the stabiliser of a line also fixes a complementary line and is therefore abelian.
On a stabilised generalised eigenspace choose an eigenvector $b$ of the stabiliser in the span of $b_1,b_2$ which is invertible
on that space and the corresponding spaces in all degrees.
This is possible since only one line of combinations vanishes
at the eigenvalue, and the span of the operators is semisimple as a
representation of the stabiliser. The character $\theta$ on $kb$ takes $-1$ to $-1$, so it is faithful. If an eigenvector
of the stabiliser in this part of $\mathrm{H}^0$ had eigenvalue $-1$ for the central involution,
its character would be $\theta$ or $\theta^{-1}$. Multiplying
by $b$ or by its inverse gives a nonzero fixed vector for the
stabiliser in degree $2$ or $-2$. Summing over cosets gives
a nonzero $Q_8$-fixed vector there, since different summands
belong to different generalised eigenspaces. This proves the
claim.

It follows that $-1$ acts trivially on
$\underline{\End}_{kP}(W)$, including its scalar summand.
Multiplication by $g-g^{-1}$ for $g\in P$ has eigenvalue $-1$ under this involution and therefore factors through a projective. These elements generate the
augmentation ideal, since $g-g^{-1}=(g-1)(1+g^{-1})$.
Consequently every $g$ acts as the identity on $W$
in the stable category,
hence also on $W\dual\otimes W$ by the tensor identity and
on $Y$ since it is a summand.

Remove the projective $kL$-summands of $Y$ and write $Y_0$
for the self-dual remainder. Its restriction to $P$ has no
projective summands. Indeed each indecomposable of $Y_0$
is a summand of the induction of one indecomposable summand
of its restriction, necessarily nonprojective, and restriction
of that induction gives a sum of conjugates.
Write $kP=k[x_0,y_0]/(x_0^3,y_0^3)$ using two generators
minus one, and $J=(x_0,y_0)$. Then $J^4Y_0=0$, since the
socle of $kP$ acts only on free summands. Thus the $kP$-socle
of $Y_0$ is $\mathrm{H}^0$. The involution $-1$ acts trivially on it
and by self-duality also on the $kP$-head. But $J^3Y_0$ is
in the socle and is a quotient of the tensor product of
$J^3/J^4$ with that head. Since inversion acts by $-1$ on
$J/J^2$, it acts by $-1$ on $J^3/J^4$. Hence $J^3Y_0=0$.
Freeness over $k[x_0]/(x_0^3)$ gives
$y_0Y_0\subset\ker x_0^2=x_0Y_0$.
For any map $Y_0\to kP$ with image $I$, $y_0I\subset
x_0I$. This implies $I\subset (x_0,y_0)^2$. Indeed a constant
term is impossible, and in degree $2$ $y_0$ times any linear
part must be $x_0$ times a linear part. This first excludes all
$y_0$ coefficients and then all $x_0$ coefficients.
Every endomorphism through a projective now has image in
$x_0^2Y_0$. Applying this to $x_0$ contradicts freeness unless
$Y_0=0$.

Hence $W|_P$ is endotrivial. By Dade's theorem for abelian
$p$-groups \cite[Theorem~10.1]{Dade78} it is stably a syzygy of $k$.
Apply the inverse syzygy functor the corresponding number of times. Since restriction followed by induction
contains the original module as a summand, the nonprojective
indecomposable is inflated from $Q_8$. Its restriction forces
dimension $1$.
\end{proof}

\subsection{The two summands of the Harish-Chandra induced module in split type}

Now suppose $\epsilon=1$. Let $M$ be the image of the split
Levi of type $\mathsf{D}_4$, $Q$ the image of the $3$-part of its
centre, and $R$ the unipotent radical of the corresponding standard
parabolic. Thus $|Q|=3$. Then
\[
 C=\Cent_G(Q),\qquad C/M=C_3,\qquad \Norm_G(Q)/M=\mathfrak{S}_3 .
\]
Indeed the omitted nodes are $1,6$. In simple coroot
coordinates $3\omega_1^\vee$ and $3\omega_6^\vee$ are
$(4,3,5,6,4,2)$ and $(2,3,4,6,5,4)$ respectively.
Thus the cocharacters of the connected centre of the Levi subgroup in the simply connected group
are $a\omega_1^\vee+b\omega_6^\vee$ with integral $a,b$
satisfying $a\equiv b\pmod3$. The two omitted simple
roots therefore take equal values on its $3$-torsion.
The common root value is nontrivial
on a lift of a generator of $Q$ since otherwise the lift is
central. The positive roots outside the Levi have coefficients
$(1,0),(0,1),(1,1)$ on these nodes. Thus the centraliser of
the lift in the simply connected group is the Levi by connectedness, and the same
holds after multiplying the lift by a central element. Thus $\Norm_G(Q)$ normalises $M$. The split relative
Weyl group is $\mathfrak{S}_3$, and it acts by sign on $Q$ since
$w_0$ negates and interchanges the two simple root restrictions.

Let $\lambda$ be the ordinary cuspidal character on $M$ from
the pair. The quotient by $Q$ leaves a character of defect $0$.
Indeed for the Levi subgroup in the simply connected group the map from the
connected centre to the quotient by the derived group is
an isogeny of degree prime to $3$, since the derived group
has $2$-primary centre. In particular the component group of
the Levi centre also has order prime to $3$. Projection to the $3$-part of the
rational points of this quotient retracts onto the central
$3$-part.
Dividing out the centre of order $3$ of the covering group gives $M=Q\times M_0$,
where $M_0$ is the image of the kernel of this projection.
Write $\rho$ for the simple reduction of $\lambda$,
$e$ for its block. Thus $\Norm_G(Q)$ fixes $e$, and $e$ is a block of $C$ because $M$ is normal of index $3$.

Write $A_1,A_2$ for the two indecomposable summands of induction
of $\rho$ from $MR$ with $R$ trivial.
Over a splitting discrete valuation ring use the lattice
lifting $\rho$ with ordinary character $\lambda$. Over either
field the only double cosets contributing to the endomorphisms
are the six normalising ones, by ordinary cuspidality and
commutation of invariants under unipotent radicals with reduction. In fact the
whole Harish-Chandra restriction of this induction back to $M$
is six copies of the inducing representation by the Mackey
formula. The integral intertwining operators therefore give
bases before and after reduction, using on each normalising
coset an isomorphism between the two lattices. Such an
isomorphism exists by the block of defect $0$ in the quotient.

The standard generators of the ordinary Hecke algebra of
parameter $t=q^4$ remain linearly independent on reduction.
Indeed, for a simple reflection take the operator on its
double coset given by an invertible integral intertwining
operator. The coefficient of the identity in its square is
a unit. It is the number of right cosets in the double
coset, a power of $q$, times the scalar obtained by
squaring the intertwining operator and accounting for the square of the
representative, itself an isomorphism. In the standard normalisation this
coefficient is $q^4$, so rescaling is by a unit. Reduced words
likewise give unit multiples of the corresponding coset
operators by length additivity. Thus the reduced algebra is
$k\mathfrak{S}_3$. Its two primitive projectives give $A_1,A_2$,
with ordinary characters $X+Y,Y+Z$ respectively. This follows
also by the two eigenprojections of one Hecke generator, of
ranks $1,1,0$ and $0,1,1$ on the ordinary modules labelled by
$X,Y,Z$. Both summands are relatively $Q$-projective
$3$-permutation modules, since $\rho$ inflated to $MR$
is a summand of $k[MR/QR]$ by projectivity modulo $Q$.

For any simple constituent $S$ of the induction, $S^R$ is a
sum of copies of $\rho$ by exactness. The functor
$\Hom_{kM}(\rho,(-)^R)$ is exact on subquotients of sums of
the induction. Its value at $S$, if nonzero, is a simple
module for the endomorphism algebra. Indeed any nonzero map
from the induction onto $S$ gives a surjection after applying
the functor, so is a generator there. The two summands have
distinct simple heads $U,V$ respectively. Indeed two simple
quotients of one summand occurring together in its head would
give a semisimple quotient of length~$2$ of the corresponding
indecomposable projective for the endomorphism algebra. Here
each simple quotient survives under the functor by the epimorphism
from the induction. Moreover the two projectives have different
simple heads, so the two summands cannot have a common simple
quotient. In particular
$U^R=V^R=\rho$. For the action of $\Delta$ take
representatives in the rational points of the adjoint torus.
They preserve the parabolic subgroup and its unipotent
cuspidal character on $M$, hence the induced lattice.
The ordinary characters distinguish its two indecomposable
summands, so $\Delta$ fixes their reductions and the heads
$U,V$.

Denote the remaining simples by $W_i$ and their sum by $W_*$.
The two Hecke eigenprojections on ordinary restriction, or
the exact functor above applied to reductions of the ordinary
constituents, give
\[
 X^0=U+a W_*,\qquad Y^0=U+V+b_1 W_*,\qquad Z^0=V+c W_*.
\]
Indeed one may intersect the induced lattice
with the three ordinary constituents, choosing one copy of
each inside the ordinary induction. These intersections are
saturated. Thus their reductions are submodules of the modular
induction. In characteristic $0$ their $R$-invariants have multiplicities
$1,2,1$ of $\lambda$, and the two eigenvalues remain distinct.
The trivial and sign modules of the Hecke algebra stay distinct
and the module of dimension $2$ reduces with one of each.

The five restrictions $X^0,Y^0,T_i^0$ form an integral basis
by surjectivity of decomposition and the coefficient $1$ of
$Z^0$ in the relation. The $T_i^0$ have one copy each of $U,V$
by that relation and transitivity. Replace them by $T_i^0-Y^0$.
The resulting matrix on the last three positions is unimodular
and has constant row sum $a-b_1+c$. Thus this sum is $\pm1$.
If the common degree of the $W_i$ is $w$, then
\[
                    3(a-b_1+c)w=x-y+z.
\]
The right side exceeds $y$, and positivity gives $a=b_1=0$
and $c=1$. Consequently, after relabelling,
\begin{equation}\label{eq:e3dec}
 X^0=U,\qquad Y^0=U+V,\qquad
 Z^0=V+W_*,\qquad T_i^0=U+V+W_i .
\end{equation}
Both $A_i$ are self-dual, since the lifting lattice for
$\rho$ is self-dual by uniqueness and reality, and the
ordinary characters distinguish the two summands. In
particular $A_1$ has layers $U,V,U$ and $A_2$ has head and
socle $V$.

\subsection{The stable equivalence in split type}

Both $A_1$ and $A_2$ have vertex $Q$. Indeed
\[
 |G:MR|\dim\rho=x+2y+z=(1+t)(1+t+t^2)x
\]
has $3$-part $|G|_3/3$ by defect $0$ modulo $Q$. As
$x+y=(1+t+t^2)x$ and $y+z=t(x+y)$, both have this same
$3$-part. Use Green divisibility. For $U$ the claim is that
$U|_Q$ is trivial plus free, allowing multiplicities of the
trivial module, and that its Brauer quotient $U(Q)$ is simple
over $C$. The calculation with roots above gives $\Cent_R(Q)=1$.
By the Brauer permutation lemma $Q$ also acts freely on the
nontrivial irreducible characters of $R$. Indeed a class fixed
by $Q$ has a fixed element since the class size is prime to $3$.
The sum of the corresponding nontrivial isotypic components
of $U|_R$ is thus free on $Q$. What remains is $U^R=\rho$,
trivial on $Q$. It follows that $U(Q)|_M\simeq\rho$,
proving the claim.

It is therefore possible to take $Q\le P$ and $(Q,e)$ under the
maximal pair. Indeed $\br_Q(b)$ acts as the identity on
$U(Q)$, and there is just one $b$-Brauer pair at $Q$.
To see uniqueness conjugate any such pair into the maximal
pair and use the inertial quotient to send the image of a
chosen generator back to that generator. The composite
centralises $Q$. In particular $P\le C$ and
$P\cap M=Q$ since $P$ is a defect group of $e$ in $C$ and
the covered block of $M$ has defect $Q$. Thus
\[
                     kCe\simeq \operatorname{Mat}_{\dim\rho}(kP).
\]
In fact $M_0$ is characteristic in $M$ since it is the kernel of the maximal abelian $3$-quotient, as the group of rational points of the derived subgroup of the Levi has no abelian $3$-quotient and its index in $M_0$ is prime to $3$. Hence $C$ normalises $M_0$, and a generator of a
complement to $Q$ in $P$ acts on its matrix block by
conjugation by a matrix which can be scaled to have cube one.
Dividing this generator by this matrix gives the formula,
respecting the central action of $Q$.

The modules $A_i(Q)$ restrict to indecomposable projectives
over $k[C/Q]e$. Indeed they are indecomposable projectives
on $\Norm_G(Q)/Q$ by the vertex correspondence. The invariant
simple of $k[M/Q]e$ extends over $\Norm_G(Q)/Q$. For instance its
scalar obstruction lies in $\mathrm{H}^2(\mathfrak{S}_3,k^\times)=1$,
by restriction to the cyclic Sylow groups and transfer.
Thus the corresponding summand of $k[\Norm_G(Q)/Q]$ is a matrix algebra over $k\mathfrak{S}_3$,
with the restriction to $C/Q$ given by the subgroup of order
$3$. Both projective covers restrict to a single regular
module there.

Use the construction of Theorem~\ref{th:glue} with $Z=1$ and
the stabiliser of the maximal pair in $\mathcal{A}(G,b,P)$.
At a line the two centraliser blocks modulo that line are
matrix algebras over $k[P/Q]$. On the normaliser side the block
of $\Cent_N(Q)$ is the sum of the $\Cent_N(Q)$-conjugates of $f$, and
$\Cent_I(Q)=T$. Thus $f$ is a full idempotent and the corner is isomorphic to $kTf$
before reduction modulo $Q$. The block of $\Cent_N(Q)/Q$
has trivial inertial quotient, so apply
Theorem~\ref{th:cyclicstep}. Indeed over the basic algebra
$k[P/Q]$ there are just two nonprojective indecomposables,
both shifts of the simple module in the stable category. Use
Proposition~\ref{prop:realize} at the line, and conjugate to
the other lines. This gives the invertible and invariant object
$S$ of the additive quotient. Take $T_n$ of
Proposition~\ref{prop:diff} for sufficiently small $n$ and dualise to work from
$B$ to the normaliser. Denote the resulting complex by
$D$. It gives an invariant stable equivalence, including its
shift, since it has a single homology module and the stable
class of that module is determined by $S,n$. Compose with
the corner at $i$ and call the stable functor $F$ to $kL$.
Write $W=F(U)$ without projective summands.

Consider the restriction to a line. For
$M'=U,A_1,A_2$ there is a termwise isomorphism
\[
       (D\otimes_B M')(Q)
             \simeq D(\DD Q)\otimes_{kC} M'(Q).
\]
Take the representatives of $S$ supported under the maximal pair.
Thus the nonprojective summands of the terms of $D$ have
Brauer pairs conjugate to subpairs of the diagonal maximal pair.
Apply \eqref{eq:fixedtensor} with $J_1=N$, $J_2=G$ and
$J_3=1$. Every contributing embedding of $Q$ in $G$ is
conjugate in $G$ to the inclusion, since $N\le G$ and
the vertices are contained in conjugates of $\DD P$.
Here the terms on restriction to $Q$ are permutation modules.
Indeed for a permutation bimodule with such stabilisers
the nonfixed right orbits in the proof of \eqref{eq:fixedtensor}
give free modules since $|Q|=3$. Each fixed right orbit
gives a copy of $M'|_Q$, a permutation module by the
calculation above. This proves the assertion also for
summands. Multiplication by $i$ commutes
with this calculation since $i$ belongs to $kT$.

After multiplication by $i$ the right hand side of this formula uses the chosen local equivalence, reduced modulo $Q$ because
$Q$ acts trivially on $M'(Q)$. The image of $i$ is still a full primitive idempotent on
the normaliser side after reduction, since the $f$-corner
is the reduction of $kTf$ and $ikTfi\simeq kP$.
Thus after reduction and passage to this corner the local
equivalence is a Morita equivalence followed by a shift.
Indeed a tilting generator over the basic local symmetric
algebra is a sum of copies of one stalk complex.
In a minimal complex with two different extreme degrees a
map from the lowest term to the highest, nonzero modulo the
radical, gives a chain map to a nonzero shift. Every null-homotopic
map is zero modulo the radical, a contradiction to the tilting
condition. Write $s$ for the shift on modules.
For $U$ the Brauer complex therefore has just one dimension
of homology, in degree $-s$. On $Q$ choose a minimal representative of the tensor complex. Its terms are sums of trivial and free modules, and
the differential between the trivial parts is zero by
minimality. Thus one trivial summand remains and all other
terms are free. It follows by truncating off the free ends
in the singularity category that
\[
                       W|_Q\simeq k[s]\quad\text{stably}.
\]
This holds on every line by transitivity.

For $A_1,A_2$ the terms of the tensor complexes after
multiplication by $i$ are $3$-permutation modules with
vertices of order at most $3$. Indeed the diagonal vertices
for $D$ and relative $Q$-projectivity of the $A_j$ give,
on restriction to $P$, summands of sums of $k[P/R]$
with $|R|\le3$. Multiplication by $i$ takes a further
$kP$-summand, and $P$ is Sylow in $L$. Their Brauer
complexes at $Q$ have projective terms over
$\Norm_L(Q)/Q\simeq\mathfrak{S}_3$ and just one
projective indecomposable as homology in degree $-s$.
The latter assertion follows by restriction to $P/Q$,
where the homology is regular by the calculation of $A_i(Q)$.
The complexes thus split there. Minimality on the terms with
vertex $Q$ is preserved by the Brauer construction, since
maps between these summands lift from the Brauer quotients
and isomorphisms are detected there, as in
Lemma~\ref{lem:layers}. Consequently in the stable category
the two images are, in some order,
\[
       T_+[s],\ T_-[s],\qquad
       T_\pm=\Ind_{Q\rtimes\langle-1\rangle}^{L} k_\pm .
\]
Here the subscript specifies the sign on the central involution
of $Q_8$. These are the two indecomposable summands of permutation modules with vertex $Q$,
by their Brauer quotients and the fact that their restriction
to $P$ is the sum of the four modules $k[P/R]$ with $|R|=3$ with
no free summand. The images are distinct by stable equivalence.
Moreover $\Omega^2$ interchanges them, by inducing the cyclic
resolution on $Q$ with inversion, which acts by sign on its
degree-two generator.

It follows by stable equivalence and absence of projective summands that $\Omega^2 A_1=A_2$ and $\Omega^2 A_2=A_1$ up
to isomorphism. By \eqref{eq:e3dec} the projective lengths
at $U,V,W_i$ are $12,15,7$. Thus $\Omega A_1$ has length $9$
and projective cover of length $9+6=15$, so its top is $V$.
Write $C_1=\rad A_1$. In
\[
         0\to C_1\to A_1\to U\to0,\qquad
         0\to U\to C_1\to V\to0
\]
the second sequence is nonsplit. As
$\operatorname{Ext}^j_B(A_1,U)=0$ for $j=1,2$, it follows that
\[
 \operatorname{Ext}^1_B(U,U)=0,\qquad
 \dim\operatorname{Ext}^2_B(U,U)=
 \dim\operatorname{Ext}^1_B(V,U)-1\le1 .
\]
Indeed $\Hom_B(C_1,U)=0$ and the connecting map on
$\Hom_B(U,U)$ sends the identity to the nonsplit extension.
Also $\rad P_U$ surjects onto $C_1$ with kernel $\Omega A_1$,
so its head has at most two copies of $V$. Duality reverses
the extensions. Lemma~\ref{lem:e3rigid} applies to $W$. After
a common shift and a twist by a linear character on $kL$,
$F(U)=k$ stably. The combined shift on the $T_\pm$ is even
by restriction to $Q$, so still permutes these two modules.
The inclusion of $U$ into $A_1$ is nonzero in the stable
category, so $F(A_1)=T_+$.
The two triangles from $U\subset A_1$ and $V\subset A_1/U$
now give
\[
                  F(V)=\ker(T_+\longrightarrow k)/k
                        \quad\text{stably}.
\]
Indeed the first map is the constant inclusion, and the
quotient map $A_1/U\to U$ is nonzero in the stable
category and becomes the induced augmentation. Each map is
unique up to scalar.

\subsection{The stable equivalence in twisted type}

Assume $\epsilon=-1$. Use the modules $U,A_0$ of
Section~\ref{gr:15.6} under \emph{The decomposition matrix
in twisted type} and \emph{The stable equivalence}. The defect group $D$ of that
section is denoted here by $P$. By the branching multiplicities
above these are exactly the projections onto $b$ of the
permutation modules for $234,124$, with ordinary characters
$X,X+Y$. The calculation there applies with the two rows in
\eqref{eq:e3ranks} and the relation \eqref{eq:e3relation}.
In particular $U$ is simple with vertex $P$, the decomposition
matrix is \eqref{eq:e3dec}, and $A_0$ has layers $U,V,U$.

For a line $Q\le P$ write $C=\Cent_G(Q)$. As proved there the
Brauer quotient $U(Q)$ is simple, with trivial source and
vertex $P$ over $C$. The following local verification for
the stable equivalence specifies the invariant bimodule.

The source algebra of this centraliser block is $kP$ by
\cite[Theorem 1.8]{ar10041702}. Indeed its fusion on $P$ is trivial,
and for each subgroup $R\le P$ the centraliser in $C$ is
$C$ if $R\le Q$ and $T=\Cent_G(P)$ otherwise. In the first case
the simple module is $U(Q)$, of trivial source, and in
the second it is inflated from a projective simple module
modulo $P$, again of
trivial source. Also $P$ lies in every one of these
centralisers. At $P$ the source algebra is $kP$ by central
defect. Since $\Cent_E(R)=1$ for $1\ne R\le P$, these are precisely
the local conditions in \cite[Theorem 1.10 and Corollary 4.6]{ar10041702}.
Take the summand of $fkGb$ on $I\times G$ giving the stable
equivalence of Morita type as in Section~\ref{gr:15.6} under
\emph{The stable equivalence}. By the calculation there with
$kTf$ it is the unique summand of vertex $\DD P$.
The stabiliser of $(P,f)$ in $\mathcal{A}(G,b,P)$ preserves
both $fkGb$ and this vertex, so it preserves the summand up
to isomorphism.
Compose with the Morita equivalence given by the full
idempotent $f$ in the normaliser block. Induction gives
an indecomposable $3$-permutation bimodule, still of vertex
$\DD P$ since restriction contains the original summand.

After multiplication by $i$ let $F$ be the resulting
stable equivalence. This is $F_B$ of Section~\ref{gr:15.6}.
The calculation there gives $\dim iU(P)=1$ and, after a
linear character twist, $F(U)=k$ stably. The module $T_0$ of that section
is $T_+$ here, induced from the trivial module of
$Q\rtimes\langle-1\rangle$. Thus $F(A_0)=T_+$ stably, and
the same two triangles as for $A_1$ yield
$F(V)=\ker(T_+\to k)/k$ stably.

\subsection{Lifting the stable equivalences}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:e67three}]
In either type invariance holds before multiplication
by $i$. Incorporate the twist by the linear character in
the isomorphism $ikN i\simeq kL$. Let $F_0$ be the
functor on the stable categories induced by restriction
from the principal block of $\mathrm{PSL}_3(4)$,
as in Lemma~\ref{lem:psl34}. By the calculation under
\emph{Lifting the stable equivalence in twisted type} in
Section~\ref{gr:15.6}, the images $k$ and
$\ker(T_+\to k)/k$ are $F_0(U')$ and $F_0(V')$ for the
simples of degrees $1,19$. Here $T_+$ is the permutation
module on the orbit of length $12$ in the action on
projective points. In twisted type that calculation already
gives a bijection on all five simples under $F_0^{-1}F$.

The argument for the other three simple modules there
uses only the stable equivalence, the two simple images,
self-duality of the simples and the common Cartan matrix.
It applies also in split type, since \eqref{eq:e3dec} gives
the same matrix in the order $U,V,W_1,W_2,W_3$. In detail,
write $M$ for the image of $W_i$ without projective summands.
Since there are no nonzero morphisms between $M$ and either
of $U',V'$ in either direction in the stable category, the head and socle of
$M$ involve only the three simples of degree $15$. The bounds
from the hearts and the second layer of the projective cover
in that argument force a
nonsimple image to have head and socle of length $2$ with
a single copy of $V'$ between them. Its dimension would
be $79$, whereas the Cartan relation $[W_i]=6[U]$ in the
stable Grothendieck group forces dimension $6$ modulo $9$.
This proves the same bijection in both types.

It remains to check invariance under the stabiliser in $\mathcal{A}(G,b,P)$. The stable images
in the corner, with the shift and algebra isomorphism just used,
are the five of Lemma~\ref{lem:psl34}. The collection lifting
them there is invariant under the induced semilinear automorphisms.
Indeed these preserve the set of images in the stable
category. Only the image of $U$ is isomorphic
there to a simple module, namely the trivial module. The
automorphisms also fix the unique simple module of
dimension $2$ since they preserve dimensions. These
are exactly the strata needed for that lemma. Pull back by the
Morita equivalence with the corner and undo the common shift.
This gives an invariant simple-minded collection lifting the
stable images for the original stable equivalence.

In twisted type apply Corollary~\ref{cor:green}. In split type
$D$ before the corner represents $M_n\dual\langle -n\rangle$
in the notation of Proposition~\ref{prop:diff}. Translate the
collection by $\langle n\rangle$ and apply
Proposition~\ref{prop:realize}. In both cases normalise
the splendid Rickard complex at the maximal pair by
Lemma~\ref{lem:top}.
The normaliser of $P$ acts transitively on the blocks $f$ at maximal pairs $(P,f)$. Hence invariance holds under $\mathcal{A}(G,b,P)$, since conjugating back to $f$ changes both sides only by inner automorphisms.
\end{proof}

\clearpage

\part{Sporadic groups and exceptional covering groups}

\section{Images of simple modules in characteristic \texorpdfstring{$5$}{5}}\label{sec:five}

\begin{lem}\label{lem:firstepi}
Let $D$ be a symmetric algebra. Let $d:X\to V$ and $d':X'\to V'$ be surjections of finite $D$-modules with $X\iso X'$, $V\iso V'$ and with no nonzero projective summand in $V,V'$. If the two maps are isomorphic in the stable category, then they are isomorphic as maps of modules.
\end{lem}
\begin{proof}
For modules without projective summands the maps factoring through
projectives lie in the radical. Thus the given isomorphism of the
targets in the stable category lifts to an isomorphism. Use it to
take the same target. Split off the projective parts of the kernels
from the domains using injectivity. On the remaining summands choose
a map of domains representing the given isomorphism in the stable
category. The difference between the two maps to the target factors
through a projective. Hence it lifts through $d'$ by a map factoring
through the same projective. Subtract this lift from the chosen map
of domains. Do the same with the inverse in the stable category.
Each composite $u$ satisfies $du=d$ or $d'u=d'$ and induces the identity
in the stable category. For large $r$, $\ker(u^r)$ is a direct summand
by Fitting's lemma. It is projective since its identity factors through
a projective, and is contained in the kernel of the surjection, hence
zero. This gives an isomorphism on the remaining summands.
The removed summands are isomorphic by cancellation.
\end{proof}

\subsection{The principal blocks of \texorpdfstring{$\mathrm{PSU}_3(4)$ and $\mathrm{Sp}_4(4)$}{PSU3(4) and Sp4(4)}}
\begin{prop}\label{prop:hollow}
Let $p=5$, let $G$ be $\mathrm{PSU}_3(4)$ or $\mathrm{Sp}_4(4)$ and let $b$ be the principal block with defect group $P$. Then $b$ satisfies~\eqref{eq:strong} for $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
Work with right modules as in~\cite[Sections~2, 3 and~4.2 and Appendices~A--D]{Holl03}. Write $C$ for Holloway's complex inducing a splendid stable equivalence and $X_i$ for the complexes representing the images of the simple modules. The argument relies on the orthogonality, generation and isomorphisms in the singularity category established there. In both cases $P=C_5^2$ and $H=\Norm_G(P)=P\rtimes E$, where $E$ is $\mathfrak{S}_3$ or $D_8$, respectively, acting faithfully.

First establish invariance of $C$ in the homotopy category
of the additive quotient by projective bimodules, using
Theorem~\ref{th:glue} with $Z=1$. The term in degree $0$
is $bkGc$, where $c$ is the Brauer correspondent of $b$.
At $\DD P$ it gives the regular bimodule with its natural action.
By~\cite[Section~3]{Holl03} the term in degree $-1$ is a sum
of modules induced from the normalisers of $\DD Q$ for
subgroups $Q\le P$ of order $5$. Only the summand for the orbit
of $Q$ can contribute at $\DD Q$. Choosing $Q$ as representative,
a coset $g\Norm_{G\times H}(\DD Q)$ can contribute only if
$g^{-1}(\DD Q)g$ lies in $\DD Q$, since $\DD Q$ is a vertex
of the inducing module and is normal in the inducing subgroup.
Thus $g$ normalises $\DD Q$, and this recovers the local term and
differential. This applies separately to the two orbits with
$\Cent_G(Q)\ne \Cent_H(Q)$ for $\mathrm{Sp}_4(4)$.

At each such $Q$ with unequal centralisers the Brauer construction is the tensor product of the regular bimodule of $kQ$ and a Rickard complex concentrated in degrees $-1,0$ for the principal blocks of $\mathfrak{A}_5$ and $D_{10}$. Its terms are the group algebra of $\mathfrak{A}_5$ multiplied on the two sides by the respective block idempotents and the external product of the two projective covers of the nontrivial simple modules, with one dualised. They are determined by the inclusion and preserved by the action. Indeed the complementary factors $\mathfrak{A}_5,D_{10}$ have no nontrivial homomorphisms to $Q$ and the trivial simple modules are distinguished. For the other subgroups the centralisers agree and the resulting bimodule is regular. At each subgroup of $P$ the corresponding block of the centraliser is unique by extension to a maximal Brauer pair and conjugacy of the Sylow subgroups within the centraliser, since $P$ is abelian. All vertices are contained in conjugates of $\DD P$.

By the argument with open orbits in Section~\ref{sec:tests},
a Rickard complex concentrated in degrees $-1,0$ with specified
terms is unique up to isomorphism. Thus the action preserves
the local complexes as a family. They satisfy~\eqref{eq:transloc}
by transitivity of the Brauer construction and are normalised by
the calculation at $\DD P$. The uniqueness of the blocks and the
vertex condition above give the required support on Brauer pairs.
Uniqueness in Theorem~\ref{th:glue} now proves the asserted
invariance of $C$.

Write $S_i$ for the simple modules of the block of $G$ and $P_j$ for the projective covers for $H$ in Holloway's numbering. In degree $0$ the complex $X_i$ has the Green correspondent of $S_i$. Its nonprojective summands in degree $-1$ come from the subgroups of order $5$ and all lower terms are projective. Modulo projectives these last two terms and their differential give the image of $S_i\otimes C$ by~\cite[(4.5)]{Holl03}. The differential is radical in the stable category since the Green correspondents have vertex $P$ by the dimensions in~\cite[Tables~1 and~4]{Holl03} and the summands in degree $-1$ have smaller vertices. Thus whenever the action takes $S_i$ to $S_j$, it takes the map in degree $-1$ of $X_i$ to that of $X_j$ up to isomorphism in the stable category. Indeed a homotopy equivalence between minimal complexes over the stable category is an isomorphism in each degree.

The calculations in~\cite[Appendix~C, p.~127]{Holl03} give the following table of the projective summands in degrees $-1,-2,\ldots$ in this order. Write $j$ for $P_j$, $+$ for direct sum and $0$ for the zero module. For both groups $X_1=k$.
\[
\begin{array}{c|c|c}
 i & \mathrm{PSU}_3(4)&\mathrm{Sp}_4(4)\\ \hline
 2 &(0,3)&(3,2+3+4,5)\\
 3 &(0,2+2,2)&(4,5,2)\\
 4 & &(2,5,4)\\
 5 & &(5,3+5,3+3,3)
\end{array}
\]
For the first group the dimensions $1,12,39$ are distinct and the trivial module, the sign module and the module of dimension $2$ for $E$ are distinguished. For the second group the only possible nontrivial permutation of the $S_i$ is $(3\ 4)$, by the dimensions $1,18,33,33,153$. By~\cite[Appendix~A]{Holl03} the Green correspondents for $3,4$ have heads $4,2$, respectively. Thus the same element interchanges $2,4$ for $H$ exactly when it interchanges $3,4$ for $G$. Of the remaining simple modules for $H$, one is trivial, one has dimension $2$ and only one is nontrivial of dimension $1$. Consequently the action preserves these projective summands with their multiplicities in the corresponding complexes.

For $i>1$ the differential in degree $-1$ is onto by~\cite[Appendix~D]{Holl03}. The domains now agree up to isomorphism and Lemma~\ref{lem:firstepi} gives an isomorphism through degree $-1$. For $j\ge2$ no composition factor of the head of $Q'=X_i^{-j}$ occurs in $\HH^{-j+1}(X_i)$ by the same appendix. Indeed the only nonzero intermediate cohomology modules are trivial. Thus the differential maps onto the sum of the images of all maps from $Q'$ to the cycles in the next degree, since every such map lifts through the differential. Two epimorphisms from $Q'$ to this sum differ by an automorphism of $Q'$ by uniqueness of projective covers. This proves invariance of the collection.

In the triangle~\cite[(4.5)]{Holl03} the map from
$S_i\otimes_{kGb}C$ to $X_i$ has cone isomorphic to a bounded complex of projectives.
By the argument following Corollary~\ref{cor:green} with $Z=1$,
take $C\iso M_n[-n]$ in the singularity category as in
Proposition~\ref{prop:diff}. Thus $X_i\dual[-n]$ lift the
images of the simple left modules under $M_n\dual$.
They form a simple-minded collection preserved by the action.
Proposition~\ref{prop:realize} gives a splendid Rickard complex
fixed up to isomorphism and with the action at $\DD P$
inherited from $C$.
\end{proof}

\subsection{The Hall--Janko group and its double cover}\label{sec:j2}

\begin{prop}\label{prop:j2}
Let $p=5$. Let $b$ be the principal block of $G=J_2$ or the faithful block of full defect of $G=2.J_2$. Let $P$ be a defect group of $b$. Then $b$ satisfies~\eqref{eq:strong} for $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
Set $H=\Norm_G(P)$, $Z_0=\Zent(G)$,
$A=kGb$, $B=kHc$ and $\Gamma=\mathcal{A}(G,b,P)$. As in
\cite[Sections 2--4]{Holl03}, work with right modules. Write $C$ for
the complex inducing the splendid stable equivalence of~\cite[Section~3]{Holl03} and $X_i$ for the complexes of~\cite[Appendix~C]{Holl03}. The aim is to establish invariance of the objects $X_i$ in the derived category,
including the cases singled out in~\cite[Section~4.3]{Holl03}.
Here $P=C_5^2$, $\Cent_G(P)=P\times Z_0$ and
$H/Z_0=P\rtimes E$ with $E=C_2\times\mathfrak{S}_3$.
By the calculation of the normaliser in Section~\ref{gr:17.7.3}, modulo inner automorphisms by $H$ the outer automorphism acts on $H/Z_0$ by $2I$ on $P$ and the identity on $E$. In the double cover the linear character of $H$ faithful on $Z_0$ used there extends to the larger normaliser. Hence the outer automorphism fixes it. Its restriction to $H$ has order $4$ by the ordinary table \texttt{2.J2M8} in~\cite{CTblLib}, so its values on $H$ belong to $\FF_5$. Twisting by this character gives a bijection between the simple modules of $B$ and those of $E$ compatibly with both actions. Thus $\Gamma$ fixes each simple $B$-module since $E$ is split over $\FF_5$. It fixes the simple $A$-modules $S_i$ by their respective dimensions
\[
 (1,14,21,41,85,189),\qquad (6,14,56,64,190,202)
\]
in~\cite[Tables 2 and 3]{Holl03}.

Apply Theorem~\ref{th:glue} with $Z=1$ as for Proposition~\ref{prop:hollow}. There is a unique block $e$ of $\Cent_G(P)$ with the given central character. At each $Q\le P$ the corresponding block is unique as well, by extending the pair and conjugating Sylow subgroups in $\Cent_G(Q)$. The same applies to the normaliser. The term $bkGc$ in degree $0$ gives $k\Cent_G(P)e$ at $\DD P$ with its natural action. The vertices in degree $-1$ have order $5$. By~\cite[Section~3, pp.~112--114]{Holl03} the only $Q$ of order $5$ up to $H$-conjugacy with unequal centralisers has
\[
 \Cent_G(Q)=Q\times K,\qquad \Cent_H(Q)=Q\times L,\qquad
 (K,L)=(\mathfrak{A}_5,D_{10})\ \text{or}\
 (\mathrm{SL}_2(5),C_5\rtimes C_4).
\]
For the other subgroups of order $5$ the Brauer construction gives the regular bimodule. For this $Q$ it gives the regular bimodule of $kQ$ tensored with a Rickard complex for the indicated blocks of $K,L$ in degrees $-1,0$. In degree $0$ the term gives restriction followed by the block projections. The other term is the external product of the projective covers specified in~\cite[p.~113]{Holl03}, with one dualised. In the principal case these cover the two nontrivial simple modules, one on each side. In the faithful case they cover the unique simple module of dimension $4$ of $K$ and the head of its restriction to $L$. The factors $K,L$ are intrinsic since neither admits a nontrivial homomorphism to $Q$. Thus the action preserves the terms. The argument with open orbits in Section~\ref{sec:tests} gives invariance of these complexes. Their compatibility follows from their construction from $C$. All Brauer pairs of the terms lie under conjugates of the maximal Brauer pair at $\DD P$ by~\cite[Section~3]{Holl03} and uniqueness of the blocks at each subgroup. Hence $C$ is $\Gamma$-invariant up to homotopy in the additive quotient by projective bimodules.
By~\cite[Theorem~4.4, Corollary~4.5 and Section~4.2]{Holl03} there
is a splendid tilting complex $X$ with $S_i\otimes_A X\hs X_i$
in the homotopy category. Moreover~\cite[(4.5)]{Holl03} gives an isomorphism of
$X_i$ with $S_i\otimes_A C$ in the homotopy category over the
stable module category. Thus $\Gamma$ fixes $X_i$ in the latter category. Its only possible nonzero terms there are in degrees $-1,0$. In degree $0$ the Green correspondent of $S_i$ is fixed. Consequently $\Gamma$ preserves the isomorphism class of the map between these terms in the stable category. Indeed the minimal complexes are isomorphic. After cancelling their degree $0$ terms, the remaining terms in degree $0$ are isomorphic. They determine the contractible summands, each concentrated in degrees $-1,0$ with differential an isomorphism. This proves invariance of the nonprojective part in degree $-1$. All indecomposable projective summands in~\cite[Appendix~C]{Holl03} are individually fixed. Except for $X_1=k$ in the principal block, the differential in degree $-1$ is onto by~\cite[Appendix~D]{Holl03}. Thus Lemma~\ref{lem:firstepi} gives invariance of the map as a map of modules.

Proceed downwards through the remaining terms, all projective.
Given the part above degree $n\le-2$, the image of $d^n$ is
determined if
\[
                 \Hom_B(X_i^n,\HH^{n+1}(X_i))=0 .
\]
Indeed it is the sum of the images of all maps from $X_i^n$ to
$\ker d^{n+1}$. The epimorphism onto this sum is unique up to
automorphisms of the domain. By~\cite[Section~4.3, p.~122]{Holl03}
the exceptions $(i,n)$ are $(6,-4)$ in the principal
case and $(6,-2),(3,-3),(3,-4)$ in the faithful case.

For $i=6$ in both cases the exception concerns the leftmost
term $U=X_i^m$. Fix the subcomplex $T$ in degrees above $m$.
The possible maps form the vector space $\Hom_B(U,\ker d_T^{m+1})$.
Extending such a map by zero on $T$ gives a cycle of degree $1$ in
the endomorphism complex of $X_i$. It is
a boundary, since
\[
 \Hom_{K^b(\mathrm{mod}\text{-}B)}(X_i,X_i[1])
 \iso \Hom_{K^b(\mathrm{mod}\text{-}A)}(S_i,S_i[1])=0
\]
by the equivalence of homotopy categories induced by $X$. The endomorphism of degree $0$ giving this boundary restricts on $T$ to a chain endomorphism. Thus the differential of the orbit map for the action of $\Aut_B(U)\times\Aut_{\mathrm{Ch}}(T)$ is onto. The given map and each of its images under $\Gamma$ have open orbits. Hence these orbits coincide.

It remains to treat $X_3$ for the faithful block. Consider the following
observation. Let $\mathcal{H}$ be the heart of a bounded $t$-structure
and suppose that $\mathcal{H}$ has finite length. Let $X$ be
a simple object of $\mathcal{H}$. Suppose a group of
exact autoequivalences of the triangulated category permutes
the simple objects of $\mathcal{H}$
other than $X$ and that the orbit of $X$ is finite, up to isomorphism.
Then every element of the group fixes $X$ up to isomorphism.

Indeed, let $m$ be the largest degree of nonzero $\mathcal{H}$-cohomology
among the images of $X$, attained at $TX$. Suppose $m>0$. Every simple
quotient of $V=\HH^m_{\mathcal{H}}(TX)$ is isomorphic to $X$. Otherwise
there would be a nonzero map $TX\to TY[-m]$ for some simple $Y$ of
$\mathcal{H}$, contradicting the vanishing of $\Hom(X,Y[-m])$.
By finite length $T$ sends $\mathcal{H}$ into degrees at most $m$.
Thus $\HH^m_{\mathcal{H}}T$ is right exact on $\mathcal{H}$, and
truncating $TX$ below its highest cohomology gives
\[
 \HH^{2m}_{\mathcal{H}}(T^2X)
  \iso\HH^m_{\mathcal{H}}(TV)\twoheadrightarrow
       \HH^m_{\mathcal{H}}(TX)\ne0 .
\]
This contradicts maximality. Hence all elements and their inverses
preserve the nonpositive part of the $t$-structure, by boundedness.
They preserve $\mathcal{H}$ and therefore fix the remaining simple.

Apply this to the heart with simple objects $X_i$ given by
Holloway's equivalence, with $X=X_3$. The orbit under $\Gamma$ is
finite since a bounded complex over $\kk$ is defined over a finite
field and $\Aut(G)$ is finite.
By the triangle~\cite[(4.5)]{Holl03},
$X_i\iso S_i\otimes_A C$ in the singularity category. Apply
the argument following Corollary~\ref{cor:green} with $Z=1$,
as in Proposition~\ref{prop:hollow}. The action preserves the
collection $X_i\dual[-n]$ for $M_n\dual$. By
Propositions~\ref{prop:diff} and~\ref{prop:realize} there is
a splendid Rickard complex fixed up to isomorphism.
Its Brauer construction at $\DD P$ is that of $C$, so its minimal
representative gives~\eqref{eq:strong}.
\end{proof}

\subsection{The Tits group}
\begin{prop}\label{prop:tits}
Let $G$ be quasisimple with simple quotient $\,{}^2F_4(2)'$. Then each block $b$ with abelian defect group $P$ satisfies~\eqref{eq:strong} for $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
The multiplier is trivial and $G^+=\Aut(G)={}^2F_4(2)$ contains $G$
with index $2$ \cite{Atlas85}. By~\cite[Theorem~3.1]{ar08073105}, every
nonprincipal block has defect $0$, the Sylow $2$- and $3$-subgroups
are nonabelian and the Sylow $13$-subgroups are cyclic. Thus by
Section~\ref{sec:cyclic} it remains to treat the principal block $b$
at $5$, with $P\iso C_5^2$. Write $N=\Norm_G(P)$ and let $c$ be its
principal block. By Section~\ref{gr:13.11} and~\cite{Atlas85},
distinct Sylow $5$-subgroups intersect trivially and $|N/P|=48$.

By~\cite[Section~3, Lemma~3.2, Corollary~3.6 and Appendices~A and~B]{ar08073105}, restriction by $bkGc$ on right modules induces a stable equivalence of Morita type. The images of the $14$ simple modules $S_i$ lift to a simple-minded collection $X_i$ for $kNc$. Each $X_i$ ends in its Green correspondent $RG_i$ in degree $0$ and has only projective terms in negative degrees. Group inversion gives the same result for left modules. The bimodule is a summand of the permutation module on $G$ with stabiliser $\DD N$ and is invariant under $\mathcal{A}(G,b,P)$. Besides inner automorphisms it suffices to consider $\Frob$ and conjugation by an element of $\Norm_{G^+}(P)\setminus N$.

Both operations act on the $S_i$ by
\[
    \pi=(2\ 3)(7\ 8)(11\ 12)(13\ 14).
\]
For conjugation this is the calculation in Section~\ref{gr:13.11}. For both actions one can use the $5$-Brauer tables of $G$ and $G^+$ in~\cite{CTblLib,GAP}. Frobenius acts on the columns of the first table by the fifth power map. Conjugation by an element outside $G$ interchanges each pair of distinct $G$-classes that fuse in $G^+$. In the order of the columns of the first table the permutations are
\[
 (13\ 14)(15\ 16)(17\ 19)(18\ 20),\qquad
 (11\ 12)(13\ 14)(15\ 16)(17\ 19)(18\ 20).
\]
Comparing rows, each interchanges just the pairs of degrees
$26,109,460,593$ within the principal block. The degrees in Robbins's
order are
\[
 1,26,26,27,27,78,109,109,351,351,460,460,593,593.
\]
For the determination of this order from the layers and the
projective summands in~\cite[Appendix~A]{ar08073105}, see
Section~\ref{gr:13.11}.

On the simple $kNc$-modules the permutation is
\[
   \tau=(3\ 5)(4\ 6)(8\ 9)(10\ 12).
\]
Indeed the argument of Section~\ref{gr:13.11} uses only the
permutation $\pi$ and the layers of the Green correspondents
in~\cite[Appendix~A]{ar08073105}, so it applies also to $\Frob$.
By the same section, using~\cite[p.~5 and Appendix~B, pp.~18--19]{ar08073105},
$\tau$ takes the projective terms of $X_i$ to those of $X_{\pi i}$
in every negative degree, and for $i\ne6$ and $j>0$,
\[
       \Hom_{kN}(X_i^{-j},\HH^{1-j}(X_i))=0.
\]
Thus the proof there by induction on $j$ gives
$\via{T}{X_i}\iso X_{\pi i}$ for $i\ne6$ and either generator $T$.

For $X_6$ the vanishing fails at $j=3$. Apply the observation in
the proof of Proposition~\ref{prop:j2} to the heart with simple
objects $X_i$ given by Robbins's equivalence. The orbit of $X_6$
is finite since the group automorphisms are finite in number and a
bounded complex over $k$ is defined over a finite field. Thus both
operations fix $X_6$ up to isomorphism.
Corollary~\ref{cor:green} now gives the assertion.
\end{proof}

\subsection{The sporadic Suzuki group and its covers}\label{sec:suzfive}
Consider pairs of equivalences of module categories, one on
each side, which are semilinear on morphisms for the same
automorphism of $k$. These may include twists by linear characters.

\begin{lem}\label{lem:suzstages}
Let $M$ give a stable equivalence of Morita type between symmetric
algebras without semisimple summands over $k$. Suppose that the given pairs of equivalences preserve $M$ modulo projective bimodules and fix the isomorphism classes of the simple modules individually on each side. Consider the following operations.
\begin{enumerate}
\item On either side replace the projective generator by a shift or
by a left or right tilting mutation at a subset of its
indecomposable summands, using minimal approximations by the
complementary summands.
\item Remove pairs of corresponding simple modules and take the induced stable
equivalence of Morita type between the algebras defined by the remaining idempotents, as in Lemma~\ref{lem:jacorner}.
\item Interchange the two sides and take the inverse stable equivalence.
\end{enumerate}
At each restriction use bimodules without projective summands.
If after finitely many such operations all the remaining simple
modules correspond, then the images of the original simple modules
in the stable category lift to a simple-minded collection
preserved by the given actions. Moreover there is a standard
derived equivalence whose bimodule complex is fixed up to
isomorphism under the actions and is isomorphic to $M$ in
the singularity category of bimodules.
\end{lem}
\begin{proof}
Work with basic algebras with the induced actions. At a change
of generator every new summand is invariant by uniqueness of
minimal approximations and their cones up to isomorphism.
Conjugate each given equivalence by the standard derived equivalence.
The resulting equivalence fixes the new indecomposable projectives
individually. It induces a Morita equivalence. Indeed, after the
scalar twist of the source algebra by the given field automorphism,
the resulting functor is a standard derived equivalence. Its bimodule complex and
the inverse have cohomology only in degree $0$, as seen on the
regular modules. In particular the new simple modules are
individually fixed. By the proof of Lemma~\ref{lem:recognition}
the composite with the stable equivalence is represented in the
singularity category by a bimodule invariant modulo projective
summands. At a restriction the representative without projective
bimodule summands is invariant by Krull--Schmidt. Up to inner
automorphisms the chosen primitive idempotents may be fixed.
Thus the resulting bimodule is invariant and the remaining simple
modules are individually fixed.

A change of generator preserves the absence of semisimple factors. Indeed a simple projective over the new symmetric algebra would give a semisimple factor and a corresponding factor with zero singularity category in the old algebra, which is self-injective. After restriction a nonzero radical endomorphism through the head and socle of each remaining indecomposable projective survives. Hence no simple projective occurs.
The stable equivalence pairs the indecomposable algebra factors. Indeed in
each block the stable category is indecomposable as a
triangulated category. Indeed the simple modules are connected
by nonzero first extensions, and every indecomposable nonprojective module
has a simple quotient. A quotient map to a simple module cannot
factor through its projective cover, since a lift to the cover
would be surjective and hence split. A component of the bimodule inducing the
zero functor on the stable category is projective. To see this tensor a minimal projective bimodule resolution with each simple module on the right. The result is exact by projectivity on that side. It is minimal since the radical of the tensor product of the algebras is the sum of the ideals given by the two radicals. The terms in positive homological degrees vanish after tensoring with every simple module since each image is projective. This proves the claim.
Thus Lemma~\ref{lem:recognition} applies factor by factor.
In Lemma~\ref{lem:jacorner} it is likewise possible to allow decomposable algebras $eDe,fLf$ by taking products of the initial standard equivalences. The proofs of Hu and Xi apply here since the algebras are symmetric with separable semisimple quotients and without semisimple summands and the rest of the proof uses just sums and minimal approximations.

Now work backwards. At the end the equivalence without projective
bimodule summands is Morita by~\cite[Theorem~2.1(ii),(iii)]{hfLinck}
applied in each pair of blocks, as in Lemma~\ref{lem:recognition}.
Taking the inverse of a standard derived equivalence preserves
invariance, and a change of generator is reversed by composing
on the appropriate side with the inverse equivalence. At a
restriction, the lift for the smaller algebras gives a collection
of images of simple modules preserved by the action. Apply
Lemmas~\ref{lem:jacorner} and~\ref{lem:recognition}. The resulting
two-sided tilting complex $W$ is invariant. Indeed any image $W'$
under the action gives the same set of images of simple modules
and the same object of the singularity category of bimodules.
Thus $W^{-1}W'$ induces a Morita equivalence, by composition series
and truncation, and its bimodule is isomorphic to the regular
bimodule modulo projective bimodules. Neither has a projective
bimodule summand. Hence they are isomorphic.
\end{proof}

Apply Corollary~\ref{cor:green} to $p$-permutation bimodules projective on both sides for two different groups and then use Lemma~\ref{lem:jatop}. For this the first assertion of the corollary suffices. Its proof with $Z=1$ uses just the identities of bimodules modulo projectives and the lift of the images of simple modules, and applies to pairs of actions as above. For character twists use the character on the left and the inverse character on the right. These twists preserve vertices since the characters are trivial on $p$-subgroups. By the same tensor identity Lemma~\ref{lem:jatop} also allows a twist on the first group provided the restricted character is used on its normaliser.

\begin{lem}\label{lem:suzreplay}
Let $p=5$, $G=\mathrm{Suz}.2$ and $H=G_2(4).2$. Write $A,B$ for their respective principal blocks, $S_i,T_j$ for the simple modules in the order of the full Brauer tables, and $P_j$ for the projective cover of $T_j$. Then the Scott module in the bimodule giving restriction from $A$ followed by projection to $B$ induces a stable equivalence of Morita type $F$. Set $W_i=F(S_i)$,
$Q=P_{26}$, $J_{12}=P_{14}$, $J_{18}=P_{16}$, $J=J_{12}\oplus J_{18}$ and $D_0=P_6\oplus Q$. Take $X_i=W_i$ in degree $0$ for $i=1,3,5,10,24,27,48$ and
\[
 X_{42}=[Q\to W_{42}],\quad
 X_i=[Q\xrightarrow{g_i}J_i\to W_i]\quad(i=12,18),\quad
 X_{34}=[Q\xrightarrow{g}J\xrightarrow{f}D_0\to W_{34}],
\]
ending in degree $0$, with projective covers as last maps and
$g=(g_i)$. The maps can be chosen so that these eleven objects
extend to a simple-minded collection lifting the images in
the stable category of the twelve simple $A$-modules.
Each $g_i$ generates $\Hom(Q,J_i)$ as a left $\End(J_i)$-module and as a right $\End(Q)$-module. With $T'=[Q\xrightarrow{g}J]$ ending in degree $0$ and $K=\Omega W_{34}$, $f$ takes values in $K$ and as a map in the homotopy category generates $\Hom(T',K)$ over $\End(T')$ on the right.
\end{lem}
\begin{proof}
Apply Section~\ref{gr:17.7.10} to the Scott module and the
eleven complexes there. The products $h_i g_i=x$ and
$(g_i h_i)g_i=g_i x$ give generation on both sides as proved
there. The calculation for $T'$ gives generation by $f$, and
the cone $X_{44}$ completes the collection.
\end{proof}

\begin{lem}\label{lem:suzcentral}
Let $p=5$. In $6.\mathrm{Suz}$ tensor with the simple module of number $62$ in the Brauer table and project from block $1$ to $29$, or from $19$ to $59$. In either case the unique indecomposable bimodule summand with vertex $\DD P$ for $P\in\operatorname{Syl}_5(6.\mathrm{Suz})$ induces a stable equivalence of Morita type. The operations of Lemma~\ref{lem:suzstages} reduce each equivalence to one with Cartan matrix $\left(\begin{smallmatrix}4&2\\2&3\end{smallmatrix}\right)$ on both sides and a simple module whose image has layers $v/u/v$, from the head downwards, where $u,v$ occur in that order in the Cartan matrix.
\end{lem}
\begin{proof}
Apply the calculation of Section~\ref{gr:17.7.11} up to the last two vertices. The module of dimension $66$ used there is a $p$-permutation module with Brauer quotient of dimension $1$ at $P$. Thus the bimodule giving the tensor product followed by projection has exactly one summand with vertex $\DD P$. The calculation at the subgroups of order $5$ gives a Morita equivalence on each of the corresponding centraliser blocks for this summand. Hence it induces the stated stable equivalence of Morita type.

For the first pair of blocks use the inverse equivalence after removing the pair $27,110$. The mutation at $28$ and the shifts and restrictions in Section~\ref{gr:17.7.11} leave the image $28/6/28$ on the vertices $6,28$. For the second pair of blocks the same calculation leaves $136/132/136$ at $37$ on the vertices $132,136$. The Cartan matrices are the stated ones. These steps use only shifts, minimal approximations and restriction after removing corresponding pairs of simple modules, as required in Lemma~\ref{lem:suzstages}.
\end{proof}

\begin{lem}\label{lem:suzdouble}
Let $p=5$, $J=2.\mathrm{Suz}.2$ and $H=2.G_2(4)$ and let $P$ be a common Sylow $5$-subgroup. The bimodule giving restriction from block $26$ followed by projection to block $14$ has two indecomposable bimodule summands with vertex $\DD P$. Each induces a stable equivalence of Morita type. After the operations of Lemma~\ref{lem:suzstages} all simple modules correspond.
\end{lem}
\begin{proof}
Use Section~\ref{ap:suz:g} of Appendix~\ref{app:suz}.
Write $S=2.\mathrm{Suz}$ and $Z=\Zent(S)$. Then $\Cent_J(P)=P\times U$,
where $U$ is abelian of order $4$ and contains $Z$. The two characters of $U$
nontrivial on $Z$ give the two summands with vertex $\DD P$. They form
one orbit under $W=\langle 2I\rangle\times\mathfrak{S}_3$, the group induced by $\Norm_J(P)$.
Their stabiliser is $E=\langle-I\rangle\times\mathfrak{S}_3$, the group induced
by $\Norm_H(P)$. For each summand the local Morita equivalences at the
subgroups of order $5$ give the asserted stable equivalence, as proved there.

Recall the operations in that proof for either summand.
The four pairs of corresponding simple modules, in the orders
of the Brauer tables, are
\[
 (58,23),\qquad(59,21),\qquad(60,22),\qquad(70,30).
\]
After their removal write $a=28$, $b=29$ on the $H$ side. The image
of $61$ is the second cosyzygy of the simple module at $a$.
Left mutation at $a$ followed by the shift $[1]$ of both summands
therefore gives a corresponding pair at $61,a$. After removing
it the image of the remaining simple module has dimension $1,7$ or $13$ over
the basic algebra. By the calculation in the same subsection it is
the simple module or one of its shifts by $\pm2,\pm4$ in the stable
category. Thus a final shift suffices. All these operations are
among those of Lemma~\ref{lem:suzstages}.
\end{proof}

\begin{prop}\label{prop:suzfive}
Let $\Sigma=\mathrm{Suz}$ and $p=5$. Then the following blocks $b$ of groups $G$ satisfy~\eqref{eq:strong} for $\mathcal{A}(G,b,P)$.
\[
 \Sigma[1],\qquad 2.\Sigma[19],\qquad
 3.\Sigma[18,19],\qquad 6.\Sigma[59,60],\qquad
 \mathrm{Co}_1[3].
\]
\end{prop}
\begin{proof}
Here $P=C_5^2$. Inflate the Suzuki blocks to $\widetilde\Sigma=6.\Sigma$. By~Section~\ref{gr:17.7.9} the blocks of full defect there for central characters of orders $1,2,3,6$ are $1,19,(29,30),(59,60)$, respectively. For a central $5'$-kernel the inverse image of $P$ has a unique Sylow $5$-subgroup. Thus on the group and its normaliser the quotient induces isomorphisms on the blocks on which the kernel acts trivially. In both directions the bimodules remain $p$-permutation and projective on both sides, as one sees by restriction to Sylow subgroups.

Let $\sigma=\Frob$ and choose $\tau$ inducing the outer automorphism and stabilising $P$ on the universal cover. By~\cite[p.~131]{Atlas85} and perfectness this suffices modulo inner automorphisms. The automorphism $\tau$ inverts the central subgroup of order $3$. In the full Brauer table of $\widetilde\Sigma$ in~\cite{CTblLib,GAP} both $\sigma$ and $\tau$ induce the same permutation of the simple modules of the six blocks. On block $1$ both act trivially and on block $19$ both act by
\[
 (37\,38)(39\,40)(41\,42)(43\,44)(52\,53)(55\,56).
\]
In each pair of interchanged blocks the columns of the following table give the corresponding indices.
\[
\begin{array}{c|rrrrrrrrrrrr}
29 &62&64&66&70&78&82&84&88&94&96&110&114\\
30 &63&65&67&71&79&85&83&89&95&97&111&115\\ \hline
59 &126&130&132&134&136&140&142&144&148&150&158&160\\
60 &127&131&133&135&137&141&143&145&149&151&159&161
\end{array}
\]
Indeed permute the columns of the Brauer table first by the fifth power map and independently by interchanging the two columns of each fibre of size $2$ of the class fusion into $6.\Sigma.2$. Comparison with the original rows gives the two permutations. The latter is the outer action since the index is $2$. The fifth power map also fixes each irreducible Brauer character of the principal blocks of $\Sigma.2$ and $G_2(4).2$. For blocks $29,59$ the stabiliser modulo inner automorphisms is generated by $\tau\sigma$ since $\tau^2$ is inner.

First consider the principal block. Use $A,B,F$ and the eleven objects of Lemma~\ref{lem:suzreplay}. Frobenius fixes the Scott module by uniqueness.

All eleven objects are fixed by $\sigma$. This follows at once for the stalks and the cover at $42$. For $12,18$ first use the isomorphisms of the projective covers and then change basis at $Q$ using generation over $\End(Q)$. For $34$ first obtain an isomorphism for $T'$ using generation over each $\End(J_i)$ independently. Since $f$ generates $\Hom(T',K)$ on the right, $X_{34}\iso\operatorname{Cone}(f)[1]$ is invariant in the derived category. Here two generators of a cyclic module over a finite dimensional algebra differ by a unit,
since the epimorphisms from the regular module split as a
projective cover and a zero map on isomorphic complements.

By Lemma~\ref{lem:recognition} there is a derived equivalence
sending the twelve simple $A$-modules to the twelve objects
constructed in Section~\ref{gr:17.7.10}. Conjugate $\sigma$
by this equivalence. Every object has finite orbit, since every
bounded complex over $\kk$ is defined over a finite field.
The conjugated action fixes eleven simple $A$-modules. By the
observation in the proof of Proposition~\ref{prop:j2} it also
fixes the remaining one. Thus $\sigma$ fixes $X_{44}$.

Theorem~\ref{th:g2} and Proposition~\ref{prop:up} give a normalised splendid Rickard complex for $B$ invariant under $\sigma$. Indeed $G_2(4)$ has index $2$ in $H$ and the group generated by $\sigma$ and the conjugations by $\Norm_H(P)$ is admissible. Apply Corollary~\ref{cor:green} and Lemma~\ref{lem:jatop} to obtain such a complex for $A$ invariant under $\sigma$.
Use the principal block idempotent $c_+$ and its twist $c_-$ by
the sign character over the principal block $b$ of $\Sigma$ in
Section~\ref{spfive:suz}.
There multiplication by $c_+$ gives an isomorphism $k\Sigma b\to A$.
On the normalisers the same argument uses the central homogeneous
unit $\br_P(c_+-c_-)$. Both isomorphisms are defined over
$\FF_5$. Restrict the two actions accordingly.
Since $\Cent_{\Sigma.2}(P)$ meets the outer coset, conjugates of subgroups of $\DD P$
in the larger product are already conjugate to them in the smaller
product, by adjusting each conjugating element by a centraliser element.
At $\DD P$ multiplication by $\br_P(c_+)$ gives an isomorphism
from the regular bimodule of the smaller centraliser block to that
of the larger one after restriction,
compatibly with conjugation by $\Norm_\Sigma(P)$. An element of
$\Norm_{\Sigma.2}(P)$ outside $\Norm_\Sigma(P)$ induces an isomorphism
with the conjugate complex by multiplication on the left and
multiplication by its inverse on the right.
This proves the principal assertion.

Next set $S=2.\Sigma$, $J=2.\Sigma.2$ and $H=2.G_2(4)$ and use the blocks $S[19],J[26],H[14]$. The idempotent $b$ of $S[19]$ remains primitive in $J$. Choose one of the two summands $M$ of Lemma~\ref{lem:suzdouble}. Both characters of $U$ above the nontrivial character of $Z$ are fixed by $\sigma$ since they have order dividing $4$. Thus $M$ is fixed by $\sigma$. The sign character $\alpha$ of $J/S$ is trivial on $H$ and interchanges the two characters of $U$. Hence twisting the $J$-action by $\alpha$ interchanges the two summands. A lift $g$ of the scalar $2I$ in the inverse image of $G_2(4).2$ normalises $H$ and interchanges the same two characters since $2I\notin E$. Conjugation by $g$ is inner on $J$ and gives the field automorphism $a$ up to inner automorphisms on $H$. Consequently $M$ is invariant under $\sigma$ and the pair $(\alpha,a)$.

On each side the six simple modules have distinct degrees. Thus both actions fix each simple module. By Lemmas~\ref{lem:suzdouble} and~\ref{lem:suzstages} there is a simple-minded collection preserved by both actions. Corollaries~\ref{cor:green} and~\ref{cor:g2replay} and Lemma~\ref{lem:jatop} give a minimal normalised splendid Rickard complex $X$ for $J[26]$ invariant under $\sigma$ and twisting both actions by sign. Here the proof uses the observation after Lemma~\ref{lem:suzstages} to allow the character $\alpha$ on $J$ and its restriction on $\Norm_J(P)$.

A Frobenius-invariant grading of $X$ is needed. Write
$N=\Norm_J(P)$, $N_0=\Norm_S(P)$ and $c=\br_P(b)$. The two algebras $kJb,kNc$ are strongly graded by $J/S$ with units in both components and even parts $kSb,kN_0c$. As in Lemma~\ref{lem:alt-grade} it is possible to choose an involution $r$ of the complex of vector spaces underlying $X$ intertwining both actions with their twists by sign.

On $X(\DD P)=k\Cent_J(P)c$ the canonical
intertwiner $s$ multiplies each group element by its sign.
The endomorphism ring of $X(\DD P)$ as a module for the normaliser of $\DD P$ is local with residue field $k$. Indeed the two summands corresponding to the two characters of $U$ have endomorphism rings $kP$ over the centralisers and simultaneous normaliser conjugation interchanges them. A commuting endomorphism has the same residue on both summands and zero residue implies nilpotence. Thus $r(\DD P)s^{-1}$ has residue $\pm1$,
since conjugation by $s$ acts trivially on the residue. Choose
$+1$ by changing the sign of $r$. This condition is independent
of the choice of isomorphism $X(\DD P)\iso k\Cent_J(P)c$ by the same argument. Any two choices $r,r'$ give isomorphic gradings since $1+r'r$ intertwines them and is a unit. Indeed its image at $\DD P$ has residue $2$, hence it cannot belong to the nilpotent radical of the local ring of chain endomorphisms of $X$. The condition is preserved by $\sigma$ since $s$ is defined over $\FF_5$.

Take the $+1$-eigenspace $X_0$ of $r$. By the proofs of Lemmas~\ref{lem:alt-grade} and~\ref{lem:alt-transfer} the adjunction maps preserve the grading and one may take the even parts of the contracting homotopies. Thus $X_0$ is a splendid Rickard complex for $S[19]$. It is fixed by $\sigma$ by the uniqueness just proved. Multiplication $x\mapsto hxh^{-1}$ gives invariance under simultaneous conjugation by $h\in N$. Apply Lemma~\ref{lem:top}.

Finally consider the blocks with central character of order $3$ or $6$.
Use the two functors given by tensor product and projection in
Lemma~\ref{lem:suzcentral}.
The table shows that $\tau\sigma$ fixes the module of degree $66$ with index $62$ and every simple module in both blocks of each comparison. Thus it fixes the specified bimodule summand by uniqueness. In each case Lemma~\ref{lem:suzcentral} gives a simple module whose image has layers $v/u/v$. As proved in Section~\ref{gr:17.7.11}, applying $\Omega$ and then left mutation at $v$ gives the simple $u$. The last algebras are $k[t]/(t^3)$ and a shift suffices for the remaining simple module. Thus Lemma~\ref{lem:suzstages} applies.

Use Corollary~\ref{cor:green} and Lemma~\ref{lem:jatop} with the preceding equivalences for the principal block and the double cover. This proves the assertion for $29,59$. Applying $\sigma$ gives the complexes for $30,60$ with their stabilisers. For the first pair take the quotient by the central subgroup of order $2$ to obtain the blocks of the triple cover. For $\mathrm{Co}_1[3]$ apply Proposition~\ref{prop:co1fivenext} below to the result for the principal block.
\end{proof}

\subsection{Block \texorpdfstring{$3$}{3} of \texorpdfstring{$\mathrm{Co}_1$}{Co1} in characteristic \texorpdfstring{$5$}{5}}\label{sec:co1fivenext}

\begin{prop}\label{prop:co1fivenext}
Let $p=5$, $G=\mathrm{Co}_1$, $H=3.\mathrm{Suz}\le G$ and $P\in\operatorname{Syl}_5(H)$. Then there is a splendid Rickard equivalence between $G[3]$ and the principal block of $H$ invariant under Frobenius. It induces the stable functor of the summand of the bimodule giving restriction followed by projection to the principal block of $H$ with vertex $\DD P$. In particular~\eqref{eq:strong} for $\mathrm{Suz}[1]$ implies~\eqref{eq:strong} for $G[3]$.
\end{prop}
\begin{proof}
Apply the calculation of Section~\ref{gr:17.7.12} and Appendix~\ref{app:conwayfive} to the summand $M$ with vertex $\DD P$ of the bimodule just described. It is unique and induces a stable equivalence of Morita type. In particular Frobenius fixes $M$. On both sides it fixes every simple module, since the degrees in each block are distinct.

The following steps in that calculation ensure invariance. The first four corresponding pairs of simple modules, given by their dimensions, are
\[
\begin{array}{c|rrrr}
 G&27300&44275&286650&1777325\\
 H&1&143&18953&11869 .
\end{array}
\]
The inverse image of the simple module of dimension $1001$ after removing these pairs is uniserial with layers $L/J/L$, where $J=9177575$ and $L=22396825$ denote the simple modules of these dimensions. The proof uses the two extensions to $3.\mathrm{Suz}.2$ and the projections to $G[3]$ of their inductions. The summand with character $\chi_{44}+\chi_{48}$ has vertex $P$ and the other summand is projective, by the values at elements of order $5$ in Section~\ref{gr:17.7.12}. Thus the calculation concerns the given stable functor of $M$.

The two left mutations at $183224625,204065775$ followed by $\Omega^2$ take $L/J/L$ to the simple at $204065775$. The remaining correspondences of simple modules in Section~\ref{gr:17.7.12} are obtained using shifts, left mutations and restriction to the remaining idempotents. The cones used there to find corresponding pairs of modules are cones of nonzero maps in one-dimensional spaces of stable homomorphisms. They do not change the equivalence. At the step with five simple modules, applying $\Omega^{-2}$ to both modules of the chosen pair likewise leaves the equivalence unchanged. At the last step the remaining modules are simple.

Thus the construction satisfies the hypotheses of Lemma~\ref{lem:suzstages}. It gives a simple-minded collection preserved by Frobenius and lifting the images of simple modules under $M$ in the stable category. Apply Corollary~\ref{cor:green} to $M$. Finally $G$ has trivial outer automorphism group by~\cite[p.~180]{Atlas85}, and simultaneous conjugation by $\Norm_G(P)$ preserves the isomorphism class. Inflate the equivalence for the principal block of $\mathrm{Suz}$ to $H$ and apply Lemma~\ref{lem:jatop}.
\end{proof}

\section{The principal block of Held at \texorpdfstring{$5$}{5}}\label{sec:he5}

Section~\ref{gr:17.7.2} determined the images of the fourteen simple modules by a perverse equivalence followed by a change of tilting complex over an idempotent subalgebra. The next step is to prove that the resulting simple-minded collection is invariant also under Frobenius.

Let $G=\mathrm{He}$, $p=5$, $P\in\operatorname{Syl}_5(G)$,
$H=\Norm_G(P)$, $A=kGb_0(G)$ and $B=kH$. Work with right modules.
By~Section~\ref{gr:17.7.2} and Appendix~\ref{app:heldouter} coordinates may be chosen such that
\[
\begin{gathered}
 P=C_5^2,\qquad \Cent_G(P)=P,\qquad H=P\rtimes E,\\
 E=4.\mathfrak{A}_4,\qquad \Norm_{\Aut(G)}(P)=P\rtimes(4.\mathfrak{S}_4).
\end{gathered}
\]
Thus $B$ has just one block. The six subgroups of order $5$ form one orbit.
For the first coordinate line $Q$ and second line $Q'$,
\[
 \Cent_G(Q)=Q\times\mathfrak{A}_5,\qquad
 \Cent_H(Q)=Q\times D_{10},\qquad D_{10}=Q'\rtimes C_2 .
\]

Take the two-term complex $X$ of $(A,B)$-bimodules of Sections~\ref{gr:17.7.1} and~\ref{gr:17.7.2}. In degree $0$ it has term $b_0(G)kG$. Use the differential specified there by multiplication on the component of the projective cover corresponding to the simple module of dimension $3$ of $\mathfrak{A}_5$ and the sign character of $D_{10}$.

Write $V$ for the natural right module of $E$ on $k\otimes_{\FF_5}P$,
$\delta=\det V$, $W=\operatorname{Sym}^2 V$ and $\eta$ for a
linear character of order $3$. Use the increasing perverse equivalence with perversity $\pi$ given in Section~\ref{gr:17.7.2}.
Denote the corresponding basic tilting complex over $B$ by $R$, set $D=\End(R)$
in the homotopy category, and write $\Phi_R=\mathbf{R}\Hom_B(R,-)$
for the inverse perverse equivalence. For each simple
right $A$-module $S$ let $U_S$ be the module without projective
summands representing $\Phi_R(S\otimes_A X)$ in the stable category.
Let $f\in D$ be the sum of the four
idempotents at perversity $8$ and set $C=fDf$. The corresponding summands of $R$ are stalk complexes with a common shift. Omitting the common twist by $\delta$, denote the corresponding projective $C$-modules by $Q_W,Q_\eta,Q_{\eta^{-1}},Q_V$.

\begin{lem}\label{lem:hestab}
The functor on stable categories induced by $X$ is of Morita
type. The image of $X$ in the singularity category of bimodules
is invariant under $\mathcal{A}(G,b_0(G),P)$.
\end{lem}
\begin{proof}
The group $\Gamma=\mathcal{A}(G,b_0(G),P)$ is generated by the inner automorphisms induced by $H$, Frobenius on the coefficients and an outer automorphism $x$, since $|\operatorname{Out}(G)|=2$. One may take $x=\operatorname{diag}(1,2)$ of order $4$ with $x^2\in E$ by Appendix~\ref{app:heldouter}.

The terms of $X$ are $5$-permutation bimodules with vertices conjugate to subgroups of $\DD P$. The Brauer construction at $\DD P$ gives $kP$ with the natural action. At $\DD Q$ it gives $kQ$ tensored with the Rickard complex in degrees $-1,0$ for the principal blocks of $\mathfrak{A}_5,D_{10}$ of~\cite[Section~3.3.1, pp.~9--10]{ar10101378}, using right modules, by Sections~\ref{gr:17.7.1} and~\ref{gr:17.7.2}. Indeed the restriction of the simple module of dimension $3$ is uniserial with factors sign, trivial, sign. The differential specified in Section~\ref{gr:17.7.2} uses the corresponding component of the projective cover.

An element of $\Gamma$ preserving $Q$ fixes both terms of $X(\DD Q)$ up to bimodule isomorphism. The factors $\mathfrak{A}_5,D_{10}$ are characteristic in the respective centralisers as the derived subgroup and the subgroup generated by involutions. The simple modules specifying the two projectives are fixed, also by Frobenius. The argument for two-term complexes in Section~\ref{sec:tests} now gives invariance of $X(\DD Q)$. The other subgroups of order $5$ are conjugate to $Q$. The support condition holds since the Brauer pairs of the principal blocks on the two sides are principal and the vertices lie in conjugates of $\DD P$. Apply~\eqref{eq:compareglue} with $Z=1$ first to $X,X$ and then to $X,\via{\gamma}{X}$ for $\gamma\in\Gamma$. This gives invertibility and invariance in the homotopy category of the additive quotient. As after Corollary~\ref{cor:green}, use the cone of a bounded above projective resolution of $X$ as a complex of bimodules. By Proposition~\ref{prop:diff}, $X\iso M_n[-n]$ in the singularity category for every sufficiently small $n$. The class of $M_n$ modulo projective bimodules is invariant by uniqueness in that proposition. This proves the assertion, since shifts on the stable category are induced by syzygies of the regular bimodule and their inverses.
\end{proof}

\begin{lem}\label{lem:he5ten}
Let $S$ be one of the ten simple $A$-modules of dimensions
\[
  1,\ 51,\ 51,\ 153,\ 153,\ 3197,\ 3197,\ 4249,\ 6528,\ 10860 .
\]
Then $U_S$ is simple and its label is given by the table in
Section~\ref{gr:17.7.2}.
\end{lem}
\begin{proof}
This is the calculation in Appendix~\ref{app:heldimages} for the same $X$ and $\pi$. In particular the four isomorphisms of kernels given there by matrices of ranks $81,52,52,52$ use the specified differential at $\DD Q$.
\end{proof}

\begin{prop}\label{prop:he5}
The principal block of $\mathrm{He}$ at $5$ satisfies
\eqref{eq:strong} for the full group $\mathcal{A}(G,b_0(G),P)$.
\end{prop}
\begin{proof}
Apply Lemmas~\ref{lem:hestab} and~\ref{lem:he5ten} with $x,\Gamma$ as in the proof of Lemma~\ref{lem:hestab}.

\emph{The action on the endomorphism algebra.}
Both $x$ and $\Frob$ invert $\eta$ and preserve $V,\delta,W$.
For $x$ use the action of an odd permutation on
$\mathfrak{A}_4/V_4$, and for $\Frob$ use $5\equiv-1\pmod3$.
For each $1\le i\le8$, the set of simple modules of perversity at least $i$ is invariant. Thus the successive minimal approximations defining $R$ are preserved up to isomorphism. The induced action via $\Phi_R$ permutes the indecomposable projective $D$-modules, hence preserves the module
category and permutes its simples. Indeed cohomological degrees
are detected by maps from the projectives. After twisting scalars,
the conjugated equivalence is standard and both it and its inverse
are induced by bimodules in degree $0$. Since $D$ is basic
this amounts to transport by a semilinear algebra automorphism,
and an inner automorphism can carry $f$ back to itself.
On $C$ the action is given up to inner automorphisms by the action on maps between the four shifted stalk complexes.

Take a basic algebra $A_0$ of $A$ and let $e$ be the sum of the primitive idempotents corresponding to the four remaining simple modules. For a bimodule $N$ without projective summands inducing the given stable equivalence of Morita type from $A_0$ to $D$, $S\otimes_{A_0}N\simeq U_S$ by~\cite[Theorem~2.1(ii)]{hfLinck}, where $S$ also denotes the corresponding simple $A_0$-module. Hence $Nf\in\add(A_0e)$ by Lemma~\ref{lem:he5ten} and
\[
 U_S f\iso Se\otimes_{eA_0e}eNf .
\]
The bimodule $eNf$ induces a stable equivalence of Morita type by~\cite[Lemma~3.4]{ar14127301}.

\emph{The last four simple modules.}
The remaining four indices in the Brauer table are $4,8,9,17$, of dimensions $104,925,925,4116$, respectively.
Set $I=\{\eta,\eta^{-1}\}$. For $i\in I$ take nonzero maps $a_i:Q_W\to Q_i$ and $b_i:Q_V\to Q_i$ of polynomial degrees $2$ and $5$, respectively, in the presentation of $kP$ as the truncated symmetric algebra on $V$. The tilting complex $T$ over $C$ of Section~\ref{gr:17.7.2} has summands
\[
 T_4=[Q_W\xrightarrow{(a_i)}\textstyle\bigoplus_{i\in I}Q_i],
 \qquad T_i=[Q_V\xrightarrow{b_i}Q_i],\qquad T_{17}=Q_V
\]
in degrees $0,1$, with the stalk in degree $0$. Write $\Phi_T=\mathbf{R}\Hom_C(T,-)$. Section~\ref{gr:17.7.2} considered $\Phi_T((U_S f)[2])$ for these four $S$. The shift is the pair of cosyzygies taken there before applying $\Phi_T$.

Both $x$ and Frobenius preserve the terms of the summands of $T$ up to isomorphism, interchanging the two $T_i$. This follows from the action on the summands of $R$. The argument for two-term complexes in Section~\ref{sec:tests} gives invariance of $T$. As for $R$, the induced action on the endomorphism algebra permutes the simple modules as it does the summands.

The images at $4$ and $17$ are isomorphic to simple modules
in the stable category by the calculation on the restrictions
of the projectives at $1$ and $19$ in Section~\ref{gr:17.7.2}.
The calculation there at the last two vertices gives simplicity
also before restriction to those vertices. Indeed after removing
projective bimodule summands the two images have heads and socles
supported on the last two vertices, by adjunction. Write $L$
for the symmetric algebra on the four vertices and $u$ for the
sum of the last two idempotents. For a right module $Y$, restriction to the last two vertices gives isomorphisms from $\Hom_L(uL,Y)$ to $Yu$ and from $\Hom_L(Y,uL)$ to the dual of $Yu$, the latter by symmetry. Thus a splitting of an indecomposable projective
summand of $Yu$ lifts to one of $Y$, since restriction is
faithful on endomorphisms of $uL$. Hence there is just one
composition factor supported on these vertices in each image.
The condition on the head and socle forces simplicity.

The inverse images under $\Phi_T$ of the four simple modules, shifted by $[-2]$, therefore form a $\Gamma$-invariant simple-minded collection over $C$. Denote them by $Z_S$ with images $U_S f$ in the stable category.

\emph{Lifting from the idempotent subalgebra.}
The ten pairs of Lemma~\ref{lem:he5ten} are preserved as a set,
since the action on $D$ preserves $f$ and the stable equivalence
is invariant. The algebras $eA_0e$ and $C$ are indecomposable
and nonsemisimple. Indeed their Cartan matrices in
Section~\ref{gr:17.7.2} have positive entries and diagonal entries
greater than $1$. By Lemma~\ref{lem:jacorner}, applied to the
opposite algebras with the collection $(Z_S)$, all fourteen
modules $U_S$ lift from the stable category to a simple-minded
collection over $D$ preserved by $\Gamma$. Applying $\Phi_R^{-1}$
gives such a collection over $B$ representing the images under
$X$ in the stable category.

\emph{Realisation.}
Use the truncation of the proof of Lemma~\ref{lem:hestab}.
For the complexes $Y$ of right $B$-modules in the collection
just obtained, the objects $Y\dual[-n]$ give the collection of
complexes of left modules for $M_n\dual$.
Proposition~\ref{prop:realize} with $Z=1$ gives a splendid Rickard
complex fixed up to isomorphism by $\Gamma$. Its Brauer construction
at $\DD P$ is that of $X$, so the minimal representative is normalised.
\end{proof}

\section{The Fischer groups at \texorpdfstring{$p=5$}{p=5}}\label{sec:fi5}

Write $F=\mathrm{Fi}_{24}'$, $J=\mathrm{Fi}_{23}$, $P=C_5^2$ and
\[
 L_q=\mathrm{P}\Omega_8^+(q),\qquad H_q=L_q:\mathfrak{S}_3,\qquad
 H_q^+=L_q:\mathfrak{A}_3,\qquad D=\Omega_{10}^-(2).
\]
For $q=2,3$ the symmetric group in $H_q$ acts by diagram automorphisms.
The blocks in the first column have as defect group a Sylow
$5$-subgroup $P$, with inertial quotient $E$ of the indicated
order. The last column gives the blocks
to which they will be reduced, with a common linear character
of a central $5'$-subgroup omitted.
\[
\begin{array}{l|r|l}
 \text{block}&|E|&\text{blocks of subgroups}\\ \hline
 \mathrm{Fi}_{22}[1],\ 2.\mathrm{Fi}_{22}[39]&96&H_2[1]\\
 3.\mathrm{Fi}_{22}[39,40],\ 6.\mathrm{Fi}_{22}[107,108]&96&H_2[1]\\
 J[1],\ J[2]&96&\mathrm{Fi}_{22}[1],\ 2.\mathrm{Fi}_{22}[39]\\
 F[1]&96&J[1]\text{ and then }\mathrm{Fi}_{22}[1]\\
 F[2]&48&\Norm_F(3A)[83]\text{ and then }H_3^+[1]\\
 F[3]&96&J[2]\\
 3.F[45,46]&96&J[1]\\
 3.F[47,48]&32&D[1]
\end{array}
\]
Here $\Norm_F(3A)=\Norm_F(\langle x\rangle)$ for $x$ in the class $3A$.

\begin{prop}\label{prop:fi5}
Each of the fifteen blocks in the first column satisfies \eqref{eq:strong} for the whole stabiliser
of the block and its defect group.
\end{prop}

For $F[3]$ the isomorphism between the two endomorphism algebras
of dimension $206$ in Section~\ref{gr:17.7.13}
does not by itself determine the images of simple modules
under the stable equivalence. They are determined in
Section~\ref{sec:fi5new}.

\subsection{Invariance under changes of tilting complex}\label{sec:fi5change}

The argument uses the following variant of Lemma~\ref{lem:suzstages}.
Work with basic symmetric algebras without semisimple summands
on both sides. Suppose that the given pairs of semilinear Morita
equivalences preserve the bimodule inducing the stable equivalence
of Morita type modulo projective bimodules. They may permute the
simple modules. At each restriction the sets of omitted
simple modules must correspond and be invariant. Allow any
tilting complex invariant up to isomorphism, with pairwise
nonisomorphic indecomposable summands, in place of the projective
generator. If at the end the simple modules correspond in the
stable categories, there is a standard derived equivalence whose
bimodule complex is invariant up to isomorphism and is isomorphic
to the original bimodule in the singularity category of bimodules.

Indeed, the proof of Lemma~\ref{lem:suzstages} applies. Under a
change of generator the induced action permutes the new projective
modules, so it preserves the module category, as one sees by
applying $\Hom$ from all shifts of the projectives. For a mutation
at an invariant set, uniqueness of minimal approximations gives the
same permutation of summands as before. At a restriction
Lemma~\ref{lem:jacorner} requires only invariance of the sets.
If there are several indecomposable algebra factors, take lifts
for orbit representatives under their stabilisers and conjugate
them to the other factors. In the comparison of two lifts, it
suffices that their composite, with one inverted, permute the
simple modules. It is then a Morita equivalence and its bimodule
is isomorphic to the regular bimodule, since this holds modulo
projective bimodules.

More explicitly, let $A$ be the first algebra, let $M$ be the
bimodule defining the stable equivalence with its projective
summands removed, and let $e,f$ be the sums of the remaining
primitive idempotents. Work with left modules. As after~\eqref{bf:line}
in Section~\ref{bf:sec}, $fM$ belongs to $\add(eA)$ as a right
module, since $M$ sends the omitted simple modules to the
corresponding simple modules by~\cite[Theorem~2.1(ii)]{hfLinck}.
Thus
\[
 fMe\otimes_{eAe}eU\simeq f(M\otimes_A U)
\]
for each $A$-module $U$, as in \cite[Lemma~3.4]{ar14127301}. The
isomorphism class of $fMe$ is invariant if that of $M$ and the
two sets are invariant. By the same argument in
Section~\ref{bf:sec}, the projective covers of corresponding
omitted simple modules correspond in the stable categories
after restriction. Also, if $U,V$ correspond in the stable
categories and have no projective summands, the image of $eU$
is isomorphic to $fV$ in the stable category. This applies in
particular when both restrictions are simple.

For the original bimodule use the proof of Corollary~\ref{cor:green}
with $Z=1$. It applies to different groups and allows tensoring
with a linear character, since the added summands are projective
bimodules. Apply Lemma~\ref{lem:jatop} to the equivalence for the
smaller group. To include a central direct factor of order prime to
$5$ take the external tensor product with the regular bimodule of
its one-dimensional block.

\subsection{The orthogonal groups and the actions on simple modules}\label{sec:fi5orth}

In the simply connected groups of type $\mathsf{D}_4$ for $q=2,3$ use the
torus of two negative $2$-cycles. In type $\vphantom{G}{}^2\mathsf{D}_5$
for $q=2$ add one negative $1$-cycle. The orders are $(q^2+1)^2$
and $5^2\cdot3$, respectively. Their $5$-parts are Sylow by the
order formulas. The weight coordinates on $P$ in the natural
orthogonal representation, up to signs, are $a,qa,b,qb$ for
independent forms $a,b$, and additionally $0$ in type $\mathsf{D}_5$.
No root vanishes on $P$. The pointwise stabiliser in the Weyl
group is trivial, since a signed permutation in this Weyl group
changes an even number of signs. Thus the algebraic centraliser
is the torus. The centralisers of subgroups of order~$5$ are
connected by Steinberg's theorem~\cite[Theorem~13.14]{CE04}. A generic linear combination of
the two eigenvectors for $\sqrt{-1}$ on the two cycles, extended by
$0$ on the extra coordinate in type $\mathsf{D}_5$, is regular. Hence
apply Corollary~\ref{cor:dlregular}. To obtain $L_q$ take the
summand for the trivial character of the rational centre, of
order $1$ for $q=2$ and $4$ for $q=3$. This gives the blocks of
the quotient and its Sylow normaliser. Averaging over the centre
preserves summands of permutation modules. In type $\mathsf{D}_5$ the group
of rational points is $D$. After composition with inner
automorphisms the diagram automorphisms, including that of $D$,
lift to isogenies commuting with the defining Frobenius. For
$q=3$ the complements to the diagonal four-group in
$\mathfrak{S}_4$ are conjugate since they are point stabilisers.

By Section~\ref{gr:17.7.5}, $\Cent_{H_q}(P)=P$ and the groups
induced by the normalisers in $L_q,H_q,H_q^+$ have orders
$16,96,48$, respectively. In $D$ one may change an extra sign
on the last plane. Thus $\Cent_D(P)=P\times C_3$ and the induced
group is $C_4\wr C_2$ as in Appendix~\ref{app:orthogonal}.
Since $\Cent_{H_q}(P)=P$, each extension
has a unique block covering the principal block. By
Lemma~\ref{lem:jaup} there are equivalences for the principal blocks
of $H_2$ and $H_3^+$, invariant also under simultaneous tensoring
by the sign character for $H_2$ and under conjugation
by a diagram automorphism outside $\mathfrak{A}_3$ for $H_3^+$. In each case the action includes Frobenius on
the coefficients.

Use the subgroups in \cite{Atlas85} and the character tables and
class fusions in \cite{CTblLib,GAP}. Restrict the ordinary characters
in the block to the $5$-regular classes. Frobenius on coefficients
acts by the fifth power map on these classes. Conjugation by an
element outside the subgroup of index $2$ interchanges the two
classes in each fibre of size~$2$ of the fusion. The restrictions span the
space generated by the Brauer characters, so fixing the restrictions
pointwise suffices to fix every simple module up to isomorphism.
For the following blocks one can also use the irreducible Brauer
characters directly. The nontrivial permutations are listed in the
numbering of the full Brauer tables, except for $H_2$, where the numbering is
within the block.
\[
\begin{array}{l|l|l}
 &\text{operation}&\text{transpositions}\\ \hline
 H_2[1]&\text{sign}&(1\,2)(4\,5)(7\,8)(9\,10)(11\,12)(14\,15)\\
 H_3^+[1]&\Frob\text{ or diagram involution}&(2\,3)(15\,16)(33\,34)(79\,80)\\
 2.\mathrm{Fi}_{22}[39]&\text{outer}&
 (63\,64)(65\,66)(67\,68)(69\,70)(75\,76)(92\,93)\\
 6.\mathrm{Fi}_{22}[107]&\text{outer with }\Frob&
 (191\,193)(199\,201)(209\,211)\\
 &&(217\,219)(221\,223)(225\,227)
\end{array}
\]
For $H_2$ multiply by the sign character, using the indices
$1$--$6$, $12,13$, $28,29$, $35$--$37$, $47$--$49$ in order.
Frobenius alone fixes the simples of $H_2[1],D[1]$, both $J$-blocks,
all three $F$-blocks and the indicated blocks of $\mathrm{Fi}_{22}$
and its double cover. The graph automorphism on $D[1]$ also fixes all
simples. The product of the outer automorphism and Frobenius fixes
every simple module of $3.\mathrm{Fi}_{22}[39]$ and the restriction
of every ordinary character in $3.F[45,47]$ to the $5$-regular
classes. The names of $F,H_q,H_3^+,D$ in the library are
\texttt{F3+}, \texttt{O8+(q).3.2}, \texttt{O8+(3).3},
\texttt{O10-(2)}. On $F[2]$ the outer automorphism interchanges
the ordinary characters $(46\,47),(64\,65),(77\,78),(91\,92)$.

In each pair of blocks listed for $3.\mathrm{Fi}_{22}$,
$6.\mathrm{Fi}_{22}$ and $3.F$, an outer automorphism and Frobenius
each interchange the two blocks. Their product generates the stabiliser
modulo inner automorphisms. It suffices to treat one block of each
pair and conjugate the result. For $\mathrm{Fi}_{22}[1],F[1],F[3]$
restriction of ordinary characters gives two covering blocks in
the extension of index~$2$, with indices $(1,2),(1,2),(4,5)$,
respectively. The two idempotents in each case are exchanged by
the sign character. Their difference is central, belongs to the
nonidentity component of the grading and has square the block
idempotent. Its image under the Brauer map has the same property
on the normaliser. Multiplying an element of the larger normaliser
outside the subgroup by these units gives units in the original blocks inducing
two conjugations. Thus it suffices to consider Frobenius for
these three blocks.

\subsection{Stable equivalences induced by summands of restriction}\label{sec:fi5res}

Let $G$ and $K\le G$ have a common abelian Sylow $5$-subgroup $P$.
Choose blocks of $G$ and $K$ with maximal Brauer pairs at $P$.
Let $M$ be a summand of $kG$ as a $(kG,kK)$-bimodule belonging
to these blocks. Thus $M$ is projective on both sides.
It gives a summand of restriction followed by projection on
right modules. For left modules use $M^\vee$ in this direction.
Suppose that the two stabilisers induce the same group
of automorphisms of $P$. For each $1<Q\le P$ the aim is to show that
$M(\DD Q)$ on the product of the centralisers is a direct sum
of Morita bimodules. The two blocks for each summand belong
to the subpairs at $Q$ of the chosen maximal pairs, or to
the subpairs of simultaneous $\Norm_K(P)$-conjugates of those pairs.
Each such pair of blocks occurs once, and a block of $\Cent_K(Q)$
occurs in at most one pair.

To prove the two bimodule isomorphisms modulo projective
summands, consider a nontrivial twisted diagonal subgroup
with nonzero Brauer construction on $M$ and
a pair of blocks on which this construction is nonzero. The
vertices of $M$ lie in conjugates of $\DD P$. Hence, up to
$G\times K$-conjugacy, the subgroup is $\DD Q$ and the blocks
are those of the two chosen subpairs. Given the Brauer pair on
one side, the injection into the other group and corresponding
Brauer pair are unique up to conjugation in that group. Indeed,
by fusion for abelian defect groups, conjugations between
subpairs of a maximal pair are restrictions of the action of
its stabiliser, and these restrictions lift on both sides.
Conversely every nontrivial subpair occurs by conjugating into
the chosen maximal pair.

More precisely, compare two conjugations taking the given
Brauer pair on one side to subpairs of the chosen maximal pair.
Their restrictions differ by a map induced by the stabiliser of
that maximal pair. Choose an element of the stabiliser on the
other side inducing the same map on $P$. Conjugating back on
that side takes the first injection to the second and the
first block to the second.

In either tensor product of $M$ with its dual, a nontrivial
twisted diagonal subgroup can therefore contribute only if it is
conjugate to a diagonal. At a nontrivial diagonal the two outside
blocks must coincide, since the two injections of the intermediate
subgroup into the outside group are equal and hence conjugate by
an element of the centraliser, which fixes each block. For each
outside block of a subpair just one orbit contributes in the tensor
product formula of~\cite[Theorem~6.7(b),(d)]{ar231210258}. By
Morita equivalence this gives the regular bimodule of that block
of the centraliser. At $P$ the isomorphism is equivariant under
the stabiliser of the two blocks. Lift the two conjugations to
the same action on the intermediate group as in~\eqref{eq:comp}.
The induction in~\cite[Theorem~6.7(d)]{ar231210258} thus has
index~$1$. Using the coefficient of $1$ on the intermediate block,
take the isomorphism from the dual to the module of homomorphisms into that
block. The resulting isomorphism of the tensor product with the
endomorphism algebra respects the action. Summing over the
blocks at $P$ gives the Brauer construction of the regular
bimodule as a module for the normaliser. Hence the regular
bimodule is a summand of the product by
Brou\'e~\cite[Theorem~3.2(4)]{Broue85}. Any further nonprojective summand would increase
the dimension at a nonidentity twisted diagonal subgroup. This
proves both bimodule isomorphisms modulo projective summands.
If $|P|=5$, as in the applications after removing a central
direct factor of order $5$ from the centralisers of lines,
the calculation at $P$ suffices.

In some cases take only the unique indecomposable summand $M$
of vertex $\DD P$. For a line $Q$ in $P$, the restriction of
$M(\DD Q)$ to the product of centralisers has no projective
summand as a module for the quotient by $\DD Q$. This follows
from~\cite[Theorem~3.2(4)]{Broue85} and the argument with linear
characters of the quotient of the normaliser of $\DD Q$ in
Section~\ref{gr:17.7.13}, under \emph{The blocks over the
nontrivial characters of the centre}. Thus if the Brauer
construction for the whole bimodule after projection is the
tensor product of the regular $kQ$-bimodule and a bimodule
for blocks of cyclic defect, only summands with vertex of
order $5$ in the latter bimodule can contribute to $M(\DD Q)$.
Transitivity up to $\DD P$ detects the corresponding blocks.

\emph{The four covers of $\mathrm{Fi}_{22}$.}
For $m\mid6$ the inverse image of $H_2$ is $C_m\times H_2$.
To see this, the multiplier of $L_2$ is $C_2^2$, and triality
permutes its three nonidentity elements transitively
\cite[p.~85]{Atlas85}. Thus the extension splits on $L_2$, with a unique
complement there by perfectness. On the diagram group the
extension by $C_3$ splits since $\mathfrak{S}_3$ has trivial
multiplier and abelianisation of order~$2$. For the extension by
$C_2$ it suffices by restriction and transfer to check a
transposition. The involution classes of $H_2$ outside $H_2^+$
fuse to positions $2,4$ in $\mathrm{Fi}_{22}$, both of which
have involutions above them in the double cover \cite{CTblLib}.
Apply the calculation of Section~\ref{gr:17.7.13} on the
$61776$ cosets. Each indicated block pairs with the principal
block of $H_2$ tensored with its central character. In both groups
$P$ has centraliser $P\times C_m$. To realise an outer automorphism
centralising $H_2$ in the quotient, use \texttt{O8+(2):S3x2}
in $\mathrm{Fi}_{22}.2$ as in Section~\ref{gr:17.7.6}.
Its lift adds a
homomorphism $H_2\to C_m$ to the central coordinate. After
removing the scalar character the extra action is therefore
trivial or sign, since $H_2^{\mathrm{ab}}=C_2$. In either case
the equivalence for the block of $H_2$ is invariant under
this action, also when combined with Frobenius.

\emph{The inclusions through $J$.}
The subgroup $2.\mathrm{Fi}_{22}$ of $J$ is the centraliser
of its central involution $z$, by fusion and order. Use also
$\widehat F=F.2$, with $\Cent_{\widehat F}(t)=\langle t\rangle
\times J$ for an outer Fischer transposition $t$ (the central
involution in \texttt{2xFi23} fuses to position $98$).
Choose $P\le \Cent_J(z)$. For any line $Q\le P$,
$\Cent_{\widehat F}(Q)=Q\times\mathfrak{S}_9$ by the subgroup
$\mathfrak{S}_5\times\mathfrak{S}_9$, the single class of
elements of order~$5$ and centraliser order $1814400$.
Its intersection with $F$ is $Q\times\mathfrak{A}_9$.
The centraliser of $t$ in $\mathfrak{S}_9$ has order
$2\cdot5040$, since $|\Cent_J(Q)|=25200$. Thus $t$ is a transposition,
and $\Cent_J(Q)=Q\times\mathfrak{S}_7$, multiplying odd permutations by
the transposition on the last two letters. A complementary $5$-cycle gives
\[
 \Cent_{\widehat F}(P)=P\times\mathfrak{S}_4,\qquad
 \Cent_F(P)=P\times\mathfrak{A}_4,\qquad \Cent_J(P)=P\times\langle z\rangle .
\]
In $\mathfrak{S}_7$ the involution $z$ interchanges the two
remaining letters. Thus $\Norm_J(P)\le \Cent_J(z)$. In all three groups
the normaliser is transitive on the $24$ nonidentity elements of
$P$, since $P$ is abelian and the elements are conjugate. The
stabiliser of such an element induces a group of order $4$ on
$P$, by the normaliser of the complementary cyclic subgroup in the
centraliser of the element. This gives order $96$ in each case.

For $J[1]$ and $J[2]$ restrict to $\Cent_J(z)$ and project to its
principal and faithful blocks, respectively. For $F[1]$ restrict
to $J$ and project to $J[1]$. Use the calculations in
Section~\ref{gr:17.7.13} under \emph{Two restrictions} and
\emph{The simple Fischer group of largest order}. At $P$ each pair
gives the regular bimodule of $kP$ after removing the common
character. At $Q$, after separating $kQ$, the matrix $R$ of
restriction followed by projection on simple modules is a
permutation matrix. Write its rows in the order of the simple
modules of the larger
block. If the Cartan matrices are $C,C'$ in this order, the
matrix of the adjoint on simples is $(CRC'^{-1})^{\mathrm{t}}$, by
applying restriction to the projective covers. In each
calculation $RC'R^{\mathrm{t}}=C$, so the adjoint induces the inverse
permutation. The unit
and counit are then isomorphisms on simples, hence on every
module by exactness. These are therefore Morita equivalences.
Thus in all three cases the whole bimodule may be used for
restriction followed by projection. For $F[1]$ use the principal
block of $\widehat F$ over it. As proved in
Section~\ref{gr:17.7.13}, the eigenspace of $t$ for $-1$ in this
bimodule is projective, so that its eigenspace for $1$ induces
the same functor on the stable category.

\emph{The block of inertial index $48$.}
Take $Z$ of order~$3$ in the first factor of
$\widehat H=\mathfrak{S}_3\times H_3\le\widehat F$ and set
$H=\Norm_F(Z)$. By Section~\ref{gr:17.7.7},
$\widehat H=\Norm_{\widehat F}(Z)$, and $H$ is the fibre product over
the two signs. For $P\le L_3$,
$\Cent_H(P)=P\times Z$ and $\Norm_F(P)=V_4\rtimes \Norm_H(P)$, with $V_4$
the normal Klein four group in $\mathfrak{A}_4$. In the order
$F[1],F[2],F[3]$ the characters of $\mathfrak{A}_4$ in the
maximal Brauer pairs at $P$ are the trivial character, the two
nontrivial linear characters and the irreducible character $\rho$
of degree~$3$, respectively. The two nontrivial linear characters
restrict to those of $Z$ for $H[83]$. The calculations there
at $P$ and at the lines give a stable equivalence of Morita
type by restriction followed by projection from $F[2]$ to $H[83]$.
For a nontrivial character $\omega$ of $Z$, its idempotent in
$kZ$ gives a full idempotent in this block. The corresponding
corner is $H_3^+[1]$, since the inertia group of $\omega$ is
$Z\times H_3^+$. The bimodule for this Morita equivalence is
splendid, being a summand of restriction with the character
$\omega$ on $Z$.
An outer automorphism is induced by $(1,u)$ with
$u\in \Norm_{H_3}(P)$ inducing a transposition of the three outer nodes.
Frobenius interchanges the two corners. Compose it with conjugation
by $(s,u)\in H$, where $s$ is a transposition. On $H_3^+[1]$ the composition
therefore gives the diagram automorphism and its composite
with Frobenius. The computed permutations show that this composite
fixes every simple module.

\emph{The faithful blocks of $3.F$.}
Let $\lambda$ be the central character of blocks $45,47$ on
$Z=C_3$. As in Section~\ref{gr:17.7.13}, under
\emph{The blocks over the nontrivial characters of the centre},
the centraliser of $P$ is $P\times Z\times\mathfrak{A}_4$.
The maximal Brauer pairs at $P$ over $\lambda$ correspond to
$\rho$ for $45$ and to all three linear characters of
$\mathfrak{A}_4$ for $47$. Compare respectively with $Z\times J$
and $Z\times D$, taking $\lambda$ on $Z$ and the principal block
on the second factor. The inverse images split since both multipliers
are trivial~\cite[pp.~147, 177]{Atlas85}. In $\widehat F$ use the subgroups
$2\times J,D.2$ meeting the outer coset, by the class
fusions. The lifts of the outer automorphisms preserve the
respective complements by perfectness and induce the identity
on $J$ and a diagram automorphism of $D$ modulo inner automorphisms.
After multiplying by an element of the complement they preserve
$P$. Combined with Frobenius they preserve $\lambda$.

In each case take the unique indecomposable summand of vertex
$\DD P$ of the bimodule giving restriction followed by projection.
Recall the local calculations from
Section~\ref{gr:17.7.13}. For $45$ the $z$-fixed subspace of $\rho$
has dimension~$1$, giving the column module for
$\operatorname{Mat}_3(kP)$ at $P$. At a line the comparison,
after removing $kQ$ and $\lambda$, is between
$\mathfrak{A}_9[2]$ and $\mathfrak{S}_7[1]$. It is the summand
of vertex $\DD(P/Q)$ which gives a Morita equivalence. The
simple modules of degrees $8,28,34$ restrict after projection
to those of degrees $1,6,13$, and induction followed by projection
takes the simple $\mathfrak{S}_7$-module of degree $8$ to the
simple $\mathfrak{A}_9$-module of degree $134$.
These four computations determine the images of all four simple
modules under the equivalence.

For $47$ exactly one linear character over $\lambda$ is trivial
on the subgroup of order $3$ in $\Cent_D(P)$. Indeed this subgroup
maps isomorphically onto the abelianisation of $\mathfrak{A}_4$,
so restriction gives three distinct characters for any choice of
splitting. Thus the projection at $P$ gives one regular
$kP$-bimodule. The normaliser in $D$ stabilises the chosen maximal
Brauer pair and induces the whole group of order $96/3$ on $P$.
It has two orbits on the lines, the two coordinate lines and
the other four lines. The factors of
$\Cent_D(Q)$ after removing $Q$ are $\mathfrak{A}_8$ and
$\mathfrak{A}_5\times C_3$ respectively. Indeed for the first
use $\Omega_6^+(2)$ on the fixed space and for the second use
$\mathrm{GU}_2(4)=C_5\times\mathrm{SL}_2(4)$ on the nonfixed
space and the rotations of the last plane. For the coordinate
lines the two splittings agree on the perfect $\mathfrak{A}_8$.
Its inclusion in $\mathfrak{A}_9$ is the point stabiliser up to
conjugacy, since the coset action of degree~$9$ gives an
automorphism of $\mathfrak{A}_9$. The selected character is
trivial on the $C_3$ in $\mathfrak{A}_8$, so the comparison is
between principal blocks. By the calculation in
Section~\ref{gr:17.7.13} the simple modules of degrees
$1,56,83,133$ correspond to those of degrees $1,21,13,43$.

For each of the other four lines the pointwise stabiliser in
the inertial quotient has order~$2$ and acts faithfully on $P/Q$.
Thus the block of $\mathfrak{A}_9$ is $[3]$. The two nontrivial
linear characters of $\mathfrak{A}_4$ restrict distinctly to the
subgroup of order $3$ in the other centraliser. As in
Section~\ref{gr:17.7.13}, for either possible size $5$ or $6$
of the nontrivial $\mathfrak{A}_5$-orbit the summand of vertex
$\DD(P/Q)$ gives a Morita equivalence, taking the simple modules
of degrees $21,27$ to those of degrees $3,1$, respectively.

For both faithful blocks, at each line no further summand occurs
in the Brauer construction of the summand of vertex $\DD P$.
Indeed, since the bimodule comes from restriction, every vertex
of full order for the cyclic defect groups can be conjugated to
$\DD(P/Q)$ by the two centralisers. At that vertex only the
pair already found at $P$ occurs. This excludes any further
block of the larger centraliser, and summands projective over
the quotient by $\DD Q$ have already been excluded. Thus the
argument with tensor products applies, since the actions of
the stabilisers of the maximal Brauer pairs coincide. Uniqueness ensures
invariance of the summands under the product of the outer
automorphism and Frobenius.

\subsection{An eigenspace for the third block of the simple group}
\label{sec:fi5new}

\begin{prop}\label{prop:fi5third}
There is a splendid Rickard equivalence between $F[3]$ and $J[2]$
invariant under Frobenius. In particular \eqref{eq:strong}
for $J[2]$ implies it for $F[3]$.
\end{prop}
\begin{proof}
Restrict from $\widehat F[4]$ to $\langle t\rangle\times J$,
take the eigenspace of $t$ for $-1$ and project to $J[2]$.
Write $U$ for the resulting functor. Projection onto
$\widehat F[4]$ induces an isomorphism from $F[3]$ since the
sign character interchanges the two covering blocks and the
fixed algebra in their sum is $F[3]$. The corresponding Morita bimodule
is a summand of restriction. The ordinary characters of
$\widehat F[4]$ are real and fixed on the $5$-regular classes
by fifth powers. They restrict in order to the ordinary
characters of $F$ with indices
\[
 4,5,13,17,19,20,21,23,25,31,33,51,54,55,67,71,79,85,94,103.
\]
In particular the functor respects duality and Frobenius.

At $P$ the block of the centraliser for $\widehat F[4]$
corresponds to one of the two characters of degree~$3$ of
$\mathfrak{S}_4$ extending $\rho$. Both characters are fixed
by the normaliser since all automorphisms of $\mathfrak{S}_4$
are inner. The two covering blocks are interchanged by the
sign character and their sum is the idempotent of $F[3]$.
Their images under the Brauer map at $P$ are therefore
nonzero and orthogonal, with sum the idempotent for $\rho$
extended to $k\Cent_{\widehat F}(P)$. Thus each of the two covering blocks gives one
maximal Brauer pair at $P$ and hence one block at each line,
by conjugacy of Sylow subgroups in the centraliser of the line.
Write $z=tr$ with $r$
the disjoint transposition on the two remaining letters of the
set of $7$ letters. In either extension of $\rho$ the common
eigenspace of $t,z$ for $-1$ has dimension~$1$, since imposing
$t=-1$ and $r=1$ selects a line in the augmentation module
and in its sign twist. This gives the column module for
$\operatorname{Mat}_3(kP)$, giving a Morita equivalence. At a line
the two possible upper blocks are $\mathfrak{S}_9[3,4]$.
In the copy of $\mathfrak{S}_7$ in $J$ an odd permutation of
the first $7$ letters interchanges the last two. On the
eigenspace of $t$ for $-1$ this introduces a sign. Hence to
obtain the twist of the principal block by sign for the embedded
group, project to $\mathfrak{S}_7[1]$ for the subgroup fixing the
last two letters pointwise. The simple
modules of degrees $8,28,34,134$ have images of degrees
\[
             (1,6,13,8),\qquad (6,1,8,13)
\]
respectively. Compute by subtracting the row with an extra
transposition from the row with two fixed points, dividing by
$2$ and projecting. The Cartan matrices agree in both orders.
The stabilisers of the maximal pairs induce the same group
of order $96$ on $P$, so the argument with tensor products in
Section~\ref{sec:fi5res} gives a stable equivalence of Morita
type for $U$.

\emph{The decomposition matrix.}
Let $q_i$ be the columns with entries $0,1$ whose nonzero
entries are at the following indices of characters of $F$.
\[
\begin{array}{c|l@{\qquad}c|l}
1&4,17,19&9&25,31,51,71\\
2&5,17,25,51&10&31,67,71\\
3&13,20,54,85,103&11&33,79,85\\
4&17,19,51,55,94&12&67,79,103\\
5&19,23,55&13&51,71,94,103\\
6&20,23,33,55,85&14&54,67,71,103\\
7&23,33&15&55,85,94\\
8&21,54,67&16&79,85,94,103
\end{array}
\]
Up to permutation of columns the decomposition matrix is
$(q_1,\ldots,q_{16})$ or the matrix obtained by replacing
$q_1$ by $q_1+q_{15}$. The calculation uses only character tables of
subgroups and the ordinary character tables of $F,\widehat F$.

Use the class fusions into $\widehat F$ (table \texttt{F3+.2})
in \cite{CTblLib,GAP}. Form the $20$ by $16$ matrices
$A_-,A_+$ by taking the eigenspaces of $t$ for $-1,1$,
respectively, on restriction from $\widehat F[4]$ and
projecting to $J[2]$. For each $5$-regular $h\in J$ use
$(\chi(h)+\epsilon\chi(th))/2$ for the eigenspace with eigenvalue
$\epsilon$, with the fusion from $\langle t\rangle\times J$. Expand in irreducible
Brauer characters of $J$ and take the columns
\[
                2,6,7,8,9,12,27,32,37,40,41,51,55,59,63,73 .
\]
Write $C$ for their Cartan matrix. Both the matrix of
restrictions of the twenty ordinary characters to $5$-regular
classes and $A_-$ have rank $16$. By induction of projectives,
the column space of $A_-$ is contained in that of the decomposition
matrix, hence is equal to it.

The following $22$ projective characters result from
inducing the projective covers indexed by the simple modules in
the second column and projecting to the block in question.
Induce to $F$ in the first two lines and to $\widehat F$ in the
others. In the last column a sum of indices denotes the sum of
the corresponding $q_i$, with repetitions.
\[
\begin{array}{l|l|l}
 \text{subgroup table}&\text{indices}&\text{vectors, in order}\\\hline
 \texttt{Fi23}&17,13&7,\ 5\\
 \texttt{(3xO8+(3):3):2}&122&12+13\\
 \texttt{2xFi23}&43,121,11,116,24&15,\ 10,\ 9,\ 14,\ 13\\
 &96,99,31&2,\ 3,\ 6\\
 &39,110,129&8+14,\ 4+7,\ 14+16\\
 &8,21&1+5+15,\ 7+7+11+15\\ \hline
 \texttt{2xFi23}&1&1+7+11+15+15+15\\
 &6&1+1+4+15+15+16\\
 &93,5,14,134&8+10+10,\ 9+9+11,\ 8+8+12,\ 6+16
\end{array}
\]
For each row take inner products of the twenty restricted
characters with the ordinary irreducible characters of the
subgroup and multiply by its decomposition matrix. The sixteen
vectors before the last horizontal rule are independent. Their
nonnegative integral expansions in the sixteen indecomposable
projective characters therefore involve every one of the latter.

For each of these vectors $v$ take all nonzero integral columns
$y$ with $0\le y\le v$ satisfying
\[
 \operatorname{rank}[A_-\mid y]=16,\qquad
           y^{\mathrm{t}} A_\pm C^{-1}\ \text{are nonnegative integral rows}.
\]
The second condition follows by restricting a projective
to each eigenspace. For $v=q_i$ with
$i=7,15,5,10,9,14,13,2,3$ only $v$ itself satisfies these
conditions. For the other seven vectors, in the order $6$,
$12+13$, $8+14$, $4+7$, $14+16$, $1+5+15$, $7+7+11+15$,
the numbers of possibilities are $2,3,3,4,5,7,11$, respectively.
Altogether there are $33$ distinct columns. For $v=q_6$ the only
other possibility is $q_7$, and $q_6$ is not a multiple of $q_7$.
Thus ten columns are forced. In the basis of the $q_i$, the
candidates outside the span of these ten are as follows.
\[
\begin{array}{c|l}
1&q_1+\epsilon q_5+\delta q_{15}\\
4&q_4+\epsilon q_7\\
8&q_8+\epsilon q_{14}\\
11&q_{11}+j q_7+\epsilon q_{15}\\
12&q_{12}+\epsilon q_{13}\\
16&q_{16},\quad q_{16}+q_{14},\quad q_{16}+q_{14}-q_{12}
\end{array}
\qquad \epsilon,\delta\in\{0,1\},\quad j\in\{0,1,2\}.
\]
One choice per row is necessary by the spanning condition and
nonnegative expansion of $q_{12}+q_{13}$, which cannot use a
candidate with positive coefficient at $16$.
The last six projective vectors in the table, in order, force
the choices $q_1+\delta q_{15},q_4,q_8,q_{11},q_{12},q_{16}$.
Indeed the first of the six has no $q_5$ coefficient, the
second no $q_7$, and the following four have respectively
zero coefficients at $14$, at both $7,15$, at $13$ and at
$14$. Every projective character has nonnegative coefficients
in the basis of indecomposable projective characters. This proves the assertion.

\emph{The first ten pairs.}
Write $Q_0$ for either possible $20$ by $16$ matrix and set
$C'=Q_0^{\mathrm{t}}Q_0$. Denote the two lists of simples by $S_i,T_j$,
using column indices for $S_i$ and the numbering of the Brauer
table of $J$ for $T_j$. Solve $Q_0 R=A_-$ and use adjunction on
projective covers to get $S=C^{-1}R^{\mathrm{t}} C'$ for the matrix of the
adjoint on simples. With $e_j$ a unit row, the entries
needed in either case are
\[
\begin{array}{rcl}
 (R_i)_{i=1,2,3,4,5,6,9}
    &=&(e_9,e_2,e_7,e_{51},e_{40},e_{37},e_6),\\
 R_7&=&e_{59}+C_{9,*},\qquad R_{10}=e_8+C_{27,*},\\
 S_{8,*}&=&e_{10},\qquad S_{27,*}=e_{12}+C'_{10,*},\\
 S_{12,*}&=&2e_8+e_{14}.
\end{array}
\]
All simple modules on both sides are self-dual by the restrictions
of ordinary characters or the Brauer characters. This gives the seven pairs of
the first row and $(10,8)$ at once. After removing projectives
the image of $S_7$ is indecomposable and self-dual. In the
original row only $9,51$ have multiplicity greater than $1$.
Neither can occur in the head or socle by orthogonality in the
stable category to the simples already accounted for. Indeed
a nonzero map to or from a simple on a module without projective
summands cannot factor through a projective, by minimality of
covers and injective hulls. If this indecomposable module were
not simple, self-duality would force a repeated factor. Of the
remaining indices $2,40,59$ only $59$ has not been paired, so
$S_7$ goes to $T_{59}$. Finally the projective
part of $U(S_{10})$ is precisely the cover of $T_{27}$ since
the image in the stable category is $T_8$. By
\cite[Theorem~2.1(ii)]{hfLinck}, after removing projective
bimodule summands the images of simple modules have no
projective summands. Thus the tensor product of the projective
cover of $T_{27}$ with the dual of the projective cover of
$S_{10}$ occurs once in the bimodule. Its dual accounts for
$C'_{10,*}$ in the row of $S$ at $27$. The remaining term
$e_{12}$ gives the pair $(12,27)$.

Omit these ten pairs. The indices left are
\[
                  (8,11,13,14,15,16),\qquad(12,32,41,55,63,73).
\]
No further distinction between the two possible decomposition
matrices is needed. The remaining Cartan matrices and the
restrictions $eP_i,fP'_j$ of the projective covers of the
omitted simples $S_i,T_j$ are the same in both cases at the
level of composition factors. Denote a simple module by
its index in a sum of composition factors.
\[
\begin{array}{c|l|l}
 \text{omitted pair }(i,j)&eP_i&fP'_j\\\hline
 (7,59)&11&55\\
 (5,40)&15&63\\
 (6,37)&2S_{11}+2S_{15}+S_{16}&2T_{55}+2T_{63}+T_{73}\\
 (2,2)&13&T_{32}+2T_{41}+T_{63}
\end{array}
\]
The rows exclude projective summands by the Cartan
matrices, since no row of the corresponding matrix is bounded
componentwise by the indicated multiplicities.
The first two lines give corresponding simples. Omit these.
The third line then gives $(16,73)$ by restriction, as in
Section~\ref{sec:fi5change}. Omit this pair too. The last
line now gives the image of $S_{13}$ with factors $T_{32}+2T_{41}$.
Indeed at each restriction the modules still correspond in
the stable categories and the Cartan matrices again exclude
projective summands. Likewise the inverse image of $T_{12}$
has factors $2S_8+S_{14}$ by the row of $S$ at $12$.
These modules are self-dual. Duality descends to the corners since
their module categories are the Serre quotients by the omitted
simple modules. The covers used here are
self-dual by symmetry. Each of the two modules is indecomposable
by the stable equivalence, so its repeated factor is both
head and socle.

\emph{Two opposite mutations.}
Write
\[
      (a,b,c)=(8,14,13),\qquad (x,y,z)=(41,32,12).
\]
Both Cartan matrices in these orders are
$\left(\begin{smallmatrix}3&2&0\\2&4&2\\0&2&4\end{smallmatrix}\right)$.
For the resulting stable equivalence $V$,
\[
                V(c)=x/y/x,\qquad V^{-1}(z)=a/b/a.
\]
The following mutation argument avoids any need to determine
the multiplication of the whole block.

Consider first the algebra on the right, using left modules, and write $B$ for
the basic algebra. The quotient $x/y/x$ of $P_x$
gives $u\in e_x B e_y$, $v\in e_y B e_x$ with $uv$ acting
nontrivially on it. The symmetric local algebra $e_x B e_x$ of
dimension~$3$ is isomorphic to $k[d]/(d^3)$ since its socle is
one-dimensional. This socle is $e_x(\operatorname{soc} B)e_x$
and annihilates every module without projective summands. Thus
one may take $d=uv$. Since $(uv)^2\ne0$, $u,uvu$ form a basis
of $e_x B e_y$. Consequently $u:P_x\to P_y$ is a minimal left
approximation through the other projectives, using $uvu=u(vu)$
and $\Hom(P_x,P_z)=0$.

The kernel of the cover of $x/y/x$ has factors $x,y$ and
socle $x$, so it is $y/x$. Thus $e_x B e_y$ acts nontrivially
on it, and so does $u$ since $uvu$ kills every module of
length~$2$. For the left mutation use the tilting complex
$T=[P_x\xrightarrow{u} P_y]\oplus P_y\oplus P_z$, with the
first summand in degrees $-1,0$ and the last two in degree~$0$.
Then $L_x=\operatorname{RHom}_B(T,-)$ sends $\Omega(x/y/x)$
to the simple module indexed by $y$. Indeed $u$ induces an
isomorphism from the $y$-component of the kernel to its
$x$-component. The mutation also sends $z$
to the simple with the same index. Dually right mutation $R_a$
sends $\Omega^{-1}(a/b/a)$ to the simple indexed by $b$ and
fixes $c$, using the same calculation for the opposite algebra.
Hence the stable equivalence
\[
                         L_x\,\Omega V\,R_a^{-1}
\]
takes $c$ to $y$ and $b$ to $z$. The last local corners
have dimension $3+4-2\cdot2=3$ by the Euler form. Over
$k[d]/(d^3)$ every nonprojective indecomposable is simple or
its syzygy, so at most one shift is needed. Frobenius fixes every
index at every step. Reverse the changes by
Section~\ref{sec:fi5change} and apply Corollary~\ref{cor:green}
to obtain the asserted equivalence. Transfer from $J[2]$ by
Lemma~\ref{lem:jatop}. The outer automorphism acts by inner
automorphisms on the block of $F$ and on its Brauer correspondent
by Section~\ref{sec:fi5orth}.
\end{proof}

\subsection{Invariance of the equivalences for the remaining blocks}

\begin{proof}[Proof of Proposition~\ref{prop:fi5}]
Use the restrictions and mutations in
Sections~\ref{gr:17.7.6}, \ref{gr:17.7.7}, \ref{gr:17.7.13} and Appendix~\ref{app:fischer}.
The argument requires the isomorphism classes of the images in the stable
categories for the summands just determined, their inverses
and their composites. Thus it suffices to check invariance of
the sets of simple modules omitted and of the tilting complexes.
The maps in the approximations need not be chosen equivariantly.

For $\mathrm{Fi}_{22}[1]$ use Proposition~\ref{prop:fi22replay}
and for $3.\mathrm{Fi}_{22}[39]$ use Proposition~\ref{prop:fi22triple}
with target $H_2[1]$. Every simple module on both sides is fixed
under the required actions in these two cases. For the double
and sixfold covers apply Lemma~\ref{lem:fi22covers}, which takes
account of the sign character of the diagram group.

For the two blocks of $J$ use Propositions~\ref{prop:fi5extra}
and~\ref{prop:fi23second}, respectively. In particular for $J[1]$
one can use restriction to $H_3$ directly.

For $F[1,2]$ use Proposition~\ref{prop:fi24replay}.
For $F[1]$ use the composite through $J[1]$ to $\mathrm{Fi}_{22}[1]$
with the first five pairs and the successive tilting complexes
on both sides beginning with eleven summands. All projectives on both sides of
each calculation are individually fixed under Frobenius.

For $F[2]$ use the approximations of
Section~\ref{gr:17.7.7}. The first two pairs omit
$0,1$ on the $F$-side and $129,116$ on the $H$-side. On the
remaining projectives of $F$ the outer automorphism induces
$(3\,4)(6\,7)(9\,10)(11\,12)$. This follows from the ordinary
constituents after omitting $0$, distinguishing $6,7$ by the
two inductions. On $H[83]$ the permutation is
$(117\,118)(130\,131)(148\,149)(194\,195)$.
Frobenius alone fixes every index on both sides by the
calculation with the corner for $\omega$.

The shift by $[2]$ followed by the successive left mutations
at $9,13,10,9$ gives an invariant complex. Indeed, before the
common shift, the term in degree $-2$ cancels and it suffices to use
uniqueness for rigid two-term complexes as in
Section~\ref{gr:17.7.7}. The new permutation
replaces $(9\,10)$ by $(9\,13)$. The table there gives invariant
sets for all further mutations and for each restriction to a corner.

For $3.F[45,47]$ apply Propositions~\ref{prop:fi45replay}
and~\ref{prop:fi47replay} to the respective summands of vertex
$\DD P$. The product of the outer automorphism and Frobenius fixes all
simple modules on both sides. Hence each step is invariant, including
the shifts needed for the last simple module.

The invariant derived equivalences now follow from
Section~\ref{sec:fi5change}.
Apply Lemma~\ref{lem:jatop} in the order given by the table, using
Proposition~\ref{prop:fi5third} for $F[3]$.
\end{proof}

\subsection{The principal block of \texorpdfstring{$\mathrm{Fi}_{23}$}{Fi23} via triality}
\label{sec:fi5extra}

For $J[1]$ the calculation for $\mathrm{Fi}_{22}[1]$
can be avoided by restricting to $H_3$.

\begin{prop}\label{prop:fi5extra}
Let $p=5$. Then there is a splendid Rickard equivalence between
$J[1]$ and $H_3[1]$ invariant under Frobenius. Consequently
$J[1]$ satisfies
\eqref{eq:strong} for the whole stabiliser.
\end{prop}
\begin{proof}
Use the maximal subgroup $H_3$ of $J$, with table
\texttt{O8+(3).3.2} and class fusion to \texttt{Fi23} in
\cite{CTblLib,GAP}. The groups induced by the two normalisers on $P$ are
nested and have order $96$, so they coincide. At $P$ the principal projections on
$P\times C_2$ and $P$ give the regular bimodule of $kP$.
At a line $Q$ the centraliser in $J$ is $Q\times\mathfrak{S}_7$.
The centraliser in $H_3$ has order $3600$ by its table.
It contains $Q$ and hence is $Q\times\mathfrak{S}_6$, since
the subgroups of index~$7$ of $\mathfrak{S}_7$ are point
stabilisers. In the principal blocks the simple modules of
degrees $1,6,8,13$ on seven letters restrict after projection
to those of degrees $1,1,8,8$ on six letters, with indices
$1,2,4,3$ within the block, respectively. Use the fusion adding
a fixed point. The Cartan matrices agree under this permutation.
By adjunction and the argument with tensor products in Section~\ref{sec:fi5res},
restriction followed by projection induces a stable equivalence of
Morita type. It respects Frobenius and duality.

\emph{Ten pairs of simple modules and the first two corners.}
Number the simple modules according to the Brauer tables,
writing $S_i$ for $J$ and $T_j$ for $H_3$. Let $R$ and $S$ be
the matrices of restriction and induction, each followed by
projection to the principal block. The
following rows are sufficient, with $e_j$ denoting a unit row.
\[
\begin{array}{rcl}
 (R_i)_{i=1,3,4,5,10}&=&(e_1,e_{19},e_{18},e_2,e_3),\\
 (S_j)_{j=11,12,40,41,58}&=&(e_{26},e_{30},e_{48},e_{46},e_{45}),\\
 R_{20}&=&2e_{20}+e_{58},\qquad R_{28}=R_{29}=e_{39}+e_{57}+e_{104},\\
 S_{20}&=&e_3+2e_{20}+e_{35}.
\end{array}
\]
Let $M$ be the matrix of restriction of ordinary characters
between the two principal blocks, computed by inner products
in $H_3$. For the decomposition matrices $D_J,D_H$ solve
$D_JR=MD_H$ and $D_H S=M^{\mathrm{t}} D_J$. One can also obtain the
second equation, after multiplication on the left by $D_H^{\mathrm{t}}$,
by adjunction on projectives. The fifth power and inverse maps
on the $5$-regular classes show that Frobenius fixes the simple
modules on both sides. All are self-dual except for the dual
pair $S_{28},S_{29}$. By the Cartan matrices the last three
restriction rows and the last induction row exclude projective
summands. Thus the images are indecomposable. By self-duality
the image of $S_{20}$ is $T_{20}/T_{58}/T_{20}$.

Omit the first ten pairs. The remaining indices are
\[
              (20,28,29,35,50,66),\qquad(20,39,57,104,105,106).
\]
The covers of the pair $(48,40)$ restrict to the simples
$66,105$. Omit $(66,105)$. Its covers now restrict to
$50,106$, respectively, so $(50,106)$ may be omitted as well.
To find the inverse image of $T_{39}$, observe that in the first
corner the restricted covers at $(1,1)$ have classes
$S_{28}+S_{29}+S_{50}$ and $T_{39}$. Neither has a projective
summand. The first class is unchanged on the next restriction
and then becomes $S_{28}+S_{29}$. These are the classes of the
successive inverse images of $T_{39}$, by
Section~\ref{sec:fi5change} and the exclusion of projective
summands by the Cartan matrices.
Apply this argument also to the images of $S_{28},S_{29}$ and the
inverse image of $T_{20}$.

For the other four indices let $(a,b,u,v)=(20,35,28,29)$
and $(x,y,z,w)=(20,57,39,104)$, allowing interchange of $u,v$.
Restricting $D_J^{\mathrm{t}} D_J,D_H^{\mathrm{t}} D_H$ gives the Cartan matrices
\[
 \begin{pmatrix}3&2&0&0\\2&4&2&2\\0&2&4&3\\0&2&3&4\end{pmatrix},
 \qquad
 \begin{pmatrix}4&2&0&0\\2&5&2&2\\0&2&3&1\\0&2&1&2\end{pmatrix}.
\]
Denote the stable equivalence by $V$. Its inverse sends
$x$ to $a/b/a$ by self-duality and $z$ to $u/v$ after choosing
the order. Both $V(u)$ and $V(v)$ have class $w+y+z$.
Represent modules in the stable categories by modules
without projective summands.
The facts about duality and restriction are as in the proof
of Proposition~\ref{prop:fi5third}.

\emph{The radical layers of $P_w$.}
The claim is that $P_w$ has layers $w/y/z/y/w$. This needs only
the following ordinary constituents of the projective characters
in $H_3[1]$, all with multiplicity~$1$.
\[
\begin{array}{c|l@{\qquad}c|l}
20&20,57,58,119&39&43,70,117\\
57&57,70,110,117,119&58&58,71,111,118,119\\
104&110,117&106&110,111,119
\end{array}
\]
Use products of homomorphisms between three projective
modules as in Section~\ref{gr:17.7.13}. Work over the Witt ring
of $k$ with uniformiser $5$. The ordinary characters of this block
are rational of degree prime to $5$ by the table. Their central
idempotents are defined over the fraction field. Since the
decomposition numbers are $0$ or $1$, a lifted primitive
idempotent has absolute rank~$1$ on each of its constituents.
The ordinary components are therefore split.

Lift a set of orthogonal primitive idempotents, one for each
indecomposable projective, and let $\Lambda$ be the resulting
basic order. The coefficient of $1$ on the group algebra gives
the symmetrising form, with coefficient $\chi(1)/|H_3|$ of
valuation $-2$ on the matrix trace for $\chi$. Apply
Lemma~\ref{lem:orderpair}. In $\Lambda_{ij}=e_i\Lambda e_j$
write $a_{ij}$ for the valuation of the projection onto the
coordinate of a common constituent and $b_{ij}$ for that of
the intersection with its axis. Thus $b_{ij}+a_{ji}=2$.
For $i\ne j$ the difference $\delta_{ij}=b_{ij}-a_{ij}$ is
symmetric and belongs to $\{0,1\}$. It vanishes for a single
common constituent and takes the same value at both coordinates
for two common constituents.

For three distinct indices $i,j,h$ with exactly one shared
constituent, the products through $j$ in $\Lambda_{ih}$
are supported on that axis. Their minimum valuation minus the valuation
of the intersection with that axis is $n=a_{ij}+a_{jh}-b_{ih}\ge0$.
Some product survives reduction precisely when $n=0$.
The corresponding difference for the reverse product $n'$ satisfies
\[
                   n+n'=2-\delta_{ij}-\delta_{jh}-\delta_{hi}.
\]
Duality fixes the projectives and reverses products. Thus
$n,n'$ vanish together, so the sum of the three differences
is even. If two differences are $1$, both directions of
multiplication survive.

Now $\delta_{20,58}=1$. Otherwise every product through
$58$ in $e_{20}\Lambda e_{20}$ has valuation at least $2$ on
each axis. Its pairing with the radical of $e_{20}\Lambda e_{20}$
is zero modulo $5$ since the coordinates of the radical vanish
modulo $5$. Hence it reduces into the socle of
$e_{20} B e_{20}$, where $B=k\otimes\Lambda$. This socle is
$e_{20}(\operatorname{soc} B)e_{20}$ since both have dimension~$1$.
It annihilates modules without projective summands, contradicting
the nonzero product through the middle of
$T_{20}/T_{58}/T_{20}$ computed above. Applying
the triangle argument successively to
\[
 (20,58,57),\quad(20,57,106),\quad(106,57,104),\quad(104,57,39)
\]
gives successively
$\delta_{20,57}=\delta_{57,106}=\delta_{57,104}=\delta_{57,39}=1$.
In particular $e_w B e_z$ and $e_z B e_w$ are one-dimensional
and spanned by products through $y$. Their pairing by
multiplication is nonzero by symmetry.
Hence the path $w,y,z,y,w$ survives also in the corner on
the four idempotents, and its length forces the asserted layers by the
Cartan row.

\emph{The last four simple modules.}
Represent $V,V^{-1}$ by bimodules without projective bimodule
summands. Applying $V$ to
the short exact sequence for $u/v$ gives a surjection
$VV^{-1}(z)\to V(u)$. The middle module is $z\oplus P_w$.
Indeed it is $z$ plus projectives and the remaining class
is $2w+2y+z$ by the two rows above. Since
$\underline{\Hom}(V(u),z)=\underline{\Hom}(u,u/v)=0$,
the head of $V(u)$ has no factor $z$. Thus $P_w$ already
maps onto the head, hence onto $V(u)$. This proves $V(u)=w/y/z$.

On the first side take left mutation $L_a$ at $a$.
Exactly as in Proposition~\ref{prop:fi5third}, $a/b/a$
and the Cartan row at $a$ give a minimal left approximation
$P_a\to P_b$, and $L_a\Omega(a/b/a)$ is simple at $b$.
The simples $u,v$ are unchanged. Thus
\[
                  W=\Omega^{-1} V L_a^{-1}
\]
takes $b$ to $x$. Omit that pair and apply $\Omega$
on the target. The resulting equivalence $V_3$ satisfies
\[
                      V_3(u)=w/y/z,\qquad V_3^{-1}(z)=u/v .
\]
Indeed before omitting the pair the respective images under $W$ and
$W^{-1}$ are $\Omega^{-1}(w/y/z)$ and $\Omega(u/v)$.
For the latter, $L_a$ preserves the extension on $u,v$
since it preserves both simple modules and is a derived
equivalence. The injective hull $P_z$ and projective cover
$P_u$ remain projective in the corners. Hence restriction
of the defining exact sequences gives the corresponding
cosyzygy and syzygy there, up to projectives. The shift
cancels both.

Now take left mutation $L_w$ on the target. The path above
gives a minimal left approximation $P_w\to P_y$. In the
target corner $B$ write $h_1 h_2 h_3 h_4\ne0$ for that
product in order, with $h_1\in e_w B e_y$. The elements
$h_1,h_1h_2h_3$ are independent since $h_2h_3$ is
nilpotent. They span $e_w B e_y$, and $h_1h_2$ spans
$e_w B e_z$. This proves the approximation claim.
The kernel of the cover of $w/y/z$ is $y/w$. Consequently
$L_w\Omega V_3$ takes $u$ to the simple at $y$, by the
calculation of $\Hom$ from the two-term complex. Its inverse takes $z$
to $\Omega^{-1}(u/v)$ since $L_w$ fixes $z$. Omit $u,y$.
The injective hull $P_v$ restricts to an injective module, so
the inverse image of $z$ is now
$\Omega^{-1}v$. A shift makes this image simple. On the two
remaining vertices, one on either side, the diagonal Cartan
entries are $3+4-4=3$ and $2+5-4=3$ by the Euler form.
The local symmetric algebras are $k[d]/(d^3)$, so a final
shift makes the simple modules correspond.

Frobenius fixes every index used in the mutations and restrictions.
Undo these steps by Section~\ref{sec:fi5change} and apply
Corollary~\ref{cor:green}. For $H_3$ use the torus of
Section~\ref{sec:fi5orth} in $L_3$ and Lemma~\ref{lem:jaup}
for the whole diagram group. Now apply Lemma~\ref{lem:jatop},
since $J$ has trivial outer automorphism group~\cite[p.~177]{Atlas85}.
\end{proof}

\subsection{Uniqueness of the basic order}

In several calculations in
Section~\ref{gr:17.7.13} and Appendix~\ref{app:fischer} one can use
the dimension of the centre in place of a module on which a
particular path of length~$2$ acts nontrivially.

\begin{lem}\label{lem:fiorderunique}
Let $\mathcal{O}$ be the Witt ring of $k$ and let $\Lambda$
be a split basic symmetric $\mathcal{O}$-order with a complete
set $e_1,\ldots,e_n$ of primitive orthogonal idempotents.
Suppose the algebra over the fraction field is split semisimple
with $r$ simple factors and the symmetrising form has coefficient
$p^{-2}u_h$, $u_h\in\mathcal{O}^\times$, on the matrix trace
in factor $h$. Assume the centre after reduction has dimension
$r$. Let $D_{hi}$ be the rank of $e_i$ in factor $h$ and
assume the following.
\begin{enumerate}
\item $D$ has entries $0,1$, of which $N$ are $1$. Every column
has at least two nonzero entries. Two distinct columns are both
nonzero in at most two rows. There are $s$ pairs of columns with
two such rows and
\[
                      1+N-n-s=r .
\]
\item Take any three columns nonzero in the same row.
Either two of the three pairs occur together in a second row,
or none does. In the latter case there is a fourth column nonzero
in the given row and sharing two rows with each of the three,
or the three projectives are fixed by a contravariant duality
of the order preserving the given row.
\item In the free abelian group on the incidences $(i,h)$ of
a column and a row, the $s$ vectors
\[
             [i,h]-[j,h]-[i,l]+[j,l]
\]
for pairs sharing two rows $h,l$ are linearly independent
over $\mathbb{Q}$.
\end{enumerate}
Then for each pair of distinct columns $i,j$ sharing two rows,
the lattice $e_i\Lambda e_j$ is defined in the sum of its two
projections by a single nontrivial congruence modulo $p$.
The multiplication after reduction is determined up to
isomorphism by $D$ and the
ratios of the residues of $u_h$.
\end{lem}
\begin{proof}
Use Lemma~\ref{lem:orderpair} with $\pi=p$ and
$S_i=\{h\mid D_{hi}=1\}$. Thus, with the $e_i$ as diagonal
matrices, $e_i\Lambda e_i$ is equal to
\[
 \mathcal{O}\mathbf{1}+
 p\{(t_h)_{h\in S_i}\in\mathcal{O}^{S_i}:
                       \sum u_h t_h=0\bmod p\}.
\]
In particular $\sum_{h\in S_i}u_h$ is zero modulo $p^2$.

For $i\ne j$ let $p^{m_{ij}^h}\mathcal{O}$ be the projection of
$e_i\Lambda e_j$ at $h$. By the same lemma the intersection with
that axis has exponent $2-m_{ji}^h$, and
$g_{ij}^h=2-m_{ji}^h-m_{ij}^h$ is $0$ or $1$. It is $0$
for a single common row and takes the same value at both
coordinates for two common rows. In the case of value $1$,
divide the entries at each $h$ by $p^{m_{ij}^h}$. The image of
the resulting lattice modulo $p$ is a line of nonzero slope.

After reduction the direct sum of the radicals of the algebras
$e_i(k\otimes\Lambda)e_i$ has dimension $N-n$. Its elements
commute with these algebras and annihilate each
$e_i(k\otimes\Lambda)e_j$ with $g_{ij}^h=0$. A pair with
$g_{ij}^h=1$ imposes at most one linear equation for
centrality, namely, for representatives $p t_i$ and $p t_j$,
\[
              t_{ih}-t_{jh}=t_{il}-t_{jl}\pmod p.
\]
Indeed after dividing by $p$ the commutator must belong to
$e_i\Lambda e_j$, so the two coordinate differences must act by
the same scalar on the line just described. This condition also
suffices in both directions. Adjoining the identity gives central
elements spanning a space of dimension at least $1+N-n-s=r$.
As the centre has dimension $r$, all $s$ conditions must occur.
Thus $g_{ij}^h=1$ for every pair sharing two rows. For a group
block the dimension follows by lifting class sums, multiplying by
the block idempotent and passing to a basic algebra.

Fix a row $h$ and suppress it in the exponents. Let $c_i=0$ at
one vertex and $c_j=g_{ij}$ for every other vertex. Condition~(2)
gives $g_{jl}=|c_j-c_l|$ for all distinct $j,l$. For three distinct
vertices let $t_{ijk}=m_{ij}+m_{jk}+m_{ki}-2$. They share only
this one row by (2). The products through $j$ are supported on
its axis, whence $t_{ijk}\ge0$ by the intersection formula.
The sum for the two orientations is $2-g_{ij}-g_{jk}-g_{ki}$,
so both values vanish unless $c_i=c_j=c_k$. In that case both
are $1$. Indeed, if there is a fourth vertex with a different
value of $c$, adding the three sums of exponents around the
triangles through that vertex and subtracting the sums for the
three pairs of opposite edges incident to it gives
$3\cdot2-3\cdot1=3$. Otherwise duality exchanges the two orientations and
preserves the valuation of the product around the cycle.

It is therefore possible to take
\[
                m_{ij}=(2-g_{ij}+c_j-c_i)/2.
\]
These numbers have the required sums on edges and triangles.
The differences from the actual exponents are skew with
zero sum on every triangle, so are differences of integers
attached to the vertices. Conjugate by diagonal matrices with
entries powers of $p$, independently in each factor. Conjugation
by diagonal matrices of units now multiplies the slopes in one
direction for each pair by the monomials with exponents in~(3),
up to inversion. By Smith normal form and algebraic closedness,
these monomials can take arbitrary nonzero values over $k$.
Lift the units and take all those slopes to be $1$. The
reverse slopes are then $-u_h/u_l$ by the perfect trace pairing, when
the coordinates are ordered $h,l$. This describes all
lattices inside the ordinary matrix algebras, with multiplication
there. Only residues of the ratios enter, as asserted.
\end{proof}

In the applications of this lemma, the ordinary characters in
question have fields unramified at $5$ and their multiplicities
in the selected indecomposable projective characters are $0$
or $1$. Thus their Schur indices over the fraction field of
the Witt ring are $1$. For a group with $|G|_5=25$ take
$u_h=25\chi_h(1)/|G|$. Obtain the multiplication
tables of the basic algebras of the blocks by choosing bases of
these lattices, multiplying in the ordinary matrix algebras,
expanding in the same bases and reducing modulo $5$.

\subsection{The principal block of \texorpdfstring{$\mathrm{Fi}_{22}$}{Fi22}}
\label{sec:fi22replay}

\begin{prop}\label{prop:fi22replay}
Let $p=5$. Then restriction from $\mathrm{Fi}_{22}[1]$ followed
by projection to $H_2[1]$ induces a stable equivalence which
lifts to a splendid Rickard equivalence invariant under Frobenius
and the outer automorphism centralising $H_2$. Thus $\mathrm{Fi}_{22}[1]$
satisfies \eqref{eq:strong} for the whole stabiliser.
\end{prop}

\begin{proof}
Let $G=\mathrm{Fi}_{22}$ and $H=H_2$. Use the
calculation under \emph{Restriction from $\mathrm{Fi}_{22}$
and its covers} in Section~\ref{gr:17.7.13}. The following argument gives another
determination of the basic algebras and the inverse image
of $T_6$ without using paths in the algebra after the
first change of tilting complex. Work with right modules.
Write $S_i$ for simple module $i$ in the Brauer table of $G$
and $T_j$ for simple module $j$ within the principal block
of $H$. The two lists of indices in the full tables are
\[
\begin{array}{c|rrrrrrrrrrrrrrrr}
G&1&2&3&4&6&11&14&20&26&27&31&38&45&49&52&54\\
H&1&2&3&4&5&6&12&13&28&29&35&36&37&47&48&49 .
\end{array}
\]
Restriction preserves tensor products and gives a stable
equivalence of Morita type before projection by
Section~\ref{gr:17.7.6}. After projection to the principal
blocks this gives the first five pairs of Appendix~\ref{app:fischer}.
\[
\begin{array}{c|rrrrr}
 S&1&2&4&6&27\\
 T&1&5&2&4&15
\end{array}
\]
The last uses the tensor product on the triple cover before
projection. By the restriction, induction and tensor calculations
in Section~\ref{gr:17.7.13} the following modules also correspond
for the same functor.
Slashes separate radical layers starting with the head.
A sum denotes the direct sum of the indicated simple modules in one layer.
\[
\begin{array}{c|c|c}
 &G&H\\ \hline
 a_3&3&3/7/3\\
 a_{14}&14&8/(2+3+13)/8\\
 b_3&3/(1+14)/3&3\\
 b_6&(11+38)/(2+6+20+45+49)/(11+38)&6\\
 a_{11}&11&6/10/6\\
 w&20/(3+38)/20&6/9/6
\end{array}
\]

\emph{The modules over the two basic algebras.}
Apply Lemma~\ref{lem:fiorderunique}. On either side there are
$20$ rational ordinary characters of degree prime to $5$ and
$16$ columns. The decomposition numbers are $0$ or $1$. Each
column has at least two nonzero entries and two distinct columns
meet in at most two rows. This gives the following ranks over
$\mathbb{F}_2$.
\[
\begin{array}{c|rr|rr|r}
  & N&s&\operatorname{rank} A&\operatorname{rank} B&
                    \#\{\text{zero rows of }A\}\\ \hline
 G&58&23&22&23&6\\
 H&55&20&19&20&3 .
\end{array}
\]
The rows of $A$ correspond to triples of columns nonzero
in a common row of the decomposition matrix. Its columns
correspond to pairs with two common rows. Its entry is $1$
if the pair is contained in the triple and $0$ otherwise.
Each row has even sum. The rows of $B$ are the vectors in
Lemma~\ref{lem:fiorderunique}(3) reduced modulo $2$.
For each zero row of $A$ the table gives the common row of the
decomposition matrix and a fourth column as in~(2).
\[
\begin{split}
G&\quad (38,31),(56,3),(57,54),(58,38),(64,31),(65,38),\\
H&\quad (60,10),(61,9),(62,9).
\end{split}
\]
Order the two common constituents by increasing ordinary index,
take slope $1$ for $e_i\Lambda e_j$ with $i<j$, and take $c_i=0$
for the first vertex of each row.

For each nonsimple entry with simple head $i$ in the
six pairs, compose the projective cover with the embedding into
the injective hull to express the module as the image of an
endomorphism in the radical of $\operatorname{End}(P_i)$. Solve for such
maps vanishing at all vertices outside the listed factors.
In each case this linear space has dimension~$2$ and contains
the socle map. All choices outside the socle have the same image.
Indeed after rescaling they differ by a socle map, and the
socle is already in the image of the radical, where the maps
agree.

For $b_6$ use $P_{11}\oplus P_{38}$ both as projective cover
and as injective hull. For each matrix entry require vanishing
outside $\{2,6,11,20,38,45,49\}$. Modulo
the diagonal socle maps the dimensions are
$\left(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\right)$.
One can choose coordinates $x,y$ on
the first diagonal, $d$ on the second, $b,c$ off the diagonal.
At $2,6,20$ the sole potentially nonzero entries are
$4y,4d,4d$ respectively. At $45,49$ the potentially
nonzero submatrices are respectively
\[
 \begin{pmatrix}4x&4c\\ b&3d\end{pmatrix},\qquad
 \begin{pmatrix}3x+y&4c\\ b&3d\end{pmatrix}.
\]
For these coordinates take the following bases, with row
vectors for the projectives. In a diagonal entry with ordered
support and last index $l$, use the radical basis modulo the
socle
\[
  r_h=5(e_h-(u_h/u_l)e_l)
\]
for the indices strictly between the first and last. Here
$e_h$ denotes a coordinate vector. At $11$ take
$x r_{49}+y r_{50}$ and at $38$ take
$d(r_{58}+3r_{60}+r_{63})$. For the maps from $11$ to $38$
and from $38$ to $11$ use $c$ and $b$, respectively, times
$5e_{60}$. These maps vanish at all excluded vertices.
For two common coordinates, divide by the indicated powers of
$5$ and take as basis a lift of the residue line with first
coordinate $1$, followed by $5$ times the second coordinate
vector. At each of the five vertices the entries above are
obtained by multiplying the first basis vector of a summand of
the domain into the second of a summand of the range.

All five ranks are $1$ for the given image. Thus
$yd\ne0$, $y=x$ and $bc=3xd\ne0$. Rescaling the two summands
of the projective cover and of the injective hull independently
gives $b=c=d=1$, $x=y=2$. Adding maps from the head to the socle
again leaves the image unchanged, since both simple summands of
the socle of the hull are in the image of the radical of the cover.
This determines the module up to isomorphism over $k$.

\emph{Cones and mutations.}
Use the tilts at $14,7,12$ of Section~\ref{gr:17.7.13} to
obtain the pairs $(3,3),(14,10)$. In the notation there
$U$ is the first entry of $b_6$. At rank~$9$ its restriction
is isomorphic to $\Omega^4 S_{20}$. To check this directly
use the image of the endomorphism just given, restricting
to the remaining vertices. Both modules have multiplicities
$(2,1,0,0,2,1,1,0,0)$ in increasing index order.
Equating the actions of the algebra on either side of a
homomorphism between them gives a solution space of dimension
$3$. Among the $5^3$ solutions over $\mathbb{F}_5$ there is
one of full rank at every vertex. Thus $\Omega^4 S_{20}$
corresponds to $\Omega^3 T_6$. After a syzygy on the target delete
$(20,6)$. Continue with the three left mutations at $31$,
then the remaining changes and deletions there through
$(31,13)$. In using the restrictions of corresponding projective
covers and the maps of modules, apply
Proposition~\ref{ap:lifting:prop:cuts}. The remaining indices
are $45,8$, each with regular module of radical layer lengths
$1,2,1$. By the argument in Section~\ref{gr:17.7.13} at the
end of the calculation for this principal block, a shift makes
the last simple modules correspond. Indeed the length of the
image modulo projective summands is odd, so a syzygy or cosyzygy
strictly decreases the length whenever it exceeds $1$.

Frobenius fixes all the initial simple modules. The outer
automorphism chosen in Section~\ref{sec:fi5res} centralises $H$
and fixes the simple modules of $G[1]$ by Section~\ref{sec:fi5orth}.
Restriction followed by projection is invariant under these actions. Apply
Lemma~\ref{lem:suzstages} and Corollary~\ref{cor:green},
then use the equivalence for $H_2$ by Lemma~\ref{lem:jatop}.
\end{proof}

\subsection{The groups \texorpdfstring{$2.\mathrm{Fi}_{22}$ and $6.\mathrm{Fi}_{22}$}{2.Fi22 and 6.Fi22}}

\begin{lem}\label{lem:fi22covers}
The stable equivalences from $2.\mathrm{Fi}_{22}[39]$ and
$6.\mathrm{Fi}_{22}[107]$ to $H_2[1]$ given by restriction and
projection lift to splendid Rickard equivalences. These are
invariant under the stabilisers of the blocks and $P$, acting
on the subgroup as in Section~\ref{sec:fi5res} and keeping the sign twist on $H_2$ after removal of the central character.
\end{lem}

\begin{proof}
For the double cover it suffices to determine just one of
the last five images. For $6.\mathrm{Fi}_{22}$ group two
rows in the table of Section~\ref{gr:17.7.13} together to
obtain invariant sets of projectives.

Write $S_i$ for a simple module of a covering group, $T_j$ for one
of $H_2$, and $P_i,Q_j$ for their respective covers. Use the
indices in the Brauer tables for the covers and number the simple
modules of $H_2$ within its principal block. Write composition multiplicities additively
and separate radical layers by slashes, starting with the head.
In both cases suppress the common central character on the
subgroup and remove projective bimodule summands.

\emph{The double cover.}
Use the calculation in Section~\ref{gr:17.7.13} from the
four endotrivial modules of dimension $5824$ through the
determination of the arrows at $72$. In particular this gives
the images at $60$ and $63$ through $72$ up to the
common choice of exponent $5$ or $-5$. Take $5$ first.
Omit $60,71$ and their images. The restriction of $P_{60}$
has class $2(67)+2(68)+96$, which excludes a projective summand
in this corner. Its image in the stable category is the restriction
of $Q_3$, whose endomorphism space in that category has dimension~$1$.
Thus the restriction of $P_{60}$ is indecomposable. Take the kernel
of its projections onto $67,68$ together and divide by the copies
of both in the socle. This gives $96$. Indeed the spaces of maps
in the stable category to each of $67,68$ and from each into the
kernel have dimension~$1$, computed on the $H_2$-side. Nonzero
maps to distinct simples are jointly surjective, and dually for
the inclusions. Apply the equivalence to these triangles. For
$H_2$ adjoin the projective cover $Q_1\oplus Q_2$ of the sum
of the two images in the corner before taking the kernel, and
adjoin an injective hull of this sum before taking the cokernel.
For the dimensions of the Hom spaces in the stable category,
solve the equations for module homomorphisms and factor out the
span of composites through the remaining projectives. With the
cover adjoined the kernel has class
\[
          2T_1+2T_2+3T_7+3T_8+T_{11}+T_{12}+T_{13}.
\]
One obtains dimension~$1$ in each direction indicated, so
these triangles determine the image of $96$.

\emph{The group $6.\mathrm{Fi}_{22}$.}
Use the images in the paragraph on $6.\mathrm{Fi}_{22}$ in
Appendix~\ref{app:fischer}. In the orientation where
$217$ has image $11/9/14$, the image at $231$ is the image
of the map
\[
       Q_{13}\oplus Q_{14}\oplus Q_{15}\longrightarrow
       Q_9\oplus Q_{10}
\]
in the open orbit specified there. At $229$ use the reverse
map in the open orbit. The other orientation interchanges
$217,223$ and $219,221$ and also $229,231$. Thus both
modules are specified up to isomorphism before any mutations.

\emph{Simultaneous mutations.}
Use the following operations on the $H_2$-side. Each row
starts with the indicated power of $\Omega$, then lists the
sets of projectives for successive simultaneous left mutations,
then the pairs to omit. Read the two parts independently.
\[
\begin{array}{c|r|l|l}
 \text{rank}&\text{exponent}&\text{sets}&\text{pairs}\\ \hline
 16&0&&(60,3),(71,6)\\
 14&1&\{1,2\},\{7,8\}&(67,11),(68,12)\\
 12&3&\{1,2\}&(65,7),(66,8)\\
 10&-2&\{4,5\},\{9,10\}&(69,1),(70,2)\\
 8&-2&&(63,9),(64,10)\\
 6&3&&(72,13)\\
 5&0&\{4,5\},\{4,5\}&\\
 5&-1&&(96,16)\\ \hline
 16&0&&(191,4),(193,5),(199,1),\\
  &&&(201,2),(207,3),(233,16)\\
 10&0&\{14,15\},\{9,10\}&(217,11),(219,12),(221,10),(223,9)\\
 6&2&&(229,6)\\
 5&1&&(209,15),(211,14)\\
 3&-1&\{13\}&(225,8),(227,7)\\
 1&-1&&(231,13)
\end{array}
\]
The targets of the approximations of the first
index in each set, in order, are
\[
 7,\ 1+11,\ 7+13,\ 9,\ 1+4+14,\ 16,\ 15
 \qquad\text{and}\qquad 9,\ 11+14,\ 7+8.
\]
For the double cover see also Section~\ref{gr:17.7.6}.
The table can be checked by simultaneous mutations
on the given modules. For each set $I$ in the table let $Q'$
be the sum of the current projectives outside $I$. For $i\in I$
and $Q_j$ in $Q'$ take a basis of
\[
 \Hom(Q_i,Q_j)\big/
 \bigl(\operatorname{rad}(Q',Q_j)\Hom(Q_i,Q')\bigr).
\]
Here products denote composition, with the right factor applied
first. Lifting these bases gives the components of the minimal
left approximation. This gives the targets above, with the
second target in each pair obtained by sign.

Form the tilting complex $T$ by replacing each $Q_i$ for $i\in I$
by its approximation complex in degrees $-1,0$. Use chain maps modulo
homotopy to compute $\End(T)$ and precomposition to evaluate
$\mathbf{R}\Hom(T,U)$ on each current module $U$. To remove the
cohomology in degree $1$, take its projective cover. Lift the
generators to maps from the corresponding summands of $T[-1]$
to $U$, and replace $U$ by the cone of the resulting map.
Indeed, applying $\mathbf{R}\Hom(T,-)$ now gives cohomology only
in degree $0$, by the surjectivity of the cover. Discard projective
summands of this module. This gives the image in the stable category since the
domain of the map to $U$ is perfect.

In particular for $6.\mathrm{Fi}_{22}$, after the first six deletions
the two approximations at $14,15$ have targets $9,10$
respectively. The next targets at $9,10$ are $11+14,12+15$.
The four images at $217,219,221,223$ now have multiplicity
vectors $e_{11},e_{12},e_{10},e_9$, respectively, where $e_j$
denotes the unit vector at $j$. Thus remove all four pairs
together. For each further row take the indicated syzygies,
mutations and restrictions in that order.

For $2.\mathrm{Fi}_{22}$, just before omitting $(96,16)$,
the two Cartan matrices in the orders
\[
        75,92,96,93,76\qquad\text{and}\qquad4,15,16,14,5
\]
are tridiagonal with diagonal $3,2,3,2,3$ and neighbouring
entries $1$. The two projective covers restricted to the remaining vertices have
rows $92+93$ and $15+14$. Each splits as a sum of simples
on separate components. Thus the sets of simples correspond.
Omit them and restrict the covers for the new pairs to relate $75,76$ with $4,5$.

All the sets used for mutation or omitted in restriction are
invariant under the given actions. Changing the sign of
the exponent for the double cover interchanges the two sets
$\{63,64\},\{65,66\}$, both invariant. The change of orientation
on $6.\mathrm{Fi}_{22}$ likewise preserves invariance.
Reverse the changes by Section~\ref{sec:fi5change} and use
Corollary~\ref{cor:green} with these actions.
\end{proof}

\subsection{The first two blocks of \texorpdfstring{$\mathrm{Fi}_{24}'$}{Fi24'}}

\begin{prop}\label{prop:fi24replay}
For $F[1]$ and $F[2]$ the equivalences used in
Proposition~\ref{prop:fi5} take the indicated simple modules to
one another at each restriction to corners. Both blocks satisfy \eqref{eq:strong} for the
whole stabiliser.
\end{prop}
\begin{proof}
For $F[1]$ take the eigenspace of $t$ for $1$ as in
Section~\ref{sec:fi5res}. Compose with restriction from $J$
followed by projection to the principal block of
$2.\mathrm{Fi}_{22}$, which is isomorphic to that of $\mathrm{Fi}_{22}$
by the central quotient. The calculation
under \emph{The simple Fischer group of largest order} in
Section~\ref{gr:17.7.13} applies to this composite. Indeed
passage to this eigenspace removes only projective
bimodule summands, and projection to the principal covering
block of $F.2$ gives an isomorphism of block algebras. Thus on
$5$-regular classes this gives the successive images
\[
    (1,8,9,10,26-8)\longmapsto(1,3,5,4,20)
                       \longmapsto(1,2,4,6,11)
\]
of that calculation. The first list denotes ordinary
characters restricted to the regular classes, the second
and third give indices of simple modules. Use its changes at ranks $11$ down to
$2$. In particular the modules denoted there by $cX$ are
the restrictions of the projective covers of a pair $X$.
They correspond in the stable categories by the argument
following Proposition~\ref{ap:lifting:prop:cuts}. At rank $5$
the Hom space in the stable category used for the cone giving
$(10,27)$ has dimension~$1$. At rank $4$ the classes of the summands
of $c^3 10$ distinguish the pair $(9,49)$, so the same
functor is followed to the last algebras of dual numbers.

For $F[2]$ use the images of $0,1$ and the two inductions
at $117,118$ of Section~\ref{gr:17.7.7}. In particular the
module $X$ there lifting to $\chi_3+\chi_{16}$ is an
indecomposable trivial source module with vertex a line. Its image
at the idempotent of $kZ$ for $\omega$ bounds the
multiplicities for the image of $S_2$ and gives the inverse
at $124$ by the calculation there. Use the table of
restricted projectives beginning with the cover at $116$,
then the table of shifts and mutations beginning with
$117,118$. This takes account of both orders of the two
summands at $194,195$.

These changes therefore apply to the specified functors.
The sets used for mutation and restriction are invariant for
$F[1]$ by Section~\ref{sec:fi5orth}, and for $F[2]$ by the
permutations and the calculation with two-term complexes in
Section~\ref{gr:17.7.7}. Reverse the changes by
Section~\ref{sec:fi5change} and apply Corollary~\ref{cor:green}
and Lemma~\ref{lem:jatop}, using Proposition~\ref{prop:fi22replay}
for the first comparison and the equivalence for $H_3^+$ for the
second.
\end{proof}

\subsection{The faithful blocks of \texorpdfstring{$3.F$}{3.F} with inertial quotient of order \texorpdfstring{$32$}{32}}

\begin{prop}\label{prop:fi47replay}
For $3.F[47,48]$ the stable equivalences with $D[1]$ used in
Proposition~\ref{prop:fi5} lift to splendid Rickard equivalences
invariant under the respective stabilisers of the block and $P$.
Both blocks satisfy \eqref{eq:strong}.
\end{prop}
\begin{proof}
Use the summand with vertex $\DD P$ for $3.F[47]$ and
$D[1]$ in Section~\ref{sec:fi5res}. No lift is needed for
$3.F[45]$ in this proof.
Use the $228$ possible decomposition matrices for $47$ in
Section~\ref{gr:17.7.13}. Write $[i]$ for the restriction of
$\chi_i$ to the $5$-regular elements of $3.F$.

\emph{The six pairs.}
Write $T_i$ for the simple modules of $D$. With $L$ in
place of the simple module denoted there by $J$, the six
images in Section~\ref{gr:17.7.13} are as follows.
\[
\begin{array}{c|cccccc}
 &A&B&C&E&L&M\\ \hline
 & [113]&[121]-[113]&[123]&[127]-[121]+[113]&[129]-[123]&[199]-[113]\\
 \text{image}&T_1&T_8&T_7&T_{18}&T_{17}&T_2 .
\end{array}
\]
In all $228$ possibilities the first five characters are
distinct irreducible Brauer characters and $[135]=E+L$.
The last character is multiplicity-free, of length $1,2,3,4,5$
in $15,60,87,54,12$ cases respectively.
Taking the dual and applying the outer involution fixes
every ordinary character of the block, hence every simple
module up to isomorphism.

Section~\ref{sec:fi5res} gives the same summand of vertex
$\DD P$ as Section~\ref{gr:17.7.13}. In the comparison of
the Green correspondents for the image of $C$, the linear
character by which the actions may differ is trivial since
$A$ goes to $T_1$. For the last pair use the trivial source
module $W$ with vertex a line and lift of character
$\chi_{113}+\chi_{199}$. The quotient of the kernel of
$W\to A$ by the image of $A\to W$ is semisimple by
multiplicity one and duality. It is simple since it
corresponds to $T_2$ in the stable category and no simple
module in the block is projective. Thus only fifteen matrices
remain. None of these arguments requires the lift for $45$,
by the argument with the projected restrictions of
$109,110,113,114$ at the end of Appendix~\ref{app:fischer}.

For the basic orders now use the equations on triples in
Section~\ref{gr:17.7.13}. The nonzero product on the module
with layers $A/B/A$ gives $\delta_{AB}=1$. This excludes three
of the fifteen matrices. For the other twelve the equations
determine all the congruences on the ten columns common to
these matrices. For $D[1]$ the absence of a self-extension of
the trivial module excludes the zero solution.

\emph{The remaining simple modules.}
One can now use the corner of dimension $101$ and its
subalgebra of dimension $50$ in Section~\ref{gr:17.7.13}.
Apply the calculation from the restrictions of the projectives
at $9,10,4,8$ through the shift at rank $2$. The restrictions
of corresponding projective covers and the maps determined up
to scalars in the stable category give the images under the
specified functor. A shift then makes the last simple modules
correspond, as for $\mathrm{Fi}_{22}[1]$ in
Section~\ref{gr:17.7.13}.

By Sections~\ref{sec:fi5orth} and~\ref{sec:fi5res}, the
product of Frobenius and the outer automorphism fixes every
simple module on both sides and preserves the bimodule up
to isomorphism. Thus the tilting complexes on the successive algebras obtained
from $D[1]$ and
the pairs omitted at each step are invariant. Reverse the
changes as in Section~\ref{sec:fi5change} and apply
Corollary~\ref{cor:green} and
Lemma~\ref{lem:jatop}. Conjugation gives block $48$.
\end{proof}

\subsection{The faithful blocks of \texorpdfstring{$3.F$}{3.F} with inertial quotient of order \texorpdfstring{$96$}{96}}

\begin{prop}\label{prop:fi45replay}
The stable equivalences from $3.F[45,46]$ to $J[1]$ used in
Proposition~\ref{prop:fi5} lift to splendid Rickard equivalences
invariant under the respective stabilisers of the block and $P$.
Both blocks satisfy \eqref{eq:strong}.
\end{prop}
\begin{proof}
Take the summand of vertex $\DD P$ for $45$ and $J[1]$ in
Section~\ref{sec:fi5res}, suppressing the common central character.
It is the summand used in Appendix~\ref{app:fischer} for
the faithful blocks $45,46$. At a line the Brauer construction
of the whole bimodule for restriction and projection has an extra
summand. Hence its composition multiplicities give only bounds.
Use the four pairs of simple and projective characters for $45$
in Section~\ref{gr:17.7.13} and the calculation of the remaining
twelve columns in Appendix~\ref{app:fischer}. Apply the changes
of algebras there. In particular at rank $4$ the dimensions of
the Hom spaces in the stable category from the end term of
each almost split triangle distinguish the two summands of
the middle term. This gives $205/249$ for the inverse image of
$29$, before the four cosyzygies. At rank $2$ a shift makes
the simple modules for the edges incident to the truncated
vertices correspond, by the argument there using Green walks
and Duffield~\cite[Definition~4.3, Lemma~4.4 and
Theorem~4.5, with the intervening description of Green walks,
in arXiv:1509.02478v7]{ar150902478}.
Thus all the pairs are for the equivalence induced by the
specified summand. By Sections~\ref{sec:fi5orth} and~\ref{sec:fi5res},
the product of the outer automorphism and Frobenius fixes
every simple module. Reverse the changes as in
Section~\ref{sec:fi5change} and apply Corollary~\ref{cor:green} and
Lemma~\ref{lem:jatop}, using Proposition~\ref{prop:fi5extra}
for $J[1]$. Conjugation gives block $46$.
\end{proof}

\subsection{The faithful blocks of the triple cover of \texorpdfstring{$\mathrm{Fi}_{22}$}{Fi22}}
\label{sec:fi22triple}

\begin{prop}\label{prop:fi22triple}
For $3.\mathrm{Fi}_{22}[39,40]$ the stable equivalences given by
restriction to $C_3\times H_2$ and projection lift to splendid
Rickard equivalences invariant under the respective stabilisers.
Thus both
blocks satisfy \eqref{eq:strong}.
\end{prop}
\begin{proof}

Write $S_i$ for the simple modules of block $39$, with
indices in the Brauer table
\[
60,62,64,66,68,70,76,78,84,88,94,102,110,114,124,126 .
\]
Number the simple modules $T_j$ within the principal block of
$H=H_2$. Remove the common central character on $C_3$.
By Section~\ref{sec:fi5res}, restriction followed by projection gives a stable
equivalence of Morita type.

\emph{The automorphism and duality.}
The lift $\alpha$ of the outer automorphism centralising
$H$ in the quotient fixes the complement $H$ to $C_3$ pointwise, since
$H^{\mathrm{ab}}=C_2$, and inverts the centre. Use the fusion
into \texttt{3.Fi22.2}, interchanging the classes of each
fibre of size $2$, restricted to $5$-regular classes. The product
of $\alpha$ and Frobenius fixes every simple module of
block $39$, by the fifth power map. Separately they exchange
the blocks. Taking the dual and applying $\alpha$ gives a
contravariant duality on block $39$ interchanging just
$66,68$. It corresponds to ordinary duality on $H$, where
each $T_j$ is self-dual. Indeed restriction and induction
with block projection respect these dualities and
Krull--Schmidt allows the removal of the projective
parts.

Remove the projective summands of the two bimodules as in
Appendix~\ref{app:fischer}. The images needed there are
determined before restriction to the corners, allowing
$66,68$ to be interchanged throughout as in
\emph{Presentations of four modules}. The presentations and
the maps involving the restrictions of projective covers give
the pairs under \emph{Successive corners}, starting with
\[
       (60,62,76,84,114)\longmapsto(1,15,3,7,6).
\]
The only mutations are the right mutations at $11$ and $16$.
The corresponding left approximations over the opposite
algebras have targets $P_9$ and $P_{10}$, respectively.
Lemma~\ref{lem:suzstages} applies since $\alpha\Frob$ fixes
every index and preserves the isomorphism class of the bimodule
given by restriction and projection. Its powers suffice modulo
inner automorphisms, since $\alpha^2$ is inner and
each of $\alpha,\Frob$ exchanges the two blocks.
Include the central character and apply Corollary~\ref{cor:green}.
Conjugate to obtain the other block, then use the equivalence
for $H_2$ of Section~\ref{sec:fi5orth} and Lemma~\ref{lem:jatop}.
\end{proof}

\subsection{The nonprincipal block of \texorpdfstring{$\mathrm{Fi}_{23}$}{Fi23} with defect group of order \texorpdfstring{$25$}{25}}

\begin{prop}\label{prop:fi23second}
Let $p=5$. Then induction from $2.\mathrm{Fi}_{22}[39]$ followed
by projection to $J[2]$ induces a stable equivalence which lifts
to a splendid Rickard equivalence invariant under Frobenius.
If \eqref{eq:strong} holds for the block of the double cover,
then it holds for $J[2]$ and $F[3]$.
\end{prop}
\begin{proof}
Use the induction in the calculation under \emph{The two
blocks of $\mathrm{Fi}_{23}$} in Section~\ref{gr:17.7.13}.
This is the equivalence verified at $P$ and its lines in
Section~\ref{sec:fi5res}. Write $T_i,S_j$ for the simple modules
of the double cover and of $J$ respectively, with indices in
the Brauer tables of \cite{CTblLib,GAP}. The first four pairs below follow from
restriction and the fifth from induction, since in the respective
blocks each row has just the indicated factor.
\[
       (60,67,71,92,70)\ \longmapsto\ (2,6,7,32,55).
\]
Indeed after removal of the projective summands of the
bimodule the images of simple modules are indecomposable and
nonprojective by \cite[Theorem~2.1(ii)]{hfLinck}. The functor given by
restriction and projection with the corresponding summands
removed is both a left and a right adjoint.

For the basic algebra of $J[2]$ apply
Lemma~\ref{lem:fiorderunique} with $(r,n,N,s)=(20,16,59,24)$.
The ordinary characters are rational of degree prime to $5$.
In each row with three or more vertices the graph joining
columns that meet twice is complete bipartite with both parts
nonempty. Thus three vertices in one part admit a fourth vertex
in the other. From the supports of the columns the matrix of
$24$ signed vectors on $59$ incidences has rank $24$ over
$\mathbb{Q}$. This gives the basic algebra of dimension $203$.

Apply the second calculation in
Section~\ref{gr:17.7.13} for $J$, using this algebra
for $J[2]$. In particular the restrictions of the covers at
$60,71$ give $96$ and the sum at $75,76$. The corrected
classes modulo the rows of the remaining Cartan matrix
distinguish the two summands. Taking the successive quotients
and submodules indicated for the cover at $70$ then gives
$93$. Use the table starting
at rank $11$ with the left mutations at $27,12$. It applies
in both orientations of each of the paths for $63,66$ and
$64,65$, interchanging those indices if necessary. The last
two images after the shift $[1]$ are simple.
Frobenius fixes every simple module. It is therefore possible to extend
from the corners and reverse the mutations, preserving
invariance as in Section~\ref{sec:fi5change}.
Apply Corollary~\ref{cor:green} to obtain the equivalence.
Use Lemma~\ref{lem:jatop} and Proposition~\ref{prop:fi5third}
for the two implications, since $\operatorname{Out}(J)=1$.
\end{proof}

\section{The Baby Monster and the Monster at \texorpdfstring{$p=5$}{p=5}}\label{sec:bm5}

Write $B_i=\mathbb{B}[i]$ for $i=2,8$, $M_4=\mathbb{M}[4]$,
$F_2=\mathrm{Fi}_{22}[1]$ and $F_8=\mathrm{Fi}_{23}[2]$, over
$k=\overline{\FF}_5$, in the numbering of
Section~\ref{gr:17.8}. These blocks have defect group
$D=C_5^2$. In \cite[Table~2 and Lemma~5.2(b)]{AW04}
the blocks $B_2,B_8$ are denoted by $B_1,B_2$ respectively,
and in \cite[Table~1, Lemma~4.3(d) and Theorem~6.1, Case~4]{AW10}
the block $M_4$ is denoted by $B_1$.
The isomorphisms of endomorphism algebras with $112$ and
$212$ nonzero corners in Section~\ref{gr:17.8} give derived
equivalences. They do not specify the functors on the
stable categories, as explained in Appendix~\ref{app:fiveres}.
This section gives sufficient conditions for three specified stable
equivalences to lift to splendid Rickard equivalences.
For the Monster these conditions are verified in
Proposition~\ref{prop:m5verified}. For the Baby Monster
the proof of~\eqref{eq:strong} uses the derived equivalences
above, as shown in Corollaries~\ref{cor:b2done} and~\ref{cor:b8done}.

\subsection{The stable equivalences and Frobenius}

Use the following stable equivalences of Morita type, in the
directions indicated.
\begin{itemize}
\item For $X_8:B_8\longrightarrow F_8$ restrict to
$\mathrm{Fi}_{23}$, project to block $2$ and take the summand
specified below. For $X_2:B_2\longrightarrow F_2$ take the
corresponding summand for the principal block of
$\mathrm{Fi}_{23}$, then use
restriction and projection to the principal block of
$2.\mathrm{Fi}_{22}$ and the equivalence with the principal
block of its quotient.
\item For $X_M:M_4\longrightarrow B_2$ use the adjoint of the
functor $\mathcal{F}$ under \emph{The Monster} in
Section~\ref{gr:17.8}. This functor takes the summand of
induction specified below from the block of $2.\mathbb{B}$
over $B_2$ with trivial central character.
\end{itemize}
For each of the two restrictions from $\mathbb{B}$ and for
induction to $\mathbb{M}$ there is a unique indecomposable
summand of vertex $\Delta D$ whose Brauer quotient there has
multiplicity~$1$ on restriction to the centralisers. Indeed,
after removing the regular $kD$-bimodule and the matrix
algebras of the blocks of defect $0$, the characters on the
multiplicity spaces for $B_2,B_8$ are $1+19$ and $4+20$,
respectively, in the numbering of \texttt{2xFi22N5}.
Each has just one linear constituent. For the Monster the character is
the sum of the trivial character and the character of degree~$2$
inflated from $\mathfrak{S}_3$. For these calculations and the
Morita equivalences at the lines see the arguments under
\emph{The summands of the restriction bimodules}
and \emph{The Monster} in Section~\ref{gr:17.8}. For restriction
through the centraliser of a Fischer transposition see
Section~\ref{sec:fi5res}. For a central involution $z$ take
the summand given by $(1+z)/2$. Inflation of a permutation
module replaces the stabilisers by their inverse images. Descent
by taking $\langle z\rangle$-invariants uses the sums over
the orbits of $\langle z\rangle$ as a basis. The quotient
map is injective on $5$-subgroups. Hence these operations
preserve $5$-permutation bimodules with vertices which are
graphs of isomorphisms between subgroups. Each functor is
therefore given by such a bimodule.

Frobenius fixes every simple module in the five blocks and in the
intermediate principal block of $\mathrm{Fi}_{23}$. In the five
blocks every simple is also self-dual. Indeed, for each ordinary
irreducible character in these blocks compare its values at
$h,h^5,h^{-1}$ for each $5$-regular class representative $h$,
using the power maps of \cite{CTblLib,GAP}. The values at $h$ and
$h^5$ always agree. The values at $h$ and $h^{-1}$ agree except
for the ordinary characters $28,29$ in the principal block of
$\mathrm{Fi}_{23}$, where individual self-duality is unnecessary.
The restrictions to $5$-regular classes span the Brauer character
space. Frobenius and duality preserve the block projections
and the condition on the multiplicity at $\Delta D$. Hence each
of the three bimodules is fixed by Frobenius and is self-dual,
up to projective summands.

The groups $\mathbb{B},\mathbb{M}$ are complete
\cite[pp.~216, 228]{Atlas85}. Conjugation by an element of the
normaliser of $D$ is inner on the block of the group and on
its Brauer correspondent. In Lemma~\ref{lem:jatop} one may
therefore take the identity automorphism and the trivial
character on the other group. The argument still requires invariance
under Frobenius on both sides.

\subsection{Restriction to corners and mutation}
Work with basic algebras and left modules. Let $N$ be the
bimodule from $A$ to $B$ with its projective summands removed.
Take the complementary idempotents $e,f$ after omitting pairs
of corresponding simple modules. Proposition~\ref{ap:lifting:prop:cuts}
on the opposite algebras gives
\[
 fNe\otimes_{eAe}eW\cong f(N\otimes_A W)
\]
for any module $W$. By the argument on projective summands
after that proposition, if two modules without projective
summands correspond in the stable categories, their restrictions
also correspond there. So do the restrictions of the projective
covers of the omitted simple modules. These restrictions are
projective-free since $\operatorname{soc}(eAe)=
e\operatorname{soc}(A)e$ by symmetry and this annihilates
$eA(1-e)$. The same reasoning applies to successive corners.
The duality induced by taking duals of group modules descends
to any corner whose indices are invariant under duality,
since the image of the idempotent is conjugate to the original
one. Thus the restrictions of projective covers used before
any mutation are self-dual. A multiplicity-free self-dual module with self-dual
factors is semisimple, by splitting off simple quotients.

The Cartan matrix of a corner is the principal submatrix on the
remaining vertices. The matrix stays positive definite since
a change of tilting complex gives an integral change of basis
for the Cartan form. Thus after omitting any further pair of
corresponding simple modules the two Cartan determinants must
agree. Indeed the stable Grothendieck group is the cokernel of
the Cartan matrix, whose order is its determinant. Use the matrices of scalar
products of projective characters, with the Fischer characters from
\cite{CTblLib,GAP}. For the Baby Monster use the columns in
Section~\ref{gr:17.8} in their order before the permutations
used to calculate multiplication. For $B_8$ take
$P_{16}=P_*=[67,101,136]$, since $c=0$.

Apply shifts and mutations only to the target. For a left
mutation keeping $P_j$ in degree~$0$ for $j\in J$, replace
each other $P_i$ by the complex $[P_i\to L_i]$ of a minimal
left approximation in degrees $-1,0$, with
$L_i\in\add(\bigoplus_{j\in J}P_j)$. The triangles give
generation, and the approximation gives vanishing of
morphisms to positive shifts. Symmetry gives vanishing for
negative shifts. For right mutation use the dual convention.
These standard equivalences induce stable equivalences
of Morita type, as in Appendix~\ref{app:lifting}. By the
argument in Lemma~\ref{lem:suzstages}, Frobenius fixes the new
projectives and simples individually, since the approximations
are minimal and all initial simples are fixed. It is therefore possible to
transport the collections of images of simple modules back
through each change of target, preserving invariance, and
apply Lemma~\ref{lem:jacorner} at each restriction. For the
original blocks Corollary~\ref{cor:green} then gives a splendid
Rickard equivalence invariant under Frobenius. Work with basic
algebras only to construct the collection.

\subsection{A sufficient condition on one simple module of the eighth block}

\begin{prop}\label{prop:bm58}
Use the projective characters of $B_8$ determined in
Section~\ref{gr:17.8}. Suppose that the following five
pairs of simples correspond under $X_8$ in the stable category.
\[
 \begin{array}{c|rrrrr}
 B_8&15&13&14&11&12\\
 F_8&2&9&6&51&40
 \end{array}
\]
Suppose also that after omitting these pairs the image of
the simple module at $5$ in the resulting corner, with
projective summands removed, has composition length at most
$5$. Then there is a splendid Rickard
equivalence between $B_8$ and $F_8$ invariant under Frobenius
and inducing $X_8$ in the stable category in the indicated
direction. If \eqref{eq:strong} holds for $F_8$ with Frobenius,
then it holds for $B_8$ under the full stabiliser of the block and $D$.
\end{prop}

\begin{proof}
This length bound already forces simplicity. For a
nonsingular symmetric Cartan matrix $C$ use the pairing
$x^{\mathrm{t}}C^{-1}y\bmod\Z$ on the stable Grothendieck group.
It is preserved by stable equivalences of Morita type
by~\eqref{eq:stablecartan}.

Pair the simple module at $5$ with the restriction of the
projective at $14$. The latter corresponds to the restriction
of the projective at $6$. Multiplying the pairings by $693$
gives $75$ for $B_8$ and the following residues modulo $693$
on the simple modules of the corner of $F_8$.
\[
\begin{array}{c|rrrrrrrrrrr}
&7&8&12&27&32&37&41&55&59&63&73\\ \hline
&62&506&506&539&396&75&160&230&503&493&514 .
\end{array}
\]
Multiply the inverse Cartan matrix of the corner by the
restriction of the omitted column to obtain these numbers.
The image of the simple module at $5$ with projective
summands removed is indecomposable and self-dual, by
uniqueness of the summand of multiplicity~$1$ and compatibility
of restriction with duality. If it is nonsimple, its socle lies
in its radical. Each factor of its head then occurs again in
the socle.
Let $v$ be the row of residues. For each $2\le n\le5$ add
$v_{i_1}+\cdots+v_{i_n}$ with
$1\le i_1\le\cdots\le i_n\le11$ and two consecutive indices equal.
The only such multiset giving $75$ modulo $693$ is
$7,32,37,37,41$. The head would have to be $37$, whereas
$P_{37}$ has no composition factor $32$. Thus the image is simple.

The determinant of the corner on eleven vertices is $693$.
Omitting $5$ on the left gives $1053$. On the right omitting one
vertex gives
\[
\begin{array}{c|rrrrrrrrrrr}
 &7&8&12&27&32&37&41&55&59&63&73\\\hline
 &538&451&1144&1078&1188&1053&1315&706&1294&1405&1888 .
\end{array}
\]
Thus the simple module at $5$ corresponds to that at $37$.
Omit this pair. The restrictions of the projectives originally
at $12,40$ now have factors $2+8$ and $63+59$ respectively,
and are semisimple. The determinants after a further omission
are $805$ at $2,63$ and $766$ at $8,59$. This gives the two
pairs by the Krull--Schmidt theorem in the stable category.
Omit both. The restrictions of the projectives at $8,59$
now give the pair of simple modules $(16,55)$. Omit it too.

For the seven remaining vertices use the following common
numbering, without asserting that the simple modules correspond.
Write $i$ for the simple module, with layers listed from the head downwards.
\[
 \begin{array}{c|rrrrrrr}
 \text{index in }B_8&1&3&4&6&7&9&10\\
 F_8&41&32&12&8&27&73&7
 \end{array}
\]
The following restrictions of projective covers still correspond.
The first column uses the original indices of the omitted projectives.
\[
 \begin{array}{c|cc}
 &\text{source}&\text{target}\\\hline
 (15,2)&1&1/3/1\\
 (11,51)&1/9/1&1\\
 (16,55)&7+2\cdot9+10&7+2\cdot9+10
 \end{array}
\]
The last row gives only composition multiplicities. In each
of the first two rows the module of length $3$ is indecomposable
since it has no projective summand and corresponds to a simple
module. The layers follow by self-duality.

On the target let $P=P_1$ and $W=1/3/1$. The class of $P$
is $3\cdot 1+2\cdot 3+9$. Its endomorphism ring is split local
symmetric of dimension~$3$, hence $k[t]/(t^3)$ since the socle has
dimension~$1$. Embed $W$ into $P$ by its injective envelope.
The composite $P\twoheadrightarrow W\hookrightarrow P$ generates
the radical of $\End(P)$, having rank~$2$ at vertex $1$. Postcomposition
on $\Hom(P_3,P)$ therefore has rank~$1$, by projectivity of $P_3$
and the single occurrence of $3$ in $W$. Thus $\Hom(P_3,P)$
is cyclic over $\End(P)$, as is $\Hom(P_9,P)$, of dimension $1$.
For left mutation keeping $P$ in degree~$0$ only $P_3,P_9$
require nonzero approximations, each with target $P$.
Write $T$ for the resulting tilting complex and
$\Psi=\mathbf{R}\Hom(T,-)$.

The quotient $U=P/W$ represents $\Omega^{-1}W$ and has factors
$1+3+9$. The quotient map generates $\Hom(P,U)$ and induces
surjections from $\Hom(P_i,P)$ to $\Hom(P_i,U)$. The approximation
property now shows that applying $\Hom(-,U)$ to each of the two
nonzero approximations gives an isomorphism of one-dimensional spaces.
Consequently $\Psi(W[1])$ is isomorphic to the simple module
at $1$ in the stable category. The Cartan matrix after the
mutation, calculated by the Euler form, equals the matrix
for the corner of $B_8$ in the common order.
\[
 \begin{pmatrix}
 3&1&0&0&0&2&0\\
 1&3&2&1&1&2&1\\
 0&2&4&2&2&1&2\\
 0&1&2&3&1&0&0\\
 0&1&2&1&3&2&1\\
 2&2&1&0&2&5&2\\
 0&1&2&0&1&2&5
 \end{pmatrix}.
\]

Consider the second and third rows. Inclusion of the socle
$1\hookrightarrow P$ gives an embedding of $\Psi(1)$
into the new projective at $1$. Indeed $\Hom^\bullet(T,1)$ is
concentrated in degree~$0$. Every null-homotopic map $T\to P$
is zero since $T$ has terms only in degrees $-1,0$ and $P$
is in degree $0$.
The submodule has class $1+3+9$.
After the shift the image of the original simple module at $1$
in the stable category is represented by the quotient, of class
$2\cdot1+9$. The matrix excludes projective summands.
On omitting the pair at $1$ the second row gives the simple
module at $9$ on both sides. Omit $9$. The projectives of the pair at $1$ now
give simple $3$ on both sides. Omit $3$.

For any module $M$ zero at the original vertex $1$, the
module $\Psi(M[1])$ has the same composition multiplicities.
Away from $1$ the action is given by the original homomorphisms
between projectives. Indeed before shifting the cohomology is in degree~$1$ only. Each map
between the degree $-1$ projectives extends to a chain map by
approximation and a homotopy changes that component by a map through
$P$. This also works after restricting to any subset of the other
vertices. Thus the third row restricts to a semisimple module
$7+10$ on each side by the original dualities. No projective
summand occurs during these restrictions, since the diagonal
entries exceed the corresponding multiplicities. Omit both
pairs together, whichever correspondence holds. The restrictions of
the projectives at $9$ give the simple module at $4$ on both
sides. Omit $4$. The last algebras are split local
symmetric of dimension~$3$, hence $k[t]/(t^3)$ again. The two
nonprojective indecomposable modules are syzygies of one another.
A shift thus makes the two remaining simple modules correspond
and preserves invariance under Frobenius.

All corners used here are connected by their Cartan matrices, with
diagonal entries at least $2$. Reverse the construction as explained
above. The last assertion follows by Lemma~\ref{lem:jatop}.
\end{proof}

The determinants distinguish $37$ from the other indices.
The length bound is used to prove simplicity before making this
comparison.

\subsection{The fourth block of the Monster}

\begin{prop}\label{prop:bm5m}
Use the numbering for the Monster in Section~\ref{gr:17.8}.
Suppose that the following conditions hold.
\begin{enumerate}
\item Under $X_M$ the following pairs of simple modules correspond
in the stable category. The indices for $M_4$ are those
of the leading terms in the expressions for the simple
characters in Section~\ref{gr:17.8}, using the four differences
there and replacing $93,105,130,135$ by $92,104,155,161$
respectively.
\[
\begin{array}{c|rrrrrrrrrrrr}
 M_4&21&79&28&63&30&67&31&58&92&104&155&161\\
 B_2&12&11&16&10&13&9&15&14&7&5&3&2
\end{array}
\]
\item The projective covers of the four remaining simple
modules of $M_4$ have characters, in order,
\[
 [140,151,167,189,194],\quad [167,178,194],\quad
 [144,151,189],\quad[184,189,194],
\]
where brackets denote sums of ordinary characters. Write
$T,U,V,J$ for the corresponding simples. The characters of the
projective covers at $67,79$ are $[67,92,140,167]$, $[79,140,151]$,
respectively, and the Baby Monster has the projective characters
in Section~\ref{gr:17.8}.
\item There are self-dual indecomposable trivial source
modules with vertex a line whose lifts have ordinary characters
$[28,63]$ and $[67,79,140]$ for the Monster and
$[40,56,97,115]$ for the Baby Monster. Alternatively, in the
corner on four vertices the image of $T$ with projective
summands removed has class $2\cdot6+4+8$.
\end{enumerate}
Then there is a splendid Rickard equivalence between $M_4$ and
$B_2$ invariant under Frobenius and inducing $X_M$ in the stable
category in the indicated direction. If \eqref{eq:strong} holds
for $B_2$, then it holds for $M_4$.
\end{prop}

\begin{proof}
First deduce the alternative in (3) from the existence of
the three modules. Write $W^-,W^+$ for the two Monster modules
in the indicated order. Their Brauer quotients at a line $Q$
restrict to the same projective on $\mathrm{HN}$, the cover at
$20$, by the calculation with \texttt{(D10xHN).2} in
Section~\ref{gr:17.8} and Appendix~\ref{app:fiveres}.
Hence after removal of projective summands their images are
distinct self-dual indecomposable trivial source modules
with vertex $Q$ whose Brauer quotients restrict to isomorphic
modules on $\mathrm{HS}.2$. Indeed the formula for the
Brauer quotient of a tensor product applies to the chosen bimodule.
At $Q$ the common central factor gives the regular $kQ$-bimodule
and the remaining factors are related by the local Morita
equivalence. The embeddings of $Q$ into the defect group are
conjugate by transitivity on nonidentity elements.

The module $W^-$ has composition factors $28$ twice and
$63$ once. These two simple modules correspond as modules
after removal of the projective summands of the bimodule.
Thus the image has composition factors $16$ twice and $10$
once. The Cartan matrix excludes projective summands.
By the decomposition matrix of $B_2$ the only ordinary
constituents possible in the lift are $9,54$. Pairing with the
covers at $16,10$ gives the character $[9,54]$. For both $[9,54]$
and $[40,56,97,115]$ the section at
$1\ne u\in Q$ on $5$-regular $h\in\mathrm{HS}.2$ has
coefficients $(1,2,1,0)$ on the irreducible Brauer characters
$10,17,19,23$, zero elsewhere. This is the
Brauer character of the projective cover at $17$. For verification, use the fusions
from \texttt{5:4xHS.2} in \cite{CTblLib,GAP}. The individual vectors of
$\chi_j(uh)$ for $j=9,54,40,56,97,115$ are respectively
\[
 (0,1,0,0),\ (1,1,1,0),\ (1,1,0,0),\ (0,1,1,1),\
 (-1,0,1,0),\ (1,0,-1,-1).
\]
For the lifts of trivial source modules these sections give
the Brauer characters of the Brauer quotients. Indeed each
eigenspace of $h$ in the lift is a summand of a permutation
lattice on restriction to $Q$, so the trace of $u$ counts its
trivial summands there.
Since $\Norm_{\mathbb{B}}(Q)/Q=C_4\times\mathrm{HS}.2$, any extension
of this indecomposable projective has just one $C_4$-eigenspace.
The two real characters of $C_4$ therefore give exactly the two
self-dual extensions. By the correspondence for indecomposable
trivial source modules, and since the two lifts have distinct
characters, the image of $W^+$ after removal of projective
summands is the module with lift of character $[40,56,97,115]$.

Taking scalar products with the remaining projective
characters gives $T$ and $2\cdot6+4+8$ for the restrictions of
$W^+$ and its image to the two corners. Thus in either case of
(3) the image of $T$ without projective summands has the stated
class, since the Cartan matrix below excludes such summands.
It is indecomposable and self-dual by the equivalence of stable
categories and compatibility with duality. Its head and socle
are both $6$ and the self-dual quotient of the radical by the
socle is multiplicity-free. Hence its layers are
$X=6/(4+8)/6$. Compute two cones.
The target Cartan matrix before the first mutation, in the
order $1,4,6,8$, is
\[
 \begin{pmatrix}
 4&2&1&2\\2&4&2&1\\1&2&3&2\\2&1&2&4
 \end{pmatrix}.
\]
The restrictions of the projectives at $67,79$ have classes
$2T+U,2T+V$, respectively. They correspond to the restrictions
at $9,11$ with classes $2\cdot4+6,2\cdot8+6$. Neither Monster
module has $T$ as a summand, since the corresponding module
would contain $X$. In any decomposition the
summand containing the single $U$ or $V$ must be self-dual, hence
cannot have length~$2$. The only remaining decomposition would be
that simple plus a nonsplit self-extension of $T$.
The corresponding module would then have two indecomposable
summands, necessarily the simple module $6$ and a nonsplit
self-extension of $i=4$ or $8$, by self-duality. Neither $U$
nor $V$ can correspond to $6$, since the determinant after
omission is $24$ for each of $U,V$ and $36$ for $6$.
The self-extension of $T$ cannot correspond to $6$ either.
Indeed in the stable Grothendieck group $2[X]-[6]=-[1]$
by the column of $P_6$, and this is nonzero since the
$(1,1)$ entry of the inverse Cartan matrix is $21/45$.
Thus all four modules are indecomposable and self-duality
gives layers $T/U/T,T/V/T$ and $Y_i=i/6/i$ for $i=4,8$.

The cone of the inclusion of $T$ as the socle of $T/U/T$
is represented by $T/U$. Take the kernel of its projection
onto its head $T$. Both maps are unique up to nonzero
scalars in the stable category.
The result is $U$, and using $T/V/T$ gives $V$.

The inclusion of the socle $T$ and the projection onto the
head $T$ give nonzero morphisms in the stable category in
both directions between $X$ and $Y_i$. Indeed a nonzero map
to or from a simple module cannot factor through a projective
if the other module has no projective summand.
Every nonzero map $X\to Y_i$ has
image in $\rad Y_i$ since the heads differ. Its image cannot
be simple since the head of $X$ differs from the socle of $Y_i$.
Thus its image is $6/i$. In the other direction the kernel
contains the socle $i$ and the image is $i/6$. This second map is
therefore nonzero on the middle $6$ of $Y_i$, so the composite
on $X$ is nonzero as a module map.

Choose any nonzero map $f:X\to Y_i$. It is nonzero in
the stable category. A factorisation through a
projective would extend across the injective envelope
$\iota:X\hookrightarrow P_6$, whereas a map $P_6\to Y_i$ has
image in $6/i$ and sends $\rad P_6$ into $i$. Let
\[
 C_i=(Y_i\oplus P_6)/(f,-\iota)X .
\]
For a cover $\pi:P_6\to X$ the composite $\pi\iota$ is nonzero.
Indeed $\iota\pi$ has rank~$2$ at $6$ and generates the radical
of the local symmetric endomorphism ring of dimension $3$, so
its square is nonzero. Hence $\pi\iota$ is nonzero, with
image in $\rad X$ since $\iota X\subseteq\rad P_6$.
As $X$ has head $6$ and $6$ occurs only in the socle of
$\rad X$, the map $\pi\iota$ is a scalar multiple of the
map from the head to the socle. Choose $g:Y_i\to X$ through $i/6$
and scale it so $gf=\pi\iota$. Now $(g,\pi)$ induces a surjection
$C_i\to X$ which is nonzero in the stable category. Otherwise
it would lift through the cover $P_6\to X$. The lift would
be surjective, since its image would surject onto the head.
This is impossible since $C_i$ has length $7$ and $P_6$
has length $8$. Under the stable equivalence $C_i$ is the
image of the cone above. Thus this surjection corresponds
up to a nonzero scalar to the projection onto the head $T$.
Its kernel has class $2i+1$ and represents the image in the
stable category of $U$ or $V$. The Cartan matrix excludes
projective summands. Hence
the kernel is indecomposable and self-dual, giving layers
$i/1/i$.

As in Proposition~\ref{prop:bm58} the endomorphism
$P_6\twoheadrightarrow X\hookrightarrow P_6$ generates the radical
of $\End(P_6)$. Its ranks at $1,4,8$ are $0,1,1$, while
the spaces of maps from the corresponding projectives into
$P_6$ have dimensions $1,2,2$. Thus the three minimal left
approximations by sums of copies of $P_6$ each have target
$P_6$. The quotient $P_6/X$ has every composition factor
once. As in Proposition~\ref{prop:bm58}, the shift $[1]$
and left mutation give the simple module at $6$ as the image
of $X$. The other two images are zero at $6$, so their layers
are unchanged on omitting the pair $(T,6)$.

The Euler form gives, in order $1,4,8$,
\[
 \begin{pmatrix}5&2&2\\2&3&0\\2&0&3\end{pmatrix}.
\]
For $i=4,8$ use the calculation on $1,4,8$ under
\emph{The Monster} in Section~\ref{gr:17.8}. Its hypotheses here
are the Cartan matrix above, symmetry and the quotients
$i/1/i$ of $P_i$. Thus the shift $[-1]$ gives $1/i$ in the stable category
and the right mutation replacing $P_1$ by
$[P_4\oplus P_8\to P_1]$ in degrees $0,1$ gives the pairs
$(U,4)$ and $(V,8)$. Omit these pairs. The remaining diagonal
entry is $5+3+3-2(2+2)=3$ on the target and $3$ at $J$
on the source. The corners throughout are
connected with diagonal entries at least $2$. Finish as in
Proposition~\ref{prop:bm58}, first pairing the two remaining
simple modules by a shift and then reversing the changes.
\end{proof}

\subsection{The second block of the Baby Monster}

\begin{prop}\label{prop:bm52}
Use the Cartan matrix of $B_2$ calculated in
Section~\ref{gr:17.8}. Suppose that the following
simple modules correspond under $X_2$ in the stable category.
\[
 \begin{array}{c|rrrrr}
 B_2&12&16&11&15&10\\
 F_2&1&2&3&4&11
 \end{array}
\]
Let $\Phi$ be the equivalence of stable categories induced
by omitting these pairs, $L$ the resulting corner of the
basic algebra of $F_2$, and $S_i$, $i=1,\ldots,9,13,14$,
the simple modules for the corresponding corner of the basic
algebra of $B_2$. Suppose that there are objects $Y_i$ of
$D^b(L\text{-}\mathrm{mod})$ fixed up to isomorphism by Frobenius
such that
\[
 \begin{gathered}
 Y_i\simeq\Phi(S_i)\ \text{in the singularity category},\\
 \dim_k\Hom_{D^b(L\text{-}\mathrm{mod})}(Y_i,Y_j[h])=
 \begin{cases}0&h<0,\\ \delta_{ij}&h=0.\end{cases}
 \end{gathered}
\]
Then there is a splendid Rickard equivalence between $B_2$ and
$F_2$ invariant under Frobenius and inducing $X_2$ in the stable
category in the indicated direction. If \eqref{eq:strong} holds
for $F_2$ with Frobenius, then it holds for $B_2$ under the
full stabiliser of the block and $D$.
\end{prop}

\begin{proof}
The Cartan matrices of the corners are connected and have
diagonal entries at least $2$. Thus both corners are
indecomposable and nonsemisimple, and
Proposition~\ref{prop:genorth} gives generation. The assertion follows
by Lemma~\ref{lem:jacorner}, Corollary~\ref{cor:green} and
Lemma~\ref{lem:jatop}.
\end{proof}

The determinants on the eleven remaining vertices are both $953$.
Omitting one vertex at a time gives, in increasing order of indices,
\[
\begin{array}{c|rrrrrrrrrrr}
 B_2&2344&1566&2103&1656&1329&1763&1327&1472&996&593&776\\
 F_2&593&663&768&1124&1320&1133&1445&1172&687&1566&2120 .
\end{array}
\]
Thus if two more simple modules correspond at this stage,
their indices must be $(2,52)$ or $(13,6)$.
Even if both pairs occur, omitting them gives determinant $973$,
with disjoint sets of determinants after omitting one further vertex
\[
 \{616,624,644,855,1071,1082,1131\},\qquad
 \{618,666,805,823,1005,1099,1227,2004\}.
\]
Thus even in this case it is impossible to continue by omitting further
pairs without changing the algebras.

\section{Frobenius and the Monster at \texorpdfstring{$p=11$}{p=11}}\label{sec:monster11}

Work over $k=\kk$ and use right modules in the lifting
argument of Appendix~\ref{app:lifting}. Derived tensor product
with a two-sided tilting complex of $A$-$B$-bimodules gives an
equivalence from $A$ to $B$ for right modules and from $B$ to $A$
for left modules. For a standard equivalence to a basic algebra
take as tilting complex the inverse image of its regular module.

\subsection{Lifting the correspondence of simple modules}\label{sec:alstep}

First deduce invariance of the indecomposable summands of these
tilting complexes from the construction in Appendix~\ref{app:lifting}.
Use its notation for restriction and completion.
\begin{lem}\label{lem:alstep}
Let $\Theta$ be a stable equivalence of Morita type between
finite dimensional basic symmetric $k$-algebras $A,B$ without
semisimple direct factors. Suppose that after finitely many
operations of the following two kinds, using basic algebras at
each step, the resulting equivalence takes the remaining simples
bijectively to the remaining simples in the stable categories.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Apply standard equivalences $U,V$ on either or both sides
and replace $\Theta$ by $\bar V\Theta\bar U^{-1}$, where bars
denote the induced equivalences of stable categories.
\item Omit pairs of corresponding simples and take the induced
stable equivalence of Morita type on the nonzero complementary
corners.
\end{enumerate}
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are standard equivalences $U_A,U_B$ from the original
algebras to basic algebras such that $\bar U_B\Theta\bar U_A^{-1}$
takes the simples bijectively to the simples. The two tilting
complexes have isomorphic endomorphism algebras.
\item Suppose that given exact equivalences of the original module
categories are semilinear over $k$ and fix the simple modules
individually. If the changes in \textup{(1)} use shifts, mutations
and two-term tilting complexes, then the tilting complexes in
\textup{(i)} may be chosen invariant summand by summand, independently
on the two sides.
\end{enumerate}
\end{lem}

\begin{proof}
Write $A_e=eAe$ and use right modules. A standard equivalence preserves
symmetry and the absence of semisimple factors. Indeed a
semisimple factor in the new perfect category would contain
an indecomposable projective stalk of the old algebra, since
these generate and each lies in one factor. Its endomorphism
ring would be $k$, impossible by the map from head to socle.
Corners are symmetric and the same noninvertible endomorphism
survives at each remaining vertex. Standard changes induce stable
equivalences of Morita type by the truncation argument of
Lemma~\ref{lem:recognition}, also for disconnected algebras.

Use the theorem of
Appendix~\ref{app:lifting}. Its hypotheses hold at every step by
the preceding paragraph and the splitness over $k$. In particular
at a restriction remove the projective bimodule summands of the
current $A$-$B$-bimodule $M$. For complementary idempotents $e,f$
the induced bimodule $eMf$ gives the natural isomorphism
\begin{equation}\label{eq:almodule}
     (X\otimes_A M)f\ \iso\ Xe\otimes_{A_e}eMf
\end{equation}
of Proposition~\ref{ap:lifting:prop:cuts}. At a change $U$ on the
corner $A_e$, view $U^{-1}(C)$, for the new algebra $C$, as a
tilting generator $Q$ of $\mathcal{R}=\operatorname{thick}(eA)$
in $\mathcal{K}=K^b(\proj A)$. Proposition~\ref{ap:lifting:prop:complete}
extends it to a tilting generator $T=Q\oplus\bigoplus_i Z_i$,
where $i$ runs over the omitted indices. Write $W$ for evaluation
at $T$ with the specified action, and $e'$ for the idempotent
of $Q$ in $\End(T)$. Derived restriction in
Appendix~\ref{app:lifting}, Section~\ref{ap:lifting:same}, gives
\begin{equation}\label{eq:alrestriction}
                        W(X)e'\ \iso\ U(Xe).
\end{equation}
Here the comparison after restriction holds also for the
composites of the induced stable functors, by (6) and the
composition argument there. Thus all changes can be extended to
the full algebras, preserving the pairs already obtained.
Since all simple modules now correspond, the final bimodule
without projective summands gives a Morita equivalence, as in
the proof of the theorem.
The two basic endomorphism algebras are therefore isomorphic.

Invariance requires uniqueness in the completion. Namely
$Z_i$ has image $P_i$ in $\mathcal{K}/\mathcal{R}$, is orthogonal
to all nonzero shifts of $Q$ and has no summand in $\add Q$.
By (3) in the proof of Proposition~\ref{ap:lifting:prop:complete}
these conditions determine it up to isomorphism. Indeed inverse
maps in the quotient lift and the differences of their composites
from the identities factor through $\add Q$, hence lie in the
radical. The same argument applies with $eA$ in place of $Q$.
This also follows from \cite[Theorems~3.1 and~3.7]{ALIY}.
The approximation subcategories are generated additively by
single objects, the spaces of morphisms are finite dimensional
and they vanish for sufficiently large shifts.

\emph{Invariance.}
Start with the individually fixed projective covers. An exact
equivalence of module categories is given by tensoring with
the image of the regular module, with the other action given
by its endomorphisms. This follows by applying the equivalence
to projective presentations. For a semilinear equivalence the
two scalar actions differ by the given field automorphism.
After each
change with individually fixed tilting summands the conjugated
semilinear equivalence fixes the new projectives individually.
It acts termwise up to isomorphism, since its bimodule complex
and the inverse have cohomology only in degree~$0$ by evaluation
on the regular module. On restriction use the induced action on
the category $\add(eA)$ of corner projectives. Each summand
obtained by mutation is fixed by uniqueness of minimal
approximations and their cones. For a two-term summand
$[P\xrightarrow{a}R]$,
rigidity gives $\Hom(P,R)=a\End(P)+\End(R)a$. The differential
of the orbit map is surjective, so the orbit is open. The
conjugate differential also has open orbit in the same affine
space, hence gives an isomorphic summand. Finally each lifted
summand of $Q$ is fixed by induction, and each $Z_i$ by its
uniqueness over the fixed image of $P_i$ in the quotient.
This proves the assertion through all completions.
\end{proof}

\paragraph{Conventions for applying Lemma~\ref{lem:alstep}.}
For blocks that are not basic first pass to basic algebras by
Morita equivalences, transporting the given equivalences of module
categories by conjugation. This preserves the condition of fixing
the isomorphism class of each simple.
By \eqref{eq:almodule} and the argument after
Proposition~\ref{ap:lifting:prop:cuts}, corresponding modules
without projective summands correspond stably on restriction,
as do the restrictions of paired covers. The formula compares
maps of modules. A map through an omitted projective may become
nonzero in the stable category of the corner. For the restrictions
of maps and cones apply Sections~\ref{ap:lifting:back}
and~\ref{ap:lifting:morph} of Appendix~\ref{app:lifting}.
For changes of tilting complex use the convention
$W_{T[s]}(X[a])=W_T(X)[a-s]$ with $[1]=\Omega^{-1}$ stably.
In particular a common exponent $n$ in the final images
$\Omega^n S_i$ is removed by shifting the target projectives
by $[-n]$.

\subsection{Passage to a splendid equivalence}

\begin{lem}\label{lem:m11fixed}
Let $A,B$ be blocks of positive defect over $k$. Suppose a group
acts on both blocks by automorphisms of the respective groups
and of $k$, with the same field automorphism on both sides.
Let $D$ be a bounded complex of $p$-permutation $(A,B)$-bimodules
with twisted diagonal vertices, invertible with inverse $D\dual$
modulo projective bimodules in the sense of Section~\ref{sec:glue}.
Suppose its class there is invariant. Let $\Phi_A,\Phi_B$ be
standard equivalences to basic algebras $A',B'$ such that the
tilting complexes on the two sides are invariant up to isomorphism.
Suppose the functor on stable categories induced by
\[
          \Phi_B\circ(-\otimes_A D)\circ\Phi_A^{-1}
\]
takes the simple modules bijectively to the simple modules.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is an invariant splendid Rickard complex representing
$D$ in the additive quotient.
\item The hypothesis of invariance of the tilting complexes is
automatic if each original simple is fixed up to isomorphism and
the complexes are constructed by shifts, mutations, two-term
tilting complexes and completions from successive corners as in
Lemma~\ref{lem:alstep}.
\end{enumerate}
\end{lem}

\begin{proof}
First check the inverse identities for $D$ in the bimodule
singularity categories. Minimise each of the two products. Deleting projective summands term by term
in the additive quotient leaves a minimal complex, since the
differentials are radical. Hence what remains is the regular
bimodule in degree~$0$. The original minimal product has only
projective terms outside degree~$0$, and in degree~$0$ it is
the regular bimodule plus a projective. Successive brutal
truncations at the ends give the required singular isomorphism.
Apply the truncation argument of Lemma~\ref{lem:recognition}
to the composite in the statement. The complex inducing it is
represented in the singularity category of bimodules by a bimodule
inducing a stable equivalence of Morita type.
Since the simple modules correspond, the proof
of that lemma gives a Morita equivalence $U$ on removing the
projective bimodule summands. Cancelling the two changes gives
a standard derived equivalence
\[
                  X=\Phi_B^{-1}\circ U\circ\Phi_A
\]
whose inducing complex is isomorphic to $D$ in the singularity
category of bimodules. This isomorphism will be used below.

For each element $\gamma$ of the acting group, $D$ and
$\via{\gamma}{D}$ are isomorphic in that singularity category.
Indeed, by the argument following Corollary~\ref{cor:green},
for $Z=1$ and sufficiently small $n$,
$D\iso M_n\langle n\rangle$ in the singularity category of
bimodules. Apply uniqueness in Proposition~\ref{prop:diff}.
Consequently
\[
             \Phi_A\circ X^{-1}\circ\via{\gamma}{X}\circ\Phi_A^{-1}
\]
is represented by $A'$ in the singularity category of bimodules.
It preserves the set of indecomposable projectives in degree~$0$,
since $X$ and its conjugate both carry the indecomposable
summands of the tilting complex for $\Phi_A$ to those for
$\Phi_B$. Evaluation on the regular module shows that its bimodule
complex and the inverse have cohomology only in degree~$0$.
Hence it is a Morita bimodule and is indecomposable. It is
therefore isomorphic to $A'$ by Krull--Schmidt. This proves
invariance of the two-sided tilting complex $X$ in the derived
category.

In left module notation the images of the simples of $A$ under
$X\dual$ consequently form an invariant simple-minded collection
whose images in the stable category are given by $D\dual$. Translating the
collection by $\langle n\rangle$ gives the images for $M_n\dual$.
Proposition~\ref{prop:realize} gives the assertion. As in
Corollary~\ref{cor:green}, at $Z=1$ this argument only requires
the two blocks and the indicated bimodule conditions.

For the last assertion apply the invariance argument of
Lemma~\ref{lem:alstep} to each side. It needs no fixed basis
of morphisms.

\end{proof}

\subsection{The stable complex}
Write $p=11$, $G=\mathbb{M}$, $P\in\operatorname{Syl}_{11}(G)$,
$N=\Norm_G(P)$, $A=kGb$ for the principal block and $B=kN$.
By \cite[Proposition 4.1 and Table 1]{AW10} and
Appendix~\ref{app:stable},
\[
 P=C_{11}^2,\qquad \Cent_G(P)=P,\qquad
 N=P\rtimes(C_5\times\mathrm{SL}_2(5)).
\]
Thus $B$ is one block. For a line $Q\le P$ one has
\[
 \Cent_G(Q)=Q\times H,\quad \Cent_N(Q)=Q\times J,\quad
 H=M_{12},\quad J=C_{11}\rtimes C_5.
\]
There is one orbit of lines under $N$. Indeed there is one
class of elements of order~$11$, and $N$ controls fusion.

\begin{lem}\label{lem:m11stable}
The complex $\mathcal{C}$ in (3) of Appendix~\ref{app:stable}
is invariant under Frobenius in the homotopy category
of the additive quotient by projective bimodules.
\end{lem}
\begin{proof}
Use the local construction and the two tensor identities of that
appendix. The complex has the restriction bimodule $bkG$ in degree~$0$ and in degree $-1$ a summand of copies of
$k[(G\times N)/\DD Q]$. At $\DD P$ the Brauer construction is $kP$
with the natural action of the normaliser. At $\DD Q$ the complex on the
centralisers is $kQ\otimes D_0$, where
\[
 D_0=[U\to T]_{-1,0},\qquad T=b_0kH
\]
with $b_0$ principal and the right action restricted to $J$.
Here $U$ is a projective bimodule. These constructions also give
the support required in Theorem~\ref{th:glue}, since the only
blocks occurring at these subgroups are the principal ones.

The five simples of $b_0kH$ have distinct dimensions
$1,53,91,29,16$, so each is fixed. By
(1) of Appendix~\ref{app:stable} their images under $D_0$
are shifts of uniserial $kJ$-modules of lengths $1,2,3,4,5$,
respectively. Each is determined by its length and head.
Frobenius fixes all the heads since $5\mid10$. Thus $D_0$ and
its image under Frobenius take each simple module to isomorphic
objects. Following the first equivalence by the inverse of the
second therefore fixes the simples of $b_0kH$. By induction on composition length
the composite has cohomology only in degree~$0$. Modulo projective
bimodules both complexes before inversion represent the same
restriction bimodule $T$, so the composite represents the regular
bimodule. In a minimal representative the terms outside degree~$0$
are projective bimodules. They split off successively from the
ends by symmetry and acyclicity there. The remaining bimodule is
regular plus projective, hence regular by indecomposability of an
invertible complex. Thus $D_0$ is invariant up to homotopy.
Apply \eqref{eq:compareglue} to $\mathcal{C}$ and its Frobenius
conjugate. No invariant choice of the differential in (3) is needed.
\end{proof}

\subsection{The lift of the equivalence on stable categories}

\begin{prop}\label{prop:monster11}
The principal block of the Monster at $11$ satisfies
\eqref{eq:strong}. One can choose the complex to represent
$\mathcal{C}$ in the homotopy category of the additive
quotient by projective bimodules.
\end{prop}
\begin{proof}
The functor $F$ of Section~\ref{gr:17.11} is induced by
$\mathcal{C}$ by the construction following (3) in
Appendix~\ref{app:stable}. For this functor the first thirteen
pairs of simple modules are those of Appendix~\ref{app:mfirst},
steps $14$--$39$ are those of Appendix~\ref{app:mmiddle},
and steps $40,41$ are those of Appendix~\ref{app:mcheck}.
With total shifts $[6],[0]$ in the order Monster, normaliser,
the pairs in the last corner are those of
Appendix~\ref{app:mlast}, as proved in Section~\ref{gr:17.11}
and Section~\ref{ap:lifting:applications} of
Appendix~\ref{app:lifting}. The comparison of maps before
restriction is essential here. Under \emph{Multiplication in the order and images under
restriction} in Section~\ref{gr:17.11}
the cones are formed in the current category and the
representatives without projective summands are then
restricted. Thus all $45$ pairs arise for the same functor,
so Lemma~\ref{lem:alstep} applies.

Frobenius fixes every simple module on each side. For $N$ the
simples are inflated from the complement. The characters of
$\mathrm{SL}_2(5)$ have values in $\mathbb{Q}(\sqrt5)$ by the
table of $2.\mathfrak{A}_5$ in \cite{CTblLib,GAP}, and all fifth roots are
fixed under the eleventh power. For $G$ use the ordinary
character table in \cite{CTblLib,GAP}. Among the $50$ rows of the
principal block on the $181$ $11$-regular classes the only nonrational
values are
\[
 \frac{-1\pm\sqrt{-m}}2,\qquad
 \begin{array}{c|ccc}
 \text{rows}&44,45&71,72&89,90\\\hline
 m&39&87&95
 \end{array}
\]
respectively. The three discriminants reduce to $5,1,4$ modulo
$11$, all nonzero squares. Hence the eleventh power map
preserves the values on the $11$-regular classes. These
ordinary restrictions span the space generated by the irreducible
Brauer characters, since the decomposition matrix has full
column rank. Frobenius therefore fixes each Brauer character.

Through step $39$ the changes are shifts and mutations with
the lifts from the corner algebras described in Appendix~\ref{app:lifting}. At $40$ on the Monster
side and $41$ on both sides the additional complexes given
in Appendix~\ref{app:mcheck} are two-term tilting complexes. On the normaliser side at
$40$ one uses three mutations. Thus Lemmas~\ref{lem:m11stable}
and~\ref{lem:m11fixed} apply without any rationality assumption
on the bases or on the final Morita bimodule. Take a minimal
representative of the resulting splendid complex. Modulo projective
bimodules it is isomorphic to the minimal representative of
$\mathcal{C}$, so its vertices lie in $\DD P$ up to conjugation.
At $\DD P$ this gives $kP$ with the action of the normaliser,
since projective bimodules vanish there and the Brauer construction
is minimal as in the proof of Lemma~\ref{lem:top}.
As $\operatorname{Out}(G)=1$
\cite[p.~228]{Atlas85}, simultaneous inner conjugations and
Frobenius give the entire stabiliser.
\end{proof}

\subsection{A criterion using the order on the normaliser side}
\label{sec:m11next}

Once the integral basic algebra of the Monster block is known,
it is possible to work entirely on the normaliser side. This avoids computing
the effects of the functor on individual modules and maps in
Appendices~\ref{app:mfirst}--\ref{app:mcheck}.

Write $\OO=W(k)$, $\pi=11$, $K=\operatorname{Frac}(\OO)$.
Use right projectives, and write $D_M,D_N$ for the decomposition
matrices with ordinary characters in the rows. Take for $D_M$
the matrix of Appendix~\ref{app:mat}, using the
smaller ordinary index for the capital letter in each of the
three pairs $R,r$, $T,t$, $X,x$. As in Appendix~\ref{app:order}
allow a simultaneous interchange of the two ordinary indices
and the two corresponding columns within each pair. The six
projectives have column numbers $39$--$44$, respectively.
Let $S_i$ be the support of column $i$ of $D_M$ and
$I_h=\{i:h\in S_i\}$. For each $h$ let $a=a(h)$ be the first
index in $I_h$ in this column order. Choose a basis of the
multiplicity space of dimension~$1$ for $h$ at each such index.
For $i,j\in I_h$ the projection of $\Hom(i,j)$ to this
component is a fractional ideal $\pi^{b_{ij}(h)}\OO$, with
$\Hom(i,j)$ as in Appendix~\ref{app:order}. Set $b_{ii}(h)=0$.
The bases can be scaled independently at each $h$ to
have $b_{ai}(h)=0$. The normalised value is
\[
       b_{ai}(h)+b_{ij}(h)-b_{aj}(h).
\]

Here are the exponents to be used, after this change of bases.
For $|I_h|>1$ the first row and diagonal of the matrix on $I_h$
are zero. For each remaining row $i$ the table gives the other entries
$b_{ij}(h)$, one digit per $j\ne i$, listing both $i$ and $j$
in the order of $I_h$. For instance $I_{22}=(5,14,20)$ and
the two strings $21,10$ give rows $(2,0,1)$ and $(1,0,0)$.
{\footnotesize\[
\begin{array}{r|l}
h& (b_{ij}(h))_{i\ne a,\ j\ne i}\\ \hline
9&1\\
10&1\\
14&1\\
18&1\\
21&1\\
22&21\; 10\\
31&211\; 101\; 101\\
32&110\; 110\; 211\\
34&11\; 11\\
36&11\; 11\\
62&1100\; 1100\; 2111\; 2111\\
63&10\; 21\\
68&101\; 211\; 110\\
73&10001\; 21101\; 21001\; 21111\; 11000\\
76&2111\; 1011\; 1011\; 1011\\
77&1101\; 1101\; 2111\; 1110\\
78&11\; 11\\
91&1\\
93&10101010\; 21112121\; 11001111\; 21111111\; 10010000\; 11110111\; 10010100\; 11110101\\
96&10\; 21
\end{array}
\]}
{\footnotesize\[
\begin{array}{r|l}
h& (b_{ij}(h))_{i\ne a,\ j\ne i}\\ \hline
112&211\; 101\; 101\\
119&1011\; 1111\; 1000\; 1101\\
131&110\; 110\; 211\\
148&10\; 21\\
158&1110\; 1110\; 1110\; 2111\\
159&11\; 11\\
162&101001010\; 211111111\; 110001010\; 211112121\; 211112121\; 100000000\; 110111111\; 100000100\; 110111101\\
168&10101010\; 21112121\; 11001011\; 21111111\; 10000000\; 11110111\; 10010100\; 11110101\\
169&1101\; 1111\; 1111\; 1010\\
172&1011\; 2111\; 1101\; 1101\\
173&211\; 211\; 100\\
174&101\; 211\; 110\\
175&1001010\; 2112121\; 2111111\; 1000000\; 1110111\; 1000100\; 1110101\\
181&100\; 211\; 211\\
183&1001\; 2111\; 2111\; 1100\\
187&111\; 111\; 111\\
189&21111\; 10111\; 10111\; 10111\; 10111\\
192&101110\; 211111\; 110111\; 110111\; 100110\; 110111\\
194&111011\; 111010\; 111011\; 211121\; 110100\; 111111
\end{array}
\]}

\begin{prop}\label{prop:m11next}
Suppose the principal block of the Monster has decomposition
matrix $D_M$ and its basic algebra over $\OO$ has the exponents
in the table. Suppose there is a tilting complex
$T=\bigoplus_{i=1}^{45}T_i$ over $kN$ with pairwise nonisomorphic
indecomposable summands such that $\add T$ is invariant under
Frobenius and the following conditions hold.
\begin{enumerate}
\item Let $F$ have as row $i$ the projective class of $T_i$ in
the original normaliser basis. For some signed permutation matrix
$W$ on the fifty ordinary characters,
\[
                         D_N F^{\mathrm{t}}=W D_M .
\]
\item In a lift of $T$ to $\OO N$, the exponents of the projections of
the spaces of maps, normalised as above and reindexed by $W$,
are those in the table.
\end{enumerate}
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The Monster block satisfies \eqref{eq:strong}.
\item The second condition can be checked over $\OO/\pi^3$
by computing at most $873$ ideals generated by traces of products
along cycles of lengths $2$ and $3$.
\end{enumerate}
\end{prop}
\begin{proof}
Lift the projective terms by idempotent lifting and the
differentials one layer at a time. The square of a lifted
differential gives a cocycle in the new layer in degree~$2$ of
the endomorphism complex of the original summand. It is a
boundary by the tilting vanishing, so subtracting a primitive
corrects the differential. Use completeness and denote the
resulting complexes by $\widetilde T_i$. Their lattices of maps are free and
commute with reduction, since the mapping complexes are
bounded free over $\OO$ with reduction having cohomology only
in degree~$0$. The algebra $KN$ is split. Indeed the quotient
$C_5\times\mathrm{SL}_2(5)$ is split here by idempotent lifting
from its split modular algebra. Over a splitting field the five
remaining irreducibles are induced from extensions of a fixed
nontrivial character of $P$ to its inertia group as in the calculation of
ordinary characters in Appendix~\ref{app:mmiddle}. Each occurs with
multiplicity~$1$ in a projective induced from a linear character
of the quotient, by restriction to the point stabiliser of
order~$5$. Indeed the projection of this stabiliser onto $C_5$
is injective, as a semisimple element of determinant~$1$ fixing
a nonzero vector is the identity. Hence the projection is an
isomorphism. The restrictions of the five linear characters
distinguish the five rows, which are consequently Galois invariant.
Cutting the
indicated projectives by the rational central idempotents gives
the required $K$-forms.

Over $K$ each ordinary simple occurring in the cohomology of the complexes
$\widetilde T_i$ occurs in a single degree across all summands,
by tilting vanishing. Its signed multiplicities are therefore
exactly the ones in the first condition. In particular the
endomorphism algebra over $\OO$ has the same multiplicities
as the basic algebra of the Monster block. To pair maps in
opposite directions, compose them and take the alternating sum
of the traces on the projective terms, with values in
$\OO N/[\OO N,\OO N]$. Apply the symmetrising form given by
the coefficient of the identity multiplied by the unit $|N|/\pi^2$.
This gives a perfect pairing of the mapping complexes and hence
of their cohomology in degree~$0$ by tilting vanishing.
On the common components
it is given by
\[
          \pi^{-2}\sum_h d'_h u_h v_h,\qquad
          d'=W^{\mathrm{t}}d_N ,
\]
where $d_N$ denotes the ordinary degree vector of $N$. The signs
come from the ordinary cohomological degrees.

The residues of these weights are proportional to those of
the Monster degrees $d_M$, with one common nonzero factor.
Indeed $F$ is unimodular since the classes of the tilting
summands form an integral basis. Write $d_M=D_M s_M$ and
$d_N=D_N s_N$ using the simple degrees. Then
$d'=D_M F^{-\mathrm{t}}s_N$ and
\[
 D_M^{\mathrm{t}}d'=F D_N^{\mathrm{t}} d_N\equiv0\pmod{121},
 \qquad D_M^{\mathrm{t}} d_M\equiv0\pmod{121}
\]
by projective divisibility. The Smith factors of
$D_M^{\mathrm{t}}D_M$ are $1,11,121$ with multiplicities
$40,4,1$, respectively, by Appendix~\ref{app:mat}.
Thus the kernel modulo $121$ has one-dimensional image modulo
$11$. Both degree vectors have nonzero reduction. This argument
is independent of the map on stable Grothendieck groups.

Now normalise the exponents as in the table. On the diagonal
the lattice is determined by locality and the perfect pairing as
in (1) of Appendix~\ref{app:order}. In fact all coordinates
are congruent modulo $\pi$, and the common scalar multiple of
the identity can be subtracted. On the remaining vector, divisible
by $\pi$, the trace condition uses only the weights modulo $\pi$.
Off the diagonal the
coordinates with
$b_{ij}+b_{ji}=2$ split off. At the others divide by the
projected powers and take residues. The reverse spaces are
weighted orthogonal complements, and the equations for triangles
in (2) of Appendix~\ref{app:order} hold by closure under
products. The common factor in the weights cancels in all these
conditions.

The argument for uniqueness in Appendix~\ref{app:order}
applies to these conditions alone. It uses the split exact
sequence for the $121$ ratios and then products through
the indices of self-dual Monster projectives. It requires no
duality on the tilting complex. The subspaces obtained by reduction
determine the lattices, since the next multiple by $\pi$ on
each coordinate is available separately by the perfect pairing. Thus the two
orders are isomorphic, and after reduction the endomorphism
algebra of $T$ is isomorphic to the Monster basic algebra.

The standard equivalence sending the Monster projectives to
the $T_i$ gives the derived equivalence required in
Corollary~\ref{cor:sp7largeordinary}, using inversion to exchange
left and right modules if necessary. To obtain independently an
invertible complex in the additive quotient, take a line $Q$.
The principal centraliser blocks modulo $Q$ are those of $M_{12}$
and $C_{11}\rtimes C_5$. Their defect is cyclic. By
Section~\ref{sec:cyclic} and Lemma~\ref{lem:centrallift} there is
a normalised equivalence of the centraliser blocks
invariant under the stabiliser of $Q$ and Frobenius. Conjugate
to the other lines. Since $P$ is the only subgroup of $P$
strictly containing $Q$, normalisation gives the compatibility
required by Theorem~\ref{th:glue}. The outer automorphism group
of the Monster is trivial, so this covers the whole stabiliser.

Finally let $e$ be the ordinary primitive central idempotent on
the normaliser side corresponding to $h$. The element $\pi^2 e$ is
integral by the character formula. For each cycle of indices
in $I_h$ take the ideal generated by the alternating traces of
products of basis maps around that cycle with $\pi^2 e$ inserted.
The trace formula above shows that the valuation of this ideal
is exactly the sum of the directed exponents on the cycle.
Indeed $d'_h$ is a unit and each edge independently attains
its projected minimum. Compute the sums on cycles of length $2$ for all
unordered pairs in $I_h$, then the two oriented triangle sums
through $a$ for each pair avoiding $a$. Each sum for a pair is at
most $2$ by perfectness. Oppositely oriented triangle sums
add to the sum over the three cycles of length $2$, hence to at most $6$. Reduction modulo
$\pi^3$ therefore suffices. If the ideals for both orientations vanish
modulo $\pi^3$, both valuations are $3$. Otherwise one is
known and the other follows by subtraction. Subtract the
sum on the cycle $a,j,a$ from the triangle sum on $a,i,j$ to
get the normalised $ij$ exponent. Edges incident to $a$
use only sums on cycles of length $2$.

With $r_h=|I_h|$ the incidence table has $\sum r_h=185$ and
$\sum r_h^2=947$. Hence there are
$\sum_h\binom{r_h}{2}=381$ ideals for cycles of length $2$ and
$2\sum_h\binom{r_h-1}{2}=492$ for cycles of length $3$.
\end{proof}

The matrix $F$ of the isometry calculated with ordinary
characters in Appendix~\ref{app:mmiddle} satisfies the first
condition, since $D_M F^{-\mathrm{t}}$
there is a signed row permutation of $D_N$. The isometry only
specifies classes of projectives. To use the criterion one needs
a tilting complex with these classes and the required exponents.
The isomorphism of algebras in Appendix~\ref{app:mlast} concerns just the four
remaining vertices.

\subsection{A tilting complex for the normaliser at \texorpdfstring{$p=11$}{p=11}}
\label{sec:m11replay}

\begin{prop}\label{prop:m11replay}
There is a tilting complex over $kN$, defined over $\FF_{11}$,
with pairwise nonisomorphic indecomposable summands, which
satisfies the first condition of Proposition~\ref{prop:m11next}.
The matrix $F$ of their classes has entries in $\{0,1,-1\}$.
\end{prop}
\begin{proof}
Construct the complex by mutations over $kN$, starting with
the mutations in
Appendices~\ref{app:mfirst}--\ref{app:mcheck}. The construction specifies the shifts
as well, since a shift of all projectives in a corner affects
its completion on the full algebra.

Use projective right modules and multiply maps from left
to right. Regard $P$ as the plane
of row vectors with right action $v\cdot g=g^{-1}vg$.
Write $W_0$ for the corresponding module of dimension $2$ of
$\mathrm{SL}_2(5)$ over $\FF_{11}$ and $W'_0$ for the other
irreducible module of dimension~$2$. For $W_0,W'_0$ respectively
use the generators
\[
 \begin{pmatrix}a&0\\0&a^{-1}\end{pmatrix},\qquad
 \begin{pmatrix}d&1\\-1-d^2&-d\end{pmatrix},
 \qquad d=(a-a^{-1})^{-1},\quad a=3,9
\]
in the respective representations. Number the simples $\rho_i$ of the complement
by the symbols
$0,\ldots,5,\mathrm{A},\mathrm{B},\mathrm{C}$, followed by the
exponent of the scalar action modulo $10$. Take this exponent even or odd
according as the central involution acts by $1$ or $-1$.
The symbols stand for the symmetric powers of $W_0$, then
$W'_0,\operatorname{Sym}^2 W'_0,W_0\otimes W'_0$. The projectives are
induced from these simples. An equivariant section of the quotient
map from the augmentation ideal onto its first radical layer gives
the presentation of $kP$ by truncated polynomials. Thus the spaces
of maps between the initial projectives are
\[
 \Hom_{N/P}\big(\rho_i,\rho_j\otimes k[x,y]/(x^{11},y^{11})\big).
\]
Impose equivariance for both generators. For a map from $i$
to $j$ the polynomial degree must be congruent to the scalar exponent
of $i$ minus that of $j$ modulo $10$. Composition multiplies
the polynomial entries and the total dimension of these spaces
is $4545$.

At each step let $I$ be the set of indices of the projectives
in the corner under consideration, initially all $45$ indices.
In the table below $\delta_J$ removes $J$ from $I$ and $\iota_J$
adjoins it. Neither operation changes the tilting complex over
the full algebra.
Write $L_X,R_X$ for simultaneous left and right mutation at
$X\subseteq I$ through $U=I\setminus X$, and
$\overline L_X,\overline R_X$ for mutation at the complement
$I\setminus X$. With no subscript on $\overline L,\overline R$
take $X=\varnothing$, giving the shifts $[1],[-1]$ in the corner.

For $L_X$ replace $x\in X$ by $[x\to U_x]$ in degrees $-1,0$,
using a minimal left $\add U$-approximation and writing indices
also for their projectives. Leave $U$ unchanged. To complete on
the full algebra replace each $d\notin I$ by
$[L\to d\oplus V]$ in these degrees.
For $\phi=\phi_d:L\to d$ use, for each $x\in X$, representatives
of a basis of $\Hom(x,d)$ modulo composites through $I$ with
radical first map. For the components $L\to V$ use, for
each $u\in U$, a basis of $\Hom(L,u)$ modulo maps through
$\phi$ and composites through $U$ with radical last map.
Use the opposite category for a right mutation.

The claim is that the direct sum of the new complexes is a tilting complex over the full algebra.
Work over the current endomorphism algebra in the homotopy
category of projectives. Write each new object $Y$ as
$[A_Y\xrightarrow{d_Y}B_Y]$, with the source in the additive
closure of $X$. Every map from $A_Y$ to an object of
$\operatorname{add}U$ factors through $d_Y$. For a vertex outside $I$ this follows by the second basis choice and nilpotence of
the radical on $\operatorname{add}U$. Likewise every map from
$A_Y$ to $d\notin I$ is a sum of a map through $U$ and a
map through $\phi_d$, by the first basis choice and nilpotence
on $\operatorname{add}X$. Consequently
\[
 \operatorname{Hom}(A_Y,B_Z)
   =\operatorname{Hom}(B_Y,B_Z)d_Y+
      d_Z\operatorname{Hom}(A_Y,A_Z)
\]
in composition notation. Indeed first obtain the component
into $d$ in $B_Z=d\oplus V$ and then correct the component
into $V$. This proves the vanishing for shift $1$, and symmetry
gives the other direction. Generation follows by recovering
the old objects indexed by $I$ and then every $d$ from its triangle.

The next claim is that the new summands are indecomposable and pairwise
nonisomorphic. Use minimal representatives. Any splitting in
the homotopy category gives a degreewise splitting, since
null-homotopic endomorphisms have radical components. An extra
summand of the object at $d$ has its term in degree~$0$ in
$\operatorname{add}U$. If its source is nonzero, a split
inclusion of a summand $x$ into $L$ composes with $\phi_d$
through $U$, contradicting the first basis choice modulo
radical first maps. With source zero a split projection onto
$u$ annihilates the differential, contradicting the second
basis choice modulo maps through $\phi_d$ and radical last
maps. For a mutation within $I$ minimality of the approximation
excludes extra stalks, and the unique source $x$ is
indecomposable. The term $x$ or $d$ of each replacement distinguishes it
from all other objects. This also proves the rule with arrows
reversed.

Here is the sequence. Read from left to right in each line,
keeping the index of each replacement. A superscript gives the
number of repetitions. Each index in a subscript consists of two
symbols. The first column gives the total number of mutations
through the end of the line, counting a simultaneous mutation
or a shift as one.
{\small\[
\begin{array}{r@{\quad}l}
60&\delta_{00}\,\overline{L}^{11}\,\delta_{11}\,\overline{R}^{13}\,\delta_{19}\,\overline{R}^{2}\,\delta_{28}\,\overline{L}^{4}\,\delta_{20}\,\overline{R}^{2}\,\delta_{39}\,\overline{L}^{15}\,\delta_{22}\,\overline{R}^{2}\,\delta_{31}\,\overline{R}^{11}\,\delta_{40}\\
101&\iota_{19\,39\,22\,28}\,\overline{R}^{8}\,\delta_{19\,39}\,\overline{L}^{16}\,\delta_{22}\,\overline{R}^{8}\,\delta_{28}\,\overline{L}^{2}\,L_{\mathrm{53\,B4}}\,L_{\mathrm{B4}}\,L_{\mathrm{B2}}\,L_{08}\,L_{17}\,L_{26}\,L_{35}\\
117&L_{37}\,L_{44}\,L_{46}\,L_{48}\,L_{53}\,R_{55}\,L_{57}\,L_{59}\,L_{\mathrm{A1}}\,L_{\mathrm{A5}}\,R_{\mathrm{B4}}\,L_{\mathrm{B8}}\,L_{\mathrm{C0}}\,L_{\mathrm{C2}}\,L_{\mathrm{B2}}\,L_{53}\\
143&L_{\mathrm{C4}}\,L_{\mathrm{C6}}\,L_{42}^{2}\,L_{51}\,R_{\mathrm{B2}}\,\delta_{51}\,\overline{L}^{8}\,L_{\mathrm{B2}}\,R_{53}^{4}\,L_{\mathrm{B2}}\,R_{\mathrm{C4}}\,R_{\mathrm{B4}}\,L_{\mathrm{C6}}\,R_{42}\,L_{33}\,L_{42}\\
165&L_{\mathrm{C6}}\,R_{33}\,L_{42}\,\delta_{\mathrm{C2}}\,\overline{R}^{6}\,R_{\mathrm{B8}}\,R_{57}\,L_{33}\,L_{42}^{2}\,L_{55}\,R_{\mathrm{C0}}\,R_{53}\,R_{\mathrm{B2}}\,L_{\mathrm{C4}}\,L_{55}\,R_{59}\,R_{\mathrm{B8}}\\
181&R_{\mathrm{B2}}\,R_{48}\,R_{53}\,R_{57}\,R_{\mathrm{C6}}\,R_{42}\,L_{\mathrm{C4}}\,L_{\mathrm{C6}}\,L_{\mathrm{A7}}^{2}\,R_{46}\,R_{\mathrm{A7}}\,\delta_{46}\,\overline{R}^{2}\,L_{\mathrm{33\,42\,C4\,C6}}\,R_{\mathrm{A7}}\\
202&L_{\mathrm{A5}}\,L_{\mathrm{C0}}^{3}\,R_{\mathrm{A5}}\,L_{\mathrm{C0}}\,L_{\mathrm{A5}}\,L_{\mathrm{A7}}^{2}\,R_{\mathrm{C0}}^{2}\,L_{\mathrm{A5}}^{2}\,R_{\mathrm{08\,C4\,C6}}^{2}\,\delta_{\mathrm{A5}}\,R_{04}\,R_{\mathrm{B8}}\,L_{\mathrm{A7}}\,L_{\mathrm{C4}}\,R_{\mathrm{C6}}^{2}\\
218&L_{\mathrm{C4}}\,R_{08}\,R_{44}\,R_{33}\,L_{\mathrm{C4}}\,R_{08}\,R_{15}\,R_{17}\,R_{57}\,R_{59}\,R_{\mathrm{A9}}\,R_{53}\,L_{37}\,L_{55}\,L_{\mathrm{B2}}\,L_{\mathrm{C0}}\\
232&R_{\mathrm{A3}}\,R_{24}\,R_{26}\,R_{\mathrm{B0}}\,L_{37}\,L_{\mathrm{A7}}\,L_{17}\,L_{15}\,L_{\mathrm{B2}}\,L_{\mathrm{B6}}\,L_{\mathrm{C6}}\,L_{37}\,L_{\mathrm{A7}}\,L_{55}\\
246&R_{\mathrm{33\,42\,A1\,B0\,C4}}\,R_{35}^{2}\,L_{\mathrm{A1}}\,R_{\mathrm{B4}}\,R_{\mathrm{C4}}^{2}\,R_{\mathrm{02\,17\,48\,53\,C8}}\,R_{\mathrm{C8}}\,R_{\mathrm{B8}}\,R_{57}\,R_{44}^{2}\,L_{44}\\
263&L_{\mathrm{17\,57\,B8}}\,R_{02}^{3}\,\delta_{44}\,\iota_{28}\,\overline{R}\,R_{26}\,R_{57}\,L_{53}\,L_{17}^{2}\,L_{24}\,L_{04}\,L_{55}\,R_{\mathrm{B4}}\,L_{\mathrm{B8}}\,R_{02}\,L_{35}
\end{array}
\]}
{\small\[
\begin{array}{r@{\quad}l}
279&R_{17}\,R_{\mathrm{B8}}\,R_{\mathrm{A1}}\,L_{04}\,L_{53}\,L_{57}\,\delta_{04}\,\overline{L}\,R_{17}\,R_{\mathrm{A7}}\,L_{\mathrm{C0}}\,L_{55}\,L_{28}\,L_{\mathrm{A1}}\,R_{37}\,R_{\mathrm{C4}}\,L_{\mathrm{B6}}\\
300&R_{\mathrm{C6}}\,R_{\mathrm{B2}}\,L_{\mathrm{B0}}\,L_{57}\,R_{17}^{2}\,R_{53}^{2}\,L_{\mathrm{C6}}\,L_{26}^{3}\,R_{53}\,L_{26}\,\delta_{53}\,\overline{L}\,L_{26}^{2}\,R_{35}\,L_{\mathrm{B2}}\,R_{\mathrm{B4}}\,R_{02}\\
310&R_{28}^{2}\,R_{\mathrm{B8}}\,R_{\mathrm{17\,57\,A1\,B0}}^{2}\,L_{\mathrm{02\,17\,33\,57\,B0}}\,L_{\mathrm{26\,B0\,B2\,C6}}\,R_{26}\,L_{\mathrm{17\,57\,B0\,B2}}\,R_{\mathrm{17\,57\,B0\,B2\,B8}}\\
323&R_{\mathrm{B4\,C0}}\,R_{33}\,L_{\mathrm{17\,B0\,B4\,B8}}\,R_{\mathrm{17\,35\,B0}}\,R_{\mathrm{24\,B0}}^{2}\,L_{\mathrm{B0}}\,L_{\mathrm{B8}}\,R_{24}\,\delta_{\mathrm{B8}}\,\overline{L}^{2}\,L_{\mathrm{26\,C0}}\,R_{\mathrm{B0}}\\
332&L_{\mathrm{24\,A9}}\,L_{\mathrm{24\,B2\,C0\,C6}}\,L_{\mathrm{57\,B0}}\,L_{17\,35}\,L_{\mathrm{02\,B4}}\,L_{\mathrm{A1\,B6}}\,R_{\mathrm{02\,17\,35\,C0}}\,L_{\mathrm{24\,B2}}\,R_{\mathrm{37\,57\,A7\,A9}}\\
344&L_{\mathrm{24\,B0}}\,L_{02}\,R_{\mathrm{B2}}\,L_{\mathrm{37\,C0}}\,R_{\mathrm{55\,B2\,C0}}\,R_{\mathrm{C4}}\,R_{\mathrm{A7}}\,L_{17}^{3}\,\delta_{02}\,L_{\mathrm{55\,B2\,C0}}\,R_{\mathrm{B0\,B4\,C4}}\\
354&L_{\mathrm{A9\,C4}}\,L_{\mathrm{17\,C4}}\,R_{\mathrm{17\,A9\,C4}}\,L_{17}\,L_{\mathrm{33\,B4\,C4}}\,R_{\mathrm{26\,55\,B2}}\,L_{\mathrm{24\,A1\,B0}}\,R_{\mathrm{C0}}\,R_{\mathrm{B6}}\,L_{15\,26}\\
365&R_{\mathrm{26\,37\,B2}}\,L_{\mathrm{A7}}\,L_{\mathrm{A1}}\,R_{42}\,R_{\mathrm{A1\,B6\,C4}}\,R_{\mathrm{37\,B4\,28}}\,L_{\mathrm{C6}}\,R_{\mathrm{06\,42\,A1\,C0}}\,R_{28}\,L_{\mathrm{A3\,A7\,C6}}\,R_{35}\\
384&L_{\mathrm{A3}}\,L_{26\,55}\,L_{\mathrm{C0}}\,R_{26}\,L_{08}\,L_{26}^{4}\,\overline{R}^{3}\,\delta_{\mathrm{B4}}\,R_{\mathrm{06\,24\,A7\,C6}}\,L_{\mathrm{08\,37\,42\,B2}}\,R_{33\,42}\,R_{08}^{2}\,L_{\mathrm{A1}}^{2}\\
407&R_{08\,42}^{2}\,\overline{R}\,\delta_{\mathrm{A1}}\,R_{\mathrm{26\,A3\,A7}}\,R_{24}\,R_{\mathrm{A3}}\,L_{26}\,R_{06}\,R_{42\,08}\,R_{06}\,L_{28}^{4}\,\overline{L}^{6}\,\delta_{\mathrm{A7\,C6}}\,R_{33}^{3}\\
409&R_{\mathrm{06\,08\,17\,33\,42\,55\,57\,A3\,28\,15\,24\,26\,35\,37\,B0\,B2\,B6\,C0\,C4}}\,L_{\mathrm{06\,08\,17\,33\,42\,57\,A3\,28\,13\,35\,48\,55}}
\end{array}
\]}
{\small\[
\begin{array}{r@{\quad}l}
421&L_{\mathrm{06\,08\,17\,33\,42\,A3\,28\,24\,B2}}\,\overline{R}^{3}\,\delta_{26}\,\overline{R}^{3}\,R_{24}^{4}\,\delta_{24\,59}\,R_{\mathrm{06\,08\,17\,33\,A3\,B2\,42\,55\,B0\,B6}}\\
427&L_{\mathrm{06\,08\,17\,33\,A3\,42\,48}}\,R_{\mathrm{57\,B2}}\,L_{57}^{2}\,R_{\mathrm{06\,08\,17\,A3\,B2\,15\,37\,48}}\,L_{\mathrm{06\,08\,17\,A3\,B2\,48\,28}}\\
430&L_{\mathrm{06\,08\,A3\,B2\,15\,33\,42\,B6\,C0\,C4\,28}}\,L_{\mathrm{06\,08\,A3\,B2\,13\,15\,17\,33\,35\,42\,48\,B0\,B6\,C0\,C4\,28}}\,\overline{L}\,\delta_{37}\\
437&L_{\mathrm{B2\,B6}}\,\delta_{\mathrm{C0}}\,\overline{R}\,\delta_{08}\,L_{\mathrm{06\,33\,B6\,C4}}\,R_{\mathrm{A3}}\,\delta_{06}\,R_{\mathrm{17\,33\,42\,48\,A3\,B6\,C4\,28}}\,\overline{L}_{\mathrm{15\,A9}}\,\overline{L}_{\mathrm{15\,35\,A9}}\\
443&\overline{R}\,\overline{L}_{\mathrm{15\,35\,A9}}\,\overline{L}_{\mathrm{15\,35\,48\,B6\,C4\,C8}}\,\overline{R}_{\mathrm{13\,15\,35\,48\,55\,A9}}\,\delta_{\mathrm{A9}}\,R_{\mathrm{33\,35\,42\,A3\,B0\,B2\,C4\,C8\,28}}\,R_{33}\\
452&R_{15}^{2}\,\delta_{15}\,R_{\mathrm{33\,35\,42\,A3\,B0\,28}}\,\delta_{\mathrm{C8}}\,L_{\mathrm{33\,35\,42\,48\,A3\,B0\,B2\,28}}\,R_{\mathrm{33\,B0\,C4}}\,\overline{R}^{2}\,\delta_{\mathrm{A3}}\,\overline{L}^{2}\\
465&R_{\mathrm{B2\,C4}}\,\delta_{42}\,\overline{L}\,\overline{R}_{57}\,L_{\mathrm{B2}}\,R_{28}\,R_{33}\,R_{17}\,R_{57}\,R_{\mathrm{B0}}\,L_{35}\,L_{\mathrm{B2}}\,L_{13}\,\delta_{55}\,\overline{R}\\
473&\overline{R}_{17\,33\,35\,48\,57}\,\overline{L}_{\mathrm{13\,33\,48\,B6\,C4\,28}}^{2}\,R_{\mathrm{B2}}\,L_{17}\,R_{\mathrm{B0}}\,\delta_{\mathrm{28\,13\,B6}}\,R_{\mathrm{17\,48\,57\,B0\,B2}}\,L_{\mathrm{17\,57\,B0\,B2}}\\
483&L_{\mathrm{17\,35\,57\,B0\,B2}}\,L_{\mathrm{B0\,B2}}\,L_{\mathrm{35\,B2}}\,L_{\mathrm{B2\,C4}}\,\overline{R}\,L_{\mathrm{C4}}\,L_{\mathrm{17\,33\,B0}}\,\delta_{48}\,\overline{R}\,\delta_{\mathrm{B2}}\,R_{\mathrm{35\,B0\,C4}}\,L_{33}\\
492&L_{\mathrm{B0\,C4}}\,\delta_{17}\,\overline{L}\,L_{33}\,\delta_{\mathrm{B0}}\,\overline{R}\,\iota_{\mathrm{B0}}\,\delta_{35}\,L_{33}\,\iota_{35}\,\overline{L}\,\iota_{17}\,\delta_{\mathrm{B0}}\,R_{\mathrm{C4}}\,\iota_{\mathrm{B0\,B2}}\,\overline{R}\,\iota_{48}\,\overline{L}\\
506&\iota_{\mathrm{B6}}\,R_{17}\,R_{\mathrm{B0}}\,R_{48}\,R_{17}\,L_{57}\,\iota_{13\,28}\,R_{17}\,R_{\mathrm{B0}}\,R_{\mathrm{B6}}\,R_{28}\,L_{13}\,R_{48}^{2}\,L_{28}\,L_{48}
\end{array}
\]}
{\small\[
\begin{array}{r@{\quad}l}
516&\overline{R}_{\mathrm{B0\,B6\,17\,C4}}\,\overline{L}_{\mathrm{B0\,48\,33}}\,L_{\mathrm{57\,35\,13\,B2}}\,R_{\mathrm{28\,B6\,57\,33\,13}}\,\overline{L}\,\iota_{55}\,L_{13}\,L_{28}\,R_{48}\,R_{\mathrm{B6}}\,R_{48}\\
530&R_{\mathrm{C4}}^{2}\,R_{\mathrm{B6}}\,R_{48}\,L_{\mathrm{B0}}\,L_{\mathrm{B2}}\,R_{57}\,R_{48}\,L_{\mathrm{B6}}\,R_{28}\,\overline{L}_{55\,33}\,\overline{L}_{\mathrm{55\,B0\,17\,35\,13}}\,\overline{R}\,\overline{L}_{\mathrm{B6\,17\,35\,13}}\\
542&\overline{R}_{17\,13}\,\overline{L}_{17}\,\overline{R}\,\overline{R}_{\mathrm{B0\,B6\,35}}\,\overline{L}_{\mathrm{B0\,33}}\,\overline{L}_{35\,33}\,\overline{R}\,\overline{R}_{17\,33}\,\overline{L}_{17\,13}\,\overline{R}_{17\,35\,33\,13}\,\overline{L}_{17\,33}\,\overline{R}\\
552&\overline{L}_{17\,35}\,\overline{L}_{17\,33\,13}\,\overline{R}_{\mathrm{B0}}\,\overline{R}_{\mathrm{B0\,57\,17\,33\,C4}}\,\overline{L}_{\mathrm{17\,35\,13\,C4\,B2}}\,\overline{R}\,R_{\mathrm{55\,48\,B6\,17}}\,\iota_{\mathrm{42\,A3}}\,R_{\mathrm{A3}}^{3}\\
570&L_{\mathrm{B2}}^{3}\,L_{\mathrm{55\,48\,B6}}\,\overline{R}\,\iota_{\mathrm{C8\,15}}\,R_{15}^{6}\,L_{48}\,R_{15}\,R_{\mathrm{55\,28\,B6\,33}}\,\overline{L}\,\iota_{\mathrm{A9}}\,L_{\mathrm{C8\,42\,13}}\,\overline{R}\,\iota_{06\,08}\,L_{33}\\
590&\iota_{\mathrm{C0}}\,L_{\mathrm{A9}}\,R_{42}\,L_{\mathrm{C8}}\,R_{\mathrm{C8\,42}}^{3}\,\overline{R}\,\iota_{37\,59}\,R_{59}^{5}\,L_{42}\,R_{\mathrm{C8}}\,L_{48}\,R_{55}\,L_{42\,59}^{3}\,L_{42}
\end{array}
\]}

Choose homogeneous representatives in the approximations and in
both choices of bases, shifting the individual copies of the
projectives to make the differentials homogeneous of degree~$0$.
After each of the $590$ mutations calculate over the current
endomorphism algebra. Indeed the differential graded endomorphism
algebra of the tilting complex is quasi-isomorphic to its
cohomology in degree~$0$ via truncation in nonpositive cochain
degrees, taking cycles in degree~$0$ and preserving the internal
grading. The resulting equivalence
on perfect categories sends the projectives, their homogeneous
maps and the cones to the corresponding objects and maps in
the original category. Compute cohomology in degree~$0$ of the
complexes of maps between the two-term objects, separately in
each internal degree. Compose representatives and reduce modulo
boundaries. On the diagonal the scalar modulo the radical on
the unique copy of $x$ or $d$ gives the scalar modulo the
radical of the endomorphism ring of the replacement. Choose
the other basis vectors in the radical. Compute the rows of $F$
by taking alternating sums of the classes of the terms.

If an index $d$ outside $I$ will never be adjoined again, it
suffices to compute the spaces of maps into it from the remaining
vertices and their module action. The opposite action is its
transpose by symmetry. The coefficient of $x^{10}y^{10}$ at the
identity of the complement defines a symmetrising form, since
the complement acts on the top degree by the tenth power of
the determinant, which is trivial. Thus the degrees paired by the
alternating trace on the complexes add to $20$.
In the second choice of bases above, a
functional on $\Hom(L,u)$ represented by $\rho:u\to L$ kills the
maps through $\phi$ precisely when $\phi\circ\rho=0$. Indeed
pair by composition using a form on $\End(u)$ nonzero on its
socle. Such a form differs from a symmetrising form by multiplication
by a unit, since the socle lies in every nonzero one-sided ideal
of this local symmetric algebra. Hence it also pairs $\Hom(u,d)$
and $\Hom(d,u)$ perfectly.
One may take a coefficient of internal degree $20$ giving a
nonsingular pairing on the relevant $\Hom(u,x)$ and $\Hom(x,u)$.
For a nonzero such pair take a nonzero map $u\to x$ annihilated
by precomposition with $\rad\End(u)$. A map back with nonzero
pairing then gives a socle element on which the form is nonzero.
This avoids computing products through $d$.

In the column order of the Monster table in
Appendix~\ref{app:mat} the final vertices are as
follows, reading across the rows.
\[
\begin{array}{*{15}{c}}
 \mathrm{A5}&\mathrm{B8}&26&44&39&02&\mathrm{C6}&55&
 \mathrm{B0}&22&04&\mathrm{A7}&51&19&\mathrm{C2}\\
 20&11&\mathrm{B4}&31&46&28&48&06&\mathrm{B6}&37&57&
 \mathrm{A3}&08&17&35\\
 \mathrm{C8}&33&40&53&13&\mathrm{A1}&\mathrm{C4}&24&
 \mathrm{C0}&42&\mathrm{A9}&59&15&\mathrm{B2}&00
\end{array}
\]
Order the columns of $D_N$ by symbol and then by increasing
exponent of the scalar action. The rows of $D_N F^{\mathrm{t}}$
are the following rows of $D_M$ with the indicated signs.
\[
\begin{array}{rrrrrrrrrr}
 1&-187&-76&-72&189&-4&174&-68&93&9\\
 6&-10&62&-36&183&-3&112&-45&-162&18\\
 2&89&90&175&172&14&-181&-22&-91&73\\
 -194&-192&-168&31&-77&-119&-78&21&159&173\\
 -44&-96&-158&-34&32&63&71&169&-131&148
\end{array}
\]
Indeed the first $45$ rows of $D_N$ form the identity.
For the last five rows take the generator of the stabiliser
whose scalar part is $3$ and whose $\mathrm{SL}_2(5)$ part is
the diagonal generator above. It fixes a nonzero linear form
on $P$. Use the weights $0,\ldots,4$ relative to $3$, adding
the scalar exponent to the weights of the representations
as in Appendix~\ref{app:mmiddle}. Comparing the resulting rows with
the supports of the columns in Appendix~\ref{app:mat} gives
$D_N F^{\mathrm{t}}=W D_M$ and hence
$F D_N^{\mathrm{t}}D_N F^{\mathrm{t}}=D_M^{\mathrm{t}}D_M$.
\end{proof}

\subsection{The order comparison by a graded deformation}
\label{sec:m11graded}

The two endomorphism algebras can be compared in equal
characteristic without computing the ideals generated by traces
in Proposition~\ref{prop:m11next}.

\begin{thm}\label{th:m11graded}
Suppose the principal block of the Monster at $11$ has
decomposition matrix $D_M$ and its basic algebra over $\OO$ has
the normalised exponents of Section~\ref{sec:m11next}.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The endomorphism algebra of the tilting complex of
Proposition~\ref{prop:m11replay} is isomorphic to the basic
algebra of the Monster block over $k$.
\item This block satisfies \eqref{eq:strong}.
\end{enumerate}
\end{thm}

\begin{proof}
Write $E=N/P$, use a parameter $t$ of degree~$10$, and give
$x,y$ degree~$1$. Use the skew group algebra
\[
  B=\big(k[t,x,y]/(x^{11}-tx,y^{11}-ty)\big)\rtimes E .
\]
The equations are equivariant since $E$ acts by matrices over
$\FF_{11}$. The fibre at $0$ is the algebra of Proposition~\ref{prop:m11replay}.
Writing $P^*$ for the dual plane over $\FF_{11}$, the fibre
at $1$ is $k^{P^*}\rtimes E$, where $k^{P^*}$ is the algebra
of $k$-valued functions on $P^*$. The origin gives the simple modules of $E$.
In column notation the form $(0,1)^{\mathrm{t}}$
is fixed by $3\operatorname{diag}(3,3^{-1})$. The subgroup
$\mathrm{SL}_2(5)$ acts freely on nonzero forms, since a matrix of
determinant $1$ with eigenvalue $1$ is unipotent and $11$ does
not divide $120$. Thus the $120$ nonzero points form a single
orbit, and $3\operatorname{diag}(3,3^{-1})$ generates the stabiliser
in $E$. Choosing elements
of $E$ carrying one chosen point of this orbit to each of its points
gives a matrix algebra of size $120$ over the group algebra of
the stabiliser of order~$5$. This gives five further simples.
The multiplicities in the induced projectives are the multiplicities
on restriction to this stabiliser. Thus the matrix on this fibre
is $D_N$.

The coefficient of $x^{10}y^{10}$ at the group identity gives
a homogeneous symmetrising form of degree $-20$. For the
polynomial factor, pair the monomials in increasing total degree
with their respective complements in $x^{10}y^{10}$. The matrix
is triangular with diagonal entries $1$. Invariance and the trace identity also follow
by adjoining $s$ with $s^{10}=t$ and evaluating at $s$ times
the rational points. The sum of the values divided by $t^2$
gives that coefficient by summing powers in $\FF_{11}$.
On the fibre at $1$ this form has weights the simple dimensions
divided by $|E|$, by the regular trace. Multiply by the unit
$|E|$.

Shift each original projective internally by its scalar exponent
so that all degrees of maps are divisible by $10$. Use homogeneous
approximations throughout. Equivalently, keep the original
internal degrees during the mutations and replace degree $d$ on
a final map $i\to j$ by
\[
                    (d+a_j-a_i)/10 ,
\]
where $a_i$ denotes the exponent of the scalar action at vertex $i$.
A shift by $e$ on the target adds $e$ to the degree of a map,
and a shift by $e$ on the source subtracts it.
Initially a map $i\to j$ has degree congruent to $a_i-a_j$
modulo $10$. At each replacement keep internal shift $0$ on
the term indexed by $i$ in the preceding complex. Every other
term is joined to it by a sequence of nonzero components of the
differential, allowing either direction.
Thus each term indexed by $b$ in this replacement has a shift
congruent to $a_b-a_i$, by homogeneity of the differential.
The congruence for maps persists by induction. Henceforth
divide the degrees of maps by $10$ after the shifts, so that
$t$ has degree~$1$ and the pairing degree $-2$.

Lift the tilting complex to a homogeneous complex over $B$ using the
same shifted projective terms. At each power of $t$ the obstruction
is a homogeneous degree component of the second self-extension
of the original complex, so a homogeneous correction exists.
For each matrix entry of fixed internal degree the powers of $t$
are bounded, giving polynomial entries. The complexes of maps
have free graded cohomology in cochain degree~$0$ only. To see
this, the exact sequence for multiplication by $t$ and the graded
Nakayama lemma give the vanishing of all other cohomology groups. The remaining one
has no $t$-torsion by the same sequence, hence is graded free
over $k[t]$, and commutes with specialisation. The alternating
trace still gives perfect pairings on the lattices of maps in opposite directions,
by duality of the complexes of maps.

At $t=1$ each simple of the semisimple fibre can occur in a
single cochain degree across the whole family. Otherwise there
would be a map in nonzero cochain degree. Its multiplicities
are therefore given by the absolute values in
Proposition~\ref{prop:m11replay}. Choose the bases at these
incidences. Inverting $t$ gives the graded algebra of maps
at $1$ tensored with $k[t,t^{-1}]$,
by shifting every homogeneous element to degree~$0$.
Consequently, with $S_i$ denoting the support of column $i$ of
$D_M$, the lattices of maps $L_{ij}$ are graded submodules
of $k[t,t^{-1}]^{S_i\cap S_j}$ with coordinatewise composition.
The trace pairing is
\[
                 t^{-2}\sum_{h\in S_i\cap S_j} w_h u_h v_h.
\]
Here take integer weights $w$ by applying $W^{\mathrm{t}}$
to the list of dimensions of the $45$ simple modules of the complement
followed by five copies of $-1$, then reduce in $k$. These
give the correct weights since $120\equiv-1\pmod{11}$.
In fact $D_M^{\mathrm{t}}w=0$ over $\mathbb{Z}$, since the
sum of the five weight multiplicities of each complement
simple is its dimension. The reductions of $w$ are proportional
to the Monster degree residues, as in
Proposition~\ref{prop:m11next}.

\paragraph{Degrees of maps.}
Let $H_{ij}(z)$ be the Hilbert series, here a finite Laurent
polynomial, with coefficient of $z^d$ the dimension of
the space of maps of internal degree $d$ at $t=0$. At a mutation
let $A_i$ be the multiset of terms $(a,r,d)$ in the replacement
at $i$, with old projective $a$, cochain degree $r$ and internal
shift $d$. By the Euler formula and tilting vanishing the new
polynomial for maps from $i$ to $j$ is
\[
 \sum_{(a,r,d)\in A_i,\ (b,s,e)\in A_j}
           (-1)^{s-r}z^{e-d}H_{ab}(z).
\]
Thus one can compute all polynomials, even for two indices that
have been omitted from the corner permanently. For the final
complex let $m_{ij}=\min\deg H_{ij}$ in the grading just specified
whenever $S_i\cap S_j\ne\varnothing$. The diagonal degrees are $0$, then
$|S_i|-2$ copies of $1$, then $2$. Off the diagonal the calculation gives
the following numbers of unordered pairs for $s=|S_i\cap S_j|$.
\[
\begin{array}{c|rrrrr}
s&1&2&3&4&6\\\hline
\text{one degree}&120&5&0&0&0\\
\text{two consecutive degrees}&0&83&17&7&1
\end{array}
\]
For $i\ne j$ with $S_i\cap S_j\ne\varnothing$ the component
in degree $m_{ij}$ is a
subspace $V_{ij}$ of $k^{S_i\cap S_j}$. For one degree this is
the full space, and $m_{ij}+m_{ji}=2$. For two degrees the
sum is $1$, the lattice contains the full space at the next
degree, and $V_{ji}$ is the orthogonal complement of $V_{ij}$
for the form with weights $w_h$. This follows from the perfect
pairing and the dimensions just computed. On the diagonal the
space in degree~$0$ is spanned by the identity, the space in
degree~$1$ is the kernel of the weighted sum, and the space in
degree~$2$ is the whole coordinate space.

\paragraph{Projections onto ordinary components.}
For a pair with two degrees let $E_{ij}$ consist of the
coordinates on which both $V_{ij}$ and $V_{ji}$ project
nontrivially. At each other coordinate one space has zero
projection and the other contains the coordinate axis by
orthogonality. The claim is that $E_{ij}=S_i\cap S_j$ for all $108$ pairs.

First, the centre at $t=0$ has dimension $50$, since derived
equivalence preserves the centre and $N$ has $50$ conjugacy
classes. The sum of the diagonal components of degree~$1$
at $t=0$ has dimension $185-2\cdot45=95$. Its elements are vectors
$(u_{ih})$ satisfying the weighted sum condition at each
vertex, modulo the constants at each vertex. Such an element
is central if $u_{ih}-u_{jh}$ is constant on $E_{ij}$ for
every pair. Indeed the commutator on $V_{ij}$ is the
coordinatewise action of this difference modulo $V_{ij}$.
Axes lying in $V_{ij}$ impose no condition and coordinates
absent from $V_{ij}$ make no contribution. All other
off-diagonal components are killed for degree reasons.
Since the identity and the $45$ independent diagonal
elements in degree~$2$ are already central, the equations must have rank at
least $95-(50-46)=91$, even on the unrestricted incidence space.

Consider all vectors
\[
        e_{ih}-e_{ih'}-e_{jh}+e_{jh'},
        \qquad h<h',\quad h,h'\in S_i\cap S_j ,
\]
one set per unordered pair with two degrees. Their matrix
on the $185$ incidences has $191$ rows of rank $91$ over
$\FF_{11}$. Exactly $61$ rows lower the rank when omitted,
as one checks by zero columns in a basis of the space of row
relations. Each belongs to an intersection of size~$2$.
All these pairs therefore have both coordinates in $E_{ij}$.

Second, at $t=0$ let the degree~$1$ part of the endomorphism
algebra of summand $i$ act by precomposition on $V_{ij}$, with
values in the next degree. The rank of the resulting linear map
to the space
of operators is at most $\max(0,|E_{ij}|-1)$, by the argument
with coordinate axes and constants. For each of the $22$ indices
$i$ in the final set $I$ of Proposition~\ref{prop:m11replay}
use the products of maps computed there. Regard each matrix of
the action as a row and take the rank of these rows. For $75$
unordered pairs the rank in at least one direction is $s-1$.
Together the two calculations account for $106$ pairs.
The remaining two are $(2,3)$ and $(3,18)$, each with
intersection $\{93,162\}$. For $a=2,18$ the paths
\[
                 a\longrightarrow R\longrightarrow3,
       \qquad 3\longrightarrow r\longrightarrow a
\]
have degree sums $m_{a3},m_{3a}$, respectively, and on each
edge the space of least degree projects nontrivially to both
constituents $93,162$. Taking products proves the remaining assertions.
Thus the exponent of every projection of $L_{ij}$ is $m_{ij}$.

\paragraph{Comparison of the exponents.}
For each ordinary constituent $h$ occurring more than once let
$a$ be the first index in $I_h$. Its Monster projective is
self-dual. Compute
\[
               b_{ij}=m_{ai}+m_{ij}-m_{aj},\qquad p_i=b_{ia}.
\]
This gives the $762$ off-diagonal exponents in
Section~\ref{sec:m11next}. As required under \emph{Necessary conditions}
in Appendix~\ref{app:order}, these
numbers satisfy the triangle inequalities, the bounds and
$b_{j^\vee i^\vee}=b_{ij}+p_j-p_i$ on every common component.
The solution modulo $2$ for the self-dual projectives is nonzero.
Each directed triangle of sum~$1$ occurs on at least two
components, as does each cycle of length~$2$ and sum~$1$.

In the ten conditions on paths of that appendix each given
single path attains the minimum. For $X,x$, in that order,
the differences from the minimum for the two alternatives
through $9,31$ are $(0,0),(0,1)$ and through $22,24$ they
are $(1,0),(0,0)$. The quotient at $119$ for $R,J_{119}$ has
length~$1$. The two upper bounds on the rank at $53$ are $2,3$.
Finally $X\to24\to28\to X$ and $X\to24\to9\to X$ both have
sum~$1$, and neither does with $x$ in place of $X$. This agrees
with the convention for $X$ in Appendix~\ref{app:order}. The proof determines the
exponents for the group in Proposition~\ref{prop:m11genuine}.

\paragraph{Comparison after reduction.}
For the pairs with two degrees the spaces in the least degrees
project onto each of their coordinates. In opposite directions
they are orthogonal complements for the form with weights $w_h$.
They satisfy the equations on triangles of sum~$1$, since in
the trace of the product the coefficient of $t^{-1}$ must vanish.
The weights agree, since substitution
in the fifty rows of Proposition~\ref{prop:m11replay} gives
the ordinary Monster degrees modulo $11$ for the signed
weights $w$. Hence the uniqueness under changes of bases in
Appendix~\ref{app:order} applies. Indeed the set $E_{ij}$ of
that appendix is $S_i\cap S_j$ for a pair with two degrees
and is empty otherwise. On $E_{ij}$ the minimum on a composite
$i\to l\to j$ is attained at a coordinate precisely when
the triangle with the reverse arrow there has sum~$1$.
Thus the same triangle equations determine the ratios and
the same products determine the dimensions for the seven
remaining pairs. These arguments use no duality on the
graded algebra. They apply also before normalisation, since
adding differences of the $m_{a(h)i}$ preserves cycle sums.
Next lift the calculation to $\mathbb{Z}_{(11)}$.

\paragraph{A common order before specialisation.}
To compare the multiplications after reduction, construct an
algebra over $R_0[T]$, where $R_0=\mathbb{Z}_{(11)}$. On both
sides change the bases of the multiplicity spaces to use the
exponents $m_{ij}$ before normalisation.

For each pair with two degrees lift the spaces of least degree to summands
$U_{ij}\subset R_0^{S_i\cap S_j}$ by the following rational
calculation. For the $101$ pairs involving a self-dual Monster
projective use the direction in which the space has dimension~$1$,
taking the first direction in column order when both are lines.
Use the least component as reference. Normalise the $121$
ratios by the spanning tree of the incidence graph in
Appendix~\ref{app:order}, setting successively $58,15,15,3$
ratios to $1$. In the order of that appendix solve over
$\mathbb{Q}$ the $30$ triangle equations on two components with
weights $w$. Each triangle involves one of columns $39$--$44$
and two self-dual projectives. Two successive passes determine
$26$ and $4$ further ratios, respectively. For the reverse
directions take orthogonal complements with respect to these weights.
Between columns $39$--$44$ take the spans of the products through
self-dual projectives wherever these products have the least degree.
When there is no such product, take the orthogonal complement of
the space for the reverse direction. Use bases in reduced row
echelon form.

In these bases the pivots are units of $R_0$, all entries
belong to $R_0$ and reduction gives the required dimensions
and nonzero projection on every coordinate. Opposite spaces
are orthogonal complements over $\mathbb{Q}$. For ordered triples
of distinct vertices with a common component and
$m_{ij}+m_{jk}+m_{ki}=1$, compute
\[
            \sum_h w_h u_hv_hz_h
       \quad(u\in U_{ij},\ v\in U_{jk},\ z\in U_{ki})
\]
on basis vectors extended by zero. There are $207$ ordered
triples of vertices and $363$ choices of basis vectors in all.
The sum is zero over $\mathbb{Q}$ in every case. The reductions
therefore satisfy the equations for residues with the required
exponents. By uniqueness for the given exponents the subspaces
obtained by reduction agree on both sides up to scaling the
bases at incidences by units.

In the coordinate algebra with $T$ inverted use the following
$R_0[T]$-lattices, where brackets denote span over $R_0[T]$
and $S=S_i\cap S_j$.
\[
\begin{array}{c|l}
 i=j&
 [\mathbf1]+T[\ker(w|_{S_i})]+T^2[R_0^{S_i}]\\
 i\ne j,\ \text{one degree}& T^{m_{ij}}[R_0^S]\\
 i\ne j,\ \text{two degrees}&
 T^{m_{ij}}\big([U_{ij}]+T[R_0^S]\big).
\end{array}
\]
Here $\ker(w|_{S_i})$ means the kernel of the weighted sum,
and contains $\mathbf1$ over $R_0$ itself. The lattices are free by bases adapted to these direct summands.
They are closed under products. For a diagonal target use
orthogonality when the exponents add to $1$. For an
off-diagonal target with two degrees, the only restriction on an off-diagonal
product occurs at its least degree. Then the directed triangle
using the reverse edge has sum~$1$, so the equation over
$\mathbb{Q}$ shows that the product lies in the summand of least degree.
The triangle inequalities handle the remaining bounds.

At $T=t$ over $k[t]$ these lattices give the graded order
just computed. At $T=11$ over $\OO$ they give the basic algebra
of the Monster block. Indeed the diagonal lattice is (1) of
Appendix~\ref{app:order}, and the exponents and the subspaces
$C_{ij}$ of that appendix determine the off-diagonal lattices.
The units scaling
the bases lift on both sides. The adapted bases remain independent
after the respective substitutions since $t$ and $11$ are nonzero
in the respective rings. The two reductions now specialise the
structure constants in the free bases by the same homomorphism
$R_0[T]\to k$, $T\mapsto0$. This proves the algebra isomorphism
without evaluating Laurent entries at zero.

\paragraph{The invariant splendid complex.}
The isomorphism just proved gives a standard equivalence
$V$ from the Monster block $D$ to $kN$ with
$\add V(D)=\add T$, where $T$ is the tilting complex of
Proposition~\ref{prop:m11replay}. Use inversion to convert
right projectives to left ones. This additive category is invariant
under Frobenius since $T$ is defined over $\FF_{11}$.
For the other hypothesis of Corollary~\ref{cor:sp7largeordinary}
take the invariant complex in the additive quotient constructed
from the cyclic equivalences at the lines in the proof of
Proposition~\ref{prop:m11next}. Thus the corollary gives a
normalised splendid Rickard equivalence with the Brauer
correspondent, invariant under Frobenius. Every automorphism
of the Monster stabilising $P$ is induced by an element of
$N$, so this proves \eqref{eq:strong}.
\end{proof}

\begin{rem}\label{rem:m11inputs}
For the Monster block the dimension of the centre also excludes
the zero solution for the self-dual projectives in place of the
growth argument in Appendices~\ref{app:syzygy} and~\ref{app:order}.
Indeed the argument in degree~$1$ needs only the subquotient of
the diagonal lattice consisting of $\pi$ times vectors of weighted
sum zero modulo $\pi$, taken modulo constants and the socle
lines. The commutator vanishes for differences constant on the
coordinates with $b_{ij}+b_{ji}=1$ by the lattice description
in Appendix~\ref{app:order}, even without a grading. For the zero solution
the only possible equations involve at least one of columns
$39$--$44$. The $120$ corresponding vectors have rank only $30$ over
$\FF_{11}$, whereas the block centre has dimension $50$ and
forces rank at least $91$.

Thus one can use the decomposition matrix and duality of
Appendix~\ref{app:mat}, the ten conditions on paths, the quotient of
length~$1$ at $119$ and the rank bound at $53$ of Appendix~\ref{app:order}
from the short calculations of Appendix~\ref{app:syzygy}, and the enumeration
and uniqueness in Appendix~\ref{app:order}. The condition distinguishing $X$
only names the pair if the ordinary characters are also interchanged.
This proof needs none of the individual images of simple modules
in Appendices~\ref{app:mfirst}--\ref{app:mcheck}.
\end{rem}

\subsection{Adjoining the cover of the trivial module at \texorpdfstring{$p=11$}{p=11}}
\label{sec:m11genuine}

This section gives a second way of determining the exponents needed in
Theorem~\ref{th:m11graded}. Starting with the corner used in
Appendix~\ref{app:last} to determine the last projective
character, adjoin just the maps to and from that projective.
Consider first the order in which to deduce the
characters. The argument below gives shorter proofs of the
discriminant calculation at $14$ and the exclusions at $62,63$.

\paragraph{The first $37$ columns.}
Let $G=\mathbb{M}$, $k=\overline{\FF}_{11}$, $\OO=W(k)$ and
$\pi=11$. Use brackets for sums of ordinary characters in the
numbering of Appendix~\ref{app:low} and $b$ for the projection
to the principal block.
All projectives in the following statements are projective
$\OO G b$-lattices. In the notation
of Appendix~\ref{app:low}, $r_i$ is the restriction of the ordinary
character $\chi_i$ to the $11$-regular classes. For an orthogonal
character $\chi_h$ let $D_h$ be the parity of the valuation of the
determinant of a nondegenerate invariant symmetric form on the
corresponding ordinary representation.

\begin{lem}\label{lem:m11real37}
Let $A=P_{21}$, $D=P_{23}$ and $Y=P_{25}$ in the numbering
of Appendix~\ref{app:mat}. Let $X'_i,T_i$ be the $i$th syzygies
in minimal resolutions of the trivial source lattices of characters
$[10,21]$ and $[9,18,22]$, respectively, of Appendix~\ref{app:period}.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The projectives of the theorem of Appendix~\ref{app:low}
and the nineteen additional projectives of the theorem of
Appendix~\ref{app:period} are indecomposable, pairwise nonisomorphic
and give the first $37$ columns of Appendix~\ref{app:mat}.
\item The characters, inclusions as kernels and projective covers
in these resolutions are as follows.
\[
 \begin{array}{c|c|c|c}
 \text{lattice}&\text{character}&\text{containing projective}
     &\text{projective cover}\\ \hline
 X'_3 &[112,162]& P_3 &Y\\
 T_4 &[162,183,189]&Y&A\oplus D\\
 T_5 &[168,174,175,181,189]&A\oplus D&P_{27}\oplus P_{30}\oplus J_{119}.
 \end{array}
\]
\end{enumerate}
\end{lem}
\begin{proof}
Apply the theorem of Appendix~\ref{app:low}. The determinant
argument there precedes the determination of the later
projective characters. Indeed Section~1 realises the ordinary
representations by cutting the $70$ initial projective products,
and in Section~6 the rank of their Gram matrix modulo $2$
gives the left inverse of the decomposition matrix commuting
with duality.
\emph{The determinant at $14$.}
For Appendix~\ref{app:low}, Sections~4--5, use the ordinary table and the bounds
on composition factors in Section~3 there. Let $W$ afford
$\chi_2$ over the fraction field of the Witt vectors, and set
$d_i=\chi_i(1)$, $d=d_2=196883$. The invariant symmetric
form $B$ can be scaled to be perfect on a stable lattice,
since the reduction $r_2$ is simple. Use the induced tensor
forms. The tensor square has characters $\chi_1,\ldots,\chi_6$,
each once. All six summands are defined over the fraction
field by rationality and multiplicity~$1$.

On the multiplicity space of $W$ in $W^{\otimes3}$ the form is
$(f,g)\mapsto\operatorname{Tr}(f^*g)/d$. Contracting one output
with $B$ gives the same trace formula, with
denominator $d$, on $\operatorname{End}_{G}(W^{\otimes2})$.
Indeed in an orthonormal basis over an extension both numerators
sum the products of corresponding entries with four indices. The six
orthogonal idempotents give Gram matrix
$\operatorname{diag}(d_i/d)_{i=1}^6$. The residues of the six
degrees modulo $121$ are $1,16,29,53,66,91$, so the Gram
determinant has valuation~$1$. The determinant on the
$W$-isotypic part of the tensor cube is its $d$th power
times $(\det B)^6$ up to squares, and has odd valuation.

The component of the tensor cube in the principal block has character
\[
 \chi_1+6\chi_2+4\chi_3+5\chi_4+6\chi_6+
                    3\chi_9+3\chi_{10}+\chi_{14}.
\]
By Section~3 of Appendix~\ref{app:low} only $\chi_{14}$ besides
$\chi_2$ can contain $r_2$ on reduction. Argue as in Section~5 there for $W^{\otimes3}$, with $6\chi_2$
in place of $2\chi_2$. Since the valuation is odd,
$r_{14}=S_{14}+r_2$, so $6\chi_2+\chi_{14}$ splits off
orthogonally and the determinant on this summand is a unit. Hence $D_{14}=1$, since
$d_{14}$ is even.
The ordinary identities here follow by scalar products
in the character table. The exclusions from Section~8
needed in Section~7 of Appendix~\ref{app:low} use only
projective characters known through $P_{13}$.

The hypotheses at the start of Appendix~\ref{app:period}
on the first eighteen covers and their corrections modulo $2$
are now satisfied. For restriction to a subgroup $Q$ of order
$11$, use Section~\ref{gr:17.10} and the argument under
\emph{Restriction to $Q$} in Appendix~\ref{app:period}.
It uses the first theorem of Appendix~\ref{app:fiveres}
and the five simple reductions, so is independent of the
multiplication in the basic algebra. Thus all five restrictions
are known before
the periods are used. The theorem of Appendix~\ref{app:period}
gives the nineteen further projectives. Its $616$ possibilities
at $96$ before the periods require no decision until after
$J_2$ is determined.

For the three rows of the assertion use the table under
\emph{The resolution of $X'_0$} in the period for $53$, and
the table at the start of the period for $91$, with the
multiplicities proved there. For the last row the fifth
syzygy from $T_0$ is dual to the fifth from the other sign
$O_0$. Dualising the fourth minimal sequence from $O_0$
therefore gives the claimed cover, since
$N_4=S+H_1+H_4$ in Appendix~\ref{app:period}, now
$J_{119}+P_{27}+P_{30}$. Here the signs are interchanged by
$\Omega^{10}$ and each of these projectives is self-dual.
For $X'_3$ only the bound on the support of $J_{96}$ is needed.
The argument at $96$ following the table under
\emph{The resolution of $X'_0$} in Appendix~\ref{app:period}
excludes $J_{96}$ from that cover.
\end{proof}

\paragraph{Column \texorpdfstring{$38$}{38}.}
The following argument uses the two parts of the resolutions
in Lemma~\ref{lem:m11real37} directly with a single induced character.

\begin{lem}\label{lem:m11real38}
The additional projective indecomposable $J=J_{96}$ of
Appendix~\ref{app:period} has character $[96,172,187]$.
\end{lem}
\begin{proof}
By the support bounds in Appendix~\ref{app:period}, $J$ contains $96$ once and
otherwise has constituents of index at least $148$. The seven
further indecomposable projectives contain $1,44,45,71,72,89,90$, respectively.

\emph{Two summands of a permutation lattice.}
Let $I$ be the component in the principal block of the induction of the trivial
lattice from $2^{1+24}.\mathrm{Co}_1$. Use the calculation
for the first induction under \emph{Two induced characters}
in Appendix~\ref{app:last}. The lattice $I$ is a summand of
$\OO[G/Q]$ with section $\Phi_1+\Phi_{53}$ in the notation
of Appendix~\ref{app:period}. Its two nonprojective summands
are the Scott module over $\OO$ and the lattice of character $[4,9]$,
the latter determined by the absence of $10$.

To determine the character of the Scott module over $\OO$, use
also $U=b\operatorname{Sym}^2 L_5$, where $L_5$ affords $\chi_5$
as in Appendix~\ref{app:period}. Since
$L_5$ has trivial source and vertex $Q$, the lattice $U$ is a
summand of a sum of lattices $\OO[G/Q]$ and $\OO G$, by the
double coset formula and invertibility of $2$. The ordinary
character of $U$ contains $1$ once, and all its constituents
have index at most $36$. Consequently a summand has trivial
quotient after reduction, by scaling a nonzero map to the
trivial lattice to have image $\OO$. This summand cannot be projective. Indeed
$b(\chi_{16}\chi_{17})$ is projective and contains $1$ once,
with only $[1,34]$ through $36$. The cover of the trivial module in $U$ would
therefore be $[1]$ or $[1,34]$, both of nonzero trace at
order $11$. The unique nonprojective indecomposable summand of
$\OO[G/Q]$ with trivial quotient is the Scott module, as
$\dim_k\Hom_G(k[G/Q],k)=1$. It thus occurs in $U$.

The coordinatewise minimum of the characters of $I-[4,9]$
and $U$ is $[1,14,21,21,34,36]$. The character of the Scott
module at a generator of $Q$ has value $\Phi_1(1)=55$. After
removal of $1$ this gives
\[
 61x+25y+29z-69t=54,\qquad
 x,z,t\in\{0,1\},\quad 0\le y\le2 .
\]
The only solution has $y=z=1$, $x=t=0$, giving $[1,21,34]$.
All $128$ possible fusions of the involution centraliser give
the same induction after projection.

\emph{Two bounds from ordinary characters.}
Let $K=[96,172,187]$. Applying the calculation under \emph{Two
induced characters} in Appendix~\ref{app:last} to the projective character
$I-[1,21,34]-[4,9]$ gives
\[
 J=K+aP_{23}+b_0P_{29}+cP_{30},\qquad a,b_0,c\le1.
\]
These are integers, with $a,b_0\ge0$ by $162,169$.
For a vector $v$ of multiplicities of ordinary constituents set
\[
 \lambda(v)=v_6-v_{34}+v_{68}-v_{78}+v_{148}-v_{168}+v_{175}.
\]
On the first $37$ indecomposable projectives this takes value $1$ on $P_{27},P_{29}$
and zero otherwise. Also $\lambda(K)=0$.
The character $q=b(\chi_{25}\chi_6)$ is projective since $\chi_{25}$
has defect~$0$. It omits $1,4$ and the
six nonreal characters. It has $q_{96}=2$, $q_{91}=1$.
Of the known covers only $P_{17}$ and $J_{32}$ contain $96$,
and they require $4$ and $91$ respectively. Hence $q$ contains
$J$ at least once. As
$\lambda(q)=1-13+74-68+1-13+18=0$, positivity forces
$b_0=\lambda(J)=0$. Now $c\ge0$ by $148$.

Now apply the two integral factorisations preceding (3)
of Appendix~\ref{app:last}. The parity solution on the first $37$
projectives is already nonzero by the calculation for $D_{91}^+$
under \emph{Computing covers} there. The first two rows of
Lemma~\ref{lem:m11real37} give the successive lifts through
$Y\to P_3$ and $A\oplus D\to Y$ at $162$, which exclude $a=1$
by the perfect trace pairing. If $c=1$, the two maps to $A,D$
in the argument at $174$ lift through the third row of the
lemma after their composites to $Y$ have been made to cancel.
Only $P_{30}$ contributes at $174$, with the valuation too
high by $1$. This excludes $c=1$, proving the assertion.
\end{proof}

\paragraph{The order on the first $38$ projectives.}
First determine the nonzero solution modulo $2$ in
Appendix~\ref{app:last}. Write $P_{33},\ldots,P_{38}$ for
$J_2,J_{32},J_{73},J_{91},J_{119},J_{96}$ in order.
Each projective has a perfect invariant symmetric form since
it is self-dual, its endomorphism ring is local, and an
orthogonal ordinary constituent of multiplicity~$1$ precludes
an invertible alternating part. In the notation of Appendix~\ref{app:low} let
$\epsilon_{ih}$ be the valuation modulo $2$ of the form on
the multiplicity space of $h$ in $P_i$, relative to a form on
the ordinary representation with determinant of valuation
$D_h$ modulo $2$. Scale the latter form so that $\epsilon_{a(h)h}=0$.
Taking the determinant on $P_i$ gives
\[
       \sum_{h\in S_i}(D_h+d_h\epsilon_{ih})=0
                      \quad\text{in }\mathbb{F}_2 .
\]
The symmetric difference of the supports at
\[
 2,4,5,6,7,11,15,18,19,20,21,22,23,25,26,27,28,29,
 34,35,36,37,38
\]
is exactly $\{3,14\}$. Both degrees are even. Simple reduction
gives $D_3=0$ while $D_{14}=1$, so some $\epsilon_{ih}$ is nonzero.

These $\epsilon_{ih}$ are the unknowns in the equations
modulo $2$ preceding \emph{Computing covers} in
Appendix~\ref{app:last}. The rank is $105$ on $106$ unknowns,
so the solution is determined. As all $69$ pivots for the
changes of bases are units, this determines the order on
the first $38$ projectives.

Use the notation $D_s^\pm$, $s=1,53,91,29,16$, of
Appendix~\ref{app:last} for the trivial source lattices with
vertex $Q$ whose Brauer quotients restrict to the indicated
projective covers on $M_{12}$. The argument uses only the characters needed
there before (1), so no value for $D_1^-$ is required. Set
$V_i=\Omega^i D_{16}^+$, $L_i=\Omega^i D_{29}^+$, with projective
covers $B_i,C_i$. The indices are taken modulo $20$.

\paragraph{The projective cover of the trivial module.}
Here is a proof of the assertions at $62,63,34$ in
Appendices~\ref{app:same} and~\ref{app:count} which avoids the
large determinants. It uses only the first $38$ projectives,
the nonzero solution modulo $2$, the bounds on constituents
of small index in Appendix~\ref{app:last} and the preceding
trivial source lattices. No assumption is needed on the characters of the
three dual pairs. Write $S=J_1$, $U=D_1^+=[1,21,34]$,
$M_i=P(\Omega^i U)$ and $s_i=s(P_i)$ for the head of $P_i$.
The six projectives with nonreal characters omit every real
constituent through $78$ except possibly $73$.
For $T,t,X,x$ this follows from the two products at the start of
the resolutions over $16,29$ in Appendix~\ref{app:last}. For $R,r$ use the bounds on
$V_5,V_6$ under \emph{Constituents of small index and degrees of
Tate cohomology} there. These precede the determination of the
three pairs.

The projective $q=b(\chi_{16}\chi_{17})$ contains $S$ once,
has just $1,34$ through $36$, and has multiplicity~$1$ at
$1,34,62,63$. In particular $S$ misses $21$. It contains $34$,
since otherwise the ordinary projections of $U$ on $1$ and
$21,34$ would have no common modular factor, splitting $U$ as in
Appendix~\ref{app:same}. Use the Tate functors
\[
  F^i(Z)=\underline{\Hom}_{kG}(\Omega^i\bar U,Z)
\]
with the support of $Z$ defined by $F^i(Z)\ne0$ in degrees $i$ modulo $20$. For a simple they count the occurrences
of its cover in $M_i$. By the calculation at the start of
\emph{The projective cover of the trivial module} in
Appendix~\ref{app:same}, the support of $k$ is $\{-1,0\}$.
The reductions of $D_{53}^+,D_{53}^-$ have supports $\{9,10\}$
and $\{-1,0\}$, respectively. The simple reductions at $2,3,4,6$
and the reductions of both signs over $16,29,91$ have empty
support. The argument there with the reductions of
$D_{16}^+,D_{29}^+,D_{91}^+,D_{29}^-,D_{53}^-,D_{53}^+$
gives empty support for
$s_{15},s_5,s_{10},s_4$ and the supports $\{-1,0\}$ and
$\{9,10\}$ for $s_{13}$ and $s_{14}$, respectively.
It also gives $M_0=S+P_{13}$ before the exclusions at $62,63$.

For $62$ take $L=P_{10}=[10,21,36,62]$. Every map $L\to S$
lifts through $M_1\to M_0$, since its only possible ordinary
component is $62$ and $U$ misses this component. Among projectives
containing $62$ only $P_{11}$ can occur in $M_1$, by the preceding
supports. Reverse maps have the dual factorisation.
As $L,P_{11}$ meet only at $62$, the exponents of the two outer maps sum
to $2$ by the perfect trace pairing. Each middle composite
$P_{11}\to S\to P_{11}$ is radical and has positive valuation
at $62$. Thus every trace pairing on the two spaces of maps
between $L,S$ belongs to $\pi\mathcal{O}$, impossible in positive
rank. Hence $S$ misses $62$.

Next consider the omission at $63$. The support of $s_{20}$
lies in degrees $8$ through $11$ by the two exact sequences
at its single occurrence in $D_{91}^-$, since the only other
factors of nonempty support are two copies of $s_{14}$. Applying
$\Hom(\bar P_5,-)$ to the complete reduced resolution shows
that $P_6$ is confined to degrees $7$ through $12$. Indeed the
only projectives among the first $38$ meeting $P_5$ are
$P_5,P_6,P_{14},P_{19},P_{20}$. The other seven omit
$18,22,31$. Now $s_5$ and $s_{19}=r_3$ have empty support,
and $P_6$ has no maps to or from $P_{14}$. The space of maps
from $P_5$ to $P_6$ has dimension~$1$ and is killed by the
radical of $\End(P_6)$, so it requires a neighbouring $P_{20}$.

If $S$ contained $63$, the reduction $Z$ of
$D_{16}^-=[14,18,31,63]$ would have $k,s_{12}$ once each.
All other factors are among $s_5,s_6,s_{15},s_{19},s_{20},s(J_2)$
and have zero $F^i$ for $i=-1,0,1$. The self-dual indecomposable
$Z$ admits a nondegenerate invariant symmetric or alternating
form since its endomorphism ring is local and the characteristic is odd. Take a maximal totally
isotropic submodule $A$. The quotient $A^\perp/A$ is semisimple,
since each simple submodule in this quotient must be nondegenerate
and can be split off. The two outer factors $A,Z/A^\perp$
are dual. Hence $k$ and $s_{12}$, being self-dual and of multiplicity~$1$,
both occur in the semisimple middle. Thus $F^0(A^\perp/A)\ne0$.
But $F^1(A)=F^{-1}(Z/A^\perp)=0$, so the two exact sequences
give $F^0(Z)\ne0$, a contradiction. This excludes $63$.
In particular the support bound on $s_{12}$ in Appendix~\ref{app:same} and the subsequent
omissions at $76,77,112,96$ apply in their stated order.

For the valuations at $34$ in Appendix~\ref{app:count}, choose
perfect invariant symmetric forms on $U,S$. These exist since
each is self-dual indecomposable and contains the orthogonal
character $1$ once. The valuations of the forms on the two
trivial constituents have
opposite parity. Indeed $U$ is a summand of $\mathcal{O}[G/Q]$,
and $S$ a summand of $\mathcal{O}G$, in both cases accounting for
the entire trivial component. The value of the form on a
generator of the invariant line paired with itself has valuation
$1$ for $U$ and $2$ for $S$.
To see this, the all-ones vector and the augmentation generate
the two Hom lattices to and from the trivial lattice, since the
complement has no trivial constituent. Their composites have
values $|G:Q|$ and $|G|$, respectively, and taking the adjoint
of a generator gives a generator.

For maps between a projective and a lattice, the opposite Hom
lattices are perfectly paired by the same weighted trace as for
two projectives, by first taking the regular module and then
restricting to a summand. Thus at a common constituent of multiplicity~$1$
the quotient of the projected lattice by the maps supported there
has length $2$ minus the sum of the opposite projected exponents.
For $S,U$ this length is at most $1$, since all composites on
$S$ are radical. Its parity is the difference of the form
valuations by adjunction. It is therefore $1$ at $1$, hence
$1$ at $34$ too, since these are the only two shared constituents
and projection modulo intersection on either gives the same
quotient. For $P_1,U$ the sole shared constituent is $34$,
so the length there is $0$. Consequently the valuations of the
forms for $S,P_1$ have opposite parity at $34$, as required in
Appendix~\ref{app:count}.

\begin{lem}\label{lem:m11am}
Let $a,m$ be the multiplicities in Lemma~\ref{lem:am}. Then
the factorisations in its proof for $a=1$, $R_{119}=1$ and
for $m=0$ require only projective characters known before
(9) of Appendix~\ref{app:last}. In particular the conclusion
$a=m=0$ is independent of (9).
\end{lem}
\begin{proof}
Use the notation of Section~\ref{minp:sec} and (1)--(8)
of Appendix~\ref{app:last} with
Lemmas~\ref{lem:m11real37} and~\ref{lem:m11real38}. In (4)
the terms in round brackets are upper bounds. In particular
the maps from $P_2,P_{18}$ into $V_2$ in (7) do not require
either projective to occur in $B_2$.

For $T,t$ use the argument under \emph{The bounds on the
character of $T$ over $71,72$} in Section~\ref{minp:sec}.
The two spaces of stable homomorphisms from $L_5,L_6$ to $V_3,V_2$,
respectively, vanish. Indeed, after shifting and dualising,
one obtains maps from $V_2,V_4$ to $L_0$. By the calculation with $M_{12}$ there are nonzero stable homomorphisms from $V_i$ to $L_0$
only for $i\in\{0,9,10,19\}$ modulo $20$.
The same vanishing holds integrally since factorisations through projectives
lift under reduction by projectivity and relative injectivity,
followed by Nakayama's lemma. The factors on the copies of
the unknown pair over $89,90$ cancel in the comparison of
characteristic polynomials. Thus $T_{168}=T_{175}=1$ and
$T_{131}=0$ before the calculation of rank~$4$ on sections
following (8). This gives precisely columns $1$--$38$, $41$ and $42$
of Appendix~\ref{app:mat}.

Suppose $m>0$. In proving Proposition~\ref{minp:positive} the uses of
Sections~2--4 of Appendix~\ref{app:positive} are the calculations of maps from the
first $38$ projectives and $T$ through the four and eight
columns, the factorisation of $\pi\,1_{V_2}$ and the
calculation with source $H$ in the second kernel.
As noted at the end of Section~4 there, these
use neither $u=0$ nor the character of $R$. There is also
an early use of the radical argument of Section~1 of Appendix~\ref{app:positive}, when
$a=1$ and $R_{119}=1$. At this point $C$ can still have
factors $s(R),s(r)$. The split projection $p$ of
Section~\ref{minp:sec} has $pd_5$ supported on $\rho,119$.
Since $v=\sigma=0$, dualising the expression for $B_4$ shows
that outside the first $38$ projectives the summands of $B_{15}$
are $r$ and $u$ copies of $x$. Thus every map $B_{15}\to C$
vanishes on the complement of $p^\vee(r)$ since $C_x=0$.
The component of $d_{15}$ from $p^\vee(r)$
misses $158$, while maps $B_{14}\to C$ lift through
$P_7[158]$. Thus every such map kills $d_{15}$. This is
the vanishing needed in the hyperplane argument. The correction
through $D$ uses $\operatorname{Hom}(D,C)=0$ and
$w_D=X_{162}$ from before (8) of Appendix~\ref{app:last}.
Thus $[M:s(X)]=1$. To lift $V_2\to s(X)$ to $M$
at this stage, use the omission of $J_1,R,r$ from $B_3$.
It gives $\operatorname{Hom}(B_3,\operatorname{rad}M)=0$
even with those additional factors.

Proposition~\ref{minp:positive} and the subsequent exclusion of
$a=0$, $R_{119}=0$ now give $a=1$, $v=\sigma=0$,
$u=2-m$ and $T_0=M^m$. Under \emph{Multiplicities in the
head when $m>0$} one obtains $[C:s(X)]=X_{162}\ge m$
with only trivial factors left. The case $m=2$ therefore
satisfies the hypotheses of the claim in Appendix~\ref{app:positive}. For $m=1$
use the separate extension argument of Lemma~\ref{lem:am}, which
uses the $Y,E$ columns and the bound on the head of $K'$,
both valid for $u=1$. This excludes $m>0$. The implication
$m=0\Rightarrow a=0$ uses (11) in Appendix~\ref{app:last} before (9).

Two further details are useful. In the first radical layer
calculation for $Y$ under \emph{The projectives over $89,90$
in $B_{13}$}, the idempotent $f$ in Section~\ref{minp:sec} removes the
trivial simple. The omission of $112$ from $J_1$ is
also available independently.
Use Appendix~\ref{app:same},
\emph{The projective cover of the trivial module}, through
the triple $(112,P_{12},Y)$. Use the preceding omissions at
$62,63$ in the resolution of $[1,21,34]$. The Tate bounds for this
resolution in Appendix~\ref{app:same} then give the omissions at $76,77$ in order,
before the one at $112$. At the latter step the only
possible common constituent of $P_{12},J_1$ is $112$.
In the adjacent projective only $Y$ could contribute
there. Factoring maps in both directions through copies
of $Y$ would give outer exponents summing to $2$ and a
middle radical entry of positive valuation at $112$.
This contradicts the perfect trace pairing if $112$ is present.
These deductions precede the use of $a=m=0$.

Finally, for (11) of Appendix~\ref{app:last} use
\emph{Eleven products for $m=0$} in Section~\ref{minp:sec}.
The cancellations there on $D$ and $A$ use only pairs of
maps attaining both minimum valuations between projectives
among the first $38$. The additional positions at $73,175,183$
are obtained by inserting diagonals on $G_0,D,A$, respectively.
Thus this factorisation too is independent of (9).
\end{proof}

\begin{prop}\label{prop:m11genuine}
For the principal $11$-block of the Monster the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The decomposition matrix is $D_M$, and the normalised
exponents are those of Section~\ref{sec:m11next}, up to naming
the dual pairs. Thus the hypotheses of Theorem~\ref{th:m11graded}
hold.
\item The subspaces $C_{ij}$ of Appendix~\ref{app:order} are
unique up to scaling the bases of the multiplicity spaces by units.
\end{enumerate}
\end{prop}
\begin{proof}
With Lemma~\ref{lem:m11am}, use the derivation of (9)
in Appendix~\ref{app:last}. The proof there uses only the
inequalities preceding (9), the forty projective characters
in columns $1$--$38$, $41$ and $42$, and
$a=m=0$. This gives all $44$ projective characters other
than the cover $S$ of the trivial module. From now on let
$C=J_{73}$ and $D=J_{119}$, and write $i$ for $P_i$.

Apply the calculation under \emph{Exponent calculation} and
\emph{Determining the lattices of homomorphisms} in
Appendix~\ref{app:last}. It suffices to take the first
projective of $I_h$ as $a$ on each common constituent $h$.
It is self-dual. The resulting $740$ directed exponents are
the entries in Section~\ref{sec:m11next} with both indices
at most $44$. To compare them, take $R,T$ occurring in $B_5,B_2$
respectively, and choose $X$ so that the two triangles
$X\to24\to j\to X$ for $j=9,28$ have sum~$1$ on both common
constituents in each case. Use the ordinary index convention of
Appendix~\ref{app:order}. On the $38$ self-dual projectives
the entries are given by the solution modulo $2$ above,
normalised by $b_{ai}+b_{ij}-b_{aj}$. For the other entries
one may substitute the table into the inequalities, lifting
conditions, cycle sums and rank bounds there. The final counts
$1,2$ in Appendix~\ref{app:last} prove equality since the
latter two choices interchange $X,x$. The argument there also
determines the spaces of residues up to scaling.

\paragraph{The cover of the trivial module.}
Let $U=D_1^+$. By \emph{The resolution of $D_1^+$ in degrees $10$ to $19$} in
Appendix~\ref{app:last}, $V=\Omega^{10}U$ has character
$[9,32,91]$ and cover $M_{10}=P_{14}+J_{32}$. The following calculation gives the
ranks for this corner. Use the bases
of that appendix, scaling so the exponents between the two
summands at $32$ are both $1$. The quotient to $V$ is the
projection at $9,91$ and addition at $32$. Compute products
in ordinary coordinates and expand in the integral bases before
reducing.

Write $e$ for the sum of the $44$ primitive idempotents.
Use the procedure under \emph{Computing covers} in
Appendix~\ref{app:last}. In degree~$10$ take the kernel
on maps from each $P_j$ over $\OO$ before reducing. From then on
compute over $k$, taking the next columns from bases of
the kernels modulo precomposition by radical maps between
the $44$ projectives. This gives the terms listed there for $M_{10},\ldots,M_{18}$.
On restriction to $e$ the dimensions and ranks are
\[
 \begin{array}{c|rrrrrrrrr}
  i&10&11&12&13&14&15&16&17&18\\ \hline
  \dim M_i&27&53&74&88&111&99&128&150&78\\
  \operatorname{rank}d_i&8&19&34&40&48&63&36&92&58
 \end{array}
\]
Here $d_{10}$ is the quotient to the restriction of $V$.
Consecutive ranks add to the intervening dimension. By Tate
cohomology $S$ can be excluded in degrees $10$ through $18$, so the
covers over $e(kGb)e$ are the restrictions of the full covers
by the same argument under \emph{Computing covers}. There is no
need for the differential in degree~$19$.

Ordinary subtraction gives $\Omega^{19}U=[34,62,68,73,119]$.
By periodicity the full cover in degree $19$ has character
$[1,21,34^2,62,68,73,119]$. It is dual to $M_0=S+P_{13}$,
so $S=[1,34,73,119]$. This last comparison uses no proposed
entries of $S$ beyond the early calculation of $M_0$.

This proves the asserted decomposition matrix by Brauer
reciprocity. Complex conjugation gives the three indicated dual
pairs and fixes the other columns.

\paragraph{Adjoining $S$.}
For each common constituent write $p_i=b_{ia}$, as in
Appendix~\ref{app:last}. Compute the last $22$ entries.
At $34,73,119$ the
first projectives are $1,1,C$. Since $S$ meets $13,D$ in single constituents
at $34,119$ and their two $p$ values there are $1$, so are
the corresponding $p_S$. Indeed the quotient has length $0$
at a sole common constituent, so the parities agree. Here $p_S$ is $1$ or $2$, since it is
the sum of the two exponents for the pair with the first
projective.
The form valuations for the pair $1,S$ on $34,73$ have
opposite parities at $34$ and hence also at $73$. Thus $p_S=1$
at $73$.

At $73$ the known entries are $p_2=1$, $p_C=p_R=p_r=2$ and
$b_{RC}=b_{Cr}=0$. Adjunction gives $b_{CS}=b_{SC}+1$,
so $b_{SC}=0$ since the sum is at most $2$. By the calculation of $B_2$
under \emph{The covers in degrees $2$ and $13$} in
Appendix~\ref{app:last}, $V_3$ misses $73,119$. Thus every
map $S\to C$ in $B_3$ lifts to $B_4$.
Only $R$ occurs in $B_4$ over $73$, so $b_{SR}=0$. The
route through $C$ gives $b_{Sr}=0$ as well. Adjunction yields
$b_{RS}=b_{rS}=1$. The sum of opposite exponents cannot be
$1$ at just one coordinate, by orthogonality and surjectivity
of the projections. Thus this sum is $1$ for $S,R$ and for
$S,r$ also at $119$. Here the
three $p$ values are $1$, hence $b_{RS}=b_{Sr}$ and
$b_{rS}=b_{SR}$. As $b_{rR}=0$,
$b_{SR}\le b_{Sr}$ and $b_{SR}+b_{Sr}=1$, giving $0,1$
respectively. This finishes the calculation of the exponents.

The only new pairs with quotients of length~$1$ are those
of $S$ with $1,C,R,r$, each on two coordinates. Scale the bases
for $S$ at $34,119$ by
units, fixing that at $73$, to normalise the ratios against
$1,C$ respectively. The triangles $S\to R\to C\to S$ and
$S\to C\to r\to S$ have sum~$1$ at $73,119$. They force
the other ratios by the trace equation, taking a vector
nonzero on both coordinates in each space already determined.
The opposite lines follow by orthogonality. This
determines the integral order on all $45$ projectives up to
scaling the bases. To compare the spaces $C_{ij}$ use only the
weights modulo $11$ up to a common scalar. The argument works
without choosing an adjunction on the other order.

\end{proof}

\begin{rem}
Consequently Theorem~\ref{th:m11graded} applies without
calculating the images of the simple modules under the
equivalence or enumerating orders on all $45$ projectives.
\end{rem}

\section{Stable equivalences for elementary abelian defect groups of rank \texorpdfstring{$2$}{2}}\label{sec:spseven}

At $p=7$ three sporadic blocks have an inertial quotient
of order $72$ (Section~\ref{spor:seven}). The same group occurs
for a faithful block of $2.F_4(2)$. Let $F$ be a stable self-equivalence of Morita type of the
algebra of the Brauer correspondent. Changing the equivalences
at the subgroups of order $7$ gives a stable equivalence
$G$ such that $GF$ is isomorphic on the stable category to a shift of a Morita equivalence.
This method also applies to other inertial quotients at $7$, $11$ and $5$.

\subsection{The algebra of the normaliser}
Let $p=7$, $P=C_7^2$ and $E=C_3\times\mathrm{SL}_2(3)$. The first
factor acts by scalars and the second by a faithful representation
in $\mathrm{SL}_2(7)$. Let $J=P\rtimes E$ and
\[
             A=k[P\rtimes E].
\]
The Frobenius automorphism of $k$ fixes the isomorphism class of
each simple $A$-module. Indeed the simple modules of
$\mathrm{SL}_2(3)$ are its three linear characters, their products
with the natural module for the indicated subgroup of $\mathrm{SL}_2(7)$,
and the symmetric square of this module. They are defined over
$\FF_7$. The natural module is irreducible
on the quaternion subgroup $Q=[E,E]\cong Q_8$. The restriction of its
symmetric square is the sum of the three nontrivial characters
of $Q/\Zent(Q)$, permuted transitively by $\mathrm{SL}_2(3)$.

The dimensions of the simple $A$-modules are $1,2,3$, with
multiplicities $9,9,3$ respectively. There are two orbits of
$E$ on the nonzero vectors of $P$, with stabilisers $H_1,H_2$
of order $3$. Indeed the image of $E$ modulo scalars is
$\mathfrak{A}_4$. Its stabilisers on the eight lines are cyclic
of order dividing $6$, so both orbits have length $4$.
All nonzero scalars occur in $E$. On the two eigenlines of a
subgroup of order $3$ of $\mathrm{SL}_2(3)$ the pointwise
stabilisers are the graphs of two inverse nontrivial characters
of this subgroup with values in $C_3$. They are not conjugate
since the normaliser of that subgroup in $\mathrm{SL}_2(3)$
centralises it. Restriction to $H_1,H_2$ thus gives a bijection
between the linear characters of $E$ and the $3\times3$ array
of pairs of weights. For a simple module of dimension $2$ the two
omitted weights give the same parametrisation. On each subgroup
every weight occurs once in a simple module of dimension $3$.

\begin{lem}\label{lem:spsevenauto}
Let $F$ be a $k$-linear Morita self-equivalence of $A$ which fixes
the isomorphism class of every simple module. Then $F$ fixes the
isomorphism class of every tilting complex of projectives.
\end{lem}
\begin{proof}
On a basic algebra the equivalence is given by an automorphism.
After inner conjugation it fixes each of the chosen primitive
idempotents. To obtain the basic algebra with its grading,
form the skew group algebra of $k[x,y]/(x^7,y^7)$ with the
linear $E$-action and take one primitive idempotent in each
simple component of $kE$. Indeed, for the augmentation ideal
$I$ of $kP$ choose an $E$-equivariant section of $I\to I/I^2$.
The lifts of a basis generate $kP$ and have seventh power zero,
so comparison of dimensions gives this presentation. The claim is
that an automorphism fixing the idempotents belongs to the
identity component of the automorphism group.

Number the weights of the scalar factor by $a\in\Z/3$ such that
tensoring with $I/I^2$ increases $a$ by $1$.
For each $a$ the simple $\mathrm{SL}_2(3)$-modules are the
vertices of a tree. At the centre is the module of dimension $3$.
Each of its three neighbours has dimension $2$ and is joined to
one leaf of dimension $1$. The arrows from weight $a$ to weight
$a+1$ correspond to the oriented edges of this tree, with one
arrow for each orientation of each edge. There are no other
arrows. This follows by tensoring with the natural
module, using its tensor square $1\oplus\operatorname{Sym}^2$,
and reciprocity. In degree $2$ at each vertex there is one
relation on the paths going out and back to the same tree
label. Every coefficient is nonzero. Indeed the relation
comes from the alternating tensor in the two natural factors,
and its projection to an intermediate label is adjoint under
the nondegenerate alternating pairing to the nonzero map
on that edge. There are no further relations in degree $2$,
by the polynomial presentation.

Modulo the radical square each arrow is scaled. Use diagonal
units to set the scalars of arrows pointing away from the
central vertex equal to $1$, working successively by distance.
The relation at the centre makes the three inward scalars
from weight $a$ to $a+1$ equal, say $b_a$. The relations at
neighbours force the scalar on every arrow from a leaf of weight
$a+1$ to its neighbour of weight $a+2$ to be $b_a$. A diagonal change, with
value $c_{a-j}$ at distance $j$ from the centre and weight $a$, preserves the
outward scalars and multiplies $b_a$ by $c_{a+1}/c_{a-1}$
or its inverse. Thus only $\prod b_a$ remains. Multiplying
the generators in degree $1$ by $t$, then normalising the outward
arrows, gives $b_a=t^2$ for every $a$, hence product $t^6$.
This realises any such value. Finally the kernel of the action on the arrows modulo the radical square is connected. Conjugating
by the automorphisms multiplying the generators by $t$ contracts each automorphism in this kernel to
the identity, since all its corrections have greater degree.

A connected group of automorphisms fixing the idempotents fixes
each tilting complex up to isomorphism. Indeed, on fixed terms
the vanishing of the first self-extension makes the orbit of the
differential open by the tangent space argument in the proof of
Theorem~\ref{th:ends}. Thus the isomorphism class is locally
constant on the group.
\end{proof}

\subsection{Stable self-equivalences and three linear characters}
\label{sec:sp7three}

Let $D_1,D_2$ represent the two orbits of lines in $P$ and let
$H_i=\Cent_E(D_i)$. Use a common transversal for the kernels
of the two restriction maps on linear characters of $E$.
Thus a transversal consists of three linear characters whose
restrictions to $H_i$ are distinct for each $i=1,2$.

\begin{thm}\label{th:sp7three}
Let $F$ be a $k$-linear triangle autoequivalence of the
stable category of $A$. Suppose that for some transversal
each of its three images restricts to each $D_i$ as a free module
plus one Jordan block of length $1$ or $6$. Then there is an integer
$a$ such that for every simple module $W$ the object $F(W)$ is
isomorphic in the stable category to $W'[a]$ for a simple module
$W'$, and $W\mapsto W'$ permutes the simple modules up to
isomorphism. If the images of the three characters are isomorphic
in the stable category to linear characters, then $a=0$.
The images of all simples lift to a simple-minded
collection invariant as a set under group and coefficient
automorphisms. If $F$ is of Morita type, then $F$ is a shift of
a Morita equivalence on the stable category.
\end{thm}

The restriction hypothesis holds for arbitrary shifts of three
linear characters.

\emph{Cohomology and localisation.}
Let $x,y$ be the images under the Bockstein homomorphism of
a basis of $\Hom(P,\FF_7)$, in degree $2$, and let $S=k[x,y]$. Thus
\[
       \HH^*(P,k)=S\otimes \bigwedge(P_k^*),
                 \qquad P_k=k\otimes_{\FF_7}P .
\]
This follows from the two cyclic resolutions. For modules
$U,V$ write $H(U,V)=\operatorname{Ext}_{kP}^*(U,V)$ in
nonnegative degrees. The central action of $S$ is given by
tensoring the representing extensions with a module.
These groups are finite over $S$ by composition series.
For $J$-modules restriction induces an isomorphism from
$\operatorname{Ext}_{kJ}^*(U,V)$ to $H(U,V)^E$, since a $kJ$-projective
resolution restricts to a projective resolution and taking
invariants is exact. Restriction respects products.

Use graded localisation on the punctured plane
$\mathcal{U}=\operatorname{Spec}S\setminus\{(x,y)\}$.
Ordinary and Tate cohomology give the same sheaves there,
as they agree in positive degrees. The natural map from
$\underline{\Hom}_{kP}(U,V)$ to the homogeneous sections of
degree $0$ of $H(U,V)$ on $\mathcal{U}$ is surjective.
Here and below use the sheaf associated to the graded
module on this open subset of the affine plane, without
taking degree $0$ on individual opens.

Indeed let $X=x^n,Y=y^n$ for $n>0$. In the stable category
the cone of $x:k\to k[2]$ is obtained by triangles and shifts
from the permutation module on the cosets of the kernel of the
corresponding linear form. Indeed the two middle terms of the
inflated $2$-extension of the cyclic quotient are copies of this
module. The analogous kernels for $x,y$ intersect trivially, so
the tensor product of the two permutation modules is free. By
the octahedral axiom the tensor product of the cones of $X,Y$
is therefore zero in the stable category.
Thus $Y$ acts invertibly on the cone of $X$ on $V$.
Apply $\underline{\Hom}_{kP}(U,-)$ in all degrees to the
triangle for $X$ on $V$. Multiplication by $Y$ on the
resulting Tate groups is injective on the cokernel of $X$
and surjective on the kernel of $X$, since these occur
respectively as a submodule and a quotient of the groups
for the cone, with shifts. A homogeneous section is given
by $a/X,b/Y$ with $Ya=Xb$ in Tate cohomology after increasing
$n$. Thus $a=Xr$ and $b-Yr=Ys$ with $Xs=0$, so $r+s$ is a
lift in degree $0$. This map to sections respects composition
and is injective on
$\underline{\End}_{kP}(k)=k$ since the identity survives.

\emph{Recognising the three images.}
Argue with the scalar endomorphisms as in the proof of
\cite[Proposition~2.2]{CaR}, proving projectivity separately.
For a character $\lambda$ in the transversal let $V$ represent
$F(\lambda)$ without projective summands. Its dimension is a
unit at $7$ by the restriction hypothesis. The trace gives
$\End_k(V)=k\oplus Y$ under conjugation. For $n>0$,
\[
                  \HH^n(P,Y)^E=0 .
\]
Indeed self-extensions are preserved by $F$ and the scalar
summand already gives all the dimensions. Each $V|_{D_i}$
is endotrivial since the extra block is $k$ or its syzygy.
Thus $Y$ is free on every rational line in $P$.

At any closed point of $\mathcal{U}$ with trivial stabiliser
in $E$, invariants of the part in positive degrees of $\HH^*(P,Y)$
span its fibre. Lift a fibre vector with zero values at the
other points of the orbit by the Chinese remainder theorem
and sum its translates. Thus this fibre vanishes. Any point
with nontrivial stabiliser lies on a rational line, since the
eigenspace for $1$ of a nonidentity element fixing the point is rational. The
Bockstein of a linear form with that kernel acts invertibly on
Tate cohomology of $Y$. Indeed tensoring $Y$ with the permutation
module on the cosets of the kernel gives the induction of its free
restriction to the kernel. Thus tensoring the cone of the
Bockstein with $Y$ gives zero in the stable category.
Hence multiplication by this Bockstein has finite-dimensional
cokernel on ordinary cohomology. At a nonzero point of that
line Nakayama's lemma gives zero localisation, using the
basis over $\FF_7$ chosen for the Bocksteins. Thus $\HH^*(P,Y)$
vanishes in high degrees. A minimal injective resolution over
the local self-injective algebra $kP$ shows $Y$ projective.

Thus $V|_P$ is endotrivial. Since its stable endomorphism ring
is $k$, it has just one indecomposable nonprojective summand.
By Dade's theorem~\cite[Theorem~10.1]{Dade78}, this summand
is a syzygy of $k$. Undo the syzygy over $J$ and remove projective summands.
The resulting indecomposable is a summand of induction of its
restriction, since $|E|$ is invertible. Induction of the free
summands gives projectives, so the module is a summand of $k[J/P]$.
Its restriction forces dimension $1$. Thus
\[
                      F(\lambda)=\pi(\lambda)[a_\lambda],
                  \qquad \dim\pi(\lambda)=1
\]
in the stable category. The labels on the right are distinct.
Otherwise applying the inverse equivalence makes a shift of
one linear character another. No nonzero shift has this
property, since the Betti numbers of $k$ over $kP$ are
unbounded.

\emph{The polynomial weights.}
Write the linear characters additively. In the following
presentation all degrees are cohomological.
\[
   S^Q=k[u,v,w]/(w^2-u^3-v^3),\qquad
          |u|=|v|=8,\quad |w|=12 .
\]
The weights of $u,v$ form a basis of the character group of
$E/Q$, and $w$ has weight $0$. To verify this, choose variables
$r,s$ on which quaternion generators act by
$(r,s)\mapsto(\iota r,-\iota s),(s,-r)$, with $\iota^2=-1$.
The invariants are generated by
\[
                 r^2s^2,\qquad r^4+s^4,\qquad rs(r^4-s^4).
\]
Indeed first take the monomials with exponent difference
divisible by $4$, then pair interchanged monomials, using
symmetric and alternating polynomials in $r^4,s^4$.
The square of the last generator is
$r^2s^2((r^4+s^4)^2-4(r^2s^2)^2)$, a cubic with three distinct
linear factors in the first two generators. They are algebraically
independent since $r,s$ are integral over the algebra they generate.
The cubic is not a square.
A generator of the quotient of order $3$ of $\mathrm{SL}_2(3)$
has trace $-1$ on the two quartics and $1$ on the sextic.
Average over its coset of $Q$, whose elements in the natural
dual plane have eigenvalues $\zeta,\zeta^{-1}$ up to a common
sign for a primitive cube root $\zeta$. This gives the stated
traces in symmetric powers of degrees $4$ and $6$. Thus its quartic
eigencharacters are inverse and nontrivial. The scalar group
acts by a common nontrivial character on the quartics and
trivially on the sextic. In quartic eigenvectors the cubic
therefore has only the two pure cubes, both present. Rescaling
the generators gives the presentation.

Each of the two basis characters is trivial on one of the
two $H_i$ and nontrivial on the other, with opposite choices.
Indeed in the original two factors of $E$ both components
of each character are nontrivial, with the scalar component
the same and the other components opposite. The $H_i$ are
the graphs of the two inverse nontrivial scalar characters
on a subgroup of order $3$ in $\mathrm{SL}_2(3)$, up to
conjugation. This follows by considering its two eigenlines.
In the new coordinates a transversal therefore has three
distinct entries in each coordinate. It is a coset of the
subgroup generated by $(1,1)$ or $(2,1)$ since every
permutation of $\FF_3$ is affine.

Let $b=u^3$, $b'=v^3=w^2-b$ and $C=S^E=k[w,b]$.
For linear characters $\lambda,\mu$ take
$\delta=\lambda-\mu=(i,j)$ with $0\le i,j\le2$. Then
\begin{equation}\label{eq:s7tweight}
 \bigoplus_{n\ge0}\operatorname{Ext}^{4n}_A(\lambda,\mu)
      =C u^i v^j,\qquad h(\delta)=8(i+j).
\end{equation}
The equality uses restriction and a basis on each linear
character. The central involution of $Q$ rules out the
term from the exterior square in degree $4n$, and a polynomial
invariant under $Q$ has even polynomial degree. The formula
now follows by the weights in the presentation. Products
are ordinary polynomial products.

\emph{The shifts and the image transversal.}
For every ordered pair of linear characters the extensions are
zero in degrees $4n+1$, since the central involution acts
negatively on the odd exterior part there. Each other residue
class modulo $4$ occurs infinitely often. For degrees $4n$
use \eqref{eq:s7tweight}. For $4n+2$ multiply the polynomial
weight adjusted by the inverse determinant character of the
dual plane by its exterior square. For $4n+3$ use the equivariant
surjection
\[
 \operatorname{Sym}^{2n+1}(P_k^*)\otimes P_k^*
                \longrightarrow \operatorname{Sym}^{2n+2}(P_k^*)
\]
and exactness of projection onto each weight space. For
$\lambda,\mu$ in the chosen transversal, $F$ preserves extensions
in sufficiently high degrees up to the difference of shifts.
Thus $a_\lambda-a_\mu\in4\Z$. The series
for degrees divisible by $4$ is
\[
             \frac{z^{h(\lambda-\mu)}}{(1-z^{12})(1-z^{24})}.
\]
It equals the corresponding series on the target multiplied
by $z^{a_\lambda-a_\mu}$ up to a Laurent polynomial.
Comparing the coefficients of $(z-1)^{-1}$ at the double pole $z=1$ gives
\[
 h(\lambda-\mu)=h(\pi(\lambda)-\pi(\mu))+a_\lambda-a_\mu .
\]
Adding the reverse equality counts $24$ times the number
of coordinates in which the pair differs, so the images
again form a transversal. Around a directed cycle through
all three labels the three differences are equal. Thus
the three $h$-values are equal, and likewise on the image
cycle. Adding the three equalities shows that these common
values are the same. In particular all shifts agree, and
the kind of transversal is preserved. The common value
around a cycle is $16$ or $32$ for the first kind and $24$
for the second.

Remove the common shift. Tensor at each end by a linear
character to send a chosen source label and its image to
zero. At both ends the transversal is now the character
group of $E/K$ for the same subgroup $K$. In the first case
$K=\mathrm{SL}_2(3)$, in the second $K=C_3\times Q$. In
either case $K$ acts freely on $\mathcal{U}$ since it meets
all conjugates of the $H_i$ trivially.

\emph{The ring determined by the three simples.}
Let $T$ be their direct sum and
$\mathcal{B}=\bigoplus_{n\ge0}\operatorname{Ext}_A^{4n}(T,T)$.
Let $R=S^K$. A polynomial of weight $\delta$ in $R$ defines a
matrix in $\mathcal{B}$ with this polynomial in each position
$(\lambda,\mu)$ such that $\lambda-\mu=\delta$ and zeros elsewhere.
This embeds $R$ as a graded algebra. The two cases give the following expressions
by \eqref{eq:s7tweight}.
\[
\begin{array}{ll}
 R=C\oplus Ct\oplus Ct^2,&t=uv,\quad t^3=bb',\\
 R=C\oplus Cc\oplus Cd,&c=u^2v,\quad d=uv^2,\quad
        c^2=bd,\quad d^2=b'c,\quad cd=bb'.
\end{array}
\]
The equivalence induces a graded automorphism of $\mathcal{B}$
permuting the three idempotents, after isomorphisms on
the three images. In degree $0$ the maps are taken in the stable category.
These isomorphisms can be rescaled so that the automorphism
preserves the copy of $R$.

Indeed the three diagonal copies of $C$ undergo the same
graded automorphism, by their commutation with the nonzero
off-diagonal entries and cancellation in $S$. For the first
kind the arrows $t$ must be taken around the same directed
cycle up to cyclic permutation, by their degrees. For the
second kind the three arrows $c$ go around a cycle of
$c$-arrows or of $d$-arrows. In each case their images are
scalar multiples of the target generators since they have
the least degrees in their respective entries. Rescale at
the vertices to make the three scalars equal, using a cube
root of their product. This determines the images of $t^2$ in the
first case. In the second, the three scalars on the arrows in the reverse direction are
then equal by the three products $cd=bb'$. This proves the
claim. Multiplying the matrix of a polynomial of a given weight
on the two sides by the appropriate idempotents gives any one
entry of that weight alone. Hence the sum of the polynomial
entries of any matrix is transformed by the induced graded
automorphism $\theta$ of $R$.

\emph{The degrees of the generators after extension of scalars.}
For an irreducible $kK$-module $L$ in degree $0$ let
\[
               N_L=(S\otimes L)^K,\qquad
               N_L^\theta=R\otimes_{R,\theta}N_L ,
\]
where the right action on the first copy of $R$ is through
$\theta$. Then the double dual over $S$
\[
                    B_L=(S\otimes_R N_L^\theta)^{**}
\]
is free with a homogeneous basis in degree $0$.
Moreover the contraction between $N_L$ and $N_{L^\vee}$
becomes a perfect pairing of the two free modules after
this operation.

Write $\mathcal{V}=\operatorname{Spec}R\setminus\{R_{>0}\}$.
Its inverse image is $\mathcal{U}$ since $S$ is finite over $R$
and $S/R_{>0}S$ has finite dimension. The graded automorphism
$\theta$ preserves $R_{>0}$.
The multiplication map
\[
              S\otimes_R N_L\longrightarrow S\otimes L
\]
is an isomorphism on $\mathcal{U}$. In fact at any closed
point choose invariant columns giving a basis by interpolation
on the free orbit. Inverting the product of the
translates of their determinant gives a basis over an
invariant open, and every invariant vector has invariant
coordinates in this basis. Thus $N_L$ is locally free on
$\mathcal{V}$, and its sections there recover $N_L$ since
sections of $S$ on $\mathcal{U}$ are $S$ by
$S_x\cap S_y=S$ and invariants commute with localisation
at invariant elements. Contraction is perfect on $\mathcal{V}$ by the
same basis calculation. Local freeness, recovery by sections
and perfection of the pairing are preserved on twisting by $\theta$,
which acts on $\mathcal{V}$ by an automorphism.
Pullback embeds the endomorphisms of
$N_L$ of degree $0$ into $\End_K(L)$, since a matrix of degree
$0$ on the punctured plane in the basis of $S\otimes L$
is constant. Hence $N_L^\theta$ is indecomposable as a
graded module.

The double dual agrees with the pullback on $\mathcal{U}$
and is graded free. Indeed dualising a free presentation
of the dual gives a second syzygy over the polynomial ring
in two variables, hence a graded projective by Hilbert's
syzygy theorem. By semisimplicity choose a graded $K$-equivariant
section of $B_L\to B_L/(x,y)B_L$. The images of a homogeneous basis
give a basis by graded Nakayama and projectivity. Thus $B_L$ decomposes
as a sum of $S\otimes L'$ placed in various degrees, for
irreducible representations $L'$ of $K$. Its invariants
recover $N_L^\theta$ by taking sections on the punctured
spectra. Indeed taking invariants in the pullback of a
module on $\mathcal{V}$ recovers it locally by a choice of basis.
Each summand $S\otimes L'$ has nonzero invariants
by the orbit calculation. Indecomposability therefore gives
one summand $S\otimes L'$ with generators all in one degree
$m$.

The graded Hilbert series of $N_L$ at $z=1$ differs from
\[
                     \frac{\dim L}{|K|(1-z^2)^2}
\]
by a function regular there. Indeed, by Molien's formula
with lifted eigenvalues, only the identity contributes a pole,
since only the identity has an
eigenvalue $1$. One may lift the representations to a
splitting valuation ring by lifting idempotents in free
group modules, and averaging commutes with reduction since
$|K|$ is a unit. Twisting by $\theta$ does not change the
series. Comparing with $z^m$ times the series for $N_{L'}$
gives first equal dimensions, then $m=0$ by the coefficient of
$(z-1)^{-1}$. The perfect pairing over $\mathcal{U}$ now has a
constant invertible matrix in bases of degree $0$.

\begin{proof}[Proof of Theorem~\ref{th:sp7three}]
Let $F$ now denote the equivalence after the shift and the two
tensor products with linear characters. Let $W$ be a simple module which is not a summand
of $T$, and let $V$ represent $F(W)$ without projective summands.
The simple module $W$ is inflated from $E$ since $P$
is normal. Take $a=0$ if the central involution in $Q$
acts trivially on $W$ and $a=2$ if it acts negatively.
Restricting and adding the three character components
gives
\[
\begin{aligned}
          \operatorname{Ext}_A^{4*+a}(T,W)&=(S\otimes W)^K,\\
          \operatorname{Ext}_A^{4*+a}(W,T)&=(S\otimes W^\vee)^K .
\end{aligned}
\]
Indeed the sum collects all weights of $E/K$, and the indicated
degrees select exactly the polynomial part. In the exterior
square summand the polynomial degree would decrease by $1$,
whereas the central involution acts trivially on the exterior
square. Composition through $W$ followed by summing the
entries of $\mathcal{B}$ gives the contraction into $R$.
Precomposition and postcomposition by the copy of $R$
are ordinary multiplication, by its matrix description.

Use $F$ on these families, restrict to $P$ and again sum
the character components. This gives graded maps into
$H(k,V)$ and $H(V,k)$ semilinear over $\theta$.
The composition of the two images is $\theta$ of their contraction. This
follows from the matrix calculation above. One can use
only positive degrees before localising, since the omitted
parts in degree $0$ have finite length.

Choose any irreducible summand $L$ of $W|_K$ and its dual
summand in $W^\vee|_K$. The two maps on these summands
induce $S$-linear maps on $\mathcal{U}$ from the restrictions
of $B_L,B_{L^\vee}$ to the sheaves for $H(k,V),H(V,k)$,
respectively. Indeed twisting by $\theta$ makes the maps
$R$-linear. Then extend by multiplication by $S$.
Composition is exactly the extended contraction since $S$
acts centrally. By the perfect pairing in bases of degree $0$
there are homogeneous sections of degree $0$ in the two target
sheaves whose composite is $1$. Lift both
by the localisation argument. Their composition is the
identity in $\underline{\End}_{kP}(k)$, hence also in
$\End_{kP}(k)$. Thus $k$ splits off $V|_P$.

Finally $V$ is indecomposable since it has no projective summand
and $F$ preserves the stable endomorphism ring. It is a summand of induction of a single
indecomposable summand of $V|_P$, since $|J:P|$ is prime to $7$.
Restriction of that induction is a sum of conjugates
since $P$ is normal. The split copy of $k$ forces all these
conjugates to be trivial. Thus $V$ is a simple module inflated
from $E$. This proves that the adjusted equivalence permutes
the isomorphism classes of the simple modules. Undoing the two
tensor products with linear characters leaves this conclusion unchanged.

For a stable equivalence of Morita type the common shift
can also be removed by a stable equivalence of Morita type,
using a bimodule syzygy of the regular bimodule or its
dual. The quiver above is connected, so $A$ is indecomposable.
It is symmetric, nonsemisimple and split. By Linckelmann's
theorem~\cite[Theorem~2.1(i)--(iii)]{hfLinck}, discarding the summands
which are projective as bimodules leaves an indecomposable
bimodule whose images of simples are indecomposable and
nonprojective. Since each image is isomorphic in the stable
category to a simple module, it is simple by Krull--Schmidt.
Part~(iii) of the theorem now gives a Morita equivalence.
As each automorphism permutes the simples, it preserves the
collection of their translates by a common shift.
\end{proof}

\subsection{Changing the equivalences at the lines}
\label{sec:sp7local}

To arrange the restriction hypothesis in Theorem~\ref{th:sp7three}
vary the local equivalences. For a line $D$ in $P$ let
\[
 H=\Cent_E(D),\qquad \Cent_J(D)=D\times(D'\rtimes H),\qquad
 B=k[D'\rtimes H],\qquad L=k\Cent_J(D)=kD\otimes B .
\]
Here $H$ has order $3$ and $D'$ is its other eigenline.
The three simples of $B$ are labelled by the characters of $H$.

\begin{thm}\label{th:sp7local}
Let $F$ be a stable self-equivalence of Morita type of $A$.
Then there exist splendid Rickard self-equivalences $U_D$ of $B$,
one for each line $D$, with the following properties.
\begin{enumerate}
\item The normalised complexes $kD\otimes U_D$ at the lines and
the identity at $P$ satisfy \eqref{eq:transloc} and
\eqref{eq:equivloc} for conjugation, the Frobenius automorphism
of $k$ and every automorphism of $J$ preserving the set of
isomorphism classes of the objects $F(\lambda)$ in the stable
category as $\lambda$ runs over the nine linear characters.
\item Let $G$ be the stable equivalence obtained from these
complexes by Theorem~\ref{th:glue} and Proposition~\ref{prop:diff},
in the direction of the local equivalences. Then for each linear
character $\lambda$ of $J$ and each line $D$ the nonprojective
part of $GF(\lambda)|_D$ is one Jordan block of length $1$ or $6$.
\end{enumerate}
\end{thm}

The equivalence $F$ need not be invariant under the Frobenius automorphism.

\emph{Extensions on the punctured plane.}
For the nine linear characters $\lambda_i$ of $J$ choose modules
$V_i$ representing $F(\lambda_i)$. If $C$ is the Cartan matrix
of $A$, the pairing $C^{-1}$ modulo integers
is preserved by $F$ by~\eqref{eq:stablecartan}.
On characters of $E$ the Cartan operator is
multiplication by the permutation character on $P$, by induction
of projective covers. Thus the inverse pairing has formula
\[
    \frac1{72}\sum_{g\in E}\frac{f(g)f'(g^{-1})}{|\Cent_P(g)|}.
\]
Multiply by $49$ and reduce modulo $7$, using the ordinary
characters of $E$. Only the term at the identity
survives. Hence $\dim V_i\dim V_j\equiv 1\bmod7$ for all $i,j$.
After a common shift, $\dim V_i\equiv1\bmod7$.
This shift does not change the stabiliser of the set of images.
The shift may be undone at the end, since $[1]$ interchanges the
lengths $1$ and $6$ on restriction to a line.
With this choice the trace splits the scalars
in every $\End_k(V_i)$.

\begin{lem}\label{lem:sp7localtf}
For any $i,j$ the $H$-invariants of $H(V_i,V_j)$ are torsion-free
over $S^H$ locally at the image of any nonzero point of
$D_k=k\otimes_{\FF_7}D$.
\end{lem}
\begin{proof}
In degrees divisible by $4$, using stable homomorphisms in degree $0$,
the extension algebra of $\bigoplus_i V_i$ over $J$ is isomorphic
to that for the nine linear characters. The algebra for these characters is
the matrix of polynomial spaces $(S\otimes\lambda_i\dual
\otimes\lambda_j)^E$, with ordinary multiplication. Indeed the
possible term from the exterior square has odd polynomial
degree, so the scalar $-1$ rules it out. The centre of this matrix algebra
is the diagonal copy of $S^E$. Indeed commute first with
the nine idempotents and then with a nonzero polynomial in each
matrix position. Such polynomials exist by interpolation on a free
orbit. The natural central action of $S^E$ on $\bigoplus_i V_i$
lands in this centre, since $-1\in E$ forces degrees divisible by
$4$. It is injective by the split scalar summand, thus onto by
graded dimensions. Consequently the positive extension spaces
between the $V_i$ over $J$ are torsion-free over $S^E$. This holds
for the original linear characters in all positive degrees by the
polynomial and exterior description, and a graded automorphism of
the central ring does not affect torsion-freeness.

Let $v$ be a nonzero point of $D_k$. If there were torsion at its
image in the quotient by $H$, clear denominators in a nonzero
torsion element and in its annihilating equation over $S^H$.
This gives an $H$-fixed element of the $S$-torsion submodule of
$H(V_i,V_j)$ still nonzero locally at $v$, since $v$ is fixed by
$H$ and is the only point above its image in the finite quotient. It suffices to use
positive degrees by multiplying by a homogeneous invariant of positive degree
nonzero there. Detect this element modulo a sufficiently high power
of the maximal ideal of $v$, by Krull intersection. Multiply by
a polynomial equal to $1$ to this order at $v$ and zero to this
order at the other points of the $E$-orbit, and sum the translates.
Modulo the chosen power at $v$ this gives $|H|$ times the
initial element, hence a nonzero result. The product of the
translates of a nonzero annihilator is a nonzero element of $S^E$
that annihilates the sum, a contradiction.
\end{proof}

For a $kP$-module $W$ its support below is the set of lines
in the support of $H(k,W)$ away from zero. Empty support implies
projectivity by the minimal injective resolution. A
map is called an isomorphism at a line if its cone has support avoiding
that line. This implies isomorphisms on both sides of localised
extension spaces. Indeed $H(U,-)$ vanishes there on the cone for
every $U$, by composition series. In particular the identity of
the cone vanishes locally, so $H(-,U)$ also vanishes on it. One can use
morphisms of all degrees in the stable category here, since
inverting a homogeneous element of positive degree gives the
same localisation as that of the positive extension groups.
Taking invariants gives the same assertions for $P\rtimes H$ at $D$.

Distinguish restriction to a cyclic subgroup from restriction
to the algebra generated by a generic linear combination.
Write $kP=k[a,b]/(a^7,b^7)$ with $a,b$ lifting an $\FF_7$-basis
of $I/I^2$, where $I$ is the augmentation ideal of $\FF_7 P$.
Choose as lifts the generators of two cyclic factors minus $1$,
or use an $E$-equivariant section of $I\to I/I^2$. In either case
the tensor product of the periodic resolutions for the two
truncated polynomial algebras computes $H(k,W)$ by the complex
\[
 S\otimes\bigwedge(e_1,e_2)\otimes W,\qquad
 d=a e_1\wedge+b e_2\wedge+x a^6\iota_1+y b^6\iota_2 .
\]
Here $\iota_j$ denotes contraction, with the usual exterior signs.
The two periodicity operators are the Bocksteins $x,y$ in this
basis. In fact for cyclic generators these are the inflated
$2$-extensions. For a change of generators the operators in degree $2$
dual to the relations $a^7,b^7$ transform by
the dual of the entrywise seventh power of the linear change.
To see this, in the minimal relation space of the free associative
presentation the three relations are $a^7,b^7,ab-ba$. Modulo the
commutator the first two transform by seventh powers, since
higher terms give relations multiplied by the augmentation ideal.
Their coefficients at the commutator in the minimal space of
relations are zero by degree.
By abelianisation the commutator of the new generators has
zero coefficients at both power relations. Thus the duals
of the power relations transform as asserted.

Separate the even and odd terms over $S$. At $(1,0)$ the
fibre is the cone, up to shift, of $b$ on the $2$-periodic
complex with maps $a,a^6$. It is acyclic exactly when $W$ is
free over $k[a]/(a^7)$, since $b$ is nilpotent. Acyclicity on
the fibre is equivalent to zero localised cohomology. In one
direction cancel unit entries over the local ring. In the other
an exact $2$-periodic complex of finite free modules there splits,
since the ring has finite global dimension. In particular for
any rational line one may use the cyclic factors of $P$ starting
with that line. Avoiding this point of support is precisely
projectivity on that subgroup.

\begin{lem}\label{lem:sp7localslice}
For each $i$ there is an $L$-module $W_i$ and a morphism
$W_i\to V_i|_L$ in the stable category which is an isomorphism
at $D$. Moreover, $W_i|_B$ is isomorphic in the stable category
of $B$ to a simple module, and $\underline{\End}_L(W_i)=k$.
\end{lem}
\begin{proof}
First find over $L$ a map
\[
             \Omega^{2m}\chi\longrightarrow V_i|_L
\]
whose cone has finite support, for some integer $m\ge0$
and linear character $\chi$ of $H$. For this calculation only,
take $E$-equivariant generators $a,b$ and make them primitive.
This gives another Hopf algebra structure on $kP$ preserved by
$E$. For this action the complement of the scalars in
$\End_k(V_i)$ has generically zero cohomology. Indeed by tensor
adjunction, with $Y$ denoting this complement,
$H(V_i,V_i)\iso\HH^*(P,k)\oplus\HH^*(P,Y)$ as
graded $E$-modules. The scalar contribution accounts for all
invariants in positive degrees. Interpolation on each free
orbit therefore gives zero for the fibre of the cohomology of
the complement on that orbit.

Extend to an algebraically closed field containing independent
transcendentals $u,v$ and use $a'=u^{1/7}a+v^{1/7}b$, $b'=b$.
Specialisation at $(1,0)$ in the new coordinates is specialisation
at $(u,v)$ in the old coordinates. For modules defined over $k$
the fibre cohomology there is obtained by scalar extension from
the original cohomology over $S$. Indeed multiplication by the
periodicity operators is precomposition on the cyclic tensor
resolution, so the change of coordinates just checked intertwines
the two actions on cohomology. At the chosen point the cohomology
over the extended polynomial ring is locally free, by generic
freeness over the original $S$ and independence of $u,v$.
The $2$-periodic complex therefore computes its fibre by ordinary
specialisation. Lift a local cohomology basis to cycles and take
the cone of this map from a free complex with zero differential.
The cone splits by finite global dimension.
The calculation shows that the complement is free on
$a'$. Since $a'$ is primitive, the stable endomorphism ring of
$V_i$ over the cyclic algebra on $a'$ has dimension $1$. A block of length
$l<7$ contributes $\min(l,7-l)$ to this dimension. Thus exactly
one such block occurs, of length $1$ or $6$, and the congruence
on $\dim V_i$ forces length $1$.
A generator $z$ of $\ker a'/(a')^6 V_i$ lifts
to an even cycle of the specialised complex for $V_i$. Indeed
$b'z$ is zero in this quotient of dimension $1$ by nilpotence.
Using the same letter $z$ for a representative, choose $w$ with $(a')^6w=-b'z$, so the cycle is
$z+e'_1 e'_2 w$. Restriction to the first cyclic factor gives
the component $z$, by the inclusion of its resolution in the
tensor resolution. Base change now shows that some homogeneous
even class over $k$ restricts to a nonzero class in the stable
category there, since the specialised classes span the fibre cohomology. One of its
$H$-eigencomponents does also. This gives the required map by
averaging, choosing $\chi$ to absorb the weight. Its restriction
is a stable isomorphism on $a'$, and the cone has zero generic
cohomology by the same fibre calculation. Homogeneity gives
finite support.

Only the calculation of the stable endomorphisms over the generic
cyclic algebra used the primitive coproduct. Restriction of
the resulting morphism of syzygies is restriction of modules
over a free algebra extension. Its cone and its support can
therefore be taken using the original algebra, with the power
operators acting by precomposition on extensions out of $k$.
From now on all tensor actions are the group ones.

Decompose the cone of $\Omega^{2m}\chi\to V_i|_L$ as a direct sum
of an object supported at $D$ and one whose support omits $D$.
Indeed choose a linear form $l$ of degree $2$ nonzero at every
point of the finite projective support. The map $l$ on this
module is a stable isomorphism, since the cone has empty support.
For an independent form $l'$ split the generalised eigenspaces
of $l^{-1}l'$ in the stable category over $P$. Each is supported
at the corresponding point, by localisation. These summands are
canonical for their supports. Indeed between two distinct ones
every stable homomorphism vanishes by commuting with $l^{-1}l'$. Hence the
projector for $D$ is $H$-invariant, so splits over $L$ by
averaging and idempotent completeness. Compose the map from
$V_i|_L$ to the cone with projection onto the remainder and
complete the composite to a triangle with first term $W_i$.
By the octahedral axiom the map from $\Omega^{2m}\chi$ to
$W_i$ has cone supported at most at $D$. Thus $W_i|_B$ is
isomorphic in the stable category of $B$ to $\Omega_B^{2m}\chi$.
This is a simple module, since $B$ is a symmetric Nakayama
algebra with three vertices and indecomposable projectives of
length $7$.

Since $W_i|_B$ is isomorphic in the stable category to a simple
$B$-module, $\dim W_i\equiv1\bmod7$.
Thus the scalars split off $\End_k(W_i)$. Their complement
$Y$ has support contained in $D$. Indeed away from $D$ the
localised self-extensions over $P$ are those of a syzygy of $k$,
free of the same rank as the summand from the scalars.
By Lemma~\ref{lem:sp7localtf} and the map
$W_i\to V_i|_L$, the $H$-invariants of $H(k,Y)$ vanish locally
also at every nonzero point of $D$, since they are torsion.
Thus they vanish in large degrees. The Bockstein of the first
factor $D$ is $H$-fixed and acts invertibly on $Y$ in the
stable category since its cone has empty support. This gives
vanishing in every Tate degree, proving the assertion.
\end{proof}

\emph{From one line to three objects.}
Discard projective summands of the $W_i$ over $L$. For each
$i$ apply Section~\ref{sec:cyclicstep} to the direct factor
$D$ to obtain a bounded object $Y_i$ over $B$ with
\[
 q_L\operatorname{Inf}Y_i\iso W_i,\qquad
 q_BY_i\iso S_{\alpha_i},\qquad
 \Hom(Y_i,Y_i[n])=0\ (n<0),\qquad \End(Y_i)=k .
\]
Here $q$ denotes passage to the singularity category, inflation
is along $L\to B$, and $S_{\alpha_i}$ is the simple obtained on
restriction to $B$ in Lemma~\ref{lem:sp7localslice}. Indeed
restriction induces an isomorphism on stable endomorphism
rings since both rings are $k$. Thus $t$, a generator of $D$ minus
$1$, has nilpotent image in $\underline{\End}_B(W_i|_B)=k$, so its image there is zero. On the ideal of endomorphisms
factoring through $B$-projectives the
kernel of the commutator $\partial=[t,-]$ consists of the
maps through $L$-projectives, by injectivity of restriction.
These maps form the image of $\partial^6$ by the factorisation
through $L\otimes_B(-)$ in the proof of Theorem~\ref{th:cyclicstep}.
Hence every Jordan block of $\partial$ on this ideal has length $7$.
Apply
Lemmas~\ref{lem:expand}--\ref{lem:anycoordinate}. Only the
term in degree $0$ contributes to $q_BY_i$.

\begin{lem}\label{lem:sp7localcartan}
For each orbit of lines the set of classes $[Y_i]$ in the
Grothendieck group of $B$ is the basis of simple modules.
\end{lem}
\begin{proof}
The Cartan matrix of $B$ is $C_B=1+2\mathbf{J}$, where $\mathbf{J}$
is the $3\times 3$ matrix with all entries equal to $1$. Hence $C_B^{-1}=1-2\mathbf{J}/7$.
By \eqref{eq:pos} and the roof calculation of \eqref{eq:Euler}
applied to $Y_i$ and $S_{\alpha_i}$,
\[
           [Y_i]^{\mathrm{t}}C_B^{-1}[Y_i]=5/7 .
\]
The coordinate sum $c$ is $1$ modulo $7$ since $q_B Y_i\iso S_{\alpha_i}$.
The norm is at least $c^2/21$ by Cauchy--Schwarz, so $c=1$.
It follows that $[Y_i]$ is a standard basis vector.

This vector is congruent modulo $7$ to the multiplicity vector
of $V_i|_H$. Indeed the cone of $W_i\to V_i|_L$ restricts
to a projective module on $D$, so the dimension of each of
its $H$-weight spaces is divisible by $7$
since $H$ centralises $D$. The same applies to the perfect cones in
the inflation formula. Denote by $c_r(i)$ the character labelling
the basis vector for the line representative $D_r$, $r=1,2$.
Write $a_r(i)$ for the character of $\lambda_i$ on $\Cent_E(D_r)$.
The claim is that
\[
       \#\{r:c_r(i)\ne c_r(j)\}
                 =\#\{r:a_r(i)\ne a_r(j)\}.
\]
Use the inverse Cartan pairing above on the
difference of two linear characters and on its image under $F$.
The values agree modulo integers. Multiply by $49$ and reduce
modulo $49$ using the character formula. At the identity
both differences of dimensions are multiples of $7$, so their
squared contributions vanish. The other surviving elements are
the nonidentity elements of the point stabilisers of the eight
lines, each with coefficient $7/72$. Divide by $7$ and work
modulo $7$. At either line the sum over its point stabiliser
of the character difference times its dual is zero for coincident
labels and $6$ otherwise, by ordinary character orthogonality
and the congruence just proved. Each representative contributes
four times. This proves the claimed equality first modulo $7$
and then over the integers. The original nine pairs are distinct.
Thus the new pairs exhaust the same array.
\end{proof}

\begin{lem}\label{lem:sp7localcollection}
After individual even shifts the nine $Y_i$ are repetitions of
three objects forming a simple-minded collection over $B$.
Their images in the singularity category are isomorphic to the
three simple modules in some order.
\end{lem}
\begin{proof}
The map from morphisms in the derived category to morphisms
in the singularity category between $Y_i$ and $Y_j$ is injective
in every degree. Indeed, choose
the variables $x,y$ for the two factors $D,D'$ of $P$.
The cube $\xi=y^3$ is invariant and induces a periodicity
isomorphism in the stable category of $B$, by the cyclic
resolution and averaging. An element of the kernel is therefore
annihilated by a power of $\xi$, since the map is an isomorphism in
sufficiently high degrees. Over $L$ the extension spaces between
the two inflations in all derived degrees together are
\[
      k[x]\otimes\bigwedge(e_1)\otimes
         \Hom^\bullet_{D^b(B)}(Y_i,Y_j)
\]
by the tensor product of projective resolutions. The action of
$\xi$ is on the last factor. Any nonzero $\xi$-torsion in that
factor survives locally at $(x,\xi)=(1,0)$ on taking the tensor
with $k[x]$. But these localised spaces are those between $V_i|_L$
and $V_j|_L$ by Lemma~\ref{lem:sp7localslice} and the inflation
formula. They are torsion-free by Lemma~\ref{lem:sp7localtf}.
This proves injectivity.

Use even shifts to obtain $Z_i$ with $q_B Z_i\iso S_0$,
since $\Omega_B^2$ cycles the three simples. By the cyclic
resolution, $\Hom(q_B Z_i,q_B Z_j[d])$ has dimension $1$ for
$d=6n,6n-1$ and zero otherwise. The even and odd degrees
for which $\Hom_{D^b(B)}(Z_i,Z_j[d])\ne0$ are therefore
\[
           6n\quad(n\ge a_{ij}),\qquad
           6n-1\quad(n\ge b_{ij})
\]
for integers $a_{ij},b_{ij}$, by injectivity and periodicity.
Moreover
\[
                    b_{ij}=1-a_{ji}.
\]
Indeed $\dim\Hom(q_B Z_i,q_B Z_j[n])$ is the sum of
$\dim\Hom(Z_i,Z_j[n])$ and $\dim\Hom(Z_j,Z_i[-n-1])$.
Use the triangle in the proof of \eqref{eq:pos} with the perfect
complex obtained by brutal truncation of a projective resolution
of the target. In the resulting long exact sequence the two
maps to the morphism spaces in the singularity category in successive degrees are injective. The
intervening term from the perfect part in degree $n+1$ is dual
to the space of maps from $Z_j$ to $Z_i$ in degree $-n-1$ by perfect duality
and truncation. This gives the formula.

Now change both arguments from $S_0$ to $Z_i,Z_j$ in the roof
calculation of \eqref{eq:Euler}. For $S_0$ the two thresholds
are $0,1$. The finite change of alternating dimensions is
\[
 -a_{ij}+b_{ij}-1=[Y_i]^{\mathrm{t}} C_B^{-1}[Y_j]-5/7 .
\]
Thus $a_{ij}+a_{ji}$ is $0$ for equal columns and $1$ for
different columns, by Lemma~\ref{lem:sp7localcartan}. Also
$a_{ik}\le a_{ij}+a_{jk}$ by composition, since the nonzero
even classes are stable isomorphisms. Fix an index $o$ and
replace $Z_i$ by $Z_i[6a_{oi}]$. The new thresholds
$a_{ij}+a_{oi}-a_{oj}$ are all nonnegative. For equal columns
this gives isomorphisms in degree $0$, as the two composites
are nonzero and the endomorphism algebras are $k$.

For distinct columns the zero even thresholds give a total order
by the triangle inequality. Number the three objects in that
order by $r=0,1,2$, with a zero threshold from an earlier to a
later object. Translate the object at $r$ by $[-2r]$. Between
distinct entries $r,s$ the first even degree is now
$6\mathbf1_{r>s}+2s-2r$, and the first odd degree is one less.
Both are strictly positive. This gives the required orthogonality,
and the images in the singularity category are isomorphic to
the three simple modules in some order. Generation
follows from Proposition~\ref{prop:genorth} for the identity
stable equivalence of $B$.
\end{proof}

\emph{The equivalences at the lines.}
By Lemma~\ref{lem:recognition} for the identity bimodule there
is a standard self-equivalence of $B$ taking the three simples
to the collection just obtained. Its two-sided tilting complex is isomorphic to $B$ in the singularity category of
bimodules. Let $U_D$ be the inverse equivalence. This has a splendid
Rickard representative with $B$ in degree $0$ plus projective
bimodules and only projective bimodules elsewhere. Indeed use
Lemma~\ref{lem:middle} on the symmetric enveloping algebra.
The cones of the two adjunction maps are acyclic and contractible modulo
projective bimodules, hence contractible on taking minimal representatives
as in Proposition~\ref{prop:realize}. The Brauer construction of
$U_D$ at $\DD D'$ is the regular $kD'$-bimodule in degree $0$. Thus
$kD\otimes U_D$ is a normalised splendid equivalence over $L$
with trivial $\DD D$-action.

These homotopy classes are invariant under the Frobenius
automorphism of $k$ and under the automorphisms of the centraliser
induced by automorphisms of $J$ preserving $D$.
Indeed complements to $P$ can be aligned by conjugation, and the
other eigenline $D'$ is intrinsic. The action on $H$ is trivial,
as its faithful character on $D'$ is preserved. On $B$ the
indecomposable projectives are therefore fixed, and Frobenius
fixes them as well. All summands of every tilting complex are then
fixed since $B$ is symmetric of finite representation type.
Indeed by \cite[Theorem~5.2]{B3TwoAihara} one can obtain a basic
tilting complex by successive mutations, and minimal approximations
are unique up to isomorphism. Hence the transported equivalence and
the original one differ by a Morita equivalence, by evaluation
on the projectives. This Morita equivalence is given by a bimodule
isomorphic to $B$ in the stable category of bimodules, so the
Morita equivalence is isomorphic to the identity by Krull--Schmidt.
By Lemma~\ref{lem:middle} the complexes chosen for the two
equivalences are homotopy equivalent. It is therefore possible to choose one
line in each orbit under the automorphisms in
Theorem~\ref{th:sp7local} and transport the equivalence to
the other lines. Since these group automorphisms permute the
isomorphism classes of the $V_i$ in the stable category, the
transported equivalences also send the inflations of the corresponding
$Y_i$ to inflations of simple modules up to shift after localisation at the line.

\begin{proof}[Proof of Theorem~\ref{th:sp7local}]
The local classes just constructed are compatible with the
identity at $P$. Consider how their glued stable equivalence
acts on restriction to $D$. Use a bounded truncation $T_n$ of
Proposition~\ref{prop:diff} for the complex over $A$ obtained by gluing.
In the singularity category $T_n$ is isomorphic to $M_n[-n]$,
where $M_n=\HH^n(T_n)$. Let $X=kD\otimes U_D$
and form the complex of $(L,A)$-bimodules
\[
                Z=X\dual\otimes_L \Res^{A}_L T_n
\]
with restriction on the left. Its Brauer construction at $\DD D$
is the regular $L$-bimodule up to homotopy. Indeed $D$ is central
in the intermediate group and the two $D$-actions on $X$ agree.
Thus the Brauer construction is $X\dual\otimes_L T_n(\DD D)$
by the formula for the Brauer construction of a tensor product,
and $T_n(\DD D)\hs X$. The normaliser
of $\DD D$ in $\Cent_J(D)\times J$ is $\Cent_J(D)\times \Cent_J(D)$.

The modules to which $T_n$ is applied need not be permutation
modules. Compare $Z$ with $\Res^A_L A$ in degree $0$, which has
the same Brauer construction. In a minimal representative of
$Z$ the indecomposable summands with vertex projecting onto a
subgroup containing $D$ on the left are precisely the summands of
$\Res^A_L A$ with this property, all in degree $0$.
To see this, note that each vertex lies in $P\times P$
and is a graph of a restriction of an element of $E$, up to
conjugation. Such graphs with left projection containing $D$
can be conjugated to contain $\DD D$ using the right factor.
The indecomposable bimodules with these vertices correspond
bijectively to their nonzero constructions at $\DD D$, preserving
indecomposability. In fact on restriction to $P\times P$ an
indecomposable $p$-permutation bimodule is a sum of transitive
permutation modules in a single orbit under the complement,
since the normal Sylow subgroup is abelian. More explicitly,
for a stabiliser $R\le P\times P$ let $C_R$ be its stabiliser
in $H\times E$. Let $C_R$ act on $(P\times P)/R$ by conjugation.
Tensor the permutation module on this set with an irreducible
$kC_R$-module inflated to $(P\times P)\rtimes C_R$, and induce
to the whole group. These modules give the indecomposables.
Indeed modulo the categorical radical
on the Sylow subgroup the endomorphisms are the equivariant
matrices on the multiplicity spaces of the distinct transitive
modules, by averaging. Each transitive permutation module for
$P\times P$ is inflated from the regular module of a quotient
$p$-group, so its endomorphism ring is local with residue field $k$.
The induced modules have the same property and exhaust the
summands by induction from the Sylow subgroup. If $R$ contains $\DD D$, the
conjugates still containing it constitute exactly one orbit
under $H\times H$, with the same stabiliser, since the left
factor fixes $D$ pointwise and $R$ is a graph. The Brauer
construction selects precisely these transitive types, with
the same multiplicity representation. This proves the assertion
on indecomposables and also shows that radical maps remain
radical, by the description on multiplicity spaces. Hence the
Brauer construction of this minimal complex is minimal.

All other summands, after tensoring with any $A$-module,
are projective on the left over $kD$. Indeed the relevant graph
has left projection intersecting trivially with $D$, so restriction of the
summand to $D\times P$ is free and restriction to $D\times J$
is projective. Thus in the
singularity category over $L$, localised at the nonzero points
of $D$, for every $V$
\[
           X\dual\otimes_L\Res^A_L(T_n\otimes_A V)
                          \iso \Res^A_L V .
\]
Indeed the terms outside degree $0$ may be removed by brutal
truncations, since their supports omit $D$. This also applies to
the other summands of $\Res^A_L A$.
Tensoring by $X$ or $X\dual$ respects isomorphisms at $D$,
since its terms act by the identity on the cyclic factor and
are projective on the right over $B$. It therefore preserves
projectivity on $D$ term by term.

Apply this formula to $V_i$. Locally at $D$ its restriction
is $\operatorname{Inf}Y_i$ by Lemma~\ref{lem:sp7localslice}.
Tensoring with $X$ carries this to the inflation of a simple
$B$-module up to shift, by Lemma~\ref{lem:sp7localcollection}
and the choice of $U_D$. These isomorphisms induce stable
isomorphisms on restriction to $D$, since the cones omitted in
the localisation are projective on $D$. Each simple has dimension
$1$, so after any shift the nonprojective summand on $D$ has
length $1$ or $6$.
\end{proof}

\begin{rem}\label{rem:sp7localproduct}
Let $\Phi$ be a stable equivalence obtained by gluing, followed by
a splendid Morita equivalence to $A$. For a standard derived
equivalence $U$ between the same blocks apply
Theorem~\ref{th:sp7local} to $F=\Phi U^{-1}$.
$\Phi$ may be replaced by $G\Phi$ before applying
Proposition~\ref{prop:realize}. Indeed the assignment in
Proposition~\ref{prop:diff} of the shifted bimodule $M_n[-n]$
to an invertible complex in the additive quotient respects
products. Lift two factors and their product by bounded
truncations, and tensor the first two truncations with the dual of
the third. The result has homology in just one degree by the
one-sided splittings. It represents the regular bimodule in degree $0$ in the
additive quotient. By making the truncations of the first two
factors sufficiently low, the homology degree can be made
nonpositive. To compare with the regular bimodule, take its
augmented projective resolution with the regular bimodule in
degree $0$, truncated below this homology degree. Tensor with
the dual of this fourth truncation, so the homology is
now in degree $0$. A minimal representative has only projectives
outside degree $0$ and the regular bimodule plus projectives in
that degree. Splitting off the acyclic ends as in
Proposition~\ref{prop:diff} gives a stable isomorphism of the
homology with the regular bimodule. This proves compatibility
with products, including the shifts, and hence with duality by
taking inverses. Form the product in the additive quotient,
compose on the target side with the inverse Morita equivalence
and absorb the shift into $U$. Since $G$ comes from normalised
complexes, the maximal Brauer construction does not change,
by the formula for the Brauer construction of a tensor product.
\end{rem}

\subsection{The normalisers at \texorpdfstring{$7$}{7} and \texorpdfstring{$11$}{11}}
\label{sec:sp7largelocal}

Let
$P=C_p^2$, $N=P\rtimes E$, $A=kN$, with the following faithful
actions. The last two columns give the commutator subgroup and
the order of the pointwise stabiliser of a line in $P$.
\[
\begin{array}{c|c|c|c}
 p&E&K=[E,E]&m\\ \hline
 7&\Norm_{\mathrm{GL}_2(7)}(Q_8)&\mathrm{SL}_2(3)&3\\
 11&C_5\times\mathrm{SL}_2(5)&\mathrm{SL}_2(5)&5
\end{array}
\]

\begin{cor}\label{cor:sp7largelocal}
Let $F$ be any stable self-equivalence of Morita type of $A$.
Then there exist local equivalences as in Theorem~\ref{th:sp7local}
such that $GF$ is a shift of a Morita equivalence in the stable
category. Moreover $G$ can be chosen invariant under the
Frobenius automorphism of $k$ and the automorphisms of $N$
preserving $P$. For $p=7$ invariance can also be required under
twisting both actions by the sign character of
$E/(C_3\times\mathrm{SL}_2(3))$, inflated to $N$.
\end{cor}
\begin{proof}
Write $E=C_m\times U$ with the first factor scalar and
$U\le\mathrm{SL}_2(p)$. For $p=11$ this follows from irreducibility
of the faithful representation of the perfect second factor and
Schur's lemma. For $p=7$ choose quaternion generators $i,j$.
The matrices $(i+j)/\sqrt2$ and $(1+i)/\sqrt2$ have determinant
$1$ and normalise the quaternion group, since $2$ is a square
in $\FF_7$. The first interchanges $i,j$ and inverts $ij$.
The element $(-1+i+j+ij)/2$ has determinant $1$ and order $3$
and cyclically permutes the three quaternion axes. Together
with $Q_8$ it generates $Q_8\rtimes C_3\simeq\mathrm{SL}_2(3)$.
Adjoining $(i+j)/\sqrt2$ gives $U$ of order $48$.
Indeed modulo the centre the image contains $\mathfrak{A}_4$
and induces the extra transposition on the three quaternion
axes, and the kernel of the action by conjugation on $Q_8$
in $\mathrm{GL}_2(7)$ consists of scalars. Thus
$U/\{\pm1\}=\mathfrak{S}_4$. The commutator subgroup contains
$[Q_8,Q_8]$ and maps onto $\mathfrak{A}_4$, so it is
$\mathrm{SL}_2(3)$. The second matrix has order $8$.

In both cases $U$, and hence $K$, acts freely on nonzero vectors over $k$ by
the determinant condition and semisimplicity. A vector stabiliser injects
into the scalar factor and $|E|=m(p^2-1)$. Thus $E$ is transitive
on nonzero rational vectors and their stabilisers $H$ have order
$m$. They act faithfully on the complementary line. The linear
characters form a cyclic group $\Lambda$ of order $6$ or $5$,
respectively, and their restrictions exhaust the characters of $H$.

\emph{The local calculation.}
Use all the linear characters in Section~\ref{sec:sp7local}.
The inverse Cartan congruence uses
$p^2$ and $|E|$ in place of $49$ and $72$. The central involution
again excludes the term from the exterior square in degrees divisible by
$4$, so the argument in Lemma~\ref{lem:sp7localtf} concerning
the centre and torsion applies. In Lemma~\ref{lem:sp7localslice}
use exponent $p$ in the presentation, the alternating powers
$1,p-1$ in the resolution for each cyclic factor and $p$th roots for the
generic direction. The stabiliser of a nonzero point off the
rational lines is trivial since any eigenspace for $1$ is rational.
The quotient algebra at the line is the cyclic Nakayama algebra
with $m$ simples and projectives of length $p=2m+1$.

In Lemma~\ref{lem:sp7localcartan} the inverse Cartan matrix is
$1-2\mathbf{J}/p$, with $\mathbf{J}$ of size $m$. The norm is
$(p-2)/p$, so the square of the coordinate sum is at most $m(p-2)$.
As $m(p-2)<(p-1)^2$, the sum congruent to $1$ modulo $p$ equals $1$
and the columns are basis vectors. For the difference of two
linear characters compare the two inverse pairings after multiplying
by $p^2$, reducing modulo $p^2$ and dividing by $p$. Each of the
$p+1$ lines contributes zero or $2m/|E|$ according as its two
labels agree or differ. The factor $(p+1)2m/|E|$ is a unit at $p$.
Hence equality of labels is preserved and reflected, and all
$m$ columns occur.

Use $\xi=y^m$ in Lemma~\ref{lem:sp7localcollection}. The two
progressions start at $2ma_{ij}$ and $2mb_{ij}-1$, with
$b_{ij}=1-a_{ji}$ by perfect duality. The alternating sum of the
differences is again $-a_{ij}-a_{ji}$, either $0$ or $-1$.
The ordered objects, translated by $[-2r]$ for $0\le r<m$, have
first even degree $2m\mathbf1_{r>s}+2s-2r$ between distinct
entries and first odd degree smaller by $1$. Thus they give the
required collection. The proof of Theorem~\ref{th:sp7local}
using tensor products and minimal complexes now applies. There is
only one orbit of lines. After composing each group automorphism with
an inner automorphism, one may assume it fixes the chosen line.
Its pointwise stabiliser $H$ in $E$ acts faithfully on the
quotient of $P$ by that line. Indeed the kernel acts by unipotent
matrices and $|H|$ is prime to $p$. The induced automorphism of
$H$ is trivial since the automorphism group of the quotient is
abelian. The Frobenius automorphism
also fixes every linear character of $H$, since $m\mid p-1$.
Thus the argument following Lemma~\ref{lem:sp7localcollection}
gives invariance of the local equivalence without any
invariance assumption on $F$. For $p=7$ the
sign is trivial on $P\rtimes H$ and the two copies cancel on
the diagonal at $P$. Thus uniqueness in Theorem~\ref{th:glue}
gives invariance under twisting the two actions, which persists
on applying Proposition~\ref{prop:diff}.

\emph{The images of the simple modules.}
Each linear character now goes to a shift of a linear character
by the trace and support argument of Theorem~\ref{th:sp7three},
with Dade's theorem~\cite[Theorem~10.1]{Dade78} applied over $P$.
The resulting labels are distinct since a nonzero shift between
linear characters would give a period of the trivial module
on $P$. This gives a permutation $\pi$ of $\Lambda$.
All shifts $a_\lambda$ agree. Indeed write
$B_{\lambda\mu}(z)=\sum_{i>0}\dim_k\operatorname{Ext}^i_A(\lambda,\mu)z^i$.
All have the same leading term at the double pole $z=1$ by the Molien average of
$\det(1+zg)/\det(1-z^2g)$ on the dual plane with the appropriate
linear character and lifted eigenvalues. Only the identity
contributes a double pole. The sum over $\mu$ is independent
of $\lambda$ by twisting. Compare it with
\[
       \sum_\mu z^{a_\lambda-a_\mu}B_{\pi(\lambda)\pi(\mu)}(z)
\]
which differs by a Laurent polynomial. Comparing the coefficients of $(z-1)^{-1}$ gives
$|\Lambda|a_\lambda=\sum_\mu a_\mu$.

Remove this shift. Let $S=k[x,y]$ as before, $R=S^K$, $C=S^E$.
In degrees divisible by $4$ the extension matrix algebra of the
linear characters has entries $R_{\lambda-\mu}$, the indicated
weights for $E/K$, since $-1\in K$. The claim is that their Hilbert
series distinguish all weights. The scalar factor is detected
by the polynomial degrees modulo $m$, and this suffices at
$p=11$. For $p=7$ compare two weights differing by the sign.
The difference of their Molien sums is supported on elements
$cg$ with $c\in C_3$, $g\in U\setminus K$. Take the pole of
the series in polynomial degrees corresponding to a primitive eighth
root as eigenvalue. Such elements exist by the matrix of order
$8$. They must have $c=1$, since the elements of
$U\setminus K$ have projective order $2$ or $4$. All the
contributing numerators in the difference are the same nonzero
constant and the other eigenvalue is the inverse. Thus the pole
does not cancel. Every weight occurs by interpolation on a free
orbit. Consequently $\pi$ is a translation.

After tensoring with a linear character assume that all linear characters are fixed.
Up to conjugation by a diagonal matrix of scalars, the induced
automorphism of the graded matrix algebra preserves the copy of
$R$ obtained by repeating each element of a given weight at
every entry of that difference.
Indeed its action on all diagonal copies of $C$ is the same,
by commuting with the nonzero off-diagonal entries. Choose a
nonzero homogeneous element $t$ whose weight generates the character group of $E/K$. Each
weight space has rank $1$ over $C$, since the ratio of two
elements of the same weight is in $\operatorname{Frac}(C)$.
The images $t_j$ on successive edges of the resulting cycle
are proportional. In fact the maps on those entries are bijective
and semilinear for the same automorphism of $C$. Composing one
with the inverse of another gives a graded $C$-linear automorphism
of a finite torsion-free module of rank $1$. It is scalar, since it
is multiplication by a fraction and has an eigenvector on a
nonzero homogeneous component. Rescale the vertices to make the
$t_j$ equal, using a root of the product of the scalars.
Powers of $t$ now give the same assertion at every difference,
by rank $1$. Thus summing entries intertwines the automorphism
with a graded automorphism of $R$.

Apply the extension of scalars and contraction arguments in
the proof of Theorem~\ref{th:sp7three}. Indeed $K$ acts freely
on the punctured plane, all weights of $E/K$ occur and summing
matrix entries commutes with the preceding automorphism of $R$
in the sense just proved. In particular
the polynomial degrees determined by the central involution again
give $(S\otimes W)^K$ and $(S\otimes W^\vee)^K$ for each remaining
simple module $W$. The resulting sections of degree $0$ split off $k$
over $P$, so the image of each simple module is isomorphic in
the stable category to a simple module. Discard the summands of
the inducing bimodule which are projective as bimodules.
As in Lemma~\ref{lem:recognition}, the remaining bimodule is
indecomposable. Its images of the simple modules are simple by
\cite[Theorem~2.1(ii)]{hfLinck} and Krull--Schmidt. Hence it induces
a Morita equivalence by \cite[Theorem~2.1(iii)]{hfLinck}.
\end{proof}

\begin{cor}\label{cor:sp7largeordinary}
Let $D$ be a block, $S$ an invertible complex from $D$ to $A$
in the homotopy category of the additive quotient of
Section~\ref{sec:glue} at $Z=1$, and $V$ a standard derived
equivalence from $D$ to $A$. Suppose the terms of $S$ are
$p$-permutation bimodules with vertices which are graphs of
isomorphisms of subgroups, and $S$ and $\add V(D)$ are invariant under the Frobenius
automorphism of $k$. Then $D$ and $A$ are splendidly Rickard
equivalent by a complex invariant under this automorphism.
In particular $D$ admits such an equivalence with its Brauer
correspondent, normalised at the maximal pair. Moreover, let $p=7$
and let $\epsilon$ be a linear character of order dividing $2$ of the
group of $D$, with twisting by $\epsilon$ preserving $D$. If twisting
by $\epsilon$ on the $D$ side and by the sign character on the $A$
side preserves $S$ and the two-sided tilting complex for $V$, then
both equivalences can be required to be invariant also under these
twists, using the restriction of $\epsilon$ to the normaliser
on the Brauer correspondent.
\end{cor}
\begin{proof}
The Frobenius automorphism of $k$ fixes each simple $A$-module.
For $p=11$ the values of the irreducible characters of
$\mathrm{SL}_2(5)$ lie in the fifth cyclotomic field by the
character table in \cite{CTblLib,GAP}. Raising fifth roots of
unity to the eleventh power fixes them, including those for the
scalar factor. For $p=7$ each element of $U$ is
conjugate to its seventh power. Only orders $4$ and $8$
need checking by the quotient $\mathfrak{S}_4$. For order $4$
choose a different commuting projective involution. Its lift
does not commute with the first lift, since a finite abelian
subgroup of $\mathrm{SL}_2(k)$ of order prime to $7$ is cyclic.
Thus conjugation gives the negative, the inverse. For order
$8$ lift an element conjugating its projective image to the inverse. The sign of
the inverse is determined by the nonzero trace. This proves the
assertion since the scalar cube roots are fixed too.

Every $k$-linear Morita self-equivalence of $A$ fixing the
isomorphism classes of the simple modules fixes those of
the tilting complexes. The following changes suffice in the proof of
Lemma~\ref{lem:spsevenauto}. Tensoring with the natural $U$-module
gives a tree on the irreducible $U$-modules. Indeed the natural module
is self-dual and faithful, so tensor powers contain all simples
by separation by matrix coefficients. The central involution
gives a bipartition. The dimension vector is positive and is
multiplied by $2$ by the adjacency matrix. A cycle, including
a doubled edge, would exhaust the graph, by summing the dimension
equations along it. All dimensions would then be equal, impossible
since $U$ is nonabelian. Take one copy of the tree for each
weight of $C_m$. As in Lemma~\ref{lem:spsevenauto} there are
arrows in both directions along each edge, each arrow
increasing the weight by $1$. This quiver is connected since
a path out and back increases the weight by $2$ and $m$ is
odd. Thus $A$ is a single block. Apply the argument with the
alternating tensor and diagonal units in that lemma, choosing
any root of the tree.
After normalising the scalars on the outward arrows, the inward arrows from
depth $j$ at weight $a$ have scalar $b_{a-j+1}$ by induction on $j$
using the relations at depth $j-1$. The same diagonal change
works since $m$ is odd, and multiplying the generators by $s$ gives product $s^{2m}$.
The rest of the proof of the lemma applies unchanged.

Let $\Phi$ be the stable equivalence obtained from $S$ by
Proposition~\ref{prop:diff}. At $Z=1$ the proof applies here
since $S$ is invertible in the additive quotient and the
vertex hypothesis gives projectivity of the terms on each side.
Apply Corollary~\ref{cor:sp7largelocal}
to $\Phi V^{-1}$ and let $G$ denote the resulting equivalence.
By Remark~\ref{rem:sp7localproduct} the product $G\Phi$ is
isomorphic in the singularity category of bimodules to $MV$
for a shift $M$ of a Morita equivalence, as proved below. For the Frobenius
automorphism $\sigma$, $M^{-1}\via{\sigma}{M}$ is a Morita
equivalence fixing all simple labels. It fixes $V(D)$ by the
preceding argument. Thus the category $\add MV(D)$ is invariant.
For $p=7$ under the extra hypothesis on twisting, $M$ and its twist are
isomorphic in the stable category of bimodules after removing
the common shift, by invariance of $S,V$ and $G$. The Morita
bimodules are therefore isomorphic by Krull--Schmidt.
Let $C$ be the product of the complex for $G$ with $S$, from
$D$ to $A$. Thus $W=MV$ represents the class of $C$ in the
singularity category of bimodules. For each of the indicated operations $\gamma$,
the standard self-equivalence $W^{-1}\via{\gamma}{W}$ preserves
$\add D$, by the invariance of $\add W(D)$. It is therefore
given by a Morita bimodule in degree $0$. In the singularity
category of bimodules it is the identity since $C$ is invariant.
Hence the Morita bimodule is isomorphic to $D$ by Krull--Schmidt.
Thus $W$ is invariant. The construction in the next remark now
gives the invariant splendid complex. It also applies when
the two actions are twisted as in the statement. Twisting by
linear characters preserves projectives and $p$-permutation
bimodules and commutes with tensor products when the
same character on the intermediate group is used.

In particular the defect groups of $D$ are isomorphic to $P$,
by the maximal Brauer pair of this equivalence. For the Brauer
correspondent of $D$ use Lemma~\ref{lem:jatop} with the dual
of this splendid equivalence and the regular bimodule of $A$.
For $p=7$ the same proof applies with the two characters. By
the tensor identity one uses the restriction of $\epsilon$ on
the normaliser and the two twists on the $A$ side cancel.
\end{proof}

\begin{rem}
The splendid complex admits a direct construction. Let $C$
be the product in the additive quotient from $D$ to $A$ just
obtained and let $[C]$ be the class of
$M_n[-n]$ from Proposition~\ref{prop:diff} in the singularity
category of $A\otimes_kD^{\mathrm{op}}$. Take $Z=1$.
For a standard two-sided equivalence $V$ use its usual class
in this category. It too is represented by a shifted bimodule
projective on both sides. Indeed, take a bounded above
resolution by projective bimodules and truncate in a sufficiently
low degree, keeping the cokernel there. Since the complex is perfect on
each side this cokernel is projective on both sides. The products
are well defined, since tensoring with a complex of bimodules
projective on each side preserves perfect complexes of bimodules.
Remark~\ref{rem:sp7localproduct} applies to the factors
obtained in the additive quotient.

In particular $[C][V]^{-1}$ is the class of a stable
self-equivalence of Morita type. Remove the common shift in
the images of the simple modules by taking a syzygy or cosyzygy
of the inducing bimodule and discard the direct summands which
are projective as bimodules. The remaining
bimodule is indecomposable since its stable endomorphism
ring is the stable endomorphism ring of the regular bimodule,
a quotient of the centre of a block, which is local.
As in Lemma~\ref{lem:recognition}, its images of the simple
modules are simple by \cite[Theorem~2.1(ii)]{hfLinck} and
Krull--Schmidt, so \cite[Theorem~2.1(iii)]{hfLinck} gives
a Morita equivalence. Applying the inverse shift gives $[C]=[W]$
for $W=MV$ with $M$ a shift of this Morita equivalence.

Suppose $W$ and $C$ are invariant. Apply the construction in
the proof of Proposition~\ref{prop:realize} with $Z=1$, starting
with $W$ and the equality $[C]=[W]$. From this point the proof
uses only the two blocks, the invertibility of $C$ in the homotopy
category of the additive quotient and the hypotheses on its terms.
In a sufficiently low degree $n$ the cokernel in the truncation
of a projective resolution of $W$ as a complex of bimodules is
isomorphic to $M_n$ in the stable category. As there, add a
contractible complex of projective bimodules in degrees $n,n+1$
to the truncation and a projective bimodule in degree $n$ to
$T_n$, if necessary, so that the two modules become isomorphic.
Extend the connecting morphism up to homotopy along the
inclusion of the cycles into the enlarged $T_n$. The target
is a bounded complex of injectives. The cone shifted by $[-1]$ gives
a splendid Rickard complex $X$ representing $W$ in the derived
category and $C$ in the homotopy category of the additive quotient.
For any of the operations $\gamma$ fixing $W$ and $C$, the complex
$X^\vee\otimes_A\via{\gamma}{X}$ represents the regular
bimodule both in the derived category and in the homotopy
category of the additive quotient. In a minimal representative
only degree $0$ can have nonprojective summands. Split the
acyclic ends, using injectivity and projectivity of the outer
terms, to obtain the regular bimodule in degree $0$. Thus
$X$ is invariant in the homotopy category, as required.
\end{rem}

\begin{lem}\label{lem:planecomparison}
Let $D$ be a block with defect group $P=C_p^2$ and let
$A=k[P\rtimes E]$ be a single block with $E$ of order prime to $p$.
Consider a family of operations $\gamma_D$, each the composite
of an automorphism of the group of $D$ and a power of the
Frobenius automorphism of $k$, preserving $D$. For each
$\gamma_D$ choose $\gamma_A$ given by an automorphism of
$P\rtimes E$ and the same power of Frobenius, possibly followed by
twisting by a linear character. Suppose that both group
automorphisms preserve $P$ and that the following conditions hold.
\begin{enumerate}
\item A standard equivalence $U$ from $D$ to $A$ takes an invariant
tilting complex $\mathcal{T}_D$ to an invariant tilting complex
$\mathcal{T}_A$ up to additive closure.
\item There is an invariant invertible complex $S$ from $D$ to $A$
in the homotopy category of the additive quotient at $Z=1$, with
$p$-permutation terms whose vertices are graphs of isomorphisms
of subgroups. In the singularity category of bimodules $[S]=[MU]$
for a shift $M$ of a Morita self-equivalence of $A$.
\item For each pair of operations the $k$-linear Morita equivalence
$M^{-1}\via{\gamma_A}{M}$ preserves $\add\mathcal{T}_A$.
\end{enumerate}
Then $D$ has a normalised splendid equivalence with its Brauer
correspondent invariant under all the $\gamma_D$.
\end{lem}
\begin{proof}
Let $W=MU$ and use
$\via{\gamma}{W}=\gamma_A W\gamma_D^{-1}$.
The hypothesis gives
$\add\via{\gamma}{W}(\mathcal{T}_D)=\add W(\mathcal{T}_D)$.
Hence $W^{-1}\via{\gamma}{W}$ preserves $\add\mathcal{T}_D$.
Its class in the singularity category of bimodules is the identity by invariance of
$S$, Proposition~\ref{prop:diff} and
Remark~\ref{rem:sp7localproduct}, including the truncation shifts.
Both properties persist on conjugating by the standard equivalence
carrying $\mathcal{T}_D$ to the projective modules in degree $0$. For the second,
tensoring with bounded complexes projective on both sides
preserves perfect complexes of bimodules, as in
Lemma~\ref{lem:recognition}.

In these coordinates $W^{-1}\via{\gamma}{W}$ and its inverse take
the regular module to projectives in degree $0$. The argument
in the proof of Lemma~\ref{lem:m11fixed}, evaluating on the regular
module and applying Krull--Schmidt to the resulting Morita
bimodule, shows that this equivalence is isomorphic to the identity.
Indeed the new algebra is indecomposable, symmetric and
nonsemisimple. Consequently $W$ is invariant as a two-sided object.

Apply the truncation and cone construction following
Corollary~\ref{cor:sp7largeordinary} to $S,W$. It gives a
splendid equivalence $X$ fixed in the homotopy category.
Twisting by a linear character preserves $p$-permutation bimodules
whose vertices are graphs of isomorphisms of subgroups, as well
as projective bimodules. Thus the preceding argument applies also with the twist,
since $W$ and $S$ are both invariant.
Apply Lemma~\ref{lem:jatop} to $X^\vee$ and the regular bimodule
of $A$. Indeed $P$ is normal in $P\rtimes E$, and
twisting both actions by the same character fixes the regular bimodule.
\end{proof}

\subsection{The normaliser of a quaternion group in \texorpdfstring{$\mathrm{GL}_2(5)$}{GL2(5)}}\label{sec:sp5local}

Let $P=C_5^2$, let $E_4=\Norm_{\mathrm{GL}_2(5)}(Q)$ for a
quaternion group $Q$ of order $8$, and let
$E_2=\ker(\det^2|_{E_4})$. Use
\[
       E=E_h,\qquad h=2,4,\qquad J=P\rtimes E,\qquad A=kJ .
\]
Let $\Lambda$ be the group of linear characters of $E$,
inflated to $J$. For a line $D\le P$ set $H=\Cent_E(D)$.
The action of $H$ has a unique invariant line $D'$ complementary
to $D$, as shown below. Let $B=k[D'\rtimes H]$ and
$L=k\Cent_J(D)=kD\otimes B$.

\begin{thm}\label{th:sp5local}
For every stable self-equivalence $F$ of Morita type of $A$ there
exists a stable equivalence $G$ obtained as in
Theorem~\ref{th:sp7local} from normalised splendid Rickard
self-equivalences at the lines and the identity at $P$, such
that $GF$ is a shift of a Morita equivalence in the singularity
category of bimodules. The local equivalences may be chosen
invariant under automorphisms of $J$ and of the field of
coefficients. They can also be chosen invariant under every
such action followed by simultaneous tensoring with a linear
character if this composite preserves the set $F(\Lambda)$ of
isomorphism classes in the stable category.
\end{thm}

Let $S=k[x,y]$ be the polynomial ring on the Bocksteins of
degree $2$ as in the proof of Theorem~\ref{th:sp7three}.
Let $K=E_4\cap\mathrm{SL}_2(5)$ and
$\chi=\det^{-1}|_E$. Then
\[
 |E_h|=24h,\qquad K=Q\rtimes C_3,\qquad
 [E_4,E_4]=K,\quad [E_2,E_2]=Q,\quad E_h/K\simeq C_h .
\]
Indeed take the generators
$\operatorname{diag}(2,-2)$ and $(x,y)\mapsto(y,-x)$ of $Q$.
All automorphisms of $Q$ are induced by conjugation in the full
linear group, since its faithful irreducible representation
of dimension $2$ is unique and absolutely irreducible over $\FF_5$.
Thus the normaliser
modulo scalars is $\Aut(Q)\simeq\mathfrak{S}_4$.
The matrix $\operatorname{diag}(1,2)$ normalises $Q$ and
has determinant of order $4$. The subgroup of determinant $1$
projects to $\mathfrak{A}_4$ and a subgroup of order $3$
cycles the three nonidentity elements of $Q/\Zent(Q)$.
In particular $[K,Q]$ maps onto $Q/\Zent(Q)$ and $[Q,Q]=\Zent(Q)$.
This proves the commutator formulas since $E_2=K\,\FF_5^\times$
and $[\mathfrak{S}_4,\mathfrak{S}_4]=\mathfrak{A}_4$.
The action of $K$ is free off zero since a matrix in
$\mathrm{SL}_2(5)$ of order prime to $5$ with eigenvalue $1$
is the identity.
Hence $K$ acts regularly on the $24$ nonzero vectors over $\FF_5$.
In particular $H$ has order $h$ and the quotient map induces an
isomorphism $H\iso E/K$. Thus $H$ is cyclic. It fixes $D$
pointwise and acts faithfully on $P/D$ by the determinant.
This gives the unique complement $D'$. Since $P$ is normal
every block has full defect, and since $\Cent_J(P)=P$ there is
just one block.

\emph{A sufficient condition on restrictions.}
Suppose first that a $k$-linear triangle equivalence from the
stable category of $A$ to itself sends each character in
$\Lambda$ to a module restricting at a line to a free module
plus one Jordan block of length $1$ or $4$. There is one orbit
on lines. Thus the localisation argument for endotrivial
modules in Section~\ref{sec:sp7three} gives shifts of distinct
linear characters as images. It remains to show that the shifts agree and
that the resulting permutation of $\Lambda$ sends each coset
of $\langle\chi\rangle$ onto such a coset.

By the quaternion calculation in the proof of Theorem~\ref{th:sp7three},
\[
 S^Q=k[r,s,t]/(t^2-r^3-s^3),\qquad |r|=|s|=8,\quad |t|=12 .
\]
Here $r,s$ have the two nontrivial weights of $K/Q$ and
$t=x^5y-xy^5$ has weight $\chi$. Indeed the two quartics
$x^2y^2,x^4+y^4$ and the sextic $t$ are the generators in
the coordinates above. Averaging over a coset of $Q$ gives
trace $-1$ on the quartics for an element of order $3$ in $K$.
Thus in the two quartic eigenvectors the expression for $t^2$
contains only the pure cubes, both with nonzero coefficients
since it has three distinct linear factors in the quartics.
Rescale the eigenvectors to obtain the relation.
Let $R=S^K$ and $C=S^E$.

For $h=4$ the generator $\operatorname{diag}(1,2)$ interchanges
$r,s$ up to factors $\alpha,\beta$ since it inverts $K/Q$.
Its square belongs to $Q\,\FF_5^\times$, so $\alpha\beta=1$,
and $\alpha^3=\beta^3=-1$ by the relation. Thus $rs,r^3-s^3$
are invariant. From $t^2$ and $r^3-s^3$ one recovers $r^3,s^3$.
Since $R$ is generated by $rs,r^3,s^3,t$,
\[
       C=k[rs,r^3-s^3],\qquad
       R=\bigoplus_{j=0}^{3}Ct^j,\qquad
       t^4=(r^3-s^3)^2+4(rs)^3 .
\]
The two generators $rs,r^3-s^3$ of $C$ are algebraically independent
by dimension, and the four powers of $t$ have distinct weights.
For $0\le j<4$ the polynomials of weight $\chi^j$ therefore
have Hilbert series $z^{12j}/((1-z^{16})(1-z^{24}))$.

For $h=2$ write a linear character as $\lambda^i\chi^j$ with
$\lambda$ of order $3$, $0\le i<3$ and $0\le j<2$. A generator
of the scalars acts trivially on $r,s$ and by $-1$ on $t$.
Hence $R=C\oplus Ct$ and the Hilbert series for the indicated
weight is
\[
 \frac{z^{12j}}{(1-z^{24})^2}
 \begin{cases}
       1+z^{16}+z^{32}& i=0,\\
       z^8+z^{16}+z^{24}& i\ne0 .
 \end{cases}
\]
Indeed $S^Q$ is free on $1,t$ over $k[r,s]$. Over $k[r^3,s^3]$
the invariant part of $k[r,s]$ under $K/Q$ has basis
$1,rs,r^2s^2$. Taking $r$ of weight $\lambda|_K$, the two
other weights have bases $r,s^2,r^2s$ and $s,r^2,rs^2$
respectively.

All shifts agree by summing the series of dimensions of
extensions over $\Lambda$ as in Corollary~\ref{cor:sp7largelocal}.
The argument uses only tensoring by linear characters, the
same leading term at the double pole at $z=1$, and the
permutation of $\Lambda$. Thus extensions may be compared in
low positive degrees. For $h=4$ the weight $\chi$ alone has
least positive polynomial degree $12$ in the cohomological
grading among the nontrivial weights. The directed cycle of length $4$
is therefore preserved. For $h=2$ the least degrees for
$\lambda^{\pm1}$, $\chi$, $\lambda^{\pm1}\chi$ are $8,12,20$
respectively, so the pairs of difference $\chi$ are preserved.
Here in degrees divisible by $4$ only the polynomials contribute
to extensions, since $-1\in Q$ acts trivially on the linear
characters and on $\bigwedge^2(k\otimes_{\FF_5}P)^*$.

Remove the shift and tensor by the inverse of the image of
the trivial character. Then each summand of
$T=\bigoplus_{j=0}^{h-1}\chi^j$ is fixed.
In the extension algebra of $T$ in degrees divisible by $4$
the diagonal copies of $C$ transform by the same automorphism,
by commutation with the nonzero entries $t$ and cancellation in $S$.
The entries $t$ go to scalar multiples of themselves by their
least degree. Rescale at the vertices to make those scalars
equal, using an $h$th root of their product. Hence the copy
of $R$ obtained by repeating each polynomial in all positions
of its weight is invariant. Addition of the entries commutes
with the induced automorphism of $R$. Now apply the
last part of the proof of Theorem~\ref{th:sp7three}. Indeed $K$
acts freely on the punctured plane, the weights in $T$ are exactly
the characters of $E/K$, and $-1$ belongs to $K$. Thus
extension of scalars to $S$ and contraction as in that proof
show that all remaining simple modules have simple images.
For an equivalence of Morita type undo the shift by a syzygy
or cosyzygy of the regular bimodule. Removing projective
bimodule summands then gives a Morita equivalence by
\cite[Theorem~2.1(ii),(iii)]{hfLinck}.

\emph{The local equivalences.}
Choose modules $V_i$ representing $F(\lambda_i)$ for
$\lambda_i\in\Lambda$. Multiply the pairing given by the inverse
Cartan matrix, as in Section~\ref{sec:sp7local}, by $25$ and
reduce modulo $5$. Only the identity contributes, so
$\dim V_i\dim V_j\equiv1\bmod5$. After a common shift of the $V_i$
the dimensions satisfy $\dim V_i\equiv1\bmod5$.
Lemmas~\ref{lem:sp7localtf} and \ref{lem:sp7localslice} hold
with $5,h$ in place of $7,3$. Indeed the proof of
Lemma~\ref{lem:sp7localtf} uses only $-1\in[E,E]$, freeness
of the action away from the fixed lines and the stabiliser $H$
at a nonzero point of $D$. To construct $W_i$ take
$a^5=b^5=0$, use fourth powers in the periodic resolution
and take $a'=u^{1/5}a+v^{1/5}b$. For the cyclic group of
order $5$, a module with stable endomorphism ring $k$ has
just one Jordan block of length less than $5$, of length
$1$ or $4$. The algebra $B$ has $h$ simples and its
indecomposable projectives have length $5$, so even syzygies
again permute the simples transitively.
On the ideal of endomorphisms of $W_i|_B$ factoring through
projectives, the kernel of the commutator with $t$ is again
the image of its fourth power, with $t$ a generator of $D$
minus $1$. Thus Lemmas~\ref{lem:expand}--\ref{lem:anycoordinate}
give objects $Y_i$ over $B$ with the same properties as in
Section~\ref{sec:sp7local}. In particular
$\operatorname{Inf}Y_i$ and $V_i|_L$ are isomorphic after
localisation at $D$.

Let $m=4/h$ and let $\mathbf{J}$ be the $h\times h$ matrix with
all entries $1$. For $v_i=[Y_i]$ the following holds as in the proof of
Lemma~\ref{lem:sp7localcartan}
\[
 C_B^{-1}=1-m\mathbf{J}/5,\qquad
 v_i^{\mathrm{t}} C_B^{-1}v_i=1-m/5,\qquad
 c_i=\sum_j(v_i)_j\equiv1\bmod5 .
\]
The norm is at least $c_i^2/(5h)$. Thus either $c_i=1$ and
$v_i$ is a standard basis vector, or $h=4$ and $c_i=-4$.
In the second case equality in Cauchy--Schwarz forces
$v_i=(-1,-1,-1,-1)^{\mathrm{t}}$. Thus for $v_i\ne v_j$
\[
 v_i^{\mathrm{t}} C_B^{-1}v_j=-m/5,\qquad
 (v_i-v_j)^{\mathrm{t}}(v_i-v_j)\in\{2,7\}.
\]

The columns $v_i$ are congruent modulo $5$ to the weight
multiplicities of $V_i|_H$ as in Lemma~\ref{lem:sp7localcartan}.
For two linear characters compare the values of the quadratic
form given by the inverse Cartan matrix on their difference
and on its image under $F$. Multiply by $25$ and reduce
modulo $25$. The squared difference of dimensions at the
identity vanishes. Each nonidentity element fixing a nonzero
vector fixes exactly one line pointwise, and all six lines are
conjugate. Let $u_i$ be the column of multiplicities of
$\lambda_i|_H$. Divide by $5$ and include the identity term in
each stabiliser sum, which adds zero modulo $5$. Orthogonality
of characters and cancellation of $6h/|E|=1/4$ give
\[
 (v_i-v_j)^{\mathrm{t}}(v_i-v_j)\equiv(u_i-u_j)^{\mathrm{t}}(u_i-u_j)\pmod5.
\]
Hence
\[
                 v_i=v_j\quad\Longleftrightarrow\quad
                     \lambda_i|_H=\lambda_j|_H .
\]
There are exactly $h$ distinct columns since $H\iso E/K$.

Use the proof of Lemma~\ref{lem:sp7localcollection} with
$\xi=y^h$ and period $2h$. After even shifts giving the same
simple module in the stable category, write $2ha_{ij}$ for
the first even degree with a nonzero morphism from the $i$th
object to the $j$th. The first odd degree is $2h(1-a_{ji})-1$.
Thus
\[
 a_{ij}+a_{ji}=1-m/5-v_i^{\mathrm{t}}C_B^{-1}v_j,
\]
which is $0$ for identical columns and $1$ otherwise.
For fixed $o$, shift the $i$th object by $[2ha_{oi}]$,
so that the new indices $a_{ij}$ are nonnegative.
As in that proof, equal columns now give isomorphic objects.
Order the $h$ distinct objects with $a_{ij}=0$ for $i$
preceding $j$ and shift the object in position $r$ by $[-2r]$,
starting at $r=0$. The first even degree for distinct $r,s$
is $2h\mathbf{1}_{r>s}+2s-2r$ and the first odd degree is one
less. Both are positive. The images in the stable category
are the $h$ simples. By Proposition~\ref{prop:genorth} the shifted objects form
a simple-minded collection. Apply Lemma~\ref{lem:recognition}
to the identity bimodule and take the inverse equivalence
$U_D$ as in the proof of Theorem~\ref{th:sp7local}. Its image
in the singularity category of bimodules is $B$. The complex
$X=kD\otimes U_D$, normalised as in that proof,
therefore carries the localised restrictions of all $V_i$
to inflations of all the simple $B$-modules up to shifts.

\begin{lem}\label{lem:sp5twist}
Let $h=2$ or $4$. Let $U_D$ be a splendid Rickard complex
as above, with $B$ in degree $0$ modulo projective bimodules
and only projective bimodules elsewhere, isomorphic to $B$
in the singularity category of bimodules. Let $X=kD\otimes U_D$
take the localisations at $D$ of a family of $L$-modules to
inflations of simple $B$-modules up to shifts, with every simple
occurring. Let $\gamma$ act on $L$-modules by an automorphism
of $\Cent_J(D)$ fixing $D$ setwise and an automorphism of $k$,
followed by tensoring with a linear character. If $\gamma$
preserves the set of isomorphism classes of the given modules
in the stable category, then applying $\gamma$ on both sides
fixes $X$ up to homotopy.
\end{lem}
\begin{proof}
After inner conjugation the automorphism may be assumed to preserve $H$.
Then $D'$ is preserved too, and the character is trivial on $P$.
Thus the image of $X$ is $kD\otimes U'$, where $U'$ is obtained
by applying the induced operation on $B$-modules on both sides
of $U_D$. Both complexes at $D$ have the stated
property for the same family. Let $T=U_D(U')^{-1}$. For every
simple $S_0$ of $B$, the restriction of $\operatorname{Inf}TS_0$
to $D$ is isomorphic to $k$ or its syzygy in the stable category.
Indeed choose a
module in the family whose image under $kD\otimes U'$ gives
$S_0$ up to inflation and shift, and consider its image under $X$.
Tensoring preserves the isomorphisms at $D$ by the proof of
Theorem~\ref{th:sp7local}. On restriction
to $D$, an inflated complex splits into shifts of its
cohomology with trivial action. Each shift of $k$ remains
indecomposable and nonzero in the stable category.
Thus $\sum_j\dim\HH^j(TS_0)=1$.

Consequently $T$ takes simples to shifted simples, distinct
by invertibility on the Grothendieck group. A nonzero
$\operatorname{Ext}^1$ between consecutive simples forces the
target shift to be at least the source shift. Going around the
cyclic quiver forces a common shift. The functor $T$ is
therefore a Morita equivalence up to this shift. Since $U_D$
and $U'$ applied to the regular module have cohomology in
the same degrees, the shift is zero. The resulting Morita
bimodule is indecomposable since $B$ is a block, and is
isomorphic to $B$ in the singularity category of bimodules.
Hence it is isomorphic to $B$ by Krull--Schmidt.
The chosen representatives of $U_D$
and $U'$ are homotopy equivalent by the proof of Lemma~\ref{lem:middle}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sp5local}]
Transport the choice at one line by conjugation. Automorphisms
of $J$ preserving that line and automorphisms of $k$ fix the
isomorphism classes of the indecomposable projective $B$-modules,
since $H$ acts faithfully on $D'$ with values in $\FF_5^\times$.
Thus they preserve $U_D$ by the argument using successive
mutations in Section~\ref{sec:sp7local},
even without invariance of $F(\Lambda)$. For the additional
operations compose with conjugation to fix the line and use
Lemma~\ref{lem:sp5twist}. This gives the required family in
Theorem~\ref{th:glue}. Tensoring with a linear character
$\lambda$ on both sides amounts to tensoring with
$\lambda\boxtimes\lambda^{-1}$ on $J\times J$. It preserves
the $5$-permutation bimodules with vertices which are graphs,
and changes neither the action of $P\times P$ nor that of
$\DD J$ on the Brauer construction at $\DD P$. At the lines
the Brauer constructions are tensored with the restrictions
of the same character, so $G$ is also
invariant by uniqueness in Theorem~\ref{th:glue}. The calculation in
the proof of Theorem~\ref{th:sp7local} uses only the normal
abelian Sylow subgroup, the point stabiliser and graphs of
restrictions of elements of $E$. Thus $GF$ satisfies the
restriction hypothesis used at the beginning of the proof,
independently of the common shift of the $V_i$. The conclusion
follows by Remark~\ref{rem:sp7localproduct}.
\end{proof}

\subsection{Automorphisms of the two algebras at \texorpdfstring{$5$}{5}}

\begin{lem}\label{lem:sp5auto}
For both groups $E=E_h$ of Section~\ref{sec:sp5local}, every
$k$-linear Morita self-equivalence of $A=k[P\rtimes E]$
fixing each simple module up to isomorphism fixes the isomorphism
class of each tilting complex of projectives. Let
$V=k\otimes_{\FF_5}P$, $\delta=\det V$, $W=\operatorname{Sym}^2 V$.
The simple modules and their permutations are as follows.
\begin{enumerate}
\item For $E_2$ let $\eta$ be a linear character of order $3$. Then
\[
      L_{i,j}=\delta^i\eta^j,\qquad V_{i,j}=V L_{i,j},
          \qquad W_i=W\delta^i,\qquad
           i\in\Z/2,\quad j\in\Z/3 .
\]
Every Morita self-equivalence acts by a common translation in
$i$ and a common permutation in $j$. Frobenius and
conjugation by any element of $E_4\setminus E_2$ each act by
$j\mapsto-j$, fixing $i$.
\item For $E_4$ let $X_0$ be the inflation of the simple of
dimension $2$ of $E_4/(Q\,\FF_5^\times)\simeq\mathfrak{S}_3$.
Then
\[
 \begin{array}{ll}
  L_i=\delta^i,\quad V_i=V\delta^i,\quad W_i=W\delta^i
                 & (i\in\Z/4),\\
  X_i=X_0\delta^i,\quad Y_i=V\otimes X_{i+1}
                 & (i\in\Z/2).
 \end{array}
\]
Every Morita self-equivalence acts by a common translation in
$i$, reduced modulo $2$ on the last two types. Frobenius
fixes all the simple modules up to isomorphism.
\end{enumerate}
\end{lem}
\begin{proof}
For $E_2=K\,\FF_5^\times$ use the simples of $K$ with a
character of the scalar matrices agreeing on $-1$.
Over $K$ the three characters of
$K/Q$, their products with $V$ and the single $W$ give all
simples. Indeed $V$ restricts irreducibly to $Q$ and $W$
restricts to the three nontrivial characters of $Q/\Zent(Q)$,
permuted transitively. The two choices of character on the
scalars are interchanged by $\delta$. This gives the stated
list. Frobenius inverts the characters of order $3$ and fixes
$V,W$ and the characters of the scalars. Conjugation by every
element of the other coset induces the same permutation.

For $E_4$ the first three types restrict irreducibly to $E_2$,
and each pair with indices $i,i+2$ gives the two extensions
differing by $\delta^2$. The last two types restrict to pairs
with the two nontrivial cubic characters, interchanged by the
other coset, so are irreducible. Here $\delta^2$ induces
the sign character of $\mathfrak{S}_3$, so tensoring by it
fixes $X_0$ up to isomorphism. The action of the scalars
distinguishes the indices modulo $2$ and the sum of the
squares of the degrees is $96$.
All these constructions for $E_4$ are over $\FF_5$.

As in Lemma~\ref{lem:spsevenauto} take primitive idempotents
in $kE$ to form a basic algebra with its induced grading.
The arrows from a simple $S$ go to the constituents of
$V\otimes S$. Indeed an $E$-equivariant section of
$\operatorname{rad}(kP)\to\operatorname{rad}(kP)/\operatorname{rad}^2(kP)$ induces an isomorphism between $kP$ and the
symmetric algebra on $V$ modulo the fifth powers of the
elements of $V$. In the skew group algebra and in its basic
algebra the relations in degree $2$ therefore come from
$\bigwedge^2 V$. From each $S$ there is one such relation, to
$\delta S$. In the multiplicity-free decompositions below every
path of length $2$ to $\delta S$ has nonzero coefficient in
this relation. Indeed for a nonzero projection $V\otimes S\to T$
the composite
\[
    \delta S\longrightarrow V\otimes V\otimes S
                  \longrightarrow V\otimes T
\]
is nonzero by adjunction using $V^\vee\simeq V\delta^{-1}$
from the alternating pairing.

In both quivers the following arrows give two disjoint trees
directed away from their roots. The other arrows are precisely
$T\to\delta S$ for each listed $S\to T$.
\[
\begin{array}{cl}
 E_2 & W_i\longrightarrow V_{i+1,j}\longrightarrow L_{i,j}
                                 \qquad(j\in\Z/3),\\
 E_4 & X_a\longrightarrow Y_{a+1}\longrightarrow W_i
                 \longrightarrow V_{i+1}\longrightarrow L_{i+2}
                          \qquad(i\equiv a\bmod2).
\end{array}
\]
For $E_2$ use $V\otimes V=\delta\oplus W$ and reciprocity.
For $E_4$ tensoring $Y_{a+1}$ with $V$ gives $X_{a+1}$ and
both extensions $W_a,W_{a+2}$. This follows on restriction
to $E_2$ and by invariance of the tensor product under
$\delta^2$. The rest again follows by reciprocity.

The vertices for linear characters are exactly those with one
outgoing arrow whose successor has two outgoing arrows. The
paths of length $2$ between such vertices recover translation
by $1$ in $i$. The linear characters determine their successors
and then the other successors of those
vertices, namely the $W_i$. In $E_2$ this forces the same
translation on each of the three pairs, with a common
permutation of the branches. In $E_4$ the other successors
of the $W_i$ besides $V_{i+1}$ give $Y_i$, and the remaining
vertices $X_i$ are then determined. This proves the assertions
about permutations.

Now take a Morita self-equivalence fixing each simple up to
isomorphism. On the basic algebra it is given by an automorphism.
Conjugation by a unit can make it fix each chosen
primitive idempotent. Modulo the square of the radical each
arrow is multiplied by a scalar. By rescaling at successive
vertices make these scalars $1$ on the listed arrows.
Tensoring with $\delta$ interchanges the two trees. Write
$b_a$ for the scalar on an arrow from tree $a$ to the root
of the other tree. The relation at the root of tree $a$
makes this independent of the choice of arrow. For a listed
arrow $R\to S$ compare the path
$S\to\delta R\to\delta S$ with each $S\to T\to\delta S$
for which $S\to T$ is listed. The relation at $S$ makes
the products of the two scalars equal. By induction every
arrow from tree $a$ to the other tree has scalar $b_a$.
Rescaling by a constant on each tree multiplies $b_0,b_1$
by reciprocal factors. Multiplication by $t\in k^\times$
on $V$, followed by rescaling by $t^{-d}$ at distance $d$
from each root, gives $b_0=b_1=t^2$. Hence every product
$b_0b_1$ occurs over $k$. Thus a connected group realises
all possible scalars. For an automorphism inducing the identity
on arrows modulo the square of the radical, conjugation by
these dilations on $V$ gives the identity at $t=0$, since
all correction terms have higher degree.
The tilting complexes are invariant by the argument with open
orbits in Lemma~\ref{lem:spsevenauto}.
\end{proof}

\subsection{Tilting complexes at \texorpdfstring{$5$}{5}}\label{sec:sp5ordinary}

Use the notation of Theorem~\ref{th:sp5local} and
Lemma~\ref{lem:sp5auto}. Let $D$ be a block with defect group
$P$. Suppose there is a splendid Morita equivalence from the
Brauer correspondent of $D$ to $A$. For each generator $\gamma_D$
of the group of pairs under consideration, preserving $P$ and $D$,
suppose that there is a corresponding automorphism $\gamma_A$
of $A$ given by a group automorphism and the same power of
Frobenius on $k$, possibly followed on modules by tensoring with
a linear character. Assume the Morita bimodule is invariant up
to isomorphism under the induced action on the Brauer correspondent
and this action on $A$ together. For tilting
complexes consider the sets of isomorphism classes of
indecomposable summands, without multiplicities.

\begin{thm}\label{th:sp5ordinary}
Suppose there are invariant basic tilting complexes
$\mathcal{T}_D,\mathcal{T}_A$ with isomorphic endomorphism
algebras over $k$. Choose such an isomorphism and write $U$
for the resulting standard equivalence from $D$ to $A$.
For each generator suppose
one of the following holds.
\begin{enumerate}
\item There is no tensoring with a character on $A$, and either
$h=4$ or $\gamma_A$ fixes every simple module up to isomorphism.
\item In the stable category $\gamma_D$ takes $U^{-1}(\lambda)$
to $U^{-1}(\gamma_A\lambda)$ up to isomorphism for all
$\lambda\in\Lambda$.
\item One has $h=2$ without tensoring with a character, and
some linear character $\lambda$ fixed by $\gamma_A$ has
$U^{-1}(\lambda)$ fixed by $\gamma_D$ up to isomorphism
in the stable category.
\end{enumerate}
Then there is a normalised splendid Rickard equivalence between
$D$ and its Brauer correspondent invariant under the $\gamma_D$.
Moreover, if the first condition holds for every generator, the
existence of the two tilting complexes is necessary and sufficient, and
$\mathcal{T}_D$ may be taken to be a basic projective generator in degree $0$.
\end{thm}
\begin{proof}
Fix a maximal Brauer pair $(P,e)$ for $D$. For the gluing
one may adjoin conjugations by elements of the normaliser
and use the stabiliser of $e$ as in Section~\ref{sec:reduction}.
Indeed the normaliser acts transitively on the choices of $e$,
and inner automorphisms preserve the isomorphism class of
a bimodule complex. At each line use the equivalence for the quotient of the
centraliser by that line, where the defect group is cyclic.
Lift by Lemma~\ref{lem:centrallift}, with the normalisation at $P$. As in Section~\ref{sec:cyclic} under
\emph{Cyclic defect groups}, choose the equivalence at one
line in each orbit invariant under its stabiliser, and
transport it to the other lines. Compatibility at $P$ is
automatic by normalisation. By Theorem~\ref{th:glue}
and Proposition~\ref{prop:diff} followed by the given Morita
equivalence, there is an invariant stable equivalence $\Phi$
of Morita type from $D$ to $A$.
Apply Theorem~\ref{th:sp5local} to $F=\Phi U^{-1}$, using
the stable equivalence of Morita type induced by $U^{-1}$
as in Lemma~\ref{lem:recognition}. For a generator involving
tensoring with a character, the second condition ensures
invariance of $F(\Lambda)$ as a set. Thus it is possible to choose
$G$ invariant under all the automorphisms. With the shifts included,
\[
                 GF=M,\qquad G\Phi=MU
\]
in the singularity categories of bimodules, where $M$ is a
shift of a Morita equivalence of $A$. The second equality
follows from Remark~\ref{rem:sp7localproduct} applied to the
product of the complexes in the additive quotient.

The permutation of simples by $M$, after removing its shift,
commutes with each $\gamma_A$. In the first case this follows
from Lemma~\ref{lem:sp5auto}, since for $h=4$ even the
permutations induced by semilinear automorphisms are translations
after composition with the inverse power of Frobenius. In the second case,
invariance of $G\Phi$ and the hypothesis on $U^{-1}$ give
commutation on the linear characters. These determine the
entire permutation. Here isomorphic images in the stable
category imply isomorphic simples, and the shift cancels.
In the third case it suffices to consider $j\mapsto-j$ on
the indices modulo $3$.
Indeed a group automorphism acts on $P$ by a matrix normalising
$E_2$. This matrix normalises $[E_2,E_2]=Q$, hence belongs to
$E_4$. The action on the complement agrees up to inner
conjugacy by Schur--Zassenhaus. The given linear character
and its image under $M$ after removal of the shift are both
fixed by this transposition,
so the permutation of the three branches fixes $j=0$ and
commutes with it.

Consequently $M^{-1}\via{\gamma_A}{M}$ fixes every simple
and hence every tilting summand by Lemma~\ref{lem:sp5auto}.
For the product of the complexes giving $G$ and $\Phi$
this verifies all three hypotheses of
Lemma~\ref{lem:planecomparison}. The required normalised splendid
equivalence follows. Conversely, compose such an invariant
equivalence with the given Morita equivalence. A basic
projective generator of $D$ in degree $0$ and its image give
the required invariant tilting complexes.
\end{proof}

\begin{lem}\label{lem:sp5ordinarylabels}
Suppose the hypotheses on the two tilting complexes in
Theorem~\ref{th:sp5ordinary} hold. Then a generator satisfies
the second condition there in either of the following cases.
\begin{enumerate}
\item The algebra isomorphism intertwines the permutations of the
tilting summands and $\mathcal{T}_A$ is constructed from projectives
by shifts, mutations, tilting complexes in two consecutive degrees
and extensions of tilting complexes from corners as in
Section~\ref{ap:lifting:complete} of Appendix~\ref{app:lifting},
where the tilting complexes on the corners are themselves
obtained from projectives by operations of these kinds.
\item On the common endomorphism algebra the composite of one
induced semilinear automorphism with the inverse of the other belongs to the identity
component of the automorphism group.
\end{enumerate}
\end{lem}
\begin{proof}
In the first case the $k$-linear standard equivalence
$\via{\gamma}{U}U^{-1}$ fixes the summands of $\mathcal{T}_A$
individually. Thus in the category where these summands
correspond to the indecomposable projectives it acts by a
Morita equivalence, by evaluation on the regular module.
Recover the preceding summands one step at a time.
Undo a left mutation by a right mutation and conversely.
After a change given by a tilting complex in degrees $-1,0$,
the previous summands have cohomology in degrees $0,1$
by applying Hom from the new tilting complex.
Their minimal complexes of projectives
are concentrated in these degrees, since a nonzero extreme term survives in cohomology
by minimality, using the socle at the lower end and the head at
the upper end. The differentials with the given terms have
open orbits as in the proof of Lemma~\ref{lem:alstep}, so the
summands are fixed.

For an extension from a corner, first recover the summands
corresponding to the corner inside their thick subcategory by
reversing the changes on the corner. In the quotient by this
subcategory the remaining new summands are isomorphic to the
old ones. Before the extension these other summands admit no
maps from nonzero shifts of the summands of the corner and
have no direct summands in their additive closure. This
determines them by the argument in Lemma~\ref{lem:alstep}.
Indeed the differences from the identity on lifting inverse
maps factor through the summands of the corner and are radical.
Thus the functor fixes the original projectives in degree $0$.
In the second case apply the argument with open orbits in
Lemma~\ref{lem:spsevenauto} to their images over the common
endomorphism algebra to obtain the same conclusion.
Morphisms from projectives and
their shifts then show that each simple in degree $0$ is fixed, even
before taking its image in the stable category.
\end{proof}

\subsection{Applications to the Fischer groups, the Baby Monster and the Monster}

In the notation of Sections~\ref{sec:fi5} and~\ref{sec:bm5},
write $F=\mathrm{Fi}_{24}'$ and $J_0=\mathrm{Fi}_{23}$.
Distinguish invariance under the pairs in
$\mathcal{A}(G,b,P)$ from invariance under the powers of
Frobenius that preserve $b$ and act without a group automorphism.

\begin{prop}\label{prop:sp5ordinarylist}
For the following blocks, \eqref{eq:strong} is equivalent to
the existence of the two invariant tilting complexes of
Theorem~\ref{th:sp5ordinary} for $h=4$ with isomorphic
endomorphism algebras over $k$.
\[
\begin{gathered}
 \mathrm{Fi}_{22}[1],\qquad 3.\mathrm{Fi}_{22}[39,40],
 \qquad J_0[1,2],\qquad F[1,3],\qquad 3.F[45,46],\\
 \mathbb{B}[2,8],\qquad\mathbb{M}[4].
\end{gathered}
\]
On $A$ one need only take the corresponding power of Frobenius.
For $2.\mathrm{Fi}_{22}[39]$ and $6.\mathrm{Fi}_{22}[107,108]$
the equivalence of the two conditions holds when on both
sides invariance is required only under powers of Frobenius
preserving the given block.
\end{prop}
\begin{proof}
Every subgroup of order $96$ in $\mathrm{GL}_2(5)$ is
conjugate to $E_4$, by the proof of Proposition~\ref{bf:main}
under \emph{The normalisers}. Use the descriptions of
normalisers and centralisers in Sections~\ref{sec:fi5orth}
and~\ref{sec:fi5res}.

For $m.\mathrm{Fi}_{22}$ the normaliser is the direct product
of the central $C_m$ with $\Norm_{H_2}(P)\simeq P\rtimes E_4$.
Take the summand for the specified character of $C_m$.
The outer representative centralising $H_2$ modulo $C_m$
adds a homomorphism $H_2\to C_m$ in the central coordinate.
Its action on $C_m$ itself, together with the given power of
Frobenius, preserves the chosen character. The homomorphism
is trivial for odd $m$ since $H_2^{\mathrm{ab}}=C_2$. For even
$m$ it may give a sign, so the assertion is made only for
the action of Frobenius. In $J_0$,
$\Norm_{J_0}(P)\le \Cent_{J_0}(z)=2.\mathrm{Fi}_{22}$. The two
blocks of $J_0$ correspond to the two characters of $C_2$.
All automorphisms of $J_0$ are inner.

For $F$ the centraliser is $P\times\mathfrak{A}_4$.
The simple modules of $\mathfrak{A}_4$ corresponding to
the roots of blocks $1$ and $3$ are the trivial module and the
simple module of dimension $3$, respectively. Both extend to
$\Norm_{\Aut(F)}(P)$ via conjugation on $\mathfrak{A}_4$.
For the second use the subspace of $\FF_5^4$ on which the
sum of the coordinates is zero, with
$\mathfrak{S}_4=\Aut(\mathfrak{A}_4)$ permuting the coordinates,
and extend scalars to $k$. The outer transposition centralises
$J_0$, hence $P$, and acts trivially on
$\Norm_F(P)/\mathfrak{A}_4$, since $\Norm_{J_0}(P)$ maps onto this
quotient. Its action on the matrix algebra is inner.

For $3.F[45,46]$ let $\lambda$ be the central character of
order $3$. The module of $C_3\times\mathfrak{A}_4$ is now
the tensor product of $\lambda$ with the same module of
dimension $3$. In the factor $J_0$ of the inverse image
$C_3\times J_0$ take the complement $P\rtimes E_4$ to
$\langle z\rangle$ in $\Norm_{J_0}(P)$. It complements
$C_3\times\mathfrak{A}_4$ in the normaliser and centralises
the involution $z$ of $\Cent_{J_0}(P)$. On the module of dimension
$3$ the $z$-fixed space is a line. Normalise the intertwiners of the
complement to be the identity on this line. They exist by
invariance of the root and multiply by uniqueness, so give
an extension. The product of the outer automorphism and
Frobenius fixes $\lambda$ and preserves this normalisation.
Indeed the lift of the outer automorphism centralises the
perfect copy of $J_0$ and thus fixes the complement
elementwise.

For $\mathbb{B}$ use \cite[Table~2 and Lemma~5.2(b)]{AW04}.
The normaliser is $(P\rtimes E_4)\times\mathfrak{S}_5$.
The two roots on the second factor have defect $0$ and are
both fixed by Frobenius, as all ordinary characters there are
rational. For $\mathbb{M}$ use
\cite[Table~1, Lemma~4.3(d) and Theorem~6.1, Case~4]{AW10}.
The centraliser is $P\times K_1$ with
$K_1=\mathrm{PSU}_3(5)$, and the quotient of the normaliser
by $K_1$ is $P\rtimes E_4$, by its order and faithful
action modulo the centraliser. The corresponding block of
$K_1$ contains only the Steinberg character of degree $125$,
the unique character of defect $0$ by \cite{CTblLib,GAP}.
Its reduction extends by conjugation on the kernel of the
augmentation map for the permutation module on the $126$
Sylow $5$-subgroups of $K_1$. Indeed these correspond to
the isotropic points of the unitary plane, the building of
rank $1$. This extension is defined over $\FF_5$.
Both sporadic groups have trivial
outer automorphism group \cite{Atlas85}.

In each case let $K_1$ denote the kernel of the epimorphism
$\Norm_G(P)\to P\rtimes E_4$, $V$ the simple $kK_1$-module
of defect $0$ and $\widehat V$ its extension. If $e_V$ denotes
the corresponding block idempotent, the coset decomposition
gives an isomorphism
\[
 k\Norm_G(P)e_V\xrightarrow{\ \sim\ }\End_k(V)\otimes_k A,
 \qquad e_Vg\longmapsto\widehat V(g)\otimes gK_1.
\]
The corresponding Morita equivalence is splendid. Indeed
$P$ acts trivially on $\widehat V$ in each construction.
For $R\in\operatorname{Syl}_5(K_1)$ the group $P\times R$
is Sylow in $\Norm_G(P)$, and $V|_R$ is free by projectivity.
Take a basis permuted freely by $R$ and the group basis of
$A$. On their tensor product the stabilisers under
$(P\times R)\times P$ are graphs of elements of $E_4$
in $P\times P$. The extensions just constructed are preserved
up to isomorphism under the indicated actions. Inner
automorphisms also preserve the isomorphism class of the
bimodule. Now apply Theorem~\ref{th:sp5ordinary}.
\end{proof}

\begin{cor}\label{cor:sp5ordinarybaby}
Suppose that the equivalence in \eqref{eq:strong} can be
chosen invariant under Frobenius for $J_0[2]$, respectively
for $\mathrm{Fi}_{22}[1]$.
Then \eqref{eq:strong} holds for $\mathbb{B}[8]$, respectively
$\mathbb{B}[2]$.

If \eqref{eq:strong} holds for $\mathbb{B}[2]$, then to prove
it for $\mathbb{M}[4]$ it suffices to give tilting complexes for
the two blocks, with isomorphic endomorphism algebras and
all indecomposable summands invariant under Frobenius.
\end{cor}
\begin{proof}
The equivalence in \eqref{eq:strong} followed by the Morita
equivalence for the normaliser takes the tilting complex of
the first block to one over $A$, preserving invariance under
Frobenius. For the first two assertions take the tilting complexes
constructed in the proof of Proposition~\ref{bf:main}(i), under
\emph{The endomorphism algebras}. Use the table there, with
left mutation at the complement of each indicated set.
For $J_0[2]$ and $\mathbb{B}[8]$ this gives dimension $203$,
with no mutation for $\mathbb{B}[8]$. For $\mathbb{B}[2]$
and $\mathrm{Fi}_{22}[1]$ it gives dimension $340$.
In that proof the isomorphism between the first two resulting
algebras and the anti-isomorphism between the last two are
obtained by comparing products in $112$ and $212$ nonzero
corners, respectively. For the principal block of $\mathrm{Fi}_{22}$,
duality on projectives followed by group inversion replaces
the algebra by its opposite. The simple modules of the four
blocks are fixed by Frobenius by Section~\ref{sec:bm5}
under \emph{The stable equivalences and Frobenius}, so the
indecomposable summands remain invariant at each mutation.
Now Proposition~\ref{prop:sp5ordinarylist} applies, as it does
also to the pair $\mathbb{B}[2],\mathbb{M}[4]$.
\end{proof}

For the action of Frobenius the same argument applies to
the algebras of dimension $206$ obtained for $F[3]$ and
$J_0[2]$ in Section~\ref{spfi:sec} under
\emph{The simple Fischer group of largest order}.
Proposition~\ref{prop:fi5third} has already been proved
directly. In each application of Theorem~\ref{th:sp5ordinary}
the isomorphism must concern the endomorphism algebras of the
whole tilting complexes.

\subsection{The action on the characters of order \texorpdfstring{$3$}{3}}

\begin{prop}\label{prop:sp5ordinaryheld}
To prove \eqref{eq:strong} for $\mathrm{He}[1]$ it suffices to
give a basic tilting complex over $A$ for $h=2$, constructed
as in Lemma~\ref{lem:sp5ordinarylabels}\textup{(1)}
and invariant under Frobenius and the outer automorphism, whose
endomorphism algebra is isomorphic to that of a basic projective
generator of $\mathrm{He}[1]$. There is no further condition on
the isomorphism.
\end{prop}
\begin{proof}
By Section~\ref{sec:he5} and Lemma~\ref{lem:sp5auto},
both Frobenius and the outer automorphism invert the characters
of order $3$ and hence act on the simple $A$-modules by four
transpositions. Each gives the same cycle type on the
summands of the tilting complex. Indeed the two bases of
the Grothendieck group of perfect complexes give conjugate
permutation matrices for each action.

Only one simultaneous permutation of the rows and columns
of the Cartan matrix of the Held block preserves the matrix
and moves eight indices. Both operations act in this way on
the indecomposable projectives. Numbering the Brauer characters
of the block from $1$ to $14$ in the order of \cite{CTblLib,GAP}
gives
\[
                  (2\,3)(5\,6)(7\,8)(9\,10).
\]
To see this, let $D$ be the decomposition matrix obtained
from \texttt{He} modulo $5$ by restricting to block $1$
and omitting zero columns, and set $C=D^{\mathrm{t}}D$. Partition
the indices according to the multisets of entries in the
corresponding rows of $C$. Refine the partition by comparing,
for each part $J$, the multisets $(C_{ij})_{j\in J}$ in
these rows. After five refinements the only parts of size
greater than one are $\{2,3\},\{5,6\},\{7,8\},\{9,10\}$.
Of the $16$ products of the corresponding transpositions
exactly those in which the first and fourth occur together
or neither occurs preserve $C$. The fifth power map on
$5$-regular classes and the exchanges in the fibres of size
$2$ of the fusion into \texttt{He.2} give the two permutations
of the Brauer characters. Every algebra isomorphism induces a permutation taking one Cartan matrix to the other, so by uniqueness
it intertwines the permutations of the summands.
Apply Lemma~\ref{lem:sp5ordinarylabels}\textup{(1)} and
Theorem~\ref{th:sp5ordinary}.
\end{proof}

For $F[2]$ either of the two nontrivial linear characters of
$\mathfrak{A}_4$ defines a full idempotent in the block of the
normaliser. By Sections~\ref{gr:17.7.7} and~\ref{sec:fi5res},
the inertia subgroup modulo the normal Klein four subgroup is
$C_3\times \Norm_{H_3^+}(P)\simeq C_3\times(P\rtimes E_2)$.
Indeed $E_2$ is the unique subgroup of index $2$ in $E_4$.
Taking the summand for the chosen character gives $A$ for
$h=2$. The Morita equivalence is splendid since the two cosets
permute the two characters and, on restriction to the Sylow
subgroups, the stabilisers of the corresponding basis elements
are graphs. Use the representatives $(1,u)$ and $(s,u)$ of
Section~\ref{sec:fi5res} under \emph{The block of inertial index $48$}.
The outer automorphism acts by conjugation by the image of $u$
in $E_4\setminus E_2$. Frobenius exchanges the two idempotents,
so compose it with conjugation by $(s,u)$ to recover the
chosen one. The resulting action combines conjugation by $u$
with Frobenius on $A$ and fixes all simple modules by
Lemma~\ref{lem:sp5auto}. Thus for invariance under Frobenius
alone it suffices to give two tilting complexes as above.
For the outer automorphism one can use the condition on
a fixed linear character in Theorem~\ref{th:sp5ordinary} or
Lemma~\ref{lem:sp5ordinarylabels}.

For $2.\mathrm{Fi}_{22}[39]$ consider the outer automorphism,
and for $6.\mathrm{Fi}_{22}[107,108]$ its product with
Frobenius. If the action on $A$ involves tensoring with the
sign character, apply the second condition of
Theorem~\ref{th:sp5ordinary}, on all the linear characters.
Consider a basic projective generator for the group
block and an invariant tilting complex over $A$ constructed
as in Lemma~\ref{lem:sp5ordinarylabels}\textup{(1)}, with
isomorphic endomorphism algebras.
The sign acts by six transpositions on the summands, since it
acts on the original labels by translation by $2$ in the
notation of Lemma~\ref{lem:sp5auto}. For
$6.\mathrm{Fi}_{22}[107]$ and its Frobenius conjugate
$108$ the permutations necessarily correspond. For
$2.\mathrm{Fi}_{22}[39]$ it suffices to check whether the
two summands corresponding to the Brauer characters $63,64$ are
exchanged.

Indeed, applying the calculation with the Cartan matrix in
Proposition~\ref{prop:sp5ordinaryheld} gives the following
numbers. Here $d$ counts the permutations preserving each part
after five refinements, $a$ counts those preserving the matrix
and $b$ counts those among the latter of cycle type $2^6 1^4$.
\[
\begin{array}{l|rrr}
  &d&a&b\\ \hline
  \texttt{6.Fi22},107&768&4&1\\
  \texttt{2.Fi22},39&384&8&2
\end{array}
\]
In the second row the two possible permutations agree outside
$63,64,65,66$ and act there by $(63\,64)(65\,66)$ and
$(63\,65)(64\,66)$. Compare with the actual permutations
in Section~\ref{sec:fi5orth}. Frobenius on block $39$ and its
square on blocks $107,108$ fix all the summands on either side.
Even without the assumption on the construction of the complexes,
a standard derived equivalence commuting with the specified
automorphisms and powers of Frobenius suffices. Take a basic
projective generator and its image. Equivariance gives the
second condition of Theorem~\ref{th:sp5ordinary}.

\subsection{Three projective characters of the Baby Monster}

\begin{prop}\label{prop:bbshort}
Write $[h_1,\ldots,h_r]$ for the sum of the ordinary irreducible
characters with these indices in \cite{CTblLib,GAP}. The following
conditions suffice to determine the respective decomposition
matrices and the basic algebras used in the proof of
Corollary~\ref{cor:sp5ordinarybaby}. The conditions for each block
are sufficient for that block alone.

For $\mathbb{B}[2]$ suppose that the two characters
\[
\begin{split}
 &[5,14,18,32,32,40,56,81,97,105,115,151,151,151,153,153,159,159],\\
 &[9,54,130,151,177]
\end{split}
\]
are projective. For $\mathbb{B}[8]$ suppose that the character
\[
\begin{split}
 &[29,64,64,67,67,67,74,80,80,82,92,101,101,101]\\
 &\qquad{}+[109,109,109,109,134,136,136,136,136,162,162,176]
\end{split}
\]
is projective. For each of the three characters it suffices that some
positive multiple be projective.
\end{prop}

\begin{proof}
Start with the following possible columns $C_i$ of the
decomposition matrices. Each has entry $1$ on the indicated set
and zero elsewhere. Let $D=(C_1,\ldots,C_{16})$.
\[
\begin{array}{c|l|l}
i&\mathbb{B}[2]&\mathbb{B}[8]\\ \hline
1&151,153,159,177&156,162,176\\
2&135,151,177&134,136,176\\
3&130,135,144,177&92,109,162\\
4&115,144,159,177&85,91,134,156,176\\
5&105,130,153,177&80,91,134\\
6&97,115,159&74,82,92,109\\
7&93,135,144&64,67,80,134,136\\
8&81,97,153,159&55,82,92\\
9&56,93,115,144&101,109,136,162,176\\
10&54,105,130&82,101,109\\
11&40,81,97&67,101,136\\
12&5,40,97,151,159&67,80\\
13&14,56,115,151,159&29,64,74,109,136\\
14&32,81,105,153&44,85,91\\
15&18,32,151,153&34,55,92,156,162\\
16&9,54,130,151,177&27,34,85,156
\end{array}
\]
The three characters in the statement are, in order, $C_{12}+C_{13}+C_{14}+C_{15}$,
$C_{16}$ and $C_3+C_7+C_9+C_{10}+C_{11}+C_{12}+C_{13}$.

\emph{Projective characters obtained by induction and tensor products.}
Use the ordinary tables and fusions of \cite{CTblLib,GAP}.
Induce all characters of defect $0$ of the three subgroups
\[
  2^{1+22}.\mathrm{Co}_2,\qquad
  2^{9+16}.\mathrm{Sp}_8(2),\qquad 2.{}^2E_6(2).2 .
\]
Also tensor each character of defect $0$ of $\mathbb{B}$ with
each of its first twelve ordinary irreducible characters.
Project to the block and take the distinct nonzero characters
for which the sum of the multiplicities is less than $4000$.
For block $8$ also project the permutation character on the
cosets of $\mathrm{Th}$, giving $C_{16}$. The fusion of classes
from $\mathrm{Th}$ misses $5A$, whereas every nonidentity
element of the defect group is in $5A$. A vertex must lie up
to conjugacy both in the defect group and in $\mathrm{Th}$,
so all summands in this block are projective.

There are sixteen simple modules, as seen from the rank on the $5$-regular
classes. In both cases $D$ has a unimodular minor of size $16$.
Each of the preceding projective characters is $Dq$ with $q$
integral, and sixteen of the $q$ form a unimodular matrix.
Thus each $C_i$ is an integral combination of projective
characters. Conversely the $C_i$ span the space of projective
characters over $\mathbb{Q}$ by rank, and the unimodular minor
of $D$ gives integral coefficients for every projective
character. Hence the $C_i$ form a $\mathbb{Z}$-basis of
the group of virtual projective characters. In particular the
three characters in the statement belong to this group.
If a positive multiple of any of them is projective, then its
coefficients in the basis of projective indecomposable characters
are nonnegative and the character itself is projective.

\emph{Determining the columns.}
For each block include the characters in the statement among the
$Dq$. Let $Dx$ be the character of a projective indecomposable
module. Let $y_i$ be its coefficient in $C_i$ in the basis
of projective indecomposable characters, equivalently the
pairing of $C_i$ with the corresponding simple Brauer character.
Thus $x,y$ are integral and $x\cdot y=1$.
For each $Dq$,
\[
     q\cdot y\ge0,\qquad (q\cdot y)Dx\le Dq
\]
componentwise, since $q\cdot y$ is the multiplicity of $Dx$
in $Dq$. Choose sixteen independent rows $D_h$. At least one
of the corresponding ordinary characters contains the simple
module on reduction, since $Dx\ne0$. For each such possible
row enumerate $y$ using $0\le q\cdot y\le D_h q$ on sixteen
independent characters $Dq$. Discard $y=0$ and any $y$ with
some $q\cdot y<0$. For each remaining $y$ set
\[
   b_l=\min_{q\cdot y>0}
       \left\lfloor\frac{D_l q}{q\cdot y}\right\rfloor .
\]
Enumerate $x$ by $0\le D_l x\le b_l$ on sixteen independent rows
and check the bounds on all rows and $x\cdot y=1$.
A projective indecomposable character cannot be supported on a
single ordinary character. Indeed $x$ is primitive since
$x\cdot y=1$, and so is $Dx$ since $D$ has a unimodular minor
of size $16$. No character in the block has degree divisible
by $|G|_5$. Each enumeration uses only the inverse of a
nonsingular integer matrix applied to vectors of integers in
the indicated ranges.
Choose sixteen pairs with $x\cdot y'=x'\cdot y=0$ for distinct
pairs $(x,y),(x',y')$. Subtract $(q\cdot y)D_lx$ from
$(D_lq)_{q,l}$ for each chosen pair. At each step choose a
positive remaining entry and try all pairs contributing to that
entry without making any entry negative. The sixteen pairs from
the decomposition matrix give zero remainder. The numbers are
\[
\begin{array}{c|rrr}
 &\text{characters $Dq$}&\text{pairs}&\text{sets of columns}\\ \hline
 \mathbb{B}[2]&241&354&1\\
 \mathbb{B}[8]&258&23&2
\end{array}
\]
The only alternative to $D$ replaces $C_7$ in block $8$ by
$C_7-C_{12}$.

\emph{Determining the orders.}
Use the argument under \emph{The two multiplications} in
the proof of Proposition~\ref{bf:main} also for the alternative
matrix, and the calculation under \emph{Multiplication in the three
basic algebras} in Section~\ref{spfi:sec} for the two Fischer
blocks. All ordinary characters in the four blocks are rational
by the tables. Their restrictions to the $5$-regular classes
span the space of Brauer characters, so all simple modules
are self-dual.
Over the Witt ring of an algebraically closed field of characteristic
$5$ the ordinary components split over its fraction field, since
they occur with multiplicity $1$ in projectives. On the basic
order the symmetrising form given by the coefficient of the
identity has coefficients $w_h/25$ on the matrix traces up to
a common unit, with $w_h=\chi_h(1)/(|G|_5/25)$ a unit.
For all five matrices the columns have multiplicity $1$ on their
supports and two distinct columns intersect in at most two
positions. Apply Lemma~\ref{lem:orderpair} and the calculation
with adjoints under \emph{The two multiplications} cited above.
If $a_{ijh}$ is the least valuation of the projection of
$\Hom(P_j,P_i)$
at a common constituent $h$, the difference
$g_{ij}=2-a_{ijh}-a_{jih}$ is $0$ for one common constituent
and is $0$ or $1$ for two, independently of $h$. On every triple
of columns with a common constituent the three differences sum
to zero modulo $2$. The zero solution is excluded by the centre
calculation there, since $1+\sum_i(|I_i|-1)>20$ also for the
alternative matrix, where $I_i$ is the support of $C_i$
after the indicated replacement. For the alternative matrix
the equations on these triples have rank $21$ in $21$
variables, excluding this matrix.

For the four remaining matrices the solution space has dimension
$1$ over $\FF_2$. For each pair with $g_{ij}=1$ take the
vector of exponents for the change of bases on the four
multiplicity spaces as in that proof. These vectors are
independent even modulo $2$. Thus the same normalisation of
the lattices applies, with $u_{ij}=1$ for $i<j$ and
$u_{ji}=-w_h/w_l$ in $k$ on the two coordinates $h,l$ in
increasing order.
The counts are
\[
\begin{array}{c|rrrr}
 &\text{variables}&\text{rank}&
   \text{pairs with $g_{ij}=1$}&\text{products}\\ \hline
 \mathbb{B}[2]&32&31&27&4122\\
 \mathbb{B}[8]&24&23&24&2821\\
 \mathrm{Fi}_{22}[1]&23&22&23&2878\\
 J_0[2]&24&23&24&2765
\end{array}
\]
To recover the multiplications, multiply basis
elements coordinate by coordinate, express the products
in the chosen bases of the lattices and reduce the
coefficients modulo $5$. These are the orders used in the
proof of Proposition~\ref{bf:main}(i). In particular the
columns $C_i$ are in the order used in the comparison of
endomorphism algebras in Corollary~\ref{cor:sp5ordinarybaby}.
\end{proof}

\subsection{The second Baby Monster block at \texorpdfstring{$5$}{5}}

\begin{prop}\label{prop:b2direct}
The sixteen projective indecomposable characters of
$\mathbb{B}[2]$ are the columns $C_i$ in
Proposition~\ref{prop:bbshort}. In particular the two characters
specified there for this block are projective.
\end{prop}

\begin{proof}
Use the projective characters obtained in the proof of
Proposition~\ref{bf:main}(i) under \emph{The projective covers
in $B_2$}. The twelve projectives used to form the corner
there have characters $C_i$ for $i=1,\ldots,11,13$.
The covers at $15,16$ have characters
$[18,32,151,153]$ and $[9,54,130,151,177]$. For the last two
columns the congruences on the valuations of the projections exclude
$[32,81,135,144]$ at $14$, leaving
\[
         P_{12}=C_{12}+bC_7,\qquad P_{14}=C_{14}+cC_3 .
\]
The calculation of the centre and the action on it of
derivations of the algebra under \emph{The last two columns}
gives $b=c=0$. Thus the two
characters in question are the sum of the columns at
$12,13,14,15$ and the column at $16$, respectively.
\end{proof}

\begin{cor}\label{cor:b2done}
The second block of $\mathbb{B}$ at $5$ satisfies
\eqref{eq:strong} for the whole stabiliser of the block
and its defect group.
\end{cor}
\begin{proof}
By Propositions~\ref{prop:bbshort} and~\ref{prop:b2direct}
the columns have the order used in
Corollary~\ref{cor:sp5ordinarybaby}. Apply that corollary
with Proposition~\ref{prop:fi22replay} for
$\mathrm{Fi}_{22}[1]$. All automorphisms of $\mathbb{B}$ are
inner.
\end{proof}

\subsection{The eighth Baby Monster block at \texorpdfstring{$5$}{5}}

\begin{prop}\label{prop:b8direct}
The sixteen projective indecomposable characters of
$\mathbb{B}[8]$ are the columns $C_i$ of
Proposition~\ref{prop:bbshort}. In particular the character
specified there for this block is projective.
\end{prop}

\begin{proof}
In the proof of Proposition~\ref{bf:main}(i) the first fifteen
projectives are numbered as in the table of the $P_i$ under
\emph{The third and fourth pairs}. The remaining character is
\[
           P_*=[67,101,136]+cP_2,\qquad 0\le c\le4 .
\]
There $c=0$ by the calculation with the resolution of $V_4^-$
and the endomorphism of $V_2^+$ of square zero. Reading the
sixteen columns in the order under \emph{The two multiplications}
gives $C_1,\ldots,C_{16}$, with $P_*=C_{11}$. Thus the sum of
seven columns at the start of the proof of
Proposition~\ref{prop:bbshort} is projective.
\end{proof}

\begin{cor}\label{cor:b8done}
The eighth block of $\mathbb{B}$ at $5$ satisfies
\eqref{eq:strong} for the whole stabiliser of the block
and its defect group.
\end{cor}
\begin{proof}
For $J_0[2]$ use Proposition~\ref{prop:fi5}, proved in this
case using Lemma~\ref{lem:fi22covers} for the double cover
and Proposition~\ref{prop:fi23second}.
In the ordering of Propositions~\ref{prop:bbshort}
and~\ref{prop:b8direct} apply Corollary~\ref{cor:sp5ordinarybaby}.
Again all automorphisms of $\mathbb{B}$ are inner.
\end{proof}

\subsection{Block \texorpdfstring{$4$}{4} of the Monster at \texorpdfstring{$5$}{5}}
\label{sec:m5verified}

\begin{prop}\label{prop:m5verified}
The three hypotheses of Proposition~\ref{prop:bm5m} hold.
In particular the stable equivalence of that proposition
lifts to a splendid Rickard equivalence invariant under
Frobenius, and $\mathbb{M}[4]$ satisfies \eqref{eq:strong}.
\end{prop}

\begin{proof}
Let $B_2=\mathbb{B}[2]$, $M_4=\mathbb{M}[4]$ and write $P$
for their common defect group as embedded in the calculation
cited here. Use the functor $\mathcal{F}:B_2\to M_4$ in the proof of
Proposition~\ref{bf:main}(ii), under \emph{The Monster}.
Its adjoint is the functor $X_M$ of Section~\ref{sec:bm5}
under \emph{The stable equivalences and Frobenius}.
Indeed, in each construction induction is from the block
of $2.\mathbb{B}$ over $B_2$ on which the central involution
acts trivially. On taking the Brauer quotient at $\Delta P$
and removing the regular $kP$ and matrix factors, the
character of the multiplicity space is the sum of the trivial character
and the irreducible character of degree $2$ of $\mathfrak{S}_3$,
inflated to the inertial quotient. In both cases one takes
the summand corresponding to the trivial character.
This determines the indecomposable $5$-permutation bimodule
with vertex $\Delta P$ up to isomorphism by
\cite[Theorem~3.2(3),(4)]{Broue85}.

The following calculations apply to this summand. Use the
numbering of Proposition~\ref{prop:b2direct} for the projectives
of $B_2$. Use the four pairs in the table immediately after
the calculation of $\mathcal{F}(\chi_5^\circ)$ under
\emph{The Monster} in Proposition~\ref{bf:main}(ii).
In each pair take the first character and the difference of
the second and the first on $5$-regular elements. The proof of
Proposition~\ref{bf:main}(ii) under \emph{The first difference
for the Monster} and Appendix~\ref{app:fiveres} under
\emph{The first characters in the four pairs} give the images
under $\mathcal{F}$ in this order. The corresponding indices
in $B_2$ are $12,11,16,10,13,9,15,14$.

The table of trivial source modules in Appendix~\ref{app:fiveres}
under \emph{The choice of extension at $p=5$} gives the
characters $[28,63]$ and $[67,79,140]$ of the lifts of $W_2^-$
and $W_2^+$, respectively. The proof of the full table under
\emph{The other four trivial source modules} uses the eight
pairs of simple modules just obtained. On the Baby Monster
side the lift of $V_2^+$ has character $[40,56,97,115]$ and
$V_2^+\iso\Omega^4 V_2^-$ in the stable category, with
$[9,54]$ for the lift of $V_2^-$. All three modules required
in \textup{(3)} have vertex of order $5$ and are self-dual
by the correspondence at that vertex.

For the next four simples use the table of layers in the
proof of Proposition~\ref{bf:main}(ii) under
\emph{The first difference for the Monster}. In the row of
the heart at $10$ one uses the character $[63,104,155]$ of
the projective cover at $63$ on the Monster side, determined in
Appendix~\ref{app:fiveres} using only the first eight pairs.
After subtraction of the constituents already accounted for,
the indices $7,5,3,2$ give the substitutions
\[
          (93,105,130,135)\longmapsto(92,104,155,161).
\]
The squared norms on either side are $3,5,5,9$. The adjunction
formula there applies to the lift of $\mathcal{F}$ itself. It
gives an endomorphism algebra of dimension $1$ on reduction,
hence simplicity by self-duality. Taking adjoints gives
\textup{(1)}.

The same proof gives the projective covers at $67,79$
with characters $[67,92,140,167]$ and $[79,140,151]$,
respectively. After omitting the twelve pairs, the four
remaining columns are
\[
       A_0+aA_2+bA_1,\qquad A_1+jA_3,\qquad A_2,\qquad A_3
\]
in the notation there. The calculation of the layers
$T/U/T$ and $T/V/T$ gives $a=b=j=0$. This is \textup{(2)}.
Apply Proposition~\ref{prop:bm5m} and Corollary~\ref{cor:b2done}.
\end{proof}

\subsection{The four blocks with inertial quotient of order \texorpdfstring{$72$}{72}}

Take $p=7$, $P=C_7^2$ and $A=k[P\rtimes E]$ with
$E=C_3\times\mathrm{SL}_2(3)$ acting as at the beginning of
this section.
Let $D$ be any one of the following block algebras, in the
numbering of \cite{CTblLib,GAP}.
\[
 \begin{array}{c|cccc}
   &2.F_4(2)[58]&\mathrm{Co}_1[1]&
       2.\mathrm{Co}_1[46]&\mathbb{B}[4]\\ \hline
 \text{correspondent}& A&A&A&\operatorname{Mat}_2(A)
 \end{array}
\]
For the Brauer correspondents use
Section~\ref{ff:seven} and Appendix~\ref{app:conway}
under \emph{The normalisers}.
For the double covers the central character has order $2$.
For the Baby Monster the centraliser is $P\times C_2^2$.
The normaliser interchanges the two linear characters of $C_2^2$
in the maximal Brauer pairs of the block. Take the idempotent
of $kC_2^2$ for one character. It is full in the correspondent,
and its corner gives $A$ by removing the character of the
direct factor $C_2^2$ of the stabiliser. These operations
are defined over $\FF_7$, so that
Frobenius acts on $A$ by its action on the coefficients.
For $2.F_4(2)$ the complement to the central involution
in the normaliser is unique since $P\rtimes E$ has no
quotient of order $2$. Thus the graph automorphism acts on
the same algebra of the normaliser as for the principal
block of $F_4(2)$. For the three sporadic blocks it suffices
to consider Frobenius since all automorphisms of
$\mathrm{Co}_1$ and $\mathbb{B}$ are inner \cite{Atlas85},
and the same holds for $2.\mathrm{Co}_1$ since a central
automorphism of this perfect group is trivial.

Compare two functors.
\begin{enumerate}
\item Fix a maximal Brauer pair $(P,e)$ and use its stabiliser
for gluing as in Section~\ref{sec:reduction}. It suffices to
do so since conjugation by an element of the normaliser can
bring the pair back and preserves the isomorphism class of
the bimodule complex. For each subgroup $Q$ of order $7$ of
$P$ take the normalised equivalence for the centralisers
modulo $Q$ and lift by Lemma~\ref{lem:centrallift}. Indeed the
defect groups in the quotient are cyclic of order $7$. By
Section~\ref{sec:cyclic} under \emph{Cyclic defect groups}
it is possible to take one choice per orbit invariant under the
stabiliser of $Q$. The only larger subgroup
of $P$ is $P$ itself, where normalisation gives compatibility.
Thus Theorem~\ref{th:glue} and Proposition~\ref{prop:diff}
give an invariant stable equivalence of Morita type from $D$
to its correspondent, using $M_n\dual$ in the notation there.
Compose with the Morita equivalence for the normaliser to
obtain $\Phi$ from $D$ to $A$.
\item Use a standard equivalence $U:D^b(D)\to D^b(A)$
through the principal block of $F_4(2)$. Here and below derived
categories are of left modules. Starting with the equivalence
from the principal block to $A$ in
Lemma~\ref{lem:fourtseven} below, transport the projectives
of each successive block using the mutations in
Section~\ref{ff:seven} and Appendix~\ref{app:conway}.
First reverse the $36$ mutations from the faithful block to
the principal block. Then use as needed the $9$, $6$ and $5$
mutations of the appendix, using inversion for the opposite
algebra after the six mutations. At each step precompose
with the standard equivalence from the new endomorphism
algebra. Rotating the triangles of the minimal approximations
undoes a left mutation by a right mutation at the new
summands, and conversely.
\end{enumerate}

Represent the composite $\Phi U^{-1}$ in the singularity
category of $A$-bimodules by a bimodule $M$ without projective
bimodule summands, as in the proof of Lemma~\ref{lem:recognition}.
Use $A$ itself for this step, before taking a basic algebra.
Allow a common shift of $U$ to account for the truncation
in the first step.

\begin{prop}\label{prop:spseven}
Suppose that the Brauer correspondent of $D$ is as above
and that the indicated mutations give the basic algebras of
the successive blocks, up to taking the opposite algebra as
specified. For $2.F_4(2)[58]$ suppose also that the isomorphism
after the $36$ mutations intertwines the actions of the graph
automorphism up to inner automorphisms. Then $D$
satisfies \eqref{eq:strong}.
\end{prop}
\begin{proof}
\emph{The action of Frobenius.}
For the principal block of $F_4(2)$ take the normalised
equivalence with $A$ of Lemma~\ref{lem:fourtseven} below,
whose proof is independent of this section. It is invariant
as a complex of bimodules under the graph automorphism and
Frobenius. Every indecomposable projective of this principal
block is fixed by Frobenius. Indeed in \cite{CTblLib,GAP} take
the $27$ ordinary characters of this block. The seventh power
map fixes each restriction to the $7$-regular classes. These
restrictions span the space of Brauer characters. Hence the
indecomposable summands of the initial tilting complex over
$A$ are individually fixed. This remains true at every
mutation by uniqueness of minimal approximations. A Morita
equivalence only renumbers the summands. In particular the
additive closure of $U(D)$ is invariant, independently of
whether the chosen algebra isomorphisms descend.

\emph{The stable equivalence.}
Apply Theorem~\ref{th:sp7local} to $M$ and let $G$ be the
stable equivalence given there. For $2.F_4(2)[58]$ the
sets of summands replaced by mutation are invariant under
the graph automorphism. By the hypothesis on the actions
on the resulting algebra and the argument at the end of
Section~\ref{ff:orders}, the complex of bimodules inducing
$U$ is invariant too. Thus $M$ is invariant up to projective
bimodule summands. Since the graph automorphism permutes the
nine linear characters, $G$ can be taken invariant as well.
In every case $G$ is invariant under Frobenius.

The restriction condition in Theorem~\ref{th:sp7three} now
holds for all nine linear characters, so $GM$ permutes the
simples up to a common shift. Consequently in the singularity
category of bimodules it is represented by a shift $V$ of a
Morita equivalence. Indeed undo the shift by a syzygy or
cosyzygy, remove projective bimodule summands and apply
\cite[Theorem~2.1(ii),(iii)]{hfLinck}.
If $\sigma$ denotes Frobenius, then
$V^{-1}\via{\sigma}{V}$ is a Morita self-equivalence fixing
all simples, since each simple of $A$ is fixed by $\sigma$.
By Lemma~\ref{lem:spsevenauto} it fixes $U(D)$. Thus the
additive closure of $VU(D)$ is invariant under Frobenius.

For $2.F_4(2)[58]$ and the graph automorphism $\tau$ the shifts in
$V^{-1}\via{\tau}{V}$ again cancel. This Morita equivalence
is the identity in the singularity category of bimodules
by invariance of $GM$. Thus it is isomorphic to the identity
as a Morita equivalence by Krull--Schmidt for the two
indecomposable nonprojective bimodules. Consequently $VU(D)$
is also invariant under the graph automorphism.

Thus the set of isomorphism classes of images of simples of
$D$ under $VU$ is invariant. Indeed $(VU)^{-1}\via{\gamma}{(VU)}$
and its inverse preserve the category of projectives in degree
$0$. They therefore preserve the category of modules, since
morphisms from projectives detect cohomology. In the stable
category these images are precisely those under $G\Phi$,
by cancellation of $U$ with $U^{-1}$ in the definition of $M$.

To obtain the complex in the additive quotient let $I$ denote
the Morita equivalence from the normaliser block to $A$.
It is splendid since it is obtained by taking the idempotent
for a linear character of a direct factor of order prime to
$7$ in its stabiliser. Its inverse is its dual.
Compose the complex of Theorem~\ref{th:glue} in the direction
from $D$ to its correspondent with the complex for $I^{-1}GI$.
The product is invariant under the required actions.
At $\Delta P$ the additional factor
induces the identity, since the Brauer construction of $G$
there is the identity and those of $I,I\dual$ cancel by the
Brauer tensor formula. Thus the product is normalised at
$\Delta P$ including the action of the normaliser. It remains
invertible modulo projective bimodules and its vertices are
among the required graphs.

Apply Proposition~\ref{prop:diff} to its dual. By
Remark~\ref{rem:sp7localproduct}, the images just obtained,
taken back by $I^{-1}$ and translated by a common shift,
represent the stable images under the dual of $M_n$ in that
proposition. They form an invariant simple-minded collection.
Proposition~\ref{prop:realize} now gives an invariant splendid
equivalence normalised at $\Delta P$.
\end{proof}

\subsection{The four endomorphism algebras}\label{sec:seven72orders}

This subsection proves the assertion about derivations used
in Section~\ref{ff:seven} and Appendix~\ref{app:conway}.
It uses only the stable equivalences, so applies before making
any of the mutations.

\begin{lem}\label{lem:seven72hh}
For the four blocks in Proposition~\ref{prop:spseven} and the principal
block of $F_4(2)$, the first Hochschild cohomology of the basic algebra
has dimension $6$ and acts faithfully on its centre.
\end{lem}
\begin{proof}
By the calculations of the normalisers in
Section~\ref{ff:seven} and Appendix~\ref{app:conway} the
block of the centraliser belonging to the chosen maximal
Brauer pair is local in each case. Use the construction of
$\Phi$ preceding Proposition~\ref{prop:spseven}, also for
the principal block of $F_4(2)$. For each $Q$ of order $7$ in
$P$ the blocks of the centralisers modulo $Q$ have cyclic
defect. Thus the normalised equivalences may be lifted by
Lemma~\ref{lem:centrallift} at each $Q$ and then apply
Theorem~\ref{th:glue} and Proposition~\ref{prop:diff} with
$Z=1$. Replacing shifts by syzygies
of the regular bimodule and composing with Morita equivalences
gives stable equivalences of Morita type with $A=k[P\rtimes E]$.

The action of $E$ here is that of Section~\ref{ff:seven}.
Lemma~\ref{ff:hh} gives $\dim_k\mathrm{HH}^1(A)=6$ and the
faithfulness of the action on the stable centre of $A$.
By Lemma~\ref{lem:stablehh} both assertions hold for each of
the five basic algebras. A derivation vanishing on the centre
acts trivially on the stable centre, which proves the lemma.
\end{proof}

\begin{prop}\label{prop:seven72orders}
The hypotheses of Proposition~\ref{prop:spseven} on the
Brauer correspondent, the mutations and the action of the
graph automorphism hold. In particular,
$2.F_4(2)[58]$, $\mathrm{Co}_1[1]$, $2.\mathrm{Co}_1[46]$ and
$\mathbb{B}[4]$ satisfy \eqref{eq:strong} at $7$.
\end{prop}

\begin{proof}
The normalisers are those of Section~\ref{ff:seven} and
Appendix~\ref{app:conway} under \emph{The normalisers}.
For $2.F_4(2)$ the complement to the central involution is
unique. Thus the graph automorphism acts in the same
way on the two local blocks, as observed above. To determine
the basic algebras use the orders as follows.
Lemma~\ref{lem:seven72hh}
gives the hypothesis on derivations in \eqref{ff:bound} and
in the exclusion of the repeated multiplicities for
$\mathbb{B}[4]$.

By Section~\ref{ff:seven} the $36$ mutations of the faithful
block of $2.F_4(2)$ give the basic order of rank $437$ of the
principal block of $F_4(2)$. For either correspondence of
vertices the isomorphism intertwines the graph automorphisms
up to inner automorphisms, as proved at the end of that
subsection.

Use now the three calculations in Appendix~\ref{app:conway}
under \emph{The principal Conway block}, \emph{The faithful
Conway block} and \emph{The last five mutations}. Starting
with $2.F_4(2)[58]$ they give successively
\[
\begin{array}{c|c|c}
 \text{number of mutations}&\text{block}&
    \text{dimension of the basic algebra}\\ \hline
 9&\mathrm{Co}_1[1]&303\\
 6&2.\mathrm{Co}_1[46]&367\\
 5&\mathbb{B}[4]&303 .
\end{array}
\]
In the first comparison the ordinary characters with their
signs, the valuations of the projections and the ratios of
the two coordinates on each line modulo $7$ determine the
multiplication. In the other two comparisons the maps on
arrows preserve the products of every two basis elements
which can be composed. The isomorphism after six mutations
is from the opposite algebra of the faithful block.
Precompose it with inversion, which preserves the block
and interchanges the projectives at $110$ and $111$,
fixing the others. For the last five mutations take the
numbering of the faithful block itself and the first choice
of bases in Appendix~\ref{app:conway} under
\emph{The faithful Conway block}. On left projectives the
mutations are $R,R,R,L,L$. Proposition~\ref{prop:spseven}
now proves the assertion.
\end{proof}

\section{The exceptional double cover of \texorpdfstring{$F_4(2)$}{F4(2)} at \texorpdfstring{$3$}{3} and \texorpdfstring{$5$}{5}}
\label{sec:f4exceptional}

Write $G=2.F_4(2)$, $Z=\langle z\rangle=\Zent(G)$ and
$\bar G=G/Z$. Use the ordinary and Brauer tables, block
numbers and fusions of \cite{CTblLib,GAP}. The group structures
and the outer automorphism group of order $2$ are as in \cite{Atlas85}.
The exceptional graph automorphism lifts uniquely to the
universal cover. Consider the faithful blocks at $3$ and $5$.
The faithful block of noncyclic defect at $7$ is included in
Proposition~\ref{prop:seven72orders}.

\subsection{The faithful blocks of noncyclic abelian defect at \texorpdfstring{$3$}{3}}

\begin{prop}\label{prop:f4coverthree}
At $3$ every faithful block of $G$ with abelian defect group
satisfies \eqref{eq:strong} for all automorphisms and powers of
Frobenius preserving the block.
\end{prop}
\begin{proof}
By Section~\ref{ff:three} the faithful blocks with
noncyclic abelian defect are $17,18$, interchanged by the graph
automorphism. For cyclic defect use Section~\ref{sec:cyclic}.
The third power map fixes the Brauer characters $68$ through
$77$, so Frobenius fixes both blocks. Thus it suffices to
treat block $b=17$ for the action of Frobenius.

Take the subgroup $H$ and block $c=89$ of
Section~\ref{ff:three}, with fusion \texttt{2.F4(2)M2}.
Use the ordinary and Brauer indices given there. The third power
map fixes the five Brauer characters of $c$ as well.
By the restriction calculation in that subsection $b\OO Gc$
and its dual induce stable equivalences of Morita type on reduction. Both
bimodules are direct summands of the regular bimodule
restricted to the corresponding product groups. They are
therefore $3$-permutation bimodules with vertices conjugate
to diagonal subgroups, and they are invariant under Frobenius.

By the two restriction and induction matrices there, projected
restriction and induction give inverse correspondences on the
four pairs of simples
\[
          (68,149),\quad(70,152),\quad(71,166),\quad(72,173).
\]
Pass to basic algebras and take the primitive idempotents
for $69,156$. Frobenius preserves the corresponding
projective modules up to isomorphism. Both corners are
isomorphic to $k[t]/(t^3)$.
In such an algebra the indecomposable nonprojectives are the
simple module and its first syzygy. In either case the image of the simple module in the stable
category of the corner lifts to a shift of the simple module,
invariant under the induced Frobenius.
Lemma~\ref{lem:jacorner} gives an invariant simple-minded
collection for restriction followed by block projection.
Corollary~\ref{cor:green}, as used in
Proposition~\ref{prop:bthree} for different groups, gives a
Frobenius-invariant splendid Rickard complex between the blocks.

Let $U=\Osub_2(H)$. By the calculation with character $216$
in Section~\ref{ff:three}, its restriction to $U$ has $36$
distinct linear constituents of multiplicity $1$. For the
inertia group $J$ of one of them, $J/U=\mathfrak{S}_8$ is
maximal in $H/U=\mathrm{Sp}_6(2)$ and the Clifford
correspondent is a linear extension of the constituent.

This extension has values in $\{\pm1\}$. Indeed character $216$
is rational, and Galois permutations of its constituents on
$U$ commute with the transitive $H$-action. Its point
stabiliser $J$ is self-normalising by maximality, so every
constituent is fixed. The corresponding isotypic subspace has dimension $1$,
so the linear extension is fixed too. Let $a$ be the
idempotent of $kU$ associated with the chosen constituent.
Then $ac$ is a full idempotent in $kHc$ by conjugacy.
Twisting by the inverse extension gives an isomorphism from
$ac\,kHc\,a$ to the principal block of $J/U$, since character $216$
gives the trivial module there.
The bimodule for this Morita equivalence is a $3$-permutation
bimodule. Before block projection it is induced from the
regular $J/U$-bimodule inflated on
the left and twisted by the extension. The twist is trivial
on $3$-groups and the inflation kernel is a $2$-group. Thus
the equivalence is splendid and Frobenius-invariant.

Apply Proposition~\ref{prop:a8green} to the principal block
of $\mathfrak{A}_8$. The principal block of $\mathfrak{S}_8$
covers this invariant block and $|\mathfrak{S}_8:\mathfrak{A}_8|=2$.
Hence Proposition~\ref{prop:up} gives \eqref{eq:strong} for
the principal block of $\mathfrak{S}_8$. All automorphisms
of $\mathfrak{S}_8$ are inner. Applying Lemma~\ref{lem:jatop}
to the composite equivalence proves the assertion for $b$.
The graph automorphism gives the assertion for block $18$.
\end{proof}

\subsection{The local actions at \texorpdfstring{$5$}{5}}

Let $L=\Omega_8^+(2)$ and $K=L\rtimes\mathfrak{S}_3$, with the
diagram action. Write $P$ for a Sylow $5$-subgroup, using
the same coordinates for the different groups as below.

\begin{lem}\label{lem:f4fivemodel}
The principal blocks of $\bar G$ and $K$ have normalised
splendid equivalences with their respective normaliser blocks,
invariant under Frobenius. For $\bar G$ one may also require
invariance under the graph automorphism and for $K$ under
tensoring on both sides with the sign character of $K/L$.
In both cases the Sylow normaliser
is $P\rtimes E$ with $P=C_5^2$ and $E$ of order $96$.
\end{lem}
\begin{proof}
In the simply connected split groups of types $\mathsf{D}_4,\mathsf{F}_4$ use
the rational torus with Weyl operator
\[
       w(x_1,x_2,x_3,x_4)=(-x_2,x_1,-x_4,x_3).
\]
Here the $\mathsf{D}_4$ roots are $\pm e_i\pm e_j$ and the additional
$\mathsf{F}_4$ roots are $\pm e_i$ and $(\pm e_1\pm e_2\pm e_3\pm e_4)/2$.
The rational groups are $L,\bar G$, since in the first case
the spin centre has trivial rational points. The torus gives
$P$ by $w^2=-1$, $\det(2w-1)=25$ and the group orders.
Modulo $5$ the corresponding subspace is $(a,2a,b,2b)$, the
kernel of $2w-1$. No root vanishes identically there. The
pointwise stabiliser of the plane even in $W(\mathsf{F}_4)$ is
trivial. Indeed the restrictions of the eight signed
coordinate vectors are distinct and the other short roots
involve both parameters. Thus the full algebraic centraliser
is the torus, since any other component would normalise its
identity component. Centralisers of subgroups of order $5$
are connected by Steinberg's theorem. The roots vanishing
on each line have
type $\mathsf{A}_1^2$ and $\mathsf{B}_2$, respectively. For a zero parameter
take the roots on its two coordinates. Otherwise the two
coordinate pairs have the same nonzero residues up to signs,
giving four long roots and, in $\mathsf{F}_4$, four half-sum roots.

The argument with chambers in
Corollary~\ref{cor:dlregular} applies. The real space used
there is the whole space since $w+w^{-1}=0$, and the regular
eigenvector can be taken as the projection of a regular real
vector to the $i$-eigenspace. The diagram automorphisms on $L$
and the exceptional isogeny on $\bar G$ commute with defining
Frobenius and are bijective on geometric points. For
\eqref{eq:dlorth} use Lemma~\ref{lem:finiteposition} as in
Corollary~\ref{cor:dlregular}. Indeed $w+w^{-1}=0$ on
the common cocharacter space and the regular chamber
vector works also in every connected centraliser.
Theorem~\ref{th:dlsplendid} gives the assertion for $L,\bar G$
with the indicated automorphisms and Frobenius.

In $W(\mathsf{D}_4)$ the centraliser of $w$ has order $16$. The two
signed cycles can be rotated independently and interchanged,
subject to the even sign condition. This gives
$|\Norm_L(P)/P|=16$ by the rational normaliser formula. The
Frattini argument gives $|\Norm_K(P)/P|=96$. Its action on the
torus is through the root automorphisms of $\mathsf{D}_4$, namely
$W(\mathsf{F}_4)$, and is faithful modulo the torus by the diagram
quotient. The pointwise calculation therefore gives $\Cent_K(P)=P$.
In particular the principal block is the unique block of full
defect by Brauer correspondence, so is fixed by the sign twist.
Apply Lemma~\ref{lem:jaup} to $L\lhd K$. Finally the action
of $\Norm_K(P)/P$ on the torus centralises $w$, since it commutes
with Frobenius. Thus $\Cent_{W(\mathsf{F}_4)}(w)$ has order at least $96$.
It is $\Norm_{\bar G}(P)/P$ by the same normaliser formula and
embeds as a $5'$-subgroup of $\mathrm{GL}_2(5)$, so has
order exactly $96$. Thus the two actions on $P$ agree.
\end{proof}

By the block table the only faithful block of $G$ of defect
at least two at $5$ is block $53$, denoted by $b$. It has
full defect, and $P$ lifts uniquely in the inverse image of
the torus. Let $A=k[P\rtimes E]$.

\begin{lem}\label{lem:f4fiveaction}
The Brauer correspondent of $b$ is isomorphic to $A$
by an isomorphism defined over $\FF_5$. Up to inner automorphisms the graph automorphism
acts on this algebra by the nontrivial quadratic character of
$E$, the restriction of the sign character from $K/L$.
\end{lem}
\begin{proof}
The two extensions can be described explicitly. The image
of $E$ modulo scalars in $\mathrm{PGL}_2(5)=\mathfrak{S}_5$
is $\mathfrak{S}_4$. Indeed $E$ contains all scalars by its
index $5$, and subgroups of index $5$ in $\mathfrak{S}_5$
are point stabilisers. Thus $E$ is self-normalising in
$\mathrm{GL}_2(5)$. It is transitive on the six lines since
the projective point stabiliser on the line set has order
$20$ in $\mathrm{PGL}_2(5)$, giving intersection of order at
most $4$. Scalars give transitivity on the nonzero vectors.
The stabiliser $H$ of a vector has order $4$ and by
triangularisation the determinant gives an isomorphism
$H\simeq\FF_5^\times$. The subgroup $E_1=E\cap\mathrm{SL}_2(5)$
maps onto $\mathfrak{A}_4$ with kernel $\{\pm1\}$. The
inverse image of the normal four-group is a quaternion group
$Q_8$ since $-1$ is the unique involution of $E_1$. Thus
$E_1=Q_8\rtimes C_3$, where $C_3$ permutes the three pairs
of generators cyclically. In particular $E_1$ has no
quotient of order $2$.

Every involution of $\bar G$ lifts to involutions. In the
table fusion $G\to\bar G$ each of $2A,2B,2C,2D$ has two
classes above it, both of order $2$. Choose a complement to
$P$ in $\Norm_G(P)$, necessarily containing $Z$, giving a
central extension $\widetilde E$ of $E$ by $Z$. The
involution assertion applies to this extension as well.
In the inverse image of $Q_8$ take $i,j$ lifting generators
of two distinct subgroups of order $4$. Then $i,j,ij$
have the same square above $-1$.
Indeed the square is independent of the lift and of
inversion, and an element of order $3$ permutes the three
subgroups cyclically and fixes both lifts of $-1$. Hence $i,j$ generate
a complement isomorphic to $Q_8$. There are four such
complements, differing by the four characters to $Z$.
An element of order $3$ normalising the inverse image
fixes at least one. This gives a complement over $E_1$,
unique since $E_1$ has no quotient of order $2$. It is
therefore normal in $\widetilde E$. A lift of a generator
of $H$ has order $4$ by the involution assertion. Together
these split the extension. Consequently
\[
             \Norm_G(P)=Z\times(P\rtimes E),\qquad \Cent_G(P)=Z\times P .
\]
Taking the negative character of $Z$ gives the asserted
isomorphism over $\FF_5$.

Choose a representative of the graph automorphism normalising
$P$. Since $E$ is self-normalising, it is possible to compose with an inner
automorphism so that the action on $P$ is trivial. The induced
action modulo $Z$ is then trivial on the quotient by $P$ by
faithfulness. Conjugating by $P$ so that the complement is
preserved makes the action modulo $Z$ trivial throughout.
Thus the action on $A$ is a twist by a character of $E$ of
order dividing two.

If this character were trivial, the resulting representative
$t$ in the extension $G^+=G\rtimes\langle\gamma\rangle$
by the graph involution would centralise $\Norm_G(P)$. Then
$t^2\in Z$, since $\Cent_P(E)=1$. Over the negative character
of $Z$ there would be two distinct blocks of
$\Cent_{G^+}(P)=P\times\langle Z,t\rangle$, both fixed by
$\Norm_{G^+}(P)$. But $b$ is still a single block idempotent
in $kG^+$. Indeed the quotient sign permutes its block
summands transitively, since each orbit sum belongs to
$kG$. Induction of ordinary character $99$ is irreducible and
fixed by sign, as restriction gives $99+100$ by the fusion
to $2.F_4(2).2$. Hence one summand is fixed. The Brauer
image of $b$ in $k\Cent_{G^+}(P)$ contains both blocks, contrary
to conjugacy of maximal pairs. This proves nontriviality.
The unique quadratic character is $\det^2$ by the description
of $E_1,H$. Sign from $K/L$ restricts nontrivially by the
Frattini argument, as required.
\end{proof}

\subsection{Restriction at \texorpdfstring{$5$}{5}}

Let $c$ denote the principal block of $K$.
Use the subgroup $\Omega_8^+(2).3.2$ of $\bar G$ with
the fusion of \texttt{O8+(2).3.2} in \cite{CTblLib,GAP}.
Write $S_i,T_j$ for the simples of $b,c$, respectively, in
increasing order of Brauer indices within the blocks.
The table gives the supports of the rows of the two
decomposition matrices in this numbering. All nonzero
entries are $1$. The first two columns give the ordinary
indices in the full tables.
\[
\begin{array}{rr|l|l}
 G&K&\text{support for }G&\text{support for }K\\ \hline
 96&1&1&1\\
 99&2&2&2\\
 100&3&3&3\\
 102&4&4&5\\
 111&5&1,2,5&4\\
 112&6&1,3,6&6\\
 119&12&2,5,9&2,3,8\\
 120&13&3,6,10&1,3,7\\
 123&28&4,11&5,6,10\\
 124&29&4,12&4,6,9\\
 130&37&7,9,11&2,8,12\\
 131&38&8,10,12&1,7,11\\
 148&39&5,9,11,14&3,7,8,13\\
 149&42&6,10,12,15&8,10,12,13\\
 152&43&1,5,13,14&7,9,11,13\\
 153&53&1,6,13,15&10,15,16\\
 154&54&7,8,16&9,14,16\\
 163&60&4,7,11,14,16&5,10,12,15\\
 164&61&4,8,12,15,16&4,9,11,14\\
 170&62&13,14,15,16&6,9,10,13,16
\end{array}
\]
These ordinary characters are rational. Since their restrictions
to the $5$-regular classes span the space of Brauer characters,
duality and Frobenius both fix the simple modules up to isomorphism.

\begin{lem}\label{lem:f4direct}
There is a splendid stable equivalence of Morita type
$\Phi$ from $kGb$ to $kKc$ intertwining the graph automorphism
with tensoring by the sign character and commuting with
Frobenius. It can be chosen to send $S_1,S_2,S_3,S_4$ to
$T_3,T_1,T_2,T_6$, respectively.
\end{lem}
\begin{proof}
The inverse image of $K$ in $G$ splits over $Z$.
Indeed the Schur multiplier of $L$ is a four-group on which
triality permutes the three nonidentity elements cyclically
\cite{Atlas85}. This action can also be read from the fusion
$2^2.\mathrm{O}_8^+(2).3.2\to \mathrm{O}_8^+(2).3.2$ in \cite{CTblLib,GAP},
where the kernel has classes of lengths $1$ and $3$.
Hence the restriction of the central extension to the
perfect group $L$ is split, with a unique complement, normal
in the inverse image of $K$. Modulo this complement the result is a
central extension of $\mathfrak{S}_3$ by $Z$. A diagram
involution has a lift of order $2$ by
Lemma~\ref{lem:f4fiveaction}, and the extension therefore
splits, using the unique subgroup of order $3$ over the
alternating group. This gives the required splitting over
$K$. The two choices of section differ by sign.

Fix such an embedding of $K$ and take $P$ in it. Then
$\Norm_G(P)=Z\times \Norm_K(P)$ by the orders already computed.
The claim is that restriction followed by block projection,
given by $c\,kG b$, is a stable equivalence of Morita type.
At $\DD P$ it gives the regular
$kP$ with negative central character on the $G$ side.
Consider a line $Q\le P$. The calculation in
Lemma~\ref{lem:f4fivemodel} gives
\[
 \Cent_{\bar G}(Q)=Q\times\mathfrak{S}_6 .
\]
Indeed the $\mathsf{B}_2$ factor gives $\mathrm{Sp}_4(2)$ and the
central torus has order $5$ on rational points. The
central isogeny has $2$-power kernel and gives an isomorphism
on rational points in characteristic $2$. The inverse image
is $\Cent_G(Q)$ by uniqueness of the lift of $Q$, and it splits
over $Z$. To see this on $\mathfrak{S}_6$, lift adjacent
transpositions to involutions. Lifts of disjoint
transpositions commute since their products lift involutions.
Adjust signs successively so that the product of each pair
of consecutive generators has order $3$. These
are the Coxeter relations.

In $L$ the two $\mathsf{A}_1$ factors are exchanged by Frobenius,
since the orthogonal action squares to $-1$, giving
$\Cent_L(Q)=Q\times\mathrm{SL}_2(4)$. Moreover
$\Cent_K(Q)=\Cent_L(Q) \Cent_{\Norm_K(P)}(Q)$ by Sylow conjugacy in $\Cent_L(Q)$.
The vector stabiliser of order $4$ in $E$ maps onto a
transposition in $K/L$. Indeed its generator has projective
order $4$ in $\mathfrak{S}_4$, and $\Norm_L(P)/P$ is the inverse
image of the normal four-group by its order and normality.
Consequently the image of $\Cent_K(Q)$ is $Q$ times a subgroup
of index $6$ in $\mathfrak{S}_6$. By the coset action this
inclusion is $\mathfrak{S}_5\le\mathfrak{S}_6$ up to
automorphism. Choose the splitting over $\mathfrak{S}_6$
to agree with that over $\mathfrak{S}_5$, possible since
the sign character restricts to the sign character.

At $\DD Q$ the Brauer construction therefore gives restriction
and projection between the principal blocks of
$\mathfrak{S}_6,\mathfrak{S}_5$, tensored with $kQ$ and with
the negative character of $Z$ on the $G$ side. Indeed each
centraliser has just one block of full defect over the chosen
central character, by the centraliser of its Sylow subgroup.
All subpairs here extend to maximal pairs in the centraliser
of $Q$ by abelianness. This restriction and projection is a
Morita equivalence. The ordinary degrees in table order for
the two principal blocks are $(1,1,16,9,9)$ and $(1,1,6,4,4)$,
with restriction
matrix the identity by branching. As in
Section~\ref{ff:three}, multiplication and
coefficient projection split off the regular blocks on the
two sides. The scalars on the trivial characters are $6,1/6$
and the character identities leave zero complements.

The vertices of both tensor products with the dual are
diagonal subgroups up to conjugacy. This follows from the
group biset and Burnside fusion on $P$ since the actions of
the normalisers agree. At each nonidentity diagonal the tensor formula
\cite[Theorems~6.5 and 6.7]{ar231210258} has one contributing
intermediate orbit, by the same fusion argument. The local
identities give exactly the dimensions of the Brauer quotients
of the regular blocks there. At $\DD P$ multiplication gives
the same quotients with the actions of the normalisers. The
vertex correspondence thus splits off the regular summands,
leaving only projectives. The summand of $c\,kGb$ with vertex
$\DD P$ is unique by its Brauer quotient there. At each
$\DD Q$ it already contributes by transitivity, and the
whole Brauer quotient there is indecomposable by the Morita
equivalence. Thus the other summands are projective.

Take this unique summand for $\Phi$. Frobenius preserves it.
The representative of the graph automorphism chosen in
Lemma~\ref{lem:f4fiveaction}, combined with the sign character
on $K$, preserves its Brauer quotient at $\DD P$. Indeed
the two signs cancel on $\DD \Norm_K(P)$ and there is no change
on the two centralisers. This proves invariance by the vertex
correspondence, even if the automorphism moves the subgroup.

The following character calculation determines the first
four images. Write $\chi_i,\theta_j$ for ordinary characters of
$G,K$ with their \emph{full} table indices. The norm of
$\chi_{96}$ on $K$ is $2$. For this calculation the squared
absolute values descend to $\bar G$, so one uses the table
fusion directly. By the degrees, its two constituents are
the character of degree $2$ and one of the two of degree
$50$. Choose the section giving $\theta_3+\theta_9$,
by changing it by sign if necessary. The components in the principal block of
the four restrictions are
\[
\begin{array}{c|l}
 96&\theta_3\\
 99&\theta_1+\theta_2+\theta_3+2\theta_{12}
          +\theta_{13}+\theta_{37}+\theta_{39}\\
 100&\theta_2+\theta_{12}+\theta_{37}+\theta_{39}+\theta_{42}\\
 102&\theta_6 .
\end{array}
\]
Here is a way to check the lifted fusion. At each $K$-class
take the classes above its table image in $\bar G$ of the
same order and with the specified value of $\chi_{96}$.
Only positions $44,58,66,68$ have two choices. Of the
sixteen lists just one gives nonnegative integral scalar
products of the characters $99,100,102$ with all the $K$-characters.
It has entries $26,92,150,170$ in those positions.
For the choice of embedding one can also enumerate the
possible class fusions before taking the lifts. There are
two fusions to $\bar G$. For the other fusion the four entries
are $25,90,149,167$ and the projected restrictions of $99,100$
are interchanged, with those of $96,102$ unchanged. Composing
the embedding with the graph automorphism if necessary gives
the convention above.

The summand defining $\Phi$ lifts as a $5$-permutation lattice
and the discarded summands lift to projective bimodules.
Its ordinary matrix is entrywise bounded by this restriction
matrix. The same holds after applying the graph automorphism
and tensoring with the sign character by uniqueness of
lifts of $5$-permutation modules. The graph automorphism interchanges $99,100$.
Thus for character $99$ the common upper bound is
$\theta_1+\theta_{13}+\theta_{39}$, of constituent degrees
$1,252,1944$. Its actual degree must agree with the whole
projected restriction modulo $25$, since a projective
bimodule applied to a lattice gives a projective lattice.
That residue is $1$, leaving just $\theta_1$. This also
settles $100$. The projected restrictions of $96,102$ each
have a single constituent with simple reduction. This proves
the four assertions.
\end{proof}

\begin{lem}\label{lem:f4force}
Let $D,B$ be split basic indecomposable nonsemisimple symmetric
algebras. Suppose that a stable equivalence of Morita type
from $D$ to $B$ gives a bijection between given subsets of
their simple modules. Let the projective covers $P_i,P'_i$
of two corresponding simples be restricted to the corner
on the remaining vertices. If each restriction is a sum of
distinct simples, the equivalence also gives a bijection
between the simple $D$-modules and the simple $B$-modules
labelled by these two sets of summands.
\end{lem}
\begin{proof}
As in Section~\ref{ff:five}, restrict projective
modules to the corners. Remove projective
bimodule summands from the bimodule $N$ giving the functor
from $D$ to $B$. By \cite[Theorem~2.1(i),(ii)]{hfLinck} the simple
images in both directions are indecomposable nonprojectives.
Let $e,f$ be the sums of the remaining idempotents. The
exact functor $fN\otimes_D-$ kills the simples in the given subset,
so kills the kernel and cokernel of
$De\otimes_{eDe} eX\to X$. Thus it depends only on $eX$.
Also $N\otimes_D P_i$ is $P'_i$ plus projectives at
remaining labels, by adjunction on that subset.

For any remaining simple $S$, the module $Y=N\otimes_D S$
has head and socle supported on the remaining labels by
adjunction. Thus $fY$ determines $Y$ by the image of
\[
 Bf\otimes_{fBf}fY\longrightarrow \Hom_{fBf}(fB,fY).
\]
In fact the evaluation onto $Y$ is surjective and the
co-evaluation from $Y$ is injective. The image construction
is additive and restricts to the original module at $f$.
It takes projectives to projectives, by symmetry as seen
on $fBf$. Therefore $fY$ is indecomposable nonprojective.
Apply the first paragraph to $P_i$ and the sum of simple
modules with the same restriction. By Krull--Schmidt the
$fY$ are exactly the simple summands of $fP'_i$. Each $Y$
is simple by its head and socle. The simples of the corner
used here are nonprojective since each corresponding local
algebra still contains the nonzero radical endomorphism
through the simple head and socle.
\end{proof}

\begin{lem}\label{lem:f4scott}
The equivalence $\Phi$ also sends the following simple modules to one another in order.
\[
                 S_5,S_6,S_9,S_{10}\quad\longmapsto\quad
                 T_7,T_8,T_{11},T_{12}.
\]
\end{lem}
\begin{proof}
Use again $H$ with fusion \texttt{2.F4(2)M2}. For character
$215$ of $H$ the degree is $16$, the value on the single
class of order $5$ is $1$ and the character is rational.
Its restriction to $\Osub_2(H)$ has norm $1$. On the first
seventeen classes its values are $16,-16,-16,16,16,-16,-16,16$
followed by zeros. In particular the reduction is simple
and self-dual.

The reduction of this lattice is a $5$-permutation module.
Write $U=\Osub_2(H)$ and let $U_0$ consist of the elements
acting by scalars. The norm calculation gives
$|U/U_0|=16^2$. The matrices for representatives of
$U/U_0$ are an integral basis of the endomorphism lattice
by the trace pairing with their inverses, with diagonal
entries $16$. The Sylow subgroup of order $5$ permutes
this basis up to signs. The trace of a generator on the endomorphism lattice is $1$,
so exactly one basis element is fixed and every free
orbit gives a regular summand. Thus the reduced module
restricted to the Sylow subgroup has stable endomorphism
ring of dimension $1$, by taking invariants modulo
traces in its endomorphism module. It has just one
nonprojective indecomposable summand, necessarily of
dimension $1$ since $16\equiv1\bmod5$. This proves the
assertion by restriction to a Sylow subgroup. The original
lattice is itself a $5$-permutation lattice.
Indeed the free summands split off integrally by lifting
the maps from and to the regular lattice as in
Proposition~\ref{prop:bthreestable}, and the remaining summand of rank $1$ has trace $1$.

Induce and project to $b$. On the other side project to $c$
the coset module on $2\times\mathrm{Sp}_6(2)$ in $K$. The
characters are respectively
\[
          \chi_{96}+\chi_{99}+\chi_{111},
             \qquad \theta_1+\theta_3+\theta_{13}.
\]
These are the scalar products on the inducing subgroups
with the restrictions of the block characters listed above, using
for the second the fusions from \texttt{2xS6(2)}
through \texttt{O8+(2).2}. Both inducing subgroups have
Sylow subgroup of order $5$. Thus every summand has
dimension divisible by $5$. Moreover, each summand lifts
to a summand of the given lattice, since maps between
$5$-permutation modules lift and idempotents lift over
a complete discrete valuation ring. The three degrees on
each side are $1,2,2$ modulo $5$ in some order. No proper
nonempty sublist has sum $0$ modulo $5$, so the modules
are indecomposable. Their degrees are not divisible by
$25$, so their vertices have order $5$.

The two modules have layers
\[
      (S_1+S_2)/S_5/(S_1+S_2),\qquad
      (T_1+T_3)/T_7/(T_1+T_3).
\]
Indeed maps in characteristic zero onto the first two
constituents give nonzero maps on reduction by taking a
primitive element of each integral Hom lattice. The two
targets reduce to simple modules. By self-duality the same
simples occur in the socle, and the
decomposition rows leave the indicated single factor.

The first module maps under $\Phi$ to the second modulo
projectives. Indeed the image after removing projectives is
an indecomposable trivial source module with vertex of order $5$,
by the diagonal vertices of the $5$-permutation bimodule.
Its map onto $T_1$ is nonzero, since the original map to
$S_2$ is nonzero in the stable category. All lines are conjugate in $K$.
For one such line $Q$ there is only one indecomposable
trivial source module of vertex $Q$ mapping onto the trivial
module. Each is a summand of $k[K/Q]$, which has a
one-dimensional space of maps to $k$. Thus the image is
isomorphic to the coset summand above. Comparing the
two hearts as in Lemma~\ref{lem:b3heart} gives $S_5\mapsto
T_7$. The endomorphism rings have dimension $3$ in
characteristic zero and after reduction, since maps between
$5$-permutation modules lift. The graph automorphism and
sign character give $S_6\mapsto T_8$ by the two tables.

Now omit the six corresponding indices. In the two Cartan matrices,
computed as the transpose of the decomposition matrix
times that matrix, the projective covers of $S_2,T_1$ restrict
to $S_9,T_{11}$ respectively. Apply Lemma~\ref{lem:f4force}
and then use the graph automorphism and the sign character.
\end{proof}

\subsection{Three mutations}

Let $D$ be the decomposition matrix above for $b$.
For a symmetric matrix $C$ and a subset $J$ of the labels
write $R(C,J)$ for the matrix with rows
\[
    e_i^{\mathrm{t}}\quad(i\in J),\qquad
    -e_i^{\mathrm{t}}+
           \sum_{h\in J,\ C_{ih}>0} e_h^{\mathrm{t}}
                \quad(i\notin J).
\]
Here $e_i$ is a coordinate vector. In a left mutation fixing
$J$, replace each projective outside $J$ by the cone of a
minimal left approximation by sums of the projectives in $J$.
In a right mutation use the dual rule, with the cone shifted
by $-1$. Keep the indices on the replacing summands. The first
two mutations are those of Section~\ref{ff:five}.
Perform the third on the same side, requiring only the
Cartan matrices of the new algebras.

\begin{lem}\label{lem:f4threechanges}
Consider the following mutations starting from the basic
algebra of $b$.
\[
\begin{array}{c|ccc}
 &1&2&3\\\hline
 \text{direction}&\text{left}&\text{left}&\text{right}\\
 J&13&14,15&11,12,16 .
\end{array}
\]
At each step the new projective classes are the rows of
$R(C,J)$ in the previous basis, for the current Cartan
matrix $C$. After the three changes the Cartan matrix
is that of $c$ when its indices $1,\ldots,16$ are taken
to the new indices in the order
\begin{equation}\label{eq:f4index}
         2,3,1,11,12,4,5,6,14,15,9,10,13,7,8,16 .
\end{equation}
\end{lem}
\begin{proof}
Compute the approximations over $\Z_5$ and its fraction
field. The simple modules descend to $\FF_5$ by Frobenius
invariance. Their projectives lift, and every irreducible
ordinary character occurs with multiplicity $1$ in some lifted
projective. Since the values are rational this also gives
splitting over the fraction field. Field extension of the
residue algebra to $k$ preserves the calculations.

Over the fraction field each ordinary constituent in a
tilting complex occurs in just one degree across all
summands. Otherwise it gives a nonzero map to a nonzero
shift, since the algebra is split semisimple there. In
the three steps below its multiplicity at each vertex is
at most $1$. With a common sign in each row for the
cohomological shift, the new matrix of multiplicities is
$DR(C,J)^{\mathrm{t}}$, starting with
$C=D^{\mathrm{t}}D$. The new Cartan matrix is the product of
the transpose of the new incidence matrix with that matrix.
Each approximation is verified below before the next
one is used. In this proof let $S_i$ be the set of ordinary constituents
at vertex $i$, ignoring signs. The row operations give
\[
\begin{array}{c|c|c|c|c}
 \text{changes made}&\min_i |S_i|&
       \max_{i\ne j}|S_i\cap S_j|&
       \#\{i<j:|S_i\cap S_j|=2\}&
       \sum_{i,j} C_{ij}\\ \hline
 0&3&2&24&205\\
 1&3&2&24&205\\
 2&3&2&31&223
\end{array}
\]
At each step the vertices in the next set $J$ are mutually
orthogonal with diagonal entry $3$. The new matrix has entries $0,\pm1$ with no opposite signs in a row.
Thus for $i\notin J$ the new support is the symmetric
difference of $S_i$ and the sets $S_h$ with $h\in J$ and
$C_{ih}>0$.

Write $L_{ij}=\Hom(P_i,P_j)$ in the coordinates
of $S_i\cap S_j$ over the fraction field. Composition is
coordinatewise multiplication, using zero at missing
coordinates. The pairing given by the symmetrising form is
perfect, with weights $5^{-2}u_s$ for units $u_s$. Initially
the form is given by the coefficient of the identity, with
weights $\chi_s(1)/|G|$, since all the degrees are prime to
$5$. On a complex take the alternating sum of the forms on
its terms. Indeed the approximation gives vanishing of
morphisms to positive shifts for the left mutation and to
negative shifts for the right mutation, and symmetry gives the
opposite vanishing. The triangles give generation. Lift
the maps integrally and use the exact sequence of reduction
on the finite free Hom complexes. Nakayama's lemma gives
vanishing away from degree $0$, with degree $0$ torsion-free
and commuting with reduction. The alternating pairing is
perfect on these degree-zero groups by duality of the Hom
complexes. Over the fraction field the trace therefore has
the original weights up to the row signs. Pairings and
supports can be used at the new stage without choosing
integral bases for the new algebra.
The endomorphism rings of the indecomposable summands remain
split local. For a replaced vertex restrict a chain endomorphism
to its component on $P_i$ and take the scalar residue there.
This depends only on the homotopy class since a homotopy changes
this component by a map through the projectives in $J$. A
nonzero residue gives an invertible component on $P_i$ and
hence on the approximation by minimality. The argument works
for either direction of mutation.

For every diagonal the lattice consists of tuples
\[
       x_s\in\Z_5,\qquad x_s\equiv x_t\pmod5,\qquad
               \sum_{s\in S_i} u_s x_s\equiv0\pmod {25}.
\]
This follows from the diagonal calculation in
Section~\ref{ff:orders}, since the trace pairing is perfect
and the residue algebra is split. For $s\in S_i\cap S_j$ let
$a^s_{ij}$ be the valuation of the projection of $L_{ij}$.
At a double intersection each support contains a third row.
By the same calculation, after scaling both projections to
$\Z_5$ the lattice contains $5\Z_5^2$ and its residue is
the full plane or a line with both entries nonzero.
Trace duality gives the same dimension in the reverse direction and
\[
 a^s_{ij}+a^s_{ji}=\delta_{ij},\qquad
 \delta_{ij}=1\text{ for a line},\quad
 \delta_{ij}=2\text{ otherwise, including a singleton}.
\]
If $h\in J$, $|S_h|=3$ and $|S_i\cap S_h|=2$, then
$\delta_{ih}=1$ makes the Hom lattice cyclic over $L_{hh}$.
Indeed the projection of the diagonal to these two coordinates
is the entire congruence lattice, by solving for the third
coordinate. The same cyclicity holds for a single common
constituent. Thus one copy of each such $P_h$ suffices in the
approximation, with a generator of each Hom as component.
Orthogonality of the projectives in $J$ gives minimality.

\emph{The initial order.}
For block $53$ the calculation in Section~\ref{ff:orders}
gives $\delta_{ij}=1$ whenever $|S_i\cap S_j|=2$.
One can check the rank $23$ in the table there directly.
Form the $24$ pairs of columns with scalar product $2$.
For every triple of columns meeting in a row of $D$, join
the two such pairs in the triple if there are two.
Of the $47$ triples, $45$ contain two such pairs and the
other two contain none. The graph on the $24$ pairs is
connected. Thus the
parity equations force the same value of $\delta_{ij}$
at all these pairs. The argument with the lengths of the
syzygies there excludes the value $2$.
This proves the first approximation.

\emph{The effect of a left mutation.}
The proof uses three observations for each of the two left mutations.
Write $Q_i$ for the sum of the $P_h$ with $h\in J$ and
$C_{ih}>0$ and $a_i:P_i\to Q_i$ for the approximation when
$i\notin J$. The image of the integral chain maps over the
fraction field gives the new Hom lattice since Hom in degree
$0$ is torsion-free.
\begin{enumerate}
\item Suppose $i,j\notin J$, $|S_i\cap S_j|=2$ and
$\delta_{ij}=1$. If neither common row meets a support
$S_h$ for $h\in J$, these two coordinates still have a
one-dimensional residue space. The old map lifts with
component zero in degree $0$ and conversely one reads it
in degree $-1$.
\item If $i\notin J$ and $h\in J$ meet on just one row,
they now meet on the other two. Maps to $P_h$ come from
$L_{hh}$ with zero on the cancelled row. The diagonal formula
gives $\delta_{ih}=1$ on the other two.
\item Suppose $i,j\notin J$ have a double intersection with
$\delta_{ij}=1$. For each common row $s$ belonging to $S_h$
for some $h\in J$ suppose
\[
             S_i\cap S_h=\{s,v\},\qquad
             S_j\cap S_h=\{s\},\qquad S_h=\{s,v,w\},
\]
with $\delta_{ih}=1$. Suppose also that these are all
$h\in J$ for which $C_{ih}C_{jh}\ne0$. Then each such
$s$ is replaced by $w$ and the new double intersection
again has $\delta_{ij}=1$.
\end{enumerate}
For the last assertion let $x\in L_{ij}$ be the component
in degree $-1$. On $P_h$ the component $y\in L_{hh}$ must
satisfy
\[
         y_v=0,\qquad y_s=x_s\,a_j(s)/a_i(s).
\]
Here the two indicated components of the approximations
generate their coordinate projections. Then
$a^s_{ij}+a^s_{jh}-a^s_{ih}=1$. The lower bound $1$
follows since a product through $j$ supported only at $s$
must belong to the lattice on $\{s,v\}$. The upper
bound follows from $a^s_{ji}+a^s_{ih}\ge a^s_{jh}$ and
$\delta_{ij}=1$. Thus $y_s$ is divisible by $5$, and
$y_w/5$ modulo $5$ is a fixed nonzero multiple of the
scaled residue of $x_s$. All lifts of this residue occur
by the diagonal formula. These choices are independent
at distinct $h$, since the vertices in $J$ are orthogonal.
There are no further chain conditions. This proves the rule.

The following table lists the double intersections needed
in this argument, up to applying the permutation
$(2,3)(5,6)(7,8)(9,10)(11,12)(14,15)$ to the original
indices. The row headed $13$ includes the pairs needed
at the next step.
\[
\begin{array}{c|l|l|l}
 J&\text{case 1}&\text{case 2}&\text{case 3}\\ \hline
 13 &(11,14),(11,4),(11,7),(11,9),&
       (16,13)&(14,5),(14,16)\\
    &(16,4),(16,7)&&\\
 14,15 & & &(11,4),(11,7),(11,9),\\
       & & &(16,4),(16,7),(16,13)
\end{array}
\]
These checks use the old supports at the indicated step.
For example, at the second step the support of $14$ is
$\{13,16,18\}$. The pair $(16,4)$ shares rows $18,19$,
one through $14$ and one through $15$, replaced by $13,14$.
The first mutation thus gives cyclicity for the second
approximation and the second gives it for the third, also
in the reverse direction by trace duality. This proves the
assertion on projective classes. Applying the three matrix
operations and permuting by \eqref{eq:f4index} gives exactly
the Cartan matrix computed from the decomposition matrix of $c$.
\end{proof}

\begin{prop}\label{prop:f4coverfive}
Every faithful block of $2.F_4(2)$ at $5$ satisfies
\eqref{eq:strong} for all automorphisms and powers of Frobenius
preserving the block.
\end{prop}
\begin{proof}
It remains to treat $b$. Work with basic algebras and let
$F$ be the composite of the three standard equivalences in
Lemma~\ref{lem:f4threechanges}, using derived Hom from each
tilting complex, followed by $[1]$. Use \eqref{eq:f4index}
to number the projectives of the last algebra by the labels
of $K$. The initial labels
\[
                    1,2,3,4,5,6,9,10
\]
are outside every set $J$ in the table. A simple at such an
index is sent to the simple at its replacement shifted by
$[-1]$ for a left mutation and by $[1]$ for a right mutation,
by applying Hom from the complexes in two consecutive degrees.
Thus $F$ sends
the listed simples to the new simples without shift and
in the order $3,1,2,6,7,8,11,12$.

Represent $\Phi F^{-1}$ by a stable equivalence of Morita
type, as in the proof of Lemma~\ref{lem:recognition}. By
Lemmas~\ref{lem:f4direct} and~\ref{lem:f4scott} it sends
the simples on these eight indices to the identically
numbered simples of $K$. Apply Lemma~\ref{lem:f4force}
successively using the common Cartan matrix. Before each
row omit the indices of the pairs of simples already obtained.
\[
\begin{array}{c|l}
 \text{projective used}&\text{composition factors after restriction}\\ \hline
 3 &13\\
 7,\ 8 &9,\ 10\ \text{respectively}\\
 6 &4,5,16\\
 11,\ 12 &14,\ 15\ \text{respectively}
\end{array}
\]
All indicated multiplicities are $1$. In the third row
the three labels have pairwise zero off-diagonal entries, so
the restriction on each side is a direct sum of simples.
The resulting correspondence on that triple need only
preserve the set. This accounts for all sixteen labels.

Removing projective bimodule summands gives
a Morita equivalence $W$ by \cite[Theorem~2.1]{hfLinck}.
For each original simple module $S$, the object $WF(S)$
represents $\Phi(S)$ in the stable category. These objects
are invariant as a set under Frobenius and under tensoring
with the sign character of $K$. Indeed the images
of the original projectives are obtained from the final
projectives by undoing the three changes, with a common
shift. Each change is undone by the opposite mutation at
the replacing summands, by rotating the approximation
triangles. The sets $J$ on the $K$ side, in reverse
order, are
\[
                      \{4,5,16\},\qquad \{9,10\},\qquad\{13\}.
\]
Each set is invariant under Frobenius and the sign character
by the tables. Uniqueness of minimal approximations gives
invariance of the set of indecomposable summands, with the
same permutation at every step. Hom from these summands
determines the image of the module category as the heart of
a $t$-structure and hence determines its simples.

Corollary~\ref{cor:green}, as used in
Proposition~\ref{prop:bthree}, now gives a splendid equivalence
between $b$ and $c$ invariant under Frobenius and under
the graph automorphism paired with the sign character.
To realise the latter character by a group automorphism,
replace $K$ temporarily by $\{\pm1\}\times K$ and take
the negative character of the extra factor. The automorphism
$(a,x)\mapsto(a\,\operatorname{sgn}(x),x)$ then acts by
the sign character on the corresponding algebra. Passing
to and from the block for this central character preserves
$5$-permutation bimodules with twisted diagonal vertices,
since the extra factor has order $2$.
Apply Lemma~\ref{lem:jatop} using the complex
for $K$ of Lemma~\ref{lem:f4fivemodel}. The representative of
the graph automorphism, inner automorphisms and Frobenius
generate the required actions. This proves the proposition.
\end{proof}

\section{Exceptional covers of \texorpdfstring{$\,{}^2E_6(2)$}{2E6(2)}}\label{sec:e6exceptional}

Let $L={}^2E_6(2)$. Consider the groups in
Theorem~\ref{th:main} with $G/\Zent(G)\simeq L$ for which the central character of the block
is nontrivial on the exceptional part of the Schur multiplier.
Use the numbering of the GAP Character Table Library~\cite{CTblLib,GAP}
and the block calculations in Section~\ref{gr:15.10} and
Appendices~\ref{app:covera}--\ref{app:coverh}. For $6.L$ at $5$,
neither the outer involution nor Frobenius fixes either
faithful block of full defect, but their product fixes both.

\subsection{The stabilisers}
By Section~\ref{gr:15.10}, $G=2.L$ or $6.L$ and $p$ is odd,
with $p\ne3$ for $6.L$. In each case the outer automorphism
group has order $2$. On $6.L$ its generator inverts the
central subgroup of order $3$. The same section gives the
following list of faithful blocks with noncyclic abelian defect.
\[
\begin{array}{c|ccc}
 &3&5&7\\ \hline
 2.L&17,\ 18&78,\ 79&73\\
 6.L& &257,\ 258&231,\ 232
\end{array}
\qquad P=C_p^2 .
\]
Cyclic defects are covered by Section~\ref{sec:cyclic}.

Let $G=2.L$ and $J=G.2$. Recall from Section~\ref{gr:15.10}
that blocks $17,79,73$ have covering blocks $(20,21)$,
$(106,107)$ and $(102,103)$, respectively. For each pair let
$b$ denote the block idempotent of $kG$ covered by the pair and
$u$ the difference of the covering idempotents. By the
calculation there, for $a\in \Norm_J(P)\setminus G$ conjugation
by $a$ is induced by the units $au^{-1}$ of $kGb$ and
$a\br_P(u)^{-1}$ of $k\Norm_G(P)\br_P(b)$, respectively.
Thus every complex of bimodules for these two blocks is
invariant under the simultaneous action of $a$.

In $2.L$ the automorphism $\Frob$ fixes the restriction of each
ordinary irreducible character of blocks $78,79$ at $5$ and $73$
at $7$ to the $p$-regular classes. This also holds for $J[107]$
and $\mathbb{B}[8]$ at $5$, where $\mathbb{B}$ is the Baby Monster.
In $6.L$ let $\alpha$ be an outer automorphism inducing the
involution on $L$ modulo inner automorphisms. It is possible to choose
$\alpha$ to normalise $P$. It interchanges the blocks in each
pair. At $7$ the automorphism $\Frob$ fixes each restricted
character. At $5$ it interchanges the blocks and
\[
                        \sigma=\alpha\Frob
\]
fixes each restricted character. Indeed, let $I$ be the set of
$p$-regular class positions and $h$ the $p$th power map in
\cite{CTblLib,GAP}. For each ordinary irreducible character $\chi$
of the indicated blocks this gives
$\psi(h(i))=\chi(i)$ for all $i\in I$, where $\psi=\chi$
except for $6.L$ at $5$. In this case take
$\psi=\Res_G^{G.2}\Ind_G^{G.2}\chi-\chi$.
Since the restricted characters span the Brauer character space,
the indicated actions fix all simple modules individually.
For $6.L$ the stabiliser of either block modulo inner
automorphisms is generated by $\sigma$ at $5$ and by $\Frob$
at $7$.

\subsection{The Green correspondents at \texorpdfstring{$3$}{3}}

\begin{prop}\label{prop:e6exthree}
Let $p=3$. Then $2.L[17]$ and $2.L[18]$ satisfy
\eqref{eq:strong} for $\mathcal{A}(G,b,P)$, where $b$ is the block in question.
\end{prop}
\begin{proof}
Use the two Green correspondences of Section~\ref{gr:15.10}(i).
For $G=2.L$ the Green correspondent of the regular bimodule of the block
on restriction to $\Norm_G(P)\times G$ has vertex $\DD P$.
Its uniqueness gives invariance under the stabiliser of the
block in $\Aut(G)_P\times\langle\Frob\rangle$.
It induces a stable equivalence of Morita type by the
calculations of source algebras in that section and
\cite[Theorem~1.10 and Corollary~4.6]{ar10041702}.

In the notation of Section~\ref{gr:15.10}(i),
$\Cent_G(P)=P\times K$, and at a maximal Brauer pair $(P,e)$
take the multiplicity space for the simple $kK$-module
in the $e$-component, using its extension to $\Norm_G(P,e)/P$.
This gives a Morita equivalence from the Brauer correspondent
to $A=k[P\rtimes E]$, where $E$ is the inertial quotient.
Its bimodule is a $p$-permutation bimodule with vertices
contained in conjugates of $\DD P$. Indeed the extension
is trivial on $P$, so on $P\times P$ the bimodule at $e$
is a sum of copies of the restriction of the regular
bimodule of $A$. Its transitive summands have stabilisers conjugate
to $\DD P$ in $(P\rtimes E)\times \Norm_G(P,e)$, using
$\Norm_G(P,e)/K\simeq P\rtimes E$. The block of the direct product
has defect group $P\times P$. Hence the bimodule is relatively
$P\times P$-projective and is a summand of the induction
of its restriction. Passing from $e$ to its orbit uses the
normaliser algebra itself.

For $17$, $E=D_8$ acting by signed permutation matrices.
Choose coordinates in which the two axes correspond to the subgroups generated by
two disjoint $3$-cycles in $\mathfrak{S}_6$. By the calculation
under \emph{The equivalence for block $17$} in
Section~\ref{gr:15.10}(i), the composite through $A$ to the
principal block of $\mathfrak{S}_6$, with the indicated
twist by a linear character, sends the five simple modules
to objects isomorphic to simple modules in the stable
category. After removal of projective bimodule summands it
is a Morita equivalence by \cite[Theorem~2.1(i)--(iii)]{hfLinck}.
The twist is trivial on $P$ and the last functor is obtained
from the group algebra of $\mathfrak{S}_6$ by block projection.
All factors therefore have trivial sources and vertices
contained in conjugates of the diagonal. The Morita bimodule
has vertex $\DD P$ up to conjugacy, since its tensor product
with its inverse is the regular block bimodule. This gives a
Puig equivalence. Proposition~\ref{prop:HSsix} applies.

For $18$, $E=C_4$. Let $L_0,L_1,L_2,L_3$ be the
simple $A$-modules indexed by powers of a faithful character.
Under the choice of extension in \emph{The Green correspondence
for block $18$} in Section~\ref{gr:15.10}(i), the images of
the four simple modules, without projective summands, are
$L_0,L_1,L_3$ and a module $V$ with radical layers
$L_2,L_1\oplus L_3,L_2$. Write $U$ for the kernel of its
projective cover. The simple-minded collection constructed
there is
\[
                    L_0,\quad L_1,\quad L_3,\quad U[1].
\]
Transporting the actions on the normaliser through the
Morita equivalence with $A$ gives semilinear self-equivalences
of $A\text{-}\mathrm{mod}$.
They permute the four images in the stable category by
invariance of the Green correspondent. Since they preserve simplicity
and absence of projective summands, they fix $V$ up to
isomorphism. By uniqueness of the projective cover they also
fix $U$. The collection is thus invariant under the whole
stabiliser. Apply the inverse Morita equivalence and
Corollary~\ref{cor:green}.
\end{proof}

\subsection{The two blocks of the double cover at \texorpdfstring{$5$}{5}}

Use the variant of Lemma~\ref{lem:suzstages} proved in
Section~\ref{sec:fi5} under \emph{Invariance under changes
of tilting complex}. When the actions permute simple modules,
check that every set of summands chosen for mutation and
every set of pairs of simple modules omitted on restriction
to a corner is invariant.

Let $p=5$ and $G=2.L$. The following lift is used in the
calculation for the extension $J$ of $G$ by its outer involution.

\begin{lem}\label{lem:e6exmodules}
In block $78$ the simple module $W$ with character
$\chi_{127}^\circ$ has a self-dual $p$-permutation lift
of character $\chi_{127}$.
\end{lem}
\begin{proof}
By part \textup{(i)} of the theorem of Appendix~\ref{app:coverb},
$W$ is a summand of the induction of the central sign from
$C_2\times\mathrm{Fi}_{22}$. The calculation under
\emph{The summands induced from $H_0$} in that appendix gives maps in both directions
between the induced lattice and a lattice of character $\chi_{127}$
whose reductions are nonzero. Their composite on $W$ is nonzero,
since $W$ is simple and occurs just once in the induced module.
Hence the composite on the lattice of character $\chi_{127}$ is
invertible, and this lattice is a direct summand. The induced
lattice is a $p$-permutation lattice, since the central sign is
a summand of the regular lattice for $C_2$ inflated to
$C_2\times\mathrm{Fi}_{22}$. The lift of $W$ is self-dual by
reality of $\chi_{127}$ and simplicity of the reduction. Indeed
an isomorphism with the dual over the fraction field can be
scaled to give a nonzero map on reduction, which must then be an
isomorphism.
\end{proof}

Let $N=\Norm_G(P)$ and realise $J$ as $\Cent_{\mathbb{B}}(t)$ for a
$2A$-involution $t$. By \cite[Table~2]{AW04} and
Appendices~\ref{app:coverb} and~\ref{app:coverd},
\[
 \begin{aligned}
 \Norm_{\mathbb{B}}(P)&=(P\rtimes F)\times\mathfrak{S}_5,
       \qquad F=4.\mathfrak{S}_4\le\mathrm{GL}_2(5),\\
 \Norm_J(P)&=(P\rtimes F)\times\langle t\rangle\times\mathfrak{S}_3,
 \end{aligned}
\]
where $t$ is a transposition in the last factor of the first
product. As shown in Appendix~\ref{app:coverb}, the nontrivial
character of $\Norm_J(P)/N$ is
$\det^2\boxtimes1\boxtimes\operatorname{sgn}_3$.
The determinant maps $F$ onto $C_4$ with kernel $[F,F]$.
Set $E=\ker(\det^2|_F)$,
of order $48$. It acts transitively on the lines of $P$,
with stabiliser of order $8$ generated by the scalar matrices
and a reflection. The pointwise stabiliser has order $2$, since
the scalars induce all four automorphisms of the line.

\begin{prop}\label{prop:e6excomplete}
Let $B$ be block $78$ of $G=2.L$ at $5$. Then $B$ satisfies
\eqref{eq:strong} for $\mathcal{A}(G,B,P)$.
\end{prop}
\begin{proof}
Write $b$ for the Brauer correspondent of $B$ in $N$.
The idempotent $b$ is the sum of two
block idempotents of $\Cent_G(P)$ nontrivial on the central
involution and on $C_3\le\mathfrak{S}_3$. Multiplication by one
of them gives a Morita equivalence with $A=k[P\rtimes E]$.
For a line $Q$,
\[
  \Cent_G(Q)=Q\times\mathfrak{A}_8\times\langle t\rangle,
  \qquad \Cent_N(Q)=\Norm_{\Cent_G(Q)}(P).
\]
On each side there is a unique Brauer pair at $Q$ for the
block under consideration. Indeed, the blocks at $P$ are
conjugate under $\Cent_N(Q)$,
since $E$ acts transitively on the lines and its stabiliser
of $Q$ induces all automorphisms of $Q$. In fact one can
multiply a conjugating element of $N$ on the left by an element
of the stabiliser of the second block so that the product
acts trivially on $Q$. Every subpair at $Q$
lies under a maximal Brauer pair. The Sylow subgroups containing $Q$
are conjugate under $\Cent_G(Q)$, since they are abelian. For $N$
the Sylow subgroup $P$ is normal. Modulo $Q$ the blocks have cyclic
defect groups of order $5$ and inertial index $2$ by the
pointwise stabiliser of $Q$.

Consider the complex $X=[\mathcal{U}\to BkG b]$ in degrees $-1,0$
constructed under \emph{A single equivariant bimodule} in
Appendix~\ref{app:coverb}.
At $\DD Q$ the Brauer construction gives the tensor product of
the regular $kQ$-bimodule with Rouquier's cyclic complex, together
with a contractible complex on the other projective summands.
Indeed, $\mathcal{U}$ is the block summand of the induction from
the stabiliser of $\DD Q$ and the two centraliser blocks.
Over the quotient by $\DD Q$ the inducing module is projective
and lifts the selected part of the projective cover and the
other projective summands. By the induction formula for the
Brauer construction only the term for the stabiliser contributes.
The maps on the two parts are the restriction of the covering
map and the identity. The tensor product with the regular
$kQ$-bimodule gives such a lift since both centralisers split
off $Q$. At $\DD P$ only the regular term remains with its
natural action.
The terms are $p$-permutation modules belonging to subpairs of
the diagonal maximal Brauer pair. In degree $0$ this follows from the
group biset and uniqueness of the blocks at $Q$. At $P$ the
two block idempotents agree by multiplication on the centraliser.
For the induced term this follows from the inducing pair.

By Section~\ref{sec:cyclic} the actions on the quotient
centralisers preserve the cyclic complexes up to isomorphism.
This also holds for the tensor products above. Indeed the
$\mathfrak{A}_8$ factor is the derived group of $\Cent_G(Q)$ and
$\langle t\rangle=\Zent(G)$, so the actions preserve the chosen
complement to $Q$ and its intersection with $N$. The regular
$kQ$-bimodule has its natural action. Thus the only further
compatibility, at $P$, follows from normalisation.
In Theorem~\ref{th:glue} take the stabiliser of the chosen
maximal Brauer pair. Any simultaneous action preserving $B$ and
$P$ can be brought into this stabiliser by conjugation by an
element of $N$, which acts by inner automorphisms on both sides.
The theorem therefore
gives invariance of the class of $X$ modulo projective
bimodules, including for Frobenius. In the singularity category
of bimodules $X$ is the bimodule $M$ of Appendix~\ref{app:coverb}.
Indeed adjoining a projective-injective module to degree $0$
and an embedding of $\mathcal{U}$ into it makes the differential
injective with cokernel $M$. For Proposition~\ref{prop:diff}
use the cone of a bounded above projective bimodule resolution
mapping to $X$. For a sufficiently low truncation $T_n$ the
quotient by $X$ is a bounded complex of projective bimodules. Hence
$M\iso X\iso M_n[-n]$ in the singularity category of bimodules,
so $M$ is stably isomorphic to $\Omega^n M_n$.
It is projective on both sides and gives a stable equivalence
of Morita type, as in Appendix~\ref{app:coverb}. Its class
modulo projective bimodules is invariant by the uniqueness
assertion of Proposition~\ref{prop:diff}.
In the direction from $G$ to $A$ use
$M\dual$ followed by multiplication by the chosen block
idempotent of $\Cent_G(P)$.

The induced action of Frobenius on $A$ fixes every simple module.
It interchanges the two idempotents, so conjugate back to
the chosen one by an element of $N$ with odd $\mathfrak{S}_3$
coordinate and $F$ coordinate outside $E$. Conjugation by this
$F$ coordinate fixes the natural module and its determinant,
and inverts the characters of order $3$ since the projective
images of $E,F$ are $\mathfrak{A}_4,\mathfrak{S}_4$, respectively.
It therefore cancels the action of Frobenius on these characters.
The list in Appendix~\ref{app:covera} consists of their
twists of the trivial and natural modules and the determinant
twists of these, together with the symmetric square and its
determinant twist. For the outer involution take a representative
outside $E$ with trivial $\mathfrak{S}_3$ coordinate. Its
permutations on the two sides in the order of Appendix~\ref{app:covera} are
\[
 (3\,4)(9\,10)(11\,12)(13\,14),\qquad
 (3\,4)(5\,6)(9\,12)(10\,11),
\]
by the ordinary restrictions to $G$ and the same list on $E$.

Use the decomposition matrix of Appendix~\ref{app:covera}.
In the calculations under \emph{The stable equivalence}
in that appendix, $H$ is induced by $M\dual$ followed by
projection onto the same nontrivial $C_3$-character throughout.
With the changes of generators there
omit the following sets of simple modules in the successive
restrictions.
\[
\begin{array}{c|ccccccc}
 G&1&13,14&8&3,4&6&9,10&5\\
 A&1&5,6&14&10,11&7&9,12&13
\end{array}
\]
These sets are invariant. On the side of $G$ the successive
mutations are at the sets
\[
 \begin{gathered}
  \{11,12\},\quad \{3,4,5\},\quad \{5\},\quad \{2,5,7\},
\\
  \{2,11,12\},\quad \{2,5,7\},\quad\{2,11,12\},\quad\{7\},
 \end{gathered}
\]
and on the side of $A$ the mutation is at $\{8,9,12,13\}$.
Each set is invariant under the respective permutation.
On the last four vertices the argument under
\emph{The tenth restriction} gives $S_2\mapsto S_8$ and
$S_7\mapsto S_2$ and sends $\{S_{11},S_{12}\}$ to
$\{S_3,S_4\}$. Thus the variant of Lemma~\ref{lem:suzstages}
for invariant sets gives an invariant collection.
Apply the inverse Morita equivalence from $A$ to $kNb$.
The resulting collection lifts the images for $M\dual$.
Since $M\dual\iso M_n\dual[n]$ in the singularity category,
shifting the collection by $[-n]$ gives a lift for $M_n\dual$.
Proposition~\ref{prop:realize} gives an invariant splendid
Rickard complex with the natural action at $\DD P$.
\end{proof}

\begin{prop}\label{prop:e679complete}
Let $B$ be block $79$ of $G=2.L$ at $5$. Its projective
characters are those in the first table in
Appendix~\ref{app:coverd} with $a=0$.
The block satisfies \eqref{eq:strong} for $\mathcal{A}(G,B,P)$.
\end{prop}
\begin{proof}
The calculation under \emph{Projective characters} in
Section~\ref{bf:sec} reduces the possibilities to $a=0,1$.
In particular, the two other lists, with $153,164$ omitted
from column $10$, are excluded before using the equivalence
with $\mathbb{B}[8]$. Indeed in either of those lists
$\chi_{129}-\chi_{133}+\chi_{137}$ pairs with the columns
as the eleventh simple module, so it restricts to that simple
character on $5$-regular elements. In both lists
$\chi_{144}+\chi_{174}+\chi_{191}$ would be the tenth
projective character. Its product with $\chi_2$ has
multiplicities $0,2,1$ at $129,133,137$ by \cite{CTblLib,GAP}.
It would thus pair to $-1$ with the eleventh simple
character, a contradiction.
The calculation under \emph{Lifting to the block and the
equivalence with its Brauer correspondent} in
Appendix~\ref{app:coverd} excludes $a=1$.

For the stable equivalence in that appendix use projection
to $J[107]$, then the unique summand of vertex $\DD P$
of the corresponding part of $k\mathbb{B}$
between $J[107]$ and $\mathbb{B}[8]$. Projection gives a
Morita equivalence by the two covering idempotents, with
inverse on algebras given by adding the sign translate.
Its bimodule is a summand of $kJ$. For the second step
use the calculation under \emph{The images of the four simple
modules} in Appendix~\ref{app:coverd}. The two roots
are $\operatorname{sgn}_2\boxtimes\operatorname{sgn}_3$ and
the character of partition $(2,2,1)$, with multiplicity $1$
on restriction. Thus the Brauer quotient at $\DD P$ is the
tensor product of $kP$ and a single Morita bimodule between
matrix algebras. For a line $Q$, after factoring out $Q$, the two
cyclic blocks of $\mathfrak{S}_8\times C_2$ and $\mathrm{HS}.2$
have Brauer trees with four edges in a path and self-dual
simple modules. The local Morita equivalences there
give a stable equivalence of Morita type between the blocks.
Both bimodules are $p$-permutation bimodules with vertices contained
in conjugates of $\DD P$ and are Frobenius-invariant by the
calculation of the covering blocks and uniqueness.

The $*$ column of Section~\ref{bf:sec} is column $11$ of
$\mathbb{B}[8]$ in Appendix~\ref{app:coverd}. The four characters
of the $p$-permutation modules of vertex of order $5$ used
there are $[64,67]$, $[27,34]$, $[29,74]$ and $[64,85,134]$,
where brackets denote sums. For the last character see the
calculation of $V_2^+$ immediately before \emph{The endomorphism
algebras} in Section~\ref{bf:sec}. In the numbering with $*$
last the four covers starting at $[29,74]$ have labels
$10$, $5+9$, $1+2+8+12+*$ and $5+11$. These become
$13$, $7+9$, $1+2+5+11+12$ and $4+7$ in the order of
Appendix~\ref{app:coverd}.

Apply the fifteen restrictions of Appendix~\ref{app:coverd},
with the changes of generators in its final theorem for ranks
$4$ down to $1$. At rank $1$ the Cartan entry is $2$, so both
algebras are Morita equivalent to the dual numbers and the
unique nonprojective indecomposable module is simple.
Frobenius fixes all simple modules before restriction on both
sides. Lemma~\ref{lem:suzstages} and Corollary~\ref{cor:green}
give a Frobenius-invariant splendid equivalence.
Apply Lemma~\ref{lem:jatop} with the equivalence for
$\mathbb{B}[8]$ in Corollary~\ref{cor:b8done} and with
the trivial character twist.
The outer automorphism acts by inner automorphisms on the two
block algebras of $G$ and its normaliser, as proved above.
\end{proof}

\subsection{The monomial normaliser for \texorpdfstring{$6.L$ at $5$}{6.L at 5}}

Let $P=C_5^2$, $E=C_4\wr C_2$ in its monomial action and
$A=k[P\rtimes E]$. All its simple modules are defined over
$\FF_5$. They are the eight linear characters $i^\pm$ with
diagonal weights $(i,i)$ and the six modules $\{i,j\}$ of
dimension $2$ with distinct weights
$i,j$ in $\Z/4$, obtained by induction from the base group.

\begin{prop}\label{prop:wreathfive}
Let $F$ be a stable self-equivalence of Morita type of $A$.
There is a Frobenius-invariant stable self-equivalence $G$
such that $GF$ is represented by a shifted Morita equivalence
in the singularity category of bimodules. $G$ may be obtained
by gluing normalised splendid equivalences for the
centralisers of the lines, with the identity at $P$.
\end{prop}
\begin{proof}
Take the first coordinate axis and the diagonal as representatives
of the two orbits of lines. Their pointwise stabilisers are
$\operatorname{diag}(1,C_4)$ and the group of order $2$
interchanging the coordinates, respectively. Restriction gives the eight
linear characters as the full $4\times 2$ array of pairs of
characters. The commutator subgroup $K$ consists of the diagonal
matrices of determinant $1$. It is cyclic of order $4$, contains
the scalar involution and acts freely on nonzero vectors.

Adapt the proof of Theorem~\ref{th:sp7local} to the eight
linear characters. The argument with the inverse of the Cartan matrix, using
$25$ and $32$ in place of $49$ and $72$, gives a common sign for the dimensions modulo $5$.
After a common shift assume that they are $1$ modulo $5$.
Here a shift can be effected by a bimodule syzygy or cosyzygy of
$A$. It commutes with the subsequent equivalences, so it can be
undone at the end.
Use the argument under \emph{The local equivalences} in the
proof of Theorem~\ref{th:sp5local}. Its local hypotheses hold
here. The scalar involution belongs to $K$, the action of $E$
is free off the rational lines, and the stabiliser of a nonzero
point of a rational line $Q$ is $H=\Cent_E(Q)$.
Write $m=|H|=4$ or $2$ and $r=4/m$, in place of $h$ and
$4/h$ there. The action of $H$ on $P/Q$ is faithful.
For each linear character and each orbit of lines, apply
Lemma~\ref{lem:sp7localslice} and the argument following it,
with fifth powers as in the proof of Theorem~\ref{th:sp5local}.
This gives $Y\in D^b(B)$ for $B=k[(P/Q)\rtimes H]$ with
$\Hom(Y,Y[n])=0$ for $n<0$ and $\End(Y)=k$.
Its image in the stable category is isomorphic to a simple module.
In the stable category of $k[P\rtimes H]$ there is a morphism
from the inflation of $Y$ to the restriction of the image
under $F$, which is an isomorphism after localisation at $Q$.
Its cone is projective on restriction to $Q$. Since $H$
centralises $Q$, each $H$-weight in this cone has multiplicity
divisible by $5$. Thus the coordinates of $z=[Y]$ agree
modulo $5$ with the $H$-weight multiplicities of the image
under $F$.

Let $\mathbf{J}$ have all entries $1$. The inverse of the Cartan
matrix of $B$ is $I-r\mathbf{J}/5$. As in the proof of
Lemma~\ref{lem:sp7localcartan}, $c=\sum_i z_i\equiv1\bmod5$ and
\[
          \frac{c^2}{5m}\le \sum_i z_i^2-\frac r5 c^2=1-\frac r5.
\]
Thus $c=1$, or $m=4$ and $c=-4$. In the first case $z$ is a
basis vector. In the second case equality holds on the left, so
$z=-\mathbf{1}$ with every entry $-1$. Two distinct possibilities
have pairing $-r/5$ under the inverse Cartan matrix of $B$.

For the difference of two linear characters compare the values
of the quadratic form defined by the inverse of the Cartan
matrix before and after applying $F$. After multiplication by $25$,
reduction modulo $25$ and division by $5$, a line with
stabiliser of order $m$ contributes
\[
          \frac m{32}\sum_j(z_j-z'_j)^2\pmod5.
\]
Indeed the weight multiplicities agree with the coordinates
modulo $5$ by restriction at the line. In the sum over $E$ the term at $1$ vanishes modulo $25$
before division by $5$, since the difference of dimensions
is divisible by $5$. The nonidentity elements fixing nonzero
vectors belong to just one pointwise stabiliser each.
The sum over such a stabiliser may include its identity
term modulo $5$ since $5\mid c-c'$.
For distinct vectors the sum of squares is $2$ modulo $5$.
For $-\mathbf1$ and a basis vector the sum is $7$. The orbit
sizes are $2,4$, respectively, so the coefficients for unequal
vectors are both $16/32$. Thus the number of coordinates in
which two entries of the array differ is preserved modulo $5$,
hence exactly.

In each row of four entries with fixed second coordinate, the
new second coordinate must be constant. Indeed four distinct
pairs at pairwise distance $1$ vary in just one coordinate,
and the second coordinate has only two possibilities. The two
rows have different new second coordinates since some distances
are $2$. Positions with the same first coordinate in different
rows must therefore still have the same first coordinate.
Consequently exactly four of the five possibilities at the
first line occur, and both possibilities at the second.

As in the proof of Lemma~\ref{lem:sp7localcollection}, first
use even shifts so that the images in the stable category are
isomorphic to the same simple module. With $\xi=y^m$ the degrees
in that proof are now $2mn$ and $2mn-1$. The change in the
alternating sum determined by the two thresholds is zero for identical vectors and
$-1$ otherwise, by the pairing above. Thus the same
ordering and shifts $[-2j]$, $0\le j<m$, give a simple-minded
collection. Indeed from position $i$ to a different position
$j$ the first even degree is $2m\mathbf1_{i>j}+2j-2i$
and the first odd degree is one less. Both are positive.
The images in the stable category are now the $m$ distinct simples, so
Proposition~\ref{prop:genorth} gives generation.
The proof of Theorem~\ref{th:sp7local} gives
the complexes on each orbit and then $G$. Indeed the calculation
there with the restriction of the glued complex only requires the
isomorphism after localisation at $Q$. It gives, for each of the
eight images under $GF$, a single nonprojective Jordan block of
length $1$ or $4$ on restriction to $Q$. Frobenius fixes
all characters of the pointwise stabilisers, as required there.
Indeed the order of each stabiliser divides $4$. Its other
eigenline is preserved by every element of $E$ normalising
the line, and conjugation by such an element acts trivially
on the pointwise stabiliser, by faithfulness on this eigenline.
Thus the same argument with tilting mutation for the cyclic
blocks applies on each orbit separately.

The argument with traces and supports in the proof of
Theorem~\ref{th:sp7three} now shows that $GF$ takes each
linear character to a shift of a linear character. The resulting labels are
distinct, since two distinct linear characters cannot be
shifts of one another. Indeed restriction to $P$ would give
a period of the trivial module if the shift were nonzero.
Apply the Hilbert series argument of Corollary~\ref{cor:sp7largelocal}
to these eight labels. Tensoring both arguments by
$\lambda'\lambda^{-1}$ changes the source from $\lambda$ to
$\lambda'$ and permutes the targets. The identity term in the
character average gives the common double pole. Thus comparison
of the coefficients of $(z-1)^{-1}$ gives $8a_\lambda=\sum_\mu a_\mu$ for
the shifts $a_\lambda$. Remove the common shift.
Let $x,y$ be the Bocksteins of the dual coordinates of the
two cyclic factors and write $S=k[x,y]$. In ordinary polynomial
degrees,
\[
 u=xy,\quad w=x^4+y^4,\quad v=x^4-y^4,\quad
 C=S^E=k[w,u^4],\quad
 R=S^K=\bigoplus_{0\le i<4,\ 0\le j<2} C u^i v^j.
\]
Indeed the exponents of a $K$-invariant monomial agree modulo
$4$, and $v^2=w^2-4u^4$. The weights of $u,v$ generate
the character group of $E/K$, of type $C_4\times C_2$.

In $\mathrm{H}^{2d}(P,k)$ the scalar involution acts by $(-1)^d$
on the homogeneous polynomials of degree $d$ and by $(-1)^{d-1}$
on the summand from the exterior square, when $d>0$.
It acts trivially on the eight linear characters.
Thus in the matrix of extensions between these characters in
cohomological degrees divisible by $4$
the entries are the eight weight spaces $Cu^iv^j$, indexed
by the differences of labels. In polynomial degree $2$ the
only arrows are those of $u$, forming two directed cycles
of length $4$. In degree $4$ the only arrows between distinct cycles are
the $v$-arrows, pairing the corresponding vertices. Hence
the induced permutation is a translation. Remove it by a
character twist. The diagonal copies of $C$ are transformed
by a common automorphism by commutation. Each $u$-arrow
is scaled and the product of the four scalars around either
cycle is the same, by the common action on $u^4$. By rescaling
at the vertices make all eight scalars equal. The commuting
squares $uv=vu$ then force the $v$-scalars to be constant in
each direction between the cycles. A further relative rescaling
makes these two constants equal. The copy of $R$ in the matrix
algebra is therefore preserved. Indeed a weight vector occurs
with the same entry at every position with the given difference
of labels, and its image has the same property. Thus every matrix
entry, and hence also the sum of the entries, transforms by
the induced automorphism of $R$.

Since $K$ acts freely off zero, the last two arguments of
Section~\ref{sec:sp7three} apply to this $R$, with all eight
weights. More explicitly, for each simple module $W$ of dimension
$2$, use degrees $4n$ or $4n+2$ according as the scalar
involution acts by $1$ or $-1$ on $W$. Summing over the characters
in the source and in the target recovers the spaces
$(S\otimes W)^K$ and $(S\otimes W^\vee)^K$ with their
contraction. The free modules on extending scalars and taking
double duals still have their generators in degree $0$, since
no nonidentity element of $K$ has eigenvalue $1$. Thus the
argument on the punctured plane splits off the trivial module
on restriction to $P$. The indecomposable image without
projective summands is a summand of induction of one
indecomposable summand of its restriction to $P$. All the
summands of the restriction are therefore conjugate and hence
trivial. The image is simple since $kE$ is semisimple.
Hence every simple goes to a simple after the common
shift. The conclusion follows from
\cite[Theorem~2.1]{hfLinck} after removal of projective
bimodule summands.
\end{proof}

\begin{lem}\label{lem:e6exfiveauto}
Every $k$-linear Morita self-equivalence of $A$ fixing the
simple classes fixes each tilting complex up to isomorphism.
\end{lem}
\begin{proof}
Use the graded basic algebra as in Lemma~\ref{lem:spsevenauto},
now from $k[x,y]/(x^5,y^5)$ with the monomial action. Write
$X_i=\{i,i+1\}$ and $Y_i=\{i,i+2\}=Y_{i+2}$. Tensoring with
the first layer gives the arrows
\[
 i^\pm\longrightarrow X_i\longrightarrow(i+1)^\pm,\qquad
 X_i\xrightarrow{a_i}Y_i\xrightarrow{b_i}X_{i+1}.
\]
There are no parallel arrows. In degree $2$ there is
one relation from each vertex to its determinant twist. All
paths between these two vertices occur with nonzero coefficient.
Indeed if $W$ is the natural module, the projection of the
alternating tensor in $W\otimes W$ through an intermediate
summand is adjoint under $W^*\otimes\det W\iso W$ to the
nonzero edge projection. The power relations have degree
$5$ and impose no further relations in degree $2$.

Fix the primitive idempotents. For the scalars induced on the
arrows by any automorphism, write $a_i,b_i$ also for their
scalars. The three path products from $X_i$ to $X_{i+1}$
must agree. These eight equations determine all scalars
on $X_i\to(i+1)^\pm$ from the other scalars. The two
relations starting at the $Y_i$ additionally require
\[
      b_i a_{i+1}=b_{i+2}a_{i+3}\qquad(i=0,1).
\]
These determine $b_0,b_1$. Thus the solutions of the scalar
equations form a torus of dimension $24-8-2=14$. Diagonal
inner automorphisms and ordinary dilation generate this torus.
Indeed the connected quiver gives dimension $13$ for the
former, and a directed cycle shows that the intersection
with dilation is finite. Thus no assumption is needed about
preservation of the relations of degree $5$ by arbitrary
arrow substitutions. The kernel on the arrows contracts to
the identity by dilation. Connectedness and the open orbit
argument of Lemma~\ref{lem:spsevenauto} prove the assertion.
\end{proof}

\begin{lem}\label{lem:e6257tilt}
Let $p=5$, $G=6.{}^2E_6(2)$ and $D=kG[257]$, with right projectives
numbered as at the start of Appendix~\ref{app:covere}.
Let $T$ be the sum of $P_5$
in degree $0$ and the complexes of minimal left
$\add(P_5)$-approximations $P_i\to P_5^{m_i}$ in degrees $-1,0$
for $i\ne5$. Then $T$ is a tilting complex with endomorphism
algebra Morita equivalent to the principal block of
$\mathrm{GO}_8^+(2)$, up to taking the opposite algebra.
The assertion also holds for block $258$.
\end{lem}
\begin{proof}
Use the theorem of Appendix~\ref{app:covere}, part \textup{(iii)},
and the calculation under \emph{The tilting complex} in its proof.
There $u=v=0$ in the two last projective characters.
In the first line of the table of summands the fixed projective
is $P_5$. The corresponding images of the $40$ arrows give an
isomorphism with the basic algebra of the principal block,
as proved there by multiplication on the $92$ nonzero spaces
of homomorphisms. The calculation uses right projectives.
Passing to the opposite principal block algebra does not
change its isomorphism type, by inversion in the group.
Conjugation by the outer involution gives the assertion for $258$.
\end{proof}

\begin{prop}\label{prop:e6exsixfive}
Let $p=5$, $G=6.L$ and let $b$ be block $257$ or $258$.
Then $b$ satisfies \eqref{eq:strong} for $\mathcal{A}(G,b,P)$.
\end{prop}
\begin{proof}
Start with block $257$ and write $D=kG[257]$. Recall
the choice of root in Appendix~\ref{app:covere}, under
\emph{The Brauer correspondent and the graded derived equivalence}.
In the subgroup $\Zent(G)\times\Omega_{10}^-(2)$ take $P$ acting
by independent rotations on two perpendicular spaces of dimension
$4$ and minus type, fixing the remaining plane of minus type.
Let $K=\mathrm{GO}_8^+(2)$ act on their sum. Then
\[
 \Cent_G(P)=\Zent(G)\times P\times C_3,\qquad \Norm_K(P)=P\rtimes E,
\]
where $C_3$ acts on the fixed plane. The three roots over the
central character of $D$ are conjugate. Take the idempotent $e$
of the root trivial on $C_3$. Its stabiliser in $\Norm_G(P)$ is
the product of $\Zent(G)$ with the subgroup of
$\Norm_K(P)\times\mathfrak{S}_3$ of pairs with the same Dickson
invariant. Projection onto $\Norm_K(P)$ and evaluation at the
central character give an isomorphism of the corner at $e$ with $A$.
The full correspondent is $\operatorname{Mat}_3(A)$.

At each line take the normalised cyclic equivalence modulo
the line and lift by Lemma~\ref{lem:centrallift}. Choose one
representative per orbit under the stabiliser of $(P,e)$ in
$\mathcal{A}(G,b,P)$ and transport, using Section~\ref{sec:cyclic}.
The only larger subgroup is $P$, so normalisation gives
compatibility in Theorem~\ref{th:glue}. $\sigma$ may be corrected
by conjugation in $\Norm_G(P)$ to fix $e$.
Write $B'$ for the Brauer correspondent of $D$,
$I\colon B'\to A$ for the Morita equivalence given by the chosen
root and $X\colon B'\to D$ for the resulting complex in the
additive quotient. Take $M_n$ as in Proposition~\ref{prop:diff}
for $X$ at $Z=1$. In the singularity category of bimodules use
$\Phi=I M_n^\vee[n]$, representing $I X^\vee$ in the sense of
Remark~\ref{rem:sp7localproduct}. This stable equivalence intertwines
$\sigma$ with the semilinear functor $\tau=I\sigma I^{-1}$ on
$A$-modules.

The bimodule of $I$ is splendid. Indeed, as a bimodule on
the two copies of $P$, the corner at $e$ is the regular
bimodule of $A$ restricted to $P\times P$. Passing to the
full block adds the conjugates on the normaliser side.
Thus its restriction to a Sylow subgroup is a permutation
module with stabilisers conjugate to $\DD P$ in
$(P\rtimes E)\times \Norm_G(P)$.

In fact $\tau$ fixes all simples individually. Consider the
action of the corrected group automorphism on $P$.
It normalises $E$, which is self-normalising in
$\mathrm{GL}_2(5)$. Indeed its diagonal subgroup is its
unique abelian subgroup of order $16$, since an element
outside has centraliser of order at most $8$ in $E$.
The diagonal subgroup has monomial normaliser. One can
therefore correct further by an element of $\Norm_G(P,e)$ to centralise
$P$. On the quotient $E$ the action is now trivial, by
faithfulness. On simples there remains at most a twist by
a linear character $\eta$ of $E$. In fact representatives of
the same element of $E$ differ by $\Cent_G(P)$, which acts by
scalars on the simple modules in the component at $e$, and the simples of $kE$ are
defined over $\FF_5$. These scalars give a character by
multiplication in the corner.

The action of $\tau$ on the stable Grothendieck group is trivial
by $\Phi$ and the action of $\sigma$ on restricted characters.
Thus $\eta-1$ is an integral combination of the restrictions
to $E$ of projective characters of $P\rtimes E$. Their values
at elements fixing a nonzero vector of $P$ are divisible by
$5$ in the ring of algebraic integers, by the formula for the
Cartan matrix in terms of the permutation character.
Such elements include $\operatorname{diag}(1,a)$ for a
generator $a$ of $\FF_5^\times$ and coordinate exchange.
The reduction of a root of unity of order prime to $5$ is
$1$ only if the root is $1$. These two elements generate $E$,
so $\eta=1$.
In fact on the corner $\tau$ is $\Frob$ up to an inner
automorphism. After these corrections the image of each $s\in E$
in the corner is $\eta(s)v_s s$ with $v_s\in P$. Indeed the
other two factors in $\Cent_G(P)$ act by scalars, and the scalar
is detected on the quotient $kE$. Since $\eta=1$, the elements
$v_s s$ form a complement to $P$. Conjugacy of complements
gives the assertion.

Use the principal block of $K$ as intermediate algebra.
For $\Omega_8^+(2)$ take the simply connected algebraic
group in characteristic $2$ and the torus of two negative
$2$-cycles. Its rational points are $P$, a Sylow subgroup.
On the natural module its eight weights on $P$ are distinct,
the four nontrivial characters of each coordinate. Thus
the algebraic centraliser is the torus, since opposite
weight spaces pair. The calculation is unchanged under the
central isogeny in characteristic $2$. Centralisers of lines
are connected by the simply connected centraliser theorem.
The signed cycles have a regular complex eigenvector with
coordinates $(1,\mathrm{i},2,2\mathrm{i})$ in suitable order.
The action of $K$ is induced by inner automorphisms
and the diagram involution. After conjugation to preserve
$P$ it also preserves its centraliser, the torus.
Thus Corollary~\ref{cor:dlregular} applies with this action
and Frobenius on the coefficients. Use the proof of
Proposition~\ref{prop:up} for the extension of index $2$,
taking the group generated by conjugations by $\Norm_K(P)$ and
Frobenius. The complex for $\Omega_8^+(2)$ is invariant under
this restricted action, as required in that proof. This gives
a Frobenius-invariant splendid Rickard equivalence of the
principal block of $K$ with $A$.
Indeed $P$ is normal and self-centralising in $\Norm_K(P)$, so
there is only one block of $K$ of full defect.
The induced isomorphism on Grothendieck groups of modules
commutes with Frobenius. Since Frobenius fixes every simple
$A$-module up to isomorphism, it fixes all simple modules
of this principal block and their projective covers up to
isomorphism.

By Lemma~\ref{lem:e6257tilt} the endomorphism algebra of the
sum of $P_5$ and the minimal left approximations
$P_i\to P_5^{m_i}$ for $i\ne5$ is Morita equivalent to the
principal block of $K$, up to taking the opposite algebra.
With these conventions the inverse mutation works as follows.
Let $H$ be the endomorphism algebra in Lemma~\ref{lem:e6257tilt}.
The standard equivalence on right modules from $H$ to $D$
takes the indecomposable projectives $Q_i$ to the corresponding
summands of the tilting complex. For $i\ne5$ the inverse
equivalence therefore sends $P_i$ to the shifted cone of
$Q_5^{m_i}\to Q_i$, with $Q_i$ in degree $1$. This map is
a minimal right $\add(Q_5)$-approximation. Indeed any map
from $P_5$ to the complex $[P_i\to P_5^{m_i}]$ factors through
the term of degree $0$. A direct summand of this term mapping
to zero up to homotopy would be a summand of $P_i$.
Dualising over $k$ on the two sides gives the equivalence on
left modules, since the algebras are symmetric. Let $U$ be the
resulting composite from $D$ through the principal block of
$K$ to $A$. By uniqueness of minimal approximations the additive
closure of $U(D)$ is invariant under $\Frob$ on $A$. This
argument requires no equivariance of the algebra isomorphism
in Appendix~\ref{app:covere}.

Apply Proposition~\ref{prop:wreathfive} to $\Phi U^{-1}$,
represented as a stable equivalence of Morita type by the
proof of Lemma~\ref{lem:recognition}. Write $G_0$ for the
resulting stable self-equivalence and $V$ for the shifted Morita equivalence representing
$G_0\Phi U^{-1}$. The equivalence $G_0$ is invariant under $\tau$ by
the description of $\tau$ on the corner at $e$. The semilinear Morita
equivalence $V^{-1}\tau V$ preserves the simples individually.
Composing with $\Frob^{-1}$ gives a linear Morita equivalence
fixing the simple modules up to isomorphism.
By Lemma~\ref{lem:e6exfiveauto} and the invariance of the
additive closure of $U(D)$ under $\Frob$, $VU(D)$ is invariant up to
additive closure under $\tau$. The images of the simples
under $VU$ are therefore invariant as a set, by detection
of cohomology by the projectives. In the stable category they
are isomorphic to the corresponding images under $G_0\Phi$ by
cancellation in the singularity category of bimodules.
As in Proposition~\ref{prop:spseven}, form
\[
        C=I^{-1}G_0 I X^\vee\colon D\longrightarrow B'
\]
in the additive quotient. Use the glued complex for
$G_0$, including the shift in Remark~\ref{rem:sp7localproduct}
in its stable class and adjusting the shift of $V$ accordingly.
The Morita factors cancel at the maximal Brauer pair and the terms
at the lines do not contribute there. Indeed the Brauer tensor
formula gives the same action at $\DD P$ as for $I^{-1} I$,
since the glued self-equivalence has the regular bimodule there.
The product is invariant under $\sigma$ since $X$ is invariant,
$I$ intertwines $\sigma$ and $\tau$, and $G_0$ is invariant
under $\tau$. It remains invertible modulo projective bimodules
and its terms are $5$-permutation bimodules with twisted diagonal
vertices. By that remark the class
of $C$ in the singularity category equals that of $I^{-1}VU$.
Apply Proposition~\ref{prop:diff} to $C^\vee$ with bottom degree
$m$, giving $M_m[-m]$ in the singularity category. Thus the images
of the simple $D$-modules under $I^{-1}VU$, shifted by $[-m]$,
lift their images under $M_m^\vee$. Apply
Proposition~\ref{prop:realize} to $C^\vee$. This gives the result
for $257$, and conjugation by the outer involution gives $258$.
\end{proof}

\subsection{The double cover at \texorpdfstring{$7$}{7}}
\begin{lem}\label{lem:e673}
Let $p=7$. Then the basic algebras of $2.L[73]$ and
$2.F_4(2)[58]$ have dimensions $296$ and $287$, respectively.
The nine mutations in Appendix~\ref{app:coverf}
take the second algebra to the first.
\end{lem}
\begin{proof}
Take the decomposition matrix determined in
Appendix~\ref{app:coverg}.
The dimensions and the nine changes of generators are given in
Appendix~\ref{app:coverf} under \emph{The two basic algebras}
and \emph{The nine complexes}. The algebra isomorphism is
the one under \emph{The final algebra map} there, given by
the images of the $70$ arrows and verified on all $4436$
composable pairs of basis elements.
\end{proof}

\subsection{The group \texorpdfstring{$6.L$ at $7$}{6.L at 7}}

\begin{lem}\label{lem:231zero}
There is a standard derived equivalence between the basic
algebras of $6.L[231]$ and $2.F_4(2)[58]$. Seven left
mutations on the first side and one on the second give
isomorphic basic algebras of dimension $292$. Every mutation
in either direction preserves invariance of the individual
tilting summands under $\Frob$.
\end{lem}
\begin{proof}
Use the decomposition matrix obtained in
Appendix~\ref{app:coverh}, interchanging the two characters
$515,517$ throughout if necessary. Under \emph{The equivalence of the identity
components} in that appendix, the sets of projectives left
unchanged in the successive mutations are first $\{18,20\}$,
then $\{5,11,19\}$ and then the complement of $\{1,17,18,20\}$
five times. On the second side only the third projective,
with head of Brauer character $95$, is left unchanged. In
the calculation with right
projectives the successive dimensions on the first side are
\[
                   285,305,357,375,367,342,292.
\]
Use the algebra isomorphism in that paragraph, verified
by substitution in the multiplication table. Passing to
opposite algebras gives the equivalence for left modules.

At each step the unchanged summands and the maps of minimal
left approximation determine the cones up to isomorphism.
In the inverse direction use minimal right approximations,
obtained by rotating the triangles. Indeed maps from an
unchanged summand to the cone factor through the middle term,
and a redundant summand would split off the initial
indecomposable. Thus an action fixing the summands individually
continues to do so, in either direction. An isomorphism of
endomorphism algebras merely permutes the indices of the
indecomposable summands.
\end{proof}

\subsection{All covers of the twisted group at \texorpdfstring{$7$}{7}}

\begin{prop}\label{prop:e6exseven}
Let $p=7$, $L={}^2E_6(2)$ and let $G$ be any perfect central
cover of $L$, including $L$ itself. Let $b$ be a block of $G$
of full defect. Then $b$ satisfies \eqref{eq:strong} for
$\mathcal{A}(G,b,P)$. In particular this holds for the faithful
blocks $73$ of $2.L$, $77,78$ of $3.L$ and $231,232$ of $6.L$.
\end{prop}
\begin{proof}
Use the decomposition matrices and mutations of
Appendices~\ref{app:coverf}--\ref{app:coverh} and construct the splendid
complexes by the method of Section~\ref{sec:spseven}.

Let $P\in\operatorname{Syl}_7(F_4(2))$ inside $L$.
By \cite[Section~4, Table~3 and the following paragraph]{Sam17}
the normalisers in $F_4(2)$ and $L$ have the same order $3528$
and hence coincide, with $\Cent_L(P)=P$ and
\[
             \Norm_L(P)=P\rtimes E,\qquad
             E=C_3\times\mathrm{SL}_2(3).
\]
The action is the one in Section~\ref{sec:spseven}. Indeed
the quaternion subgroup acts absolutely irreducibly as its
central involution acts by $-1$. The central subgroup of order
$3$ acts by scalars and maps isomorphically under determinant to the
squares. Thus the kernel of determinant can be used as
the second factor.

For any of the covers let $Z=\Zent(G)$ and write $P$ also for
the unique Sylow subgroup in the inverse image of $P$. Then
\[
       \Norm_G(P)\iso Z\times(P\rtimes E),\qquad \Cent_G(P)=Z\times P.
\]
For the $3$-part the extension splits on $F_4(2)$ by
perfection and its multiplier of order $2$. The $2$-part of
$Z$ has exponent dividing $2$. For this part, restriction
to a Sylow $2$-subgroup $Q_8$ of the normaliser is injective
on second cohomology by transfer. An element of order
$3$ in $\mathrm{SL}_2(3)$ cycles the three cyclic subgroups of
order $4$. Work here in the extension by the $2$-part alone.
A lift of that element acts trivially on the inverse image of
the central involution. Indeed its action there is translation
by a central element of order at most $2$, and its cube is
trivial. Thus for lifts
$x,y$ of two quaternion generators,
$x^2=y^2=(xy)^2$, since changing a lift does not change its
square in this extension. It follows that $xyx^{-1}=y^{-1}$
and $y^4=1$. The quaternion presentation now gives a complement.
Taking both central factors proves the splitting.

Each character $\lambda$ of $Z$ gives one block of the
centraliser, hence one block of the normaliser and one
block $b$ of $G$ of full defect by Brauer correspondence. Here
$P$ is a normal Sylow subgroup of the normaliser, so every
block there has full defect. The local algebra at $\lambda$
is $A=k[P\rtimes E]$. Since the exponent of $Z$ divides $6$,
all these characters are defined over $\FF_7$ and the action
on coefficients of $A$ is $\Frob$ for any splitting. Thus
$\mathcal{A}(G,b,P)=\Aut(G)_{P,b}\times\langle\Frob\rangle$.

In $\operatorname{Out}(L)\iso\mathfrak{S}_3$ the stabilisers
of characters of the centre of the universal cover are as follows.
\[
\begin{array}{c|cccc}
 |\lambda|&1&2&3&6\\\hline
 \text{quotient}&L&2.L&3.L&6.L\\
 \text{stabiliser}&\mathfrak{S}_3&C_2&C_3&1
\end{array}
\]
Indeed the action on the three nontrivial characters of the
$2$-part is the natural permutation action and that on the
$3$-part is by the sign, as in the stabiliser calculation
at the start of this section. Lifts to the universal cover
are unique by perfection. The stabiliser at a given quotient
is obtained by also preserving the kernel defining that
quotient. An inner correction suffices to normalise $P$.
For $L$ and $3.L$ apply Proposition~\ref{prop:e67mixed},
since $3.L$ is the simply connected group and
$\operatorname{ord}_7(2)=3$. In particular this includes the
diagonal automorphisms of order $3$ on the faithful blocks of $3.L$.

For $2.L[73]$ the outer involution acts by inner automorphisms
on both block algebras, by the argument with the two covering
idempotents at the beginning of the section. For $6.L$ the
outer involution exchanges $231,232$ and no power of $\Frob$
reverses this exchange. Thus in both cases it suffices to prove
invariance under $\Frob$.

For either exceptional cover use the construction at the
lines in Proposition~\ref{prop:spseven} to obtain the invariant stable
equivalence of Morita type $\Phi$ to $A$. Only the normaliser
calculation just given and the cyclic quotients at the line
centralisers are used here.

For the standard equivalence $U$ start with the principal
block of $F_4(2)$ and take the inverse of the $36$ mutations
of Proposition~\ref{prop:seven72orders} to reach $2.F_4(2)[58]$.
For $73$ take the nine mutations of Lemma~\ref{lem:e673}.
For $231$ use Lemma~\ref{lem:231zero}. This gives a tilting
complex over $A$ for each of $73,231$. Write $U$ for the
resulting equivalence from the block to $A$.

Frobenius fixes every summand of the initial tilting complex
over $A$ for the principal block, by the proof of
Proposition~\ref{prop:spseven}.
Uniqueness of minimal approximations preserves this assertion
for their cones in either direction of mutation, as in the proof of Lemma~\ref{lem:231zero}. An isomorphism
of endomorphism algebras only permutes their indices. Thus the
construction for $\Phi U^{-1}$ in the proof of
Proposition~\ref{prop:spseven} applies.
By Theorems~\ref{th:sp7local} and~\ref{th:sp7three} there is
a Frobenius-invariant stable self-equivalence whose composite
with $\Phi U^{-1}$ is represented by a shifted Morita
equivalence $V$. Since $V^{-1}\via{\Frob}{V}$ fixes the simple
modules of $A$, Lemma~\ref{lem:spsevenauto} gives invariance of
the tilting complex for $VU$. Lifting and normalising as in
Proposition~\ref{prop:spseven} gives the required splendid complex.
The inner actions for $73$ fix its isomorphism class.
Conjugation by the outer involution gives the result for $232$.

Finally let $K=\ker\lambda\le Z$. Every element of
$\mathcal{A}(G,b,P)$ preserves $K$. Multiplication by the
central average of $K$ gives isomorphisms of the two block
algebras with their counterparts on $G/K$ and
$\Norm_{G/K}(PK/K)$, since the inverse image of this normaliser
normalises the unique Sylow subgroup over $PK/K$. Inflation of
the complex from the faithful quotient preserves the Rickard
identities under these isomorphisms. For $R\le P$ the inverse image
of the diagonal subgroup of $RK/K$ is $(K\times K)\DD R$.
The permutation module on its cosets is a summand of the
permutation module on the cosets of $\DD R$, by averaging
over $K\times K$.
Centralisers of $P$ also correspond modulo $K$, since a
commutator map from $P$ into $K$ is trivial. The fixed
permutation bases at $\Delta P$ and their summands thus
give the inflation of the Brauer construction at $\DD P$
and preserve normalisation. All the actions descend and commute
with inflation. This includes the covers with noncyclic centre.
\end{proof}

\paragraph{Block numbers.}
The blocks of full defect on every central cover are as follows,
grouped by the order of the central character.
Here the last two rows denote the covers with noncyclic centre.
\[
\begin{array}{c|c|c|c|c}
G&1&2&3&6\\\hline
L&1&&&\\
2.L&1&73&&\\
3.L&1&&77,78&\\
6.L&1&73&111,112&231,232\\
2^2.L&1&73,107,141&&\\
(2^2\times3).L&1&73,279,361&111,112&231,232,313,314,395,396
\end{array}
\]
Take the blocks of defect $2$ in \cite{CTblLib,GAP}. For each
ordinary irreducible character $\chi$ in such a block take the
least common multiple of the orders of the roots of unity
$\chi(z)/\chi(1)$ for $z\in \Zent(G)$. All $27$ characters in a
block give the same central character, distinct for different
blocks of full defect in that group. On $7$-regular classes
$\chi(g^7)=\chi(g)$ for every such $\chi$.

\begin{rem}\label{rem:e67diagonal}
The following calculation determines the action of a diagonal automorphism in the
triple cover up to the choice of the two orbits of lines
and of an outer generator.

Let $G=3.L$. Consider block $77$, since the outer involution
interchanges $77,78$. A generator $\delta$ of the group of diagonal outer
automorphisms has a representative fixing $P$ pointwise.
Indeed, after normalising $P$ its image in
$\Norm_{\mathrm{GL}_2(7)}(E)/E$ has order dividing $3$. The quotient
has order prime to $3$ since $|E|_3=|\mathrm{GL}_2(7)|_3=9$.
Compose with conjugation by an element of $\Norm_G(P)$. The
resulting automorphism fixes
$\Zent(G)$ and acts trivially on $\Norm_G(P)/\Cent_G(P)$. On a complement
$E$ it sends $s$ to $z_s v_s s$, with $z_s\in \Zent(G)$ and
$v_s\in P$. Conjugation by an element of $P$ removes $v_s$
since $\mathrm{H}^1(E,P)=0$. The action on $A$ is therefore a twist by
the linear character $\mu(s)=\lambda(z_s)$, up to inversion
according to the convention for the action.

Use the class fusions from $3.L$ to $L$ and from $L$ to $L.3$
in \cite{CTblLib,GAP}. The image of a class under $\delta$ must
have the same image in $L.3$. If the image in $L$ belongs
to an orbit of length $3$, its image under $\delta$ in $L$
must be different. Compare each ordinary character in block $77$
on the $7$-regular classes with every character
of that block. At each class its value must occur among the
values of the second character on the allowed images. Only
$235,319,333$ can be fixed and they have no other possible
images. For each other character the possibilities are the
other two characters in a triple. These triples are
$\{i,i+2,i+4\}$ for
\[
               i=131,153,165,199,211,237,265,293 .
\]
Since the induced permutation has order dividing $3$, it
cycles each triple. Thus $\delta$ fixes three ordinary characters. The restricted
characters have rank $21$ and the differences within these
triples have rank $14$. They span the image of $\delta-1$ on
the Brauer character space, so there are seven
$3$-cycles and no fixed simple modules.

By Proposition~\ref{prop:e6exseven} the integral Grothendieck
groups on simples are isomorphic with this action. Consequently
$\mu$ cannot be trivial on the scalar $C_3$ of $E$. Otherwise
the three simple modules of dimension $3$, obtained from the
unique such simple of $\mathrm{SL}_2(3)$, would all be fixed.
In fact $\mu$ is nontrivial on the second factor as well.
The Rickard complex is invariant under the action of $\delta$
on both sides, so the induced isomorphism of centres is
$\delta$-equivariant. To compute the trace of $\delta$,
take the class sums over the Witt ring and project the centre
by the lifted block idempotent. This direct summand reduces
to the block centre over $k$. Over a splitting field of
characteristic $0$ the primitive central idempotents of the
block give a permutation basis. Exactly three are fixed,
so the trace is $3$ also in $k$. On $A$ the twist lifts
by the same roots of unity, so its trace is the number of
fixed ordinary characters modulo $7$. None of the $21$
inflated from $E$ is fixed. The other six are induced from
the two orbits of nontrivial characters of $P$, with three
extensions for each cyclic stabiliser of order $3$.
Each stabiliser projects isomorphically to the scalar factor,
since no nonidentity element of $\mathrm{SL}_2(3)$ fixes a
nonzero vector in the dual plane. Thus a twist nontrivial
only on the scalar factor would fix none of these six,
contrary to the trace. Exactly three are fixed, so $\mu$
is trivial on just one of the two stabilisers. They represent
the same two conjugacy classes of subgroups as the pointwise
line stabilisers on $P$, by the two eigenlines of each
noncentral element of order $3$ fixing a vector.

The involution interchanging $77,78$ agrees with complex
conjugation on all but sixteen ordinary characters of $77$.
On $231$ it agrees on every character, as used in the twisted
indicator calculation in Appendix~\ref{app:coverh}. In both cases induce to the extension
of index $2$, restrict and subtract the original character.
\end{rem}

\subsection{The sporadic groups and exceptional covers at \texorpdfstring{$5$}{5}}\label{sec:r5five}

\begin{lem}\label{lem:r5fivelattice}
Let $p=5$ and let $Q\le\mathbb{M}$ be generated by an element of
class $5\mathrm{A}$. Then there is a self-dual $W(k)\mathbb{M}$-lattice
$L$ of character $\chi_2$ with
\[
 L|_Q\simeq W(k)^{133}\oplus (W(k)Q)^{39350}.
\]
\end{lem}
\begin{proof}
Use the case $p=5$ of the first theorem of Appendix~\ref{app:fiveres}.
The perfect symmetric invariant pairing there gives an isomorphism of the
lattice with its dual.
\end{proof}

\begin{cor}\label{cor:r5five}
Let $p=5$. Then the $28$ sporadic blocks, blocks $78,79$ of
$2.{}^2E_6(2)$ and blocks $257,258$ of $6.{}^2E_6(2)$
satisfy \eqref{eq:strong}.
\end{cor}

\begin{proof}
For the $25$ blocks of Proposition~\ref{spfive:twentyfive}
use Propositions~\ref{prop:j2}, \ref{prop:he5}, \ref{prop:suzfive}
and~\ref{prop:fi5}, with Corollaries~\ref{cor:g2replay}
and~\ref{cor:dlregular}. These give two, one, seven and fifteen
blocks, respectively, including invariance for actions
interchanging central characters.

For blocks $2$ and $8$ of the Baby Monster use
Corollaries~\ref{cor:b2done} and~\ref{cor:b8done}.
Proposition~\ref{prop:m5verified} then gives the assertion
for block $4$ of the Monster. The restriction of the lattice
of degree $196883$ used in Appendix~\ref{app:fiveres} for
this comparison is the one in Lemma~\ref{lem:r5fivelattice}.

For the double cover of $L$ apply Propositions~\ref{prop:e6excomplete}
and~\ref{prop:e679complete}. For blocks $257,258$ of
$6.L$ apply Proposition~\ref{prop:e6exsixfive}.
\end{proof}

\section{Sporadic blocks with inertial quotient of order \texorpdfstring{$144$}{144} at \texorpdfstring{$p=7$}{p=7}}\label{sec:sevenlarge}

Let $p=7$, $k=\overline{\FF}_7$, $J=F_4(2){:}2$, $T=\mathrm{Th}$
and $H=2.\mathbb{B}$. Use the numbering of the GAP
Character Table Library~\cite{CTblLib,GAP}.
Let $C$ be the principal block of $kJ$ and let $D$ be one of the
five block algebras
\[
 T[1],\qquad \mathbb{B}[1],\qquad H[73],\qquad
 \mathbb{M}[2],\qquad \mathbb{B}[2].
\]
The proof of~\eqref{eq:strong} for $D$ uses the stable equivalences
in Section~\ref{spor:seven}. It requires knowing how the simple
modules correspond under these equivalences. This will make it possible
to choose tilting complexes for $C$ and $D$ whose indecomposable
summands are fixed up to isomorphism by $\Frob$.

\subsection{The principal block of \texorpdfstring{$F_4(2){:}2$}{F4(2):2}}

\begin{lem}\label{lem:fourtseven}
Let $G=F_4(2)$ and let $P$ be a Sylow $7$-subgroup of $G$.
Then for $G$ and for $J$ there is a splendid Rickard
complex between the principal block and its Brauer correspondent,
normalised at $P$ and fixed up to isomorphism by $\Frob$
and simultaneous conjugation by $\Norm_J(P)$. For $J$ the
complex can also be chosen invariant under tensoring with
the nontrivial linear character of $J/G$ on the left and
its restriction to $\Norm_J(P)$ on the right.
\end{lem}

\begin{proof}
As in \S1 of Appendix~\ref{app:torus} let $\mathbf{G}$ be the
split group of type $\mathsf{F}_4$ with Frobenius endomorphism $F$ over $\FF_2$.
Take the torus $\mathbf{T}$ of type $w=(s_1s_2s_3s_4)^4$
with the numbering used there. By that calculation
one may take $P=\mathbf{T}^F$, and
\[
 w+w^{-1}=-1,\qquad P\iso C_7^2,\qquad \Cent_{\mathbf{G}}(P)=\mathbf{T}.
\]
Let $W$ be the Weyl group of $\mathbf{G}$.
The claim is that $\Cent_{\mathbf{G}}(Q)$ is connected for each subgroup
$Q$ of $P$ of order~$7$. Write $a,b$ for the two basis vectors
for $P$ in the coordinates of \S1 of that appendix. Thus
$a=(0,1,3,1)^{\mathrm{t}}$ and $b=(1,0,1,2)^{\mathrm{t}}$.
For $u=a$ and for each $u=b+ia$, $i\in\FF_7$, six roots
vanish on $u$ by \S5. Counting in the same list of Weyl
group matrices gives
\[
                  \bigl|\{v\in W\mid v^{\mathrm{t}}u=u\}\bigr|=6.
\]
The Weyl group of the six roots lies in the stabiliser of $u$.
Thus they form a system of type $\mathsf{A}_2$, since the Weyl group
of $\mathsf{A}_1^3$ has order~$8$. Their Weyl group equals the stabiliser.
Every component of $\Cent_{\mathbf{G}}(Q)$ has a representative
normalising $\mathbf{T}$, by conjugacy of maximal tori in the
identity component. Hence $\Cent_{\mathbf{G}}(Q)$ is connected.

The two eigenspaces of $w$ on the cocharacter lattice
tensored with $\mathbb{C}$ are conjugate and span the whole
space. No root vanishes identically on either eigenspace,
since it would then vanish on both. Hence each eigenspace
contains a vector on which all roots are nonzero.
By \S5 of Appendix~\ref{app:torus} the
exceptional isogeny inducing the graph automorphism of $G$
has square $F$. It commutes with $F$ and induces a bijection
on $\mathbf{G}(\overline{\FF}_2)$. Together with conjugations
by elements of $G$ it induces the automorphisms of $G$ coming
from $\Norm_J(P)$.
Corollary~\ref{cor:dlregular} now gives the assertion for $G$.

The action of $\Norm_J(P)/P$ on $P$ is faithful
by \S5 of Appendix~\ref{app:torus}.
Since $\Cent_J(P)=P$, only the principal block of $kJ$ has
defect group $P$, by Brauer's first main theorem
\cite[Theorem~6.7.6]{Linck}. Tensoring with the linear character
of order~$2$ preserves this block. Thus Lemma~\ref{lem:jaup}
applies to $G\lhd J$.
\end{proof}

\subsection{The Brauer correspondents and the action of Frobenius}

By the proof of Lemma~\ref{seven:large} all six blocks
have elementary abelian defect groups of order~$49$. For
each block choose a defect group $P$ and an isomorphism
$P\iso C_7^2$ under which the inertial quotient acts as
$E=\Norm_{\mathrm{GL}_2(7)}(Q_8)$, where $Q_8$ is a quaternion
subgroup of order~$8$. Write $N=P\rtimes E$ and $A=kN$.

\begin{lem}\label{lem:sevenlargeplane}
Let $b$ be one of the six blocks. Then the following hold.
\begin{enumerate}
\item[\textup{(i)}] The automorphism $\Frob$ fixes the isomorphism class
of each simple module of $b$.
\item[\textup{(ii)}] The Brauer correspondent of $b$ is isomorphic to
$\operatorname{Mat}_r(A)$, where $r=2$ for $H[73]$, $r=7$
for $\mathbb{M}[2]$ and $r=1$ otherwise. There is a splendid
Morita equivalence with $A$ induced by a bimodule fixed up
to isomorphism by $\Frob$.
\end{enumerate}
\end{lem}

\begin{proof}
For each block $b$ let $U_b$ be the matrix of values of the
ordinary irreducible characters in $b$ on the $7$-regular
classes. Let $U'_b$ be obtained by replacing each class
representative $x$ by $x^7$. From the character tables,
the distributions of the ordinary characters into blocks
and the maps $x\mapsto x^7$ on the classes in the GAP
Character Table Library~\cite{CTblLib,GAP} it follows in all
six cases that
\[
 d(b)=2,\qquad k(b)=27,\qquad
 \operatorname{rank} U_b=24,\qquad U'_b=U_b,
\]
where $d(b)$ denotes the defect. For $H[73]$ the central
involution acts as $-1$ in all $27$ representations. The rows
of $U_b$ span the space of Brauer characters of $b$ over
$\mathbb{C}$. Thus each irreducible Brauer character takes
the same value at $x^7$ as at $x$. This proves (i),
since $\Frob$ raises the eigenvalues of $x$ to their
seventh powers.

For (ii) let $G$ be the group of $b$, write $L=\Norm_G(P)$
and let $K$ be the kernel of the projection
$L\to N$ in the proof of Lemma~\ref{seven:large}.
Thus $K$ is trivial for $J,T$ and is respectively
$\mathrm{PSL}_2(7)$, $D_8$ and $D_8/\Zent(D_8)$ for
$\mathbb{M},H$ and $\mathbb{B}$, where $D_i$ is dihedral
of order $i$. The argument uses the descriptions by An and
Wilson~\cite[Section~3, Table~1 and pp.~123--124]{AW04},
\cite[Proposition~4.1, Table~1, Lemma~4.3(c) and proof of
Theorem~4.4]{AW10}. The proof of Lemma~\ref{seven:large}
shows that the Brauer correspondent covers a block $e_V$
of $kK$ of defect~$0$.
Its unique simple module $V$ extends to an $L$-module
$\widehat V$, giving the isomorphism
\[
 kLe_V\xrightarrow{\ \sim\ }\End_k(V)\otimes_k kN,\qquad
 ge_V\longmapsto\widehat V(g)\otimes gK.
\]
For $J,T$ take the trivial module. The extensions for $\mathbb{B}$ are linear with values in
$\{1,-1\}$, and for $\mathbb{M}$ use the augmentation
module on eight points. These are defined over $\FF_7$.
For $H[73]$ take the representation of $D_{16}$ in which
a rotation of order~$8$ acts with eigenvalues
$\zeta,\zeta^{-1}$, with $\zeta\in k^\times$ of order~$8$,
and a reflection interchanges the two basis vectors.
The restriction of the representation to $D_8$ is irreducible,
since the two
eigenlines of the square of the rotation are interchanged
by a reflection in $D_8$.
Since $\zeta^7=\zeta^{-1}$, this extension too is fixed
up to isomorphism by $\Frob$.

The corresponding Morita equivalence is induced by
$\widehat V\otimes_k kN$, with $L$ acting diagonally.
The restriction of $kN$ to $P\times P$ is a sum of permutation
modules with stabilisers conjugate in $N\times N$ to $\DD P$.
For $\mathbb{M}$ a Sylow $7$-subgroup of $L$ is $P\times R$,
where $R$ is a Sylow $7$-subgroup of $\mathrm{PSL}_2(7)$.
Here $P$ acts trivially on $\widehat V$, and the augmentation
module is free on restriction to $R$, since
$R$ has a fixed point and one regular orbit. In every other
case $P$ is Sylow in $L$ and acts trivially on $\widehat V$.
This proves that the bimodule is splendid, and the choice of
$\widehat V$ gives the assertion about $\Frob$.
\end{proof}

\subsection{Tilting complexes and splendid Rickard equivalences}

\begin{prop}\label{prop:sevenlarge}
Let $D=kGb$ be one of the five sporadic blocks. Then
\eqref{eq:strong} holds for $D$ if and only if there are
tilting complexes $T_D$ and $T_C$ of left modules for $D$
and $C$, respectively, fixed up to isomorphism by $\Frob$,
with pairwise nonisomorphic indecomposable summands in each
complex and with
\begin{equation}\label{eq:sevenlargeordinary}
  \End_{K^b(D\text{-}\proj)}(T_D)
       \ \iso\
  \End_{K^b(C\text{-}\proj)}(T_C)
\end{equation}
as $k$-algebras. One may replace $C$ by $A$ in this condition.
In either form one may require $T_D$ to be concentrated in
degree~$0$.
\end{prop}

\begin{proof}
By Lemmas~\ref{lem:fourtseven} and~\ref{lem:sevenlargeplane}
there is a splendid Rickard equivalence between $C$ and $A$
fixed up to isomorphism by $\Frob$. Thus either algebra can
be used in~\eqref{eq:sevenlargeordinary}. If~\eqref{eq:strong}
holds, then it applies to the group generated by $\Frob$ and
conjugations by elements of $\Norm_G(P)$. Composing with the Morita
equivalence of Lemma~\ref{lem:sevenlargeplane} gives an
equivalence from $D$ to $A$. Take one copy of each indecomposable
projective $D$-module in degree~$0$ and its image under this
equivalence. The two direct sums have the required properties.

Conversely, suppose that~\eqref{eq:sevenlargeordinary} holds
with $A$ in place of $C$, and write $T_A$ for the complex on
$A$. By \cite[Theorem~6.4]{Rick89} and
\cite[Corollary~3.5]{Rick91} there is a standard equivalence
$V$ from $D$ to $A$ taking $T_D$ to $T_A$. Indeed, for left
modules the common intermediate algebra is the opposite of
the endomorphism algebra in~\eqref{eq:sevenlargeordinary}.
There is no assumption that the isomorphism in that equation
commutes with $\Frob$.

First construct an invertible complex from $D$ to its Brauer
correspondent in the additive quotient of Section~\ref{sec:glue}.
Take $\Gamma$ generated by $\Frob$ and conjugation by elements
of $\Norm_G(P)$. The maximal Brauer pair $(P,e)$ is unique for
this $P$. Indeed, in the notation of the proof of
Lemma~\ref{lem:sevenlargeplane}, $\Cent_G(P)=P\times K$
and $e=1\otimes e_V$ is invariant under $\Norm_G(P)$.
In particular $\Gamma$ fixes $(P,e)$. Use the regular
bimodule of $k\Cent_G(P)e$ for $X^P$.
For a subgroup $Q$ of $P$ of order~$7$ the block
$e_Q$ of $\Cent_G(Q)$ has defect group $P$, so its image
modulo $Q$ has cyclic defect. Apply the construction for
cyclic defect groups in Section~\ref{sec:cyclic} and
Lemma~\ref{lem:centrallift}, with the action of the
stabiliser of $Q$ in $\Gamma$. This gives $X^Q$ with
trivial $\DD Q$-action. Do this for one $Q$ in each
$E$-orbit and use conjugation for the others. This
gives~\eqref{eq:equivloc}. For $Q<R\le P$, $R=P$,
so normalisation gives~\eqref{eq:transloc}.
Apply Theorem~\ref{th:glue}. Compose the dual of the resulting
complex with the Morita equivalence to $A$ in Lemma~\ref{lem:sevenlargeplane}.
Let $\Phi$ denote the stable equivalence of Morita type induced
by the composite.

For a complex $U$ of bimodules inducing a standard equivalence
write $[U]$ for its image in the singularity category of
bimodules. For an invertible complex in the additive quotient
use the class of $M_n[-n]$ in the notation of
Proposition~\ref{prop:diff}. These assignments respect products
by Remark~\ref{rem:sp7localproduct} and the proof of
Lemma~\ref{lem:recognition}. Apply
Corollary~\ref{cor:sp7largelocal} to the stable equivalence
$\Phi\overline V^{-1}$, where $\overline V$ is induced by $V$.
As in the proof of Corollary~\ref{cor:sp7largeordinary}, this
gives an invertible complex $S$ from $D$ to $A$ in the additive
quotient, invariant under $\Frob$, and a shift $M$ of a Morita
self-equivalence of $A$ such that
\[
                 [S]=[W],\qquad W=MV .
\]
Here products are in the order of composition. Use the
tensor product of complexes in the additive quotient for $S$
and the derived tensor product of bimodule complexes for $W$.

Write $\sigma=\Frob$. By the proof of
Corollary~\ref{cor:sp7largeordinary} every simple $A$-module
is fixed up to isomorphism by $\sigma$, and every Morita
self-equivalence of $A$ fixing the isomorphism classes of
the simple modules fixes those of the tilting complexes.
Since $\sigma$ acts trivially on the set of simple modules
up to isomorphism, $M$ and $\via{\sigma}{M}$ induce the
same permutation of that set after removing their common
shift. Hence $M^{-1}\via{\sigma}{M}$ fixes $T_A$ up to
isomorphism. As both $T_A$ and $T_D$ are fixed by $\sigma$,
so is $W(T_D)$.

Apply Lemma~\ref{lem:planecomparison} with $U=V$ and with
$\sigma$ on both sides. By Lemma~\ref{lem:sevenlargeplane},
$A$ is a single block. The complex $S$ in the additive quotient
at $Z=1$ has $p$-permutation terms with twisted diagonal vertices
by the gluing construction and composition with the splendid
Morita equivalence. Here $[S]=[MV]$, and the preceding argument verifies
the condition on $M^{-1}\via{\sigma}{M}$. Thus $D$ admits a
normalised splendid equivalence with its Brauer correspondent
invariant under $\sigma$.

By~\cite[pp.~177, 216 and~228]{Atlas85}, $T,\mathbb{B}$ and
$\mathbb{M}$ have trivial outer automorphism groups. An
automorphism of $H$ inducing the identity on $\mathbb{B}$ differs from the identity
by a homomorphism to $\Zent(H)$, trivial since $H$ is perfect.
Thus also for $H$ every automorphism stabilising $P$ is
conjugation by an element of its normaliser. Conjugation
by the same element on both sides preserves the isomorphism
class of the complex. This
proves~\eqref{eq:strong} for the whole group
$\mathcal{A}(G,b,P)$ of the block in question.
\end{proof}

\subsection{The images of the simple modules}

\begin{cor}\label{cor:r5seven}
Let $b$ be one of the five sporadic blocks, $G$ its group,
$D=kGb$ and $P$ a defect group of $b$. Then there are
tilting complexes satisfying~\eqref{eq:sevenlargeordinary}
such that $\Frob$ fixes the isomorphism class of every
indecomposable summand on both sides. Moreover,
\eqref{eq:strong} holds with $\Lambda=\mathcal{A}(G,b,P)$.
\end{cor}

\begin{proof}
Apply the last assertion of Lemma~\ref{lem:alstep}
to the calculations of Section~\ref{spor:seven}.
It matters here which changes of tilting complex give
the derived equivalences. The following argument uses the
correspondences of simple modules before lifting from
the corners.

With the choices of Lemmas~\ref{seven:large}
and~\ref{seven:input}, the stable equivalences of Morita
type to $C$ are, in the order of the five blocks at the
beginning of this section,
\[
  \mathcal{F},\qquad \mathcal{F} R_1,\qquad \mathcal{F} Y,\qquad
  \mathcal{F} YX,\qquad \mathcal{F} YXI .
\]
Here $\mathcal{F}$ is the equivalence for $T$ in
\S\ref{sev:start}. Each comparison uses the same
equivalence throughout, composed at each step with the
indicated standard equivalences or restricted as
in~\eqref{eq:almodule}. Indeed the restriction to the
remaining idempotents in \S\ref{sev:start} is exactly
this operation, using the bimodule without projective
bimodule summands. In particular the comparisons of
cones in that subsection take place before restriction.
In applying \eqref{eq:almodule} use the module
representatives specified there. Removing projective
summands and restricting need not commute. Indeed, the
restriction of a projective at an omitted idempotent need
not be projective.
For the choices of shifts use
\S\ref{ap:lifting:applications} of Appendix~\ref{app:lifting}.
A shift $[a]$ of the tilting complex induces $\Omega^a$
on the images in the stable category, since evaluation
reverses the shift and $[-1]=\Omega$.

For $T[1]$ the changes in \S\ref{sev:principal} and
Appendices~\ref{app:sevten}--\ref{app:sevV} are left and
right mutations of projectives and shifts. In particular,
on passing from eleven simples to nine, the composite on
the Thompson side includes the deletion of two pairs
between a left mutation and a right mutation at the same
set of projectives. On six simples the right mutations
on the two sides give the nineteenth pair. The pairs at
$I,V$ persist under this change, and Appendix~\ref{app:endth}
determines the last three pairs under the same equivalence.

For $\mathbb{B}[1]$ the mutations and shifts are given in
\S\ref{sev:principal}, Appendices~\ref{app:sevb9}--\ref{app:sev19}
and Appendix~\ref{app:endb}. In particular, after the
first nine pairs, the restrictions of the six projective covers in the last
part of \S\ref{sev:second} correspond under the equivalence
obtained from $\mathcal{F} R_1$. Postcompose it with
$\Omega^{-5}$ on the side of $J$, applying the change
to all six modules. On the last three idempotents
Appendix~\ref{app:endb} uses $\Omega^{-1}$ on that side.

For $\mathbb{M}[2]$ and $\mathbb{B}[2]$ the first nine pairs
use the same mutations and shifts for $J$, by
\S\ref{sev:second} and Appendices~\ref{app:sevm9}
and~\ref{app:sevm13}. This uses the actions of the arrows
on the images of the two summands $\mathcal{L}_a,\mathcal{L}_b$
computed in Appendix~\ref{app:start} with the common differential
of Lemma~\ref{seven:large}. In particular, for the chosen
arrows the path $9\to3\to9$ acts on the first image
as four times the path $9\to19\to9$.
For $\mathbb{M}[2]$ the remaining changes are mutations
and shifts in
Appendices~\ref{app:sevm13}, \ref{app:sevm17}
and~\ref{app:endm}. The last of these proves that the
extension groups in the hypotheses of
Appendix~\ref{app:sevm17} vanish in the respective
cases. It also completes the comparison when
$m=n=t=0$ and $u>0$ in the notation of that appendix.

For $\mathbb{B}[2]$ tensoring with the endotrivial module
of Appendix~\ref{app:sevsign} and projecting to block $2$
determines further images under $\mathcal{F} YXI$. Indeed,
before the changes of tilting complex, \eqref{ap:sevsign:eq:sign} gives
these images by the sign twist on the side of $J$.
The changes of tilting complex in
Appendices~\ref{app:sevsign}--\ref{app:sevbranch}
and~\ref{app:endbsec} are again mutations and shifts.
At the deletion of $14$ the extra syzygy is undone before restriction
and taken again on the smaller algebra, as in
Appendix~\ref{app:endbsec}. The last two pairs are
determined up to interchange, which suffices for
Lemma~\ref{lem:alstep}.

For $H[73]$ use \S\ref{gr:17.9.4}. The changes up to
the algebra of dimension~$422$ on the side of $J$
are the mutations and shifts of Appendix~\ref{app:start}.
The argument following Lemma~\ref{lem:zero} uses the two
projections of one lattice and the same self-duality in
\S\S5--6 of Appendix~\ref{app:integral}. It determines
the reduction of the image of the lattice $\widehat T$
under projection onto the constituent numbered $240$.
By \S\ref{gr:17.9.4} this reduction is isomorphic to $M$
in the notation of Appendix~\ref{app:end}. Under the current
equivalence $M$ corresponds to the uniserial module with
factors $20,19,15,10$, starting with the head.
This gives the hypothesis of Appendix~\ref{app:end}
before deletion of the pairs at $13,14$.
For the next six pairs the mutations and shifts are
all on the side of $J$. On four idempotents one uses
right mutation at $23$ on the side of $H$ alone, then
at $15,21$ on both sides. By \S6 of Appendix~\ref{app:end}
the two remaining simples have images $\Omega^n S_i$,
$\Omega^n S_j$ with the same exponent $n$. Shifting the
tilting complex on the side of $J$ by $[-n]$ shifts these
images by $[n]$, giving the two simple modules.

The conventions for the side of the action do not
affect the argument. The conversion from right to left
group modules by inversion in Appendix~\ref{app:integral}
commutes with $\Frob$. Inversion preserves the two principal
blocks of $T,J$ and also $H[73]$, since in the latter case
the module $V$ for $D_8$ in the proof of
Lemma~\ref{lem:sevenlargeplane} is self-dual and Brauer
correspondence commutes with inversion.
In \S7 of Appendix~\ref{app:end}
a left module is a right module over the opposite algebra
by $v\cdot a^{\op}=av$. This too commutes with $\Frob$
and leaves shifts unchanged.

The initial algebras in each case are blocks of positive
defect. By Lemma~\ref{lem:sevenlargeplane}, $\Frob$
fixes the isomorphism class of each simple module on
both sides. Thus Lemma~\ref{lem:alstep} gives tilting
complexes with isomorphic endomorphism algebras such
that $\Frob$ fixes each summand up to isomorphism. When using right
modules, dualising projectives into the respective
regular modules reverses both endomorphism algebras and
commutes with $\Frob$. This gives
\eqref{eq:sevenlargeordinary} for left modules.
No action of $\Frob$ on the stable equivalences is needed.
Proposition~\ref{prop:sevenlarge} proves the corollary.
\end{proof}

\section{Group automorphisms and principal blocks}\label{sec:principal}

Let $P$ be an abelian Sylow $p$-subgroup of $G$. The principal block of
$kG$ is fixed by every automorphism of $G$ and by $\Frob$. The question is
whether there exists a normalised splendid Rickard complex for the
principal block and its Brauer correspondent whose isomorphism class is
fixed by
\[
                       \Aut(G)_P\times\langle\Frob\rangle .
\]
This group need not be admissible. The first step is to show that for principal
blocks the requirement on the order of the group of outer
automorphisms can be omitted in the reduction to simple groups.

\begin{prop}\label{prop:principal}
Let $d$ be a positive integer. Suppose that such a complex exists
for every nonabelian finite simple group $S$ with an abelian Sylow
$p$-subgroup $D$ such that $1\ne D=[D,\Norm_S(D)]$ and $|D|\le d$.
Then it exists for every finite group $G$ with an abelian Sylow
$p$-subgroup $P$ of order at most $d$.
\end{prop}

\begin{proof}
Suppose that $G$ is a counterexample of least order. Then $P\ne1$,
since for $P=1$ the regular bimodule of the block suffices.
By Brauer's third main theorem~\cite[Theorem~6.3.14]{Linck}, if $(Q,e)$ is a Brauer pair of the principal block, then $e$ is the principal block of $\Cent_G(Q)$. Thus
$\Aut(G)_P\times\langle\Frob\rangle$ fixes the block of $\Cent_G(P)$
in the maximal pair. The inertial quotient is $\Norm_G(P)/\Cent_G(P)$,
and $Z=\Cent_P(\Norm_G(P))$ is invariant under $\Aut(G)_P$. If $Z\ne1$,
then $P/Z$ is a Sylow $p$-subgroup of $\Cent_G(Z)/Z$, and the block of this group in
Theorem~\ref{th:remove} is principal. The automorphisms induced by
$\Aut(G)_P$ stabilise $P/Z$. By minimality and
Theorem~\ref{th:remove}, the required complex exists for $G$,
a contradiction. Thus $Z=1$ and by coprime action $P=[P,\Norm_G(P)]$.

If $L$ is a proper characteristic subgroup of $G$ of index prime to
$p$, then $P\le L$. The principal block of $G$ covers the principal
block of $L$. The complex for $L$ given by minimality is invariant
under conjugation by $\Norm_G(P)$, under every restriction of an
automorphism in $\Aut(G)_P$ and under $\Frob$. By
Lemma~\ref{lem:jaup}, applied with trivial linear characters, this
gives a contradiction. In particular, every characteristic subgroup
containing $\Cent_G(P)$ equals $G$, since it contains $P$. It follows
that $\Cent_G(\Osub_p(G))=G$ and $\Osub_p(G)\le Z=1$.

Suppose that $R=\Osub_{p'}(G)\ne1$. Write $\pi\colon G\to G/R$ for
the quotient map. Sylow conjugacy in $RP$ implies that
$\pi(\Norm_G(P))=\Norm_{G/R}(\pi(P))$. The kernel on $\Norm_G(P)$ is
$\Norm_R(P)=\Cent_R(P)$ since $[\Norm_R(P),P]\le R\cap P=1$.
The principal block of $kG$ lies in $kG e_R$, where
$e_R=|R|^{-1}\sum_{r\in R}r$, and $\pi$ induces an isomorphism
$kG e_R\iso k[G/R]$ preserving the augmentation. The corresponding
isomorphism for $\Norm_G(P)$ uses $e_{\Cent_R(P)}$. Thus inflation of the
complex given by minimality preserves the two homotopy equivalences.
Each inflated term is again a $p$-permutation bimodule. Induction from
$\DD\pi(P)$ inflates to induction from its inverse image
$(R\times \Cent_R(P))\DD P$, by using the same coset representatives.
Thus each inflated term is relatively projective for this
inverse image, hence for its Sylow subgroup $\DD P$.
Furthermore, $\pi$ maps $\Cent_G(P)$ onto $\Cent_{G/R}(\pi(P))$ since an
element of $\Norm_G(P)$ centralising $P$ modulo $R$ centralises $P$.
The Brauer construction at $\DD P$ commutes with this inflation
and $\br_P(e_R)=e_{\Cent_R(P)}$ by the orbit lengths in $R$. Hence
the inflated complex is normalised. It is invariant since $R$
is characteristic. This contradiction proves that $\Osub_{p'}(G)=1$.

The inverse image of the Sylow $p$-subgroup of $G/[G,G]$ is
characteristic of index prime to $p$. Thus $G/[G,G]$ is a
$p$-group and $P=[P,\Norm_G(P)]\le [G,G]$, whence $G$ is perfect.
Since the Fitting subgroup is trivial, $\mathrm{F}^*(G)$ is a direct product
of nonabelian simple groups. The subgroup $P\cap \mathrm{F}^*(G)$ is
Sylow in $\mathrm{F}^*(G)$, hence a product of Sylow subgroups of the
factors. Each factor meets $P$ nontrivially, since the product
of the factors of order prime to $p$ is
characteristic in $G$ and hence contained in $\Osub_{p'}(G)=1$.
An element centralising $P$ therefore fixes
each factor. The kernel of the action on the factors is
characteristic and contains $\Cent_G(P)$, whence every factor is normal
in $G$. As in the proof of Theorem~\ref{th:main}, the quotient
$G/\mathrm{F}^*(G)$ embeds in the product of the outer automorphism groups
of these factors. It is solvable by Schreier's theorem and perfect,
so $G=\mathrm{F}^*(G)$.

If there is more than one factor, choose one in each orbit of
$\Aut(G)_P$ on the factors. In each chosen factor $S$ the subgroup
$S\cap P$ is Sylow. By minimality the complex for $S$ is invariant
under $\Aut(S)_{S\cap P}$ and $\Frob$. Its images under the
isomorphisms induced by $\Aut(G)_P$ are consequently well defined
up to isomorphism on the orbit. Take their external tensor product over
all the factors. It is invariant up to isomorphism, since one can
interchange two factors of degrees $i,j$ with sign $(-1)^{ij}$.
At $\DD P$ the Brauer construction commutes with this product,
so the tensor product of the isomorphisms in~\eqref{eq:normal}
gives the required normalisation. Hence $G$ is
simple, contrary to the hypothesis.
\end{proof}

\begin{thm}\label{th:principalnine}
Let $p=3$, let $G$ be a finite group and let $P$ be a Sylow
$3$-subgroup of $G$ such that $|P|\le9$. Then there exists a normalised splendid Rickard
complex for the principal block of $kG$ and its Brauer correspondent
whose isomorphism class is fixed by
$\Aut(G)_P\times\langle\Frob\rangle$.
\end{thm}

\begin{proof}
For $P\iso C_3\times C_3$, Koshitani and Kunugi~\cite[Theorem~0.2]{KK9}
proved the existence of a splendid Rickard equivalence over an
algebraically closed field. To prove the invariance, it suffices to assume
by Proposition~\ref{prop:principal} and Section~\ref{sec:cyclic}
that $G$ is nonabelian simple, $P\iso C_3\times C_3$ and
$P=[P,\Norm_G(P)]$.
If $3\nmid|\operatorname{Out}(G)|$, then
$\Aut(G)_P\times\langle\Frob\rangle$ is admissible. In fact every
inner automorphism stabilising $P$ is induced by an element of
$\Norm_G(P)$. Use the list in~\cite[Proposition~1.2]{KM9}.
The alternating groups on $6$, $7$ and $8$ letters satisfy the
order condition on $\operatorname{Out}(G)$, and
Theorem~\ref{th:alternating} applies. For $M_{11},M_{23}$ and
$\mathrm{HS}$ use Proposition~\ref{prop:sd}, and for $M_{22}$
use Lemma~\ref{lem:mten}.

The field sizes $q$ for the groups of Lie type in the list are
congruent to $2$, $4$, $5$ or $7$ modulo $9$. If $q=r^f$ with $r$
prime, then $3\nmid f$, since the cube of a unit modulo $9$ is
$1$ or $-1$. For $\mathrm{PSL}_n(q)$ and $\mathrm{PSU}_n(q)$ with
$n\in\{4,5\}$ and for $\mathrm{PSp}_4(q)$ the groups of diagonal
and graph automorphisms contribute no factor of $3$ to the order
of $\operatorname{Out}(G)$ by~\cite[Theorem~2.5.12]{GLS98}. Apply
Theorem~\ref{th:jaall} and Corollaries~\ref{cor:gudirect}
and~\ref{cor:spfour}, respectively.

There remain $\mathrm{PSL}_3(q)$ with $q\equiv4,7\pmod9$ and
$\mathrm{PSU}_3(q)$ with $q>2$ and $q\equiv2,5\pmod9$.
Apply Proposition~\ref{prop:uoppproduct} with one factor, taking
$L=\mathrm{SL}_3(q)$ or $\mathrm{SU}_3(q)$, respectively, and
$Z=\Zent(L)$. The proof of this proposition uses the equivalences of
Kunugi~\cite[Theorem~1.2]{Ku00} and Koshitani and
Kunugi~\cite[Theorem~0.2 and Proposition~8.1(iii)]{KK01}.
Here every automorphism of $L/Z$ is induced by a standard
automorphism of $\mathrm{GL}_3(q)$ or $\mathrm{GU}_3(q)$,
respectively, by~\cite[Theorem~2.5.12]{GLS98}. In particular the
diagonal automorphisms are induced by conjugation in these groups.
Thus the proposition gives invariance under the whole group
$\Aut(G)_P\times\langle\Frob\rangle$.
\end{proof}

\section{Proof of the Kessar--Linckelmann refinement}\label{sec:scope}

\subsection{Blocks of sporadic groups and their covers}\label{sec:sporcount}

Let $G$ be quasisimple with sporadic simple quotient and cyclic
$p'$-centre. Among the blocks whose central character is faithful on $\Zent(G)$,
this preprint determines which can have a noncyclic abelian defect group. It also determines the action
of $\Frob$ on these blocks. This action matters even for blocks with trivial
stabiliser in the outer automorphism group, since a power of
$\Frob$ followed by an outer automorphism may fix the block.

Let $S$ be a sporadic simple group. Its Schur multiplier is cyclic
by~\cite[Definition~6.1.1(c), Theorem~6.1.4 and Table~6.1.3]{GLS98}. For each prime $p$ such that
$p^2$ divides $|S|$ and each divisor $m$ of the order of the
multiplier with $p\nmid m$, take the perfect central extension $G$
of $S$ with centre of order $m$. Include $G=S$. Use the
ordinary character tables in the GAP Character Table
Library~\cite{CTblLib,GAP}. For a generator $z$ of $\Zent(G)$ and an
ordinary irreducible character $\chi$ of $G$, write
$\zeta_\chi=\chi(z)/\chi(1)$. Require $\zeta_\chi$ to have
order $m$. As in Section~\ref{gr:17.1}, the characters in each
block have the same $\zeta_\chi$. For abelian defect groups all
heights are $0$. Thus it suffices to consider blocks on which
$v_p(|G|/\chi(1))$ is constant and at least $2$.

The calculation from ordinary characters proceeds as follows.
For each primitive $m$th root of unity $\zeta$, form the graph
on the characters with $\zeta_\chi=\zeta$ in which distinct
characters $\chi,\psi$ are adjacent if
\[
             \sum_{g\in G_{p'}}\chi(g)\overline{\psi(g)}\ne0,
\]
where $G_{p'}$ is the set of $p$-regular elements of $G$.
Characters in different blocks are orthogonal on this set. Indeed,
the restriction of $\chi$ to $G_{p'}$, extended by zero, is a
linear combination of the characters of the projective indecomposable
modules in its block. Their restrictions to $G_{p'}$ have the Cartan matrix
as coefficient matrix in the basis of irreducible Brauer characters of
the block. This matrix is nonsingular and the projective characters
vanish on $p$-singular elements by~\cite[Theorem~6.5.11]{Linck}.
Thus each connected component $U$ lies in a single block. For a
representative $g$ of each conjugacy class calculate
\[
        a_U(g)=\frac{1}{|G|}\sum_{\chi\in U}\chi(1)\chi(g^{-1}).
\]
For every $U$ and $g$ the least positive integer $n$ such that
$n a_U(g)$ is an algebraic integer is prime to $p$. Hence
in a sufficiently large splitting $p$-modular system with
valuation ring $\OO$, the element $\sum_{g\in G}a_U(g)g$
is a nonzero central idempotent of $\OO G$. A block idempotent
is primitive there, so $U$ is the entire set of ordinary irreducible characters
of the block.

For the $112$ choices of $(G,p)$ there are $6984$ characters
with $\zeta_\chi$ of order $m$, counted separately for each prime.
The graphs have $1517$ connected components in all. Of these,
$64$ satisfy the condition on $v_p(|G|/\chi(1))$. They are listed
in Table~\ref{tab:sporadic}. The blocks are numbered as in the GAP Character
Table Library~\cite{CTblLib}. When several groups occur on one line,
the numbers in that line apply to each group.

\begin{table}[htbp]
\caption{Blocks of sporadic groups and their covers}\label{tab:sporadic}
\centering
\small
\begin{tabular}{@{}clll@{}}
\toprule
$p$ & $G$ & Blocks & Results used for~\eqref{eq:strong}\\
\midrule
$2$ & $J_1$ & $1$ & Theorem~\ref{th:two}\\
 & $M_{12},J_2,\mathrm{HS},\mathrm{Ru},\mathrm{Co}_3,\mathrm{Fi}_{24}'$
 & $2$ & Theorem~\ref{th:two}\\
\midrule
$3$ & $M_{11},M_{23},\mathrm{HS}$ & $1$ & Proposition~\ref{prop:sd}\\
 & $M_{22}$ & $1$ & Lemma~\ref{lem:mten}\\
 & $\mathrm{O'N},\mathrm{Suz},\mathrm{He}$ & $2$ & Corollary~\ref{cor:kkw}\\
 & $\mathrm{HN}$ & $2$ & Corollary~\ref{cor:hnco}\\
 & $\mathrm{Co}_1$ & $3$ & Corollary~\ref{cor:hnco}\\
 & $2.\mathrm{HS}$ & $7$ & Proposition~\ref{prop:a8green}\\
 & $J_4$ & $6$ & Proposition~\ref{prop:a8green}\\
 & $\mathrm{HS}$ & $2$ & Proposition~\ref{prop:hssecond}\\
 & $2.M_{22}$ & $6$ & Proposition~\ref{prop:m22covers}\\
 & $4.M_{22}$ & $10,11$ & Proposition~\ref{prop:m22covers}\\
 & $\mathrm{Fi}_{24}'$ & $2$ & Proposition~\ref{prop:fithree}\\
 & $\mathbb{B}$ & $2,3,6$ & Proposition~\ref{prop:bthree}\\
 & $\mathrm{O'N}$ & $1$ & Corollary~\ref{cor:oncomplete}\\
\midrule
$5$ & $J_2$ & $1$ & Proposition~\ref{prop:j2}\\
 & $2.J_2$ & $6$ & Proposition~\ref{prop:j2}\\
 & $\mathrm{Suz}$ & $1$ & Proposition~\ref{prop:suzfive}\\
 & $2.\mathrm{Suz}$ & $19$ & Proposition~\ref{prop:suzfive}\\
 & $3.\mathrm{Suz}$ & $18,19$ & Proposition~\ref{prop:suzfive}\\
 & $6.\mathrm{Suz}$ & $59,60$ & Proposition~\ref{prop:suzfive}\\
 & $\mathrm{Co}_1$ & $3$ & Proposition~\ref{prop:suzfive}\\
 & $\mathrm{He}$ & $1$ & Proposition~\ref{prop:he5}\\
 & $\mathrm{Fi}_{22}$ & $1$ & Proposition~\ref{prop:fi22replay}\\
 & $2.\mathrm{Fi}_{22}$ & $39$ & Proposition~\ref{prop:fi5}\\
 & $3.\mathrm{Fi}_{22}$ & $39,40$ & Proposition~\ref{prop:fi22triple}\\
 & $6.\mathrm{Fi}_{22}$ & $107,108$ & Proposition~\ref{prop:fi5}\\
 & $\mathrm{Fi}_{23}$ & $1$ & Proposition~\ref{prop:fi5extra}\\
 & $\mathrm{Fi}_{23}$ & $2$ & Propositions~\ref{prop:fi23second} and~\ref{prop:fi5}\\
 & $\mathrm{Fi}_{24}'$ & $1,2$ & Proposition~\ref{prop:fi24replay}\\
 & $\mathrm{Fi}_{24}'$ & $3$ & Propositions~\ref{prop:fi5third} and~\ref{prop:fi5}\\
 & $3.\mathrm{Fi}_{24}'$ & $45,46$ & Proposition~\ref{prop:fi45replay}\\
 & $3.\mathrm{Fi}_{24}'$ & $47,48$ & Proposition~\ref{prop:fi47replay}\\
 & $\mathbb{B}$ & $2,8$ & Corollary~\ref{cor:r5five}\\
 & $\mathbb{M}$ & $4$ & Proposition~\ref{prop:m5verified} and Corollary~\ref{cor:r5five}\\
\midrule
$7$ & $\mathrm{Co}_1$ & $1$ & Proposition~\ref{prop:seven72orders}\\
 & $2.\mathrm{Co}_1$ & $46$ & Proposition~\ref{prop:seven72orders}\\
 & $\mathbb{B}$ & $4$ & Proposition~\ref{prop:seven72orders}\\
 & $\mathrm{Th}$ & $1$ & Corollary~\ref{cor:r5seven}\\
 & $\mathbb{B}$ & $1,2$ & Corollary~\ref{cor:r5seven}\\
 & $2.\mathbb{B}$ & $73$ & Corollary~\ref{cor:r5seven}\\
 & $\mathbb{M}$ & $2$ & Corollary~\ref{cor:r5seven}\\
\midrule
$11$ & $\mathbb{M}$ & $1$ & Proposition~\ref{prop:m11genuine} and Theorem~\ref{th:m11graded}\\
\bottomrule
\end{tabular}
\end{table}

For a block in Table~\ref{tab:sporadic} and $g\in G_{p'}$, the
image of $a_U(g)$ under the Galois
automorphism raising roots of unity of order prime to $p$ to
their $p$th powers is $a_U(g^p)$. Its reduction is the $p$th
power of the reduction of $a_U(g)$. For $p$-singular $g$,
$a_U(g)=0$, since $|G|a_U(g)$ is the value at $g^{-1}$ of the character
of the regular module of the block, which is projective. Thus comparison of the functions
$g\mapsto a_U(g^p)$ on $G_{p'}$ with the functions $a_V$
determines the permutation of the blocks induced by $\Frob$.
The table contains $7$, $20$, $28$, $8$ and $1$ blocks for
$p=2,3,5,7$ and $11$, respectively. For $p=3$ the only
transposition interchanges blocks $10$ and $11$ of $4.M_{22}$.
For $p=5$ the transpositions are the pairs on the lines for
$3.\mathrm{Suz}$, $6.\mathrm{Suz}$, $3.\mathrm{Fi}_{22}$,
$6.\mathrm{Fi}_{22}$ and the two lines for $3.\mathrm{Fi}_{24}'$.
All other blocks are fixed.

In each of these seven pairs $\Out(S)$ has order $2$ and
its generator acts by inversion on the Schur multiplier
by~\cite[Theorem~6.3.1(b) and Table~6.3.1]{GLS98}. The action
lifts to the universal central extension and descends to $G$,
since the kernel is characteristic in the cyclic multiplier.
The map $\Out(G)\to\Out(S)$ is injective by perfection.
Thus $\Out(G)$ has order $2$ and its generator inverts $z$,
as one can also check from the class fusions into the extensions
of index $2$ in~\cite{CTblLib,GAP}. In each pair $p\equiv-1\pmod m$.
Consequently
$\Frob$ and the outer automorphism have the same effect on the
central character. Both preserve the ordinary character degrees.
For $3.\mathrm{Fi}_{24}'$ the smallest ordinary character degree is
$783$ in each of blocks $45,46$ and $306153$ in each of blocks $47,48$.
Thus the outer automorphism interchanges the
blocks of each pair.

Let $b$ be a block in such a pair. Its image under $\Frob$
has the same defect group $P$. By conjugacy of defect groups
there exists a representative $\alpha$ of the nonidentity
outer automorphism stabilising $P$. If $(\beta,\Frob^a)\in\mathcal{A}(G,b,P)$,
then $\beta$ is inner for even $a$ and outer for odd $a$. Thus, modulo
$\mathcal{I}(G,P)$, the pair is the corresponding power of
$(\alpha,\Frob)$, since each inner automorphism stabilising $P$
is induced by an element of $\Norm_G(P)$. In particular,
invariance under $\Frob^2$ alone would leave the action of
$(\alpha,\Frob)$ to be checked.

\begin{cor}\label{cor:sporadic3}
Let $G$ be a quasisimple group with sporadic simple quotient
and cyclic centre of order prime to $p$. Let $b$ be a block
of $kG$ with abelian defect group. Suppose that its central character is faithful
on $\Zent(G)$. Then $b$ satisfies~\eqref{eq:strong}.
\end{cor}
\begin{proof}
For cyclic defect groups use Section~\ref{sec:cyclic}.
Otherwise $b$ occurs in Table~\ref{tab:sporadic}. At $p=5$
use Corollary~\ref{cor:r5five} with the results cited in
the table. At $p=11$ the hypotheses of Theorem~\ref{th:m11graded}
hold by Proposition~\ref{prop:m11genuine}. For $p=2,3$ and $7$
apply the results in the last column directly.
\end{proof}

\clearpage\subsection{The quasisimple groups}

\begin{thm}\label{th:leftbound}
Let $p$ be a prime, $G$ a finite group and $(K,\OO,k_0)$ a $p$-modular system. Then the following hold.
\begin{enumerate}
\item[\textup{(i)}] Every block of $kG$ with abelian defect group satisfies~\eqref{eq:strong}, where $k=\kk$.
\item[\textup{(ii)}] If $\ob$ is a block of $\OO G$ with abelian defect group $P$ and Brauer correspondent $\oc$ in $\OO \Norm_G(P)$, then there is a splendid Rickard equivalence between $\OO G\ob$ and $\OO \Norm_G(P)\oc$.
\end{enumerate}
\end{thm}

\begin{proof}
For $p=2$ part \textup{(i)} holds by Theorem~\ref{th:two}.
Suppose that it fails for an odd prime $p$. Among all
counterexamples $(G,b)$ for this prime choose one for which
\[
                   (|P|,|G:\Zent(G)|,|G|)
\]
is least in lexicographic order, where $P$ is a defect group
of $b$. Fix an admissible subgroup for which there is no
complex as in~\eqref{eq:strong}. Applying Theorem~\ref{th:main}
with $d=|P|$ shows that $G$ is quasisimple, $\Zent(G)$ is a
cyclic $p'$-group, $b$ is faithful on $\Zent(G)$ and $1\ne P=[P,E]$.
By Section~\ref{sec:cyclic}, $P$ is noncyclic. One may use
\eqref{eq:strong} and hence Proposition~\ref{prop:graded} for
each block with abelian defect group for which the triple is smaller.
Thus the hypothesis $\mathcal{H}_{<|P|}$ of
Appendix~\ref{app:cartan} holds by Section~\ref{sec:bounded}.

Consider the possibilities for $S=G/\Zent(G)$ by the classification
of finite simple groups. For the Schur multipliers use
\cite[Tables~6.1.2 and~6.1.3]{GLS98} and~\cite{Atlas85}. If $S$ is alternating or
sporadic, this contradicts Theorem~\ref{th:alternating}
or Corollary~\ref{cor:sporadic3}. For $\mathrm{PSL}_2(q)$, the
Suzuki groups and the small Ree groups apply
Theorem~\ref{th:rankone}.

For the projective special linear and unitary groups apply
Theorem~\ref{th:jaall} and Corollary~\ref{cor:gudirect},
respectively. These include the exceptional multipliers, in
particular the covers of $\mathrm{PSL}_3(4)$ in
Proposition~\ref{prop:ja34covers}. For types $\mathsf{B}$ and $\mathsf{C}$ apply
Corollary~\ref{cor:bcfull}. For types $\mathsf{D}_n$, ${}^2\mathsf{D}_n$ and
${}^3\mathsf{D}_4$ use Proposition~\ref{prop:dexceptional},
Corollary~\ref{cor:dall} and Theorem~\ref{th:g2}. For central
quotients of the spin groups the automorphisms lift as required
in Corollary~\ref{cor:dall}. Indeed, by~\cite[Theorem~2.5.12]{GLS98},
the induced automorphism of the simple group is a product of
inner-diagonal, field and graph automorphisms. These lift to the spin
group. For the inner-diagonal automorphisms, a representative in the
simply connected algebraic group of a rational adjoint element
differs from its image under Frobenius by a central element.
The two maps from the spin group to $G$ obtained by lifting and
by composing the quotient map with the given automorphism agree modulo $\Zent(G)$.
Write these maps as $f$ and $g$. The resulting homomorphism
$x\mapsto f(x)g(x)^{-1}$ into $\Zent(G)$ is trivial by perfection.

For $G_2(q)$ with $q>2$ use Theorem~\ref{th:g2}. For the triple cover of
$G_2(3)$, $p\ne3$ and $p^2\nmid |S|$. For the double
cover of $G_2(4)$ the calculation in Section~\ref{sec:sporcount},
applied to the ordinary character table of the cover, leaves only block
$14$ at $5$, of full defect. Apply Corollary~\ref{cor:g2replay}.
The Tits group and the remaining Ree groups are treated in
Propositions~\ref{prop:tits} and~\ref{prop:reelarge}. For $F_4(q)$
apply Proposition~\ref{prop:ffsimple}, using
Corollary~\ref{cor:dlregular}. The odd part of $|F_4(2)|$ is
$3^6 5^2 7^2\cdot13\cdot17$. For $2.F_4(2)$ the same calculation
with ordinary characters gives blocks $17,18$ at $3$, block $53$
at $5$ and block $58$ at $7$. Apply
Propositions~\ref{prop:f4coverthree}, \ref{prop:f4coverfive}
and~\ref{prop:seven72orders}, respectively.

For $\mathsf{E}_8$ apply Proposition~\ref{prop:eight}. Suppose that
$S$ is of type $\mathsf{E}_6$, ${}^2\mathsf{E}_6$ or $\mathsf{E}_7$ over the field with
$q$ elements. Consider first a quotient of the simply connected
group. If $p\mid q$, each block of positive defect of the simply
connected group has a Sylow $p$-subgroup as defect group by~\cite[Theorem~8.5]{Humphreys}.
The same holds for its central quotients since the centre has
order prime to $p$. The Sylow $p$-subgroup is nonabelian,
as is seen already in the positive root subgroups of a subsystem
of type $\mathsf{A}_2$. In the twisted case one may take the two adjacent
simple roots fixed by the diagram automorphism.

Suppose that $p\nmid q$. By~\cite[Theorem~2.5.12]{GLS98} the
automorphisms of the simple quotient lift to the simply connected
group. Perfection gives the required lifts for $G$ as in the
argument for the spin groups. As in Section~\ref{sec:isolevi},
choose a representative $s$ of the rational conjugacy class of semisimple
$p'$-elements associated with the block of the simply connected group dominating $b$.
If $s$ is not isolated, $\mathbf{L}_0^*$ may be used in
Theorem~\ref{th:isolevi}. Indeed $F^*$ and $\Cent_{\mathbf{G}^*}(s)$ normalise $\mathbf{L}_0^*$.
The construction from $\Cent^\circ_{\mathbf{G}^*}(s)$ commutes with conjugation and the
indicated isogenies, and $s^p$ generates the same cyclic group as $s$.
The group $D$ in Theorem~\ref{th:isolevi} is a section of the component
group of the centraliser, as in the proof there. Hence $D$ is
cyclic, since the component group embeds in the centre of the
simply connected cover of the dual group and this centre is
cyclic in these types. The induction hypothesis holds by the
choice of the triple. This contradicts the choice
of the admissible subgroup.

It remains to consider isolated $s$. For $p=3$ use
Proposition~\ref{prop:e67three}. For $p\ge5$, the order $t$ of
$s$ belongs to $\{1,2,3,4\}$ by~\cite[Table~3]{ar0402276}.
In particular $p\nmid\varphi(t)$. According as the order of
$q$ modulo $p$ is $1$, $2$ or greater than $2$, apply
Proposition~\ref{prop:e67split}, \ref{prop:e67opp}
or~\ref{prop:e67mixed}.

Finally let $L={}^2E_6(2)$. The remaining covers with cyclic
centre are $2.L$ and $6.L$, up to isomorphism, as in
Section~\ref{sec:doubleorbit} and Section~\ref{sec:e6exceptional}. Applying the calculation in
Section~\ref{sec:sporcount} to their ordinary character tables gives
\[
\begin{array}{c|ccc}
    &p=3&p=5&p=7\\ \hline
2.L &17,18&78,79&73\\
6.L &     &257,258&231,232 .
\end{array}
\]
Here $3$ divides the order of the centre of $6.L$ and the primes
greater than $7$ dividing $|L|$ occur to the first power.
For $p=3$ use Proposition~\ref{prop:e6exthree}. For $p=5$
use Propositions~\ref{prop:e6excomplete},
\ref{prop:e679complete} and~\ref{prop:e6exsixfive}.
For $p=7$ the three blocks have full defect, so apply
Proposition~\ref{prop:e6exseven}.

This exhausts the possibilities for $S$ and proves \textup{(i)}.
Part \textup{(ii)} follows from Theorem~\ref{th:main} with $d=\infty$.
\end{proof}

\begin{cor}\label{cor:original}
Let $F$ be an algebraically closed field of characteristic $p$ and let $G$ be a finite group. Suppose that $b$ is a block of $FG$ with abelian defect group $P$ and Brauer correspondent $c$ in $F\Norm_G(P)$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a splendid Rickard equivalence between $FGb$ and $F\Norm_G(P)c$. In particular, Brou\'e's abelian defect group conjecture holds.
\item The block $b$ satisfies~\eqref{eq:brauercompat} over $F$.
\end{enumerate}
\end{cor}
\begin{proof}
Let $k$ be the algebraic closure of $\FF_p$ in $F$. For every finite group $J$, the algebras $kJ$ and $FJ$ have the same block idempotents and the Brauer maps commute with extension of scalars,
as in the proof of Proposition~\ref{prop:graded}. Hence the defect groups and Brauer correspondents are unchanged. Taking $J=G$, apply Theorem~\ref{th:leftbound}\textup{(i)} and extend scalars in the
splendid Rickard complex. Its terms remain $p$-permutation bimodules, and extension of scalars preserves relative projectivity and the homotopy equivalences of bimodule complexes.
\par The assertion about graded derived equivalences follows from Proposition~\ref{prop:graded} applied to the block over $k$. Its assertion on extension of scalars applies to every extension
of index prime to $p$ stabilising $b$, since an automorphism of $G$ fixes $b$ over $F$ if and only if it fixes its idempotent over $k$.
\end{proof}
\par
\noindent\emph{The Galois--Dade conjecture.}
Let $B$ be a block of $G$ with abelian defect group $D$, let $Z<D$ be central in $G$ and let $\lambda\in\operatorname{Irr}(Z)$. Let $J$ be a subgroup of $\mathcal{H}_p$ fixing $B$ and $\lambda$, where $\mathcal{H}_p$ consists of the Galois automorphisms of $\mathbb{Q}(\zeta_{|G|})$ acting on roots of unity of order prime to $p$ by a common power of $p$. Consider the normal $p$-chains $c\colon Z=Q_0<\cdots<Q_n$ with $Q_i\lhd Q_n$ for $0\le i<n$. Write $G_c=\bigcap_i\Norm_G(Q_i)$ and $|c|=n$. For a block $b$ of a subgroup $H$ containing $Z$, write $k_d(b,\lambda)^J$ for the number of ordinary irreducible characters $\chi$ in $b$ over $\lambda$ fixed by $J$ with $v_p(|H|/\chi(1))=d$. Then, for every integer $d$,
\[
 \sum_{c\,\bmod G}(-1)^{|c|}\sum_{\substack{b\text{ a block of }G_c\\ b^G=B}} k_d(b,\lambda)^J=0,
\]
where $b^G$ denotes the block of $G$ induced by $b$ and the outer sum runs over representatives of the $G$-orbits of chains. This is the formula in~\cite[Corollary~14.71]{Feit26} for abelian defect groups.
\par Follow the cancellation argument in~\cite[proof of Proposition~4.3]{Ma}. Only $J$-stable blocks $b$ contribute. For $H=G_c$ choose a defect group $R$ of $b$. Then $Q_n\le R$ since $Q_n\lhd H$, and $R$ lies in a conjugate of $D$ since $b^G=B$. In particular $R$ is abelian. Since $\Cent_G(R)\le\Cent_G(Q_n)\le H$, block induction from $\Norm_H(R)$ to $G$ is defined for its blocks of defect group $R$. If $Q_n<R$, append $R$ to $c$ and replace $b$ by its Brauer correspondent $b'$ in $\Norm_H(R)$, the stabiliser of the longer chain. This gives a normal chain since $R\le H$. The block $b'$ is $J$-stable and induces $B$ by transitivity. Conversely, if $Q_n=R$, then $n>0$ since $Z<D$. Delete $R$ and induce the block to the stabiliser of the shorter chain. Brauer's first main theorem gives inverse operations on conjugacy classes of pairs $(c,b)$, since the choices of $R$ are $H$-conjugate.
\par To compare the two summands, take the normalised complex $X$ for $b$ given by Theorem~\ref{th:leftbound}\textup{(i)}, invariant up to isomorphism under every power of $\Frob$ fixing $b$. By normalisation $X(\DD R)$ is nonzero in degree zero and vanishes in all other degrees. Since $Z\le R$, transitivity of the Brauer construction gives $X(\DD Z)(\DD R/\DD Z)\iso X(\DD R)$. Thus $X(\DD Z)$ is not contractible. As $Z$ is central in both groups, the local equivalence theorem~\cite[Theorem~8.5]{ar231210258} gives an equivalence of the same two blocks. Replace $X$ by $X(\DD Z)$. This operation commutes with $\Frob$, and $\DD Z$ acts trivially on each term.
\par By the Brauer correspondence $\FF_p[b]=\FF_p[b']$. Descend to this field and lift to its Witt ring as in the proof of Theorem~\ref{th:criterion}, lifting the permutation summands for $(H\times\Norm_H(R))/\DD Z$. The two actions of $Z$ therefore agree. Over a splitting field of characteristic zero the resulting equivalence sends simple modules to shifts of simple modules and preserves their central characters on $Z$. The Witt ring is minimal for both blocks in the sense of~\cite[Definition~1.8]{KL}. By~\cite[Corollary~1.9]{KL} applied to $\mathbb{Q}(\zeta_{|G|})$, each $\sigma\in J$ fixes a character if and only if it fixes the corresponding character. All characters on both sides have defect $v_p(|R|)$ by~\cite[Theorem~1.1]{KM}. Thus $k_d(b,\lambda)^J=k_d(b',\lambda)^J$, and the paired terms have opposite signs.

\part{The Brou\'e--Digne--Michel conjectures}

\section{Braid actions on cohomology}\label{bdm:statement}

This part of the preprint concerns the action of braid groups on the cohomology
of Deligne--Lusztig varieties. Until the appendices, the notation follows the
conventions of Digne and Michel~\cite[Sections~6--9]{ar11104863}.
In particular $p$ now denotes the defining prime.
Let $\mathbf{G}$ be a connected reductive group over
$\overline{\mathbb{F}}_p$ and let $F$ be an isogeny of $\mathbf{G}$
such that $F^\delta$ is a split Frobenius endomorphism for
$\mathbb{F}_{q^\delta}$, where $\delta$ is a positive integer
and $q>1$. Take cohomology with coefficients in
$\overline{\mathbb{Q}}_\ell$, where $\ell$ is a prime different
from $p$. Use left actions on cohomology and write
$\Gamma=\mathbf{G}^F$.

Fix an $F$-stable Borel subgroup and an $F$-stable maximal torus
in it. Let $(W,S)$ be the corresponding Coxeter system, $\phi$ the
automorphism of $(W,S)$ induced by $F$ and $B$ the braid group of
$W$. Let $\pi$ and $\pi_I$ be the squares of the positive lifts of the
longest elements of $W$ and $W_I$, respectively, for $I\subseteq S$.
These are the full twists. Let $\Pi_I=\pi\pi_I^{-1}$.
If $I=\varnothing$, then $\Pi_I=\pi$.
Consider first the periodicity condition. In the Borel case
it asks that the product of a positive braid $\mathbf{b}$ and
its images under successive powers of $\phi$ be a power of $\pi$.
For parabolic subgroups of type $I$ the corresponding product
must be a power of $\Pi_I$.

Use the positive lifts of the simple reflections in $B$.
Following Digne and Michel~\cite[Definition~4.7 and p.~21]{ar11104863},
for $I,J\subseteq S$ call a positive braid $\mathbf{u}$ a
ribbon $\mathbf{u}\colon I\to J$ if no element of $I$ divides
$\mathbf{u}$ on the left and $\mathbf{u}^{-1}I\mathbf{u}=J$.
Let $\mathbf{b}\colon I\to\phi I$ be a ribbon and let $d,k$ be
positive integers. The element $\mathbf{b}\phi$ is called $(d,2k)$-periodic if
\[
  (\mathbf{b}\phi)^d=\Pi_I^k\phi^d,\qquad \phi^d I=I .
\]
As in~\cite[Theorem~8.3(iv)]{ar11104863}, it is non-extendable if there is no pair consisting of a proper
$\phi^d$-stable subset $J$ of $I$ and a positive braid
$\mathbf{v}$ on $I$ such that
$(\mathbf{v}\mathbf{b}\phi)^d=\Pi_J^k\phi^d$.
Let $w$ be the image of $\mathbf{b}$ in $W$. Let $E$ be the complexification of the real reflection representation.
Let $\phi$ permute the simple roots of norm $1$. Set
\[
 \zeta=\exp(2\pi\sqrt{-1}\,k/d),\qquad
 V=\ker(w\phi-\zeta).
\]
If $\mathbf{b}\phi$ is non-extendable, then $V$ is a maximal
$\zeta$-eigenspace in $W\phi$ and $W_I$ is its pointwise stabiliser
by Lemma~\ref{bdm:nonextension}. In this case $C=\Norm_W(V)/W_I$ acts
as a complex reflection group on $V$. Write $V^\circ$ for the
complement in $V$ of the reflecting hyperplanes of $C$, and
$B(C)=\pi_1(V^\circ/C)$ for its braid group.

The variety $X=X(I,\mathbf{b}\phi)$ consists of chains of
parabolic subgroups from a parabolic subgroup of type $I$ to
its image under $F$. By~\cite[Lemma~5.3(i)]{ar11104863} $\mathbf{b}$ can be factored into ribbons given
by positive lifts of elements of $W$. Require that consecutive parabolic subgroups have these relative positions. By~\cite[Theorem~6.2, Definitions~7.5 and~7.6 and Proposition~7.7]{ar11104863} the resulting varieties
for different factorisations are canonically isomorphic.
If $\mathbf{b}=\mathbf{u}\mathbf{v}$ with $\mathbf{u}\colon I\to J$,
cyclic conjugation replaces $\mathbf{b}\phi$ at $I$ by
$\mathbf{v}\phi(\mathbf{u})\phi$ at $J$. The corresponding map
of varieties moves the initial part of the chain to the end
after applying $F$ to it. This map induces an equivalence of
\'etale sites by~\cite[Definition~7.21 and the remarks following
it]{ar11104863}. In fact the maps for the cyclic conjugations by $\mathbf{u}$ and $\mathbf{v}$ compose to the map induced by $F$, with target $X(\phi I,\phi(\mathbf{b})\phi)$. This composite is finite, since $F^\delta$ is a Frobenius endomorphism and all the intermediate maps are separated. The first map is therefore also finite. Pullback gives
an isomorphism on cohomology with compact support.
By~\cite[the paragraph after Lemma~7.22]{ar11104863} the
composite map depends only on the morphism given by the cyclic
conjugations. Braids are multiplied in order of traversal, so
pullback gives a left action on cohomology for the cyclic
conjugations from $\mathbf{b}\phi$ to itself.

Let $s\in B(C)$ be a braid reflection, given up to conjugacy
by a small positive loop around the image of a reflecting
hyperplane at a smooth point of the branch locus, and let $e$ be the
order of its image in $C$. Consider the relation
$\prod_{j=0}^{e-1}(s-u_{s,j})=0$ with
\[
 u_{s,j}=\exp(2\pi\sqrt{-1}\,j/e)
       \bigl(\exp(-2\pi\sqrt{-1}\,k/(ad))x^{1/a}\bigr)^{n_{s,j}} .
\]
Take a common positive integer $a$. The nonnegative integer
$n_{s,j}$ depends only on $j$ and the $C$-orbit of the reflecting
hyperplane. At $x^{1/a}=\exp(2\pi\sqrt{-1}\,k/(ad))$ the
relation becomes $s^e=1$.
A $\zeta$-cyclotomic Hecke algebra $\mathcal{H}_q(C)$
is the quotient of $\overline{\mathbb{Q}}_\ell[B(C)]$ by
these relations for all braid reflections at $x^{1/a}=q^{1/a}$.
Use the positive $a$th root of $q$ and a fixed embedding of the
algebraic numbers into the coefficient field.
Specialise the canonical symmetrising trace of the generic
Hecke algebra in~\cite[Conjecture~2.5 and Theorem~1.2]{CCPP26}.

\begin{theorem}\label{bdm:main}
Let $\mathbf{b}\phi$ be a non-extendable $(d,2k)$-periodic element.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All non-extendable elements of this period are cyclically
conjugate. There is a choice of base point and a path in the stratum of $E/W$
with stabiliser conjugate to $W_I$ for which the inclusion of
$V^\circ/C$ in this stratum induces, via the ribbon category
of Lemma~\ref{bdm:ribbon-paths}\textup{(i)}, an isomorphism from $B(C)$ onto the subgroup of
$B$ generated by the ribbons $\mathbf{u}\colon I\to I$ satisfying
$\mathbf{u}\mathbf{b}=\mathbf{b}\phi(\mathbf{u})$.
\item The $\Gamma$-modules $\mathrm{H}_c^i(X)$ are pairwise disjoint.
The action of $B(C)$ on cohomology induces an isomorphism
\[
 \mathcal{H}_q(C)\ \xrightarrow{\ \sim\ }\
 \End_\Gamma\left(\bigoplus_i \mathrm{H}_c^i(X)\right)
\]
for a $\zeta$-cyclotomic Hecke algebra. The alternating trace on
cohomology is the Euler characteristic of $X$ times the canonical
symmetrising trace.
\item Suppose that $I=\varnothing$. Assume that $W$, $\mathbf{b}$ and
the action of $q^{-1}F$ on the real vector space of cocharacters of the image
of the chosen torus in the adjoint group are fixed. With one choice of deformation from the group algebra of
$C$, each irreducible character of $C$ corresponds to a simple
module for $\mathcal{H}_q(C)$ occurring in exactly one cohomological degree.
This degree is independent of $q$ and is given by the ranks of
the matrices in Section~\ref{ss:degree-matrices}.
\end{enumerate}
\end{theorem}

If $W=1$, then $X$ is a point, both braid groups are trivial and
the only degree is $0$. It therefore suffices to assume that $W$ has positive
rank.

For $I=\varnothing$ and $k=1$ this proves the conjectures of
Digne and Michel~\cite[Conjectures~2.1--2.6]{DM06}.
Indeed, by Theorem~\ref{bdm:roots}\textup{(ii), (iii)} the
cyclic conjugations and their inverses generate the full centraliser
$\Cent_B(\mathbf{b}\phi)$, and the homomorphism $\gamma$ of
\cite[Section~3]{DM06} is an isomorphism onto this centraliser.
For each irreducible character of $\Gamma$ occurring in cohomology, the alternating sum of the multiplicity spaces gives a simple module up to sign, and all simple modules occur once in this way, by the decomposition at the start of Section~\ref{bdm:grading}. For good roots this gives, together with part~\textup{(iii)}, the assertions of~\cite[Conjecture~1.0.5]{ar261116017}, with the isomorphism of braid groups understood up to change of base point.
For arbitrary $I$ parts \textup{(i)} and \textup{(ii)} prove the
conjectures of Digne and Michel~\cite[Conjectures~8.9 and~9.1]{ar11104863}.
Indeed $\Norm_W(V)=\Norm_W(W_Iw\phi)$ by~\cite[Lemma~8.7(i)]{ar11104863}.
By~\cite[Theorem~5.9]{ar11104863} the positive ribbons in
\textup{(i)} are products of cyclic conjugations, since
$\Pi_I^k$ is left divisible by $\underline{w}_I^{-1}\underline{w}_0$,
where $\underline{w}_I,\underline{w}_0$ are the positive lifts
of the longest elements of $W_I,W$. As explained after that theorem,
each such ribbon divides a power of $\Pi_I$ on the left.
Indeed $\phi^d$ fixes $I$ and $\mathbf{b}$. For the braid, commute $\mathbf{b}\phi$ with its $d$th power and use
$\mathbf{b}\Pi_{\phi I}=\Pi_I\mathbf{b}$.
If a product of two ribbons at $I$ is a power of $\Pi_I$ and the first commutes with $\mathbf{b}\phi$, then so does the second, by cancellation. Since $\Pi_I$ is central among the ribbons from $I$ to itself, inverting
it gives the group in \textup{(i)}. Thus the action
by pullbacks extends to this group.
Part \textup{(iii)} concerns the grading
in~\cite[Conjectures~5.7(4)]{BM97}. The trace condition in
part \textup{(ii)} is that of~\cite[Conjecture~2.5(ii)]{DM06}.
The condition in~\cite[4.15(b)]{BM97} on all positive words of
minimal length fails for the usual presentation of $G_{10}$ in type $\mathsf{E}_8$
at $d=12$, as shown in Section~\ref{bdm:gten}.

To express the grading on ordinary cohomology use modules for the Hecke algebra with the action on the right, as in Brou\'e and Michel~\cite[pp.~88 and~116]{BM97}.
Let $m=\ell(\mathbf{b})$. The variety $X$ is smooth of pure
dimension $m$. Indeed the variety of chains before imposing the
condition on the two ends is smooth of dimension
$\dim(\mathbf{G}/\mathbf{P}_I)+m$, where $\mathbf{P}_I$ is the
standard parabolic subgroup of type $I$. Each successive flag
varies in a cell of dimension the length of the corresponding
element of $W$, by the Bruhat decomposition and the ribbon condition.
The map to the first and last flags is transverse to the graph of $F$.
In fact the infinitesimal action of $\mathbf{G}$ gives, modulo the
tangent space of the graph, the action of $1-dF$ on
$\operatorname{Lie}(\mathbf{G})$ followed by projection to the
tangent space at the last flag. This is surjective since
$(dF)^\delta=0$. Thus Poincar\'e duality gives a perfect pairing of
$\mathrm{H}_c^i(X)$ and $\mathrm{H}^{2m-i}(X)$ with values in $\overline{\mathbb{Q}}_\ell(-m)$.
Let a braid act on the right by the transpose of its action
on cohomology with compact support. For a finite universal
homeomorphism $D$ of constant degree $a$, write $D_c^*$ and
$D^*$ for pullback on the two cohomology groups, respectively.
The projection formula gives
\[
 \langle D_c^*x,D^*y\rangle=a\langle x,y\rangle .
\]
Thus the transpose is $a(D^*)^{-1}$ on ordinary cohomology.
It follows that a summand $M\otimes E'$ in $\mathrm{H}_c^i(X)$, with $M$ a simple $\Gamma$-module and $E'$ a simple left $\mathcal{H}_q(C)$-module, gives
$M^\vee\otimes (E')^\vee(-m)$ in $\mathrm{H}^{2m-i}(X)$, with $\mathcal{H}_q(C)$ acting on the right on $(E')^\vee$.

For $0<2k\le d$ disjointness follows from the filtration in
Section~\ref{sec:mixproof}. For a suitable representative, the
relative positions that contribute are indexed by $C$. Apply
Deligne--Lusztig induction to the trivial module for the group of
fixed points of the Levi subgroup in one argument and to a
permutation module containing it in the other. Each successive
quotient of the filtration has cohomology only in degree $0$.
Multiplication by $\Pi_I$ and duality give the other periods.
To distinguish the actions of braids use the connected centre
of the Levi subgroup. Let $Z$ be its group of fixed points under
the endomorphism $F_I$ of Section~\ref{bdm:cover}. For a braid
with image $v\in C$ the alternating trace divided by the Euler
characteristic of $X$ belongs to $|(1-v)Z|\,\mathbb{Z}[1/p]$.
Over suitable extensions this makes a matrix of traces invertible.
Compare the traces over these extensions with those over the
given field by cyclically permuting chains of parabolic subgroups.

\section{Periodic elements and their centralisers}\label{bdm:root-section}

Let $(W,S)$ be a finite Coxeter system of positive rank and let $E$
be the complexification of its real reflection representation.
Choose the simple roots of norm $1$ and let $\phi$ be a diagram
automorphism permuting them. Write $E^\circ$ for the complement of
the reflecting hyperplanes and let $X=E^\circ/W$. As base point $*$
take the image of a point in the open fundamental chamber fixed
by $\phi$ and by $-w_0$, where $w_0$ is the longest element.
Such a point is obtained by averaging over the diagram automorphisms.
Let $B=\pi_1(X,*)$ be the braid group of $W$. In a product
of paths the left factor comes first. The same notation serves
for a path and its homotopy class with both ends fixed. Realise
$\widetilde{X}$ as the universal cover of $X$ consisting of classes
of paths starting at $*$. A loop acts by concatenation on the left.
For each wall of the fundamental chamber take the Artin
generator given by a positive half turn in the complex normal line, with the
convention of~\cite[Proposition~3.5]{DM06}. Write $\Delta$
for the positive lift of the longest element and $\pi=\Delta^2$
for the full twist. The rotations $Wx\mapsto W(e^{2\pi it}x)$
lift to a continuous family $R_t$ on $\widetilde{X}$ with $R_0=1$.
By uniqueness of lifts $R_sR_t=R_{s+t}$ and $R_t$ commutes with
every covering transformation and with the lift $\widetilde{\phi}$
of $\phi$ fixing the constant path at $*$. Rotate the chosen point
in the fundamental chamber. During each half turn the real part
crosses every reflecting hyperplane once, with the imaginary part
on the side from which the real part comes. The chamber at the end
of each half turn is opposite to that at its start. Thus each half
turn gives $\Delta$ and $R_1=\pi$ by
\cite[Proposition~3.5 and p.~44]{DM06}.

For a root of unity $\zeta$ let $\sigma=\zeta^{-1}\phi$ act on
$X$. If $X^\sigma$ is nonempty, then there exist $x\in E^\circ$ and
$w\in W$ with $w\phi x=\zeta x$. Write
\[
        V=\ker(w\phi-\zeta),\quad V^\circ=V\cap E^\circ,\qquad
        W'=\Cent_W(w\phi).
\]
Then
\begin{equation}\label{bdm:regular-locus}
                         V^\circ/W'\simeq X^\sigma .
\end{equation}
The point stabilisers in $W$ on $E^\circ$ are trivial. Thus the
element carrying $\phi x$ to $\zeta x$ is unique and locally constant
on the inverse image of $X^\sigma$. To prove connectedness, let $A=\mathbb{C}[E]^W$
and let $A_+$ be its ideal of elements with zero constant term. By averaging, lift a homogeneous basis of eigenvectors of
$\phi$ on $A_+/A_+^2$ to homogeneous eigenvectors in $A_+$.
These form a set of basic invariants.
In these coordinates $(E/W)^\sigma$ is a linear subspace and
$X^\sigma$ is the complement of the discriminant in this subspace. In particular
$X^\sigma$ is connected. Lifting paths gives~\eqref{bdm:regular-locus},
since changing $x$ by $g\in W$ conjugates $w\phi$ by $g$.
In fact, for any $\zeta$, the inverse image of $(E/W)^\sigma$
in $E$ is the union of the $\zeta$-eigenspaces in $W\phi$.
The quotient map is finite, so their images are closed.
Since $(E/W)^\sigma$ is irreducible, the image of some eigenspace
is the whole subspace. All the eigenspaces are therefore contained
in the union of the translates of this eigenspace under $W$.
Each lies in a single translate by irreducibility. Thus the maximal
eigenspaces are conjugate and have maximum dimension.
In the present case $V$ is maximal by uniqueness at $x$,
and $\Norm_W(V)=W'$ by the same uniqueness. By Lehrer and
Springer~\cite[Theorem~1.1]{LS99}, $W'$ acts on $V$ as a reflection
group whose reflecting hyperplanes are the intersections of $V$ with
the reflecting hyperplanes of $W$. In particular $X^\sigma$ is a
classifying space for $B(W')$ by the solution of the $K(\pi,1)$
conjecture in \cite[pp.~810--811]{Bes15}.

\begin{lemma}\label{bdm:fixed-lifts}
Let $\zeta$ be a root of unity and let $T$ be a lift of
$\zeta^{-1}\phi$ to $\widetilde{X}$. Suppose that $T$ has finite order.
Then $\widetilde{X}^T$ is nonempty and contractible.
\end{lemma}

\begin{proof}
Suppose first that $W$ is irreducible. If $T$ fixes a point over
$z\in X^\sigma$, then $\widetilde{X}^T\to X^\sigma$ is a covering.
Indeed paths in $X^\sigma$ lift from this point to paths of fixed points. Over a sufficiently small ball about a fixed point in the coordinates of the basic invariants, $T$ permutes the sheets. On every invariant sheet the points over the fixed part of the ball are fixed.
The group $\Cent_B(T)$ of covering transformations commuting with $T$
acts simply transitively on the fibre at $z$, by uniqueness of lifts.
Thus $\widetilde{X}^T$ is connected if the inclusion $X^\sigma\to X$
induces a surjection onto this centraliser, after changing the base
point along a path representing the chosen lift of $z$. The
fundamental group of each component is isomorphic to the kernel
of the homomorphism induced by inclusion.

For $\phi=1$ write
$\zeta=\exp(2\pi i a/n)$ in lowest terms.
Then $T=bR_{-a/n}$ and $T^n$ is a covering transformation of finite
order. By Bessis~\cite[Theorem~0.2]{Bes15}, $X$ is a classifying
space for $B$. Since it has finite dimension, $B$ has no torsion.
Thus $T^n=1$. For $n=1$ the assertion follows at once.
Otherwise choose $u,v\in\mathbb{Z}$ with $ua+vn=1$.
Then $T^u$ generates the same group as $T$ and
\[
             T^u=(b^u\pi^v)R_{-1/n},\qquad
             (b^u\pi^v)^n=\pi .
\]
By~\cite[Theorem~12.4(i),(ii)]{Bes15}, $n$ is a regular number and $b^u\pi^v$ is conjugate to the
braid obtained by rotating a regular eigenvector through $2\pi/n$.
The conjugating element can be included in the path from $*$ to the
orbit of the eigenvector. Then $T^u$ fixes the point of $\widetilde{X}$
represented by this path.

It remains to check that it is the inclusion $X^\sigma\to X$, with this
change of base point, which gives the isomorphism onto
$\Cent_B(b^u\pi^v)$ in \cite[Theorem~12.4(iii)]{Bes15}. Write $h$ for the
Coxeter number, $n'=n/\gcd(n,h)$ and $h'=h/\gcd(n,h)$. In the
notation of Bessis~\cite[Convention~11.2 and Definitions~11.5 and~11.23]{Bes15}
take $d=n$. Thus $X^\sigma$ is the fixed point set of the
group of $n$th roots of unity. Use the subcategory of $M_{n'}$ fixed by the $h'$th power of its Garside automorphism.
By \cite[Theorem~11.28 and the preceding diagram]{Bes15}
the inclusion of $X^\sigma$ corresponds to the inclusion of the
groupoid of fractions of this fixed subcategory.

Represent a fixed object by its standard image as in
\cite[Definition~11.20 and Lemmas~11.21--11.22]{Bes15}. The $n'$
factors of the object all have the same reflection length, since it is
fixed by a shift of $h'$ places up to conjugation and
$\gcd(n',h')=1$. In particular none is trivial. Rotation through
$2\pi/(n'h)$ takes this object to its image under the Garside
automorphism by~\cite[Lemmas~11.14--11.15]{Bes15}. It gives the
component of the Garside map at this object. Indeed their images under
the functor to $B$ are both the simple element associated with
the first factor of the decomposition of the Coxeter element, by
\cite[Lemmas~11.19 and~11.27, and p.~897, Definition~B.23]{Bes15}.
The functor is faithful by~\cite[Theorem~B.24]{Bes15}.
Thus rotation through $2\pi/n$
is the product of $h'$ successive components of this map.
By naturality, an endomorphism in the groupoid commutes with this product precisely
when it is fixed by the indicated power of the automorphism.
Every factor in its normal form is then fixed by uniqueness.
Conversely all fractions of fixed morphisms are fixed.
One may use any point of $X^\sigma$ by moving the base point in this
connected space, since rotation along such a path gives a homotopy.
Since $R_t$ commutes with $B$, this centraliser is
$\Cent_B(T^u)=\Cent_B(T)$. The covering is therefore universal, with
contractible total space by \cite[Theorem~0.3]{Bes15}.

If $\phi=-w_0$, where $w_0$ is the longest element of $W$,
then $\phi$ acts as the scalar $-1$ on $X$, so the preceding
argument applies. By the classification of
finite irreducible Coxeter systems, the remaining cases are the
transposition in $\mathsf{D}_{2m}$, triality in $\mathsf{D}_4$, reversal in $\mathsf{F}_4$
and interchange in $\mathsf{I}_2(2m)$. In $\mathsf{D}_4$ the three
transpositions are conjugate by diagram automorphisms. In all
cases left to consider the order $r$ of $\phi$ is prime.

The map $T^r$ has finite order and lifts multiplication by $\zeta^{-r}$, so $\widetilde{X}^{T^r}$ is contractible. Apply Smith theory to the
action of $T$ on $\widetilde{X}^{T^r}$. The argument below includes
the assertion that $\widetilde{X}^T$ is nonempty. In the underlying
real space of $E$ take the hyperplanes defined by the real and
imaginary parts of the linear forms defining the reflecting
hyperplanes, together with all their translates under
$\langle W,\phi,\zeta\rangle$. On the unit sphere take the
barycentric subdivision of the resulting faces. The union of the
reflecting hyperplanes of $W$ on the sphere is a subcomplex.
The complement of this union retracts equivariantly onto the subcomplex consisting
of the simplices disjoint from it. Set the barycentric coordinates of all vertices in the union equal to zero and divide the remaining ones
by their sum. This sum is positive. Indeed, if every vertex with
positive coordinate lay in the union, then the largest face in the
corresponding chain would lie in the union, and so would the point.
The homotopy by linear interpolation on each simplex and radial projection onto the sphere
descend to $X$ and lift equivariantly to
$\widetilde{X}$. In the quotient and its cover the open simplices
are cells. An element stabilising a cell fixes it pointwise, since
the vertices correspond to faces of distinct dimensions. In
particular the fixed point sets retract
onto the corresponding fixed subcomplexes.
Let $C$ be the augmented cellular chain complex over $\mathbb{F}_r$
of the fixed subcomplex of $T^r$, and $D$ that of $T$.
For $L=1-T$ and $1\le i<r$,
\[
              \ker L^i=D\oplus\operatorname{im}L^{r-i}.
\]
Indeed the cells outside the fixed point set have orbits of
length $r$. On the span of each such orbit $L$ acts by multiplication
by $t$ on $\mathbb{F}_r[t]/(t^r)$, whereas $L$ vanishes on $D$,
including the term of degree $-1$. Since $C$ is acyclic, the exact
sequence $0\to\ker L^i\to C\to\operatorname{im}L^i\to0$ gives
\[
 \mathrm{H}_{j+1}(\operatorname{im}L^i)
       \simeq \mathrm{H}_j(D)\oplus \mathrm{H}_j(\operatorname{im}L^{r-i}).
\]
Descending induction on $j$ for all $i$ together, starting above the dimension of the
complex, gives $\mathrm{H}_j(D)=0$ for all $j$, including $-1$. Thus
$\widetilde{X}^T$ is nonempty, path connected and acyclic over
$\mathbb{F}_r$.

It remains to check that the covering is universal. Its fundamental
group is a subgroup of $\pi_1(V^\circ)$, since a loop trivial in
$X$ has trivial monodromy in $W$, hence also in $W'$ by
\eqref{bdm:regular-locus}. In the remaining cases the claim is that
every nontrivial subgroup of $\pi_1(V^\circ)$ maps onto
$\mathbb{Z}$. This contradicts acyclicity over $\mathbb{F}_r$
unless the covering is universal.

For $\mathsf{I}_2(2m)$, $\mathsf{F}_4$ and triality in
$\mathsf{D}_4$, $\dim V\le2$. For a nonreal eigenvalue
this follows by complex conjugation. In types $\mathsf{F}_4$
and $\mathsf{D}_4$, $-1\in W$. For $\zeta=\pm1$ one may
therefore take $\zeta=1$. Some real linear combination of the
real and imaginary parts of a regular eigenvector is regular, since each reflecting hyperplane excludes only a line of choices of the two coefficients.
Conjugate so that this real eigenvector lies in the fundamental
chamber. Then $w\phi$ fixes this chamber and equals $\phi$, whose
fixed space has dimension $2$.
The complement of finitely many distinct lines through the origin in $\mathbb{C}^2$, with at least one such line, is the product of $\mathbb{C}^\times$ and an affine line with finitely many points removed. Indeed one can take one line to be $x=0$ and use the coordinates $(x,y/x)$.
Every nontrivial subgroup of its fundamental group has nontrivial
image in one of the two factors. This image is a free group and
maps onto $\mathbb{Z}$. For $\dim V\le1$ the fundamental group of
$V^\circ$ is trivial or infinite cyclic.

For $\mathsf{D}_{2m}$ realise $w\phi$ as a signed permutation with an odd
number of sign changes. Regularity means that the coordinates
are distinct up to sign, so at most one coordinate vanishes.
On each cycle on which the coordinates do not vanish identically
on $V$, they are successive powers of $\zeta$ times a common variable
up to signs. Each such cycle has length $l$, the order of $\zeta$
modulo $\{\pm1\}$.
Indeed the cycle length is a multiple of $l$ and regularity
excludes a longer cycle. All other cycles together occupy at most
one coordinate. Hence, with one variable $z_i$ for each cycle
of length $l$ on which the coordinates vary, $V^\circ$ is given by
\[
          z_i\ne0,\qquad z_i^{2l}\ne z_j^{2l}\quad(i\ne j).
\]
The first condition follows within a cycle when $l>1$, and from
the zero coordinate when $l=1$. If $l=1$ and no such coordinate
occurs, then the signed permutation is $\pm1\in W$, a contradiction.
Forgetting the last variable is a locally trivial fibration. Its
fibre is the complex plane with $0$ and the points $\omega z_i$ for
the remaining indices $i$ and $\omega^{2l}=1$ removed. Locally one may move each puncture inside its own disc, disjoint from the others, by a homeomorphism depending continuously on the puncture and equal to the identity on the boundary.
Induction using the homotopy sequence shows that the spaces are
aspherical and their fundamental groups are successive extensions
by free groups. A nontrivial subgroup either has nontrivial
projection to the group for one fewer coordinate or lies in the
kernel, which is free. In either case it maps onto $\mathbb{Z}$.
This proves the lemma for irreducible $W$.

For a product take each cycle of factors under $\phi$ separately.
On universal covers a lift permutes the factors by lifts of the
individual maps, by uniqueness of lifts. On a cycle of length
$r$ the fixed point set projects homeomorphically onto the fixed
point set of the composite on one factor. The composite has finite
order and lifts $\zeta^{-r}\phi^r$ on that factor.
The result follows by taking products.
\end{proof}

Write $B^+$ for the monoid of positive braids and $\ell$ for
the Coxeter length, with $\ell(w\phi^j)=\ell(w)$ for $w\in W$
and $j\in\mathbb{Z}$. For $b=ac$ with
$a,c\in B^+$ the passage from $b\phi$ to $c\phi(a)\phi$ is a cyclic
conjugation by $a$. An element of $W\phi$ is $\zeta$-regular if it
has a $\zeta$-eigenvector in $E^\circ$. For $\zeta=\exp(2\pi i/d)$
this is the definition of a $d$-regular element in
\cite[after Definition~3.1]{DM06}.

\begin{theorem}\label{bdm:roots}
Let $d,k$ be positive integers, let $\theta=k/d$ and let $\zeta=\exp(2\pi i\theta)$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a solution $b\in B$ of
\begin{equation}\label{bdm:period}
                    (b\phi)^d=\pi^k\phi^d
\end{equation}
if and only if $W\phi$ contains a $\zeta$-regular element.
If $2k\le d$ and $w\phi$ has a $\zeta$-eigenvector whose real part
lies in the open fundamental chamber, then the positive lift of
$w$ is a solution.
\item The elements $b\phi$ for the solutions of~\eqref{bdm:period}
are conjugate under $B$. If $b$ is a solution and $w$ is its image in $W$, then
$w\phi$ is $\zeta$-regular. For $V=\ker(w\phi-\zeta)$, the
inclusion $V^\circ/\Cent_W(w\phi)\to X$ with a suitable change
of base point induces a homomorphism
\[
               \gamma\colon B(\Cent_W(w\phi))\longrightarrow \Cent_B(b\phi)
\]
which is an isomorphism commuting with the projections onto $\Cent_W(w\phi)$.
\item Any two solutions in $B^+$ are cyclically conjugate.
Every $h\in B^+$ satisfying $b\phi(h)=hb'$ for such solutions
$b,b'$ is a product of the prefixes used in a sequence of cyclic conjugations from
$b\phi$ to $b'\phi$. If $b$ and $b'$ are positive lifts of
elements of $W$, each braid in this sequence can be taken to be
the positive lift of an element of $W$.
For every solution $b\in B^+$ the monoid $\Cent_B(b\phi)\cap B^+$
generates $\Cent_B(b\phi)$ as a group.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $b$ satisfy~\eqref{bdm:period}. The lift $T=b\widetilde\phi R_{-\theta}$ satisfies
$T^d=\widetilde\phi^d$ and therefore has finite order. By
Lemma~\ref{bdm:fixed-lifts} it fixes a point represented by a
path $\eta$ from $*$ to $z\in X^\sigma$. Let $r_z(\theta)$ be the
path obtained by rotating $z$ through $2\pi\theta$. Since $T$ fixes
the class of $\eta$,
\begin{equation}\label{bdm:path}
            b=\eta\,r_z(\theta)\,\phi(\eta)^{-1}.
\end{equation}
The path $r_z(\theta)$ ends at $\phi z$. Lifting both sides of
\eqref{bdm:path} from the chosen point in the fundamental chamber
shows that the lift of $\eta$ ends at $x$ with $w\phi x=\zeta x$.
By Lemma~\ref{bdm:fixed-lifts}, $\widetilde{X}^T\to X^\sigma$ is
a universal covering. Since $\Cent_B(T)=\Cent_B(b\phi)$, the inclusion
$V^\circ/W'\to X$ from~\eqref{bdm:regular-locus} followed by the
change of base point along $\eta$
induces the required isomorphism. The projections to $W'$ agree by
path lifting. This is the construction of $\gamma$ by Digne and
Michel~\cite[after Definition~3.1 and Remark~3.2]{DM06}, using
$\zeta^{-1}\phi$ on $X$.

All lifts of $\sigma$ of finite order are conjugate by covering
transformations. Their fixed point sets project onto the connected
space $X^\sigma$. Given two lifts, choose a fixed point of each over
the same point of $X^\sigma$. A covering transformation carrying the
first point to the second conjugates the first lift to the second,
by uniqueness of lifts. For two solutions of~\eqref{bdm:period}
both lifts have $d$th power $\widetilde{\phi}^{\,d}$, so the
covering transformation conjugating the two lifts is fixed by $\phi^d$.

Conversely take a regular $\zeta$-eigenvector $x$ and, after
multiplication by a scalar and $W$-conjugacy, suppose $\operatorname{Re} x$
is in the open fundamental chamber. Then $(w\phi)^d$ fixes
$\operatorname{Re} x$, so it equals $\phi^d$ by simple transitivity on chambers.
In particular $\phi^d x=x$. Take $\eta$ to be the image of the
segment from the chosen point in the chamber to $x$. It is fixed
by $\phi^d$. Formula~\eqref{bdm:path} gives a solution, since the
$d$ arcs together make $k$ full turns.

For $m\ge1$ the path in \eqref{bdm:path} with $m\theta$ and
$\phi^m$ in place of $\theta$ and $\phi$ represents the braid
$b^{(m)}$ in $(b\phi)^m=b^{(m)}\phi^m$. This braid is positive.
For a real linear form $\alpha$ defining a reflecting hyperplane,
its complexification takes the values $e^{2\pi i t}\alpha(x)$ on
the arc, $0\le t\le m\theta$. In a half turn starting and ending
off the walls the real part vanishes at most once. At a crossing
the imaginary part has the sign of the real part immediately before
the crossing. By~\cite[Proposition~3.5]{DM06} this gives the positive
lift of an element of $W$ for $m\theta\le1/2$, as in the proof of
\cite[Proposition~3.8]{DM06} for $k=m=1$. If the real part meets several walls at once, the crossings can be separated by a small perturbation of the real part since each
crossing is transverse. Subdivision into such arcs gives positivity
for all $m$.

For $k=1$ and $d>1$, this representative is good in the sense of
\cite[Definition~3.8 and Proposition-Definition~6.4]{BM97}. For a positive lift $b$ of
$w$ this means that $b^{(m)}$ is the positive lift of an element of
$W$ for $1\le m\le\lfloor d/2\rfloor$, as in the discussion before
\cite[Conjecture~2.2]{DM06}. Equivalently,
$\ell((w\phi)^m)=m\ell(w)$ for these $m$, as in
\cite[Definition~3.1.4]{ar261116017}. For $k=d=1$ the root is $\pi$
itself.

Finally suppose $b\phi$ and $b'\phi$ are positive solutions and
$b\phi(h)=hb'$ for $h\in B$. If $h$ is not positive,
multiplication by a sufficiently large power of $\pi$ makes it
positive. Taking $d$th powers gives
$\phi^d(h)=h$, and similarly $\phi^d(b)=b$. For left divisibility
in $B^+$ let $a=h\wedge b$ be the greatest lower bound. Suppose $h\ne1$. The claim is that $a\ne1$. Indeed $h$ divides some $b^{(m)}$ on the left, since $b^{(d)}=\pi^k$ and every positive braid divides a power of $\pi$.
If $m>1$ is least with $h\wedge b^{(m)}\ne1$, then
\[
          b\phi(h)\wedge b^{(m)}
             =b\phi(h\wedge b^{(m-1)})=b ,
\]
so that $h\wedge b^{(m)}$ divides $b$, a contradiction.
Write $b=ac$ and $h=ah_1$. Since $\phi^d$ fixes $h$ and $b$, it
fixes $a$. Hence $c\phi(a)$ satisfies~\eqref{bdm:period} and
$h_1$ conjugates $c\phi(a)\phi$ to $b'\phi$. Induction on length
expresses $h$ as the product of the prefixes used for cyclic conjugation.
Since $\pi\in \Cent_B(b\phi)\cap B^+$, the positive elements of the
centraliser generate it as a group.

Write $\preccurlyeq$ for left divisibility. Suppose both $b^{(m)}$
and $(b')^{(m)}$ divide $\Delta$. Then
\[
 b^{(m)}\phi^m(h)=h(b')^{(m)}\preccurlyeq h\Delta,\qquad
 b^{(m)}\phi^m(b)=b\phi(b^{(m)})\preccurlyeq b\Delta.
\]
Taking $\wedge$ on both sides of these two inequalities gives
\[
 a(c\phi(a))^{(m)}=b^{(m)}\phi^m(a)\preccurlyeq a\Delta,
\]
since conjugation by $\Delta$ preserves $B^+$. Cancelling $a$ and
taking $m=1$ proves that every braid in the sequence is the positive
lift of an element of $W$. For $k=1$ and $d>1$ apply the argument
simultaneously for $1\le m\le\lfloor d/2\rfloor$. Thus two good
roots can be joined by cyclic conjugations through good roots.
\end{proof}

For $I\subseteq S$ write $W_I$ and $B_I$ for the standard parabolic
subgroups, $B_I^+=B_I\cap B^+$ and $\Delta_I$ for the positive lift
of the longest element of $W_I$. The term braid reflection is used
in the sense of Digne and Michel~\cite[Definition~3.1(ii)]{DM06}.
The following argument extends the construction of the lift of a distinguished reflection
in~\cite[pp.~44--45, after Proposition~3.8]{DM06} to the period
in~\eqref{bdm:period}.

\begin{lemma}\label{bdm:meridian}
Let $b\in B^+$ satisfy~\eqref{bdm:period} and let $w$ be its
image in $W$, $K$ a reflecting hyperplane of $W'=\Cent_W(w\phi)$
in $\ker(w\phi-\zeta)$ and $e_K$ the order of its pointwise
stabiliser in $W'$. Then, after successive cyclic conjugations
of $b\phi$ and the corresponding changes of $K$ by elements of $W$,
the following hold for some $I\subseteq S$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The pointwise stabiliser of $K$ in $W$ is $W_I$.
Moreover, there exists a braid reflection at $K$ whose image
$\mathbf{t}$ under $\gamma$ belongs to $B_I^+$ and satisfies
$\mathbf{t}^{e_K}=\Delta_I^2$.
\item There is a factorisation $b=\mathbf{v}\mathbf{u}$ with
$\mathbf{v}\in B_I^+$ and $\mathbf{u}\phi$ permuting the simple
generators of $B_I$ by conjugation. For the induced diagram
automorphism $\psi$ of $I$,
\[
       (\mathbf{v}\psi)^d=\Delta_I^{2k}\psi^d,\qquad
       \Cent_{B_I}(\mathbf{v}\psi)=\langle\mathbf{t}\rangle .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $V=\ker(w\phi-\zeta)$ and $\theta=k/d$.
Choose $x_0\in K$ such that $x_0$ and $\operatorname{Re}x_0$
avoid all reflecting hyperplanes not containing $K$. This excludes a
finite union of proper real subspaces, since $K$ is complex linear.
The stabiliser of $\operatorname{Re}x_0$ is
then the pointwise stabiliser of $K$, since the stabiliser of a
real point is generated by the reflections in the walls through it.
Conjugate so that $\operatorname{Re} x_0$ lies in the face of type $I$ of
the closed fundamental chamber. Write $E_I$ for the span of the
simple roots in $I$. Let $t$ be the distinguished reflection of
$W'$ at $K$ and choose a nonzero vector $y$ on the orthogonal
line to $K$ in $V$, for a Hermitian form invariant under $W$ and $\phi$.
Since $ty=\exp(2\pi i/e_K)y$ and $t\in W_I$, $y\in E_I$.
The line avoids all hyperplanes of $W_I$ away from zero, by
regularity of $V$. Multiply $y$ by a scalar of modulus $1$ and
conjugate by $W_I$ so that $\operatorname{Re} y$ belongs to its open fundamental
chamber. For sufficiently small $\varepsilon>0$, the real part of
$x=x_0+\varepsilon y$ belongs to the open fundamental chamber of $W$.

Take the representative~\eqref{bdm:path} at $x$ with the straight
path whose real part stays in the fundamental chamber. In $V^\circ/W'$ a braid reflection is given
by the image of
\[
          x_0+\varepsilon\exp(2\pi i s/e_K)y,\qquad 0\le s\le1 .
\]
Its real part crosses only reflecting hyperplanes containing $K$.
Since $1/e_K\le1/2$, by~\cite[Proposition~3.5]{DM06} its image
under $\gamma$ is the positive lift of $t$ in $B_I$.
Repeating the arc $e_K$ times gives a full turn in $E_I$, hence $\Delta_I^2$. Indeed one can join $y$ to the real base point for $W_I$ by a segment whose real part stays in the open chamber and rotate this segment. Changing the path to the arc conjugates the braid reflection inside $B(W')$.

The operator $w\phi$ normalises $W_I$ since it preserves $K$.
For the rotation through $2\pi\theta$ subdivide the arc
$s\mapsto\exp(2\pi i s)x$ at finitely many times chosen so that
$\operatorname{Re}(\exp(2\pi i s)x_0)$ avoids the walls not containing $K$
and $\operatorname{Re}(\exp(2\pi i s)y)$ avoids the walls of $W_I$.
Only finitely many values of $s$ modulo $1$ are excluded. Take
intervals of length less than $1/2$. The braid for each interval
is the positive lift of an element of $W$, using segments to the
base points along which the real parts stay in the respective
chambers. For sufficiently small $\varepsilon$ each chamber
contains the corresponding face for $x_0$ in its closure.

Let $g_j$ carry the fundamental chamber to the chamber at the $j$th
subdivision point, with $g_0=1$. At that point the face for $x_0$
has type $I_j$, say, so $g_j W_{I_j}g_j^{-1}=W_I$.
Write $g_{j-1}^{-1}g_j=v_j u_j$, where $v_j\in W_{I_{j-1}}$ and
$u_j$ has least length in the coset
$W_{I_{j-1}}g_{j-1}^{-1}g_j$.
Since $u_j$ conjugates $W_{I_j}$ onto $W_{I_{j-1}}$ and
$u_j^{-1}$ takes the positive roots of $W_{I_{j-1}}$ to positive
roots, $u_j$ takes the simple roots of $I_j$ to those of $I_{j-1}$.
By additivity of lengths its positive lift intertwines the
corresponding simple generators. Thus in the product of the lifts
the factors arising from $v_j$ can be moved to the left. In $W$ this
expresses $g_j$ as a product in $W_I$ times $u_1\cdots u_j$.
Since $u_1\cdots u_j$ takes the simple roots of $I_j$ to those of $I$,
the first factor gives the chamber of $\operatorname{Re}(\exp(2\pi i s)y)$ for
$W_I$ at the $j$th point. The successive factors on the left are
therefore the positive lifts for the arc $s\mapsto\exp(2\pi i s)y$
in $E_I$. The final face has type $\phi(I)$ relative to the
final chamber, since the arc ends at $w\phi x$. This gives the
stated factorisation, where $v,u$ denote the images of the two
positive factors $\mathbf{v},\mathbf{u}$ in $W$.
Since $u\phi$ preserves the simple roots of $I$,
$w\phi|_{E_I}=v\psi$. Thus $\mathbf{v}$ is the braid
of~\eqref{bdm:path} for the rotation in $E_I$.
Now $(v\psi)^d$ fixes $y$, so it fixes $\operatorname{Re}y$
in the open fundamental chamber of $W_I$. Hence $(v\psi)^d=\psi^d$.
The segment from a point in this chamber fixed by $\psi$ and $-w_{0,I}$ to $y$
is fixed by $\psi^d$, where $w_{0,I}$ is the longest element of $W_I$. Concatenating the $d$ arcs therefore gives
$(\mathbf{v}\psi)^d=\Delta_I^{2k}\psi^d$.

Here $V\cap E_I=\mathbb{C} y$, since $K\subseteq E^{W_I}$.
As $W_I$ acts trivially on $E_I^\perp$, the centraliser of $v\psi$
in $W_I$ is $\Cent_{W_I}(w\phi)$, the pointwise stabiliser of $K$ in
$W'$. It acts faithfully on $\mathbb{C} y$ as the cyclic group of
order $e_K$. By Theorem~\ref{bdm:roots}\textup{(ii)} the centraliser
in $B_I$ is the image of the braid group of this cyclic group.
The positive generator maps to $\mathbf{t}$ by the rotation just
computed. This includes $K=0$.

It remains to relate the two choices of $b\phi$. Denote them by
$b_i\phi$ for $i=1,2$. For $w_i$ the image of $b_i$ in $W$
write $V_i=\ker(w_i\phi-\zeta)$. Choose paths $\eta_i$ representing fixed points of the corresponding lifts $T_i$, with associated vectors
$x_i$. Let $g\in W$ be the product of the two elements used to
conjugate first $\operatorname{Re}x_0$ and then $\operatorname{Re}y$
into the respective chambers. Thus $gw_1\phi g^{-1}=w_2\phi$
and $g$ carries the specified
hyperplane to the one just used. Project a path in $V_1^\circ$ from $x_1$ to
$g^{-1}x_2$ to a path $\alpha$ in $X^\sigma$. Then
$h=\eta_1\alpha\eta_2^{-1}$ takes $\eta_2$ to a point fixed
by $T_1$, so $hT_2h^{-1}=T_1$ by uniqueness of lifts. Its image
in $W$ is $g^{-1}$, since the lift of $\alpha$ from $x_1$ ends
at $g^{-1}x_2$. Thus conjugation by $h$ intertwines the two maps
$\gamma$ with this change of base point. Multiplication of
$h$ by $\pi^m$ changes neither its conjugation nor its
monodromy and makes it positive for sufficiently large $m$.
Theorem~\ref{bdm:roots} now gives the required cyclic conjugations.
\end{proof}
\subsection{Periodic elements of the ribbon category}

Continue with the Coxeter system $(W,S)$ and the diagram
automorphism $\phi$. Write $\underline{w}$ for the positive lift of
$w\in W$ and $\underline{I}=\{\underline{s}\mid s\in I\}$ for $I\subseteq S$.
Let $w_J$ be the longest element of $W_J$, $w_0=w_S$ and
\[
 \Pi_J=\underline{w}_J^{-2}\underline{w}_0^2.
\]
For positive integers $d,k$ let $\zeta=\exp(2\pi i k/d)$.
Follow the conventions in~\cite[Sections~5 and~8]{ar11104863}.
Use the definitions of Section~\ref{bdm:statement} for an
arbitrary finite Coxeter system. In this section write
$b\colon J\to\phi J$ for a ribbon, so $b$ is positive,
no element of $\underline{J}$ divides $b$ on the left and
$b^{-1}\underline{J} b=\underline{\phi J}$. Let $w$ be its image
in $W$.
The following argument recalls the criterion of Digne and Michel~\cite[Theorem~8.3 and Lemma~8.6]{ar11104863}, giving details of the
argument with eigenspaces for odd $d$.

\begin{lemma}\label{bdm:nonextension}
Let $b\phi$ be a $(d,2k)$-periodic element at $J$.
Then the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The element $b\phi$ is non-extendable.
\item No element of $W_Jw\phi$ has eigenvalue $\zeta$ on the span
of the roots of $W_J$.
\item $V=\ker(w\phi-\zeta)$ is a maximal $\zeta$-eigenspace in
$W\phi$ and $\Cent_W(V)=W_J$, where $\Cent_W(V)$ fixes $V$ pointwise.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $C=w\phi$ and $L=E^{W_J}$. The claim is that $L\cap\ker(C-\zeta)$
contains a point with stabiliser $W_J$. Conjugation by a ribbon
conjugates both $C$ and $W_J$ and so preserves this property. By
\cite[Theorem~3.12 and Corollaries~3.14 and~5.5]{ar11104863}, after cyclic conjugation $d,k$ may be divided by their greatest common divisor. Here the argument uses the Garside map with components $\Pi_J$, the square of the one with components $\underline{w}_J^{-1}\underline{w}_0$. For coprime $d,k$, by
\cite[Lemma~3.16]{ar11104863} there exist positive integers $d',k'$
such that $dk'=1+kd'$ and $d'$ is prime to the order of $\phi$.
By~\cite[Corollary~5.5]{ar11104863}, after another cyclic conjugation there
is a ribbon $b_1$ such that
\[
 (b\phi)^{d'}b_1\phi^{-d'}=\Pi_J^{k'},\qquad
 (b_1\phi^{-d'})^d=\Pi_J\phi^{-dd'}.
\]
Thus $b_1\phi^{-d'}$ has image $C^{-d'}$, since $\Pi_J$ has
trivial image in $W$. Its eigenspace for $\exp(2\pi i/d)$ is
precisely the $\zeta$-eigenspace of $C$, since $C^d=\phi^d$,
$\zeta^{-d'}=\exp(2\pi i/d)$ and $d'$ is prime to
$d\operatorname{ord}(\phi)$. This reduces the claim to $k=1$.

For $d=1$, $C=\phi$ and one may take a point fixed by $\phi$ in
the open face of type $J$ of the fundamental chamber. For $d\ge2$ let
$m=\lfloor d/2\rfloor$. By~\cite[Proposition~5.4]{ar11104863} one can
first conjugate so that $(b\phi)^m\phi^{-m}$ is the positive lift
of an element of $W$. For the resulting $J$ choose $a$ fixed by
$\phi^d$ in the open face of type $J$ of the fundamental chamber.
For each reflecting hyperplane outside the subsystem on $J$, choose
a real linear form $\alpha$ defining it. Also write $\alpha$ for
its complexification. Consider the signs of $\alpha(C^j a)$ for
$0\le j<d$ in cyclic order. None of these values
vanishes since $C$ permutes the simple roots of $J$.
Write $\mathcal{C}$ for the fundamental chamber.
The chambers $C^j\mathcal{C}$ and $C^{j+1}\mathcal{C}$ are separated
by exactly $\ell(w)$ reflecting hyperplanes. None belongs to the
subsystem on $J$, since $C$ preserves its positive roots. Thus
exactly $\ell(w)$ forms change sign at each step. The positive
braid $(b\phi)^m\phi^{-m}$ is a positive lift, so its expression
as the product of $m$ translates of $b$ gives $\ell(C^m)=m\ell(w)$.
Thus a minimal gallery between successive chambers, concatenated
with its next $m-1$ translates under $C$, is still minimal.
No form therefore changes sign twice in $m$ consecutive steps.
This also holds across $j=0$ since $C^d a=a$.
The number of changes for each form is even and at most $d/m$,
hence at most $2$. There are $d\ell(w)=2(\ell(w_0)-\ell(w_J))$
changes in all, by periodicity. Each form therefore changes sign
twice and has constant sign on two complementary intervals of
lengths $m,d-m$. In fact both lengths are at least $m$. Rotate the
points $\zeta^{-j}$ so that those of the interval of length $m$
are centred about the positive real axis. Their arguments have
absolute value at most $(m-1)\pi/d$, and the other points have
arguments of absolute value at least $(m+1)\pi/d$, taking arguments
in $(-\pi,\pi]$. Since $(m-1)\pi/d<\pi/2<(m+1)\pi/d$, the real parts after multiplication by the respective $\alpha(C^j a)$ are either all positive or all negative. Consequently
\[
 \alpha\left(\sum_{j=0}^{d-1}\zeta^{-j}C^j a\right)\ne 0
\]
for every such reflecting hyperplane. Since $C^d a=a$ and
$\zeta^d=1$, this sum lies in $L\cap\ker(C-\zeta)$. Its
stabiliser is exactly $W_J$, proving the claim.

By~\cite[Lemma~5.3]{ar11104863} the original $b$ is a product of ribbons
which are positive lifts of elements of $W$. Thus $C$ still
permutes the simple roots of $J$, as each factor carries the simple roots of its
target to those of its source. On their span $C$ induces a diagram
automorphism $\tau$ with $\tau^d=\phi^d$ there. Conjugation by $b\phi$
permutes the positive lifts of the elements of $J$ according to $\tau$. Thus the
equation for an extension by $v\in B_J^+$ is equivalent to
\[
 (v\tau)^d=(\underline{w}_I^{-2}\underline{w}_J^2)^k\tau^d,
 \qquad I\subsetneq J,\qquad \tau^d I=I.
\]
Indeed the factor to the left of $(b\phi)^d$ in $(vb\phi)^d$ is
$(v\tau)^d\tau^{-d}$, and
$\Pi_I^k\Pi_J^{-k}=(\underline{w}_I^{-2}\underline{w}_J^2)^k$
since $\underline{w}_J^2$ is central in $B_J$.
By~\cite[Corollary~5.5]{ar11104863} a solution gives a periodic
element at $I$ for $W_J$. The claim applied to $W_J$ gives a
$\zeta$-eigenvector with stabiliser $W_I$. It is nonzero since
$W_I\subsetneq W_J$. Conversely, if such an eigenvalue
occurs in $W_J\tau$, then a maximal eigenspace in that coset gives a
solution by~\cite[Theorem~8.1]{ar11104863}, since its pointwise stabiliser
is proper. Thus \textup{(i)} and \textup{(ii)} are equivalent.

Under the second condition $V\subseteq L$, so $\Cent_W(V)=W_J$ by the
claim. Every element acting by $\zeta$ on $V$ in the coset $W\phi$
therefore belongs to $W_JC$. It has the same action as $C$ on $L$
and no $\zeta$-eigenvector on $L^\perp$, so $V$ is maximal.
Conversely, if \textup{(iii)} holds, then an additional eigenvector
in $L^\perp$ for any element of $W_JC$ would contradict maximality.
\end{proof}

For a non-extendable element write $V=\ker(w\phi-\zeta)$. The elements
of $W\phi$ acting by $\zeta$ on $V$ form precisely $W_Jw\phi$, and
all have $\zeta$-eigenspace $V$. Thus, as in
\cite[Lemma~8.7(i)]{ar11104863},
\[
 R=\Norm_W(V)/W_J=\Norm_W(W_Jw\phi)/W_J .
\]
As shown in the proof of~\eqref{bdm:regular-locus}, all maximal
$\zeta$-eigenspaces are conjugate under $W$ and have maximum
dimension. By Lehrer and Springer~\cite[Theorem~1.1]{LS99},
$R$ is a complex reflection group on $V$. Its reflecting hyperplanes
are the intersections with $V$ of those of $W$ not containing $V$.
Let $V^\circ$ denote their complement in $V$.

\begin{theorem}\label{bdm:parabolic}
Let $b\phi$ be a non-extendable $(d,2k)$-periodic element at $J$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every non-extendable $(d,2k)$-periodic element for $W\phi$
is cyclically conjugate to $b\phi$ in the ribbon category.
\item The subgroup of $B$ generated by the ribbons $u:J\to J$
satisfying $ub=b\phi(u)$ is isomorphic to $\pi_1(V^\circ/R)$
by an isomorphism commuting with the projections onto $R$.
\end{enumerate}
\end{theorem}

These are the assertions of Digne and Michel~\cite[Conjectures~8.9 and~9.1(i)]{ar11104863}. Let
 $\mathcal{J}$ consist of the subsets $I$ of $S$ for which $W_I$ is conjugate to $W_J$,
and let $Q$ be the stratum in $E/W$
of orbits with stabiliser conjugate to $W_J$. For $I\in\mathcal{J}$ let
$L_I=E^{W_I}$ and $L_I^\circ$ be the complement in $L_I$ of the reflecting hyperplanes
of $W$ not containing $L_I$. Then
\[
 Q=L_I^\circ/(\Norm_W(W_I)/W_I).
\]
Indeed the stabiliser of a point is generated by the reflections
whose hyperplanes contain that point. Hence every point of $L_I^\circ$
has stabiliser $W_I$ in $W$, and the point stabilisers in
$\Norm_W(W_I)/W_I$ are trivial. Since $b$ conjugates $J$ to $\phi J$
in the braid group, $\mathcal{J}$ is $\phi$-stable. Let $a_I$
be the point of the closed fundamental chamber whose scalar products
with the simple roots are $0$ on $I$ and $1$ off $I$, and let
$q_I=Wa_I$ in $Q$. Join points whose real parts lie in the
same open chamber of the restricted arrangement by paths with
real parts in this chamber.

\begin{lemma}\label{bdm:ribbon-paths}
Let $I\in\mathcal{J}$ and $x\in L_I^\circ$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The space $Q$ is aspherical. The groupoid of fractions of the
ribbon category on $\mathcal{J}$ is $\phi$-equivariantly isomorphic
to the fundamental groupoid of $Q$ on the points $q_I$.
For a ribbon from $I$ to $I'$ with image $z\in W$, the
corresponding path lifts from $a_I$ to $za_{I'}$ in $L_I^\circ$.
\item Suppose that the real part of a path crosses a single wall
transversely. Then the crossing is positive if the imaginary part
lies on the side from which the real part comes.
The path $W(e^{it}x)$ with $t$ increasing gives a ribbon if the
real parts at its ends lie off the walls, using paths to the base points as above.
\item A positive rotation through $2\pi$ at $q_I$ gives $\Pi_I$.
\end{enumerate}
\end{lemma}

\begin{proof}
The space $Q$ is aspherical by~\cite[Corollary~6.14]{GHLY}.
Use the reduced ribbon groupoid in~\cite[Definition~5.5]{GHLY}.
The generator at $I$ for $s\notin I$ is
$\underline{w}_I^{-1}\underline{w}_{I\cup\{s\}}$ by
\cite[(5.3)]{GHLY}. For a minimal gallery in the restricted
arrangement starting at the
face of type $I$, the product of these generators is the positive lift
of the corresponding $I$-reduced element of $W$. Each step crosses
precisely the reflecting hyperplanes of $W$ inducing that
wall on $L_I$. At the face of type $I$ of the fundamental chamber this follows by taking the
positive roots of $I\cup\{s\}$ outside the subsystem on $I$.
For each subsequent face apply an element of $W$. A minimal gallery
crosses each separating wall once, so the lengths add. Conversely, a
ribbon which is the positive lift of an element of $W$ gives such
a gallery by joining the two faces in $L_I$ by a generic segment.
The elements carrying the fundamental face of the final type to
the last chamber of this gallery differ on the left by $W_I$, and
only one is $I$-reduced. Thus the ribbons $\underline{w}_I^{-1}\underline{w}_{I\cup\{s\}}$ generate the ribbon category by~\cite[Lemma~5.3]{ar11104863}. By
\cite[Proposition~4.11 and the discussion before Lemma~5.3]{ar11104863}
the component of the Garside map at $I$ is
$\underline{w}_I^{-1}\underline{w}_0$ with target $I^*=w_0Iw_0$.
Since $\underline{w}_0\underline{w}_{I^*}=\underline{w}_I\underline{w}_0$,
the composite of two successive components is
\[
 (\underline{w}_I^{-1}\underline{w}_0)
 (\underline{w}_{I^*}^{-1}\underline{w}_0)=\Pi_I .
\]
Each generator at $I$ divides $\Pi_I$ on the left.
Every ribbon $u$ from $I$ to $I'$ satisfies
$\Pi_I u=u\Pi_{I'}$, since it conjugates $\underline{I}$ to
$\underline{I'}$. By induction on the number of generators, $u$
divides a power of $\Pi_I$ on the left. Thus it is possible to clear
denominators by powers of $\Pi_I$, and the groupoid of fractions
is the groupoid generated inside the braid group by the same
generators and their inverses.

By~\cite[Proposition~6.3 and Lemma~6.6]{GHLY} this gives the
fundamental groupoid in \textup{(i)}. For the chamber $gC_I$
of the restricted arrangement, where $C_I$ is the open face of
type $I$ in the fundamental chamber, take the point $ga_I$.
This is independent of the representative $g$ since the stabiliser
of the face fixes it pointwise. These choices commute with the
action of the normaliser and give exactly the base points $q_I$
in the quotient. A gallery for a ribbon from $I$ to $I'$ with
image $z$ ends at the chamber $zC_{I'}$. Thus the path starting at
$a_I$ ends at $za_{I'}$. In the construction of~\cite[Lemma~6.6]{GHLY},
for a step from $C$ to $C'$ one may take the intermediate point
in $C$ and choose a path crossing the wall once on the second
part, with imaginary part on the side of $C'$. Compose with
complex conjugation to obtain the convention used here. The points whose real parts lie in a given chamber form a convex set. Hence the paths to the base points are unique
up to homotopy.
The resulting isomorphism commutes with $\phi$, since $\phi$
preserves the base points as a set, the incidence of chambers
and walls, and the convention for crossing.
For the complexification $\alpha$ of a real form defining a
wall of the restricted arrangement, the derivative of
$\operatorname{Re}\alpha(e^{it}x)$ is $-\operatorname{Im}\alpha(e^{it}x)$,
which is nonzero at a crossing. If several walls are crossed at the same time, a small translation of the real part separates the crossings. Indeed, choose the translation vector so that the ratios of the displacements of the defining forms to their derivatives are distinct, avoiding finitely many proper hyperplanes. Multiply the translation vector by a continuous function equal to $1$ near the crossing and $0$ outside a small interval.
Each wall through the crossing is then crossed exactly once and
positively. A rotation through $\pi$ from $a_I$ crosses every wall
of the restricted arrangement
once. The gallery is minimal and gives $\underline{w}_I^{-1}\underline{w}_0$.
Two such rotations give $\Pi_I$.
\end{proof}

Let $h=\zeta^{-1}\phi$ act on $Q$. There is a homeomorphism
\begin{equation}\label{bdm:fixed-quotient}
 V^\circ/R \ \xrightarrow{\ \sim\ }\ Q^h,\qquad Rx\longmapsto Wx.
\end{equation}
Indeed $V^\circ=V\cap L_J^\circ$. A representative $y$ of a fixed
orbit lies in a $\zeta$-eigenspace for some element of $W\phi$, hence
in a maximal one $U$. As $\Cent_W(U)\subseteq W_y$ and both are conjugate
to $W_J$, they coincide. Every element of $W\phi$ acting by $\zeta$
on $y$ therefore acts by $\zeta$ on $U$. This proves uniqueness of
$U$, and conjugacy of the maximal eigenspaces now gives the bijection.
It is a homeomorphism since $V/R\to E/W$ is finite and the inverse
image of $Q$ is exactly $V^\circ/R$. In particular $Q^h$ is connected.

\begin{lemma}\label{bdm:fixed-stratum}
Let $T$ be a lift of $h$ to the universal cover $\widetilde{Q}$.
Suppose that $T$ has finite order. Then $\widetilde{Q}^T$ is
nonempty and contractible.
\end{lemma}

\begin{proof}
It suffices to consider irreducible $W$. Indeed $Q$ is a product over
the irreducible factors. On a cycle of $n$ factors permuted by $\phi$,
a $\zeta$-eigenvector for $w\phi$ is determined by its first component,
which is a $\zeta^n$-eigenvector for the restriction of $(w\phi)^n$
to that factor. Conversely each such first component extends uniquely.
As $w$ varies, the whole coset of $\phi^n$ occurs there, even if only
one factor of $w$ varies. Thus maximality holds on each cycle. On each factor the pointwise stabiliser of the projection of $V$ is the corresponding factor of $W_J$. By the argument for products at the end of the
proof of Lemma~\ref{bdm:fixed-lifts}, the fixed point set on the
cycle is homeomorphic to that of a lift of $\zeta^{-n}\phi^n$ of
finite order on the universal cover of the first factor.

If $J=S$, then the stratum is a point. If $J=\varnothing$, then
Lemma~\ref{bdm:fixed-lifts} applies. Assume $0<|J|<|S|$.

In type $\mathsf{A}_{N-1}$ write $\xi=\zeta$ in the split case and
$\xi=-\zeta$ for the twist $\phi=-w_0$. A maximal $\xi$-eigenspace
of a permutation for $e=\operatorname{ord}(\xi)>1$ is obtained from
$\lfloor N/e\rfloor$ cycles of length $e$ and $r=N\bmod e$ zero
coordinates. Indeed a cycle contributes one dimension precisely when
its length is divisible by $e$, and the sum of the coordinates on a
contributing cycle is $0$. For $\xi=1$ the entire representation
is a maximal eigenspace. In the case at hand $r\geq 2$, since the
nonzero coordinates on the cycles are distinct for a general point. A point of $Q$ consists of one point of multiplicity $r$ and $m=N-r$ other distinct points. Subtract the repeated point from the others to obtain a set of $m$ distinct points of $\mathbb{C}^\times$. The action of $h$ becomes multiplication by $\xi^{-1}$. If the differences are $z_1,\ldots,z_m$, the repeated point is $-\sum_i z_i/N$ by the condition on the sum.

In the untwisted types $\mathsf{B}_N$ and $\mathsf{D}_N$, and for
a diagram automorphism of order $2$ in type $\mathsf{D}_N$, take
signed permutations. In the twisted case in $\mathsf{D}_4$,
conjugation by a diagram automorphism makes it possible to take the
interchange of the two end vertices of the fork.
In the two cosets for $\mathsf{D}_N$ the number of sign changes
must be even and odd, respectively. Let $e=\operatorname{ord}(\zeta^2)$.
A cycle of length $l$ contributes a space of dimension $1$ precisely
when the product of its signs is $\zeta^l$, which requires $e\mid l$.
Take $\lfloor N/e\rfloor$ cycles of length $e$ and sign $\zeta^e$.
If there are coordinates left, one can choose a sign on one of them
to satisfy the condition on the number of sign changes.
If $e\mid N$ and $N/e$ such cycles violate this condition, then the
maximum dimension is $N/e-1$, attained by reversing the sign of
one cycle. Indeed equality with $N/e$ would require every cycle to
have length $e$ and sign $\zeta^e$. This constructs a maximal
eigenspace. Write $m$ for the number of coordinates on the cycles
of length $e$ with sign $\zeta^e$ in this construction. For a general point these
coordinates are nonzero and pairwise distinct up to sign. The pointwise stabiliser acts on the $r=N-m$ remaining
coordinates by $\mathsf{B}_r$ or $\mathsf{D}_r$, so $r\geq 1$ or $r\geq 2$, respectively.
The $m$ nonzero coordinates of a point representing an orbit in $Q$ are therefore
arbitrary and distinct up to sign. Since a sign can be changed on
a zero coordinate, their squares give an arbitrary set of $m$ distinct points of $\mathbb{C}^\times$, with $h$ acting by $\zeta^{-2}$.

Squaring the coordinates in type $\mathsf{B}_m$ gives this configuration
space as the quotient of the complement of the reflecting hyperplanes
by the reflection group. To multiply the configuration by a root
of unity $\lambda$ multiply all coordinates in the
representation by any square root of $\lambda$. Thus
Lemma~\ref{bdm:fixed-lifts} applies in both cases.

In the dihedral cases, including the twist of $\mathsf{B}_2$,
every eigenvalue that occurs is regular by
\cite[Section~10.2, p.~67, types $\mathsf{I}_2(n)$ and $\,{}^2\mathsf{I}_2(n)$]{ar11104863}.
For the remaining types use the tables of Digne and
Michel~\cite[Section~10.2, pp.~68--71]{ar11104863}. Although the tables use
$\exp(2\pi i/e)$ for eigenvalues of order $e$, the same dimensions
and types of pointwise stabilisers occur for all primitive roots of that order.
Indeed, to replace the eigenvalue by its $a$th power one may choose
$a$ prime to $e\operatorname{ord}(\phi)$ in the given class modulo $e$.
Taking $a$th powers preserves the corresponding eigenspaces and
induces a bijection from $W\phi$ to $W\phi^a$ if $a$ is also chosen
prime to $|W|$. Such a choice is possible by the Chinese remainder
theorem. If $\phi^a\ne\phi$, these automorphisms are conjugate by
a diagram automorphism in the triality case.

This gives the following cases with $\dim V>0$ and $\Cent_W(V)\ne1$.
In type $\mathsf{E}_6$ use $\xi=\zeta$ or $-\zeta$ as in type
$\mathsf{A}$, and elsewhere use $\xi=\zeta$.
\[
\begin{array}{c|c|c}
 W&\operatorname{ord}(\xi)&\dim V\\ \hline
 \mathsf{E}_6&5&1\\
 \mathsf{E}_7&5,10&1\\
 \mathsf{E}_7&4&2\\
 \mathsf{E}_7&8,12&1\\
 \mathsf{E}_8&7,9,14,18&1
\end{array}
\]
Except in type $\mathsf{E}_7$ for the orders $4,8,12$, the order
of $h$ on $Q$ divides a power of a prime $r$, since $-1\in W$
for $\mathsf{E}_7,\mathsf{E}_8$. The same holds for $T$.
Indeed, by Lemma~\ref{bdm:ribbon-paths}, $Q$ is a classifying space
of finite dimension. Its fundamental group has no torsion, so a
power of $T$ lifting the identity must be the identity. As in
Lemma~\ref{bdm:fixed-lifts}, use the restricted arrangement on
$L_J$ and the action of $\Norm_W(W_J)/W_J$ on its complement,
with $h$ induced by $\zeta^{-1}w\phi$ on $L_J$. Apply the argument
with cellular chains successively to the fixed point sets of an
increasing chain of subgroups of $\langle T\rangle$, starting with
the trivial subgroup and with each index equal to $r$. It follows
that $\widetilde{Q}^T$ is nonempty and acyclic over $\mathbb{F}_r$.
The fixed point sets are smooth manifolds, as one sees by averaging a metric. The restriction of the covering to $\widetilde{Q}^T$ is a covering of $Q^h$. Indeed any path in $Q^h$ lifts from a fixed point to a path of fixed points. Over a sufficiently small invariant ball about a fixed point, each sheet containing a fixed point maps its fixed set homeomorphically to that of the ball.
By \eqref{bdm:fixed-quotient} the base is $\mathbb{C}^\times$.
Its only connected covering acyclic over that field is the universal
cover.

For $\mathsf{E}_7$ and orders $4,8,12$ the stratum is the quotient of
the complement of the reflecting hyperplanes of $\mathsf{F}_4$ by $W(\mathsf{F}_4)$.
To see this, realise $\mathsf{E}_7$ by the $\mathsf{E}_8$ roots orthogonal
to $e_7+e_8$. The roots $e_1\pm e_2,e_7-e_8$ cut out the flat
$L=\langle e_3,e_4,e_5,e_6\rangle$. The nonzero projections of the
roots onto $L$ are the $\mathsf{F}_4$ roots
\[
 \pm e_i\pm e_j\quad(3\le i<j\le 6),\qquad
 \pm e_i\quad(3\le i\le 6),\qquad
 \tfrac12(\pm e_3\pm e_4\pm e_5\pm e_6).
\]
The normaliser of $L$ induces $W(\mathsf{F}_4)$ on $L$. It preserves
this root system and contains the reflections in the long roots.
No nonidentity symmetry of the diagram preserves the lengths of
the roots. For each short root $c$ there exists $a\perp L$ with
$\|a\|=1$ such that $c+a$ and $c-a$ are roots.
For $c=\pm e_i$ take $a=e_1$. If all four coordinates of $c$
are nonzero, take coordinates $\pm1/2$ for $a$ in positions
$1,2,7,8$, with the last two opposite and an even number of
minus signs in $c+a$. Reversing the four added signs preserves
this property. The product of the two commuting reflections then
induces the reflection in $c$. By
\cite[Section~10.2, table for $\mathsf{F}_4$, p.~69]{ar11104863}
the orders $4,8,12$ are regular in $\mathsf{F}_4$, with eigenspaces
of dimensions $2,1,1$, respectively.
Lifting the elements to the normaliser thus gives maximal
eigenspaces in $\mathsf{E}_7$ by the table above. Each contains a
point of $L$ outside every reflecting hyperplane of $\mathsf{F}_4$,
so its pointwise stabiliser in $\mathsf{E}_7$ is exactly the
pointwise stabiliser of $L$. This proves the description of $Q$,
with $h$ induced by the scalar $\zeta^{-1}$. Apply Lemma~\ref{bdm:fixed-lifts}
once more.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bdm:parabolic}]
Write $r_z(t)$ for the path of rotation from $z$ through $2\pi t$.
For a path $p_b$ representing $b:J\to\phi J$ in $Q$, let
$\gamma_b=p_b\,r_{\phi q_J}(-k/d)$, a path from $q_J$ to $h q_J$.
Choose a lift $\widetilde{q}_I$ of each $q_I$. Let $T_b$ be the lift of
$h$ taking $\widetilde{q}_J$ to the end of the lift of $\gamma_b$
starting there. Scalar multiplication gives a homotopy
\[
 \gamma_b\,h(\gamma_b)\cdots h^{d-1}(\gamma_b)
 \ \simeq\
 p_b\,\phi(p_b)\cdots\phi^{d-1}(p_b)
  \ \cdot\ r_{\phi^d q_J}(-k).
\]
Take homotopies relative to the ends of the paths. Since
$\phi^d q_J=q_J$, periodicity and Lemma~\ref{bdm:ribbon-paths}
imply that the path on the right is null-homotopic. Thus $T_b^d$
fixes $\widetilde{q}_J$. It lifts $\phi^d$, so a further power is a
covering transformation fixing a point and hence is the identity.

By Lemma~\ref{bdm:fixed-stratum} and \eqref{bdm:fixed-quotient},
$\widetilde{Q}^{T_b}\to Q^h$ is a universal covering.
Indeed the covering argument at the start of the proof of
Lemma~\ref{bdm:fixed-lifts} applies to the connected space $Q^h$.
As in the proof of Theorem~\ref{bdm:roots}, all the lifts $T_b$
are conjugate by covering transformations. Using a point of
$\widetilde{Q}^{T_b}$ for the change of base point, the inclusion
$Q^h\to Q$ induces an injection on fundamental groups with image
the centraliser of $T_b$ in the group of covering transformations.

For another such $b'$ at $J'$ and a path $a:q_J\to q_{J'}$, let $g$
be the covering transformation taking $\widetilde{q}_{J'}$ to the end
of the lift of $a$ from $\widetilde{q}_J$. Moving the last rotation
past $a$ and lifting the two paths gives
\[
 p_b\,\phi(a)\simeq a\,p_{b'}
 \quad\Longleftrightarrow\quad
 \gamma_b\,h(a)\simeq a\,\gamma_{b'}
 \quad\Longleftrightarrow\quad
 T_b g=gT_{b'} .
\]
The homotopy classes of the paths $a$ correspond bijectively to the
covering transformations $g$. This proves conjugacy in the groupoid
of fractions and describes the centraliser there.

To check the projections, take a path $a$ from $q_J$ to a point
$Wx$ of $Q^h$ lifting from $\widetilde{q}_J$ to a fixed point of
$T_b$. By uniqueness of lifting, $\gamma_b h(a)\simeq a$.
Equivalently $p_b\phi(a)$ is homotopic to $a$ followed by the
rotation through $2\pi k/d$ at $Wx$. Lift $a$ from $a_J$ to
$L_J^\circ$, and denote its end by $x$. By
Lemma~\ref{bdm:ribbon-paths}, $p_b$ lifts there from $a_J$
to $w\phi(a_J)$, so the two sides of the homotopy lift to
paths ending at $w\phi x$ and $\zeta x$, respectively.
Thus $w\phi x=\zeta x$ and $x\in V^\circ$. For $n\in \Norm_W(V)$ a
path in $V^\circ$ from $x$ to $nx$ gives, by change of base point
along $a$, an automorphism of $J$ in the groupoid of fractions.
Indeed the final part of its lift is obtained by applying $n$ to
the reverse of the lift of $a$, so it ends at $na_J$ and the
image in $\Norm_W(W_J)/W_J$ is $nW_J$. This proves the assertion
about the projections.

Finally, multiplying a fraction conjugating $b\phi$ to $b'\phi$
on the left by a sufficiently large power of $\Pi_J$ makes it
positive. Since $\Pi_J b=b\Pi_{\phi J}=b\phi(\Pi_J)$, the
resulting ribbon still conjugates $b\phi$ to $b'\phi$. In particular
the ribbons in the centraliser generate it. Every ribbon $u$
conjugating $b\phi$ to $b'\phi$ is a product of prefixes used for cyclic conjugations
by~\cite[Proposition~3.9 and Section~5]{ar11104863}, since
the $d$th power of $b\phi$ is left divisible by the component of the Garside map at $J$. The elements in this sequence satisfy the same conditions.
Taking $d$th powers gives
$\Pi_J^k\phi^d(u)=u\Pi_{J'}^k$, so $\phi^d(u)=u$ by naturality.
Likewise $\phi^d(b)=b$ by commuting $b\phi$ with its $d$th power.
Let $v$ be the greatest lower bound of $u$ and $b$ for left divisibility in the ribbon
category. In its semidirect product by $\langle\phi\rangle$
a left divisor of $u$ and $b\phi$ can be written $v'\phi^i$,
where $v'$ divides both $u$ and $b$ on the left.
Thus $v\ne1$ for $u\ne1$ by the proof of~\cite[Proposition~3.9]{ar11104863}.
By uniqueness in the ribbon category, $\phi^d(v)=v$. If
$b=vc$, then cyclic conjugation gives $c\phi(v)$ at the target of $v$,
with the same equation for its $d$th power by naturality. The image
of $v$ conjugates the corresponding eigenspaces and their pointwise
stabilisers. Thus by Lemma~\ref{bdm:nonextension} each element is
non-extendable. Iteration exhausts $u$.
\end{proof}

\begin{remark}\label{bdm:rotate-face}
One may start directly with a maximal $\zeta$-eigenspace $V$ and
$x\in V^\circ$ such that $\operatorname{Re}x$ lies on no reflecting
hyperplane of $W$ other than those containing $V$. Multiplying $x$
by a suitable scalar of modulus $1$ ensures this. Conjugate by $W$ so that
$\operatorname{Re}x$ lies in the face of type $J$ of the fundamental chamber, with
$W_J=W_{\operatorname{Re}x}=W_x=\Cent_W(V)$. Then $\phi^d x=x$.
Indeed $W\phi^d x=Wx$ and $\phi^d$ preserves the fundamental
chamber, so any element of $W$ carrying $x$ to $\phi^d x$ fixes
$\operatorname{Re}x$ and therefore fixes $x$. Let $a$ be the image
of the segment from $a_J$ to $x$. It is fixed by $\phi^d$. The
path $a$, followed by rotation through $2\pi k/d$ at $Wx$ and
then by the reverse of $\phi(a)$, gives a ribbon
$b$ by Lemma~\ref{bdm:ribbon-paths}. Concatenating its $d$ successive
translates gives the $k$th power of the full turn, by cancellation
and $\phi^d(a)=a$. Its image $w$ satisfies $w\phi x=\zeta x$.
Choose $g\in W\phi$ with $\zeta$-eigenspace $V$.
Then $g^{-1}w\phi$ fixes $x$ and hence fixes $V$ pointwise.
By maximality, $V$ is the $\zeta$-eigenspace of $w\phi$.
Thus the ribbon is non-extendable by
Lemma~\ref{bdm:nonextension}. In this description the isomorphism of
Theorem~\ref{bdm:parabolic} sends a loop of $V^\circ/R$ at $Rx$
to its image in $Q$ conjugated by $a$.
\end{remark}

\section{Cohomology and braid reflections}\label{bdm:cohom}
\subsection{Disjointness of the cohomology groups}\label{dis:sec}
Use the notation of Section~\ref{bdm:statement}. Let
$\mathbf{B}=\mathbf{T}\mathbf{U}$ be the chosen Borel subgroup and let
$K=\overline{\mathbb{Q}}_\ell$. Ignore Tate twists. Write
$\underline{w}$ for the braid given by a reduced expression for
$w\in W$, $w_I$ for the longest element of $W_I$ and $w_0=w_S$.
Write $\mathbf{P}_I$ for the standard parabolic subgroup of type $I$
and $\mathbf{L}_I$ for its Levi subgroup containing $\mathbf{T}$.
Take $I$ to be the type of the first flag. A ribbon
$\underline{c}\colon I\to\phi I$ in the Garside family of
\cite[Lemma~5.3]{ar11104863} satisfies $c(\phi I)=I$, and $c$
is reduced on the left for $W_I$ and on the right for $W_{\phi I}$.

\begin{proof}[Proof of disjointness in Theorem~\ref{bdm:main}\textup{(ii)}]
Let $\mathbf{b}\phi$ be a non-extendable $(d,2k)$-periodic
element at $I$. The aim is to prove that the $\Gamma$-modules
\[
            \mathrm{H}^j_c(X(I,\mathbf{b}\phi),K),\qquad j\in\mathbb{Z},
\]
are pairwise disjoint. By Theorem~\ref{bdm:parabolic}\textup{(i)} it suffices
to prove this for one such element for each $d,k$. Indeed cyclic
conjugation gives an equivalence of \'etale sites by
\cite[the remarks following Definition~7.21, p.~38]{ar11104863},
and the maps are finite as explained in Section~\ref{bdm:statement}.

\smallskip
\noindent\emph{Passage to complete flags.}
Write $\mathcal{B}=\mathbf{G}/\mathbf{B}$, $N=\dim\mathcal{B}$, $h=\ell(w_I)$.
Use the convolution $\odot$ of
\cite[Sections~1.1 and~1.2]{BDR20}, with shift $[-N]$. For the
inclusion $j_w$ of the orbit of relative position $w$ in
$\mathcal{B}^2$ write $\Delta_w=(j_w)_!K[N+\ell(w)]$ and
$\nabla_w=R(j_w)_*K[N+\ell(w)]$. Also write
$\Delta_{\mathbf{b}}$ for the object associated with a braid, with
$\Delta_{\underline s^{-1}}=\nabla_s$ for $s\in S$.
Let $E_I$ be the constant sheaf on
$\mathcal{B}\times_{\mathbf{G}/\mathbf{P}_I}\mathcal{B}$, extended by zero and
shifted by $[N+h]$. Define
\[
 \mathcal{T}_F(M)=R\Gamma(\mathcal{B},(\operatorname{id},F)^*M)[-N],
 \qquad C_I(\mathbf{b})=\mathcal{T}_F(E_I\odot\Delta_{\mathbf{b}}).
\]
Thus $\mathcal{T}_F$ is the induction functor of
\cite[Proposition~2.3]{BDR20} followed by the shift $[-N]$.
For a ribbon $\mathbf{b}$ from $I$ to $\phi I$,
\begin{equation}\label{dis:flag}
 C_I(\mathbf{b})\simeq R\Gamma_c(X(I,\mathbf{b}\phi),K)[\ell(\mathbf{b})]\otimes_K
                         \mathrm{H}^\bullet(\mathbf{P}_I/\mathbf{B},K)[h].
\end{equation}
In the second factor the differential is zero and $\Gamma$ acts
trivially. The variety is given by
\cite[Corollary~7.20]{ar11104863} with the closure of the cell for
$w_I$. The details below account for the shift and the action of
$\Gamma$. Factor $\mathbf{b}$ into ribbons in the Garside family.
Given two partial flags in the
corresponding relative position and a complete flag refining the
second, there is a unique complete flag refining the first for
which the relative position of the complete flags is the shortest
element of the double coset. Indeed, for the standard pair of
types $J,J'$ and relative position $u$, the stabiliser
$\mathbf{P}_J\cap{}^{\dot u}\mathbf{P}_{J'}$ contains the common
Levi subgroup $\mathbf{L}_J={}^{\dot u}\mathbf{L}_{J'}$. Both
projections onto it kill the intersection of the two unipotent
radicals. The stabiliser is the product of that intersection and
$\mathbf{L}_J$, as is seen from the root subgroups since $uJ'=J$.
The two projections therefore agree. The isomorphism between the
two varieties of complete flags determined by $u$ is equivariant
for the stabiliser and so varies algebraically over the orbit.
Starting with the last complete flag $F(\mathbf{B}_0)$ and proceeding
backwards, one need only choose $\mathbf{B}_0$ refining the first
partial flag, since $E_I$ allows any two refinements of that flag.
Consequently $C_I(\mathbf{b})$ is the cohomology with compact
support of the fibre product of $X(I,\mathbf{b}\phi)$ and
$\mathcal{B}$ over $\mathbf{G}/\mathbf{P}_I$, using the first
projection on $X(I,\mathbf{b}\phi)$, with shift $[h+\ell(\mathbf{b})]$.

A basis of $\mathrm{H}^\bullet(\mathbf{P}_I/\mathbf{B},K)$ is given by
restrictions of classes on $\mathcal{B}$. Indeed the $h$th
power of the first Chern class of an ample line bundle restricts
to a nonzero multiple of the class of a point. For $s\in I$ let
$p_s\colon\mathcal{B}\to\mathbf{G}/\mathbf{P}_{\{s\}}$ be the
projection and $p_{s,*}$ its Gysin map. The operation
$p_s^*p_{s,*}$ commutes with restriction
to the fibre over $\mathbf{P}_I$, by proper base change and the
trace for the projective line. On that fibre it takes the class
of the Schubert variety at $w\in W_I$ to that at $ws$ whenever
$\ell(ws)=\ell(w)+1$. Indeed the first variety maps birationally
onto its image and the inverse image is the second variety.
This gives the classes of all Schubert varieties, which form a basis by the cell
decomposition. The same classes restrict to a basis on every
fibre, since one may choose a $\mathbf{G}$-linearised ample line
bundle and the maps are equivariant. Pullback and cup product
with these classes give the isomorphism~\eqref{dis:flag} by
proper base change, $\Gamma$-equivariantly.

\smallskip
\noindent\emph{The case $0<2k\le d$.}
Let $\zeta=\exp(2\pi i k/d)$. If the maximal
$\zeta$-eigenspace is zero, then $I=S$ and the variety is a point.
Otherwise choose $c$ by the construction of
\cite[Theorem~8.1 and Corollary~8.8]{ar11104863} for a maximal
$\zeta$-eigenspace. Thus $\underline{c}\phi$ is non-extendable.
For $\sigma=c\phi$ there is a vector $v$ in the open face of
type $I$ of the fundamental
chamber satisfying
\[
                      (\sigma+\sigma^{-1})v=(\zeta+\zeta^{-1})v.
\]
Indeed, as in the proof of~\cite[Theorem~8.1]{ar11104863}, take
an eigenvector lying on no reflecting hyperplane other than those
containing its eigenspace. Multiply it by a scalar of absolute
value $1$ so that its real part $v$ has the same property, and
conjugate by $W$ to make $v$ dominant. Taking real parts
gives the equation. Use an inner product invariant under
$W\rtimes\langle\phi\rangle$ and unit vectors on the root lines,
also for the Suzuki and Ree groups.
Here $\sigma(I)=I$ and $\phi^d(I)=I$, although $\phi(I)$
need not equal $I$.

Apply Corollary~\ref{cor:mixmaximal} over $K$. The prime
denoted by $p$ in Section~\ref{sec:mixproof} is now $\ell$,
and the choice is $k=K$ in that section. Take $\mathbf{H}=\mathbf{G}$,
$\mathbf{M}=\mathbf{L}_I$ and $I_0=I$. The elements $v,\delta,c$
of that section are now $c,\phi,\sigma$, respectively.
The map sending each simple root of norm $1$ to the corresponding
coroot normalised to have norm $1$ is an isometry onto the span
of the coroots, since both Gram matrices are determined by the Coxeter matrix. It intertwines $\phi$ with $q^{-1}F$ and commutes with $W$. Take $\rho$ to be the image of $v$.
By Lemma~\ref{bdm:nonextension}, $V=\ker(\sigma-\zeta)$ is maximal and has pointwise stabiliser $W_I$. Hence it is
already contained in $E^{W_I}$.

Let $F_M=\operatorname{Int}(\dot c)F$ on $\mathbf{L}_I$,
$M=\mathbf{L}_I^{F_M}$ and $\mathbf{U}_M=\mathbf{U}\cap\mathbf{L}_I$.
Write $\mathcal{R}$ for the induction functor without shift
of Section~\ref{sec:mixproof}. Then
\[
      \mathcal{R} K\simeq R\Gamma_c(X(I,\underline{c}\phi),K).
\]
Indeed $Y(\dot c,\mathbf{P}_I)$ is an $M$-torsor over
$X(I,\underline c\phi)$. The associated sheaf for the trivial
$M$-module is constant. As in the proof of
Corollary~\ref{cor:mixmaximal}\textup{(iii)},
$V_1=K[M/\mathbf{U}_M^{F_M}]$ in degree $0$ and
$\mathcal{R} V_1$ is the complex of the full cover
$Y(\dot c,\mathbf{B})$.

The trivial $KM$-module is projective. By
Corollary~\ref{cor:mixmaximal}\textup{(ii)} with $X=K$ and $b=1$,
\[
          \operatorname{RHom}_\Gamma(\mathcal{R} K,\mathcal{R} V_1)
\]
has a filtration indexed by $C=\Norm_W(V)/W_I$, with each successive quotient
isomorphic to $\operatorname{RHom}_M(K,V_1)=K$ in degree $0$,
by transitivity of the action on the cosets.
The constant functions on the cosets form a direct summand
of $V_1$ by averaging over the cosets in characteristic $0$.
It follows that
$\operatorname{RHom}_\Gamma(\mathcal{R} K,\mathcal{R} K)$ also
has cohomology only in degree $0$. By semisimplicity the
cohomology groups of $\mathcal{R} K$ are pairwise disjoint.

\smallskip
\noindent\emph{Arbitrary $d,k$.}
The definition of $C_I(\mathbf{b})$ applies to any braid.
Let $\iota$ be the automorphism of the braid group sending each
simple generator to its inverse. The claim is that
\begin{align}
 C_I(\iota \mathbf{b})&\simeq C_I(\mathbf{b})^\vee,\label{dis:dual}\\
 C_I(\Pi_I \mathbf{b})_\rho&\simeq C_I(\mathbf{b})_\rho[2h-2a_{\Gamma_\rho}].
                                                   \label{dis:trans}
\end{align}
The subscript denotes the isotypic part for a unipotent character
$\rho$. All constituents are unipotent by \cite[Section~2.1]{BDR20},
since the complexes belong to the subcategory generated by the
image of induction. The two-sided cell $\Gamma_\rho$ is specified
below, with the order on cells as in \cite[Section~1.3]{BDR20}.

For~\eqref{dis:dual}, Verdier duality commutes with $\odot$. Locally over the second flag in $\mathcal{B}^3$ both families are products by the diagonal action of $\mathbf{G}$. Therefore in dualising the tensor product of the two pullbacks count the shift $[2N]$ for the dualising complex on this common base only once. The shift $[-N]$ in the convolution compensates for this, and
the projection from $\mathcal{B}^3$ is proper. Duality fixes $E_I$
and interchanges $\Delta_s,\nabla_s$. It commutes with
$\mathcal{T}_F$ in the sense of~\eqref{dis:dual}.
For the shifts use induction in the form
$p_!f^*$ on $\mathcal{B}\times\mathbf{G} F$ in~\cite[Section~2.1]{BDR20},
where $p$ is projection to the coset $\mathbf{G} F$
and $f(\mathbf{B}',gF)=(\mathbf{B}',{}^g F(\mathbf{B}'))$. The map $f$ is smooth of
relative dimension $\dim \mathbf{G}-N$, since the orbit map onto $\mathcal{B}$ is smooth.
Under Verdier duality smooth pullback by $f$ contributes $[2(\dim\mathbf{G}-N)]$, and $p$ is proper. On the homogeneous space $\mathbf{G} F$ the cohomology sheaves of an equivariant complex are locally constant. Passing to the fibre at $F$ thus contributes $[-2\dim\mathbf{G}]$ when comparing the dual on the fibre with the fibre of the dual. The shift $[-N]$ in $\mathcal{T}_F$ cancels the remaining difference.

For \eqref{dis:trans} adapt the proof of
\cite[Theorem~4.2]{BDR20}, giving a direct proof of the assertion
about two-sided cells for the isogenies considered here.
Write $\Ind_F=p_!f^*$ and $\Res_F=f_*p^!$.
In $\mathcal{D}=D^{\mathrm{b}}_{\mathbf{G}}(\mathcal{B}^2)$ let
$L(w)$ be the simple perverse sheaf whose support is the closure
of the orbit of relative position $w$. These are all the simple
perverse sheaves, since the stabilisers are connected. For a
two-sided cell $\mathfrak{c}$ write $\mathcal{D}_{\preccurlyeq\mathfrak{c}}$
for the thick subcategory generated by the $L(w)$ with
$w\preccurlyeq\mathfrak{c}$. Define $\mathcal{D}_{\prec\mathfrak{c}}$
similarly. Both are stable under convolution on either side
by any object of $\mathcal{D}$ by \cite[Section~1.4]{BDR20}.
They are also stable under Verdier duality.

The first step is to show that $\Res_F\Ind_F$ preserves
$\mathcal{D}_{\preccurlyeq\mathfrak{c}}$. By duality and the
smoothness of $f$ it suffices to prove this for
$f_!p^*\Ind_F$. Indeed Verdier duality interchanges
$\Res_F$ with $f_!p^*$ and preserves $\Ind_F$ up to shift. For
$M\in\mathcal{D}_{\preccurlyeq\mathfrak{c}}$ the functor $f_!p^*\Ind_F$
takes $M$ to the direct image with compact support from the triples
$(A,B,gF)\in\mathcal{B}^2\times\mathbf{G}F$ to $(A,A')$, with
coefficient $M$ pulled back from $(B,B')$, where
\[
                 A'={}^g F(A),\qquad B'={}^g F(B).
\]
This follows by proper base change for $p$. Stratify by the
relative position $y$ of $A,B$. Then $A',B'$ have relative
position $\phi(y)$. Over two such pairs the choices of $g$
form a coset of the stabiliser of $(F(A),F(B))$. This stabiliser
is an intersection of two Borel subgroups and is connected.
The projection to the two pairs is locally trivial in the
\'etale topology. Indeed choose locally elements taking a fixed
pair to $(F(A),F(B))$ and to $(A',B')$, using smoothness of
the orbit maps. Changes of these choices act by left and right
translations on the stabiliser, hence trivially on its cohomology
with compact support. Thus the cohomology sheaves of the direct
image with compact support of the constant sheaf are constant,
also equivariantly since $\mathbf{G}$ is connected. By truncation
and the projection formula the contribution of this stratum
belongs to the thick subcategory generated by
\[
              \Delta_y\odot M\odot\Delta_{\phi(y)^{-1}} .
\]
Here the order of the four flags is $A,B,B',A'$. Localisation
now proves the assertion.

Let $F_\rho$ correspond to $\rho$ under the equivalence in
\cite[Section~2.1]{BDR20}. Choose a minimal cell $\Gamma_\rho$
for which some shift of $F_\rho$ is a summand of $\Ind_F L(w)$
with $w\in\Gamma_\rho$. Such a cell exists by semisimplicity, since the
$L(w)$ generate $\mathcal{D}$ and $F_\rho$ belongs to the
thick subcategory generated by the image of $\Ind_F$. It follows that $\Res_F(F_\rho)$ belongs to
$\mathcal{D}_{\preccurlyeq\Gamma_\rho}$. By minimality and adjunction
it is right orthogonal to $\mathcal{D}_{\prec\Gamma_\rho}$.
Applying convolution with $\Delta_{\pi^{-1}}$ to the isomorphism
in \cite[Corollary~1.3]{BDR20} gives
\[
 \Delta_{\pi^{-1}}\odot\operatorname{Res}_F(F_\rho)
       \simeq\operatorname{Res}_F(F_\rho)[2a_{\Gamma_\rho}].
\]
For every $M\in\mathcal{D}$, moving $\Delta_\pi$ to the other argument in the adjunction
and using semisimplicity gives
$\mathcal{T}_F(\Delta_\pi\odot M)_\rho
 \simeq\mathcal{T}_F(M)_\rho[-2a_{\Gamma_\rho}]$.
For $s\in I$, $\Delta_s\odot E_I\simeq E_I[-1]$
since the fibre is an affine line, so
$\Delta_{\pi_I^{-1}}\odot E_I\simeq E_I[2h]$.
For a ribbon $\underline u\colon J\to J'$ in the Garside
family, the unique choice of a complete flag used in
\eqref{dis:flag} gives
\[
 E_J\odot\Delta_{\underline u}
       \simeq\Delta_{\underline u}\odot E_{J'} .
\]
Both sides are the constant sheaf extended by zero from the locus where the two partial flags are in position $u$, with the same shift
since $\ell(w_J)=\ell(w_{J'})$. Applying this to the two
factors of $\Pi_I=\underline{w_Iw_0}\,\underline{w_0w_I}$ gives
\[
 E_I\odot\Delta_{\Pi_I}
 \simeq\Delta_{\Pi_I}\odot E_I
 \simeq\Delta_\pi\odot E_I[2h].
\]
This proves \eqref{dis:trans}. For a positive ribbon, multiplication
by $\Pi_I$ increases the length by $2(N-h)$. Thus by \eqref{dis:flag}
the increase in cohomological degree is
$2(N-h)+2a_{\Gamma_\rho}-2h$.

Choose integers $m,r$ with $k=md+r$, $-d/2<r\le d/2$.
For $r=0$ take $I=\varnothing$ and $\mathbf{b}=\pi^m$.
Then $(\mathbf{b}\phi)^d=\pi^k\phi^d$ and non-extendability
is automatic. By Lemma~\ref{bdm:nonextension} the $1$-eigenspace of
$\phi$ is maximal and its pointwise stabiliser is trivial.
The variety $X(1\phi)$ is finite.
For $r\ne0$ choose $c$ by
\cite[Theorem~8.1 and Corollary~8.8]{ar11104863} for
$(d,2|r|)$ and take
\[
 \mathbf{b}=\Pi_I^m\underline{c}\quad(r>0),\qquad
 \mathbf{b}=\Pi_I^m\iota(\underline{c})\quad(r<0).
\]
For $r<0$, $m\ge1$ and $\mathbf{b}$ is positive.
Indeed $\iota(\underline{c})=\underline{c^{-1}}^{-1}$,
and the last factor in
\[
 \Pi_I=\underline{w_Iw_0}\,\underline{w_0w_I}
\]
is right divisible by $\underline{c^{-1}}$ since
$\ell(w_0w_Ic)=N-h-\ell(c)$. Here
$(\mathbf{b}\phi)^d=\Pi_I^k\phi^d$ because
$\underline{c}\phi$ commutes with $\Pi_I$, the involution
$\iota$ commutes with $\phi$ and $\iota(\Pi_I)=\Pi_I^{-1}$.
For $r\ne0$ the braid $\mathbf{b}$ is a ribbon by~\cite[Theorem~8.3(i)]{ar11104863}. Its image after multiplication by $\phi$ is $c\phi$. The eigenvalue $\exp(2\pi i k/d)$ agrees with $\exp(2\pi i|r|/d)$ for $r>0$ and is its complex conjugate for $r<0$. Thus Lemma~\ref{bdm:nonextension}\textup{(ii)} gives non-extendability in both cases, since the actions on the root spaces are real. By~\eqref{dis:dual} and
\eqref{dis:trans}, using $\rho^\vee$ in place of $\rho$ under
duality, each isotypic part of $C_I(\mathbf{b})$ is either zero
or has smallest and largest degrees differing by $2h$.
By \eqref{dis:flag} a nonzero isotypic part of
$R\Gamma_c(X(I,\mathbf{b}\phi),K)$ therefore has just one degree.
This proves disjointness.
\end{proof}

\subsection{Lusztig induction and the action of rotations on cohomology}
\label{bdm:levi}

In this subsection denote the coefficient field
$\overline{\mathbb{Q}}_\ell$ by $A$. Write
$\mathrm{H}(X)=\bigoplus_i \mathrm{H}_c^i(X,A)$, graded by $i$, and
$\operatorname{str}(T)=\sum_i(-1)^i\operatorname{Tr}(T\mid \mathrm{H}_c^i(X,A))$
for the alternating trace of an operator $T$ preserving degrees.
Use pullback by the morphism $D_{\mathbf{x}}$
of Digne and Michel~\cite[Definition~7.21]{ar11104863}. In particular, moving
the flags through one period applies $F$ to each flag.
The operator is the pullback itself, without a shift or Tate twist.
Multiply paths in the order in which they are traversed, so
pullback gives a left action.

Let $J\subseteq I\subseteq S$ and let $\mathbf{w}\colon I\to\phi I$
be a ribbon. Write $\psi$ for the permutation of the simple
generators of $W_I$ induced by conjugation by $\mathbf{w}\phi$.
Let $\mathbf{v}\colon J\to\psi J$ be a ribbon in the braid monoid of
$W_I$ and let $t$ be an $F$-equivariant Tits homomorphism as in
\cite[Proposition~7.14]{ar11104863}. Set
\[
\begin{gathered}
 \mathbf{b}=\mathbf{v}\mathbf{w},\qquad
 F_I=\operatorname{Ad}(t(\mathbf{w}))F|_{\mathbf{L}_I},\qquad
 M=\mathbf{L}_I^{F_I},\\
 Y_0=\widetilde X_{\mathbf{G}}(I,\mathbf{w}\phi),\qquad
 X_1=X_{\mathbf{L}_I}(J,\mathbf{v}\psi).
\end{gathered}
\]
A power of $F_I$ is a split Frobenius endomorphism. Indeed,
$F_I^\delta=\operatorname{Ad}(z)F^\delta|_{\mathbf{L}_I}$, where
\[
 z=\prod_{i=0}^{\delta-1}F^i(t(\mathbf{w})).
\]
Since $\phi^\delta=1$, equivariance of $t$ gives $F^\delta(z)=z$.
Thus $z$ has finite order, say $c$, and
$F_I^{c\delta}=F^{c\delta}|_{\mathbf{L}_I}$.
The restriction of $t$ to the braid group of $W_I$ is
$F_I$-equivariant for the action of $\psi$. Indeed, for
$s\in I$ the ribbon relation
$\mathbf{w}\,\underline{\phi(s)}=\underline{\psi(s)}\,\mathbf{w}$
gives $F_I(t(\underline{s}))=t(\underline{\psi(s)})$.
For $W_I$ with automorphism $\psi$, let $\mathcal{D}$ be the
cyclic conjugacy category in~\cite[Proposition~3.7, pp.~10--11 and~23,
Definition~7.21 and the remarks following Lemma~7.22]{ar11104863}.
Consider loops at $(J,\mathbf{v}\psi)$ in the groupoid of
fractions of $\mathcal{D}$.
Write $T$ for the operator of such a loop on $\mathrm{H}(X_1)$. A group acting on a variety
on the left or right acts on its cohomology on the same side by
pullback under the inverse. Thus the right action $R_m$ of
$m\in M$ on $\mathrm{H}(Y_0)$ is pullback by $y\mapsto ym^{-1}$.
For each simple $AM$-module $U$ let $B_U=\mathrm{H}(Y_0)\otimes_{AM}U$.

\begin{proposition}\label{bdm:localinduction}
Let $T$ be the operator of such a loop. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is an isomorphism
\begin{equation}\label{bdm:outertensor}
 \mathrm{H}(X_{\mathbf{G}}(J,\mathbf{b}\phi))
              \simeq \mathrm{H}(Y_0)\otimes_{AM}\mathrm{H}(X_1)
\end{equation}
under which the loop acts by $1\otimes T$.
The actions of these loops on $\mathrm{H}(X_1)$ and on
$\mathrm{H}(X_{\mathbf{G}}(J,\mathbf{b}\phi))$ have the same annihilator
in the group algebra of the automorphism group of
$(J,\mathbf{v}\psi)$ in the groupoid of fractions.
In particular the operators for each loop have the
same minimal polynomial.
\item For every $g\in\mathbf{G}^F$,
\begin{equation}\label{bdm:outertrace}
 \operatorname{str}(g(1\otimes T))=
 \frac1{|M|}\sum_{m\in M}
 \operatorname{str}\bigl(gR_{m^{-1}}\mid \mathrm{H}(Y_0)\bigr)
 \operatorname{str}\bigl(mT\mid \mathrm{H}(X_1)\bigr),
\end{equation}
where $R_m$ acts on $\mathrm{H}(Y_0)$. Moreover, for $g=1$ the right hand
side is $c_0\operatorname{str}(T\mid \mathrm{H}(X_1))$ for a nonzero constant
$c_0$ independent of $T$.
\item For each $U$,
$\sum_i(-1)^i\dim B_U^i=c_0\dim U$.
\item If the cohomology groups of $X_{\mathbf{G}}(J,\mathbf{b}\phi)$
are pairwise disjoint as $\Gamma$-modules, then those of $X_1$
are pairwise disjoint as $M$-modules.
\end{enumerate}
\end{proposition}

\begin{proof}
By Digne and Michel~\cite[Proposition~7.19(ii) and Corollary~7.25]{ar11104863}
the variety is $Y_0\times_M X_1$, and cyclic conjugation by a
left divisor of $\mathbf{v}$ in the ribbon category acts as the identity
on $Y_0$ and as the corresponding cyclic conjugation on $X_1$.
Indeed, for $\mathbf{v}=\mathbf{x}\mathbf{y}$ in this category,
\[
 \mathbf{y}\mathbf{w}\phi(\mathbf{x})=\mathbf{y}\psi(\mathbf{x})\mathbf{w}.
\]
Thus the same prefix $\mathbf{x}$ gives the cyclic conjugation on $X_{\mathbf{G}}(J,\mathbf{b}\phi)$, leaving $\mathbf{w}$ unchanged.
These maps extend to composites and to
inverses on cohomology by~\cite[Definition~7.21 and the remarks after
Lemma~7.22]{ar11104863}. The quotient by
$\mathbf{L}_J^{\operatorname{Ad}(t(\mathbf{b}))F}$ in the second
factor commutes with these maps by
\cite[Lemmas~7.18 and~7.22]{ar11104863}.
The K\"unneth isomorphism and averaging over $M$ give
\eqref{bdm:outertensor}. The projector on the tensor product over
$A$ is $|M|^{-1}\sum_{m\in M}R_{m^{-1}}\otimes m$.
Taking the alternating trace gives~\eqref{bdm:outertrace}.

For each simple $AM$-module $U$,
\[
 \sum_i(-1)^i\dim B_U^i
   = c_0\dim U,\qquad
 c_0=\varepsilon_{\mathbf{G}'}\varepsilon_{\mathbf{M}'}
         |\mathbf{G}^F|_{p'}/|M|_{p'}\ne0.
\]
Indeed, write $\mathbf{w}=\mathbf{w}_1\cdots\mathbf{w}_r$,
where $r\ge1$ and each factor belongs to the Garside family
or is the identity. Write $\mathbf{L}'$ and $\mathbf{U}'$ for
the products of the standard Levi subgroups and unipotent
radicals at the sources of $\mathbf{w}_1,\ldots,\mathbf{w}_r$. For $\mathbf{G}'=\mathbf{G}^r$
let $F'(g_1,\ldots,g_r)=(g_2,\ldots,g_r,Fg_1)$ and
$\dot a=(t(\mathbf{w}_1),\ldots,t(\mathbf{w}_r))$.
By~\cite[Propositions~7.14 and~7.17]{ar11104863},
\[
 Y_0\simeq\{g\mathbf{U}'\in\mathbf{G}'/\mathbf{U}'\mid
          g^{-1}F'(g)\in\mathbf{U}'\dot a F'(\mathbf{U}')\}.
\]
By the Lang--Steinberg theorem~\cite[Theorem~4.2.9]{DM20}
there exists $z\in\mathbf{G}'$ such that $z^{-1}F'(z)=\dot a$.
Then $\mathbf{M}'=z\mathbf{L}'z^{-1}$ is $F'$-stable. For
$\mathbf{V}'=z\mathbf{U}'z^{-1}$ the map
$g\mathbf{U}'\mapsto gz^{-1}\mathbf{V}'$ gives an isomorphism
onto the variety for Lusztig induction from $\mathbf{M}'$
in~\cite[Definitions~9.1.1 and~9.1.3]{DM20}. The first projection gives
$(\mathbf{G}')^{F'}\simeq\mathbf{G}^F$ and, after conjugation
by $z^{-1}$, $(\mathbf{M}')^{F'}\simeq M$. Indeed, for
$(l_i)\in\mathbf{L}'$ fixed by $\operatorname{Ad}(\dot a)F'$,
$l_i=t(\mathbf{w}_i)l_{i+1}t(\mathbf{w}_i)^{-1}$ with
$l_{r+1}=F(l_1)$. Thus $F_I(l_1)=l_1$, and conversely $l_1\in M$
determines the other $l_i$ uniquely by these equations. Under these
isomorphisms the left and right actions on the variety for Lusztig
induction are those on $Y_0$.
Since $(F')^{r\delta}$ is a Frobenius endomorphism, the equality follows
from the degree formula for Lusztig induction in
\cite[Proposition~10.2.9]{DM20}. By
\cite[Definition~7.1.5]{DM20} the sign $\varepsilon_{\mathbf{H}}$
is $(-1)^{r_{\mathbf{H}}}$, where $r_{\mathbf{H}}$ is the
$F'$-rank of $\mathbf{H}$ for $\mathbf{H}=\mathbf{G}'$ or $\mathbf{M}'$.
In particular $B_U\ne0$ for every $U$.
The decomposition $\mathrm{H}(X_1)=\bigoplus_U U\otimes V_U$ gives
$\bigoplus_U B_U\otimes V_U$ in~\eqref{bdm:outertensor}, with unchanged action on $V_U$. Since each $B_U$ is nonzero, an element of the group algebra of the loops annihilates this sum exactly when it annihilates every $V_U$. Taking alternating traces and using $\sum_i(-1)^i\dim B_U^i=c_0\dim U$ gives the assertion for $g=1$.
If $U$ occurred in two degrees, then any simple constituent of
$B_U^i$ for a fixed $i$ with $B_U^i\ne0$ would occur in two
degrees in $\mathrm{H}(X_{\mathbf{G}}(J,\mathbf{b}\phi))$.
This proves~\textup{(iv)}.
\end{proof}

Let $E$ be the complexification of the reflection representation,
with a $W\rtimes\langle\phi\rangle$-invariant Hermitian form. Let $\zeta=\exp(2\pi i k/d)$
with $k,d>0$. For a maximal $\zeta$-eigenspace $V$ of $W\phi$
use the representative given by rotation through $2\pi k/d$ in
Remark~\ref{bdm:rotate-face}. Reducing the fraction $k/d$ does
not change the path.
Choose $g\in W\phi$ acting as $\zeta$ on $V$ and
preserving the positive system of the pointwise stabiliser $\Cent_W(V)$.
This choice is unique for that positive system, since any two choices
differ by an element of $\Cent_W(V)$. Write
$W(V)=\Norm_W(V)/\Cent_W(V)$.

Let $K$ be the intersection with $V$ of some reflecting
hyperplanes of $W$. Choose the representative in
Remark~\ref{bdm:rotate-face} separately for each $K$, taking the
base point near a point of $K$ whose real part lies on no
reflecting hyperplane other than those containing $K$. After conjugation by $W$,
$\Cent_W(V)=W_J$ and $\Cent_W(K)=W_I$ with $J\subseteq I$.
Let $\Phi_I$ and $\Phi_J$ be the root systems of $W_I$ and $W_J$
with roots of norm $1$, and let $E_I$ be the span of $\Phi_I$.
Write $U=V\cap E_I$ and $U^\circ$ for the complement in $U$ of
the reflecting hyperplanes of $W_I$ which do not contain $U$.

\begin{lemma}\label{bdm:flatrotation}
Let $\mathbf{b}\phi$ correspond to rotation through $2\pi k/d$
on $V$ with this choice of base point. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The decomposition and centraliser are given by
\[
 V=K\oplus U,\qquad
 \Cent_{W(V)}(K)=\Norm_{W_I}(U)/W_J.
\]
\item There is a factorisation $\mathbf{b}=\mathbf{v}\mathbf{w}$
as in Proposition~\ref{bdm:localinduction}. The element
$\mathbf{v}\psi$ corresponds to rotation on $U$, which is a maximal
$\zeta$-eigenspace for $W_I\psi$.
\item If multiplication by $\exp(2\pi i/e)$ on $U$ has order
$e\ge2$ and belongs to $\Norm_{W_I}(U)/W_J$, then the image of the
rotation through $2\pi/e$ under the map
\[
 \pi_1\bigl(U^\circ/(\Norm_{W_I}(U)/W_J)\bigr)
             \longrightarrow \pi_1\bigl(V^\circ/W(V)\bigr)
\]
induced by inclusion near $K$ acts by~\eqref{bdm:outertensor}
with $T$ given by this rotation in $U$. In particular, if $K$ is
a reflecting hyperplane of $W(V)$ and $e=|\Cent_{W(V)}(K)|$, then
the image is a braid reflection.
\end{enumerate}
\end{lemma}

\begin{proof}
The element $g$ preserves $E_I$ and its orthogonal complement,
since it preserves $K$. Its $\zeta$-eigenspace splits accordingly.
The intersection of the reflecting hyperplanes of $W$ containing
$K$ is $E_I^\perp$. Thus $V\cap E_I^\perp=K$. Since $W_I$
fixes $K$ pointwise and preserves $E_I$, its elements preserving
$V$ are precisely those preserving $U$. The kernel on $U$ is
$W_J$. This proves \textup{(i)}.
Every reflecting hyperplane of $W(V)$ is such an intersection
by Lehrer and Springer~\cite[Theorem~1.1]{LS99}, also given in~\cite[Theorem~5.6(5)]{BrRef10}.

Choose $x_0\in K$ and $y\in U$ so that their real parts lie
on no reflecting hyperplanes of $W$ except those containing $K$
and $U$, respectively. For $K=0$ take $x_0=0$. For sufficiently
small $\varepsilon>0$ the signs at $\operatorname{Re}x$, where
$x=x_0+\varepsilon y$, are those at $\operatorname{Re}x_0$
outside the subsystem for $\Cent_W(K)$ and those at
$\operatorname{Re}y$ within it. Complete these signs by the chosen
positive roots of $\Cent_W(V)$. Conjugate by $W$ to make the resulting
chamber fundamental, conjugating $V,K$ and $g$ at the same time.
The two faces give $I$ and $J$. Write $g=vw\phi$ with $v\in W_I$
and $w$ of least length in $W_I w$. Since $g$ normalises $W_I$, $w\phi$
preserves $I$.  Its restriction $\psi$ to $E_I$ preserves the
fundamental chamber there, and $v\psi$ acts on $U$ as $\zeta$.
A $\zeta$-eigenspace in $E_I$ of larger dimension for any
$v'\psi$, $v'\in W_I$, would together with $K$ give one of
larger dimension for $v'w\phi$. Moreover $\Cent_{W_I}(U)=W_J$.
Thus the rotation on $U$ gives a non-extendable element by
Remark~\ref{bdm:rotate-face} applied to $W_I\psi$.

Subdivide the rotation of $x$ into arcs of angle at most $\pi$.
At each subdivision point require that the real parts of the
rotated vectors $x_0$ and $y$ lie on no additional reflecting
hyperplanes. Only finitely many angles modulo $2\pi$ are excluded.
For sufficiently small $\varepsilon$ the signs at every such
point are given by the preceding rule, always keeping the same
positive roots of $W_J$. Let $d_i$ take the fundamental chamber
to the chamber at the $i$th point, starting with $d_0=1$.
Write $I_i$ for the type of the face for the rotated $x_0$ in
that chamber. Thus $d_i W_{I_i}d_i^{-1}=W_I$.
At the last point, indexed by $l$, $d_l=vw$ since $g$ acts on $V$ by $\zeta$
and preserves the positive roots of $W_J$.

A root outside $\Phi_J$ changes sign at most once on any one arc.
By Lemma~\ref{bdm:ribbon-paths} the braid of this arc is
$\underline{d_i^{-1}d_{i+1}}$ in the coordinates of the initial
chamber of the arc. Write $d_i^{-1}d_{i+1}=v_i r_i$ with
$v_i\in W_{I_i}$ and $r_i$ reduced on the left for $W_{I_i}$.
Lengths add, and $r_i$ takes $I_{i+1}$ to $I_i$ since it
conjugates the two parabolic subgroups and preserves positivity
in this direction. Hence $\underline{r_i}$ is a ribbon. Let
$p_0=1$ and $p_{i+1}=p_i r_i$. Then $p_i$ takes $I_i$ to $I$.
Moving each $\underline{v_i}$ to the left past the preceding
ribbons gives $\underline{p_i v_i p_i^{-1}}$. Indeed conjugation
by their product intertwines the corresponding simple generators.
Now $d_i p_i^{-1}\in W_I$ takes the fundamental chamber of $W_I$
to that given by the signs of the rotated $y$ at the $i$th point,
completed by the positive roots of $W_J$. Its successive changes
are $p_i v_i p_i^{-1}$. Their lifts therefore give precisely the
ribbon $\mathbf{v}$ of the rotation of $y$ through $2\pi k/d$.
The product $\mathbf{w}$ of the remaining ribbons has image $p_l=w$
by uniqueness of the representative reduced on the left for $W_I$.
The last face has type $\phi I$, as $w\phi$ preserves $I$.

For a small open ball $B$ about zero in $U$, the inclusion
$B\cap U^\circ\to U^\circ$ is a homotopy equivalence, also on
the quotients, by shrinking each ray towards the origin.
Translation by $x_0$ sends $B\cap U^\circ$ into $V^\circ$, since the hyperplanes not
containing $K$ miss a sufficiently small ball about $x_0$.
By \textup{(i)} translation descends to the quotients.
On the path
\[
 x_0+\varepsilon\exp(2\pi i s/e)y,\qquad 0\le s\le1,
\]
each root outside $\Phi_I$ has constant sign on the real
part of the path. The last point is the translate of $x$ by
a representative in $W_I$ of the scalar on $U$.
Thus under the isomorphism of Remark~\ref{bdm:rotate-face} this
loop in the quotient gives the ribbon for rotation in $U$. It acts by
\eqref{bdm:outertensor}. Indeed, subdivide the rotations on $U$
into arcs of angle $2\pi/\operatorname{lcm}(d,e)$, taking $y$
so that the real parts at these points lie on no additional walls.
Choose the representative of the scalar in $W_I$ preserving the positive roots of $W_J$. It carries each chamber to the chamber obtained by rotating $y$ through a further $2\pi/e$, with the same convention on the walls of $W_J$. Thus the types and relative positions repeat. Moving one position at a time gives a loop of cyclic conjugations in the ribbon category for $W_I$, to which Proposition~\ref{bdm:localinduction} applies. For a reflecting
hyperplane the chosen scalar acts on the line $U$ by
$z\mapsto\exp(2\pi i/e)z$. Hence $z\mapsto z^e$ in the quotient
gives a braid reflection as in~\cite[Definition~4.13]{BrRef10}.
Changing the path to the base
point conjugates the operator.
\end{proof}

\begin{lemma}\label{bdm:shifttrace}
Let $a,s$ be positive integers, let $m\in M$ and let $Z$ be the
variety of sequences of parabolic subgroups $P_0,\ldots,P_{a-1}$
of $\mathbf{L}_I$ with given types and relative positions of successive
terms, including the position of $P_{a-1}$ and $F_I P_0$.
Let $P_{i+a}=F_I P_i$ for $i\ge0$. Suppose that the
types and relative positions in this sequence are unchanged on
replacing $i$ by $i+s$.
Let $f\colon(P_i)\mapsto(m^{-1}P_{i+s}m)$ on $Z$ and let
$Z^f$ be the set of its fixed points over $\overline{\mathbb{F}}_p$. Then
\[
 \operatorname{str}(f^*\mid \mathrm{H}(Z))=|Z^f|.
\]
\end{lemma}

\begin{proof}
The proof adapts the compactification of Digne, Michel and Rouquier~\cite[Proposition~5.2.2(i)]{DMR07}. The map $f$ is finite and
bijective on geometric points since $f^a$ applies
$\operatorname{Ad}(m^{-a})F_I^s$ to each coordinate and a further
power is a Frobenius endomorphism. Indeed $f$ is proper since
such a power is proper and $Z$ is separated. Its fibres are
finite, so $f$ is finite.

Set $n=s/\gcd(a,s)$. Each cycle of addition by $s$ modulo $a$
has length $a/\gcd(a,s)$, so the indices increase by $an$
in one cycle. First take complete flags and write $z_i\in W_I$
for the relative position of the flags with indices $i$ and $i+1$. Argue by induction on
$\sum_{0\le i<a}\ell(z_i)$, allowing any number of flags.
In each cycle a representative $z_i$ is fixed by the diagram
automorphism of $F_I^n$. It has a
factorisation in longest elements of parabolic subgroups on orbits
of this automorphism in which the lengths add. Indeed, if
$z_i\ne1$, then the set of simple reflections $t$ with
$\ell(tz_i)<\ell(z_i)$ contains a whole orbit. The longest
element on that orbit is a left divisor and removing it leaves
an element of smaller length still fixed by $F_I^n$. For $z_i=1$ use the single factor
$w_\varnothing=1$.
Use these factorisations throughout each cycle by translation
and the diagram automorphism. If $r_i$ is the number of factors,
then $r_{i+s}=r_i$. Hence $\sum_{j=0}^{s-1}r_{i+j}$ is independent
of $i$ and gives the shift on the longer sequence.
By \cite[Lemma~7.3]{ar11104863}, inserting the intermediate
flags gives an isomorphism from $Z$ to the variety for the
longer sequence, since lengths add.
The additional flags are uniquely determined, so the isomorphism
commutes with $f$ and the corresponding shift followed by conjugation
by $m^{-1}$.

At each step with relative position $w_D$, the longest element
of $W_D$, allow all relative positions in $W_D$. The resulting
variety is smooth and projective. Indeed the condition on two
flags is equality of their projections to the partial flag variety
of type $D$.  On the product of the groups, the inverse image under
projection to complete flags is the inverse image of a product of
parabolic subgroups under the Lang map for the isogeny permuting
the factors with last entry $F_I$. Write $\sigma$ for this
isogeny. The Lang map is \'etale. Indeed, in tangent spaces
translated to the identity by left multiplication, its differential
at $x$ is
\[
 d\sigma-\operatorname{Ad}\bigl(\sigma(x)^{-1}x\bigr).
\]
For every $g$ the map $\operatorname{Ad}(g)d\sigma$ is nilpotent,
since $d\sigma$ is nilpotent and
$d\sigma\operatorname{Ad}(g)=\operatorname{Ad}(\sigma(g))d\sigma$.
Thus the differential is invertible everywhere. Projection to
flags is smooth and surjective. The map $f$ extends to this variety and a power of the extension
is again a Frobenius endomorphism. At every fixed point the
differential is therefore nilpotent, so the graph
is transverse to the diagonal. The formula follows on the
smooth projective variety by \cite[Theorem~2.2.6]{DMR07}.

The strata in the boundary correspond to choices of positions
in $W_D$ at the successive steps with at least one strict decrease
in length. The unions of strata of total length at most a given
integer are closed by the Bruhat order and stable under $f$.
In each successive difference the strata are open and closed.
For an orbit of more than one stratum there are no fixed points,
and the trace is zero since the summands of cohomology are
permuted without a fixed summand. For a stratum stable under $f$ the formula
holds by induction on total length,
allowing the longer list of flags. Subtraction gives the formula
on the open stratum. If all lengths are zero, then the boundary is
empty.

For sequences of parabolic subgroups, choose a Borel
subgroup $B_i\subseteq P_i$ at every vertex, with $B_{i+a}=F_I B_i$.
Denote the resulting space
by $\widehat Z$ and the corresponding map on the flags by $\widehat f$.
The possible relative positions of $B_i,B_{i+1}$ are the elements
of the given double coset. Stratifying by these positions and
filtering by total length as before proves the formula for $\widehat Z$.

The proper map $\widehat Z\to Z$ is the pullback of a product of
projections from complete to partial flags. Its higher direct
images are constant, with fibre the cohomology of the product of
the flag varieties of the parabolic subgroups. Indeed, choices
of conjugation to a standard parabolic subgroup differ by an
element of that subgroup. It is connected, so each of its
elements acts trivially on this cohomology. After conjugation to
standard parabolic subgroups
the action on the cohomology of the fibre permutes the factors
and applies $F_I$ whenever the index increases by a period.
The conjugations have no effect by connectedness.
Thus the Leray spectral sequence gives
\[
 \operatorname{str}(\widehat f^*\mid \mathrm{H}(\widehat Z))
   =c\,\operatorname{str}(f^*\mid \mathrm{H}(Z)),
\]
where $c$ is the product over the cycles of the traces of
$(F_I^n)^*$ on the cohomology of the varieties of Borel
subgroups in the standard parabolic subgroups at representatives
of the cycles. This follows by taking the trace of the permutation
of the tensor factors with the indicated maps around each cycle.
The cohomology is even by the decomposition into Bruhat cells.
A power of $F_I^n$ is a Frobenius endomorphism, so the graph
of $F_I^n$ is transverse to the diagonal at the fixed points as above.
Each trace therefore counts the Borel subgroups fixed by $F_I^n$ by
\cite[Theorem~2.2.6]{DMR07}. The standard Borel subgroup is fixed,
so $c$ is a positive integer.
Over a fixed point of $f$, the number of choices of the $B_i$
fixed by $\widehat f$ is also $c$. Indeed on a cycle of length
$u$ one chooses in the given parabolic subgroup a Borel subgroup
fixed by $\operatorname{Ad}(m^{-u})F_I^n$. By the Lang--Steinberg
theorem \cite[Theorem~4.2.9]{DM20} in $\mathbf{L}_I$, this
endomorphism is conjugate to $F_I^n$. The type is stable under
$F_I^n$. By \cite[Lemma~4.2.13(i)]{DM20} applied to the
standard parabolic subgroup, which is connected, an element fixed by $F_I^n$ conjugates
the parabolic subgroup obtained in this way to the standard one.
Dividing both sides by
$c$ proves the assertion.
\end{proof}

Suppose that the scalar $\exp(2\pi i/e)$ on $U$ satisfies the
hypotheses of Lemma~\ref{bdm:flatrotation}\textup{(iii)}. Set
\[
 h=\operatorname{lcm}(d,e),\qquad a=kh/d,\qquad b=h/e.
\]

\begin{proposition}\label{bdm:scalartrace}
Let $T$ act on $\mathrm{H}(X_1)$ by rotation through $2\pi/e$ on $U$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The supertrace satisfies
\begin{equation}\label{bdm:scalarvanishing}
 \operatorname{str}(T^j\mid \mathrm{H}(X_1))=0\qquad(0<j<e).
\end{equation}
The same vanishing holds on $\mathrm{H}(X_{\mathbf{G}}(J,\mathbf{b}\phi))$
for the corresponding operator.
\item $T^a=(F_I^b)^*$ on $\mathrm{H}(X_1)$.
\item For $m\in M$ and every positive integer $j$ the alternating
trace of $mT^j$ on $\mathrm{H}(X_1)$ equals the number of fixed points of
$(P_i)\mapsto(m^{-1}P_{i+bj}m)$ on $X_1$ for the subdivision
into $a$ equal arcs.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $t_0\in \Norm_{W_I}(U)$ represent the scalar, chosen to preserve
the positive roots of $W_J$.  Let $g_1=v\psi$.
Let $y_i=\xi^i y$ with $\xi=\exp(2\pi\sqrt{-1}/h)$.
One may multiply $y$ by a scalar of absolute value $1$ sufficiently
close to $1$ that the initial chamber is unchanged and the real
parts of the $y_i$ lie on no additional walls.
Write $c_i\mathcal{C}$ for the corresponding chambers of $W_I$, where $\mathcal{C}$
is the initial chamber. Use the chosen positive roots of
$W_J$ on the walls. The types and successive
positions are
\[
 J_i=c_i^{-1}Jc_i,\qquad z_i=c_i^{-1}c_{i+1}.
\]
Each $\underline{z_i}$ is a ribbon in the Garside family since
the positive roots on $J$ are unchanged and no wall outside
$\Phi_J$ is crossed twice on one arc. In the extended Weyl group,
\[
 c_{i+a}=g_1 c_i\psi^{-1},\qquad c_{i+b}=t_0 c_i.
\]
Consequently $(J_{i+a},z_{i+a})=\psi(J_i,z_i)$ and
$(J_{i+b},z_{i+b})=(J_i,z_i)$. The first $a$ positions give
$\mathbf{v}$. The product of the first $b$ lifts is
$\underline{t_0}$ since $2\pi/e\le\pi$. Shifting one position
at a time through $b$ positions therefore gives a loop at
$(J,\mathbf{v}\psi)$ even if $b>a$. By
\cite[Definition~7.21]{ar11104863} the operator is pullback by
this shift with $P_{i+a}=F_I P_i$. Shifting $a$ times through
$b$ positions applies $F_I^b$ to each flag. This proves \textup{(ii)}
and gives the fixed point formula by Lemma~\ref{bdm:shifttrace}.

Suppose that a shift through $bj$ positions fixes a point for
$0<j<e$. The sequence of parabolic subgroups for the arc of
angle $2\pi j/e$ starts and ends at $P_0$. Since its angle is
less than $2\pi$, one can divide it into two arcs of angle at most
$\pi$, choosing the intermediate point so that its real part
lies on no additional walls. If necessary, insert the corresponding
flag by \cite[Lemma~7.3]{ar11104863}. This is possible since
the subdivision of one step gives a factorisation in which the
lengths add. On each of the two arcs the lengths of the factors in the product
of the relative positions add, since a root changes sign at most once. The
product takes the simple roots of the last type to those of the
first and is the shortest element of its double coset. Hence by
\cite[Lemma~7.3]{ar11104863} the products $z,z'$ for the two arcs
give the relative positions of their ends. Since the whole
sequence starts and ends at the same flag, $z'=z^{-1}$. But
$zz'=t_0^j$ acts nontrivially on $U$.
Thus there are no fixed points.  Apply Lemma~\ref{bdm:shifttrace}
and then Proposition~\ref{bdm:localinduction}.
\end{proof}

For the rotation on $V$ write
\[
 R=\sum_i(-1)^i[\mathrm{H}_c^i(X_{\mathbf{G}}(J,\mathbf{b}\phi),A)].
\]

\begin{lemma}\label{bdm:localnorm}
Let $R$ be the alternating sum of the characters of the cohomology
groups for the rotation on $V$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The character satisfies
\[
 R(1)\ne0,\qquad \langle R,R\rangle=|W(V)|.
\]
These equalities also hold for the corresponding character of $M$
on replacing $W(V)$ by $\Norm_{W_I}(U)/W_J$.
\item If $K$ is a reflecting hyperplane of $W(V)$ and
$e=|\Cent_{W(V)}(K)|$, then the minimal polynomial of the corresponding
braid reflection has degree at least $e$. If, in addition, the
cohomology groups of $X_1$ are pairwise disjoint as $M$-modules,
then the polynomial has degree $e$ and no repeated roots, and
the eigenspaces on $\mathrm{H}(X_1)$ are pairwise nonisomorphic simple
$AM$-modules.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply Proposition~\ref{bdm:localinduction}\textup{(iii)} with
$I=J$, $\mathbf{w}=\mathbf{b}$ and $\mathbf{v}=1$. Here $X_1$ is a point. For the trivial $AM$-module $A$,
the alternating sum of the dimensions of $B_A$ is nonzero and is
equal to $R(1)$ by the torsor in
\cite[Lemma~7.18]{ar11104863}.
Let $g=\bar b\phi$ be the image of $\mathbf{b}\phi$ in $W\phi$.
For a torus $\mathbf{T}_{a\bar b}$ of type $a\bar b$,
\[
 R=\frac1{|W_J|}\sum_{a\in W_J}R_{\mathbf{T}_{a\bar b}}^{\mathbf{G}}(1).
\]
By \cite[Proposition~7.17]{ar11104863} it suffices to work in the product
of copies of $\mathbf{G}$. Apply \cite[Proposition~10.2.5(i)]{DM20}
to the trivial character of the group of fixed points of the Levi
subgroup. By \cite[Proposition~9.1.8]{DM20} induction is
transitive, so this gives the average over the tori as in
\cite[proof of Proposition~9.4, p.~59]{ar11104863}.
Given the relative positions $u_i$ and the types $J_i$, the types
of the tori in this product are represented by tuples $(a_i u_i)_i$,
$a_i\in W_{J_i}$.  In the products taken in order, each element of $W_J\bar b$ occurs
$|W_J|^{r-1}$ times for $r$ factors, since $u_i W_{J_{i+1}}u_i^{-1}=W_{J_i}$.
For $r$ factors write $t_i=a_i u_i$ and
$\phi'(x_1,\ldots,x_r)=(x_2,\ldots,x_r,\phi(x_1))$.
For $x=(x_1,\ldots,x_r)$ with $x_1=1$ and $x_{i+1}=x_i t_i$
for $i<r$,
\[
 x(t_1,\ldots,t_r)\phi'(x)^{-1}=(1,\ldots,1,t_1\cdots t_r).
\]
These two tuples give the same virtual character. Indeed the
norm of the difference is zero by \cite[Corollary~9.3.2]{DM20}
applied in the product group. For the tuple on the right the
first $r-1$ positions are $1$, so all the Borel subgroups in a
sequence are equal. The last position is therefore that of the
first Borel subgroup and its image under $F$, giving the stated
formula for $R$.

By the orthogonality relations in \cite[Corollary~9.3.2]{DM20},
$|W_J|^2\langle R,R\rangle$ counts the triples
\[
 (a,a',x)\in W_J\times W_J\times W,\qquad
 xagx^{-1}=a'g.
\]
Every $ag$ has $\zeta$-eigenspace exactly $V$, by maximality.
Thus $x$ normalises $V$.  Conversely for every $x\in \Norm_W(V)$
and $a\in W_J$, the element $xagx^{-1}g^{-1}$ fixes $V$
pointwise, giving a unique $a'$. This proves the formula for
$\langle R,R\rangle$. By Lemma~\ref{bdm:flatrotation} the same
argument applies to $\mathbf{L}_I$.

For a reflecting hyperplane, $\Norm_{W_I}(U)/W_J$ has order $e$.
Let $T$ act by rotation through $2\pi/e$ on $\mathrm{H}(X_1)$.
If its minimal polynomial had degree less than $e$, then its
constant term would be nonzero by invertibility. Taking the
alternating trace after evaluating the polynomial at $T$ would
contradict~\eqref{bdm:scalarvanishing}, since the alternating
sum of the dimensions is nonzero. If the cohomology groups of
$X_1$ are pairwise disjoint, then $\dim\operatorname{End}_{AM}\mathrm{H}(X_1)=e$
by the formula for $\langle R,R\rangle$ in $\mathbf{L}_I$.
Thus $A[T]$ is equal to $\operatorname{End}_{AM}\mathrm{H}(X_1)$. By semisimplicity
of $AM$ this algebra is a product of matrix algebras over $A$,
one for each isomorphism class of simple summands. Since it is
commutative of dimension $e$, there are $e$ such summands, each
with multiplicity $1$. The scalars of $T$ on them are distinct
since $T$ generates the algebra.
By Proposition~\ref{bdm:localinduction}\textup{(i)} the corresponding
operator on $\mathrm{H}(X_{\mathbf{G}}(J,\mathbf{b}\phi))$ has the same
minimal polynomial.
\end{proof}

\section{Traces on the cohomology of Deligne--Lusztig varieties}\label{bdm:cover}

Use the notation of Section~\ref{bdm:statement}. Throughout this
section $p$ is the defining characteristic and $\ell$ is a prime
different from $p$. Let $\mathbf{b}\phi$ be a non-extendable
$(d,2k)$-periodic element at $I$. Choose an $F$-equivariant Tits
homomorphism $t$ as in~\cite[Proposition~7.14]{ar11104863}. Write
\[
 \Gamma=\mathbf{G}^F,\qquad F_I=\operatorname{Ad}(t(\mathbf{b}))F|_{\mathbf{L}_I},
 \qquad L=\mathbf{L}_I^{F_I},\qquad
 X=X(I,\mathbf{b}\phi),\qquad Y=\widetilde X(I,\mathbf{b}\phi).
\]
Write $\mathrm{H}_c^*(X)=\bigoplus_i \mathrm{H}_c^i(X,\overline{\mathbb{Q}}_\ell)$.
For $u\in B(C)$ let $D_u^*$ be the automorphism of $\mathrm{H}_c^*(X)$
induced by cyclic conjugations and their inverses. Write
$D_u$ for the corresponding map on geometric points. Let $P(q)$
be the Euler characteristic of $X$. Let $t_q(u)$ be the alternating
trace of $D_u^*$ divided by $P(q)$, so
\[
 P(q)=\sum_i(-1)^i\dim \mathrm{H}_c^i(X),\qquad
 t_q(u)=P(q)^{-1}\sum_i(-1)^i
      \operatorname{Tr}(D_u^*\mid \mathrm{H}_c^i(X)).
\]
In fact $P(q)=\varepsilon|\Gamma|_{p'}/|L|_{p'}\ne0$ for some
$\varepsilon\in\{1,-1\}$ by Lemma~\ref{bdm:localnorm} and the
degree formula in the proof of Proposition~\ref{bdm:localinduction}.

\begin{lemma}\label{bdm:powersums}
Let $b\geq0$ be an integer and let $c_i,\alpha_i$ for $1\le i\le b$
be nonzero elements of a field
of characteristic $0$, with the $\alpha_i$ distinct. For $n\geq0$
let $s_n=\sum_{i=1}^b c_i\alpha_i^n$. Suppose that
$s_n\in\mathbb{Z}$ for all sufficiently large $n$. Then
\[
                 \prod_{i=1}^b(Z-\alpha_i)\in\mathbb{Z}[Z].
\]
\end{lemma}

\begin{proof}
If $b=0$ the product is $1$. Suppose that $b>0$ and let $A$ act
on the columns
$(1,\alpha_i,\ldots,\alpha_i^{b-1})^{\mathrm{t}}$ by the respective
scalars $\alpha_i$. It takes
$v_n=(s_n,\ldots,s_{n+b-1})^{\mathrm{t}}$ to $v_{n+1}$.
Any $b$ consecutive $v_n$ form a basis by the Vandermonde
determinant. Hence for $N$ sufficiently large the vectors
$v_n$, $n\geq N$, generate a subgroup of $\mathbb{Z}^b$ of rank
$b$ stable under $A$. In a basis of this subgroup $A$
has integer entries. Its characteristic polynomial is therefore
in $\mathbb{Z}[Z]$.
\end{proof}

\begin{lemma}\label{bdm:rational}
Let $g\in\Gamma$, $u\in B(C)$ and $\Phi=F^a$, where $a$ is a
positive multiple of $\delta$ such that $\Phi$ is a split
Frobenius endomorphism over whose field the varieties and the
maps for the cyclic conjugations in an expression for $u$ are defined.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The alternating trace of $gD_u^*$ on $\mathrm{H}_c^*(X)$ belongs
to $\mathbb{Z}[1/p]$ and is independent of $\ell$.
\item For all sufficiently large $n$,
\[
 \operatorname{str}\bigl(gD_u^*(\Phi^*)^n\bigr)
       =|\operatorname{Fix}(\Phi^n D_u g^{-1})|.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For each cyclic conjugation, moving the
remaining flags in turn gives $F$ on every flag. Repetition
gives $\Phi$, and the same argument applies from the other
variety. The maps are therefore bijective on geometric points.
They are proper since $\Phi$ is proper and the subsequent maps
are separated, as in the proof of \cite[Proposition~8.1.2]{DM20}.
Thus each inverse on geometric points can be expressed by a
composite of cyclic conjugations followed by $\Phi^{-1}$.
As all these maps commute with $\Phi$, for some $h\geq0$ the
map $f=\Phi^h D_u g^{-1}$ is induced by a proper morphism over
the same field. Its pullback is $gD_u^*(\Phi^*)^h$, since $g$
acts on cohomology by pullback along $g^{-1}$.

For the correspondence $(f,\mathrm{id})$ the first projection is
proper and the second is the identity. By the trace formula of
Varshavsky~\cite[Theorem~2.3.2(a),(b)]{Var07}, applied to
the constant sheaf $\mathbb{Q}_\ell$ with $U=X$ and the identity
on the stalks, and then by extension of scalars to
$\overline{\mathbb{Q}}_\ell$,
for all sufficiently large $m$,
\[
 \operatorname{str}(gD_u^*(\Phi^*)^{h+m})
      =|\operatorname{Fix}(f\Phi^m)|.
\]
Each local term is $1$. For $n\geq0$ let $s_n$ denote the
alternating trace of $gD_u^*(\Phi^*)^n$. The operators $gD_u^*$
and $\Phi^*$ commute. As in the proof of
\cite[Corollary~8.1.5]{DM20}, in each degree take a basis in
which both matrices are triangular.
Since $\Phi^*$ is invertible,
$s_n=\sum_i c_i\alpha_i^n$ with distinct nonzero $\alpha_i$,
omitting terms with coefficient $0$. The fixed point formula gives
$s_n\in\mathbb{Z}$ for all sufficiently large $n$.
By Lemma~\ref{bdm:powersums} the polynomial
$\prod_i(Z-\alpha_i)$ has integer coefficients. The sequence satisfies the recurrence defined by this polynomial,
whose constant term is nonzero. Solving backwards
from the integer values gives $s_n\in\mathbb{Q}$ for every $n\geq0$.
For any two choices of $\ell$, the corresponding sequences agree
for all sufficiently large $n$. The product of the two polynomials
has nonzero constant term and gives a recurrence for the difference
of the sequences, so they agree for every $n$. When all terms vanish
the polynomial is $1$.

The morphisms induced by cyclic
conjugations give equivalences of \'etale sites
by~\cite[Definition~7.21 and the remarks following it, p.~38]{ar11104863}.
Hence the operators and their inverses preserve cohomology with
coefficients in $\mathbb{Z}_\ell$ modulo torsion. Thus $s_0$ is
$\ell$-integral for every $\ell\ne p$.
\end{proof}

The group $C$ acts on $\Zent^\circ(\mathbf{L}_I)$ through
representatives in $\Norm_W(V)$, since these normalise $W_I$ and
$W_I$ fixes this torus pointwise. Each such representative
commutes with $\bar b\phi$ modulo $W_I$, where $\bar b$ is the
image of $\mathbf{b}$ in $W$, since $\bar b\phi$ acts on $V$ by
a scalar. Hence the action commutes with $F_I$ on the torus.

\begin{proposition}\label{bdm:integral}
Let $Z=(\Zent^\circ(\mathbf{L}_I))^{F_I}$ and let $v\in C$ be the image
of $u\in B(C)$. Then
\[
                   t_q(u)\in |(1-v)Z|\,\mathbb{Z}[1/p].
\]
\end{proposition}

\begin{proof}
Consider $\mathcal{C}=R\Gamma_c(Y,\mathbb{Z}_\ell)$. The claim is that
$\mathcal{C}$ is perfect over $\mathbb{Z}_\ell\Gamma$.
By projection to the first coset in $\mathbf{G}/\mathbf{U}_I$,
the stabiliser $H$ in $\Gamma$ of a point of $Y$ lies in a conjugate
of the unipotent radical $\mathbf{U}_I$ of $\mathbf{P}_I$.
Thus $H$ is a $p$-group and $\mathbb{Z}_\ell[\Gamma/H]$ is
projective over $\mathbb{Z}_\ell\Gamma$, since $|H|$ is a unit
in $\mathbb{Z}_\ell$. The variety $Y$ is quasi-projective by
\cite[Proposition~7.17]{ar11104863}. In the proof of
\cite[Theorem~3.5]{Rick94} one may take the permutation module
to be the sum of $\mathbb{Z}_\ell[\Gamma/H]$ over representatives
of the conjugacy classes of point stabilisers. Indeed their
reductions give all the stalks used in the proof of
\cite[Theorem~3.2]{Rick94}. Rickard's construction therefore
gives a bounded complex of summands of finite sums of these
projective modules representing $\mathcal{C}$.

For an endomorphism $f$ of $\mathcal{C}$ in the derived category
of $\mathbb{Z}_\ell\Gamma$-modules let
\[
                  T(f)=|\Gamma|^{-1}\operatorname{str}(f).
\]
Take the trace after extending scalars to
$\overline{\mathbb{Q}}_\ell$. Then $T(f)\in\mathbb{Z}_\ell$.
Indeed, represent $f$ by a chain map on a bounded complex of
finitely generated projective modules. Its alternating trace on
the terms equals that on cohomology. In each degree add a complement
and extend the map
by zero. On a free module the trace over $\mathbb{Z}_\ell$ is
$|\Gamma|$ times the sum of the coefficients of the identity
in the diagonal entries of the matrix over the group algebra.

By \cite[Lemmas~7.18 and~7.22]{ar11104863}, $Y\to X$ is an
$L$-torsor and the cyclic conjugations lift to $\Gamma$-equivariant
maps on the covers. These maps also induce equivalences of
\'etale sites by~\cite[remarks after Definition~7.21, p.~38]{ar11104863}.
For a chosen expression for $u$ their pullbacks and inverses
give an automorphism $U$ of $\mathcal{C}$ in the derived category
of $\mathbb{Z}_\ell\Gamma$-modules. Write $S_l$ for pullback along
$y\mapsto yl$ for $l\in L$, so that $S_l S_{l'}=S_{ll'}$.
By \cite[Lemma~7.22]{ar11104863} for a cyclic conjugation by $\mathbf{t}$
with lift $D$,
$D(yz)=D(y)t(\mathbf{t})^{-1}zt(\mathbf{t})$ for $z$ in the group
acting on the right on the source. The same rule with the
inverse conjugation holds for the inverse map on geometric points.
Let $x\in W$ be the image of the product of the ribbons and
their inverses representing $u$. By
Theorem~\ref{bdm:parabolic}\textup{(ii)} the image of $x$ in $C$
is $v$. The composite on points acts on the centre by $x^{-1}$,
so for $z\in Z$,
$S_z U=U S_{v^{-1}(z)}$, or equivalently
$U S_z U^{-1}=S_{v(z)}$. Thus
\[
 S_z S_l U S_z^{-1}=S_{l z v(z)^{-1}} U .
\]
Consequently $T(S_lU)$ is constant on each coset of
$(1-v)Z=\{zv(z)^{-1}\mid z\in Z\}$.
Taking $L$-invariants in characteristic $0$ gives
\[
 \sum_{l\in L}T(S_lU)
 =\frac{|L|}{|\Gamma|}\operatorname{str}(D_u^*\mid \mathrm{H}_c^*(X))
 =\varepsilon\frac{|L|_p}{|\Gamma|_p}t_q(u).
\]
The sum belongs to $|(1-v)Z|\mathbb{Z}_\ell$, and the coefficient
of $t_q(u)$ is a unit in $\mathbb{Z}_\ell$. The result follows by
Lemma~\ref{bdm:rational} as $\ell$ varies.
\end{proof}

\subsection{Extension of the field of definition}

Denote by $w$ the image of $\mathbf{b}$ in $W$. For a prime
$r\equiv1\pmod{\operatorname{lcm}(d,\delta,|w\phi|)}$, where
$|w\phi|$ is the order of $w\phi$ on the reflection representation, let
\[
 \mathbf{b}_r=\mathbf{b}\,\phi(\mathbf{b})\cdots\phi^{r-1}(\mathbf{b}),
 \qquad X_r=X_{\mathbf{G}}(I,\mathbf{b}_r\phi^r).
\]
The endomorphism defining $X_r$ is $F^r$. To apply $F^{-1}$ to the
flags use the \emph{perfection} of a variety, as
in~\cite[Section~10.1.1, p.~335]{ar250407482}. Take
the inverse limit under a split Frobenius endomorphism.
The projection to the variety is a bijection on geometric points.

\begin{lemma}\label{bdm:extension}
Let $r$ be a prime such that $r\equiv1\pmod{\operatorname{lcm}(d,\delta,|w\phi|)}$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The centralisers of $\mathbf{b}\phi$ and $(\mathbf{b}\phi)^r$
in the automorphism group of $I$ in the groupoid of fractions
of the ribbon category coincide. The two isomorphisms
from $B(C)$ to this centraliser agree for the same choice of
base point and path.
\item A cyclic group of order $r$ acts on the perfection of $X_r$.
The subscheme of fixed points is isomorphic to the perfection of $X$.
The action commutes with $\Gamma$, with $F^{r\delta}$ and with
the right action of $B(C)$. On the fixed points these actions correspond
to the actions on the perfection of $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $(\mathbf{b}\phi)^d=\Pi_I^k\phi^d$ and $\phi^d I=I$,
$(\mathbf{b}\phi)^{d\delta}=\Pi_I^{k\delta}\phi^{d\delta}$.
This element commutes with every ribbon from $I$ to $I$.
Indeed, even in the groupoid of fractions, an automorphism of $I$
permutes by conjugation the simple generators of the braid group
of $W_I$ and hence centralises $\pi_I$. Since $\gcd(r,d\delta)=1$,
$\mathbf{b}\phi$ is a product of integer powers of
$(\mathbf{b}\phi)^r$ and $(\mathbf{b}\phi)^{d\delta}$. In particular
the centralisers in the monoid of positive ribbons coincide.

Moreover $\mathbf{b}_r\phi^r$ has period $(d,2kr)$ relative to
$\phi^r$. On the reflection representation,
$(w\phi)^r=w\phi$, $\phi^r=\phi$ and $\zeta^r=\zeta$.
Thus $\mathbf{b}_r\phi^r$ is non-extendable
by Lemma~\ref{bdm:nonextension}, since
$W_I(w\phi)^r=W_I w\phi$ and $\zeta^r=\zeta$.
For the representative constructed by rotation in
Remark~\ref{bdm:rotate-face}, both isomorphisms are induced
by inclusion of $V^\circ/C$ in the quotient of the complement
of the restricted arrangement. Use the same base point and
the same path to it. Concatenating the $r$ successive translates
of the rotation gives rotation through $2\pi rk/d$. For any
other representative one may conjugate by the same ribbon
$\mathbf{t}$, since
$(\mathbf{t}^{-1}\mathbf{b}\phi\mathbf{t})^r=
 \mathbf{t}^{-1}(\mathbf{b}\phi)^r\mathbf{t}$.

Choose a factorisation of $\mathbf{b}$ into ribbons which are
positive lifts of elements of $W$. For $\mathbf{b}=1$ take one
factor equal to $1$.
Write a point of $X_r$ as a chain of flags formed by joining the
chains $x_i$ for the successive translates $\phi^i(\mathbf{b})$,
$0\leq i<r$. The last flag of each $x_i$ is the first of
$x_{i+1}$, where $x_{i+r}=F^r x_i$. On the perfection of $X_r$
the formula
\[
                       (\sigma x)_i=F^{-1}x_{i+1}
\]
defines an automorphism with $\sigma^r=1$. The equations for
the fixed points are $x_i=F^i x_0$, with the last flag of $x_0$
equal to the image under $F$ of its first flag. These equations
hold on points with values in any perfect scheme. The equaliser
is itself perfect, since Frobenius on the diagram defining it
is an isomorphism. Thus projection onto $x_0$ gives the required
isomorphism, compatible with $\Gamma$ and $F^{r\delta}$.
This description does not depend on the factorisation. Indeed,
whenever the lengths add, omitting the flags between the ends
commutes with $F$ on the flags and with $\phi$ on relative positions.
By \cite[Theorem~6.2 and Proposition~7.7]{ar11104863} these maps
and their inverses give the isomorphisms between the varieties
for different factorisations.

For a cyclic conjugation write $\mathbf{b}=\mathbf{t}\mathbf{u}$
and $x_i=(y_i,z_i)$ according to this factorisation. Moving the initial factor
$\mathbf{t}$ to the end of $\mathbf{b}_r$ applies $F^r$ to $y_0$. Indeed, the move gives the successive
translates of $\mathbf{u}\phi(\mathbf{t})$, since
\[
 \mathbf{t}^{-1}(\mathbf{b}\phi)^r\mathbf{t}
          =(\mathbf{u}\phi(\mathbf{t})\phi)^r .
\]
The new chains are
\[
                       x'_i=(z_i,y_{i+1}),\qquad y_r=F^r y_0
\]
by~\cite[Definition~7.21]{ar11104863}. Thus the morphism commutes
with $\sigma$ and its restriction to the fixed points sends
$x_0$ to $(z_0,Fy_0)$. This is the morphism for $\mathbf{b}\phi$.
On the perfection the inverse is obtained by moving the remaining
flags and applying $F^{-r}$ for $X_r$ and $F^{-1}$ for $X$. The assertion thus holds
for composites and inverses. The positive ribbons in the centraliser
are products of cyclic conjugations by
\cite[Theorem~5.9]{ar11104863}. Indeed the positive part
of $(\mathbf{b}\phi)^d$ is divisible on the left by the positive
lift of $w_Iw_0$, since $k>0$. The same holds for
$(\mathbf{b}_r\phi^r)^d$. Two such compositions giving the same ribbon
induce the same morphism by~\cite[remarks following Lemma~7.22]{ar11104863}.
As in the proof of Lemma~\ref{bdm:ribbon-paths}, every element
of the centraliser becomes a ribbon after multiplication by
a sufficiently large power of $\Pi_I$. Since $\Pi_I$ centralises
$\mathbf{b}\phi$, this ribbon still belongs to the centraliser.
Thus the action on the perfection of $X_r$ extends to the whole
group, since the map for $\Pi_I$ is invertible.
\end{proof}

For $g\in\Gamma$ and $u\in B(C)$ denote by $s_q(g,u)$ and
$s_{q^r}(g,u)$ the alternating traces of $gD_u^*$ on $\mathrm{H}_c^*(X)$
and $\mathrm{H}_c^*(X_r)$, respectively.

\begin{proposition}\label{bdm:transfer}
Let $g\in\Gamma$, $u\in B(C)$ and $r\ne p$ be a prime as in
Lemma~\ref{bdm:extension}. Then
\[
               s_{q^r}(g,u)-s_q(g,u)\in r\mathbb{Z}[1/p].
\]
In particular, if $r$ does not divide $P(q)$, then
$t_{q^r}(u)\equiv t_q(u)\pmod r$.
\end{proposition}

\begin{proof}
Choose a sufficiently divisible power $\Psi$ of $F^{r\delta}$
which is a split Frobenius endomorphism for both varieties.
By Lemma~\ref{bdm:rational}, for all sufficiently large $m$
the alternating traces of $gD_u^*(\Psi^*)^m$ count the fixed points
of $\Psi^m D_u g^{-1}$. By Lemma~\ref{bdm:extension}\textup{(ii)}
the cyclic group of order $r$
acts on the finite set of points counted for $X_r$. Its fixed
points correspond to the points counted for $X$, so the two
numbers are congruent modulo $r$.

Take coefficients in $\mathbb{Z}_r$. Since $\Psi$ is a universal
homeomorphism, $\Psi^*$ is an automorphism of the free
$\mathbb{Z}_r$-module obtained from each cohomology group by
factoring out its torsion submodule. By the proof of
Lemma~\ref{bdm:rational} the operator $gD_u^*$ also preserves this
module. $m$ may be chosen arbitrarily
large and divisible by the orders of the reductions of $\Psi^*$
modulo $r$ on all these modules for both varieties. The traces
are then congruent to the traces without $(\Psi^*)^m$.
The first assertion follows by Lemma~\ref{bdm:rational}.
Taking $g=1$ and $u=1$ gives $P(q^r)\equiv P(q)\pmod r$.
This proves the second assertion.
\end{proof}

\subsection{Specialisation at a root of unity}

For the traces $t_q$, $\mathbf{G}$ may be replaced by its adjoint
group, since this does not change the flag varieties or the maps
induced by cyclic conjugations. Write $g=w\phi$ on the reflection
representation, so $V=\ker(g-\zeta)$ and $C=\Norm_W(V)/W_I$.
On the real vector space spanned by the cocharacter lattice of $\mathbf{T}$
choose a positive definite inner product invariant under $W$ and
$q^{-1}F_*$. This can be done over the real algebraic numbers
by averaging, since $q^{-1}F_*$ has finite order and normalises
$W$. The simple coroots, normalised to length $1$, are permuted by
$q^{-1}F_*$ according to $\phi$. In this basis the action of $W$ on
cocharacters is the reflection representation, also when $F$
is an exceptional isogeny or permutes the simple factors.
In the complexification, $F_I$ acts as $qg$ on the subspace
fixed by $W_I$. This is the space spanned by the cocharacters of
$\Zent^\circ(\mathbf{L}_I)$, since both are defined by the vanishing
of the simple roots in $I$. It contains $V$ and its complex
conjugate $\ker(g-\zeta^{-1})$. The action of $C$ is faithful on
both, since $W_I$ is the pointwise stabiliser of $V$.

For $X_r$ write $Z_r$ for the group $Z$ of
Proposition~\ref{bdm:integral}.

\begin{lemma}\label{bdm:torusprimes}
Let $a$ be a positive integer, let $y_0=q^{1/a}>1$ and let $\eta$ satisfy $\eta^a=\zeta$.
Let $K$ be a number field containing $y_0$ and $\eta$ and let $S_0$
be a finite set of prime ideals of $\mathcal{O}_K$. Then for every
sufficiently large prime $r$ as in Lemma~\ref{bdm:extension} there
is a prime ideal $\mathfrak{l}$ of $\mathcal{O}_K$ outside $S_0$ such that
\[
 y_0^r\equiv\eta\bmod\mathfrak{l},\qquad
 |(1-v)Z_r|\equiv 0\bmod\mathfrak{l}\quad(1\ne v\in C).
\]
\end{lemma}

\begin{proof}
One may enlarge $K$ to contain the entries of $g$ in a basis
of the cocharacter lattice and then contract the prime ideal
obtained. In a finite extension only finitely many prime ideals
lie above a given finite set.
Since $y_0^{a\delta}=q^\delta$ is a power of $p$, the number
$y_0$ is an algebraic integer and every conjugate has modulus
$y_0>1$. As $\eta$ is a root of unity, the norms of the principal
ideals $(y_0^r-\eta)$ tend to infinity. At a fixed prime ideal
$\mathfrak{l}$ not over
$p$ the valuations are bounded, since $y_0^r-\eta$ divides
$y_0^{adr}-1$. Take $r$ larger than the residue characteristic
and the order of $y_0^{ad}$ in the residue field. If
$y_0^{adr}\equiv1\bmod\mathfrak{l}$, then
$y_0^{ad}\equiv1\bmod\mathfrak{l}$ and
$\sum_{i=0}^{r-1}y_0^{adi}\equiv r\bmod\mathfrak{l}$.
Thus the valuation is at most that of $y_0^{ad}-1$.
No prime ideal over $p$ divides $y_0^r-\eta$. Thus for every
sufficiently large $r$ there is a prime divisor outside any
given finite set.

For each $v\ne1$ in $C$, faithfulness on
$\ker(g-\zeta^{-1})$ gives a vector $z$ in
the complexification of the cocharacter lattice of
$\Zent^\circ(\mathbf{L}_I)$ with
$gz=\zeta^{-1}z$ and $vz\ne z$. The eigenspace has a basis
over $K$, so one can take the coordinates of $z$ in a basis of
the cocharacter lattice to lie in $\mathcal{O}_K$.
Outside finitely many prime ideals
$\mathfrak{l}$ the reduction of $vz-z$ is nonzero. Whenever
$y_0^r\equiv\eta\bmod\mathfrak{l}$, the reduction of $z$ belongs
to the kernel of $q^r g-1$, since $q^r\equiv\zeta\bmod\mathfrak{l}$.
Exclude the prime ideals at which the entries of $g$
are not integral.

Let $l$ be the residue characteristic of such a prime ideal.
Evaluation at a primitive $l$th root of unity gives an isomorphism
from the lattice of cocharacters modulo $l$ onto the $l$-torsion
of $\Zent^\circ(\mathbf{L}_I)$. It commutes with $v$ and the isogeny
defining $Z_r$. This isogeny acts on cocharacters as
$q^r g^r=q^r g$. Hence the kernel of $q^r g-1$ modulo $\mathfrak{l}$
is obtained by extending scalars from the $l$-torsion of $Z_r$.
Thus $v$ acts nontrivially on this torsion subgroup, so $l$
divides $|(1-v)Z_r|$. Before choosing $\mathfrak{l}$ one may
exclude, for each of the finitely many $v\ne1$, the prime ideals
at which the corresponding $vz-z$ reduces to zero.
\end{proof}

\begin{lemma}\label{bdm:specialise}
Let $a$ be a positive integer, let $y_0=q^{1/a}>1$ and let $\eta$ satisfy $\eta^a=\zeta$.
Let $\mathcal{R}$ be an infinite set of primes as in
Lemma~\ref{bdm:extension}. Suppose that $u\in B(C)$ and
$f\in\overline{\mathbb{Q}}(y)$ satisfy
\[
                  t_{q^r}(u)=f(y_0^r)\quad(r\in\mathcal{R}).
\]
Then $f$ is a Laurent polynomial. Moreover, if the image of $u$
in $C$ is different from $1$, then $f(\eta)=0$.
\end{lemma}

\begin{proof}
It suffices to assume $f\ne0$. Let $K$ be a number field containing the
coefficients of $f$ and the numbers $\eta,y_0$.
Write $f=y^j A/B$ with $A,B\in\mathcal{O}_K[y]$ coprime
over $K$ and $B(0)\ne0$. There is a nonzero $c\in\mathcal{O}_K$
in the ideal $(A,B)$. At each prime ideal not over $p$, $y_0$
is a unit and $f(y_0^r)$ is integral by Proposition~\ref{bdm:integral}.
Thus $B(y_0^r)$ divides $A(y_0^r)$ locally. Since $c\in(A,B)$, the
valuation of $B(y_0^r)$ is at most that of $c$.
At prime ideals over $p$ the valuation equals that of $B(0)$ for
all sufficiently large $r$, since $y_0$ has positive valuation.
Thus the norms of the principal ideals $(B(y_0^r))$ are bounded.
Every conjugate of $y_0$ has modulus $y_0>1$, so $B$ is constant.

If $u$ has image $v\ne1$, then by Lemma~\ref{bdm:torusprimes}
and Proposition~\ref{bdm:integral} there are infinitely many prime
ideals $\mathfrak{l}$ for which
\[
              f(\eta)\equiv f(y_0^r)=t_{q^r}(u)
                       \equiv0\bmod\mathfrak{l}
\]
for some $r\in\mathcal{R}$, after excluding the prime divisors of
the denominators of the coefficients of $f$. Thus $f(\eta)=0$.
\end{proof}

\begin{lemma}\label{bdm:return}
Let $u,f,y_0,\mathcal{R}$ be as in Lemma~\ref{bdm:specialise}.
Suppose that all $r\in\mathcal{R}$ split completely in a fixed
number field containing $y_0$. Then $t_q(u)=f(y_0)$.
\end{lemma}

\begin{proof}
Adjoin the coefficients of $f$ to the given field. For each
$r\in\mathcal{R}$ and every prime ideal $\mathfrak{r}$ above $r$
in the larger field, $y_0^r\equiv y_0\bmod\mathfrak{r}$, since
the residue field at the contraction to the given field is
$\mathbb{F}_r$. Exclude $p$, the prime divisors of $P(q)$ and
those of the denominators of the coefficients of $f$. Then
$f(y_0)\equiv t_{q^r}(u)\equiv t_q(u)\bmod\mathfrak{r}$
by Proposition~\ref{bdm:transfer}. The difference
$f(y_0)-t_q(u)$ is therefore zero.
\end{proof}

It is possible to require that $r$ split completely in any given finite
extension of $\mathbb{Q}$ and satisfy any finite list of congruences
$r\equiv1\bmod n$. In fact, adjoin the corresponding roots of
unity and take the Galois closure. Infinitely many primes split
completely in this field by the Chebotarev density theorem.

\begin{proposition}\label{bdm:image}
Let $u_v$ be a braid with image $v$ for each $v\in C$. Then for
all sufficiently large primes $r$ as in Lemma~\ref{bdm:extension}
the homomorphism
\[
 \overline{\mathbb{Q}}_\ell[B(C)]\longrightarrow
 \operatorname{End}_{\mathbf{G}^{F^r}} \mathrm{H}_c^*(X_r)
\]
is surjective. Moreover, the images of the $u_v$ form a basis
of the endomorphism algebra.
\end{proposition}

\begin{proof}
Take $a=1$ and $\eta=\zeta$ in Lemma~\ref{bdm:torusprimes}.
For every sufficiently large $r$ this gives a prime $l\ne p$
dividing $|(1-v)Z_r|$ for every $v\ne1$ in $C$. Hence
\[
            \bigl(t_{q^r}(u_vu_w^{-1})\bigr)_{v,w\in C}
                      \equiv \operatorname{Id}_{|C|}\pmod l
\]
by Proposition~\ref{bdm:integral}, since $t_{q^r}(1)=1$.
The matrix is nonsingular over $\mathbb{Q}$. Given a linear
relation among the operators for $u_v$, multiply it on the
right by the operator for $u_w^{-1}$ and take the alternating
trace for each $w$. Hence all coefficients of the relation
are zero.
By disjointness in Section~\ref{dis:sec} and
Lemma~\ref{bdm:localnorm} the dimension of the endomorphism
algebra is $|C|$.
\end{proof}

\subsection{The minimal polynomial of a braid reflection}

\begin{proposition}\label{bdm:cyclic}
Let $u$ be a braid reflection whose image in $C$ has order $e$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are integers $a>0$ and $n_j\geq0$ for $0\leq j<e$
such that the minimal polynomial of $D_u^*$ is
\[
             \prod_{j=0}^{e-1}
             \bigl(Z-\exp(2\pi i j/e)(q^{1/a}/\eta)^{n_j}\bigr),
 \qquad \eta=\exp(2\pi i k/(ad)).
\]
\item On the variety for the Levi subgroup in
Lemma~\ref{bdm:flatrotation} the eigenvalue on the trivial
constituent is positive.
\item For every number field there are infinitely many primes $r$
as in Lemma~\ref{bdm:extension} which split completely in this
field and for which the formula in \textup{(i)} holds on
$\mathrm{H}_c^*(X_r)$ with $q$ replaced by $q^r$. The primes may be chosen
simultaneously for all orbits of reflecting hyperplanes.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{bdm:flatrotation} and
Proposition~\ref{bdm:localinduction} it suffices to compute the
minimal polynomial for the rotation in the Levi subgroup
corresponding to the reflecting hyperplane. One may factor out
its centre, since this does not change the varieties of flags
or the morphisms induced by cyclic conjugations. In this proof
let $\mathbf{G}$ denote this quotient and $F$ its isogeny.
Use $I$, $\mathbf{b}$ and $X$ for the corresponding subset of
simple reflections, braid and variety, and write $P(q)$ for the Euler
characteristic of this $X$. Take $\delta$ to be the order of
$q^{-1}F_*$ on the real vector space spanned by the cocharacter
lattice of the image of $\mathbf{T}$ in this group. Then $(F^\delta)_*$ is multiplication by $q^\delta$ on
a nonzero lattice. Thus $q^\delta$ is an integer and hence a
power of $p$. On the dual lattice of characters $(F^\delta)^*$ is
also multiplication by $q^\delta$. By~\cite[Proposition~4.3.1 and Definition~4.3.2]{DM20},
$F^\delta$ is a split Frobenius endomorphism. The group $C$
for this periodic element is cyclic of order $e$. Let $T$
denote the action of the
positive generator of its braid group. Write $D=\ell(\Pi_I)$.
The $e$th power of this generator is rotation through $2\pi$. By
Proposition~\ref{bdm:scalartrace}, with $h=\operatorname{lcm}(d,e)$,
$T^{kh/d}=(F^{h/e})^*$. Raising both sides to the power
$de\delta/h$ gives
\[
                  T^{e k\delta}=\bigl((F^\delta)^*\bigr)^d.
\]
For $X_r$ replace $k,F,T$ by $kr,F^r,T_r$, respectively.
These are indeed the operators for the Levi subgroups
of the groups over the extensions. Revert for a moment to the
notation $\mathbf{b}=\mathbf{v}\mathbf{w}$ of
Proposition~\ref{bdm:localinduction}. Since $\mathbf{w}\phi$
acts on the simple generators of $W_I$ by $\psi$,
\[
 (\mathbf{b}\phi)^r
   =\mathbf{v}\psi(\mathbf{v})\cdots\psi^{r-1}(\mathbf{v})
      (\mathbf{w}\phi)^r.
\]
Also $F_I^r=\operatorname{Ad}(t(\mathbf{w}_r))F^r|_{\mathbf{L}_I}$
by equivariance of $t$, where
$\mathbf{w}_r=\mathbf{w}\phi(\mathbf{w})\cdots\phi^{r-1}(\mathbf{w})$.
Take $r$ as in Lemma~\ref{bdm:extension} for both groups,
which requires only finitely many congruences. The rotation
through $2\pi rk/d$ is obtained by concatenating the successive
translates of the original rotation. Since the inclusion near the hyperplane uses the same base point
and path, the positive generator gives the same braid reflection
by Lemma~\ref{bdm:extension}\textup{(i)}. Now work with the adjoint
quotient of the Levi subgroup.

By Lemma~\ref{bdm:localnorm} and disjointness in
Section~\ref{dis:sec} for this non-extendable element,
$T_r$ has $e$ distinct eigenvalues. Each eigenspace is a simple
$\mathbf{G}^{F^r}$-module
occurring in a single degree. Let $\rho$ be the character of the dual module. The
character of the eigenspace is thus $\rho^\vee$, where $\rho^\vee(g)=\rho(g^{-1})$.
On this constituent the eigenvalue of $(F^{r\delta})^*$ is
\[
        \lambda_\rho (q^r)^{\delta kr(D-a_\rho-A_\rho)/d},
\]
where $\lambda_\rho$ is a root of unity and $a_\rho,A_\rho$
are the valuation and degree of the generic degree of $\rho$.
Indeed, apply \cite[Proposition~9.4]{ar11104863} with $F^r$
in place of $F$, period $(d,2kr)$ and $m=n\delta$.
The split Frobenius endomorphism $F^{r\delta}$ defines the flag
varieties and their relative positions. Thus in
Lemma~\ref{bdm:rational}\textup{(ii)} with $u=1$ one may take
$\Phi=F^{r\delta}$. For all sufficiently large $n$ the alternating
trace of $g^{-1}((F^{r\delta})^*)^n$ counts the fixed points of
$gF^{r\delta n}$ for all $g\in\mathbf{G}^{F^r}$.
Since the group action is by pullback under the inverse,
the contribution of the constituent with character $\rho^\vee$
involves $\rho^\vee(g^{-1})=\rho(g)$. Thus the coefficient of
$\rho(g)$ in the alternating trace is the $n$th power of the
required eigenvalue times the multiplicity of $\rho^\vee$ in
the alternating sum. This multiplicity is $1$ or $-1$. Hence the coefficient
in the formula for the number of fixed points is nonzero. Taking
the ratio of these coefficients at $n+1$ and $n$ gives the asserted
eigenvalue. Over the extension,
\[
 T_r^{e kr\delta}=\bigl((F^{r\delta})^*\bigr)^d .
\]
Thus the eigenvalues of $T_r$ have the form
\begin{equation}\label{bdm:monomials}
                \xi (q^r)^{(D-a_\rho-A_\rho)/e}
\end{equation}
with $\xi$ a root of unity. The possible exponents form a finite
set. Indeed, in the proof of \cite[Proposition~9.4, p.~59]{ar11104863}
a nonzero coefficient of $\rho(g)$ requires a character
$\chi\in\operatorname{Irr}(W)^{\phi^r}$ with
$a_\rho=a_\chi$ and $A_\rho=A_\chi$. Since $\phi^r=\phi$ on $W$,
these generic degrees range over a fixed finite set.

These exponents are nonnegative. Write $\alpha_i$ for the $e$
eigenvalues and $b_i$ for the dimension of the corresponding
eigenspace multiplied by $(-1)^n$ if it occurs in degree $n$.
Then
\[
             \operatorname{str}(T_r^j)=\sum_{i=1}^e b_i\alpha_i^j
\]
is an integer for $j>0$ by Proposition~\ref{bdm:scalartrace}.
Since the $\alpha_i$ are distinct and $b_i\ne0$,
$\prod_i(Z-\alpha_i)\in\mathbb{Z}[Z]$ by Lemma~\ref{bdm:powersums}.
Thus each $\alpha_i$
is an algebraic integer of degree at most $e$. A negative exponent
in \eqref{bdm:monomials} would give a negative valuation at every
prime ideal above $p$, which is impossible. The powers of $q^r$
in \eqref{bdm:monomials} have bounded degrees over $\mathbb{Q}$,
since the exponents belong to a fixed finite set. Hence the
degrees of the roots of unity $\xi$ are bounded, and so are
their orders since $[\mathbb{Q}(\xi):\mathbb{Q}]$ is Euler's
function of the order of $\xi$.

Choose a common denominator $a$ for the exponents for all
orbits of reflecting hyperplanes. Set $y_0=q^{1/a}$ and
$\eta=\exp(2\pi i k/(ad))$. Require
that $r$ split completely in a Galois extension of $\mathbb{Q}$
containing the given number field, $y_0$ and the finitely many
roots of unity just obtained. Since there are finitely many
possibilities, there are infinitely many such primes for which,
for each orbit, the monomials $U_i(y)=\xi_i y^{m_i}$ with
$U_i(y_0^r)=\alpha_i$ are fixed. For these primes set
\[
 Q_y(Z)=\prod_{i=1}^e (Z-U_i(y))
       =Z^e+\sum_{i=0}^{e-1}c_i(y)Z^i.
\]
Define polynomials $f_j$ by $f_0=1$, $f_j=0$ for $0<j<e$ and
\[
 f_{j+e}(y)=-\sum_{i=0}^{e-1}c_i(y)f_{j+i}(y)
 \qquad(j\geq0).
\]
Then $f_j(y_0^r)$ is the alternating trace of $T_r^j$
divided by $P(q^r)$.
Indeed, the first $e$ values agree by
Proposition~\ref{bdm:scalartrace}, and the recurrence holds for
the traces since $Q_{y_0^r}(T_r)=0$. By
Lemma~\ref{bdm:specialise}, $f_j(\eta)=0$ whenever $e$ does not
divide $j$.

The constant term of $Q_\eta$ is nonzero. The recurrence
at $j=0$ gives $f_e(\eta)\ne0$. For $1\leq j<e$ the only
nonzero term among $f_j(\eta),\ldots,f_{j+e}(\eta)$ is
$f_e(\eta)$. Thus the coefficient of $Z^{e-j}$ in $Q_\eta$ is zero.

The trivial character occurs with multiplicity $1$ in the
alternating sum by \cite[Corollary~7.35(v)]{ar11104863} with
$\chi=1$, both for $F^r$ and for $F$, before and after
passing to the adjoint quotient.
Thus its eigenvalue is the average of
$\operatorname{str}(mT_r)$ over $m\in\mathbf{G}^{F^r}$.
Every summand is a nonnegative integer by
Proposition~\ref{bdm:scalartrace}, and $T_r$ is invertible.
Hence this eigenvalue is positive. The same averaging argument
applies to $T$ and to both operators before passing to the adjoint quotient.
Since $a_1=A_1=0$, the eigenvalue of $T_r$ is
$(q^r)^{D/e}$ by \eqref{bdm:monomials}. As
$kD/d=\ell(\mathbf{b})$, its monomial satisfies $U_i(\eta)^e=1$. The specialised
polynomial is therefore $Z^e-1$. Numbering the monomials by
their distinct values at $\eta$ gives the required form.

Finally, by Lemma~\ref{bdm:return} the alternating trace of $T^j$
divided by $P(q)$ equals $f_j(y_0)$ for every $j\geq0$. By
Lemma~\ref{bdm:localnorm} and disjointness, the $e$ distinct
eigenvalues of $T$ all occur with nonzero coefficients in this
sequence. For any polynomial $A$ giving a recurrence, write
$\lambda_i$ for these eigenvalues and $b_i'$ for their nonzero
coefficients in the sequence. Then
\[
          \sum_{i=1}^e b_i'A(\lambda_i)\lambda_i^j=0
                    \qquad(0\le j<e).
\]
The Vandermonde determinant is nonzero, so $A$ vanishes at
all $e$ eigenvalues. Thus
the monic polynomial of least degree giving a recurrence is
$\prod_i(Z-U_i(y_0))$. It is also the minimal
polynomial of $T$. For fixed $a$ the monomials are uniquely
determined by their values at $y_0$, since their coefficients
are roots of unity and $y_0>1$. Thus they do not depend on the
number field in the statement.
\end{proof}

\section{The parameters and the canonical trace}\label{bdm:parameters}
Use the notation of Section~\ref{bdm:statement}. Let
$\mathbf{b}\phi$ be non-extendable and $(d,2k)$-periodic at $I$.
For $t_q$ and the varieties $X_r$ use the notation of
Section~\ref{bdm:cover}.

\subsection{Simple factors}

The quotient of $\mathbf{G}$ by its centre induces an isomorphism of
flag varieties which commutes with the maps induced by cyclic conjugation.
Let $\Gamma_{\mathrm{ad}}=(\mathbf{G}/\Zent(\mathbf{G}))^F$. The
action of $\Gamma$ on cohomology is obtained from that of
$\Gamma_{\mathrm{ad}}$ by the homomorphism
$\Gamma\to\Gamma_{\mathrm{ad}}$. Hence every endomorphism commuting
with $\Gamma_{\mathrm{ad}}$ commutes with $\Gamma$. By disjointness
and Lemma~\ref{bdm:localnorm}, the two endomorphism algebras have
the same dimension and are thus equal. Each simple summand for
$\Gamma_{\mathrm{ad}}$ remains simple for $\Gamma$, and distinct
isomorphism classes remain distinct. Indeed, either failure would
increase the dimension of the endomorphism algebra. Thus the
multiplicity spaces and their degrees are the same for both groups.

It therefore suffices to assume that $\mathbf{G}$ is semisimple of adjoint
type. For distinct $F$-orbits of simple factors, both the flag
varieties and the complements of the hyperplanes are products.
The cohomology is a graded tensor product, so the functions $t_q$
multiply. The tensor product of the canonical symmetrising traces
is canonical, since the defining conditions hold on each factor
and the full twist is the product of the full twists. Consider an orbit
of size $s$. Each isogeny from one factor to the next becomes an
isomorphism on passing to the perfection, since a power of $F$ is
a Frobenius endomorphism. Projection from the perfection induces an
equivalence of \'etale sites. Transport each factor to the first by these
isomorphisms. Then $F$ has the form
\[
       (g_0,\ldots,g_{s-1})\longmapsto
       (g_1,\ldots,g_{s-1},F_0 g_0),
\]
where $F_0$ is the restriction of $F^s$ to the first factor and
has parameter $q^s$. Write $\phi_0$ for its diagram automorphism.
Write $\mathbf{b}=(b_i)_{0\leq i<s}$ on this orbit, with ribbons
$b_i:I_i\to I_{i+1}$ and $I_s=\phi_0 I_0$. $\mathbf{b}$ can be replaced
by $\mathbf{b}'=(1,\ldots,1,c)$ at $(I_0,\ldots,I_0)$, where
$c=b_0\cdots b_{s-1}$. Indeed, let
$a_i=b_0\cdots b_{i-1}$ for $0\le i<s$, with $a_0=1$, and let
$a=(a_0,\ldots,a_{s-1})$. Then
\[
\mathbf{b}'\phi(a)=a(b_0,\ldots,b_{s-1}).
\]
Thus $a$ conjugates the two elements with diagram automorphism
$\phi$. For $s>1$ this can be done by cyclic conjugations. Move
the initial factor $b_0\cdots b_{s-2}$ of $c$ from the last
position to the preceding position. Continue in the same way,
moving $b_0\cdots b_{j-1}$ from position $j$ to position $j-1$
for $j=s-2,\ldots,1$. This gives the tuple $\mathbf{b}$.

Use the period $(ds,2sk)$ for these conjugations. Indeed,
$\mathbf{b}\phi$ commutes with its $d$th power. Since
$\Pi_I\mathbf{b}=\mathbf{b}\Pi_{\phi I}$,
$\phi^d(\mathbf{b})=\mathbf{b}$. Thus $\phi^{ds}$ fixes each entry and
each $a_i$. It follows that $\mathbf{b}'\phi$ has period $(ds,2sk)$.
The braid in its $ds$th power is $(c\phi_0)^d\phi_0^{-d}$
in each factor, so $c\phi_0$ has period $(d,2sk)$.
The image of $a$ in the Weyl group carries the eigenspace of
$\mathbf{b}\phi$ to that of $\mathbf{b}'\phi$ and conjugates
$W_I$ to $W_{I_0}^s$. Hence the $\zeta$-eigenspace of $\mathbf{b}'\phi$ is maximal
and has pointwise stabiliser $W_{I_0}^s$.

By~\cite[Proposition~10.1 and Lemma~10.2(ii)]{ar11104863}, projection onto the first
component maps the $\zeta$-eigenspace isomorphically onto the
$\zeta^s$-eigenspace for $c\phi_0$ and preserves maximality.
Indeed, the $\zeta$-eigenvectors are
$(z,\zeta z,\ldots,\zeta^{s-1}z)$ with $z$ a $\zeta^s$-eigenvector
for $c\phi_0$.
Consequently the pointwise stabiliser of the $\zeta^s$-eigenspace
in the first Weyl group is $W_{I_0}$. Thus $c\phi_0$ is non-extendable by
Lemma~\ref{bdm:nonextension}. Projection induces an isomorphism between the complements in these
eigenspaces of the reflecting hyperplanes not containing them. A tuple in the
normaliser acts in the same way on each copy of $z$. Conversely,
each element of the Weyl group of the first factor normalising the eigenspace
of $c\phi_0$ acts diagonally on the tuples.
This proves the corresponding isomorphism of reflection groups.

A tuple of loops $(u_i)$ centralises $\mathbf{b}'\phi$ if and only if
$u_0=\cdots=u_{s-1}$ and $u_0 c=c\phi_0(u_0)$.
The isomorphism of braid groups so obtained agrees with the map
induced by projection of paths. Let $\theta=k/d$ and denote the
path of rotation through $2\pi\theta$ by $R$ at each point. As in
the proof of Theorem~\ref{bdm:parabolic}, choose a path $p=(p_i)$
from $(q_{I_0},\ldots,q_{I_0})$ to a point fixed by $\zeta^{-1}\phi$,
the orbit of $(z,\zeta z,\ldots,\zeta^{s-1}z)$, such that
$\mathbf{b}'\phi(p)\simeq pR$ with both ends fixed.
Since the first $s-1$ components of $\mathbf{b}'$ are trivial,
$p_{i+1}\simeq p_iR$ for $0\le i<s-1$. The last component gives
$c\phi_0(p_0)\simeq p_{s-1}R\simeq p_0R^s$.
If $\alpha$ is the projection of a loop in the quotient of the
$\zeta$-eigenspace with its reflecting hyperplanes removed, then
the other projections are the loops $\zeta^i\alpha$. Moving the
rotations along $\alpha$ gives
$p_i(\zeta^i\alpha)p_i^{-1}\simeq p_0\alpha p_0^{-1}$ for every $i$.
In particular the isomorphism preserves braid reflections.

For $\mathbf{b}'$ the initial flags in all $s$ factors agree.
The remaining chain runs from this flag to its image under $F_0$
and parametrises the variety for $c\phi_0$. A cyclic conjugation
of $c$ lifts by moving its initial part from the last component
through all $s$ components back to the last. The composite of
the isogenies on this part is $F_0$. Thus the induced isomorphism after passing to the perfection
intertwines the actions of the braid groups.
Thus for each orbit use the parameters for a simple group
with $x^s$ in place of $x$ and $\zeta^s$ in place of $\zeta$.
If the eigenspace is zero, its pointwise stabiliser is the whole
Weyl group, so the variety is a point and the endomorphism algebra
is the coefficient field.

It suffices to take $k/d$ in lowest terms when computing the parameters.
Indeed, the ribbon obtained by rotation satisfies the equation
for $d/\gcd(d,k)$ and $k/\gcd(d,k)$ by the construction with
chambers.
By Theorem~\ref{bdm:parabolic} at the original period, cyclic
conjugation carries the action and the corresponding hyperplanes
to those for any other representative.
\begingroup
\subsection{Parameters for the classical groups}
\label{bdm:classical}
Throughout this subsection $\mathbf{G}$ has type $\mathsf{A}$, $\mathsf{B}$, $\mathsf{C}$,
$\mathsf{D}$, ${}^2\mathsf{A}$ or ${}^2\mathsf{D}$ and $F$ is a Frobenius endomorphism with the indicated
action on the diagram. In particular $q$ is a power of $p$. Let $\zeta=\exp(2\pi i k/d)$ with $(k,d)=1$.
Consider the action in \cite[Conjectures~9.1]{ar11104863}.
Write $G=\Gamma$ and take $L=\mathbf{L}_I^{F_I}$ as in
Section~\ref{bdm:cover}. Since $W_I$ is the pointwise stabiliser
of the maximal $\zeta$-eigenspace $V$, the roots of $\mathbf{L}_I$
are precisely the roots vanishing on $V$. Use the isogeny
$\operatorname{Ad}(t(\mathbf{b}))F$ on $\mathbf{G}$, conjugate to
$F$ by Lang's theorem. In the adjoint group the action of
$q^{-1}F_I$ on the cocharacter lattice is rational. Thus these roots
vanish also on the Galois conjugates of $V$. The image of the Levi subgroup
is the centraliser of the torus corresponding to the sum of these
eigenspaces. This torus is a Sylow $\Phi_d$-torus by maximality of
$V$. Consequently $\mathbf{L}_I$ is a minimal $d$-split Levi
subgroup, so its trivial character is $d$-cuspidal. A central torus contributes the
same factor to the numerator and denominator in the degree formula
and does not affect the flag varieties. Use the action of braid
reflections on cohomology without normalisation. The parameters
are functions of $x$ to be evaluated at $q$. As in
\cite[p.~54]{ar11104863}, the $\zeta$-rank of $W\phi$ is $\dim V$.

\paragraph{The reflecting hyperplanes.}
In type $\mathsf{A}_{n-1}$ let $\epsilon=1$ in the split case and
$\epsilon=-1$ in the unitary case. Take
\[
 h=\operatorname{ord}(\epsilon\zeta),\qquad n=hr+u,\quad
 0\leq u<h,\qquad m=h,\qquad s=\epsilon^h .
\]
For $r>0$ the relative Weyl group is $G(m,1,r)$. For $0\leq j<h$ set
\[
 b_j=j+h\,\mathbf{1}_{\{u>0,\ j=u\}},\qquad
 c_j=\epsilon^{b_j}x^{b_j}.
\]
If $h=1$, then the group is $\mathfrak{S}_n$ acting on the
quotient by the line of constant vectors. Only the parameters for
transpositions occur in this case.

In types $\mathsf{B}_n,\mathsf{C}_n,\mathsf{D}_n,{}^2\mathsf{D}_n$ let
\[
 h=\operatorname{ord}(\zeta^2),\qquad s=\zeta^h\in\{1,-1\},
 \qquad m=2h,\qquad n=hr+u .
\]
Take $r=\lfloor n/h\rfloor$ except in the following case.
For type $\mathsf{D}$ write $\eta=1$ or $-1$ according as the group
is split or twisted. If $h\mid n$ and $\eta\ne s^{n/h}$, then
take $r=n/h-1$, so $u=h$. In type $\mathsf{D}$ let $\eta_0=\eta s^r$
be the sign on the remaining $u$ coordinates. For $r>0$ the relative Weyl
group is $G(m,1,r)$ except in type $\mathsf{D}$ with $u=0$, when it is $G(m,2,r)$.

Indeed, in the group of signed permutations take $r$ cycles of
length $h$ and sign $s$. A cycle with eigenvalue $\zeta$ has
length at least $h$. At length $h$ its sign must be $s$.
The $h$ coordinates of an eigenvector on such a cycle are
distinct up to sign when the vector is nonzero, since $\zeta^2$
has order $h$. Hence an element of the normaliser permutes the
supports of these lines and acts between them by scalars in
$\langle\zeta,-1\rangle$, the group of $2h$th roots of unity.
All permutations of the cycles are possible. On each line the
cycle acts by $\zeta$ and changing all $h$ signs acts by $-1$. In type $\mathsf{D}$ with $u>0$ a sign change on a remaining
coordinate can correct the sign of an element of the normaliser.
For $u=h$ the remaining cycle can be taken of sign $\eta_0=-s$.
For $u=0$ in type $\mathsf{D}$ the product of the nonzero entries in the
monomial matrix on the eigenspace must be an $h$th root of unity,
since the sign of each of the two generators on a cycle is the
$h$th power of its scalar. In type $\mathsf{A}$ use cycles of permutations with eigenvalue
$\epsilon\zeta$, since the unitary diagram automorphism acts by
$-w_0$. If $V=0$, the relative Weyl group is trivial and there are
no parameters.

The two rows of the symbol of the trivial character on the
remaining factor are denoted by $+$ and $-$ in
Table~\ref{bdm:rows23}.
\begin{table}[htbp]
\caption{The symbol of the trivial character on the remaining factor}
\label{bdm:rows23}
\centering
$
\begin{array}{c|cc}
 &+&-\\ \hline
 B,C &\{u\}&\varnothing\\
 D,\ u>0,\ \eta_0=1 &\{u\}&\{0\}\\
 D,\ u>0,\ \eta_0=-1 &\{0,u\}&\varnothing\\
 D,\ u=0 &\varnothing&\varnothing
\end{array}
$
\end{table}
For $0\le j<h$ and $\sigma=\pm1$ let $n_{j,\sigma}$ count
the entries $j+ah$ in row $\sigma s^a$ for $a\ge0$. Set
\begin{equation}\label{bdm:runners}
 b_{j,\sigma}=j+hn_{j,\sigma},\qquad
 c_{j,\sigma}=\sigma s^{n_{j,\sigma}}x^{b_{j,\sigma}} .
\end{equation}
For $s=-1$ this counts entries in alternate rows. In either family
write $c_i$ for the resulting parameters, where $i=j$ or
$i=(j,\sigma)$.

For a reflection interchanging two coordinates up to scalar
multiples, the parameters are
\begin{equation}\label{bdm:quadclass}
 x^h,\quad -s .
\end{equation}
This holds for both orbits of such hyperplanes when there are
two. For type $\mathsf{B}$ with $d$ even, Digne and Michel~\cite[p.~1]{DM06err}
credit T.~Xue with pointing out the error in
\cite[Theorem~11.1]{DM06} and correct the second parameter to $1$.
In the reduction to type $\mathsf{A}_1$ in~\cite[Corollary~11.3]{DM06} the operator
$D_s$ is induced by the Frobenius endomorphism over
$\mathbb{F}_{q^{d/2}}$ on
$\mathbb{P}^1\setminus\mathbb{P}^1(\mathbb{F}_{q^{d/2}})$.
By the exact sequence of cohomology with compact supports the
eigenvalues in degrees $1$ and $2$ are $1$ and $q^{d/2}$,
respectively, as in the proof of \cite[Proposition~12.2]{DM06}
for $d=4$. At $\zeta$ the pair $x^{d/2},-1$ would give $-1$ twice.

For the coordinate hyperplanes of $G(m,1,r)$ with $m>1$, let $b_*$
be the largest $b_i$, and write $c_*=\gamma x^{b_*}$. Let
\[
 l=\begin{cases}
 h-1+2u & (A),\\
 h+2u & (B,C),\\
 h+2u-1 & (D).
    \end{cases}
\]
The eigenvalues are
\begin{equation}\label{bdm:diagclass}
 U_i=\gamma^{-1}x^{l-b_*}c_i .
\end{equation}
For $G(2h,2,r)$ with $h>1$ they are
\begin{equation}\label{bdm:diagD}
                        1,x^2,\ldots,x^{2h-2}.
\end{equation}
For this group the braid reflection about a coordinate hyperplane
is the square of the corresponding generator for $G(2h,1,r)$.
For $h=1$ the group $G(2h,2,r)$ has no such hyperplane.
In each list the highest power has coefficient $1$.

At $x=\zeta$ each list for a reflection of order $e$ consists
of the $e$th roots of unity, each once. Indeed, in~\eqref{bdm:runners}
$c_{j,\sigma}(\zeta)=\sigma\zeta^j$, and in type $\mathsf{A}$
$c_j(\zeta)=(\epsilon\zeta)^j$. The factor
$\gamma^{-1}\zeta^{l-b_*}=\zeta^l/c_*(\zeta)$
in~\eqref{bdm:diagclass} is an $m$th root of unity. In type $\mathsf{A}$
with $m$ odd this uses the evenness of $l$.
Thus the lists give a $\zeta$-cyclotomic specialisation.

\paragraph{Schur elements and signs.}
Let $\mathcal{H}$ be the Hecke algebra of $C$ with these parameters over
$\overline{\mathbb{Q}}[x,x^{-1}]$. For its simple modules and Schur
elements extend scalars to an algebraic closure of
$\overline{\mathbb{Q}}(x)$.
For $G(m,1,r)$ multiply the generators for transpositions by $s$
to obtain generators $S_1,\ldots,S_{r-1}$ with parameters $Q=sx^h$
and $-1$. For $m>1$ scale the generator for a coordinate hyperplane to obtain $t$ with parameters
$c_i$. For $m=1$ take $t=1$. Rescaling in this way preserves the coefficient of the identity,
since it multiplies each element of the Ariki--Koike basis by a
scalar and fixes the identity. Let
\[
 J_1=t,\qquad J_{a+1}=Q^{-1}S_aJ_aS_a .
\]
By~\cite[Theorem~2.8]{BrMa97} and~\cite[Proposition~2.2]{MaMa98},
the symmetrising trace $\tau$ of Bremke and Malle has value $1$
on the identity and $0$ on all other elements of the basis
$J_1^{i_1}\cdots J_r^{i_r}S_w$ with $0\le i_j<m$ and
$w\in\mathfrak{S}_r$. Here $S_w=S_{j_1}\cdots S_{j_b}$ if
$w=s_{j_1}\cdots s_{j_b}$ is a reduced expression in adjacent
transpositions.

For $G(2h,2,r)$ restrict $\tau$ to the subalgebra spanned by
these basis elements with $\sum i_j$ even, taking the parameters
$\pm x^j$ for $0\le j<h$ in the larger algebra.
The subalgebra is as in~\cite[Definition~5.8]{Ma95} with generators
$t^2,t^{-1}S_1t,S_1,\ldots,S_{r-1}$ for $r\ge2$, and $t^2$
alone for $r=1$. For $h=1$, $t^2=1$. The span with even
$\sum i_j$ is the fixed algebra under $t\mapsto-t$ with all $S_i$
fixed. In a word with an even number of occurrences of $t$, replace each
pair $twt$, with $w$ a word in the $S_i$, by $t^2(t^{-1}wt)$.
Here $t^{-1}S_it=S_i$ for $i>1$.
By~\cite[Theorems~7.3 and~7.4]{CCPP26}, these traces are the
specialisations of the canonical symmetrising traces.
To see the restriction when $r=2$ and the parameters agree
on the two orbits of hyperplanes for the reflections which
interchange the coordinates,
take $R=t^{-1}S_1t$, $S=S_1$, $T=t^2$ and $U=RS$ in the
notation of \cite[Proposition~4.3]{MaMa98}. Since
$U=QJ_1^{-1}J_2$ and $J_1,J_2$ commute,
\[
 T^jU^k S^a=Q^k J_1^{2j-k}J_2^k S_1^a
 \qquad(0\le 2j-k,k<2h,\ a=0,1).
\]
These are precisely the indicated basis elements with even sum
of exponents, up to scalars, with the identity unchanged.

No quotient of distinct $c_i$ is a power of $Q$. Indeed, at
$\zeta$ the $c_i$ are distinct and $Q=1$. The same exclusion
holds at $q>1$, since equality of two monomials in $q$ with
coefficients $\pm1$ implies equality of their signs and exponents.
Moreover, $Q$ is not a root of unity either for indeterminate $x$
or at $x=q$. By Ariki's criterion~\cite[Theorem~4.2]{CJ12} the algebra is
split semisimple over an algebraic closure in both cases.
The subalgebra for $G(2h,2,r)$ fixed by the involution sending
$t$ to $-t$ is also split semisimple. Indeed,
two matrix algebras
interchanged by the involution contribute a single matrix algebra.
On a matrix algebra preserved by the involution it acts by
conjugation by a matrix which can be scaled to have square $1$. The fixed subalgebra is
the product of the endomorphism algebras of its two eigenspaces.

Let $R=R_L^G(1)$, and denote by $P(x)$ its degree polynomial,
including the sign. Then
$P(x)=\varepsilon_G\varepsilon_L\,|G|_{x'}/|L|_{x'}$,
where $\varepsilon_M=(-1)^{r_M}$ and $r_M$ is the multiplicity of
$1$ as a zero of the order polynomial of $M$. Denote by $|M|_{x'}$
this polynomial with its power of $x$ removed.
Let $E_\lambda$ denote a simple $\mathcal{H}$-module, $s_\lambda$
its Schur element with respect to $\tau$, and
$f_\lambda=\dim E_\lambda$. Use the quotient of the partition
or symbol to index the unipotent characters $\rho_\lambda$ in $R$.
In type $\mathsf{A}$ the runners are indexed by the residues $j$.
For symbols a bead at position $a$ on runner $(j,\sigma)$
represents $j+ah$ in row $\sigma s^a$.
For $G(2h,2,r)$ take orbits under the permutation exchanging
$(j,+)$ with $(j,-)$ for every $j$. A multipartition fixed
by this permutation indexes two characters, and either order
of the two may be used here.

\begin{proposition}\label{bdm:classdegrees}
Let $G$ have type $\mathsf{A}$, ${}^2\mathsf{A}$, $\mathsf{B}$, $\mathsf{C}$, $\mathsf{D}$ or ${}^2\mathsf{D}$ with
$q$ a power of $p$. Let $L$ be a minimal $d$-split Levi subgroup
and let $R=R_L^G(1)$. Let $\varepsilon_\lambda=\pm1$
be the signs in $R=\sum_\lambda\varepsilon_\lambda f_\lambda\rho_\lambda$.
Then for each $\lambda$,
\begin{equation}\label{bdm:classdegree}
 \varepsilon_\lambda\operatorname{Deg}(\rho_\lambda)(x)
                         = P(x)/s_\lambda(x).
\end{equation}
\end{proposition}

\begin{proof}
By \cite[Theorems~3.2 and~3.3]{BMM93}, the multiplicities up
to sign are the $f_\lambda$, with the indexing by quotients in
the proofs of these theorems. For types $\mathsf{A},\mathsf{B},\mathsf{C}$ use
\cite[Theorem~3.14 and Corollary~3.16]{Ma95} and for type $\mathsf{D}$
use \cite[Theorem~6.10 and Corollary~6.11]{Ma95}.
The Ariki--Koike basis specialises to the group basis when $Q=1$
and the parameters of $t$ are the $m$th roots of unity. This
proves part~(1) of \cite[Conjecture~2.20]{Ma95}. Geck, Iancu and
Malle~\cite[Corollary~1.5 and Section~4.5]{GIM00} proved the
formula for the relative degrees in \cite[Conjecture~2.20\textup{(2)}]{Ma95}
for $\tau$. Hence \eqref{bdm:classdegree} holds up to sign.
The following calculation describes the change in parameters when all rows of the
quotient are taken to have equal lengths.

For the partition $(u)$ use a single bead $u$ if $u>0$ and
no beads otherwise.
If a runner has $b$ beads in the core, they occupy the positions
$a$ with $0\le a<b$. This includes $u=h$ in type $\mathsf{D}$.
In that case $\eta_0=-s$, so the entries $0,h$ are on the same
runner. To represent the partitions in the quotient, apply the shift
of beta numbers to every row of the core, repeating the operation
in multiples of $2h$ for symbols and $h$ for partitions, until each
runner has more than $r$ beads. This preserves the numbering of
the runners and adds the same number of beads to each
runner. It therefore multiplies all $c_i$ by a common power of
$Q$. Write $n_i$ for the resulting number of beads on runner
$i$. Take $\delta_i=1$ for the first runner, $0$ or $(0,+)$,
and $\delta_i=0$ for the others, except that for $G(2h,2,r)$
also take $\delta_{(0,-)}=1$. Let $N=\max_i(n_i-\delta_i)$.
For the row of beta numbers of length $N+\delta_i$ the parameter is
$v_i=z_i Q^{n_i-N-\delta_i}$, where $z_j=(\epsilon x)^j$
in type $\mathsf{A}$ and $z_{j,\sigma}=\sigma x^j$ otherwise.
In type $\mathsf{A}$ the use of $\epsilon x$ and $Q=(\epsilon x)^h$
includes the unitary case by Ennola duality.
To compare the indices in the proof of
\cite[Theorem~6.10]{Ma95} with those of~\cite[(5.11)]{Ma95},
the monomial for a bead at position $a$ on $(j,\sigma)$ is
$\sigma s^a x^{j+ha}=z_{j,\sigma}Q^a$.
The index $2j$ or $2j+1$ in the calculation of
\cite[(3.15)]{Ma95} corresponds to $(j,+)$ or $(j,-)$,
respectively. For \cite[(5.11)]{Ma95} order the $+$ rows
first, followed by the $-$ rows in the same order of residues.
Permute the parameters with the rows before choosing the row
lengths, so the two rows with $\delta_i=1$ have indices $0,h$.
Taking all rows of length $N$ replaces $v_i$ by $Q^{\delta_i}v_i$.

To verify the change, let $\beta_{ab}$ and $\beta^0_{ab}$ be
the beta numbers on runner $a$ for the multipartition and the
empty multipartition, with the same row lengths. In the products
in \cite[(2.19) and (5.11)]{Ma95} and the reciprocal of the Schur
element in \cite[Theorem~2.9]{CJ12}, divide the part involving
the beta numbers by its value for the empty multipartition.
For the empty multipartition the products, before multiplication
by the factor for the stabiliser in \cite[(5.11)]{Ma95}, give $1$.
Indeed, write $L_i$ for the length of row $i$, with indices
starting at $0$. For each entry $a$ in that row, every row $j$
contains $0,\ldots,a-1$, since the lengths differ by at most $1$.
Thus the differences between levels $a>b$ give exactly the
factors in the denominator $Q^{a-b}v_i-v_j$ after removing the powers
of $Q$ and reversing differences where necessary. There are
$\sum_i i\binom{L_i}{2}$ reversals. If $M_b$ counts all entries
at levels at least $b$, the exponent of $Q$ removed from all
differences is $\sum_{b\ge1}\binom{M_b}{2}$, since each pair
contributes its smaller level. At equal levels the remaining
factors are $(v_i-v_j)^{\min(L_i,L_j)}$ for $i<j$. These signs,
powers and factors cancel those in the formulae. Thus all factors
independent of the entries and of $r$ cancel.
Adding a zero to row $i$ increases its previous entries by $1$.
Divide $v_i$ by $Q$ to preserve the values $Q^{\beta_{ab}}v_a$
for the existing entries. The ratio of the two Vandermonde
determinants is multiplied by
\[
 A_i=\prod_{a,b}
          \frac{Q^{\beta_{ab}+1}v_a-v_i}
               {Q^{\beta^0_{ab}+1}v_a-v_i},
\]
where the parameters on the right are the old ones. In the
denominator take the corresponding ratio of the products of
$Q^k v_a-v_j$ for $1\le k\le\beta_{ab}$ and
$1\le k\le\beta^0_{ab}$. For $j\ne i$ it is unchanged.
For $j=i$ the successive factors telescope. The multiplier is
$Q^{-r}A_i$ since $\sum_{a,b}(\beta_{ab}-\beta^0_{ab})=r$.
The extra $Q^{-r}$ cancels the change in $(\prod_a v_a)^r$.
Since $N\ge r$, a row of length $N+1$ starts with $0$ when the
entries are written in increasing order. Thus one can undo the
shift on each row with $\delta_i=1$.
For $G(2h,2,r)$ perform this calculation as an identity in
independent variables and impose the opposite pairs of parameters
after undoing both shifts. Removing the common factor $Q^{-N}$
gives the $c_i$ up to scale.
By \cite[Lemma~5.10 and Theorem~5.12]{Ma95}, for $G(2h,2,r)$
the reciprocal of each Schur element is that for a simple module
of the larger algebra lying over the given module, multiplied
by $2$ and divided by the order of the stabiliser of its
multipartition. This accounts for both constituents when the
multipartition is fixed.

To fix the signs specialise at $\zeta$. Cancel the common
factor from the connected centre of $\mathbf{G}$ in the two order
polynomials. In the adjoint group the multiplicity of $\zeta$ in
$|G|_{x'}$ is $\dim V$ by the formula for the degrees of the basic
invariants. The connected centre of the image of $\mathbf{L}_I$
already accounts for this multiplicity in $|L|_{x'}$, and the
quotient is a polynomial up to sign since it gives the degree
of $R$. Thus $P(\zeta)\ne0$.
The trace becomes the coefficient of the identity in the
group algebra, so that $s_\lambda(\zeta)^{-1}=f_\lambda/|W(V)|$.
Taking degrees in the decomposition of $R$, dividing by $P$ and evaluating at
$\zeta$ gives $1$ as a sum of the numbers
$f_\lambda^2/|W(V)|$ with signs. The sum with all signs positive is $1$.
Consequently all the signs in this last sum are positive.
\end{proof}

\begin{lemma}\label{bdm:signlemma}
Let $e\ge1$ be an integer, let $y_1,\ldots,y_e$ be distinct nonzero
complex numbers and let $w_1,\ldots,w_e$ be nonzero complex numbers.
Suppose that $\lambda_i=\pm y_i$ and that
\[
 \sum_i w_i y_i^j=\sum_i w_i\lambda_i^j=0\qquad(0<j<e).
\]
For $\sigma=\pm1$ let $I_\sigma=\{i:\lambda_i=\sigma y_i\}$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $|I_\sigma|\le e/2$, then $I_\sigma$ is a disjoint
union of pairs $\{i,j\}$ with $y_i=-y_j$ and $w_i=w_j$.
\item If $i\in I_1$ and $-y_i$ does not occur among the $y_j$,
then $|I_{-1}|<e/2$ and the multisets of pairs $(w_j,\lambda_j)$
and $(w_j,y_j)$ coincide.
\end{enumerate}
\end{lemma}

\begin{proof}
By addition and subtraction, the two sums vanish separately
on each $I_\sigma$ for every odd $j$ with $0<j<e$. A set $I_\sigma$
of size at most $\lfloor e/2\rfloor$ therefore gives at least as many
equations as there are distinct squares of its entries.
The Vandermonde matrix in these squares implies that for each
square the sum of the corresponding $w_i y_i$ is zero. Thus
both opposite values must occur with equal weight. Hence a set
$I_\sigma$ containing an index $i$ for which $-y_i$ is absent has
size greater than $e/2$. Changing the signs on $I_{-\sigma}$
only interchanges the two entries of each pair.
\end{proof}

\begin{proposition}\label{bdm:classicalparameters}
Let $\mathbf{G}$ have type $\mathsf{A}$, ${}^2\mathsf{A}$, $\mathsf{B}$, $\mathsf{C}$, $\mathsf{D}$ or ${}^2\mathsf{D}$
with $F$ a Frobenius endomorphism. Let $\mathbf{b}\phi$ be
non-extendable and $(d,2k)$-periodic with $\gcd(k,d)=1$.
Let $\mathcal{H}$ have parameters \eqref{bdm:quadclass},
\eqref{bdm:diagclass} or \eqref{bdm:diagD} on the respective
orbits of hyperplanes. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The minimal polynomial of each braid reflection on
cohomology has distinct roots. They are precisely the
corresponding parameters at $x=q$, and the action factors through
$\mathcal{H}_q$.
\item If the $\zeta$-rank is $1$, then the alternating trace is
$P(q)\tau$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemmas~\ref{bdm:flatrotation} and~\ref{bdm:localnorm} and
disjointness, it suffices to work in the Levi subgroup associated with
a reflecting hyperplane. When the reflection interchanges two
coordinates, the corresponding cycles of coordinates on the
hyperplane agree up to a root of unity. The roots vanishing
on the hyperplane but not on $V$ form $h$ pairs of opposite
roots, one for each pair of corresponding coordinates.
These roots form a subsystem of type $\mathsf{A}_1^h$, with the factors
permuted cyclically. On each component the $h$th power of $w\phi$ acts on the line
of roots with sign $\zeta^h=s$. In type $\mathsf{A}$ this equality follows from
$(\epsilon\zeta)^h=1$. Induction from the corresponding
torus gives $1+s\operatorname{St}$, where the Steinberg character
$\operatorname{St}$ has degree polynomial $x^h$. Dividing $1,sx^h$ by
$1+sx^h$ gives the reciprocals of the two Schur elements.
For a coordinate hyperplane only the chosen cycle and the
remaining $u$ coordinates are needed. In type $\mathsf{D}$ each deletion of another
cycle multiplies the total sign by $s$, so $\eta_0$ stays the same.
For an irreducible subsystem apply Proposition~\ref{bdm:classdegrees}
in $\zeta$-rank $1$. For type $\mathsf{D}_2$,
$(h,u)=(1,1)$ or $(2,0)$ and the sign on these two
coordinates is $-1$. Thus the isogeny interchanges the
two factors of type $\mathsf{A}_1$. On one factor use $x^2$ and
$\zeta^2$ in place of $x$ and $\zeta$. Thus induction gives
$1+\zeta^2\operatorname{St}$ with $\operatorname{St}$ of degree
$x^2$, and the two parameters $x^2,-\zeta^2$ give the required
Schur elements also in this case.

Let $T$ be the braid reflection and $e$ the order of
its image in the reflection group. Write $y_i=\pm x^{a_i}$
for the parameters. If $N$ is the number of positive roots
of this Levi subgroup which do not vanish on $V$, then
\[
          \sum_i a_i=N,\qquad \max_i a_i=2N/e.
\]
For a coordinate hyperplane in type $\mathsf{A}$, in type $\mathsf{B}$ or $\mathsf{C}$,
in type $\mathsf{D}$ with $u>0$ and in type $\mathsf{D}$ with $u=0$, respectively,
$e$ equals $h,2h,2h,h$ and $2N/e$ equals
$h-1+2u,h+2u,h+2u-1,2h-2$. The sums follow from
\eqref{bdm:runners}--\eqref{bdm:diagD}.
The trivial character corresponds to the unique largest exponent.
For a transposition this follows from the degrees $1,sx^h$ above.
For a coordinate hyperplane, if $u>0$, move the bead $u$ to $u+h$,
changing rows for symbols when $s=-1$. This gives the partition
or symbol of the trivial character. In types $\mathsf{B},\mathsf{C}$ with $u=0$
move the bead $0$ to $h$ by the same rule. In the remaining
cases the core has no beads. First place a bead at position $0$
on each runner. Moving the bead on a runner of residue $h-1$
gives the trivial character, up to interchange of the rows
in the even orthogonal case.

In $\zeta$-rank $1$ the reciprocal of the Schur element for $y_i$ is
\[
 w_i=\prod_{j\ne i}\frac{y_j}{y_j-y_i}
\]
by interpolation at $0$. Write $\nu(f)=\operatorname{ord}_0(f)+\deg(f)$
for the sum of the valuation and degree of a nonzero rational
function $f$.
The order formula gives $\nu(P)=N$. Since
$\nu(y_j-y_i)=a_i+a_j$ even when $a_i=a_j$, the product gives
$\nu(w_i)=\sum_{j\ne i}(a_j-a_i)=N-ea_i$. Thus
$\nu(\operatorname{Deg}\rho_i)=2N-ea_i$ for the corresponding
unipotent character $\rho_i$. Let $\lambda_i$ be the eigenvalue of
$T$ on its multiplicity space. Let $F$ now denote the isogeny
of the Levi subgroup. Take a sufficiently large multiple $b$
of $d$, $e$ and a positive integer $\delta$ for which $F^\delta$
is a split Frobenius endomorphism. With $l_0=\operatorname{lcm}(d,e)$,
Proposition~\ref{bdm:scalartrace} gives $T^{kl_0/d}=(F^{l_0/e})^*$.
Raising both sides to the power $be/l_0$ gives $T^{keb/d}=(F^b)^*$.
As in the proof of Proposition~\ref{bdm:cyclic}, compare
the coefficient of $\rho_i(g)$ in the fixed point formula
of \cite[Proposition~9.4]{ar11104863} with that in the alternating
trace of $g^{-1}(F^b)^*$. Here $\rho_i$ has rational values by
\cite[Corollary~1.12 and Section~1.13]{Lu02} and is therefore
self-dual. Indeed, as at the beginning of
Section~\ref{bdm:parameters}, one can pass to the adjoint group
and use the corresponding power of $F$ on one simple factor of
each orbit. Since the multiplicity space has dimension $1$, the
eigenvalue of $(F^b)^*$ has absolute value
$q^{bk(2N-\nu(\operatorname{Deg}\rho_i))/d}$.
Thus $|\lambda_i|=q^{a_i}$.

Apply Lemma~\ref{bdm:rational} for each group element and
use orthogonality of characters to obtain
$\lambda_i\in\mathbb{Q}$. Indeed the coefficient of $\rho_i$ in the
alternating trace is $\lambda_i$ up to sign. This uses only the
rationality of the character values. Thus $\lambda_i=\pm y_i(q)$.

The eigenvalue on the trivial character is positive by
Proposition~\ref{bdm:cyclic}.

For $0<j<e$,
\[
 \sum_i w_i(q)\lambda_i^j=0=\sum_i w_i(q)y_i(q)^j
\]
by Proposition~\ref{bdm:scalartrace} and \eqref{bdm:classdegree}
for the first sum and by interpolation for the second.
The parameter of largest absolute value is unique and positive.
By Lemma~\ref{bdm:signlemma} the sign changes only interchange
opposite parameters of equal weight. This proves the formula for
the minimal polynomial and the trace in $\zeta$-rank $1$.
By Proposition~\ref{bdm:localinduction} this gives the same minimal
polynomial on the cohomology of $X$.
\end{proof}
\endgroup
\begingroup
\subsection{Exceptional groups in $\zeta$-rank $1$}
\label{bdm:excsection}

The calculation includes triality and the Suzuki and Ree groups. For the Suzuki
and Ree groups $q^2$ is an odd power of the defining prime. Let
$\zeta=\exp(2\pi i k/d)$ with $(k,d)=1$, and use the indeterminate
$x$ with value $q$. Fractional powers at $q$ are positive and at
$\zeta$ take $x^{1/2}=\exp(\pi i k/d)$.

As for classical groups, write $G=\Gamma$ and $L=\mathbf{L}_I^{F_I}$.
Let $e$ be the order of the relative Weyl group and $\delta$ the order
of the diagram automorphism. Let $D$ be twice the number of positive roots of $\mathbf{G}$
which are not roots of $\mathbf{L}_I$. It suffices to pass to the adjoint
group. Let $h=D/e$ and $m=e\delta/d$.
By~\cite[Section~10.2, pp.~67 and~69--71]{ar11104863} this gives
the triples $(d,e,D)$ in Table~\ref{bdm:exrows}. For the dihedral
groups $\mathsf{I}_2(n)$ the degrees are $2,n$. The graph automorphism
interchanging the two generators acts by $1,-1$ on generators
of these degrees.
\begin{table}[htbp]
\caption{The triples $(d,e,D)$ for $e>2$ and $m=1,2$}
\label{bdm:exrows}
\centering
$
\begin{array}{c|l|l}
 &m=1&m=2\\ \hline
 {}^2\mathsf{B}_2 &(8,4,8)&\\
 {}^2\mathsf{G}_2 &(12,6,12)&\\
 {}^2\mathsf{F}_4 &(12,6,48),(24,12,48)&\\
 \mathsf{G}_2 &(6,6,12)&(3,6,12)\\
 {}^3\mathsf{D}_4 &(12,4,24)&\\
 \mathsf{F}_4 &(8,8,48),(12,12,48)&\\
 \mathsf{E}_6 &(5,5,70),(8,8,72),(9,9,72),(12,12,72)&\\
 {}^2\mathsf{E}_6 &(10,5,70),(18,9,72)&(8,8,72),(12,12,72)\\
 \mathsf{E}_7 &(8,8,120),(10,10,120),(12,12,120)&(5,10,120)\\
     &(14,14,126),(18,18,126)&(7,14,126),(9,18,126)\\
 \mathsf{E}_8 &(14,14,238),(18,18,234)&(7,14,238),(9,18,234)\\
     &(20,20,240),(24,24,240),(30,30,240)&(15,30,240)
\end{array}
$
\end{table}
For $ {}^2\mathsf{G}_2$ there is also $(4,6,12)$ with $m=3$.
For $ {}^2\mathsf{B}_2$ and $ {}^2\mathsf{G}_2$ at $d=1,2$, $e=2$.
This exhausts the exceptional types in $\zeta$-rank $1$.

\paragraph{The parameters and the degrees.}
Write $D_i(x)$ for the generic degree of a unipotent character
$\rho_i$ and $\omega_i$ for the root of unity attached to $\rho_i$
in \cite[Corollary~7.31]{ar11104863}. Thus the term involving
$\rho_i(g)$ in the formula for the number of fixed points of
$gF^{n\delta}$ has a factor $\omega_i^n$.
Let $s_i=(D-\operatorname{ord}_0 D_i-\deg D_i)/e$.
For $e>2$ take the indices $i$ with $D_i(\zeta)=\pm1$. Write
$\varepsilon_i=D_i(\zeta)$ and $w_i(x)=\varepsilon_iD_i(x)$.
For these indices define the parameters
$y_i=\xi_i x^{s_i}$ as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $m=1$, take $\xi_i=\omega_i^u$ with
$ku\equiv 1\bmod\operatorname{ord}(\omega_i)$. This congruence
has a solution in all these rows.
\item For $m=2$, take the list for $k=1$ in the column $m=1$
at $2d$ in the same type, except that for $ {}^2\mathsf{E}_6$ one takes
$\mathsf{E}_6$ at $d$. Replace $x$ by $-x$, using
$(-x)^{1/2}=\sqrt{-1}\,x^{1/2}$, and multiply all parameters
by $(-1)^h$. The corresponding weights are the original $w_j(-x)$.
\item For $m=3$, let $\alpha=\exp(2\pi i/12)$. Use
\[
 x^2,\quad 1,\quad \alpha^{\pm1}x,\quad\alpha^{\pm5}x .
\]
The respective weights are $1,-x^6,H_+, -H_-$, with the last
two taken twice, where
\[
 H_\pm(x)=\frac{x(x^2-1)}2
             \left(\frac{x^2+1}{\sqrt3}\pm x\right).
\]
\end{enumerate}
For $e=2$ the list is $x^h,-1$ with weights $1,x^h$.

\begin{proposition}\label{bdm:excparameters}
Let $\mathbf{G}$ be an exceptional group of $\zeta$-rank $1$,
including the cases of triality and the Suzuki and Ree groups.
Let $\mathbf{b}\phi$ be non-extendable and $(d,2k)$-periodic
with $\gcd(k,d)=1$. Let $P(x)$ be the degree polynomial of $R_L^G(1)$, including
the sign. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The minimal polynomial of the braid reflection on
cohomology is $\prod_i(t-y_i(q))$.
\item At $x=\zeta$ the parameters specialise to the $e$th roots of
unity, each once. For fixed $\phi$ the multiset of
monomials depends on $k$ only through $\zeta$.
\item The alternating trace is $P(q)$ times the canonical trace.
\end{enumerate}
\end{proposition}

\begin{proof}
First determine the degrees and their signs. Apply
Lemma~\ref{bdm:localnorm}\textup{(ii)} to the hyperplane $0$
and use disjointness to obtain exactly $e$ distinct constituents with coefficients $\pm1$. Their degree
polynomials with these signs sum to $P(x)$. Indeed,
\[
 R_L^G(1)=\frac{1}{|W_I|}\sum_{a\in W_I}R_{\mathbf{T}_{aw}}^{\mathbf{G}}(1)
\]
by transitivity of Deligne--Lusztig induction and the formula
for the trivial character of $L$. For $v\in W$ let
\[
 Q_v(x)=(-1)^{\ell(v)}
          \frac{|G|_{x'}}{\det(x\,\mathrm{id}-v\phi)} .
\]
This is the degree polynomial of $R_{\mathbf{T}_v}^{\mathbf{G}}(1)$
by~\cite[1.6.1(b), 1.6.19 and Example~2.3.22(b)]{GM20}.
Indeed, let $q\psi$ be the action of $F$ by pullback on the
real vector space spanned by the character lattice. Then $\psi^{-1}$ acts as $\phi$ on the
reflection representation, since it has finite order, preserves
the fundamental chamber and induces $\phi$ on the simple reflections.
The denominator can equivalently be written using $(v\phi)^{-1}$
since $v\phi$ has finite order and is defined over $\mathbb{R}$.
The sign is $\varepsilon_G\varepsilon_{\mathbf{T}_v}$.
By the formula for the degree of the uniform projection
in~\cite[(1.31)]{BMM93} and~\cite[Definition~2.3.25]{GM20},
multiply the scalar products with
$R_{\mathbf{T}_v}^{\mathbf{G}}(1)$ by $Q_v(x)$ and average over
$v\in W$. Applying the scalar product formula in~\cite[Example~2.3.22(a)]{GM20} to this average gives
\[
 P(x)=\frac1{|W_I|}\sum_{a\in W_I}Q_{aw}(x).
\]
The same calculation for the trivial character of $G$ gives
$\sum_{v\in W}Q_v(x)=|W|$ by \cite[Example~2.3.23]{GM20}.
For the Suzuki and Ree groups the same formulae hold by
\cite[Theorem~2.4.1 and Remark~2.4.2(a)]{GM20}. The constant
term of each $Q_v$ is $1$ since
$\det(-v\phi)=(-1)^{\ell(v)}\det(-\phi)$ and the constant
term of $|G|_{x'}$ is $\det(-\phi)$ by
\cite[Theorem~1.6.5]{GM20}.

Suppose $e>2$. Let $\mathcal{A}$ be the set of $v\in W$ such
that $v\phi$ has eigenvalue $\zeta$. The elements of
$\mathcal{A}\phi$ form the disjoint union of the distinct
$W$-conjugates of $W_Iw\phi$. Indeed, the $\zeta$-eigenspaces
are lines conjugate under $W$ by the proof of
\eqref{bdm:regular-locus}, and the elements acting on $V$ by
$\zeta$ form precisely $W_Iw\phi$. Thus
\[
 |\mathcal{A}|=|W:\Norm_W(V)|\,|W_I|=|W|/e .
\]
Each conjugate gives the same average $P(x)$. For
$v\notin\mathcal{A}$, $Q_v(\zeta)=0$, since
$\det(x\,\mathrm{id}-w\phi)$ divides $|G|_{x'}$ and vanishes at
$\zeta$, whereas $\det(\zeta\,\mathrm{id}-v\phi)\ne0$. Consequently
\[
 |\mathcal{A}|P(\zeta)=\sum_{v\in W}Q_v(\zeta)=|W|.
\]
For a suitable conjugate $z$ of $\zeta$ over the field generated
by the coefficients of the $D_i$,
\[
 P(z)=e,\qquad |D_i(z)|\le1
            \quad\text{for every unipotent character }i .
\]
In the Suzuki and Ree cases the coefficients belong to
$\mathbb{Q}(\sqrt2)$ or $\mathbb{Q}(\sqrt3)$ and the choice is
$z=\zeta$. In the other cases the coefficients are rational.
For these cases take $z=\exp(2\pi i j/d)$, where $j=2$ for
$(\mathsf{E}_7,5)$, $j=4$ for $(\mathsf{E}_8,9)$ and $j=1$ otherwise.
The values of $|D_i(z)|^2$ are $0$ or $1$, with the additional
possibility
\[
 2+(-1)^{d+1}(z+z^{-1})
 \quad\text{for }(\mathsf{E}_7,5),(\mathsf{E}_7,10),(\mathsf{E}_8,9),(\mathsf{E}_8,18).
\]
This is less than $1$ for the specified $z$. Exactly $e$
polynomials $D_i$ have value $\pm1$ at $z$. As the sum of the
$e$ terms in $P(z)$ equals $e$, each term must be $1$. Thus
these are exactly the constituents, with signs $D_i(z)$. Since $z$ is
conjugate to $\zeta$, this is equivalent to $D_i(\zeta)=\pm1$
with the same sign.

For these evaluations and the following calculations use the unipotent degrees
and roots of unity $\omega_i$ in
\textsf{Chevie.jl}~$0.1.14$~\cite{ChevieJL}. The calculation uses only the
pairs $(D_i,\omega_i)$ with their multiplicities. Replacing all
$\omega_i$ by their inverses gives the same multiset of pairs,
as one can check in these lists.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Evaluate the degree polynomials at $z$ in
$\mathbb{Q}(\zeta_N)$, where $N=\operatorname{lcm}(24,d)$, using
$\sqrt2=\zeta_8+\zeta_8^{-1}$ and
$\sqrt3=\zeta_{12}+\zeta_{12}^{-1}$ with
$\zeta_n=\exp(2\pi i/n)$. Multiply by the complex conjugate to
obtain $|D_i(z)|^2$. As a further check, multiply $\sum_i w_i(x)$ by the order polynomial of $L$
with its power of $x$ removed and its constant term normalised
to $1$. This gives the corresponding polynomial for $G$.
For example, for $\mathsf{E}_7$ at $d=8,10,12$ the respective
polynomials for $L$ are
\[
 \Phi_8(x)(1-x^2)(1-x^4),\quad
 \Phi_{10}(x)(1+x)(1-x^2)(1+x^3),\quad
 \Phi_{12}(x)(1-x^6).
\]
\item For $m=2$ choose a bijection $j\mapsto i$ such that
\[
 w_i(x)=w_j(-x),\quad s_i=s_j,\quad
 \xi_i=\exp(\pi i(s_j-h))\omega_j,\quad
 \xi_i^{2k}=\omega_i .
\]
Here $j$ indexes the characters before the substitution and $i$
those after it. A different choice can only permute terms having
the same $w_i,s_i$ and $\omega_i$.
For $m=3$ use $\xi_i^{3k}=\omega_i$ within each pair. In every
case this exhausts the list. The $s_i$ lie in $\frac12\mathbb{Z}_{\ge0}$ and are
integral in the Suzuki and Ree cases, with unique largest value
$h$ at the trivial character, whose parameter is $x^h$.
\item Write $\xi_i=\exp(2\pi i t_i)$. The residues of
$t_i+ks_i/d$ modulo $1$ are $0,1/e,\ldots,(e-1)/e$.
Let $w_{i,u}$ denote the coefficient of $x^u$ in $w_i$.
For $1\le j<e$ and each integer $v$, the sum of
$\xi_i^j w_{i,u}$ over $i,u$ with $2u+2js_i=v$ is zero. Thus
\begin{equation}\label{bdm:exmoments}
              \sum_i w_i(x)y_i(x)^j=0\qquad (0<j<e).
\end{equation}
It suffices to consider $1\le k\le 2d$ prime to $d$.
Indeed the orders of the $\omega_i$ for $m=1$ divide $2d$,
and in the other rows the orders of $\xi_i^m$ divide $2d$.
The multiset of monomials depends only on $\zeta$ for the given
$\phi$. For $m=1$ the only order of $\omega_i$ not dividing $d$
is $4$ at $d=14,18,30$, occurring with both opposite coefficients
$\sqrt{-1},-\sqrt{-1}$ at the same exponent. For $m=2,3$ this follows directly from the lists.
\end{enumerate}

Continue to assume $e>2$. Let $\lambda_i$ denote the eigenvalue of the generator on the
multiplicity space of $\rho_i^\vee$. The contribution of this
character to the degree of $R_L^G(1)$ is $w_i(q)$, since
$R_L^G(1)$ is real-valued by Lemma~\ref{bdm:rational} applied
to the identity braid.
Since $d\mid e\delta$, Proposition~\ref{bdm:scalartrace} gives
$(F^\delta)^*=T^{mk}$, where $T$ is the action of the generator.
The claim is that
\begin{equation}\label{bdm:expower}
            \lambda_i^{mk}=\omega_i q^{mk s_i}=y_i(q)^{mk}.
\end{equation}
Indeed, $F^\delta$ is a split Frobenius endomorphism on the
adjoint group. The flags and their relative positions are
defined over $\mathbb{F}_{q^\delta}$. Thus, as in the proof
of Proposition~\ref{bdm:cyclic}, one may take $\Phi=F^\delta$
for the identity braid in Lemma~\ref{bdm:rational}. For all
sufficiently large $n$ this gives
\[
 |\operatorname{Fix}(gF^{n\delta})|
   =\operatorname{str}\bigl(g^{-1}((F^\delta)^*)^n\bigr).
\]
Compare the coefficient of $\rho_i(g)$ on the right with that
in the fixed point formula of \cite[Proposition~9.4]{ar11104863}.
Since $\rho_i^\vee(g^{-1})=\rho_i(g)$, this gives
$\varepsilon_i(\omega_i q^{mk s_i})^n
=\varepsilon_i\lambda_i^{mkn}$.
Taking the quotient for successive $n$ proves the first equality.
The second follows from the choice of the $\xi_i$.
By~\eqref{bdm:expower} all $\lambda_i$ are algebraic.
The Galois group over $\mathbb{Q}$ permutes the pairs
$(w_i(q),\lambda_i)$. Indeed, for every $j\geq 0$ the sum
$\sum_i w_i(q)\lambda_i^j$ is rational by
Lemma~\ref{bdm:rational}. These sums determine the pairs
by the Vandermonde determinant on the union of the two sets of
eigenvalues before and after conjugation, since the $\lambda_i$
are distinct and the $w_i(q)$ are nonzero integers. In particular,
if the pair $(w_i(q),\lambda_i^{mk})$ occurs only once, then
\[
             \lambda_i\in\mathbb{Q}(\lambda_i^{mk}).
\]

Consider first the cases other than the Suzuki and Ree groups,
and suppose that $s_i$ is integral. The pair
$(w_i(q),\lambda_i^{mk})$ occurs only once. Indeed, take two
distinct indices with the same $s_i,\omega_i,\varepsilon_i$.
Subtract the degree polynomials, clear denominators, divide by
the content and remove the largest power of $x$ dividing the
polynomial. The constant term is then $\pm1$, so there is no
integer root $q>1$. The numbers of pairs
of indices are $3$ for $({}^2\mathsf{E}_6,12)$, $1,4,4$ for $\mathsf{E}_7$ at
$d=5,7,9$ and $3,5$ for $\mathsf{E}_8$ at $d=9,15$, respectively.
There are none elsewhere. Thus $\lambda_i/q^{s_i}\in\mathbb{Q}(\omega_i)$.
The root of unity $\xi_i$ belongs to the same field. Indeed, for
$m=2$ its order divides twice the order of $\omega_i$, which
in those rows is odd. In all cases $k$ is prime to
$\operatorname{ord}(\omega_i)$. The roots of unity in this
field have order dividing
$\operatorname{lcm}(2,\operatorname{ord}(\omega_i))$, so
\eqref{bdm:expower} gives $\lambda_i=\pm y_i(q)$.

Table~\ref{bdm:fractions23} gives all $s_i\notin\mathbb{Z}$.
Each exponent occurs twice for each indicated $d$.
\begin{table}[htbp]
\caption{The exponents $s_i\notin\mathbb{Z}$ and the signs $\varepsilon_i$}
\label{bdm:fractions23}
\centering
$
\begin{array}{c|c|c|c}
 &d&s_i&\varepsilon_i\\ \hline
 \mathsf{E}_7&7,14&9/2&+\\
 \mathsf{E}_7&9,18&7/2&-\\
 \mathsf{E}_8&7,14&19/2&+\\
 \mathsf{E}_8&9&11/2&+\\
 \mathsf{E}_8&18&11/2&-\\
 \mathsf{E}_8&15&7/2,9/2&-\\
 \mathsf{E}_8&30&7/2,9/2&+,-
\end{array}
$
\end{table}
Their $\xi_i^2$ are all $-1$ for $m=1$ and all $1$ for $m=2$.
For $(\mathsf{E}_8,30)$ each pair $(s_i,\omega_i)$ with $s_i$ nonintegral
occurs once, with $\omega_i=\pm\sqrt{-1}$. Since $k$ is odd,
both $\lambda_i$ and $y_i(q)$ belong to
$\mathbb{Q}(\lambda_i^k)=\mathbb{Q}(\sqrt{-q})$.
The order of the group of roots of unity in this field divides
$12$ and $(k,6)=1$, so $\lambda_i=y_i(q)$.

In every other row the signs for nonintegral $s_i$ are all the same.
Compare \eqref{bdm:exmoments} for $j=2$ with
$\sum_i w_i(q)\lambda_i^2=0$ from Proposition~\ref{bdm:scalartrace}.
The contributions for $s_i\in\mathbb{Z}$ cancel. For the remaining
indices the numbers $w_i(q)y_i(q)^2$ are positive real multiples of one another and by
\eqref{bdm:expower}, $|\lambda_i|=|y_i(q)|$. Equality in the triangle inequality now
gives $\lambda_i^2=y_i(q)^2$ term by term.

In the Suzuki and Ree cases with $m=1$ the pairs $(s_i,\omega_i)$
are distinct. For even $s_i$, $q^{s_i}\in\mathbb{Q}$ and hence
$\lambda_i/q^{s_i}\in\mathbb{Q}(\omega_i)$. Since $k$ is odd and
prime to the order of $\omega_i$, the $k$th power determines this
root of unity. For odd $s_i$ the fields
$\mathbb{Q}(\lambda_i^k)$ are $\mathbb{Q}(\sqrt{-1})$ for
$ {}^2\mathsf{B}_2$ and $ {}^2\mathsf{F}_4$, and $\mathbb{Q}(\sqrt{-3})$ for
$ {}^2\mathsf{G}_2$. Indeed the roots of unity $\omega_i$ then have order $8$
in the first two types, and $4$ or $12$ in the third. In each
case $y_i(q)$ lies in the same field and $k$ is prime to its
number of roots of unity. This gives $\lambda_i=y_i(q)$.

For $({}^2\mathsf{G}_2,4)$ the two distinct positive numbers $H_\pm(q)$
give weights of opposite sign. In either pair
$\lambda_i^{3k}=\pm\sqrt{-1}\,q^{3k}$ with one of each sign. Thus
$\lambda_i\in\mathbb{Q}(\sqrt{-3})$ and the two eigenvalues are
conjugate. Dividing by $\sqrt{-1}\,q$ gives $6$th roots of unity,
so the sum $B_\pm$ in each pair is $0$ or $\pm\sqrt3 q$. On the two
remaining entries \eqref{bdm:expower} and rationality give $q^2,1$
since $3k$ is odd. The equality $\sum_i w_i(q)\lambda_i=0$ gives
\[
 H_+(q) B_+ - H_-(q) B_-
     =q^6-q^2=\sqrt3 q\bigl(H_+(q)+H_-(q)\bigr).
\]
Both terms attain their maxima, so $B_\pm=\pm\sqrt3 q$.
This works also at $q=\sqrt3$.

It remains to consider $e=2$ for $ {}^2\mathsf{B}_2$ and $ {}^2\mathsf{G}_2$
at $d=1,2$. The automorphism $\phi$ has eigenvalues $1,-1$,
and neither eigenspace is a reflecting hyperplane. Hence in both cases it is possible to take
$w=1$ and $W_I=1$. The torus has order polynomial $x^2-1$,
so $P(x)=1+x^h$ with $h=4$ or $6$, respectively.
The two constituents are the trivial and Steinberg characters
by the expansion over maximal tori and
\cite[Example~2.3.23]{GM20}. The comparison of coefficients
above, applied to the trivial character with $D_i=1$ and
$\omega_i=1$, gives the absolute value $q^h$ for its eigenvalue.
The eigenvalue is positive by Proposition~\ref{bdm:cyclic},
so $\operatorname{str}(T)=0$ gives $-1$ on the Steinberg character.

When only signs remain, the unique parameter of largest absolute
value belongs to the trivial character and its sign is positive
by Proposition~\ref{bdm:cyclic}. Thus \eqref{bdm:exmoments} and
Proposition~\ref{bdm:scalartrace} give the two equalities in
Lemma~\ref{bdm:signlemma}. Hence by part~\textup{(ii)} of the lemma
the asserted minimal polynomial follows. The alternating trace divided by $P(q)$
takes value $1$ at the identity and vanishes on the first $e-1$
positive powers of the generator. These values determine the
canonical trace of the Hecke algebra of the cyclic group.
\end{proof}

\paragraph{Normalisation of the parameters.}
For Coxeter elements at $k=1$ the parameters are the eigenvalues
of $F^\delta$ computed by Lusztig~\cite[(7.3)]{Lu76}.
For the other cases tabulated by Brou\'e and Malle~\cite[Remark~2.7
and Table~8.1]{BrMa93} take the row for the trivial character of
the Levi subgroup and include the omitted parameter $1$.
At $k=1$ the eigenvalues on cohomology are obtained by multiplying
all the parameters by
$x^2$ for $(\mathsf{E}_6,5),(\mathsf{E}_7,12),(\mathsf{E}_8,14)$, and $x^3$ for
$(\mathsf{E}_7,8),(\mathsf{E}_7,10),(\mathsf{E}_8,18)$. In the other rows of the table no rescaling is needed. This follows by ordering the parameters by exponent.
For the remaining twists substitute $-x$ for $x$ and normalise
the coefficient of the highest power to $1$. For the Coxeter
tori of the Suzuki and Ree groups at other primitive roots
use the appropriate conjugate over $\mathbb{Q}$ as in the case
$m=1$. In particular the two parameters of degree $1$ for
$ {}^2\mathsf{B}_2$ are $\zeta_8^{\pm3u}x$, where $uk\equiv1\bmod 8$.
Multiplying all parameters by the same nonzero scalar preserves
the Schur elements. For a cyclic group their reciprocals are
\[
                  \prod_{j\ne i} \frac{y_j}{y_j-y_i}
                    =\frac{w_i(x)}{P(x)}
\]
by \eqref{bdm:exmoments} and interpolation.
Here let $\Phi$ be the irreducible factor of $x^d-1$ over
$\mathbb{Q}(\operatorname{tr}(w\phi)\mid w\in W)$ that vanishes
at $\zeta$. The full multiplicity of $\Phi$ in the order
polynomial of $L$ occurs in the order polynomial of its centre,
so $(L,1)$ is $\Phi$-cuspidal. For these pairs this gives
the equality of multisets of degrees up to sign in
\cite[Theorem~2.1(b)(2)]{Ma26}.
\endgroup
\subsection{The canonical symmetrising trace}

Let $x$ be an indeterminate representing $q$. Write $x=y^a$,
where $a$ is a common multiple of the denominators of the
exponents in the parameters. Thus the parameters are monomials
in $y$ with roots of unity as coefficients.
At $y=\eta=\exp(2\pi\sqrt{-1}\,k/(ad))$ the relations specialise
to those of the group algebra.
Write $A=\overline{\mathbb{Q}}[y,y^{-1}]$, $K=\overline{\mathbb{Q}}(y)$
and let $\mathcal{H}$ be the resulting algebra over $A$, with $T_u$
the image of a braid $u$. Write $\pi_C$ for the full twist of $C$ given by one positive turn and $T=T_{\pi_C}$.

By \cite[Section~2.2, after Conjecture~2.3, and Theorem~1.3]{CCPP26}
the generic Hecke algebra is free of rank $|C|$. By
\cite[Theorem~1.2]{CCPP26} it has a canonical symmetrising trace
in the sense of \cite[Conjecture~2.5]{CCPP26}. First extend
scalars from the ring of coefficients of the defining polynomials
to the Laurent polynomial ring in their roots, as in
\cite[Section~2.1, after (2.3)]{CCPP26}. On specialising to $A$
the algebra remains free of rank $|C|$, and the bilinear form
$(h,h')\mapsto\tau(hh')$ for the resulting trace $\tau$ remains
perfect. The trace
$\tau$ specialises at $\eta$ to the coefficient of the identity
in the group algebra and satisfies
\begin{equation}\label{bdm:inversion}
 \tau(T_{u^{-1}})^*=\frac{\tau(T_u T)}{\tau(T)},
 \qquad f^*(y)=\overline f(y^{-1}),
\end{equation}
where the bar conjugates the coefficients. Indeed $*$ inverts every
parameter. Before specialisation, the inversion formula gives
$\tau(T)\mid\tau(T_uT)$ for every $u$. The $T_uT$ span the
algebra since $T$ is invertible. If a maximal ideal contained
$\tau(T)$, the form induced by $\tau$ modulo that ideal would
vanish, contrary to perfection. Thus $\tau(T)$ is a unit.
Taking $u=1$ gives $\tau(1)=1$.

Since the group algebra at $\eta$ is semisimple in characteristic
$0$, the form $(h,h')\mapsto\operatorname{Tr}(L_{hh'})$, where
$L_h$ denotes left multiplication by $h$, is nondegenerate there.
Its determinant is therefore nonzero over $K$, so the algebra over
$K$ is semisimple.
After increasing $a$ again, all its absolutely irreducible character
values on $\mathcal{H}$ lie in $A$. Indeed the freeness just proved is the
condition in \cite[Assumption~2.3]{Ma99}. By \cite[Theorem~5.2]{Ma99}
the generic algebra splits on adjoining roots of the parameters
to the rational function field over $\overline{\mathbb{Q}}$.
The character values are integral over the
corresponding ring of Laurent polynomials by the characteristic polynomial of
left multiplication. They belong to that ring by normality.
When increasing $a$, choose the corresponding root of $\eta$
from its defining formula. Specialise the roots of the parameters to
products of roots of unity and integral powers of $y$. Since the algebra
over $K$ is semisimple, Tits' deformation theorem gives all its
absolutely irreducible characters by this specialisation,
as in \cite[(2.5) and the following sentence]{Ma99}. Take
these characters over an algebraic closure of $K$. Their values
on $\mathcal{H}$ lie in $A$. The same argument at $y=\eta$ gives
a bijection with $\operatorname{Irr}(C)$.
Write $S_\chi$ for the Schur elements, so that
$\tau=\sum_\chi S_\chi^{-1}\chi$.

\paragraph{Exceptional groups with $\dim V\ge2$.}
For the following calculation write $d$ for the order of $\zeta$. For the exceptional types in
\cite[Section~10.2]{ar11104863} with $\operatorname{rank}(C)\ge2$,
Tables~\ref{bdm:exsmall23} and~\ref{bdm:exlarge23} give the root
systems of the Levi subgroups associated with the reflecting hyperplanes.
The parameters are given up to a common factor on each orbit of
hyperplanes. Write
\[
 B_j(t)=(1,t,\ldots,t^{j-1}),\qquad
 \mathsf{E}^+ = \mathsf{E}_6,\quad \mathsf{E}^- = {}^2\mathsf{E}_6,\qquad
 \mathsf{A}_i^+ = \mathsf{A}_i,\quad \mathsf{A}_i^- = {}^2\mathsf{A}_i .
\]
Write $X[b]$ for a cycle of $b$ factors of type $X$, with the
indicated action on the diagram of a factor under the $b$th power
of the isogeny. Therefore use $x^b$ and $\zeta^b$ in place of
$x$ and $\zeta$. The number before each type counts the hyperplanes
giving that type, summed over all such orbits. As before write
$G=\mathbf{G}^F$, $L=\mathbf{L}_I^{F_I}$ and let $\mathcal{U}$
be the set of constituents of $R_L^G(1)$.

For $d=1,2$, set $\epsilon=\zeta$. Each $\mathsf{A}_1[b]$, including
$\mathsf{A}_1=\mathsf{A}_1[1]$, gives the pair $(1,-(\epsilon x)^b)$.
The factor $ {}^2\mathsf{B}_2$ gives $(1,-x^4)$. Indeed the two eigenvalues
on cohomology are $q^4$ on the trivial representation and $-1$
on the Steinberg representation, by
Proposition~\ref{bdm:excparameters}.
\begin{table}[htbp]
\caption{Levi subgroups for $d=1,2$ and the numbers of constituents}
\label{bdm:exsmall23}
\centering
$\begin{array}{c|c|l|r}
 \text{Type}& C & \text{Levi subgroups}&|\mathcal{U}|\\ \hline
 \mathsf{G}_2&\mathsf{G}_2&6 \mathsf{A}_1 &6\\
 {}^3\mathsf{D}_4&\mathsf{G}_2&3 \mathsf{A}_1,\ 3 \mathsf{A}_1[3]&6\\
 {}^2\mathsf{F}_4&\mathsf{I}_2(8)&4 \mathsf{A}_1[2],\ 4\,{}^2\mathsf{B}_2&7\\
 \mathsf{F}_4&\mathsf{F}_4&24 \mathsf{A}_1&25\\
 \mathsf{E}^\epsilon&\mathsf{E}_6&36 \mathsf{A}_1&25\\
 \mathsf{E}^{-\epsilon}&\mathsf{F}_4&12 \mathsf{A}_1,\ 12 \mathsf{A}_1[2]&25\\
 \mathsf{E}_7&\mathsf{E}_7&63 \mathsf{A}_1&60\\
 \mathsf{E}_8&\mathsf{E}_8&120 \mathsf{A}_1&112
\end{array}
$
\end{table}
Denote each Weyl group in the column for $C$ by its type. For $d=3,5$ in Table~\ref{bdm:exlarge23} take $\epsilon=1$,
and for $d=6,10$ take $\epsilon=-1$. Let $t=\epsilon x$.
For $ {}^2\mathsf{F}_4$ at $d=8$ let $U=(1,-\zeta x,-\zeta^{-1}x,x^2)$.
\begin{table}[htbp]
\caption{Levi subgroups and parameters of the Hecke algebra for $d>2$}
\label{bdm:exlarge23}
\centering\small
$\begin{array}{c|c|c|l|l|r}
 \text{Type}&d&C&\text{Levi subgroups}&\text{Parameters}&|\mathcal{U}|\\ \hline
 {}^3\mathsf{D}_4&3,6&G_4&4 \mathsf{A}_2^\epsilon&B_3(t)&7\\
 {}^2\mathsf{F}_4&4&G_{12}&12 \mathsf{A}_1[2]&(1,x^2)&8\\
 {}^2\mathsf{F}_4&8&G_8&6\,{}^2\mathsf{B}_2&U&16\\
 \mathsf{F}_4&3,6&G_5&8 \mathsf{A}_2^\epsilon&B_3(t)&21\\
 \mathsf{F}_4&4&G_8&6 \mathsf{B}_2&(1,\pm x,x^2)&16\\
 \mathsf{E}^\epsilon&3,6&G_{25}&12 \mathsf{A}_2^\epsilon&B_3(t)&24\\
 \mathsf{E}^{-\epsilon}&3,6&G_5&4 \mathsf{A}_2^\epsilon,\ 4 \mathsf{A}_2[2]
                         &B_3(t),\ B_3(x^2)&21\\
 \mathsf{E}_6&4&G_8&6\,{}^2\mathsf{A}_3&B_4(-x)&16\\
 {}^2\mathsf{E}_6&4&G_8&6 \mathsf{A}_3&B_4(x)&16\\
 \mathsf{E}_7&3,6&G_{26}&12 \mathsf{A}_2^\epsilon,\ 9 \mathsf{A}_1[3]
                         &B_3(t),\ (1,-t^3)&48\\
 \mathsf{E}_7&4&G_8&6({}^2\mathsf{D}_4\times \mathsf{A}_1)&(1,\pm x,-x^4)&16\\
 \mathsf{E}_8&3,6&G_{32}&40 \mathsf{A}_2^\epsilon&B_3(t)&102\\
 \mathsf{E}_8&4&G_{31}&60 \mathsf{A}_1[2]&(1,x^2)&59\\
 \mathsf{E}_8&5,10&G_{16}&12 \mathsf{A}_4^\epsilon&B_5(t)&45\\
 \mathsf{E}_8&8&G_9&6\,{}^2\mathsf{D}_4,\ 12 \mathsf{A}_1[4]&B_4(x^2),\ (1,x^4)&32\\
 \mathsf{E}_8&12&G_{10}&6\,{}^3\mathsf{D}_4,\ 8\,{}^2\mathsf{A}_2[2]
                         &(1,\pm x^3,x^6),\ B_3(-x^2)&48
\end{array}
$
\end{table}

For the calculation of the types in the two tables, choose
$g\in W\phi$ with $\zeta$-eigenspace $V$ of maximal dimension
using the eigenvalues on the reflection representation in
\textsf{Chevie.jl}~$0.1.14$~\cite{ChevieJL}. For each positive root
$\alpha$ form
\[
 p_\alpha=\sum_{j=0}^{|g|-1}\zeta^{-j}g^j\alpha.
\]
When the diagram automorphism interchanges long and short roots,
normalise the roots to have length $1$. For the Hermitian form
extending the $W\phi$-invariant inner product, $p_\alpha$ is $|g|$ times the
orthogonal projection of $\alpha$ onto $V$. Set aside roots with
zero projection and divide each other $p_\alpha$ by its first
nonzero coordinate. Group the roots giving the same vector. Each group
gives one restricted hyperplane. Its roots together with the roots
set aside are precisely the positive roots perpendicular to that
hyperplane. Take the simple roots of this subsystem and multiply
$g$ on the left by the unique element of its Weyl group making
the action preserve these simple roots. Determine the cycles of the
components and the permutation induced on a component by the power
corresponding to the length of its cycle. For $\mathsf{E}_7$ at $d=4$ there
are three roots with zero projection and six groups of $10$ roots
each. In the other cases all $p_\alpha$ are nonzero. For each
order it suffices to take one primitive root from each Galois orbit
over the field of the reflection representation.
Thus for ${}^2\mathsf{F}_4$ at $8$ one takes both $\exp(2\pi i/8)$
and $\exp(6\pi i/8)$, since this field contains $\sqrt{2}$.

By Propositions~\ref{bdm:classicalparameters}
and~\ref{bdm:excparameters}, the parameters are obtained from
the Levi subgroups, using Table~\ref{bdm:exrows} for exceptional
factors of $\zeta$-rank $1$ with $m=1,2$ and $e>2$.
For $\mathsf{E}_7$ at $d=4$ the $\zeta$-eigenspace on the factor $\mathsf{A}_1$
is zero. For $ {}^2\mathsf{D}_4$, $h=u=2$ and the rows are $\{2\},\{0\}$ in
Table~\ref{bdm:rows23}. By \eqref{bdm:runners} and
\eqref{bdm:diagclass} the parameters are $(-x,\pm x^2,x^5)$,
which are those of Table~\ref{bdm:exlarge23} multiplied by $-x$.
For $\mathsf{E}_8$ at $d=8$ the factor $ {}^2\mathsf{D}_4$ has $h=4,u=0$,
so use \eqref{bdm:diagD}. In every other case obtain the
eigenvalues by multiplying the parameters in the table for each
orbit by the sign of the coefficient of the highest power.
This makes the coefficient of the highest power equal to $1$.

These common factors do not change the multiset of Schur elements.
By \cite[Section~3.1, before Example~3.1]{CCPP26} there is a
homomorphism from the braid group to the free abelian group on
the orbits of reflecting hyperplanes which sends each braid
reflection to the basis vector for its orbit.
Thus multiplying all braid reflections for an orbit by the same
unit in $A$ induces an isomorphism of the corresponding algebras.
It preserves the trace. For a real reflection group use the
standard basis. For exceptional complex reflection groups which are not real the trace is the coefficient of the identity in a basis
of lifts of group elements to braids by \cite[Theorems~3.10
and~5.12 and Proposition~6.10]{CCPP26}. Rescaling multiplies each
lift by a unit and fixes the identity.
When two types of Levi subgroup occur for reflections of the
same order, interchanging the two lists of parameters gives
isomorphic algebras.
The diagram can be reversed in $\mathsf{G}_2,\mathsf{F}_4,\mathsf{I}_2(8)$ and the presentation
of $G_5$ has the symmetric relation $stst=tsts$. These symmetries
preserve the full twist, so by uniqueness they
preserve the canonical trace before specialisation and hence also
after specialisation.

\paragraph{The product of the degrees.}
Let $C$ have rank at least $2$. Write $P(x)$ for the degree polynomial
of $R_L^G(1)$, including its sign, and $D_\rho(x)$ for that of
$\rho\in\mathcal{U}$. The proof will use the equality
\begin{equation}\label{bdm:degree-product}
 \prod_{\rho\in\mathcal{U}} D_\rho(x)
       =\pm\prod_\chi \frac{P(x)}{S_\chi}.
\end{equation}
In fact the two lists agree up to signs. For the classical groups
this follows from Proposition~\ref{bdm:classdegrees}.
For the exceptional groups the calculation is given with the
canonical trace, including both choices of the pair
$\{\zeta,\zeta^{-1}\}$ at $d=8$ for $ {}^2\mathsf{F}_4$.
The formula is that of Malle~\cite[Proposition~7.1]{Ma00}
and~\cite[Theorem~2.1(b)(2) and Remark~2.2]{Ma26}.
It remains to check that the symmetrising trace giving this formula
is the canonical one. Use the order of classes and
characters in \textsf{Chevie.jl}~$0.1.14$~\cite{ChevieJL}.
For $\mathsf{E}_7$ at $d=3,6$ use $(1,-t^3)$ for the reflections
of order $2$, as in \cite[Sections~8.3 and~8.8.4]{TX25}.
Let the classes
in $W\phi$ with maximal multiplicity of $\zeta$ have indices
$i$ and sizes $b_i$. For $v\phi$ in class $i$ let
$R_i=R_{T_v}^G(1)$. The multiplicities $m_\rho$ in $R_L^G(1)$
are determined by
\[
 \sum_\rho m_\rho\rho=\frac{\sum_i b_i R_i}{\sum_i b_i}.
\]
Indeed, the elements giving a fixed maximal eigenspace $V$
form the coset $W_Ig$, where $W_I$
fixes $V$ pointwise. All maximal eigenspaces are conjugate.
Averaging over the tori as in the proof of Lemma~\ref{bdm:localnorm}
therefore gives the stated formula. For $\mathsf{E}_7$ at $d=4$ the classes
in \textsf{Chevie.jl}~\cite{ChevieJL} are $9,12,39,42$ with
weights $1,3,1,3$ before normalisation. In every other case there
is only one such class.

Compute $P=\sum_\rho m_\rho D_\rho$ from the unipotent degrees.
Let $M_\rho=\operatorname{sign}(m_\rho)D_\rho$ for $m_\rho\ne0$.
In each case their number is the last entry of the row of the
table and is equal to $|\operatorname{Irr}(C)|$. The claim is that
the $M_\rho$, with repetitions, are the coefficients of $P\tau$
when it is written as a linear combination of the absolutely
irreducible characters of $K\otimes_A\mathcal{H}$.

\paragraph{The cases $d=1,2$.}
Here the canonical trace is the coefficient of the identity in
the standard basis, as in \cite[Section~2.2]{CCPP26}.
First suppose $d=1$. Take $V=E^\phi$,
so $C=W^\phi$ and $R_L^G(1)$ is the permutation character of
$\Gamma$ on the $F$-stable Borel subgroups. For $w\in W^\phi$
let $A_w$ be the matrix with entry $1$ at pairs of flags in
relative position $w$ and zero elsewhere. These matrices form
a basis of the endomorphism algebra of the permutation module
by Lang's theorem, since the intersection of two Borel subgroups
is connected.

The simple reflections of $W^\phi$ are the longest elements
$w_D$ for the orbits $D$ of $\phi$ on $S$. Indeed the chambers
in the fixed space of $\phi$ on the real reflection representation
are the intersections with the
$\phi$-stable chambers, and $w_D$ takes the fundamental chamber
to its neighbour across the wall given by $D$. A reduced word
in these generators gives a product in which the lengths in
$W$ add, since a minimal gallery crosses each restricted
hyperplane at most once. Thus $A_w$ is the corresponding
product of the $A_{w_D}$ by \cite[(1.2.1)--(1.2.2)]{Lu76}.
The flags occurring between the two given flags are unique,
so they too are $F$-stable.

In an $F$-stable parabolic subgroup of type $D$, any two
distinct $F$-stable Borel subgroups are in relative position $w_D$.
Indeed, if $w\ne1$ in $W_D$ is fixed by $\phi$, then
$\{s\in D\mid\ell(sw)<\ell(w)\}$ is nonempty and $\phi$-stable.
It equals $D$, so $w=w_D$. There are $1+q^{\ell(w_D)}$ such Borel subgroups.
To see this, apply the fixed point formula to the flag variety of the Levi subgroup, which is smooth
and projective, as in the proof of
Lemma~\ref{bdm:shifttrace}. In the filtration by Bruhat cells
only the two $F$-stable cells contribute. The degree of $F$ on
the variety is $q^{\ell(w_D)}$, as is seen by taking the
$\delta$th power. Hence $A_{w_D}$ has eigenvalues
$q^{\ell(w_D)}$ and $-1$. The lengths are the exponents in
Table~\ref{bdm:exsmall23}, in particular $2$ and $4$ for
$ {}^2\mathsf{F}_4$. The matrices $-A_{w_D}$ thus satisfy the relations
for the parameters in the table. They generate the endomorphism
algebra since each $A_w$ is, up to sign, a product of them.
Both algebras have dimension $|C|$, so the homomorphism from
the Hecke algebra is an isomorphism.

The ordinary trace on the permutation module divided by $P(q)$
is the canonical trace, since $A_w$ has zero diagonal for $w\ne1$.
Decomposing the module under $\Gamma$ and its endomorphism
algebra gives the coefficients $D_\rho(q)/P(q)$.
The equality of multisets follows over the function field
by specialisation at infinitely many $q$, comparing the
elementary symmetric functions of the coefficients.

For $d=2$ replace $x$ by $-x$ in the corresponding row for $d=1$,
interchanging $\mathsf{E}_6$ and $ {}^2\mathsf{E}_6$. This gives the stated
parameters. The same substitution gives $P$ and the multiset of
the $M_\rho$. Indeed, in each of the eight rows the calculation
of $m_\rho$ above gives the same list of pairs
\[
 \bigl(|m_\rho|,\operatorname{sign}(m_\rho)D_\rho\bigr),
 \qquad m_\rho\ne0,
\]
on making the substitution. This proves the formula also
for $d=2$.

\paragraph{The cases $d>2$ other than $G_{31}$.}
Determine the coefficients of $P\tau$ using one braid above each conjugacy class.
Let $w_j$ be the words for representatives of the conjugacy classes
of $C$ in \textsf{Chevie.jl}~$0.1.14$~\cite{ChevieJL}, with $w_1$
the empty word. Use the same version for the tables and
representations below. Write
\[
 X_{ij}=\chi_i(T_{w_j}).
\]
Here $T_{w_j}$ is the product in the order of the letters of
the word. The matrix $X$ is invertible since it specialises
to the ordinary character table. This gives
\begin{equation}\label{bdm:exceptionaltrace}
  \tau(T_{w_j})=\delta_{1j},\qquad
  \sum_i M_{\rho_i}X_{ij}=P\delta_{1j}
\end{equation}
for an ordering $(\rho_i)$ of $\mathcal{U}$. This proves the
assertion about $P\tau$.

Here are details of the two calculations in~\eqref{bdm:exceptionaltrace}.
For the first use the bases of lifts of the group elements in
\cite[Theorems~3.10 and~5.12 and Proposition~6.10]{CCPP26}.
Starting with the row of the identity, multiply successively by
the matrices of right multiplication by the letters as in
\cite[Section~4.3]{CCPP26} and take the coefficient of the identity.
Treat the coefficients of the defining relations as independent
indeterminates. By homogeneity and \cite[Lemmas~3.3 and~3.6]{CCPP26},
the coefficient of the identity vanishes if and only if it vanishes
on setting $a_{s,0}=1$ for each constant term on the right. For
$G_4,G_5,G_8,G_9,G_{10},G_{12},G_{16},G_{25},G_{26},G_{32}$
the respective numbers of words are
\[
             7,21,16,32,48,8,45,24,48,102.
\]
Only the empty word gives a nonzero coefficient in each list.

For $G_{32}$ the following observations shorten this calculation.
Denote braid generators by their indices. Set $z=(4321)^5$.
This is the central element of the braid group in
\cite[Table~3]{CCPP26}, since the positive lift of the longest
element of $\mathfrak{S}_5$ conjugates $4321$ to $1234$. Then $z^6=\pi_C$.
Write each word as $w z^j$, taking $j$ maximal among such
factorisations of the word.
For $j>3$ it suffices by~\eqref{bdm:inversion} to calculate
the trace of $z^{6-j}w^{-1}$. For $j=3$ the coordinate of
$w$ at coset $239$ is zero, which suffices by the calculation following
\cite[Lemma~6.9]{CCPP26}.

For the second calculation use the Schur elements in
\textsf{Chevie.jl}~\cite{ChevieJL} to order the $M_\rho$. For each successive
value $S$ take from the list of remaining $M_\rho$ one occurrence
with $SM_\rho=P$. This exhausts the list. Multiply the resulting
row by $X$ over $A$, increasing $a$ if necessary. In each case the resulting first entry is
$P$ and the others are zero. Thus using the Schur elements
given in the tables to order the list requires no assumption about
the trace for which they were computed.

For the first nine groups $X$ was computed from the matrices for
the generators given in
\textsf{Chevie.jl}~$0.1.14$~\cite{ChevieJL}, with the parameters of
Table~\ref{bdm:exlarge23}. The calculation verified the braid relations
and the polynomial relation of each generator. After specialisation to the group
algebra, conjugation by the generators confirmed that the words
represent the distinct classes of $C$, each once. For the value
$X_0$ of $X$ at this specialisation and class sizes $b_j$ the result was
\[
 X_0\operatorname{diag}(b_j)\overline{X_0}^{\,\mathrm{t}}=|C|I .
\]
These representations of $C$ are therefore irreducible and pairwise
nonisomorphic. The images of the group elements span the product of
their matrix algebras. Choose $|C|$ of these images forming a basis.
The determinant of their coordinates is nonzero, so the corresponding
braid lifts have linearly independent images over $K$. By freeness
the algebra over $K$ is the product of the matrix algebras.
Multiplication of the matrices gives all $16\,600$ entries in the
character tables of the Hecke algebras for the $21$ lists of
parameters.

\paragraph{The ordinary characters of $G_{31}$ and $G_{32}$.}
The ordinary character tables for $G_{31}$ and $G_{32}$
were checked on the same representatives. Enumerate the conjugates of each
representative under the generators. Check that the classes are
disjoint and exhaust the group, and that the rows are orthonormal
with positive degrees. For $G_{31}$ take the class sums with
indices $57,7,2,18$ and for $G_{32}$ those with indices $94,2,31$
in the order of \textsf{Chevie.jl}~$0.1.14$~\cite{ChevieJL}.
For each of these classes $\mathcal{K}$ and each row $\chi$ the calculation gave
\[
 \sum_{g\in\mathcal{K}}\chi(gv)
    =\frac{|\mathcal{K}|\chi(\mathcal{K})}{\chi(1)}\chi(v)
\]
on every representative $v$, where $\chi(\mathcal{K})$ is the value on
$\mathcal{K}$.
The tuples of eigenvalues are pairwise distinct. Thus the common
eigenspaces on class functions have dimension $1$. Every
irreducible character belongs to one of them by Schur's lemma.
Orthonormality and positivity at the identity now show that the
given rows are exactly the irreducible characters.

\paragraph{The characters for $G_{32}$.}
Write $s_1,\ldots,s_4$ for the standard generators of the braid
group on $5$ strands and use digits for their indices in a word.
Use the parameters $(1,t,t^2)$ of Table~\ref{bdm:exlarge23} and write
$\xi$ for the value of $t$ on specialising to the group algebra.
Let $c=4321$, $b=12432$ and $\Delta=b^2$. The word for $\Delta$
is a reduced expression for the longest element of
$\mathfrak{S}_5$. Thus $\Delta$ is the half
twist, $z=\Delta^2=c^5$ is central and
$\Delta s_i\Delta^{-1}=s_{5-i}$.

The following procedure computes the character values on all the words
without using Schur elements. Let $\chi_0$ be an irreducible
character of $G_{32}$ of degree $n$. For $0\leq j\leq2$ let $m_j$
be the multiplicity of $\xi^j$ on $s_1$,
and let $\chi$ be its deformation. Set
\[
             h=(m_1+2m_2)/n,\qquad u=t/\xi,
\]
taking the roots of $u$ with value $1$ at the group algebra.
By the determinant, $z$ acts by $u^{20h}\chi_0(z)/n$.
Indeed the generators are conjugate and their eigenvalues $t^j$
have multiplicities $m_j$. Whenever a positive power of a positive word $v$ of
length $l$ is a power of $z$, division of its matrix by $u^{lh}$
gives a matrix whose eigenvalues are roots of unity. Their
multiplicities are unchanged by specialisation. Indeed, projection
onto each eigenspace is given by a polynomial in this matrix with
constant coefficients, and the trace of each power specialises. Thus
$\chi(v)=u^{lh}\chi_0(v)$ for these words.

For the words $\Delta s_1$, $\Delta s_1s_4$ and $z\Delta s_1$
use
\[
 a_j=\frac{1}{3}\sum_{r=0}^2\xi^{-jr}\chi_0(\Delta s_1^r),
 \qquad
 \chi(\Delta s_1^r)=u^{10h}\sum_{j=0}^2 a_jt^{jr}.
\]
Indeed $\Delta$ interchanges the generators $s_1,s_4$, which
commute. Only the simultaneous eigenspaces with equal eigenvalues
contribute to the trace. On each such space the square of
$u^{-10h}\Delta$ acts by $\chi_0(z)/n$, so the trace is constant.
The projections onto these spaces are regular at the group algebra
since the eigenvalues of each generator remain distinct there.
Fourier inversion gives the stated constants. Also
$\chi(\Delta s_1s_4)=\chi(\Delta s_1^2)$ by conjugacy.

In the order of \textsf{Chevie.jl}~$0.1.14$~\cite{ChevieJL} these
three words give columns $41,30,58$, respectively. For each row
of the character table of the Hecke algebra take the ordinary
character obtained by specialisation. For the parameters used here the calculation
changes only the entries in columns $30,41$ of rows $100,101,102$
of the table of the Hecke algebra.
For these rows $m_0=m_1=m_2=27$ and
$\chi_0(\Delta s_1)=\chi_0(\Delta s_1^2)=0$. The entries to use are
\[
 \chi(\Delta s_1s_4)=\frac{\chi(\Delta)}{3}(1+t^2+t^4),
 \qquad
 \chi(\Delta s_1)=\frac{\chi(\Delta)}{3}(1+t+t^2).
\]
At $t=\xi$ both entries are $0$.

Twelve other words are powers of $c$ or $b$ times
powers of $z$. On removing the powers of $z$ from the remaining
$87$ words, $64$ use only $1,2,3$, a further $13$ only $1,2,4$
and the remaining $10$ only $4,3,1$. The first subgroup is of
type $G_{25}$ and the other two are of type $G_4\times C_3$.
For each subgroup the multiplicities on restriction are unchanged
by deformation. Indeed, write $\widehat{A}$ for the completion
of $A$ at the chosen point over $t=\xi$.
Over this ring both algebras are products of matrix algebras.
To see this, lift a complete set of orthogonal primitive idempotents.
The modules between them are free with ranks given by reduction.
Within one block lift $E_{ij}$ and $E_{ji}$ between the
corresponding idempotents. Each product is a unit times the
corresponding idempotent, since the algebra at that idempotent
is free of rank $1$ and the product reduces to its identity. Thus the
corresponding projectives are isomorphic, giving the matrix algebra.
Each column module of a matrix factor of the larger algebra is free
over $\widehat{A}$ and gives a simple module over both its
fraction field and its residue field. A primitive idempotent of
the smaller algebra projects this module onto a direct summand.
Its rank gives the multiplicity on restriction in either fibre. Evaluate the
words with these multiplicities using the
matrices for $G_{25}$ and $G_4$ and the scalars $1,t,t^2$ for
$C_3$. As above, the calculation
checked the defining relations and orthogonality at the group
algebra for both choices of $\epsilon$. With the six corrections
for each choice, the resulting entries agree with those used
in~\eqref{bdm:exceptionaltrace}.

\paragraph{Restriction for $G_{31}$.}
Determine the coefficients of $P\tau$ for $G_{31}$ by
restriction to a parabolic subalgebra and the values on six braids.
Use the numbering of \textsf{Chevie.jl}~\cite{ChevieJL} and let
\[
 U=\langle s_1,s_2,s_3,s_5\rangle=G(4,2,3),\qquad
 c=12345,\quad \mathbf{a}=123451,\quad z=c^6.
\]
Digits denote braid generators, also written for their images in
the Hecke algebra. The parameters are $1,x^2$. The braid $z$
is central with $z^4=\pi_C$ by \cite[Table~3]{CCPP26}.
Indeed, relations and cyclic permutations take $12345$ through
$12354,23154,31542,15423,51423$ to $14235$.
In the Hecke algebra,
\[
 \mathbf{a}^5=z,\qquad \tau(b)=0\quad
 (b=c,c^2,c^3,c^4,c^8,\mathbf{a}^3),\qquad
 \tau(z^j\mathcal{H}(U))=0\quad (1\le j\le3).
\]
For the equality of the two powers and the traces of the six
words use the basis of
\cite[Theorem~3.10, Section~6.3.2 and Proposition~6.10]{CCPP26}.
Starting with the row of the identity, multiply on the right
by the successive letters using the matrices of
\cite[Section~4.3]{CCPP26}. The first coordinate is in
$\mathcal{H}(U)$. The rows for $\mathbf{a}^5,z$ agree, and the
coefficient of the identity in the first coordinate is zero
for each of the six words $b$.
Divide each generator by $ix$, where $i=\sqrt{-1}$, to set
the constant term on the right of the quadratic relation equal to
$1$, since $\mathbf{a}^5,z$ have equal length and this rescaling preserves
the vanishing of the coefficient of $1$.
For $z$ the first coordinate itself is zero. The projection onto
this coordinate is left $\mathcal{H}(U)$-linear, which proves the
assertion for $j=1$ since $z$ is central. For $j=2$ vanishing follows
from the verification following \cite[Lemma~6.9]{CCPP26}, with
the only possible contribution from coset $240$.
For $j=3$ apply \eqref{bdm:inversion} to $hz^{-1}$ for each
braid $h$ in the parabolic subgroup.

To calculate $\tau$ on $\mathcal{H}(U)$, use the Ariki--Koike
algebra of $G(4,1,3)$ with parameters $(1,x,-1,-x)$ for $t$
and $(Q,-1)$ for $S_j$, where $Q=-x^2$.
As in \cite[Definition~5.8]{Ma95}, take the subalgebra generated
by $t^2,t^{-1}S_1t,S_1,S_2$. In the convention used here the images of
$s_1,s_2,s_3,s_5$ are
\[
       A_1=t^2,\quad A_2=-t^{-1}S_1t,\quad
       A_3=-S_1,\quad A_5=-S_2 .
\]
Indeed each has parameters $1,x^2$, and
$A_1A_2A_3=A_2A_3A_1=A_3A_1A_2=(tS_1)^2$.
Also $A_5$ commutes with $A_1$ and satisfies the braid relation
of length $3$ with each of $A_2,A_3$.

To see that these relations suffice over $K$, let $R$ be the
algebra on $a_1,a_2,a_3,a_5$ with the indicated quadratic relations,
the equality of the three cyclic permutations of $a_1a_2a_3$ and
the stated relations involving $a_5$. The map $\alpha$ fixing
$a_1,a_5$ and sending $a_2,a_3$ to $a_3,a_1a_2a_1^{-1}$ preserves
the relations. Its square is conjugation by $a_1$. This gives
an associative algebra $R\oplus R T_0$ by taking $T_0r=\alpha(r)T_0$
for $r\in R$ and $T_0^2=a_1$. It is a quotient of the Ariki--Koike
algebra above via $t\mapsto T_0$, $S_1\mapsto-a_3$,
$S_2\mapsto-a_5$. Indeed $T_0a_3T_0a_3=a_1a_2a_3=a_3T_0a_3T_0$ and
$T_0^{-1}a_3T_0=a_2$. Hence $2\dim_K R\le 4^3\cdot 3!=384$.

At $x=i$ the $192$ words obtained from the orderings in
\cite[Table~2]{CCPP26} give, up to signs, distinct elements of $G(4,1,3)$
under $a_j\mapsto A_j$, as one checks with the monomial matrices
below. Thus their images are linearly independent over $K$.
Under $a_j\mapsto s_j$ these same words are also linearly
independent by \cite[Theorem~3.10 and Proposition~6.10]{CCPP26}.
Both homomorphisms are therefore isomorphisms onto their images.
In the basis of \cite[Proposition~6.10]{CCPP26} these $192$
words occur at the identity coset, so $\tau$ is $1$ on the empty
word and zero on the other $191$. The canonical trace of the
Ariki--Koike algebra has the same restriction. Indeed, on these
words the coefficient of $1$ in the Ariki--Koike basis is $1$
on the empty word and zero on all the others. Use $J_1=t$,
$J_{j+1}=Q^{-1}S_jJ_jS_j$ as above. Multiply on the left starting
with the last letter, using $t^4=(1+x^2)t^2-x^2$, the multiplication
rule in type $\mathsf{A}$ and
\[
 S_j f=f^{s_j}S_j+(Q-1)J_{j+1}
      \frac{f-f^{s_j}}{J_{j+1}-J_j},
\]
where $s_j$ here interchanges $J_j,J_{j+1}$ in the monomial $f$.

For each irreducible character $\chi$ of the Hecke algebra let
$\chi_0$ be its specialisation
at $x=i$, and let $v=x/i$, $n=\chi_0(1)$ and
$m=(n-\chi_0(s_1))/2$. Write $\omega_\chi$ for the central
character associated with $\chi$. Then
\[
 Z_\chi=\omega_\chi(z)=v^{60m/n}\chi_0(z)/n,\qquad
 \chi(b)=v^{2\ell(b)m/n}\chi_0(b)
\]
for $b=c,c^2,c^3,c^4,c^8,\mathbf{a}^3$, of lengths
$\ell(b)=5,10,15,20,40,18$, respectively.
Indeed all generators are conjugate and the determinant gives
the first formula. For each of these words there are positive
integers $r,s$ with $b^r=z^s$, since $c^6=\mathbf{a}^5=z$. Then
$r\ell(b)=30s$, so the $r$th power of the matrix for
$v^{-2\ell(b)m/n}b$ is the scalar $(\chi_0(z)/n)^s$.
Hence the eigenvalues and their multiplicities are constant.
Here the fractional powers take the value $1$ at $v=1$.

Write $B_\chi=P/S_\chi$. For $u\in U$ and $0\le j\le3$ this gives
\[
 \sum_\chi B_\chi Z_\chi^j\chi_0(u)
 =\begin{cases}
 \displaystyle\sum_\lambda (P/S'_\lambda)
   \operatorname{sgn}(\sigma_u)\chi^0_\lambda(\iota(u))&j=0,\\
 0&j>0.
 \end{cases}
 \qquad \sum_\chi B_\chi\chi(b)=0.
\]
The index $\lambda$ runs over the $40$ multipartitions of $3$
with four components. The Schur element $S'_\lambda$ is given by
\cite[Theorem~3.2]{CJ12} for $G(4,1,3)$, and $\chi^0_\lambda$
is the corresponding ordinary character of the wreath product.
For $D=\operatorname{diag}(i,1,1)$ the embedding $\iota$
sends the generators in order to $D^2,D^{-1}(12)D,(12),(23)$,
and $\sigma_u$ is the underlying permutation. The sign comes from
the three minus signs above. Indeed, the equalities of traces hold
as equalities of linear combinations of characters on
$\mathcal{H}(U)$. By Tits' deformation theorem the multiplicities
on restriction are unchanged by specialisation. Thus comparing
coefficients of the irreducible characters of $\mathcal{H}(U)$
gives the same equalities on restricting the ordinary characters to $U$,
with the coefficients in $K$ unchanged.

Take the following indices of $\rho$ in the order of the
ordinary characters of $G_{31}$.
\[
\begin{gathered}
 2,1,72,120,117,73,23,22,5,6,7,59,24,25,37,38,15,16,8,9,\\
 45,46,14,13,122,39,97,141,140,98,78,77,119,118,53,165,20,21,\\
 47,26,17,90,89,138,139,137,134,166,42,103,102,123,126,57,58,\\
 66,67,157,164.
\end{gathered}
\]
These are exactly the indices with $m_\rho\ne0$ for class $6$
of $\mathsf{E}_8$. Substitution of $\operatorname{sign}(m_\rho)D_\rho$
for $B_\chi$ gives equality of Laurent polynomials in every case.
For each cycle $\gamma$ of the permutation $\sigma_u$ let $c_{\gamma}$ be
the product of the nonzero entries of $\iota(u)$ along $\gamma$.
For $j=0$ there are $20$ pairs consisting of a class of $G_{31}$
and the multiset of pairs $(|\gamma|,c_{\gamma})$. The formula for induced characters applied to the wreath product gives
$\chi^0_\lambda$ as follows. The cosets fixed by $\iota(u)$ correspond
to ways of distributing the three letters among four
labelled subsets of the sizes given by the components of $\lambda$, each a union of cycles. Thus sum over the maps $f$ from the set of cycles to $\{0,1,2,3\}$
for which $\sum_{f(\gamma)=h}|\gamma|$ is the size of component $h$ of
$\lambda$. For each $f$ take the product of the values of the four characters of the symmetric
groups on the corresponding permutations and
multiply by $\prod_{\gamma} c_{\gamma}^{f(\gamma)}$. The classes of $G_{31}$ meeting $U$ are
\[
 1,2,3,4,5,7,8,9,10,12,15,16,18,22,25,27,30,36.
\]
At $x=3$, $i=469$ modulo $1009$ the successive ranks for
$j=0,1,2,3$ together with the preceding equations on $U$
are $18,36,50,53$. The six words $b$ have indices
$23,38,43,34,56,13$ and increase the rank to $59$.
All exponents used in nonzero entries are integral.
The equations therefore determine all the $B_\chi$ over $K$.
This proves~\eqref{bdm:degree-product} in the last case.

\begin{proposition}\label{bdm:trace-identity}
Let $(d,2k)$ be the period in Section~\ref{bdm:statement}.
Let $\mathcal{R}$ be an infinite set of primes as in
Lemma~\ref{bdm:extension} and Proposition~\ref{bdm:image}. Suppose that for each $r\in\mathcal{R}$
the braid action on $\mathrm{H}_c^*(X_r)$ induces an isomorphism from the
specialisation of $\mathcal{H}$ at $y=q^{r/a}$ onto the
endomorphism algebra over $\mathbf{G}^{F^r}$. Suppose that the
bijection between the labels of the irreducible characters of
the Hecke algebra and those of the unipotent constituents, and
the signs on the multiplicity spaces, are independent of $r$. Then there is a
unique $K$-linear form on
$K\otimes_A\mathcal{H}$ whose restriction to $\mathcal{H}$
is regular at $y=q^{r/a}$ and specialises there to $t_{q^r}$
for every $r\in\mathcal{R}$. This form is $\tau$.
\end{proposition}

\begin{proof}
Uniqueness follows by evaluating on each $T_u$, since a rational
function is determined by its values at infinitely many distinct
points. The case of rank $0$ is immediate. In rank $1$ let $u$ be the
positive generator and let $e=|C|$. By Proposition~\ref{bdm:scalartrace}
the alternating trace on $\mathrm{H}_c^*(X_r)$ vanishes on $T_u^j$ for $1\le j<e$.
The canonical trace is the coefficient of $1$ in the basis
$1,T_u,\ldots,T_u^{e-1}$.
Indeed this coefficient has a perfect pairing, since on the
positive powers the Gram matrix is triangular after reversing the order of the columns,
with $-\prod_i(-y_i)$ on the diagonal, where $y_i$ are the
parameters. This coefficient satisfies \eqref{bdm:inversion} for
$1,u^{-1},\ldots,u^{1-e}$, since $\pi_C=u^e$. These elements
give a basis as $T_u$ is a unit. The semilinear map sending
$T_u$ to $T_u^{-1}$ and acting on the coefficients by $*$
preserves the defining relation. Both sides thus extend linearly,
so the equality holds for all braids. The same argument with
independent parameters gives the canonical trace by uniqueness.
Thus in rank $1$ the specialisations of $\tau$ give the required
traces at all the points $q^{r/a}$.

Suppose now that $C$ has rank at least $2$.
Let $\rho_\chi$ correspond to $\chi$ under the bijection from
the action on cohomology and let $\varepsilon_\chi$ be the sign
$(-1)^i$ for the degree $i$ in which $\rho_\chi$ occurs.
By surjectivity and disjointness each multiplicity space affords
one simple character. The linear form in the statement is therefore
\[
 t=\sum_\chi \frac{\varepsilon_\chi D_{\rho_\chi}(x)}{P(x)}\chi.
\]
No compatibility is required between this bijection and any
bijection giving \eqref{bdm:degree-product}. By
Lemma~\ref{bdm:specialise}, $t(T_u)\in A$ for every $u$. Since
the $T_u$ span $\mathcal{H}$ and the trace pairing is perfect,
there is a unique $z\in\mathcal{H}$ such that $t(h)=\tau(zh)$
for all $h$. As $t(hh')=t(h'h)$, the element $z$ is central.
Its eigenvalue
\[
 z_\chi=\frac{\varepsilon_\chi D_{\rho_\chi}(x)S_\chi}{P(x)}
\]
belongs to $K$ and is integral over $A$, hence belongs to $A$.
By \eqref{bdm:degree-product} the product of these eigenvalues
is a unit. Each $z_\chi$ is therefore of the form $c y^m$ with
$c\in\overline{\mathbb{Q}}^\times$ and $m\in\mathbb{Z}$.

Determine its exponent by comparing the two actions of the
full twist. Write $v$ and $\deg$ for order at zero and degree in
$x$, so that $v(y)=1/a$, and let $\nu=v+\deg$. For every $\chi$,
\[
                 \chi(T_{u^{-1}})^*=\chi(T_u).
\]
Indeed, the left hand side is an irreducible character, obtained
by taking the contragredient on the braid group and applying $*$.
The two operations together preserve the Hecke relations. Since
$\overline\eta=\eta^{-1}$, the two characters coincide at $\eta$
by the character theory of finite groups. Hence they coincide
by Tits' deformation theorem. Comparing coefficients of $\chi$
in \eqref{bdm:inversion} gives, with $\omega_\chi$ the central
character,
\[
 \omega_\chi(T)=\tau(T)S_\chi/S_\chi^*,\qquad
 v(\omega_\chi(T))=v(\tau(T))+\nu(S_\chi).
\]

By Lemma~\ref{bdm:ribbon-paths}, the rotation of the eigenspace
maps $\pi_C$ to $\Pi_I$. Let $N=\ell(\Pi_I)$ and take a multiple $\delta$ of the order of
the diagram automorphism such that $F^\delta$ is a split Frobenius
endomorphism over whose field the flag varieties and the relative
positions are defined. On $X_r$
the operator $T^{rk\delta}$ acts by pullback under $(F^r)^{d\delta}$.
Indeed,
$(\mathbf{b}_r\phi^r)^{d\delta}=\Pi_I^{rk\delta}\phi^{rd\delta}$
and $\phi^{rd\delta}$ acts trivially on the diagram.
Moving all the flags once round the chain applies $F^r$ to them.
Apply \cite[Proposition~9.4]{ar11104863} with $F^r$ in place of
$F$, periodicity $(d,2rk)$ and $m=nd\delta$. By
Lemma~\ref{bdm:rational}, for all sufficiently large $n$ and all
$g\in\mathbf{G}^{F^r}$ the number of fixed points of $gF^{rm}$ on
$X_r$ is the alternating trace of $g^{-1}(F^{rm})^*$.
Compare the coefficients of $\rho_\chi^\vee(g)=\rho_\chi(g^{-1})$.
By disjointness the coefficient on cohomology is
$\varepsilon_\chi\chi(1)$ times
$\omega_\chi(T)(q^{r/a})^{nrk\delta}$.
Thus $\rho_\chi^\vee$ occurs in the fixed point formula.
The alternating sum of the characters on $\mathrm{H}_c^i(X_r)$ is rational
valued by Lemma~\ref{bdm:rational} with $u=1$. Consequently its
constituents are closed under taking duals. Since the list of
labels of the constituents is finite, there is an infinite subset of
$\mathcal{R}$ on which the label of $\rho_\chi^\vee$ is constant
for each $\chi$.
Its degree polynomial is then $D_{\rho_\chi}$, since the two
degrees agree at infinitely many $q^r$. In the fixed point formula
the factor depending on $n$ is a root of unity times
$(q^r)^{nrk\delta(N-\nu(D_{\rho_\chi}))}$.
Taking the ratio for $n+1$ and $n$ and then absolute values gives
\[
 \left|\omega_\chi(T)(q^{r/a})\right|^{rk\delta}
             =(q^r)^{rk\delta(N-\nu(D_{\rho_\chi}))}.
\]
Both $T$ and $T^{-1}$ belong to $\mathcal{H}$, so $\omega_\chi(T)$
is a unit of $A$ by the same integrality argument as for $z_\chi$.
The formula on the infinite subsequence therefore gives
$v(\omega_\chi(T))=N-\nu(D_{\rho_\chi})$. Consequently
\[
 2v(z_\chi)=\nu(z_\chi)=N-v(\tau(T))-\nu(P)
\]
is independent of $\chi$. By \eqref{bdm:degree-product},
$\prod_\chi z_\chi=\pm1$, so this common value is zero.

Finally $t(1)=1$ and, by Lemma~\ref{bdm:specialise},
$t(T_u)(\eta)=0$ whenever $u$ has nonidentity image in $C$.
Thus $t$ and $\tau$ coincide on the group algebra at $\eta$.
Since the trace pairing is perfect, $z(\eta)=1$. Each $z_\chi$
is constant, hence equal to $1$ by specialisation. This proves $t=\tau$.
\end{proof}
\subsection{The isomorphism over the original field}

\begin{proof}[Proof of Theorem~\ref{bdm:main}\textup{(i)} and \textup{(ii)}]
Part \textup{(i)} follows from Theorems~\ref{bdm:roots}
and~\ref{bdm:parabolic}. Disjointness was proved in
Section~\ref{dis:sec}. By the argument at the beginning of
Section~\ref{bdm:parameters}, it suffices to assume that $\mathbf{G}$ is
simple of adjoint type. Use the parameters determined in this
section, including the common factors specified after
Table~\ref{bdm:exlarge23}. By Lemma~\ref{bdm:flatrotation} and
Proposition~\ref{bdm:localinduction} each braid reflection satisfies
the polynomial determined by the rotation in the corresponding
Levi subgroup. This gives
a homomorphism from $\mathcal{H}_q(C)$ to the endomorphism algebra
of the cohomology.

Enlarge $a$ as in the construction of $\mathcal{H}$. Use
Proposition~\ref{bdm:cyclic} with a finite Galois extension of
$\mathbb{Q}$ containing $q^{1/a}$ and primes which split completely in
that extension. The resulting parameters coincide with the lists of this section. Indeed at
$x=q>1$ the absolute value of a parameter determines its rational
exponent and division by this positive power determines its
coefficient. Thus there is an infinite set of primes $r$ for which
the same algebra specialised at $q^r$ acts on the cohomology of
$X_r$. For all sufficiently large such $r$ the homomorphism is
surjective by Proposition~\ref{bdm:image}. By freeness the Hecke
algebra has dimension $|C|$. By disjointness and
Lemma~\ref{bdm:localnorm} the endomorphism algebra has this same
dimension. Hence the map is an isomorphism and the specialised
algebra is semisimple. Its irreducible characters are obtained
by specialisation.

The labels of the unipotent constituents range over a fixed
finite set by the parametrisation in
Proposition~\ref{bdm:classdegrees} and the calculations for
exceptional groups, including Proposition~\ref{bdm:excparameters}
in rank $1$. There are only finitely many bijections with the labels of the
irreducible characters of the Hecke algebra and finitely many
choices of signs. It is
therefore possible to choose an infinite subset on which the bijection and
the signs are constant. The Euler characteristic is $P(q^r)$
since $\phi^r=\phi$ and $(w\phi)^r=w\phi$ on the reflection
representation by the congruences in Lemma~\ref{bdm:extension}.
Thus the order polynomials are unchanged. In the proof of
Proposition~\ref{bdm:localinduction}\textup{(iii)} the split rank
of each product with cyclically permuted factors equals the split
rank of a factor for the isogeny after one cycle. Hence the sign in the
degree formula is unchanged as well.
By Proposition~\ref{bdm:trace-identity}, for every braid $u$,
$t_{q^r}(u)=\tau(T_u)(q^{r/a})$. The right hand side is the value
of a Laurent polynomial. By Lemma~\ref{bdm:return},
$t_q(u)=\tau(T_u)(q^{1/a})$.
By linearity the two functionals agree on $\mathcal{H}_q(C)$.
If $h$ is in the kernel of the geometric action, then
$\tau_q(hh')=0$ for all $h'\in\mathcal{H}_q(C)$, where $\tau_q$
is the specialisation of $\tau$ at $y=q^{1/a}$. Since the form
$(h,h')\mapsto\tau_q(hh')$ is perfect, $h=0$. Equality of
dimensions proves the required isomorphism and the trace formula
over the original field. If a set of braid reflections generates
$B(C)$, their images generate the algebra without adjoining inverses.
Indeed each polynomial relation has invertible constant term,
so the inverse is a polynomial in the generator. When $I=\varnothing$ and $\phi=1$, consider sequences of cyclic
conjugations from $\mathbf{b}$ back to itself. The products of the
initial factors moved in these sequences form the monoid $B^+_{\mathbf{b}}$ of
\cite[Proposition~5.6]{BM97}. Its group of fractions is therefore
the subgroup denoted there by $B_{\mathbf{b}}$.
\end{proof}

\subsection{Positive words of minimal length for \texorpdfstring{$G_{10}$}{G10}}\label{bdm:gten}
Consider words in the generators without inverse letters.
For each group element take the minimal length of such a word
representing it. In the following presentation the condition
in \cite[4.15(b)]{BM97} that the trace vanish on every
such word of minimal length for a nonidentity element is incompatible
with cyclicity and normalisation at the parameters for $\mathsf{E}_8$ and
$d=12$. Malle and Michel~\cite[Section~8.2, Table~8]{MaMi10}
found, for the specialisation used in their table, two elements
of $G_{10}$ for which some positive word of minimal length has
nonzero trace. Use generators $s,t$ of orders
$3,4$, respectively, interchanging the names in the table of
Brou\'e and Michel~\cite[Appendix~3]{BM97}. The presentation is
\[
 G_{10}=\langle s,t\mid s^3=t^4=1,\ stst=tsts\rangle .
\]
Write $S,T$ for the Hecke generators, with $STST=TSTS$,
$S^3=aS^2+bS+c$ and $T^4=d_1T^3+eT^2+fT+g$, where $c,g$ are units.
Suppose that $\tau$ is a linear form with $\tau(1)=1$,
$\tau(UV)=\tau(VU)$, vanishing on all such words.

Each of the following words has a cyclic permutation of minimal length
among positive words for its image in $G_{10}$, where $0\le j,k\le3$.
\[
\begin{gathered}
 S,\quad S^2,\quad ST^jS^2T^k\ (j+k>0),\quad ST^jS^2TST^3,\\
 ST^3S^2T^3S^2T^2,\quad ST^4S^2TS^2T^3,\quad ST^3ST^3S^2T^2 .
\end{gathered}
\]
To check the lengths, work over $\mathbb{F}_{13}$ with
\[
 s=\begin{pmatrix}3&0\\0&1\end{pmatrix},
 \qquad t=\begin{pmatrix}10&1\\7&9\end{pmatrix}.
\]
These matrices satisfy the defining relations. Let $L_0=\{1\}$
and $L_{i+1}=(L_i s\cup L_i t)\setminus\bigcup_{h\le i}L_h$.
The sizes through $i=13$ are
\[ 1,2,4,7,11,17,24,33,39,41,39,32,22,11. \]
For each word in the list of length $m$, multiplying its rotations
gives at least one product in $L_m$. For the last three words take
$T^2 S^2 T^2 ST^3 S^2 T$, $T^2 S^2 TS^2 T^3 ST^2$ and the word
itself, respectively. In the first line move the initial $S$ to the
end for the two families with $j=0$, and use $ST^3ST^3S^2T$ for
the last family with $j=3$. All remaining words already give products
in $L_m$. This suffices without assuming faithfulness.

Let $Z=STST$. Then $Z$ is central. Define
\[
 F(U,V)=\tau(ZUT^2VT^3S^2T),\qquad
 D(U)=F(S^{-1},U)-F(U,S^{-1}).
\]
Since $ZS^{-1}=TST$, cyclicity gives
\[
 D(U)=\tau(ST^3UT^3S^2T^2)-\tau(ST^4S^2TUT^3).
\]
Then $D(S^{-1})=0$ by definition and $D(S^2)=D(S)=0$ by
the list, reducing $T^4$ in the second term for $D(S)$.
The first term of $D(1)$ vanishes on reducing $T^6$. In the second,
reducing both occurrences of $T^4$ leaves only
$g^2\tau(S^3)=cg^2$. Hence
\[
 0=D(S^2)=aD(S)+bD(1)+cD(S^{-1})=-bcg^2 .
\]
For $\mathsf{E}_8$ and $d=12$ the lists in the order $S,T$ are
$(1,-q^2,q^4)$ and $(1,q^3,-q^3,q^6)$. Thus
$b=q^2(q^4-q^2+1)$, $c=-q^6$ and $g=q^{12}$.
Hence $bcg^2$ is nonzero in characteristic $0$ for every real $q>1$.
In particular at $q=2$, $b=52$, $c=-64$, $g=4096$
and $-bcg^2=52\cdot2^{30}\ne0$.
The contradiction uses neither the nondegeneracy of the trace
pairing nor the second vanishing in \cite[4.15(b)]{BM97}.

\section{The grading of the multiplicity spaces}\label{bdm:grading}

Let $\chi$ run through the irreducible characters of $\mathcal{H}_q(C)$
and let $E_\chi$ be a simple module with character $\chi$.
By semisimplicity and Theorem~\ref{bdm:main}\textup{(ii)}
there are pairwise nonisomorphic simple $\Gamma$-modules $M_\chi$ and
integers $i_\chi$ with
\[
 \mathrm{H}_c^i(X)\simeq\bigoplus_{i_\chi=i} M_\chi\otimes E_\chi .
\]
Indeed the commutant of the $\Gamma$-action is the product of the
full matrix algebras of its multiplicity spaces. Each space is a
simple module for this product and occurs in one degree by
disjointness. Thus for $M_\chi$ the alternating sum of the
multiplicity spaces has virtual character $(-1)^{i_\chi}\chi$.
These characters form a basis of the Grothendieck group of
$\mathcal{H}_q(C)$-modules. This gives the assertion in
\cite[Conjecture~2.5(i)]{DM06} for $I=\varnothing$ and period $(d,2)$.
For the Borel case the following specialisation argument gives
part \textup{(iii)} of Theorem~\ref{bdm:main}.
\subsection{Specialisation of the graded bimodule}
\label{ss:generic-graded}

Assume now that $I=\varnothing$. Section~\ref{gr:10.1} used
the categorical trace to study automorphisms of blocks with
coefficients of positive characteristic. For a twist $\Psi$
again use the isomorphism $\operatorname{tr}(U\otimes V')\simeq
\operatorname{tr}(V'\otimes\Psi U)$.
Here the coefficient field has characteristic $0$.
As in Section~\ref{bdm:parameters} one may take $\mathbf{G}$
semisimple of adjoint type. In this section write $G=\mathbf{G}$,
write $T\subseteq B$ for the chosen maximal torus and Borel subgroup,
and let $b=\mathbf{b}$, $m=\ell(b)$ and $X=X(\varnothing,b\phi)$.
Fix the root datum, $b$ and the linear map $\theta=q^{-1}F$ on
$V=\overline{\mathbb{Q}}\otimes_{\mathbb{Z}}X_*(T)$. Thus $\theta$
induces $\phi$ on the simple reflections and $\theta^\delta=1$,
with $\delta$ as in Section~\ref{bdm:statement}.
Let $x$ be an indeterminate. At a realisation of this action
by an isogeny $F$ specialise $x$ to $q$. This includes the
Suzuki and Ree groups. Take coefficients in
$\overline{\mathbb{Q}}_\ell$ with $\ell\ne p$ and fix an embedding of
$\overline{\mathbb{Q}}$ in this field as before. Write $R_w(1)$ for
the Deligne--Lusztig character for the trivial character of a
rational maximal torus of type $w$.

\begin{proposition}\label{p:generic-graded}
Let the root datum, $b$ and $\theta$ be fixed and let $F$ run
through the realisations of $q\theta$ on $V$
for varying $q$. Then there are a finite extension of
$\overline{\mathbb{Q}}(x)$ and an indexing set for the unipotent
characters with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At each place over $x=q$ the indices $\rho$ correspond
bijectively to the unipotent characters $\rho_q$ of $G^F$.
For each $w\in W$ the integers $\langle\rho_q,R_w(1)\rangle$
are independent of the realisation and the place.
\item Suppose that the $G^F$-modules $\mathrm{H}_c^i(X)$ are pairwise
disjoint for every realisation. Then
$\dim\operatorname{Hom}_{G^F}(\rho_q,\mathrm{H}_c^i(X))$ is independent
of the realisation and the place. For any sequence from $b\phi$
to itself of isomorphisms for braid relations, pullbacks $D_v^*$
for initial factors $v$ and inverses of these maps, the trace of
the composite on this multiplicity space is the specialisation of
an element of the extension regular at all the indicated places.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof uses the construction of Eteve~\cite[Sections~2.6 and~3.1--3.2]{ar261116014}
with bimodules over the coinvariant algebra. The hypotheses in
\cite[Section~1.4.1]{ar261116014} exclude exceptional isogenies.
The following argument applies to the isogenies considered here. In this proof
write $k=\overline{\mathbb{Q}}$ and $A=k[x,x^{-1}]$. Set
\[
 S=\operatorname{Sym}_k(V),\qquad
 P=S/(S^W_+),\qquad P_s=P\otimes_{P^s}P
\]
where the ideal is generated by the positive degree invariants.
Use the additive category of Soergel bimodules reduced modulo
the ideal $(S^W_+)$, generated under tensor product, direct sum and direct summand by $P$
and the $P_s$. Tensor products of bimodules are over $P$. Extend
scalars to $A$ and take the Ind-completion $\mathcal{H}$ of the category
of bounded complexes, so that the compact objects are given by the
homotopy category and its direct summands as in
\cite[Lemmas~2.6.11 and~2.6.13]{ar261116014}.
For a word $s_1\cdots s_l$ write $P_{s_1}\otimes\cdots\otimes P_{s_l}$
for its Bott--Samelson bimodule, taking $P$ for the empty word.
Let $B_*$ be the direct sum of these bimodules over all reduced expressions of all $w\in W$.
By \cite[Definition~2.4.20 and Lemmas~2.4.21--2.4.22]{ar261116014}
and reduction, every object of this additive category is a summand
of a finite sum of copies of $B_*$.

The following argument shows why one may use all bimodule maps after reduction in
characteristic $0$. For two Bott--Samelson bimodules over $S$,
right linearity of a left linear map amounts to the vanishing of
its commutators with the right actions of the generators of $S$.
These equations give a matrix over $S$ between finite free left
$S$-modules. By \cite[Theorem~2.17]{PatimoHom} the kernel is free
over $S$. By \cite[Theorem~4.2 and Remark~4.4]{PatimoHom}
specialising the left variables to $0$ gives all right module maps
between the specialised bimodules. Indeed one can extend scalars
from the rational reflection representation to the real numbers
and check the assertion there. One can also forget the grading,
since a map on finitely many homogeneous generators is a finite sum
of its homogeneous components. Thus the dimension of the kernel at
the origin equals its dimension over the fraction field. A minor
of maximal rank is a unit at the origin. Eliminating its rows and
columns leaves a zero matrix, so formation of the kernel commutes
with completion there and with reduction to $P$. The left and right
actions of invariant polynomials coincide. Also
$S^s/(S^W_+ S^s)\simeq P^s$ by averaging over $\langle s\rangle$, so the
factors $S\otimes_{S^s}S$ reduce to $P_s$. This gives the reduction
in \cite[Lemma~2.6.11(1)]{ar261116014}.

In the \'etale realisation choose a generator of $\mathbb{Z}_\ell(1)$.
First take coefficients in a finite extension of $\mathbb{Q}_\ell$
containing the required roots of unity and the entries of $\theta$.
Complete the group algebra of $X_*(T)$ at the augmentation
after inverting $\ell$, as in \cite[Section~2.1]{ar241213323}.
The map $v\mapsto\log([v])$, where $[v]$ denotes the group element
corresponding to $v\in X_*(T)$, gives an isomorphism onto this
algebra from the completion of the symmetric algebra of
$X_*(T)$ over the same finite extension. Then extend scalars
to $\overline{\mathbb{Q}}_\ell$.
The logarithm intertwines maps induced by isogenies of tori with their linear
maps on $V$. In particular its reduction at the augmentation of the
invariant ring gives $P$ after extension of scalars to
$\overline{\mathbb{Q}}_\ell$. Define the monoidal
functor $\Psi\colon\mathcal{H}\to\mathcal{H}$ by restriction of
scalars along $(x\theta)^{-1}$ on both sides. It is an equivalence. By
\cite[Lemma~2.3.1(i)]{ar241213323} the monodromy of $F^*$ is
obtained by composition with $F$ on
$X_*(T)\otimes\mathbb{Z}_\ell(1)$, the pro-$\ell$ fundamental group
of $T$. This is the direction in
\cite[Lemmas~2.3.3 and~2.4.14]{ar261116014} for a Frobenius endomorphism followed by a diagram automorphism.
The construction requires the inverse equivalence $F_*$ of
\cite[Theorem~6.1.1]{ar241213323}, accounting for the inverse in
the definition here.
Since $\theta$ normalises $W$ and
permutes the simple reflections by conjugation, $\Psi(P_s)$ is isomorphic
to $P_{\phi(s)}$ and the multiplication maps correspond. These
constructions commute with base change.

Let $\mathcal{D}$ be the $\Psi$-twisted categorical trace of $\mathcal{H}$,
with trace functor $\operatorname{tr}$, and set
\[
 E=\operatorname{RHom}_{\mathcal{D}}(\operatorname{tr} B_*,
                  \operatorname{tr} B_*).
\]
The object $\operatorname{tr} B_*$ is a compact generator. The algebra
$E$ commutes with derived base change and is represented as an
$A$-complex by a complex of finite free modules in nonpositive degrees.
Indeed the argument in \cite[Lemmas~3.2.1--3.2.2]{ar261116014}
applies to this autoequivalence. Rigidity gives compactness of the
traces of compact objects, and the objects in the image of the
trace functor generate $\mathcal{D}$. By \cite[Proposition~A.5.1]{ar261116014} one computes $E$
by the Hochschild complex of $\operatorname{End}(B_*)$ with
coefficients in
$\operatorname{Hom}(B_*, B_*\otimes\Psi(B_*)\otimes {}^\vee B_*)$.
The right action is by precomposition and the left action is through
$\Psi(B_*)$. As in the proof of
Lemma~\ref{ta:family}, use the dual with co-evaluation
$1\to B_*\otimes{}^\vee B_*$.
The algebra and this bimodule are finite free over $A$, by construction
over $k$ and the permutation of the Bott--Samelson factors. This also
gives the asserted base change by the bar resolution.

First work at $x=q$ before reduction. Apply
\cite[Theorem~2.4.12 and Remark~2.4.13]{ar261116014}
to the same adjoint group with a split Frobenius endomorphism
over $\mathbb{F}_p$. The equivalence with the free monodromic Hecke
category for the trivial character uses only the pinning and the
choice of a primitive $p$th root of unity. It remains to verify separately that
it intertwines pullback by the given $F$ with restriction of scalars.
It is then possible to pass to the inverse equivalences for $F_*$.
Compare \cite[Lemma~3.8.14]{ar250104113}. The choice of root homomorphisms in
\cite[Section~1.5.7]{ar250104113} uses the same exponent for all
simple roots. For a general isogeny one may choose coordinates on
the negative simple root subgroups so that $F$ acts between them
by $t\mapsto t^{p^{a_s}}$, where $a_s\geq0$. Indeed rescaling them
round any orbit requires solving an equation $z^{N-1}=c$ with
$c\ne0$ and $N$ the product of the exponents on that orbit.
Here $N>1$ since a power of $F$ is a split Frobenius
endomorphism. The negative simple root coordinates give a
homomorphism on the opposite unipotent radical, since commutators
involve only roots of greater height in this system of roots.
By \cite[Section~3.5.1]{ar250104113} the character sheaf used for
averaging is the inverse image under this homomorphism of the
external product of copies of the same Artin--Schreier sheaf.
It is invariant as a multiplicative sheaf under permutation and
under the separate powers of $p$. Indeed $t^{p^a}-t=f(t)^p-f(t)$
with $f(t)=\sum_{i=0}^{a-1}t^{p^i}$ additive.
Consequently the two averaging functors of
\cite[Definition~3.5.2]{ar250104113} commute with $F_*$ by the action
diagrams and invariance of \'etale sheaves under universal
homeomorphisms. Take the isomorphism for the left adjoint to be
the mate of that for the right adjoint. Thus the isomorphisms preserve
the unit and counit of the adjunction. As in
Section~\ref{gr:10.1} consider the Whittaker object
$D_\psi=\operatorname{Av}_{\psi}\mathbf{1}$. It is preserved by $F_*$, with the isomorphism
on the fibre at $1$ given by the action on the coefficients.
For a tilting object $Z$ the tensor maps for $\operatorname{RHom}(D_\psi,D_\psi*Z)$
are given by composition and convolution on the right.
Hence the comparison with $F_*$ respects these maps.
Both actions of the coefficient ring come from monodromy,
so the preceding calculation on the torus gives precisely $\Psi$.
Compare \cite[Section~3.5.2 and Lemma~3.5.24]{ar250104113}.
Use the equivalence for the split form above, without
the restriction on $\ell$ in \cite[Sections~3.5.6 and~3.8]{ar250104113}.

By \cite[Section~1.4.4 and Theorem~6.1.1]{ar241213323} the
$F_*$-twisted trace of the full free monodromic Hecke category
is equivalent to the derived category of representations of $G^F$.
A direct summand suffices. In fact the left and right characters
on the cell of $w$ satisfy $\chi=w\chi'$ by
\cite[Lemmas~4.1.1 and~4.1.3]{ar241213323}. Thus one is trivial
precisely when both are. By \cite[Lemma~4.2.3]{ar241213323}
convolution between this summand and its complement vanishes.
Both are $F_*$-stable. Their twisted traces therefore give a direct
sum decomposition of the full trace, since in the tensor product
over the category and its opposite the two central idempotents
annihilate the mixed terms.

For the pushforward to the quotient by $t:g\mapsto t^{-1}gF(t)$
with $t\in T$
include the shift $[\dim T]$ as in
\cite[Lemma~2.2.1]{ar241213326}. Omit Tate twists in the
isomorphisms of $G^F$-modules. The scalars for the
geometric maps are determined separately below. With this convention the unit gives
the permutation representation on rational flags in degree $0$.
The pushforward takes tilting objects to tilting objects by the
formulas for standard and costandard objects in that lemma.
For the torus in \cite[Lemma~2.8.3]{ar241213323} the Lang map
for $wF$ is still a finite \'etale isogeny, since a power of
$wF$ is split and its differential is nilpotent. The
calculation for the trivial character is given below.
By \cite[Theorem~3.2.4]{ar241213326} the traces of these tilting
objects are projective and concentrated in degree $0$. Indeed
the two cohomological bounds used in that proof follow here from
\eqref{eq:constant-dl-bound}. The standard filtration gives the
lower bound $0$ and the costandard filtration the upper bound $0$
after the shifts by $\ell(w)$. This applies also to the exceptional
isogenies.

Reduction does not change the trace of this summand. To see
this, work over the finite extension of $\mathbb{Q}_\ell$ chosen above.
The completed invariant ring is a power series ring by the theorem
on invariants of reflection groups. On its homogeneous part of degree
$j>0$ the action of $q\theta$ has eigenvalues $q^j$ times roots of
unity. Thus for the induced twist $\sigma$, in either direction,
$1-\sigma$ is invertible on every such part. The augmentation
ideal is their direct product, so $1-\sigma$ maps this ideal
onto itself and induces an automorphism of the cotangent space.
The calculation proceeds with ordinary tensor products, as in
\cite[Lemmas~A.4.2(3)--(4) and~3.2.2(3)]{ar261116014}.
Write $K$ for the coefficient field, $J=K[[t_1,\ldots,t_n]]$ for
the completed invariant ring and $J_\sigma$ for $J$ with the second
action twisted by $\sigma$. Set
\[
 L=J\otimes^{\mathbf{L}}_{J\otimes_K J}J_\sigma .
\]
For $t\in J$ the two actions of $t$ coincide on the diagonal, so
$t-\sigma(t)$ acts by zero on $L$ in the derived category of
$J$-modules. Thus each $t_i$ acts by zero. Tensoring successively
with the two-term Koszul complexes gives
\[
 K\otimes^{\mathbf{L}}_J L
 \simeq\bigoplus_{j=0}^n L[j]^{\binom{n}{j}}.
\]
On the other hand, base change in the first factor of $J\otimes_K J$
gives an isomorphism from the left side to $K\otimes^{\mathbf{L}}_J K$, since
both $J$ and $J_\sigma$ are free over that factor. This has no
cohomology below $-n$. The summand $L[n]$ now shows that $L$ has
no negative cohomology. Its augmentation to $K$ is therefore an
isomorphism, since $\mathrm{H}^0(L)=J/(t-\sigma(t)\mid t\in J)=K$.

Write $D$ for the endomorphism algebra of $B_*$ before reduction
and $M$ for the bimodule in its Hochschild complex over $K$.
The invariants act centrally on $D$. On $M$, precomposition by
$t\in J$ is multiplication by $t$, whereas postcomposition via
$\Psi$ is multiplication by $(q\theta)(t)$, in the notation for the
action induced on $J$. Indeed the isomorphism between the corresponding
Bott--Samelson bimodules applies $q\theta$ to each factor. Thus the right action of $t$ is the left action
of $\sigma(t)$ with $\sigma=(q\theta)^{-1}$.
Both $D$ and $M$ are free over $J$ by the calculation of bimodule
maps and freeness of $S$ over $S^W$. In simplicial degree $r$ the
Hochschild complex has term $M\otimes_K D^{\otimes_K r}$, free
over $J_\sigma\otimes_K J^{\otimes_K r}$. With the Hochschild faces and
degeneracies these rings form a simplicial commutative $K$-algebra
with geometric realisation $L$. The central actions and the twist on
$M$ make the preceding terms a simplicial module over it.
Extension of scalars
by the augmentation in each degree gives the Hochschild complex
after reduction. On geometric realisation this is derived extension
of scalars along $L\to K$. Indeed the two-sided bar construction
computing extension of scalars can be realised in either order,
since tensor products commute with colimits in each variable.
Thus reduction induces an isomorphism on the derived endomorphism
algebras of the compact generators and hence an equivalence of
traces. The bar complexes commute with extension of the coefficient
field.
In particular at $x=q$ the object
$\operatorname{tr} B_*$ is a projective generator in degree $0$
of the indicated summand. For the isogenies considered in
\cite[Section~1.4.1]{ar261116014} see also
\cite[Remark~3.2.4 and Lemma~3.2.5]{ar261116014}.

For a positive braid $c$ write $\Delta_c$ for the tensor product of
the Rouquier complexes $[P_s\to P]$, with $P_s$ in degree $0$, in a
word for $c$. At a realisation,
\begin{equation}\label{e:rouq-specialisation}
 \operatorname{tr}(\Delta_c)[-\ell(c)]
    \simeq R\Gamma_c(X(\varnothing,c\phi)).
\end{equation}
This isomorphism is also needed for maps. Write $R$ for the group
algebra of $X_*(T)$ completed at the augmentation after inversion
of $\ell$ over the finite extension chosen above, with scalars
then extended to $\overline{\mathbb{Q}}_\ell$.
The image of the tilting object for $s$ requires a direct calculation,
since \cite[Lemma~3.5.25 and Theorem~3.5.27]{ar250104113} occur
in a section with a restriction on $\ell$.

Use the construction for the trivial character and the simple
reflection $s$ in Section~\ref{gr:10.1}. In the transverse
calculation the multiplier on the punctured trait is now
$[\alpha^\vee]-1$ for the simple coroot $\alpha^\vee$.
Indeed one may first truncate the variables of the augmentation
ideal at finite powers over the finite extension, take the lattice
spanned by the remaining monomials over its ring of integers and
reduce modulo powers of a uniformiser. A generator of the
pro-$\ell$ quotient of tame inertia acts by $[\alpha^\vee]$,
and the kernel of the projection of inertia onto this quotient
acts trivially and has finite quotients of order prime to $\ell$.
Thus the same two-term complex computes the cohomology.
For fixed truncation take the inverse limit in the uniformiser
and invert $\ell$. Then take the inverse limit in the variables.
The terms have surjective transition maps in both limits and the
restrictions to the closed stratum are recovered from the
truncations as in Section~\ref{gr:10.1}.
The logarithm shows that $[\alpha^\vee]-1$ is a unit times a
linear coordinate. The fibre product constructed there therefore
gives an indecomposable tilting object with a standard
filtration with successive quotients $\Delta_s,\mathbf{1}$ and a
costandard filtration with successive quotients $\mathbf{1},\nabla_s$.

Under the equivalence before reduction, $\nabla_s$ gives the
bimodule free of rank $1$ on the right with left action through
$s$. Indeed the functor is given by morphisms from the big
tilting sheaf, so the image is free of finite rank on the right
in degree $0$ by \cite[Lemmas~3.1.6 and~3.5.4]{ar250104113}.
Left translation by $t$ on the $s$-cell is right translation by
$s(t)$ on its torus coordinate. Invertibility by
\cite[Lemma~4.3.2(iii)]{ar241213323} forces the rank to be $1$.
Indeed the derived tensor product with the inverse is $R$,
so the inverse is also free of rank $1$ on the right with left
action through $s^{-1}=s$. This gives the image of $\Delta_s$.
The calculation with the two filtrations in Section~\ref{gr:10.1}
now applies over $R$. In fact for a variable $v$ negated by $s$
the left basis $f,g$ from the standard filtration satisfies
$f v=-v f$ and $g v=v g+\lambda f$. Indecomposability gives
$\lambda\notin(v)$ and the costandard filtration makes
$\lambda f+2v g$ a generator of a summand on the left, so
$\lambda$ is a unit. Thus the tilting object gives
$R\otimes_{R^s}R$ with generator $g$. The quotient onto the unit
is multiplication, after scaling. This gives the standard object
for $s$ as $[R\otimes_{R^s}R\to R]$ in degrees $0$ and $1$. By
\cite[Lemma~4.3.2]{ar241213323} convolution along a reduced word
gives the standard object for its product. The calculation of
\cite[Lemma~2.2.1 and Remark~2.2.2]{ar261116017} gives
\eqref{e:rouq-specialisation} for a reduced word. Indeed, for
$\Lambda=\overline{\mathbb{Q}}_\ell$ each character of the
finite abelian group $T^{wF}$ gives a separate simple factor
of $\Lambda[T^{wF}]$, where $w$ is the image of the word in $W$.
The idempotent $e_1^\Lambda$ in that remark is therefore
$|T^{wF}|^{-1}\sum_{t\in T^{wF}}t$, even when $\ell$ divides
$|T^{wF}|$. Compare \cite[Definition~2.3.3(ii) and the proof of
Lemma~2.8.3]{ar241213323}. Taking these invariants on the cover
gives the cohomology of its quotient. Check the calculation
for any word, before multiplying the factors, on the chain
of Bruhat cells in the relative bar construction of
\cite[Section~6.3]{ar241213323}. For $r\geq1$ cells $B\dot w_j B$
use the stack given by
their product modulo the changes of representatives
\[
 g_j\longmapsto h_{j-1}^{-1}g_j h_j,\qquad h_j\in B,\qquad
 h_r=F(h_0)\quad (1\leq j\leq r).
\]
Indeed choose $a_0$ with $a_0^{-1}F(a_0)=g_1\cdots g_r$ by Lang's
theorem and set $a_i=a_0g_1\cdots g_i$. The flags $a_iB$ form the
chain with last flag the $F$-image of the first. The choices of $a_0$
differ by left translation by $G^F$. Replacing $a_i$ by $a_i h_i$
changes $a_{j-1}^{-1}a_j$ by the formula above. Thus this stack
is the quotient of the variety of chains by $G^F$.

To compute the coefficients, write $U$ for the unipotent radical of $B$
and use the coordinate $t_j\in T$ given by $g_j\in U\dot w_j t_j U$.
For $h_j\in T$ the new coordinate is
$w_j^{-1}(h_{j-1})^{-1}t_j h_j$. The homomorphism from the $r$ copies of $T$ acting
to the $r$ copies giving the coordinates induces on $V^r$ the map
\[
 (v_0,\ldots,v_{r-1})\longmapsto
 (v_j-w_j^{-1}v_{j-1})_{1\leq j\leq r},\qquad v_r=Fv_0.
\]
Elimination reduces invertibility to that of $1-w_1\cdots w_r F$.
This is invertible because $w_1\cdots w_r\theta$ has finite order
and $q>1$. Thus the homomorphism is an isogeny inducing an
isomorphism on the ring for $T^r$ defined as for $R$ above,
by the logarithm. By \cite[Lemma~2.3.1(i)]{ar241213323}, on the
fibres of the quotient by $T^r$ the external product of the
free monodromic local systems, with coefficients completed as for
$R$, is again the free monodromic local system after this
change of scalars. By \cite[Lemma~2.3.1(ii) and Remark~2.3.2]{ar241213323} applied to
$T^r\to1$, integration gives the augmentation shifted by
$[-2r\dim T]$. The resulting coefficients are constant. Indeed
augmentation maps the free local system to the constant sheaf and
induces an isomorphism in top cohomology on each fibre, on which
translations act trivially. By \cite[Section~4.2]{ar241213323}
and the normalisation above, the $r$ standard objects, the $r-1$
convolutions and the last pushforward together contribute
$[2r\dim T+\sum_j\ell(w_j)]$. This gives extension by zero with
constant coefficients shifted by $\sum_j\ell(w_j)$, proving
\eqref{e:rouq-specialisation}. For the empty word use $r=1$
and $w_1=1$.

For two factors the faces described between Lemmas~6.3.1 and~6.3.2
in \cite[Section~6.3]{ar241213323} give the products $g_1g_2$ and
$g_2F(g_1)=g_1^{-1}(g_1g_2)F(g_1)$. Thus they differ by
$F$-conjugation. On chains the second starts at the next flag
and moves the first step to the end after applying $F$.
By simplicial descent as in \cite[Lemma~6.3.2]{ar241213323} the
inverse of the isomorphism for the twisted trace
\[
 \operatorname{tr}(\Delta_u\otimes\Psi\Delta_v)
    \longrightarrow \operatorname{tr}(\Delta_v\otimes\Delta_u)
\]
is $D_v^*$ for $c=vu$, up to a scalar. In the case
$vu=u\phi(v)$ the arrow for the partial Frobenius morphism
in \cite[Lemma~2.2.9(2)]{ar261116017} goes in the opposite
direction. A braid relation replaces the flags
for a reduced subword by the unique flags for the other reduced
expression, by length additivity. In either comparison, the two
maps of coefficients over the same correspondence differ by an
automorphism of a constant sheaf of rank $1$. This automorphism
is a scalar since the stack of chains is connected, being the
image of the product of connected Bruhat cells. Thus one scalar
works in all degrees and on all constituents.
By \cite[Lemma~2.4.17]{ar261116014} it is possible to choose
isomorphisms for the braid relations in the completed category
over $k$, reduce and extend scalars to $A$. At a realisation two
choices differ by tensoring the identity of the complex with an
automorphism of the unit, since the complex is invertible. For a relation
on part of a word this automorphism acts through monodromy at the
corresponding flag. On the adjacent cell it acts by multiplication
by a unit of the completed group algebra, possibly after the Weyl
group action or the twist. Each action preserves augmentation.
By the calculation on $T^r$ the automorphism therefore acts by
its augmentation on the coefficients of the chain. The same applies
to the isomorphisms $\Psi\Delta_s\simeq\Delta_{\phi(s)}$
used in cyclicity, since $\Psi$ and these isomorphisms lift
to the completed category at $x=q$.

Now determine the simple modules. Work over the local ring
$A_{(x-q)}$. Since each cohomology module of $E$ is finite, the
universal coefficient sequence and Nakayama's lemma show that
$\mathrm{H}^j(E)_{(x-q)}=0$ for every $j<0$ and that $\mathrm{H}^0(E)_{(x-q)}$
is free. Indeed the negative cohomology of the derived fibre
vanishes, including the term $\operatorname{Tor}_1(\mathrm{H}^0(E),k)$
in degree $-1$. The ordinary algebra $\mathrm{H}^0(E)$ can thus be used
after localisation. The trace form
of its regular representation is unimodular, since the fibre is
semisimple in characteristic $0$. In particular the
generic algebra is semisimple. Take a finite splitting extension
of $k(x)$ and let $\mathcal{O}$ be the local ring on the
normalisation at a place over $q$. Index the generic simple right
modules by $\rho$. On each choose a stable $\mathcal{O}$-lattice
$M_\rho$ by taking the span under the order of an arbitrary
lattice. Then
\[
 \mathrm{H}^0(E)\otimes_A\mathcal{O}
   \ \simeq\ \prod_\rho\operatorname{End}_{\mathcal{O}}(M_\rho)^{\mathrm{op}}.
\]
In fact the inclusion is an equality over the fraction field and the
trace form on the left is unimodular, whereas on the right it is
integral. Thus the determinant of the inclusion is a unit and
the two orders are equal. The simple modules of the summand at
$q$ are therefore indexed by the same $\rho$.

Applying $\operatorname{RHom}(\operatorname{tr} B_*,-)$ to
$\operatorname{tr}(\Delta_c)[-\ell(c)]$ and multiplying on the
right by a primitive idempotent in the factor for $\rho$ gives
a perfect complex over $\mathcal{O}$. Indeed each term of
$\Delta_c$ is a summand of a finite sum of copies of $B_*$, so
its trace gives a projective module over the order.
The fibre computes the multiplicities of the corresponding simple
$G^F$-module $\rho_q$ in \eqref{e:rouq-specialisation}. Its Euler
characteristic is the same on the generic and special fibres.
For the positive lift of $w$ this integer is
$\langle\rho_q,R_w(1)\rangle$ by \cite[Corollary~11.3.7(i)]{DM20}.

The summand consists precisely of the complexes with unipotent
constituents. Indeed the standard objects for $w\in W$ generate
the completed category by the proof of \cite[Lemma~2.4.21]{ar261116014}.
Thus their traces generate the summand. By
\cite[Corollary~11.3.7(ii)]{DM20} the simple constituents of their
cohomology groups are exactly the unipotent characters, as $w$
varies. This proves \textup{(i)}.

For $c=b$, whenever a differential has an entry which is a unit,
the corresponding contractible complex can be split off in consecutive
degrees. All the remaining differentials vanish on reduction to
the residue field. By disjointness the remaining complex has at most one nonzero term.
Thus each cohomology module over $\mathcal{O}$ is free of the
generic rank. The traces of endomorphisms of the complex on these
modules are regular at the chosen place.

Now consider any composite as in \textup{(ii)}. The index for
the trivial character is characterised by
$\langle\rho_q,R_w(1)\rangle=1$ for all $w$.
Indeed by \cite[Proposition~10.2.5(i)]{DM20},
$|W|^{-1}\sum_w R_w(1)=1$, and taking the inner product
with $R_v(1)$ gives $1$ for each $v$ by the orthogonality
relations in \cite[Corollary~9.3.2]{DM20}.
Conversely taking the inner product with $\rho_q$ proves
uniqueness. The trivial representation occurs once in degree
$2m$. Indeed each cell $B\dot w_j B$ is smooth and irreducible of
dimension $\dim B+\ell(w_j)$. Their product is a smooth surjective
atlas of the quotient stack of relative dimension $r\dim B$. Hence the
stack is smooth and irreducible of dimension $m$. The variety of chains
is a finite \'etale $G^F$-torsor over the stack. Its irreducible
components are open and closed by smoothness, so $G^F$ acts
transitively on them by connectedness of the quotient. Take on each
component the class of a point in top cohomology. Their sum spans
the invariant line, and by disjointness no other degree contains
the trivial representation.

For $s$ simple let $q_s$ be the degree of the map induced by $F$ on
the projective line of flags of type $s$ through a fixed flag, with
target of type $\phi(s)$. For a rotation by $s$ the pullback
$D_s^*$ sends the sum of the classes of points on the variety of
rotated chains to $q_s$ times the corresponding sum on the
original variety. Indeed in a chain beginning
with $A_0,A_1$ in relative position $s$ forget $A_0$ and append
$F(A_0)$ at the end. Over $A_1$ the choice of $A_0$ is an affine
line, mapped to the corresponding affine line over $F(A_1)$ by $F$.
The other positions impose conditions only on $A_1$, the remaining
flags and $F(A_0)$. Thus the rotation is a base change of this
finite flat radicial morphism of degree $q_s$ between bundles
with fibre an affine line. It maps the components bijectively,
and the inverse image of a point on a component has length $q_s$.
This gives the asserted factor on top cohomology. For a split
Frobenius endomorphism followed by a diagram automorphism,
$q_s=q$. In general the exponent on the simple root group is $q_s$, equivalently
$F^*\alpha_{\phi(s)}=q_s\alpha_s$ for the simple roots. Thus
$q_s=c_sq$ with $c_s$ independent of $q$.

Form the composite over the generic field using the trace functor.
Divide by its scalar on the line for the trivial character and
multiply by $c_sx$ for each cyclic conjugation moving an initial
simple reflection $s$, using the reciprocal for the inverse move.
A move by a word is the composite of the moves by its letters.
The isomorphisms for braid relations preserve the sum of the classes of points.
The scalar is a unit at every indicated place
since the composite there is invertible. Thus at each realisation
the normalised map agrees with the geometric map on the line for
the trivial character. As the scalar was common to all constituents,
the maps agree on the whole cohomology. This proves \textup{(ii)}.
\end{proof}

For a fixed root datum the choice of $\theta$ does not affect the
assertion if the diagram action is fixed. Indeed two choices
differ on each irreducible component $i$ by a positive scalar
$d_i$, by irreducibility of its reflection
representation. The product of the $d_i$ on each orbit is $1$ by
finite order. Write $d_i=t_{\phi(i)}/t_i$. Rescaling by $t_i$ on
component $i$ conjugates one linear action to the other, preserving
the construction with the $P_s$. Transport the maps for
braid relations along this isomorphism, as their choice does not
affect the normalised composites. The factors $c_s$ change by
$d_i$ when $s$ lies in $i$, since the simple coroot maps to $q_s$
times its successor. These changes cancel on a closed path.
Indeed a rotation replaces a letter of $i$ by one of $\phi(i)$,
and braid moves preserve the number of letters in each component.

One may also vary the root datum while keeping the Coxeter system
and $\theta$ on its reflection representation fixed. Choose a $W$-equivariant
isomorphism of the two reflection representations taking the simple
coroots to positive multiples of the corresponding simple coroots
and intertwining the two actions of $\theta$. Indeed on each
irreducible component the images of the simple coroots under an
intertwining isomorphism are scalar multiples of the corresponding
coroots by equivariance. The ratios of the scalars within a component
are positive by the Cartan integers on adjacent vertices. This also
holds between corresponding vertices under $\phi$, since the two
isogenies take simple coroots to positive multiples of simple coroots.
The isomorphism can therefore be rescaled on each orbit of components. Write
$(\alpha_s^\vee)'=a_s\alpha_s^\vee$ for the two choices.
The scalars $a_s$ are constant on conjugacy classes of simple
reflections, since an element conjugating two such reflections
carries one coroot to the other up to sign in each root system.
The bimodules $P_s$ and the twist have not changed, and
$c'_s/c_s=a_s/a_{\phi(s)}$. For a word take the product of $a_s$
over its letters. A braid relation preserves this product, since
the two letters in a braid relation of odd length are conjugate.
A rotation by $s$ divides the product by $a_s/a_{\phi(s)}$.
Hence the extra factors in the normalisation cancel on every
closed path.

\begin{corollary}\label{c:generic-hec-pairing}
Let the root datum, $b$ and $\theta$ be fixed as in
Proposition~\ref{p:generic-graded}. Suppose that the $G^F$-modules
$\mathrm{H}_c^i(X)$ are pairwise disjoint for every realisation and that
the geometric action induces an isomorphism from the specialisation
of a fixed cyclotomic Hecke algebra of $C$ to
$\operatorname{End}_{G^F}(\mathrm{H}_c^*(X))$ at every realisation.
Let the correspondence of generic Hecke characters with
$\operatorname{Irr}(C)$ at the group algebra be fixed.
Then the partition of $\operatorname{Irr}(C)$ by cohomological
degree and the correspondence with the indices of the unipotent
constituents in Proposition~\ref{p:generic-graded} are independent
of $q$ when both factors are specialised at the same place using
the positive roots of $q$.
\end{corollary}

\begin{proof}
As in Section~\ref{bdm:parameters}, enlarge the splitting field
to contain $y$ with $y^a=x$ and to split the Hecke algebra.
Use a fixed place above $y=\eta$ for the group algebra and
places above $y=q^{1/a}>0$ at the realisations, with the same
choices for any further roots needed for the characters.
By the proof of Proposition~\ref{p:generic-graded} every composite
from $b\phi$ to itself acts on each multiplicity space over the
splitting field. At each place over $y=q^{1/a}$ these endomorphisms preserve
the lattice given by the cohomology of the complex over $\mathcal{O}$. Their matrices satisfy
the braid and Hecke relations, including equality for paths
representing the same braid, since they do so at infinitely many
places. Indeed from one realisation others are obtained with the
same $\theta$ by replacing $F$ by $F^{1+n\delta}$ for $n\geq0$.
The corresponding values $q^{1+n\delta}$ are distinct, and a
nonzero entry of a matrix over the finite extension of $k(x)$
has only finitely many zeros.
At each place over $y=q^{1/a}$ the same argument with the trace form
splits the finite free Hecke algebra over the local ring.
On the direct sum of the nonzero multiplicity spaces the action
gives an isomorphism to the product of their matrix algebras over
this ring, by the hypothesis on the fibre
and Nakayama's lemma applied to the map between free modules of the
same rank. Thus the central idempotent selecting a given space
selects it already at the generic point. Its degree was determined
in Proposition~\ref{p:generic-graded}. For split groups and period $(d,2)$ this gives the
partition in \cite[Conjecture~5.7(4)]{BM97} after duality, as
explained below. For split groups the construction
uses only the reflection representation of $W$ and $b$, since
$\theta=1$ and the logarithm makes the action on the variables linear.
\end{proof}
\subsection{Calculation of the degrees and characters}
\label{ss:degree-matrices}

It remains to compute the partition in
Corollary~\ref{c:generic-hec-pairing} by ranks of matrices.
The calculation uses only the reflection representation, $\Psi$ and words
in the braid generators, without using the cohomology groups
of the variety or their characters.

Work over the splitting field used in
Corollary~\ref{c:generic-hec-pairing}. Use the bimodules
and notation of Proposition~\ref{p:generic-graded}. For two sums of
Bott--Samelson bimodules $U,V'$ form the vector space
\begin{equation}\label{e:trace-quotient}
 T(U,V')=
 \frac{\operatorname{Hom}(B_*\otimes U,V'\otimes\Psi B_*)}
 {\langle f(a\otimes 1)-(1\otimes\Psi a)f
     \mid a\in\operatorname{End}(B_*),\
     f\in\operatorname{Hom}(B_*\otimes U,V'\otimes\Psi B_*)\rangle}.
\end{equation}
All Hom spaces in this quotient are spaces of bimodule maps.
For a summand $Z$ of $B_*^n$ write $[Z,f]$ for the class of a map
$f:Z\otimes U\to V'\otimes\Psi Z$, defined as follows.
Choose maps $i_j:Z\to B_*$, $p_j:B_*\to Z$ with
$\sum_jp_ji_j=1_Z$ and take the class of
$\sum_j(1\otimes\Psi i_j)f(p_j\otimes 1)$. Inserting a second
such decomposition and using the relations in
\eqref{e:trace-quotient} proves independence of this choice.
Composition is given by
\begin{equation}\label{e:trace-product}
 [Z',g]\,[Z,f]
 =[Z'\otimes Z,(g\otimes 1)(1\otimes f)].
\end{equation}
A bimodule map $f$ itself gives $[P,f]$.

Indeed $T(U,V')$ is $\operatorname{Hom}(\operatorname{tr} U,
\operatorname{tr} V')$ in degree $0$. By
\cite[Proposition~A.5.1]{ar261116014} this is degree $0$ Hochschild
homology for the functor $Z\mapsto V'\otimes\Psi Z\otimes {}^\vee U$.
Using $B_*$ as additive generator and the adjunction with
co-evaluation $1\to U\otimes {}^\vee U$ gives exactly
\eqref{e:trace-quotient}. Apply the formula following
\eqref{ta:ordinaryhh} with $x=U$, $y=V'$, $z=Z$ and $F=\Psi$,
reversing the tensor product and taking the component from $U$ to $V'$ for $U\oplus V'$ in
\cite[(7.68)--(7.70) and Proposition~7.95]{ar250407482}.
Thus $[Z,f]$ acts by inserting $1\to Z^\vee\otimes Z$ to the
left of $U$, applying $1\otimes f$, moving $Z^\vee$ to the
right by the isomorphism for the trace and applying $\Psi$ of the
evaluation $Z\otimes Z^\vee\to1$.
In the composite for $[Z',g]\,[Z,f]$ the two co-evaluations
insert $Z^\vee\otimes (Z')^\vee\otimes Z'\otimes Z$.
This is the co-evaluation for $Z'\otimes Z$, and the evaluations
combine in the same order. This gives \eqref{e:trace-product}.
In particular
\[
 \operatorname{tr}(U\otimes\Psi Z)\longrightarrow
 \operatorname{tr}(Z\otimes U)
 \]
is the inverse of the isomorphism given by cyclicity and is represented
by $[Z,1_{Z\otimes U\otimes\Psi Z}]$, by the triangle identities.

Use \eqref{e:trace-product} to form $E_0=T(B_*,B_*)$ and the complex of
right $E_0$-modules
\[
 K_b=T(B_*,\Delta_b)[-m],
\]
where the functor is applied term by term. Indeed the complexes of
maps between the traces of summands of $B_*^n$ are concentrated in
degree $0$. The additive category generated by these traces and
their summands is thus equivalent to the category of finitely
generated projective right $E_0$-modules. Applying
$\operatorname{RHom}(\operatorname{tr}B_*,-)$ to the shifted trace
of $\Delta_b$ gives $K_b$ with the indicated differentials.

For a braid relation compute a basis over $\overline{\mathbb{Q}}$ of the maps between the
two Rouquier complexes up to homotopy, by linear equations before
extension of scalars. By
\cite[Lemma~2.4.17]{ar261116014} and reduction the complexes
are invertible and isomorphic. Thus the space of maps is free of
rank $1$ over the endomorphism ring $P$ of the unit.
Since $P$ is local, some basis element generates this module
and is therefore an isomorphism. For each basis element the
equations for a homotopy inverse and the two homotopies are
linear, so this gives an isomorphism by finitely many operations.
Two choices differ by a unit of $P$, which lifts to a unit of
the completed ring. Thus normalisation gives
the same maps for composites from $b\phi$ to itself.

For cyclic conjugation use the class $[Z,1_{Z\otimes U\otimes\Psi Z}]$
on each pair of terms, with
the Koszul sign $(-1)^{ij}$ when interchanging degrees $i$ and $j$.
Indeed apply the two exact bifunctors
$(U,Z)\mapsto\operatorname{tr}(U\otimes\Psi Z)$ and
$(U,Z)\mapsto\operatorname{tr}(Z\otimes U)$ to the two complexes.
On pairs of additive generators their values are projective modules
in degree $0$,
with discrete mapping spaces. Their natural isomorphism on these
pairs therefore extends to the total complex, before the common shift
$[-m]$. For each simple factor use the same construction with
the positive lifts of all $w\in W$. Exactly one factor gives Euler
characteristic $1$ for all $w$ on taking a primitive idempotent
as below. Normalise on its line in degree $2m$ as in
Proposition~\ref{p:generic-graded}.

For each $\rho$ take a primitive idempotent $e_\rho$ in the
corresponding simple factor of $E_0$. Write $\partial_i$ for the
differential of $K_b e_\rho$ out of degree $i$ and set
\[
 h_i(\rho)=\dim(K_b^i e_\rho)
     -\operatorname{rank}\partial_i
     -\operatorname{rank}\partial_{i-1}.
\]
For each $\rho$ with $\sum_i h_i(\rho)>0$ the cohomological
degree and the character on the multiplicity space are
\[
 i(\rho)=\frac{\sum_i i\,h_i(\rho)}{\sum_i h_i(\rho)},\qquad
 \chi_\rho(D)=(-1)^{i(\rho)}
    \sum_j(-1)^j\operatorname{Tr}(D\mid K_b^j e_\rho).
\]
Here $D$ is a chain map representing the normalised action, using
homotopy inverses for the inverse arrows. These equalities follow
from disjointness and the alternating trace formula for complexes.

For each $v\in C$ choose a lift $u_v\in B(C)$. The images of
the $u_v$ form a basis over the generic field. Indeed the
determinant of their coordinates in a basis of the free Hecke
algebra is nonzero at $y=\eta$, since there they give the group
basis. The values of $\chi_\rho$ on these lifts are regular at
$y=\eta$ by Section~\ref{bdm:parameters}. Their values there
give the corresponding character of $C$. Thus it suffices to
evaluate $\chi_\rho$ on the finitely many lifts $u_v$.
The characters with $i(\rho)=n$ give the part for $\mathrm{H}_c^n(X)$.
The $m$ factors of $\Delta_b$ have terms only in degrees $0$ and $1$,
so $K_b$ has terms only in degrees $m$ through $2m$.
In the ordinary cohomology of \cite[Conjecture~5.7(4)]{BM97}
the part indexed by $n$, $0\le n\le m$, is given by
$2m-i(\rho)=n$. Indeed Poincar\'e duality replaces $\rho_q$ by
its contragredient and gives an action of the Hecke algebra
on the right of the dual of the multiplicity space by transposition, as in \cite[before 2.15, p.~88]{BM97}.

\begin{proof}[Proof of Theorem~\ref{bdm:main}, part \textup{(iii)}]
Fix $W$, the periodic braid and the normalised action $\theta$ on
the real vector space spanned by the cocharacters of the image of
the chosen torus in the adjoint group, as in the statement. Part \textup{(ii)} gives
disjointness and the endomorphism algebra for every realisation.
The lists in Section~\ref{bdm:parameters} and the substitution
for cycles of simple factors give the same Hecke parameters as
functions of $x$ in every realisation. Thus
Corollary~\ref{c:generic-hec-pairing} applies with the fixed
bijection at $y=\eta$. Write $E_{\chi_\rho,q}$ for the simple
module with the specialised character determined above. Then
\[
 \mathrm{H}_c^n(X)\simeq
  \bigoplus_{i(\rho)=n}\rho_q\otimes E_{\chi_\rho,q},
\]
where both factors are specialised at the same place above $q$.
The ranks giving $i(\rho)$ are taken over the generic field.
By the cancellation of contractible summands in the proof of
Proposition~\ref{p:generic-graded}, the same degree is obtained
at every such place.
\end{proof}

\clearpage

\part{Appendices}
\appendix
\renewcommand{\thesection}{\AlphAlph{\value{section}}}

\section{Elementary divisors of Cartan matrices and twisted group algebras}\label{app:cartan}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\newtheorem{Appcartantheorem}{Theorem}
\newtheorem{Appcartanlemma}[Appcartantheorem]{Lemma}
\newtheorem{Appcartancor}[Appcartantheorem]{Corollary}
\newtheorem{Appcartanprop}[Appcartantheorem]{Proposition}
\let\Br\relax\newcommand\Br{\operatorname{Br}}
\let\Irr\relax\newcommand\Irr{\operatorname{Irr}}
\let\IBr\relax\newcommand\IBr{\operatorname{IBr}}
\let\Aut\relax\newcommand\Aut{\operatorname{Aut}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\gr\relax\newcommand\gr{\operatorname{gr}}
\let\Tr\relax\newcommand\Tr{\operatorname{Tr}}
\let\rad\relax\newcommand\rad{\operatorname{rad}}
\let\NN\relax\newcommand\NN{\mathcal{N}}
\let\LL\relax\newcommand\LL{\mathcal{L}}
\let\FF\relax\newcommand\FF{\mathcal{F}}
\let\HH\relax\newcommand\HH{\mathcal{H}}
\let\ld\relax\newcommand\ld{\ell}
\let\od\relax\newcommand\od{\operatorname{ord}}
\let\Cl\relax\newcommand\Cl{\operatorname{Cl}}
\let\Syl\relax\newcommand\Syl{\operatorname{Syl}}
Let $k$ be an algebraically closed field of characteristic $p$.
Let $G$ be a finite group and $B$ a block of $kG$ with defect group $P$. Denote by $\ell(B)$ the number
of isomorphism classes of simple $B$-modules and by $B^*$ the Brauer
correspondent of $B$ in the normaliser of $P$. Let $\mathcal{C}_{>1}(B)$
be the multiset of elementary divisors greater than $1$ of the Cartan
matrix of $B$. For a direct sum of blocks take the union with
multiplicities. A derived equivalence preserves the Euler form on
perfect complexes and hence this multiset. For $n>1$ let
$\mathcal{H}_{<n}$ be the hypothesis that $\ell(c)=\ell(c^*)$ for
every block $c$ of a finite group with an abelian defect group of
order less than $n$.
In a proof of Brou\'e's abelian defect group conjecture by induction on
the order of the defect group, $\mathcal{H}_{<n}$ follows from the induction
hypothesis. The equality is needed only for certain blocks of quotient
groups.

\begin{Appcartantheorem}\label{ap:cartan:t:main}
Let $B$ be a block with an abelian defect group $P$ of order $n>1$.
Under the hypothesis $\mathcal{H}_{<n}$ the following assertions hold.
\begin{enumerate}
\item $\mathcal{C}_{>1}(B)=\mathcal{C}_{>1}(B^*)$.
\item Let $E\le\Aut(P)$ be the inertial quotient acting on $P$.
Suppose that $B$ is derived equivalent to $k[P\rtimes E]$. Then
$B^*$ is Morita equivalent to $k_\alpha[P\rtimes E]$ for a normalised
$2$-cocycle $\alpha$ on $E$ with values in $k^\times$, inflated to $P\rtimes E$.
For every such $\alpha$, the class $[\alpha]$ restricts trivially
to every abelian subgroup of $E$.
In particular $\ell(B)=\ell(B^*)$. If the Bogomolov multiplier
of $E$ is zero, then $k_\alpha[P\rtimes E]$ is isomorphic to $k[P\rtimes E]$
by an $E$-graded isomorphism which is the identity on $kP$.
\end{enumerate}
\end{Appcartantheorem}
For (1) compare class sums in centralisers of subgroups $Q$ of $P$
by descending induction on $|Q|$, using $\mathcal{H}_{<n}$ for blocks
of certain extensions of $\Cent_G(Q)/Q$ when $Q\ne1$. For (2),
suppose that two commuting elements have lifts which do not commute.
The proof shows that some element in a class that is not regular for $\alpha$ then fixes a nonidentity element of
$P$. Its contribution to the Cartan determinant of the untwisted algebra is greater than
$1$ and is absent from the Cartan determinant of the twisted algebra. In
Theorem~\ref{ap:cartan:t:return} the same argument applies to a
possibly nonfaithful action to compare the two actions on the block algebra. In (2) both algebras have the same
action of $E$ on $P$ and one of them has the trivial cocycle.

\subsection{Class sums of $p$-regular elements}
For a finite group $H$ let $U_H$
be the span in $kH$ of the class sums of $p$-regular elements.
A defect group of the conjugacy class of $x$ means a Sylow $p$-subgroup of
$\Cent_H(x)$. Let $X_H(R)$ be the span of those class sums in $U_H$ for which
the defect group is conjugate to $R$, and let $U_{\le j}$ be the sum of
the $X_H(R)$ with $|R|\le p^j$. Denote a block idempotent by $c$.

\begin{Appcartanlemma}\label{ap:cartan:l:orbit}
Let $\Gamma$ be a finite $p'$-group with a homomorphism to
$\operatorname{Out}(H)_c$. Then
\[
             \dim (cU_H)^\Gamma=|\IBr(c)/\Gamma|.
\]
Multiplication by $c$ preserves $U_H$ and each $U_{\le j}$.
\end{Appcartanlemma}
\begin{proof}
Take a splitting $p$-modular system with complete discrete valuation
ring $\mathcal{O}$ and residue field $k$. Index the columns
by representatives $x_j$ of the $p$-regular classes and the rows
by the irreducible Brauer characters $\varphi_i$ of $H$. Set
\[
 Y=(\varphi_i(x_j)),\qquad T=(\varphi_i(x_j^{-1}))^{\mathrm{t}},
 \qquad D=\operatorname{diag}(|\Cent_H(x_j)|).
\]
Write $C$ for the full Cartan matrix. The projective indecomposable
characters have table $\Phi=CY$ on these classes and vanish on the
other classes. To see the vanishing, restrict to a cyclic subgroup.
Each eigenspace of its $p'$-part is free over the group algebra of its $p$-part.
By the orthogonality relations for Brauer characters
of Hiss, Jansen, Lux and Parker~\cite[Theorem~2.3.2]{HJLP93},
\[
                    \Phi D^{-1}T=1.
\]
Indeed let $\mathrm{D}$ be the decomposition matrix with rows
indexed by the ordinary irreducible characters. Pairing the projective
characters with these characters gives
$\Phi D^{-1}T\mathrm{D}^{\mathrm{t}}=\mathrm{D}^{\mathrm{t}}$.
The columns of $\mathrm{D}^{\mathrm{t}}$ span in characteristic $0$
since ordinary characters span on restriction to the $p$-regular classes.

Every entry of $\Phi D^{-1}$ belongs to $\mathcal{O}$. For
$S\in\Syl_p(\Cent_H(x_j))$, restrict a projective lattice to
$S\times\langle x_j\rangle$. Each eigenspace of $x_j$ is projective,
hence free over $\mathcal{O} S$, so its rank is divisible by $|S|$.
Thus $T$ is invertible over $\mathcal{O}$. So too is $Y$, since
inversion permutes the rows of $T$ to give $Y^{\mathrm{t}}$. This gives
\[
                             TCY=D.
\]
The map $T$ takes the basis indexed by the $\varphi_i$ to the
linear combinations of the $p$-regular class sums with coefficients $\varphi_i(x_j^{-1})$.
It intertwines automorphisms and block projections. For the latter,
extend the Brauer characters by zero. Over the fraction field they
are combinations of the projective characters of their own block
by invertibility of its Cartan matrix. For an ordinary irreducible
$\chi$ the sum $\sum_{x\in H}\chi(x^{-1})x$ is a multiple of its
central idempotent. Thus the asserted identity holds over the
fraction field and hence integrally. After reduction, $cU_H$ is isomorphic
to the permutation module on $\IBr(c)$. Its fixed space has dimension
equal to the number of $\Gamma$-orbits, since inner automorphisms
act trivially on both spaces.

For $j\ge0$ and an integral matrix $M$ of this size let $F_j(M)$ be the
image in the residue space of
\[
    \{v\in\mathcal{O}^{\ell} : p^j v\in M\mathcal{O}^{\ell}\},
    \qquad \ell=|\IBr(H)|.
\]
Reduction of $T$ takes $F_j(C)$ onto $F_j(D)=U_{\le j}$.
By the Smith normal form the dimension on the $c$-summand counts
the elementary divisors of $C_c$ with $p$-valuation at most $j$.
These elementary divisors divide the order of a defect group of $c$
by Linckelmann~\cite[Corollary~6.5.15]{Linck}, so they are powers of $p$.

Let $\mathcal{R}$ be any family of $p$-subgroups closed under
conjugation and passage to subgroups. An element $z\in U_H$ is a
sum of class sums with defect groups in $\mathcal{R}$, with coefficients in $k$,
if and only if $\Br_R(z)=0$ whenever $R\notin\mathcal{R}$.
Indeed $\Br_R$ deletes the terms outside $\Cent_H(R)$.
Since $\Br_R(cz)=\Br_R(c)\Br_R(z)$ and $cz\in U_H$, this condition
is preserved by multiplication by $c$.
\end{proof}

For abelian $R$ let $d$ be a block of $\Cent_H(R)$ with
$\Br_R(c)d=d$, and set
\[
  W_H(R,d)=dX_{\Cent_H(R)}(R),\qquad
  A_H(R,d)=\Norm_H(R,d)/\Cent_H(R).
\]
The first space is a direct summand of $X_{\Cent_H(R)}(R)$ because $R$
is central in $\Cent_H(R)$ and therefore is contained in every defect group of a class there. The argument uses the following equivariant form of the
calculation with lower defect groups.

\begin{Appcartanlemma}\label{ap:cartan:l:gr}
Suppose that $c$ has an abelian defect group. For $j\ge0$ write
$\gr_j(cU_H)=cU_{\le j}/cU_{\le j-1}$, where $U_{\le-1}=0$. Then
\[
 \gr_j(cU_H)\cong
 \bigoplus_{[(R,d)]_H,\ |R|=p^j} W_H(R,d)^{A_H(R,d)}
 \tag{1}
\]
over $H$-conjugacy classes of $c$-Brauer pairs. The isomorphism is induced by the
Brauer homomorphisms followed by multiplication by $d$ and is natural
for automorphisms. Its dimension is the multiplicity of $p^j$ as an elementary divisor of the Cartan matrix of $c$.
\end{Appcartanlemma}
\begin{proof}
On $U_{\le j}$ take the projections at representatives $R$ of all
conjugacy classes of subgroups of order $p^j$. Their common kernel is $U_{\le j-1}$.
On $cU_{\le j}$ only abelian $R$ contribute, as $\Br_R(c)\ne0$
requires $R$ conjugate into a defect group. Fix such $R$, write
$L=\Cent_H(R)$, $N=\Norm_H(R)$ and $A=N/L$. The image of $U_{\le j}$
at $R$ equals
\[
             \Tr_1^A X_L(R),\qquad \Tr_1^A v=\sum_{a\in A}av.
\]
Indeed, a conjugacy class in $H$ with defect group $R$ meets $L$ in one $N$-orbit
of $L$-conjugacy classes, by Sylow conjugacy in the centraliser of a representative.
Conversely, for a $p$-regular element $x\in L$ with $R\in\Syl_p(\Cent_L(x))$ the stabiliser
of its $L$-conjugacy class in $A$ is $\Norm_{\Cent_H(x)}(R)/\Cent_L(x)$. This stabiliser
has $p'$-order exactly when $R$ is a Sylow $p$-subgroup of $\Cent_H(x)$.
Indeed, if $R$ is properly contained in a $p$-subgroup of $\Cent_H(x)$,
its normaliser in that subgroup properly contains $R$. Thus the orbits for which $R$ is Sylow are exactly the
orbits with nonzero trace, and the trace of a basis element is the order of its stabiliser times the orbit sum.
Nonconjugate subgroups $R$ of the same order give disjoint sets of classes.

After projection by $\Br_R(c)$ the trace is the full invariant
space. Indeed $A$ permutes the idempotents $d$ occurring in
$\Br_R(c)$ and hence the corresponding summands $dX_L(R)$. The
stabiliser $A_H(R,d)$ of each $d$ has order prime to $p$ by
Linckelmann~\cite[Theorem~8.5.2 and Proposition~8.1.11]{Linck}. Indeed all subgroups
of an abelian defect group are fully normalised and conjugation by
the defect group induces only the identity on them.
Any invariant vector on such an
orbit is the trace of its component at $d$ divided by the order of
the stabiliser. Evaluation at orbit representatives now gives (1).

The dimension assertion follows from the computation of $F_j(C)$
in the proof of Lemma~\ref{ap:cartan:l:orbit}.
\end{proof}
\subsection{Blocks of quotients of centralisers and their extensions}
Let $B$ have abelian defect group $P$ of order $n>1$ as in
Theorem~\ref{ap:cartan:t:main}. Fix a maximal $B$-Brauer pair $(P,b_P)$ in $G$.
For $Q\le P$ let $b_Q$
be the block of $H_Q=\Cent_G(Q)$ for which $(Q,b_Q)\le(P,b_P)$, with $b_1=B$. Write
$N=\Norm_G(P)$ and use a star for the corresponding construction on
$B^*$ in $N$, with the same maximal pair. Since $P$ is abelian, $Q$
is fully centralised and $b_Q$ has defect group $\Cent_P(Q)=P$ by Linckelmann~\cite[Proposition~8.5.3(i)]{Linck}.
Here $H_Q^*=\Norm_{H_Q}(P)$, and the pair $(P,b_P)$ determines
$b_Q^*$ as the Brauer correspondent of $b_Q$ in $H_Q^*$.
Write $E=\Norm_G(P,b_P)/\Cent_G(P)$. Every morphism in the fusion system on $P$ is the
restriction of an element of $E$, by Linckelmann~\cite[Proposition~8.1.13]{Linck}, since the subgroup
to which the morphism extends is all of $P$ by commutativity. This also holds for $B^*$.
In particular
\[
 A_Q=\Norm_G(Q,b_Q)/H_Q\cong \Norm_E(Q)/\Cent_E(Q)
\]
for $B$ and $B^*$, via restriction to $Q$.
For $V\le A_Q$ write $J_V$ for its inverse image in $\Norm_G(Q,b_Q)$
and $J_V^*=J_V\cap N$. By equivariance of Brauer correspondence
$\Norm_N(Q,b_Q^*)=\Norm_G(Q,b_Q)\cap N$. The extension property gives
$J_V=H_QJ_V^*$, so $J_V^*/H_Q^*\cong V$.
The action on $\IBr(b_Q)$ factors through $A_Q$.

\begin{Appcartanlemma}\label{ap:cartan:l:small}
Suppose that $\mathcal{H}_{<n}$ holds and let $1\ne Q\le P$. Then the
actions of $A_Q$ on $\IBr(b_Q)$ and on $\IBr(b_Q^*)$ have the same
permutation character.
\end{Appcartanlemma}
\begin{proof}
Take any cyclic $V\le A_Q$. Both $H_Q$ and $J_V$ contain $Q$
normally, and $Q$ is central in $H_Q$. Its central quotient takes
$b_Q$ to a block $\bar b_Q$ of defect $P/Q$. Its correspondent
in $\Norm_{H_Q/Q}(P/Q)=H_Q^*/Q$ is $\bar b_Q^*$.
The assertion on the quotient and the correspondent follows from
\cite[Theorem~5.6(i)]{GradedReduction} with normal subgroup $H_Q$ of $J_V$ and $Q\le \Zent(H_Q)$.
Indeed, to check correspondence,
apply the Brauer homomorphism at $P$ to the block idempotent, then
take its image in the quotient. On a $P$-fixed sum the result is the
projection at $P/Q$ of its image, since the terms in every nontrivial
$P$-orbit over a fixed coset have sum $0$ in that coset.

For each $U\le V$, every block of $J_U/Q$ covering $\bar b_Q$
has defect group conjugate to $P/Q$ by
Linckelmann~\cite[Theorem~6.8.9(i)]{Linck}, since $|J_U:H_Q|$
is prime to $p$. Hence $\mathcal{H}_{<n}$ gives the equality of
the numbers of simple modules for each such block and its Brauer
correspondent. Only these instances of $\mathcal{H}_{<n}$ are
needed here. Since $\Norm_{J_V/Q}(P/Q)=J_V^*/Q$, apply
Lemma~\ref{lem:cyclicweights} to $\bar b_Q$ and the extension
$H_Q/Q\trianglelefteq J_V/Q$ with quotient $V$. Inflation thus
gives isomorphic $V$-sets $\IBr(b_Q)$ and $\IBr(b_Q^*)$.
As $V$ runs through the cyclic subgroups of $A_Q$, this gives
the asserted equality of permutation characters.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ap:cartan:t:main}(1)]
Let $W_R=W_G(R,b_R)$ and let $E_{Q,V}$ denote the inverse image
of $V$ in $\Norm_E(Q)$. For any $V\le A_Q$,
\[
 |\IBr(b_Q)/V|=
 \sum_{R\in[Q,P]/E_{Q,V}}
 \dim W_R^{\,E_{Q,V}\cap \Norm_E(R)}.                    \tag{2}
\]
The interval $[Q,P]$ consists of all subgroups of $P$ containing $Q$.
In the exponent take the image under restriction to $R$.
To see (2), apply Lemmas~\ref{ap:cartan:l:orbit} and \ref{ap:cartan:l:gr} in $H_Q$
and take $V$-invariants. This is exact because $|A_Q|$ is prime to
$p$. The defect group of every contributing class contains the central subgroup
$Q$. The relevant pairs in $H_Q$ are represented by $(R,b_R)$
with $Q\le R\le P$, since the maximal pair is $(P,b_P)$ and
$\Cent_{H_Q}(R)=\Cent_G(R)$. The morphisms of the fusion system of $b_Q$
are restrictions of elements of $\Cent_E(Q)$ by Linckelmann~\cite[Proposition~8.5.4(i)]{Linck}, since
$\Norm_{H_Q}(P,b_P)/\Cent_{H_Q}(P)=\Cent_E(Q)$.
For each element of $V$ choose a representative in $\Norm_G(P,b_P)$
normalising $Q$. It permutes the $H_Q$-orbits as does its image in
$E_{Q,V}$. If it preserves such an orbit, it can be multiplied by a
representative in $\Norm_{H_Q}(P,b_P)$ of an element of $\Cent_E(Q)$
to fix the chosen pair. The invariants
of the direct sum over that orbit are exactly those on the right
of (2). This also proves (2) for $Q=1$, with $V=1$.

Descending induction on $|Q|$ for $Q\ne1$ gives
$\dim W_Q^V=\dim (W_Q^*)^V$ for every subgroup $V$ of $A_Q$.
The left sides of (2) agree by Lemma~\ref{ap:cartan:l:small} and Burnside's
orbit formula. All terms with $R>Q$ agree by induction. The term
with $R=Q$ is the desired dimension. This starts at $Q=P$ with
no terms to subtract. Finally use (1) for $G$ and $N$ in each
positive degree $j$. The same orbits occur and the corresponding
invariant dimensions have just been shown equal.
\end{proof}

\subsection{A class with a nonzero fixed vector}
Let $F$ be any finite $p'$-group acting on the nontrivial abelian
$p$-group $P$. For a $2$-cocycle $\gamma$ on $F$ with values in $k^\times$
write $A_\gamma=k_\gamma[P\rtimes F]$, inflating $\gamma$ to the
semidirect product. A class $[s]$ is regular for $\gamma$ if
the lift of $s$ commutes with the lifts of $\Cent_F(s)$ in its
central extension defined by the cocycle.

\begin{Appcartanlemma}\label{ap:cartan:l:det}
The Cartan determinant of $A_\gamma$ is
\[
       \prod_{[s]\ \mathrm{regular\ for}\ \gamma}|\Cent_P(s)|.
\]
Moreover, this determinant equals that of $k[P\rtimes F]$ if and only
if the lifts of every pair of commuting elements of $F$ commute.
\end{Appcartanlemma}
\begin{proof}
By~\eqref{eq:classdiv} the elementary divisors are the numbers
$|\Cent_P(s)|$ for the classes regular for $\gamma$. Their product
gives the determinant, so equality with the untwisted determinant
holds if every class of $F$ is regular.

If two commuting elements have noncommuting lifts, take $D\le F$
generated by these two elements. Commutators of lifts define
a nontrivial alternating pairing on $D$. Write $R$ for its radical
and take any linear constituent $\psi$ of $D$ on
$k\otimes_{\mathbb{F}_p}\Omega_1(P)$. The kernel of $\psi$ cannot
be contained in $R$, since $D/R$ would then be cyclic and its
induced alternating pairing would vanish. Choose
$s\in\ker\psi\setminus R$. It is nonregular and fixes a nonzero
vector, also over $\mathbb{F}_p$ by rank invariance under scalar
extension. Thus a factor at least $p$ is absent from the product.
This proves strict inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ap:cartan:t:main}(2)]
Apply K\"ulshammer's theorem~\cite[Theorem~A and the convention
following it, p.~148]{Ku85} to $B^*$ with normal defect group $P$,
taking $R=F=k$ in his notation. The splitting hypothesis holds
since $k$ is algebraically closed. Since $P$ is abelian the complement
in that theorem is $E$. The central separable factor is a matrix
algebra over $k$.
Moreover $\mathrm{H}^i(P,k^\times)=0$ for $i>0$, since raising to $|P|$ is an
automorphism of $k^\times$. Hence inflation from $E$ induces an
isomorphism in degree $2$. Thus $B^*$ is Morita equivalent to
$k_\alpha[P\rtimes E]$ for a cocycle on $E$.
By part~(1) of the theorem, $B$ and $B^*$ have equal Cartan determinants.
The derived equivalence in part~(2)
therefore gives equal determinants for $k[P\rtimes E]$ and
$k_\alpha[P\rtimes E]$. By Lemma~\ref{ap:cartan:l:det} with $F=E$, every
class is regular for $\alpha$. Counting simple modules by these classes
gives $\ell(B)=\ell(B^*)$. On each abelian
subgroup the corresponding central extension is abelian and splits by divisibility
of $k^\times$. Hence the class belongs to the intersection of the
restriction kernels to abelian subgroups, the Bogomolov multiplier
with these coefficients. If $\alpha=\delta f$, multiplying the component
of degree $e$ by $f(e)$ gives the required isomorphism to $k[P\rtimes E]$,
and $f(1)=1$ by normalisation.
\end{proof}

\begin{Appcartancor}\label{ap:cartan:c:d8}
Assume $\mathcal{H}_{<n}$ and let two blocks have abelian defect groups
of order $n>1$. Suppose that their Cartan determinants are equal and their
inertial quotients act isomorphically on the defect groups. If the inertial
quotients are isomorphic to a subgroup of the dihedral group of order $8$,
then the Brauer correspondents are Morita equivalent.
\end{Appcartancor}
\begin{proof}
If $p=2$, the inertial quotients are trivial. Suppose that $p$ is odd.
For a cyclic group $U$ acting trivially on $k^\times$,
$\mathrm{H}^2(U,k^\times)=0$, since a lift of a generator can be rescaled
to have order $|U|$. For $C_2^2$ normalise the squares of two lifts to be $1$.
The commutator is a sign and determines the class. For the full
dihedral group normalise lifts of two generating reflections $x,y$
to be involutions. The scalar $(xy)^4$ equals its inverse by
conjugation by $x$. The sign determines multiplication in the
eight one-dimensional homogeneous components with basis $(xy)^i x^j$ for $0\le i<4$,
$0\le j<2$. A negative sign is detected by the commutator of $x$
with $(xy)^2$. Thus in each of the two noncyclic groups the nontrivial
class has smaller Cartan determinant than the trivial class by
Lemma~\ref{ap:cartan:l:det}. By Theorem~\ref{ap:cartan:t:main}(1) the
correspondents have equal Cartan determinants, so their classes agree.
\end{proof}

\subsection{Cyclic actions on the block algebra}
All modules here are right modules. Let $P$ be an abelian $p$-group and let a $p'$-group
$E$ act faithfully on $P$. The centre of $A=k[P\rtimes E]$ is local with
residue field $k$. Indeed a
central element has coefficients at all $e\ne1$ in $\rad kP$,
since each annihilates some nonzero $x-{}^e x$. The image modulo
$(\rad kP)A$ is therefore scalar.

\begin{Appcartanlemma}\label{ap:cartan:l:cross}
Let $L$ be a crossed product of a finite-dimensional $k$-algebra $B$
by a cyclic $p'$-group of order $m$. Suppose that a standard derived
equivalence from $B$ to $A$ takes the homogeneous $B$-bimodule of
a generator to $\,{}_A A_\sigma$ up to isomorphism of two-sided
complexes, where the right action is via $\sigma\in\Aut_k(A)$.
Then there exists $h\in A^\times$ with $\sigma^m=\operatorname{Ad}(h)$
and $\sigma(h)=h$. Moreover
$L$ is derived equivalent to the crossed product with one
generator $t$ implementing $\sigma$ and relation $t^m=h$, for
any $h\in A^\times$ satisfying $\sigma^m=\operatorname{Ad}(h)$
and $\sigma(h)=h$.
\end{Appcartanlemma}
\begin{proof}
Let $Y$ be the tilting complex corresponding to $A_A$. Each $Y\otimes_B L_i$
is isomorphic to $Y$ because the induced action preserves the
regular module. The induced complex $Y\otimes_B L$ is tilting
by adjunction, since its restriction is a sum of copies of $Y$,
and it generates since $B$ belongs to the thick subcategory
generated by $Y$ and $B\otimes_B L\simeq L$.
Its endomorphism algebra is a crossed product over $\End(Y)=A$.
Indeed the homogeneous components consist of morphisms $Y\to Y\otimes_B L_i$,
extended $L$-linearly. An isomorphism in such a component extends to
a unit, and the multiplication uses $L_i\otimes_B L_j\to L_{ij}$.
In the degree of the generator choose the isomorphism corresponding
to $A_A\to A_\sigma$, $a\mapsto\sigma(a)$, and let $t$ be the resulting
unit. Left multiplication by $x\in A$ on $A_A$ is thereby conjugated to
left multiplication by $\sigma(x)$ on $A_\sigma$. Equivalently,
$tx=\sigma(x)t$ in the endomorphism algebra. Thus $h_0=t^m$ lies
in $A^\times$, induces $\sigma^m$ by conjugation and is fixed by $\sigma$.

For any $h$ as in the lemma, $hh_0^{-1}$ is a $\sigma$-fixed central
unit. It has a $\sigma$-fixed $m$th root. Indeed $\Zent(A)$ is local
with residue field $k$. Choose a scalar $m$th root of the residue.
After division by its $m$th power, it remains to find the unique $m$th root in
$1+\rad \Zent(A)$. Existence and uniqueness follow by the radical
filtration, since multiplication by $m$ is invertible on each
successive quotient. This root is again fixed. Multiplying $t$
by a fixed root of $hh_0^{-1}$ gives the required relation.
The relation gives a spanning set over $A$ consisting of $1,t,\ldots,t^{m-1}$.
The endomorphism algebra has dimension $m\dim_k A$ by its homogeneous
decomposition, so there are no further relations. Now apply
Rickard~\cite[Theorem~6.4(e)]{Rick89}.
\end{proof}

\begin{Appcartantheorem}\label{ap:cartan:t:return}
Let $B$ be a block of $G$ with abelian defect group $P$ of order
$n>1$ and Brauer correspondent $b$ in $\Norm_G(P)$. Assume $\mathcal{H}_{<n}$.
Suppose that $G\triangleleft I$, that $I/G$ has order prime to $p$
and that $I$ stabilises $B$. Let $E$ be a $p'$-group acting faithfully
on $P$. Suppose that under given standard derived equivalences from $B$
and $b$ to $A=k[P\rtimes E]$ the following hold for each degree of $I/G$,
up to isomorphism of two-sided complexes.
\begin{itemize}
\item For $B$ the action is induced by an automorphism of $A$ which
sends $x\in P$ to $x^u$ for some $u\in(\mathbb{Z}/\exp(P))^\times$
and fixes every element of $E$.
\item For $b$ the action is induced by an automorphism of $A$ which
also sends $x\in P$ to $x^u$ and stabilises $kP e$ for each $e\in E$.
\end{itemize}
Then the two actions agree up to inner automorphisms in every degree.
Moreover, the block extensions of $B$ and $b$
to $I$ and $\Norm_I(P)$ admit an $I/G$-graded derived equivalence
compatible with the Brauer map.
\end{Appcartantheorem}
\begin{proof}
Fix an element of $I/G$ of order $m$ and restrict both extensions
to the subgroup it generates, using $I=G \Norm_I(P)$. Use the construction
of the two crossed products in the proof of
Proposition~\ref{prop:cartanpower}\textup{(ii)}, with $m$ in place
of $a$. Up to the construction of $F$ that proof uses only that
$P$ is abelian, $E$ acts faithfully, $|E|m$ is prime to $p$ and
the automorphisms have the indicated actions on $P$ and the
components $kP e$. In particular it applies also for $p=2$.
After an inner automorphism the second action takes $e$ to
$\chi(e)e$ for a linear character $\chi$ of $E$. This gives
$z\in \Zent(E)$ acting by $u^m$, with $\chi^m=1$ and $\chi(z)=1$.
By Lemma~\ref{ap:cartan:l:cross} the two extensions are derived
equivalent to $k[P\rtimes F]$ and $k_\gamma[P\rtimes F]$,
respectively, where
\[
 F=\langle E,t\mid [t,E]=1,\ t^m=z\rangle,\qquad
 \gamma(et^i,e't^j)=\chi(e')^i .
\]
Here $t$ acts by $u$, possibly of order different from $m$.
The conditions on $\chi$ ensure that the formula gives a cocycle
on $F$, with $te=\chi(e)et$ in the twisted algebra.

The two block extensions have the same Cartan determinant. To see this,
apply Theorem~\ref{ap:cartan:t:main}(1) to each covering block. Since
$\Br_P(B)=\Br_P(b)$, Brauer's first main theorem pairs the covering
blocks as in the proof of Lemma~\ref{lem:cyclicweights}. Since both indices
are prime to $p$, each covering block has defect group conjugate to $P$.
For these two assertions see Linckelmann~\cite[Theorems~6.7.1 and~6.8.9(i)]{Linck}.
Therefore Lemma~\ref{ap:cartan:l:det}
forces the lifts of $t$ and every $e$ to commute. This gives
$\chi=1$, as required.

The isomorphism class of the composite equivalence on the identity components is consequently invariant. The image of $I/G$ in the group of isomorphism classes of invertible bimodules
is contained in the image of $(\mathbb{Z}/\exp(P))^\times$
under the map sending $u$ to the bimodule for the automorphism
$x\mapsto x^u$ on $P$ fixing $E$ pointwise. For odd $p$
this group of units is cyclic. For $p=2$ it is a $2$-group,
so the image of $I/G$ is trivial since $|I/G|$ is odd.
By~\cite[Lemma~2.5(i)]{GradedReduction} the kernel of the action of $I/G$
is the support of the quotient of the centraliser of the identity
component by its graded Jacobson radical. Indeed, a bimodule
isomorphism from the identity component to a homogeneous component
sends the identity to a unit commuting with the identity
component and conversely. Thus Lemma~\ref{ta:inner}
gives the required graded derived equivalence compatible with the Brauer map.
\end{proof}

\subsection{Inertial quotients generated by reflections}
$\mathcal{H}_{<n}$ can be omitted for certain actions that occur in groups
of Lie type. Let $L=p^a>1$. An element acts as a \emph{reflection} on
$\Omega_1(P)$ if its fixed space has codimension $1$.

\begin{Appcartanprop}\label{ap:cartan:p:second}
Let $B$ be a block with defect group $P=(C_L)^r$, where $r\ge2$.
Then the elementary divisor $L^{r-1}$ has the same multiplicity in
the Cartan matrices of $B$ and $B^*$, independently of $\mathcal{H}_{<n}$.
\end{Appcartanprop}
\begin{proof}
Write $E=\Norm_G(P,b_P)/\Cent_G(P)$ as above. Take $Q<P$ of order at least $L^{r-1}$. Suppose first that
$\Cent_E(Q)$ contains $s\ne1$. By averaging over $\langle s\rangle$,
$\Cent_P(s)$ is a direct summand of $P$, proper by faithfulness.
It is free over $\mathbb{Z}/L$, so its order is at most $L^{r-1}$.
Since $Q\le \Cent_P(s)$, equality holds and $Q=\Cent_P(s)$.

If $\Cent_E(Q)=1$, the fusion of $b_Q$ on $P$ is trivial. Hence
$b_Q$ is nilpotent. By Puig~\cite[Theorem~1.6 and \S\S1.7--1.8]{hfPuig}
it is Morita equivalent to $kP$, so it has one simple module and
the sole Cartan elementary divisor $|P|$. In $H_Q$ the group $Q$ is central,
so by (1) the whole dimension of $W_Q$ contributes at $|Q|$.
Thus $W_Q=0$. The same holds in the normaliser.

Any summand of $P$ is a free $\mathbb{Z}/L$-module, since
the coefficient ring is local. For a summand $Q$ of order
$L^{r-1}$ the quotient is cyclic. Thus every covering block of a quotient
used at $Q$ in Lemma~\ref{ap:cartan:l:small} has cyclic defect, so
Proposition~\ref{prop:cyclicdef} gives the required equality of the
numbers of simple modules. In (2) the only strictly larger
subgroup that can contribute is $P$ itself, and
$W_P=W_P^*$ with its entire action since the maximal pair and
its normaliser are the same. This proves equality of invariant
dimensions at $Q$, and (1) proves the proposition.
\end{proof}

\begin{Appcartanlemma}\label{ap:cartan:l:reflect}
Let $E$ be a finite group acting faithfully on a complex vector
space $V$ and generated by reflections. Let
$\gamma\in \mathrm{H}^2(E,\mathbb{C}^\times)$ for the trivial action on
the coefficients. If every reflection is regular for $\gamma$, then
$\gamma=0$.
\end{Appcartanlemma}
\begin{proof}
It suffices to take $V$ finite dimensional. Indeed the common fixed space
of the generating reflections has finite codimension, and an
$E$-invariant complement is faithful with the same reflections.
For a $p'$-group, $k^\times$ may also serve as the coefficient
group by fixing an isomorphism between the groups of roots of unity
of order prime to $p$ in $\mathbb{C}$ and $k$. Indeed in either
field the quotient of the multiplicative group by these roots
is uniquely $|E|$-divisible, so has zero cohomology in positive
degrees.

The crossed product gives an injection
$\mathrm{H}^2(E,\mathbb{C}^\times)\to\operatorname{Br}(K)$ for
$K=\mathbb{C}(V)^E$. Indeed
by unique factorisation $\mathbb{C}(V)^\times/\mathbb{C}^\times$ is the free
abelian group on the prime divisors of affine $V$. The group $E$ permutes this basis,
so $\mathrm{H}^1(E,\mathbb{C}(V)^\times/\mathbb{C}^\times)=0$ by Shapiro's lemma, since
$\operatorname{Hom}(D,\mathbb{Z})=0$ for every subgroup $D$ of $E$. Here each cocycle has support in a finite union of orbits since $E$ is finite.
Thus the map to $\mathrm{H}^2(E,\mathbb{C}(V)^\times)$ is injective.
The latter group is the relative Brauer group for $\mathbb{C}(V)/K$.

By the Chevalley--Shephard--Todd theorem~\cite[Theorem~4.1(1)]{BrRef10}, $X=V/E$ is affine space. At any
prime divisor of $X$ take a prime above it on $V$ with
decomposition group $D$ and inertia group $I$. An element of $I$
fixes that divisor pointwise. If $I\ne1$ the divisor is a
linear hyperplane and $I$ is cyclic, acting faithfully on the
normal line. Since $D$ preserves the hyperplane, its conjugation
on $I$ is trivial. By regularity a lift of a generator of $I$
commutes with all lifts of $D$. Rescale that lift to have its
order $|I|$. Dividing the central extension of $D$ by the resulting
central copy of $I$ gives an extension of $D/I$ whose pullback is equivalent to the original extension of $D$. This holds also for $I=1$.

Consequently the Brauer class has zero residue at that divisor.
Explicitly, over the fraction field of the henselisation at the divisor,
the crossed product
is represented by a cocycle with values in the units of the
valuation ring of the unramified
extension with group $D/I$. The same crossed product over the
valuation rings is Azumaya by finite \'etale descent. Passing
to the henselisation does not change the residue.
By Colliot-Th\'el\`ene and Skorobogatov~\cite[Corollary~3.7.3]{CTS21},
applied to each prime dividing the order of the class, the class belongs
to $\operatorname{Br}(X)$. Since $X$ is affine space over $\mathbb{C}$,
this group is zero by~\cite[Theorem~5.1.1]{CTS21} applied to
$\operatorname{Spec}\mathbb{C}$. Injectivity proves the lemma.
\end{proof}

\begin{Appcartantheorem}\label{ap:cartan:t:free}
Let $P=(C_L)^r$ with $r\ge2$. In Theorem~\ref{ap:cartan:t:main}(2)
and Theorem~\ref{ap:cartan:t:return} suppose $E$ is generated by reflections
on $\Omega_1(P)$. Then both conclusions hold without
$\mathcal{H}_{<n}$, and $[\alpha]$ in Theorem~\ref{ap:cartan:t:main}(2)
is zero without assuming that the Bogomolov multiplier vanishes.
\end{Appcartantheorem}
\begin{proof}
For any $p'$-group $F$ acting on $P$, the multiplicity of
$L^{r-1}$ for $A_\gamma$ is the number of classes of reflections
regular for $\gamma$, by~\eqref{eq:classdiv} and the observation
following it. This holds also for an action with nontrivial kernel.

For Theorem~\ref{ap:cartan:t:main}(2), the description of $B^*$
by K\"ulshammer's theorem in its proof is independent of
$\mathcal{H}_{<n}$. For odd $p$, Proposition~\ref{prop:cartanpower}\textup{(i)}
therefore gives $[\alpha]=0$, since $E$ is generated by reflections.
For $p=2$ there are no reflections of odd order on $\Omega_1(P)$.
Indeed, the action on the one-dimensional quotient by the fixed
hyperplane would be trivial, and averaging gives an invariant
complement. Thus in this case $E=1$.

For each cyclic subgroup of $I/G$ take the group $F$ and the
block extensions in the proof of Theorem~\ref{ap:cartan:t:return}. Apply
Proposition~\ref{ap:cartan:p:second} block by block and add. Every
reflection in $E$ belongs to a class of $F$ with fixed subgroup
of order $L^{r-1}$, so is again regular. As $t$ commutes with
$E$ in $F$, this forces $\chi$ to be $1$ on the generating
reflections and hence on $E$. The rest of that proof is unchanged.
\end{proof}

\paragraph{Applications to groups of Lie type.}
Let $a\mid d\mid p-1$, and take a unit $\zeta$ of order $d$ in
$\mathbb{Z}/L$. Consider the monomial group $G(d,a,w)$ on $(C_L)^w$
in which the nonzero entries are powers of $\zeta$ and their product
belongs to $\langle\zeta^a\rangle$. Assume its order is prime to $p$.
Transposition matrices and the matrices obtained by replacing their
two off-diagonal ones by reciprocal powers of $\zeta$ are reflections.
They generate the subgroup with total
exponent $0$ modulo $d$, since their products give all diagonal matrices with product of entries $1$. For $a<d$ adjoin the reflection with entry
$\zeta^a$ on the first coordinate and ones elsewhere. This gives all exponent sums divisible by $a$.
The order of $\zeta$ is unchanged modulo $p$. Thus
Theorem~\ref{ap:cartan:t:free} applies for $w\ge2$, and likewise for
direct products on disjoint sets of coordinates with the same $L$
and total rank at least $2$. At rank $1$ the group is cyclic.

Distinct cohomology classes can give the same number of
conjugacy classes of reflections regular for the cocycle.
For example let $C_3^2$ act on $C_7^2$ by independent
multiplications by cube roots of unity on the two coordinates.
Choose a primitive cube root $\xi\in k^\times$ in characteristic $7$.
The cocycles
$((i,j),(i',j'))\mapsto\xi^{ij'}$ and
$((i,j),(i',j'))\mapsto\xi^{-ij'}$ on $C_3^2$ have distinct
nondegenerate alternating pairings given by commutators of lifts.
Only the identity is regular in either case. If an action on $P$
has no reflections, $L^{r-1}$ does not occur as an elementary
divisor of $A_\gamma$ for any $\gamma$.

\enlargethispage{2\baselineskip}
The proof of Theorem~\ref{ap:cartan:t:return} compares the actions on each
cyclic subgroup separately. In a more general action with noncyclic
image in the group of isomorphism classes of two-sided tilting complexes, one must
still consider the obstruction for the whole group. In particular the
cyclic subgroups alone do not determine the commutator of lifts of
a diagonal automorphism and a field automorphism.
\par\endgroup

\clearpage\section{\texorpdfstring{Successive restrictions for block $78$}{Successive restrictions for block 78}}\label{app:covera}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}

Let $k=\overline{\mathbb{F}}_5$ and
$\mathcal{O}=W(k)$ its ring of Witt vectors. Let $B$ be a basic algebra
of block $78$ of $G=2.{}^2E_6(2)$ over $k$.
This appendix determines the decomposition matrix of this block and proves
that the stable equivalence $H$ of Appendix~\ref{app:coverb} lifts to
a standard derived equivalence. Use the same notation for modules
of the block and the corresponding $B$-modules under Morita
equivalence. At each step find corresponding
simple modules and restrict to the complementary idempotents.
Ten such pairs give a Morita equivalence between
algebras with four simple modules. Appendix~\ref{app:coverc}
treats the action of the outer involution on the lift.

\paragraph{The algebras and their simple modules.}
Number the ordinary characters as in the GAP Character Table
Library~\cite{CTblLib}, table \texttt{2.2E6(2)}. The calculation below shows that
the $i$th projective indecomposable character is the sum of the
distinct ordinary characters with indices in $I_i$, up to interchanging
the characters within the pairs $(140,141)$, $(177,178)$ and
$(186,187)$ and renumbering the corresponding projectives.
\[
\begin{array}{c|l@{\qquad}c|l}
 i&I_i&i&I_i\\ \hline
 1&127,135,152,177,178,197&2&128,142,165,177,178,197\\
 3&140,152,197&4&141,152,197\\
 5&135,140,141,152&6&142,165,166\\
 7&165,166,186,187,197&8&152,165,197\\
 9&177,186,197&10&178,187,197\\
 11&154,177,186&12&155,178,187\\
 13&154,166,186&14&155,166,187
\end{array}
\]
Write $S_i$ for the simple head of the $i$th projective $P_i$
and $W=S_1$, $V=S_2$, $A=S_3$, $A'=S_4$, $T=S_5$, $D=S_6$.
First bound the projective characters by induction and tensor products.
For an ordinary character sum write its indices in brackets, with
repetitions. Write $R_i$ for the sum in the table in position $i$ and write
\[
 K=R_7,\quad L=R_8,\quad J_0=R_9+R_{10},\quad
 Y=R_{11}+R_{12},\quad Z=R_{13}+R_{14}.
\]
By Appendix~\ref{app:coverb}, $W=\chi_{127}^\circ$ and
$V=\chi_{128}^\circ$ are simple. The projective covers of
$A,A',T,D$ have characters $R_3,R_4,R_5,R_6$, respectively, and
\[
 T=\chi_{135}^\circ-W,\quad A=\chi_{140}^\circ-T,\quad
 A'=\chi_{141}^\circ-T,\quad D=\chi_{142}^\circ-V .
\]
Given a projective character $q$ in this block, remove these four
covers with the multiplicities given by pairing $q$ with their heads.
For example the multiplicity of $R_3$ is
$q_{140}-q_{135}+q_{127}$ in the notation of Appendix~\ref{app:coverb}.

The following are the remaining projective characters. For a product
take its component in the block. In each product the second factor
has defect $0$. For a subgroup induce the projective character
given by the indicated column of its decomposition matrix, and take
the block component. Thus all entries follow by ordinary scalar
products and the induction formula of Appendix~\ref{app:coverb}.
\[
\begin{array}{c|c}
\text{product or subgroup and column}&\text{remainder}\\ \hline
\chi_{127}\chi_{47}&K\\
\chi_{127}\chi_{35}&L\\
\chi_{127}\chi_{41}&J_0\\
\chi_{127}\chi_{34}&Y\\
2\times F_4(2),\ 100&Z\\
2\times F_4(2),\ 88&R_1+L+2J_0\\
2\times F_4(2),\ 86&R_1+K+3J_0+Y\\
2\times\mathrm{Fi}_{22},\ 67&R_2+3K+L+2J_0\\
2.F_4(2),\ 88&R_2+7K+12J_0+4Y+2Z
\end{array}
\]

For a projective character $q$ involving only the last ten ordinary
characters of the block, vanishing on the $5$-singular classes gives
\[
 q_{166}+q_{165}=q_{152}+q_{186}+q_{187}-q_{177}-q_{178},
 \qquad
 q_{197}=q_{152}+q_{166}+q_{177}+q_{178}-q_{154}-q_{155}.
\]
These equations follow by row reduction of the character values.
The sum $L$ has no proper nonempty subsum satisfying them. In $K$
the indecomposable projective containing the unique occurrence
of $\chi_{165}$ is self-dual. The only self-dual subsum containing
this character and satisfying both equations is $K$. Thus $K,L$
are indecomposable projective characters.

The duality on the ordinary characters exchanges three pairs,
and their three differences remain independent on the $5$-regular
classes by the character table. Thus duality exchanges three pairs
of simple modules. The other eight simples are already accounted for,
since the rank on the $5$-regular classes is $14$. None of the eight
is a head of a summand in $J_0,Y,Z$. Indeed the four
specified covers have been removed, and the coefficients at $127,128,165,152$ are zero.
In each of the three sums $R=J_0,Y,Z$ take a projective summand with
indecomposable character $q$. Then $q+\bar q\le R$ coefficientwise.
In the two equations above and this inequality, taking
$0\le q_h\le R_h$ and $q\ne0$ gives $q+\bar q=R$ in every case.
Up to conjugacy the respective possibilities for $q$ are
\[
 [177,x,197],\qquad[154,y,z],\qquad[154,166,w],
 \quad x,z,w\in\{186,187\},\quad y\in\{177,178\}.
\]
Hence these three sums account for all six remaining projectives.

Let $\Phi_W,\Phi_V$ denote the characters of the covers of $W,V$.
The remainder for column $88$ of $2\times F_4(2)$ contains
$\Phi_W$ once and $\Phi_V$ with multiplicity $0$. It is self-dual,
and the zero coefficients at $154,166$ leave only $L,J_0$ to subtract
to obtain $\Phi_W$. Column $86$ bounds its coefficient at $152$
by $1$. Comparing also the coefficients at $165,186$ gives
$\Phi_W=R_1+dJ_0$ with $0\le d\le2$.
For column $67$ of $2\times\mathrm{Fi}_{22}$ the remainder contains
$\Phi_V$ once and $\Phi_W$ with multiplicity $0$. It has coefficient
$0$ at $154$, so subtract only $K,L,J_0$.
Column $88$ of $2.F_4(2)$ forces the coefficient at $152$ in
$\Phi_V$ to vanish. Comparing $166,177,186$ gives
\[
 \Phi_V=R_2+nK+jJ_0,\qquad
 0\le n\le3,\quad -1\le j\le2,\quad n+j\ge0 .
\]

\paragraph{The projective cover of $W$.}
To prove $d=0$, use only ordinary characters and the cyclic
blocks of the centralisers for the comparison with the Baby Monster.
Let $J=G.2=\Cent_{\mathbb{B}}(t)$ as in Appendix~\ref{app:coverb}.
Write $\theta_i,\beta_i$ for the ordinary characters of $J,\mathbb{B}$,
respectively. The indecomposable bimodule summand of vertex
$\Delta P$ in $k\mathbb{B}$ between blocks $105$ and $8$ gives
a stable equivalence of Morita type. Here $P$ is a Sylow
$5$-subgroup of $J$.

Indeed, apply the local argument for block $107$ in
Appendix~\ref{app:coverd} with the following changes. At $P$ the
root of $105$ is $\operatorname{sgn}_2\boxtimes\mathrm{std}_3$
on $\mathfrak{S}_2\times \mathfrak{S}_3$, by Appendix~\ref{app:coverb}. It occurs once
in the restriction of either character of defect $0$ of $\mathfrak{S}_5$,
as follows from the character tables. At a line $Q$ the cyclic
blocks of $\mathfrak{S}_8\times C_2$ and $\mathrm{HS}.2$ are $6$ and $3$.
Indeed, at a generator $x$ of $Q$, writing the functions
$y\mapsto\chi(xy)$ on $5$-regular elements of the respective
factors in the bases of irreducible Brauer characters in table order gives
\[
 \theta_{191}\colon(0,1,0,0),\qquad
 \beta_{34}\colon(-1,0,1,1),\qquad
 \beta_{55}\colon(1,0,-1,0).
\]
These follow by the class fusions and power maps used for
$107$ in Appendix~\ref{app:coverd}. The two Cartan matrices
have diagonal entries $2$, with off-diagonal entries $1$ along
the paths $1,3,4,2$ and $1,2,3,4$, respectively, and zero elsewhere.
All the simple modules are self-dual. Thus the same argument at
$\Delta Q$ gives a Morita equivalence and the two integral tensor
identities hold as for $107$. This uses neither
the projective characters nor the $5$-permutation modules of block $8$.

Let $M$ denote the resulting functor from $105$ to $8$ over
$\mathcal{O}$, and $M^*$ its adjoint. By
Appendix~\ref{app:coverb} the simple extension $W_-$ of $W$
with character $\theta_{191}^\circ$ is a $5$-permutation module.
Its lift to a $5$-permutation lattice has character $\theta_{191}$.
Induction followed by projection onto block $8$ gives
$\beta_{34}+\beta_{55}$ by ordinary scalar products.
Neither constituent alone can be the character of a $5$-permutation
lattice, since its section would be the Brauer character of
the Brauer quotient at $Q$. Thus the component in block $8$ is
indecomposable and its nonzero summand $M(\theta_{191})$ has this
whole character. Nonvanishing follows from the stable equivalence
since $W_-$ is nonprojective.

The projective character $M^*M(\theta_{191})-\theta_{191}$
has coefficient $2-1=1$ at $\theta_{191}$ by adjunction.
Hence it contains the projective cover of $W_-$ once.
The multiplicities of $\theta_{278}$ in the restrictions of
$\beta_{34},\beta_{55}$ are $0,1$, respectively. Since $M^*$ is
a summand of restriction, the coefficient of $\theta_{278}$
in this cover is at most $1$. On restriction to $G$ the cover
is the projective cover of $W$, by Clifford theory and adjunction
with the simple modules. Only $\theta_{278}$ lies over $\chi_{177}$,
with multiplicity $1$. Hence $1+d\le1$ as required.

\paragraph{The extensions of $V$.}
Let $V_+,V_-$ be the simple modules of $J$ with characters
$\theta_{192}^\circ,\theta_{193}^\circ$ in Appendix~\ref{app:coverb}.
The calculation uses
\[
 \operatorname{Ext}^1_G(V,V)=0,\qquad
 \operatorname{Ext}^2_J(V_+,V_+)=\operatorname{Ext}^2_J(V_-,V_-)=0.
\]
In particular the first extension groups in $J$ between any two
of $V_+,V_-$ vanish, by restriction to the subgroup of index $2$.

For the first assertion restrict to $H=2\times F_4(2)$, of index
prime to $5$. The character $\chi_{128}^\circ$ restricts to the
sum of the three Brauer characters numbered $87,93,95$, by the
class fusion and the decomposition matrix for \texttt{2xF4(2)}.
The ordinary constituents of their projective covers have the following indices
\[
\begin{array}{c|l}
 87&97,120,172,185\\
 93&102,138,153\\
 95&105,146
\end{array}
\]
with all multiplicities $1$. Thus between distinct simples in this list the
first extension groups vanish, since even the corresponding
Cartan entries vanish. In particular the restriction is semisimple.

None of the three simples has a self-extension.
For each simple use its block over $\mathcal{O}$, with basic order $\Lambda$
and reduction $A$. The ordinary components concerned split over
the fraction field. Indeed in each of the three columns the
ordinary characters are rational, by the
table, and multiplicity $1$ gives Schur index $1$. Let $e_i$ be
the primitive idempotent for one of the three columns.
Then $e_i\Lambda e_i$ is commutative, with integral coordinates
on these rows, congruent modulo $5$ by locality.

Let $R=\operatorname{rad} A$. If $e_i(R/R^2)e_i\ne0$, choose
$x\in e_i A e_i$ orthogonal to $e_i R^2 e_i$ but not to
$e_i R e_i$ for the symmetrising form. This is possible by
nondegeneracy on the corner. For $j\ne i$ the element $x$
annihilates $e_i A e_j$ on the left and $e_j A e_i$ on the right,
by pairing with the opposite corner. Indeed products of the two
corners belong to $R^2$. By commutativity on the diagonal, $x$
is central. Lift it to a central element of $\Lambda$, using class
sums in the group algebra, block projection and the isomorphism
of centres for a full idempotent. Write $z_h$ for the scalar of
this lift at row $h$ in the column $i$.

At each $j\ne i$ the lift belongs on the diagonal to
$5e_j\Lambda e_j$. Thus on rows shared with $j$ the scalars $z_h$
are divisible by $5$, with all $z_h/5$ congruent modulo $5$
for this $j$, by locality. For $87$ use column $110$ at $120,172$
and column $149$ at $172,185$. For $93$ use column $110$ at
$138,153$, and for $95$ use column $135$ at $146$.
Subtracting a scalar multiple of $5$ therefore gives
$z_h\in25\mathcal{O}$ on all but the first row of each respective
list. Pairing the lift with $e_i$ gives
\[
          \sum_{h\text{ in column }i}
             \frac{\chi_h^H(1)}{|H|} z_h\in\mathcal{O} ,
\]
where $\chi_h^H$ denotes the ordinary character of $H$ in row $h$.
All degrees in the first two lists are prime to $5$.
In the last list both degrees have $5$-part $5$.
Since $|H|_5=25$, the summand for the first row is integral too.
Every radical element of the diagonal has coordinates divisible
by $5$, so $x$ is orthogonal to $e_i R e_i$, a contradiction.
This proves the first assertion by injectivity of restriction
on cohomology with coefficients in $\operatorname{End}_k(V)$.

For the second assertion the principal block part of either
$\theta_{192}^2$ or $\theta_{193}^2$ is $\theta_1+\theta_7$,
as in Appendix~\ref{app:coverb}. Since the modules are self-dual
this gives the Brauer character of the principal block part
of their endomorphism modules on restriction to $5$-regular elements.
The trace splits off the trivial module since the dimension is
prime to $5$. Also $\mathrm{H}^2(J,k)=0$. Indeed restriction to $P$ is
injective with image invariant under its normaliser, and the
scalar $2$ acts without fixed points on the sum of the Bockstein
of $\mathrm{H}^1(P,k)$ and its exterior square.
The remaining summand has character $\chi_4^\circ$ on $G$.
On $2.F_4(2)$ the indices of its constituents, with multiplicity,
are $2,2,8,15,19,25$ as in Appendix~\ref{app:coverb}. The distinct
simple constituents of the
projective cover of the trivial module have indices $1,6,7,32$.
The union of the supports of their projective covers on the
simple modules is
\[
             \{1,6,7,16,17,27,32,37,57,64,75\},
\]
by multiplication of the transposed decomposition matrix by the
decomposition matrix. Thus the second syzygy of the trivial module
has none of the five indicated constituents, since it embeds in
a sum of these projective covers. This gives vanishing in degree
$2$ on the subgroup. Its index is prime to $5$, so restriction
proves the required vanishing for $J$.

Let $X_+$ be the $5$-permutation module with lift of character
$\theta_{192}+\theta_{217}$, and $D_+$ its simple middle
factor as in Appendix~\ref{app:coverb}. Also,
\[
 \operatorname{Ext}^1_G(V,W)=0,\qquad
 \dim\operatorname{Ext}^1_J(V_+,D_+)=1.
\]
Take $H_0=C_2\times\mathrm{Fi}_{22}$ and $\epsilon$ as
in that appendix. Number the simples of $H_0$ in the
Brauer table of \texttt{2xFi22}, with $\epsilon$ at $60$.
The component $U$ of $V|_{H_0}$ in the block of $\epsilon$
has factors $60,60,61,62,65$, all self-dual, by
the class fusion and the decomposition matrix.
Its head contains $60$ once, since the component of the
induced module in the block of $V$ is $W\oplus X$,
with $X$ of radical layers $V/D/V$.
The ordinary constituents of the covers of $60,62$ have indices
\[
           66,68,121,122 \qquad\text{and}\qquad 68,79,85,121
\]
with multiplicity $1$. The first cover has no constituent $61$
or $65$. Split off every head constituent occurring just once
in $U$, using self-duality. The remainder has head
and socle $60$ and cannot have length $2$ by perfectness of
$\mathrm{Fi}_{22}$. It is a quotient of the first cover, so has
layers $60/62/60$.

The first extension group from $60$ to $62$ has dimension $1$.
The ordinary characters in the two columns are rational and have
degrees prime to $5$, by the table. Thus the
duality of the spaces of maps under the symmetrising form
applies as for block $78$ below.
If the two opposite lattices between these projectives split as
sums of their projections at $68,121$, all products through $62$
on the diagonal at $60$ have both coordinates divisible by $25$.
Modulo $5$ they belong to the socle of the projective cover,
by pairing with the radical. They must act as zero on
the proper quotient with layers $60/62/60$, contradicting the
nonzero product through $62$ in this quotient. After rescaling
the projections to $\mathcal{O}$, either lattice is therefore
given by a congruence between the two coordinates modulo a
positive power of $5$, up to a unit. The radical of the
endomorphism ring at $60$ contains an element with coordinates
$5,0$ at $68,121$, adjusting at $66$ for the condition on the
trace as in the formula below. Multiplication by this element
gives $(5,0)$ from a vector with first coordinate $1$.
Thus the modulus is $5$ and $(5,0)$ survives in the reduction
of the lattice. Hence the space of dimension $2$ between
these vertices intersects the square of the radical nontrivially. The claim follows
since these layers give a nonsplit extension.

Apply $\operatorname{Hom}_{H_0}(\epsilon,-)$ first to the exact sequence
$0\to62\to60/62\to60\to0$. The connecting map from the endomorphisms
of $60$ to the first extension group from $60$ to $62$ is
surjective, and the first self-extension group of $60$ vanishes.
Thus the first extension group with $60/62$ as target vanishes.
Reinstating the socle preserves vanishing. It follows that
$\operatorname{Ext}^1_{H_0}(\epsilon,U)=0$.
Shapiro's lemma and duality give
$\operatorname{Ext}^1_G(V,W\oplus X)=0$.
Since $X_+$ restricts to $X$, restriction of extensions gives
$\operatorname{Ext}^1_J(V_+,X_+)=0$.
Apply $\operatorname{Hom}_J(V_+,-)$ to the exact sequences
\[
 0\to\operatorname{rad}X_+\to X_+\to V_+\to0,\qquad
 0\to V_+\to\operatorname{rad}X_+\to D_+\to0 .
\]
Every map from $V_+$ to $X_+$ has image in the socle.
The first sequence therefore gives
$\dim\operatorname{Ext}^1_J(V_+,\operatorname{rad}X_+)=1$,
and the second gives the assertion by the vanishing in degrees
$1,2$ for $V_+$ with itself.

\paragraph{The projectives of block $105$.}
Here number the covers from $0$ to $15$, with $V_+,V_-$ at
$2,3$. Write $B_i$ for the ordinary character of cover $i$.
For $0,2,4,6,8,10$ the next character is its twist by
the sign of $J/G$. The following table uses the ordinary characters
$\theta_h$. In positions $2,3$ it gives the terms independent of
$n,j$. Write $B_2^0,B_3^0$ for these two sums.
\[
\begin{array}{r|l@{\qquad}r|l}
0&190,206,237,278,309&1&191,207,238,278,310\\
2&192,217,257,278,309&3&193,218,258,278,310\\
4&206,216,237&5&207,216,238\\
6&217,257,259&7&218,258,260\\
8&257,259,293,309&9&258,260,293,310\\
10&237,257,309&11&238,258,310\\
12&216,237,238,309,310&13&278,293,309,310\\
14&241,278,293&15&241,259,260,293
\end{array}
\]
In particular,
\[
      B_2=B_2^0+n B_8+jB_{13},\qquad
      B_3=B_3^0+n B_9+jB_{13},\qquad j\ge0 .
\]

Indeed the outer automorphism acts on the projectives of block $78$
as in Appendix~\ref{app:coverb}. The last four projective characters are the
inductions from positions $3,9,11,13$ of the lower list, by
adjunction and Clifford theory. They are independent of the
choices within conjugate pairs. Each of the other covers restricts
to a single cover of block $78$. For each lower character distribute its
multiplicities among the rows above it. On an orbit of size $2$
take the common multiplicity for the unique row above the orbit.
Require the sum to vanish on the $5$-singular classes. For
positions $4,6,8,10$ this gives just the indicated pairs.
For $0$ require the coefficients at $190,206$ both to be $1$.
Indeed the $5$-permutation module with lift of character $[190,206]$ in
Appendix~\ref{app:coverb} restricts to $W/T/W$. Its head and
socle coincide by duality and one occurrence of the extension
above $W$ is already given by row $190$. This fixes $0$ uniquely.
Similarly the summand with character $[192,217]$ gives coefficients
$1,1$ at these rows in $B_2$.

For clarity, requiring restriction to $\Phi_V$ and these two
coefficients gives the following possibilities after vanishing
on singular classes. Denote the coefficient at $258$ by $r$.
At $257,259,260,278,293,309,310$, respectively, the coefficients are
\[
          1+n-r,\quad n-r,\quad r,\quad 1+j,\quad
          n+j,\quad 1+n+j-r,\quad j+r .
\]
All other coefficients vanish apart from those specified.
These equations can also be checked by multiplying the row with these coefficients
by the matrix of sections on $\mathfrak{S}_8\times C_2$ in block $6$.
For the remaining choice, the projective character
$\theta_{57}\theta_{192}$ has coefficients $1,0$ at $192,258$,
by ordinary scalar products. Hence $r=0$, giving the assertion.

\paragraph{An equality for the multiplicities in $B_2$.}
Work for now with the basic order $\Lambda$ of block $105$
over $\mathcal{O}=W(k)$, and set $A=\Lambda/5\Lambda$.
Use the primitive idempotents $e_i$ of the upper list.
Write $f=e_2$, $\mathcal{I}=\{0,\ldots,15\}\setminus\{2,3\}$,
$e=\sum_{t\in\mathcal{I}}e_t$, and $\Gamma=eAe$.
Let $m_h$ denote the coefficient at $h$ in $B_2$ for $h\ne192$,
and set $b=\sum_{h\ne192}m_h^2$.
First,
\begin{equation}\label{e65:cornerdimension}
               \dim_k\End_\Gamma(eAf)=b .
\end{equation}
In fact $A/AeA\simeq k\times k$ by the vanishing of the four
first extension groups. For the simple $S$ at $f$ take a
projective cover $P'\to\operatorname{rad}(Af)$, with kernel
$\Omega^2 S$. The summands of $P'$ are all indexed by $\mathcal{I}$.
Apply $e$ and then $Ae\otimes_\Gamma -$ to this presentation.
Since $Ae\otimes_\Gamma eP'\simeq P'$ by multiplication, this gives
\[
        Ae\otimes_\Gamma eAf\simeq P'/Ae\Omega^2 S .
\]
The kernel of the resulting map to $\operatorname{rad}(Af)$
is $\Omega^2 S/Ae\Omega^2 S$. Its multiplicity at $f$ is
$\dim_k\operatorname{Ext}^2_A(S,S)=0$, by minimality and the
preceding calculation. Thus $fAe\otimes_\Gamma eAf$ has dimension
$\dim_k fAf-1=b$. Its dual is the endomorphism space in
\eqref{e65:cornerdimension}, by symmetry of $A$.

Now consider the lattice $T=e\Lambda f$.
All ordinary irreducible characters in the block are rational
with Frobenius--Schur indicator $+1$ by the table, and each occurs with multiplicity
$1$ in some cover, so the ordinary components split over the
fraction field. The simple modules are self-dual since the
ordinary restrictions to regular classes span the space of
Brauer characters. Perfect invariant symmetric forms exist
on each projective lattice. Indeed a perfect invariant pairing
exists by self-duality. Its symmetric or alternating part is
invertible by locality, and the alternating case is impossible
on an ordinary constituent of multiplicity $1$. Thus taking adjoints
gives an involution fixing the idempotents in the basic order.

Write $H_{st}=e_s\Lambda e_t$. For $t\in\mathcal{I}$ the ordinary
constituents of projective $t$ have multiplicity $1$.
On a row $h$ of this projective choose a basis of the multiplicity space
such that the coefficient of the form has valuation
$c_t^h\in\{0,1\}$. The values $0,1$ may be interchanged throughout a row by
scaling the ordinary form and changing bases. In the symmetrising form
the coefficients of the matrix traces are $u_h/25$ with
$u_h=25\theta_h(1)/|J|$ a unit. For $s,t\in\mathcal{I}$, $s\ne t$,
write $5^{a_{st}^h}\mathcal{O}$ for the projection of $H_{st}$
at a common row $h$. Trace duality and the radical of the
diagonal give
\[
  1\le a_{st}^h+a_{ts}^h\le 2,\qquad
  a_{ts}^h-a_{st}^h=c_s^h-c_t^h .
\]
Indeed the product lies in the radical, and by duality the intersection of
$H_{st}$ with the $h$th component has exponent $2-a_{ts}^h$. The second equality
is adjunction. Consequently $a_{st}^h=1$ for equal parities,
and for distinct parities $a_{st}^h=c_t^h$.
On a singleton intersection the parities are equal. On a double
intersection the parities differ at both rows or at neither, since
splitting off one coordinate splits off the other.

The parities for the upper list can be chosen constant at each
vertex on the rows
\[
                  217,257,259,278,293,309,310 .
\]
Indeed on $\mathcal{I}$ there are only singleton and double intersections
between distinct supports. Introduce one binary unknown for
each double intersection, giving the difference of parities.
For each triple at a common row set the sum of its three
differences equal to zero, using zero on singleton intersections.
The $23$ unknowns give rank $22$ over $\mathbb{F}_2$. Thus the
differences are either all zero, or given on these seven rows
by the partition
\[
\begin{array}{c|c}
 h & \text{two sets of incident vertices}\\ \hline
 217&\varnothing\ \mid\ 6\\
 257&8\ \mid\ 6,10\\
 259&8\ \mid\ 6,15\\
 278&0,1,14\ \mid\ 13\\
 293&8,9,14\ \mid\ 13,15\\
 309&0,8,12\ \mid\ 10,13\\
 310&1,9,12\ \mid\ 11,13
\end{array}
\]
In the latter case use parities $0,1$ on the two respective
sides, and in the former use $1$ throughout.

For $h\ne192$ with $m_h>0$, denote by $L_{th}$ the projection of
$T_t=e_t\Lambda f$ at $h$, whenever $t$ occurs there. These are
lattices in a common dual space of dimension $m_h$. Write
these covectors as columns.
Use the symmetric form on this space inverse to the form on
the $f$-space and write $\#$ for its lattice dual. Thus the
trace pairing on $T_t$ with its adjoint has, at $h$, this form
times a unit times $5^{c_t^h-2}$. By perfect duality the
intersection of $T_t$ with this component is $5^{2-c_t^h}L_{th}^{\#}$.

For each such $h$ some $t$ has
$c_t^h=1$. Set $U_h=\sum_{c_t^h=1}L_{th}$. For fixed $h$ suppress
its superscript and subscript. Then
\[
  5U^\#\subseteq U\subseteq U^\# .
\]
Indeed each $L_t$ of parity $1$ contains $5L_t^\#$, so
contains $5U^\#$. Pairings between $L_s,L_t$ of parity $1$ are
integral, since products of maps through $f$ have valuation
at least $1$ at $h$, and adjunction contributes a factor $5$.
Here and below for $s=t$ the valuation bound follows from the
inclusion of these products in the radical of $e_t\Lambda e_t$.

At the other parity take
\[
 M^{(1)}=U,\quad N^{(1)}=5U^\#,\qquad
 M^{(0)}=N^{(1)}+\sum_{c_s=0}L_s,\quad N^{(0)}=25(M^{(0)})^\# .
\]
The inclusion $L_s\subseteq L_t$ for $c_s=0,c_t=1$ follows by
multiplying by $H_{ts}$, whose projection is $\mathcal{O}$.
Moreover the pairings between two $L_s$ of parity $0$ lie in
$5\mathcal{O}$ by the same radical argument. Thus $M^{(0)}/N^{(1)}$
is a totally isotropic space of dimension $d_h$, say, in
$U/5U^\#$. Split the unimodular part of $U$ into hyperbolic
pairs over this subspace and its orthogonal complement. This is
possible by diagonalisation and lifting a hyperbolic basis over
the complete valuation ring, since $2$ is invertible.
In order, take the isotropic summand, the remaining unimodular
summand, the paired isotropic summand and the summand with form
$5$ times a unimodular form. Their ranks are $d,x,d,y$, where
$d=d_h$ and $m_h=2d+x+y$. In these coordinates the exponents
of the four lattices are
\[
\begin{array}{c|rrrr}
 M^{(1)}&0&0&0&0\\
 N^{(1)}&1&1&1&0\\
 M^{(0)}&0&1&1&0\\
 N^{(0)}&1&1&2&1
\end{array}
\]
An exponent $r$ means multiplication by $5^r$ on that summand.

For each $t\in\mathcal{I}$ use $M_t,N_t$ for the direct sums over its
rows of these lattices with superscript $c_t^h$. Thus
$N_t\subseteq T_t\subseteq M_t$, by the formula for the intersection with each component.
Write
\[
          C_t=T_t/N_t\ \subseteq\ F_t=M_t/N_t .
\]
Here $C_t=C_t^\perp$ for the nonsingular symmetric form on $F_t$
obtained by multiplying the trace pairing on $T_t$ extended to
$M_t$ by $5$ and reducing modulo $5$. This follows from
self-duality of $T_t$ for the original pairing. At row $h$
write $D_h$ for the first isotropic summand modulo $5$, so
the third reduces to $D_h^*$. In $F_t$ the terms at each
row, in the order of the two paired spaces and the remaining
space, have dimensions
\[
 \begin{array}{c|ccc}
 c_t^h=0&d_h&d_h&y_h\\
 c_t^h=1&d_h&d_h&x_h
 \end{array}
\]
Project onto $D_h$ for parity $0$ and $D_h^*$ for parity $1$.
Write $D_t'$ for the sum of these spaces and $\Phi_t$ for the
projection of $C_t$ onto $D_t'$. The projections of the various
$\Phi_t$ at a given $h$ span the respective $D_h,D_h^*$ by the
definitions of $M^{(0)},U$. Write $p_t=\dim\Phi_t$. In the opposite
isotropic summand $(D_t')^*$,
$C_t\cap (D_t')^*=\Phi_t^\perp$, the annihilator of $\Phi_t$,
by $C_t=C_t^\perp$. Denote this intersection by $Y_t$.

\paragraph{Endomorphisms of the lattices.}
Let $\mathcal{D}=\prod_h\End_{\mathcal{O}}(U_h)$.
Let $\mathcal{R}$ be the order preserving all four lattices
in each row, and $\mathcal{R}_0$ the ideal mapping each
$M^{(c)}$ into $N^{(c)}$ for $c=0,1$. Let $\mathcal{L}$ consist of the
ordinary endomorphisms preserving all $T_t$. These are precisely
the endomorphisms of $T$ over $e\Lambda e$. Indeed over the
fraction field only the multiplicity spaces of the rows with
$m_h>0$ act on the right, and all these rows occur in $e$.
Self-duality of $T_t$ shows that $\mathcal{L}$ is closed
under adjunction. It preserves $U$ and hence $5U^\#$, and then
$M^{(0)}$ and $N^{(0)}$. Thus
\[
              \mathcal{R}_0\subseteq\mathcal{L}\subseteq
              \mathcal{R}\subseteq\mathcal{D} .
\]
In fact, $\operatorname{length}(\mathcal{D}/\mathcal{L})=b-1$.
To see this, set $\mathcal{J}=f\Lambda e\Lambda f$. By the vanishing
in degree $1$, $f\Lambda f=\mathcal{O} f+\mathcal{J}$ by Nakayama's
lemma. The projection at $192$ has kernel $\mathcal{J}$, since
this row does not occur in $e$. In all the other components
the projection of $f\Lambda f$ is precisely $\mathcal{L}$.
Indeed its dual for the symmetrising form is $\mathcal{J}$
by symmetry of the order, and the dual of $\mathcal{J}$ consists
of the maps preserving $T_t$, by pairing with the products
through $t$. Self-duality gives colength $b+1$ for $f\Lambda f$
in $\mathcal{O}\times\mathcal{D}$ by the valuations of the weights.
Its intersection with row $192$ is $25\mathcal{O}$, giving the
claimed colength.

In the four summands above, the conditions defining
$\mathcal{R}$ and $\mathcal{R}_0$ give the exponent matrices
\[
 \begin{pmatrix}
 0&0&0&1\\1&0&0&1\\1&1&0&1\\0&0&0&0
 \end{pmatrix},\qquad
 \begin{pmatrix}
 1&1&1&1\\1&1&1&1\\2&1&1&2\\1&0&0&1
 \end{pmatrix}.
\]
These are the maxima of the differences of target and source
exponents for the required inclusions, with maps acting on
column vectors. Consequently
\begin{equation}\label{e65:stabilizer}
 \dim_k(\mathcal{L}/\mathcal{R}_0)=1+\sum_h(d_h^2-x_hy_h).
\end{equation}

Consider the two subspaces of $\mathcal{R}/\mathcal{R}_0$ consisting
of the blocks $(1,3)$ and $(3,1)$ alone, respectively. The
second uses a factor $5$. They are paired perfectly by
$\sum_h u_h\operatorname{tr}(XY)$ on the coefficient matrices
after removing this factor. The projections of products in
$\mathcal{J}$ through $t$ have only these two blocks modulo
$\mathcal{R}_0$. Indeed for a vector of $T_t$ and the adjoint of
a second such vector the product on a row is the outer product
using the ordinary form, multiplied by a unit times $5^{c_t^h}$.
In the two blocks respectively this gives just the tensors
of the two projections to $D_h$ at parity $0$ or to $D_h^*$
at parity $1$, with the unit factor. Explicitly if the ordinary
form at $t$ on this row is $5^{c_t^h}v_{th}$, the matrix is
$v_{th}xy^{\mathrm{t}}$ up to interchange of the two projected
vectors $x,y$.

Since the parity is constant at each vertex, the images of the
products span a direct sum $L_0\oplus L_1$ in these two spaces.
The image of $\mathcal{L}$ adds exactly the line of the identity
to this sum. It is independent, for example at row $217$.
A matrix in the first space preserves all $C_t$ if and only if
it pairs to zero with $L_1$. Indeed the obstruction is obtained
by applying the matrix to one vector of $C_t$ and pairing with
another. In the first block only the projections to $D_h^*$
at parity $1$ contribute, with precisely the factors from the trace
pairing and the adjoint above. Thus each coordinate in the pairing with a product has precisely
the weight $u_hv_{th}$ of the form on $F_t$. The other space similarly gives
the annihilator of $L_0$. Preserving all $C_t$ is equivalent to
belonging to $\mathcal{L}/\mathcal{R}_0$. Thus $L_0,L_1$ are
mutual annihilators, of dimensions summing to $\sum_h d_h^2$.
By~\eqref{e65:stabilizer},
\[
                     x_hy_h=0\quad\text{for every }h .
\]
Set $z_h=x_h+y_h=m_h-2d_h$. In each row with $z_h>0$ choose
the side of the partition on which this remaining summand occurs
in $F_t$. Thus it occurs on just one side, possibly empty.
If all parities are $1$, the choice is between the whole row
and the empty set, and all $d_h=0$.
Let $2a_t$ be the sum of $z_h$ on the rows where $t$ is chosen.
It is even since $C_t=C_t^\perp$. With $s_t=a_t+p_t$,
\[
          \dim_k(C_t/Y_t)=s_t .
\]

\paragraph{Reduction and the two dimension equations.}
Use the direct sums $C,F,M,N,Y$ over $t$ of the corresponding
spaces. The exponents of $H_{st}$ show that $M,N$ are stable
under $e\Lambda e$. On $F$ every radical map sends the summand
at $t$ into $(D_s')^*$ at its target $s$ and factors through
$D_t'$. Indeed between like parities it is zero
and from parity $0$ to parity $1$ only the first summand
contributes. In the reverse direction only the third contributes.
It follows that $C/Y$ is semisimple and is a quotient of
$T/5T=eAf$. The multiplicity of simple $t$ in the
head of $eAf$ is at most $\dim\operatorname{Ext}^1_A(S,S_t^+)$,
where $S_t^+$ is the simple at $t$ in block $105$, by the surjection
$eP'\to eAf$. In particular the extension calculations give
\[
                 s_0=s_1=0,\qquad s_6\le1.
\]

Write $C^*$ for the dual with respect to the involution. By the form
on $F$, $C^*=F/C=5M/5T$ as $\Gamma$-modules. Therefore
$\Hom_\Gamma(C,C^*)$ embeds in $\End_\Gamma(eAf)$. The map
\begin{equation}\label{e65:obstruction}
 \mathcal{R}\longrightarrow \Hom_\Gamma(C,C^*),\qquad
        u\longmapsto(C\xrightarrow{u}F\to F/C)
\end{equation}
has kernel $\mathcal{L}$ and is surjective. To see this, reduction
embeds $\mathcal{L}/5\mathcal{L}$ in $\End_\Gamma(eAf)$, hence
is onto by~\eqref{e65:cornerdimension}. Lift the indicated
endomorphism of $eAf$ to a map $w$ in $\mathcal{L}$. Its image
on $T$ lies in $5M$, and the same holds for its adjoint, since
$5M/5T$ annihilates $N/5T$ under the perfect form on $T/5T$
and is its full orthogonal space. Thus both $w$ and its adjoint
send $U$ into $5U$, by its definition as a sum of projections.
They send $5U^\#$ into $25U^\#$ and consequently $M^{(0)}$ into
$5M^{(0)}$, again by its definition. By duality they send $N^{(0)}$
into $5N^{(0)}$. Hence $w/5\in\mathcal{R}$, as required.

This gives
\[
 \operatorname{rad}(\Gamma)C=Y .
\]
Indeed inclusion in $Y$ was proved above. If a vector in $Y_t$
survived in the head, a functional $\lambda$ supported on this vertex
of the head and nonzero on the vector would give the map
$\lambda\otimes\lambda$ to $C^*$ with
nonzero pairing on the vector with itself. This is impossible
in~\eqref{e65:obstruction}, since $\mathcal{R}$ preserves each
$(D_t')^*$.

Let $\kappa$ denote the dimension of the space of systems of maps
on the $D_h,D_h^*$ separately which preserve every $\Phi_t$.
In the image of~\eqref{e65:obstruction}, the bilinear forms on $C$
vanishing whenever either argument belongs to $Y$ have dimension
$\sum_t s_t^2$. Indeed every bilinear form on the head respecting
the vertices gives such a map. The remaining dimension is
$2\sum_h d_h^2-\kappa$. To see this, in each row only the two
diagonal blocks on $D_h,D_h^*$ can contribute to the pairings
with $Y$. The condition for the pairing to vanish on $C\times Y$
is precisely preservation of the $\Phi_t$. This condition suffices
also on $Y\times C$, since a module map killing the radical factors
through the head and has image in the socle of the dual.
The two diagonal blocks are free in $\mathcal{R}$.

The exponent matrices give
\[
 \dim_k(\mathcal{R}/\mathcal{R}_0)=
   \sum_h(z_h^2+2z_hd_h+4d_h^2).
\]
Subtracting~\eqref{e65:stabilizer} and comparing dimensions gives
\begin{equation}\label{e65:count}
       \kappa=\sum_t s_t^2-\sum_h(z_h+d_h)^2+1 .
\end{equation}
Also compare the dimensions fixed and negated by the adjoint,
taking their difference as an integer. On $\mathcal{R}/\mathcal{R}_0$
the difference is $\sum_h(z_h+2d_h)$. Indeed the diagonal block
on the remaining $z_h$ coordinates contributes $z_h$, the two
blocks $(1,3),(3,1)$ contribute $d_h$ each by transposition,
and the others are interchanged in pairs. On
$\mathcal{L}/\mathcal{R}_0$ the difference is $1+\sum_h d_h$
since $L_0,L_1$ are mutual annihilators for a pairing compatible
with transposition. In the image of~\eqref{e65:obstruction}
the forms on the head contribute $\sum_t s_t$. The other
contribution is zero, since adjunction exchanges the diagonal
blocks on $D_h,D_h^*$, and their subspace preserving the
$\Phi_t$ is the direct sum of its two parts by the partition
above. It is adjoint invariant by the argument with $Y$.
Thus
\begin{equation}\label{e65:signed}
           \sum_t s_t=\sum_h(z_h+d_h)-1 .
\end{equation}

One further inequality follows by taking the subspace of $C_t$
with zero projection to $D_t'$ and factoring by $Y_t$. It has
dimension $a_t$ and is totally isotropic in the sum of the
remaining spaces of dimensions $z_h$. Every bilinear form on
this subspace extends to a form on $C_t/Y_t$. In the image
of~\eqref{e65:obstruction} its restriction uses only the diagonal
blocks on the remaining spaces. The common scalar on these blocks
induces the zero form. Therefore
\begin{equation}\label{e65:remaining}
                  \sum_t a_t^2\le \sum_h z_h^2-1 .
\end{equation}
Row $217$ has $z_{217}=1$ and is chosen at $6$. Otherwise
$F_t$ would have no summand there and the ordinary projection
onto this row would preserve all $T_t$. This is impossible since
the projection would be independent of the common scalar and
$L_0,L_1$ in $\mathcal{L}/\mathcal{R}_0$. Here $\mathcal{R}_0$
imposes both conditions $M^{(c)}\to N^{(c)}$ even if a parity is absent.
It follows that $a_6=1$ and $p_6=0$.

\paragraph{The pairings between the two sets of vertices.}
Suppose the differences of parities are nonzero. Pair the
projections of $\Phi_t$ and $\Phi_s$ in $D_h,D_h^*$ at each
common row $h$, for $t$ on the first side of the partition and
$s$ on the second. The matrix of all these pairings at $h$ has
rank $d_h$ since the projections span both spaces. For a given
pair $t,s$ the two matrices at their common rows are proportional
with a nonzero proportionality factor, taking a missing row of
$B_2$ to give zero. Indeed these are, up to units, the residues
of products through $f$ in $H_{st}$, after division by the
projected powers of $5$. They agree up to units since the two
coordinates of $H_{st}$ have this property. For each $t$ the
combined rank on $\Phi_t$ of the pairings with all its neighbours
is $p_t$, again by the spanning property.

$p_0=p_1=p_6=0$. The pairs $(9,11),(12,11)$ give zero
at $310$ since the other common row, respectively $258$ or $238$,
is absent from $B_2$. Thus only the following pairs can give nonzero matrices.
\[
\begin{array}{c|c|c}
(t,s)&\text{rows}&\text{rank}\\ \hline
 (8,10)&257,309&\alpha\\
 (8,15)&259,293&\beta\\
 (8,13)&293,309&c\\
 (14,13)&278,293&\delta\\
 (9,13)&293,310&\epsilon\\
 (12,13)&309,310&\varphi
\end{array}
\]
Consequently $p_{10},p_{15},p_{14},p_9,p_{12}$ are respectively
$\alpha,\beta,\delta,\epsilon,\varphi$.
Write $u=p_8$, $v=p_{13}$. All other $p_t$ vanish.
Thus
\[
 \alpha=d_{257},\quad\beta=d_{259},\quad\delta=d_{278},
 \qquad \nu=d_{310}=\max(\epsilon,\varphi)\le1 .
\]
The last equality uses $m_{310}=j\le2$.

In $U'=\Phi_8^*$ let $A',B'$ be the images of
$\Phi_{10},\Phi_{15}$ by the indicated pairings.
In $V'=\Phi_{13}^*$ let $D',E',F'$ be the images of
$\Phi_{14},\Phi_9,\Phi_{12}$, and set $N'=E'+F'$,
of dimension $\nu$. Then
\[
                    A'\cap B'=0,\qquad D'\cap N'=0.
\]
Indeed $Y_6=(D_6')^*$ on rows $257,259$,
since $p_6=0$ and $d_{217}=0$. By $Y=\operatorname{rad}(\Gamma)C$
it is the image from vertex $8$, the only vertex of opposite
parity incident with those rows. Both coordinates come from a
single map of the two projections up to a common scalar, since
$H_{6,8}$ has a congruence between them. Thus $\Phi_8$ projects
onto their direct sum, giving the first assertion by duality.
The same argument at $1$ on rows $278,310$ uses only $13$,
since $p_{11}=0$ and on these rows all other vertices of
opposite parity have zero projection or are absent.

View the pairing for $(8,13)$ as a tensor in $U'\otimes V'$ of
rank $c\le d_{293}\le2$. Write it as the canonical tensor of
a space $R$ of dimension $c$ and its dual, embedded by
$i\colon R\hookrightarrow U'$ and $q\colon R^*\hookrightarrow V'$.
Thus $A'+B'+i(R)=U'$ and $D'+N'+q(R^*)=V'$.
Use the subspaces
\[
 \begin{aligned}
  I_A=i^{-1}A',\quad I_B=i^{-1}B',&\quad I=i^{-1}(A'+B'),\\
  J_D=q^{-1}D',\quad J_N=q^{-1}N',&\quad J'=q^{-1}(D'+N').
 \end{aligned}
\]
For $L\subseteq R$, $L'\subseteq R^*$ let
\[
 \rho(L,L')=c-\dim L-\dim L'
                +\operatorname{rank}(L\times L'\to k),
\]
using evaluation. This is the rank of the canonical tensor
in $(R/L)\otimes(R^*/L')$. The two remaining row ranks give
\begin{equation}\label{e65:rowranks}
 \begin{aligned}
 d_{293}&=\beta+\delta+\epsilon+
            \rho(I_B,q^{-1}(D'+E')),\\
 d_{309}&=\alpha+\varphi+\rho(I_A,q^{-1}F').
 \end{aligned}
\end{equation}
Indeed at $293$ eliminate first the columns for $15$ and the
rows for $14,9$. The remaining tensor is the one for $(8,13)$
modulo $B',D'+E'$. Similarly at $309$ factor out $A',F'$.
The spaces $E',F'$ are each zero or $N'$.

\paragraph{The dimension $\kappa$.}
Half of $\kappa$ is the dimension of systems of endomorphisms
$g_t$ of $\Phi_t$ satisfying $b_{ts}(g_t x,y)=b_{ts}(x,g_s y)$
for each of the six pairings $b_{ts}$. Indeed endomorphisms on
the $D_h$ preserving the $\Phi_t$ on the first side induce such
a system, using their duals on the other side by the adjoint
invariance above. Conversely the equality for the pairings
implies that the $g_t$ descend to each $D_h$ under the sum
of projections. The kernel of this sum is the left radical
of the row pairing, since the projections on the other side
span $D_h^*$. Thus the induced maps exist and are unique,
and the two sides contribute equally to $\kappa$.

By the five pairings involving a vertex other than $8,13$,
this is the dimension of systems of endomorphisms of $U',V'$
preserving $A',B'$ and $D',N'$, respectively, which agree on
the tensor for $(8,13)$ when applied in the two factors.
Indeed the maps on the other vertices are determined by
restriction, since the five embeddings have full rank.
The tensor condition amounts to preserving $i(R),q(R^*)$ and
acting there by dual endomorphisms. Thus on $R$ the condition is
preservation of $I_A,I_B,I$ and of the annihilators of
$J_D,J_N,J'$. Write $r$ for the number of distinct lines in
this list if $c=2$, and $r=0$ otherwise. The dimension on
$R$ is $c^2-\min(r,3)$, since an endomorphism of a plane
preserving three distinct lines is scalar.

To extend such an endomorphism to $U'$, write
$i_1=\dim I_A$, $i_2=\dim I_B$, $w=\dim I=\alpha+\beta+c-u$.
The given map on $i(I)$ projects to well-defined maps
on its projections in $A',B'$, by preservation of $I_B,I_A$.
These projections have dimensions $w-i_2,w-i_1$. Extend
arbitrarily inside the respective spaces, and use the given map
on $i(R)$. The definitions agree on the intersection. The number
of free coefficients is
\[
          l=\alpha(\alpha-w+i_2)+\beta(\beta-w+i_1).
\]
Obtain $l'$ in the same way with
$(\alpha,\beta,u,I_A,I_B,I)$ replaced by
$(\delta,\nu,v,J_D,J_N,J')$. Hence
\begin{equation}\label{e65:flags}
                 \kappa=2\bigl(l+l'+c^2-\min(r,3)\bigr).
\end{equation}

Here are the details of the enumeration. In the seven rows above
the multiplicities in order are
\[
                   (1,1+n,n,1+j,n+j,1+n+j,j).
\]
Take $0\le n\le3$, $0\le j\le2$. Run through
$0\le2d_h\le m_h$, and for $z_h>0$ choose either side at each
row, taking the side containing $6$ at $217$. Require integral
$a_t$ with $a_0=a_1=0$, $a_6=1$, and~\eqref{e65:remaining}.
For the case of equal parities throughout take instead $d_h=0$
and the whole or empty set on each row. With $p_t=\kappa=0$
the two equations~\eqref{e65:count}, \eqref{e65:signed}
give no possibilities in this case.

For the given partition run through
$0\le\epsilon,\varphi\le\nu$ with maximum $\nu$ and
$0\le c\le\min(d_{293},d_{309})$. For $u$ use the integers
from the maximum to the sum of $\alpha,\beta,c$ and for $v$
those from the maximum to the sum of $\delta,\epsilon,\varphi,c$.
Require~\eqref{e65:signed}. Before the subspace calculation the
numbers of choices, by $n$ down the rows and $j$ across the columns,
are
\[
 \begin{array}{c|rrr}
  &0&1&2\\\hline
 0&1&0&22\\
 1&1&0&56\\
 2&7&0&220\\
 3&9&0&328
 \end{array}
\]
Require $0\le w\le c$ and use all nonnegative $i_1,i_2$ with
$i_1+i_2\le w$, $w-i_2\le\alpha$, $w-i_1\le\beta$.
Use the same rule on the other side. If $c=2$, assign the
one-dimensional subspaces on the first side and the annihilators
of the one-dimensional subspaces on the second side values
in $\{1,2,3,4\}$, equal values denoting equal lines.
Four suffice since each side gives at most two distinct lines.
On each side require the two smaller subspaces to lie in the
larger one and to intersect trivially. In $\rho$ the rank of the
evaluation pairing is the smaller dimension except for a line paired with its
annihilator, when it is zero. Applying~\eqref{e65:rowranks}
and comparing~\eqref{e65:flags} with~\eqref{e65:count} leaves
only $n=j=0$, all $d_h=0$ and $a_6=a_{10}=a_{13}=1$
with all other $a_t=0$. This proves $\Phi_V=R_2$.

\paragraph{The order of the characters in the conjugate pairs.}
It remains to determine the three conjugate pairs. Interchanging
$177,178$ and $186,187$ if necessary, take $y=177$ and $z=186$.
Write $x=186+a$, $w=186+b$ for $a,b\in\{0,1\}$.
For the moment use $I_9,I_{10}$ and $I_{13},I_{14}$ with these
choices, taking $I_9=\{177,x,197\}$ and $I_{13}=\{154,166,w\}$.
The two dualities will give $a=b=0$.
\paragraph{The basic order.}
These supports determine the multiplication as follows.
Here $K$ denotes the fraction field of $\mathcal{O}$.
The ordinary characters of the block have conductors $1,11,19$,
so their values belong to $K$. In each ordinary component the
Schur index divides a multiplicity $1$ in a lifted projective,
and hence that component splits over $K$.
Choose the basic order $\Lambda$ with primitive idempotents $e_i$.
In component $h$ each nonzero $e_i$ has rank $1$.
Consequently $H_{ij}=e_i\Lambda e_j$ is a lattice in
$K^{I_i\cap I_j}$, with composition by coordinatewise
multiplication, extending by zero on missing coordinates.
The trace pairing makes $H_{ij}$ and $H_{ji}$ dual, with
weights $u_h/25$ where $u_h=25\chi_h(1)/|G|$ is a unit.
Indeed the coefficient of the identity is the symmetrising form
on the group algebra, and its restriction to a corner is again
symmetrising.

Applying the diagonal formula of Section~\ref{ff:orders}
with $p=5$ gives
\[
 H_{ii}=\{(z+5t_h)_{h\in I_i}\mid z,t_h\in\mathcal{O},\
                \textstyle\sum_{h\in I_i}u_ht_h\equiv0\pmod5\}.
\]
Its proof uses only locality and the perfect trace pairing with
the weights above.

For $i\ne j$ and $h\in I_i\cap I_j$ write $5^{m_{ij}^h}\mathcal{O}$
for the projection of $H_{ij}$ at $h$ and
$5^{m_{ij}^h+d_{ij}^h}\mathcal{O}$ for its intersection with that
coordinate. By duality
\[
 m_{ij}^h+m_{ji}^h=2-d_{ij}^h,\qquad d_{ij}^h=d_{ji}^h .
\]
The composite of maps between two distinct projectives in
opposite directions belongs to the radical of the endomorphism ring.
Taking maps with minimal valuations at $h$ gives
$m_{ij}^h+m_{ji}^h\ge1$. Thus $d_{ij}^h$ is $0$ or $1$.
A zero means that the projected coordinate is a direct summand
of the lattice. In particular a singleton intersection has value
$0$. On an intersection of size $2$ the two values are equal,
since splitting off one coordinate splits off the other.

\paragraph{The two dualities.}
Consider the contragredient duality and its composite with the
outer involution. Their permutations $(\pi,\rho)$ on the vertices
and on the ordinary characters, respectively, are
\[
\begin{array}{c|c}
\pi&\rho\\ \hline
(9\,10)(11\,12)(13\,14)&(154\,155)(177\,178)(186\,187)\\
(3\,4)&(140\,141)
\end{array}
\]
For the ordinary characters this follows by complex conjugation and
by subtracting $\chi_h$ from the restriction of its induction
to $G.2$. The supports give the vertex permutations.
Each duality gives an anti-automorphism of the basic order
permuting the $e_i$ accordingly. Indeed the duals of the
indecomposable projective lattices are isomorphic to their indicated
translates, and one may choose these isomorphisms summand by summand.
In each ordinary matrix algebra such a map is a transpose followed
by change of basis. With the idempotents of rank $1$ in the given order,
the change of basis is diagonal after permutation. Hence
$d_{\pi(i)\pi(j)}^{\rho(h)}=d_{ij}^h$.
For distinct $r,i,j$ incident with $h$ write
\[
 c_{rij}^h=m_{ri}^h+m_{ij}^h+m_{jr}^h
             -m_{rj}^h-m_{ji}^h-m_{ir}^h .
\]
The factors from a diagonal basis change cancel, so
$c_{\pi(r)\pi(i)\pi(j)}^{\rho(h)}=-c_{rij}^h$.
In particular when $r,i,j,h$ are fixed, $c_{rij}^h=0$ and
\[
 d_{ri}^h+d_{ij}^h+d_{jr}^h=0\quad\text{in }\mathbb{F}_2.
\]

The elimination proceeds as follows. Use one variable for
each $(i,j,h)$ with $i<j$, $|I_i\cap I_j|\ge2$ and
$h\in I_i\cap I_j$. For a singleton intersection take $0$,
and use symmetry in $i,j$. In $\mathbb{F}_2$ equate the two variables
on each double intersection. For each line of the permutation table
equate every variable to its translate and add the last equation
for every fixed $h$ and every triple of its fixed vertices.
The numbers of columns and the ranks are as follows.
\[
 \begin{array}{c|rrrr}
 (a,b)&(0,0)&(0,1)&(1,0)&(1,1)\\ \hline
 \text{columns}&55&51&51&47\\
 \text{rank}&54&51&51&47
 \end{array}
\]
The only nonzero solution occurs for $(a,b)=(0,0)$ and
vanishes on the triple intersection for $(1,2)$ and the double
intersections for
\[
                  (1,3),\ (1,4),\ (2,7),\ (3,4).
\]
It is $1$ on both coordinates of each of the other $22$ double
intersections.
The zero solution is impossible. Otherwise every off-diagonal
lattice would split as the sum of its projections.
The radicals of the rings $e_i\Lambda e_i$ would then annihilate
all off-diagonal spaces on reduction modulo $5$. They commute with all diagonal
spaces and would give a central subspace of dimension
$\sum_i(|I_i|-1)=37$. But the centre has dimension $16$, since
class sums lift centrally, block projection commutes with reduction
and passage to a basic algebra preserves the centre.

\paragraph{The exponents and the multiplication.}
For each ordinary component $h$ choose the least incident vertex $r\ge3$ if
there is one, and otherwise the unique incident vertex. At $197$
choose $r=7$. Omit $h$ from the superscripts.
A diagonal change of basis makes $m_{ri}=0$ for all $i\ne r$.
Then $m_{ir}=2-d_{ri}$ and for distinct $i,j\ne r$
\[
 m_{ij}=(2-d_{ri}-d_{ij}+d_{jr}+c_{rij})/2 .
\]
One of the two dualities fixes $h,r,i,j$ except at $h=197$
with one of $i,j$ in $\{3,4\}$ and the other in $\{9,10\}$.
Hence all other $c_{rij}$ vanish. The four values with
$i=3,4$ and $j=9,10$, in that order, are
$c,-c,-c,c$, where $c=c_{7,3,9}$. The three vertices $7,3,9$
have only the component $197$ in common. The two sums of exponents around
this triangle are each at least $2$. Indeed a product realising
the three minima is supported on that component alone and lies in a
diagonal order. Their sum is $5$ by the values of $d$, so $c=\pm1$.
Interchanging $3,4$ and the ordinary characters $140,141$ changes the sign and leaves
all the preceding conditions unchanged. Choose $c=1$.

If $d_{ij}=1$ on the components $h<l$, then divide the two coordinates by their
respective powers of $5$. The resulting lattice contains $5\mathcal{O}^2$
and has surjective projections. Its image in $k^2$ is a line
$y=\lambda_{ij} x$ with $\lambda_{ij}\ne0$, since otherwise
the projections split. For $i<j$ the choice $\lambda_{ij}=1$
can be made simultaneously. Indeed the effect of changing the basis by units
at the incidences $(i,h)$ has an exponent matrix whose entries
for each such $i<j$ are $1,-1,-1,1$ in positions
$(i,h),(j,h),(i,l),(j,l)$ and $0$ elsewhere, up to sign.
This $22$ by $51$ matrix has rank $22$ even modulo $2$. The map
of tori is therefore surjective over $k$ by Smith reduction.
In the opposite direction the trace pairing gives
$\lambda_{ji}=-\bar u_h/\bar u_l$.

Here are bases for the calculation. Write $\epsilon_h$ for a
coordinate vector. For $I_i=\{h_1<\cdots<h_s\}$ use
\[
 \sum_{h\in I_i}\epsilon_h,\quad
 5(\epsilon_{h_t}+a_t\epsilon_{h_s})\quad(1<t<s),\quad
 25\epsilon_{h_s},\qquad
 a_t\equiv-u_{h_t}/u_{h_s}\pmod5 .
\]
Off the diagonal, before multiplying the coordinates by the powers
of $5$ above, use the coordinate basis in the split case and
$(1,\widetilde\lambda_{ij}),(0,5)$ otherwise. Use the least
nonnegative residues for the lifts. Multiply in the ordinary
components, expand in these bases and then reduce the coefficients
modulo $5$. This gives $211$ basis elements and $1194$ nonzero
products among the $3553$ products with equal middle indices.

\paragraph{The stable equivalence.}
For the Brauer correspondent take the corner $C=k[P\rtimes E]$
of Appendix~\ref{app:coverb}, with $P=C_5^2$ and $|E|=48$.
Let $U=k\otimes_{\mathbb{F}_5}P$ with its conjugation action,
$\delta=\det U$ and $\beta$ a linear character of order $3$
of $E$. The following table specifies the simple modules by
restriction to $E$. The columns of the first table give the
indices after tensoring by $1,\beta,\beta^2$, respectively.
\[
 \begin{array}{c|ccc}
       &1&\beta&\beta^2\\ \hline
 k&1&5&6\\
 \delta&2&4&3\\
 U&7&10&11\\
 U\otimes\delta&8&12&9
 \end{array}
 \qquad
 \begin{array}{c|c}
 \operatorname{Sym}^2 U\otimes\delta&13\\
 \operatorname{Sym}^2 U&14
 \end{array}
\]
Indeed their Brauer characters are orthonormal on $E$ and the squares
of their degrees sum to $48$. For example take
$E=[F,F]\Zent(F)$ where $F$ is the normaliser in
$\mathrm{GL}_2(5)$ of the quaternion group generated by
$\operatorname{diag}(2,3)$ and
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
For $E_Q$ and $\lambda$ in Appendix~\ref{app:coverb}, induction
of $1,\lambda,\lambda^2,\lambda^3$ to $E$ gives the constituents
$(1,5,6,13)$, $(7,10,11)$, $(14,14)$ and $(8,9,12)$,
respectively, counted with multiplicity. Indeed $\beta$ is trivial
on $E_Q$, and on the two squares of the eigenvectors of $E_Q$ in
$\operatorname{Sym}^2 U$ the character is $\lambda^2$.
Take the functor induced by the dual of the bimodule $M$ of
Appendix~\ref{app:coverb}, followed by projection onto the same
nontrivial $C_3$-character for all modules. In the stable
category the calculations there give
\[
 H(W)=1,\qquad H(T/(W\oplus A)/T)=5,\qquad
 H(T/(W\oplus A')/T)=6,
\]
up to interchanging $5,6$. Here the successive factors denote
the radical layers starting with the head. Also $H(W/T/W)$ is
represented by $Y_1\to Y_{\lambda^{-1}}$ in degrees $0,1$, where
$Y_\nu=\operatorname{Ind}_{Q\rtimes E_Q}^{P\rtimes E}k_\nu$. The map is induced
by multiplication by $\log(r)$ on $kR$, where $R=\langle r\rangle$
is the chosen complement of $Q$ in $P$. Changing the idempotent
conjugates the entire calculation. In particular one cannot
twist the last image independently of the first three.

\paragraph{Restriction to a corner.}
Write $F=N\otimes_A-$ for a stable equivalence of Morita type
from $A$ to $A'$ after removing all projective direct summands of
the bimodule. The algebras are split basic symmetric and have
no semisimple summands, as in Appendix~\ref{app:coverc}.
Suppose that the simples to be omitted correspond in the stable
categories. Then they correspond as modules in both directions
by Hu and Xi~\cite[Lemma~3.1(1),(5),(6), p.~71]{ar14127301}.
For the complementary idempotents $e,f$, the
bimodule $fNe$ gives the equivalence on the corners
by~\cite[Lemma~3.4, pp.~75--76]{ar14127301}. By
Proposition~\ref{ap:lifting:prop:cuts} and the paragraph on
projective summands following it, applied to the opposite algebras,
\[
          fNe\otimes_{eAe}eM\simeq fF(M).
\]
Representatives without projective summands still correspond
in the stable categories after restriction. In particular the
restrictions of the projective covers of an omitted pair correspond.
They have no projective summands by Lemma~\ref{ap:lifting:lem:proj}.

Use the following convention for mutations. At a set of vertices
replace each indicated projective $P_i$ by the complex
$P_i\to Q_i$ in degrees $-1,0$ for a minimal left approximation
by the other projectives outside the set, leaving those other
projectives fixed. This is left mutation. For each $P_j$ outside
the set the components of the differential to copies of $P_j$
lift a basis of
\[
 \Hom(P_i,P_j)\Big/
 \sum_{a\ {\mathrm{outside}}}\operatorname{rad}(P_a,P_j)\Hom(P_i,P_a).
\]
Here $\operatorname{rad}$ denotes the radical of the category of
projectives. Use the dual construction for right mutation. The
new algebra for left modules is the opposite endomorphism algebra
of the tilting complex. Equivalently, for right modules take the
endomorphism algebra itself and use the right action
$x^g=g^{-1}xg$ on $P$. The conversion from left to right group
modules uses inversion on both groups. Thus if $g$ acts on $P$
by a matrix $D_g$ on columns on the left, its right action on rows
has matrix $(D_g^{-1})^{\mathrm{t}}$. For the endomorphism algebra
take chain maps modulo homotopy and multiply by composition. The equivalence on
modules in the stable category is induced by the derived Hom
functor followed by passage to the singularity category. In these
calculations $\Omega$ denotes syzygy, so $[1]$ induces $\Omega^{-1}$.
Discard projective direct summands of the representatives at each step.

For example, let $D$ be the complex for a left mutation and let
$X$ be a module in degree $0$. To calculate its image, choose
$a:D'[-1]\to X$ with $D'\in\operatorname{add}(D)$ such that
$\Hom(D,a[1])$ is a projective cover of $\Hom(D,X[1])$.
Here the homomorphisms are in the derived category. Such a map
exists by Yoneda, since $\Hom(D,-)$ on $\operatorname{add}(D)$ gives the projectives
over the new algebra. For the cone $L$ of $a$, the exact
sequence of $\Hom(D,-)$ gives $\Hom(D,L[n])=0$ for $n\ne0$,
since $D$ is tilting and $\Hom(D,X[n])=0$ for $n\ne0,1$.
Thus $\Hom(D,L)$ represents the image in the stable category,
as $D'$ is perfect. For a right mutation apply the same calculation
over the opposite algebra and dualise.

\paragraph{The first four restrictions.}
Omit $W$ and $1$. The restrictions of the two modules
corresponding to the linear characters of order $3$ are
$T/A/T$ and $T/A'/T$. Indeed restriction preserves a simple head
and a simple socle when both survive. For the head, restrict the
surjection from its projective cover, and argue dually for the
socle. Thus each module is a quotient of the new $P_T$. For
$A$ take the quotient of $P_T$ by the submodule generated at all
vertices outside $\{T,A\}$. Multiplication in the order above
gives multiplicities $2,1$ on $T,A$, so the surjection is an
isomorphism by length. The argument with $A'$ is the same.
The restriction of $W/T/W$ is $T$ by exactness.

In the corner with thirteen simple modules on the side of $B$
apply $\Omega^4$ and left mutation at $\{11,12\}$. The first two
quotients become the simple modules at $13,14$, up to their order.
Omit these with $5,6$ on the normaliser side. The remaining Cartan
matrices have rank $11$ and determinant $80$. Apply the same
functors to the module $T$ arising from $W/T/W$.

On the normaliser side let $D_0=E_Q$ and
$L=\operatorname{Ind}_{D_0}^E\lambda^{-1}$.
A representative of the two-term complex in the stable category is
\[
 K=\ker\big(Y_1\oplus (kP\otimes L)\xrightarrow{(\log(r),\pi)}Y_{\lambda^{-1}}\big).
\]
Here $\pi$ is the projective cover, since reduction by the
augmentation ideal of $kP$ gives $L$. Adding this projective in
degree $0$ does not change the object in the singularity category.
The resulting map is surjective, so its kernel represents the
complex. Multiplication by $\log(r)$ has image in the radical.
The kernel has no projective summand. Indeed, on restriction
to $P$, $Y_1$ is the sum of the six transitive permutation modules
$k[P/Q']$. Each is indecomposable (its top is simple) and has dimension
$5$, so $Y_1$ has no projective summand. If an indecomposable projective
were a summand of the kernel, then it would be a summand of the middle term by injectivity.
Its projection to $kP\otimes L$ would then split by locality of its
endomorphism ring. But this projection lies in the radical of the
projective cover since the other arrow has radical image. Thus $K$ is the required representative, of dimension $150$.

To omit $1,5,6$ use
\[
 e=1-|E_2|^{-1}\sum_{g\in E_2}g,\qquad E_2\in\operatorname{Syl}_2(E).
\]
Indeed $E_2$ is normal and the three omitted characters are those
of $E/E_2$. Write $C=k[P\rtimes E]$. For a $C$-module $M$ the
radical of $eM$ over $eCe$ is $e(\operatorname{rad} C)eM$.
Since $\operatorname{rad} C$ is generated by the augmentation
ideal of $kP$ and $e$ commutes with $E$, this space is obtained by
summing the images of $e(x-1)e$ for $1\ne x\in P$ on $eM$.
Lift the head $Z$ by averaging a section over $E$ and take the
induced map $kP\otimes Z\to M$. Its restriction by $e$ is a
projective cover since only the remaining simple modules occur
in $Z$ and the map induces an isomorphism on heads. By exactness
its kernel after restriction is $e$ times the original kernel,
whether or not the original map is surjective. For cosyzygies
apply this construction to the dual module and dualise back,
using the dual idempotent.

The dimensions of $eK$ and of its first three cosyzygies are
$138,75,66,3$. The last module is simple $14$ by its $E$-character.
On the side of $B$ two cosyzygies and left mutation at $\{3,4,5\}$
give simple $8$ for the corresponding module. Omitting $8$ and
$14$ gives Cartan matrices of rank $10$ and determinant $48$.

\paragraph{Restrictions of three projectives.}
For the basic algebra of $C$ one can use the projectives
$R_i=kP\otimes U_i$ where $U_i$ is the $i$th simple $E$-module.
A homomorphism $R_i\to R_j$ is given on $1\otimes U_i$ by maps
$T_x:U_i\to U_j$, one for each $x\in P$, with
\[
 T_{g x g^{-1}}=U_j(g)T_xU_i(g)^{-1}\quad (g\in E).
\]
Thus one takes bases of intertwining maps for the stabilisers
of $1$ and of one nonidentity element of $P$, since the latter
elements form one orbit. Composition with a family $(S_x)$
gives $\sum_{xy=z}S_yT_x$ at $z$. The dimension of the basic
algebra is $302$.

On the normaliser side start with $eR_1,eR_5,eR_6$ in the
corner with eleven simple modules. Take three cosyzygies,
omit vertex $14$ by restriction and take one more cosyzygy.
This gives the three simple modules $7,10,11$, each of dimension
$2$ before application of the Morita equivalence with the basic algebra. The module obtained from
$eR_1$ is $7$, since it is fixed by the outer involution and the
other two are interchanged. On the side of $B$
with ten simples apply one cosyzygy and left mutation at $5$.
The two modules corresponding to $10,11$ become the simples
$4,3$ up to order. Omit both pairs.
The simple module $7$ on the normaliser side is unchanged.
On the side of $B$ the corresponding module comes from the
projective cover of $W$. Applying $\Omega^3$ and right mutation
at $\{2,5,7\}$ gives the simple module $6$. Omitting $6,7$ on
the respective sides gives a basic algebra of dimension $111$
on the side of $B$, with vertices $(2,5,7,9,10,11,12)$, and one
of dimension $87$ on the normaliser side, with vertices
$(2,3,4,8,9,12,13)$.

\paragraph{The next pair of simple modules.}
Before this last restriction the simples $6$ and $7$ correspond.
So do their fifth cosyzygies. Restrict the latter to the corners
with seven simples. In the orders of vertices just given the
multiplicities of the resulting modules are
\[
 (12,10,14,7,7,10,10),\qquad (2,2,2,4,4,4,6).
\]
On the side of $B$ take two syzygies. The multiplicities become
$(2,0,0,1,1,1,1)$, with head $2S_2$ and socle $S_9+S_{10}$.
Right mutation at $\{2,11,12\}$ gives $S_9\oplus S_{10}$.
On the normaliser side one syzygy gives $S_9\oplus S_{12}$,
so the object before this syzygy is
$\Omega^{-1}S_9\oplus\Omega^{-1}S_{12}$ in the stable category.
Apply left mutation at $\{8,9,12,13\}$ to these two cosyzygies.
The result is $S_9\oplus S_{12}$. In both calculations just two
of the chosen primitive idempotents have nonzero images on the final module.
Both images have dimension $1$ and the radical annihilates the module.
The corresponding
pairs of simple modules thus follow from Krull--Schmidt in
the stable categories. Omit the two orbits, giving algebras
of dimensions $207$ and $39$, respectively.

\paragraph{The tenth restriction.}
In the corners with seven simples consider also the four pairs
arising from the projective covers at $7,10,11,14$ on the
normaliser side and the corresponding projective covers on the side of $B$. For these four pairs alone,
take two additional cosyzygies on both sides before the two
mutations of the preceding paragraph. This preserves their
correspondence and cancels the two syzygies on the side of $B$.
It leaves the equivalence and the orbit of simple modules
to be omitted unchanged.

After the mutations and restriction to five vertices, the four
modules on the normaliser side have radical layers
\[
 13/(2+8)/13,\qquad 13/4/13,\qquad 13/3/13,\qquad S_{13},
\]
respectively. The restrictions of the two projectives just
omitted give $13/(3+8)/13$ and $13/(4+8)/13$.
For example the former four have multiplicities
\[
 (1,0,0,1,2),\quad(0,0,1,0,2),\quad(0,1,0,0,2),\quad(0,0,0,0,1)
\]
in the order $(2,3,4,8,13)$, and the head and socle of each
are simple at $13$. In the five nonsimple modules the middle
layers are semisimple. Restricting by the idempotent omitting
$13$ kills the head and socle and leaves precisely these layers.

On the side of $B$ use the algebra of dimension $207$ with
vertices $(2,5,7,11,12)$. The module corresponding to $S_{13}$
has multiplicities $(48,13,16,13,13)$. Apply the three mutations
\[
 \text{right }\{2,5,7\},\qquad \text{right }\{2,11,12\},\qquad \text{left }\{7\}.
\]
The module corresponding to $S_{13}$ becomes the simple module
$S_5$. Omit them. The vertices on the two sides are now
$(2,7,11,12)$ and $(2,3,4,8)$. Restricting the other five modules
gives the following table. Each entry is semisimple, as one sees
by applying a basis of the radical of the corner, including
products through the omitted vertices. The pairs for $10,11$ and
for $9,12$ are unordered.
\[
\begin{array}{lll}\toprule
\text{projective restricted}&\text{side of }B&\text{normaliser}\\\midrule
\text{projective over }7&S_2\oplus S_7&S_2\oplus S_8\\
\text{projectives over }10,11&\{S_{11},S_{12}\}&\{S_3,S_4\}\\
\text{new projectives over }9,12&\{S_2\oplus S_{11},S_2\oplus S_{12}\}&\{S_8\oplus S_3,S_8\oplus S_4\}\\\bottomrule
\end{array}
\]
None of the remaining simples is projective. By Krull--Schmidt
in the stable category, the common summand $S_2$ of the two
modules arising from $9,12$ on the side of $B$ maps to the common
summand $S_8$ on the normaliser side. The restriction for $7$ then gives
$S_7\mapsto S_2$, and those for $10,11$ account for the other
two simples. Hence the equivalence induced by the bimodule
without projective summands is a Morita equivalence
by~\cite[Proposition~3.3]{ar14127301}.

The dimensions of the basic algebras and the
Cartan determinants at the successive restrictions are as follows.
The determinants agree on the two sides.
\[
\begin{array}{c|rrrrrrrr}
 \text{number of simples}&14&13&11&10&8&7&5&4\\ \hline
 \text{dimension for }B&211&169&169&197&137&111&207&17\\
 \text{dimension for }C&302&278&236&180&114&87&39&17\\
 \text{Cartan determinant}&125&110&80&48&36&30&18&9
\end{array}
\]

\paragraph{An alternative argument with two vertices.} Alternatively, use just the correspondence between $\{S_{11},S_{12}\}$ and $\{S_3,S_4\}$ and omit these two orbits. The two remaining Cartan matrices, with the larger diagonal entry first, are both $\left(\begin{smallmatrix}3&1\\1&2\end{smallmatrix}\right)$. In each algebra apply left mutation to the projective with smaller diagonal entry and leave the other fixed. The endomorphism algebra calculated on the two-term complexes has Cartan matrix $\left(\begin{smallmatrix}3&2\\2&3\end{smallmatrix}\right)$ and precisely one arrow in either direction, with no loops. Hence it is the self-injective Nakayama algebra with two simple modules, with both projectives of length $5$. Its stable Auslander--Reiten quiver is $\mathbb{Z} \mathsf{A}_4/\tau^2$. Its boundary consists of the modules of lengths $1$ and $4$. The two simples form one $\tau$-orbit. An equivalence commutes with $\tau$ and preserves the boundary. Applying the same power of the Heller operator to both images therefore makes them simple, since $\Omega$ interchanges lengths $1$ and $4$. Removing projective bimodule summands gives a Morita equivalence by~\cite[Theorem~2.1(i)--(iii)]{hfLinck}. Both vertices are fixed by the outer action because their diagonal entries in the Cartan matrix differ before mutation.

\paragraph{Equivariance and compatibility with the Brauer map.}
The outer involution acts on the original vertices on the
side of $B$ by
\[
 (3\,4)(9\,10)(11\,12)(13\,14)
\]
and on those of $C$ by
\[
 (3\,4)(5\,6)(9\,12)(10\,11).
\]
The first permutation follows from the two dualities. For the
second, conjugation by $F\setminus E$ fixes $U,\delta$ and
interchanges $\beta,\beta^{-1}$. Every set used for a mutation
is invariant. By uniqueness of minimal approximations the new
indecomposable summands are permuted by the same permutation.
Each restriction omits a whole orbit on each side. In particular
the two characters of order $3$ are treated together, as are
the two summands obtained from the fifth cosyzygies.

Use the diagonal action of Appendix~\ref{app:coverb}, with
the same nontrivial character of $C_3$ throughout. Thus the
hypotheses at the beginning of Appendix~\ref{app:coverc} hold.
Reversing the restrictions there gives an invariant standard derived
equivalence lifting $H$ and proves~\eqref{eq:brauercompat} for block $78$.
\par\endgroup

\clearpage\section{Lifting the stable equivalence for block \texorpdfstring{$78$}{78}}\label{app:coverb}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Ind\relax\newcommand{\Ind}{\operatorname{Ind}}\let\Res\relax\newcommand{\Res}{\operatorname{Res}}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\newtheorem*{Appcoverbtheorem}{Theorem}
Work over $k=\overline{\mathbb{F}}_5$. Let $G=2.{}^2E_6(2)$,
$J=G.2$, $P\in\operatorname{Syl}_5(G)$ with $P\cong C_5^2$, $N=\Norm_G(P)$ and $N^+=\Norm_J(P)$.
Write $B$ for block $78$ of $G$ and $b$ for its Brauer correspondent.
Write $F=4.\mathfrak{S}_4\leq\mathrm{GL}(P)$, $E=[F,F]\Zent(F)$ and $K=P\rtimes E$.
Then $|F|=96$ and $|E|=48$. This appendix gives isomorphisms of $b$ and the correspondent
of block $105$ of $J$ with matrix algebras of size $2$ over $kK$
and $k[P\rtimes F]$, respectively. The ordinary characters
$\chi_i,\theta_i$ are numbered as in the tables of $G,J$ in the
GAP Character Table Library~\cite{GAP,CTblLib}. Brackets around indices denote
a sum of ordinary characters. All modules here are left modules.
Let $Q$ be a line of $P$ and let $E_Q$ be its stabiliser in $E$.
As shown below, in a basis of eigenvectors on $Q$ and a
complement $R$, $E_Q=\langle zI\rangle\times\langle s\rangle$,
where $z=2\in\mathbb{F}_5^\times$ and $s=\operatorname{diag}(1,-1)$.
Write $\lambda$ for the character on $R$, with
$\lambda(zI)=z$ and $\lambda(s)=-1$.
Let $H_0=C_2\times\mathrm{Fi}_{22}$ be the inverse image in $G$
of the copy of $\mathrm{Fi}_{22}$ over which the double cover splits,
and let $\epsilon$ be its nontrivial linear character.

\begin{Appcoverbtheorem}
Let $H$ be the functor from the stable module category of $B$ to that of $b$ given by the dual of
the bimodule complex $[\mathcal{U}\to\mathcal{T}]$ with the diagonal action constructed below.
Then $H$ induces a stable equivalence of Morita type with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The component of $\Ind_{H_0}^G k_\epsilon$ in $B$ is $W\oplus X$.
The simple module $W$ has character $\chi_{127}^\circ$ and dimension
$2432$. The indecomposable module $X$ has vertex $Q$ and radical
layers $\chi_{128}^\circ,(\chi_{142}-\chi_{128})^\circ,\chi_{128}^\circ$
from the head to the socle.
\item In the stable category of the corner $kK$,
\[
 H(W)\simeq k,\qquad H(X)\simeq\Omega\,\Ind_{Q\rtimes E_Q}^{P\rtimes E} k_\lambda .
\]
The induced module has dimension $30$. The $kN$-modules corresponding
to $k$ and this induced module have dimensions $2$ and $60$, respectively.
\item The induced stable equivalence for the covering blocks sends
the simple modules with Brauer characters $\theta_{190}^\circ,\theta_{191}^\circ$
to the two simple extensions of $H(W)$, with characters $1,\det^2$
on $F$ in the corner $k[P\rtimes F]$, respectively.
\end{enumerate}
\end{Appcoverbtheorem}

\paragraph{The normalisers and the blocks.}
The first group in the list of maximal subgroups of $\mathbb{B}$ in the GAP Character Table Library~\cite{CTblLib}
is $J$. Its central involution $t$ fuses to $2A$ and $|J|=|\Cent_{\mathbb{B}}(t)|$.
By
An and Wilson~\cite[Table~2]{AW04},
for $P$ of type $5A^2$,
\[
 \Cent_{\mathbb{B}}(P)=P\times \mathfrak{S}_5,\qquad
 \Norm_{\mathbb{B}}(P)=(P\rtimes F)\times \mathfrak{S}_5 .
\]
Under the class fusion of this normaliser into $\mathbb{B}$ in
the GAP Character Table Library~\cite{CTblLib}, a transposition of $\mathfrak{S}_5$ belongs to $2A$, and a double
transposition to $2C$. Take the transposition to be $t$ by conjugacy. Then $\Zent(G)=\langle
t\rangle$ and $P$ is a Sylow $5$-subgroup of $J$ contained in $G$.
Thus $N^+=(P\rtimes F)\times \mathfrak{S}_2\times \mathfrak{S}_3$ with
$\mathfrak{S}_2=\langle t\rangle$.

The nontrivial linear character of $J/G$ is nontrivial on $N^+$ by the Frattini argument,
and is trivial on $P$ and $\mathfrak{S}_2$. It is nontrivial on both $F$
and $\mathfrak{S}_3$. Indeed, if it were trivial on one of them, then $N$ would
be the direct product of $P$ extended by a faithful group of
automorphisms of order prime to $5$, the central $\mathfrak{S}_2$, and
either $C_3$ or $\mathfrak{S}_3$. The first factor has just one block since
$P$ is normal and self-centralising there. Thus there would be
three blocks of full defect with nontrivial central character.
But the ordinary table of $G$ gives just two, $78,79$, contrary
to Brauer's first main theorem.

The order of the image of $F$ in $\mathrm{PGL}_2(5)$ divides
$\gcd(96,120)=24$, so $F$ contains the scalars. This image is
$\mathfrak{S}_4$. The group $[F,F]$ maps onto $\mathfrak{A}_4$ modulo scalars and lies in
$\mathrm{SL}_2(5)$, which has just one involution. Hence $[F,F]$ has
order $24$, since its intersection with the scalars has order at
most $2$ and $\mathfrak{A}_4$ does not embed in $\mathrm{SL}_2(5)$.
The determinant is surjective, for otherwise the order of its kernel would be
divisible by $48$, impossible since $|\mathrm{SL}_2(5)|=120$.
Thus $[F,F]$ is the kernel of the determinant on $F$.
Consequently $E=\ker(\det^2)$ and the sign on $N^+$ is
$\det^2\boxtimes1\boxtimes\operatorname{sgn}_3$.

The restrictions of the ordinary characters of blocks $105,106,107$
of $J$ are supported on $78,79,79$, respectively. The last two
blocks are interchanged by the sign. These assertions follow by
taking scalar products of the restrictions with the irreducible
characters of $G$ and multiplying the characters of $J$ by $\theta_2$.
By compatibility of Brauer
correspondence with twisting, the correspondent of $105$ is the
one fixed by the sign among the three blocks of $N^+$ nontrivial on $\mathfrak{S}_2$.
It has character $\beta=\operatorname{sgn}_2\boxtimes\mathrm{std}_3$
on $\mathfrak{S}_2\times \mathfrak{S}_3$. This gives the stated matrix algebra over
$k[P\rtimes F]$. On $\mathfrak{S}_2\times C_3$ the character $\beta$ splits
into two conjugate linear characters. For either, the stabiliser
in $N$ is $K\times \mathfrak{S}_2\times C_3$. Its idempotent gives a corner
isomorphic to $kK$. The two idempotents are orthogonal, are
conjugate in $N$ and sum to the block idempotent of $b$.
Thus $b\cong\operatorname{Mat}_2(kK)$.

For $Q$ of order $5$ in $P$, An and Wilson~\cite[Table~2]{AW04} give
$\Norm_{\mathbb{B}}(Q)=(Q:C_4)\times\mathrm{HS}.2$. Set
$R=P\cap\mathrm{HS}.2$. Then $P=Q\times R$ and the $\mathfrak{S}_5$ above
centralises $R$ and lies in $\mathrm{HS}.2$. Indeed it centralises
$Q$ and has no quotient of order $5$. Since $\Cent_{\mathbb{B}}(P)$ has order $3000$,
$\Cent_{\mathrm{HS}.2}(R)$ has order $600$, fixing the class $5B$.
The subgroup $(R:C_4)\times \mathfrak{S}_5$ in the tables of
$\mathrm{HS}.2$ has order $4|\Cent_{\mathrm{HS}.2}(R)|$,
so it is the full normaliser of $R$.
Indeed $\Cent_{\mathrm{HS}.2}(R)=R\times \mathfrak{S}_5$, and its involutions
generate the factor $\mathfrak{S}_5$. The transpositions of this factor
fuse to $2C$ in $\mathrm{HS}.2$. The central involution of the
subgroup $\mathfrak{S}_8\times C_2$ is also in this class and has centraliser
of order $80640$. Thus
\[
 \Norm_J(Q)=(Q:C_4)\times \mathfrak{S}_8\times C_2,\qquad C_2=\langle t\rangle.
\]
The complement $C_4$ centralises $R$ and $\mathfrak{S}_5$, so lies
in $P\rtimes F$ and has determinant of order $4$ on $P$.
The sign on $\mathfrak{S}_8$ is nontrivial since it is nontrivial on
the $\mathfrak{S}_3$ centralising $t$ in $\mathfrak{S}_5$. In particular
$\Cent_G(Q)=Q\times \mathfrak{A}_8\times C_2$.
The two complements of order $4$ in $\Norm_{\mathbb{B}}(Q)$ and
$\Norm_{\mathrm{HS}.2}(R)$ act on $Q,R$ separately. They give the
whole diagonal subgroup of order $16$ in $F$, which is the
stabiliser of $Q$ since the kernel of projection from triangular
matrices to diagonal matrices is a $5$-group. Intersecting with
the kernel of $\det^2$ gives $E_Q$ as above. Thus $E$ is
transitive on lines, and the scalars make it transitive on
nonzero vectors.

\paragraph{Simple modules of block $78$.}
First determine the characters needed for Appendix~\ref{app:covera}.
The reductions $W=\chi_{127}^\circ$ and $V=\chi_{128}^\circ$ are
simple. Indeed, restriction to $2.F_4(2)$ gives Brauer constituents of
degrees $(52,2380)$ and $(2380,43316)$, respectively.
For $2\times F_4(2)$ the lists are $(1,1105,1326)$ and
$(833,21658,23205)$. For each character the only numbers which are
sums of subsets of both lists of degrees are $0$ and the full degree.

For a projective character $q$ let $q_i$ be the multiplicity
of $\chi_i$. For the induction of a projective cover with column
$j$ from a subgroup $H'$ the multiplicities are
\[
 q_i=\sum_a d_{aj}\langle\chi_i|_{H'},\psi_a\rangle_{H'},
\]
where $\psi_a$ and $d_{aj}$ refer to $H'$. Project to $B$.
Column $91$ of $2.F_4(2)$ and its outer conjugate give
$[140,152,197]$ and $[141,152,197]$. The product
$\chi_{127}\chi_{14}$, with $\chi_{14}$ of defect $0$,
gives $[135,140,141,152]$. Column $97$ of $2\times F_4(2)$
gives $[142,165,166]$. For each of these four characters the
only subsums vanishing on all $5$-singular classes are zero
and the whole sum, as one sees by adding the character values on those classes.
Thus these are projective covers. Denote their simple heads
in order by $A,A',T,D$. These give
$(S_1,S_2,S_3,S_4,S_5,S_6)=(W,V,A,A',T,D)$
in the notation of Appendix~\ref{app:covera}. All six simples are self-dual by
reality of the characters of $W,V$ and of the four projective
characters.

On the ordinary characters of $B$ the outer involution exchanges
$140,141$ and the pairs $154,155$, $177,178$, $186,187$.
Duality exchanges just the last three pairs. These permutations
follow by restriction from $J$ and complex conjugation.
The orbit sums restrict to the $5$-regular classes with rank
$10$ by Gaussian elimination. They span the space fixed by both
involutions, since the ordinary restrictions span all Brauer
characters over $\mathbb{C}$. The product of the involutions
has a negative eigenspace of dimension at most $1$ on this
space of all Brauer characters. It exchanges $A,A'$ and
therefore fixes every other simple. By reciprocity for their
projective covers,
\[
 C_0=\chi_{140}^\circ-A=\chi_{141}^\circ-A'
\]
is a Brauer character fixed by both involutions.

Use the following two lists of columns of the decomposition
matrices of subgroups. Each list gives eight induced projective characters.
\[
\begin{array}{c|ccc}
 &2.F_4(2)&2\times F_4(2)&2.\mathrm{Fi}_{22}\\ \hline
 1&91&89,95,97,98,100,120,121&-\\
 2&91,93&88,98,109,113,120&74
\end{array}
\]
For either list the matrix with entries $\sum_{i\in O}q_i$,
with $q$ running over the list and $O$ over the twelve ordinary
orbits, has rank $8$ by the formula for $q_i$. Thus in the fixed space
of dimension $10$ the common kernel of the eight linear forms
given by pairing with the projectives has dimension $2$.
In the first list $q_{127}=q_{135}=\min(q_{140},q_{141})=0$.
Thus positivity gives zero on $T$ and $C_0$ as well. The two
characters $W,\chi_{135}^\circ$ span this kernel since their
pairings with the cover of $T$ are $0,1$. In the second list
$q_{128}=q_{142}=0$, so $D$ belongs to the kernel, spanned by
$V,\chi_{142}^\circ$ by the same argument with the cover of $D$.
Pairing with the covers of $T,D$ now gives
\[
 \chi_{135}^\circ=T+\delta W,\qquad C_0=T+\gamma W,\qquad
 \chi_{142}^\circ=D+mV .
\]
The multiplicities are nonnegative integers. Column $86$ of
$2\times F_4(2)$ has $q_{127}=q_{135}=q_{140}=1$, and column
$88$ of $2.F_4(2)$ has $(q_{128},q_{142})=(1,2)$. Hence
$\delta,\gamma\leq1$ and $m\leq2$.

\paragraph{The summands induced from $H_0$.}
The component of $\Ind_{H_0}^G k_\epsilon$ in $B$ is a
$5$-permutation module whose lift has character $[127,128,142]$,
by induction of character $66$ of $H_0$. A lattice for $\chi_{127}$
maps nontrivially to and from this lift over the
fraction field. Scaling each map to have nonzero reduction
gives an inclusion and a surjection for $W$. Since $W$ occurs
only once, it splits off. Denote the complement by $X$.

Choose $P$ in $H_0$. Its normaliser there has order $4800$ by
the table of the Sylow normaliser of $\mathrm{Fi}_{22}$.
Thus there are $|N|/4800=3$ fixed cosets under $P$, by Sylow
conjugacy in $H_0$. Since the dimension of a $5$-permutation
module is congruent modulo $5$ to that of its Brauer quotient
at $P$, $\dim W(P)=2$ and $X(P)=0$.
Each of $128,142$ has degree prime to $5$. A decomposition of
$X$ would separate them in the lifts to $5$-permutation lattices,
which is impossible by the same congruence. Thus $X$ is
indecomposable. Its value at a generator of $Q$ is $21+49=70$,
so it has vertex $Q$. It is self-dual, since the inducing
module is self-dual and $W$ is self-dual. The case $m=0$
would give just two distinct self-dual composition factors,
contrary to indecomposability. For $m=1,2$ the only possible
head and socle are both $V$, since in a nonsimple indecomposable
they have disjoint occurrences among the composition factors.
The case $m=2$ will be excluded using the extensions to $J$.

For the Brauer quotients at $Q$ and $P$,
\[
 W(Q)|_{\mathfrak{A}_8}=S_7,\qquad X(Q)|_{\mathfrak{A}_8}=P_{21},\qquad
 \dim W(P)=2,\qquad X(P)=0 .
\]
Here $S_7$ denotes the simple module of degree $7$ in the indicated
block of $\mathfrak{A}_8$, and $P_{21}$ the projective cover of the simple of
degree $21$ in that block. The central sign is suppressed.
To compute the quotients, first
induce $W$ and $X$ to $J$. The first induction splits into the
simple modules with lifts $190,191$ by Clifford theory, since
both characters restrict to $\chi_{127}$ and differ on $5$-regular
classes. The second has ordinary character $[192,193,217,218]$.

Let $H_1=\mathfrak{S}_8\times C_2$ and $Q=\langle x\rangle$.
For $5$-regular $u\in H_1$, the value at $xu$ of the character
of a $5$-permutation lattice is the Brauer character value of
the quotient at $Q$ evaluated at $u$. In the order of the
Brauer characters $6,8,22,24$ of $H_1$, of degrees $7,7,21,21$
in block $6$, the coefficients are
\[
\begin{array}{c|rrrrrr}
 i&190&191&192&193&217&218\\ \hline
 \theta_i(x\,\cdot)&e_1&e_2&e_4&e_3&(0,1,1,1)&(1,0,1,1)
\end{array}
\]
where $e_j$ is the $j$th unit vector. All other coefficients
are $0$. For the class calculation one can first take the
images of $(x,u)$ in $\mathbb{B}$ through
$(Q:C_4)\times\mathrm{HS}.2$. Among the inverse images in $J$ take
the classes of order $5|u|$ and centraliser order $5|\Cent_{H_1}(u)|$,
since an element centralising $xu$ centralises $x$. Remove a
class if translation by $t$ or a power map for
$2,3,7,11,13,17,19,23,29$ does not give a possible class for
the corresponding element of $H_1$. In using powers, $x$ may
be replaced by any generator by the external $C_4$. Repeating
these exclusions three times leaves one class for each of the $38$ $5$-regular
classes of $H_1$. Expansion of the resulting functions in the
Brauer table gives the coefficients above.

The first two simples restrict to the simple of dimension $7$
on $\mathfrak{A}_8$, the other two to the simple of dimension $21$ in
the same block. The first is the deleted permutation module on
eight letters, with central sign. Its further quotient at a
$5$-cycle has dimension $3-1=2$. This also shows that block $6$
is the block at $Q$ for $105$. Indeed its idempotent acts on
the nonzero quotient of $190$ at $P$, and the maximal pairs
over $Q$ are conjugate by $\Norm_J(Q)$, which fixes the idempotent.
The restriction gives the block at $Q$ for $78$, since the
two choices of nontrivial $C_3$-character at $P$ are conjugate
already in $\Norm_{\mathfrak{A}_8}(R)$.

The last four columns sum to the characters of the projective
covers of the third and fourth simples of $H_1$, by the Cartan
matrix
\[
 \begin{pmatrix}2&0&1&0\\0&2&0&1\\1&0&2&1\\0&1&1&2\end{pmatrix}.
\]
The quotient of $\Ind_G^J X$ at $Q$ is projective over
$\Norm_J(Q)/Q=C_4\times H_1$ since $X$ has vertex $Q$. Its
restriction to $H_1$ therefore splits as these two covers.
Every indecomposable projective for the direct product restricts
to one indecomposable projective. By Brou\'e~\cite[Theorem~3.2 and~(3.4)]{Broue85},
$\Ind_G^J X$ splits, and restriction to $G$ gives $X$ and its
outer conjugate. Each summand restricts to one of these by
Krull--Schmidt. The restriction of each summand is invariant
under $J$, so the conjugate is isomorphic to $X$.
Restriction of either cover to $\mathfrak{A}_8$ gives $P_{21}$ by
adjunction against the two extensions. This proves the formulas
for $W(Q)$ and $X(Q)$.

\paragraph{A single equivariant bimodule.}
The construction gives a complex $[\mathcal{U}\to\mathcal{T}]$ in degrees
$-1,0$, with $\mathcal{T}=BkG b$ in the direction from the
normaliser to the group. Its dual induces $H$.
The group acting on the terms is
$\mathcal{D}=\{(x,y)\in J\times N^+:xG=yG\}$.
The action on the differential is defined as follows.
Choose corresponding maximal pairs at $P$, with subpairs at $Q$
having block idempotents $e_Q,f_Q$ for the respective centralisers.
Let $L$ be the stabiliser of $(\Delta Q,e_Q,f_Q)$ in $\mathcal{D}$ and set
$C=\Cent_G(Q)\times \Cent_N(Q)$. Then $C\lhd L$ and $|L:C|$ divides
$2|\operatorname{Aut}(Q)|=8$, by the actions on $Q$ and on the
cosets of $G$ in $J$. For $(x,y)\in L$,
$xy^{-1}\in \Cent_G(Q)$. Thus $Y=e_Q k\Cent_G(Q)f_Q$ has the action
$u\mapsto xuy^{-1}$, with $\Delta Q$ in the kernel of this $L$-action.

Use bars for passage to the quotient by $Q\times Q$ and for
the corresponding images of the blocks and of $Y$. The two
quotient blocks have cyclic defect group $P/Q$, and $\Cent_N(Q)/Q$ is its
normaliser in $\Cent_G(Q)/Q$. As a $k\bar C$-module, $\bar Y$ is the
sum of the indecomposable Green correspondent $M_0$ and a
projective module $U_0$. These summands can be chosen to be
$\bar L$-stable. Indeed the projection onto the nonprojective
summand modulo the radical of $\End_{k\bar C}(\bar Y)$ is a
central idempotent fixed by $\bar L$. Average a lift over
$\bar L/\bar C$ and lift the idempotent in the fixed algebra
through the nilpotent kernel.

Take a projective cover of $M_0$ over $k\bar L$. Its restriction
is a projective cover over $k\bar C$ by~\eqref{eq:crossedrad}. By
Rouquier~\cite[Section~10.3.4 and Theorem~10.3]{Rouquier} and
Kessar and Linckelmann~\cite[Section~7, proof of Theorem~1.10]{KL}, the
summands in Rouquier's complex are determined by the heads
and socles of the Green correspondents and the distances in
the Brauer tree from the exceptional vertex. Here the
exceptional multiplicity is
$2$ and the two simple modules on the group side have distinct
dimensions $7$ and $21$. Thus the selected summands form a
union of orbits of isomorphism classes under $\bar L$. Their
tops are pairwise nonisomorphic. As for $\bar Y$, the projection
onto this part of the cover can be lifted in the fixed algebra.
Restrict the map onto $M_0$ to this summand and add the identity
on $U_0$. The resulting $\bar L$-map $\bar V\to\bar Y$ has
projective source over $k\bar L$, since projectivity on
$\bar C$ suffices at this index.

Choose a projective lift $\mathcal{V}$ of $\bar V$ over $k[L/\Delta Q]$
and a lift of the map as specified below.
This is possible by idempotent lifting since
$(Q\times Q)/\Delta Q$ is a normal $5$-subgroup of $L/\Delta Q$.
Projectivity lifts the map along $Y\to\bar Y$. Compose with
$Y\to\mathcal{T}$, $u\mapsto B u b$, and use adjunction to obtain
\[
 d\colon \mathcal{U}
 = B\bigl(\operatorname{Ind}_L^{\mathcal{D}}\mathcal{V}\bigr)b
 \longrightarrow\mathcal{T} .
\]
Here take the $(B,b)$-summand of the induced bimodule, since
the map is zero on the other block summands. The projection
commutes with the $\mathcal{D}$-action.
There is just one orbit of lines, since $|E:E_Q|=6$. By
conjugacy of maximal pairs each coset of $G$ in $J$ has a
representative normalising the chosen maximal pair. By
transitivity it may also be chosen to fix $Q$. Its diagonal
belongs to $L$, hence $\mathcal{D}=(G\times N)L$. By Mackey's formula
the restriction of $d$ to $G\times N$ is the $(B,b)$-component of
the map induced from $L\cap(G\times N)$ in
Linckelmann~\cite[proof of Theorem~A.2]{Linck09}. As in that proof,
the source idempotents for the corresponding maximal pairs have
equal Brauer images. Indeed $\Cent_G(P)=\Cent_N(P)=P\times \mathfrak{S}_2\times C_3$
is abelian, so each of its blocks has only one nonzero idempotent.
The two fusion systems coincide since $P$ is abelian. The terms are therefore sums of the bimodule
summands required in~\cite[Theorem~A.1]{Linck09}, a property
preserved on taking the $(B,b)$-summand.
To apply this construction over $k$, lift the $5$-permutation modules
and their maps to $W(k)$ and reduce the resulting stable equivalence modulo $5$. Indeed the two
local centralisers split off $Q$, so take the regular
$kQ$-bimodule tensored with the cyclic complex, with $(x,y)\in L$ acting
on the regular factor by the left and right components in
$Q:C_4$ via $u\mapsto x_0uy_0^{-1}$. The two components
$x_0,y_0$ have the same image modulo $Q$. This tensor product gives a lift
$\mathcal{V}$ and its map,
since the restriction to $C/\Delta Q$ of the lifted source
is projective and $|L:C|$ is prime to $5$. For the complex of the
blocks of cyclic defect lift the selected summands of the
projective cover and the map onto $M_0$.
The choices of idempotents and of equivariant homomorphisms
lift since the index $|L:C|$ is a unit and the source of the
cover is projective. The lifted local complex is again a Rickard complex,
since the cones of the adjunction maps are contractible on
reduction and homomorphisms between $5$-permutation modules lift.
In detail a lifted contracting homotopy has $dh+hd$ invertible
by reduction, and composition with its inverse gives a contracting
homotopy. Tensor products here are direct summands of permutation
lattices by the formula for the tensor product of bisets. This proves the assertion
about the action on the complex. The projection onto the two blocks
does not change the complexes $e_Q X(\Delta Q)f_Q$ of
\cite[Theorem~A.1]{Linck09}, where $X$ there denotes the bimodule
complex, since $\Br_Q(B)e_Q=e_Q$ and $\Br_Q(b)f_Q=f_Q$.
The same holds at $P$.
The following bimodule induces the equivalence. Its construction applies to the covering blocks.
Let $I$ be the component of $\Hom_k(k\mathcal{D},\mathcal{U})$
cut out by the two block idempotents of $G,N$, with
$(s f)(a)=f(as)$, and let $\iota(u)(a)=au$. Set
\[
 M=(\mathcal{T}\oplus I)/\{(d(u),\iota(u)):u\in\mathcal{U}\}.
\]
The inclusion is $\mathcal{D}$-linear. The module $I$ is
injective-projective over $k\mathcal{D}$ and projective on
restriction to $G\times N$. Since $\mathcal{U}$ is injective
on each side, the defining inclusion splits on each side and
$M$ is projective on each side. The projection from
$[\mathcal{U}\to\mathcal{T}\oplus I]$ to
$[\mathcal{U}\to\mathcal{T}]$ has perfect cone over the
bimodule algebra, and the source complex resolves $M$.
Consequently $M$ is isomorphic to the given complex in the
singularity category of bimodules. Tensoring with any term
of the inverse complex, projective on each side, preserves
perfect complexes of bimodules.
The two adjunction identities therefore give the regular block bimodules
modulo projective bimodules for $M\otimes M^\vee$ in both orders.
Since the enveloping algebras are symmetric, these are isomorphisms in their stable module categories. Krull--Schmidt gives precisely the regular
bimodule plus a projective in both cases. Thus $H$ is induced
by $M^\vee$.

Inducing from $\mathcal{D}$ to $J\times N^+$ gives a stable
equivalence of Morita type for the covering blocks. Indeed
both covering idempotents are the original ones by uniqueness.
A transposition in the factor $\mathfrak{S}_3$ gives a common complement
of order $2$ in $J$ and $N^+$. The induced bimodule is
$M\otimes kC_2$ with the left involution acting diagonally
and the right one by translation, and the right action of
$b$ twisted in the second component. Tensoring with its dual
over the covering block gives the induction of
$M\otimes_b M^\vee$ with the diagonal action, by moving the
middle group element across the tensor sign. The adjunction
map from the regular bimodule is equivariant and is a stable
isomorphism before induction. Its cone stays perfect after
induction since projectivity can be detected on the subgroup
of index $2$. This proves the first tensor identity for the
covering blocks, and the reverse tensor product gives the
other one. The induced equivalence commutes with twisting by
the sign, by multiplication by the sign on the two components.

\paragraph{The Brauer tree of the block of $\mathfrak{A}_8$.}
For $Q=\langle x\rangle$, $\Cent_G(Q)=C_2\times Q\times \mathfrak{A}_8$.
After removing the central factors the block of $\mathfrak{A}_8$ with cyclic defect group has simple modules of degrees $7,21$ and Cartan matrix
$\left(\begin{smallmatrix}2&1\\1&3\end{smallmatrix}\right)$,
and its correspondent is Morita equivalent to the block of
$C_5:C_2$ with Cartan matrix
$\left(\begin{smallmatrix}3&2\\2&3\end{smallmatrix}\right)$.
Indeed $\Norm_{\mathfrak{A}_8}(R)$ is the subgroup of even permutations in
$(R:C_4)\times \mathfrak{S}_3$. For either nontrivial character of $C_3$
its stabiliser is $(R:C_2)\times C_3$, of index $2$. This
gives a matrix algebra of size $2$ over $k[R:C_2]$.
Distinct Sylow $5$-subgroups of $\mathfrak{A}_8$ intersect trivially.
Thus restriction to the normaliser gives the Green
correspondent and projectives, by Green correspondence.
The nonprojective summands have lengths $1,3$, respectively,
since their dimensions are twice the lengths and congruent
to $7,21$ modulo $5$. Write $L_0$ for the first simple
image and $L_1$ for the other normaliser simple. The second
image has head and socle $L_1$. Indeed a simple head or socle
$L_0$ would give a nonzero morphism in the stable category to or from $L_0$, contrary to
the vanishing of the maps between the two distinct simple modules.
By Linckelmann~\cite[Theorem~2.1(ii)]{hfLinck}, the indecomposable
bimodule $M_0$ gives these indecomposable representatives.

Use the notation $\rho,\delta,I_1$ of
Kessar and Linckelmann~\cite[proof of Theorem~1.10]{KL}.
The Green correspondent of $L_0$ is $S_7$, so $\rho$ fixes
the edge for the module of dimension $7$ and hence both edges. Thus its two orbits of size $1$
are the end vertices. The exceptional end is incident with the
edge for the module of dimension $21$. The distances from this end give $I_1=\{21\}$.
After cancelling the identity on the projective summand $U_0$,
the selected projective term of the dual complex vanishes on
$S_7$. The image is $L_0$ in degree $0$.
On projectives the two images have coordinates
$(1,-1),(0,-1)$. Indeed pairing against $L_0$ gives the
first coordinates $1,0$. For the second coordinates $a,b$
the Cartan form gives $3+4a+3a^2=2$, $3b^2=3$ and
$(2+3a)b=1$, forcing $a=b=-1$. In the two-term image of
$P_{21}$ only
the cover of $L_1$ can occur in degree $+1$, and its term in degree $0$
also consists solely of copies of that cover by these coordinates. A
minimal two-term presilting complex has no common indecomposable
projective in both terms. An identity between copies gives a
chain map in degree $1$ which cannot be null-homotopic modulo the
radical. It follows that $P_{21}$ becomes the projective cover
of $L_1$ in degree $+1$.

\paragraph{Recovering the module from its Brauer quotients.}
For $Z'=W$ or $X$ take the Brauer construction at a line
on the terms of the complex representing $H(Z')$.
Use~\eqref{eq:fixedtensor} with $J_2=G$ and $J_3=1$.
Compare the proofs of Linckelmann~\cite[Theorems~9.2 and~A.1]{Linck09}.

For the term in degree $0$ the embeddings occurring this way are conjugate
to the inclusion. The same holds for the term induced from the line, since the
bisets are induced from diagonal subgroups and fusion between
lines in $P$ is realised by the normaliser. There is consequently
one summand up to the middle group action. At $\Cent_N(Q)$ it is the
local complex above applied to $Z'(Q)$. The idempotents
at $Q$ are invariant under the line normalisers, so no other
conjugate block contributes there. At $P$ the induced term
vanishes and the two block idempotents have the same Brauer
image. This gives $Z'(P)$ in degree $0$.

The cancellation at $Q$ proceeds as follows. Since $P$ is
normal in $N$, the indecomposable $5$-permutation modules with
vertex $P$ are exactly the inflated simples of $N/P$. Their
Brauer quotients at $P$ distinguish them. For $W$ there is one
such module $L=W(P)$ of dimension $2$ in degree $0$, and for
$X$ there are none. Every other nonprojective summand has
vertex of order $5$.
Take a minimal complex of $5$-permutation modules. By
Broué~\cite[Theorem~3.2 and~(3.4)]{Broue85}, the Brauer construction at $Q$ gives a bijection
between isomorphism classes of indecomposable summands of
vertex $Q$ and of indecomposable projectives of $\Norm_N(Q)/Q$.
A component giving an isomorphism between two such projectives
must be an isomorphism already. Indeed the original summands
are isomorphic by the bijection, and a nonunit in their local
endomorphism ring is nilpotent. The centraliser $\Cent_N(Q)$ has
index $4$ in $\Norm_N(Q)$. A minimal complex of projectives over
the latter quotient cannot acquire a nonzero contractible
summand on restriction. Restriction preserves the radical between
projective modules for a normal subgroup of index prime to $5$
because the radical of the group algebra of the normaliser is generated by that of the centraliser. Equivalently split the bounded complex over the normaliser
first. It is a direct summand of the induction of its
restriction by separability. For $W$ the restriction is homotopy
equivalent to a simple module in degree $0$ on which $P$ is trivial,
and induction back preserves trivial $P$-action. For $X$ the
restriction is homotopy equivalent to a projective module in degree $+1$. Taking summands
over the normaliser preserves these respective properties. In the first case
the summand with vertex $P$ accounts for the entire term at $Q$, of dimension $2$. It is indecomposable there, since the two nontrivial
$C_3$-characters in its restriction are exchanged in $\Cent_N(Q)$
by a transposition in $\mathfrak{S}_3$ paired with a generator of the
complement of order $4$ acting on $R$. No
differential between this module and a projective over $\Norm_N(Q)/Q$ can be an
isomorphism. In the second case one summand with vertex $Q$ remains
in degree $+1$, since on restriction the surviving projective
is indecomposable. Denote this summand by $Y$. Thus modulo
projectives the answers are $L$ and $Y[-1]=\Omega Y$, respectively.

Consider the summand $Y$ in the corner $kK$ and
write $E_Q=\langle zI,s\rangle$. For a linear
character $\nu$ of $E_Q$, the projective cover of $\nu$ over
$k[(P/Q):E_Q]$ is $k[P/Q]\otimes \nu$.
The induced module $Y_\nu=\Ind_{Q:E_Q}^{P:E}\nu$
has one copy of $k[P/Q']$ in its restriction to $P$ for
each of the six lines $Q'$. Its Brauer quotient at $Q$ is
the projective cover of $\nu$ described above. There are no free summands
on restriction to $P$, so it is indecomposable by
\cite[Theorem~3.2 and~(3.4)]{Broue85}. This gives all the indecomposable
$5$-permutation modules in the corner with vertex $Q$.
Since the cover of $S_{21}$ goes to the other indecomposable
projective of the cyclic block, $\nu(s)=-1$ relative to the
character of $W(P)$.

\paragraph{The extensions of $W$ and $X$.}
Restriction of the stable equivalence for $J$ to $G$ gives the
one just computed. Restriction of a nonprojective indecomposable
summand has no projective summand, by Clifford theory for a normal
subgroup of index prime to the characteristic. Now distinguish
the extensions by their Brauer quotients.

The component in block $105$ of $\operatorname{Ind}_{H_0}^J\epsilon$ is the
sum of the two extensions of each of $W,X$. Since $H_0$ has one
conjugacy class of subgroups of order $5$, the $Q$-fixed cosets
form one $\Norm_J(Q)$-orbit. The subgroup $(Q:C_4)\times \mathfrak{S}_5$
in the table of $\mathrm{Fi}_{22}$ attains the normaliser bound
$4|\Cent_{\mathrm{Fi}_{22}}(Q)|=2400$. Thus the coset stabiliser is
$\Norm_{H_0}(Q)=C_2\times(Q:C_4)\times \mathfrak{S}_5$. The
Brauer quotient can be computed by inducing the restriction of $\epsilon$
between the two normalisers modulo $Q$, then projecting onto
block $6$ of $\mathfrak{S}_8\times C_2$.

Compute the induction between the two normalisers explicitly, since
restriction to the centraliser alone loses the character on
the external $C_4$. The $\mathfrak{S}_5$ embeds in $\mathfrak{A}_8$ under projection,
since it centralises $Q$ and lies in $G$. The only faithful
transitive actions of $\mathfrak{S}_5$ of degree at most $8$ have degrees
$5,6$. Indeed their stabilisers have index at least $5$ and
at most $8$, and index $8$ is impossible since a group of
order $15$ would have an element of order $15$. For index $5$
the action is natural by the automorphisms of $\mathfrak{S}_5$. A subgroup
of order $20$ normalises its Sylow $5$-subgroup, giving the
action of degree $6$. Both actions contain odd permutations,
so the orbits in degree $8$ have lengths $5,2,1$ or $6,2$.
For each action the point stabiliser on the faithful orbit
is self-normalising in $\mathfrak{S}_5$. Thus the only elements of $\mathfrak{S}_8$
centralising $\mathfrak{S}_5$ are the identity and the transposition on
the orbit of length $2$. For the generator of the complement in
$\Norm_{H_0}(Q)$ consider both images in $\mathfrak{S}_8$ and both possible
generators acting on $Q$. Also consider both maps to
$\langle t\rangle$ on each of the factors $C_4$ and $\mathfrak{S}_5$. For each
choice compute the images of the classes of $(Q:C_4)\times \mathfrak{S}_5$
in $\mathbb{B}$ through $H_0$ and through $\Norm_{\mathbb{B}}(Q)$.
Equality of the two fusions leaves just the action with orbits $6,2$,
the transposition on the last orbit as complement image and
both central components nontrivial. Either choice of generator on
$Q$ gives the same multiplicities below.

Index the characters of the external $C_4$ by powers of its
action on $Q$. For its generator $c$, the component of weight
$i$ of a Brauer character $\psi$ is given at a $5$-regular
element $u$ of $\mathfrak{S}_8\times C_2$ by
$\tfrac14\sum_{j=0}^3\zeta^{-ij}\psi(c^ju)$, where $\zeta$ is the
lift of the eigenvalue of $c$. In the basis of classes of the four simple modules
of block $6$ this gives, in order,
\[
 (1,1,1,2),\qquad 0,\qquad (1,1,2,1),\qquad 0 .
\]
Write $P_i$ for the projective cover of the $i$th simple of
$H_1$ in the order above. Each extension of $X$ has one ordinary
constituent above $128$ and one above $142$, by restriction of
the lifts to $5$-permutation lattices. The pairs $[192,218]$ and $[193,217]$
give projective coefficients $(1,-1,-1,2)$ and $(-1,1,2,-1)$
on multiplying their sections by the inverse Cartan matrix.
Hence the extensions $X_+,X_-$ have characters $[192,217]$ and
$[193,218]$, with quotients $P_4,P_3$ on $H_1$. The only
partition of these covers and the first two simples giving the
two nonzero components has the first simple and $P_4$ at weight $0$
and the second simple and $P_3$ at weight $2$.
Thus the Brauer quotients at $Q$ of $\theta_{190}^\circ,X_+$ have weight $0$
and those of $\theta_{191}^\circ,X_-$ have weight $2$.

Next, the claim is that $m=1$. The extensions $V_+,V_-$ of $V$ have
Brauer characters $\theta_{192}^\circ,\theta_{193}^\circ$ and are
distinct by their values on the $5$-regular classes. Both are
self-dual. The projective character $\theta_{57}\theta_{193}$
has multiplicities $(0,1,0,7)$ at $192,193,217,218$,
respectively, by scalar products. The first factor has defect
$0$. Thus $V_-$ does not occur in $X_+$. As the latter is
self-dual by the distinct real characters of the two extensions,
its head and socle are $V_+$. If $m=2$, then the radical
modulo the socle has distinct self-dual factors $V_+$ and an
extension of $D$, and is therefore semisimple. Every simple
quotient of a self-dual module with distinct self-dual factors
splits off by multiplicity $1$. Factoring $X_+$ by its socle
and the other middle factor would now give a nonsplit extension
of $V_+$ by itself, since the head is simple.

In fact $\Ext^1_J(V_+,V_+)=0$. The principal block component
of $\theta_{192}^2$ is $\theta_1+\theta_7$. Its restriction
to $G$ is $\chi_1+\chi_4$. On $2.F_4(2)$ the reduction of
$\chi_4$ has constituents $2,8,15,19,25$ in the Brauer table,
with multiplicities $2,1,1,1,1$, by restriction. None occurs in the projective cover of the trivial
module, whose composition factors have indices $1,6,7,32$. Thus the
first cohomology of this subgroup with these factors vanishes,
as it does with the trivial module by perfectness. The index
in $J$ is prime to $5$, so restriction is injective on first
cohomology since corestriction after restriction multiplies by the index. Applying this to the principal block
component of $\End_k(V_+)$ proves the vanishing, since the
other blocks have zero cohomology. This excludes $m=2$ and
proves the radical layers of $X$.

The Brauer quotient of $\theta_{190}^\circ$ at $P$ has dimension
$2$ and is the tensor product of $\beta$ with a real linear
character of $F$. By transitivity of Brauer quotients the external
$C_4$ acts trivially there. Since it maps onto the abelianisation
of $F$, this linear character is trivial. The terms
induced from $Q$ vanish at $P$. Thus the images of the two
extensions of $W$ have characters $1,\det^2$ on $F$ in this order,
and both restrict trivially to $E$. This also determines the
$F$-character at $P$ for character $44$ in block $8$ of $\mathbb{B}$. Indeed the
induction of $\theta_{190}$ from $J$ to $\mathbb{B}$ has just this constituent
in the block. The $P$-fixed cosets form one orbit since $P$ is
a Sylow $5$-subgroup of $J$. The character $(2,2,1)$ of $\mathfrak{S}_5$ contains $\beta$
once on restriction to $\mathfrak{S}_2\times \mathfrak{S}_3$ by the Pieri rule, and
induction leaves the $F$-factor unchanged. For the choice of
$(2,2,1)$ see Appendix~\ref{app:coverd}.

Next compute the equivalence for the covering block of cyclic defect.
After removing the factor $\mathrm{std}_3$ of the normaliser
of $R$ in $\mathfrak{S}_8$ and the central sign, index the characters of
the cyclic complement by $0,1,2,3$ in powers of its action on $R$.
The first two Green correspondents are simples $0,2$, by the
deleted permutation module and its sign twist. The other two
have length $3$ by restriction to $\mathfrak{A}_8$ and its normaliser.
In the algebra of $R:C_4$ successive radical layers add $1$
to the index, since the augmentation quotient in degree $1$
has the natural character. The heads are therefore $a,4-a$
for $a=1$ or $3$, since neither $0$ nor $2$ can be a head
and the two images differ by the sign. Write $D_a$ for the matrix
whose rows give the multiplicities of the composition factors of these images,
$C$ for the Cartan matrix of block $6$ and $C_\star=I+\mathbf{1}$
for the Cartan matrix of its Brauer correspondent, where
$\mathbf{1}$ has all entries $1$. Let $M_1$ be the unique
nonprojective indecomposable summand of the restriction bimodule
between these blocks. Its matrix on projective modules is
$C D_a C_\star^{-1}$ and has nonnegative entries.
For $a=3$ the image of the first projective has coordinates $(2,0,-1,0)$, so the coefficient
of the character indexed by $2$ is negative. Hence $a=1$.
For this choice the images of the four projectives under the functor given by $M_1$ have coordinates
$(1,0,0,0)$, $(0,0,1,0)$, $(0,1,0,1)$, $(0,1,0,1)$.
Indeed $C_\star^{-1}=I-\tfrac15\mathbf1$. If the image of a
projective under this functor has composition multiplicities $v$,
then its projective coordinates are $v-\tfrac15v\mathbf{1}$.

To compare the two complexes, apply the Brauer construction
at $\Delta Q$ to the induced bimodule complex. The representatives
$1$ and a transposition of $\mathfrak{S}_3$ on one side both centralise
$Q$. Thus on factoring out $Q$ on both sides the complex
is induced from the diagonal extension of the complex for
$\mathfrak{A}_8$ and $\Norm_{\mathfrak{A}_8}(R)$ to the direct product of $\mathfrak{S}_8$ and
$\Norm_{\mathfrak{S}_8}(R)$, with the central signs understood. Its term in
degree $0$ is the component of the restriction bimodule in these
blocks, by multiplication. The summand $M_0$ for the covered blocks
is invariant under the diagonal action. The projective summands are included
with their identity differentials. On restriction to the direct product for
the covered blocks the two nonprojective summands of the restriction
bimodule are $M_0$ and its translate by an outer element on one side.
Both have to occur in the restriction of $M_1$. Indeed this restriction has
a nonprojective summand by separability. The restriction of $M_1$
is a summand of the restriction of the whole bimodule and is invariant up to isomorphism
under the direct product for the covering blocks. The two
nonprojective summands are exchanged. To distinguish them take the
Brauer quotient at $\Delta R$, where $R$ is generated by a
$5$-cycle. Suppress the common central factors. The two centralisers for the covered blocks are $R\times C_3$, with the two nontrivial
characters of $C_3$ determining the two corresponding blocks of the centraliser.
Write $d_1,d_2$ for their idempotents. On the regular bimodule of the
centraliser, left multiplication by $d_i$ followed by right multiplication
by $d_j$ is nonzero exactly when $i=j$. For the translate take a
transposition on the three remaining letters. It centralises $R$
and inverts $C_3$, so the composite is nonzero exactly when $i\ne j$.
Projective bimodules have zero Brauer quotient at
$\Delta R$. This distinguishes $M_0$ and its translate.
In fact $\Norm_{\mathfrak{A}_8}(R)$ already induces the full group of
automorphisms of $R$, since a $4$-cycle realising a generator
can be multiplied by this transposition.

There is no additional projective summand on restriction.
Indeed $M_1$ splits off the induction of its restriction.
By indecomposability it splits off the induction
of one nonprojective summand, whose induction restricts to a
sum of conjugates. On both pieces the selected cover terms
are those over the simple module of the covered block indexed by $21$. The entire selection
is preserved under the translation, and formation of the cover
commutes with restriction since the radical of the coprime
extension is generated by the radical of the subgroup algebra.

In the Brauer tree of the covering block with four edges,
$\rho$ fixes the edges of both simples of dimension $7$ by
their simple Green correspondents. The tree with successive
edges $1,3,4,2$ then gives $\rho=(3\,4)$, since the
$\rho$-orbits form one part of its bipartition.
The selected terms are thus indexed by $3,4$, the same selection
obtained by taking the central vertex of this tree as root.
Subtracting the contributions from the projective cover
in \cite[Section~7, proof of Theorem~1.10]{KL}, namely
$C_{i,\rho(j)}P_{\delta(j)}$ for $j=3,4$, from the matrix for $M_1$
gives, in the order $0,1,2,3$,
\[
 \begin{pmatrix}1&0&0&-1\\0&-1&1&0\\0&0&0&-1\\0&-1&0&0\end{pmatrix}.
\]
In particular $P_4$ goes to projective $1$ in degree $+1$ and
$P_3$ to projective $3$ in that degree. Concentration also follows
by restriction to the result already proved for the covered
block. On factoring out $Q$ the diagonal external $C_4$
acts trivially on the two groups in the cyclic equivalence.
It acts trivially on the restriction bimodule as well, and
hence on the selected projective cover by minimality, since
every other weight would have zero image. Thus for $X_+$
the relative weights are $0,1$ on the two coordinate
complements acting on $Q,R$, respectively. On choosing the
generators acting by $z$, their product is $zI$ and the
square of the second is $s$. This proves $\nu=\lambda$.

\paragraph{The two other linear characters.}
Let $U$ be the component in block $8$ of the permutation module
on $\mathbb{B}/\mathrm{Fi}_{23}$. By scalar products of the
restricted ordinary characters with the trivial character of
$\mathrm{Fi}_{23}$, its lift has character $27$. In particular
$U$ is indecomposable. The component of its restriction to
$J$ in block $105$ has ordinary character
\[
 [193,206,207,216,218,218,258,260].
\]
The degree of this component is $29\,382\,275\,584$, congruent to $4$ modulo $5$, so its Brauer quotient at $P$
is nonzero. Since block $8$ has defect $2$, the vertex of
$U$ is $P$. By Brou\'e~\cite[Theorem~3.2 and~(3.4)]{Broue85}, $U(P)$ is indecomposable
projective over $k[F\times \mathfrak{S}_5]$. The $\mathfrak{S}_5$ factor has defect
$0$ since $\Br_P$ of the block has defect $0$ modulo $P$.
Both possible characters, $(3,2)$ and $(2,2,1)$, contain
$\beta$ once on restriction to $\mathfrak{S}_2\times \mathfrak{S}_3$ by the Pieri rule.

Write $\varphi$ for the irreducible character of the $F$ factor.
Projection to block $105$ at $P$ therefore gives
$\varphi\boxtimes\beta$, of degree $4$ modulo $5$. Hence
$\varphi(1)=2$ since the degrees for $F$ are at most $4$.
The permutation pairing restricts nondegenerately to $U$ and
induces a nondegenerate symmetric form on $U(P)$, by the
permutation basis formula and self-duality of block $8$.
The two possible $\mathfrak{S}_5$-modules admit invariant
nondegenerate symmetric forms, so $\varphi$ is orthogonal too. The six characters of degree $2$ of $F$ have
Frobenius--Schur indicators $0,0,0,0,-1,1$, by summing their
values on squares in the quotient of the Sylow normaliser
of $\mathrm{Fi}_{22}$ by its normal subgroup of order $25$.
Indeed $\Cent_{\mathrm{Fi}_{22}}(Q)=Q\times \mathfrak{S}_5$, so
$\Cent_{\mathrm{Fi}_{22}}(P)=P$ by taking the centraliser of a
$5$-cycle. Its Sylow normaliser modulo $P$ thus embeds in $F$
and has order $2400/25=96$.
Thus $\varphi$ is the standard character inflated along
$F\to \mathfrak{S}_4\to \mathfrak{S}_3$.

There is exactly one indecomposable summand $Y$ of vertex $P$
in the component for $105$, since its quotient
$\varphi\boxtimes\beta$ is simple. The sign of $J/G$ fixes
both factors, so by Brou\'e~\cite[Theorem~3.2 and~(3.4)]{Broue85} it fixes $Y$ and
also the ordinary character of its lift to a $5$-permutation lattice.
In the restriction above it exchanges $206,207$ and fixes
$216$. The sign twists of $193,218,258,260$ are absent.
The degrees of $[206,207]$ and $216$ are $1$ and $3$ modulo
$5$, respectively. Since $\dim Y\equiv4\pmod5$, its ordinary
character must be $[206,207,216]$.

Choose an intertwiner between $Y$ and its sign twist to
square to the identity. Indeed its
square is a unit in a local endomorphism ring and has an inverse
square root in the algebra it generates. Its two eigenspaces
on restriction to $G$ are exchanged by $J$ and are indecomposable,
since induction of either gives $Y$. They have ordinary characters
$\chi_{135}+\chi_{140}$ and $\chi_{135}+\chi_{141}$ by conjugacy.
The module $Y$ is self-dual by the self-duality of $Y(P)$
and Brou\'e~\cite[Theorem~3.2 and~(3.4)]{Broue85}. The distinct real characters of
its summands on $G$ show that both summands are self-dual.

Denote the two summands by $U_A,U_{A'}$ in the order of
their ordinary characters. First determine their images
in the stable category, and then their radical layers.

Both summands have nonzero quotient at $P$ since their
dimensions are $2$ modulo $5$. Each therefore contributes one
of the two simple constituents on restriction of $Y(P)$ from
$N^+$ to $N$.
At $Q$ the ordinary character values give dimension $28-21=7$
in either case. The component in the cyclic block containing
the given maximal pair is nonzero by transitivity of Brauer
quotients and has smallest simple dimension $7$. Thus the
whole quotient restricts to $S_7$ on $\mathfrak{A}_8$. The cancellation
argument for $W$
therefore applies to both modules. Projection to one fixed
nontrivial $C_3$-character at $P$ gives the two constituents
of $\varphi|_E$. The image of $E$ in $\mathfrak{S}_3$ has order $3$, so
these are the two characters $\eta,\eta^{-1}$ of order $3$.
This determines the images up to interchanging $\eta$ and $\eta^{-1}$.

\paragraph{A second module with vertex $Q$.}
The projection of the symmetric square of the lift of
$\theta_{190}^\circ$ onto the block containing $\theta_5$ is
$\theta_5$ alone, of degree $48\,620$. The projections of
$\theta_5\theta_{190}$ and $\theta_5\theta_{191}$ onto $105$
are $\theta_{190}+\theta_{206}$ and $\theta_{191}+\theta_{207}$.
All these operations preserve $5$-permutation lattices since $2$
is a unit. On restriction to $G$ both sums give
$\chi_{127}+\chi_{135}$. There is no $5$-permutation module of
$B$ with lift $\chi_{135}$ alone. Such a module would be
indecomposable of dimension $3$ modulo $5$ and have vertex $P$.
Its quotient at $P$ would be simple of dimension $3$ modulo
$5$. But these dimensions are $2,4,6$ since $b$ is a matrix
algebra of size $2$ over $kK$ and the irreducible degrees of
$E$ are $1,2,3$. The latter also follow by restriction from
$F$, where the two characters of degree $4$ are fixed by
$\det^2$. Thus the $5$-permutation module with lift of character
$[127,135]$ is indecomposable. It is self-dual, since $W$
and its two extensions are self-dual and the projections are
to self-dual blocks. If $\delta=0$, then its distinct self-dual
constituents $W,T$ would split off. Hence $\delta=1$,
$T=(\chi_{135}-\chi_{127})^\circ$ and the module has radical
layers $Z=W/T/W$.

Its ordinary value at a generator of $Q$ is $7+28=35$, whence
$\dim Z(Q)=35$. Counting the fixed basis elements under $P/Q$
gives $\dim Z(P)\equiv0\pmod5$. None of the simple
dimensions $2,4,6$ at $P$ is divisible by $5$, so
$Z$ has vertex $Q$. Its Brauer
quotient is projective for $\Norm_G(Q)/Q$, hence also on restriction
to $\mathfrak{A}_8$. The sections of $\theta_{190}$ and $\theta_{206}$
on $H_1$ are $e_1$ and $e_1+e_3$, by the same class calculation
as for $X$. Their sum is the character of the first projective
cover. Restriction gives $Z(Q)|_{\mathfrak{A}_8}=P_7$ of dimension $35$.

With $Y_\nu$ as above for $\nu\in\mathrm{Irr}(E_Q)$, the image
of $Z$ in degrees $0,1$ is represented by
\[
 H(Z)\simeq[\,Y_1\longrightarrow Y_{\lambda^{-1}}\,].
\]
The arrow is induced from multiplication by
$t=\log(r)=\sum_{j=1}^4(-1)^{j-1}(r-1)^j/j$, where $r$ generates
$R$. To verify this, the image of the projective $P_7$ of the block with cyclic defect group in the
two-term tilting complex has one copy of $P_0$ in degree $0$
and one copy of $P_1$ in degree $1$. Indeed the selected term
contains only $P_1$, and no projective can occur in both degrees
after minimisation. Its differential generates
$\Hom(P_0,P_1)$ over $\End(P_1)$, since the other summand is
$P_1[-1]$ and the vanishing of maps to its shift $P_1$ in the
homotopy category means that every $P_0\to P_1$ factors through
the differential. For the complement of order $2$, the
maps from $P_0$ to $P_1$ are the linear combinations of
multiplication by $t$ and $t^3$ in $kR$. A generator has leading degree
$1$ and differs from multiplication by $t$ by a unit.
As in the cancellation at $Q$, there are no terms of vertex
$P$ and minimality on the terms of vertex $Q$ is preserved on
passing to the centraliser. The two terms therefore lift to
$Y_{\nu_0},Y_{\nu_1}$, with $\nu_0(s)=1$, $\nu_1(s)=-1$.
All Tate extension groups between the second term and $k$
vanish by Shapiro's lemma, since $s$ centralises $Q$.
Since $Z$ has simple head $W$, $\underline{\Hom}_B(Z,W)=k$.
Indeed a map from a module without projective summands to a simple that factors
through a projective either vanishes or forces its projective cover
to split off. Consequently $\underline{\Hom}(Y_{\nu_0},k)\ne0$.
By Shapiro's lemma this forces $\nu_0=1$ on the entire stabiliser.
The generator $t$ of degree $1$ transforms by the character
$\lambda$ of the action on $R$, forcing $\nu_1=\lambda^{-1}$.
To determine the morphism in the stable category, take Brauer
quotients at $Q$. Each $Y_\nu$ is a summand of $k[K/Q]$ since
$|E_Q|$ is prime to $5$, and $Y_\nu(Q)$ is the projective
module induced from $k_\nu$ over $\Norm_K(Q)/Q=R\rtimes E_Q$.
By Lemma~\ref{lem:linehom} it suffices to compute the homomorphisms
between these projective modules. They correspond to the subspace
of $kR$ on which $E_Q$ acts by the character
$\lambda$ in $kR$. It is spanned by $t$ since the scalar has
order $4$. Its coefficient is nonzero by the Brauer quotient
of the differential at $Q$.
This proves the stated map in the stable category, up to a nonzero scalar, which leaves its cone unchanged.

\paragraph{The image of a second simple module of the block.}
Next determine the image in the stable category of the simple module
$T=(\chi_{135}-\chi_{127})^\circ$. Let $a:Y_1\to k$ be
augmentation of the coset module, and $j:k\to Y_1$ the map
sending $1$ to the sum of the six coset norms, one for each
$P/Q'$. Write $d:Y_1\to Y_{\lambda^{-1}}$
for the preceding differential. Then
\[
 H(T)\ \simeq\
\left[\,\ker(a)/j(k)\ \xrightarrow{\ \bar d\ }\
                  Y_{\lambda^{-1}}\,\right].
\]
The terms have dimensions $28$ and $30$, respectively.
Indeed $aj=30=0$, and multiplication by $t$ kills the norm,
so $dj=0$. The chain maps $a:H(Z)\to k$, $j:k\to H(Z)$
are nonzero stably. Orthogonality to $Y_{\lambda^{-1}}$ in
all degrees reduces this assertion to the two ordinary
augmentation and norm maps between $k$ and $Y_1$, both of
which represent $1\in\widehat{\mathrm{H}}^0(Q:E_Q,k)$ by the two
adjunctions. They must realise the head and socle maps of $Z$,
since both spaces of stable homomorphisms have dimension $1$. The homotopy fibre of
$a$ is obtained by replacing $Y_1$ by $\ker(a)$. The map
$j$ lifts to it. The lift is unique up to the scalar fixed by
its composition, because $\underline{\Hom}(W,\operatorname{rad}Z)$
is one-dimensional. Its dimension is at most $1$ by the simple socle
and it is nonzero after composition with the inclusion in $Z$.
The chain inclusion $j$ is injective in degree $0$, and taking
its cone therefore gives the quotient in the formula. This uses
the exact sequences in the block for the simple heart of $Z$.

\paragraph{The radical layers of $U_A$ and $U_{A'}$.}
First compute $\dim\Ext^1_G(T,W)$. Write $L'=\ker(a)$.
The scalar $2I$ has no fixed vectors on $\mathrm{H}^1(P,k)$ or
$\mathrm{H}^2(P,k)$, since it acts by $2^{-1}$ on the dual of $P$
and on its Bockstein and by $2^{-2}$ on the exterior square.
Thus $\mathrm{H}^1(K,k)=\mathrm{H}^2(K,k)=0$. Likewise
$\Ext^1_K(Y_1,k)=0$ by Shapiro's lemma. The augmentation
induces an isomorphism on stable homomorphisms to $k$, so the sequence
with kernel $L'$ gives
$\underline{\Hom}_K(L',k)=\Ext^1_K(L',k)=0$.
The sequence $0\to k\xrightarrow{j}L'\to L'/j(k)\to0$
then gives $\Ext^1_K(L'/j(k),k)\simeq k$.
Since $Y_{\lambda^{-1}}$ is orthogonal to $k$ in all degrees,
the formula for $H(T)$ gives $\dim\Ext^1_G(T,W)=1$.

Take $U'=U_A$, with composition factors $2T+A+(1+\gamma)W$.
The same argument applies to $U_{A'}$ with $A'$ in place of $A$.
The stable image of $U'$ is a simple distinct from $H(W)$, so $U'$ has
neither head nor socle constituent $W$. Indeed a nonzero map
to or from a simple cannot factor through a projective here.
By self-duality and indecomposability the head and socle
are both $T$.

To determine the radical modulo the socle, lift $U'$ to a
$5$-permutation lattice $\Lambda$ over the ring of Witt vectors
$\mathcal{O}=W(k)$.
Let $e$ project onto the constituent $\chi_{135}$ over the
fraction field. The two characters are rational and the class
sum of $2D$ acts on them by scalars whose difference is
\[
 |g^G|\left(\frac{\chi_{135}(g)}{\chi_{135}(1)}
          -\frac{\chi_{140}(g)}{\chi_{140}(1)}\right)
 =1\,973\,120\qquad (g\in 2D),
\]
with the same difference for $\chi_{141}$. This integer is
divisible by $5$ but not by $25$, so $5e$ preserves $\Lambda$.
Its reduction is nonzero, for otherwise $e$ would split
$\Lambda$. The endomorphism algebra of $U'$ has dimension $2$
by the ordinary scalar product, since homomorphisms between
$5$-permutation modules lift. The reduction of $5e$ spans its
radical, as does the composite of projection to the head with
inclusion of the socle.

Let $M_1,M_2$ be the projections of $\Lambda$ to the two
constituents and $M_i^0$ its intersections with them.
Then $5M_i\subset M_i^0$. The image of $5e$ modulo $5$
is $M_1/M_1^0$ since $5M_1\cap 5\Lambda=5M_1^0$.
The two quotients $M_i/M_i^0$ are isomorphic via $\Lambda$
and both are $T$. The inverse images of the radical and
the socle in $\Lambda$ are $M_1^0\oplus M_2^0$ and
$5M_1\oplus5M_2$, respectively. Hence the radical modulo
the socle is a sum of $W$ and a module with factors
$A+\gamma W$. This second module is self-dual by cancellation
and is semisimple by multiplicity $1$.
Every map $\operatorname{rad}U'\to W$ annihilates the socle.
Thus the exact sequence $0\to\operatorname{rad}U'\to U'\to T\to0$
embeds a space of dimension
$1+\gamma$ in $\Ext^1_G(T,W)$, proving $\gamma=0$.
Thus $\chi_{140}^\circ=T+A$, $\chi_{141}^\circ=T+A'$ and the
two modules have radical layers $T/(W\oplus A)/T$ and
$T/(W\oplus A')/T$. This gives the simultaneous images used
in Appendix~\ref{app:covera}.

\paragraph{The Jordan form.}
Choose $\mathbb{F}_5$-basis elements $g_1,g_2$ of $P$ and the
subalgebra of $kP$ generated by $u=(g_1-1)+a(g_2-1)$ for
$a\in k\setminus\mathbb{F}_5$. Each of the six coset summands of
$Y_1$ and $Y_{\lambda^{-1}}$ restricts to a free
$k[u]/u^5$-module of rank $1$. Indeed on $k[P/Q']$, the leading coefficient
of $u$ on its augmentation generator is $h_{Q'}=i+ja$,
where $(i,j)$ represents the quotient $P\to P/Q'$ and is
defined up to an $\mathbb{F}_5^\times$-scalar. The norm of this
coset basis is $h_{Q'}^{-4}u^4$. On the direct sum of these
six free modules the augmentation kernel is free of rank $5$
plus the radical $u k[u]$. On that last summand the projection
of $j$ is the socle vector with coefficient
\[
 1+\sum_{c\in\mathbb{F}_5}(a+c)^{-4}
 =1+(a^5-a)^{-4}=\frac{a^{25}-a}{(a^5-a)^5}.
\]
The sum identity follows by differentiating the logarithmic
derivative of $a^5-a$ three times. When the coefficient is
nonzero a map from $u k[u]$ to the free summands eliminates all
other socle components of $j$. When it vanishes the nonzero
vector $j$ lies entirely in the free summands. The positive-degree
term of $H(T)$ is projective over $k[u]$.
Therefore its stable Jordan type is $[3]$ for $a\notin\mathbb{F}_{25}$
and $[4,4]$ for precisely the twenty
$a\in\mathbb{F}_{25}\setminus\mathbb{F}_5$. Any odd Heller shift
of a simple $kK$-module of dimension $2$ restricts with stable Jordan type
$[4,4]$ everywhere. Indeed $P$ acts trivially on this simple
module, and $kP$ is free over $k[u]$ by the linear change of
variables from $g_1-1,g_2-1$ to $u,g_2-1$.
Thus none of these shifts gives $H(T)$.

\paragraph{Consequences for lifting.}
By Hu and Xi~\cite[Lemma~3.4, pp.~75--76, and Theorem~1.2, p.~62]{ar14127301}, it suffices to
restrict to the complementary idempotents for $W,H(W)$.
If the resulting stable equivalence lifts to a derived equivalence,
so does $H$. Both simples are
nonprojective and correspond in both directions. The blocks
are split symmetric algebras without semisimple summands.
For $G$ the corners have thirteen simple modules, and the
outer automorphism fixes the omitted pair. For $J$ the sign
interchanges the two pairs of extensions. The two blocks
have sixteen simples, by the ranks on $5$-regular classes and
the degrees for $F$, and omitting both pairs leaves fourteen.

For the successive restrictions in Appendix~\ref{app:covera}
use the calculation there under \emph{Restriction to a corner}.
In particular, if $L$ is the bimodule after removing its projective
direct summands and $e,f$ are the complementary idempotents,
the bimodule on the corners is $fLe$.
In the original block the following vanishing holds for all
$i\in\mathbb{Z}$.
\[
 \widehat{\Ext}^{\,i}_B(W,X)=\widehat{\Ext}^{\,i}_B(X,W)=0 .
\]
Indeed the Heller shift can be absorbed into the degree. Apply
Shapiro's lemma to $Q:E_Q$, on which $s$ acts trivially on $Q$ and by
$-1$ on $\lambda$ and its dual. The $E_Q$-invariants of
Tate cohomology of $Q$ with either of these coefficients vanish in every degree. The same
holds with $U_A$ or $U_{A'}$ in place of $W$, since the two
characters of order $3$ are trivial on the stabiliser of the line, of order $8$.
For each $U\in\{W,U_A,U_{A'}\}$ one additionally obtains
\[
 \dim_k\widehat{\Ext}^{\,i}_B(U,Z)
 =\dim_k\widehat{\Ext}^{\,i}_B(Z,U)
 =\begin{cases}1&i\equiv0,7\pmod8,\\0&\text{otherwise}.\end{cases}
\]
The second term in the two-term image of $Z$ is orthogonal, so
both sides are the dimensions of the $E_Q$-invariants in the Tate cohomology of $Q$ with trivial coefficients. For $i=2m+d$, $d\in\{0,1\}$, its
one-dimensional space has character $z^{-(m+d)}$ on the
scalar generator, by the generator in degree $1$ and its Bockstein.
These calculations use the stable equivalence with the normaliser.
Appendix~\ref{app:covera} describes the further restrictions
from thirteen simple modules to four, and
Appendix~\ref{app:coverc} treats equivariance of the lift.
\par\endgroup

\clearpage\section{\texorpdfstring{The sign for block $78$}{The sign for block 78}}\label{app:coverc}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\add\relax\newcommand{\add}{\operatorname{add}}
This appendix explains why the restrictions for block $78$ give an invariant
lift whenever the chosen simple modules correspond in both
directions, the shifts and mutations preserve the action and
the final stable equivalence sends every simple module to a
simple module. Work over $k=\overline{\mathbb{F}}_5$.
For the action in Appendix~\ref{app:coverb} take a transposition
$\sigma$ in the factor $\mathfrak{S}_3$ of $N^+$, acting on the two
block algebras of $G$ and $N$ by conjugation. Use these
algebras before passage to basic algebras. In particular, $\sigma$
interchanges the two nontrivial character idempotents of $C_3$
used to obtain the corner $kK$ in Appendix~\ref{app:coverb}.
To read its permutation of simple modules in that corner, take
$g\in F\setminus E$. Since $g\sigma\in N$, conjugation by $g$
induces the same permutation as conjugation by $\sigma$, and
$g$ fixes the chosen character idempotent. This gives the
permutation on the normaliser side in Appendix~\ref{app:covera}.
For the diagonal action use $\sigma$ on the full blocks.
At each restriction take idempotents fixed by $\sigma$ lifting the sums of the identities of the
remaining simple factors modulo the radical. This is possible
by averaging and idempotent lifting. The restricted bimodule
$fLe$ of Appendix~\ref{app:coverb} then has the diagonal action.
Projective summands may be removed equivariantly at each step
by the argument below.

\paragraph{Extending a tilting complex from a corner.}
Suppose the stable equivalence on the corners $eAe$ and
$\Delta$ has an invariant standard derived lift $F$.
The algebras are symmetric. As in the proof of
Hu and Xi~\cite[Proposition~4.5, pp.~85--87]{ar14127301}, choose $m<0$ such that the
tilting complex $X$ over $eAe$ associated with $[m]F$ is
concentrated in nonpositive degrees. Thus $[m]F(X)\simeq\Delta$.
Its additive closure is invariant under the involution.
Set $Q=Ae\otimes_{eAe}X$. Then $eQ$ is tilting, its endomorphism
algebra is symmetric, and $e$ is $\nu$-stable by symmetry.
By~\cite[Proposition~4.1, pp.~79--82]{ar14127301}, $Q$ extends to a tilting
complex over $A$. Starting with $A[n]$ for $Q$ in degrees
$-n,\ldots,0$, one takes minimal right $\add(Q)$-approximations
and shifts their cones by $[-1]$. Since the involution preserves
$\add(Q)$, uniqueness of minimal approximations up to isomorphism
of maps gives invariance at each step, including invariance of
the distinguished summands as an additive subcategory.

By~\cite[Lemma~4.2, pp.~82--84]{ar14127301}, the induced stable functor
sends the omitted simples to the new omitted simples in both
directions. Its restriction comes from a standard equivalence
$G_1$ taking $X$ to the regular module of the new corner
$e'A'e'$. Next apply~\cite[Proposition~4.3 and Lemma~4.4, p.~85]{ar14127301}
to $A'e'[m]$, now concentrated in nonnegative degrees.
The dual construction is invariant for the same reason.
Its restriction comes from an equivalence $G_2$ taking
$e'A'e'[m]$ to the regular module of the second corner.
Thus $FG_1^{-1}G_2^{-1}$ takes this last regular module to
$\Delta$ and is a Morita equivalence. The two stable functors
on the full algebras give commutative squares up to isomorphism
for the embeddings of the corners by induction. Their composite
therefore gives the required change on the source side.
This construction applies to the entire lift from the next
stage, regardless of the signs of the mutations in it.

Explicitly, suppose that the complexes $Q$ and $P'$ carry the
action of the involution, and that $P'$ is to be approximated.
Take $R=\End_{K^b}(Q)$ and $V=\Hom_{K^b}(Q,P')$ as a right $R$-module.
A projective cover of $V$ over the skew group ring restricts to a
projective cover over $R$, since $J(R)(R\rtimes C_2)$ is nilpotent
and the quotient is semisimple.
Under the equivalence $\Hom(Q,-):\add(Q)\to\mathrm{proj}\,R$ the
cover corresponds to an equivariant minimal approximation. Equivariant
projectives are summands of induced free modules. The corresponding
summands can be split on complexes induced from a minimal choice of $Q$. The kernel of the map from chain
endomorphisms of a minimal bounded complex of projectives to its endomorphisms
in the homotopy category is nilpotent. Indeed a null-homotopic endomorphism
$dh+hd$ has radical components since the differentials are radical.
Taking invariants is exact and idempotents lift through nilpotent
ideals. Averaging a representative of the approximation then gives a
chain map with strict equivariance. A completed generator
$T$ with invariant additive closure may also be replaced by
$T\oplus{}^\sigma T$, with the involution interchanging
the two terms. This leaves the additive closure unchanged
and amounts to a Morita equivalence on the endomorphism
algebra and on the distinguished corner. In this case the
statements about regular modules above are read after these
Morita equivalences.
For a generator with this action the differential graded
endomorphism ring $E$ has equivariant quasi-isomorphisms
$E\leftarrow\tau_{\le0}E\to \mathrm{H}^0E$ by the tilting property.
The generator and its dual, with change of scalars along these
maps, give inverse standard equivalences with the diagonal
action. For left modules the new algebra is $(\mathrm{H}^0E)^{\mathrm{op}}$
with the usual composition of endomorphisms. The same argument
applies to a mutation at a union of orbits, using the invariant
subcategory for its minimal approximation.

\paragraph{The bimodule after the last restriction.}
Apply the tilting equivalences to the original bimodule
in the bimodule singularity categories. The complexes with
diagonal action used here can be taken bounded and finite
dimensional. Indeed, over the skew group algebra of the
bimodule algebra, their cohomology is bounded and finite
dimensional on forgetting the action. A bounded above resolution
by finitely generated projectives followed by truncation gives
such a complex. The skew group algebra is Frobenius, since the
coefficient of the identity followed by a Frobenius form on
the bimodule algebra gives a nondegenerate pairing.
Resolve and truncate the resulting complex there. A
sufficiently high syzygy is projective on each
side since the complex is perfect on each side. Taking the same number of
cosyzygies gives a representative of the unshifted class in the singularity
category which is still projective on each side. Restriction preserves projectives. Apply the
same construction to the inverse. Since the two tensor products
are isomorphic to the regular bimodules in the singularity
categories, removing their projective bimodule summands leaves
the regular bimodules.

For the two current algebras $A,B$ and the resulting bimodule $M$, write
$H=\End_{A\otimes B^{\mathrm{op}}}(M)$. In $H/J(H)$ the sum of the
identity elements of the simple factors corresponding to nonprojective summands
of $M$ is invariant. The map $H^{C_2}\to(H/J(H))^{C_2}$ is
surjective by averaging and has nilpotent kernel. An idempotent lift
there splits off the sum of the nonprojective summands equivariantly.
Apply this to both bimodules. At the last restriction the
resulting bimodule induces a Morita equivalence by Hu and
Xi~\cite[Proposition~3.3, (4) implies (1), p.~74]{ar14127301}, since all
simple modules have simple images in the stable category and
the semisimple quotients are split.
To reverse one restriction apply the two completions
above to the lift on the corners, and compose the given stable
equivalence with the inverses of the completed equivalences.
By Hu and Xi~\cite[Proposition~3.5, pp.~76--78]{ar14127301}, the resulting stable
equivalence lifts to a Morita equivalence. Indeed the induced
equivalence of the corners lifts to the Morita equivalence
$FG_1^{-1}G_2^{-1}$, the omitted simples correspond in both
directions and the semisimple quotients are split. No algebra
at these stages has a semisimple direct summand. Indeed the
initial blocks have positive defect, and this property of the
algebras is preserved on restriction and under derived equivalence
by the arguments in Sections~\ref{ap:lifting:cuts}
and~\ref{ap:lifting:tilt}, after passage to basic algebras.

By \cite[Propositions~3.5 and~3.3, (3) implies (1)]{ar14127301},
both tensor products have zero projective part after removal of
projective bimodule summands from the two factors. Thus the
equivariant summand just constructed gives the Morita equivalence
itself. Composing with the completed equivalences and undoing
the shifts and mutations gives an invariant standard lift.
Induction backwards through the restrictions proves the assertion
for the original stable equivalence.

\paragraph{Compatibility with the Brauer map.}
For the given extension of index $2$ the action of the outer involution fixes six
of the fourteen isomorphism classes of simple modules. Hence it acts by an outer automorphism
of the block algebra. The quotient of the graded centraliser by its
graded radical is therefore concentrated in degree $1$, and any
coherent graded equivalence is compatible with the Brauer map.
For arbitrary stabilising extensions apply Lemma~\ref{ta:inner}
to the invariant two-sided tilting complex just obtained.
By Section~\ref{gr:15.10}, every automorphism of $G$ is
inner or differs
from $\sigma$ by an inner automorphism. For a representative
normalising $P$, the inner automorphism can be taken to be
conjugation by an element of $N$, so the simultaneous action
on the two blocks preserves the tilting class. The quotient
by the degrees acting by inner automorphisms on the block
therefore has order at most $2$. Lemma~\ref{ta:inner} gives
compatibility with the Brauer map for each such extension
of index prime to $5$.

The trace on the classes of simple modules and the dimension
of the negative eigenspace on the centre can also be computed
directly. On the centre this dimension is $4$.
To compute this dimension, inducing each of the sixteen ordinary characters
to the extension of index $2$ gives eight induced characters of
squared norm $2$ and eight of squared norm $1$. By Frobenius
reciprocity the first eight characters are fixed and the others
form four exchanged pairs. Thus the $(-1)$-eigenspace on the centre
over a splitting field of characteristic $0$ has dimension $4$.
The integral centre has a basis of class sums before
block projection, so reduction commutes with block projection
and, since $2$ is a unit, with both sign projectors. On the
normaliser side the corresponding counts are again eight fixed
out of sixteen. Indeed the quotient character fixes four of the
twenty ordinary characters of $P\rtimes F$ and four of the
sixteen characters of $F$, by multiplication with the nontrivial
linear character of order $2$. Clifford theory gives eight fixed
characters of $P\rtimes E$ and six fixed characters of $E$.
On the group side the rank on $5$-regular classes is $14$ and
the fixed space has dimension $10$ by the orbit sums of the
outer involution. Thus on both sides the trace on the simple
classes is $6$.
\par\endgroup

\clearpage\section{\texorpdfstring{The equivalence between blocks $79$ and $8$}{The equivalence between blocks 79 and 8}}\label{app:coverd}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\newtheorem{Appcoverdtheorem}{Theorem}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\noindent
Use the projective characters of block $8$ of the Baby
Monster and the characters of its indecomposable $5$-permutation
modules with vertex of order $5$ obtained in Section~\ref{bf:sec}.
The projective characters are repeated in the right-hand
column of the table below. Write the indices of ordinary
characters in sums. This appendix lifts the stable
equivalence from block $79$ to block $8$. After omitting fifteen
pairs of simple modules the two basic algebras are isomorphic to
the algebra of dual numbers. Then compose with the derived
equivalence for block $8$ and its Brauer correspondent from
Proposition~\ref{bf:main}.

Work over $k=\overline{\mathbb{F}}_5$. Let $G=2.{}^2E_6(2)$
and $J=G.2$ in the Baby Monster $\mathbb{B}$. For $F$ take
induction from $G$ to $J$ followed by projection to block
$107$ and then the stable equivalence to block $8$ induced by the unique
summand of vertex $\Delta P$ in the corresponding summand of
$k\mathbb{B}$, where $P\in\operatorname{Syl}_5(G)$. Remove
projective bimodule summands and take images in the stable
category unless otherwise specified.
Use $S_i,T_j$ for the simple modules of $79,8$, respectively,
in the order of the projective characters below. Write
$H(P')=\rad(P')/\soc(P')$ for an indecomposable projective $P'$.

The following table lists the ordinary constituents of their projective
covers. The numbers in each column refer to the corresponding
group table in the GAP Character Table Library, CTblLib~1.3.11~\cite{CTblLib}. The last entry
on the left is for $a=0$. For $a=1$ add the second entry to
the last one, with multiplicities.
\[
\begin{array}{r|l|l}
 i & 79 & 8\\ \hline
 1&195,200,201&156,162,176\\
 2&194,200,201&134,136,176\\
 3&174,191,195,201&92,109,162\\
 4&173,181,191,195&85,91,134,156,176\\
 5&164,181,191&80,91,134\\
 6&160,161,174,194,201&74,82,92,109\\
 7&153,164&64,67,80,134,136\\
 8&153,160,174&55,82,92\\
 9&146,173,181&101,109,136,162,176\\
 10&144,153,164,174,191&82,101,109\\
 11&137,160,194&67,101,136\\
 12&136,144,161,174&67,80\\
 13&133,137,145,194,200&29,64,74,109,136\\
 14&132,146&44,85,91\\
 15&129,133,173,195,200&34,55,92,156,162\\
 16&145,161,194&27,34,85,156
\end{array}
\]
The enumeration in Section~\ref{bf:sec} leaves precisely
these two possibilities for $79$. It uses projective
characters obtained by induction and tensor product, before
any equivalence with block $8$. The change of last column
replaces the Brauer character of $S_2$ by that of $S_2$
minus that of $S_{16}$, leaving all the others unchanged.
The assertion is that $F(S_i)\simeq T_j$ for
$(i,j)=(12,13),(13,15),(14,14),(15,16)$. The four
characters on the Baby Monster side are the restrictions to
$5$-regular classes of $\chi_{29},\chi_{34}-\chi_{27},
\chi_{44},\chi_{27}$, respectively. Their scalar products with
the listed projective characters are the corresponding four
unit vectors.

\paragraph{The images of the four simple modules.}
Column $11$ on the right is the projective character denoted by $P_*$
in Section~\ref{bf:sec}, at $c=0$, namely $67+101+136$.

Write $L=4.\mathfrak{S}_4$ for the common group acting on $P$.
As proved at the end of this appendix, the normalisers in
$J,\mathbb{B}$ are direct products of $P\rtimes L$
with $\mathfrak{S}_2\times \mathfrak{S}_3$ and $\mathfrak{S}_5$, respectively. At $\Delta P$
the Brauer quotient of the block component of $k\mathbb{B}$ is the tensor
product of the regular $kP$-bimodule and a single Morita bimodule
between matrix algebras, since the root character for $J$ occurs
with multiplicity $1$ in the restriction of the root character for
$\mathbb{B}$. By the direct products $L$ acts trivially on this
one-dimensional space of homomorphisms.
The Brauer quotient is indecomposable already on the two
centralisers. Thus Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85} gives just one
summand of vertex $\Delta P$. It is self-dual by uniqueness.

For $Q$ of order $5$ in $P$, write $J_0=\mathfrak{S}_8\times C_2$
and $K_0=\mathrm{HS}.2$. Then
\[
 \Norm_J(Q)=(5{:}4)\times J_0,\qquad
 \Norm_{\mathbb{B}}(Q)=(5{:}4)\times K_0 .
\]
Indeed the transposition in $\mathfrak{S}_5$ defining $J$ belongs
to class $2C$ of $K_0$, by the class fusion in CTblLib from
$(5{:}4)\times \mathfrak{S}_5$. The central involution of $J_0$ fuses
to this class, whose centraliser has order $80640=|J_0|$.
Here the factor $\mathfrak{S}_5$ is the unique direct complement of $P$
in $\Cent_{\mathbb{B}}(P)$, since $\mathfrak{S}_5$ has no quotient of
order $5$. The cyclic blocks on factoring $Q$
out of the centralisers are block $2$ of $J_0$ and block
$3$ of $K_0$. They are also determined by the nonzero
sections of characters $201,44$ computed below. The blocks are
unique, since $L$ is transitive on the nonidentity elements
of $P$ and the maximal pairs are normaliser-invariant.
In the Brauer quotient at $\Delta Q$ the
regular $kQ$ factor splits off as a tensor factor. The remaining
bimodule has no projective summand. Indeed such a summand would
give a projective summand modulo $\Delta Q$ on the product of
the centralisers. Inducing back to the normaliser of $\Delta Q$
would give a projective summand in the sum of the four twists by
the characters of the cyclic quotient of order $4$. This is impossible
by Brou\'e~\cite[Theorem~3.2(4)]{Broue85} since the vertex is $\Delta P$.
The nonprojective summands all contribute at $\Delta(P/Q)$,
so there is just one by the preceding calculation. It is self-dual.
The tensor argument of Section~\ref{bf:sec} applies first
to this summand and then to the summand at $\Delta P$.
Indeed the stabiliser of a generator of $Q$ in $L$ has
order $4$ and acts faithfully on $P/Q$, since its kernel
would be unipotent. Thus for the cyclic defect groups there is just one
orbit of embeddings, with the Morita equivalence at
$\Delta(P/Q)$ given above. The two cyclic Cartan matrices
have diagonal entries $2$ and off-diagonal entries $1$
along the paths $1,2,4,3$ and $1,2,3,4$, respectively,
and $0$ elsewhere. All eight simple modules are self-dual.
As in that subsection, this makes the cyclic stable equivalence
a Morita equivalence. For $J$ and
$\mathbb{B}$ there is again one orbit at each nontrivial
subgroup, by transitivity on generators and the common
action of $L$. This proves stable equivalence of Morita type.

This equivalence also applies over $\mathcal{O}=W(k)$.
Indeed the $5$-permutation bimodules, their duals and their
tensor products lift uniquely to $5$-permutation lattices.
In the decompositions of the two tensor products giving the
stable equivalence, the regular block bimodules and the projective
summands are themselves $5$-permutation bimodules. Thus the same identities
hold integrally. The projection from $79$ onto $107$
at the start of $F$ is an algebra isomorphism over
$\mathcal{O}$ as well, by the argument with the quotient
character at the end of this appendix.

Induce Brauer character $86$ from $2\times F_4(2)$ and $2.F_4(2)$
to $G$ and project to block $79$. Pairing with the columns on
the left gives the unit vectors $14,15$, respectively, for either
value of $a$. Both are reductions of ordinary character $96$
of the respective subgroup. The first is linear. The second
has degree $52$. Inside $F_4(2)$ take the fixed group
$ {}^2F_4(2)$ of the exceptional endomorphism whose square
is Frobenius. Its perfect derived group has trivial Schur multiplier
by the \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/group/TF42/}{ATLAS entry for the Tits group}.
Thus the inverse image of the derived group has a characteristic
perfect complement. The only ordinary degrees at most $52$
of this complement are $1$ and dual pairs of degrees $26,27$.
Reality and the value $2$ at order $5$ force the restriction
to be the pair of degree $26$. Their reductions remain
distinct simples by the Brauer table and are interchanged
by the outer involution in $ {}^2F_4(2)$, so both occur in the
socle. Both have trivial source by
Craven~\cite[\S5.1.9 and Table~2]{Cra21}. This subgroup contains a Sylow
$5$-subgroup. Thus both induced simple modules are $5$-permutation
modules, and so are their extensions to $107$, the reductions of
the ordinary characters $201,195$ of $J$.

The Baby Monster modules $T_{14}$ and $T_{16}$ are
$5$-permutation modules. For the former use the projected
induction of character $190$ of $J$ in Appendix~\ref{app:coverb},
and for the latter use the permutation module on the cosets
of $\mathrm{Fi}_{23}$. For $S_{15}$ extended to $107$,
the Brauer quotient at $P$, on removing the linear
coefficient, has an irreducible character of $L$ by
Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85}. Its degree is congruent to
$537\,472$ modulo $5$ by counting fixed basis elements.
It is orthogonal since character $195$ has indicator $+1$ and
reduces irreducibly, so a primitive integral symmetric form
is perfect and induces a perfect form on the quotient.
As in Appendix~\ref{app:coverb} this forces the unique
orthogonal character of degree $2$, also obtained there for
$T_{16}$. For $S_{14}$, character $201$ has value $1$ at order $5$.
Its Brauer quotients at $Q,P$ both have dimension $1$ by counting
fixed points. The quotient of $T_{14}$ at $Q$ is the simple of
degree $175$. Its restriction to the indicated block of
$\mathfrak{S}_8\times C_2$ has multiplicities $(1,0,0,0)$ in degrees $1,13,21,43$,
precisely the section of $201$. This single constituent must come from
the cyclic Morita bimodule. Taking Brauer quotients at $P/Q$
now gives agreement on the point stabiliser in $L$. This group
has order $4$ and the determinant is faithful on it, since its
kernel would be unipotent. It distinguishes the two real linear
characters of $L$. Thus the quotients at $P$ agree in both
cases, and Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85} gives $F(S_{14})=T_{14}$
and $F(S_{15})=T_{16}$.

To obtain the sections, evaluate each character at $xu$,
where $x$ generates $Q$ and $u$ runs through the
$5$-regular classes of the complementary factor, and expand
in the Brauer characters in table order. For $J$, first
fuse into $\mathbb{B}$ through $(5{:}4)\times K_0$.
Among classes of $J$ with this image take those of order
$5|u|$ and centraliser order $5|\Cent_{J_0}(u)|$. Here $|u|$
denotes the order of $u$. For the $38$ classes there are
at most two choices each. Requiring compatibility with
multiplication by the central involution and with the
power maps for primes $r\le29$, $r\ne5$, leaves one each.
The resulting sections, in the respective cyclic blocks, are
\[
\begin{array}{c|rrrr@{\qquad}c|rrrr}
 J&&&&&\mathbb{B}\\ \hline
 201&1&0&0&0&44&1&0&0&0\\
 195&1&0&1&0&27&1&0&0&1\\
 208&0&1&0&1&29&0&1&1&0\\
 221&0&0&1&1\\
 224&1&1&0&1\\
 249&0&0&0&-1\\
 304&-1&-1&0&0
\end{array}
\]
For $5$-permutation lattices these are the characters of the
Brauer quotients. The first two pairs and the cyclic Cartan
matrices give the permutation $(1,2,4,3)$ of the simple
modules of the two cyclic blocks, written as a list of images.
For $T_{13}$ the ordinary restriction of character $29$ to block $107$
has multiplicities $(3,1,2,2,1)$ at $208,221,224,249,304$.
Of the $144$ subcharacters only $208$ and $208+224+249+304$
have the required section $(0,1,0,1)$. To prove this
requirement for an arbitrary lattice, let $\xi$ be the
character of the lifted inverse bimodule and $\chi$ that
of the lattice. The tensor product character at $xu$ is
\[
 \frac{1}{|\mathbb{B}|}\sum_{g\in\mathbb{B}}
                       \xi(xu,g)\chi(g),
\]
using the inverse right action in the product group.
The $5$-permutation bimodule has zero trace unless the $5$-part
of $g$ is conjugate to $x$, by the vertex and transitivity.
Taking that part equal to $x$ leaves the sum over
$5$-regular $v\in K_0$ with factor $1/(5|K_0|)$.
At $(xu,xv)$ the character is $5$ times that of the
cyclic Morita bimodule at $(u,v)$, by the Brauer quotient
and the regular $kQ$ factor. Pairing against each Brauer
character on the right gives the corresponding simple
character on the left, by projectivity on the right.
Thus the entries of the section on the right occur on the left in the order $1,2,4,3$.

Suppose the second possibility occurs. Take the image of
a lattice for character $29$ under the integral inverse equivalence,
and restrict from $107$ to $G$. The resulting lattice $M$
has ordinary character $136+145+161+194$. Its reduction is
indecomposable and nonprojective by
Hu and Xi~\cite[Lemma~3.1(5),(6), p.~71]{ar14127301}, since the inverse bimodule has no
projective summand. The lattice is self-dual. Indeed character
$29$ is self-dual and reduces irreducibly. A primitive integral map
from its lattice to the dual is nonzero modulo $5$ and therefore
an isomorphism. The permutation bimodule is self-dual also on lifting.

The endomorphism order has colength $3$ in $\mathcal{O}^4$.
In fact its trace dual for $\operatorname{tr}_M/|G|$
is the ideal of maps through projectives. The latter is
the image of the relative trace from $\operatorname{End}_{\mathcal{O}}(M)$,
where the ordinary trace pairing is perfect. Pairing with
a relative trace for the normalised form amounts to pairing
with its argument for the ordinary trace pairing. The invariant
lattice is saturated, so all its linear functionals occur,
and the stable endomorphism ring of the lattice is $\mathcal{O}/(25)$.
For the latter use the integral stable equivalence. The lift
of character $29$ has scalar endomorphisms. Its degree has valuation
$4$ whereas $|\mathbb{B}|$ has valuation $6$, so the trace dual of
$\mathcal{O}$ for the normalised pairing is $25\mathcal{O}$.
The four trace weights for $M$ have valuation $-2$,
giving colength $(8-2)/2$. By locality the order is
$\mathcal{O}1+5\mathcal{O}^4$. In particular $5e_{136}$, with
$e_{136}$ the ordinary projection, is nonzero on reduction since
otherwise $e_{136}$ itself would preserve $M$.

For a common ordinary constituent of multiplicity $1$ write $g$ for the length
of the projection of the integral Hom lattice modulo its
intersection with the corresponding component. Use the adjoint calculation for the
two multiplications below, which applies unchanged when one
argument is $M$ and the other is projective. Indeed the reverse
Hom gives the trace dual by projectivity, and opposite composites
on the projective are radical. Thus $g$ is $0$ or $1$ and its
parity is the difference of the two form valuations. The lengths
coincide when there are just two common constituents. Write $P_i$ for
the cover of $S_i$. This gives
\[
\begin{array}{c|c|c}
 &\text{common constituents}&g\\ \hline
 P_2,M&194&0\\
 P_2,P_6&194,201&1,1\\
 P_6,M&161,194&1,1\\
 P_6,P_{12}&161,174&1,1\\
 P_{12},M&136,161&0,0
\end{array}
\]
The two pairs of projectives belong to the common order on
fifteen projectives. The third line follows by adding parities
at $194$, the last by adding them at $161$. Thus $5e_{136}$
acts by zero on the reduction of $\Hom(P_{12},M)$. No other
projective contains $136$. Projectivity gives base change of
these Hom spaces, so $5e_{136}$ acts by zero on the reduction
of $M$, a contradiction. Thus only character $208$ occurs.
It restricts to character $136$, giving $F(S_{12})=T_{13}$.

Finally induce character $97$ of $2.F_4(2)$ and project to block $79$.
This character reduces irreducibly in a block of defect $1$ and has
trivial source. Indeed on restriction to the cyclic vertex the
nonfree indecomposable summands are conjugate sources, so all have the same dimension.
The integral possibilities are the trivial and augmentation
lattices. Indeed $\mathcal{O} C_5$ is the fibre product of
$\mathcal{O}$ and $\mathcal{O}[\zeta_5]$ over the common
residue field. Each projection has a basis over the corresponding
discrete valuation ring and its
intersection with the corresponding component contains
the maximal ideal times that projection, by the conductor.
Modulo these intersections the lattice is the graph of an
isomorphism of the two residue quotients. Bases adapted to
the quotients split off the regular lattices and the two
lattices supported on just one component each. The latter have Jordan lengths
$1,4$ and traces $1,-1$ on a generator. The value here is
$5$, so the nonfree summands are trivial.
The induction has ordinary constituents
$129,132,133,146$. The pair $132,146$ splits off since no column
meets both this pair and its complement. Thus the projection
on this pair preserves each primitive idempotent component of
the lattice. The pair $132,146$ is projective since
its section at $Q$ vanishes and the vertices in this
induction are contained in conjugates of $Q$. In block
$107$ the remaining pair is $195,203$ with section
$(0,0,2,1)$. These are the composition multiplicities of the
third projective of the cyclic block by its Cartan
matrix. Thus the Brauer quotient is a single projective
indecomposable on $J_0$. There can be no further projective
summand in $G$, since no column is contained in $129+133$.
The corresponding indecomposable in block $79$ is self-dual
by uniqueness. Its layers are $S_{15}/S_{13}/S_{15}$ by
the composition multiplicities. Its image must be one of
the two self-dual indecomposable $5$-permutation modules
corresponding to the fourth simple module of the cyclic block, since the cyclic Morita functor
takes the third projective to the fourth. The two choices
arise from the real linear characters of $C_4$ in the
normaliser modulo $Q$. Use the ordinary characters
$64+67$ and $27+34$ of these summands as in
Section~\ref{bf:sec}. Only the latter contains $T_{16}$,
and the head map to $S_{15}$ survives stably. The corresponding
layers are therefore $T_{16}/T_{15}/T_{16}$. The inclusions of
the socles span the one-dimensional spaces of stable homomorphisms from the
two corresponding simple modules. Their cokernels correspond by the resulting
triangles. The head maps of those cokernels span the spaces of stable
homomorphisms back to the simples. Taking kernels gives
$F(S_{13})=T_{15}$, as required.
\begin{Appcoverdtheorem}
Let $a\in\{0,1\}$ be as in the table of projective covers and let $F$ be the stable equivalence from block $79$ to block $8$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F(S_9)\simeq H(P_{T_{14}})$.
\item There exists a module $M$ with radical layers
\[
                  S_{16}\ \big/\ (S_6\oplus S_{13})\ \big/\ S_{16}
\]
such that $F(M)\simeq T_6$.
\item $\dim\Ext^1(S_{13},S_{16})=1$.
\item If $a=0$, then there is a sequence of shifts, mutations and
restrictions omitting six pairs of corresponding simple modules
for which the resulting Cartan matrices have size $10$ and determinant $704$.
\end{enumerate}
\end{Appcoverdtheorem}
\begin{proof}
For both values of $a$ the character of $P_{S_{14}}$ reduces to
$2S_{14}+S_9$. Its heart is therefore simple. The almost split
sequence ending at $P/\soc P$ has middle term $P\oplus H(P)$ and
starts at $\rad P$. The stable equivalence commutes with cosyzygies
and preserves Auslander--Reiten triangles. Hence it carries this heart
to the corresponding heart for the Baby Monster. Its composition multiplicities are
$2T_4+T_5+T_{14}+T_{16}$, using the projective cover at $14$.

To construct $W_2$, induce the reduction of ordinary character $99$ of
$2\times F_4(2)$ to $G$ and project to block $79$. The character reduces
irreducibly in a block of cyclic defect and has positive value on a
generator of its vertex of order $5$. Its source is trivial, since the
nonfree summands on the vertex have the same Jordan length and the
augmentation lattice has trace $-1$ there. The induced character in the
block is $136+145+153+161+164$. As before, the part with character
$153+164$ splits off since no projective column meets both this
pair and its complement. It is projective since its section at $Q$
vanishes and all vertices are contained in conjugates of $Q$.
Thus it is $P_7$. On taking the Brauer construction
at the vertex, the multiplicities of the four local projective covers
are $(0,1,0,0)$. Thus the remaining summand $W_2$ with vertex of order $5$
in block $79$ has ordinary character $136+145+161$.
There is no further projective summand, by the list of columns.
As before, $W_2$ is self-dual. Its composition factors are
$S_6+2S_{12}+S_{13}+2S_{16}$. It maps onto $S_{12}$,
since a map from the lattice onto the ordinary component
$136$ can be scaled to give a map nonzero on reduction into a lattice for $136$,
which reduces irreducibly.

$S_{16}$ also occurs in the head.
Let $e$ be the sum of the first fifteen primitive idempotents in the basic
algebra. Over the corresponding integral order the part of
$eW_2$ with character $145$ splits off. Indeed only $P_{13}$ contains
this character and it contains neither $136$ nor $161$.
Thus $S_{13}$ is a direct summand of $eW_2$. It cannot
occur in the head of $W_2$, since by self-duality it
would split off. If $S_{16}$ did not occur in the head,
then restriction would preserve the head by the projective
cover argument in Section~\ref{bf:sec}. This proves
the claim. Hence the head and socle are both
$S_{12}\oplus S_{16}$.

For the second simple module of the cyclic block the two self-dual choices on the Baby
Monster side have ordinary characters $29+74$ and
$64+85+134$, as in Section~\ref{bf:sec}. The latter
contains $T_{13}$ only once and hence cannot map onto it.
The head map of $W_2$ onto $S_{12}$ survives stably, so
$F(W_2)$ has character $29+74$, with composition factors
$2T_{13}+T_6$. Self-duality and indecomposability now
give layers $T_{13}/T_6/T_{13}$.

Take $W_2/\soc_{12} W_2$, then take the kernel of its head map to
$S_{12}$. Call the result $M$. Both steps are dictated by
one-dimensional spaces of stable homomorphisms. Indeed the socle copy is unique,
and removing it does not change the head because it lies in the
radical. Nonzero maps from or to a simple here survive stably.
Indeed if such a map factored through a projective, the
projective cover or the injective hull of the simple module would
split off. The quotient of
$W_2$ by this socle has no projective summand since a quotient map
onto such a summand would split. The corresponding triangles give
$F(M)=T_6$ stably. By self-duality, the kernel of the map to the original
head is the orthogonal complement of the unique $S_{12}$ in
the socle. Thus $M$ is self-dual.
No nonzero projective has composition multiplicities bounded by $2S_{16}+S_6+S_{13}$, as one checks from
both Cartan matrices. Consequently $M$ is indecomposable. A simple in its
head also occurs in its socle, and these occurrences are disjoint
in a nonsimple indecomposable. The two simple modules of multiplicity $1$ cannot be in
the head. The middle has two distinct self-dual simple factors
and is self-dual, so is semisimple. This proves the asserted layers.

For the extension group take $U=\rad P_{13}=\Omega S_{13}$.
Here $eM=S_6\oplus S_{13}$, since
the factors which survive restriction occur entirely in the semisimple middle.
The head of $eU$ is $S_2+S_{11}+S_{15}$ by the multiplication table of the algebra
with fifteen indecomposable projectives. Thus every map $U\to M$ has image supported at vertex
$16$ and factors through the simple socle of $M$. The exact sequence of the projective cover gives
sequence gives
\[
 \dim\Hom(U,M)=[M:S_{13}]-\dim\Hom(S_{13},M)
                   +\dim\Ext^1(T_{15},T_6)=1-0+0.
\]
The last extension vanishes by the multiplication table for the Baby Monster block.
As $S_{13}$ and $S_{16}$ are distinct, the dimension gives
$\dim\Ext^1(S_{13},S_{16})=1$.

For the last assertion first restrict to the complementary
idempotents for the four simple pairs. Both Cartan determinants
are $1176$. Use the corner equivalence of
Hu and Xi~\cite[Lemma~3.4, pp.~75--76]{ar14127301}
and the restriction argument of Section~\ref{bf:sec}
throughout, including for projectives at the omitted vertices.
The restriction of $P_{14}$ is $S_9$ and the corresponding module on the Baby Monster side has
layers $4/5/4$. On the Baby Monster side take four syzygies
and then the left mutation replacing projectives $6,10$.
The module with layers $4/5/4$ becomes the simple module $8$. Omit these corresponding
simples. The resulting corners have eleven simples and
Cartan determinant $872$. The restriction of $M$ has layers
$16/6/16$. Indeed it is indecomposable. At rank $12$
it corresponds to the surviving simple $6$, its composition
multiplicities exclude any
projective summand, and omitting vertex $9$ leaves all of its matrix entries on its
support unchanged. For $a=0$ use the order determined by the
projective characters in the table above and the trace form as described below.
For this value of $a$, embed $M$ in $P_{16}$
using its simple socle and take a surjection from $P_{16}$
onto $M$ using its simple head. Thus $M$ is the image of a radical
endomorphism of $P_{16}$. The local symmetric algebra
$\operatorname{End}(P_{16})$ has dimension $3$ and socle dimension
$1$, hence is $k[t]/(t^3)$. The image is too large to come from the
socle. All elements of $\rad\setminus\rad^2$ give the same image.
This proves that the matrices used in the calculation represent the required module.

On the algebra for the exceptional group with eleven indecomposable projectives take a syzygy and a
right projective mutation at $\{2,6,11\}$. The image of $M$
becomes simple $16$. For the Baby Monster at rank $12$ the module $T_6$
is replaced by its fourth syzygy. Apply left mutation at
$\{6,10\}$ and omit $8$. The resulting module without projective summands on eleven
vertices has composition multiplicities $(3,3,5,2,1,5,2,5,7,1,0)$ in increasing vertex
order. Its fifth cosyzygy is simple $6$.

Here and below a mutation at a set replaces the projectives
in that set. Use the left modules and the calculation with
the cone under \emph{Restriction to a corner} in
Appendix~\ref{app:covera}. Thus for left mutation use the
opposite of the endomorphism algebra of the tilting complex,
and for right mutation dualise over the opposite algebra.
Always remove projective summands.
Restrict as before, omitting this sixth pair. The Cartan
determinants of the resulting algebras are both $704$.
\end{proof}

\paragraph{The presentation of $\Omega S_{12}$.}
It suffices to find the covers of $\Omega S_{12}$ and $\Omega^2 S_{12}$
before deciding between the two matrices. On the Baby
Monster side the first three projective covers for $29+74$
in the numbering of this appendix have indices
\[
                  13,\qquad 7+9,\qquad 1+2+5+11+12 .
\]
One can compute them in the order below. For the lattice
$V$ of character $29+74$ only the Hom lattices to the
projectives $6,13$ are nonzero. At $6$ the sole common
coordinate $74$ has $g=0$, so at $13$ the same coordinate
has $g=1$ since $6$ and $13$ have the two constituents
$74,109$ in common and $g=1$ at both. Hence $g=1$ also at $29$.
This determines the parities of the two form valuations for $V$
and hence the projection exponents by the adjoint formula below.
By multiplying by a unit on the component of $V$ for character $29$,
make the two projected coordinates at $13$ equal modulo $5$ in the
chosen bases. Composition into the projectives
now gives the module by reduction, using adjoints to
reverse the maps. To obtain the next cover take a basis
modulo the images of a basis of the radical, map
the corresponding projectives onto the module by lifts
of the former basis and repeat on the kernel.
Duality and the stable equivalence give
$\Ext^j(S_{12},W_2)=0$ for $j=1,2$, since neither positive
of the heads of the first two syzygies of the module with character
$29+74$ contains $T_{13}$. Thus
$\dim\Hom(\Omega S_{12},W_2)=2-1=1$.

This last space contains a map nonzero on restriction by
$e$. Indeed the two common constituents $136,161$ for $P_{12},W_2$
both have $g=1$. At $161$ this follows from the single
common constituent for $P_6,W_2$ and $g=1$ for $P_6,P_{12}$.
Take a map from $P_{12}$ to $W_2$ generating the projected
lattice at $136$ and precompose with a diagonal radical
element on $P_{12}$ with entries $5$ at $136$ and
$-5w_{136}/w_{174}$ at $174$, $0$ elsewhere. Here
$w_h$ denotes the ordinary degree as below. The composite
is primitive on the $136$ axis by $g=1$. Its reduction
is consequently nonzero, and the radical element has
image in $\Omega S_{12}$. This proves the assertion by
evaluation at vertex $12$. If $S_{16}$ occurred in the
head of $\Omega S_{12}$, then the map through it to the socle
of $W_2$ would give another independent map.

Now read off the full cover of $\Omega S_{12}$
from the corner. It is $P_6+P_{10}$. The exact sequence
for this cover gives
$\dim\Hom(\Omega^2 S_{12},W_2)=1-1=0$, again excluding
$S_{16}$ from the head. The next cover is therefore
$P_2+P_3+P_5+P_7+P_8+P_{11}$. For both calculations over
the corner one takes the radical of $eP_{12}$, then the
kernel of the cover, taking the quotient by the images of
the elements of a basis of the radical at each step.

\subsection*{Five further restrictions when $a=0$}
Write $X[d]=\Omega^{-d}X$. The following calculations assume $a=0$.
At each omission the restrictions of the two projectives
correspond by the bimodule argument in Section~\ref{bf:sec}.
Apply each subsequent operation to representatives without
projective summands. At rank $10$ take $Z$ from the fifth
pair of projectives, at vertices $9,8$, and $Y$ from the
original pair at $13,15$. Use the same letters for
corresponding objects and $F$ for the equivalence at each
stage.

There is a unique nonzero stable homomorphism, up to scalar, $Z[9]\to Z$.
Let $C$ be its cone. After discarding projective summands,
both $C[-5]$ on the exceptional side and $F(C)[-6]$ for the
Baby Monster have three indecomposable summands.
Each summand has one-dimensional stable endomorphism ring. On each
side, exactly one of these admits a nonzero stable homomorphism from $Z[t+1]$,
where $t=-5$ or $-6$ is the indicated shift. These distinguished
summands are the simple modules $2$ and $3$, respectively. The choice of
summand is intrinsic since both the cone and $Z[1]$ are shifted by $t$.
After shifting by $[-1]$ on the Baby Monster side the two simple modules
correspond. Removing them gives rank $9$ and determinant
$640$. The following table lists the composition multiplicities
in increasing order of the surviving vertices and the
dimensions of the spaces of stable homomorphisms from $Z[t+1]$.
\[
\begin{array}{c|c|c}
 t &\text{composition multiplicities}&\dim\underline{\Hom}\\ \hline
 -5&(0,1,0,0,0,0,0,0,0,0)&1\\
   &(0,1,1,0,0,3,1,2,2,2)&0\\
   &(1,1,1,1,0,2,0,0,0,1)&0\\ \hline
 -6&(0,0,1,0,0,0,0,0,0,0)&1\\
   &(2,2,1,1,0,1,3,2,1,0)&0\\
   &(1,0,1,0,0,0,2,1,0,0)&0
\end{array}
\]
For these and subsequent decompositions solve the equations
for maps commuting with the elements of a basis of the radical, using
separate matrices at the vertices. Split the images and
kernels of nontrivial idempotents. To obtain the spaces of
stable homomorphisms, factor out the span of the composites through the
indecomposable projectives.

Independently at rank $10$, the stable homomorphisms $Z[4]\to Y$
span a line. A generator has a cone $D$ whose stable
endomorphism ring has dimension $1$.
$D[1]$ is the exceptional simple $1$. For the Baby Monster the unshifted cone has
composition multiplicities $(1,1,0,1,0,0,1,1,0,0)$. With the shift just imposed on the
equivalence for the Baby Monster, the image at rank $9$
of simple $1$ is the restriction of this unshifted
module. On this
corner, left mutation at $\{2,4,9,10\}$ makes the module simple $1$.
This gives the eighth deletion and determinant $480$. To form each
cone, take the cokernel of the map to the direct sum of the target
and the injective hull of the domain, with components the given map
and the inclusion into the hull.

At rank $8$ the restriction of the projective from the seventh
step is a sum of two modules whose stable endomorphism
rings are $k$. Their classes have orders
$10$ and $24$ in the stable Grothendieck group on both sides.
These orders distinguish the summands under the stable equivalence. To
compute the order of a vector $w$ of composition multiplicities in the cokernel of the Cartan matrix
$C$, take the least positive integer $n$ for which $n C^{-1}w^{\mathrm{t}}$
has integral entries. The summand of order $10$ gives simple $11$
on the exceptional side and, after one cosyzygy, simple $10$ on
the Baby Monster side. Omit this pair. Restricting the projective
from the sixth deletion gives simple $6$ on the exceptional
side and, after two syzygies, simple $11$ on the Baby Monster side.
The ninth and tenth
deletions leave ranks $7$ and $6$ with determinants $192$ and
$116$. Finally, the first cosyzygy of the projective restricted at
the ninth deletion gives simple $8$ on the exceptional side and
simple $9$ on the Baby Monster side. Since the shifts agree, the unshifted
equivalence already sends one simple module to the other. Their deletion leaves
rank $5$ with determinant $66$.

\subsection*{Lifting to the block and the equivalence with its Brauer correspondent}
First exclude $a=1$.
Write $A$ for the basic algebra of block $79$, $e$ for the sum
of the first fifteen primitive idempotents, and $W_2$ for the
module with ordinary constituents $136,145,161$ used above.
The first two projectives after $P_{12}$ in the resolution of
$S_{12}$ belong to $\operatorname{add}(Ae)$ by the preceding
calculation. Thus applying $e$ to the presentation of
$\Omega S_{12}$ and evaluating on the projectives gives
\[
 \dim\Hom_{eAe}(e\Omega S_{12},eP_{16})
       =\dim\Hom_A(\Omega S_{12},P_{16})=1.
\]
Indeed $P_{12}$ and $P_{16}$ have only character $161$ in common,
and $P_{16}$ is injective with socle $S_{16}$.

Suppose $a=1$. A direct argument uses the
multiplicity space of character $194$. Since $e\Omega S_{12}$
has $S_6$ in its head, the dimension just computed implies
\[
                    [\soc(eP_{16}):S_6]\le1.
\]
This forces the component of $eP_{16}$ at
$194$ to split off integrally and $S_{11}$ to occur once
in the head of $eP_{16}$.

Write $X$ for the lift of $P_{16}$. Use
$X_i=\Hom(X,P_i)$ for the lattices at the remaining
vertices, acting by composition into the $P_j$. Here
use $P_i$ also for its lift. Taking adjoints gives isomorphisms
$X_i\simeq\Hom(P_i,X)$ and reverses the maps
between projectives, without permuting the vertices.
Thus the head and socle can be computed in this convention.
Write $\Gamma_{ih}$ for the projection of $X_i$ at $h$,
$T_{ih}$ for its intersection with that component. Then
\[
       5\Gamma_{ih}\subseteq T_{ih}\subseteq\Gamma_{ih}.
\]
Indeed $25$ times the coordinate idempotent on $P_i$
pairs integrally with the endomorphism order and pairs to
$0$ modulo $5$ with its radical. Its reduction therefore
lies in the socle of the endomorphism algebra and annihilates
the maps from $X$, since every composite $P_i\to X\to P_i$
is radical and the trace pairing is perfect.

Let $g_{ih}=\dim_k\Gamma_{ih}/T_{ih}$. Write $d_h$
for the multiplicity on $X$ and $b_h$ for the parity
of the valuation of the determinant of the form on this
multiplicity space. Use the parities $s_{ih}$ of the form valuations
for the first fifteen projectives calculated below. The trace
pairing with the adjoint makes $X_i$ self-dual, with
$\Gamma_{ih}$ dual to $T_{ih}$. Hence
\[
                 g_{ih}\equiv d_hs_{ih}+b_h\pmod2.
\]
Indeed the valuation of the Gram determinant on the
projection is $-g_{ih}$. A change of basis adds an even
integer, and the trace weight has valuation $-2$.
Moreover $X_i/\bigoplus_h T_{ih}$ has dimension
$\tfrac12\sum_h g_{ih}$ by self-duality, projects onto
each coordinate quotient and meets each separately in zero.

The single intersections at $3,15,12,11$ give
$b_{201}=b_{200}=b_{161}=1$ and $b_{194}=0$.
The even sum at $13$ gives $b_{145}=1$. Thus the
nonempty intersections give
\[
\begin{array}{c|l|l}
 i & h & g_{ih}\\ \hline
 1&200,201&1,1\\
 2&200,201,194&0,0,0\\
 3,\ 11,\ 12,\ 15&201,\ 194,\ 161,\ 200\ \text{respectively}
               &0\ \text{at each}\\
 6&161,201,194&1,1,\ 0\ \text{or }2\\
 13&145,200,194&1,1,\ 0\ \text{or }2
\end{array}
\]
At $2$ the first two zeros force the third since the
quotient cannot be supported on one axis alone.

For character $194$ choose bases so that the form at each
remaining vertex has valuation $-s_{i,194}$. The values of $s_{i,194}$ are $0,1,0,1$
at $2,6,11,13$, respectively. Let
$\Gamma_{i,194}=5B_i$. With $\vee$ denoting duality for
the form on the common plane, the trace formula gives
$T_{i,194}=5^{1+s_{i,194}}B_i^\vee$.
Thus $B_2,B_{11}$ are unimodular. For $i=6,13$,
$B_i$ is unimodular if $g_{i,194}=2$, and
$B_i=5B_i^\vee$ otherwise. The maps on the remaining
projectives give
\[
 5B_2\subseteq B_{11}\subseteq5^{-1}B_2,\qquad
 5B_2+5B_{11}\subseteq 5B_i^\vee\subseteq B_i
                  \subseteq B_2\cap B_{11}\quad(i=6,13).
\]
In fact the projected valuation between $2,11$ is $1$
both ways. From either of them to $6,13$ it is $1$
and in reverse $0$. At $2,11$ the plane splits off,
so its images lie in the intersections at $6,13$.
In particular a unimodular $B_i$ forces $B_2=B_{11}=B_i$.

Suppose $B_2=B_{11}$. In $X_6/5X_6$ the image of
$\bigoplus_h5\Gamma_{6h}$ has dimension
$\tfrac12\sum_h g_{6h}$ and is annihilated by the radical.
For the dimension, multiplication by $5$ gives an isomorphism
from $(\bigoplus_h\Gamma_{6h})/X_6$ onto this image. For the
annihilation it suffices that every radical map out of
$P_6$ takes each projection into the corresponding
intersection. This holds at $2,3,11,12$ since the
intersections equal the projections, and on the diagonal
by divisibility by $5$. At $1$ the only common coordinate
with $X_6$ is $201$, where the projected valuation of the
map is $1$ and the form parities at $1,6$ agree. Thus
the projected lattices there agree by duality with respect to the symmetrising form.
At $13$ the only such coordinate is $194$, with map
valuation $1$ and $B_6\subseteq B_2\subseteq B_{13}^\vee$.

This already gives two copies of $S_6$ in the socle
if $g_{6,194}=2$. Otherwise the plane splits off at $6$,
with $B_6$ of colength $1$ in $B_2$. Under the isomorphism
$B_6/5B_6\simeq5B_6/25B_6$ by multiplication by $5$,
the subspace $5B_2/5B_6$ gives a second copy of $S_6$ in the socle,
independent of the preceding image, which is zero on this plane.
Indeed its images at $2,11$
are divisible by $5$, the diagonal radical kills it,
and $5B_2\subseteq 5B_{13}^\vee$ gives the same
vanishing at $13$ since the map has valuation $1$.
This contradicts the socle bound.

Thus $B_2\ne B_{11}$ and both $g_{6,194},g_{13,194}$
vanish. The whole $194$ component splits off integrally.
Also $B_2\cap B_{11}$ has colength $1$ in each lattice,
by unimodularity and the two inclusions between them.
Both $B_6,B_{13}$ have this same colength in $B_2$
and so equal the intersection. The radical images at
$11$, after dividing all plane lattices by $5$, generate
$5B_{11}+5B_2+B_6+B_{13}=B_2\cap B_{11}$.
This proves the assertion on the head.
Let $U=\Omega W_2$ and let $p$ be the restriction to $U$ of
the projection $P_{12}\oplus P_{16}\to P_{16}$ from the
projective cover of $W_2$. Lift this cover to a surjection
onto the $5$-permutation lattice lifting $W_2$ by projectivity and
Nakayama's lemma. Its kernel reduces to $U$ by freeness
over $\mathcal{O}$. After restriction by $e$, the summand
at $194$ maps to zero in the lattice of $W_2$, hence
embeds in the kernel with a
retraction induced by $p$. Since $194$ is the only common
ordinary constituent of $P_{11}$ and $P_{16}$, any nonzero
$\pi\in\Hom_{eAe}(eP_{16},S_{11})$ satisfies $\pi(ep)\ne0$.

If $S_{11}$ were absent from the head of $U$, then precomposition
with the restriction of its projective cover would kill this
map. Indeed each summand $P_j$ with $j\ne16$ would contribute
zero by evaluation. For a summand $P_{16}$ with map
$v\colon P_{16}\to U$, the endomorphism $pv$ is radical,
since $U\subseteq\rad(P_{12}\oplus P_{16})$. It is
therefore nilpotent and acts by zero on the one-dimensional
space containing $\pi$. This contradicts surjectivity of the
restricted cover. But $W_2$ is the only nonprojective summand
in block $79$ of the induction of the simple module obtained by reducing
character $99$ of $2\times F_4(2)$. The restriction of $S_{11}$
to this subgroup has zero projection on that block of the
subgroup. Indeed the four Brauer multiplicities are
$(0,0,0,0)$ for either value of $a$. By stable adjunction
there is no nonzero stable homomorphism $U\to S_{11}$. Every nonzero
map to this simple module survives stably, since $U$ has no
projective summand. This contradiction proves $a=0$.

The order calculations follow, including that for the
first fifteen projectives of $79$ for either value of $a$.
Use the symmetrising form over $W(k)$ given by the coefficient of the
identity in the group algebra, as in Section~\ref{bf:sec}.
In both blocks all twenty ordinary
characters are rational and have indicator $+1$, and each
occurs once in some projective, already among the first
fifteen in the case of $79$. Hence the ordinary components
split. Both decomposition matrices have rank $16$, so
duality fixes the simple modules. The projective covers
admit integral perfect symmetric forms. Indeed the duality
lifts by projectivity. By locality its symmetric or
alternating part is invertible, and an orthogonal
constituent of multiplicity $1$ excludes the latter.
Up to a common unit the trace
weights are $w_h/25$, with $w_h=\chi_h(1)$ for block $79$ and
$w_h=\chi_h(1)/625$ for block $8$, using the ordinary characters
of the respective groups. For a projective in which every ordinary
constituent occurs once, let $I_i$ denote its support.
Apply Lemma~\ref{lem:orderpair} to the first fifteen projectives of
$79$ for either value of $a$ and to the full lists for $79$
with $a=0$ and for $8$. The endomorphism order of each projective
in these lists consists of the tuples with common residue modulo $5$ satisfying
$\sum_{h\in I_i}w_hx_h\equiv0\bmod25$.
For $i\ne j$ each intersection $I_i\cap I_j$ has size at most
$2$. Let $a_{ijh}$ be the valuation of the projection at $h$
of the lift of $e_i A e_j$. The difference
$g_{ij}=2-a_{ijh}-a_{jih}$ between the valuations of the
intersection with that axis and the projection is $0$ or $1$,
independent of $h$ and zero for a single common constituent.
Here $e_i A e_j=\Hom(P_i,P_j)$ for left modules, with
composition from left to right. In each ordinary component
write $-s_{ih}$ for the valuation of the form on the multiplicity
space of $P_i$, relative to a fixed form on the ordinary simple.
Taking adjoints gives
$a_{jih}-a_{ijh}=s_{ih}-s_{jh}$. Thus on every triple with
a common constituent
\[
                  g_{ij}+g_{jk}+g_{ki}=0\quad\bmod 2 .
\]

Here is the calculation from the two columns of the table.
Use one variable for each pair with two common constituents.
For each triple the binary matrix has ones precisely at the variables
occurring in that triple. For a pair $i<j$ with constituents
$h<l$ form also the integral vector
$E_{ih}-E_{il}-E_{jh}+E_{jl}$, where $E_{ih}$ denotes the
coordinate vector at $(i,h)$. Write $U'$ for the matrix
whose rows are these vectors.
\[
\begin{array}{c|rrrrrr}
 &\sum |I_i|&\text{variables}&\text{triples}&
 \text{binary rank}&\operatorname{rank}U'&\dim_k A_{\mathrm{basic}}\\\hline
 79\ (1\text{--}15)&54&20&35&19&20&174\\
 79\ (a=0)&57&22&42&21&22&191\\
 8 &59&24&46&23&24&203
\end{array}
\]
For instance, ordering incidences lexicographically, the first
linearly independent columns of $U'$ give a minor of absolute
value $1$ in each case. Each triple contains zero or two
variables. The binary solutions are therefore zero and the
vector of ones. With zero, all off-diagonal lattices in
the calculation would split into their coordinate ideals.
The diagonal radicals would then annihilate those lattices
on reduction. For the first fifteen vertices of $79$ take
just the radicals at $4,5,7,8,9,10,14$. These vertices
are disjoint from $P_{16}$ for either value of $a$, so the
indicated radicals would be central even in the full
block. Together with the socles at the other vertices and
the identity, this gives centre dimension at least
$25$. For either full calculation the same bound using
all vertices is $1+\sum_i(|I_i|-1)$, respectively $42$
and $44$. But the centre of either block has dimension
$20$, since the group class sums lift and project onto
the block centre.

After rescaling the form on each ordinary component and
changing bases, take $s_{ih}\in\{0,1\}$ with first value $0$
in that component. The differences modulo $2$ determine all
these values. Thus $a_{ijh}=(2-g_{ij}+s_{jh}-s_{ih})/2$.
As in Section~\ref{bf:sec}, for two common constituents
$h,l$ the lattice after division by the projected powers of $5$
is the inverse image of a line modulo $5$. Write that line as
$x_l=c_{ij}x_h$. Unit changes of basis act on the $c_{ij}$
for $i<j$ with exponent matrix $U'$ up to signs of rows.
Thus the minors above allow all these $c_{ij}$
to be set equal to $1$ simultaneously. Then $c_{ji}=-w_h/w_l$
by duality with respect to the symmetrising form. This determines the order with its idempotents.
Expanding the $2559$ and $2821$ composable basis products
respectively and reducing modulo $5$ gives the multiplications
used above. In particular the isomorphisms preserve the
projectives and their restrictions to all the indicated
corners.

\begin{Appcoverdtheorem}
Let $F$ be the stable equivalence from block $79$ of $2.{}^2E_6(2)$
to block $8$ of the Baby Monster fixed at the start of this appendix.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F$ lifts to a standard derived equivalence.
\item Block $79$ satisfies condition~\eqref{eq:brauercompat}
for every extension of index prime to $5$ stabilising this block.
\end{enumerate}
\end{Appcoverdtheorem}
\begin{proof}
For $i\ge5$ let $X_i$ denote the image, under all subsequent
operations, of the restriction of the projective at the $i$th deletion.
Let $Y$ be as above, from the original pair $S_{13},T_{15}$.
Denote a left or right mutation at a subset $J$ by $L_J$ or $R_J$ in the
following table. Square brackets denote the shift applied
\emph{before} that mutation. For each step the table gives the
module and the two transformations taking it to simple modules.
A vertex alone means that the module is already simple.
\[
\begin{array}{ccllrr}
\toprule
 \text{step}&\text{module}&\text{block }79&
  \text{block }8&\text{rank}&\det\\
\midrule
12&X_7 & L_{\{3\}}\to4 &[-1],R_{\{5\}}\to7&4&37\\
13&Y&[1]\to3&5&3&13\\
14&X_5&5&[2]\to4&2&6\\
15&X_{13}&[-1]\to10&[-1]\to2&1&2\\
\bottomrule
\end{array}
\]
At the fourteenth deletion the two Cartan matrices, after reordering, are
$\left(\begin{smallmatrix}2&2\\2&5\end{smallmatrix}\right)$.
At the fifteenth the common syzygy gives the two simples at diagonal
entry $5$. Their complements have a single primitive idempotent and
a one-dimensional square-zero radical. In particular both are
$k[t]/(t^2)$.

Over $k[t]/(t^2)$ the only indecomposables are the
two Jordan blocks. Thus the remaining stable equivalence
takes the simple to the simple. Use
Hu and Xi~\cite[Proposition~3.3(4),(1), p.~74]{ar14127301}
after removing projective bimodule summands. This gives
a Morita equivalence inducing the specified stable functor.

At each step the algebras are split and symmetric, so
the complementary idempotents are $\nu$-stable. None has
a semisimple summand. Indeed the diagonal Cartan entries
are at least two throughout, obtained on mutation by
pairing the alternating sums of projectives with the old
Cartan matrix, and on restriction by taking the principal
submatrix. The shifts and the two-term tilting complexes
give standard equivalences, inducing stable equivalences
of Morita type. After each such change the omitted simples
correspond in both directions. By Hu and Xi~\cite[Lemma~3.4, pp.~75--76]{ar14127301},
the stable equivalence restricts to the corners, and the
calculation with the restricted bimodules in
Section~\ref{bf:sec} determines the modules used above.
Now apply Hu and Xi~\cite[Theorem~1.2, p.~62]{ar14127301} in reverse order,
undoing each change of equivalence after lifting. At each stage
use a lift of this particular equivalence on the corners. The lift
can be taken standard by Hu and Xi~\cite[Remark~2.2, p.~66, and the proofs of
Proposition~4.5 and Theorem~1.2, pp.~85--89]{ar14127301}.
This proves the assertion for $F$.

For the last assertion apply Proposition~\ref{bf:main} to
block $8$ of the Baby Monster. First determine the blocks
of the two normalisers in the given embedding.
Write $E=4.\mathfrak{S}_4$ and $K=P\rtimes E$.
Use the normaliser calculation at the beginning of the proof
of Appendix~\ref{app:coverb}, from An and Wilson~\cite[Table~2,
p.~127]{AW04} and the class fusion in \cite{CTblLib}. For the
transposition $t$ of class $2A$ in the $\mathfrak{S}_5$ factor,
$J=\Cent_{\mathbb{B}}(t)$ and
\[
 \Norm_{\mathbb{B}}(P)=K\times \mathfrak{S}_5,\qquad
 \Cent_{\mathbb{B}}(P)=P\times \mathfrak{S}_5,\qquad
 \Norm_J(P)=K\times(\mathfrak{S}_2\times \mathfrak{S}_3).
\]
Here $P$ is Sylow in $J$ and $G$, and $\mathfrak{S}_2=\langle t\rangle$
is central in $G$. By Sylow conjugacy these formulae apply to
any choice of $P$ in $G$. Since
$\Cent_K(P)=P$, $kK$ has one block. In each of the two direct
products the normaliser fixes every block of the centraliser.
The roots are therefore single blocks of the respective
symmetric group factors.

Let $c_+,c_-$ be the idempotents of blocks $107,106$ and
$\alpha$ the quotient character of $J/G$. The automorphism
given by $\alpha$ interchanges $c_+,c_-$ and commutes with
$\Br_P$. Thus it interchanges $a_\pm=\Br_P(c_\pm)$. Its
restriction to $\mathfrak{S}_2$ is trivial. A root with the character of degree $2$ of $\mathfrak{S}_3$ would be fixed, since tensoring with the sign
leaves this character unchanged. Hence the two roots are linear
and both have the sign on $\mathfrak{S}_2$ by faithfulness on $t$.

To distinguish them, write $b_8$ for the idempotent of block $8$.
The component of $\chi_{27}|_J$ in block $107$ has degree
$10\,513\,165\,312$, by summing the degrees in table order
with multiplicities
\[
      (1,0,1,1,0,0,2,0,0,0,1,0,0,0,0,0,0,0,0,0).
\]
This is $2$ modulo $5$. On reduction of a lattice for
$\chi_{27}$ the trace of $b_8c_+$ equals the trace of
$\Br_P(b_8c_+)$, since the trace is constant on every
$P$-conjugacy orbit and the nontrivial orbits have size
divisible by $5$. Therefore $\Br_P(b_8)a_+\ne0$.
The two characters of defect $0$ of $\mathfrak{S}_5$ correspond to the partitions
$(3,2)$ and $(2,2,1)$. By the Pieri rule the only linear
constituent on $\mathfrak{S}_2\times \mathfrak{S}_3$ for the first is the trivial
character, of multiplicity $1$. The second is its sign twist.
Thus the root for block $8$ is $(2,2,1)$ and the root for
$107$ is $\operatorname{sgn}_2\boxtimes\operatorname{sgn}_3$,
again of multiplicity $1$. The blocks of the two normalisers are
$\operatorname{Mat}_5(kK)$ and $kK$ with the same action of
$E$ on $P$.

Projection $x\mapsto xc_+$ takes block $79$ isomorphically
onto block $107$ with inverse $y\mapsto y+\alpha(y)$, since
the fixed algebra of $\alpha$ is $kG$. The sum $a_++a_-$
is the Brauer image of the idempotent of $79$. As $P$ is
Sylow in $G$ and $J$, this is the idempotent of its Brauer
correspondent in $\Norm_G(P)$. The same two maps with $a_+$
in place of $c_+$ give the isomorphism on the normalisers.
By Rickard~\cite[Corollary~3.5]{Rick91}, a standard
derived equivalence for block $8$ and its Brauer correspondent can be chosen.
Composition gives a standard derived equivalence for block $79$
and its Brauer correspondent.

By the calculation of the covering blocks at the beginning of
Section~\ref{gr:15.10}, the outer involution acts by inner
automorphisms on both block algebras. Thus the two-sided tilting
complex is invariant and the quotient in Lemma~\ref{ta:inner} is trivial.
By that lemma the graded derived equivalence is compatible
with the Brauer map for every extension of index prime to $5$ stabilising block $79$. This last argument uses the two-sided tilting complex
for the identity components. It imposes no equivariance requirement on the
individual intermediate mutations.
\end{proof}
\par\endgroup

\clearpage\section{\texorpdfstring{The pair of blocks $257$ and $258$}{The pair of blocks 257 and 258}}\label{app:covere}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\newtheorem*{Appcoveretheorem}{Theorem}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
Let $k=\overline{\mathbb{F}}_5$, $G=6.{}^2E_6(2)$ and
$P\in\operatorname{Syl}_5(G)$. Let $B$ be block $257$
or $258$ of $kG$ in the numbering of CTblLib~1.3.11~\cite{CTblLib}, and let $b$ be
its Brauer correspondent in $\Norm_G(P)$. Number the projectives
of $257$ as follows. Write the indices of ordinary characters in sums.
For $258$ take the complex conjugates.
\[
\begin{array}{c|l@{\qquad}c|l}
i&P_i&i&P_i\\ \hline
1 &529+531+537+541&7 &439+457+481\\
2 &495+513+537+541&8 &437+457+529+537\\
3 &475+529+531&9 &435+455+495+541\\
4 &473+481+489&10&429+473+489+495+513\\
5 &467+489+513&11&427+437+439+457\\
6 &459+467+513+541&12&423+437+475+529
\end{array}
\]
\[
\begin{aligned}
 P_{13}&=455+459+531+541+uP_2,
          & u&\in\{0,1\},\\
 P_{14}&=457+481+489+513+537+vP_1,
          & v&\in\{0,1,2\}.
\end{aligned}
\]
Write $S_i$ for the head of $P_i$.
\begin{Appcoveretheorem}
Let $B$ be either of the two blocks above and let $b$ be its Brauer correspondent.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The defect group of $B$ is $P\cong C_5^2$, and
\[
 b\cong\operatorname{Mat}_3\bigl(k[P\rtimes(C_4\wr C_2)]\bigr),
\]
where the two cyclic factors act by independent powers on $P$ and the involution exchanges coordinates.
\item There is a standard derived equivalence between $B$ and $b$ inducing a graded derived equivalence compatible with the Brauer map for every extension of index prime to $5$ stabilising $B$.
\item The coefficients in the last two columns satisfy $u=v=0$.
\end{enumerate}
\end{Appcoveretheorem}
\begin{proof}
\emph{The six possible matrices.}
Work with $257$. To obtain the lists above, take the
projection of each of the following projective characters
to this block. Write $T(i,j)$ for the product of ordinary
characters $i,j$, the first of defect $0$, and $I_1(r),I_2(r)$ for
the characters of the projective covers with simple heads of
Brauer character $r$, induced from $6\times F_4(2)$ and
$3\times 2.F_4(2)$, respectively.
Take first
\[
\begin{gathered}
 T(229,127),I_2(241),T(207,128),T(231,127),T(209,128),\\
 T(243,127),T(237,127),T(219,128),T(249,127),T(217,128),\\
 T(241,127),I_1(437),T(267,127),T(259,127),
\end{gathered}
\]
and then
\[
\begin{gathered}
 I_2(243),I_1(438),T(5,423),T(433,2),T(269,127),\\
 T(277,127),I_1(451),T(445,2),T(285,127).
\end{gathered}
\]
The first fourteen are independent and span the space of projective
characters by the rank of the ordinary restrictions. The first
four ordinary characters of the block reduce irreducibly.
Indeed each is orthogonal to thirteen independent projectives
in these lists and has pairing $1$ with another. Every simple
constituent annihilates the same thirteen projectives by nonnegativity,
so there is only one and it has multiplicity $1$.

For each of the first fourteen characters take its nonzero
integral subvectors in the rational span of the fourteen
characters. Require each subvector to have entries at most
$1$ at the first four characters.
There are $292$ distinct vectors. Partition each character
as a sum of these vectors, allowing repetitions. In the
order above the numbers of partitions are
\[
             1,1,1,1,1,2,2,2,5,13,5,4,1111,885 .
\]
Take unions of the sets of summands and take the linearly independent
sets of size at most $14$ with sum at most $1$ on each
of the first four characters. There are $88020$ sets after the
fourteenth character. Every indecomposable projective must
occur since these fourteen characters span. Requiring all
nine further characters to be nonnegative integral
combinations leaves the six lists above.

\emph{The subgroup and two indecomposable $5$-permutation modules.}
Take $D=\Omega_{10}^-(2)$ in $G/\Zent(G)$.
Its inverse image is $H=\Zent(G)\times D$, by perfection and
the trivial multiplier
(\href{https://brauer.maths.qmul.ac.uk/Atlas/clas/O10m2/}{ATLAS,
$\mathrm{O}_{10}^-(2)$}). Take $P$ in $D$ acting by independent
rotations on two perpendicular spaces of dimension $4$ and minus type
and fixing a plane of minus type. Write $Q$ for the first
coordinate subgroup of order $5$. In $D$ it centralises
$\Omega_6^+(2)=\mathfrak{A}_8$ on the orthogonal complement of its
space of dimension $4$. Thus
\[
 \Cent_G(Q)=\Zent(G)\times Q\times \mathfrak{A}_8,\qquad
 \Norm_G(Q)=\Norm_H(Q)=\Zent(G)\times((Q\times \mathfrak{A}_8)\rtimes C_4).
\]
Indeed $G$ has just one class of order $5$ with
centraliser order $604800$. The field automorphism of
$\mathbb{F}_{16}$ of order $4$ realises a generator of
$\operatorname{Aut}(Q)$ on the space of dimension $4$, with an odd
permutation on its orthogonal complement to correct the Dickson
invariant. Take a transposition for this correction.

Write $\lambda$ for the central character of $257$.
In inducing from $H$ use this character on $\Zent(G)$.
For $D$ take the trivial module and the principal block
component $L_0$ of the permutation module on the $495$
nonzero singular vectors. The latter module has ordinary constituents $1,2$,
by the fusion from $2^8{:}\mathrm{O}_8^-(2)$. It is
indecomposable, since character $2$ has value $-1$ on the
elements of order $5$ acting nontrivially on both spaces of dimension $4$.
The sum has value $15$ when just one of the two actions is nontrivial
and $0$ when both are nontrivial, so its vertex is $Q$. The constant vector and
augmentation give maps both ways with the trivial module,
since the trivial module belongs to the principal block.

The two inductions projected to $257$ have characters
\[
       423+427+439,\qquad 423+475+P_3+P_{11}.
\]
For these scalar products lift the class fusion in CTblLib of $D$
into $G/\Zent(G)$ first to the double and triple covers.
There is a unique class fusion lifting the given one in each case,
and the two inverse images in $G$ intersect in a single
class for each of the $115$ classes of $D$. To calculate
sections at a generator $x$ of $Q$, use the four possible
fusions of $Q\times \mathfrak{A}_8$ into $D$ taking $x$ to class
$5A$. All four give the same expansions at $xy$ for
$5$-regular $y\in \mathfrak{A}_8$. With the simple modules of $\mathfrak{A}_8$
denoted by their degrees, using $21$ in the principal
block, these are
\[
\begin{array}{c|l}
423&1+7\\
{427+439}&2\cdot21+43\\
 L_0&2\cdot1+13
\end{array}
\]
The last two expressions are the Brauer characters of the projective
covers of the simples of degrees $21,1$.

In the first induction character $423$ splits off, since no
projective meets both it and the other two characters, as in
Appendix~\ref{app:coverd}. It gives the $5$-permutation
module $S_{12}$. For the remaining summand $W$,
$\dim W(Q)=85$. On restriction to $P$ the first induction
before projection has a permutation basis on the cosets of $H$,
since the inducing character is linear and trivial on all $5$-subgroups of $H$.
The number of fixed cosets is $|\Norm_G(P):\Norm_H(P)|=3$
by Sylow conjugacy in $H$ and the normaliser orders calculated
at the end of this proof. Thus $\dim W(P)\le3$. On a permutation
basis for $P$ the $P/Q$-fixed points among the $Q$-fixed points
give $\dim W(P)\equiv85\pmod5$, so $W(P)=0$.
All subgroups of order $5$ are conjugate. Hence $W(Q)$ is projective
over $k[\Norm_G(Q)/Q]$ by Brou\'e~\cite[Theorem~3.2]{Broue85}.
Its restriction to $\mathfrak{A}_8$ is the indecomposable projective
of the character calculated above. Thus $W$ is indecomposable
of vertex $Q$, since the quotient is indecomposable
and no projective column occurs in $427+439$.
For the second induction the section of $423+475$ is $2\cdot1+13$,
so projection to $257$ does not kill the Brauer quotient at $Q$.
The equality of the two normalisers and Green correspondence give a single
summand $J$ of vertex $Q$ and otherwise projectives.
Its quotient at $Q$ restricts on $\mathfrak{A}_8$ to the projective
cover of the trivial module.

The summand $P_{11}$ may be removed. The Green
correspondents of $J,W$ are inflated projectives for
$\Norm_G(Q)/Q$ with the stated restrictions to $\mathfrak{A}_8$.
By Lemma~\ref{lem:linehom} the Brauer construction induces
isomorphisms from the spaces of stable homomorphisms between
$J,W$ to the homomorphism spaces between these projectives.
There are no nonzero maps between the correspondents even on $\mathfrak{A}_8$,
by its Cartan matrix. The head
of $W$ is $S_{11}$, since it has factors $2S_{11}+S_7$
and is fixed by duality followed by outer conjugation,
as explained below. The augmentation of $L_0$ gives a
surjection of the second induction onto $W$. Its
restriction to $J$ factors through projectives, hence
lifts through $P_{11}\to W$. The entire surjection thus
lifts to a surjection onto $P_{11}$, by minimality.
Consequently $P_{11}$ splits off. Inspection of the
columns now leaves
\[
              J=423+475\quad\text{or}\quad
              J=423+475+P_3
\]
in ordinary characters.

For the duality argument consider the block of $\widehat G=G.2$
covering the orbit of the two blocks.
Indeed, writing $e,e'$ for the interchanged block idempotents,
$e$ is full in the $e+e'$ algebra of $\widehat G$ and its corner
is the original block algebra of $G$. This holds also over the
splitting valuation ring. Induction thus preserves multiplicities,
heads and endomorphism spaces. The twenty induced ordinary characters
are distinct and have Frobenius--Schur indicator $+1$, and
their restrictions to the $5$-regular classes span the Brauer
character space, so all the induced simples are self-dual.
On $257$ the resulting duality sends $M$ to $M^\#$,
the dual of $M$ conjugated by the outer coset.
This duality fixes $S_{12},W,J$. Indeed choose $D$
using the subgroup $\mathrm{O}_{10}^-(2).2$ in
$ {}^2E_6(2).2$. The class fusion in CTblLib agrees on its derived
group with the fusion used above and the outer coset
maps outside $ {}^2E_6(2)$. Thus a representative of the
outer automorphism normalises $H$. The two modules
are invariant under the combined duality, since the
central character is inverted by the outer coset and
the two permutation modules on $D$ are preserved.
Uniqueness of the nonprojective summands at each vertex
order now gives the assertion. In particular the extension
defining the Green correspondent of $J$ is fixed under
this duality, after conjugating the representative to
stabilise $Q$.

\emph{The orders on the first projectives.}
Work over $\mathcal{O}=W(k)$. Use the trace and adjoint calculations of Appendix~\ref{app:coverd}
on the induced block. The induced ordinary characters are rational.
Each occurs on at least one of the first twelve projectives,
and with multiplicity at most $1$ on each of them.
The trace weights are $\chi_h(1)/25$
up to a common unit, since both the ordinary degrees
and the group order double. The forms on the projectives
are symmetric and perfect by the same argument, since
every projective has an orthogonal constituent of
multiplicity $1$. For multiplicities $d_{ih}$ write
$\epsilon_{ih}$ for the valuation modulo $2$ of the determinant
of the form on the multiplicity space. For the Hom lattice at
distinct $i,j$ let $g_{ijh}$ be the length of the
projection modulo the intersection at $h$. Then
\[
\begin{gathered}
 0\le g_{ijh}\le d_{ih}d_{jh},\qquad
 g_{ijh}\equiv d_{ih}\epsilon_{jh}
                  +d_{jh}\epsilon_{ih}\pmod2,\\
 2\max_h g_{ijh}\le\sum_h g_{ijh},\qquad
                  \sum_h g_{ijh}\equiv0\pmod2 .
\end{gathered}
\]
Indeed the Gram determinant on a matrix space uses
each form determinant to the power given by the opposite
multiplicity. The other assertions follow from the
self-dual lattice modulo the intersections, as for the
constituent of multiplicity $2$ in Appendix~\ref{app:coverd}. Also on a
repeated component the reduction of $25$ times the coordinate idempotent
belongs to the socle, since the trace of any radical
element on the reduced ordinary lattice is $0$. Thus
$5$ times the projected lattice lies in
the intersection, as follows by applying this idempotent
multiple to the radical maps and dividing by $5$.

Set the first $\epsilon_{ih}$ with $d_{ih}$ odd to $0$
for each constituent by scaling the form on its irreducible module over the fraction field. Substitution
in the congruences modulo $2$ gives a one-dimensional solution space over $\mathbb{F}_2$
in each of the six cases. The zero solution would make
the diagonal radicals at $4,5,7,10,11$ central on
reduction. In fact none of their ordinary constituents has a repeated
occurrence in any column, so all their off-diagonal
Hom lattices would split into coordinate ideals.
Together with the other nine socles and the identity
this gives centre dimension at least $23$ instead of $20$.
Thus the nonzero solution holds. Each column used in the three
corners below has entries $0$ or $1$. The table gives the dimension, the
number of pairs with two common constituents and both lengths $1$,
and the rank of the exponent matrix $U'$ for these pairs,
as in Appendix~\ref{app:coverd}.
\[
\begin{array}{c|c|rrr}
 &\text{vertices}&\dim&\text{pairs}&\text{rank}\\ \hline
 \text{all}&1,\ldots,12&123&13&13\\
 u=0&1,\ldots,13&143&16&16\\
 u=v=0&1,\ldots,14&178&21&21
\end{array}
\]
Only $(10,14)$ in the full calculation has two common constituents
with lengths $0$. The exponent matrix has full row rank. Thus
taking Smith normal form over $\mathbb{Z}$ and extracting roots in
$k^\times$ allow the lines to be normalised modulo $5$ as above.
This specifies the multiplications
used below.

\emph{The resolution of $W$.}
For either $W$ or $J$ the four even syzygies in a period
of length $8$ are $5$-permutation modules. Indeed their Green
correspondents are the four twists of the inflated
projective by characters of $C_4$. Two syzygies give a
generator of the twists. To see this let $I$ be the
augmentation ideal of $\mathcal{O} Q$ and let $\theta$ be the
faithful character of $C_4$ lifting its action on $I/(I^2+5I)$.
Project $x-1$ onto the $\theta$-eigenspace in $I$. The result
generates $I$ by Nakayama's lemma and its annihilator is
generated by $\sum_{y\in Q}y$. Tensor the resulting resolution with the projective
for the complement and induce. By the observation following
Lemma~\ref{lem:linehom}, the additional summands are projective.
This holds for the lattices too, by lifting the decomposition
of the $5$-permutation modules. Thus
minimal syzygies of even degree of the $5$-permutation lattices
lifting $W,J$ are again $5$-permutation lattices. There are no
nonzero stable homomorphisms between distinct twists of the same module.
Indeed on $\mathfrak{A}_8$ the simple module occurs in its projective cover
only in the head and socle. These have the same extension to
the complement of $Q$ by symmetry.

Write $W_n=\Omega^n W$. For the first twelve vertices
let $e$ be their sum. The module $eW$ is the largest
quotient of $eP_{11}$ supported at $7,11$, since killing
the other vertex spaces and the submodule they generate
gives precisely $2S_{11}+S_7$. In the following table
compute syzygies by taking kernels of covers on this
corner and cosyzygies by taking cokernels of injective
envelopes. In the last column are images of maps from
the $n$th syzygy into the $n$th cosyzygy, computed by
composing bases of the Hom spaces through the indicated
projective. The entries are the composition factors.
\[
\begin{array}{c|c|c|l}
 n&\text{head}&\text{through}&\text{images}\\ \hline
 1&8&&\\
 2&1&8&S_1,\quad 2S_1+S_2+\mathfrak{S}_3\\
 3&1,6,9&1&S_6+S_9
\end{array}
\]
Such maps lift if all preceding covers belong to the corner.
This follows by evaluation for maps from a corresponding
projective and by symmetric duality for maps to it.

The first cover is $P_{11}$. In $W_1$ the only omitted
coordinate is at $14$, at character $457$. The three lengths
there for $(11,8),(8,14),(11,14)$ are $1,1,0$, respectively.
Hence the first two projected exponents add to the third,
and composition through $8$ generates that coordinate
since $W$ vanishes at $8$. Indeed the component at $8$
of $W_1$ is the whole space of maps from $P_8$ to $P_{11}$
after reduction. The calculation of the head on the corner
shows that this component is generated over $\End(P_8)$
by one element. Its lift must generate the projected lattice at
$457$. Thus $W_1$ has cover $P_8$
and $W_2$ has character $529+537$. Since $W_2,W_{-2}$
are $5$-permutation modules with lifts of this same character,
$\dim\Hom(W_2,W_{-2})=2$. The two independent maps
in the table exhaust this dimension. An omitted head
would give a further map to the dual socle vanishing
on the corner. Thus $W_2$ has cover $P_1$, and $W_3$
has character $531+541$.

The following calculation gives the index at $14$ for this last
cover when $v>0$. For $i=1,8$ take the lattice of maps from $P_i$
to $P_{14}$, using adjoints when reversing the cover.
On the two components $A_0=\{529,537\}$ the map $P_1\to P_8$
attains the least valuations of the two projections of the
lattice of homomorphisms. Indeed at vertex $1$ the kernel
defining $W_2$ is the whole lattice of maps from $P_1$ to $P_8$
since $P_{11}$ is disjoint from $P_1$. A generator over the
endomorphism order of $P_1$ must generate both projections.
Let $A_1=\{531,541\}$. Let $U$ be the subspace given
by the lattice for $(1,14)$ modulo its intersections
in the individual components. Write
\[
 l=\dim U-\dim(U\cap A_0)-\dim(U\cap A_1),
\]
where a set of constituents denotes its coordinate space. On each
$h\in A_0$ the colength of the image of the projection
for $(1,14)$ in that for $(8,14)$ is
\[
            (d_{14,h}+g_{8,14,h}-g_{1,14,h})/2.
\]
This follows by comparing the two Gram determinants,
since the leading scalar on $8,1$ times its adjoint has
valuation $1$. Projecting the first lattice onto $A_0$
adds $(\sum_{A_0}g_{1,14,h}-l)/2$ to the colength.
Indeed $U$ equals its orthogonal complement for the
residue trace pairing, so the orthogonal complement
of its projection to $A_0$ is $U\cap A_0$ there.
The target kernel is the intersection with $A_0$ in
the lattice for $(8,14)$, whose only further constituent is
$457$ of length $1$. Its colength in the projections
is $(\sum_{A_0}g_{8,14,h}+1)/2$. Subtracting gives
$v-l/2$, which must vanish by surjectivity.
For $v=1$ the four lengths on $(1,14)$ are $0$ by
the parity equations, a contradiction. For $v=2$
each is even and at most $2$. Since $l=4$, all four
are $2$ and $U$ is the graph of an isomorphism
between the two sets of coordinates.

Next $\dim\Hom(W_3,W_{-3})\le2$. Indeed applying Hom
to the cover sequence of $W_2$ and its dual gives the
upper bound
\[
 [W_{-3}:S_1]-[W_2:S_1]+\dim\Hom(W_2,W_{-2})=2-2+2 .
\]
The term $\operatorname{Ext}^1(W_2,W_{-3})$ vanishes by shifting
to the space of stable homomorphisms from $W_4$ to $W_{-2}$, which
correspond to distinct twists. Since $W_{-3}$ is dual to $W_3$
and the duality fixes the simples, each multiplicity $m$ in the
head of $W_3$ gives $m^2$ independent maps to the corresponding
part of the socle of $W_{-3}$. Thus the head has length at most $2$.
If there were two composition factors, they would be distinct
and the two resulting maps would span $\Hom(W_3,W_{-3})$.
The last entry of the table then forces $6,9$, but
neither projective contains $531$. A single simple head with index
at most $12$ is impossible, since the head on restriction
to the corner has three constituents.
Vertex $14$ misses $531$ for $v=0$. For $v=2$ the graph
condition just proved splits the intersection on $A_1$
into the two separate coordinate lattices. This is the
component of $W_3$ at $14$. Its products back to $1$
remain in the sum of the separate axes, which cannot
generate the whole component there. Indeed the diagonal
order at $1$ intersected with $A_1$ contains a nonzero
line of trace $0$ modulo $25$ at valuation $1$, while
the separate axes start at valuation $2$. Thus the
head is $13$. Duality and periodicity now give the
indices of the eight successive projective covers
\[
                 11,8,1,13,13,1,8,11 .
\]

For a simple $S_j$ restrict to $Q\times \mathfrak{A}_8$ and take
$\Hom_{k\mathfrak{A}_8}(P_{21},S_j)$, where $P_{21}$ here covers
the simple of degree $21$ in the principal block. The number of
nonfree indecomposable $kQ$-summands, counted with multiplicities,
is the sum of the four head multiplicities at $j$ for the even
syzygies of $W$. Indeed, stable adjunction for all four twists computes
the $Q$-invariants modulo the image of the norm on this space,
by projectivity of the coefficient. Each nonfree Jordan
block contributes one. Restricting the Brauer characters
along the same fusions as before gives dimensions modulo
$5$ in vertex order
\[
                (3,-u,0,0,0,0,0,3,0,0,1,0,1,0).
\]
Vertex $2$ does not occur among the four heads, so $u=0$.

\emph{The resolution of $J$.}
Suppose now $v=2$. First exclude the larger character
$423+475+P_3$ for $J$. It has character $475$ with multiplicity $2$.
Apply the same length and parity equations with $J$
adjoined to the projectives. They apply since the
opposite maps pair perfectly when one argument is
projective and composites on that projective are radical.
The induced $J$ has a perfect symmetric form by lifting
duality of $5$-permutation modules and using the single
orthogonal constituent $423$. At $P_3$ the lengths on
$475,529,531$ are $0,0,0$. At $P_{12}$ those on
$423,475,529$ are $1,0,1$ or $1,2,1$.

Take a primitive skew-adjoint endomorphism of the
induced lattice of $J$. The generic skew-adjoint space
is one-dimensional and supported on $475$. Its reduction
is nonzero by saturation and nilpotent since the adjoint
induces the identity on the residue field of the local
endomorphism algebra. Thus it acts nilpotently also on
each projected plane modulo $5$. On the plane at either
projective the intersection equals the projection or $5$
times the projection. After rescaling, the plane form
is unimodular. Any nonzero skew-adjoint operator on its reduction
has rank $2$, so the endomorphism carries each projection
into $5$ times itself. Hence its reduction acts by zero
at $3$ and can act nontrivially only at $12$ with length
$2$ on the plane. There the intersection of the plane with
$5$ times the lattice is $25$ times the projection.
Thus the operator cannot carry that projection into
$25$ times itself, since its reduction is nonzero.
Dividing it by $5$ therefore gives a nonzero skew-adjoint
operator modulo $5$ on the plane. It has rank $2$, so the
modular image at $12$ has dimension $2$.
There is no loop at $12$, since the products through
$3$ and $8$ give independent elements of the endomorphism order supported on
$475,529$ and $437,529$ with nonzero coordinates of valuation $1$,
respectively, and the socle also lies in the radical
square. Thus the image would be $2S_{12}$, contradicting
$\dim\Hom(S_{12},J)=1$ by the ordinary scalar product
of the permutation summands.

Consequently $J$ has layers $12/3/12$. Write
$J_n=\Omega^n J$. On vertices $1,\ldots,13$ form the
largest quotient of $P_{12}$ supported at $3,12$,
which has exactly these factors. The first two corner
syzygies have heads $8$ and $2,7,8$, respectively.
The first admits two independent maps to the first
cosyzygy through the projective at $12$ in this corner. The second
admits a map to the second cosyzygy through $8$ nonzero
precisely at $2,7$, by the same calculation as for $W$.
$\dim\Hom(J_1,J_{-1})\le2$ by the cover sequence,
since $\operatorname{Ext}^1(J,J_{-1})=0$ by distinct
twists. Thus the first head is supported on the corner as before.
The characters of $J_1$ and $J_2$ are $437+529$ and $457+537$, respectively.
Hence $\dim\Hom(J_2,J_{-2})=2$ by base change.
Two head factors would have to be $2,7$ by the map
just described. But their projectives meet the support
of $J_2$ in disjoint subsets and would split its lattice into
the two ordinary components. A single simple head with index
at most $13$ is again impossible, since the head on restriction
to the corner has three constituents. Thus $J_2$ has head $14$.
Its socle is $8$, the socle of the preceding cover.
Thus $J_{-2}$ has head $8$.

Let $t_i$ be the head multiplicities of $J_4$. By duality
and period $8$ the socle of $J_4$ has these
multiplicities. This is the socle of the cover of $J_3$,
since $J_3$ has no projective summand. Thus the $t_i$
also give the head of $J_3$.
Replace $P_{21}$ by the projective cover of the trivial
$\mathfrak{A}_8$-module in the Hom space above. For $j=1,4,5$ the dimensions
modulo $5$ are $4,1,1$, respectively. Only the quadratic twist
can contribute there, since the other three heads are $12,14,8$. Every nonfree
indecomposable over $Q\rtimes C_4$ in these three
coefficient modules therefore has socle of weight $2$
relative to the twist for $J$. Its head has the same
weight by duality. Indeed the reference extension is
fixed by this duality and conjugation by the outer representative
fixes the quotient acting on $Q$ since $\operatorname{Aut}(Q)$
is abelian. The duality on the coefficient module follows
by the perfect trace pairing for the projective coefficient.
Successive weights in such a uniserial module differ by
a generator and its length is at most $4$. Hence the
length is $1$ and $t_1\ge4$, $t_4,t_5\ge1$.

The cover of $J_2$ and its dual give, as for $W_2$,
\[
 \dim\Hom(J_3,J_{-3})
 \le [J_{-3}:S_{14}]-[J_2:S_{14}]+\dim\Hom(J_2,J_{-2})
 =21-4+2=19 .
\]
The maps from the head to the dual socle give
$\sum_i t_i^2\le19$, so $t_{14}\le4$. The composite
$J_3\hookrightarrow P_{14}\twoheadrightarrow J_{-3}$
has rank at least $21-4=17$ on the $14$ component.
It is therefore outside this subspace and the bound
drops to $18$. Thus the head is $4S_1+S_4+S_5$.
Subtraction from the projective characters gives
\[
       J_3=481+489+513+2P_1,\qquad
       J_4=467+473+489+2P_1 .
\]
The module induced from $J_4$ to $\widehat G$ is
self-dual by period $8$. This even syzygy is a $5$-permutation
module, since the even syzygies of the Green correspondent
are twists of inflated projective modules. Its lift as a
$5$-permutation lattice admits a perfect symmetric form.
Indeed a self-duality lifts by base change for Hom between
$5$-permutation lattices, and one of its
symmetric and alternating parts must be invertible by locality.
The latter is impossible on an orthogonal constituent of multiplicity $1$.
On the generic fibre the four constituents of multiplicity $2$ give one
skew-adjoint endomorphism each, and the constituents of multiplicity $1$ give none. The dimension
$4$ persists on reduction, since antisymmetrisation is an
integral projection at $5$. Yet the quotient of the head
consisting of four copies of the induced $S_1$ gives at least
six independent alternating forms by composition with the quotient map in both arguments. Tensor the
invariant form of that simple with alternating or symmetric
forms on the multiplicity space according as its form is
symmetric or alternating. The resulting dimensions are $6$
and $10$, respectively. Under the perfect symmetric form these forms
correspond to skew-adjoint endomorphisms, a contradiction.

This excludes $v=2$. Thus $u=v=0$ and the full basic
algebra has dimension $178$. Complex conjugation gives
the same calculation for $258$.

\emph{The tilting complex.}
Keep $P_5$ in degree $0$ and replace each other $P_i$
by the complex $P_i\to P_5^{m_i}$ of a minimal left approximation
by sums of $P_5$ in degrees $-1,0$. This is a tilting complex by the argument
of Appendix~\ref{app:coverf}. The equivalence may be taken standard
by Rickard~\cite[Theorem~6.4]{Rick89}, \cite[Corollary~3.5]{Rick91}.
Compare its endomorphisms with a basic algebra of the principal
block of $K=\mathrm{GO}_8^+(2)$, the table
$\mathrm{O}_8^+(2).2$. Fixing both
$P_3,P_5$ gives a basic algebra of the principal block of $\Omega_{10}^+(2)$.

In either orthogonal block the character tables give
twenty rational ordinary characters of indicator $+1$
and fourteen Brauer characters, with
no repeated constituent in any projective indecomposable character.
The basic algebra has dimension $171$.
The numbers of pairs with $0,1,2$ common constituents
are $52,19,20$. The parity equations of
Appendix~\ref{app:coverd} have rank $19$, with the vector
of ones as nonzero solution. With zero, products of two
radical elements at the trivial simple would have
coordinates divisible by $25$ in the diagonal order.
Such elements reduce into the one-dimensional socle,
whereas the diagonal radical has dimension $3$.
This contradicts vanishing of first cohomology, since
both groups have perfect derived group of index prime
to $5$. The matrix of unit changes has rank $20$,
giving the order as before.

Compute the two-term complexes on right projectives and
their endomorphisms by chain maps modulo homotopy, with
the basis choices in Appendix~\ref{app:coverf}. In increasing order of the
indices of the irreducible Brauer characters of the orthogonal groups,
the primitive idempotents correspond to the following summands.
\[
\begin{array}{c|l}
  \text{fixed}&\text{summands in order}\\ \hline
 5&11,12,10,9,7,3,8,4,13,2,14,1,5,6\\
 3,5&11,12,9,8,7,13,3,10,14,4,1,6,2,5
\end{array}
\]
For the three algebras use the basis of block
$73$ in that appendix with $5,25$ in place of $7,49$
and $w_h=\chi_h(1)$. In particular take the least nonnegative
residues modulo $5$ in the diagonal basis and in the
reverse direction for the pairs with both lengths $1$. For $257$ set $s_{ih}$ using the
lengths $g_{ijh}$ with $j$ the first vertex containing $h$,
taking $s_{jh}=0$. Use the two separate coordinate
vectors multiplied by $5$ for $(10,14)$ and $(14,10)$.
For the two orthogonal algebras take the opposite
with the transposed bases. This does not change their
isomorphism types since inversion fixes the principal
blocks and their simple modules.

In each orthogonal algebra the first basis vectors
in the spaces $e_i A e_j$ with two common ordinary
constituents represent the $40$ arrows. Order the pairs
$(i,j)$ lexicographically. For the first line of the
table their images have the following coordinates
in the endomorphism algebra, read from left to right and from top to bottom.
\[
\begin{array}{*{5}{c}}
(1,3)&(1,0)&(1,0)&(1,3)&(3,4)\\
(3,4)&(1,2)&(1,0)&(1,0)&(1,1)\\
(1,0)&(1,0)&(1,0)&(1,0)&(1,3)\\
(1,0)&(0,1)&(0,4)&(3,2)&(1,0)\\
(3,0)&(1,4)&(0,1)&(1,0)&(2,3)\\
(1,0)&(2,0)&(0,1)&(1,0)&(1,0)\\
(0,2)&(0,1)&(1,0)&(1,0)&(2,0)\\
(1,0)&(1,0)&(1,0)&(1,0)&(0,1)
\end{array}
\]
For the second line the coordinates are
\[
\begin{array}{*{5}{c}}
(1,0)&(2,2)&(1,2)&(4,0)&(2,4)\\
(2,0)&(0,1)&(3,3)&(4,2)&(2,4)\\
(1,0)&(2,2)&(3,0)&(3,0)&(1,1)\\
(2,2)&(4,0)&(1,0)&(0,3)&(2,3)\\
(3,0)&(1,0)&(0,1)&(2,1)&(0,1)\\
(0,1)&(1,2)&(0,1)&(0,3)&(2,0)\\
(1,0)&(0,3)&(1,0)&(0,1)&(0,1)\\
(1,0)&(0,1)&(1,0)&(1,0)&(1,0)
\end{array}
\]
Extending along paths as in Appendix~\ref{app:coverf}
gives invertible maps on the $92$ nonzero Hom spaces
in each case. They preserve the $14$ identities and
satisfy the multiplication equations for all $2229$
and $2271$ composable pairs of basis elements,
respectively.

\emph{The normaliser in the orthogonal group.}
Write $L=\Omega_8^+(2)\lhd K$ and take $P$ to be
the subgroup on the two spaces of dimension $4$ above.
Let $H_0=\Norm_L(P)$ and $N=\Norm_K(P)$. These spaces are
distinguished by their kernels, so a normalising element
permutes them. On each, the norm form from $\mathbb{F}_{16}$
to $\mathbb{F}_4$ followed by trace to $\mathbb{F}_2$ is
preserved by the torus of order $5$ and by field automorphisms.
The centralising scalars have norm $1$, and the field
automorphisms give all four automorphisms of the torus.
Hence
\[
     \Cent_K(P)=P,\quad N=P\rtimes(C_4\wr C_2),\quad
     |N|=800,\quad |H_0|=400 .
\]
The index follows also from the Frattini argument.
In particular $kN$ has a single block.

Apply Propositions~\ref{dnew:geomtor} and~\ref{dnew:top} to $L$
with the extension $K$. Indeed $q=2$, $p=5$,
$\operatorname{ord}_5(2)=4$ and $n=4$. In split type $\mathsf{D}_4$
the torus of type $121324$ has order $(2^2+1)^2=25$,
so its Sylow $5$-subgroup is conjugate to $P$. The principal
block has defect group $P$ of maximal rank $2$.
The resulting graded equivalence is over $K/L\simeq N/H_0$
and has the principal block of the normaliser
as the identity component on the local side. On forgetting the grading one obtains the principal
blocks of $K$ and of $N$. To see this, the principal idempotent
of $kL$ is $K$-invariant, every covering block has full defect
by the coprime index, and there is only one such block by
Brauer correspondence since $kN$ has one block. The same
argument applies on the local side, where $H_0$ already has
normal self-centralising Sylow subgroup $P$. This gives the
required derived equivalence directly for the orthogonal group.

\emph{The Brauer correspondent and the graded derived equivalence.}
The calculation at $Q$ gives $\Cent_G(P)=\Zent(G)\times P\times C_3$
by centralising a $5$-cycle in $\mathfrak{A}_8$. Every element of
order $5$ lies in $336$ Sylow subgroups, since these
centralise it and $\mathfrak{A}_8$ has $336$ Sylow $5$-subgroups.
Counting pairs of a Sylow subgroup and a nonidentity
element gives $|\Norm_G(P)|=24\cdot604800/336=43200$.
Let $N_0=\Norm_G(P)$. There are exactly three blocks of $\Cent_G(P)$
above the chosen faithful character $\lambda$ of $\Zent(G)$, one for
each character of the factor $C_3$. They form one $N_0$-orbit.
Indeed $G$ has only one block of full defect over $\lambda$ by the
ordinary block count. By Brauer's first main theorem the same holds
for $N_0$. Every block of $N_0$ has full defect since
$P$ is a normal Sylow subgroup. Each orbit sum of the three
centraliser idempotents is a nonzero central idempotent of
$kN_0 e_\lambda$, so there can be only one orbit.

Let $a$ be the block idempotent of $k\Cent_G(P)$ over $\lambda$
and the trivial character of the factor $C_3$ in $D$. On the fixed plane the orthogonal group is
$\mathfrak{S}_3$. The normaliser of $P$ in $D$ consists of the
pairs in $N\times \mathfrak{S}_3$ with equal Dickson invariants,
since the plane is precisely the fixed space of $P$.
It has order $2400$ and quotient $N$ by the residual
$C_3$. Hence $\Norm_H(P)$ fixes $a$ and has order
$6\cdot2400=43200/3$, so is its entire stabiliser.
Averaging on $C_3$ and taking the central character
therefore gives an isomorphism of the corner at $a$ with $kN$.
Conjugating $a$ to each of the three orthogonal idempotents
gives the matrix algebra in the
statement, of dimension $9\cdot800=7200$. Composing the equivalence
given by the tilting complex with the equivalence for the principal block of $K$
and this Morita equivalence gives a derived equivalence of $B$ and $b$.
It may be taken standard by Rickard~\cite[Corollary~3.5]{Rick91}.

By Section~\ref{gr:15.10} the outer involution interchanges
$257$ and $258$. Thus every element of an extension
of index prime to $5$ stabilising $B$ acts on $G$ by an inner automorphism.
A representative normalising $P$ acts by conjugation by an
element of $\Norm_G(P)$, so the two-sided tilting complex is invariant.
Lemma~\ref{ta:inner} with trivial quotient now gives~\eqref{eq:brauercompat}.
\end{proof}
\par\endgroup

\clearpage\section{\texorpdfstring{Mutations for block $73$}{Mutations for block 73}}\label{app:coverf}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\newtheorem{Appcoverftheorem}{Theorem}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
Let $k=\overline{\mathbb{F}}_7$, $G=2.{}^2E_6(2)$ and
$K=2.F_4(2)\le G$. Take $D\in\operatorname{Syl}_7(K)$,
so $D\cong C_7^2$ is also Sylow in $G$. Write $B$ and
$H$ for the faithful blocks $73$ of $kG$ and $58$ of
$kK$, respectively, in the numbering of CTblLib~1.3.11~\cite{CTblLib}.

\begin{Appcoverftheorem}
Let $B$ and $H$ be the two faithful blocks specified above.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a standard equivalence $D^b(B\text{-}\mathrm{mod})
\simeq D^b(H\text{-}\mathrm{mod})$. On the split basic algebras this equivalence
is defined over $\mathbb{F}_7$.
\item There is a standard derived equivalence of $B$ with its Brauer
correspondent, and $B$ satisfies~\eqref{eq:brauercompat} for every
extension of $G$ of index prime to $7$ stabilising $B$.
\end{enumerate}
\end{Appcoverftheorem}

\paragraph{The two basic algebras.}
Use the decomposition matrices of Appendix~\ref{app:coverg}
for $B$ and Section~\ref{ff:orders} for $H$. In both
cases the $27$ ordinary characters have indicator $+1$. They
are rational for $B$ and have conductor dividing $8$
for $H$. Their values lie in $\mathbb{Q}_7$, since the
Frobenius automorphism acts as complex conjugation on the eighth
roots of unity and all the characters are real. The two matrices have rank $21$.
Thus duality and the automorphism $x\mapsto x^7$ fix the
simple modules. In particular the modular blocks split
over $\mathbb{F}_7$, and every ordinary constituent has
multiplicity $1$ on some lifted projective, so the
ordinary blocks split over $\mathbb{Q}_7$.

Apply the trace and adjoint argument of
Appendix~\ref{app:coverd} over $\mathbb{Z}_7$. For $B,H$,
respectively, the numbers of incidences are $82,81$.
There are $35,34$ pairs with two common constituents and none
with more. The binary equations have ranks $34,33$
and admit the vector of ones. The zero solution would
give centre dimension at least $62,61$, respectively,
instead of $27$. The first independent columns of $U'$
in lexicographic order of incidences give determinants
of absolute value $1$ in both cases. Hence for $i<j$ the
two coordinates on each of the lines modulo $7$ can be made equal after
division by the projected powers of $7$, as in Appendix~\ref{app:coverd}.
The dimensions are $296,287$.

Choose bases for the calculation as follows. Order the
vertices of $B$ as in the table of primitive idempotents below,
reading the two lists for $A$ in order. Order the irreducible
Brauer characters of $H$ and the ordinary characters in each support
by increasing table index. Let $w_h=49\chi_h(1)/|X|$, for $X=G,K$
respectively. With coordinate vectors $u_r$ on the
support $h_1,\ldots,h_m$ take the diagonal basis
\[
 {\bf1},\quad 7(u_r+c_r u_m)\quad(2\le r<m),\quad
 49u_m,\qquad c_r=-w_{h_r}/w_{h_m}.
\]
For $B$ replace each $c_r$ by its least nonnegative
residue modulo $7$. For a common constituent $h$ let
$s_{ih}$ be $0$ at the first vertex containing $h$,
and elsewhere $1$ or $0$ according as the vertex
and the first vertex have two or one common constituents.
In $e_i A e_j$, $i<j$, for either basic algebra $A$,
take $(7)$ for a single common constituent. For two common constituents take
$(1,1),(0,7)$ with each coordinate $h$ multiplied by
$7^{(1+s_{jh}-s_{ih})/2}$. In the reverse direction
for $H$ take the ordered dual basis under the trace
pairing with weights $w_h/49$, thus $(7/w_h)$ for a single
common constituent $h$. For $B$ use the same
rule as in the forward direction with $i,j$ exchanged,
replacing $(1,1)$ on components $h<l$ by $(1,c)$, where
$c$ is the least nonnegative residue of $-w_h/w_l$
modulo $7$. Multiply coordinatewise on common components,
expand in the integral bases and reduce the coefficients
modulo $7$. This gives $4436,4253$ composable pairs
of basis vectors, including zero products. For $B$
there are $67\,602$ composable triples. Associativity
also follows directly from the integral construction.

\subsection*{The nine complexes}
Use right projectives in the calculations, with
$\Hom(P_i,P_j)=e_j A e_i$. A two-sided tilting complex
and its inverse also give the equivalences for left
modules. Keep the indices of the irreducible Brauer characters of $K$ throughout,
namely
\[
\begin{gathered}
88,93,95,96,97,98,99,100,101,102,103,\\
106,107,116,117,131,132,133,134,137,138 .
\end{gathered}
\]
An $L$ step
leaves the chosen projectives in degree $0$ and replaces every
other $P_i$ by the two-term complex $P_i\to M_i$ in degrees
$-1,0$, where $P_i\to M_i$ is a minimal left approximation by sums of the
chosen projectives. An $R$ step is the dual operation
(equivalently, take the opposite algebra, apply $L$, and take the
opposite again). All changes in each step are simultaneous.
The last column is the dimension of the new basic algebra.
\[
\begin{array}{crl r}
\toprule
\text{step}&\text{operation}&\text{vertex set}&\dim\\\midrule
1&L&\text{keep }98,100,101,107,132,134&477\\
2&R&\text{mutate }98,100&462\\
3&L&\text{keep }132&453\\
4&L&\text{keep }98,102,132&506\\
5&R&\text{mutate }100&486\\
6&R&\text{mutate }100&506\\
7&R&\text{mutate }116&564\\
8&R&\text{mutate }96,100,138&395\\
9&R&\text{mutate }93,116&296\\\bottomrule
\end{array}
\]

More explicitly, let $J$ be the set of fixed vertices.
For $i\notin J$ take the first independent images of
the ordered basis in each quotient
\[
 \Hom(P_i,P_j)\bigg/
 \sum_{t\in J}\rad(P_t,P_j)\circ\Hom(P_i,P_t),\qquad j\in J.
\]
Use their lifts in the same basis as differential components,
in order of $j$ and then of basis index. These images give
the top of $\Hom(P_i,-)$ on $\operatorname{add}\{P_t:t\in J\}$.
Nakayama's lemma gives a minimal approximation.
The two-term complexes are indecomposable and their
endomorphism rings have residue field $\mathbb{F}_7$.
Indeed an endomorphism invertible
on $P_i$ is invertible also on $M_i$ by minimality,
and a null-homotopic endomorphism has radical component on $P_i$.
Distinct $i$ give distinct complexes by minimality.
The stalk complexes in degree $0$ and the approximation triangles generate the
old projectives. In the Hom complex between every ordered pair
of summands $X,Y$, compute the two ranks adjacent
to each of degrees $-1$ and $1$ and check
\[
 \operatorname{rank}\partial^{n-1}+\operatorname{rank}\partial^n
 =\dim\Hom^n(X,Y),\qquad n=\pm1 .
\]
At each step the terms of all the complexes lie in two consecutive degrees, so
$\Hom(X,Y[n])=0$ for $|n|>1$ in the homotopy category.
Thus each direct sum $T$ is tilting. Take
$e_i\End(T)e_j=\Hom(T_j,T_i)$ modulo homotopy,
with ordinary composition. Order the coordinates of
maps of degree $0$ by degree, source summand, target
summand and basis index in that order. For the kernel
of the chain map equations use reduced echelon
form with the coordinates outside the pivot columns set successively to the
unit vectors in increasing order. Take the first
independent images of these vectors modulo null-homotopic maps.
On passing to an opposite algebra keep the ordered
basis of each transposed space. These conventions
specify the bases at all nine steps.

The tilting criterion gives derived equivalence at
each step, and over a field one may take standard
equivalences, by Rickard~\cite[Theorem~6.4]{Rick89},
\cite[Corollary~3.5]{Rick91}.

\subsection*{The final algebra map}
Write $A$ for the $296$-dimensional basic algebra and
$A'$ for the algebra obtained after the nine mutations. The isomorphism sends the
primitive idempotents of $A$ to those of $A'$.
\[
\begin{array}{l|rrrrrrrrrrr}
 A&A&B&L&C&Y&W&U&Z&138&143&144\\
 A'&88&95&138&100&97&132&93&106&101&107&116\\\midrule
 A&V&146&159&166&164&165&167&169&184&185\\
 A'&137&98&131&134&117&102&99&103&133&96
\end{array}
\]
In the order of the vertices of $A$ just specified,
take the ordered pairs $(i,j)$ with two common ordinary
constituents in lexicographic order. Computing the radical square
by products shows that these are precisely the $70$
arrows. In each $e_i A e_j$ take the first basis vector,
which spans the quotient by $e_i\rad^2(A)e_j$.
Their images in the corresponding spaces of $A'$ have
the following coordinates, read from left to right and from top to bottom.
\[
\begin{array}{*{7}{c}}
(2,2)&(5,4)&(4,6)&(5,6)&(6,1)&(5,1)&(0,5)\\
(2,5)&(3,2)&(3,4)&(0,5)&(0,4)&(1,6)&(4,5)\\
(2,0)&(1,2)&(0,6)&(2,2)&(0,5)&(5,5)&(1,5)\\
(0,1)&(5,6)&(0,3)&(2,0)&(0,1)&(5,0)&(5,1)\\
(0,1)&(0,1)&(4,6)&(4,5)&(2,1)&(0,1)&(0,6)\\
(3,0)&(0,1)&(0,4)&(4,2)&(0,1)&(3,0)&(0,5)\\
(1,0)&(1,0)&(0,1)&(0,5)&(3,0)&(6,6)&(0,1)\\
(1,0)&(4,4)&(0,5)&(0,1)&(0,2)&(0,1)&(4,2)\\
(0,4)&(5,0)&(0,2)&(0,2)&(0,2)&(0,1)&(0,1)\\
(0,1)&(0,1)&(0,1)&(0,1)&(0,1)&(0,1)&(0,1)
\end{array}
\]
Starting with the identity maps, evaluate paths in both algebras.
For each ordered pair choose paths which successively extend a linearly
independent set in the source to a basis, and check that their images form
a basis of the corresponding space in the target.
The sum of the dimensions of these spaces is $296$.

Let $F_{ij}$ be the matrix obtained in this way, with
$F_{ij}(a,v)$ the coefficient of the $v$th target basis vector
in the image of the $a$th source basis vector. For the
structure constants $m_{ijk}$ of $A$ and $m'_{ijk}$ of $A'$,
every composable pair of basis vectors, including those with
zero product, satisfies
\[
 \sum_c m_{ijk}(a,b,c)F_{ik}(c,v)
   =\sum_{p,q} F_{ij}(a,p)F_{jk}(b,q)m'_{ijk}(p,q,v) .
\]
There are $4436$ such pairs. The $21$ identity maps are checked individually.
The resulting unital bijection is therefore an algebra isomorphism.
This proves the first assertion over the stated finite
field and after scalar extension.

\subsection*{The Brauer correspondent and the extension condition}
By Theorem~\ref{ff:main} applied to block $58$ of $K$ with
trivial quotient, $H$ is derived equivalent to its Brauer
correspondent. By Section~\ref{ff:seven} the normaliser in $K$
is $\Zent(K)\times(D\rtimes E)$, where
$E\cong\mathrm{SL}_2(3)\times C_3$. Thus the correspondent of $H$
is isomorphic to $k[D\rtimes E]$.

The same group acts on $D$ in the two normalisers.
Write $S={}^2E_6(2)$ and take the image $K_0=F_4(2)$ of the
perfect subgroup $K$ of $G$. Also write $D$ for its image in $S$.
Under the fusion of $K$ into $G$, followed by the
central quotient, classes $7A,7B$ of $K_0$ go to
$7B,7A$ of $S$, respectively. Take $d\in D$ in class $7B$ of $S$.
Both $\Cent_{K_0}(d)$ and $\Cent_S(d)$ have order $1176$, so they coincide.
For $x\in \Norm_S(D)$, the elements $d$ and $d^x$ are conjugate in
$K_0$ by the class fusion. Hence $x\in K_0$ and
$\Norm_S(D)=\Norm_{K_0}(D)$. The inverse image of $D$ in $G$ has a unique
Sylow $7$-subgroup. Since $\Zent(G)\le K$, it follows that
$\Norm_G(D)=\Norm_K(D)$. The faithful central character singles out one block
of this normaliser. Indeed $D$ is self-centralising in $D\rtimes E$,
so this group has only one block by Brauer's first main theorem.
Thus the correspondent of $H$ is the correspondent $B_*$ of $B$.
Composing the equivalences and applying Rickard~\cite[Corollary~3.5]{Rick91}
gives a standard derived equivalence for $B$ and $B_*$.

For block $73$ the quotient sign character interchanges
$102,103$ in $G.2$, as verified in Appendix~\ref{app:coverg}.
By the argument with the two covering idempotents in
Section~\ref{gr:15.10}, the outer involution acts by inner
automorphisms on both block algebras. Hence the two-sided
tilting complex is invariant. Lemma~\ref{ta:inner} with trivial quotient
gives~\eqref{eq:brauercompat} for every extension
of index prime to $7$ stabilising $B$.
\par\endgroup

\clearpage\section{\texorpdfstring{The decomposition matrix of block $73$}{The decomposition matrix of block 73}}\label{app:coverg}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}

Let $G=2.{}^2E_6(2)$. Work over a splitting $7$-modular system and
number the ordinary characters as in CTblLib~\cite{CTblLib}. For the faithful block $B=G[73]$
the ordinary characters of the projective indecomposable modules are
the following sums, each with multiplicity $1$. The entries in the two
columns headed \emph{head} denote the simple modules. Thus $P_A$ denotes
the projective cover of the simple module $A$, and similarly for the
other entries.
\[
\begin{array}{c|l@{\qquad}c|l}\toprule
\text{head}&\text{constituents}&\text{head}&\text{constituents}\\\midrule
A&127,130,132,161,164&B&129,134,138,165,184\\
L&130,136,144,161&C&131,135,145,149\\
Y&132,143,164,167&W&134,144,165\\
U&135,143,149&Z&136,145,161,166\\
138&138,146,181,184&143&143,149,164,166\\
144&144,161,165,190,200&V&145,149,159,166\\
146&146,169,184&159&159,166,185,190\\
166&161,164,166,190&164&164,167,190,198\\
165&165,169,184,200&167&167,181,198\\
169&169,185,200&184&181,184,198,200\\
185&185,190,198,200&&\\\bottomrule
\end{array}
\]
There are at most four possible decomposition
matrices, including the one above. The next step is to exclude the other
three by using projective characters of the extension by an
automorphism of order $2$. This determines the projective covers
independently of the images of the simple modules under a stable
equivalence.

Let $M$ be the matrix whose rows are the $4921$ distinct nonzero
projective characters obtained as follows, in coordinates on the
$27$ ordinary characters of $B$. Induce the projective indecomposable
characters of $2.F_4(2)$, $2.\mathrm{Fi}_{22}$,
$2\times F_4(2)$, $2\times\mathrm{Fi}_{22}$ and the two subgroups
whose tables in CTblLib are \texttt{2.2E6(2)M5} and \texttt{2.2E6(2)M9}.
Use the class fusions to $G$ in the library.
Also multiply each ordinary irreducible character of defect $0$ of
$G$ by each ordinary irreducible character of $G$. In both cases take
the component in $B$. For each subgroup with decomposition matrix
$D_0$ choose integral solutions of $vD_0=e_i$, where $e_i$
runs through the standard basis vectors. Induce the corresponding virtual ordinary
characters and project to $B$. With the solutions given by
\texttt{SolutionIntMat} in GAP~\cite{GAP}, this gives $250$ distinct nonzero
vectors. Their restrictions to the $7$-regular elements, like those of
the $27$ ordinary irreducible characters, are genuine Brauer characters. The scalar
product with a projective character is independent of the chosen lift
since projective characters vanish on the singular elements.

The rank of $M$ is $21$ and the equations for vanishing on
$7$-singular classes have rank $6$. Thus evaluation on $M$ is
injective on the space of Brauer characters. For a nonzero Brauer
character, let $v$ be the column of coefficients of an integral
virtual ordinary lift. A projective character orthogonal to $v$
is orthogonal to every constituent of the Brauer character. If these projectives have
rank $20$, then the column obtained by pairing any constituent with
the rows of $M$ is proportional to $Mv$. If the entries of $Mv$ have
greatest common divisor $1$, the factors of proportionality are integers.
They are positive since the columns are nonnegative and nonzero, and their sum is $1$.
This proves irreducibility. Both conditions hold for the restrictions
of ordinary characters $127,129,131$, denoted by $A,B,C$, respectively,
in the table. Thus $B$ in the column headed \emph{head} denotes the
simple module with Brauer character $\chi_{129}^\circ$.

For a known irreducible Brauer character $s$ with unknown projective cover
$P_s$,
\[
  0\le (P_s)_i\le
  \min_{q,\ \langle q,s\rangle>0}
  \left\lfloor\frac{q_i}{\langle q,s\rangle}\right\rfloor .
\]
Here $q$ runs through the available projective characters. Indeed
$q$ contains $\langle q,s\rangle$ copies of $P_s$.
Enumerate the integral vectors within these bounds which vanish on
the singular classes, pair with the known irreducible Brauer characters as
$P_s$ must and have nonnegative pairings with all the induced
Brauer characters. Whenever a cover is determined, subtract its
known multiples from the projective characters. Subtract the
corresponding irreducible Brauer character from each Brauer character with the
multiplicity given by this cover. Repeat the rank and greatest
common divisor calculation with the remaining projectives and
the determined covers. A rank of $20$ on the projectives annihilating a
nonzero character can be certified by a nonzero minor of order $20$
modulo $101$, since the rank in characteristic $0$ is at most $20$.
Reject a choice giving a negative ordinary multiplicity in a projective
character, a negative projective--Brauer pairing or no possible cover.

Starting with just $A,B,C$ and no choice of covers gives
$52,1,1$ choices, respectively. The covers for $B,C$ give new
irreducible Brauer characters from the restrictions of $134,135,138$. Their covers and then
the cover of the irreducible Brauer character obtained from $146$ are unique.
There remain $29$ choices for $P_A$. Of these, $27$ are excluded.
For each of the other two choices for $P_A$ there are three possibilities
for $P_{144}$. In one of the three cases the restriction of
$\chi_{161}$, after the known constituents have been removed,
would be irreducible and have no possible projective cover. In each
of the four remaining possibilities there are lists of $21$ candidates for the irreducible Brauer characters
and $21$ for the projective indecomposable characters whose pairing matrix is the identity.
The possible projective
characters are the columns in the table with $aP_{165}$ added
to $P_A$ and $bP_{166}$ added to $P_{144}$, where $a,b\in\{0,1\}$.

Write $r_i=\chi_i^\circ$ for the $7$-regular restriction of
ordinary character $i$. In the indicated four cases the simple indexed
by $166$ has Brauer character $s-bv$, where
\begin{align*}
s&=-2r_{127}+r_{130}-r_{131}+r_{132}+r_{135}-r_{136}
      -r_{143}-r_{159}+r_{166},\\
v&=r_{127}+r_{129}-r_{130}-r_{134}+r_{144}.
\end{align*}
In $L=2.{}^2E_6(2).2$, let $\theta_i$ denote ordinary character $i$.
The simple indexed by $165$ has Brauer character $w-a r_{127}$, with
$w=r_{165}-r_{144}+r_{130}-r_{129}-r_{127}$.
The character $\theta_{35}$ has defect $0$. In the order
$192,202,237,248,273,302,310$ of the ordinary characters of
block $104$ of $L$, the scalar products with
$\theta_{35}\theta_{190}$ are $(1,0,0,1,0,0,0)$. Thus
$\theta_{192}+\theta_{248}$ is projective. For comparison, the Brauer tree in
Lübeck~\cite[\S3.1.9]{Lu17} has the edge joining $192$ to $248$.
The table used there is that of $(2^2\times3).{}^2E_6(2).2$.
Inflation from $L$ along the quotient map with kernel of order $6$
preserves all seven character numbers by the class fusion. Multiply this projective character by
$\theta_3$, project to block $102$ and restrict to $G$. The resulting
projective character $\Psi$ has coefficients
$1,0,1,1,1$ on characters $165,144,130,129,127$, respectively. Thus
$\langle\Psi,w\rangle=0$ and $\langle\Psi,r_{127}\rangle=1$.
Hence $-a\ge0$ and $a=0$.
The character $\theta_{83}$ belongs to a block of defect $0$.
Tensor its projective lattice with a lattice of character $\theta_{190}$
and take the component in block $102$. The result is projective, and
restriction to $G$ preserves projectivity. Its ordinary character
in $G$, calculated by multiplication, scalar products and the
class fusion, is
\[
 \Phi=\chi_{144}+\chi_{161}+2\chi_{165}+\chi_{169}+\chi_{184}
                       +\chi_{190}+2\chi_{200}.
\]
Every constituent belongs to $B$. Evaluate the pairing with a
Brauer character by taking the ordinary scalar product with any lift
of that character from the $7$-regular classes. This gives $\langle\Phi,s\rangle=0$ and
$\langle\Phi,v\rangle=1$. Hence the simple module with character
$s-bv$ occurs in the head of a projective module with character
$\Phi$ with multiplicity $-b$. Nonnegativity forces $b=0$.

Thus the table gives all $27\times21$ decomposition numbers by
Brauer reciprocity.

Finally check the assertion on ordinary characters used in
the proof of the extension condition in Appendix~\ref{app:coverf}.
In the table of $L$, multiplication by $\theta_2$, the sign
character of $L/G$, sends the $27$ irreducible characters of
block $102$ bijectively to those of block $103$. Restriction
along the class fusion from $G$ to $L$ gives in each case the
$27$ irreducible characters of block $73$, each once. Thus both
block idempotents lie under the idempotent of $B$. The sum of the
squares of the degrees for these two blocks is twice the dimension
of $B$, so their idempotents sum to the idempotent of $B$ over
the splitting field. This equality holds over the valuation ring
and hence also after reduction.
\par\endgroup

\clearpage\section{\texorpdfstring{The pair of blocks $231$ and $232$}{The pair of blocks 231 and 232}}\label{app:coverh}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}

Let $S={}^2E_6(2)$, $G=6.S$, and $k=\overline{\mathbb{F}}_7$.
Use the ordinary character and block numbers of CTblLib~\cite{CTblLib} and the
derived equivalence for $2.F_4(2)$ in Section~\ref{ff:seven}.

\paragraph{Theorem.}
Let $B$ be block $231$ or $232$, let $D$ be a defect group and let
$b$ be the Brauer correspondent in $\Norm_G(D)$. Then $D\cong C_7^2$ and
$b\cong k[D\rtimes(C_3\times\mathrm{SL}_2(3))]$ with the action
on $D$ induced by conjugation in $\Norm_G(D)$. There is a standard derived equivalence
\[
                    D^b(B\text{-mod})\simeq D^b(b\text{-mod})
\]
inducing a graded derived equivalence satisfying~\eqref{eq:brauercompat}
for every extension of $G$ of index prime to $7$ stabilising $B$.

\paragraph{Determination of the decomposition matrix.}
The $7$-part of $|G|$ is $49$ and $G$ has no element of
order $49$. Characters $423,424$ of blocks $231,232$,
respectively, both have degree $494208\equiv1\bmod 7$.
Thus $D$ is a Sylow $7$-subgroup and $D\cong C_7^2$.
Work with block $231$. Write $P_i$ for the ordinary character
of a projective indecomposable module and use coordinates on the
$27$ ordinary characters in increasing order. Let $L$ be the lattice
of integral vectors vanishing on the $7$-singular classes. The restrictions of
$\chi_{423},\chi_{427},\chi_{429},\chi_{431},\chi_{433},\chi_{449}$
to these classes are linearly independent. All other restrictions
from this block are integral combinations of them. Thus deleting these six coordinates maps
$L$ isomorphically onto $\mathbb{Z}^{21}$. The $P_i$ form an integral
basis of $L$, by the surjectivity of the decomposition map as in
Appendix~\ref{app:ordinary}.

Consider the following set $\mathcal{Q}$ of projective characters
projected to block $231$.
\begin{itemize}
\item Multiply each irreducible ordinary character of defect $0$ by
every irreducible ordinary character of $G$.
\item Induce the projective indecomposable characters of
$6.\mathrm{Fi}_{22}$, $2\times3.\mathrm{Fi}_{22}$,
$6\times F_4(2)$, $3\times2.F_4(2)$ and the subgroups with
tables \texttt{6.2E6(2)M5} and \texttt{6.2E6(2)M9} in CTblLib,
using the class fusions into $G$ given there.
\end{itemize}
The first calculation gives $10062$ distinct nonzero characters and
the second gives $330$ nonzero characters before removing repetitions.
Their union, omitting zero, has size $10283$.

Adjoin three characters. Take $H=\Omega^-_{10}(2)\le S$
as in Breuer~\cite[\S4.14]{Breuer16}. By the
\href{https://brauer.maths.qmul.ac.uk/Atlas/clas/O10m2/}{\emph{Atlas} entry for $H$}
its Schur multiplier is trivial, so it lifts to $G$. Induce characters $2,6$ of
\texttt{O10-(2)}, of degrees $154,595$, and project to the block.
They have defect $0$ since $|H|_7=7$.
The $32$ possible class fusions of $H$ into $S$ give two representatives
modulo table automorphisms of $H$. Requiring the fusion into $G$
to have the given composite into $S$ gives one solution for one
representative and none for the other. These counts follow from
\texttt{PossibleClassFusions}, taking inverse images under the
quotient fusion as the allowed images in the second calculation.
The resulting labelling of $H$ is valid, since its table
automorphisms permute the characters of defect $0$.

Write $[h_1,\ldots,h_s]=\sum_j\chi_{h_j}$ and $r_h=\chi_h^\circ$.
The edge joining $203$ to $223$ in Lübeck~\cite[\S3.1.2]{Lu17}
gives a projective character $[203,223]$ of $G$. In fact inflation
to the universal cover preserves these two indices by the quotient
fusion, and the kernel has order $2$. Adjoin to $\mathcal{Q}$ the
projection of $[203,223]\chi_{127}$ to the block, namely
\[
                  [423,427,429,431,431,435,481].
\]
The enlarged set has size $10286$ and is invariant under
interchanging $515,517$.

\paragraph{The first four simple modules.}
Pair a projective character with a Brauer character by taking
the ordinary scalar product with any virtual character lifting
the Brauer character. Given a Brauer character $v$ and a spanning
set $Q$ of projective characters, every Brauer character $s$
such that $v-s$ is a Brauer character satisfies
\[
  0\le \langle q,s\rangle\le \langle q,v\rangle,\qquad
  \langle q,s\rangle\in\mathbb{Z}\qquad(q\in Q).
\]
Choose $21$ independent $q$ in order of increasing pairing with $v$,
breaking ties by the sum of their entries and then lexicographically.
One can take independence modulo $1009$ in this selection.
Run through the integer intervals for these $21$ pairings, solve
for $s$ over $\mathbb{Q}$ and impose the same conditions for all $Q$.
For instance, take the representative of $s$ vanishing at the six
deleted positions above. The pairings determine it uniquely.
For a simple $s$ use the bound for its projective cover
in Appendix~\ref{app:coverg}. Its character $p$ satisfies
$0\le p_h\le\lfloor q_h/\langle q,s\rangle\rfloor$
for every $q\in Q$ with $\langle q,s\rangle>0$.
Enumerate the integral vectors in these bounds belonging to $L$,
with pairing $1$ against $s$ and $0$ against the other known simples.
A known indecomposable projective must pair to $0$ or $1$ with
$s$, and in the latter case it must equal $p$.

Take $Q=\mathcal{Q}$. For $r_{423}$ and $r_{429}$ the nonzero
upper bounds in the first calculation are $(1)$ and $(1,1)$,
respectively. In each case only zero and the whole character
remain. Thus both are simple. The characters
$[429,431,435]$ and $[437,449,471]$ belong to $\mathcal{Q}$ and have
no nonzero proper subcharacter in $L$, by considering all subsets of
their supports. The former therefore covers $r_{429}$. Subtract
it from the projection of $[203,223]\chi_{127}$, in which it
occurs once. The result $[423,427,431,481]$ has no nonzero proper
subcharacter in $L$ either, so covers $r_{423}$.

Whenever covers $p_i$ of simples $s_i$ have been found, use as
$Q$ the $p_i$ together with all
$q-\sum_i\langle q,s_i\rangle p_i$ for $q\in\mathcal{Q}$.
With the two covers just found, apply the first calculation to
\[
              r_{427}-r_{423},\qquad r_{431}-r_{423}-r_{429}.
\]
Both are Brauer characters by the multiplicities given by the
two covers. The bounds are $(1,1)$ and $(1,13)$, respectively,
and only zero and the whole character remain in each case.
The second calculation gives the following possibilities for
their covers, in the same order,
\[
 \begin{array}{ll}
 [427,469,481,511]\ \text{or}\ [427,469,471],&
 [431,435,477,481,t],\quad t=515,517 .
 \end{array}
\]
Use $t=515$ for now. All calculations for $t=517$ follow
by the interchange above, which preserves $L$ and the degrees.

\paragraph{The remaining columns of the decomposition matrix.}
For each choice of the four covers form $Q$ as above. For
each of the next $14$ ordinary characters use as $v$ its restriction
after subtracting the known copies of the four simples. Apply
the first calculation, then for each nonzero result of positive
degree apply the second, using also the indecomposability of
$[437,449,471]$. The choice $[427,469,471]$ gives no possible
simple constituent for the nonzero $v$ at $433$, so is excluded.
For the other choice the following table gives the number $a$ of
results of the first calculation including zero, the number $b$
having positive degree and at least one possible cover, and the
number $c$ of decompositions of $v$ as a sum of the latter
characters. In counting these sums take each positive multiplicity
from the pairings of the possible covers with $v$.
\[
\begin{array}{r|rrr@{\qquad}r|rrr}
 h&a&b&c&h&a&b&c\\\midrule
 433&4&2&1&467&4&2&1\\
 435&2&1&1&469&4&2&1\\
 437&4&3&2&471&16&6&4\\
 439&4&2&1&477&4&3&2\\
 449&12&4&2&481&4&3&2\\
 451&4&2&1&483&8&4&1\\
 453&4&2&1&497&18&5&2
\end{array}
\]
Combine one decomposition for each $h$. For each distinct
constituent require a cover from its list pairing with all $14$
characters $v$ to the chosen multiplicities, including zeros,
and vanishing on all the other distinct constituents.
There are $16$ such choices of decompositions, each with $14$
distinct constituents. Taking one of the remaining covers for
each gives $15552$ possibilities in all.

Subtract from each $q\in\mathcal{Q}$ the contributions of these
$18$ simples by their pairings with $q$. Requiring nonnegative
remainders leaves $3936$ possibilities. To shorten the calculation,
first impose these conditions on a basis, and group together the choices giving the same
linear map on that basis. There are $246$ distinct maps after the
same calculation on all of $\mathcal{Q}$. The three missing columns must be
orthogonal to the $18$ simples. For each of the $16$ lists the
integral solutions in $L$ have the first $18$ entries zero and,
in order from $507$ to $541$, the form
\[
                   (a,b,0,0,b,a,c,c,b+c-a).
\]
Indeed the three indicated generators satisfy the equations,
the $18$ pairings are independent by the dual columns, and
$a,b,c$ are entries of the vector.

Take three independent remainders, in order of increasing sum of
the coordinates $(a,b,c)$ and then lexicographically. Their sum
contains each of the missing projectives at least once, since
otherwise the three would not be independent. Enumerate nonzero
nonnegative vectors of the above form bounded by this sum. For
each unordered triple of them require determinant $\pm1$ in
$a,b,c$ and nonnegative coordinates for all remainders in this
basis. Indeed the three missing columns are an integral basis
of the common kernel by duality. There are $1536$ distinct
completions, all with the same triple
\[
                     (0,0,1),\quad(0,1,0),\quad(1,0,1).
\]
In each completion the multiplicities are at most $2$ and every
row and column contains a $1$.

\paragraph{The adjoint and the centre.}
Let $\Lambda$ be the basic order over $\mathcal{O}=W(k)$, with fraction
field $K$. The weights in the symmetrising trace are $u_h/49$ up to
a common unit, where $u_h=\chi_h(1)$ is a unit for each $\chi_h$ in the block.
Let $t$ be an involution in $6.S.2$ outside $G$. The fusion into this
extension shows that $\chi_h(tg^{-1}t^{-1})=\chi_h(g)$ on $G$ and
$\frac{1}{|G|}\sum_{x\in Gt}\chi_h(x^2)=1$ for every such $h$. Each
conjugacy class of the extension containing $x^2$ for $x\in Gt$
is a single $G$-class, since $x$ centralises $x^2$. Thus one can compute
the sum from the class sizes and square map of the extension.
It is the twisted Frobenius--Schur indicator. Indeed, let $V$ be a representation with character
$\chi_h$ over a splitting field and let $\sigma$ denote conjugation
by $t$. On $V\otimes V$ take the action $g\otimes\sigma(g)$ of $g\in G$.
The interchange of factors normalises the image of $G$. Its trace on
the invariant subspace is the trace of the interchange composed
with the averaging idempotent, namely
$\frac1{|G|}\sum_{g\in G}\chi_h(g\sigma(g))$. By Schur's lemma and the character identity above the invariant
subspace is a line. Thus the interchange fixes a nonzero invariant
tensor. The corresponding map $V^*\to V$ between the dual and
the conjugate representation is an isomorphism. Its inverse
gives a symmetric form for the duality defined by $g\mapsto\sigma(g^{-1})$.
The conductors are $3$ and $57$, so the
ordinary values lie in $K$. Each $\chi_h$ occurs with multiplicity $1$
in some projective,
so the local Schur indices are $1$. Each irreducible Brauer character is an
integral combination of the restrictions of ordinary characters and is fixed by
the duality. Uniqueness of projective lifts gives a perfect
pairing on each indecomposable projective $\mathcal{O} G$-lattice. Either its symmetric or its
alternating part is perfect, by locality of the endomorphism ring.
Each indecomposable projective contains a constituent of multiplicity $1$, which
excludes an alternating pairing. Symmetric
pairings may therefore be used simultaneously.

Use right projectives. For the idempotents $e_i$ belonging to the columns, write
$L_{ij}=e_i\Lambda e_j$ and let $S_i$ be the support of $P_i$.
Write $d_{ih}$ for the multiplicity at $h$ in $P_i$.
The adjoints on the multiplicity spaces give an involution $*$
on the basic order. Denote by $\tau$ the symmetrising trace,
normalised to have weights $u_h/49$. Let $a_{ih}$ be the valuation
of the determinant of the form on the multiplicity space at
$(i,h)$ relative to the fixed form on the simple $KG$-module with character $\chi_h$, and take
$a_{ih}=0$ if $d_{ih}=0$. Then
\begin{equation}\label{e67:det}
             \sum_h(d_{ih}a_{jh}+d_{jh}a_{ih})=0\pmod2
                     \qquad(i\ne j).
\end{equation}
Indeed $L_{ij}$ is self-dual for $\tau(xy^*)$.
On a matrix component the form is the tensor product of the
form at $i$ and the inverse form at $j$, times $u_h/49$.
Thus the left side gives the determinant valuation modulo $2$
in any basis. At each $h$ the choice $a_{ih}=0$ can be made at one occurrence
of multiplicity $1$ by choice of the form on this simple module.

Let $G_{ij}^h$ and $T_{ij}^h$ be the projection of $L_{ij}$ to
the component at $h$ and its intersection with this component.
Then
\[
                         7G_{ij}^h\subseteq T_{ij}^h\qquad(i\ne j).
\]
To see this, let $\epsilon_h$ be the ordinary central idempotent.
Then $49\epsilon_h\in\Lambda$ by the character formula, since
$|G|_7=49$. Its reduction lies in the socle. In fact on any
ordinary simple choose a $\Lambda$-stable lattice. The radical
after reduction acts by nilpotent matrices, so its elements have
trace $0$ there. Thus the pairing of $49\epsilon_h$ with the
radical vanishes modulo $7$. Now $49\epsilon_h L_{ij}\subseteq7L_{ij}$,
as required. The image of $L_{ij}$ in the sum of the
$G_{ij}^h/T_{ij}^h$ projects onto each summand and meets each
individual summand in zero.

Call a common component $h$ scalar for $i,j$ when $d_{ih}=d_{jh}=1$.
For $i\ne j$ at such a component write $7^{m_{ij}^h}\mathcal{O}$ for the projection
of $L_{ij}$ on $h$. Adjunction gives
$m_{ji}^h=m_{ij}^h+a_{ih}-a_{jh}$. Duality with respect to $\tau$ gives
$7^{2-m_{ji}^h}\mathcal{O}$ for the intersection of $L_{ij}$ with
that coordinate line. Opposite composites are radical endomorphisms,
and the $h$-coordinate of each diagonal radical element is divisible by $7$
by locality. Taking maps in the two opposite corners whose
$h$-coordinates attain the respective minimal valuations gives
$m_{ij}^h+m_{ji}^h\ge1$. The intersection with the coordinate
line is contained in the projection, so $2-m_{ji}^h\ge m_{ij}^h$.
Consequently
\[
 g_{ij}^h=2-m_{ij}^h-m_{ji}^h\in\{0,1\},
 \qquad g_{ij}^h\equiv a_{ih}+a_{jh}\pmod2 .
\]
When all common components are scalar the following also holds.
If $S_i\cap S_j=\{h\}$, then $g_{ij}^h=0$. If $|S_i\cap S_j|=2$, the two
values coincide, since the quotients of the projections by the
intersections with the coordinate lines are isomorphic. For value $1$, after scaling the
projections to $\mathcal{O}$, the lattice is the inverse image of a
line modulo $7$ with both coordinates nonzero.

\paragraph{Equations from the centre.}
Write $N=\sum_i|S_i|$. On $N$ variables $t_{ih}$ over $k$ impose
\begin{align}
 \sum_h d_{ih}u_h t_{ih}&=0 &&\text{for each }i,\label{e67:sum}\\
 t_{ih}-t_{jh}&=t_{il}-t_{jl}
               &&\text{for }h,l\in F_{ij},\quad i\ne j.\label{e67:cross}
\end{align}
Here $F_{ij}$ consists of the common constituents for which
$G_{ij}^h/T_{ij}^h\ne0$. At first include in $F_{ij}$ every
common constituent of multiplicity greater than $1$ on either
side, whether the quotient vanishes or not. At scalar components
include just those with $g_{ij}^h=1$. The rank must be at least
$N-26$, even with these extra equations.

Indeed, lift a solution to the diagonal tuple acting by the
scalar $7t_{ih}$ at each incidence, using arbitrary lifts to
$\mathcal{O}$. It belongs to $\Lambda$ by self-duality. Its trace
against each $e_i$ is integral by~\eqref{e67:sum}, and against the
radical this follows from nilpotence on each reduced ordinary
module. Its reduction is central. On the diagonal it commutes
already over $K$. On $L_{ij}$ the commutator divided by $7$
preserves the lattice by~\eqref{e67:cross}, since it preserves
the projections, the intersections and the image modulo the latter.
The reduction belongs to the radical, since its ordinary eigenvalues
are all divisible by $7$.

The socle of the basic algebra is central of dimension $21$,
by symmetry. At $i$ it is spanned by the reduction of
$49\epsilon_he_i$ for any $h\in S_i$, since the trace there
is $d_{ih}u_h\ne0$ modulo $7$. Thus changing the lifts changes
the reduction only in the socle. This gives a linear map to the
radical of the centre modulo the socle, of dimension $27-1-21=5$.
Here the centre has dimension $27$ since class sums lift and
projection to the block and passage to the basic algebra preserve
this lifting property. For a vector in the kernel, subtract
multiples of the $49\epsilon_he_i$ and divide by $7$. The result
belongs to the diagonal order. Its scalar residues are constant
at each vertex by locality, as is seen by acting on the reductions
of stable lattices. The kernel therefore has dimension at most
$21$, proving the rank bound.

For each of the $1536$ matrices solve~\eqref{e67:det} over
$\mathbb{F}_2$ with the above normalisation. The nullity is $0$
in $1024$ cases and $1$ in $512$. The zero solution always gives
fewer than $N-26$ equations, taking one fixed $l$ in each nonempty
$F_{ij}$ and using each unordered pair once. For the $512$ nonzero
solutions, $148$ give fewer than $N-26$ equations. The numbers
of the others, by rank minus $N-26$, are
\[
 \begin{array}{r|rrrrr}
 \text{difference}&-4&-3&-2&-1&0\\\midrule
 \text{number}&12&60&130&122&40
 \end{array}
\]
Here are the columns of the resulting $40$ matrices. Give
each column a separate index for the rest of the determination.
Repeated entries denote multiplicities.
{\footnotesize
\[
\begin{array}{r|l@{\quad}r|l}
 i&\multicolumn{1}{c}{P_i}&i&\multicolumn{1}{c}{P_i}\\\midrule
0&535,537,541&15&451,497,533,535,535,537,541\\
1&509,517,541&16&451,477,497,497,515,533,535\\
2&507,533,535,537&17&451,477,497,497,515,533,535,535,537,541\\
3&483,497,511,515,533&21&449,451,471,517,535,541\\
5&481,511,515&23&449,451,471,507,517,533,535,535,537,541\\
6&477,497,515&24&439,453,507,537\\
7&471,517&28&437,449,471\\
8&469,507,511,533&29&435,483,515\\
9&467,483,533,537&31&433,449,507,535\\
10&467,483,509,517,533,537,541&35&433,439,469,507\\
11&467,483,509,509,517,517,533,537,541,541&48&431,435,477,481,515\\
12&453,467,509,537,541&49&429,431,435\\
13&453,467,509,509,517,537,541,541&50&427,469,481,511\\
14&451,497,533,535&51&423,427,431,481
\end{array}
\]
}
All contain the columns
\[
                 0,1,2,3,5,6,7,8,24,28,29,31,35,48,49,50,51 .
\]
Choose one from $14,15,16,17$, one from $21,23$, and one pair
from
\[
                  (9,12),(9,13),(10,12),(10,13),(11,12).
\]
Each choice occurs once. In each the nonzero solution has
$a_{50,427}+a_{51,427}=1$ modulo $2$.

\paragraph{Hochschild cohomology of the Brauer correspondent.}
By conjugacy choose $D$ so that its image in $S$ is the Sylow
subgroup used in Appendix~\ref{app:coverf}. Write $D$ also for this
image and take
$E=C_3\times\mathrm{SL}_2(3)$ as in Section~\ref{ff:seven}.
Take the subgroup $F_4(2)$ of $S$ whose inverse image in $2.S$ is
the perfect double cover in Appendix~\ref{app:coverf}. Its inverse
image in $3.S$ splits since $F_4(2)$ is perfect with Schur multiplier
of order $2$. Hence its inverse image in $G$ is $C_3\times 2.F_4(2)$.
The inverse image of $D$ from $S$ has a unique Sylow $7$-subgroup.
The equality $\Norm_S(D)=\Norm_{F_4(2)}(D)$ from Appendix~\ref{app:coverf}
and the splitting over the normaliser in Section~\ref{ff:seven} give
$\Norm_G(D)=\Zent(G)\times(D\rtimes E)$. Projection to the given faithful
central character therefore gives an isomorphism of $b$ with $k[D\rtimes E]$.
In particular, $\Cent_G(D)=\Zent(G)\times D$ since $E$ acts faithfully.
By Lemma~\ref{ff:hh} the first and second Hochschild cohomology
groups of $b$ have dimension $6$ and the action of the first
on the stable centre is faithful.
The two dimensions and the faithful action of $\mathrm{HH}^1$
on the stable centre carry over to the basic algebra of $B$.
Indeed, the block of $k\Cent_G(D)$ at the maximal Brauer pair
is isomorphic to $kD$. Choose source idempotents for the same
maximal Brauer pair. Their Brauer images are the identity of
this local block. By Linckelmann~\cite[Theorem~A.2]{Linck09},
since $D\cong C_7^2$, the block and its Brauer correspondent
admit a stable equivalence. Reduce the complex and its dual
modulo the maximal ideal. Their tensor products are the regular
bimodules modulo perfect complexes of bimodules. Sufficiently
high syzygies in projective bimodule resolutions are projective
on each side, by splitting below the bounded complexes. They
give a singular equivalence of Morita type with level. Indeed,
tensoring preserves the isomorphisms modulo perfect complexes
by projectivity on each side. Since the enveloping algebras
are self-injective, the two tensor products of syzygies are
isomorphic in the stable categories of bimodules to the syzygies
of the regular bimodules of degree the sum of the two indices.
Apply Lemma~\ref{lem:stablehh}, also for the passage to a
basic algebra.

\paragraph{Endomorphisms through the other projectives.}
Write $R=k\otimes_{\mathcal{O}}\Lambda$ and, in this paragraph, $N=\operatorname{rad}R$.
For a column $X$ set
\[
 E=e_X\Lambda e_X,\qquad J=\sum_{i\ne X}e_X\Lambda e_i\Lambda e_X .
\]
Then
\begin{equation}\label{e67:centre}
                   E=e_X\Zent(\Lambda)+J .
\end{equation}
Indeed, the image of $J$ in $e_XRe_X$ is nonzero by connectedness
and the perfect pairing of opposite corners. Hence it contains
the socle $ks_X$ of this local symmetric algebra, where the
trace of $s_X$ is $1$. In particular $s_X\in N^2$.

A nonzero linear functional on $e_X(N/N^2)e_X$ gives a derivation
with values in $ks_X$ by multiplying the functional by $s_X$
and taking zero on the idempotents and on the other corners.
The Leibniz rule follows from $Ns_X=s_XN=0$. The derivation is
outer, since the trace vanishes on commutators. By the faithful
action on the stable centre it cannot vanish on the radical of
the centre. In particular, if the class of $s_X$ in the stable
centre is zero, there is no such functional.

Every element of the radical of the centre lifts to $\Zent(\Lambda)$ by
lifting class sums. The scalar components of the lift have the same
residue, which must be $0$ by nilpotence. Thus the components at $X$
of these lifts span $e_X(N/N^2)e_X$. In $E/(J+7E)$ this
space is the radical modulo its square. Products of two such
lifts reduce into the socle, since their ordinary scalars are
divisible by $49$ and the trace of each radical matrix is divisible
by $7$. Hence their products vanish in the quotient. Nakayama's
lemma in the quotient and then over $\mathcal{O}$ gives~\eqref{e67:centre}.

\paragraph{The columns with repeated constituents at $509$ and $541$.}
Write $d_{ih}$ for the multiplicity at $h$ in column $i$.
Use $L_{ij}=e_i\Lambda e_j$ and ordinary matrix multiplication.
The following argument applies to $X=13$, to $X=16$ after excluding
multiplicity $2$ at $535$, and to $X=11$ after excluding $13$. Every other column has multiplicity $1$ at each
constituent it shares with $X$.
With $E,J$ as in~\eqref{e67:centre}, write
\[
 U=\{y\in KE\mid L_{iX}y\subseteq L_{iX}\text{ for all }i\ne X\}.
\]
Then $U=J^\sharp$ for the symmetrising trace. Indeed, pairing with
each product in $J$ uses precisely the duality between $L_{iX}$ and
$L_{Xi}$.

Suppose that an idempotent
in $U$ has ranks on the ordinary multiplicity spaces equal to the
multiplicities in the character of a projective module. Its pairings
with $e_X\Zent(\Lambda)$ are integral, since they are the corresponding
traces on that projective. Hence it belongs to $E=E^\sharp$ by~\eqref{e67:centre}.
By locality it cannot be a proper nonzero idempotent.

Write $G_{ih}$ for the projection of $L_{iX}$ onto $h$, and
$T_{ih}$ for its intersection with that summand. On the summand
use the form $(f,g)\mapsto\operatorname{Tr}(fg^*)$ given by the
adjoint. Since $ff^*$ belongs to the radical of $e_i\Lambda e_i$,
its scalar on $h$ is divisible by $7$. Polarisation gives the
same divisibility for the form on $G_{ih}$. Duality with respect to $\tau$ gives
$T_{ih}=49G_{ih}^\vee$, with dual taken for this form, since the
weight $u_h$ is a unit. The elementary divisors of the Gram matrix
thus have valuations $1$ or $2$. Write $V_{ih}=G_{ih}/T_{ih}$.
The image $M_i$ of $L_{iX}$ in $\bigoplus_h V_{ih}$ projects
onto every summand and meets each in zero. It is its own orthogonal
complement for the form induced by $\sum_h u_h\operatorname{Tr}(fg^*)/7$,
by the same duality. The lattice is the full inverse image of
$M_i$ in $\bigoplus_h G_{ih}$.

Suppose $X=13$. The determinant equations give $a_{Xh}=1$ modulo $2$
for $h=509,541$. In each of these two planes take an orthogonal
basis for the dual multiplicity space with form
$\operatorname{diag}(u,7w)$ for units $u,w$. The form at $i$ is a
scalar multiple of this form. The two terms in the norm of a
vector have valuations of opposite parity when both are nonzero.
Hence the vectors of norm in $7\mathcal{O}$ form a direct sum
of two coordinate lattices. In the corresponding orthogonal basis
the diagonal entries of the Gram matrix have valuations $1,2$ in some
order. The sum contains $G_{ih}$ and equals it, since the valuation of
the Gram determinant on $G_{ih}$ is odd and hence $3$.
Only the axis for the entry of valuation $1$ contributes to $V_{ih}$.
Which axis occurs depends only on $a_{ih}$.

Denote the axis occurring at $509$ for $i=1$ by $509^+$ and
that at $541$ for $i=0$ by $541^+$. Use a minus sign for the other
axis. At a scalar constituent the quotient is nonzero precisely
when $a_{ih}\ne a_{Xh}$ modulo $2$. Solving the binary equations
for the $16$ possibilities containing column $13$ gives the
following complete list of nonzero summands, whenever the
indicated column occurs.
\[
\begin{array}{c|l@{\qquad}c|l}
 i& &i&\\\midrule
9&467,537&10&467,509^+,537,541^+\\
24&453,537&0,15,17&537,541^+\\
1&509^+,541^+&21,23&517,541^-
\end{array}
\]
Here one may set $a_{ih}=0$ at one occurrence of multiplicity $1$
for each $h$. In each case the equations
$\sum_h(d_{ih}a_{jh}+d_{jh}a_{ih})=0$ for distinct columns and
$a_{50,427}+a_{51,427}=1$ then have a unique solution.
The projection onto $509^-,517,541^-$ preserves every $G_{ih}$
and $T_{ih}$ and acts by a single scalar on each $\bigoplus_h V_{ih}$.
It therefore belongs to $U$. Its ranks give column $1$, a contradiction.

\paragraph{The multiplicity of $\chi_{535}$.}\label{e67:535}
In this paragraph let $R$ be the radical of $A=\Lambda/7\Lambda$. For $i\ne j$ write
$V_{ij}=e_iRe_j/e_iR^2e_j$. Choose a set of unordered pairs
of distinct indices and order each pair as $(i,j)$. On each $V_{ij}$
choose an alternating form $b_{ij}$. Define an alternating form
$\beta$ on $A$ by
\[
 \beta(x,y^*)=b_{ij}(\bar x,\bar y)
 \qquad(x,y\in e_iAe_j),
\]
where bars denote the images in $V_{ij}$. Apart from these pairs
of corners and their reverses all pairings are zero. The equation
$\tau(d(x)y)=\beta(x,y)$ defines a derivation of $A$
by the argument proving~\eqref{ff:bound}. Indeed, via $*$ each
$b_{ij}$ pairs opposite arrow spaces and $\beta$ vanishes
on the diagonal corners and on $R^2$. Thus $d$ preserves the
corners and vanishes on the diagonal corners and on $R^2$.

All central elements are diagonal. By faithfulness of the action
of $\mathrm{HH}^1(A)$ on the stable centre, $d=[z,-]$, where $z=\sum_i z_i$ with
$z_i\in e_iAe_i$ since $d(e_i)=0$. For $x,y\in e_iAe_j$ write
\[
 B_z(x,y)=\tau((z_i x-xz_j)y^*).
\]
Cyclicity and $\tau(w^*)=\tau(w)$ give $B_z(y,x)=B_{z^*}(x,y)$.
Thus all the forms $b_{ij}$ are obtained simultaneously from
$(z-z^*)/2$. This element has a lift to $\Lambda$ with diagonal
components $v_i$ satisfying $v_i^*=-v_i$, by applying $(1-*)/2$
to any diagonal lift. The rank of the map from such tuples to the
forms $B_v$ on the chosen $L_{ij}$ cannot increase on reduction.
Over $K$ only constituents common to the two columns can contribute.
Write $d_{ih}$ for the multiplicity of $\chi_h$ in $P_i$.
On the corresponding multiplicity space the matrices with
$v_i^*=-v_i$ have dimension $\binom{d_{ih}}2$, since the form is
symmetric. In particular a constituent of multiplicity $1$ in
both columns contributes nothing.

Consider the following quotients of $V_{ij}$. Let $W$ be a lattice in a sum
of ordinary components of $KL_{ij}$ containing the projection of
$L_{ij}$ to this sum. Suppose that the form
\[
                         (x,y)\longmapsto 7\tau(xy^*)
\]
is unimodular on $W$. Write $S$ for the image of $L_{ij}$ in $W/7W$.
Every vector in $S^\perp$ lifts to an element of $L_{ij}$ supported
on these components. In fact a lift in $W$, extended by zero, pairs
integrally with $L_{ij}$ under $\tau(xy^*)$, for which $L_{ij}$ is
self-dual. Thus $S^\perp\subseteq S$ and $2\dim S\ge\operatorname{rank}W$.

Use a scalar component $h$ with $g_{ij}^h=1$ only when
$d_{lh}\le1$ for all $l$. Its projected lattice
$7^{m_{ij}^h}\mathcal{O}$ is unimodular for $7\tau(xy^*)$, since
$m_{ij}^h+m_{ji}^h=1$. The map to its residue space vanishes on
$e_iR^2e_j$. For an intermediate index $l\ne i,j$ containing $h$,
the parities at $i,j$ are different, so
$g_{il}^h+g_{lj}^h=1$ and $m_{il}^h+m_{lj}^h=m_{ij}^h+1$.
At $l=i,j$ the diagonal radical contributes a factor of $7$.

Each of the $40$ matrices has precisely one column $t$ among
$14,15,16,17$ and precisely one among $21,23$.
The following parity calculations use the equations
$\sum_h(d_{ih}a_{jh}+d_{jh}a_{ih})=0$ for $i\ne j$ and
$a_{50,427}+a_{51,427}=1$ over $\mathbb{F}_2$, with absent entries
zero. In each case elimination gives rank $N-27$ for $N$ variables
$a_{ih}$ with $d_{ih}>0$. For each $h$ choose an $i$ with
$d_{ih}=1$ and set $a_{ih}=0$ by scaling the reference form at
$h$. The solution is then unique.

Suppose first that $t\in\{15,17\}$ and column $23$ occurs.
At $h=451,533,537$ the values $g_{t,23}^h$ are all $1$ and
$d_{lh}\le1$ for every $l$. Take $W$ to be the sum of these three
projected lattices. Then $S$ is a quotient of $V_{t,23}$ of dimension
at least $2$. Among the common constituents only $\chi_{535}$
has multiplicity greater than $1$, and it has multiplicity $2$
in each column. Thus the forms $B_v$ on this pair span a space
of dimension at most $2$. If $\dim S=3$, the alternating forms on
$S$ have dimension $3$, a contradiction. If $\dim S=2$, choose
a nonzero vector of $S^\perp$ and a lift supported on $451,533,537$.
All the commutators with the lifted $v$ vanish on this lift.
But a nonzero alternating form on $S$ is nondegenerate. This again
contradicts the formula for $B_v$.

Suppose now that a unique column $X$ has multiplicity $2$ at
$535$. All other columns containing $\chi_{535}$ have multiplicity
$1$ there. Their indices form the disjoint union of $I$ and $H$
in the table. For each of the two pairs in the
last two columns, denoted for the moment by $(j,h)$,
$j\in H$, $g_{jX}^h=1$ and $d_{lh}\le1$ for every $l$.
\[
\begin{array}{c|c|c|c|cc}
 t&X&I&H&(j,h)&(j',h')\\ \midrule
 14,16&23&\{2\}&\{0,31,t\}&(31,449)&(t,451)\\
 15,17&t&\{0,31\}&\{2,21\}&(2,533)&(21,451)
\end{array}
\]
For $i\in I$ and $j\in H$ the equations give $g_{ij}^{535}=1$.
For $i\in I$ all other constituents common to $i$ and $X$ have
multiplicity $1$ in both and $g_{iX}^h=0$. They are $507,533,537$
at $i=2$, $537,541$ at $i=0$ and none at $i=31$.
Thus the projection of $L_{iX}$ to $535$ is a direct summand
supported on $535$.

Choose the forms and bases at $535$ so that the valuations of the
scalar forms are $1$ on $I$ and $0$ on $H$. Thus $m_{ij}^{535}=0$
and $m_{ji}^{535}=1$ for $i\in I$, $j\in H$. Write $7B_i$ for
the projection of $L_{iX}$ to the space $K^{1\times2}$ at $535$.
Choose a basis at $X$ in which some $B_i$ is
$B=\mathcal{O}^{1\times2}$. The form at $X$ has matrix $7F$ with
$F\in\mathrm{GL}_2(\mathcal{O})$. To see this, the reverse lattice
for $7B$ is $7B^{\mathrm{t}}$ by duality with respect to $\tau$. The adjoint takes
a vector $x$ to the inverse form matrix at $X$ times $x^{\mathrm{t}}$
times the scalar form at $i$, of valuation $1$. For every $i\in I$
the same duality gives that $B_i$ is self-dual for the form with
matrix $F^{-1}$ on $K^{1\times 2}$.

Write $G_j$ for the projection of $L_{jX}$ to $535$ and $T_j$
for its intersection with that component, for $j\in H$. Multiplying
$L_{ji}$ by the direct summand $7B_i$ and using
$L_{ij}L_{jX}\subseteq L_{iX}$ gives
\[
             49\sum_{i\in I}B_i\ \subseteq T_j\subseteq G_j
             \subseteq 7\bigcap_{i\in I}B_i .
\]
Suppose $I=\{0,31\}$ and $B_0\ne B_{31}$. In some basis of $B_0$
the lattice $B_{31}$ has elementary divisors $7^r,7^s$ with $r\le s$.
Self-duality gives $r+s=0$, and the inclusions give $-1\le r\le s\le1$.
Consequently $r=-1$ and $s=1$.
Thus $7(B_0+B_{31})=B_0\cap B_{31}$, and $T_j=G_j$ for both $j$.
The two coordinate projections in a basis giving the elementary
divisors, extended by zero elsewhere, now preserve every $L_{lX}$
for $l\ne X$. The difference of these projections belongs to
$e_X\Lambda e_X$ by self-duality with respect to $\tau$, since it pairs integrally with
$\sum_{l\ne X} L_{Xl}L_{lX}$ and has trace $0$ against the centre.
Its square is a proper nonzero idempotent, which is impossible.

It therefore suffices to take $B_i=B$ for all $i\in I$. At $535$ all
$L_{lX}$ with $l\ne X$ project into $7B$, and their adjoints into
$B^{\mathrm{t}}$. Thus $\sum_{l\ne X} L_{Xl}L_{lX}$ projects into
$7M_2(\mathcal{O})$. Since this sum and $e_X \Zent(\Lambda)$ generate
$e_X\Lambda e_X$ additively, the image modulo $7$ on the plane
consists of scalars. The diagonal radical acts as zero modulo $7$.

For either pair $(j,h)$ in the table take $W$ to be the sum of
$7B$ at $535$ and the projected lattice at $h$ in $L_{jX}$.
The form $7\tau(xy^*)$ is unimodular on $7B$, since the form at
$j$ is a unit and the form at $X$ has matrix $7F$. The map
to $7B/49B$ vanishes on $e_jR^2e_X$. For $l\in I\cup H$ the first
factor through $l$ has coefficient divisible by $7$ at $535$,
using the diagonal radical for $l=j$. For $l=X$ use the action of
the diagonal radical at $X$. Thus $S$ is a quotient of $V_{jX}$
of dimension at least $2$ in each case. Independent alternating
forms on the two quotients give at least two independent pairs
of forms $B_v$. For both pairs only the matrices $v_X$ with $v_X^*=-v_X$ at $535$
can contribute, and these form a space of dimension $1$.
This contradiction excludes every occurrence of multiplicity $2$
at $535$.

\paragraph{The multiplicity of $\chi_{497}$.}
It remains to exclude column $X=16$ among the columns with
multiplicity $2$ at $497$. Only $3,6$ also contain this constituent.
Use $G_{ih},T_{ih},V_{ih},M_i$ as for column $13$. By
\eqref{e67:det} with $a_{50,427}+a_{51,427}=1$, the valuation
$a_{X,497}$ is even. The scalar quotients at $6$ vanish, and
those at $3$ are nonzero on $515,533$. The pair $3,6$ has
$g_{36}^h=1$ at both $497,515$.

Write $G_i,T_i$ for the two lattices at $497$. At $6$,
$T_6=G_6$, since $M_6$ meets a single summand in zero and projects
onto every summand. At $3$ the two elementary divisors of the
Gram matrix on $G_3$ have valuations with even sum, so either
$T_3=G_3$ or $T_3=7G_3$. In the first case choose
a common basis of the plane diagonalising the two lattices
by elementary divisors. The difference of the two coordinate
projections belongs to $U$ and has trace $0$ against the centre.
Thus it lies in $E$ by~\eqref{e67:centre} and duality with respect to $\tau$.
Its square is a proper nonzero idempotent, a contradiction.

In the second case $M_3$ has dimension $2$ and is the graph
of an isomorphism from $G_3/7G_3$ onto the sum of the lines
at $515,533$. Indeed it projects onto the plane and meets that
plane in zero. Write $a=m_{63}^{497}$ and $b=m_{36}^{497}$, so
$a+b=1$. Multiplication gives $7^aG_3\subseteq G_6$ and
$7^bG_6\subseteq7G_3$, the latter because the entire lattice
$G_6$ occurs on the plane alone. Thus $G_6=7^aG_3$.
Lift to $G_3$ a basis corresponding to the two lines of the
graph. Project onto the basis vector for $515$ along the other
one, and take the identity on the components $477,515$ and zero
elsewhere. This preserves $L_{3X}$ and $L_{6X}$. The only other
corners $L_{iX}$ with $i\ne X$ meeting these three components
have $i=5,29,48$, and the projection acts on them as the
identity. Hence it belongs to $U$. Its ranks give $P_6$, again
contradicting locality.

\paragraph{The remaining possibility with column $11$.}
Take $X=11$, with columns in the following order.
\[
 49,50,48,51,12,3,11,31,8,14,21,35,24,5,29,6,7,28,0,1,2 .
\]
Write $A=509$, $B=517$, $C=541$ for the three constituents of
multiplicity $2$, and $x=467$, $y=537$, $z=483$, $w=533$ for
the other constituents of $X$. Equations~\eqref{e67:det} together
with $a_{50,427}+a_{51,427}=1$ modulo $2$ have rank $56$ on $83$ variables. All three determinants at the
planes of $X$ have even valuation. On the other $20$ columns
take the valuations of the forms on the multiplicity spaces $\sigma_{ih}$ equal to $0$ or $1$. At
$x,y,z,w$ choose the valuation at $X$ equal to $1$.
The only nonzero scalar quotients $V_{ih}$ are
\[
       i=2:\ w,y,\qquad i=3:\ z,w,\qquad i=12:\ x,y.
\]
At each scalar constituent $h$ in $S_i\cap S_X$, $G_{ih}=7\mathcal{O}$
in these bases. At the three planes the lists of neighbours $i$ and
their valuations are
\[
 \begin{array}{c|c|c}
    &i&\sigma_{ih}\\\midrule
 A&12,1&0,1\\
 B&21,7,1&0,1,1\\
 C&12,21,0,1&0,0,1,1
 \end{array}
\]
On every remaining constituent one can take the valuation at its
first occurrence to be $0$.

For $i,j\ne X$ distinct write
\[
 l_{ij}^h=|\sigma_{ih}-\sigma_{jh}|,\qquad
 b_{ij}^h=(2-l_{ij}^h+\sigma_{jh}-\sigma_{ih})/2 .
\]
Thus $l_{ij}^h=g_{ij}^h$ and $b_{ij}^h=m_{ij}^h$.
There are $30$ pairs with $l_{ij}^h=1$ for some $h$, and each
has exactly two such constituents. The $30$ vectors
$(i,h)-(j,h)-(i,r)+(j,r)$ on the incidences for these pairs
and their two constituents $h<r$ have rank $30$ modulo $101$.
Consequently, simultaneous changes of bases by units can
make the residues of the two coordinates equal in $L_{ij}$ after division
by the respective powers of $7$ when $i$ precedes $j$ in the given order.
Indeed the corresponding homomorphism of tori is surjective over $k$ by
Smith normal form. In $L_{ji}$ the second residue is then $-u_h/u_r$
times the first, by duality with respect to $\tau$.

On each plane the two elementary divisors of the Gram matrix
on $G_{ih}$ have the same valuation since the sum of their valuations
is even. Thus $T_{ih}=7^{g_i}G_{ih}$ for $g_i=0$ or $1$,
where $h$ is suppressed. The plane has a common pair of isotropic
axes. Indeed, after scaling the form on a projected lattice to be
unimodular, its two distinct isotropic lines modulo $7$ lift by
Hensel's lemma to a basis on the two rational isotropic lines.
The forms for the different $i$ are proportional. Thus every
$G_{ih}$ is a direct sum on these same two axes. Write
$(a_i,b_i)$ for its two exponents, taking $(0,0)$ at the first
neighbour $o$ in the table. The common valuation of the elementary divisors is $2-g_i$, so
\[
 a_i+b_i=g_o-g_i+\sigma_{oh}-\sigma_{ih}.
\]
For either exponent $n_i$,
\[
 n_i-n_j\le\min\{b_{ij}^h,2-b_{ji}^h-g_i\}\quad(i\ne j).
\]
Indeed $L_{ij}L_{jX}\subseteq L_{iX}$ gives the first bound on
projections. Applying a map supported only at $h$ gives the second
bound on intersections.

Here are details of the short enumeration of these exponents.
At $0,7$ the only possible nonzero quotient is a single plane,
so it must be zero. Try both values of every other $g_i$ and
$-b_{oi}^h\le a_i\le b_{io}^h$ for $i\ne o$, with $b_i$
determined by the sum. Impose the inequalities for all pairs,
counting simultaneous interchange of the axes only once per plane.
This gives $4,5,10$ choices on $A,B,C$, respectively.
For each $i$ require that $\bigoplus_h V_{ih}$ have even dimension
and never just one nonzero summand. For every ordered pair $i,j$
distinct from $X$ and each generator of $L_{ij}$ supported
on a single constituent $h$ with $l_{ij}^h=0$ or on two constituents
with $l_{ij}^h=1$, apply the following condition. Count the constituents of the generator
with $V_{ih}\ne0$ and $b_{ij}^h+n_j=n_i$ on some axis,
using $n_i=1$ on scalar constituents. At each counted constituent
require $V_{jh}\ne0$, since otherwise multiplication
of a vector supported there alone would give a nonzero vector
of $M_i$ supported there alone. Also exclude a count of $1$, since
the projection of $M_j$ onto any nonzero $V_{jh}$ is surjective,
whereas $M_i$ meets each individual summand in zero.
These conditions leave $36$ choices.

Apply the scalar equations for the centre again. Use
$\sum_h d_{ih}u_h t_{ih}=0$ at all $21$ diagonals and the $30$
equalities of differences for the other $20$ vertices. For a
pair $i,X$ require that $t_{ih}-t_{Xh}$ be constant on
the set of $h$ with $V_{ih}\ne0$. This suffices because a scalar
on that sum preserves $M_i$. The system must have rank at least
$83-26=57$. Exactly three choices remain, all of rank $57$.
In the table the entries $(g,a,b)$ are the numbers $g_i,a_i,b_i$
at the indicated constituent and index $i$.
\[
\begin{array}{c|c|ccc}
 h&i&\mathrm{I}&\mathrm{II}&\mathrm{III}\\\midrule
 A&12&(1,0,0)&(1,0,0)&(1,0,0)\\
  &1 &(0,0,0)&(1,-1,0)&(1,-1,0)\\
 B&21&(1,0,0)&(0,0,0)&(1,0,0)\\
  &7 &(0,0,0)&(0,-1,0)&(0,0,0)\\
  &1 &(0,0,0)&(1,-1,-1)&(1,-1,0)\\
 C&12&(1,0,0)&(1,0,0)&(1,0,0)\\
  &21&(1,0,0)&(0,0,1)&(1,0,0)\\
  &0 &(0,0,0)&(0,0,0)&(0,0,0)\\
  &1 &(0,0,0)&(1,-1,0)&(1,-1,0)
\end{array}
\]

\paragraph{Determination of the lattices $L_{iX}$.}
Write $\xi_R,\eta_R$ for the coordinates on the two axes of the
plane $R=A,B,C$ after division by the indicated powers of $7$.
Use $x,y,z,w$ also for the four scalar coordinates after the same
division. Independent changes of units at $X$ make the equations
for $M_3,M_2$ respectively $z=w$ and $w=y$. Each space is an
isotropic line with both projections nonzero.

Consider $M_{12}$ in the sum of the planes $A,C$ and the lines
$x,y$. If its projection onto the two lines has rank $1$, its
kernel is a maximal isotropic plane in $A\oplus C$. The projection
of $M_{12}$ onto $A\oplus C$ lies in the orthogonal complement
of this kernel and hence in the kernel. The projection onto all
three planes therefore preserves every $L_{iX}$ with $i\ne X$. Its
ranks give $2P_1$, which is impossible. Thus the projection onto
$x,y$ has rank $2$ and its kernel is a line $k(a,c')$ with both components
nonzero.

In case $\mathrm{I}$ the lattices $G_{ih}$ in each plane coincide.
If $a,c'$ are nonisotropic, project orthogonally onto their
respective lines. This projection sends the plane part of $M_{12}$
into $k(a,c')$, by orthogonality to $(a,c')$ and isotropy of
$(a,c')$. Now $M_{21}$ is the graph of an isomorphism between
$B$ and $C$ since it has dimension $2$ and both projections are
onto. Conjugate the projection on $C$ by this isomorphism to give
the projection on $B$. Lift each projection to the common lattice
of its plane by lifting a basis of its image and kernel, and act
by zero on the scalar components. The resulting idempotent belongs
to $U$ and has ranks given by $P_1$, a contradiction.

In cases $\mathrm{II},\mathrm{III}$ the map in $L_{12,1}$ with
leading coefficients $1,1$ on $A,C$ sends $M_1$ into $M_{12}$
by projecting onto the two $\xi$-axes, by the exponents above.
It gives the kernel line just found. Thus $a,c'$ are isotropic
in every case left. In case $\mathrm{I}$ choose their lines as the
$\xi$-axes. In all cases take $\xi_A=\xi_C$ on the kernel line.

In cases $\mathrm{II},\mathrm{III}$ the reverse map projects onto
the two $\eta$-axes with coefficients $1,5$, since $-u_{509}/u_{541}=5$
in $k$. It follows that the kernel of the projection of $M_1$
onto $B$ lies in the two $\eta$-axes, with both components nonzero.
Indeed the reverse map has nonzero image by surjectivity onto
each plane, and the kernel has dimension $1$. The kernels of
the projections onto $A,C$ also have dimension $1$. By orthogonality
to the first kernel, their components on $C,A$, respectively,
lie on the same $\eta$-axes. Their components on $B$ are thus isotropic
and, by mutual orthogonality, on the same line. Use this line
as the $\eta_B$-axis. The three kernels span a plane in the sum
of the $\eta$-axes. Two are independent and dimension $3$ would
force every $\xi$-coordinate to vanish. The plane has an equation
with all coefficients nonzero, since it contains no coordinate
line. Its annihilator in the $\xi$-axes is a line with all
coordinates nonzero. For a vector of $M_1$ projecting onto a
generator of this line, isotropy implies that its $\eta$-part is in
the plane. Thus the line itself belongs to $M_1$. Its
$\xi_A$ and $\xi_C$ coordinates are equal, since multiplication
by the element of $L_{12,1}$ chosen above maps it onto
$k(a,c')$. Scale $\xi_B$ to have the same value on the
line. The three $\eta$-coordinates may be scaled independently
to give coefficients $1$ in the equation of the plane. These
changes at $X$ do not affect the ratios already chosen in
$L_{ij}$ for $i,j\ne X$. This gives
\[
       M_1:\qquad \xi_A=\xi_B=\xi_C,\qquad \eta_A+\eta_B+\eta_C=0.
\]
The choice of $\eta_B$ is compatible with the exponents in case
$\mathrm{III}$. Indeed $L_{21,1}$ acts on $B,C$ by projecting
onto the first axes with coefficients $1,1$. Since $M_{21}$ is
a graph, the kernel at $C$ in $M_1$ has zero first coordinate
on $B$. In case $\mathrm{II}$ either choice of axis on $B$
is possible and both are considered below.

For $M_{12}$ the reverse map gives $\eta_A+5\eta_C=0$ in
cases $\mathrm{II},\mathrm{III}$. In case $\mathrm{I}$ obtain
$\eta_A+\eta_C=0$ by orthogonality and scaling. The two functions
$\eta_A$ and $\xi_A-\xi_C$ on $M_{12}$ factor through $x,y$. Their
product is a diagonal quadratic form in $x,y$ with both coefficients
nonzero. Indeed the two hyperbolic terms in the isotropy equation
combine to a nonzero multiple of $(\xi_A-\xi_C)\eta_A$ by orthogonality
to the kernel line. Hence the two linear factors are independent
and each involves both variables. Scale $x$ and simultaneously
$y,z,w$ to get $\eta_A=x+y$. The other factor is then proportional
to $x-y$. A common scaling of the $\xi$-axes makes
$\xi_A-\xi_C=x-y$. In case $\mathrm{III}$ the maps in $L_{21,1}$
and $L_{1,21}$ force the equations of the graph at $21$,
since $-u_{517}/u_{541}=3$ in $k$. In case $\mathrm{I}$ the graph
pairs the isotropic axes by isotropy, so choose the bases on $B$
accordingly. Thus the full lists of equations at $12$ and $21$
when the latter has nonzero quotients are
\[
\begin{array}{ll}
 M_{12}:& \eta_A=x+y,\quad d \eta_C=-x-y,\quad \xi_A-\xi_C=x-y,\\
 M_{21}:& \xi_B=\xi_C,\quad \eta_B+f \eta_C=0,
\end{array}
\]
where $(d,f)=(1,1)$ in case $\mathrm{I}$, $d=5$ in case $\mathrm{II}$
and $(d,f)=(5,3)$ in case $\mathrm{III}$.
These equations and the exponents determine $L_{iX}$ integrally
by inverse image, and $L_{Xi}$ is its dual with respect to $\tau$.

\paragraph{The endomorphism ring at $X$.}
Let $\Gamma$ consist of the tuples preserving each projected
lattice separately. Its entry from axis $a$ to axis $b$ has
exponent $m_{ab}=\max_i(n_{ib}-n_{ia})$, where $n_{ia}$ is the
exponent of axis $a$ at $i$ and the maximum is over neighbours
on this constituent. On scalar constituents the exponents are $0$. Let $m$
be the sum of all entry exponents and $t=\dim_k(U/7\Gamma)$.
Then
\[
                 \operatorname{length}_{\mathcal{O}}(E/J)=t-m .
\]
Indeed $7\Gamma\subseteq U\subseteq\Gamma$, so the determinant
valuation of $U$ relative to ordinary matrix units is $m+16-t$.
The corresponding valuation of $E$ is $16$ by self-duality with respect to $\tau$
with weights of valuation $-2$. Now use $J=U^\sharp$.

For each matrix unit of $\Gamma$ with its power of $7$, its
residue action at $i$ is zero unless
$n_{ia}+m_{ab}=n_{ib}$, when it is the corresponding matrix
unit. Impose preservation of $M_i$ by a linear combination
of these actions, by multiplying a basis of $M_i$ and applying
the equations above. The following are the nullities and lengths.
The two choices in case $\mathrm{II}$ refer to the exponent
of the $\eta_B$-axis at $7$.
\[
\begin{array}{c|rrrr}
 &\mathrm{I}&\mathrm{II}\ (-1)&\mathrm{II}\ (0)&\mathrm{III}\\\midrule
 t&2&5&4&4\\
 m&0&3&3&3\\
 t-m&2&2&1&1
\end{array}
\]
In the first two columns, adjoining the equations
$\operatorname{Tr}(y_h)=d_{Xh}y_x$ for each constituent $h$
to the equations on $y\in\Gamma/7\Gamma$ leaves the nullities
unchanged. Thus for each $c\in \Zent(\Lambda)$ whose scalar components are divisible by $7$,
its component at $X$ pairs integrally with $U$, by integrality
of its trace at $X$. These components, including $7\cdot1$,
belong to $J$, so by~\eqref{e67:centre} $E/J$ has length at most $1$, a contradiction.
In the other two columns $E=\mathcal{O}1+J$ since $1\notin J$.

\paragraph{Exclusion by Hochschild cohomology.}
The following calculation gives the multiplication and rank for the last
two columns. In each corner with given residue equations divide
by the coordinate powers of $7$ and take a basis in reduced
echelon form of the solution space. Lift this basis and adjoin
$7$ times the coordinate vectors outside the pivot positions,
then multiply by the coordinate powers. For the reverse corner
take the inverse transpose of the basis matrix, multiplying the
coordinates at $h$ by $49/u_h$ and transposing the matrix units.
Use this same procedure on $\Gamma$ with the equations defining
$U/7\Gamma$ to obtain $U$ and then $J$. Replace by $1$ a basis
element of $J$ at which $7\cdot1$ has a unit coefficient. This
gives a basis of $E$, since $E/J$ has length $1$.
At the other diagonals take $\mathcal{O}1+7\{r\mid
\sum_h u_hr_h=0\bmod 7\}$ on the corresponding support.
Multiply by ordinary matrix multiplication and solve in the
resulting bases before reduction. In each case the dimension is
$328$, with $6432$ composable pairs of basis elements.

Let $R$ be the resulting algebra, $S=\bigoplus_i ke_i$ and
$N=\operatorname{rad}R$. Use the normalised relative bar resolution with terms
$R\otimes_S N^{\otimes_S j}\otimes_S R$. These are projective
bimodules since $S$ is separable. The contraction inserts $1$
on the left and projects the previous first factor onto $N$
along $S$. The Hochschild cochain spaces
$C^j=\operatorname{Hom}_{S\text{-}S}(N^{\otimes_S j},R)$
have dimensions
\[
             92,\quad994,\quad17161,\quad353061
                 \qquad (j=0,1,2,3).
\]
Indeed take all composable strings of radical basis vectors
and allow as images all basis vectors in the corner of the product.
For each composable triple $a,b,c'$ of radical basis vectors
equate to zero the coefficients of
\[
       aF(b,c')-F(ab,c')+F(a,bc')-F(a,b)c' .
\]
Taking the coefficients of the images of the pairs as unknowns,
the ranks over $\mathbb{F}_7$ are $16231,16229$ respectively.
For the actual block the first differential has rank $92-27=65$.
Since $\dim\operatorname{HH}^1=6$, the next has rank $994-65-6=923$.
Since $\dim\operatorname{HH}^2=6$, the differential from
$C^2$ to $C^3$ would have rank $17161-923-6=16232$.
Neither of the computed ranks has this value.

\paragraph{The remaining possibility with column $10$.}
The only choices left are $(9,12,14,21)$ and $(10,12,14,21)$.
Consider the latter. For the following calculation one can take
the basic order over $\mathbb{Z}_7$. In fact the automorphism
$\zeta\mapsto\zeta^7$ on roots of unity of order prime to $7$
fixes all the ordinary values by the character table. Hence it
fixes the Brauer characters by surjectivity of the decomposition
map. The block descends to $\mathbb{F}_7$ and is split there,
since each simple is fixed by Frobenius and finite division
rings are fields. Lift the projectives over $\mathbb{Z}_7$.
The ordinary values are in $\mathbb{Q}_7$, and again the
multiplicities $1$ give Schur indices $1$. Thus the preceding
adjoint calculation holds over this coefficient ring.

All columns are multiplicity free. There are $33$ unordered
pairs with two nonzero quotients $G_{ij}^h/T_{ij}^h$ and one
pair $(10,12)$ with four, at
\[
                         467,\ 509,\ 537,\ 541 .
\]
All other quotients vanish. At the exceptional pair the image
of $L_{10,12}$ in the four lines is a plane, by self-duality
as in the calculation at column $13$. Its generator matrix has
four nonzero columns. If two are proportional, the complementary
two are proportional as well. Indeed the plane is its own
orthogonal complement for a diagonal form with nonzero entries,
so complementary minors vanish together. In this case the
plane is a direct sum of lines on the two pairs. In
\eqref{e67:cross} it then suffices to impose equality on each
of the two pairs separately. This leaves only $21+33+2=56$
equations, whereas $N-26=83-26=57$.

Thus the four points are distinct and the generator
matrix can be written in the form
\[
  \begin{pmatrix}1&0&1&1\\0&1&1&t\end{pmatrix},
  \qquad t=2,3,4,5,6 ,
\]
by row operations and scaling the coordinates. At the same time it is possible to
make the two residues equal on each of the other $33$ lines for $i<j$.
Indeed form the $33$ rows
$(i,h)-(j,h)-(i,l)+(j,l)$ for those lines and the three rows
comparing the first exceptional coordinate with each other one.
They have rank $36$ over both $\mathbb{F}_2$ and $\mathbb{F}_3$,
so the map on residue units is onto by Smith normal form.

Use the diagonal lattices and the exponents $m_{ij}^h$ given
below for multiplicity-free columns. At the four nonzero
quotients use the inverse image of the plane, and for the reverse
direction the inverse image of its orthogonal complement with
weights $u_h$. Use the same rule with the lines for the other
pairs, and the whole projected lattice at a zero quotient.
Bases by row reduction and coordinatewise products give
dimension $301$ and $4845$ composable pairs in each case.
For the relative bar resolution above the dimensions in degrees
$0,1,2$ are $83,662,7655$. For each of the five values of $t$,
equating the coefficients of $aF(b)-F(ab)+F(a)b$ to zero on
composable pairs of radical basis elements gives rank $599$
on the $662$ unknowns. Since the centre has dimension $27$,
this gives $662-599-(83-27)=7$ in degree $1$, a contradiction.
Consequently the four columns are $9,12,14,21$. In particular
every off-diagonal Cartan entry is at most $2$.

\paragraph{The equivalence of the identity components.}
For the complexes renumber the projectives. The following
table gives each column by the support of its ordinary character.
Take $t=515$ as in the calculation of the first four covers.
For $t=517$ interchange $515$ and $517$ throughout.
\[
\begin{array}{c|l@{\qquad}c|l}
j&h\in S_j&j&h\in S_j\\\midrule
1&429,431,435&12&433,439,469,507\\
2&427,469,481,511&13&439,453,507,537\\
3&431,435,477,481,515&14&481,511,515\\
4&423,427,431,481&15&435,483,515\\
5&453,467,509,537,541&16&477,497,515\\
6&483,497,511,515,533&17&471,517\\
7&467,483,533,537&18&437,449,471\\
8&433,449,507,535&19&535,537,541\\
9&469,507,511,533&20&509,517,541\\
10&451,497,533,535&21&507,533,535,537\\
11&449,451,471,517,535,541&&\\
\end{array}
\]
The order has the following explicit description. Number the vertices from $1$ to
$21$ by reading the left half of the table downwards and then the
right half. Use Lemma~\ref{lem:orderpair} for $L_{ii}$
with $p=7$ and weights $u_h$ for the form $\tau$.
For each $h$ choose the first vertex $i$ with $h\in S_i$ as base
vertex and take $a_{ih}=0$ or $1$ according to the parity found
above, with $0$ at the base vertex. This is possible by scaling the
reference form and changing the bases on the multiplicity lines.
Thus
\[
 m_{ij}^h=(2-g_{ij}^h+a_{jh}-a_{ih})/2 .
\]
There are $33$ pairs with $|S_i\cap S_j|=2$. By the nonzero solution
of~\eqref{e67:det} each has $g_{ij}^h=1$ at both constituents.
For a single common constituent $g_{ij}^h=0$ and $L_{ij}$
equals its projection.
For each pair with $i<j$ and $S_i\cap S_j=\{h,l\}$, $h<l$, form the row
with entries $1$ at $(i,h),(j,l)$ and $-1$ at $(i,l),(j,h)$,
$0$ elsewhere. The $33$ nonzero elementary divisors of this
$33$ by $80$ matrix are units. Hence changes of bases by units can make the
two residues equal after scaling each projection of $L_{ij}$ to $\mathcal{O}$, as in Section~\ref{ff:orders}.
After dividing the coordinates by their respective powers of $7$,
use the basis $(1,1),(0,7)$ and in the reverse direction
$(1,-u_h/u_l),(0,7)$ by duality with respect to $\tau$. Multiplication is coordinatewise
at the common indices. Expressing products in these bases before reduction
gives an algebra of dimension $280$ with $1495$ nonzero products among
$4088$ composable pairs of basis vectors, using for the diagonal
orders the identity, then $7(v_h-(u_h/u_l)v_l)$ for each
$h\in S_i$ except the first and last indices and finally $49v_l$.
In the diagonal basis $v_h$ is the coordinate vector at $h$ and $l=\max S_i$.
Use the least nonnegative residues of the coefficients $-u_h/u_l$
modulo $7$ in both types of bases. Changing a lift adds a multiple
of the last basis vector.

For the calculation of the complexes use right projectives, so that
the $(i,j)$ corner of each new endomorphism algebra consists of maps
from summand $j$ to summand $i$. Passage to opposite algebras gives
the equivalences for left modules. At each step keep the indicated
projectives in degree $0$. Replace each other projective by the
two-term complex of its minimal left approximation in degrees $-1,0$
as in Appendix~\ref{app:coverf}. First keep
$\{18,20\}$, then $\{5,11,19\}$, and then the complement of
$\{1,17,18,20\}$ five times. The successive dimensions of the
endomorphism algebras are $285,305,357,375,367,342,292$. For block
$58$ of $2.F_4(2)$, take the order of Section~\ref{ff:orders}
and keep only the third vertex, Brauer character $95$. The resulting
algebra also has dimension $292$. At all eight steps, for every pair
of summands, the ranks of the two differentials adjacent to degree
$n$ in the Hom complex sum to the dimension in degree $n$ for both
$n=-1$ and $n=1$. The triangles of the minimal left approximations
give generation. As in Appendix~\ref{app:coverf}, compute the products
in degree $0$ modulo homotopies. The correspondence of vertices from the first
algebra to the second is
\[
 2,6,10,8,20,21,16,1,14,15,5,4,12,17,11,18,9,7,13,3,19.
\]
Here is a linear calculation of the isomorphism over $\mathbb{F}_7$.
For either algebra the dimensions of the successive powers of the
radical $J$, starting at $J$, are $271,201,91,21,0$. The $70$ arrows
lie in distinct off-diagonal corners. In each such corner the
dimensions for $J,J^2,J^3,J^4$ are $2,1,1,0$. Choose an arrow
representative $a$ in the first algebra, the corresponding $a'$ in
the second and a basis vector $z'$ of the corresponding corner of
$J^3$. Seek the image of $a$ in the form $x_a a'+y_a z'$, with
$x_a\in\mathbb{F}_7^\times$.

First use the radical layers. Choose bases of paths by appending
one arrow at a time to the preceding basis, taking independent
images modulo the next radical power in each corner. The same paths
give bases in both algebras. Write $c_{w,v}$ and $c'_{w,v}$ for the
coefficients of a basis path $v$ in an extension $w$ of a basis
path by one arrow, in the corresponding layer. With $x_w$ the
product of the $x_a$ along $w$, require
\[
               c_{w,v}x_v=c'_{w,v}x_w .
\]
Zero coefficients coincide. Taking logarithms to base $3$ gives
linear equations modulo $6$. The coefficient and augmented matrices
both have rank $49$ modulo $2$ and modulo $3$. Conjugating by a
diagonal unit allows $x_a=1$ along a spanning tree. Both matrices
then have rank $69$ modulo each prime, giving six solutions.

For each solution, define the map on the path basis by substitution,
including the indicated correspondence of idempotents. Require that
it commute with right multiplication by arrows, now using the full
products. These are linear equations in the $y_a$, since two factors
from $J^3$ give zero. The coefficient and augmented matrices both
have rank $30$ in all six cases. Choose a solution for the $y_a$.
Since the arrows and vertex idempotents generate the algebra, the
map is multiplicative and
is invertible by the calculation on the layers. Substitution also
verifies the $21$ identities and the products of all $4314$ composable pairs of basis vectors.
The interchange of $\chi_{515}$ and $\chi_{517}$ preserves the
trace weights and therefore gives isomorphic orders by the same
construction.
By Theorem~\ref{ff:main} for the trivial extension and
Section~\ref{ff:seven}, block $58$ of $2.F_4(2)$ is derived
equivalent to $k[D\rtimes E]$ with $E=C_3\times\mathrm{SL}_2(3)$.
The isomorphism $b\simeq k[D\rtimes E]$ was proved in the calculation of
the Hochschild cohomology of the Brauer correspondent.
Choosing a standard derived equivalence for block $58$ and its
Brauer correspondent by Rickard~\cite[Corollary~3.5]{Rick91}
and composing gives the required standard derived equivalence.

\paragraph{The outer involution and extensions stabilising the block.}
By Section~\ref{gr:15.10}, the outer involution of $G$
interchanges $231$ and $232$ and their distinct faithful central
characters. Applying this involution gives the equivalence on
the identity components for $232$. As for $257$ and $258$ at
the end of Appendix~\ref{app:covere}, every extension of index
prime to $7$ stabilising the block acts on $G$ by inner automorphisms.
Every representative normalising $D$ therefore acts on $G$ by
conjugation by an element of $\Norm_G(D)$. Thus the two-sided tilting
complex is invariant and the quotient in Lemma~\ref{ta:inner} is
trivial. By that lemma the graded derived equivalence is compatible
with the Brauer map.

This proves the assertion for $231$ and $232$.
For groups of types $\mathsf{E}_6$, $^2\mathsf{E}_6$ and $\mathsf{E}_7$ at arbitrary $q$
see Proposition~\ref{e67:main}.
\par\endgroup

\clearpage\section{The sporadic blocks}\label{app:ordinary}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Neu\relax\newcommand{\Neu}{\operatorname{N}}
\let\Irr\relax\newcommand{\Irr}{\operatorname{Irr}}
\let\Id\relax\newcommand{\Id}{\operatorname{Id}}
\let\GL\relax\newcommand{\GL}{\operatorname{GL}}
\newtheorem*{Appordinaryclaim}{Result}
Use the ordinary character tables of the GAP Character Table
Library~\cite{CTblLib} and its numbering of the blocks listed after
Proposition~\ref{prop:sporadic}. For a block $B$ of a finite group $G$,
let $k(B)$ and $\ell(B)$ be the numbers of irreducible ordinary and Brauer
characters, respectively. Work over an algebraically closed field $k$
of characteristic $p$. Let $P$ be a defect group
of $B$ and let $m_B(p)$ be the multiplicity of
$p$ as an elementary divisor of the Cartan matrix of $B$.
\begin{Appordinaryclaim}
Let $B$ range over the $64$ blocks in the list. Then
$\sum_B k(B)=982$ and $\sum_B\ell(B)=769$. Of these blocks, $61$ have
defect group $C_p^2$. In each of these $61$ cases the Brauer correspondent is
Morita equivalent to the group algebra of the semidirect product
of the defect group with its inertial quotient, since the $2$-cocycle
in Külshammer's theorem is a coboundary.
For $53$ of these $61$ blocks the pair $(k(B)-\ell(B),m_B(p))$
determines the inertial quotient as a subgroup of $\GL_2(p)$ up to conjugacy.
For each of the other eight blocks it leaves two possibilities,
distinguished in Appendix~\ref{app:planes} by means of a triple cover or
the orders of elements.
\end{Appordinaryclaim}

\paragraph{The projection.}
Let $X$ be a set of representatives of the conjugacy classes of
$p$-regular elements of $G$. For the ordinary irreducible characters
$\chi_i,\chi_j$ of $B$, compute the matrix with entries
\[
       R_{ij}=\sum_{x\in X}
         \frac{\chi_i(x)\overline{\chi_j(x)}}{|\Cent_G(x)|}.
\]
This is the orthogonal projection onto the space spanned by the
columns of the decomposition matrix $D$. In fact setting the values of
class functions on $p$-singular elements equal to $0$ gives a self-adjoint
idempotent. As in Section~\ref{sec:sporcount}, its image is the
orthogonal direct sum over the blocks of the spaces spanned by the
characters of the projective indecomposable modules. In the basis of
ordinary irreducible characters of $B$ their coefficient vectors are
the columns of $D$ by Brauer reciprocity. Thus
\[
        R=D(D^{\mathrm{t}}D)^{-1}D^{\mathrm{t}},\qquad
        \operatorname{rank} R=\ell(B).
\]
Neither the Brauer character table nor a choice of projective
characters is needed to compute $R$.

The decomposition map is onto over the integers by~\cite[Theorem~6.5.11(i)]{Linck}. Indeed, write
the trivial ordinary character as an integral sum of inductions
from elementary subgroups by Brauer induction. Multiply by the
given Brauer character after restriction to $p$-regular elements
and apply the tensor identity. On the elementary subgroups every
Brauer character lifts since these groups are nilpotent. Project
to the block in question. Thus the rows of $D$ span the full
lattice. Hence some unimodular integral matrix $U$ satisfies
$UD=\left(\begin{smallmatrix}I\\0\end{smallmatrix}\right)$.

Set $H=|P|$. The elementary divisors of the Cartan matrix
divide $H$ by~\cite[\S1, before Theorem~1.14]{Sam14}. If they are
$d_1,\ldots,d_{\ell(B)}$ in increasing order, then the nonzero diagonal
entries of the Smith normal form of $HR$ are the $H/d_i$ in reverse order.
Indeed $U(HR)U^{\mathrm{t}}$ has $H(D^{\mathrm{t}}D)^{-1}$ as its
upper left block and is zero elsewhere. For each block check
that $HR$ is integral and symmetric, that $(HR)^2=H(HR)$ and that
the trace and rank of $R$ equal the number of nonzero diagonal
entries of the Smith normal form of $HR$.

\par
\paragraph{Two restrictions on the inertial quotient.}
For every block in the list with defect $2$, $P=C_p^2$
by Section~\ref{gr:17.2}. Write $E$ for the inertial quotient acting on $P$.
By Külshammer's theorem~\cite[Theorem~1.20]{Sam14}, after reduction the Brauer
correspondent is Morita equivalent to $k_\alpha[P\rtimes E]$ for a
$2$-cocycle $\alpha$ of $E$ with values in $k^\times$, inflated to $P\rtimes E$.
Let $r_\alpha$ be the number of conjugacy classes of reflections in $E$
which are regular for $\alpha$. Then
\[
 \begin{aligned}
 k(B)-\ell(B)&=\sum_{x\in (P\setminus\{0\})/E} |E_x|,\\
 m_B(p)&=r_\alpha.
 \end{aligned}
\]
For the first equality use Brauer's formula~\cite[Theorem~1.37]{Sam14}.
Since $P$ is abelian, every subgroup is fully normalised in the fusion
system of $B$ and the extension axiom extends every morphism between
subgroups of $P$ to an element of $E$. By~\cite[Lemma~1.36]{Sam14}
it therefore suffices to take one subsection $(x,b_x)$ for each $E$-orbit in $P$.
The term at $0$ is $\ell(B)$. For $x\ne0$ the block $b_x$ of $\Cent_G(x)$
has defect group $P$ and inertial quotient $E_x$. The kernel of the
action of $E_x$ on $P/\langle x\rangle$ is a $p$-group and hence trivial.
Thus $E_x$ is cyclic. Factoring out the central subgroup $\langle x\rangle$
preserves the number of simple modules and gives cyclic defect with
the same inertial index. Indeed, let $T$ be the inverse image in $\Cent_G(x)$
of the centraliser of $P/\langle x\rangle$ and let $f$ be the block of
$\Cent_G(P)$ in the chosen maximal pair. Every element of $T$ normalises
$P$, fixes $x$ and acts trivially on $P/\langle x\rangle$. Thus
$T/\Cent_G(P)$ is a $p$-group, and $\Norm_T(P,f)=\Cent_G(P)$ since $E_x$
is a $p'$-group. The sum of the distinct $T$-conjugates of $f$
is a block idempotent of $kT$. Indeed $f$ is a full idempotent in the
corresponding summand, and $fkTf=fk\Cent_G(P)f$ by orthogonality. Hence this is the
unique block of $T$ covering $f$. Its stabiliser in
$\Norm_{\Cent_G(x)}(P)$ is therefore $T \Norm_{\Cent_G(x)}(P,f)$. Factoring out $T$
gives $\Norm_{\Cent_G(x)}(P,f)/\Cent_G(P)=E_x$. Indeed, the covering block
maps to the block in the quotient Brauer pair. To see this, apply
the quotient map to the Brauer image of $b_x$ at $P$.
In a coset of $\langle x\rangle$ fixed by $P$, each nontrivial
$P$-orbit has coefficient sum $0$. Hence the result is the Brauer
image at $P/\langle x\rangle$ of the quotient block. The sum of
the $T$-conjugates of $f$ is the idempotent of the covering block,
and factoring out the central $p$-subgroup preserves block idempotents.
The first equality now follows
from Dade's theorem on blocks with cyclic defect groups~\cite[Theorem~8.6]{Sam14}.

For the second equality use
Proposition~\ref{ap:cartan:p:second} and the proof of
Theorem~\ref{ap:cartan:t:free} in Appendix~\ref{app:cartan}
with $L=p$ and $r=2$. The count of conjugacy classes of reflections
in the first paragraph of that proof does not require them to generate $E$.
Neither equality requires the assumption that $B$ and its Brauer
correspondent have the same number of simple modules.

\paragraph{Enumeration.}
Denote by $\Id(E)$ the pair of integers giving the isomorphism
type of $E$ in the GAP Small Groups Library~\cite{SmallGrp,GAP}.
Use GAP to enumerate the conjugacy classes of $p'$-subgroups of
$\GL_2(p)$, obtaining $2,9,30,50,70$ classes for $p=2,3,5,7,11$,
respectively. An upper bound for the number of conjugacy classes of
reflections is $\sum_x (|E_x|-1)$, with $x$ running over the same
representatives of orbits on $P\setminus\{0\}$. Indeed each reflection
is conjugate to a nonidentity element of some $E_x$. First impose the equality for
$k(B)-\ell(B)$ and discard every group for which this upper bound is
less than $m_B(p)$. For instance, at $5$ the group $[16,13]$ has three
orbits with stabilisers of order $2$. The sum is $6$, for which the
required multiplicity is $4$, whereas the upper bound is $3$.

For each remaining group count the conjugacy classes of elements $s$
with $\operatorname{rank}(s-1)=1$. The following are all the remaining
groups with nontrivial Schur multiplier $M$. The last two columns
give $r_\alpha$ for the trivial class and for each nontrivial class
in $\mathrm{H}^2(E,k^\times)$, respectively.
\[
\begin{array}{c|c|c|cc}
 p&\Id(E)&M&[\alpha]=1&[\alpha]\ne 1\\ \hline
 3&[8,3]&C_2&2&0\\
 5&[12,4]&C_2&2&0\\
 5&[24,5]&C_2&2&0\\
 5&[32,11]&C_2&4&1\\
 7&[72,25]&C_3&4&0
\end{array}
\]
To compute the last column take a Schur cover of $E$ with kernel $M$.
The characters $M\to k^\times$ give distinct classes in $\mathrm{H}^2(E,k^\times)$,
since a character giving a coboundary extends to the cover and $M$
lies in its derived subgroup. These are all the classes since $E$
has order prime to $p$ and $k$ is algebraically closed, so that
$|\mathrm{H}^2(E,k^\times)|=|M|$. Here $M$ has prime order. Thus for any
nontrivial character of $M$, a reflection is regular precisely when
its lift commutes with lifts of generators of its centraliser. In each
case the last entry is less than the required multiplicity.

\par
\paragraph{The list of actions.}
The last column lists the second possibility when the two numerical
conditions do not determine the action. For each row and each value of
$\Id(E)$ listed, there is one conjugacy class of subgroups of $\GL_2(p)$.
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$p$&blocks&$k(B)$&$\ell(B)$&$m_B(p)$&$\Id(E)$&alternative\\\midrule
$2$&$5$&$4$&$3$&$0$&$[3,1]$&\\
$3$&$6$&$6$&$5$&$0$&$[8,4]$&$[8,1]$\\
$3$&$1$&$6$&$4$&$0$&$[4,1]$&\\
$3$&$8$&$9$&$7$&$1$&$[16,8]$&\\
$3$&$4$&$9$&$5$&$2$&$[8,3]$&\\
$5$&$2$&$16$&$14$&$1$&$[48,33]$&$[48,5]$\\
$5$&$7$&$16$&$12$&$2$&$[24,5]$&\\
$5$&$15$&$20$&$16$&$3$&$[96,67]$&\\
$5$&$2$&$20$&$14$&$4$&$[32,11]$&\\
$5$&$2$&$14$&$6$&$2$&$[12,4]$&\\
$7$&$5$&$27$&$24$&$2$&$[144,121]$&\\
$7$&$3$&$27$&$21$&$4$&$[72,25]$&\\
$11$&$1$&$50$&$45$&$4$&$[600,54]$&\\
\bottomrule
\end{tabular}
\end{center}
For $p=11$ the multiplier can be determined directly. The derived
subgroup $E'$ of $E$ is perfect of order $120$ with quaternion
Sylow $2$-subgroup of order $8$. The centre of $E$ has order $10$
and meets $E'$ in a subgroup of order $2$, as a check in GAP confirms.
Thus $E=C_5\times E'$. The Sylow subgroups of $E'$ for odd primes
are cyclic. For $Q_8$ lift its generators
to $x,y$ and rescale $x$ so $yxy^{-1}=x^{-1}$. The square $x^2$
is a scalar times $y^2$, so $x^2=x^{-2}$. Rescale $y$ so
$y^2=x^2$. These are the quaternion relations. Thus every class
in $\mathrm{H}^2(E',k^\times)$ restricts trivially to every Sylow subgroup and
vanishes by corestriction. The commutator of a lift of a generator of
$C_5$ with lifts of $E'$ gives a homomorphism $E'\to k^\times$, trivial
by perfection. Rescaling the first lift to have order $5$ gives a
splitting over $E$.

Appendix~\ref{app:planes} distinguishes the two possibilities for
$M_{22}$ and its covers, $\mathrm{Suz}$ and $\mathrm{O'N}$ at $3$,
and for $\mathrm{He}$ and $\mathrm{Fi}_{24}'$ at $5$.
At $3$ the inverse image of $P$ in the triple cover of the simple group
is nonabelian. The commutator form on $P$ is therefore nonzero and
the normaliser acts with determinant $1$, which excludes $C_8$.
For the Mathieu covers use the image of $P$ in $M_{22}$.
At $5$ the alternative contains an element of order $24$.
There is no such element in $\mathrm{He}$ or in $\Norm_G(P)/\Cent_G(P)$
for $G=\mathrm{Fi}_{24}'$. This excludes the alternative in both cases.
In each case the number of conjugacy classes of the resulting
group $E$ equals $\ell(B)$. Since the factor set is a coboundary,
the simples of the Brauer correspondent correspond to those of
$k[P\rtimes E]$. These are precisely the inflations of the simple
$kE$-modules since $P$ is a normal $p$-subgroup. Thus the Brauer
correspondent has $\ell(B)$ simple modules up to isomorphism.

\par
\paragraph{The double cover of the Baby Monster and the Monster.}
For block $73$ of $2.\mathbb{B}$ at $7$ and the principal block
of $\mathbb{M}$ at $11$, let $C$ be the Cartan matrix of the block.
The elementary divisors are as follows.
\[
 \begin{array}{c|c|r|c}
   &\ell(B)&\det C&\text{elementary divisors with multiplicities}\\\hline
 2.\mathbb{B}[73]&24&2401&1^{(21)},7^{(2)},49^{(1)}\\
 \mathbb{M}[1]&45&1771561&1^{(40)},11^{(4)},121^{(1)}
 \end{array}
\]
In both cases the two numerical conditions already determine the
action on $P$. The same action at $p=7$ occurs
for the principal blocks of $\mathrm{Th}$ and $\mathbb{B}$
and for block $2$ of both $\mathbb{B}$ and $\mathbb{M}$.
This gives an independent check of the Morita equivalence classes of
the normaliser blocks in the five arguments using the graph automorphism
of $F_4(2)$. The group of order $72$ occurring in the other three cases
at $p=7$ cannot give any of these five actions.

The projection gives a necessary condition for a decomposition
matrix $D$, for example for $\mathrm{Th}[1]$ and $\mathbb{B}[2]$ at
$p=7$ or $\mathbb{M}[1]$ at $p=11$. In the first two cases the projection
has $729$ entries and in the third it has $2500$. Suppose $D$ has
$\ell(B)$ independent integral columns whose span over $\mathbb{Z}$
contains every integral vector in their rational span.
Then $D(D^{\mathrm{t}}D)^{-1}D^{\mathrm{t}}=R$ precisely when the
columns generate the lattice of projective characters. Indeed equality
of the projections determines the rational span. For the decomposition
matrix the calculation with $U$ above shows that the integral span is
the full lattice in this subspace. Even for nonnegative $D$ this does not prove
that its columns are characters of projective indecomposable modules.

\paragraph{The three blocks with other defect groups.}
For $J_1[1],\mathrm{Co}_3[2]$ at $2$, the individual
counts are $k=8,\ell=5$ and the elementary divisors are
$1,1,2,2,8$. For $\mathrm{O'N}[1]$ at $3$ the counts are
$k=18,\ell=14$ and the elementary divisors are
$1^{(11)},9^{(2)},81^{(1)}$. The argument for $C_p^2$ does not apply to
these blocks.

These calculations determine the algebras of the Brauer
correspondents for the $61$ blocks up to Morita equivalence.
The construction of the complexes and the verification of
compatibility with the Brauer map require separate arguments.
\par\endgroup

\clearpage\section{Distinguishing the possible actions in the eight remaining cases}\label{app:planes}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Irr\relax\newcommand{\Irr}{\operatorname{Irr}}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\let\SL\relax\newcommand{\SL}{\operatorname{SL}}
\let\cct\relax\newcommand{\cct}[1]{\href{https://www.math.rwth-aachen.de/~Thomas.Breuer/ctbllib/ctbltoc/data/#1.html}{\texttt{#1}}}
\let\ON\relax\newcommand{\ON}{\mathrm{O'N}}
\let\Suz\relax\newcommand{\Suz}{\mathrm{Suz}}
\let\Fi\relax\newcommand{\Fi}{\mathrm{Fi}_{24}'}
For eight of the $61$ blocks with defect group $C_p^2$, the
calculation in Appendix~\ref{app:ordinary} leaves two possibilities
for the action of the inertial quotient. The following argument distinguishes them.
Number the blocks as in the GAP Character Table Library~\cite{CTblLib}
and the groups as in the GAP Small Groups Library~\cite{SmallGrp,GAP}.
\[
\begin{array}{clcc}
\toprule
p &\text{blocks}&\text{inertial quotient}&\text{excluded}\\
\midrule
3 &M_{22}[1],\ 2.M_{22}[6],\ 4.M_{22}[10,11],
       \ \Suz[2],\ \ON[2]&[8,4]=Q_8 &[8,1]=C_8\\
5 &\mathrm{He}[1],\ \Fi[2]&[48,33]&[48,5]\\
\bottomrule
\end{array}
\]
This determines the inertial quotient up to conjugacy in $\operatorname{GL}_2(p)$ in each of these eight cases.
No derived equivalence is used in the argument.

\paragraph{The defect group at $p=3$.}
Write $G$ for one of $M_{22},\Suz,\ON$,
$B$ for its indicated block and $e_B$ for the block idempotent
over the valuation ring of a splitting $3$-modular system. For an
element $y$ of the indicated class the ordinary character table gives
\[
 a_y=[y]e_B=\frac{1}{|G|}\sum_{\chi\in\Irr(B)}
               \chi(1)\overline{\chi(y)}.
\]
Here $[y]$ extracts the coefficient of one group element. The formula
follows by summing ordinary primitive central idempotents in the block.
\begin{center}
\begin{tabular}{lcrrr}
\toprule
$G$&$y$&$|\Cent_G(y)|$&$a_y$&$n=|y|$\\
\midrule
$M_{22}$&$1$&$443520$&$36863/49280$&$1$\\
$\Suz$&$5\mathrm{A}$&$1800$&$523/102502400$&$5$\\
$\ON$&$5\mathrm{A}$&$180$&$1/872960$&$5$\\
\bottomrule
\end{tabular}
\end{center}
In each case $a_y$ is a $3$-adic unit and the centraliser has
$3$-part $9$. Take $P\in\operatorname{Syl}_3(\Cent_G(y))$. The Brauer map on
$P$-invariants keeps the coefficients on $\Cent_G(P)$, including this
nonzero residue at $y$. Thus $\Br_P(\bar e_B)\ne0$. Since the
defect is $2$, $P$ is a defect group. It is elementary abelian since
$\ell(B)=5$ in each case, whereas for cyclic defect $\ell(B)$ would
divide $3-1=2$ by~\cite[Theorem~8.6]{Sam14}.

\paragraph{Commutators in the triple cover.}
Take $1\ne u\in P$ and $g=yu$, of order $3n$. The centraliser
$\Cent_G(g)$ contains $\langle y\rangle\times P$, hence has order
divisible by $9n$. Let $\pi:\widehat G\to G$ be the central triple
cover, with kernel $Z$. Each lift of $g$ has order $3n$ or $9n$.
The next table gives the distinct centraliser orders for all elements
of the indicated orders, including those that need not lift $g$.
\begin{center}
\begin{tabular}{lcrrc}
\toprule
$G$&$3n$&in $G$ at $3n$&in $\widehat G$ at $3n,9n$&
$3|\Cent_G(g)|$\\
\midrule
$M_{22}$&$3$&$36$&$36,\ 1330560$&$108$\\
$\Suz$&$15$&$15,\ 45$&$45,\ 900,\ 5400$&$135$\\
$\ON$&$15$&$45$&$45,\ 540$&$135$\\
\bottomrule
\end{tabular}
\end{center}
\par
The divisibility by $9n$ determines $|\Cent_G(g)|$ in all three cases.
Suppose that $\widehat P=\pi^{-1}(P)$ were abelian. Every lift
of $y$ commutes with $\widehat P$. Indeed the commutator with
any element of $\widehat P$ is central and its $n$th power is trivial, since the
lift raised to $n$ belongs to $Z$. Now
\[
 \Cent_G(g)=\langle y\rangle\times P\quad(n=5),\qquad
 P\in\operatorname{Syl}_3(\Cent_G(g))\quad(n=1).
\]
In either case the homomorphism
\[
 \Cent_G(g)\longrightarrow Z,\qquad
 h\longmapsto [\widehat g,\widehat h]
\]
is well defined by centrality of $Z$ and kills $P$. It is trivial
since the index of its kernel divides the $3'$-number
$|\Cent_G(g):P|$. Thus every element of $\Cent_G(g)$ lifts to an
element centralising $\widehat g$. Consequently
$|\Cent_{\widehat G}(\widehat g)|=3|\Cent_G(g)|$, impossible by the last
two columns.

The nonabelian inverse image therefore gives a nonzero alternating form
\[
 P\times P\longrightarrow Z\simeq\mathbb{F}_3,\qquad
 (v,w)\longmapsto [\widehat v,\widehat w].
\]
Bilinearity follows from centrality of the commutators. Every element
of $\Norm_G(P)$ lifts to an element normalising $\widehat P$ and
centralising $Z$. It preserves the form and therefore acts
with determinant $1$ on $P$. Since the inertial quotient
embeds in $\Norm_G(P)/\Cent_G(P)$, this excludes $C_8$. Indeed an element of order $8$
in dimension $2$ over $\mathbb{F}_3$ would have an eigenvalue
$\lambda$ of order $8$ and conjugate eigenvalue $\lambda^3$,
giving determinant $-1$. In the double and quadruple Mathieu covers
the defect groups are Sylow and map isomorphically to a Sylow subgroup
of $M_{22}$. Thus their normalisers also act with determinant $1$,
irrespective of the central character.

\paragraph{Orders of elements at $p=5$.}
The group $[48,5]$ contains an element of order $24$. A lift to any finite
group surjecting onto it has order divisible by $24$, so some power
has order $24$. The ordinary character table of $\mathrm{He}$ excludes
that order. For $\Fi$, blocks $1$ and $2$ have a common Sylow subgroup
$P$ as defect group. For the principal block the inertial quotient is
$\Norm_{\Fi}(P)/\Cent_{\Fi}(P)$, since the block in the maximal pair is principal
by~\cite[Theorem~6.3.14]{Linck}. For this block the values
$(k(B),\ell(B),m_B(5))=(20,16,3)$ determine $[96,67]$,
with element orders $1,2,3,4,6,8,12$.
The inertial quotient of block $2$ embeds in it, again excluding $[48,5]$.

\paragraph{A block of the extension of $2.\mathrm{Fi}_{22}$ by $C_2$.}
The argument with orders of elements also applies to block $59$ of
\texttt{2.Fi22.2} at $p=5$. Both this block and the principal
block have a Sylow subgroup of order $25$ as defect group.
Using the notation $R$ of Appendix~\ref{app:ordinary}, the nonzero
diagonal entries of the Smith normal form of $25R$ for blocks $1$
and $59$ are respectively
\[
 (1,5^{(3)},25^{(12)})\quad\text{and}\quad(1,5,25^{(12)}).
\]
They have $20$ and $16$ ordinary irreducible characters respectively,
so the pairs $(k(B)-\ell(B),m_B(5))$ are $(4,3)$ and $(2,1)$.
In particular the defect groups are elementary abelian, since
$\ell(B)>4$ for both blocks.
Thus the inertial quotient of the principal block is again $[96,67]$, forcing
$[48,33]$ for block $59$.
Indeed on the Sylow subgroup the inertial quotient of block
$59$ embeds in that of block $1$. The only subgroup of index
$2$ of $[96,67]$ has type $[48,33]$, by taking the kernel
of its unique linear character of order $2$.
\paragraph{Character tables.}
Use the GAP Character Table Library~\cite{CTblLib}. For \cct{3.M22},
\cct{3.Suz} and \cct{3.ON} take the centraliser orders
on all classes of elements of orders $3n,9n$. No class fusion is needed. For the element orders in
$[48,5]$ and $[96,67]$ take the orders of representatives of
the conjugacy classes of the two groups in the GAP Small Groups
Library~\cite{SmallGrp,GAP}.
\par\endgroup

\clearpage\section{Group automorphisms and the sporadic blocks}\label{app:outer}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\let\Out\relax\newcommand{\Out}{\operatorname{Out}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Irr\relax\newcommand{\Irr}{\operatorname{Irr}}
\let\Fi\relax\newcommand{\Fi}{\mathrm{Fi}}
\let\GL\relax\newcommand{\GL}{\mathrm{GL}}
\let\ON\relax\newcommand{\ON}{\mathrm{O'N}}
\let\HH\relax\newcommand{\HH}{\widehat E}
\let\id\relax\newcommand{\id}{\operatorname{Id}}
\newtheorem{Appoutertheorem}{Theorem}
\newtheorem{Appouterlemma}[Appoutertheorem]{Lemma}
Let $k$ be algebraically closed of characteristic $p$. For an automorphism stabilising a block and its defect group, invariance of a two-sided tilting complex means that twisting both actions by the automorphism gives an isomorphic object in the derived category of bimodules.
\begin{Appoutertheorem}
Let $S$ be a group in the list of $64$ blocks following Proposition~\ref{prop:sporadic} and $b$ a listed block of $S$ with defect group $P$. Let $A=kSb$, $b^*=\Br_P(b)$ and $L=k\Norm_S(P)b^*$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the blocks outside Table~\ref{ap:outer:actions}, condition~\eqref{eq:brauercompat} holds if and only if there exists a two-sided tilting complex for $A,L$.
\item For the fifteen blocks in Table~\ref{ap:outer:actions}, condition~\eqref{eq:brauercompat} holds if and only if there exists a two-sided tilting complex for $A,L$ invariant under simultaneous conjugation by a representative of the nontrivial outer automorphism stabilising $P$.
The induced action on $L$ is given, up to Morita equivalence, by the overgroup or character in the table.
\end{enumerate}
\end{Appoutertheorem}
Taking the extension of index $1$ in~\eqref{eq:brauercompat}
shows the necessity of a two-sided tilting complex for $A,L$ in
both cases. In particular, for $2.\mathbb{B}[73]$ at $7$ and
the principal block of $\mathbb{M}$ at $11$ the existence of such
a complex is necessary and sufficient.

\paragraph{Blocks requiring invariance.}
By Lyons~\cite[Theorem~1.1 and Table~1, pp.~2--3]{Lyons} and
the injection in the proof of Corollary~\ref{cor:hall},
$|\Out(S)|\le2$. In particular, at $p=2$ every extension in
\eqref{eq:brauercompat} induces only inner automorphisms.
Use the first applicable line.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Reason & $p=2$ & $p$ odd & total\\\midrule
Odd index at $2$ & $7$&$0$&$7$\\
$S/\Zent(S)$ has only inner automorphisms &$0$&$22$&$22$\\
An outer automorphism interchanges two blocks &$0$&$14$&$14$\\
Two covering blocks at index $2$ &$0$&$6$&$6$\\
One covering block, invariant block of the subgroup &$0$&$15$&$15$\\\bottomrule
\end{tabular}
\end{center}
For the last three cases listed use the character table of an extension
$S\lhd U$ of index $2$. In CTblLib~\cite{CTblLib} append \texttt{.2} to
the name of the table of $S$, writing \texttt{F3+} for
$\Fi_{24}'$ also in a covering group, and use the class
fusion from the subgroup table.
The class fusion merges distinct classes in each case,
so this extension realises the nontrivial outer action.
Write $\sigma$ for the resulting permutation of $\Irr(S)$,
calculated by induction and restriction as in the proof of
Proposition~\ref{prop:sporadic}. The covering blocks are those
containing a constituent of $\operatorname{Ind}_S^U\chi$ for some
$\chi\in\Irr(b)$.

\par
\paragraph{Reduction to one extension.}
The hypotheses of~\eqref{eq:sector} hold here.
For nontrivial centres the character tables show that the
ordinary characters in the listed blocks are faithful on the centre.
The defect groups of order $p^2$ are treated in
Appendix~\ref{app:ordinary} and the Sylow $3$-subgroup of $\ON$
in Appendix~\ref{app:onan}. At order $8$, $J_1$ has no
element of order $4$ and for $\mathrm{Co}_3$
use~\cite[the discussion following Theorem~1.3]{KMN11}
and the fact that block $2$ is the unique $2$-block of
defect $3$ in the ordinary table.
In the first $43$ cases the Hall $p'$-subgroup of
$\Out(S)_b$ is trivial. Thus a two-sided tilting complex
suffices by Corollary~\ref{cor:cyclic}. In the remaining
$21$ cases this subgroup has order $2$. By
Corollary~\ref{cor:hall} it suffices to consider the
extension $S\lhd U$ used above. Conjugacy of defect groups
gives an element $t\in \Norm_U(P)\setminus \Norm_S(P)$. It is not necessary to
require $t$ to have order $2$.

\paragraph{Two covering blocks.}
The six cases are $\mathrm{HN}[2],\mathrm{HS}[1]$ at $3$ and
$\Fi_{22}[1],\Fi_{24}'[1,3],\mathrm{Suz}[1]$ at $5$.
Let $c_+,c_-$ be the two block idempotents above $b$ and
let $v=c_+-c_-$. As in the proof of Proposition~\ref{prop:sporadic},
sending the generator of $C_2$ to $v$ and $\Br_P(v)$, respectively,
gives graded isomorphisms from $A\otimes_k kC_2$ to $kUb$ and
from $L\otimes_k kC_2$ to $k\Norm_U(P)b^*$.
Thus any two-sided tilting complex for $A,L$ suffices.

\paragraph{One covering block.}
No unit of the component of $kUb$ of nonidentity degree centralises $A$. Indeed
such a unit $u$ would generate that component over $A$, be
central in the whole algebra and have square in $\Zent(A)^\times$.
A square root there exists since $k$ is algebraically closed, $\Zent(A)$ is local and $p$ is odd.
Dividing $u$ by this square root would give a central element $w$
with $w^2=b$. Then $(b\pm w)/2$ would be two nonzero orthogonal
central idempotents with sum $b$. Hence the centraliser of $A$
in $kUb$ modulo its graded radical is $k$, concentrated in the identity component,
by~\cite[Lemma~2.5(i)]{GradedReduction}. The same holds for the normaliser
by~\cite[Lemma~2.8]{GradedReduction}. Compatibility with the Brauer map is therefore automatic
for a graded derived equivalence. By Corollary~\ref{cor:cyclic}
the required condition is precisely simultaneous invariance
under $t$.

\paragraph{The action on the complex.}
The following argument specifies the normalisation in Lemma~\ref{lem:coherence}
when $t^2$ need not be the identity.
Let $B=kUb$ and $C=k\Norm_U(P)b^*$, with graded parts $B_i,C_i$ for
$i\in C_2$. Use the diagonal subalgebra
\[
 \Delta=\bigoplus_i B_i\otimes C_{i^{-1}}^{\mathrm{op}}
  \ \subseteq\ B\otimes C^{\mathrm{op}},\qquad R=A\otimes L^{\mathrm{op}} .
\]
Let $s=tb\otimes(t^{-1}b^*)^{\mathrm{op}}$. For the tilting
complex $X$ write $ {}^sX$ for the complex with $R$-action given by
$r\mapsto s^{-1}rs$. Invariance gives an isomorphism
$F:{}^sX\longrightarrow X$ in $D(R)$. Write $F^2=F\circ{}^s F$,
a morphism from $ {}^{s^2}X$ to $X$. Multiplication by $s^2$ is
another isomorphism from $ {}^{s^2}X$ to $X$. Thus
$c=F^2s^{-2}$ is a unit of $\End_{D(R)}(X)=\Zent(A)$, the
isomorphism being given by tensoring with the inverse
tilting complex. Conjugation by $F$ acts there by $t$,
and fixes $c$ by naturality of multiplication by $s^2$ and the equality $ss^2=s^2s$.
Choose a square root of the image of $c$ in the residue field. It
lifts uniquely to a square root in the centre by the nilpotent
filtration, since $p$ is odd. The lift is fixed by $F$ by uniqueness.
Dividing $F$ by this square root gives $F^2=s^2$.

In the proof of Lemma~\ref{lem:coherence} take the group $C_2$.
Use the identity and $F$ for the two isomorphisms in that lemma.
The relation $F^2=s^2$ is exactly the condition on their composites.
On restricting $\Delta\otimes_R X$ to $R$, the idempotent of that
proof is $\iota\pi$, where for
$\operatorname{Res}_R(\Delta\otimes_R X)=X\oplus{}^sX$ in $D(R)$
the maps are
\[
 \pi=(1,F),\qquad
 \iota=\frac12\begin{pmatrix}1\\ F^{-1}\end{pmatrix} .
\]
The lemma gives the graded derived equivalence with identity
component $X$.

\paragraph{Fixed characters.}
For invariant $b$, let $a,f$ be the numbers of ordinary irreducible
characters and irreducible Brauer characters, respectively, fixed by
$\sigma$. Let $R_b$ be the projection for $b$ in Appendix~\ref{app:ordinary}.
Then $f=\operatorname{tr}(\sigma R_b)$.
Indeed $\sigma$ permutes the projective covers, whose characters
form a basis of the image of $R_b$. Thus $f$ can be computed
without a Brauer character table.
\par
\begin{table}[t]
\centering
\caption{The fifteen blocks with a single covering block for which invariance is required.
The numbers in brackets are those of the blocks in the GAP Character Table Library.
The action on the normaliser block is by conjugation in an overgroup or by tensoring
with a linear character. For $E$ and $E^+$ the entries give the pairs of integers of
the GAP Small Groups Library~\cite{SmallGrp,GAP}, except for the defect
group of rank $4$, where only the orders are given.}
\label{ap:outer:actions}
\small
\begin{tabular}{cllrrcc}
\toprule
$p$&block&action on $L$&$a$&$f$&$E$&$E^+$\\\midrule
$3$&$2.\mathrm{HS}[7]$&overgroup&$3$&$3$&$[8,3]$&$[16,8]$\\
 &$M_{22}[1],2.M_{22}[6]$&overgroup&$4$&$3$&$[8,4]$&$[16,8]$\\
 &$\ON[2],\mathrm{Suz}[2]$&overgroup&$4$&$3$&$[8,4]$&$[16,8]$\\
 &$\Fi_{24}'[2]$&overgroup&$4$&$2$&$[4,1]$&$[8,3]$\\
 &$\mathrm{HS}[2],\mathrm{He}[2]$&character&$3$&$1$&$[16,8]$&$[8,3]$\\
 &$\ON[1]$&overgroup&$10$&$6$&$320$&$640$\\\midrule
$5$&$2.\Fi_{22}[39]$&character&$4$&$4$&$[96,67]$&$[48,33]$\\
 &$J_2[1],2.J_2[6]$&overgroup&$6$&$6$&$[12,4]$&$[24,5]$\\
 &$2.\mathrm{Suz}[19]$&character&$4$&$0$&$[24,5]$&$[12,4]$\\
 &$\Fi_{24}'[2],\mathrm{He}[1]$&overgroup&$8$&$6$&$[48,33]$&$[96,67]$\\
\bottomrule
\end{tabular}
\end{table}

For an invariant block the total numbers of ordinary irreducible
characters and irreducible Brauer characters in its covering blocks are
$(k(b)+3a)/2$ and $(\ell(b)+3f)/2$, respectively. Indeed a pair
interchanged by $\sigma$ induces one irreducible character. A fixed
irreducible character has two extensions since the quotient is cyclic
of order $2$ and the fields are algebraically closed in both
characteristics. In the six cases with two covering blocks, $v$ gives
an isomorphism from $kUb$ to $A\otimes_k kC_2$, so all simple
$A$-modules are fixed up to isomorphism. Compute $a=k(b)$ from
the permutation of the ordinary characters. Tensoring with the sign
character of $U/S$ interchanges the two covering blocks. Thus for each
of them the projection has rank $\ell(b)$ and size $k(b)$.
For each of the fifteen cases with a single covering block, the size
and trace of its projection give $a,f$ in Table~\ref{ap:outer:actions}
by the two formulae above.

\paragraph{The normaliser of the defect group.}
Choose a maximal pair $(P,e)$ and write
\[
 D=\Cent_S(P),\qquad E=\Norm_S(P,e)/D,\qquad
 \HH=\Norm_U(P,e)/D.
\]
Here $E$ is a $p'$-group. The stabiliser $\Norm_U(P,e)$ maps
onto $U/S$ by conjugacy of maximal Brauer pairs. Thus $E$ has index
$2$ in $\HH$. Consider one of the fifteen cases with a unique
covering block, and let $E^+$ be its inertial quotient.
The algebra $C=k\Norm_U(P)b^*$ is also a single block. Indeed the
centraliser of $L$ in $C$ modulo its graded radical is $k$ as proved
above, and that radical is nilpotent. Thus $C$ has no nontrivial
central idempotent. The block $kDe$ has central defect group $P$,
so it is a matrix algebra over $kP$. Indeed modulo the augmentation
ideal of $kP$ the quotient is a block of defect $0$, a full matrix
algebra over $k$. Lift a diagonal matrix unit to an idempotent
$i$ of $kDe$. It is a full idempotent by Nakayama's lemma, and
$i(kDe)i$ is free of rank $1$ over $kP$ by projectivity and
reduction, hence equals $kPi$.
In fact $kDe$ is the endomorphism algebra of the free
$kP$-module $kDei$, since $i$ is full and $kP$ is local.
The distinct $\Norm_S(P)$-conjugates of $e$ are orthogonal in $kD$
and sum to $b^*$. Thus $e$ is a full idempotent in $L$,
$eCe=k\Norm_U(P,e)e$ and $i$ is a full idempotent in $eLe$.
In particular $i$ is full in $L$. The algebra $iCi$ has a unit
in every $\HH$-degree, since any two primitive idempotents of
$kDe$ are conjugate by a unit of $kDe$. The action on $kP$ is
the given action on $P$. The factor set takes values in $(kP)^\times$.
Its part in $1+\rad kP$ can be removed by averaging on successive
quotients of the radical filtration since $\HH$ has order prime to $p$.
Thus $iCi\iso k_\beta[P\rtimes\HH]$ for a $2$-cocycle $\beta$ of
$\HH$ with values in $k^\times$.

Under the Morita equivalence given by $i$, the $L$-bimodule $C_j$
of nonidentity degree $j\in U/S$ corresponds to $iC_ji$.
Conjugation by a unit of this component of $iCi$ therefore gives
the action of $t$ on $iLi$ up to an inner automorphism, since any
two such units differ by a unit of $iLi$.

\par
\paragraph{The two possible actions.}
For the fourteen cases of rank $2$, the restriction of $\beta$
to $E$ is a coboundary by Appendix~\ref{app:ordinary}.
There are two cases.

\begin{enumerate}
\item If $\HH$ acts faithfully on $P$, then $E^+=\HH$.
In fact the stabiliser of $e$ in $\Cent_U(P)$ is $D$.
If $\Cent_U(P)>D$, then the two $\Cent_U(P)$-conjugates of $e$ form a
regular orbit under $\Cent_U(P)/D$. Their sum is a block idempotent
of $k\Cent_U(P)$ since $e$ is a full idempotent in the corresponding
summand and $e k\Cent_U(P)e=kDe$. Its stabiliser
is $\Cent_U(P)\Norm_U(P,e)$, so the quotient by $\Cent_U(P)$ is $\HH$.
If $\Cent_U(P)=D$, then the assertion is immediate. In either case
$i$ remains a full idempotent in the block of the larger centraliser.
Thus the factor set for $E^+$ is represented by $\beta$ in $iCi$.
The calculation with the projection for the covering block and the
count of conjugacy classes of reflections below force its class to be
trivial. Hence $C$ is graded Morita equivalent to $k[P\rtimes E^+]$,
with the following inclusion of the identity component.
\[
           k[P\rtimes E]\ \subset\ k[P\rtimes E^+] .
\]
A representative of the nontrivial coset in $E^+$ acts by conjugation.
The extension of $E$ need not split.

\item Otherwise the kernel has order $2$ since it meets the
subgroup $E$ of index $2$ trivially. It is normal, hence central,
and $\HH$ is its direct product with $E$. Choose lifts
multiplying without a twist on $E$, and rescale the lift $u$
of the kernel generator to have square $1$. It centralises
$P$ and satisfies
\[
         u\,x\,u^{-1}=\chi(x)x\quad(x\in E)
\]
for a character $\chi:E\to\{1,-1\}$. If $\chi$ were trivial, then the central idempotents
$(1\pm u)/2$ would split the unique covering block.
Since the kernel of the action of $\HH$ on $P$ has order $2$,
$\Cent_U(P)$ fixes $e$ and $|\Cent_U(P):D|=2$.
Thus $i k\Cent_U(P)i=kPi\oplus kPi u$. Its primitive central
idempotents $(1\pm u)/2$ correspond to the two blocks of
$\Cent_U(P)$ covering $e$ by the isomorphism of centres induced by
the full idempotent $i$ of $k\Cent_U(P)e$.
Conjugating $g i g^{-1}$ to $i$ by a unit of $kDe$, for
$g\in \Norm_U(P,e)$, does not change the induced action of $g$
on those central idempotents. They are exchanged by precisely the
elements whose images in $E$ lie outside $\ker\chi$, using the
projection $\HH\to E$. Thus $E^+=\ker\chi$. For either idempotent
$j=(1\pm u)/2$, $jCj\iso k[P\rtimes\ker\chi]$,
since the other coset of $\ker\chi$ exchanges the two
idempotents. Each is a full idempotent in $iCi$. The element $t$ can be chosen to
centralise $P$. On $iLi$ its action is represented by conjugation
by $u$, which multiplies each $x\in E$ by $\chi(x)$.
\end{enumerate}

For each of the fourteen covering blocks $B$ of defect $2$ compute
the Smith normal form of $p^2R$, where $R$ is the projection for $B$
in Appendix~\ref{app:ordinary}. Write $d=k(B)-\ell(B)$ and let $m$
count the diagonal entries equal to $p$. Applying the two restrictions of
Appendix~\ref{app:ordinary} to these blocks gives
\[
\begin{array}{c|rr|r|l}
 p&d&m&\text{blocks}&\text{possible } E^+\\\hline
 3&2&1&5&[16,8]\\
 3&4&2&3&[8,3]\\
 5&2&1&1&[48,33],\ [48,5]\\
 5&4&2&2&[24,5]\\
 5&4&3&2&[96,67]\\
 5&8&2&1&[12,4]
\end{array}
\]
For each candidate with nontrivial multiplier, namely
$[8,3],[24,5],[12,4]$, the multiplier has order $2$
and the nontrivial class gives no regular reflections.
This excludes a nontrivial twist. The ambiguity for $p=5$, $d=2$, $m=1$
concerns $2.\Fi_{22}.2[59]$, settled in
Appendix~\ref{app:planes}. For the original blocks use
the actions determined there.

The two cases above now distinguish the actions by the
orders of $E,E^+$. For the inclusions, the subgroups of
index $2$ are the kernels of nontrivial linear characters
of order $2$. Their types in the four larger groups are
\[
\begin{array}{c|l}
 [16,8]&[8,1],\ [8,3],\ [8,4]\\
 {}[8,3]&[4,1],\ [4,2],\ [4,2]\\
 {}[96,67]&[48,33]\\
 {}[24,5]&[12,1],\ [12,2],\ [12,4].
\end{array}
\]
In each case the type required in Table~\ref{ap:outer:actions}
occurs just once. The preceding enumeration also gives just
one conjugacy class in $\GL_2(p)$ for the larger group in each row.
Thus both the inclusion and, in the second case, the kernel of
$\chi$ are determined up to conjugacy in $\GL_2(p)$.
Use the same change of basis on $P$ for both groups when
applying the criterion to $L$. An arbitrary permutation of the
simple modules need not induce the required action.

\par
\paragraph{The defect group of rank $4$.}
For the principal O'Nan block use the normalisers of orders
$25920,51840$ in Appendix~\ref{app:onan}. In the smaller
normaliser the classes with centraliser order divisible by
$81$ have lengths $1$ and $80$. Their union contains
$P=C_3^4$ since $P$ is abelian, and also contains its
centraliser. Hence that centraliser is $P$, and so is
$\Cent_S(P)$ since it lies in the normaliser. By class fusion
all elements outside the smaller normaliser in the larger
have order $8$ or $24$. Any increase in the centraliser
would give a subgroup of order $162$ with an involution
outside the smaller normaliser, which is impossible.
Each normaliser has just one block since its normal Sylow
subgroup is self-centralising, by Brauer correspondence.
The complements in the table are isomorphic to the quotients
by the defect group.
A complement in the larger normaliser exists by Schur--Zassenhaus and intersects
the smaller group in a complement. Thus the action is again by
conjugation in an overgroup.

\paragraph{Fixed characters of the normalisers.}
In each case of rank $2$ the number of simple modules in each
of the two normaliser blocks is the number of conjugacy classes of
the corresponding inertial quotient, since the cocycles are coboundaries.
At $2.\mathrm{Suz}[19]$ the number drops from $12$ to $6$, so no
simple module of the identity component is fixed. At $J_2[1]$
it rises from $6$ to $12$, with all $6$ fixed.
Fixing all simple modules up to isomorphism need not make an automorphism inner.
For the principal O'Nan block the two normalisers have $14$
and $16$ classes of $3$-regular elements respectively. Thus $f=(32-14)/3=6$.
For each of the other pairs substitution of the two numbers of
conjugacy classes in the same formula gives $f$ in Table~\ref{ap:outer:actions}.
For ordinary characters apply Brauer's formula~\cite[Theorem~1.37]{Sam14}
to each of the two normaliser blocks of defect $2$. The stabilisers
of the nonzero vectors determined above and the numbers of simple
modules give the same two numbers of ordinary irreducible characters,
hence $a$ as well. For O'Nan
the normalisers have $18$ and $24$ classes, giving $a=10$.
Agreement of the numbers of simple modules and of ordinary irreducible
characters is necessary, since a derived equivalence preserves the rank
of the Grothendieck group and the dimension of the centre. Invariance
of the two-sided tilting complexes still requires a proof in each case.

In Table~\ref{ap:outer:actions} the two entries for the principal block
of O'Nan in the last columns are orders of inertial quotients. In this
case use the character tables \texttt{ONN3} and
\texttt{3\string^4:2\string^(1+4).(5:4)}~\cite{CTblLib}.
The counts of fixed characters
refer to the extension of index $2$, before changing the grading group
or twisting the multiplication for any other extension.
\par\endgroup

\clearpage\section{\texorpdfstring{Green correspondence and Morita equivalences at $p=3$}{Green correspondence and Morita equivalences at p=3}}\label{app:three}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\GL\relax\newcommand{\GL}{\operatorname{GL}}
\let\ON\relax\newcommand{\ON}{\mathrm{O'N}}
Throughout this appendix use right modules over an algebraically closed
field $k$ of characteristic $3$. Write $A=kSb$ for a block with
defect group $P=C_3^2$ and $L=k\Norm_S(P)b^*$ for its Brauer correspondent.
Let $t\in \Norm_{S.2}(P)\smallsetminus \Norm_S(P)$, with $S.2$ as in
Table~\ref{ap:outer:actions}. This appendix describes the Green correspondents
for the blocks of $\ON$ and $\mathrm{Suz}$ with inertial quotient $Q_8$.
For $\mathrm{He}$ and $2.M_{22}$ it gives a second proof of
invariance using source algebras. Finally it proves the splendid
Morita equivalence used for $M_{22}$ in Proposition~\ref{spthree:plane}.

\paragraph{The O'Nan and Suzuki blocks.}
Use the local Morita equivalences with $k[P\rtimes Q_8]$ described
below. For $\mathrm{PSL}_3(4)$ the complexes of Craven and
Rouquier~\cite[\S\S5.4.1.1--2]{ar10101378} have in degree $0$ the
Green correspondents of $1,19,15_1,15_2,15_3$.
All other terms are projective. The perversity is $0$ on $1$,
$2$ on the simple module $V$ of dimension $2$ and $3$ on the other three
linear characters $1_1,1_2,1_3$. To apply Lemma~\ref{spthree:kernel}
as in the proof of Proposition~\ref{spthree:plane} it suffices that
the outer automorphism preserve these three sets of simple modules.

For $\ON[2]$ use the notation of Koshitani, Kunugi and
Waki~\cite[proofs of Theorem~0.2(i) and Corollary~0.3, pp.~201--203]{KKW02}. The local Morita
equivalence sends the simple modules denoted by $6,18,5,14,13$ to
$1,V,1_1,1_2,1_3$, respectively. It sends the Green correspondents
of $S,T,S_1,S_2,S_3$ to those of $1,19,15_1,15_2,15_3$,
respectively. By~\cite[Lemma~2.11(vi), p.~187]{KKW02} the outer
automorphism interchanges $13$ and $14$ and fixes the other
three simple modules.

For $\mathrm{Suz}[2]$ the functor $F$ of
Koshitani, Kunugi and Waki~\cite[3.13(vii), 3.19(iii) and 3.21--3.26]{KKW04}
induces on the stable categories the composite of the equivalence given by the Green correspondent of the regular $(A,A)$-bimodule, a local Morita equivalence
and the inverse of the corresponding stable equivalence for $\mathrm{PSL}_3(4)$. Include
in the middle functor the twist by a single linear character if
required by~\cite[Remark~3.24]{KKW04}. Since $F$ sends $15795,72657$ and the
set $\{160380,5103_a,5103_b\}$ to $1,19$ and the set $\{15_i\}$,
respectively, applying Green correspondence on the target side gives
the asserted pairs of Green correspondents. This uses the fact that a Morita
equivalence preserves indecomposability and projectivity, so the
isomorphisms in the stable category give isomorphisms of the nonprojective
indecomposable modules. By~\cite[3.4, 3.13(iv) and 3.15]{KKW04} the Green
correspondent of $15795$ is simple. It is fixed by
the outer automorphism since $15795$ is unique of its dimension.
The unique simple $L$-module of dimension $18$ is fixed too. The three
remaining simple modules of dimension $9$ have the same perversity.
Thus preservation of the strata does not require equivariance of
the chosen local Morita equivalence.
\par
\subsection*{The two inertial blocks}

For $\mathrm{He}[2]$ and $2.M_{22}[6]$ use
Puig and Zhou~\cite[Theorem~1.8]{ar10041702}.
Fix a maximal pair $(P,e)$. Since $P$ is abelian, every morphism in the
block fusion system extends to an automorphism of $P$ induced by $\Norm_S(P,e)$,
by saturation. Thus the block is inertially controlled in the sense of~\cite[\S1.7]{ar10041702}. For every subpair $(Q,f)\le(P,e)$ the group
$\Cent_S(Q)\Norm_P(Q)$ equals $\Cent_S(Q)$, and $f$ has defect group $P$
by Puig and Zhou~\cite[\S2.5]{ar10041702}.
Trivial sources are needed for all its simple modules, including the case
$Q=1$. At $Q=P$ they are inflated from projective simples of the
block of defect $0$ of $\Cent_S(P)/P$, hence are trivial source modules.
It remains to consider $Q=1$ and the subgroups of order $3$.

\paragraph{$\mathrm{He}[2]$.}
Project the permutation lattice on the $\mathrm{Sp}_4(4)$ cosets
onto the block. Write $\chi_i$ for the $i$th ordinary irreducible character
in the GAP table of $\mathrm{He}$~\cite{CTblLib}. Inducing the trivial character through
$\mathrm{Sp}_4(4).2$ gives the characters with indices
$1,2,3,6,7,8,9$, each once, by the two class fusions. Of these,
$\chi_2,\chi_3,\chi_7,\chi_8$ belong to the block and reduce to the four distinct
simples $51_a,51_b,1029_a,1029_b$ by the $3$-modular table.
The endomorphism algebra still has dimension $4$ after reduction, since the endomorphisms of the permutation module lift, as in the proof of Theorem~\ref{th:criterion}, and projection onto the block commutes with reduction.
For the reduction $V$ the projective cover gives
\[
 \dim\End(V)\le \dim\Hom(P(V),V)=\operatorname{length}(\operatorname{hd}V)
\]
by multiplicity-freeness. Equality with the length of $V$ forces
$V$ to be semisimple. The class square map and pointwise multiplication give
\[
 \textstyle\bigwedge^2\chi_2=\chi_{11},\qquad
 \textstyle\bigwedge^2\chi_3=\chi_{10},\qquad
 \chi_2\chi_3=\chi_1+\chi_6+\chi_{12}.
\]
The characters $\chi_{10},\chi_{11},\chi_{12}$ reduce to the remaining simples $1275_a,1275_b,1920$.
Since reduction commutes with exterior squares and tensor products,
these simples are the exterior squares of the two simples of
dimension $51$ and the block summand of their tensor product.
Tensor products of $3$-permutation modules are $3$-permutation modules,
and exterior squares are direct summands since $2$ is invertible in $k$.

The subgroups $3.\mathfrak{A}_7.2$ and $\mathfrak{S}_4\times\mathrm{PSL}_2(7)$ of
$\mathrm{He}$ exhibit $3.\mathfrak{A}_7$ and $C_3\times\mathrm{PSL}_2(7)$
centralising, respectively, the centre of $3.\mathfrak{A}_7$ and a
$3$-cycle of $\mathfrak{S}_4$. Their orders $7560$ and $504$ are exactly
the two centraliser orders for elements of order $3$ in the ordinary
table. The class fusions send $3A$ of $3.\mathfrak{A}_7.2$ and $3B$ of
$\mathfrak{S}_4\times\mathrm{PSL}_2(7)$ to $3A$ and $3B$, respectively.
See also Maginnis and Onofrei~\cite[proof of Theorem~3.1(d), p.~909]{MO09}. Factoring out the central line gives
$\mathfrak{A}_7$ and $\mathrm{PSL}_2(7)$. The images of the blocks
$f$ in these quotients have defect $1$ since their defect groups are
$P/Q$. In the GAP tables~\cite{CTblLib} the unique blocks
of defect $1$ consist of the irreducible characters numbered
$2,7,8$ and $1,5,6$, respectively. In both cases the rows of the
decomposition matrix are $(1,0),(0,1),(1,1)$. The simples of
dimensions $6,15$ are the augmentation summand on seven letters
and its exterior square. Those of dimensions $1,7$ are the summands
of the permutation module on the eight points of the projective
line. Indeed, the action is doubly transitive and the constituent of degree $7$ remains irreducible on reduction. Inflation again preserves $3$-permutation modules.

\paragraph{$2.M_{22}[6]$.}
The faithful block of defect $2$ is $B_3$ in the
\href{https://users.fmi.uni-jena.de/~susanned/mathieu.html#2.M22p3}{table
of vertices and sources for $2.M_{22}$ in characteristic $3$} of
Danz and Külshammer~\cite{DK09}.
The five entries for $10,10,56,154,154$ all give source dimension $1$.
The centraliser of a line is $C_3\times C_2\times \mathfrak{A}_4$. Indeed, by
Müller and Schaps~\cite[\S\S2.1--2.2]{MS}, in $4.M_{22}$ it is the product of the line and the
central product of $C_4$ with $\mathrm{SL}_2(3)$. Quotienting by the
common central involution gives the assertion, since each element
centralising the image of the line lifts to an element centralising
the line by uniqueness of the lift of order $3$ of a generator.
The $\mathfrak{A}_4$ simples are trivial or projective, as the normal Klein four-group
has one orbit of length $3$ on its nontrivial characters with trivial
stabiliser in the complement. Inflation and tensoring with a character
of $C_2$ preserve $3$-permutation modules.

\paragraph{Invariance of the bimodule inducing the Morita equivalence.}
Take $H=\Norm_S(P,e)$ and choose $t$ fixing $e$ by conjugacy of maximal
Brauer pairs. Since $b^*$ is the sum of the distinct $\Norm_S(P)$-conjugates of $e$, the idempotent $e$ is full in $L$ and $eLe=kHe$.
Use Puig and Zhou~\cite[\S\S2.5--2.6, (2.6.2) and \S4.3]{ar10041702}. Choose a primitive idempotent
$\ell$ of $(kS)^H$ under $eb$ with $\Br_P(\ell)=e$.
Indeed $\Br_P$ maps $(kS)^H$ onto $(k\Cent_S(P))^H$ by inclusion of
the latter, and $e$ is primitive there since this algebra lies in
the centre of $k\Cent_S(P)$. Thus in a primitive decomposition of $eb$
exactly one summand has image $e$. All such lifts are conjugate by units of
$(kS)^H$, by the semisimple quotients of the surjection.

Choose a source idempotent $i$ of $kHe$ with Brauer image a
primitive idempotent of $k\Cent_S(P)e$. There is only one conjugacy
class of such images since $e$ has central defect group $P$. By
Puig and Zhou~\cite[\S2.6]{ar10041702},
$i\ell$ is a source idempotent of $A$.
The injection
$i(kHe)i\to i\ell A i\ell$, $a\mapsto a\ell$, is an isomorphism.
Indeed, by~\cite[Theorem~1.8]{ar10041702} applied with the trivial
sources just established, $A$ and $kHe$ have isomorphic source algebras.
Hence the two sides of the injection have the same dimension.
Both $i$ and $i\ell$ are full in their respective blocks. The
$(kHe,A)$-bimodule $\ell A$ restricts on multiplication by $i$
to $i\ell A$ with the action just described. Thus $\ell A$ induces
a Morita equivalence. Since $t$ normalises $H$ and fixes $e$,
there is a unit $u\in(kS)^H$ with
$u\,{}^t\ell u^{-1}=\ell$. Writing the translate as
$({}^t\ell)A$ shows that left multiplication by $u$ is a bimodule isomorphism
onto $\ell A$. Since $t$ fixes $e$, the Morita equivalence between $L$ and $eLe$ given by $Le$ is also invariant. Composing the two equivalences and taking the inverse gives the required complex.
\par
\subsection*{\texorpdfstring{The principal blocks of $M_{22}$ and $M_{10}$}{The principal blocks of M22 and M10}}

Write $B(G)$ for the principal block of $kG$. Take
$P=\langle(123),(456)\rangle$ in $\mathfrak{A}_6$ and write
$N_0=\Norm_{\mathfrak{A}_6}(P)=P\rtimes C_4$.
The following argument proves the splendid Morita equivalence between $B(M_{22})$
and $B(M_{10})$ stated by Craven and Rouquier~\cite[\S5.4.3]{ar10101378}.
The two Sylow normalisers are isomorphic to
$N=P\rtimes Q_8$. For $M_{22}$ use the Green correspondent of the regular $B(M_{22})$-bimodule as in
Craven and Rouquier~\cite[\S3.3.1 and Remark~3.7]{ar10101378}.
The centraliser of a line modulo the line
is $\mathfrak{A}_4$, as follows from the calculation for $2.M_{22}$.
Averaging the normal Klein four-group gives the algebra $kC_3$
for the principal block of $\mathfrak{A}_4$. Thus the trivial module is
the only simple module in the local principal block. In
\cite[\S3.3.1, pp.~10--11]{ar10101378} the set of edges
chosen by the parity of their distance from the exceptional
vertex is therefore empty, since it excludes the trivial module. Hence the
term of degree $-1$ in the complex with the Green correspondent in degree $0$ is zero, so this bimodule induces
a stable equivalence of Morita type.
For $M_{10}$ restriction gives a stable equivalence of Morita type
as in the proof of Lemma~\ref{alt:induction}. Indeed, $M_{10}$ acts on
the ten Sylow $3$-subgroups of $\mathfrak{A}_6$, and $P$ acts regularly on
the nine points other than $P$. Distinct Sylow $3$-subgroups
intersect trivially. Since $\Cent_{M_{10}}(P)=P$, the only block
covering $B(\mathfrak{A}_6)$ is $B(M_{10})$. All other blocks cover the
Steinberg block and have defect $0$.

For the layers from the head downwards use
Okuyama~\cite[(4.1)(2) and (4.3)(1), pp.~117--118]{Oku97}. Denote the nontrivial linear
characters of $Q_8$ by $\lambda,\mu,\nu$ and its simple module of dimension $2$ by $V$.
The five Green correspondents for $M_{22}$, in order of dimensions
$1,55,49,49,231$ of the original modules, are
\[
 1,\quad\lambda,\quad\mu/V/\nu,\quad\nu/V/\mu,\quad V/(1\oplus\lambda)/V .
\]
All five original modules have vertex $P$ by the
\href{https://users.fmi.uni-jena.de/~susanned/mathieu.html#M22p3}{Danz--K\"ulshammer
table for $M_{22}$ in characteristic $3$}~\cite{DK09}. Hence their nonprojective images under the stable equivalence
are these correspondents. Indeed, the other summands of the
bimodule giving restriction have smaller vertices, so cannot give summands of vertex $P$
by the double coset formula. Choose
an isomorphism of the two defect groups conjugating the subgroup
$N_0/P=C_4$ in the action of $Q_8$ for $M_{10}$ to
$\ker\lambda$ in the action of $Q_8$ for $M_{22}$,
possible since $\GL_2(3)$ permutes the three subgroups of order
$4$ of $Q_8$ transitively. Number the $C_4$-characters additively
modulo $4$. Then $\mu,\nu$ restrict to weight $2$ and $V$ to weights
$1,3$. The four Green correspondents for $\mathfrak{A}_6$ have layers
\[
 0,\qquad 1/0/3,\qquad 3/0/1,\qquad 2/(1\oplus3)/2 .
\]

To see that the layers determine the required restrictions, choose
generators $x,y$ of the augmentation ideal of $kP$ of weights $1,3$.
Use $z\mapsto t^{-1}zt$ for the action of $t\in C_4$. Such generators exist by
semisimplicity over $C_4$ since the ideal modulo its square is
$k\otimes_{\mathbb{F}_3}P$. The radical filtration on the modules
for either normaliser is given by powers of this ideal. In the two
restrictions of dimension $4$ a generator of weight $2$ is killed by
$x^2,y^2$ since weight $0$ is absent, and its product with $xy$
spans the socle. Indeed, the square of the radical acts nontrivially and $xy=yx$. Thus a weight vector $v$ lifting a generator of the head gives a basis
$v,vx,vy,vxy$ with all products determined. The same argument
applies to the Green correspondent of dimension $4$ for $\mathfrak{A}_6$.
In the restriction of dimension $6$ lift the two head
vectors to weight vectors $v_1,v_3$. Then $v_1x=v_3y=0$, since weight $2$ is absent. Thus by
commutativity the middle layer is spanned by $v_1y,v_3x$ and the
bottom by $v_1y^2,v_3x^2$. These two chains give the direct sum
of the two correspondents of dimension $3$ since both the middle and bottom layers have dimension $2$.

By Clifford theory the simple modules of $B(M_{10})$ are the two
extensions of each of the invariant simple modules of dimensions $1,4$
and the induction of either simple module of dimension $3$, since the
other coset inverts $C_4$ and exchanges their correspondents.
Restriction to $N$ gives the analogous extensions and induction by
Mackey. Here the $\mathfrak{A}_6$ restrictions to $N_0$ have no projective
summands by dimension. The two extensions in each case are distinct
on the head.
Every $N$-module is a summand of its restriction to $N_0$ induced
back to $N$, since the index is $2$. Inducing either invariant
correspondent gives the sum of its two extensions, and inducing
either correspondent of dimension $3$ gives the same module.
This induction is indecomposable. Its restriction is a sum of two
nonisomorphic indecomposables interchanged by $N$, so by
Krull--Schmidt neither can occur alone as the restriction of
a summand. The indecomposable correspondent of dimension $6$ for
$M_{22}$ is a summand of the sum of two copies of this induction.
It is therefore isomorphic to it. The correspondents of dimension
$4$ restrict to the same indecomposable and have different heads,
so they give the two extensions. Thus the two sets of five
correspondents coincide.
Composing the first stable equivalence with the inverse of the second
and removing projective bimodule summands gives a Morita equivalence
by Linckelmann~\cite[Theorem~2.1(i)--(iii), p.~89]{hfLinck}. It is splendid since the factors are
$3$-permutation bimodules with vertices contained in conjugates of
$\Delta P$. Indeed, in their tensor product the middle group is $N$,
which normalises $P$. Conjugation by an element of $N$ in the double
coset formula is induced by conjugation in $M_{22}$.
The choice of the isomorphism on $P$ for the outer actions is treated
in the proof of Proposition~\ref{spthree:plane}.
\par\endgroup

\clearpage\section{\texorpdfstring{Eleven sporadic blocks at $p=3$}{Eleven sporadic blocks at p=3}}\label{app:neutral}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\B\relax\newcommand{\B}{\mathbb{B}}
\let\HS\relax\newcommand{\HS}{\mathrm{HS}}
Let $k$ be an algebraically closed field of characteristic $3$. For each of the blocks
\[
 M_{11}[1],\quad M_{23}[1],\quad J_4[6],\quad
 \mathrm{HN}[2],\quad 4.M_{22}[10,11],\quad
 \HS[1],\quad \mathrm{Co}_1[3],\quad \B[2,3,6]
\]
there is a two-sided tilting complex for the block and its Brauer correspondent.
These eleven blocks, the eight blocks of Proposition~\ref{spthree:plane}
and the principal block of O'Nan exhaust the cases on the sporadic list at $p=3$.
By Appendix~\ref{app:outer} no invariance condition on the
tilting complex is needed for these eleven blocks. In particular
$\HS[1]$ and $\mathrm{HN}[2]$ each have two covering blocks in the
automorphism group, and the two faithful blocks of $4.M_{22}$
are interchanged by the outer automorphism.

The principal blocks of $M_{11},M_{23},\HS$ and $\mathfrak{S}_6$
have defect $2$. The last group occurs in the proof of Proposition~\ref{bthree:main}.
The ranks of the restrictions of the ordinary irreducible characters in these blocks
to the $3$-regular classes are $7,7,7,5$, respectively. In particular the Sylow
$3$-subgroups are elementary abelian of order $9$, since a cyclic defect group
would give at most two irreducible Brauer characters. Thus by Koshitani and
Kunugi~\cite[Theorem~(0.2)]{KK9} all four principal blocks are
splendidly Rickard equivalent to their Brauer correspondents.

For $J_4[6]$, $\mathrm{HN}[2]$ and $4.M_{22}[10,11]$ the defects are $2$
and the ranks are $5,7,5,5$, respectively. Again the defect groups are
elementary abelian. The two blocks of $4.M_{22}$ are faithful by
the kernels of their ordinary characters. Apply
Koshitani, Kunugi and Waki~\cite[Theorem~1.3]{KKW08} for $J_4$,
Koshitani and Müller~\cite[Theorem~1.3]{ar09065124} for $\mathrm{HN}$ and
Müller and Schaps~\cite[main theorem]{MS} for $4.M_{22}$.
In the GAP Character Table Library~\cite{CTblLib}, block $3$ of $\mathrm{Co}_1$
has defect $2$ and ordinary characters $29,38,51,55,62,80,85,89,91$.
Their restrictions to the $3$-regular classes have rank $5$.
Thus the defect group is again elementary abelian. This is the block of
Koshitani, Müller and Noeske~\cite[Theorem~1.3]{ar13097153}, which gives a splendid equivalence to the
Brauer correspondent. In the integral statements take a splitting modular system for all subgroups, with residue field $k$. Reduction preserves the homotopy equivalences giving the two inverse relations for the Rickard complexes, since the terms are projective on both sides. An exact $k$-linear equivalence of bounded derived categories gives a two-sided tilting complex by Rickard~\cite[Theorem~6.4 and Corollary~8.3]{Rick89} and~\cite[Theorem~3.3 and Corollary~3.5]{Rick91}.

\enlargethispage{15pt}
\paragraph{The Brauer correspondents in the Baby Monster.}
Proposition~\ref{bthree:main} gives the two-sided tilting
complexes for blocks $2,3,6$ of $G=\B$. Determine the numbers
of their Brauer correspondents in the GAP Character Table
Library~\cite{CTblLib}. With $D$, $K$, $N$ as in the proof of
that proposition, $\Cent_G(D)=D\times K$ and $N=\Norm_G(D)$.
The normaliser is the subgroup of shape
$(3^2:D_8\times\mathrm{U}_4(3).2^2).2$
in An and Wilson~\cite[Table~3]{AW04}. Its blocks of defect $2$
are numbered $2,3,4$. Their simple modules have dimensions,
after division by $729$, given by
$(1^4,2^3),(1^4,2^3),(2^4,4)$, respectively.
Let $1\ne u\in D$. Its class in $N$ is the unique class of
size $8$ of elements of order $3$. For $c=2,3,4$ and an
ordinary character $\chi$ of $G$ write
\[
 T_c(\chi)=\frac{1}{729}\sum_{\eta\in\operatorname{Irr}(c)}
       \langle\chi\mathord\downarrow_N,\eta\rangle_N\,\eta(u).
\]
Let $M$ be one of the trivial source modules whose lift has
character $30$, $43$ or $63$ in the proof of Proposition~\ref{bthree:main}
and write $\chi$ for the character of that lift. Let $c$ also
denote the block idempotent and its lift to the valuation ring.
By the description of the three orbits in that proof, each
block of $K$ under $c$ has defect $0$ and is a full matrix
algebra of size $729$ over the splitting valuation ring.
Its matrix units commute with $D$ and split the corresponding
summand of the lattice into $729$ copies of a permutation
$D$-lattice, since a transitive permutation lattice for a $3$-group
is indecomposable. The trace of $u$ in each copy counts the basis elements fixed by $u$.
Their number is congruent modulo $3$ to the number fixed by $D$,
since $D/\langle u\rangle$ acts on this set. The latter number
is the dimension of the Brauer construction of that copy at $D$.
Summing over the factors gives
\[
 T_c(\chi)\in\mathbb{Z},\qquad
 T_c(\chi)\equiv\frac{\dim_k cM(D)}{729}\pmod 3 .
\]
For $30,43,63$ the scalar products on $N$ give
$(T_2,T_3,T_4)$ equal to $(37,3,51)$, $(27,70,102)$ and
$(66,87,137)$, respectively. In each triple just one entry is nonzero
modulo $3$. Since $M(D)$ belongs to the Brauer correspondent,
the blocks of $N$ are $2,3,4$ in this order.
\par\endgroup

\clearpage\section{The principal block of O'Nan}\label{app:onan}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\sg\relax\newcommand{\sg}{\mathrm{sg}}
\let\Db\relax\newcommand{\Db}{D^{\mathrm{b}}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\let\Tr\relax\newcommand{\Tr}{\operatorname{Tr}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\Aut\relax\newcommand{\Aut}{\operatorname{Aut}}
\let\OO\relax\newcommand{\OO}{\mathrm{O'N}}
\let\ind\relax\newcommand{\ind}{\operatorname{Ind}}
\noindent
Write $G=\OO,\ D\in\operatorname{Syl}_3(G),\ N=\Norm_G(D)$,
$B=kGb$ for the principal block, $L=kN$, and
$\widehat G=\Aut(G),\ \widehat N=\Norm_{\widehat G}(D)$.
Here $k=\overline{\mathbb{F}}_3$. An $(A,C)$-complex $T$ acts on right
modules by $Y\mapsto Y\otimes_A^{\mathbf{L}}T$. A pair $(g,n)$
acts by $m\mapsto gmn^{-1}$.

The stable equivalence for $\OO[1]$ lifts to a two-sided
tilting complex and extends to $\widehat G$ and to the overgroups
of $G$ of index prime to $3$ considered below. On the quotients
of the centralisers of the identity components by their graded radicals, the induced map agrees with
the Brauer homomorphism. First construct the simultaneous action
on the complex inducing the stable equivalence, including the maps used in gluing. The next step is to show how
the invariant heart gives an isomorphism of the lifted complexes and
how to choose this isomorphism compatibly with multiplication.

\subsection*{1. Centralisers and the group algebra of the Sylow normaliser}
Use the centralisers in Broué~\cite[Appendix~A2.2, p.~88]{Broue}, and the O'Nan entry of the \emph{Atlas of Finite Groups}~\cite[p.~132]{Atlas85}. In particular
$D=C_3^4,\ N/D$ has shape $2_-^{1+4}.D_{10}$ of order $320$,
$\widehat G/G=C_2$, and for $1\ne x\in D$
\[
 J=\Cent_G(x)=U\times S,\qquad S=\mathfrak{A}_6=\mathrm{PSL}_2(9),\qquad
 U=\Zent(J)=C_3^2,\quad V=S\cap D,\quad D=U\times V .
\]
Thus $J'=\Cent_N(x)=U\times H$ for $H=\Norm_S(V)=V:C_4$.
There is one $G$-class of nonidentity elements of $D$. Orders give
$\Cent_G(y)=J$ for $1\ne y\in U$. The resulting ten planes $U$
partition $D^\#$ after deletion of the identity. Fusion is controlled by $N$
since two Sylow groups containing the image of a subgroup of $D$ under conjugation are conjugate
in its centraliser. Thus $N$ permutes the planes transitively. For $1<Q\le U$ the centralisers in $G,N$ are $J,J'$, respectively. If $Q\le D$ is contained in
no plane, use $x\in Q^\#$. The projection of $Q$ to $V$
is nontrivial and the centraliser of a nonidentity unipotent in
$S$ is $V$, so $\Cent_G(Q)=\Cent_N(Q)=D$.

In particular $\Cent_G(D)=D$. Every block of $N$ has defect $D$ since $D$ is a normal Sylow subgroup. Thus the single block of $\Cent_N(D)$ gives just one block of $N$ by Brauer correspondence. Likewise $\Cent_H(V)=V$ gives just one block of $H$. The fusions of conjugacy classes below give no outer involution in $\widehat N$. Thus $\Cent_{\widehat G}(D)=D$
as otherwise this centraliser would have order $2|D|$.
The Frattini argument and Schur--Zassenhaus give
$N=D:E,\ \widehat N=D:\widehat E$ compatibly, with
$E\lhd\widehat E\le\mathrm{GL}_4(3)$ of orders $320,640$.

\paragraph{The action of the complement on the defect group.}
Let $P$ be the extraspecial normal subgroup of $E$ of order $32$. It is characteristic since $E/P\simeq D_{10}$ has no nontrivial normal $2$-subgroup.
The group $P$ has minus type, since in plus type the group of outer automorphisms has order $72$ and the faithful irreducible action below has only scalar centraliser. This would exclude the element of order $5$ in $E$. In minus type there are eleven involutions. Use
$\Norm_{\mathrm{GL}_4(3)}(P)/P\simeq \mathfrak{S}_5$.
For instance realise $P$ as the central product of $Q_8$ and $D_8$ on the tensor product of their faithful modules of dimension $2$ over $\mathbb{F}_3$. Conjugation preserves the quadratic form on $P/\Zent(P)$ given by squaring. Its kernel modulo inner automorphisms is the scalar centraliser, already in $P$. Conversely each isometry lifts to an automorphism by lifting a basis and using the squares and commutators as defining relations. The unique faithful irreducible representation realises each such automorphism by conjugation, as below. This gives the quotient $\mathrm{O}^-_4(2)\simeq \mathfrak{S}_5$ and determines $E$ up to conjugacy.
Indeed $P$ has sixteen linear characters and a unique remaining
absolutely irreducible character of degree $4$ in characteristic $3$
(the centre is nontrivial on it). Faithfulness forces precisely this
constituent of dimension $4$. Two such $\mathbb{F}_3$-forms agree by
extension of scalars on the one-dimensional space of intertwining maps. A subgroup of
order $10$ in $\mathfrak{S}_5$ is unique up to conjugacy by the normal Sylow $5$-subgroup
and its $5:4$ normaliser. Thus $E$ is the full inverse image of
such a subgroup. Its normaliser in $\mathrm{GL}_4(3)$ has order $640$, necessarily
$\widehat E$. The $320$ elements of $\widehat E-E$ all have order $8$, as also follows from the class fusion below since $\widehat E$ is a $3'$-group.
The class fusions in the GAP Character Table Library~\cite{CTblLib} for
$\texttt{ONN3}$ in $\texttt{3\string^4:2\string^(1+4).(5:4)}$
give precisely $8,24$ as the orders of elements outside $N$. The tables of $G,\widehat G$ and the fusion from $G$ to $\widehat G$
give a single class of elements of order $3$ in $G$, with centraliser of order $3240$ in $G$, and the
outer exchanges of the $342$ and $495$ Brauer character pairs.

Alternatively, in the ordinary table of $\widehat G$ no centraliser
order outside $G$ is divisible by $81$, which already excludes any
outer element centralising $D$. On the $3$-regular classes the two
Brauer characters of degree $7238$ are distinct on a pair fused in
$\widehat G$, so the outer action interchanges them. The power map
of exponent $3$ also interchanges these two characters. Thus cubing
the matrix entries for one of the two simple $kG$-modules gives a representative of the other.
No assumption is made that cubing the matrix entries agrees with the outer
action on all $kN$-modules.

\paragraph{The simple modules of $E$.}
Over $\mathbb{F}_{81}$ decompose the regular module of the group $E$ just described. For each constituent multiply the matrices of the generators along words representing the elements, comparing the results under right multiplication by each generator. Taking one module of each isomorphism type, the matrix coefficients have rank $320$, the sum of the squares of the dimensions. Thus the map $kE\to\prod_i\End_k(S_i)$ is an isomorphism. Number the simple
modules by increasing dimension, choosing the order within each
degree so that the dimensions, index of the trivial module and
permutation induced by the outer automorphism are
\[
 (1,1,2,2,4,4,5,5,5,5,5,5,8,8),\qquad
 \text{trivial index }2,\qquad
 (3\,4)(8\,12)(9\,11)(13\,14).
\]
To obtain the permutation, conjugate $E$ by an element of
$\widehat E\smallsetminus E$ and compare the traces on \emph{all} elements.
To specify the numbering within each degree let $x,y$ be the generators of $E$
given, in order, by the two words for $E$ in Appendix~\ref{app:onsoc},
and let $\zeta=\mathrm{Z}(9)$ in the GAP convention. Evaluating the
four words on each constituent gives the following
traces in characteristic $3$.
\[
\begin{array}{c|rrrrrrrrrrrrrr}
 &1&2&3&4&5&6&7&8&9&10&11&12&13&14\\\hline
 x&-1&1&0&0&0&0&-1&-1&-1&1&1&1&0&0\\
 y&1&1&\zeta^7&\zeta^5&-1&-1&0&0&0&0&0&0&\zeta&\zeta^3\\
 x^2&1&1&-1&-1&0&0&1&1&0&1&1&0&0&0\\
 x^2yxy^3&-1&1&0&0&1&-1&1&-1&1&-1&1&-1&0&0
\end{array}
\]
Within each degree the columns are distinct. Use this order
throughout the calculations at $N$.

The projective cover is $P_i=S_i\uparrow_E^N$ by adjunction since
$D$ acts trivially on simple modules. Restricted to $E$, it is
$S_i\otimes k[D]$. The two orbits on $D$ have representatives
$1,d_*$ and stabilisers $E,C_4$. Hence, with $\mu_i$ the row of
multiplicities of the four linear characters in $S_i\downarrow_{C_4}$,
\[
 \dim\Hom_N(P_i,P_j)=\delta_{ij}+\mu_i\mu_j^{\mathrm{t}} .
\]
The sum of the Cartan entries is $918$, or $886$ after deleting index $2$.
The full determinant is $6561$.
For the multiplication after deleting index $2$, a map $P_i\to P_j$ is determined on the inducing space by blocks $A_d:S_i\to S_j$, $d\in D$, subject to $E$-equivariance. Choose bases by evaluation at $1,d_*$, where the blocks are respectively $E$- and $C_4$-maps. Extend to the orbit of $d_*$ by conjugation. For $i=j$ impose $\sum_d A_d=0$ for the radical, since this is the action on the simple head, and adjoin the identity. This gives bases in the $13^2$ spaces with dimensions as above. For a second map with blocks $G_z$, the block on translate $d$ at $z$ is $G_{zd^{-1}}$. Hence the composite has block $\sum_{d\in D}G_{zd^{-1}}A_d$ at $z$ in function notation. Evaluation at the two representatives determines the products for all $70\,852$ pairs of composable basis maps with nonzero target space. The other products are zero.

\subsection*{\texorpdfstring{2. The action of $F_S$ on the Rickard complex}{2. The group action on the Rickard complex}}
Let $A=kSb_0(S),\ C=kH,\ T=\Aut(S)/S=C_2^2$ and
$F_S=\Aut(S)\times_T \Norm_{\Aut(S)}(V)$.
The simultaneous action must extend the given action in degree $0$. For $M={}_AA_C$
the natural action sends $m$ to $s\,\beta(m)$ for a pair
$(s\beta,\beta)$, using inner automorphisms for $s\in S$.
This is meaningful without any choice of lifts of $T$.

Here is a direct construction of a Rickard complex for $A$ and $C$. In particular the calculation specifies which simple modules contribute to the negative terms. Use the indices $0,2,6,4$ for the simple right $A$-modules of dimensions $1,3,3,4$, respectively, as in Wong~\cite[Examples~4.1 and~4.2]{Wong}. The centre of $\mathrm{SL}_2(9)$ acts trivially on these four modules.

\paragraph{The two projective covers.}
Let $I$ be the kernel of the augmentation $M\to k$. Choose a projective cover $P\to I$ for $F_S$ and denote its composite with the inclusion by $d_1:P\to M$. Its restriction, with codomain $I$, is a projective cover for $S\times H$. Indeed $S\times H$ is normal of index $4$, so the radical of its group algebra generates the radical of the larger group algebra. The generated ideal is nilpotent by normality, and any splitting over the semisimple quotient of the subgroup algebra can be averaged over the four cosets. The restriction is therefore an epimorphism from a projective module with kernel in the radical. In particular the projective cover lies in the principal block of $S\times H$ on restriction.

Here and below a primitive idempotent in $A$ corresponding to the $i$th simple module is denoted by $e_i$. Write $q_i$ for the idempotent of the complement of $V$ in $H$ belonging to the character on the head of the restriction of simple module $i$ to $V$. For $2,6$ these are the two faithful characters and for $4$ it is the character of order $2$. Indeed the last module is the tensor product of the natural module of dimension $2$ for $\mathrm{SL}_2(9)$ with its field conjugate. The two independent functions $t,t^3$ on $\mathbb{F}_9$ give a one-dimensional head on restriction to $V$, on which a lift of the torus generator acts by a primitive eighth root raised to the fourth power. Forgetting the action of the quotient gives
\[
 P=\bigoplus_{i=2,6,4} Ae_i\otimes_k q_iC .
\]
For the simple right $A$-module $L_i$ choose $g_i\in S$ so that $L_i e_i g_i q_i$ maps nontrivially to the head of $L_i\downarrow_V$. Such a choice exists since $L_i e_i$ generates $L_i$ over $A$. Use $ae_i\otimes q_ic\mapsto ae_i g_i q_ic$ on the indicated summand. These maps land in $I$ by augmentation. On tensoring with $L_i$ for $i=2,6,4$ they give the projective covers of $L_i\downarrow_H$, since the head on restriction to $V$ is simple. In the order $0,2,6,4$ the dimensions of $e_iM$ are $27,18,18,36$ and the ranks on these components are $26,18,18,36$. To obtain these ranks take bases of $e_iAe_j$ in the regular representation, multiply each basis element by $g_j q_j v$ for all $v\in V$ and take the rank of the resulting matrix. For instance, use the upper unitriangular group for $V$ and the diagonal torus for its complement. On the symmetric square, its field conjugate and the tensor product for $i=4$ take a basis whose first vector is an eigenvector of the torus with nonzero image in the head on restriction to $V$. For each $i$ lift the first diagonal matrix unit on $L_i$, zero on all other simple modules, including the Steinberg module, to an element $a_i$ of $kS$ by solving linear equations. One may take $e_i=a_i^{729}$, since $(a_i^2-a_i)^{729}=0$ by the dimension of $kS$, and then $g_i=1$ for the three nontrivial simple modules. With these choices the ranks above show that the image equals $I$.
Each of the three distinct simple quotients of $P$ occurs in the head of $I$,
since the corresponding map after tensoring with $L_i$ is onto and induces
a nonzero map on the head on restriction to $V$. Thus this is a projective cover. The same
argument on heads shows that any choice of $g_i$ as above gives a cover,
isomorphic to the first over $I$.

Let $K_1=\ker d_1$. Let $J_2$ be the sum of the images in $K_1$ of all bimodule maps from either of the two projectives
\[
                  Ae_i\otimes_k q_4 C,\qquad i=2,6.
\]
This sum is $F_S$-invariant. The two simple modules of dimension $3$ are permuted and the character of order $2$ is fixed. Use the $F_S$-projective cover $Q\to J_2$ followed by the inclusion to define $d_2:Q\to P$. On restriction, $Q$ is the sum of the two projectives indexed by $2,6$, each once. To see this, the dimensions of $e_i K_1$ for $i=2,6$ are $27,27$, and the dimensions of the corresponding components of the radical of $K_1$ as an $(A,C)$-bimodule are $26,26$. In each case the top has the character of order $2$. Lift its basis vector in the corresponding weight space, and use the two lifts to define a map from the direct sum of these two projectives. For each of the two lifts take its nine right translates by $V$,
multiply on the left by the bases of $e_iAe_j$ used for $d_1$ and project
on the right by $q_4$. On $e_i(-)q_4$ the resulting image has
dimension $8$ in both cases, equal to $\dim e_iK_1q_4$. It therefore contains the image of every map used to define $J_2$. Both tops survive in the image, proving the assertion. For these ranks use the same bases of $e_iAe_j$ as for $d_1$,
forming $(\rad A)K_1+K_1(\rad C)$ and
projecting to the character of order $2$ by $q_4$.

After tensoring with either simple module of dimension $3$,
the composite of $d_2$ with the projection of the kernel of the first
cover onto its head is surjective. This kernel has dimension $6$.
Let $L$ be one of the two simple modules of dimension $3$. First take the
symmetric square of the natural right module, and write $u_t$ for the upper
unitriangular matrices, $t\in\mathbb{F}_9$. Choose a generator $h$ of
the complement, with $u_t^h=u_{\xi t}$, where $\xi$ has order $4$.
On $L$ the action of $u_t$ is $1+tX+t^2X^2/2$, with $X$ nilpotent and having one
Jordan block of size $3$. The head and socle have weights
$\xi^{-1}$ and $\xi$. In $kV$ use the two generators $x,y$ of
weights $\xi,\xi^3$ for the action $v\mapsto v^h$. They can be
chosen by projecting onto the weight spaces in the augmentation ideal.
Indeed its quotient by its square is the scalar extension of the
additive group $\mathbb{F}_9$, with coordinates $t,t^3$. Thus
$kV=k[x,y]/(x^3,y^3)$, and $x$ acts by a nonzero multiple of $X$
whereas $y$ acts by zero. In particular the kernel of the first
projective cover of $L\downarrow_H$ is generated over $kV$ by the translate
of $y$ on its generator and its top has weight
$\xi^{-1}\xi^3=-1$.

Also $\mathrm{H}^1(V,L)$ is one-dimensional. A cocycle can be made zero
on $u_1$ by a coboundary since $L$ restricts to the regular module there. Its
value on an independent generator then lies on the socle. More
explicitly $u_t\mapsto t^3v$, for a nonzero socle vector $v$, represents a
nonzero class since a coboundary with values in the socle is linear
in $t$ over $\mathbb{F}_9$. Indeed the vector defining such a coboundary lies in $\ker X^2$. The action on this class is multiplication by $\xi^{-3}\xi=-1$. The same calculation applies to the field conjugate, and $L$ is self-dual. Hence $\mathrm{H}^1(V,L)^H=0$.
Restriction to a Sylow subgroup is injective, so
$\operatorname{Ext}^1_A(L,k)=0$ by duality, whence $\operatorname{Tor}_1^A(L,k)=0$. Consequently
$L\otimes_A I\to L\otimes_A M$ is injective and
$L\otimes_A K_1$ maps onto the kernel of the projective cover of $L\downarrow_H$.
Choose a generator in $Le_i$, and lift the head just computed to
$e_iK_1q_4$. Every element of the latter space is the value of a map
from $Ae_i\otimes q_4C$, so it belongs to $J_2$. This proves that
$d_2$ hits the required head.

Thus
\[
        W=(Q\xrightarrow{d_2}P\xrightarrow{d_1}M)
\]
in degrees $-2,-1,0$ has its required action. The construction is independent of the choices up to an equivariant chain isomorphism equal to the identity on $M$. Indeed an isomorphism of the first covers induces an isomorphism on the kernels and carries the sum defining $J_2$ to the corresponding sum. It therefore lifts to an isomorphism of the second covers. The same argument applies on restriction to any intermediate group containing $S\times H$.

\paragraph{The endomorphism complex.}
Compute on the left over $A$. For $Z=K_1/J_2$ the required dimensions are
\[
\begin{array}{c|rrrr}
 i&0&2&6&4\\ \hline
 \dim e_iP&54&45&45&81\\
 \dim e_iK_1&28&27&27&45\\
 \dim e_iJ_2&18&24&24&35\\
 \dim e_iZ&10&3&3&10 .
\end{array}
\]
Consider the map
\[
 \Hom_A(P,K_1)\longrightarrow\Hom_A(Q,Z),\qquad
 a\longmapsto \pi a d_2 ,
\]
where $\pi:K_1\to Z$ is the projection and compositions of maps are written in function notation. Its dimensions and rank are $891,54,54$. Compute the rank as follows. For each summand $Ae_i$ of $P$, send $e_i$ in turn to a basis of $e_iK_1$, taking zero on the other summands. Evaluate on the two chosen lifts and their nine translates each, one for each element of $V$. Express the results modulo $e_2J_2$ and $e_6J_2$, leaving three coordinates per generator. This gives the matrix over $\mathbb{F}_9$. Composition with $\pi$ kills every map with image in $J_2$. Using bases modulo $e_iJ_2$ reduces the source dimension to $9(3+3+10)=144$. The rank remains $54$.

Every map from $P$ or $Q$ to $M$ has image in $I$, by the absence of the trivial module in their heads. It lifts through $d_1$. This gives vanishing of the second cohomology of $\Hom_A^\bullet(W,W)$. For a cocycle of degree $1$ subtract a coboundary using such a lift for its component $P\to M$. The other component now maps $Q$ into $K_1$. The surjectivity just proved makes it possible to subtract a further coboundary, using $a:P\to K_1$, to make this component take values in $J_2$. It then lifts through $d_2$, giving the last coboundary. Hence first cohomology also vanishes. Symmetry of $A$ gives vanishing in all negative degrees. The vector of the alternating sum of the left projectives and the Cartan matrix are
\[
 z=(1,3,3,-5),\qquad
 C_A=\begin{pmatrix}5&1&1&4\\1&2&1&2\\1&1&2&2\\4&2&2&5\end{pmatrix}.
\]
Consequently the zeroth cohomology of $\Hom_A^\bullet(W,W)$ has dimension $z C_A z^{\mathrm{t}}=36$.

\paragraph{The right action.}
Determine the homomorphism defined by the right action of $C$. The inclusion $M\to W$ has a quotient which is a bounded complex of projective bimodules. Both arrows
\[
 \Hom_A^\bullet(W,W)\longrightarrow\Hom_A^\bullet(M,W)
                   \longleftarrow\Hom_A(M,M)
\]
therefore have perfect cones as complexes of $C$-bimodules. Indeed the terms of $W$ are projective on each side and the terms of negative degree are projective as bimodules. The two maps from $C$ by right multiplication have the same composite into $\Hom_A^\bullet(M,W)$. Under the $C$-bimodule isomorphism $\Hom_A(M,M)\cong A$ by evaluation at the identity of $A$, the second map is the usual map $C\to kS b_0(S)$.

Now $H$ is the point stabiliser on the projective line over $\mathbb{F}_9$. The intersection associated with the other double coset has order $4$. Thus the inclusion $kH\to kS$ has projective cokernel on $H\times H$. Projection to $A$ removes only the Steinberg block of defect $0$, also projective as a bimodule. It follows that the map from $C$ is invertible in the singularity category of $C$-bimodules. By the preceding calculation its target there is represented by the zeroth cohomology, of dimension $36=\dim C$. Since $C$ is an indecomposable nonprojective bimodule, the isomorphism in the stable category and equality of dimensions leave no projective summand. Composing the map in either order with a representative of its inverse in the stable category changes the identity by a map through a projective. Such maps lie in the radicals of the two local endomorphism rings, so the map itself is an isomorphism. Hence the unit
\[
              C\longrightarrow W^\vee\otimes_A W
\]
is a quasi-isomorphism, where $W^\vee$ denotes the $k$-dual complex.

The functor $W\otimes_C-$ on perfect complexes of left modules is therefore fully faithful. By symmetry $W^\vee$ induces both its left and its right adjoint. Its image and the kernel of the adjoint give an orthogonal decomposition, by the triangle of the counit. The category of perfect complexes of $A$ is indecomposable since $A$ is a block. Thus the counit is a quasi-isomorphism too. In the cone of either adjunction map the only possibly nonprojective bimodule terms occur in two consecutive degrees. An acyclic complex of this form is contractible, by splitting off the outer projective terms using injectivity on the left and projectivity on the right. Thus each adjunction map is a homotopy equivalence of complexes of bimodules.

Finally $k\otimes_A W=k$ in degree $0$, since both negative terms have zero tensor with the trivial right module. The action on this term is the given action on the trivial restriction.

\subsection*{3. Gluing and the choices of differentials}
Set $\Phi=\widehat G\times_{C_2}\widehat N,\ K=G\times N$,
$\mathcal{L}=\Norm_\Phi(\Delta U)$ and $\mathcal{L}_1=\mathcal{L}\cap K$.
For $(g,n)\in\mathcal{L}$, write $gn^{-1}=m_Um_S\in U\times S$.
Conjugation by $n$ preserves $U=\Zent(J),S=[J,J]$ and $V$.
On $Y=kU\otimes W$ use
\[
 z\longmapsto m_U\,{}^nz\quad(z\in U)
 \qquad\text{and}\qquad
 (\operatorname{Ad}g|_S,\operatorname{Ad}n|_S)\in F_S.
\]
The identity $g_1g_2(n_1n_2)^{-1}=m_1\,{}^{n_1}m_2$ proves
the group law. The term in degree $0$ is the natural $b_0(J)kJ$, and the
negative terms are projective over $\mathcal{L}/\Delta U$.
Indeed restriction to $(J\times J')/\Delta U$ gives projectives
and the index is $16$, since
$|\Norm_N(U):J'|=|N|/(10|J'|)=8$ and $\Phi=K\mathcal{L}$
by plane transitivity.

Take the $b$-part of $\ind_{\mathcal{L}}^\Phi Y$ below $0$.
Use $b kG$ in degree $0$. Follow the induced differential into degree $0$
by the map adjoint to the inclusion $b_0(J)kJ\to kG$ and projection by $b$.
This defines $X_\Phi$, restricting to the same construction $X$
with $\mathcal{L}_1,K$. All terms are summands of permutation modules
relatively projective for $\Delta D$. Indeed the negative terms are
relatively $\Delta U$-projective. In degree $0$ the stabiliser of $1$ in
the permutation action of $\Phi$ on $G$ is $\Delta\widehat N$ with
Sylow $3$-subgroup $\Delta D$. Restrict to $K$ for the Brauer construction. For $1<Q\le U$, a coset contributing
to a term of negative degree satisfies $\Delta Q\le{}^{(g,n)}\Delta U$, so
$Q\le{}^nU,\ gn^{-1}\in \Cent_G(Q)=J$. Thus ${}^nU=U$ and
$(g,n)\in\mathcal{L}_1$. The identity coset gives exactly $Y$ on
the centralisers, including the terminal map, since $\Br_Q(b)$
is the principal idempotent by the third main theorem. Off the planes
only the regular $kD$-bimodule remains.
Thus $X$ is a splendid complex for the principal blocks. Apply over $k$
the argument of Rouquier~\cite[proof of Theorem~5.6]{Rouq01}.
Since $N$ controls fusion on $D$, the Brauer construction at
$\Delta Q$ of the cone of either adjunction map gives the cone of the corresponding
adjunction map for the centralisers. This cone is contractible for $1\ne Q\le D$. Indeed in
the tensor product formula for permutation bimodules the
embeddings of $Q$ into the middle group which occur are
conjugate to the inclusion, as in Appendix~\ref{app:coverb}.
The contracting homotopy over the two centralisers can be
averaged over the normaliser of $\Delta Q$ modulo their
product, since this quotient embeds in $\Norm_N(Q)/\Cent_N(Q)$
by control of fusion, and $D\le \Cent_N(Q)$.
The terms of each cone are $3$-permutation modules
which are relatively $\Delta D$-projective. If a minimal representative had a
nonprojective term, its Brauer construction at a maximal vertex
$\Delta Q$ would be nonzero and minimal by the argument at the
end of the proof of Lemma~\ref{lem:top}, using
Brou\'e~\cite[Theorem~3.2]{Broue85}. This contradicts contractibility.
Hence both cones are perfect as bimodule complexes.
The tensor with the trivial module is again trivial. In fact, taking coinvariants for $G$ of the induced terms amounts to taking $J$-coinvariants and inducing from $\Norm_N(U)$ to $N$, since $\mathcal{L}_1\to \Norm_N(U)$ has kernel $J$ on the left. These coinvariants vanish in negative degrees by the last calculation of \S2 of this appendix.

The isomorphism between the complexes of \S2 of this appendix fixes the term in degree $0$ before tensoring with $kU$. It therefore gives a chain isomorphism for the induced complexes with the identity on $bkG$, since the differential into degree $0$ is defined by the fixed inclusion and block projection. The image of $\mathcal{L}_1$ in $F_S$ contains $S\times H$,
by restriction to $J\times J'$. Hence the construction using only $\mathcal{L}_1$ gives an isomorphic complex. Thus the same differentials of $W$ may be used in the calculations of the images of modules.

\subsection*{4. The new heart and the images of the simple modules}
Use the standard derived equivalence $U_0:L\to C_0$ of
Appendix~\ref{app:onnine}, passing to basic algebras as necessary.
The algebra $C_0$ is symmetric and the heart induced by this equivalence on the
$L$-side is invariant under the outer action. The functor between the stable categories
induced by $X\otimes_L^{\mathbf{L}}U_0$ takes the following nine simple $B$-modules
to objects isomorphic to the corresponding simple $C_0$-modules in the stable category, and its inverse takes them back.
\[
       1,\quad154,\quad342a,b,\quad495a,b,\quad6138,\quad7238a,b .
\]
After removing the first six simple modules use, on both sides, the order
\[
 6138,\quad 25606,\quad z_1,\quad z_2,\quad 7238b,\quad 7238a,\quad 31249,\quad u
\]
where $z_1,z_2$ have degree $25761$ and $u$ has degree $104346$.
The Cartan matrix on these eight vertices in Appendix~\ref{app:onnine}
has entries $(0,0,1)$ for $7238a$ against $(z_1,z_2,u)$ and
$(1,1)$ for $u$ against $(z_1,z_2)$ on both sides.
Appendices~\ref{app:ontensor} and~\ref{app:onlast} compute the two
vectors below for this same equivalence.

For invariance one uses the permutation in \S1 of this appendix. At a two-term
step it suffices that the projectives in each degree be preserved up
to isomorphism, by the argument with open orbits in Section~\ref{sec:tests}.
For a lifted step one must also keep the
specified shifts on the omitted simple modules. When they are constant on orbits, the argument of Appendix~\ref{app:oneight}, \S1, with the omitted simple modules fixed as a collection, gives invariance of the full collection. Equality of Cartan matrices
alone would give no such implication.

\paragraph{Normalisation.}
Work in the singularity category of $B\otimes C_0^{\op}$ and
write juxtaposition for derived tensor product over the intervening
algebra. Represent $XU_0$ by a bimodule $M_0$ with no direct summand which is projective as a
bimodule. By the truncation and tensor product argument in
the proof of Lemma~\ref{lem:recognition} and Section~\ref{ap:lifting:stable}, $M_0$ is projective on
each side and $F=-\otimes_B M_0$ induces a stable equivalence of
Morita type with adjoint given by the dual. Indeed, $XU_0$ is perfect
on each side, and its composites with the dual are isomorphic to
the regular bimodules in the singularity categories by \S3 of this appendix.

Passing to basic algebras, apply the normalisation argument
in Section~\ref{ap:lifting:stable}. The image of a simple
module under $F$ or its adjoint has no projective summand.
Consequently, when $F$ takes a simple module to a simple
module, the adjoint takes the latter back up to isomorphism
of modules.

\paragraph{Restriction to complementary idempotents.}
Let $e,f$ be sums of one primitive idempotent for each remaining simple module after removing a set of corresponding pairs. Thus use basic algebras in counting lengths and giving vectors. By adjunction against the omitted simple modules, $eM_0$ belongs to $\operatorname{add}(fC_0)$, and $M_0 f$ belongs to $\operatorname{add}(Be)$ by the reverse argument. Multiplication gives the natural isomorphism of Proposition~\ref{ap:lifting:prop:cuts},
\[
 (Ye)\otimes_{eBe}eM_0f \ \xrightarrow{\ \sim\ }\ F(Y)f .
\]
The restricted bimodule induces a stable equivalence of Morita type. If a module has no projective
summand, its image cannot have a summand isomorphic to the projective cover of an omitted simple module.
This follows by applying adjunction to the composite of the projection onto the projective cover with the map onto
the omitted simple module, as in Section~\ref{gr:17.3}.

By Lemma~\ref{ap:lifting:lem:proj} restriction of a module
without projective summands gives a module without projective
summands. By adjunction the head and
socle of the image of a remaining simple module have no omitted simple module as a constituent.
Thus the remaining vertices generate and cogenerate that image. It is
the image of
the natural map from induction to coinduction of its restriction,
since the counit is surjective and the unit is injective. This description
is additive in the restricted module, so the restriction is indecomposable.
More generally, when the head and socle contain no omitted simple module,
restriction induces an isomorphism on endomorphism rings.
Indeed, each endomorphism of the restriction acts on this image,
and the remaining vertices generate the original module.
The restriction is simple only if the original module is simple, since every nonzero
submodule has a remaining simple module in its socle and every nonzero quotient
has a remaining simple module in its head. The converse follows by restriction
of simple modules to a corner.

\paragraph{The last five simple modules.}
The \hyperref[app:onlast]{calculations of the last two images} use the modules
$X_t=154\otimes342a$ and $X_v=\bigwedge^2 342a$, where $t$ and $v$ denote the simple modules of dimensions $25606$ and $31249$, respectively.
By the character calculation at the beginning of
Appendix~\ref{app:ontensor}, neither has a projective summand
and after the nine deletions they restrict to the simple modules corresponding
to $t,v$, respectively.
For the images after the first six deletions use the following
vectors for representatives without projective summands,
including the last syzygy. Compute over the opposite algebra
and then take duals to obtain right modules.
\[
 (2,1,0,0,1,1,0,0),\qquad(2,0,0,0,1,1,1,0).
\]
Numbering the entries from $0$, deletion of $0,4,5$ leaves one simple at $1$ and one at $6$, respectively. To see this, first apply $F$ to either
module $X_j$, for $j=t,v$. A projective summand of the result cannot cover one of the
first nine simple modules, by the argument using
adjunction above. Indeed the initial module has no projective
summand and the adjoint takes each of these nine simple modules to a
simple module. Such projective summands thus remain projective after
either deletion. The part without projective summands still has
none after the first six deletions, so it gives precisely the
representative computed above by the Krull--Schmidt theorem. By the multiplication isomorphism the restrictions of the two images $F(j)$ are therefore isomorphic in the stable category to the indicated simple modules. These restrictions have no projective summands and detect simplicity. Thus both pairs correspond.

Now restrict to $z_1,z_2,u$. The image of $P(7238a)$ is the projective cover of the simple module at $7238a$ on the target side plus projectives corresponding to the remaining vertices, by adjunction. On restriction, exactness and the Cartan entries $(0,0,1)$ on the source side give $F(u)f$, which has no projective summand. The extra projectives therefore vanish and the same entries on the target side give the simple module at $u$.

Finally restrict to $z_1,z_2$. The two Brauer characters of degree $25761$ take distinct values at positions
$20,21$ of the table of $\mathrm{O'N}$ modulo $3$ in the GAP
Character Table Library~\cite{CTblLib}. These positions correspond
to positions $25,26$ of the ordinary table, both of which fuse
to position $22$ in the ordinary table of $\mathrm{O'N}.2$.
Thus the outer automorphism interchanges the two simple modules and
fixes $u$.
The Cartan entries $(1,1)$ give one factor of each type in $P(u)e$. A nonsplit extension would have a simple head fixed by the outer automorphism, which is impossible. Indeed one can conjugate the images of the primitive idempotents back to the chosen set by a unit. Thus $P(u)e$ is semisimple, and multiplication gives
\[
 F(P(u))f\simeq F(z_1)f\oplus F(z_2)f.
\]
Both summands are nonzero and have no projective summands. By adjunction the left side is the restriction of the projective at $u$ on the other side, up to projectives of the corner. Hence it has length $2$ by the target Cartan entries $(1,1)$. The summands are simple and distinct by stable equivalence.

Now the summands which are projective as bimodules in both composites with the adjoint annihilate every simple, hence vanish by Nakayama's lemma. Thus $M_0$ induces a Morita equivalence. In particular
\[
                  Y_0=M_0U_0^{-1}
\]
is a two-sided tilting complex with a chosen isomorphism to $X$ in the
singularity category. Use this isomorphism to define the outer action in the singularity category.

\subsection*{5. The nonsplit extension of the Sylow normaliser}
Write $R=k\widehat G b,\ S_0=k\widehat N$.
Both are crossed products over $C_2=\{1,s\}$, with nonidentity
components $a,h$ respectively. The bimodule complex
$h'=U_0^{-1}hU_0$ induces a Morita equivalence. Indeed, since the heart
is invariant, both $h'$ and its inverse take the regular module to
a module concentrated in degree $0$. Truncation
gives the same conclusion as bimodules, and their modules in degree $0$ are projective generators on each side by exact equivalence.

The action on $X_\Phi$ gives $aX\simeq Xh$. Conjugating gives
$aM_0\simeq M_0 h'$ in the singularity category of $B\otimes C_0^{\op}$. The two
objects are invertible bimodules. They are indecomposable with
endomorphism ring isomorphic to $\Zent(B)$, and neither is projective
as a bimodule, since tensoring with its inverse would make $B$
projective as a bimodule. As in \S2 of this appendix, any representative
of this isomorphism in the stable category is an isomorphism of bimodules. Its composites
with a representative of the inverse differ from the identities by
nonunits in local endomorphism rings. Tensoring on the right with $U_0^{-1}$ gives an
isomorphism $aY_0\simeq Y_0 h$ inducing the given isomorphism in the singularity category.

Set $E_0=B\otimes L^{\op}$ and use the multiplication of
\[
 \Delta=\bigoplus_{g\in C_2} R_g\otimes(S_{0,g^{-1}})^{\op},
 \qquad F_g=\Delta_g\otimes_{E_0}-.
\]
In particular for $v\in\widehat N-N$ the generator
$vb\otimes(v^{-1})^{\op}$ squares to
$v^2b\otimes(v^{-2})^{\op}$. Use the composite
\[
 F_sY_0\simeq aY_0h\xrightarrow{\ \sim\ }Y_0hh
                \xrightarrow{\ \sim\ }Y_0,
\]
where the first arrow after $aY_0h$ uses $aY_0\simeq Y_0h$ and the
last uses multiplication in $S_0$. Let $w$ be the pair consisting of $s$ and
this isomorphism. Multiply such pairs
by applying $F_g$ to the second isomorphism and composing with the first, using $F_g F_d\simeq F_{gd}$.
Then $w^2=c\in \Zent(B)^\times$, since tensoring with the inverse
gives an isomorphism from the derived endomorphism algebra to $\Zent(B)$.
In the singularity category the isomorphism is the one induced by
the action on $X_\Phi$. Composing it with its translate gives the
action of $v^2$ on the left and of $v^{-2}$ on the right. This is
precisely the isomorphism $F_sF_s\simeq F_1$ from multiplication
in $\Delta$. Hence the image of $c$ is $1$. The kernel ideal
is proper as the regular bimodule is nonprojective. Thus
$c\in1+\rad \Zent(B)$ has $3$-power order. A power of $c$ is a
square root of $c^{-1}$, commutes with $w$ and has trivial
image in the singularity category. Multiplication of $w$ by this power of $c$ therefore gives the
required coherence.

Lemma~\ref{lem:coherence} gives a graded two-sided tilting
complex $\widehat Y$ for $R$ and $S_0$ with identity component $Y_0$
and the chosen isomorphisms. Recall that in a tensor product of graded modules
over a crossed product the component of degree $g$ is the tensor
product of the identity component of the first factor and the
component of degree $g$ of the second, over the identity component
of the algebra. Indeed a homogeneous unit moves the degree from the
first factor to the second. The formula holds on graded projective
resolutions as well.

\subsection*{6. The Brauer map for extensions of index prime to $3$}
If $G\lhd T_0$ has index prime to $3$, let
$\Gamma=T_0/G,\ \pi:\Gamma\to C_2$ be the outer action.
Since $G$ is centreless, $t\mapsto(\operatorname{Ad}t,tG)$
gives the isomorphisms
\[
 T_0=\widehat G\times_{C_2}\Gamma,\qquad
 \Norm_{T_0}(D)=\widehat N\times_{C_2}\Gamma .
\]
Indeed the kernel is trivial and an inner correction of a lift
reaches each compatible pair. Let $J_0'=\Cent_{T_0}(G)\simeq\ker\pi$.
Then $\Cent_{T_0}(D)=D\times J_0'$.
Use components $R_{\pi(\gamma)}[\gamma]$,
$S_{0,\pi(\gamma)}[\gamma]$, and
$\widehat Y_{\pi(\gamma)}[\gamma]$, multiplying the indices in their
given order. Here $[\gamma]$ distinguishes the copy of a component indexed by $\gamma$. These are the group algebra extensions
$kT_0 b,k\Norm_{T_0}(D)$ and the complex of bimodules graded by $\Gamma$ as above. The formula for the tensor
product in \S5 of this appendix proves both inverse identities and works for every
intermediate subgroup, also when $\pi$ is trivial.

In the centraliser of either identity component, the degrees
containing a homogeneous unit are precisely those in $J_0'$. Outside it a centralising unit
would trivialise the corresponding homogeneous bimodule, impossible
by the exchange of the two simple $B$-modules of dimension $342$ and the nontrivial permutation of the simple $L$-modules.
In degrees $j\in J_0'$ the centralisers are the translates of the
centres of the identity components by $jb,j$. All other homogeneous pieces, together
with the translates of the radicals of these centres in degrees containing a unit,
form an ideal. Indeed a product involving a homogeneous nonunit cannot be a unit in a finite-dimensional algebra. To see nilpotence, take $m$ such that the $m$th power of the radical of the centre is zero. In a nonzero product $x_1\cdots x_{m|\Gamma|}$ of homogeneous elements of the ideal, some degree occurs at least $m+1$ times among $1,x_1,x_1x_2,\ldots,x_1\cdots x_{m|\Gamma|}$. The $m$ intervening products belong to the radical of the centre, so their product is zero. The quotient $kJ_0'$ is semisimple since $3\nmid|\Gamma|$.
In particular this ideal is the radical of the centraliser. It is also the graded radical,
since it is a nilpotent graded ideal with semisimple quotient. For $\Gamma=C_2$ and $\pi=1_{C_2}$ both centralisers are local. Hence neither $\Zent(R)$ nor $\Zent(S_0)$ has a nontrivial idempotent. Thus $R$ and $S_0$ are blocks, necessarily the principal blocks.

Finally $\Br_D(b)=1$ since $\Cent_G(D)=D$, and hence $\Br_D(jb)=j$. The Brauer map kills the degrees outside $J_0'$ because they do not meet $\Cent_{T_0}(D)$. On the centre of the identity component it takes nilpotent elements into the radical of $kD$. Thus it induces $[jb]\mapsto[j]$ after passage to the quotients. In the $\Gamma$-graded complex one has
$y_\gamma j=({}^{\gamma}j)b\,y_\gamma$
by multiplication of the indices. Taking $\gamma=1$ shows that left
multiplication by $jb$ and right multiplication by $j$ agree as maps
from the identity component of the complex to its component of degree $j$.
Thus the induced map on the quotients sends $[jb]$ to $[j]$.
This proves compatibility with the Brauer map even when $\Cent_{T_0}(G)$
is nonabelian. The construction is compatible with the extension of the equivalence in Section~\ref{sec:extensions} and requires no lift of order $2$ of the outer automorphism.
\par\endgroup

\clearpage\section{Images of six simple modules for O'Nan}\label{app:onfirst}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}\let\Db\relax\newcommand{\Db}{D^{\mathrm{b}}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}\let\thick\relax\newcommand{\thick}{\operatorname{thick}}
\newtheorem{Apponfirsttheorem}{Theorem}
\noindent
Work over $k=\overline{\mathbb{F}}_3$, with basic algebras $B,A$
of the principal blocks of O'Nan and its Sylow normaliser. Denote the
simple modules of each basic algebra by the corresponding simple modules of
the block. Use the stable equivalence induced by $X$ in Appendix~\ref{app:onan}, \S3 and
the bounded complexes representing the first six images used for assertion~\textup{(i)}
preceding Proposition~\ref{spthree:onan}.

\begin{Apponfirsttheorem}
Let $F$ be the stable equivalence induced by $X$ in Appendix~\ref{app:onan}, \S3
and let $X_S$ be the bounded complex representing $F(S)$ preceding
Proposition~\ref{spthree:onan} for $S=1,154,342a,342b,495a,495b$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a heart in $\Db(A)$ induced by a tilting complex and
invariant under the outer automorphism in which the six objects $X_S$ are simple.
\item In the new heart $F$ and its inverse pair $S$ with $X_S$ for each of the six simple modules $S$.
\item The restricted stable equivalence of Morita type is between corner algebras with
eight indecomposable projectives on each side and Cartan determinant $4572$.
\end{enumerate}
\end{Apponfirsttheorem}
\begin{proof}
First complete the six objects obtained after the shifts and tilts
preceding Proposition~\ref{spthree:onan}. They consist of $k$ and five
two-term complexes with differentials of ranks $364,76,76,71,71$,
the first in degrees $-1,0$ and the other four in degrees $-2,-1$.
The shifts and tilts will be reversed in the completed heart.

\paragraph{Conventions on reduction.}
In a heart induced by a tilting complex let $\mathcal{R}$ consist
of some of its simple objects, all taken
in the same shift, and let $\mathcal{H}$ be their extension closure.
By Jin~\cite[Theorem~3.1 and Propositions~3.7 and~3.9(1)]{Jin23}, restriction to the complementary
idempotent induces an equivalence from the Verdier quotient by
$\thick(\mathcal{R})$ to the bounded derived category of the corner.
Indeed the whole collection of simple modules can be shifted when
applying~\cite[Proposition~3.7]{Jin23}. Simple-minded collections in the quotient
lift uniquely up to isomorphism to ones containing $\mathcal{R}$.

For objects $X,Y$ perpendicular in both directions to $\mathcal{R}$ in
all nonpositive degrees, the quotient functor $q$ induces isomorphisms
\[
 \Hom(X[n],Y)\longrightarrow\Hom(qX[n],qY)\qquad(n\geq0).
\]
For $n=0$ this follows from full faithfulness in~\cite[Theorem~3.1]{Jin23}.
For $n>0$, by~\cite[Lemma~3.4(2)]{Jin23} the representative of $qX[n]$ in the
subcategory defined by the same vanishing conditions is obtained from $X[n]$ by successive maps with
cones in $\mathcal{H}[n],\ldots,\mathcal{H}[1]$. Both $\Hom(H[j],Y)$ and $\Hom(H[j-1],Y)$
vanish for $H\in\mathcal{H}$ and $j\geq1$, giving the assertion.
In particular, lifting a completion recovers the original
objects satisfying these vanishing conditions, including those with more than one nonzero
cohomology module.

Left mutation $L_I$ replaces $P_i$ for $i\in I$ by the complex
$P_i\to B_i$ in degrees $-1,0$ using a minimal left approximation
by the projectives outside $I$. For $R_I$ use the right approximation
$B_i\to P_i$ in degrees $0,1$. A module stays concentrated in
degree $0$ under left mutation when no simple module indexed by $I$ occurs in its head, and
under right mutation when none occurs in its socle. Coordinates on
$I$ are replaced by those on $B_i$ minus the old coordinates.
For instance, the cokernel of $\Hom(B_i,M)\to\Hom(P_i,M)$ vanishes
when no simple module indexed by $I$ occurs in the head of $M$, since any map $P_i\to M$ then lifts
to a projective cover of $M$ in the complement. Duality gives the
other assertion. To compute a left approximation, take bases of the
spaces $\Hom(P_i,P_j)$ for $j\notin I$ modulo maps factoring through
a radical map between projectives in the complement. The components
so obtained give a minimal approximation by Nakayama's lemma.

\paragraph{The first restrictions.}
First remove $k$, the second simple module in the $3$-modular table \texttt{ONN3} of the GAP Character Table Library~\cite{CTblLib}. The Hom groups between distinct objects among the
six vanish in nonpositive degrees by the calculations preceding
Proposition~\ref{spthree:onan}. In particular taking the fibre of a
universal map $L\to B[1]^m$ at a rigid simple $B$ of the collection preserves the
vanishing of Hom groups between distinct objects in nonpositive degrees when $B$ is replaced by $B[1]$. Indeed, for
the fibre $F$, the isomorphism $\Hom(B^m,B)\to\Hom(L,B[1])$
and rigidity give $\Hom(F,B[j])=0$ for $j\leq1$. In the other
direction $\Hom(B[1],F[j])=0$ for $j\leq0$ by the triangle.
Applying Hom to both triangles therefore gives
$\Hom(F,F'[j])\simeq\Hom(L,L'[j])$ for $j\leq0$ and the fibres
of any two of the other objects $L,L'$.

Write $T$ for the object from $154$ and use the order $T,Y,Y',Q,Q'$
for the objects from $154,342a,342b,495a,495b$, interchanging the two
indices of a pair if necessary. The left terms of the complexes are
$P_1\oplus P_6$ for $T$ and $P_1$ for the four others. Let $M$ denote
the right term. To calculate the actions, use $P_i=\operatorname{Ind}_E^N S_i$
before passage to basic algebras, where $N=D\rtimes E$ is the local
group and $S_i$ the $i$th simple $kE$-module in the order of
Appendix~\ref{app:onan}, \S1. Extend $E$-maps from $S_i$ by the
action of $D$ to get bases of $\Hom_N(P_i,-)$. Composition gives both
the multiplication on the projectives and the maps on these spaces.
Omit the component at $2$ and use the remaining radical maps to take
heads and socles. The two columns give the indices of the simple summands of the socles of
$M$ and of its first cosyzygy, respectively.
\[
\begin{array}{c|cc}
 &\operatorname{soc}M&\operatorname{soc}(\Omega^{-1}M)\\\hline
 T&8,12&1,8,12\\
 Y&8,12&3,6,6,13\\ Y'&8,12&4,6,6,14\\
 Q&12&6,8,11\\ Q'&8&6,9,12
\end{array}
\]
The unshifted simple modules $5,7$ may be removed. The left terms
are injective. For $i=5,7$ the table gives $\Hom(S_i,M)=0$ and
$\Ext^1(S_i,M)=0$, which excludes maps from $S_i$ to the five
objects in nonpositive degrees. For maps to $S_i$ in these degrees
only $\mathrm{H}^0(T)$ matters and its head is $10$.

Remove next the simple modules $3,4$ shifted by $[1]$. The socles of the
right terms are still supported on $8,12$, by restriction of their
embeddings in the corresponding injectives. The left terms are still
projective and injective. Thus maps from $S_3[1],S_4[1]$ in
nonpositive degrees vanish. For maps in the other direction from $T$,
the head of $M$ is supported on $1,6,10$ and
the head of $\Omega M$ is supported on $6,10$. For the four other objects
only the head of $\mathrm{H}^{-1}$ matters. It is $9,11$ for either $Y$ or
$Y'$ and zero for $Q,Q'$. These calculations use the kernels of the
projective covers for the syzygies and the cokernels of the given
differentials for $\mathrm{H}^{-1}$ of the last four objects.

\par
\subsection*{The corner algebra with seven vertices}
On the nine remaining vertices apply vector-space duality $D(-)[1]$
and work over the opposite algebra. Use the classes of projective complexes
$a_0,\ldots,a_8$ in Appendix~\ref{app:oneight}, \S2, numbering the
summands here from $1$ to $9$. For two complexes with differentials
$d,e$ the maps in the Hom-complex, in function notation, are
\[
 h\longmapsto(hd,eh),\qquad (u,v)\longmapsto eu-vd.
\]
For the nine complexes use differentials with the first map injective
and the second surjective on every ordered pair. One may enumerate
the entries over $\mathbb{F}_{81}$ in the bases of maps between
projectives above and compute the two ranks by Gaussian elimination. The
first nine summands of the tilting complex in
Appendix~\ref{app:oneight}, \S2, give such a choice. All their
terms are on these nine vertices, so their Hom complexes there are
unchanged. The calculation of endomorphisms and the distinct classes in that appendix show that the nine summands are pairwise nonisomorphic and
indecomposable. By Adachi, Iyama and Reiten~\cite[Proposition~3.3(b)]{AIR} they generate, and symmetry
gives a tilting complex. To
evaluate on the five objects use the same formulas with the target now
the complex of modules, omitting the shift $[-1]$ for $Y,Y',Q,Q'$.
In each case $\mathrm{H}^{-1}$ and $\mathrm{H}^1$ of the Hom-complex vanish. The action on the
middle cohomology is by precomposition modulo the image of the first
map. This gives the following vectors and heads before the shifts. In each vector one digit per vertex gives the multiplicity of the corresponding simple module, in the stated order.
\[
\begin{array}{c|cc}
 &\text{vector}&\text{head}\\\hline
 T&211131133&1\\
 Q&100110011&4\\ Q'&101010011&3\\
 Y&211121123&2,3,4\\ Y'&211121132&2,3,4
\end{array}
\]
Apply $L_{\{5,6,7,8,9\}}$. For vertices $5,6,7,8,9$, respectively, the minimal left approximations have targets
\[
 P_2+P_3+P_4,\quad P_2+P_3,\quad P_2+P_4,\quad
 2P_2+P_3+P_4,\quad 2P_2+P_3+P_4.
\]
Now $T$ has head $1$ and socle $2$. Before shifting, $Q,Q',Y,Y'$
have heads $7,6,8,9$, respectively. The head of the first syzygy
is $8,9$ for each of $Q,Q'$ and $2,8,9$ for each of $Y,Y'$.
Thus both $\Hom$ and $\Ext^1$ from these four modules to the simples
$3,4$ vanish, and maps in the reverse direction to their shifts
$[-1]$ vanish in nonpositive degrees. Remove the unshifted simples
$3,4$. The table lists the multiplicities in the modules on $1,2,5,6,7,8,9$ before shifting.
\[
\begin{array}{c|ccc}
 &\text{seven vertices}&L_{\{2\}}& L_{\{8,9\}}\text{ next}\\\hline
 T&2101111&2101111&2101100\\
 Q&1000100&1000100&1000100\\
 Q'&1001000&1001000&1001000\\
 Y&2111121&2211121&2211101\\
 Y'&2111112&2211112&2211110
\end{array}
\]
The minimal left approximations have targets $P_8+P_9$, then $P_2$ for each
vertex in $\{8,9\}$. In the order $T,Q,Q',Y,Y'$ the heads before the first mutation
are $1,7,6,8,9$, and before the second they are $1,7,6,2,2$.

If the unshifted simple $5$ were also removed, then the same vanishings
would hold but the five objects would admit no completion to a simple-minded collection. Indeed,
this would leave six vertices $1,2,6,7,8,9$. Perform the same two
mutations there. The targets and heads are unchanged and the vectors
are those above with the coordinate for vertex $5$ omitted from each
vector. After these mutations let $H$ be the inverse image of
$\operatorname{soc}(P_2/\operatorname{soc}P_2)$ in $P_2$. Taking the common kernels of the
radical maps, first on $P_2$ and then modulo its socle, gives the
vectors $010000$ and $211111$ for the socle and $H$, respectively.
In $H$ take a line at $1$, the whole spaces at $2,6,7$ and zero
at $8,9$. This gives a submodule $X$ since the radical maps have
image in the socle. For a general pair of lines giving $X_0,X_1$ the matrix of
the dimensions of $\Hom(A,B)$ for $A,B\in\{T,X_0,X_1\}$ is the identity, and
$\Hom(B,X_i)=0$ for $B=Q,Q',Y,Y'$. These dimensions are obtained
by solving $h_jB(a)=X_i(a)h_l$ in function notation for maps $a$
acting from $l$ to $j$, and likewise for $T,X_0,X_1$. To compute these dimensions take
two indeterminates for the slopes of the lines and solve over the
rational function field. Equivalently, it suffices to find one pair
of lines giving the stated dimensions. These are the least possible,
so the same dimensions hold on a nonempty open subset of the space of
pairs of lines. The heads
of $B$ in order are $7,6,9,8$, and those of their first syzygies
are $2$, $2$, $8+9$, $8+9$. Thus the first two projectives in each
minimal presentation have spaces of homomorphisms to $X_i$ of equal dimensions, namely
$1,1,0,0$ in order. The differential on Hom is injective, hence
bijective, so $\Ext^1(B,X_i)=0$.

If the five objects with their indicated shifts admitted a completion, then the corresponding
heart would be induced by a tilting complex, by
Koenig and Yang~\cite[Theorem~6.1]{KY14}
and symmetry. The Verdier quotient by the thick subcategory generated by these five simples of the heart would
then be the bounded derived category of a local algebra. By the
isomorphisms on spaces of morphisms above the images of $X_0,X_1$ there would be
nonzero and mutually orthogonal in nonpositive degrees. This is
impossible. In one of the two orders the highest cohomology degree
$a$ of the source is at least the lowest degree $b$ of the target.
Mapping the former cohomology module onto the unique simple and
embedding it in the latter gives, by truncation, a morphism into
the target shifted by $[b-a]$ which is nonzero on $\mathrm{H}^a$.

Therefore continue on seven vertices.

Use $L_{\{1\}}$, whose target is $P_2+P_6+P_7$. The pair $Q,Q'$
has heads $7,6$ and now gives the corresponding simples since the
coordinate at $1$ becomes $0$. Remove them with their shift $[-1]$.
The morphism spaces in nonpositive degrees between these two objects and the other three still vanish in both directions by the
isomorphisms above and the derived equivalences, even if
$T$ has ceased to be a module. To evaluate the other three objects
change the tilting generator for this quotient.

\paragraph{A generator with five summands.}
Use the notation for projectives just before $L_{\{1\}}$. In
the perfect category the remaining summands after this mutation are the
stalk complexes $P_2,P_5,P_8,P_9$ and $U=[P_1\to P_2+P_6+P_7]$.
Replace $U$ by
\[
 W=[P_1+2P_2\xrightarrow{f} P_6+P_7]\qquad(\text{degrees }0,1).
\]
Choose $f$ over $\mathbb{F}_{81}$ as follows.
At each target $j=6,7$ the quotient of $\Hom(P_1,P_j)$ by
postcomposition with radical maps between the $P_l$ with $l\ne1$
has dimension $11-10=1$. Both entries of $f|_{P_1}$ span their
quotients. Hence adjoining the minimal component to $P_2$ gives a
minimal left approximation, which may be used to define $U$.
The complex $W'=[P_1\to P_6+P_7]$ in degrees $0,1$ is a quotient
of $U[-1]$ by $P_2[-1]$, up to a differential sign. It is a
subcomplex of $W$ with quotient $2P_2$. These two triangles
give equality of the thick subcategories after adjoining the four stalk complexes.

\par
Use the same two differentials of the Hom-complex as for the nine
summands. In the order $W,P_2,P_5,P_8,P_9$, the first has rank $0$
except for pairs with source $W$, where its ranks are
$(118,48,20,12,12)$. For the second differential the rank matrix is
the transpose. These are respectively the dimensions of the source
and target of the two maps. To find $f$, enumerate its entries in the spaces
of maps between projectives until these ranks hold and the two
components from $P_1$ span the indicated quotients. Its isomorphism
class is then independent of the choice by the calculation of the differential of the orbit map
in Section~\ref{sec:tests}. Thus
the five summands form a tilting generator of this subcategory.
For $W$, solve $vf=fu$ for chain endomorphisms $(u,v)$. Project
the two maps modulo the radical on the summands of each type
at $1,2,6,7$. The image in these seven coordinates, with the four
entries at $2$ in the order $(1,1),(1,2),(2,1),(2,2)$, is spanned by
$(1,1,0,0,1,1,1)$. Thus the residues are scalar, with the same
scalar on both terms. This scalar is unchanged by homotopy since
$f$ is radical. Its kernel is nilpotent by multiplication of radical
maps on each term, so $\End(W)$ is local. The projective classes
distinguish the five summands.

The category of perfect complexes over the corner algebra embeds by sending
its indecomposable projectives to the corresponding summands of the original
tilting complex. Its image is the thick subcategory they generate, by full faithfulness
on these projectives in all degrees. For a bounded complex the space of morphisms
from such a perfect complex is computed over the original algebra, by adjunction with
restriction to the corner algebra. Indeed, for the algebra $C$ after mutation and the complementary idempotent $e$, the embedding before transport by the derived equivalence on right modules is $-\otimes_{eCe}eC$, and $\Hom_C(P\otimes_{eCe}eC,M)\simeq\Hom_{eCe}(P,Me)$ for $P$ projective over $eCe$. Thus evaluation on the five new complexes
computes the derived equivalence for this algebra without a concentration
assumption on the image of $T$ under $L_{\{1\}}$.

Number the five projectives $W,P_2,P_5,P_8,P_9$ by $1,2,3,4,5$.
Their Cartan matrix is
\[
 \begin{pmatrix}
95&65&29&18&18\\65&47&20&13&13\\29&20&12&5&5\\
18&13&5&5&4\\18&13&5&4&5
 \end{pmatrix}.
\]
On $Q,Q'$ evaluation is acyclic. Indeed for $W$ the two spaces in
the Hom-complex have dimension $1$ and the differential has rank $1$.
The four stalk complexes have no nonzero maps to $Q$ or $Q'$ in any degree. For $T,Y,Y'$ the corresponding
differentials for $W$ have ranks $2,2,2$ and zero kernel, before applying the
shifts $[-1]$ to $Y,Y'$. Thus evaluation is concentrated in degree $0$.
Precomposition on the cokernels gives the following modules.
For $R_{\{3\}}$ the minimal right approximation is $P_2\to P_3$.
\[
\begin{array}{c|ccc|ccc}
 &\text{vector}&\text{head}&\text{socle}
 &\text{after }R_{\{3\}}&\text{head}&\text{socle}\\\hline
 T &21000&1&2&21100&1&3\\
 Y &42101&5&1,1&42101&5&1,1\\
 Y'&42110&4&1,1&42110&4&1,1
\end{array}
\]
Remove the unshifted simple $2$ in this new heart. It occurs in
neither end of $T$. For $Y,Y'$ the heads of the first syzygies are both
$4,5$, so the maps to simple $2$ vanish in degrees $0$ and $1$.
This gives the required vanishing for maps to the simple at $2$ from the two objects shifted by
$[-1]$. The vanishing in the other direction follows from the degrees.

\par
\subsection*{The two remaining pairs and the last module}
On vertices $1,3,4,5$, the result is
\[
 C_4=\begin{pmatrix}95&36&18&18\\36&19&8&8\\18&8&5&4\\18&8&4&5\end{pmatrix},
 \qquad
 \begin{array}{c|ccc}
 &\text{vector}&\text{head}&\text{socle}\\\hline
 T&2100&1&3\\Y&4101&5&1,1\\Y'&4110&4&1,1
 \end{array}.
\]
Apply $L_{\{1,3\}}$ with minimal left approximations to $4P_4+4P_5$
and $P_4+P_5$, respectively. The images of $Y,Y'$ are the simples
at $5,4$, again with the shift $[-1]$. Remove that
pair, using again the vanishing of morphisms between distinct objects in nonpositive
degrees. The module $T$ was supported entirely at the vertices being mutated,
so it is sent to $t[-1]$. In fact the only nonzero terms of its
Hom-complexes occur in degree $1$, on the original $P_1,P_3$.
The action there is by the components in degree $-1$ of chain maps.

On the two remaining vertices $1,3$ the Cartan matrix is
$\left(\begin{smallmatrix}95&8\\8&5\end{smallmatrix}\right)$.
Set $x=\radm t$. Calculating the action gives
\[
 \begin{array}{c|ccc}
 &\text{vector}&\text{head}&\text{socle}\\\hline
 t&21&1&3\\ x&11&1&3
 \end{array},
 \qquad
 \begin{aligned}
  \dim\End(t)&=\dim\End(x)=1,\\
  \Hom(t,x)&=0,\qquad \dim\Hom(\Omega t,x)=1 .
 \end{aligned}
\]
Here solve the module homomorphism equations using the above
components of the chain maps. To obtain $\Omega t$ take the kernel
of $P_1\to t$ given by a lift of a generator of the head. Restriction
from $\Hom(P_1,x)$ to $\Hom(\Omega t,x)$ is injective since
$\Hom(t,x)=0$, and both spaces have dimension $1$. Hence
$\Ext^1(t,x)=0$.

It follows that
\[
                         \boxed{\{t[-1],\,x\}}
\]
is a simple-minded collection. For maps from $t[-1]$ to $x$ in
nonpositive degrees it suffices to check the two vanishings just proved.
For maps in the other direction the vanishings follow from the degrees.
Both endomorphism rings are $k$. For generation,
the inclusion $x\hookrightarrow t$ gives the simple at $1$ as
cokernel. The projection of $x$ onto that simple has the simple
at $3$ as kernel. Thus both simples belong to the thick subcategory generated by $t[-1]$ and $x$.

\subsection*{Lifting and the outer action}
Lift through the shifted pair $5,4$, undo the last left mutation, lift
through the unshifted vertex $2$, and undo the right mutation and the
change of the five summands. Lift through the two shifted simples corresponding to degree $495$, and undo
the mutations on seven vertices. This completes the five specified objects
there. Lift through the unshifted simples $3,4$ omitted on the nine vertices.
Undo the mutation on nine vertices and the tilting equivalence,
then apply the inverse duality and lift successively through
$3,4$ shifted by $[1]$, the unshifted $5,7$, and $k$. This
completes $k$ and the five two-term objects.

\par
Now undo the common shift $[-1]$, then take right tilts first at
$T_2[1]$ and then at $k[1]$, where $T_2$ denotes the complex of
dimensions $405,449$ preceding Proposition~\ref{spthree:onan}. Undo the earlier
common shift $[-2]$ and take right
tilts at $k[2]$ and $k[1]$, in this order. For each tilt at a single
simple object $B$ the triangle preceding Proposition~\ref{spthree:onan}
after shifting by $[1]$ gives the right approximation for the inverse tilt at $B[1]$,
by Koenig and Yang~\cite[Definition~7.5, Proposition~7.6(a) and Theorem~7.12]{KY14}. Finally take left tilts at the two objects for degree $342$
three times, at the four objects for degrees $342,495$ once and at all five
objects for the nontrivial modules once. These undo the respective shifts by $[-1]$.
At each such step the maps of degree $1$ which could change any
of the other specified objects vanish by the strict degree bounds
preceding Proposition~\ref{spthree:onan}. For clarity, let $I$ be the set being
tilted and $S$ one of the other specified simples. The vanishing of
$\Ext^1(S,S_i)$ for $i\in I$ means that the head of $\radm P(S)$
is supported outside $I$, where $P(S)$ is the projective cover.
For $i\in I$ every map $P_i\to P(S)$ lifts through the projective cover
of $\radm P(S)$, a sum of projectives outside $I$. By minimality
$P(S)$ cannot occur in the target $B_i$ of a minimal left approximation. Evaluation
on the mutated projectives therefore leaves $S$ simple in degree
$0$. For $i\in I$ the evaluation on $S_i$ has its sole
nonzero cohomology in degree $1$, of dimension $1$ at $i$.
Thus $S_i[1]$ is the corresponding simple of the new heart.
This proves the assertion in the full heart.

The outer action preserves all chosen subsets. Its permutation
$(3\,4)(8\,12)(9\,11)(13\,14)$ on the original simple modules of the normaliser induces
$(3\,4)(6\,7)(8\,9)$ on the nine summands. The latter follows by
applying the permutation to their classes in the Grothendieck group of projectives.
The proof by differentiation of the orbit map in Section~\ref{sec:tests} requires only
the vanishing of morphisms to the shift $[1]$, so it applies to each
two-term presilting complex, including $W$. Thus the generator with
five summands has permutation $(4\,5)$. The last two vertices are fixed.
The module $t$ is invariant and the radical construction is
intrinsic. Uniqueness in the reductions and functoriality of the
inverse tilts give an invariant full heart. By
Koenig and Yang~\cite[Theorem~6.1]{KY14}
it corresponds to a silting complex. This complex is tilting by symmetry.

Compose the stable equivalence of Appendix~\ref{app:onan} with the
stable equivalence induced by the standard derived equivalence for
the tilting complex. The latter is of Morita type by~\cite[p.~66]{ar14127301},
so their composite is also of Morita type. Its values on the six simples are
isomorphic in the stable category to the modules corresponding to the simple objects $X_S$ in the new heart, and the inverse
has the reverse correspondence. Both algebras have split semisimple
quotients and no nonzero semisimple direct summands, since the blocks
are indecomposable of positive defect and the new algebra is obtained by a
derived equivalence. After removing the direct summands which are projective as bimodules, the
images in both directions are indecomposable by
Hu and Xi~\cite[Lemma~3.1(5),(6)]{ar14127301}, hence simple by Krull--Schmidt. Taking the
complementary idempotents gives by~\cite[Lemma~3.4]{ar14127301} a stable equivalence of Morita type of the two
corner algebras. Each has eight simple modules. The global Cartan matrix
is the Gram matrix for columns $10,11,12,14,15,16,17,19$ of the
full $3$-modular decomposition matrix in the order of the GAP Character Table
Library~\cite{CTblLib}. Its determinant is $4572$. The stable Grothendieck
group of either symmetric corner algebra is the cokernel of its Cartan
matrix, so the two absolute determinants agree. The local Cartan
matrix is positive definite, being a principal submatrix of a
matrix integrally congruent to the normaliser's block Cartan matrix.
\end{proof}

The construction above gives the first derived equivalence. The calculations for the other eight projectives are in Appendices~\ref{app:onsoc}--\ref{app:onlast}. For invariance of the resulting equivalence see Proposition~\ref{spthree:onan}.
\par\endgroup

\clearpage\section{\texorpdfstring{The two simple socles of dimension $7238$}{The two simple socles of dimension 7238}}\label{app:onsoc}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
Let $G=\mathrm{O'N}$, let $U$ be its $154$-dimensional simple
over $\mathbb{F}_3$, and take the two simple modules $V,V^\sigma$
of degree $342$ in the ATLAS~\cite[O'Nan, representations in characteristic $3$]{AtlasRep}, with $V=342a$ and $\sigma(c)=c^3$
on $\mathbb{F}_9$. Extend scalars to $k=\overline{\mathbb{F}}_3$.
Number the Brauer characters as in the GAP Character Table Library~\cite{CTblLib}.
The module $M=U\otimes V$ has dimension $52\,668$. Represent each tensor by a matrix of size $154$ by
$342$. For the ATLAS matrices $a_g,b_g$ on $U,V$ its right action is
\[
 X\cdot g=a_g^{\mathrm{t}}Xb_g .
\]
For $M^\sigma$ cube the entries of $b_g$.

\textbf{Theorem.}
Let $U,V$ be the ATLAS simple $k\mathrm{O'N}$-modules $154,342a$,
respectively, let $M=U\otimes V$ and let $\sigma$ act by cubing the
matrix entries. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The head and the socle of $M$ are the two distinct simple modules
of degree $7238$, numbered $11,12$ in some order.
\item The head of $M^\sigma$ is isomorphic to the socle of $M$ and
its socle to the head of $M$.
\end{enumerate}

\textbf{Proof.}
Let $R=kG$ and $N=D\rtimes E=\Norm_G(D)$ with $|D|=81$ and $|E|=320$.
To specify the subgroups, use the two generators of the sixth maximal
subgroup in the ATLAS, obtained from the standard generators $a,b$
of $G$ by the straight-line program in the ATLAS~\cite[O'Nan, maximal subgroup $6$]{AtlasRep}. Write $1,2$ for the two
subgroup generators in words and $-i$ for the inverse of $i$. Use
the following two words for $E$ and the next four for $D$.
\[
\begin{array}{r@{\quad}l}
 E&(1,1,-2,1,-2,-1,2,-1,2,-1,-2),\\
  &(1,2,1,1,-2,-1,-2,-1,2,1,2,-1),\\
 D&(1,1,-2,-1,-2,-1,2,-1,-2,-1,2,1),\\
  &(1,2,1,-2,1,-2,1,-2,1,-2),\\
  &(1,2,1,-2,1,-2,1,2,1,2),\\
  &(-1,2,2,1,2,2).
\end{array}
\]
In the permutation representation of degree $122760$ these groups
have orders $320$ and $81$, the latter elementary abelian and normal
in $N$, and the first generator of $D$ has an $E$-orbit of size $80$.
Set $s=|E|^{-1}\sum_{g\in E}g$. Decompose the product of Brauer
characters $154\cdot342a$ on the $3$-regular classes. For the dimensions of the fixed
spaces restrict each constituent by the class fusion from the table
$\mathrm{ONN3}$ to $\mathrm{ON}$ and take the multiplicity of the
trivial character of $E$, numbered $2$ locally.
\[
\begin{array}{c|rrrrrr}
 \text{index }i\text{ of }S_i&1&2&10&11&12&14\\\hline
 \text{degree}&1&154&6138&7238&7238&25606\\
 \text{multiplicity}&2&2&2&1&1&1\\
 \dim \Cent_{S_i}(E)&1&0&22&22&22&80
\end{array}
\]
Write $n=\sum_{d\in D}d$. On $Ms$ take the following nine operators
in order, first $sns$ and then $sws$ for
\[
 w=a,\ b,\ ab,\ ba,\ ab^2,\ bab^2,\ abab^2,\ bab^2aba .
\]
Here $sns=s-sds$ for any $1\ne d\in D$ by the orbit of size $80$.
To compute on $Ms=\operatorname{Hom}_E(U^*,V)$, decompose $U^*,V$
over $E$ into copies of simple modules in common bases. A basis of
$Ms$ consists of the identity maps between pairs of isomorphic
copies, extended by zero. After applying $w$, averaging over $E$
kills the components between nonisomorphic simples and replaces
each remaining block by the identity matrix times the trace of the
block divided by its size. The simple degrees $1,2,4,5,8$ are prime to $3$.
For each irreducible Brauer character $\varphi$ of $\mathrm{ONN3}$,
the table in~\cite{CTblLib} gives $\varphi(g^9)=\varphi(g)$ for every
$3$-regular $g$. Thus $\mathbb{F}_9$ is a splitting field for $E$ and
the calculation gives nine matrices of size $170$ over $\mathbb{F}_9$.

Restriction to the unital subalgebra of $sRs$ generated by the
nine elements gives five distinct absolutely simple factors with dimension and
multiplicity $(1,2),(22,1),(22,1),(22,2),(80,1)$. For instance, take a composition series over $\mathbb{F}_9$ for the nine matrices. On the five pairwise nonisomorphic factors one can check absolute irreducibility by forming the algebra generated on their direct sum. Starting with the identity, close the span under multiplication by the nine matrices. The dimension is $7853=1+3\cdot22^2+80^2$, so this algebra is the full product of the matrix algebras.
The functor $(-)s$ is exact and sends the simples with nonzero
image under $(-)s$ to distinct simples of $sRs$. By the table the length
over $sRs$ is $7$, equal to the length on restriction. Thus all
five simples stay irreducible and distinct. The two factors of degree
$22$ and multiplicity $1$ are the images of the simple modules of degree $7238$ under $(-)s$.

Let $z=\mathrm{Z}(9)$ be the GAP generator, with $z^2=z+1$. Take the two
linear combinations of the nine operators with coefficients given by
\[
\begin{pmatrix}
 z^7&z&1&z^3&z^5&z^7&z^2&z^2&z^2\\
 z&z^4&z^6&z&0&0&z^7&z&z^3
\end{pmatrix}.
\]
After subtracting $z^3$ times the identity, each operator
has nullity $1$ on one of the two factors of degree $22$
and multiplicity $1$, and nullity $0$ on each of the other four factors. The selected factors are
different for the two linear combinations.
For each of these two operators the left and right eigenspaces for $z^3$ on $Ms$ pair
nontrivially, so its generalised eigenspace is precisely a line.
Take the idempotent in $sRs$ projecting onto this generalised eigenspace, using the Chinese
remainder theorem applied to the minimal polynomial there. In a
decomposition into orthogonal primitive idempotents exactly one
summand acts nontrivially on $Ms$, since the rank is $1$. This
summand corresponds to the selected simple by exactness and the nullities.
Denote the resulting primitive idempotents by $p_1,p_2$, respectively.
They are primitive also in $R$, since $p_iRp_i=p_i(sRs)p_i$.
The lines $Mp_i$ can therefore be found by taking the left nullspaces
of the two matrices after subtracting $z^3$ times the identity.

\par
Starting with each line $Mp_i$, successively adjoin its images under
the nine matrices until the span stops increasing. For the dual use
the right nullspaces and the transposed actions. This gives
\[
\begin{array}{c|rr}
  &\text{dimension of the span in }Ms&\text{dimension of the span in }(Ms)^*\\\hline
 p_1&170&22\\
 p_2&22&170
\end{array}
\]
For $0\ne v_1\in Mp_1$ it follows that $(M/v_1R)s=0$.
The table shows that the only possible composition factor in this
quotient is $U$. But $\operatorname{Hom}_G(M,U)=0$ by the
isomorphism $\operatorname{Hom}_G(U\otimes V,U)\simeq\operatorname{Hom}_G(V,U^*\otimes U)$. Indeed $U^*\simeq U$, and $V$ is absent even as a
composition factor of $U\otimes U$. The sum of the Brauer characters of the composition factors of $U\otimes U$
is $1+495a+495b+5643+6138+10944$. A nonzero quotient has a
simple quotient, so $v_1R=M$. Consequently $M$ is a quotient
of $p_1R$ and has simple head corresponding to $p_1$.

Apply the second column to the left $R$-module $M^*$. Here the only
possible missing simple is the dual of $U$, excluded since
$\operatorname{Hom}_G(U,M)\simeq\operatorname{Hom}_G(U^*\otimes U,V)=0$.
The dual is therefore cyclic from the line of $p_2$, giving
$\soc M$ equal to the simple corresponding to $p_2$. This simple
occurs only once, and its $p_2$-image is one-dimensional.
Hence the entire line $Mp_2$ belongs to $\soc M$, and any of
its nonzero vectors generates that socle over $G$. Undoing the
changes of basis in the decompositions over $E$ gives a rectangular matrix in the original coordinates, determined up to a nonzero scalar.
The Frobenius automorphism on the coefficients exchanges the two $7238$ Brauer
characters. Cubing the entries of the generator therefore gives a generator of
the other socle.\hfill$\square$

\textbf{A $kN$-submodule of dimension $80$.}
Let $v$ be either generator. Its $81$ translates by
$D$ have rank $80$, and their sum is $0$. As $v$ is fixed
by $E$, there is an epimorphism of $kN$-modules
\[
  P_N(k)=\operatorname{Ind}_E^N k\simeq kD\longrightarrow v kN,
                  \qquad 1\longmapsto v ,
\]
where $E$ acts on $kD$ by conjugation.
The rank calculation shows that the kernel is precisely the
socle $k\,n$. In particular the restrictions to $N$ of both simple modules contain the
explicit submodule $kD/k n=\Omega_N^{-1} k$.
For every plane $Q<D$, the vector $\sum_{q\in Q}vq$ is
nonzero since its coefficient vector is not constant on $D$.
This vector is fixed by $Q\rtimes \Norm_E(Q)$. It generates the
whole simple over $G$, which is therefore a quotient of
$k[(Q\rtimes \Norm_E(Q))\backslash G]$. Since $3\nmid7238$, a vertex
of this simple module is a Sylow $3$-subgroup of $G$, so it cannot be a direct
summand of a module induced from a plane.

\Needspace{12\baselineskip}
\textbf{The modules $M$ and $M^\sigma$.}
Both are bricks. If $S=\operatorname{hd}(M)$, then the surjection
$P_S\to M$ embeds $\operatorname{End}_G(M)$ in
$\operatorname{Hom}_G(P_S,M)$, a one-dimensional space. The same
argument bounds the dimensions of the Hom spaces between the two modules by $1$. In each direction
the quotient onto the head of the source followed by the embedding in the
socle of the target is nonzero. Both composites vanish since the socle
of each tensor lies in its radical. Thus
$\operatorname{End}_G(M\oplus M^\sigma)$ is the path
algebra of the oriented cycle of length $2$ modulo the ideal generated by the paths of length $2$.

\textbf{Sources of the matrices.} Use the original
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/ON/}{ATLAS representations
of degrees $122760,154,342$ (type $a$ in degree $342$) and the words for maximal subgroup $6$},
and the $3$-modular decomposition numbers of
Jansen and Wilson~\cite{JW98}
as given by the GAP Character Table Library~\cite{CTblLib} for $\mathrm{ON}$.
\par\endgroup

\clearpage\section{Restriction and the two-term complex for the socles}\label{app:onwong}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}

Let $D\in\operatorname{Syl}_3(G)$ for $G=\mathrm{O'N}$, and
write $N=\Norm_G(D)=D\rtimes E$, with $D=(C_3)^4$ and $|E|=320$.
Use $k=\overline{\mathbb{F}}_3$. Let $S$ denote the
simple socle in the tensor product $154\otimes342a$.
The two factors are the ATLAS modules of Appendix~\ref{app:onsoc}. The Frobenius conjugate $S^\sigma$ is the second
simple module of dimension $7238$. By Appendix~\ref{app:onsoc} their Brauer characters are numbered $11,12$, in some order.

\textbf{Restriction to the normaliser.}
Use the ordering of the Brauer characters of $\mathrm{ONN3}$
specified by the traces in Appendix~\ref{app:onan}, \S1. Let $T_i$ be the $i$-th
simple module, inflated from $E$, and $P_i$ its projective cover.
There is a decomposition of $N$-modules
\[
 S|_N \simeq Z\oplus P_5\oplus 2P_7\oplus P_8\oplus P_9
             \oplus P_{11}\oplus P_{12}\oplus 3P_{13}\oplus3P_{14}
\]
with $\dim Z=596$ and no projective summand in $Z$. The restriction
of $S^\sigma$ is obtained by cubing the matrix entries. The two
global Brauer characters agree on the $3$-regular classes of $N$.
The multiplicities of $T_1,\ldots,T_{14}$ in $Z$ are
\[
(4,0,3,3,5,10,8,10,8,12,8,10,15,15).
\]
Its radical layers have dimensions $18,53,105,134,134,99,43,10$.
Its head is $T_1\oplus T_6\oplus T_{10}\oplus T_{13}$, and its
socle is $T_1\oplus T_6\oplus T_{10}\oplus T_{14}$.

\textbf{Calculation over the group algebra of $D$.}
Realise $S$ inside the space of $154\times342$ matrices using
the generator of Appendix~\ref{app:onsoc}. Set $R=kD$. Use the $224$
coordinate functions $\ell_j$ on the upper left $16\times14$
submatrix. The maps
\[
 \Phi_j(v)=\sum_{d\in D}\ell_j(vd^{-1})d
\]
are right $R$-linear. Use the first $240$ words in $ab,ab^2,ab^3$
in order of increasing length and lexicographically within each
length, starting with the empty word. Evaluate the maps on the
corresponding translates $v_i$ of the generator of the socle to form a
$240\times224$ matrix $A$ over $R$. Its $k$-linear image has dimension at
most $7238$, since the evaluation factors through $S|_D$.

For the four generators $d_i$ of $D$ write $x_i=d_i-1$. Then
$R=k[x_1,x_2,x_3,x_4]/(x_1^3,x_2^3,x_3^3,x_4^3)$.
The matrix obtained by applying the augmentation to $A$ has rank $82$. Choose a nonsingular
submatrix of order $82$. The corresponding square block $A_{11}$ over
$R$ is invertible since its augmentation is invertible.
Block elimination splits off $R^{82}$. Its remaining block
$A_{22}-A_{21}A_{11}^{-1}A_{12}$ has entries in the augmentation
ideal. Multiply the images of the remaining $158$ basis vectors by the
$81$ monomials $x^\alpha$, $0\le\alpha_i\le2$. For each of the $142$ columns take the coefficients
of the $18$ largest monomials in graded lexicographic order with
$x_1>x_2>x_3>x_4$. The resulting matrix has rank $596$. Since
$82\cdot81+596=7238$, the
chosen translates generate $S$ over $R$, and $\Phi$ embeds
it. The remaining summand is killed by the norm
$n_D=x_1^2x_2^2x_3^2x_4^2$.

The products of the $82$ corresponding translates with $n_D$ are a basis of $S n_D$.
Choose lifts of a basis of $S n_D$ and let $t$ be the corresponding
linear section of multiplication by $n_D$. Average
$t\colon S n_D\to S$ over $E$. As $n_D$ is invariant under $E$,
the average still satisfies $t(b)n_D=b$. The $D$-translates of
the new lifts generate a copy of $\operatorname{Ind}_E^N(S n_D)$.
Indeed multiplication by $n_D$ on this induced module has image
its socle, on which the map to $S$ is injective.
This projective submodule splits. Eliminating the corresponding invertible submatrix
gives $Z$ as a quotient with its $N$-action. The multiplicities
of the projectives in the decomposition of $S|_N$ follow from the
Brauer character of $S n_D$ on $E$. For the action on the quotient
use the same elimination on the images of $v_i$ and $v_i g$ for
each generator $g$ of $E$. If a basis vector is a combination of
$v_i r$ with $r\in R$, then use $(v_i r)g=(v_i g)(g^{-1}rg)$ before
passing to the quotient. Multiplication by $1+x_i$ gives the
actions of the generators of $D$. The common kernel of the four $x_i$ gives the socle
of $Z$, and successive sums of their images give the radical series
since $\operatorname{rad}(kN)=(\operatorname{rad} R)kN$.

\textbf{The Green correspondent.}
The algebra $\operatorname{End}_{kN}(Z)$ has dimension $21$,
with radical of dimension $20$ and residue field $k$.
Indeed, let $H$ be an $E$-invariant lift into $Z$ of its
$18$-dimensional head. Its four simple summands give
$\dim\operatorname{Hom}_{kE}(H,Z)=4+10+12+15=41$.
The $81$ monomials $x^\alpha$ applied to a basis of $H$
span $Z$ with $1458-596=862$ linear relations. An $E$-map from $H$
to $Z$ extends to an endomorphism precisely when its induced map on
$H\otimes kD$ kills all those relations. The resulting kernel
has dimension $21$. On the four summands of the head in the given order its image
consists of the scalar tuples $(a,a,a,a)$. Indeed, composing a basis
of the kernel with the projection to the head gives rank $1$, and
the identity satisfies all the relations. Each of
the $21$ resulting maps commutes with the four generators of $D$ and
the two generators of $E$. Endomorphisms vanishing on the head lower
the radical filtration, so their ideal
is nilpotent. These linear calculations commute with field extension,
proving absolute indecomposability. The vertex of $S$ is a Sylow
$3$-subgroup of $G$. Indeed if the identity of $S$ were a relative trace from
a proper subgroup of $D$, then taking matrix traces would contradict
$3\nmid7238$. Its unique nonprojective direct summand $Z$ on restriction to $N$ is therefore
its Green correspondent.

\textbf{Two nonisomorphic sources at the Sylow subgroup.}
In fact $W=Z|_D$ stays absolutely indecomposable. Since $3\nmid|N:D|$,
$Z$ is a summand of $\operatorname{Ind}_D^N W$, thus of
$\operatorname{Ind}_D^N U$ for an indecomposable summand $U$ of $W$.
As $D\triangleleft N$, the latter module restricts to a direct sum of
conjugates of $U$. Every indecomposable summand of $W$ consequently
has radical layers of the same dimensions. Their number divides both
$18$ and $53$, the dimensions of the first two radical layers over $kD$. Thus $W$
is indecomposable, also after scalar extension by the same argument.
It is a source of both $Z$ and $S$ at $D$.

The sources $W,W^\sigma$ are nonisomorphic over $k$. If they were
isomorphic as $D$-modules, then $\operatorname{Hom}_{kD}(W,W^\sigma)$ modulo
its radical would have dimension $1$. The complement acts on that
quotient by a linear character. By Maschke's theorem the quotient lifts to an $E$-invariant line
and every nonzero lift on that line is an isomorphism. Thus $Z^\sigma$
would be isomorphic to $Z$ twisted by a linear character of $E$.
Both heads have the single linear constituent $T_1$, forcing the
twist to be trivial. But cubing the coefficients sends $T_{13}$ to
$T_{14}$ and fixes the other three head constituents, by the Brauer
table. Since both sources extend to $N$, each is invariant
under $N$-conjugacy.

The pair also satisfies $\dim\underline{\operatorname{End}}_N(Z)=1$
and $\underline{\operatorname{Hom}}_N(Z,Z^\sigma)=0$.
The spaces $\operatorname{End}_N(Z)$ and $\operatorname{Hom}_N(Z,Z^\sigma)$ both have dimension $21$ by the same
calculation with the relations among the generators in $H$. For target
$Z'$ use its $E$-invariant lift $H'$ of the head.
Every map through a projective factors through the cover
$\operatorname{Ind}_E^N H'\to Z'$. By coinduction, the resulting maps
are the relative traces of maps $h\colon Z\to H'\hookrightarrow Z'$
with $E$-linear first arrow. Explicitly take a basis of the latter
space $\operatorname{Hom}_E(Z,H')$ and form the matrices of
\[
 z\longmapsto\sum_{d\in D}h(zd^{-1})d .
\]
Their restrictions to $H$ determine them since $H$ generates $Z$.
The dimensions of their spans are $20$ for $Z'=Z$ and $21$ for
$Z'=Z^\sigma$. Frobenius gives the other two
spaces of homomorphisms. In the above numbering $k=T_2$. It is
absent from $Z$, so $\operatorname{Hom}_N(k,Z)$ and
$\operatorname{Hom}_N(Z,k)$ both vanish. The nontrivial one-dimensional
simple $T_1$ occurs once in the head and socle, giving a one-dimensional space of stable
homomorphisms in each direction between $T_1$ and $Z$. Indeed, on $P_1$ the
norm $n_D$ has image the socle and kernel the radical. Since it
kills $Z$, both types of composition through $P_1$ vanish.

\textbf{Restriction to the centraliser of a plane.}
Let $Q$ be one of the ten planes of Appendix~\ref{app:onan}, \S1.
For instance, in the ordered generators of $D$ of Appendix~\ref{app:onsoc} take exponent
vectors $(2,1,2,2)$ and $(2,0,2,1)$. Write $\Cent_G(Q)=Q\times \mathfrak{A}_6$ and
$D=Q\times V$ with $V\in\operatorname{Syl}_3(\mathfrak{A}_6)$.
For each simple $k\mathfrak{A}_6$-module with label $j\in\{1,3a,3b,4,9\}$, let $e_j$
denote a corresponding primitive idempotent. The table gives
the dimension of $S e_j$, the multiplicity of $kQ$ as a summand of
$(S e_j)|_Q$ and the dimension left after removing those summands.
\[
\begin{array}{c|rrrrr}
j&1&3a&3b&4&9\\\hline
\dim S e_j&532&369&369&718&180\\
\dim (S n_Q)e_j&58&41&41&78&20\\
\dim (S e_j)_{\mathrm{pf}}&10&0&0&16&0
\end{array}
\]
Here $n_Q=\sum_{q\in Q}q$.
For the first dimension restrict either Brauer character of degree $7238$
to $\mathfrak{A}_6$ using the fusion through the fifth maximal subgroup
$\mathrm{ONM5}$ in the GAP Character Table Library~\cite{CTblLib}. Both restrictions give the same multiplicities.
To compute the multiplicity of $kQ$, take the $240$ translates above
and the nine cosets in $D/Q$. Sum the $Q$-translates in each coset.
These vectors span $S n_Q$. On $Z$ the product of $(q_i-1)^2$
for the two indicated generators $q_i$ of $Q$ has rank $58$. Thus
$\dim S n_Q=9\cdot82+58=796$. Take a basis of the span by Gaussian
elimination in the tensor coordinates and evaluate the action of the two
generators of $\mathfrak{A}_6$ on that basis. The resulting Brauer character
on the classes of orders $1,2,4,5,5$ is $(796,-4,4,1,1)$.
As $e_j$ commutes with $Q$, this gives the multiplicity of $kQ$ in
$(S e_j)|_Q$. Indeed, the rank of $n_Q$ counts the free summands since a homomorphism from $kQ$ nonzero on its socle $kn_Q$ is injective and splits. Subtract nine times this multiplicity to obtain $\dim(S e_j)_{\mathrm{pf}}$.

\textbf{The image under the local complex.}
Use the complex of Appendix~\ref{app:onan}, \S\S2--3, with restriction
in degree $0$. The primitive idempotents in degree $-2$ correspond to
$3a,3b$ in the preceding table and those in degree $-1$ to
$3a,3b,4$. Each indecomposable projective right $k\Norm_{\mathfrak{A}_6}(V)$-module in these terms restricts to $kV$ on $V$. Thus
each summand isomorphic to $kQ$ gives a copy of $kD$ after tensoring with the
projective right module. After induction the restriction to $D$ is a sum of
conjugates of these projectives, so the induced module is projective
since $|N:D|$ is invertible. In particular the whole term in degree
$-2$ is projective. The subcomplex in degrees $-1,0$ has perfect
quotient. In that subcomplex restrict the source to a complement of
its projective summands and project the target onto $Z$. The first
operation has perfect quotient and the second has perfect kernel.
This leaves a source of dimension $10\cdot9\cdot16=1440$.

Let $K_0=\Norm_E(Q)$, of order $32$. The group $K_0$ normalises
the derived subgroup $\mathfrak{A}_6$ of $\Cent_G(Q)$ and its intersection $V$
with $D$. Moreover $E\cap \Cent_N(Q)$ complements $D$ in
$Q\times \Norm_{\mathfrak{A}_6}(V)$. It projects trivially to $Q$ and is
therefore $K_0\cap \mathfrak{A}_6$, a cyclic complement of $V$ in $\Norm_{\mathfrak{A}_6}(V)$.
Let $q_4$ be the idempotent for the character of order $2$ of
$K_0\cap \mathfrak{A}_6$. Take $e_4$ fixed by $K_0$
with $q_4e_4=e_4q_4=e_4$. Use the construction by averaging
and taking the $729$th power in the calculation of the local
maps preceding Proposition~\ref{spthree:onan}. This gives
rank $1$ on the simple of degree $4$, rank $0$ on all other
simples and nonzero image in the space of $V$-coinvariants
of the simple of degree $4$.
This choice gives the summand of the first projective cover for the simple of dimension $4$
with its required action. Indeed multiplication on
$k\mathfrak{A}_6e_4\otimes q_4k[V\rtimes(K_0\cap \mathfrak{A}_6)]$ is equivariant
for conjugation by $K_0$. The action of $K_0\cap \mathfrak{A}_6$ agrees with
the diagonal action. To realise this summand in the equivariant
cover, lift the multiplication map through the cover and average
the lift over $K_0$. On restriction to the two groups acting on
the left and the right, the lift is an isomorphism on the
corresponding simple head by the calculation on $V$-coinvariants in
Appendix~\ref{app:onan}, \S2. Thus it is a split injection,
since both modules are projective on restriction and one can
average a retraction. For this choice the last map sends
$w\otimes q_4v$ to $wv$ for $w\in S e_4$, $v\in V$. Conjugation by
$K_0$ permutes the $v$ and fixes $q_4$, so the action on the copy at
$v=1$ is the given action on $S e_4$. Compute this space by applying
$e_4$ in the tensor coordinates to a spanning set of $S$. Choose
a $K_0$-invariant complement to a sum of $78$ copies of $kQ$. Start with a
$Q$-linear projection onto a complement of the projective summands. Average
it over the stabiliser and raise it to $729$. Modulo the radical of
$\operatorname{End}_{kQ}(S e_4)$, each conjugate has the same
central idempotent, $0$ on the projective summands and $1$ on all the
other indecomposable summands, since conjugation preserves projectivity. The average
therefore has only eigenvalues $0,1$. Since $729\ge718$ is a
power of $3$, this gives an idempotent with the required image.
Let $L$ be the resulting $16$-dimensional $Q\rtimes K_0$-module, and
let $\pi\colon S|_N\to Z$ be the quotient. By the formula for the
local map, the remaining differential is
\[
 d\colon \operatorname{Ind}_{Q\rtimes K_0}^{N} L\longrightarrow Z,
 \qquad w\otimes g\longmapsto \pi(w)g .
\]
Thus for a basis of $L$ take the images under $\pi$, then the
nine translates by $V$ and the translates by representatives of the
ten right cosets of $\Norm_N(Q)$ in $N$.

The rank of $d$ can depend on the lifts and complements.
One choice over $\mathbb{F}_9$ gives rank $139$ on the
$144$-dimensional summand for one plane and $537$ on all ten.
The matrix of size $1440\times596$ intertwines the two normaliser generators
and the four generators of $D$. The cohomology dimensions are $903$ in
degree $-1$ and $59$ in degree $0$. On restricting the two generators
of $E$ to the kernel and passing to the cokernel, the multiplicities
at $T_3,T_4$ are $(7,7)$ and $(0,0)$ respectively. In the Cartan
matrix the principal submatrix for $3,4$ is
$\left(\begin{smallmatrix}3&2\\2&3\end{smallmatrix}\right)$. Thus
the unique combination of $[P_3],[P_4]$ changing the pair of alternating sums of these multiplicities from
$(-7,-7)$ to $(1,0)$ is $2[P_3]+[P_4]$. Cubing the coefficients
interchanges $T_3,T_4$.

To obtain a module representing the image in the singularity category, first compute the common kernel of $q-1$ on
$\ker d$ for the four generators $q$ of $D$. It has dimension $26$.
This is the socle, isomorphic to $T_8\oplus T_{12}\oplus T_{13}\oplus T_{14}$. Let $I$ be its injective
hull, of dimension $26\cdot81$. Extend the embedding of the socle
to a map $h$ from the whole source of $d$ into $I$. It is injective
on $\ker d$ since it is so on its socle. The map $(h,-d)$ into
$I\oplus Z$ is therefore injective. Its cokernel represents the same
object of the singularity category, since projection to the complex with differential $-d$
has perfect kernel. On $I$ $n_D$ has image the socle, which
is contained in the image of $(h,-d)$, and it kills $Z$. Thus the
cokernel has no projective summand. Its dimension is
$26\cdot81+596-1440=1262$. To compute the two matrices use the
induced module from the socle over $E$ for $I$. An $E$-linear
retraction onto the socle gives $h$ by coinduction. Compute both
generator actions on the quotient by the image of $(h,-d)$.

In computing this module one need not arrange that $d$ have
rank $537$. For example, taking as initial lifts the translates
corresponding to a basis of the row space of the matrix obtained by applying the augmentation to $A$
also gives ranks $139,542$ and cohomology dimensions $898,54$.
Here keep $e_4$ fixed. In both calculations the kernel has the
same socle up to isomorphism. Indeed, the projections along the
projective summands give maps between the two sources and between
the two targets. These maps are isomorphisms in the stable category, hence isomorphisms of modules
by the absence of projective summands. Indeed, $n_D$ annihilates both sources since $n_Q$ annihilates the respective modules $L$, and $n_D$ also annihilates both targets. Under these isomorphisms
the maps $d$ agree modulo maps through projectives,
since both are obtained by restricting and projecting the same
differential. A map through a projective vanishes on the socle
of the source, as the socle of a projective is its image under
$n_D$ and $Z n_D=0$. Thus the restrictions to the socle agree.
The two cokernels of $(h,-d)$ are isomorphic by Krull--Schmidt,
since they represent the same object of the singularity category and neither has a
projective summand.

\textbf{A necessary condition on further corrections.}
Here $e_3,e_4$ denote primitive idempotents in $kE$ corresponding to
$T_3,T_4$, respectively. Set $e=e_3+e_4$ and $C=e(kN)e$.
For the complex $Y$ with differential $d$, exactness of restriction
to the idempotent gives $Ye\simeq K[1]$, where
$K=\mathrm{H}^{-1}(Y)e$ has dimension $14$.
As above, $n_D$ annihilates the term in degree $-1$, since for each plane
it is induced from a $Q$-module with zero $Q$-norm.
Thus $K$ is killed by both $e_3 n_D$ and $e_4 n_D$.
Each element is nonzero by the coset basis of $kN$ over $kD$,
and acts nontrivially on the corresponding indecomposable projective $C$-module.
Consequently $K$ has no projective $C$-summand.

Suppose a derived equivalence inducing the given stable equivalence
sends the projective covers of the two global simples of degree
$7238$ to $P_3,P_4$ in degree $0$, in either order. This hypothesis is not used
in Appendix~\ref{app:oneight}. Taking Hom from the
two projectives to the image of $S$ in all degrees shows that its
restriction at $e$ would be a one-dimensional simple $C$-module
$L_i$ in degree $0$.

Consider corrections given by maps in either direction between
successive objects, with cones in the thick subcategory generated
by $P_3,P_4$ and objects having neither $T_3$ nor $T_4$ in their
cohomology. The latter include $k$ and
the bounded complexes for $154$ and the two simple modules of dimension $342$. Indeed the
multiplicities of $T_3,T_4$ in the cohomology of $154$ are
$(0,0)$ in each of degrees $-4,-3,-2$. For $342a$ they are
$(0,0)$ in each of degrees $-10,-9,-8$. These follow by restricting
the generators of $E$ to the kernels and images and subtracting their
Brauer characters. They hold also for $342b$ by Frobenius.
Restriction sends the two projectives to projectives and the other
generators to zero. Hence these corrections preserve $K[1]$ in
the singularity category of $C$. If the corrections gave the image of $S$
under an equivalence as above, then $K\simeq\Omega_C L_i$ would hold in the stable category of $C$.
Each column of the Cartan matrix of $C$ sums to $5$. Thus $\Omega_C L_i$ has dimension $4$ and
has no projective summand by minimality of the cover. Krull--Schmidt
contradicts $\dim K=14$. Thus these particular corrections cannot
give the stated images of the projective covers.

\textbf{Sources.} Use the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/ON/}{ATLAS representations}
and the decomposition numbers of Jansen and Wilson~\cite{JW98}.
The differential is induced by the multiplication map for the first projective cover of Appendix~\ref{app:onan}, \S2, followed by projection onto $Z$.
\par\endgroup

\clearpage\section{\texorpdfstring{The two simple modules of degree $7238$}{The two simple modules of degree 7238}}\label{app:oneight}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\sg\relax\newcommand{\sg}{\mathrm{sg}}
\let\Db\relax\newcommand{\Db}{D^{\mathrm{b}}}
\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\add\relax\newcommand{\add}{\operatorname{add}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\newtheorem{Apponeighttheorem}{Theorem}
\newtheorem{Apponeightlemma}{Lemma}
\noindent
Let $B,A$ be basic algebras of the principal blocks of O'Nan and
of its Sylow normaliser, over $k=\overline{\mathbb{F}}_3$.
Use the specific stable equivalence $F$ from $B$ to $A$
induced by $X$ in Appendix~\ref{app:onan}, \S3.
For the simple modules use the dimensions of the corresponding
group modules, with letters to distinguish modules of the same dimension.
Use the same symbol for a module and its image
under the Morita equivalence with the basic algebra. Let $\alpha$ be an outer automorphism of $G=\mathrm{O'N}$ preserving the chosen Sylow $3$-subgroup and write $S,S^\alpha$ for the two simple modules of dimension $7238$.
Take $S$ to be the socle of $154\otimes342a$, as in Appendix~\ref{app:onsoc}.
Before passage to basic algebras let $u:L\to R$ be the differential
from dimension $1440$ to dimension $596$ in Appendix~\ref{app:onwong}.
Write $v:L\to I$ for the extension to $L$ of the inclusion of
$\operatorname{soc}(\ker u)$ in its injective hull.
By that appendix the cokernel $M$ of $(u,v)$ represents $F(S)$,
has dimension $1262$ and has no projective summand for either
choice of lifts. Indeed, changing $(v,-u)$ to $(u,v)$ just
permutes the summands and changes the sign on $R$.
The outer automorphism gives the representative for $S^\alpha$.

\begin{Apponeighttheorem}
Let $F$ be the stable equivalence induced by $X$ in Appendix~\ref{app:onan}, \S3.
Then there is a heart in $\Db(A)$ induced by a tilting complex
and invariant under the outer automorphism such that in the
stable category $F$ and its inverse pair the following simple
modules with simple objects of that heart.
\[
             1,\quad154,\quad342a,\quad342b,\quad495a,\quad495b,
             \quad S,\quad S^\alpha .
\]
The first six objects in $\Db(A)$ may be chosen as in the
\hyperref[app:onfirst]{theorem on the first six simple modules}.
The induced stable equivalence of Morita type between the
corner algebras for the complementary idempotents has six indecomposable projectives on
each side, with global and local Cartan matrices respectively
\[
 C_B=\begin{pmatrix}
48&20&2&2&22&12\\20&13&0&0&8&4\\2&0&3&2&3&1\\2&0&2&3&3&1\\22&8&3&3&15&6\\12&4&1&1&6&5
\end{pmatrix},\qquad
 C_A=\begin{pmatrix}
10&6&6&21&26&22\\6&9&8&22&30&19\\6&8&9&22&30&19\\21&22&22&67&88&60\\26&30&30&88&119&78\\22&19&19&60&78&62
\end{pmatrix}.
\]
Both determinants are $5436$.
\end{Apponeighttheorem}

The main problem is to compute the images of $S$ and $S^\alpha$ in the stable category \emph{after}
removing the first six simple modules. Restriction of an arbitrary representative
of an object of the singularity category to a corner algebra can change the answer. Construct
the tilting generator before restriction, choose module representatives
without projective summands and lift two successive projective covers
from successive corner algebras. On the eight remaining vertices then use
two left mutations and a tilting complex in degrees $0,1$.

\par
\subsection*{1. Conventions and two lifting rules}
In a basic algebra write $P_i$ for the indecomposable projective
with simple top $s_i$. A tilting generator $T=\bigoplus T_i$ defines the heart
by vanishing of $\Hom(T,-[n])$ for $n\ne0$.
Compute the module by precomposition on $\Hom(T,-)$.
All derived equivalences used here are standard. Write the classes of the summands of $T$ in the Grothendieck group of projectives
as rows of a matrix. For a complex with two terms subtract the
multiplicities in the adjacent degree from those in degree $0$.
Use degrees $-1,0$ for $L$ and $0,1$ for $R$. For a mutation
$L_I$ use a minimal left approximation on the complement, and
for $R_I$ a minimal right approximation. Thus the
simple modules with indices in $I$ are shifted by $[1]$ and $[-1]$, respectively.
As in Appendix~\ref{app:onfirst}, a module stays in degree $0$
under $L_I$ if its head has no simple indexed by $I$, and under
$R_I$ if its socle has no such simple.

\paragraph{Lifting within a derived category.}
Use Jin~\cite[Theorem~3.1 and Propositions~3.7 and~3.9(1)]{Jin23} as in the theorem on the first six simple modules.
Fix a subset of the simple modules. Restriction induces an equivalence
from the quotient of the derived category by the thick subcategory they generate to
the derived category of the corner algebra for the complementary idempotent.
The complementary projectives restrict to the projective
generators of that corner. This does not assert that the omitted
projectives restrict to zero. The objects killed by the quotient
are generated by the omitted \emph{simples}.
The collection in the quotient determines the full one uniquely when
the omitted objects are fixed. In particular it suffices
to check the shifts of the omitted simples and the generator
induced in the quotient. The same assertion applies to individual
shifts of the omitted simples once these objects occur together in a
simple-minded collection. Indeed, the thick subcategory they generate is unchanged,
and Proposition~3.7 gives both hypotheses of Theorem~3.1 for
this subset of the collection.

For instance, suppose that $I\cap J=\varnothing$. To lift $L_I$
with the simples indexed by $J$ omitted, perform
$L_{I\cup J}$, then $R_J$. The first approximations for $I$
use only the old projectives outside $I\cup J$ and hence agree
with those in the corner. The second mutation fixes all new
projectives indexed outside $J$ and cancels the shift $[1]$ on
the omitted simples. This mutation is sometimes postponed.
All statements here about shifts refer to the objects of the old
derived category which are simples of the new heart.

\paragraph{Lifting the correspondence between simple modules.}
Use the theorem of Appendix~\ref{app:lifting},
with the opposite algebras for left modules. Compare Hu and
Xi~\cite[Lemmas~3.1 and~3.4 and Propositions~4.1, 4.3 and~4.5]{ar14127301}.
Work with split basic symmetric algebras without simple
projectives. Indeed the initial blocks have positive defect. For each primitive idempotent $i$ of a basic algebra $C$ under consideration, $iCi$ contains a nonzero socle
element in its radical, since $iC$ has socle isomorphic to its head and is not simple. This property persists on passing to a corner algebra. Derived equivalences preserve symmetry and induce derived equivalences on the indecomposable factors, preserving the nonzero singularity category of each.

Suppose a stable equivalence of Morita type given by a bimodule with no direct summand projective as a bimodule and its
inverse pair the omitted simples. They induce stable equivalences
of Morita type between the corner algebras for the complementary idempotents. For a remaining
simple module with image $Y$ under this tensor functor, the new image is its restriction
to the complementary idempotent, up to projectives.
By Proposition~\ref{ap:lifting:prop:complete} a given
tilting generator of the corner can be lifted, with any chosen shift, so that
the omitted simple modules correspond to simple modules in
degree $0$. Any further pairs of simple modules corresponding on
the corners then correspond on the full algebras by
Section~\ref{ap:lifting:back}.

If the outer automorphism preserves the omitted objects as a set
and the collection on the corner, uniqueness in the derived
quotient argument above makes the full heart invariant.
This gives the action on its algebra up to inner automorphisms.

\paragraph{Compatibility of restriction with the maps.}
Use right modules. In this paragraph only, let $A,B$ be the source and target of the lifted
standard equivalence given by $X$, with complementary idempotents
$e,f$. The inverse sends $fB$ to the chosen tilting generator
lifted through $\operatorname{add}(eA)\simeq\operatorname{proj}(eAe)$.
Thus $eXf$ induces the specified equivalence of the corners,
including the action by precomposition on maps, by
Section~\ref{ap:lifting:same}.
By Lemma~\ref{ap:lifting:lem:roof} and the comparison of maps
following it, $X$ and $eXf$ may be represented in the singularity
categories by $M$ and $eMf$, respectively, for the same bimodule $M$.
Under this comparison the evaluation map in the derived category is given by multiplication
\[
   Ye\otimes_{eAe} eMf\ \simeq\ (Y\otimes_A M)f
\]
for every right $A$-module $Y$. By Proposition~\ref{ap:lifting:prop:cuts}
this is compatible with composition, and removing direct
summands which are projective as bimodules leaves the induced functor on the stable category of the corner algebra unchanged.
Restriction need not act on the full stable categories.

\subsection*{2. A tilting generator on all $13$ vertices}
Remove the trivial module first. Thus $M$ is restricted to
$Me_k$, where $e_k$ is the sum of the primitive idempotents at
all local vertices except $2$. Write $D$ for vector-space duality.
For the calculation use left modules, equivalently right modules
over the opposite algebra, and hence write $eZ$ for restriction at
an idempotent $e$. Apply $D(-)[1]$ to the five nontrivial
complexes with two terms from Appendix~\ref{app:onfirst}.
Undo each change by duality. Thus the contravariant functor is used
only to compute on the opposite algebra. The stable equivalence remains
the given covariant one.

The changes in the quotient used for the six simple modules are detailed here
because they must be applied also to the image of $S$ in the stable category.
For the first change keep the original local indices
$(1,3,4,5,6,7,8,9,10,11,12,13,14)$ for the starting algebra.
On $J=(1,6,8,9,10,11,12,13,14)$ set
\[
\begin{aligned}
 a_0&=e_1+e_6-e_8-e_{12},& a_1&=e_6-e_8-e_{12},\\
 a_2&=e_1-e_8,&a_3&=e_1-e_{12},\\
 a_4&=a_0-e_{10},&a_5&=-e_9,\quad a_6=-e_{11},\\
 a_7&=a_0-e_{13},&a_8&=a_0-e_{14}.
\end{aligned}
\]
With the $L$ convention append
\[
 a_9=e_3+a_8,\quad a_{10}=e_4+a_7,\quad
 a_{11}=-e_5,\quad a_{12}=-e_7.
\]
The first nine summands give the new heart on the smaller corner algebra in Appendix~\ref{app:onfirst}. The appearance of the four
omitted projectives once each gives simples $s_3,s_4,s_5[1],s_7[1]$,
as required by the duality. From here on use indices $0,\ldots,12$.

\par
Let $J_4=\{9,10,11,12\}$, $K=J_4\cup\{2,3\}$ and
$U=\{0,\ldots,12\}$. The full sequence is below.
The last two columns give the lengths of the modules computed in \S3 and the shifts to be applied to them.
The length counts factors over the basic algebra.
\[
\begin{array}{rllrr}
\toprule
 &\text{change}&\dim\text{ algebra}&\text{length}&\text{shift}\\\midrule
0& (a_i)_{i=0}^{12} &2610&833&-1\\
1& L_{\{4,\ldots,12\}} &1935&306&-1\\
2& L_{\{1\}\cup K} &4421&749&-1\\
3& R_K &2245&330&1\\
4& L_{\{7,8\}\cup K} &4385&635&-1\\
5& R_K &1681&284&1\\
6& \text{matrix }B_1\ (R)&3844&855&0\\
7& L_{U\setminus\{7,8\}} &1908&558&-1\\
8& \text{matrix }B_2\ (R)&2388&478&0\\
9& R_{J_4} &5656&1233&0\\
10& L_{\{0\}} &5267&81&-1\\\bottomrule
\end{array}
\]
For $B_1$ start with the unit rows and change only
\[
 b_0=e_0+2e_1-e_5-e_6,\quad b_5=e_1-e_5,\quad b_6=e_1-e_6,
 \quad b_4=e_1-e_4,
\]
\[
 b_2=e_2+b_5,\qquad b_3=e_3+b_6,\qquad b_{11}=e_{11}+b_5+b_6.
\]
For $B_2$ use $-e_i$ except for
\[
 b_i=e_4-e_i\ (i=0,1,2,3),\qquad
 b_4=2e_4-e_0,\qquad b_{11}=2e_4-e_{11}.
\]

\paragraph{Verification of the tilting conditions.}
At each of steps $0,6,8$ the positive and negative entries specify
the full terms. No projective type occurs on both sides of a
differential. Choose the entries of the differentials in the spaces
of maps between the indicated summands over $\mathbb{F}_{81}$.
The required conditions on these entries are the following.
For each ordered pair $[P\to Q],[P'\to Q']$, with maps $d,d'$,
the two maps
\[
 \Hom(Q,P')\longrightarrow
 \Hom(P,P')\oplus\Hom(Q,Q')\longrightarrow\Hom(P,Q')
\]
given by $h\mapsto(hd,d'h)$ and $(a,b)\mapsto d'a-bd$ must be
injective and surjective respectively. In bases of maps between
projectives, vary the coefficients over $\mathbb{F}_{81}$
until these conditions hold for every pair and the endomorphisms
satisfy the conditions below. The sums of the ranks and the
middle dimensions over all ordered pairs are
\[
\begin{array}{c|rrr}
\text{step}&\text{first rank}&\text{middle dimension}&\text{second rank}\\\hline
0&1528&5666&1528\\
6&2865&9574&2865\\
8&344&3076&344
\end{array}
\]
The matrices of the classes of the complexes in the projective bases are unimodular.
On each summand, chain endomorphisms act with a common scalar on
the projective types occurring singly, modulo the radical.
There is at least one such type. For a repeated projective take the corresponding diagonal block modulo the radical. The images
of elements of the kernel of this scalar map have pairwise zero
products in this matrix algebra. The dimensions of
these images are $0,0$ at step $6$ for the repeated $P_1$ in
rows $0,11$ and $1,0$ at step $8$ for the repeated $P_4$ in rows
$4,11$. In the one-dimensional case a generator squares to zero. Thus a
square of every kernel element is radical termwise, so the
endomorphism ring is local, also after extension of scalars.
The scalar survives homotopy since the differentials are radical.
The distinct rows give different indecomposables.
There are as many summands as simple modules. Thus
by Adachi, Iyama and Reiten~\cite[Proposition~3.3(b)]{AIR} the complex generates after a common shift to
degrees $-1,0$. The two rank conditions give the other tilting
conditions.

\par
\paragraph{Agreement with the construction for the first six simple modules.}
By the open orbit argument in Section~\ref{sec:tests}, two rigid
complexes with isomorphic terms in the same two consecutive
degrees are isomorphic. Use this comparison with the complexes
of Appendix~\ref{app:onfirst} and their images under the outer automorphism.

Step $1$ induces the first mutation on nine vertices, postponing the
adjustment of the shifts on $J_4$. In the quotient by $J_4$ the next
two simple modules removed have indices $2,3$, with no shift.
Steps $2$--$5$ lift $L_{\{1\}},L_{\{7,8\}}$ on the remaining seven
vertices. At step $6$ the indices of $K$ occur only in their
respective rows, in degree $0$. Hence the omitted objects persist.
The quotient on seven vertices has the summand $W$ of the
proof for the first six simples at $0$, the stalks $1,7,8$, the approximation
$P_1\to P_4$ at $4$, and, before deleting $5,6$, the two summands
$P_1\to P_5,P_1\to P_6$.
Here the approximation at $4$ is the right mutation after the
change of generator on five vertices in that proof. The images of the two simple
modules of dimension $495$ are shifts by $[-1]$ of modules with
dimension vectors $e_0+e_i$ for $i=5,6$.
Evaluation on $W$ is acyclic by the earlier calculation and
rigidity. Evaluation on the last two summands gives a single
copy of $k$ at the respective index in degree $0$ after the
shift. Thus these are the two new simples. On the five surviving
summands this is exactly the asserted right mutation.

After removal of the simple at index $1$, step $7$ induces
$L_{\{0,4\}}$ on $0,4,7,8$, shifting all omitted simples up
by $1$. The images of the two simple modules of dimension $342$
are now the simples $7,8$ shifted by $[-1]$. After their removal the final pair of
the earlier proof is $t[-1],x$, of underlying vectors $(2,1)$
and $(1,1)$. The classes of the projectives dual to this pair in the order $0,4$ are $(-1,1),(-1,2)$.
Indeed these are dual for the Euler pairing, and the corresponding tilting
generator lies in degrees $0,1$. To see the degree bound,
every object of this new heart has old cohomology in $[0,1]$
by extension closure. Thus each old simple lies in new degrees
$[-1,0]$, by the inclusions of the corresponding aisles and
coaisles. Evaluating a minimal complex of old projectives representing a new projective on the old
simples gives the asserted bound. A presilting complex $T$
with terms in two consecutive degrees and radical differential has no common indecomposable summand
in those degrees, since an identity on a common summand would give
a nonzero element of $\Hom(T,T[1])$.
Hence the rows determine the terms, and rigidity determines the
two summands of $B_2$ on $0,4$.
Every other index in $B_2$ occurs only once in degree $1$.
This gives the required shift $[-1]$ on $7,8$ and cancels the
extra shifts of step $7$ for all the other omitted simples.

\par
On $J_4$ steps $1$ and $7$ each add $[1]$, steps $2$--$5$ cancel in pairs,
and step $8$ adds $[-1]$. Step $9$ cancels the remaining shift. The preceding checks and uniqueness
through each quotient now give all five dual complexes together.
Step $10$ undoes the tilt at the object obtained from the simple module of dimension $154$, with
the direction reversed by duality. To keep track of $k$, perform
this argument in the quotient by the trivial object. The three
tilts at $k$ disappear there because all remaining projective
summands are unchanged. The tilt at the complex $T_2$ of dimensions
$405,449$ corresponding to the simple module of dimension $154$
fixes the current trivial simple
$k[1]$, since
$\Hom(k[1],T_2[1])=\Hom(k,T_2)=0$. Indeed the morphisms of degree $0$ between the distinct objects in question still vanish just
before the third tilt at the trivial module, by the fibre triangles
in Appendix~\ref{app:onfirst}.
Thus the approximation has no component at the projective cover
of the current trivial simple and restricts to the same tilt in the quotient.

The common shift of the complexes with two terms was $[-3]$. After dualising
and applying $[1]$ this contributes $[4]$. What remains at
step $10$ is to reverse the original shifts. In the opposite convention
this amounts to shifting the five current simples down by
\[
 r_0=1,\qquad r_5=r_6=2,\qquad r_7=r_8=5.
\]
Use three successive right mutations at $7,8$, one at $5,6,7,8$,
and one at $0,5,6,7,8$. These mutations replace the five
simples $s_i$ by $s_i[-r_i]$, by the vanishing of the extension
groups computed below. All the other projectives remain unchanged.
In the quotient by $k$, the images of the original five objects
under $D(-)[4]$ are now the simple modules at $0,5,6,7,8$.
The eight remaining projectives have indices
\[
                    V=(1,2,3,4,9,10,11,12).
\]

\subsection*{3. Computing the image in the stable category by a cone}
For a tilting generator $T$ in degrees $-1,0$
write $G$ for the corresponding derived equivalence. Given an
ordinary module $N$, choose a projective cover of $\mathrm{H}^1G(N)$.
Represent its generators by maps $T_i[-1]\to N$, and let $L$
be the cone of the resulting map $T'[-1]\to N$, for $T'$ a sum
of the corresponding $T_i$. Then $G(L)$ is an ordinary module,
and in the singularity category it represents $G(N)$.
Indeed $G(N)$ has cohomology only in degrees $0,1$. Under $G$
the map in degree $1$ is the chosen cover. The assertion follows
from the cohomology sequence since $G(T')$ is projective.
If $T'=[A'\to B']$, evaluation uses the complex
$[A'\to B'\oplus N]$ with the two specified components of
the differential. No assumption is made that a morphism in the stable category lifts uniquely to the
derived category.

\par
Choose generators in the quotient
of $\Hom(T_i^{-1},N)$ by both the boundaries and
the images under the degree $-1$ components of radical maps from
$T_i$ to all summands, including the radical of $\End(T_i)$.
Cohomology in degree $0$ of the Hom-complex into the cone
then gives the new representation, with the action by
precomposition with chain maps. For the dual construction let $A$ be symmetric, $T$ a perfect complex
and $N$ a bounded complex of right $A$-modules. Duality and symmetry give
\[
 D\Hom_{\Db(A^{\mathrm{op}})}(DT,DN)
 \simeq D\Hom_{\Db(A)}(N,T)
 \simeq \Hom_{\Db(A)}(T,N).
\]
The second isomorphism follows term by term for projectives from
$DA\simeq A$ as bimodules. Both are natural in $T$, so dualising
the action on the left gives precomposition by the same
endomorphisms. The formula also applies to shifts.

For $L$ the cone directly represents the
image in the stable category. For $R$ the degrees increase by $1$, so
the resulting module needs the shift $[1]$ to give the desired image.
For the dual construction reverse the terms, apply the same calculation
to $DN$ and dualise back. This decreases each required correction
by $1$. Equivalently, for $L$ the generator used on the opposite side
in degrees $-1,0$ is $DT$ shifted by $[1]$,
and applying Hom from it contributes $[-1]$ before the final
duality. These conventions explain the last column of the table.

On the opposite side start with $D(Me_k)$.
Its first $11$ steps use the dual construction except at steps
$3$ and $5$. The total correction is $-4$, precisely cancelling
the required outside $[4]$. Thus at step $10$ the unshifted
module $m$ represents the image of $D(Me_k)[4]$ in the singularity category.
Its head is $s_0\oplus s_2\oplus s_3$ and its socle is $s_{10}$.
It has length $81$, less than $\ell(P_{10})=808$. In particular
it has no projective summand.

\paragraph{A direct calculation for the five nontrivial simple modules.}
It is also possible to obtain their images in the stable category without choosing the
differentials of the bounded representatives. Start with the modules
of dimensions $361,549,531$ in the calculation of the first six
images preceding Proposition~\ref{spthree:onan}. In the notation of
that calculation these are $\Omega^2 Z,\Omega^7 K,\Omega^4 R$.
Since the corresponding images in the stable category are isomorphic to $Z,K[2],R[1]$, take
$2,9,5$ cosyzygies, respectively, before omitting $k$.

Compute by precomposition as in \S6, now including the trivial vertex.
Equivalently, after duality take minimal syzygies in place of these
cosyzygies. The resulting modules have dimensions $604,3420,2790$
before passage to the basic algebra. The trivial
constituent has multiplicity $2,10,8$, respectively. After omitting the trivial vertex
the multiplicities in the initial order of \S2 are
\[
 \begin{array}{c|rrrrrrrrrrrrr}
 154&2&5&5&6&9&8&10&9&10&9&10&15&15\\
 342&12&23&22&41&45&52&56&53&54&53&56&84&84\\
 495&12&20&20&31&38&39&46&44&44&42&47&69&69
 \end{array}
\]
For degrees $342$ and $495$ take one simple of each degree,
using the outer action for the other.

Start with shift $[4]$. At each step use the cone above for $c=0$
and the dual construction for $c=1$. Remove projective summands
by the ranks of the actions of generators of the socles of the algebras at the primitive idempotents as in Appendix~\ref{app:onsource}.
Each row of lengths follows the row giving the choices of $c$.
{\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrrrrr}
 &0&1&2&3&4&5&6&7&8&9&10\\\hline
 c&0&1&0&0&1&0&1&1&1&0&0\\
 154&872&519&1223&545&1001&467&703&549&761&878&1305\\
 c&1&1&0&0&1&0&1&1&1&1&1\\
 342&1860&918&2291&903&2721&781&581&405&776&2177&1864\\
 c&0&1&1&0&1&0&0&1&1&0&0\\
 495&1643&825&2084&889&2294&763&1624&920&863&2308&1675
\end{array}
\]}
There are five changes of type $R$ and the sums of the $c$ are $5,8,5$,
respectively. The shifts at step $10$ are therefore $[4],[1],[4]$. To compare
the images with $s_i[-r_i]$, add $1,5,2$ to the respective shifts.
This gives $5,6,6$ cosyzygies. Taking injective hulls from the
socles and factoring out the given modules gives the following
successive lengths and final simples.
\[
 \begin{array}{c|l|c}
 154&2927,1288,648,458,1&s_0\\
 342&1072,520,953,681,127,1&s_8\\
 495&2866,1927,1501,721,96,1&s_6
 \end{array}
\]

Reading the injective hulls in reverse order gives the minimal
projective resolutions up to these degrees. Indeed at each step the
kernel has no projective summand, so lies in the radical of the hull.
For $s_8$ the heads of the first four syzygies have indices
\[
 (9),\quad(1,1,2,3,8,12),\quad(1,4,8,12),\quad(4,8,9).
\]
For $s_6$ the first syzygy has head with indices $(1,3,3)$.
Thus for $i=7,8$ and $j=0,5,6$,
$\Ext^a(s_i,s_j)=0$ for $1\le a\le4$, and for $i=5,6$,
$\Ext^1(s_i,s_0)=0$, using the outer permutation of \S5.
In the first three right mutations at $7,8$ and the next at
$5,6,7,8$, these are the vanishings of first extensions from
the simple objects being shifted to the other simple objects among the five. Indeed after
$b$ shifts down of $s_i$ the group of first extensions to an
unshifted $s_j$ is $\Ext^{b+1}(s_i,s_j)$. By the dual of the
approximation argument in Appendix~\ref{app:onfirst} those other
simples stay fixed. The last mutation shifts all five down by $1$.
Thus the shifted simples $s_i[-r_i]$ are simple in the new heart
and represent the images of the five modules in the stable category there.

\subsection*{4. Restriction to the eight vertices before changing the heart}
The following argument accounts for the five remaining shifts without computing the
endomorphism algebras of the new tilting complexes.
Set $r_i=0$ on $V$. In the algebra $\Lambda$ of step $10$ let $e$ and
$f$ be the sums of the primitive idempotents indexed by $V$ and
$V\cup\{0\}$, respectively.
Set $Z=\Omega^{-2}m$, taking minimal cosyzygies. The calculation is
\[
\begin{array}{rcl}
 j&\ell(\Omega^{-j}m)&\text{socle indices, with multiplicity}\\\midrule
 0&81&10\\
 1&727&2,3,7\\
 2&17&0,9\\
 3&1250&1,2,3,4,11,12\\
 4&1492&0,9,10,11,11,11
\end{array}
\]
The head of $fZ$ over $f\Lambda f$ is $s_2\oplus s_3$ on restriction.
In particular its cover uses no summand at $0$.

\par
\begin{Apponeightlemma}
Let $Z=\Omega^{-2}m$ and let $e$ correspond to $V$.
Then the module without projective summands representing $m$ in the heart obtained by these mutations
restricts at $V$ to $\Omega^2(eZ)$ over $e\Lambda e$.
\end{Apponeightlemma}
\begin{proof}
Apply Lemma~\ref{app:onlast:restriction} with $h=0$ and $n=2$.
The five shifts and the unchanged projectives on $V$ are those of
\S2. The rows $j=2,3,4$ above give the required socle condition,
since every listed index $i$ has $r_i\le j$.
In the notation of the lemma, $e_1=f$ and $e_0=e$.
The cover of $fZ$ has head supported on $2,3$ in $V$, so it remains a projective
cover on restriction to $e$. Indeed the radical of $fP_i$
restricts to the radical of $eP_i$ for $i\in V$.
Thus the two kernels in the lemma give $\Omega^2(eZ)$.
\end{proof}

\subsection*{5. The last two images}
After the five right mutations, the first five nontrivial simple modules have simple
images. The lifting and restriction arguments in \S1 of this appendix apply to the
remaining eight. By the lemma, after the additional common shift $[2]$
on this corner, $\Omega^2(eZ)[2]\simeq eZ$ in the singularity
category. The module $eZ$ has no projective summand. Indeed, a projective
summand $eP_i$ of $eZ$, with $i\in V$, would give a map $P_i\to Z$ by adjunction. This map is injective on the simple socle, hence a split injection,
a contradiction. The outer automorphism acts on the indices in $V$
by $(2\,3)(9\,10)$. This specifies its action on multiplicities.

For $S$ use the order $V$
until explicitly renumbering.
\[
\begin{array}{c|c|l|l}
 &\text{multiplicities}&\text{head}&\text{socle}\\\midrule
eZ&(0,1,1,2,3,2,3,1)&2,3&9,11\\
L_{\{4,9,10,11\}}&(0,1,1,2,0,1,2,1)&2,3,10&12\\
B_3\ (R)&(0,0,0,0,0,1,0,1)&10&12\\
L_{\{12\}}&(0,0,0,0,0,1,0,0)&10&10
\end{array}
\]
The first targets, in order, are
\[
 P_1+P_2+P_3+2P_{12},\quad
 P_1+P_2+P_3+P_{12}\ \text{twice},\quad P_2+P_3+3P_{12}.
\]
For $B_3$ keep the stalks $1,9,10,12$. Use
$P_{12}\to P_i$ for $i=2,3$, and
$P_i\to P_2+P_3$ for $i=4,11$, all in degrees $0,1$.

\par
For $B_3$ the sums of the ranks of the two differentials of the Hom-complex
are both $1842$, with total middle dimension $5994$.
There are no repeated projective types in any single summand,
and the diagonal components of a chain endomorphism have the
same scalar residue. Thus the argument of \S2 of this appendix applies.
Let $N$ be the module of length $8$. Its socle gives an embedding
$N\hookrightarrow P_{12}$. The Hom-complex from the generator for $B_3$
has no terms below degree $-1$ on either module. Thus the embedding
induces an injection on cohomology in degree $-1$, and the target is
zero since $P_{12}$ is a stalk summand of the tilting generator.
Hence the dual construction in \S3 uses the zero cover. The last left
approximation has target $P_9+P_{10}$. The heads satisfy the condition
for both left mutations. In the order $V$ numbered from $0$ to $7$, the last simple has index $5$.

The permutation induced by the outer automorphism on the original local indices is
$(3\,4)(8\,12)(9\,11)(13\,14)$.
After the first change it is $(2\,3)(5\,6)(7\,8)(9\,10)$.
All subsequent sets of mutation indices are invariant,
and the matrices in steps $6$ and $8$ have the corresponding row permutations.
Rigidity for complexes with two terms determines the translated summands,
including their differentials. The correspondence is therefore equivariant on
isomorphism classes, and $S^\alpha$ gives the other simple,
at $9$ in $V$-notation. Thus positions $4,5$ in the numbering
from $0$ correspond to $S^\alpha,S$, respectively, denoted here by
$7238b,7238a$. In the final Cartan matrix of Appendix~\ref{app:onnine}, the rows at $4,5$ agree outside these two positions. In each of the two vectors of multiplicities
obtained in Appendix~\ref{app:onlast}
\emph{after} the final syzygy the entries at $4,5$
are both $1$. Hence interchanging the names of the two modules does not affect the final vectors. In computing the syzygies use the projective cover at the actual head in each case.
Here the inverse of $D(-)[4]$ is $D(-)[4]$ on the opposite side,
since duality reverses shifts. The shift $[2]$ was made on the
eight remaining vertices. Its lift fixes the five omitted simples,
as do the lifts of the three subsequent changes on those vertices.
Dualising back and applying the lifting
rule first over the five nontrivial pairs and then over $k$
gives the correspondence for all eight simple modules. The last lift fixes $k$.
Its restriction to the quotient contains the same five objects
as in the theorem on the first six simples. These objects have
unique lifts perpendicular to $k$ in both directions in
nonpositive degrees, by Jin~\cite[Theorem~3.1(1)]{Jin23}.

\paragraph{The lattices of the remaining projectives.}
The order of the projective modules on the local side in the theorem is $1,2,3,4,11,12$ in
$V$-notation. For the global side take the
decomposition numbers of Jansen and Wilson~\cite{JW98}
as given in the GAP Character Table Library~\cite{CTblLib}.
The Brauer characters in the principal block of the $3$-modular character table
\texttt{ON} have numbers
$1,2,3,4,5,6,10,11,12,14,15,16,17,19$, with ordered degrees
\[
1,\ 154,\ 342,\ 342,\ 495,\ 495,\ 6138,\ 7238,\ 7238,\
25606,\ 25761,\ 25761,\ 31249,\ 104346 .
\]
The original Brauer character numbers $11,12$ thus occupy positions
$8,9$. Taking the Gram matrix of the remaining columns
$7,10,11,12,13,14$ gives $C_B$.
As a check in addition to the two determinant calculations,
$H C_A H^{\mathrm{t}}=C_B$, where
\[
 H=\begin{pmatrix}
 2&3&3&-2&0&-1\\0&1&1&-1&0&0\\0&1&0&1&-1&0\\
 0&0&1&1&-1&0\\0&2&2&0&-1&0\\1&1&1&-1&0&0
 \end{pmatrix}\in\mathrm{GL}_6(\mathbb{Z}).
\]
This concludes the theorem.\hfill$\square$

The isometry gives only the classes in the lattice. For the images in the stable category see Appendices~\ref{app:onsource}--\ref{app:onlast}. The action of the outer automorphism is used in Proposition~\ref{spthree:onan}.

\par
\subsection*{6. Verification of the calculation}
Start from the two
$1262$-dimensional matrices of the generators over $\mathbb{F}_9$,
the words giving the complement and the translations, the products of maps between projectives
for the first six simple modules and the corresponding precomposition maps.

\paragraph{The module over the basic algebra.}
Use the
semidirect product of the elementary abelian group of order $81$ by
the complement $E$ of order $320$. Average elementary maps
from each simple $E$-module to the module of dimension $1262$.
Check the resulting intertwiners on generators. Their first
rows separate them because the source is simple. The multiplicities
in the order of Appendix~\ref{app:onan}, \S1, are
\[
 (6,2,7,7,13,18,18,21,18,22,18,21,32,32).
\]
The combined images form an invertible matrix of order $1262$.
Omit the trivial simple of multiplicity $2$. By induction from $E$,
a map between projective covers is determined on the inducing
simple, with coefficients in the $81$ translates of the target
simple. Apply these coefficients to the corresponding translates
of the intertwiners. Expressing the $18592$ first rows of the
nonidentity composites in the basis of first rows gives the
action on the module over the basic algebra. Compare all $1262$ coordinates
in each row.
Dualisation transposes the actions and reverses the order of
composition of the maps between projectives.

\paragraph{Arithmetic and chain maps.}
Use $\mathbb{F}_9\subset\mathbb{F}_{81}$, with primitive elements $\mathrm{Z}(9)$ and $\mathrm{Z}(81)$, respectively. Compute ranks by row reduction and multiplication by composition of chain maps over the larger field. For the chosen differentials check the ranks and products directly.

The tables use the convention that a map $P_i\to P_j$ acts
from component $j$ to component $i$. Compute
bases of the morphism spaces by taking chain maps modulo null-homotopic maps.
For a right approximation of $P_i$, use a basis at each
$P_j$ in the complement, modulo precomposition with radical maps between
projectives in that complement. The dual procedure gives the left
approximations.
\par\endgroup

\clearpage\section{\texorpdfstring{The image of the simple module of degree $6138$}{The image of the simple module of degree 6138}}\label{app:onsource}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
Use the numbering, convention for the opposite algebra and standard equivalences in
\hyperref[app:oneight]{the calculation for the first eight simple modules
of the principal $3$-block of O'Nan}.
Write $\Lambda$ for the algebra after step $10$, and set
$V=(1,2,3,4,9,10,11,12)$. Let $e$ be the sum of the corresponding
primitive idempotents. Work over the algebraic closure of $\mathbb{F}_3$.

\textbf{Result.}
For the given stable equivalence, remove the first six corresponding pairs
of simple modules. With the common shift $[2]$ of the calculation for
the eight remaining vertices, the simple module of dimension $6138$
has image isomorphic to $q[-1]\simeq\Omega q$ in the stable category. The module $q$ on $V$ constructed below has length $12$, multiplicities
$(0,1,1,2,2,2,3,1)$, head $s_2\oplus s_3$ and socle $3s_{11}$.
For this vector $v$ of multiplicities and the Cartan matrix $C$ of $e\Lambda e$, one has
$vC^{-1}v^{\mathrm{t}}=3309/4572$.

\textbf{The group modules.}
Let $T$ be the simple module of dimension $154$. On the
$3$-regular classes the character of $\bigwedge^2T$ is
$(\chi_T(g)^2-\chi_T(g^2))/2$. In the $3$-modular character table
\texttt{ON} of CTblLib~\cite{CTblLib} this is the sum of characters
$7$ and $10$, of degrees $5643$ and $6138$, in different blocks.
For an explicit projection let $c$ be the sum of the involutions.
The ordinary central characters
$2857239\chi(2\mathrm{A})/\chi(1)$ are $0$ modulo $3$ in the
principal block and $2$ modulo $3$ in the block of $5643$.
The two composition factors belong to different blocks, so the exterior square is their direct sum. Thus $1+c$ projects the exterior square onto the simple module
of dimension $6138$.

On restricting this summand to the normaliser $N$ the norm $\nu_D=\sum_{d\in D}d$
has rank $66$. The multiplicities on its image, in the order of
Appendix~\ref{app:onan}, \S1, are
$(0,1,0,0,2,0,1,0,1,2,1,0,2,2)$. Splitting off the projectives leaves a module $R$
of dimension $6138-81\cdot66=792$. On one plane $U$ the three
images on the original simple module of dimension $6138$ of the primitive idempotents for the complex of Appendix~\ref{app:onan}, \S2,
have dimensions $1,1,12$ in the order $2,6,4$ after removing the
projective $kU$-summands. Indeed, restricting the Brauer character of
degree $6138$ to $\mathfrak{A}_6$ via \texttt{ONM5} in CTblLib~\cite{CTblLib} gives
multiplicities $316,316,588$ for these three simples. On the corresponding
images of the primitive idempotents the ranks of $(u_1-1)^2(u_2-1)^2$, for generators
$u_1,u_2$ of $U$, are $35,35,64$. Each rank counts copies of $kU$,
of dimension $9$.
For the term in degree $-2$ take the two one-dimensional spaces.
Let $K_0$ be the stabiliser of $U$ in the complement of the Sylow
subgroup. On this plane the first term, after removal of the projective
summands, is a direct sum of $2$ copies of $k[D/U]$ over $D$.
Thus its $D$-coinvariants are the sum $W$ of the two lines above.
For the action of $K_0$ use the action on the term in degree $-2$,
including the factors $\lambda_i$ in the calculation of the local maps
preceding Proposition~\ref{spthree:onan}.
Lift $W$ by a $K_0$-equivariant section.
Its translates by $D/U$ generate by Nakayama's lemma and give the
whole summand for this plane by dimension.
Induction over the ten planes gives maps
\[
 A'\xrightarrow{a}B'\xrightarrow{b}R,\qquad
 \dim A'=10\cdot9\cdot2=180,\quad
 \dim B'=10\cdot9\cdot14=1260.
\]
Use the maps $d_2,d_1$ of Appendix~\ref{app:onan}, \S2.
Thus $a$ comes from the cover of $J_2\subseteq\ker d_1$
and $b$ from multiplication. In each degree compose the inclusion
of the chosen complement to the projective summands with the differential
and then the projection onto the next such complement.
These projections need not preserve the vanishing of the composite.
For the chosen set of equivariant maps the ranks of $a,b,ba$ are
$18,110,4$ on one plane and $180,684,36$ on all ten.

The composite factors through the projective
$W\uparrow_{K_0}^N\simeq P_8\oplus P_9\oplus P_{11}\oplus P_{12}$
of dimension $1620$. Indeed $A'$ is induced from $W$ inflated to
$U\rtimes K_0$. Its embedding into the projective sends each
generator to the sum over $U$. To obtain the other factor,
solve $z\nu_U=y$ for the images $y$ of the two generators
under the composite, where $\nu_U=\sum_{u\in U}u$.
Average the solutions over $K_0$ of order $32$ and extend by
translation. Adjoin this projective to the middle term and use
the negative of the second factor in the last map.

To see why this complex gives the required image in the stable category, consider
$\underline{\Hom}_N(A'[1],b)$. Indeed, for a module $Y$, induction adjunction gives
\[
 \underline{\Hom}_N(A'[1],Y)
 \simeq\Hom_{kK_0}\bigl(W,\widehat{\mathrm{H}}^{-1}(U,Y)\bigr),
\]
since $A'$ is induced from the inflation of $W$ and taking $K_0$-invariants is exact. At $U$ the Tate cohomology in
degree $-1$ of $R$ is $\ker(\nu_U|_R)/R\operatorname{rad}(kU)$.
The norm has rank $80$ and the quotient has dimension $28$.
Only the summand of $B'$ from this plane contributes, since
the other planes meet $U$ trivially. The norm kills this
summand. Reducing the corresponding $126$ rows of $b$ modulo
$R\operatorname{rad}(kU)$ gives rank $22$. For a generator of
the cyclic group of order $4$ centralising $U$ in $K_0$, the
multiplicities of $1,\mathrm{Z}(9)^2,-1,\mathrm{Z}(9)^6$ on the Tate
cohomology group and on the cokernel are respectively
$(8,6,8,6)$ and $(6,0,0,0)$. It acts by $-1$ on $W$.
Thus no nonzero map from $W$ to the cokernel commutes with this action.
The isomorphism above and projectivity of $W$ over $kK_0$ give
surjectivity of $\underline{\Hom}_N(A'[1],b)$.

The original complex with three terms gives, in the singularity category,
a cone of a map $C\to R$ extending $b$, where
$A'\xrightarrow{a}B'\xrightarrow{i}C\xrightarrow{p}A'[1]$
is a triangle. Indeed the omitted projective summands vanish in
this category, and the two component maps induce $a,b$ there.
The complex with the added projective gives another such extension.
Any
two maps $h,h':C\to R$ extending $b$ differ by a map through
$p$. By surjectivity, $h'-h=bsp$ for some $s:A'[1]\to B'$.
Hence $h'=h(1+isp)$. Since $p\circ i=0$, the factor $1+isp$ is
invertible and the two cones are isomorphic.

The head of the cokernel of the last map has dimension $24$.
Lift a section of this head to $R$ over the complement and
extend by induction. Adjoining the resulting projective cover
to the middle term gives a surjection from dimension
$1260+1620+81\cdot24=4824$ onto dimension $792$.
The first map is injective because its component into the added projective is injective. The only
cohomology is in degree $-1$, of dimension
$4824-792-180=3852$. The norm $\nu_D$ on it has rank $20$.
The summand left after removing the projectives has dimension $3852-81\cdot20=2232$
and socle of dimension $48$. Taking its cosyzygy gives the
representative of dimension $81\cdot48-2232=1656$ over
$\mathbb{F}_9$ in degree $0$. The four generators of $D$
evaluated as words in the two normaliser generators give the
four translation matrices. The norm $\nu_D$ on this representative is $0$.
The calculation for the complement in Appendix~\ref{app:oneight}, \S6,
gives the multiplicities
\[
 (6,5,12,12,20,24,25,26,25,26,25,26,41,41).
\]
The combined images of the intertwining maps for the complement have rank $1656$.
Evaluate all $24363$ first rows of nonidentity
composites obtained by precomposition on the remaining vertices in all $1656$ coordinates.
Omit the trivial coordinate, of multiplicity $5$, and dualise as in Appendix~\ref{app:oneight}, \S2.
Use the same bases of maps between projectives for the two modules of
dimension $1262$ and the module of dimension $1656$.

\textbf{Changes of tilting generator.}
Apply the same $11$ changes, using duality at the same steps
as in Appendix~\ref{app:oneight}, \S\S2--3. The resulting
lengths before removing projectives and the accumulated shifts are
\[
\begin{array}{c|rrrrrrrrrrr}
j&0&1&2&3&4&5&6&7&8&9&10\\\midrule
\ell&2609&1519&2329&1961&2521&889&2665&1235&2946&484&1362\\
\text{shift}&-1&-2&-3&-2&-3&-2&-2&-3&-3&-3&-4
\end{array}
\]
Just after step $8$, remove $6$ copies of $P_4$, leaving length $312$.
To count projective summands, take a generator of the socle of
each symmetric local algebra $e_i\Lambda' e_i$ at the current step.
It is also the $i$-component of the simple socle of $P_i$.
Its rank on a module counts the $P_i$-summands.
Indeed, elements mapping to independent socle vectors give a map
from a sum of copies of $P_i$ that is injective on its socle,
hence injective and split. This works simultaneously over all $i$.
The quotient by this explicit sum has rank $0$ for each such
generator. Removing the sum preserves the isomorphism class in the stable category through
the subsequent changes. At step $10$ these generators again have
rank $0$, so the resulting module $m$ has no projective summand.

\par
\textbf{The heart after the five right mutations.}
Use $r_0=1,\ r_5=r_6=2,\ r_7=r_8=5$, with $r_i=0$
on $V$. The shift $[-4]$ after the $11$ changes cancels the common
shift $[4]$, as for the two simples of degree $7238$.
Successive minimal cosyzygies give
\[
\begin{array}{c|r|l}
j&\ell(\Omega^{-j}m)&\text{socle indices with multiplicities}\\\midrule
0&1362&1,1,2,2,3,3,12\\
1&760&9,10\\
2&856&2,3,7,8\\
3&16&0,0\\
4&902&4,4,5,6,11,12,12
\end{array}
\]
Let $Z=\Omega^{-3}m$, so its vector of multiplicities is
$(2,0,1,1,2,0,0,1,1,2,2,3,1)$.
For $j=0,1,2$ let $e_j'$ be the sum of the primitive idempotents
indexed by $r_i\le j$, so $e_0'=e$. The head of $e_2'Z$ has
indices $2,3$. Its first
syzygy, after restriction to $e_1'$, has head $1,1,9,10,12$.
In both covers the indecomposable summands have their tops in $V$.

Apply Lemma~\ref{app:onlast:restriction} with $h=0$ and $n=3$,
using the same five right mutations as in Appendix~\ref{app:oneight},
\S2. The socle condition for $j=3,4$ follows from the table,
since the listed indices $i$ have $r_i\le j$.
The idempotents of the lemma are $e_2',e_1',e$.
Both intermediate covers remain minimal at $e$, since their tops
are supported on $V$ and the radical of each such projective
restricts to the radical of the restricted projective.
Thus the module without projective summands in the new heart
restricts to $\Omega^3(eZ)$. The additional common shift $[2]$
on this corner gives $\Omega(eZ)$ as claimed.

\textbf{Verification.}
Use the tilting complexes and the construction of the modules in Appendix~\ref{app:oneight}.
For heads and projective covers it suffices to act by a basis of
the radical modulo its square, since these maps generate the radical
as an ideal and the radical is nilpotent. The calculation verifies the
multiplication identities on generating maps, the tables, and the
identity between the directly computed syzygy of $q=eZ$ and the
restriction of the first kernel. That syzygy has vector of multiplicities
\[
          (24,36,36,74,94,94,87,57).
\]
All calculations descend to finite splitting fields and persist after
extension to the algebraic closure.
\par\endgroup

\clearpage\section{The five remaining simple modules for O'Nan}\label{app:onnine}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\sg\relax\newcommand{\sg}{\mathrm{sg}}
\newtheorem{Apponninetheorem}{Theorem}
\noindent
Let the stable equivalence be the one in the
\hyperref[app:oneight]{calculation for the eight simple modules}. Again
compute over the opposite algebra and undo this convention by
duality. In the corner with eight vertices the two simples of dimension
$7238$ give modules, whereas the
\hyperref[app:onsource]{calculation for $6138$} gives a module shifted by $[-1]$.
Make four further changes of tilting generator, extending the matrices on the six remaining vertices to all eight vertices. The verification of the tilting conditions is direct.

\begin{Apponninetheorem}
Let $F$ be the stable equivalence of Appendix~\ref{app:onan}
for the principal $3$-block of O'Nan.
Then there is a standard derived equivalence on the normaliser side
whose heart is invariant under the outer automorphism. In the stable category, $F$ pairs the simple modules of degrees
$1,154,342,342,495,495,6138,7238,7238$ with simple objects of the heart,
and its inverse gives the reverse correspondence.
Restriction to the algebras at the complementary idempotents gives a stable equivalence of Morita type between
basic symmetric algebras of dimension $95$ with common Cartan matrix
and determinant
\[
 C=\begin{pmatrix}
 13&0&0&8&4\\0&3&2&3&1\\0&2&3&3&1\\
 8&3&3&15&6\\4&1&1&6&5
 \end{pmatrix},\qquad \det C=1063.
\]
After removal of $k$ and its image, hearts with equal
Cartan matrices of size $13$ can also be chosen while preserving the correspondences
for the other eight simple modules.
\end{Apponninetheorem}
Order the remaining global simples by
$25606,25761a,25761b,31249,104346$.
In the full Brauer table in CTblLib~\cite{CTblLib} the two characters of degree
$25761$ occupy positions $15,16$. Their indices on the normaliser
side are determined only up to interchange.

\paragraph{The three modules on the corner with eight vertices.}
Take the order $V=(1,2,3,4,9,10,11,12)$ used for the first eight
simples, numbering the positions $0,\ldots,7$.
Let $q$ be the module of length $12$ such that $q[-1]$ is the
image of the simple module of dimension $6138$. Keep this
shift throughout the next table.
A list in the head or socle column gives the indices of the simple summands, with multiplicities.

\par
\[
\begin{array}{l|c|c|c}
 &\text{vector}&\text{head}&\text{socle}\\\midrule
 q&(0,1,1,2,2,2,3,1)&1,2&6,6,6\\
 L_{\{3,4,5,6\}}&(0,1,1,2,1,1,2,1)&1,2,4,5&7\\
 B_3&(0,0,0,0,1,1,0,1)&4,5&7\\
 L_{\{7\}}&(0,0,0,0,1,1,0,1)&7&4,5
\end{array}
\]
At $B_3$ the module of length $9$ embeds in $P_7$ by its socle.
As in Appendix~\ref{app:oneight}, \S5, this stalk summand of the tilting
generator gives vanishing of the cohomology in degree $-1$ of the Hom-complexes.
The heads in the table satisfy the conditions for the left mutations.
Call the last module $q'$.
The images of the two simple modules of dimension $7238$ are now
the simple modules at $4,5$.

\paragraph{Four changes of tilting generator.}
Write $J=(0,1,2,3,6,7)$. Number the positions in $J$ from $0$ to $5$. Let $E_0$ be the identity matrix with row $4$ replaced by $2e_3-e_4$. The other matrices are
\[
 U=\begin{pmatrix}
 1&0&0&0&0&0\\0&-1&-1&0&0&1\\0&-1&-1&0&1&0\\
 0&-1&-1&1&0&0\\1&-2&-1&1&0&0\\1&-1&-2&1&0&0
 \end{pmatrix},\quad
 E=\begin{pmatrix}
 -1&0&0&1&0&0\\0&-1&2&2&0&0\\0&0&1&0&0&0\\
 0&0&0&1&0&0\\0&0&1&1&-1&0\\0&0&1&1&0&-1
 \end{pmatrix},
\]
\[
 W=\begin{pmatrix}
 2&-1&2&2&0&0\\0&0&0&1&0&0\\1&0&0&0&-1&0\\
 1&0&0&0&0&-1\\2&0&1&0&-1&-1\\1&0&0&0&0&0
 \end{pmatrix}.
\]
For each row of the table use the given matrix on $J\times J$
and zeros on $J\times\{4,5\}$. The third column specifies the two
full rows with $i=4,5$. Use the right and left degree
conventions of Appendix~\ref{app:oneight}, \S1. Positive entries
give multiplicities in degree $0$. The fourth column gives the
dimension of the new basic algebra. The last column gives the index of the simple module corresponding to the module of dimension $6138$.
\[
\begin{array}{c|c|l|r|r}
 &J\times J&\text{row }i&\dim&\text{index}\\\midrule
 R&-E_0&e_i-e_1-e_2-e_7&1692&7\\
 L&U&e_i-e_1-e_2&638&1\\
 L&-E&e_i-e_2-e_3&1063&1\\
 R&-W&e_i-e_2-e_3&329&0
\end{array}
\]
The differentials of the Hom-complex of Appendix~\ref{app:oneight}, \S2
show that the first map is injective and the second surjective
for all $64$ ordered pairs in each case.
The sums over the pairs of the first rank, middle dimension
and second rank are respectively
\[
 (1650,4992,1650),\quad(2416,5470,2416),\quad
 (838,2739,838),\quad(1178,2685,1178).
\]
The scalar residues agree on each summand. For a repeated type
the image of the kernel of the scalar map in the corresponding diagonal block modulo the radical
is zero except in rows $6,7$ of the second change. In each exception
its image has dimension $1$ with square $0$. All four matrices
are unimodular. Thus the four complexes are tilting.

In every line each of $P_4,P_5$ occurs exactly once and in
degree $0$. The previous two simples therefore persist.
For the first change let $T_i$ denote the summand with index $i$.
Then $T_7=P_7[-1]$. For $i=4,5$,
$T_i=[P_i\xrightarrow{d_i}P_1\oplus P_2\oplus P_7]$ in degrees $0,1$.
Every map $P_i\to q'$ lifts to the projective cover $P_7$.
Since $\Hom(T_i,T_7[1])=0$ in the homotopy category,
every map $P_i\to P_7$ factors through $d_i$. Thus precomposition
with $d_i$ gives a surjection, hence an isomorphism, from
$\Hom(P_7,q')$ to $\Hom(P_i,q')$, as both spaces have dimension $1$
and $\Hom(P_j,q')=0$ for $j=1,2$.
Evaluation on $T_7$ gives a single copy of $k$ in degree $-1$,
and evaluation on every other summand gives zero cohomology.

\par
Thus the evaluation on $q'$ has just one cohomology in
degree $-1$, cancelled by the shift $[-1]$.
In each of the last three changes the projective covering
the preceding simple occurs exactly once, in degree $0$. This gives the final column
of the table. In the first three changes use the cone without dualising and
in the last use the dual construction. The four covers are zero
and the shifts to be added are $1,0,0,0$, respectively.

The initial permutation induced by the outer automorphism on the eight positions is
$(1\,2)(4\,5)$. The permutations after the four changes are
$(1\,2)(4\,5)$, $(4\,5)(6\,7)$, $(4\,5)(6\,7)$
and $(2\,3)(4\,5)$.
The matrices have the corresponding permutations of rows
and columns. Rigidity determines the differentials, hence the
sets of isomorphism classes of the indecomposable summands are invariant.
The final Cartan matrix is
\[
\begin{pmatrix}
48&20&2&2&8&8&22&12\\20&13&0&0&3&3&8&4\\
2&0&3&2&0&0&3&1\\2&0&2&3&0&0&3&1\\
8&3&0&0&3&2&3&1\\8&3&0&0&2&3&3&1\\
22&8&3&3&3&3&15&6\\12&4&1&1&1&1&6&5
\end{pmatrix}.
\]
For the principal block this is the Gram matrix of the columns of the decomposition matrix
with indices $7,10,11,12,8,9,13,14$ within the block, in that order.
Delete $0,4,5$, the indices of the three corresponding simple modules. This gives $C$.
The full equivalence used here is as follows. Work first over the
opposite algebra on the $13$ vertices obtained by omitting
the trivial simple. Denote by $\Phi$ the shift $[4]$ followed by
steps $0$ through $10$ and the five successive right mutations of
Appendix~\ref{app:oneight}, \S2. The direct calculation in \S3
of that appendix gives the five correspondences before the lift
from eight vertices. The projectives indexed by $V$
are unchanged by these five mutations. Hence their endomorphism
algebra, with its maps, is the corner at $V$ of the algebra at
step $10$. On this corner let $\Psi$ be the shift $[2]$ followed by
the first three changes above and the four changes in the table.
By Appendix~\ref{app:oneight}, \S1, lift $\Psi$ across the five
new simples at $0,5,6,7,8$, fixing them in degree $0$. Write
$\widetilde\Psi$ for this lift. With $D$ denoting vector-space
duality, lift
\[
             D\circ\widetilde\Psi\circ\Phi\circ D
\]
across the trivial simple, again fixing it in degree $0$. The two
dualities give a covariant standard equivalence. Indeed, write $A$ for the first corner algebra and $T$ for
the bimodule complex of $\widetilde\Psi\circ\Phi$ acting by
$T\otimes_A^{\mathbf{L}}-$ on left $A$-modules. For a complex $Z$ of
right $A$-modules, tensor--Hom adjunction and double duality give
\[
 D(T\otimes_A^{\mathbf{L}} DZ)
 \simeq \mathbf{R}\Hom_A(T,Z)
 \simeq Z\otimes_A^{\mathbf{L}}\mathbf{R}\Hom_A(T,A).
\]
The second isomorphism follows from perfectness of $T$ as a right
$A$-complex. Both isomorphisms are equivariant for precomposition.

The first three changes in $\Psi$ are precisely those of
Appendix~\ref{app:oneight}, \S5. The four that follow preserve
the two simples at $4,5$ and give the simple at $0$ for $6138$.
The multiplication isomorphism and the lifting argument of \S1
of that appendix therefore give all nine correspondences in the
full algebras. The five shifted simples are permuted by the
outer automorphism, since their shifts are constant on its orbits.
The two lifts preserve invariance of the heart by uniqueness of
the simple-minded collection with the specified omitted simples and
image in the quotient. This proves the assertion for the nine simple
modules.

\subsection*{The five omitted projectives}
Write $\Lambda$ for the algebra after step $10$ in Appendix~\ref{app:oneight}, \S2,
and $e$ for the sum of the primitive idempotents at the eight remaining vertices.
Before the five right mutations take
\[
                         X_i=eP_i,\qquad i=0,5,6,7,8 .
\]
Use the original numbering of the $13$ vertices again.
The five shifted simples are $s_i[-r_i]$ with
$r_0=1,\ r_5=r_6=2,\ r_7=r_8=5$.
The corresponding new projective, represented minimally over
$\Lambda$, has exactly one term of type $P_i$, in degree
$r_i$, and no terms of any of the other four types.
This follows by applying Hom to the five shifted simples.
Its other terms are sums of the eight remaining projectives.

\par
The eight complementary projectives are unchanged. Evaluating
them on the new projective therefore gives its restriction,
with cohomology only in degree $0$ by the tilting condition.
After restriction all terms except $P_i$ are projective over
$e\Lambda e$. The filtration by terms thus gives $X_i[-r_i]$
in the singularity category, and the common shift on this algebra
gives $X_i[2-r_i]$.

Apply these seven changes to the modules with the indicated shifts.
After lifting the changes across the five omitted simples,
the restrictions of the new projectives represent the resulting
objects of the stable category and have no projective summands. To see this,
apply the
\hyperref[app:sevbchain]{rule for the images of restricted projective covers}
to the stable equivalence induced by the lifted change and its
inverse. The proof by adjunction and Proposition~\ref{ap:lifting:prop:cuts}
applies in characteristic $3$ as well. The restriction of an omitted projective has no projective
summand. Otherwise an inclusion of the restriction of a
remaining indecomposable projective would lift by adjunction to a map injective on the simple socle,
hence to a split injection between nonisomorphic indecomposable projectives
over the full algebra.

The table gives lengths after splitting off projective summands
at each step. The last column includes the remaining shifts.
\[
\begin{array}{c|rrrrrrr|r}
 &L&B_3&L&R&L&L&R&\text{final}\\\midrule
0&532&648&652&781&415&327&202&202\\
5&89&63&65&55&43&104&58&58\\
7&364&82&85&241&159&210&132&33
\end{array}
\]
Starting from $2-r_i$, add the corrections of
Appendix~\ref{app:oneight}, \S3, at each step. For $i=0,5,7$,
respectively, the successive shifts are
\[
 (0,0,0,0,-1,-1,0),\quad (0,0,0,1,0,-1,0),\quad
 (-4,-3,-3,-3,-4,-4,-3).
\]
For $i=7$ take three syzygies of lengths $61,61,33$.
The outer automorphism for $i=6,8$ gives the following
entries of the Cartan matrix in the columns for the eight remaining vertices.
\[
\begin{array}{c|rrrrrrrr}
154&70&30&10&10&10&10&44&18\\
342\ \text{each}&11&4&2&2&1&1&8&4\\
495\ \text{each}&20&10&3&3&2&2&12&6
\end{array}
\]
These agree with the corresponding entries for the group.

For the last block of size $5$ order the omitted vertices as
$0,7,8,5,6$, followed by $V$.
Let $C_0$ be the Cartan matrix in this order at step $10$, and let $T$
be the Gram matrix of the $13$ projectives for the group in the corresponding
order at the last step. For a symmetric block matrix $M$ with
invertible lower right block $M_{22}$ of size $8$ write
$S(M)=M_{11}-M_{12}M_{22}^{-1}M_{21}$. This Schur complement
is the Gram matrix of the omitted projectives after subtracting
their orthogonal projections onto the span of the other eight.
On this quotient the whole change has matrix
$J=\operatorname{diag}(-1,-1,-1,1,1)$, since the shifts
$[-r_i]$ give the signs $(-1)^{r_i}$ and all later changes preserve the
omitted simple modules in degree $0$. Exact elimination gives
\[
508\,J S(C_0) J=508\,S(T)=
\begin{pmatrix}
576&150&150&-276&-276\\
150&555&47&-56&-56\\
150&47&555&-56&-56\\
-276&-56&-56&672&164\\
-276&-56&-56&164&672
\end{pmatrix}.
\]
The two other blocks and this Schur complement determine the
remaining block. This proves the assertion for all $13$ projectives.
The common matrix has entry sum $1620$ and determinant $5994$.
\hfill$\square$

\paragraph{Verification.}
For the five omitted projectives use the seven changes above and the
module structures on $X_i$. At each step take the shorter
of the two cone representatives before removing projectives.
For the three simple modules the choices of cone are those in
the two preceding appendices and the calculation above.
Count and split off projective summands by the ranks of the
actions of the generators of the socles as for $6138$. For the Schur complements
use exact rational arithmetic.
The common Cartan matrix on five vertices alone leaves the
multiplication and the specified stable equivalence to be compared.
\par\endgroup

\clearpage\section{The tensor product and exterior square at the Sylow normaliser}\label{app:ontensor}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\st\relax\newcommand{\st}{\underline{\operatorname{Hom}}}
\let\Ind\relax\newcommand{\Ind}{\operatorname{Ind}}
\let\Res\relax\newcommand{\Res}{\operatorname{Res}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\let\id\relax\newcommand{\id}{\operatorname{id}}
\newtheorem{Appontensorlemma}{Lemma}
\newtheorem{Appontensortheorem}{Theorem}
Let $k=\overline{\mathbb{F}}_3$. Write $F$ for the stable equivalence of Morita type induced by the complex $X$ of Appendix~\ref{app:onan}, \S3, from the principal $3$-block of $G=\mathrm{O'N}$ to the group algebra of its Sylow normaliser. Take the inducing bimodule without nonzero direct summands projective as bimodules. Use the group algebras for dimensions and basic algebras for the restrictions to idempotents.
Write $D$ for the elementary abelian Sylow group of order $81$
and $N=D\rtimes E$ for its normaliser, with $|E|=320$.
All modules used in the calculation on a plane are right modules.
Write $T=154$ and $B=342a$ for the simple modules given by the ATLAS matrices in \S5 and set
\[
 X_t=T\otimes B,\qquad X_v=\bigwedge^2 B,\qquad
 t=25606,\quad v=31249 .
\]
For a $3$-regular element $g$, the Brauer characters are the product of the two characters at $g$ and $\bigl(\varphi_B(g)^2-\varphi_B(g^2)\bigr)/2$, respectively. Decomposition on the $3$-regular classes using the table $\mathrm{ON}$ in the GAP Character Table Library~\cite{CTblLib} gives, for $j=t,v$,
\[
       [X_j]=2[k]+2[T]+2[6138]+[7238a]+[7238b]+[j].
\]
In particular both modules are in the principal block and neither
has a projective summand. Indeed every indecomposable projective in the block has a constituent $342a$ by the Cartan matrix, and neither module has such a constituent. On omitting the nine simples of degrees $1,154,342,342,495,495,6138,7238,7238$, each $X_j$ restricts to the simple corresponding to $j$.

\begin{Appontensortheorem}
Let $F$ be the stable equivalence induced by $X$ as above.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The representatives of $F(X_t),F(X_v)$ without projective summands have dimensions $3528,9360$, respectively.
\item After passage to the basic algebra, omission of the trivial
simple and duality as in Appendix~\ref{app:oneight}, the two
images are represented by the modules on thirteen vertices
constructed in \S6 below, both in degree $0$.
\end{enumerate}
\end{Appontensortheorem}

\paragraph{Restriction of the two modules.}
For a stable equivalence of Morita type given by such a bimodule and its adjoint pairing
the omitted simples in both directions, use multiplication as in
Proposition~\ref{ap:lifting:prop:cuts}. If the initial module has no
projective summand, every indecomposable projective summand of its
image covers a remaining simple and hence restricts to a projective,
by the adjunction argument in Section~\ref{gr:17.3}.
These summands may therefore be removed before restriction.

\subsection*{1. The terms of the local complex}
Fix one of the ten planes $U$ of Appendix~\ref{app:onan}, \S1. Then
$\Cent_G(U)=U\times S$, $S\simeq \mathfrak{A}_6$, $D=U\times V$,
$\Norm_S(V)=V\rtimes C_4$. In the complement, the stabiliser of $U$
has order $32$. Write $H=\Cent_E(U)$, a cyclic group of order $4$. As a $2$-subgroup of $U\times S$ it projects trivially to $U$ and lies in $S$. It is a complement to $V$ in $\Norm_S(V)$. For any module $Y$ set
$\overline Y=\Res_U Y$ in the stable category of $kU$.
The action of $S$ on this object is well defined for a $kG$-module $Y$.
Write $\st_U$ for morphisms in this category. After splitting off
a projective $kU$-summand, the inclusion of its complement and the
projection onto it are inverse in the stable category. They therefore
give an $S$-action on the complement in this category. For calculations
with module homomorphisms first evaluate the multiplication maps
on the original modules.

Use the local complex of Appendix~\ref{app:onan}, \S2, writing $A=kSb_0(S)$. On a right $A$-module $Z$ its term in degree $0$ is restriction. For the nontrivial simple modules $3,3',4$ in the principal block of dimensions $3,3,4$, respectively, take primitive idempotents $e_i$ and the idempotents $q_i$ of $kH$ for the characters on their heads over $kV$. The term in degree $-1$ is the sum of $Ze_i\otimes q_i k[V\rtimes H]$ and its differential is $w\otimes q_i h\mapsto wg_iq_i h$, with $g_i\in S$ as in that construction. Each second factor is regular on $V$.
Thus $H$ here is the complement of $V$ in the group denoted by $H$ in Appendix~\ref{app:onan}, \S2.
The three characters of $H$ on these heads take values $i,-i,-1$, respectively,
on the generator of $H$ chosen in \S3 below. On the regular
module $A$ the image is its augmentation ideal. In degree $-2$
use the two simple modules of dimension $3$, in both cases
with the character of $H$ taking value $-1$. On tensoring with
either simple module the second differential gives a projective
cover of the kernel of $kV\to 3$ or $kV\to3'$, respectively.
To apply the glued complex $X$ to $X_j$, observe that the stabiliser of $\Delta U$ in $G\times N$ projects onto $\Norm_N(U)$ with kernel $\Cent_G(U)$ on the left. Balancing over $G$ therefore gives, in the negative degrees, the terms of the local complex on $X_j b_0(S)$ induced from $\Norm_N(U)$ to $N$, with the $U$-action on the first factor. The term in degree $0$ is $\Res_N X_j$. On the identity coset the first differential is the multiplication above followed by inclusion in $X_j$, by the definition of the terminal map of $X$. Its conjugates give the other nine components on restriction to $D$. In the negative degrees projective $kU$-summands tensored with the regular $V$-module are projective over $kD$. Discard these when computing the individual maps in the stable category. The total object is treated in \S\S3--4.

Also apply the $k$-linear additive functors of \S2 to these
formulas in $\underline{\mathrm{mod}}\,kU$. This is valid
termwise. Primitive idempotents split, multiplication is a linear
combination of the $S$-actions, and the $V$-regular terms are direct
sums over $V$. Thus the same formulas act on the quotient of the space of morphisms specified in \S2,
with its induced $S$-action.

\subsection*{2. The two modules at a given slope}
Use $x=u_1-1,\ y=u_2-1$ in
$kU=k[x,y]/(x^3,y^3)$, with the ordered basis specified in \S5 below. With $z=\mathrm{Z}(81)$ in the GAP convention
set
\[
 L_{a,b}=kU/(y-z^a x-z^b x^2),\qquad
 (a,b)\in\{(12,61),(28,69),(44,35),(76,75)\}.
\]
Write $L=L_{12,61}$, $R=\operatorname{Sym}^2L$. For a relation with linear coefficient $\alpha=z^a$ call $\alpha$ the slope. Here $z^b=\alpha-\alpha^2$. Thus the relation can be written $y-y^2/2=\alpha(x-x^2/2)$. A change of basis of $U$ acts linearly on these two truncated logarithms in the quotient, since products of degree $3$ vanish there. Hence preserving the slope preserves the full relation. The stabiliser $J$ in $E$ of the plane and the slope of $L$ has order $8$, with $H$ of index $2$. The stabiliser of $U$ permutes the four slopes transitively. Substitution on the quotient and then on its symmetric square extends $L,R$ to $U\rtimes J$, with $H$ acting trivially. Use the induced action on spaces of maps, by
inverse on the source and forward on the target.

The restrictions to $U$, after discarding projective summands, have
dimension $144$ in each case. The summands at the selected slope
are
\[
              12L \quad(X_t),\qquad 6L\oplus3R\quad(X_v).
\]
The three conjugate slopes give the other summands. These claims
are checked by taking sums of $U$-maps of combined rank $144$. The endomorphism
algebras of $L,R$ have dimensions $3,8$, each with scalar
quotient and nilpotent kernel. In the stable category the endomorphism algebras have dimensions $3,7$.
Both $\st_U(L,R)$ and $\st_U(R,L)$ have dimension $4$.
Between summands at distinct slopes the spaces of stable homomorphisms vanish by the calculation of $U$-maps modulo relative traces below. They also vanish between the $D$-modules induced from distinct planes, since the planes are complementary and restriction of one induced module to the other plane is projective. Thus between the negative terms it suffices to consider maps at the same plane and slope in the stable category. Restriction from $N$ to $D$ induces an isomorphism from the space of morphisms in the stable category over $N$ onto the $E$-invariant subspace over $D$. Indeed one averages representatives, and averaging a factorisation through a $D$-projective gives a factorisation through its induction. Consequently the equivariant maps are determined on one of the forty conjugates by the action of its stabiliser $J$. In particular with
\[
             P_W=\Ind_U^D W
\]
adjunction gives $\st_D(P_W,Y)\simeq \st_U(W,Y)$. For target $P_Z$ the nine components, indexed by $V$, belong to $\st_U(W,Z)$. Composition is convolution on $V$ with composition of the component maps.

For $W=L,R$ write $M_W(Y)$ for the quotient of $\st_U(W,Y)$
by the morphisms $a$ such that $b\circ a$ belongs to the radical of $\underline{\End}_U(W)$ for all $b\in\st_U(Y,W)$. For the decompositions above this
amounts to factoring out the maps obtained by precomposition with
the radical of $\underline{\End}_U(W)$ and with all maps from $W$
to the other type at this slope. The quotient has one
copy of $k$ for each summand $W$. For a module $Y$ with commuting $V$-action obtain
the head of $M_W(Y)$ over $kV$ by factoring out the images of $v-1$ for two generators $v$ of $V$.
Compute $\st_U$ as the space of $U$-maps
modulo the image of the $U$-trace on all linear maps. This
computes precisely the maps factoring through projectives, by
the adjunction for induction from the identity subgroup.

After removing projective $kU$-summands, the dimensions at
the four primitive idempotents in the order $1,3,3',4$ are
\[
 \begin{array}{c|rrrr}
 &1&3&3'&4\\\midrule
 X_t&12&6&6&24\\
 X_v&24&12&12&12
 \end{array}
\]
To obtain the four primitive idempotents use the Fitting decomposition. Choose an element of $kS$ acting invertibly on the other simples with a one-dimensional generalised zero eigenspace on the specified simple. Projection onto the generalised zero eigenspace on the regular module is then primitive. Use the same polynomial on the regular module and on the representative without projective $kU$-summands, choosing the exponents large enough for both. The resulting projection on the latter represents the idempotent action in the stable category, since multiplication of the group actions holds there. These dimensions can be added even though the action on the
chosen complement was defined only in the stable category. Indeed,
the stable summands given by conjugate primitive idempotents are
isomorphic. Each has a unique representative without projective
summands by Krull--Schmidt, and the same holds for their direct sum.
The scalar products of the two dimension vectors with $(1,3,3,4)$ are both $144$. Thus the principal idempotent accounts for the entire $144$-dimensional representative over $U$.
At the chosen slope the $S$-module $M_L(X_t)$
has multiplicities $(1,1,0,2)$ up to interchanging the two simple
modules of dimension $3$.
For $X_v$ the multiplicities in $M_L(X_v),M_R(X_v)$ are $(2,0,0,1)$ and
$(0,0,1,0)$ up to the same convention.
Indeed neither simple module of dimension $3$
occurs in $M_L(X_v)$, and one occurs in $M_R(X_v)$ with multiplicity $1$.
The multiplicities at the primitive idempotents follow from the dimensions of the quotients $\ker f/\im f^2$ in \S5.

For a direct computation use the same primitive idempotents and the images of the projective generators under the second differential of Appendix~\ref{app:onan}, \S2. For $W=L,R$ and the $U$-summand $Z$ of dimension $144$ pair the spaces
$\Hom_U(W,Z)$ and $\Hom_U(Z,W)$ by composition into
$\End_U(W)/\operatorname{rad}\End_U(W)=k$. The left kernel consists exactly of the maps with zero image in
$M_W(Z)$, by decomposing $Z$ into indecomposables.
In particular it contains the maps through the discarded projective
terms. Choose a nonsingular submatrix of full rank in this pairing,
say with maps $f_i,g_j$ on the two sides. For $s\in S$ the matrix
on $M_W(Z)$ for the action on the right is
\[
   (\langle f_i s,g_j\rangle)_{ij}
   (\langle f_i,g_j\rangle)_{ij}^{-1}.
\]
This works also after projecting onto the chosen complement,
since maps through projective summands have zero pairing. Evaluating the idempotents and
the two differentials on these matrices gives the following ranks. The
three ranks for the idempotents are in the order $3,3',4$.
\[
\begin{array}{cc|c|c|c|c}
 &W&\dim&\text{ranks of }e_i&\text{first map}&\text{second map}\\ \hline
 X_t&L&12&(1,0,2)&12&9\\
 X_v&L&6 &(0,0,1)&5 &0\\
 X_v&R&3 &(0,1,0)&3 &6
\end{array}
\]
For $X_t$ summing the nine coefficients in each block
of the second map gives ranks $(0,0,1)$ on the three tops.
For $X_v$ at $R$ the image of dimension $6$ equals the kernel
of the first map. Taking differences with the two translates
by the generators of $V$ gives a space of dimension $5$, so the
generator of the domain $kV$ of the second map maps to a generator of this
kernel modulo its radical.
For example, to evaluate the second map take the images of the two projective generators in the kernel of the first differential. Write their entries in $e_iAe_j\otimes q_jk[V\rtimes H]$ in the basis $q_j v$, $v\in V$. Expand the first factors in the group basis of $kS$ and substitute the matrices just obtained. The nine $V$-translates determine the map on the remaining basis vectors. This uses the same ordered generators of $U,V$ as in \S5.

\subsection*{3. The first differential}
Write $i=z^{20}$. Choose the generator of $H$ for which the
character on the head over $kV$ of the simple $3'$ in the exterior
square calculation below is $-i$. Keep this choice for all
four weights $1,i,-1,-i$.

Use the extensions of $L,R$ to $U\rtimes J$ of \S2.
For $W\in\{L,R\}$ and sums of copies of $W$, any $J$-equivariant
isomorphism of the spaces obtained by applying $M_W$ lifts to a $U$-map.
Average this map over $J$. It still induces the given
isomorphism, so is invertible by nilpotence of the radical.
The same argument applies in the stable category to sums of
$P_L,P_R$. Indeed the endomorphism algebra is the tensor product
of the corresponding endomorphism algebra over $U$ in the stable
category with $kV$. Factoring out the radical of the former
and the augmentation ideal of the latter gives the product
of the matrix algebras on the heads over $kV$ of the spaces obtained by applying $M_L$ and $M_R$, with
nilpotent kernel. Since $J$ preserves $V$, the action obtained
by tensoring $W$ with the corresponding head over $kV$ and inducing from
$U\rtimes J$ to $D\rtimes J$ therefore gives the required action
on the corresponding summands.

\textbf{The tensor product $X_t$.}
On the $12$-dimensional module $M_L(X_t)$ the head over $kV$ has dimension $2$ and there is no trivial $S$-quotient. Indeed the combined images of the differences from the identity of the generators have dimensions $10,12$ for $V,S$ respectively. Thus the augmentation ideal acts onto the whole space. The first differential is surjective there, with domain three copies of $kV$. The second differential
has one copy. Its component on the tops of the copies of $kV$
has rank $1$, as one sees
by evaluating the second differential on the regular module and
summing the nine coefficients in each block. Its three ranks for the idempotents corresponding to
$3,3',4$ are $0,0,1$. Thus that arrow is a split inclusion
in the stable category on the negative terms. In fact the
calculation with $M_L$ followed by passage to the head over $kV$ amounts to reduction modulo the radical
of $\underline{\End}_U(L)\otimes kV$, a local algebra. A left
inverse on the top lifts to one, and can then be averaged over
the stabiliser. Induction gives the same cancellation on all
planes. As a consequence in the stable category the total complex is isomorphic to the cone
of the first map on the remaining two summands. To see this
directly, form the cone of the split inclusion. It is isomorphic to
the complementary summand, and the map from that cone is
determined by its composite with the split projection.

By adjunction the two remaining columns form a basis modulo the radical of the module $\st_U(L,X_t)$ over $\underline{\End}_U(L)\otimes kV$. Indeed reduction first modulo the radical of $\underline{\End}_U(L)$ gives $M_L(X_t)$, on which the first map is surjective, and then reduction modulo the augmentation ideal of $kV$ gives the head of dimension $2$. Here and below the target may be replaced by $Y_j$, the restriction of $X_j$ to $N$ with projective summands removed. The two columns thus define an epimorphism from two copies of this local algebra, by Nakayama's lemma. Given two such equivariant epimorphisms, lift one through the other by projectivity. The map induced on the heads is uniquely determined and $J$-equivariant. The average over $J$ is still a lift, and it is invertible since it induces the same isomorphism on the heads.
Compute
these generators from $\ker f/\im f^2$, for
$f=y-z^{12}x-z^{61}x^2$. This presentation of $\st_U(L,Y_t)$
follows by evaluating on $1$, since
$kU=k[x,f]/(x^3,f^3)$ and the annihilator of $f$ is $(f^2)$.
Select two vectors in the head and
average a lift in the corresponding representation of $J$.
For one such choice induction gives a map
\[
                     k^{2160}\longrightarrow Y_t,\qquad
                 \dim Y_t=2448,\quad\operatorname{rank}=1950.
\]

\textbf{The exterior square $X_v$.}
The $S$-module $M_R(X_v)$ is simple of
dimension $3$. In $M_L(X_v)$ there are two
trivial constituents and one constituent of dimension $4$. On the
heads over $kV$ of $M_R(X_v)$ and $M_L(X_v)$ the $H$-weights
are respectively $-i$ and $1,-1$. Since the quotient by the action of the augmentation ideal of $kS$ has trivial $S$-action, the image of the first differential contains the nontrivial weight spaces in these heads. Its two summands at the slope are $P_L,P_R$, with respective $H$-weights $-1,-i$. Since $J$ normalises $H$ and $V$, it preserves the unique line of nontrivial $H$-weight in each of these heads. For $L$ the space of $S$-coinvariants has dimension at most $1$, since the weight $1$ occurs only once in the head over $kV$. It is nonzero, since a single copy of $kV$ cannot generate a module with head of dimension $2$. Thus the first differential has rank $5$ there. Use the full action of $J$ on those lines to determine the twists.

These two maps on the two quotients determine the first differential up to isomorphism in the stable category. Write
$A=P_L\oplus P_R$ at a single slope and $Y=Y_v$.
Choose one lift for each of the two lines in the heads with nontrivial $H$-action, averaging
over $J$. Write $d:A\to Y|_D$ for the resulting map in the stable category.
In the two spaces of maps to $Y$, the images generated by $d$
have the following dimensions.
\[
\begin{array}{c|rr|rrrr}
 &\dim\st_U(W,Y)&\dim\im\st_D(P_W,d)
 &\multicolumn{4}{c}{\text{quotient at }1,i,-1,-i}\\\midrule
 W=L&30&27&3&0&0&0\\
 W=R&45&41&4&0&0&0
\end{array}
\]
Here the weights on maps use the untwisted sources.
The image is found by precomposing the two columns with all
$U$-maps modulo relative traces and taking their $V$-translates.
Thus in the stable category the first differential factors through $d$, since each of its columns has nontrivial $H$-weight and the two cokernels have only weight $1$. Average the factorisation over $J$. The resulting endomorphism of $A$ acts by a nonzero scalar on each top, since both maps induce nonzero maps onto the indicated lines in the heads. It is therefore an automorphism. Indeed in $\underline{\End}_D(A)$
reduction modulo the radical of $\underline{\End}_U(L\oplus R)$ and the
augmentation ideal of $kV$ has nilpotent kernel and quotient
$k\times k$. This also proves that any endomorphism annihilated
by postcomposition with $d$ belongs to the radical.
For one such pair of lifts the induced map at the normaliser has dimensions $3240\to2016$.
Its two summands of dimensions $1080$ and $2160$ have individual
ranks $1001$ and $1363$.

\subsection*{4. The second differential and the total object}
At this slope the source of the second differential is
$P_R$ with $H$-weight $-1$. Work first with the
untwisted $R$ as source and set
\[
 \mathcal{K}=\ker\bigl(\st_D(P_R,A)\xrightarrow{\,d\circ-\,}
                            \st_D(P_R,Y)\bigr).
\]
The kernel, domain and codomain have dimensions $58,99,45$, with image
dimension $41$. Projection of the $R$-component of a column
modulo the radical of $\underline{\End}_U(R)$ gives a map to
$kV$. Its image on $\mathcal{K}$ has dimension $6$ and its
radical as a $kV$-module has dimension $5$. In fact the image is
contained in the kernel of $kV\to 3'$, by the
calculation with $M_R$. This kernel has dimension $6$. The second
differential must generate the one-dimensional top of this image, by the
calculation on the simple of dimension $3$ in \S2. This remains true
after the isomorphism of first differentials above.

For each $h\in H$ let it act on the columns by conjugation with the given action on $A$ and the untwisted action on $P_R$. To obtain the head, divide $\mathcal{K}$ by the sum of its images under precomposition with the radical of $\underline{\End}_U(R)$ and the two differences $v-1$ for generators $v$ of $V$. The dimensions of the four eigenspaces are
\[
 \begin{array}{c|rrrr}
 &1&i&-1&-i\\\midrule
 \mathcal{K}&11&11&18&18\\
 \mathcal{K}/\mathcal{K}\radm\underline{\End}_D(P_R)&1&0&1&1 .
 \end{array}
\]
The $-1$-line in the top maps onto the top just described.
Its $J$-character therefore determines the twist on the source.
The corresponding $J$-eigenspace $E_2$ in $\mathcal{K}$ has
dimension $11$. To choose $r\in E_2$ take a basis of the
$-1$-eigenspace of the chosen generator of $H$ on $\mathcal{K}$
over $\mathbb{F}_{81}$ before scalar extension. Apply the character
idempotent for the indicated $J$-character and take an image
with nonzero projection on the head. The projection of its $R$-component modulo the radical of $\underline{\End}_U(R)$
generates the kernel of dimension $6$ in $kV$.

Let $I=\{a\in\underline{\End}_D(A)\mid da=0\}$ and let
$J_0=\radm\underline{\End}_D(P_R)$. Both algebras are
nilpotent. Compute the sum
\[
          I r + r\,\underline{\End}_D(P_R)
            \ \subseteq\ \mathcal{K}.
\]
For $I r$ compose $r$ with every column in the two kernels
of $\st_D(P_W,d)$, $W=L,R$, using convolution on $V$.
For the second summand precompose with all $V$-translates
of a basis of the algebra $\underline{\End}_U(R)$ of dimension $7$.
The two summands have dimensions $25,42$. Their sum has
dimension $46$ and contains $E_2$.
Averaging the coefficients over $J$, with the determined twist
on $P_R$, expresses each element of $E_2$ using equivariant
coefficients. Each term with a radical coefficient induces zero
on the head of the image in $kV$. Removing the scalar direction
therefore gives
\[
        E_2^0=I^J r+r J_0^J ,
\]
where $E_2^0$ denotes the subspace of dimension $10$ with zero top.

\begin{Appontensorlemma}
Let $I',J'$ be nilpotent algebras acting on a finite-dimensional vector space on the left and on the right, respectively, with commuting actions.
Let $r$ be a vector and let $W=I'r+rJ'$.
If $W$ is invariant under both algebras, then $1+I'$ and $1+J'$ together act transitively on $r+W$.
\end{Appontensorlemma}
\begin{proof}
Induct on $\dim W$. If $W\ne0$, then choose $0\ne w\in W$
annihilated by both algebras. This is possible by taking a last
nonzero product of actions on $W$, since they commute across
the two sides and each algebra is nilpotent. Write $w=ar+rb$
with $a\in I'$, $b\in J'$. Then
$(1+ca)r(1-cb)^{-1}=r+cw$ for every $c\in k$, since $wb=0$.
Modulo $kw$ the induction hypothesis applies. Lifting back and
using these translations by $cw$ finishes the induction, since
the group actions fix $w$.
\end{proof}

Here $E_2^0$ is invariant. The left action of $I^J$ preserves
the kernel since $dI=0$. On the scalar $R$-component the mixed
products vanish modulo the radical and the diagonal coefficient
belongs to the augmentation ideal. Hence this action is zero on
the head of the image in $kV$. The right action of $J_0^J$
likewise preserves the kernel and is zero on this head.
The lemma, followed by scalar rescaling, proves that every possible
$J$-equivariant second differential with nonzero image in the head of the kernel in $kV$ is equivalent to the
chosen one. This argument is valid over the algebraic closure.

\textbf{The remaining ambiguity.}
Denote the module induced from the source of the second differential by $C$, and the induced middle
term by $A_N$. The possible lifts after taking a cone cannot
be distinguished solely by the composite being zero. In this
case the map
\[
           \st_N(C[1],A_N)\longrightarrow\st_N(C[1],Y)
\]
is surjective. Indeed $C$ is induced from $U\rtimes J$, and induction commutes with the shift $[1]$ in the stable categories since it is exact and preserves projectives. By adjunction in the stable categories it suffices to prove surjectivity using just the component of $A_N$ on the chosen plane and slope. Over $U$, dualise the kernel of a minimal projective cover
of $R^*$ to form $\Omega^{-1}R$, of dimension $12$.
The torus acts trivially on this untwisted cosyzygy. Repeating the
calculation of the image of the two columns with this source gives dimensions
$45$ in the target and $41$ in the image. The cokernel has dimension $4$ and only trivial $H$-weight. The source of the
map has twist $-1$ on $H$, so the cokernel vanishes
after taking the required isotypic part and averaging over $J$.
This proves the asserted surjectivity.

In detail, form the triangle $K\to A_N\xrightarrow{d}Y\to K[1]$. The difference of any two lifts $C\to K$ of the same second arrow factors through $Y[-1]\to K$. By the surjectivity just proved, every map $C\to Y[-1]$ already factors through $A_N[-1]\to Y[-1]$, so the difference is zero. The triangle of the two-term subcomplex in degrees $-1,0$ shows that the total object is isomorphic to the cone of this lift, shifted by $[1]$. The isomorphisms of the first and second differentials therefore suffice to determine the image under the stable functor in the statement.

For an additional check on the ambiguity, one may translate each
of the maps on the $144$-dimensional complement by $V$
\emph{before} expressing its class in the chosen basis of stable homomorphisms. For the untwisted
source $\Omega^{-1}R$ let $P$ be the resulting $99$ by $45$
matrix and $T$ the matrix on the target of a generator of
$H$. Then
\[
 \operatorname{rank}P=
 \operatorname{rank}\begin{pmatrix}P\\ T-1\end{pmatrix}=41,
 \qquad \dim\ker(T+1)=8 .
\]
In particular the whole eigenspace of dimension $8$ and weight
$-1$ lies in the image.
The untwisted cosyzygy here is obtained with trivial $H$-action
on the projective cover before dualising. Such a choice is possible
since $H$ centralises $U$ and acts trivially on the untwisted $R$. Indeed, average a section of the head of $R^*$ over $J$ and use the cover obtained by tensoring this head with $kU$. The twist on the inducing
module is then applied also to its cosyzygy. To obtain the assertion
over $N$ use only induction, restriction and averaging, which
preserve the maps factoring through projectives. Thus the calculation
uses the shifted source required in the exact sequence of morphism spaces in the stable category.

There is also a direct check of the radical condition. In the
algebra $\underline{\End}_D(P_R)$ take the six elements of a basis of the radical of $\underline{\End}_U(R)$ at each translate and the differences
between the translated identities and the identity. These span
$J_0$, since the residue map on
$\underline{\End}_U(R)\otimes kV$ is the tensor product of
the scalar map and augmentation. Together with $Ir$ their
images span a space of dimension $45$. Its projection onto the
specified $J$-character has dimension $10$, lies in the radical
of $\mathcal{K}$ as a right module, and together with $r$
spans $E_2$. Thus removing the scalar direction gives exactly
the asserted space, independently of a choice of basis for the top.

\subsection*{5. The modules for the group and its normaliser}
The following procedure computes the restrictions without assuming the dimensions
of their summands. The calculations over finite fields remain valid after
scalar extension. Use $\mathbb{F}_9$ for the large restrictions to
the normaliser and $\mathbb{F}_{81}$ for the split calculations.

\textbf{Restriction to the normaliser.}
Use the \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/ON/}{ATLAS representations of $\mathrm{O'N}$} of dimensions $154$ over $\mathbb{F}_3$ and $342$ (representation $a$) over $\mathbb{F}_9$. Apply the straight-line program for the sixth maximal subgroup to their standard generators. In words in the resulting pair write $1,2$ for the generators and $-1,-2$ for their inverses, multiplying in the indicated order. For $E$ use the two words in Appendix~\ref{app:onsoc} in the order given there. Here $d_1,\ldots,d_4$ form a different ordered basis of $D$. Their coordinates in the basis of Appendix~\ref{app:onsoc} are $(2,0,0,0),(0,2,0,0),(2,1,1,0),(1,2,0,1)$, respectively. Use the following words for $d_1,\ldots,d_4$
\[
\begin{array}{l}
(-1,-2,1,2,1,-2,1,2,1,2,1,1)\\
(2,-1,2,-1,2,-1,2,-1,-2,-1)\\
(1,1,2,2,1,2,2,1)\\
(-1,-2,1,2,1,-2,1,-2,1,-2,1,1).
\end{array}
\]
The ranks of the $D$-norm on
$T,B$ are $0,2$. Average a section of the norm over $E$
and use its $D$-translates to split off the projective summands.
Indeed a map from the projective module induced from the image of the norm
is injective on its socle by construction, hence split injective.
The resulting representatives have dimensions $154$ and $180$.
Ordinary tensor products with projectives are projective, and
exterior squares descend to the stable category by the alternating
idempotent. Therefore use tensor spaces of dimensions $27720$ and $16110$.

Now split off the projective summands of these two modules. Write $A_0=kD$, with
basis $d\in D$. For linear functionals $l$ on the tensor space
use the $A_0$-linear maps
\[
                  w\longmapsto \sum_{d\in D} l(wd)d^{-1}.
\]
Take $w=x\otimes y$ in the tensor product and $w=x\wedge y$
in the exterior square. For linear forms $f,g$ on the respective
factors, the pairing with $f\otimes g$ gives $f(x)g(y)$ in the
first case and $f(x)g(y)-f(y)g(x)$ in the second. Thus it suffices to
evaluate linear forms on the two smaller spaces.
Among the images of these vectors under the $D$-norm choose
$312$ and $174$ linearly independent vectors, respectively.
In each case choose a nonsingular submatrix of this size in the pairing, adding decomposable vectors and functionals as necessary. These span the tensor space and its dual. Write $R_0$ for the matrix of the selected norm images and $L_0$ for the matrix with the selected functionals as columns. For the normaliser generators $g$,
\[
             (R_0g)L_0(R_0L_0)^{-1}R_0=R_0g.
\]
This gives invariance of the span. Average a section over $E$ as above. The resulting lifts generate a
split projective $N$-submodule. Their $D$-translates have
dimension $81$ times the selected rank. This leaves dimensions
$2448,2016$, respectively.

To get coordinates on each quotient, take the matrix of the preceding
$A_0$-linear maps, starting with the lifts. The nonsingular
submatrix of the augmentation chosen above gives an invertible square
block $A$ over $A_0$. Partition the matrix as
\[
                 \begin{pmatrix}A&B\\ C&D_0\end{pmatrix}.
\]
Use $D_0-CA^{-1}B$ on the remaining vectors. Solve
$AZ=B$ in the monomial basis of
$k[x_1,\ldots,x_4]/(x_1^3,\ldots,x_4^3)$, $x_j=d_j-1$,
and verify the equation. Thus the evaluations after elimination vanish
on the chosen projective. The chosen coordinate matrices of translates
of the remaining vectors have ranks exactly $2448,2016$, the full
quotient dimensions. They give bases and coordinates
on the quotients. To compute the action of a normaliser generator $g$ on
$wd$, evaluate $wg$ and translate by $d^g=g^{-1}dg$. The four words above give the matrices of $d_j$ from the two generators of the sixth maximal subgroup. The product of their four squared differences from the identity has rank $0$. This is the $D$-norm, so no projective summand remains.

\textbf{The subgroups $U$ and $V$.}
In the basis $d_1,\ldots,d_4$ the coordinates of bases of $U$ and $V$ are the rows of
\[
        \begin{pmatrix}
        1&2&2&2\\0&1&2&1\\2&2&2&0\\2&1&2&2
        \end{pmatrix},
\]
with $U$ first. A vector $(a_j)$ denotes $\prod_jd_j^{a_j}$.

\paragraph{The basis of $D$ and the coordinates on the quotients.}
Apply the same sixth maximal subgroup program to the ATLAS permutation representation of degree $122760$. On an orbit of length $180$ the image is a group of order $25920$, so the action is faithful on that orbit. The four words above generate its elementary abelian normal subgroup of order $81$ and the two words for $E$ in Appendix~\ref{app:onsoc} generate a subgroup of order $320$. In particular the action on the cosets of this complement is the affine action on $D$, faithful since $\Cent_N(D)=D$.

The pointwise stabiliser of the first two vectors in $N$ has order $324$, obtained by checking the action of the $320$ elements of $E$ and multiplying by $81$. Hence they generate one of the ten planes $U$ by Appendix~\ref{app:onan}, \S1. To compute $S$ one can conjugate the fifth maximal subgroup so that its normal $3$-subgroup of order $9$ equals $U$. Indeed the fifth maximal subgroup is the normaliser of such a plane and the planes are conjugate. Equivalently, in the permutation representation take $S=\Cent_G(U)'$. The intersection with $D$ can also be calculated inside $N$.
Indeed $[D,\Cent_E(U)]=V$, since $\Cent_E(U)$ centralises $U$ and acts
without nonzero fixed vectors on $V$. Evaluating these commutators
on the four generators gives the span of the last two vectors.
One finds
\[
 |\Cent_N(U)|=324,\qquad |\Norm_S(V)|=36,\qquad
 \Norm_S(V)\leq N,\qquad \Cent_N(U)=U\times \Norm_S(V).
\]
The last equality follows by inclusion and order, since
$U\cap S=1$. Thus the elements of order $4$ of the complement
centralising $U$ are in the indicated local group $S$.
To check that a generator of the torus centralises $U$, it suffices
to check that its substitution on $L$ is trivial, since $U$ acts faithfully on $L$.
In fact the coefficient of $x$ for $u_1^a u_2^b$ is
$a+bz^{12}$, and $z^{12}\notin\mathbb{F}_3$.

For a computation entirely in the group basis, write $Z=\sum_{t\in D}Z_t t$ for the solution of $AZ=B$. Let $\lambda$ be the tuple of
functionals used for $A$, and $\mu$ the tuple used for $B$.
Form the following tuple of linear
functionals on the tensor space, using alternating tensors for
the exterior square,
\[
               q(w)=\mu(w)-\sum_{t\in D}\lambda(wt)Z_t .
\]
This is the coefficient of the identity in the evaluation after elimination.
For each lift $s$ of a chosen vector in the image of the norm one has $q(sd)=0$
for all $d\in D$. Thus the functions $w\mapsto q(wd^{-1})$
descend to the quotient. For vectors $w$ and their images under the two normaliser generators $g$, evaluate
these functions on the original tensors. In the matrix of evaluations
on $wa$, $a\in D$, the column indexed by $d$ is $q(wad^{-1})$.
For the action of $g$ replace this entry by
$q((wg)a^g d^{-1})$. Use enough vectors and functionals to obtain minors of orders $2448$ and $2016$, respectively. For instance one may extend both lists to spanning sets. The quotient has these dimensions by the splitting, and elimination against the lifts gives all functionals annihilating the split summand. In the bases selected by any such nonsingular submatrices, multiplication of the new evaluation matrices by the inverse of the chosen submatrix gives the six action matrices. This accounts for the inverse on the functional coordinate and the conjugation on the vector coordinate.

\paragraph{Restriction to the plane.}
The products $(u_1-1)^2(u_2-1)^2$ have ranks $256,208$ on $Y_t,Y_v$, respectively. Split off the projective summands as above. For the retraction use the relative trace from $1$ to $U$ of a linear extension of the projection onto the coefficient of $1$ in each copy of $kU$. This leaves $2448-9\cdot256=2016-9\cdot208=144$. In each case solve the two equations for $U$-maps from the direct sum in \S2, including the other three slopes, to this complement. A linear combination has rank $144$. One can construct such a combination by choosing successive split inclusions of the indecomposable summands and passing to their complements. For each summand use the composition pairing of \S2 to find a map and a retraction whose composite has nonzero scalar part, and invert this composite. For $W=L,R$ the least positive integer $m$ with $(\radm\End_U(W))^m=0$ is $3,4$, respectively.
The stabiliser of each of the four slopes has order $8$. Between
distinct slopes the spaces of stable homomorphisms vanish.
The subgroup $J$ preserves $V$, since $S$ is the derived
subgroup of $\Cent_G(U)$. The argument by averaging over $J$
also applies to sums of copies of $P_W$ by reduction modulo the
radical as in \S3.

For the primitive idempotents of $kS$ one may first remove projective $kU$-summands from $T,B$ separately. The ranks $14,34$ of the $U$-norm leave dimensions $28,36$. The tensor product and exterior square therefore start at dimensions $1008,630$. Use products of the induced $S$-actions in the stable category and the projectors of \S2. For $f=y-z^{12}x-z^{61}x^2$ the dimensions of $\ker f/\im f^2$ on the images of the four
primitive idempotents are $(3,3,0,6)$ and $(6,0,4,3)$. Each
such dimension is $3a+4b$, where $a,b$ count $L,R$ summands at that slope, by the dimensions of $\st_U(L,L)$ and $\st_U(L,R)$ in \S2. Each entry has a unique nonnegative solution. The stabiliser of $U$ gives the other slopes, allowing for interchange of $3,3'$. In using the fifth maximal subgroup one must express its $U$-action in the ordered basis above before evaluating $f$. Moreover, for $X_t$, $M_L(X_t)\simeq\ker f/(\im f^2+x\ker f)$, since multiplication by $x$ generates the radical of $\underline{\End}_U(L)$. On this space the sums of coefficients over $V$ in the second differential have ranks $0,0,1$ as in \S2, giving the cancellation of \S3.

\subsection*{6. Lifts, cones and the basic algebra}
For the first arrows use the $J$-actions of \S3. Lift the maps on the heads to $U$-maps and average over $J$. The induced map sends $w\otimes n$ to $\phi(w)n$ for such a lift $\phi$, so is $N$-linear. The index of $U\rtimes J$ is $360$. Thus the source has dimension $360\cdot6$ for $X_t$ and $360(3+6)$ for $X_v$.

For $X_v$, the quotient of $Y$ by $\im d+Y\radm kN$ has dimension $32$. Denote it by $Q$ and lift its identity through $Y\to Q$ by averaging over $E$. This gives a map from $P=Q\otimes_{kE}kN$ of dimension $2592$ to $Y$. The map $F_1:A_N\oplus P\to Y$ so obtained from $d$ is onto by Nakayama's lemma. Its kernel $K$ has dimension $3240+2592-2016=3816$.
Expand the column $r$
in the nine $V$-translates of the two summands at one slope.
The composite with $F_1$ is a relative trace from $1$ to $U$, since
its class in the stable category is zero. Find a linear map with this trace
on the $144$-dimensional complement. On each projective summand take the
projection of the composite onto the coefficient of $1$ in $kU$. Lift the sum of these linear maps
through the surjective $F_1$ as a linear map, take its relative trace,
and subtract this trace from the expanded column.
This gives a $U$-linear lift into $K$ representing the specified
class. Averaging for the required twist and inducing gives the
matrix $C\to A_N\oplus P$ of size $2160$ by $5832$.
After subtraction the composite with $F_1$ is zero, and the column
has changed only by a map through a projective $kU$-module.
Projection onto the original plane and slope and reduction modulo
relative traces thus recover the $99$ coordinates of the class of $r$.

Use the split basic algebra of $kN$ on all fourteen vertices. For each simple $E$-module $T_i$ take $P_i=T_i\otimes_{kE}kN$. By adjunction the $i$-component for an $N$-module $Y'$ is $\Hom_E(T_i,Y')$. For the large restrictions average linear maps over $E$ and take linearly independent maps until the sum of the dimensions of these spaces weighted by $\dim T_i$ equals $\dim Y'$. For induced modules solve the equations for maps commuting with the stabiliser on one summand in each $E$-orbit, then use the action of $E$ to obtain the maps on all the other summands of the orbit.

Compute $\Hom_N(P_i,P_j)$ by the same rule, using the $E$-module $P_j$ with basis indexed by $D$ and a basis of $T_j$. Precomposition with a map $p:P_i\to P_j$ sends $\phi:T_j\to Y'$ to the map
\[
 w\longmapsto\sum_{a\in D}\phi(w_a)a,\qquad
 p(w\otimes 1)=\sum_{a\in D}w_a\otimes a.
\]
It suffices to evaluate at one nonzero $w\in T_i$, since $w$ generates $T_i$. For multiplication use $Y'=P_l$ and for a differential postcompose with its matrix on the group modules. When omitting vertex $2$, express each remaining map between projectives in the basis of Appendix~\ref{app:oneight} for the thirteen vertices. Apply the same linear combination to the matrices giving the action by precomposition.

To realise a cone of $a:A'\to B'$ in the stable category,
lift a projective cover of the cokernel of the dual map
$a^*:B'^*\to A'^*$ to a map $q:Q\to A'^*$.
The kernel of the surjection $(a^*,q)$ represents the dual of the
cone. Indeed adjoining a surjection from a projective onto $A'^*$
gives the dual of the usual pushout for the cone. This extra map
lifts through $(a^*,q)$, so the kernel changes only by a projective
summand. This gives the $3528$-dimensional result directly
for $X_t$. For $X_v$ apply it to $C\to K$, obtaining dimension
$6840$, then take one syzygy over the opposite algebra since the
total object has the additional shift $[1]$. This gives dimension
$9360$. The final vectors of multiplicities over the opposite algebra are
\[
\begin{array}{c|rrrrrrrrrrrrrr}
 &1&2&3&4&5&6&7&8&9&10&11&12&13&14\\\midrule
 t&12&11&24&25&43&46&51&57&55&52&55&57&89&88\\
 v&31&24&53&53&110&126&148&146&139&155&139&146&236&237
\end{array}
\]
The weighted sums of these vectors, using the degrees $(1,1,2,2,4,4,5,5,5,5,5,5,8,8)$ of the simple $E$-modules, are $3528,9360$. For each primitive idempotent a generator of the socle of its projective acts with rank $0$ on both modules. By the criterion of Appendix~\ref{app:onsource} neither has a projective summand. Omitting vertex $2$, corresponding to the trivial module, gives the indicated modules on thirteen vertices with shift $0$.
\par\endgroup

\clearpage\section{The images of the tensor product and the exterior square}\label{app:onlast}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\newtheorem{Apponlasttheorem}{Proposition}
\newtheorem{Apponlastlemma}{Lemma}
\noindent
Work over an algebraic closure of $\mathbb{F}_3$. This appendix computes the effect of the derived equivalences in Appendices~\ref{app:oneight} and~\ref{app:onnine} on the two modules of Appendix~\ref{app:ontensor}. Use the standard derived equivalence constructed in Appendix~\ref{app:onnine} for all the remaining simple modules.

Denote the simple modules of degrees $25606$, $31249$ and $104346$
by $t,v,u$, respectively. Let $X_t=154\otimes342a$ and
$X_v=\bigwedge^2 342a$ as in Appendix~\ref{app:ontensor}.
By the character calculation there neither has a projective
summand, and after the nine omissions each $X_j$ restricts
to the simple corresponding to $j$. Compute the images
of these restrictions in the stable category.

\paragraph{Successive restrictions.}
Omit first $k$, next the five simples of degrees $154,342,495$,
then the three of degrees $6138,7238$. Write $\Phi,\Psi$ for the
standard equivalences of Appendix~\ref{app:onnine}. To compare the
induced stable functors of the derived equivalences use the multiplication isomorphism of
Proposition~\ref{ap:lifting:prop:cuts} and the construction of the
lifts in Appendix~\ref{app:oneight}, \S1.
For restriction and lifting see also Hu and Xi~\cite[Theorem~1.2, Lemma~3.4 and Proposition~4.5]{ar14127301}.
Here the algebras are split symmetric with no semisimple direct summand, so their semisimple quotients
are separable and all the idempotents are stable under the Nakayama
functor. Apply the construction to the given tilting generators
with the action of their endomorphisms by precomposition.

Projective summands may be removed before each restriction by
the adjunction argument in Appendix~\ref{app:onan}, \S4.
Indeed, suppose that the stable equivalence of Morita type and its
adjoint send the omitted simples to the corresponding simples in
both directions. If a module has no projective summand, then
every indecomposable projective summand of its image covers a remaining simple,
and hence restricts to a projective. Also the restriction of a
module without projective summands has no projective summand.

For $j=t,v$, let $R_j$ be the restriction away from the trivial simple
of the representative without projective summands of the image of
$X_j$ under $X$. Let $D$ denote vector-space duality in this calculation.
Over the opposite algebra take the representative $Y_j$ without
projective summands of $\Phi(DR_j)$ in the stable category.
Let $e$ be the sum of the idempotents at $V$ after the five right mutations. Then
the image of $X_j$ in the stable category after the first six omissions is represented by
\[
                         D\Psi(eY_j).
\]
Indeed the lift across the trivial simple induces
$D\circ\widetilde\Psi\circ\Phi\circ D$ on the first corner.
The lift $\widetilde\Psi$ fixes the five shifted simples, so its
bimodule without nonzero summands projective as bimodules restricts at $V$ to the bimodule for $\Psi$
up to projective summands, by the calculation on projectives in
Appendix~\ref{app:oneight}, \S1. Multiplication commutes with
composition there, and projective summands may be removed before each of the two
restrictions. Indeed, use the bimodules inducing the stable equivalences for $X$ and $\widetilde\Psi$, with no nonzero summands projective as bimodules. By Section~\ref{ap:lifting:stable} and the argument of Appendix~\ref{app:onan}, \S4, the first pairs the trivial simples and
the second pairs the five omitted simples in both directions.
In particular first take the representative without projective
summands \emph{after} applying $\Phi$ to $DR_j$. Apply adjunction
to $X_j$ for the first restriction and to $Y_j$ for the second.
No assertion about the restriction of arbitrary projective summands
of a representative of $\Phi(DR_j)$ is needed.
Duality commutes with restriction to the idempotent and preserves
projectivity by symmetry.
At each step take the same projective complexes and the same
bases of maps for all modules. An isomorphism of tilting
complexes conjugates their endomorphisms and intertwines the actions
by precomposition on every module. Using the dual construction for
a cone gives the same object in the stable category with the shift specified in
Appendix~\ref{app:oneight}, \S3.

\paragraph{The five right mutations on thirteen vertices.}
As in Appendix~\ref{app:oneight}, pass to the opposite algebra to work with left modules. Duality then gives the calculation for right modules. A shift $[h]$ is represented by $\Omega^{-h}$ in the stable category. Let $\Lambda$ be the split basic symmetric algebra at step $10$ of that appendix. Set
\[
 r_0=1,\quad r_5=r_6=2,\quad r_7=r_8=5,\quad
 r_i=0\text{ on }V=(1,2,3,4,9,10,11,12).
\]
Write $e_d$ for the sum of the primitive idempotents $p_i$ with $r_i\le d$, and $e=e_0$. In the next lemma suppose the new heart is obtained by a standard derived equivalence, with omitted simples $D_i=s_i[-r_i]$ for $r_i>0$ and with $\Lambda p_i$ still the projective object corresponding to $i$ for each $i\in V$.

Let $m[h]$ be the object of the stable category before the five right mutations.
For an integer $0\le n\le5$ let $Z$ be the representative of
$\Omega^{-h-n}m$ without projective summands.
For $n>0$ let $Z_n=Z$ and, for $d=n-1,\ldots,0$, let
$Z_d$ be the kernel of a projective cover of $e_dZ_{d+1}$
over $e_d\Lambda e_d$. For $n=0$ let $Z_0=eZ$.

\begin{Apponlastlemma}\label{app:onlast:restriction}
Suppose that for $n\le t<5$ the socle of $\Omega^{n-t}Z$
is supported on the vertices with $r_i\le t$.
Then $Z_0$ is the restriction to $V$ of the representative
of $m[h]$ without projective summands in the new heart.
\end{Apponlastlemma}
\begin{proof}
For $n>0$ start with $\widetilde Z_n=Z$. For $d=n-1,\ldots,0$
lift the cover to a map $Q_d\to\widetilde Z_{d+1}$ from a sum of
the corresponding $\Lambda$-projectives. Indeed for $r_i\le d$
there are isomorphisms
\[
 \Hom_\Lambda(\Lambda p_i,\widetilde Z_{d+1})
 \simeq p_i\widetilde Z_{d+1}
 \simeq \Hom_{e_d\Lambda e_d}(e_d\Lambda p_i,e_d\widetilde Z_{d+1}).
\]
Write $\widetilde Z_d$ for the kernel. Then
$e_d\widetilde Z_d=Z_d$ by exactness. The resulting complex $K$,
with $Q_d$ in degree $d$ and $Z$ in degree $n$, is isomorphic
to $Z[-n]$ in the singularity category, hence represents $m[h]$.
For $n=0$ take $K=Z$. The complex $eK$ has cohomology only in
degree $0$ and $\mathrm{H}^0(eK)=Z_0$.

For $b<0$ and an omitted index $i$, the contribution of $Q_d[-d]$ to $\Hom(D_i,K[b])$ vanishes. Indeed $Q_d$ is injective, and a contribution in degree $0$ would require $r_i=d-b>d$, outside its socle. The contribution of $Z[-n]$ is $\Ext^{r_i-n+b}(s_i,Z)$, understood as zero for negative exponents. For $0\le a<r_i-n$ the socle assumption at $t=n+a$ excludes $s_i$ from the socle of $\Omega^{-a}Z$, so $\Ext^a(s_i,Z)=0$ by the minimal injective resolution.

For $\Hom(K,D_i[b])$ with $b<0$ use the ordinary cohomology of $K$. Degree $0$ gives only negative Ext. In positive degree $d$ all factors of $\mathrm{H}^d(K)$ have $r_j\ge d$, since the preceding cover is surjective on restriction to $e_{d-1}$. Such a factor contributes $\Hom(D_j,D_i[b+d-r_j])=0$ in the derived category.

For $j\in V$, $\Hom(\Lambda p_j,K[t])=p_j \mathrm{H}^t(K)$, zero for $t\ne0$. Thus the cohomology of $K$ in the new heart outside degree $0$ is supported on omitted simples. A negative lowest degree $b$ would give a nonzero map from an omitted simple to $K[b]$, and a positive highest degree $c$ a nonzero map from $K$ to an omitted simple shifted by $[-c]$. Both have been excluded. Hence $K$ lies in the new heart.

No nonzero direct summand of $K$ is perfect. In the spectral sequence
\[
 E_1^{p,q}=\bigoplus_j\Ext^q_\Lambda(K^j,K^{j+p})
 \ \Longrightarrow\ \Hom_{\Db(\Lambda)}(K,K[p+q])
\]
obtained by filtering by the degrees of the terms of $K$, a positive Ext group can occur only between $Z$ and itself, in horizontal degree $0$, since all the other terms are projective and injective. Thus there is no higher differential to or from position $(0,0)$ and endomorphisms in degree $0$ are chain maps modulo homotopy. Each differential $Q_d\to Q_{d+1}$ is radical. Indeed after
applying $e_{d+1}$ its image lies in the kernel of the cover
from $e_{d+1}Q_{d+1}$ and hence in the radical. Any isomorphism
between summands would survive this restriction.
The differential to $Z$ is radical since $Z$ has no projective
summand. Idempotents therefore lift modulo the
ideal of null-homotopic endomorphisms, which is nilpotent since their components lie in the radicals of the endomorphism rings of the terms. The lifted idempotents split termwise. If a direct summand is perfect, then so is the complex obtained
by removing all its projective terms below degree $n$. Only its term in degree $n$
remains. This is therefore a projective summand of $Z$, hence zero.
Descending through the remaining terms now gives zero at each step,
since a nonzero summand of $Q_d$ would restrict to a nonzero
summand of $e_dQ_d$ in the kernel of a projective cover. Thus $K$ represents the required module without projective summands, since the new algebra is symmetric. On the projectives indexed by $V$ the module is $\mathrm{H}^0(eK)$, with its action by precomposition.
\end{proof}

The calculation of Appendix~\ref{app:onnine} applies a common shift $[2]$ on the eight remaining vertices before the seven changes. If $n\ge2$ and the cover on $e_1$ is supported on $V$, then its restriction to $e$ is still a minimal projective cover. Indeed $e(\radm\Lambda)p_j=\radm(e\Lambda e)p_j$ for $j\in V$. Hence the last two syzygies are the two ordinary syzygies on $e$ and cancel $[2]$ in the stable category.

\par
\subsection*{The tensor product of dimension $52668$}
The calculation over the Sylow normaliser for $X_t$ gives a module of dimension
$3528$ without projective summands. Omission of the trivial simple followed by duality gives the following vector of multiplicities over the basic algebra
\[
 (12,24,25,43,46,51,57,55,52,55,57,89,88).
\]
Apply the common shift $[4]$ and steps $0$ through $10$ of Appendix~\ref{app:oneight}. In all the tables $c=1$ denotes the construction by duality in \S3 of that appendix and $c=0$ the construction there without dualising. For a change of type $L$ set $h$ equal to the previous shift minus $c$, and for type $R$ add $1-c$ to the previous shift. These are the shifts for two-term complexes in degrees $-1,0$ and $0,1$, respectively, with one suspension absorbed when using duality. Lengths are taken after splitting off projectives.
\[
\begin{array}{c|rrrrrrrrrrr}
 j&0&1&2&3&4&5&6&7&8&9&10\\\midrule
 c&1&1&1&0&1&0&1&1&1&1&1\\
 \ell&2236&1314&3235&1258&2881&1156&1970&1079&678&1543&1288\\
 h&3&2&1&2&1&2&2&1&1&1&0
\end{array}
\]
Take $n=3$. Successive cosyzygies of the last module have lengths
$624,312,1606,1470$. The indices of the simples in the socles of the third and fourth cosyzygies are
\[
 0,1,2,3,4,4,12\qquad\text{and}\qquad
 1,1,2,3,4,4,4,12,12.
\]
The first restriction to $e_2$ gives length $1528$ and cover
indices $1,10,11$. Its kernel has length $176$. The restriction
of this kernel to $e_1$ has length $170$ and cover indices
$1,1,2,3,9$, all on $V$. By cancellation the module on $V$ is
the unshifted module with vector
\[
                  (9,11,11,23,30,30,26,16).
\]
Renumber $V$ from $0$ and apply the seven changes.
\[
\begin{array}{c|rrrrrrr}
 j&0&1&2&3&4&5&6\\\midrule
 c&1&1&0&1&1&0&0\\
 \ell&486&346&371&225&50&21&15\\
 h&-1&-1&-1&-1&-2&-2&-1
\end{array}
\]
The last module has vector $(6,2,0,0,2,1,3,1)$. Factoring out
the images of the radical maps leaves one copy of the simple at $4$.
Subtracting this vector from the vector of multiplicities of the
projective at $4$ in Appendix~\ref{app:onnine} gives the vector of the
minimal syzygy, $(2,1,0,0,1,1,0,0)$. Deleting $0,4,5$ leaves the simple at $1$, the position of $t$ in the order used below.

\par
\subsection*{The exterior square of dimension $58311$}
For $X_v$ the calculation over the Sylow normaliser gives a module of dimension $9360$ without projective summands.
Omission of the trivial simple followed by duality gives the following vector of multiplicities over the basic algebra
\[
 (31,53,53,110,126,148,146,139,155,139,146,236,237).
\]
Replace this module by its eighth cosyzygy. The successive lengths are
\[
             1267,\ 1261,\ 789,\ 781,\ 502,\ 390,\ 324,\ 274 .
\]
Thus the initial shift becomes $4-8=-4$. The same eleven changes,
with $c$ as indicated, give
\[
\begin{array}{c|rrrrrrrrrrr}
 j&0&1&2&3&4&5&6&7&8&9&10\\\midrule
 c&0&1&1&0&1&0&0&1&0&0&1\\
 \ell&572&673&2009&1355&2005&983&975&480&905&952&809\\
 h&-4&-5&-6&-5&-6&-5&-4&-5&-4&-3&-4
\end{array}
\]
Take $n=4$. Thus $Z=m$, and its socle consists of the simples
at $0,0,4,12$, counted with multiplicities. This gives the required
condition at $t=4$. The table gives the length after
restriction and before taking the cover.
\[
\begin{array}{c|rrl}
 d&\ell&\text{length of the kernel}&\text{indices of the cover}\\\midrule
 3&769&753&1,2,3,11\\
 2&753&17&9\\
 1&17&725&10
\end{array}
\]
For the last entry the column of $10$ on $(0,1,2,3,4,9,10,11,12)$ is
\[
                    (68,32,48,48,100,126,127,118,75)^{\mathrm{t}}.
\]
Its sum is $742$, giving $742-17=725$.

Again the last two syzygies cancel the common $[2]$, leaving
an unshifted module on $V$. It has vector
$(0,1,1,2,3,3,3,2)$. The seven changes now give
\[
\begin{array}{c|rrrrrrr}
 j&0&1&2&3&4&5&6\\\midrule
 c&1&1&1&0&0&1&0\\
 \ell&449&317&30&26&22&21&15\\
 h&-1&-1&-2&-1&-1&-2&-1
\end{array}
\]
The last module has vector $(6,3,0,0,1,2,2,1)$ and simple head
at $5$, again by factoring out the images of the radical maps. Subtraction
from the vector of multiplicities of the projective at $5$ gives the vector of its minimal syzygy, $(2,0,0,0,1,1,1,0)$. Deleting $0,4,5$ leaves the simple at $6$, the position of $v$. In the formula $D\Psi(eY_j)$ the last duality
preserves the multiplicities at the corresponding vertices.
Thus these are the two vectors for the equivalence of
Appendix~\ref{app:onnine}, including the final syzygy in each case.
\par
\subsection*{The equivalence for the principal block}
\begin{Apponlasttheorem}
Let $G=\mathrm{O'N}$, $D\in\operatorname{Syl}_3(G)$ and let $X$ be
the complex of Appendix~\ref{app:onan}, \S3. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a standard derived equivalence between $B_0(kG)$ and $k\Norm_G(D)$ inducing the stable equivalence given by $X$.
\item The principal block satisfies condition~\eqref{eq:brauercompat}.
\end{enumerate}
\end{Apponlasttheorem}
\begin{proof}
Deleting $0,4,5$ from the two vectors just computed gives the
simples at $1$ and $6$ in the order
\[
 6138,\ t,\ 25761a,\ 25761b,\ 7238b,\ 7238a,\ v,\ u .
\]
These are the calculations used in Appendix~\ref{app:onan}, \S4,
to prove the correspondence of all fourteen simples. The bimodule
therefore gives a Morita equivalence, as in that proof
and Hu and Xi~\cite[Proposition~3.3]{ar14127301}.
Composing with the inverse of the derived equivalence on the normaliser side gives the required lift of $X$.
The action on $X$ and the invariance of the heart give
\eqref{eq:brauercompat} by Appendix~\ref{app:onan}, \S\S5--6.
\end{proof}
\par\endgroup

\clearpage\section{\texorpdfstring{The eighth block of the Baby Monster at $p=5$}{The eighth block of the Baby Monster at p=5}}\label{app:babyfive}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\newtheorem{Appbabyfivetheorem}{Theorem}
\newtheorem{Appbabyfivecorollary}{Corollary}
\let\BB\relax\newcommand{\BB}{\mathbb{B}}
\let\Fi\relax\newcommand{\Fi}{\mathrm{Fi}_{23}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
Let $k=\overline{\mathbb{F}}_5$. Number blocks and ordinary
characters as in the GAP Character Table Library~\cite{GAP,CTblLib}.
For the restriction from $\BB$ to $\Fi$ in block $8$ use
the summand specified in the proof of
Proposition~\ref{bf:main}\textup{(i)} under
\emph{The summands of the restriction bimodules}. In the
table there the row for character $7$ and the column for the
eigenvalue $-1$ give $\chi_4+\chi_{20}$ in \texttt{2xFi22N5}.
Take the summand corresponding to the linear character
$\chi_4$.

\begin{Appbabyfivetheorem}
Let $A$ be block $8$ of $k\BB$, with defect group $P=C_5^2$, and
let $a$ be its Brauer correspondent in $k\Norm_{\BB}(P)$.
Then there is a standard derived equivalence
\[
              D^b(A\text{-}\mathrm{mod})\simeq
              D^b(a\text{-}\mathrm{mod}).
\]
It extends to graded derived equivalences compatible with the
Brauer map as required by~\eqref{eq:brauercompat}.
\end{Appbabyfivetheorem}
\begin{proof}
Take the composite in the last paragraph of the proof of
Proposition~\ref{bf:main}, using the equivalence in
\textup{(i)} with block $2$ of $\Fi$ and
Proposition~\ref{spfive:twentyfive} for this latter block.
The same paragraph proves that tensoring with the regular
bimodule of the centraliser of $\BB$ in each overgroup
of~\eqref{eq:brauercompat} gives the required extension.
\end{proof}

\par
\begin{Appbabyfivecorollary}
The blocks of the Baby Monster and its double cover
satisfying~\eqref{eq:sector} at $p=5$ satisfy~\eqref{eq:brauercompat}.
\end{Appbabyfivecorollary}
\begin{proof}
For a block of defect $d$ compute
$v_5(\chi(1))+d-6$ for each ordinary irreducible character
$\chi$ in the block. The following are all the blocks of
defect at least $2$. Blocks on the same line have the same
set of heights.
\[
\begin{array}{c|c|c|c}
 G&\text{block}&d&\text{heights}\\ \hline
 \BB&1&6&0,1,2,3\\
 \BB&2,8&2&0\\
 2.\BB&1,53&6&0,1,2,3\\
 2.\BB&2,8&2&0
\end{array}
\]
By Kessar and Malle~\cite[Theorem~1.1]{KM} the blocks on the
first and third lines have nonabelian defect groups. On the
fourth line every character has the central involution in
its kernel, contrary to~\eqref{eq:sector}. The second line
follows from Proposition~\ref{bf:main}\textup{(iii)}. For cyclic defect
groups apply Proposition~\ref{prop:cyclicdef}.
\end{proof}

\subsubsection*{Decomposition numbers for block $8$}
Let $S_i$ be the simple module with projective cover $P_i$
in block $8$. Use the numbering in the proof of
Proposition~\ref{bf:main}\textup{(i)} under
\emph{The third and fourth pairs}, taking $P_{16}=P_*$.
The last column lists the ordinary constituents of $P_i$.
They have multiplicity $1$. Thus by Brauer reciprocity
column $i$ of the decomposition matrix has entry $1$ in
these rows and $0$ elsewhere.
\[
\begin{array}{@{}rrl@{}}
\toprule
 i&\dim_k S_i&\text{ordinary constituents of }P_i\\\midrule
 1&7\,262\,102\,809\,721\,250&156,162,176\\
 2&3\,538\,517\,175\,478\,125&134,136,176\\
 3&485\,421\,768\,339\,375&92,109,162\\
 4&162\,194\,852\,716\,875&74,82,92,109\\
 5&38\,106\,687\,054\,375&64,67,80,134,136\\
 6&15\,098\,439\,330\,000&55,82,92\\
 7&171\,762\,122\,103\,750&82,101,109\\
 8&6\,018\,073\,822\,500&67,80\\
 9&638\,997\,926\,966\,250&101,109,136,162,176\\
 10&551\,549\,171\,250&29,64,74,109,136\\
 11&414\,491\,824\,794\,375&85,91,134,156,176\\
 12&240\,290\,761\,764\,375&80,91,134\\
 13&8\,165\,038\,927\,500&44,85,91\\
 14&2\,314\,755\,933\,750&34,55,92,156,162\\
 15&309\,720\,864\,375&27,34,85,156\\
 16&34\,234\,617\,810\,000&67,101,136\\\bottomrule
\end{array}
\]
If $D$ denotes this decomposition matrix, multiplication by
the column $(\dim_k S_i)_i$ gives the degrees of the ordinary characters
in the block. The $ij$ entry of $D^{\mathrm{t}}D$ is the size
of the intersection of the supports of $P_i$ and $P_j$.
The sum of the entries is $184$ in the principal submatrix on the
first fifteen projectives and $203$ in the full matrix. Of the $256$ entries
of the full Cartan matrix, $112$ are nonzero. Its elementary
divisors are twelve copies of $1$, three of $5$ and one of $25$.

In the order used under \emph{The two multiplications} in
the same proof the projectives $P_1,\ldots,P_{16}$ occupy,
respectively, the positions
\[
 (1,2,3,6,7,8,10,12,9,13,4,5,14,15,16,11).
\]
In particular $P_*$ has position $11$.
\par\endgroup

\clearpage\section{The differentials for Held}\label{app:held}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\st\relax\newcommand{\st}{\underline{\mathrm{Hom}}}
\let\se\relax\newcommand{\se}{\underline{\mathrm{End}}}
\let\rad\relax\newcommand{\rad}{\mathrm{rad}}
\let\hd\relax\newcommand{\hd}{\mathrm{hd}}
\let\Ind\relax\newcommand{\Ind}{\mathrm{Ind}}
\let\Res\relax\newcommand{\Res}{\mathrm{Res}}
\let\A\relax\newcommand{\A}{\mathcal{A}}
This appendix uses the restrictions and the terms of the two complexes calculated
by Sannella~\cite[Sections~4.2.4--4.2.6]{San18}. For an independent
calculation of the ten images see Appendix~\ref{app:heldimages}.
The two constructions give isomorphic cones in the
stable category and hence the ten correspondences of
Appendix~\ref{app:heldimages} after extension of scalars.
Compare the maps $L_i\to C_i$ since the isomorphism classes
of the terms alone need not determine their cones.

\paragraph{The modules for the normaliser.}
Take $G=\mathrm{He}$, $P\in\mathrm{Syl}_5(G)$, $H=\Norm_G(P)$.
Use left modules over $k=\overline{\mathbb{F}}_5$.
The symbol for a module over $\mathbb{F}_5$ denotes the whole module after
extension of scalars. Use the module calculations of
Sannella~\cite[Sections~4.2.3--4.2.6]{San18}.
By~\cite[p.~82]{San18} the restriction of $S_i$ to $H$
is the direct sum of its Green correspondent $C_i$ and a projective
module. On p.~83 the complex for $T_i$ has $C_i$ in degree $0$,
the nonprojective part $L_i$ in the table below in degree $-1$
and only projective terms in smaller degrees. For the stable equivalence of
Craven and Rouquier~\cite[Sections~3.3.1--3.3.2]{ar10101378} read
the table in Sannella~\cite[p.~84]{San18} with his equation~(2.2.3) and the
calculation on pp.~116--117. The tensor product at the
subgroup $Q$ of order $5$ is a module for $\Norm_H(Q)$.
The calculation on pp.~116--117 removes the projective
summands and induces the resulting module to $H$. Use
the entries on p.~84 for the modules $L_i$ obtained after
this induction. The last column gives the number $n_i$ of
simple summands of $S_i$ over $k$.
\[
\begin{array}{c|r|r|l|c}
 i&\dim S_i&\dim C_i&L_i&n_i\\\midrule
 1&1&1&0&1\\
 3&102&2&0&2\\
 7&4249&24&R_1&1\\
10&6394&94&(M_1^*)^{\oplus2}&2\\
 6&6528&28&R_1^*&1\\
 9&306&56&(R_1^*)^{\oplus2}&2\\
 2&10860&110&R_1\oplus M_1&1
\end{array}
\]
The modules $R_1,M_1$ have dimensions $30,90$ and sources of
dimensions $1,3$, respectively, by pp.~82--83. Over $k$ the three
modules $S_3,S_9,S_{10}$ each split into two simples, of dimensions
$51,153,3197$, respectively, by p.~79. Give the remaining
simple $kH$-modules perversity $8$, keeping the values $0,0,3,4,5,5,7$
in the order of the table. Craven and Rouquier~\cite[Section~3.1.2]{ar10101378}
then give a standard perverse equivalence from a symmetric
algebra to $kH$. For the seven indices the construction of the
complexes is unchanged since it uses only smaller perversities.
Here the algebra on the left need not be specified.

For $\pi(i)>0$ let $Y$ be the image of the differential
from degree $-2$ in the construction of Craven and Rouquier.
In an injective envelope of $Y$ take $K_i$ containing $Y$
such that $K_i/Y$ is the largest submodule of the quotient
by $Y$ with all composition factors of perversity $0$.
Sannella~\cite[(2.1.7)--(2.1.10)]{San18} uses the same $K_i$
as the kernel in degree $-1$, but takes an extension
\[
   0\longrightarrow K_i\longrightarrow P_1\longrightarrow
                 C_i\longrightarrow 0 .
\]
In each complex replace the terms of degrees $-1,0$ by
$K_i$ in degree $-1$, factoring the map from degree $-2$
through $K_i$. The inclusion is a quasi-isomorphism since
its quotient is an isomorphism in two consecutive degrees.
Hence the complex on p.~83 is isomorphic to that of Craven
and Rouquier in the derived category. It remains to compare
it with the complex giving the stable equivalence.

By Rickard~\cite[Theorem~2.1]{hfRickard}, the singularity category of
$kH$ is equivalent to its stable module category. In this category each of
the two complexes for $i$ is
isomorphic to a cone of a morphism $L_i\to C_i$.
Indeed the terms in degrees $-1,0$ form a subcomplex
with perfect quotient. In the singularity category its
projective summands in each degree give zero objects.
Both functors induce stable equivalences. The two algebras
at the source have no simple projective modules. For the
algebra of the perverse equivalence this follows also by
indecomposability under derived equivalence, since $kH$ is
a block algebra which is not semisimple.
Thus the last column counts nonzero indecomposable summands
on either side. In each pair they are interchanged by
Frobenius. Indeed the two-term complex for the stable equivalence is defined over $\mathbb{F}_5$, and the construction by injective hulls and largest submodules with given composition factors commutes with Frobenius twisting since the perversity is constant on each pair.
\par
\subsection*{Induction from the normaliser of a subgroup of order $5$}
Write $P=Q\times R$ in coordinates diagonalising the
involution $s$ below. The six subgroups of order $5$ form one
orbit under $H$.
With $a=2I$, $s=\operatorname{diag}(1,-1)$, let
\[
 D=R\rtimes\langle s\rangle,\qquad
 J=\Norm_H(Q)=(Q\times D)\rtimes\langle a\rangle,\qquad
 F=Q\rtimes\langle a\rangle .
\]
Thus $D\cong D_{10}$, $\Cent_H(Q)=Q\times D$, and
$\Cent_G(Q)=Q\times \mathfrak{A}_5$, with $D\subset \mathfrak{A}_5$. See
Sannella~\cite[Sections~4.2.1 and~4.2.6]{San18} and
Appendix~\ref{app:heldouter}. Let $\alpha$ denote
the character of $F/Q$ taking $a$ to $2$, and let
$e_-=(1-s)/2$. Write $\A=k\mathfrak{A}_5 b$ for the principal block.
Its simples are $1,V$, where $V$ has dimension $3$.
Conjugation by $a$ on $\mathfrak{A}_5$ is a $4$-cycle in
$\operatorname{Aut}(\mathfrak{A}_5)=\mathfrak{S}_5$, as it acts by squaring on $R$.
Its square acts as conjugation by $s$. Indeed the quotient of
these automorphisms centralises $R$ and commutes with $s$,
so lies in $R$ and is fixed by inversion.

The quotient of the augmentation submodule of the permutation
module of $\mathfrak{S}_5$ on five points by the constant line extends $V$.
A $5$-cycle
acts with one Jordan block of length $3$, and the $4$-cycle has
eigenvalues $2,3,-1$. In particular $e_-V$ has two eigenlines
whose weights differ by $\alpha^2$. One maps onto the head
of $V|_D$, which affords the sign character. Indeed, for a
generator $r$ of $R$ this head is
$(r-1)kR/(r-1)^2kR$, on which inversion acts by $-1$.

Choose orthogonal primitive idempotents $e_1,e_2$ in $e_-b$
summing to $e_-b$, fixed under $a$, lifting the projections onto
those lines in the indicated order. They exist by averaging onto
the invariant part of the semisimple quotient and lifting idempotents
modulo the nilpotent kernel in the corner. For a principal-block
$G$-module $S$ write $U=e_1 S$ as an $F$-module. Then
\[
                       e_- bS\simeq U\oplus(U\otimes\alpha^2).
\]
Indeed one lifts a matrix unit to $e_2\A e_1$ in the
$(-1)$-eigenspace of $a$ by averaging. It induces an
isomorphism between the two images since composing in
either order with a lift of the transposed matrix unit
gives a unit in the respective corner.

Use the summand of the projective cover of $\A$ over
$kD\otimes_k\A^{\mathrm{op}}$ corresponding to
$\mathrm{sgn}\otimes V^*$, as in
Sannella~\cite[(3.1.3)--(3.1.5) and Section~4.2.6]{San18}.
The map on this summand is
\[
 kD e_-\otimes_k e_1\A\longrightarrow\A,\qquad
          d e_-\otimes z\longmapsto dz .
\]
Indeed the head of $\A$ for this bimodule structure is the
sum of $\hd_D(W)\otimes W^*$ over $W=1,V$. Indeed, first
factor out the radical on the right, then take the head on
the left over $kD$. The map is nonzero on the indicated
summand of the head since $e_1V$ maps onto $\hd_D(V)$.
Both factors carry conjugation by $a$. This extends the
action to the group generated by $D\times \mathfrak{A}_5^{\mathrm{op}}$
and the simultaneous action of $a$. The module remains
projective since the index is $4$. By~\eqref{eq:crossedrad}
restriction preserves the head. The required summand of
the head occurs once.

When passing to right modules by inversion, replace $e_1$
by its image under inversion. The resulting idempotent,
again denoted by $e_1$, selects the line mapping onto the
head of the right $kD$-module. Multiplication now takes
the form $\A e_1\otimes_k e_- kD\to\A$.
This is the convention in Appendix~\ref{app:heldimages}.
\par
\noindent
Tensoring over $k\mathfrak{A}_5$ with $S$ gives $kD e_-\otimes U$
with diagonal action of $a$, with $Q$ on $U$ and $D$
on the first factor. Thus the induced term is
\[
 \mathcal{L}(U)=\Ind_J^H(kD e_-\otimes U)
       =\Ind_{F\times\langle s\rangle}^H (U\boxtimes \mathrm{sgn}).
\]
The $Q$-action here is exactly the one from the regular
$kQ$ in the local bimodule. The choice of the equivariant cover
matters for the $a$-action on $U$.

$e_-(1-b)S$ is projective over $kF$.
Indeed, if $b_G$ is the principal block idempotent, then
$(1-b)b_G\in(kG)^Q$ and $\mathrm{Br}_Q((1-b)b_G)=0$
by Brauer's third main theorem~\cite[Theorem~6.3.14]{Linck}.
Here $\mathrm{Br}_Q(b_G)$ is the principal block idempotent
of $k\Cent_G(Q)$. Since $Q$ has prime order, $(1-b)b_G$ is a
relative trace from $1$. Acting on $S$ and composing with
the inclusion and projection of $(1-b)S$ expresses the
identity of $(1-b)S$ as such a trace. Hence $(1-b)S$ is
projective over $kQ$ by Higman's criterion. The claim
follows since $Q$ is Sylow in $F$ and $e_-$ gives a
direct summand over $kF$.

The functor $U\mapsto\mathcal{L}(U)$ and its right adjoint, restriction followed by
projection to the $(-1)$-eigenspace of $s$, both preserve
projectives. Thus for $S=S_i$, adjunction
and the decomposition of $S_i|_H$ give, naturally under
precomposition on $U$,
\begin{equation}
 \st_H(L_i,C_i)
 \ \simeq\ \st_F(U,e_-C_i)
 \ \simeq\ \st_F\bigl(U,U\oplus(U\otimes\alpha^2)\bigr).
 \tag{1}
\end{equation}
Projective summands of $U$ may henceforth be dropped.

\paragraph{Recovering the summands of $U$.}
Write $q$ for a generator of $Q$ and $x=\log(q)$, truncated
after degree $4$ in $q-1$. Then $x^5=0$ and
$axa^{-1}=2x$. The indecomposable nonprojective $kF$-modules are
uniserial modules $U_\ell(\lambda)$ of length $1\le\ell<5$ with
successive weights $\lambda,\lambda\alpha,\ldots,
\lambda\alpha^{\ell-1}$ on the powers of $x$ from a generator.
Indeed $x$ sends each eigenspace of $a$ to the one with
weight multiplied by $\alpha$. It is therefore possible to choose a
Jordan basis of eigenvectors of $a$, by taking homogeneous
complements in the kernels and images of powers of $x$.
The blocks of length $5$ give the projectives.

Each $\mathcal{L}(U_\ell(\lambda))$ is absolutely indecomposable
of dimension $30\ell$. Its restriction to $P$ is a sum of six
conjugates of $kP/(q-1)^\ell kP$, one for each line.
Each is indecomposable by locality and has that line as the unique
line on which restriction is nonfree. Krull--Schmidt and transitivity
give the assertion, and none of the six summands is projective.
The head of $\mathcal{L}(U_\ell(\lambda))$ has dimension $6$
and the scalar $a$ acts on it by
$\lambda(a)$. Indeed the head is obtained by taking $P$-coinvariants,
then reading the induced representation of the complement, where
$a$ is central.
\par
\subsection*{The orbit of the differential}
The dimensions of the modules and their heads give
\[
\begin{array}{c|c}
 i & \text{nonprojective part of }U\\\midrule
 1,3&0\\
 6,7& U_1(\lambda)\\
 9& U_1(\lambda)^{\oplus2}\\
 10& U_3(\lambda)^{\oplus2}\\
 2& U_1(\lambda)\oplus U_3(\mu),\qquad
               \lambda(a)^2=-\mu(a)^2
\end{array}
\]
Here $\lambda$ can vary with $i$. In the notation of
Sannella~\cite[p.~82]{San18}, the head and socle of $R_1$
are both $T_6\oplus T_9$.
Those of $M_1$ are $T_8^{\oplus 2}$ and
$T_2\oplus T_4\oplus T_7$. Each of these heads and socles has dimension $6$.
Thus $R_1$ and $M_1$ each account for a single summand
$\mathcal{L}(U_\ell(\lambda))$ with $\ell=1$ and
$\ell=3$, respectively, by the dimensions $30\ell$. The same
applies to their duals. For $i=9,10$ the two copies
are isomorphic, so the scalar action of $a$ on their heads
gives the same weight.
For $i=2$ the element $a^2=-I$ acts by $-1$ on $T_6,T_9$
and by $1$ on $T_2,T_4,T_7,T_8$. Indeed it acts by $-1$ on
the natural module and trivially on its determinant, its
symmetric square and the characters of order $3$. See the
table of $T_i$ in Section~\ref{spfive:held}. This gives
$\lambda(a)^2=-\mu(a)^2$.

A basis of $\st_F(U_\ell(\lambda),U_m(\mu))$ consists of the
maps sending a generator to $x^j$ times a target generator,
where
\[
    \max(0,m-\ell)\le j<\min(m,5-\ell),\qquad
                      \lambda=\mu\alpha^j.
\]
The lower bound says $x^\ell$ kills the image. The maps of
exponent at least $5-\ell$ are precisely those lifting through
the projective cover of the target, of length $5$. For equal lengths
$1,1$ or $3,3$ the possible exponents before imposing the
weight condition are respectively $0$ and $0,1$. Thus in the
stable category all endomorphisms of each of these modules
are scalars and there are no nonzero morphisms to its twist
by $\alpha^2$. Between lengths $1$ and $3$ only $2$ or $0$
is possible. Both are even, whereas for $i=2$ the two
weights have opposite values at $a^2$, even after twisting
either one by $\alpha^2$.
Consequently for $i=2,6,7,9,10$ the space in \textup{(1)}
is the regular right module for $\se_F(U)$, a product of
matrix algebras. Its units act by changes
of basis in the multiplicity spaces of the indecomposable
summands of $U$. They act transitively on the elements of full
rank in each factor. If one matrix has a nonzero kernel,
a change of basis makes the morphism zero in the stable
category on an entire summand
$\mathcal{L}(U_\ell(\lambda))$ by naturality of \textup{(1)}.

The suspension of this summand would split off the cone.
For $i=6,7$ the other summand would be $C_i$. For $i=2$
the remaining cone has dimension $110-90$ or $110-30$
modulo $25$. Indeed dimension modulo $25$ is additive on
triangles since the dimension of every projective is divisible by $|P|$.
In all three cases the cone would therefore decompose,
contrary to the last column of the first table.
For $9,10$ the two conjugate indecomposable summands of the
cone have equal dimension modulo $5$. Their sum is congruent
to $56$ or $94$, respectively, so neither has dimension
divisible by $5$. The suspension above is indecomposable of
dimension divisible by $5$, which contradicts Krull--Schmidt.

Hence an automorphism of the source in the stable category
takes one morphism to the other, so the cones are isomorphic.
For $1,3$ the source is zero. By Krull--Schmidt the ten
indecomposable summands over the splitting field correspond up to
permutations within the conjugate pairs.
\par\endgroup

\clearpage\section{Images of the Held modules}\label{app:heldimages}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\He\relax\newcommand{\He}{\mathrm{He}}
\let\hd\relax\newcommand{\hd}{\mathrm{hd}}
\let\soc\relax\newcommand{\soc}{\mathrm{soc}}
\let\Hom\relax\newcommand{\Hom}{\mathrm{Hom}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\im\relax\newcommand{\im}{\mathrm{im}}
\let\Ind\relax\newcommand{\Ind}{\mathrm{Ind}}
\let\sgn\relax\newcommand{\sgn}{\mathrm{sgn}}
\let\triv\relax\newcommand{\triv}{\mathbf{1}}
\let\at\relax\newcommand{\at}{\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/He/}{ATLAS}}
Let $G=\He$, $P=C_5^2\in\mathrm{Syl}_5(G)$,
$H=\Norm_G(P)=P:E$. Work over $k=\overline{\mathbb{F}}_5$.
Use the stable equivalence between the principal blocks
induced by the two-term complex of Craven and
Rouquier~\cite[Section~3.3.1]{ar10101378}, with the
simultaneous action of Appendix~\ref{app:heldouter}.
On the stable categories compose it with the inverse of
the perverse equivalence for the function in the table of
Section~\ref{spfive:held}. This appendix determines the ten
images of simple modules in that table without using the
isomorphisms in Sannella~\cite[Section~4.2]{San18}.

Use right modules with $p^g=g^{-1}pg$ on $P$, equivalently
left modules via inversion. Thus the element acting as $2I$ on the right is the inverse of the one acting as $2I$ by left conjugation in Appendix~\ref{app:held}. Let $V$ be this representation of
$E=4.\mathfrak{A}_4$, $\delta=\det V$, $W=\mathrm{Sym}^2 V$,
and let $\eta$ be a linear character of order $3$. Use the
indices $i$, modules $T_i,S_i$ and perversities of that table,
with the numbering of Appendix~\ref{app:held} for the
modules over $\mathbb{F}_5$. For each exponent $\pm1$ take
both simples over $k$. The order of the two
modules of each repeated degree is unspecified. First determine the
restrictions needed for $1,3,7,6,9$, then the differentials
on the terms induced from the normaliser of a subgroup $Q$ of order $5$. Obtain the
images for $10,2$ by restricting projectives at perversities
$4,7$, respectively.

\paragraph{Two permutation characters.}
Use the ordinary and Brauer tables of $G$ in the GAP
Character Table Library~\cite{GAP,CTblLib}, the coset characters of degrees
$2058,8330$ and the \at\ representation of degree $153$
over $\mathbb{F}_{25}$. Write $A,A'$ for the two simple
modules of dimension $51$, and $B,B'$ for those of dimension
$153$, in the order of the Brauer table. Let
$U_0=k\oplus A\oplus A'$.
There is one class of elements of order $5$. Induce the
trivial character of each of the first two maximal subgroups
in the library table. Take scalar products with the ordinary
characters of the principal block and multiply the resulting
rows of multiplicities on the right by the decomposition
matrix of the block. In the Grothendieck group the two
summands in the principal block have classes
\[
 [U_0],\qquad 2[U_0]+[S_7].
\]
In the first module $k$ splits off by the index. The
augmentation complement is defined over $\FF_5$.
Frobenius interchanges its two composition factors. They form
a direct sum since a nonsplit module of length $2$ would
have an invariant simple head.
The two summands lift to summands of the permutation lattice.
Indeed the matrices with entries constant on each orbit of
pairs form the endomorphism algebra, so endomorphisms lift.
Idempotents then lift over the complete valuation ring.
The two ordinary characters are $2,3$, respectively. Indeed
the component of the permutation character in the principal
block is $\chi_1+\chi_2+\chi_3$, and $\chi_2,\chi_3$ reduce to $A,A'$.
Both these characters have value $1$ on elements of order $5$.
Consequently each restriction to $P$ is $k$ plus a free $kP$-module.
Indeed the lifted restrictions are permutation lattices by
Krull--Schmidt for the transitive $P$-sets. Each nonidentity element of $P$
fixes one point. Hence there is one $P$-fixed point and no orbit of length $5$.

Thus each restriction to $H$ has a unique nonprojective
indecomposable summand and it has dimension $1$. Indeed
the restriction is a summand of the induction of its
restriction to $P$. Here $k[H/P]$ is semisimple, and exactly
one copy of $k$ remains on $P$ after removing free summands.
The two linear characters are distinct and nontrivial by
Green correspondence for vertex $P$, also applied to $k$.
The Brauer characters of $A,A',B,B',S_6$ have numbers
$2,3,5,6,19$. The products with index pairs $(2,2),(3,3),(2,5),(3,6)$
have constituents of degree $1275$ numbered $(11,13),(11,12),12,13$,
respectively, each of defect $0$ and multiplicity $1$.
Removing them gives
\[
 A^2=A',\quad (A')^2=A,\qquad AB=A'B'=S_6
 \qquad\text{modulo projectives}.
\]
Here products denote tensor products. The single remaining
factor in each case is simple. Restriction to $H$ therefore
gives two distinct nontrivial linear characters which are
squares of one another. They are $\eta^{\pm1}$. The last two
products now give the restrictions of $B,B'$ modulo projectives
as the two twists of $S_6|_H$ by these characters.

\par
\paragraph{Restriction of the simple module of dimension $4249$.}
In diagonal coordinates let $P=Q\times R=\langle q\rangle\times
\langle r\rangle$, $a=2I$, $s=\operatorname{diag}(1,-1)$.
The six lines form one orbit, with
$\Norm_H(Q)=P:\langle a,s\rangle$. Set
\[
 D=R:\langle s\rangle,\qquad F=Q:\langle a\rangle,\qquad
 D_+=\Ind_{F\times\langle s\rangle}^H k.
\]
Write $Z$ for the summand in the principal block of the
permutation module of degree $8330$.
The three factors of $U_0$ occur in both its head and socle.
Indeed the first three ordinary characters have scalar
product $1$ with the coset character. A fixed vector for
the point stabiliser can be chosen primitive in each lattice,
so remains nonzero on reduction. Apply reciprocity and use
self-duality of the permutation module and of $U_0$.
None of these simples can split off, since a point stabiliser
has Sylow subgroup of order $5$
whereas they have vertex $P$. Thus there is a section
\[
 U_0\ \subset\ \ker(Z\twoheadrightarrow U_0),\qquad
 \ker(Z\twoheadrightarrow U_0)/U_0\simeq S_7 .
\]

The set of $8330$ cosets has five $Q$-fixed points and
no $P$-fixed point. Each $Q$-fixed point thus has stabiliser
$Q$ in $P$, and the five points form one $P$-orbit. There is
one such orbit for each line and they form one $H$-orbit.
A point stabiliser in $H$ contains $Q$ and has order $40$
in $\Norm_H(Q)$. By conjugacy of complements to $P/Q$ in $\Norm_H(Q)/Q$ it is conjugate to
$F\times\langle s\rangle$, so the permutation module of
this orbit is $D_+$. Its restriction to $P$ is a sum of
six pairwise nonisomorphic indecomposable modules permuted
transitively by $H$, so $D_+$ is indecomposable. The
permutation modules of the other orbits are projective
over $kH$.
As $\dim Z=4455\equiv5\pmod{25}$,
the unique nonprojective summand belongs to $Z|_H$.

Let $U=1+\eta+\eta^2$, with plus denoting direct sum.
After removal of projective summands, $S_7|_H$ is
\[
 C_7=\ker(D_+\twoheadrightarrow U)/U_{\soc},
 \qquad \dim C_7=24.                                      \tag{1}
\]
Here the three simples each occur once in the head and socle of
$D_+$, by adjunction and duality. For the cancellation, first
note that $Z$ has no projective summand. Multiplying the
Cartan matrix by the column of dimensions of the simple
modules gives
$43350,11900,11900,40850$ for the covers of $k,A,A',S_7$,
respectively, all larger than $\dim Z$.
Thus the given maps to the head and from the socle are
nonzero on each simple component in the stable category.
A nonzero map to a simple factoring through a projective
would split off its cover, and dually for a map from a
simple. Restriction to $H$ is faithful on the stable
category since the index is prime to $5$. Indeed summing
the conjugates of an $H$-map through a projective over
coset representatives gives a map through the induced
projective, and for a $G$-map the sum is the index times
the map.
Cancel the projective parts at each end of the section by splitting.
On the remaining middle module $D_+\oplus P'$ with $P'$ projective
the quotient map restricts to a surjection on $D_+$,
since each component is nonzero in the stable category.
Its component on $P'$ can be eliminated by lifting.
For the same reason the inclusion projects injectively
into $D_+$, and its component into $P'$ can be eliminated by
injectivity. This proves (1).

\paragraph{Restriction of the simple module of dimension $6528$.}
For the matrix calculation use the standard generators of
\at\ in the representation $153a$ over
$\mathbb{F}_{25}$. The matrices satisfy the relations in
the \at\ presentation for these generators.
Let $g,h$ be the two generator matrices. Among the $25$ matrices
$g+h+cI$ with $c\in\mathbb{F}_{25}$ there is a matrix of rank $152$
with the following property. For nonzero vectors $u,v$ in its
right and left kernels, the spaces generated by $u$ under left
multiplication and by $v$ under right multiplication by $g,h$
both have dimension $153$. These dimensions are obtained by
adjoining images under both generators until the spans cease to grow.
By Cayley--Hamilton the adjugate, a nonzero multiple of $uv$,
belongs to the algebra generated by $g,h$. Multiplication on both
sides therefore gives the full matrix algebra, proving absolute
irreducibility.
Apply the words for maximal subgroup $11$ simultaneously in
this representation and the permutation action of degree $2058$.
The images in the permutation group generate a subgroup
of order $1200$ with normal Sylow subgroup $P$. In the permutation
action the centraliser of $Q$ has order $300$ and derived
subgroup $\mathfrak{A}_5$, so $\Cent_G(Q)=Q\times \mathfrak{A}_5$. Thus $\Cent_G(P)=P$,
since a subgroup of order $5$ in $\mathfrak{A}_5$ is self-centralising.
The subgroup of order $1200$ is the full normaliser. Indeed the
$5'$-part of $\lvert\mathrm{GL}_2(5)\rvert$ is $96$,
and a normaliser of order $2400$ would give
$\lvert G:\Norm_G(P)\rvert\equiv3\pmod5$.
Take a complement $E$ and choose a basis $q,r$ of $P$
in which conjugation by $E$ gives the matrix group of
Section~\ref{spfive:held}. Express $q,r$ and the four
generators of $E$ as words in the subgroup generators and
evaluate them on the module. In these coordinates $r$ and $s$
both belong to the derived subgroup of $\Cent_G(Q)$.

The norm $\sum_{p\in P}p$ has rank $5$. Average a section of
the quotient by its kernel over $E$. The $25$ translates of
the image span a free $kP$-module of rank $5$, since the socle
of the induced free module maps injectively by the choice of
section. This $H$-submodule is projective since $P$ is Sylow.
The quotient has dimension $28$ and its norm vanishes, so it
has no projective summand.
Among its three twists by $1,\eta,\eta^2$, precisely one has
the same head as its dual, with head $V+\delta V$. By the tensor
products above and self-duality of $S_6$ this gives $C_6$, the
restriction of $S_6$ to $H$ with projective summands removed.
The other two twists give the restrictions of $B,B'$ modulo projectives.

\par
\paragraph{The differential for a subgroup of order $5$.}
Use the local construction of Appendices~\ref{app:held}
and~\ref{app:heldouter}. Let $V_3$ be the quotient of the
augmentation submodule on five points by the constants
for $\mathfrak{A}_5$, and let $e_-=(1-s)/2$. As proved in
Section~\ref{spfive:held}, the principal block of $k\mathfrak{A}_5$
has no projective summand as a $(k\mathfrak{A}_5,kD)$-bimodule.
The rule of Craven and
Rouquier~\cite[Section~3.3.1]{ar10101378} selects the
summand of its projective cover corresponding to
$\sgn,V_3$ with multiplicity $1$. Use the $a$-fixed
primitive idempotent $e_1$ in $e_-k\mathfrak{A}_5 b e_-$, where $b$
is the principal block idempotent. In the convention for
right modules $V_3e_1$ maps onto the head of $V_3|_D$,
which affords the sign character. The multiplication map
in that subsection gives, for a simple module $S$ in the
principal block of $G$, the following term in degree $-1$
\[
 {\mathcal{L}}(U_S)=\Ind_{F\times\langle s\rangle}^H
           (U_S\boxtimes\sgn),\qquad U_S=S e_1 .
\]
By the calculation with the matrix unit and the relative
trace in Appendix~\ref{app:held}, the $kF$-module $Se_-$
is isomorphic in the stable category to the sum of $U_S$
and its twist by the character of order $2$ of $F/Q$.
For $i=1,3$ the restrictions to $H$ are sums of linear
characters trivial on $s$, modulo projectives. Thus the
terms in degree $-1$ are zero in the stable category.

To distinguish the two weights, compute the Tate cohomology
group $Y=\ker(q-1)/\im(q-1)^4$ on $C=C_7,C_6$, or equivalently
on the original simple. In the latter description $\mathfrak{A}_5$ acts
on $Y$. The calculation gives
\[
\begin{array}{c|c|c|c|c}
 C &(\operatorname{rank}_{Ce_-}(q-1)^j)_{j=0}^4
 &\dim Y&\dim(\hd_DY)e_-&a\text{ on }(\hd_DY)e_-\\\hline
 C_7&(12,8,6,4,2)&5&1&2\\
 C_6&(12,8,6,4,2)&3&1&3
\end{array}
\]
The successive rank differences are $4,2,2,2$.
Thus $Ce_-$ has two Jordan blocks of length $5$ and two
of length $1$, and $U_S$ has just one nonprojective
summand, of dimension $1$. By that relative trace calculation $Y$
has no constituent of defect $0$ as an $\mathfrak{A}_5$-module.
Since $\dim Ye_-=2$, it has exactly one factor $V_3$.
Take a composition series of $k\mathfrak{A}_5$-modules and let $Y'$ be the term with
successive quotient $V_3$. The map $Y'e_-\to V_3e_-$ is
an isomorphism, and $Y'e_-=Ye_-$. The image of
$(\operatorname{rad}_D Y')e_-$ in $V_3e_-$ is the
one-dimensional space $(\operatorname{rad}_D V_3)e_-$, since taking
$D$-radicals preserves surjections. By the table
$(\operatorname{rad}_D Y)e_-$ also has dimension $1$.
Thus $Ye_1$ maps isomorphically onto $(\hd_DY)e_-$.

By adjunction as in \textup{(1)} of Appendix~\ref{app:held},
the space of morphisms from the induced module to $C$ in
the stable category has dimension $1$, since the two
weights differ. The differential cannot be zero there,
for then the cone would have two nonzero summands whereas
the functor on stable categories is an equivalence.
Lift a generator of $(\hd_D Y)e_-$ to $\ker(q-1)$,
averaging for the specified eigenvalues of $s$ and $a$,
and induce. The map before induction is nonzero on Tate
cohomology, so it is nonzero in the stable category, as
is its adjoint. Twisting by $\eta^{\pm1}$ leaves the
actions of $s,a$ unchanged, giving the maps for $9$ as well.

\paragraph{The two kernels.}
Adjoin a projective cover of $C$ to the map from the induced
module, making it surjective. Let $K$ be the kernel with projective
summands removed. The cone in the stable category is $K[1]$. Compute the
kernel for the complex of Craven and Rouquier~\cite[Section~3.1.2]{ar10101378}
by duality. Start at $T_i^*$. For $j=\pi(i),\ldots,1$
take the cover $P_j$ of the current
module with kernel $L$, and let $L'$ be the $kH$-submodule generated
by the isotypic components of $L|_E$ for $T_b^*$ with
$\pi(b)\ge j$. Since $E$ is a complement of order prime
to $5$, $L/L'$ is the largest quotient of $L$ with all
composition factors of the form $T_b^*$ for $\pi(b)<j$.
For $j>1$ continue with $L'$, and for $j=1$ set
$K'=(P_1/L')^*$. Thus $K'$ is the kernel in degree $-1$,
and the complex of Craven and Rouquier is isomorphic to
$K'[1]$ in the stable category.
To compare $K'$ with $K$ solve the linear equations
$A_gZ=ZB_g$, where $A_g,B_g$ are the matrices on $K',K$
of each of the six generators $g$. Taking linear combinations
of a basis of solutions over $\mathbb{F}_{25}$ gives the
following ranks, equal to the dimensions of both modules.
\[
\begin{array}{c|c|c|c}
 i&\dim P_j\text{ in order}&\dim L'\text{ in order}&
 \text{rank of intertwiner}\\\hline
 7&75,150,225&72,78,144&81\\
 6,\ 9_a,\ 9_b&50,75,100,125,150&47,27,73,52,98&52
\end{array}
\]
For any $i$ and $h\ge\pi(i)$ the inequalities
$\min(h,\pi(b))\ge j$ and $\pi(b)\ge j$ are equivalent for
$1\le j\le\pi(i)$. Thus the perverse complex for $T_i$ is
unchanged by truncating the perversity at $h$.

\par
\paragraph{Images of two more simple modules from restricted projectives.}
Let $A$ be the basic algebra of the principal block of $G$
and $B$ that of the algebra obtained from $kH$ with perversity
$\min(h,\pi)$. Use left modules, passing from right
group modules by inversion.
Compose the stable equivalence with the inverse of the
perverse equivalence of perversity $\min(h,\pi)$ and let
$N$ be the $(B,A)$-bimodule representing the composite in the
singularity category, with projective bimodule summands removed,
as in Craven and Rouquier~\cite[Section~3.2.1]{ar10101378}.
Indeed $B\otimes_k A^{\mathrm{op}}$ is symmetric, so such a
module representative exists by Rickard~\cite[Theorem~2.1]{hfRickard}.
Restriction to either factor preserves perfect complexes, and
the complex of the composite is perfect on either side.
Thus $N$ has finite projective dimension, hence is projective,
on each side. Tensoring with $N$ and with its dual induces
inverse equivalences of stable categories. The algebras are
symmetric and indecomposable with no simple projective modules,
and $k$ is
algebraically closed. Thus $N$ is indecomposable and the images
of simple modules under $N\otimes_A-$ and its adjoint are
indecomposable and nonprojective by
Linckelmann~\cite[Theorem~2.1(i),(ii)]{hfLinck}.

Omit the corresponding simple modules with $\pi<h$ and
write $e,f$ for the remaining sums of idempotents in $A,B$.
Suppose the projective covers $P_i,Q_i$ of one of the
omitted pairs satisfy $eP_i\simeq eS$ and $fQ_i\simeq fT$
for remaining simples $S,T$. Then $NS\simeq T$, with
$NX=N\otimes_A X$, by the argument with the bimodule $fN$
in Section~\ref{ff:five}. Indeed $N$ and its adjoint send
the omitted simples to one another, and $NS$ has no projective
summand as required there. Hence $fNS\simeq fNP_i\simeq fT$
and neither the head nor the socle of $NS$ contains an
omitted simple.
The argument applies separately to both
constituents of a conjugate pair.

Use the elementary equivalences of Craven and
Rouquier~\cite[Sections~3.1.1--3.1.3]{ar10101378}, with
perversity $1$ on the simples of perversity at least $j$
and $0$ elsewhere, successively for $j=1,\ldots,h$.
Indeed, for the common filtration by the values of $\pi$
the shifts on each successive quotient add to
$\min(h,\pi(i))$ at $i$. Composing with the inverse of
the given perverse equivalence therefore gives a perverse
equivalence of perversity $0$ on every quotient, hence
a Morita equivalence preserving the labels.

To compute $fQ_i$, at each step $j>\pi(i)$ restrict to the
idempotents of the simples of perversity at least $j$ and take
the kernel of a projective cover there. In the elementary
equivalence let $W'$ be
the sum of the projectives of perversity at least $j$, which
are stalk complexes with a common shift. A projective $X$ of smaller perversity
is replaced by the cone $X'$ of a minimal right
$\operatorname{add}(W')$-approximation $Y\to X$.
Applying $\Hom(W',-)$ gives a projective cover, and its kernel
is $\Hom(W'[1],X')$ since $\Hom(W',X[-1])=0$.
At each stage use the
corresponding idempotent subalgebra of $kH$. To compute its
maps between projectives, choose an $E$-stable complement
of the square of the augmentation ideal in the augmentation
ideal of $kP$. Its basis generates $kP$ and the fifth
powers vanish. Thus $kP$ is the truncated polynomial algebra
on this copy of $V$. In degree $d$ the maps from the
projective for $T_b$ to that for $T_c$ are
$\Hom_E(T_b,(kP)_d\otimes T_c)$ by reciprocity. Compose them
by multiplication in $kP$. For a projective cover take
bases modulo the images of maps of positive degree, which
span the radical since the degree $0$ quotient is
semisimple. This gives the successive lengths below.
The column for $eP_i$ follows from the Cartan matrix of $G$.
\[
\begin{array}{c|c|c|c|c}
 h&i&eP_i&\text{successive lengths}&fQ_i\\\hline
 4&3_a,3_b&3197_a,3197_b&13,22,22,1&T_{10a},T_{10b}\\
 7&7&10860&32,15,6,1&T_2
\end{array}
\]
At $h=4$ the omitted indices are $1,3,7$, including both
constituents of $3$. This gives the two pairs at $10$.
Their perverse complexes are unchanged for all $h\ge 4$.
At $h=7$ it is therefore possible to omit $10$ as well as $1,3,7,6,9$
and obtain the pair at $2$. Truncation at $7$ leaves its
perverse complex unchanged as well, giving all ten pairs at $h=8$.

\paragraph{The outer action and the stable Grothendieck group.}
The pairs used in Section~\ref{spfive:held} and
Appendix~\ref{app:heldouter} form an invariant set under
the simultaneous action. Indeed, in the class fusion
from $\He$ to $\He.2$ the Brauer characters of degrees
$51,153,3197$ are nonconstant on some fibres consisting of
$5$-regular classes. Thus the automorphism interchanges the
two characters of each degree. On the normaliser it inverts
$\eta$ and fixes $V,\delta,W$ up to isomorphism. Either
bijection between two orbits of size $2$ is equivariant.
This argument uses the original complex inducing the stable
equivalence, so the action and the specified isomorphism
after applying the Brauer construction at the defect group
are unchanged.
Use the two projective covers with local indices $1,6$
in Section~\ref{spfive:held}. On the four remaining
vertices, remove the twist by the determinant as there.
Then $\Omega^{-2}fQ_1\simeq W$ and $eP_1$ is the simple
module of dimension $104$ restricted to the corner.
In the order $W,\lambda,\bar\lambda,V$ the product of the
Cartan matrix with $(1,6,6,10)^{\mathrm{t}}$ is
$(60,30,30,45)^{\mathrm{t}}$. Hence these four values
$1,6,6,10$ on the simples define a homomorphism from the
stable Grothendieck group to $\mathbb{Z}/15\mathbb{Z}$.
Since two cosyzygies preserve the class, its pullback has
first value $1$ in the order $4,8,9,17$ of the Brauer table.
If its values are $(1,x,y,z)$, then this vector annihilates
the corresponding Cartan matrix. Subtraction of the second
and third equations gives $x=y$ and the first gives
$z=-4-4x$. The second and fourth give $3x=-6$ and
$8x=-11$ modulo $15$. Since $8$ is invertible modulo $15$, the unique solution is $(1,x,y,z)=(1,8,8,9)$.

\par\endgroup

\clearpage\section{The outer automorphism of the Held group}\label{app:heldouter}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}

Let $k$ be algebraically closed of characteristic $5$,
$G=\mathrm{He}$, $\widetilde G=\operatorname{Aut}(G)=G.2$,
$P\in\mathrm{Syl}_5(G)$, $H=\Norm_G(P)$ and
$\widetilde H=\Norm_{\widetilde G}(P)$. Write $b_G,b_H$ for the
principal block idempotents of $kG,kH$. Use left modules.
Using the calculations in Section~\ref{spfive:held} and
the ten isomorphisms in the stable category in
Appendix~\ref{app:heldimages}, this appendix lifts the given stable
equivalence to a splendid Rickard equivalence equivariant
for the group
\[
 {\mathcal{D}}=(H\times G^{\mathrm{op}})\Delta\widetilde H
   \ \subset\ \widetilde H\times\widetilde G^{\mathrm{op}}.
\]
At $\Delta P$ its Brauer construction is the regular
$kP$-bimodule in degree $0$, with $\widetilde H$ acting by
conjugation. This gives a derived equivalence of the principal
blocks of $\widetilde G,\widetilde H$ and the graded derived
equivalences in \eqref{eq:brauercompat} for extensions of
index prime to $5$.

\paragraph{The simultaneous action.}
Use the coordinates of Section~\ref{spfive:held}, with the action by left conjugation. Let
$E=4.\mathfrak{A}_4$ and $\widetilde E=\Norm_{\operatorname{GL}_2(5)}(E)=4.\mathfrak{S}_4$.
The \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/He/}{ATLAS
lists of maximal subgroups of $\mathrm{He}$ and $\mathrm{He}.2$}
give $5^2:4.\mathfrak{A}_4$ and $5^2:4.\mathfrak{S}_4$, respectively. They are the
normalisers, by maximality and normality of their Sylow $5$-subgroups.
The complement $E$ acts faithfully since $\Cent_G(P)=P$.
By Schur--Zassenhaus there is a complement to $P$ in
$\widetilde H$ containing $E$. A nontrivial kernel of its
action would have order $2$ and centralise $E$. This would
give $E\times C_2$, whose quotient
by its centre is $\mathfrak{A}_4$, whereas $4.\mathfrak{S}_4$ has central quotient $\mathfrak{S}_4$.
Thus $\widetilde H=P:\widetilde E$. Indeed the projective normaliser of
$\mathfrak{A}_4$ in $\mathfrak{S}_5=\operatorname{PGL}_2(5)$ is the $\mathfrak{S}_4$ fixing its
unique fixed point, and $E$ contains all scalars.
Use the element $x=\operatorname{diag}(1,2)$ of order $4$.
It lies in $\widetilde E-E$, with $x^2\in E$.
In fact every involution in $\operatorname{GL}_2(5)$ has square
determinant, and the subgroup of $\widetilde E$ with square
determinant is $E$. Thus one cannot choose an outer involution in
$\widetilde H$.

Let $V$ be the natural module for $E$. Conjugation by $x$ fixes $V,\det V,\mathrm{Sym}^2V$ up to
isomorphism, and interchanges the two characters of order $3$,
since an odd element of $\mathfrak{S}_4$ inverts $\mathfrak{A}_4/V_4$. In particular
it preserves all eight truncations of the perversity
function and interchanges the two projectives labelled
$\lambda,\bar\lambda$ in Section~\ref{spfive:held}.
The orbits on the Brauer characters of the principal block
of $G$ are
\[
 1,\ \{2,3\},\ 4,\ \{5,6\},\ \{8,9\},\
 \{14,15\},\ 17,\ 18,\ 19,\ 24.
\]
To obtain these orbits, restrict the Brauer characters
of $\widetilde G$ in the GAP Character Table
Library~\cite{GAP,CTblLib}. In each of the three pairs of
degrees $51,153,3197$ among the ten known simple modules
the two modules are interchanged on both sides.
The fourth pair, of degree $925$, belongs to the four remaining
vertices.

\paragraph{The action on the complex inducing the stable equivalence.}
Use the construction of
Craven and Rouquier~\cite[\S3.3.1]{ar10101378},
as in Sannella~\cite[\S4.2]{San18}. There is one $H$-orbit of lines in $P$. Take the
line $Q$ fixed pointwise by $x$ and the other coordinate line
$Q'$. The stabiliser $E_Q$ is the diagonal group of order $8$
in $E$. Thus $Q'\rtimes E_Q$ is an $x$-invariant complement
to $Q$ in $\Norm_H(Q)$. In $\Cent_G(Q)=Q\times \mathfrak{A}_5$ the second
factor is characteristic, and $\Cent_H(Q)=Q\times D_{10}$ has
characteristic $D_{10}$ generated by its involutions.
The product of $\mathfrak{A}_5$ with the chosen complement in $\Norm_H(Q)$
is an $x$-invariant complement in $\Norm_G(Q)$. Here
$\Norm_G(Q)=\Cent_G(Q)\Norm_H(Q)$ follows from Sylow conjugacy in $\Cent_G(Q)$.

By Section~\ref{spfive:held} the principal block of
$k\mathfrak{A}_5$ has no projective summand as a
$(kD_{10},k\mathfrak{A}_5)$-bimodule, and the
rule in~\cite[\S3.3.1]{ar10101378} selects the component for
the sign and the simple of dimension $3$.
Use the multiplication map of Section~\ref{spfive:held}, in
the convention for restriction to $H$. Write $a=2I$, $s=x^2$,
$e_-=(1-s)/2$, and let $e_1$ be the image under inversion of
the primitive idempotent used there, as in Appendix~\ref{app:held}.
Thus $e_1$ is $a$-invariant and belongs to the $e_-$ corner of
the principal block of $\mathfrak{A}_5$.
Inversion commutes with conjugation, so $e_1$ is also
$x$-invariant by the calculation of Section~\ref{spfive:held}.
Multiplication
\[
 kD_{10}e_-\otimes_k e_1k\mathfrak{A}_5\longrightarrow k\mathfrak{A}_5 b_0
\]
commutes with simultaneous conjugation by $a,x$, where
$b_0$ is the principal block idempotent of $k\mathfrak{A}_5$.
Conjugation by $s$ agrees with the action of $\Delta s$
on the bimodule since $se_-=-e_-$ and $e_1s=-e_1$.
Tensor with the regular $kQ$ with its natural action. Since
$E_Q=\langle a,s\rangle$, this gives the map with the required
action of the stabiliser of $\Delta Q$ in $\mathcal{D}$.
Induce from that stabiliser and use adjunction and block projection.
Restriction to $H\times G^{\mathrm{op}}$ gives just one induced term,
since the stabiliser contains $\Delta x$.
In degree $0$ the map lands in $b_H kG b_G$ with its given
conjugation action. Denote the resulting $\mathcal{D}$-complex by
$M$. Its restriction to $H\times G^{\mathrm{op}}$ is the
splendid complex inducing the stable equivalence of
Appendix~\ref{app:heldimages}. At $\Delta P$ the term
induced from the stabiliser of $\Delta Q$ vanishes under
the Brauer construction since its vertices have order at
most $5$. In degree $0$ the fixed elements of the group
basis are precisely $\Cent_G(P)=P$. Both block idempotents
act as the identity on $kP$.

\paragraph{Invariance of the tilting complex over the normaliser.}
First let the cyclic group
$X=\langle u\rangle=C_4$ act on both algebras by conjugation with $x$ and on $M$ by $\Delta x$.
For the results on equivariant perverse equivalences use the
numbering of the
journal version of the paper of Craven and Rouquier~\cite{ar10101378}.

Let $B=b_HkH$ and let $\pi$ be the perversity function in
the table of Section~\ref{spfive:held}. This function
is constant on $X$-orbits by the permutation of simple
modules calculated above, and $|X|=4$ is invertible in $k$.
The perverse equivalence
$F:D^b(B_\pi)\to D^b(B)$ has an $X$-equivariant realisation
with the induced action on $B_\pi$, by
\cite[Proposition~4.26]{ar10101378}. It suffices to pass to basic
algebras with an action of $X$. Indeed, on an invariant basic
projective generator choose an action of the cyclic
group as follows. Let $v$ be a $k$-linear chain isomorphism
on a minimal
complex such that $v(am)={}^{x}a\,v(m)$ for the action of the
algebra. Then $v^4$ is an invertible endomorphism of the complex. It admits an
inverse fourth root $b(v^4)$ polynomial in $v^4$, by lifting
roots on each primary factor over $k$. Then $b(v^4)v$ has fourth
power equal to the identity. A homotopy isomorphism of minimal complexes is a chain
isomorphism. These observations apply equally to invariant tilting
objects below.

Consider $F^{-1}M$ from the global block to
$B_\pi$. The changes of tilting complex in
Section~\ref{spfive:held} are on the normaliser side. After
removing the ten known pairs, the four remaining projectives
correspond under $F$ to the original projectives shifted by
$[8]$. The shift by $[2]$ for the two cosyzygies commutes
with the action. After tensoring all four projectives with
the determinant character, the summands of the tilting
complex in that subsection are
\[
  [Q_W\longrightarrow Q_\lambda\oplus Q_{\bar\lambda}],
  \qquad [Q_V\longrightarrow Q_i]\quad(i=\lambda,\bar\lambda),
  \qquad Q_V .
\]
The maps have polynomial degrees $2$ and $5$, respectively, and
the spaces for their individual components in these degrees have
dimension $1$. Via $F$ the action on these
projectives can be computed using the $\widetilde E$-invariant section of
the first radical layer in Section~\ref{spfive:held}.
It preserves polynomial degrees and interchanges
$\lambda,\bar\lambda$. Rescaling the targets fixes the
first and last summands up to isomorphism and interchanges
the other two. Thus the pairs at
$4,17$ can be removed equivariantly. The last equivalence is Morita
by the calculation for two simples in Section~\ref{spfive:held}.

Lift the inverse stable functor, with source $B_\pi$, and
invert the lift. Start with the Morita equivalence just
obtained and lift through the successive corners in reverse
order, using Hu and Xi~\cite[Proposition~4.5 and
Theorem~1.2]{ar14127301}. At each step the equivalence on
the corner therefore already lifts. To complete the tilting
complexes one uses minimal right approximations and then minimal
left approximations~\cite[Propositions~4.1 and~4.3 and the proof of Proposition~4.5, pp.~85--87]{ar14127301}. The action preserves
their cones up to isomorphism by uniqueness of minimal approximations.
The algebras are symmetric with separable semisimple
quotients, the idempotents are $\nu$-stable and the deleted
simples correspond in both directions, as required for
\cite[Lemma~3.4 and Theorem~1.2]{ar14127301}. Thus, as in
Section~\ref{spfive:section}, the action preserves the
additive category generated by the summands of the resulting
tilting complex of left $B_\pi$-modules.

Work with basic algebras with their $X$-actions. The
preceding argument gives a two-sided tilting complex $T$
inducing the stable functor of $F^{-1}M$. On restriction to the left the minimal
complex admits the action of $X$ constructed above.
Represent $F^{-1}M$ in the singularity category of the skew
group algebra by a bimodule $N$ with $X$-action, truncating
a projective resolution there and absorbing the shift by
syzygies or cosyzygies. It is projective on each side since
the complex is perfect on both sides. Now arrange $T\simeq N$
in the singularity category of bimodules after forgetting
the action. Represent
$T^{-1}\otimes_{B_\pi}^{\mathbf{L}}N$ in the same way and remove
projective bimodule summands. Its tensor functor fixes the
isomorphism classes of the simple modules in the stable
category. The basic algebra of the principal block of $G$
is indecomposable, symmetric and split, and has no simple
projective module. Thus by Linckelmann~\cite[Theorem~2.1(i)--(iii)]{hfLinck}
the bimodule induces a Morita equivalence.
Composing $T$ on the right with this bimodule gives the
desired isomorphism. It preserves the complex on the left
up to isomorphism since the algebra on the right is basic.
Apply \cite[Proposition~4.24]{ar10101378} with this
choice of $T$ and the bimodule $N$. The extension on the
left is required only up to isomorphism in the derived
category, by \cite[Lemma~4.19]{ar10101378} as used in the
proof of that proposition. This gives a two-sided tilting complex with the specified
$X$-actions. Composing with the equivariant $F$ and undoing
the Morita equivalences gives a lift for the original actions
on $b_G kG,b_H kH$.

\paragraph{Descent to the diagonal subgroup and the Brauer map.}
Let $R=(H\times G^{\mathrm{op}})\rtimes X$ and map $R$ onto
$\mathcal{D}$ by $u\mapsto\Delta x$. The kernel is the central
subgroup $K=\langle(\Delta x^{-2},u^2)\rangle$ of order $2$.
The specified $M$ is inflated from $\mathcal{D}$.
Denote the resulting lift by $T_0$. Adjust its $X$-action
to obtain an isomorphism to $M$ in the singularity category
of the skew group algebra. After
forgetting the action, the endomorphism algebra of $M$ in the
singularity category is the stable centre of the indecomposable
block, a local algebra with residue $k$. An isomorphism $T_0\simeq M$
generates the space of maps $T_0\to M$ as a left module over this
algebra, with zero annihilator. The quotient of this space by its radical
is a line carrying a character $\chi$ of $X$, with action
$f\mapsto x_M f x_{T_0}^{-1}$ for the generator. Multiply the
action on $T_0$ by $\chi$. The new character on this line is
trivial, so averaging an isomorphism leaves its residue nonzero.
Indeed, for modules over the skew group algebra, restriction induces an isomorphism from the space of morphisms in the stable category to the space of the
$X$-fixed morphisms in the stable category after restriction.
To see surjectivity average a representative. For injectivity,
if a map factors through a projective after restriction,
average the factorisation through the induction of that
projective. Passing to a common syzygy gives the same
assertion for the singularity categories. Apply it to
$T_0$ and the original complex $M$.

The skew group algebra is symmetric. Indeed the product
of the forms taking the coefficient of the identity on the
two group algebras is $X$-invariant and gives a symmetrising
form by projection onto the identity component. By
\cite[Proposition~4.22 and Remark~4.23]{ar10101378} there is
a complex of $kR$-modules inducing a Rickard equivalence
on restriction to $H\times G^{\mathrm{op}}$. The two
triangles in that proposition connect it to $M$ by maps
with bounded projective cones. Hence this restriction is
splendid. At each nontrivial diagonal $5$-subgroup the
cones vanish up to homotopy under the Brauer construction,
so the result is the same complex as for $M$ up to homotopy
with the action of the normaliser.

Project with $|K|^{-1}\sum_{z\in K}z$. This projection preserves the
derived equivalence of the original blocks. Indeed the endomorphism ring of the
two-sided tilting complex for those blocks is isomorphic to the centre of the
block, which is local. Thus the complex is indecomposable in the derived
category. Its projected summand is nonzero since its image in the
equivariant singularity category is $M$. The other
summand is acyclic on restriction and arises from bounded projective
bimodule complexes alone (the complementary projection kills
$M$). It is consequently contractible. This gives a complex on
the quotient $\mathcal{D}$ whose Brauer construction at $\Delta P$
is $kP[0]$ with the natural simultaneous action of the normaliser.
In particular the construction preserves the square of the chosen
lift of the outer automorphism.

Induction from $\mathcal{D}$ gives the graded equivalence
of the covering blocks, with inverse obtained from the dual
complex, as in~\cite[Lemma~4.3]{ar10101378}. Indeed both
extensions have a unique block of full defect since
$\Cent_{\widetilde G}(P)=\Cent_{\widetilde H}(P)=P$. Every block
covering either principal block has full defect
by~\cite[Theorem~6.8.9(i)]{Linck}. Thus the two principal
block idempotents of the original groups are also those
of the extensions.
More generally, let $G\lhd I$ with $5'$-quotient $\Gamma$. Write
$\pi:\Gamma\to C_2$ for the outer action. Since $\Zent(G)=1$, the map
$I\to\operatorname{Aut}(G)\times\Gamma$ given by conjugation and
quotient gives an isomorphism to the fibre product over $C_2$.
The normaliser $\Norm_I(P)$ is the corresponding fibre product
with $\widetilde H$. Let the diagonal subgroup act through
its projection to $\mathcal{D}$ and induce the complex. The
induced bimodule complex is graded by $\Gamma$. Its tensor products
with the analogously induced dual are the inductions of the two
tensor products over the identity components, by multiplication of
homogeneous group elements. The evaluation
maps for the dual complex commute with the diagonal actions.
Their cones are contractible over the identity components.
Averaging the contracting homotopies over $\Gamma$ before
inducing gives the graded inverse identities.

In degree $\gamma\in\ker\pi$ the element $(1,\gamma)$ centralises
$G$ and belongs to $\Norm_I(P)$. Its two actions on the identity
component of the induced complex agree, since the corresponding diagonal element acts trivially
on the complex before induction. Its class times the relevant block
idempotent spans the corresponding component of each graded
centraliser modulo its graded radical. For $\gamma\notin\ker\pi$
no representative centralises $P$, by faithfulness of the action
of $\widetilde E$. Thus the local centraliser has zero component in
that degree modulo its graded radical. Indeed a homogeneous
unit in the centraliser and its inverse would both have
zero Brauer image at $P$, whereas the principal block
idempotent has nonzero image. In the absence of such a
unit, all products with elements of degree $\gamma^{-1}$
belong to the radical of the local algebra in degree $1$,
so the component lies in the graded radical.
The same argument applies globally.
On the support the induced map therefore agrees with the Brauer
map, which preserves the classes of $(1,\gamma)$ times the block
idempotents. The construction restricts to subgroups of $\Gamma$.
\par\endgroup

\clearpage\section{\texorpdfstring{Invariant tilting complexes for five blocks at $p=5$}{Invariant tilting complexes for five blocks at p=5}}\label{app:returns}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Out\relax\newcommand{\Out}{\operatorname{Out}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\add\relax\newcommand{\add}{\operatorname{add}}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\let\hh\relax\newcommand{\hh}{\widehat{\mathrm{H}}}
\let\eps\relax\newcommand{\eps}{\varepsilon}
\let\Fi\relax\newcommand{\Fi}{\mathrm{Fi}}
\let\Suz\relax\newcommand{\Suz}{\mathrm{Suz}}
\let\GL\relax\newcommand{\GL}{\mathrm{GL}}
\let\Int\relax\newcommand{\Int}{\operatorname{Int}}
\let\sub\relax\newcommand{\sub}[1]{\paragraph{#1.}}
\sub{The actions on the blocks}
Work over an algebraically closed field $k$ of characteristic $5$.
One may work over $\overline{\mathbb{F}}_5$ and extend scalars.
This preserves the actions and the isomorphisms of the two tensor
products with the respective regular bimodules.
For the Hall--Janko blocks use Holloway's derived equivalences~\cite[Theorem~1.2]{Holl03}.
For the Suzuki block use the lift for block $26$ in
Section~\ref{ap:suz:g}. For the Fischer blocks use the stable
equivalences and the calculations of the images of the simple modules in
Sections~\ref{spfive:fi22} and~\ref{spfive:fi24}.
For each block in the table there exists a two-sided tilting
complex whose isomorphism class in the derived category of bimodules
is fixed by simultaneous conjugation by a representative of the
nontrivial outer automorphism normalising $P=C_5^2$.
As in Table~\ref{ap:outer:actions}, $E$ and $E^+$ are the inertial
quotients of the block and of the unique block covering it,
respectively. The last column gives the action on the normaliser
block up to Morita equivalence.
\[
\begin{array}{llll}
\toprule
\text{Block}& E&E^+&\text{local action}\\\midrule
 J_2[1],\ 2.J_2[6] & C_2\times \mathfrak{S}_3 & C_4\times \mathfrak{S}_3
      & 2I\ \text{on }P\\
 2.\Suz[19] & C_4\times \mathfrak{S}_3 & C_2\times \mathfrak{S}_3
      & \text{quadratic character of }C_4\\
 2.\Fi_{22}[39] &[96,67]& [48,33]
      & \text{sign of }\mathfrak{S}_3\\
 \Fi_{24}'[2] &[48,33]& [96,67]
      & \text{transposition in }\mathfrak{S}_3\\
\bottomrule
\end{array}
\]
In each case the smaller group is a subgroup of the larger one.
In the last two rows $\mathfrak{S}_3$ acts on the diagram of type $\mathsf{D}_4$.
The two actions by linear characters fix $P$ pointwise.
By Theorem~1 of Appendix~\ref{app:outer} the asserted invariance
gives~\eqref{eq:brauercompat} in all five cases.

\sub{Multiplication by $2$}
Write $H=C_2\times \mathfrak{S}_3$ as in Section~\ref{spfive:scalar}
and $A=k[P\rtimes H]$. The automorphism $d$ acting as $2I$
on $P$ and fixing $H$ represents the unique conjugacy class of
nonidentity involutions in $\Out^0(A)$ by the calculation there.
Thus the argument of that subsection applies whenever the
normaliser block is Morita equivalent to $A$ with the above
action of $d$ and there is a derived equivalence. A further requirement is
a stable equivalence of Morita type invariant under the
simultaneous action.

\sub{The two Hall--Janko blocks}
For $G=J_2$ or $G=2.J_2$ take the lift $y$ of $2I$ of order
dividing $8$ in Section~\ref{spfive:scalar}. The change of basis
by a linear character in the faithful case and uniqueness of the maximal pair
on $P$ are proved there. Since $y$ fixes every line, the
construction in Section~\ref{spfive:section}, following
Linckelmann~\cite[proof of Theorem~A.2]{Linck09}, gives a two-term
complex $X$ in degrees $-1,0$ with simultaneous action of
$Y=\langle y\rangle$ inducing a stable equivalence.
To obtain a bimodule take a projective cover of $X^0$ in the
category of bimodules with $Y$-action. It is projective as a
bimodule on forgetting the action, since the skew group algebra
is free over its identity component.
Write $J\to X^0$ for this cover and $W$ for the fibre product
of $J$ and $X^{-1}$ over $X^0$, where $X$ is the two-term complex.
The projection $[W\to J]\to X$ has contractible kernel, the
identity map of $\ker(J\to X^0)$. In the singularity category of
bimodules this gives $W[1]$, represented by a cosyzygy of $W$.
The exact sequence
\[
 0\longrightarrow W\longrightarrow J\oplus X^{-1}
 \longrightarrow X^0\longrightarrow0
\]
splits on each side, so $W$ and its cosyzygy are projective on
each side. By Appendix~\ref{app:lifting}, \S\ref{ap:lifting:stable},
the cosyzygy induces a stable equivalence of Morita type and its
isomorphism class modulo projective bimodules is fixed by $Y$.

Together with Holloway's equivalences~\cite[Theorem~1.2 and
Tables~2--3]{Holl03}, this proves the first line of the table.

\sub{The faithful Suzuki block}
In Section~\ref{spfive:suz} the construction starts with
$2.\Suz$, since the centraliser of $P$ in $2.\Suz.2$ has two
irreducible Brauer characters above the faithful character of
the centre of $2.\Suz$. Either character
gives a full idempotent of the Brauer correspondent of block $26$.
On the corresponding corner the product of the sign and conjugation
by a lift of $2I$ acts by $d$. Descent using the signs on both
algebras gives the equivalence for $2.\Suz[19]$.
On the normaliser side the action is the quadratic character of
$C_4$, whose kernel in $C_4\times \mathfrak{S}_3$ is $H$.

\sub{The side on which the tilting complex changes}
For the Fischer blocks the order of the two algebras is important.
Use right modules, as in Section~\ref{spfive:section}. Let $A$
be the algebra on which the tilting complex changes and $B$ the
other algebra. Take the stable equivalence from $B$ to $A$,
using the inverse if necessary. In the notation of
Lemma~\ref{spthree:kernel}, this means taking a $(B,A)$-bimodule
$M$ whose class in the stable category is fixed by the simultaneous
action. The construction in Section~\ref{spfive:section} gives
a heart on the $A$ side whose simple objects are isomorphic in the
singularity category to the images of the simple $B$-modules under
$-\otimes_B M$. Invariance of this heart suffices, since the action
then permutes its simple objects. The lemma gives an invariant
two-sided tilting complex isomorphic to $M$ in the singularity
category of bimodules. If $M$ was the inverse, invert the equivalence.
Indeed the twists of two mutually inverse complexes by the
corresponding automorphisms are again mutually inverse, so
invariance passes to the inverse.

For $2.\Fi_{22}[39]$ take $M$ to induce restriction to
$C_2\times H_2$ followed by projection onto the corresponding block,
where, as in Section~\ref{spfive:trial},
\[
 L_q=\mathrm{P}\Omega_8^+(q),\qquad H_q=L_q:\mathfrak{S}_3,\qquad H_q^+=L_q:\mathfrak{A}_3 .
\]
Remove the faithful central character as in Section~\ref{spfive:fi22}.
The action on the principal block $A$ of $H_2$ is given by the sign
of $H_2/L_2$. Each pair of summands mutated simultaneously and each
set deleted in Section~\ref{spfive:fi22} is
invariant. This holds for both possible assignments at $d=\pm5$.

For $\Fi_{24}'[2]$ take $G=\Fi_{24}'$, $H$ the normaliser of
a subgroup $Z$ generated by an element of class $3A$, and $b,c$
the respective idempotents of blocks $2,83$ of $G,H$. Here $A=bkG$.
Indeed, the projectives numbered $2$ to $13$ after omitting $0,1$
in Section~\ref{spfive:fi24} belong to the block of $G$.
The images computed on this side are those of the simples of
$H$ beginning with $117,118$. Thus start with $M=ckGb$,
the inverse in the stable category to restriction followed by projection onto block $83$.
By the symmetrising form on $kG$ this bimodule is isomorphic
to the dual of $bkGc$. For $\widehat H=\mathfrak{S}_3\times H_3$ and a transposition
$s$ in the first factor, conjugation by $(s,1)$ preserves both
bimodules.

As calculated in Section~\ref{spfive:fi24}, the four mutations
at $9,13,10,9$ together replace $(9\,10)$ by $(9\,13)$ in the
permutation of the projectives. The three new two-term summands,
in the order of the classes given there, have indices $13,9,10$.
The first two are interchanged and the last is fixed. The subsequent
deletions and mutations are at invariant sets, including the
simultaneous mutations at $\{3,4\}$ at ranks $7$ and $6$.
The two possible orders of the final pairs give the same invariance.
After inverting the equivalence use the full idempotent $ce_\omega$
of $ckH$, where $e_\omega$ is the idempotent of $kZ$ associated with
a nontrivial character $\omega$ of $Z$. As in that subsection,
replace $(s,1)$ by $(1,u)$ with $u\in \Norm_{H_3}(P)$ inducing a
transposition on the diagram, since their quotient lies in $\Norm_H(P)$.
This gives the required action on the principal block of $H_3^+$
and on its normaliser block.

\sub{From the triality group to its normaliser}
For both values of $q$ use the graded equivalence for $H_q/L_q$
in Section~\ref{spfive:trial}, obtained from
Propositions~\ref{dnew:geomtor} and~\ref{dnew:top}. Indeed
$d=\operatorname{ord}_5(q)=4$, $e=2$ and the rank is $m=2$
for split $\mathsf{D}_4$. The principal blocks are the unique covering
blocks since $\Cent_{H_q}(P)=P$.
For $q=2$, multiplication on each homogeneous component of the
complex by the sign of its degree intertwines the actions given by
the sign on the two algebras. For $q=3$ take the sum of the components
indexed by $\mathfrak{A}_3$. Multiplication on the left and right by homogeneous
units representing $u$ and $u^{-1}$, respectively, gives invariance
under simultaneous conjugation, as in Section~\ref{spfive:trial}.
For $L_2$ the images of the simple modules are also determined in the
stable category by comparing the differentials directly.
\par
\sub{The differentials for $L_2$}
Use left modules. For the principal blocks of $\Omega_8^+(2)$
and its Sylow normaliser, Sannella~\cite[proof of Theorem~5.1, p.~22]{ar181001467}
compares the terms remaining in the singularity category.
Isomorphisms of the terms alone do not imply isomorphism of the
cones. Use the Green correspondents, the dimensions of the
sources, the terms of the perverse complexes and Table~(5.2)
of~\cite[p.~16 and \S\S5.3--5.5]{ar181001467}, with the numbering and
pagination of arXiv:1810.01467v3. Compare the maps separately.
With $H$ the Sylow normaliser, the formulas on p.~20 are
understood to include induction from $\Norm_H(Q)$ to $H$, as in
Craven and Rouquier~\cite[\S3.3.2]{ar10101378}.

Write $G=L_2$, $H=\Norm_G(P)$ and $E_0=H/P$. Let $S=S_i$ be a simple
module in the principal block of $G$, $C_i$ its Green correspondent
in $H$, $X_i$ the perverse complex and $W$ the sum of the
nonprojective summands in degree $-1$, the same up to isomorphism
for both complexes. For a line $Q$ in $P$ write $K=\Norm_H(Q)$ and
$D=D_{10}$. Thus
\[
 \Cent_G(Q)=Q\times \mathfrak{A}_5,\qquad \Cent_H(Q)=Q\times D,\qquad
 K=P\rtimes(C_4\times C_2),\qquad |H:K|=2.
\]
For each orbit of lines there is at most one indecomposable
summand of $W$ with a vertex in that orbit. Write $W_Q$ for this
summand, or $0$ if there is none. For vertex $Q$ and source
$J_l=kQ/\rad^l(kQ)$ the dimension of the summand is $10l$.
Indeed, it is a summand of $\operatorname{Ind}_Q^H J_l$.
The $kP$-module $\operatorname{Ind}_Q^P J_l$ is indecomposable,
since it is a quotient of $kP$ by an ideal and $kP$ is commutative
and local. It extends to $K$ by conjugation. Tensoring this extension
with the eight linear characters of $K/P$ gives the summands of
$\operatorname{Ind}_Q^K J_l$. Each remains indecomposable on
induction to $H$, since the two indecomposable summands on restriction
to $P$ have distinct vertices and are interchanged by $H$.
Thus $l=1$ for $R_i$ or $R_i^*$ by the dimension $10$ on p.~18.
For $U_i$ or $U_i^*$, $l=3$, so $\dim U_i=30$.
The dimensions of its layers on p.~20, using the simple modules on
p.~17, sum to $2+4+6+6+6+4+2=30$. Use this value in place of
$90$ on p.~20. The $P$-summand with vertex different from $Q$
is free on restriction to $Q$, so only the other summand contributes
to Tate cohomology at $Q$.

Let $r$ be a reflection in $D$, $e=(1-r)/2$, $\eps$ the sign
character of $D$ and $V$ the simple module of dimension $3$ in the
principal block of $\mathfrak{A}_5$. Denote their projective covers by
$P_\eps$ and $P_V$. Before induction to $H$, the term for $Q$ in
degree $-1$ restricts to $Q\times D$ as $P_\eps\otimes M$ with
$M=e_V S$, where $e_V$ is a primitive idempotent corresponding to
$V$. This follows by tensoring the projective
$P_\eps\otimes P_V^*$ of~\cite[\S5.4]{ar181001467} with $S$.
Of the two cosets of $K$ in $H$, the one different from $K$
contributes only free $kQ$-summands. For $K$ itself restriction
to $Q$ gives five copies of $M$, and
restriction of $\operatorname{Ind}_Q^P J_l$ gives five copies
of $J_l$. Thus in the stable category of $kQ$-modules $M$ is
isomorphic to $J_l$ if $W_Q\ne0$ and is zero otherwise,
by Krull--Schmidt.

By the relative trace calculation in Section~\ref{ff:five},
the component of $S$ in the block of defect $0$ of $\mathfrak{A}_5$ is free
over $Q$. For the idempotent $b_0$ of the principal block of $\mathfrak{A}_5$,
$e\,k\mathfrak{A}_5b_0\simeq(P_V^*)^2$ as right modules, since
$V|_D=\eps/1/\eps$ by realising $V$ as the symmetric
square of the natural module of $\mathrm{SL}_2(5)$. Applying $e$
to the differential for $Q$ gives a split surjection
$(P_V^*)^3\to(P_V^*)^2$. Indeed tensoring with $V$ gives
$eP_\eps\to eV$ induced by the cover $P_\eps\to V|_D$.
This detects surjectivity on the head since both right modules
have only $V^*$ in their heads. The target is projective.
Tensoring with $S$ thus gives a split surjection over $Q$ onto
$eb_0S$.
\par
\sub{Tate cohomology and the two differentials}
For an object $B$ of the singularity category of $kH$ write
$h_n(B)=\dim_k\hh^n(Q,eB)$. A nonprojective indecomposable
$kQ$-module contributes $1$ to the dimension in each degree by
the periodic resolution of $k$. Since $\dim eP_\eps=3$, this gives
\[
 (h_n(W),h_n(S))=(3,2)
  \quad\text{if }W_Q\ne0,\qquad (0,0)\text{ otherwise.}
\]
$h_n(X_i)\le2$ for every $n$. Only the cohomology $L_i$
in the lowest degree contributes. Indeed all composition factors
of the other cohomology modules in (5.2) are trivial, so applying
$e$ kills them. By construction, $L_i$ is the largest submodule
of $P(T_i)$ containing $T_i$ for which every composition factor
of $L_i/T_i$ has strictly lower perversity than $T_i$.
Of $T_2,T_3,T_4$, the three characters of the symmetric
square of the reflection module, exactly one is negative on $r$.
Their pairwise products give $T_5,T_6,T_7$, the determinant is
$T_8$, and $r$ has eigenvalue $-1$ with multiplicity $1$ on each
simple module of dimension $2$. Thus for $i=1,2,3,4,9,10$ the
bound follows from $\dim eL_i\le2$. For $i=5,6,7$ this dimension
is at most $3$. Equality requires $T_i(r)=-1$. The first two socle
layers $T_i,T_9$ then lie in $L_i$, and a generator $q$ of $Q$
acts nontrivially on $e\soc^2 P(T_i)$.
Indeed the second layer is the dual of the first augmentation
layer tensored with $T_i$, and $q-1$ acts from the second layer
to the first, up to sign, by evaluation on the class of $q-1$. This class
spans the fixed line of $r$, so evaluation is nonzero on the
$(-1)$-eigenspace after the tensor product. Hence $q$ has at most
two Jordan blocks on $eL_i$.

For $i=8$ the first four socle layers are
$T_8,T_{10},T_5+T_6+T_7,2T_9$ and lie in $L_i$. The fifth layer
has two copies of $T_8$ and one each of $T_2,T_3,T_4$. Hence
maximality and (5.2) give just $T_2+T_3+T_4$ in that layer.
To calculate these layers take the dual of $kP/I^5$, where $I$
is the augmentation ideal, and tensor with $T_8$. Use the logarithms
of a generator $q$ of $Q$ and a generator of the line inverted by $r$ as coordinates.
They transform linearly since all degrees are below $5$.
In the first four layers $e$ selects the duals of monomials in
which the exponent of the second coordinate is $0$ or $2$.
This gives Jordan blocks of sizes $4$ and $2$ on restriction to $Q$.
In degree $4$ there is one further dimension after applying $e$.
On it $\log q$ induces a nonzero map to degree $3$. Indeed the
kernel before tensoring with $T_8$ is spanned by the vector dual
to the fourth power of the second coordinate. Its average over
$E_0$ is nonzero, since the two coordinate lines are permuted and
all the scalars in $\mathbb{F}_5^\times$ have fourth power $1$.
But the three added characters are all nontrivial after tensoring
back by $T_8$. Thus the number of Jordan blocks does not increase.

The triangle $W\to C_i\to X_i\to W[1]$ from the perverse
complex gives $h_n(C_i)\ge h_n(W)-h_{n-1}(X_i)\ge1$ if $W_Q\ne0$.
In fact $\operatorname{Res}_H S\simeq C_i$ in the stable category.
Each $\dim S_i$ is prime to $5$,
so $S_i$ has vertex $P$. By Green correspondence any
other nonprojective summand has a line as vertex. At that line its
Tate cohomology is a nonzero projective $D$-module, by the
induction argument for $\operatorname{Ind}_Q^K J_l$ applied to
its source. Indeed the factor for the subgroup of order $5$ in
$D$ is free. Applying $e$ to the two indecomposable projectives
for $D$ gives dimensions $2$ and $3$. This contradicts $h_n(S)=2$
and $h_n(C_i)\ge1$ if $W_Q\ne0$, and $h_n(S)=0$ otherwise.

Write $f,g:W\to C_i$ in the stable category for the maps given by
the local differentials and by the perverse complex, respectively.
Here $g=fa$ for an endomorphism $a$ of $W$. Indeed it is possible to
include the projective summands of the terms and use adjunction
for each induction from $K$. On restriction to $Q\times D$ use
\[
 \Hom_{Q\times D}(P_\eps\otimes M,-)=\Hom_Q(M,e(-)).
\]
The adjunction holds also in the stable categories since both
functors preserve projectives. Thus maps to $S$ lift through
the differential by the split surjection onto $eb_0S$, since
$e(1-b_0)S$ is projective over $Q$. Average the lift over
$K/(Q\times D)$ and induce the resulting endomorphism to $H$.

For lines in different orbits there are no nonzero morphisms
between the corresponding summands in the stable category. Indeed
each summand is a summand of a module induced from its vertex.
In the Mackey formula for the two inductions the intersections
are trivial, so every map factors through a projective.
If $a$ is a nonunit, its component on some $W_Q\ne0$ is nilpotent,
since each such summand is indecomposable. For this $Q$ the other
summands have zero Tate cohomology. Thus on $\hh^n(Q,W)$
it acts by a nilpotent endomorphism of the $D$-module $P_\eps$,
with image in $z^2P_\eps$, where $z$ is the logarithm of a
generator of the subgroup of order $5$ of $D$.
Indeed $r z r^{-1}=-z$, since $r$ inverts the generator.
Thus the endomorphisms are given by even polynomials in
$z$ and the radical consists of those with zero constant term.
Since $z^2$ commutes with $e$ and acts nilpotently on the
two-dimensional space $\hh^n(Q,eC_i)$, the map induced by $g$
from $\hh^n(Q,eW)$ to this space has rank at most $1$ for every
$n$. Thus the cone of $g$ would have
$h_n\ge(2-1)+(3-1)=3$, a contradiction.
Hence $a$ is a unit, so the cones of $f$ and $g$ are isomorphic
in the stable category.
An independent calculation of the images, without using the
isomorphisms on p.~20 of~\cite{ar181001467}, is given in
Appendix~\ref{app:triality}.
\par\endgroup

\clearpage\section{\texorpdfstring{Triality at $p=5$}{Triality at p=5}}\label{app:triality}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\hd\relax\newcommand{\hd}{\mathrm{hd}}
\let\soc\relax\newcommand{\soc}{\mathrm{soc}}
\let\Hom\relax\newcommand{\Hom}{\mathrm{Hom}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\im\relax\newcommand{\im}{\mathrm{im}}
\let\Ind\relax\newcommand{\Ind}{\mathrm{Ind}}
\let\sgn\relax\newcommand{\sgn}{\mathrm{sgn}}
\let\triv\relax\newcommand{\triv}{\mathbf{1}}

Take $G=\Omega_8^+(2)$, $P\in\mathrm{Syl}_5(G)$,
$H=\Norm_G(P)=P:E_0$. This appendix gives the details of the verification for
$L_2$ in Section~\ref{ff:five}, without assuming the isomorphisms of terms in Appendix~\ref{app:returns}.
Use the stable equivalence of Craven and
Rouquier~\cite[\S\S3.3.1 and~3.3.2]{ar10101378} and the perversity
of Sannella~\cite[table before \S5.2, p.~16]{ar181001467}.
As in Appendix~\ref{app:heldimages} compute on the normaliser.
Use right modules, or left modules via inversion, and matrices over
$\mathbb{F}_5$. In the notation of Section~\ref{ff:five}
take $P$ for the group denoted there by $D$ and use the generators
$d,w,a$, the characters $\delta,\chi_j$ and the table of
$S_i,T_i,\pi(i)$ given there for $\Omega_8^+(2)$.
The Cartan matrix determines the pairing of the two triples.
Let $D_0$ be the decomposition matrix of the principal block of $G$
in the order of the Brauer characters in the table
\texttt{O8+(2)} of the GAP Character Table Library~\cite{CTblLib}. The characters of degrees $83$ and $539$ have
indices $7,8,9$ and $17,18,19$, respectively, in the full Brauer
table. They occur in positions $3,4,5$ and $6,7,8$ in the block.
For the Cartan matrix $C=D_0^{\mathrm{t}}D_0$,
\[
              (C_{j+2,k+5})_{1\le j,k\le3}=I_3 .
\]
Thus the projective cover of $83_j$ has $539_j$ as a composition
factor with multiplicity $1$ and has no other composition factor
of degree $539$. An automorphism preserves these multiplicities.
It therefore permutes the two triples in the same way. The
perversity is constant on each triple and invariant under triality.
For the projective cover $P(1)$ of the trivial $kH$-module and
$J=\operatorname{rad}(kH)$,
\[
 P(1)J/P(1)J^2\simeq V,\qquad
 P(1)J^2/P(1)J^3\simeq\mathrm{Sym}^2 V
             \simeq\bigoplus_j\delta\chi_j .
\]

\paragraph{Constructing $G$ and the simple module of degree $28$.}
Use the integral reflections $s_i$ of Section~\ref{ff:five}.
The Gram matrix is positive definite of determinant $1$ and half
the norm modulo $2$ has plus type by the count of $135$ nonzero
singular vectors. For $2\le i\le8$ take the matrices of the $2$ by $2$
minors of $s_1s_i$ modulo $5$ as there. Starting with the identity, adjoin at each step the
products of the current basis vectors on the right by each of these
seven matrices and take a basis of the span. The dimensions are
\[
  1,8,41,137,317,508,648,724,760,776,782,784 .
\]
The algebra generated is the full matrix algebra. Thus the module
is absolutely irreducible and is the unique simple of degree $28$
by~\cite{CTblLib}.

\paragraph{The three simple modules of dimension $83$.}
The permutation characters on the cosets of the maximal subgroups
numbered $4,5,6$ in \texttt{O8+(2)}~\cite{CTblLib} have degree $135$
and are $1+50+84_j$, up to indexing.
The $50$ has defect $0$ and the $84_j$ reduce to $1+83_j$.
Thus the kernel of the augmentation modulo the constants gives
$83_j$ up to projectives. The numbers of fixed points of elements
of order $5$ are the three permutations of $(5,0,0)$.
Each $H$-orbit of lines consists of two lines. Distinct orbits
correspond to distinct classes since $a$ fuses all generators and
$H$ controls fusion in the abelian Sylow subgroup $P$.
\par
\paragraph{The restrictions and the local map.}
Take $Q=\langle q\rangle$ for $q=(1,0),(1,1),(1,2)$, in that
order. The coordinates can be chosen so that the three permutation
characters $1+50+84_j$ for $j=1,2,3$ take the value $5$ on orbits
$2,1,3$, respectively. Indeed among the $480$ invertible matrices
over $\mathbb{F}_5$ the $96$ normalising $E_0$ induce all six
permutations of the three orbits. In each case let
$s\in E_0$ be the unique involution fixing $Q$ pointwise,
and $R=\langle r\rangle$ its $(-1)$-eigenspace. Write
$F=Q:\langle a\rangle$ and $D=R:\langle s\rangle$.
With these coordinates the centralisers in Section~\ref{ff:five}
are $\Cent_G(Q)=Q\times \mathfrak{A}_5$ and $\Cent_H(Q)=Q\times D$, with $r,s$ in
the derived subgroup $\mathfrak{A}_5$ of $\Cent_G(Q)$.

The two $P$-orbits of length $5$ on the corresponding cosets
form a single $H$-orbit. Its permutation module is
\[
 D_Q^+=\Ind_{F\times\langle s\rangle}^H k
\]
by conjugacy of complements. For the three modules of dimension $83$ use the three
modules $C(Q)=\ker(D_Q^+\twoheadrightarrow k)/k$, with augmentation
and constants. Indeed the remaining summand of the permutation module
is $H$-projective. Eliminate its augmentation by lifting to $D_Q^+$.
This does not change the projection of the constant vector to
$D_Q^+$, since a map through a projective sends $k$ into the
$P$-norm image, zero here. Eliminate the remaining component of the
constant vector by injectivity. For the module of dimension $28$ use its restriction,
which has zero $P$-norm. In each case denote the resulting
module without projective summands by $C$.

As in Section~\ref{ff:five}, let $V_3$ be the quotient by the
constants of the kernel of the augmentation on the permutation
module of degree $5$ for $\mathfrak{A}_5$. The rule of Craven and
Rouquier~\cite[\S3.3.1]{ar10101378} selects $V_3$ and $\sgn$ of
$D$. Write $e=(1-s)/2$ and take an $a$-invariant primitive
idempotent $e_1$ of the principal block of $k\mathfrak{A}_5$ under $e$, such
that $V_3 e_1$ maps onto the head $\sgn$ of $V_3|_D$.
The action of $a$ on $\mathfrak{A}_5$ has square the action of $s$,
since both automorphisms invert $R$ and commute with $s$. Indeed only the identity centralises both
$R$ and $s$. Thus use the term
\[
 {\mathcal{L}}_Q(U)=\Ind_{F\times\langle s\rangle}^H
       (U\boxtimes\sgn),\qquad U=S e_1 ,
\]
with the action of $a$ on both projectives as in
Section~\ref{ff:five}. In the stable category of $kF$-modules
$Se$ is the sum of $U$ and its tensor product with the quadratic
character of $F/Q$. See also Appendix~\ref{app:heldimages} for
this argument. For $S=k$ the terms for all three orbits of lines vanish, giving $T_1$.

Write $Y=\ker(q-1)/\im(q-1)^4$ on $C$ or, for the $\mathfrak{A}_5$-action,
on $S$. The ranks in Section~\ref{ff:five} give
$\dim((\hd_D Y)e)=1,0,1$ for $C(Q)$ at $Q$, for $C(Q')$ with
$Q'$ in a different $H$-orbit and for the module of dimension
$28$, respectively. In the two nonzero cases $U$ is isomorphic
to a one-dimensional module in the stable category of $kF$.
Indeed on restriction
to $Q$ it has one trivial summand besides the projective ones. Take a
$\langle a\rangle$-invariant complement to the image of the
$Q$-norm in $U^Q$. This line splits off over $Q$, hence over $F$
by averaging, and the remaining module is projective. The $\mathfrak{A}_5$-module $Y$ has
dimension $3$ and $Ye\ne0$, so it is $V_3$. Indeed
otherwise all its simple factors would be trivial. The last column
of the table of ranks in Section~\ref{ff:five} therefore gives
the eigenvalue of $a$ on $Ye_1$. In the remaining case $Ce$ is
projective over $kQ$ and $\mathcal{L}_Q(U)$ is projective.
\par
\paragraph{Comparison of the kernels.}
Use the nonzero maps from $\mathcal{L}_Q(U)$ in
Section~\ref{ff:five}. Their classes in the stable category
are each unique up to a nonzero scalar. Add a projective cover
of $C$ and remove projective summands from the kernel to obtain $K$.
The image in the stable category is $K[1]$. For comparison take
$K'=(P_1/L')^*$, where $P_1$ is the projective cover at the last
step $j=1$ in the dual construction in Section~\ref{ff:five}
using~\cite[\S3.1.2]{ar10101378}. The perverse complex is isomorphic
to $K'[1]$ in the stable category. For each generator $g$ of
$P$ in the chosen basis and for $g=d,w,a$, write $X'_g,X_g$
for its matrices on $K',K$, respectively. Solve the linear
equations $X'_g A=A X_g$ over $\mathbb{F}_5$. For $i=2,3,4,10$
there are invertible solutions of ranks $27,27,27,52$, respectively.

\paragraph{The five remaining images.}
Use the last table for $\Omega_8^+(2)$ in
Section~\ref{ff:five}. The shifts of the stalk complexes
and the minimal approximations of~\cite[\S3.1.3]{ar10101378}
give the successive syzygies there, as in Appendix~\ref{app:heldimages}.
The argument in Section~\ref{ff:five} using the socles of the
remaining projectives shows that the images for $h=4,5,6$ are
simple, by~\cite[Theorem~2.1(i)--(ii)]{hfLinck} and~\cite[\S3.2.1]{ar10101378}.
Thus the bimodule without projective bimodule summands inducing
the resulting stable equivalence takes all ten simple modules
to simple modules and induces a Morita equivalence by
\cite[Theorem~2.1(iii)]{hfLinck}. The argument with the graded
equivalence for $H_2/L_2$ in Appendix~\ref{app:returns} gives the
required sign action.

\paragraph{Verification.}
To compute the restrictions to the remaining idempotents use
the description of maps between projectives by matrices over
$k[x,y]/(x^5,y^5)$ in Section~\ref{ff:five}. Compute projective
covers by inducing the head from $E_0$ and averaging a section.
An $E_0$-invariant complement to the kernel of the $P$-norm
generates a maximal projective summand. Indeed the free $kP$-module
on a basis of this complement maps injectively on its socle,
and the $P$-norm is zero on the quotient.
\par\endgroup

\clearpage\section{\texorpdfstring{The subgroup $\Omega_{10}^-(2)$ of $3.\mathrm{Fi}_{24}'$}{The orthogonal subgroup of the triple cover of Fi24'}}\label{app:orthogonal}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\RHom\relax\newcommand{\RHom}{\mathbf{R}\!\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\perf\relax\newcommand{\perf}{\operatorname{per}}
\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\Db\relax\newcommand{\Db}{D^{\mathrm{b}}}
\let\ld\relax\newcommand{\ld}{\mathbin{\otimes^{\mathbf{L}}}}
\newtheorem*{Apporthogonaltheorem}{Theorem}
\let\Fi\relax\newcommand{\Fi}{\mathrm{Fi}}
\let\algD\relax\newcommand{\algD}{\mathbf{D}}
\let\U\relax\newcommand{\U}{\mathbf{U}}
\let\T\relax\newcommand{\T}{\mathbf{T}}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}

\let\geo\relax\newcommand{\geo}{R\Gamma_c}
Let $k=\overline{\mathbb{F}}_5$. Write $D=\Omega_{10}^-(2)$,
$G=3.\Fi_{24}'$, $Z=\Zent(G)$ and $H=Z\times D$ in $G$.
Use the block numbers in CTblLib~\cite{CTblLib}. For a group $J$, $B_0(kJ)$ denotes its
principal block algebra. For a $5'$-group $L$, write
$e_L=|L|^{-1}\sum_{a\in L}a$.

\begin{Apporthogonaltheorem}
Let $P$ be a common Sylow $5$-subgroup of $D$ and $G$, and let
$E=C_4\wr \mathfrak{S}_2$ and $H_0=\Osub_{5'}(\Cent_D(P))$. For a faithful character $\lambda$
of $Z$, let $e_\lambda$ be the corresponding primitive idempotent of $kZ$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a two-sided tilting complex between
\[
 A=B_0(kD) \qquad\text{and}\qquad
 B_0(k\Norm_D(P))=k\Norm_D(P)e_{\Osub_{5'}(\Cent_D(P))}\simeq k[P\rtimes E].
\]
For this complex of $(A,k\Norm_D(P)e_{H_0})$-bimodules, restriction
on the right along the map $kP\to k\Norm_D(P)e_{H_0}$, $p\mapsto pe_{H_0}$,
gives a complex isomorphic in $\Db(kD\otimes_k(kP)^{\op})$ to
$R\Gamma_c(Y(\dot c),k)e_{H_0}$,
where $Y(\dot c)$ is the cover defined in \S2 and
$H_0$ is the subgroup of order $3$ of the torus in \S1.
\item The algebra $kZe_\lambda\otimes A$ is derived equivalent to the
Brauer correspondent of the block of $G$ over $\lambda$ among
blocks $47$ and $48$.
\item Each of the blocks $47$ and $48$ of $G$ and block $70$ of $3.\Fi_{24}'.2$
is derived equivalent to its Brauer correspondent.
\end{enumerate}
\end{Apporthogonaltheorem}
Sequences of cyclic conjugations beginning and ending at the same
braid give endomorphisms of $R\Gamma_c(Y(\dot c),k)e_{H_0}$ in the
derived category of $kD$-modules. Since the derived endomorphism
complex has cohomology only in degree $0$, the dimension
of its endomorphism algebra can be computed from the virtual ordinary character.

\subsection*{1.\quad A maximal torus and its normaliser}
Use the identity component $\algD$ of the isometry group of the
quadratic form $\sum_{j=1}^5 X_jY_j$ over $\overline{\mathbb{F}}_2$,
with its hyperbolic basis and the diagonal torus $\T$ acting on
the two vectors of each pair by reciprocal scalars.
Write $e_i$ for the character of $\T$ on the first vector of
the $i$th pair. In a signed permutation the entry $j$ at position
$i$ sends $e_i$ to $\operatorname{sign}(j)e_{|j|}$. Take the simple reflections
$s_1=(-2,-1,3,4,5)$, $s_2,\ldots,s_5=(12),(23),(34),(45)$,
and $F=\delta F_2$, with $\delta=(-1,2,3,4,5)$ interchanging the fork.
Here $F_2$ squares matrix entries, and $\delta$ acts by
conjugation by the interchange of the first hyperbolic pair.
The restriction of the form to the fixed vectors in that plane
is $a\mapsto a^3$ on $\mathbb{F}_4$ over $\mathbb{F}_2$ and is
anisotropic. The four other planes are hyperbolic, so $\algD^F=D$.
The elements of $W=W(\mathsf{D}_5)$ are the signed permutations with an
even number of sign changes. Permuting the basis vectors gives
an $F$-equivariant section of the quotient map from the torus
normaliser to $W$. Indeed interchanging two pairs preserves each
position within a pair and has Dickson invariant $0$, and a sign
change interchanges the two vectors of a pair and has Dickson
invariant $1$. Write $\U$ for the unipotent radical of the Borel
subgroup determined by this simple system.
Set
\[
 c=s_1s_2s_3s_1s_2s_3s_4s_3s_5s_4=(1,4,5,-2,-3),\qquad
 v=c\delta=(-1,4,5,-2,-3).
\]
By Lang's theorem choose $x$ with $x^{-1}F(x)=\dot c$. Conjugation
by $x$ induces an isomorphism $\T^{\dot c F}\simeq T=({}^x\T)^F$.
The two cycles of length $2$ and the fixed letter all have negative
sign, giving $T=P\times C_3$ with $P=C_5^2$, after multiplying $x$
on the left by an element of $D$ to obtain the chosen $P$.
Indeed each negative cycle of length
$j$ contributes $2^j+1$. The order
$2^{20}(2^5+1)\prod_{j=1}^4(2^{2j}-1)$ gives $|D|_5=25$.
Writing the coordinates of elements of order dividing $5$ as powers
of a primitive fifth root of unity before conjugation by $x$ gives
the plane $2vz=z$, hence $z=(0,a,b,2a,2b)$ over $\mathbb{F}_5$.
No root $e_i\pm e_j$ vanishes on it. Thus the fixed subspace of
$P$ in the Lie algebra of $\algD$ is the Lie algebra of $ {}^x\T$.
Since this torus centralises $P$, $\Cent^\circ_{\algD}(P)={}^x\T$. Every
element normalising $P$ normalises this torus. The pointwise stabiliser in
$W$ is the identity, since the four nonzero coordinate forms are
distinct up to sign and a single sign change is forbidden. Thus
\[
 \Cent_D(P)=T,\quad H_0=C_3,\qquad \Norm_D(P)=T\rtimes{}^x\dot E,\qquad E=\Cent_W(v).
\]
Indeed the rationality condition is $h c=c\delta(h)$, with
$\delta(h)=\delta h\delta^{-1}$, and the chosen section lifts every solution.
On each pair the centraliser contains the four powers of the
corresponding signed cycle, with the sign on the singleton chosen
to give an even number of sign changes. The two pairs can also be
interchanged. These choices exhaust the centraliser, since the image
of one letter determines the image of its entire signed cycle.
Thus $E\simeq C_4\wr \mathfrak{S}_2$,
of order $32$, acting faithfully on $P$.

\par
\subsection*{2.\quad Vanishing of morphisms between distinct shifts}
For $a\in W$ set
\[
 Y(\dot a)=\{g\U\in\algD/\U:g^{-1}F(g)\in\U\dot a\U\},\qquad
 C=\geo(Y(\dot c),k)e_{H_0}.
\]
Use the commuting left $D$- and right $\T^{\dot aF}$-actions, with
the isomorphism of \S1 at $c$. The projection is taken on the
right only.

The signed permutation $v$ satisfies
$v^2=(1,-2,-3,-4,-5)=w_0$, since this square takes the simple
roots to their negatives with the two roots at the fork
interchanged. Thus $c\delta(c)=w_0$ has length $20$. Since the expression
for $c$ has $10$ letters, the concatenation is reduced.
For the positive lift $\mathbf{c}$,
$(\mathbf{c}\delta)^4=\pi$, the full twist, since $\delta^2=1$.
Here $F^2=F_4$ is split and $dF=0$. Thus
Corollary~\ref{reg:fullcover} applies with $d=4$ and $p=5$.
Apply Rickard~\cite[Theorem~3.2]{Rick94} first over $\mathbb{F}_5$
and then extend scalars to $k$. The complex of
the cover can be represented by a bounded complex of projective left $kD$-modules,
since the stabilisers of points in $D$ are $2$-groups.
Taking the summand for $e_{H_0}$ gives
\[
              \Hom_{\Db(kD)}(C,C[j])=0\qquad(j\ne0).
\]
Every element of $E=\Cent_W(v)$ preserves $H_0$, the subgroup of order
$3$ in $T$, and hence fixes $e_{H_0}$. The same corollary gives
for each element of $E$ an automorphism of $C$ in $\Db(kD)$
semilinear for its action on $P$. No compatibility of these choices
with multiplication is needed here.

\par
\subsection*{3.\quad The dimension of the endomorphism algebra and the trace of the norm}
Let $R=kP$, $B=\End_{\Db(kD)}(C)^{\op}$.
Apply Rickard's construction~\cite[Theorems~3.2 and~3.5, pp.~89--90]{Rick94}
to the action of $D\times T$ with inversion on the second factor.
In the proof of Theorem~3.5 take for the permutation lattice
over $\mathbb{Z}_5$ the direct sum of the lattices on the cosets
of the point stabilisers, one for each conjugacy class of
stabilisers. Each stabiliser intersects
$D$ in a subgroup of a conjugate of $\U$ and intersects $T$ trivially.
Thus each lattice restricts to projectives on both sides by Mackey's formula.
This gives a bounded complex of lattices, projective on both sides
and compatible with reduction. Extend to a splitting modular system
with residue field $k$ and take the summand for $e_{H_0}$.

Write $R_c^\theta$ for the virtual character of $D$ obtained by
Deligne--Lusztig induction from $\theta$ on $T$. The virtual
character of the lift of $C$ is
$\sum_{\theta\in\widehat P}R_c^{\theta\boxtimes1}$.
Use the definition and formulas of Geck~\cite[\S2.2, Remark~2.3, Propositions~2.5--2.6 and Remark~4.1]{Geck18}. The map $g\mapsto g\U$
from $\{g\in\algD:g^{-1}F(g)\in\dot c\U\}$ to $Y(\dot c)$ is a torsor for
$\U\cap{}^{\dot c}\U$. Indeed if $g^{-1}F(g)=u\dot c u'$ with
$u,u'\in\U$, then $gu$ is in the source and the remaining choices
differ by right multiplication by this intersection. The fibres
are affine spaces of dimension $20-\ell(c)=10$. The trace
isomorphism in compactly supported cohomology in degree $20$ is
compatible with the actions, so the change contributes only the
shift $[-20]$ and a Tate twist by $-10$. Replacing each character
of the torus by its inverse leaves the sum unchanged.
The Hom complexes for the integral lift, with target either the lift
or the trivial lattice, commute with reduction by projectivity of
the terms of the source. Thus their Euler characteristics give
\[
 \dim B=\sum_{\theta,\psi\in\widehat P}
 |\{a\in E:a\theta=\psi\}|=25\cdot32,\qquad
 \sum_j(-1)^j\dim\Hom_{\Db(kD)}(C,k[j])=1.                 \tag{1}
\]
In the first calculation only degree $0$ contributes, and each pair
$(a,\theta)$ occurs once. In the second, $\langle R_c^1,1_D\rangle=1$.
For each nontrivial character $\theta$ of the torus,
$\langle R_c^\theta,1_D\rangle=0$ by the formula for $1_D$ as
a uniform function and the
orthogonality relations~\cite[Remark~4.1 and Proposition~2.6]{Geck18}.

\paragraph{Trace before reduction.}
Use the alternating trace $t$ of the proof of
Lemma~\ref{sm:recognition} on the left, with the symmetrising
form on the group algebra given by the coefficient of $1$.
Taking this coefficient in the matrix trace on free modules and
extending by zero on complements commutes with reduction.
In characteristic $0$ this
is the alternating sum of the traces
on the underlying vector spaces divided by $|D|$, first on free modules, then on summands.
The norm $q_P=\sum_{h\in P}h$ acts there as $25$ times the projection
to the summand for the trivial character of $T$, since $e_{H_0}$ acts as the identity. Thus
\[
 t(q_P)=\frac{25 R_c^1(1)}{|D|}=\frac{25(-1)^{10}}{|T|\,2^{20}}
       =\frac1{3\cdot2^{20}}\ne0\quad\text{in }k.         \tag{2}
\]
Here the first two fractions are computed in characteristic $0$.
Reduce only the last fraction, which is a $5$-adic unit.

For $a\in E$ choose a semilinear automorphism $f_a$ of $C$ with
$f_a\rho_h=\rho_{a(h)}f_a$ in the derived category, where $\rho_h$
is right multiplication by $h\in P$. Take $f_1=1$. Then $u_a=f_a^{-1}$ in the opposite algebra
$B$ satisfies $u_a h u_a^{-1}=a(h)$. Now use the argument with
cosets and the socle in the proof of Lemma~\ref{sm:recognition}.
It requires only this relation, faithfulness on $P$ and a linear
form $t$ with $t(xy)=t(yx)$ and $t(q_P)\ne0$, as in (2). Thus
$t(q_P u_a u_b^{-1})=\delta_{ab}t(q_P)$ and the map
$\bigoplus_{a\in E}R\to B$, $(r_a)\mapsto\sum_a r_a u_a$, is injective.
By (1) it is an isomorphism.

\par
\subsection*{4.\quad Lifting the action of $E$ to units of $B$}
The ideal $I=(\rad R)B=B\rad R$ is nilpotent. In $L=\Cent_B(P)$
the coefficients satisfy $r_a(a(h)-h)=0$ for all $h$, forcing
$r_a\in\rad R$ if $a\ne1$. Hence $L=k1+\mathfrak{n}$ where
$\mathfrak{n}=I\cap L=\rad L$. The character
\[
 \sigma(b)=\prod_j
 \det\big(b^*\mid\Hom_{\Db(kD)}(C,k[j])\big)^{(-1)^j},
 \qquad b\in B^\times ,
\]
is defined by precomposition. It is trivial on $1+I$ since this
group acts by unipotent maps, and $\sigma(\xi 1)=\xi$ for $\xi\in k^\times$
by (1). The units inducing elements of $E$ on $P$ with $\sigma=1$
still map onto $E$, since $u_a$ may be replaced by
$\sigma(u_a)^{-1}u_a$. Their kernel is
$1+\mathfrak{n}$. Lift a section successively through the
quotients by $1+\mathfrak{n}^i$. The obstruction at each stage belongs to
$\mathrm{H}^2(E,\mathfrak{n}^i/\mathfrak{n}^{i+1})=0$ by averaging, with
conjugation factoring through $E$ on this quotient.
Write $u_a$ henceforth for the lifts obtained from the section.
They multiply according to the group law, and the trace calculation
again gives a basis over $R$. Thus as algebras under $R$
\[
 B\simeq k[P\rtimes E]\simeq k\Norm_D(P)e_{H_0}.
\]
The centre has no nontrivial idempotent since it is contained in
the local algebra $L$. As $e_{H_0}$ fixes the trivial module, the
indicated normaliser algebra is the principal block.
The $kD$-block projections of $C$ are central in $B$, so just
one acts nontrivially. By (1) this is the principal block $A$.
\subsection*{5.\quad A two-sided tilting complex extending the right action of $P$ on $C$}
Use the bounded complex of bimodules from \S3 with its right
$R$-action by chain maps
and project on the left to $A$. The discarded summand is acyclic
even as a complex of bimodules. Set
$\mathcal{B}=\End_A^\bullet(C)^{\op}$, with multiplication
$f*g=(-1)^{|f||g|}g\circ f$ and right action
$x f=(-1)^{|x||f|}f(x)$ for homogeneous elements.
The maps of differential graded algebras
\[
 \mathcal{B}\ \longleftarrow\ \mathcal{B}_0=\tau_{\le0}\mathcal{B}
           \longrightarrow\ \mathrm{H}^0(\mathcal{B})=B
\]
are quasi-isomorphisms under $R$. Here the degree $0$ term of
$\mathcal{B}_0$ is $\ker(d^0\colon\mathcal{B}^0\to\mathcal{B}^1)$.
Define $C_0=C\ld_{\mathcal{B}_0}B$, with its
left $A$-action. Tensoring the quasi-isomorphism
$\mathcal{B}_0\to B$ of $\mathcal{B}_0$-bimodules on the left with
$C$ over $\mathcal{B}_0$ in the derived sense gives
\[
 C \simeq \operatorname{Res}_{R} C_0
 \quad\text{in }\Db(A\otimes R^{\op}).
\]
In particular $C_0$ has finite-dimensional cohomology in only
finitely many degrees. Each element of $B$ acts by the original
endomorphism in the derived category, since it is represented by a
cycle in $\mathcal{B}_0$. For a right $B$-module $M$ the multiplication
$M\otimes_R B\to M$ has the natural $B$-linear section
\[
 m\longmapsto |E|^{-1}\sum_{a\in E}mu_a^{-1}\otimes u_a .
\]
Indeed $R$-linearity follows from $u_a r u_a^{-1}=a(r)$ for
$r\in R$, and linearity for the $u_a$ follows by reindexing.
Thus $C_0$ is perfect on the right as a direct summand of the
complex induced from its restriction to $R$, which is perfect.

On perfect complexes of left modules $C_0\ld_B-$ is fully faithful
by the calculation of morphisms between shifts of the generator
$B$ and between the corresponding shifts of $C_0$. Its right adjoint
preserves perfect complexes since
$\RHom_A(C_0,A)\simeq C_0^*=\Hom_k(C_0,k)$ by symmetry.
Here $C_0^*$ is perfect on the left over $B$ by symmetry of $B$.
The proof of Lemma~\ref{sm:recognition} may therefore be applied
to obtain generation. Indeed $A$ is an indecomposable symmetric
algebra, the image contains $C_0\ne0$ by (1), and the right
adjoint preserves perfect complexes. Thus the triangle of the
counit at $A$ splits and the summand orthogonal to the image
is zero. The image is closed under
direct summands by full faithfulness and idempotent completeness
of $\perf B$, so it is all of $\perf A$.
By perfection on the left, the right adjoint is
$C_0^*\ld_A-$. The unit and counit at the regular modules are
the bimodule maps
$B\to\RHom_A(C_0,C_0)\simeq C_0^*\ld_A C_0$ and
$C_0\ld_B C_0^*\to A$ given by the right action and evaluation.
They are isomorphisms in the derived category of bimodules since
forgetting one side detects acyclicity. Thus
\[
             C_0\ld_B C_0^*\simeq A,\qquad
             C_0^*\ld_A C_0\simeq B.
\]
For right modules the direction from $A$ to $B$ is
$-\ld_A C_0$.

\par
\subsection*{6.\quad Application of the tilting complex to the Fischer blocks}
The \href{https://brauer.maths.qmul.ac.uk/Atlas/spor/F24/}{ATLAS
maximal subgroups of $\Fi_{24}'$} include $D$ and
$(\mathfrak{A}_9\times \mathfrak{A}_5):2$. The multipliers of
\href{https://brauer.maths.qmul.ac.uk/Atlas/clas/O10m2/}{$D$} and
\href{https://brauer.maths.qmul.ac.uk/Atlas/alt/A9/}{$\mathfrak{A}_9$}
have orders $1$ and $2$. Thus the extensions by $Z$ split over
$D$ and $\mathfrak{A}_9$, and the splittings are unique since both groups
are perfect. In the ordinary table of
$\Fi_{24}'$ the only class of elements of order $5$ has centraliser
order $907200$. A $5$-cycle in the $\mathfrak{A}_5$ factor of the product
subgroup exhibits $C_5\times \mathfrak{A}_9$ of exactly this order. Thus for
$1\ne y\in P$, $\Cent_G(y)=\langle y\rangle\times Z\times \mathfrak{A}_9$.
The lift of order $5$ is unique, so every lift of an element of the
centraliser centralises that lift.
Taking a second $5$-cycle gives
$\Cent_G(P)=P\times Z\times \mathfrak{A}_4$.
Write $N=\Norm_G(P)$, $K=\Norm_H(P)$. Fusion of elements of $P$ is realised by
$N$, since the Sylow $5$-subgroups containing a given element of
$P$ are abelian, hence lie in its centraliser and are conjugate there. On the $24$ nonidentity elements the action is
transitive. Modulo $\Cent_G(P)$ the stabiliser of $y$ has order $4$.
Indeed it is induced by the normaliser of the second $5$-cycle
in $\mathfrak{A}_9$, which realises all four automorphisms, using a
transposition on two of the four unused letters when necessary. Thus
$|N/\Cent_G(P)|=96$.

For a block idempotent $b$ of $kG$ of full defect, the coefficients of
$1$ in $b$ and $\Br_P(b)$ are equal. Fix a faithful character of $Z$. The possible
blocks of $\Cent_G(P)$ above it correspond to the three linear characters
and the character of degree $3$ of $\mathfrak{A}_4$. The respective coefficients
of $1$ in their idempotents are $1/36=1$ and $9/36=4$ in $k$. The
blocks occurring in $\Br_P(b)$ form a single $N$-orbit. For the
ordinary characters in each full defect block compute their central
characters and reduce $\sum_{\chi\in\operatorname{Irr}(b)}\chi(1)^2/|G|$ modulo $5$.
The following table lists the faithful blocks of full defect.
The table gives the scalar on the second central class, with $\omega$
the scalar of character $113$ on this class. Write $[1]b$
for the coefficient of $1$ in $b$. Here $\omega$ is a primitive
cube root of unity.
\[
\begin{array}{c|cccc}
 b &45&46&47&48\\ \hline
 \text{scalar}&\omega&\omega^2&\omega&\omega^2\\
 {[1]b}&4&4&3&3
\end{array}
\]
The value $3$ for blocks $47,48$ requires all three linear
characters in each case. These blocks contain ordinary characters $113,114$,
respectively. Let $b$ be either one, with central character
$\lambda$. Among the three blocks of $\Cent_G(P)$ in $\Br_P(b)$ choose the one with linear character $\alpha$ trivial on $H_0$.
Indeed $H_0\cap Z=1$ since $H_0\le D$, and $H_0$ projects to a
subgroup of order $3$ in $\mathfrak{A}_4$, hence isomorphically to $\mathfrak{A}_4^{\mathrm{ab}}$.
Exactly one of the three linear characters above $\lambda$ is thus
trivial on $H_0$, even when $H_0$ has nontrivial projection on $Z$.
Since $K$ normalises $H_0$ and centralises $Z$, it fixes $\alpha$.
The stabiliser $I=N_\alpha$ has index $3$ in $N$, and the image of
$K$ on $P$ has order $32=96/3$. Thus $I=\Cent_G(P)K$.

Let $V=\Cent_G(P)'\simeq C_2^2$, characteristic in $\Cent_G(P)$.
As $\Cent_K(P)=P\times Z\times H_0$ complements $V$ in $\Cent_G(P)$,
$I=V\rtimes K$ and $e_\alpha=e_V e_\lambda e_{H_0}$.
By conjugacy of maximal Brauer pairs the Brauer correspondent in
$N$ has idempotent $\beta=\Br_P(b)$, the sum of the three
conjugates of $e_\alpha$. Thus
\[
 kZe_\lambda\otimes B=kK e_\lambda e_{H_0}
   \xrightarrow[\ \sim\ ]{\,z\mapsto ze_V\,}
 kI e_\alpha=e_\alpha(kN\beta)e_\alpha .
\]
Projection modulo $V$ is inverse. The three conjugate idempotents
are orthogonal and sum to $\beta$, so $e_\alpha$ is a full
idempotent of $kN\beta$. This proves \textup{(ii)} by \textup{(i)}.
For \textup{(iii)} use the lift in Section~\ref{spfi:sec}
for block $47$ and, by conjugation, block $48$. It lifts the
stable equivalence induced by the summand with vertex $\Delta P$
of the bimodule for restriction to $H$ followed by block projection.
Of the three linear characters above $\lambda$, $\alpha$ is the
only one trivial on $H_0$. At a line $Q$, after
removing the common central character and passing to the quotient
by $Q$, use the summand with vertex $\Delta(P/Q)$ of the restriction
bimodule projected onto the blocks with cyclic defect groups.
The subgroup
of $\mathfrak{A}_9$ is $\mathfrak{A}_8$ for the two coordinate lines
and $\mathfrak{A}_5\times C_3$ for the other four, with the
character of $C_3$ determined by the splitting. Thus the target block is $kZe_\lambda\otimes A$.
Compose the lift with $kZe_\lambda\otimes C_0$ and
$e_\alpha kN\beta$.

Using the class fusion from $3.\Fi_{24}'$ to $3.\Fi_{24}'.2$,
induction of the $20$ ordinary irreducible characters in either
block gives precisely the $20$ characters of block $70$.
Each restricts to the sum of one character of block $47$ and
one of block $48$. Hence the outer action exchanges the two blocks.
By the Frattini argument it has a representative $v$ in the extended
normaliser, which also exchanges their Brauer
correspondents. On either side, writing $e,f=vev^{-1}$ for the
two idempotents, $e,f,ev^{-1},ve$ form matrix units in the
algebra of the orbit sum. The corner at $e$ is the original block,
since the other coset exchanges the idempotents. The two sums
correspond by additivity of $\Br_P$. Hence block $70$ and its Brauer
correspondent are matrix algebras over block $47$ and its Brauer
correspondent, respectively. This proves \textup{(iii)}.
For each of $47,48$ the stabiliser in $\operatorname{Out}(G)$
is trivial.

More explicitly, suppose $G\lhd J$, with $5\nmid |J:G|$, and that
$J$ stabilises $b$. Since $G$ is perfect, $\operatorname{Out}(G)$
embeds into $\operatorname{Out}(G/Z)$, which has order $2$ by the
\href{https://brauer.maths.qmul.ac.uk/Atlas/spor/F24/}{ATLAS}. The
action of $J$ is therefore inner. Thus $J=G \Cent_J(G)$ and
$\Norm_J(P)=N \Cent_J(G)$, both products with intersection $Z$.
Multiplication induces an isomorphism from each graded algebra to the tensor
product of its identity component and $e_\lambda k\Cent_J(G)$.
Representatives of $J/G$ in $\Cent_J(G)$
are fixed by $P$, and $\Br_P$ takes their products with $b$
to their products with $\beta$. Tensoring the equivalence with the
regular bimodule of this common factor gives a graded equivalence.
On the centralisers modulo their graded Jacobson radicals it sends the class
of $tb$ to that of $t\beta$ for each representative $t\in \Cent_J(G)$.
These classes span the respective quotients since in each degree
the centraliser is generated by the homogeneous unit over the
centre of the identity component. This proves
condition~\eqref{eq:brauercompat}.

\hfill$\square$
\par\endgroup

\clearpage\section{\texorpdfstring{Central characters of the Fischer groups at $p=5$}{Central characters of the Fischer groups at p=5}}\label{app:fischer}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Fi\relax\newcommand{\Fi}{\mathrm{Fi}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\radc\relax\newcommand{\radc}{\operatorname{rad}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
Let $k$ be an algebraic closure of $\mathbb{F}_5$. This appendix treats
blocks $39$ and $40$ of $3.\Fi_{22}$ and gives the remaining
calculations for the Fischer blocks in Section~\ref{spfi:sec},
apart from blocks $47$ and $48$ of $3.\Fi_{24}'$.

\subsection{The equivalence for the triple cover of $\Fi_{22}$}
In block $39$ let $S_i$ denote the simple module with index $i$
in the full Brauer character table in CTblLib~\cite{CTblLib}.
Let $H=\Omega_8^+(2){:}\mathfrak{S}_3$. Number the simple modules
$T_1,\ldots,T_{16}$ of its principal block in the order of the indices
$1,2,3,4,5,6,12,13,28,29,35,36,37,47,48,49$ in CTblLib.
Restrict to $C_3\times H$, tensor with the inverse of the central
character extended trivially on $H$, and project to this principal
block of $H$. The induced stable equivalence lifts
to a standard derived equivalence. The outer automorphism gives
the same conclusion for block $40$. The proof uses just two
mutations, both for $H$.

\paragraph{Restriction and induction.}
Use the subgroup fusions and Brauer tables of
CTblLib~\cite{CTblLib} for GAP~\cite{GAP}. By the calculation
on the $61776$ cosets in Section~\ref{spfi:sec}, the inverse images
of $H$ in $\Fi_{22}$ and its central covers of degrees $2,3,6$
are strongly $5$-embedded. Thus it is possible to use restriction and
induction for the paired blocks and project after taking tensor
products in the stable categories of the groups.
For the splitting in the triple cover take the outer automorphism
centralising $H$ given by the second factor of $H\times C_2$
in $\Fi_{22}.2$ in the
\href{https://brauer.maths.qmul.ac.uk/Atlas/spor/F22/}{ATLAS list of maximal subgroups}.
It lifts through the universal cover and preserves the subgroup of
order $2$ in its centre, hence acts on $3.\Fi_{22}$. It inverts the
central $C_3$, since the two nonidentity elements of $C_3$ are
conjugate in $3.\Fi_{22}.2$ by the class fusion in CTblLib. Thus each
element of $H$ has exactly one fixed lift, since squaring is
bijective on $C_3$. These lifts form the unique complement to
$C_3$ in the inverse image of $H$, uniqueness following from
$H_{\mathrm{ab}}=C_2$. The inverse image is $C_3\times H$.
Together with the splitting for the double cover in
Section~\ref{spfive:fi22} this also gives the direct product
in $6.\mathrm{Fi}_{22}$, by taking the fibre product over $H$.
Composing the lifted automorphism of $3.\Fi_{22}$ with
duality gives a contravariant involution. By fusion on
$5$-regular classes it interchanges $S_{66}$ and $S_{68}$
and fixes all other simples of block $39$. All $T_j$ are
self-dual.

Let $G,D$ be the Cartan matrices of the two blocks, in this
order, and $R$ the matrix of projected restriction on the
classes of the simple modules, with row vectors. By adjunction
on projectives the matrix of projected induction is
$I=D^{-1}R^{\mathrm{t}}G$. Removing the projective bimodule summands
gives biadjoint functors $F,U$. By Linckelmann~\cite[Theorem~2.1(i),(ii),
p.~89]{hfLinck} and Hu and Xi~\cite[Lemma~3.1(1),(5),(6),
p.~71]{ar14127301}, the images of nonprojective simple modules
are indecomposable and nonprojective.
Use the formula for dimensions of spaces of homomorphisms
and the observation on maps to or from a simple module in
Section~\ref{spfi:sec}. Write $[F],[U]$ for the matrices on
the classes of simple modules. By duality of the projective
bimodules removed, $(I-[U])G^{-1}$ is the transpose of
$(R-[F])D^{-1}$. Also
\[
 \dim\Hom(FS_i,FS_j)=
 \delta_{ij}+[FS_i]D^{-1}[FS_j]^{\mathrm{t}}-(G^{-1})_{ij}.
\]
Here the source and target Cartan matrices of that calculation
are $G,D$, respectively, and $[U]=D^{-1}[F]^{\mathrm{t}}G$.

\paragraph{Multiplication in the basic algebra.}
The calculation requires the basic algebras of the \emph{principal} blocks of $H$ and
$\Fi_{22}$. For the faithful block of $3.\Fi_{22}$, only the Cartan
matrix is needed in this calculation. For $J=H,\Fi_{22}$ let $\Lambda$ be a basic
order of the principal block over $\mathcal{O}=W(k)$. Use
the multiplication in Section~\ref{spfi:sec}. The
coordinates for the later maps are as follows. For a complete set of primitive
orthogonal idempotents $e_i$ write $L_{ij}=e_i\Lambda e_j$,
using matrix units in the ordinary components. Its coordinates
are indexed by the ordinary characters whose rows contain both
$i$ and $j$. Denote the valuations for projection to the
$\chi$-coordinate and for intersection with its axis by
$a_{ij}^\chi,b_{ij}^\chi$, respectively. Use the diagonal
congruences there with $z=x_{\chi_0}$ for any fixed coordinate.
The weight of the matrix trace at $\chi$ is $u_\chi/25$, with
$u_\chi=25\chi(1)/|J|$.

For two common characters $\chi,\psi$ in increasing order and
$i\ne j$, divide by the corresponding powers of $5$ with
exponents $a_{ij}^\chi,a_{ij}^\psi$. The condition is then
$y_\psi\equiv\eta_{ij}y_\chi\bmod 5$, with $\eta_{ij}=1$
for $i<j$ and $\eta_{ij}\eta_{ji}=-\bar u_\chi/\bar u_\psi$.
For each component take its first vertex $r$, $c_r=0$ and
$c_i=b_{ri}^\chi-a_{ri}^\chi$ otherwise. In this convention
$a_{ij}^\chi=(2-|c_i-c_j|+c_j-c_i)/2$ for distinct vertices
on the component. The two basic algebras have dimensions
$183,206$, respectively.

\paragraph{The first five pairs of simple modules.}
The rows of $R$ at $60,62$ and of $I$ at $3,6$ give the pairs
$(60,1),(62,15),(76,3),(114,6)$. Tensor $S_{60}$ with the
inflated simple module of dimension $428$ and project to block
$39$. The projected restriction of the latter simple module has
layers $3/7/3$ by Section~\ref{spfi:sec}. Since $F(S_{60})=T_1$,
the projected tensor product has this image in the stable category.
It has class $2[S_{76}]+[S_{84}]$, which excludes a projective
summand. Thus it is indecomposable, with head and socle $S_{76}$
by adjunction in the stable categories. The quotient of its radical
by its socle is $S_{84}$ and corresponds to $T_7$.
Indeed, first take the triangle for the kernel of the head
map and then the triangle for the cokernel of the socle inclusion.
The socle map into the kernel is nonzero stably because its composite
to the original module is. For these modules of length $3$ each
required map is unique up to scalar.

\paragraph{Presentations of four modules.}
Restriction gives the composition multiplicities in the first
three rows below since none admits a projective summand. Allow a change of order only
for the two indices exchanged by the involution,
calling the module with the indicated head $66$.
The transposition preserves the Cartan matrix.
\[
\begin{array}{c|ccc}
i&\mathrm{head}&\mathrm{middle}&\mathrm{socle}\\\hline
64&2,5,12&8,10&2,5,12\\
66&4,14&9&4,11\\
68&4,11&9&4,14\\
94&13,16&7,9,10,10&13,16
\end{array}
\]
For the principal block of $H$ take in each pair of idempotents
the radical modulo its square, computed by summing the products
through all intermediate vertices. In the resulting quiver the
neighbours of $7,8,9,10$ are respectively
\[
 \{1,3,11,13\},\quad\{2,3,12,13\},\quad
 \{4,6,11,13,14,16\},\quad\{5,6,12,13,15,16\}.
\]
Each edge gives one arrow each way and there are no other arrows.
On the support at $64$ the quiver is the doubled path
$2,8,12,10,5$. Every positive-length cycle at $8$ or $10$
acts by zero since the space there has dimension $1$. A path of
length greater than $2$ between these vertices repeats one of
them, so acts by zero. Thus duality interchanges the two paths of
length $2$ through $12$ up to nonzero scalars on the module.
Both act by zero, for otherwise their composite would be a nonzero
cycle. It follows that every path of length at least $3$ acts
by zero. Cutting any edge disconnects the path, so at least one
direction acts nontrivially, and by duality so does the other.
Hence the two incoming images at $12$ lie in the same line annihilated
by the two outgoing arrows. This proves the first row.
For $66,68$ the quiver on the support has arrows in both directions
between $9$ and each of $4,11,14$ and no others. Both arrows at $4$
act, since otherwise $T_4$ splits off. At each other vertex adjacent
to $9$ just one direction acts. If both arrows there acting nontrivially
point towards $9$, or both point away, one of the two dual modules
has three distinct simple quotients. Composing with their inclusions
in the dual gives at least three independent maps. The formula above
gives dimension $2$, a contradiction.

To determine the composition factors at $94$ first compute $U(T_{11})$. The principal projection of
$T_5\otimes T_{11}$ is $T_{12}\oplus T_{15}$ by its self-dual
multiplicity-free decomposition. Let the inclusion of $T_{15}$
and the projection onto it have composite $1_{T_{15}}$.
Taking adjoints using $T_5^*\simeq T_5$ gives maps from
$T_{11}$ to $T_5\otimes T_{15}$ and back. Their composite
has trace $\dim T_{15}$, by contracting the two $T_5$
factors using a basis and its dual. Thus it is multiplication by
$\dim T_{15}/\dim T_{11}=1729/722\ne0$ in $k$, and $T_{11}$
splits off.
Since the stable restrictions of the inflated simple $S_2$ of
degree $78$ and $S_{62}$ are $T_5$ and $T_{15}$, respectively,
$U(T_{11})$ is a summand of the projected product $S_2\otimes S_{62}$
in the stable category. It has no projective summand, so it splits
off as a module. The product has class
$[S_{66}]+[S_{68}]+[S_{88}]$. The difference between $I_{11}$
and this class is $[P_{84}]+[P_{94}]$. No nonempty subsum of
the three simple classes has integral coordinates after right
multiplication by $G^{-1}$. Since the complementary summand
has class in the projective lattice, it is zero. Similarly
$I_{15}-[S_{62}]=[P_{94}]+3[P_{110}]$.
By the transpose formula, $F$ is obtained at $94$ by removing at least
one projective of each of types $11$ and $15$. For $16$, take induction of
$T_3$ in the block with trivial central character,
tensor with $S_{62}$ and project. This represents $U(T_{16})$
stably since $T_3\otimes T_{15}=T_{16}$. Subtracting the class of this
product from $I_{16}$ gives coefficient $2$ at $P_{94}$.
This is a lower bound for the multiplicity removed, since the
product is $U(T_{16})$ plus projective summands.
Subtracting $P_{11}+P_{15}+2P_{16}$ from
$R_{94}$ leaves precisely the composition factors stated above. No further indecomposable projective can be subtracted.

The inverse image of $T_{10}$ is the projection of $S_2\otimes S_{84}$,
since $T_5\otimes T_7$ projects to $T_{10}$ and the multiplicities
$64+2(70)+2(78)+94+110$ exclude any projective summand.
It is fixed by the contravariant involution. Hence $94$ cannot
occur in its head or socle. Thus $10$ is absent from both ends of
$F(S_{94})$, as are $7$ and $9$, each of multiplicity $1$. Both $13$ and $16$
occur at most once in the head since the module is self-dual and
indecomposable. The cover $P_{13}$ alone cannot give two copies
of $16$ since $D_{13,16}=1$, and $P_{16}$ alone cannot give $7$ since
$D_{16,7}=0$. Thus both occur.
The middle is semisimple by the quiver. At $9$ both head generators
act nontrivially. Otherwise only one acts and duality makes the two
paths through $9$ between $13$ and $16$ vanish. Tensoring with the sign
character fixes $13$ and $16$ and exchanges $9$ and $10$. In each direction
the two paths through $9$ and $10$ therefore vanish together modulo
the radical cube or are proportional with nonzero coefficient there,
since $D_{13,16}=1$. The radical cube annihilates this module, so
both paths through $10$ vanish on it too. At $10$ the two independent
images from the head can then map only to the respective simple
summands of the socle. Assigning these two lines to the corresponding
generators, and the lines at $7$ and $9$ to the only generator acting
nontrivially there, gives a direct sum decomposition, a contradiction.

For each row take the projective cover and factor out the submodule generated
outside the support. At each common middle constituent of multiplicity $1$
($8,10$ for $64$ and $9$ otherwise), set the sum of the two incoming vectors to zero.
The coefficients can be normalised simultaneously by rescaling
the generators, since the relations connect them in a tree.
The quotient surjects onto the module in question. For each vertex
$h$ compute its dimension there by subtracting from the dimension of
the cover at $h$ the rank of the products of the stated generators
of the submodule with basis paths ending at $h$. This gives precisely
the column multiplicities in the three layers above, added together,
with total dimensions $8,5,5,8$. Hence each surjection is an isomorphism.

\paragraph{The radical modulo the socle in three cases.}
For $i=5,2$ in order, $U(T_i)$ has factors $62,64,64,j$
with $j=70,78$ respectively. The induced module admits no
projective summand. The contravariant involution gives head
and socle $64$ and a semisimple middle layer $62+j$.
Let $K$ be the image under $F$ of the kernel of the quotient
map onto the head.
The maps $T_i\to F(S_{64})$ and $F(S_{64})\to K$ induced by the
quotient map and socle inclusion are nonzero in the stable
category. In the second case compose with $K\to T_i$ to see
this. Each space of stable homomorphisms has dimension $1$.
To compute it, solve the linear equations for a homomorphism
on the arrows, then factor out the restrictions of
maps from the injective hull of the domain. The resulting
cokernel in the triangle gives
$T_{15}\oplus F(S_j)$ after removing projective summands. Split off $T_{15}$
using a nonzero scalar composite. Likewise $U(T_{11})$ above has
head $66$ and socle $68$ by adjunction at the simple ends with the above
choice of indices. Its radical modulo the socle gives $F(S_{88})$ by the same two triangles.
In these triangles take an ordinary kernel after adjoining the
projective cover of the codomain to the map, or an ordinary cokernel
after adjoining the injective hull of the domain. After removal of
projectives, the socle series of $F(S_{70})$ and $F(S_{78})$ both
have outer layers $8+10$, with middle layers $3+5+6+12+13+15$ and
$2+3+6+12+13+15$, respectively. For $F(S_{88})$ the layers are
$9/(6+11+14+16)/9$.

\paragraph{Following projectives through successive corners.}
Let $A,B$ be the split basic algebras in question. They are
symmetric and have no simple projective modules. Let $N$ be a
$B$-$A$-bimodule without projective bimodule summands inducing
a stable equivalence of Morita type. Suppose $NS\simeq T$ for
simple modules $S,T$, writing $NX=N\otimes_A X$.
Take the inverse bimodule without projective bimodule summands.
It likewise sends
$T$ to $S$ as modules. Indeed the inverse image is indecomposable
by Hu and Xi~\cite[Lemma~3.1(5),(6), p.~71]{ar14127301}
and is isomorphic to $S$ in the stable category. As in
Sections~\ref{suzfive:central} and~\ref{suzfive:conway}, let $e,f$
be the sums of the remaining primitive idempotents upon omission of
one or several such pairs. Then $fNe\otimes_{eAe}eX\simeq f(NX)$,
and $eP_S,fP_T$ correspond in the stable categories by the
adjunction argument following Proposition~\ref{ap:lifting:prop:cuts},
applied to the opposite algebras. This comparison applies at each
step so long as the successive restrictions of $P_S$ have no projective summand. For these
restrictions no row of the Cartan matrix of the corner is bounded by
the composition multiplicities.
For $126,102,110,124$ use the restrictions of the projectives with
indices $76,114,64,66$, respectively. Start when the corresponding
index is omitted. At the stage where each restriction is used,
it has length $1$.

\paragraph{Successive corners.}
Read the table in order, passing to the corner after each step.
The rank is the number of simples. Write $\rho_i$ for right mutation
at $i$, obtained by dualising, applying left mutation over the opposite
algebra, then dualising back. Write $\Omega$ for syzygy, induced on
the stable category by the shift $[-1]$.
\[
\begin{array}{rll}
\toprule
\text{rank}&\text{operations in order}&\text{pairs}\\\midrule
16&1&(60,1),(62,15),(76,3),(84,7),(114,6)\\
11&\Omega^5&(64,4),(66,2)\\
9&\Omega^{-3}&(94,13)\\
8&\rho_{11}&(88,9)\\
7&\Omega&(70,8)\\
6&\Omega^{-2}&(68,11)\\
5&\Omega^4&(78,14)\\
4&\Omega^{-4},\rho_{16}&(102,10)\\
3&\Omega&(124,16)\\
2&\Omega&(110,12)\\
1&\Omega&(126,5)\\\bottomrule
\end{array}
\]
For the two left mutations over the opposite algebras the
minimal left approximations have targets $P_9$ and $P_{10}$,
respectively. Compute them by factoring out composites with
radical maps between the other projectives. Replace
the projective being mutated by the cone in degrees $-1,0$. The approximation gives vanishing
of morphisms to positive shifts, symmetry gives vanishing for negative shifts, and the triangle
gives generation. Under derived Hom from the new sum $V$ a module
has cohomology only in degrees $0$ and $1$. The cone of evaluation
from copies of $V_j[-1]$ representing generators of the head of the
cohomology module in degree $1$ has zero cohomology in degree $1$ after applying derived Hom from $V$. Indeed, after
derived Hom the evaluation is surjective in degree $1$ and its
domain has no other cohomology. Its cone represents the same object
in the singularity category because the domain is perfect.
Precomposition on the cohomology of the cone in degree $0$ gives the
next module. Before taking each corner remove projective summands.

All the algebras are symmetric, so the idempotents are stable under
the Nakayama functor. Their semisimple quotients are split. The
least diagonal Cartan entry for block $39$ and its corners
is $3$ throughout. For the algebras obtained from $H$ it is
$2$ down to rank $5$ and $3$ thereafter, so no simple module
is projective. The omitted simples correspond in both directions.
Thus the corners carry the induced stable equivalences of Morita
type by Hu and Xi~\cite[Lemma~3.4, pp.~75--76]{ar14127301}.
At rank $1$ the simple modules correspond, giving a Morita
equivalence by~\cite[Proposition~3.3, $(2)\Rightarrow(1)$, p.~74]{ar14127301}.
Reversing the passage to corners by~\cite[Theorem~1.2, p.~62]{ar14127301}
and undoing the shifts and mutations proves the required lift.
The derived equivalences can be taken to be standard
by~\cite[Remark~2.2, pp.~66--67, and proof of Proposition~4.5,
p.~86]{ar14127301} and the final Morita equivalence.

\subsection{Restriction for the other Fischer blocks}
Use the subgroup inclusions and class fusions in the GAP Character Table Library~\cite{CTblLib} and the local criteria in Section~\ref{spfi:sec}.

\paragraph{The principal block of $\Fi_{22}$ and the faithful block of $2.\Fi_{22}$.}
For each of these blocks restrict to the inverse image
of $H$, removing the central character for the double cover.
For the principal block the four pairs given directly by restriction are
$(1,1),(2,5),(4,2),(6,4)$. For the fifth take
$S_{62}\otimes S_{60}^*$ on the triple cover. Its constituents have
indices $19,27,34$, each once. Only $27$ is in the principal block,
and its image in the stable category is $T_{15}$. The
two differences of valuations for these principal blocks
were determined in Section~\ref{spfi:sec}. In the last
local algebra of dimension $4$ use the argument with the
lengths of the syzygy and cosyzygy in that subsection.
For the faithful block of the double cover the only pairs
given directly by restriction are $(60,3),(71,6)$. Both choices of the sign of the syzygy exponent
in Section~\ref{spfi:sec} give the same final calculation. At rank
$5$ the four successive left mutations at $4,4,5,5$ can be grouped as
two simultaneous mutations at $\{4,5\}$ by the approximation targets
in Section~\ref{spfive:fi22}. For the five modules in the order
$75,76,92,93,96$ the multiplicities are given in Section~\ref{spfi:sec}.
Taking the quotient of each injective hull by the corresponding module
gives the simples $5,4,14,15,16$, respectively.

\paragraph{The group $6.\Fi_{22}$.}
For block $107$, restriction gives the two pairs $(191,4)$ and
$(193,5)$. Induction gives $(199,1)$, $(201,2)$ and $(207,3)$.
The sixth pair $233\mapsto16$ follows by tensoring $60$ from the
double cover with $62$ from the triple cover, since the product is
simple and $T_3\otimes T_{15}=T_{16}$. From the triple cover
only the correspondence $62\mapsto15$ is needed.

Tensor each of $63,64,65,66$ from the double cover with $60$
from the triple cover and project to block $107$. The resulting
classes have the form $[P_A]+2[S_h]+[S_j]$, where the four tuples
$(A,B,h,j)$ are respectively
\[
 \begin{gathered}
 (199,209,191,217),\ (201,211,193,219),\\
 (201,211,193,221),\ (199,209,191,223).
 \end{gathered}
\]
Here $P_A$ has layers $A/B/A$ and is the only projective which
can occur. As for the double cover, the images in the stable
category are $\Omega^d T_2,\Omega^d T_1,\Omega^{-d}T_1,\Omega^{-d}T_2$ in this
order, with $d=5$ or $-5$. Neither $T_1$ nor
$T_2$ occurs at an end of these syzygies. Hence $S_A$ is at
neither end of the indecomposable remainder. If $S_A$ occurred
in it, a nonzero map from $P_A$ would have image $A/B$ and
a nonzero map to $P_A$ would have image $B/A$. Then $S_B$ would occur at both ends, contrary to its multiplicity $1$. Thus $P_A$
splits off. For $\Omega^5T_2$ the head
is $4+11$ and the socle is $4+14$. For $\Omega^5T_1$ they are $5+12$
and $5+15$. The modules $\Omega^{-5}T_i$ have the ends interchanged
by duality. Thus $S_h$ occurs once at each end of the remainder
by adjunction. Removing these factors by the two triangles gives
$11/9/14$ and $12/10/15$ for the positive exponents and the
reverse layers for the negative exponents.
For $B=209,211$ take the triangle of the head map
$\Omega^{-1}S_A\to S_A$. The space of stable homomorphisms
has dimension $1$. The fibre product with the projective cover
$P_A\to S_A$ is $P_A\oplus(\radc P_A/\soc P_A)$, since the
projection to $P_A$ splits. Thus $S_B$ corresponds to the
quotient of the radical by the socle for the corresponding
projective over $kH$. The projected products of $S_{191},S_{193}$ with the inflated
simple of degree $428$ give $S_{225},S_{227}$, respectively, and the
filtration $3/7/3$ gives factors $6,9,6$ and $6,10,6$ on projection.
Neither set of multiplicities bounds a row of the Cartan matrix.
The projected modules are indecomposable by the stable equivalence
and self-dual since both tensor factors over $kH$ are self-dual.
Hence their layers are $6/9/6$ and $6/10/6$.

Let $a$ be the common vector of composition multiplicities for the images of
$229,231$. The automorphism of $k$ given by $x\mapsto x^5$,
followed by duality, interchanges these indices and fixes
each $T_i$. To bound $a$, tensor $67$ from the double cover
with $60$ from the triple cover. The projection to block $107$ has class
$2(199)+2(209)+225+229+231$ and corresponds in the stable
category to the uniserial module $1/7/1$.
Only the Cartan row at $199$ is bounded by these multiplicities.
The two copies of $199$ are required at the ends by adjunction, so
$P_{199}$ cannot split off. Removing both ends gives the inverse
image of $T_7$, with class $2(209)+225+229+231$. Its head and socle
each contain $209$ once by the preceding calculation of the image of
$209$. Removing these two copies gives a module $Z$
corresponding in the stable category to a module $Z_0$
with layers $13/(7+8+9)/13$. Indeed, adjoin the projective
cover of $\radc P_1/\soc P_1$ to the map from $T_7$ to this module
and take the kernel. For the map from $\radc P_1/\soc P_1$ to
this kernel adjoin the inclusion of the domain into its injective
hull and take the cokernel, discarding projective summands.
Both spaces of stable homomorphisms have dimension $1$.
The stable endomorphism ring of $Z_0$ has dimension $1$,
and no row of the Cartan matrix is bounded by $[Z]$.
Thus $Z$ is indecomposable. The composite of $x\mapsto x^5$
on coefficients with duality fixes $Z$ and $225$ and exchanges
$229$ and $231$. Hence $225$ is in the
middle and the other two factors occur at opposite ends.

Let $r$ be the common vector of composition multiplicities under projected restriction
and let $D$ be the local Cartan matrix. Write $e_i$ for a unit row
vector. The necessary conditions at $229,231$ are
\[
 a=r-qD\ge0,\qquad
 (2a+2e_6-2e_{13}-e_7-e_8)D^{-1}\in\mathbb{Z}_{\ge0}^{16},
 \qquad q\in\mathbb{Z}_{\ge0}^{16}.
\]
The second vector gives the multiplicities of the projective
summands of $F(Z)$, where $F$ denotes projected restriction
after removal of summands projective as bimodules. Enumerating $q_i$ from $0$
to $\min_{D_{ij}>0}\lfloor r_j/D_{ij}\rfloor$ gives twenty choices
from the first condition and six after the second. The inverse
image $S_{233}$ of $T_{16}$ forces $q_{16}=2$ by the transpose
formula. Substitute $a$ at both remaining indices in $[F]$,
keeping the other fourteen rows just determined. In row $13$ of
$D^{-1}[F]^{\mathrm{t}}G$, where $G$ is the Cartan matrix of block
$107$, the choices $2e_{16}$ and $2e_{16}+e_{13}$ give respectively
$14$ and $3$ copies of each of $229$ and $231$. The principal projection of
$T_5\otimes T_{13}$ is $T_{13}\oplus T_{16}$. Both dimensions
are prime to $5$. As for $T_{11}$ above, taking adjoints of
the two maps splitting off $T_{16}$ gives $T_{13}$ as a
summand of $T_5\otimes T_{16}$. The projected product of
the inflated simple of degree $78$ with $S_{233}$ has only eleven
copies of each disputed constituent. Thus $q=2e_{16}+e_{13}$ and
\[
 a=(0,0,0,1,1,1,1,1,3,3,1,1,3,1,1,2),\qquad
 F(Z)=P_9\oplus P_{10}\oplus Z_0.
\]

The submodule calculation is included since the vector $a$ alone does not
determine the module. Set $P'=P_9\oplus P_{10}$,
$Q'=P_{13}\oplus P_{14}\oplus P_{15}$ and in this calculation denote by $U$ the image
under $F$ of the socle of $Z$. It embeds in $P'\oplus Z_0$.
At each pair of indices with two common ordinary characters use
in increasing character order the lattice basis
$(1,\eta_{ij}),(0,5)$ after division by the powers of $5$ above,
lifting $\eta_{ij}$ to an integer. Use the coordinates of
$e_h\Lambda e_i$ for $P_i$ at vertex $h$. $U$ is isomorphic to
the image of $Q'\to P'$ given on the generators at $13,14,15$
by $(1,0,1,0),(1,0),(1,0)$.

The socles of $P_9,P_{10}$ belong to $U$ by essentiality,
using its spaces at $4,5$, respectively. At $4,5,11,12$
the lines annihilated by the radical of the endomorphism
algebra at the corresponding vertex are spanned by $(0,1)$.
The formula for the dimensions of spaces of homomorphisms
gives zero from the images of $209,211,225,227$ to $U$
and in reverse.
It gives dimensions $0$ and $1$ in some order from the images
of $217,223$, and likewise for $219,221$. For
$(i,j,h)=(11,9,14),(12,10,15)$ the maps from $i/j/h$ and $h/j/i$
to $P'\oplus Z_0$ are each unique up to scalar. Their images
are the sums of the line spanned by $(0,1)$ at the head
vertex and the socle at $j$. The first image lies in $U$,
so $(0,1)$ is excluded at $h$. At $14$ and $15$ a map
in the radical of the endomorphism algebra of the respective
projective has matrix $E_{12}$ on row vectors. Adding a scalar
multiple of this map to the identity
makes it possible to take $(1,0)$ at $14$ and $15$. At $6$ the annihilator
of the diagonal radical is spanned by the second and fourth
coordinate vectors. The maps from $6/9/6$ and $6/10/6$ exclude
both coordinate lines by the same calculation. Rescale the two
projectives so that $U_6=k(0,1,0,1)$.

At $13$ take basis vectors $v_1,\ldots,v_6$ in the order
$P_9,P_{10},Z_0$, with $v_5$ mapping to a basis of the head
of $Z_0$ and $v_6$ spanning its socle. Taking images and
inverse images under the elements of the chosen basis of
the algebra gives
\[
 k(v_2+2v_4)\subseteq U_{13}
 \subseteq \langle v_1+v_3,v_2,v_4,v_5,v_6\rangle .
\]
In forming these bounds impose equality as soon as either bound
has the required dimension and repeat. For a vector in the upper
space let $g$ be its first coordinate and $d$ its fifth. In suitable
bases at $7$ and $8$, and with the generators of $Z_0$ scaled accordingly,
take the first lattice basis vector for each arrow between $13$
and $7,8$ in either direction. The arrows from $13$ give $(g,3d),(g,d)$ and the arrows to $13$ give
$3xv_2+2yv_6,3xv_4+2yv_6$ on $(x,y)$, respectively. Both outgoing
images are nonzero. Indeed $7,8$ cannot occur in the head since there are
no nonzero maps to the images of $209,211$, and the arrows from
$11,12$ vanish on these lines.

If $g$ vanishes on $U_{13}$, the images in $U_{13}$ of both $U_7$ and $U_8$ are $kv_6$. Since
some $d\ne0$, the lower bound now gives $v_5+cv_2\in U_{13}$ for
some $c$. Sending $v_5$ to $v_2$ defines a map
$Z_0\to P_9$. Thus $U$ contains the graph of a multiple of this
map as a direct summand, since the projection onto the graph
along $P'$ restricts to a retraction on $U$. This contradicts
indecomposability and length. Otherwise the two image lines at $13$
project onto $kv_2$ and $kv_4$ in $P'$. Together with a vector
with $g\ne0$ they span $U_{13}$ and exclude $v_6$. As $kv_6$ is
the simple socle of $Z_0$, projection to $P'$ is injective on $U$.
Its image contains the three claimed generators. Their
products with the algebra basis give exactly the multiplicities $a$, proving
the claim.

For the orientation with $217\mapsto 11/9/14$ the Hom calculation
shows that $U$ is isomorphic to the image at $231$. The image at $229$ is obtained
from the reverse map $P'\to Q'$ with rows $(1,0,1,0)$ at both
$9$ and $10$. Indeed, for each map $f$ the space of $hf+fl$,
with $h,l$ endomorphisms of its codomain and domain, has
dimension $8$, the dimension of the whole space of
homomorphisms. This is the image of the differential at the
identity of the action map for the two automorphism groups.
Thus the orbit is open. Each space of homomorphisms is
irreducible, so its open orbit is unique. The automorphism
$x\mapsto x^5$ on coefficients followed by duality takes
one open orbit to the other.

Apply the successive syzygies, cosyzygies and left mutations in
the table for block $107$ in Section~\ref{spfi:sec}, starting
with the six pairs above. The five approximation targets there give
the indicated pairs. Before the last cosyzygy the image has
length $5$ with simple socle over a local algebra of dimension
$6$, so the cosyzygy is simple.
The other orientation interchanges $217,223$ and $219,221$ and
also $229,231$ throughout. This proves the lift for block $107$,
and conjugation gives block $108$.

\paragraph{Both blocks of $\Fi_{23}$.}
Let $G=\Fi_{23}$ and $H'=2.\Fi_{22}$. The central involution $z$
of $H'$ fuses to $2A$ in $G$, with $|\Cent_G(z)|=|H'|$, whence
$H'=\Cent_G(z)$. Let $P$ be a Sylow $5$-subgroup of $H'$. By
Section~\ref{spfi:sec}, for either central character of $\langle z\rangle$
the projected bimodule for the corresponding blocks has a unique
indecomposable summand with vertex $\Delta P$. It induces a stable
equivalence of Morita type. The other summands are projective bimodules,
by the Morita equivalences at the lines of $P$. Thus the whole projected
bimodule induces the same stable equivalence. The formula
for the dimensions of spaces of homomorphisms applies before
removing the summands projective as bimodules, since the
composite with the adjoint is still the identity plus a
functor given by a projective bimodule.
For the principal block use both orders of $28,29$ and for the
second block all four choices of order in Section~\ref{spfi:sec}.
For the second block the product on $9/51/9$ and the
multiplication in the basic order were determined in that
subsection. Thus the
two restrictions involve blocks $1,2$ of $\Fi_{23}$ and blocks $1,39$
of $2.\Fi_{22}$, respectively.

\paragraph{The quotient $\Fi_{24}'$.}
For block $3$ of $\Fi_{24}'$ the tilting complex uses block
$2$ of $\Fi_{23}$, whereas projected restriction uses the principal
block. Under projected restriction the reduction of $\chi_5$ maps to
$T_{10}$ of degree $274482$, where now $T_i$ denotes the simple of
$\Fi_{23}$ with full table index $i$. Use the tensor product
calculation of Section~\ref{spfi:sec} for this module.
For block $1$ use the
composite through the principal $\Fi_{23}$ and $\Fi_{22}$ blocks.
For block $2$ of $\Fi_{24}'$, Section~\ref{spfive:fi24}
uses block $83$ of the normaliser of a subgroup generated by
a $3A$-element. The group $2\times\Fi_{23}$ occurs in
$\Fi_{24}'.2$.

\subsection{Faithful blocks $45$ and $46$ of $3.\Fi_{24}'$}
Let $G=3.\Fi_{24}'$, $Z=\Zent(G)$ and $H'=Z\times\Fi_{23}$.
Fix the nontrivial character of $Z$ belonging to block $45$.
For $H'$ take this character and the principal block of $\Fi_{23}$.
Let $P$ be a Sylow $5$-subgroup of $H'$ and $M$ the unique
indecomposable summand of the bimodule inducing projected restriction
with vertex $\Delta P$.
It induces the stable equivalence of Morita type of
Section~\ref{spfi:sec}. At a line $Q<P$, after removing the common
$kQ$ and the central character, the matrix of projected restriction from
the second block of $\mathfrak{A}_9$ to the principal block of $\mathfrak{S}_7$ has rows
$e_1,e_2,e_4,(1,0,2,2)$ in degree orders $8,28,34,134$ and
$1,6,8,13$, respectively. Thus the whole bimodule at the line
has an extra summand. Use projected induction and restriction
only to bound multiplicities, applying the formula for dimensions
of spaces of homomorphisms to the equivalence induced by $M$.

\paragraph{Determining the first columns.}
Use the projective and Brauer characters constructed for block
$45$ in Section~\ref{spfi:sec}. In expressions for Brauer characters
write the index of an ordinary character for its restriction
to the $5$-regular classes. The irreducible Brauer characters
corresponding to the four projective covers there are, in order,
\[
 115,\quad 109+115+125-157-165+191,\quad
 S=165-115-125,\quad 157-109-125 .
\]
Subtract the corresponding summands from each projective character
and the corresponding composition factors from each Brauer character,
with multiplicities given by the dual pairings.

For the remaining twelve projectives take the ordinary indices
\[
 109,111,117,191,137,149,147,187,205,215,231,249
\]
in this order. At each step take the projective characters $y$
with zero entries at all preceding indices. At the current index $i$
one of these has entry $1$. These twelve choices give a unitriangular
matrix. There are twelve indecomposable projectives left, since
the block has sixteen simple modules. Group them according to
the first of the twelve indices at which they have a positive
entry. By positivity each of the twelve sets is nonempty,
so each consists of one column $p_i$.
Since some $y$ at this step has $y_i=1$, the entry of $p_i$ at $i$
is $1$. Thus $p_i$ occurs $y_i$ times in every such $y$. Write $S_i$ for
its simple module. For $y_i>0$,
$p_i\le\lfloor y/y_i\rfloor$ coordinatewise.

After the first two steps, imposing just the additional zero at
$147$ or just the zero at $149$ gives rank $9$ in either case.
In each case the least positive entry at that index before imposing
the zero is $1$. Thus exactly one of the ten remaining columns
is nonzero there, with entry $1$, since nine are needed to span
the projective characters satisfying the extra condition. The
two constituents are distinct since the two coordinates are
independent on this span before imposing either extra zero,
by the unitriangular matrix. The outer automorphism followed
by duality exchanges the two ordinary characters and fixes
the rest. The corresponding two columns agree away from $147$ and
$149$, so for their common entries use also the bounds
$\lfloor y/(y_{147}+y_{149})\rfloor$ for $y$ vanishing at $109,111$
with $y_{147}+y_{149}>0$.
To enumerate a column, vary its twelve entries between
$0$ and these bounds, imposing the preceding zeros and current
$1$. Expand in the unitriangular basis to recover the full column.
Require nonnegative entries, all the bounds and nonnegative pairings
with the remaining Brauer characters. For a column fixed
by the involution also require
equal entries at $147$ and $149$. The columns at
$137,187,191,205,215,231,249$ are unique. Their supports are
\[
\begin{gathered}
 \{137,183,205\},\ \{183,187,205,215\},\ \{125,157,165,191\},\\
 \{205,215,227,249\},\ \{197,215,227\},\
 \{231,239,249\},\ \{227,239,249\},
\end{gathered}
\]
all with multiplicity $1$. There remain $365$ possibilities for
the exchanged pair of columns.

At $117,125,147,149$ the possible entries outside the respective
columns $117,191,147,149$ are $0$ or $1$ in columns $111,109,111,111$,
respectively, and $0$ elsewhere. Thus the irreducible Brauer
characters are $117-b111$, $125-a109$, $147-d111$, $149-d111$,
where $a,b,d\in\{0,1\}$. Here $125-a109$ is paired with
the column at $191$.
The projected restrictions of $109,111,115,157-109-125$ are the
simples $T_1,T_3,T_5,T_{26}$. In particular the first three
ordinary characters reduce irreducibly, since no simple in this block
has zero projected restriction. For $117-b111$ the projected restriction has class
$(2-b)T_3+T_4+T_{20}$. The Cartan entries at $(4,3),(4,20)$
vanish, so $T_4$ splits off. Its degree $5083$ is prime to $5$,
whereas a summand of smaller vertex has dimension divisible by
$5$. Hence $T_4$ is the image under $M$. The remaining degree
$(2-b)3588+1948284$ is divisible by $5$, so $b=0$.

For the second of the four irreducible Brauer characters above,
take every nonzero vector of composition multiplicities bounded
by its projected restriction. Apply the formula for dimensions
of spaces of homomorphisms using the five images already known to be simple.
There are no nonzero maps to them, and the endomorphism algebra
must have positive integral dimension. To evaluate the form for
the source on ordinary lifts use the
orthogonal projection onto the span of the projective characters,
namely $D_*(D_*^{\mathrm{t}}D_*)^{-1}D_*^{\mathrm{t}}$ for a decomposition matrix $D_*$.
This projection is unchanged if one uses any basis of that span as
columns. Requiring also divisibility of the discarded degree by
$5$ leaves just $T_{46}$.
The lifts as summands of permutation lattices with characters $\chi_{125},\chi_{109}$ are
orthogonal. The former is obtained by induction of ordinary
character $9$ of $\Fi_{23}$ and projection to block $45$. Homomorphisms
between summands of permutation modules lift, by the orbit bases
for maps of permutation modules. Hence the two reductions have
zero Hom in either direction. If $a=1$ the first has length $2$
with $109$ at an end. Thus $a=0$.

Write $V$ for the projected restriction at $125$. Its lift has
character $\chi_{10}+\Phi_{10}$, where $\Phi_{10}$ is the character
of the projective cover of $T_{10}$. The tensor product with
character $\chi_{109}\chi_{110}$ gives $T_{10}$ as a trivial
source module after projection and restriction, by
Section~\ref{spfi:sec}. Its lift as a trivial source
module has character $\chi_{10}$ by the decomposition matrix.
After removing the central character both modules
are self-dual. For $V$ use the outer automorphism followed by
duality, since the automorphism preserves the conjugacy class of
the subgroup and induces an inner automorphism on its $\Fi_{23}$
factor after conjugation.

In $\Norm_{\Fi_{23}}(P)$ take the trivial character of the central
involution. The quotient by that involution is $P\rtimes E$,
where $E\le\mathrm{GL}_2(5)$ has order $96$. It contains the scalars
since its projective image has order dividing $120$. Its image
in $\mathrm{PGL}_2(5)\simeq \mathfrak{S}_5$ has index $5$. Thus, up to
conjugacy, $E$ is the normaliser of a quaternion subgroup of order
$8$. Indeed this normaliser has order $96$ and all subgroups of
index $5$ in $\mathfrak{S}_5$ are conjugate.

For both $V$ and $T_{10}$ restriction to the normaliser has
a unique summand with vertex $P$ in this block, by Green
correspondence. For $V$ only $M$ can contribute it. Such a
summand is inflated from a simple $E$-module, since it has
trivial source and $P$ is normal. It is self-dual by uniqueness.
Its dimension is $2$ modulo $5$, since summands of smaller vertex
have dimension divisible by $5$. The irreducible characters of $E$
have degrees $1,2,3,4$ with multiplicities $4,6,4,2$, respectively.
The summand therefore affords one of the two self-dual characters
of degree $2$.
For $1\ne u\in Q$ the Brauer quotient before projection at the
central involution has dimension $\chi_{10}(u)=7$. Of this bound
the summand of vertex $P$ uses $2$.

The order of the stabiliser $E_Q$ of a line is at least $96/6$ and
divides both $96$ and $80$, the order of the triangular group.
Thus $|E_Q|=16$. It is a Sylow
$2$-subgroup of the triangular group stabilising the line, hence
conjugate to the diagonal group. The summands of vertex
$Q$ are obtained up to projectives by inflating irreducible characters
of $E_Q$ to $Q\rtimes E_Q$ and inducing to $P\rtimes E$. Indeed the corresponding
projective covers for $(P/Q)\rtimes E_Q$ are induced from $E_Q$.
The Brauer construction at $Q$ of the induced module gives just
this cover, since distinct lines intersect trivially. Thus there
is exactly one nonprojective summand in each such induced module,
of vertex $Q$ up to conjugacy. Its contribution at $Q$ is $5$ times the
degree of the character of $E_Q$. Hence at most one linear character can
occur. For each of the two characters of degree $2$ there
are therefore $17$ choices. It suffices to compare the characters
on restriction to $E$. For the calculation take $E$ to be the
normaliser in $\mathrm{GL}_2(5)$ of the group generated by
\[
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 \begin{pmatrix}2&0\\0&3\end{pmatrix}.
\]
Take $Q$ to be the first coordinate line. Let $\pi,\pi_Q$
be the permutation characters of $E,E_Q$ on $P,P/Q$,
respectively. The projective covers of the simple modules
inflated from $E$ are obtained by induction from $E$. Thus
their restrictions have characters $\pi\chi$ for $\chi\in\operatorname{Irr}(E)$.
By the Mackey formula the $17$ possible additions to each
character of degree $2$ are $0$ and
$\operatorname{Ind}_{E_Q}^{E}(\pi_Q\eta)$ for $\eta\in\operatorname{Irr}(E_Q)$,
up to projective summands. Express these characters in the
basis $\operatorname{Irr}(E)$. The matrix of the sixteen $\pi\chi$ has
elementary divisors $1$ twelve times, $5$ three times and $25$
once. Multiplying each of the $17^2$ differences of the two
lists by the inverse matrix gives no integral row. But
$V-T_{10}$ has projective character after restriction and
projection.
Thus the summands of vertex $P$ coincide, and Green correspondence
gives the image $T_{10}$ at $125$.

After these seven pairs the projectives at $125,10$ restrict to
modules $L,L'$ with factors $S,S$ and $T,T$ respectively, where
$T=T_{30}$. Both have no projective summands and correspond stably.
Write $P_T$ for the projective cover in the corner. The preceding
bounds on composition multiplicities using the seven pairs
leave $[T]$ or $[T]+[P_T]$ for the image $X$ of $S$.
Indeed, passage to the corner restricts the vector of
multiplicities and removes projective summands. Only $P_T$
can be subtracted from the larger vector. If either $L$ or
$L'$ splits, both do by the Krull--Schmidt theorem in the
stable categories and $X\simeq T$. Otherwise apply the exact functor
without projective bimodule summands to the extension of $S$ by $S$.
If $X$ has the larger multiplicities, this gives
\[
 0\longrightarrow X\longrightarrow L'\oplus P_T^2
             \longrightarrow X\longrightarrow0 ,
\]
since the Cartan matrix is nonsingular. Hence the head and
socle of $X$ consist of copies of $T$. Both sets of omitted simples
are stable under the respective dualities. Compose the outer
automorphism with an inner one so that it stabilises
$H'$ and $P$. The summand $M$ is unique with vertex $\Delta P$,
so the dualities correspond also after restriction to the corners.
Thus $X$ is self-dual. Its head and socle
have the same length and are disjoint since $X$ is indecomposable and
nonsimple. There are only five copies of $T$, so this length $h$
is at most $2$. Thus $X$ is the image of a map
$P_T^h\to P_T^h$ with entries in the radical of the endomorphism
algebra of $P_T$. This algebra has four ordinary coordinates
of multiplicity $1$, with unit weights after multiplication
by $25$. By the congruences for the diagonal lattice above
the square of its radical has dimension at most $1$. At $T$
the image of the matrix has dimension at most $2h$, since
its $h$ generators have radical multiples in $h$ copies of
this square. This
contradicts the five copies of $T$ and proves the eighth pair.

\paragraph{The corner with eight simple modules.}
Restrict to $20,28,29,35,45,48,50,66$ for $\Fi_{23}$. For
$147-d111,149-d111$ the bounds on multiplicities give
$(1-d)T_3+T_{45}+T_{48}+T_{66}$ before taking the corner. There
remain $T_{45}+T_{48}+T_{66}$ with no possible projective summand.
For each of the $365$ choices the formula for dimensions of
spaces of homomorphisms gives dimension $1$ for both endomorphism
algebras and for the maps between the two images in either direction.
They are dual, and the three factors are self-dual. Maps through the
head into the socle of the dual form a space of dimension the
sum of the squares of the multiplicities in the head. Dually
the same bound applies to the socle. Thus the two modules are
uniserial with the layers in reverse order.

The restricted projectives at $115,5$ give the inverse image of
$T_{48}$ with factors the two exchanged simples and the simple at
$215$. The multiplicities exclude projective summands, so
the inverse image without projective summands is indecomposable.
By duality the exchanged simples must be at the ends. Hence
$48$ is at an end in each of the two uniserial
images by adjunction. The pairs $45,48$ and $45,66$ have two common
ordinary constituents each, and $48,66$ have only $\chi_{74}$ in
common. The nonzero path through all three vertices and reversal
by duality force both differences $\delta$ to be $1$. Indeed, by
Section~\ref{spfi:sec}, the exponents $n_{ijh}$ of the products
and of their reverses add to $2-\delta_{ij}-\delta_{jh}-\delta_{hi}$.
For the given path and its reverse both exponents are zero.
Hence $n_{ijh}=0$ for every ordering of the three vertices. In particular the one-dimensional space
between $48$ and $66$ factors through $45$, so they cannot be
successive layers. The images are $48/45/66$ and $66/45/48$.

The restriction of $P_{26}$ has support $28,29,35,45,50$. Its
only common constituent with either uniserial module is the middle
factor $45$. Thus there are no nonzero maps in either direction.
For $G$ the corresponding restricted projective has one copy
of $231$ and equal multiplicities of the exchanged pair. The
multiplicities exclude projective summands, and adjunction in
the stable categories excludes the exchanged simples at both ends. The single
copy of $231$ therefore splits off and nothing can remain. Thus
the restriction of $P_{26}$ is the image at $231$. This forces the
entry at $\chi_{231}$ of the exchanged columns to be zero and
leaves $35$ choices.

For the order on the eight vertices the necessary descent is as
follows. The irreducible Brauer characters in the principal
block of $\Fi_{23}$ are fixed by the Galois automorphism raising roots of unity of order prime to $5$ to their fifth powers, so
the simples are defined over $\mathbb{F}_5$
and the primitive idempotents lift over $\mathbb{Z}_5$. The ordinary
characters in the block are rational except for $28$ and $29$, of
conductor $11$ and fixed by the automorphism raising eleventh roots of unity to the fifth power.
They have values in $\mathbb{Q}_5$. Since the decomposition
numbers are $0$ or $1$, a lifted primitive idempotent has rank
$1$ in each ordinary component on which it is nonzero.
Thus each such component is split, so the
lattices may be enumerated over $\mathbb{Z}_5$.

Use the same diagonal congruences and projected valuations as above.
After division by the projected ideals the off-diagonal lattices
contain $5\mathbb{Z}_5^m$ for $m$ common coordinates, since each
$\delta^\chi=b_{ij}^\chi-a_{ij}^\chi$ is $0$ or $1$ by
trace duality and the inclusion of $L_{ij}L_{ji}$ in the
radical of $L_{ii}$, applied at each $\chi$. Their reductions contain the coordinate
axes with $\delta^\chi=0$. On the other coordinates the projections are
surjective but the reduction contains no coordinate axis. Thus for
two such coordinates take a line with both entries nonzero.
Only columns $28,29$ have three common constituents,
$46,56,65$. Here allow also a line with three nonzero entries
or a plane whose normal has three nonzero entries. The
opposite space on these coordinates is
the orthogonal complement for the weights $u_\chi$.

In each component fix a vertex $w$ and set
$a_{wj}=0$ for all $j\ne w$ by diagonal conjugation. The product
inclusions give $0\le a_{ij}\le a_{iw}$ for other vertices.
Enumerate these integers subject to the opposite sums, the triangle
inequalities and the bound $a_{ij}+a_{jh}\ge b_{ih}$ on a single
common component. In a component containing a triangle, duality
equates the cyclic sum with the reversed sum on the dual vertices.
Indeed the character of each such component is self-dual. Compose
the anti-automorphism with an inner automorphism so
that it permutes the primitive idempotents according to duality.
It then takes the matrix units to scalar multiples of
the transposed units on the dual vertices, with product of the
three scalars equal to $1$. Duality interchanges $28$ and $29$
and preserves the differences $\delta^\chi$ on corresponding pairs.
The equations modulo $2$
on $(45,50,66),(35,45,50),(20,35,45)$ force the differences at
$(45,50),(35,45),(20,35)$ to be $1$. For the remaining residue
spaces enumerate the ratios of the nonzero coordinates over
$\mathbb{F}_5^\times$, using the normal for a plane. For $i<j$ use the path direction
$i\to j$, that is, $e_j\Lambda e_i$, and
take ratios to the first nonzero coordinate in increasing ordinary
character order. In lexicographic order of $(i,j,\chi)$ set a
ratio to $1$ whenever its exponent row for diagonal changes is
independent modulo $2$ of the rows already used. An odd minor is
invertible modulo $4$,
so this normalisation is possible. With the valuations and
the dimensions of the spaces modulo $5$ fixed there are
$155,68,16$ cases with $0,1,2$ free ratios, respectively.
For each of the resulting $683$ choices require that the
product of any two composable basis elements belong to the
corresponding lattice. This leaves $153$ possibilities.

To distinguish these possibilities use the stable equivalence for the
principal block of $\Fi_{23}$ in Section~\ref{spfi:sec}. Its corner $A$ with ten
simples and the present corner share the vertices
$I=(28,29,35,45,48,50)$. Let $e$ be the sum of their idempotents.
For $j\in I$ take the largest submodule $X_j$ of the injective
hull of $T_j$ with only omitted factors above $T_j$. It exists
since the sum of any two such submodules still restricts to
$eT_j$. $X_j\simeq\Hom_{eAe}(eA,eT_j)$. Indeed, the
coinduced module restricts to $eT_j$ and has simple socle $T_j$
by adjunction, so it embeds in $X_j$. Conversely, by adjunction
$X_j$ maps to the coinduced module by a map extending the
socle inclusion, hence by an injection.
Starting with $T_j$, extend the current submodule $X$ by the
whole omitted part of the socle of the quotient of the hull by
$X$. For each omitted $T_h$ this uses a basis of
$\operatorname{Ext}^1_A(T_h,X)$ since $\Hom_A(T_h,I(T_j))=0$,
where $I(T_j)$ denotes the injective hull. For the calculation
over the corresponding corner for $\Fi_{22}$ use the modules
in Section~\ref{spfi:sec}. For the images of $T_h,X$,
compute the space of stable homomorphisms from the syzygy
of the first image to the second. For each $j$ at each stage
at most one such space is nonzero and then it has dimension
$1$. The cone of a nonzero morphism gives the next module
in the stable category. This gives successively $26$, then
$46$ at $29$, just $46$ at $45$ and just $30$ at $48$.

By coinduction the arrow multiplicity $i\to j$ is
\[
 \dim\Hom_{eAe}(e\radc P_i,eT_j)
 =\dim\Hom_A(\radc P_i,X_j)
 =\dim\operatorname{Ext}^1_A(T_i,X_j).
\]
The last equality follows since the injection from
$\Hom_A(T_i,X_j)$ into $\Hom_A(P_i,X_j)$ is an isomorphism.
Both spaces have dimension $\delta_{ij}$ by the simple socle
and $[X_j:T_i]=\delta_{ij}$. In the order $I$ the matrix is
\[
 \begin{pmatrix}
 0&1&0&0&0&0\\0&0&1&0&0&1\\1&0&0&1&0&0\\
 0&0&1&0&1&1\\0&0&0&1&0&0\\1&0&0&1&0&0
 \end{pmatrix}.
\]
Computing the radical modulo its square on these six vertices
in each of the $153$ algebras gives this matrix just once, and
the matrix with $28,29$ interchanged just once. In the stated
order all differences for pairs with two common constituents
are $1$. On the three coordinates
of the space of paths from $28$ to $29$, that is, of maps
$P_{29}\to P_{28}$, the residue space after division by the
projected ideals is the line through $(1,1,1)$.

By adjunction the multiplicity of $j$ in the head of the
restriction of $P_{26}$ to $I$ is $[X_j:T_{26}]$. Thus its
head is $29$ and its socle is $28$ by duality. Neither $20$ nor $66$
occurs, so the same holds on all eight vertices. Its vector of composition multiplicities is
$(0,3,3,2,1,0,2,0)$. It is the image of a map $P_{29}\to P_{28}$
over $\mathbb{F}_5$ since the projective, head and socle descend.
Of the $31$ lines in this Hom space of dimension $3$, $25$ give
these multiplicities. Their images are isomorphic, as is seen by solving
the arrow equations for maps from one such image to the others
and taking a map nonzero on the simple head in each case.

Mutate left at $48$ and right at $66$, both through $P_{45}$.
The module $66/45/48$ becomes the simple at $45$. Omit
this pair, take one cosyzygy and mutate left at $50$ through
$P_{29}\oplus P_{48}$. The module $48/45/66$ now gives the
simple at $48$. To follow $215$, remove the two ends of the
inverse image of $T_{48}$ at rank $8$ by the two triangles
above. The head corresponds to $66/45/48$ and the socle to
$48/45/66$. The middle corresponds to $T_{50}$, still simple
at rank $6$.
After omitting this pair the restriction of $P_{26}$ gives the
pair $(231,28)$ at rank $5$.

To determine the source algebra used in the next calculation,
use the corner on the six vertices $137,187,205,215,231,249$. Their
ordinary constituents have conductor $3$ and degree prime to $5$
by the character table. They are fixed by the outer automorphism
followed by duality, as are the six vertices. Hence the preceding
order calculation applies over $W(k)$. There are five pairs
of columns with two common constituents. The four equations
for triples force the differences to be all $0$ or all $1$.
The two multiplication tables obtained as above have centres
of dimensions $15$ and $10$ respectively, by commuting a general
element with the basis. The target centre has dimension $10$.

Let $C$ be a split basic algebra which is symmetric. The
dimension of its stable centre is the dimension of its centre
less the rank of its Cartan matrix in $k$. Indeed the
endomorphisms of the regular bimodule which factor through
projective bimodules
take $1$ to elements of the form $\sum_i b_i x b_i'$ for
dual bases $b_i,b_i'$ of a symmetrising form $\tau$ and
$x\in C$. To see this use the free bimodule $C\otimes_k C$.
Under the isomorphism
\[
 a\otimes b\longmapsto (w\mapsto a\,\tau(bw))
 \quad\text{onto }\End_k(C)
\]
the possible images of $1$ commute with left multiplication
and hence are precisely right multiplications. The maps from
the free bimodule to $C$ have the form $a\otimes b\mapsto ayb$.
Pairing $\sum_i b_i x b_i'$ with $w$ now gives the trace
of $z\mapsto wzx$. This vanishes if either $w$ or $x$ is
in the radical and on primitive idempotents gives the Cartan
matrix, as required.

A stable equivalence of Morita type preserves the stable
centre. Indeed on bimodules projective on each side one
tensors on the two sides by the bimodules of the equivalence.
The composites are the identity up to projective bimodule
summands, and the regular bimodules correspond up to such
summands. In fact a tensor product with a projective bimodule
on the left is projective as a bimodule when the other factor
is projective on the right, as one sees using a free bimodule.
The analogous assertion holds on interchanging the sides.

Here the two Cartan matrices have rank $5$ modulo $5$, so the
maps through projective bimodules form spaces of equal
dimension, and the stable centres are isomorphic. Thus the
centre for $G$ at this stage has dimension $10$ and all
the differences are $1$.

\paragraph{The remaining corners.}
The respective orders of the remaining indices are
$(137,187,205,249)$ and $(20,29,35,66)$. Write $U_4$ for the
inverse stable equivalence. First bound the composition multiplicities of
$U_4(\Omega^{-1}T_{20})$.

At rank $8$ use the following combinations of ordinary characters, $137-a117-m111$,
$0\le a\le1$, $0\le m\le3$. These upper bounds suffice by the
column bounds. For $m=3$ and $a=1$ the coefficient of $T_3$ in
the projection of the restriction is $-1$. For $m=3$ and $a=0$ no vector of composition
multiplicities satisfies the preceding conditions with the seven images already known to be simple.
For the remaining choices the same conditions give for $137$
the class $T_{20}+T_{28}+T_{29}+2T_{35}$ or this class plus the
projective at $20$ after passage to rank $8$. Only this projective
can be subtracted. Let $C,D$ be the Cartan matrices of the source and target
at rank $8$, respectively, and $X_i$ the known image at $i$. For the vector
$w$ of composition multiplicities of the inverse image of $T_{20}$ use
\[
 wC^{-1}e_i^{\mathrm{t}}=e_{20}D^{-1}[X_i]^{\mathrm{t}}.
\]
Indeed, if $F_8,U_8$ denote the matrices on simple classes of
the two adjoint functors without projective bimodule summands at
rank $8$, then $U_8C^{-1}=D^{-1}F_8^{\mathrm{t}}$ by adjunction on
projectives. Take the entry at $(20,i)$. For each of the $35$ choices
enumerate the vectors of composition multiplicities bounded by projected induction, restricted to the
eight indices. Impose this equation at $147,149,231,137$ for both
choices at $137$ and require $wC^{-1}w^{\mathrm{t}}-(D^{-1})_{20,20}$ to be
a nonnegative integer. In the order $137,147,149,187,205,215,231,249$
the possibilities are
\[
 (1,1,1,2,0,0,0,0),\qquad (4,j,j,4,1,0,0,0)\quad(1\le j\le5).
\]

The changes of tilting complexes act on the other side only. No
projective at an exchanged index can have been discarded before
its omission since it already contains $215$, absent here.
Projectives at $215$ and $231$ are excluded by their own absent heads.
Thus on the four vertices it is possible to restrict directly and remove
the projective summands. The resulting module is self-dual since the initial
inverse image is self-dual under outer conjugation followed by
duality and the four vertices are fixed. On the target side
$T_{20}$ becomes $\Omega^{-1}T_{20}$ at rank $4$, as is seen
by solving the arrow equations and taking an invertible
map. The possibilities on the source side are $(1,2,0,0)$ and
$(4,4,1,0)$, since only the first row of the Cartan matrix is
bounded by the latter vector
and subtracting it gives the former.

Number these four vertices from $0$. The quiver is the doubled
path. Write $A,B$ for $0\to1,1\to0$, and now $C,D$ for
$1\to2,2\to1$, composing from left to right. Suppose the longer
vector occurs. The single copy of $2$ is internal by self-duality,
so both $C,D$ act nontrivially. The ranks of $A,B$ are equal.
Indeed the spaces in this algebra spanned by paths from $0$ to $1$ and from $1$ to $0$ have bases $A,ABA$
and $B,BAB$, so
duality changes the opposite arrow only by a nonzero scalar and
multiplication by a unit. All fourth radicals of projectives are
in their socles and act by zero. Restriction to the two arrows between
$0$ and $1$ therefore gives a sum of strings given by alternating words of at most
four letters. If the common rank is $r$, the head and socle multiplicities
at $0$ are $4-r$. They are disjoint and the arrow product is
nilpotent, whence $r=2$ or $3$.

In the multiplication table $ABA=3ACD$ and $BAB=3CDB$. Since
duality exchanges $ABA$ and $BAB$ up to nonzero scalars modulo
the fourth radical, they vanish together on the module. If both
act nontrivially, then $ACDB\ne0$ because the intermediate space
at $2$ is a line, contrary to $ABAB=0$. A simple summand at vertex
$0$ would split off over the full algebra. Listing alternating words of lengths $1$ to $4$
with four occurrences of each letter in total and equal arrow
ranks, these exclusions leave just
\[
 (1,1,010,010),\qquad (1,01,10,010),\qquad (01,01,10,10).
\]
Now $ABA=BAB=0$, so $ACD=CDB=0$ and $AC=DB=0$ since both adjacent
maps at the line are nonzero. Thus a string $010$ cannot attach to
vertex $2$. In the last case a linear combination of the two copies
of $10$ is killed by $C$, and the image of $D$ lies in the radical
of the restriction. There is
a direct summand in every case, a contradiction. The shorter vector
gives the uniserial $187/137/187$ by self-duality.

The restricted projectives of the pair $(231,28)$ give corresponding
modules $249/205/249$ and a module with composition multiplicities $(0,3,2,1)$. To form the
almost split sequences ending at these modules, push out each
projective cover sequence along a generator of the one-dimensional
space of stable homomorphisms from its kernel to the Auslander--Reiten translate.
After removing projectives the middle terms have summands with composition multiplicities
\[
 (0,0,1,1),\ (1,2,3,2)\qquad\text{and}\qquad
 (0,1,0,0),\ (0,1,2,1)
\]
respectively. The stable endomorphism rings of these four summands
have dimension $1$. The spaces of stable homomorphisms from the corresponding
end term have dimensions $1,0$ in either list. Since the stable equivalence
preserves almost split triangles and these dimensions, the first summands
correspond. In the first summand on the left
the arrow from $205$ to $249$ acts nontrivially, so
$U_4(T_{29})=205/249$ in order from head to socle.
The third cosyzygy of $187/137/187$ is $S_{249}$. Since the calculation
started with $\Omega^{-1}T_{20}$, compose $U_4$ with four
cosyzygies and remove the pair $T_{20},S_{249}$. The image
of $T_{29}$ now has multiplicities $(2,4,3)$ on restriction.
Its first two syzygies have multiplicities $(1,2,3)$ and $(0,0,1)$. Thus the second
is $S_{205}$, so remove this pair too.

The last two algebras have vertices $a,b$ with indices $137,187$
and $66,35$, respectively. Take arrows $u$ from $a$ to $b$,
$v$ back and a loop $x$ at $b$. Vary their representatives by
adding elements of the radical square over $\mathbb{F}_5$. In the
two multiplication tables this gives representatives with
$ux=xv=0$, $x^2=c(vu)^2$, $(uv)^2u=(vu)^2v=0$, where $c=3,2$
respectively. The eleven independent paths are
\[
 e_a,uv,(uv)^2,\quad e_b,vu,x,(vu)^2,\quad u,uvu,v,vuv .
\]
After rescaling $x$ this is the Brauer graph algebra of the
tree with two edges and multiplicities $(1,2,2)$. It has infinite
representation type. Indeed the corner at $b$ is generated by
$x,vu$ with zero mixed products and equal nonzero squares after
rescaling. Its quotient by the socle already has infinitely many
indecomposable modules of length $2$, given by proportional
nonzero actions with varying ratio. Inducing from a corner and
restricting back recovers the original module. Thus each of these
indecomposable modules is the restriction to the corner of some
indecomposable summand of its induced module.

The Green walk runs through all four half-edges, so the two
double-stepped Green walks both have length $2$. Thus the four
mouth modules of the two tubes of rank $2$ form one syzygy orbit
by Duffield~\cite[Definition~4.3, Lemma~4.4 and Theorem~4.5, with the intervening
description of Green walks, in arXiv:1509.02478v7]{ar150902478}.
The simple at the
truncated leaf lies at a mouth since its projective cover is
uniserial. Stable equivalence preserves these mouths, so a shift
aligns the two leaf simples. Omitting them leaves
$k[s,t]/(s^2,t^2)$, by taking $s=x+\iota vu$, $t=x-\iota vu$
after rescaling, with $\iota^2=-1$. The indecomposable nonprojective image of
its simple has odd length since it generates the stable Grothendieck
group $\mathbb{Z}/4$. It is annihilated by the socle. If nonsimple,
its radical equals its socle, since a simple submodule outside the
radical would split off. With head and socle dimensions $h,l$
its length is $h+l$ and its syzygy and cosyzygy have lengths
$4h-(h+l)$ and $4l-(h+l)$. One is strictly shorter since $h\ne l$.
Iteration gives a simple, hence the final Morita equivalence.
Reversing the passages to corners and the derived equivalences
gives the lift.

Finally $\Norm_G(P)=\Cent_G(P)\Norm_{H'}(P)$. The idempotent of $kC_2$ for its trivial character
has rank $1$ in the component of degree $3$ of $k\Cent_G(P)$. Hence it cuts out a full corner of the
normaliser block of $G$. As in Section~\ref{spfi:sec}, the
normaliser block of $H'$ is isomorphic to this corner, giving
a Morita equivalence of the local blocks. Conjugation carries
the proof to block $46$.

\paragraph{Dependence on the character calculations.}
For $\Fi_{22}$ and its central covers use the subgroup fusions,
Brauer tables, the Cartan matrices of the blocks numbered $39$ in
$2.\Fi_{22}$ and $3.\Fi_{22}$
and the two principal decomposition matrices specified above.
For $3.\Fi_{24}'$ the proof in Section~\ref{spfi:sec} uses
the stable equivalences for $45,46$ and $47,48$ only as
constructed at the maximal pairs and the subgroups of order $5$.
The bounds on the columns for $45$ are independent of the
decomposition matrix for $47$, and conversely.
The triality equivalences and their two actions follow from
Section~\ref{spfive:trial}.
\par\endgroup

\clearpage\section{\texorpdfstring{The sporadic Suzuki group and its covers at $p=5$}{The sporadic Suzuki group and its covers at p=5}}\label{app:suz}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\End\relax\def\End{\operatorname{End}}
\let\Hom\relax\def\Hom{\operatorname{Hom}}
\let\Br\relax\def\Br{\operatorname{Br}}
\let\radc\relax\def\radc{\operatorname{rad}}
\let\tr\relax\def\tr{\operatorname{tr}}
\let\Ext\relax\def\Ext{\operatorname{Ext}}
\let\Suz\relax\newcommand{\Suz}{\mathrm{Suz}}
\let\GG\relax\newcommand{\GG}{G_2(4)}
\let\FF\relax\newcommand{\FF}{\mathbb{F}}
\newtheorem{Appsuztheorem}{Theorem}
\newtheorem{Appsuzlemma}[Appsuztheorem]{Lemma}
This appendix compares the six faithful blocks of full defect with their Brauer
correspondents. For $2.\Suz.2$ the sign character and the field
automorphism of $2.\GG$ interchange the same two summands of the
bimodule inducing projected restriction. This gives the result for the
double cover from the calculation for the faithful block of $2.\GG$.
For the other covers a direct calculation shows that a module of degree $66$
restricts to a permutation module on a Sylow subgroup. The proof compares the
two maps on characters on every $5$-singular class and bounds the composition
multiplicities in the tensor products separately. For the principal block
the proof combines the stable equivalence induced by the Scott module with
the vanishing of the morphisms from $R\Gamma_c(Y(\dot w_0),\overline{\mathbb{F}}_5)$
to its nonzero shifts for $\GG$, using the whole cover.

\subsection{The blocks and their normalisers}
Work over $k=\overline{\FF}_5$. The isomorphisms of derived
tensor products below are preserved by extension of scalars.
A standard equivalence here is induced by a two-sided tilting complex.
Set
\[
 P=C_5^2,\quad E=\langle-I\rangle\times \mathfrak{S}_3,\quad
 W=\langle 2I\rangle\times \mathfrak{S}_3,\qquad A_U=k[P\rtimes U].
\]
Realise $P$ as the subspace of $\FF_5^3$ on which the sum of the coordinates is zero, with $\mathfrak{S}_3$ permuting the coordinates. Number
simple modules by their positions in the full Brauer tables of CTblLib~\cite{CTblLib},
and ordinary characters by their positions in the ordinary tables.
\begin{Appsuztheorem}\label{ap:suz:main}
Let $b$ be a block of full defect of a group in the table. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b$ occurs in the table, then it admits a standard derived
equivalence with its Brauer correspondent, whose algebra is
isomorphic to $A_W$.
\[
\begin{array}{c|rrrr}
\text{group}&\Suz&2.\Suz&3.\Suz&6.\Suz\\ \hline
\text{faithful blocks of full defect}&1&19&18,19&59,60
\end{array}
\]
\item If $b$ does not occur in the table, then it is obtained by
inflation from one of the blocks listed there.
\end{enumerate}
\end{Appsuztheorem}

For the principal block, Section~\ref{suzfive:principal} uses
adjunction to bound multiplicities in the Scott module and computes
the products of maps needed for the simple-minded collection.
For the faithful block of $2.\GG$,~\eqref{sm:six} is proved in
Proposition~\ref{sm:images} for the six simple modules of dimensions
$12,92,364,1924,2172,3276$ with the same complex $Y$.
Section~\ref{ap:suz:g} uses the corresponding summands of the tilting complex
to compute the products of maps in a corner with two simple modules.
For the ordinary and Brauer tables and the class fusions use
the GAP Character Table Library~\cite{CTblLib}. In particular use
$\GG{:}2<\Suz{:}2$ meeting $\Suz$ in $\GG$,
the indicated product subgroups, and the standard generators of
$6.\Suz$ in the representation of degree $12$ over $\mathbb{F}_{25}$
listed in the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/Suz/}{ATLAS of Group Representations}.
For $\GG$ apply Corollary~\ref{reg:fullcover} to $w_0$.
The proof gives derived equivalences without asserting that they are
splendid or specifying isomorphisms for arbitrary overgroups.

\subsection{Sylow subgroups and central characters}
Use Section~\ref{spfive:suz} with $P$ in place of $D$.
There the centralisers of the elements of order $5$ and the count
of Sylow subgroups give normaliser orders $300,600,600,1200$
in $\GG,\GG{:}2,\Suz,\Suz{:}2$, respectively. The torus of type
$w_0=-I$ has order $25$ in $\GG$ and the representative of the field
automorphism chosen there acts by $2I$. Hence $\GG{:}2$
and $\Suz$ both induce $W$ on $P$. Write $b$ for the principal
idempotent of $\Suz$ and $c_+,c_-$ for the principal and sign
idempotents above it in $\Suz{:}2$. For each $Q\le P$ let $e_Q$
be the principal idempotent of $\Cent_{\Suz}(Q)$. Use the
isomorphism on principal blocks of centralisers given there by
multiplication by $e_Q\Br_Q(c_+)$.

\paragraph{Extending central characters to the normalisers.}
Write $S$ for $2.\Suz$ and $Z=\langle z\rangle$ for its centre.
A complement $K$ to $P$ in $\Norm_S(P)$ has $K/Z=W$ and admits
a linear character nontrivial on $z$, by the argument with the
line centraliser containing $\mathfrak{A}_6$ in Section~\ref{spfive:suz}.
For the triple cover and the fibre product use
Section~\ref{suzfive:cases}. Thus in each case a central
character $\lambda$ extends to a linear character $\tilde\lambda$
of the corresponding normaliser $N$, and
$ne_\lambda\mapsto\tilde\lambda(n)\bar n$ gives an isomorphism
of the single block $kNe_\lambda$ with $A_W$. In each of the four groups in the table,
the centraliser of $P$ is the product of $P$ with the centre. Each central character
therefore gives exactly one maximal Brauer pair on $P$ and, by
Brauer's first main theorem, one block of full defect with the stated
correspondent. The block indices follow by central character and
inflation in the ordinary and Brauer tables.

\subsection{Extending the equivalence}
For nonsemisimple symmetric blocks $A,B$ the algebra $A\otimes_k B^{\mathrm{op}}$ is symmetric.
Write $\operatorname{st}$ for passage to its singularity category.
A bounded complex of bimodules perfect
on both sides is represented there by a bimodule projective on
both sides, as in the proof of Lemma~\ref{lem:recognition}. Indeed every object is represented by a module, and
restriction to either side preserves perfect objects, so each
restriction of this module has finite projective dimension and
hence is projective. These replacements preserve tensor identities
modulo perfect bimodules. This follows by checking that tensoring
a free bimodule with a complex of bimodules perfect on the other side gives
a perfect bimodule. Thus two-sided tilting complexes induce stable
equivalences of Morita type. By Krull--Schmidt, inverse identities in
the quotient give isomorphisms of bimodules after adding projective
summands.

\begin{Appsuzlemma}\label{ap:suz:trans}
Let $F:B\to A_E$ be a standard equivalence of nonsemisimple symmetric
blocks. Let $\alpha$ be a Morita self-equivalence of $B$ and $d$ the automorphism of
$A_E$ induced by $2I$ fixing $E$. Suppose that
$\operatorname{st}(F)\alpha\simeq d\,\operatorname{st}(F)$ in the singularity category of
bimodules. Then $F\alpha\simeq dF$ in the derived category of bimodules.
\end{Appsuzlemma}
\begin{proof}
By Section~\ref{spfive:scalar}, $d$ belongs to the torus acting by scalars
on a $W$-invariant complement of $J^2$ in $J=\radc kP$ and fixing $E$. This torus fixes each bounded rigid
complex of projectives up to isomorphism. Indeed its terms can
be taken to be sums of projectives given by primitive idempotents
of $kE$. The tangent space argument in the proof of
Theorem~\ref{th:ends} applies on these fixed terms, since rigidity
gives equality of cycles and boundaries in degree $1$.
Thus the orbit under change of bases is open. Its inverse image in
the torus is an open subgroup, hence the whole torus.
Apply this to $F(B)$. The complex inducing $F^{-1}dF$ is the regular
module after forgetting the source action. Thus concentration in
degree $0$ and full faithfulness give an invertible
bimodule, isomorphic to the one inducing $\alpha$ in the stable category of bimodules. Both are indecomposable
nonprojectives as bimodules, by tensoring with their inverses and
using locality of the block centre and nonseparability of the block.
Krull--Schmidt gives the assertion.
\end{proof}

Two other facts about this step are useful.
\begin{enumerate}
\item Suppose that a standard equivalence and a specified stable equivalence of
Morita type give isomorphic images of each simple module in the stable category.
Apply the specified equivalence first and then the inverse of the stable
equivalence induced by the standard one. The resulting self-equivalence of the source fixes every simple
module in the stable category. Remove projective bimodule summands from
the bimodules for this self-equivalence and its inverse. The remaining
bimodules induce a Morita equivalence by
\cite[Proposition~3.3, p.~74, $(4)\Rightarrow(1)$]{ar14127301}, since the blocks are
nonsemisimple and their semisimple quotients are split. Precomposing
the standard equivalence with this Morita equivalence gives the specified
bimodule up to isomorphism in the singularity category, by cancellation.
\item Consider crossed products $\widetilde A,\widetilde B$ of $A,B$ by $C_2$, and let
$\Delta=\bigoplus_{g\in C_2}\widetilde A_g\otimes_k(\widetilde B_{g^{-1}})^{\mathrm{op}}$.
If a two-sided tilting complex is invariant up to isomorphism in the derived category
when twisted on both sides by the nonidentity element, it gives a standard
equivalence of the crossed products. Use the homogeneous units representing the nonidentity element on the
two sides to compare the double twist with the original complex.
Composing the chosen isomorphism with its
translate and then with this comparison gives an invariant automorphism of the complex, hence an
invariant central unit on either side. Every such unit has an
invariant square root. Choose a scalar square root in $k$ and
use nilpotence of the radical and invertibility of $2$ to obtain a unique square root
of the remaining factor congruent to $1$ modulo the radical.
Divide the isomorphism by this square root and the chosen scalar root so that the composite is the identity.
The complex with this isomorphism is realised in the derived category of $\Delta$ by splitting the
averaging idempotent on the induced object. Indeed adjunction
expresses the endomorphisms of the induced object as matrices on its two
translates commuting with the action of $\Delta$. Projection to the graph of the
chosen coherent isomorphism is such a matrix,
with diagonal entries $1/2$, and bounded derived categories split
idempotents. Induce from $\Delta$ to $\widetilde A\otimes_k\widetilde B^{\mathrm{op}}$.
After restriction to the identity component the resulting functor is tensoring with the
original complex over the other identity component, by the
decomposition into two cosets. Its adjoint uses the dual complex with
dual coherent action. The unit and counit restrict to the adjunction
isomorphisms on the identity components, so they are isomorphisms. On the local side take the homogeneous
unit $2I\in W$ acting by $d$, with square $-I=w_0$.
\end{enumerate}

\subsection{The principal block}
For $H=\GG$ take $C=R\Gamma_c(Y(\dot w_0),k)$ and compute
morphisms in $D^{\mathrm{b}}(kH)$. As in Section~\ref{sm:apply},
choose a representative with projective terms on the left.
The torus of type $w_0$ is $P$ by the calculation above.
Since $F=F_4$ is split, $dF=0$ and $w_0=-I$, it follows that
$\mathbf{w}_0^2=\pi$ and $E$ is the whole Weyl group.
Corollary~\ref{reg:fullcover} with $d=2$ and
$p=5$ gives $\Hom(C,C[i])=0$ for $i\ne0$. For each $e\in E$
it also gives a unit $u_e$ in $\End(C)$ satisfying
$u_e r_t=r_{e(t)}u_e$, where $r_t$ denotes right multiplication
by $t\in P$. Take $u_1=1$. Use ordinary composition in $\End(C)$.

Apply the calculation of Appendix~\ref{app:orthogonal}, \S\S3--5,
with $H$ in place of the finite orthogonal group, $T=P$ and $H_0=1$.
In particular $t$ denotes the alternating trace on complexes of projective
$kH$-modules defined in the proof of Lemma~\ref{sm:recognition}.
The integral lift is projective on both sides by the same
stabiliser argument~\cite[Theorems~3.2 and~3.5, pp.~89--90]{Rick94}.
Here $|E|=12$ and the torus has order $25$. Thus the two Euler
characteristics and the trace of $\tau=\sum_{a\in P}r_a$ are,
by~\cite[Propositions~2.5--2.6, Remark~4.1]{Geck18},
\[
 \dim\End(C)=25\cdot12,\qquad
 \sum_i(-1)^i\dim\Hom(C,k[i])=1,\qquad
 t(\tau)=\frac{25R_T^H(1)(1)}{|H|}=4^{-6}\quad\text{in }k.
\]
In the last equality reduce only after the division in
characteristic $0$. Thus the trace is nonzero and the action of
$E$ on $P$ is faithful, as required in the argument with the
socle in the proof of Lemma~\ref{sm:recognition}.

To describe the action of the field automorphism, write
$S=\Cent_{\End(C)}(kP)$ and let
\[
 \delta(u)=\prod_i\det\big(u^*\mid\Hom(C,k[i])\big)^{(-1)^i}
 \qquad (u\in\End(C)^\times)
\]
where $u^*$ is precomposition. This is the character of \S4
of that appendix also for ordinary composition, since the
determinant of a product is independent of the order of its factors.
It is the identity on scalars. By the splitting there, $S$ is
local, $S^\times\cap\ker\delta=1+J(S)$ and it is possible to choose
multiplicative lifts $v_e$ of $e\in E$ in $\ker\delta$ with
$v_e r_t v_e^{-1}=r_{e(t)}$. Thus in $\End(C)^{\mathrm{op}}$
the assignments $t\mapsto r_t$, $e\mapsto v_{e^{-1}}$ give an
isomorphism from $A_E$. The block supporting $C$ is principal by
the Euler characteristic against $k$, and \S5 of that appendix
gives the standard derived equivalence with $A_E$, preserving the
given right $kP$-action on $C$.

The map $g\mathbf{U}\mapsto F_2(g)\mathbf{U}$ preserves the cover,
since $F_2(\dot w_0)=\dot w_0$. Its square is the split Frobenius for $\FF_4$, so it is a
universal homeomorphism. As in Section~\ref{sm:apply}, the
inverse of pullback gives an isomorphism of $C$ intertwining the
action of $H$ with its twist by $F_2$ and that of $P$ with its
twist by $2I$. Let $\phi$ be conjugation by this isomorphism on
$\End(C)$, so $\phi(r_t)=r_{2t}$ in the additive notation for $P$.
Using pullback instead changes $2I$ to $2^{-1}I$ and gives the
same action up to conjugation by $v_{w_0}$ on $kP$, since
$-2^{-1}=2$ in $\FF_5$.
The field automorphism fixes the trivial module. Hence the induced
maps on the spaces $\Hom(C,k[i])$ conjugate precomposition by $u$
to precomposition by $\phi(u)$, so $\delta\phi=\delta$.
Since $2I$ commutes with $E$,
$\phi(v_e)v_e^{-1}\in S^\times\cap\ker\delta=1+J(S)$.
Thus $z=|E|^{-1}\sum_e\phi(v_e)v_e^{-1}$ belongs to $1+J(S)$
and satisfies $\phi(v_f)z=zv_f$ for every $f\in E$.
Under $A_E\simeq\End(C)^{\mathrm{op}}$, the automorphism induced by $\phi$ therefore differs from $d$ by an inner automorphism.
Let $\mathcal{F}$ be the equivalence from $A_E$ to $B_0(kH)$
with $\mathcal{F}(A_E)\simeq C$ and let $\alpha$ be the twist by
the field automorphism. Then $\mathcal{F}^{-1}\alpha\mathcal{F}$
fixes the regular left $A_E$-module up to isomorphism.
Its bimodule complex therefore has cohomology only in degree $0$.
Choosing the isomorphism on $C$ above makes the right action on
this cohomology the action given by $\phi$ on $\End(C)^{\mathrm{op}}$.
Changing the isomorphism changes this action by an inner automorphism.
Also $d^2$ is inner. Thus the two-sided tilting complex for
$\mathcal{F}$ is invariant under the simultaneous twists for
the two crossed products of the preceding subsection, where the
local homogeneous unit $2I$ has square $w_0$. Extending the equivalence
gives $B_0(k[\GG{:}2])\simeq_{\mathrm{der}} A_W$. The algebra over the
principal block is a single block by indecomposability on the right.

\paragraph{The stable equivalence induced by the Scott module.}
Use the projected restriction and the calculation at all
$\Delta Q$, $1\ne Q\le P$, in Section~\ref{suzfive:principal}.
The principal idempotents give the principal pairs by Brauer's
third main theorem. At a line $Q$ the isomorphism given by
$e_Q\Br_Q(c_+)$ leaves, apart from the regular $kQ$-bimodule,
the identity for $\mathfrak{A}_5$ or the Morita equivalence by projected
restriction from $\mathfrak{A}_6$ to $\mathfrak{A}_5$ proved there. At $P$ the quotient
is the regular $kP$-bimodule. The Scott module occurs since the trivial quotient
of the subgroup permutation module survives projection to the principal blocks.
Its vertex is $\Delta P$, so by transitivity its Brauer quotient at each line
is nonzero. Thus it accounts for these indecomposable quotients and all other summands are projective,
as shown there. In particular Rouquier's criterion~\cite[Theorem~2.8, p.~197]{Rouq06} applies
as well, since the two principal maximal Brauer pairs give a vertex-subpair
with group $\Delta P$ and the fusion systems agree.
It is also possible to verify the hypothesis on summands in
\cite[Theorem~A.1]{Linck09}. For the source idempotents $i,j$ of
the two principal blocks, take the tensor product of the source
summands $k[\GG{:}2]i$ and $jk[\Suz{:}2]$ over $kP$. Multiplication
maps it to the bimodule of projected restriction. At $\Delta P$
the two idempotents have Brauer images equal to the principal block
idempotents of the centralisers, since those blocks are local.
The class of $i\otimes j$ maps to a generator of the regular
$kP$-bimodule. This surjection splits over the normaliser of
$\Delta P$ modulo $\Delta P$. Indeed the target is projective over
the product of the centralisers modulo $\Delta P$ and the index
is prime to $5$. By Brou\'e's correspondence~\cite[Theorem~3.2(3)--(4)]{Broue85}
the Scott module is a summand of the tensor product.
For the integral theorem lift the blocks, source idempotents and
direct summands of permutation modules to $W(k)$. The occurrence as a direct
summand lifts since maps between summands of permutation
modules lift, by the orbit bases. The Brauer constructions
used in the theorem are over $k$.

Now use the functor on left modules induced by the Scott module in
Section~\ref{suzfive:principal}. The construction there takes
seven stalk complexes, four complexes with the specified
differentials at $42,12,18,34$, and the cone at $44$.
The head calculation at $48$ allows either $t=17$ or $18$ and
the lift of the inclusion of the radical in that subsection works for
both. Thus Proposition~\ref{prop:genorth} and
Lemma~\ref{lem:recognition} give a standard derived equivalence
of the two principal blocks. Compose with the equivalence for
$\GG{:}2$ and use multiplication by $c_+$ for $\Suz$.

\subsection{The faithful block of $2.\GG$ and block $26$ of $2.\Suz.2$}\label{ap:suz:g}
Let $H=2.\GG$ and $B_H=kH[14]$, where the number in brackets specifies the block.
Use Section~\ref{sm:double} as follows.
\begin{enumerate}
\item Use the complex $Y$ constructed in Section~\ref{sm:double}
from the local differentials in the proof of
\cite[Theorem~A.2]{Linck09}. For each line $Q$, the elements of its normaliser
in the coset of the field automorphism act on $Q$ by $2$ or $-2$. Indeed one
may first conjugate the image of $P$ back to $P$ inside the
centraliser of $Q$, and the only eigenvalues in $\FF_5$ of elements
of $E$ are $1,-1$. Thus the centralisers of lines do not grow,
and the two orbits of lines remain distinct.
A pair in the normaliser of $\Delta Q$ acts by the same power
in both coordinates, hence lies in the subgroup of pairs of equal
degree. This normaliser meets the nonidentity coset since the scalar $2I$ acts
on both sides. Consequently the induced differential restricts with
a single term in the Mackey formula. Theorem~A.1 of \cite{Linck09} applies on restriction
as in that subsection. The action of the subgroup of pairs of equal
degree on the complex gives the simultaneous action of the field automorphism.
On the normaliser algebra this is $d$ since the scalar character extends.
\item For right modules use the complex of Section~\ref{sm:double},
with restriction in degree $0$ and the columns for projective covers
of degrees $4$ and $3$ on $5A/B$ and $5C/D$, respectively.
The extending scalar character of Section~\ref{sm:double} gives the
isomorphism of its local block with $A_E$. Proposition~\ref{sm:images} proves
\eqref{sm:six} for this choice of complex.
The irreducible Brauer characters of this block of $H$ are
integer-valued and individually determined by degree. In increasing degree order their positions
in CTblLib are $21,22,23,28,29,30$. The six objects are those of
\eqref{sm:six}. In the order $12,92,364,1924,3276,2172$ the
corresponding projective indices are $(4,0,5,1,2,3)$, numbered
from $0$. For increasing degree use $(4,0,5,1,3,2)$ instead. The
matrix of dimensions of the spaces of morphisms from these projectives to the six $C_i$ is $I_6$ in degree $0$
and $0$ elsewhere. The direct sum of the complexes obtained by mutation is a tilting complex.
Under the resulting derived equivalence the six $C_i$ correspond to the simple modules of the
endomorphism algebra. Composing the stable equivalence given by $Y$ with
the one induced by this tilting equivalence sends simple modules to
simple modules in the stable category. After removal of projective
bimodule summands in both directions,
\cite[Proposition~3.3, $(4)\Rightarrow(1)$]{ar14127301} gives a Morita equivalence
between $B_H$ and this endomorphism algebra with the indicated correspondence
of simples. The correction above gives a standard equivalence
$D:B_H\to A_E$ represented by $Y$ in the singularity category of bimodules.
\end{enumerate}
This determines the six projectives used to compute products for the double cover. Equality of Cartan matrices alone would not determine them.

Write $J=2.\Suz.2$, $S=2.\Suz$, $B=kJ[26]$.
By Section~\ref{spfive:suz} the centraliser of $P$ in $J$
is $P\times U$, where $U$ is the group denoted there by $K_c$.
It is abelian of order $4$ and contains $Z$. The two characters
of $U$ faithful on $Z$ are conjugate under $\Norm_J(P)$, and their
common stabiliser in $W$ is $E$. Also use the fact proved
there that $U$ centralises $2.\mathfrak{A}_5$ in the first type of line
centraliser.

In the Brauer construction of projected restriction at $\Delta P$
each character of $U$ above the nontrivial character of $Z$ gives
one copy of the regular $kP$-bimodule. The copies are distinguished
by their $U$-actions and are preserved separately by the normaliser
of $\Delta P$, since the simultaneous action on $P$ lies in $E$.
Thus they are nonisomorphic indecomposable modules for that
normaliser. By Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85} there
are two distinct indecomposable summands with vertex $\Delta P$.

Fix either summand $M$ and the corresponding maximal Brauer pair.
The fusion systems agree since $P$ is abelian and both stabilisers
induce $E$. At a line $Q$ the two characters of $U$ determine distinct blocks
of $\Cent_J(Q)$, as $\Norm_{\Cent_J(Q)}(P)$ fixes both characters. For the first
type of line, restriction in either block gives the regular
bimodule of the corresponding block of $\Cent_H(Q)$, since $U$
centralises $2.\mathfrak{A}_5$. For the second type the quotient of $\Cent_J(Q)$
by $Q\times \mathfrak{A}_6$ is abelian of order $4$. Extend the nontrivial
character of $Z$ to this quotient. After twisting, the central
unit in the outer coset and the calculation for $\mathfrak{A}_6$ and $\mathfrak{A}_5$
above give a Morita equivalence in each block. In particular the
corresponding bimodule at $Q$ is indecomposable. By transitivity
of the Brauer construction the projection of $M(\Delta Q)$ to
the block determined by its own maximal pair is nonzero and hence
equals this whole bimodule.
The two summands exhaust the quotients at $P$ and at the
lines. Thus all further summands of projected restriction are
projective, since every vertex is conjugate into $\Delta P$.
For each $M$ its vertex $\Delta P$ and the corresponding pair of
centraliser idempotents give the required vertex-subpair. The
isomorphism on defect groups is the identity and the projected local
bimodules induce Morita equivalences. Thus
\cite[Theorem~2.8]{Rouq06} gives a stable equivalence of Morita type.

\paragraph{Lifting the stable equivalence.}
Apply Hu and Xi~\cite[Theorem~1.2, p.~62, and Lemma~3.4, pp.~75--76]{ar14127301} at each passage to a corner. The following argument is
for left modules. Apply it to the opposite algebras
for right modules. Write $A,A'$ for the current basic algebras and
$e,f$ for the sums of the remaining primitive idempotents. Symmetry
gives Nakayama stability, the semisimple quotients split and all
diagonal entries of the Cartan matrices exceed one, excluding semisimple summands.
Only pairs of simples corresponding in both directions are omitted.
Remove projective bimodule summands from the equivalence and its
inverse. The resulting functors are biadjoint and take simples to
indecomposable nonprojectives by \cite[Lemma~3.1(1),(5),(6)]{ar14127301}.
By the tensor identity in Section~\ref{suzfive:central},
the induced equivalence acts on the remaining simples by
restricting their images to the corresponding idempotent.
Use the standard equivalences in the proofs
of \cite[Proposition~4.5 and Theorem~1.2]{ar14127301}. Syzygy is represented
stably by the derived shift $[-1]$.

Write $S_i,T_j$ for the simples of $B,B_H$ in the orders
$(58,59,60,61,70,73)$ and $(21,22,23,28,29,30)$. Let $R_0,I_0$ be the
matrices of composition multiplicities for projected restriction and induction, with
images in rows, and let $K,L_0$ be the Cartan matrices of $B,B_H$ in this order.
The two summands have identical multiplicities in either direction,
by simultaneous conjugation by a lift of $2I$ normalising $H$, since the simple
modules in $B_H$ have distinct dimensions. In particular, the first three pairs
$58,59,60\mapsto23,21,22$ follow from the rows of $R_0,I_0$ giving
twice the indicated simple. For one summand and its adjoint the
matrices are
\[
 R_0/2-D'L_0,\qquad I_0/2-(D')^{\mathrm{t}}K.
\]
Here $2D'$ counts the projective bimodule summands. Both $R_0,I_0$
are even by the tables, and $\det L_0$ is odd, so $D'$ is integral.
Comparing the rows in both inequalities $D'L_0\le R_0/2$, $(D')^{\mathrm{t}}K\le I_0/2$
leaves only $(70,28),(70,30),(73,29),(73,30)$ as possible nonzero
positions, each at most $1$.

The two constituents of $S_{70}$ on restriction to $S$ inflate
to simple modules with Brauer characters $52,53$ of $6.\Suz$. These are respectively
the products of Brauer characters $82,84$ with $127$, so these tensor products
are simple. For all sixteen fusions of $H$ through $C_3\times H$,
character $127$ restricts to $T_{21}$ and each of $82,84$ to $T_9$ plus
one of the simples $T_{19},T_{20}$ of defect $0$. The summands split
by blocks. Also $T_{21}\otimes T_9=T_{25}\oplus T_{30}$ by the
same argument, and only the last summand belongs to $B_H$. Tensoring
a projective module with a group module preserves projectivity.
Thus the two summands of projected restriction each give one copy of
$T_{30}$ on $S_{70}$, since their images of simple modules are indecomposable
nonprojectives. The adjoint therefore sends $T_{30}$ to $S_{70}$.
Write $e_i$ for a coordinate row and use a subscript $i,*$ for row $i$. Then
\[
 \tfrac12(R_0)_{70,*}=e_{30}+(L_0)_{28,*}+(L_0)_{30,*},\qquad
 \tfrac12(I_0)_{30,*}=e_{70}+K_{70,*}+K_{73,*}.
\]
Since the Cartan matrices are nonsingular, these two rows give
$D'_{70,28}=D'_{70,30}=D'_{73,30}=1$.
Remove the four pairs $(58,23),(59,21),(60,22),(70,30)$.
Write $a=28,b=29$ and $c=D'_{73,29}\in\{0,1\}$. In the orders
$61,73$ and $a,b$ the two Cartan matrices and the matrices of composition
multiplicities for the induced stable equivalence and its adjoint are
\[
 K_2=\begin{pmatrix}5&4\\4&6\end{pmatrix},\qquad
 L_2=\begin{pmatrix}3&2\\2&6\end{pmatrix},\qquad
 R_2=\begin{pmatrix}0&4\\4-2c&7-6c\end{pmatrix},\qquad
 R'_2=\begin{pmatrix}0&2\\8-4c&9-6c\end{pmatrix}.
\]
Indeed these are the submatrices on the remaining indices.
No projective summand appears on restricting an image of a
simple module to the corner. For a remaining indecomposable
projective the inclusion of such a summand lifts by adjunction
to a map from the original projective into the original image.
This map is nonzero on the simple socle, which survives in the
corner, so it is a split injection, a contradiction.

Denote by $P_a,P_b$ the projective covers in the target corner
and write $J_{ij}$ for the radical maps $P_i\to P_j$. The
products below are compositions, with the right factor applied first.
For $i,j$ in the order $a,b$,
\[
 \left(\dim\sum_{l=a,b}J_{lj}J_{il}\right)_{i,j}
   =\begin{pmatrix}2&1\\1&4\end{pmatrix},
 \qquad \dim J_{bb}J_{ab}=1 .
\]
Set $I=J_{ab}J_{ba}\subseteq\End(P_b)$. Then
\[
 \dim I=2,\qquad
 \dim (I+J_{bb}^m)/I=3,2,1,0\quad(m=1,2,3,4).
\]
For these dimensions use the summands of the tilting complex with indices
$1,3$ respectively
in Section~\ref{sm:double}, corresponding to $1924,2172$.
In degrees $-4,-3,-2,-1,0$ their terms have projective indices
\[
 \begin{array}{c|ccccc}
 a &3&3,5&2,3&2&4\\
 b &3&5&&&
 \end{array}
\]
with the differentials given by the approximations there. For
each pair take a basis of chain maps modulo homotopies over
$\mathbb{F}_5$.
For the two endomorphism rings take the kernel of the
linear form sending $f$ to the scalar $\lambda$
with $f^{25}=\lambda\,1$ modulo homotopy. Indeed each endomorphism
ring has residue field $\mathbb{F}_5$ since it remains local over
$k$. Its radical has nilpotence index at most $6$. For distinct indices use all the maps in the chosen basis.
Compose these maps degree by degree and reduce modulo homotopies
to obtain the first ranks. For the last four take successive
products with $J_{bb}$ and reduce also modulo $I$. Extension
of scalars to $k$ preserves these ranks.

The quotient of the basic algebra by the ideal generated by
the idempotent at $a$ is therefore $k[x]/(x^4)$. Indeed it is
the opposite of $\End(P_b)/I$, with each radical layer of
dimension $1$. The image of $61$ is indecomposable with four
factors $b$ and so is the unique indecomposable of length $4$ over this
quotient. It is $\Omega^{-2}T_a$. To see this, the first matrix of
product dimensions gives one arrow in either direction between
$a,b$ and no loop at $a$. Thus $P_a/\operatorname{soc}P_a$
has simple socle $T_b$. Its embedding in $P_b$ has cokernel of
multiplicities $(2,6)-(2,2)=(0,4)$, indecomposable since it is
a cosyzygy taken with a minimal injective hull.

Take a map $g:P_a\to P_b$ representing the arrow. It is a
minimal left approximation by $\operatorname{add}(P_b)$,
since $J_{bb}J_{ab}$ has codimension $1$ in $J_{ab}$.
Left mutation at $a$ followed by the shift $[1]$ gives
\[
       [P_a\xrightarrow{g}P_b][1],\qquad P_b[1],
\]
with the bracket ending in degree $0$. Their Cartan matrix is
$K_2$ by the Euler pairing. The inverse images of the new simple
modules are $T_a[2]$ and $Z'[1]$, where $Z'$ is the nonsplit
quotient of length $2$ of $P_b$ with layers $b/a$.
Indeed precomposition with $g$ gives an isomorphism from
$\Hom(P_b,Z')$ to $\Hom(P_a,Z')$ since the composite
$P_a\to P_b\to Z'$ has image the socle of $Z'$. Applying derived Hom from the two
summands gives the two respective unit vectors in degree $0$
and no other cohomology. Thus $61$ corresponds to the first new
simple module.

After this operation and removal of projective bimodule
summands the two matrices of composition multiplicities have the form
$1+er,1+es$, where $e$ is the second coordinate column.
By adjunction $(K_2 e)r=s^{\mathrm{t}}(e^{\mathrm{t}} K_2)$, so $r=s=h(4,6)$ for a
nonnegative rational number $h$. Since $Z'$ has injective
hull $P_a$, its cosyzygy has vector $(2,1)$. Applying the
old adjoint gives
\[
     (2,1)R'_2=(0,1)+(2-c)(4,6).
\]
The resulting module is stably isomorphic to the new adjoint image of
the second simple. The latter has no projective summand.
Thus their difference counts projectives, and nonsingularity
of $K_2$ shows that $2-c-h$ is a nonnegative integer.
On removing the pair at $61$ the image of the remaining simple
therefore has dimension $1,7$ or $13$.

The two corner rings come from $P_{73}$ for $J$ and $P_{29}$ for
$H$, the latter because the remaining summand is $P_b[1]$. In each case the
ordinary projective character has six distinct constituents, each of
multiplicity $1$. In these six coordinates the class sum for a class
$C$ acts by $v_C(\chi)=|C|\chi(g)/\chi(1)$ for $g\in C$, and the
symmetrising form is $t(a)=\sum_\chi\chi(1)a(\chi)/|G|$ for the
group $G$, since a primitive idempotent has rank $1$ on
each constituent. Use the following class positions and coordinates
in the corresponding bases of class sums projected to the corner.
\[
\begin{array}{c|c|c|c}
 & C & x & y\\ \hline
73&1,3,6,8,78,102&(0,0,0,0,1,0)&(0,1,2,0,0,0)\\
29&1,3,6,8,14,18&(0,0,0,0,1,4)&(1,0,1,0,1,3)
\end{array}
\]
Reduce the pairings after summation at $\zeta_{20}\mapsto2$.
The matrices $(t(v_Cv_D))_{C,D}$ have rank $6$, proving the basis
assertion. Multiplying the row $(t(v_Cv_Dv_F))_F$ by the inverse
pairing matrix gives the product coordinates. In both cases
$1,x,x^2,x^3,x^4,y$ are independent and $xy=0$, with $y^2=2x^4$
and $3x^4$ respectively. Rescaling $y$ over $k$ gives isomorphisms from both
rings to $k[x,y]/(xy,x^4-y^2)$.

The socle annihilates nonprojective indecomposables by essentiality.
The quotient by $x^4$ is a string algebra with relations
$xy=yx=x^4=y^2=0$. By the
classification of strings and bands in \cite[Theorem, p.~161]{BR87} (see also
\cite[Theorems~1.1 and~1.2]{CB18}), its indecomposable modules are string modules or band modules.
For a band module the Betti numbers over the original ring are bounded.
Indeed, choose an orientation with powers $x^{a_i}$ separated cyclically by $y^{-1}$.
In the free cover take generators at the sources,
each with the same multiplicity $m$. The free cover has dimension
$6m$ times the number of powers $x^{a_i}$, and the module has dimension $m\sum_i(1+a_i)$.
The kernel is generated by relations
equating $x^{a_i}$ on generator $i$ with $y$ on generator $i+1$ via
invertible matrices. Their $x$-successors up to $4-a_i$,
together with the relations, are independent by their $x$ coordinates
and span a space of dimension $m\sum_i(5-a_i)$, the dimension
of the kernel. Their $y$-successors
are neighbouring $x^4$ vectors. The syzygy again has this form
with exponents $4-a_i$. The defining relations of the
original ring form a regular sequence in $k[x,y]_{(x,y)}$, since
the quotient has dimension $0$. Both lie in the square of the maximal
ideal. By Tate~\cite[Theorem~6, p.~23]{Tate57} the Poincar\'e series of the simple is
$(1+t)^2/(1-t^2)^2$, so its Betti numbers are $n+1$. A bounded
sequence of Betti numbers for its image would give a bounded one
for the simple by applying the inverse exact tensor functor to a
resolution and removing projectives. Hence the image is a string module
with stable endomorphism ring $k$.

For dimension $d=1,7,13$, enumerate words of length $d-1$ in
$x,y^{-1}$ with neither four consecutive $x$ nor two consecutive
$y^{-1}$. This gives all strings up to inversion by the relations.
On the $d$ successive basis vectors let $X$ act along the $x$ edges
and $Y$ against the $y^{-1}$ edges, with all other images zero.
Subtract from the dimension of their common centraliser the rank of
\[
 U\longmapsto XUX^3+X^2UX^2+X^3UX+YUY .
\]
Its image consists of the maps through free modules, by the dual
bases $(1,x,x^2,x^3,y,x^4)$ and $(x^4,x^3,x^2,x,y,1)$ for the
coefficient of $x^4$, since $X^4=0$. This gives a stable endomorphism
ring of dimension $1$ for $1,2,2$ of the $1,15,148$ strings respectively.
The first four syzygies of the simple have dimensions $5,7,11,13$
by the Betti numbers. Duality gives the same dimensions for the
corresponding negative powers of $\Omega$. The simple
and its shifts by $\pm2,\pm4$ thus exhaust the possibilities since
the simple has no period. This lifts the last equivalence by a shift
and a Morita equivalence. By \cite[Theorem~1.2 and Proposition~4.5]{ar14127301} there is a lift of $M$. The correction
by a Morita bimodule gives a standard equivalence $R:B\to B_H$ represented
by $M$ in the singularity category of bimodules.

\paragraph{Descent by the sign character.}
Let $\alpha$ be the automorphism of $B$ induced by multiplying group elements by the sign character of $J/S$.
It exchanges the two summands by interchanging the two characters of $U$
above the nontrivial character of $Z$. A lift $g$ in $J$ of $2I$ in the embedded
$\GG{:}2$ normalises $H$ and exchanges the same two characters since its
image lies outside $E$. On $H$ it induces the field automorphism $a$
up to inner automorphism, by perfectness and the central kernel.
On $J$ conjugation is inner. Applying these two operations to the
bimodule inducing projected restriction gives $M\alpha\simeq aM$, where $M$ induces
the functor from $B$ to $B_H$. Here the two distinct
summands must occur with multiplicity $1$. Equality of the multiplicities
of their simple constituents alone would not suffice.
Hence $\operatorname{st}(DR)\alpha=d\,\operatorname{st}(DR)$.
Lemma~\ref{ap:suz:trans} and the extension principle yield
\[
             B\rtimes_{\alpha}C_2\simeq_{\mathrm{der}} A_W
\]
where the homogeneous unit $2I$ on the right has square $w_0$.
By the block calculation for the covering group, the fixed algebra $B^\alpha$ is precisely $kS[19]$. In the skew group algebra the averaging
idempotent of $C_2$ has corner $B^\alpha$ and is full since a
homogeneous unit of nonidentity degree of $B$ conjugates it to its complement.
This proves the assertion for the double cover.

\subsection{Restriction of the module of degree $66$ to a Sylow subgroup}
Let $L=6.\Suz$. Number the characters by their positions in the full tables of $L$.
Compare blocks $1$ and $29$, and blocks $19$ and $59$, in these directions.
For both comparisons tensor with $V=S_{62}$ of dimension $66$ and project to the indicated block. First prove
that its restriction to $P$ is a permutation module.

Use the generators $a,b$, the words $y,z$ and the exterior
square in Section~\ref{suzfive:central}. Write $u,v$ for
the actions of $y,z$ on $V$, taking the dual if necessary.
These generate a group of order $25$. Here is a verification
by constructing a permutation basis.

Let $R=(u-1)V+(v-1)V$. Take the subgroups $D$ of $P$ in the order
\[
 P,\quad \langle uv^i\rangle\ (0\le i<5),\quad\langle v\rangle,\quad 1.
\]
For each $D$, intersect the kernels of $d-1$ for the indicated
generators $d$ of $D$. The dimensions of $V^D$ in this order are
$6,18,18,14,14,14,18,66$. Adjoining these spaces successively to $R$
of dimension $60$ gives dimensions
\[
 61,\ 62,\ 63,\ 63,\ 63,\ 63,\ 64,\ 66 .
\]
At each step choose vectors of $V^D$ extending the basis modulo $R$.
Their $P$-orbits span $V$ by Nakayama's lemma and have at most
$1+5+5+5+25+25=66$ vectors in all. Thus they form a permutation basis
and exactly one basis vector is fixed by $P$. In particular $\dim V(P)=1$.
The lift of $V$ as a summand of a permutation lattice has character
$\chi_{77}$, the only ordinary character reducing to the simple $V$.

By Section~\ref{suzfive:central} the centralisers of a line
$Q$ are $Q\times C_3\times2.\mathfrak{A}_5$ or $Q\times3.\mathfrak{A}_6\times C_2$.
For either projected tensor bimodule the unique summand with
vertex $\Delta P$ gives a stable equivalence by
\cite[Theorem~2.8]{Rouq06}. In particular at a line of the
second type the two pairs for the Morita equivalence are
$1\mapsto6$ and $8\mapsto3$ in simple degrees. The remaining
term $P_6\otimes P_8^*$ before tensoring with the regular
$kQ$-bimodule belongs to a summand of vertex $\Delta Q$ by
Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85}, as proved
there. Use this term in comparing ordinary characters.

\paragraph{The maps on ordinary characters.}
For $1\to29$ and $19\to59$ use the signed permutation matrices $U$
of Section~\ref{suzfive:central}, with rows giving images and ordinary
characters ordered by their indices. For the source and target
decomposition matrices $D_s,D_t$ the equation $D_sF=UD_t$
there gives an integral $F$ of determinant $\pm1$.
No perfect isometry is assumed. Compare the resulting signed ordinary character for
each source character $\chi$ on the $5$-singular classes with the character
obtained by tensoring with the ordinary lift of the summand of vertex
$\Delta P$. For a line of the first type this last character has
values $\chi\chi_{77}$. For the second type, write the
function $t\mapsto \chi(qt)$ on the $5$-regular elements of $3.\mathfrak{A}_6\times C_2$ as $a\,1+b\,8$
for fixed $5$-part $q$, writing simple modules of $3.\mathfrak{A}_6$ by their dimensions
and including the scalar at the central involution. The corresponding
function for the target is $a\,6+b\,3$, where $6$ is determined by $\chi_{77}$ and $3$ lies
in its block. Indeed in the character formula for the tensor product
the lift of a direct summand of a permutation module vanishes unless the $5$-parts
are conjugate by the diagonal vertex condition. For each fixed
$5$-part $q$ on the target side there are $|L:\Cent_L(q)|$ choices on the source side.
Thus the average over $L$ reduces to the sum over the $5$-regular
elements of $\Cent_L(q)$ divided
by its order, with the Brauer character of the local bimodule on
that pair of regular parts. The pairing acts on Brauer
characters by the duality between projective characters and irreducible Brauer
characters, since the local bimodule is projective on the right. Equivalently, subtract $b(3+2\cdot6)$
from the projected tensor character, using the extra projective described
above. For each of the eight product fusions,
these formulae give the indicated signed character values for every source character on all $37$ singular classes.

The matrix of values of the target characters on the $5$-singular classes has rank $4$.
Its kernel on the $16$ ordinary coefficients is therefore the rational span of
the twelve columns of $D_t$. Both decomposition matrices admit
integral left inverses, so these columns generate the integral kernel over
$\mathbb{Z}$. Expressing each source Brauer character as an
integral combination of ordinary reductions and reducing the difference
shows that the two images of each Brauer character differ by
a row in the lattice generated by $D_t^{\mathrm{t}}D_t$.
This gives the same map on the stable Grothendieck group as the calculation
on generators in Section~\ref{suzfive:central}.

\paragraph{Lifting the two specified equivalences.}
Now use the reductions in Section~\ref{suzfive:central}
for the summands with vertex $\Delta P$ just determined.
The pairs of corresponding simples there give unit rows in
both directions. The intermediate counts are as follows.

For $1\to29$ the two bounds give $224$ possibilities. The conditions
on the composites and on images which are simple leave $41$, unchanged by
duality. All give $11\mapsto96$. At six vertices the five
possibilities after the conditions on the head and socle all give
$14\mapsto114$. At five vertices the calculation with the local algebra of
dimension $4$ in Section~\ref{suzfive:central} gives
$27\mapsto110$. Henceforth use the inverse functor for this
comparison.

For $19\to59$ the bounds give five possibilities. The conditions
on the composites and endomorphisms leave four and duality leaves
two. The lengths of the images at $52,53$ are both $2$ by the
products with $127$ in Section~\ref{suzfive:central}, leaving a
single pair of matrices.

The calculations with the two choices of orientation in that
subsection give the last two vertices $78,88$ and $37,43$,
respectively, on the source side. The image of the first
simple has layers $v/u/v$ on the two remaining vertices $u,v$
in the order of the Cartan matrix there. The syzygy and left
mutation of that subsection send this module to the simple at $u$.
The last local algebras have dimension $3$. The lift there and
reversal of the deletions by \cite[Theorem~1.2 and Proposition~4.5]{ar14127301}
give lifts of the specified stable equivalences. Invert the first
lift. Inflation through the central kernels of order prime to $5$
and duality give the remaining cases of Theorem~\ref{ap:suz:main}.

\par\endgroup

\clearpage\section{\texorpdfstring{The Conway block at $p=5$}{The Conway block at p=5}}\label{app:conwayfive}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}

\newtheorem*{Appconwayfivethm}{Theorem}
\begin{Appconwayfivethm}
Let $D\in\operatorname{Syl}_5(3.\mathrm{Suz})$ and $k=\overline{\mathbb{F}}_5$.
Then the indecomposable summand with vertex $\Delta D$ of the bimodule inducing
restriction from block $3$ of $\mathrm{Co}_1$ to $3.\mathrm{Suz}$ followed by projection
to its principal block admits a standard derived lift inducing the same stable functor.
\end{Appconwayfivethm}
\begin{proof}
By Section~\ref{suzfive:conway} the summand with vertex
$\Delta D$ induces a stable equivalence of Morita type. It
pairs the Conway simples of degrees $27300,44275,286650,1777325$
with the Suzuki simples of degrees $1,143,18953,11869$,
respectively. Use the principal block of $3.\mathrm{Suz}.2$
via the isomorphism from the principal block algebra of
$3.\mathrm{Suz}$ given there by multiplication by the
principal block idempotent of $3.\mathrm{Suz}.2$.

For the Suzuki simple of degree $1001$ the projected inductions
of its extensions with characters $\chi_{10},\chi_9$, in this order,
have characters $\chi_{44}+\chi_{48}$ and
$\chi_{44}+\chi_{48}+\chi_{64}+\chi_{66}$. By Section~\ref{suzfive:conway}
the first induction gives the inverse image of the simple of degree
$1001$ and the second is projective. Write $J,L$ for the Conway
simples of degrees $9177575,22396825$, respectively. In the decomposition
matrix obtained there the character of the projective cover of $J$ is
$\chi_{35}+\chi_{48}+\chi_{52}+\chi_{66}$. The restrictions of
$\chi_{44},\chi_{48}$ to $5$-regular elements give $1777325+L$
and $J+L$, respectively. Thus after omitting the first four pairs
use the module with layers $L/J/L$ determined there.
\paragraph{Pairs of corresponding modules.}
Write $\Omega$ for syzygy. A left mutation replaces one projective
by the two-term cone of its minimal left approximation by the
others, using the same index for the cone. All algebras in the proof are symmetric,
so these mutations give tilting complexes. After pairing
simple modules, restrict to the corners on the complementary
projectives. Use
Hu and Xi~\cite[Theorem~1.2 and Lemma~3.4]{ar14127301}.
Indeed the algebras are split symmetric and the idempotents
are stable under the Nakayama functor. There are no semisimple
summands. The initial blocks have positive defect, a derived equivalence
preserves the decomposition into blocks, and the simple socle of each
indecomposable projective lies in the radical and survives in any corner containing that vertex.
The pairs correspond
in both directions. For the images of the restricted modules,
including the projectives at the omitted vertices, use the
tensor identity and adjunction as in
Section~\ref{suzfive:conway}. It remains to lift the resulting
stable equivalence on the corner.

Use the two mutations and $\Omega^2$ in the corner with eight
simple modules in Section~\ref{suzfive:conway}, and then its
tables of cones and operations on the pairs $M_i$. None of
$M_0,\ldots,M_3$ needs the projective at $286650$. Each space of stable
homomorphisms used for a cone has dimension $1$, so the calculation
applies to the specified equivalence. In rank $5$ the common
shift is applied only to $M_9$.
The last two local algebras have dimension $4$. Both
modules of $M_3$ have dimension $1$, as do the images of the
restrictions of the projective covers omitted in passing from three simple modules to two.
Thus the last stable equivalence sends the unique simple
to the unique simple. Removing projective bimodule summands in both
directions gives a Morita equivalence by Hu and Xi~\cite[Proposition~3.3,
(4)$\Rightarrow$(1)]{ar14127301}. Apply Hu and Xi~\cite[Theorem~1.2]{ar14127301}
successively, undoing the shifts and mutations at each stage.
Finally reverse the initial restriction at four pairs.
A standard lift may be chosen. Indeed, for self-injective algebras
a sufficiently negative shift of the derived equivalence is almost
$\nu$-stable. Apply Hu and Xi~\cite[Remark~2.2 and proof of Proposition~4.5]{ar14127301}
to the shifted stable equivalence and then undo the shift.
\end{proof}

\paragraph{The two Brauer correspondents.}
Let $G=\mathrm{Co}_1$, $H=3.\mathrm{Suz}$, $D=C_5^2$ the
common defect group, $N=\Norm_G(D)$ and $N'=\Norm_H(D)$. By
Section~\ref{suzfive:conway},
$\Cent_G(D)=D\times \mathfrak{A}_5$, $\Cent_H(D)=D\times C_3$, and inclusion gives
\[
 N'/C_3\xrightarrow{\sim}N/\mathfrak{A}_5\cong D\rtimes I,\qquad I=C_4\times \mathfrak{S}_3,
\]
with the identity on $D$. Let $V$ be the $N$-module obtained by
composing $N\to\operatorname{Aut}(\mathfrak{A}_5)=\mathfrak{S}_5$ with the representation
of partition $(3,2)$. Its restriction to $\mathfrak{A}_5$ is the simple of
defect $0$. The two Brauer correspondents are
$\operatorname{End}_k(V)\otimes k[N/\mathfrak{A}_5]$ and $k[N'/C_3]$,
respectively, by the calculation in that subsection.
For the bimodule $V\otimes k[N/\mathfrak{A}_5]$ take the right
action via $N'\to N/\mathfrak{A}_5$. A Sylow subgroup of $N$ is
$D\times C_5$ with $C_5\le \mathfrak{A}_5$. The module $V$ is
regular on this $C_5$ and trivial on $D$. With the group
basis of the second tensor factor this gives a permutation
basis on the product of the Sylow subgroups. For a basis vector
$v\otimes n\mathfrak{A}_5$ the first component of its stabiliser has trivial
projection to $C_5$, since $C_5$ acts regularly on the chosen
basis of $V$. The stabiliser is therefore the graph of
conjugation by $n$ on $D$, conjugate to $\Delta D$.
The weights on $C_3$ have multiplicities $1,2,2$, since
the character has value $-1$ on a $3$-cycle. Thus
$V^{C_3}$ has dimension $1$. Its $N'$-character factors
through $I$, hence extends to $N$ via $N/\mathfrak{A}_5\simeq N'/C_3$.
Twisting $V$ by the inverse character gives the trivial
action on this line.

The lift can be chosen to preserve the local bimodules.
Write $A,B$ for the Conway and Suzuki blocks and $M$
for the original $(A,B)$-bimodule, using the inverse
equivalence if necessary. Let $T$ be the two-sided lift.
Apply the correction by a Morita equivalence following
Lemma~\ref{ap:suz:trans} in Appendix~\ref{app:suz}.
Indeed $T^{-1}\otimes_A^{\mathbf{L}}M$ fixes the simples
stably, since $T$ lifts the given stable functor. Choose bimodule
representatives for this composite and its inverse and discard their projective
bimodule summands. By Hu and Xi~\cite[Proposition~3.3]{ar14127301}
the remaining representative $U$ for the composite gives a Morita equivalence. Thus
$T\otimes_B U$ represents $M$ in the singularity category
of $(A,B)$-bimodules.

Apply Craven and Rouquier~\cite[Proposition~4.22, p.~24]{ar10101378}
with trivial acting group. The two triangles in the
homotopy category give a Rickard complex built from $M$
and projective bimodules by cones. Choose representatives
by these cones, so each term is a summand of a permutation
module. The projective terms
have zero Brauer quotient at every nontrivial diagonal
subgroup. Applying the Brauer construction term by term
therefore gives the corresponding quotient of $M$ up
to homotopy.

To compare the Conway block with its Brauer correspondent use the
principal block case of
Theorem~\ref{ap:suz:main} in Appendix~\ref{app:suz}. Its proof uses
the equivalence induced by the Scott module for $G_2(4){:}2$ and the complex
for the torus of type $w_0$ with the field automorphism.
Inflation across the central $5'$-kernel $C_3$ gives
the principal $H$-block equivalence. Composing it with
the present lift and the Morita equivalence between the
two local blocks gives a derived equivalence between
Conway block $3$ and its Brauer correspondent in $\Norm_G(D)$.

Finally $G$ is centreless and $\operatorname{Aut}(G)=G$ by the
\href{https://brauer.maths.qmul.ac.uk/Atlas/spor/Co1/}{ATLAS entry for $G$}. For any
extension $G\lhd X$ let $C=\Cent_X(G)$. Conjugation gives
$X=G\times C$ and $\Norm_X(D)=\Norm_G(D)\times C$. For
$5\nmid |X:G|$ tensor the complex with the regular
$kC$-bimodule graded by $C$. The homogeneous units
$1\otimes c$ correspond to one another, as under the
Brauer map since $C$ centralises $D$. In each degree the unit spans the corresponding
space modulo the graded radical, since each block centre has
residue field $k$. This gives
\eqref{eq:brauercompat}. On a covering block one takes
the same block idempotent of $kC$ on both sides.

\paragraph{Computation of the images.}
Use the orders, the image $L/J/L$ of the specified radical
endomorphism of $P_L$, and the calculation of stable homomorphisms
and cones in Section~\ref{suzfive:conway}. To compute homomorphisms,
solve the equations at the vertices expressing commutation with
the chosen basis elements of the radical.
For example, before the operations in rank $7$ the
vectors of composition multiplicities of $M_{51}$ in increasing order of degrees
are
\[
 (0,0,1,0,0,0,0),\qquad (0,2,0,3,1,1,2).
\]
For each mutation compute the endomorphisms by chain
maps modulo homotopy. For the images of modules in the stable category
use the cone of the evaluation map as in the two mutations
for the triple cover of $\mathrm{Fi}_{22}$ in Appendix~\ref{app:fischer}.
Immediately before the indicated deletions in ranks
$8,7,\ldots,2$ the dimensions of the two algebras are
\[
 (99,78,107,79,30,24,12),\qquad
 (71,75,67,61,30,16,12).
\]
For each simple correspondence the resulting module has
dimension $1$ at the indicated vertex and $0$ elsewhere.
In the bases chosen above the multiplication tables and all these calculations
are over $\mathbb{F}_5$. Extension of scalars preserves
the spaces of stable homomorphisms, ranks and cones.
\par\endgroup

\clearpage\section{Restriction of a representation of the Monster to cyclic subgroups}\label{app:fiveres}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\D\relax\newcommand\D{\Delta}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\BB\relax\newcommand\BB{\mathbb{B}}
\let\MM\relax\newcommand\MM{\mathbb{M}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\Co\relax\newcommand\Co{\mathrm{Co}}
\let\Fi\relax\newcommand\Fi{\mathrm{Fi}}
\let\HN\relax\newcommand\HN{\mathrm{HN}}
\newtheorem{Appfiveresthm}{Theorem}
\noindent
Let $\chi_2$ be the irreducible character of $\MM$ of degree $196883$
and let $k=\overline{\mathbb{F}}_p$, $\OO=W(k)$.
Number the characters and blocks as in the GAP Character Table Library~\cite{CTblLib}.
The following restrictions are used for the
\hyperref[app:pencil]{cohomology of the module of dimension $196883$}
and for the equivalences at $p=5$ in Section~\ref{bf:sec}.

\begin{Appfiveresthm}
Let $p$ be a prime in the table. Then there is an
$\OO\MM$-lattice $L$ with character $\chi_2$ such that $\bar L=k\otimes_{\OO}L$
is absolutely simple, $L$ admits an invariant symmetric bilinear form
inducing an isomorphism $L\simeq L^\vee$, and
$L|_Q\simeq\OO^a\oplus(\OO Q)^b$ whenever $Q=\langle q\rangle$
and $q$ belongs to a class of $\MM$ in the corresponding row.
\[
\begin{array}{crrrr}
\toprule
p & \text{class}&a&b& \text{class number in }\MM\\ \midrule
5&5\mathrm{A}&133&39350&11\\
7&7\mathrm{A}&50&28119&19\\
11&11\mathrm{A}&16&17897&34\\
23&23\mathrm{A},23\mathrm{B}&3&8560&76,77\\\bottomrule
\end{array}
\]
\end{Appfiveresthm}
\begin{proof}
\emph{Restrictions of ordinary characters.}
Let $C=A.\Co_1$ be the $2\mathrm{B}$ centraliser, with $A=2^{1+24}$,
and let $D=2.\Co_1$ and $\widetilde C=C\times_{\Co_1}D$.
Use $H=2.2^{11}{:}M_{24}\le D$. The tables of $C,\widetilde C,H$ are
\texttt{2\textasciicircum{}1+24.Co1},
\texttt{2\textasciicircum{}1+24.2.Co1} and
\texttt{2.2\textasciicircum{}11:M24}, respectively.
The kernel of $\widetilde C\to D$ maps isomorphically to $A$.
Use the class fusions in these tables for restriction and inflation.
Write $\langle\alpha,\alpha\rangle$ for the norm of a character $\alpha$
and denote irreducible characters by their degrees where no confusion arises.
\begin{itemize}
\item $\chi_2|_C=299+98280+98304$ (characters $3,102,284$).
The first is inflated from $\Co_1$. The middle term has
central involution in its kernel, and its restriction to $A$
has norm $98280$. The last has central involution acting as
$-1$. Its inflation is $\D\otimes \theta$, where $\D$ is character
$555$ of $\widetilde C$, irreducible of degree $4096$ on $A$,
and $\theta$ is character $102$ of $D$, of degree $24$.
\item Let $U$ be the normal elementary abelian subgroup
of order $4096$ in $H$. The restriction of $\theta$ to $H$
is irreducible and has norm $24$ on $U$. The restriction of
the inflated $299$ to $H$ is $23+276$ (characters $2,60$).
Here $23$ is the permutation character of $M_{24}$ on the $24$ points
minus the trivial character, and $276$ has norm $276$ on $U$.
\end{itemize}
The subspace of $\mathbb{Q}^{24}$ on which the sum of the coordinates
is zero affords the character $23$. Its induction to $D$
contains the rational-valued character $299$ once, so projection
gives a rational representation with character $299$. Descend this
representation to $\Co_1$, inflate it to $C$ and induce to $\MM$.
The same argument applies to $\chi_2$, which is also rational-valued
and has multiplicity $1$. Take an invariant $\mathbb{Z}_p$-lattice in its
extension to $\mathbb{Q}_p$, and extend scalars to $\OO$ to obtain $L$.

\par
\emph{Irreducibility.}
For the reductions it is possible to extend scalars to a splitting field
and use its ring of integers. On restriction to an abelian normal
$2$-subgroup, equality of norm and dimension gives one-dimensional
eigenspaces. If the ordinary module is irreducible, the group
permutes these spaces transitively. The idempotents for the
distinct linear characters have integral coefficients and remain
distinct on reduction, which proves simplicity. This applies to
$98280$ on $C$ via $A/\Zent(A)$, and to $24,276$ on $H$ via $U$.

\enlargethispage{3pt}
For $M_{24}$ multiply each ordinary irreducible character by each ordinary
irreducible character of defect $0$ and project to the block of $23$.
The Sylow $p$-subgroups of $M_{24}$ have order $p$. For the four primes
in order the numbers of ordinary irreducible characters of this block $B$
are $5,5,11,1$, and the ranks of the sets of products after projection
are $4,3,10,1$. These ranks equal the numbers $e$ of isomorphism classes
of indecomposable projective modules. Indeed they are lower bounds,
and in positive defect $e+(p-1)/e=k(B)$ by~\cite[Theorem~11.1.3, p.~376]{Linck}
over a splitting field. The products in which $23$ does not occur
give ranks $3,2,9,0$. Each of these products is a nonnegative
combination of columns of the decomposition matrix with zero entry
in the row of $23$. At most one column therefore has a nonzero
entry in that row. The multiplicities of $23$ in all the products
have greatest common divisor $1$ in each case. Thus one column
has entry $1$ in this row and all other entries of the row vanish,
proving simplicity on reduction.

Consequently the $299$ is simple on reduction. Otherwise some
simple factor would restrict to $H$ as just the $23$, since
there are exactly two factors there. Its kernel on $\Co_1$
would contain the nontrivial image of $U$, impossible by
simplicity of $\Co_1$. The $98304$ is simple as well.
The $A$-restriction of $\D$ stays absolutely simple by
semisimplicity. Evaluation as
$\D\otimes\Hom_A(\D,-)$ on the faithful component gives the
assertion by simplicity of $\theta$ on reduction. In detail,
the $A$-action generates the full endomorphism algebra on the first
factor and the multiplicity space is a module for $\widetilde C/A$.

The three constituents on $C$ have pairwise disjoint sets of
constituents on $A$. The sums of the corresponding central
idempotents of $\OO A$ therefore split $L|_C$ into three summands.
If $\bar L$ had more than one composition factor, at least one
factor would omit the constituent of degree $98304$ on $C$. It would be trivial
on the central involution of $C$, hence on $\MM$, although
there is no trivial constituent on $C$. Thus $\bar L$ is
absolutely simple. The Frobenius--Schur indicator of $\chi_2$ is $+1$.
Scale an invariant symmetric bilinear form over the field of fractions
so that it takes integral values on $L$ and induces a nonzero form
on $\bar L$. By simplicity the induced form is nondegenerate. Hence
the original form on $L$ gives an isomorphism with the dual.

\emph{Elements of order $p$.}
Take the classes of order $p$ in $H$, map them to $D$ and take
all classes of order $p$ in $\widetilde C$ above their images.
By conjugacy, representatives can be chosen to map into $H$. Their
images under $\widetilde C\to C\to\MM$ give precisely the classes
in the table. In order of increasing $p$ the traces of $\theta$ are
$4,3,2,1$, those of $\D$ are $16,8,4,2$ and those of $\chi_2$ are
$133,50,16,3$, with the same values on both classes for $p=23$.
These lists include all nonidentity powers of the representatives.

\par
The reductions of $24,276,98280$ are permutation modules on $Q$.
The action on each eigenspace stabilised by $Q$ is trivial in characteristic $p$.
On an orbit of length $p$ take the translates of one basis vector.
The augmentation module $23$ is a summand of the permutation module
on $24$ points since $p\nmid24$. In the restriction of $299$
to $H$, the two parts $23,276$ are separated over the ring of integers by
the idempotent for the trivial character of $U$.
Indeed $276$ is irreducible on $H$ and $U$ acts nontrivially.
Thus on restriction to $Q$ the reduction of $299$ is a sum of
copies of $kQ$ and $k$.

For $\D$ let $d=\D(q)$ and $n=4096$. For an invariant lattice $U_{\D}$ over the ring of integers $R$ of a splitting field,
the images of representatives of $A/\Zent(A)$ form a basis of the
$R$-module $\End_R(U_{\D})$. Indeed the trace of a representative times
the inverse of another is zero for distinct cosets and $n$ on the
diagonal, a unit in $R$, and there are $n^2$ representatives.
Conjugation by $q$ permutes this basis up to signs. The product of
the signs on each orbit is $1$ since $p$ is odd and $q^p=1$.
Changing signs thus gives a permutation basis, with $d^2$
fixed elements by the ordinary trace. Write $V$ for the reduction
of the lattice affording $\D$. The quotient of $\End_k(V)^Q$ by
traces from $1$ has dimension $d^2$, since each orbit of length
$p$ contributes zero. This quotient is the stable endomorphism
ring over $kQ$. In characteristic zero the space of $Q$-fixed
vectors in the representation affording $\D$ has dimension $(n-d)/p+d$ by averaging
the character.

Let $m$ denote the number of Jordan blocks of $q$ on the reduction, and
$r$ the number of blocks of length less than $p$. A block of length $p$
corresponds to a copy of $kQ$. Thus
\[
       m\ge(n-d)/p+d,\qquad n\ge p(m-r)+r,\qquad r^2\le d^2 .
\]
Reduction cannot decrease the dimension of the fixed space.
The second bound counts the blocks of length $p$ and at least one dimension
per shorter block. For lengths $i,j<p$, the space of maps from
$k[t]/(t^i)$ to $k[t]/(t^j)$ has dimension $\min(i,j)$, and maps
through $k[t]/(t^p)$ have images of the generator in the subspace
$t^{p-i}k[t]/(t^j)$ of dimension $\max(0,i+j-p)$. Thus every ordered
pair of shorter blocks contributes at least one dimension to the space of stable homomorphisms.
The first two bounds give $r\ge d$, hence equality holds throughout.
All shorter blocks have length $1$. Tensoring with the restriction
of $\theta$ proves the assertion for the reduction of $98304$,
and hence for $\bar L$.

Lift a generator of each summand isomorphic to $kQ$. This gives
a map from a direct sum of copies of $\OO Q$ into $L$ which is
injective modulo $p$ and therefore split injective over $\OO$.
Relative injectivity gives a splitting over $\OO Q$. On the
complement $q$ is the identity modulo $p$.
If $q=1+p^i B$ there with $i\ge1$ and $B$ nonzero modulo $p$, then
$q^p\equiv1+p^{i+1}B\bmod p^{i+2}$, a contradiction.
Thus the number of trivial summands is $\chi_2(q)$, and the rank
gives the number of summands isomorphic to $\OO Q$ in the table.
\end{proof}

\paragraph{The choice of extension at $p=5$.}
Let $q\in5\mathrm{A}$ and $Q=\langle q\rangle$. The invariant form gives an isomorphism from $\bar L$ to
its dual. For a basis permuted by $Q$, the elements fixed by $Q$ and
the corresponding elements of the dual basis give dual bases on the Brauer quotients.
Thus $\bar L(Q)$ inherits a nondegenerate invariant symmetric bilinear form.
For any $5$-regular $h$ in the commuting group $\HN$, the
idempotents for $\langle h\rangle$ split $L$ into eigenspaces over $\OO$.
These are summands of an $\OO Q$-permutation lattice and so are again
sums of copies of $\OO$ and $\OO Q$. Thus the Brauer character of
$\bar L(Q)$ takes the value $\chi_2(qh)$ at $h$.
Use the fusions from the subgroup $(D_{10}\times\HN).2$ to
$\MM$, $5{:}4$ and $\HN.2$, with table name \texttt{(D10xHN).2}.
The normal subgroup of order $5$ maps to class $5\mathrm{A}$ on
nonidentity elements. Taking it to be $Q$ gives $\Norm_{\MM}(Q)$
since the subgroup has order $4|\Cent_{\MM}(q)|$.
The kernels of the last two quotient maps intersect trivially by the class
fusions. The image in the product has index $2$ and projects onto
both factors. The two factors have unique quotients of order $2$, so
$\Norm_{\MM}(Q)/Q=C_4\times_{C_2}(\HN.2)$.
For each $5$-regular class of $\HN$ take the classes of the normaliser
mapping to its image in $\HN.2$ and to the class of order $5$ in
$5{:}4$. The resulting values of $\chi_2$ give the irreducible Brauer
character numbered $2$ of $\HN$, of degree $133$. For classes $37,38$
of $\HN$ this procedure gives both classes $187,188$ of $\MM$.
The values agree on them, also for every character in $\MM[4]$ below.
The involution in the kernel of the map from $\Norm_{\MM}(Q)/Q$ to $\HN.2$ acts as a scalar
by simplicity. The determinant takes values in $\{\pm1\}$ by invariance
of the form and is trivial on this element since its image modulo
$\HN$ is a square. Odd dimension therefore forces the scalar to be $+1$.
Thus the two possibilities are the extensions numbered $3$ and $4$
on $\HN.2$, by restriction of its Brauer characters.

The following calculation determines the characters of the trivial source modules in
$\MM[4]$ with vertex $Q$ whose Brauer quotients are self-dual.
Denote by $W_i^+,W_i^-$ the modules whose quotients are the inflations
of the $i$th indecomposable projectives in blocks $2,3$ of $\HN.2$,
respectively, in the order of the Brauer table. They belong to $\MM[4]$
by the block correspondence at $Q$ and
Brou\'e's theorem~\cite[Theorem~3.2, pp.~405--406]{Broue85}.
Write $w_i^\pm$ for the ordinary characters of their lifts as
$5$-permutation lattices. The calculation below establishes the following table, with brackets for sums.
\[
\begin{array}{c|cccc}
 i&1&2&3&4\\\hline
 +&[21,79]&[67,79,140]&[30,67]&[67,92]\\
 -&[63,155,161]&[28,63]&[58,63,104]&[31,58]
\end{array}
\]
Evaluation at $qh$ as above gives in each column the projective
character of $\HN$ belonging to the $i$th of the simple modules numbered
$16,20,22,23$. The two self-dual extensions of each projective
come from blocks $2,3$ of $\HN.2$, where the extensions of
the simple heads are self-dual by the Brauer table.
The four extensions of each simple head to $\Norm_{\MM}(Q)/Q$
differ by tensoring with linear characters of $C_4$. Their
projective covers restrict to the given indecomposable projective
by adjunction and the decomposition of the induced module into
the four extensions. Tensoring one self-dual extension with the
two faithful characters of $C_4$ gives two mutually dual modules. In fact,
$w_1^+=[21,79]$ and $w_2^-=[28,63]$ are already known from the two involution
classes in Section~\ref{bf:sec}. To find $w_1^-$,
also use the correspondence between simple modules proved below.

Tensor any of the eight modules with $\bar L$. The result is a
summand of $\bar L\otimes k[\MM/Q]$, hence a direct sum of trivial
source modules with vertex $Q$ or $1$, up to conjugacy, by the first
theorem of this appendix and the tensor identity. Taking the Brauer
quotient gives $W_i^\pm(Q)\otimes\bar L(Q)$ since $Q$ permutes
bases of both factors. The multiplicities of the indecomposable
projectives there are precisely the multiplicities of the corresponding
summands with vertex $Q$, by Brou\'e's theorem~\cite[Theorem~3.2(1)--(4), pp.~405--406]{Broue85}.

Only the eight projectives $W_j^\pm(Q)$ contribute to $\MM[4]$
in these products. Indeed let $D$ now be a defect group of $\MM[4]$
containing $Q$. All its lines are conjugate by Section~\ref{bf:sec}. In $\Cent_{\MM}(Q)=Q\times\HN$ the block
in a Brauer pair under a maximal pair has defect group $D$,
since $D$ is abelian. The defects of the $\HN$-blocks are
$6,1,0,0,0,0$, so only its second block occurs. Moreover the
involution in the kernel of the projection onto $\HN.2$ acts
trivially on both tensor factors on taking the Brauer quotient.
This excludes the two extensions obtained using faithful characters
of $C_4$ in each case. The calculation also holds for the ordinary
characters of the lifts as $5$-permutation lattices, since $L|_Q$
is itself a permutation lattice.

Write $m_{ij}$ for the multiplicity of $W_j$ in this tensor
product for $W_i$, including the signs in the indices. Here and below
use the column order $1^+,\ldots,4^+,1^-,\ldots,4^-$.
For the extension $\varphi_3$ of degree $133$ the rows are
\[
\begin{array}{c|rrrr|rrrr}
 i&\multicolumn{8}{c}{m_{ij}}\\ \hline
 1^+&2&2&1&2&1&3&2&1\\
 2^-&3&3&6&4&0&7&3&6\\
 3^+&1&4&10&8&1&6&6&10\\
 4^-&1&2&9&6&0&5&5&11
\end{array}
\]
For the opposite sign on $i$ interchange the two halves of the row.
The same interchange takes the matrix for $\varphi_3$ to that for
$\varphi_4$. Indeed, writing $\Phi_i$ for the projective character
and $\psi_j$ for the simple Brauer character, sum
$\Phi_i(y)\varphi_d(y)\overline{\psi_j(y)}/|\Cent_{\HN.2}(y)|$ over
$5$-regular class representatives $y$ for $d=3,4$.

Let $A$ consist of the indices for which the characters are known,
initially $1^+,2^-$. For each $j\notin A$ take the common upper bound
on $w_j$ given by
\[
       m_{ij} w_j\ \le\ (\chi_2 w_i)_{\MM[4]}
                 -\sum_{k\in A}m_{ik}w_k\qquad(i\in A)
\]
in ordinary multiplicities, using the rows with $m_{ij}>0$ and
rounding down after division. For $d=4$ the bound for $2^+$
is $[58,63,67,67,79]$. No subcharacter has section $(1,2,1,0)$
on $\HN$, in the four coordinates above. Thus $\bar L(Q)$ affords
the inflation of $\varphi_3$. For $d=3$ the calculation gives the
following bounds successively, adjoining $j$ to $A$ after each row.
\[
\begin{array}{c|l|c}
 j&\text{bound}&\text{required section}\\\hline
 3^+&[30,31,58,67,67]&(0,1,2,1)\\
 4^-&[31,58,67]&(0,0,1,2)\\
 4^+&[67,92]&(0,0,1,2)\\
 3^-&[58,63,104]&(0,1,2,1)\\
 2^+&[67,79,140]&(1,2,1,0)
\end{array}
\]
In each row the unique subcharacter with this section is the one
in the table of $w_i^\pm$. This proves all entries except $w_1^-$.

\par
\subsection*{The equivalence for the fourth block of the Monster at $p=5$}
Use the notation of Section~\ref{bf:sec} for the
normalisers. For the equivalences between the blocks of the Baby
Monster and those of the Fischer groups use the mutations and the
isomorphisms of basic algebras in that subsection. These equivalences
need not induce the two restriction functors.

Write $H=\Cent_{\MM}(z)=2.\BB$ for an involution $z\in K$, and
$H_0=\Norm_H(D)$. Thus
\[
   N=\Norm_{\MM}(D)=KH_0,\quad N/K=F,\quad
   H_0/\langle z\rangle=F\times\mathfrak{S}_5 .
\]
For induction from $H$ take the block with trivial central
character over $\BB[2]$. At $\Delta D$ the multiplicity space
has character values $(3,1,0)$ on the identity, a transposition
and a $3$-cycle of $\mathfrak{S}_3$. As in Section~\ref{bf:sec}
take the indecomposable summand corresponding to the trivial module.
Write $\mathcal{F}$ for this bimodule and for the functor it induces
on left modules. In this calculation write $\beta_i,\rho_i$ for the
ordinary characters of $\BB,\MM$, respectively, and use
$\beta_i^\circ,\rho_i^\circ$ also for the corresponding modules
when the reductions are simple. In particular,
$\mathcal{F}(\beta_5^\circ)=\rho_{21}^\circ$. The remaining assertions are
\[
      \mathcal{F}(\beta_9^\circ)=\rho_{28}^\circ,\qquad
      \mathcal{F}(\beta_{14}^\circ)=\rho_{30}^\circ,\qquad
      \mathcal{F}(\beta_{18}^\circ)=\rho_{31}^\circ.
\]

\paragraph{Green correspondence at $D$.}
The two Brauer correspondents in $H_0,N$ are matrix algebras
over $kF$. The extensions used in these descriptions are the
module $\lambda$ affording the character of $\mathfrak{S}_5$
indexed by $(3,2)$ and the Steinberg module $\mathrm{St}$ of $K$
extended to $N$ on the augmentation submodule of the permutation
module on the $126$ isotropic points. They afford characters
$6,18$ in Section~\ref{bf:sec}, respectively. Apply
$\Hom_{\mathfrak{S}_5}(\lambda,-)$ and $\Hom_K(\mathrm{St},-)$
to the Green correspondents of modules with vertex $D$. The claim is
that $\mathcal{F}$ preserves the resulting $kF$-modules.

The proof works without any restriction on the sources.
Restrict the summand $\mathcal{F}$ of the permutation bimodule
to the two normalisers and project to the blocks just described.
A vertex projecting onto $D$ on either side
must be a conjugate of $\Delta D$, since the original bimodule
has vertex $\Delta D$. Both projections then equal $D$ since $D$
is normal in both normalisers and is the defect group on either side.
Thus the conjugation can be taken in the two normalisers. There is
just one such summand, namely
\[
              \mathrm{St}\otimes kF\otimes\lambda^*
\]
with the left and right regular actions on $kF$ via the quotient maps.
Indeed this bimodule is indecomposable, since under the two equivalences
with $kF$ it corresponds to the regular bimodule of the single block of $kF$.
The modules $\mathrm{St}$ and $\lambda^*$ are projective over the
respective quotients by $D$. Thus the bimodule is a summand of
\[
 k[N/D]\otimes kF\otimes k[H_0/D].
\]
The stabilisers of the elements of the permutation basis are
conjugate to $\Delta D$, since they are graphs in $D\times D$
of the actions of elements of $F$ on $D$.
The Brauer quotient of the summand at $\Delta D$ is
$\mathrm{St}\otimes kD\otimes\lambda^*$ with the action used to
choose $\mathcal{F}$, since $\Cent_F(D)=D$. In particular it is
nonzero. This proves the assertion about the bimodule by
Brou\'e's theorem~\cite[Theorem~3.2]{Broue85}. Now induce the Green correspondent of the
source module from its normaliser, then apply $\mathcal{F}$ and
restrict to $N$. In induction the other summands have vertices of
smaller order, by the intersections of $D$ with its distinct
conjugates. For any remaining bimodule summand the vertex is
the graph of an isomorphism between proper subgroups of $D$.
Tensoring through it gives modules relatively projective for
the subgroup on the left, by the tensor identity. This proves the assertion.

For the two comparisons through $\mathrm{Fi}_{23}$ used for
$\BB[2]$ and the principal block of $\mathrm{Fi}_{22}$ one uses
the corresponding extensions in Section~\ref{bf:sec}.
After passage to $kF$ the action on the multiplicity space at
$\Delta D$ is trivial in each case. Indeed $\beta_5^\circ$
corresponds to $k$ through the trivial module, so a twist by a
nontrivial linear character would already change this correspondence.
The choice of isomorphism with $F$ is immaterial. Every automorphism
of $F$ is inner. Indeed $D$ is characteristic, and $E$ is
self-normalising in $\mathrm{GL}_2(5)$ since its image in
$\mathrm{PGL}_2(5)\simeq\mathfrak{S}_5$ is a point stabiliser.
After composition with an inner automorphism, the automorphism
fixes $D$ pointwise and hence induces the identity on $E$.
Now $\mathrm{H}^1(E,D)=0$ by coprimality.

For any $kH$-module $V$ write $Z(V)=b\operatorname{Ind}_H^{\MM}V$
where $b$ denotes the block idempotent of $\MM[4]$. The
summands of vertex $D$ of $Z(V)$ can be found by taking those of the $kF$-module
\[
              T(V)=\Hom_{\Cent_K(z)}(\mathrm{St},V).
\]
Here $H_0$ acts by $(g\phi)(v)=g\phi(g^{-1}v)$ and $\Cent_K(z)$
acts trivially. Indeed, if $e$ is the Brauer correspondent of $b$ in $N$, the
vertices of the $(N,H)$-bimodule $e(1-b)k\MM$ project on the left
to proper subgroups of $D$. These projections lie in $D$ by the
defect of $e$ and normality of $D$ in $N$. On every graph projecting
onto $D$ the Brauer quotient of $k\MM$ has as basis the elements
of $\MM$ fixed by this graph. A $D$-fixed element $a$ of $k\MM$
acts there on the left by multiplication by $\Br_D(a)$, since sums over nontrivial
orbits vanish. Now $\Br_D(e)\Br_D(b)=\Br_D(e)$, as required.
Thus $b$ may be omitted in finding these summands after restriction to
$N$ and projection by $e$.

Only the identity double coset in the Mackey formula contributes.
Indeed $D\le gHg^{-1}$ implies $gzg^{-1}\in D\times K$, whose
involutions form one $K$-class. Since $N=KH_0$, taking
$\Hom_K(\mathrm{St},-)$ on that term gives precisely $T(V)$ by
reciprocity, equivariantly for $H_0/\Cent_K(z)=F$. In particular, if
$T(V)$ contains the Green correspondent for a simple $S$ of vertex $D$ in
$\BB[2]$ after application of $\Hom_{\mathfrak{S}_5}(\lambda,-)$,
then $\mathcal{F}(S)$ is a direct summand of $Z(V)$.
Indeed $\mathcal{F}(S)$ is indecomposable
by Hu and Xi~\cite[Lemma~3.1(5),(6), p.~71]{ar14127301}, and all summands of
$Z(V)$ have vertices contained in conjugates of $D$.
\paragraph{The character of degree $4371$.}
Let $V$ be the reduction of the lattice for $\beta_2$ inflated to $H$.
Only the $z$-fixed part of $\mathrm{St}$ contributes to $T(V)$.
This part contains as a summand the permutation module on the
sixty pairs of points interchanged by $z$, since the remaining
six points have an invariant vector of augmentation $1$.
By the calculation in Section~\ref{bf:sec} on the unitary space the pairs
form the cosets of a transposition subgroup in $\mathfrak{S}_5$
with right action of $\mathfrak{S}_3$ on the remaining letters.
Taking invariants for this right action gives a direct summand
since $5\nmid6$, namely the permutation module on subsets of size $2$.
The permutation module on five letters is a summand by the incidence
matrix, whose Gram matrix $3I+J$ with $J_{ij}=1$ for all $i,j$
is invertible modulo $5$. Hence $T(V)$ contains $V^{\mathfrak{S}_4}$ as a
$kF$-summand.

To determine the action on this summand take
$\mathfrak{S}_4\times R$ in $\BB$ with $R={}^2F_4(2)$.
A Sylow $5$-subgroup of $R$ is conjugate to $D$. Indeed it has
normaliser $F$ and all its nonidentity elements have class $5\mathrm{A}$
in $\BB$, by the fusions from \texttt{Fi22N5} to $R$ and from
the direct product to $\BB$. For the order of this normaliser,
the stabiliser of a nonidentity element has order at most $100$,
its centraliser order in $R$. Thus the order is at most $24\cdot100=|F|$.
For one generator $x$ its centraliser
in $\BB$ is $\langle x\rangle\times\mathrm{HS}.2$. A second
generator may be chosen in $\mathrm{HS}.2$, centralised by an
element of order $3$ in the commuting $\mathfrak{S}_4$. This specifies
its class uniquely, since the three centraliser orders at $5$ are
$1000,600,50$. The same argument applies to $D$ with the commuting
$\mathfrak{S}_5$. After conjugation the group $\mathfrak{S}_4$
is a point stabiliser in $\mathfrak{S}_5$, as it has trivial image
in $D$ under projection from $D\times\mathfrak{S}_5$. Its
centraliser in $F\times\mathfrak{S}_5$ is just $F$, giving
$\Norm_R(D)=F$ since the two groups have the same order.

Averaging $\beta_2$ over $\mathfrak{S}_4$ gives character $9$ of
$R$, of degree $78$ with simple reduction. Ordinary character $4$
of $\mathrm{Fi}_{22}.2$ restricts to this character of $R$ and
to character $2$ of $\mathrm{Fi}_{22}$, also with simple reduction.
Choose a common Sylow $5$-subgroup. Its normaliser in
$\mathrm{Fi}_{22}.2$ is $F\times C_2$, by the inclusion of
\texttt{2xFi22N5} and the normaliser order in $\mathrm{Fi}_{22}$.
The central involution has class $2\mathrm{D}$ with trace $-22$.
Its eigenspaces for $+1,-1$ have dimensions $28,50$, respectively.
The normalisers in the two subgroups are centreless copies of $F$,
complementary to $C_2$. Thus both act on the eigenspace for $+1$
via the same quotient by $C_2$. This eigenspace contains the Green
correspondent for the simple module of dimension $78$ of $\mathrm{Fi}_{22}$,
since $5\nmid28$ and only one summand on restriction has vertex $D$.
By the comparison through
$\mathrm{Fi}_{23}$ in Section~\ref{bf:sec} this is the
correspondent for $\beta_9^\circ$ after removal of $\lambda$.
Consequently $\mathcal{F}(\beta_9^\circ)$ occurs in $Z(V)$.

\paragraph{Two modules for $2.{}^2E_6(2).2$.}
Let $L_0=2.{}^2E_6(2)$ and $L_1=L_0.2=\Cent_{\BB}(s)$ for a
transposition $s$ in the factor $\mathfrak{S}_5$. Then
$\Norm_{L_1}(D)=F\times A$, where $A=\mathfrak{S}_2\times\mathfrak{S}_3$.
Write $\theta_i,\tau_i$ for the ordinary characters of $L_1,L_0$.
The characters $\theta_{190},\theta_{192}$ of block $105$ restrict
to $\tau_{127},\tau_{128}$ of block $78$. Both restrictions reduce
irreducibly. To check this, the restrictions to $5$-regular elements
of the ordinary characters of block $78$ have rank $14$. For each
of the following rows form fourteen projective characters, inducing
the indicated projective indecomposable characters from the two
subgroups, adjoining the product in the last column and projecting
to block $78$. The indices of projectives refer to the full
Brauer tables.
\[
\begin{array}{c|l|c|c}
  &2.F_4(2)&2.\mathrm{Fi}_{22}&\\ \hline
127&88,\ldots,97,\ 86&63,64&\tau_{13}\tau_{186}\\
128&86,87,89,90,91,93,\ldots,97,\ 88&63,64&\tau_{118}\tau_{128}
\end{array}
\]
The first factor of each product has defect zero. By scalar products
each list has rank $14$. The indicated ordinary character has inner
product zero with every projective on the list except the one
induced from $86,88$,
respectively, where it has inner product $1$. Since the rank
is $14$, every indecomposable projective in the block occurs
in some character on the list. Thus each composition factor
of the reduction contributes at least $1$ to the sum of these
inner products, proving simplicity.

The two simples for $L_1$ have Sylow vertex by degree. Their Green
correspondents are of the form
\[
       1\boxtimes\alpha,\quad U\boxtimes\alpha,\qquad
       \alpha=\operatorname{sgn}_2\boxtimes\mathrm{std}_3
\]
with $U$ an indecomposable $kF$-module. Here $\mathrm{std}_3$ is
the simple module of dimension $2$ for $\mathfrak{S}_3$. Indeed the first
correspondent has dimension $2$ with trivial $F$-action by
Section~\ref{bf:sec}. The central involution $s$ acts as $-1$
by faithfulness on the centre. Both correspondents belong to
the same block and $A$ has order prime to $5$. The restriction of $\lambda$ to
$A$ contains $\alpha$ once by the ordinary character table.

The Green correspondent of $\beta_{14}^\circ$ is
$U\boxtimes\lambda$. The projection to $\BB[2]$ of the induction of $\theta_{192}$
has character $2\beta_{14}+\beta_{56}$ by reciprocity.
Its reduction contains $\beta_{14}^\circ$ three times since
$(\beta_{56}-\beta_{14})^\circ$ is a different simple by Section~\ref{bf:sec}.
The spaces of homomorphisms to and from a lattice affording $\beta_{14}$
have rank $2$ and their reductions inject into the corresponding spaces
over $k$ by saturation. Thus this simple occurs at least twice in
both head and socle. As its total multiplicity is $3$, some
composite through the module is nonzero and the simple splits off.
It has vertex $D$ by the $5$-part $5^4$ of its degree. In the
Mackey formula at $\Norm_{\BB}(D)$ only the identity double coset can
contribute to vertex $D$ since $D$ is Sylow in $L_1$. On that term
induce from $F\times A$ to $F\times\mathfrak{S}_5$. Only the
correspondent $U\boxtimes\alpha$ can contribute, and its
$\lambda$-component after induction is $U\boxtimes\lambda$, as
claimed. For $\beta_{18}^\circ$ the correspondent is
$\epsilon\boxtimes\lambda$ by Section~\ref{bf:sec}, where
$\epsilon$ is the unique nontrivial real linear character of $F$.
\paragraph{The character of degree $96256$.}
Take $V$ now from a lattice for character $185$ of $H$.
Here $z$ acts as $-1$. Let $\ell$ be one of the $120$ points moved
by $z$, with stabiliser $\langle t\rangle$ in $\Cent_K(z)$ of order $2$.
The eigenspace of $z$ for $-1$ on $\mathrm{St}$ is generated over
$\Cent_K(z)$ by $\ell-z\ell$. The stabiliser $\langle z,t\rangle$
of the pair acts on this vector by $z\mapsto-1$, $t\mapsto1$. Thus evaluation
on this vector gives
\[
          T(V)=V^{t=1}
\]
as modules for $F=(H_0)_\ell/\langle t\rangle$, since $\Cent_K(z)$
is transitive on the $120$ points and $(H_0)_\ell$ fixes this vector.

Let $P=\langle z,t\rangle$ and $C=\Cent_{\MM}(P)$. Use the
normaliser $2^2.{}^2E_6(2).\mathfrak{S}_3$ of a Klein four-group
in the list of maximal subgroups of the Monster~\cite[no.~$4$]{AtlasRep}, and the class fusions
in Breuer~\cite[\S6.2 and \S6.4]{Breuer16}. Indeed $K$ induces the full
symmetric group on the three involutions of $P$. In the
orthogonal basis used below they change the signs of two
basis vectors, and any permutation of the three lines is
realised by rescaling to preserve the form and then adjusting
the determinant by a scalar of norm $1$ on one line.
The image of $t$ in $\BB$ is the transposition stabilising
the pair of points, hence is of class $2\mathrm{A}$. This determines the stated
Klein four-group up to conjugacy, since it is the full inverse image
of the subgroup generated by this involution. In particular
$C=2^2.{}^2E_6(2)$ and $\Norm_H(P)/\langle z\rangle=L_1$.

Restricting character $185$ along $C\le \Norm_H(P)\le H$ gives
the four ordinary characters $203,204,279,280$, once each.
The two triples of characters of $C$
\[
           (127,203,279),\qquad(128,204,280)
\]
are orbits under $\Norm_{\MM}(P)$, by restriction of characters
$260,262$ of this group. In either triple the central characters
on $z,t,zt$ are $(+,-,-),(-,+,-),(-,-,+)$, in that order after
interchanging the corresponding character numbers if necessary. The first characters are the
restrictions of $\theta_{190},\theta_{192}$ inflated to $\Norm_H(P)$.
Conjugation in $K$ interchanging $z,t$ therefore gives the
two constituents of the eigenspace of $t$ for $+1$ as restrictions
from $\Norm_{\Cent_{\MM}(t)}(P)/\langle t\rangle$. They reduce irreducibly
on $C$ by the preceding calculation for $\tau_{127},\tau_{128}$.
Each occurs once. Reduction of maps to and from a lattice
affording that character gives an inclusion and a surjection as
for $\beta_{14}$, so each constituent splits off. This gives a direct
sum also on restriction to $(H_0)_\ell$. Indeed $(H_0)_\ell$ centralises
$z$ and normalises the stabiliser $\langle t\rangle$ in $\Cent_K(z)$, so it centralises $P$.

After interchanging $z$ and $t$, the subgroup
$(H_0)_\ell/\langle t\rangle$ of $F\times A$ is the graph of a homomorphism
from $F$ to $A$ since the first projection is the quotient by $K$
as before. Its image in $A$ has order $2$, generated by an element
acting as a transposition in each factor. To see this, take an orthogonal
basis $w,u,e$ of norms $-1,1,1$ with $\ell=[w+e]$. Then
\[
     z=\operatorname{diag}(-1,-1,1),\qquad
     t=\operatorname{diag}(-1,1,-1).
\]
In $J=\operatorname{Aut}(K)$ both the diagonal transformation
$\operatorname{diag}(a,1,a)$ for $a$ of order $3$ and the
field automorphism $\sigma$ in these coordinates centralise
$z,t$ and fix $\ell$. They induce generators of $J/K$,
since $a^2$ is not a cube in the group of scalars of norm $1$
and $\sigma$ inverts the diagonal transformation. Thus they
generate $\Cent_J(z)_\ell$ modulo $\langle t\rangle$. $H_0$ maps onto $\Cent_J(z)$.

The factor $\mathfrak{S}_5=\Cent_K(t)/\langle t\rangle$ acts
faithfully on the six isotropic points $[w+x e]$, where
$x^6=1$. The action of $\Cent_J(t)$ on these points therefore gives its
projection modulo $\langle t\rangle$ onto $\mathfrak{S}_5$,
since the centraliser of the doubly transitive group is trivial.
The diagonal transformation acts trivially there.
The actions of $z,\sigma,z\sigma$ on $x$ are respectively
$-x,x^{-1},-x^{-1}$, with $0,2,0$ fixed points. They give a
transposition, a double transposition and a transposition in
$\mathfrak{S}_5$, since the first class is known and there
are only two involution classes. Thus in the centraliser of
the first transposition the second permutation is nontrivial
on both the pair and the three remaining letters.
On this graph $\alpha$ gives $1+\epsilon$, since the element
of order $2$ acts with eigenvalues $1,-1$ and $F$ has just
one nontrivial real linear character. Since conjugation by $K$
fixes the quotient $F$, restriction of the two Green correspondents
from $F\times A$ gives $1,\epsilon,U$ and $U\otimes\epsilon$
as direct summands of $T(V)$.
In particular $Z(V)$ contains the two modules
$\mathcal{F}(\beta_{14}^\circ)$ and $\mathcal{F}(\beta_{18}^\circ)$.

\paragraph{The first characters in the four pairs.}
For the two choices of $V$, of dimensions $4371$ and $96256$, respectively,
induce the ordinary characters to $\MM$ and project to $\MM[4]$.
The characters of the resulting lattices lifting $Z(V)$ are
\[
  \rho_{21}+\rho_{28},\qquad
  \rho_{21}+2\rho_{28}+\rho_{30}+\rho_{31}+\rho_{63},
\]
by restriction to $H$ and scalar products. In particular the only
ordinary characters of $\MM[4]$ of degree at most the larger of
these two dimensions are numbered $21,28,30,31,58,63$.
Their sections on $\HN$, in the coordinates used above, are
\[
  e_1,\quad e_2,\quad e_3,\quad e_4,\quad
  e_3+e_4,\quad e_1+e_2+e_3 ,
\]
where $e_i$ are the unit vectors.

For the lift of $\mathcal{F}$ apply the calculation of the
values at $qh$ in Section~\ref{bf:sec}, with $\mathrm{HS}.2$
and $\HN$ and with inflation across $\langle z\rangle$ for $\BB$.
The Morita equivalence between the two blocks of defect $1$
preserves the Cartan matrix of the path in the respective orders
of the Brauer tables. It sends $e_1$ to $e_1$ by the pair
$\beta_5,\rho_{21}$ and hence fixes every index. The sections
of $\beta_9,\beta_{14},\beta_{18}$ on
$\mathrm{HS}.2$ are $e_2,e_3,e_4$, by the fusion from
\texttt{5:4xHS.2}. Under the lift of $\mathcal{F}$ their images
are ordinary characters of degrees bounded by the two inductions
above, since the reductions are summands of the respective $Z(V)$.
Thus nonnegativity of the coefficients forces
$\rho_{28},\rho_{30},\rho_{31}$, respectively. The norms agree
before and after application of the functor, so by the adjunction
formula of Section~\ref{bf:sec} each image after reduction has
endomorphism algebra of dimension $1$. All simple modules of the
two blocks are self-dual and $\mathcal{F}$ commutes with duality,
so the three images are simple.

For the rest of this proof write $F$ for the functor $\mathcal{F}$.
In the four pairs of Section~\ref{bf:sec} the trivial source modules
$V_1^+,V_2^-,V_3^+,V_4^-$ for $\BB$ have characters the sums
in the respective pairs. The first entries give their heads and
socles. Indeed the decomposition matrix gives two copies of the
first simple module and one copy of the simple module afforded by
the difference on $5$-regular elements. By self-duality and
indecomposability the simple module of multiplicity $1$ can occur
in neither head nor socle. The sections of the images give the
four projective characters in order. Each image is a self-dual
$5$-permutation module, indecomposable in the stable category,
and its indecomposable summands have vertices contained in
conjugates of $Q$. Hence its unique nonprojective summand is
one of $W_i^+,W_i^-$ with the same index $i$. The sign is still
to be determined for $i=2,3,4$. For $i=1$ the summand is already known to be $W_1^+$.
Write $V$ for one of these modules for $\BB$, $S$ for its simple
head and socle and $T$ for the simple module between them.
Write $F(V)=W\oplus R$, where $W$ is the corresponding module
for $\MM$ and $R$ is projective.
Apply the argument of Section~\ref{bf:sec} for a module
with three semisimple layers. It gives $R$ as a summand of $F(T)$.
The module $F(T)$ is indecomposable and nonprojective by Hu and
Xi~\cite[Lemma~3.1(5),(6), p.~71]{ar14127301}, since the bimodule has
no projective summand. Thus $R=0$. Subtracting twice the first
character from the sum of the two characters gives a virtual
character $s$ lifting $T$. Write $r$ for its image under the lift of $F$.
Indeed the image of the lift of $V$ as a $5$-permutation lattice
is the corresponding lift of $W$. Each first character for $\MM$ must
occur in this lift, by applying the functor to the sum.
For indices $2,3,4$ the entries containing $28,30,31$ respectively
are unique in their columns. This gives $W_2^-,W_3^+,W_4^-$
and hence the indicated second characters on subtraction.
Both $s$ and $r$ have squared norm $2$,
so the adjunction formula of Section~\ref{bf:sec} gives
$\dim\End(F(T))=1$.
As in Section~\ref{bf:sec}, self-duality now gives simplicity.
Indeed the bimodule is self-dual by uniqueness of the summand
with multiplicity $1$ on the centralisers at $\Delta D$. Thus
$F$ commutes with duality by tensor--Hom adjunction and symmetry
of the group algebras. All simple modules of the two blocks are
self-dual since the restrictions of the ordinary characters of
each block to the $5$-regular elements are real-valued and span
the space of Brauer characters of the block.
\paragraph{The other four trivial source modules.}
Four syzygies interchange $W_i^+$ and $W_i^-$ in the stable category,
as for the $V_i^\pm$ in Section~\ref{bf:sec}. Indeed the normaliser
of $Q$ splits over $Q$ by taking the inverse image of a complement
in $5{:}4$. Inflate a projective resolution of $k$ from $5{:}4$
and tensor with the projective $W_i^\pm(Q)$ inflated from $\Norm_{\MM}(Q)/Q$.
The terms are projective. For the regular module of $5{:}4$ the
tensor identity gives induction of the restriction of $W_i^\pm(Q)$
to the kernel $\HN$, which is projective there.
Four syzygies thus give the twist by the quadratic character
of $C_4$, which interchanges the two extensions.
On induction to $\MM$ the unique summand of vertex $Q$ is the
Green correspondent and the other summands are projective, since
$Q\cap{}^g Q=1$ for $g\notin \Norm_{\MM}(Q)$. Induction commutes
with syzygies in the stable category.
Consequently the other four pairs $V_i^\pm,W_i^\pm$ also
correspond stably.

The character of $W_1^-$ can now be bounded more closely. Write
$v$ for the character $[54,130,135]$ of the lift of $V_1^-$
and $w=w_1^-$. For each of the eight pairs of corresponding simple
modules above, let $s,r$ be the virtual characters used in the
proof to lift them. Then
\[
                     \langle s,v\rangle=\langle r,w\rangle .
\]
Indeed $Fs=r$ on ordinary characters and $F^\vee r=s$ for the
adjoint. To see the second equality, the projective bimodule
summand in the composite $F^\vee F$ kills $s^\circ$. Its lift
kills $s$ as well by duality between projective characters
and irreducible Brauer characters. By uniqueness of the lifts as
$5$-permutation lattices, $Fv=w+P$, $F^\vee w=v+P'$ with
$P,P'$ projective characters. Adjunction gives the two opposite
inequalities since the pairings of $r,s$ with $P,P'$ are nonnegative.

Thus among $21,28,30,31,58,63,67,79$ just $63$ occurs in
$w$, once. The bounds from multiplication by $\chi_2=\rho_2$ for
$j=1^-$, now using the other seven rows, give the following
upper bounds on the remaining nonzero coefficients.
\[
\begin{array}{c|rrrrrrr}
 &92&104&140&151&155&161&167\\\hline
 &3&1&6&3&2&1&3
\end{array}
\]
Adding $63$ to each subcharacter of this bound and imposing
section $(2,1,0,0)$ leaves just
\[
           [63,155,161]\quad\text{and}\quad [63,92,161,167].
\]
Determine the projective characters used to find the
next four pairs. Tensor the lifts of $W_2^-$ and $W_3^+$
as $5$-permutation lattices with $L$ and project to $\MM[4]$.
The multiplicities of the summands of vertex $Q$ in the order
used above are $(3,3,6,4,0,7,3,6)$ and $(1,4,10,8,1,6,6,10)$,
by the scalar products with $\varphi_3$. Subtracting the
characters of these summands from the ordinary
products gives the projective characters in the first case
\[
\begin{aligned}
 R_2&=[63,67,79,92,104,140,140,151,155,167],\\
 R_3&=R_2+2[67,79,92,140,140,151,167].
\end{aligned}
\]
In the second case $R_2$ is unchanged and $R_3$ is replaced by
$R_3-[92,167]+[155]$. In what follows take $R_3$ to denote
the character in the case considered.
Pairing with the differences of ordinary characters that lift
the simple modules at $63,67,79$ gives $(1,1,1)$ and $(1,3,3)$,
respectively. Thus the projective
$P_{79}$ occurs once in $R_2$ and three times in $R_3$ and
contains neither $\rho_{63}$ nor $\rho_{67}$, since it pairs
to $0$ with $\rho_{63}-\rho_{28}$ and $\rho_{67}-\rho_{30}$
and $R_2$ contains neither $\rho_{28}$ nor $\rho_{30}$.
By the bounds from $R_2$ and $R_3$, $P_{79}$ is a subcharacter of $[79,92,140,140,151,167]$ containing $\rho_{79}$.
Summing the characters on
the $46$ classes of elements of order divisible by $5$ gives zero
on every class only for $[79,140,151]$. Hence this is $P_{79}$.
Of the $2^7-2$ proper nonzero subcharacters of $R_2-P_{79}$,
exactly the four below vanish on all these classes. Each contains
either $\rho_{63}$ or $\rho_{67}$, so no third projective summand
is possible. This leaves two possibilities for $(P_{63},P_{67})$.
\[
 ([63,92,104,167],[67,140,155]),\quad
 ([63,104,155],[67,92,140,167]).
\]
The first pair is impossible since $R_3$ contains three copies
of $P_{67}$ but at most two of $\rho_{155}$. The second pair
requires at least three copies of $\rho_{92}$ in $R_3$.
This excludes the second possibility for $w_1^-$ and proves
the full table of $w_i^\pm$.
With $P_{63}$ so determined the four further modules and their
layers in Section~\ref{bf:sec} give the pairs indexed for $\BB$
by $7,5,3,2$ in that order. The corresponding indices for
$\MM$ are $92,104,155,161$. In particular, after the first
ten deletions only the reduction of $\rho_{155}$ contributes to the
restriction of $P_{63}$, and after the first eleven only the
reduction of $\rho_{161}$ contributes to that of $W_1^-$.

Here is another way to finish the lift. Delete the twelve pairs
and apply the shift $[1]$ and the left mutation leaving $P_6$
unchanged for $\BB$ as in Section~\ref{bf:sec}. The restriction
of $V_2^+$ with layers $6/(4+8)/6$ then gives the simple at $6$
corresponding to the simple at $140$. Delete this pair. On
$1,4,8$ use the shift $[-1]$ and the right mutation replacing
$P_1$ by $[P_4\oplus P_8\to P_1]$ in degrees $0,1$, using the
minimal right approximation constructed in Section~\ref{bf:sec}. In the Euler
form the new class is $[P_4]+[P_8]-[P_1]$, so the first diagonal
entry changes from $5$ to $5+3+3-2(2+2)=3$ and the two off-diagonal
entries from $2$ to $3-2=1$. The three columns for $\MM$,
$[184,189,194]$, $[167,178,194]$, $[144,151,189]$, calculated in
Section~\ref{bf:sec}, give by scalar products the same Cartan matrix
\[
                 \begin{pmatrix}3&1&1\\1&3&0\\1&0&3\end{pmatrix}.
\]
Let $A$ be either of the two split basic symmetric algebras, $J$
its radical and $e_i$ the primitive idempotent at vertex $i$.
Each $e_iAe_i$ is local symmetric of dimension $3$, hence isomorphic
to $k[t]/(t^3)$ since its socle has dimension $1$.
For $i\ne j$, if $e_iAe_j$ is nonzero it has dimension $1$, so
$e_iJe_i$ and $e_jJe_j$ annihilate it on the left and right,
respectively. The product of a basis element of $e_iAe_j$ and one
of $e_jAe_i$ is nonzero by nondegeneracy of the symmetrising form
and lies in the socle of $e_iAe_i$. Products from one end vertex
to the other vanish. Hence $J^2=\operatorname{soc} A$ and $J^3=0$,
with $\dim J=10$ and $\dim J^2=3$. The quiver has one loop
at each vertex and arrows in both directions between the first
vertex and each of the other two.

Write $S_i$ for the simple module with projective cover $P_i$.
The almost split sequence ending at $P_i/\operatorname{soc}P_i=\Omega^{-1}S_i$
has middle term $P_i\oplus JP_i/\operatorname{soc}P_i$
by Auslander, Reiten and Smal\o~\cite[Proposition~V.5.5(a),(b), p.~169]{ARS95}.
Indeed an indecomposable nonprojective module is annihilated
by $J^2$, since a map from an indecomposable projective module
nonzero on its socle would split off that projective.
Over the quotient algebra by $J^2$ the target is projective.
Thus a map from such a module which is not a split epimorphism
has image in $JP_i/\operatorname{soc}P_i$. Maps from projectives
lift to $P_i$. This gives the right almost split map, with
indecomposable kernel $JP_i$.
Applying powers of $\Omega$, the immediate predecessors of $\Omega^{n-1}S_i$
in the stable Auslander--Reiten quiver are precisely $\Omega^n S_j$
for $j=i$ or $j$ adjacent to $i$. The same sequences give all
the successors, since the kernels are $\Omega^{n+1}S_i$.
The loops and the two edges thus give a whole connected component.
In it exactly the shifts of $S_1$ have three distinct immediate
predecessors, where $1$ denotes the first vertex of the matrix.

To exclude any other such vertex, send an $A$-module $M$ without
projective summands to the representation of the separated quiver
with spaces $M/JM,JM$ and maps induced by the arrows. A composite
through an indecomposable projective first has image in its radical
and then kills its socle. It therefore induces zero on the separated
quiver. The resulting functor on the stable category is full and
reflects isomorphisms, by splitting the vector spaces at each vertex.
Its image consists of the representations generated at the sources,
since the given spaces and maps define a module annihilated by $J^2$.
A complement at a sink to the sum of the images of the arrows ending
there splits off. Thus among indecomposable representations only
the simple modules at sinks are omitted. The kernel on morphisms
consists of maps from the head to the radical, which factor through
simple modules. If neither module is simple, these maps between
indecomposables lie in the square of the radical of the category.
Conversely, in a factorisation through an indecomposable representation,
two morphisms in the radical lift to morphisms in the radical, by
fullness and reflection of isomorphisms. A simple module at a sink
cannot contribute since there is no nonzero map to it from an object
in the image. Thus the spaces of irreducible morphisms agree when
neither module is simple. If either is simple, irreducible morphisms
between their images still lift to irreducible morphisms in
the stable category.

The projectives at sources correspond to $P_i/\operatorname{soc}P_i$,
and the injectives at sources to $S_i$. Each injective at a sink
has an irreducible map to an injective at a source, by projection
modulo its socle followed by projection onto a simple summand.
Indeed every sink receives an arrow, and the quotient by
the socle is semisimple. The quotient map is minimal left
almost split since any map from the injective which is not
a split monomorphism kills its simple socle.

Delete the simple projectives at the sinks from the
Auslander--Reiten quiver of the separated quiver. Every connected part remaining in a component
containing a projective still contains a projective at a source. In fact an irreducible
map from a simple projective factors through a projective cover
of its target, so that the target is projective, and there is
no irreducible map to a simple projective.

Thus in every component containing a projective or an injective,
all the vertices except the simple projectives lift to the stable
component described above. Every other component consists of
regular modules. Since the
path algebra is hereditary, the middle term of an almost split
sequence in such a component has at most two indecomposable
summands by Ringel~\cite[\S2, p.~239 and Theorem~2.3, p.~241]{Ringel78}.
Hence every vertex outside the indicated stable component has
at most two immediate predecessors.

The stable equivalence therefore sends $S_1$ to a shift of the
simple module at the first vertex for the other algebra.
Compose with a shift so that these two simple modules correspond.
The immediate predecessors of the cosyzygy of $S_1$ are
precisely the three simple modules, and likewise for the other
algebra. Thus after removal of projective bimodule summands
the equivalence sends simple modules to simple modules and
lifts to a Morita equivalence by Hu and
Xi~\cite[Proposition~3.3, p.~74]{ar14127301}.
Undo the shifts and mutations and apply Hu and
Xi~\cite[Theorem~1.2, p.~62]{ar14127301} to the successive
restrictions as in Section~\ref{bf:sec}. This lifts the specified stable
equivalence between $\BB[2]$ and $\MM[4]$. Only in passing to
the Brauer correspondent is the derived equivalence
for $\BB[2]$ used via $\Fi_{22}[1]$.
\par\endgroup

\clearpage\section{\texorpdfstring{The principal block of $F_4(2)$ at $p=7$}{The principal block of F4(2) at p=7}}\label{app:torus}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\G\relax\newcommand{\G}{\mathbf{G}}\let\T\relax\newcommand{\T}{\mathbf{T}}
\let\U\relax\newcommand{\U}{\mathbf{U}}\let\kk\relax\newcommand{\kk}{\overline{\mathbb{F}}_7}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\RG\relax\newcommand{\RG}{\mathbf{R}\Gamma_c}\let\RH\relax\newcommand{\RH}{\mathbf{R}\!\operatorname{Hom}}
\let\Lt\relax\newcommand{\Lt}{\otimes^{\mathbf{L}}}\let\perf\relax\newcommand{\perf}{\operatorname{per}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}\let\Int\relax\newcommand{\Int}{\operatorname{Int}}
\let\Db\relax\newcommand{\Db}{D^{\mathrm{b}}}\let\F\relax\newcommand{\F}{\mathbb{F}}

Let $k=\kk$, $G=F_4(2)$ and
$H=G\rtimes\langle\tau\rangle$, where $\tau$ is the graph involution.
Take $w=(s_1s_2s_3s_4)^4$, numbering the simple reflections along the
diagram with long roots first. In \S1 the argument determines the group $D$
of rational points of a torus of type $w$ and in \S2 describes the action
of $D$ on the Deligne--Lusztig variety $Y(\dot w)$.
\begin{theorem}
Let $N_0=\Norm_G(D)$, $N=\Norm_H(D)$ and $C=\RG(Y(\dot w),k)$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In the derived category the right action of $D$ on $C$
extends to $N_0$ to give
a two-sided tilting complex $C_0$ between $B_0(kG)$ and $kN_0$
whose isomorphism class in the derived category of bimodules is
invariant under simultaneous conjugation by $N$.
\item There is a two-sided tilting complex between $B_0(kH)$ and
$kN$ obtained from $C_0$ by extension and induction. It is invariant
under twisting both actions by the respective nontrivial characters
of $H/G$ and $N/N_0$.
\end{enumerate}
\end{theorem}

\subsection*{1.\quad The Sylow subgroup and its normaliser}
\begin{proof}
Use the split group $\G$ over $\overline{\F}_2$ with split Frobenius
$F=F_2$. Fix a split maximal torus $\T_0$ in an $F$-stable Borel
subgroup with unipotent radical $\U_0$ and choose rational
parametrisations of the simple root groups. Thus $G=\G^F$.
In the basis of simple roots, with long roots first, let
\[
 (\langle\alpha_j,\alpha_i^\vee\rangle)_{ij}=
 \begin{pmatrix}2&-1&0&0\\-1&2&-1&0\\0&-2&2&-1\\0&0&-1&2\end{pmatrix},
 \qquad c=s_1s_2s_3s_4,\qquad w=c^4 .
\]
The simple roots form a basis of the character lattice since
the Cartan determinant is $1$. For the Weyl group $W$, the map
$\Norm_{\G}(\T_0)^F\to W$ is surjective by Lang's theorem on $\T_0$
since $F$ is split. Its kernel $\T_0^F$ is trivial. Write $\dot v$
for the unique representative of $v\in W$ in $\Norm_{\G}(\T_0)^F$.
Choose $x^{-1}F(x)=\dot w$ and write
$\T={}^{x}\T_0,\ \U={}^{x}\U_0,\ D_0=\T_0^{\dot w F},\
D={}^{x}D_0=\T^F$, where $\dot w F$ acts by conjugation after $F$.

Write $A_{ij}=\langle\alpha_j,\alpha_i^\vee\rangle$. Starting with
the identity, multiply on the right by each of the matrices
$s_i=1-\epsilon_i(A_{i1},\ldots,A_{i4})$, where $\epsilon_i$ is column $i$
of the identity matrix. At each length keep only matrices not previously obtained.
This gives $|W|=1152$, $\ell(c^j)=4j$
for $0\le j\le6$, $c^6=-1=w_0$, and $w+w^{-1}=-1$.
Consequently each primitive cube root of unity occurs twice as an
eigenvalue of $w$,
$\det(2w-1)=49$ and $(2w-1)(2w^{-1}-1)=7$.
For each of $2w-1$ and $2w^{-1}-1$ the greatest common divisors of
the minors of orders $1,2,3,4$ are $1,1,7,49$, respectively.
The invariant factors are $1,1,7,7$.
Thus $D\simeq C_7^2$, a Sylow subgroup since
$|G|=2^{24}\prod_{e=2,6,8,12}(2^e-1)$.

Write elements of order dividing $7$ in $\T_0$ by their exponents
on the simple roots relative to a primitive seventh root of unity
in $\overline{\F}_2$. The action of $v$ is by $v^{-\mathrm{t}}$, so $D_0$
is given by $2w^{-\mathrm{t}}d=d$, or equivalently
$D_0=\{d\in\F_7^4:w^{\mathrm{t}}d=2d\}$. A basis of the plane is
$(0,1,3,1)^{\mathrm{t}},(1,0,1,2)^{\mathrm{t}}$.
Taking the $W$-orbits of the simple roots gives $48$ roots, none
zero on both columns modulo $7$. Thus the tangent space of the
centraliser is toral and
$\Cent^\circ_{\G}(D)=\T$. Every component normalises $\T$.
Only the identity in $W$ fixes the plane pointwise. It follows that
$\Cent_{\G}(D)=\T$, and conjugating the rational normaliser back by $x$
gives
\[
 N_0=D\rtimes {}^{x}\dot E_0,\qquad E_0=\Cent_W(w),\qquad |E_0|=72 .
\]
Indeed the rationality condition on Weyl elements is commutation with $w$,
and the rational section above lifts every such element after conjugation.
\par

\subsection*{2.\quad Morphisms between shifts and the action on the torus}
Use the cover
\[
 Y(\dot v)=\{g\U_0:g^{-1}F(g)\in\U_0\dot v\U_0\}.
\]
The left action is by $G$, the right one by $\T_0^{\dot v F}$.
At $v=w$, $g\U_0\mapsto gx^{-1}\U$ gives an equivariant isomorphism to
$\{h\U:h^{-1}F(h)\in\U F(\U)\}$, using $D_0\simeq D$.
Indeed $h=gx^{-1}$ gives
$h^{-1}F(h)=xg^{-1}F(g)\dot w^{-1}x^{-1}$.
Write $C=\RG(Y(\dot w),k)$ via this isomorphism.

By \S1 the expression for $c^6=w_0$ is reduced. Thus the
positive lift of $w=c^4$ has cube $\pi$, the full twist.
Since $F=F_2$ is split and $dF=0$, apply
Corollary~\ref{reg:fullcover} with $d=3$ and $p=7$.
By Rickard~\cite[Theorem~3.2]{Rick94} $C$ can be represented by a
bounded complex of projective left $kG$-modules, since the
point stabilisers in $G$ are $2$-groups. Thus
\[
  \Hom_{\Db(kG)}(C,C[j])=0\qquad(j\ne0).
\]
Compute the action on $D$ explicitly. Consider the cyclic
conjugation $su\mapsto us$ for a simple reflection $s$ when both
products are reduced. For $v=su$ the two cosets $g\U_0,g'\U_0$
in the chain satisfy
\[
 g^{-1}g'\in\U_0\dot s\U_0,\qquad
 {g'}^{-1}F(g)\in\U_0\dot u\U_0.
\]
Cyclic conjugation sends $(g\U_0,g'\U_0)$ to $(g'\U_0,F(g)\U_0)$.
Forgetting $g'\U_0$ gives the cover for $v$ by
Digne and Michel~\cite[Theorem~6.2, Lemma~7.11 and Definition~7.13]{ar11104863}.
By \cite[Definition~7.21(ii) and Lemma~7.22]{ar11104863} the
map is $G$-equivariant and sends the right action of $d$ to
that of $\dot s^{-1}d\dot s$. As in Section~\ref{sm:apply},
it is a universal homeomorphism. Hence the inverse of pullback on
the complexes of cohomology with compact support intertwines these
actions in the indicated direction, also with coefficients in $k$.
For the reverse conjugation use the inverse isomorphism. Changing a lift amounts to
right translation by an element of $\T_0$, by Lang's theorem
on $\T_0$ for $\dot v F$.
Starting at $w$, conjugate successively by the simple reflections
with indices $1,2,3,4$, or $1,3,2,3$. Each sequence ends at $w$.
At step $2$ of the second sequence the reflection with index $3$
moves from the end to the beginning. At every other step the
reflection moves from the beginning to the end. Indeed the lengths
of the intervening products $u$ and of the new elements are
$15$ and $16$, respectively, by the calculation in \S1.
The resulting actions on the torus are those of $s_4s_3s_2s_1$
and $s_3s_2s_3s_1$, respectively. In the basis in \S1 their matrices are
\[
 U=\begin{pmatrix}0&3\\1&0\end{pmatrix},\qquad
 V=\begin{pmatrix}1&1\\0&2\end{pmatrix}.
\]
Here $U^2=3I$ generates the scalars and $V$ has order $3$.
With $i=U^3$ and $j=V^{-1}iV$, $i^2=j^2=-I$ and
$ij=-ji$. Conjugation by $V^{-1}$ cycles $i,j,ij$.
Thus $\langle i,j,V\rangle\simeq Q_8\rtimes C_3\simeq
\mathrm{SL}_2(3)$ and adjoining the scalars gives order $72$.
This is $E_0\simeq C_3\times\mathrm{SL}_2(3)$.
The rotations therefore give, for each $a\in E_0$, a unit
$h_a$ of $\End_{\Db(kG)}(C)$ with $h_a r_d=r_{a(d)}h_a$,
where $r_d$ denotes right multiplication by $d\in D$.
These choices need not give a group action.
\par

\subsection*{3.\quad The trace on projective modules}
Let $R=kD$ and $B=\End_{\Db(kG)}(C)^{\op}$, using the opposite
algebra for a right action. Apply Rickard's construction
\cite[Theorems~3.2 and~3.5, pp.~89--90]{Rick94} as in
Appendix~\ref{app:orthogonal}, \S3, to $G\times D$ with inversion
on the second factor. Each stabiliser meets $G$ in a subgroup of
a conjugate of $\U_0$ and meets $D$ trivially. Thus the result is a bounded
complex over $\mathbb{Z}_7$ with terms projective on both sides
and compatible with reduction. Extend coefficients to a splitting
modular system $(K,\OO,k)$.

In the calculation of the ordinary character in that subsection
the rational points of the torus form $D$. The fibres of
\[
 \{g\in\G:g^{-1}F(g)\in\dot w\U_0\}\longrightarrow Y(\dot w),
 \qquad g\longmapsto g\U_0,
\]
are affine spaces of dimension $24-16=8$.
Thus the virtual $G$-character is
$\sum_{\theta\in\widehat D}R_w^\theta$, unchanged on replacing
each $\theta$ by its inverse. The same two Euler characteristics
commute with reduction by projectivity on the left. The formula of
Geck~\cite[\S2.2, Remark~2.3, Propositions~2.5--2.6 and Remark~4.1]{Geck18}
gives
\[
 \dim_k B=\sum_{\theta,\psi}
   |\{a\in E_0:a\theta=\psi\}|=49\cdot72,\qquad
 \sum_j(-1)^j\dim_k\Hom(C,k[j])=1.                         \tag{1}
\]
For the first equality only degree $0$ contributes by \S2.
For the second, orthogonality and the expression
$1_G=|W|^{-1}\sum_v R_v^1$ give a contribution of $1$
from the trivial character of $D$ and zero from all others.

Use the alternating trace $t$ on complexes of projective left
modules in the proof of Lemma~\ref{sm:recognition}. As in
Appendix~\ref{app:orthogonal}, \S3, this trace commutes with
reduction and in characteristic $0$ is the alternating trace
on the underlying vector spaces divided by $|G|$.
There the norm $q_D=\sum_{d\in D}d$ acts as $49$ times the
projection onto the summand for the trivial character of $D$. Hence
\[
 t(q_D)=49 R_w^1(1)/|G|=(-1)^{16}2^{-24}=1\quad\text{in }k.       \tag{2}
\]
Perform the division by $|G|$ in characteristic $0$ and reduce
the resulting integral value.

Take $u_a\in B$ represented by $h_a^{-1}$, with $h_1=1$.
Then $u_a r_d u_a^{-1}=r_{a(d)}$ by opposite multiplication.
Write $d$ for $r_d$ in $B$. As in Appendix~\ref{app:orthogonal},
\S3, conjugation by $D$ in the sum over $d u_a u_b^{-1}$
gives cosets of $(1-ab^{-1})D$, of size divisible by $7$ if
$a\ne b$. Thus (2) gives $t(q_Du_au_b^{-1})=\delta_{ab}$.
By the argument on the socle in the proof of
Lemma~\ref{sm:recognition}, the map of left $R$-modules
\[
 \bigoplus_{a\in E_0}R\longrightarrow B,\qquad (x_a)_a\longmapsto\sum_{a\in E_0}x_a u_a
\]
is injective. By (1) it is an isomorphism.
\par
\subsection*{4.\quad The group law, the block and generation}
Let $I=(\rad R)B=B\rad R$ and $L=\Cent_B(D)$. By the argument of
Appendix~\ref{app:orthogonal}, \S4, $I$ is nilpotent and
$L=k1+\mathfrak{n}$, where $\mathfrak{n}=I\cap L=\rad L$.
Indeed for $a\ne1$ the coefficient of $u_a$ in any element
of $L$ annihilates a nonzero difference $a(d)-d$.

Define a character of $B^\times$ by precomposition on the derived
Hom spaces,
\[
 \chi(b)=\prod_j\det\big(b^*:\Hom(C,k[j])\longrightarrow
                \Hom(C,k[j])\big)^{(-1)^j}.
\]
Since $I$ is nilpotent, the elements of $1+I$ act unipotently and
have character value $1$. By (1), $\chi(\lambda)=\lambda$ for scalar
units. Let $\mathcal{V}$ consist of the units in $\ker\chi$ whose
conjugation on $D$ belongs to $E_0$. Scaling the $u_a$ by
$\chi(u_a)^{-1}$ shows that $\mathcal{V}$ maps onto $E_0$.
The kernel is $L^\times\cap\ker\chi=1+\mathfrak{n}$.
Since $7\nmid72$, the successive splittings modulo
$1+\mathfrak{n}^i$ in Appendix~\ref{app:orthogonal}, \S4,
give a section $a\mapsto v_a$. The trace calculation of \S3
applies to these units as well and gives an $R$-basis of $B$.
Thus over $R$,
\[
               B\simeq k[D\rtimes E_0]=kN_0,\qquad
               \chi(v_a)=1 .                                  \tag{3}
\]
Since the centre lies in the local algebra $L$, it has no nontrivial
idempotent. The block projections on $C$ are central, so only one block
supports $C$. By (1) some $\Hom(C,k[j])$ is nonzero. Hence
this block is $A=B_0(kG)$.

Project the complex of \S3 with its right $R$-action to $A$.
The remaining summand outside $A$ is acyclic also as a bimodule
complex. Apply the construction of Appendix~\ref{app:orthogonal},
\S5, with $B=kN_0$ as in (3). For the opposite differential
graded endomorphism algebra $\mathcal{B}$ of the projected complex
the truncation $\mathcal{B}'=\tau_{\le0}\mathcal{B}$ gives
quasi-isomorphisms $\mathcal{B}\leftarrow\mathcal{B}'\to B$
under $R$ by \S2. Thus $C_0=C\Lt_{\mathcal{B}'}B$ restricts
to $C$ in $\Db(A\otimes R^{\op})$ and the $B$-action in
$\Db(A)$ is the given action by endomorphisms.
As $7\nmid|E_0|$, averaging over $E_0$ gives perfection on
the right. The generation argument in the proof of
Lemma~\ref{sm:recognition} applies since $A$ is a block.
Thus $C_0$ is two-sided tilting with inverse
$C_0^\vee=\RH_A(C_0,A)$.
\par

\subsection*{5.\quad The action of the graph automorphism}
For the exceptional isogeny use Geck and Malle~\cite[Example~1.2.19,
\S1.3.11, Theorem~1.3.12 and Example~1.4.22]{GM20}. The matrix in
Example~1.2.19 with $m=0$ gives on characters
\[
 \tau^*(\alpha_i)=e_i\alpha_{5-i},\qquad (e_1,e_2,e_3,e_4)=(2,2,1,1).
\]
The exponent on the simple root group for $\alpha_i$ is therefore
$e_{5-i}$. Choose the constants on these groups to be $1$ by
torus conjugation, possible since the simple roots are a basis.
Then $\tau^2$ acts by squaring on each simple root group and on
the torus. Thus $\tau^2=F$ by the uniqueness assertion of Theorem~1.3.12, since
conjugation by an element of the torus fixing these simple root
groups pointwise is trivial.
In particular $\tau$ commutes with
$F$, stabilises $\T_0,\U_0$ and sends $\dot s_i$ to
$\dot s_{5-i}$. It induces the graph involution on $G$.

On the cover, applying $\tau$ carries $w$ to $(4321)^4=w^{-1}$.
It induces an isomorphism on complexes of cohomology with compact support
since its square is
Frobenius. Starting there, conjugate successively by $s_1,s_4,s_3,s_4$,
moving the last reflection to the beginning in the first step and
the first reflection to the end in each of the other three.
After two moves one reaches $(1324)^4$, and after four one reaches
$w$. In standard coordinates the induced map on the torus is
$d\mapsto\dot n\tau(d)\dot n^{-1}$,
where
\[
 n=s_4s_3s_4s_1,\qquad n\tau(w)n^{-1}=w.
\]
To determine the induced automorphism of the finite groups write
\[
 y=x\dot n\tau(x)^{-1},\qquad t=y\tau\in H.
\]
Indeed $F(y)=x\dot w\dot n\tau(\dot w)^{-1}\tau(x)^{-1}=y$.
Thus $t\in N$, acting on $D$ by this map in $x$-coordinates,
and preserving ${}^{x}\dot E_0$. Its square is
$u={}^{x}(\dot n\tau(\dot n)\dot w^{-1})\in N_0$.
In the basis of $D_0$ of \S1,
\[
 n^{-\mathrm{t}}\operatorname{antidiag}(2,2,1,1)\big|_{D_0}
    =\begin{pmatrix}3&1\\5&3\end{pmatrix},\qquad
 u\big|_D=\begin{pmatrix}0&6\\2&0\end{pmatrix}.
\]
The first matrix squares to the second. Its conjugation
on the quaternion group $\langle i,j\rangle$ of \S2 fixes $i$ and sends $j$ to $-ij$,
interchanging two of the three cyclic subgroups of order $4$.
Thus it lies outside $E_0$, whose permutation action on the
three subgroups has order $3$. Hence $N/D$ acts faithfully
and $\tau$ is outer. The quaternion subgroup is normal in
$N/D$, and its centraliser in $\mathrm{GL}_2(7)$ consists of
scalars since $I,i,j,ij$ span the matrix algebra. Its normaliser
has order at most $6|\operatorname{Aut}(Q_8)|=144$, so equals
the image of $N/D$. A complement to $D$ in $N$ is generated
by ${}^{x}\dot E_0$ and $t$, since $t^2\in{}^{x}\dot E_0$.
No element of $N\setminus N_0$ is an involution. Indeed the
determinants of $U$, $V$ and the matrix of $t$ are $4,2,4$,
respectively, all squares, whereas a nonscalar involution has determinant
$-1$, a nonsquare in $\F_7$. All scalars already belong to $E_0$.
On each line of $D_0$ six roots vanish. Evaluating the long
and short root orbits separately on the eight lines gives four
lines of each type, exchanged by $t$.

Apply the inverse of pullback for the exceptional isogeny, then the
isomorphisms of \S2 for these four conjugations and finally
left multiplication by $y$.
This gives an isomorphism $h$ in $\Db(kG)$ from $C$ with the $G$-action
twisted by $t$ to $C$ with its original action. Thus $h$ intertwines both the
left $G$-action and the right $D$-action with conjugation by $t$.

Let $\sigma$ be the automorphism of $B$ obtained by twisting an
endomorphism of $C$ in $\Db(kG)$ by $t$ and conjugating the result by $h$.
Let $\alpha$ be conjugation by $t$ under (3). They agree on $R$.
The induced isomorphisms of the Hom spaces give $\chi\circ\sigma=\chi$,
since the trivial module is invariant. Also $\chi(\alpha^{-1}(v_a))=1$
since $t$ preserves the complement and $\chi$ is trivial on the
normalised section.

For $\gamma=\sigma\alpha^{-1}$, the element
$\gamma(v_a)v_a^{-1}$ centralises $D$ and belongs to $\ker\chi$.
Hence it is in $1+\mathfrak{n}$. Averaging gives
\[
 z=72^{-1}\sum_{a\in E_0}\gamma(v_a)v_a^{-1}\in 1+\mathfrak{n},
 \qquad \gamma(v_a)z=zv_a.
\]
Thus $\gamma=\Int(z)$ on $B$, including $R$.
\par
\subsection*{6.\quad From invariance to the extension of index $2$}
Next prove invariance in the derived category of bimodules. Let
$C_0'$ be obtained from $C_0$ by precomposing both actions with
conjugation by $t^{-1}$. In $\Db(A)$ the map $h$ gives an isomorphism $C_0'\simeq C_0$.
Under this isomorphism the right action becomes the original right action
precomposed by $\sigma\alpha^{-1}$. Tensor on the left with $C_0^\vee$
over $A$ in the derived category. Then
\[
       C_0^\vee\Lt_A C_0'\ \in\ \Db(B\otimes B^{\op})
\]
is $B$ in degree $0$ after forgetting the right action. As a bimodule
complex it therefore equals its cohomology in degree $0$ up to isomorphism.
The latter is the regular bimodule twisted on the right by $\gamma$,
and is regular since $\gamma$ is inner. This proves $C_0'\simeq C_0$
in the derived category of bimodules. For elements of $N_0$
the simultaneous conjugation is already given by the two
module actions. This proves invariance under $N$ without
choosing a strict action on a complex representing $C_0$.

Write $P=G\times N_0$ and $J=P\langle(t,t)\rangle$, using
inverse right multiplication for the second group. Apply
Lemma~\ref{lem:coherence} to $G\lhd H$ and its principal block,
with $H/G\simeq N/N_0$ of order $2$. By (3) and \S4 the
Brauer correspondent in $kN_0$ is $1$. The obstruction vanishes
since $\mathrm{H}^2(C_2,k^\times)=k^\times/(k^\times)^2=1$.
For the representative $t$ the multiplication in that lemma
compares the double twist with $C_0$ by the action of $(u,u)$,
where $u=t^2$.
The diagonal algebra in the proof is $kJ b_0(G)$, with
$b_0(G)$ acting on the first factor. Thus the construction
there extends $C_0$ to $\widetilde C_0\in\Db(kJ)$ and
gives a two-sided tilting complex
\[
 X=\operatorname{Ind}_J^{H\times N}\widetilde C_0
\]
between $kH b_0(G)$ and $kN$.

The algebra $kN$ has one block by the centraliser argument of
\S4 applied to the faithful action of $N/D$ on $D$. Therefore
$kH b_0(G)$ also has one block, necessarily the principal one
since it contains the trivial module. Finally let $\eta$ be the
product on $H\times N$ of the two nontrivial characters of $H/G$
and $N/N_0$, inflated to the respective factors.
Since $\eta$ is trivial on $J$, twisting $X$ by $\eta$ gives a
complex isomorphic to $X$.
\end{proof}

\par\endgroup

\clearpage

\section{\texorpdfstring{The Conway groups and a Baby Monster block at $p=7$}{The Conway groups and a Baby Monster block at p=7}}\label{app:conway}
\label{seven:small}

Write $C=\mathrm{Co}_1$. Use the following notation for
the block algebras at $7$, with the numbering of the
\href{https://www.math.rwth-aachen.de/~Thomas.Breuer/ctbllib/}{GAP Character Table Library}~\cite{CTblLib}.
\[
     A=C[1],\qquad H=2.F_4(2)[58],\qquad
     L=2.C[46],\qquad B=\mathbb{B}[4].
\]
This appendix proves
\[
                     B\sim L\sim A\sim H
                     \sim k[D\rtimes E],
       \qquad D=C_7^2,\quad E=C_3\times\mathrm{SL}_2(3),
\]
where $\sim$ denotes a derived equivalence induced by a two-sided
tilting complex. For the last equivalence use Section~\ref{ff:seven}
and the equivalence for the principal block of $F_4(2)$ in Appendix~\ref{app:torus}.
For each of the first three equivalences determine the
algebra of endomorphisms of a tilting complex. The Cartan
matrix alone would give only the dimensions of the spaces
of homomorphisms. Work over $\overline{\mathbb{F}}_7$
and extend scalars to $k$.

\emph{The normalisers.}
In $C$ and $\mathbb{B}$ a Sylow $7$-subgroup has order $49$
and there is no element of that order. The classes meeting
$\Cent(D)$ are exactly those with centraliser order divisible
by $49$. Two elements of this centraliser conjugate in the group are conjugate under the
normaliser, by Sylow conjugacy in the centraliser of an
element. Each intersection has size congruent to the class
length modulo $7$ by counting $D$-fixed points.
In $C$ the classes are $1,7a,7b$. Thus $\Cent_C(D)=D$,
since this centraliser has no nonidentity element of order prime to $7$. The two centralisers
of representatives of the two classes of order $7$ have orders
$49\cdot360$ and $49\cdot24$. For either class the
stabiliser of a nonzero vector in that class
in the image of the normaliser on $D$
has order $s$ dividing $6$, since its kernel on the quotient
line is a $7$-group. The number of Sylow subgroups in
the centraliser is $360/s$ or $24/s$, respectively.
Thus $s\equiv3\bmod7$ in each case. Both orbits have
size $24$ and the image has order $72$.

In $\mathbb{B}$ the classes are $1,2a,2c,7a,14a,14b,14c$.
Write $\Cent_{\mathbb{B}}(D)=D\times V$ by Schur--Zassenhaus.
Every nonidentity element of $V$ has order $2$ and
$|V|\equiv1+2+1\bmod7$. The normaliser acts transitively
on the nonzero vectors. The stabiliser of one such vector
in the image on $D$ has order $s$ dividing $6$, by its
faithful action on the quotient line. It has three orbits
on $V\setminus\{1\}$ by the three classes of order $14$.
Indeed $V$ is the unique Hall $7'$-subgroup of the
centraliser, which is abelian, so the action factors
through the image of the normaliser on $D$.
Thus $|V|\le19$, whence $|V|=4$, with $a,b$ of class $2a$
and $ab$ of class $2c$. By the Sylow count in the centraliser
of a nonzero vector, $11520/(4s)\equiv1\bmod7$.
Thus $s=3$. The image of order $144$ has a subgroup of
index $2$ centralising $V$, since $a,b$ are conjugate
under the normaliser. This subgroup has two vector orbits
of size $24$ since each stabiliser of order $3$ fixes $V$.
For both groups the image of order $72$ contains all
scalars and induces $\mathfrak{A}_4$ on either orbit of four lines,
as in Section~\ref{ff:seven}. Such a projective group
is unique up to conjugacy. Choose coordinates in which
three lines of one orbit are $\infty,0,1$. A $3$-cycle
on these points fixes the fourth, whose coordinate therefore
satisfies $z^2-z+1=0$. The two solutions are exchanged by
$z\mapsto1-z$. Taking the full inverse image gives $E$.

The inverse image of $D$ in $2.C$ has a unique Sylow
$7$-subgroup, giving the same image of the normaliser on $D$ and a
centraliser $D\times C_2$. In $2.C$ and in the subgroup
fixing $V$ for $\mathbb{B}$, the resulting normalisers
split as $V'\times(D\rtimes E)$ with $V'=C_2,V$ respectively.
Indeed a complement to $D$ is a central extension of $E$
by $V'$. Restriction to $Q_8$ is injective on
$\mathrm{H}^2(E,V')$ since corestriction after restriction is
multiplication by the odd index $9$. Let $u,v$ lift generators of $Q_8$.
The inverse image of $\langle-1\rangle$ is central in the inverse
image of $Q_8$, being generated by $u^2,V'$ and also
by $v^2,V'$. A lift of order $3$ of an element cycling the three
subgroups of order $4$ in $Q_8$ acts trivially there, since it fixes $V'$
and the quotient and the kernel of these two actions is
a $2$-group. Choose generators in the quotient permuted cyclically as
$\mathbf{i},\mathbf{j},\mathbf{i}\mathbf{j}$.
Now $u^2=v^2=(uv)^2$ since changes of lift preserve squares.
The commutator is this common square up to inversion and has
order $2$ by centrality of $u^2$. These relations reduce every
word to $u^a v^b$ with $0\le a<4$, $0\le b<2$. Hence
$\langle u,v\rangle$ maps isomorphically onto $Q_8$.

The algebra $k[D\rtimes E]$ has just one block.
Indeed its simples inflate from the complement and
lift to ordinary characters of $7'$-degree. Thus every
block has full defect, and there is only one maximal
pair up to conjugacy since $D$ is self-centralising. This gives the correspondent
of $A$ and, for the nontrivial character of $C_2$, of $L$.
For $\mathbb{B}$ the pairs of scalars of the $2a$ and $2c$
class sums on the ordinary characters numbered $1,2,7$ in blocks $1,2,4$ are
$(2,1),(-2,1),(0,-1)$ modulo $7$.
The same scalars occur on each root under $\Br_D$ since the
differences from the scalar multiples of the block
idempotent are nilpotent. The sums project to $a+b,ab$.
Thus $B$ has the two conjugate roots with kernels
$\langle a\rangle,\langle b\rangle$ on $V$.
The corner corresponding to either root is $k[D\rtimes E]$.
Hence the correspondent is the algebra of $2$ by $2$
matrices over this corner.

By Lemma~\ref{lem:seven72hh}, for each of $A,L,B$ the action
of $\mathrm{HH}^1$ on the centre is faithful and
$\dim_k\mathrm{HH}^1=6$. This conclusion uses only the stable
equivalences and the local calculation in Lemma~\ref{ff:hh}.
Thus the proof of~\eqref{ff:bound} applies to each basic algebra.

\emph{The principal Conway block.}
Use the decomposition matrices in characteristic $7$ of the
GAP Character Table Library~\cite{CTblLib} for $C,2.C,2.F_4(2)$. For $C$ and
$2.C$ see also Hiss, Jansen, Lux and Parker~\cite[Appendix~A.2.1--A.2.2, pp.~110--111]{HJLP93}. The faithful block
is numbered $7$ there. Use the column order of
the Character Table Library throughout.
The conductors of the ordinary characters in the three blocks
are prime to $7$.
Each ordinary constituent occurs with multiplicity $1$ in
some projective. Thus the generic algebras split over
the fraction field of the Witt vectors. Use the
coordinates, trace weights $u_s$ and approximation triangles
of Section~\ref{ff:orders}. All the basic algebras here
have $21$ vertices, and their decomposition matrices have $27$ rows.

For $A,H$ all multiplicities are at most $1$. Write
$v$ for the number of pairs $(i,s)$ such that ordinary character $s$ occurs in projective $i$. For $i\ne j$ the projection exponents of the
opposite lattices satisfy
\[
                 1\le a^s_{ij}+a^s_{ji}\le2 .
\]
Indeed the opposite product lies in the diagonal radical
and by trace duality the exponent of the pure $s$-axis
of $L_{ij}$ is $2-a^s_{ji}$. After normalising all
projections to be full the lattice is therefore specified
by its residue subspace. For one coordinate this subspace
is full. For two coordinates it is full or a line with both
projections nonzero. In the case of a line the two coordinates
are linked and the sum of opposite exponents is $1$ on both.
On a split coordinate this sum is $2$.
All ranks are over $\mathbb{F}_7$. The columns headed single and double
count unordered pairs of projectives with one and two common
constituents, respectively. For the rank of the $4$-cycles use
their oriented boundaries in the bipartite graph with edges $(i,s)$.
\[
\begin{array}{c|r|rr|rr}
 &v&\text{single}&\text{double}&
 \text{rank of $4$-cycles}&\text{rank of decomposition matrix}\\\hline
 A&83&38&36&36&21\\
 H&81&35&34&34&21
\end{array}
\]
In each case the centre after reduction has dimension
$27$ by class sums. As in Section~\ref{ff:seven}, if
$h$ is the rank of the linked $4$-cycles, then this dimension
is $1+v-21-h$. Thus all double overlaps are linked.

The supports and the residue weights up to a common unit
determine the order, even if it arises as the endomorphism
order of a tilting complex. Indeed two distinct rows of the decomposition matrix share at most two
vertices. A product along three distinct vertices $i,j,l$
on the same row $s$ is therefore pure on that row. Thus
\[
                    a^s_{ij}+a^s_{jl}+a^s_{li}\ge2 .
\]
This follows by composing maps attaining the first two
exponents and using the exponent of the pure $s$-axis. On every row
the linked edges are exactly the edges between the two
parts of a bipartition. Indeed, use the least vertex of
the row and its unlinked neighbours as the first part.
The remaining vertices are pairwise unlinked and linked
to all vertices in the first part, by the decomposition
matrices. Both parts occur for a row with at least three vertices.
For a triangle meeting both parts the inequality and its
reverse are equalities since their left sides add to $4$.
The difference between two choices of exponents is skew
and has sum zero on these triangles, hence on the other
triangles by adjoining a vertex of the opposite part.
Thus on that row each difference is a difference of integers attached to the two vertices
and can be removed by diagonal conjugation. In a corner
$i,j$ with $i<j$ and linked rows $s<t$ write the line as
$\langle(1,\lambda_{ij})\rangle$. These slopes can
all be made one by scaling incidence units, since the
$4$-cycle matrix has full row rank and the residue field
is algebraically closed. Trace duality then gives slopes $-u_s/u_t$
in the opposite corners. This determines the order even when no
duality fixing the projectives of the new algebra has been given.

Starting with $H$, keep the numbering of the projectives within the block at each mutation. The middle column gives the positions of the projectives to be replaced.
\[
\begin{array}{c|l|r}
 &\text{positions}&\text{dimension}\\\hline
 L&1,2,3,4,5,7,10,11,12,13,14,15,16,17,18,20,21&443\\
 L&1,2,3,4,5,6,8,9,11,16,18,20,21&503\\
 R&3,7,8,17&437\\
 L&3,8,14&408\\
 R&7,8,9&374\\
 R&2,7,8&335\\
 R&8&337\\
 R&8&327\\
 L&2&303
\end{array}
\]
In the table $L,R$ denote left and right mutation, respectively. For
each replacement subtract its column from the sum of
the approximation columns, counted with multiplicities.
On reordering the final columns as
\[
 (2,1,3,17,8,4,14,7,5,9,6,20,16,13,12,18,10,15,11,21,19),
\]
the resulting rows are those of the decomposition matrix of $A$ in signed positions
\[
 \begin{split}
 (2,1,3,6,9,26,20,-19,-5,-8,-16,-15,-10,-23,-7,-4,\\
             -13,-12,24,21,14,25,-11,-18,27,-17,22).
 \end{split}
\]
The signed weights of $A$ times four give those of $H$
modulo $7$. Compute the Hom spaces between the two-term complexes
in characteristic $7$.
To see why these rows can be used with their signs, lift the approximation
maps at each step to the current order. Their complexes
still generate by the defining triangles. The Hom
complexes are bounded and their terms are lattices over the coefficient ring.
Splitting off entries which are units in the differentials
leaves only degree $0$, since after reduction the
cohomology is concentrated there. Thus the integral
endomorphism order reduces to the algebra used
for the next step. Each simple generic constituent occurs in just one
degree over the whole tilting complex, by vanishing of
morphisms to nonzero shifts. The alternating trace on the
projective Hom complexes induces a perfect trace on the
endomorphism order, since their integral cohomology is concentrated
in degree $0$ and is a lattice there. The weights
therefore acquire exactly the indicated signs. The reduced
centre still has dimension $27$ by derived invariance.
The order determination proves $A\sim H$.

\emph{The faithful Conway block.}
For $L$ use the numbering in the ordinary and Brauer character tables of $2.C$. All entries of its
decomposition matrix are zero or one. The ordinary and
Brauer characters have conductors $1$ or $20$ and are
fixed under the action $\zeta\mapsto\zeta^7$ on roots of unity
of order prime to $7$, so the calculation can be made over
$\mathbb{Z}_7$. Indeed the residue simples descend by
triviality of the finite field Brauer group and each
local Schur index divides a projective multiplicity $1$.
The vertices $x=110,y=111$ are interchanged by duality,
with the following common rows of the decomposition matrix
\[
                    R=(145,157,160,163)
\]
and with rows $121,122$ belonging to $x,y$, respectively,
but not to the other vertex of the pair. Let $I$ be the set
of the other nineteen vertices. All other vertices and rows
are self-dual.

On $I$ there are $34$ pairs of projectives with two common rows.
The parity equations of Section~\ref{ff:orders} on these pairs
have rank $33$. The nonzero solution links all but $(91,105),(102,122)$.
There are $85$ incidences in all and $75$ on $I$. The dimension of
the centre forces the boundaries of the linked $4$-cycles to have rank $38$.
Indeed, if these boundaries have rank $h$, the formula with at most
$21$ trace equations gives $\dim\Zent(L)\ge 1+85-21-h$. As the equations
off $I$ have rank at most $19$, the nonzero solution
is forced. The $32$ linked $4$-cycles on $I$ generate its
integral cycle lattice, since a minor of order $32$ has determinant $\pm1$.
Thus this order and its adjoint are determined as in
Section~\ref{ff:orders}. More explicitly, on a projective
fixed by duality take a perfect symmetric pairing. One
of the symmetric and alternating parts of a duality is
invertible by locality, and an alternating form is excluded by
an orthogonal ordinary constituent of multiplicity $1$.
On the pair $x,y$ use the symmetric form pairing the two projectives
by evaluation and vanishing on each of them separately.
In a simple factor of the generic algebra let matrices act on
columns. For the rest of this appendix write $L_{ij}=e_i\Lambda e_j$
for the corner of the basic order $\Lambda$ mapping the space at $j$
to that at $i$, with $e_i$ the primitive idempotent at $i$.
Thus right multiplication gives an isomorphism from $L_{ij}$ to
$\Hom_\Lambda(\Lambda e_i,\Lambda e_j)$ for the left projectives.
Multiply these maps in order of application as in Section~\ref{ff:orders}.
For $i,j\in I$ with Gram matrices $B_i,B_j$ the adjoint sends $M$
to $B_j^{-1}M^{\mathrm{t}}B_i$.
Before dual bases at $x,y$ are chosen, the
basis at $y$ may be changed independently of that at $x$. The adjoint
on $I$ after fixing the forward slopes has its diagonal
factors determined up to row and vertex factors modulo
$7$ by the cycle lattice. Vertex factors act by scalars
on the residue subspaces, and row factors can be absorbed
at $y$. For $s\in R$ let $c_i$ be $0$ at the least
vertex of $I$ on $s$ and at its unlinked neighbours on $s$,
and $1$ elsewhere on $s$. Choose bases on $I$ as in
Section~\ref{ff:orders}, with these heights and with
forward slopes $1$. For the adjoint from $L_{ix}$ to $L_{yi}$
use the factor $7^{c_i}b_{is}$ on row $s$, with unit parts
given modulo $7$ in increasing order of $i$ as follows.
\[
\begin{array}{c|l}
 s & (b_{is})_i\\\hline
 145&1,2,4,1\\
 157&5,1,1,1,1,1\\
 160&1,1,2,6,1\\
 163&1,1,6,1
\end{array}
\]
To obtain these units, require the adjoint to send the line
of slope one at $i<j$ to the opposite line of slope
$-u_s/u_t$ for each linked pair on $s<t$. Thus
$b_{it}b_{js}/(b_{jt}b_{is})=-u_s/u_t$ modulo $7$.
The equations in the exponents of a generator of
$\mathbb{F}_7^\times$ are linear modulo $2$ and $3$.

Modulo these cycles the new vertices give two copies
of the space of differences on $R$, each of dimension $3$. Indeed
the incidence graph on $I$ is connected and the rows
$121,122$ have degree $1$ in the full graph. The links
with $I$ give the same subspace on
each copy by duality, and the $xy$ links have anti-diagonal
image. Adding the copies proves that the links with $I$
connect $R$. Thus omitting just the $xy$ links still gives
rank $38$. Exactly as in Section~\ref{ff:seven}, there
are no loops at $x,y$, and \eqref{ff:bound} gives zero
arrows in at least one of the two directions between them.
Indeed the products through $I$ span the linked
differences and the socle, and the argument applies~\eqref{ff:bound}
with just the pair $\{x,y\}$. The quotient by the ideal
generated by the idempotents in $I$ now has no paths of length $2$.
By Nakayama one of $L_{xy},L_{yx}$ is generated by
products through $I$ and the other is its trace dual.

Enumerate the possible orders as follows.
Use the projection inequalities and normalisation of
Section~\ref{ff:seven} for $L_{ix}$ with $i\in I$.
For each $i$ at most three coordinates do not split off.
Their residue subspace is therefore a line or a hyperplane
with all defining coefficients nonzero. Opposite spaces
are weighted annihilators there and each split coordinate
is independent in both directions. For a path $i,l,j$
let $H_{ilj}$ consist of the common rows where
$a^s_{il}+a^s_{lj}=a^s_{ij}$. Require $a^s_{il}+a^s_{lj}\ge
a^s_{ij}$ on every common row. After normalising the projections,
the products modulo $7$ are the coordinatewise products on
$H_{ilj}$, extended by zero. In
particular a single surviving coordinate must split in
the target. Suppose multiplication by a map between
vertices in $I$ leaves two coordinates. If either is
nonsplit in the target, then both must be nonsplit in each
factor and in the target. Otherwise varying a split coordinate
alone gives a pure axis, or subtracting the split axis
in the target gives the other one. Multiplying the
projection of the other factor by the two leading coefficients
of the given map must give a vector of the target
supported on these coordinates. This bounds the dimension
and, for lines, determines a ratio.
More explicitly, normalise $a^s_{ix}$ to zero at the least
$i\in I$ on each $s\in R$. The inequalities with this
vertex in each position bound the other exponents.
The projection inequalities, the conditions above on split coordinates
and connectivity on $R$ leave $1606$ lists at $x$. To bound the exponents between
$x$ and $y$, fix $s\in R$ and write $a_i=a^s_{ix}$,
$d_i=a^s_{ix}+a^s_{xi}$ and $u_i=2a_i+c_i$ for $i\in I$
incident with $s$, with $c_i$ as above. Use dual bases
at $x,y$. Then $a^s_{yi}=a_i+c_i$ by adjunction and
$a^s_{iy}=d_i-a_i-c_i$. Applying the inequalities for the three
vertices in each order gives
\[
       d_i-u_i\le a^s_{xy}\le2d_i-u_i,\qquad
       u_i-d_i\le a^s_{yx}\le u_i .
\]

First use two bounds on ranks to reduce the number of
cases in which the coefficients must be enumerated.
\begin{enumerate}
\item Write $r(S)$ for the rank of projection onto a
coordinate set $S$ of a residue subspace. On four nonsplit
coordinates the additional possibility is rank $2$, where
$r$ is given by the parallel classes of the columns of
a generator matrix. For $S\subseteq H=H_{ilj}$ the rank of the span
of the products projected onto $S$ is at most
$r_{ij}(S\cup H^c)-r_{ij}(H^c)$, since they vanish outside $H$.
It is at least the larger of the ranks of the two factors on $S$,
by multiplying with a vector nonzero there after scalar
extension. Suppose $s\in S$ and that
$S\setminus\{s\}$ can be partitioned into two sets such that each factor contains
a vector zero on the corresponding set and nonzero at $s$. The
product of these vectors on $S$ is supported on $\{s\}$.
Thus $1$ may be added to the lower bound on $S\setminus\{s\}$.
Such vectors exist precisely when adjoining $s$ to each set
increases the corresponding projection rank.
\item For arrows $i\to j$ take the dimension of the residue subspace of $L_{ij}$
modulo the sum of its subspaces supported on the
sets $H_{ilj}$ for $l\notin\{i,j\}$. This is a lower bound for the number of arrows since diagonal
radicals increase valuations. A weaker bound is obtained
by grouping these supports, taking the sum of dimensions
on their respective unions and subtracting it from the
dimension of the residue subspace. Take the maximum over
partitions of the maximal nonempty supports. Apply
\eqref{ff:bound} to each pair with positive product of
bounds and to their union. Let $c$ be the number of connected
components of the graph on the $21$ vertices with the remaining pairs
with nonzero corner as edges, and $h$ the rank of the $4$-cycles
from their links, omitting $xy$. The right side is at most
$38-h+c-1$. Indeed the space with common scalar gains
at most $38-h$ dimensions by loss of cycle equations,
and at most $c-1$ independent further scalar differences
are possible.
\end{enumerate}

There remain $254$ lists of projection exponents, with $438$
possibilities in all including the ranks, the exponents
between $x$ and $y$ and the ranks on subsets. For each
$i$ in increasing order, join the least nonsplit coordinate of
$L_{ix}$ to its other nonsplit coordinates in increasing order,
omitting edges which would complete a cycle. Connectivity
gives a tree on $R$. For a line use its generator coefficients,
for a plane on three coordinates the reciprocals of its defining
coefficients. Both transform in the same way. Make the
first coefficient $1$ for each $i$ and normalise the three
ratios on the tree to $1$ by scaling the coordinates at $x$. Consider
all nonzero residues on the remaining incidences.
In the direction generated through $I$, let $m_s$ be the minimum
of the sums of projection exponents along paths of length $2$
through $I$ on row $s$. Take the span of the product vectors after
multiplying coordinate $s$ by $7^{-m_s}$ and reducing modulo $7$.
The product lattice contains each pure axis one power
higher, by using that pure axis in the first factor of
an attaining product. This determines the lattice and
its opposite. The conditions on all products leave $292$
possibilities in each direction. To multiply, use a fixed
basis of each diagonal order. In each other corner, after
normalising the projections, lift the rows of a basis in
reduced echelon form with entries in $\{0,\ldots,6\}$ and
adjoin $7$ times the unit vectors of the nonpivot columns.
Undo the normalisation, multiply coordinatewise, express the
products in the resulting bases and reduce modulo $7$.
There are $386$ distinct multiplication tables.

To compute $\mathrm{HH}^1$, let a derivation vanish on the idempotents and
map each basis vector into the same corner. Impose the Leibniz rule
on every product of basis vectors, including those that vanish.
Subtract the dimension of the space of commutators $[z,-]$
with $z$ diagonal. These are precisely the inner derivations vanishing on the
idempotents. This normalisation is possible since the
subalgebra generated by the idempotents is separable.
The dimensions are $6,8,10$ for $306,68,12$ tables, respectively.
Only the $306$ tables for which the dimension is $6$ are needed.

For the simple $V$ of dimension $24$ at vertex $91$, the
summand in the principal block of $V^*\otimes V$ has the three distinct
self-dual constituents of dimensions $1,276,299$, once each,
by the modular character table. It is semisimple since any
simple submodule occurs also as a quotient, which cannot
kill it by the multiplicity, and the complement is self-dual
by cancellation. By tensor--Hom adjunction,
$\operatorname{Ext}^n(V,V)$ is isomorphic to the direct sum
of the extension groups over $A$ from the trivial module to
these three simple modules.
In the table for $A$ compute minimal syzygies by lifting
bases of the heads to obtain projective covers and taking
kernels. At the first three vertices the head dimensions
of the syzygies of the trivial module are all zero in
degrees $1$ to $4$. Imposing this vanishing at vertex $91$
leaves $242$ of the $306$ tables in degree $3$ and two
in degree $4$.

Order the two remaining choices so that the nonsplit part of the residue
subspace of $L_{102,x}$ has dimension $2$ in the first choice and $1$
in the second. In both, the nonsplit
coordinates are the three elements of $R$ incident with each of
$102,122,139$ and the two incident with each of $114,125$.
All other coordinates at $x$ with vertices in $I$ split.
Here are the exponents $a^s_{ix}$ in increasing order of $i$.
\[
\begin{array}{c|r|r}
 s&\text{first choice}&\text{second choice}\\\hline
145&(0,-1,-1,-1)&(0,-1,0,-1)\\
157&(0,0,0,-1,0,-1)&(0,-1,0,-1,-1,-1)\\
160&(0,-1,-1,-1,-1)&(0,-1,0,-1,0)\\
163&(0,0,0,-1)&(0,0,1,0)
\end{array}
\]
On the triples in the order $102,122,139$ the dimensions
are $(2,2,1)$ and $(1,1,2)$ respectively. The remaining
coefficients, at $(114,157),(122,157),(125,163),(139,160)$
and $(139,163)$, are $(6,2,2,3,6)$ and $(2,2,2,3,6)$.
In both cases products through $I$ generate $L_{xy}$.
In the second choice interchange vertices $110,111$
and rows $121,122$.
The following nonidentity factors $a_{is}$ give a change
of basis from the first to the second order.
\[
\begin{array}{c|rrrr}
 &145&157&160&163\\\hline
 110&2\cdot7^2&6\cdot7^2&4\cdot7^2&7\\
 111&4/7^2&6/7^2&2/7^2&1/7
\end{array}
\]
In the corner $i,j$ multiply coordinate $s$ by
$a_{js}/a_{is}$. The valuation differences give the second
projection exponents, and row reduction after scaling by
the unit parts gives the second residue subspaces on
every pair. The diagonal orders agree since the exchanged
weights are equal. The change of basis therefore gives an isomorphism of orders.

Starting with $A$, use the following six steps. A bar
denotes the complement in the $21$ positions.
\[
\begin{array}{c|l|r}
&\text{replaced positions}&\text{dimension}\\\hline
 R&\overline{7,8,16,19,20}&431\\
 L&7&508\\
 L&6&532\\
 L&6&501\\
 L&10,19&449\\
 R&\overline{10,16,17,18,19}&367
\end{array}
\]
The result is the opposite of the basic algebra of $L$.
More precisely, for the first choice above the vertices of $L$
in increasing order correspond to the positions after these mutations
\[
       2,1,3,5,7,4,17,6,9,14,8,10,20,12,19,18,11,16,15,13,21 .
\]
The isomorphism can be found as follows. The same
calculation is used below. Take as source the opposite of the basic
algebra of $L$ and as target the algebra obtained by the six
mutations. Both multiplication tables have
coefficients in $\mathbb{F}_7$, so work over this field. In either algebra $T$,
write $J=J(T)$ and choose a lift of a basis of each
$e_i(J/J^2)e_j$. The nonzero spaces have dimension $1$.
There are $64$ arrows, with the same ends under the
indicated permutation. Let $U$ be the ideal generated by
the $e_iJ^2e_j$ for these ordered pairs. Multiplying these
spaces on both sides by a basis of $T$ and taking the span
gives $\dim U=115$ and $U^2=0$.

With this correspondence of idempotents, in $T/U$ the image of an arrow must be a nonzero scalar
times the corresponding arrow. Starting with the idempotents,
extend paths on the right by one arrow, adjoining a path to
the basis if it increases the rank in its corner. This gives
$252$ paths independent in both quotients. Express every
extension of a basis path by one arrow in this basis in each
quotient. If the coefficients at a path $q$ in the expansions
of $w$ are $c_q,d_q$, respectively, then require
\[
                    c_q\lambda(q)=d_q\lambda(w),
\]
where $\lambda(w)$ is the product of the arrow scalars
along $w$. The supports agree. Writing each scalar as a power
of $3$ gives linear equations of rank $43$ both modulo $2$
and modulo $3$. Conjugation by a diagonal unit
allows the scalars on a spanning tree to be set equal to $1$.
This gives another $20$ independent
equations in each case. This leaves six choices.

For a given choice add to each arrow image an unknown element
of $e_iJ^2e_j$ at its new ends. Repeat the path calculation
in the whole algebras, requiring every relation obtained by
extending a basis path in the source to vanish in the target.
These equations are linear in the new coefficients since
$U^2=0$. For at least one choice row reduction gives a solution. The images of the
$367$ basis paths have rank $367$ and all $7361$ composable
products agree. The other products are zero by the idempotents.
Inversion in the group fixes the faithful block by duality,
so $A\sim L$.

\emph{The decomposition matrix for $B$.}
The calculation is included since using an undetermined
entry in this matrix could change the order.
Take the ordinary characters of block $4$ in table order
and number the rows of the decomposition matrix by their positions in
the ordinary character table of $\mathbb{B}$. Write $\chi_i^\circ$ for
restriction of the $i$th character to $7$-regular elements. Row reduction of the restrictions
gives rank $21$. The rows
\[
   7,9,11,12,31,32,33,38,43,64,67,69,74,76,90,92,94,96,105,107,117
\]
are independent and all other rows are integral linear combinations
of them. Thus there are $21$ simple modules by surjectivity of the
decomposition map as in Appendix~\ref{app:ordinary}. Write a projective
character as a vector of $27$ nonnegative integers in the basis of ordinary irreducible characters.
The following two sets of vectors suffice.
\begin{enumerate}
\item For each class fusion into $\mathbb{B}$ in the GAP Character
Table Library~\cite{CTblLib} from a group of smaller order, with only the
identity mapping to the identity, induce the projective characters from the
decomposition matrix at $7$ if it is available and the
characters of defect $0$ otherwise. Also take the products
of characters of defect $0$ of $\mathbb{B}$ with arbitrary
ordinary irreducibles. In each case project onto $B$.
\item For the same fusions induce the irreducible Brauer characters
when the modular table is available, writing them on the $7$-regular
classes as integral combinations of ordinary characters. Otherwise
use the restrictions of the ordinary irreducible characters to
the $7$-regular classes. Project onto $B$ and
express the restriction on the $21$ independent rows above,
extending the coefficient vector $s$ by zero at the six
other positions. The choice of integral combination does not affect this vector.
There are $1998$ distinct nonzero vectors $s$ with all
entries of absolute value less than $10^5$. Use these.
For a projective character $v$, the scalar product $s\cdot v$
is a sum of composition multiplicities with nonnegative
integral coefficients, hence is nonnegative.
\end{enumerate}
Augment the first set by inducing linear characters along
one or two subgroup inclusions in CTblLib. Take linear characters
of the smallest subgroup which are trivial on every element of
order $7$. Project each induced character onto $B$ and take
those projections which vanish on the unique class of order $7$.
These projections are projective characters. Indeed the linear
characters are trivial on Sylow $7$-subgroups, since these have
exponent dividing $7$. Induction and projection onto a block
preserve $7$-permutation lattices. On a subgroup of order $7$ the character
value counts trivial summands, so the Brauer quotient
vanishes. Every nontrivial vertex would contain a
subgroup of that order. This gives $14679$ distinct
nonzero projective characters, counting both constructions
together. In a chain of two inclusions the same conditions
on orders and kernels apply to each class fusion.

For $0\le j\le14$ the projectives vanishing on the first
$j$ rows have rank $21-j$ already modulo $1009$, and
for $j<14$ some such vector has entry $1$ in the next row.
Hence among the indecomposable projectives exactly
one first occurs at each of these fourteen rows and it
occurs with multiplicity $1$. Indeed, the successive
losses must be at least $1$ and at least seven projectives
are left at the end. Suppose that $s$ represents
a simple module and $w$ is the character of its projective
cover. For every projective character $v$ with $a=s\cdot v>0$,
\[
            0\le aw\le v,\qquad
            0\le as'\cdot w\le s'\cdot v
\]
for each vector $s'$ in the second set. Also $w$ vanishes as a
character on all singular elements.
Here $\chi_7^\circ$ is irreducible. Taking the entrywise minimum of
$\lfloor v/a\rfloor$ for this simple gives ones on
\[
                 7,9,32,33,90,91,92,94,105,112,126,135
\]
and zeros elsewhere. Of the $2^{11}$ choices with
entry $1$ at $7$, the eleven vanishing on the singular
classes all have entry $1$ at $9$ and $0$ at $11,12$.
A projective character with $v_9>v_7$ and $v_{11}=v_{12}=0$
shows that the second cover has zero entries at $11,12$.
Another with $v_{11}=1$ and $v_{12}=0$ shows that the third cover
has zero entry at $12$. Thus the first four simples have Brauer
characters $\chi_7^\circ,\chi_9^\circ-\chi_7^\circ,\chi_{11}^\circ,\chi_{12}^\circ$.
For each of the four covers $w$ require pairing $1$ with
the corresponding simple and $0$ with the other three.
The bounds above leave $11,6,8,1$ possibilities, respectively.
Use the second bound only for $v$ with all entries
less than $10^6$. In addition,
for projective characters $v$ with $\prod_h(v_h+1)\le250000$ enumerate
$0\le w\le v$ subject to vanishing on the singular classes and
$0\le s'\cdot w\le s'\cdot v$. In six cases only $0,v$
remain, proving indecomposability.

Among the projective characters vanishing on the first fourteen rows
select seven independent ones in order of increasing
sum of entries, breaking ties lexicographically. Their
sums are $3,4,4,4,8,14,28$. Each of the remaining columns
must occur in at least one of the seven vectors. Enumerating
their subvectors under the same conditions gives $72$ nonzero
possibilities, including four columns already determined.
Discard nonprimitive vectors, since each column pairs
to one with an integral combination of ordinary characters restricting
to the corresponding irreducible Brauer character. From the $61$
additional vectors choose three, requiring the seven to
be independent and all the projective characters vanishing on the first
fourteen rows to be nonnegative integral combinations.
Six bases remain. Independence can throughout be
required modulo $1009$, since the vectors in the respective
subspaces have full rank there and are integral combinations
of the actual columns. Coordinates are computed over the
rationals by inverting a nonsingular minor and checking the
integer identities for its inverse.

Adjoin the first fourteen columns in reverse order.
At the row under consideration let $v$ be a projective character
with entry $1$ in this row and $0$ in every earlier row, minimising
first its largest entry, then its sum and finally the vector in lexicographic order.
Write $Q$ for the matrix of the later
columns. The new column has the form $v-Qc$ with $c\ge0$
integral. For each projective character $w$ vanishing in the
earlier rows, let $a$ be its entry in this row. Require $w-av=Qb$
with $b$ integral and $b+ac\ge0$.
Starting with these coordinatewise lower bounds,
increase the entries of $c$ until nonnegativity of
$v-Qc$ or one of its pairings with the given modules fails. Once an inequality fails,
it continues to fail on further increasing the entries along any possible solution. Impose also
the columns already determined and the first four lists of projective covers. The successive
numbers of matrices are
\[
              654,210,15,8,4,16,24,20,16,4,4,16,64,320.
\]

\emph{The centre and the adjoint for $B$.}
Number the projectives from one, taking first the fourteen columns
in order of their first nonzero entry.
For the last seven take the four known columns in lexicographic
order followed by the remaining three in lexicographic order.
In each case the minor on the rows corresponding to the $21$ independent
restrictions above is unimodular. Since all ordinary characters of the
block are rational,
all simples are self-dual. Each row and each column
contains a one and the ordinary indicators are $+1$.
Thus the same argument as for $L$ gives split orders and
symmetric forms on all indecomposable projectives. Denote
the basic order by $\Lambda$, its reduction by $\bar\Lambda$
and its adjoint by $*$. As for $L$, matrices act on columns.
Write $d_{ih}$ for the ordinary
multiplicities and $a_{ih}$ for the determinant valuations
of the symmetric multiplicity forms modulo $2$.

For $i\ne j$, the adjoint maps $e_i\Lambda e_j$ isomorphically
onto its trace dual. Consequently
\[
                 \sum_h(d_{ih}a_{jh}+d_{jh}a_{ih})=0\bmod2.
\]
Indeed before the change by the adjoint forms the two
covolume exponents sum to twice the dimension, by trace
duality with weights $u_h/49$. On a row shared with
multiplicities $1$ and $1$, set $g_{ijh}=2-m_{ijh}-m_{jih}$,
where $m_{ijh}$ denotes the projected exponent. As before
$g_{ijh}\in\{0,1\}$ and the adjoint gives
$g_{ijh}\equiv a_{ih}+a_{jh}\bmod2$. Zero means this
axis splits off.

Take scalar variables $t_{ih}$ at the incidences.
The tuples $7t_{ih}I_{d_{ih}}$ belong to the local
diagonal order precisely when
\[
                     \sum_h u_hd_{ih}t_{ih}=0\bmod7 .
\]
Indeed, in each multiplicity space choose a full lattice invariant
under the diagonal order. Every composition factor of its
reduction is the unique simple module of this order.
The trace of any element is therefore
$d_{ih}$ times the same residue scalar modulo $7$.
Apply trace duality. Each pure scalar $49I_{d_{ih}}$
reduces to a socle element because it pairs to zero with the
radical. It is nonzero on reduction since $7I_{d_{ih}}$ fails
the trace criterion. Here $d_{ih}$ is $1$ or $2$.

For every pair $i,j$ require $t_{ih}-t_{jh}$ to be
constant modulo $7$ across its common coordinates after removing
the axes known to split. The reductions are then central.
Indeed, subtract $7$ times a lift of the common difference
on the entire corner. On a split axis the remaining multiple
of $7$ maps the lattice into $7$ times itself. Elsewhere
the remaining differences are divisible by $49$, and the
pure scalars $49I_{d_{ih}}$ kill off-diagonal maps on
reduction since they lie in the socle.
If a tuple reduces into the socle, then subtract
suitable pure scalars of this kind at each vertex and
divide by $7$. The result belongs to the local order,
so $t_{ih}$ is then constant in $h$ at each vertex.
Thus at most $21$ dimensions are lost modulo the socle.
The tuples act as zero on the reductions of the invariant lattices
above, so they belong to the radical.
Let $\rho$ be the rank over $\mathbb{F}_7$ of the trace
and difference equations on the $t_{ih}$. Including the
identity and the $21$ socle lines gives the necessary bound
\[
     1+\#\{(i,h):d_{ih}>0\}-\rho\le27.
\]
Enumerate the image of the binary system on the
$g_{ijh}$. In $64$ cases only the zero vector occurs,
and fails. In $254$ both possibilities fail. Two matrices
survive, in each case with a unique nonzero vector.
Denote these matrices by $D_1$ and $D_2$, respectively, according as
column $X=7$ has a repeated constituent or has all its entries in $\{0,1\}$.
The following are the supports of the columns of $D_2$, with
multiplicities $1$. The columns outside $X$ are the same in $D_1$.
\[
\begin{array}{r|l@{\qquad}r|l}
1&7,9,90,91&12&69,74,105,112\\
2&9,43,74,90&13&74,90,112,115\\
3&11,31,69,96,112&14&76,94,117\\
4&12,32,38,76,94&15&117,119,126,135\\
5&31,64,67,96&16&105,112,126,135\\
6&32,33,92,94&17&92,105,126\\
7&33,94,117,119&18&90,91,107,115\\
8&38,64,76&19&107,115,119,135\\
9&43,69,74&20&96,112,115,135\\
10&64,76,96,117,135&21&92,94,117,126\\
11&67,91,96,115&&
\end{array}
\]

\emph{Exclusion of the repeated multiplicities.}
In $D_1$ only $X$ has repetitions. Its character is
\[
          \chi_{33}+\chi_{92}+2\chi_{94}+2\chi_{117}
                    +\chi_{119}+\chi_{126}.
\]
Here are all intersections with $X$. Subscripts are
the values of $g$, with a star where the multiplicity in $X$ is $2$.
\[
\begin{array}{c|l@{\qquad}c|l}
4&94_* &6&33_1,92_1,94_*\\
10&117_* &14&94_*,117_*\\
15&117_*,119_1,126_1 &16&126_0\\
17&92_1,126_1 &19&119_0\\
21&92_0,94_*,117_*,126_0&&
\end{array}
\]
On rows $94,117$ the binary equations with the known
$g$ force $a_{Xh}=0$. At the other vertices choose bases so that
the valuations $s_{jh}$ of the one-dimensional forms belong to
$\{0,1\}$, taking the reference vertices $4,10$ on the two
rows respectively to have valuation $0$. One can
rescale a row form, without changing its adjoint, to
make this choice. The vertices with odd valuation are $6,14$ on $94$
and $14,15$ on $117$. The valuation at vertex $21$ is even on both rows.
Each vertex with odd valuation is linked to its reference vertex and
to $21$ on the indicated row.

For $j\ne X$ let $L_j=e_X\Lambda e_j$. For each coordinate the pure lattice,
that is, the intersection of $L_j$ with that coordinate space,
contains seven times the projection of $L_j$.
Indeed the intersection table gives a row at $X$ outside
each common support. In the diagonal trace criterion at $X$,
use this row to cancel the contribution of a chosen common
row, taking zero coefficients elsewhere.
On either plane write the projection as $7\Gamma_j$
and set $P=\Gamma_j$ at its reference vertex. With
$\vee$ denoting duality for the binary form, the pure
lattice is
\[
7\cdot7^{s_{jh}}\Gamma_j^\vee .
\]
Indeed, for the Gram matrix $B_{Xh}$ on the plane the adjoint sends a
column $v$ to $7^{-s_{jh}}v^{\mathrm{t}}B_{Xh}$ up to a unit. Trace duality
with weights $u_h/49$ exchanges pure lattices and projections.
At either reference vertex only this
plane occurs in the intersection, so $P^\vee=P$.
The length of the quotient of the projection by the pure
lattice is even. Indeed, if $Q_j$ is a basis matrix of $\Gamma_j$
in the coordinates of $B_{Xh}$, this length is
$2s_{jh}-2v_7(\det Q_j)-v_7(\det B_{Xh})$.
Since the quotient is killed by $7$, it is either zero or
the whole plane modulo $7$.

At $6$ or $15$, after factoring out all pure lattices,
the residue space for a nonzero quotient plane is the
graph of an isomorphism from the plane to the two scalar coordinates. Indeed the space projects onto
the plane and maps injectively to the two scalars.
If the quotient is zero, then the two scalar coordinates give
a line with both projections nonzero. At $14,21$ the two quotients are both zero or both nonzero,
since after removal of split scalars the residue space
maps bijectively to each of the two projection quotients.
Recompute the centre bound, omitting the planes with zero quotient
from the difference equations. The lower bounds, with
$1$ denoting a nonzero quotient, are
\[
\begin{array}{cc|rrrr}
    &&\multicolumn{4}{c}{(14,21)}\\
 6&15&00&01&10&11\\\hline
 0&0&29&28&28&28\\
 0&1&28&27&27&27\\
 1&0&28&27&27&27\\
 1&1&27&27&27&27
\end{array}
\]
Thus the quotient is nonzero at $6$ or $15$.

For two vertices $i,j$ other than $X$ with $g_{ijh}=1$, the projection exponent in $e_i\Lambda e_j$ is
$(1+s_{jh}-s_{ih})/2$. For $j$ of odd valuation and the reference vertex $i$ on
this row, the projection of $e_j\Lambda e_i$ thus has exponent $0$.
The inclusion $L_j(e_j\Lambda e_i)\subseteq L_i$ gives
$\Gamma_j\subseteq P$. If the quotient is nonzero, then
$7\Gamma_j^\vee=7\Gamma_j$, so $\Gamma_j=P$ by duality.
Otherwise $\Gamma_j=7\Gamma_j^\vee$, a sublattice of
index $7$ containing $7P$.

If the quotients at $21$ are nonzero, then choose $j=6$ or $15$
with nonzero quotient and compose with $e_j\Lambda e_{21}$.
Its projection for $h=94$ or $117$, respectively, is $\mathbb{Z}_7$,
and the only other possible component is a scalar
on $92$ or $126$, split at $21$. Subtraction leaves
$P\subseteq7\Gamma_{21}$ on this plane, after removing
the common factor $7$. But $\Gamma_{21}^\vee
=7\Gamma_{21}$ gives determinant valuation $1$ for
$7\Gamma_{21}$ relative to $P$, a contradiction.
The bound now requires nonzero quotients at two or more of $6,14,15$.
For each plane some vertex with odd valuation has nonzero quotient. Composition
into $21$ gives $P\subseteq\Gamma_{21}$ and purity gives
$\Gamma_{21}^\vee=\Gamma_{21}$, hence $\Gamma_{21}=P$.

Let $M$ be the maximal order at $X$ using these two
lattices $P$ and the scalar orders. Set $f=1-e_X$ and
$I=e_X\Lambda f\Lambda e_X$. Its trace dual consists
of the endomorphisms preserving the $L_j$ for all $j\ne X$. Indeed, pairing
with $L_j(e_j\Lambda e_X)$ is integral exactly when the
endomorphism takes $L_j$ into itself, by trace duality on
opposite corners. Thus the dual contains $7M$, since on
planes with nonzero quotient the image of a projection lies
in its pure lattice, and the lattices at odd valuations with
zero quotient are between $7P$ and $P$. Each trace weight
has valuation $-2$, so the trace dual of $7M$ is $7M$.
Hence $I\subseteq7M$.

The claim is that $e_X\Lambda e_X=e_X\Zent(\Lambda)+I$.
In the residue algebra with radical $J$, consider the
local quotient at $X$ by the maps through $f$. If the
image of the radical of the centre does not span the radical
of this quotient modulo its square, then choose a nonzero linear
functional on that space vanishing on the image.
Extended by zero on the other corners and the identity
at $X$, it gives a derivation into the socle line at
$X$, since it kills products of radical elements.
It kills the centre but is not inner, as its values
include an element of nonzero symmetrising trace.
This contradicts faithfulness. Generation follows by
nilpotence. Every central element lifts, since the block
centre is spanned by projections of class sums and passage
to a basic algebra preserves the centre. Nakayama's lemma
now gives the asserted integral equality. Central elements
act by scalar tuples of common residue, so the diagonal
radical at $X$ is contained in $7M$.

Give an entry in row $h$ of $e_i\Lambda e_j$ weight
$2v_7+s_{ih}-s_{jh}$, taking $s_{Xh}=0$ on the planes
in the bases of $P$ and the normalised form valuations
on the scalar axes. The adjoint preserves the filtration.
The projection bounds give weight at least $1$ on
off-diagonal entries, and diagonal radical entries
have weight at least $2$. Let $F^2$ be the image of the
part of weight at least $2$. Then $J^2\subseteq F^2$.
At $j=6,14,15$ the space
\[
               V_j=e_XJe_j/e_X F^2 e_j
\]
has dimension $2$. When the quotient is nonzero take the residue
plane, with all linked coordinates determined. For a zero quotient at
$6$ or $15$ take one linked scalar line and one line from the lattice
of index $7$. For zero quotients at $14$ take two such lattice lines. Reduction does not
kill coefficients of weight $1$.

Choose an arbitrary alternating form $b_j$ on each
$V_j$. Set $\beta(u,v)=b_j(\bar u,\overline{v^*})$
on $e_XJe_j\times e_jJe_X$, use its negative transpose
on the reverse pair and zero elsewhere. As in the proof
of~\eqref{ff:bound} this defines a derivation by
$\tau(\partial(u)v)=\beta(u,v)$ for the symmetrising
trace $\tau$. It kills the centre and hence is inner,
say $[z,-]$ for diagonal $z$. For $u,v\in e_XJe_j$,
interchanging $u,v$ in $\tau([z,u]v^*)$ replaces $z$
by $z^*$ by trace invariance and cyclicity. Thus $(z-z^*)/2$ gives
the same alternating forms. On the diagonal corners at $i\ne X$
the adjoint is the identity. On the diagonal corner at $X$ the
space of $z$ satisfying $z^*=-z$ has dimension $2$ over the
fraction field, one from each symmetric form in dimension $2$.
This dimension is preserved by reduction since $2$ is invertible.
It therefore cannot account for all the forms, since the space of
triples $(b_6,b_{14},b_{15})$ has dimension $3$. This excludes $D_1$.

\emph{The last five mutations.}
The entries of $D_2$ are all $0$ or $1$. Every off-diagonal
corner has either zero or two linked coordinates besides
its split coordinates. On a common row the projection
exponent is $(2-g_{ijh}+s_{jh}-s_{ih})/2$ after choosing
valuations of the one-dimensional forms in $\{0,1\}$. The
boundaries of the $36$ linked $4$-cycles are independent modulo
$2$ and modulo $3$, so changing the bases at the incidences
can make all slopes for $i<j$ equal to $1$ over $\mathbb{F}_7$
itself. Thus coordinatewise multiplication
and reduction determine the order and its $303$-dimensional
residue algebra.

Start with a basic algebra of $L$ in the bases for the first choice
above, using the numbering in the Brauer character table of $2.C$.
Mutate the left projectives. The middle column gives the
positions of the projectives that remain unchanged.
\[
\begin{array}{c|l|r}
 &\text{unchanged positions}&\text{dimension}\\\hline
 R&104,125,137&387\\
 R&110,111,139&352\\
 R&111,139&404\\
 L&111&294\\
 L&122&303
\end{array}
\]
At each step let $S$ be the current algebra and $T$ the resulting
tilting complex of left $S$-modules. The approximation triangles
give generation, and the Hom calculations give vanishing in both
possible nonzero degrees. Equivalently, on right projectives the
five steps are $L,L,L,R,R$. Indeed, on bounded complexes of projectives
the duality $(-)^\vee=\Hom_S(-,S)$ takes $Se_i$ to $e_iS$ and minimal right
approximations to minimal left approximations. Reversing the
approximation triangle takes the cone shifted by $-1$ to the cone
of the dual map, and conversely. With endomorphisms composed as
functions, this duality gives the following isomorphism preserving the vertices
\[
 \End_{\Kb(S\text{-}\proj)}(T)^{\op}
 \ \simeq\ \End_{\Kb(S^{\op}\text{-}\proj)}(T^\vee).
\]
From the basic algebra of $B$ to the algebra obtained after these
five steps the correspondence of vertices, in column order, is
\[
\begin{split}
(&92,95,91,94,96,98,102,99,104,124,109,114,105,122,\\
 &125,111,139,112,138,137,110).
\end{split}
\]
Use the same path calculation as after the six mutations.
There are $72$ distinct ordered pairs giving one arrow each,
$\dim U=93$ and $U^2=0$. The quotients have dimension $210$.
The equations for the arrow scalars have rank $51$ modulo
$2$ and $3$, increasing to $71$ on fixing the tree. Of the
six choices at least one gives a consistent linear system
for the terms in $J^2$. The resulting map has rank $303$
in dimension $303$ and all $4613$ composable products agree.
Thus $B\sim L$.

This proves the derived equivalences with the respective Brauer
correspondents. The outer automorphism groups of
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/Co1/}{$C$} and
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/B/}{$\mathbb{B}$}
are trivial by Lyons~\cite[Theorem~1.1 and Table~1]{Lyons}, hence so are those of the perfect double covers.
For the group itself as extension, both maps on the quotients
of the centres are the identity on $k$. Corollary~\ref{cor:hall}
therefore gives \eqref{eq:brauercompat} for $A,L,B$.
For the block inflated from $B$ to $2.\mathbb{B}$, the
inverse image of $D$ has a unique Sylow $7$-subgroup.
Hence its normaliser is the inverse image of the normaliser
of $D$. For the central involution $z$ the idempotent
$(1+z)/2$ gives isomorphisms from the corresponding summands of the group
algebra and of the normaliser algebra to the algebras of the
quotients. These isomorphisms commute with the Brauer map,
since each element of $D$ has a unique lift of order prime to $2$
and hence centralising $D$ is equivalent to centralising its
lifted Sylow subgroup. Lemma~\ref{lem:change}
with $A_0=2.\mathbb{B}$ now gives the same conclusion.

\clearpage\section{\texorpdfstring{Stable equivalences at $p=7$ and $p=11$}{Stable equivalences at p=7 and p=11}}\label{app:stable}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\definecolor{ink}{HTML}{15384D}
\definecolor{src}{HTML}{08615C}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\RHom\relax\newcommand{\RHom}{\mathbf{R}\!\operatorname{Hom}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\add\relax\newcommand{\add}{\operatorname{add}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\thick\relax\newcommand{\thick}{\operatorname{thick}}
\let\perf\relax\newcommand{\perf}{\operatorname{per}}
\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\sg\relax\newcommand{\sg}{\mathrm{sg}}
\let\mods\relax\newcommand{\mods}{\operatorname{mod}}
\let\Db\relax\newcommand{\Db}{D^{\mathrm{b}}}
\let\ld\relax\newcommand{\ld}{\mathbin{\otimes^{\mathbf{L}}}}
\let\ealg\relax\newcommand{\ealg}{A_e}
\let\falg\relax\newcommand{\falg}{B_f}
\let\rr\relax\newcommand{\rr}{\mathcal{R}}
\let\kk\relax\newcommand{\kk}{\mathcal{K}}
\let\ttt\relax\newcommand{\ttt}{\mathcal{T}}
\let\lt\relax\newcommand{\lt}[1]{\textup{(#1)}}
\let\ma\relax\newcommand{\ma}[1]{\mathtt{#1}}
\newtheorem*{Appstabletheorem}{Theorem}
\newtheorem{Appstablelemma}{Lemma}
\newtheorem{Appstableprop}[Appstablelemma]{Proposition}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\let\Res\relax\newcommand{\Res}{\operatorname{Res}}
\let\Ind\relax\newcommand{\Ind}{\operatorname{Ind}}
\let\Aut\relax\newcommand{\Aut}{\operatorname{Aut}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\M\relax\newcommand{\M}{\mathbb{M}}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
\let\T\relax\newcommand{\T}{\widehat{\mathrm{H}}}

Let $k$ be an algebraically closed field of characteristic $p$.
Work with right modules of finite dimension over $k$. Write $P\in\operatorname{Syl}_p(G)$, $N=\Norm_G(P)$ and
$A=bkG$ for the principal block. Use cochains, with
$[1]=\Omega^{-1}$ in the stable category. Let $D=\Hom_k(-,k)$,
write $\Delta Q=\{(q,q):q\in Q\}$ and denote Tate cohomology by $\T^j$.

\begin{Appstabletheorem}
Let $(G,p)$ be $(\M,11)$, $(\Th,7)$ or $(F_4(2){:}2,7)$
and let $Q\le P$ have order $p$. For $p=7$ suppose that $P$ lies in
the common subgroup ${}^3D_4(2){:}3$ of
$\Th$ and $F_4(2){:}2$ and that $|\Cent_{{}^3D_4(2){:}3}(Q)|=1176$.
Then there is a complex of $A$-$kN$-bimodules in degrees
$-1,0$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Its terms are summands of permutation bimodules, projective
on each side. The term in degree $0$ induces restriction. The term in
degree $-1$ is a summand of a sum of copies of $k[(G\times N)/\Delta Q]$.
The differential is the restriction of a map induced from a
homomorphism of $\Norm_{G\times N}(\Delta Q)$-modules
whose source is projective over $\Norm_{G\times N}(\Delta Q)/\Delta Q$.
\item For the complex and its dual the cones of both adjunction maps
are homotopy equivalent to bounded complexes of projective bimodules. The resulting
stable equivalence of Morita type fixes the trivial module.
\item At $p=11$, for every right $A$-module $X$ and every
$j\in\mathbb{Z}$, tensoring $X$ with the complex and applying
$\T^j(Q,-)$ termwise gives the complex (6) of $k[\Norm_N(Q)/Q]$-modules.
\item At $p=7$ the local maps for the two groups can be chosen equal.
For every right $A$-module $X$ with $\dim_k\T^0(Q,X)<5$,
tensoring $X$ with the term in degree $-1$ gives a projective
$kN$-module.
\end{enumerate}
\end{Appstabletheorem}

For the bound at $7$ see Section~\ref{ap:stable:seven}.
This appendix gives a direct proof of the stable equivalence in Rouquier's theorem~\cite[Theorem~6.3]{Rouq01}
for these groups.
The proof uses Brauer's third main theorem and the group structures
and characters described below. First construct a Rickard
equivalence for blocks with cyclic defect groups and then use it to
obtain the stable equivalence. The proof makes no claim that the images
of the objects determine a unique stable equivalence.

\paragraph{Centralisers and normalisers.}
In each case $P=C_p^2$, $\Cent_G(P)=P$, $N=P:E$ with $E$ faithful,
transitive on $P-\{1\}$. Fix a line $Q\le P$, let $e=(p-1)/2$
and write $C=\Cent_G(Q)$, $C'=\Cent_N(Q)$. Then
\[
 C=Q\times H,\qquad P=Q\times Y,\qquad C'=Q\times J,\qquad
 J=\Norm_H(Y)=Y:C_e .
\]
\[
\begin{array}{c|c|c|c}
p&G&E&H\\\midrule
11&\M&C_5\times\mathrm{SL}_2(5)&M_{12}\\
7&\Th,\ F_4(2){:}2&C_3\times 2\mathfrak{S}_4&\mathrm{PSL}_2(7)
\end{array}
\]
Here $H=C^{\mathrm{der}}$ and $Y=P\cap H$.

For the Monster see An and Wilson~\cite[Proposition~4.1, Table~1, $p=11$]{AW10}.
For $p=7$ take $Q$ in the factor $7{:}3$
of $(7{:}3\times \mathrm{L}_2(7)){:}2$ in ${}^3D_4(2){:}3$.
The order $1176$ of its centraliser there and in each full group
gives $C=Q\times\mathrm{L}_2(7)$. In the common subgroup the
two classes of elements of order $7$ have centralisers of orders
$1176$ and $147$. Thus any pair $Q\le P$ in the theorem at $7$
is conjugate there to one of this form, by Sylow conjugacy in the
centraliser after conjugating a generator of $Q$.
For the inclusions and the
isomorphism between the two Sylow normalisers over the Sylow normaliser
in ${}^3D_4(2){:}3$, see the calculation of $N$ and $N_0$ in
Appendix~\ref{app:th}. In CTblLib~\cite{CTblLib} the subgroup
$7^2{:}(3\times 2\mathfrak{S}_4)$ is maximal subgroup $11$ of $\Th$ and $10$ of
$F_4(2){:}2$. It normalises its Sylow $7$-subgroup and its order equals
$|N|$ by the following count. In each case $G$ has a
single class of elements of order $p$ and no element of order
$p^2$. Since $P$ is abelian, if $x,y\in P$ and $x^g=y$,
then $P^g$ and $P$ are Sylow subgroups of $\Cent_G(y)$. Multiplying
$g$ by a suitable element of $\Cent_G(y)$ therefore gives an
element of $N$ taking $x$ to $y$. In each $H$ there are two classes
of elements of order $p$, with centraliser $Y$ for a generator
of $Y$. Hence $\Cent_G(P)=P$ and $|J:Y|=(p-1)/2$. Since $\Cent_N(Q)=\Norm_C(P)=Q\times J$,
the orbit of a generator of $Q$ gives $|N:P|=(p^2-1)(p-1)/2$,
namely $600$ and $144$.

\par
\subsection{Restriction from $H$ to $J$}

Both $kN$ and $kJ$ are blocks. Indeed let $R$ be an abelian
$p$-group and $D'$ a $p'$-group acting faithfully on $R$.
For a central element $\sum_{d\in D'} a_d d$ of $k[R\rtimes D']$
with $a_d\in kR$ one has $a_d(r-drd^{-1})=0$ for every $r\in R$.
If $d\ne1$, some such difference is nonzero, so $a_d$ is not a
unit and belongs to the augmentation ideal of $kR$. Modulo the
nilpotent ideal generated by this ideal in $k[R\rtimes D']$,
central elements are therefore scalars, as required.

The complement $E$ contains all $p-1$ scalars. Indeed in each
case $|\Zent(E)|=p-1$, and $E$ acts absolutely irreducibly. Reducibility
over $\mathbb{F}_p$ is excluded by transitivity. Splitting
into two characters over its algebraic closure is excluded by
noncommutativity and faithfulness. Write $S$ for the scalars and
$E_Q$ for the line stabiliser. Then
\[
 E_Q=C_e\times S,\quad L=\Norm_G(Q)=C\rtimes S,\quad
 L'=\Norm_N(Q)=C'\rtimes S .
\]
Indeed $\Cent_E(Q)$ has order $e$, meets $S$ trivially, and lies
in $J$ since its projection to $Q$ is trivial. Use this group
as the complement $C_e$ in $J$. The scalars induce all automorphisms
of $Q$ and normalise $H,Y,J$.
Use right conjugation on generators. Write $\alpha,\beta$ for
the $E_Q$-characters on $Q,Y$, respectively, and
$\kappa=\beta|_{C_e}$. Thus $\alpha^e=\beta^e$.

\paragraph{Blocks with cyclic defect groups.}
Let $A_0$ be the principal block of $kH$ and $B_0=kJ$. The Brauer
tree of $A_0$ is a path. Number the simple right $A_0$-modules $V_i$,
$0\le i<e$, with $V_0=k$ at one end. The table lists the degrees of
the ordinary characters in order along the path, with the
two characters at the exceptional vertex last. Take $d_i$ to
be the least positive residue of $\dim V_i$ modulo $p$.
\[
\begin{array}{c|l|l|l}
p&\text{ordinary character degrees}&\dim V_i&d_i\\\midrule
11&1,54,144,120,45,(16,16)&1,53,91,29,16&1,9,3,7,5\\
7&1,6,8,(3,3)&1,5,3&1,5,3
\end{array}
\]
For a direct check in the decomposition matrices in CTblLib,
take the indices of the ordinary irreducible characters and
irreducible Brauer characters respectively
$(1,7,14,13,6,4,5)$, $(1,6,11,5,4)$ for
$M_{12}$ at $11$ and $(1,4,6,2,3)$, $(1,3,2)$
for $\mathrm{L}_3(2)$ at $7$. The supports in these orders are
$\{1\},\{1,2\},\ldots,\{e-1,e\},\{e\},\{e\}$, all with
coefficient $1$.
For the Brauer tree of $M_{12}$ see Appendix~\ref{app:mfirst}.
In particular the simple modules corresponding to the edges are self-dual
and invariant under $S$, already by distinct degrees in the block.

For $a\in\mathbb{Z}/e$ and $1\le d\le p$, write $U(a,d)$ for the uniserial $kJ$-module of length $d$
with successive factors $\kappa^a,\ldots,\kappa^{a+d-1}$
from the top. For a generator $h$ of $Y$ take
\[
 y=\sum_{m=1}^{p-1}(-1)^{m-1}(h-1)^m/m.
\]
Then $y^p=0$ and $g^{-1}yg=\beta(g)y$ for $g\in E_Q$,
by the logarithm identity modulo $(h-1)^p$. Thus right multiplication
by $y$ multiplies weights by $\beta$. The $U(a,d)$ are all the
indecomposable $kJ$-modules, with the projectives precisely those of
length $p$. The same description holds for $J\rtimes S$ with
$E_Q$-weights. Indeed for each $d$ choose weight vectors lifting a
basis of $\ker y^d/(\ker y^{d-1}+(\ker y^{d+1})y)$ in $\ker y^d$,
using semisimplicity. Their successive images under $y$, up to the
last nonzero image, form a Jordan basis.

There is just one nonprojective summand $G_i$ of $V_i|_J$.
By the Mackey formula, induction from $J$ followed by restriction gives the
identity plus projectives, since distinct conjugates of $J$ have
intersection of order prime to $p$ and $\Norm_H(J)=J$ by uniqueness
of $Y$ in $J$. In the other order the identity splits off since
$|H:J|$ is invertible. The complement restricts projectively to $J$
by the first assertion and cancellation, hence is projective by
restriction to the Sylow subgroup. Thus the restriction of $V_i$
is indecomposable in the stable category.
Dimensions modulo $p$ give the lengths $d_i$. Self-duality
and odd $e$ give $G_i=U(-(d_i-1)/2,d_i)$.

\par
\subsection{The differential over $H$ and $J$}\label{ap:stable:arrow}

Let $T={}_{A_0}A_0{}_{B_0}$, where $B_0$ acts by restriction.
The right action of $s\in S$ on $T$ is $m\mapsto s^{-1}ms$.
On an equivariant bimodule this action satisfies
$(hmj)^s=h^s m^s j^s$ for $h\in H$, $j\in J$.
Equivalently the bimodule is a left module for $(H\times J)\rtimes S$,
with $(h,j)m=hmj^{-1}$ and $s m=m^{s^{-1}}$.

Each $V_i$ extends to a right $H\rtimes S$-module. Scale the
intertwiner of one generator of $S$ so its $|S|$-th power is $1$,
using Schur's lemma. Choose such an extension, trivial for $i=0$.
Split the restriction to $J\rtimes S$ as $G_i\oplus W_i$ by the
preceding choice of a Jordan basis, where $W_i|_J$ is projective.
The letters $G_i$ now also denote the resulting extensions.
In the quotient of $T$ by $(\rad A_0)T$
\[
 T/(\rad A_0)T=\bigoplus_i DV_i\otimes_k (V_i|_J)
\]
use the equivariant submodule
\[
 T'=\bigoplus_i DV_i\otimes_k
 \begin{cases}
 W_i & i\ {\mathrm{even}},\\
 W_i\oplus G_i & i\ {\mathrm{odd}}.
 \end{cases}
\]
The formula for the quotient follows by decomposing the semisimple
algebra $A_0/\rad A_0$. Changing the extension of $V_i$ multiplies
the actions on $DV_i$ and $V_i$ by mutually inverse characters. Take an equivariant
projective cover $U\to T'$ and lift its composite with the inclusion
to a map $u:U\to T$. This can be done in the indicated block since
the block projection commutes with $S$. Restriction to
$H\times J$ preserves the projective cover by
\eqref{eq:crossedrad}, since $S$ has order prime to $p$.

Use the complex and functor on right modules
\[
             D_0=[U\xrightarrow{u}T]_{-1,0},\qquad
             \Psi=-\otimes_{A_0} D_0 .
\]
On tensoring with $V_i$ the map is precisely a projective cover of
the selected part $W_i$ or $W_i\oplus G_i$, followed by inclusion.
Indeed the projective cover of $T'$ over $H\times J$ is the sum
of the external tensor products of the covers of $DV_i$ and of
the corresponding right modules. Factoring out $(\rad A_0)U$
and pairing with $V_i$ gives the assertion. The $S$-action on the resulting projective cover is
the one induced by the tensor action, because both taking
the quotient and pairing the two simple factors are equivariant.
Projectivity of this cover over $J\rtimes S$ follows by averaging,
and minimality follows already on $J$. In particular the
projective part of the restriction has been cancelled with its
identity map. For odd $i$ the remaining kernel is the first
syzygy of $G_i$. This proves, with $\epsilon_i=i\bmod 2$,
\[
 \Psi(V_i)\simeq Z_i[\epsilon_i],\qquad
 Z_i|_J=U(-\lfloor i/2\rfloor,i+1).                              \tag{1}
\]
Indeed $\Omega U(a,d)=U(a+d,p-d)$, and $d_i$ equals $i+1$ for
even $i$ and $p-i-1$ for odd $i$. If the top of $G_i$ has
$E_Q$-weight $\chi_i$, then the top of $Z_i$ has weight
$\chi_i\beta^{\epsilon_i d_i}$, since the kernel of the cover of
$G_i$ starts with the $d_i$-th power of $y$.

The map $u$ is the restriction to a summand of a projective cover of $T$.
Indeed extend it by a lift from
the cover of the complementary summand in $T/(\rad A_0)T$. The resulting
map is an isomorphism on the heads over $k[H\times J]$, hence a cover.
In particular the construction is of the form in
\cite[Section~6.1.1]{Rouq01}. Use this complex without further mutation
and take $T$ with its given right $B_0$-action.

\par
\subsection{The adjunction maps for $D_0$}\label{ap:stable:cyclic}

\begin{Appstablelemma}
Let $D_0$ be the complex constructed above. Then $D_0$ induces a Rickard
equivalence and its adjunction maps are homotopy equivalences
of complexes of bimodules.
\end{Appstablelemma}
\begin{proof}
First $\Hom(\Psi(V_i),\Psi(V_j)[n])=0$ in $\Db(\mods B_0)$ for $n<0$.
Only $n=-1$
with $i=2r,j=2s+1$ could contribute. A nonzero map $Z_i\to Z_j$ requires
the weight of the top $-r$ in $[-s,s+1]$, hence $r\le s$. The weights in each interval are distinct modulo $e$ since all intervals are in $[-(e-1)/2,(e-1)/2]$.
The submodule of $Z_j$ generated by a vector of that weight has length $s+r+2>2r+1$, ruling out
the map.

The functor $\Psi^*$ given by $D(D_0)$ is both left and right adjoint
to $\Psi$, by symmetry. Let $X_i=\Psi^*\Psi(V_i)$, in degrees
$[-1,1]$. A simple submodule of $\mathrm{H}^{-1}X_i$ gives a nonzero map
$V_j\to X_i[-1]$ via $\mathrm{H}^{-1}X_i[1]\to X_i$.
A simple quotient of $\mathrm{H}^1X_i$ gives a nonzero map $X_i\to V_j[-1]$
via $X_i\to \mathrm{H}^1X_i[-1]$. Both contradict the
vanishing just proved, by the two adjunctions. Thus $X_i$ is a module.

Let $E$ denote temporarily the matrix with columns $(-1)^i[Z_i]$
in the basis of classes of simple modules. Let $C_A,C_B$ be the
Cartan matrices of $A_0,B_0$, respectively, and let $\mathbf{1}$ be
the column with all entries $1$. Then
\[
                      E C_A E^{\mathrm{t}}= C_B=I_e+2\mathbf{1}\mathbf{1}^{\mathrm{t}}.
                                                               \tag{2}
\]
Indeed $C_A$ is the product of the transpose of the decomposition
matrix with that matrix. The intervals in (1) grow by one weight at
each step. Hence $E$ takes the transposes of the first $e$ rows of the
decomposition matrix to distinct coordinate vectors up to sign,
one for each weight. It takes the transposes of both remaining rows
to $\mathbf{1}$. In particular $E$ is unimodular. In $B_0$ each
projective cover has length $2e+1$. Each weight occurs twice and the
weight of the top occurs once more, giving the stated $C_B$.
Let $Y_0$ be the matrix on projective classes. Then
$EC_A=C_B Y_0$, and the matrix on classes of simple modules of $\Psi^*$ is $Y_0^{\mathrm{t}}$
by adjunction for the Euler pairing of projectives with simples. Thus it equals
$E^{-1}$. The module $X_i$ has class $[V_i]$ and the adjunction
unit is nonzero since it corresponds to the identity of $\Psi(V_i)$.
It is therefore an isomorphism. The unit is then an isomorphism
on the whole bounded derived category, which the simples generate.
The modules in (1) generate every simple module. Indeed $Z_i|_J$
for $i>0$ has $Z_{i-1}|_J$ as its radical or as the quotient
by its socle, with one new simple factor. Induction on the length
therefore gives essential surjectivity.

The adjunctions are given by bimodule maps. Evaluation on the
regular modules proves their cones acyclic as bimodule complexes.
In each tensor product the terms in nonzero degrees are projective
bimodules, since one of the factors there is projective as a bimodule
and the other is projective on each side. The enveloping algebras
are symmetric. In each cone only two adjacent terms can fail to
be projective. Split from the bottom
using injectivity and from the top using projectivity. What
remains is an isomorphism in adjacent degrees. This proves the
homotopy assertions on both sides.
\end{proof}

\paragraph{The action of $S$.}
The induced functor from $H\rtimes S$ to $J\rtimes S$ on the
parts over the indicated blocks is again a derived equivalence.
Use the same tensor with its diagonal $S$-action. The symmetrising
forms given by the coefficients of the identity are invariant
under $S$. The adjunction
maps are equivariant with the dual actions and are isomorphisms
after forgetting $S$, hence already before forgetting. For the adjunction one can also take
$S$-invariants in the adjunction on the complexes of homomorphisms, since
$|S|$ is invertible. The extended functor preserves perfect complexes in
both directions by restriction and averaging. Twists by
$S$-characters commute with this equivalence.

\par
\subsection{From the line to the full complex}\label{ap:stable:global}

\paragraph{The lengths of the images of simple modules.}
Consider any Rickard complex $[U\to T]$ in degrees $-1,0$
with the same two terms. The image of each $V_i$ is isomorphic to a shift of a module.
Indeed truncate the image between its two cohomology modules and apply
the inverse, of amplitude $[0,1]$. The inverse images of the two
pieces have amplitudes $[-1,0]$ and $[0,1]$. The long exact
sequence forces the first piece to have zero cohomology in degree
$-1$ and the second to have zero cohomology in degree $1$. Their cohomology
modules in degree $0$ are then a submodule and the corresponding
quotient of $V_i$, so one vanishes. Since the image is indecomposable
and isomorphic in the stable category to the restriction, the only possibilities are $G_i$ and
$(\Omega G_i)[1]$. One of the two modules has length $d=i+1$ and the other
length $p-d$. For the columns $v$ of composition multiplicities,
$C_B^{-1}=I_e-(2/p)\mathbf{1}\mathbf{1}^{\mathrm{t}}$ and the
values of $v^{\mathrm{t}}C_B^{-1}v$, in order of increasing length, are
\[
                   d-2d^2/p,\qquad 1+d-2d^2/p .
\]
Indeed the shorter module has distinct weights. In the second,
$p-d-e$ weights occur twice and the rest once. Thus the
sum of squared multiplicities is $p-d+2(p-d-e)$. For any such equivalence with
matrices $E',Y'$ on simples and projectives, respectively,
$E'C_A=C_BY'$ and $(Y')^{\mathrm{t}}E'=I$ by the Euler pairing of
projectives with simples. Thus $(E')^{\mathrm{t}}C_B^{-1}E'=C_A^{-1}$. The two values
differ, so comparison with (1) forces the shorter length.
If the differential is equivariant with the same actions on $U,T$,
then the same shift follows after forgetting $S$. In the stable category
of $J\rtimes S$ the projective term vanishes. Hence the module before shifting
is $G_i$ for even $i$ and its syzygy over $k[J\rtimes S]$ for odd $i$.
There is no projective summand since there is none on $J$.

\paragraph{Lifting the differential.}
Regard a bimodule as a left module for the direct product by $(g,h)m=gmh^{-1}$,
and use the diagonal $\Delta Q$. Set
\[
 \Gamma=\Norm_{G\times N}(\Delta Q)=(C\times C')\rtimes\Delta S .
\]
The condition on a pair in $\Gamma$ is equality of its two
actions on $Q$. Thus $\Gamma/\Delta Q$ is
$(Q\times H\times J)\rtimes S$, the first coordinate being
$q_1q_2^{-1}$ on $Q\times Q$. Take
\[
 \widetilde U=kQ\otimes_k U,\qquad
 \widetilde u=1_{kQ}\otimes u:\widetilde U\longrightarrow
                   kQ\otimes_k T\subset kC .
\]
Here $kQ$ has its regular bimodule structure with simultaneous
conjugation. This is a $\Gamma$-map. The source is
projective over $k[\Gamma/\Delta Q]$ by restriction to
$Q\times H\times J$ and averaging over $S$.
On $C\times C'$ the local complex is the cyclic one
tensored with the identity bimodule of $kQ$. Thus both local
adjunction maps are homotopy equivalences. Taking the
coefficient of $1$ on each direct factor gives the symmetrising
form on the product, hence the adjunctions are tensor products.

\paragraph{The global differential.}
Set $V=\Ind_\Gamma^{G\times N}\widetilde U$ and
\[
 \mathcal{C}=[bV\xrightarrow{\psi}bkG]_{-1,0},\qquad
 \psi((g,h)\otimes u')=b\,g\widetilde u(u')h^{-1}.             \tag{3}
\]
The formula is restricted to $bV$. It is balanced precisely by
$\Gamma$-equivariance. There is one orbit of lines. The first
term is a summand of copies of $k[(G\times N)/\Delta Q]$. The
permutation module $kG$ has stabiliser $\Delta N$ at $1$, so it
is a summand of $k[(G\times N)/\Delta P]$ by the invertible index
$|N:P|$. The two permutation sets have trivial stabilisers on each side,
so both terms of $\mathcal{C}$ are projective on each side.

\par
\subsection{The adjunction maps for $\mathcal{C}$}\label{ap:stable:brauer}

For (3), verify the local criterion of Rouquier~\cite[Theorem~5.6]{Rouq01}.
For a $p$-subgroup $R$, write
$M(R)$ for invariants modulo relative traces from proper subgroups.
On a permutation basis this keeps exactly the fixed points,
since every other orbit sum is a trace. By naturality the
same formulas hold for direct summands.

\paragraph{The local map.}
At $\Delta Q$ the only contributing coset of $\Gamma$ in $V$
is the identity coset. Indeed $\widetilde U$ is a summand
of copies of the regular representation of $\Gamma/\Delta Q$.
The cosets of $\Delta Q$ in $G\times N$ fixed by $\Delta Q$
are precisely those represented by elements of $\Gamma$.
Thus $V(\Delta Q)=\widetilde U$ as a module for $\Gamma/\Delta Q$.
The second term has Brauer quotient $b_QkC$ with $b_Q$ the
principal block of $C$, by Brauer's
third main theorem as stated by Rouquier~\cite[Section~4.2, p.~116]{Rouq01}. Multiplication by
$b$ acts on the construction by $\Br_Q(b)=b_Q$, which acts as
$1$ on $\widetilde U$. Formula (3) on this coset reduces exactly
to $\widetilde u$. At $\Delta P$ the negative term vanishes
and the term in degree $0$ gives the regular bimodule of $kP$,
since $\Cent_G(P)=\Cent_N(P)=P$. Every proper nonidentity subgroup of
$\Delta P$ is conjugate to $\Delta Q$.

\paragraph{Tensor products and adjunction.}
For $R\le P$ and terms $M,M'$ of $\mathcal{C},D\mathcal{C}$
in either order, with middle group $H'$ equal to $N$ or $G$, the
map induced by pairs of fixed elements is an isomorphism
\[
 M(\Delta R)\otimes_{k\Cent_{H'}(R)}M'(\Delta R)
              \longrightarrow (M\otimes_{kH'}M')(\Delta R).
                                                               \tag{4}
\]
Every embedding $R\to H'$ contributing to~\eqref{eq:fixedtensor}
is induced by conjugation by some $g\in G$, by the diagonal form
of the stabilisers. If $H'=N$, its image $gRg^{-1}$ lies in $P$
since $P$ is the normal Sylow subgroup of $N$. Both $P$ and
$gPg^{-1}$ centralise $gRg^{-1}$, so they are conjugate in
$\Cent_G(gRg^{-1})$. Composing with such a conjugation gives the same
embedding by an element of $N$. Thus in either case only the class
of the inclusion contributes, which proves (4).

Duality commutes with the Brauer construction since the dual
of the basis of fixed points gives the corresponding basis for
the dual module. If $G'$ acts on the left of $M$, evaluation on
$M$ and its dual has the formula
\[
            m\otimes v\longmapsto
                     \sum_{g\in G'}v(g^{-1}m)g .
\]
This is evaluation for tensor--Hom adjunction with the symmetrising
form given by the coefficient of $1$, restricted to the block. Only $g\in \Cent_{G'}(R)$ survive the construction,
giving the corresponding evaluation for this centraliser. The same argument with the sides
reversed, or duality, handles the other adjunction. The signs in the
total complex are identical before and after (4).

\par
\paragraph{The cones of the adjunction maps.}
Consider the cone of either adjunction map for the group $G'$,
writing $X=G'\times G'$. Its terms are summands of
permutation modules on orbits with stabiliser conjugate to
a subgroup of $\Delta P$. Here take the permutation modules
for $\Delta Q$ and $\Delta P$ from (3), using the one for $\Delta P$ in place
of its summand $kG$. A stabiliser in the tensor product of the two
bisets is the graph of a composite of restrictions of conjugations.
After conjugating the domain and image into $P$, the conjugation
between them can be realised in $N$ as above, so the graph is conjugate to a diagonal. For the regular bimodule one can
use the diagonal Sylow subgroup by averaging. By (4) the complexes
obtained by the Brauer construction on the cone at these nonidentity
subgroups $R$ are contractible over $\Cent_X(R)$.
They are also contractible over $\Norm_X(R)/R$. Indeed the automorphisms
of $R$ induced by $\Norm_X(R)$ come from $N$ after conjugating $R$
into $\Delta P$, by the argument for (4). Since $P$ centralises
its subgroups and $p\nmid |N:P|$, the contraction may be averaged
over $\Norm_X(R)/\Cent_X(R)$. This also applies to $R=\Delta P$.

Split off contractible complexes in consecutive degrees until the
cone is minimal, so no component of
a differential between indecomposables is invertible.
For each indecomposable summand $U'$ of a term choose a subgroup $R$
of least order among the subgroups of conjugates of $\Delta P$ for
which $U'$ is a summand of $k[X/R]$. Then $U'(R)\ne0$. Otherwise the projection
$k[X/R]\to U'$ is given at $R$ by a sum of traces from proper
subgroups $R_0<R$. Each trace factors the map through $k[X/R_0]$
by the orbit sum of the cosets of $R_0$ in $R$. A splitting would
give a smaller choice by Krull--Schmidt.

Choose such an $R$ of maximum order among all summands. Only
summands for which the chosen subgroup is conjugate to $R$ contribute at $R$, by the fixed
coset condition. For these summands the natural map on morphism spaces
induced by taking Brauer quotients over $\Norm_X(R)/R$ is onto. For source $k[X/R]$
this is just the quotient from $R$-invariants, as the fixed
cosets give the regular module. Projection gives the assertion for summands.
Consequently the contributing indecomposables remain indecomposable
by locality of their endomorphism rings. If a component of a
differential induces an isomorphism of Brauer quotients, then
its inverse lifts. Both composites are invertible by locality, hence
so is the original component.
Thus a nonzero minimal complex has a nonzero minimal complex of Brauer quotients
at this $R$, impossible for a contractible complex if $R\ne1$.
Only projective bimodules remain.

\paragraph{Consequences.}
This proves both identities for $\mathcal{C},D\mathcal{C}$ modulo
bounded complexes of projective bimodules. To represent the
stable functor by a single bimodule, choose a surjection
$\pi:B\to bkG$ with $B$ a projective bimodule and let
$K=\{(v,w)\in bV\oplus B:\psi(v)=\pi(w)\}$. The map
$[K\xrightarrow{\mathrm{pr}_B}B]\to\mathcal{C}$ given by the other
projection and $\pi$ has kernel $[\ker\pi\xrightarrow{1}\ker\pi]$.
Thus it is a quasi-isomorphism, and $K$ is
projective on each side since the projection $K\to bV$ has kernel
$\ker(B\to bkG)$ and both sequences split on each side. The first
complex represents $K[1]$, hence $\Omega^{-1}K$, modulo perfect
bimodules. This cosyzygy is still projective on each side since
the defining sequence splits on either side. As in
Appendix~\ref{app:lifting}, Section~\ref{ap:lifting:stable},
tensoring with such a complex preserves perfect complexes of bimodules.
The products of the cosyzygy with its dual are therefore stably
isomorphic to the regular bimodules. Neither regular bimodule has
a projective bimodule summand, since each algebra is a single block
with a nonprojective trivial module. Krull--Schmidt thus gives the
regular bimodules plus projectives, also after removing any projective
bimodule summands of the cosyzygy.
Thus $\Omega^{-1}K$ induces the stable functor $F=-\otimes_A\mathcal{C}$ without
an additional shift. Passing to the basic algebras gives the
bimodules required for the lifting argument.

\par
\subsection{The image of a module}\label{ap:stable:rows}

For a right $G$-module $X$ in the principal block, the complex
$X\otimes_A\mathcal{C}$ is
\[
 \Ind_{L'}^N W(X)\ \longrightarrow\ X|_N,\qquad
 W(X)= X\otimes_{kC}\widetilde U.                             \tag{5}
\]
The right $C'$-action is on the last factor. For $s\in S$ use
$(x\otimes u')s=xs\otimes(s^{-1}u's)$. The arrow is adjoint to
$x\otimes u'\mapsto x\widetilde u(u')$ on $L'$.
One can verify the induction isomorphism by sending
$(x\otimes u')\otimes h$ to $x\otimes((1,h^{-1})\otimes u')$.
Balancing over $C$ and $L'$ gives exactly the relations for
$\Gamma$. It is bijective by moving the first group coordinate
onto $x$. Since $X$ belongs to the principal block, $b$ acts
as the identity on $X$. For arbitrary $X$ use (5) before applying
$b$, that is, with $V\to kG$ given by (3) without $b$. A projective
summand of $X$ gives a perfect complex in either case.

\paragraph{The trivial module and restriction to $k[z]$.}
On $k$ the negative term vanishes since $W_0=0$ in Section~\ref{ap:stable:arrow}.
Thus $F(k)\simeq k$.
The term in degree $-1$ restricted to $P$ is a summand of a sum of
modules induced from subgroups of order $p$. Indeed $\widetilde U$ restricted to $C\times C'$
is $kQ$ tensored with a projective bimodule for $H,J$. On the right, $W(X)$
on $P$ is therefore a summand of copies of a $Q$-module tensored
with the regular $kY$. Induction in (5) uses the conjugate lines.
Thus for $z\in\rad kP$ whose image spans a line not defined over $\mathbb{F}_p$
in $\rad kP/(\rad kP)^2$, that term is projective over $k[z]$. For
a generator $q$ of the inducing subgroup, Nakayama's lemma shows
that $z,q-1$ generate $kP$. Comparing dimensions gives the
truncated polynomial algebra on these two generators, since
$z^p=(q-1)^p=0$. A module induced from $\langle q\rangle$
is therefore projective over $k[z]$, as is any projective $kP$-module.
Consequently restriction to $k[z]$ induces a functor between the stable categories.
By (5) the stable Jordan type of $F(X)$ at $z$ is that of $X$.

\paragraph{The action on Tate cohomology.}
Write $\T^j(Q,-)$ for the Tate cohomology of $Q$, with its
normaliser action. For $X$ in the principal block and any integer $j$,
applying this functor termwise to (5) gives
\[
 \T^j(Q,X)\otimes_{kH} U
        \longrightarrow \T^j(Q,X)|_J,                        \tag{6}
\]
with the arrow induced by $u$ and the diagonal $S$-action.
Here $\T^j(Q,X)$ belongs to the principal $H$-block. Indeed central
multiplication by $b$ acts on Tate cohomology by $\Br_Q(b)$. All nonfixed
orbit sums in $b$ act through relative traces of endomorphisms
from the trivial subgroup, hence through projective $kQ$-modules.
Explicitly an orbit sum for an endomorphism $a$ is
$x\mapsto\sum_{q\in Q}a(xq^{-1})q$, factoring through
$x\mapsto\sum_{q\in Q}xq^{-1}\otimes q$ into $X\otimes_k kQ$
with $Q$ acting only on the second factor.
For the negative term only the identity coset of $L'$ in $N$
contributes. The summands from other cosets use lines different from
$Q$ and are projective on $Q$, as $P$ is normal and $L'$ is the entire line
stabiliser. The summand for the identity coset and its complement are $L'$-stable.
On the summand for the identity coset $W(X)=X\otimes_{kH}U$ by the regular bimodule of $kQ$,
with $Q$ acting just on $X$. Since $U$ is projective on the left,
tensoring over $kH$ commutes with kernels and images in the complex computing Tate cohomology.
Formula (5) gives the arrow of (6) on this coset, with no factor
of $|N:L'|$. The isomorphisms commute with conjugation on the
cochains and with cup products from $\T^*(Q,k)$.

\par
\subsection{The bimodule $U$ at $7$}\label{ap:stable:seven}

Here $d_i=\dim V_i$ for all three simples. Thus $W_i=0$.
Only $V_1$, of dimension $5$, contributes to $U$. Its
restriction to $J$ has top $\kappa^{-2}=\kappa$.
Denote an indecomposable projective cover by $P(-)$. Then
\[
        U|_{H\times J}\simeq D P(V_1)\otimes_k P(\kappa).
\]
The dual in the first entry is the left projective with top $DV_1$
by symmetry. In particular the nontrivial character on the right
is $\kappa$, the weight of $y$, whereas $\kappa^2$ would give the
other nontrivial simple $kJ$-module.

For a right $kG$-module $X$, the dimension of
$\T^0(Q,X\otimes_{kH}DP(V_1))$ equals the multiplicity of $V_1$
as a composition factor of $\T^0(Q,X)$. Indeed tensoring with
$DP(V_1)$ is exact, commutes with the kernels and images used to compute $\T^0$,
and takes a simple module to the dual of its space of maps into
$P(V_1)$. This projective has socle $V_1$ by symmetry. Thus if
$\dim_k\T^0(Q,X)<5$, then the Tate group after tensoring vanishes.
Each nonprojective indecomposable $kQ$-module has one-dimensional Tate
cohomology in degree $0$, so $X\otimes_{kH}DP(V_1)$ is projective on $Q$.
Tensoring with $P(\kappa)$ gives a projective on $P=Q\times Y$.
Hence $W(X)$ is projective on $L'$ and its induction is projective
on $N$. This applies in particular when $X|_Q$ is a sum of projective
modules and fewer than $5$ trivial modules. If $\dim_k\T^0(Q,X)=5$, then the same argument gives projectivity
unless $\T^0(Q,X)|_H\simeq V_1$.

\paragraph{The same map for both groups.}
Fix the common subgroup $K={}^3D_4(2){:}3$ and its
Sylow normaliser $N_0$. Use the isomorphism of the two full
normalisers over $N_0$ from Appendix~\ref{app:th}. Choose $Q$
as in the subgroup calculation there. The centraliser
of $Q$ in $K$ already has order $1176$
and the action on $Q$ is full. Thus $L$ is common, of order $7056$,
and $L'$ of order $882$ lies in $N_0$. Use the same $S$ inside
$N_0$, the same extensions, splitting and projective cover, and the same lift $u$.
Thus both groups give the same tensor functor from $kL$-modules to $kL'$-modules
in (5) and the same map adjoint to the differential into the restriction.
This functor preserves projectives. Indeed its bimodule is
$\Ind_{\Gamma}^{L\times L'}\widetilde U$ and is projective
on either side.

Suppose that two modules for the respective groups have isomorphic
restrictions in the stable categories of $L$ and of $N$, with
isomorphisms agreeing in the stable category of $L'$. Use (5) before
block projection. Restriction, induction and the common tensor
functor preserve projectives. The map on $L$ induces the map on
$W(X)$, and naturality over $L'$ gives a commutative square for the
adjoints of the arrows. Induction and restriction are adjoint also
in the stable categories, since the adjunction maps descend to them.
This gives
a commutative square between the arrows in (5) in the stable
category, with the two vertical maps invertible. Their cones
are isomorphic. This gives isomorphic images under the two stable
equivalences whenever the summands outside the principal blocks
are projective. The compatible maps on the restrictions persist
under tensor powers, since tensoring a projective group module
with any module gives a projective module. The resulting maps
commute with permutations of the factors, so restrict to the
summands given by the same idempotent of the symmetric group algebra.
For each such summand the condition on the other blocks must
still be verified. See Appendix~\ref{app:th} for the application
to the five pairs, including the exterior cube. No compatibility of $F$ with tensor products is needed.

The functor from the principal block of the Thompson group to that of $F_4(2){:}2$ is $F_{F_4(2){:}2}^{-1}F_{\Th}$.
The inverse complex has terms in degrees $0,1$.
For restriction from the faithful block $73$ of $2.\mathbb{B}$ to
$C_2\times\Th$, followed by projection to the component given by the
nontrivial character of $C_2$ and the principal block of $\Th$, see
Appendices~\ref{app:inclusion} and~\ref{app:start}.

\par
\subsection{Tate cohomology of the five Monster modules at $11$}\label{ap:stable:eleven}

For the calculation at $11$ make the choices above over
$\overline{\mathbb{F}}_{11}\subseteq k$ and extend scalars.
Tensor products, kernels and images commute with this extension,
as do projective covers since all the simple modules are split.
Write $S_i$ for the simple reductions of ordinary characters $1,4,6,3,2$
of the Monster, in that order for $i=0,\ldots,4$. By the calculation
of the five restrictions in Appendix~\ref{app:mfirst}, the $S_i$ are
self-dual and $S_i|_Q\simeq k^{\dim V_i}\oplus(kQ)^{a_i}$ for some
$a_i\ge0$. Moreover $T_i=\T^0(Q,S_i)$ restricts to $V_i$ on $H$.
Use this extension to $H\rtimes S$ in (1). Any two extensions
differ by a character of $S$, by Schur's lemma. Twisting the
chosen decomposition by that character leaves $T'$ and $u$
unchanged, since the dual factor has the inverse twist.

\paragraph{Total degrees.}
For a bounded complex $X$ take the total complex of
$\Hom_{kQ}(P_\bullet,X)$ for a complete resolution $P_\bullet$
of $k$ over $kQ$. The spectral sequence obtained by
first taking cohomology in the resolution direction has finitely
many columns. The total cohomology is the Tate cohomology of the
image of $X$ in the stable category. Indeed the total construction kills acyclic
bounded complexes by exactness of cochains in each resolution
degree and boundedness of the complex. It also
kills bounded complexes of projectives by exactness in the
resolution direction. Conjugation on $Q$ induces the usual
normaliser action on cohomology through maps of complete resolutions.

For $S_i$ the coefficient in (6) is
\[
        \T^j(Q,S_i)=T_i\otimes\alpha^{-\lceil j/2\rceil}.
\]
Indeed cup product gives the isomorphism
$T_i\otimes_k\T^j(Q,k)\to\T^j(Q,S_i)$ by the decomposition on $Q$.
For a generator $q$ of $Q$ let $x_Q=\log q$, using the same truncated
logarithm as for $y$. In the resolution with differentials given by
$x_Q$ in odd degrees and $x_Q^{p-1}$ in even degrees, the generator
in degree $j$ has weight $\alpha^{\lceil j/2\rceil}$, proving
the sign also for negative $j$. For every $j$, (6) has cohomology only in
column $-\epsilon_i$ by (1), so
\[
 \T^0(Q,\Omega^{\epsilon_i}F(S_i))
     =\T^{-\epsilon_i}(Q,F(S_i))
     \simeq \mathrm{H}^{-\epsilon_i}\Psi(T_i).                         \tag{7}
\]
Cup product by a generator in degree $1$ from even to odd Tate cohomology remains
bijective after this shift. Indeed it is so on the coefficients
of (6) and induces an isomorphism on the unique surviving column, up to a sign from the
total complex. In the resolution just given the class of degree $1$ induces
the projection from invariants to coinvariants on each nonprojective
indecomposable summand, by representing an invariant by a map
from $k$ and using periodicity. This projection is nonzero exactly
at length $1$. Hence $\Omega^{\epsilon_i}F(S_i)$ restricts to $Q$
as $i+1$ trivial summands apart from projective summands, and $y$ acts
on (7) by a single Jordan block of length $i+1$ with top
$\kappa^{-\lfloor i/2\rfloor}$ on $C_5$.

\paragraph{Determining the shift.}
Now compute the character on the top for the action of $E_Q$. Write $r=\lfloor i/2\rfloor$, $t=-r$. Use the plane
$W=\langle x,y\rangle$, the determinant
$\delta=\det W$ and the coproduct for which $x,y$ are primitive as in
Appendix~\ref{app:lines}. For $x,y$ take the images of the classes of
$q-1,h-1$ under the $E$-linear section obtained by averaging the map
to the two logarithms, as in Appendix~\ref{app:pencil}.
Write
\[
 0\longrightarrow k_\delta\longrightarrow X_0
   \longrightarrow\Omega^2 k\longrightarrow 0,\qquad
 z=\xi_x b_y-\xi_y b_x
\]
for the extension and its class in Appendix~\ref{app:lines}. The exterior generators
$\xi_x,\xi_y$ and the polynomial generators $b_x,b_y$ of $\mathrm{H}^*(P,k)$
in degrees $1,2$ each span a copy of $W^*$, since the action is
defined over $\mathbb{F}_{11}$. In particular $z$ has weight
$\delta^{-1}$ before tensoring with $k_\delta$.

At every point of $\mathbb{P}^1(k)$ outside $\mathbb{P}^1(\mathbb{F}_{11})$ the stable Jordan types of
$S_i$ and $F(S_i)$ agree by Theorem~\ref{ap:pencil:answer}
and the description of the functor in
Section~\ref{ap:stable:rows}. At the $\mathbb{F}_{11}$-rational points
(7) gives the weight of the top on the pointwise stabiliser.
The theorem of Appendix~\ref{app:lines} therefore gives, stably,
\[
 F(S_i)\simeq\Omega^b M_{i,t},\qquad
 M_{i,t}=\operatorname{Sym}^i X_0\otimes k_{\delta^t},
 \qquad b\equiv\epsilon_i\pmod 2 .
\]
To determine $b$ without assuming any compatibility of $F$ with
the chosen coproduct, proceed as follows. For $i=0$ take $b=0$ by $F(k)=k$.
Suppose $1\le i\le4$.

For $a\ge0$ and $j\in\mathbb{Z}$ let
$g(a,j)=\dim(\operatorname{Sym}^a W^*\otimes k_{\delta^j})^E$.
The first claim is that for all sufficiently large $n$,
\[
 \dim \mathrm{H}^n(N,M_{i,t})=
 g(\lceil n/2\rceil,t+i)+g(\lfloor n/2\rfloor-i-1,t-1).
\]
Filter by the number $h$ of factors from the quotient $\Omega^2 k$.
The $h$-th factor of the filtration is stably
$\Omega^{2h}k\otimes k_{\delta^{t+i-h}}$. Indeed $i!$ is a unit,
a tensor product with a projective factor is projective,
and interchange of two copies of $\Omega^2 k$ acts stably as $+1$
by the sign rule for shifts of the unit.
In total degree $n$ the first page of the spectral sequence for
$P$ has terms
\[
 \mathrm{H}^{n-2h}(P,k)\otimes k_{\delta^{t+i-h}},\qquad 0\le h\le i.
\]
The first differential from $h$ to $h-1$ is multiplication by $hz$ up to sign.
Before taking symmetric powers each of the $h$ quotient factors
contributes one connecting map, with equal signs since the shifts
are even.

Multiplication by $z$ on the exterior algebra over $k[b_x,b_y]$
gives the Koszul complex on $b_y,-b_x$, exact in sufficiently large
cohomological degrees. Thus only columns $0$ and $i$ remain. In degree $q=n-2h$,
before tensoring by the indicated characters, the cokernel at $h=0$ is
$\operatorname{Sym}^{\lceil q/2\rceil}W^*$ and the kernel at $h=i$ is
$k_{\delta^{-1}}\otimes\operatorname{Sym}^{\lfloor q/2\rfloor-1}W^*$.
Indeed in even degrees the cokernel consists of polynomials and
the kernel consists of multiples of $\xi_x\xi_y$. In odd degrees the cokernel
is given by multiplication $W^*\otimes\operatorname{Sym}^a W^*
\to\operatorname{Sym}^{a+1}W^*$ for $q=2a+1$, and the kernel
consists of multiples of $z$.

To exclude a higher differential, use the grading with $x,y$ of degree
$1$, place $k_\delta$ in degree $0$ and shift the degrees of $\Omega^2 k$ by $-12$.
This is possible since the exterior and polynomial generators
have degrees $-1,-11$ and $z$ has degree $-12$.
Thus column $h$ has additional shift $-12h$. For $n=2a$ the
surviving source at $(i,n)$ and target at $(0,n+1)$ have internal
degrees $-11a-i+9$ and $-11a-1$, respectively. For $n=2a+1$
they have degrees $-11a-i-1$ and $-11a-11$. The difference is
$10-i$ in each case, so there is no such differential.
Taking $E$-invariants is exact, proving the formula.

Write $[j]$ for the residue in $\{0,\ldots,4\}$. Then
\[
 \sum_{a\ge0}g(a,j)u^a
   =\frac{u^{12[j]}(1+u^{30})}{(1-u^{60})(1-u^{20})}.
\]
Since $11\nmid |E|$, the module $W$ lifts to characteristic $0$
by lifting an idempotent in a matrix algebra over the group
algebra, and the projection onto invariants commutes with reduction. In $\mathrm{SL}_2(5)$ the numbers of
elements of orders $1,2,4,3,6,5,10$ are $1,1,30,20,20,24,24$
by lifting the cycle types of $\mathfrak{A}_5$. The determinant on this
perfect group is trivial. Both inverse pairs of primitive fifth
roots occur equally often by squaring, and changing the signs gives the
eigenvalues at order $10$. Averaging $1/\det(1-ug\mid W^*)$ on
this factor gives
\[
\begin{aligned}
 \frac1{120}\bigg(&\frac1{(1-u)^2}+\frac1{(1+u)^2}
 +\frac{30}{1+u^2}+\frac{20}{1+u+u^2}+\frac{20}{1-u+u^2}\\
 &+\frac{12(2+u+2u^2)}{1+u+u^2+u^3+u^4}
  +\frac{12(2-u+2u^2)}{1-u+u^2-u^3+u^4}\bigg)
 =\frac{1+u^{30}}{(1-u^{12})(1-u^{20})}.
\end{aligned}
\]
The scalar factor of order $5$ selects $a\equiv 2j\bmod 5$.
This means that the exponent of $u^{12}$ in the geometric
series is congruent to $j$ modulo $5$, as asserted.
Separating even and odd degrees, the generating series in $s$
for $\dim\T^n(N,\Omega^b M_{i,t})$, $n>0$, is therefore, up to
a Laurent polynomial,
\[
 \frac{(1+s)(1+s^{60})}{(1-s^{120})(1-s^{40})}
 \big(s^{b-1+24[t+i]}+s^{b+2i+2+24[t-1]}\big).
\]

Let $(-)^\vee$ denote duality for the chosen coproduct.
The series for $\Omega^b M_{i,t}$ is unchanged on replacing this module by its dual.
Indeed $F(k)=k$ gives the same dimensions of Tate cohomology as for $S_i$,
which is self-dual, so degrees $n$ and $-n-1$ have equal
dimensions by Tate duality. For a complete resolution $P_\bullet$ of
$k$ over $kN$, symmetry gives
$D\Hom_{kN}(P_j,M)\simeq\Hom_{kN}(M,P_j)\simeq
\Hom_{kN}(P_j^\vee,M^\vee)$. Since this exact duality fixes
$k$ and preserves projectives, $P_{-j-1}^\vee$ in degree $j$
gives another complete resolution of $k$. Thus degrees $-n-1$
for $M$ and $n$ for $M^\vee$ give Tate groups of equal dimension.

Dualising the defining extension gives
$X_0^\vee\simeq\Omega^{-2}X_0\otimes k_{\delta^{-1}}$ stably.
Indeed the two triangles have nonzero classes in the same
one-dimensional space after shifting and twisting, since
$(W^*\otimes W^*\otimes k_\delta)^E\simeq\End_E(W)=k$.
The dual thus replaces $(b,t)$ by $(-b-2i,-t-i)$, using the
even shift in the symmetric power. The difference of the two expressions in $s$
is a Laurent polynomial. Since the common factor has a double pole
at $1$, the two sums of powers have equal derivatives at $1$. This gives
\[
 b=-i+6\big([-t]+[-t-i-1]-[t+i]-[t-1]\big)=-i-12\epsilon_i .
\]

\paragraph{The character of the stabiliser on the top.}
Consequently $\Omega^{\epsilon_i}F(S_i)$ is stably the shift
$\Omega^{-2r-12\epsilon_i}$ of $M_{i,-r}$.
The space $\T^0(Q,X_0)$ has length
$2$ for the action of $y$, by the calculation of the
extension in Appendix~\ref{app:lines}. Its socle is the image
of $k_\delta$, of weight $\alpha\beta$, and the top has weight
$\alpha$ since $y$ multiplies weights by $\beta$.
Since $kP=k[x,y]/(x^{11},y^{11})$, $(\rad kP)^{11}\subseteq x\rad kP$.
The difference $x-\log q$ lies in $(\rad kP)^{11}$, so $x$ and $q-1$ generate
the same ideal in $kP$. Modulo $(x)$ the element
$y$ agrees with the logarithm used in (1).
Thus invariants modulo norms can be computed using $x$. For a direct sum
of trivial and projective modules over $k[x]$, the
Tate cohomology in degree $0$ of a tensor power is the tensor power of the
Tate cohomology in degree $0$, since a projective factor gives
a projective tensor product. On a tensor power $y$ acts as the sum of
its actions on the separate factors, so the symmetric power of
the module of length $2$ is uniserial of top $\alpha^i$
(the powers are below $11$). On applying $\Omega^{-2r-12\epsilon_i}$,
Tate cohomology in degree $0$ is computed in degree $2r+12\epsilon_i$
before the shift. Thus the top in (7) has weight
\[
 \omega_i=\alpha^i\alpha^{-r-6\epsilon_i}(\alpha\beta)^{-r}
                  =\alpha^{5\epsilon_i}\beta^{-r}.
\]
Here $\alpha^{10}=1$ and $\delta|_{E_Q}=\alpha\beta$.

\par
\subsection{Permutation modules and the signs of ordinary characters}

Let $M$ be a summand of a sum of copies of $k[Q\backslash G]$
in the principal block. Then
each term of (5) is a summand of sums of $k[Q\backslash N]$ and
copies of $kN$. For restriction use the Mackey formula and transitivity on
lines. For the other term take tensor products of bisets
as in (4). The stabiliser on the right is contained in a conjugate
of $Q$ in $N$, so is trivial or another line. On these terms Tate
cohomology in degree $0$ is the Brauer construction at $Q$, and
(6) with $j=0$ gives the induced map.

Over $N$ the Brauer construction at $Q$ induces an equivalence
from $\add(k[Q\backslash N]\oplus kN)$ modulo projectives to the category of
projective $k[L'/Q]$-modules, where $L'/Q=J\rtimes S$.
Indeed on $k[Q\backslash N]$ the fixed cosets give its regular
module. Maps from that permutation module into $V$ are $V^Q$,
and maps through projectives give exactly the image of the norm
by factorisation through a sum of copies of $kN$. Thus the space of
stable homomorphisms from this generator to $V$ is $\T^0(Q,V)$ with the natural
normaliser action. The assertion extends to sums and summands.
Conversely inflate a projective module from $L'/Q$ and induce to $N$.
On the regular module this gives $k[Q\backslash N]$, and its Brauer
quotient is the original regular module, naturally for endomorphisms
since only the identity coset of $L'$ contributes. Taking summands
gives the assertion for every projective module. An isomorphism of
two arrows modulo projectives gives isomorphic cones in the stable
category by the triangle axiom. A contractible pair gives zero.

Now let $p=11$ and use the weights calculated in
Section~\ref{ap:stable:eleven}. Take for $M$ the trivial source
module $M_i$ of Appendix~\ref{app:mfirst}, where the quotient
map $M_i\to S_i$ shows that $M(Q)$ is the projective cover
of $T_i$ over $k[H\rtimes S]$.
Write $P_a$ for the projective
cover of $\beta^a$ over $k[J\rtimes S]$. Under the equivariant
equivalence of Section~\ref{ap:stable:cyclic} the images of the covers
of the $T_i$ have the following minimal complexes of projective modules.
\[
 \begin{array}{c|cccc|c}
 i&0&1&2&3&4\\\hline
 -1&P_1&P_6&P_2&P_7&0\\
 0&P_0&P_4&P_{-1}&P_3&P_{-2}
 \end{array}
\]
For $i<4$ the differential sends a generator of the first projective to the
generator of the second multiplied by $y^{i+1}$. The difference
of the two exponents is $i+1$, as required for equivariance.
To verify the complexes, apply $\RHom$ from each to the images of
all the simples $T_j\otimes\alpha^a$, $0\le a<10$. These exhaust
the simples over the principal block of $H$, since induction of
$V_j$ is the sum of the ten twists of its extension. Their images
are uniserial modules with successive weights
$\omega_j\alpha^a\beta^v$, $0\le v\le j$,
in degree $-\epsilon_j$.
On restriction to $C_5$, the two exponents for $i<4$ are
$-\lceil i/2\rceil$ and $\lfloor i/2\rfloor+1$ modulo $5$.
The interval $[-\lfloor j/2\rfloor,\lceil j/2\rceil]$ contains
neither for $j<i$, both for $j>i$, and exactly the appropriate
exponent for $j=i$. When both occur they are $i+1$ apart and the
$E_Q$-weights either occur together or both fail, since the characters on the tops
of the two projective modules differ by the factor $\beta^{i+1}$. In the former
case precomposition takes the earlier weight vector to the later
one and is an isomorphism of the one-dimensional spaces of maps.
For $i=j$ only $a=0$ contributes, in
total degree $0$. The lower exponent occurs for even $i$
at the projective in degree $0$. The upper exponent occurs
for odd $i$ at the projective in degree $-1$, the degree of
the shifted target module. For $i=4$ only the weight $\beta^{-2}$ is
needed. It occurs only at $j=4,a=0$ and in degree $0$.
Now apply the inverse equivalence and take a minimal complex of projective
modules. Its differentials induce zero on applying $\Hom$ into a simple module,
so the dimensions just computed give the multiplicities of
the indecomposable projectives in each degree. In this case
only the required projective in degree $0$ occurs. Twisting
by $\alpha^5=\beta^5$ gives the complexes with the opposite
sign.

\par
\paragraph{An integral check on the signs.}
Let $\OO$ be a complete discrete valuation ring of characteristic
$0$ with residue field $k$. Lift the projective over
$(H\times J)\rtimes S$ by lifting idempotents, and lift its map
by projectivity to the principal block of $\OO H$. Tensor with
the regular $\OO Q$-bimodule and use (3) over $\OO$, with the lifted
principal block idempotent. The cones of the adjunction
maps on the centralisers remain contractible by the argument at the end of the
proof of Theorem~\ref{th:criterion}. Indeed their terms are
summands of permutation lattices by tensor products of bisets.
Matrices constant on each orbit of pairs of basis elements lift,
and projection onto summands therefore lifts the graded maps giving
the contractions. For the cones over the full groups cancel the
contractible complexes in consecutive degrees after reduction.
The corresponding decompositions of the terms lift by idempotent lifting
in their endomorphism algebras, and each differential component that
was an isomorphism remains invertible by Nakayama. Split off the
corresponding contractible pair and continue. The remaining
terms lift projective bimodules and are projective by lifting
a projective and its isomorphism. Thus the inverse identities
also hold up to complexes of projective bimodules over $\OO$.
This construction applies over the Witt vectors at $7$, as in
Appendix~\ref{app:integral}, Section~3.

Now take the fraction field to be a splitting field for $H$ and $J$,
extending scalars if necessary. For the blocks of $H=C/Q$ and $J=C'/Q$ the
images of the ordinary characters at the first $e$ vertices of
the path are the following linear characters with the indicated signs
\[
       1,\ -\kappa,\ \kappa^{-1},
                 \ -\kappa^2,\ \kappa^{-2},
\]
stopping at the third entry at $7$. Here use the corresponding
lift of $\kappa$. Indeed the equivalence over the fraction field takes each
ordinary simple to a shifted simple and reduction of classes
commutes with this tensor. By (1) the transpose of each of the first $e$ rows
of the decomposition matrix maps, up to sign, to the coordinate
vector of the new weight. The sign is determined by the reduced class. Both
exceptional characters therefore correspond with positive sign to the two remaining
ordinary characters. Their order is fixed by equality on $Y-\{1\}$. Indeed
the projective bimodule in degree $-1$ gives a projective $J$-lattice
on tensoring with an $H$-lattice, since the bimodule is a summand
of a sum of copies of $\OO H\otimes_{\OO}\OO J$. The character of the resulting $J$-lattice vanishes on $Y-\{1\}$, whereas the two
induced characters of $J$ have distinct restrictions to $Y$, the
sums over the two orbits of nontrivial linear characters.

\paragraph{Dependence on the local maps.}
The proof of the stable equivalence and of (6) uses only the
group structure and the two cyclic equivalences. To compare the two groups
at $7$, use the same differential on the centralisers.
At $11$ the $E_Q$-character on the top and the indexing of the
trivial source modules also use the restrictions and shifts computed
in Section~\ref{ap:stable:eleven}. For the effect of successive changes of
heart, including the signs of the shifts, see Appendix~\ref{app:lifting},
Sections~\ref{ap:lifting:same}--\ref{ap:lifting:applications}.
\par\endgroup

\clearpage\section{Lifting a stable equivalence through successive corners}\label{app:lifting}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\RHom\relax\newcommand{\RHom}{\mathbf{R}\!\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\add\relax\newcommand{\add}{\operatorname{add}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\thick\relax\newcommand{\thick}{\operatorname{thick}}
\let\perf\relax\newcommand{\perf}{\operatorname{per}}
\let\op\relax\newcommand{\op}{\mathrm{op}}
\let\sg\relax\newcommand{\sg}{\mathrm{sg}}
\let\mods\relax\newcommand{\mods}{\operatorname{mod}}
\let\Db\relax\newcommand{\Db}{D^{\mathrm{b}}}
\let\ld\relax\newcommand{\ld}{\mathbin{\otimes^{\mathbf{L}}}}
\let\rr\relax\newcommand{\rr}{\mathcal{R}}
\let\kk\relax\newcommand{\kk}{\mathcal{K}}
\newtheorem*{Appliftingtheorem}{Theorem}
\newtheorem{Appliftinglemma}{Lemma}
\newtheorem{Appliftingprop}[Appliftinglemma]{Proposition}
Let $A,B$ be split basic symmetric algebras of finite dimension
over a field $k$, with no simple projective modules. Split means
that the endomorphism ring of each simple module is $k$. All right modules and bimodules
have finite dimension over $k$. All complexes are cochain complexes,
with $X[1]^i=X^{i+1}$. A standard derived equivalence is given by a
complex of bimodules perfect on each side, whose derived tensor products
with the inverse in both orders are isomorphic to the corresponding
regular bimodules in the derived categories of bimodules. A stable
equivalence of Morita type is given by bimodules projective
on each side, with both identities up to projective bimodule
summands. Fix such bimodules and let $F$ denote the induced
functor from the stable category of $A$ to that of $B$. An alternative is to
start with a bounded complex of bimodules, perfect on each
side, inducing $F$ by derived tensor product, as explained below.

Two simple modules correspond when $F$ takes the first to the
second in the stable category. The inverse equivalence takes
the second to the first. Let $e\in A$ and $f\in B$ be the sums
of the primitive idempotents for the simple modules outside a
chosen set of corresponding pairs, in fixed decompositions of
the identities. Deletion of the chosen pairs means restriction
to $A_e=eAe$ and $B_f=fBf$. Here deletion is used only for $e,f\ne0$.
The projective modules of these algebras are the restrictions of
the modules in $\add(eA)$ and $\add(fB)$, respectively. To
normalise a bimodule, remove its projective bimodule summands.

\begin{Appliftingtheorem}
Let $F$ be a stable equivalence of Morita type between $A$ and
$B$. Suppose that $e,f\ne0$ correspond to a selection of pairs
as above. Then the following assertions hold.
\begin{enumerate}
\item If $M$ is the normalised bimodule, then $eMf$ induces a stable equivalence of
Morita type between $A_e$ and $B_f$.
\item Given standard derived equivalences from $A_e$ and $B_f$ to
basic algebras, there are standard derived equivalences
$\Phi_A,\Phi_B$ from $A$ and $B$ extending them, after isomorphisms of the new corners with the
given basic algebras. These extensions take each selected simple
module to a simple module in degree $0$. The composite
of the functor induced by $\Phi_A^{-1}$ on stable categories,
then $F$ and then the functor induced by $\Phi_B$, is a stable
equivalence of Morita type. The selected pairs still correspond. The induced equivalence on
the new corners is naturally isomorphic to the analogous
composite on the corners.
\item Any further pairs of simple modules corresponding on
the new corners correspond simultaneously on the new full algebras.
\end{enumerate}
These assertions apply successively. If every simple module
on both sides is paired after finitely many steps, then there
is a standard derived equivalence of the original algebras
inducing $F$ on the stable categories. Its two-sided tilting
complex is isomorphic in the singularity category of bimodules
to the chosen bimodule for $F$, or to the given complex if one
starts with a complex as above.
\end{Appliftingtheorem}

By Hu and Xi~\cite[Lemma~3.4, pp.~75--76, and Theorem~1.2, p.~62]{ar14127301}, applied to the opposite algebras, one can restrict
a stable equivalence of Morita type to the complementary corners
and, when the restriction lifts, lift the original equivalence
to a derived equivalence.
Indeed the semisimple quotients are separable, there are no
semisimple direct factors and the Nakayama functors are isomorphic
to the identity. The simple modules annihilated by $e$ and $f$
correspond in both directions. It is necessary to follow the functors on
morphisms as well as the images of the projective covers at the
deleted vertices. Restriction of modules need not induce a functor
on stable categories. The following argument therefore gives the bimodule constructions
and specifies which projective summands may be removed before
restriction.

\paragraph{The initial stable equivalence.}
Suppose that a bounded complex of bimodules, perfect on each
side, induces an equivalence of stable categories by derived
tensor product. Its adjoint is given by the $k$-dual, by symmetry
and tensor--Hom adjunction. Both functors and the adjunction
descend modulo perfect complexes, so the unit and counit give
isomorphisms there. Their cones in the derived categories of
bimodules are perfect. Indeed, for either cone $H$, its derived
tensor product on the left with any simple right module is perfect.
Take a minimal resolution of $H$ by projective bimodules,
bounded above.
After tensoring with a simple module the resolution is still minimal
on the right. Indeed, by splitness the radical of the enveloping
algebra is the sum of the ideals from the radicals of the two
factors. Tensoring kills the first ideal and the remaining
differential has image in the radical. Hence this minimal
complex is bounded, since a homotopy equivalence with a bounded
complex of projectives contracts it in sufficiently low degrees and the
differentials are radical. Every indecomposable
projective bimodule has nonzero tensor product with some simple
module. Since there are only finitely many simple modules up to
isomorphism, the resolution itself is bounded.
\par
\subsection{The bimodules}\label{ap:lifting:stable}

Let $\perf A=K^b(\operatorname{proj} A)$ be the category of perfect
complexes. Write $D_{\sg}(A)=\Db(\mods A)/\perf A$ for the singularity
category and $D=\Hom_k(-,k)$ for duality. The subscript of a tensor
product specifies the algebra. In a composite, write the bimodules
in the order of application of the tensor functors.

\paragraph{Passing to modules.}
Recall why $D_{\sg}(A)$ is the stable module category and
$[-1]=\Omega$. Resolve an object by a complex $P^\bullet$ of finitely
generated projectives bounded above. For $-n$ below the cohomology take the
cokernel $C_n$ of the incoming differential. The subcomplex in degrees $>-n$ is
perfect and the quotient is quasi-isomorphic to
$C_n[n]$. Thus the original complex is isomorphic to $C_n[n]$ in the quotient. The exact sequences
$0\to C_{n+1}\to P^{-n}\to C_n\to0$ give
$C_{n+1}[n+1]\simeq C_n[n]$ in the quotient.
On chain maps take $\Omega^{-n}$ of the induced morphism on the cokernels in the stable category.
A homotopy changes this map by a factorisation through a projective.
A map with perfect cone becomes invertible this way, since the cone
is homotopy equivalent to a bounded complex of projectives. In sufficiently low
degrees this gives a contracting homotopy. Its entry from target to
source gives an inverse up to homotopy in those degrees. This construction
therefore factors through the quotient. It is inverse to inclusion
of modules by the projections onto these quotients and the exact sequences above,
using that projectives are injective. Short exact sequences give
the usual triangles, with suspension the cokernel of injection into
a projective-injective.

This argument applies to bimodules since $A\otimes_k B^{\op}$ is
symmetric. For a complex perfect on both sides, $C_n$
is projective on each side for large $n$. Indeed, on either side
a homotopy equivalence with a bounded projective complex gives
a contracting homotopy in sufficiently low degrees. Absorb $[n]$ by cosyzygies in
the bimodule category. Their short exact sequences split on either
side. Thus the resulting bimodule is projective on each side.
As in the proof of Lemma~\ref{lem:recognition}, tensoring with
a complex perfect on each side preserves perfect complexes
of bimodules.
This proves that compositions and inverse identities between such
complexes descend to the singularity categories of bimodules. The same tensors on modules
give compatible functors on $D_{\sg}$, since tensoring a perfect
complex of bimodules with any bounded complex of modules gives a perfect complex.

Consequently, if two bimodules projective on each side are
inverse modulo perfect complexes, then their tensor products in the two orders are isomorphic
to the regular bimodules plus projectives, by Krull--Schmidt. The regular bimodule has no projective
bimodule summand. Indeed an indecomposable projective summand
would itself be a block. Tensoring with it would
make every module of that block projective. For a bimodule $M$
projective on each side the adjoint is given by $DM$, by symmetry.
The unit and counit are bimodule maps. If $M$ induces a stable
equivalence, their cones are perfect by the argument for the initial
equivalence. Thus $DM$ represents the inverse also modulo perfect
bimodules.

\paragraph{Normalisation.}
Remove projective bimodule summands of $M$. For every simple $S_i$
the module $S_i\otimes_A M$ has no projective summand. Indeed, a summand
$jB$ gives a split inclusion in $iM/i(\rad A)M$, where $i,j$
are the primitive idempotents for $S_i$ and the head of $jB$.
Lift this inclusion to a right module map into $iM$ and extend
it to a bimodule map $Ai\otimes_k jB\to M$. On the tops of the
left modules it is injective, since $Ai/(\rad A)i$ has dimension
$1$. Lift a retraction on the tops by left projectivity of $M$.
The composite on $Ai\otimes_k jB$ is invertible by Nakayama's
lemma. Thus the bimodule map is injective and splits by injectivity
of its domain, a contradiction. The same argument applies to $DM$.
The image of each simple is now indecomposable, since it is so
in the stable category and has no projective summand. If the image is stably
isomorphic to a simple module, then it is isomorphic to that
module and the inverse takes it back up to isomorphism.
\par
\subsection{Restriction and composition}\label{ap:lifting:cuts}

A symmetrising form on $A$ restricts to a symmetrising form on $A_e$ since its
pairing remains nondegenerate on the corner. Each indecomposable summand of $eA$
has the same endomorphism ring after restriction, including the
nonzero endomorphism in its radical obtained by mapping the head to
the socle. Thus even a decomposable corner
has no projective simple module.

\begin{Appliftingprop}\label{ap:lifting:prop:cuts}
Let $M$ be an $A$-$B$-bimodule projective on each side and
inducing the given stable equivalence. Suppose that $M$ and
$DM$ send the selected simple modules to the corresponding
simple modules up to isomorphism of modules. Then $eMf$
induces a stable equivalence of Morita type. Moreover, for
each right $A$-module $Y$ there is a natural isomorphism
\[
 (Ye)\otimes_{A_e}eMf \ \xrightarrow{\ \sim\ }\ (Y\otimes_A M)f.
 \tag{1}
\]
These isomorphisms are compatible with composition. Under these
hypotheses normalising before restriction leaves the induced stable
functor unchanged, and any further corresponding pairs still correspond on restriction.
\end{Appliftingprop}
\begin{proof}
By adjunction, for each selected $T$ of $B$,
$\Hom_B(eM,T)=\Hom_A(eA,T\otimes_B DM)=0$.
Thus $eM\in\add(fB)$. For each selected simple $S$ of $A$,
$S\otimes_A Mf=0$, so $Mf\in\add(Ae)$. These two inclusions give projectivity on each side
on the corner. Multiplication in (1) is an isomorphism since the
general map $Ye\otimes_{A_e}eZ\to Y\otimes_A Z$ is so for $Z=Ae$
and hence for $Z=Mf$.

Let $C$ satisfy the same hypotheses as $A,B$, and let $N$ be a
$B$-$C$-bimodule projective on each side for which the selected pairs correspond in both directions by
isomorphisms of modules under $N$ and $DN$. Let $g$ be the
sum of the complementary idempotents in $C$.
Equation (1) gives the bimodule isomorphism
\[
 eMf\otimes_{B_f}fNg \ \simeq\ e(M\otimes_B N)g.
\]
The composite and its dual still act exactly on the selected simples,
since $D(M\otimes_B N)\simeq DN\otimes_B DM$ by symmetry and
projectivity over $B$. Every projective bimodule summand $Ai\otimes_k jC$ of
the composite therefore satisfies $i\le e$ and $j\le g$. Otherwise tensoring
a selected simple with the composite or its dual would give a
nonzero projective summand of a nonprojective simple. These summands
remain projective bimodules on restriction to the corners. Taking $N=DM$ and reversing
the roles gives both inverse identities, since $D(eMf)=f(DM)e$.
The same argument applies to normalisation. For any further corresponding
pair first use the normalised bimodule, which takes the first simple
to the second up to isomorphism of modules. Now (1) gives their
correspondence on restriction. Successive restrictions are associative.
\end{proof}

\paragraph{Projective summands under restriction.}
Continue with $M$ as in Proposition~\ref{ap:lifting:prop:cuts}.
A nonzero map onto a simple module through a projective splits off
its projective cover from the domain, as in
Section~\ref{gr:17.3}. Dually a nonzero map from a simple
module through a projective splits off its injective hull.
If $Y$ has no projective summand, the argument by adjunction in
Section~\ref{gr:17.3} shows that $Y\otimes_A M$ has no projective
summand at a selected vertex. Indeed both tensor functors
preserve projectives and $DM$ takes each selected simple module
to a simple module by hypothesis. Thus, for such $Y$, removing
the projective summands of $Y\otimes_A M$ before restriction in
(1) does not change the isomorphism class in the stable category of $B_f$. On the other hand
for a selected $j$ the multiplicity of $jB$ in $iM$ is
$\dim_k\Hom_A(iA,T_j\otimes_B DM)$, where $T_j$ is its simple
head. For selected $i$ this is $1$ for the $j$ with $T_j\otimes_B DM\simeq S_i$ and $0$ for
every other selected $j$. Hence the restrictions of the two
projective covers correspond in the stable categories.
\par
\subsection{Mutations and the standard derived equivalence}\label{ap:lifting:tilt}

Write $\kk=\perf A$ and fix a symmetrising form $\tau$ on $A$.
On a finitely generated projective module take the trace modulo
commutators followed by $\tau$. Equivalently extend the endomorphism
by zero on a complement in a free module and apply $\tau$ to the
sum of the diagonal entries. The resulting pairing by composition is
perfect on free modules and hence on projective summands.
On the complexes of homomorphisms use the alternating sum of these
traces. The differentials are adjoint up to sign, so
$D\Hom(X,Y)\simeq\Hom(Y,X)$ in $\kk$, naturally and compatibly
with composition. In particular the endomorphism algebras in $\kk$
are symmetric.
A tilting complex $T$ generates $\kk$ as a thick subcategory and
has $\Hom(T,T[n])=0$ for all $n\ne0$.

\paragraph{Mutation.}
Write $T=U\oplus V$ and take a left $\add U$-approximation
$a:V\to U_0$. Thus every map to $\add U$ factors through $a$.
Take the cone $V^+$, with triangle $V\to U_0\to V^+\to V[1]$.
Then $U\oplus V^+$ generates. For $n>0$,
\[
 \Hom(U,V^+[n])=0,\qquad \Hom(V^+,U[n])=0.
\]
The first follows immediately from the triangle. For the second
only $n=1$ needs the approximation property. Now
$\Hom(V^+,V[1+n])=0$ for $n>0$ by the same triangle, so
$\Hom(V^+,V^+[n])=0$. Symmetry handles $n<0$. Right mutation
uses the fibre $\operatorname{cone}(U_0\to V)[-1]$ of a right
approximation and the dual argument. Each step works for a set
of summands at once. Repeated summands may be removed. Conversely,
if the new complex is tilting, then the approximation property follows
by applying $\Hom(-,U)$ to the triangle for left mutation or
$\Hom(U,-)$ to that for right mutation. In the first case the
obstruction lies in $\Hom(V^+,U[1])$, and in the second it lies
in $\Hom(U,V^-[1])$, where $V^-$ is the fibre. Neither generation
nor vanishing requires minimality.

\paragraph{The equivalence on morphisms.}
For a basic tilting complex use the algebra
$A'=\End_{\kk}(T)$ with multiplication given by composition. Evaluation is
$\Phi_T=\RHom_A(T,-)$, with the right action by precomposition.
To describe the passage from the differential graded endomorphism
algebra to its cohomology in degree $0$, let
$E=\End_A^\bullet(T)$ and $T^\vee=\Hom_A^\bullet(T,A)$.
Then
\[
 T\ld_A T^\vee \simeq E,\qquad T^\vee\ld_E T\simeq A.
 \tag{2}
\]
For the first isomorphism use $t\otimes f\mapsto(u\mapsto t f(u))$,
which is an isomorphism since the terms of $T$ are finitely generated
projectives.
For the second the evaluation
$\RHom_A(T,Y)\ld_E T\to Y$ is an isomorphism for $T$, hence for
$Y=A$ by generation. It is a bimodule isomorphism in the derived
category since the map is bilinear and acyclicity is detected on
underlying complexes. Both $T$ and $T^\vee$ are perfect over $E$ on the respective sides
by applying the two Hom functors with $T$ to $A\in\thick(T)$.

Let $E_0=\tau_{\le0}E$, with the cycles in degree $0$. Since
$T$ is tilting, the maps $E\leftarrow E_0\to A'$ are
quasi-isomorphisms of differential graded algebras. For either map
$E_0\to R$, the bimodule maps
\[
 E_0\longrightarrow R,\qquad R\ld_{E_0}R\longrightarrow R
\]
are quasi-isomorphisms over $E_0$ and $R$, respectively. For the
second map, restriction to $E_0$ on one side suffices, and there
the assertion follows from the first map and the unit law.
Hence restriction and derived extension of scalars are inverse
to one another, also in the presence of a commuting action.
They preserve perfection on each side. Thus (2) gives the two
inverse bimodule identities over $A,A'$ for
$K=T^\vee\ld_{E_0}A'$ and $K^{-1}=A'\ld_{E_0}T$.
The action on the inverse image $T$ of the regular module is
the given action by chain maps modulo homotopy.
This determines the standard derived equivalence up to isomorphism.
Indeed a standard autoequivalence fixing the regular module
with its endomorphisms is given by a complex of bimodules with
cohomology concentrated in degree $0$, by evaluation on the regular module. That cohomology bimodule is
regular by the specified action. Given an isomorphism
$\End_\kk(T)\to A''$, use its inverse to make $\RHom_A(T,-)$
a complex over $A''$. Conversely, for a standard derived
equivalence to a basic algebra $A''$, the inverse image of its
regular module is a basic tilting generator $T$, since the
equivalence restricts to the categories of perfect complexes. Its action on
endomorphisms gives precisely the required algebra isomorphism.

\paragraph{The new algebra.}
Since $T$ is basic, $A'$ is basic. The pairing
$([P],[X])\mapsto\sum_n(-1)^n\dim_k\Hom(P,X[n])$ of perfect
with bounded complexes, in the bases of indecomposable projectives
and simple modules, has determinant of absolute value $1$ for $A$.
The equivalence induces integral isomorphisms on both Grothendieck
groups and preserves the pairing. For $A'$ the matrix is diagonal
with entries the dimensions of the endomorphism rings of the simple
modules, so all these dimensions are $1$. A projective simple in
this symmetric algebra would
form a semisimple block on its own. The resulting factor $\perf k$
in $\perf A$ must contain an indecomposable projective module in degree $0$
since these modules generate and each belongs to one of the orthogonal
factors. Its endomorphism ring would be $k$, impossible for a
nonsimple indecomposable projective by the map through its socle.
\par
\subsection{Extending a tilting complex from a corner}\label{ap:lifting:complete}

In $\kk=\perf A$ let $\rr=\thick(eA)$. Tensor product with
$eA$ induces an equivalence $\perf A_e\simeq\rr$. Indeed it is
fully faithful on projectives and hence on their bounded complexes.
Its image is closed under direct summands since $\perf A_e$ is
idempotent complete, and contains $eA$.

Applying the results of Hu and Xi~\cite[Propositions~4.1 and~4.3,
pp.~79 and~85]{ar14127301} to the opposite algebra, one can extend
a complex in $K^b(\add(eA))$ concentrated in nonpositive or in
nonnegative degrees, respectively, to a tilting complex.
Hu and Xi take a $\nu$-stable idempotent $e$, where $\nu$ denotes
the Nakayama functor, and require that restriction to $A_e$
give a tilting complex with self-injective endomorphism algebra.
Here the endomorphism algebra of such a complex is symmetric.
In the proof of Proposition~4.5, Hu and Xi~\cite[pp.~85--87]{ar14127301}
first shift the equivalence and then compensate for the shift.
The construction below extends a tilting complex of the corner directly for any shift
and specifies the images of the selected simple modules.

\begin{Appliftingprop}\label{ap:lifting:prop:complete}
Let $Q$ be any basic tilting complex generating $\rr$, including
any chosen shift. Then there are objects $Z_i$, one for each
selected $i$, such that $Q\oplus\bigoplus_i Z_i$ is a basic
tilting complex generating $\kk$. Moreover, under the resulting
standard derived equivalence the selected simple module at $i$
corresponds to the simple module at $Z_i$ in degree $0$.
\end{Appliftingprop}
\begin{proof}
Begin with $Y=P_i=iA$. Suppose the largest $n$ with
$\Hom(Q,Y[n])\ne0$ is positive. Take a right $\add Q$-approximation
$Q_0\to Y[n]$ and replace $Y$ by its cone shifted by $-n$.
The long exact sequence for $\Hom(Q,-)$ gives zero in degree $n$
by surjectivity and can change only degree $n-1$ besides it,
since $\Hom(Q,Q_0[j])=0$ for $j\ne0$. At a lowest nonzero
degree $n<0$ take the fibre of a left $\add Q$-approximation
$Y[n]\to Q_0$,
shifted back by $-n$. The map on $\Hom(Q,-)$ is injective by
duality with the surjection $\Hom(Q_0,Q)\to\Hom(Y[n],Q)$.
This gives zero in degree $n$ and can also change degree $n+1$.
The approximations exist by finite dimensionality. Repeating
these steps leaves only degree $0$, since the initial range of
degrees is finite and the two procedures never introduce degrees
of opposite sign. Split off all summands in $\add Q$ and call
the result $Z_i$. It satisfies $\Hom(Q,Z_i[n])=0$ for $n\ne0$.
It is isomorphic to $P_i$ in $\kk/\rr$, and the triangles give
generation together with $Q$ and the other $Z_j$.

To prove the remaining vanishing, let $X,Y$ satisfy
$\Hom(Q,X[n])=\Hom(Q,Y[n])=0$ for $n\ne0$. Then
\[
 \Hom_\kk(X,Y[n])\longrightarrow\Hom_{\kk/\rr}(X,Y[n])
 \tag{3}
\]
is bijective for $n>0$ and surjective with kernel the maps through
$\add Q$ for $n=0$. For $U\in\rr$ use the triangle
$U_{\le}\to U\to U_{>}\to U_{\le}[1]$ defined as follows.
Here $U_{\le}$ is built from $Q[k]$ with $k\le0$ and $U_{>}$ from
$k>0$. Indeed use Section~\ref{ap:lifting:tilt} in $\rr$ and take the subcomplex in
cochain degrees $\ge0$. Write a morphism in the quotient as
a roof $X\leftarrow X'\to Y[n]$ with cone $U$ of the first map.
The map $X\to U$ factors through $U_{\le}$, since
$\Hom(X,U_{>})=0$ by symmetry. Its lift to $U_{\le}$ has fibre
$X''$ with maps to $X'$ and $X$ whose cones belong to $\rr$.
The composite $X''\to X'\to Y[n]$ extends over $X$ because
$\Hom(U_{\le}[-1],Y[n])=0$. Conversely, a map killed in the
quotient vanishes after precomposition with a morphism whose cone
$U$ belongs to $\rr$. It thus factors through $U$, hence through $U_{\le}$ by
the same argument. This gives zero for $n>0$. At $n=0$ the map
from $U_{\le}$ to $Y$ factors through the quotient in degree
$0$, since the subcomplex in degrees $\ge1$ has no maps to $Y$.
This proves (3).

Apply (3) first to $P_i,P_j$ with $eA$, then to $Z_i,Z_j$ with
$Q$. The groups $\Hom_\kk(Z_i,Z_j[n])$ therefore vanish for $n>0$,
and by symmetry also for $n<0$.
The images of the $P_i$ are nonzero, distinct and indecomposable
in the quotient since factorisations through $\add(eA)$ are radical.
Any extra summand of $Z_i$ belongs to $\rr$. There it evaluates at
$Q$ to a perfect complex with cohomology concentrated in degree $0$.
Its module is projective by self-injectivity, so the summand would
have been split off. Thus the tilting complex is basic.
For a selected simple module $S_j$ every shift is right
orthogonal to $\rr$ in $\Db(\mods A)$. Thus
$\Hom(Z_i,S_j[n])\simeq\Hom(P_i,S_j[n])$ is one-dimensional
for $i=j$ and $n=0$, and zero otherwise. Evaluation therefore
gives the simple module at $Z_j$ in degree $0$.
\end{proof}

\paragraph{Mutation with minimal approximations.}
For a basic tilting complex as in Section~\ref{ap:lifting:tilt} take minimal approximations
separately for the summands $V_i$ using the same $U$. For $U=0$
the mutations are shifts of the whole complex. Suppose $U\ne0$.
Under evaluation at the original tilting complex, $\thick(U)$
corresponds to the thick subcategory generated by the projectives
at the summands of $U$. Thus (3) applies with $U$ in place of $Q$.
Modulo $\thick(U)$ the cones of the left approximations are the distinct indecomposables
$V_i[1]$. Any extra summand of a cone lies in $\thick(U)$, hence
in $\add U$ since evaluation at $U$ gives
a perfect complex with cohomology concentrated in degree $0$.
Its inclusion lifts through $U_0$ since
$\Hom(U,V_i[1])=0$. Projecting back therefore splits off a summand
of $U_0$ on which the approximation has zero component, contrary
to minimality. The right case is dual.

\par
\subsection{Restriction of the complex of bimodules to the corners}\label{ap:lifting:same}

Let $K$ give the derived equivalence $A\to A'$ just constructed,
and let $e'$ be the sum of the primitive idempotents of $A'$ for
the indecomposable summands of $Q$. Write $C=A'_{e'}$ and
$J=K^{-1}\simeq DK$. The isomorphism
$J\simeq DK$ follows by tensor--Hom adjunction and symmetry.

\paragraph{Derived restriction.}
The inverse sends $e'A'$ to $Q$. Thus $e'J$ belongs as a right
complex to $\thick(eA)$ and $eK$ belongs to $\thick(e'A')$.
By duality $Ke'\in\thick(Ae)$ and $Je\in\thick(A'e')$ on the left.
In particular $eKe',e'Je$ are each perfect on both sides.
The evaluation
\[
              Ae\ld_{A_e} eKe'\longrightarrow Ke'
\]
is an isomorphism. Indeed the map $Ae\ld_{A_e}eX\to X$ is an
isomorphism for $X=Ae$ and hence for every $X\in\thick(Ae)$,
in particular for $X=Ke'$. The map is an isomorphism with the other action
as well since forgetting that action detects acyclicity. Likewise
$A'e'\ld_C e'Je\simeq Je$. Hence
\[
 (eKe')\ld_C(e'Je)\simeq e(K\ld_{A'}J)e\simeq A_e,
 \qquad
 (e'Je)\ld_{A_e}(eKe')\simeq C .
 \tag{4}
\]
This is the chosen equivalence of the corners. Its inverse takes
the indecomposable projectives of $C$ to the summands of $Qe$
over $A_e$ with the original action by chain maps modulo homotopy.
Indeed the isomorphism $C\simeq\End_\kk(Q)$ is induced by the
action on $e'J$, and restriction by $e$ is fully faithful on
$\rr$. This determines the standard equivalence by
Section~\ref{ap:lifting:tilt}. For every bounded complex $Y$ of
right $A$-modules there is a natural isomorphism
\[
       (Y\ld_A K)e' \simeq Ye\ld_{A_e}eKe'.                 \tag{5}
\]

\begin{Appliftinglemma}\label{ap:lifting:lem:roof}
Let $K$ induce the equivalence constructed above. Then there
is a bimodule $M$, projective on each side, inducing the
stable functor of $K$, such that $eMe'$ induces that of $eKe'$.
Both natural isomorphisms arise from the same diagram in the derived category of bimodules.
Moreover, $M$ and $DM$ send the selected simple modules to
the corresponding simple modules up to isomorphism of modules.
\end{Appliftinglemma}
\begin{proof}
Consider projective bimodules which are sums of
$Ai\otimes_k jA'$ with $i\le e$ and $j\le e'$. Their
restrictions to the corners are projective bimodules.
Take a minimal resolution $P^\bullet$ of $K$ by projective
bimodules, bounded above. Minimal resolutions here exist by splitting off
contractible complexes in consecutive degrees, starting at the highest degree. Each term
of $P^\bullet$ in strictly positive degree is a sum of bimodules of this form.

Indeed, tensor on the left with a selected simple right module $S_i$.
As in the argument for the initial stable equivalence, the
resulting complex of projective right modules is minimal.
For $S_i$ a summand $Ai\otimes_k jA'$ contributes
$jA'$ after tensoring. The result represents a simple module in
degree $0$, so a highest nonzero term in positive degree would
be hit by a split epimorphism, contradicting minimality. For the other
end use $K\ld_{A'}DS'_j\simeq DS_i$. Indeed dualising
$S'_j\ld_{A'}J\simeq S_i$ gives this identity since $J$ is
perfect over $A'$ on the left and $DJ\simeq K$. The argument on the right excludes
all summands of positive terms with $j$ selected.

Let $U$ be the quotient of $P^\bullet$ by its subcomplex in strictly positive
degrees. The cone of $K\to U$ is perfect and consists,
up to isomorphism, of bimodules of the indicated form.
Tensoring with a selected simple module on either side kills
this cone. Thus $U$ has the same images on these modules as
$K$ and is still perfect on each side.

\par
Now resolve $U$ by a minimal complex $I^\bullet$ of injective
bimodules, bounded below. These bimodules are also projective. On each side separately
$I^\bullet$ is homotopy equivalent to a bounded complex of projectives.
Indeed such a complex exists by perfection and is injective termwise
by symmetry, so the two bounded-below complexes of injectives are homotopy
equivalent. Consequently tensoring $I^\bullet$ on either side computes
the corresponding derived tensor product. Equivalently, one may first resolve the
simple module and use the homotopy equivalence on the relevant side with a bounded
complex of projectives to see that the natural map is a quasi-isomorphism.

The tensor complexes for the selected simples are again minimal
and have cohomology only in degree $0$. A lowest negative term would
map injectively out of an injective and hence split. Thus all
strictly negative terms of $I^\bullet$ are sums of
$Ai\otimes_k jA'$ with $i\le e$ and $j\le e'$.
Let $M=\ker(d_I^0)$. Since $U$ has zero positive cohomology, the
complex $I^\bullet$ is exact in every degree $n>0$.
On either side a contracting homotopy in high degrees gives
projective cycles there. The exact sequences
$0\to\ker d_I^n\to I^n\to\ker d_I^{n+1}\to0$ for $n\ge0$
then split successively on each side. Thus $M$ is projective
on each side. In $\tau_{\le0}I^\bullet$ the inclusion of $M$
in degree $0$ has quotient the complex of strictly negative terms.

This constructs a diagram
\[
                         K\longrightarrow U\longleftarrow M
                         \tag{6}
\]
in the derived category of bimodules. Both cones are isomorphic to
bounded complexes of projective bimodules of the indicated form. Tensoring by
selected simples kills these cones. This proves the assertions about images of simple modules
for $M$ and, by duality, $DM$. Each arrow in (6) is invertible
modulo perfect bimodules, both before and after restriction to the corners. Tensoring
gives natural isomorphisms of triangle functors in the stable
categories.

In fact $K$ can be represented by a bounded complex with $M$ in
degree $0$, the negative terms of $I^\bullet$ and the positive
terms of $P^\bullet$. Write $P^{>0}$ for the positive subcomplex.
In the triangle $P^{>0}\to K\to U\to P^{>0}[1]$ represent the
last arrow by a chain map
$\tau_{\le0} I^\bullet\to P^{>0}[1]$. This is possible since
the target is a bounded complex of injective bimodules. Its fibre
has the asserted terms. After cancellation, every term in nonzero degree is still a sum of
$Ai\otimes_k jA'$ with $i\le e$ and $j\le e'$.
\end{proof}

\paragraph{Compatibility on maps.}
For each term $L$ of (6) the evaluation map
\[
 Ae\ld_{A_e}eLe'\longrightarrow Le'
\]
is an isomorphism, as for $K$ in (5). Indeed this holds also
for each cone, since every summand of its terms has the indicated
form, and hence for $U$ and $M$ by the triangles. Naturality in
$L$ shows that (6) intertwines multiplication for $M$ with derived
evaluation for $K$. In particular tensoring with $eMe'$ gives
the stable functor of the chosen tilting complex on the corner,
up to a natural isomorphism. This applies to the maps used to
form cones. An arbitrary perfect complex of bimodules need not remain
perfect on restriction.

\paragraph{Composition with the derived equivalences.}
Apply (6) on both sides of the given stable equivalence. Write
$M_A,M_B$ for the bimodules in (6) on the two sides and $M$
for the current normalised bimodule. The composite equivalence
on the stable categories of the two new algebras is given by
\[
                DM_A\otimes_A M\otimes_B M_B .
\]
The dual induces its inverse by Section~\ref{ap:lifting:stable}.
For the first factor use the dual of (6). Its cones again have
projective terms with both indices among the remaining vertices,
by symmetry.
By Proposition~\ref{ap:lifting:prop:cuts} and (4), (6), its
restriction gives the specified composite on the corners.
The previously selected simple modules correspond up to
isomorphism in both directions. Normalising the composite preserves
its stable functor on the corners by
Proposition~\ref{ap:lifting:prop:cuts}. This holds for any given
isomorphisms of the new corner algebras with the
chosen basic algebras, by the uniqueness in Section~\ref{ap:lifting:tilt}.
\par
\subsection{Recovering modules from their restrictions}\label{ap:lifting:back}

\begin{Appliftinglemma}\label{ap:lifting:lem:proj}
Let $W$ be a right $B$-module and $j\le f$ a primitive
idempotent. Then the multiplicity of $jB$ as a direct
summand of $W$ equals that of $jBf$ as a direct summand of $Wf$.
\end{Appliftinglemma}
\begin{proof}
Both restriction maps
\[
 \Hom_B(jB,W)\to\Hom_{B_f}(jBf,Wf),\qquad
 \Hom_B(W,jB)\to\Hom_{B_f}(Wf,jBf)
\]
are bijective. The first is evaluation at $j$. For the second
use $jB\simeq D(Bj)$ and $jBf\simeq D(fBj)$ with the restricted
symmetrising form. Both spaces are then naturally isomorphic to $D(Wj)$.
Thus a split inclusion and its retraction lift, and their product
on the projective is still the identity by faithfulness there.
Apply this also to finite direct sums.
\end{proof}

\paragraph{Recognition.}
Let $A,B$ denote the algebras before restriction and $S$ a simple
$A$-module with $Se\ne0$. Its image $V$ under the normalised
bimodule is indecomposable and has no projective summand. In the stable category there are no nonzero morphisms
in either direction between $V$ and any selected simple $B$-module,
since the corresponding simple $A$-modules are distinct. Thus
all module homomorphisms in either direction vanish by the splitting argument after
(1). Neither the head nor the socle of $V$ contains a selected
simple module. By Lemma~\ref{ap:lifting:lem:proj} the module
$Vf$ has no projective summand, and by (1) it is stably
isomorphic to the image of $Se$.

Suppose that this image is stably isomorphic to a simple
module. Then $Vf$ is simple. By exactness of restriction,
exactly one composition factor of $V$ has nonzero restriction
to $B_f$. Both a simple submodule and a simple quotient of
$V$ must have this property. If the quotient map vanished on
the submodule, then its kernel and its image would each contribute
such a factor. Thus the submodule maps isomorphically to the
quotient and splits off. Since $V$ is indecomposable, $V$ is
simple. The normalised inverse sends $V$ to $S$.

More generally, let $V,W$ be right $B$-modules without projective
summands and with no selected simple module in their heads or
socles. An isomorphism $Vf\simeq Wf$ in the stable category gives an isomorphism
of modules over $B_f$ by Lemma~\ref{ap:lifting:lem:proj}. It
follows that $V\simeq W$. Indeed the composite
\[
 Vf\otimes_{B_f} fB\longrightarrow V
       \longrightarrow\Hom_{B_f}(Bf,Vf)
\]
is the natural map $w\otimes b\mapsto(x\mapsto wbx)$, determined
by $Vf$. Its first arrow is onto by the head condition and its
second injective by the socle condition. Its image recovers $V$.
The same argument applies in the reverse direction.

\paragraph{Restriction of morphisms.}
Suppose that no selected simple module occurs in the head of
$X$ or in the socle of $Y$. Then the map
$\Hom_B(X,Y)\to\Hom_{B_f}(Xf,Yf)$ is bijective. Indeed a map
on the corner lifts from $Xf\otimes_{B_f} fB$ to $Y$ by adjunction.
The kernel of evaluation onto $X$ restricts to zero, so the lift
annihilates that kernel by the socle condition. Uniqueness follows
from surjectivity of evaluation. Under this bijection maps through
projectives over $B_f$ are precisely the restrictions of maps
through $\add(fB)$, by the two maps of Lemma~\ref{ap:lifting:lem:proj}.
If the first two terms of a projective presentation of $X$
belong to $\add(fB)$ and the socle of $Y$ contains no selected
simple, then restriction also induces an isomorphism on $\Ext^1(X,Y)$.
Indeed, apply the assertion on Hom to the first kernel of the
presentation and take the quotient by maps extending over
the first projective.

\paragraph{Conclusion of the theorem.}
All pairs chosen at a given step correspond simultaneously
under the same normalised bimodule. If all the simples on one side
correspond, so do all those on the other. Indeed the inverse image of
an unpaired simple on the other side would be a nonzero
module without projective summands and with no nonzero stable homomorphisms from simples, contradicting
the inclusion of a simple submodule. While simples remain unpaired,
the chosen pairs can be deleted by
Proposition~\ref{ap:lifting:prop:cuts}. Once all simple modules
correspond, the normalised bimodule induces a Morita equivalence.
For indecomposable algebras this is Linckelmann's criterion
\cite[Theorem~2.1(iii), p.~89]{hfLinck}. For algebras without semisimple
direct factors see Hu and Xi~\cite[Proposition~3.3, $(2)\Rightarrow(1)$, p.~74]{ar14127301}.
A direct verification also shows that the two tensor products are the regular bimodules. Write
$M\otimes_B DM\simeq A\oplus H$ with $H$ projective as a bimodule.
For every simple right $A$-module $S$, $(S\otimes_A M)\otimes_B DM\simeq S$ as modules. Thus tensoring on the left with each
simple module kills $H$, whence $H=0$ by Nakayama's lemma.
The reverse product is treated in the same way.

As in the recognition argument of Craven and Rouquier
\cite[\S3.2.1, p.~8]{ar10101378}, compose this Morita equivalence with
the derived equivalences on the source and the inverses of those
on the target. In the singularity category of bimodules the two
sets of changes cancel with their inverses by (6). Removing a
projective bimodule summand at any step leaves the object of that
category unchanged. If the initial object was a complex, its replacement
by a bimodule in Section~\ref{ap:lifting:stable} was also an
isomorphism there. Thus the resulting two-sided tilting complex
represents the original object in that category and induces $F$
on the stable categories.
\hfill$\square$
\par
\subsection{Projective covers and shifts under the equivalences}\label{ap:lifting:rules}

\paragraph{Restriction of a projective cover.}
Let $P_i$ be the projective cover of a selected simple module and
$T=Q\oplus\bigoplus_i Z_i$ the tilting complex in
Proposition~\ref{ap:lifting:prop:complete}. The restriction of the
new projective at $Z_i$ is $\Hom_\kk(Q,Z_i)$ as a right
$\End_\kk(Q)$-module. It has no projective summand by
Lemma~\ref{ap:lifting:lem:proj} applied to $\End_\kk(T)$.
Since $\Hom_\kk(Q,Z_i[n])=0$ for $n\ne0$, this module represents
$\RHom_A(Q,Z_i)$. The triangles for the approximations and splittings give a
sequence of maps, in either direction, joining $P_i$ to $Z_i$
with cones in $\rr$. Evaluation at $Q$ takes these cones to
perfect complexes, so the restriction of the projective represents the
same object in the singularity category as
\[
             \RHom_A(Q,P_i)\simeq\Phi_{Qe}(P_i e).                 \tag{7}
\]
The isomorphism in (7) holds in the derived category by adjunction,
since $Q\simeq Qe\ld_{A_e}eA$. In particular
the restriction of the new projective at $Z_i$ can be computed
from $P_i$ and the summands of $eA$ before the change.
For $Y\in\kk$, a projective summand of $\Hom(Q,Y)$
lifts to a summand in $\add Q$ of $Y$, by evaluation on maps from
$\add Q$ and duality for maps into it, using the
trace pairing in Section~\ref{ap:lifting:tilt}. The lifted product is the identity
by faithfulness on $\add Q$.

\paragraph{Covers, envelopes, and shifts.}
Within a fixed corner a map with perfect cone becomes an
isomorphism in the singularity category. Before a deletion take
the representatives without projective summands on both sides.
For a corresponding pair of modules their restrictions then
correspond by (1) and the calculation of projective summands
following Proposition~\ref{ap:lifting:prop:cuts}.

Restriction need not induce a functor on stable categories.
Indeed, the identity of a projective $P$ at a deleted vertex is zero in the stable category of $A$.
Its restriction is nonzero in the stable category of $A_e$ whenever
$Pe\ne0$, by Lemma~\ref{ap:lifting:lem:proj}.
For a given module map, (1) compares its restriction with the
restriction of its image under tensoring with $M$. To change representatives
of a morphism in the stable category one must show that their difference still factors
through a projective after restriction. For comparing cones in
a space of stable homomorphisms of dimension $1$ after restriction, it suffices
to show that both maps remain nonzero there.

A projective summand in $\add(eA)$ may be left in the
calculation. To move a shift across a deletion, it suffices
that the intervening covers for syzygies or envelopes for cosyzygies
all have this support. Restriction preserves their short exact
sequences and these projectives remain projective-injective.
In fact a projective cover with source $P\in\add(eA)$ remains
a cover, since $(P\rad A)e=(Pe)\rad(A_e)$, so its restricted kernel
lies in the radical. Dually the corresponding injective envelopes
remain envelopes. For the stable isomorphism, minimality is unnecessary.
More generally use
a diagram of maps with perfect cones which remain perfect after
restriction, starting with the representative without projective summands.
For a bounded complex one can remove its highest nonzero cohomology group in positive degree
by mapping in a projective cover placed in that degree and taking
the cone. Dually use an envelope and a fibre in the lowest negative
degree with nonzero cohomology. The maps exist by projectivity or injectivity. Each step
affects only that degree and its neighbour towards degree $0$.
Before restricting, check which projective covers and injective hulls occur and the
projective summands of the final module separately.

\paragraph{Signs.}
Suppose $Q$ is the chosen tilting generator and
$\Hom(Q,Y[n])$ has dimension $1$ for $n=d$ and vanishes
otherwise. Then $\Phi_Q(Y)$ is $S[-d]$, where $S$ is the
simple module at the unique summand supporting the nonzero maps.
More generally
\[
 \Phi_{Q[s]}(Y[a])\simeq\Phi_Q(Y)[a-s],
 \qquad S[-d+a-s]\simeq\Omega^{d+s-a}S\quad\text{stably}.
 \tag{8}
\]
The isomorphism of endomorphism algebras is induced by the shifted chain maps.
Thus shifting the source projectives by $[s]$ and the target
projectives by $[t]$ changes the composite on the stable categories
by $[s-t]$, or $\Omega^{t-s}$, since the inverse equivalence is
used on the source. Equal shifts cancel.
\par
\subsection{Morphisms after restriction and summands of cones}\label{ap:lifting:morph}

\paragraph{Restriction of morphisms in the derived category.}
Let $e$ correspond to deletion of the simple module $S$. Suppose $X,Y\in\Db(\mods A)$
satisfy
\[
 \Hom(X,S[j])=\Hom(S,Y[j])=0\quad(j<0).
\]
If one of the two spaces also vanishes for $j=0$, then
restriction induces an isomorphism on $\Hom(X,Y[j])$ for $j<0$.
If both vanish for $j=0$, then the same holds in degree $0$.

Indeed, in $D^-(\mods A)$ form the triangle
\[
 Xe\ld_{A_e} eA\longrightarrow X\longrightarrow Z\longrightarrow (Xe\ld_{A_e} eA)[1].
\]
The first term is left orthogonal to all shifts of $S$ by adjunction,
and the cohomology of $Z$ has only $S$ as a possible composition
factor. Assume without loss of generality that $Z$ is nonzero. Its highest nonzero
cohomology, in degree $d$ say, gives a nonzero map
$Z\to S[-d]$ by truncation and a simple quotient. Since
$\Hom(Z,S[l])\simeq\Hom(X,S[l])$ for all $l$, $d\le0$,
with $d<0$ when $\Hom(X,S)=0$. To compute maps from $Z$ to
$Y[j]$ and $Y[j+1]$, it suffices to truncate sufficiently far to the left
by boundedness of $Y$ and the vanishing of maps from
$D^{\le m}(\mods A)$ to $D^{\ge m+1}(\mods A)$ for any $m$.
The finite truncation is built by extensions from $S[a]$ with
$a\ge-d$. For $j<0$, $j+1-a\le0$, with equality possible
only for $j=-1$ and $d=a=0$, when $\Hom(S,Y)=0$. For $j=0$
under the stronger hypotheses, $a\ge1$ and
$\Hom(S,Y)=0$. Thus both groups of maps from $Z$ vanish in the
asserted ranges. The triangle and adjunction give the result.

Here is another criterion for vanishing in degree $0$.
Suppose that $\Hom(X,Y)=0$ and that the images of $Xe,Ye$ in
$D_{\sg}(A_e)$ have zero Hom in this direction, for instance
because they correspond to distinct simple modules under a
stable equivalence. Every derived map $Xe\to Ye$ then vanishes
after precomposition with some map into $Xe$ whose cone is perfect.
By the associated triangle it factors through that cone, which comes from an object
$R\in\rr$. Restriction is fully faithful on maps with one
argument in $\rr$. For the source argument this follows from
evaluation at $eA$ and for the target argument from
$eA\simeq D(Ae)$ and $A_e\simeq D(A_e)$, then by triangles and
summands. Thus both maps in the factorisation lift through $R$.
Their composite is zero by hypothesis. This proves
$\Hom(Xe,Ye)=0$ and the same vanishing after a standard derived
equivalence of the corner.

\paragraph{Summands of a cone in the stable category.}
A stable equivalence of Morita type preserves triangles and
direct summands. If the space of stable homomorphisms between two objects
has dimension $1$, then the cones of any two nonzero morphisms in this space
are isomorphic by rescaling the source. To distinguish
summands one may use dimensions of spaces of stable homomorphisms and,
when the Cartan matrices are nonsingular, the following pairing.

Use column vectors. Write $X,X'$ for the matrices on classes of
simple modules of the functors given by $M,DM$, respectively.
By adjunction $X'$ is the transpose of the matrix on projectives
of the functor given by $M$. When the Cartan matrices $C_A,C_B$ are nonsingular,
the calculation of \eqref{eq:stablecartan}, applied to the opposite
algebras, gives
\[
 X^{\mathrm{t}} C_B^{-1}X=C_A^{-1}X'X=C_A^{-1}+Z .
\]
Here $Z$ is integral. Indeed the columns of $Z$ give the
multiplicities of the projectives contributed by the projective
bimodule summand of $M\otimes_B DM$ on tensoring with each simple
module. The calculation uses splitness and symmetry and does not
require indecomposability. If an indecomposable projective summand is added, the
composition multiplicities change by the corresponding column
of the Cartan matrix.
Thus the pairings given by $C_A^{-1},C_B^{-1}$ modulo $\mathbb{Z}$
depend only on the classes in the stable Grothendieck groups and
are preserved by the equivalence.
\par
\subsection{The two sign conventions in use}\label{ap:lifting:applications}

\paragraph{At $7$.}
The mutations in Appendix~\ref{app:start} at the complement
of $I$ use shifts $[1],[-1]$ of the resulting tilting complexes
for $R(I),L(I)$, respectively. Write $\rho_J,\lambda_J$ for
evaluation at the unshifted right and left mutations at $J$.
For $r(I),\ell(I)$ in Appendix~\ref{app:end} the mutation is at
$I$ itself. With the complement taken in the current set of
vertices the induced functors on stable categories satisfy
\[
\begin{array}{ll}
 R(I)=\Omega\,\rho_{I^c}, & L(I)=\Omega^{-1}\lambda_{I^c},\\
 r(I)=\Omega^{-1}R(I^c)=\rho_I, &
 \ell(I)=\Omega L(I^c)=\lambda_I .
\end{array}                                                   \tag{9}
\]
Indeed evaluation reverses the shift by (8), and $[-1]=\Omega$
in the stable category.

For the first formula of (9) let $U=\bigoplus_{i\in I}P_i$ and
$Q=U\oplus\bigoplus_{i\notin I}Q_i$, with $Q_i=[U_i\to P_i]$
in degrees $0,1$ given by a minimal right $\add U$-approximation.
For a module $Y$ take a right $\add U$-approximation $p:P\to Y$
and let $Z=[P\to Y]$ in degrees $0,1$. Thus $\Hom(U,p)$ is
surjective. The complex $\Hom^\bullet(Q,Z)$ has cohomology only
in degree $0$. Indeed every map $Q^0\to Y$ factors through $p$,
which gives vanishing in degree $1$. For a cocycle of degree
$-1$ each component $v:P_i\to P$ vanishes on the image of $U_i$.
Thus $vu=0$ for every $u:P\to P_i$ by the approximation property,
so $v=0$ by the trace pairing in
Section~\ref{ap:lifting:tilt}. Taking cohomology in
degree $0$ with the action by precomposition gives $R(I)Y$ stably,
since $Z\simeq Y[-1]$ modulo perfect complexes. Duality over the
opposite algebra interchanges right and left approximations and
reverses the shift, giving the formula for $L(I)$.

By Section~6 of Appendix~\ref{app:end}, the two remaining simple modules
have images $\Omega^n S_i,\Omega^n S_j$ with the same exponent
$n$. Shifting the projectives for $F_4(2){:}2$ by $[-n]$ applies
$\Omega^{-n}$ to these images by (8).

\paragraph{At $11$.}
For the principal block of the Monster use the stable equivalence
of Appendix~\ref{app:stable} as in Section~\ref{sec:sporadic}.
Use the shifts of the projectives in Appendices~\ref{app:mmiddle}
and~\ref{app:mcheck}, in the order Monster, normaliser. They are
$[6],[-1]$ after pairs $39$ and $40$. At pair $41$ the further
shift $[2]$ on the normaliser side gives $[6],[1]$.
Use the notation of Appendix~\ref{app:mlast} under
\emph{Two pairs of modules}. The modules $M_s,M_g$ obtained from
the covers at $22,48$ by the successive changes of projectives,
removal of projective summands and restrictions in
Appendix~\ref{app:mcheck} correspond, as do the restrictions
$K_s,K_g$ of the summands $K,K'$.
Shifting the normaliser projectives by $[-1]$ applies
$\Omega^{-1}$ to the images there. Since the stable equivalence
commutes with $\Omega$, the following pairs now correspond.
\[
 \Omega^{-3} M_s\longleftrightarrow\Omega^{-4} M_g,\qquad
 \Omega K_s\longleftrightarrow K_g .
\]
Thus the four images in Appendix~\ref{app:mlast} are compared
under one stable equivalence with total shifts of the projectives $[6],[0]$. The
pairing of Section~\ref{ap:lifting:morph} and dimensions of spaces
of stable homomorphisms distinguish the summands of the cones.

\par\endgroup

\clearpage\section{\texorpdfstring{The Baby Monster and the Monster at $p=7$}{The Baby Monster and the Monster at p=7}}\label{app:bm}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\B\relax\newcommand{\B}{\mathbb{B}}
\let\M\relax\newcommand{\M}{\mathbb{M}}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
\let\He\relax\newcommand{\He}{\mathrm{He}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\st\relax\newcommand{\st}{\simeq_{\mathrm{st}}}
Use a splitting $7$-modular system for the groups in question
with complete valuation ring $\OO$ and residue field $k=\overline{\mathbb{F}}_7$.
Let $z$ be an involution of class $2A$ in $\M$, $H=2.\B=\Cent_\M(z)$,
$Z=\langle z\rangle$, and $Z\times T\le H$ with $T=\Th$.
Write $A_1,A_2$ for blocks $1,2$ of the Baby Monster, respectively.
Regard their modules as $H$-modules by inflation along $H\to H/Z$.
Write $D=\M[2]$, $S=H[73]$, $C=T[1]$.
Number ordinary irreducible characters and blocks as in
\href{https://www.math.rwth-aachen.de/~Thomas.Breuer/ctbllib/}{GAP Character Table Library}~\cite{CTblLib}.
Write $b_i,m_i,\chi_i,\theta_i$ for the ordinary irreducible characters of $\B,\M,H,T$, respectively. A superscript $0$ denotes restriction to $7$-regular elements.
Appendix~\ref{app:inclusion} describes the inclusion $Z\times T\le H$
and the two stable equivalences $Y,Y'$ from $S$ to $C$. Use
the Brauer quotients and tensor products in (1)--(5) of that appendix.
Appendix~\ref{app:th} gives the stable equivalence
$\mathcal{F}$ from $C$ to the principal block of $F_4(2){:}2$
and computes the images under $\mathcal{F}Y$ of several simple
modules of $S$.
In that appendix only the proof concerning the lift of $D_*$ uses
the Monster. The calculation there for $\theta_{11}$ is independent
of that proof.
Whenever $\chi_i^0$ is irreducible, write $s_i$ for the simple module
with this Brauer character. Also use other irreducible Brauer
characters to denote the corresponding simple modules.
Let $P$ be the common Sylow $7$-subgroup of $H$ and $T$ described below.
Let $W$ be the Green correspondent in $T$ of the nontrivial linear
character of $\Norm_T(P)/P$ of order $2$, inflated to $\Norm_T(P)$.
By Appendix~\ref{app:inclusion}, $Y(s_{187})=k$ and
$Y'(s_{187})\st W$, and the module $N_*=Y'^\vee(k)$ has a lift of character
$\chi_{188}+\chi_{201}$. Here $\st$ denotes isomorphism in the stable
category and the dual bimodule has its sides reversed.

Let $D_*$ be the nonprojective part of the projection to $S$ of
the tensor product of $s_{186}$ with the inflation of the endotrivial
module for $\B$ corresponding to the sign in Appendix~\ref{app:th}.

Use induction from $H$ to $\M$ on $A_2$ followed by projection
to $D$, restriction from $\M$ to $H$ on $D$ followed by projection
to $S$, and restriction from $H$ to $T$ on each $A_i$ followed
by projection to $C$.
\paragraph{Claim.}
The following assertions hold.
\begin{enumerate}
\item The indecomposable summands of vertex $\Delta P$ in these bimodules are
respectively $I$, the pair $X,X'$, and $R_i$. Each occurs
once and is self-dual as a module for the direct product. Each
induces a splendid stable equivalence of Morita type.
\item There is an ordering of $X,X'$ such that, modulo projective bimodules,
\[
 XI\st Y'^\vee R_2,\qquad X'I\st Y^\vee R_2 .                         \tag{1}
\]
\item With this ordering, $I$ and $I^\vee$ take the simple modules in
the first two columns of (2) to each other. The last two columns give
the images of the second column under $X$ and $X'$ after removal
of projective summands.
\[
\begin{array}{cc|cc}
 A_2&D&X&X'\\\midrule
 b_2^0&m_{10}^0&s_{185}&s_{195}\\
 b_{10}^0&m_{13}^0&s_{187}&N_*\\
 b_4^0&m_{15}^0&s_{186}&D_*
\end{array}                                                        \tag{2}
\]
\end{enumerate}
The choices in (1) are made before lifting the stable equivalence for $S$.

\subsection*{The normalisers and centralisers of $P$}
By An and Wilson~\cite[Proposition~4.1, Table~1,
Lemma~4.3(c) and proof of Theorem~4.4]{AW10} and~\cite[\S3, Table~1,
pp.~123--124]{AW04}, with the inclusion of Appendix~\ref{app:inclusion}, the radical subgroup $P$ whose nonidentity elements
lie in class $7A$ is a defect group for the unique Monster
block of defect $2$. It is Sylow in $H$ and $T$. With
$E=3\times 2\mathfrak{S}_4$, $E_0=3\times\mathrm{SL}_2(3)$,
$K=\mathrm{PSL}_2(7)$,
\[
 \Norm_\M(P)=(P:E)\times_{C_2}\mathrm{PGL}_2(7),\quad
 \Norm_H(P)=(P:E)\times_{C_2}D_{16},\quad \Norm_T(P)=P:E .
\]
For the first equality, use the construction in~\cite[\S3,
pp.~123--124]{AW04}. In the product of the affine group $P:E$
on $49$ points and $\mathrm{PGL}_2(7)$ on eight points one takes
the subgroup on which the two quotient maps to $C_2$ agree.
Centralising $z\in K$ then gives the second equality, as in
Appendix~\ref{app:inclusion}. The same $P$ may be used in this
construction since all Sylow $7$-subgroups of $H$ are conjugate in $H$.
The centralisers of $P$ are $P$ times $K,D_8,1$, respectively. The common
complement from $T$ projects to $1$ on $E_0$ and an outer reflection
$t$ otherwise. Write $\epsilon$ for the nontrivial character of $E/E_0$.
Let $D_m$ denote the dihedral group of order $m$.
Use $D_{16}=\langle r,d\rangle$, $D_8=\langle r^2,d\rangle$,
with $r$ a rotation, $d$ a reflection and $z=r^4$.
The following table gives the unique simple module of the
corresponding block of the centraliser of $P$, regarded as a
module for $K$, $D_8$ or the trivial group, and its degree.
\[
\begin{array}{c|ccccc}
 &D&A_1&A_2&S&C\\\midrule
 \text{simple module}&V&1&\lambda&\rho&1\\
 \text{degree}&7&1&1&2&1
\end{array}
\]
Here $V$ is the Steinberg module of $K$, extended to $\mathrm{PGL}_2(7)$
on the subspace of the permutation module on eight points where
the sum of the coordinates is $0$. It is the unique projective
simple $kK$-module up to isomorphism. Indeed double transitivity
gives an irreducible ordinary character of degree $7$ on this
subspace. It is the only irreducible character of defect $0$ in
the table of $K$~\cite{CTblLib}. On restriction to a Sylow $7$-subgroup
the eight points give a fixed point and a regular orbit, so the
augmentation module restricts to the regular module. By
Appendix~\ref{app:inclusion}, $\lambda$ extends to $D_{16}$ with
$\lambda(r)=\lambda(d)=-1$, $\lambda(t)=1$, and $\rho$ is faithful.
It has two extensions to $D_{16}$, both self-dual and differing by
$\epsilon$. Tensoring with $\lambda$ exchanges them. Fix the extension
$\mathcal{L}$ of $\rho$ given by $s_{187}(P)$. The Brauer quotient
of $Y$ at $\Delta P$ involves the dual of $\mathcal{L}$ on the source side.

Indeed $D_8$ acts regularly on the eight points since the point
stabiliser in $K$ has odd order. In $V$ the trivial character does not occur,
$\lambda$ occurs once and $\rho$ twice. The $D_{16}$ stabiliser
of a point has order $2$ generated by an outer reflection, conjugate
to $t$. Reciprocity therefore gives the indicated extension of
$\lambda$ and one copy of each extension of $\rho$, since each has
a one-dimensional fixed space at $t$.
For restriction or induction, before projection to the blocks,
the basis elements fixed by $\Delta P$ are the elements
centralising $P$ in the larger group. In the regular bimodule
of the corresponding block of this centraliser, restrict
the action on the matrix algebra on the smaller side and project
to the indicated block. This gives the multiplicities just computed,
or one copy of each of $1,\lambda$ for restriction from $A_1,A_2$
to $C$, respectively.
Each summand so obtained at $\Delta P$ is the tensor product of $kP$
with the external tensor product of the simple module in the
target column and the dual of the simple module in the source column.
The diagonal $E$ acts via the specified extensions. This module is
indecomposable projective already over the product of the
centralisers modulo $\Delta P$, since the remaining $P$ acts
regularly and both simple modules are projective over the
respective direct factors. The index in the normaliser is prime
to $7$. The different extensions remain distinct on $P$-coinvariants.
By Brou\'e's theorem~\cite[Theorem~3.2(1)--(4)]{Broue85}, as in
Appendix~\ref{app:inclusion}, the claimed multiplicities
and self-duality follow. Projectivity on each side follows also from
freeness before projection. In particular
there is no such induction summand from $A_1$ to $D$.

\paragraph{Centralisers of subgroups of order $7$.}
Let $Q=\langle q\rangle\le P$ have order $7$. The corresponding
centralisers in $\M,H,T$ are $Q$ times $\He,L,L_0$, with
$L=2^2.\mathrm{L}_3(4).2_2$ inside $\He$ and $L_0=\mathrm{PSL}_2(7)$
inside $L$. Indeed $L$ centralises $z$ in the Held factor, and has
abelianisation of order $2$, so its projection to $Q$ is trivial.
Write $R=P\cap L$. Centralising $Q$ in the normalisers of $P$ and
removing $Q$ gives the normalisers of $R$
\[
 F\times K,\quad F\times D_8,\quad F,\qquad F=R:3 .
\]
The point stabiliser in $E$ has order $3$ in $E_0$ and acts
trivially on the simple modules in the table. Each Brauer pair at $Q$ extends
to a maximal pair on a conjugate of $P$ containing $Q$. This
conjugate centralises $Q$, so it lies in a defect group of the
corresponding centraliser block. Conversely a larger defect group would give a
larger Brauer pair in the whole group. On $\He$ this selects
the unique block of defect $1$, block $4$. On
$L_0$ it selects the principal block. On $L$ the blocks for
$A_1,A_2,S$ are $1,7,12$, respectively. To check the middle
block, the involution classes of $L$ with centraliser divisible by
$7$ have sizes $1,2,2$ modulo $7$. The five involutions fixed
by $R$ lie in $D_8$, so they meet these classes in exactly those
numbers. The first is $z$. Thus the three class sums acting at
$\lambda$ give $1,-2,-2$. The scalars by which these sums act
are preserved by the Brauer homomorphism as in Appendix~\ref{app:inclusion}.
Of the five blocks of defect $1$ only block $7$ gives this
triple. For $A_1$, it suffices to divide by
$Z$ and use the principal block of $L/Z=2.\mathrm{L}_3(4).2_2$.

For each indecomposable summand of vertex $\Delta P$ the Brauer
quotient at $\Delta Q$, restricted to the product of the centralisers,
is $kQ\otimes J_0$ for one indecomposable bimodule $J_0$ on the
two indicated blocks of cyclic defect. Indeed, even
when $P$ is not a Sylow subgroup, the quotient is a direct summand
of $kQ$ tensored with the projection to the blocks of the
permutation bimodule for the inclusion. Each indecomposable summand has
this form, since the tensor product of the two local endomorphism
rings is local.
A projective component in the second factor would give a projective
over the centraliser product modulo $\Delta Q$. That normal subgroup
has index dividing $6$, so the induction and restriction argument
of Appendix~\ref{app:inclusion} would give a projective summand for the normaliser, impossible
for an indecomposable of vertex $\Delta P$. The vertices of the remaining summands
in the second factor must be conjugate to $\Delta R$ since the smaller
group has Sylow subgroup $R$. By transitivity of the Brauer
construction, their quotients at $\Delta R$, after tensoring with
$kQ$, sum to the restriction of the quotient at $\Delta P$.
This restriction to the product of the centralisers is indecomposable.
Thus there is just one such summand. Its quotient is $kR$ tensored
with the external tensor product of the two simple modules as above,
taking the dual on the source side. The diagonal complement of order
$3$ acts only on $R$.

\paragraph{The tensor products when $P$ need not be a Sylow subgroup.}
Apply~\eqref{eq:fixedtensor} to the tensor products of bisets
as in Appendix~\ref{app:inclusion}, (3). Each indecomposable
bimodule in question is a direct summand of the permutation module
on the cosets of its diagonal vertex. For a subgroup of $P$
(respectively of $R$), the image of any intermediate embedding
in the formula is therefore conjugate in the middle group to
a subgroup of $P$ (respectively of $R$). After this conjugation
the embedding is induced by an element of the middle group.
Indeed, the automorphisms induced on $P$ in each group form $E$,
and $E$ is transitive on nonzero vectors, so it also realises all
isomorphisms between lines. In the cyclic case each group induces
the unique subgroup of order $3$ of $\operatorname{Aut}(R)$.
This holds also in groups with larger $7$-subgroups.
Thus only the term for the inclusion occurs, with the diagonal
action of the normaliser, and every vertex of the product is
contained in a conjugate of the diagonal. Naturality of the map on
invariant tensors in~\eqref{eq:fixedtensor} gives the same formula
for direct summands.

For the blocks of cyclic defect, use the comparison with $kF$
in the proof of (4) in Appendix~\ref{app:inclusion}.
The comparison applies also to $\He[4]$, where $R$ is not a Sylow
subgroup. Each Brauer correspondent is a matrix algebra over $kF$.
The simple module for the other direct factor of the normaliser
is projective, even for $V$ over $kK$. Thus the regular bimodule
of the Brauer correspondent has vertex $\Delta R$, and induction on
one side gives only vertices contained up to conjugacy in $\Delta R$.
At $\Delta R$ the fixed elements before projection lie in the
centraliser of $R$, already in the normaliser. The quotient is
therefore the regular bimodule of the corresponding block of the
centraliser, with its diagonal action. By Brauer's first main
theorem~\cite[Theorem~6.7.6(i)]{Linck}, the given block idempotent
and that of the Brauer correspondent have the same image under
the Brauer homomorphism. The other block idempotents have
orthogonal images. The proof with (3) in that appendix now
applies by the preceding paragraph. Thus induction followed by
block projection gives a stable equivalence of Morita type.
In particular, before projection to the global block, induction
from the Brauer correspondent gives the inverse Green correspondence
up to projective summands since the other blocks give zero quotient
at $\Delta R$ and $|R|=7$. Comparing two such equivalences via $kF$
gives $J_0$ modulo projective bimodules by its quotient at $\Delta R$.
Here the Morita equivalence with $kF$ uses a $7$-permutation
bimodule, again by projectivity over the other direct factor.

The degrees of the simple modules, in order of the lengths $1,3,5$
of their Green correspondents, are as follows, by the Brauer
character tables in CTblLib~\cite{CTblLib}.
\[
\begin{array}{c|rrr}
 \He[4]&6272&7497&14553\\
 L[7]&64&10&26\\
 L[12]&128&20&52\\
 L[1]&1&45&19\\
 L_0[1]&1&3&5
\end{array}
\]
All are self-dual. For each group $U$ in the table let $N=\Norm_U(R)$
and write the Brauer correspondent as $\operatorname{Mat}_a(kF)$.
If the image over $kF$ has length $d$, the simple $kU$-module
has degree $|U:N|ad$ modulo $|U|_7$, by the induction assertion. For $\He$
this uses $|U:N|=1142400$, $a=7$, modulus $343$.
In each entry this singles out $d$ among $1,\ldots,6$.
The self-dual indecomposable $kF$-module of length $d$ is then unique since its head $h$
satisfies $2h+d-1=0\bmod 3$, as in Appendix~\ref{app:inclusion}, (4).
Thus $J_0$ and its dual take simple modules to modules isomorphic
in the stable category to simple modules. Their images are simple
by the argument excluding projective summands in
Appendix~\ref{app:inclusion}. Adjunction and exactness give
Morita equivalences.

Consequently the Brauer quotients at $\Delta P$ show that the global
tensor products with the dual bimodules contain the regular bimodule once as a summand. The contractions use
$V^*\otimes_{\End(V)}V\cong k$ by evaluation, valid even though
$\dim V=0$ in $k$. At lines they give the identity by the local
Morita calculation. The complement is therefore projective.
The nonprojective summand of a product of these equivalences is
unique by locality of the stable centre, and is determined by its
Brauer quotient at $\Delta P$. For either choice of $X$ the same
extension of $V$ cancels in $XI$, giving the Brauer quotients
of the two bimodules on the right in (1). The first has
$\epsilon\mathcal{L}$ on the target and $\lambda$ on the source, so it
agrees with the summand of vertex $\Delta P$ of $s_{187}\otimes-$ by
$\lambda\mathcal{L}=\epsilon\mathcal{L}$. The other differs by the
sign. These isomorphisms between $7$-permutation bimodules lift
over $\OO$ by the argument with orbit sums in Appendix~\ref{app:inclusion}.

\subsection*{Reductions of ordinary characters}
Use ordinary character tables and class
fusions, and modular tables only for proper subgroups.
Tensor characters of defect $0$ with ordinary irreducible
characters, or induce projective characters from subgroups, and
project to the given block. The multiplicities of the ordinary
irreducible characters give the pairings with their reductions. Write $r$ for the
rank of the restrictions of the ordinary characters of the block to
$7$-regular elements. Suppose that the
projective characters orthogonal to a given ordinary irreducible character span a space
of dimension $r-1$. By nonnegativity they are orthogonal to
every constituent of the reduction. Thus the reduction is a
multiple of one irreducible Brauer character. If the pairings of the
ordinary character with all the projective characters on the list have
greatest common divisor $1$, the multiplicity is $1$.
In each of $A_1,A_2,D$, $r=24$. For the tensor products use the
following ordinary character numbers. In each line tensor every listed
$i$ with every listed $j$.
\[
\begin{array}{c|r|l}
 &i&j\\\midrule
 A_1&19&3,\ldots,21,23,24,39,137\\
 &25&26\\
 A_2&19&3,\ldots,21,23,37,39\\
 &25&21\\
 &129&45\\
 D&16&5,7,8,9,10\\
 &17&5,7,8\\
 &39&4\\
 &41&3,4,26\\
 &42,45&3\\
 &44&3,4\\
 &51&2,3,4,14\\
 &55,56&2,3\\
 &65&2,3,4\\
 &73,83,84,85,86,87,88,89&2\\
 &99,109,117,118,134&2\\
 &94&2,5,6\\
 &112&2,5
\end{array}
\]
In each case the degree of character $i$ is divisible by the $7$-part
of the group order. For $A_2$ also induce the ordinary characters
$369,7,7$ of $2^{2+10+20}.(M_{22}.2\times \mathfrak{S}_3)$,
$2^{9+16}.\mathrm{Sp}_8(2)$ and $[2^{30}].\mathrm{L}_5(2)$, respectively.
For $D$ induce characters $54,61$ of $H$, character $83$ of
$2^{10+16}.\mathrm{O}_{10}^+(2)$ and character $22$ of $2^{1+24}.\mathrm{Co}_1$.
These subgroup characters all have defect $0$. Taking scalar products
of ordinary characters gives rank $23$ for the projective characters orthogonal
to each of $b_3,b_6,b_2,b_4,b_{10},m_{10},m_{13}$ separately, in the corresponding block,
and greatest common divisor $1$ in each case. These seven characters
therefore have simple reductions.
For Monster characters $10,13,15$ the projective characters orthogonal
to all three span a space of dimension $21$. Hence at most
three distinct irreducible Brauer characters occur in their reductions.
A projective character with pairings $(0,0,1)$ shows that a third
one, $T_1$, occurs exactly once. Pairings $(1,0)$ on $13,15$ and
$(1,1)$ on $10,15$ show
\[
 m_{15}^0=T_1+\delta m_{10}^0,\qquad 0\le\delta\le1
\]
with both factors self-dual by reality.

For $q$ as above take the section $u\mapsto\chi(qu)$ on $7$-regular
elements of the factor complementary to $Q$ in the centraliser. By Brauer's second main theorem~\cite[Theorem~6.13.2(i)]{Linck}
this function is a linear combination of the three irreducible Brauer
characters of the local block. For $A_1$ work in $\B$ with local factor $L/Z$.
For $A_2$ inflate to $H$ and use $L$. For each $u$ consider in the respective group all
classes of elements of order $7|u|$ with centraliser of order $7|\Cent(u)|$,
where $\Cent(u)$ is taken in the complementary factor. On the first
three linearly independent columns of the local Brauer table solve
for the coefficients for every choice of allowed values. Keep a
solution if its value on each remaining column is allowed. This
gives a unique section in each case. The entries are the numbers of
the ordinary characters whose sections are the irreducible Brauer characters
of the local block, in order of the lengths of the Green correspondents
of the corresponding simple modules.
\[
\begin{array}{c|ccc}
 &1&3&5\\\midrule
 A_1&1&6&3\\
 A_2&10&2&4\\
 D&13&10&15
\end{array}
\]
The summand of vertex $\Delta P$ sends sections to sections by the local
Morita equivalence. Indeed formula (5) of Appendix~\ref{app:inclusion} works also with a commuting
$7$-regular element in the target, by evaluating that element on
the left of the bimodule $J_0$ in the same trace formula. The only
Monster $7$-parts contributing are conjugate to $q$, since the
summand is relatively $\Delta P$-projective. Thus the three coordinates
constrain the possible ordinary constituents of induction
and restriction after projection onto the blocks.

The projection of the induction of $b_2$ to $D$ has character $2m_{10}+m_{15}+m_{24}+m_{38}$.
The only subcharacter with the required section is $m_{10}$.
The projection of the restriction of $m_{13}$ to $A_2$ gives
$b_4+3b_{10}+2b_{20}+2b_{27}+b_{42}$, and only $b_{10}$ has the required section among the subcharacters.
Thus $I(b_2^0)=m_{10}^0$ and $I^\vee(m_{13}^0)=b_{10}^0$.
Each equality holds in reverse for the adjoint by the stable
equivalence and the absence of projective summands in images of simples.
The ordinary characters of the two images under the adjoints are
$b_2,m_{13}$, respectively. Indeed a lattice with simple reduction
has an irreducible ordinary character, and the two degrees are unique.

Apply the lift of $I^\vee$ to a lattice of character $m_{15}$.
By adjunction and the two images just proved, neither $b_2$ nor
$b_{10}$ can occur. Of the subcharacters of the restriction,
three have the required section and omit $b_2$ and $b_{10}$.
Their constituent indices are
\[
 (4),\qquad (4,27,63,77),\qquad (4,4,42,77).
\]
Let $V_0$ be the reduction of the image lattice. If $a$ is the
multiplicity of $b_4$, the simple module $U=b_4^0$ occurs fewer than
$2a$ times in $V_0$. Indeed the projective character
induced from ordinary character $7$ of $2^{9+16}.\mathrm{Sp}_8(2)$, of
degree $238$ and defect $0$ in the subgroup, has pairings
$(1,0,1,0,0)$ with $4,27,42,63,77$. The integral homomorphisms in either
direction between the lattice for $b_4$ and the image lattice form a
lattice of rank $a$ whose reduction maps injectively into the corresponding
space of homomorphisms by saturation.
Hence both the head and socle of $V_0$ contain at least $a$ copies
of $U$. The map from the socle to the head cannot vanish on all
these copies, so $U$ splits off. Since $II^\vee$ is the sum of the regular
bimodule and a projective bimodule, $I(U)$ is a summand of the reduction
of $m_{15}$, as $I(U)$ has no projective summand. It is indecomposable and
self-dual, hence simple. Indeed a nonsplit extension of the two
distinct self-dual simples above cannot be self-dual. By adjunction
the character of the lift of $I(U)$ contains $m_{15}$, so equals it.
Thus $\delta=0$, proving the first two columns of (2).

\paragraph{The linear character corresponding to $b_{10}$.}
Let $a$ be one of the two $2A$ elements of $D_8/Z$ and
$c=r^2Z$ its $2C$ element. By
Craven~\cite[\S4.1.10]{Cra21} and the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/B/}{ATLAS of Group Representations}
(maximal subgroups and centraliser orders in $\B$),
\[
 L'=2.{}^2E_6(2)\lhd \Cent_\B(a)=L'.2,\qquad
 J=\Cent_\B(c)=(2^2\times F_4(2)):2 .
\]
Then $J$ contains $N=\Norm_\B(P)$, and
$\Norm_{L'}(P)=\langle a\rangle\times(P:E_0)$.
Indeed $\Cent_N(a)=(D_8/Z)\times(P:E_0)$ and the map to the quotient of
order $2$ on this group is onto by the Frattini argument. It kills $a$
and $P:E_0$ since $P:E_0$ has no quotient of order $2$.

The restrictions of the ordinary irreducible characters in block $73$
of $L'$ to $7$-regular elements span a space of dimension $21$.
Restrict to the six subgroups whose tables
are denoted in CTblLib by
\[
\begin{array}{lll}
 \texttt{2.F4(2)}&\texttt{2xF4(2)}&\texttt{2.2E6(2)M5}\\
 \texttt{2.Fi22}&\texttt{2xFi22}&\texttt{2.2E6(2)M9}
\end{array}
\]
and multiply the matrices of restriction multiplicities by the respective
decomposition matrices. The columns of the six products are pairings
with induced projective characters. The combined matrix has rank $21$.
The projective characters orthogonal to character $131$ span a
space of dimension $20$, and the
pairings with $131$ have greatest common divisor $1$. Hence its
reduction is simple. Induce the nontrivial linear character of
$2\times F_4(2)$ to $L'$. The projection to block $73$ is
$127+131+132$. One induced projective character has pairings
$(1,3,2)$ with $127,131,132$. Thus neither the reduction of $127$
nor that of $132$ contains the simple module afforded by the reduction
of $131$. As above, reduction of integral homomorphisms shows that this simple module occurs in both the head and the socle of the induced module.
Since its multiplicity is one, it splits off. Its $7$-permutation lift
has character $131$. Since $5374720\equiv1\bmod 7$, a basis permuted by
$P$ shows that the dimension of its Brauer quotient at $P$
is also $1$ modulo $7$. By Brou\'e~\cite[Theorem~3.2]{Broue85}
the quotient is an indecomposable projective module for
$C_2\times E_0$, hence simple. It is self-dual since character $131$
is real. The largest degree of a simple module here is $3$, so its
degree is $1$. It has negative sign on $a$ and is trivial on
$E_0$ since the abelianisation of $E_0$ has odd order.

The linear character $93$ of $J$ has values $1,-1$ on its involution
classes of sizes $1$ and $2$, which are exactly $c$ and the two
$2A$ elements. Its Brauer quotient at $P$ thus restricts to the preceding
one-dimensional module for $\Norm_{L'}(P)$. The trivial source module for
$\B$ with vertex $P$ whose Brauer quotient at $P$ affords the restriction
of character $93$ to $N$, viewed as a character of $N/P$
occurs in both inductions, from the simple module afforded by the
reduction of character $131$ and from the module of character $93$.
Indeed the fixed cosets of $P$ in either induction are represented
in $N$ by Sylow conjugacy in the subgroup, giving induction of
the corresponding Brauer quotient at $P$. The restriction of
character $93$ to $D_8/Z$ is $\lambda$, so project to $A_2$.
For all $64$ possible
class fusions from $J$ to $\B$, induction of character $93$ gives
$10+55+103+106$ in this block. Taking the smaller of the two
induction multiplicities for each irreducible character leaves $10+55+106$, each
once. Their
traces at $q$ are $64,-36,10$. The required trace is $1$ modulo
$7$ by letting $P/Q$ act on the $Q$-fixed elements of a basis
permuted by $P$. Only $10$ alone qualifies. Thus $b_{10}^0$ has
a $7$-permutation lift of character $b_{10}$. The character on $\Norm_T(P)/P$ has order
at most $2$ by self-duality. If it were trivial, the trivial
Thompson module would split off by Brou\'e~\cite[Theorem~3.2]{Broue85},
contradicting the multiplicity $0$ of the ordinary trivial character on restriction.
Thus the character on $\Norm_T(P)/P$ is $\epsilon$, and the extension
of $\lambda|_{D_8/Z}$ to $N/P$ is $\epsilon\lambda$, since $\lambda(t)=1$.

\subsection*{The images under restriction to the Thompson group}
For either of the two possible class fusions of $T$ in $\B$, the projections to the principal block of the restrictions to $T$ of $b_1,b_3,b_6,b_2,b_4$ are
\[
 1,\quad 1+7+8,\quad 2+2\cdot6+8+2\cdot16,\quad
 2,\quad 2+6+11+16
\]
in the numbering for $T$. The traces at $q$ on $1,2,6,7,8,11,16$ are
$1,3,3,5,6,5,8$. Traces required by the local calculation are
respectively $1,5,3,3,5$. Thus only $b_6$ admits alternatives
$\theta_2,\theta_6$. Consider exterior squares of lattices.
Apart from $R_1$ all the indecomposable summands of restriction from
$A_1$ are projective relative to proper subgroups of $\Delta P$,
up to conjugation. Indeed the principal block is the only block
of $T$ of full defect and $R_1$ is the only summand there with
vertex $\Delta P$. Hence the other summands give lattices
projective relative to proper subgroups of $P$. Sums of such
lattices form a tensor ideal closed under exterior squares since
$2$ is invertible. The projection of $\bigwedge^2 b_3$
to the principal block of the Baby Monster is $b_6$. Both possible
characters of $R_1(b_6)$ reduce to simples by Appendix~\ref{app:th}.
Thus the image lattice is indecomposable. Its degree is congruent
to its trace $3$ at $q$ modulo the maximal ideal of $\OO$, so its
vertex is $P$ by divisibility of the degree by the $7$-part of the
index of the vertex. By restriction of $\bigwedge^2 b_3$ it must
therefore occur in the projection to the principal block of
$\bigwedge^2\theta_7$. Indeed the summand with character $\theta_7$
is the only one of vertex $P$ in the restriction of the $b_3$ lattice. The projection is
$6+43+44+48$, forcing $\theta_6$. By Appendix~\ref{app:th}, including its independent
calculation for $\theta_{11}$, all irreducible characters just selected are simple on reduction.
By the calculation of the Brauer quotient at $P$, indecomposability in the stable category
and the absence of projective summands in the images of simple modules, $R_2(b_{10}^0)=W$.
Consequently
\[
 R_1(1,b_6^0,b_3^0)=(1,\theta_6^0,\theta_7^0),\qquad
 R_2(b_2^0,b_{10}^0,b_4^0)=(\theta_2^0,W,\theta_{11}^0).
\]
The entries of each tuple give the images in the indicated order.

By Appendix~\ref{app:th}, $Y'$ takes $s_{185},s_{187},s_{186}$
to the second tuple in the stable category. The same holds for
$Y$ on $s_{195},N_*,D_*$. In particular $Y(D_*)$ is isomorphic to
$W\otimes\theta_7^0$ in the stable category. The nonprojective part
of the latter is $\theta_{11}^0$ by the independent argument for
$\theta_{11}$ there. Applying $Y'$ to the first equality in (1)
and $Y$ to the second now gives
(2) after removal of projective summands. This verifies the additional
hypotheses on the Monster for the lift of $D_*$ in Appendix~\ref{app:th} independently
of its conclusion. Thus one may use the lift of $D_*$ of character
$\chi_{194}+\chi_{209}$ proved there. Neither this lift nor
the choices in (1) require a derived equivalence for the Baby
Monster or the Monster. Interchanging $Y$ and $Y'$ in (1)
requires interchanging $X$ and $X'$ as well.

\paragraph{Passage to the full blocks.}
First consider why one may use the basic algebra of dimension $502$
for the principal block of $J$, where from now on
$J=F_4(2){:}2$. Let $A$ be the
basic algebra of dimension $437$ for the principal block of
$F_4(2)$. Use the order of Section~\ref{ff:seven}.
For the permutations $\gamma$ of its ordinary characters and projectives,
solve for the factors $z_{sj}/z_{si}$ there on all nonzero Hom lattices.
Require also that $z_{si}z_{\gamma s,\gamma i}$ be independent of $i$ for fixed $s$.
These are equations on differences of valuations and on ratios of units
modulo $7$. For the unit ratios take logarithms to base $3$ in $\mathbb{F}_7^\times$ and
solve the linear equations modulo $2$ and $3$. Lift the units to sixth
roots of unity. The resulting maps on the $211$ nonzero lattices have
integral matrices whose determinants are units, and their composite for two successive applications is the identity
by the additional equations. Write $\sigma$ for the induced involution on $A$.
For the lattices to and from vertices $10,11$ and a vertex outside
this pair, the residue calculation suffices since each lattice,
after scaling the coordinate projections, contains $7$ times the
full coordinate lattice. For the lattices between $10$ and $11$ one can
also use generation by products through the other vertices, proved
in Section~\ref{ff:seven}.
By Section~\ref{ff:orders}, $\sigma$ gives the action of the graph
automorphism up to an inner automorphism, since the boundaries
of the $4$-cycles span the integral cycle
lattice of rank $46$ and the decomposition matrix has rank $21$ modulo $7$.

Take a projective generator containing one copy of each
indecomposable projective left module of this block. As in
Section~\ref{ff:orders}, multiply endomorphisms in order
of application. The generator is isomorphic to
its conjugate. By induction and adjunction its induction to
$J$ is a projective generator for the covering blocks, with
endomorphism algebra $A\oplus Ag$. An isomorphism with the
conjugate gives the unit $g$ in the second summand. Replace
$g$ by its product with a suitable unit of $A$. Then $gag^{-1}=\sigma(a)$.
Then $g^2$ lies in $\Zent(A)^\sigma$. Choose a square root of its
residue in $k$ and lift to $\Zent(A)$, which is local. The lift
is unique with this residue since $2$ is invertible, so is
$\sigma$-invariant. Dividing $g$ by this square root gives $g^2=1$.

The ideal $(\operatorname{rad} A)\oplus(\operatorname{rad} A)g$
is nilpotent. Modulo this ideal an orbit of size $2$ gives
$\operatorname{Mat}_2(k)$ and a fixed vertex gives $k\times k$.
Thus take $e_i$ for the vertex of smaller index of each of the six pairs
and $e_i(1\pm g)/2$ at each of the nine fixed vertices.
There is just one covering block. Indeed the sign interchanges
the two summands at each fixed vertex and fixes the simple
for each pair. A sum of block idempotents invariant under the
sign belongs to $A$ and is central there, so the sign acts
transitively on the covering blocks. A fixed simple therefore
forces a single block.

Between the chosen idempotents multiplication is induced by
\[
 (ag^i)(bg^j)=a\sigma^i(b)g^{i+j}.
\]
For chosen idempotents $f,h$ take a basis of $f(A\oplus Ag)h$
as follows. Start with $f$ if $f=h$. Then use $fag^ih$, first
for $i=0$ and then for $i=1$, with $a$ running through the basis
of the corresponding component of $\operatorname{rad} A$ in the
order used for $A$. Take a vector whenever it increases the span.
The basic algebra has dimension $502$, with $13\,626$ composable
pairs of basis elements, and its Cartan matrix has determinant $2401$.
To check the first two counts, let $C_A=(c_{ij})$ be the Cartan matrix
of $A$, $J_2$ the six smaller indices and $J_0$ the nine fixed indices.
For $i\in J_2$ the row sum of the new Cartan matrix is
$\sum_j c_{ij}+\sum_{j\in J_0}c_{ij}$, and for either sign at
$i\in J_0$ it is $\sum_{j\in J_2\cup J_0}c_{ij}$. Indeed, a pair gives
the induced projective and each of the two projectives for a fixed
index restricts to the original projective. Apply adjunction, using
also that their sum is the induced projective. In increasing index
order the two lists are
\[
 (16,20,21,29,35,35),\qquad (7,11,7,40,40,14,18,22,14).
\]
Sum the entries and their squares, counting the second list twice.
For both choices of ordinary characters allowed by the
calculation in Appendix~\ref{app:th}, fixing the trivial
module gives the correspondence of $\psi_6,\psi_7,\psi_9,\psi_8$
with vertices $4,5,6,7$, respectively. Here $\psi_j$ is ordinary
character $j$ of $J$, and the vertices are numbered as in that appendix.

For the passage to the full blocks use the table in
\S\ref{sev:start}, with the choices of Lemma~\ref{seven:input}.
The three functors for $A_1,A_2,D$ are $\mathcal{F}R_1$,
$\mathcal{F}YXI$ and $\mathcal{F}YX$, respectively.
The calculations in \S\S\ref{sev:principal} and~\ref{sev:second}
give $24$ pairs for each of these functors, with the actions on
homomorphisms needed at the successive restrictions. As explained
at the end of \S\ref{sev:second}, the theorem
of Appendix~\ref{app:lifting} gives standard derived lifts over $k$.
By the algebra isomorphism in the proof of Lemma~\ref{seven:large},
the Brauer correspondents of $A_1,A_2,D$ in the respective normalisers
of $P$ are matrix algebras of sizes $1,1,7$, respectively, over $k[P{:}E]$.
\par\endgroup

\clearpage\section{Restriction to the Thompson group}\label{app:inclusion}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
\let\BB\relax\newcommand{\BB}{\mathbb{B}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\newtheorem{Appinclusiontheorem}{Theorem}
Let $G=2.\BB$, $Z=\langle z\rangle=\Zent(G)$ and $Z\times T\le G$
with $T=\Th$. Use a splitting $7$-modular system with residue field
$k=\overline{\mathbb{F}}_7$ and complete valuation ring $\OO$.
Write $A=kGa$ for the faithful block numbered $73$ in
CTblLib~\cite{CTblLib}, $B=kTb$ for the principal block, and
$P$ for a common Sylow $7$-subgroup. Write $\chi_i$ for ordinary
irreducible character $i$ of $G$ in the same numbering, and
$\chi_i^\circ$ for its restriction to $7$-regular elements.
When this restriction is irreducible, also use it to denote the
corresponding simple module.
Regard $B$ as the component of $k[Z\times T]$ corresponding
to $b$ on $T$ and to the character sending $z$ to $-1$ on $Z$.
Thus restriction from $G$ to $T$ followed by projection to $B$
is given on $A$-modules by the bimodule
\[
 X=b\,kG\,a,\qquad (t,g)x=txg^{-1}.
\]
Since $z$ is central in $G$ and acts by $-1$ on $A$, it acts
by $-1$ on the left of $X$ as well. A superscript $\vee$ denotes
the dual bimodule with sides reversed. Use the same notation
for a bimodule and the corresponding tensor functor.

\begin{Appinclusiontheorem}
Let $X$ be as above. Then the following assertions hold.
\begin{enumerate}
\item Up to isomorphism $X$ has exactly two indecomposable summands
$Y,Y'$ of vertex conjugate to $\Delta P$, each occurring once.
They are self-dual as representations of $T\times G$.
\item For $D=Y,Y'$ there are bimodule isomorphisms
\[
 D\otimes_A D^\vee\simeq B\oplus(\mathrm{projective}),\qquad
 D^\vee\otimes_B D\simeq A\oplus(\mathrm{projective}).
\]
Here projectivity is over the respective enveloping algebra. Both
functors commute with contragredient duality.
\item In a suitable ordering of $Y,Y'$, the following table gives
the characters of the $7$-permutation lifts of $D^\vee(k)$ and
the traces of $q$ on the images of the ordinary characters $\chi_i$
under the $7$-permutation lifts of $D=Y,Y'$.
\[
\begin{array}{c|cc}
 &Y&Y'\\\midrule
 \text{lift of }D^\vee(k)&\chi_{187}&\chi_{188}+\chi_{201}\\
 \text{trace at }q\text{ on }D(\chi_i),\quad
 i=185,186,187 &(3,5,1)&(3,5,1)
\end{array}
\]
The traces hold for each $q\in P\setminus\{1\}$.
\item With this ordering, $Y(\chi_{187}^{\circ})=k$. In the stable
category $YY'^\vee(k)$ is isomorphic to the trivial source endotrivial
module whose Brauer quotient at $P$ affords the nontrivial linear
character of $E/E_0$ inflated to $\Norm_T(P)$, with $E,E_0$ as below.
\end{enumerate}
\end{Appinclusiontheorem}

The calculation of radical layers at the end uses two further
projective characters of the Baby Monster.

\subsection*{The centralisers in the two groups}
For the inclusion $Z\times T\le G$ see
Breuer~\cite[\S6.5]{Breuer16}, who cites Wilson (1987), p.~207.
An and Wilson~\cite[\S3, Table~1, pp.~123--124]{AW04} construct
the two maximal $7$-local subgroups of $G$ by centralising
involutions in subdirect products. This gives the actions as
well as the orders. For $T$, use the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/spor/Th/}
{ATLAS of Group Representations, Thompson group}, the entry
$7^2:(3\times 2\mathfrak{S}_4)$ of order $7056$ in the list of maximal
subgroups. Character and fusion calculations below use
\href{https://www.math.rwth-aachen.de/~Thomas.Breuer/ctbllib/}
{GAP CTblLib}~\cite{CTblLib}.

Write $D_m$ for the dihedral group of order $m$. For
$P=C_7^2$ write $E$ for the group induced on $P$ by $\Norm_G(P)$,
with subgroup $E_0$ of index $2$. Then
\[
 E=3\times 2\mathfrak{S}_4\le \mathrm{GL}_2(7),\quad
 E_0=3\times 2\mathfrak{A}_4,\qquad
 \Norm_G(P)=(P:E)\mathop{\times}_{C_2}D_{16},
 \qquad \Cent_G(P)=P\times D_8 .
\]
Indeed the overgroup in the cited construction pairs the affine group
with $\mathrm{PGL}_2(7)$ over their quotients by $P:E_0$ and
$\mathrm{PSL}_2(7)$. For an involution $z$ in $\mathrm{PSL}_2(7)$,
its centraliser in $\mathrm{PGL}_2(7)$ preserves the unordered pair of
conjugate eigenlines over $\mathbb{F}_{49}$, giving a cyclic torus of
order $8$ extended by inversion. The subgroup of elements of square
determinant is $D_8$ since a torus generator has nonsquare determinant.
The local subgroup normalises $P$ so maximality makes it the whole
normaliser. Similarly for $Q=\langle q\rangle$ a line,
\[
 \Cent_G(Q)=Q\times L,\qquad L=2^2.\mathrm{L}_3(4).2_2,\quad |L|=161280 .
\]
In the product of $7:6$ and $\mathrm{He}:2$ over their quotients of
order $2$, centralising $Q$ and $z$ leaves exactly
$Q$ and the centraliser of $z$ in $\mathrm{He}$. The class fusion
from \texttt{2\^{}2.L3(4).2\_2} through
\texttt{2\^{}2.psl(3,4).s3} sends the central involution to Held
class $2a$, with centraliser of order $161280$. The product
therefore exhausts $\Cent_G(Q)$ by its order. There is only one
class of order $7$ in either $G$ or $T$.

The maximal subgroup $P:E$ of $T$ is $\Norm_T(P)$ by simplicity.
As in the calculation of this normaliser in Appendix~\ref{app:th},
it controls fusion in $P$, acts transitively on the $48$ nonzero
vectors and has $\Cent_T(P)=P$.
Projection on $P:E$ now maps $\Norm_T(P)$ isomorphically onto $P:E$,
and both groups have the same fusion. The projection of $\Norm_T(P)$ to $D_{16}$
is trivial on $P:E_0$, since $2\mathfrak{A}_4=\mathrm{SL}_2(3)$ has abelianisation
of order $3$ and the image is a $2$-group. On the other coset the
projection is therefore a fixed involution outside $D_8$, necessarily
a reflection $t$. This proves the assertion for the given embedding.

Let $R=P\cap L$. Then $P=Q\times R$ and
$\Cent_T(Q)=Q\times L_0$ with $L_0=T\cap L$ of order $1176/7=168$.
The point stabiliser in $E$ has order $3$, lies in $E_0$ and acts
faithfully on $R$ (it fixes $Q$ and preserves $R$). Thus
\[
 F=\Norm_{L_0}(R)=R:3,\qquad \Norm_L(R)=D_8\times F,\quad \Cent_L(R)=D_8\times R .
\]
Indeed centralising $Q$ in the two normalisers of $P$ and removing
$Q$ gives these equalities. The $D_8$ factor lies in $L$ and commutes
with $F$ by the projection just proved.

$L_0\cong \Cent_T(Q)/Q\cong\mathrm{PSL}_2(7)$ by the
calculation of the centraliser in $\,{}^3D_4(2){:}3$ and $T$ at
the beginning of the normaliser calculation in Appendix~\ref{app:th}.
It applies here since all subgroups of order $7$ in $T$ are conjugate.

Let $\rho$ be the unique irreducible $kD_8$-module on which
$z$ acts by $-1$. It has degree $2$. Write $e_\rho$ for the block
idempotent of $kD_8$ corresponding to $\rho$. Then
$\Br_P(a)=e_\rho$ and $\Br_P(b)=1$, by the central character of $A$
and the descriptions of the centralisers. At $Q$ the two idempotents
give block $12$ of $L$ and the principal block of $L_0$, extended
over $kQ$. Indeed any
Brauer pair at $Q$ extends to a maximal one. A defect group of the
centraliser block therefore contains a conjugate of $P$ containing $Q$,
since $P$ is abelian. Thus on $L$ only a block of positive defect
with nontrivial central character on $Z$ is possible, and there
is just one. The principal-block assertion follows from the principal
Brauer pair. These table properties are checked in the character calculation.

\paragraph{The invariant linear character for the Baby Monster.}
Write $D_{16}=\langle r,d\rangle$, with $r$ a rotation and
$D_8=\langle r^2,d\rangle$. In $\BB=G/Z$ the centraliser of $P$ is
$P\times V$ with $V=D_8/Z$. Indeed, an element of $G$
centralising $P$ modulo $Z$ centralises $P$ since $P$ has odd
order. The nonidentity elements of $V$
form two orbits under the normaliser, $\{r^2Z\}$ and a pair. The
four involution class lengths modulo $7$ are $2,0,1,0$ in table
order. Counting $P$-fixed elements in each class shows that the
pair is $2a$ and the fixed element $2c$. The corresponding
class sums act on a representation of $\BB$ with character $2$
by scalars congruent to $-2$ and $1$ modulo $7$.
Apply the Brauer homomorphism to each class sum times the block
idempotent. The difference between this product and the corresponding
scalar multiple of the block idempotent is nilpotent modulo $7$,
and so is its image. Thus the class sums give the same scalars on
the simple modules of the corresponding blocks of the centraliser.
In $kV$ their images are the sum of the two elements in the pair
and $r^2Z$, respectively. Hence the block of the centraliser in
a maximal Brauer pair for block $2$ belongs to the invariant
nontrivial linear character of $V$ with kernel $\langle r^2Z\rangle$. Its
extension to $D_{16}$ trivial on $t$ takes $r,d$ both to $-1$.
The two extensions of $\rho$ to $D_{16}$ have eigenvalues
$\{\zeta,\zeta^{-1}\}$ and $\{\zeta^3,\zeta^{-3}\}$ at $r$ for a
primitive eighth root $\zeta$. Tensoring with this linear character
exchanges them, since it multiplies both eigenvalues by $-1$.

\subsection*{The two summands and their Brauer quotients at subgroups of order $7$}
Let $V$ be a $7$-subgroup of a finite group $\Gamma$. By
Brou\'e~\cite[Theorem~3.2(1)--(4)]{Broue85}, the Brauer quotient at
$V$ gives a bijection between the isomorphism classes of trivial
source $k\Gamma$-modules of vertex $V$ and those of indecomposable
projective $k[\Norm_\Gamma(V)/V]$-modules. It gives equality of the
corresponding multiplicities for every $7$-permutation module.
Indeed, apply parts~(3) and~(4) to each indecomposable summand.
A summand of vertex $V$ gives its corresponding indecomposable
projective, and a summand without vertex $V$ contributes no projective
summand to the Brauer quotient.

For permutation modules, compute the quotient on the basis
elements fixed by $V$ and apply the Brauer homomorphism to the
block idempotents. Maps between permutation modules lift over
$\OO$ by lifting orbit sums, and idempotents lift by completeness.
Hence the direct summands lift as well. Taking the corresponding
idempotents on both sides of a space of homomorphisms shows that
its dimension over $k$ equals the dimension over the fraction
field for the lifted modules.
Write $\epsilon$ for the nontrivial linear character of $E/E_0$.
At $\Delta P$,
\[
 \frac{\Norm_{T\times G}(\Delta P)}{\Delta P}\cong(P\times D_8)\rtimes E,
 \qquad X(\Delta P)=kP\otimes\End_k(\rho).
\]
The factor $P$ of the quotient acts regularly and $D_8$ acts on the right. For
the diagonal $E$ use the same element of $\Norm_T(P)$ on both sides.
It acts naturally on $kP$ and on the matrix factor by conjugation
by the image in $D_{16}$. Indeed the fixed elements of the initial
biset are exactly $\Cent_G(P)$. Extend $\rho$ to $D_{16}$ by giving a
rotation eigenvalues $\zeta,\zeta^{-1}$ and letting $t$
interchange the two eigenvectors. The two extensions differ by
$\epsilon$ on the diagonal $E$ and both are self-dual.
In $\End_k(\rho)=\rho\otimes\rho^*$, the first factor is the
multiplicity space. The reflection $t$ acts on it with eigenvalues
$1$ and $-1$, each once. Hence
there are two summands of $X(\Delta P)$ of the form
\[
 kP\otimes\rho^* \quad\text{with the two extensions of the diagonal
 action differing by }\epsilon. \tag{1}
\]
Each is already indecomposable projective on $P\times D_8$ so is
indecomposable projective for the quotient of the normaliser since the index is prime to $7$. They
are distinct, as one sees on the $P$-coinvariants, and self-dual.
The stabiliser of $1$ in the original biset is $\Delta T$. The correspondence
therefore gives exactly two summands of vertex $\Delta P$, each
self-dual for $T\times G$. All remaining vertices are conjugate
to proper subgroups of $\Delta P$. Projectivity on each side
is inherited from $kG$. Dualising the tensor product over the
middle group gives the invariants in the tensor of the two
contragredients. The norm is an isomorphism from coinvariants to invariants
because the diagonal module is projective, one tensor factor being
projective over the middle group. This proves the duality assertion.

Write $a_1,b_1$ for the block idempotents of $kL,kL_0$ at $Q$
specified above.
For $D=Y,Y'$ the restriction of $D(\Delta Q)$ to the two
centralisers is a summand of
\[
 kQ\otimes b_1 kL a_1.
\]
Here $kQ$ is the regular bimodule. Tensoring it with an indecomposable
preserves indecomposability, by locality of the tensor product of
the endomorphism rings over $k$. No summand $kQ\otimes J_0$ with
$J_0$ projective over $k[L_0\times L]$ occurs. Such a module would
be projective over the product of the centralisers modulo $\Delta Q$.
This is a normal subgroup of index dividing $6$ in the full diagonal
normaliser modulo $\Delta Q$. An indecomposable module for this
normaliser quotient with a projective summand on restriction is projective.
Indeed the module splits off the induction of its restriction by
the invertible index, hence splits off the induction of a single
indecomposable component. Restricting that induction gives a sum
of conjugates of the chosen component. Thus if any component is
projective they all are, and projectivity ascends. By
Brou\'e~\cite[Theorem~3.2(4)]{Broue85}, this would give a summand of
$D$ with vertex $\Delta Q$, a contradiction.

Every nonprojective indecomposable summand of $b_1 kL a_1$ has
vertex conjugate to $\Delta R$, since the stabiliser before projection
is $\Delta L_0$ and $|L_0|_7=7$. Taking the further Brauer quotient
at $\Delta R$ and using transitivity
gives exactly (1) on $P\times D_8$ for $D$, with the diagonal
group of order $3$ acting trivially on the matrix coordinate. It
follows that for both choices
\[
 D(\Delta Q)\big|_{\Cent_T(Q)\times \Cent_G(Q)}=kQ\otimes J,\qquad
 J(\Delta R)= kR\otimes\rho^*,                                    \tag{2}
\]
where $J$ is the same indecomposable bimodule for both choices
of $D$. The complement of $R$ in $F$, acting diagonally,
acts naturally on $kR$ and trivially on $\rho^*$.
Indeed $kP\otimes\rho^*$ is already indecomposable upon forgetting
that complement, and the complement together with the centralisers
generates the normaliser of $\Delta R$ in $L_0\times L$.

\subsection*{Tensor products and the equivalence for blocks of cyclic defect}
In the bisets for these inclusions the left and right
actions are free. Every $7$-subgroup of a point stabiliser
in the direct product is, up to conjugacy, the graph of a
morphism in the common fusion system.
These properties hold for tensor products of the bisets, since the two
conjugations compose. In particular each vertex of a summand
is conjugate to a subgroup of the diagonal. For
$V\le P$ (or $V\le R$ in the cyclic case) and middle group $M$,
the tensor product formula therefore gives
\[
 (D_1\otimes_{kM}D_2)(\Delta V)
 \simeq D_1(\Delta V)\otimes_{k \Cent_M(V)}D_2(\Delta V).                 \tag{3}
\]
Indeed the common fusion system implies that every embedding
contributing to~\eqref{eq:fixedtensor} is $M$-conjugate to the inclusion.
For equivariance under the normaliser of $\Delta V$ use the same
element of $\Norm_M(V)$ on both factors inducing the given automorphism
of $V$. The choice is immaterial modulo $\Cent_M(V)$. For modules in the same block, tensoring over the block agrees with tensoring over the group algebra.
For the tensor product with the trivial module apply~\eqref{eq:fixedtensor}
with $J_3=1$.

Let $D$ be an indecomposable nonprojective bimodule between
the blocks under consideration, projective on both sides.
Then the image under $D$ of a simple module has no nonzero projective
summand. Indeed, let $e$ be a primitive idempotent in the source
block $A$ and suppose $U$ is such a summand for the image of the
head of $Ae$.
By projectivity of $U$ lift its inclusion through
$De\to D\otimes_A\operatorname{top}(Ae)$. It gives a bimodule map
$U\otimes_k eA\to D$ which is injective on the heads of the
right $A$-modules. Indeed, on the source head only the matrix
block of $A/\operatorname{rad}A$ corresponding to $e$ acts
nontrivially, and multiplication by $e$ gives the inclusion of $U$.
Since $D$ is projective on the right, lift a retraction of this map
on heads to a homomorphism of right $A$-modules. The composite on
$U\otimes_k eA$ is invertible by Nakayama's lemma, so the bimodule map
is injective.
It splits as a bimodule map since $U\otimes_k eA$ is projective,
hence injective over the symmetric tensor product algebra. This
contradicts the hypothesis.

For each of $L,L_0$ restrict to its Sylow normaliser and project to
the indicated block on both sides. The blocks at the normalisers are
$k[D_8\times F]e_\rho$ and $kF$ respectively. Indeed $kF$ is a
single block, as is also clear from its radical layers below. Each
of these restrictions followed by block projection gives, with its
adjoint, a stable equivalence of Morita type. Indeed, for $H=L,L_0$,
the groups $H$ and $\Norm_H(R)$ have the same fusion on $R$,
and the same centraliser and normaliser of $R$. At $\Delta R$
the Brauer quotient of the bimodule giving restriction and projection
is the regular bimodule of the corresponding block of $\Cent_H(R)$,
with its usual normaliser action. By (3) each tensor product with the
dual therefore has the same Brauer quotient at $\Delta R$ as the
identity bimodule, including the diagonal action. By
Brou\'e~\cite[Theorem~3.2(4)]{Broue85}, the identity bimodule,
which is indecomposable, splits off.
Every remaining summand is projective since $|R|=7$.

Compose the first restriction, the Morita equivalence given by
$\Hom_{kD_8}(\rho,-)$ and the adjoint of the second restriction.
This is again a stable equivalence of Morita type. The bimodule
$kF\otimes\rho^*$ is a $7$-permutation bimodule since $D_8$ has
order prime to $7$. By (3) the composite has the Brauer quotient
at $\Delta R$ given in (2). In particular the common complement
of order $3$ acts trivially on $\rho^*$. Thus the composite
is isomorphic to $J$ up to projective summands. Removing these
summands leaves a stable equivalence of Morita type since all
factors are projective on each side.

To see that $J$ induces a Morita equivalence, consider the two
restriction functors followed by block projection and, on the $L$
side, by $\Hom_{kD_8}(\rho,-)$. In each case the image of a simple
module has just one indecomposable nonprojective summand over $kF$.
These functors commute with duality, and the simple modules of
the two blocks are self-dual by the Brauer character tables of
$L,L_0$ in CTblLib~\cite{CTblLib}.

Each indecomposable nonprojective $kF$-module is uniserial of length
between $1$ and $6$. Indeed, for a generator $r$ of $R$ set
\[
 x=\sum_{j=1}^6(-1)^{j-1}(r-1)^j/j.
\]
This element generates the radical of $kR$ and $x^7=0$.
The complement of order $3$ acts on $x$ by its faithful character
on $R$, by the identity $\log(r^a)=a\log r$ modulo $(r-1)^7$.
The quiver is the oriented cycle on three vertices, with all paths
of length $7$ zero. These relations suffice by dimension.
In an indecomposable module take an eigenvector of the complement
generating a Jordan chain of maximal length for $x$. Its span under
$kR$ splits off as a $kR$-module by Jordan normal form. Averaging
a retraction over the complement gives a splitting over $kF$, so
the chain spans the module. A chain of length $7$ gives a projective
module. Number the characters of the complement by powers of its
character on $x$. If a chain of length $d$ with head $h$ is self-dual,
then $h=-(h+d-1)\bmod 3$. For a given $d$ this determines the head,
hence the module up to isomorphism.
On the $L$ side projection to the block discards only projectives. Indeed the
restriction bimodule from the indicated block to each other
block of the normaliser has zero Brauer quotient at $\Delta R$, since
the two block idempotents give orthogonal idempotents in the
group algebra of the centraliser. The only smaller vertex is
trivial. Thus the discarded part on any simple module is projective,
of dimension divisible by $7$. After projection the matrix factor
contributes a factor of $2$ to the dimension. Projective $kF$-summands
also have dimension divisible by $7$. Thus in each column the two
images over $kF$ are isomorphic in the stable category, by the
following dimensions.
\[
 \begin{array}{c|rrr}
   \text{dimension over } k\text{ for }L&20&52&128\\
   \text{divide by $2$ modulo $7$}&3&5&1\\
   \text{dimension over } k\text{ for }L_0&3&5&1
 \end{array}                                                       \tag{4}
\]
Division by $2$ accounts for $\rho$. This proves the correspondence
in the stable category in both directions. By the argument on
projective summands above, $J$ and $J^\vee$ carry these simple
modules to each other. The unit and counit of the adjunction are
isomorphisms on simple modules by the triangle identities, and hence
on all finite modules by exactness. This proves that $J$ induces a
Morita equivalence.

\subsection*{The two products and the sign}
For $D=Y,Y'$, (1) and (3) give the regular bimodules of
the corresponding blocks of the centralisers at $\Delta P$.
Explicitly, contraction over the matrix algebra leaves $kP$
on the Thompson side. In the other order the external tensor
product gives $kP\otimes\End(\rho)$ on the side of $G$.
In both isomorphisms the two diagonal signs
cancel. The map on the matrix algebra is equivariant for conjugation
by the actual reflection and for the independent centraliser actions,
which together with diagonal lifts generate the normaliser.
Thus the appropriate identity bimodule splits off once.
For each subgroup $Q$ of order $7$, (2)--(4) give, at $\Delta Q$,
the regular bimodule of the corresponding block of the centraliser
on restriction to the product of the centralisers. Consequently
the complement has zero Brauer quotient at each $\Delta Q$ and
is projective. This proves both tensor product isomorphisms.
The isomorphisms lift to $7$-permutation lattices since the tensor
products are again $7$-permutation lattices lifting the corresponding
bimodules, and such lifts are unique up to isomorphism.

For $YY'^\vee$ the same calculation leaves the sign character
$\epsilon$ at $\Delta P$. At $\Delta Q$ the restriction of its
Brauer quotient to $\Cent_T(Q)\times \Cent_T(Q)$ is still the regular
bimodule of the principal block of $\Cent_T(Q)$. There is exactly one
nonprojective indecomposable summand of this product. In fact any
invertible object modulo projective bimodules here has local stable
endomorphism ring, by tensoring with its inverse and using locality
of the centre of a block. The inverse $Y'Y^\vee$ has the same Brauer quotient
at $\Delta P$ as $YY'^\vee$, so the two nonprojective summands
are isomorphic. Thus the tensor square of $YY'^\vee$ is isomorphic to the regular bimodule modulo projectives.
The same statements hold for the products over $B$.
More generally these computations determine the nonprojective
summand of any such invertible product by its Brauer quotient
at $\Delta P$. Twisting an extension in (1) by $\epsilon$
exchanges the two summands with vertex $\Delta P$.

By (3), $YY'^\vee(k)$ is a $7$-permutation module
whose Brauer quotient at $P$ has character $\epsilon$ and whose
Brauer quotient at each subgroup of order $7$ has dimension $1$.
Since the functor is a stable equivalence and $k$ is simple and
nonprojective, there is just one indecomposable nonprojective
summand $W$, with these same quotients.
The scalars in $\End_k(W)$ split off by the trace map since
$\dim W\equiv1\bmod 7$ by counting fixed points in a basis
permuted by $P$. The complement has zero Brauer quotient at every
nontrivial $7$-subgroup, by the same calculation on
$W\otimes W^*$. Hence $W$ is endotrivial.
By Brou\'e~\cite[Theorem~3.2(3)]{Broue85},
$W$ is the unique trivial source module of
vertex $P$ with this Brauer quotient at $P$. Since the inverse
$Y'Y^\vee$ is isomorphic to $YY'^\vee$ modulo projectives,
it also follows that $Y'(Y^\vee(k))\simeq W$ in the stable category.

\subsection*{Ordinary characters of the projected modules}
Let $\widehat D,\widehat J$ be the $7$-permutation lifts of
$D$ and $J$. If $V$ is an ordinary $G$-module in block $73$
with character $\chi$, then
\[
 \operatorname{tr}(q\mid\widehat D(V))
 =\frac{1}{|G|}\sum_{x\in G}
     \chi_{\widehat D}(q,x)\chi(x)
 =\frac{1}{|L|}\sum_{\substack{u\in L\\7\nmid |u|}}
     \chi_{\widehat J}(1,u)\chi(qu).                                 \tag{5}
\]
The action of $G$ in the second argument of $\chi_{\widehat D}$ uses inversion
on the right. Only $x$ with $7$-part conjugate to $q$ can contribute,
by the diagonal vertices. Indeed, on a $7$-permutation lattice
the character at a $7$-element times a commuting $7$-regular element
equals the Brauer character of the latter on the Brauer quotient
at the subgroup generated by the former. To see this, restrict to
the direct product of the two cyclic groups and split into eigenspaces
for the $7$-regular element. Each eigenspace is a permutation lattice
for the cyclic $7$-group, so the trace at a generator counts the
fixed basis elements. For $x=qu$, (2) contributes the factor $7$
from $kQ$, cancelling the corresponding factor of $|\Cent_G(q)|$.
All $7$-regular elements of $Q\times L$ lie in $L$. This proves (5). Since $J$
is projective on the right, the last expression is the degree of
the image of the section $u\mapsto\chi(qu)$ under the local
Morita equivalence. Indeed $\chi_{\widehat J}(1,u)$ vanishes
when $u$ is $7$-singular. Tensoring commutes with reduction on
lattices, and the formula extends by linearity from the restrictions
of ordinary characters to $7$-regular elements. The reverse
character formula holds with $J^\vee$,
$L_0$ in place of $L$ and reversed arguments.

Use the ordinary irreducible characters of degrees
$20,72,128$ (indices $28,32,33$) restricted to $7$-regular elements as a basis of
the space spanned by the Brauer characters of block $12$.
By Brauer's second main theorem~\cite[Theorem~6.13.2(i)]{Linck}
and the calculation of the block of the centraliser, each section
lies in that space. At each $7$-regular class $u$ the
possible columns have order $7|u|$ and centraliser size
$7|\Cent_L(u)|$, since $q$ is a power of $qu$. In the ordinary table
of $L$ omit the $7$-singular columns and take columns $1,4,7$
of the remaining table, where the determinant is $-2304$. Solving for each choice of values there
and checking all remaining columns gives the unique coefficient vectors
\[
 (1,0,0),\quad(-1,1,0),\quad(0,0,1)
\]
for $\chi_{185},\chi_{186},\chi_{187}$ respectively.
The resulting sections are exactly the three irreducible Brauer
characters of degrees $20,52,128$.
Consequently (4) and (5) give the forward traces in the theorem
and trace $128$ for both inverse images of the trivial module.

There are two possible class fusions from $T$ to $G$, one above
each of the two possible fusions from $T$ to $\BB$. Both give the
same multiplicities. Ordinary restriction and reciprocity give
\[
\begin{array}{c|rrrrrr}
 \text{constituents of } a\,\operatorname{Ind}_T^G(1)&185&187&188&195&196&201\\
 \text{multiplicity}&1&1&1&1&1&1\\
 \text{trace at }q&20&128&180&20&72&-52
\end{array}
\]
with all other multiplicities $0$. The two lifts of $D^\vee(k)$
are direct summands of the projected induced lattice.
The only disjoint subcharacters both of trace $128$ are $187$
and $188+201$. This determines the ordering in the theorem,
independently of the choice of primitive eighth root.
The two modules $D^\vee(k)$ are self-dual $7$-permutation modules.
Their endomorphism algebras have dimensions $1,2$ by lifting
homomorphisms. They are indecomposable by stable equivalence and
the preceding argument excluding projective summands in images of
simple modules. The first is simple by the argument below concerning
the first six ordinary characters of the block. The same exclusion
of projective summands therefore gives $Y(Y^\vee(k))=k$.
Let $S=Y^\vee(k)$ and $N=Y'^\vee(k)$. It follows that
$Y(N)$ is isomorphic to $W$ in the stable category.

\subsection*{The radical layers in the faithful block}
Use $[i]=\chi_i^\circ$. The space spanned by the Brauer characters
of block $73$ has dimension $24$ and the $(-1)$-eigenspace of
duality has dimension $5$. Thus duality has $19$ orbits on the
simple modules. The pairing with the character of a projective
cover counts the multiplicity of the corresponding simple module.
For instance the tensor product of an ordinary character with one
of defect $0$ is projective on reduction. Brauer reciprocity gives
the pairings by taking scalar products of ordinary characters.

All constituents of the reductions of the first six ordinary characters
\[
 185,\ 186,\ 187,\ 188,\ 194,\ 195
\]
are self-dual. To see this, project each of the following tensor
products of ordinary characters to block $73$. The first character of every
pair has defect $0$.
\[
\begin{array}{lllll}
 (19,186)&(25,186)&(25,187)&(35,185)&(35,186)\\
 (35,187)&(37,185)&(39,185)&(52,185)&(52,186)\\
 (58,185)&(62,185)&(140,185)
\end{array}
\]
The resulting thirteen self-dual projective characters are
independent and orthogonal to the six ordinary characters, which are real. Since the thirteen
characters have nonnegative coefficients in the basis of projective
covers, at most six
duality orbits occur in the reductions of these ordinary characters. Next take
the projections of $\chi_{19}\chi_j$ for
\[
 j=187,192,193,195,197,208,188
\]
in that order. Subtract $4$ times the last character from the
second and keep the first six. These self-dual virtual projective
characters give an evaluation matrix of determinant $-1$ on the
six reductions. The pairing factors through the multiplicities
of the constituents on the duality orbits. Thus exactly six orbits
occur, each of size one, since an orbit of size two would give
a factor $2$ in the determinant. If the self-dual module $S$ with
character $[187]$ were not simple, a simple quotient would also
embed in $S$, giving a nonzero non-invertible endomorphism.
This contradicts $\dim_k\End(S)=1$. The simplicity of $S$
is therefore independent of the two projective characters from
block $4$ used below.

\paragraph{Two further columns.}
For the calculation of the layers, use the following projective
characters of block $4$ of $\BB$, with the numbering for $\BB$.
\[
 P_1=7+9+90+91,\qquad P_2=9+43+74+90 .
\]
After the bound on the dimension of the centre in
Appendix~\ref{app:conway}, only the matrices $D_1$ and $D_2$
remain among the $320$ possibilities. In both cases the first
two columns give precisely $P_1,P_2$, respectively, so the calculation can
use them before distinguishing the two matrices.
Inflation preserves projectivity because $|Z|=2$ is invertible.
Form a new list, projecting each character to block $73$. For
positions $1$ to $16$ take the following tensor products in order,
reading from left to right in each line.
\[
\begin{array}{llll}
 (35,185)&(37,185)&(39,185)&(52,185)\\
 (19,186)&(48,185)&(217,2)&(58,185)\\
 (203,2)&(44,185)&(49,185)&(41,185)\\
 (54,185)&(61,185)&(190,8)&(86,185)
\end{array}
\]
At positions $17,18$ tensor the inflations of $P_2,P_1$,
respectively, with $\chi_{185}$. At $19,20$ use $(62,185)$ and
$(35,186)$. At positions $1$ to $16$ and $19,20$ the first character
has defect $0$. At $21$ take the projective character induced from
\href{https://www.math.rwth-aachen.de/~Thomas.Breuer/ctbllib/ctbltoc/data/2.B.html}
{the maximal subgroup $2\times\mathrm{Fi}_{23}$}, using column $92$
of its decomposition matrix at $7$ in CTblLib~\cite{CTblLib}.
All the projected characters are self-dual. The following table gives the entries
used below, in addition to the ranks determined from the characters.
\[
\begin{array}{c|rrrrr}
\text{number}&185&186&187&188&201\\\midrule
12&0&0&1&2&1\\
17&0&1&2&3&1\\
18&1&2&4&4&0\\
19&0&0&0&0&1\\
21&1&1&1&1&69
\end{array}
\]
For $j=1,2,3,4$ the characters on this list orthogonal
to the first $j$ ordinary characters of the block have
rank $19-j$. Since all constituents here are self-dual, at most
$j$ irreducible Brauer characters occur in these reductions.
Projective characters $18,17,12,14$, respectively, pair to $0$
with the preceding ordinary characters and to $1$ with the next.
Thus exactly one new simple module occurs, once at each step.
In particular $[185]$ is simple and $[186]=T_1+d[185]$ with $T_1$
simple and $0\le d\le1$ by character $21$. The reduction $[187]$ gives $S$
and $[188]$ introduces one new simple $H$.

Intersect the lattice for $N$ with each of its two ordinary summands.
The saturated intersections reduce to submodules with characters
$[188],[201]$. They intersect nontrivially, since otherwise their
dimensions would give a direct sum decomposition of $N$. The
projective character $18$ on the list pairs to $0$ with $[201]$
and to $1,2-d,4$ with $[185],T_1,S$, respectively. All three of
the latter numbers are positive. Thus $H$ must occur in both
reductions and pair trivially with character $18$.
Character $12$ vanishes on $[185]$ and $T_1$ and has value at
most $1$ on $H$, since $H$ occurs in $[201]$. Its value $2$ on
$[188]$ forces $S$ to occur. This accounts for the entire pairing
of $[188]$ with character $18$, so $[188]=H+S$. In particular
$U=[201]-H$ is effective and self-dual. The first eighteen
characters have rank $18$ and each takes the same value on
$[201]+[187]$ as on $[188]$. They therefore annihilate $U$, so
its constituents form at most one duality orbit. Character $19$
takes value $1$ on $U$, excluding an orbit of size $2$ or a
repeated constituent. Thus $U$ is simple. It is distinct from
$H$ and the three earlier simples since character $19$ vanishes
on the first four reductions.

It follows that $N$ has factors $2H+S+U$. Self-duality and
indecomposability imply that its head and socle are both $H$. Indeed, they
have the same constituents with the same multiplicities, and their
common constituents count at least twice in $N$ since no simple splits off. The middle quotient is self-dual with the
two distinct self-dual factors $S,U$, so it splits. Thus, head first,
\[
                 N=H/(S\oplus U)/H,\qquad
     H=[188]-[187],\qquad U=[201]-[188]+[187].
\]

The character calculations before the determination of radical
layers use ordinary tables and class fusions in CTblLib~\cite{CTblLib} and the
two modular tables for blocks of cyclic defect. The calculation
of the layers also uses $P_1,P_2$ and the modular table of
$2\times\mathrm{Fi}_{23}$. For other images of modules under
$Y,Y'$ see Appendix~\ref{app:th}.
\par\endgroup

\clearpage\section{The Thompson group and faithful modules for the double cover of the Baby Monster}\label{app:th}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
\let\B\relax\newcommand{\B}{\mathbb{B}}
\let\M\relax\newcommand{\M}{\mathbb{M}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\ind\relax\newcommand{\ind}{\operatorname{Ind}}
\let\res\relax\newcommand{\res}{\operatorname{Res}}
\let\Sc\relax\newcommand{\Sc}{\operatorname{Sc}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\ep\relax\newcommand{\ep}{\varepsilon}
\let\pt\relax\newcommand{\pt}{\mathfrak{p}}
Work over $k=\overline{\mathbb{F}}_7$. Write $G=\Th$ and
$J=F_4(2){:}2$. Let $\theta_i,\psi_i$ be their ordinary
irreducible characters in the order of the
\href{https://www.math.rwth-aachen.de/~Thomas.Breuer/ctbllib/}{GAP Character Table Library}~\cite{CTblLib}.
Let $\widehat B=2.\B$. Use the spin block $73$,
with ordinary irreducible characters $\chi_i$, and inflate the Baby Monster characters $b_i$ along the central
quotient. Write $s_i,S_i,T_i$ for reductions of $\chi_i,\theta_i,\psi_i$
respectively when proved simple. Use right modules, converting
the modules in Appendix~\ref{app:inclusion} from left to right by
inversion. A character of a right module is that of the corresponding
left module. The composite of stable equivalences in this appendix is
\[
 \widehat B[73]\ \xrightarrow{\ Y\ }\ G[1]\
 \xrightarrow{\ \mathcal{F}=\Phi_J^{-1}\Phi_G\ }\ J[1].
\]
Here $Y$ is the summand of the restriction bimodule of
Appendix~\ref{app:inclusion} with $Y(s_{187})=k$.
The functors $\Phi_G,\Phi_J$ use the same complex for blocks of
cyclic defect and the same extension of its differential.
For an image in the stable category, take the representative
with no projective summand. For an image in the module category
specify projective summands separately. Normalise the
bimodules inducing the stable equivalences of Morita type and
their composite $Z=\mathcal{F}Y$ by removing all projective direct
summands as bimodules.

\paragraph{Conclusion.}
In the basic algebra of dimension $502$ for $J[1]$ let $V_i$
be the simple module at vertex $i$. Write $s=s_{187}$ and let
$H,U$ have
Brauer characters $(\chi_{188}-\chi_{187})^0$ and
$(\chi_{201}-\chi_{188}+\chi_{187})^0$, respectively.
Here a superscript $0$ denotes restriction to $7$-regular
elements. Let $D_*$ be the nonprojective part of the
projection of $t\otimes s_{186}$ onto block $73$.
Here $t$ is the inflation of the endotrivial module for $\B$
constructed below as the Green correspondent in $\B$ of the
nontrivial linear character of $E/E_0$ inflated to $\Norm_\B(P)$,
with $E,E_0$ as below. Then the images are
\[
\begin{array}{c|ccccccc}
 &s_{185}&s_{186}&s&H&s_{195}&U&D_*\\ \midrule
 Z&V_4&V_6&V_1&V_2/V_3/V_2&V_5&V_{16}&V_7 .
\end{array}
\]
Slashes separate the radical layers starting at the head.
The first six modules listed, from $s_{185}$ to $U$, are simple.
For them the table gives the actual images under the normalised
functor. The last entry gives the image in the stable category.
The proof of the table does not require the irreducibility of
any of the Thompson Brauer characters $\theta_{11}^0$,
$\theta_8^0-1$ and $\theta_{19}^0-\theta_8^0+1$.
In this appendix only the calculation of the lift of $D_*$
of character $\chi_{194}+\chi_{209}$ uses the equivalences
involving the Monster.

\paragraph{Restriction to the Thompson group.}
The argument uses the following results from Appendix~\ref{app:inclusion}.
\begin{itemize}\setlength\itemsep{1pt}
\item The bimodule giving restriction from $\widehat B[73]$
followed by projection to $G[1]$ has two self-dual indecomposable
summands $Y,Y'$ with vertex $\Delta P$, where
$P$ is a common Sylow $7$-subgroup. Both summands are
$7$-permutation bimodules. Each induces a stable equivalence of
Morita type. For a generator $q$ of a subgroup of order $7$,
consider the functions $u\mapsto\chi_i(qu)$ on the $7$-regular
elements of the centraliser. For $i=185,186$ both summands give
the same correspondence on these sections, sending the characters
of degrees $20,52$ to those of degrees $3,5$, respectively.
\item The inverse images $s=Y^\vee(k)$ and $N_*=(Y')^\vee(k)$ of the trivial
module are self-dual trivial source modules with lifts of characters
$\chi_{187}$ and $\chi_{188}+\chi_{201}$. The argument also uses the simplicity
of $s_{185},s$, the self-duality
of the constituents of $\chi_i^0$ for $i=185,186,187,188,194,195$ and the layers
$N_*=H/(s\oplus U)/H$, where $H,U$ are distinct self-dual simples.
Of these results, only the first item is needed in the proof
by character sections that $\chi_{186}^0$ is irreducible.
\end{itemize}
The group $\Norm_{\widehat B}(P)$ is described below.
For the basic algebra of $J[1]$, use the corner of the skew
group algebra constructed in Appendix~\ref{app:bm}. Determine the
possible decomposition matrices by restriction to $F_4(2)$,
the Cartan matrix and three induced projective characters.
The $64$ possible class fusions considered below concern
the Baby Monster centraliser of an involution of class $2C$.
\par

\subsection*{The normaliser of a common subgroup of order $7$ and the differential}
Fix embeddings of $K={}^3D_4(2){:}3$ in $G$ and in $F=F_4(2)<J$.
For the maximal subgroups, use the numbering of CTblLib~\cite{CTblLib},
namely $1$ for $G$, $9$ for $F$, and $6,8$ for $K$.
The common Sylow $7$-subgroup $P$ is elementary abelian of order $49$.
The $K$-centraliser orders on its two classes of elements of order $7$ are $1176,147$.
For the first class take the line $Q$ in the $7{:}3$ factor of the
subgroup $(7{:}3\times \mathrm{L}_2(7)){:}2$ of order $7056$. Its centraliser
contains $Q\times \mathrm{L}_2(7)$, hence equals it by order. Take $P$ to
contain $Q$ and a Sylow $7$-subgroup of $\mathrm{L}_2(7)$. In both $G$ and $J$ there is
one class with centraliser order $1176$, so the point centraliser stays
unchanged. In particular all three centralisers of $P$ equal $P$,
since a Sylow $7$-subgroup of $\mathrm{L}_2(7)$ is self-centralising.

First determine the groups of automorphisms induced on $P$. The subgroup
$P{:}(3\times 2\mathfrak{A}_4)$ of $K$ has complement acting faithfully, with
$2\mathfrak{A}_4=\mathrm{SL}_2(3)$. The action is irreducible by noncommutativity
and semisimplicity. Its centre of order $6$ acts by scalars
(the representation is absolutely irreducible since the group is
nonabelian). Thus the projective image is $\mathfrak{A}_4$. Its stabiliser
of a line embeds in the cyclic group of order $6$ in the affine
point stabiliser of $\mathrm{PGL}_2(7)$, since the kernel is
a $7$-group. The possible orbit sizes at most $8$ are $4,6$,
so the two orbits both have size $4$. Each gives $24$ nonzero
vectors, since the scalars act transitively on each punctured
line. The two classes of elements of order $7$ in $K$ must
therefore be these orbits. For $x\in Q-\{1\}$ the stabiliser in $\Norm_K(P)$ is the
normaliser of $P$ in $Q\times \mathrm{L}_2(7)$, of order $147$.
This proves $\Norm_K(P)=N_0=P{:}E_0$ of order $24\cdot147$, with
$E_0=3\times 2\mathfrak{A}_4$. The same argument with the single class in either
full group gives $|N|=48\cdot147$. Indeed since $P$ is abelian,
fusion in $P$ is induced by the normaliser. The class fusion from $K$ to $F$
sends the two classes to distinct classes. The stabiliser at
$x$ is still of order $147$, so $\Norm_F(P)=N_0$.

The two normalisers $N=P{:}E$ are isomorphic over $N_0$. Take
complements to $P$ in them. Their intersections with $N_0$
are complements to $P$ there. Conjugate these intersections to
a fixed complement by the Schur--Zassenhaus theorem. The
images of the two complements in $\mathrm{GL}(P)$ normalise $E_0$. Projectively the centraliser
of $\mathfrak{A}_4$ is trivial. Indeed the centraliser of its Klein four is that
four group, as seen by writing two involutions over $\bar k$ as
$z\mapsto-z$ and $z\mapsto1/z$, and a $3$-cycle fixes no nonidentity
element. Hence the projective normaliser has size at most
$|\operatorname{Aut}(\mathfrak{A}_4)|=24$. Both complements attain the bound
$6\cdot24$. Also $\Norm_{\mathrm{GL}(P)}(E)=E$, since its projective
$\mathfrak{S}_4$ has characteristic subgroup $\mathfrak{A}_4$. Write $\ep$ for the
nontrivial character of $E/E_0$, inflated to $N$, and also for
the nontrivial character of $J/F$, inflated to $J$.
Now
\[
 L=\Norm_K(Q)=\Norm_G(Q)=\Norm_J(Q),\qquad
 D=\Norm_N(Q)=\Norm_{N_0}(Q),\qquad |L|=7056,\quad |D|=882.
\]
Indeed the scalars already act fully on $Q$, and the two orbit sizes on
lines are $4$ and $8$ before and after adjoining the outer coset.
Thus $\Cent_D(Q)=Q\times(7{:}3)$ in $\Cent_L(Q)=Q\times \mathrm{L}_2(7)$.

\paragraph{The construction.}
Use the complexes of Appendix~\ref{app:stable}, with the common
choice of the extension and map in Section~\ref{ap:stable:seven}
there. For calculations with ordinary characters take a complete
discrete valuation ring finite over $W(k)$ containing the roots of
unity of orders dividing the orders of the groups in question, and
use the lifts constructed at the end of that appendix. In these groups
Rouquier's construction~\cite[\S\S6.1--6.2.1, Theorems~6.2 and~6.3]{Rouq01}
uses a single orbit of lines. With the second group written
as an opposite group, the diagonal is
$\{(q,(q^{-1})^{\mathrm{op}}):q\in Q\}$. Its normaliser
consists of the pairs $(l,(d^{-1})^{\mathrm{op}})$ with $l\in L$,
$d\in D$ inducing the same action on $Q$. Its quotient by
the product of the centralisers has order $6$. This explains
why the isomorphism over $N_0$ allows the same map to be used
in the two constructions.
\par

\paragraph{The local projective bimodule.}
For use below the decomposition matrix for the principal block of
$\mathrm{L}_2(7)$ is
\[
 d=\begin{pmatrix}1&0&0\\0&1&0\\0&1&0\\1&0&1\\0&1&1\end{pmatrix}.
\]
By Section~\ref{ap:stable:seven}, the only indecomposable
projective module occurring on the source side in degree $-1$
for this block is the cover of the simple module of dimension
$5$. If the restriction of a module $X$ to $Q$ is a direct sum
of copies of $kQ$ and fewer than $5$ copies of $k$, the same
subsection shows that the term in degree $-1$ evaluated on $X$
is projective over $N$.

\paragraph{The differential after induction.}
For right modules induce the extended local projective first to
$L\times D^{\mathrm{op}}$, obtaining $V$ with its common map $V\to kL$.
By transitivity of induction, Rouquier's complex on $X$ is
\[
 \ind_D^N((\res_L X)\otimes_{kL}V)\longrightarrow\res_N X.
\]
This is (5) of Appendix~\ref{app:stable}, with $D$ here in
place of $L'$ there. The adjoint of the differential is induced
by $V\to kL$ and multiplication. By Section~\ref{ap:stable:seven},
isomorphisms in the stable categories on restriction to $N,L$
which agree in the stable category on restriction to $D$ give
isomorphic cones. The same applies to the summands of tensor powers
given by the same idempotent of the symmetric group algebra.
In each application, require the summands outside the principal
blocks to be projective.

In the singularity category a bimodule complex $V'\to M$
in degrees $-1,0$ of this form is isomorphic to the cokernel of
$V'\hookrightarrow M\oplus I$, using an additional embedding into a
projective-injective bimodule $I$. This cokernel is projective on
each side by splitting there. The dual construction represents the
inverse. As in Appendix~\ref{app:stable}, tensoring with these
bimodules preserves perfect bimodule complexes, so the products
with the dual are isomorphic to the regular bimodules in the
stable categories of bimodules. For the resulting stable equivalences
of Morita type and their composites, remove all projective direct
summands as bimodules from each of the two inverse bimodules.
The blocks have positive defect and the semisimple quotients are split. By
Hu and Xi~\cite[Lemma~3.1(1),(5),(6)]{ar14127301}, applied to opposite algebras,
the functors are adjoint in both orders and carry simples to
indecomposable nonprojective modules. Whenever such an
image is simple, the adjoint takes it back to the original
simple, since their stable composite is the identity.
\par

\subsection*{The first three images for the Thompson group}
The reduction of $b_2$ in block $2$ of $\B$ is simple by
the calculation of the reductions of ordinary characters in
Appendix~\ref{app:bm}. For the principal block of $G$ the restrictions
of the ordinary characters to $7$-regular elements span a space of
dimension $24$. Consider $\theta_2,\theta_6,\theta_7$ in that block.
Project to the block the products of characters of defect $0$
with all ordinary irreducible characters and the inductions of all ordinary
irreducibles of the maximal subgroup numbered $7$ in CTblLib, of
order $944784$ prime to $7$. For each of the three characters the
projective characters orthogonal to it span a space of dimension $23$,
and its pairings with all the projective characters have greatest
common divisor $1$. Thus the same argument by positivity as in
Appendix~\ref{app:bm} gives simple reductions. All four characters
are real. The characters
$\psi_6,\psi_7$ and $\psi_8,\psi_9$ restrict to the fifth and sixth
ordinary irreducible characters of $F$, respectively. The latter reduce
to simples by the modular table of $F$. This gives two pairs of extensions
exchanged by $\ep$, all self-dual and principal. The pairs have degrees
$1326,1377$. Each reduction is simple because it is simple
on restriction to $F$. The two extensions in each pair are
distinct since any isomorphism between them would be scalar
on restriction to $F$ and the characteristic is odd.

\paragraph{Restriction to subgroups of order $7$.}
Let $U_{52}$ be the simple reduction of the seventh ordinary irreducible
character of $K$, which has degree $52$. Write $S=S_2$.
The restrictions of $S,T_6,T_7$ to $K$ are direct sums of $U_{52}$
and a projective module. The constituent of defect $0$ is numbered
$10$ for $S$ and $29$ for either extension. Moreover
\[
 \bigwedge^2 U_{52}\cong U_{52}\oplus(\text{projective})
\]
by the modular table of $K$, since the ordinary exterior square is the sum
of characters $7$ and $29$. The ordinary character of the lift of $U_{52}$
takes value $3$ on both classes of elements of order $7$.
For every subgroup of order $7$ the fixed space therefore has
dimension at least $(52+6\cdot3)/7=10$, since the fixed lattice is
saturated. At most $7$ Jordan blocks can have length $7$, so at
least $3$ have smaller length. If there are $m$ shorter
blocks, then the exterior square has at least $\binom m2$ shorter
blocks from the pairwise tensor products alone, since each such
product has dimension prime to $7$. Thus $m\ge\binom m2$ and $m=3$.
None can have length $2,\ldots,6$, since its own exterior square
would have dimension prime to $7$, giving another short block.
Thus $U_{52}$ restricts to each such subgroup $Q_1$ as $k^3\oplus(kQ_1)^7$.
For $S,T_6,T_7$ and the trivial modules
the term in degree $-1$ is therefore projective by Section~\ref{ap:stable:seven}.

\paragraph{Agreement on restriction to the common subgroup.}
In the stable category the images of $S,T_6,T_7$ under the
respective functors $\Phi_G,\Phi_J$ are their restrictions to $N$.
Their restrictions to $N_0$ are isomorphic in the stable category.
Inducing a restriction from $N_0$ back to $N$ gives the sum of the
module and its tensor product with $\ep$.
For $T_6,T_7$ the two restrictions to $N$
are distinct and indecomposable modulo projectives since
$\Phi_J$ is a stable equivalence. Inducing the isomorphism
on $N_0$ and applying Krull--Schmidt in the stable category
therefore pairs $S$ with one of $T_6,T_7$, say $T$. Let $A=T|_N$. Then
\[
 \underline{\End}_{N_0}(A|_{N_0})\cong
 \underline{\End}_N(A)\oplus\underline{\Hom}_N(A,A\ep)=k
\]
by adjunction between restriction and induction in the stable
categories. Indeed $\Phi_J$ takes the two distinct simple modules
$T_6,T_7$ to $A,A\ep$ in some order, so the two summands on the
right are $k$ and $0$. Hence the isomorphism on $N$ can be scaled
to agree with that on $K$ in the stable category of $N_0$.
Restricting the latter to $L$ gives agreement on $D$.

\paragraph{Exterior and symmetric squares.}
The decompositions are
\[
 \wedge^2 S=S_6,\quad \mathrm{Sym}^2 S=k\oplus S_7,\qquad
 \wedge^2 T\doteq T_6,\quad \mathrm{Sym}^2 T\doteq k\oplus T_9,
\]
where $\doteq$ denotes isomorphism in the stable category.
The omitted ordinary constituents have defect $0$. In each
symmetric square the two self-dual simple modules in the principal
block occur once each and therefore split off. The isomorphisms
on restriction to $N,L$ agree on $D$ in the stable category
also for the exterior squares. Thus $\mathcal{F}(S_6)=T_6$.
Since $S$ and $S_6$
are distinct simples, $\mathcal{F}(S)=T_7$. The trivial modules
correspond by the common differential and the projectivity
calculation, so cancellation gives $\mathcal{F}(S_7)=T_9$.
$S_6|_N\doteq\ep S|_N$ and $S_7|_N\doteq T_9|_N$
by the same identities and cancellation.

\par
\paragraph{The Green correspondent of $\ep$.}
Since $3$ is invertible, the exterior cube of $T_7$ is a summand of
$T_7\otimes\wedge^2 T_7\doteq T_7\otimes T_6$.
The only composition factors of $T_7\otimes T_6$ in blocks of
positive defect are $T_2=\ep,T_7,T_8$, each once. They split
off by self-duality.
In the stable category $\bigwedge^3 T_7$ is therefore a
sum of a subset of these three simples. Their dimensions are
$1,3,5$ modulo $49$, and $\binom{1326}{3}\equiv1\bmod49$.
Thus $\wedge^3 T_7\doteq\ep$. Let $W=\wedge^3 S$. Its ordinary
lift has character $\theta_8+\theta_{19}$, with both
constituents in the principal block. No projective
summand occurs in $W$, since projective summands lift integrally
and the three nonempty subcharacters have degrees $6,44,1$
modulo $49$. Taking exterior cubes of the isomorphisms on $N,L$
gives isomorphisms of the restrictions of $W$ and $\ep$ in the
stable categories, agreeing on $D$. Hence $\mathcal{F}(W)=\ep$.
In particular $W$ is indecomposable, restricts to $P$ as $k$ plus
copies of $kP$ and is a trivial source endotrivial module.
Indeed the trace map splits off the scalars in $W^\vee\otimes W$,
and the complement is projective on restriction to $P$, hence
projective. Thus $W$ is also the Green correspondent in $G$ of
the linear character $\ep$ of $N$, and $W$ is self-dual.

Tensor the isomorphisms on $N,L$ for $W$ with those for $S$
and $\mathrm{Sym}^2S$. The resulting isomorphisms still agree
on $D$ in the stable category. Tensoring by $W$ induces an
autoequivalence of the stable category. For $S,S_7$ the unique
nonprojective summand of each tensor product has dimension prime to
$7$, hence lies in the only block of $G$ of full defect.
Cancellation therefore gives
\[
 W\otimes S\doteq S_6,\qquad
 \mathcal{F}(W\otimes S_7)\doteq T_8.
\]
This suffices for the table. The calculation for $\theta_{11}$
below independently proves that the nonprojective part of
$W\otimes S_7$ is simple.

\subsection*{Summands with vertex $P$}
Now use $P$ also in $\widehat B$, and write $\widehat N=\Norm_{\widehat B}(P)$.
For a group with Sylow $7$-subgroup $P$ write $[X]_P$ for restriction to the
Sylow normaliser with all summands of smaller vertex discarded.
Computations in this notation are in the additive category modulo
modules projective relative to cyclic subgroups (including projectives). Tensor product is
well-defined there by the tensor identity for induction. An indecomposable of vertex
$P$ is determined by this value, by Green correspondence.

By Appendix~\ref{app:inclusion}, the normaliser $\widehat N$ of
$P$ in $\widehat B$ is the fibre product of $P{:}E$ and
$D_{16}=\langle r,d:r^8=d^2=1,\ drd=r^{-1}\rangle$ over
$E/E_0=D_{16}/D_8$, with $D_8=\langle r^2,d\rangle$.
On the subgroup $N$, projection to $D_{16}$ sends $P{:}E_0$ to $1$ and the other coset to a fixed
reflection outside $D_8$. The block of $\Cent_{\widehat B}(P)=P\times D_8$ in the maximal Brauer pair for block $73$
corresponds to the faithful simple $D_8$-module of dimension $2$. Let $\mathcal{L}=s(P)$, the
Brauer quotient at $P$, viewed as one of the two self-dual extensions
of this simple module to $\widehat N$. Equivalently it is a faithful representation of $D_{16}$
of degree $2$ inflated over the fibre product. Indeed any
other self-dual extension differs by a self-dual linear character of $E$, and
only $1,\ep$ occur, since $E_0$ has odd abelianisation.
For a module $X$ in block $73$ write
\[
 [X]_P=\mathcal{L}\otimes x
\]
with $x$ an $N$-module considered modulo summands projective
relative to cyclic subgroups. Indeed on the faithful part the
restriction to $D_8$ is a sum of copies of its unique faithful
simple. Taking $\Hom_{D_8}(\mathcal{L},-)$ gives a module
for $\widehat N/D_8\simeq N$, and evaluation gives the
asserted tensor decomposition. These operations preserve
relative projectivity for cyclic subgroups by restriction to $P$.
\par

\paragraph{The effect of restriction at $P$.}
For $X$ as above,
\[
 [Y(X)]_P=x,\qquad [Y'(X)]_P=\ep x.                     \tag{1}
\]
For an indecomposable $X$ of vertex $P$, induction of
$[X]_P$ from $\widehat N$ gives $X$ modulo summands
projective relative to cyclic subgroups by Green correspondence.
For smaller vertices both sides vanish in this quotient.
Restrict the inclusion bimodule
to $N\times\widehat N^{\mathrm{op}}$. Before projection to blocks,
the only double coset whose stabiliser has a Sylow $7$-subgroup of
order $49$ is $\widehat N$ itself, since $P$ is the unique Sylow
$7$-subgroup on both sides. Every other stabiliser has cyclic Sylow
$7$-subgroups, so its orbit yields only modules projective relative to
cyclic subgroups. For the coset $\widehat N$ itself, projecting to
the faithful central character gives restriction from $\widehat N$
to $N$.
On applying $\Hom_{D_8}(\mathcal{L},-)$ to describe the source modules, this restriction is tensoring
with $\mathcal{L}|_N=1\oplus\ep$.
Its two terms are indecomposable since $kN$ has one block and these
are twisted regular bimodules under this equivalence.
Projection to the two blocks leaves both terms. Indeed, each of
$Y,Y'$ still has nonzero Brauer quotient at $\Delta P$ after
restriction to $N\times\widehat N^{\mathrm{op}}$, since the action of
$\Delta P$ is unchanged. Thus each gives one term, and $Y(s)=k$
fixes the first. This proves (1). In particular $Y(N_*)\doteq W$
by the sign and the Green correspondence.

Let $B$ be the simple module with Brauer character $b_2^0$. By the description of
the maximal Brauer pair for Baby Monster block $2$ in Appendix~\ref{app:bm},
$D_8$ acts on $[B]_P$ by the invariant nontrivial linear character of $D_8/\langle r^4\rangle$.
This character extends to a linear character $\lambda$ on $D_{16}$ trivial on
the chosen outer reflection, with $\lambda(d)=\lambda(r)=-1$.
Then
\[
 \lambda\otimes\mathcal{L}\cong\ep\otimes\mathcal{L} .
\]
Indeed $\lambda\ep$ is trivial on rotations and all reflections have
character value $0$ on $\mathcal{L}$. In the ordinary restriction
of $b_2$ to $G$ the projection to the principal block is $\theta_2$,
so the corresponding summand of $B|_G$ is $S$. All other
blocks of $G$ have smaller defect. Since $\lambda|_N=1$,
restriction to $N$ now gives $[B]_P=\lambda\otimes[S]_P$.
Thus, writing $A=[S]_P$, tensoring by $B$ replaces $x$ in
the decomposition of $[X]_P$ by $\ep A\otimes x$. This holds
also after projection to block $73$, since every other faithful
block has smaller defect.

\paragraph{The images of $s_{185}$ and of the reduction of $\chi_{186}$.}
The bimodules $Y,Y'$ lift to $7$-permutation lattices, which are
direct summands of the lifted bimodule for restriction followed
by block projection. The two possible class fusions from $G$ to
$\widehat B$ in CTblLib~\cite{CTblLib} give the same projections
\[
\begin{array}{c|l}
 \chi_{185}&1+2+6+8\\
 \chi_{186}&2+6+7+8+11+2(16)
\end{array}
\quad
\begin{array}{c|rrrrrr}
 \theta_i&i=2&6&7&8&11&16\\ \hline
 \theta_i(q)&3&3&5&6&5&8
\end{array}
\]
at $q\in Q-\{1\}$, with $\theta_1(q)=1$. The two summands
have trace $3$ for $\chi_{185}$ and $5$ for $\chi_{186}$,
by Appendix~\ref{app:inclusion}. The only subcharacters
of these traces are $\theta_2,\theta_6$ in the first case
and $\theta_7,\theta_{11}$ in the second. Since each occurs
just once the two summands must take different choices.
In particular one image of a reduction of $\chi_{186}$ is $S_7$.
Exactness and nonvanishing
on every simple force the reduction of $\chi_{186}$ to be simple.

Projecting the tensor product of the lifts of $B$ and $s_{185}$
to block $73$ gives $\chi_{185}+\chi_{186}+\chi_{187}$.
On reduction the three simple modules split off by self-duality and
multiplicity $1$. With $x=[Y(s_{185})]_P$, $y=[Y(s_{186})]_P$,
$C=[S_7]_P$, (1) gives
\[
 x+y+1=\ep A\otimes x,\qquad A^{\otimes2}=1+\ep A+C .
\]
If $x=A$, then the right side of the first equation is
$\ep+A+\ep C$. The three terms are indecomposable in
the quotient by Green correspondence, and none is trivial.
Indeed $\ep$ is nontrivial and the other two dimensions are
$3,5$ modulo $7$, since terms of smaller vertex have dimension
divisible by $7$. This contradicts the trivial summand on the left.
Hence $x=\ep A$, $y=C$. The actual normalised images are
$S_6,S_7$ by indecomposability and the Green correspondence.
\par

\subsection*{The endotrivial module for the Baby Monster and the images of $s_{195}$ and $D_*$}
The following construction gives the endotrivial module $t$ used in the definition of $D_*$.
Let $N_b=\Norm_\B(P)$, $\ell=\Norm_\B(Q)$ and $D_b=N_b\cap\ell$.
The character $\ep$ of $E$ inflates to $N_b$ and is
trivial on $D_b$, since the line stabiliser in $E$ lies
in $E_0$. For $M=\ind_{N_b}^\B\ep$,
\[
 M(Q)=k[\ell/D_b],\qquad
 \underline{\End}_{k\B}(M)\ \xrightarrow{\sim}\
 \End_{k\ell}(M(Q)).                                      \tag{2}
\]
Indeed the fixed cosets correspond to Sylow groups containing $Q$,
all conjugate under $\ell$ by Sylow conjugacy in $\Cent_\B(Q)$.
Since $\ep|_{D_b}=1$ this gives the first isomorphism.
By Mackey decomposition a basis of the endomorphism algebra of $M$
is indexed by the double cosets on which the two characters agree
on the intersection of the stabilisers. Distinct Sylow $7$-subgroups
intersecting nontrivially intersect in just one line.
Since $N_b$ is transitive on the
lines of $P$, conjugating this line to $Q$ on
each side by elements of $N_b$ gives a representative in
$\ell$ unique up to multiplication on either side by $D_b$,
since the intersection determines the line. Thus these double
cosets correspond to the nonidentity $D_b$-double cosets in $\ell$.
For a representative
$g\in\ell-N_b$, the stabiliser $N_b\cap{}^g N_b$ already normalises
$Q=P\cap{}^gP$ and the two linear characters on it are trivial.
On passing to $Q$-fixed cosets the corresponding basis element
gives, up to a nonzero scalar, the matrix with entries $1$ on the
corresponding $\ell$-orbit of pairs of cosets and $0$ elsewhere.
The identity goes to the identity. The remaining stabilisers have
order prime to $7$, so the corresponding endomorphisms factor
through projectives. Conversely any map through a projective
induces zero on the Brauer quotient. This proves (2).

The index $|\ell:D_b|$ is prime to $7$. The unique summand $t$ of $M$
with vertex $P$ and $t(P)=\ep$ therefore satisfies $t(Q)=k$.
Indeed the trivial summand splits in $M(Q)$, and primitive idempotents
there correspond by (2) to nonprojective indecomposable
summands of $M$. A summand of vertex $Q$ gives a projective
module over $\ell/Q$ and the trivial summand there is
nonprojective, so it must be $t(Q)$. On restriction to $P$
a basis of $t$ permuted by $P$ has one fixed point for $P$
and one for each subgroup of order $7$. These coincide, so the
other orbits are regular. Thus $t$ is endotrivial on restriction
to $P$, hence endotrivial.
It is self-dual by Green correspondence and belongs to
the principal block since $\Cent_\B(P)$ acts trivially on $t(P)$.

To determine the character of the $7$-permutation lift, take
$T=\Cent_\B(a)=2.{}^2E_6(2).2$ for one of the two elements $a$
of class $2A$ in $\Cent_\B(P)$.
The structure of the normaliser of $P$ gives $\Norm_T(P)$ as the inverse image of $E_0$ in $N_b$
(the two $2A$ elements are exchanged). The $P$-fixed cosets of
$\B/T$ thus include the orbit of size $2$ of $N_b$ with permutation character
$1+\ep$. Consequently $t$ occurs in this permutation module
by Brou\'e~\cite[Theorem~3.2(4)]{Broue85}.
The constituents in the principal block are $1,3,13,15$ once each, with
traces $1,19,65,1$ on elements of order $7$. The trivial summand accounts for $b_1$,
so trace $1$ forces $b_{15}$ alone. Inflate to $\widehat B$.

Projecting the tensor product of the lifts of $t$ and $s_{185}$
to block $73$ gives a lattice of character $\chi_{195}$.
The endomorphism algebra of its reduction still has dimension $1$.
Indeed the tensor product of the dual of the lift of $t$ with that
lift splits as the trivial lattice plus a projective lattice by
the trace map and lifting of projectives. By adjunction the endomorphism
algebra of the whole tensor product commutes with reduction, since
$s_{185}$ is simple and the spaces of homomorphisms to projective
lattices commute with reduction by duality. This also holds after
block projection, which takes a direct summand of the endomorphism
algebra. The self-dual reduction has only self-dual factors, so
a simple quotient embeds, and the resulting nonzero endomorphism
forces simplicity. At $P$ tensoring by $t$ multiplies the
multiplicity module by $\ep$. Thus (1) gives $Y(s_{195})=S$,
since $\ep^2 A=A$. The tensor product $t\otimes s_{186}$ has
a unique nonprojective summand by endotriviality, and it
belongs to block $73$ by its vertex $P$ and central character.
Its multiplicity module is $\ep C$. By the Green correspondence
the nonprojective summands of $Y(D_*)$ and $W\otimes S_7$ are
isomorphic. Thus $\mathcal{F}Y(D_*)\doteq T_8$.
\par

\subsection*{The image of the module with vertex $Q$}
Project the tensor product of the lifts of $B$ and $s_{186}$
onto block $73$. Its ordinary character is $185+186+187+188$.
The two simple factors $s_{185},s_{186}$ occur once each on
reduction and split off integrally. For this splitting and
the restriction of the remaining lattice to $Q$
take $\OO=W(k)$. The characters $b_2,\chi_{185},\chi_{186}$ are rational
and have simple reductions, so their lattices can be taken over this ring. Indeed a
lifted primitive idempotent for each such simple, projected in characteristic
$0$ by its rational central idempotent, has that character with multiplicity $1$ by Brauer
reciprocity. Any invariant lattice then gives the simple reduction.
Take generators of the two rank-one lattices of homomorphisms
to and from the lattice lifting each simple summand. They reduce
nontrivially by saturation. Their composite on the simple module
is invertible by multiplicity $1$, so the composite on the lattice
is invertible. This gives the splitting.

Denote the remaining lattice and its reduction by $R_*$.
The factors are $s,s,H$. In the notation of (1) there is no summand with vertex $P$.
Indeed $A\otimes C$ is computed in $J$ by restricting
$T_7\otimes T_9$. Its projection to the principal block consists of $T_7,T_8$,
once each, and splits by self-duality. Other blocks have smaller defect.
Hence $\ep A\otimes C=\ep A+C$, accounted for by the two split
summands. Thus $R_*$ is projective relative to cyclic subgroups.
The degrees of $s,H$ are $2,3$ modulo $7$, respectively.
A direct summand of smaller vertex has degree divisible by
$7$, so no simple summand is possible. This forces
indecomposability, and its dimension is $14$ modulo $49$, so its
vertex has order $7$. The module is self-dual by cancellation.
A self-dual factor occurring once cannot be both a submodule
and a quotient without splitting off. Hence only $s$ occurs
in the head and socle, once in each, and the layers are $s/H/s$.

The module $R_*$ has trivial source. Indeed a lattice over $\OO Q$
is a sum of copies of $\OO$, $\OO[\zeta_7]$ and $\OO Q$,
where a generator of $Q$ acts on the middle lattice by multiplication
by a primitive seventh root $\zeta_7$. The order $\OO Q$ is
$\OO\times_k\OO[\zeta_7]$ by evaluation at $1,\zeta_7$
(the resultant at $1$ is $7$). A lattice lies between the sum
of its two projected lattices and the conductor times that sum.
Its residue subspace projects onto both factors. Splitting off the
two kernels leaves the graph of an isomorphism, and lifting bases
gives the asserted three types. The reduced lengths are $1,6,7$,
with traces $1,-1,0$ on a generator. The positive trace
$128+180=308$ gives a trivial summand on $Q$. Conjugate a
vertex to $Q$. By Mackey decomposition the nonprojective
summands on restricting to $Q$ are conjugates of the source,
since distinct lines intersect trivially. Hence the source
is trivial.

\paragraph{Two Scott modules.}
The nonprojective part of $Y(R_*)$ is $\Sc(G,Q)$. Indeed,
it is a trivial source module with vertex $Q$ up to conjugacy,
since $Y$ gives a splendid stable equivalence and $|Q|=7$.
The quotient onto $s$ gives a nonzero stable homomorphism
to $k$ after applying $Y$. For if a nonzero map to a simple
module factors through a projective, it lifts to the projective
cover and the lift is surjective by Nakayama's lemma. Then
the cover splits off the source, which is impossible here.

The claim is that $\mathcal{F}$ carries this Scott module to $\Sc(J,Q)$.
For either group the Brauer quotient of the Scott module at $Q$
is the projective cover of $k$ over $L/Q$. Indeed the augmentation
of $k[G/Q]$ on fixed points gives the augmentation of $k[L/Q]$,
and globally the Scott summand alone carries it. Its vertex
is $Q$ since the augmentation is nonzero on this Brauer
quotient. Thus the quotient is an indecomposable projective
by Brou\'e~\cite[Theorem~3.2(3)]{Broue85}. The same proof works
for $J$. Since $\Cent_L(Q)/Q=\mathrm{L}_2(7)$ is normal of index $6$ in
$L/Q$, restriction to $\Cent_L(Q)/Q$ preserves projective covers
by \eqref{eq:crossedrad}. Thus the cover has dimension $7$
by the decomposition matrix $d$.
\par

By Mackey decomposition, on restriction to $A_0=N,L,D$
each Scott module is a direct summand of a sum of modules
$kA_0$ and $k[A_0/S]$ with $|S|=7$. By Lemma~\ref{lem:linehom}
the space of stable homomorphisms between the two restrictions
is the direct sum, over representatives $S$ of the conjugacy
classes of subgroups of order $7$ in $A_0$, of the spaces of
$k[\Norm_{A_0}(S)/S]$-homomorphisms between the Brauer quotients at $S$.

Fix an isomorphism of $L/Q$-modules at $Q$. Restrict to $D/Q$
and conjugate by $N$ to obtain maps at all lines of $P$.
The maps are independent of the conjugating elements by
$D/Q$-linearity. This gives a stable isomorphism on $N$.
On $L$, if two lines in $P$ different from
$Q$ are conjugated by an element of $L$, then that element normalises
their respective joins with $Q$, namely $P$, hence lies in $D$.
Thus the transported maps, together with the fixed one at $Q$,
give an isomorphism in the stable category on restriction to $L$.
By the same description of stable homomorphisms, this agrees
with the isomorphism for $N$ on restriction to $D$.
The common differential proves the claim.

\paragraph{The character of the Scott module for $J$.}
The maximal subgroups of $F$ numbered $1$ and $5$ in CTblLib~\cite{CTblLib} have Sylow
$7$-subgroups of order $7$. For each of these two maximal subgroups the permutation
module on the cosets of a Sylow $7$-subgroup has the trivial module
as a summand, since the index is prime to $7$. Thus inducing the
trivial module to $J$ gives a summand of $k[J/Q]$ with trivial
quotient, hence contains $R_J=\Sc(J,Q)$. In the principal block
the two induced characters have exactly six
common constituents, $\psi_1,\psi_2,\psi_5,\psi_8,\psi_9,\psi_{15}$,
each with minimum multiplicity $1$ and with traces $1,1,5,5,5,4$, respectively.
Tensoring by $\ep$ preserves $R_J$, since $L$ lies in $F$ and
the Brauer quotient at $Q$ determines a trivial source module
of vertex $Q$.
Both $\psi_1$ and $\psi_2$ occur, and $\psi_8$ and $\psi_9$ would occur
together. The trace $7$ proved above therefore forces $\psi_1+\psi_2+\psi_5$.

In the basic algebra of $J[1]$ the trivial module and the sign module are $V_1,V_2$.
Restriction to $F$, invariance under tensoring with $\ep$ and
Clifford theory give $V_1,V_2,V_3$ as the composition factors of
the reduction of $\psi_5$, each once. Indeed the restriction of
$\psi_5$ has constituents numbered $3$ and $4$. Each reduction has
as composition factors the trivial module and one of the two
interchanged simple modules of dimension $1104$.
Inducing either simple module gives the self-dual simple module $V_3$.
Also
\[
 [P_2]=[V_1]+3[V_2]+2[V_3]+[V_{16}],\qquad P_2=P(V_2).
\]
The projective cover of the trivial module for $F$ has ordinary
constituents numbered $1,3,4,27$. The last has as Brauer constituents
the trivial character, both characters of degree $1104$ and one of
degree $320009$. By \eqref{eq:crossedrad}, applied with $|J:F|=2$,
the projective cover of $\ep$ for $J$ restricts to the projective
cover of the trivial module for $F$. Its ordinary character is the
sum of $\psi_2,\psi_5$ and the extension of character $27$ containing
$\ep$ on reduction. The calculation below determines which simple module above
the constituent of degree $320009$ occurs in this cover.

Determine the signs as follows.
From now until the determination of the signs, number the ordinary
characters and simple modules of $F[1]$ within that block. Under
the graph automorphism the fixed
positions are, respectively,
\[
 (1,4,5,10,11,12,15,22,27),\qquad
 (1,4,5,10,11,14,15,18,21).
\]
In this order the ordinary extension pairs in $J$ have
the following indices in the full table
\[
\begin{split}
 &(1,2),(6,7),(8,9),(24,25),(26,27),\\
 &(35,36),(51,52),(69,70),(88,89).
\end{split}
\]
Let $D_0$ be the submatrix of the decomposition matrix of
$F[1]$ on the two fixed lists. The first five fixed ordinary
characters give the first five coordinate vectors. The supports
for the last four are
\[
 \{1,6\},\quad\{3,7\},\quad\{2,4,5,7,8\},\quad\{4,5,6,8,9\},
\]
with all nonzero entries equal to $1$. Number the vertices for $J$
by the positions of the orbits of simples of $F[1]$ in increasing order,
using the smaller position for a pair. Each fixed simple
gives two vertices, denoted by $i+,i-$ for the $i$th fixed
simple, and the trivial module comes first. With $C$ the
Cartan matrix of the algebra in Appendix~\ref{app:bm},
order the signs so that
\[
       (C_{i+,j+}-C_{i+,j-})_{i,j}=D_0^{\mathrm{t}}D_0 .
\]
Indeed, in the notation of Appendix~\ref{app:bm}, let
$e_i$ correspond to the $i$th fixed simple. For the
idempotents $e_i(1\pm g)/2$ the two corner dimensions
$C_{i+,j+},C_{i+,j-}$ are the dimensions of the $+1$
and $-1$ eigenspaces of $\sigma$ on $e_i A e_j$.
Check their difference using the integral involution of
Appendix~\ref{app:bm}. Since $2$ is a unit, the dimensions of the
two eigenspaces are unchanged on reduction. Over the fraction field
the trace is the sum of the ratios $z_{sj}/z_{si}$ over the fixed
ordinary rows $s$ containing both projectives. Indeed, the other
coordinates are interchanged in pairs. Each of these ratios is
$1$ or $-1$ since the automorphism is an involution.

The aim is to write $z_{si}=a_s b_i$ on the incidences of
$D_0$, with $b_i=\pm1$. In the bipartite graph of the nine fixed
rows and nine fixed projectives there are $19$ edges. It is connected,
and adjoining the edges $(8,4)$ and $(8,5)$ to the tree obtained
by deleting them gives two cycles with rows $8,9$ and columns
$4,8$ and $5,8$, respectively. Thus it suffices to show that the
two ratios on each cycle are equal. In the numbering in $F[1]$
the rows are $22,27$ and the pairs of vertices are $10,18$ and
$11,18$. The coordinates common to either pair are
$22,23,24,27$. In Section~\ref{ff:seven} the residue space
after scaling the projections to be full has dimension $1$ or $3$,
has all projections nonzero and contains no coordinate axis.
For the other of $10,11$ the same description follows by
contragredience and trace duality. A spanning vector in dimension
$1$, or a defining linear form in dimension $3$, therefore
has all four coordinates nonzero. The involution preserves this
space and fixes the coordinates $22,27$ up to the indicated
scalars. The scalars at these two coordinates must agree modulo
$7$ and hence agree, since they are signs. This proves the
factorisation by choosing the $a_s,b_i$ along the tree.

Ordering the two vertices above $i$ according to $b_i$ now gives
the stated Cartan differences. The only remaining choice is
simultaneous interchange, removed by taking the trivial module first.

Write $D_1$ for the matrix of differences of decomposition
numbers of the two ordinary extensions, first minus second,
at the vertices $j+$. Since the entries of $D_0$ are $0$ or $1$
and tensoring with $\ep$ exchanges both pairs of extensions,
Clifford theory gives $|D_1|=D_0$
entrywise. In the Cartan differences the induced ordinary
characters cancel and each extension pair contributes
the product of its two differences. Hence $D_1^{\mathrm{t}}D_1=D_0^{\mathrm{t}}D_0$.
Since $D_1D_0^{-1}$ is lower triangular and orthogonal,
$D_1=\operatorname{diag}(\eta_i)D_0$ with $\eta_i=\pm1$
and $\eta_1=1$.

For a projective character of $J[1]$ let $v$ be the column
vector of differences of its coefficients on the nine
ordinary pairs. Write $a$ for the multiplicities of the
nine fixed projectives on restriction to $F$, obtained
by decomposing the restricted character in the columns
of the decomposition matrix of $F[1]$. Then
$z=D_0^{-1}\operatorname{diag}(\eta_i)v$ gives the differences
of multiplicities of the two projective covers at each
fixed vertex, so
$|z_i|\le a_i$ and $a_i-z_i$ is even.
Induce ordinary characters from the maximal subgroups of $J$
numbered $5,2$ in the Character Table Library~\cite{CTblLib}. Both have
order prime to $7$. The subgroup and character numbers,
with the vectors after projection to the principal block, are
\[
\begin{array}{c|c|c}
 &a&v\\ \midrule
 (5,1)&(1,0,1,0,0,1,1,1,0)&(1,0,1,0,0,2,0,2,2)\\
 (2,173)&(0,0,0,1,1,0,0,1,7)&(0,0,0,1,1,0,0,3,4)\\
 (2,41)&(0,1,0,0,0,0,0,0,0)&(0,1,0,0,0,0,0,1,0)
\end{array}
\]
Of the $256$ sign choices, successively $16,4,2$ remain.
They are $(1,1,-1,1,1,1,\pm1,1,1)$. Equivalently, if
one first orders each pair of simple extensions to make
the diagonal of $D_1$ positive, then the two permutations
needed to agree with the numbered vertices are
$(6\,7)(17\,18)$ and $(6\,7)$. Both choices give the stated
$P_2$ and assign $\psi_6,\psi_7,\psi_9,\psi_8$ to vertices $4,5,6,7$.
The Scott module has composition factors $2V_1+2V_2+V_3$ and
is self-dual. By augmentation and tensoring with $\ep$ both
$V_1$ and $V_2$ occur in the head, hence also in the socle.
The unique copy of $V_3$ cannot occur in either without splitting
off. Thus the head and socle are both $V_1\oplus V_2$, and the
middle layer is $V_3$.
\par

\subsection*{Removing simple submodules and quotients after composition}
Write $\mathbf1=V_1$ and $\ep=V_2$. Use the normalised
composite $Z$ on the module category. Since $Z(s)=\mathbf1$,
its normalised adjoint takes $\mathbf1$ to $s$ in this category.
Recall that $Z(R_*)=R_J\oplus P'$ with $P'$ projective.
Adjunction gives $\dim\Hom(Z(R_*),\mathbf1)=1$.
Thus $P'$ contains no projective cover of $\mathbf1$ and by
symmetry no copy of $\mathbf1$ in its socle.
The images of the inclusion of $s$ in $R_*$ and the projection
onto $s$ therefore have zero components at $P'$.
Exactness gives
\[
 Z(H)=\ker(R_J\longrightarrow\mathbf1)/
                  \operatorname{im}(\mathbf1\longrightarrow R_J)
                  \ \oplus\ P'.
\]
By Hu and Xi~\cite[Lemma~3.1(5),(6)]{ar14127301}, as applied above, $Z(H)$ is
indecomposable and nonprojective, so $P'=0$. Write $M=Z(H)$.
It is self-dual since the two maps on $R_J$ are dual up to
scalars. The single factor $V_3$ cannot occur in the head
or socle without splitting off. Hence the layers are $\ep/V_3/\ep$.
These layers determine the module. Indeed the composition
factors of the projective cover $P_1$ of $\mathbf1$ are obtained
from those of $P_2$ by tensoring with $\ep$, which interchanges the
extensions at $15,16$ and fixes $V_3$. A nonzero map $P_1\to P_2$
exists by the formula for $[P_2]$. Its image has head
$\mathbf1$ and contains $\operatorname{soc} P_2=\ep$.
All its composition factors occur in both $P_1$ and $P_2$, so
they lie among $\mathbf1,\ep,V_3$. The claim is that $V_3$ occurs.
Indeed $\mathbf1$ occurs just once in $P_2$, and
$\operatorname{Ext}^1_J(\mathbf1,\ep)=0$, since restriction
to the perfect subgroup $F$ of index $2$ is injective on first
cohomology and $\ep|_F$ is trivial. Thus the image could not have a
nonzero radical with only $\ep$ as a composition factor.
Every quotient of $P_2$ supported on $2,3$ kills the image of
$P_1$. Such a quotient therefore has at most two factors $\ep$
and one $V_3$. The largest such quotient maps onto $M$ and
so is $M$.

Apply $Z$ to the head and socle of $N_*$. This gives
\[
 M\xrightarrow{\ i\ }\ep\oplus P''\xrightarrow{\ q\ }M,
 \qquad qi=0,\qquad \ker q/\operatorname{im}i\cong\mathbf1\oplus Z(U).
\]
Here $i$ is injective, $q$ is surjective and $P''$ is projective.
Both components involving the summand $\ep$ are nonzero,
since the two maps from and to $H$ are nonzero in the stable
category. Thus these components are projection onto the head
and inclusion of the socle, up to scalars. Since $q$ induces
a surjection on heads, it is surjective from one copy $P_2$
in $P''$. Change coordinates among the projectives by lifting
every other projective component through this surjection.
Then $\ker q=K_0\oplus P'''$, where $P'''$ is the remaining
projective and $K_0$ consists of the pairs $(e,v)\in\ep\oplus P_2$
with $q(e,v)=0$. Projection onto $P_2$ embeds $K_0$ in $P_2$
since $q$ is injective on $\ep$.

The induced map $M\to K_0$ is injective. Indeed its image projects
nontrivially to $\ep$ in $\ep\oplus P_2$. An image of length $2$
would have socle $V_3$, impossible in $P_2$. A simple image would
map into $\soc P_2$, which $q$ kills since the cover has nonzero
kernel and simple essential socle. This also contradicts $q(e,v)=0$
and the nonzero projection onto $\ep$.
Extend the component $M\to P'''$ along this embedding
to $K_0\to P'''$ by injectivity. Subtracting the extension
on $K_0\oplus P'''$ makes the component of $i$ in $P'''$
zero. Thus $P'''$ is a summand of $\mathbf1\oplus Z(U)$,
which has no projective summand by the same lemma. Hence $P'''=0$.
Subtracting the two copies of $M$ gives
\[
 [\mathbf1]+[Z(U)]=[\ep]+[P_2]-2[M]=[\mathbf1]+[V_{16}].
\]
This proves $Z(U)\simeq V_{16}$ and also
$Z(N_*)=\ep\oplus P_2$ as an actual module.

\paragraph{The images under the composite functor.}
All images in the opening table now follow from restriction
to the Thompson group and the calculation for $J$.
Next determine the character of a lift needed for subsequent
mutations in block $73$. Only this calculation uses the
equivalences involving the Monster.
\par

\subsection*{A lift of $D_*$}
The argument uses two results from Appendix~\ref{app:bm}.
\begin{itemize}\setlength\itemsep{1pt}
\item In induction from $\widehat B$ to the Monster, from the
inflation of block $2$ of $\B$ to block $2$ of the Monster, there
is a summand $I$ of vertex $\Delta P$. Restriction from the latter
block to $\widehat B[73]$ has two self-dual summands $X_\pm$
of vertex $\Delta P$. Use the splendid stable equivalences
and the Brauer quotients of their bimodules at $\Delta P$.
For $X_\pm I$ the quotients correspond to the two self-dual
extensions of the faithful simple $D_8$-module after removing
the source character $\lambda$. Indeed, in (3) of
Appendix~\ref{app:inclusion}, applied as in Appendix~\ref{app:bm},
the intermediate Steinberg module and its dual cancel, and the
two extensions for the restriction summands differ by $\ep$.
\item $I(b_4^0)=m_{15}^0$, where $m_i$ denotes the $i$th
ordinary irreducible character of the Monster. That proof uses the first
two pairs of simples for $I$, the rank~$21$ of the projective characters
orthogonal to $m_{10},m_{13},m_{15}$ and the simplicity of $b_4^0$.
It requires no correspondence with a simple module in block $73$.
\end{itemize}

The claim is that the nonprojective parts of $X_+(m_{15}^0)$ and
$X_-(m_{15}^0)$ are $s_{186}$ and $D_*$ in some order.
Let $\gamma_i$ denote the ordinary irreducible characters of the Baby
Monster centraliser $(2^2\times F_4(2)){:}2$ of an involution of class
$2C$, in the order of CTblLib~\cite{CTblLib}. For all $64$ possible class
fusions, restriction of $b_4$ followed by projection to block $60$
gives $\gamma_{99}$, and $\gamma_{93}\gamma_{99}$ is the inflation
of $\psi_9$.
The centraliser contains $N_b$, since $N_b$ fixes the unique
$2C$ element of the Klein four group in $\Cent_\B(P)$. The real
linear character $\gamma_{93}$ restricts to the invariant
nontrivial linear character of that four group and agrees up to $\ep$ with $\lambda$ on the
normaliser. The only block of full defect over this character is
block $60$, since twisting by $\gamma_{93}$ gives the inflation of
the unique block of full defect of $J$. Thus the multiplicity module
in $[b_4^0]_P$ is $[T_9]_P$ up to $\ep$. Indeed the two
isomorphisms of $P$ with a Sylow subgroup of $J$, one via
$K$ and the other via the centraliser quotient, give
the same image $E$ of the normaliser. They therefore differ
by an element of $\Norm_{\mathrm{GL}(P)}(E)=E$. After correction
by an inner automorphism, one complement can be conjugated to the other by an element of $P$, and their action on $P$ is faithful.

The composites above act on this value by the two characters $1,\ep$
of $E/E_0$. Compare their summands of vertex $\Delta P$ with
those of the bimodules for $s\otimes-$ and $N_*\otimes-$
projected between these blocks. For $U_0=s,N_*$ the bimodule for
$U_0\otimes-$ before projection has Brauer quotient at $\Delta P$
canonically isomorphic to $U_0(P)\otimes_k k\Cent_{\widehat B}(P)$.
Indeed, send $\bar u\otimes g$ to the class of $u\otimes g$ for
$u\in U_0^P$, $g\in \Cent_{\widehat B}(P)$. The map commutes with
the normaliser action, and is an isomorphism by taking the fixed
elements in the tensor product of a basis of $U_0$ permuted by $P$
and the group basis. Projection gives the two self-dual
extensions, since the source character of $D_8$ is linear, the
target simple $D_8$-module is faithful and $s(P),N_*(P)$ differ by $\ep$.
By Brou\'e~\cite[Theorem~3.2(3)]{Broue85}, the summands of
vertex $\Delta P$
are determined by their Brauer quotients. Each composite $X_\pm I$
has just one nonprojective indecomposable summand, since it gives a
stable equivalence of Morita type between blocks. For the projected tensor
products, summands with smaller diagonal vertices have images
projective relative to cyclic subgroups.
Since $[T_9]_P=C$, the two multiplicity modules are $C$ and
$\ep C$ by (1). These are precisely the ones for $s_{186}$ and
$D_*$, in some order. The Green correspondence therefore proves
the assertion independently of the third pair of images under
restriction from the Monster to block $73$.

Let $d$ be the character of the lattice remaining after projection
of the tensor product of the lifts of $t$ and $s_{186}$ onto block
$73$ and removal of projective summands. This lattice reduces to $D_*$.
The two Monster restriction summands differ, modulo projective
bimodules, by tensoring on the spin side with $t$. Indeed
tensoring twice adds only a projective bimodule, since
$t^{\vee}\simeq t$, $t^{\vee}\otimes t$ is trivial plus
projective and each restriction summand is projective on
the Monster side. Thus tensoring preserves indecomposability
modulo projective bimodules. The sign $t(P)$ interchanges
the Brauer quotients at $\Delta P$, so the assertion follows
by Brou\'e~\cite[Theorem~3.2(3)]{Broue85}.

This isomorphism modulo projective bimodules lifts integrally
by uniqueness of the $7$-permutation lifts. On $m_{15}^0$
the restriction summand giving $s_{186}$ has no projective direct
summand by Hu and Xi~\cite[Lemma~3.1(5),(6)]{ar14127301}.
The image of a lattice of character $m_{15}$ has character
$\chi_{186}$, since its reduction is simple and the degree
determines a unique ordinary irreducible character. Any two lattices with
this character are homothetic, by rescaling an inclusion to be
nonzero on reduction and using simplicity.
Thus each multiplicity in $d$ is bounded above by the corresponding
multiplicities in the projections to block $73$ of the restriction
of $m_{15}$ and of $b_{15}\chi_{186}$. The character obtained by
taking their minimum at each constituent is $194+195+196+198+204+209$.
On $7$-singular classes $d$ equals the second projection.
Among subcharacters of this minimum that condition leaves
\[
 194+209,\qquad195+196+198+209,\qquad194+195+196+204+209.
\]
Finally $\Hom(t\otimes s_{186},s_{195})$ has dimension $1$
by adjunction. Indeed the projection of $t\otimes s_{195}$ to
block $73$ is $s_{185}$ plus projectives, since $t$ is self-dual
endotrivial and the projected product with $s_{185}$ is $s_{195}$.
The same argument with the lifts gives $\chi_{185}$ plus projective
characters. Thus $\underline{\Hom}_{k\widehat B}(t\otimes s_{186},s_{195})=0$.
The coefficient of $\chi_{186}$ in $b_{15}\chi_{195}$ is $1$,
so the projective part contains the cover of $s_{186}$ once
by Brauer reciprocity. This gives the asserted dimension.
A map to a simple from a module with no projective summand
cannot factor nontrivially through a projective. Hence the
projective part of $t\otimes s_{186}$ contains the cover of
$s_{195}$, accounting for the only occurrence of $\chi_{195}$ in that product.
This forces $d=194+209$.

This also distinguishes the two composite functors. Apply their integral
lifts to a lattice of character $b_4$. Its image under the lift of $I$
has character $m_{15}$ by Appendix~\ref{app:bm}. For the composite giving
$D_*$ stably, removal of projective lattices leaves character $d$, by
the preceding isomorphism modulo projective lattices and
Krull--Schmidt. The summand of vertex
$\Delta P$ of the projected functor $s\otimes-$ cannot give $D_*$,
since the projection of $\chi_{187}b_4$ has no constituent $\chi_{209}$.
Thus it gives $s_{186}$ stably. Its action at $P$ on $b_2$ gives $\ep A$,
hence $s_{185}$ by (1). This agrees with the earlier pair.
\par

\subsection*{Further images in the principal block of the Thompson group}
The following calculations of images for $G$ are independent of
the proof of the lift of $D_*$. Use the projective characters
from the proof that $\theta_2^0,\theta_6^0,\theta_7^0$ are irreducible.

\paragraph{The character $\theta_{11}$.}
Among these projective characters those orthogonal to
$\theta_{11}$ span a space of dimension $21$. Their common
annihilator in the $24$-dimensional space spanned by the irreducible Brauer characters of the block has basis
\[
 \theta_2^0,\quad\theta_{11}^0,\quad
 (\theta_{22}-\theta_{23})^0 .
\]
Indeed the pairings with the chosen projective characters give
triples spanning a space of dimension $3$. Those from the
projectives orthogonal to $\theta_{11}$ are all zero, and one
of the other triples is $(0,1,0)$. Each constituent of $\theta_{11}^0$ belongs to the annihilator
by positivity. Together with $S$ they therefore comprise at most
three distinct simple modules. A pair of dual simple modules
which are not self-dual would exhaust the two places besides $S$.
The projective character with pairings $(0,1,0)$ vanishes
on the entire $(-1)$-eigenspace of duality in the annihilator,
spanned by $(\theta_{22}-\theta_{23})^0$ since
$\overline{\theta_{22}}=\theta_{23}$. It would pair equally with
these two simple modules, so its pairing with the real character
$\theta_{11}^0$ would be even, a contradiction.
Thus every factor is self-dual.

By the calculation of the sections and the ordering of $Y,Y'$,
the module $Y'(s_{186})$ has a lift of character $\theta_{11}$.
Its endomorphism algebra has dimension $1$. To see this,
lift the adjoint pair over a complete discrete valuation ring
with splitting fraction field. The composite on the side of
$\widehat B$ lifts the direct sum of the regular bimodule and
projective bimodules to that same decomposition over the ring.
Indeed the bimodules, including their tensor product, are
$7$-permutation bimodules. Their isomorphisms lift by lifting
orbit sums and passing to direct summands.
By adjunction the endomorphism space of $Y'(s_{186})$ therefore
commutes with reduction, using simplicity of $s_{186}$ on the
identity term and projectivity on the others. The ordinary norm
is $1$. Thus self-duality and the argument with a simple quotient
give $Y'(s_{186})=S_{11}$ simple. This is also the nonprojective part of
$W\otimes S_7$ by (1), hence $\mathcal{F}(S_{11})=T_8$.

\paragraph{The characters $\theta_8$ and $\theta_{19}$.}
For $G$ take the two maximal subgroups numbered $2$ and $3$ in
CTblLib~\cite{CTblLib}, with shapes $2^5.\mathrm{L}_5(2)$ and $2^{1+8}.\mathfrak{A}_9$. Each has
Sylow $7$-subgroups of order $7$. As for the Scott module for
$J$, the $7$-permutation lift of $\Sc(G,Q)$ occurs in both
permutation lattices on cosets. Their common
principal constituents are $\theta_1,\theta_8,\theta_{25},\theta_{42}$,
each with minimum multiplicity $1$ and with
traces $1,6,4,-9$. The required trace $7$ and augmentation give
$1+8$. Removing the trivial submodule and quotient from
$Y(R_*)$ as for $J$ gives $Y(H)$ as the corresponding
subquotient of the Scott module. Indeed any projective
summand of $Y(R_*)$ has neither trivial head nor trivial
socle by adjunction and symmetry. It would therefore survive
in $Y(H)$, contrary to Hu and Xi~\cite[Lemma~3.1(5),(6)]{ar14127301}.

Thus $A=Y(H)$ has character $\theta_8^0-1$. The projective
characters on the list orthogonal to this difference span a
space of dimension $22$. They all pair to $0$ with $S$, and another
projective character pairs to $0$ with $S$ and to $1$
with $A$. Hence exactly one simple distinct from $S$ occurs in $A$, with multiplicity $1$. Since
$Y(s_{195})=S$, there are no nonzero stable homomorphisms
between $A$ and $S$ in either direction. Since $A$ has
no projective summand and $S$ is simple, the same holds in
the module category by the argument with the projective cover
and its dual. Thus the factor distinct from $S$ must account
for both head and socle. Its multiplicity is one, so $A$ is simple.

It remains to show that $Y(N_*)\simeq W$ as modules. The stable
homomorphisms $A\to W$ and $W\to A$ arising from the socle and
head of $N_*$ are nonzero. The normalised adjoint of $Y$ takes
the simple module $A$ to $H$ as a
module. By adjunction and the head and socle of $N_*$ the
spaces of module homomorphisms in both directions between
$A$ and $Y(N_*)$ therefore have dimension $1$. Thus no
extra projective has head $A$. Any extra
projectives would remain after removal of the two copies of $A$ and
occur in $k\oplus Y(U)$, impossible by Hu and Xi~\cite[Lemma~3.1(5),(6)]{ar14127301}.
Thus $Y(U)$ is indecomposable, with Brauer character
\[
 (\theta_8+\theta_{19})^0-2(\theta_8^0-1)-1
       =\theta_{19}^0-\theta_8^0+1.
\]
In the stable category $\mathcal{F}(Y(U))$ is isomorphic to
$V_{16}$ by the calculation of $Z(U)$. This calculation does
not require $Y(U)$ to be simple.
\par\endgroup

\clearpage\section{The first ten simple modules for the Thompson group}\label{app:sevten}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}\let\Db\relax\newcommand{\Db}{D^b}
Let $A$ be the principal block of the Thompson group over an
algebraically closed field $k$ of characteristic $7$. On the side
of $F_4(2){:}2$ let $C$ be the basic algebra of the heart obtained
by the $25$ mutations of \S\ref{sev:principal}, ending with right
mutation at $\{1,9,16\}$. It has dimension $805$ and $24$ simple
modules. Work with right modules. Write $t_i$ for the ordinary
irreducible characters of $\Th$ in the order of CTblLib~\cite{CTblLib}.
Let $W$ be the exterior cube of the module
of dimension $248$ in Appendix~\ref{app:th}, and set
$D_\pm=\Omega^{\pm4}W$. The normalised stable equivalence of Morita type
and its inverse carry the following ten pairs of simple modules
to one another.
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrrrr}
 \text{Vertex of $C$}&1&2&4&5&6&7&8&9&13&16\\ \hline
 \text{Dimension for $\Th$}&1&27000&30628&248&30875&147250&
 4703259&61255&27000&2388985\\
 \text{Degree $27\,000$}&&D_+&&&&&&&D_-&
\end{array}
\]
\endgroup
In particular there is an absolutely simple $k\Th$-module $J$ of
dimension $4\,703\,259$ whose Brauer character $\varphi_J$ satisfies
\[
                  t_{25}^0=t_7^0+t_{11}^0+\varphi_J .
\]
For the columns $1,4,5,6,7,9,16$ use Appendix~\ref{app:th},
the proof of simplicity at $16$ in \S\ref{sev:principal}
and the images under mutation there of the simple modules for
$F_4(2){:}2$ and of $2/3/2$. The same calculation gives $2,13$
from the two syzygies. For $8$ the inverse image $J_0=J$ of $S_8$
under the equivalence of Appendix~\ref{app:th} is simple by
\S\ref{sev:principal}. The mutations carry $S_8$ to the simple
at $8$ in the stable category of $C$. Thus the ten pairs
correspond before passing to the corners on the remaining
$14$ vertices. The principal submatrix of the Cartan matrix of $C$
on those vertices has determinant $437=19\cdot23$, and the sum
of its entries is $436$.
The simple module $J$ has a Sylow $7$-subgroup as vertex and complexity $2$.
Indeed $7\nmid\dim J$, so evaluation divided by $\dim J$ splits the
inclusion $k\to J^\vee\otimes J$ by scalar endomorphisms. Relative projectivity of $J$ for a
proper subgroup of the Sylow subgroup $P$ would give the same
for $k$, which is impossible since the relative trace of a scalar multiplies
it by the index. For $P=C_7\times C_7$ the tensor product of the
periodic resolutions of $k$ over the two cyclic factors is minimal,
with free modules of rank $n+1$ in degree $n$. Restricting a resolution of $J$ to $P$ and
tensoring with $J^\vee$ thus gives a linear lower bound for the
dimensions of its terms. Conversely, tensor the resolution of
$k$ over $P$ with the restriction of $J$ and induce. The resolved
module contains $J$ as a summand since $|\Th:P|$ is prime to
$7$. This gives the linear upper bound. Any restriction to a
shifted cyclic subgroup is nonfree by dimension.

Nor does $J$ lift to a lattice in characteristic $0$. Over a
splitting extension, intersecting a lattice with any proper
nonzero ordinary submodule gives a sublattice with torsion-free quotient and hence
a proper nonzero submodule on reduction. Thus a lift would have
irreducible character, but no ordinary irreducible character has degree $4\,703\,259$.

\paragraph{The Serre subcategories generated by the ten simple modules.}
Let $\mathcal{S}_A,\mathcal{S}_C$ be the respective Serre subcategories
of modules whose composition factors are among the ten simples on the corresponding side of the table.
They are equivalent as abelian categories, and there is a triangle
equivalence of the full subcategories of the bounded derived categories
\[
     \Db_{\mathcal{S}_A}(\text{mod-}A)
           \simeq\ \Db_{\mathcal{S}_C}(\text{mod-}C).
\]
Here the subscript requires every cohomology module to belong
to the corresponding Serre subcategory. Pass from $A$ to its
basic algebra by Morita equivalence. By \S\ref{ap:lifting:stable}
it is possible to choose adjoint tensor functors $F,G$ inducing the given stable
equivalence and its inverse and taking simple modules to modules
without projective summands. Thus the ten correspondences hold for
modules. The composite $GF$ is the direct sum of the identity
and the exact functor given by tensoring with a projective bimodule.
The latter vanishes on each of the ten simples since $GF$ fixes them,
hence on $\mathcal{S}_A$ by exactness. The same statement holds in the
other direction. The two exact bimodule functors therefore restrict to
inverse equivalences on the Serre subcategories. The functors
given by the projective bimodules send complexes with cohomology
in these subcategories to acyclic complexes. This proves the
assertion for the bounded derived categories without assuming a
derived equivalence between $A$ and $C$.

\paragraph{The common basic algebra.}
It has dimension $29$ and radical powers of dimensions $19,9,0$.
Write $I=\{1,2,4,5,6,7,8,9,13,16\}$ and $e=\sum_{i\in I}e_i$.
The algebra is $C/C(1-e)C$. Modulo its square the radical has
one generator in the image of $e_i C e_j$ for each arrow
$i\to j$ below.
\[
\begin{gathered}
 1\leftrightarrows9\leftrightarrows16,\qquad
 2\longrightarrow8\longrightarrow13,\qquad
 6\leftrightarrows8\leftrightarrows7 .
\end{gathered}
\]
No arrow meets $4$ or $5$. The square of the radical has
a one-dimensional component at each of the following pairs
of vertices and is zero elsewhere.
\[
 (1,1),(2,6),(2,13),(6,6),(6,7),(6,13),(7,6),(7,7),(9,9).
\]
For instance, for either of the simple modules $S$ of dimensions
$30875,147250$, both $\operatorname{Ext}^1_A(J,S)$ and
$\operatorname{Ext}^1_A(S,J)$ have dimension $1$, whereas
$\operatorname{Ext}^1_A(J,J)=0$. These groups agree with the
corresponding groups in $\mathcal{S}_A$ because a Serre
subcategory is closed under extensions.

To compute the layers, start with the multiplication table of $C$.
In each space $e_iCe_j$ factor out the span of products through
vertices $z\notin I$. This is the kernel of the map to the quotient.
For the radical take the images of $e_iCe_j$ for $i\ne j$ and
of the radicals of $e_iCe_i$. Multiplying these spaces
twice and three times gives the dimensions above. For example,
on restricting the list $I$ further to $1,4,5,6,7,9,16$ the
quotient has dimension $13$ with radical of dimension $6$ and
radical square of dimension $2$. The only arrows left are
$1\leftrightarrows9\leftrightarrows16$ and the radical square
has components at $(1,1),(9,9)$.
The remaining $14$ vertices are treated in Appendices~\ref{app:sevhand}--\ref{app:endth}.
\par\endgroup

\clearpage\section{The two dual simple modules of dimension \texorpdfstring{$432497$}{432497} for the Thompson group}\label{app:sevhand}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\sH\relax\newcommand{\sH}{\underline{\operatorname{Hom}}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\sE\relax\newcommand{\sE}{\underline{\operatorname{End}}}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
\let\Db\relax\newcommand{\Db}{D^b}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\newtheorem{Appsevhandlemma}{Lemma}
\newtheorem*{Appsevhandresult}{Result}
Use the principal blocks of Thompson's group and $F_4(2){:}2$
over $k=\overline{\mathbb{F}}_7$. In the formulae with $eX$,
use left modules, passing from right modules by inversion on
groups and using the opposite basic algebras. Keep the
character numbers of the original right modules and the numbering
of the \hyperref[app:sevten]{ten pairs of simple modules}.
Write $t_j$ for the ordinary irreducible characters of $\Th$ in
the order of CTblLib~\cite{CTblLib} and $R_1,R_3,R_5$ for the
trivial source modules in \S\ref{sev:principal} with respective
ordinary characters $t_1+t_8,t_2+t_6+t_{16},t_7+t_{11}+t_{25}$.
Pass to a basic algebra of the principal block of $\Th$
by a full idempotent and denote corresponding modules by the same letters.
Let $e$ be the sum of the primitive idempotents for the remaining
$14$ simple modules.
This appendix proves that $eR_3$ has simple head and that the corresponding
simple $k\Th$-module $W$ and its dual $W^*$ are distinct, of dimension $432497$.
Here $W$ no longer denotes the exterior cube.
Let $V$ be the simple module with Brauer character $t_2^0$
and let $X=D_-\otimes V$, where $D_-$ is the fourth cosyzygy of the
projection of the exterior cube of $V$ to the principal block as
in Appendix~\ref{app:sevten}.
\begin{Appsevhandresult}
The bounded derived category of the principal block of $F_4(2){:}2$
has a bounded $t$-structure whose heart is a length category
with finitely many isomorphism classes of simple objects.
Under the resulting stable equivalence, $12$ simple objects of
this heart correspond to simple modules of the principal block of $\Th$.
The pairs are those at $1,2,4,5,6,7,8,9,13,16$ and
\[
                 W\longleftrightarrow 19,\qquad
                 W^*\longleftrightarrow 15 .
\]
\end{Appsevhandresult}
\begin{Appsevhandresult}
Let $Y$ be the restriction of $X$ after the $12$ deletions.
Suppose that $Y$ has radical layers $Z/T/U$ with three distinct
simple factors and that $\Ext^1(Y,T)=0$ in this corner.
Then further derived equivalences on the two sides give a
thirteenth pair, the image of $X$ and the simple at $14$ for
$F_4(2){:}2$. The $12$ earlier simples remain in degree $0$.
The complementary
corner for $F_4(2){:}2$ has dimension $206$ and Cartan determinant $540$.
\end{Appsevhandresult}

The restrictions of $R_3$ and of a second module $R'$ will be
opposite extensions of $W,W^*$, with $W$ in the head of the
first. Although their images for $F_4(2){:}2$
also become opposite extensions of length $2$, their images
under the normalised functor could have projective summands.
Recover a simple factor by showing that a decomposition in
the stable category of the image of a complex with six terms
gives a decomposition of the complex in the derived category.

\paragraph{The second module with cyclic vertex.}
Let $G=\Th$, $Q$ a subgroup of order $7$, $N=\Norm_G(Q)$,
$L=N/Q$ and $U=\Cent_G(Q)/Q\simeq\mathrm{PSL}_2(7)$.
The conjugation character $\alpha:L\to\mathbb{F}_7^\times$ has kernel
$U$ and order $6$. Use the simple module $B$ of character $t_3^0$
and dimension $4123$ in the block with cyclic defect group, and
$V$ of character $t_2^0$ and dimension $248$. Set
\[
                          R'=b_0(B\otimes V).
\]
Here $b_0$ is the principal block idempotent. The module $R'$ lifts to a lattice with
character $t_8+t_{16}$, with respective values $6,8$ at
$q\in Q\setminus\{1\}$.

Here are details of the simplicity and lattice assertions. In the
block of $t_3$ the ordinary irreducibles are numbered $3,20,24,32,39,45,47$ and
their rank on regular classes is $6$. The projections of $t_9t_j$
for $j=4,6,9,11,19$ are projective since $t_9$ has defect $0$.
Their coefficient vectors span a space of dimension $5$ with coefficient $0$ at $t_3$,
whereas $t_9t_{36}$ has coefficient $1$ there. By Brauer
reciprocity every simple constituent of $t_3^0$ pairs to zero
with the five projectives. Thus there is only one such constituent,
and its multiplicity is $1$ by the product with $t_{36}$.
A lattice for $t_3$ can be chosen over a sufficiently large unramified
$7$-adic ring $\mathcal{O}$. Indeed $t_3$ is rational and occurs
once in the lift of the projective cover of $B$. Hence its central
idempotent over the fraction field cuts out a representation with
character $t_3$. The same argument applies to $V$.
The ordinary product $t_3t_2$ equals $t_3+t_8+t_{16}$.

Both lattices are permutation lattices on $Q$. Indeed $B$ has
vertex $Q$ since its block has defect group $Q$ and $49\nmid4123$.
All Jordan blocks of size less than $7$ have the same size. Indeed,
restricting to $Q$ the module induced by a source of $B$ gives
conjugates of that source and free modules by the Mackey formula.
For a primitive seventh
root $\zeta$ the ring $\mathcal{O} Q$ is the fibre product of
$\mathcal{O}$ and $\mathcal{O}[\zeta]$ over the residue field,
by evaluation at $1,\zeta$. A lattice contains $7$ times its
first projection and $(1-\zeta)$ times its second as separate
sublattices. Modulo these, a subspace surjecting to both factors
splits, by choice of bases, into the two kernels and the graph
of an isomorphism of complements. Lifting the bases gives only
the trivial, cyclotomic and regular summands. The first two have
ordinary traces $1,-1$ and Jordan blocks of lengths $1,6$ on reduction.
Thus the trace $7$ of $q$ on the lattice lifting $B$ forces length $1$ for all the shorter blocks.
For $V$ the Jordan form in Appendix~\ref{app:th} gives $3$ trivial
and $35$ regular summands. In particular $B$ has trivial source, so
$R'$ is a summand of a sum of permutation modules on $G/Q$
and projectives. No nonzero projective summand can occur, since
it would lift and split from the tensor lattice, contrary to the
two positive values above. For the splitting, lift the inclusion by
projectivity. It is saturated since its reduction is injective,
so its cokernel is free over the coefficient ring. It therefore splits by
relative injectivity of a projective lattice over the group algebra.

For a lattice whose restriction to $Q$ is a permutation lattice,
the Brauer character of the Brauer quotient of its reduction at
$u\in U$ of order prime to $7$ is the ordinary character evaluated
at $q\tilde u$, with $\tilde u$ a commuting lift of order prime to $7$.
This follows by decomposition under $\tilde u$, since summands
of permutation $Q$-lattices are again permutation lattices there.
For the principal block of $kU$, order the simple modules by
dimensions $1,3,5$. The multiplicities in $R'(Q)|_U$ and the
Cartan matrix of the block are
\[
                (1,1,2),\qquad
                \begin{pmatrix}2&0&1\\0&3&1\\1&1&2\end{pmatrix}.
\]
The same holds for $R_5$. In fact the products $q\tilde u$ for
$u$ of orders $1,2,3,4$ belong to the unique classes of orders
$7,14,21,28$, respectively. For both modules the values are
$14,2,-1,0$, the sum of characters $4,6$ of $\mathrm{PSL}_2(7)$ on
regular classes. Thus $R'(Q)|_U$ is the projective cover of the
simple module of dimension $5$. Indeed $R'(Q)$ is projective over
$kL$ by Brou\'e~\cite[Theorem~3.2(1),(2)]{Broue85}, since every
indecomposable summand of $R'$ has vertex $Q$ up to conjugacy.
Hence $R'(Q)|_U$ is projective and the multiplicities give the
last column of the Cartan matrix. It follows from the same theorem
that $R'$ is indecomposable. The module $R_5(Q)$ covers a self-dual
extension $D$ of the simple module of dimension $5$.
Since $|L:U|=6$, restriction from $L$ to $U$ preserves projective
covers by \eqref{eq:crossedrad}. Thus $R'(Q)$ covers an extension
$D\otimes\alpha^j$ by Schur's lemma. The two modules $R_5,R'$
are self-dual, so $2j=0\bmod6$. Their dimensions differ, whence
$j=3\bmod6$ by Brou\'e~\cite[Theorem~3.2(3)]{Broue85}.

\paragraph{Syzygies of a module with vertex $Q$.}
An inflated projective $Z$ of $kL$ satisfies
$\Omega_N^2 Z\simeq Z\otimes\alpha$, using the conjugation
convention for left modules. Indeed, let $I=(q-1)kN$. The lift
$P$ of the projective through $kN\to kL$ has $P/IP=Z$
and
\[
                  I^aP/I^{a+1}P \simeq Z\otimes\alpha^a
                         \qquad(0\le a\le6).
\]
This follows on the regular module by multiplication by $(q-1)^a$
and then on summands.

\par
Let $P'\to IP$ be the projective cover. Then $P'/IP'\simeq
Z\otimes\alpha$, since $I$ is nilpotent. The kernel of $P'\to IP$ contains
$I^6P'$ since $I^7P=0$, and both have dimension $\dim Z$.
This proves the formula since $\alpha^6=1$.
The inflated projective $R_5(Q)$ is the Green correspondent
of $R_5$, by~\cite[(3.4)]{Broue85}. To apply
the formula, restrict a syzygy to $N$ and discard projectives.
Syzygy preserves vertices, by relative induction and the inverse
syzygy. The other summands have vertices not $N$-conjugate to
$Q$ and hence contribute no correspondent at $Q$. Thus
\[
                             R'\simeq\Omega_G^6 R_5 .
\]
The choice of inverse convention for $\alpha$ gives the same
sixth syzygy.

\paragraph{The constituents of the two restrictions.}
Let $\Lambda$ be the basic algebra of the principal block of $k\Th$,
$A=e\Lambda e$ and $E=eR_3,\ F=eR'$. Their common class is the restriction of
\[
 \eta=(t_{16}-t_2-t_6-t_8+t_1)^0 .
\]
The first claim is that $\eta$ is the sum of a single orbit of
irreducible Brauer characters under duality, each taken once.

Let $\sum p_i t_i$ be a projective character of the principal
block, equal to its dual. Then
\[
       p_{16}\equiv p_1+p_2+p_6+p_8\pmod 2 .
\]
Indeed for each ordinary irreducible character of this block the value of
$(t_i(7A)-t_i(14A))/4+t_i(21A)$ is integral. Among the real
characters it is odd precisely at $1,2,6,8,16$, and conjugate pairs
give equal values. The expression vanishes on projectives.
Apply the congruence to the covers of the three distinct self-dual
simples $t_2^0,t_6^0,(t_8-t_1)^0$. In each case the right hand
side is odd, so all three occur in $t_{16}^0$. Hence $\eta$ is
a Brauer character of degree $864994$.

Project the products $t_i t_j$ to the principal block for the
following indices.
\[
 \begin{array}{c|l}
 i&j\\ \hline
 9&3,4,9,10,11,14\\
 14&3,6,7\\
 21&2,4\\
 26,31,38&2
 \end{array}
\]
Project also the inductions of characters $10,5,1$ of maximal subgroups
$1,2,6$, respectively, in CTblLib order~\cite{CTblLib}. The first factors in the
products and the three subgroup characters have defect $0$. For each
induction the projection to the principal block is the same for all possible
class fusions, numbering $2,8,12$, respectively. Add
each projective character to its dual. Taking scalar products
with the ordinary irreducible characters of the principal block gives
$17$ vectors of rank $17$, each with $p_{16}-p_2-p_6-p_8+p_1=0$. The rank of the
sums of the ordinary characters of this block with their duals on regular classes
is $18$. The pairing with projective characters is nondegenerate
on these spaces fixed by duality, by averaging. By positivity
the sum of the characters in every orbit of constituents of
$\eta$ annihilates the $17$ projective characters. Thus there
is only one such orbit. Its multiplicity is $1$ since $\eta$
pairs once with the projection of $t_9t_{12}$ to the principal block.

\paragraph{The modules on $14$ vertices.}

By \S\ref{sev:principal}, over the original basic algebra for $F_4(2){:}2$
the image of $R_5$ in the stable category has a representative
with layers $(6+7)/8/(6+7)$. The four nonzero entries of the
matrices of the arrows can be made $1$ by rescaling the five basis
vectors. Its sixth syzygy, representing the image of $R'$, has
layers $3/(1+2+9)/3$. Calculate this syzygy before taking a corner.

For $R_3$ argue at $Q$ as for $R_5$. The Scott module of ordinary
character $1+2+5$ in CTblLib~\cite{CTblLib} numbering for $F_4(2){:}2$, tensored
with the simple at $5$ and projected to the principal block,
has character $6+7+18+56$. At $Q$ the projection of the tensor
product of the cover of the trivial module with the simple module
of dimension $3$ to the principal block is the cover of the latter,
as in \S\ref{sev:principal}. No projective summand occurs in the
projected tensor product for $F_4(2){:}2$, since the four values
$3,3,9,-1$ at a generator of $Q$ have no nonempty zero subsum.
Thus this module represents the image of $R_3$ in the stable category.
The decomposition numbers give the class $3+2(4+5+9)+19$.
These simples are self-dual. The Brauer quotients of $4,5$ at $Q$
are both the simple module of dimension $3$ above, by their restrictions
to the common subgroup in Appendix~\ref{app:th}. Thus there
are maps onto $4,5$ by Lemma~\ref{lem:linehom}, since the Brauer quotient of this module at $Q$
is the projective cover of their common Brauer quotient.
Neither projective
cover has a factor at $3$, so $9$ must also occur in the head.
Indeed the two constituents of multiplicity $1$ cannot occur in the head by
self-duality and indecomposability. Thus the head and socle are
both $4+5+9$, and there is no arrow between $3,19$.

On these vertices the arrows are in both directions between $19$
and $4,5,9$, and between $3$ and $9$. The actions are all
nonzero by the head and socle conditions, except possibly those
between $9,19$. If either vanished, duality would force both to
vanish, splitting the module. Rescale the eight vectors to make all entries
except $3\to9$ equal to $1$, using the seven edges of a spanning
tree on the three layers. To determine the last entry, take a
basis of paths in each component of the algebra of dimension
$502$ by successively adjoining independent products of arrows.
For each pair of basis paths compare the product of their
actions with the action of their product expressed in the basis.
The equations in the remaining entry are linear since it maps
into the socle, and their coefficient matrix has rank $1$.

Apply the mutations for the first ten pairs, restrict to the
remaining vertices and remove projective summands.
By the restriction formula in Appendix~\ref{app:lifting},
\S\ref{ap:lifting:cuts}, this gives the corresponding objects in the stable category.
In particular, if the given module has no projective summand,
its image under the normalised bimodule before restriction has
no projective summand at a vertex already paired. Indeed, by
adjunction the spaces of homomorphisms and stable homomorphisms
from this image to the corresponding simple module have the same dimension.

In increasing order of the $14$ vertices the multiplicity
vectors for $F_4(2){:}2$ are
\[
 \begin{gathered}
 (8,6,6,5,4,1,4,3,12,3,3,4,2,5),\\
 (1,1,0,1,0,1,0,0,1,0,0,1,1,0).
 \end{gathered}
\]
The two lengths are $66,7$ on the algebra of dimension $436$.
Right mutation at
$\{3,10,12,19,22,23\}$ gives a $376$-dimensional algebra
with representatives
\[
                         E'=19/15,\qquad F'=15/19 .
\]
For all four ordered pairs of $E',F'$ the spaces of homomorphisms and of stable homomorphisms both have dimension $1$.

In particular both $E,F$ are nonzero and they are nonisomorphic
even stably. The ten deleted simples are closed under duality.
The orbit in $\eta$ therefore survives in full. If it contained
just one simple, $E,F$ would be isomorphic. Thus there are
two dual constituents of degree $432497$. Neither is projective
in the corner since their projective covers have diagonal Cartan
entries greater than $1$, unchanged on restriction. Hence $E,F$
are indecomposable by their stable endomorphism rings. Write
$a=W,\ b=W^*$ with $a$ corresponding to the head of $E$. Then
$E=a/b$. Between two nonsplit extensions with these two distinct
factors and the
same head, a nonzero map is an isomorphism. A proper nonzero image
would have to be both the source head and the target socle.
The nonzero morphism from $E$ to $F$ in the stable category
therefore gives $F=b/a$. Each of the four spaces of homomorphisms
over $A$ now also has dimension $1$ and maps isomorphically
to the space of stable homomorphisms.

\begin{Appsevhandlemma}\label{ap:sevhand:split}
Let $C$ be a bounded complex of finite-dimensional modules over a finite-dimensional
self-injective algebra over an algebraically closed field and
let $\bar C$ be its image in the stable category via the singularity
category. Suppose that between any two terms of $C$, including a
term and itself, every homomorphism factoring through a projective module is zero, and that
$\bar C$ is the direct sum of two nonisomorphic nonzero
indecomposables. Then $C$ decomposes nontrivially in $\Db$.
\end{Appsevhandlemma}
\begin{proof}
Apply Lemma~\ref{sev:split} with $r=2$. The hypothesis on maps
through projectives gives the required injectivity for all
consecutive terms. Thus there are at least two indecomposable
summands in the bounded derived category.
\end{proof}

\paragraph{The complex in six consecutive degrees.}
Over $A$, take the complex in degrees $-5,\ldots,0$
\[
             C=( E\longrightarrow F\longrightarrow E
                        \longrightarrow F\longrightarrow E\longrightarrow F).
\]
Each map is the projection onto the head followed by the
inclusion of the socle, so consecutive products vanish. The only cohomology modules are
$b$ at the two ends. Define $C'$ similarly for $F_4(2){:}2$ using
$E',F'$ and $a'=19,\ b'=15$.

\par
The given stable equivalence takes $\bar C$ to
$\bar C'$ by the argument following Lemma~\ref{sev:split}.
Denote the successive terms by $T_j$, starting at $j=1$,
and the complex formed by the first $n$ terms with the last
in degree $0$ by $C_n$, using primes for $F_4(2){:}2$.
The differentials between consecutive terms on each side are
nonzero in the stable category. It remains to check that the
space of morphisms from $\bar C'_n$ to $T'_{n+1}$ in that category
has dimension $1$ for $1\le n\le5$. For $n=1$ this was checked above.
For $2\le n\le5$ use the triangle given by truncation
\[
 b'[n-1]\longrightarrow C'_n\longrightarrow
 \operatorname{hd} T'_n\longrightarrow b'[n] .
\]
The space of stable homomorphisms from the first term to
$T'_{n+1}$ has dimension $\dim\Ext^{n-2}(T'_{n+1},b')$
by Tate duality for symmetric algebras, using stable homomorphisms
in degree $0$. Indeed, for a complete projective resolution
$P^\bullet$ of $b'$ with cokernel $b'$ in degree $0$, symmetry gives
$\Hom(P^i,T'_{n+1})^\vee\simeq\Hom(T'_{n+1},P^i)$. At $i=n-1$ the kernel
of $P^i\to P^{i+1}$ represents $b'[n-2]$, and the boundaries on the
right are the maps through projectives. The four dimensions are
\[
 \dim\Hom(E',15),\quad\dim\Ext^1(F',15),\quad
 \dim\Ext^2(E',15),\quad\dim\Ext^3(F',15)
                  \quad=\quad 0,0,0,0 .
\]
The last term before the connecting morphism is the simple
socle of $T'_{n+1}$, giving the upper bound $1$.
This completes the induction.

The minimal projective resolution over the algebra for $F_4(2){:}2$ of $15$ gives
\[
\begin{array}{c|rrrrrrrrrrr}
 i&0&1&2&3&4&5&6&7&8&9&10\\\hline
 \ell(\Omega^i 15)&1&13&49&71&135&143&87&313&362&457&520\\
 {[\operatorname{hd}\Omega^i 15:15]}&1&0&1&0&2&0&0&4&1&2&6
\end{array}
\]
In particular $\Ext^6(15,15)=0$, so $C'$ splits as
$b'\oplus b'[5]$ by the triangle given by truncation.
The two summands are nonisomorphic in the stable category
since $\Omega^5 b'$ has length $143$ and no projective summand.
Lemma~\ref{ap:sevhand:split} therefore applies to $C$. Since $C$
has just two nonzero cohomology modules, both simple, the observation
following Lemma~\ref{sev:split} gives $C\simeq b\oplus b[5]$.

By cancellation in the stable category the image of $b$ is
$b'$. The opposite correspondence would require $b'[10]\simeq b'$,
excluded by the resolution table. Finally the triangle from
$b\to E\to a$ gives the image $a'$ of $a$. Indeed $b\to E$
is nonzero in the stable category by \S\ref{ap:lifting:cuts}
since $E$ has no projective summand. The map $b'\to E'$ is unique
up to scalar. The normalised functors in both directions send simples to indecomposable
modules without projective summands. Thus the two functors
take the corresponding simple modules to one another.

\par
\paragraph{Lifting and the tensor product $X$.}
Apply the lifting and recognition results of Appendix~\ref{app:lifting},
\S\S\ref{ap:lifting:complete} and~\ref{ap:lifting:back},
to the derived equivalence on the $14$ vertices for $F_4(2){:}2$.
The lift preserves the first ten pairs. Since the restrictions
of $W,W^*$ correspond to $19,15$ in the stable category of the
corner, recognition gives both correspondences simultaneously
on the full algebras.

Let $S$ be the simple module with Brauer character $t_6^0$.
The tensor product $X$ lifts to a lattice with one of the two
dual ordinary characters $t_{29},t_{30}$ by multiplication of characters.
Number the dual characters so that this is $t_{30}$, replacing
every character by its dual in the numbering
if necessary. The lattice has irreducible character and rank
prime to $7$. Hence no nonzero projective summand can split off
on reduction, since such a splitting would lift as for $R'$ above.
By Appendix~\ref{app:th}, tensoring the projection of the exterior
cube to the principal block with $V$ gives $S$ modulo projectives.
Thus $X\simeq\Omega^{-4}S$.

In the algebra of dimension $805$ the successive socles of
$\Omega^{-j}S_4$ for $1\le j\le4$ are
\[
 19,\qquad 15+22+24,\qquad 22+24,\qquad 14+18+21 .
\]
The fourth cosyzygy has head $22+24$. These are obtained by
embedding each term in the sum of the injective hulls of its
socle factors and taking the cokernel. Thus $X$ has none of the
first ten simples in its head or socle. Indeed, for a module
without projective summands, nonzero maps to or from a simple
module are nonzero in the stable category by \S\ref{ap:lifting:cuts}.
In the corner of dimension $376$ the representative of its image
without projective summands has head $11+24$ and
socle $14+18+21$, with no self-extension. Consequently neither
$W$ nor $W^*$ occurs in the head or socle after the ten deletions.
The restriction has no projective summand by
Lemma~\ref{ap:lifting:lem:proj}. These exclusions persist for the
head and socle of the original module since restriction is exact and
neither $W$ nor $W^*$ vanishes on restriction.

In the corner on $12$ vertices write $Y$ for the restriction of $X$.
Its image on the algebra of dimension $245$ has no self-extension,
as is seen by taking maps from its first syzygy modulo maps
extending to its cover. Thus $\Ext^1(Y,Y)=0$. Under the extra
hypotheses of the result, $\dim\Hom(Y,Y/U)=1$ since the head
$Z$ occurs just once in the quotient. Applying $\Hom(Y,-)$ to
the socle sequence gives $\Ext^1(Y,U)=0$.

Recall the argument for left mutation. Suppose a module $Y$
has simple head outside a set $J$, all factors of its radical in
$J$, and $\Ext^1(Y,j)=0$ for all simples $j$ in $J$. Then left
mutation at $J$ makes $Y$ simple. To prove this, work over the opposite algebra. For right
mutation and the module dual to $Y$, write $L\to P$ for the
minimal right approximation of the indecomposable projective
$P$ at a vertex of
$J$ by projectives outside $J$. Its cokernel is supported on $J$
and its kernel lies in the radical of $L$ by minimality. Indeed
an element of the kernel at a vertex and outside the radical would give a map
from the corresponding projective inducing an injection on the
head, hence splitting off a summand of $L$ killed by the
approximation. Every map from $L$ to the dual of $Y$ lands in
the simple socle, since the quotient by the socle has all its
factors in $J$. The map therefore kills the kernel and extends
across $P$ since $\Ext^1(j^\vee,Y^\vee)=0$ over the opposite
algebra for $j\in J$. The extension is unique by the socle
condition. Thus evaluation on the mutated summands gives zero
cohomology, and on the other summands gives dimension $1$
in degree $0$ at a single vertex. Dualising
proves the assertion. Apply it with $J=\{T,U\}$. By lifting the
mutation as in Appendix~\ref{app:lifting}, \S\ref{ap:lifting:complete}, the old simples
remain simple modules concentrated in degree $0$. The image of $X$ is a
simple module in degree $0$. Indeed any cohomology outside degree $0$ is
supported on the old vertices by restriction. A lowest negative
cohomology or a highest positive cohomology would give a negative-degree
map from or to an old simple. In degree $0$ the head and socle
avoid the old simples, so the single surviving factor forces
simplicity as in \S\ref{ap:lifting:back}.

For $F_4(2){:}2$ start with $\Omega^{-4}S_4$ in the original
algebra. The argument also includes the calculation needed for
\S\ref{sev:principal} with the module of character
$M=(t_{41}-t_{25}+t_{11}-t_4-t_5)^0$. Start with $S_{17}$ for
this calculation. The end factors $D_+,D_-$ removed in forming
$M$ disappear on the first restriction. Thus by
\S\ref{ap:lifting:cuts} the image of $M$ after this restriction
is computed from that of $S_{17}$, modulo projectives.
Write $H$ for the resulting module without projective summands. On
$12$ vertices the images of $X$ and $H$ have lengths $25,4$.
A hat denotes mutation at the complement of the indicated set
followed by the shift $[-1]$ for right and $[1]$ for left.
The last operation is right mutation at the indicated set, without a shift.
\[
\begin{array}{lrrr}\toprule
 &\dim&\ell(X)&\ell(H)\\\midrule
 \text{Corner on }12\text{ vertices}&245&25&4\\
 \widehat R(3,17,18,22,23,24)&256&9&12\\
 \widehat R(12,21,22,24)&251&8&23\\
 \widehat R(11,20,21)&307&3&33\\
 \widehat L(12,17,21,22,23,24)&244&3&2\\
 R(11,17,20)&244&1&1\\\bottomrule
\end{array}
\]
Immediately before the last mutation the two modules have
layers $20/11/14,\ 17/10$, so neither socle contains a simple module at a vertex being mutated.
The final vertices are $14,10$. Thus $X$ gives the thirteenth
pair under the stated hypotheses. Deleting $14$ leaves
dimension $206$ and determinant $540$. A further deletion for
$F_4(2){:}2$ of $10$ would give dimension $164$ and determinant
$433$. This argument for $X$ uses no simplicity assertion for
$M$. For the next appendix, however, delete $10$ alone once
simplicity of $M$ has been proved in \S\ref{sev:principal}.

\par\endgroup

\clearpage\section{\texorpdfstring{The Thompson pairs at $11$ and $14$}{The Thompson pairs at 11 and 14}}\label{app:sevjoint}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
Take the $12$ pairs of Appendix~\ref{app:sevhand} and the pair
$M\leftrightarrow10$ of \S\ref{sev:principal}. There has been no change
of heart for the Thompson group, and so far the argument has not used the
tensor product $D_-\otimes t_2^0$ as a simple object. Write $t_j$
for the ordinary irreducible characters of the Thompson group
in the order of CTblLib~\cite{CTblLib}, with the convention on dual
characters in Appendix~\ref{app:sevhand}. Let $\Lambda$ be a basic
algebra of the principal block of the Thompson group. Let $e$ be
the sum of the primitive idempotents for the $11$ remaining simple
modules. In $B=e\Lambda e$ set
\[
 D=eP_{t_6^0},\qquad A=eP_{(t_8-t_1)^0},\qquad
 L=e\Omega^6R_1,\qquad X=e(D_-\otimes t_2^0).
\]
This appendix proves the formulae for the $11$ projective characters of \S\ref{sev:principal},
with the supports given there and all multiplicities $1$. Thus
the simples are $H,O,C,I,U,u,V,v,T,t,Z$, where
$O=H^*$, $u=U^*$, $v=V^*$ and $t=T^*$. The remaining simples
are self-dual. Here $V,v$ denote simples of this corner.
This appendix also shows that there are
hearts giving $15$ pairs of corresponding simple modules. The
two new pairs on the corners are
\[
                              D\longleftrightarrow11,\qquad
                              X\longleftrightarrow14 .
\]
The remaining corner for $F_4(2){:}2$ has dimension $201$ and Cartan
determinant $309$.

Write $\bar s_j$ for the restriction of $t_j^0$ to the corner.
The claim is that $D,A,L,X$ lift to lattices with ordinary characters
given by restricting $43,\ 43+44,\ 17+18+42,\ 30$, respectively.
By the table of projective characters proved below, $C$ is the
only common constituent of $\bar s_{43},\bar s_{44}$.

The projective character $8+16+19+43+44$ in \S\ref{sev:principal}
has no proper nonempty subsum vanishing on all singular classes.
It is the cover at $(t_8-t_1)^0$ since the coefficients of $t_8,t_1$ are $1,0$. To compute the cover
of $S=t_6^0$, project the tensor products of the simple module
of dimension $4123$ with $t_2^0$ and with $S$ to the principal block.
Their nonprojective parts agree. Indeed, by Appendix~\ref{app:th}
the projection of the exterior cube to the principal block restricts to the
normaliser of the subgroup $Q$ of order $7$ as the sign character
modulo projectives. The sign is trivial there since this normaliser
is $\Norm_K(Q)$ with $K\le F_4(2)$ in the notation of that appendix. Since tensoring
$t_2^0$ with that projection gives $S$ modulo projectives, the restrictions
of $S$ and $t_2^0$ agree modulo projectives. Both tensor products
are summands of sums of permutation modules on the cosets of $Q$
and of regular modules, by the tensor identity and the restrictions to $Q$.
Their Brauer quotients at $Q$ agree, since projective modules
have zero Brauer quotient there. This remains true after projection
to the principal block, which acts on the quotients by the image
of its idempotent under the Brauer homomorphism. Thus the
nonprojective summands agree by Brou\'e~\cite[Theorem~3.2(3)]{Broue85}.

After projection the second product has ordinary character $6+8+2(16)+43$.
Its projective summands split integrally. By degree the remaining
part has character $8+16$ as for the first product, since this is the only subsum of the indicated degree. Hence $6+16+43$
is projective and indecomposable since no proper nonempty
subsum vanishes on all singular classes. The coefficient at $t_6$ gives the head.
Restriction kills the reductions of characters $6,8,16,19$
by the $12$ correspondences.

For $L$ project the permutation module on the cosets of
$2^5.\mathrm{L}_5(2)$ in the Thompson group to the principal block. Its ordinary constituents are
$1,8,17,18,25,42$ with sum of values $14,6,2,2$ on classes of
orders $7,14,21,28$. Thus the Brauer quotient restricted to
$\mathrm{PSL}_2(7)$ is twice the cover at the trivial module, by
the calculation in Appendix~\ref{app:sevhand}. The Scott
module $R_1$ occurs once by the theorem of Scott and Alperin in
Brou\'e~\cite[Theorem~2.5(2)]{Broue85}, since
$Q$ is conjugate to a Sylow $7$-subgroup of the point stabiliser.
The other summand with vertex of order $7$ is self-dual, hence
is $\Omega^6R_1$ by the twist calculation there. No nonempty
subsum of the remaining characters $17,18,25,42$ vanishes on all singular
classes. Since $t_{25}^0$ restricts to zero, this gives the assertion for $L$. The last
representative follows from the ordinary tensor product.

Also use $N=e\Omega^6R_3$. To compute it project the
tensor product with character $t_3t_7$ to the principal block.
Both factors
are permutation lattices on a subgroup $Q$ of order $7$ by
Appendix~\ref{app:sevhand} and the symmetric square of the lattice
of degree $248$. The reduction of the first factor has vertex $Q$ and trivial source,
so the tensor product is a summand of a sum of permutation lattices
on the cosets of $Q$ and of regular lattices. Indeed this holds
on reduction by the tensor identity. The inclusion and retraction
lift separately by the permutation bases on restriction to $Q$
for the tensor product and its dual. Their composite is invertible
on reduction and hence also over the valuation ring.

After projection the character is $8+2(16)+25+44$. All constituents
have positive value on a generator of $Q$, so no projective summand
occurs. On the classes of orders $7,14,21,28$ the values are
$28,0,-2,2$, the sum of $(14,-2,-1,2)$ and $(14,2,-1,0)$.
These are the values of the projective covers of the simple modules
of dimensions $3$ and $5$ for $\Cent_{\mathrm{Th}}(Q)/Q$, respectively,
by the Cartan matrix in Appendix~\ref{app:sevhand}.
Hence there is one indecomposable summand of each type.
Indeed, restriction from $\Norm_{\mathrm{Th}}(Q)/Q$ to
$\Cent_{\mathrm{Th}}(Q)/Q$ preserves heads by \eqref{eq:crossedrad},
and these two nonisomorphic simple modules are individually invariant.
Both summands are self-dual since the types are distinct and self-dual.
Neither is $R_3$ or $R_5$, since the corresponding $7$-permutation
lattices are unique up to isomorphism by Brou\'e~\cite[(3.5)]{Broue85}
and require the constituents $t_2$ and $t_7$, respectively.
Thus each summand corresponds to the
other self-dual extension on the normaliser, giving
$\Omega^6R_3$ and $\Omega^6R_5$ by the argument with the
conjugation character in that appendix. The latter has character
$8+16$, leaving $16+25+44$ for the former. Hence $N$ is self-dual
and only $44$ survives on restriction.
\paragraph{The eleven projective characters.}
The following calculation establishes the table in \S\ref{sev:principal}. Write $s_i=t_i^0$,
and use ordinary indices for characters. In this calculation let
$J_0=s_{25}-s_7-s_{11}$ and $R=s_{19}-s_8+s_1$. The covers at
$1,s_6,s_7,s_8-1,R,M$ were calculated in \S\ref{sev:principal}
and above. Write $W,W^*$ for the pair of degree $432497$.
For a projective character in the principal block with coefficients $p_i$ write
$p_{i,j}=p_i+p_j$. Vanishing on the singular classes is equivalent
to the following three equations, by elimination on those columns
of the character table.
\[
\begin{aligned}
2p_{33}&=p_1+p_2+p_{4,5}+p_6-2p_7-p_8-2p_{11}+p_{12,13}
 -p_{16}-p_{17,18}\\
 &\qquad{}+2p_{19}+p_{22,23}+2p_{25}+p_{29,30},\\
p_{44}-p_{43}&=p_1+p_{4,5}-p_7-p_{11}-p_{16}+p_{19}
      +p_{22,23}+p_{25}-p_{27,28},\\
2p_{48}&=2(p_{41}+p_{42}+p_{43}-p_{25})+p_{22,23}
 -p_1-p_2-p_{4,5}-p_6-p_8\\
 &\qquad{}-p_{12,13}-p_{16}-p_{17,18}-p_{29,30}.
\end{aligned}
\]
The eleven covers vanish at
$1,2,4,5,6,7,8,11,16,19,25,41$ by the thirteen simple characters.
Four of the covers are
\[
  27+43+48,\qquad28+43+48,\qquad42+48,\qquad43+44+48.
\]
The first two come from the exterior squares in \S\ref{sev:principal}.
For the third subtract the cover at $s_6$ from the projective
$6+16+42+43+48$ there. For the last compare the projections of
$t_3t_{11}$ and $t_3t_7$ to the principal block. As for $t_3t_6$ and $t_3t_2$ above,
the nonprojective summands agree, since $s_{11}$ and $s_7$ are
interchanged stably by the same endotrivial module. To compare the
lifts, take a lattice for the rational character $t_{11}$ over an
unramified ring as in Appendix~\ref{app:sevhand}. Indeed $t_{11}$
occurs once in the lifted cover of the simple $s_{11}$. The lattice
restricts to a permutation lattice on $Q$. The reduction agrees with
$s_7$ on $Q$ up to free summands, so it has no Jordan block of
length $6$. This excludes the cyclotomic summand in the lattice
decomposition there. Thus the lifting argument for $t_3t_7$ above
applies also to $t_3t_{11}$. The projection of $t_3t_7$ to the
principal block has no projective summand. The $7$-permutation
lattices lifting its two summands of vertex $Q$ have the characters
computed above. Thus the difference
$43+44+48$ is projective. In each of the four characters no
proper nonempty subsum satisfies the equations. All four pair
to zero with the thirteen simples, using their known characters
and the sum $W+W^*$. Denote their heads by $H,O,I,C$ respectively,
allowing interchange of $H,O$.

Consider the coefficients at
\[
                    12,13,17,18,22,23,29,30.                 \tag{*}
\]
The difference $W-W^*$ is an integral combination of the
$\Delta_j=s_j-s_{j+1}$ for $j=4,12,17,22,27,29$ by surjectivity
of the decomposition map. The coefficient at $\Delta_{27}$ vanishes
by the first two covers. A projective $p$ has total multiplicity
$p_{16}+p_1-p_2-p_6-p_8$ at $W,W^*$. For the three products
$t_9t_{12},t_9t_{17},t_{14}t_4$ this is $1$, and the only
nonzero difference $p_j-p_{j+1}$ apart from $j=27$ is $1$ or
$-1$ at $j=12,17,29$ respectively. Hence the three corresponding
coefficients of $W-W^*$ are $\pm1$.
The projective character $t_{37}t_2$ is self-dual and has total
multiplicity $2$ at $W,W^*$. Thus it contains both covers once
and has coefficients $1,1$ at $22,23$, zero elsewhere
in~$(*)$. Pairing $W-W^*$ with the cover of $W$ now gives
coefficient $\pm1$ at $\Delta_{22}$ as well.
Temporarily order $W,W^*$ so that the coefficient at $\Delta_{29}$
is $1$. The calculation below checks the order at the vertices $19,15$.
All four signs can be made positive by numbering the three pairs
at $12,17,22$. The separate interchanges preserve the ordinary
table and power maps on interchanging also the classes
$31A,31B$, $24C,24D$ and $27B,27C$, respectively.
Hence for each of the other seven covers the sum at
$12,17,22,29$ equals the sum at $13,18,23,30$. These seven
vectors in~$(*)$ are independent. Indeed for eleven projective
characters vanishing at the twelve indices above, the kernel of
projection to~$(*)$ has dimension at most $4$ by the singular
equations.

The only deleted simples which can occur in the eight reductions
are $s_2,D_+,D_-,W,W^*$. For $s_{11},J_0$ use respectively
$t_{21}t_2,t_{31}t_2$, each containing the required projective cover
and zero throughout~$(*)$ and at $27,28$. The same products bound
the coefficients of the two covers at $42$ by $1,2$ respectively.
The pair $W,W^*$ occurs only at $22,23$ among~$(*)$, once each
in some order, by $t_{37}t_2$. Neither occurs at $27,28$.
For $s_2$ use $(t_7+t_{25}+t_{41})t_2$, with coefficient $1$
at $2$, zero at $12,13,17,18$ and $1$ at $22,23,29,30$.

For each of the following projective characters the listed
coefficients in $(*)$ are $1$ and all other coefficients in $(*)$
are zero. The last character is induced from the seventh
irreducible character of maximal subgroup $3$ of the Thompson
group. This character of the subgroup has defect $0$.
\[
\begin{array}{c|l}
t_{14}t_3&29,30\\
t_9t_{11}&22,23,29,30\\
\operatorname{Ind}(7)&12,13,22,23,29,30
\end{array}
\]
All three are self-dual on the principal block and pair to zero
with $s_2,D_\pm,W,W^*$. There are six dual pairs of simple
modules since the six ordinary differences are independent on
regular classes and span the negative eigenspace of duality.
Thus the seven covers consist of three dual pairs and a single
self-dual cover. The first product forces the latter, say $P_Z$,
to have vector $29+30$, since each nonzero vector has coordinate
sum at least $2$. The second cannot use $P_Z$, for this would
leave just $22+23$ for dual pairs. It gives $P_U,P_u$ with
vectors $22+30,23+29$. The last must use $P_Z$ by the parity
of half the coordinate sum, and gives $P_V,P_v$ with vectors
$12+23,13+22$. Here the choice between the two ways of pairing
indices follows from the equality of sums above.

Neither $s_{17}$ nor $s_{18}$ contains a deleted simple.
Indeed $t_9^2$ has coefficient $1$ at $17,18$ and $0$ at
$12,13,22,23$, and induction of the trivial character of the
seventh maximal subgroup, of order prime to $7$, contains
the two covers of $D_\pm$ and has coefficients $0,0$ at $17,18$.
Together with the exclusions above this leaves only the last
dual pair. As $s_{17}\ne s_{18}$ and the projection of $t_9^2$
to the principal block is self-dual, these two characters are
irreducible. Their covers use $29,30$ exactly once
between them by the equality of sums and the bound from $t_9^2$.
Write $T=s_{17}$, $t=s_{18}$, with vectors $17+30,18+29$.

The product $(t_3+t_{24})t_3$ is projective by the cyclic block
calculation in \S\ref{sev:principal}. Its coefficients at
$1,2,22,23,27,28,29,30$ are $1,1,2,2,1,1,1,1$, and it pairs
to zero with $W,W^*,D_\pm,V,v,T,t$. The cover at $s_2$ contributes
at most once at $22$, so the cover at $U$ occurs and exhausts
$30$. Thus $s_2$ occurs once in $s_{22}$ and is absent from
$s_{30}$. The trivial cover exhausts $27,28$, excluding
$s_2,U,u$ there. In $t_9t_{10}$ the trivial cover again exhausts
$27,28$, and $Z$ occurs in the head since this product has
coefficients $1,1$ at $29,30$, zero elsewhere in~$(*)$ and
zero at $2,4,5$. Hence $Z$ also is absent at $27,28$.

The argument requires the occurrence of $J_0$ in $s_{42}$. The sixth syzygy
of the Scott module for $F_4(2){:}2$ in the original algebra
of dimension $502$ has layers $8/(6+7+14)/8$, by taking
kernels of covers. Apply the normalised inverse equivalence
of \S\ref{sev:principal}. Up to projectives the image is
$\Omega^6 R_1$ of character $17+18+25+42$ as calculated above.
By adjunction there is a single copy of $J_0$ in the head
and one in the socle, both present modulo projectives. Thus
a projective summand would remain a summand of the image of
$6+7+14$ after removing the two copies of $J_0$. This is impossible
by Hu and Xi~\cite[Lemma~3.1(5),(6), p.~71]{ar14127301}, since
the images of simple modules under the normalised functor are
indecomposable and nonprojective.
Removing the ends and the images $s_7,s_{11}$ gives
$s_{17}+s_{18}+s_{42}-J_0$ as a module character. Thus
$[s_{42}:J_0]\ge1$.

\paragraph{Multiplicities from the three permutation actions.}
Let $d,h,s$ be the total multiplicities of $D_+,D_-$ in
$s_{12},s_{22},s_{30}$ respectively. Write $q,l,i$ for the total
multiplicities of the pairs $D_\pm$, $V,v$ and $T,t$ in $s_{27}$.
The results so far give
\[
 \begin{array}{c|l}
 s_{12}&V+D^{(d)}\\
 s_{22}&U+v+W_0+s_2+D^{(h)}\\
 s_{30}&Z+T+U+D^{(s)}\\
 s_{27}&1+H_0+D^{(q)}+V^{(l)}+T^{(i)}
 \end{array}
\]
where $W_0$ is one of $W,W^*$, $H_0$ is one of $H,O$, and
in $D^{(d)}$, for example, $d$ counts the factors
$D_+,D_-$ together, and similarly for the other pairs. For $s_{27}$, the calculation also used the covers of $M,R$.
The first singular equation gives
\[
 s_{33}=J_0+R+Z+V+v+U+u+s_2+
           \tfrac12(1+d+h+s)(D_++D_-).
\]
In $s_{44}$ the factors $C,U,u,R,J_0,s_8-1$ all occur,
by the second singular equation and the known covers.

Use the modules $M_1,M_2$, subgroups $H_1,H_2$ and six matrices
of \S\ref{sev:principal}. In particular $x,y$ act on the basis vector of
$M_1$ for the first plane by $1,2$, respectively. Use also the permutation module
$M_3$ on the cosets of $K_3=2^{1+8}.\mathfrak{A}_9$. The subspace fixed by the two generators of $K_3$
given by the \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/subgroup/ThG1-max3W1}{ATLAS}
in the module of dimension $248$ over $\mathbb{F}_2$ has dimension $1$.
The orbit of its nonzero vector gives the $976841775$ cosets,
by maximality. Use $H_1$ on $M_1$ and $H_2$ on $M_2,M_3$,
taking either the trivial character $(+)$ or the nontrivial
linear character $(-)$. For the latter, multiply the right hand
side of $\epsilon(zh)=\epsilon(z)\alpha(z,h)$ by the sign of $h$.
For $H_1,H_2$ consider the three nontrivial choices of signs on
the ordered generators. For each choice apply the recursion on
each orbit and choose signs giving a nonzero simultaneous
eigenspace. Indeed, the generators then act on a line by those
signs and the nontrivial linear character is unique.
In each case take a composition series of the module for the
algebra generated by the six matrices and the identity.
The dimensions of the absolutely simple composition factors
are as follows, with multiplicities in brackets.
\[
\begin{array}{c|l}
 1+&1^{[4]},2^{[2]},3^{[4]},6^{[4]},7,10^{[2]},20^{[3]},132,177\\
 1-&2^{[5]},7^{[6]},8,13^{[3]},114,177\\
 2+&1^{[6]},2,3,5,11^{[2]},13^{[2]},32,36,46,50,97\\
 2-&3^{[6]},4^{[4]},10^{[2]},28,31,32,66,96\\
 3+&1^{[28]},2^{[12]},3^{[5]},5^{[3]},7^{[6]},11^{[9]},13^{[4]},
        32,36,46^{[3]},50^{[2]},53^{[2]},59^{[2]},65^{[3]},81,97\\
 3-&2^{[5]},3^{[28]},4^{[2]},10^{[6]},28^{[3]},31,32,36^{[2]},
       49^{[2]},65^{[3]},66^{[2]},79,96
\end{array}
\]
To check the series, first find invariant flags for the six
matrices, for example by the MeatAxe. Verify invariance by
multiplication. On each
diagonal block of dimension greater than $1$ the span over
$\mathbb{F}_7$ of the six matrices and the identity contains a matrix
$Y$ of corank $1$ such that a nonzero row vector annihilating
$Y$ generates the full row space under right multiplication,
and a nonzero column vector killed by $Y$ generates the full
column space under left multiplication. This can be checked by
enumeration and successive spans. By the Cayley--Hamilton theorem
the adjugate of $Y$ belongs to the algebra. It has rank $1$,
so multiplication on the two sides gives a span containing
all the matrix units.

Projection onto either linear character is exact, as is restriction
from the corner to the subalgebra generated by the six matrices
and the identity. Hence each list of dimensions is the union, with
multiplicities, of the lists for the simple factors of the module
for the Thompson group. Repeated copies of a given simple module
give identical lists. The sum of its list is the rank on it of
the idempotent of $kH_j$ associated with the chosen linear character.
Compute this rank by restriction to $H_j$ and a scalar product of
characters. The relevant ranks are
\[
\begin{array}{c|rrrrrrrrrr}
 &D_\pm&s_7&s_8-1&R&J_0&V,v&U,u&T,t&Z&H,O\\ \hline
 H_1+&1&2&2&10&20&3-d&6+d-h&5&8-d+h-s&17-q-l(3-d)-5i\\
 H_1-&0&0&2&7&13&2&7&7&8&22-2l-7i\\
 H_2+&1&2&0&7&11&2-d&1+d-h&0&4-d+h-s&3-q-l(2-d)\\
 H_2-&0&0&0&2&3&0&3&4&3&10-4i
\end{array}
\]
The ranks at $s_2,s_{11},W,W^*$ are zero. In particular
$d\le2$, $h\le1+d$. Also $i\le1$ by $t_9^2$.

The ordinary constituents of a lift of $M_1$ are $25,33,40,44$ with ranks
$(22,57,132,229)$ and $(13,46,114,217)$. In both cases the
factor of dimension $177$ must come from $C$ at $44$, since
$I,M,H,O$ are absent there and all other ranks are too small.
Writing $f$ for the multiplicity of $V$ in $s_{44}$, the second
list gives
\[
                217\ge177+2+7+13+2\cdot7+4f.
\]
There is no room for $T,t,Z$, an extra $U,u$ or an extra $J_0$.
Thus $\bar s_{44}=C+U+u+f(V+v)$ with $f\le1$.
For the first list the factors of dimension at most $2$ have total
dimension $8$. If $d\ge1$, then $s_7$ at $25$, $s_8-1$ at $44$
and the $V,v,D_\pm$ factors at $33$ require at least
$4+2(3-d)+1+d+h+s\ge9$ such dimensions. Thus $d=0$.

Now $h\le1$. Of the rank of $C$ at most
$229-177-2-10-20-2\cdot5=10$ remains beyond the $177$.
Only $J_0$ can give a factor of dimension $20$. There are three
copies of $J_0$ and three such factors. Likewise at least one of
the two factors of dimension $10$ comes from $R$, hence both do.
If $h=1$, then $U,u$ have rank $5$, leaving only $Z$ and the
remaining part of $C$ for the four factors of dimension $6$.
Their dimensions are at most $9$ and $10$, respectively.
Hence $h=0$. The even number $1+s$ is at most $4$ by the
same count of dimensions at most $2$. If $s=3$, then all eight
such dimensions are used and $Z$ of rank $5$ cannot be
accounted for. Thus $s=1$.

Write $a_B$ for the coefficient at $42$ of the cover of $B$.
By the last singular equation $a_Z\ge1$. To obtain two other
lower bounds, use only the calculations for $F_4(2){:}2$
below, specifically the endomorphisms of $L$ and the two
composites from $B_8=eP_{J_0}$ to $X$. These calculations use the
thirteen pairs and the images of the modules with vertex $Q$,
independently of the eleven projective characters.
The two ordinary constituents $17,18$ of $L$ give $T,t$ as
submodules and quotients by intersection and projection of
lattices. If $a_T=0$, then $a_t=0$ by duality. Both simples
would have multiplicity $1$ in $L$, so both would split off.
This contradicts the fact that $L$ has stable endomorphism
ring $k$, since both simples are nonprojective and distinct.
Thus $a_T\ge1$. The composites
$B_8\to N\to X$ and $B_8\to L\to X$ are nonzero in the stable
category and span the same space $\Hom_B(B_8,X)$, as proved
below using $t_{31}t_2$. Since $[X]=Z+T+U$ and $[N]=\bar s_{44}$,
the first has image $U$. Hence $U$ occurs in $L$ and $a_U\ge1$.

The ordinary constituents of $M_2$ outside the principal block
are $32,37,38,39,46$. The nonzero ranks of their simple factors are
\[
           5,13,13,32,36,46,97,\qquad
           3,10,10,28,31,32,96,
\]
respectively for $+,-$. The projective covers in the block with
cyclic defect group have characters $3+24,24+32,32+39,39+47,47+45,45+20$.
Indeed, set $(j_1,\ldots,j_7)=(3,24,32,39,47,45,20)$ and
$\phi_1=t_3^0$, $\phi_{i+1}=t_{j_{i+1}}^0-\phi_i$ for $1\le i\le5$.
Then $\phi_6=t_{20}^0$ and $\phi_1,\ldots,\phi_6$
are the characters numbered $3,18,20,27,29,16$ in
the list of irreducible Brauer characters in Hiss's partial table
cited in \S\ref{sev:principal}. Apply Brauer reciprocity.
The projection to the principal block is $1+8+17+18+25+42$. At $42$ the ranks
are $68,86$. The factors of dimensions $97,96$ exhaust their
nonprincipal ranks, so $50,66$ must come from $I$ at $42$.
The minus sign gives
\[
           86\ge66+3[s_{42}:J_0]+8a_T+6a_U+3a_Z\ge86.
\]
All four multiplicities are $1$. The plus sign now gives
$68\ge50+11+2+3+4a_V$, so $a_V=0$.

For $M_3$ the projection to the principal block is
$1+7+8+11+19+2(25)+2(33)+41+42+2(44)+48$.
The nonzero ranks outside this block, in the same notation, are
\[
\begin{gathered}
 5^{[3]},7,13^{[4]},32,36,46^{[3]},59^{[2]},81,97,\\
 3^{[4]},10^{[4]},28^{[3]},31,32,36^{[2]},79,96 .
\end{gathered}
\]
In the principal block the additional ranks and multiplicities are
\[
\begin{array}{c|rrrrrrrr}
 &M&I&C&J_0&R&Z&H&O\\ \hline
 \text{multiplicity}&2&2&3&9&5&3&1&1\\
 +&53&52-2b&71-4f-2z&11&7&3&3-q-2l&3-q-2l\\
 -&49&66&65&3&2&3&10-4i&10-4i
\end{array}
\]
where $b,z$ count copies of $D_+$ in $s_{42},s_{44}$.
For $J_0$ the equations and the preceding multiplicities give
the cover $25+33+41+42+44+48$. The other principal ranks
are at most $2$ for $+$ and at most $4$ for $-$.

For $+$, factors of dimensions $97,81$ exhaust their nonprincipal ranks, so
each copy of $C$ must give a factor of dimension $65$. The factors of dimensions $59,53,50$ then come
respectively from the nonprincipal factors, $M,I$.
Each $C$ has remaining dimension at most $6$ and each $I$ at most
$2$. Descending through $46,36,32,13,11,7$ thus exhausts the
corresponding ranks. The three nonprincipal ranks $5$ come from three copies
of the same simple module, with cover $24+32$. These and the
copies of $C,Z$ contribute multiples of three to the number
of factors of dimension $3$.
Only $H,O$ can give further such factors. Since there are five,
both must have rank $3$. Thus $q=l=0$ and $f=1$ by
$p_{43}=f+l-1$ for the cover of $V$.
For $-$, descending through $96,79,66,65,49,36,32,31,28$
exhausts those ranks. Of the six factors of dimension $10$, only four can now come
from outside the principal block. Thus $H,O$ both have rank
$10$, giving $i=0$. The singular equations give exactly the
eleven projective characters of \S\ref{sev:principal}.

\paragraph{The other projectives used in the mutations.}
In fact the six covers at $s_2,s_{11},W,W^*,D_+,D_-$ have characters
\[
\begin{array}{c|l@{\qquad}c|l}
 s_2&2,16,22,23,33,44&s_{11}&11,25,42\\
 W&16,22,43,44,48&W^*&16,23,43,44,48\\
 D_+&4,29,33,41,42,44,48&D_-&5,30,33,41,42,44,48 .
\end{array}
\]
Here again each constituent occurs once. First consider the ordering
of the dual pairs. Use $D_+=s_4$ and $D_-=s_5$, as in the choice $X=e(D_-\otimes t_2^0)$ with representative $30$. In the algebra of dimension $805$ for $F_4(2){:}2$
make the right mutation at the union of the ten vertices of
Appendix~\ref{app:sevten} with $\{3,10,12,19,22,23\}$, then the left
mutation at the ten vertices. This lifts the derived equivalence in
Appendix~\ref{app:sevhand}. The dimensions are $1076,1115$.
Write $Q_0$ for the inverse Cartan matrix of the latter algebra.
Taking four cokernels of injective envelopes from the simple at
$4$ gives the multiplicity vector
\[
 x=(1,1,1,1,2,0,0,1,1,1,5,1,1,3,0,2,1,2,4,2,3,2,1,3)^{\mathrm{t}}.
\]
For the unit vectors $e_j$,
\[
 e_2^{\mathrm{t}}Q_0(e_{19}-e_{15})
       =x^{\mathrm{t}}Q_0(e_{19}-e_{15})=-1.
\]
These are the pairings of $s_4,s_{30}$ on the Thompson side with
the difference of the simple modules corresponding to $19,15$.
Indeed the modules in the first arguments correspond by
Appendix~\ref{app:sevhand}, since the simple at $4$ is unchanged.
On both sides the homomorphisms into simple modules map
isomorphically to the stable homomorphisms. Apply the formula
of \S\ref{sev:start}. For $j=4,12,17,22,27,29$ the ordinary
difference $t_j-t_{j+1}$ vanishes on the singular
classes before restriction. Thus the coefficients of
$\Delta_4,\Delta_{29}$ in this difference are $-1,1$ respectively.
This gives $W$ at $19$ and $W^*$ at $15$, with $W$ in $s_{22}$.
It also gives $D_-$ in $s_{30}$, by pairing $W-W^*$ with
the cover at $D_-$. For the four covers indicated, the three equations now give
\[
\begin{array}{c|l|ccc}
 &\text{indices below }42&42&43&44\\ \hline
 s_2&2,16,22,23,33&a_2&z_2&1+z_2\\
 s_{11}&11,25&a_{11}&z_{11}&z_{11}\\
 W&16,22&a_W&z_W&z_W\\
 D_+&4,29,33,41&b&0&1
\end{array}
\]
where the entries in the second column occur once. Indeed
$z\ge1$ for $D_+$ by the second equation, so the bounds
$71-4f-2z\ge65$ and $52-2b\ge50$ above give $z=1$ and $b\le1$.
The coefficient at $48$ for $s_{11}$ is $a_{11}+z_{11}-1$.

Here $z_W\ge1$. The common Serre subcategory on the twelve
simples is obtained as for the ten in Appendix~\ref{app:sevten}.
Factoring out the products through the other vertices in the
algebra of dimension $1115$ gives dimension $54$, with layers
$4/19/9/15/(4+5)$ at the projective for $4$.
Consequently a product from $4$ to itself through $19$ survives
in the quotient, by the last layer and the unique first arrow.
On the Thompson side $P_{s_6}$ has three factors $s_6$, so its
proper quotient in this subcategory kills the simple socle.
The product in the quotient lifts to a product of maps between
the original projectives by projectivity. If $z_W=0$, then
$\dim\Hom(P_W,P_{s_6})=1$ by the projective
characters. Thus the radical of the endomorphism ring of $P_{s_6}$
annihilates all products through $P_W$. They lie in the socle of
this symmetric local ring, spanned by the map through the head
and socle of $P_{s_6}$. This contradicts the surviving product.

For a final multiplicity calculation write $x,y$ for the
generators of $H_2$ given in the ATLAS. Take $L_0=\langle x,r,s\rangle$
where $r=yxy^2$, $s=y^2xyxy$. On these generators take the
linear character $\lambda$ with values $-1,-2,1$ over
$\mathbb{F}_7$. Its induction to $H_2$ is character $13$.
Here are details to specify the calculation. The binary module
restricted to $H_2$ has simple factors of dimensions $8,24,216$.
On the factor of dimension $8$ let $G_0,K_0$ be the images of
$H_2,L_0$, and $D_0=K_0'$. Computing orders gives
\[
 |L_0|=118098,\quad |G_0|=3888,\quad |K_0|=486,\quad
 |D_0|=81,\quad |\operatorname{core}_{G_0}(D_0)|=1.
\]
Modulo $D_0$ the image of $r$ has order $6$, with $x=r^3$
and $s=1$. Thus $\lambda$ is defined. Inducing from $K_0$
to $G_0$ gives a faithful character of degree $8$.
Summing over the eight cosets gives value $-2$ at the image of
$x$, and summing squared absolute values over $G_0$ gives
$3888$. Of the two irreducible characters of $H_2$ of degree
$8$ with kernel of order $243$, only $13$ has value $-2$
on an involution. This proves the assertion for both $\lambda$
and $\lambda^{-1}$.

Use $\lambda$ on $M_1$ and $\lambda^{-1}$ on $M_2$.
For either choice of character $\mu$ use the recursion
\[
   \epsilon(zh)=\epsilon(z)\alpha(z,h)\mu(h)^{-1}
\]
on the $L_0$-orbits. The dimensions are $1166,2395$, and the two
largest factors for the six matrices have dimensions $525,356$
and $773,494$, respectively, by the same composition series
calculation. The ranks on $25,33,40,44$ are $35,129,356,646$,
so the $525$ belongs to $C$ at $44$. The ranks on
$32,37,38,39,46$ are $98,240,259,317,773$. Thus the $773$
exhausts the last rank and the $494$ belongs to $I$ at $42$.
Indeed the rank at $42$ is $636$, and those at
$s_2,s_{11},W,s_8-1,R,J_0,T,U,V,Z$ are
$1,2,5,1,16,33,18,26,4,19$ by ordinary restriction, the same
for duals, with zero at $D_\pm$. Hence
\[
\begin{aligned}
 525&\le646-1-16-33-52-8-(1+z_2)-2z_{11}-10z_W,\\
 494&\le636-33-36-52-19-a_2-2a_{11}-10a_W .
\end{aligned}
\]
Since $z_W\ge1$ and $a_{11}+z_{11}\ge1$, these imply
$z_W=a_{11}=1$, $z_2=z_{11}=a_2=a_W=0$.
The third singular equation gives the corresponding coefficients
at $48$.

Finally let $B_+,B_M$ be the restrictions of the covers at
$D_+,M$ to the eleven vertices. On the algebra of dimension
$198$ take the corresponding modules $b_+,b_M$ by following
the restricted cover at $2$ through the changes for $M$ of
Appendix~\ref{app:sevhand} and restricting the cover at $10$
immediately before its deletion. The vectors in increasing order are
\[
  (1,3,3,2,4,1,4,0,3,2,1),\quad
  (0,3,1,2,3,1,4,0,2,3,1).
\]
Writing $(A,B)=\dim\Hom(A,B)$, the arrow equations give
\[
 ((b_+,b_M),(b_+,\Omega b_M),(b_+,P_{b_M}),
   (\Omega b_+,b_M),(P_{b_+},b_M))=(4,5,8,3,7).
\]
Here $P$ denotes a projective cover. The two cover sequences
therefore give $\dim\underline{\Hom}(B_+,B_M)=4+5-8=1$ and
$\dim\Ext^1(B_+,B_M)=4+3-7=0$.
A nonzero homomorphism $B_+\to B_M$ lifts to a homomorphism
between the restrictions of the projective lattices.
Indeed, a resolution of the source lattice by projective lattices
reduces to a projective resolution. Hence the first extension
group over the order into the reduced target is zero.
The exact sequence for multiplication by the uniformiser
on the target lattice and Nakayama's lemma show that the first extension group
into the target lattice is zero and that reduction on Hom is surjective. Thus the
two lattices have a common ordinary constituent. Only $48$
survives for $B_M$, so $p_{48}=b=1$ for $D_+$ as required.
\paragraph{The two corners.}
Use the $198$-dimensional algebra for $F_4(2){:}2$ with Cartan determinant $584$.
For $D,A$ restrict the covers at $4,9$ in the algebra of dimension
$805$ to the $14$ remaining vertices. For $L,X$ start before
the first mutation with the sixth syzygy of the Scott module
of layers $(1+2)/3/(1+2)$ and the fourth cosyzygy at $4$,
respectively. Apply the successive equivalences and restrictions of
Appendix~\ref{app:sevhand}, omitting projective summands, and then
delete $10$. These choices follow from the restriction formula
in \S\ref{ap:lifting:cuts}, including its assertion on projective covers. In order
$D,A,L,X$, the matrices of dimensions of the spaces of
homomorphisms for $F_4(2){:}2$ and the Thompson group,
respectively, and the common matrix of dimensions of the first
extension groups are
\[
\begin{pmatrix}6&5&1&0\\5&5&1&0\\1&1&1&1\\0&0&0&1\end{pmatrix},
\qquad
\begin{pmatrix}1&1&0&0\\1&2&0&0\\0&0&3&1\\0&0&0&1\end{pmatrix},
\qquad
\begin{pmatrix}0&0&0&0\\0&0&0&0\\0&0&0&1\\0&0&0&0\end{pmatrix}.
\]
The stable endomorphism ring of $A$ is $k$.
For the middle matrix use the invariance of the difference
between the dimension of the space of homomorphisms and the
pairing given by the inverse Cartan matrix, proved in
\S\ref{sev:start}.
Let $R$ have the $11$ projective characters as columns in the
ordinary basis. The Thompson Cartan matrix is $R^{\mathrm{t}}R$,
of determinant $584$, and the four multiplicity vectors are the
rows of $R$ at $43,\ 43+44,\ 17+18+42,\ 30$, adding rows as
indicated. In increasing order of the vertices for $F_4(2){:}2$
the corresponding vectors are
\[
 \begin{array}{rrrrrrrrrrr}
 2&4&2&3&3&2&5&1&3&2&2\\
 1&4&2&3&3&2&5&1&3&2&2\\
 0&1&0&1&1&0&1&0&0&0&0\\
 0&0&0&1&0&0&0&0&0&0&0 .
 \end{array}
\]
Using these vectors, the difference of the pairings, Thompson
minus $F_4(2){:}2$, has upper left block
$\left(\begin{smallmatrix}-5&-4&-1\\-4&-3&-1\\-1&-1&2\end{smallmatrix}\right)$
and last row and column zero. For first extensions take maps
from the first syzygy modulo those extending to the cover.

\par
\paragraph{A map of rank $1$.}
The restriction $A$ of the projective cover has no projective
summand by Lemma~\ref{ap:lifting:lem:proj}. Since its stable
endomorphism ring is $k$, it is indecomposable.
Lift the projective cover over a complete discrete valuation ring
whose fraction field is a splitting field for $\mathrm{Th}$, then
restrict to the corner. Let $\pi$ be a uniformiser. Over the fraction field let $p$ be
the projection onto the constituent with character given by the
restriction of $t_{43}$. If $p$ were integral, the
two nonzero lattice summands would split $A$ after reduction. Choose
the smallest $d>0$ for which $\pi^d p$ is integral. Its reduction
is nonzero by minimality. At each primitive idempotent other
than the one for $C$ the projection is zero or the identity by
disjointness there, so the scaled map reduces to zero.
At $C$ its rank is at most $1$ since
both ordinary constituents have multiplicity $1$ there. Hence its
image is $C$, which in particular embeds into $A$.

\paragraph{A common mutation.}
The supports give $[D]=H+C+O$ and $[X]=Z+T+U$. The module $D$
is self-dual, nonsimple and has endomorphism ring $k$. Thus its
head and socle have no common constituent. Its head must be one
of the two dual factors, say $H$, and its socle the other, $O$.
It follows that $D=H/C/O$. As shown above from the ordinary
constituents $17,18$, both $T,t$ embed in $L$ and are quotients
of $L$.

Write $B_8$ for the restriction of the projective cover of
the simple of degree $4\,703\,259$. Its ordinary support omits
$30$. Indeed $t_{31}$ has defect $0$, and $t_{31}t_2$ has
coefficients $0,0,1$ at $7,11,25$ and $0$ at $29,30$.
It therefore contains the cover by the formula for the simple
in Appendix~\ref{app:sevten}. Every homomorphism $B_8\to X$
factoring through a projective module is zero. Both maps in such a factorisation lift,
by projectivity for the second and by symmetry and duality for
the first. Their composite vanishes over the fraction field
since the supports are disjoint.

For $B_8$ start with the cover at $8$ in the algebra of dimension
$805$ and proceed as for $D,A$. For $N$ take the sixth syzygy
of the image of $R_3$ in Appendix~\ref{app:sevhand} before the
derived equivalences and restrictions. In the algebra of dimension
$198$ its vector in the order above is
\[
 (1,2,3,1,2,1,3,0,3,2,1).
\]
The spaces of maps on this side in the two sequences
\[
 B_8\longrightarrow N\longrightarrow X,\qquad
 B_8\longrightarrow L\longrightarrow X
\]
and from $B_8$ to $X$ have dimension $1$. Indeed, for each basis
element from $i$ to $j$ let $M_{ij}$ and $M'_{ij}$ act on row
vectors in the source and target modules, respectively.
The equations $M_{ij}f_j=f_iM'_{ij}$ have nullity $1$ in each case.
For nonzero solutions the two composites have rank $1$ at $14$, and every
map $B_8\to P_{14}$ has zero composite with $P_{14}\to X$.
Furthermore the projective cover of $D$ on this side has head
$3+11+12$. Its kernel has vector $(1,2,3,0,2,0,2,1,3,1,0)$.
The same equations give dimensions $3,6,3$ for maps to $N$
from $D$, its cover and the kernel respectively. Hence
$\Ext^1(D,N)=0$.

On the Thompson side $N$ has factors $C,U,u,V,v$. Thus a
nonzero map $N\to X$ has image $U$, the only common factor,
giving also $u\subset N$ by duality. The two composites for
$F_4(2){:}2$ are nonzero in the stable category since every
homomorphism to $X$ factoring through a projective module factors
through its cover $P_{14}\to X$, and the calculation above makes
all such composites zero. Their counterparts therefore
span $\Hom_B(B_8,X)$ and both have image $U$. If $T$ embedded
in $X$, the composite $L\twoheadrightarrow T\hookrightarrow X$
would span $\Hom(L,X)$, a contradiction. Nor is $T$ a quotient
of $X$, since $T\subset L$ and $\Hom(X,L)=0$. The submodule $U$
is not a quotient since $\End(X)=k$. Thus the head is $Z$ and
the radical is the nonsplit extension $T/U$.

Since $H$ does not occur in $N/u$, $\Hom(D,N/u)=0$.
The inclusion $u\subset N$ and the vanishing $\Ext^1(D,N)=0$ imply $\Ext^1(D,u)=0$.
Now $\Hom(C/O,u)=0$, so the sequence with kernel $C/O$ and
quotient $H$ gives $\Ext^1(H,u)=0$. By duality,
$\Ext^1(U,O)=0$.

The claim is that
\[
          \Ext^1_B(D,j)=\Ext^1_B(X,j)=0
                   \quad(j=C,O,T,T^*,U).
\]
First take $j=C$. Any map from $D$ is determined by the image
of a generator at $H$, since $D$ has that simple head.
Thus $\dim\Hom_B(D,A/C)\le [A:H]=1$.
The nonzero map $D\to A$ remains nonzero modulo $C$,
because $\Hom_B(D,C)=0$. Now use $\Ext^1_B(D,A)=0$.
For $X$ use the same sequence and $[A:Z]=0$.
For $j=O$ use $O\subseteq\radm D$. Rigidity of $D$ and
surjectivity of $\Hom_B(D,D)\to\Hom_B(D,H)$ give
$\Ext^1_B(D,\radm D)=0$. Also
$\Hom_B(D,\radm D/O)=0$, proving the claim for $D$.
For $X$ use $O\subseteq D$ with $[D:Z]=0$ and
$\Ext^1_B(X,D)=0$.

\par
For the extensions from $D$ to either $T$ or $T^*$,
use the inclusion of the corresponding simple module in $L$.
Indeed $[L:H]=0$ by the cover of $H$ and $\Ext^1_B(D,L)=0$.
The factor $U$ embeds in $X$. The same argument
uses $[X:H]=0$ and $\Ext^1_B(D,X)=0$.
For $X$ the vanishing at $U$ follows from rigidity and the
surjection $\Hom_B(X,X)\to\Hom_B(X,X/U)$ as in
Appendix~\ref{app:sevhand}.

The presentation argument applies to both $T$ and $t$. It
was proved above that $t_{17}^0,t_{18}^0$ are simple in
the full block.

Let $\widetilde X=D_-\otimes t_2^0$ in the full block. Take the minimal
injective resolution of $S$ through its fourth cosyzygy,
\[
 0\to S\to P_S\to\Pi_1\to\Pi_2\to\Pi_3\to\widetilde X\to0 .
\]
For $j=1,2,3$ the summands of $\Pi_j$ correspond to the socle
of $\Omega^{-j}S$. Maps from the first ten simples to these
cosyzygies can be computed stably since the cosyzygies have
no projective summands. Thus the socles on the algebra of
dimension $805$ in Appendix~\ref{app:sevhand} exclude all ten
covers from $\Pi_1,\Pi_2,\Pi_3$. The ordinary character of
$\Pi_1-\Pi_2+\Pi_3$ is $16+43+30$. Indeed the sequence gives the
equality on regular classes, and the characters $t_6,t_{30}$ agree on singular
classes. After ten deletions the restriction of $P_S$ is the
kernel at $\Pi_1$, and the three remaining projectives give the
start of a minimal projective resolution of the restricted
tensor, with $\Pi_3$ in degree $0$. The maps between them
remain radical by full faithfulness on these projectives. The
first kernel on the left has no projective summand by
Lemma~\ref{ap:lifting:lem:proj}, so it too lies in the radical
of its containing projective.

For $j=T,t$ the multiplicities of $P_j$ in $\Pi_1,\Pi_3$ are
$0$. A copy of $j$ in the socle of the restricted $P_S$ or
in the head of the restricted tensor product would persist in $D$ or $X$,
respectively. The first assertion uses the fact that the
radical map $\Pi_1\to\Pi_2$ on the fourteen vertices kills
the socle. Indeed a map nonzero on the socle of an
indecomposable injective would split off that summand.
Neither occurrence is possible. The alternating sum at characters
$17,18$ therefore gives multiplicity $0$ also in $\Pi_2$, as
required for the first extensions. To restrict to $11$ vertices, it is
also necessary to exclude the covers of the two simples of degree $432497$
and of $M$ from $\Pi_2,\Pi_3$. On the algebra of dimension $376$
the representative without projective summands of the image
of the restriction of $\widetilde X$ has head
$11+24$ and its first syzygy has head $22+24$. Thus both
the Hom and first extension groups to the dual pair vanish
after the ten deletions, using Lemma~\ref{ap:lifting:lem:proj}
for the Hom groups.
Hence the first two projectives $\Pi_3,\Pi_2$ remain projective
after deleting the dual pair. On the algebra of dimension $244$
before deletion of $10$ the image of the tensor product is
simple at $14$, and the radical of its cover has head $20$.
Thus after the $12$ deletions the Hom and first extension
groups to $M$ vanish too.
At each step the first two projectives therefore remain projective,
and the first extensions to the surviving simples agree by
\S\ref{ap:lifting:back}.

Apply the left mutation argument of Appendix~\ref{app:sevhand}
to both $D$ and $X$ with the set $\{C,O,T,U\}$. The head of
each is outside this set and all other factors belong to it. One
can also include $t$, since the first extension groups to $t$ are zero. This gives
one choice of heart for the two pairs. In Appendix~\ref{app:seveighteen}
the argument uses the successive mutations of \S\ref{sev:principal} on
the Thompson side, with the same four changes below on the
other side.

\paragraph{Mutations for $F_4(2){:}2$ and lifting.}
For $F_4(2){:}2$ use the following shifted mutations.
Mutate at the complement of the indicated set, leaving the listed projectives fixed before the shift.
\[
\begin{array}{lrrr}\toprule
 &\dim&\ell(D)&\ell(X)\\\midrule
 \widehat L(3,12,20)&806&29&1\\
 \widehat L(3,11)&655&14&1\\
 \widehat R(11,20)&235&4&1\\
 \widehat L(11)&262&1&1\\\bottomrule
\end{array}
\]
The final vertices are $11,14$. After normalisation the corresponding
simple modules are isomorphic under the functors in both directions.
By Appendix~\ref{app:lifting}, \S\S\ref{ap:lifting:complete}
and~\ref{ap:lifting:back}, both pairs lift simultaneously with
the original $13$ pairs.
\par\endgroup

\clearpage\section{Three more Thompson pairs}\label{app:seveighteen}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\sH\relax\newcommand{\sH}{\underline{\Hom}}
\let\sE\relax\newcommand{\sE}{\underline{\End}}
Start with the $13$ original pairs and the calculation of
Appendix~\ref{app:sevjoint}. For $D,X$, now use the successive
mutations of \S\ref{sev:principal} on the Thompson side.

By Appendix~\ref{app:sevjoint}, $\operatorname{Ext}^1(U,O)=0$.
There is no loop at $O$ by duality and the argument for $H$ in
\S\ref{sev:principal}. That section also gives
$\delta=\dim\operatorname{Ext}^1(H,I)=1$, equal by duality to
$\dim\operatorname{Ext}^1(I,O)$. After left mutation at $O$ the
changed simples are $O'=O[1]$, $C'=C/O$ and $I'=I/O$.
Indeed Appendix~\ref{app:sevjoint} gives
$\operatorname{Ext}^1(D,j)=0$ for $j=C,O,U$. Hence
\[
 \dim\operatorname{Ext}^1(H,C)=1,\qquad
 \operatorname{Ext}^1(H,O)=\operatorname{Ext}^1(H,U)=0
\]
by the sequence with kernel $C/O$ and quotient $H$.
Duality gives the dimensions for $C,O,u$ in the first variable
and $O$ in the second. Recall that $\operatorname{Ext}^1(U,O)=0$.
The covers at $T,t,Z,V,v$ have no ordinary constituent in common
with the cover at $O$. The minimal left approximation of $P_O$
therefore has target $P_C\oplus\delta P_I$. Indeed, the
multiplicities are the numbers of arrows into $O$ since there is
no loop there, so each element of the radical of $\End(P_O)$
factors through a sum of the other projectives. For each of the indicated
nonsplit extensions $Y$ one has $\operatorname{Ext}^1(Y,O)=0$
by the exact sequence and the absence of a loop. Thus the left
mutation criterion gives the stated simples. The modules $D,X$ now have
layers $H/C'$ and $Z/T/U$.

Let $B$ here denote the restriction to the $11$ vertices of
the cover at $D_-$. Write $K_+$ for the Thompson object in the
stable category corresponding to the summand of length $15$
in \S\ref{sev:principal}. More explicitly, on the side of
$F_4(2){:}2$ take the images of $N=e\Omega^6R_3$ and $A$ on the
algebra of dimension $198$. In the stable category take nonzero morphisms
$N\to A$ and $\operatorname{Cone}(N\to A)\to N$, each unique
up to scalar. The two cones have lengths $37,41$ after removal
of projectives. The second splits into summands of lengths
$15,26$ with stable endomorphism rings $k$ and no nonzero
morphisms between them in the stable category. The shorter summand has multiplicity vector
$(0,2,2,1,1,1,2,1,3,1,1)$ in increasing order.
\paragraph{The two maps through $A$.}
It remains to prove the assertions about $\Omega B,K_+$.
For this calculation write $R$ for the restriction of the
projective cover at $W$ of degree $432497$, corresponding to $19$.
Write $M_0$ for the restriction of the cover at the thirteenth
pair, corresponding to $10$ before its deletion. Use
the following ordinary characters of the restrictions, in addition
to those of $D,A,N,X$ in Appendix~\ref{app:sevjoint},
\[
\begin{array}{c|l}
 B&30,33,42,44,48\\
 R&22,43,44,48\\
 M_0&48\\
 F_0&27,28,43 .
\end{array}
\]
These follow from the full projective characters there and in
\S\ref{sev:principal}. For $F_4(2){:}2$ take the restricted
covers at $13,19,10,1$, respectively. The first, second and
fourth are restricted on deleting the twelve pairs, before the
five changes for the pair at $10$. Further details on the
choice of heart appear below.

Here are the dimensions on the Thompson corner. Each triple gives
$\dim\Hom,\dim\sH,\dim\operatorname{Ext}^1$ in this order.
\[
\begin{array}{c|c@{\quad}c|c@{\quad}c|c}
 (N,N)&1,1,0&(A,N)&1,1,0&(N,A)&1,1,0\\
 (A,R)&2,1,0&(R,N)&1,1,0&(B,A)&1,0,1\\
 (B,F_0)&0,0,0&(B,X)&1,0,0&(A,M_0)&0,0,0\\
 (M_0,M_0)&1,1,0&(M_0,N)&0,0,0&(M_0,D)&0,0,0\\
 (M_0,F_0)&1,1,1&(M_0,X)&1,1,1&(N,X)&1,1,2
\end{array}
\]
Also $\dim\operatorname{Ext}^2(N,N)=1$. For all these
calculations use the algebra of dimension $198$ as in
Appendix~\ref{app:sevjoint}. For the dimensions of the Hom spaces use
the formula in \S\ref{sev:start} involving the inverses of the two
Cartan matrices. Compute positive extension groups by taking
stable homomorphisms from the corresponding syzygies. For the three products
\[
 D\longrightarrow A\longrightarrow R,\qquad
 N\longrightarrow A\longrightarrow R,\qquad
 A\longrightarrow R\longrightarrow N
\]
of nonzero morphisms in the stable category take the corresponding
modules for $F_4(2){:}2$. The spaces of homomorphisms from the
first module to the last extending to the injective hull of the
first have dimensions $3,1,2$, respectively. Adjoining the
composites gives dimensions $4,2,3$. Thus the composites are
nonzero in the stable category. To check the ranks solve the
commutation equations of Appendix~\ref{app:sevjoint} and write
the entries of the maps at the eleven vertices in a single row.

Take the full projective lattices for $D,A,P_C$, denoted by
$\widehat D,\widehat A,\widehat P_C$, and the $7$-permutation lattice
$\widehat N$ with character $16+25+44$ of
Appendix~\ref{app:sevjoint}. Work over the Witt ring of $k$ as in
\S\ref{sev:principal}. The rule there for the sum $d$ of the two
minimum valuations applies also to a projective and $\widehat N$.
Indeed for the regular order taking the coefficient of $1$
gives the ordinary pairing of a lattice with its linear dual.
This restricts to a perfect pairing for a projective summand. A composite through
$\widehat N$ is radical on an indecomposable projective, since
$\widehat N$ has no projective summand on reduction.

On a common self-dual constituent $r$ of multiplicity $1$,
$d_{ij}(r)$ for two self-dual lattices has parity
$h_i(r)-h_j(r)$, where $h_i(r)$ is the valuation of the scalar
relating the form on that constituent to one fixed invariant
form. Taking adjoints interchanges the two lattices of homomorphisms
and changes the valuations on this constituent by this difference up to sign.
The isomorphisms with the dual lift by projectivity for the covers
and by lifting maps of permutation modules for $\widehat N$,
using orbit sums and then taking summands.

The lattice of homomorphisms from $\widehat P_C$ to $\widehat A$
cannot be the direct sum of its projections onto $43,44$.
Indeed, after restriction the rows $43,44$ have only the simple
module $C$ in common. A splitting there would make the projection
onto $43$ integral at every vertex and hence decompose $A$.
Thus $d_{AC}(43)=1$, whereas $d_{DC}(43)=2$ since only
$43$ is common. Parity and the two common constituents $43,16$
of $\widehat D,\widehat A$ give $d_{DA}(43)=d_{DA}(16)=1$.
Only $16$ is common to $\widehat D,\widehat N$, so the same
argument gives $d_{AN}(16)=d_{AN}(44)=1$.

Choose opposite maps realising the minima at $44$. On restriction
and reduction write them as
\[
                     N\xrightarrow{a}A\xrightarrow{b}N .
\]
The composite $ab$ on $A$ is nonzero, with image $C$. Indeed it
lifts to a unit times $7$ times the projection onto $44$.
At $C$ the two projected lattices, scaled to the valuation ring,
are joined by a congruence modulo $7$, since $d_{AC}=1$.
Thus this multiple of the projection reduces with rank $1$.
Both maps have rank $1$ there. Since $\End(N)=k$ and $A$ is
indecomposable of different length, $ba=0$.
At each of $U,u,V,v$ the two coordinates for $A,N$ both come
from $44$ alone, so the two valuations still sum to $1$.
Precisely one map is nonzero there. By duality and uniqueness of
the maps up to scalars, the choices are opposite at dual vertices.
The quotient of $N$ onto $U\subset X$ kills $\operatorname{im}b$
since $\Hom(A,X)=0$. Thus $a$ acts at $U$.
Write $W_0=\operatorname{coker} b$. It has factors $U$ and one
of $V,v$, with quotient $U$. Also
\[
 \ker a\simeq W_0^*,\qquad
 \ker a\subset\operatorname{im} b,\qquad
 \operatorname{im}a/C\simeq W_0,\qquad
 [\ker b/\operatorname{im}a]=H+O .
\]
Indeed, over the basic algebra $\operatorname{im}b$ has dimension $3$
and $a$ has rank $1$ on this image. Thus $\ker a\cap\operatorname{im}b$
has dimension $2$, equal to $\dim\ker a$ by duality.

\paragraph{Separating the two summands.}
Form $N\to A\to N$ with the maps $a,b$ in degrees $-2,-1,0$.
The map from the first cone to $N$ is nonzero in the stable
category since its restriction to $A$ is $b$. Thus the calculation
above applies. To separate the summands of lengths $15,26$ on the other
side one can enumerate linear combinations over $\mathbb{F}_7$
of a basis of the $11$-dimensional endomorphism space, taking
the image and kernel of the $41$st power until their lengths
are $15,26$. Divide the Hom spaces by the maps extending to
the injective hulls.

By the table, the maps from $\Hom$ to $\sH$ are injective for
both pairs of consecutive terms. Lemma~\ref{sev:split} thus gives
at least two summands in the derived category.
In the filtration used there the only positions contributing to
degree $0$ are $(-2,2),(-1,1),(0,0)$. Their dimensions on the
second page are at most $1,0,1$. Indeed the first two bounds
follow from the extensions above. In the last position the three
scalar parts agree on a chain map and the non-invertible endomorphism
$ab$ of $A$ is null-homotopic on this complex since $ba=0$.
Thus there are precisely two summands, each with endomorphism ring
$k$. Write $K_+,K_-$ for those corresponding to the two lengths
in increasing order. For their shifts by $[-1]$ the dimensions of
the spaces of stable homomorphisms from and to $D$ are
respectively $(0,1),(1,0)$, by computing homomorphisms to
and from first syzygies for $F_4(2){:}2$.

For the direct sum the functor from the derived category to
the stable category induces isomorphisms on these spaces.
Indeed $\Hom$ and $\operatorname{Ext}^1$ between $D,N$ are
zero in both directions by Appendix~\ref{app:sevjoint} and
duality. Thus, by duality for symmetric algebras in stable degree
$-1$, only the middle term $A$ contributes in degree $0$.
The maps $D\to A$ and $A\to D$ give chain maps, and no differential
can have nonzero image in the middle position. Both maps are
nonzero in the stable category by the product through $A$ from
$D$ to $R$ and by duality. By the calculation of $\delta$ in
\S\ref{sev:principal}, their images in $A,D$ are $H/C,C/O$
respectively. On middle cohomology their images are $H,O$.
Indeed $\ker b$ and $\operatorname{im}a$ have the same
coordinate at $C$, and $H,O$ occur in $\ker b$ but not in
$\operatorname{im}a$. Thus $K_+$ has middle cohomology $O$
and $K_-$ has $H$.

Pair the alternating classes with $X$ by the inverse Cartan
matrix, multiplying by $584$ and taking residues modulo $584$.
For $H,O,U,u,V,v$ respectively the results are
$4,4,202,-90,-5,-151$. For the summands of lengths $15,26$
they are $47,-99$. By \S\ref{sev:start} these residues agree
under the stable equivalence. Among the four factors of the end
cohomology modules, $K_+$ thus has precisely $U,v$, the unique
subset giving $51$. Hence if $W_0$ is indecomposable it is $U/v$.

Suppose $W_0=U\oplus V$. Then $N$ has head $U+V$
and socle $u+v$, since it is self-dual with endomorphism ring
$k$. Now $\operatorname{im} b$ has factors $C,u,v$ and sole
head $C$, since a quotient $u$ or $v$ would give a map of rank $1$ from $A$ to $N$. Thus $C$ acts nontrivially to $u,v$
and by duality $U$ acts nontrivially to $C$.

There is a nonsplit extension $U/v$. Indeed only these two
vertices occur on component $22$. A map $P_v\to P_U$ of
minimum projected valuation there cannot be in the radical square
on reduction. Products through a third vertex vanish there, and
products with an element in the radical of either endomorphism
ring and maps divisible by $7$ have strictly larger valuation. Pull this extension
back along $N\to U$ and push out along $v\hookrightarrow N$.
In a splitting of the vertex spaces the extra action in this
self-extension is nonzero and supported only from $U$ to $v$.
If split, that action would be given at each ordered pair by
the original action times the difference of two vertex scalars,
since the factors of $N$ occur once. The actions from $U$ to $C$
and from $C$ to $v$ would make the three scalars equal,
a contradiction. This violates rigidity of $N$.

Thus $W_0=U/v$ or $U\oplus v$, and is the entire cohomology in
degree $0$ of $K_+$. Truncation gives the triangle
\[
                O[1]\longrightarrow K_+\longrightarrow W_0
                           \longrightarrow O[2].
\]
In the first changed heart this is a short exact sequence with
submodule $O'$. In particular $K_+$ is a module there.

\paragraph{The syzygy of the restriction of the projective cover at $D_-$.}
The claim is that $\Omega B=v/U$ in the original heart.
In the full Thompson block write $A_0=(t_8-t_1)^0$ for the
simple of degree $61\,255$, and $M$ for the simple of the
thirteenth pair. Write $\Pi_i$ for the cover of $\Omega^iD_-$.

To compute $\operatorname{Ext}^2$ between the first twelve simple
modules use the following lift of the mutation in
Appendix~\ref{app:sevhand}. On the algebra of dimension $805$
write $I_0=\{1,2,4,5,6,7,8,9,13,16\}$. Apply right
mutation at $I_0\cup\{3,10,12,19,22,23\}$ followed by left
mutation at $I_0$, with no further shifts. The two shifts on the simples of $I_0$
cancel. At the other vertices the summands are just the extensions
of the projective complexes for the mutation on the corner.
Indeed the approximations for the right mutation have the same
targets and sources there by full faithfulness on those projectives.
Thus this is the lift used to recognise $W,W^*$, with all twelve
simples in degree $0$. The algebra has dimension $1115$ and
its corner after the twelve deletions has dimension $245$.
Starting with the simple at $13$, the first and second syzygies
have heads $17+24$ and $19$, respectively. Thus among
the vertices in $I_0\cup\{19,15\}$ only $19$ occurs in the
head of the second syzygy, once. These
multiplicities are dimensions of $\operatorname{Ext}^2$ and hence
agree for the Thompson group. This also specifies how to compute the restricted
covers used above. On the corner of dimension $245$ take the
restrictions of the respective projectives of the algebra of
dimension $1115$, then apply the changes for the thirteenth pair
and restrict again.

Thus $\Pi_2=P_W\oplus L_0$ with $L_0$ supported on the other
twelve vertices. By Appendices~\ref{app:th} and~\ref{app:sevten},
$\Omega^4 D_-$ is the exterior cube
with character $8+19$. Its head and socle both contain $A_0$
by the nonzero maps in Appendix~\ref{app:th}. The remaining
factors are the trivial module and the simple of character
$(19-8+1)^0$, each self-dual of multiplicity $1$. Neither
can occur in the socle of this indecomposable self-dual module,
since it would then also be a quotient and split off.
Thus $\Pi_3=P_{A_0}$.
Subtracting classes gives
\[
 \begin{aligned}
 [\Omega^3 D_-]&=(16+43+44)^0,\\
 [\Omega^2 D_-]&=(22+48)^0+[L_0],\\
 \Pi_1&\simeq P_U\oplus P_M\oplus L_0 .
 \end{aligned}
\]
Indeed $P_W$ has character $16+22+43+44+48$ and the character
of $P_{D_-}$ minus $5$ plus $22+48$ is that of $P_U+P_M$.
The full Cartan matrix is nonsingular. The simple $M$ does not
occur in $\Omega^3 D_-$ since its cover has character $41+48$.
Hence $L_0$ has no summand $P_M$, since $\Pi_2$ is the injective
hull of $\Omega^3 D_-$. On restriction to the eleven vertices
$L_0$ therefore stays projective. Denote its restriction by $L_1$
and that of $\Omega^2 D_-$ by $B_1$. Exact restriction gives
\[
\begin{aligned}
 0&\longrightarrow A\longrightarrow R\oplus L_1
                         \longrightarrow B_1\longrightarrow0,\\
 0&\longrightarrow B_1\longrightarrow P_U\oplus M_0\oplus L_1
                         \longrightarrow B\longrightarrow0 .
\end{aligned}
\]
The second sequence gives $\sH(A,B_1)=0$, since
$\sH(A,\Omega B)$ is dual to $\sH(B,A)=0$ and $\Hom(A,M_0)=0$.
The first sequence now gives a surjection from $\sE(A)$ to
$\sH(A,R)$, so $f:A\to R$ is nonzero in the stable category.

\paragraph{The kernel of $f$.}
The composite $A\to R\to N$ is nonzero in the stable category,
so $b$ factors through $f$ since $\Hom(A,N)$ is spanned by $b$.
Thus $\ker f\subseteq\ker b$, and the second product above gives
$fa\ne0$. In fact $fab\ne0$. Take the lattice of homomorphisms
between the restricted lifts of $A,R$. Every map lifts since
$\operatorname{Ext}^1(A,R)=0$, by lifting successively modulo
powers of $7$. The same holds for maps $D,N\to A$ since
$\operatorname{Ext}^1(D,A)=\operatorname{Ext}^1(N,A)=0$.
Scale the projections of this lattice onto the two common
constituents $43,44$ to the valuation ring.
The lattice contains $7$ times the sum of the two axes by
precomposition with $7$ times the two projectors on $A$.
The reduction of any map supported on either axis is zero
in the stable category. Indeed it kills one of the nonzero maps
from $D,N$, and composition with either of these maps is injective
on $\sH(A,R)$ by the products above. The image of the lattice in
$k^2$ cannot therefore be all of $k^2$, by Nakayama's lemma.
Hence it is a line
projecting onto both coordinates. A lift of $f$ has units in
both. Precomposing with $7$ times the projector onto $44$ gives
a nonzero reduction in the lattice of homomorphisms, proving $fab\ne0$.

Thus $f$ is injective on $C\subset\operatorname{im}a$.
If $W_0=U\oplus v$, both $u,V$ embed in $N$, so neither can be a
quotient of $\operatorname{im}b$ by uniqueness of $b$ and its rank.
Then $\operatorname{im}a$ has simple socle $C$ by duality.
If $W_0=U/v$, then $\operatorname{im}a$ has simple head $U$,
since $C$ cannot be a quotient of the nonsimple self-dual module
$N$ with endomorphism ring $k$. As $fa\ne0$, the intersection
of $\ker f$ with $\operatorname{im}a$ is therefore zero or $v$.
The quotient of $\ker f$ by the intersection has factors among
$H,O$. Neither embeds in $A$, and neither has a first extension
by $v$ by disjoint projective supports. Consequently $\ker f$
is zero or $v$. Every simple in the socle of $\Omega^3D_-$
belonging to $L_0$ survives restriction and is killed by $f$,
since the full cover $P_W$ has simple socle $W$. Hence if
$L_0\ne0$, $L_0=P_v$ and $\ker f=v$.

\paragraph{Excluding an extra $P_v$.}
Assume this last case. The first claim is that the lattice of
homomorphisms between the full projectives $P_v,P_W$ is the
direct sum of its projections onto $22,44$. Use the minimum valuations $a_{ij}$ of
\S\ref{sev:principal} on row $44$. $d(v,A_0)=2$ by
the single common row and $d(A_0,W)=1$. Indeed a splitting
off of component $44$ from $16,43$ in the latter lattice would
decompose the map giving $f$ into two maps supported after restriction
on separate axes. Both are zero in the stable category as just proved.
If $d(v,W)=1$, then $d(v,A_0)=d(v,W)+d(W,A_0)$, so both
inequalities for products through $W$ are equalities. Hence
\[
                  a_{v A_0}+a_{A_0 W}=a_{vW}+1 .
\]
The corresponding product is supported on $44$ alone and has
minimum valuation there among such maps by trace duality.
It therefore survives reduction. This gives a map $A\to R$
nonzero at $v$. Yet $\Hom(A,R)$ has basis $f,fab$, since
the second is nonzero with simple image and the first has
rank at least three since $b$ factors through $f$.
Both vanish at $v$, a contradiction. Thus $d(v,W)=2$.

Take the $v$-coordinate in the resolution between
$\Omega^3D_-$ and $\Omega D_-$. Write $R_v$ for the local
algebra at $v$ and $H_i$ for the $v$-coordinate of $P_i$.
Since $H_M=0$, this gives the exact sequence
\[
 0\longrightarrow k\longrightarrow H_W\oplus R_v
  \longrightarrow R_v\oplus H_U\longrightarrow H_{D_-}
  \longrightarrow0 .
\]
Here $\dim H_U=3$, and $H_W$ is semisimple of dimension $2$
by the splitting just proved. The first map is zero at $H_W$
since $f$ kills the $v$-coordinate. The symmetric local algebra
$R_v$ has dimension $4$ with radical cube zero. Indeed diagonal
radicals are divisible coordinatewise by $7$ and the order
contains $49$ times each coordinate idempotent by trace duality.
Thus its radical square equals the simple socle.
By minimality at $P_v$ and semisimplicity of $H_W$ the sequence
gives an injection
\[
 H_W\oplus R_v/\operatorname{soc} R_v
          \hookrightarrow\operatorname{rad}R_v\oplus H_U .
\]
The left socle has dimension $4$, forcing $H_U$ semisimple.
But then the radical dimensions are $2$ on the left and $1$ on
the right, impossible. This proves $L_0=0$.

The self-dual module $M_0$ has endomorphism ring $k$ and factors
$H,O,C,I,U,u$. Neither self-dual factor can be a quotient.
Nor can $u$, since $u\subset N$ and $\Hom(M_0,N)=0$.
The quotient $B$ of $P_U\oplus M_0$ cannot have quotient $H,O$
since both embed in $F_0$ by intersection with the ordinary
summands at $27,28$ and $\Hom(B,F_0)=0$.
Since $U\subset X$ and $\dim\Hom(B,X)=1$, its head is one copy
of $U$. The kernel of $P_U\to B$ has factors $v,U$ by subtraction.
It has no quotient $U$ since $\Hom(\Omega B,X)=0$ by the cover
sequence, $[X:U]=1$ and $\operatorname{Ext}^1(B,X)=0$.
Hence $\Omega B=v/U$.

This extension persists in the first changed heart because both
simples are unchanged. On the algebra of dimension $198$ the
space of stable homomorphisms from the first syzygy of the
restriction of the cover at $13$ to the summand of length $15$
has dimension $1$.
Thus $\Omega B$ maps nontrivially to $K_+$. The latter cannot
contain $U$ since it already has this quotient and its
endomorphism ring is $k$. Thus $v\subset K_+$.
Together with $O'\subset K_+$ this gives $K_+=U/(v+O')$.
If $W_0=U\oplus v$, the projection onto $v$ after
$K_+\to W_0$ would split on this submodule, contrary to
indecomposability. Thus $W_0=U/v$.

Next use left mutation at $S=\{C',O',T,U,v\}$. The criterion
of Appendix~\ref{app:sevhand} applies to $D,X$. For $C'$ use
the sequence with submodule $O$ and quotient $C$ in the original
heart. For $j=T,U$, the calculation above gives
$\operatorname{Ext}^1(D,j)=\operatorname{Ext}^1(X,j)=0$.
For $v$ the cover of $H$ has no such factor. For $X$ the presentation
argument of Appendix~\ref{app:sevjoint} applies to $t_{13}^0$.
Indeed after ten deletions it gives just $v$, since $13$ occurs
neither in the character $41+48$ of the cover of $M$ nor in the
characters $16+22+43+44+48,\ 16+23+43+44+48$ of the covers of
$W,W^*$ in Appendix~\ref{app:sevjoint}, and occurs only at $v$
among the eleven projectives. In the alternating
sum the coefficient at $13$ is $0$, and a contribution from
the head of the tensor or the socle of the restricted cover
would persist to the $11$ vertices. Finally the first extensions
from $D,X$ to $K_+$ are zero, since the spaces of maps from their
first syzygies to the summand of length $15$ above are spanned
by maps extending to the two covers. Neither source maps
to $K_+/O'$, so the first extensions to $O'$ vanish as well.

\paragraph{The presentations before the deletion.}
Next determine the heads of the radical of $P_H$ and of $\Omega X$
in the first changed heart, denoted by $\mathcal{A}$.
The equalities $\operatorname{Ext}^1_{\mathcal{A}}(D,C')=
\operatorname{Ext}^1_{\mathcal{A}}(D,O')=0$
and the sequence with kernel $C'$ and quotient $H$ give
multiplicity $1$ at $C'$ and $0$ at $O'$ in the first head.
For every unchanged simple $j$ the group
$\operatorname{Ext}^1_{\mathcal{A}}(H,j)$ is zero, by duality
from the calculation at $O$ above.

At $I'$ one must check the product of the extensions from $H$
to $I$ and from $I$ to $O$. Calculate this product in the original heart.
The module $M_0$ has head $H+U$ and socle $O+u$.
Indeed $O$ cannot be a quotient since $O\subset D$ and
$\Hom(M_0,D)=0$. The other exclusions were proved above.
The maps to $X,F_0$ force the two indicated quotients.
On component $48$ take the one-dimensional coordinate lattices
of $M_0$ as bases. For an action $i\to j$ the minimum projected
valuation, that of maps $P_j\to P_i$, is now nonnegative.
It is zero precisely for a nonzero action after reduction.
For $H,C$ the opposite minima sum to $1$ by
\S\ref{sev:principal}, and $C\to H$ cannot act since $H$
is a quotient. Thus $H\to C$ acts nontrivially.
Between $C,I$ the two minima sum to $2$ by the single common
component, and are equal by self-duality. Indeed the full cover
restricting to $M_0$ has an integral duality, pairing the two
lattices at these self-dual vertices each with itself up to units.
Consequently the minimum for $H\to I$ is at most one by products
through $C$. Equality would generate the entire one-dimensional
space of maps $P_I\to P_H$ by such products after reduction,
contradicting $\delta=1$. Thus $H\to I$ acts nontrivially too.

By duality both $C,I$ act to $O$. Hence
$\ker(M_0\to U)/u$ has layers $H/(C+I)/O$.
The sum of the two Yoneda products through $C,I$ is zero since
the extension of the head by $C+I$ lifts to the radical of this
module. The product through $C$ is already zero by $D=H/C/O$
and the one-dimensional extension groups. Thus the product through
$I$ vanishes. The sequence $O\hookrightarrow I'\twoheadrightarrow I$
and $\operatorname{Ext}^1(H,O)=0$ now give
$\dim\operatorname{Ext}^1_{\mathcal{A}}(H,I')=1$.
This proves that the head of the radical of $P_H$ is $C'\oplus I'$.

For $X$ the alternating sum in Appendix~\ref{app:sevjoint} is
\[
        16+43+30=P_{W^*}-P_u+P_Z
\]
in ordinary projective characters. In that resolution the
multiplicities in $\Pi_1$ on the eleven vertices vanish outside
$H,O$, since a socle inclusion after ten deletions would persist
in $D$. Those in $\Pi_3$ on these vertices are given by the
head $Z$ of $X$, since the first two projectives remain minimal
through all thirteen deletions as shown there. Thus $\Pi_2$
gives precisely $u$ outside $H,O$. Neither $H$ nor $O$ occurs
in $P_Z$. Passing to $\mathcal{A}$ preserves the first extensions
to unchanged simples. At $I'$ use the sequence with submodule $O$
and quotient $I$ and the equalities
$\operatorname{Ext}^1(X,I)=\operatorname{Ext}^1(X,O)=0$
in the original heart. At $C',O'$ the required extension groups
are zero as proved above. Hence $\Omega X$ in
$\mathcal{A}$ has simple head $u$.

\paragraph{The complexes for the nine vertices.}
Delete $D,X$ at $H,Z$ after the second left mutation and use
right mutation at $S$ in this corner. Denote the resulting heart
by $Q$, suppressing primes on the remaining vertices.
Compute the complexes $P$ for which
$\mathbf{R}\!\operatorname{Hom}(P,-)$ gives the components of $\Phi$.
Use projectives in $\mathcal{A}$ and write
$R_0=\{I',u,V,t\}$ and $D_0=\{H,Z\}$.
For $j\in S$ write the left mutation summand as
\[
           [P_j\longrightarrow L_{j,R_0}\oplus L_{j,D_0}]
\]
in degrees $-1,0$, separating the two parts of the target.
Pairing with the new simples $D,X$ gives
\[
 L_{C',D_0}=P_H,\qquad L_{T,D_0}=L_{U,D_0}=P_Z,\qquad
 L_{O',D_0}=L_{v,D_0}=0 .
\]
After deletion the right approximation by the projectives at $R_0$
is computed by maps from the same stalks before deletion, by full
faithfulness there. These spaces of maps form the cokernel of
the differential restricted to the $R_0$-corner. The image in
$L_{j,R_0}$ is in its radical on this corner since $j\notin R_0$.
On passing to the head, the summand from $L_{j,R_0}$ therefore
contributes its whole head. Thus for a projective cover of the
cokernel, take the identity on $L_{j,R_0}$ and a projective
cover on the $R_0$-corner of the restriction of
$L_{j,D_0}/\operatorname{im}P_j$, using the projected map.

For $C'$ the projection to $P_H$ hits the $C'$ in $D$, by
evaluation of the left mutation summand on $D$. It thus generates
the $C'$ in the head of the radical. The remaining generator $I'$
survives in the quotient even after restriction, since the radical
quotient onto $I'$ kills the image of $P_{C'}$.
For $T,U$ the restriction of $P_Z$ is the restriction of
$\Omega X$ and is generated at $u$. The quotient is nonzero since
$[P_j:t]=1<2=[P_Z:t]$. Thus use $P_u$ with the cover of
$\Omega X$ followed by inclusion in $P_Z$.
Cancelling the identity components in the right mutation gives
\[
 [P_{C'}\oplus P_{I'}\longrightarrow P_H],\qquad
 [P_j\oplus P_u\longrightarrow P_Z]\quad(j=T,U)
\]
in degrees $0,1$, and the unchanged stalks at the other vertices.
In the first complex the image is the whole radical by the two
generators just found. The complexes give the stated functors
$\mathbf{R}\!\operatorname{Hom}(P,-)$ for the composite since the left adjoint
of restriction sends each remaining projective to the projective
at the same vertex.
Taking alternating sums gives the following projective classes
in the original basis of $11$ projectives, with the other five unchanged,
\[
 \begin{aligned}
 Q_C&=P_C+\delta P_I-P_H,&Q_O&=P_C+\delta P_I-P_O,\\
 Q_T&=P_T+P_u-P_Z,& Q_U&=P_U+P_u-P_Z .
 \end{aligned}
\]
Use the four changes of Appendix~\ref{app:sevjoint} on the side
of $F_4(2){:}2$, delete $11,14$ and make the nine further changes
in \S\ref{sev:principal}. The stable
equivalence gives three more pairs simultaneously,
\[
                 \boxed{v\leftrightarrow23,\qquad
                        O\leftrightarrow24,\qquad U\leftrightarrow21.}
\]
Deleting the three pairs leaves a corner for
$F_4(2){:}2$ of dimension $78$ and Cartan determinant $79$.

\paragraph{The modules $E$ and $K$.}
Write $E,K$ for the images in $Q$ of $\Omega B,K_+$, respectively.
To compare them, use the shift $[1]$ on both objects before the
second left mutation and the shift $[-1]$ after the right mutation
on Thompson, as in \S\ref{sev:principal}. Indeed for each old simple $s$
in $S$ it is $s[1]$ that belongs to the new heart. The same shift
therefore takes successive extensions of these simples into that heart.
Restriction preserves their layers since submodules of a module
supported on $S$ are precisely the same before and after deletion.
Indeed the module vanishes at the two omitted idempotents. The right mutation reverses the
shift on these simples. On the side of $F_4(2){:}2$ the objects
before the four changes are therefore the unshifted restriction
of the cover at $13$ and the shift $[1]$ of the summand of length
$15$. The corresponding lengths on the algebra of dimension $201$
are $7,21$ and on the final algebra of dimension $208$ they are
$2,3$. Their radical layers from the head are
\[
\begin{array}{c|cc}
 &K&E\\\hline
 \text{Thompson}&U/(v+O)&v/U\\
 F_4(2){:}2&21/(23+24)&23/21 .
\end{array}
\]
Both factors in the second layer of $K$ belong to the socle.
The $O$ in this appendix denotes the simple in $Q$, with the
two shifts already applied.

\enlargethispage{5pt}
On both sides the space of module homomorphisms for each ordered
pair of modules in $\{K,E\}$ has dimension $1$. Indeed, both
modules have simple heads and each head occurs just once in the target.
For the maps in opposite directions between the two modules use the projection onto the head followed
by the inclusion into the socle. For $F_4(2){:}2$ the spaces of
stable homomorphisms have dimension $1$ in all four cases. By the
stable equivalence this holds on both sides. Thus the quotient
maps from $\Hom$ to $\sH$ are isomorphisms.

\par
\paragraph{A double cone.}
Form the complex
\[
        T=\bigl(K\xrightarrow{\alpha}E\xrightarrow{\beta}K\bigr)
                       \qquad(-2,-1,0),
\]
where the two arrows are the indicated nonzero maps between $E$ and $K$.
Their product is zero. In Thompson notation the nonzero
cohomology modules are exactly
\[
                    \mathrm{H}^{-2}(T)=v\oplus O,\qquad \mathrm{H}^0(T)=U/O .
\]
Here $U/O$ is nonsplit since the quotient of a module with
simple head still has simple head when nonzero.

The image of $T$ in the stable category is determined by
the images of $K$ and $E$. In fact take $L=\operatorname{Cone}(\alpha)$.
The induced arrow $L\to K$ restricts on $E$ to $\beta$,
so it is nonzero in the stable category. For $F_4(2){:}2$ choose
$L$ without projective summands. Then the dimensions of
$\Hom(L,K)$ and $\sH(L,K)$ are $3,1$. For the second dimension
divide out the image of the maps to $K$ from the injective hull
of $L$. Thus $\dim\sH(L,K)=1$ also for the Thompson group. The two images of the
second cone agree under the equivalence, since rescaling either
arrow by a nonzero scalar leaves the cone isomorphic.

For $F_4(2){:}2$ take the cone of $f:M\to N$ in the stable
category to be the cokernel of $(f,j):M\to N\oplus P$,
where $j$ embeds $M$ in its injective hull $P$.
Projective summands are removed. The first and second cones
have lengths $37,60$ over the basic algebra.
The second cone is isomorphic to
\[
              \Omega^{-2}(23)\ \oplus\ \Omega^{-2}(24)
                                     \oplus\ (21/24).
\]
The last term is taken as $K/23$.
The following table gives the lengths, the dimensions of the
stable endomorphism rings and the indicated residues.
\[
\begin{array}{lrrr}\toprule
 &\text{length}&\dim\sE&
      309\,\langle\,\cdot\,,\,\cdot\,\rangle\bmod309\\\midrule
 \Omega^{-2}(23)&33&1&194\\
 \Omega^{-2}(24)&25&1&239\\
 21/24&2&1&107\\\bottomrule
\end{array}
\]
For a class $m$ set $\langle m,m\rangle=m^{\mathrm{t}}C^{-1}m$
with $C$ the corresponding Cartan matrix. Its residue modulo
integers depends only on the class in the stable category. The different residues
show that the three indecomposables are pairwise nonisomorphic.
Thus the stable endomorphism algebra of the total complex has
semisimple quotient $k^3$.

\par
\paragraph{Lifting the decomposition.}
By the four Hom calculations above, the hypothesis on consecutive
terms in Lemma~\ref{sev:split} holds for the Thompson complex.
The three pairwise nonisomorphic summands in the stable category
on the other side therefore give at least three nonzero summands of $T$ in the
bounded derived category.

Since the cohomology modules have altogether three indecomposable
summands, the observation following Lemma~\ref{sev:split} gives
\[
                 T\simeq v[2]\oplus O[2]\oplus (U/O).
\]
Each summand is a shift of an indecomposable module, so its
image in the stable category is indecomposable or zero. Since
the image of $T$ there has three indecomposable summands,
none of these images is zero.

\paragraph{Distinguishing the summands.}
By \S\ref{sev:start} the bilinear form given by the inverse
Cartan matrix is invariant modulo integers under the given
stable equivalence. The shift negates the Grothendieck class.
With the Cartan matrix of $Q$, the values of
$309\langle m,m\rangle$ for $m=v,O,U+O,U$ are respectively
$194,239,416,285$.
The first three residues therefore give $v[2]\leftrightarrow
23[2]$ and $O[2]\leftrightarrow24[2]$, whence the two
pairs of corresponding modules without shifts.

\par
Finally $\dim\Hom(E,v)=1$. The composite of the quotient map with
$v\hookrightarrow K$ is $\beta$, so the quotient map is nonzero
in the stable category. Its counterpart for $F_4(2){:}2$ is
the quotient $E\to23$, also unique up to scalar. The shifted
cones of the quotient maps give the corresponding kernels $U$ and $21$.
This proves the three correspondences. Normalisation gives reciprocity,
and the lifting theorem of Appendix~\ref{app:lifting} preserves
the first $15$ pairs. All
three new correspondences hold in the same hearts. No pair has been
counted for $K$ itself.

\paragraph{Calculations.}
For the summands in the second cone calculation let $Z$ be the
module of length $60$ and take $Y$ successively to be the three
summands in table order. Solve the linear equations for
module maps in both directions. The dimensions of $\Hom(Z,Y)$
and $\Hom(Y,Z)$ agree and are $12,9,2$ in this order.
In each case some composite $Y\to Z\to Y$ of two elements of the respective bases is
invertible, as one finds by taking the ranks at every vertex.
This assertion is independent of the bases since the nonunits in
$\End(Y)$ form an ideal. Thus all three pairwise nonisomorphic
indecomposables split off, and their lengths add to $60$.

Use the order
\[
                       C,O,I,U,u,V,v,T,t .
\]
The scalar products of the nine projective classes above
give determinant $309$ and agree with the Cartan matrix for
$F_4(2){:}2$ in order $12,24,3,21,20,17,23,18,22$.
The six remaining vertices
for $F_4(2){:}2$ are $3,12,17,18,20,22$.
\par\endgroup

\clearpage\section{\texorpdfstring{Restriction of the projective cover of the Thompson module of degree $248$}{Restriction of the projective cover of the Thompson module of degree 248}}\label{app:sevV}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\sH\relax\newcommand{\sH}{\underline{\Hom}}\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
Use the eleven projective characters determined in Appendix~\ref{app:sevjoint}.
By Appendix~\ref{app:sevjoint},
$D=H/C/O$, $X=Z/T/U$ and $\Ext^1(U,O)=0$.
By Section~\ref{sev:principal}, $\delta=\dim\Ext^1(H,I)=1$.
Appendix~\ref{app:seveighteen} gives the eighteen pairs and the minimal presentations.
The remaining corner has dimension $78$ and Cartan determinant $79$.
Its Cartan matrix in order $I,C,V,T,u,t$ agrees with that for
$F_4(2){:}2$ in order $3,12,17,18,20,22$.
The desired correspondences are
\[
               \boxed{V\longleftrightarrow17,\qquad
                      I\longleftrightarrow3.}
\]
The two correspondences hold also in the heart in which $F$
corresponds to the simple module at $22$. They persist on
deleting the pair at $22$.

\paragraph{The module from $248$.}
Let $Y$ initially denote the restriction of the projective cover
of the Thompson simple of degree $248$ to the eleven vertices
before deleting $D,X$.
On the side of $F_4(2){:}2$ take the restriction of the projective
cover at $5$. By Appendix~\ref{app:sevjoint} the surviving ordinary constituents of the
Thompson projective cover are $22,23,33,44$, each once. The projective
characters then give
\[
                      [Y]=C+Z+3U+3u+3V+3v .
\]
In the notation of Appendix~\ref{app:sevjoint},
$\Hom(D,Y)=\Hom(X,Y)=0$ by the Hom formula of
Section~\ref{sev:start}.
For $F_4(2){:}2$ the two Hom spaces have dimensions $3,0$,
and the pairings of the classes with $[Y]$ by the inverse
Cartan matrix are $199/73,7/73$. For the Thompson group the
pairings are $-20/73,7/73$.
Adding the differences gives the dimensions $0,0$.

In the first heart $\mathcal{A}$ after $\lambda(O)$, the module
$Y$ remains concentrated in degree $0$ since it has no quotient $O$.
Use the composite $\Phi$ of mutations and restriction in
Section~\ref{sev:principal}. To see that $\Phi(Y)$ is
concentrated in degree $0$, evaluate the complexes of projectives
in $\mathcal{A}$ computed in Appendix~\ref{app:seveighteen} for
the nine vertices. At $C$ the $H$-coordinate vanishes.
At $T,U$ the map
\[
       \Hom(P_Z,Y)\longrightarrow\Hom(P_j\oplus P_u,Y)
                           \qquad(j=T,U)
\]
is injective, since $P_u$ covers $\Omega X$ in $P_Z$
and $\Hom(X,Y)=0$.

For restriction in the stable category consider
$Y[1]$ after the second left mutation. It has cohomology in degrees
$-1,0$. The socle in degree $-1$ contains neither deleted simple,
since these simples are now $D,X$ and $\Hom(D,Y)=\Hom(X,Y)=0$.
The cohomology in degree $0$ is supported on the vertices where
the mutation took place, by evaluation on the unchanged projectives.
Represent the object by $[I^{-1}\to Y_0]$ in these two degrees with
$I^{-1}$ the injective hull of its cohomology in degree $-1$.
Indeed, in a truncation to two terms, extend the inclusion of the kernel
to a map from the first term to this hull and take the pushout along
the differential. The induced map of complexes is an isomorphism on
cohomology. The projective $I^{-1}$ belongs to the sum defining the corner. Any deleted simple
quotient of $Y_0$ would kill its image and hence be a quotient of the
cohomology in degree $0$, which is impossible. Thus all projective
summands discarded in taking a stable representative remain projective
on restriction. It is therefore possible to restrict the complex term by term
and apply the compensating shift $[-1]$ after right mutation.

Pairing $[Y]$ with the projective classes in Section~\ref{sev:principal}
gives, in order $C,O,I,U,u,V,v,T,t$,
\[
                          (1,1,0,5,3,3,3,2,0).
\]
Each entry is less than the corresponding diagonal entry
of the Cartan matrix, whose diagonal is $(4,4,2,12,6,4,4,5,3)$.
Hence there is no projective summand.
Deleting $U,v,O$ as in Appendix~\ref{app:seveighteen} gives the representative
on six vertices, still called $Y$, with
\[
         [Y]=C+3V+2T+3u=[P_V]-V .
\]
This module too has no projective summand since the diagonal is $(2,4,4,5,6,3)$.

\paragraph{The simple head.}
On eleven vertices take the restriction of the projective cover
in the thirteenth pair, of character $41+48$, and the
restriction $N$ of $\Omega^6 R_3$ of Section~\ref{sev:principal}.
For $F_4(2){:}2$ these correspond to the restriction of the cover
at $10$ and the representative of $N$ there. Denote their respective
images on six vertices for the Thompson group by $M,J$. The aim is to prove
the exact sequences
\[
       0\to S\to M\to I\to0,\qquad
       0\to S\to J\to V\to0,\qquad S=C/u/T .
\]

\paragraph{Two quotients before the restriction.}
Use the maps $N\xrightarrow{a}A\xrightarrow{b}N$ and the module
$M_0$ of Appendix~\ref{app:seveighteen} on eleven vertices.
There $\ker a=V/u$, $\operatorname{coker}b=U/v$,
$\operatorname{im}a/C=U/v$ and $\operatorname{im}b/\ker a=C$.
First, $V$ is a quotient of $A$.
The only possible simple quotients are $C,V$. Indeed $H,O$
were excluded in \S\ref{sev:principal}, and $U$ is excluded by
$\Hom(A,X)=0$. A quotient $u$ would give a map to $N$ of rank $1$ since $u\subset N$, contradicting uniqueness of $b$ up to
scalars. A quotient $v$ would restrict nontrivially to
$\operatorname{im}a$, which has simple head $U$.

If only $C$ occurred, it would be the simple head and socle of
$A$, by self-duality, indecomposability and $[A:C]=2$.
A product from $C$ through $V$ back to $C$ would act nontrivially
on $A$, since the head generates the module and the submodule
generated at $V$ meets the socle. But the projectives $P_C,P_V$
share only constituent $44$. Hence their opposite products are
supported on $44$ with valuation at least two, and reduce into
the socle by \S\ref{sev:principal}. This socle kills $A$.
Thus $V$ is a quotient, factoring through $\operatorname{im}b$
since the only $V$ occurs there.

In the heart $\mathcal{A}$ of Appendix~\ref{app:seveighteen},
the map from the last term $N$ of the three-term complex to its
summand $K_+$ induces the quotient $N\to U/v$ on degree-zero
cohomology in the original heart. This stays onto in $\mathcal{A}$,
since the kernel $\operatorname{im}b$ has no $O$.
It follows that $N\to K_+$ is onto since $K_+$ has simple head $U$.
Its kernel $J_0$ lies in $\operatorname{im}b$ with quotient $O'$.
Both quotients $C,V$ of $\operatorname{im}b$ remain quotients as
stalks since the kernels have no $O$. The old $C$ has submodule
$C'$ with quotient $O'$ in $\mathcal{A}$. This is the only copy
of $O'$ in $\operatorname{im}b$, so the two quotient maps induce
a surjection $J_0\to C'\oplus V$ with kernel $u$.
Also $u\subset M_0$ remains a submodule since $M_0/u$ has no
quotient $O$ by its original head $H+U$.

\paragraph{The restrictions to six vertices.}
Write $F$ as in \S\ref{sev:principal} and take $L$ from
Appendix~\ref{app:sevjoint}. Use the same letters for the
images on six vertices. For $F_4(2){:}2$ these start with
the restriction of the projective cover at $7$ and the sixth syzygy of the Scott
module, respectively. Before application of $\Phi$,
$\Hom(D,-)=\Hom(X,-)=0$ for $M_0,N,L$. For $L$ this is in
Appendix~\ref{app:sevjoint}, for $N$ it follows from the heads,
and for $M_0$ the dimensions on the side of $F_4(2){:}2$
are $3,0$ with corrections $-3,0$ by the inverse Cartan matrices.
All three modules belong to $\mathcal{A}$ in degree zero,
so these Hom groups remain zero. Thus the argument above
for restricting $Y[1]$ applies to each.

The functor $\Phi$ is exact into modules on objects without
factors $H,Z$ in $\mathcal{A}$, by the two-term complexes proved
in Appendix~\ref{app:seveighteen}. In particular this applies to
$J_0,N,K_+$. The image of $K_+$ disappears on deleting $U,v,O$,
so that $J$ is also the resulting image of $J_0$.
For $M_0$ the only possible extra cohomology comes from a map
$P_H\to M_0$ killing the radical, impossible since $H$ is not
a submodule. For $L$ the analogous kernel vanishes because
$P_u$ covers $\Omega X$ and $\Hom(X,L)=0$.
Thus these images too are concentrated in degree $0$.
Before deleting $U,v,O$, pairing with the projective classes
gives the following vectors in order $C,O,I,U,u,V,v,T,t$,
\[
 \begin{array}{c|rrrrrrrrr}
 M_0&1&1&1&2&1&0&0&1&0\\
 N&1&1&0&2&1&1&1&1&0\\
 L&1&1&1&1&1&0&0&2&2\\
 F&1&1&1&1&1&0&0&1&1
 \end{array}
\]
All entries are strictly less than the respective diagonal
entries of the Cartan matrix, so there is no projective summand
to remove before restriction. In order $I,C,V,T,u,t$, this gives
\[
 [M]=(1,1,0,1,1,0),\quad [J]=(0,1,1,1,1,0),\quad
 [L]=(1,1,0,2,1,2).
\]
The same comparison with the diagonal entries of the Cartan
matrix excludes projective summands. The module $L$ contains $T,t$.
Indeed lift the mutations and the restriction to the Witt ring
as in Appendix~\ref{app:endth}, under \emph{The reverse map}.
Since the cohomology after reduction is concentrated in degree $0$,
cancelling unit entries in the complexes of free modules over the
Witt ring gives lattice lifts. Pairing the six projective classes
with $17,18,42$ shows that the first two components each have
one coordinate, at $T,t$ respectively. Intersecting with these
components gives both simple submodules on reduction.

On six vertices the dimensions of $\Hom,\sH,\Ext^1$ in this order are
\[
\begin{array}{c|ccc}
 (M,M)&1&1&0\\
 (J,J)&1&1&0\\
 (J,M)&0&0&0\\
 (L,L)&3&1&0
\end{array}
\]
by the calculation below on the side of $F_4(2){:}2$, since the
classes and Cartan matrices agree. For example the layers there
of $M,J$ are $3/12/20/18$ and $(12+17)/20/18$.

\paragraph{The common kernel.}
The simple $u$ in $\mathcal{A}$ gives a module $R=u/T$ on six
vertices. The action from $u$ to $T$ is induced by the projection
$[P_T\oplus P_u\to P_Z]\to P_u$. Hence $J$ has quotient
$C\oplus V$ with kernel $R$, and $R$ embeds also in $M$
since $M_0$ has no $Z$ and the inclusion remains injective
at both these coordinates.
The projection $[P_{C'}\oplus P_{I'}\to P_H]\to P_{I'}$
gives a nonzero action from $I$ to $C$ in $M$. Indeed the
coordinate at $C$ is the quotient of the two coordinates at
$C',I'$ by the image from $H$. This line projects nontrivially to
both coordinates by the two actions from $H$ in $M_0$ proved in
Appendix~\ref{app:seveighteen}. The projectives $P_H,P_C,P_I$
are unchanged at the first mutation. The two maps generating
the radical of $P_H$ give these actions since neither of the
two coordinates generates the other in $M_0$.

There is no submodule $C$ in $M$ since $J$ surjects onto $C$
and $\Hom(J,M)=0$. Neither $C$ nor $V$ embeds in $J$ by its
two quotients and the equality $\dim\Hom(J,J)=1$.
Every action from $C$ to $T$ on either module factors there
through $u$. Indeed for a chain map from the two-term complex
at $T$ to the one at $C$, the degree-one part is zero since
$\Hom(P_Z,P_H)=0$. Its restriction to $P_u$ in degree $0$
is therefore a chain map and only this component contributes
since the original modules have no $T$. The same argument works
from $V$ to $T$ with $P_V$ as target complex.
Consequently $C$ acts nontrivially to $u$ in both modules,
and $V$ does so in $J$. There is no reverse action from $C$
to $I$ in $M$ by nilpotence of the radical.
This gives layers $I/C/u/T$ and $(C+V)/u/T$.

Let $\xi\in\Ext^1(C\oplus V,R)$ be the extension with middle
term $J$ and quotient map $q$. Pullback along $q$ has kernel
$k\xi$ by $\End R=k$. Its image in $\Ext^1(J,R)$ lies in the
image of the connecting map from $\Hom(J,C\oplus V)$ since
$\Ext^1(J,J)=0$. Every such map is a diagonal multiple of $q$.
Thus $\Ext^1(C\oplus V,R)$ is spanned by the two components of
$\xi$, both nonzero. In particular $\dim\Ext^1(C,R)=1$, proving
that the two nonsplit extensions with factors $C,u,T$ are
isomorphic.

\paragraph{Maps from $Y$.}
The dimensions are
\[
\begin{array}{c|rrrr}
      &M&J&F&L\\\hline
 \dim\Hom(Y,-)&0&1&0&0\\
 \dim\Ext^1(Y,-)&0&0&0&0
\end{array}
\]
on both sides. On the side of $F_4(2){:}2$ take the kernels of the
commutation equations with the action matrices, and for $\Ext^1$
use the first syzygy modulo maps extending over the projective cover.
For the corresponding modules without projective summands
the classes and Cartan matrices agree. Thus the two pairings
in the formula for the dimensions of the Hom spaces
in Section~\ref{sev:start} cancel. The stable equivalence
preserves positive extensions.

Since $[Y:I]=0$, the first exact sequence gives
$\Hom(Y,S)=\Ext^1(Y,S)=0$. The second thus gives
\[
                         \dim\Hom(Y,V)=1 .
\]
$\Hom(Y,T)=0$ as $T$ embeds in $M$.

\paragraph{The projective cover.}
The proof in Section~\ref{sev:principal} that $Y$ has
simple head uses $\Ext^2(Y,F)=0$ in addition to this table. On the side of
$F_4(2){:}2$ the first syzygy is the simple at $17$, and the same
calculation gives $\dim\Ext^1(17,F)=0$. Thus all the hypotheses
of the argument on six vertices in Section~\ref{sev:principal}
hold. It gives the simple head $V$ for $Y$. Consequently $P_V$
covers $Y$ and the class of its kernel gives $\Omega Y=V$.
This proves the first correspondence.

\par
\paragraph{A further composite.}
Write $Q$ for the algebra on nine vertices and $e$ for the sum of
the six remaining idempotents. In the notation for right modules
let $G=P_v^Qe$, corresponding to the restriction of the projective
at $23$. For $F_4(2){:}2$ the composite $Y\to G\to J$ of nonzero
morphisms in the stable category is nonzero. Indeed adjoining
the product to the space of maps extending to the injective hull
of $Y$ raises the rank from $0$ to $1$. Thus any representative
of this composite for the Thompson group must map onto the quotient $V$,
since otherwise its image lies in $S$ by the quotient
$J\to V$, whereas $\Hom(Y,S)=0$. In particular the
corresponding map $G\to J$ is nonzero on composition with $J\to V$.

\paragraph{The second simple.}
The map $J\twoheadrightarrow V$ is unique up to scalar,
since $V$ occurs once. It is nonzero in the stable category since
a map from a module without projective summands to a simple
through a projective is zero.
Indeed any factorisation giving a nonzero composite would map
onto the projective cover, by its simple head.
The same holds for $F_4(2){:}2$. Taking shifted cones shows
that the kernels $S$ correspond. For $F_4(2){:}2$ the
kernel has layers $12/20/18$.

The inclusion $S\to M$ spans its Hom space because $S$ has
simple head $C$ and $[M:C]=1$. It is nonzero in the stable category.
If this monomorphism factored through a projective, extending
the first leg to the injective hull of $S$ would give a map
from that hull into $M$, injective by essentiality.
This would split off a nonzero projective summand of $M$.
For $F_4(2){:}2$, the same argument gives
$\dim\Hom(S,M)=\dim\sH(S,M)=1$, and the cone is the simple at $3$.
Since for the Thompson group its cone is $I$, this proves the second
correspondence.

\paragraph{Lifting the two pairs simultaneously.}
Use right mutation without a shift at all vertices except $t$
on the Thompson side and all except $22$ for $F_4(2){:}2$.
For each $R\in\{V,I\}$ the mutated projectives have their $P_i$
terms in degree $1$, and the terms in degree $0$ are sums of
$P_t$. Thus evaluation on $R$ gives the corresponding new
simple in degree $-1$, that is, shifted by $[1]$. Equivalently the
new heart inside the old derived category contains $R[-1]$
as a simple. For $F_4(2){:}2$ the vertices are still $17,3$.
In these hearts $F$ corresponds to the simple at $22$
by Section~\ref{sev:principal}. Normalisation and
lifting by Appendix~\ref{app:lifting} now give $21$ reciprocal pairs.
The same evaluation applies to $J,M,S,G$, all supported on
the mutated vertices. They therefore shift together and both
short exact sequences persist in the new hearts. Deletion is
exact and fully faithful on modules supported on the remaining
vertices, since their actions factor through the quotient by the
ideal of the omitted idempotent. Thus the kernels and the nonzero
composite $G\to J\to V$ persist. On the side of $F_4(2){:}2$ the
spaces $\Hom(G,R)$ and $\sH(G,R)$ for $R=J,V$ all have dimension
$1$ on six vertices and again on five vertices. In both
calculations the composite is nonzero, so its class spans $\sH(G,V)$.

\paragraph{Calculations.}
For $F_4(2){:}2$ apply $[1]$ before the four derived equivalences in
Appendix~\ref{app:sevjoint}, delete $11,14$ and make the nine changes
in Section~\ref{sev:principal}, ending with right mutation without a shift
at $24$. The lengths of $Y,M,J,F,L$ are then $18,7,8,7,9$.
After deletion of $21,23,24$ they are $9,4,4,5,7$.
On the five remaining
vertices $F$ denotes the restriction of the new projective cover
at $22$, and $G$ comes from the projective cover at $23$ on nine vertices.
\par\endgroup

\clearpage\section{The nine Baby Monster pairs}\label{app:sevb9}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\B\relax\newcommand{\B}{\mathbb{B}}\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
Work over $k=\overline{\mathbb{F}}_7$. Write $R_1$ for the summand
of restriction in Lemma~\ref{seven:input} and $\mathcal{F}$ for
the equivalence of Appendix~\ref{app:th}, followed by passage to
the basic algebra of dimension $502$. Let $X$ be the normalised
stable equivalence of Morita type obtained from $\mathcal{F}R_1$
by removing projective bimodule summands. Write $X^*$ for its
biadjoint, $b_i$ for the ordinary irreducible characters of the
Baby Monster in the order of CTblLib~\cite{CTblLib} and $S_i$ for
the original simple modules of the basic algebra, with $X(b_6^0)=S_4$.
Use the same notation for a module and its Brauer character.
The following are characters of simple modules.
\[
 S=b_3^0,\quad B=b_6^0,\quad D=b_{13}^0-S,\quad W=b_{15}^0,\quad
 U=k+b_{79}^0-b_{40}^0,\quad L=b_{66}^0-D,\quad C=b_{24}^0-B.
\]
The first three modules $k,S,B$ correspond to
$1,6,4$ by Lemma~\ref{seven:input} and Appendix~\ref{app:th}.
The $27$ ordinary irreducible characters in the principal block
are real and have rank $24$ on the $7$-regular classes.
Hence all $24$ simples are self-dual. In
particular a self-dual module with endomorphism ring $k$ is simple,
since otherwise a simple quotient embeds in its socle and gives
a nonzero non-invertible endomorphism.

\paragraph{The tensor products with $W$.}
The trivial source endotrivial module of Appendix~\ref{app:th}
has an ordinary lift with character $b_{15}$. It is simple.
Indeed, on the tensor product of the lattice with its dual
the trace divided by the rank splits off the scalars.
The complement is projective, since it is projective on reduction.
Thus taking invariants commutes with reduction, so $\dim\End(W)=1$.
The image of $W$ under $R_1$ is the endotrivial exterior cube
of the Thompson module of degree $248$, and $X(W)=S_2$.
Indeed the restriction of $W$ remains endotrivial and its Brauer
quotient at the common Sylow $7$-subgroup $P$ affords the same sign character
as that of the exterior cube. Hence the summand of vertex $P$
is the exterior cube by Green correspondence. It occurs in $R_1(W)$,
and $R_1(W)$ has no projective summand by normalisation.

Use the projective characters constructed in Section~\ref{sev:principal}
in the paragraph on the projectives for the Baby Monster, before
subtracting any covers. For any simple $T$ and projective character
$q$ pairing to $m>0$ with $T$, each coefficient of $P_T$ is bounded
by the corresponding coefficient of $\lfloor q/m\rfloor$. At $W$
this bounds the support by $15,40,66,79,97$ with multiplicity at
most $1$. Only one subset pairs to $1$ with $W$ and vanishes
on the singular classes. This gives $P_W=15+40+79$, writing each ordinary
character by its index.

The unique nonprojective summands of $W\otimes S,W\otimes B$
correspond to the Thompson simples of degrees $147\,250,248$,
respectively. Indeed tensoring by $W$ is an autoequivalence of the stable category.
On restricting to the Thompson group and discarding summands of smaller
vertex, use the two products with the exterior cube in
Appendix~\ref{app:th} and Lemma~\ref{seven:input}. The summands
discarded in the restrictions still have smaller vertex after
tensoring. The two indicated simple modules have dimension prime
to $7$, so in each case the summand of vertex $P$ is the
nonprojective summand of the image under $R_1$.

Denote the first nonprojective summand by $V_0$. For either
tensor product the projective summands split off integrally
by lifting the inclusions and projections. The dimension of the
endomorphism ring of each remaining summand is the scalar product
of its ordinary character with itself. Indeed by adjunction and
the splitting of the scalars for $W$, reduction commutes with
taking endomorphisms of the whole tensor product, since the
lattices for $S,B$ reduce to simple modules and taking homomorphisms
into a projective commutes with reduction. The same holds on each
direct summand. The projection of $b_{15}b_3$ to the principal block
is $13+15+40+66+79$. The same splitting gives
$\dim\Hom(W,W\otimes S)=1$, whereas
$\underline{\Hom}(W,W\otimes S)=0$ since tensoring with $W$
is an equivalence of the stable category. Thus $P_W$ splits off
once. No nonempty subsum of $13+66$ vanishes on the singular
classes. Hence $V_0$ lifts to $13+66$ and $\dim\End(V_0)=2$.
By self-duality its head and socle are the same simple, since
the maps from head to socle are independent of the identity.

Among the projective characters of the list, those with
coefficients zero at $1,3,6,13$ have rank at least $20$ by
elimination modulo $1009$. Another has coefficients $0,0,0,1$ at
these four indices. By positivity this leaves exactly one
new simple $D'$ in $b_{13}^0$, with multiplicity $1$. Write
$b_{13}^0=D'+ak+bS+cB$. The saturated intersection of the lift of
$V_0$ with its isotypic component for $b_{13}$ embeds on reduction. Its socle
cannot contain $k,S,B$, by the distinct simple correspondences
for the Thompson group. Indeed by \S\ref{ap:lifting:cuts}
a nonzero map from a simple to a module without projective
summands is nonzero in the stable category.
Thus $D'$ is the head and socle of $V_0$.
The surjection $P_{D'}\to V_0$ lifts by projectivity and Nakayama,
so the cover of $D'$ contains both $b_{13}$ and $b_{66}$. For every projective
character with coefficients $p_i$,
\[
       0\le p_{13}-ap_1-bp_3-cp_6\le p_{66}.
\]
Induce the character of the projective cover of the trivial
module of $\mathrm{Fi}_{23}$ and the character of defect $0$
numbered $9$ for $2^{9+16}.\mathrm{Sp}_8(2)$. Take also the product
$b_2(b_9+b_{43}+b_{74}+b_{90})$ using the projective character in
$\mathbb{B}[4]$ common to both matrices of Appendix~\ref{app:conway}, as in \S\ref{spor:seven}.
Their coefficients at $1,3,6,13,66$ are
\[
 (1,1,0,1,149),\qquad (0,0,1,0,0),\qquad (0,1,1,1,0).
\]
They give $a+b\le1$, $c=0$, $b=1$, so $D'=D$.

The third projective also excludes $S$ from $b_{66}^0$, and
$b_{41}b_3$ has coefficients $0,0,0,1,1$ in this order, bounding
$[b_{66}^0:D]$ by $1$. Thus $[V_0:D]=2$ and $[V_0:S]=1$.
The saturated submodule for $b_{13}$ embeds $S$ into the middle
$\operatorname{rad}V_0/\operatorname{soc}V_0$. By duality and
multiplicity $1$ this copy splits off. The complement has class
$L$ and is self-dual with no projective summand, since a projective in
the middle would lift and split from $V_0$.

\paragraph{The Scott modules and the two middle factors.}
Choose $Q\leq\Th$ of order $7$. The subgroups of order $7$ are conjugate in $\Th$ and in $\B$. The permutation character on the cosets
of $2^{1+22}.\mathrm{Co}_2$ has principal part $1+3+13+15+40$.
It contains the Scott module at $Q$ since $Q$ is conjugate to a Sylow $7$-subgroup of this
subgroup. The Brauer quotient of the Scott module is the
projective cover of the trivial module for $\Norm_{\B}(Q)/Q$.
On restriction to $\Cent_{\B}(Q)/Q$ it is again the projective cover
of the trivial module by \eqref{eq:crossedrad}, since the quotient
of the normaliser by the centraliser has order prime to $7$.
The cover has dimension $2+19=21$ by the column of the Cartan
matrix at $7$ for $2.\mathrm{L}_3(4).2_2$ corresponding to the trivial module.
Its nonzero entries are $2,1$ at the simples of degrees $1,19$
respectively. The five traces at a
generator are $1,19,65,1,19$. Thus the Scott character is
$1+15+i$ with $i=3$ or $40$. The former would have just one
trivial factor, impossible for a nonsimple self-dual indecomposable
with trivial quotient. The complement in the principal part has
character $b_3+b_{13}$. Neither constituent has degree divisible by $7$, so this
complement, projective relative to $Q$, is indecomposable.
Intersection with the isotypic component for $b_3$ gives a submodule $S$ and duality a
quotient, giving layers $S/D/S$.

Use the Brauer quotients at $Q$ in Section~\ref{sev:principal}.
Since $R_1$ induces a stable equivalence, $R_1(S/D/S)$ has a unique indecomposable
nonprojective summand. This is a trivial source module with
vertex $Q$, since restriction takes a summand of the permutation
module on cosets of $Q$ to a summand of a sum of such modules
and projectives by the Mackey formula. The quotient onto $S$
induces a nonzero morphism to $\theta_7^0$ in the stable category
by the correspondence for $S$, where $\theta_i$ is the $i$th
ordinary irreducible character of $\Th$. By Lemma~\ref{lem:linehom}
the Brauer quotient of this summand maps onto the simple
$\theta_7^0(Q)$ of dimension $5$, so it is the projective cover
of that simple. The corresponding module for $F_4(2){:}2$
has layers $(6+7)/8/(6+7)$ by Appendix~\ref{app:sevhand}.
By adjunction with the reciprocal
pair $S,S_6$ the two spaces of homomorphisms between $X(S/D/S)$ and $S_6$ have dimension $1$
and their generators already come from this summand. An additional projective in
$X(S/D/S)$ would therefore split from $X(D)$, impossible for a
normalised equivalence. Removing $S_6$ at both ends gives
$X(D)=S_7/S_8/S_7$.

Let $A_7=X(D)$. The head and socle maps of $V_0$ correspond in
the stable category to the nonzero morphisms $S_7\to A_7$ and
$A_7\to S_7$, each unique up to scalar. The cone of
$S_7\to A_7$ shifted by $[-1]$ is represented by the inverse
image $K_0$ of the socle of $A_7$ under $P_7\to A_7$.
On the basic algebra of dimension $502$ the largest quotient
of $P_7$ supported on $7,8$ is $A_7$, and $K_0$ has layers
$(6+7+18)/8/7$. Solving for homomorphisms modulo those extending
to the injective hull of $A_7$ gives
$\dim\underline{\Hom}(A_7,K_0)=\dim\underline{\Hom}(A_7,S_7)=1$,
and the map between these spaces induced by $K_0\to S_7$ is
nonzero. Hence the morphism corresponding to the socle map
has a unique lift to $K_0$ in the stable category. Its cone
represents $X(S\oplus L)$ since the shifted cone of the quotient
$V_0\to D$ is the radical of $V_0$. Pushing out the inclusion
of $A_7$ in its injective hull along this lift and removing
projective summands gives $S_6\oplus S_{18}$. Hence $L$
corresponds to $S_{18}$.
Its norm on regular classes and the inverse Cartan entry at $18$
are both $107/49$. The Hom formula of Section~\ref{sev:start}
gives $\dim\End L=1$, proving simplicity.

Let $A=(\theta_8-1)^0$ and let $T$ be the Thompson module of
character $(1+\theta_{19}-\theta_8)^0$ obtained in
Appendix~\ref{app:th}. The endotrivial exterior cube has a
filtration with ends $A$ and middle $k\oplus T$, and $T$
corresponds to $S_{16}$. Denote the adjoint of $R_1$ by $Z_0$.
It sends the Scott module $k/A/k$ to the Baby Monster Scott module
just determined. Indeed, the nonzero morphism to $k$ in the stable
category determines the nonprojective summand, and any projective
summand would have no trivial quotient by adjunction. It would
therefore split from $Z_0(A)$, which has no projective
summand by normalisation since $A$ is simple. Thus $Y=Z_0(A)$ has class
$(b_{15}+b_{40}-1)^0$. The Scott module inducing $Z_0$ is self-dual
and projective on either side, so $Z_0$ preserves duality.
Thus $Y$ is self-dual. It has head and socle $W$ by adjunction
with the exterior cube and the equality $\dim\End(Y)=2$. Indeed
the norms of $Y$ and $A$ on the regular classes are $141/49$ and
$92/49$, respectively. Since $A$ is simple, the Hom formula of
Section~\ref{sev:start} gives $1+(141-92)/49=2$.

Applying $Z_0$ to the filtration of the exterior cube gives
\[
 Y\hookrightarrow W\oplus P_W\oplus Q_0
                 \longrightarrow Y
\]
with middle homology $k\oplus Z_0(T)$. Here $Q_0$ is projective
without $P_W$, since
$\dim\Hom(Z_0(R_1(W)),W)=\dim\End(R_1(W))=2$
by adjunction and the trace splitting for the endotrivial
exterior cube, whose ordinary character is $\theta_8+\theta_{19}$. The component
$P_W\to Y$ is onto by the simple head, and $Y\to P_W$ is
injective by the simple socle.
Lift the map from $Q_0$ through this surjection to eliminate its
component. This leaves the injection into $P_W$ unchanged on
the socle. Extend the component into $Q_0$ along that injection
to eliminate it too. The remaining middle homology has no projective
summand, since any such summand would lift into the kernel and
split from $W\oplus P_W$, whereas the map onto $Y$ is nonzero
on the head of $P_W$. Thus after removal of projective summands $Z_0(T)$
has class $[W]+[P_W]-2[Y]-k=U$. It is self-dual by the filtration
and duality, and corresponds to $S_{16}$. The two norms here
are $123/49$, giving endomorphism dimension $1$ and simplicity.
This argument does not require simplicity of $T$.

\paragraph{The constituents of $b_{24}^0$.}
Before using $C$ or $H$, impose the coefficient bounds above,
the pairings with the seven known simples and vanishing on all
singular classes. For $P_U,P_L$ the respective bounds are
$79+131+137+138$ and $66+97+137+138$, leaving
$79+131+u$ and $66+97+\ell$ with $u,\ell\in\{137,138\}$.
For $P_D$ the bound is
$13+40+60+66+2(79)+93+97+137+138$.
Enumerating the subsets with these multiplicities gives at most
\[
 13+60+66+97,\quad 13+60+66+93+i,\quad
 13+40+60+66+79+93+97+i \quad(i=137,138).
\]

The middle alternative can already be excluded. Let $Z=X^*S_8$.
$X^*A_7=D\oplus P_D\oplus Q_1$ with $Q_1$ projective
without $P_D$ since $\dim\End A_7=2$. By adjunction with $S,L$
it has no $P_S,P_L$ either. Since the factors of $V_0=X^*S_7$
are $2D+S+L$, there are no maps between $Q_1$ and $V_0$ in
either direction. Removing $S_7$ at both ends of $A_7$ therefore
splits $Q_1$ from $Z$, so $Q_1=0$. Hence
\[
 [Z]=D+[P_D]-2[V_0]=[P_D]-(b_{13}+b_3+2b_{66})^0 .
\]
In the middle alternative the nonnegative multiplicity $[Z:L]$
requires $i=\ell$. But then subtracting the known copies of
$P_D,P_W,P_U,P_L$ from the list of projectives gives a negative
coordinate. In fact, of the choices for which
$q-\sum_{T=D,W,U,L}\langle q,T\rangle P_T$
has no negative entry for any $q$ in the list, eight
have $[Z:L]\ge0$, with $i\ne\ell$ in the last alternative.

Adjoin these four covers and the remainders. For each choice the
columns annihilating the seven simples and $b_{24}^0$ have rank
at least $16$ by elimination modulo $1009$. They annihilate every
constituent by positivity. Thus $b_{24}^0$ has at most one new
simple. The original list contains $24+60+93+124$, which has
no proper nonempty subsum vanishing on the singular classes.
It is therefore indecomposable and pairs once with $b_{24}^0$ and
to $0$ with the seven simples. This gives a new simple $C'$ once.
For the next two inductions inflate from $\mathrm{Co}_2$ to
$2^{1+22}.\mathrm{Co}_2$ first. Induction of the projective
cover of the trivial module gives coefficients
$1,1,0,1$ at $1,3,24,60$, excluding $k,S$ from $b_{24}^0$. The four
covers just used also omit $24$. Hence $b_{24}^0=C'+aB$.
The projective induced from the
cover of the simple of degree $253$ for $\mathrm{Co}_2$ and
projected to the principal block pairs once with both $B$ and
$b_{24}^0$, so $a\le1$. It omits $b_{60}$, so cannot contain
the cover of $C'$. Thus $a=1$ and $C'=C$.
There is another absolutely simple module for the Baby Monster,
\[
 H=(b_{40}-1-b_{15})^0,\qquad \dim H=6\,136\,546\,585\,025,\qquad X(H)=S_3.
\]
There is a bounded $t$-structure on the bounded derived category
of the principal block of $F_4(2){:}2$ whose heart is a length
category with finitely many isomorphism classes of simple objects.
For this heart the normalised stable equivalence and its inverse
give the following correspondence between simple modules.
\[
\begin{array}{c|rrrrrrrrr}
\text{Baby Monster}&k&S&B&D&W&U&L&H&C\\
\text{vertex for $F_4(2){:}2$}&1&6&4&7&2&16&18&3&17
\end{array}
\]
The algebra for $F_4(2){:}2$ has dimension $2368$. The corner
on the fifteen remaining projectives has dimension $422$ and
Cartan determinant $524$. The full subcategories of the bounded
derived categories whose cohomology modules have only the nine
indicated simple modules as composition factors are equivalent.
The analysis of the remaining vertices continues in
Appendices~\ref{app:sevbchain}, \ref{app:sevlinks},
\ref{app:sev19} and~\ref{app:endb}.

\paragraph{The middle factor of $Y$.}
Recall that $Y=Z_0(A)$ for the Thompson simple module $A$
of dimension $61\,255$. It is self-dual with class
$(b_{15}+b_{40}-1)^0$ and simple head and socle $W$.
Its multiplicity $[Y:W]=2$ follows from $P_W=15+40+79$.
The image $E$ of $A$ in the principal block
of $F_4(2){:}2$ has layers $2/3/2$.
$X^*(E)=Y\oplus Q$ with $Q$ projective.
Since $X(W)=S_2$, adjunction gives
$\dim\Hom(W,X^*E)=\dim\Hom(X^*E,W)=1$. Both spaces are exhausted by $Y$.
Apply $X^*$ to the inclusion and quotient at the two ends of $E$.
Their components on $Q$ vanish, so $Q$ splits from the middle
subquotient $X^*S_3$. The blocks are nonsemisimple and symmetric,
and the bimodule and its adjoint have no projective bimodule summand.
Thus $X^*S_3$ is indecomposable and nonprojective
by Linckelmann~\cite[Theorem~2.1(i),(ii) and Proposition~2.3,
pp.~89--90]{hfLinck}. Hence $Q=0$ and
$X^*S_3=\operatorname{rad}(Y)/\operatorname{soc}(Y)$ is self-dual
of class $H$.

For a normalised stable equivalence of Morita type between nonsemisimple split
symmetric blocks with nonsingular Cartan matrices, the Hom formula
of Section~\ref{sev:start} gives the dimension of the
endomorphism ring of the image of a simple as $1$ plus
$m^{\mathrm{t}}C_0^{-1}m$ for the image minus the corresponding
quantity for the source. Here $m$ denotes the column of
composition multiplicities and $C_0$ the Cartan matrix of the
respective algebra. For the Baby Monster this quantity is the
scalar product of the Brauer character with itself on regular classes. Here
\[
 \sum_{g\in\mathcal{R}}\frac{|H(g)|^2}{|\Cent_{\B}(g)|}
   =\frac{109}{49}=(C_{F_4(2){:}2}^{-1})_{33},
\]
where $\mathcal{R}$ consists of representatives of the $7$-regular classes.
Thus $\dim\End(X^*S_3)=1$ and $H$ is simple by self-duality.
As $X$ is normalised, $X(H)$ has no projective summand and hence is isomorphic to $S_3$.

\par
\paragraph{The equivalence before deleting $S_3$.}
First determine the action on $X(C)$ in the original heart.
Here $Q$ again denotes the subgroup of order $7$.
The block containing $b_5$ contributes just $b_5$ to the
permutation character on cosets of $2^{1+22}.\mathrm{Co}_2$.
Project the exterior square of this summand to the principal
block. The resulting module has an ordinary lift of character $b_6+b_{24}$.
It is a direct summand of a permutation module and is projective
relative to $Q$ since $2$ is invertible and tensoring preserves
relative projectivity.
Its two degrees are $3,4$ modulo $7$, so vertex divisibility
excludes a decomposition. The trace $154$ at a generator of $Q$
excludes projectivity. Intersection with the isotypic component for $b_6$ and duality give
layers $B/C/B$. As for $S/D/S$, the nonzero morphism to
$\theta_6^0$ in the stable category after applying $R_1$
determines the trivial source module whose Brauer quotient
is the projective cover of the simple of dimension $3$ at $Q$.
Indeed the Brauer quotient of $\theta_6^0$ is the exterior square of that simple,
isomorphic to it by the determinant and duality. By the calculation
of $R_3$ in Appendix~\ref{app:sevhand}, its counterpart has layers
$(4+5+9)/(3+19)/(4+5+9)$. Adjunction at $S_4$ again rules out any
projective summand by passage to $X(C)$. Remove $S_4$ at each end.
This gives the layers $(5+9)/(3+19)/(5+9)$ with the actions on
$5,9,19,3$ determined there.

For the first seven pairs use right mutation at every projective
except the one at $7$, postcomposing the equivalence from the new algebra to the
original algebra with $[1]$. Every original simple other than $S_7$ stays in degree
$0$ with the same index by evaluation on the projective terms.
At $7$ take $P=P_7$ and let $a$ be the composite of the cover
$P\to A_7$ and an embedding $A_7\to P$. On $\End P$, of dimension $3$, left multiplication by $a$ has rank $2$ by projectivity
and $[A_7:S_7]=2$. It is nilpotent, so $\End P=k[a]/(a^3)$.
For $i\ne7$ the components of the minimal right approximation
of $P_i$ lift a basis of $\Hom(P,P_i)/\Hom(P,P_i)a$. By symmetry
this quotient pairs perfectly with $\Hom(P_i,\ker a)$, the
annihilator of $\Hom(P,P_i)a$. Thus evaluating the approximation
on $\ker a$ gives an isomorphism, since $\Hom(P,\ker a)=ka^2$
and the symmetrising form is nonzero on $a^2$. Thus before the
shift the equivalence from the original algebra to the new one
sends $\ker a=\Omega A_7$ to the simple at $7$. In the reverse
direction the shift $[1]$ therefore gives $A_7$ in the stable category.
This gives eight pairs including $H$. Set
\[
 F=\{1,2,3,4,6,7,16,18\},\qquad I=\{8,10,11,12,13,14,19\}.
\]
For $C$ take the image of $\Omega X(C)$ under the unshifted
equivalence from the original algebra to the new one to
account for the common shift in the stable category. Before
deleting $3$ the restriction on the remaining $17$ vertices has
layers $(5+9)/(3+19)/(5+9)$ on an algebra of dimension $388$.
After deletion of $3$ the algebra has dimension $373$ and Cartan
determinant $686$, and the restricted module $R$ has layers
\[
 (5+9)/19/(5+9).
\]
The sixth syzygy has endomorphism ring $k$ and layers
\[
 11/14/(8+12+13)/19/10/17.
\]
Right mutation at $I$ takes this actual syzygy to $S'_{17}$. The changed corner has dimension $453$ and deleting $17$ gives dimension $422$, determinant $524$. With the same syzygy, left mutation at $\{8,10,12,13,14,17,19\}$ instead gives the simple at $11$, with corner dimensions $827,715$ and final determinant $524$.
For these computations form each cover by lifting a basis modulo
the radical at each vertex and take the kernel of its action map.
At each mutation use the complexes of maps from the new projectives
and the induced action by precomposition. The complementary
determinants also follow by Jacobi's identity from the Gram
matrices on regular classes.

To realise the right mutation on the full algebra for $F_4(2){:}2$, apply right mutation at $F$ five times, then $F\cup I$ once, in each case postcomposing the equivalence from the new algebra to the preceding one with $[1]$. Each simple at $F$ remains in degree $0$ because its projective occurs only as its own shifted term. In the first five operations the unshifted corner equivalence fixes the complementary projectives. In the last operation the sources of the right approximations for $I$ all lie outside $F\cup I$, so their maps and relations are computed in the corner itself. For the composite equivalence in the reverse direction the six common shifts therefore induce $\Omega^6$ on this corner. The
recognition result in Appendix~\ref{app:lifting}, Section~\ref{ap:lifting:back},
now applies to the simple Baby Monster module $C$ and gives the ninth reciprocal pair.
The full algebra dimensions starting with the heart after the first right mutation are
\[
 507,\ 741,\ 987,\ 799,\ 1386,\ 1596,\ 2368 .
\]
For right modules $e_i A e_j$ gives maps from $P_j$ to $P_i$, so the indices in the multiplication table are reversed relative to those of the Hom spaces between projectives. All $225$ entries of the Cartan matrix of the corner agree with the independent calculation using the images of the modules.

\paragraph{The two Serre subcategories.}
Divide by the ideal generated by the $15$ omitted idempotents.
In each $e_iAe_j$, where $A$ is the algebra of dimension $2368$,
factor out the sum of the spaces $e_iAe_vAe_j$ over omitted $v$.
The resulting algebra has dimension $34$ with successive radical
dimensions $25,13,3,1,0$.
Its arrows are single in both directions on the edges
\[
 k\text{--}H,\quad W\text{--}H,\quad U\text{--}H,\quad S\text{--}D,\quad
 D\text{--}L,\quad B\text{--}C .
\]
There are no others. The radical of the quotient consists of the
images of the radical of the original basic algebra, since the
semisimple quotient is still a product of nine copies of the ground field.
Multiply these spaces successively and take ranks over
$\mathbb{F}_7$ to obtain the dimensions above. The nine simple
modules correspond in both directions. Thus the argument for the
ten simple modules in Appendix~\ref{app:sevten} gives inverse
equivalences on the two Serre subcategories and on the full
subcategories of the bounded derived categories with cohomology
in these Serre subcategories.

\par
\paragraph{The inverse image of the original simple module $S_8$.}
In this paragraph each index denotes the corresponding ordinary character.
Since $b_{40}^0=k+W+H$, Brauer reciprocity excludes $b_{40}$ from $P_D$.
Of the three alternatives for $P_D$, the second has already been excluded.
The constituent $b_{40}$ occurs in both cases of the third, so
\[
 P_D=13+60+66+97.
\]
The class formula above gives $[Z]=(60+97-66-3)^0$. The scalar
product of this character with itself on regular classes is $142/49$,
whereas the diagonal entry of the inverse Cartan matrix
at $8$ is $93/49$, so $\dim\End Z=2$. The module $Z$ is
self-dual since $S_8$ corresponds to the self-dual Thompson
simple of degree $4\,703\,259$ by Appendix~\ref{app:sevten}
and $Z_0$ preserves duality. As for $V_0$ the head
and socle are the same simple
\[
 K=b_{60}^0-C-D-\epsilon k,\qquad \epsilon\in\{0,1\}.
\]
Indeed let $f=b_{60}^0-C-D$. For every projective $q$ in the
list enlarged by the four covers and remainders above,
$\langle q,K\rangle\le\lfloor\langle q,Z\rangle/2\rfloor$.
The columns with upper bound $0$ have rank $22$ modulo $1009$
and annihilate $k,f$. Another column with upper bound $1$
annihilates $k$ and pairs to $1$ with $f$. Thus $k,f$ span the
annihilator of the columns with upper bound $0$. The coefficient
of $f$ in $K$ is an integer between $0$ and $1$ by the last
pairing. It is nonzero since $K\ne k$ by adjunction at $S_1$. The
coefficient of $k$ is $-\langle P_k,f\rangle$ and this pairing
is the entry at $60$, at most $1$ by induction of the projective cover of the trivial module
from $\mathrm{Co}_2$. Thus the degree is
$22\,187\,348\,231\,730-\epsilon$. Leave $\epsilon$
undetermined at this stage.

\paragraph{A simple constituent of $b_{150}^0$.}
Write $P_U=79+131+u$, $P_L=66+97+\ell$ for $u,\ell\in\{137,138\}$ and $\bar a=275-a$ on this pair. This gives
\[
 P_H=40+79+93+\bar\ell.
\]
Use the list of projective characters of
Section~\ref{sev:principal}, including the inductions from
subgroups of projective characters inflated from their quotients.
For each choice of $u,\ell$ and of the three possibilities
for $P_B$ in Section~\ref{sev:principal}, subtract the known multiplicities of the covers
of $B,D,W,U,L,C$ from each projective character. Enlarge
the list by adjoining these remainders and the covers.
Impose the preceding bounds on the coefficients of each cover,
the pairings with the known simples
and vanishing on every singular class. For $T=H$ the only
possibility in each case is the stated $P_H$. Subtract its
known multiplicities and adjoin the remainders and $P_H$
to the list.

Let $V=X^*S_5$ before mutation. It is the
unique indecomposable nonprojective summand of $W\otimes B$.
Thus $V$ is self-dual. The lift of the tensor product projected to the principal block
has ordinary character
\[
 24+40+79+93+124+137+138+144+150 .
\]
The lift of $V$ occurs in the induction of the Thompson character
$\theta_2$ of degree $248$. Indeed, apply the integral lift of
$R_1$ to this lattice and split off the projective summands.
The reduction of the remaining lattice is simple of dimension
$248$, and there is only one irreducible ordinary character of that degree.
On lattices the composite with the lift of $Z_0$ is the direct
sum of the identity and a functor given by a projective bimodule.
Indeed the tensor product of the two bimodules is a direct summand
of a permutation lattice, so the decomposition on reduction lifts
by Brou\'e~\cite[(3.5)]{Broue85}. Since $Z_0$ preserves projectives,
Krull--Schmidt gives the lift of $V$ as a summand of the image
of the lattice for $\theta_2$ under the lift of $Z_0$, hence of
induction. Frobenius reciprocity for either possible class fusion
excludes $b_{40},b_{79}$.
The complementary projective therefore pairs once with
$H=(b_{40}-1-b_{15})^0$. Subtracting $P_H$ leaves
\[
                    24+124+\ell+144+150 .
\]
Of its $32$ subcharacters only the whole sum,
$24+124+150$, $24+144+150$ and $\ell$ have complement
vanishing on every $7$-singular class.
Before mutation the layers of
$X(C)$ are $(5+9)/(3+19)/(5+9)$. Thus there are nonzero
morphisms in both directions between $S_5$ and $X(C)$ in the
stable category. By adjunction $C$ occurs in the head and socle of $V$.
Since $X(C)$ is indecomposable and nonsimple, $V\not\cong C$,
so these are distinct occurrences. Pairing with
$P_C=24+60+93+124$ excludes the last two subcharacters.
Thus the lift of $V$ has character $24+124+150$, possibly
with $\ell+144$ added.

Intersect the lift of $V$ with its isotypic component for $b_{150}$. The intersection is saturated, so reduction gives a nonzero submodule of character $b_{150}^0$ in $V$. Take a simple $J$ in its socle. It occurs also in the head of $V$, and these two occurrences are distinct since $V$ is indecomposable nonsimple. It differs from each of the nine simple modules already in the correspondence. For $C$ this follows from the absence of $150$ in $P_C$.
For the other eight the images over the original algebra for
$F_4(2){:}2$ are simple modules different from $S_5$, except
for $D$ whose image is $7/8/7$. None has a nonzero morphism
to $S_5$ in the stable category. By \S\ref{ap:lifting:cuts}
a nonzero map from a simple into a module without projective
summands is nonzero in that category. This proves the exclusions.

\par
For every projective character $q$ in the enlarged list,
\[
 0\le\langle q,J\rangle\le\min\{q_{150},\lfloor\langle q,V\rangle/2\rfloor\}.
\]
Set the bound to $0$ for each known projective cover of one of these nine simple modules. In all twelve cases and for both characters of $V$, the projective characters with upper bound $0$ have rank at least $23$ by elimination modulo $1009$, and annihilate the virtual Brauer character
\[
 j=D+C+H-B+(b_{124}-b_{60}-b_{93})^0.
\]
A projective with upper bound $1$ pairs to $1$ with $j$. As the block has $24$ simples, the annihilator is exactly the line spanned by $j$. The nonzero simple $J$ must pair to $1$ on this last projective, giving
\[
 J=j,\qquad \dim J=2\,310\,139\,058\,676\,620 .
\]
In particular $X(J)$ has $S_5$ in its head and socle by adjunction
in the stable category. Applying the bounds on coefficients again,
with the indicated known simples, gives
\[
\begin{aligned}
 P_J&=124+150+165 \quad\text{or}\quad 124+150+165+173+175,\\
 P_K&=60+97+124+165 \quad\text{or}\quad 60+97+124+165+\bar u+144.
\end{aligned}
\]
In particular $[V:J]=2$ and $[Z:K]=2$.

\paragraph{Cartan determinants after deletion of $J$ or $K$.}
For each of the two algebras on fifteen vertices,
consider deleting $K$ or $J$ on the Baby Monster side. By Jacobi's
identity applied to the Gram matrix on the regular classes for the
corresponding ten simples, the resulting determinants would be
$448$ and $1450$ respectively, independently of $\epsilon$.
A further pair of corresponding simple modules would give the
same determinant on each side. Indeed the original Cartan
determinants agree, as do the diagonal entries of the inverse
Cartan matrices at corresponding simples. On neither algebra for $F_4(2){:}2$
does a deletion give $1450$, and only deletion of $15$ gives $448$.

The latter possibility is also excluded. On the Baby Monster side
$Z$ has head and socle $K$, so neither is omitted. Its restriction
to the corner has no projective summand by
Lemma~\ref{ap:lifting:lem:proj}, and the quotient map onto $K$ is nonzero in the stable category.
The corresponding module for $F_4(2){:}2$ starts as $S_8$, unchanged by
the tilting equivalence for the first seven pairs. After restriction
apply the sixth syzygy, the respective mutation and the last
deletion, removing projective summands. Neither resulting module
has a nonzero component at vertex $15$. Hence neither admits a
nonzero map to the simple there. This excludes a correspondence
of simple modules for $K$ in these two hearts. Other derived
equivalences and correspondences remain possible.
\par\endgroup

\clearpage\section{Restrictions of projectives in the principal block}\label{app:sevbchain}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
Work over an algebraically closed field of characteristic $7$.
Use the order of the fifteen projectives remaining after deletion of the
first nine pairs. For $F_4(2){:}2$ take the
\hyperref[app:sevb9]{heart giving the algebra of dimension $2368$}
and the corner of dimension $422$.
Derived equivalences on both sides give thirteen pairs of
simple modules corresponding simultaneously in both directions,
including the original nine pairs. For right modules, apply
the results of Hu and Xi to the opposite algebras.

\paragraph{Images of restricted projective covers.}
Let $F$ be a normalised stable equivalence of Morita type between split basic symmetric algebras $A,B$ with no semisimple summands. Suppose that $F$ and its biadjoint $F^*$ interchange simple modules $S_i,T_i$ for $i$ in a set $I$. Let $e,f$ be the sums of the primitive idempotents at the remaining vertices. Write $P_i,Q_i$ for the respective projective covers. If there are remaining vertices, the induced stable equivalence between $eAe$ and $fBf$ gives
\[
                        P_i e \longleftrightarrow Q_i f\qquad(i\in I)
\]
up to projectives. Moreover, if $X$ and $Y$ correspond stably
and have no projective summands, then $Xe$ and $Yf$ correspond
stably. Both assertions follow from Proposition~\ref{ap:lifting:prop:cuts}
and the calculation of projective summands following it in
Appendix~\ref{app:lifting}, Section~\ref{ap:lifting:cuts}.

\paragraph{Lifting the pairs simultaneously.}
For each standard derived equivalence on a corner apply
Appendix~\ref{app:lifting}, Sections~\ref{ap:lifting:complete}--\ref{ap:lifting:same},
first on one side and then on the other. The corners and
their derived equivalents are symmetric, so the Nakayama
functor fixes the projectives up to isomorphism. The induced
stable equivalences are of Morita type. 
The previous pairs of simple modules still correspond.
When the resulting modules correspond on the corners and are
simple, Lemma~\ref{ap:lifting:lem:proj} and the argument in
Section~\ref{ap:lifting:back} give the new pair of simple
modules for the full algebras in both directions.

For each new deletion use Proposition~\ref{ap:lifting:prop:cuts}
or Hu and Xi~\cite[Lemma~3.4, pp.~75--76]{ar14127301}. The semisimple quotients
are split and there is no semisimple direct summand. Indeed each
remaining indecomposable projective has its local endomorphism
ring with nonzero radical, and the algebras after derived changes
are symmetric without semisimple blocks. If the final stable
equivalence lifts to a derived equivalence, then by Hu and
Xi~\cite[Theorem~1.2, p.~62]{ar14127301} it lifts through the
deletions in reverse order. If all the simple modules correspond,
the normalised bimodule and its dual induce a Morita equivalence
by Hu and Xi~\cite[Proposition~3.3, p.~74]{ar14127301}.

\par
\paragraph{The integral order on $21$ vertices.}
Adjoin the covers of $C,D,W,H,U,L$ to these fifteen projectives,
in this order with indices $-5,-4,-3,-2,-1,0$.
Use the supports and parity equations in Section~\ref{sev:principal}.
The following calculation works also before the final exclusion
of the longer $P_B$ with $164,177$ added. For either ordering
of $137,138$ every pair of distinct supports among the $21$
has at most two common constituents. At each of the $29$ double intersections,
requiring equal parities on either constituent makes the equations
inconsistent, so $d=1$ on both.

Order the occurrences $(i,a)$ by vertex and then by increasing
ordinary index. Multiply the chosen basis vector in the
multiplicity space for $a$ in the projective at $i$ over the
fraction field by a unit $u_{ia}$.
This multiplies the slope, the ratio of the second coordinate to
the first after division by the minimum powers of $7$, in
$e_i\mathcal{A} e_j$ for $i<j$ with common constituents
$a<b$, by $u_{ia}u_{jb}/(u_{ib}u_{ja})$. Form the matrix whose rows are
$(i,a)-(i,b)-(j,a)+(j,b)$
in lexicographic order of $(i,j)$.
The following columns give a minor of determinant $1$, counting
from $1$.
\[
 2,3,6,7,10,13,14,17,20,22,23,24,25,28,29,31,33,34,36,37,39,41,43,46,48,52,57,60,63.
\]
Thus integer powers of units suffice to make each forward slope
$1$. The reverse slope is then $-b_a(1)/b_b(1)$ modulo $7$ by
trace duality. Use the powers of $7$ calculated in
Section~\ref{sev:principal} under \emph{Multiplication and the cover at $B$}.
By Lemma~\ref{lem:orderpair}, in a diagonal corner with
support $a_1<\cdots<a_n$ use the identity, $49e_n$ and
$7(e_i+t_i e_n)$ for $1<i<n$, where $e_i$ are the coordinate
vectors and $t_i$ represents $-b_{a_i}(1)/b_{a_n}(1)$ modulo $7$.
For one common constituent use $7$. For two use $(1,t)$
and $(0,7)$ multiplied in each coordinate by the corresponding
minimum power of $7$, with $t$ representing the slope.
Use representatives in $\{0,\ldots,6\}$.
Multiply coordinatewise on common ordinary constituents, express each
product in the integral basis of the resulting space and only then
reduce its coefficients. Of $3459$ composable products $1272$
remain nonzero. The reduced multiplication tables agree for the
two orderings. The dimension is $251$ and the Cartan determinant
is $1763$.

\paragraph{Starting modules.}
Restrict the five projectives at $D,H,U,L,C$ to the algebra on fifteen vertices. For the right action on $e_i A e$ use the products with left factor in $e_i A e$ and right factor in $e A e$, where $A$ is the reduced algebra on $21$ vertices and $e$ is the sum of the fifteen idempotents. The corresponding vertices for $F_4(2){:}2$ in the heart with nine pairs are $7,3,16,18,17$. Restrict these projectives using the multiplication table of the full algebra in Appendix~\ref{app:sevb9}, then apply $\Omega^{-5}$ to all five restrictions. Always remove projective summands when choosing representatives in the stable category. This gives the following radical layers for the Baby Monster and lengths for $F_4(2){:}2$.
\[
\begin{array}{c|c|r}
 &\text{Baby Monster layers}&\text{length for }F_4(2){:}2\\\midrule
 D&2/12/2&1\\
 H&11/13/11&28\\
 U&13/(4+11)/13&20\\
 L&12/(2+7+14)/12&42\\
 C&(2+11)/1/(2+11)&9
\end{array}
\]
In particular the first module for $F_4(2){:}2$ is simple at $8$. Compute a syzygy as the kernel of a projective cover and a cosyzygy by dualising the syzygy over the opposite algebra.

\paragraph{Mutation convention.}
An entry $(s,\mathrm{L},J)$ or $(s,\mathrm{R},J)$ means that
$\Omega^s$ is applied first, followed by mutation of the projectives
at $J$ to the left or right, respectively. For left mutation
take minimal left approximations by the fixed projectives.
The resulting summands are $P_i\to U_i$ in degrees $-1,0$
for $i\in J$. The other projectives stay in degree $0$.
For a module $M$ take the complexes of maps from these summands
to $M$. Their cohomology gives that of the derived image, with
the action of the endomorphism algebra of the tilting complex
induced by precomposition. Only degrees $0,1$ can occur. Take a projective cover of
the cohomology in degree $1$ over the new algebra. In a complex
representing the derived image lift this cover to the cycles
and take the cone of the map from the projective
placed in degree $1$. Equivalently, before the derived equivalence
use the corresponding shifted tilting summands. The map is
surjective on cohomology in degree $1$, so its cone has cohomology
only in degree $0$. Its source is perfect, hence the cone
represents the image in the stable category. Compute the action on its
cohomology in degree $0$ by precomposition. For each indecomposable
projective the rank of the action of a socle generator gives the
multiplicity of that projective, since any map nonzero on the
simple socle is a split injection. Remove these summands. For
right mutation dualise over the ground field, apply left mutation
over the opposite algebra and dualise back.

\par
\paragraph{Tenth pair.}
For the Baby Monster the sixth syzygy of the restricted cover at $D$ has layers $8/1/4$. The operation $(6,\mathrm{R},\{1,8\})$ applied to the restricted cover gives the simple at $4$ over the algebra of dimension $257$. For $F_4(2){:}2$ the module is already simple at $8$ over the algebra of dimension $422$. Deleting this pair leaves dimensions $236$ and $403$, with determinant $402$ on both sides. Denote the pair of restrictions of the two projective covers by $\rho$.

\paragraph{Eleventh pair.}
Follow the restricted cover at $H$ through the preceding operations and deletion. Its lengths are now $37$ and $28$. Use the following steps in the indicated order separately on each side.
\[
\begin{array}{c|rcl|rr}
 &s&&J&\text{algebra dimension}&\text{length}\\\midrule
\text{Baby Monster}&-2&\mathrm{L}&1,2,7,8&269&2\\
 &0&\mathrm{R}&2,11,12&307&1\\\midrule
 F_4(2){:}2&3&\mathrm{R}&12,13,14,15,20&382&4\\
 &1&\mathrm{L}&10,11,13,14,15,19,20,21,22,23,24&381&12\\
 &0&\mathrm{R}&5,9,12,13,14,15,19,21,22,24&498&1
\end{array}
\]
The Baby Monster module first has layers $12/7$, then becomes simple at $7$. The module for $F_4(2){:}2$ first has layers $11/19/10/11$, then
$(5+9)/(14+19)/14/(12+13)/22/15/21/19/20$, then becomes simple at $20$. After deletion the two dimensions are $269$ and $451$ and both Cartan determinants equal $306$. Denote the pair of restrictions of the two projective covers by $\sigma$.
The five modules followed to the corners
on $13$ vertices have the following lengths.
\[
\begin{array}{c|rrrrr}
 &U&L&C&\rho&\sigma\\ \midrule
 \text{Baby Monster}&23&44&15&16&17\\
 F_4(2){:}2&64&32&17&31&22
\end{array}
\]

\paragraph{Twelfth pair.}
Follow the restricted cover at $L$ and use the following operations.
\[
\begin{array}{c|rcl|rr}
 &s&&J&\text{algebra dimension}&\text{length}\\\midrule
\text{Baby Monster}&-5&\mathrm{L}&1,6,10,12,15&263&5\\
 &-1&\mathrm{R}&3,12&305&5\\
 &0&\mathrm{R}&1,2,3,5,6,8,9,12,14&447&1\\\midrule
 F_4(2){:}2&-1&\mathrm{R}&10,13,19,22&351&4\\
 &1&\mathrm{L}&9,12,13,14,19,24&300&4\\
 &0&\mathrm{L}&13,15,21,24&515&1
\end{array}
\]
The two intermediate Baby Monster modules have layers $(1+14)/12/8/1$ and $3/12/(1+5)/15$.
The intermediate modules for $F_4(2){:}2$ have layers $13/15/(13+22)$ and $14/15/21/24$. The last modules are the simples at $15$ and $14$ respectively. Deleting them gives algebras of dimensions $403$ and $390$, determinant $231$. The image of the restricted cover at $C$ now has lengths $37$ and $4$, and the projectives of the new pair of corresponding simples restrict to lengths $20$ and $57$.

\par
\paragraph{Thirteenth pair.}
Denote by $R$ the pair obtained by restricting the projective covers of the two corresponding simples of the twelfth step. Take its modules of lengths $20$ and $57$. The following operations suffice.
\[
\begin{array}{c|rcl|rr}
 &s&&J&\text{algebra dimension}&\text{length}\\\midrule
\text{Baby Monster}&1&\mathrm{L}&6,14&451&4\\
 &0&\mathrm{R}&1,3,8,12,14&430&7\\
 &0&\mathrm{L}&1,2,3,5,6,8,9,10,11,12,13&475&2\\
 &0&\mathrm{R}&1&489&1\\\midrule
 F_4(2){:}2&-1&\mathrm{R}&5,9,11,12,13,15,21,24&327&9\\
 &1&\mathrm{R}&10,13,15,21,24&312&4\\
 &3&\mathrm{L}&9,10,11,19,21,23,24&365&9\\
 &0&\mathrm{R}&5,12,19,24&381&6\\
 &0&\mathrm{R}&5,10,13,15,19,21&856&1
\end{array}
\]
The penultimate modules have layers $1/14$ and $13/5/19/15/21/23$. The resulting simple modules are at $14$ for the Baby Monster and $23$ for $F_4(2){:}2$. Their deletion leaves algebras of dimensions $464$ and $819$, Cartan determinant $156$. The new pair $R'$ obtained by restricting these projectives has lengths $11$ and $17$.

\paragraph{An obstruction under standard derived equivalences.}
At any of these stages write $C_0$ for the Cartan matrix on the Baby Monster side, $d=\det C_0$ and $D_0=dC_0^{-1}$. Let $X$ be a module without projective summands. Write $v$ for its column of composition multiplicities and let $h=\dim\End X$, $n=v^{\mathrm{t}}D_0v$. Suppose that a standard derived equivalence sends $X$ in the stable category to a simple module, or more generally to a module with endomorphism ring $k$ and no projective summands. Then for some integral column $z$
\[
   (v+C_0z)^{\mathrm{t}}D_0(v+C_0z)=t,\qquad t=n-d(h-1).
\]
Indeed a derived equivalence gives a unimodular change of the
projective basis preserving the Euler form on perfect complexes.
The basis of simples is dual to the projective basis, so the
induced map on module classes preserves the form given by the
inverse Cartan matrix. The induced stable equivalence is of Morita
type, so by Section~\ref{sev:start} the difference between
the dimension of the endomorphism ring and the value of this
quadratic form is unchanged. Thus the value on the image module
is $n/d-h+1$. Its inverse derived image has class
$v+C_0z$ for some integral $z$, since the stable Grothendieck
group is the quotient by the classes of projectives.

Positive definiteness and Cauchy--Schwarz give
\[
           ((D_0v)_i+dz_i)^2\le t(D_0)_{ii}.
\]
The matrices are positive definite by the original Gram
description, restriction to principal submatrices and unimodular
congruence. Thus $d>0$. For $t<0$ there is no solution. Otherwise
take $r_i=\lfloor\sqrt{t(D_0)_{ii}}\rfloor$ and enumerate the
integers in
\[
 \frac{-r_i-(D_0v)_i}{d}\le z_i\le
 \frac{r_i-(D_0v)_i}{d}.
\]
For each such column check whether
$n+d(2v^{\mathrm{t}}z+z^{\mathrm{t}}C_0z)=t$. The last two columns give the numbers
of integral columns in these bounds and of those satisfying the equality.
\[
\begin{array}{cr|rrrrr}
\text{rank}&X& n&h&t&\text{columns}&\text{solutions}\\\midrule
13&U&1422&5&198&18432&0\\
13&C&1128&4&210&41472&0\\
13&\rho&1116&4&198&18432&0\\
13&\sigma&822&3&210&41472&0\\
13&L&4209&14&231&62208&2\\
12&C&1304&6&149&118098&0\\
12&R&618&3&156&104976&1\\
11&R'&237&2&81&1152&0
\end{array}
\]
In particular $R'$ cannot itself give the next pair of corresponding simples by this procedure. This obstruction concerns the specified object at the stated rank.

The two solutions for $L$ and the one for $R$ satisfy only a
necessary condition. The actions of the algebras on the modules
give the simple images above. For the subsequent derived equivalences
see Appendices~\ref{app:sevlinks}, \ref{app:sev19} and~\ref{app:endb}.
\par\endgroup

\clearpage\section{The seventeenth and eighteenth pairs}\label{app:sevlinks}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Cone\relax\newcommand{\Cone}{\operatorname{Cone}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\newtheorem{Appsevlinkstheorem}{Theorem}
\begin{Appsevlinkstheorem}
Let $k=\overline{\mathbb{F}}_7$. Take the stable equivalence of Morita type
$\mathcal{F}R_1$ of Section~\ref{sev:start} between the
principal blocks of the Baby Monster and $F_4(2){:}2$ over $k$.
Then after the derived equivalences below, eighteen pairs of simple
modules correspond simultaneously under this equivalence. The
seventeenth is $2\leftrightarrow10$, and the eighteenth is
$12\leftrightarrow5$. The remaining symmetric algebras have
dimensions $161$ and $256$, with Cartan determinant $102$.
\end{Appsevlinkstheorem}
\begin{proof}
Use the sixteen pairs of Section~\ref{sev:principal}, starting from
the nine pairs of Appendix~\ref{app:sevb9} and applying
Appendix~\ref{app:sevbchain} for pairs $10$ to $13$.
Number the vertices in the current hearts. In the stable categories
choose representatives without projective summands. Use
$P,C,Z,W,X,B_L,L,B_M,M,MX,ML$ as in Section~\ref{sev:principal}.
Determine their counterparts for $F_4(2){:}2$ and perform the
last two changes on the two sides. At each pair, use the lifting
and restriction results of Appendix~\ref{app:lifting}.

\paragraph{Images of the restricted covers.}
On ten vertices let $P$ be the restriction of the cover for
pair $14$ and let $C$ be the image of the restricted cover
at the original $C$, denoted by $C'$ on ten vertices in
Section~\ref{sev:principal}. For $F_4(2){:}2$ apply the common
$\Omega^2$ and the subsequent mutations and shifts for pair $15$.
Delete $24$ and include its restricted cover $Z$.
Apply the common $\Omega^{-2}$ and the mutations giving the sixteenth pair, delete $11$
and include the new restricted cover $W$. The respective lengths are
\[
\begin{array}{c|rrrr}
\text{vertices}&P&C&Z&W\\\midrule
9&581&227&75&\\
8&15&236&368&27
\end{array}
\]
If an intermediate module is replaced by a syzygy for a
calculation, apply the opposite power of $\Omega$ before
restriction. Indeed derived equivalences commute with shifts
in the stable category, whereas restriction need not commute
with syzygies. For $F_4(2){:}2$, choose an injection
$f:P\to W$ such that the map
$\st(P,P)\to\st(P,W)$, $g\mapsto f\circ g$, is an isomorphism.
Indeed $\Hom(P,W)$ has dimension $3$ and $\st(P,W)$ has dimension $2$.
Among the $7^3$ linear combinations over $\mathbb{F}_7$ of a basis
of homomorphisms over that field, there is a map of rank $15$
whose composites with a basis of $\st(P,P)$ span $\st(P,W)$.
Its cokernel is $X$ of length $12$. Two such generators differ
by precomposition with an automorphism of $P$ in the stable category,
since each generates the free right module of rank~$1$ over
the stable endomorphism ring of $P$.
The generator argument on the Baby Monster side
determines which cone corresponds to this one under the given equivalence.

\paragraph{The two decompositions.}
For a morphism $f$ in the stable category write
$\Omega\Cone(f)$ for its fibre. In the following formulas the
arrows are nonzero in that category. By Section~\ref{sev:principal},
\[
 \begin{aligned}
 B_L&=\Omega\Cone(\Omega^{-1}Z\to\Omega^2C),&
 \Omega B_L&=\Omega\Cone(Z\to\Omega^3 C),\\
 B_M&=\Omega\Cone(\Omega^{-2}L\to X),&
 \Omega B_M&=\Omega\Cone(\Omega^{-1}L\to\Omega X).
 \end{aligned}
\]
The right column follows by applying $\Omega$ to both arguments
of each map.
The columns headed $\Hom$ and \emph{factoring} give the
dimension of the space of homomorphisms and of its subspace
of maps which factor through a projective module.
To compute the fibre, add a projective to the source to obtain
an epimorphism, take its kernel and remove projective summands.
The other columns give the lengths of the source, target,
fibre and its direct summands.
\[
\begin{array}{c|rr|rr|r|l}
&\text{source}&\text{target}&\Hom&\text{factoring}&
\text{fibre}&\text{summands}\\\midrule
\Omega B_L&368&113&66&65&481&228+68+185\\
\Omega B_M&508&43&32&31&876&112+551+213
\end{array}
\]
\par
In both cases take a map outside the indicated subspace.
The space of morphisms in the stable category has dimension
one, so all such maps have isomorphic fibres. Duality with
modules over the opposite algebra reverses the map and
preserves the dimension of the indicated subspace.
To split each fibre after removing projective summands, solve the commutation
equations for a basis of its endomorphisms. For linear combinations
$g$ over $\mathbb{F}_7$ and scalars $c$, form the kernel and image
of $(g-c)^\ell$ with $\ell$ the length. This exponent suffices
by Fitting's lemma. In the first fibre the image and kernel
have lengths $296,185$ for a choice with $c=0$. On the
summand of length $296$ one obtains $228,68$ with $c=2$.
In the second fibre one obtains $663,213$, then $112,551$
on the summand of length $663$, both with $c=1$.
To find the summands, possibly in a different order, it suffices to try the elements
of a basis of the endomorphism ring and all seven scalars, repeating
the splitting on each summand obtained.
The three summands in each decomposition must be indecomposable
over the algebraic closure by Krull--Schmidt and the three summands
proved for the Baby Monster. This argument is used first for $B_L$
and for $B_M$ only after determining $L$. Within each triple the
summands are pairwise nonisomorphic already on the Baby Monster
side by Section~\ref{sev:principal}. For the summands $U$
of $B_L$ use $\dim\st(U,P)$, and for those of $B_M$ use
$(\dim\st(U,U),\dim\st(U,Z))$. These dimensions distinguish
the shifted summands on the other side when the same
shifts are applied to the targets. Over the algebraic closure the endomorphism
ring modulo its radical is thus a product of three copies of the
field. Frobenius fixes each factor since the modules $P,Z$ on
this side and their syzygies are defined over $\mathbb{F}_7$, so
it preserves the distinguishing dimensions. Hence the three
coordinates of an endomorphism over $\mathbb{F}_7$ in this
product belong to $\mathbb{F}_7$. Some element of the basis
has unequal coordinates since
the basis spans after scalar extension. Its Fitting decomposition
for one of these coordinates splits the module, and the same
argument applies to any remaining pair of summands.

The summand of length $228$ in the first fibre is $\Omega L$.
Indeed its cosyzygy $L$ has length $222$ and
\[
 \dim\st(L,L)=\dim\st(\Omega L,L)=1 .
\]
The second dimension distinguishes the summand. For the Baby
Monster the summands $U$ of $B_L$ of lengths $6,19,40$ give
$\dim\st(\Omega U,U)=1,2,2$ and $\dim\st(U,P)=2,1,0$,
respectively. Write $R$ for the summand of length $19$.
For $F_4(2){:}2$ the summands $V$ of $\Omega B_L$ of lengths
$228,185,68$ give $\dim\st(V,\Omega P)=2,1,0$, respectively.
Thus the summand of length $185$ is $\Omega R$.

For the summand $V$ of length $213$ in the second fibre,
$\Omega V$ has length $44$. The Hom calculations on it give
\[
\begin{array}{c|rr}
\text{target}&\dim\Hom(\Omega V,-)&\dim\st(\Omega V,-)\\\midrule
\Omega V&5&1\\
\Omega^2 Z&50&1
\end{array}
\]
These dimensions in the stable category compare $M$ with itself
and with $Z$, since both arguments have been shifted by
$\Omega^2$. For the Baby Monster the corresponding pairs of
dimensions are $(1,1),(1,0),(3,1)$ on summands of lengths
$5,8,35$. Hence $V=\Omega M$.

\paragraph{The seventeenth pair.}
$\dim\Hom(\Omega M,X)=5$ and $\dim\st(\Omega M,X)=5-4=1$.
Take a map $\Omega M\to X$ nonzero in the stable category.
Its fibre of length $201$ is $\Omega MX$. A further syzygy is simple at $10$.
Likewise $\dim\Hom(\Omega M,L)=73$ and $\dim\st(\Omega M,L)=73-72=1$.
Take a map $\Omega M\to L$ nonzero in the stable category.
Its cone, of length $122$, represents $\Omega^2 ML$ since
$ML=\Omega^{-2}\Cone(\Omega M\to L)$.
Consequently applying $\Omega^2$ to all the modules for
$F_4(2){:}2$ makes $MX$ simple and sends $ML$ to this cone.
For the Baby Monster apply $\Omega$, then $R_{252},L_{186}$.
Use the convention for $R_m,L_m$ in Section~\ref{sev:principal},
counting from $1$ in the order
$(1,2,3,8,10,11,12,13)$. The first mutation gives length $2$
in dimension $374$, and the second gives the simple at $2$.
Delete the pair.
The algebras on seven vertices have dimensions $253,322$ and Cartan
determinant $105$. The two restrictions of the images of $ML$ have vectors
\[
 (4,5,2,4,4,5,2),\qquad(19,11,14,11,10,8,12).
\]
\par
\paragraph{The eighteenth pair.}
Use the preceding two restrictions of $ML$ with the following
changes. The first numeric column gives the power of $\Omega$
immediately before each mutation. The column headed ``integer''
specifies the fixed vertices in the same way as for the seventeenth pair.
The ordered lists of vertices are $(1,3,8,10,11,12,13)$
and $(5,9,12,13,19,21,22)$. The last two columns give the length of the
module and dimension of the algebra after the mutation.
\[
\begin{array}{c|rcr|rr}
 &\text{shift}&\text{direction}&\text{integer}&
 \ell&\dim A\\\midrule
 \text{Baby Monster}&1&R&29&2&286\\
 &0&L&62&1&275\\\midrule
 F_4(2){:}2&-1&R&94&50&349\\
 &1&L&102&18&305\\
 &0&L&63&19&315\\
 &0&R&94&17&283\\
 &0&L&66&8&489\\
 &0&R&118&6&261\\
 &0&R&63&6&220\\
 &-1&L&36&5&246\\
 &0&L&111&5&230\\
 &1&R&100&5&214\\
 &0&L&115&4&185\\
 &0&L&7&1&375
\end{array}
\]
The resulting simple modules are at $12$ and $5$. Thus these changes
give the eighteenth pair while preserving all earlier ones.
Restriction at the complement of the pair gives the dimensions
and determinant in the theorem.
\end{proof}

For Appendix~\ref{app:sev19} compute the actions on the summands
in bases of the kernel and image at each Fitting decomposition.
All the rank calculations can be performed over $\mathbb{F}_7$.
In particular, restricting homomorphisms from an injective hull
gives the subspace of maps which factor through a projective module.
\par\endgroup

\clearpage\section{The nineteenth pair for the principal blocks}\label{app:sev19}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\newtheorem{Appsev19theorem}{Theorem}
\begin{Appsev19theorem}
Let $k=\overline{\mathbb{F}}_7$. Take the stable equivalence
of Morita type between the principal blocks of the Baby Monster
and $F_4(2){:}2$ over $k$ and the eighteen pairs of simple modules
in the theorem of Appendix~\ref{app:sevlinks}. Then after the further derived equivalences below, the pair $10\leftrightarrow21$ also
corresponds under the same equivalence.
The remaining basic algebras have dimensions $366,219$ and Cartan
determinant $65$.
\end{Appsev19theorem}
\begin{proof}
On eight vertices take $\Omega C$ and the summand $R$
of Appendix~\ref{app:sevlinks}. Apply the seventeenth and
eighteenth changes to both objects, including all common shifts
before each restriction. For $F_4(2){:}2$ the summand of length
$185$ in the first fibre is $\Omega R$, so apply $\Omega$ to
it to obtain $\Omega^2 R$ before the first restriction. Write $C',R'$ for the resulting
representatives without projective summands on six vertices.
The following decompositions at six vertices group the summands by
$e(U)=\dim\operatorname{Ext}^1(U,U)$. The entries in the last three columns are the lengths of the summands, with
multiplicities.
\[
\begin{array}{cc|r|ccc}
 & &\text{length}&e=0&e=1&e=3\\\midrule
 C'&\text{Baby Monster}&45&42&&3\\
   &F_4(2){:}2&52&47&&5\\
 R'&\text{Baby Monster}&100&41&28&3,3,25\\
   &F_4(2){:}2&137&38&44&5,5,45
\end{array}
\]
As in Appendix~\ref{app:sevlinks}, take Fitting decompositions
for linear combinations of basis endomorphisms over $\mathbb{F}_7$.
For example, on the side of $F_4(2){:}2$, the summand lengths
obtained in splitting $R'$ successively are
\[
 137=87+50,\quad87=82+5,\quad50=45+5,\quad82=44+38.
\]
Continue until the stable endomorphism ring of each summand
has dimension $1$. For each $U$ compute
$e(U)=\dim\underline{\operatorname{Hom}}(\Omega U,U)$. These dimensions persist
over the algebraic closure since kernels of the Hom equations
and images of the restriction maps from injective hulls commute
with scalar extension. No projective summand appears on extension of scalars. Indeed, the socle of the split symmetric algebra annihilates a module without projective summands.
Otherwise a map from an indecomposable projective would be nonzero on its simple socle, hence injective and split. The socle of the algebra commutes with extension of the field. Thus each summand remains indecomposable, since its stable endomorphism ring remains one-dimensional, and their lengths exhaust the modules. The
stable equivalence preserves $e$, so the unique indecomposable
summand $U$ of $C'$ with $e(U)=0$ on each side gives a pair
of corresponding modules. Likewise for $R'$ there is a unique indecomposable
summand $R_0$ with $e=0$ and a unique indecomposable summand
$R_1$ with $e=1$ on each side. The equivalence takes each of these two summands
to the one with the same subscript in the stable category.

The following changes take $U$ to a simple module on each side.
The shift is the power of $\Omega$ applied before the mutation. The integers specifying fixed vertices use the previous
convention in the vertex orders $(1,3,8,10,11,13)$ and
$(9,12,13,19,21,22)$.
\[
\begin{array}{c|rcr|rr}
&\text{shift}&\text{direction}&\text{integer}&\ell&\dim A\\\midrule
\text{Baby Monster}&-2&R&36&17&321\\
&1&R&32&7&513\\
&0&L&12&1&409\\\midrule
F_4(2){:}2&-2&L&2&17&201\\
&0&L&45&5&209\\
&0&R&55&4&231\\
&0&L&16&3&238\\
&0&R&51&1&242
\end{array}
\]
\Needspace{12\baselineskip}
The resulting simples are at $10,21$. Apply Section~\ref{ap:lifting:back}
to lift this pair and delete
these two vertices. Write $D_3$ for the restriction to the remaining corner of the projective cover of the deleted simple module on each side.
The two dimension vectors are
$(4,4,2,5,4)$ and $(1,2,3,3,1)$ in the remaining vertex orders
$(1,3,8,11,13)$ and $(9,12,13,19,22)$. Their respective heads
are $11+13$ and $19$, and their socles $13$ and $12$, respectively.
To compute these, take the quotient by the radical of the
module and the submodule annihilated by the radical of the algebra.
The other
modules undergo the same changes as $U$, including the shifts
with total exponents $-1,-2$ on the respective sides before
deletion. The new restrictions $D_3$ are taken after these shifts.
\end{proof}
\par\endgroup

\clearpage\section{Nine pairs for block 2 of the Baby Monster and block 2 of the Monster}\label{app:sevm9}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\B\relax\newcommand{\B}{\mathbb{B}}\let\M\relax\newcommand{\M}{\mathbb{M}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\LL\relax\newcommand{\LL}{\mathcal{L}}\let\shom\relax\newcommand{\shom}{\underline{\Hom}}
Use a splitting $7$-modular system $(K,\mathcal{O},k)$ with $\mathcal{O}$ complete.
Let $z$ be an involution of class $2A$ in $\M$.
Write $F$ for the functor from modules of block $2$ of $\B$ to modules
of block $2$ of $\M$ given by the summand $I$ of induction through
$2.\B=\Cent_\M(z)$ in Appendix~\ref{app:bm}, and $G$ for its adjoint.
Use the notation $b_i,m_i,\chi_i$ of Appendix~\ref{app:bm} for
the ordinary irreducible characters of $\B,\M,2.\B$, respectively,
numbered as in the GAP Character Table Library~\cite{CTblLib}.
In this appendix $X,Y,U,R,Z,H$ denote the first six pairs of simple
modules. In addition to these, the functors take the following simple
modules to one another in the original module categories.
\[
\begin{array}{c|l|l}
 &\B&\M\\ \midrule
 A&(b_{42}-b_{20}+b_4)^0&(m_{49}-m_{24}+m_{15})^0\\
 \dim A &6\,616\,957\,533\,124&773\,599\,131\,167\,723\,134\,120\\
 D&(b_{63}-b_{17}+b_2-b_{27}+b_{10})^0&
 (m_{67}-m_{38}+m_{10}-m_{37}+m_{13})^0\\
 \dim D &38\,027\,148\,184\,562&21\,517\,290\,501\,081\,421\,676\,308\\
 E&(b_{77}-b_{63}+b_{17}-b_2-b_{10})^0&
 (m_{78}-m_{67}+m_{38}-m_{10}-m_{13})^0\\
 \dim E &172\,732\,164\,451\,063&92\,565\,170\,538\,101\,238\,059\,390
\end{array}
\]
Each complementary corner on fifteen projectives has Cartan determinant $586$.
For the further changes of algebra see Appendices~\ref{app:sevm13}, \ref{app:sevm17} and~\ref{app:endm}.

\paragraph{Ordinary characters and restriction to a subgroup of order $7$.}
The exact adjoint functors $F,G$ commute with duality and
give a stable equivalence of Morita type. Their normalised
bimodules send simples to indecomposable modules without
projective summands by the argument of Appendix~\ref{app:inclusion}.
For the integral lifts take the corresponding direct summands of the
permutation lattices. The decompositions of the composites lift
since maps between permutation modules lift by orbit sums, and
the two idempotents can then be applied. Denote the functors over
$K$ by $F_K,G_K$.

For $X,Y,U$ the indices of the ordinary characters are $(2,4,10)$
for the Baby Monster and $(10,15,13)$ for the Monster. These pairs,
including the ordinary characters in the reverse direction, are given
by Lemma~\ref{seven:input} and Appendix~\ref{app:bm}.
Write $R,Z,H$ for the differences obtained by subtracting the reductions
of these triples from those of $(17,20,27)$ and $(38,24,37)$ respectively.
The proof of simplicity and of the correspondences follows.
Restriction to the $7$-singular classes has rank $3$ on each block,
with the first triple giving a basis of the image. As in Appendix~\ref{app:bm}, let
$Q=\langle q\rangle$ have order $7$ in the common defect group $P$.
By the ordinary character tables these restrictions vanish outside
the $7$-section of $q$.
Use the three coordinates of the restrictions in these bases.
The kernel over $\mathbb{Q}$ is spanned by projective characters.
Since the functors preserve projectives, $F_K,G_K$ preserve the
three coordinates. In particular the restrictions at $(17,20,27)$
and $(38,24,37)$ have the same respective coordinates
\[
                   (2,1,0),\quad(1,1,1),\quad(0,1,1).
\]

\paragraph{The local simple modules.}
The lattices lifting $X,Y,U$ restrict to permutation lattices on $Q$.
For $b_2$ use the restriction to the Thompson group under
\emph{Tensor product} in Appendix~\ref{app:spinline}. That argument
uses only the two Thompson characters of degrees $248,4123$ and their
lattices. Scalars may be extended since any two lattices affording the
same ordinary character with absolutely irreducible reduction differ
only by homothety. Indeed scale one into the other so that the inclusion
is nonzero on reduction and apply Nakayama's lemma.
The symmetric square has character $1+b_3+b_5$, with $b_5$ in a
different block. The scalar summand splits by contraction since
the dimension $4371$ is a unit and the invariant form is unimodular
after scaling by simplicity of the reduction. Thus the lattice for
$b_3$ is a permutation lattice on $Q$. The components of $b_2b_3$
and of the exterior cube of $b_2$ in block $2$ have characters
$b_2+b_4$ and $b_{10}$, respectively. In the former case take the
images of the lattice under the two projections over $K$. Their
reductions are distinct simple modules. They have no common
nonzero finite quotient, so the original lattice is their direct
sum. Induction and taking summands give the same properties for
the Monster. Indeed the subgroups of order $7$ of $P$ are conjugate.
Restriction to any subgroup of order $7$ meeting all conjugates
of $P$ trivially is projective by the Mackey formula applied to
induction from $P$.

The Brauer quotients of $X,Y,U$ are simple modules $a,b,c$ of respective degrees $(10,26,64)$ or $(7497,14553,6272)$ by the sections of Appendix~\ref{app:bm} evaluated on the centraliser. On the Baby Monster side inflate to $2.\B$. As in the calculation of the local Cartan matrix in Appendix~\ref{app:spinline},
the normalisers modulo $Q$ are direct products of $C_3$ with the respective groups below. The factor $C_3$ acts by scalars on each of $a,b,c$, since each of the three modules restricts to a simple module for the centraliser. These scalars are trivial by self-duality. Write $a',b',c'$ for the other extensions to $2^2.\mathrm{L}_3(4).2^2$ or $\mathrm{He}.2$. On the Baby Monster side $b_3(Q)$ is simple of degree $19$. Indeed the symmetric square of each possible $a$ has factors of degrees $1,19,35$, one each, and the traces for $b_3,b_5$ at a generator of $Q$ are $19,35$. Symmetric and exterior powers here commute with the Brauer construction by the tensor identity and the corresponding idempotents. Hence $b,c$ are obtained in the chosen block from $a\otimes19-a$ and $\bigwedge^3 a$. The possible triples in the local Brauer table are
\[
        (21,27,32),\ (23,25,34),\ (22,28,31),\ (24,26,33).
\]
In each case the Cartan matrix has diagonal entries $2$, entries $1$ immediately above and below the diagonal and other entries zero in the order
\[
                       c,\ b',\ a,\ a',\ b,\ c'.
\]

For each of the six simple modules $u$ let $\LL_u$ denote the
indecomposable trivial source module with vertex $Q$ whose Brauer
quotient at $Q$ is the projective cover $P_u$ of $u$, by
Brou\'e~\cite[Theorem~3.2 and (3.5), pp.~405--407]{Broue85}. Use the same symbol
for its unique lift as a trivial source lattice. Its singular section in the coordinates of $X,Y,U$ is
the Cartan column of $P_u$ with entries for the two extensions added, by the
permutation trace formula. In particular the sections of $\LL_{c'},\LL_{b'}$
are $(0,1,2),(1,2,1)$. Addition of indices below denotes addition of ordinary characters.

\paragraph{Images of the six modules.}
The functors pair the six trivial source modules with vertex
$Q$ in the stable category. Indeed induction takes the permutation
module on cosets of $Q$ to the corresponding permutation module.
For restriction apply the Mackey formula and conjugacy of
the subgroups of order $7$ in $2.\B$. Thus all nonprojective
indecomposable summands are trivial source modules with vertex
conjugate to $Q$, and there is just one by stable equivalence.
For any module $V$, Lemma~\ref{lem:linehom} gives
\[
 \shom(\LL_u,V)\simeq\Hom_{\Norm(Q)/Q}(P_u,V(Q)).
\]
In particular maps to $X,Y,U$ distinguish $\LL_a,\LL_b,\LL_c$
among all such modules. For distinct $u,v\in\{a,b,c\}$ the Cartan
matrix on the Baby Monster side gives $\shom(\LL_u,\LL_v)=0$.
Thus the same vanishing holds for the corresponding modules
on the Monster side. The edges of the Brauer tree of the
corresponding block of $\mathrm{He}.2$ form a path in the order
$(23,29,24,25,28,22)$ by its decomposition matrix. The degrees
and these zero entries force $(a,b,c)=(24,28,23)$ up to tensoring
all three with the nontrivial linear character of order $2$.
For $u=a',b',c'$ the vectors
$(\dim\shom(\LL_u,\LL_v))_{v=a,b,c}$ are the corresponding Cartan
entries. They are distinct and nonzero, so also determine the
block and the character of $C_3$. All six modules are self-dual
by the local Brauer tables and the Brauer correspondence for
trivial source modules.

Let $\Lambda$ be a lattice whose restriction to $Q$ is a permutation lattice. If $\Lambda(Q)$ has $P_u^{\oplus n}$ as a direct summand, then $\Lambda$ has $\LL_u^{\oplus n}$ as a direct summand. Indeed maps out of the coset lattice lift by reciprocity since fixed points on a permutation basis surject onto the Brauer quotient. The dual argument works in the other direction by the perfect pairing of dual Brauer quotients. On the required summands the inclusion and retraction can thus be lifted. Their composite is invertible on each multiplicity space modulo the radical since the endomorphism ring of $\LL_u$ is local and its identity is nonzero at $Q$.

\paragraph{Tensor products on the Baby Monster side.}
Write $V=P/Q$. The normalisers of $V$ in $2^2.\mathrm{L}_3(4).2^2$ and $\mathrm{He}.2$ are
\[
               (7{:}6)\times D_8,\qquad(7{:}6)\times \mathrm{L}_3(2).
\]
Indeed these are the stabilisers of $Q$ in $\Norm_{2.\B}(P),\Norm_\M(P)$
of Appendix~\ref{app:bm}, modulo $Q$ and the central factor of order
$3$. With $E,E_0$ as in that appendix, the stabiliser in $E$ of the subspace $Q$ has order $18$
and lies in $E_0$, since it is generated by the scalar group of
order $6$ and the stabiliser of a nonzero vector of $Q$.
The corresponding simple modules for the second factors afford a
linear character and the Steinberg character of $\mathrm{PSL}_2(7)$,
respectively. The Green correspondents of $a,b,c$, after removing
the corresponding matrix algebra, have Jordan blocks of lengths
$3,5,1$, respectively, on $V$. Indeed restrict to the subgroups
of index $2$ and use Appendix~\ref{app:bm}. For $7{:}6$ the
nonprojective indecomposables have lengths $1\le l\le6$ and
heads with characters of $C_6$ of exponents $j$ modulo $6$,
taking the action on $V$ as generator. Self-duality amounts to
$2j+l-1=0$ modulo $6$. For each odd length $1,3,5$ there are
two possible heads, and for even length there are none. Green
correspondence commutes with duality. Hence the six self-dual
nonprojective indecomposables in the normaliser block are the
correspondents of the six self-dual simples.

In restricting a tensor product with one factor in the block
of cyclic defect, one may use just its Green correspondent
modulo projectives after projection to the normaliser block.
Indeed the other summands are projective or relatively projective
for subgroups of the normaliser which are conjugate in the local
group to $V$ but distinct from $V$. Tensoring preserves this
property. Since $V$ is normal in its normaliser, such summands
in the normaliser block are projective by relative
$V$-projectivity and the Mackey formula.

Omitting projective summands on $V$, write $J_l$ for a Jordan block of length $l$. Use the identities
\[
\begin{aligned}
 \operatorname{Sym}^2J_3&=J_1+J_5,&
 \operatorname{Sym}^3J_3&=J_3,\\
 J_3\otimes J_3&=J_1+J_3+J_5,&
 J_3\otimes J_5&=J_3+J_5,&
 J_5\otimes J_5&=J_1+J_3 .
\end{aligned}
\]
For example these equalities follow by taking the second differences of the ranks of powers of $v-1$, for a generator $v$ of $V$, on the monomial or tensor bases. For self-dual factors the indicated summands are individually self-dual since their lengths are distinct. The Green correspondent of the module of dimension $19$ has length $5$ with trivial action of $D_8$ by the symmetric square and removal of the scalar. Thus in the chosen block $\operatorname{Sym}^3a,19\otimes b,19\otimes c$ have at most $1,2,1$ nonprojective simple summands respectively, and all other summands are projective. In the order $(a,b,c,a',b',c')$ the respective composition vectors in the chosen block are
\[
      (3,0,0,1,1,0),\quad(1,2,1,1,0,1),\quad(0,2,4,0,2,2).
\]
Subtracting nonnegative combinations of Cartan columns subject to these bounds gives uniquely
\[
             a+P_a,\qquad a+c+P_b,\qquad b+2P_c+P_{c'} .
\]
The projections of $\operatorname{Sym}^3 b_2$, $b_3 b_4$ and $b_3 b_{10}$ to block~$2$ have characters
\[
       2(2)+17,\qquad 2+4+10+20,\qquad4+2(10)+20+2(27)+42 .
\]
An indecomposable projective summand $P_u$ of the Brauer quotient gives
$\LL_u$ as a summand of the lattice. Taking subcharacters with
the required sections, in the third case using that $\LL_c$ occurs
twice, gives
\[
   \LL_a^\B=2+17,\quad\LL_b^\B=4+20,\quad
   \LL_c^\B=10+27,\quad\LL_{c'}^\B=20+42 .
\]
Finally $19\otimes P_a=P_a+P_b+P_{b'}$ in the chosen block, since the multiplicity of $P_v$ is $[19\otimes v:a]$. The projection of $b_3(b_2+b_{17})$ after subtraction of $\LL_a,\LL_b$ is $17+27+63$. Only the whole sum has section $(1,2,1)$, so
\[
                         \LL_{b'}^\B=17+27+63.
\]

\paragraph{One additional composition factor.}
Let $V$ be a module for block $2$ of the Monster without projective summands.
Suppose that all its composition factors are among the simple modules
already paired, except for one simple module $J$ of multiplicity $1$.
Then $G(V)$ has no projective summand. For any simple module $S$ already paired, every
map $G(V)\to G(S)$ through a projective is zero by adjunction, since a
nonzero map $V\to S$ through a projective would split its cover from $V$.
This excludes projective summands with head $G(S)$ for any such $S$.
For an indecomposable projective summand $P$ with any other head,
write $V_0\subset V_1\subseteq V$ for the step with quotient $J$.
The inclusion $P\to G(V)$ lands in $G(V_1)$ since all composition
factors of $G(V/V_1)$ are of the form $G(S)$ for such $S$.
The projection to $P$ kills $G(V_0)$ by symmetry and
the same support argument. Hence $P$ splits from $G(J)$, impossible.

Here are the required multiplicities in the Monster. Use the order
\[
           10,13,15,105,106,24,37,38,49,67,78,93,111,91,115.
\]
As projective characters take the projections of $m_i m_j$ with $m_i$ of defect $0$ and $2\le j\le24$. For each initial segment of length $h=5,\ldots,15$ the rank of those vanishing at all $h$ positions is $24-h$. These ranks can be computed by deleting the product vectors with a positive entry in the segment and reducing the remaining rows over $\mathbb{Q}$. For each step after the fifth, products with zero entries on the preceding segment and entry $1$ at the next position have respective indices
\[
 (65,2),(117,2),(73,3),(134,2),(51,4),
 (109,2),(51,3),(39,4),(88,2),(39,3).
\]
The rank bounds the number of distinct constituents in each segment by $h$, by nonnegativity in the projective basis. The restrictions of $m_{105},m_{106}$ to regular classes are distinct conjugates. The product at $(65,4)$ has entries $(1,1,3,0,0)$ at the first five positions, excluding the first three simples from these conjugates. A single new constituent would be self-dual and would occur with equal multiplicity in the two conjugate characters, which have distinct reductions. Thus precisely two new constituents occur, dual to each other. Their multiplicities have the form $(s,t),(t,s)$ with $s\ne t$. If the product at $(16,10)$ contains the two projective covers
with multiplicities $d,e$, its entries $1,1$ give $sd+te=td+se=1$.
Thus $d=e$ and $s+t=1$. This proves simplicity. The same product vanishes at the other thirteen positions, excluding both nonreal simples there. By the unit entries each subsequent ordinary character introduces one new simple with multiplicity $1$.

\paragraph{Tensor products on the Monster side.}
A lattice of character $m_2$ restricts to $2.\B$ with constituents
$1,b_2,b_3,\chi_{185}$ with distinct simple reductions. Thus it
splits on restriction. The last summand restricts to a permutation
lattice on $Q$ since $s_{185}$ is obtained by the summand of
restriction on $m_{10}$ in Appendix~\ref{app:bm}. This uses
uniqueness up to homothety of a lattice with absolutely irreducible
reduction. Thus the lattice for $m_2$ restricts to a permutation
lattice on $Q$ and its Brauer quotient has dimension
$1+10+19+20=50$. On restriction to the centraliser in $2.\B$
it contains $b_2(Q)$, so $\mathrm{He}$ acts nontrivially.
Thus it is simple, since all smaller simple modules for
$\mathrm{He}.2$ have dimension $1$ and $\mathrm{He}$, being
perfect, cannot have a nontrivial image in a group of upper
unitriangular matrices. To see that $C_3$ acts trivially, the argument requires
self-duality only on restriction to $2.\B$. Indeed the four constituents there
are real-valued and their reductions are simple. Hence the
restriction of the Brauer quotient to $\Norm_{2.\B}(Q)/Q$ is
self-dual. This subgroup contains the central factor $C_3$ of
$\Norm_\M(Q)/Q$. To see this, write $2.\B=\Cent_\M(z)$. A representative
of an element of that factor conjugates $z$ into $zQ$, whose
only involution is $z$ since $z$ centralises $Q$. Thus the scalar
action of $C_3$ on the Brauer quotient is trivial.

Count the nonprojective summands of its local tensor products. Use the \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/matrep/Hed2G1-f7r50B0}{ATLAS matrices in dimension $50$} and the \href{https://brauer.maths.qmul.ac.uk/Atlas/spor/He/words/Hed2G1-max11W1}{generators $x,y$ for subgroup $11$}. The other extension is obtained by the outer sign. Take $v=(xyxy^2)^4$, $h=(xy^2)^7$. In the group of order $7056$ generated by $x,y$, $v$ generates the normal $7$-subgroup, $h$ has order $6$ and $h^{-1}vh=v^3$. The centraliser of $h$ has order $1008$, so its conjugacy class has size $7$. Since the action of $h$ on $V$ already gives seven conjugates in $7{:}6$, its component in the centreless group $\mathrm{L}_3(2)$ is trivial. For right modules and $w=v-1$ the ranks of $w^i$, $0\le i\le7$, are
\[
                       50,40,31,22,16,10,5,0 .
\]
On $\ker w^l/(\ker w^{l-1}+(\ker w^{l+1})w)$ for $l=1,3,5$, the respective dimensions are $1,3,1$ and the scalars of $h$ are $3^3,3^2,3$ for the indicated matrices. The middle quotient is a simple module of dimension $3$ for $\mathrm{L}_3(2)$. Indeed enumerate products starting at the identity and multiplying on the right by $x,y$ until closed. The elements commuting with $h$ have noncommuting actions on this quotient. Since $\mathrm{L}_3(2)$ is perfect and its only simple dimensions at most $3$ are $1$ and $3$, the assertion follows. Changing the extension multiplies the three scalars by $-1$.

After tensoring each of these three $\mathrm{L}_3(2)$-modules with the Steinberg module, the latter occurs once in each product, by the Brauer table of $\mathrm{L}_3(2)$. Indeed projection to the Steinberg block commutes with the kernels, images and quotients above as the idempotent of this block commutes with $v,h$. Removing the Steinberg factor leaves one Jordan block of each length $1,3,5$. The exponents $j=3,2,1$ at lengths $1,3,5$ satisfy $2j+l-1=0\bmod 6$, also after adding $3$ to all three. The resulting indecomposable modules for $7{:}6$ are therefore self-dual. Tensor each of these three modules separately with the
Green correspondents of $c,a,b$, omitting the Steinberg factor.
In each of the nine products the nonprojective indecomposable
summands have distinct lengths by the Jordan block formulas.
Hence each is self-dual and corresponds to a simple module.
Adding the numbers of nonprojective summands for the three
products with each of $c,a,b$ gives $3,6,5$, respectively. For the Brauer character of index $3$ and degree $50$, the composition vectors of the products with the characters of indices $(23,24,28)$, in the order $(22,23,24,25,28,29)$, are
\[
              (1,3,1,1,3,1),\quad(1,1,3,1,4,0),\quad(2,3,4,3,6,2).
\]
Subtracting Cartan columns to leave nonnegative vectors of the indicated sums gives unique projective parts
\[
       P_{23}+P_{28},\qquad P_{28},\qquad P_{23}+P_{24}+2P_{28}.
\]
Twisting either factor interchanges the two extensions of each degree in the result.

\paragraph{The three differences.}
The projections of $m_2m_j$ for $j=10,13,15$ have respective characters
\[
\begin{aligned}
 &3(10)+13+3(15)+24,\\
 &10+2(13)+2(15)+24+37,\\
 &3(10)+2(13)+4(15)+2(24)+37+38.
\end{aligned}
\]
The first contains either $\LL_b$ or $\LL_{b'}$ by the local calculation. The section $(1,2,1)$ allows only $10+13+2(15)$ and $15+24$. The first is impossible since its image under $G_K$ must contain the corresponding Baby Monster character, $4+20$ or $17+27+63$. For $15+24$, the reduction $m_{24}^0$ has a single new constituent of multiplicity $1$, so the preceding argument excludes a projective summand in the image. The integral image is the unique trivial source lift since the functor is a summand of restriction. It contains $4$ and therefore equals $4+20$. This proves $G_K(m_{24})=b_{20}$ and selects $\LL_b$. In particular the Brauer character of degree $50$ has index $3$, independently of the simultaneous twist of $a,b,c$.

The next two products therefore contain $\LL_c,\LL_a$, respectively. Their sections allow only $2(13)+15$ or $13+37$, and $3(10)+15$ or $10+38$, respectively. As before, the alternatives supported on the first three ordinary characters are impossible. This gives
\[
     \LL_a^\M=10+38,\qquad\LL_b^\M=15+24,\qquad\LL_c^\M=13+37 .
\]
In the order $24,37,38$ apply the same argument with one additional composition factor, proving simplicity at each step before proceeding. This gives $G_K(m_{37})=b_{27}$ and $G_K(m_{38})=b_{17}$.

Here are the details of the simplicity argument. For each pair of
ordinary characters the corresponding module of vertex $Q$ has
the first simple module $C$ as a quotient and a submodule, by
Lemma~\ref{lem:linehom} and duality. They contribute two occurrences
since the module is indecomposable and nonsimple. Subtracting the
two copies of $C$ shows on each side that the difference in question
is effective. For the Baby Monster, at $Z,H,R$ respectively the
ranks of the projective characters pairing to zero with the differences
are at least $22,22,23$, and in each case a self-dual projective
pairs to $1$. The projectives are specified at the end of this
appendix. Thus at most two distinct constituents occur. A pair of
distinct dual modules would have equal multiplicities and even
pairing, so all factors are self-dual. For $H,R$ each earlier simple
pairs positively with some projective pairing to zero with the
difference. For $Z$ the same applies except at $Y$. Here the
projection of $(b_7+b_9+b_{90}+b_{91})b_3$ has entries $3,2$
at $20,4$, so the multiplicity of $Y$ in $b_{20}^0$ is at most $1$.

Let $J$ be the unique new Monster simple in the reduction of the current ordinary character $v$. It is self-dual by uniqueness. In the coefficient matrix of the projective bimodule summand of $FG$ the rows and columns for the earlier simple modules are zero, since the functors are reciprocal on them and the composite is self-adjoint. Hence
\[
                 \dim\End G(J)=\langle G_K(v),G_K(v)\rangle=1.
\]
Indeed write $a_{ij}$ for the multiplicity in this summand of the
tensor product over $k$ of the $i$th projective cover and the dual
of the $j$th. Both sides are $1+a_{JJ}$ by adjunction, since $J$
occurs once in $v^0$. For the ordinary scalar product use Brauer
reciprocity on the two projective characters. All factors of $G(J)$
are self-dual, since they occur in $G(v^0)$ and the calculation accounts
for the corresponding Baby Monster character by the effective
difference and earlier simples. As $G(J)$ is self-dual, a proper
simple quotient would give a nonzero non-invertible endomorphism.
Thus $G(J)$ is simple. Stable equivalence and absence of projective
summands on images of simples give the reverse correspondence.
Exclusion of earlier factors in the Baby Monster difference now
proves that the two differences are precisely the new simples.
The three modules of vertex $Q$ at $a,b,c$ consequently have layers
\[
                       X/R/X,\qquad Y/Z/Y,\qquad U/H/U .
\]
The reverse ordinary correspondences follow by cancellation or by adjunction and the vanishing of the projective correction on the paired factors.

\paragraph{The two further characters.}
In $50\otimes P_b$ the multiplicities of the projective covers in the order $(a,b,c,a',b',c')$ are $(4,6,3,0,2,1)$ by adjunction. This is independent of the simultaneous twist.
From the projection of $m_2(m_{15}+m_{24})$ subtract four $\LL_a$, six
$\LL_b$ and three $\LL_c$. This leaves
\[
                         24+2(37)+2(38)+49+2(67).
\]
Its unique subcharacter of section $(0,1,2)$ is $24+49$. What remains
contains two copies of $\LL_{b'}$. Among the characters $37,38,67$ of respective
sections $(0,1,1),(2,1,0),(-1,0,0)$ the section $(1,2,1)$ forces each
multiplicity $1$. Thus
\[
          \LL_{c'}^\M=24+49,\qquad \LL_{b'}^\M=37+38+67.
\]

In the Monster block $m_{49},m_{67}$ each introduce one new simple by the calculation above.
Apply the preceding argument first to $\LL_{c'}^\M$, and after determining the image of its
new simple apply it to $\LL_{b'}^\M$. In the respective steps it gives
$G_K(m_{49})=b_{42}$ and $G_K(m_{67})=b_{63}$ by cancellation of the
ordinary characters whose images are already known. The integral conclusion uses uniqueness of
the $p$-permutation lift of a trivial source module.

\paragraph{Simplicity at each step.}
The differences defining $A,D$ on the Baby Monster side are
effective Brauer characters, independently of the new correspondences.
For $A$ take a map $\LL_{c'}\to\LL_b$ nonzero in the stable
category. It lands in the radical since
$\shom(\LL_{c'},Y)=0$ by Lemma~\ref{lem:linehom} and a nonzero
map onto $Y$ through a projective would split its cover from
$\LL_{c'}$. Its projection to $Z$ is nonzero by the same vanishing
at the socle $Y$. Thus $Z$ occurs at least twice in $\LL_{c'}$
by self-duality and indecomposability. One occurrence comes from
$20$, so another is in $42$. For $D$ use maps
$\LL_{b'}\to\LL_a,\LL_c$ nonzero in the stable category.
They force two occurrences each of $R,H$, hence both occur in $63$.

For each effective difference, construct $22$ independent
projectives pairing to zero with it. Positivity in the indecomposable basis
bounds the number of distinct constituents by $2$. The self-dual
projectives $42+73$ and the block projection of
$(b_7+b_9+b_{90}+b_{91})b_3$ pair respectively to $1$ and $3$ with
these differences. A nonself-dual pair would exhaust the constituents of the
self-dual character, with equal multiplicities and even pairing. All factors
are therefore self-dual. For each earlier simple in the
correspondence there is also a projective pairing positively
with that simple and to zero with
the difference. Thus none of these earlier simple modules occurs in the difference.

At each step let $v$ denote the Monster ordinary character
and $J$ its unique new factor on reduction. As in the argument
for $Z,H,R$, adjunction gives
\[
  \dim\End G(J)=\langle G_K(v),G_K(v)\rangle=1.
\]
Indeed $J$ occurs once and all other factors are already paired
in both directions. The module $J$ is self-dual since $v$ is
real-valued. All factors of $G(J)$ are self-dual by the preceding
paragraph, so again $G(J)$ is simple and $F$ sends it to $J$.
Excluding the earlier simples from the effective difference gives
the stated new pair, first at $A$ and then at $D$.

\paragraph{Four covers at the eighth step.}
The new modules with vertex $Q$ have filtrations with head, semisimple middle, and socle
\[
        Z/(Y\oplus A)/Z,\qquad
        (R\oplus H)/(X\oplus U\oplus D)/(R\oplus H).
\]
The head and socle maps above and the multiplicities give the two ends. Indeed a self-dual constituent of multiplicity $1$ in the head would also occur in the socle and split off. Two copies of a repeated constituent in the head would likewise force a splitting since it occurs in the socle. The middle is self-dual with distinct self-dual factors, hence semisimple by the same argument.
The projective covers for the Baby Monster for $H,Z,A,D$ are respectively
\[
   27+63+77,\qquad20+42+73+88,\qquad42+73,\qquad63+77+118+121.
\]
For $A$ the indecomposable projective of character $42+73$, obtained below, pairs to $1$.
For the others, intersect the coordinate bounds
$P(S)_j\le\lfloor T_j/\langle T,S\rangle\rfloor$ from genuine projectives
$T$ pairing positively with $S$. The three resulting upper bounds are the stated
vectors. Vanishing on all singular classes forces equality in each case, using also
that $Z$ occurs in both $20$ and $42$.

For the Monster, project $m_{16}^2$ to block $8$, multiply by $m_2$ and
project to block $2$. Denote the result by $T_0$. It is projective by defect $0$ of $m_{16}$.
The cover of $R$ has character $38+67+93+111$. For each projected product $T$ of the characters $m_i,m_j$ used above with $m_i$ of defect $0$ and $\langle T,R\rangle>0$, divide the coordinates of $T$ by $\langle T,R\rangle$ and round down. The coordinatewise minimum is $38+67+93+2(111)$. The only subcharacter containing $38$ and vanishing on the singular classes is $38+67+93+111$. Remove the twelve copies of this cover from $T_0$. Division of
the remaining coordinates by its pairing $11$ with $H$ and rounding
down gives $37+67+78$, forcing this cover by vanishing on the singular classes.
After subtracting its eleven copies, the remaining pairing $4$ with $Z$
leaves just the following two candidates for the cover of $Z$, which must contain both $24$ and $49$.
\[
 24+49+93+133,\qquad 24+49+2(93)+111+2(133)+142.
\]

\paragraph{The ninth pair from a projective cover.}
The Monster projective $P_H$ with character $37+67+78$ has precisely one
composition factor outside the eight simple modules already in the correspondence, with multiplicity $1$.
Indeed $m_{37}^0,m_{67}^0$ are already accounted for, and $m_{78}^0$
has just one new constituent of multiplicity $1$. As before, neither
nonreal simple occurs. The projection
argument for a single new constituent applies again, with the following change.
By adjunction the only indecomposable summand of $G(P_H)$ with
head among the eight corresponding Baby Monster simples is one copy
of the Baby Monster cover $P_H$. By the same inclusion and projection
argument, a summand with any other head would split off the image
of the unique additional composition factor. Hence
$G(P_H)$ is exactly the Baby Monster cover $P_H$. Projectives have unique integral
lifts. Cancelling the two earlier ordinary pairs from the two covers gives
\[
                         G_K(m_{78})=b_{77}.
\]

The Brauer character $b_{77}^0$ contains $U,H,D$, once each, by their three established
projective columns. Consequently $v=b_{77}^0-U-H-D$ is effective.
It pairs to $1$ with the known self-dual indecomposable projective
$P$ of character $77+85+100+121$. There are $21$ independent self-dual
projective characters orthogonal to $v$. The last
one is the projection of $(b_{84}+b_{111})b_2$, where $84+111$ is a projective character of the principal block of the Baby Monster. On the span of the
restrictions of ordinary characters to regular classes the
$(-1)$-eigenspace of duality has dimension $2$. Thus the $24$
simple modules form $22$ orbits under duality, and the space of
projective characters fixed by duality has dimension $22$. In
its basis of orbit sums of indecomposable projective characters,
each of the $21$ characters has nonnegative
coefficients. Each orbit occurring in $v$ imposes an independent zero
coordinate on all $21$ projective characters. Thus at most
one orbit occurs. Since the pairing with $P$ is $1$, this
orbit consists of the self-dual head of $P$, with multiplicity
$1$. Thus $v=E_\B$ is simple and distinct from the eight
earlier simple modules by their zero pairings with $P$.

\enlargethispage{3pt}
Now all factors of $G(m_{78}^0)$ are self-dual. The same endomorphism
argument shows that $G$ sends the unique new simple in
$m_{78}^0$ to $E_\B$. Removing the earlier factors $U,H,D$ gives
exactly the stated Monster character. In particular all factors of the two projective covers at $H$ belong to the nine corresponding pairs. Applying the
inverse functor also recovers $P_H$ exactly, since the correction
bimodule vanishes on all those factors.

\paragraph{The image of the new simple module in $m_{93}^0$.}
The next Monster character in this ordering is $m_{93}$, with exactly one new simple
$J'$ occurring once. All its other factors are known, since
neither of the two nonreal
constituents occurs. If $G(J')$ were simple, the corresponding column for the projective bimodule summand would also
vanish. Thus $G_K(m_{93})$ would have ordinary norm $1$. In the order
$(X,Y,U)$ its singular section is $(0,-1,-1)$, which $G_K$ preserves.
The only possible Baby Monster character is $b_{161}$. However $b_{161}^0$ contains
the two distinct heads of $161+167$ and $103+161+166$. Neither occurs
among the nine corresponding simple modules, since both columns vanish
at the nine ordinary characters used to distinguish these modules. This contradicts the occurrence
of just one additional composition factor. The obstruction concerns
this particular simple in the original module categories.

\paragraph{Projective characters and determinants.}
Here are the projective characters used for the Baby Monster. The principal component of $b_{19}b_3$ is $84+111$, with values $-65,65$ of its two constituents on elements of order $7$. In block $2$ the projections of products at
\[
              (48,2),\quad(35,2),\quad(19,4),\quad(19,3)
\]
give, respectively,
\[
              42+73,\quad161+167,\quad100+121+134,\quad55+103+106 .
\]
Induction of characters $12,9$ of $2^{1+22}.\mathrm{Co}_2$ gives
$134+167+176$ and $103+161+166$ after projection. The inducing
characters $12,9$ and the first factors of the products have defect $0$.
Each of the six projected characters has no proper nonzero subcharacter
vanishing on the singular classes. Projection of the permutation character
on the cosets of $2^{2+10+20}.(M_{22}.2\times \mathfrak{S}_3)$ gives $2v$
for $v=77+85+100+121$. This is projective since the trace on the
unique class of elements of order $7$ is $0$. Indeed the trace is
the dimension of the Brauer quotient there, and any nonprojective
indecomposable trivial source module would have a nonzero Brauer
quotient at some subgroup of order $7$. The only subcharacters
vanishing on the singular classes are $0,v,2v$. An indecomposable
projective character is primitive since it pairs to $1$ with an
integral combination of ordinary characters whose reduction is
the character of its simple head, by Appendix~\ref{app:ordinary}.
Thus $2v$ is decomposable and $v$ is indecomposable projective.

For the ranks at $Z,H,R$ and the bound at $U$ use the block-$2$ projections of $b_i b_j$ for $b_i$ of defect $0$ and $1\le j\le25$, and of $(b_7+b_9+b_{90}+b_{91})b_j$ for $2\le j\le15$. The projective character $b_7+b_9+b_{90}+b_{91}$ in block~$4$ is the same in the two matrices satisfying the bound on the dimension of the centre in Appendix~\ref{app:conway}. Include the projected inductions of the following characters of defect $0$, using the class fusions in CTblLib~\cite{CTblLib}.
\[
\begin{array}{c|l}
 [2^{30}].\mathrm{L}_5(2)&7\\
 2^{9+16}.\mathrm{Sp}_8(2)&2,7,27\\
 2.{}^2E_6(2).2&37,57,215\\
 2^{1+22}.\mathrm{Co}_2&66
\end{array}
\]
For $U$ use also $b_7b_{10}$. Indeed $b_7$ is the projection to
block $4$ of the induction of the second linear character of
$2.{}^2E_6(2).2$. This character has order prime to $7$, so its
induction is a direct summand of a permutation lattice. Also
$b_{10}$ is the character of a trivial source lattice. To see this,
follow $b_{10}^0$ under $I,X,Y$ in Lemma~\ref{seven:input} to
the trivial Thompson module and use the inverse functors, which
preserve direct summands of permutation modules. The projection
of the product to block $2$ is
\[
               10+3(27)+3(63)+5(77)+85+3(100)+118+3(121)+134 .
\]
This is the character of a direct summand of a permutation lattice. Since its trace is $0$ on elements of order $7$, it is projective by the same Brauer quotient argument. Dividing the projective columns by their positive entries at $10$, rounding down and taking the minimum in each coordinate gives the bound $10+27+77+100+118$. The only subcharacter containing $10,27$ and vanishing on the singular classes is $10+27+77+100$, giving the eighth column.

For $A,D,E$ and the covers of $H,Z,D$, include these eight columns and the principal column multiplied by $b_2$, and the products of each of the eight with $b_j$, $2\le j\le7$, projecting to block $2$. In taking ranks at a difference keep just the vectors pairing to zero and, for $E$, just those fixed by duality. In each case ordinary scalar products with the indicated differences give the pairings, since the projectives vanish on singular classes. For the cover bounds take the minimum in each coordinate after division and rounding down as above.

\Needspace{14\baselineskip}
Finally form the Gram matrix on the first nine simple characters
using the ordinary scalar product summed over regular classes only.
This gives the corresponding submatrix of the inverse Cartan matrix,
since the indecomposable projective characters are dual to the simple
characters. To compute the full determinant, take the matrix $S$
of restrictions to singular classes in the three coordinates above,
placing the three basis characters first. In either block
$S=\left(\begin{smallmatrix}I_3\\T\end{smallmatrix}\right)$
with $T$ integral. The columns of
$\left(\begin{smallmatrix}-T^{\mathrm{t}}\\I_{24}\end{smallmatrix}\right)$
form an integral basis of the lattice of projective characters by
Appendix~\ref{app:ordinary}. Their Gram determinant is
$\det(I_3+T^{\mathrm{t}}T)=49^2$. Jacobi's formula for complementary
minors gives successive complementary determinants $1049,890,815,586$
after six through nine pairs in the order $X,Y,U,R,Z,H,A,D,E$.
In the order of \S\ref{sev:second} the determinant after six pairs
is $1170$. The two blocks are split symmetric of positive defect
and the nine simple correspondences hold in both directions. Thus
by Hu and Xi~\cite[Lemma~3.4, pp.~75--76]{ar14127301}, applied to
the opposite algebras, there is a stable equivalence of Morita type
between the complementary corners, each with fifteen indecomposable
projectives up to isomorphism.
\par\endgroup

\clearpage\section{\texorpdfstring{The cover at $91$ and the thirteenth pair}{The cover at 91 and the thirteenth pair}}\label{app:sevm13}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\M\relax\newcommand{\M}{\mathbb{M}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
Use the stable equivalence from the second block of $\M$ through the faithful
spin block and Thompson to the principal block of $F_4(2){:}2$.
First determine the images of $X,Y,U,H,\mathcal{L}_a,\mathcal{L}_b$
in the basic algebra of dimension $502$. Lift successive changes
of tilting complex from the idempotent subalgebras. In the resulting
heart the normalised bimodule sends the following modules to simple
modules, and its adjoint sends those simples back to the
corresponding modules.
\[
                 X,Y,U,H,Z,A,R,D,F,J,K,L,S_{115},
        \qquad L=91^0-F.
\]
The remaining algebra for $F_4(2){:}2$ has dimension $96$ and Cartan determinant
$182$. The symbol $S_{115}$ denotes the unique new simple in $m_{115}^0$.
Here $F=(m_{78}-m_{67}+m_{38}-m_{10}-m_{13})^0$ is the Monster
simple denoted by $E$ in Appendix~\ref{app:sevm9}, where the other block was the second block of the Baby Monster.
The claim is that the shorter candidate for the cover at $L$ is the actual
cover. No assumption is made about the occurrence of the nonreal pair at $139$.

\paragraph{Restrictions of projective covers.}
Work with split basic symmetric algebras. When removing a corresponding pair of simple modules, restrict the projective cover on each side to the remaining vertices. The restriction argument in Appendix~\ref{app:sevbchain}
gives the following rules. The two restricted
covers correspond under the induced stable equivalence of Morita type.
Neither restriction has a projective summand, by
Lemma~\ref{ap:lifting:lem:proj}. By Section~\ref{ap:lifting:cuts}
corresponding modules without projective summands continue to
correspond on restriction. For an intervening
derived equivalence take the representative of the image in the
stable category with no projective direct summands. These rules also
apply when several pairs are removed together. In particular it is possible to follow the covers of
$U,Z,D$ from their respective deletions, taking the projective for $F_4(2){:}2$ at $1$
immediately before the first four deletions and those at $7,3$ immediately before the
restrictions for the pairs containing $Z,D$. Denote their current restrictions on the Monster
side by $M_U,M_Z,M_D$.

\paragraph{The first nine correspondences.}
The following computation treats the side of $F_4(2){:}2$ for
both second blocks in \S\ref{sev:second}. The group of
order $7$ is $Q$ as in Appendix~\ref{app:sevm9}.
By that appendix $I$ takes the nine simple modules of the
second block of the Baby Monster to their counterparts for the Monster.
It also takes the six trivial source modules of vertex $Q$ to their
counterparts up to projective summands.
Thus the same computation applies to
$\mathcal{F} YX$ and $\mathcal{F} YXI$. The context distinguishes
the functors $X,Y$ from the simple modules.
Use $A,D,F$ as in \S\ref{sev:second}, in particular
$F$ for the simple also denoted by $E$ in
Appendix~\ref{app:sevm9}.

By Lemma~\ref{seven:input} and \S\ref{sev:start} the first
three images are $4,6,1$. Under $X$ from the Monster to the
spin block, $\mathcal{L}_c$ goes to $L_c$ of
Appendix~\ref{app:start}, by the proof under
\emph{The three trivial source modules} in Appendix~\ref{app:spinline}.
In particular there is no projective summand in this image.
The determination of $L_c$ from $R_*$ there uses only the
correspondence at $U$ and the calculation in Appendix~\ref{app:th}.
By exactness $H$ therefore goes to the middle factor of
$L_c$, with character $(\chi_{188}-\chi_{187})^0$, whose
image under $\mathcal{F} Y$ is $2/3/2$ by Appendix~\ref{app:th}.

For $\mathcal{L}_a,\mathcal{L}_b$ the calculation of the two
images in the principal block of $F_4(2){:}2$ in
Appendix~\ref{app:start} uses from the two second blocks
only the trivial source modules
of vertex $Q$ and the maps onto $X,Y$. With the common
differential of Lemma~\ref{seven:large} it therefore applies
here before any further pairs of simples are known.
This gives the following six images in the order
$X,Y,U,H,\mathcal{L}_a,\mathcal{L}_b$.
\[
 \begin{gathered}
          4,\quad6,\quad1,\quad2/3/2,\\
       (4+5+9)/(3+19)/(4+5+9),\qquad (6+7)/8/(6+7).
 \end{gathered}
\]
For the last two modules the radical products computed in
Appendix~\ref{app:start} determine the arrow maps up to
changes of bases. In particular the product along
$9\to3\to9$ is four times that along $9\to19\to9$ in
the bases chosen there. As proved there, removing the
quotient and submodule at $4,6$, respectively, gives
the modules for $R,Z$ with layers
\[
                    (5+9)/(3+19)/(5+9),\qquad 7/8/7 .
\]

Make the right mutation at all vertices except $2$,
followed by $\Omega$ in the stable category. By
Appendix~\ref{app:start} this gives dimension $507$
and simple images at $4,6,1,2$ for $X,Y,U,H$.
Perform the calculation before deleting them. Let $A_0,B_0,C_0$
be the images without projective summands of
$\mathcal{L}_a,\mathcal{L}_b,\mathcal{L}_c$ in this heart.
The layers of $A_0,B_0$ are as before and $C_0=1/2/1$.
Indeed apply the normalised stable equivalence of Morita
type to the filtration $U/H/U$. The two nonsplit extensions
of length $2$ stay nonsplit since first extensions are
preserved. In the new algebra the first radical layers
of $P_1,P_2$ are $2+3,1+16$ respectively. The largest
quotient of $P_1$ supported on $1,2$ has layers $1/2/1$,
obtained by dividing out the submodule generated at the other
vertices. A map to a simple module kills the bottom $1$ since the lower extension does not split. It then kills the middle $2$ modulo this $1$ since the upper extension does not split. Thus the image has
simple head $1$. It is a quotient of this largest
quotient and has the same length.

With rows and columns in the order $A_0,B_0,C_0$, the
dimensions of both $\Hom(\Omega^6 M,N)$ and its quotient
by projective maps are
\[
                 \begin{pmatrix}
                   1&1&0\\1&0&1\\0&1&0
                 \end{pmatrix}.
\]
For this calculation the layers of the three sixth
syzygies are
\[
 \begin{gathered}
 (8+19)/(4+5+6+7+9+10+11)/(14+17+18)/(8+12+13)/19,\\
           (2+3)/(1+1+9+16)/(2+3),\qquad 8/(6+7+14)/8 .
 \end{gathered}
\]
Take kernels of projective covers, solve the arrow equations
for module maps and subtract the rank of the composites
through the cover of the target. Thus the sixth syzygies of $A_0,B_0,C_0$
correspond to $\mathcal{L}_{a'},\mathcal{L}_{b'},
\mathcal{L}_{c'}$, respectively. In fact the sixth syzygy
of a summand of $k[G/Q]$ is isomorphic in the stable category to a summand of that
permutation module by induction of the periodic resolution
over $Q$, where $G$ denotes the Baby Monster or the Monster.
By Lemma~\ref{lem:linehom} each nonzero entry of the matrix of
dimensions of stable homomorphisms determines the block of
$\Norm_G(Q)/Q$ containing the corresponding projective Brauer quotient.
All diagonal entries of its Cartan matrix are $2$, excluding
the three original modules. The remaining
Cartan entries on the path $c,b',a,a',b,c'$ distinguish
the edges by Appendix~\ref{app:sevm9}.

Delete $1,2,4,6$ together and apply the changes in the
table for $7,8,9,3,15$ in \S\ref{sev:second}.
For $Z,R$ use the images above after mutation and restriction.
For $A,D,F$ start in dimension $507$ with
\[
                \Omega^6 C_0,\quad\Omega^6 B_0,\quad P_2 ,
\]
respectively. Indeed $\mathcal{L}_{c'}$ has layers
$Z/(Y+A)/Z$, so its restriction after deleting $Z$ is $A$.
Likewise $\mathcal{L}_{b'}$ has layers
$(R+H)/(X+U+D)/(R+H)$, giving $D$ after deleting $R$
and the earlier vertices. The cover at $H$ has exactly
one factor $F$ and no other factor outside the first
eight simple modules. Its restriction after the eighth
deletion therefore gives $F$. In all three cases restriction
of the modules without projective summands gives
corresponding objects in the stable categories by Appendix~\ref{app:lifting},
\S\ref{ap:lifting:cuts}. For the last case first use the
rule for omitted covers above.

The lengths just before the five deletions are
\[
\begin{array}{c|rrrrr}
 &Z&\Omega^6 C_0&R&\Omega^6 B_0&P_2\\\midrule
 7&1&6&4&4&3\\
 8&&1&4&4&3\\
 9&&&1&14&3\\
 3&&&&1&8\\
 15&&&&&1
\end{array}
\]
At each step the module of length $1$ is at the vertex
in the first column. Use the calculation by chain maps
and cohomology of Appendix~\ref{app:lifting},
\S\ref{ap:lifting:applications}, omitting projective
summands. After each deletion restrict to the remaining
vertices. These calculations use only the isomorphism
classes just determined. Indeed syzygies, restriction
and the restriction of the cover at $2$ give the indicated
modules up to isomorphism. Thus the five pairs occur in the
stated order for both second blocks.
After the last deletion the module for $\Omega^6 A_0$ has
length $74$. By \S\ref{sev:second} the corresponding module
for the Monster is the simple $J$.

\paragraph{The next two pairs.}
For the Monster the changes and lengths in
\S\ref{sev:second} now give $17$ for $J$. After this
deletion the restriction of the cover at $R$ gives
$K$, since its class before deleting $J$ was $2J+K$.
On the other side restrict $P_9$ at its deletion and
apply all subsequent changes through the deletion of $17$.
Its length then is $240$, and the changes for $K$ give
the simple at $14$. This proves the eleven correspondences
used below.

\paragraph{The thirteen remaining vertices.}
Let $e$ be the sum of the primitive idempotents at the
thirteen vertices after the first eleven pairs.
The projective covers from \S\ref{sev:second} needed here are
\[
\begin{aligned}
 P_D&=67+78+111+139, & P_V&=139+165+175,\\
 P_L&=91+115+139+\delta P_V,&P_{115}&=115+142+144.
\end{aligned}
\]
Here $\delta\in\{0,1\}$. For $P_{115}$ use the argument with
$m_{51}m_2$ under \emph{The pair at $144$} in
\S\ref{sev:second}, which does not require a choice of $\delta$.
To see $91^0=F+L$, project $m_{65}m_4$ and subtract the multiples
of the covers at $R,H,Z,D,F$ determined by pairing with the
corresponding simple characters. The result has entry $0$ at $91$
and pairs to $1,3,1,9$ with $X,Y,U,A$, respectively. Thus none of
these four simples occurs in $91^0$. The projective character
$m_{16}m_{10}$ has entry $1$ at both $105,106$ and misses $91$,
excluding the two nonreal simples. The known columns at $R,H,Z,D,F,J,K$
leave only $F$ once among the earlier simples. The shorter candidate
for $P_L$ meets $P_F$ at both $91$ and $139$. For either choice
the calculation of the last eight projective characters below gives
the same bounds for the three unknown columns. The choices differ by
$P_V$, which belongs to the corner. Adding or subtracting it
therefore changes neither the span nor the determinants.
Of the thirteen surviving projectives the only self-dual ones meeting
$139$ are $P_L,P_V$. Indeed $P_{115},P_{133}$ miss $139$, and the upper bounds for the other three unknown real columns below have zero there. The nonself-dual pair is
denoted here by $I=105^0,I^*=106^0$, where $I$ no longer denotes
the functor. The reductions of $67,78,111$ vanish on restriction to $e$.
Consequently
\[
       [M_D]=[P_De]=[139^0 e]=(1+\delta)L+V+s(I+I^*),\qquad 0\le s\le3 .
\]
Here and below, use the same symbols for simple modules and their corner restrictions.
Indeed $m_{16}$ has defect $0$, and the product $m_{16}m_{12}$ has
coefficients $3,3,21$ at $105,106,139$. It contains each nonreal
projective three times, giving $6s\le21$.

\paragraph{Calculation for $F_4(2){:}2$.}
Begin with the algebra of dimension $524$ for $F_4(2){:}2$ after
the first eleven pairs. Use $R(I),L(I)$ as in Appendix~\ref{app:lifting}, \S\ref{ap:lifting:applications}, and $\lambda(I)$ for unshifted left mutation at $I$.
The columns on the right are the new algebra dimension and the lengths of
the images of the three modules. Compute the module actions using
chain maps and cohomology.
\[
\begin{array}{lrrrr}
\toprule
 \text{mutation}&\dim&U&Z&D\\\midrule
 R(10,11,12,13,16,18)&262&5&34&13\\
 R(10,12,16,18,19,20,21)&271&11&24&13\\
 R(10,12,13,16)&232&12&5&13\\
 \lambda(5,10,11,13)&185&5&1&11\\
 R(13,16,21)&251&1&1&11\\
 L(16,20)&180&1&1&10\\
 \lambda(23)&175&1&1&2\\\bottomrule
\end{array}
\]
The final images are $S_{21},S_{12},S_{20}\oplus S_{23}$
respectively. In particular the last module has only one radical layer,
and both its constituents are nonprojective.

\paragraph{Recognition of the summand.}
For a composition vector $x$ and Cartan matrix $C$ set
$q(x,y)=x^{\mathrm{t}} C^{-1}y$ and $q(x)=q(x,x)$. For corresponding modules the quantity
\[
                  \dim\Hom(M,N)-q([M],[N])
\]
is preserved by the adjunction calculation in \S\ref{sev:start},
even after removing projective summands on either side.
Subtracting the dimensions of the spaces of stable homomorphisms
proves the same assertion
for maps through projectives. In particular the norms agree
modulo integers. By the same calculation the norm after
restriction is the squared norm of the orthogonal projection
of an ordinary representative onto the rational span of the
surviving projective characters. This span is the
subspace of characters in the block vanishing on the singular classes and with zero coordinates at
\[
              10,13,15,24,37,38,49,67,78,93,111.
\]
Indeed the actual thirteen covers satisfy these conditions and they
are independent. Restriction to the $7$-singular classes has rank
$3$ on the remaining sixteen coordinates,
as can be checked by Gaussian elimination. Let $D_0$ have as rows the three coordinates of the sixteen
restrictions to the singular classes in the basis of
Appendix~\ref{app:sevm9}. On these sixteen positions the matrix
of the orthogonal projection is $1-D_0(D_0^{\mathrm{t}}D_0)^{-1}D_0^{\mathrm{t}}$.
The rows at $144,163,133$ form $-I_3$.
Taking the other coordinates as free integral variables gives a
basis of the kernel of $D_0^{\mathrm{t}}$ with Gram determinant
$\det(D_0^{\mathrm{t}}D_0)=370$. It is unnecessary to know which characters in this
lattice are characters of projective covers.

The scaled norms $370q$ of $M_D$ and its image for $F_4(2){:}2$ are both $308$.
Those of $S_{20},S_{23}$ are $258,482$. By the Krull--Schmidt
theorem in the stable category and the absence of projective
summands, $M_D$ is a sum of two nonzero indecomposable modules.
Its endomorphism algebra has dimension
$2$ by the norm identity. Thus each has endomorphism ring $k$ and there are no nonzero maps between them. They are individually self-dual. Indeed duality preserves the idempotent subalgebra on the
Monster side, $P_D$ is self-dual and the unique copy of $V$ prevents an
interchange. Here duality on a basic corner may equivalently be taken
on the quotient module category obtained by killing the omitted simples.

The summand without $V$ therefore has ordinary representative
$u=i(91)+h(105+106)$, with $0\le i\le2$ and $0\le h\le3$. The
complement is represented by $139-u$. The ordered residues of their
scaled norms modulo $370$ are
\[
\begin{array}{c|rrrr}
 i\backslash h &0&1&2&3\\\hline
 0&(0,308)&(182,192)&(358,70)&(158,312)\\
 1&(258,112)&(262,188)&(260,258)&(252,322)\\
 2&(292,62)&(118,330)&(308,222)&(122,108)
\end{array}
\]
Only $(i,h)=(1,0)$ gives the required unordered pair $\{258,112\}$.
Thus the summand is the simple module $L$, corresponding to $S_{20}$.
Lifting the derived equivalences from the corner and applying
Appendix~\ref{app:lifting}, \S\ref{ap:lifting:back}, gives the twelfth pair. The other
summand $B$ corresponds to $S_{23}$ and has class
$\delta L+V+s(I+I^*)$.

\paragraph{Two summands after removing $L$.}
Let $f$ be the sum of the primitive idempotents at the remaining twelve vertices. Write $Q=Bf$ and
$M_L=P_Lf$. This gives
\[
 \begin{aligned}
   Q&\longleftrightarrow S_{23}, &
    [Q]&=V+s(I+I^*),\\
   M_L&\cong Q\oplus G,&
    [G]&=[115^0f]+\delta[P_Vf].
 \end{aligned}
\]
Indeed the restriction for $F_4(2){:}2$ of the projective at $20$ has radical
layers $(22+23)/5$, with $23$ also in the socle. Its unique copy of
$23$ splits off and the complement has layers $22/5$.
Since $Q$ and $M_L$ have no projective direct summands, the
stable equivalence gives the decomposition. Both $91^0f$ and
$L f$ vanish. Subtracting the representative $139$ gives
$115+\delta P_V$ for $G$. The reduction of
$115$ here is simple. Among the surviving real covers only $P_{115}$
meets $115$, and the projective character $m_{17}m_{10}$ meets $105,106$ once
each and misses $115$.

Imposing vanishing at $91$ as well in the projection calculation gives a basis of
Gram determinant $258$. The scaled norms are
\[
\begin{array}{c|rrr}
 258q&Q&G&M_L\\\hline
 \M,\ \delta=0&210&182&404\\
 \M,\ \delta=1&210&956&1694\\
 F_4(2){:}2&210&182&404
\end{array}
\]

\paragraph{The integral coordinate at $115$.}
Work in a split integral basic order and lift $f$ and the primitive
idempotents of the projectives. On the lattice lifting $P_L f$, the
$S_{115}$-coordinate is free of rank $1$. For either value
of $\delta$, only the common constituent $115$ of $P_L$ and
$P_{115}$ contributes to this coordinate. It contributes to
no other coordinate in the corner.
Consequently the action between this coordinate and any other coordinate is zero in both directions. Indeed after extending scalars to the fraction field the central
primitive idempotents separate the constituents, and a lattice map zero
over the fraction field is zero. The coordinate is therefore a direct
summand, also on reduction. It gives the simple $S_{115}$ in $M_L$.

The summand $Q$ has a $V$ factor, so it cannot be this simple.
The other summand $G$ is indecomposable since it corresponds
to the indecomposable nonprojective module $22/5$ for $F_4(2){:}2$
and $M_L$ has no projective summands.
Thus $G=S_{115}$. Since $P_V f\ne0$, necessarily $\delta=0$. Hence
\[
           \boxed{P_L=91+115+139,\qquad M_L=Q\oplus S_{115}.}
\]
After the further mutation for $F_4(2){:}2$ at $\lambda(5)$ the algebra has dimension
$143$. The images of the restricted $P_U,P_Z$, of $Q$ and of $S_{115}$
are simultaneously simple at $21,12,23,22$. This proves the thirteenth
pair by the recognition argument over the full algebras. Deleting $22$ leaves
dimension $96$ and Cartan determinant $182$.

\paragraph{The decompositions of $93^0$ and $111^0$.}
Follow the restrictions of $P_X,P_Y,P_U$, starting with the covers at $4,6,1$ for $F_4(2){:}2$ immediately before the first four deletions. The three Monster simples are $10^0,15^0,13^0$ in that order. The claim is that
\[
        93^0=R+Z+J,\qquad 111^0=X+R+D+J+K.
\]
The first eleven pairs determine the multiplicities except for
those of $X,Y,U$.

By the formula for $q(x,y)$ above, this pairing is preserved
modulo integers, also after removing projectives. For each of
the three restricted covers $M_i$, in the indicated order,
take the residues of $dq(M_i)$ and $dq(M_i,M_Z)$ modulo
the current Cartan determinant $d$.
The calculations for $F_4(2){:}2$ at two earlier stages give
\[
\begin{array}{c|c|rrr}
 \text{after deleting}&d& X&Y&U\\\hline
 J&482&(114,10)&(234,466)&(342,404)\\
 K&370&(212,332)&(178,354)&(262,308)
\end{array}
\]
At both stages $133$ represents $M_Z$ on the Monster side.
The projective character $m_2 P_Z$ has coefficients $1,2,1$ at
$10,15,13$ and $57,90$ at $93,111$, giving upper bounds $57,90$
for each of the respective unknown entries.

Compute the congruences as follows. At the deletion
of $J$ the indices of the ordinary characters already used to distinguish the omitted simples are
$10,13,15,24,37,38,49,67,78,93$. On the first nine, the three
projective characters have the respective parts
\[
               10+38,\qquad 15+24,\qquad 13+37+78
\]
by the known simple reductions. Add $a(93)$ for $0\le a\le57$ and
obtain a vector vanishing on the singular classes by adding the unique linear
combination of $144,133,163$. These three singular sections form a
unimodular basis in the coordinates of $X,Y,U$. The resulting vector represents
the restricted cover up to an integral combination of the remaining
projectives for the correct value of $a$. Indeed the difference
vanishes on the singular classes and is zero in the ten specified positions.
By Appendix~\ref{app:ordinary} the integral projective lattice
is saturated in the kernel of restriction to the singular classes.
On the ten specified positions the omitted covers give a triangular
matrix with diagonal entries $1$ in the order of first occurrence
of their simple modules. Hence only the remaining covers occur
in the difference. The same argument applies after adjoining $111$
to these positions and omitting the cover at $K$.

Compute the first pair of residues by orthogonal projection as
before, adjoining $P_K$ to the basis of thirteen vectors. The only
solution is $a=0$ in all three cases. Repeat after removing $K$ with
$b(111)$ for $0\le b\le90$. The unique solutions are $1,0,0$,
respectively, proving both decompositions.

\paragraph{A further projective cover from a cyclic block.}
In fact the cover belonging to $U=13^0$ is
\[
                  P_U=13+37+78+161 .
\]
Consider Monster block $8$ at $7$. Its defect is $1$ and its ordinary characters
are $32,47,48,62,63$. By the description of blocks with cyclic
defect group in~\cite[\S4.1.2, p.~2838]{ar170107097}, inertial
index $1$ would give seven ordinary characters. By the Brauer tree
theorem the number $a$ of simple modules satisfies $a+6/a=5$. Hence
$a=2$ or $3$.
Exceptional characters have equal degrees. The only repeated pair is
$47,48$, so $a=3$ and that pair forms the exceptional vertex.
A projective edge incident with $32$ has to vanish on the singular
classes. The only possibilities are $32+47+48$ and $32+62$.
Tensor the two characters with $m_2$ and project to
block $2$. Pairing with the simple $F=(78-67+38-10-13)^0$
gives $-1,0$ respectively. Here the pairing is with the indicated
virtual ordinary representative. On a projective character it is
the cover multiplicity by reciprocity. Therefore $32+62$ is a
genuine projective. Its tensor just described is exactly
\[
 7P_H+6P_R+3P_Z+P_D+2P_J+(13+37+78+161).
\]
The five coefficients are the pairings with the known simples,
using the explicit $J$ above. The remainder has no proper nonzero
subcharacter vanishing on the singular classes and pairs once with $U$. This proves
the cover assertion.

\paragraph{An ordinary character and a possible further pair.}
Let $\mathcal{S},\mathcal{S}_K$ denote the functors $F,F_K$ from
block $2$ of the Baby Monster to block $2$ of the Monster used for the
\hyperref[app:sevm9]{first nine pairs of corresponding simples}.
Then
\[
       \mathcal{S}_K(b_{100})=m_{161},
       \qquad\mathcal{S}_K(P_U^{\mathbb{B}})=P_U^{\M}.
\]
To prove this, first restrict $P_U^\M$ after deleting the original
nine pairs. The resulting module $M_U$ is represented by $161$.
It has no constituent at $J,K,L$ by the actual covers. Thus restriction
past those three further vertices preserves its endomorphism space.
In general, for a module with zero components at omitted vertices,
compatibility with the corner action already gives compatibility with
the full action. On the twelve remaining vertices the norm of
$M_U$ is $182/258$, equal to that of the corresponding simple
$S_{21}$ for $F_4(2){:}2$. The mixed identity therefore gives
$\dim\End M_U=1$.

For the Baby Monster let $T_4$ be the head of the indecomposable projective $100+121+134$. The claim is that
\[
                          b_{100}^0=U+E_{\mathbb{B}}+T_4 .
\]
The covers of $U,E_{\mathbb{B}},T_4$ are distinct and contain
$b_{100}$ once each. Write $v=b_{100}^0-U-E_{\mathbb{B}}$, so
$v$ is effective and contains $T_4$ once.
Use the projective characters of Appendix~\ref{app:sevm9} and
one more. Take the projective cover of the simple module with the
$21$st irreducible Brauer character of $\mathrm{Co}_2$, inflate
to $2^{1+22}.\mathrm{Co}_2$, induce to $\mathbb{B}$ and project
to block $2$. Inflation preserves projectivity since the kernel
is a $2$-group. The self-dual projective characters in this list
annihilating $v$ have rank $20$ by Gaussian elimination. They
also annihilate
\[
                   w=(4b_2-2b_{21}-2b_{22}+b_{45}+b_{46})^0 .
\]
The vectors $v,w$ and the simple $T_4$ are fixed by duality,
the last because its projective cover is self-dual. Now $w$
vanishes on this cover whereas $v$ pairs to $1$ with it.
The projections of $(b_{84}+b_{111})b_2$ and $b_{19}b_{10}$ pair
with $w$ to $-2,2$, respectively. Thus $v,w$ span the annihilator
in the $22$-dimensional space of Brauer characters over $\mathbb{Q}$
fixed by duality. Since $v-T_4$ is effective, the $20$ independent
projective characters annihilating $v$ also annihilate $v-T_4$.
The latter vanishes on the cover of $T_4$, so it is a multiple
of $w$, necessarily zero by the opposite signs. Hence the Baby
Monster cover $P_U^{\mathbb{B}}=10+27+77+100$ restricts after the
nine deletions to the simple $T_4$. By adjunction $\mathcal{S}(T_4)$
has no submodule or quotient
isomorphic to any of the nine corresponding simples. Its restriction
to the complement is isomorphic to $M_U$ by the rule for restricted
projective covers above. Consequently its endomorphisms
inject into those of $M_U$, since a map restricting to zero would
have its image supported on the omitted vertices. Its endomorphism
dimension is $1$. Applying the adjunction calculation of
Appendix~\ref{app:sevm9} with the two groups interchanged gives
\[
 \langle\mathcal{S}_K(b_{100}),\mathcal{S}_K(b_{100})\rangle
       =\dim\End\mathcal{S}(T_4)=1.
\]
Indeed the rows and columns of the matrix of multiplicities of
projective bimodules at $U,E_{\mathbb{B}}$ vanish and the only
other factor occurs once. The restriction of $b_{100}$ to the
singular classes in
$(X,Y,U)$ order is $(-1,0,-1)$. Only $m_{161}$ has this
section. The three earlier pairs of ordinary characters now give the
projective identity.

This gives a criterion for a further pair at $21$ after the
thirteen pairs above. On the eleven remaining vertices
$M_U$ has composition vector
\[
   W+x_1T_{144}+x_2T_{142}+x_3T_{163}+t(I+I^*)
\]
where $W=T_{161}$, $x_i\in\{0,1\}$ by the bounds below, and $t=[161^0:I]$ in this paragraph. The real factors are multiplicity-free.
If $t=0$, self-duality and endomorphism dimension $1$ force simplicity.
Indeed a proper simple quotient would embed back and give a nonzero
non-invertible endomorphism. It follows in that case that $M_U=W$
and it corresponds to the simple at $21$ for $F_4(2){:}2$. Also $\mathcal{S}(T_4)$ is then
simple since both its head and its socle avoid the nine omitted
vertices. Conversely if $t>0$, both are nonsimple.
For the subsequent steps, allow both alternatives, as in Appendix~\ref{app:sevm17}.

\paragraph{The last eight projective characters.}
The following argument gives the bounds used here and in Appendix~\ref{app:sevm17}. Use the fourteen projected products at
\[
\begin{gathered}
 (16,5),(16,7),(41,3),(44,3),(88,2),(87,2),(73,2),\\
 (94,2),(51,3),(89,2),(83,2),(16,8),(55,3),(99,2)
\end{gathered}
\]
and $P_V,P_{161}$. From the fourteen products subtract the known
projective covers through $P_{133}$ with the multiplicities
calculated under \emph{The pair at $144$} in \S\ref{sev:second}.
The five covers
\[
\begin{aligned}
 P_{139}&=P_V=139+165+175,&P_{161}&=161+175+188,\\
 P_{165}&=165+175+187+188,&P_{156}&=156+170,\\
 P_{170}&=170+187+188
\end{aligned}
\]
are independent. The last two are the first two products,
each without a proper nonzero subcharacter vanishing on the
singular classes. As proved in \S\ref{sev:second}, among the
eight self-dual covers there is a unique one containing $144$
and a unique one containing $142$, each with multiplicity $1$,
and these covers are distinct. The product at $(44,3)$ misses
both but has entry $1$ at $163$, which the five columns above
omit. This gives the next three simples with unit entries in
the order $144,142,163$. The five columns then give unit entries
in the order $139,161,165,156,170$. In particular the lattice of
projective characters used above has an integral triangular
basis. These calculations apply to either choice of $P_L$.

For each of $144,142,163$ use those of the sixteen projective
characters having positive entry there, and at $163$ only those
missing both $144,142$. Divide the entries by the one at the
specified position, round down and take the minimum at each
coordinate. Among the nonnegative integral vectors within
these bounds take those with entry $1$ at the specified
position and vanishing on the singular classes. This gives
$20,13,11$ possibilities, respectively. For each triple expand
the sixteen projective characters in the eight columns by
subtracting multiples in the indicated order, using the current
entry at the next position. Requiring that every intermediate
remainder be nonnegative leaves $122$ triples. For each triple
apply the congruences for the valuations of the determinants
in \S\ref{sev:second} to
\[
                P_R,P_H,P_Z,P_D,P_F,P_J,P_K,P_L,P_{115},P_{133}
\]
and the eight columns. Explicitly, with $m_{it}$ the multiplicity at position $t$ in column $i$, take a variable $h_{it}$ over $\mathbb{F}_2$ at each nonzero entry and zero elsewhere. For every pair impose
\[
                   \sum_t(m_{it}h_{jt}+m_{jt}h_{it})=0
\]
and set $h_{it}+h_{jt}=1$ for $(H,D)$ on $67,78$ and $(D,F)$ on $139$. Gaussian elimination leaves $36$ triples. In particular for $i=1,2,3$ the respective columns at $144,142,163$ are
\[
\begin{aligned}
 144+156+163+x_1P_{161}+y_1P_{165},\\
 142+163+165+187+x_2P_{161}+y_2P_{165},\\
 156+163+170+187+x_3P_{161}+y_3P_{170},
\end{aligned}
\]
where each $x_i,y_i$ is $0$ or $1$.

\paragraph{The cover of $Y$.}
Monster block $6$ has defect $1$ and seven distinct ordinary character degrees. Its inertial index is $6$, since indices $2,3$ would give five characters and at index $1$ the block over the valuation ring would be Morita equivalent to the group algebra of the defect group over that ring. In the latter case all seven irreducible characters would reduce to the unique irreducible Brauer character, giving seven equal degrees. All characters are real, so the tree is a path by the real stem theorem for cyclic blocks (see \cite[\S4.1.2, p.~2838]{ar170107097}). The sum of the degrees at two adjacent vertices is the degree of a projective character and hence is divisible by $|\M|_7=7^6$. Indeed restriction to a Sylow $7$-subgroup is free. Divide all seven degrees by $7^5$. Up to reversal there are $72$ paths in which adjacent quotients sum to $0$ modulo $7$. Project the products at $(16,9),(16,10),(16,13),(65,2)$ to this block. For each product write $a_i$ for its coefficient at the $i$th vertex of a proposed path. Set $b_0=0$ and $b_i=a_i-b_{i-1}$ for $1\le i\le7$. For $1\le i\le6$ the multiplicity of the projective for the edge joining vertices $i,i+1$ must be $b_i$. Require $b_i\ge0$ and $b_7=0$. The successive counts are $12,4,2,1$, the last path being
\[
                     20,\ 96,\ 119,\ 131,\ 121,\ 80,\ 46.
\]
Thus $20+96$ is projective. Write $e_2$ for projection to block $2$. The two projective characters
\[
\begin{aligned}
 A_1&=e_2(m_2P_H)-P_U-16P_H-16P_R-5P_Z-7P_D-14P_J,\\
 A_2&=e_2(m_2(m_{20}+m_{96}))-P_U
\end{aligned}
\]
have the indicated subtractions by pairing with the simple characters. They contain $P_Y$ and $P_X+2P_Y$ respectively and no other covers at the first thirteen simples or at the two nonreal simples. Indeed their entries at $10,15$ are $(0,1),(1,2)$, and the remaining multiplicities follow successively at the earlier ordinary characters. The entries of $A_2$ at $139,133,142,161$ are $0,3,1,7$. Thus $P_Y$ misses $139,142$ and has entries at most $1,3$ at $133,161$.

Write $Y'=15+24+133+163+170$ and $B'=142+163+165+187$. Directly
\[
           A_1=P_{133}+3P_V+B'+Y'+5P_{161}+P_{165}.
\]
The columns at $144,163,156$ cannot occur since they contain $156$. The entries at $133,144$ force one $P_{133}$, then those at $142,139$ force one $P_{142}$ and three $P_V$. Hence
\[
                    P_Y=Y'+iP_{161}+jP_{165}-cP_{170}
\]
with $0\le i\le3$, $0\le c\le j\le1$, by the entries at $161,165,187$ and the nonnegative multiplicity of $P_{170}$ in $A_1$.

If $j=c=1$, the cover $P_Y$ meets $P_K$ only at $165$. Their parities there are equal, whereas those of $P_K,P_V$ at $165$ differ by \S\ref{sev:second}. Thus the contribution for $P_Y,P_V$ at $175$ is $1$. The columns $P_V,P_{161}$ have equal parities there by their single intersection. Thus the contribution for $P_Y,P_{161}$ at $175$ is also $1$ since in both equations the term added to $h_{Y,175}$ is the same, namely $(i+1)h_{V,175}=(i+1)h_{161,175}$. If $i>0$ there are two further intersections, at $161$ and $188$. The contributions there vanish by the parity equations with $P_U$ and $P_{170}$, respectively, since each of these meets both $P_Y$ and $P_{161}$ only at the indicated index with multiplicity $1$ in its own column. If $i=0$ there is no further intersection. This contradicts the parity equation for $P_Y,P_{161}$, proving $c=0$.
\par\endgroup

\clearpage\section{The cases with seventeen pairs of corresponding simple modules}\label{app:sevm17}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\newtheorem*{Appsevm17result}{Result}
\let\ph\relax\newcommand{\ph}{\operatorname{PHom}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\dd\relax\newcommand{\dd}{\mathbb{D}}
\let\rk\relax\newcommand{\rk}{\operatorname{rank}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
Work over an algebraically closed field of characteristic $7$.
Use the eleven vertices of Appendix~\ref{app:sevm13} and
the pair at $144$ proved in \S\ref{sev:second}. As in that
subsection, $N,D,U$ denote the restrictions of the original
projective covers at $Z,D,U$ and $B$ is the middle homology
for the cover at $J$. Use the stable equivalence of Morita
type of Appendix~\ref{app:bm} and the correspondences through
$S_{115}$ proved in Appendix~\ref{app:sevm13}. For $F_4(2){:}2$
start with the algebra of dimension $96$. To obtain the
module corresponding to $B$, take the kernel of the epimorphism
from the module corresponding to $M_J$ onto $12$ and divide
by the image of $12$ in this kernel. Write $r_j$ for the
multiplicity of either nonreal simple in the restriction of
the real ordinary character $m_j$. The corresponding multiplicities
in $N,D,B,U$ are respectively
\[
 n=r_{133},\qquad m=r_{139},\qquad
 t=r_{142}-r_{133},\qquad u=r_{161}.
\]
These are nonnegative integers. The real constituents of $N,D,B$
are $T_{133},T_{139},T_{142}$ respectively, each with multiplicity
$1$, by the columns in Appendix~\ref{app:sevm13}. Those of $U$
are $T_{161}$ and the $T_j$ for which the corresponding
coefficient among $x_1,x_2,x_3$ is $1$, in the order $144,142,163$.
The four modules are self-dual. For $N,D,U$ the corresponding
simples are $12,23,21$ and the values of $182q$ on the diagonal
are $137,148,128$ on both sides. For $B$ the corresponding module
has endomorphism algebra of dimension $5$ and scaled norm $942$,
while the representative $142-133$ has scaled norm $214$.
Thus $\dim\End B=5+(214-942)/182=1$ by the formula for
$\dim\Hom-q$ in Appendix~\ref{app:sevm13}. The same formula gives
$\dim\End N=\dim\End D=\dim\End U=1$.
If neither nonreal simple occurs, the module is simple since
every simple quotient embeds by duality and a nonsimple brick
has no common simple factor in its head and socle. Otherwise
all constituents of the head are isomorphic to one nonreal
simple $H$ and those of the socle to its dual $O$. A common
simple at the two ends would give a nonzero non-invertible
endomorphism. The argument below shows that the choice of $H$ is the
same for all nonsimple modules in this list.

For $m>0$, first suppose that $\Ext^1(H,O)=0$ on eleven vertices. Appendix~\ref{app:endm} proves this vanishing using the algebra of dimension $127$ computed here. For the case $m=0$, $n+t>0$ the argument here uses the vanishing of two extension groups, which Appendix~\ref{app:endm} deduces from the module correspondences at dimension $96$.
\begin{Appsevm17result}
Let $H$ be one of the two nonreal simple modules, chosen in the head of any nonsimple module among $N,D,B,U$ if there is one. Let $O$ be its dual. Then the following
assertions hold.
\begin{enumerate}
\item If $m>0$, the equality $\Ext^1(H,O)=0$ on eleven vertices
leads to a contradiction.
\item If $m=n=t=u=0$, all $24$ pairs correspond.
\item If $m=0$, $n+t>0$ and $\Ext^1(H,O)=\Ext^2(H,O)=0$
on eleven vertices, all $24$ pairs correspond.
\item If $n=m=t=0$ and $u>0$, at least seventeen pairs
correspond and the remaining algebra for $F_4(2){:}2$ has
dimension $54$ and Cartan determinant $63$.
\end{enumerate}
\end{Appsevm17result}

\paragraph{The algebra of dimension $96$.}
The following construction gives the matrices used from this point onwards in the
Monster calculation. At the end of Appendix~\ref{app:sevm13}
use the eleven vertices in the order
\[
             5,10,11,12,13,16,18,19,21,23,24 .
\]
Use right modules and write paths in order of application.
The arrows are in the order $a,b,\ldots,v$ of the table below.
The following paths are zero.
\[
\begin{gathered}
 ct,df,gm,ib,jl,lh,mk,nv,pa,\\
 pb,qj,aia,edh,fdh,iai,icv,odg,qic,\\
 sak,scv,ulf,dhod,edgl,fdgn,hodh,icsb,lgnt,\\
 miak,odho,qiaj,rpcs,sajm,saics.
\end{gathered}
\]
The other relations are
\[
\begin{gathered}
 bp=4ai,\quad cu=aj,\quad jn=5ic,\quad kq=5ia+jm,\\
 ns=2mi,\quad nu=2lg+6mj,\quad um=6sa,\quad un=3sc,\\
 vr=6sb,\quad csa=6ajm,\quad csc=4aic,\quad glf=ho,\\
 glg=4fdg,\quad jmi=6ics,\quad jmj=2iaj,\quad lgl=4lfd,\\
 mic=4lgn,\quad mjm=2mia,\quad nte=4lf,\quad scs=4sai,\\
 ted=4ul,\quad ulg=saj,\quad fdgl=hod,\quad miaj=4lfdg.
\end{gathered}
\]
The columns of the table give the modules corresponding
to $M_J,S,M_A,M_F,M_K,M_Y$, respectively, in the notation of
Section~\ref{sec:sporadic}. The first row gives the dimensions
at the eleven vertices. In the other rows the entries of each
matrix are read by rows, with one digit per entry in $\mathbb{F}_7$.
A dash means that the source or target is zero. The matrix of
an arrow acts on row vectors on the right.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{cc|rrrrrr}
 & & M_J&S&M_A&M_F&M_K&M_Y\\ \midrule
\dim & &31131302013&32131312013&02130120001&30003101322&20000002021&31133401113\\ \midrule
a&5\to 13&006&004&-&010303000&-&000640210\\
b&5\to 19&000020&000020&-&010&0000&024\\
c&5\to 24&000002062&000150110&-&003003&05&000036033\\
d&10\to 12&011&610350&103010&-&-&016\\
e&11\to 10&1&61&00&-&-&1\\
f&12\to 10&100&000042&010002&-&-&100\\
g&12\to 16&010001000&050050001&100&-&-&010000100000\\
h&12\to 18&-&000&000050&-&-&-\\
i&13\to 5&500&600&-&401000300&-&000500013\\
j&13\to 16&001&040&-&100&-&001000106305\\
k&13\to 21&-&-&-&001000100&-&001\\
l&16\to 12&041040000&100000010&010&-&-&041040000043\\
m&16\to 13&600&100&-&010&-&600000000060\\
n&16\to 24&021010000&100000010&1&01&-&020010000021\\
o&18\to 10&-&50&0001&-&-&-\\
p&19\to 5&400010&600010&-&005&1001&500\\
q&21\to 13&-&-&-&010001000&-&520\\
r&23\to 19&10&10&-&06&0040&1\\
s&24\to 5&006000400&500000001&-&604000&40&060000400\\
t&24\to 11&400&003&4&-&-&200\\
u&24\to 16&110001000&060030303&0&10&-&140300100000\\
v&24\to 23&200&005&-&3000&10&200\\
\end{array}
\]
}
Here $S$ is the restricted cover at $115$. The modules for
$N,D,U$ are the simples $12,23,21$, respectively. Use the
same choice of arrows for all six modules.

To verify the presentation, order the paths first by length,
then lexicographically. Replace a left-hand side by its right-hand
side, including zero. Each replacement decreases the
order. For each ordered pair of left-hand sides join them
at every nonempty proper suffix of the first equal to a
proper prefix of the second. Reducing first at either end
and thereafter at the leftmost occurrence gives equal
coefficients in all $207$ cases. No left-hand side occurs
inside another. Induction on the order thus gives unique
expressions. The numbers of paths avoiding the left-hand
sides in lengths $0$ through $5$ are
\[
                       11,22,30,23,9,1 ,
\]
and there are none of length $6$. These paths give the
basis. For the six modules multiply the matrices in each
path in the relations. In each column the two products or
linear combinations agree for all $57$ relations.

\paragraph{Calculation of the six modules.}
Derive the table from the correspondences through
$S_{115}$ in Section~\ref{sec:sporadic} and
Appendix~\ref{app:sevm13}. Use the algebra of dimension
$502$ in Appendix~\ref{app:bm}, in the order and with
the signs of Appendix~\ref{app:th}. First make the right
mutation at every vertex except $2$, followed by $\Omega$
in the stable category. Delete $1,2,4,6$ together. Then use in
order the changes for $Z,A,R,D,F,J,K$ in
\S\ref{sev:second} and for $L,S_{115}$ in
Appendix~\ref{app:sevm13}.

At each deletion take the projective covers of the vertices
to be omitted and restrict them to the remaining vertices.
For $U,Y,Z,A,D,F,J,K,115$ these vertices are, respectively,
\[
                         1,6,7,8,3,15,17,14,22 .
\]
Follow the modules through all subsequent derived equivalences
and restrictions, omitting projective summands at each step.
The resulting modules correspond to the restricted Monster covers
by the rule of Appendix~\ref{app:sevm13}. In particular
the same stable equivalence applies to all of them.
Use the complexes and cohomology of Appendix~\ref{app:lifting},
\S\ref{ap:lifting:applications}, with the choice of bases
given below for the calculation from dimension $96$ to
dimension $127$. To remove the projective summands write
$\Lambda$ for the current basic algebra. For each $i$ choose
a generator of the socle of $e_i\Lambda e_i$ and vectors at
$i$ whose products with this generator form a basis of its
image. Divide out the submodule generated by these vectors.
Indeed the maps from copies of $P_i$ so
obtained are jointly injective on the socle, and their
sum splits by injectivity. Here the socle of the local
symmetric algebra is $e_i(\soc\Lambda)e_i$ since the latter
is a nonzero ideal of dimension $1$. Every copy of $P_i$
in a decomposition contributes $1$ to the rank.

Here are the algebra dimensions, Cartan determinants and
lengths after the deletions.
\[
\begin{array}{c|rr|rrrrrrrrr}
 &\dim&\det&U&Y&Z&A&D&F&J&K&S\\\midrule
 1,2,4,6&452&1572&4&4\\
 7&475&1357&4&4&3\\
 8&474&1170&4&6&5&8\\
 9&1206&890&4&91&5&8\\
 3&856&815&33&99&5&8&18\\
 15&748&586&43&61&45&96&39&22\\
 17&1243&482&88&163&221&126&98&26&56\\
 14&524&370&15&91&73&131&13&30&152&8\\
 20&166&258&1&42&1&14&1&16&52&9\\
 22&96&182&1&21&1&10&1&15&18&7&20
\end{array}
\]
At dimension $96$ the simple images are $21,12,23$ in
the order $U,Z,D$.

The following change of arrows gives the presentation
above. All operations can be made over $\mathbb{F}_7$.
In the last algebra the first six positive powers of
the radical $\mathfrak{r}$ have dimensions
\[
                         85,63,36,15,5,0 .
\]
At each of the $22$ ordered pairs in the table write a basis
of $\mathfrak{r}^2$ in reduced row echelon form. Take the coordinate
vector at the unique column containing no leading $1$ as an arrow.
These vectors give a basis of $\mathfrak{r}/\mathfrak{r}^2$.
At the sixteen arrows
\[
                   a,b,c,d,f,g,i,j,k,l,m,n,p,q,s,u
\]
the space of radical squares between the two vertices
is a line contained in $\mathfrak{r}^3$. At the other
six it is zero.

First multiply the arrows by nonzero scalars
$\lambda_x$. Take these scalars to be $1$ for
$a,b,c,d,e,f,g,h,j,k,v$. For each relation with nonzero
right-hand side write $w=\sum_j c_j w_j$.
Evaluate the paths in the arrows. When $w$
has length $2$ take values modulo $\mathfrak{r}^3$,
and otherwise use the full spaces. In each case the
vectors $c_j w_j$ are independent and span a space
containing $w$. Write $w=\sum_j d_j c_j w_j$ in these
spaces, with all $d_j$ nonzero. With $\lambda(w)$ denoting
the product along a path, solve
\[
                  \lambda(w_j)=d_j\lambda(w).
\]
Taking logarithms to base $3$ gives linear equations
modulo $6$. Including the eleven scalars fixed above,
the coefficient and augmented matrices both have rank
$22$ modulo $2$ and modulo $3$.

Now add to each of the sixteen scaled arrows a multiple
of the vector on the corresponding line with first
nonzero entry $1$. Impose all $57$ relations. These are linear
equations in the sixteen coefficients, since two added
terms give a product in $\mathfrak{r}^6$. The coefficient and augmented matrices
both have rank $6$. One may take the free variables $0$.
The resulting arrows give a surjection since they span
the radical modulo its square. It is an isomorphism
since both algebras have dimension $96$.

For each of the six columns let $A_x$ be its matrix for
$x:i\to j$ and $B_x$ the action just obtained on the
corresponding module at dimension $96$. Solve
\[
                       A_x T_j=T_i B_x
\]
for the matrices $T_i$. In column order the solution spaces
have dimensions
\[
                          6,6,4,6,3,7 .
\]
In each case the maximum ranks at the vertices are precisely
the eleven entries of the dimension vector in the table.
For example, to compute these ranks substitute for $T_i$
a linear combination of the components of a basis of
solutions. For each $i$ the determinant is a nonzero
polynomial, as can be checked by expansion since the
orders are at most $4$. Their product is therefore nonzero
over the infinite field $k$, giving an isomorphism.
This proves all six comparisons with a common choice of arrows.

\paragraph{The two nonreal simple modules.}
There are no loops at $H,O$, on either eleven or ten vertices.
It suffices to prove this after omitting $T_{144}$.
Indeed a module all of whose factors equal $H$ or $O$ is
zero at that vertex, so all maps between such modules on
the corner lift to the original modules. In particular a
nonsplit extension between them stays nonsplit.

On ten vertices use the algebra for $F_4(2){:}2$ with
presentation given below. The centre has dimension $14$.
In fact in the path basis the sum of the diagonal spaces
has dimension $35$. Form the rows $xy-yx$ for basis paths
$x:i\to j$ and $y:j\to i$, including $i=j$. Reduction by
the relations gives $\sum_{i,j}(C_{127})_{ij}^2=325$ rows of
rank $21$ over $\mathbb{F}_7$. All off-diagonal spaces are commutators with
idempotents. This computes the codimension of the commutator
space, which equals the dimension of the centre by symmetry.

A stable equivalence of Morita type preserves the stable
centre. For a split basic symmetric algebra the dimension of
the stable centre is the dimension of the centre less the rank
of its Cartan matrix in $k$. For both assertions see
Appendix~\ref{app:fischer}, \S3, in the calculation for the
corner with eight simple modules.
Moreover the cokernels of the two Cartan matrices
over $\mathbb{Z}$ are isomorphic. Indeed these are the
Grothendieck groups of modules modulo the projective classes,
and the two exact tensor functors give inverse maps on them.
Since $\det C_{127}=266$ has $7$-adic valuation $1$, both
matrices have rank $9$ in $k$. Thus on the Monster side
the centre also has dimension $14$.

Take the corner of the Monster block order with all copies
of these ten projectives. Use a splitting $7$-modular system
with complete valuation ring. The corner may be chosen invariant
under the involution
$*$ induced by group inversion. Indeed in the semisimple
quotient the sum of the ten central idempotents is fixed.
Average a lift with its image under $*$ and iterate
$x\mapsto3x^2-2x^3$. The error $x^2-x$ acquires at least
twice the radical filtration degree at each step. Since a power of
the radical lies in the ideal generated by the uniformiser, the
sequence converges to a self-adjoint idempotent. On extending scalars to the splitting
field the surviving ordinary characters are
\[
 105,106,133,139,142,144,156,161,163,165,170,175,187,188 .
\]
Indeed the eight real columns of Appendix~\ref{app:sevm13} contain the twelve real characters in this list. In particular $P_{133}$ contains $144$ even though $T_{144}$ has been omitted. The other two columns contain $105,106$ and vanish on the earlier ordinary characters, which contain only the omitted simples. Only $105,106$ are interchanged by complex conjugation.
Hence the centre of this order has rank $14$ and its
$(-1)$-eigenspace has rank $1$. Reduction embeds the centre of the order
modulo the uniformiser into the centre of the reduced algebra,
since division by a uniformiser in the order preserves
centrality. The two dimensions are equal. Since $2$ is a unit,
the $(-1)$-eigenspace also has dimension $1$ after reduction.

Let $A$ be this reduced algebra and $J$ its radical. The
coefficient of the identity gives a $*$-invariant symmetrising
form on $A$. Hence the $(-1)$-eigenspace of the linear
functionals killing commutators has dimension $1$. The difference
of the traces of $H,O$ spans it, since it is nonzero on a
matrix unit in the semisimple quotient.

If there were a loop at $H$, choose a semisimple complement
to $J/J^2$ in $A/J^2$ by the Wedderburn--Malcev theorem.
As a bimodule for this complement the $(H,H)$ component
of $J/J^2$ contains a copy of $\End_k(H)$, by cutting on
both sides with a primitive idempotent for $H$. The matrix
trace on this copy, extended by zero on a bimodule complement
and on the semisimple subalgebra, kills commutators since
$(J/J^2)^2=0$. Its difference with its composite with $*$ is
nonzero on $J$, since the two restrictions have disjoint
supports $(H,H),(O,O)$. This contradicts the preceding
dimension, since the difference of the simple traces kills
$J$. Duality excludes a loop at $O$ as well.

\paragraph{The middle homology at $175$.}
The aim is to prove that $c_F=0$ in the construction of $G$
in Section~\ref{sec:sporadic}. This holds for every $m$.
On eleven vertices there are no nonzero homomorphisms between
distinct modules among $N,B,U,D$. In the order $NB,NU,ND,BU,BD,UD$
the values of $182q$ are
\[
                       -108,-34,-16,64,-2,-4
\]
on both sides and the Hom spaces between the corresponding
modules in the algebra of dimension $96$ are zero.
Thus all the nonsimple modules among $N,B,U,D$ have head supported at the same simple module $H$,
since otherwise a simple quotient of one would embed
in another. When all are simple either choice of $H$ will do.
Also $\Ext^1(B,B)=0$. Indeed the first syzygy of the module
for $B$ has head $12+13+24$, and all three independent
maps back factor through projectives, by composing through
the projective cover of the target.

On eleven vertices write $K=M_K$, $F=M_F$ and
\[
        C=\ker(M_J\to N),\qquad V=C^*=M_J/N .
\]
Since $a=0$ by the argument under \emph{Surjectivity for $M_J$}
in \S\ref{sev:second}, $C$ is an extension of $B$ by $N$ even
if $N$ is simple. The map from $K$ into $M_J$ there induces
$f:K\to C$. Write $k_0:K\to B$ for its composite with the
quotient map. Both maps are nonzero in the stable category
by that argument.

For the corresponding modules over the algebra of dimension
$96$ use the subscript $g$. On the Monster side the representatives of $C,V$
are both $142$ and that of $K$ is $139+142+165$. The
mixed pairing formula gives
\[
\begin{array}{c|rrrrr}
 &VC&VK&KC&KU&KB\\\midrule
 \dim\Hom_g&5&2&2&0&2\\
 \dim\st_g &1&1&1&0&1\\
 182q_g&863&346&346&-4&362\\
 182q&135&164&164&-4&180\\
 \dim\Hom&1&1&1&0&1
\end{array}
\]
Here $C_g,V_g$ are the kernel and cokernel for the maps
between the module for $M_J$ and $12$. The composite
$V\to K\to C$ of two maps nonzero in the stable category
is nonzero in that category.
Indeed, solving for the module maps and taking the span of
composites through the cover of $C_g$ gives rank $4$ in
$\Hom(V_g,C_g)$. Adjoining the composite through $K_g$ of
representatives of generators of the two spaces of stable
homomorphisms raises the rank
to $5$. Hence $ff^*$ is a nonzero multiple of the composite
$V\twoheadrightarrow N\hookrightarrow C$. In particular
$N\subseteq\im f$ and
\[
             Q=\operatorname{coker}f\simeq\operatorname{coker}k_0 .
\]
If $B$ is nonsimple it has head supported at $H$, as
shown above. Thus the cover of $Q$ is $P_H^s$ for some
$s\ge0$, also when $B$ is simple since then $Q=0$.

Here $s=c_F$. Indeed $k_0k_0^*=0$ since $B$ is a
brick and $K$ is indecomposable and distinct from $B$.
Here $\dim\underline{\End}(K)=1$ by the module for $K$
of length $7$, and the real factors distinguish $K,B$.
After adjoining $P_H^s$ to make $k_0$ surjective, take
$k_0^*$ with zero component in $P_H^s$ for the map of $B$
into the kernel. Its composite into $K$ is nonzero in the
stable category, so the map spans the space of stable homomorphisms
in the calculation of $Q_1,Q_2$ in \S\ref{sev:second}.
Its kernel is $Q^*$, with injective envelope $P_O^s$.
The formula for $[Q_1]+[Q_2]$ there and $a=0$ give the equality.
In particular $t=0$ implies $c_F=0$.

Denote the kernels of the epimorphisms
\[
              F\oplus P_H^s\to U,\qquad
              K\oplus P_H^s\to C
\]
by $P_0,R_0$, respectively. Use the maps above with lifts
of the projective covers of the cokernels. The two kernels
have no projective summands by minimality, as for $M_J$.
Their classes are
\[
        139+175+sP_H,\qquad139+165+sP_H .
\]
There is an exact sequence
\[
 0\longrightarrow R_0^*\longrightarrow
 D\oplus P_{139}\oplus (P_H\oplus P_O)^s
 \longrightarrow P_0\longrightarrow0 .
\]
Here are details of the extension calculation. In the algebra
of dimension $96$ take representatives of generators of the spaces
of stable homomorphisms from $F_g$ to $21$ and from $V_g$ to $K_g$.
For the first
map add the cover of the target to the source and take the
kernel. For the second add the injective envelope of the
source to the target and take the cokernel. After removing
projectives this gives the modules for $P_0,R_0^*$, respectively.
The lengths are $14,16$, with heads
\[
                  5+13+23,\qquad 5+16+19+23 .
\]
From the kernel of the cover of the first module to the second
the linear equations for module maps give dimension $5$, of
which the composites through the cover of the second span $4$.
Taking the pushout of the projective cover sequence along a map
outside this subspace gives a module of length $30$. Splitting off
the projectives
at $5,13,23$ of lengths $13,11,5$ leaves $23$.
These summands can be found by taking maps onto the projectives
which are nonzero on the head, replacing the module each time
by the kernel. Thus $\dim\Ext^1(P_0,R_0^*)=1$ and the middle
term of a nonsplit extension is isomorphic in the stable category to $D$. Subtracting
$[D]$ from $[P_0]+[R_0^*]$ gives exactly the projectives in
the sequence, since $P_{139}=139+165+175$ and the projective
classes are independent.

Suppose now $s>0$. Then $u>0$ since $s=c_F$.
Write $T=T_{142}$ in this argument and $I=\im k_0$.
Dualising the sequence and projecting $R_0$ onto its
component in $P_H^s$ gives epimorphisms
\[
 D\oplus P_{139}\oplus (P_H\oplus P_O)^s
       \longrightarrow R_0\longrightarrow\Omega Q .
\]
Thus $\Omega Q$ has no quotient $T$. The claim is that
$I$ contains the unique $T$-coordinate of $B$.
In the original numbering $d_{DK}(139)=1$, since
$d_{DF}(139)=1$ and $d_{FK}(139)=2$. This gives
$d_{DK}(111)=1$ by trace integrality. The sole intersection
of the columns at $D,J$ is at $111$, so by the parity rule of \S\ref{sev:second} and the
two common constituents of $P_J,P_K$,
$d_{KJ}(111)=d_{KJ}(142)=1$.
Since the columns at $J,T$ meet only at $142$,
$d_{KT}(142)=1$. Compose maps $P_T\to P_K\to P_J$
attaining the minima at $142$, and do the same in reverse.
The sum of the two valuations is $1+1=2=d_{TJ}(142)$, so
both composites attain the minima for the outer pair and
survive reduction. In particular the map from $P_K$ to $P_J$
is nonzero at $T$. Since $\Hom(K,N)=0$, the map
$K\to M_J$ factors through $C$, and $\dim\Hom(K,C)=1$.
Passing to $B$ does not change this coordinate, proving the claim.

$[B]=T+t(H+O)$ with $t\le3$. Indeed $m_{16}m_{12}$
is projective since $m_{16}$ has defect $0$. In the block
its only nonzero coefficients through character $142$ are
\[
 \begin{array}{c|rrrrrrr}
    &105&106&111&115&133&139&142\\\midrule
    &3&3&1&2&16&21&40 .
 \end{array}
\]
Subtracting $P_K+P_{115}$ leaves $38$ at $142$. The two
nonreal covers occur three times each, so $P_{133}$ occurs
$16-6n$ times. Thus $38-6(n+t)-(16-6n)\ge0$.

Since $\Omega Q$ contains the whole $T$-space of $P_H^s$
and lies in its radical, an arrow from $H$ to $T$ would
give a quotient $T$ of $\Omega Q$. Thus every path from $H$ acting
nontrivially on $B$ enters $T$ for the first time from
$O$, if it reaches $T$. This uses the absence of
loops at $H,O$ proved above.
In particular there is an arrow from $H$ to $O$.
Some vector at $H$ in $I$ generates a submodule containing
the $T$-space. Otherwise $I$ has a quotient $T$, since
it has no quotient $O$ by $\Hom(K,U)=0$ and the inclusion
$O\hookrightarrow U$ for $u>0$, and every radical
endomorphism at $T$ acts as zero on its one-dimensional
space. Lift $P_H^s\to Q$ to $B$. Its image together with
$I$ generates $B$, whose head is supported at $H$.
Under the contrary assumption the image must therefore
contain the $T$-space. Restricting the lift to $\Omega Q$
gives a map to $I$ nonzero at $T$, contrary to the absence
of a quotient $T$ of $\Omega Q$. Indeed composition with a quotient $I\to T$ is nonzero since $[I:T]=1$.

Such a path shows that a vector at $O$ in $I$ also generates
a submodule containing the $T$-space. Dually the submodule
generated at $T$ contains a nonzero vector at $H$. This
vector belongs to $I$ and cannot generate the $T$-space,
since every radical endomorphism at $T$ acts as zero.
Hence $2\le[I:H]<t\le3$, so $t=3$ and $s=1$. The head of
$B$ has length at most $2$. If it were simple then
$I\subseteq\radm B$. The path from $I$ would give
$(\radm^3 B)_T\ne0$. Duality and multiplicity $1$ at $T$
then give a nonzero product of six radical maps. Since $B$
has length $7$ it would be uniserial, with the second
factor $H$ to allow the path of length at least $2$ from
$I_H$ to the fourth factor $T$. This contradicts the
absence of a loop at $H$.

It remains to exclude a head of length $2$.
Work in the basic algebra $\Lambda$ with radical $\mathfrak{r}$.
Write $B_i=Be_i$ at vertex $i$. Let $K_i$ be the common
kernel of the actions from $B_i$ to $B_T$, and $J_i$
the space at $i$ generated by $B_T$, for $i=H,O$.
Thus $J_H=(\radm B)_H$ is a line and
$K_O=(\soc B)_O$ has dimension $2$ by the preceding
nonzero actions. Moreover $J_i\subseteq K_i$, and
$\dim K_H=3-\dim J_O$ by duality. Also $J_O\ne0$
since the socle of $B$ is supported at $O$.

Let $W_0=e_H(\mathfrak{r}/\mathfrak{r}^2)e_O$.
Each linear map
\[
        W_0\longrightarrow \Hom_k(B_H/J_H,K_O)
\]
defines a self-extension of $B$. Use its values as the
off-diagonal actions on two copies of $B$, zero on the
other arrows. Since the values kill the radical and have
image in the socle, all paths of length at least $2$ have
zero off-diagonal action. As $B$ is rigid, splitting gives
endomorphisms $b_i$ of the vertex spaces, with $b_T=0$
after subtracting a scalar. For an arrow acting by
$g:B_H\to B_O$ the chosen value is
$g b_H-b_Og$ in function notation. Commutation with all
actions to and from $T$ implies that $b_i$ kills $J_i$
and has image in $K_i$.

If $J_O=K_O$, fix one arrow $g$. Some $v\in B_H\setminus J_H$
has $g(v)\in K_O$ by dimension. The value on $v$ of every
such commutator would lie in $g(K_H)$, of dimension at most
$1$, whereas any vector in $K_O$ is possible. Thus $\dim J_O=1$.
Take $v\in K_H\setminus J_H$. For every arrow $g$,
$g(v)\in K_O$ and $g(J_H)\subseteq J_O$. Modulo $J_O$
the value of the commutator on $v$ is a scalar multiple
of $g(v)$, with the same scalar for all arrows, since
$K_H/J_H$ and $K_O/J_O$ are lines. As the
values on the arrows can be chosen independently, there is only one
arrow from $H$ to $O$.

Now $v$ generates a nonsplit extension of $H$ by $O$.
Indeed the only possible nonzero arrow on $v$ has image
in the socle, and $H$ does not embed. This extension is
self-dual since it is unique up to isomorphism. By duality
it is also a quotient of $B$, contradicting $\End(B)=k$.
This proves $c_F=0$. The sequence for $P_0$ with $s=0$ gives
an epimorphism $D\oplus P_{139}\to G$ since $G$ is the
quotient of $P_0$ by $U$. On eleven vertices
\[
                           [G]=139+175-161 .
\]

\paragraph{Excluding a nonsimple module at $139$.}
Suppose $m>0$. Take $H$ in the head of $D$ and write $O$ for its dual. Use the vanishing on eleven vertices proved
in Appendix~\ref{app:endm},
\[
                  \Ext^1(H,O)=0 .
\]
Let $M_F,M_Y$ be the restrictions of the original covers at $F,Y$.

Write $W=T_{144}$. On eleven vertices $\Ext^1(D,W)=0$,
since in the algebra of dimension $96$ the first syzygy of
$23$ has head $19$ and $W$ corresponds to $18/10$.
The map $\Ext^1(H,W)\to\Ext^1(D,W)$ induced by $D\to H$ is injective since
the kernel omits $W$. Thus $\Ext^1(H,W)=0$ and dually $\Ext^1(W,O)=0$.
Deleting $W$ therefore preserves $\Ext^1(H,S)$ for every
remaining simple $S$ and $\Ext^2(H,O)$. Indeed the two
terms of a minimal projective presentation of $H$ omit
$P_W$ and stay projective. Every map from $\Omega H$
to $S$ after restriction lifts uniquely. The evaluation
from induction is onto and its kernel, supported on $W$,
has no map to $S$. For maps from $\Omega^2 H$ to $O$
first use the same argument on the submodule generated
away from $W$. These maps extend uniquely since the quotient is
filtered by $W$ and $\Hom(W,O)=\Ext^1(W,O)=0$. The assertion
follows by the two cover sequences.

Until $\Ext^2(H,O)$ has been determined, work on the ten
vertices after this deletion, keeping the same letters for
the restrictions. Use the correspondence for the algebra
of dimension $127$ at the beginning of Appendix~\ref{app:endm}.
It uses only the module actions in dimension $96$ and the
formulas for the covers. In particular $B,D,U,G,\Omega N$
correspond in order to $10,23,21,23/13/23,10/16$.
The modules $N,B,D,U$ are still bricks and still have no
maps between distinct ones, since none has $W$ in its
head or socle before restriction. Apply the Hom isomorphism in
Appendix~\ref{app:lifting}, \S\ref{ap:lifting:back}.

Write $d=\dim\Ext^2(H,O)$ and $\ell=d/2$. The mutations below are given by tilting complexes, so extensions in the new hearts are computed by morphisms in the derived category. A right mutation at $H$ gives the heart of objects having old cohomology only in degrees $0$ and $1$, with no submodule $H$ in degree $0$ and degree $1$ filtered by $H$. Indeed the unchanged projectives force all nonzero-degree cohomology to be supported on $H$. For the remaining summand $[P'\to P_H]$ in degrees $0,1$, the triangle of the right approximation then gives vanishing outside degrees $0,1$ for the old cohomology. For an object $W$ satisfying the support condition, the maps of degree $-1$ from this complex give the kernel of $\Hom(P_H,\mathrm{H}^0(W))\to\Hom(P',\mathrm{H}^0(W))$, namely $\Hom(H,\mathrm{H}^0(W))$, since there is no loop at $H$. These conditions conversely give the heart. Its simple modules include $A=H[-1]$ and $O$, the latter unchanged since $\Ext^1(H,O)=0$. Since $\Ext^1(A,O)=\Hom(H[-1],O[1])\cong\Ext^2(H,O)$ in the derived category, with the last extension group taken in the old heart, the extension closure of these simples is equivalent to the category of representations of the quiver with two vertices and $d$ arrows from $A$ to $O$. There are no loops by the preceding argument and the opposite arrow space vanishes by $\Hom(O,H)=0$. Hence the indicated quiver has no paths of length $2$ and there are no further relations. The old derived duality $\dd$ gives the exact duality $J^\vee=(\dd J)[-1]$ on this subcategory.

For $Y=N,B,U,D$ let $V_Y$ be the largest submodule supported at $A,O$, and set $R=V_D$. The modules $Y$, concentrated in degree $0$ for the old heart, belong to the new heart and have no quotient at $A,O$. Indeed every nonsimple one has head supported on $H$ in the old heart, and its socle is supported on $O$. For the four bricks the quotient $Y/V_Y$ is semisimple with only real factors. The head is real since $Y$ has no quotient at $A,O$, and the socle is real by maximality of $V_Y$. Restricting $Y$ to the real vertices in the old heart gives a self-dual module with distinct self-dual composition factors. It is semisimple, since each simple quotient embeds back and splits off by multiplicity $1$. The same real projectives are unchanged by mutation. Thus the radical of this quotient has no real factor and is zero by the socle condition. Write $T=D/R$, the new simple at $139$.

Old duality gives the exact sequence
\[
                 0\to R^\vee\to\dd T\to D\to0 .
\]
Indeed $T$ is concentrated in degree $0$ in the old heart by the cohomology sequence of $R\to D\to T$, and has no quotient $O$. Thus $\dd T$ belongs to the new heart. Applying $\dd$ to that triangle and rotating gives the sequence. For $J$ supported at $A,O$, $\Hom(\dd T,J)=\Ext^1(\dd T,J)=0$ by duality, since for $A,O$ the required vanishings reduce to maps of negative degree, $\Hom(O,T)$, $\Hom(H,T)$ and $\Hom(A,T)$. Therefore
\[
 \Hom(R^\vee,J)\simeq\Ext^1(D,J),\qquad
 \Ext^1(R^\vee,J)\hookrightarrow\Ext^2(D,J).
\]
The stable equivalence gives $\Ext^1(D,Y)=0$ for the four
modules and $\Ext^2(D,D)=0$. Indeed in the algebra of
dimension $127$ the first syzygy of $23$ has head $13$.
Its projective cover $P_{13}$ and the syzygy each have
two factors $23$, so the second syzygy has none. For the
extension with $N$ use duality and $\Hom(10/16,23)=0$.
Every map $D\to Y/V_Y$ lifts to $Y$. For $D$ use the
identity. For the other three modules the simple $T$ is
absent. Consequently $\Hom(R^\vee,V_Y)=0$.

Next extend $\Hom(R^\vee,V_Y)=0$ to $Y=G$.
The epimorphism $D\oplus P_{139}\to G$ above excludes an
old quotient $O$, hence also a submodule $H$ by duality.
Thus $G$ belongs to the new heart and has no quotient on
$A,O$. In the old heart its quotient by the submodule
generated at $139$ is a quotient of $D$ supported on $H,O$.
It is filtered by $H$ alone. Indeed it has no quotient $O$,
and $\Ext^1(H,O)=0$. Since the real projectives are
unchanged, every real coordinate in the new heart is
therefore generated from $139$.

The space of $G$ at $139$ has dimension $2$, and that at
$165$ has dimension $1$ by $[G]=139+175-161$. Some action
from $139$ to $165$ is nonzero and stays so in $G/V_G$.
Since $D$ has simple head $T$ in the new heart and omits
$165$, this gives $\dim\Hom(D,G/V_G)\le1$.

Already on eleven vertices there is a map $D\to M_F$
nonzero at $139$, and hence the same holds after deletion of
$W$.
For the original covers at $D,F$ the sum of the opposite
minima at $139$ is $1$. For the pairs
$(D,T_{139}),(F,T_{139})$ the sums are $2$ and $1$ by the
single common constituent in the first pair and parity. Thus maps
$P_{139}\to P_F\to P_D$ attaining the projected minima
give a composite still nonzero on reduction. Indeed the
valuations of the composite and the reverse composite
sum to $2$. Duality gives a map $D\to M_F$ nonzero
at $139$. It induces a map $D\to G$ nonzero at $139$, since $\Hom(D,U)=0$
and $U$ omits $139$.

Hence $\Hom(D,G)\to\Hom(D,G/V_G)$ is onto.
Also $\Ext^1(D,G)=0$. In the algebra of dimension $127$
the maps from $\Omega(23)$ to $23/13/23$ form a space of
dimension $1$ and factor through the cover of $23/13/23$.
Indeed the inclusion in $P_{23}$ followed by the cover
map is nonzero, and a map is determined by the image of
the generator at $13$. Applying $\Hom(D,-)$ and using the
sequence for $R^\vee$ now gives $\Hom(R^\vee,V_G)=0$.
In the construction of $L$ below, $Y$ ranges over
$N,B,U,D,G$.

The aim is to show that $\Ext^1(D,T)=0$. This requires a fact about the
original projective covers $P_{139}$ and $P_{165}$, unchanged
by the mutation at $H$. Use the unramified splitting ring of
\S\ref{sev:second} and its notation for the sums of opposite
valuations. At $165$ the sum for $P_{139},P_{165}$ is $1$,
by comparison with $P_K$, which meets $P_{165}$ only at $165$
and has sum $1$ with $P_{139}$ there. Take opposite maps
$f:P_{139}\to P_{165}$ and $g:P_{165}\to P_{139}$ attaining
these minima. In the following computation $gf$ means $g\circ f$.

The reduction of $gf$ lies in the radical of $\End(P_{139})$
but outside its socle. Indeed $P_{139}$ has multiplicity-free
character $139+165+175$ and the three trace weights have
valuation $-2$. By Lemma~\ref{lem:orderpair}, a diagonal with
a single nonzero entry $49$ belongs to the order. Its reduction
is nonzero by its unit pairing with the identity, and is
annihilated by the radical since all radical entries are
divisible by $7$. It therefore spans the socle. A lift of
any element of the socle is a multiple of that diagonal plus
$7$ times an element of the order. Its entries modulo $49$
are thus all equal, whereas $gf$ has entry zero at $139$ and
valuation $1$ at $165$. The reduced endomorphism algebra is
local symmetric of dimension $3$. Its radical has dimension
$2$ and nonzero square since the socle has dimension $1$.
Thus $gf,(gf)^2$ give a basis of the radical on reduction.
Both factor through $P_{165}$.

Now $165$ is absent from an extension of $D$ by $T$. Lift a
generator of $D$ at $139$ to the middle term. The submodule
it generates has dimension $1$ at $139$ since all radical
endomorphisms there act by zero. It surjects onto $D$ and
has zero intersection with the kernel $T$. This splits the
extension. The sequence of $R\subset D$ now gives
$\Ext^2(D,R)=0$. Hence $\Ext^1(R^\vee,R)=0$ and
$\Ext^1(R^\vee,D)=0$, the latter by
$\Ext^1(R^\vee,D)\simeq\Ext^2(D,R)$ under old duality.
Write $\dim R=(a,m)$, since the coordinate at $O$ is unchanged.
The Euler form of the quiver on $R^\vee,R$ is $ma+am-dm^2$.
Both Hom and first extension groups vanish, so $a=\ell m$.

If $d=1$, a nonzero arrow gives a common summand of $R,R^\vee$ by ordinary matrix reduction. For a zero arrow the two positive coordinates give a common simple summand. Either contradicts the Hom vanishing. If $d=2$, write $F_1,F_2$ for the two maps $k^m\to k^m$ of $R$, acting on column vectors for this calculation. The pencil $F_1+\lambda F_2$ is regular. Otherwise take a nonzero vector in its kernel over $k(\lambda)$. Clearing denominators and dividing out a common power of $\lambda$ gives a polynomial vector with nonzero constant term. The span $E$ of its coefficients satisfies $F_1E=F_2E$ and $\dim F_1E<\dim E$. Indeed, write the polynomial vector as $\sum_{i=0}^r v_i\lambda^i$. Then $F_1v_0=F_2v_r=0$ and $F_1v_i=-F_2v_{i-1}$ for $1\le i\le r$. For $j=\dim F_1E$, the Euler form on $R^\vee$ and this subrepresentation is $m(\dim E-j)>0$, contradicting the Hom vanishing.

Choose an invertible linear combination of $F_1,F_2$ and use
its inverse to turn the second matrix in the new basis into
an endomorphism. Triangularising this
endomorphism gives a filtration by nonsplit modules of dimension
$(1,1)$. Each isomorphism class in this filtration also occurs
as a quotient, by taking a left eigenvector. The same holds
for $R^\vee$ since its dual filtration has an invertible
direction common to all factors. Every map from $R^\vee$
to $Y$ factors through $V_Y$. Consequently $\Hom(L,Y)=0$ for
every such quotient $L$ of $R^\vee$. The kernel of the quotient
has no nonzero map to $D$ by its filtration, so
$\Ext^1(L,D)=0$ since $\Ext^1(R^\vee,D)=0$.

In the arguments here and below, the dimensions of $\Hom$ and
$\Ext^1$ with a fixed module are upper semicontinuous in the
arrow matrices. Indeed the space of homomorphisms is a kernel, and to compute
$\Ext^1$ one takes the space of off-diagonal blocks satisfying
the relations on an extension, modulo the changes of splitting.
The dimensions of this kernel and of $\Hom$ are upper
semicontinuous and the rank of the map giving changes of
splitting is lower semicontinuous. These calculations are
in the full algebra, with the modules supported at $A,O$
extended by zero elsewhere.

Hence there are infinitely many pairwise nonisomorphic bricks
$L$ on the projective line with
$\Hom(L,Y)=\Hom(L^\vee,Y)=\Ext^1(L,D)=0$ for every $Y$.
Indeed duality interchanges the vertices and acts on the
arrow maps by transposition followed by an invertible linear
change of arrows. Thus one can exclude the finite exceptional
set and its image under duality.

Suppose $d>2$. For a submodule of $V_Y$ of dimension $(c,j)$
the vanishing $\Hom(R^\vee,V_Y)=0$ gives $c\le\ell j$ by
the Euler form. Choose a positive integer $p$ divisible by $m$ with
$(\ell^2-1)p>\max_Y[V_Y:O]$. For a general representation
$L$ of dimension $(p,\ell p)$, specialisation to
$(R^\vee)^{p/m}$ gives $\Hom(L,Y)=\Ext^1(L,D)=0$ by
semicontinuity. Duality also takes a general representation to a general one of the reversed dimensions, by transposition and an invertible linear change of arrows. For a map $L^\vee\to V_Y$ fix its second
component of rank $j$ and write $y=[V_Y:O]$. The common
inverse image of its image under the $d$ arrows of $V_Y$
has dimension $c\le\ell j$. Thus rank $0$ gives only the
zero map. For $j>0$ the $d$ composites with the arrows of
$L^\vee$ must factor through one map to this space of
dimension $c$. The codimension is at least
\[
 \ell p(dj-c)\ \ge\ \ell^2pj\ >\ j(p+y-j),
\]
greater than the dimension of the choices for the second
component. Hence $\Hom(L^\vee,Y)=0$ generically as well.

For a proper subrepresentation of $L^\vee$ with $c>0$,
$j<p$ and $c\ge\ell j$, the difference between the number
of conditions and the dimension of the two Grassmannians is
\[
 dc(p-j)-c(\ell p-c)-j(p-j)\ge(\ell c-j)(p-j)>0 .
\]
Thus $c<\ell j$ for every nonzero proper subrepresentation
in general. Applying this to kernel and image proves that
every nonzero endomorphism is invertible. Since
$d\ell p^2>(\ell^2+1)p^2$, there are infinitely many
isomorphism classes.

The next step is to show that the images of these modules $L$ satisfy
the conditions of the finiteness result below. This will
exclude $d\ge2$. Write $X$ for the module without projective
summands corresponding to $L$ over the algebra of dimension
$127$. These $X$ are pairwise nonisomorphic indecomposables.
Indeed the bricks $L$ are nonprojective, since a nonsimple
indecomposable projective over a symmetric algebra has a
nonscalar endomorphism through its socle.

For $Y=N,B,U,D,G$,
\[
         \Hom(L,Y)=\Hom(Y,L)=\Ext^1(Y,L)=0.
\]
The first vanishing follows from the choice of $L$, the
second from the absence of quotients on the pair, and the
third by old duality from $\Hom(L^\vee,Y)=0$.
Also $\Ext^1(L,D)=0$ by construction.
Thus neither the head nor the socle of $X$ contains $10,21,23$.
The claim is that $\Hom(X,23/13/23)=0$. Every map factors through
a projective
and lifts to the cover $P_{23}$. The lift has image in
$\Omega(23)$ since $X$ has no quotient $23$.
The resulting map to $\Omega(23)$ again factors through
a projective by Tate duality and $\Hom(23,X)=0$. It therefore
misses the simple head $13$ of $\Omega(23)$, since otherwise
a lift to $P_{13}$ through the projective cover of $\Omega(23)$ would be surjective and split. Hence the original map
lands in the socle $23$, proving the claim.

For $d=2$ take $p=1$. Write $x=[X]$, $w=C_{127}^{-1}x$ and $\gamma=(\ell-1)p/2$.
The class $[L]=-pH+\ell p O$ in the old basis pairs with
each self-dual class as $\gamma(H+O)$ does, since old duality
preserves the form. The inverse Cartan pairing is unchanged by
the derived equivalence, as it is dual to the pairing on
projectives. Use the ordinary representatives
\[
    [B]=142-133,\quad [U]=161,\quad [D]=139,\quad
    [G]=139+175-161 .
\]
By projection on the ten vertices as in Appendix~\ref{app:endm},
where the additional equation on projective characters is equality
of the coefficients at $144$ and $133$,
the mixed formula for maps from $L$ to these four modules gives
\[
        266(w_{10},w_{21},w_{23},2w_{23}+w_{13})
                     =\gamma(-16,52,-48,-42).
\]
In fact the Hom spaces are zero on both sides.
Therefore $266w_{13}=54\gamma$ and
$x_{23}=w_{10}+w_{21}+3w_{23}+2w_{13}=0$.
Since both first extension groups between $X$ and $23$
vanish, the cover and envelope sequences now give
\[
         \Hom(\Omega(23),X)=\Hom(X,\Omega^{-1}(23))=0 .
\]
The head of the syzygy and the socle of the cosyzygy are
both $13$, excluding $13$ from both ends of $X$.

As in Appendix~\ref{app:endm} take an extension
\[
                   0\to B\to V\to N\to0
\]
in the old heart whose syzygy $\Omega V$ corresponds to $16$.
Use the epimorphism $10/16\to10$, nonzero in the stable
category, and its kernel $16$.
The extension stays exact after mutation since all three
terms have no submodule $H$. This gives
$\Hom(V,L)=\Hom(L,V)=\Ext^1(V,L)=0$. Thus
$\st(L,\Omega V)=0$ by stable duality and
$\st(\Omega V,L)=0$ by the extension vanishing. Here
$\Omega V$ after mutation denotes the syzygy in the new
heart. Hence $16$ too is absent from the head and socle of
$X$. Applying $\Hom(L,-)$ to a cover sequence of $V$
gives the mixed invariant
\[
 w_{16}=q(L,\Omega V)-\dim\ph(L,\Omega V)=-q(L,V).
\]
Indeed all maps into the cover land in $\Omega V$, and these
maps give exactly the projective factors. The equality $[V]=142$
gives $266w_{16}=-10\gamma$.

Finally let $Y_0$ be the restriction of $M_Y$ to these ten
vertices. There is no map $D\to M_Y$ since $182q(D,M_Y)=40$ on both
sides and there is no map from $23$ to the corresponding module
in dimension $96$. Thus $M_Y$ has no submodule $H$. This module
in dimension $96$ also has zero coordinate at $18$, while $18/10$
is generated at $18$. Hence $\st(W,M_Y)=0$. A monomorphism from
$W$ factoring through a projective would split off its injective
envelope from $M_Y$, which has no projective summand. Hence restriction preserves $\Hom(H,M_Y)=0$
by induction as before, so $Y_0$ belongs to the new heart.

Projection gives $266q(L,Y_0-N)=-14\gamma$, whence
\[
                  w_{10}+w_{13}+w_{16}=-2q(L,Y_0-N).
\]
Since $\Hom(L,N)=0$, the rank calculation for the cone of
$N\to Y_0$ in Appendix~\ref{app:endm} gives
$\rk(u_5\mid X_5)=x_5/2$. This calculation uses only the
module correspondence on ten vertices. Finally
$2x_{19}-x_5-2x_{21}+4x_{13}=0$ by multiplication by $C_{127}$.
Indeed the linear form on the columns has entries $5,7,1,0,6$
at $10,13,16,21,23$ and vanishes elsewhere. This establishes
all the conditions of the finiteness result below, contradicting
the infinitely many $X$. This proves $d=0$ on ten vertices
and hence on eleven vertices as well.

Now work on the eleven vertices.
For the two mutations on eleven vertices use the same
notation $A,V_Y,T,R=V_D$. The description of the first heart
and the proof of $\Hom(R^\vee,V_Y)=0$ for $Y=N,B,U,D$
apply on these vertices too. In fact the spaces of stable
homomorphisms from $\Omega(23)$ to the four modules for $N,B,U,D$
in the algebra of dimension $96$ vanish. For $B$ the unique
map up to scalar factors through the projective cover, and
for the three simples use the head $19$. These are all the
first extensions used for that Hom vanishing.

The calculation on six vertices applies when $m>0$ and $\Ext^1(H,O)=\Ext^2(H,O)=0$, and also when $m=n=t=u=0$. In the latter case the Monster heart is unchanged. On the six vertices denote the two nonreal simples by $A,C$. They are $H[-1],O[1]$ in the first case and $H,O$ in the second. Write $\eta=1,-1$ respectively.

\paragraph{The stable equivalence on six vertices.}
In the first case the category filtered by $A,O$ after the first mutation is semisimple. As $V_D^\vee$ has an $A$ summand and $\Hom(V_D^\vee,V_Y)=0$, each $V_Y$ for $Y=N,D,B,U$ is a sum of copies of $O$. The sequence
\[
 0\longrightarrow V_Y\longrightarrow Y\longrightarrow T_Y\longrightarrow0
\]
is a universal extension of its semisimple real quotient by copies of $O$, since $\Hom(Y,O)=\Ext^1(Y,O)=0$. Here the extension group equals $\Hom(A,Y)$ by old duality. Thus the connecting map $\Hom(V_Y,O)\to\Ext^1(T_Y,O)$ is an isomorphism. A decomposition of $T_Y$ would decompose the universal extension and hence $Y$, since under the connecting isomorphism a basis of extension classes can be chosen separately for each summand. Thus $T_Y$ is simple. Left mutation at $O$ now makes all four modules simple. The simple at $144$ is unchanged since $\Ext^1(H,T_{144})=0$ and dually $\Ext^1(T_{144},O)=0$. In both cases this gives $x_1=x_2=x_3=0$ from the real factors of $U$.

For $F_4(2){:}2$ take the unshifted left mutation at $10$, delete $18$ corresponding to $T_{144}$, and take the unshifted right mutation at $10$. Then $N,U,D$ correspond to $12,21,23$. Delete these three, take a common cosyzygy and then the unshifted right mutation at $11,13,16$. The module for $B$ becomes simple at $13$. Delete it. In the order $5,10,11,16,19,24$ the Cartan matrix is
\[
 C_g=\begin{pmatrix}
 4&0&0&1&2&2\\
 0&2&1&0&0&1\\
 0&1&2&0&0&0\\
 1&0&0&3&1&1\\
 2&0&0&1&2&1\\
 2&1&0&1&1&3
 \end{pmatrix},\qquad\det C_g=37 .
\]

On the Monster side the real projectives are unchanged.
In the shifted case each old real simple $T_j$ is replaced
first by the universal extension of $H^{a_j}$ by $T_j$, where
$a_j=\dim\Ext^1(H,T_j)$, then by the universal extension of
this module by $O^{a_j}$. Indeed inclusion of $T_j$ in the
first extension induces an isomorphism on $\Ext^1(-,O)$
since $\Ext^1(H,O)=\Ext^2(H,O)=0$. Thus the extension of
$T_j$ by $O^{a_j}$ dual to the first extension lifts uniquely
as an extension class across $H^{a_j}$. The dual of the resulting
three-step filtration gives the same two extensions up to choice
of bases and hence the same lift. Thus the new simple is
self-dual. The old derived duality interchanges $H[-1],O[1]$
and is exact on the final heart. By duality of projective
and simple bases the two changed projective classes are
\[
              -P_H+\sum_j a_jP_j,\qquad -P_O+\sum_j a_jP_j .
\]
At $133,139,142,161,144$ the coefficients $a_j$ are $n,m,t,u,0$ respectively by the four simple modules and $T_{144}$. On either side the pairing of module classes by the inverse Cartan matrix will be denoted by $q$ with subscript $g$ for $F_4(2){:}2$. As in Appendix~\ref{app:sevm13}, compute $q$ by orthogonal projection. Interchange $105,106$ if necessary so that $H=105^0$ and $O=106^0$. The space spanned by the six projectives has basis
\[
\begin{array}{ll}
 156+170,&170+187+188,\\
 165+175+187+188,&156+163+170+187,\\
 -105+188,&-106+188.
\end{array}
\]
Indeed the coefficients at the five omitted projectives in $P_H-105+188$ and $P_O-106+188$ are $n,m,t,u,0$ by the unitriangular columns, $r_{144}=r_{133}$ and $x_1=x_2=x_3=0$. These coefficients cancel in the shifted case and are zero in the other. The last two basis vectors pair with $A,C$, respectively, by $\eta$, the other pairings with $A,C$ being zero.

Write $M_F,M_Y$ for the restrictions of the original projective covers at $F,Y$ to the eleven vertices also when $m=0$. Write $e$ for the sum of the six idempotents on the Monster side. Use
\[
 X=M_F e,\quad D_0=P_{139}e,\quad S=P_{133}e,\quad
 U_0=P_{161}e,\quad Y_0=M_Y e
\]
where the calculation uses $M_F,M_Y$ directly, without passing to a middle homology. For $m>0$ both remain concentrated in degree $0$ under the two mutations. Indeed for $D$ mapping to these two modules the formula for the mixed pairing gives
\[
 \dim\Hom(D,M_F)=1,\qquad \Hom(D,M_Y)=0,
\]
with $182q$ on both sides equal to $160,40$, respectively.
The construction of the map $D\to G$ shows that a nonzero map
$D\to M_F$ is nonzero at $139$. Since $D$ has a quotient $H$, neither target contains a submodule $H$. By duality neither has a quotient $O$. These are the two conditions for remaining in degree $0$ under the successive mutations.

Use the corresponding modules without projective summands. By Lemma~\ref{ap:lifting:lem:proj} the restrictions of the omitted projectives have none. A module without projective summands which stays in the new heart still has no projective summand. Indeed such a summand would be a perfect direct summand in the old derived category, hence a module of finite projective dimension. It would be projective since the old algebra is self-injective.

In the space spanned by the six projective classes above the representatives of $X,D_0,S,U_0,Y_0$ are
\[
 175,\qquad 165+175,\qquad 163,\qquad
 175+188,\qquad 163+170+i(175+188)+jP_{165}
\]
with $0\le i\le3$, $0\le j\le1$. The modules corresponding to $X,D_0,Y_0$ have layers $16$, $16/16$, $5/(19+24)/5$ from the head. To obtain the modules corresponding to $S,D_0,U_0$ start with the projectives at $12,23,21$ at their deletion and apply the remaining operations to their restrictions. For $X,Y_0$ start at dimension $96$ with the modules for $M_F,M_Y$ themselves. The resulting modules for $S,U_0$ have layers
\[
 (10+11+19+24)/(2(5)+10+16)/(19+2(24))/5,\qquad
 (5+16)/(19+24)/(5+16)/24 .
\]
This gives $37q_g(S_g,Y_{0,g})=57$ for $F_4(2){:}2$ and $37q(S,Y_0)=20-8i$ for the Monster, where the subscript $g$ denotes the corresponding modules. Thus $i=0$ by the congruence modulo $37$. The two values of $37q(X,X)$ are both $16$, so $\dim\End X=1$ since its corresponding module is simple. It is self-dual with just one real factor $T_{165}$ of multiplicity $1$. Also $[D_0]=2[X]$ because each basis vector above has equal coefficients at $165$ and $175$. If $m>0$, $D_0$ has a quotient $A$. Indeed $\Ext^1(D,A)=\Hom(D,H)\ne0$ in terms of the original head of $D$, and restriction removes the head of $P_{139}$ but preserves the quotient $A$ of its radical. Consequently $X$ is nonsimple in this case.

\paragraph{A quotient of $X$.}
Suppose $X$ is nonsimple. Let $J_X$ be the submodule generated at its unique real coordinate and $Q=X/J_X$. Since $T_{165}$ would split off if it were a quotient of $X$, $Q\ne0$. The map from $X$ onto each nonzero summand of $Q$ is nonzero in the stable category. Indeed compose the projection onto that summand with a simple quotient. A nonzero map from $X$ to a simple cannot factor through a projective since the projective cover of that simple would split off $X$. The same observation excludes any projective summand of $Q$. Also $\Hom(Q,X)=0$, since every endomorphism of $X$ is scalar and a map factoring through $Q$ kills $J_X\ne0$.

The required vanishing is $\Ext^1(Q,D_0)=0$. For the corresponding modules $16,16/16$ the ordinary Hom dimension is $1$ and the first extension group vanishes. Both values of the scaled pairing are $32$, so $\dim\Hom(X,D_0)=1$ as well. The claim is that restriction to $J_X$ gives an isomorphism on Hom into $D_0$.

For this calculation use the valuation sums of the Monster calculation in \S\ref{sev:second}. Denote the covers at $139,165$ by $P_V,P_R$ locally. Their opposite minima have sum $1$ at $165$ by the parity equations with $P_K$, and hence also at $175$. The sums for $P_F,P_R$ and $P_F,P_V$ at $175$ are $2$ and $1$ respectively, by the sole intersection of $P_F,P_R$ and parity. Composing maps
\[
                 P_R\longrightarrow P_F\longrightarrow P_V
\]
attaining the minima at $175$ gives a map supported there with valuation $1$ above the minimum for $P_R,P_V$. Indeed the excess and its reverse are equal by taking adjoints, and their sum is $2+1-1=2$. By Lemma~\ref{lem:orderpair} the intersection with this component is $7$ times the projection. Indeed the characters of $P_R,P_V$ are multiplicity-free and the coefficients of the matrix traces have valuation $-2$. Thus if the opposite projections have valuations $a,b$ with $a+b=1$, the intersection in the first direction has valuation $2-b=a+1$. Thus this composite generates the intersection and is nonzero on reduction by saturation. The map $X\to D_0$ so obtained is nonzero at $165$, since both real projectives are unchanged.

Recall the opposite maps $f:P_V\to P_R$ and $g:P_R\to P_V$
used in proving $\Ext^1(D,T)=0$ above. The calculation
of $gf$ used only the original real projectives, so it
applies also when $m=0$. On reduction
$(gf)^2\ne0$, so $gfg\ne0$, with $gf=g\circ f$. Thus
precomposition by the radical endomorphism $fg$ of $P_R$
is nonzero on $\Hom(P_R,P_V)$. It is nilpotent and this
space has dimension $2$, so it has rank $1$. A map
$J_X\to D_0$ must send the generator to its kernel line
since the $165$-space of $X$ has dimension $1$. This bounds
the dimension by $1$, and the nonzero restriction already
obtained proves the isomorphism. The exact sequence for
$J_X\subseteq X$ gives the required vanishing.

\paragraph{The rank at vertex $5$.}
Let $Z$ be the corresponding module without projective summands for $Q$ over the algebra with Cartan matrix $C_g$, and let
\[
          [Z]=(v,h,j',t',g,f),\qquad z=\eta([Q:A]+[Q:C]).
\]
The module $Z$ has no quotient $16$, since $\Hom(Q,X)=0$ and an epimorphism from $Z$ to a simple module is nonzero in the stable category. Each indecomposable summand of $Z$ has $16$ in its socle by the nonzero stable homomorphisms from $X$ to the summands of $Q$. For a module $T$ let $T_g$ denote its corresponding module. Direct multiplication by $37C_g^{-1}$ and projection in the ordinary basis above give
\[
\begin{array}{c|rrrrrr|r}
 T&\multicolumn{6}{c|}{37C_g^{-1}[T_g]}&37q(Q,T)/z\\\hline
 X&3&4&-2&16&-8&-6&-2\\
 S&11&27&5&-3&20&15&5\\
 U_0&8&-14&7&18&-9&21&7\\
 Y_0&17&-2&1&-8&4&3&1
\end{array}
\]
The last column is independent of $j$ since $Q$ omits $165$. Subtracting the dimensions of the spaces of stable homomorphisms in the mixed identity of Appendix~\ref{app:sevm13} gives
\[
 \dim\ph(Z,T_g)=q_g(Z,T_g)-q(Q,T)+\dim\ph(Q,T),
\]
where $\ph$ denotes the space of homomorphisms which factor through projective modules. In particular the row for $X$ evaluated on $[Z]$ is $-2z$.

Use right modules and compose paths from left to right. The arrows are
\[
\begin{gathered}
 5\xrightarrow{a}19\xrightarrow{b}5,\quad
 5\xrightarrow{c}24\xrightarrow{d}5,\quad
 24\xrightarrow{p}16\xrightarrow{q'}19,\\
 10\xrightarrow{\ell}11\to10,\qquad
 10\xrightarrow{r}24\xrightarrow{s}10,\qquad
 b_0:16\to16 .
\end{gathered}
\]
The relations used below on modules without projective summands are
\[
\begin{gathered}
 pq'=6da,\quad dab=dcd,\quad abc=cdc,\quad ba=0,\\
 bcda=cdab=dabc=dcdc=sr=rs=cs=s\ell=rd=rp=pb_0=0 .
\end{gathered}
\]
For $Y_{0,g},S_g,U_{0,g}$ respectively the matrices of the projective cover followed by the injection into the injective envelope are
\[
 (ab+2cd),\qquad
 \Phi=\begin{pmatrix}0&0&6a&2c\\0&\ell&0&r\\5s&0&0&3dc\end{pmatrix},
 \qquad
 \Psi=\begin{pmatrix}5q'b&2b_0\\4d&6p\end{pmatrix}.
\]
The rows of the three matrices correspond to the socle constituents $(5),(5,10,24),(16,24)$ and the columns to the head constituents $(5),(10,11,19,24),(5,16)$ respectively. Use the bases specified below for the successive mutations, starting with the path basis in dimension $96$. For each arrow write a basis of the radical square at that pair in reduced row echelon form. Take the coordinate vector at the unique column containing no leading $1$, omitting the identity column at $16$. Multiply the representatives of $q',b_0$ by $6,5$, respectively. Multiplication gives the relations modulo the socle, which annihilates $Z$.
To verify the matrices, generate the image of each of the three maps in the sum of projectives at the socle vertices by closing its columns under right multiplication. The spaces of maps from these images to $Y_{0,g},S_g,U_{0,g}$ have respective dimensions $2,5,3$ by the arrow equations. In each space a linear combination has full rank at every vertex, as one finds by trying the coefficients in $\mathbb{F}_7$. Thus the images are the required modules. Their heads and socles give the indicated covers and injective envelopes. The rank of the resulting map on $Z$ from the spaces at the socle vertices to those at the head vertices is $\dim\ph(Z,T_g)$ for each corresponding target $T_g$. Indeed the dual map under the symmetric pairing is induced on $\Hom(Z,-)$ by the composite, and every projective factorisation lifts through the cover.

Since $2[Y_{0,g}]=[P_5]-[16]$, the first matrix has rank $v/2+\dim\ph(Q,Y_0)$ on $Z_5$. Its square vanishes by the relations, so $v=2l$ and
\[
           L=\im(ab+2cd)=\ker(ab+2cd),\qquad \dim L=l .
\]
Twice the row for $S$ plus $5$ times the row for $X$, and twice the row for $U_0$ plus $7$ times that for $X$, give respectively
\[
                  \rk\Phi\ge l+h+t',\qquad
                  \rk\Psi\ge l+2t'-g .
\]
Here the last entries cancel for either sign of $z$. Only nonnegativity of the dimensions of the maps through projectives on the Monster side is needed.

\paragraph{The ranks at $16$ and $19$.}
The absence of a quotient $16$ implies that $p$ is onto and $b_0$ acts by zero. Indeed $Z_{16}$ is generated by the image of $p$ under the loop, and $pb_0=0$. The claim is that
\[
                         \ker p=\im dc+\im r .
\]
The inclusion from right to left uses $rp=0$ and $dcp=0$. Indeed the space from $24$ to $16$ has dimension $1$, spanned by the arrow $p$, hence its radical-square subspace is zero. For the other inclusion, the injective envelope of $16/16$ is $P_{16}$ and its cosyzygy has layers $16/19/5/24$. All maps from $Z$ to it land in $19/5/24$. Such a map is determined by a functional on $Z_{24}$ killing $\im dc+\im r$. Conversely every such functional works, with the components at $5,19$ obtained by precomposing with $c,bc$. Indeed $abc=cdc$ and $q'bc=0$ since $pq'bc=6dabc=0$ and $p$ is onto. Every such map lifts through $P_{16}$ by $\Ext^1(Q,D_0)=0$. At $24$ the lift gives a functional factoring through $p$, since $p$ takes the single $24$ coordinate of $P_{16}$ isomorphically to its socle and this coordinate maps onto that of the cosyzygy. This proves the claim.

Write
\[
 \alpha=\rk cda,\qquad\beta=\rk cdc,\qquad k_0=\rk dcd,\qquad
 \sigma=\rk s,\qquad e_0=t'-\rk cp .
\]
Both $da,dc$ kill $\ker p$, as does $s$. For $u'=ab+2cd$ on $Z_5$,
\[
        \im ab+\im cd=L,\qquad u'a=2cda,\qquad u'c=3cdc .
\]
Indeed the two images are killed by $u'$ and their sum contains its image. The simultaneous rank of $(a,c)$ on $L$ is $\alpha+\beta$, since $\im ab$ contributes the pure second component $\im cdc$. Since $da,dc$ kill $\ker p$, the map $(u'a,u'c)$ factors through $cp$, so $\alpha+\beta\le t'-e_0$.

In $\Phi$ the row at $10$ has rank at most $h-\sigma$ since $s\ell=sr=0$. Allow $\sigma$ for a complement of $\ker s$ at $24$ and $l$ for a complement of $L$ at $5$. On $L$ the first row contributes $\alpha+\beta$ and includes $\im cdc$ in the last column. The remaining contribution from $\ker s$ is at most $e_0-\sigma$ since $dc$ kills $\ker p$, $\im c\subseteq\ker s$ and $\dim p(\ker s)=t'-\sigma$. It is also at most $k_0$, since $ydcd=0$ implies $yd\in L$ by $du'=3dcd$ and then $ydc\in\im cdc$. Finally $dcd$ kills $\im c+\ker p$, so $k_0\le e_0$. The lower bound on $\rk\Phi$ forces
\[
                \sigma=0,\qquad k_0=e_0,\qquad
                \alpha+\beta+k_0=t' .
\]
$\rk q'=\rk da=\alpha+k_0$. Indeed on $\im c$ the rank of $da$ is $\alpha$, while $dab=dcd$ has rank $k_0$ and kills $\im c$. For the upper bound, $\im c+\ker p$ has codimension $e_0=k_0$ at $24$, and $da$ kills $\ker p$. The positive socle multiplicity $t'-\rk q'$ at $16$ is therefore $\beta>0$.

The rank of $\Psi$ is $t'+k_0$ because $p$ is onto, $b_0=0$ and $\im q'b=\im dab=\im dcd=(\ker p)d$. Hence
\[
                         g\ge l+t'-k_0=l+\alpha+\beta>l+\alpha .
\]
On $Z_{24}$ the kernel of $(da,dc)$ equals $\ker p$. Indeed the rank on $\im c$ is $\alpha+\beta$ by the simultaneous rank above, and postcomposing the first component with $b$ contributes a further $k_0$.

On $Z_5$, $\ker ab\cap\ker cda=L$. For the reverse inclusion to $L\subseteq\ker ab\cap\ker cda$, let $x$ be in the intersection. Then $xcdc=xabc=0$, so $xc\in\ker p$. Write $xc=y dc+y' r$. Since $rd=0$,
\[
                 xu'=2y dcd=\tfrac23 ydu'.
\]
Thus $x-\tfrac23yd\in L$ is killed by $cd$, giving $xcd=\tfrac23 y dcd=\tfrac23 xcd$. It follows that $xcd=0$ and $x\in L$.

Since $ba=bcda=0$, $\im b\subseteq L\cap\ker a$. This last space has dimension $l-\alpha$, and $cda$ embeds $\ker ab/L$ in its image, so $\rk ab\ge l-\alpha$. Thus $\im b=\im ab$. Now $\rk a\le l+\alpha<g$ by restriction to $L$, and $\im q'\subseteq\im a$ by $pq'=6da$. A complement of $\im a$ at $19$ can be chosen in $\ker b$ since $\im b=\im ab$. These are all arrows at $19$, so this splits off a nonzero sum of copies of the simple $19$, contradicting the socle condition at $16$ on every summand of $Z$.

This proves that $X$ is simple at $165$. The quotient of $D_0$ obtained for $m>0$ is therefore impossible.

\paragraph{The calculation on five vertices.}
Here are the changes of algebra used to reach dimension $127$. After left mutation at $10$ and deletion of $18$ for $T_{144}$, take the following shifted mutations in order and finish with unshifted right mutation at $16$.
\[
\begin{gathered}
 R(5,11,21,24),\quad L(11,16,19,21),\quad L(11,13),\\
 L(5,10,11,16,19,21,24),\quad R(11,12,16,19,21),\quad L(5,11,16,19,24).
\end{gathered}
\]
The successive dimensions, including the last unshifted mutation, are $144,146,191,179,135,108,127$. The determinant is $266$.

Here is a presentation of the algebra of dimension $127$ so
that the calculations here and in Appendix~\ref{app:endm} can
be made in the same bases. The arrows, in the order used for
paths of equal length, have the following sources and targets.
\[
\begin{array}{c|rrrrrrrrrrr}
 &a&b&c&d&e&f&g&h&i&j&k\\ \midrule
 \text{source}&5&10&10&11&12&12&13&13&13&16&16\\
 \text{target}&16&13&16&24&10&11&10&21&23&10&10\\[2pt]
 &l&m&n&o&p&q&r&s&t&u&\\ \midrule
 \text{source}&16&16&16&19&21&21&23&24&24&24&\\
 \text{target}&11&19&24&5&5&13&13&10&12&21&
\end{array}
\]
Write paths from left to right. The following paths are zero.
\[
\begin{gathered}
 al,cm,du,eb,ant,dsb,dte,eck,ecl,fds,gcl,jbi,\\
 jcl,kcl,ldt,ntf,oaj,oam,rgc,rhp,sbi,sck,\\
 ajbg,bgbh,bgbi,dscn,dtfd,fdtf,gbgc,gbhp,gcnt,\\
 jbgb,jcnt,qgbg,qgbi,rgbg,rgbh,scnt,tfdt,bgbgb,gbgbg.
\end{gathered}
\]
The other relations are
\[
\begin{gathered}
 ak=2aj,\quad cj=bg,\quad hq=5gb,\quad ir=5gb,\\
 kb=2jb,\quad uq=5sb,\quad ans=4aj,\quad cnu=4bh,\\
 ecn=6fd,\quad gck=2gbg,\quad hpa=gc,\quad jck=2jbg,\\
 kck=jbg,\quad kcn=5ld+2jcn,\quad lds=4jbg,\\
 nsb=4jb,\quad nte=jbg,\quad paj=3qg,\quad sbg=4te,\\
 scl=3tf,\quad amoa=5ajc,\quad bgcn=cld,\\
 gcns=4gbg,\quad jcns=4jbg,\quad moan=2ld+5jcn,\\
 nscn=2ld+4jcn,\quad pamo=qhp,\quad scns=3te,\\
 upan=3scn,\qquad panup=qhp .
\end{gathered}
\]
The following choices of bases give these arrows from
the algebra of dimension $96$. Work separately at each ordered
pair of vertices. Start with the path basis above in increasing
order. In a corner use the same bases at the surviving pairs.
In an opposite algebra use the same order of the basis at the
reverse pair. Compute left mutations by right mutations in
the opposite algebra and duality. Use the shifts in
Appendix~\ref{app:lifting}, \S\ref{ap:lifting:applications}.

At a right mutation use $Q_i=[U_i\to P_i]$ as in that
appendix, and $Q_i=P_i$ for the unchanged summands.
To form $U_i$ restrict $P_i$ to the unchanged vertices.
At each such vertex form the matrix whose rows are the
products of basis vectors of the restriction with basis
elements of the radical of the corner. Reduce it to reduced
row echelon form. For the generators modulo the radical take
the coordinate vectors at the columns containing no leading $1$.
They give the maps of projectives into $P_i$ by evaluation.
Order the resulting summands by vertex and then by coordinate.

Use $\Hom(Q_j,Q_i)$ in the homotopy category as the space
of paths from $i$ to $j$. For a chain map list the images
of the projective generators, first in degree $0$ and then
in degree $1$, in each degree following the order of the summands.
Within each image use the bases of paths in the same order
on the summands of the target. Solve the commutation
equations by reduced row echelon form in this order. Set
one free variable to $1$ and the others to $0$, taking
the free variables in order. On a diagonal space first take
the identity and subtract from each solution its scalar
multiple of the identity on the head of $P_i$, in degree
$1$ for a changed summand and degree $0$ otherwise.
In each space pass to the quotient by the null-homotopic
chain maps and take successive linearly independent classes
in the indicated order. For multiplication compose representatives
and express their classes in these bases. The diagonal basis
elements other than the first and all off-diagonal elements
span the radical.

In the last algebra write a basis of the radical square
at each pair in reduced row echelon form. Take the coordinate
vectors at the columns containing no leading $1$ as arrows
$a_0,\ldots,u_0$ in the indicated order. For the
two arrows $j_0,k_0$ use increasing column order. Replace
$k_0$ by $j_0+4k_0+2n_0s_0$, then multiply the
arrows in order by
\[
          5,6,3,1,6,2,2,1,1,4,2,1,3,1,1,1,1,1,1,1,1 .
\]
Starting with the trivial paths, multiply
on the right by each possible arrow in order of increasing length
and then lexicographically. At each pair of vertices express a
dependent product in the preceding independent products. This
gives the relations above after omitting paths containing a
shorter left-hand side. Conversely the relations reduce paths
strictly in this order. To check independence, for each ordered
pair of left-hand sides $v,w$ take each nonempty proper suffix
of $v$ which is a proper prefix of $w$. In the resulting path
reduce first at $v$ and then, separately, first at $w$.
Continuing in each case with the leftmost possible substitution
gives equal coefficients in all $368$ cases. There are no
inclusions, so induction in the path order gives a unique
expression. The numbers of paths avoiding the $71$ left-hand sides
are $10,21,37,36,16,4,2,1$ in lengths $0$ through $7$, with none
of length $8$. Counting these paths by their initial and final vertices gives the
Cartan matrix, in increasing order of the vertices,
\[
 C_{127}=\begin{pmatrix}
 4&1&0&0&1&3&2&2&0&2\\
 1&5&1&1&2&4&0&1&1&2\\
 0&1&2&1&0&1&0&0&0&1\\
 0&1&1&2&0&1&0&0&0&1\\
 1&2&0&0&3&1&0&2&2&1\\
 3&4&1&1&1&7&2&2&0&3\\
 2&0&0&0&0&2&2&1&0&1\\
 2&1&0&0&2&2&1&4&1&2\\
 0&1&0&0&2&0&0&1&3&0\\
 2&2&1&1&1&3&1&2&0&3
 \end{pmatrix}.
\]

Let $I=\{10,13,16,21,23\}$ and let $e$ be the sum of the other five idempotents. Up to isomorphism, only finitely many nonprojective indecomposable modules $X$ satisfy the following conditions. No simple module in $I$ occurs in the head of $X$, none in $I\setminus\{16\}$ occurs in its socle, and $\Hom(10/16,X)=0$. The endomorphism $u_5$ of the space at $5$ specified below has rank $x_5/2$ and
\[
              2x_{19}=x_5+2x_{21}-4x_{13},\qquad x_i=[X:i].
\]
When $16$ is also absent from the socle the Hom condition is automatic, since the socle restriction excludes nonzero maps from $10/16$.

The largest submodule $J$ supported on $I$ is a sum of copies of $16$. Indeed the spaces of paths from $13,21,23$ to $16$ have respective bases $gc$, $pa,qgc$ and the empty set. All these paths factor through $e$ since $gc=hpa$ and $qgc=qhpa$. Thus no vector of $J$ at these three vertices could generate a submodule with the required socle. On $10,16$ there are no loops, one arrow from $10$ to $16$ and two in the opposite direction. If $J$ has a nonzero coordinate at $10$, choose $i\ge0$ maximal with $(\radm^i J)_{10}\ne0$. A nonzero vector there has a nonzero image under $c$ since $10$ is absent from the socle. All further arrows kill that image, giving a submodule $10/16$, a contradiction. Hence $X/J$ has no nonzero quotient or submodule supported on $I$. Thus it is the image of the natural map in Section~\ref{ap:lifting:back} for $Xe$. This construction preserves direct sums and restricts to the identity at $e$. Thus each indecomposable summand $Z$ of $X/J$ has indecomposable restriction $M=Ze$ determining it. It has no projective summand, since a projective summand of $X/J$ would lift to a summand of $X$. Neither does $M$, by Lemma~\ref{ap:lifting:lem:proj}.

For the rest of this paragraph use function composition for the actions. Multiplication at the five vertices gives the arrows
\[
 5\xrightarrow{A_1}19\xrightarrow{B_1}5,\quad
 5\xrightarrow{C}24\xrightarrow{D_1}5,\quad
 24\xrightarrow{Q}12\xrightarrow{R}11\xrightarrow{S}24 .
\]
Write $\alpha=B_1A_1,\ \beta=D_1C,\ U_5=2\alpha+\beta,\ u_5=2U_5$. The relations needed on $M$ are
\[
\begin{gathered}
 \alpha^2=\alpha\beta=\beta\alpha=\beta^2=A_1B_1=0,\qquad
 C(\beta-4\alpha)=(\beta-4\alpha)D_1=C\alpha D_1=0,\\
 QC=D_1 S=0,\qquad SRQ=RQS=QSR=0 .
\end{gathered}
\]
In the above presentation the arrows $A_1,B_1,C,D_1,Q,R,S$
are given in this order by the paths
\[
             am,\ o,\ 4an,\ up,\ t,\ f,\ d.
\]
For instance $\alpha\beta$ acts by $4anupamo=3ajbhp$, a
socle element, hence by zero on $M$. In particular $u_5^2=0$, and its rank on each summand is half the dimension at $5$, since the ranks add and each is at most half that dimension. Write
\[
        2z=[Z:5],\qquad t'=[Z:13]=\rk\alpha D_1,\qquad
                t'+l=[Z:21]=\rk D_1 .
\]
To compute these ranks, for each of $13,21$ take generators of the paths from $e$ to the vertex and back over the algebra on five vertices. Use $2sb,hp$ for $13$ and $u,p$ for $21$, in each case
from $24$ to the vertex and then to $5$. Their products act
as $6\alpha D_1,D_1$, respectively, since $upamo=5sbhp$. For example, the remaining paths in the basis from $e$ to $13$ and from $13$ to $e$ are $ajb$ and $gcn$, with $ansb=4ajb$ and $hpan=gcn$. For $21$ the remaining paths to the vertex are $anu,oanu,sbh,ajbh$, obtained by preceding $u$ by $an,oan,scn,ajcn$, respectively, up to nonzero scalars. The remaining paths from $21$ are $pam,pan,qhp,qgcn$, obtained by following $p$ by $am,an,amo,ajcn$ in the same way. Thus the first generator acts surjectively, since $Z$ is generated by $Ze$. The second acts injectively, since a vector in its kernel would generate a submodule supported on $I$.

The claim is that $[Z:19]\le z+l-t'$. A simple summand $19$ would split off $X$, since $\Ext^1(19,16)=0$, and the dimension equality excludes $X=19$. If $z=0$ this leaves the nine chains on $11,24,12$ of lengths $1$ to $3$. Indeed the sum of the three actions has cube zero. Take a Jordan basis with each vector at a single vertex. Such a basis exists since the kernels and images of all powers are direct sums of their parts at the three vertices. Thus complements and lifts can be chosen at individual vertices. Suppose $z>0$. Write $E=M_5/\im U_5$, with quotient map $\pi$ and isomorphism $\iota:E\to\im U_5$ induced by $U_5$. The relations give an endomorphism $J_5$ of $E$ with
\[
\begin{aligned}
 \alpha&=\iota J_5\pi,& \beta&=\iota(1-2J_5)\pi,\\
 \pi\im D_1&\subseteq\ker(1+J_5),& C\iota(1+J_5)&=0 .
\end{aligned}
\]
In particular $t'=\dim\pi\im D_1$ and $l=\dim(\im D_1\cap\im U_5)$.

The decomposition $E=E_0\oplus E_1$ into nilpotent and invertible parts splits $M$. To see this take lifts $L_i$ of $E_i$ and the corresponding decomposition $L_i\oplus\iota E_i$ at $5$. At $19$ take $A_1L_1$ and the kernel of $B_1$ followed by projection to $\iota E_1$. At $24$ take $CL_0$ and the kernel of $D_1$ followed by projection to $\iota E_0$. These are complements since $J_5$ is invertible on $E_1$ and $1-2J_5$ is invertible on $E_0$. The relations $A_1\alpha=\alpha B_1=0$ give $A_1\iota E_1=0$ and $\pi\im B_1\subseteq\ker J_5\subseteq E_0$. Together with the two inclusions above this gives compatibility with the arrows. The spaces at $11,12$ belong to the second part since $QC=D_1S=0$.

In the nilpotent case $M_{24}=CL_0$ is mapped isomorphically to $\im U_5$ by $D_1$. Thus $t'=0,l=z$. Here $\ker B_1\subseteq\im A_1$ since no simple $19$ splits off, and $\im B_1\subseteq\ker A_1$, giving $[Z:19]\le2z$. In the invertible case $M_{19}=A_1 L_1$ since its complement would split off. Thus $[Z:19]=z$ and
\[
           t'\le\dim\ker(1+J_5)\le\rk(1-2J_5)\le l.
\]
This proves the inequality. Adding over all $Z$ gives equality since $J$ is supported at $16$, so each inequality is an equality.

In the nilpotent case both inclusions at $19$ are now equalities and $J_5=0$. The module is determined by $U_5$ and $P=\ker A_1=\im B_1$ in $M_5$. Indeed take $M_{19}=(M_5/P)\oplus P$ with quotient and inclusion as the two nonzero components. Choose a basis of $E$ adapted to $\pi P$ and $\iota^{-1}(P\cap\im U_5)$ by first choosing a basis of their intersection. Lift the vectors of $\pi P$ inside $P$. Thus $P$ is spanned by a subset of the lifts and their images under $U_5$, and the module splits over the basis of $E$. There are four possibilities in dimension $z=1$, indexed by $ij$, where $i=1$ if $A_1$ is nonzero on the lift and $i=0$ otherwise, and $j$ is defined in the same way on its $U_5$ image.

In the invertible case equality gives
\[
  E=E_-\oplus E_+,\qquad E_-=\ker(1+J_5),\quad E_+=\ker(1-2J_5).
\]
Choose lifts $L_-$ in $\im D_1$ and arbitrary lifts $L_+$. Then $\im D_1=L_-\oplus\iota E_-$ and $C\iota=0$ by $C\alpha D_1=0$ and $C\iota(1+J_5)=0$. Write
\[
        M_{24}=CL_-\oplus E'\oplus K,\quad K=\ker D_1,\quad
        D_1:E'\xrightarrow{\sim}L_- .
\]
The image $CL_+$ is in $K$. Choose $QE'$ complementary to $QK$ in $\im Q$ compatibly with $\ker R$, first taking such a complement in the image and then subtracting vectors of $K$ from lifts. Extend to a decomposition at $12$ with first part $QE'$ and with disjoint images under $R$ by extending a basis adapted to $\ker R$. At $11$ split off $RQE'$ compatibly with these images. Since $SRQ=0$ and $D_1S=0$, this separates the minus part. It splits further over a basis of $E'$ adapted to $\ker Q\subseteq\ker RQ$, giving three possibilities according to chain length. On the plus part $D_1=0$ and $C$ factors through $E_+$ into $\ker Q$. In the chains on $24,12,11$ choose the terminal vectors at $24$ adapted to $\im C$. This is possible since every change of basis preserving the flag given by the lengths of the chains is obtained by changes of basis at equal lengths and adding the final segments of longer chains to shorter chains of the same terminal vertex. Lifting this basis and adjoining a basis of the kernel of the induced map from $E_+$ gives four possibilities, according as a basis vector maps to zero or to the end of a chain of length $1$, $2$ or $3$.

This gives a list of $9+4+3+4=20$ candidates. Include case $01$ in the extension calculation although the corresponding module is projective. Indeed in this case the composite $A_1D_1CB_1$ acts nontrivially at $19$. It is given by the path $4oanupam$, which spans the socle of the projective at $19$ by the path basis. Thus the projective embeds into $Z$ and splits off. This case therefore cannot occur in $X/J$. To compute $\Ext^1(Z,16)$ take the projective cover over the five vertices, and over the ten vertices take the same sum of projectives $P'$. At vertex $i$ factor out the common kernel of all maps obtained by multiplying by a basis path from $i$ to one of the five vertices and applying the given cover there. This gives the image of induction in coinduction. The multiplicity of $16$ in the head of the kernel of $P'\twoheadrightarrow Z$ gives the extension dimension since the cover has no $16$ on top. In the order of the nine chains, the four cases $00,01,10,11$, the three minus cases and the four plus cases the dimensions are
\[
                  (0^9),\qquad(1,0,1,0),\qquad(0^3),\qquad(0^4),
\]
where superscripts denote repetition. Thus the extension by $J$ is specified by two matrices with a common target, the multiplicity space of $16$. Choose a basis starting with the intersection of the two images, then extend within each and in the target. Lift the image bases and add bases of the kernels. At most one vector of each source basis maps to a given target basis vector. The extension splits accordingly, proving finiteness.

\paragraph{Positive $n$ or $t$.}
Suppose $m=0$ and $n+t>0$. Choose a nonsimple module $Y$ among
$N,B$ and take $H$ in its head and $O$ in its socle. First
prove on the eleven vertices that
\[
             \Ext^1(H,T_{144})=0.
\]
Write $W=T_{144}$ and $T=T_{133}$. Since $Y$ has no factor $W$,
the cover sequence gives
$\Ext^1(W,Y)=\Hom(\Omega W,Y)$. A nonsplit extension of $H$ by $W$
would give by duality a nonzero map $\Omega W\to O\hookrightarrow Y$,
zero at every real vertex.

For $Y=B$ the corresponding module $B'$ over the algebra of
dimension $96$ has radical layers
\[
 (16+19+24)/(2\cdot5+11+16+23)/(10+13+19+2\cdot24)/(5+12)/16 .
\]
Indeed on the kernel modulo the image of $12$ described above,
successive multiplication by the radical gives these quotients.
The radical maps out of the one-dimensional space at $12$ have
common kernel zero, so $12$ does not embed. Since $18$ is absent,
$\Hom(12/18,B')=0$. As $\Omega(18/10)=12/18$, stable equivalence
gives $\Ext^1(W,B)=0$.

For $Y=N$ the space of stable homomorphisms from $12/18$ to $12$ has dimension
$1$, by the calculation of $\Omega(18/10)$ in
\S\ref{sev:second}. Thus $\dim\Hom(\Omega W,N)=1$.
A generator is nonzero at $T$. For $p:S\to N$ in
that section, $a=b=0$, so
\[
 0\longrightarrow N\xrightarrow{p^*}\ker p
       \longrightarrow B\oplus W\longrightarrow0.
\]
Let $E_W$ be the inverse image of $W$. At $W$ it has the same
one-dimensional space as $S$, the restriction of $P_{115}$.

In fact some radical map $P_T\to P_W$ acts nontrivially
from the space of $S$ at $W$ to its space at $T$. The three
covers at $115,W,T$ each contain $144$ once. The first two
meet only there, and those at $115,T$ meet just at $142,144$.
Thus at $144$ the sums of opposite minima are
\[
              d_{115,W}=2,\qquad d_{115,T}=1,\qquad d_{W,T}=1 .
\]
Indeed the second follows from $d_{115,T}(142)=1$ and the third
from the parity of the sums. Take maps $P_T\to P_W\to P_{115}$
attaining the minima at $144$, and likewise in reverse.
The composites are supported at $144$ and their valuations
sum to $3$. In either direction, by duality for the
symmetrising form, the intersection of the lattice of maps
between $P_T,P_{115}$ with this component is $7$ times the projection of the lattice. Thus the two intersection
minima also sum to $1+1+1=3$. Both composites attain these
minima and remain nonzero on reduction since the intersections
are saturated. Precomposition proves the claim.

Lift the cover $P_W\to W$ through $E_W$. Its generator spans
the space at $W$ in $S$, so the restriction to $\Omega W$ gives
a map to $p^*N$ nonzero at $T$. This excludes a nonzero map with
image $O$ in this case as well.

\paragraph{The two mutations on eleven vertices.}
The claim is that for $m=0$, $n+t>0$, the two vanishings
\[
                       \Ext^1(H,O)=\Ext^2(H,O)=0
\]
on eleven vertices suffice for the reduction to six vertices.
These vanishings will also follow from the comparisons on ten
vertices in Appendix~\ref{app:endm}. For calculations independent of
these two vanishings, take $Y=M_Y$,
$F=M_F$ and use subscript $g$ for $F_4(2){:}2$.
\[
\begin{array}{c|rrrr}
  &NF&BF&NY&BY\\\midrule
  \dim\Hom_g&0&2&1&4\\
  182q_g&-5&352&158&634\\
  182q&-5&-12&158&-94\\
  \dim\Hom&0&0&1&0
\end{array}
\]
Here the representatives of $F,Y$ are $139+161+175$ and
$133+163+170+iP_{161}+jP_{165}$, respectively, and the two
projective terms pair to zero with $N,B$. For the first two
rows take the modules corresponding to $M_F,M_Y$
in the algebra of dimension $96$, solve the linear equations
for maps from $12$ and the module for $B$ computed above, and pair the dimension vectors by the inverse Cartan
matrix. The last row follows from the mixed pairing formula.

The map $N\to Y$ is nonzero at $133$. To see this use the
original projectives with subscripts $Z,Y,J$ as in
Section~\ref{sec:sporadic}. Since the projectives at $J,Y$
meet only at $133$, $d_{JY}(133)=2$. Now
$d_{JZ}(133)=1$ gives $d_{ZY}(133)=1$ by parity. Since
$Z,T_{133}$ meet only at $133$, $d_{Y,T_{133}}(133)=1$.
Thus the
argument for $M_J\to N$ in that section applies to $Y\to N$
and its dual. Indeed opposite maps attaining the minima take
the lattice of rank $1$ at $T_{133}$ in $N$ onto the intersection
with the component at $133$ in $Y$, and the projection in $Y$ onto the
lattice in $N$. Both maps survive reduction. Consequently
$H$ embeds in neither $F$ nor $Y$. Such an inclusion would give
a nonzero map from $N$ or $B$ vanishing on all the real vertices.
By duality neither module has a quotient $O$.

For each of $N,B$ there is a nonsplit extension by the other with nonzero action between their two real vertices.
Indeed, write $C=\ker(M_J\to N)$ and $V=M_J/N$ for the
kernel and the quotient by the dual injection, respectively.
Since $a=0$ in the calculation of $B$,
\[
     0\to N\to C\to B\to0,\qquad 0\to B\to V\to N\to0 .
\]
The action from $133$ to $142$ in $M_J$ is nonzero.
At $142$ the sums of the opposite minima for
$(J,T_{133}),(T_{133},T_{142}),(J,T_{142})$ are $1,1,2$,
respectively, by the single intersection in the last pair and
parity. Composing maps $P_{142}\to P_{133}\to P_J$ attaining
the minima and doing the same in reverse gives a sum of $2$
for the composite valuations. Both are minimal and the
first composite, supported at $142$, is nonzero on reduction.
The action survives in $V$ since $N$ omits $142$. Duality gives
the reverse action in $C$.

If $Z$ is simple among $N,D,B,U$, then $\Ext^1(H,Z)=0$.
In fact let $Z'$ be a nonsimple one of $N,B$.
The kernel of a surjection $Z'\to H$ omits $Z$, so the induced
map $\Ext^1(H,Z)\to\Ext^1(Z',Z)$ is injective. For $D,U$ the
latter space is zero. For $N,B$ it has dimension $1$,
and the preceding extension lies outside the image of this map. Indeed,
an extension induced by $Z'\to H$ embeds in the direct sum of $Z'$ and an
extension of $H$ by $Z$. No action from the real vertex of $Z'$ to that
of $Z$ is nonzero in this sum. For these dimensions use the first syzygies
of $12$ and of the module for $B$. Their heads are
$10+16+18$ and $12+13+24$, respectively. In particular
$\dim\Ext^1(B,N)=1$, and duality gives the other direction.

Suppose now that the two extension groups from $H$ to $O$
vanish. As above, after right mutation at $H$ the subcategory
of modules filtered by $A=H[-1],O$ is semisimple. For
$Z=N,D,B,U$ use $V_Z$ for the largest submodule in this
subcategory and $T_Z=Z/V_Z$ for its semisimple real quotient.
For simple $Z$ the preceding vanishing gives $V_Z=0$. For
nonsimple $Z$ use the transpose argument for $U$ in
\S\ref{sev:second}. Its hypotheses hold on eleven
vertices as well. Indeed $Z$ is self-dual with $\End Z=k$
and $\Ext^1(Z,Z)=0$. It has no quotient on $A,O$, and the real simple summands of $T_Z$
are distinct. For $U$ rigidity follows from the absence of
a loop at $21$ in the algebra of dimension $96$.
Thus each map $V_Z^\vee\to V_Z$ is proportional to its
transpose, where $V_Z^\vee=(\dd V_Z)[-1]$. Since
$[V_Z:O]>0$, any summand $A$ would give a nonzero map
supported at $A$ with transpose supported at $O$. Hence
$V_Z$ is supported on $O$. The universal extension argument
above now shows that left mutation at $O$ makes all four
modules simple. The two modules $M_F,M_Y$ remain concentrated
in degree $0$ under both mutations by the conditions on
their socles and heads proved above. Also $T_{144}$ stays
simple by $\Ext^1(H,T_{144})=0$ and duality.
Consequently the calculation with $\eta=1$ on six vertices
gives $X=T_{165}$ in this case.
Only the subsequent contradiction using a quotient of
$D_0$ is specific to $m>0$.
\par
\paragraph{Four original simples.}
Suppose $m=n=t=u=0$. The argument on six vertices above applies with $\eta=-1$. It proves $X=T_{165}$ without changing the Monster heart.

In this case and in the preceding shifted reduction the pair at $165$ gives nineteen pairs. Since every map from the simple $X$ through projectives to a module without projective summands vanishes, the mixed pairing with $Y_0$ is the same on both sides. The scaled values are $-8+37j$ and $-8$, so $j=0$. For the restrictions of the covers at $144,142$ the scaled pairings with $X$ are respectively $2+37y_1,16+37y_2$, compared with $2,16$ for $F_4(2){:}2$. Thus $y_1=y_2=0$.

\paragraph{The equivalence on six vertices.}
It remains to treat the two cases just reduced to $X=T_{165}$. Resume the convention of writing paths from left to right. Write $M,B_0$ for the restrictions of the projectives at $144,142$. Their representatives are $156+163,163+165+187$, and the corresponding modules have layers $11/10$ and $(16+19)/(5+19)/24/(5+16)$, respectively. The restriction $S$ from $133$ has a single real factor $T_{163}$ of multiplicity $1$. First determine its head when $S$ is nonsimple.

\paragraph{A quotient of $S$.}
Compute the dimensions of maps and extensions with source $S$. Subscript $g$ refers to $F_4(2){:}2$.
\[
\begin{array}{c|rrrrr}
 T&S&U_0&D_0&X&M\\\hline
 \dim\Hom(S_g,T_g)&5&2&0&0&1\\
 \dim\st(S_g,T_g)&1&0&0&0&1\\
 \dim\Ext^1(S_g,T_g)&0&0&0&0&0\\
 37q_g(S_g,T_g)&174&66&-6&-3&32\\
 37q(S,T)&26&-8&-6&-3&32
\end{array}
\]
The first three rows can be computed from the modules above by taking maps commuting with all arrows, subtracting maps through the projective cover for the second row, and using the first syzygy as source for the third. Thus $S$ is self-dual with $\End S=k$ and $\Ext^1(S,S)=0$. Suppose it is nonsimple and let $J_S$ be generated at $163$. For an indecomposable summand $Q$ of the nonzero quotient $S/J_S$,
\[
             \Hom(Q,T)=\Ext^1(Q,T)=0 \qquad(T=S,D_0,X,M).
\]
Indeed for $S$ the endomorphisms restrict bijectively to $\Hom(J_S,S)$ since the generating coordinate is one-dimensional. The modules $D_0,X$ omit $163$ and there are no nonzero maps from $S$ to either. The following argument gives the same restriction isomorphism into $M$.

Write $a_0,b_0',c_0,f_0$ for the projectives at $133,144,163,156$, respectively. The sum of the opposite minima for $a_0,b_0'$ at $144$ is $1$ by the proof of $\Ext^1(H,T_{144})=0$ above. The calculation uses only the projective characters and the comparison with $P_{115}$, so also applies when $m=n=t=u=0$. The only other common constituent is $163$, giving the same sum there. Since $a_0,c_0$ meet only at $163$, the sum for $b_0',c_0$ is $1$ there by parity, and also at $156$, their only other common constituent. Finally $b_0',f_0$ meet only at $156$, so the sum for $c_0,f_0$ there is $1$.

Compose maps $c_0\to b_0'\to a_0$ and the reverse attaining both minima at $163$. Their sums add to $2$, so both composites attain their minima, giving maps in both directions between $S,M$ nonzero at $163$. Similarly $f_0\to c_0\to b_0'$ at $156$ gives a nonzero action from $163$ to $156$ on $M$. Its kernel at $163$ is a line since that coordinate has dimension $2$. The image of the generator of $J_S$ must lie on this line, proving the isomorphism. The long exact sequence proves the vanishings. Also $\Hom(Q,U_0)=0$ by the table.

Use the rank calculation for this $Q$ and the corresponding indecomposable $Z$, using the same coordinates and sign. In particular $\Hom(Q,X)=0$ rules out a quotient $16$ of $Z$, since an epimorphism from $Z$ to a simple module is nonzero in the stable category. In this category there is now a nonzero map $S_g\to Z$, since the projection from $S$ remains nonzero on composition with a simple quotient of $Q$. The proof up to $\alpha+\beta+k_0=t'$ uses no socle condition on $Z$. Moreover
\[
                  g=l+\alpha+\beta
\]
since $\dim\ph(Q,U_0)=0$. If $\beta>0$, exactly the same splitting at $19$ gives a contradiction, since then $Z$ has a nonzero coordinate at $16$. Thus $\beta=0$.

For the first cosyzygy of $S_g$ the matrix from the cover to the injective envelope in the same arrows is
\[
                     \begin{pmatrix}2ab&0&c\\2dab&2s&0\end{pmatrix}.
\]
The socle and head orders are $(5,24)$ and $(5,10,24)$. With the same arrows as for $\Phi$, the space of maps from the image of this matrix to $\Omega^{-1}S_g$ has dimension $4$ and contains a map of full rank at every vertex, by the same calculation. The rank of this matrix on $Z$ added to $\rk\Phi$ is $2l+h+f$. Indeed apply $\Hom(Z,-)$ to the injective envelope sequence of $S_g$. All maps to $S_g$ factor through projectives by $\st(Q,S)=0$, and the image in the cosyzygy consists of exactly the maps through projectives. The matrix has rank at most $l+k_0$ since $s=0$, $Lab=Lc=0$. As $\rk\Phi=l+h+t'$ and $\rk dc\ge k_0$,
\[
             f=t'+k_0,\qquad\ker p=\im dc .
\]
In particular $d$ is injective on $\ker p$, so $r=0$ by $rd=0$. Equality in the estimate for $\Phi$ now forces $\ell$ injective. Thus the part on $10,11$ splits off since $r=s=0$. The reverse arrow followed by $\ell$ belongs to the socle of the projective at $11$ or is zero, since the diagonal entry at $11$ is $2$. Thus the reverse arrow acts by zero on $Z$ by injectivity of $\ell$. The two possibilities on this part are $11,10/11$. By Tate duality $\st(S_g,\Omega 11)$ is dual to $\st(11,S_g)$. Thus $\st(S_g,10/11)=0$ since $\Omega 11=10/11$ and $11$ is absent from the socle of $S_g$.

Suppose $h=j'=0$. For $M$ the six entries of $37C_g^{-1}[M_g]$ are $(5,19,9,2,-1,-10)$ and $37q(Q,M)/z=9$. As $\Hom(Q,M)=0$ and the map from the cover of $11/10$ to its injective envelope has matrix $(\ell)$, the rows for $X,M$ give $l=f+z$. If $\eta=-1$, apply $\Hom(Z,-)$ to
\[
                       0\to11/10\to P_{10}\to10/24\to0 .
\]
The first extension vanishing for $M$ gives $\Hom(Z,10/24)=0$. Every functional at $24$ killing $\im c$ gives such a map, as $r=0$. Thus $c$ is onto, and $Lc=0$ gives $l\ge f$, contrary to $z<0$.

If $\eta=1$, then $\rk c=t'$ since $\rk cp=t'-k_0$ and $\im c$ contains $\im dc=\ker p$. Also $\ker da=\ker p$, whence $\im d\cap\ker a=\im dcd$ of dimension $k_0$. The space $(\ker c)u'$ has dimension $l-t'=z+k_0>k_0$ and is killed by $a$. Choose $x\in\ker c$ with $xu'\notin\im d$. Then $x\notin\im d+\langle xu'\rangle$ since $du'=3dcd$. Take a functional $\mu$ at $5$ killing $\im d$ and $x$, with $\mu(xu')=1$. The vectors $x,xa,xab=xu'$ give a summand $5/19/5$. Indeed a retraction is given at $5,19$ by
\[
             v\longmapsto(\mu(vab),\mu(v)),\qquad y\longmapsto\mu(yb).
\]
The incoming arrows $d,q'$ are killed since $dab=dcd$ and $\im q'=\im da$. Every map from $S_g$ to $5/19/5$ has image in the radical $19/5$ since $5$ is absent from the head of $S_g$. The map is determined by its composite with the projection $19/5\to19$, since $\Hom(S_g,5)=0$. Hence the Hom space has dimension at most $1$. Projection from the injective envelope of $S_g$ to $P_5$ followed by the cover $P_5\to5/19/5$ gives a nonzero map on $S_g$, by the entry $6a$ of $\Phi$. It follows that $\st(S_g,5/19/5)=0$. But $Z$ is indecomposable and $\st(S_g,Z)\ne0$, a contradiction.

Hence $Z=11$, since the direct summand $10/11$ was excluded and $Z$ is indecomposable. The row for $X$ gives $-2=-2z$, so the sign is positive and $Q$ is simple. There is only one such summand in $S/J_S$ since $\dim\st(S_g,11)=1$ and no nonzero map from $S$ to a simple factors through a projective. Thus $S$ has a simple head, say $A$, corresponding to $11$. The dual simple $C$ corresponds to $10/24$. Indeed $\Omega(11/10)=11$, so $A$ is isomorphic in the stable category to $\Omega M$. As $M$ is self-dual, $C$ corresponds to $\Omega^{-1}(11/10)$.

\paragraph{The remaining pairs when $S$ is nonsimple.}
Delete $16,11$ and take a common syzygy. The image of $C$ becomes $10$. The layers of the other images, taking representatives without projective summands, are
\[
\begin{array}{c|cc}
 &S&U_0\\\hline
 \text{after the syzygy}&24/(5+10)/(19+24)&5/19/5\\
 \text{delete }10&24/5/(19+24)&5/19/5\\
 \Omega^{-2}&5&24
\end{array}
\]
On the three remaining Monster vertices the restrictions have classes $T_{163}$ and $T_{170}+y_3T_{163}$, respectively, from the three real projective columns. The second restriction is self-dual with distinct real factors since $y_3\in\{0,1\}$, hence semisimple. Neither simple is projective since both diagonal entries of the Cartan matrix exceed $1$. Thus $y_3=0$ since the second restriction is indecomposable in the stable category. Delete these two pairs. Both remaining basic local algebras have dimension $2$ by the diagonal entries at $156$ and $19$, so each has just one indecomposable nonprojective, the simple.

\paragraph{The remaining pairs when $S$ is simple.}
Here $S=T_{163}$. Delete $16$ and take five syzygies. The images of $S,M,B_0,U_0$ become $5,5/19/5,5/24/5,11$. Delete $5$. The images of $M,B_0,U_0$ are now $19,24,11$, respectively. In order $10,11,19,24$ the Cartan matrix and $11$ times its inverse are
\[
  \begin{pmatrix}2&1&0&1\\1&2&0&0\\0&0&2&1\\1&0&1&3\end{pmatrix},
 \qquad
  \begin{pmatrix}10&-5&2&-4\\-5&8&-1&2\\2&-1&7&-3\\-4&2&-3&6\end{pmatrix}.
\]
On the Monster side the space spanned by the four remaining projective classes has basis
\[
                    156+170,\quad170+187+188,\quad
                    -105+188,\quad-106+188 .
\]
Indeed the two last basis vectors require no correction from the columns at $163,165$ since the representatives $163,175$ of $S,X$ pair to zero with the nonreal projectives by simplicity. The representatives of the three remaining modules are $156,187,188$. On both sides their Gram matrix for $11q$ is
\[
                  \begin{pmatrix}7&-3&-1\\-3&6&2\\-1&2&8\end{pmatrix}.
\]
Thus each has endomorphism algebra $k$ and there are no nonzero maps between distinct modules in this list. Their sole real factors are $T_{156},T_{170},T_{170}$, respectively. At least one of the last two is nonsimple. The heads of the nonsimple modules contain only one and the same nonreal simple $A$ and their socles only its dual $C$, since otherwise there would be a nonzero map between distinct modules.

Let $V$ correspond to $A$, without projective summands. No simple quotient can be $19,24,11$, since there are no maps from $A$ into the three modules. Thus $V$ is generated at $10$. For $w$ the inverse Cartan matrix applied to $[V]$ the mixed identity with these three modules gives
\[
                11(w_{19},w_{24},w_{11})=\eta(1,-2,3).
\]
Hence $[V:11]-[V:24]=\eta$. Every map from the cover $10/(11+24)/10$ kills its socle since $V$ has no projective summand. Thus two surjections from the space at $10$ describe $V$. Choose a basis at $10$ adapted to both kernels by extending a basis of their intersection. This decomposes $V$ into a direct sum with one summand per basis vector. Since $V$ is indecomposable, its head has dimension $1$. The only possibilities are $10/11$ for $\eta=1$ and $10/24$ for $\eta=-1$. For $i=19,24,11$, $\st(i,V)\ne0$ precisely when $\soc V\simeq i$. Thus only $U_0$ can be nonsimple for $\eta=1$ and only $B_0$ for $\eta=-1$.

In these two cases $V=\Omega^d11$ with $d=1,-2$, respectively. Thus $A$ is isomorphic in the stable category to $\Omega^d U_0$. Since $U_0$ is self-dual, $C$ corresponds to $\Omega^{-d}11$. The remaining steps are
\[
\begin{array}{c|cc|c|c|cc}
 \eta&A&C&\text{delete}&\text{apply}&A&C\\\hline
 1&10/11&11/10&19,24&\Omega^{-1}&11&10\\
 -1&10/24&24/10&19,11&\Omega&10&24/24 .
\end{array}
\]
In the second row delete $10$ and apply $\Omega$, giving the last simple $24$. This completes all $24$ pairs in either case using Appendix~\ref{app:lifting} at each step.

\paragraph{The remaining case.}
When $n=m=t=0$ and $u>0$, use the algebra of dimension $127$
above. The modules $B,D$ correspond to $10,23$, respectively.
Before deletion the module corresponding to $N$ has head $16$
and its first syzygy is $10/16$. On deleting $10,23$ the cover
at $16$ restricts to the cover at $16$ and its kernel restricts
to the simple $16$. A common syzygy for $F_4(2){:}2$ gives the third
pair, hence seventeen in all. Deleting $10,23,16$ from the
multiplication table for the algebra of dimension $127$ for $F_4(2){:}2$ leaves the
following Cartan matrix in order $5,11,12,13,19,21,24$
\[
\begin{pmatrix}
4&0&0&1&2&2&2\\
0&2&1&0&0&0&1\\
0&1&2&0&0&0&1\\
1&0&0&3&0&2&1\\
2&0&0&0&2&1&1\\
2&0&0&2&1&4&2\\
2&1&1&1&1&2&3
\end{pmatrix}.
\]
The entries sum to $54$, and the determinant is $63$.

For the further reduction take $H$ in the head of $U$
and $O$ in its socle. In Appendix~\ref{app:endm} the argument proceeds
on the ten vertices before the last three deletions.
The correspondence of the modules at dimension $96$
gives $\Ext^1(H,O)=0$ before and after omitting
$T_{144}$ and $\dim\Ext^2(H,O)\le1$ on ten vertices.
\par\endgroup

\clearpage\section{Tensoring with the endotrivial module for the Baby Monster}\label{app:sevsign}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\BB\relax\newcommand{\BB}{\mathbb{B}}
\let\st\relax\newcommand{\st}{\underline{\operatorname{Hom}}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
Let $k=\overline{\mathbb{F}}_7$. Use the stable equivalence
$\mathcal{F} YXI$ of Appendix~\ref{app:bm} from $\BB[2]$
through $\mathbb{M}[2]$, $2.\BB[73]$ and $\mathrm{Th}[1]$
to the principal block of $F_4(2){:}2$.
The common defect group $P=C_7^2$ is a Sylow subgroup of
$\BB$, $2.\BB$, $\mathrm{Th}$ and $F_4(2){:}2$.
The Monster has $|\mathbb{M}|_7=7^6$.
Take the equivalences of Lemma~\ref{seven:large} with the
choices in Lemma~\ref{seven:input}. Appendices~\ref{app:sevm9}
and~\ref{app:sevm13} give the first nine pairs of corresponding
simples and their images for $F_4(2){:}2$. For the latter group, keep the number of each vertex on passing to the corresponding summand of the tilting complex. For $\BB[2]$ write $j,l,F$ for $Z,A,E_{\BB}$ of Appendix~\ref{app:sevm9}. In the calculation of projective characters and tensor products, $X,Y$ denote the simple modules of Brauer characters $b_2^0,b_4^0$, respectively.

\paragraph{Result.}
The simple module for the Baby Monster
\[
                T_8=(b_{85}-b_{77}+b_{63}-b_{17}+b_2+b_{10})^0
\]
corresponds in both directions to the simple at $19$ in the heart
constructed below for $F_4(2){:}2$. Here $b_i$ denotes the
ordinary character numbered $i$ in the CTblLib table~\cite{CTblLib} of $\BB$.
After removing the first eleven pairs and this pair, the algebra on twelve vertices for $F_4(2){:}2$ has dimension
$464$ and Cartan determinant $236$. The argument does not require all the decomposition numbers of the four indecomposable projectives which are not self-dual.

\paragraph{Tensoring with the sign character.}
Write $W$ for the nontrivial endotrivial module with trivial source for the Baby Monster
with ordinary character $b_{15}$, and $\varepsilon$ for the sign character of $F_4(2){:}2$, the simple at vertex $2$.
Write $\Phi$ for the above stable equivalence before any changes of
heart. For every module $X$ of $\BB[2]$ there is an isomorphism in the stable category
\begin{equation}\label{ap:sevsign:eq:sign}
        \Phi\bigl(e_2(W\otimes_k X)\bigr)
                          \simeq\varepsilon\otimes_k\Phi(X),
\end{equation}
where $e_2$ projects to block $2$.
By Appendix~\ref{app:th} the module $W$ is self-dual, belongs to the principal block and has a lift of character $b_{15}$. Its simplicity is proved in Appendix~\ref{app:sevb9}. By~\cite[Theorem~1.1 and Table~1]{Cra21} its class has order~$2$ in the group of endotrivial modules.

By the construction in Appendix~\ref{app:th}, $W(P)$ affords
the nontrivial character of $E/E_0$ inflated to $\Norm_{\BB}(P)$.
Here $E=3\times 2\mathfrak{S}_4$ and $E_0=3\times\mathrm{SL}_2(3)$.
The latter has index $2$ and odd abelianisation, so this
is the only nontrivial self-dual linear character of $E$.
For $F_4(2)$ the automiser is $E_0$, so the sign character
of $F_4(2){:}2$ gives the same character under any isomorphism of
the automisers of $P$ in $\BB$ and $F_4(2){:}2$.
In fact $\Norm_{\mathrm{Th}}(P)$ projects isomorphically to
$\Norm_{\BB}(P)/(D_8/Z)$ by Appendix~\ref{app:inclusion}.
The normalisers in $\mathrm{Th}$ and $\BB$ have orders $7056,28224$, respectively.
See also \cite[Theorems~1.1 and~4.1, Table~1 and \S4.1.10]{Cra21}.

Tensoring with $W$ gives a stable equivalence induced by
$k\BB\otimes_k W$, with the regular action on the left and the
diagonal action on the right. Its Brauer quotient at $\Delta P$
is $k\Cent_{\BB}(P)\otimes_k W(P)$ by taking the fixed elements of a
permutation basis. The character of $W(P)$ is trivial on $\Cent_{\BB}(P)$.

To see that the stable equivalence of the group algebra restricts to
a stable autoequivalence of this block, note that the stable category of an
indecomposable nonsemisimple block is connected. Indeed its simples
are connected by first extensions, hence must lie in the same
summand of a product decomposition of the stable category, and
generate by extensions. To see which block occurs, tensor the simple module with trivial source $U=b_{10}^0$ by $W$. Its Brauer quotient at $P$ is that of $U$ tensored with the sign character. Its restriction to $\Cent_{\BB}(P)$ is unchanged. The component in block $2$ is therefore nonprojective. This proves preservation of the block since the tensor functor is an involution on the stable category.

Write $\Phi=\Phi_1\Phi_0$, separating off the last arrow from
the Thompson group to $F_4(2){:}2$. Let $W_{\mathrm{Th}}$ be the indecomposable
trivial source endotrivial module not isomorphic to $k$ for the Thompson group
\cite[Theorem~4.1 and \S4.1.8]{Cra21}. By the calculation of the
exterior cube in Appendix~\ref{app:th} it is the Green
correspondent of the same linear character of the normaliser
and has ordinary character $8+19$ in the principal block.
Its tensor functor thus preserves the principal block
stably, as one sees on the trivial module. Both
$\Phi_0(e_2(W\otimes-))$ and the principal block component of $W_{\mathrm{Th}}\otimes\Phi_0(-)$
are stable equivalences of Morita type induced by direct summands
of permutation bimodules. Indeed, the components outside the
indicated blocks take every module to a projective module,
so are projective as bimodules by Appendix~\ref{app:inclusion}.

The two bimodules have isomorphic Brauer quotients at $\Delta P$.
Tensoring the bimodule of $\Phi_0$ with $W$ over $k$ on the side
of $\BB$ or with $W_{\mathrm{Th}}$ on the side of $\mathrm{Th}$ tensors
its Brauer quotient with the nontrivial character of $E/E_0$
inflated along the action on $P$. Both components of a pair
normalising $\Delta P$ induce the same automorphism of $P$.
These quotients are nonzero by Appendix~\ref{app:bm}.
As there, composing with the inverse equivalence shows that
each bimodule has just one indecomposable nonprojective summand,
since the centre of the block is local.
The vertices are contained in $\Delta P$ up to conjugacy.
Thus these two summands have vertex $\Delta P$ and are isomorphic
by Brou\'e's correspondence~\cite[Theorem~3.2]{Broue85}.

\paragraph{The equivalence for the Thompson group.}
For $\Phi_1$ denote the common Sylow normaliser by $N$, the
common line stabiliser by $L$ and their intersection by $D=\Norm_L(P)$.
In (5) of Appendix~\ref{app:stable}, $L'=D$.
Write $V$ for the $(kL,kD)$-bimodule
$\operatorname{Ind}_\Gamma^{L\times D}\widetilde U$
of Section~\ref{ap:stable:seven}. The adjoint of the differential
is induced by $V\to kL$ and multiplication.
The sign character of $F_4(2){:}2$ restricts to $\varepsilon_N$ on $N$
and is trivial on $L$, since $L$ is contained in $F_4(2)$.
By the exterior cube calculation in Appendix~\ref{app:th} the
restrictions of $W_{\mathrm{Th}}$ to $N,L$ are stably isomorphic to
$\varepsilon_N,k$, respectively, by isomorphisms agreeing on $D$.

For $\mathrm{Th}$ and for $F_4(2){:}2$ the functor to $kN$ is given stably by the cone
of the common differential
\[
 \operatorname{Ind}_D^N\big((Y|_L)\otimes_{kL}V\big)
                       \longrightarrow Y|_N .
\]
Tensoring $Y$ by the corresponding endotrivial module leaves the source stably
unchanged and tensors the target by $\varepsilon_N$. This gives the
sign twist of the same arrow. Indeed $\varepsilon_N|_D=1$, so the
tensor identity gives an isomorphism from the induced source to its twist,
and the square commutes by adjunction and the agreement on $D$.
The cones are therefore isomorphic in the stable category.
Applying this to both functors proves \eqref{ap:sevsign:eq:sign}
for every $X$.

\par
\paragraph{The Green correspondent $K$ for the Baby Monster.}
Let $K$ be the Green correspondent with trivial source for the self-dual
extension of $U(P)|_{\Cent_{\BB}(P)}$ to $\Norm_{\BB}(P)$ distinct from $U(P)$. Its ordinary character is
\[
                            b_{27}+b_{77}+b_{85}.
\]
Use the subgroup $T=2.{}^2E_6(2).2$ of Appendix~\ref{app:bm}. Character $198$ of $T$ restricts to character $131$ of $2.{}^2E_6(2)$. A lattice affording it is a direct summand of a permutation lattice since this holds on the subgroup of index $2$ by Appendix~\ref{app:bm}, where the reduction is simple. Its Brauer quotient at $P$ is a line. The involution classes of $T$ with centraliser order divisible by $49$ occupy positions $2,175,176$ in the ordinary table. On the two involutions of class $2A$ and the one of class $2C$ in $\Cent_{\BB}(P)$ the ordinary values are $-5374720,8840,-8840$. Modulo $7$ these give $-1,-1,1$ on the line, by the permutation basis at $P$. This is the same centraliser character as for $U$. The two lines on $\Norm_T(P)$ therefore coincide by self-duality and the odd abelianisation of $E_0$. Here $\Norm_T(P)$ is the inverse image of $E_0$, so induction to $\Norm_{\BB}(P)$ gives both self-dual extensions.

It follows by the calculation of $P$-fixed cosets in Appendix~\ref{app:bm} that $U$ and $K$ both occur as direct summands on inducing the reduction of the lattice affording $198$. The projection of this induction to block $2$ has character $10+27+77+85$. The $7$-permutation lift of $U$ has character $10$ by Appendix~\ref{app:bm}, leaving $27,77,85$, each at most once, for $K$. Also $K$ is the unique nonprojective summand of $W\otimes U$ by endotriviality and its Brauer quotient at $P$. By the calculation of the Brauer quotient in Appendix~\ref{app:th}, $W(Q)$ is trivial on the normaliser of $Q$ for every line $Q$ of $P$. Thus the characters of the $7$-permutation lifts of $K$ and $U$ agree on the $7$-singular classes. In the basis of restrictions to these classes given by $b_2,b_4,b_{10}$ the three candidate constituents have coordinates
\[
                  (0,1,1),\qquad (1,-1,-1),\qquad(-1,0,1).
\]
All three are required. Since $\Phi(U)=1$, equation \eqref{ap:sevsign:eq:sign}
shows that $\Phi(K)$ is the sign character of $F_4(2){:}2$.

\paragraph{The projective characters of the second block.}
The following calculation also applies in the next two appendices. A list of indices denotes the sum of the corresponding ordinary irreducible characters. The twenty self-dual indecomposable projectives have the following characters, with $p_i$ denoting the cover of $T_i$.
\[
\begin{array}{c|l@{\quad}c|l}
  p_1&161,167&p_{11}&161,166,167,176\\
  p_2&134,167,176&X&2,17,21,22,118,134\\
  p_3&103,161,166&U&10,27,77,100\\
  p_4&100,121,134&R&17,55,63,106,118\\
  p_5&55,103,106&j&20,42,73,88\\
  p_6&106,118,166,176&H&27,63,77\\
  p_7&118,121,134,176&l&42,73\\
  p_8&85,121,161,176&D&63,77,118,121\\
  p_9&88,103,106,166&F&77,85,100,121\\
  p_{10}&73,88,166,167&Y&4,20,88,134,166,176
\end{array}
\]
Appendix~\ref{app:sevm9} gives $p_1,\ldots,p_5$ and the covers at $U,j,H,l,D,F$. For the other entries use $d_{ij}(s)$ of \S\ref{sev:second}, the sum of the minimum valuations in the two spaces of maps between distinct covers at a common ordinary constituent $s$ of multiplicity $1$. Work over the Witt ring of $k$. The degrees are prime to $7$ and the conductors are $1,31,47$ by the character table. Each constituent of multiplicity $1$ in a projective is realised over the fraction field by applying the corresponding central idempotent to its lift. Thus Lemma~\ref{lem:orderpair} applies to the multiplicity-free columns with the symmetrising form given by the coefficient of $1$. The sum $d_{ij}(s)$ is $1$ or $2$, with value $2$ for a single common constituent. For exactly two common constituents the values agree. At real $s$ in self-dual covers the parity is the difference modulo $2$ of the valuations of the two forms on the multiplicity spaces, by adjunction as in \S\ref{sev:second}.

An endomorphism of such a projective with all entries divisible by $49$ on its ordinary constituents reduces into the socle of its endomorphism algebra. Indeed its product with any radical element belongs to $7$ times the diagonal order by Lemma~\ref{lem:orderpair}, since all radical entries are divisible by $7$. The socle is the line of maps into the simple socle of the projective. Thus this endomorphism acts by zero on modules without projective summands, since any map from the projective nonzero on its socle would be a split injection.

The projection of $b_{44}b_2$ is the character in the table at $R$. The first factor has defect $0$. The cover at $R$ occurs since pairing with $(b_{17}-b_2)^0$ gives $1$, and contains both $17,63$ by Appendix~\ref{app:sevm9}. A subcharacter containing $17,63$ and vanishing on the singular classes is either the whole or $17+55+63$. Use the module of vertex $Q$ with layers
\[
                 (R+H)/(X+U+D)/(R+H)
\]
in Appendix~\ref{app:sevm9}. The factor $D$ in the radical layer is reached from one of $R,H$ and by duality maps back to the same simple. The multiplicity of $D$ is $1$, so the product acts nontrivially. Since the module has no projective summand, the observation on the socle above shows that at least one of the pairs $(R,D),(H,D)$ has $d_{ij}=1$ on a common constituent, hence also at $63$. Since the covers at $R,H$ meet only at $63$, both sums there are $1$. This excludes the shorter candidate at $R$ and gives $d_{RD}=1$ on $118$.

Use $(i,j)$ for $b_i b_j$, and $A_i,B_i$ for induction of character $i$ of $2^{1+22}.\mathrm{Co}_2$, $2^{9+16}.\mathrm{Sp}_8(2)$, respectively. Write $C$ for the permutation character on cosets of $[2^{30}].\mathrm{L}_5(2)$. Project to the second block and remove all copies of the seven known covers at $U,R,j,H,l,D,F$ by pairing with their simples. Applied to
\[
 (25,4),\ (35,3),\ (41,3),\ A_{19},\ C,\ A_{20},\
 (50,3),\ A_{28},\ (95,2),\ B_2,\ B_7
\]
this gives projectives $W_1,\ldots,W_{11}$. The inducing characters and first tensor factors have defect $0$, except that for $C$ the projection has trace $0$ on the unique class of elements of order $7$, hence is projective since no element of order $7$ fixes a vector in a basis permuted by $P$. Reading $p_i$ for $i>5$ provisionally as ordinary characters, the first nine results are
\[
\begin{gathered}
 p_6,\quad p_{11},\quad p_4+p_7,\quad p_4+2p_7,\quad
 p_4+p_8,\quad 2p_9,\quad p_6+p_{10},\\
 2p_6+p_8+p_9+p_{10}+2p_{11},\qquad
 p_1+p_2+p_7+p_{10}+6p_{11}.
\end{gathered}
\]
For a possible indecomposable summand enumerate the nonnegative vectors bounded by the given multiplicities, with relatively prime entries and vanishing character on the singular classes. Indeed the entries of a column of the decomposition matrix are relatively prime by surjectivity of the decomposition map. For $W_3$ these are $p_4,p_7,W_3$. Indecomposability of $W_3$ would give coefficient $-1$ at $p_4$ in $W_4=2W_3-p_4$. Thus $p_7$ is indecomposable projective. For $W_6$ the only possibility is $p_9$.

Since $P_R$ meets $p_7$ only at $118$, the sum for $P_D,p_7$ is $1$ at $118$. The only proper splitting of $W_1$ allowed by the same conditions is $(106+118)+(166+176)$. The first would meet both $P_D,p_7$ only at $118$, impossible by parity. Thus $p_6$ is indecomposable projective. It meets $P_D$ only at $118$, giving sum $1$ for $p_6,p_7$ there and at $176$. The only proper splitting of $W_2$ is $p_1+(166+176)$. The second summand would meet $p_7$ only at $176$, giving sum $1$ with $p_6$ there and at $166$. But $p_3$ meets both only at $166$. This proves indecomposability of $p_{11}$.

The union of the supports of the $p_i$ has fourteen ordinary characters and their restrictions to the singular classes have rank $3$. The first five covers and the first nine $W_i$ have rank $11$. Exactly eleven distinct indecomposable summands therefore occur, since their characters are independent. The two remaining indecomposable summands occur separately at $85,73$ in $W_5,W_7$. The first is $p_8$ or $W_5$, by the multiplicity bounds and vanishing on the singular classes, and occurs in $W_8$, which misses $100$. The second occurs in $W_9$ since this is the only column containing $73$. Hence it misses $106$. The only one of the ten other covers supported in $W_7$ is $p_6$, so the entry at $106$ forces one copy and leaves $p_{10}$.

The vector $W_{10}$ is the entry at $X$ in the table. Its only primitive subcharacter vanishing on the singular classes and containing $2,17$ is the whole. For $Y$ the result is
\[
                 W_{11}=4+20+88+134+166+176+p_3+p_9 .
\]
Besides the cover at $Y$ containing $4,20$, every summand is supported on the fourteen ordinary characters. Subtraction of the eleven covers with nonnegative coefficients leaves the stated $P_Y$ or that vector increased by $p_3$, $p_9$ or both. For $i=2,21,33$ let $C_i$ denote the projection of the induction of the $i$th indecomposable projective character of $\mathrm{Co}_2$ in the order of the Brauer characters in CTblLib, inflated to $2^{1+22}.\mathrm{Co}_2$. Inflation preserves projectivity since the kernel has order prime to $7$. The character $C_2$ is the sum of the columns in the table at $X,Y$ and $p_2,p_6$. It contains the cover of $Y$ and misses $103$, so neither increase is possible.

The two independent differences of restrictions to $7$-regular classes from the ordinary pairs $21,22$ and $45,46$ span the space on which duality acts by $-1$. Thus two pairs of nonisomorphic dual simple modules remain. To determine the entries needed below take $C_{21},C_{33}$ and the projection of the induction of character $57$ of defect $0$ of $2.{}^2E_6(2).2$ and subtract from each character the covers at $X,Y,U,R,j,H,l,D,F$ with their multiplicities. The three resulting characters are self-dual and pair to $0$ with the nine simples. Their entries, equal at $21,22$ and at $45,46$, are
\[
\begin{array}{c|rrrrrrrrrr}
 &21&45&55&73&85&88&100&103&106&121\\\hline
 C_{21}&1&2&0&0&0&2&0&0&2&2\\
 C_{33}&0&2&0&0&2&5&3&4&7&13\\
 57&1&1&0&0&0&0&7&0&0&16
\end{array}
\]
The two independent columns at $21,45$ must come from the two pairs. One pair, denoted by $V,V^*$, contributes once at $21$ in its sum. The other, denoted by $W_0,W_0^*$, misses $21$. It occurs alone among the two pairs in $C_{33}$ and must contribute at $88$, since $p_{10}$ is excluded by $73$ and $5$ copies of $p_9$ would exceed the entry at $103$. The character obtained from $57$ therefore uses only the first pair, forcing its sum to contain $45$ once and miss $88,106$. Now $C_{21}$ forces the second pair to contribute once at $45$ in its sum and once each at $88$ on each cover. Both pairs miss $55,73,85,100,103$. In particular
\[
 b_{73}^0=j+l+T_{10},\quad b_{55}^0=R+T_5,\quad b_{85}^0=F+T_8.
\]

For $K$, $b_{27}^0=U+H$ and $b_{77}^0=U+H+D+F$ by Appendix~\ref{app:sevm9}. Consequently
\[
                         [K]=2U+2H+D+2F+T_8 .
\]
After the first four deletions the composition factors give the class $D+2F+T_8$.
It is unchanged at $j,l,R$, becomes $2F+T_8$ after $D$,
then is exactly $T_8$ after $F$. Neither of the next two deletions
changes it.

\par
\paragraph{Restriction to corners.}
All these restrictions for the Baby Monster have no projective summand. At each remaining
vertex in their support the multiplicity is smaller than the corresponding
diagonal Cartan entry, which is unchanged on taking a corner.
For $U,H,D,F,T_8$ the diagonals are respectively $4,3,4,4,4$.
Thus by Section~\ref{ap:lifting:cuts} all homomorphisms from such a restriction
to a simple module that factor through projectives vanish.
The same holds for $F_4(2){:}2$ after removing projectives.
Stable adjunction at each corresponding simple module therefore gives equality
of the multiplicities in the heads at each of the first eleven restrictions.
Apply Appendix~\ref{app:lifting}, Section~\ref{ap:lifting:rules},
to the representatives without projective summands before each deletion.
Their restrictions correspond, including at the simultaneous deletion
of the first four vertices.

\paragraph{Images for $F_4(2){:}2$.}
For clarity the first change for $F_4(2){:}2$ is right mutation at every vertex except $2$, followed by $\Omega$. In this heart the sign has layers $2/(1+16)/2$ from the head. Removing $1,2,4,6$ gives the simple $16$. Use $L(S),R(S)$ for simultaneous left and right mutation outside $S$ followed by $\Omega^{-1},\Omega$, respectively, $R_0(S)$ for the unshifted right mutation outside $S$, and $\lambda(S)$ for unshifted left mutation at $S$ itself.

Here are the changes for the next seven pairs. After each sequence of operations delete the simple at the indicated vertex.
\[
\begin{array}{c|l|r}
 &\text{Operations}&\text{Vertex}\\\hline
 j&R(5,7)&7\\
 l&R(17),R(8)&8\\
 R&R(19,20),R(19,20,22,24),&\\
  &R(20,22,24),L(22),R(9)&9\\
 D&L(10,12,20),R(10,12,15,19,23),R(3)&3\\
 F&R(16),L(12,14,19),R(12,14,17,24),&\\
  &L(15,24),R_0(5,12,15,17,19,24)&15\\
 T_{10}&\Omega,R(12),\lambda(10,11,14,18,24),\lambda(12)&13\\
 T_4&\Omega^{-3},L(16,17,18),R(16,17,18,24),&\\
 &\lambda(5,10,11,12,18,19,20,21,22,24)&14
\end{array}
\]
For the last two pairs follow the restricted covers at $l,U$ through these changes, starting on the other side with the covers restricted at the deletions of $8,1$ respectively. After deletion of $l$ its cover restricts to $T_{10}$ by the reductions at $42,73$. After deletion of $F$ the cover at $U$ restricts to $T_4$ by the reductions at $10,27,77,100$. The lengths of the image of $T_{10}$ immediately after deletion of $15$ and after the four subsequent operations are $96,21,7,2,1$. The image of $T_4$ just before the last left mutation has layers $14/(10+19)/18/(11+22)/(5+21)/(12+20)/24$.

For the image of $K$ the next six restrictions are as follows.
The columns of the table give the lengths after removal of projective summands
before and after restriction, and the head and socle at the vertex being deleted.
\[
\begin{array}{ccrrc}
\toprule
\text{Baby}&F_4(2){:}2&\text{before}&\text{after}&
       (\text{head},\text{socle})\\\midrule
j&7&1&1&(0,0)\\
l&8&1&1&(0,0)\\
R&9&1&1&(0,0)\\
D&3&1&1&(0,0)\\
F&15&34&31&(1,1)\\
T_{10}&13&42&42&(0,0)\\
\bottomrule
\end{array}
\]

For the deletion of $T_4$, calculate instead with the first syzygy of the image of $T_8$. Just before this deletion $T_8$ and $T_4$ are distinct simple modules on the Baby Monster side. Thus the image of $T_8$ for $F_4(2){:}2$ has no head at $14$ by stable adjunction. Its projective cover
restricts to a projective, so the first syzygy restricts stably to
the first syzygy of the restriction. This extra shift can be absorbed
in the new corner for $F_4(2){:}2$.

To obtain this syzygy before restriction, use $\Omega^{-1}$ followed by
\[
            L(16,17,18),\quad R(16,17,18,24),\quad L(14,16,17,23).
\]
Indeed the first shift replaces $\Omega^{-3}$ and the shift in the
last left mutation contributes a cosyzygy, giving the net extra syzygy.
The four lengths are $32,82,28,94$. The last coordinate at $14$
is $4$, with no head or socle there.

\par
Deletion gives the following vector in the algebra for $F_4(2){:}2$
of dimension $1063$ and Cartan determinant $326$.
\[
\begin{array}{c|rrrrrrrrrrrrr}
  &5&10&11&12&16&17&18&19&20&21&22&23&24\\\hline
  &4&3&7&8&5&5&10&9&9&11&11&4&4
\end{array}
\]
Apply the following four mutations with the shifts specified above on this algebra. The
last column gives the length of the image of $T_8$ after each mutation.
\[
\begin{array}{lrr}
\toprule
\text{Mutation}&\dim\text{ algebra}&\text{length}\\\midrule
R(16,17,23)&688&32\\
L(16)&560&12\\
L(16,19)&620&19\\
R(19)&508&1\\
\bottomrule
\end{array}
\]
For example after the second mutation its radical layers are
\[
           16/18/(17+22)/(5+21)/(12+2\cdot20)/(23+24)/19 .
\]
The resulting simple is $19$. The heads of its first two syzygies are $16$ and
$17+20$. Deleting $19$ gives the algebra of dimension $464$ for $F_4(2){:}2$
on $5,10,11,12,16,17,18,20,21,22,23,24$, with Cartan determinant
$236$. Thus in the stable category $T_8$ corresponds to a simple module. Recognition in
the full heart by Appendix~\ref{app:lifting} gives the correspondence
in both directions and preserves the first eleven pairs.

\paragraph{The thirteenth pair.}
Project the products of the endotrivial module with $X,Y$ to block $2$, obtaining modules $A,Z$. The ordinary lifts have characters $17+55$ and $20+88+103$, giving
\[
 [A]=X+2R+T_5,\qquad
 [Z]=2Y+2j+2T_9+T_{10}+T_3+T_5+W_0+W_0^*
\]
where $W_0,W_0^*$ are the nonreal pair in $b_{88}^0$. By \eqref{ap:sevsign:eq:sign} the corresponding modules in the original heart are the simples $5,7$. Indeed tensoring by the sign interchanges $\psi_6,\psi_7$ and $\psi_9,\psi_8$. In this order their reductions are $4,5,6,7$ in both possible decomposition matrices by Appendix~\ref{app:th}. The multiplicities on the Baby Monster side are smaller than the corresponding diagonal Cartan entries. At the two nonreal vertices this follows already from $88$ and $45$ or $46$. Thus the same restriction calculation applies. Both omit $T_4$, so their corresponding modules admit the same calculation by syzygies at $14$.

After deletion of $13$ their lengths for $F_4(2){:}2$ are $1,74$, after deletion of $14$ they are $59,46$, and after deletion of $19$ they are $49,36$. For the first module the head is $5$ and the vector, in increasing order of the vertices, is
\[
                   (6,2,3,5,4,3,4,8,3,4,2,5).
\]
It is the column of its projective cover minus one copy of $5$, so the kernel of the cover is simple. The restriction of $A$ is $T_5$. Applying $\Omega$ to the entire corner for $F_4(2){:}2$ therefore gives the thirteenth pair. Deleting $5$ leaves an algebra of dimension $371$ and Cartan determinant $192$.

In these module calculations one can use minimal left or right approximations between the projectives for each mutation. Evaluate the induced functor on the modules using maps of complexes and take the indicated shifts, removing projective summands before taking the radical series.
\par\endgroup

\clearpage\section{A syzygy in the second Baby Monster block}\label{app:sevsyzygy}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\newtheorem{Appsevsyzygyprop}{Proposition}
Use right modules over the corner $\Lambda$ of the second Baby Monster block on the eleven vertices left after the thirteen pairs in Appendix~\ref{app:sevsign}. Write $i$ for $T_i$ at the real vertices $1,2,3,6,7,9,11$. Let $N=T_9$, $M=P_5|_\Lambda$ and $K=\Omega M$. Let $J$ be the restriction of the original cover at $j$ and $Z$ the restriction of the component in block $2$ of $W\otimes_k Y$ in that appendix. Use $(-)^*$ for contragredient duality. The argument below shows that $J$ is uniserial $H/N/O$, where $H$ now denotes one of the two nonreal simples at $88$ and $O=H^*$. Write $T=\radm J=N/O$. The other nonreal pair is $V,V^*$.

\begin{Appsevsyzygyprop}
Let $K$ be the first syzygy over $\Lambda$ of $M=P_5|_\Lambda$, and let $Q$ be the largest quotient of $K$ supported on the nonreal simples. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For some $A\in\{V,V^*\}$ and some integer $t\ge0$,
\[
 \hd K=O\oplus A^t,\qquad \soc K=N,\qquad
 \Ext^1(K,N)=\Ext^1(K,O)=0 ,
\]
\[
 \Ext^1(O,N)=\Ext^1(N,H)=0,\qquad t\,\dim\Ext^1(A,N)=0 .
\]
\item The space of maps $Q\to Q^*$ is one-dimensional. Each nonzero such map has uniserial image $O/H$, and $\Ext^1(O,H)\ne0$.
\item The ordinary character $166$ occurs in each of $P_H,P_O$, and $106$ occurs in neither.
\item The layers of $M$ are $N/(3+6)/N$ over $\Lambda$.
\end{enumerate}
\end{Appsevsyzygyprop}

\paragraph{The modules on eleven vertices.}
On each of the covers at $H,O$ let $b$ be the entry at $106$. $0\le b\le1$ by $C_{21}$ of Appendix~\ref{app:sevsign}. In the order $M,Z,J$ the ordinary representatives are $103+106,88+103,88$ after restriction, with classes
\[
          2N+3+6+b(H+O),\qquad 2N+3+H+O,\qquad N+H+O .
\]
All three are self-dual and have no projective summand. For the covers use Lemma~\ref{ap:lifting:lem:proj}, and for $Z$ use multiplicities. For $F_4(2){:}2$ start with the original simple $7$ for $Z$, and with the restrictions of the projective covers at $5,7$ on deleting these vertices for $M,J$, respectively, as in Appendix~\ref{app:sevbchain}. At deletion of $14$ one can use the calculation by syzygies also for $J$, since it omits $T_4$. For $J$ the length after this deletion is $87$, then $28,28,47,29$ through the four changes, then $28$ after deletion of $19$ and $50$ after $\Omega$, just before deletion of $5$. In increasing order of the vertices at dimension $371$ the three vectors are
\[
\left(\begin{array}{*{11}r}
2&3&5&4&3&4&8&3&4&2&5\\
0&1&0&1&0&0&1&1&1&0&2\\
2&5&8&3&4&4&7&2&3&2&5
\end{array}\right).
\]
The two matrices of pairings by the respective inverse Cartan matrices, multiplied by $192$, are
\[
 \begin{pmatrix}340&184&20\\184&304&152\\20&152&148\end{pmatrix},
 \qquad
 \begin{pmatrix}1108&184&980\\184&304&152\\980&152&1684\end{pmatrix}
\]
for the Baby Monster and $F_4(2){:}2$ respectively. On the first side project onto the span of the seven remaining real covers and
\[
            21+106,\quad22+106,\quad45-103-106,\quad46-103-106.
\]
Indeed these eleven characters are independent and vanish on the singular classes. They have coefficients $0$ at the thirteen omitted characters
\[
                 2,4,10,17,20,27,42,55,63,73,77,85,100 .
\]
The three singular conditions are independent on the other fourteen ordinary characters. This gives precisely the span of the remaining covers, so the calculation applies for all choices of the nonreal columns.

For $F_4(2){:}2$ the dimensions of the Hom spaces from the
first module, its projective cover and its syzygy to each of the
three modules are given by the row $i=1$ of the table at the end
of this appendix, in order $M,Z,J$ of the targets.
From the third module to itself and to the second the triples are $(9,24,15)$ and $(1,2,1)$, respectively. The stable endomorphism ring of the second module and the space of stable homomorphisms from the third to the second both have dimension $1$. To compute them, solve the linear equations expressing compatibility with the module actions, and quotient by the maps through the injective hull of the source. The difference between the dimension of the space of homomorphisms and the pairing by the inverse Cartan matrix is invariant by \S\ref{sev:start}. Thus the corrections to the first three dimensions of spaces of homomorphisms, in order from $M$ to $M,Z,J$, are $-4,0,-5$, and that to the endomorphism dimension of $J$ is $-8$. Using also the exact sequences of the projective covers gives
\[
\begin{gathered}
 (\dim\Hom(M,M),\dim\Hom(M,Z),\dim\Hom(M,J))=(2,1,0),\\
 \Ext^1(M,M)=\Ext^1(M,Z)=\Ext^1(M,J)=0,\\
 \dim\End J=1,\quad\Ext^1(J,J)=\Ext^1(J,Z)=0,\quad
 \Hom(J,Z)\ne0 .
\end{gathered}
\]
Also $Z$ is indecomposable. The self-dual module $J$ with $\End J=k$ cannot have $N$ in its head since it would occur also in the socle and split off, nor can both nonreal simples occur there. It is therefore $H/N/O$ with the given choice of $H$. The sequence of $O\subset J$ gives $\Ext^1(J,O)=0$, since a map $J\to J/O$ is determined by the image of the generator at $H$. As $T$ has no quotient $O$, the sequence $T\subset J$ gives $\Ext^1(H,O)=0$.

\paragraph{The head of $M$.}
Work over the Witt ring $\mathcal{O}$ of $k$, with $p=7$. By Lemma~\ref{lem:orderpair}, applied as in Appendix~\ref{app:sevsign}, the diagonal order for a projective with multiplicity-free character consists of the tuples with common residue modulo $p$ and
\[
                    \sum_a b_a(1)x_a\equiv0\pmod {p^2},
\]
where $a$ runs over the support.

For the twenty columns of Appendix~\ref{app:sevsign} take a variable in $\mathbb{F}_2$ for each ordinary constituent of a column, representing for a real constituent the parity of the valuation of the form on its multiplicity space. The two nonreal constituents $21,22$ occur only at $X$, and their variables are set to $0$. Only differences for the same character matter. Take the first variable for each character to be $0$, including the sole variable for each character occurring only once. Distinct columns have at most two common constituents. For each pair with nonempty intersection sum their variables over the common constituents and set the sum to $0$ in $\mathbb{F}_2$. In addition require difference $1$ on the common constituent of least index for each pair
\[
                 (Y,j),(X,R),(U,H_0),(j,l),(D,R),(D,H_0),
\]
where $H_0$ is the earlier simple on $27$. For the first four use the products from the head back to the socle through the indicated middle factor on the modules with a vertex of order $7$ in Appendix~\ref{app:sevm9}. The middle factor $X$ can be reached only from $R$ and $U$ only from $H_0$, since $P_X$ and $P_{H_0}$ have no common ordinary constituent, and neither do $P_U$ and $P_R$. For $j,l$ this product is nonzero since the single $l$ lies in the middle layer of $j/(Y+l)/j$. The last two differences were proved in Appendix~\ref{app:sevsign}. The $104$ equations have rank $76$ on $76$ variables by elimination. The sum $d_{ij}$ is $1$ for every intersection of size $2$ except those of $Y$ with $p_2,p_6,p_{10}$, and $2$ for these three and the intersections of size $1$.

In particular the lattice between $5,9$ has coordinates $103,106$ and meets each axis in $p$ times its projection, by Lemma~\ref{lem:orderpair}. Modulo these intersections it is a line with both coordinates nonzero. The same holds between $9$ and each of $3,6$. Between $5$ and either $3$ or $6$ there is just one common constituent. Consequently the products from $5$ through $9$ to each of $3,6$ attain their minima on the common constituent. Indeed composing at the minima in both directions gives total valuation $1+1=2$, the sum on that one constituent. The products from $5$ through $3$ or $6$ to $9$ have valuation $1$ above the minimum, by the same calculation and adjunction, so they generate the intersection with the corresponding axis. Thus on $M$ the actions from $9$ to $3,6$ have a common kernel of dimension $1$, which is the subspace generated at $9$ by either $3$ or $6$. The restriction to the real vertices has layers $N/(3+6)/N$ and endomorphism dimension $2$.

The top $N$ survives in $M$. Indeed an action from a nonreal vertex into $9$ followed by the map to $3$ vanishes. In the lift of $M$ only $106$ contributes at the nonreal vertices and only $103$ at $3$. The socle $N$ survives by duality. Neither $3$ nor $6$ occurs in the head. There is no quotient $O$ since $\Hom(M,J)=0$. If $H$ occurs in the head, then $b=1$ and $O$ embeds in $M$. Since $M$ and $M/O$ have the same restriction to the real vertices, $\Hom(M,M/O)$ embeds in the endomorphism space of this restriction. Indeed a nonzero map vanishing there would have image $H$, giving a submodule $H$ of $M$ since $\Ext^1(H,O)=0$, impossible by duality. But $O\subset T$ gives an injection of $\Hom(M,N)$ into $\Ext^1(M,O)$ since $\Hom(M,T)=0$. Now $O\subset M$ gives
\[
           \dim\Hom(M,M/O)=\dim\End M+\dim\Ext^1(M,O)\ge3,
\]
a contradiction.

\paragraph{Maps from the first syzygy.}
The module $M$ is self-dual with simple head
and socle $N$. Thus $K$ and $K^*$ sit in
\[
     0\to K\longrightarrow P_N\xrightarrow{\pi} M\to0,\qquad
     0\to M\xrightarrow{\iota}P_N\longrightarrow K^*\to0 ,
\]
and $\soc K=N$. Also $\dim\End M=2$ and
$\Ext^1(M,M)=0$. Thus $\Hom(K,M)=0$ since
$\dim\Hom(P_N,M)=2$. The calculation for $F_4(2){:}2$ below gives $\Ext^2(M,M)=0$.
Consequently
\[
    \Hom(K,P_N)\ \xrightarrow{\sim}\ \Hom(K,K^*)
\]
is an isomorphism of spaces of dimension $2$. Here $P_N$ is also the
injective hull at $N$, and $[K:N]=4-2=2$.

\par
\paragraph{Two maps.}
Choose $\pi,\iota$ by left multiplication by opposite elements between $5,9$ attaining their minima at both $103,106$. Such an element generates the lattice on these two components over the diagonal order by Lemma~\ref{lem:orderpair}, since one may use the entry $p$ on one component and another component outside these two to correct the trace. Thus $\pi$ is onto at $N$ and hence onto, and $\iota$ is injective by duality. The endomorphism $\pi\circ\iota$ of $M$ has rank $1$ at $N$. Indeed their product on the diagonal at $5$ has valuation $1$ at $103,106$ and is $0$ at $55$. The two nonzero entries divided by $p$ differ modulo $p$, by trace integrality since the degrees $b_{103}(1),b_{106}(1)$ have residues $5,3$ with nonzero sum. The action on the lattice on these two components therefore maps a generator to a nonzero vector in the common kernel and kills that line. The cokernel of any embedding into the injective hull is $K^*$. Consequently
\[
             f\colon K\hookrightarrow P_N\twoheadrightarrow K^*
\]
is nonzero at $N$, since the image of $\iota$ and the kernel of $\pi$ at $N$ both have dimension $2$ and their intersection has dimension $1$.
It is also nonzero at $11$ since $[P_N:11]=1$ and $[M:11]=0$.

The integral lift of $K$ given by the kernel of the
lifted $\pi$ has ordinary character $88+166$. Indeed $\pi$ is onto
also over the Witt ring by Nakayama's lemma, and the two ordinary
characters are $88+103+106+166$ and $103+106$. Let $d$ be the diagonal
element at $N$ with entries $p,6p,0,0$ on those four components in the order
just given. It belongs to the order by the common residue and trace
criterion since the degrees of these four characters have residues $5,5,3,1$.
The map $K\hookrightarrow P_N\xrightarrow{d}P_N$ is nonzero.
Indeed the diagonal element $(p,0,0,2p)$ belongs to the lifted kernel,
and its product with $d$ has $p^2$ on $88$ and $0$ elsewhere,
nonzero modulo $p$ times the order by the trace criterion.
This map vanishes at $11$, so it is independent of the inclusion.
Its projection
\[
             g\colon K\longrightarrow P_N\longrightarrow K^*
\]
is therefore also nonzero and independent of $f$.

Multiplication by $d$ on the kernel uses only the component at $88$, with scalar
$p$. Thus the map into $P_N$ is supported only at $N,H,O$, with
rank at most $1$ at each of $H,O$. Its value at $N$ lies in the
projective socle by the diagonal order, since a diagonal kernel
element has all entries divisible by $p$. Hence $g$ is zero at
every real vertex. The only maps $K\to K^*$ vanishing on the real
vertices are the multiples of $g$, since $f$ is nonzero there.
These maps form a space naturally isomorphic to $\Hom(Q,Q^*)$ by the universal properties
of quotient and submodule. Duality preserves this line, so $g$ has
rank $1$ at both $H$ and $O$. In particular character $166$ has to occur
at both $H$ and $O$. At a vertex where it was absent, multiplication by $d$ on the
kernel would be just scalar $p$, hence zero after reduction.

\par
\paragraph{The head.}
Every real simple $S$ is self-dual. If it is a quotient of $K$,
then the composite $K\to S\to K^*$ is nonzero and supported at a single
real vertex. This is impossible because each map $cf+bg$ with
$c\ne0$ is nonzero at both $N$ and $11$.
Similarly no two dual nonreal simples can both be quotients, since
the composite through one of them would be supported at a single
nonreal vertex, whereas $g$ has rank $1$ at each of two distinct vertices.

The sequence $O\subset J$ gives
$\Ext^1(M,O)\simeq\Hom(M,J/O)$, since
$\Hom(M,J)=\Ext^1(M,J)=0$ as proved above.
Every map into $J/O=H/N$ lands in its socle since the head of
$M$ is $N$. Therefore
\[
        \dim\Hom(K,O)=\dim\Ext^1(M,O)=1 .
\]
This proves the head statement. In particular $g$ has image
a quotient of length $2$ of $K$ with factors $O,H$ but no quotient
$H$. Thus the image is $O/H$.

\paragraph{Vanishing of extensions.}
For the module $Z$ above the corresponding modules for $F_4(2){:}2$ give $\Ext^1(K,J)=\Ext^1(K,Z)=0$ by the second syzygy calculation below.
The sequence $T\subset J$ gives $\Ext^1(K,T)=0$ since
$\Hom(K,H)=0$. Now $\Hom(K,N)=0$ gives $\Ext^1(K,O)=0$
by $O\subset T$.
The self-dual module $Z$ has $N$ in its head. Indeed the single $3$ would split off if it occurred there. Nor can $H,O$ alone generate $Z$, since the two nonreal coordinates occur only on $88$ and the coordinate at $3$ only on $103$, so every action from the former to the latter vanishes already on the integral lift. Thus $N$ occurs in the socle as well, and these occurrences are distinct since $Z$ is indecomposable.

\paragraph{The quotient of $Z$.}
For the argument only an upper bound on $\Hom(K,Z/N)$ is needed.
Every map $K\to Z/N$ lands in the kernel of the quotient onto the
top $N$ since $K$ has no real quotient. This kernel has factors
$3,H,O$, each once. Only $O$ among these factors occurs in the head of $K$. Since $\Hom(K,H)=\Hom(K,3)=0$, a composition
series gives $\dim\Hom(K,Z/N)\le1$ regardless of the layers.
Moreover $\dim\Hom(K,Z)=1$, by applying $\Hom(-,Z)$
to the first projective sequence and using the dimensions
$\dim\Hom(M,Z)=1$ and $\Ext^1(M,Z)=0$. Its map to $\Hom(K,Z/N)$
is injective, hence surjective. Now $\Ext^1(K,Z)=0$ proves
$\Ext^1(K,N)=0$.

\par
\paragraph{The action from $O$ to $H$.}
Take the bases of the multiplicity lines at $88$ given by the lattice for $J$. The minima for the actions $H\to N$ and $N\to O$ are $0$ since they act nontrivially on $J$. The minimum valuations in the two reverse directions are both $1$ at $88$. Indeed on each of $H,O$ multiplication by $d$ on the kernel gives a vector supported on $88$ with valuation at least $1$ above the minimum for maps out of $N$. It survives reduction since $g$ has rank $1$ there. By trace duality the minimum for vectors supported on $88$ is $2$ minus the opposite minimum. Thus each sum of the two minimum valuations is at most $1$ and is positive since the products are radical on the component at $88$ of multiplicity $1$. In particular the minimum valuations for maps out of $N$ supported on $88$ alone are $2$ at $H$ and $1$ at $O$.

The image of $d$ on $K$ is supported on $88$, and its
projection $g$ has rank $1$ at both $H$ and $O$. Thus the
two generators supported on $88$ give nonzero elements of
$K^*$ at $H,O$, respectively, spanning the two coordinates of the image
of $g$. The minimum valuation on the space of maps from $O$ to $H$ is at least
$1$, by multiplying on the left with the space of maps from $N$ to $O$.
It is exactly $1$ since the map $O\to H$ in the image of $g$
must act nontrivially. For a larger minimum, every product
with the generator supported on $88$ at $O$ would lie in
$p$ times the corresponding space at $H$.

In the integral lift of $Z$ the $O,H$ coordinates at $88$ have
lattices $\mathcal{O},p\mathcal{O}$, with the projection at $N$
normalised to $\mathcal{O}$ and its sublattice supported on $88$ equal to $p\mathcal{O}$.
Indeed the lattice at $N$ on the components $88,103$ cannot split into its
projections. This would split $Z$, since the two constituents have no
other common vertex in its support. The diagonal order at $N$
acts by $p$ on either projection separately, with the coefficient
at $166$ adjusted to satisfy the trace condition. The intersection
with either coordinate line is therefore $p$ times the projection. The minima $0$ for $H\to N$, $N\to O$ and $1$ for the reverse actions now force the two claimed lattices. For example the projection from $N$ to $H$ gives the inclusion of $p\mathcal{O}$ in the lattice at $H$, and the action back into the intersection at $N$ gives the opposite inclusion.
Thus a product of two
radical maps
\[
                         O\longrightarrow H\longrightarrow N
\]
acts nontrivially on $Z$. Indeed the two minima are $1$ and $0$.
Every nonzero map $K\to Z$ has image meeting the $O$ coordinate,
since the only head factor of $K$ occurring anywhere on $Z$ is
$O$. Hence $(\radm^2 K)_N$ contains an element with nonzero
image in $Z$.

Independently the path from $11$ through $3$ to $N$ gives a
nonzero element of $(\radm^2 K)_N$ which is killed by every map
to $Z$, since $Z_{11}=0$. At $11$ the kernel is the full space of maps from $9$ to $11$ with support $166$. The sum of minima along $9,11,3,9$ at $166$ is $2$. Indeed $d_{9,11}(166),d_{11,3}(166),d_{3,9}(166)$ are $2,1,1$ respectively by the parity calculation, and the sum along the reverse path is the same by adjunction. Their product at the minima is supported on $166$ and has
entry $p^2$ up to a unit. Its reduction is nonzero by the trace criterion.
These two independent elements exhaust the
coordinate $K_N$ of dimension $2$. Consequently $\Hom(\radm K,N)=0$.
Applying $\Hom(-,N)$ to the exact sequence with kernel $\radm K$
and quotient $\hd K$, and using $\Ext^1(K,N)=0$, gives
$\Ext^1(\hd K,N)=0$. Duality now gives $\Ext^1(N,H)=0$.

\paragraph{Eliminating $106$.}
The dimension of $\Ext^1(H,N)$ is $1$. Indeed $\Hom(J,Z)\to\Hom(J,Z/N)$ is onto, since the target has dimension at most $1$ by the multiplicity of $H$ and a nonzero map to $Z$ cannot have image in $N$. Since $\Ext^1(J,Z)=0$, this gives $\Ext^1(J,N)=0$. Apply the sequence of $T\subset J$, using $\dim\Hom(T,N)=1$ and $\Hom(J,N)=0$.

Suppose $b=1$. $\dim\Ext^1(N,O)=1$ by duality. If $O$ occurred in the second layer of $M$, then there would be a nonsplit quotient $N/O$, necessarily isomorphic to $T$, contrary to $\Hom(M,J)=0$. Thus some path of length at least $2$ from the top $N$ acts nontrivially into the unique $O$. The second $N$ lies in the socle. No action from $3$ reaches $O$ since only $103$ contributes at $3$ and only $106$ at $O$ on $M$, and $\Ext^1(H,O)=0$. Thus $6\to O$ acts nontrivially, as does $H\to6$ by duality. Each of $H,6,O$ has multiplicity $1$, so the two nonzero actions compose nontrivially. No path acting nontrivially can pass twice through any of these coordinates, since a radical endomorphism acts nilpotently on its one-dimensional space. The branch through $3$ has no arrows acting to or from these three coordinates, by the same calculation with $103,106$. It follows that $H$ is reached from the top $N$ and $O$ maps to the bottom $N$. In particular the last two layers are $O/N$, contradicting $\Ext^1(O,N)=0$. This proves $b=0$. The layers of $M$ are therefore those of its restriction to the real vertices. \hfill$\square$

\paragraph{Calculations.}
For $F_4(2){:}2$, the following table gives the triples of dimensions of spaces of module homomorphisms from $\Omega^{i-1}M'$, its projective cover and $\Omega^iM'$ to the modules corresponding to $M,Z,J$.
\[
\begin{array}{c|ccc}
 i&M&Z&J\\\hline
 1&(6,8,2)&(1,1,0)&(5,7,2)\\
 2&(2,10,8)&(0,1,1)&(2,9,7)\\
 3&(8,15,7)&(1,3,2)&(7,14,7)
\end{array}
\]
Here $M'$ corresponds to $M$. Take the syzygies on the $F_4(2){:}2$ side. Their lengths are $25,67,58$, respectively. The first and last entries of each triple sum to the middle entry, so $\Ext^i(M,Y)=0$ for $Y=M,Z,J$ and $1\le i\le3$ by the exact sequences of the projective covers and the stable equivalence. The argument does not determine $t$.
\par\endgroup

\clearpage\section{The case with three vanishing entries}\label{app:sevbranch}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\Ext\relax\newcommand\Ext{\operatorname{Ext}}
\let\st\relax\newcommand\st{\underline{\Hom}}
\let\End\relax\newcommand\End{\operatorname{End}}
\newtheorem*{Appsevbranchtheorem}{Theorem}
Work over $k=\overline{\mathbb{F}}_7$ with the stable equivalence on the eleven remaining vertices of Appendix~\ref{app:sevsyzygy}, after deletion of thirteen pairs. The first nine pairs are those used in Appendix~\ref{app:sevsign}. Use $W$ for the head $H$ of $J$ in Appendix~\ref{app:sevsyzygy}. For $i=V,W$ write $b_i,w_i$ for the entries of the cover at $i$ at $106,121$, respectively. The dual cover has the same entries since these ordinary characters are real. Let $h=W$ and $o=h^*$. The preceding two appendices give $b_V=b_W=0$.

\begin{Appsevbranchtheorem}
Suppose $w_V=w_W=0$. Then the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The bounded derived category of the principal block of $F_4(2){:}2$
has a heart of finite length with finitely many simple objects in which six
further simples of the Baby Monster correspond to simples in both
directions, simultaneously with the first thirteen pairs. The
six new pairs are
\[
\begin{array}{r|rrrrrr}
\text{Baby}&T_7&T_6&T_9&T_3&h&o\\
F_4(2){:}2&16&17&24&21&22&11
\end{array}.
\]
\item The remaining algebra for $F_4(2){:}2$ has dimension $38$ and Cartan determinant
$48$. The remaining simple modules for the Baby Monster are $T_1,T_2,T_{11},V,V^*$.
\end{enumerate}
\end{Appsevbranchtheorem}

Here is the count before using the conclusion $b_W=0$ of Appendix~\ref{app:sevsyzygy}. Choose the cover at $V$ containing $21$. In addition to $21$ and one of $45,46$ for $V$, and $88$ and one of $45,46$ for $W$, only the ordinary characters
\[
                  106,118,121,134,161,166,167,176
\]
can occur by Appendix~\ref{app:sevsign}. Vanishing on the singular classes gives the entries in this order
\[
                  (b,b+w,w,c,a,r,c+a-w-\delta,r+c-1)
\]
with $\delta=1$ for $V$ and $0$ for $W$. Use $b_V=0$ and $0\le b_W\le1$. In each column take $0\le w\le1$, $0\le c\le5$, $0\le a\le3$ and $0\le r\le5$, by the bound from $C_{21}$. For each choice with nonnegative entries write $D_V,D_W$ for the sums of the corresponding dual pairs of projective characters. Require that
\[
                     C_{21}-D_V-D_W,\quad C_{33}-2D_W,\quad
                     B-D_V
\]
are sums of $p_1,\ldots,p_{11}$ with nonnegative integer coefficients, where $B$ is the character obtained from character $57$ in Appendix~\ref{app:sevsign}. For each difference subtract the covers with indices
\[
           5,10,8,9,4,3,6,7,2,11,1
\]
in order, using the current entries at $55,73,85,88,100,103,106,118,134,166,161$ as coefficients. This leaves $2760$ pairs of vectors.

The further inequality $w_V+c_V>0$ may be imposed. Indeed the first syzygy of $4$ for $F_4(2){:}2$ has head $19$, so $\operatorname{Ext}^1(X,X)=0$. On the diagonal radical at $X$ the functional
\[
                    x\longmapsto (x_{21}-x_2)/7\bmod7
\]
is nonzero by the diagonal order of Appendix~\ref{app:sevsyzygy}, and vanishes on products of two diagonal radical elements. As there is no loop, some product through a different projective has nonzero value. Only the cover at $V$ also contains $21$, and no other cover contains $2$. If the only common constituent with the cover at $V$ were $21$, then trace duality would make the product divisible by $49$ there. Thus the two covers also meet at $118$ or $134$, as required. This leaves $2450$ pairs, of which $350$ have $w_V=w_W=b_W=0$. The calculation has imposed only necessary conditions on the projective characters. For the proof of $w_V=w_W=0$ and the lift on the last five vertices see Appendix~\ref{app:endbsec}.

\paragraph{Restriction convention.}
Use the given stable equivalence of Morita type and
the lifting and restriction arguments of Appendix~\ref{app:lifting}. At each deletion the restriction of the projective cover of a deleted
simple corresponds to the restriction of the cover of the corresponding simple.
By the adjunction in Section~\ref{ap:lifting:cuts},
the normalised image of a module without projective summands
has no projective summand covering a simple to be deleted.
The restriction of a previously deleted projective has no
projective summand by Lemma~\ref{ap:lifting:lem:proj}.
Also use $J,Z$ of Appendix~\ref{app:sevsyzygy}.
Here $J$ has layers $h/T_9/o$ and $Z$ has class $h+o+2T_9+T_3$.
The same lemma applies to $J$. For $Z$ each multiplicity is smaller than the corresponding diagonal entry of the Cartan matrix, also after restriction. Thus neither has a projective summand after restriction.

\paragraph{Calculations for $F_4(2){:}2$ before imposing $w_V=w_W=0$.}
Write $M_i$ for the restriction of the projective cover at $i$ and $M_F$ for the one at $F$.
Follow $M_R,M_D,M_F$ from the pairs at $9,3,15$.
Also follow the restricted covers for $F_4(2){:}2$ from the deletions at $14,19,5$
for $T_4,T_8,T_5$. At the deletion of $14$ the shorter calculation of Appendix~\ref{app:sevsign} gives one extra syzygy. Apply $\Omega^{-1}$ before restricting at $14$, then restrict, remove projective summands and apply $\Omega$ over the corner, also to the newly restricted cover. In particular just before restriction the representative for $F$ has length $83$, with $14$ occurring once in the head and once in the socle. Its syzygy has length $16$. This argument does not interchange syzygy and restriction.

At eleven vertices the order is $10,11,12,16,17,18,20,21,22,23,24$.
The four modules for $F_4(2){:}2$ for $F,D,T_4,T_8$ have lengths
$37,14,34,18$. For $X$ the first of these and $Y$ varying in
that order, the dimensions are as follows.
\[
\begin{array}{lrrrr}
\toprule
 &F&D&T_4&T_8\\\midrule
\Hom(X,Y)&7&2&6&3\\
\Hom(P(X),Y)&14&4&13&7\\
\Hom(\Omega X,Y)&7&2&7&4\\
\Hom(P(\Omega X),Y)&21&8&20&12\\
\Hom(\Omega^2 X,Y)&14&6&13&8\\\bottomrule
\end{array}
\]
Here $P$ denotes a minimal projective cover. The stable endomorphism ring of each of the four modules has dimension $1$. Thus, without any hypothesis on
$b_W,w_V,w_W$,
\[
    \Ext^i(M_F,M_s)=0\qquad(i=1,2,\quad s=F,D,T_4,T_8).
\]
Use the exact sequences of the two projective covers and the invariance
of $\Ext^i$ for $i>0$ under the stable equivalence.

\par
\paragraph{The four self-dual simples.}
Assume $w_V=w_W=0$ and use $b_W=0$.
Of the ordinary constituents of the first four covers in
the table, only those in the middle column can contribute
to the corner on eleven vertices. The last column gives all their
composition factors there.
\[
\begin{array}{ccl}
\toprule
\text{Cover}&\text{Ordinary constituents}&\text{Composition factors}\\\midrule
 F&121&T_7\\
 D&118,121&2T_7+T_6\\
 R&106,118&2T_6+T_7+T_9\\
 T_5&103,106&T_3+2T_9+T_6\\\bottomrule
\end{array}
\]
Indeed on $106,118,121$ the entries of each nonreal cover are $b,b+w,w$, and $103$ has only real constituents. Removing $T_7,T_6,T_9$ in order therefore gives the next simple module each time.

Use the following mutations for $F_4(2){:}2$, taking two cosyzygies just after deleting $16$. Delete each pair as soon as its simple is obtained.
\[
\begin{array}{llrrrr}
\toprule
\text{Module}&\text{Operation}&\text{Length}&\text{Simple}
 &\dim&\det\\\midrule
 F&\rho(16,20,23)&2&&&\\
 &\lambda(21,22,23,24)&1&16&254&148\\
 D&\Omega^{-2},\ \lambda(11,12,20,21,22,23,24)&1&17&194&122\\
 R&\lambda(20,22)&1&24&147&96\\
 T_5&\text{already simple}&1&21&126&72\\\bottomrule
\end{array}
\]
The last two columns give the dimension and Cartan determinant after deletion. Denote right and left mutations at the listed vertices by $\rho,\lambda$ respectively,
using their induced stable functors. The first module of length $2$
is $16/22$ from the head. The images of $D,R,T_5$ immediately after
the deletions of $16,17,24$ have lengths $31,2,1$. Recognition by Appendix~\ref{app:lifting} lifts each step while preserving earlier pairs.

\paragraph{Opposite extensions.}
The two modules $J,Z$ are unaffected for the Baby Monster by deletion of $T_7,T_6$.
They restrict to the same class $h+o$ after all four new deletions.
The restriction of $J$ still has the nonzero action from $h$ to $o$
given by a product through $T_9$. For $F_4(2){:}2$ the lengths of the
two representatives are successively
\[
 (45,7),\quad(40,27),\quad(24,27),\quad(21,22),\quad(19,19)
\]
on the successive corners. Apply $\Omega$, then
$\rho(10,12,20,22,23)$ and $\rho(12)$. The two intermediate
modules are $12/22/11$ and $11/12/22$, and the final ones are
$E'=22/11$ and $F'=11/22$.

\par
For each ordered pair from $\{E',F'\}$ the spaces of
homomorphisms and of stable homomorphisms both have dimension $1$.
Hence the two corresponding modules for the Baby Monster are
indecomposable and nonisomorphic. Between nonsplit extensions of
length $2$ with the same two distinct factors and the same head,
every nonzero homomorphism is an isomorphism. Since there is a
nonzero stable homomorphism between the two modules, they must have
different heads. Thus they are
$E=h/o,\ F=o/h$ respectively. In each of the four spaces the
homomorphisms already form a space of dimension $1$, so all
homomorphisms through projectives vanish.

\paragraph{A complex with four terms.}
Use Lemma~\ref{ap:sevhand:split}. Form
\[
             C=(E\longrightarrow F\longrightarrow E\longrightarrow F)
\]
in degrees $-3$ through $0$, with the nonzero maps from each head
to the next socle. Its only cohomology objects are $o$ at both ends.
Use $C'$ for the corresponding complex for $F_4(2){:}2$ with cohomology $11$ in degrees $-3,0$. The complexes correspond in the stable categories by the argument on initial segments
following Lemma~\ref{sev:split}. Indeed the adjacent maps
survive stably, and at all three stages the space of stable homomorphisms
from the initial segment with last term in degree $0$ to the
next term for $F_4(2){:}2$ has dimension $1$.

Explicitly the lengths for the initial segments for $F_4(2){:}2$ after projectives are discarded
are $2,18,56,59$. The spaces of module homomorphisms from $11$
to the final cone and back both have dimension $3$. At least
one pair has nonzero composite on $11$, also in the stable category.
To see that the other summand is $11[3]$, use the cohomology triangle
\[
                 11[3]\longrightarrow C'\longrightarrow 11
                           \longrightarrow 11[4].
\]
The lengths of the first six positive syzygies of $11$ are
$17,18,46,77,108,218$. Since $\Omega^3 11$ has length $46$, the modules $11$ and $11[3]$ are
nonisomorphic indecomposables. The split inclusion of $11$ into
the image of $C'$ in the stable category cannot have zero composite with the indicated
projection. Otherwise it would factor through $11[3]$ and split
off $11$ there. Thus the composite is a nonzero scalar, so
the triangle splits in the stable category.

The splitting lemma now applies for the Baby Monster. It gives a nontrivial
decomposition of $C$ in the bounded derived category since the two stable summands for
$F_4(2){:}2$ are nonisomorphic. Each of the simple cohomology modules must
belong to a different summand. Hence $C\simeq o\oplus o[3]$.
Stable cancellation gives $o\leftrightarrow11$, as the other
pairing would require $11\simeq11[6]$. The triangle of the
socle inclusion in $E$ then gives $h\leftrightarrow22$ by
uniqueness of the map for $F_4(2){:}2$ from $11$ into $E'$.
Lifting gives both pairs of corresponding simple modules. The algebra for
$F_4(2){:}2$ on seven vertices has dimension $97$ before this last deletion.
Removing $11,22$ gives the asserted corner on five vertices.

\paragraph{Verification.}
For $F_4(2){:}2$ start with the basic algebra of its principal block. To form the cone in the stable category of $f:X\to Y$, take the cokernel of
$(f,j):X\to Y\oplus P$, where $j:X\to P$ is an injective hull, and remove projective summands.
\par\endgroup

\clearpage\section{The last three simple modules for the Thompson group}\label{app:endth}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\sH\relax\newcommand{\sH}{\underline{\Hom}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
Work over $k=\overline{\mathbb{F}}_7$. By Appendix~\ref{app:sevjoint} the restriction $N$ of $\Omega^6R_3$ to the eleven vertices is self-dual and lifts to a lattice with character $44$. Its image on six vertices is $J$ by Appendix~\ref{app:sevV}. The following argument completes the correspondence on the five vertices left after the first nineteen pairs. This gives a standard derived equivalence lifting the given stable equivalence of Morita type between the principal blocks of $\mathrm{Th}$ and $F_4(2){:}2$. The five pairs are
\[
\begin{array}{c|ccccc}
 \text{Thompson}& I&C&V&T&u\\\hline
 F_4(2){:}2&3&12&17&18&20 .
\end{array}
\]
The two additional pairs in the \hyperref[app:sevV]{calculation
for $21$ pairs} are $I\longleftrightarrow3$ and $V\longleftrightarrow17$.
Keep both vertices throughout.

\paragraph{The modules and their orientations.}
Write $J,S$ for the modules of Appendix~\ref{app:sevV},
so $S=C/u/T$ in order from the head and $J/S=V$.
Write $G$ for the module obtained from the projective at $v$
in the corner on nine vertices by restriction
to the corner on six vertices. The corresponding vertex for $F_4(2){:}2$ is $23$.
None of $J,G,S$ has a factor $t$ on six vertices. As shown in
Appendix~\ref{app:sevV}, after right mutation at all vertices
except $t$ the three modules shifted by $[-1]$ belong to the new heart.
This shift is exact on the subcategory of modules without a
factor $t$. Deleting $t$ is fully faithful there, since their
actions factor through the quotient by the ideal generated by
the idempotent at $t$. Use the same letters on five vertices.

First determine the maps $a:J\to G$ and $b:G\to J$ on the six vertices before the common shift. Then
\[
                    [G]=C+2V+2u+T,\qquad [J]=C+V+u+T .
\]
For $F_4(2){:}2$ the modules corresponding to $J,G$ have layers
\[
          (12+17)/20/18,\qquad 17/20/18/(12+17)/20 .
\]
Solving for module homomorphisms and then taking the quotient by the maps through the injective hull of the source gives the following dimensions
\[
\begin{array}{c|rrrrrrr}
 &(G,J)&(J,G)&(G,V)&(J,V)&(J,J)&(V,G)&(G,G)\\\hline
 \Hom&1&1&1&1&1&0&2\\
 \sH&1&1&1&1&1&0&1
\end{array}
\]
on both six and five vertices. These dimensions hold also for the Thompson group. Indeed on each side there is no projective summand by the diagonal Cartan entries. On six vertices the two Cartan matrices agree by Appendix~\ref{app:seveighteen}. On five vertices they both become
\[
             \begin{pmatrix}
                 3&3&0&3&2\\3&5&1&4&3\\0&1&4&2&3\\
                 3&4&2&6&4\\2&3&3&4&5
             \end{pmatrix}
\]
in the order $I,C,V,T,u$. Indeed the projective classes at $i\ne t$ after the right mutation are $[F_6:i]P_t-P_i$ in terms of the old projectives, by duality with the simple classes $[F_6]$ and $-[i]$. Here $F_6$ has class $I+C+T+u+t$ in the notation of \S\ref{sev:principal}. The module classes agree too, so in the formula of Appendix~\ref{app:sevjoint} the pairings with the inverse of the Cartan matrix cancel. In particular $G,J$ are indecomposable.

Take nonzero $a,b$. Then $ba=0$ since $\End(J)=k$ and $J$ cannot split off $G$. The map $a$ is nonzero at $C$, since otherwise it annihilates $S$, which is generated at $C$, and factors through $V$. Thus $b$ is zero at $C$. The composite $G\to J\to V$ is nonzero stably, as it is nonzero at $17$ for $F_4(2){:}2$. Thus $b$ is nonzero at $V$.

The actions from $V$ to $u$ and from $u$ to $T$ in $J$ are
nonzero by the calculation of its layers in Appendix~\ref{app:sevV}.
Each of the three coordinates is one-dimensional. Hence
$\im b$ contains all three, and misses $C$. Thus
\[
                  [\im b]=V+u+T,\qquad \operatorname{coker} b=C .
\]

\paragraph{The reverse map.}
On the original eleven vertices take generators
\[
                         P_v\xrightarrow{x}N\xrightarrow{y}P_v
\]
of the two lattices of homomorphisms over the Witt ring. Their only common ordinary constituent is $44$, of multiplicity $1$ in both. The pairing by composition and the symmetrising form on $\End(P_v)$ induced by the coefficient of $1$ in the group algebra is perfect and has weight of valuation $-2$ on this component, so it is possible to take $x\circ y=49\,1_N$. Indeed for the regular module this pairing is the isomorphism of the symmetric order with its dual, applied to the lattice, and the pairing restricts to the corresponding duality for a projective summand.

Apply the same mutations and restrictions over this ring to obtain maps on six vertices. The mutations of the projectives lift successively. Indeed lifts of the generators used for the minimal left or right approximation still generate by Nakayama's lemma. The complexes of homomorphisms between the resulting tilting summands are bounded complexes of finite free modules over the Witt ring, exact off degree $0$ modulo $7$. Cancelling unit entries leaves only free modules in degree $0$, so endomorphisms commute with reduction. The same argument applies to evaluation on $N$ and $P_v$ when concentrated in degree $0$ after reduction. Here the first mutation fixes $P_v$, and $N$ has no quotient $O$. For the composite $\Phi$ of \S\ref{sev:principal}, which includes a deletion, use the complexes for evaluation by derived Hom proved in Appendix~\ref{app:seveighteen}. The left adjoint of restriction to a corner sends each surviving projective to the projective at the same vertex before restriction. This gives the same construction of the representing complexes over the Witt ring and after reduction. The only complexes with two terms needed at the six surviving vertices are
\[
              [P_{C'}\oplus P_{I'}\to P_H],\qquad
              [P_T\oplus P_u\to P_Z]
\]
in degrees $0,1$. For $N$ the two terms in degree $1$ give zero on evaluation since $N$ has no $H,Z$ factors. For $P_v$, the first gives zero since $\Hom(P_H,P_v)=0$. In the second, precomposition with $P_u\to P_Z$ is injective on $\Hom(P_Z,P_v)$ since this map covers $\Omega X$ and $\Hom(X,P_v)=0$. The projective at $v$ is unchanged. Restriction to a corner commutes with reduction. The resulting lifts of $G,J$ have ordinary constituents $33+44,44$, respectively, by evaluating on the projective classes of that subsection.

Write $X_0,Y_0$ for the resulting maps of lattices, from the lift of $G$ to that of $J$ and back, respectively. Thus $X_0Y_0$ is multiplication by $49$ on the lift of $J$. The claim is that $Y_0$ reduces to zero. It suffices to prove this at $C$ since every nonzero map $J\to G$ is nonzero there. On $P_v,N$ this coordinate is the original one, since neither module has $H,I$ and the first mutation fixes $P_C,P_I$. On the original $N$ every action from $V$ to $C$ reduces to zero. Indeed any map $P_C\to P_V$ gives a map from the first complex with two terms to the unchanged $P_V$, zero on $P_{I'}$. On $J$ all such actions vanish since $\im b$ contains the entire coordinate at $V$ and misses $C$. Thus every map $P_V\to N$ on reduction has image zero at $C$ since its image is generated by the coordinate at $V$. By duality, since $N$ and $C$ are self-dual and $V^*=v$ on eleven vertices, the reduction of $y$ is zero at $C$ as well.

Write $Y_0=7A_0$. In characteristic $0$ the product $A_0X_0$ on the lift of $G$ equals $7p_{44}$, where $p_{44}$ projects onto the component at $44$. If this product were zero on reduction, then $p_{44}$ would itself preserve the lattice, splitting $G$ on reduction since both constituents survive. Thus the reductions of $A_0,X_0$ are nonzero and have nonzero composite on $G$. Since these reductions are scalar multiples of $a,b$ respectively, $ab\ne0$. If $a$ were zero at $V$, then it would vanish at $u$ by the nonzero action from $V$ to $u$ in $J$, and at $T$ by $ba=0$ since $b$ is nonzero on this one-dimensional coordinate. This would give $ab=0$. If $a$ vanished at $u$ alone among $V,u$, then $\im(ab)$ would give a submodule $V$ of $G$, also impossible. Therefore
\[
                 \ker a=T,\qquad [\im a]=C+V+u,\qquad
                 \im a=\ker b .
\]
These conclusions hold on the five vertices by the exactness above.

\paragraph{Two successive cones.}
Form the complex for the Thompson group
\[
              W=(J\xrightarrow{a}G\xrightarrow{b}J)
                            \quad\text{in degrees }-2,-1,0 .
\]
Its only nonzero cohomology modules are $T$ in degree
$-2$ and $C$ in degree $0$.
In the stable category take $L=\operatorname{Cone}(a)$.
The induced map $L\to J$ is nonzero since its composite with
$G\to L$ is $b$. The calculation for $F_4(2){:}2$ gives
$\dim\sH(L,J)=1$. Thus taking a cone twice, each time on a
nonzero homomorphism in the stable category, gives the image
of $W$ up to isomorphism on both sides.
The first and second cones have lengths $21,16$.
The second is isomorphic to
\[
                         18[2]\oplus12 ,
\]
where $[2]$ denotes the second cosyzygy in the stable category.
In fact this gives an invertible module map to this sum.
Its two summands are indecomposable with stable endomorphism ring $k$.
They are nonisomorphic even stably, as the calculation with the inverse
Cartan matrix below shows.

\par
\paragraph{Lifting the two summands.}
Apply Lemma~\ref{sev:split} to $W$. Its hypothesis on maps
between consecutive terms holds since the Hom spaces from $J$ to $G$
and from $G$ to $J$ both have dimension $1$ and the nonzero maps
survive in the stable category. The lemma imposes no condition
on the radical of $\End(G)$. By the calculation of the second cone, the stable image
of $W$ has two nonisomorphic indecomposable summands.
By the observation on cohomology following Lemma~\ref{sev:split},
the two simple cohomology modules therefore give
\[
                             W\simeq T[2]\oplus C .
\]

\par
\paragraph{Distinguishing the two summands.}
For the common Cartan matrix $A$ write
$n(x)=50x^{\mathrm{t}}A^{-1}x\bmod 50$.
The calculation in \S\ref{sev:start} gives invariance modulo $50$ under the stable equivalence and on adding projective summands. A shift negates the class in the Grothendieck group of the stable category and leaves $n(x)$ unchanged. In the order $I,C,V,T,u$, this gives
\[
                      n(C)=31,\qquad n(T)=29.
\]
The values for $F_4(2){:}2$ at $12,18$ are the same respectively.
Neither simple is projective, and the Krull--Schmidt decomposition in the stable category therefore pairs $C$ with $12$ and $T$
with $18$ before shifting.

Finally the nonzero quotient $S\to C$ spans its Hom space.
It survives stably since $S$ has no projective summand.
Its kernel is $u/T$, with corresponding layers for $F_4(2){:}2$ given by $20/18$.
The inclusion of $T$ into this kernel likewise spans a
one-dimensional space and survives stably by the injective
hull argument of Appendix~\ref{app:sevV}. Its cone is $u$, corresponding
to $20$ for $F_4(2){:}2$. This completes the five pairs.

\paragraph{Conclusion.}
The normalised stable equivalence of Morita type on the final corners sends each simple module to an object isomorphic to a simple module in the stable category, in both directions. The equivalence is induced by a Morita equivalence by Hu and Xi~\cite[Proposition~3.3(4)]{ar14127301}, since the semisimple quotients are separable and neither corner has a semisimple direct summand.

For each preceding deletion the hypotheses of
\cite[Theorem~1.2]{ar14127301} hold.
For right modules, apply the theorem to the opposite algebras. The semisimple quotients are split and separable. Symmetry gives Nakayama stability of the idempotents defining the corners. The original blocks have no semisimple direct factor. A derived equivalence preserves this property for symmetric algebras, since it preserves the block decomposition and a block derived equivalent to $k$ is Morita equivalent to $k$. On taking a corner each surviving primitive idempotent still has its nonzero socle element in the radical. The two hypotheses on the images of simple modules hold by the correspondences in both directions on the omitted simples. The corner equivalence lifts at each step, starting with the final Morita equivalence. For the standard lift inducing the specified functor also on maps, use Appendix~\ref{app:lifting}, \S\S\ref{ap:lifting:same}--\ref{ap:lifting:back}. The diagram of bimodules there gives the chosen equivalence on the corner, and recognition preserves the earlier pairs. Composing these standard equivalences with the final Morita equivalence thus gives the asserted lift.
\hfill$\square$

\paragraph{Verification.}
For a map $f:X\to Y$, the cone for $F_4(2){:}2$ is evaluated as the
cokernel of $(f,j):X\to Y\oplus P$, where $j$ embeds $X$
in its injective hull, followed by removal of projective summands.
For the second cone the dimension vector is $(2,5,2,3,4)$. The space of maps to the direct sum has dimension $8$. For a basis $f_1,\ldots,f_8$ of that space, form $\sum_i z_i f_i$ in indeterminates $z_i$. Its ranks over $k(z_1,\ldots,z_8)$ at the five vertices are $2,5,2,3,4$. Thus the product of the five determinants is a nonzero polynomial. Since $k$ is infinite, all five matrices can be specialised simultaneously to invertible ones.
\par\endgroup

\clearpage\section{The principal block of the Baby Monster}\label{app:endb}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\Cone\relax\newcommand{\Cone}{\operatorname{Cone}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\B\relax\newcommand{\B}{\mathbb{B}}
\newtheorem{Appendbtheorem}{Theorem}
\begin{Appendbtheorem}
Let $k=\overline{\mathbb{F}}_7$. Then the stable equivalence
of Morita type $\mathcal{F} R_1$ between the principal blocks
of $\B$ and $F_4(2){:}2$ through the Thompson group lifts
to a standard derived equivalence. After the changes of
heart of \S\ref{sev:principal} and
Appendices~\ref{app:sevb9}--\ref{app:sev19}, followed by those
below, all $24$ simple modules correspond in both directions.
\end{Appendbtheorem}

\noindent Use the numbering of Appendix~\ref{app:sevb9}.
Represent objects of the stable category by modules without projective summands. Throughout,
$\Omega$ is syzygy, $\operatorname{fib}(f)=\Omega\Cone(f)$, and an
arrow in a one-dimensional space of stable homomorphisms denotes a nonzero class.

\paragraph{Restriction to the corners.}
For each pair of corresponding simple modules, take the
two corners on the complementary projectives.
By Section~\ref{ap:lifting:cuts}, as in
Appendix~\ref{app:sevbchain}, the restrictions of the two
projective covers correspond stably. The same holds for the
restrictions of corresponding modules without projective summands.

Apply the derived equivalences on the two sides separately.
Hu and Xi~\cite[proof of Proposition~4.5, pp.~86--87]{ar14127301}
first complete a tilting complex for a shifted equivalence
and then use a second completion for the inverse shift.
Here apply Proposition~\ref{ap:lifting:prop:complete} of
Appendix~\ref{app:lifting}, which extends a tilting complex of
the corner directly for any shift. By
Section~\ref{ap:lifting:same} the resulting equivalence
restricts to the specified change on the corner.
Repeating this through the preceding restrictions leaves the
earlier pairs in place, even for a shift of the whole corner.
If a shift is used only to compute the image of one module,
apply the inverse shift before restriction, since restriction need not
commute with syzygy.

By Section~\ref{ap:lifting:back} a simple image on the
corner gives a simple image before restriction, in both
directions.

\par
\paragraph{The twentieth pair.}
In the corners on five vertices let $D_3$ be the restriction of
the projective cover at $10$ for $\B$ and at $21$ for $F_4(2){:}2$, respectively. Write
$R_0$ for the restriction of the image of the rigid summand
of $R'$ in Appendix~\ref{app:sev19}. Set
\[
                    V=\Cone(D_3\longrightarrow\Omega^2D_3).
\]
For the Baby Monster, compute the same object as
$\operatorname{fib}(\Omega^{-1}D_3\to\Omega D_3)$.
The source and target have lengths $36,122$, respectively.
The Hom space has dimension $13$, and the subspace of maps
factoring through projectives has dimension $12$.
For $F_4(2){:}2$ use the arrow as written. The corresponding dimensions are $12,11$. Since $\Omega$ commutes with the stable
equivalence, the two cones correspond in the stable categories.
Their lengths are $182,237$.

Write $s(Y)=\dim\underline{\End}(Y)$,
$e(Y)=\dim\Ext^1(Y,Y)$ and $r(Y)=\dim\st(Y,R_0)$.
This gives the following decompositions into indecomposables.
A dash means the corresponding dimension is not needed.
\[
\begin{array}{c|rr|rrr}
 &\ell_{\B}&\ell_{F_4(2){:}2}&s&e&r\\\midrule
 E&5&1&1&0&0\\
 F&38&4&1&0&1\\
 H&139&232&1&1&-
\end{array}
\]
Take the images and kernels of sufficiently high powers of
endomorphisms, as in the Fitting decomposition, after removing
projective summands. Each of $E,F,H$ has one-dimensional
stable endomorphism ring and is therefore indecomposable.
The values of $s,e,r$ distinguish the three summands in the
stable category.

For $F_4(2){:}2$ the module $E$ is already simple at $12$. For the Baby Monster its radical
layers starting with the head are $13/(1+11)/(3+3)$.
With the vertices in the order $(1,3,8,11,13)$, make a left
mutation at $1,3,11$ followed by a right mutation at $11$.
Use the induced stable functors without any additional shift.
The lengths become $2,1$ and the algebra dimensions $317,159$.
The resulting simple module is at $13$. Delete $13\leftrightarrow12$.
The corners have dimensions $98,146$ and Cartan determinant $33$.

\paragraph{The twenty-first pair.}
Write $F$ for the restriction of the image of the second
summand. Its lengths are now $16,3$. With the vertices in
the orders $(1,3,8,11)$ and $(9,13,19,22)$, make the following
mutations. The second column gives the exponent of $\Omega$
applied before the mutation. The table also gives the length of the resulting
module and the dimension of the resulting algebra in each case.
\[
\begin{array}{c|rcc|rr|c}
 &\text{exponent}&\text{mutation}&\text{fixed vertices}&
  \ell&\dim A&\text{simple}\\\midrule
 \B&1&\text{right}&8&3&146&\\
 &0&\text{right}&1,8&1&222&8\\
 F_4(2){:}2&0&\text{left}&9,13,19&2&195&\\
 &0&\text{left}&9,13,22&1&269&13
\end{array}
\]
The total exponent of $\Omega$ before restriction is $1$ for
every module for $\B$ and $0$ for every module for $F_4(2){:}2$.
Now omit the vertices $8\leftrightarrow13$.

\par
\paragraph{Three vertices.}
The orders of the remaining vertices are $(1,3,11)$ and $(9,19,22)$. Both Cartan
matrices are
\[
           \begin{pmatrix}6&13&11\\13&31&27\\11&27&25\end{pmatrix}
           \qquad(\det=22).
\]
Follow the stable equivalence from the corner for $\B$
to that for $F_4(2){:}2$ by $\Omega^{-1}$. Let $M$ denote
the image, after all changes and restrictions but before this last
shift, of the summand of $B_M$ of length $5$ for $\B$ in
Appendix~\ref{app:sevlinks}, and likewise for the corresponding
summand on the other side. Use the same convention for $H,R_0$.
The following expressions in these modules give three pairs
for the new equivalence.
\[
\begin{array}{c|cc|r}
 &\B&F_4(2){:}2&\text{length on both sides}\\\midrule
 w&M&\Omega^{-1}M&5\\
 J&H&\Omega^{-1}H&104\\
 K&\Omega R_0&R_0&32
\end{array}
\]
Indeed the new functor sends $\Omega R_0$ on the left to
$\Omega^{-1}\Omega R_0\simeq R_0$ on the right.

For each summand of $J$, the table gives the length, multiplicities
in the respective vertex orders, and dimensions $s,e$
when needed. The entries agree on both sides.
\[
\begin{array}{r|c|rr|c}
 \ell&\text{multiplicities}&s&e&\\\midrule
 2&(0,1,1)&1&5&h\\
 76&(14,33,29)&1&2&\\
 26&(5,11,10)&6&-&
\end{array}
\]
The conditions $s=1$ and $e=5$ thus distinguish $h$ on both sides. Form
\[
 t=\operatorname{fib}(w\to h),\qquad
 U=\Cone(w\oplus w\xrightarrow{(f_1,f_2)}K).
\]
In both calculations $w$ and $K$ have multiplicities $(1,2,2)$
and $(6,14,12)$. Solving the equations for module maps between
the indicated modules gives
\[
\begin{array}{c|ccc}
 &\dim\Hom&\dim\st&\text{ranks at the vertices}\\\midrule
 (w,h)&1&1&(0,1,1)\\
 (w,K)&2&2&-
\end{array}
\]
Thus $t$ is the kernel of the epimorphism $w\to h$. Its radical
layers are $1/11/3$ and $9/22/19$, respectively. Take $f_1,f_2$
to be a basis of $\Hom(w,K)$. A change of basis acts by an
automorphism of $w\oplus w$, so the cones correspond stably.
To compute $U$, adjoin a projective cover of $K$ to the source,
take the kernel and then its cosyzygy. Equivalently, adjoin
the injective hull of the source to the target and take the
cokernel. Discard projective summands in each case. Both
calculations give length $93$.

Use Fitting decompositions as above and verify that each
endomorphism ring is local. When $s>1$, choose a vertex with
multiplicity $1$ in the head of the module. The action on its
multiplicity space gives a surjective algebra map from the endomorphism ring to $k$.
Compute a basis of the kernel $I$. Starting with the whole
module $X$, check that the spaces $I^j X$ decrease to zero by
forming at each vertex the sum of the images under the basis
elements at each step. Then $I^n=0$ for some $n$. This proves
absolute indecomposability, including
for summands with $s>1$. Every listed $s$ is positive.

\par
\paragraph{The last three pairs.}
The table includes every summand of $U$ on both sides,
counting both summands of length $5$.
\[
\begin{array}{r|c|rr|c}
 \ell&\text{multiplicities}&s&e&\\\midrule
 4&(1,2,1)&1&8&z\\
 9&(2,4,3)&1&3&\\
 66&(12,29,25)&2&-&\\
 2&(0,1,1)&1&5&\\
 5&(1,2,2)&2&-&\\
 5&(1,2,2)&2&-&\\
 2&(0,1,1)&1&4&z'
\end{array}
\]
The pairs $(s,e)=(1,8),(1,4)$ single out $z$ and $z'$, respectively.
In particular $e$ separates the two summands of length $2$. This requires no invariance
of lengths or dimension vectors under the stable equivalence.

Define successively
\[
         A=\operatorname{fib}(z\to t),\quad
         B=\Cone(z'\to t),\quad
         C=\operatorname{fib}(h\to A).
\]
All three spaces of maps have dimension $1$, with no nonzero
map factoring through a projective. For each map, the table gives the ranks
of its components, followed by the vertices and dimension vector of
the resulting simple module.
\[
\begin{array}{c|c|cc|c}
 &\text{ranks}&\B&F_4(2){:}2&\text{multiplicities}\\\midrule
 A&(1,1,1)&3&19&(0,1,0)\\
 B&(0,1,1)&1&9&(1,0,0)\\
 C&(0,1,0)&11&22&(0,0,1)
\end{array}
\]
In the first and third cases the maps are surjective, so their
kernels represent the fibres in the stable category. In the second case the map is injective
and the cokernel computes its cone. These are all the simple modules
of the two algebras on three vertices.

The normalised stable equivalence of Morita type on these
corners sends each simple module to an object isomorphic to a simple module in the stable category. It is therefore
induced by a Morita equivalence, by Hu and Xi
\cite[Proposition~3.3(4)]{ar14127301}. The semisimple quotients
are split and the corners have no semisimple summands, since
all diagonal Cartan entries exceed $1$. For all preceding deletions the hypotheses of Hu and Xi~\cite[Theorem~1.2]{ar14127301} hold as in Appendix~\ref{app:endth}, using the opposite algebras for right modules.
For the lift of the given stable functor, use
Appendix~\ref{app:lifting}, Sections~\ref{ap:lifting:same}--\ref{ap:lifting:back},
at each preceding restriction. Composing the resulting Morita
equivalence on the full algebras with the standard derived
equivalences used on the two sides gives the required lift.
\hfill$\square$
\par\endgroup

\clearpage\section{The second block of the Monster}\label{app:endm}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\newtheorem*{Appendmresult}{Result}
\let\ph\relax\newcommand{\ph}{\operatorname{PHom}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\dd\relax\newcommand{\dd}{\mathbb{D}}
\let\rk\relax\newcommand{\rk}{\operatorname{rank}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
Work over an algebraically closed field of characteristic $7$.
Use the stable equivalence $\mathcal{F} YX$ of Appendix~\ref{app:bm}
with the principal block of $F_4(2){:}2$, the projective covers
and the correspondences through $S_{115}$ proved in
Appendix~\ref{app:sevm13}. For the Monster, number the ordinary
characters as in CTblLib~\cite{CTblLib}. For $F_4(2){:}2$, number
the vertices in each of the algebras obtained by mutation.

\begin{Appendmresult}
The stable equivalence $\mathcal{F} YX$ lifts to a standard derived
equivalence. After changing the hearts on both sides by standard
derived equivalences, the $24$ simple modules correspond in both directions.
\end{Appendmresult}

\paragraph{The ten vertices after omitting $T_{144}$.}
The case $m=n=t=u=0$ was proved in Appendix~\ref{app:sevm17}.
Work first with arbitrary $m,n,t,u$ of positive sum.
This also gives the calculations with modules used there for
$m>0$. For $m=0$ and $n+t>0$ the argument will show that the two
extension groups in that appendix vanish. As there, take
$H$ in the head of any nonsimple one of $N,D,B,U$ and
write $O=H^*$. Here $[G]=139+175-161$ independently of
these multiplicities.

Delete $W=T_{144}$. For the Monster use the same letters $N,D,B,U,G$
for the restrictions. When $m=0$ write $R$ for the quotient of
$\ker(G\twoheadrightarrow D)$ by the image of $D\hookrightarrow G$ constructed below. The head and socle
of each of $N,D,B,U$ are unchanged. Indeed its projective
cover and injective envelope restrict to a projective cover
and an injective envelope since neither uses $W$.
Restriction is fully faithful on these four modules. Indeed, for
each source the adjunction map from the module induced from its
restriction is onto, with kernel supported on $W$. Every map
from this induced module to the target kills the kernel, so
the assertion follows by adjunction. In particular all four are
still bricks. The real factors of $U$ are now $T_{161}$
and the factors $T_{142},T_{163}$ for which $x_2,x_3$,
respectively, are $1$.

On the side of $F_4(2){:}2$ use the algebra of dimension
$127$ in Appendix~\ref{app:sevm17}. Write $P=C_{127}$,
$I=\{10,13,16,21,23\}$, and $e$ for the sum of the other
primitive idempotents in this algebra. Write $M,Y$ for the
restrictions to the corner for the Monster of the projective covers
of $W$ and of the original simple module $Y$, respectively.

Use the correspondences in the stable categories at
dimension $96$. For $G$ use the two triangles giving the homology
at the middle term in Section~\ref{sev:second}. In particular, for
$F_4(2){:}2$ the map from the simple $21$ into the kernel is
unique up to scalar and remains nonzero on composition with
the inclusion. By Appendix~\ref{app:lifting},
\S\ref{ap:lifting:rules}, take the representatives
without projective summands before restriction at $W$.
Thus $Y,G$ correspond to the restrictions of the modules for
$Y,G$, in that order. For $M$ use the comparison of the covers at the
pair being omitted, namely $W$ and $18$. This argument
compares modules. Form the cones only after restriction.
The classes of $M,Y$ are represented by the restrictions of the
reductions of the following ordinary characters, respectively,
\[
  144+156+163+x_1P_{161}+y_1P_{165},\qquad
  133+163+170+iP_{161}+jP_{165},
\]
where the coefficients are as in Appendix~\ref{app:sevm13}.
Here the projective classes have not been factored out.

Write $J=10/16$ in order from head to socle. Under the
comparison the modules $B,D,U,G,\Omega N$ correspond to
\[
            10,\quad23,\quad21,\quad23/13/23,\quad J .
\]
Here $G$ has no projective summand. This holds before
omitting $T_{144}$ by the construction of the homology in
Section~\ref{sev:second}. A splitting after restriction
would lift by Lemma~\ref{ap:lifting:lem:proj}.
Thus $G$ is indecomposable since it corresponds to $23/13/23$
in the stable category.

When $m=0$, $D$ is simple at $139$. By the correspondence
for $G$, $\dim\st(G,D)=\dim\st(D,G)=1$.
Since $D$ is simple the two nonzero maps for the Monster
are an epimorphism and a monomorphism.
Their composite on $D$ is zero, since $G$ is indecomposable
and distinct from $D$. The kernel of the first map has no
projective summand. Neither does its quotient $R$ by the
image of $D$. A projective summand would lift to that kernel,
and the projection onto it would extend to $G$ by injectivity.
The space of maps from $D$ into the kernel has dimension
$1$, and its generator has nonzero composite with
the inclusion in $G$ even in the stable category. For $F_4(2){:}2$ the kernel
of $23/13/23\to23$ is $13/23$, and dividing by its
socle gives $13$. Thus $R$ corresponds to $13$.
The two maps defining $R$ are dual up to scalars, so $R$
is self-dual. Its class is given by
\[
        [R]=175-139-161=T_{165}+y_2T_{142}+\delta(H+O),
        \qquad \delta=r_{175}-u .
\]
Let $q$ denote the pairing given by the inverse Cartan matrix,
and set $F=q-\dim\ph$, where $\ph$ denotes the space of maps
factoring through projectives. By Appendix~\ref{app:sevm13}
both $F$ and $q-\dim\Hom$ are invariant. For arbitrary $m$,
compute the projection for the Monster using the matrix $p$
whose rows are
\[
\begin{gathered}
 133+142+144+163,\quad139+165+175,\quad161+175+188,\\
 156+170,\quad170+187+188,\quad165+175+187+188,\\
 142+163+165+187,\quad156+163+170+187,\quad
 105-188,\quad106-188.
\end{gathered}
\]
The first eight rows span the space generated by the projective
characters of the real simple modules, by Appendix~\ref{app:sevm13}.
Interchange $105,106$ if necessary so that $H$ occurs on $105$.
In the expansions of $P_H-105+188$ and $P_O-106+188$ in the real
columns the coefficient of $P_{144}$ is $r_{144}-r_{133}=0$, as in the
calculation on six vertices in Appendix~\ref{app:sevm17}.
Thus the ten rows span the space generated by the projective
characters, and the matrix of the pairing on the ordinary
characters is $p^{\mathrm{t}}(pp^{\mathrm{t}})^{-1}p$. For $m=0$ multiplication gives
\[
   266q(R,R)=393,\quad
   266q(R,B)=-146,\quad 266q(R,U)=-124.
\]
These are also the entries at $13,10,21$ in row $13$ of
$266P^{-1}$. Hence $R$ is a brick and has no maps in
either direction with $B$ or $U$. The same holds for $N$.
Indeed $266q(R,N)=71$, and $N$ corresponds to $P_{16}/J$,
giving $266q(13,P_{16}/J)=-(-146+75)=71$. It has no quotient
$13$ and no submodule $13$. For the latter assertion use
$\Ext^1(13,J)=0$. In any extension the arrow $g$ from $13$
must be zero since $gc=hpa$, the vertex $21$ is absent and
$c$ is injective on $J$. The other arrows from $13$ have
zero targets. Thus $R$ has no submodule $H$, since at least
one of $N,B,U$ has a quotient $H$. By duality $R$ has no
quotient $O$.

Now allow arbitrary $m$. The epimorphism $J\to10$ gives a
nonsplit extension $0\to B\to V\to N\to0$ with $\Omega V$
corresponding to $16$. Indeed the epimorphism is nonzero in
the stable category and has kernel $16$. Moreover, in the
stable category the cones of nonzero morphisms $N\to M$ and
$N\to Y$ correspond to $12$ and to a module $T$ with radical layers
\[
                 5/16/(19+24)/21/5
\]
and simple socle $5$, respectively.

The calculation gives the lengths at each step. In the algebra of dimension
$96$ for $F_4(2){:}2$, form the modules corresponding to $B,G,W$
by the kernels, quotients and direct summand in
Section~\ref{sev:second}. Use the columns $M_J,M_F,S$, respectively,
of the table of six modules in Appendix~\ref{app:sevm17}.
The unshifted left mutation at $10$ gives dimension $110$
and takes the module for $W$ to $18$. In the table below
$C_M,C_Y$ denote the two cones. For $M$ start with the cover at $18$
just before omitting it. In dimension $102$, after omitting
$18$, both $\Hom$ and $\st$ from the module corresponding to $N$
to either target have dimension $1$. Adjoin the injective
envelope of the source to each target, using a nonzero map
and the inclusion into the envelope as components. Take the
cokernels and remove projective summands, then apply the
mutations to both cones. At each mutation use
the complexes and cohomology of
Appendix~\ref{app:lifting}, \S\ref{ap:lifting:applications},
removing projective summands. The modules for $D$ have length
$1$ at each step.
\[
\begin{array}{c|rrrrrrr}
 \dim & B&N&U&G&M&C_M&C_Y\\ \midrule
 102&16&2&1&13&3&13&21\\
 144&18&2&6&5&3&20&28\\
 146&17&2&3&5&3&17&34\\
 191&24&2&3&3&3&17&39\\
 179&4&20&15&3&18&4&35\\
 135&13&26&1&3&27&1&8\\
 108&2&15&1&3&16&1&6\\
 127&1&22&1&3&23&1&6
\end{array}
\]
For example, the kernel of the projective cover of the last
module corresponding to $N$ is $J$, so this module is $P_{16}/J$.
From this module to the one corresponding to $M$ the space of
homomorphisms has dimension $6$, and the composites through the
projective cover of the target span a subspace of dimension $5$.
There is a map of rank $22$ outside this subspace with simple
cokernel $12$. This gives the same first cone.
For the second cone the final module is $T$ above.
For $T$ the composite $P_5\twoheadrightarrow T\hookrightarrow P_5$
of a projective cover and an injective envelope is, up to a nonzero
scalar and addition of a map with image in the socle, the element
\[
 u_5=2(2\alpha+\beta),\qquad
 2[T]=[P_5]-[10]-[13]-[16],
\]
with $\alpha,\beta$ as in Appendix~\ref{app:sevm17}.
Indeed the right ideal generated by $4amo+anup$ has dimension
$6$. The space of homomorphisms from this ideal to $T$ has
dimension $2$ and contains a map of rank $6$, by the arrow
equations. Thus one can take $4amo+anup$ for the image of the
trivial path at $5$ under this composite.

\paragraph{A rank calculation.}
Let $Z$ be a module with no projective summands over the algebra
of dimension $127$. Write $x=[Z]$ and $w=P^{-1}x$. Suppose $L$
corresponds to $Z$ and $\Hom(L,N)=0$. Then
\[
 q(Z,T)-\dim\ph(Z,T)
       =q(L,Y-N)-\dim\ph(L,Y).
\]
Indeed for the cone of $N\to Y$ every map from $L$ through
a projective lifts to such a map to $Y\oplus I_N$, where
$I_N$ is the injective envelope of $N$. None is lost since
$\Hom(L,N)=0$, and $q(L,I_N)=\dim\Hom(L,I_N)$.
Also $\dim\ph(Z,T)$ equals the rank of $u_5$ on $Z_5$.
First take the rank of composition on $\Hom(Z,P_5)$,
using the cover and embedding of $T$. Then use the
nondegenerate pairing of this space with $\Hom(P_5,Z)$
given by a symmetrising form. The square of $u_5$ belongs
to the socle, which annihilates a module without projective
summands. Thus the rank is at most $x_5/2$. Hence if
\[
       w_{10}+w_{13}+w_{16}=-2q(L,Y-N)
\]
the class of $T$ gives
\[
 2\rk(u_5\mid Z_5)=x_5+2\dim\ph(L,Y),
 \qquad \rk(u_5\mid Z_5)=x_5/2 .
\]
The same argument applies after applying a derived equivalence on the Monster side, provided $L,N,Y$ belong to
the new heart, $\Hom(L,N)=0$ there and the morphisms in the
stable categories still correspond.

\paragraph{First extensions when $m>0$.}
Suppose $m>0$ and choose $H$ in the head of $D$.
The aim is to prove $\Ext^1(H,O)=0$ on the ten vertices. This implies
the same vanishing on eleven vertices since a nonsplit
extension supported on $H,O$ stays nonsplit on restriction.
No mutation at either of these two simples is used in this
proof. Write $d=\dim\Ext^1(H,O)$ and suppose $d>0$.
Write $T=T_{139}$ temporarily, so
\[
                      [D]=T+m(H+O),\qquad 1\le m\le3 .
\]
Indeed the coefficients of $m_{16}m_{12}$ at $105,106,139$ are
$3,3,21$ and give $6m\le21$. The module $D$ is self-dual
and $\Ext^1(D,D)=0$ since it corresponds to $23$, where
there is no loop. Its endomorphism algebra is still $k$ by
full faithfulness of restriction.

\paragraph{The head of $D$.}
Consider $D$ in a split basic algebra.
For multiplicity at most $2$ it applies also to $N$ on
eleven vertices if $N$ is nonsimple, with $T$ replaced
by $T_{133}$. The argument uses the absence of loops at $H,O$ on
both algebras. Let $h$ be the multiplicity of $H$ in the
head, also that of $O$ in the socle. Denote the spaces at
the vertices by subscripts. Let $J\subseteq D_O$ be the space
generated by the line $D_T$ and $K\subseteq D_H$ the common kernel
of the actions of paths to $T$. $J\ne0$ by the socle and
$\dim K=m-\dim J$ by duality.

As in the proof for $B$ in Appendix~\ref{app:sevm17},
each arrow $H\to O$ can be varied independently by a map
from the head to the socle. More precisely, choose representatives
of the arrows. In a self-extension of $D$ take these maps as
the off-diagonal entries for the arrows $H\to O$ and take zero
for all others. Every path of length at least $2$ has zero
off-diagonal entry. Since $\Ext^1(D,D)=0$, there are endomorphisms $b_i$
of the spaces at the vertices such that the variation on an
arrow $F:i\to j$ is $F b_i-b_j F$, composing as functions.
After setting $b_T=0$ by subtraction of a scalar, these
endomorphisms are unique since $D$ is a brick. In
particular the space of such tuples has dimension $dh^2$.
Commutation with all actions to and from $T$ gives
\[
                    \im b_H\subseteq K,\qquad b_O J=0.
\]

If $h=m$, fix an arrow $F:H\to O$. Then $F^{-1}J$ is
nonzero, and every variation sends it into $FK$, a proper
subspace. This contradicts the arbitrary choice of the
variation. The only case with $h>1$ left is $h=2$, $m=3$.

Let $kx=(\radm D)_H$, $S=(\soc D)_O$ and choose
$y\in D_O\setminus S$. Some path of positive length sends $y$
to a nonzero multiple of $x$. Indeed an arrow out of $O$
acts nontrivially. If its target is $T$, duality gives
a nonzero action from $T$ to $H$. Thus every $F:H\to O$
sends $x$ into $S$, by nilpotence. Also $x\in K$ and
$J\subseteq S$. Indeed $x\notin K$ is equivalent to $J\not\subseteq S$
by duality, since $S$ annihilates $kx$. In that case a path from
$T$ through $y$ modulo $S$ and then $x$ back to $T$ would
act nontrivially on a line, contrary to nilpotence.

If $d=1$, $x$ generates a nonsplit extension of $H$ by
$O$ since $H$ does not embed. This extension is self-dual
by uniqueness and hence also a quotient of $D$, contradicting
$\End(D)=k$. Thus $d\ge2$. Commuting with the path from
$y$ to $x$ gives
\[
 b_Hx=\lambda x,\quad b_O S\subseteq S,\quad
                          b_Oy\equiv\lambda y\pmod S .
\]
If $J=S$, at most five scalars determine the endomorphisms,
namely $\lambda$, the coefficients in $kx$ of the images of
two lifts of a basis of the head, and the remaining two coefficients of $b_Oy$. This contradicts
$4d\ge8$. Otherwise $J$ is a line and $K=kx+kv$ with
$v\notin kx$. In addition to the five scalars there are
at most four, from the maps $D_H/kx\to K/kx$ and $S/J\to S$.
If some $Fv$ lies outside $S$, then $F b_H=\lambda F$
modulo $S$ determines the first map given $\lambda$.
If some $Fx$ lies outside $J$, then $b_O Fx=\lambda Fx$
determines the second. Either leaves at most seven scalars.
Hence $Fv\in S$ and $Fx\in J$ for every arrow. On $v$,
modulo $J$, the variation is now a scalar multiple of $Fv$
with the same scalar for every arrow, since $K/kx,S/J$ are
lines. This contradicts independent variation when $d\ge2$.
Thus $h=1$.

\paragraph{The quotient with two radical layers.}
Write $D[T]$ for the submodule generated at $T$ and
$b=\dim K$. Here $b>0$, since otherwise $K=0$ and $J=D_O$
would force all $b_i$ with $b_T=0$ to vanish. The quotient $D/D[T]$ is generated by
one vector at $H$ and has $b$ factors $O$. As $H$ has no
loop, $O$ occurs in its second layer. Also $J$ lies in
$(\radm^2D)_O$ since the head is $H$. Write
$s=[\radm D/\radm^2D:O]$. Then
\[
                       1\le s\le b\le m-1\le2.
\]
Let $Q$ be the quotient of $D/\radm^2D$ obtained by
factoring out the real part of its radical. It has layers
$H/O^s$. In fact $d\ge2s$. Indeed take $b_H$ to map the
head arbitrarily to the $s$-dimensional space at $H$ in
the second socle layer, killing the radical. Independently
let $b_O$ send the $O$-space of the second radical layer
to the socle, killing $(\radm^2 D)_O$. All commutators
are variations of the given kind. By uniqueness these
choices give a space of variations of dimension $2s$.

For $m=2$ these choices give all tuples. Here $b=s=1$,
$K=(\radm D)_H$ and $J=(\soc D)_O$.
Some arrow $F$ maps $K$ nontrivially to $J$, since $H$
does not embed in $D$ and $(\radm^2D)_O=J$. Thus
$F b_H=b_O F$ on $K$ forces $b_H K=0$. Applying the
variations to a generator of $D$ gives $\im b_O\subseteq J$,
as its images under the arrows span $D_O/J$ modulo $J$.
Hence $d=2$.

In particular, if $s=2$ then $N$ is simple. Otherwise on
eleven vertices $N$ is self-dual with $\End(N)=k$,
$\Ext^1(N,N)=0$, one real factor and $1\le n\le2$. The injection of first
extensions on eleven vertices into those on ten vertices
is an isomorphism here by $\Ext^1(H,W)=0$, as shown in
Appendix~\ref{app:sevm17} using only the quotient $D\to H$
and $\Ext^1(D,W)=0$. Applying the argument just given to
$N$ excludes $n=1$ and gives $d=2$ if $n=2$, contrary to $d\ge4$.

\paragraph{Maps from the kernel.}
The claim is that
\[
                 \Hom(Q,Z)=\Ext^1(Q,Z)=0
                         \qquad(Z=N,D,B,U,G).
\]
For $N,D,B,U$ the vanishing of $\Hom(Q,Z)$ follows by
precomposition with the quotient from $D$. For $G$ the
invariance of $q-\dim\Hom$ gives
\[
                     \dim\Hom(D,G)=1,\qquad \dim\End(G)=2.
\]
Indeed $266q(D,G)=252$ and $266q(G,G)=553$ on both sides,
and the Hom dimensions for $23,23/13/23$ are $1$ and $2$.
There are dual maps $D\to G$ and $G\to D$ nonzero at $T$,
by the valuation calculation in Appendix~\ref{app:sevm17}.
That calculation uses only the three original projective
covers at $D,F,T$ and $\Hom(D,U)=0$. In particular
$\Hom(Q,G)=0$. The composite on $G$ has rank $1$ at $T$.
Together with the identity it spans $\End(G)$, so this
endomorphism algebra acts faithfully at $T$. The epimorphism
$D\oplus P_{139}\to G$ at the end of the proof of $c_F=0$ in
Appendix~\ref{app:sevm17} excludes a quotient $O$ of $G$.
By duality $G$ has no submodule $H$.

Write $K_0=\ker(D\to Q)$. The first claim is that a map
$K_0\to Z$ vanishing at $T$ is zero. Such a map kills
$D[T]$. If $s=b$, then $K_0/D[T]$ has only factors $H$,
and $H$ does not embed in $Z$ by the socles of the four
bricks and the preceding argument for $G$.

It remains to consider $s=1$, $b=2$, $m=3$.
Choose a basis $v,x,w$ at $H$, with $x,w$ spanning the
radical there and $w$ spanning the second socle layer.
At $O$ use $y,z,o$, with $z,o$ spanning $(\radm^2D)_O$
and $o$ spanning the socle. Then $K=kx+kw$ and $J=ko$.
The first equality holds since a vector outside the radical
generates $D$, and the second since the socle is simple.
In $D/D[T]$ the image of $z$ must be reached by paths
of length at least $2$. Their last arrow comes from
the radical at $H$. Since $w$ reaches only $ko$, some
arrow takes $x$ to a nonzero multiple of $z$ modulo $ko$.
In particular $z$ cannot reach $T$. Every arrow from $O$
to $H$ takes $z$ into $kw$, since a nonzero component at
$x$ would give a path of positive length acting on $kz+ko$
with a nonzero eigenvalue.
Also $D[T]_H\subseteq kw$, since a vector there with
a nonzero component at $x$ would reach $z$ modulo $ko$,
contrary to $J=ko$. The space $D[T]+kw$ is a submodule
since the arrows out of $w$ have image in $ko$.
Thus $K_0/(D[T]+kw)$ has layers $H/O$.

This last quotient is self-dual. In fact $\radm D/\soc D$
is self-dual, and the actions from $H$ to $O$ on it are
all multiples of the same map $x\mapsto z$, $w\mapsto0$.
On this module all paths of length at least $2$ from $H$
to $O$ act as zero.
Indeed $x$ cannot reach $T$ and after reaching $z$ modulo
the socle it can continue only to $w$ and then to the socle.
Thus the resulting line of linear forms on the space of arrows
is preserved by duality, which transposes the actions and
interchanges the two vertices. Changing the representatives
of the arrows modulo the square of the radical has no effect
here. The line determines the isomorphism class of the nonsplit extension.
Any map under consideration kills $w$ as well, since
its image modulo $D[T]$ generates at most a simple $H$.
A nonzero map would therefore embed this self-dual extension
in $Z$. By duality it would also be a quotient, giving
a nonzero endomorphism of $Z$ zero at every real vertex.
This is impossible for the four bricks and also for $G$
by faithfulness at $T$.

Consequently $\Hom(K_0,Z)=0$ for $Z=N,B,U$, and the inclusion
spans $\Hom(K_0,D)$. For $Z=G$ the map at $T$ has image in the
common kernel of the actions to $165$, since $D$ omits
that vertex. This kernel has dimension at most $1$.
Indeed the epimorphism from $D\oplus P_{139}$ shows that the
line at $165$ in $G$ is generated from $T$. Hence restriction
from $\Hom(D,G)$ is onto. As $\Ext^1(D,Z)=0$ for all five
by the calculations at dimension $127$ in
Appendix~\ref{app:sevm17}, the sequence for $K_0$ proves the claim.

\paragraph{Extensions supported on $H,O$.}
Let $L$ be a general extension
\[
                       0\to O\to L\to H^s\to0
\]
with $s$ independent classes in $\Ext^1(H,O)$.
These choices form an irreducible open set. Each $L$ is a
brick, since the scalar on $O$ determines the endomorphism
of $H^s$ by independence. The span of the classes is an
isomorphism invariant. As $d\ge2s$, there are infinitely
many isomorphism classes in each nonempty open subset.
None is projective since the head and socle differ.

The following hold simultaneously for $Z=N,D,B,U,G$.
\[
          \Hom(L,Z)=\Hom(Z,L)=\Ext^1(Z,L)=0,\qquad
                      \dim\Ext^1(L,D)=s^2-1.
\]
For the first vanishing take a quotient of $Q^s$ by
$O^{s^2-1}$, using one different coordinate of the radical
in each copy to map to $O$. The classes are independent
because the $s$ coordinates of the extension for $Q$ are
independent. This also gives the upper bound $s^2-1$ by
the preceding claim and the simple socle of $D$.
For $\Hom(Z,L)=\Ext^1(Z,L)=0$ take $Q^*$ and use duality.
Its socle is $O$, so the $s$ classes are independent. The
two choices may be different. Each condition holds on a
nonempty open set, by the linear equations for homomorphisms
and the bar resolution with the spaces at the vertices fixed.
The intersection is nonempty by irreducibility.
For the lower bound the sequence for $Q$ gives
$\Hom(O^s,D)\simeq\Ext^1(H,D)$, so the sequence for $L$
gives at least $s^2-1$ dimensions.

Write $X$ for the corresponding module without projective
summands over the algebra of dimension $127$, $x=[X]$,
$w=P^{-1}x$ and $\gamma=(s+1)/2$. This gives
\[
 \begin{gathered}
   266(w_{10},w_{13},w_{16},w_{21},w_{23})
       =\gamma(-16,54,-10,52,-48),\qquad x_{23}=0,\\
        \rk(u_5\mid X_5)=x_5/2,\qquad
        2x_{19}-x_5-2x_{21}+4x_{13}=0 .
 \end{gathered}
\]
Indeed apply the argument for the modules $L$ in
Appendix~\ref{app:sevm17}. In the original
heart, $[L]=sH+O$ pairs with self-dual classes as
$\gamma(H+O)$ does. The preceding equations exclude $10,21,23$
from the head and socle of $X$. As there, one obtains
$\Hom(X,23/13/23)=0$ by lifting twice,
and both exclusions at $16$ by the extension $V$ above.
The same argument gives the five pairings and the rank at
$5$ by the cone of $N\to Y$. Since $x_{23}=0$, the cover
and envelope sequences of $23$ and the two first extensions
with $D$ give
\[
             [\hd X:13]=s^2-1,\qquad [\soc X:13]=0.
\]
For example $\Hom(X,\Omega^{-1}(23))=\Ext^1(X,23)$
and every such map has image in the simple socle $13$.
Indeed the layers of $P_{23}/\soc P_{23}$ are
$23/13/(10+21+23)/13$. The upper $13$ cannot be reached
since $ri$ is nonzero modulo the socle of $P_{23}$ and
$X$ omits $23$. Now use the absence of quotients
$10,21,23$. The other direction uses $\Hom(\Omega(23),X)=0$.

If $s=1$, the finiteness result of Appendix~\ref{app:sevm17}
applies and contradicts the infinitely many $X$.
Thus $s=2$ and $N$ is simple. The following conditions may also be imposed.
\[
             \Ext^1(L,N)=0,\qquad\Hom(L,M)=\Hom(M,L)=0 .
\]
Indeed the same quotient of $Q^2$ works for the first
vanishing since $\Hom(O,N)=0$. For the other two use
this quotient and $Q^*$, respectively. Here
$\Hom(D,M)=\Hom(M,D)=0$ by invariance of $q-\dim\Hom$. In fact
$266q(D,M)=-28$ on both sides, using the representative
of $M$ above, and the module corresponding to $M$ has
length $23$ and omits vertex $23$. The cone of a nonzero
morphism $N\to M$ in the stable category
therefore gives
\[
             266w_{12}=-110\gamma,\qquad
               [\hd X:12]=[\soc X:12]=0 .
\]
For the pairing use $w_{12}=q(L,M-N)$ as in the rank
calculation. For the two Hom spaces to and from this cone
use $\Ext^1(L,N)=0$ and $\st(N[1],L)=\st(L,N)^*=0$
respectively in the stable category.

\paragraph{Restriction to five vertices.}
Write $\Lambda$ for the algebra of dimension $127$,
$V=Xe$ and $X^0=Xe\Lambda$. Use the arrows
$A_1,B_1,C,D_1,Q,R,S$ of $e\Lambda e$ in
Appendix~\ref{app:sevm17}, now using $Q$ for an arrow.
Compose the actions as functions and read words in
the arrows $a,\ldots,u$
of $\Lambda$ from left to right.

The socle of $X$ is supported at $e$ and its head at $e,13$.
By Lemma~\ref{ap:lifting:lem:proj} the module $V$ has no
projective summand. For each vertex $i$, the table lists
generators of $e\Lambda e_i$ as a left $e\Lambda e$-module
and of $e_i\Lambda e$ as a right $e\Lambda e$-module.
The numbers in brackets are the ranks obtained on multiplying
by the paths in the basis of $e\Lambda e$. They agree with the
corresponding sums of entries of $P$.
\[
 \begin{array}{c|cc}
         &\text{from }e&\text{to }e\\ \midrule
 10&e,s\ (5)&cl,cn\ (5)\\
 13&sb\ (2)&hp\ (2)\\
 21&u\ (5)&p\ (5)
 \end{array}
\]
Here $e$ in the first row of paths denotes the arrow from
$12$ to $10$. Thus $hp$ acts injectively on $X_{13}$.
Write $\mathcal{R}\subseteq V_5$ for its image.
If an idempotent in $\End_{e\Lambda e}(V)$ preserves $\mathcal{R}$, it is $0$ or $1$.
Indeed by cogeneration $X$ embeds by evaluation into the
coinduced module $\Hom_{e\Lambda e}(\Lambda e,V)$.
A projection on $V$ preserving $\mathcal{R}$ induces a
projection there preserving $X$ at $e$ and at $13$, since
values on $hp$ determine the latter space. As $X$ is
generated at these vertices, the projection preserves $X$,
contradicting indecomposability unless zero or the identity.
In particular $V$ has no nonzero summand omitting $5$,
since $\dim\mathcal{R}=x_{13}\ge3$.

Neither the head nor the socle of $V$ contains $12$.
Indeed the extra generators at $13$ reach $e$ through $hp$.
A vector in the socle of $V$ belongs to the socle of $X$,
since every nonzero submodule of $X$ meets $Xe$.
Thus $Q$ is onto and $R$ injective. With $\alpha=B_1A_1$, $\beta=D_1C$ and
$U_5=2\alpha+\beta$ the relations on the five vertices in
the finiteness proof of Appendix~\ref{app:sevm17} hold on $V$,
since they hold modulo the socle and $V$ has no projective
summand. In particular $U_5^2=0$, so
$\ker U_5=\im U_5$ by the rank of $u_5=2U_5$ on $X_5$.
Also $SRQ=RQS=0$ gives $SR=QS=0$ by surjectivity of $Q$
and injectivity of $R$.
Moreover
\[
 \ker B_1\subseteq\im A_1,\qquad
 \ker S=\im R,\qquad \ker D_1\subseteq\im C.
\]
Indeed a failure of either of the first two assertions
splits off a simple at $19$ or $11$. For the last, if
some $v\in\ker D_1$ has $Qv\ne0$, split off the chain
$v,Qv,RQv$. For a functional taking $Qv$ to $1$ use its
kernel at $12$, the inverse image of the kernel under $Q$
at $24$, and a complement of $kRQv$ containing the image
of the kernel under $R$ at $11$. If $\ker D_1\subseteq\ker Q$,
a vector in $\im S$ outside $\im C$ splits off a chain
$11\to24$ by the same choice of complements. If $\im S\subseteq\im C$, a
vector in $\ker D_1$ outside $\im C$ splits off $24$.

\paragraph{The spaces at $10,13,21$.}
The image of $X_{13}$ under $g$ lies in $X^0_{10}$.
To see this compare the images under $cl,cn$.
The first is zero, the second is reached via $hp$ followed
by $an$, since $gcn=hpan$. In fact
\[
             \mathcal{R}\subseteq\ker A_1\cap\im U_5
\]
since there is no path from $13$ to $19$, and the radical
at $5$ acts by zero on the one-dimensional space of paths
from $13$ to $5$. As $C U_5=\tfrac32 C\beta$, this second
image lies in $\im C\beta$. Every vector there is reached
from $5$ by $ans$ followed by $cn$, since
$anscn=5anupan$. The other product $anscl$ is zero.
The two images thus agree with those of a vector in
$X^0_{10}$, which proves the assertion by cogeneration.

Consequently $X/X^0$ has head $13^3$ and radical $21^c$
for some $0\le c\le3$, since $hq=5gb=ir$ and $23$ is absent.
In particular $X_{10}=X^0_{10}$. Write
\[
                x_5=2z,\qquad x_{12}=n',\qquad
                   x_{13}=t',\qquad x_{21}=t'+l .
\]
The six entries of $w$ above and $x=Pw$ give
\[
   x_{10}=n'+t',\quad x_{19}=z+l-t',\quad
   x_{24}=n'+t'+l,\quad x_{16}=x_{10}+x_{19}.
\]
For $X^0$ both the head and the socle are supported at $e$.
The generators in the table give
\[
         \rk\alpha D_1=t'-3,\qquad
         \rk D_1=t'+l-c,\qquad \rk(CD_1|_{\ker Q})=t' .
\]
For the first two use $sbhp=3upamo$ and $up$.
Also $\im\alpha D_1\subseteq\mathcal{R}$. At $10$ the
matrix of the four composites in the table has rank
$x_{10}$. Both products starting at $12$ act as zero
by $ecl=0$, $ecn=6fd$ and $SR=0$. Those starting at $24$
give nonzero scalar multiples of $RQ,CD_1$ since $scl=3tf$
and $scn=5upan$. As $\rk RQ=n'$ the last equality follows.

\paragraph{The endomorphism at $5$.}
Let $Z=V_5/\im U_5$ with projection $\pi$ and let
$\iota:Z\to\im U_5$ be induced by $U_5$. As in
Appendix~\ref{app:sevm17},
\[
\begin{gathered}
   \alpha=\iota J_5\pi,\qquad \beta=\iota(1-2J_5)\pi,\qquad
   Z_a=\pi\im D_1\subseteq\ker(1+J_5),\\
       C\iota(1+J_5)=0,\qquad C\iota Z_a=0 .
\end{gathered}
\]
The last assertion uses $C\alpha D_1=0$. Thus
$\iota Z_a=\im\alpha D_1\subseteq\mathcal{R}$.
Write
\[
\begin{gathered}
 \tau=\dim Z_a=t'-3,\quad
 l'=\dim(\im D_1\cap\im U_5)=l+3-c,\\
 \rho=\rk C\iota,\qquad k'=\rk(1-2J_5).
\end{gathered}
\]
Let $Z_0,Z_-$ be the generalised eigenspaces of $J_5$
for $0,-1$ and write $z_0=\dim Z_0$.
The map $C\iota$ vanishes on every generalised eigenspace
other than $Z_-$ and kills $Z_a$. Hence $\dim Z_-\ge\tau+\rho$,
so $k'\ge z_0+\tau+\rho$. Also
\[
  x_{19}=\rk B_1+\rk A_1-\rk(B_1A_1)
          \le 2z-\rk J_5\le z+z_0,
\]
by $\ker B_1\subseteq\im A_1$ and $\im B_1\subseteq\ker A_1$.
This gives $l\le t'+z_0$.

The surjection $Q$ induces a surjection
$\bar Q:\im D_1\to V_{12}$ killing $\im\beta$, since
$\ker D_1\subseteq\im C\subseteq\ker Q$.
Its rank $b_0$ on $\im D_1\cap\im U_5$ satisfies
\[
                 b_0\le l'-k'\le6-c-\rho .
\]
Also $\dim\pi D_1(\ker Q)=\tau-n'+b_0$.
The rank of $CD_1$ on $\ker Q$ thus gives
\[
            t'\le\tau-n'+b_0+\rho,\qquad
                       3\le -n'+b_0+\rho\le6-c-n'.
\]
Since $b_0\le n'$, $\rho\ge3$.
But $\im C\iota\subseteq\ker D_1$, so $\rho\le n'+c\le3$.
Equality holds throughout and
\[
   n'=3-c,\qquad b_0=n',\qquad \rho=3,\qquad
                k'=l=z_0+t',\qquad l'=z_0+t'+n' .
\]
In particular $\dim Z_-=t'$, $\ker(C\iota|_{Z_-})=Z_a$,
and
\[
                 Z=Z_0\oplus Z_-\oplus Z_+,\qquad
                            Z_+=\ker(1-2J_5),
\]
since $Z_0,Z_-$ already account for the full rank of
$1-2J_5$.

\paragraph{Exclusion of the zero eigenspace.}
Here $a,c$ denote the two arrows into $16$. They give
\[
            \rk(a\bmod\im c)\ge x_{16}-x_{10}
                                    =x_{19}=z+z_0
\]
since $16$ does not occur in the head. For
$v\in\ker A_1\cap\im U_5$, the claim is that $va\in\im c$.
Compare the actions from $16$. The images under $m,l$ are
zero since $A_1$ acts by $am$ and $al=0$. Those under $j,k$
are zero since the space of paths from $5$ to $10$ has
dimension $1$ and is killed on the left by $U_5$.
The image under $n$ lies in $C(\im U_5)=\im C\beta$.
As above it is attained by $anscn$ from $5$, whereas
$ansc$ followed by any of $m,l,j,k$ is zero.

Thus $va$ agrees with some vector of $\im c$ on all outgoing
arrows. They are equal since $16$ does not occur in the
socle. This proves the claim. Consequently the intersection
has dimension at most $2z-(z+z_0)=z-z_0$. It contains
$\iota Z_1$ for $Z_1=Z_-\oplus Z_+$ by
$A_1\alpha=0$. Hence
\[
                   \mathcal{R}\subseteq
                \ker A_1\cap\im U_5=\iota Z_1 .
\]

Choose lifts $L_i$ of $Z_i$ in $V_5$ for $i=0,1$ and
write $\operatorname{pr}_i$ for the projection onto
$\iota Z_i$ along the other three summands. Take
\[
   V_{19}=A_1L_1\oplus\ker(\operatorname{pr}_1 B_1),
   \qquad
   V_{24}=CL_0\oplus\ker(\operatorname{pr}_0 D_1).
\]
These are direct sums since $B_1A_1$ maps $L_1$ bijectively
onto $\iota Z_1$ and $D_1C$ maps $L_0$ bijectively onto $\iota Z_0$.
Also $\pi\im B_1\subseteq\ker J_5$ by $\alpha B_1=0$,
$\pi\im D_1\subseteq Z_-$ and $C\iota Z_0=0$.
Assigning $11,12$ to $Z_1$ gives compatibility with the
arrows by $QC=D_1S=0$. This decomposition preserves $\mathcal{R}$.
As $\mathcal{R}\ne0$, $Z_0=0$.

\paragraph{A quiver of type $\mathsf{D}_6$.}
Take a complement $Z_b$ of $Z_a$ in $Z_-$. Then
$\dim Z_b=3$ and $C\iota$ takes $Z_b$ bijectively to
$\ker D_1$. Since $C\iota(1+J_5)=0$ and $Z_a$ lies in
$\ker(1+J_5)$, on $Z_-$ the relation is $J_5=-1+F$ for a map
$F:Z_b\to Z_a$ extended by zero on $Z_a$.
Also $\im\beta=\iota Z_-$, whence
\[
        \im D_1\cap\im U_5=\iota(Z_-\oplus W_+)
\]
for some $W_+\subseteq Z_+$ of dimension $n'$.
The map $\bar Q$ takes $\iota W_+$ isomorphically to
$V_{12}$ since $b_0=n'$.

Lift $Z_a$ to $L_a\subseteq\im D_1$ killed by $\bar Q$,
adjusting by $\iota W_+$. Lift $Z_b$ arbitrarily to $L_b$
and $Z_+$ to a space $L_+$ killed by $C$. For the last
choice adjust by $\iota Z_b$, since $D_1C$ kills any lift
of $Z_+$. Write $L_-=L_a\oplus L_b$. Then
\[
  V_{19}=A_1(L_-\oplus L_+),\qquad
  V_{24}=C L_-\oplus C\iota Z_b\oplus V_a\oplus V_W ,
\]
where $D_1$ maps $V_a,V_W$ isomorphically to $L_a,\iota W_+$,
respectively.
Indeed $J_5$ is invertible and $x_{19}=z$.
For $V_{24}$ use the isomorphism from $L_-$ to $\iota Z_-$
given by $D_1C$, together with the descriptions of the
kernel and image of $D_1$. The map $Q$ is zero except on
$V_W$, which maps isomorphically onto $V_{12}$.
Choose $V_{11}=\im R\oplus V_S$. Then $S$ takes $V_S$
bijectively to $C\iota Z_S$ for some $Z_S\subseteq Z_b$
since $\ker S=\im R$ and $D_1 S=0$.
Finally $\mathcal{R}=\iota(Z_a\oplus E)$ for a subspace
$E\subseteq Z_b\oplus Z_+$ of dimension $3$.

Consider the representation
\[
\begin{array}{ccccccccc}
  &&Z_S\\
  &&\downarrow\\
  Z_a&\xleftarrow{\ F\ }& Z_b &\longleftarrow&E&
             \longrightarrow&Z_+&\longleftarrow&W_+
\end{array}
\]
with the two projections of $E$ and the two inclusions.
Any decomposition gives a decomposition of $V$ preserving
$\mathcal{R}$. Indeed take the corresponding subspaces in the lifts
and images just chosen. Compatibility with $F$ gives
compatibility with $J_5,1-2J_5$, hence with $B_1A_1,D_1C$.
The two inclusions give compatibility with $S$ and with
$Q,R$. Every nonzero summand meets one of $Z_a,Z_b,Z_+$
by injectivity of the inclusions and joint injectivity
of the two projections. The representation is therefore
indecomposable.

This is impossible. At a sink of a nonsimple indecomposable
representation the sum of the incoming maps is surjective,
since a complement to its image would split off. Replace the
space at the sink by the kernel and reverse the arrows by
taking the coordinate projections of the kernel. These are jointly
injective. Taking their cokernel reverses the construction
and commutes with direct sums, so the new representation is
indecomposable. On dimensions $v_i$ this replaces $v_i$
by $\sum_{j\sim i}v_j-v_i$. Repeat in the order
\[
                     Z_a,Z_b,Z_S,Z_+,W_+,E .
\]
Each step is at a sink, and after each complete sequence
the orientation is again the original one. By multiplication the fifth power of
the six successive reflections is $-I$. Hence a simple
must occur, and the invariant quadratic form
$\sum_i v_i^2-\sum_{\{i,j\}}v_i v_j$, summing over edges,
is $1$.

Map the six coordinate vectors in the order
$Z_a,Z_S,Z_b,E,Z_+,W_+$ to
\[
  e_5-e_6,\quad e_5+e_6,\quad e_4-e_5,\quad
           e_3-e_4,\quad e_2-e_3,\quad e_1-e_2
\]
in Euclidean space. The squared norm is twice this form.
An integral vector of squared norm $2$ has just two nonzero
entries, both of absolute value $1$. Yet the sum of its
first three entries is $\dim E=3$. This contradiction
proves $\Ext^1(H,O)=0$ when $m>0$.
By Appendix~\ref{app:sevm17} this excludes $m>0$.

\paragraph{Vanishing of $\Ext^1(H,O)$ for $m=0$.}
Suppose henceforth that $m=0$, so $n+t+u>0$.
As before $T$ denotes the cone for $N\to Y$ and $V$ the
extension of $N$ by $B$.
If $\Ext^1(H,O)$ is nonzero, take a nonsplit extension $L$ of
$H$ by $O$ whose class is an eigenvector of the map induced by
duality. Indeed, after fixing the isomorphisms at both ends,
this is a linear map on a nonzero space over $k$. Thus $L$ is self-dual.
It is a brick, since the two ends are distinct and a pair
of scalars on them must preserve a nonzero extension class.
It is nonprojective since an indecomposable projective over
a symmetric algebra has isomorphic head and socle. For each
$S=N,D,B,U,R$ one has
\[
                       \Hom(L,S)=\Hom(S,L)=0 .
\]
Indeed $S$ has no submodule $H$, so a nonzero map from $L$
would be injective. Duality gives an epimorphism back to $L$,
hence a nonzero endomorphism of $S$ which vanishes at every
real vertex. This contradicts $\End(S)=k$.

Let $Z$ be the corresponding module with no projective summands.
Its head and socle omit $10,13,21,23$. Its head also omits $16$,
since $\st(L,\Omega V)\simeq\st(V,L)^*=0$ by duality in the
stable category of a symmetric algebra. Write $x=[Z]$ and
$w=P^{-1}x$. This gives
\[
 266 w|_I=2\gamma,\qquad \gamma=(-8,27,-5,26,-24),\qquad
              266 w_{12}\le -110 .
\]
For $10,13,21,23$ use invariance of $F$ and the preceding
equalities $\Hom(L,S)=0$. For $16$ use
$F(L,\Omega V)=-F(L,V)+\dim\st(L,\Omega V)$, by applying
$\Hom(L,-)$ to the projective cover sequence of $V$.
For $12$ the same cone calculation as for $T$ gives
$w_{12}=q(L,M-N)-\dim\ph(L,M)$.
Explicitly, in the projection by $p$, the representatives
$105,106$ each give the row
\[
\begin{array}{c|rrrrrrr}
 & B&R&-V&U&D&M-N&Y-N\\\midrule
 266q&-8&27&-5&26&-24&-55&-7
\end{array}
\]
for $B=142-133$, $V=142$, $U=161$, $D=139$ and $R,M,Y$
as above. The projective characters at $161,165$ in the expressions
for $M,Y$ pair to zero with both nonreal simples. Since $[L]=105+106$, the rank
calculation gives $\rk(u_5\mid Z_5)=x_5/2$. Multiplication
by $P$ gives
\[
 \begin{gathered}
  2x_{19}-x_5-2x_{21}+4x_{13}=0,\qquad
  x_{16}=x_{10}+x_{19},\\
  x_{10}-x_{12}-x_{13}=-w_{12}-110/266\ge0 .
 \end{gathered}
\]

\paragraph{The possible submodules on $10,16$.}
Write $K$ for the largest submodule of $Z$ supported on $I$.
As in Appendix~\ref{app:sevm17} its only possible vertices
are $10,16$ and its socle is supported on $16$. A copy
of $J$ in $K$ cannot yet be excluded. Both the head and
the socle of $Z/K$ are supported at $e$. Thus $Z/K$ is the
image of the natural map from induction to coinduction for
$Ze$ in Section~\ref{ap:lifting:back}. No summand of $Z/K$ is the simple $19$. Indeed there is no
arrow from $19$ to $10$ or $16$, so it would split off $Z$,
contrary to the pairings. The rank at $5$ is unchanged in
$Z/K$ and is half the dimension on each summand since
$u_5$ has square zero there. The inequality
$2x_{19}-x_5-2x_{21}+4x_{13}\le0$ of that appendix applies to
each summand, and there is equality in the sum since $K$ has
none of these four factors. Thus equality holds on each
summand, giving the twenty possibilities of that appendix.

For such a summand $W$ write $D_W=\ker(P_W\to W)$ for the
kernel of a projective cover. Let $T_W$ be the largest
quotient of $D_W$ supported on $10,16$ with no simple
submodule $10$. First divide by the submodule generated
at all the other vertices, then successively by the copies
of $10$ in the socle. Every map to $K$ kills these submodules.

For the following calculation denote the three possibilities
with eigenvalue $-1$ by $M_i$ for $0\le i\le2$, where the
chain from $24$ continues for $i$ arrows. Denote the
four with eigenvalue $1/2$ by $P_0',P_1',P_2',P_3'$ in order
of increasing length of the chain ending at $24$, starting
with no chain. Denote the four nilpotent cases by $N_{ij}$
in the order of Appendix~\ref{app:sevm17}, and the chain of
length $j$ beginning at the vertex in position $i=0,1,2$ of
$(11,24,12)$ by $E_{ij}$.
For $v=[W]$ add $[16]$ in cases $N_{00},N_{10}$ and $[J]$
in the six cases in the second group in the table below.
For the resulting vector $v$ one has
\[
  v_{16}=v_{10}+v_{19},\qquad
  266(P^{-1}v)|_I=\ell\gamma,\qquad \eta=v_{10}-v_{12}-v_{13}.
\]
The table gives exactly the cases with $T_W=J$.
\[
\begin{array}{c|rrrr|rrrrrr}
 &M_1&M_2&E_{21}&E_{22}&P_1'&P_2'&E_{02}&E_{03}&E_{11}&E_{12}\\\midrule
 \ell&2&3&1&2&-4&-3&-2&-1&-3&-2\\
 \eta&-1&-1&-1&-1&1&1&1&0&1&0
\end{array}
\]
For the remaining ten cases $\eta=0$ and $T_W=0$ except
that $T_{N_{00}}=T_{N_{10}}=16$. The values of $\ell$ in
order $M_0,P_0',P_3',N_{00},N_{01},N_{10},N_{11},E_{01},
E_{13},E_{23}$ are
\[
             1,-1,-2,0,0,0,0,1,-1,-1 .
\]
To compute the table take the projectives at the head of
$We$ with their multiplicities. At vertex $i$ of their sum
use as columns all paths from $i$ into $e$ followed by the
map to $We$. Their common kernel is $(D_W)_i$. Use the
path relations for the matrices of the arrows on this kernel.
For example for $M_2$ one gets
$[W]=(2,1,1,1,1,2,1,2,0,2)$ and the quotient on $10,16$
after removing the socle at $10$ has dimensions $1,1$
with nonzero arrow $c$.

Let $a_1,b_1$ count the occurrences in the first and second
groups of the table respectively, and $q_0$ the occurrences
of $N_{00},N_{10}$. Lift the sum of the covers onto $Z$.
This map is onto since it is surjective on $e$ and $Z$ is
generated there. Consequently $K$ is a quotient of
$J^{a_1+b_1}\oplus16^{q_0}$. The arrow from $10$ to $16$
is injective on $K$, since the socle of $K$ is supported at $16$ and $K$ is a quotient of the indicated sum. The equations
at $16$ for $x,v$ give
$[K:16]-[K:10]=q_0$. Thus the kernel of the last epimorphism
has equal dimensions at $10,16$. It is generated at $10$,
so it lies in $J^{a_1+b_1}$ and is a sum of copies of $J$.
But $x-\sum v=([K:10]-b_1)[J]$ and
\[
       266(P^{-1}[J])|_I=(90,-71,23,40,4)
\]
is not proportional to $\gamma$. Hence $[K:10]=b_1$,
$\sum\ell=2$ and $\sum\eta\ge0$.
For each $W$ the map from $P_W$ to $Z$ factors through
$P_W/\ker(D_W\to T_W)$. The kernel of the epimorphism
from the sum of these quotients to $Z$ lies in the indicated
sum of copies of $J$. Hence for $W$ outside the table this
whole quotient would split off $Z$. It is $W$ if $T_W=0$
and an extension of $W$ by $16$ in the other two cases.
Since $Z$ is indecomposable and none of these quotients
has $\ell=2$, no such $W$ occurs. Thus $K\simeq J^{b_1}$.

\paragraph{An endomorphism of rank $1$ at $10$ on $K$.}\label{endm:ph}
Write $m_i,p_i,e_{ij}$ for the multiplicities in the table,
and $b_0=p_1+p_2+e_{02}+e_{11}$. Then $b_0\ge a_1$ and
\[
 2=a_1-m_1-2e_{21}-e_{22}-2(b_0-a_1)
            -2p_1-p_2-e_{11}-e_{03}-2e_{12}.
\]
Thus $b_1\ge b_0\ge a_1\ge2$, and
\[
 m_2+e_{02}>b_1,\qquad m_1+e_{21}+p_1+p_2<b_1 .
\]
For each $W$ in the table the map from its multiplicity space
to $K_{10}$ is injective. Otherwise, after a change of basis,
the map to $K$ would kill $D_W$ for one copy, splitting off
$W$ from $Z$. Choose a nonzero vector
$v$ in the intersection of the images for $M_2,E_{02}$
and a nonzero form $\lambda$ on $K_{10}$ vanishing on the
images for $M_1,E_{21},P_1',P_2'$.

The map $v\lambda$ of rank $1$ is induced by an endomorphism
of $Z$. For this take maps $P_W\to P_{W'}$ carrying $D_W$
into $D_{W'}$ and consider the induced map $T_W\to T_{W'}$.
It exists since the composite $D_W\to T_{W'}$ factors through
$T_W$. The following table gives the dimension of the space
of such homomorphisms $P_W\to P_{W'}$ and the rank of the
induced linear map to $\End(J)$.
\[
\begin{array}{cc|rr}
 W&W'&\dim&\rk\\\midrule
 E_{22}&M_2&1&1\\
 E_{03}&E_{02}&2&1\\
 E_{11}&E_{02}&1&1\\
 E_{12}&E_{02}&1&1
\end{array}
\]
For each entry take the images of the generators to be linear
combinations of paths ending at the same vertex. First set
the composite on $D_W$ into $P_{W'}/D_{W'}$ equal to zero,
using the kernels computed above. On the solution space
take the rank after restriction to $D_W$ at $10$ and
projection onto $(T_{W'})_{10}$. This gives the last column.

Use these maps and the identities of the covers for
$M_2,E_{02}$. On each copy on which $\lambda$ can be nonzero
take a linear combination with values in the copies for
$M_2$ or $E_{02}$ giving $v\lambda$ after projection to
$K_{10}$. This is possible since $v$ lies in both images.
Use zero on the other copies. Since an endomorphism of $J$
is determined at $10$, the resulting endomorphism of the
sum of the covers preserves the kernel of the epimorphism
onto $Z$.

However $\Hom(J,Z)=\Hom(J,K)\simeq K_{10}$, and no
nonzero map in this space factors through a projective.
Indeed $\Hom(Z,J)=0$ by generation at $e$. For a symmetric
algebra the spaces of maps through projectives in opposite
directions have equal dimensions. To see this, for dual
bases $a_i,b_i$ for a symmetrising form, take
the operator on linear maps
\[
                     f\longmapsto \sum_i f(-\,a_i)b_i .
\]
Its image consists of the maps through projectives, since
the map $x\mapsto\sum_i xa_i\otimes b_i$ embeds the source
into the free module on its underlying vector space. Every
map from the source into a projective extends across this
embedding by injectivity. The two operators are adjoint
under the trace pairing since $\sum_i a_i\otimes b_i=\sum_i b_i\otimes a_i$.
This proves equality of dimensions.

Since $\dim\underline{\End}(Z)=1$, every endomorphism of $Z$
therefore acts by a scalar on $K_{10}$. This contradicts the
action of rank $1$ in dimension $b_1\ge2$ and proves
$\Ext^1(H,O)=0$. The same vanishing holds before omitting
$T_{144}$, since extensions supported on the two nonreal
vertices remain nonsplit on restriction if they were nonsplit
before. Indeed every map between these modules on the
corner is already a map on the full algebra.

\paragraph{Restriction of the projective cover at $Y$.}
The next claim is that $\Hom(H,Y)=\Hom(Y,O)=0$.
Suppose $n+t>0$. Before deleting $W$ both equalities hold
by Appendix~\ref{app:sevm17}. Moreover $W$ does not embed
in $M_Y$. Every nonzero map from $W$ to this
module would be nonzero in the stable category. For $F_4(2){:}2$
the space of maps from $18/10$ to the module corresponding
to $M_Y$ is zero since $18/10$ is generated at $18$ and that module
has zero coordinate there. Thus by the same induction argument as for
$N,D,B,U$, restriction preserves the vanishing of
$\Hom(H,M_Y)$. Duality gives the second assertion.

It remains to consider $n=t=0$, $u>0$.
Let $Z$ now be the module with no projective summands corresponding
to $H$. Thus $\Ext^1(Z,Z)=0$ by the absence of loops proved in
Appendix~\ref{app:sevm17}. Its head omits $10,13,21,23$,
since $B,R,U,D$ have no submodule $H$. It also omits $16$,
since $\Hom(H,\Omega V)=0$ by inclusion in the projective
cover of $V$, whose head and socle are $N$. The pairing calculation above for
$105$ or $106$ gives
\[
     266(w_{10},w_{13},w_{16})=(-8,27,-5),\qquad
                      266q(H,Y-N)=-7 .
\]
Consequently $u_5$ has rank $x_5/2$ on $Z_5$.

Use right actions, with paths written from left to right,
and write $u_0=2\alpha+\beta$. Then $\im u_0=\ker u_0=L$
on $Z_5$. Let $\pi:Z_5\to E=Z_5/L$ be the quotient and
$\iota:E\to L$ the isomorphism given by $u_0$. The products
of two of $\alpha,\beta$ vanish on $Z$. Thus for some
endomorphism $J_5$ of $E$ the actions are
\[
  z\alpha=\iota(\pi(z)J_5),\qquad
  z\beta=\iota\bigl(\pi(z)(1-2J_5)\bigr).
\]
If $H$ embeds into $Y$, the embedding is nonzero in the stable
category since the restriction of the omitted projective cover
has no projective summand. The composite to the cone of $N\to Y$
is also nonzero there by $\Hom(H,N)=0$. Hence $\st(Z,T)\ne0$.
But $u_5(\alpha+\beta)=0$ by the path relations, so
$T_5(\alpha+\beta)=0$. Under
$\Hom(Z,P_5)\simeq\Hom_k(Z_5,k)$ by symmetry, maps into
$T\subseteq P_5$ therefore give forms killing
$Z_5(\alpha+\beta)$. If $1-J_5$ were invertible then this
subspace would equal $L$. The resulting upper bound
$x_5/2$ on $\dim\Hom(Z,T)$ is attained by maps through
projectives, a contradiction. Thus $J_5$ has eigenvalue $1$.

Write $E=E_1\oplus E'$ for the generalised eigenspace of
$1$ and its invariant complement. Let $L_1=\iota(E_1)$.
Take lifts of both summands at $5$. There is a direct
summand of $Ze$ consisting of the lift of $E_1$ and $L_1$
at $5$, the images of that lift under $A_1,C$ at $19,24$
and zero at $11,12$, in the notation of
Appendix~\ref{app:sevm17}. Indeed $J_5,1-2J_5,1+J_5$
are invertible on $E_1$. The space $L_1$ is killed by
$A_1,C$ since $\alpha A_1=(\beta-4\alpha)C=0$ and
$\beta-4\alpha$ is given by $1+J_5$. Likewise the images
of $B_1,D_1$ project to zero in $E_1$. Take the kernels
of $B_1,D_1$ followed by projection to $L_1$ for the
complements at $19,24$. These are complementary because
$\alpha,\beta$ take the lift of $E_1$ isomorphically to
$L_1$. The relations $CQ=SD_1=0$ give compatibility
with the arrows incident with $11,12$.

Let $r=\dim E_1$ and take the projective cover
$P_5^r\oplus P'\to Z$ using this decomposition of $Ze$.
This is possible since $Z$ is generated on $e$ and
$e(\operatorname{rad} A)e=\operatorname{rad}(eAe)$ for
the algebra $A$ of dimension $127$. Write $K$ for the kernel
and $x(v)$ for the chosen lifts in $Z_5$, where $v$ is a
row vector of length $r$. Write $v\alpha,v\beta$ for the
corresponding vectors in $P_5^r$. Then
\[
     x(v)\beta=x(vD')\alpha,\qquad
                  D'=(J_5|_{E_1})^{-1}-2\,\mathrm{id}.
\]
The projection of $K_5$ to $(P_5^r)_5$ is spanned by
$v\beta-(vD')\alpha$ and the socles. All these vectors
belong to $K_5$ because $P_5^r e$ and $P'e$ map onto
complementary summands of $Ze$.

Take an $r$ by $r$ matrix $W$ with trace $1$. Define a
linear map $K\to Z$ as follows. At $5$ read the coefficient
$v$ of $\beta$ on the first $r$ projectives in the basis
$1,\alpha,\beta,ajbhp$ and send the vector to $x(vW)\alpha$.
At $16$ read the coefficient $v$ of $\beta a$ in the basis
$a,\alpha a,\beta a$ and use $x(vW)\alpha a$. At the other
vertices use zero.

This is a module map. Indeed the only arrow out of $5$ is
$a$ and the two definitions commute with $a$. For the arrows
$o,p$ into $5$ the images on $P_5$ are contained in the spans
of $\alpha$ and the socle, and of $\beta$ and the socle,
respectively. Thus on $K$ neither contributes a $\beta$
coefficient. For $p$ this follows because $D'$ is invertible,
its only eigenvalue being $-1$.
The other arrow into $16$ is $c$, with image on $P_5$ spanned
by $ajc=3\alpha a$. All arrows out of $16$ kill $\alpha a$
except $n$, and $\alpha an=5ajcn$ is a multiple of $\alpha C$.
Hence the additional image in $Z$ is zero since $L_1 C=0$.

The map must extend to $P_5^r\oplus P'$ since $\Ext^1(Z,Z)=0$.
Project its value on the generators of $P_5^r$ to $E_1$,
obtaining a matrix $B'$. On $v\beta-(vD')\alpha$ the component
of the image in $L_1$ is
\[
                    x\bigl(v(B'D'-D'B')\bigr)\alpha .
\]
Thus $W=B'D'-D'B'$, impossible since the trace of a
commutator is zero. This proves $\Hom(H,Y)=0$ and
self-duality gives $\Hom(Y,O)=0$.

\paragraph{The first mutation.}
Write $a=\dim\Ext^2(H,O)$. As in Appendix~\ref{app:sevm17}
for $m>0$, right mutation at $H$ gives the simple modules
$A=H[-1],O$. Indeed there are no loops at these vertices,
$\Ext^1(O,A)=\Hom(O,H)=0$ and $\Ext^1(A,O)$ is the space
$\Ext^2(H,O)$ before mutation. Thus their extension closure
is equivalent to the category of representations of the quiver
with $a$ arrows from $A$ to $O$. The duality $\dd$ before
mutation induces the duality $X^\vee=\dd X[-1]$ on this
category. For $X=N,D,B,U,R$
let $V_X$ be its largest submodule in the category and
$T_X=X/V_X$. Before mutation the five modules are self-dual
and have no submodule $H$ or quotient $O$. Hence they belong
to the heart after mutation with no quotient $A$ or $O$.
The projectives at the real vertices
are unchanged. The restriction of $X$ to the real vertices is
self-dual with distinct self-dual composition factors, hence
semisimple. The same holds for the restriction of $T_X$.
Since $T_X$ has neither a submodule nor a quotient on $A,O$,
it is the image of induction in coinduction applied to this
restriction, hence a sum of distinct real simples.

For $n+t>0$, $\Ext^1(H,W)=\Ext^1(W,O)=0$ by
Appendix~\ref{app:sevm17}. As in the argument there for
$m>0$, restriction preserves $\Ext^1(H,S)$ for every
remaining simple $S$ and $\Ext^2(H,O)$.

Thus in this case the first mutation can be made on either
eleven or ten vertices. On eleven vertices the same
description of the heart applies, by the preceding
vanishings. Restriction commutes with the old duality and
takes the new simples to the new simples, except for $W$
which stays simple and is killed by restriction. Indeed at
each other real vertex $i$ the simple after mutation is given
by the following extension before mutation
\[
  0\to T_i\to T'_i\to H^{d_i}\to0,\qquad
  d_i=\dim\Ext^1(H,T_i),
\]
with connecting map $\Hom(H,H^{d_i})\to\Ext^1(H,T_i)$
bijective. This characterises it on both sides of the
restriction. It follows that restriction is exact on the
hearts after mutation and gives an equivalence on the
subcategories filtered by $A,O$. Indeed it preserves
$\Ext^1(A,O)$ by the isomorphism on $\Ext^2(H,O)$ before
mutation, and the objects in question are extensions of
sums of $A$ by sums of $O$.
In particular the sequence for $V_N,N,T_N$ restricts to
the corresponding sequence on ten vertices, since its quotient
is still a real simple and its kernel is supported on $A,O$.

For $n+t>0$ every simple among $N,D,B,U$ has $V_X=0$ by
$\Ext^1(H,X)=0$ on eleven vertices in Appendix~\ref{app:sevm17}
and the restriction just proved. In this case set $s=0$.
When $n=t=0$, so $u>0$, $V_D=V_N=0$.
Indeed $\Ext^1(U,D)=0$ since there is no arrow from $21$
to $23$. By duality $\Ext^1(U,N)\simeq\Ext^1(N,U)=0$
since $\Omega N$ corresponds to $J$ and $\Hom(J,21)=0$.
The kernel of $U\to H$ omits both $D$ and $N$, so applying $\Hom(-,D)$ and $\Hom(-,N)$
gives $\Ext^1(H,D)=\Ext^1(H,N)=0$ before mutation.
In this case set $s=\dim\Ext^1(H,B)$ before mutation.
The universal extension $0\to B\to T_B\to H^s\to0$ then
gives $0\to A^s\to B\to T_B\to0$ after mutation, so
$V_B=A^s$.

For any $X$ among $N,D,B,U,R$,
\[
 \Hom(V_X^\vee,L)\simeq\Ext^1(X,L)
 \qquad(L\text{ filtered by }A,O).
\]
Indeed for each simple summand $T'_i$ of $T_X$ use the
extension at the real vertex $i$ given above. Its
description on ten vertices applies also when $n=t=0$.
The connecting isomorphism and $\Ext^1(H,H)=0$ give
$\Hom(H,T'_i)=\Ext^1(H,T'_i)=0$. Also
$\Hom(T'_i,O)=\Hom(O,T'_i)=0$.
Hence $\dd T_X$ belongs to the heart after mutation,
and dualising the triangle defining $T_X$ gives
$0\to V_X^\vee\to\dd T_X\to X\to0$ in this heart.
By duality $\dd T_X$ has neither maps nor first extensions
to $O$. The corresponding spaces for $A$ are zero by
$\Hom(\dd T_X,H[-1])=0$ and $\Hom(O,T_X)=0$.
The long exact sequence now gives the assertion.
For $X=U,R$, apply
$\Hom(B,-)$ to the sequence defining $T_X$. Since $B$
has no maps to $X$ and $T_B$ is the real simple at $142$,
$\Hom(B,T_X)=\Hom(T_B,T_X)$ embeds in $\Ext^1(B,V_X)$.
For $U$ the latter map is onto by $\Ext^1(B,U)=0$, since
there is no arrow from $10$ to $21$. This gives
\[
  \dim\Hom(V_B^\vee,V_U)=x_2,\qquad
  \dim\Hom(V_B^\vee,V_R)\ge y_2 .
\]
For $n=t=0$ the first dimension is $su$, since $V_B^\vee=O^s$
and $[V_U:O]=u$. Indeed the universal extensions alter only
the coefficient at $H$ in the basis of simples before mutation.
For $X=B,U,R$ the corresponding simples $10,21,13$ have no self-extensions.
Thus $X$ is rigid. Applying the two connecting isomorphisms
in \S\ref{sev:second} to $X$ gives
\[
  \dim\Hom(V_X^\vee,V_X)=\dim\End(T_X)-1
       =\begin{cases}0&(X=B),\\x_2+x_3&(X=U),\\y_2&(X=R).\end{cases}
\]
For $N$ the dimension is also $0$. If $n>0$, apply the
same argument on eleven vertices where $N$ corresponds to
$12$ and is rigid. Restriction takes $V_N$ and $V_N^\vee$ to
the corresponding modules on ten vertices, so the equivalence
on $A,O$ gives the assertion. If $n=0$, it is already known that $V_N=0$.

For all four modules the joint map from the space at $A$
to the sum of the spaces at $O$ given by the arrows is
injective if $[V_X:O]>0$. Indeed, as in the transpose
argument for $U$ in \S\ref{sev:second}, a summand $A$ of
$V_X$ would give a nonzero map $V_X^\vee\to V_X$ supported
at $A$ with transpose supported at $O$.

\paragraph{When $R$ is simple.}
In this case $R=T_{165}$ and the aim is to show $V_R=0$.
If $n>0$, then $\Ext^1(N,R)=0$ since $\Hom(J,13)=0$.
The kernel of $N\to H$ has no factor $R$, so applying $\Hom(-,R)$
gives $\Ext^1(H,R)=0$, as required.

Suppose $n=0$. If $u>0$ take $(X,i,j)=(U,161,175)$.
Otherwise $t>0$ and the choice is $(X,i,j)=(B,142,165)$.
In the latter case $U$ is simple, so $x_2=0$. In both
cases $y_2=0$, $X$ has a quotient $H$ and $X$ alone among
$B,U$ contains $T_i$.
Write $K=\ker(G\to D)$. Since $G$ is self-dual indecomposable and $R$ occurs only
once, $G$ has layers $D/R/D$. Thus
$K$ has injective hull $P_D$. This first gives a sequence
\[
  0\longrightarrow B\oplus U\longrightarrow P_D/K
       \longrightarrow G\longrightarrow0 .
\]
Indeed in the algebra of dimension $127$ the syzygy of
$23/13/23$ is spanned in $P_{23}$ by $rg,rh,rgb,rgbi$.
Modulo the last two basis vectors this is $10\oplus21$.
The last two span $13/23$, the image of $K$ under the
stable equivalence. Indeed $(rg)b=rgb$, $(rh)q=5rgb$
and $(rgb)i=rgbi$. The cone of the resulting epimorphism
therefore corresponds to $\Omega^{-1}K$. Applying the inverse
stable equivalence to the map and using $\st(\Omega G,B\oplus U)\simeq
\Ext^1(G,B\oplus U)$ gives an extension of $G$ by
$B\oplus U$ with middle term $P_D/K$ up to
projectives. Since
\[
                  [B]+[U]+2[G]-[D]=[P_D]
\]
by the projective characters, no further projective is
present. Here $P_D/K$ has no projective summand since $K$
contains the socle of $P_D$.

The composite $P_D\to G$ is a projective cover, so the
preceding sequence gives
\[
                 0\to R\to \Omega G/D\to B\oplus U\to0 .
\]
There is a nonzero action from $i$ to $165$ in this sequence.
Indeed use the valuation sums in \S\ref{sev:second}
for the three covers at $139,165,i$. At $j$ the sums for
the pairs $(139,165)$ and $(139,i)$ are $1$ and $2$,
respectively. In the first pair use the two common rows
$165,175$ and the sum at $165$ proved in that section.
For the second pair $j$ is the only common constituent.
Thus the sum for $(165,i)$ is $1$ by parity.
Compose maps $P_{165}\to P_i\to P_{139}$ attaining the
projected minima there, and do the same in reverse.
The composites are supported only at $j$. By
Lemma~\ref{lem:orderpair} the intersections for the pair
$(139,165)$ with this component are $7$ times the
projections. The two valuations of the composites thus
exceed the minima for the projections by at least $1$ each
and the two differences sum to $1+2-1=2$.
Both composites therefore generate the intersections
with the single row and survive reduction. The whole
space at $i$ lies in $\Omega G$ and the subsequent quotient
by $D$ has no effect at $165$.

The pullback to $X$ is consequently nonsplit. It spans
$\Ext^1(X,R)$, of dimension $1$ by the arrow to $13$ from
$21$ or $10$, respectively. An extension pulled back along
$X\to H$ has zero action from $i$ to $165$, since $X$
omits $165$ and the original extension omits $i$.
The map on extensions is injective since $\ker(X\to H)$
omits $R$. Thus $\Ext^1(H,R)=0$ before mutation, so
$V_R=0$.

\paragraph{The bound on $\dim\Ext^2(H,O)$.}
Suppose $a\ge2$. Construct an infinite family of bricks $L$
on $A,O$ of the same dimension vector $(p,p)$, with $p>0$,
such that $\Hom(L,L')=0$ for distinct modules of the family.
For $X=N,D,R,U$ and also for $X=B$ when $n+t>0$, require
\[
               \Hom(L,V_X)=\Hom(L^\vee,V_X)=0.
\]
Omit the requirement for $X=U$ when $n=t=0$, $a=2$
and $x_2=x_3=1$.

For each of the required modules, every subrepresentation
$S\subseteq V_X$ of dimensions $(c,j)$ satisfies
\[
  2cj-aj^2\le\dim\Hom(S^\vee,S)
        \le\dim\Hom(V_X^\vee,V_X)\le2 .
\]
The first inequality counts the equations for a morphism,
and the second follows by composing with $V_X^\vee\to S^\vee$
and $S\to V_X$. For all these $X$, $j=0$ implies $c=0$
by the injectivity proved above. Indeed for simple $X$,
$V_X=0$, and for nonsimple $X$, $[V_X:O]>0$
since a self-dual brick with distinct real factors and no
other factors is simple.

\paragraph{Two arrows.}
For $a=2$, the claim is that $c\le j$. Otherwise the inequalities
force $X=U$, $x_2=x_3=1$, $c=2$ and $j=1$. In particular
$n+t>0$. Also $t>0$ since $V_B^\vee$ has a nonzero map to
$V_U$. By injectivity the two rows of the subrepresentation
are independent, so it is the injective $I_O$ at $O$ for
the quiver on two vertices. It splits off. Write $b=[V_U:A]$.
Maps $V_U^\vee\to V_U$ with image in $I_O$ form a subspace
of dimension $b$, as do maps factoring through the projection
onto $I_O^\vee$. Their intersection has dimension $2$ since
$I_O^\vee$ is the projective at $A$. Thus $2b-2\le2$, whence
$b=2$ and
\[
                         V_U=I_O\oplus O^{u-1}.
\]
Every map $V_U^\vee\to V_U$ now factors through the projection
to $I_O^\vee$, since $A$ does not embed. It is determined by
its component at $A$.

Write $S_i$ for the real simple factors of $U$ before mutation,
with $i=161,142,163$, and write $E_i=\Ext^1(H,S_i)$,
$E=\bigoplus_i E_i$. Before mutation $T_U$ is the sum of
the three universal extensions with submodules $S_i$
and quotients $E_i\otimes H$. Taking cohomology in the
same category in the triangle $V_U\to U\to T_U\to V_U[1]$
gives an exact sequence
\[
                   0\to O^u\to U\to T_U\to H^2\to0 ,
\]
where $H^2$ denotes two copies of $H$. Thus $U/O^u$ is the
inverse image of $F\otimes H$ for a subspace $F\subset E$
of codimension $2$. Since $[U:H]=u$, $\dim F=u$.
The resulting quotient onto $H^u$ is the full head of $U$,
and dually $O^u$ is its socle.

For the projections $\pi_i:E\to E_i\subset E$ the three maps
\[
                         F\xrightarrow{\pi_i} E\to E/F
\]
are nonzero and kill a common hyperplane. Indeed use the
three projections of $T_U$ as the endomorphisms $b$ in the
transpose argument of \S\ref{sev:second}. None is
scalar. In the notation there, take cohomology in degree $0$
before mutation in $f[1]\epsilon=\partial bp$. On multiplicity
spaces this gives this map as the component of $f$ at $A$.
Here $\epsilon$ induces the projection onto the head by
duality, and $\partial$ induces the quotient onto
$(E/F)\otimes H$. The projection onto $I_O^\vee$ uses
only one dimension at $A$, proving both assertions.
With $F_i=F\cap E_i$, the common hyperplane is contained in
$\bigoplus_i F_i$, so $\sum_i\dim(E_i/F_i)\le3$.
Each term is positive. Thus for every $i$,
\[
                \dim(E_i/F_i)=1,\qquad \pi_i F=E_i ,
\]
since $\pi_i F$ contains $F_i$ and has nonzero image modulo it.

Consider the Yoneda products
\[
  b_i:E_i\times E_i\longrightarrow\Ext^2(H,O),\qquad
      (v,w)\longmapsto(\dd w)\circ v
\]
using fixed self-dualities on $S_i$. There are nonzero scalars
$c_i$ such that
\[
            \sum_i c_i b_i(\pi_i v,\pi_i w)=0
                         \qquad(v,w\in F).
\]
Indeed let $D_U=\ker(U\to H^u)$. The two extensions
\[
  0\to O^u\to D_U\to \bigoplus_i S_i\to0,\qquad
  0\to \bigoplus_i S_i\to U/O^u\to H^u\to0
\]
are dual under the self-duality of $U$. The induced pairing
on the real factors is diagonal with nonzero entries since
the three simples are distinct. The first extension is the
restriction of the extension of $U/O^u$ by $O^u$ given by $U$.
The product is therefore zero, giving the formula by evaluating
on the two head coordinates. Taking one variable in $F_i$
gives $b_i(F_i,E_i)=b_i(E_i,F_i)=0$.

Take $i=142$. Taking cohomology before mutation in the
triangle for $V_B\to B\to T_B$ in the same way gives
$B/O^t$ as the extension defined by
a subspace $F_B\subset E_i$ of dimension $t$. Self-duality
again gives $b_i(F_B,F_B)=0$. If $F_B\subseteq F_i$, the
inclusion of $S_i$ and the inclusion $F_B\subseteq F$ give
a map $B/O^t\to U/O^u$ nonzero at $i$. Composed with the
quotient of $B$, this map lifts to $U$, since
$\Ext^1(B,O)\simeq\Hom(A,B)=0$. This contradicts $\Hom(B,U)=0$.
Hence $F_B$ maps onto $E_i/F_i$ and $b_i$ vanishes identically.

This is impossible. Pull the first extension for $D_U$ back
along $D_U\to\bigoplus_j S_j$ followed by projection onto the
$i$th summand and inclusion. Under the connecting map
\[
              \Ext^1(D_U,O^u)\longrightarrow\Ext^2(H^u,O^u)
\]
for $D_U\subset U$ this class goes to the product with the
same projection inserted between the two extensions.
Its entries are zero by $b_i=0$. The connecting map is
injective since $\Ext^1(U,O)\simeq\Hom(A,U)=0$. Thus the
projection lifts to an endomorphism of $D_U$. Composing into
$U$ extends it to an endomorphism of $U$ since
$\Ext^1(H,U)=\Hom(A,U)=0$. This contradicts $\End(U)=k$,
since the action on the real factors is not scalar. This
proves $c\le j$ when $a=2$.

\paragraph{Construction of the modules $L$.}
For $a=2$ take $p=1$ and arrows
$(1,t)$. For target arrows $f,g$ the map at $A$ determines
the map at $O$ by composition with $f$, so a nonzero map
requires a nonzero kernel of $g-tf$. If this occurs for
infinitely many $t$, all maximal column minors vanish identically.
Take a nonzero polynomial kernel vector with nonzero constant
term, and let $C$ be the span of its coefficients. Comparing
coefficients gives $fC=gC$, of dimension less than $\dim C$
since $g$ kills the constant term. This is impossible by
$c\le j$. This excludes only finitely many values of $t$.
Duality acts on $\mathbb{P}^1(k)$ by
an invertible linear change of the two arrows up to scalar,
so the same holds for $L^\vee$.

If $a\ge3$, the inequality gives $c\le(a-1)j$.
Indeed for $j>0$ and $c\ge(a-1)j$ the lower bound is
$(a-2)j^2+2j(c-(a-1)j)$. Hence equality $c=(a-1)j$
with $j>0$ requires $j=1$. There is at most one
such line at $O$ for each target, since for two distinct
lines the inverse images under the joint arrow map have
zero intersection and their sum gives equality at $j=2$.
Take $p$ sufficiently large and vary the $a$ matrices of
size $p$ freely. Fix a map of rank $j>0$ at $O$ with image
$W$. Let $c$ be the dimension of the inverse image of $W^a$
under the joint arrow map of the target. The composites of
the variable matrices with the fixed map must take values
jointly in a $c$-space in $W^a$, imposing $p(aj-c)$
independent linear conditions, since the fixed map is
onto $W$. For $c<(a-1)j$ take $p$ larger than every
$j([V_X:O]-j)$ for the finitely many possible ranks and
targets. Then $p(aj-c)>j(p+[V_X:O]-j)$, the dimension
of the variety of rank $j$ maps. In the equality case
the line is fixed and the maps up to scalar have dimension
$p-1$, less than the $p$ conditions. On each stratum with
fixed $j,c$ the image of the incidence variety thus has
closure of smaller dimension. A map zero at
$O$ vanishes by injectivity. The same argument applies to
$L^\vee$, since duality transposes the matrices up to an
invertible change of arrows.

Take the first matrix invertible and choose bases making
it the identity. Require the second matrix to have distinct
eigenvalues disjoint from all previously chosen spectra,
and in its eigenbasis require every entry of the third
matrix to be nonzero. These are dense open conditions.
Intertwining the first two matrices gives no maps between
distinct choices, and commuting also with the third leaves
only scalars. For $a=2$ the same conclusions follow directly
from the distinct values of $t$.

\paragraph{Images of the modules $L$.}
After mutation, compose the preceding stable equivalence
with the one induced by mutation. The composite is of Morita
type, so the formula for $F$ still applies.
For $X=N,D,R,U,B$, $\Hom(X,L)=0$ by the absence
of a quotient on the two vertices. Applying $\dd$ gives
$\Ext^1(X,L)\simeq\Hom(L^\vee,X)$. Also
$\dim\Hom(L,B)=\dim\Hom(L^\vee,B)=sp$. This follows from
the choice of $L$ when $n+t>0$, and from $V_B=A^s$ when
$n=t=0$. In the exceptional case omitted for $U$,
$n=t=0$ and $su=x_2=1$, so $s=1$.

Let $Z$ be the corresponding module without projective
summands for the algebra with Cartan matrix $P$. Write $x=[Z]$,
$w=P^{-1}x$. In the basis before mutation $[L]=p(O-H)$, so
$q(L,X)=0$ for each $X$ self-dual before mutation. Here the
pairing is unchanged by the tilting equivalence, since it
is the inverse of the Cartan pairing on the projectives
and their classes undergo an integral change of basis.
Furthermore $[P_O]-[P_H]=O-H$ in these coordinates by
the nonreal columns. Consequently
$q(L,X)=p([X:O]-[X:H])$ in the old basis and
$q(L,L')=2p^2$ for any two of
the modules constructed, including equal ones. In particular
none is projective, since a projective pairs with a different
module by the dimension of Hom. Thus the $Z$ are pairwise
nonisomorphic indecomposable modules. Their dimensions are
bounded since the tensor product is taken with a fixed bimodule. They satisfy
\[
 \dim\ph(Z,Z')=q(Z,Z')-2p^2
        =\dim\Hom(Z,Z')-\begin{cases}
                         1& Z\simeq Z',\\0&\text{otherwise}.
                         \end{cases}
\]
Indeed $\Hom(L,L')=0$ for distinct modules in the family,
and $\End(L)=k$. The identity of $L$ cannot factor through
a projective.

Pairing with $R,D,B,U$ gives $w_{13}=w_{23}=0$ and
$w_{10},w_{21}\le0$ by invariance of $F$. But
$x_{23}=w_{10}+w_{21}\ge0$. Thus all four entries vanish,
and $\ph(L,X)=0$ for $X=R,D,B,U$.
On these four vertices the head of
$Z$ is $10^{sp}\oplus21^l$, with $l=\dim\Hom(L,U)$, and
its socle is zero.

The sequence defining $V$ stays exact since none of its
terms contains a submodule $H$ before mutation. Thus $\Hom(V,L)=0$
and $\dim\Ext^1(V,L)\le sp$. Since $\Omega V$ corresponds to $16$,
the duality $\st(L,\Omega V)\simeq\st(V,L)^*$ shows
that the head of $Z$ omits $16$. The extension bound gives
at most $sp$ copies of $16$ in its socle. Similarly
$\st(Z,J)=\st(J,Z)=0$ for $J=10/16$. In the first direction
use $\st(L,\Omega N)\simeq\st(N,L)^*=0$, in the second
$\Ext^1(N,L)=0$.
In fact $\Hom(Z,J)=\Hom(J,Z)=0$. A map through a projective
to $J$ misses its head, and a map through a projective
from $J$ kills its socle. Now use the absence
of a quotient $16$ and of a submodule $10$, respectively.
Since $\Hom(L,N)=0$, every map from $L$ to the projective
cover of $N$ has image in $\Omega N$. Hence
$F(L,\Omega N)=-q(L,N)=0$ and $w_{10}+w_{16}=0$.
Thus $w|_I=0$ and the rank calculation with $Y$ gives
$\rk(u_5\mid Z_5)=x_5/2$. Here $Y$ remains a module by
the vanishing proved above.

If $s=0$ then $l=0$. The equation $x=Pw$ gives
$2x_{19}=x_5+2x_{21}-4x_{13}$. Thus the finiteness result
of Appendix~\ref{app:sevm17} gives a contradiction.
It remains to treat $s=1$.

\paragraph{When $10$ occurs in the head.}
For the next calculation write $A_1,B_1,C,D_1,Q,R_1,S$
for the arrows on $e$ in Appendix~\ref{app:sevm17}, and
$P',T'$ for the arrows $a:5\to16,c:10\to16$ respectively.
Compose linear maps from right to left, continuing to
write paths from left to right. Let $Z^0$ be the submodule
of $Z$ generated by $Ze$, and $\bar Z$ the quotient of $Z$
by its largest submodule supported on $I$. The latter submodule is a sum of copies of $16$
by the socle condition and $\Hom(J,Z)=0$, as in
Appendix~\ref{app:sevm17}. Thus $\bar Z$ embeds in the coinduced
module of $Ze$ by evaluation on paths.

Use the following consequences of the path relations.
\[
\begin{array}{c|ccc}
 \text{vertex}&10&13&21\\ \midrule
 \text{generators of paths to }e&cl,cn&hp&p\\
 \text{generators of paths from }e&e,s&sb&u
\end{array}
\]
Here the entry $e,s$ denotes the two arrows ending at $10$.
Reducing the products with all basis elements of $e\Lambda e$
on the appropriate side, where $\Lambda$ is the algebra of
dimension $127$, gives the ranks
$(1,1,1,0,2),(1,0,0,0,1),(2,0,0,1,2)$ at $5,11,12,19,24$
for the three columns, in either direction. These agree
with the corresponding entries of $P$.
In particular $cl,cn$ are jointly injective at $10$ on $Z$
and $\bar Z$, and $hp,p$ are injective at $13,21$.

In fact $Z_{16}=Z^0_{16}$. In the quotient by $Z^0$ all
paths passing through $e$ vanish, in particular $gc=hpa$
and $qg=5paj$. The quotient is generated at $10,21$.
To reach $16$ one must first use $c$ from a head generator
at $10$, since $gc=0$ in the quotient. If $16$ occurs,
it must therefore occur in the second radical layer, by
nilpotence. This would give a quotient $10/16$, since $c$
is the only remaining arrow into $16$. This contradicts
$\Hom(Z,J)=0$.

Apply the decomposition into nilpotent and invertible parts
of $J_5$ on $E=Z_5/\im u_0$ as in Appendix~\ref{app:sevm17}.
This splits $Ze$ using only the rank at $5$ and the relations.
Write $E_0,E_1$ for the two parts and take lifts $L_0,L_1$.
Assign the spaces at $11,12$ to the second summand.
At $24$ the first summand is $CL_0$, sent isomorphically
to $\iota E_0$ by $D_1$.

This decomposition splits $\bar Z$ as well. To prove this
consider $y\in Z_{10}$. By generation at $16$ and the
arrows into that vertex write
\[
             T'y=P'v+T'y_0,\qquad y_0\in Z^0_{10}.
\]
Then $A_1v=0$ by $cm=0$, so $\pi v\in\ker J_5\subseteq E_0$.
The two path values of $y-y_0$ at $11,24$ are zero and
a scalar multiple of $Cv$ by $al=0$ and $C=4an$.
The contribution from $\im u_0$ to $Cv$ can be subtracted
using vectors in $Z^0_{10}$. Indeed $C\im u_0=\im C\beta$
by $C(\beta-4\alpha)=0$. The path $anscn=4ajcn$ acts
by a nonzero scalar multiple of $C\beta$, represented by
$2anupan=3ajcn$, and $anscl=0$.
Hence modulo $Z^0$ the generators at $10$ have representatives
whose path values lie in the first summand. This summand is
nonzero since there are $p>0$ generators at $10$.

At $21$ the value in $Z_5$ under the arrow to $5$ is killed
by $\beta-4\alpha$ by the path relations. Its projection to
$E$ is therefore killed by $1+J_5$. Thus its component on the
first summand lies in $\iota E_0$ and can be subtracted using
the path $up$ from $24$. The generators at $21$ can therefore
be taken in the second summand. Postcomposition by either
projection of $Ze$ now preserves the image of $\bar Z$
in the coinduced module. Indeed it preserves the submodule
generated on $e$, and on each additional generator it acts
as the identity or as zero by the preceding calculation.

Write $\bar Z_1$ for the second summand and $z_1=\dim E_1$.
Then
\[
             [\bar Z_1:16]=[\bar Z_1:10]+z_1 .
\]
Indeed $T'$ is injective, while $P'L_1$ maps onto $A_1L_1$
of dimension $z_1$ under the arrow to $19$, which kills
$\im T'$. For the reverse inequality use generation on
$e,21$, the two arrows into $16$ and
$P'\alpha=5ajc$ in path notation, so $P'\alpha$ factors
through $T'$. Here $\im\alpha=\iota E_1$ on this summand.
A nonsplit extension of $\bar Z_1$ by $16$ would still
be generated on $e,21$, since a proper submodule mapping
onto the quotient would split the extension. It would violate
the upper bound. Hence $\Ext^1(\bar Z_1,16)=0$, and
additivity gives a splitting over $\bar Z_1$ in $Z$.
The first summand of $\bar Z$ is nonzero, so indecomposability
forces $\bar Z_1=0$. In particular $l=0$. Any separate simple
summand at $19$ of $Ze$ would likewise split off, since
the extra generators at $10$ have values generated by
$CL_0$, and $\Ext^1(19,16)=0$. Hence
$\ker B_1\subseteq\im A_1$.

Thus $Z_{11}=Z_{12}=0$, $J_5$ is nilpotent,
$Z_{24}=CL_0$ and $\ker C=\im D_1=\im u_0$.
Thus $Z^0_{10}=0$ by joint injectivity of $cl,cn$, since $scn$ is
proportional to $upan$ and $CD_1=0$. Consequently
$x_{10}=p$ and $Z_{16}=P' Z_5$. The paths from $e$ to
$13$ factor through $10$, and $b g=cj$ kills $Z_{10}$
since $Z_{16}$ is generated on $e$. Also $cnu=4bh$.
It follows that the arrow $b$ is injective, since $cn$
is injective on $Z_{10}$ and $D_1$ is injective on $Z_{24}$.
Its image exhausts $Z_{13}$, since $hq=ir$ factors through
$23$, where $x_{23}=0$, and $Z/Z^0$ is generated at $10$.
As $bh$ factors through $24$, the arrow $u$ generates
$Z_{21}$ from $24$, and $p:21\to5$ is injective.
Writing $z=\dim E$ gives $x_{13}=p$, $x_{21}=z$.
Since $w|_I=0$, $x_{19}=2z-2p$ and
$x_{16}=x_{10}+x_{19}=2z-p$. In particular
\[
   x=p[P_5]+(z-2p)[P_{19}],\qquad
   q(Z,Z)=2(z-p)^2+2p^2.
\]

\paragraph{A lower bound for the dimension of Hom.}
For the remainder of this calculation let
\[
 K=\ker A_1,\quad L=\im B_1,\quad W_0=\ker P',\quad
 W=(P')^{-1}\im T',\quad j=\rk J_5 .
\]
Regard subspaces of $\im u_0$ as subspaces of $E$ by $\iota$.
Use the following dimensions and inclusions.
\[
\begin{array}{c|c|l}
 \text{subspace}&\dim&\\\midrule
 D=\pi K&h&D\subseteq\ker J_5\\
 D'=K\cap\im u_0&v=p+q_0&\\
 W_0&p&\im J_5\subseteq W_0\subseteq D'\\
 W_t=\pi W&p&W_t\subseteq D,\quad W\cap\im u_0=W_0\\
 L_t=\pi L&r_0&L_t\subseteq D\cap D'\\
 L_b=L\cap\im u_0&s_0&\im J_5\subseteq L_b\subseteq D'
\end{array}
\]
Indeed $W\subseteq K$ by the arrow to $19$ and
$W_0\subseteq\ker C=\im u_0$ by the arrow to $24$.
As $cn$ is injective, $W\cap\im u_0=W_0$. Also
$P'\alpha=0$ since $Z^0_{10}=0$, and $A_1B_1=A_1u_0B_1=0$,
the latter because the product is a socle element at $19$.
The socle multiplicity at $16$ is $q_0$. Indeed the arrows
to $10,11$ vanish there, and the two other arrows give
$P'\iota D'$ as their common kernel. Hence $0\le q_0\le p$.

Set $k_0=h+v$, $\lambda=k_0-2p$. Since
$\ker B_1\subseteq\im A_1$ and $\rk B_1A_1=j$,
\[
    \dim\ker B_1=2z-k_0-j,\qquad r_0+s_0-j=\lambda .
\]
Take two nonisomorphic modules in the infinite family
with all these dimensions equal, possible by boundedness.
A linear map at $5$ extends to a module map if and only if
it intertwines $u_0,\alpha$ and takes $K,L,W_0,W$ into the
corresponding subspaces. Indeed the space at $16$ is the
quotient by $W_0$ and $T'$ takes the space at $10$ onto
$W/W_0$. The space at $24$ is the quotient by $\im u_0$
and maps isomorphically onto $\im u_0$ by $D_1$, with
composite $\beta$ from $5$. The arrow into $5$ gives the
same description at $21$. The space at $13$ is generated
isomorphically from $10$, with its map to $21$ determined
by $cnu=4bh$, and $q:21\to13$ acts by zero since $uq=5sb$. The arrows from $16$ to $19,24$ are
determined by $A_1,C$ since $P'$ is onto.
At $19$ the map on $\im A_1$ is forced, compatibly with
$B_1$ since $\alpha$ is intertwined. On a complement take
any lift through $B_1$ of the required map into $L$.
The complement has dimension $(2z-2p)-(2z-k_0)=\lambda$.
Thus the space of choices has dimension
$\lambda(2z-k_0-j)$.

Choose sections of $\pi$. In the resulting decompositions
$E\oplus E$ the maps intertwining $u_0$ are the matrices
$\left(\begin{smallmatrix}T&0\\ M&T\end{smallmatrix}\right)$,
forming a space of dimension $2z^2$. The other conditions impose at most
\[
\begin{aligned}
 d_0={}&r_0(z-r_0)+(h-r_0)(z-h)+(v-r_0)(z-v)\\
 &+p(h-p)+p q_0+j(p-j)+(s_0-j)(v-s_0)+j(z-h)\\
 &+h(z-v)+p q_0+r_0(v-s_0)
\end{aligned}
\]
linear equations. For the first line require $T$ to preserve
$L_t$ and then $D,D'$ containing it. For the second impose
the conditions for $W_t,W_0,\im J_5,L_b$, in that order,
using the inclusions above. Intertwining $J_5$ now requires
at most $j(z-h)$ equations since the difference factors
through $E/D$ into $\im J_5$. Finally impose the conditions on $h$ lifts for
$K$ modulo $D'$, then $p,r_0$ lifts for $W,L$ inside $K$
modulo $W_0,L_b$ respectively. This gives the last line.
Since the space of homomorphisms between the two modules
has dimension $2(z-p)^2$,
\[
           \Delta=d_0-4zp+2p^2-\lambda(2z-k_0-j)\ge0 .
\]

\paragraph{An upper bound for $\dim\ph(Z,Z)$.}
Set $w_0=z-v$ and $c_0=z-h\ge j$.
Compute the restriction to $Z_5$ of an endomorphism
of $Z$ factoring through a projective. By the formula
above using dual bases, it is a sum over the vertices $i$ of
\[
                  \sum_b h_b f g_b ,
\]
where $g_b:5\to i$, $h_b:i\to5$ are dual bases of the
two spaces of paths for a symmetrising form, and $f$ is
a linear endomorphism at $i$.
Indeed only the component from $i$ to $i$ of the linear
map in the formula contributes for these two path spaces.

Here is the multiplication needed to take dual bases.
Write $\beta_0=anup=\beta/4$ and $\sigma=6ajbhp$.
At $5$ use $1,\alpha,\beta_0,\sigma$, with
$\alpha^2=0$, $\alpha\beta_0=\beta_0\alpha=\beta_0^2=\sigma$.
At the other vertices the following rows give outgoing
and incoming paths and their products in that order.
\[
\begin{array}{c|cc|c}
 i&5\to i&i\to5&\text{products}\\\midrule
 19&am,anupam&o,oanup&
   \left(\begin{smallmatrix}\alpha&\sigma\\\sigma&0\end{smallmatrix}\right)\\
 24&an,amoan&up,upamo&
   \left(\begin{smallmatrix}\beta_0&\sigma\\\sigma&0\end{smallmatrix}\right)\\
 21&anu,amoanu&p,pamo&
   \left(\begin{smallmatrix}\beta_0&\sigma\\\sigma&0\end{smallmatrix}\right)\\
 16&a,amoa,anupa&mo,nup,moanup&
   \left(\begin{smallmatrix}\alpha&\beta_0&\sigma\\
           0&\sigma&0\\\sigma&\sigma&0\end{smallmatrix}\right)
\end{array}
\]
The paths from $5$ to $10,13$ act as zero since
$Z^0_{10}=0$. There are no other contributions.

Apply the form to each matrix and invert, using that the
form is nonzero on $\sigma$ and $\sigma$ acts as zero.
At $5$ the coefficient for $\beta_0,\beta_0$ is zero since
$\alpha^2=0$. The remaining terms have a factor $\alpha$.
In the decomposition $E\oplus E$ their only possibly
nonzero entry is in position $(2,1)$ and belongs to
\[
 \mathcal{J}=J_5\End_k(E)+\End_k(E)J_5,\qquad
                         \dim\mathcal{J}=2zj-j^2 .
\]
At $24,21$ the longer paths on both sides act by zero
since $C\alpha=\alpha D_1=0$ on this summand and $u$
maps onto $Z_{21}$. The shorter paths are not paired.
At $16$ the paths $amoa,moanup$ act by zero, the second
since $P'$ is surjective and $\alpha\beta_0$ acts by zero. Only the
pair $anupa,mo$ can contribute. Again only the entry
in position $(2,1)$ can be nonzero and it belongs to
$\mathcal{J}$, since $mo$ has image $\im\alpha$ and
$anupa$ kills $\im u_0$.

At $19$ the contribution is
\[
   B_1 f A_1\beta+\beta B_1 f A_1+
                            c'\beta B_1 f A_1\beta
\]
for a scalar $c'$ and variable $f$, after rescaling $f$.
Choose the section lifting $D$ into $K$ and write
$A_1=(A_t,A_b)$, $B_1=(B_t,B_b)^{\mathrm{t}}$.
$A_bJ_5=J_5 B_t=0$, since $\im J_5\subseteq D'$
and $L_t\subseteq D$. Thus the entry in position $(1,2)$ is
zero and both diagonal entries are $B_t f A_b$, depending on
at most $r_0w_0$ parameters. When $B_t f A_b=0$ the entry
in position $(2,1)$ is
\[
                       B_b f A_b+B_t f A_t .
\]
The first term kills $D'$ and has image in $L_b$. Modulo
$\mathcal{J}$ its values span a space of dimension at most $(s_0-j)w_0$
since all maps into $\im J_5$ belong to $\mathcal{J}$.
The second term has image in $L_t$ and kills $D$.
It contributes at most $r_0(c_0-j)$, since all maps
vanishing on $\ker J_5$ belong to $\mathcal{J}$.
Adding the dimension of the kernel of restriction to $5$
and using $r_0+s_0-j=\lambda$ gives
\[
 \begin{aligned}
  2(z-p)^2&=\dim\ph(Z,Z)\\
    &\le 2zj-j^2+\lambda w_0+r_0(c_0-j)
                            +\lambda(2z-k_0-j).
 \end{aligned}
\]

\paragraph{Comparison of the bounds.}
Let $g=s_0-j\ge0$ and $d=c_0-j\ge0$.
Substitute $z=p+q_0+w_0$, $\lambda=2q_0+w_0-c_0$
and $r_0=\lambda-g$ in the last inequality. This gives
\[
  2q_0^2\le 2(p+q_0)j-j^2+(4q_0-2c_0-g)d .
\]
Expanding the preceding lower bound gives
\[
\begin{aligned}
 0\le\Delta={}&-2p^2+3pq_0+(p-2q_0)w_0-w_0^2\\
 &-(2p+q_0-w_0)c_0+j(p+c_0-j)
                     +g(q_0-p+w_0)-g^2.
\end{aligned}
\]
Add half the difference between the upper bound on $2q_0^2$
and $2q_0^2$, dropping the nonpositive term $-gd/2$.
This gives
\[
\begin{aligned}
 \Delta\le{}&-(p-q_0)(2p-q_0)+(p-2q_0)w_0-w_0^2\\
 &+(w_0-2p+q_0)d-d^2+w_0j-j^2/2
                    +g(q_0-p+w_0)-g^2\\
 \le{}&-(p-q_0)(2p-q_0)+(p-2q_0)w_0-w_0^2/4\\
 &+\max\{0,w_0-2p+q_0\}^2/4 ,
\end{aligned}
\]
by completing squares and using $q_0\le p$.
For $w_0\ge2p-q_0$ the last expression has slope
$-3q_0/2$, so it suffices to consider $0\le w_0\le2p-q_0$.
If $q_0<p/2$ the quadratic there is at most
$-p^2-pq_0+3q_0^2<0$. For $q_0\ge p/2$ it is negative
unless $q_0=p$ and $w_0=0$. Equality then forces
$d=j=0$, contradicting the bound on $2q_0^2$.
This proves $a\le1$.

\par
If $n+t>0$, then $V_N=O^n$ and $V_B=O^t$.
Indeed when $a\le1$ every module on $A,O$ with no submodule
$A$ is a sum of copies of $O$ and, when $a=1$, of the nonsplit
extension $A'=A/O$ with head $A$. The latter is fixed up to
isomorphism by $\vee$ and cannot occur for $X=N,B$ since
$\Hom(V_X^\vee,V_X)=0$. Since $\Hom(A,V_U)=0$,
$\Hom(V_B^\vee,V_U)=0$, whence $x_2=0$. In particular $x_2=1$ requires
$n=t=0$ and $u>0$.

\paragraph{When $x_2=0$.}
Here $V_B=O^t$ also when $n=t=0$, since then $su=x_2$ and
$u>0$, so $s=0$. Hence $\Hom(V_B^\vee,V_R)=0$ by
$\Hom(A,V_R)=0$, which gives $y_2=0$.
The only real factor of $R$ is $T_{165}$.

The claim is that $a=0$. Suppose $a=1$. Since $\Hom(V_R^\vee,V_R)=0$
the same argument gives $V_R=O^\delta$, also when $R$ is simple.

\paragraph{Excluding $a=x_3=1$.}
$V_U=A'\oplus O^{u-1}$ since
$\dim\Hom(V_U^\vee,V_U)=1$. Indeed $d$ copies of $A'$
contribute $d^2$ and the other terms give zero.
Left mutation at $O$ makes $A'$ simple. The modules
$N,D,B,R$ are now simple at $133,139,142,165$ and
\[
               0\to A'\to U\to S_{161}\oplus S_{163}\to0
\]
is exact with $S_i$ the two new real simples. To see this,
before the second mutation each $Z=N,D,B,R,U$ satisfies
$\Hom(Z,O)=\Ext^1(Z,O)=0$. Indeed $\dd$ gives an isomorphism from $\Ext^1(Z,O)$ to $\Ext^1(H,Z)$ before mutation, and the latter
is $\Hom(A,Z)=0$ after the first mutation.
The two vanishings hold for $U/A'$ as well by the exact
sequence and $\Hom(A',O)=0$. Thus $N,D,B,R,U/A'$ are the
universal extensions of their semisimple real quotients
by copies of $O$. This gives the asserted simples. Neither
summand of the quotient of $U$ splits off by indecomposability,
so $A'$ is its simple socle.

Right mutation at $161,163$ now makes $U$ simple and leaves
$N,B,D,R$ simple. Here are the details for $R$. With
$K=\ker(G\to D)$, the kernel of the epimorphism from the
syzygy of $23/13/23$ to $10\oplus21$ still corresponds
to $K$, since it is isomorphic to the kernel of
$23/13/23\to23$.
As in the case of simple $R$, this gives an extension of
$G$ by $B\oplus U$ with middle term $\Omega^{-1}K$ up to
projectives. Since $[B]+[U]+2[G]-[D]=[P_D]$, the injective
hull of $K$ together with the extra projectives has class
$[P_D]$. As $D\subseteq K$ and the Cartan matrix is nonsingular,
the hull is $P_D$ and there are no extra projectives. Thus
\[
              0\to R\to\Omega G/D\to B\oplus U\to0 .
\]
Pull back to $U$. The actions from $161$ and $163$ to $165$
are both nonzero by the same valuation argument. Indeed
\[
 P_{163}=156+163+170+187+P_{161}+y_3P_{170},
\]
so this projective too meets $P_D$ only at $175$, with
multiplicity $1$. The argument of \S\ref{sev:second} at
this common constituent uses no multiplicity condition at
other constituents of $P_{163}$. Neither $B$ nor $G$ contains
either source. The pullback stays exact through both mutations
since its ends stay modules. The actions are unchanged since
the projectives at the real vertices have not changed.

For $i=161,163$ this gives $\Ext^1(S_i,R)=0$.
Indeed pullback along $U\to S_i$ is injective as the kernel
omits $R$, and its image has zero action from the other
real vertex to $165$, whereas the preceding extension
spans $\Ext^1(U,R)$. For $N,B,D$ use the same injection
and the vanishing of first extensions from $U$.
Applying $\Hom(-,U)$ to the sequence with submodule $A'$
gives $\Ext^1(S_i,U)=0$, since $\Hom(A',U)=k$ and $U$
is rigid. None of the five modules has a submodule $S_i$.
Thus all five belong to the heart after right mutation at
$161,163$. They have no maps to $S_i[-1]$ by degree and
none from $S_i[-1]$ since $\Ext^1(S_i,Z)=0$ for each
of the five modules $Z$. The projectives at the other
vertices have not changed, so each $Z$ has just one
composition factor there.
Hence all five are simple.

The argument must also follow $Y$ through this mutation. Write
\[
      [Y]=133+163+170+iP_{161}+jP_{165},
      \qquad 0\le i\le3,\quad0\le j\le1 .
\]
Before restriction the two projective characters in
Appendix~\ref{app:sevm13} are
\[
  P_U=13+37+78+161,\qquad
  P_Y=15+24+133+163+170+iP_{161}+jP_{165}
\]
where the subscripts $U,Y$ in these two expressions
refer to the original vertices. The claim is that $i=0$. Just after
omitting $18$, before the changes to dimension $127$, there
is no nonzero homomorphism from the image of $U$ to that
of $Y$, and $266q=2$ for this pair. On the Monster side
the projection by $p$
gives $266q(U,Y)=2+266i$. Hence
\[
             \dim\Hom(U,Y)=\dim\ph(U,Y)=i .
\]
The spaces of maps between $P_U$ and $P_Y$ in the two
directions have dimension $i$ and are supported in
characteristic $0$ on the component at $161$. Restriction
is bijective onto the corresponding spaces between $U,Y$.
Indeed maps through the remaining
projectives lift by evaluation and symmetry, and duality
gives the same dimension in the reverse direction.

Every nonzero map $U\to Y$ is nonzero at $161$ or $163$.
Otherwise its image would have factors only $H,O$ and no
quotient $O$. By $\Ext^1(H,O)=0$ such a module has only
factors $H$, impossible since $Y$ has no submodule $H$.
Apply also the dual assertion. Thus the two spaces of maps
between $P_U$ and $P_Y$ are spanned by products through
$P_{161},P_{163}$. Indeed the annihilator of these products
in the opposite space for the symmetrising form would
vanish at both coordinates, by perfectness of the pairings
with the spaces of maps to and from those two projectives.

Now apply the symmetrising form to the composite
\[
   P_U\to P_l\to P_Y\to P_{l'}\to P_U
                  \qquad(l,l'\in\{161,163\}).
\]
For $l=l'$ the middle product belongs to the radical of
$\End(P_l)$, so its value at $161$ has valuation at
least $1$. The outer valuations sum to at least $2$ since
each $P_l$ meets $P_U$ only at $161$. For $l\ne l'$
both $P_l$ and $P_{l'}$ have the same parity as $P_U$ on
the component at $161$. Hence the sum of the two minima for $P_l,P_{l'}$
is also $2$. Around the triangle
$P_U,P_l,P_{l'}$ the two directed sums of minima are equal
by taking adjoints, so each is $3$. Thus in either case
the valuation of the product is at least $3$, whereas
the coefficient of the trace has valuation $-2$. The values
of the form on all these products vanish on reduction.
Perfectness gives $i=0$.

Consequently $\Hom(U,Y)=0$ and neither $S_i$ embeds into
$Y$. The first two mutations keep $Y$ a module by
$\Hom(H,Y)=\Hom(Y,O)=0$, and the third does so by the
preceding observation. Write $J_0$ for the new simple
$S_{163}[-1]$. Omit $N,U,D,B$ and denote the restrictions
of $R,Y$ by $X,Y_0$. To compute a pairing on these six
vertices take the virtual projective
\[
       L=P_{163}-P_{161}-y_3P_{170}=156+163+170+187
\]
in the basis before the third mutation. It pairs to zero
with all four omitted simples, since $U$ uses $161,163$
once each. Hence $L$ lies in the span of the six remaining
projectives. Pairing with $J_0$ gives $-1$.

In the Grothendieck group on ten vertices before mutation,
\[
            2[Y]+[R]=[L]+2j[P_{165}]+3[N].
\]
Indeed subtract the projective terms and pair with the rows
of $p$. The resulting column has first entry $3$ and all
others $0$, as does $3[N]$ since $[N]=133$. The real projective
$P_{165}$ has not changed. Thus restriction gives
\[
                2q(J_0,Y_0)+q(J_0,X)=-1 .
\]
In particular $J_0$ is nonprojective and the same expression
with $F$ instead of $q$ is at most $-1$.

For $F_4(2){:}2$ start again just after omitting $18$.
Right mutation at $10$ gives $N,U,D$ at $12,21,23$.
Omit these vertices. The remaining algebra has dimension
$57$ and Cartan determinant $58$. Apply $\Omega^{-1}$ and
right mutation at $11,13,16$. This gives $B$ at $13$.
After omission the dimension and Cartan determinant are
$36,37$, respectively. Restrict $G,Y$ through the same
changes. Since $G$ is filtered by $D,R,D$, the two resulting
modules are the images of $X,Y_0$. They are $16$ and
$V_0=5/(19+24)/5$. The cover and injective envelope of $V_0$
are $P_5$, with
\[
                     2[V_0]+[16]=[P_5] .
\]
The square of the composite $P_5\to V_0\to P_5$ has rank
$1$ at $5$ and $0$ elsewhere. Its image is simple
and lies in the socle. Thus the square acts by
zero on the module $Z$ without projective summands corresponding
to $J_0$. The same calculation as at dimension $127$ gives
\[
   2F(Z,V_0)+F(Z,16)=[Z:5]-2\dim\ph(Z,V_0)\ge0 ,
\]
a contradiction.
\paragraph{Excluding $a=1,x_3=0$.}
Now $V_U$ too is supported on $O$, since
$\Hom(V_U^\vee,V_U)=0$. Take $L=A/O$ with head $A$ in
the first heart. For each $X=N,D,B,U,R$,
\[
             \Hom(L,X)=\Hom(X,L)=\Ext^1(X,L)=0.
\]
Indeed $X$ has no quotient on the two vertices and $V_X$
is supported on $O$. For the extension use
$L^\vee\simeq L$ and $\dd$. The brick $L$ is nonprojective
since its head and socle are distinct. For the corresponding
module $Z$ without projective summands over the algebra of
dimension $127$, the argument for dimension vector $(p,p)$
applies with $p=1$, $s=0$. In particular $w|_I=0$, both
head and socle omit $I$, and $\rk(u_5\mid Z_5)=[Z:5]/2$.
Since the socle
omits $16$, the module $Z$ itself is one of the twenty
modules in Appendix~\ref{app:sevm17}.
The table and the ten further values of $\ell$ above show
that the only cases with $w|_I=0$ are $N_{01},N_{11}$.
Indeed the coordinates on $I$ of $266P^{-1}$ applied to
$[J]$ and $[16]$ are respectively $(90,-71,23,40,4)$ and
$(-170,75,193,-46,22)$, neither proportional to $\gamma$.
Both remaining cases have multiplicities
$(2,0,0,0,0,2,2,1,0,1)$.

For completeness the dimensions for $W=N_{01},N_{11}$
are
\[
\begin{array}{c|ccc}
 W&\dim\{f\in\End(P_W): fD_W\subseteq D_W\}
            &\dim\End(W)&\dim\ph(W,W)\\\midrule
 N_{01}&2&2&2\\
 N_{11}&4&2&0
\end{array}
\]
For $N_{01}$ the cover is $P_{19}$ and the multiplicities
give an isomorphism. For $N_{11}$ the cover is $P_5$.
On the five vertices the map $A_1$ is invertible, $B_1=0$
and $C,D_1$ are surjective and injective, respectively.
Thus the endomorphisms are given at $5$ by the centraliser
of the nilpotent map $D_1 C$ of rank $1$. All extend to
$N_{11}$ by functoriality of the image of the natural map
from induction to coinduction. The endomorphism ring has
dimension $2$.
The lifts to $P_5$ of a given endomorphism differ by
maps in $\Hom(P_5,D_{N_{11}})$, of dimension $2$. For a map through a projective
the lift can be chosen to kill $D_{N_{11}}$. In particular
it kills $\alpha=amo$, since $B_1=0$. In the basis $1,\alpha,\beta,ajbhp$
the coefficients of $1,\beta$ must therefore vanish, since
$\alpha^2=0$ and $\beta\alpha=3ajbhp$. The other terms act
by zero on the quotient. Thus $\dim\st(W,W)$ is $0,2$,
respectively. Neither value is $1$ as required for the
image of $L$.

This proves $a=0$ when $x_2=0$. The injectivity of the
joint arrow map then gives $V_U,V_R$ supported on $O$,
so $x_3=\dim\Hom(V_U^\vee,V_U)=0$. Left mutation at $O$
makes $N,D,B,U,R$ simple at $133,139,142,161,165$,
respectively, by the universal extension argument above.
These modules and $Y$ remain concentrated in degree $0$.

If $n+t>0$, the vanishings of both extension groups from
$H$ to $O$ hold on eleven vertices by the restriction
argument. Appendix~\ref{app:sevm17} therefore gives all
$24$ pairs in this case. For the rest of the proof
assume $n=t=0$ and $u>0$.
\paragraph{The corner on six vertices when $x_2=0$.}
Use the same changes at dimension $102$ as in the exclusion
of $a=x_3=1$ to omit $N,U,D$ and then $B$ on the side of
$F_4(2){:}2$. On the Monster side write $e$ now for the sum
of the primitive idempotents for the real vertices
$156,163,165,170$ and the new pair $A,C=O[1]$.
The two exact sequences with middle factor $R$ in the
filtration of $G$ stay exact under the two mutations,
since the successive quotients stay in the heart.
Thus $X=Ge=Re$ is the simple at $165$ corresponding to
$16$. As in Appendix~\ref{app:sevm17}, $\dd$ is exact
on the heart after the two mutations. Indeed it interchanges
$A,C$, and each simple at a real vertex is self-dual by
uniqueness of the two universal extensions, using
$\Ext^1(H,O)=\Ext^2(H,O)=0$.

In the projectives at $A,C$ the coefficients of the real
projectives added to $-P_H,-P_O$ are the dimensions of the
first extension spaces from $H$ to the real simples before
mutation. At $133,139,142,161,165$ they are
$0,0,0,u,\delta$, respectively, where $\delta$ is the
multiplicity of $H$ in $R$ before mutation.
This follows by pairing against the five new real simples.
In the original formulae for the projective characters
the same coefficients occur in $P_H,P_O$ after separating
$105-188,106-188$. Indeed the coefficient at $144$ is $0$
by $r_{144}=r_{133}$, the three at $133,139,142$ vanish, and
$x_3=0$ gives the coefficient $u$ at $161$. Evaluation at
$175$ gives $r_{175}-u=\delta$ at $165$.
Thus the remaining projective characters span the space with
the ordered basis in Appendix~\ref{app:sevm17}
for the stable equivalence on six vertices, beginning with
$156+170$ and ending with $-105+188,-106+188$.
The actual column at $163$ is the fourth basis vector plus
$y_3$ times the second. The last two vectors differ from the
two nonreal projectives by the same linear combination of real projective characters on
$156,163,170$.

Consequently the restrictions $S,U_0$ of the projectives
at $133,161$ have representatives $163,175+188$, and $X$
has representative $175$. In particular $S$ is self-dual
with a single real factor $T_{163}$. As in the calculation
on six vertices in Appendix~\ref{app:sevm17}, the two
values of $37q(S,S)$ are $174,26$, with the larger value
for $F_4(2){:}2$. There the endomorphism algebra has
dimension $5$ and the first self-extension group vanishes.
Hence $S$ is a rigid brick.

\par
The restriction $Y_0=Ye$ has representative
\[
      163+170+i(175+188)+jP_{165},\qquad
                         0\le i\le3,\quad 0\le j\le1 .
\]
It has no projective summand, by the argument on six vertices
in Appendix~\ref{app:sevm17}. Indeed the original cover is at
an omitted vertex, the module stays in the heart under both
mutations and Lemma~\ref{ap:lifting:lem:proj} applies
at each restriction. The scaled
pairings with $S$ for $F_4(2){:}2$ and the Monster are $57$ and
$20-8i$. Their difference is a multiple of $37$, so $i=0$.
The scaled pairings with $X$ are $-8$ and $-8+37j$.
On neither side is there a nonzero map from the corresponding simple module through
projectives, hence $j=0$. This gives
\[
 \begin{array}{c|rrrr}
         &X&S&U_0&Y_0\\\hline
 \text{representative}&175&163&175+188&163+170 .
 \end{array}                                                    \tag{1}
\]

\paragraph{When $x_2=1$.}
Now $s=u=1$ since $su=x_2$. By the calculation for
$x_2=1$ in \S\ref{sev:second}, $a=1$, $V_U=A/O$ and
$x_3=0$. In particular before mutation
$\Ext^1(H,U)=\Ext^1(U,O)=0$.

\paragraph{Omitting $B$ before mutation.}
Before restriction the layers of $U$ are
$H/(B+T_{161})/O$. Indeed $H,O$ each occur once, and
restriction to the real vertices gives the semisimple
quotient $T_U$ on those vertices since the first mutation
leaves their projectives unchanged. Write
$K=\ker(U\to H)$. The two components of the extension of
$B+T_{161}$ by $O$ defining $K$ are nonzero since its socle
is simple. The component from $B$ stays nonzero on pullback
along $K\to B$, since the kernel of pullback from
$B+T_{161}$ is the line spanned by the extension class defining $K$.
The boundary $\Ext^1(K,O)\to\Ext^2(H,O)$ is injective by
$\Ext^1(U,O)=0$. Its value on this pullback is the Yoneda product
through $B$, by naturality. Thus the product
\[
 \Ext^1(H,B)\otimes\Ext^1(B,O)\longrightarrow\Ext^2(H,O)
\]
is bijective since the dimensions of the three extension
spaces are $1$.

Let $E$ be the nonsplit extension of $H$ by $B$, and $f$
the sum of the primitive idempotents other than that at $B$.
Then $\Hom(E,B)=\Ext^1(E,B)=0$ since $\Ext^1(B,B)=0$
and the extension spans $\Ext^1(H,B)$. Thus the first two
projectives in a minimal resolution of $E$ omit the cover
of $B$. For the cover and its kernel, restriction induces
isomorphisms on the spaces of homomorphisms to $O$. Indeed
both modules are generated at $f$, so induction of the
restriction maps onto each with kernel supported at $B$,
which has no nonzero map to $O$.
Since $Ef=H$ on the nine vertices, it follows that
\[
               \Ext^1_f(H,O)\simeq\Ext^1(E,O)=0
\]
by the nonzero product above. Use the subscript $f$
for extension spaces on the nine vertices.

For this restriction $B$ corresponds to $10$ in the
algebra of dimension $127$. Use the presentation of
Appendix~\ref{app:sevm17}. Omit $10$ by taking the
subalgebra on paths with both ends different
from $10$. Its dimension is $96$ and its Cartan matrix has
determinant $260$ over $\mathbb{Z}$ and rank $9$ over $k$.
On the diagonal the matrix of commutators has $242$ rows
and $30$ columns, of rank $16$. All fourteen ordinary
characters still occur
on the Monster side, since the projective at $133$ contains
both $142,144$. Thus the centre argument of
Appendix~\ref{app:sevm17} again excludes loops at $H,O$.

Neither the head nor the socle of $U,R,Y$ contains $B$.
For $U,R$ this follows from the Hom calculations above.
For $Y$ use the comparison at dimension $102$. On the
side of $F_4(2){:}2$ the space of homomorphisms from the
image of $B$ to that of $Y$ has dimension $4$, and
$266q$ is $1002$, compared with $-62$ on the Monster
side. Thus $\dim\Hom(B,Y)=4-(1002+62)/266=0$. Use
self-duality in the other direction. These three modules
are therefore the images of the natural maps from induction
to coinduction on their restrictions. In particular
restriction preserves the spaces of homomorphisms between
them, as well as $\Hom(H,Y)=\Hom(Y,O)=0$.
In the rest of this paragraph suppress $f$ on the modules.

Now $U$ has layers $H/T_{161}/O$ and $R$ has only the real
factor $T_{165}$, with multiplicity $1$. Their images are
$21,13$ as before, that of $D$ is $23$, and $\Omega N$
corresponds to $16$ on the nine vertices. For the latter
calculation restrict the sequence for the image of $N$
with cover $P_{16}$ and kernel $10/16$. Taking first
extensions from $21$ to the images of $N,D,U,R$ gives
dimensions $0,0,0,1$, respectively, and $13$ has no loop.
For the first dimension use
$\st(\Omega^2 21,16)$. The map $P_5\oplus P_{13}\to
\operatorname{rad}P_{21}$ given by the arrows $p,q$
is a projective cover. At $16$ its source and target have
dimensions $4,2$. Multiplying the kernels at all vertices
by nonconstant basis paths to $16$ gives rank $2$, so the
kernel has no quotient $16$. The other three dimensions
are arrow counts, with paths through $10$ included before
reducing modulo the radical squared.

\paragraph{The second extension on nine vertices.}
The sequence from $\Omega G/D$ used above restricts
after pullback to $U$ to a nonsplit extension of $U$ by $R$
on nine vertices, since the action from $161$ to $165$
survives. As before this follows from the valuation sums
for $P_{139},P_{165},P_{161}$ and the class identity
for $P_D$. It does not require $R$ simple.
Hence if $R$ is simple the argument with extensions along $U\to H$
again gives $\Ext^1_f(H,R)=0$. The same argument with the
first extension dimensions above gives
$\Ext^1_f(H,N)=\Ext^1_f(H,D)=0$.

Suppose $a'=\dim\Ext^2_f(H,O)>0$. Right mutation at $H$
on these nine vertices gives the quiver with $a'$ arrows
on $A,O$. Define $V_X,T_X$ in this heart as before.
Here $V_N=V_D=0$ and $V_R=0$ if $R$ is simple.
Both $U,R$ are rigid bricks with a single real factor, so
$\Hom(V_X^\vee,V_X)=0$ for $X=U,R$. For nonsimple $X$
the joint arrow map is injective by the transpose argument.
For any subrepresentation of dimensions $(c,j)$, it now follows that
$2cj-a'j^2\le0$.

If $a'\ge2$, the argument above with the matrix pencil
or the incidence variety gives an infinite family of
bricks $L$ of dimension vector $(p,p)$ with
$\Hom(L,L')=0$ for distinct modules of the family and
\[
          \Hom(L,V_X)=\Hom(L^\vee,V_X)=0
                         \qquad(X=N,D,U,R).
\]
If $a'=1$, injectivity and the vanishing of
$\Hom(V_X^\vee,V_X)$ force support on $O$ for each $V_X$,
and it suffices to take the single brick $L=A/O$ with the same
vanishings. In both cases $\Hom(X,L)=\Ext^1(X,L)=0$.
In the latter case take $p=1$. Each $L$ is nonprojective
since its head and socle have disjoint supports. Write $Z$
for the corresponding module without projective summands
on nine vertices. For $X=D,U,R$ the vanishing of $\Hom(L,X)$
and $\Hom(X,L)$ excludes the corresponding simples from
its head and socle. Also $\Hom(L,\Omega N)=0$ by inclusion
in the projective cover at $133$, and $\Ext^1(N,L)=0$.
These exclude $16$ from both ends. In the old coordinates
$[L]=p(O-H)$, so $q(L,X)=0$ for $X=D,U,R,N$. The cover
at $133$ pairs to zero with $L$ as well. Applying $F$ to
maps from $L$ to $D,U,R,\Omega N$ now gives zero entries
at $23,21,13,16$ in the inverse Cartan matrix times $[Z]$.

The cone of $N\to Y$ again gives the action of $u_5$.
Indeed after omitting $10$ the space of homomorphisms from
the image of $N$ to that of $Y$ has dimension $4$, and
the space of stable homomorphisms has dimension $1$.
Take a map outside the subspace of maps through projectives.
Its cone, computed by adjoining the injective hull as before
and removing projectives, is isomorphic to the restriction
of $T$. The space of maps to this restriction has a basis
with total ranks $1,6$, the latter giving the isomorphism
since both modules have length $6$. The restricted cover and
envelope at $5$ give the same composite, with
$2[T]=[P_5]-[13]-[16]$ on the nine vertices. Since
$Y$ stays a module and $q(L,Y-N)=0$ by $\dd$,
the same rank calculation gives $\rk(u_5\mid Z_5)=[Z:5]/2$.

Take the image of the natural map from induction to
coinduction of $Z$ on the ten vertices. It is indecomposable,
has no $10$ at
either end and has no projective summand since a projective
at another vertex restricts to a projective. Neither end
contains $13,16,21,23$, as such a map involving a simple
would be detected on restriction. The rank at $5$ is
unchanged. Multiplying the Cartan matrix on nine vertices
on the left by the row for $2x_{19}-x_5-2x_{21}+4x_{13}$
gives entries $7,1,6$ at $13,16,23$ and zero elsewhere.
Thus this expression vanishes and the twenty
possibilities of Appendix~\ref{app:sevm17} apply. This is
impossible for $a'\ge2$, since restriction recovers $Z$.

For $a'=1$ delete entry $10$ in each of the twenty vectors
$[W]$ above and multiply by $260$ times the inverse of the
principal submatrix of $P$ omitting $10$. The entries
at $13,16,21,23$ vanish only for $N_{01},N_{11}$. Both
have zero space at $10$, so their full endomorphism rings
are unchanged by restriction. The first is $P_{19}$ and
remains projective. For the second
a map through a projective after restriction would lift
to such a map before restriction by the two adjunctions.
Hence the endomorphism ring in the stable category still
has dimension $2$. This again contradicts $\dim\st(Z,Z)=1$.
This proves $a'=0$.

\paragraph{The comparison after omitting $B$.}
Thus on nine vertices the two successive mutations at $H,O$
make $N,D,U,R$ simple by the same universal extensions
as for $x_2=0$. They leave $Y$ a module. The multiplicities
of $H$ in the four extensions are now $0,0,1,\delta$.
The argument giving the six projective characters and the
representatives in (1) is unchanged, since the coefficient
of $P_{142}$ in the two nonreal columns after separating
$105-188,106-188$ was $t=0$.

The comparison for $F_4(2){:}2$ also holds on omitting
$B$ first. Start at dimension $102$ and make the right
mutation at $10$. Let $I'=\{12,21,23\}$ and
$J'=\{11,13,16\}$. The images of $N,U,D$ are the simples
in $I'$ and the image of $B$ has layers
\[
    (16+19+24)/(5^2+11+16+23)/(10+12+13+19+24^2)/(5+16).
\]
Lift the shift and mutation on the complement of $I'$ as
in Appendix~\ref{app:lifting}. Explicitly the dimensions
are as follows.
\[
\begin{array}{l|rr}
 &\text{algebra}&\text{corner}\\\midrule
 {[1]}\text{ followed by left mutation at } I'&129&57\\
 \text{right mutation at } I'\cup J'&132&54\\
 \text{left mutation at } I'&127&54
\end{array}
\]
The shift is cancelled at $I'$ by the first mutation. The
last two mutations have opposite shifts there, while the
approximations at $J'$ in the right mutation use only
the complement of $I'\cup J'$. Thus on the corner these
three steps give $[1]$ and right mutation at $J'$.
The images of $N,U,D,B$ are now $12,21,23,13$. Use this
second algebra of dimension $127$ with $B$ corresponding
to $13$. For $x_2=1$ omit the pair $B,13$ before changing the
heart on the Monster side. The algebra for $F_4(2){:}2$ then has
dimension $99$ and Cartan determinant $260$.
After the two mutations on the Monster side, omit
$N,U,D$. Take the three covers at $12,21,23$ on the
nine vertices immediately before this omission. The result on the side of $F_4(2){:}2$ is the
same corner of dimension $36$ as before, since omission
of the four vertices amounts to multiplication by the
same idempotent in either order. The restrictions of their
projective covers correspond by Appendix~\ref{app:sevbchain}.
In particular for $S,U_0,D_0=P_{139}e,G e,Y_0$ the radical
layers on this side, from the head, are
\[
\begin{array}{c|l}
 S &(10+11+19+24)/(5^2+10+16)/(19+24^2)/5\\
 U_0 &(5+16)/(19+24)/(5+16)/24\\
 D_0 &16/16\\
 G e &16\\
 Y_0 &5/(19+24)/5 .
\end{array}
\]
These are also obtained for $x_2=0$. Thus the pairings
with $S$ and $X$ used to determine $i,j$ in (1) are the
same. The calculation does not require the image of the restricted cover
of $B$ under either of the two mutations.

\par
\paragraph{The final six pairs in both cases.}
In either case omit $X$ and its image $16$. Take five
syzygies on the side of $F_4(2){:}2$. Write $N_0$ for the
restricted cover of $X$ and keep the notation $S,U_0,Y_0$
after restriction. The representatives and images are
\[
\begin{array}{c|c|l}
 &\text{representative}&\text{layers for }F_4(2){:}2\\\midrule
 S&163&5\\
 U_0&188&11\\
 N_0&187+188&(10+11+24)/(5+10+11)/24\\
 Y_0&163+170&5/(19+24)/5 .
\end{array}
\]
Here both $165$ and $175$ vanish on the five remaining
columns, so $P_{165}$ restricts to the class represented
by $187+188$.
The Cartan matrix for $F_4(2){:}2$ in increasing vertex
order is
\[
 \begin{pmatrix}
 4&0&0&2&2\\0&2&1&0&1\\0&1&2&0&0\\
 2&0&0&2&1\\2&1&0&1&3
 \end{pmatrix}.
\]

\paragraph{When $S$ is simple.}
Omit $S=T_{163}$ and $5$. Then $Y_0$ restricts to a module
with representative $170$ and image $19\oplus24$.
In the basis
\[
          156+170,\quad170+187+188,\quad-105+188,\quad-106+188
\]
the scalar products of this representative with the four
basis vectors are $(1,1,0,0)$.
On the two sides $11q(Y_0,Y_0)=7$ and $11q(U_0,Y_0)=1$,
so $\dim\End(Y_0)=2$ and $\Hom(U_0,Y_0)=0$.
The restriction has no projective summand, by lifting a
splitting as before. Hence $Y_0=Y_{19}\oplus Y_{24}$
with the indicated images.
Duality cannot interchange the two summands, since the
self-dual simple at $156$ occurs once. Write the values of
$Y_{19}$ on the four basis vectors as $(r,s,h,h)$ with $0\le r,s\le1$.
Since $\Hom(U_0,Y_{19})=\Hom(11,19)=0$, the pairing with
$U_0$ gives
\[
                    -r+2s+6h=-1 .
\]
Here the two rows for the pairing are $(-1,2,3,3)$ on
the Monster side and $(-5,8,-1,2)$ for $F_4(2){:}2$.
Hence $r=1$, $s=h=0$. The representatives of
$Y_{19},Y_{24},U_0$ are therefore $156,187,188$.
This is the calculation on four vertices with $\eta=1$ in
Appendix~\ref{app:sevm17}. It uses just these three
self-dual modules, the indicated simple images and the
four projective characters. Thus the first two modules
are simple, and the two nonreal simples have images
$10/11$ and $11/10$. Omitting $19,24$ and taking a
cosyzygy gives the last two simple images.

\paragraph{When $S$ is nonsimple.}
The restriction of $S$ has the same composition factors
since it omits $X$. Let $J_S$ be the submodule generated
at $163$. Applying the formula for $\dim\Hom-q$ with
source $S$ and targets $S,U_0,N_0$ gives dimensions
$1,0,0$ for the three spaces of homomorphisms. All three
first extension groups vanish. Indeed on the other side the
images are as in the table above and $16q$ with source
$5$ gives $11,-2,3$, the same values as on the Monster
side. Read the dimensions of the spaces of homomorphisms
from the socles and compute first extensions using maps out
of $\operatorname{rad}P_5$ modulo maps extending to $P_5$.
Hence the sole real factor of $S$ cannot be in its head
or socle, by duality and indecomposability.
For any indecomposable summand $Q$ of $S/J_S$,
\[
 \Hom(Q,S)=\Hom(Q,U_0)=\Hom(Q,N_0)=\Ext^1(Q,S)=0 .
\]
Indeed $\Hom(J_S,S)$ is spanned by the inclusion since its
generating coordinate is one-dimensional. Now apply the
long exact sequence. The projection onto $Q$ is nonzero
stably, by composition with a simple quotient.

Let $Z$ be the module without projective summands corresponding
to $Q$ on the side of $F_4(2){:}2$. It is indecomposable.
Write $(v,h,j,g,f)$ for its multiplicities in increasing
order $5,10,11,19,24$. Set $z=\ell(Q)$. The module $Z$
contains $5$ in its socle since $\st(S,Q)\ne0$. It has neither $5$ nor $11$ in its head since
$\Hom(Q,S)=\Hom(Q,U_0)=0$, and $\Ext^1(Z,5)=0$ since
$\Ext^1(Q,S)=0$. Use right actions with paths from left to right.
The arrows are
\[
 5\xrightarrow a19\xrightarrow b5,\quad
 5\xrightarrow c24\xrightarrow d5,\quad
 24\xrightarrow e10\xrightarrow r24,\quad
 10\xrightarrow p11\xrightarrow q10 .
\]
With suitable choices of these arrows the relations are
\[
 \begin{gathered}
 ce=rd=qr=ba=ep=rer=ere=abcda=0,\quad pq=2re,\\
 cdc=abc,\quad dcd=dab,\quad cdab=abcd,\quad dabc=3er .
 \end{gathered}
\]
Indeed these equalities follow by multiplication in the
corner on the five vertices. Replacing left sides by
right sides decreases length or lexicographic order for
$a<b<c<d<e<r<p<q$. The paths with no such subpath,
including the trivial paths, number $8,4,3,5,7$ at the
five initial vertices, as required by the Cartan matrix.
Reducing products modulo the socle, which kills $Z$, gives
\[
 \begin{gathered}
 dab=dcd,\qquad abc=cdc,\qquad ba=bcda=bcdc=0,\\
 dabc=dcdc=abcd=cdab=cdcd=0,\\
 er=re=pq=qp=rd=ce=qr=ep=0 .
 \end{gathered}
\]
Thus $V=Z_5=\im b+\im d$, and $p$ is onto, so $q=0$
as an arrow. Write $\epsilon=h-j$ and
$\rk e=\epsilon-\delta$ where $\delta\ge0$ by $ep=0$.

Here are the rows for $16q$ on the side of $F_4(2){:}2$.
The last column is $16q(Q,-)/z$ on the Monster side,
obtained by projection onto the five remaining columns.
\[
\begin{array}{c|rrrrr|r}
 &5&10&11&19&24&\\\midrule
 S&11&4&-2&-8&-6&2\\
 U_0&-2&-8&12&0&4&4\\
 N_0&3&4&14&-8&10&2\\
 Y_0&8&0&0&0&0&0
\end{array}
\]
Indeed the two new nonreal simples have representatives
$-105,-106$ and give the same last column by self-duality
of the targets. Comparing $F$ in the first two
rows gives $3v=2(g+f-\epsilon)$, since every homomorphism
to either simple image which factors through a projective
vanishes.
Hence $v=2l$ and $k_0=v-g=f-\epsilon-l$ are integers.
Subtract the row for $S$ from that for $N_0$. The
dimension of the space of maps through projectives from
$Z$ to the image of $N_0$ is $j+f-l=h+k_0$.

For this last image take the composite of its projective
cover and its embedding in its injective hull. With the
summands in the order $10,11,24$ the matrix of paths is
\[
               \begin{pmatrix}
                   0&p&r\\3q&0&0\\e&0&3dc
                 \end{pmatrix}
\]
up to the choice of generators. Indeed, lifting a basis of
the head at $10,11,24$ to $x_{10},x_{11},x_{24}$ in this
module gives products $x_{10}p,x_{10}r,x_{11}q,x_{24}e,x_{24}d,x_{24}dc$ which
are nonzero. The two products ending at $10$ span one line,
as do the two ending at $24$. Rescale $x_{10},x_{11}$ so that
$x_{24}dc=2x_{10}r$ and $x_{11}q=2x_{24}e$. The columns of
the matrix satisfy these same relations since $dcdc=3er$
and $pq=2re$. They and their products span a module of
length $7$ containing the socles of the three projectives.
This gives the cover and envelope. On applying $\Hom(-,Z)$
the matrix acts on the right. Its rank is the
dimension of the space of maps through projectives. The
outputs at $11,10$ have total rank $j+\epsilon-\delta
=h-\delta$. On their joint kernel the output at $24$ has
image $(\ker p)r+(\ker e)dc$. The first term has dimension
at most $\delta$, since $r$ kills $\im e\subseteq\ker p$.
It follows that
\[
                      \rk(dc|_{\ker e})\ge k_0 .
\]

For a lift $y$ of a basis vector of the head of the image
of $Y_0$, $ycd=3yab\ne0$. Thus the analogous
composite is $2ab+cd$ up to a scalar. Indeed this element
generates a module of length $4$ in $P_5$ with the same
relation, since $(2ab+cd)ab=abcd$ and $(2ab+cd)cd=3abcd$.
The last row therefore gives $\rk(2ab+cd)=l+\dim\ph(Q,Y_0)\ge l$. Its
square acts as zero on $Z$, so equality holds. Its image is $\im cd$.
Indeed it agrees with $cd$ on $\im b$ and with $3cd$ on
$\im d$, and these spaces span $V$. Also $cdc$ kills $V$
since $bcdc=dcdc=0$. Thus $\im cd\subseteq\ker c$ and
$l=\rk cd\le\rk c\le v-l=l$. It follows that
$\ker c=\im cd$ and $d$ is injective on $\im c$.

Now $cda$ kills $V$ by $bcda=0$ and $dcda=daba=0$.
Hence $ydc=0$ implies $yda=0$ since $yd\in\ker c$.
Together with $dab=dcd$ and injectivity of $d$ on $\im c$
this gives
\[
                  \rk a=\rk da=\rk dab=\rk dc\ge k_0 .
\]
Thus $b$ is injective on $\im a$. But $\ker b\subseteq\im a$
since otherwise a simple $19$ splits off. Hence $b$ is
injective, and $ba=0$ gives $\rk a\le v-g=k_0$. This
proves $\rk a=k_0$, $\im b=\ker a$ and
$\im bcd\subseteq\im b$.

\paragraph{Restriction to three vertices.}
Let $\Lambda$ be the algebra on five vertices and $E$
the sum of the idempotents at $10,19,24$. Multiplication
\[
               ZE\otimes_{E\Lambda E} E\Lambda\to Z
\]
is an isomorphism at $5$. Indeed the projective cover is
generated on $E$, and the cover of its kernel omits $5$
by $\Ext^1(Z,5)=0$. The possible summand $P_{11}$ is
zero at $5$, as is its induction after restriction. In
fact $P_{11}E$ is supported on $10$ alone whereas
$E\Lambda e_5$ is generated on the left at $19,24$.
Apply right exactness to the resulting presentation.

The left module $E\Lambda e_5$ has generators $b,d$ with
relations generated by $(da,-dc)$ and $(0,r)$. Indeed the
path products give $dab=dcd$ and $rd=0$. The domain of
the surjection onto $E\Lambda e_5$ has dimension $8$ and
the target dimension $4$. The
two relations and the products of the first on the left
by $bc,dc$ are independent, the latter products being
$(bcda,0)$ and $(0,-3er)$. Consequently $d$
induces an isomorphism
\[
            Z_{24}/(\im dc+\im r)\simeq V/\im b .
\]
The quotient has dimension $k_0$, and $\im bc\subseteq
\im dc+\im r$ by $\im bcd\subseteq\im b$. The map $dc$
kills $\im dc+\im r$, which lies in $\ker e$. Since
$dc$ on $\ker e$ has rank at least $k_0$, $e=0$
as an arrow and $\rk dc=k_0$. Furthermore $\rk dcd=k_0$
and $d$ kills $\im r$, so $\im dc$ and $\im r$ are
disjoint and $\dim\im r=f-2k_0=l+\epsilon-k_0$.

The corner has generators $e,r,bc,da,dc$ besides the
idempotents. Let $D=\im dc$, $R=\im r$. A complement
of $D\oplus R$ at $24$ maps isomorphically onto $D$
and $\im a$ under $dc,da$, respectively. Both maps
kill $D\oplus R$. The map $bc$ into $D\oplus R$ kills
$\im a$ by $abc=cdc$ on $V$. Every decomposition on
$E$ in which $\ker p$ is the sum of its intersections
with the summands extends to $Z$. At $5$ use the preceding
tensor product description. Multiplication gives the maps
for all incoming and outgoing arrows.
At $11$ use the quotient by $\ker p$, since $p$ is
onto and $q=0$.

A basis of $Z_{10}$ adapted to both $\ker p,\ker r$
splits off any line in $\ker r$. Its extension would
omit $5$, impossible since $Z$ is indecomposable with
a submodule $5$. Thus $r$ is injective. A complement
of $\im a$ in $\ker bc$ likewise splits off at $19$.
It cannot exhaust the restriction, since $f=h=j=0$
would give $k_0=-l$, hence $v=0$. Thus $bc$ embeds the
quotient $Z_{19}/\im a$, of dimension $2(l-k_0)$.

Write $R_0=(\ker p)r$ and $J_0=\im bc\subseteq D\oplus R$.
A decomposition of $D,R$ inducing decompositions of $R_0,J_0$ gives a
decomposition on the three vertices. Use the isomorphisms
by $dc,da$ on the complement at $24$, by $bc$ on a
complement of $\im a$, and by $r$ on $Z_{10}$.
First split off the lines of a basis of $J_0\cap D$,
using projections in $D$ onto these lines and zero on $R$.
The remaining subspace is the graph of a linear map $F_0:L\to D$
for $L\subseteq R$. Choose a basis of $L$ adapted to
$\ker F_0$ and $L\cap R_0$, extend to a basis of $R$ adapted to
$R_0$, and extend the nonzero images to a basis of $D$.
Thus each summand in this decomposition has dimension
at most $1$ on $J_0$. Indecomposability gives
$2(l-k_0)\le1$, hence $l=k_0$.

Now $J_0=0$, so any line in a basis of $R$ adapted to
$R_0$ would split off without meeting $5$. Thus $h=j=0$.
A basis of the complement at $24$ splits the remaining
representation into $k_0$ summands, whence $k_0=1$.
It follows that $[Z]=(2,0,0,1,2)$. It is generated by
one vector at $24$, so it is the quotient of $P_{24}$
by the submodule generated at $10$, since this quotient
has the same multiplicities. This is also $\Omega^5 11$.
Indeed the first eight syzygies of $11$ have layers
\[
\begin{gathered}
 10/11,\quad24/10,\quad 5/(19+24)/5/24,\quad5/19/5,\\
 24/5/(19+24)/5,\quad10/24,\quad11/10,\quad11 .
\end{gathered}
\]
The row for $U_0$ gives $4z=4$. Thus $Q$ is simple. All
such summands are isomorphic since they correspond to the
same $Z$. There is just one, since $\dim\st(5,Z)=1$ and
no nonzero map from $S$ to a simple factors through a
projective. Hence $Q$ is the head of $S$. At this stage
$Q$ corresponds to $\Omega^5 11$ and $U_0$ to $11$, so
$Q\simeq\Omega^5 U_0$ in the stable category on the Monster
side. By self-duality of $U_0$ the socle $Q^*$ corresponds
to $\Omega^{-5}11$. Undoing the five syzygies gives the
images $11$ and $\Omega^{-10}11=10/24$ for the head and
socle, respectively.

Omit the head and its image $11$ before the five syzygies.
Take one syzygy on the four remaining vertices for
$F_4(2){:}2$. The images of the socle of $S$, of $S$ itself
and of $U_0$ are now
\[
                 10,\qquad24/(5+10)/(19+24),\qquad5/19/5 .
\]
Omit the first pair and apply $\Omega^{-2}$ on that side.
This gives $5,24$. The restrictions have classes
$T_{163},T_{170}+y_3T_{163}$. By the calculation on three
vertices for nonsimple $S$ in Appendix~\ref{app:sevm17},
$y_3=0$, giving both pairs and then the last pair at
$156,19$.

\paragraph{Lifting the equivalence.}
Apply Appendix~\ref{app:lifting} at each restriction,
starting with the smallest algebras. The selected simples
correspond in both directions, and the lifted changes of
heart preserve the pairs already obtained. Thus all the
simples correspond simultaneously in the two final hearts.
The algebras are split symmetric with no semisimple summands.
Remove projective direct summands from the bimodules defining
the stable equivalence and its inverse. Thus
\cite[Proposition~3.3]{ar14127301} gives a Morita
equivalence at this stage. Composing with the preceding standard derived equivalences or their inverses as appropriate gives a standard derived equivalence lifting
the given stable equivalence of Morita type, as in
\cite[Theorem~1.2]{ar14127301}. This argument only concerns
the two blocks in the statement.
\par\endgroup

\clearpage\section{The second block of the Baby Monster}\label{app:endbsec}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\Ext\relax\newcommand\Ext{\operatorname{Ext}}
\let\st\relax\newcommand\st{\underline{\Hom}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\BB\relax\newcommand\BB{\mathbb{B}}
\newtheorem*{Appendbsectheorem}{Theorem}
Work over $k=\overline{\mathbb{F}}_7$. Let $\Phi$ be the stable
equivalence of Morita type $\mathcal{F} YXI$ of Appendix~\ref{app:bm},
from $\BB[2]$ through $\mathbb{M}[2]$, $2.\BB[73]$ and
$\mathrm{Th}[1]$ to the principal block of $F_4(2){:}2$.
For the latter use the basic algebra of dimension $502$
before the first mutation. For $\BB[2]$ use the characters
of the twenty self-dual projective indecomposable modules
in Appendix~\ref{app:sevsign}. Number the ordinary
characters as in CTblLib~\cite{CTblLib}.
Outside the expression $\mathcal{F} YXI$ for the functor, $X$ denotes the simple $b_2^0$ of degree $4371$.
Choose $V$ in the pair $V,V^*$ so that $21$ occurs in $P_V$,
as in Appendix~\ref{app:sevbranch}.

\begin{Appendbsectheorem}
Let $\Phi=\mathcal{F} YXI$ be as above, with the choices of
Lemmas~\ref{seven:large} and~\ref{seven:input}.
Then $\Phi$ lifts to a standard derived equivalence. There
is a heart of finite length in the bounded derived category
of the principal block
for $F_4(2){:}2$ in which all $24$ simples correspond in both
directions to the original simples of $\BB[2]$. Moreover the
projective covers of $V,V^*$ have characters
\[
              P_V=21+\epsilon+134,\qquad
              P_{V^*}=22+\epsilon^*+134,
              \qquad \{\epsilon,\epsilon^*\}=\{45,46\}.
\]
\end{Appendbsectheorem}

\paragraph{From thirteen to nineteen pairs of simple modules.}
Use the notation $J=H/N/O$, $N=T_9$, $M=P_5|_\Lambda$,
$K=\Omega M$ of Appendix~\ref{app:sevsyzygy}. Thus $\Lambda$
is the corner on eleven vertices. Write $W=H$, $W^*=O$
as in Appendix~\ref{app:sevbranch}. For $i=V,W$ the
entries at $106,118,121$ of each of $P_i,P_{i^*}$ are
$b_i,b_i+w_i,w_i$, with $b_V=b_W=0$ by
Appendices~\ref{app:sevsign} and~\ref{app:sevsyzygy}.
The goal is to prove $w_W=w_V=0$, as required in \S\ref{sev:second}.

In this appendix write $L=M_X$ and $D=M_F$ for the restrictions
of $P_X$ and $P_F$. Use a subscript $g$ for the corresponding
modules for $F_4(2){:}2$. Begin with $P_4$ in the algebra of
dimension $507$ at the simultaneous deletion of $1,2,4,6$,
and with $P_{15}$ at the deletion of $15$, respectively.

Indeed the restrictions of the covers correspond by
Proposition~\ref{ap:lifting:prop:cuts} and the adjunction
following it. A previously restricted cover on the Baby
Monster side has no projective summand by
Lemma~\ref{ap:lifting:lem:proj}. By the same adjunction it is possible to
remove projective summands from its image before restricting,
also for simultaneous deletions.

After the first deletion $L_g$ has layers
$19/(5+9+10)/(17+20)/12/19$. The table gives the lengths
before each subsequent deletion. The entry $25$ is the length
of $P_{15}$ itself. The other entries refer to representatives
without projective summands.
\[
\begin{array}{c|rrrrrrrrr}
 \text{vertex}&7&8&9&3&15&13&14&19&5\\\midrule
 L_g&14&20&187&178&135&133&96&150&164\\
 D_g&&&&&25&15&83&42&41
\end{array}
\]
At $14$, first undo the extra syzygy used in
Appendix~\ref{app:sevsign}. Indeed $D_g$ of length $83$
has a quotient at $14$, so its projective cover need not
remain projective on restriction. In the notation of
that appendix use
\[
    L(16,17,18),\qquad R(16,17,18,24),\qquad L(14,16,17,23).
\]
In the last operation $L(14,16,17,23)$ the left mutation
is followed by $\Omega^{-1}$. Thus in addition to the three operations above, apply $\Omega^{-2}$ in place of
$\Omega^{-3}$. Within this corner the induced equivalences
of stable categories commute with $\Omega$. Starting
with lengths $127,15$ after deletion of $13$, apply $\Omega$
to $L_g$ and $\Omega^{-1}$ to $D_g$. The mutations give
successive lengths $271,80,70$ and $26,19,16$, respectively.
Apply $\Omega^{-3},\Omega^{-1}$, respectively, to obtain
$96,83$ as in the table. Restrict at $14$ and take a syzygy
over the smaller algebra, giving length $222$ in both cases.
Use $R(16,17,23),L(16),L(16,19),R(19)$, restrict at $19$,
take a syzygy and restrict at $5$. At the eleven remaining
vertices, in increasing order, the multiplicities are
\[
\begin{array}{c|rrrrrrrrrrr}
 &10&11&12&16&17&18&20&21&22&23&24\\\midrule
 L_g &8&13&15&14&7&14&26&10&15&9&16\\
 D_g &1&1&3&6&2&2&7&3&5&3&4
\end{array}
\]

The spaces of homomorphisms to $D_g$ from $M_g$, its
projective cover and its syzygy have dimensions $4,7,3$,
respectively. From $J_g,D_g$ the corresponding dimensions
are $3,7$. To calculate them take the kernel of
\[
             (f_i)_i\longmapsto
             (f_j A_\alpha-B_\alpha f_i)_{\alpha:i\to j}
\]
in column notation for the source and target maps
$A_\alpha,B_\alpha$. The maps factoring through projectives
form the image of the space of homomorphisms to a projective
cover of the target under composition with the cover map.
Between $L_g,D_g$ in either direction these two dimensions
are $15,14$. Choose a map outside the latter space in each
direction and adjoin their composite through $D_g$ to a
basis of the maps $L_g\to L_g$ through projectives. The
rank goes from $64$ to $65$. Any such choices suffice,
since both spaces of stable homomorphisms have dimension $1$.

Use the invariance of $\dim\Hom-q$ from Appendix~\ref{app:sevm13}.
For the pairs $(J,D),(D,D)$ the values of $192q$ are $44,148$
on the Baby Monster side and $620,1300$ on the other side.
For the former, project the characters $88,121$ onto the span of the
eleven characters in Appendix~\ref{app:sevsyzygy}.
Invariance of $\dim\Hom-q$ gives
\[
 \dim\Hom(J,D)=3-(620-44)/192=0,\qquad
 \dim\End(D)=7-(1300-148)/192=1.
\]
Also $4-7+3=0$ gives $\Ext^1(M_g,D_g)=0$, hence
$\Ext^1(M,D)=0$. Since $M$ has head $N$ and $N$ does not
occur in $D$, the cover sequence gives $\Hom(K,D)=0$.

By the bound from $C_{21}$, $w_W+w_V\le1$.
If either entry is $1$, the self-dual module $D$ has three
distinct factors, $T_7$ and the corresponding pair of dual simples.
A common factor of the head and socle would split off by
multiplicity $1$, contrary to $\dim\End(D)=1$. Thus the head
and socle are the two nonreal simples in some order. For
$w_W=1$ there would be a nonzero map into the socle from $J$ or
$K$, by their heads in Appendix~\ref{app:sevsyzygy}.
For $w_V=1$ the maps $L\to D$ through the socle of $D$ and
$D\to L$ through its head are nonzero and survive stably.
Indeed the quotient and submodule calculations for $L$ below
apply already on eleven vertices. The ordinary constituents
of $P_X$ have indices $2,17,21,22,118,134$ and those of
$P_F$ have indices $77,85,100,121$. Since the two covers
have no common constituent, no nonzero map between their
restrictions factors through a projective, as shown below.
The maps in question would span the two spaces of stable
homomorphisms. Their composite on $L$ would vanish, contrary
to the increase in rank from $64$ to $65$. Thus $w_W=w_V=0$.
Appendix~\ref{app:sevbranch} now gives the six further
pairs at $16,17,24,21,22,11$. The last two of these correspond to the head and socle of $J$, respectively.

\par
\paragraph{The remaining projectives.}
On the Baby Monster side the five simples left are $T_1,T_2,T_{11},V,V^*$.
Use the same notation on the smaller corners.
The three real projectives have characters
\[
  P_1=161+167,\qquad P_2=134+167+176,\qquad
  P_{11}=161+166+167+176.
\]
The expression for $P_V$ reduces to
\[
 21+\epsilon+c\,134+a\,161+r\,166+(c+a-1)\,167+(r+c-1)\,176 .
\]
Here $c\ge1$ since $c+w_V>0$ by the argument using
$\Ext^1(X,X)=0$ in Appendix~\ref{app:sevbranch}. The dual character
has the same multiplicities at the real characters.

Continue to write $L$ for the restriction of $P_X$,
and let $M_i$ be the restriction of $P_i$ for an omitted
$T_i$. Of the constituents $2,17,21,22,118,134$ of $P_X$ only
$21,22,134$ meet the remaining projectives on five, four
and three vertices. In particular $134$ still meets $P_2$.

\paragraph{The two quotients of $L$.}
Both $V$ and $V^*$ occur in the head and socle of $L$.
In the full block $21^0=X+V$, $22^0=X+V^*$, and each
of these two characters occurs once in $P_X$. In a split basic
order over the complete discrete valuation ring, project
the lattice of $L$ onto the ordinary component at $21$.
The image lattice has rank $1$ and is supported at $V$.
Reduction thus gives a quotient $V$. Intersection with
this component gives a saturated sublattice of rank $1$
and hence a submodule $V$ on reduction. Use $22$ for $V^*$.

\paragraph{Maps between the reductions of lattices.}
Let $U,D$ be restrictions of projective lattices to the corner.
Suppose that their ordinary characters have no common constituent.
Then all homomorphisms between the reductions that factor
through projectives vanish. Indeed let $A$ be the order over
the coefficient ring obtained by taking the corner. The
symmetrising form given by the coefficient of $1$ restricts to
a symmetrising form on $A$. Thus
$\Hom_A(U,A)$ is naturally isomorphic to the dual of $U$ over the coefficient ring,
compatibly with reduction. Thus any first map of a factorisation
through a free module lifts. The second lifts by freeness.
Their composite vanishes over the fraction field by disjointness
and hence on the lattices. Every projective factorisation can be
taken through a free module, proving the claim in either direction.

On any of these three corners suppose $U$ is another such
restriction, with just one real composition factor, of
multiplicity $1$. Suppose also that the ordinary characters
of $U$ and $L$ have no common constituent.
If $\st(U,L)=\st(L,U)=0$, then $U$ is simple.
Indeed a nonreal factor of the head or socle would
be $V$ or $V^*$ and would give a nonzero map by the
preceding paragraph on $L$. The simple head and
socle are therefore the same, and their composite through
$U$ is nonzero by multiplicity $1$. Thus this simple splits
off. A nonzero complement would have its own head.

\par
\paragraph{Three successive uses of the criterion.}
For each of the next three modules $U$, the calculations
for $F_4(2){:}2$ below give $\st(U,L)=\st(L,U)=0$.
The calculation of the ordinary character at each step uses the vanishing proved at the
preceding steps. Write $S=V+V^*$ in the Grothendieck group.
\[
\begin{array}{cccll}
\toprule
\text{Vertices}&\text{Module}&\text{Character}&\text{Factors}&\text{Consequence}\\\midrule
5&M_9&166&T_{11}+r S&r=0\\
4&M_3&161&T_1+a S&a=0\\
3&M_6&176&T_2+(c-1)S&c=1\\\bottomrule
\end{array}
\]
For instance, $P_9=88+103+106+166$. The first three constituents have
zero restriction on the five vertices. After removal of $T_{11}$,
the constituent $166$ also disappears because $r=0$. Thus $P_3=103+161+166$
leaves only $161$. Similarly $P_6=106+118+166+176$ leaves only
$176$ at the third application. This proves the asserted character formula.

\paragraph{Corresponding modules in the corners.}
Follow $L_g$ from the eleven vertices and at the deletions
of $16,17,24,21$ restrict the corresponding projective covers
for $M_7,M_6,M_9,M_3$, respectively. Use the unshifted right
and left mutations $\rho,\lambda$ at the indicated sets, as in
Appendix~\ref{app:sevbranch}. Before deleting $16$ apply
$\rho(16,20,23)$ and $\lambda(21,22,23,24)$.
After deleting $16$ take $\Omega^{-2}$ on all modules,
including the restriction of $P_{16}$, and then apply
$\lambda(11,12,20,21,22,23,24)$. Delete $17$, apply
$\lambda(20,22)$ and delete $24$, then $21$.
The lengths of $L_g$ immediately before and after the four
deletions are
\[
  (108,96),\quad(56,51),\quad(42,39),\quad(39,37).
\]
Apply $\Omega$ to all five modules, followed by
$\rho(10,12,20,22,23)$ and $\rho(12)$. Omit $11,22$
simultaneously. In the next table $M_g$ corresponds in turn
to $M_9,M_3,M_6$.

\[
\begin{array}{clclcc}
\toprule
\text{Vertices}&F_4(2){:}2&\ell(L_g)&M_g&
\dim\Hom(L_g,M_g)&\dim\Hom(M_g,L_g)\\\midrule
5&10,12,18,20,23&11&18&0&0\\
4&10,12,20,23&9&10&0&0\\
3&12,20,23&8&20/23&1&1\\\bottomrule
\end{array}
\]
On three vertices composition with the projective cover of
the target has rank $1$ on the space of maps into that
cover in each direction. Thus both spaces of stable
homomorphisms vanish in all three cases.

\par
\paragraph{The last two simple modules.}
In the order $12,20,23$ the Cartan matrices before and after
the unshifted left mutation at $23$ are
\[
 \begin{pmatrix}3&1&0\\1&3&2\\0&2&4\end{pmatrix},\qquad
 \begin{pmatrix}3&1&1\\1&3&1\\1&1&3\end{pmatrix}.
\]
The new summand is $[P_{23}\to P_{20}]$ in degrees $-1,0$.
Indeed $\Hom(P_{23},P_{12})=0$. Composing a basis of
$\Hom(P_{23},P_{20})$ with a basis of the radical of
$\End(P_{20})$ gives a space of dimension $1$ in the
Hom space of dimension $2$. Thus the minimal left approximation
uses one copy of $P_{20}$. For $20/23$ the induced map from the space
at $20$ to that at $23$ is onto since every map
$P_{23}\to P_{20}$ factors through the approximation and
$20/23$ is generated at $20$. Thus the image is the simple
$20$. This gives the successive pairs
$(T_{11},18),(T_1,10),(T_2,20)$. The Cartan determinants
for $F_4(2){:}2$ before and after the three deletions are
$48,32,20,8$. On $12,23$ the Cartan matrix is
$\left(\begin{smallmatrix}3&1\\1&3\end{smallmatrix}\right)$.

Use $P_7=118+121+134+176$. The only remaining contribution is
from $134$, with one copy each of $V,V^*$. The successive
images of $M_7$ on five, four and three vertices have layers
\[
  20/(12+23)/18/20,\qquad 20/(12+23)/20,\qquad 20/(12+23)/20 .
\]
After the left mutation the radical layers of the image of $M_7$ are
$(20+23)/(12+20)$. In particular the space at $12$ is
annihilated by the radical. For the action from $23$ to $12$,
every chain map from $P_{12}$ to $[P_{23}\to P_{20}]$
factors through the stalk $P_{20}$, by taking its component
in degree $0$. Both factors are radical maps, so this
action is zero as well. Restriction therefore gives $12\oplus23$.
Hence the restriction for the Baby Monster block cannot be a nonsplit extension. Such
an extension of distinct simples is indecomposable with local
endomorphism ring, and would remain indecomposable stably.
Neither simple is projective, by the character formula.
It follows by the Krull--Schmidt theorem in the stable category that $V,V^*$ correspond to
$12,23$ up to exchange.

\paragraph{The lift.}
By Appendix~\ref{app:lifting} the correspondence of the
deleted simples in both directions is preserved when lifting
each subsequent derived equivalence of corners. At the final
stage all simples correspond to simples in the stable category.
Removing projective summands from the two bimodules
gives a Morita equivalence by
\cite[Proposition~3.3]{ar14127301}. Composing with the standard
derived equivalences used to change the heart gives the
asserted lift of the specified stable equivalence.

Let $b$ be the second block of $\BB$, $P$ its defect group
and $N=\Norm_{\BB}(P)$. By Appendix~\ref{app:ascent},
$\Cent_{\BB}(P)=P\times V_0$, where $V_0$ is a Klein four
subgroup normal in $N$. Moreover $\Br_P(b)=e_\lambda$,
the idempotent of $kV_0$ associated with a nontrivial
linear character $\lambda$ of $V_0$. The idempotent is
$N$-invariant, so $\lambda$ is also invariant.
Take the extension $\widehat\lambda$ to $N$ from
Appendix~\ref{app:inclusion}. Indeed the character there
of $D_{16}$ taking $r,d$ to $-1$ is trivial on $r^4$,
so its composite with the projection of the normaliser in
the double cover descends to $N$. The inverse of the
isomorphism in the proof of Lemma~\ref{seven:large} is then
\[
 k[N/V_0]\simeq kNe_\lambda,\qquad
 nV_0\longmapsto\widehat\lambda(n)^{-1}n e_\lambda .
\]
By
Appendix~\ref{app:inclusion} and the proof of Lemma~\ref{seven:large},
$N/V_0\simeq P{:}E\simeq \Norm_{F_4(2){:}2}(P)$, where
$E$ acts faithfully on $P$. Hence $k[N/V_0]$ has just
one block by Appendix~\ref{app:stable}. Since the Brauer
map for $N$ fixes $e_\lambda$, the Brauer correspondent
of $b$ is $b'=e_\lambda$. Compose the lift of $\Phi$ with
the equivalence of Appendix~\ref{app:torus} and the above
isomorphism to obtain a standard derived equivalence
between $k\BB b$ and $kNb'$.

Suppose $\BB\trianglelefteq A$ with index prime to $7$.
By \cite[Theorem~1.1 and Table~1, entry $F_2$]{Lyons} and
$\Zent(\BB)=1$, $A=\BB\times C$ with $C=\Cent_A(\BB)$.
Thus $\Norm_A(P)=N\times C$. As at the end of the proof of
Proposition~\ref{bf:main}, tensor the two-sided tilting
complex and its inverse with the regular bimodule $kC$,
graded by $C$. For $c\in C$, left multiplication by $bc$
on the identity component agrees with right multiplication
by $b'c$. These elements give corresponding bases of the
centralisers modulo the graded Jacobson radical, and
$\Br_P(bc)=b'c$. This proves~\eqref{eq:brauercompat}.
\hfill$\square$
\par\endgroup

\clearpage\section{\texorpdfstring{The first fourteen simple modules of block $73$ of $2.\mathbb{B}$}{The first fourteen simple modules of block 73 of 2.B}}\label{app:start}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\sh\relax\newcommand{\sh}{\underline{\Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\let\Th\relax\newcommand{\Th}{\mathrm{Th}}
Work over $k=\overline{\mathbb{F}}_7$, write $\OO=W(k)$ and use the CTblLib~\cite{CTblLib}
numbering of ordinary characters. Layers are listed from the
head down. The table gives the first fourteen pairs for
block $73$ of $2.\mathbb{B}$. For $F_4(2){:}2$, start with a basic
algebra of dimension $502$ and by successive mutations and restrictions
reach an algebra of dimension $422$. The dimensions $579,465,308$
are explained at the end of this appendix.
\[
\begin{array}{c|rrrrrrrrrrrr|rr}
2.\mathbb{B}&X&Y_0&U_0&H&S&U&j&Z&l&W&V&T&B&C\\\midrule
F_4(2){:}2&4&6&1&2&5&16&7&18&8&24&9&3&13&14
\end{array}
\]
For block $73$, use only restrictions to corners. Each number in the table
refers to the algebra for $F_4(2){:}2$ at the step when the corresponding
pair is found. In particular $H$ gives the simple at $2$
only after the first mutation, and $Z$ is obtained by restricting
$D_*$ after the deletion of $j$. The pair $V,T$ in $196^0$ is distinct from
the pair $J,O$ on $210,211$.

\paragraph{The choice of the equivalence.}
Write $I,X_{\mathrm{M}},X'_{\mathrm{M}}$ for the functors denoted by
$I,X,X'$ in Appendix~\ref{app:bm}. In particular the two
summands of the restriction bimodule from the Monster are distinguished by
\[
 \begin{array}{c|ccc}
          &m_{10}^0&m_{15}^0&m_{13}^0\\ \midrule
 X_{\mathrm{M}}&185^0&186^0&187^0\\
 X'_{\mathrm{M}}&195^0&D_*&N_*
 \end{array}
\]
where projective summands are omitted. The three arguments of
$X_{\mathrm{M}},X'_{\mathrm{M}}$ are the respective images under $I$ of
$b_2^0,b_4^0,b_{10}^0$ in the second block of the Baby Monster.
Here $b_i,m_i$ denote ordinary characters of the Baby Monster and the Monster,
respectively, and the superscript $0$ denotes restriction to the
$7$-regular elements.

Recall the two extensions of the faithful simple module of
$D_8$ to $D_{16}$ at the defect group $P\simeq C_7\times C_7$ in
Appendix~\ref{app:bm}. In the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/permrep/Hed2G1-p2058B0}{action of $\mathrm{He}{:}2$ on $2058$ points},
take a $2A$ involution $z$ in $\mathrm{He}$ (it fixes $154$ points),
let $L=\Cent_{\mathrm{He}}(z)$ and take $R\in{\mathrm{Syl}}_7(L)$.
The orders of the centraliser and normaliser of $R$ in $\mathrm{He}$
are $1176,3528$, and in $L$ they are $56,168$.
Let $K=\Cent_{\mathrm{He}}(R)'$. Then $K\simeq\mathrm{PSL}_2(7)$,
$\Cent_{\Norm_{\mathrm{He}}(R)}(K)\simeq 7{:}3$ and $K\cap L\simeq D_8$.
Write $D_{16}=\langle r,d\rangle$, $D_8=\langle r^2,d\rangle$
and $t=rd$ as in Appendix~\ref{app:bm}. By the decomposition
of the augmentation module on eight points there and the
calculation in Appendix~\ref{app:inclusion}, the unique linear
constituent sends $r,d$ to $-1$ and interchanges the two
extensions with eigenvalues $\zeta_8^{\pm1}$ and $\zeta_8^{\pm3}$
at $r$. Each occurs once. Since $r$ acts as a cycle of length $8$, the
remaining constituent has eigenvalues $\zeta_8^{\pm2}$.
Take the summand $Y$ of restriction to the Thompson group
followed by projection to its principal block with $Y(187^0)=k$,
as in Appendix~\ref{app:inclusion}, and the functor
$\mathcal{F}=\Phi_{F_4(2){:}2}^{-1}\Phi_{\mathrm{Th}}$ of
Appendix~\ref{app:th}. To check directly that one can choose
the same local map before both inductions, use
the \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/matrep/TD42d3G1-f2r26B0}{ATLAS matrices}
of $K_0={}^3D_4(2){:}3$ on the vector space of dimension $26$ over the field of order $2$.
Under right multiplication by these matrices the orbit of $e_{11}+e_{17}+e_{25}$
has size $819$, and the permutation group on it has order
$634023936$. For $P\in{\mathrm{Syl}}_7(K_0)$ its normaliser has
order $3528$ and has two orbits on lines, of sizes $4,4$.
In the orbit where the centraliser of a generator has order $1176$, take a line
$Q$. The groups $L=\Norm_{K_0}(Q)$ and
$D=L\cap \Norm_{K_0}(P)$ have orders $7056,882$.
These are already the full normaliser of $Q$ and its intersection
with the normaliser of $P$ in $\mathrm{Th}$ and $F_4(2){:}2$.
Indeed the centralisers of generators still have order $1176$,
and the normalisers of $P$ have order $7056$ and act transitively
on the eight lines. Hence the normalisers of $Q$ have order at most
$6\cdot1176$ and their intersections with the normalisers of $P$
have order $7056/8$.
With $D_0=D$ in \S\ref{sev:start}, choose the same equivariant
lift of the differential for both groups. Apply induction and the
adjunction map of~\cite[\S6.2.1, construction before Theorem~6.3]{Rouq01}
as there. This fixes the common differential as well as the local terms.

The functor on block $73$ is
$\mathcal{F} Y$. To compute additional images, use its composite
with $X_{\mathrm{M}} I$. Normalise each composite by removing
projective bimodule summands. The equalities of bimodules in
Appendix~\ref{app:bm} determine these choices before any of the
derived equivalences to be proved.

For the algebra of dimension $502$ let $V_i$ be the simple
module at vertex $i$. By Appendix~\ref{app:th},
\[
\begin{array}{c|ccccccc}
 &185^0&186^0&187^0&(188-187)^0&195^0&(201-188+187)^0&D_*\\ \midrule
 \mathcal{F} Y &V_4&V_6&V_1&V_2/V_3/V_2&V_5&V_{16}&V_7 .
\end{array}
\]
Write $X,Y_0,U_0,H,S,U$ for the first six modules in block $73$
and $M=V_2/V_3/V_2$. As proved in Appendix~\ref{app:th},
those six modules are simple and the table gives
their images under the functor with projective bimodule summands
removed. The calculation with $N_*$ gives $V_{16}$ without assuming
simplicity of the intermediate Thompson module. The last entry gives
the image in the stable category.
Also use the self-dual endotrivial module $t$ with lift of
character $b_{15}$ inflated to $2.\mathbb{B}$. The calculation
with $t\otimes Y_0$ at the end of that appendix gives the
character $194+209$ for the lift of $D_*$.

\paragraph{Images of the modules with vertex $Q$.}
Distinguish $j=(194-186)^0$ from $D_*$. First determine
the images under $X_{\mathrm{M}}I$. Let $\mathcal{L}_a,\mathcal{L}_b,
\mathcal{L}_c,\mathcal{L}_{c'}$ be the four indicated indecomposable summands
of the Baby Monster permutation module on the cosets of $Q$ in
Appendix~\ref{app:sevm9}. Here and below the subscripts refer to
the simple modules for the respective normaliser quotients.
Use $X,Y_0,U_0,H,j,l$ also for the corresponding simple modules
of the Baby Monster and Monster. The first three pairs are given
above. For the next three, the argument below establishes the correspondences on
$7$-regular classes given in the last column.
\[
\begin{array}{c|ccc}
 &\mathbb{B}&\mathbb{M}&2.\mathbb{B}\\\midrule
 H&27-10&37-13&188-187\\
 j&20-4&24-15&194-186\\
 l&42-20+4&49-24+15&198-194+186
\end{array}
\]
The first two columns are given in Appendix~\ref{app:sevm9},
where $j,l$ are denoted by $Z,A$. The first three summands
of the permutation module have layers $X/R/X,Y_0/j/Y_0,U_0/H/U_0$ with
$R=(b_{17}-b_2)^0$ on the Baby Monster side and
$R=(m_{38}-m_{10})^0$ on the Monster side. Their Monster
characters are $m_{10}+m_{38},m_{15}+m_{24},m_{13}+m_{37}$.

Write $L_u$ for the trivial source module of $2.\mathbb{B}$
with vertex $Q$ and Brauer quotient the projective cover of $u$,
by~\cite[Theorem~3.2]{Broue85}.
Here $a,b,c$ are the simple Brauer quotients of $X,Y_0,U_0$,
of dimensions $20,52,128$, respectively. Use two calculations
in Appendix~\ref{app:spinline}. First, the three Monster summands
have images $L_a,L_b,L_c$ under the normalised functor
$X_{\mathrm{M}}$ by the argument there with the head and socle
maps. The same argument applies to $I$. Second, the calculation
of ordinary characters there gives
\[
 L_c=187+188,\qquad L_b=186+194,\qquad
 L_{c'}=194+198,\qquad L_a=185+195+196 .
\]
Primes distinguish the other extensions of the same simple
modules for the centraliser. For these four characters one needs
only to distinguish $L_c$ by its map to $U_0$ and to calculate the
product of $L_c$ with the inflation of $b_2$, before using any
of the three correspondences in the last column.

The reductions therefore give $H$ as the image of the Monster
simple $(m_{37}-m_{13})^0$, the character $(194-186)^0$ for the image of $j$, and
the character $(195+196-185)^0$ for the image of $R$. The image of $j$ is
simple. Indeed the values of $49q$ on $j$ on both sides are $88$,
where $q$ is the inverse Cartan form of \S\ref{sev:start}. Invariance of
$\dim\End-q$ gives endomorphism dimension $1$. The image is
self-dual, with self-dual factors by Appendix~\ref{app:inclusion}.
If it were nonsimple, then a simple quotient and the dual inclusion
would give a nonzero noninvertible endomorphism. The proof of
simplicity of the image of $l$ appears below.

\paragraph{Two images in the principal block of $F_4(2){:}2$.}

After removal of projective summands, $YX_{\mathrm{M}}I$ takes each of
$\mathcal{L}_a,\mathcal{L}_b$ to an indecomposable $7$-permutation
module with vertex $Q$. Indeed the bimodules are $7$-permutation modules
with diagonal vertices, and the images in the stable category are
nonzero and indecomposable. For $\mathcal{F}$ the
argument with the two Scott modules in Appendix~\ref{app:th}
applies whenever the two summands have isomorphic projective Brauer quotients over
$L/Q$, where $L=\Norm_{\mathrm{Th}}(Q)=\Norm_{F_4(2){:}2}(Q)$.
Choose the isomorphism there, restrict it to the stabiliser of
$Q$ in the normaliser of $P$ and conjugate to the other
seven lines. This is independent of the conjugating elements,
since the chosen isomorphism commutes with the stabiliser.
For $L$ extend to conjugates of these lines by $L$.
An element of $L$ taking one of the other lines in $P$ to
another normalises their span with $Q$, namely $P$. Thus
the choices agree on $L\cap \Norm_{J_0}(P)$, where
$J_0=F_4(2){:}2$. The formula for stable homomorphisms in
Appendix~\ref{app:th} gives compatible isomorphisms in the stable
categories of the two normalisers. By adjunction they give an
isomorphism of the two arrows in the local construction in the
stable category. The corresponding trivial source module for
$J_0$ belongs to the principal block by Brauer correspondence at $Q$.
Thus no other block enters this comparison in
Section~\ref{ap:stable:seven}.

Let $V=V_4$ or $V_6$, respectively. The corresponding
summand for $F_4(2){:}2$ is determined by its nonzero stable homomorphism to $V$. In fact
both $V$'s are permutation modules on $Q$, by the exterior and
symmetric square computations in Appendix~\ref{app:th}. Their
Brauer quotients restrict to the simples of dimensions $3,5$
on $\Cent_L(Q)/Q={\mathrm{L}}_2(7)$. To see this, the quotient for $V_5$
has dimension $3$. The value of character $7$ for $F_4(2){:}2$ at the unique
class of order $14$ is $-1$, so an involution of ${\mathrm{L}}_2(7)$
has trace $-1$ on this quotient. Indeed the two eigenspaces
of the commuting involution on the lattice restrict to $Q$
as sums of copies of $\OO$ and $\OO Q$ by the three lattice types
in Appendix~\ref{app:th}. Only trivial summands contribute to the
trace at the product. Hence the quotient cannot have three
trivial factors, and is simple by the degrees. Its exterior square
is the same simple of dimension $3$ and its symmetric square is
the sum of $k$ and the simple of dimension $5$, as follows
from the decomposition of the tensor square of the second
symmetric power of the natural $\mathrm{SL}_2(7)$-module
(the highest weights are $0,2,4$). Taking the Brauer quotient commutes
with the two squares here by the permutation bases.
Indeed $\sh_{kJ_0}(k[J_0/Q],V)$ is $V^Q$ modulo
the norm, that is $V(Q)$. Passing to summands singles
out the module with Brauer quotient $P_{L/Q}(V(Q))$.

For clarity, here is a short character calculation for both
summands. In the tensor product of the Scott module of $J_0$
at $Q$ with $V$, the required summand occurs. Indeed the
tensor product is a summand of a sum of copies of $k[J_0/Q]$
and $kJ_0$, and $P_{L/Q}(k)\otimes V(Q)$ surjects onto $V(Q)$.
The required summand has trace $14$ at a generator of $Q$.
Its Brauer quotient restricts to the projective cover of the
corresponding simple of ${\mathrm{L}}_2(7)$, since the index is $6$
and the simple stays simple. Thus~\eqref{eq:crossedrad} applies.
Both covers have degree $14$ by
the cyclic decomposition matrix. The tensor lattice can be used
to bound its ordinary character, since the restriction of the
lattice of $V$ to $Q$ is a permutation lattice by the same
argument, and trivial source modules lift uniquely as trivial source lattices.

Writing $\psi_i$ for the ordinary characters of $J_0$, take ordinary scalar
products of $(\psi_1+\psi_2+\psi_5)\psi_i$ with the irreducible
characters in the principal block. All nonzero multiplicities are $1$. The following table
gives the indices of the constituents and their values on elements
of order $7$, in the same order.
\[
\begin{array}{c|c|c}
 i&\text{constituents}&\text{values}\\\midrule
 6 &6,7,18,56&3,3,9,-1\\
 9 &5,8,9,15,18&5,5,5,4,9 .
\end{array}
\]
The first summand therefore uses the entire first list. In the
second case $V_6,V_7$ must both occur in the head and socle.
Indeed these are self-dual, differ by the sign,
and have the same Brauer quotient at $Q$. The sign restricts trivially to $L$ since
$L\le K_0$ and $K_0$ has no quotient of order $2$. Each occurs once in
each end by the formula for stable homomorphisms and its dual. Neither can
split off. In the second list only $9,15$ contain $V_6$
and only $8,15$ contain $V_7$, each once. This forces
$8+9+15$, already of trace $14$.

The two decomposition matrices in Appendix~\ref{app:th} give
the same layers in either numbering, namely
\[
 \begin{array}{c|l}
 \mathcal{L}_a&(4+5+9)/(3+19)/(4+5+9)\\
 \mathcal{L}_b&(6+7)/8/(6+7).
 \end{array}
\]
Here $4,5$ occur in both ends by the same sign argument.
The composition factors $3,19,8$ occur once. Their self-duality follows
from the real-valued characters $\psi_5,\psi_{56},\psi_{15}$
and the self-duality of $9$ obtained from $\psi_{18}$. Thus none of $3,19,8$ is
in the head or socle of its self-dual indecomposable summand. Neither $P_4$
nor $P_5$ contains $3$, so $9$ is also in the first head,
and dually in the socle. For the arrow maps, let $J$ be the
radical of the basic algebra of dimension $502$ in
Appendix~\ref{app:bm}. For each of the two sets of vertices
in the table, the only arrows between its vertices are one in
each direction on the edges
\[
 \{4,19\},\ \{5,19\},\ \{9,19\},\ \{9,3\}
 \qquad\text{and}\qquad
 \{6,8\},\ \{7,8\},
\]
respectively. To compute these spaces, use the multiplication
between the chosen idempotents in the crossed product and take
the span of the products through all intermediate vertices. On each indicated edge,
in either direction, the dimensions for $J,J^2$ are $2,1$.
In the other positions they agree. In particular the middle
layers are semisimple. All the indicated maps must be nonzero
by the head and socle, except possibly those between $9$ and
$19$. These vanish together by duality and would disconnect
the module. In $e_9Je_9$ the dimensions for $J,J^2,J^3$ are
$3,3,1$. Adjoining the product along $9\to3\to9$ or
$9\to19\to9$ to $e_9J^3e_9$ gives dimension $2$, and adjoining
both still gives $2$. Thus the arrow $3\to9$ may be chosen
so that the first product is $4$ times the second modulo $J^3$.
Since $J^3$ annihilates both modules, these product
relations hold on them. For each module the nonzero maps from the lines in the
head to the lines in the middle layer and from these to
the lines in the socle form a connected graph. In the
first module its only cycle consists of the two paths from
the head at $9$ to the socle at $9$. Omitting $3\to9$
leaves a tree. For the second module the graph is already
a tree. Rescaling the lines along these trees gives coefficient
$1$ on each of their edges. The relation at $9$ then forces
coefficient $4$ on $3\to9$.

Now use the normalised composite $\mathcal{F} YX_{\mathrm{M}}I$
on the two Baby Monster summands. The argument with head
and socle maps in Appendix~\ref{app:spinline} applies again,
since the quotients at $4,6$ correspond to $X,Y_0$ and the
middle factors are simple. Thus there is no projective summand.
Removing the two end factors gives the images of $R,j$, respectively
\[
 (5+9)/(3+19)/(5+9),\qquad 7/8/7 .
\]
Thus $V_7$ is the image of $D_*$, whereas the image of $j$
has length $3$.

\paragraph{Three projective characters.}
Determine the characters of the covers used here.
Tensoring by the inflated endotrivial
module $t$ preserves the stable category of this block.
Indeed the stable category of each nonsemisimple block is
indecomposable as a triangulated category, since the simple
modules generate it and the $\Ext^1$-quiver of a block is connected. The image
of $X$ determines the summand. By Appendix~\ref{app:th}
the nonprojective parts for $X,Y_0,U_0$ have characters
$195,194+209,188+201$, respectively. In the last case tensoring
with the sign character $t(P)$ interchanges the two extensions $U_0(P),N_*(P)$. Thus
$N_*$ is the unique nonprojective summand of $t\otimes U_0$
by~\cite[Theorem~3.2]{Broue85} and endotriviality.
Write $\chi_i$ for ordinary character $i$ of
$2.\mathbb{B}$. The projection of $\chi_2\chi_{185}$ is $185+186+187$. It splits over $\OO$.
Indeed its reduction is self-dual with distinct self-dual
simple factors and so is semisimple. For each of the three constituents
take generators of the lattices of homomorphisms from and to a lattice affording the constituent, as
in Appendix~\ref{app:th}. They reduce to nonzero homomorphisms by
saturation, and their composite on this lattice is a unit by
multiplicity $1$.
Tensor the splitting with $t$. In the other order, the projection
of $t\otimes X$ is $S$ with lift $195$. At this step the terms
outside the block are projective since $t$ is endotrivial.
In the first order they can only contribute projectives to the
final projection, since $t$ preserves the stable category of
block $73$. Thus the two orders give the same nonprojective
lattice summands by Krull--Schmidt. This gives the projective character
\[
\begin{aligned}
 Q_0&=(\chi_2\chi_{195})_{73}-195-(194+209)-(188+201)\\
    &=194+2(195+196+198+204)+209+2(221)+226 .
\end{aligned}
\]
Here a projective summand of a reduction splits off the
lattice, by lifting the inclusion and projection.

By Brauer reciprocity $Q_0$ contains $2P_S$. Of the subsets
of $195,196,198,204,221$ containing $195$, only
$195+196+204$ vanishes on the $7$-singular classes. This
gives $P_S$. The remainder contains one $P_j$ by the
coefficient at $194$. The maps between $7/8/7$ and $7$
give maps to and from $j$ for $D_*$, nonzero modulo
projectives. Their composite on $j$ is zero, since $D_*$
is indecomposable and distinct from $j$. Thus $P_j$ also
contains $209$, since $194^0=Y_0+j$. The subcharacters of
the remainder containing $194,209$ and vanishing on the
singular classes are $194+198+209+221$ and the remainder
itself. But $(\chi_2\chi_{203})_{73}$ is projective since
$203$ has defect $0$. It omits $186$ and has coefficients
$2,3$ at $194,198$. The choice with more constituents for $P_j$ would
require at least four copies of $198$. Consequently
\[
   P_j=194+198+209+221,\qquad Q_0-2P_S-P_j=198+221+226.
\]
The character $198+221+226$ has no proper nonzero subcharacter vanishing
on the singular classes and so is indecomposable.

\paragraph{The simple module over $198$.}
Write $L$ for the image under $X_{\mathrm{M}}I$ of the simple
module for the Baby Monster with character $(b_{42}-b_{20}+b_4)^0$. The summand
$\mathcal{L}_{c'}$ of Appendix~\ref{app:sevm9} with layers
$j/(Y_0\oplus l)/j$ has image with a filtration with successive
quotients $j,Y_0\oplus L,j$.
Indeed the maps to and from $j$ survive modulo projectives and
each spans the corresponding space of maps, by adjunction.
Any projective summand would therefore split off $Y_0\oplus L$.
This image is $L_{c'}$. Indeed the dimensions of the spaces
of stable homomorphisms from it to $L_a,L_b,L_c$ are $0,1,0$,
respectively, by Appendix~\ref{app:sevm9}. These are the
entries in rows $a,b,c$ of column $c'$ of the Cartan matrix for the
path $c,b',a,a',b,c'$, and no other column has these entries.
The nonzero entry fixes the block. The character $194+198$
of $L_{c'}$ gives $[L]=(198-194+186)^0$.
Its endomorphism algebra has dimension $1$ by the invariant
$\dim\End-q$ of \S\ref{sev:start}. The values of $49q$ on the
corresponding simple module and on $L$ are both $135$.

First determine the layers of the image of $R$.
Write $\mathcal{R}$ for this self-dual indecomposable module. Its
character is $(195+196-185)^0$, so $[\mathcal{R}:S]=2$ by $P_S$.
There is a unique quotient onto $S$ up to scalar, and dually
a unique inclusion. Indeed, compute the spaces of stable
homomorphisms between $(5+9)/(3+19)/(5+9)$ and $5$, and note that maps to or from a
simple cannot factor nontrivially through a projective here.
Let $M_0$ be the kernel of this quotient modulo the image of
the inclusion. The composite is zero by indecomposability.
By uniqueness the dual construction gives the same $M_0$.

Under $\mathcal{F} Y$, the module $M_0$ corresponds to
$9/(3+19)/9$. Indeed the maps to and from $5$ each span the
corresponding space of homomorphisms by adjunction at $S$. They have zero
components on any projective summand, so all such summands occur in
the kernel modulo the image with the same multiplicities. On
$(5+9)/(3+19)/(5+9)$ and $9/(3+19)/9$ the endomorphism algebras have dimensions $3,2$.
The nonzero arrows force a common scalar on the layers and
one can add any map from head to socle. The values of $49q$
are $191,183$, respectively, and on the classes
$(195+196-185)^0,(196-195-185)^0$ they are $142,134$.
Hence $\dim\End(\mathcal{R})=2$ and $\dim\End(M_0)=1$.
Also $\Ext^1(j,M_0)=0$. The projective cover of $7/8/7$
has composition factors only at $6,7,8,18$, so its kernel
has no maps to $9/(3+19)/9$.

For clarity, the occurrence of $H$ in $196^0$ can be checked
without knowing $l$. Project $P_S\otimes\chi_2$ to the block
and subtract $7P_S+6P_j$. This leaves the projective character
\[
 \begin{aligned}
   &2(188)+2(196)+3(198)+2(201)+3(204)+6(221)\\
   &\qquad{}+6(226)+4(231)+240+4(241)+2(245).
 \end{aligned}
\]
It contains $2P_H$ by reciprocity. For each projective
summand with coefficients $n_i$, vanishing on the singular
classes gives
\[
             n_{188}+n_{196}-2n_{204}-2n_{240}+2n_{245}=0
\]
on this support. Thus $n_{196}$ for $P_H$ is odd and at most
$1$, since $n_{188}=1$.

The first eight ordinary characters of block $73$ are independent on the regular
classes. The following pairs of indices give, by tensor product
and projection to the block, eleven independent self-dual
projective characters vanishing on these eight coordinates.
\[
\begin{gathered}
 (35,185),(37,185),(39,185),(52,185),(19,186),(58,185),\\
 (217,2),(62,185),(190,8),(35,186),(86,185).
\end{gathered}
\]
The space of Brauer characters fixed by duality has dimension
$19$. Thus the first eight characters involve precisely eight
orbits of simple modules under duality. Indeed the eleven projectives annihilate
each orbit sum by positivity, and independence gives the reverse
bound. The first seven characters account for seven orbits, since the
indecomposable projective of character $198+221+226$ annihilates
the first seven characters but not the eighth. Its head gives the eighth
orbit and is self-dual by uniqueness. It occurs once in $L$.

One can now check the composition factors
of $M_0$ directly. Tensor the inflation of the projective
character $b_7+b_9+b_{90}+b_{91}$ of
Appendix~\ref{app:inclusion}
with $\chi_{185}$ and project to this block. Its coefficients
at $185,186,187,188,195,196$ are $1,2,4,4,1,2$, respectively.
It therefore pairs to zero with $[M_0]$ and excludes
$X,Y_0,U_0$. The covers $P_j,P_S$ exclude $j,S$.
Hence besides the single $H$ the only possible factors belong
to the seventh orbit. The projection of $\chi_{54}\chi_{185}$,
after removing the copies of $P_S,P_j$, pairs to $2$ with
$[M_0]$ and to zero with $H$. Thus $M_0$ is nonsimple.
As it is self-dual with endomorphism algebra $k$, it cannot
have a self-dual simple quotient. The seventh orbit must be
a pair $V,T=V^*$ of distinct simple modules. The last product
is self-dual and pairs to $2$ with $[M_0]$, so each occurs once.
Naming the quotient $V$ gives the layers $M_0=V/H/T$.

The claim is that the head of $\mathcal{R}$ is $S$. Let $z$ be
the class sum of $2\mathrm{c}$ in $2.\mathbb{B}$. It acts nontrivially on
$\Hom(P_S,\mathcal{R})\simeq\Hom(P_S,L_a)$, the isomorphism
following from the filtration with end factors $X$.
To see this, work over $\OO=W(k)$ and lift $P_S,L_a$.
The lattice of maps has two coordinates on the common
constituents $195,196$, each of multiplicity $1$. Both are
rational and split by multiplicity $1$. Scale the two
projections of the lattice of maps to $\OO$. It cannot be
$\OO^2$. Indeed the projection of the lattice for $L_a$ to
$195$ reduces to $S$. A surjection to this projection from
the lifted $P_S$ lifts through the lattice for $L_a$ by
projectivity. If the lattice were $\OO^2$, then
the map supported on $195$ alone would still surject onto
this projection. The projection would then be a direct summand of the
lattice for $L_a$, contrary to indecomposability.
The scalars by which $z$ acts on $195,196$ are $14,35$ modulo $49$, by multiplying
the character values by the class size and dividing by the
degrees. Their difference generates $7\OO$. Subtracting each
scalar in turn shows that the lattice of maps contains
$7\OO^2$, hence modulo $7\OO^2$ it is a line with both
projections nonzero. After scaling by a unit a basis is
$(1,1),(0,7)$. The off-diagonal entry for $z$ is a unit.
Maps from the projective commute with reduction, proving the claim
about this action.

If the head of $\mathcal{R}$ were larger than $S$, then it would
also contain $V$ and the socle would contain $T$, by the
layers of $M_0$. Thus the radical modulo the socle would be
$H$. Every map $f:P_S\to\mathcal{R}$ would take $\radm P_S$
into the socle, since $\Ext^1(S,H)=0$. Indeed the only arrow
out of $5$ ends at $19$, whereas $H$ corresponds to $2/3/2$.
In particular $f$ would kill $\radm^2 P_S$. But $z$ acts by
zero on $S$ and $\Ext^1(S,S)=0$, so the image of $z$ on $P_S$ lies in $\radm^2 P_S$.
This contradicts the nonzero action above. It follows by
duality that $\mathcal{R}$ has layers $S/V/H/T/S$. In particular
$\Ext^1(T,S)\ne0$.

Suppose now that $L$ is not simple. Its self-duality and
endomorphism dimension $1$ exclude self-dual quotients.
The only remaining possibilities are $V,T$. The product
with indices $54,185$ after the subtractions above has
coefficient $3$ at $198$ and pairs to $1$ with each of $V,T$.
Thus they occur at most once each in $L$, by self-duality.
Both cannot be quotients since they would also be submodules,
forcing a summand by multiplicity $1$. Thus $L$ has simple
head and socle and length at least $3$.

Since $M_0/T$ has no factor $j$, the vanishing of
$\Ext^1(j,M_0)$ implies $\Ext^1(j,T)=0$. A quotient $L\to T$
would therefore extend to a quotient of $L_{c'}$ by the
filtration above. There is no factor $S$ in $L_{c'}$ by
$P_S=195+196+204$, so this quotient would induce an injection of the nonzero space
$\Ext^1(T,S)$ into $\Ext^1(L_{c'},S)$. But $S$ is a summand
of $t\otimes X$. On $Q$ the module $t$ is trivial plus a free
module and the restriction of $X$ to $Q$ is a permutation module
with $\dim X(Q)=20$. Thus $\dim \mathrm{H}^1(Q,S)\le20$. The permutation module on the cosets of $Q$ contains
$L_{c'}$ with multiplicity $\dim c'=128$, since its Brauer
quotient is regular. Adjunction at $Q$ gives
$\Ext^1(L_{c'},S)=0$. Therefore $L$ has head $V$ and socle $T$.

Omit $X,Y_0,U_0,H$ on both sides of the equivalence with the
Baby Monster as in \S\ref{sev:start}. Denote
the restrictions by bars. In the Baby Monster the projective cover of the simple
module corresponding to $L$ has character $42+73$ by
Appendix~\ref{app:sevm9}. Its diagonal entry in the Cartan matrix
is $2$ and the restricted cover still contains
$j$. Its radical cannot have this same simple module as a
quotient, since the sole occurrence in the radical is in the
essential socle. Hence $\Ext^1(\bar L,\bar L)=0$
by the induced equivalence. Since $V,T$ and the head of the
projective of character $198+221+226$ survive, $\bar L$ still has length at least $3$.
Restriction preserves the simple head and socle by applying
the idempotent to the cover and injective envelope.
The simple head $V$ of $M_0$ also survives, so $\bar M_0=V/T$
is still nonsplit. Its image in
$\Ext^1(\bar L,T)$ under $\bar L\to V$ is nonzero. A lift to $V/T$ would be
surjective and nonzero on the unique copy of $T$ in $\bar L$,
hence injective by the simple socle, whereas $\bar L$ has
length at least $3$. The pushout along $T\to\bar L$ is still
nonsplit, since every map $\bar L\to\bar L/T$ is a multiple
of the quotient. Indeed $\bar L$ is generated by its unique
copy of $V$. This contradicts the vanishing and proves
simplicity. Consequently $L=l$, with projective cover
$198+221+226$ by reciprocity, and the image of
$\mathcal{L}_{c'}$ has head and socle $j$ and middle $Y_0\oplus l$.
Indeed the two middle factors are distinct self-dual simples
of multiplicity $1$, so neither can occur in the head of this
self-dual indecomposable module.

Right mutation at all projectives other than $2$, followed
by shifting the tilting complex by $[1]$, sends $2/3/2$
to the simple at $2$ in the stable category. Indeed the terms are
$P_2[1]$ and $[L_i\to P_i]$ in degrees $-1,0$ for $i\ne2$.
Here $L_i=P_2$ for $i=1,3,16$ and is zero otherwise.
To see this, compose the cover of $2/3/2$ with an embedding
in $P_2$ and call the resulting endomorphism $a$. Left
multiplication by $a$ on $\End(P_2)$ has rank $2$ by
projectivity. As $a$ is nilpotent and $\dim\End(P_2)=3$,
$\End(P_2)=k[a]/(a^3)$. The kernel $N$ of $a$ has
one factor at each of $1,2,3,16$. By symmetry the quotient
$\Hom(P_2,P_i)/\Hom(P_2,P_i)a$ pairs perfectly with
$\Hom(P_i,N)$, the annihilator of $\Hom(P_2,P_i)a$.
Taking the components of $L_i\to P_i$ to lift a basis of
this quotient gives the asserted multiplicities and a
minimal right approximation. The maps
$\Hom(P_i,N)\to\Hom(L_i,N)$ are isomorphisms, since
$\Hom(P_2,N)=ka^2$ and the symmetrising form is nonzero on
$a^2$. Thus $N[1]$ corresponds to the simple at $2$ and is
isomorphic to $2/3/2$ in the stable category.
The other simples correspond to stalk complexes by the same
Hom calculation. Computing the Cartan form on $-[P_2]$
and $[P_i]-[L_i]$ gives dimension $507$, or $452$ after
omitting $4,6,1,2$.

\paragraph{The inverse image of $8$ before mutation.}
Next determine the module needed for the calculation of characters
in block $73$. Let $D=D_*$, and let $K_*$ be
the image of $V_8$ under the normalised inverse of
$\mathcal{F} Y$, before the change at $2$.
By the adjunction calculation in \S\ref{sev:start}, the
stable equivalence preserves
\[
 \dim\operatorname{Hom}(A,B)-q([A],[B])
\]
for the form $q$ given by the inverse Cartan matrix. Write $q([A])=q([A],[A])$.
For $F_4(2){:}2$ and for block $73$ of $2.\mathbb{B}$ the following matrices
give $49q$ on the indicated pairs.
\[
 \begin{array}{c|c}
  V_7,V_8&
     \left(\begin{smallmatrix}43&-32\\-32&93\end{smallmatrix}\right)\\[2pt]
  (194+209)^0,(198+221-209-186)^0&
     \left(\begin{smallmatrix}92&-32\\-32&142\end{smallmatrix}\right).
 \end{array}
\]
These are obtained by inverting the Cartan matrix for $F_4(2){:}2$ and by
summing $49\chi(x)\overline{\psi(x)}/|\Cent_{2.\mathbb{B}}(x)|$
over the $7$-regular classes, respectively.

In particular $\dim\operatorname{End}(D)=2$, and the maps
between $7/8/7$ and $7$ give $j$ in both head and socle
of $D$. The quotient and inclusion are nonzero in the stable category since
the module has no projective summands. A second self-dual constituent in the head,
or a second copy of $j$, is impossible by self-duality and the
endomorphism dimension.
Nor can a non-self-dual simple module occur. Indeed
$209^0-j$ is effective since $194^0=Y_0+j$, and the
two copies of $j$ at the ends of $D$ are distinct.
For the following indices $i$ take the projections onto
block $73$ of $\chi_i\chi_{185}$, replacing $185$ by
$186$ at positions $1,2,4$ in the list
\[
 19,25,35,35,37,39,41,44,48,49,52,54,58,61,62,78,95 .
\]
The first tensor factors have defect $0$. To verify the multiplicities,
form the matrix of ordinary scalar products
of these projections with the $27$ block characters. Its rank
modulo $101$ is $17$, the columns of conjugate characters agree,
columns $185,186$ vanish, and column $209$ minus column
$194$ is
\[
 (1,0,0,0,0,1,1,0,1,1,0,1,0,1,0,1,1)^{\mathrm{t}} .
\]
The rank of the sums of the block characters and their conjugates
on regular classes is $19$. Thus the common annihilator of
these self-dual projectives on the subspace of Brauer characters
fixed by duality is spanned by $185^0,186^0$, by projective--Brauer
duality. A pair of distinct dual simples in $209^0-j$ would be annihilated
by all seventeen, since its pairings are even and at most $1$.
This proves that the head and socle of $D$ are both $j$.

Apply the normalised inverse to the filtration $7/8/7$.
This gives an injection and an epimorphism with zero composite.
The kernel of the latter modulo the image of the former is $K_*$ in
\[
 D\longrightarrow j\oplus P_j\oplus P'\longrightarrow D .
\]
There is one copy of $P_j$ by adjunction, since the
endomorphism dimension of $7/8/7$ is $2$. The two components
at $j$ are nonzero in the stable category. The map from $P_j$ to $D$ must be onto by the simple head of $D$.
Lift the component from $P'$ through this surjection and
subtract it by a change of coordinates. Dually the map
from $D$ to $P_j$ is injective since the components to
$P'$ and $j$ kill the socle. Subtract an extension of
the component to $P'$ across this injection. Now $P'$
splits off $K_*$, so it is zero. Projection to $P_j$
maps the kernel of the epimorphism isomorphically onto the inverse image of
$\operatorname{soc}D$ under $P_j\to D$. The embedded
$D$ maps onto this socle and meets the kernel of
$P_j\to D$ in $\operatorname{rad}D$. Hence
\[
 K_*\simeq\Omega D/\operatorname{rad}D,\qquad
 [K_*]=(198+221-209-186)^0 ,
\]
using $P_j=194+198+209+221$.
Both the submodule and the kernel in this formula are
independent of the choices. Indeed $[D:j]=2$ by $P_j$ and the character of $D$, so
$\operatorname{Hom}(P_j,D)$ is generated by the cover over
$\operatorname{End}(D)$ by dimension, and dually for the
embedding. Applying the calculation to the dual sequence now
proves self-duality of $K_*$. The two matrices above give
$\dim\End(K_*)=2$ and $\Hom(K_*,D)=\Hom(D,K_*)=0$.
The arrows starting at $8$ end at $6,7,14,17,18$ by the same
calculation modulo the square of the radical. Thus
$\Ext^1(K_*,K_*)=\Ext^1(K_*,S)=\Ext^1(K_*,H)=0$, since
$S,H$ correspond to $5,2/3/2$. By reciprocity
\[
  [K_*:j]=1,\qquad [K_*:l]=2,\qquad [K_*:S]=0 .
\]
The natural maps from $\Omega D$ to $P_j$ and $K_*$ induce
isomorphisms on applying $\Hom(P_l,-)$, since $P_l$ and
the lift of $D$ have no common ordinary constituent.

Compute the action of the class sum $z$ of $2\mathrm{c}$
on this space. Work over $\OO=W(k)$ and use hats for lifts.
For a common constituent $\chi$ of multiplicity $1$ in each
of $\widehat P_i,\widehat P_h$, write $m_{ih}$ for
the minimum valuation of the nonzero scalars on this
constituent of maps $\widehat P_i\to\widehat P_h$, in fixed
bases. For this constituent let $d(i,h)=m_{ih}+m_{hi}$. The characters used here
are rational and have height $0$, so multiplicity $1$ gives a split
component and the coefficient of the matrix trace in the
symmetrising form is $\chi(1)/|2.\mathbb{B}|$, of valuation $-2$.
For $j,l$ apply Lemma~\ref{lem:orderpair} to the corner given by
the two primitive idempotents. On each common constituent
$d(j,l)$ is $2$ minus the corresponding $g$ in that lemma.
More generally, for distinct $i,h$ and a constituent of
multiplicity $1$ in both covers, the bounds $1\le d(i,h)\le2$ still hold,
even when other constituents have higher multiplicity. Indeed the
minimum valuation on maps supported on this constituent alone
is $2-m_{hi}$ by the perfect pairing on the two spaces of maps,
and the composites lie in the radical, so their scalars reduce to zero.
In particular a unique common constituent of multiplicity $1$ in both
covers gives $d(i,h)=2$.

The common constituents for $j,l$ are $198,221$. Suppose both
sums were $2$. Every composite $P_j\to P_l\to P_j$ would then
belong to the socle of $\End(P_j)$. Indeed all entries of a
lift of the composite are divisible by $49$, and the integral
endomorphism ring contains $49$ times each projection by
the perfect pairing above. Multiplication by a radical element introduces
a further factor of $7$. Since $\End(P_j)$ is symmetric and
local, its socle consists of the maps from the head of $P_j$
to its socle. Such maps act trivially on any module without
projective summands. Otherwise a map from $P_j$ nonzero on
its essential socle would split. But in the module with
layers $j/(Y_0\oplus l)/j$ a generator at $j$ generates the
copy of $l$, which in turn generates a submodule containing
the socle $j$. Thus a product through $l$ acts nontrivially.
Lemma~\ref{lem:orderpair} gives $d(j,l)=1$ on both constituents.

After scaling each projection of
$\Hom(\widehat P_l,\widehat P_j)$ to $\OO$, its intersection
with either coordinate axis is $7\OO$ by the same duality.
Modulo $7\OO^2$ it is therefore a line projecting onto both
coordinates. To compute the action of the class sum of
$2\mathrm{c}$ on the multiplicity space at $l$ in $K_*$,
rescale by a unit to obtain the basis
$(1,1),(0,7)$. If $u,v$ are the scalars on $198,221$, respectively, then
\[
 u\equiv21,\qquad v\equiv0\pmod {49},
 \qquad (1,1)\longmapsto u(1,1)+\frac{v-u}{7}(0,7).
\]
Here each scalar is the class size times the character value
divided by its degree. The second basis vector maps to $v(0,7)$,
so the off-diagonal coefficient is a unit and both diagonal
coefficients vanish on reduction.
Consequently $z$ acts by a nonzero element of the radical of $\End(K_*)$.
Indeed its action on $\Hom(P_l,K_*)$ is nonzero and nilpotent.
The claim is that $zK_*\simeq l$. Lift the cover $P_j\to D$ to
a surjection $\widehat P_j\to\widehat D$ by projectivity and
Nakayama's lemma, using the lattice of character $194+209$.
The kernel $E$ lifts $\Omega D$ and has ordinary character
$198+221$. If $E_1$ is its projection onto $198$, then
$(z-v)E=7E_1$ since $u-v$ has valuation $1$. Hence the image of
$z$ on $\Omega D$ is a quotient of $E_1/7E_1$, whose class
is $198^0=j+l$. This nonzero image in $P_j$ contains the essential
socle $j$, which also lies in the embedded $\radm D$. Thus on
passing to $K_*$ the image is exactly $l$. This gives $l$ in
the head and socle of $K_*$. Since the radical of $\End(K_*)$
has dimension $1$, there is no further self-dual simple quotient
and $l$ occurs in the head just once.

\paragraph{The simple modules $V$ and $T$.}
Neither $V$ nor $T$ occurs in the head of $K_*$. Indeed a
quotient onto $T$ would lift to the nonsplit submodule $T/S$
of $\mathcal{R}$ since $\Ext^1(K_*,S)=0$. This contradicts
$[K_*:S]=0$ and $\soc\mathcal{R}=S$.

For $V$, the first claim is that $[K_*:H]=0$. The projection of
$\chi_{48}\chi_{185}$ to block $74$ is $192+202$ and is
projective since $48$ has defect $0$. Thus
\[
 \big((\chi_{192}+\chi_{202})\chi_2\big)_{73}-2P_S-P_j
 =187+2(188)+196+201+204+209+221+2(231)+240+241+245
\]
is projective and contains $P_H$, by reciprocity at
$195$, $194-186$ and $188-187$. Write $n_i$ for the coefficient
of $i$ in $P_H$. Then $n_{187}=0$ and
$n_{188}=n_{196}=n_{201}=1$ by the occurrence of $H$ in $196^0$
proved above and the characters of $U_0,H,U$. For the remaining
coefficients use the ordinary character table of $2.\mathbb{B}$.
The value of $P_H$ at $7\mathrm{a}$ plus $27$ times its value
at $14\mathrm{d}$ minus $208$ times its value at $21\mathrm{a}$ is
\[
  288(n_{188}+n_{196}-2n_{201})+576(n_{209}-n_{221}) .
\]
This is zero by projectivity. Thus $n_{209}=n_{221}$ and
$[K_*:H]=n_{221}-n_{209}=0$, since $198^0=j+l$ and $186^0=Y_0$. A quotient $K_*\to V$ would
lift to a homomorphism to $M_0/T=V/H$ since $\Ext^1(K_*,H)=0$.
As the extension is nonsplit, this homomorphism would be
surjective, a contradiction.
\paragraph{Restriction to corners.}
For restriction to corners, use
\cite[Lemmas~3.1, 3.4, 4.2, 4.4 and Proposition~4.5]{ar14127301}. The algebras are split basic and symmetric,
so the Nakayama functors fix the projectives up to isomorphism.
A block of positive defect has no simple projective modules.
This property is preserved on taking corners and under derived
equivalence by the arguments in
Sections~\ref{ap:lifting:cuts} and~\ref{ap:lifting:tilt}.
Given a standard derived equivalence from a corner to a
self-injective algebra, Proposition~4.5 gives a derived equivalence
from a new algebra to the full algebra. Its stable equivalence on
the corresponding corners
followed by the given stable equivalence lifts to a Morita
equivalence. Use the inverse and number the simples according to
this Morita equivalence. In the constructions in Lemmas~4.2
and~4.4 only the term in degree $0$ has nonzero maps to an omitted simple,
so it corresponds to a simple module concentrated in degree $0$. Lemma~3.4
gives the corresponding stable equivalence of Morita type on
the corners when the omitted simples correspond in both directions.

Let $\,{}_AL_D$ induce the normalised equivalence, with
$e,f$ the sums of the remaining idempotents of $A,D$.
Suppose the omitted simples correspond in both directions.
Apply Proposition~\ref{ap:lifting:prop:cuts} and the paragraph
on projective summands following it to the opposite algebras.
For left modules this gives
\[
 e(L\otimes_D M)\cong eLf\otimes_{fDf} fM .
\]
If $M$ has no projective summand, its image has none at an
omitted vertex. The restricted covers of corresponding omitted
simples correspond modulo projectives. By
Lemma~\ref{ap:lifting:lem:proj}, restriction preserves absence
of projective summands, and the restriction of an omitted
indecomposable projective has no projective summand. By the
argument in Section~\ref{ap:lifting:back}, if the image of a
remaining simple on the corner is isomorphic to a simple module in the
stable category, its image under the normalised functor on the full algebra is simple.

\paragraph{Kernels and quotients.}
By Appendix~\ref{app:sevm9}, the simple modules
$R$ and $D_{\mathbb{B}}$ for the Baby Monster have characters
\[
   (b_{17}-b_2)^0,\qquad (b_{63}-b_{17}+b_2-b_{27}+b_{10})^0.
\]
Distinguish $D_{\mathbb{B}}$ from $D_*$.
For a filtration with successive quotients $L,M,L$ from the top, the kernel of the quotient onto $L$
is an extension of $M$ by $L$. In the stable category take
the triangle of the quotient and then the cone of the inclusion
of $L$ in the kernel. This gives $M$.
\begin{itemize}
\item By Appendix~\ref{app:sevm9}, the summand $\mathcal{L}_{b'}$ has
a filtration with factors $(R\oplus H)/(X\oplus U_0\oplus D_{\mathbb{B}})/(R\oplus H)$.
This is the second filtration in the calculation of the four
covers at the eighth step there, with $U,D$ denoted here by
$U_0,D_{\mathbb{B}}$.
Omitting $X,Y_0,U_0,H$ now gives a filtration $R/D_{\mathbb{B}}/R$.
The quotient onto $R$ and the inclusion of $R$ in its kernel
are nonzero modulo projectives. Neither the restricted module
nor its kernel has a projective summand, by the restriction
argument and injectivity of projectives.

The corresponding modules for $\mathcal{L}_{b'}$ and $R$ over
the algebra of dimension $452$ are $3/(9+16)/3$ and
$(5+9)/(3+19)/(5+9)$. Indeed
$\Omega^6\mathcal{L}_b\simeq\mathcal{L}_{b'}$ in the stable category by
Appendix~\ref{app:sevm9}. Computing $\Omega^6$ in the
original algebra for $F_4(2){:}2$ gives $3/(1+2+9)/3$.
Over the algebra of dimension $452$ the stable homomorphisms
from $3/(9+16)/3$ to the representative of $R$ and then
from the latter to the first term of the resulting triangle
form spaces of dimension $1$ in both cases.
First determine the actual image $E$ of $D_{\mathbb{B}}$ in
the faithful block before passing to the corner. Write $C_0$
for the image $S/V/H/T/S$ of $R$ and $P=P_S$. The composite
$p:P\twoheadrightarrow C_0\hookrightarrow P$ generates the radical
of $\End(P)$. Indeed $[P:S]=3$, and the restriction of the
surjection to $C_0\subset P$ cannot vanish since $[C_0:S]=2$.
Thus $p^2\ne0$ and $\End(P)=k[p]/(p^3)$. In particular
$pC_0=\soc P$.

After removing projective summands the image $L'$ of $\mathcal{L}_{b'}$
lifts to a trivial source lattice of character $188+196$ by
Appendix~\ref{app:spinline}. Indeed in the stable category the functor
commutes with $\Omega^6$ and takes $\mathcal{L}_b$ to $L_b$, so the
same Cartan matrix entries distinguish $b'$ here. The proof in
Appendix~\ref{app:spinline} excluding $195$ from the character
of $L_{b'}$ gives $\Hom(L',S)=0$, since $S(Q)$ has dimension
$20$ and $b'$ has dimension $52$. By duality $\Hom(S,L')=0$.
Applying the normalised functor to the filtration gives
\[
 C_0\oplus H\lhook\joinrel\longrightarrow L'\oplus F'
     \longrightarrow\joinrel\twoheadrightarrow C_0\oplus H
\]
with zero composite and $F'$ projective. The kernel modulo the image is
$X\oplus U_0\oplus E$. The components to and from $L'$ are nonzero
in the stable category. The maps at $H$ have zero component on $F'$ by adjunction,
since $H$ occurs just twice in the original module, once
in its head and once in its socle.
Covering the head $S$ of $C_0$ requires a summand $P$ of $F'$.
Write $F'=P\oplus F''$ and subtract lifts to $P$ so that the
epimorphism vanishes on $F''$. The two components
$g:C_0\to L'$ and $d:L'\to C_0$ have nonzero composite $dg$.
Indeed $C_0$ has simple head and socle $S$, so $g,d$ are both
nonzero at the unique copy of $S$ in $L'$.
Hence the component $C_0\to P$
composes nontrivially with $P\to C_0$. It is injective, since
$\Hom(C_0,P)$ has dimension $2$ by $[C_0:S]=2$, with basis
the inclusion and its composite with $p$. The latter has image
$\soc P$, killed by $P\to C_0$. Extending the
map to $F''$ across this injection and subtracting it splits
$F''$ off $X\oplus U_0\oplus E$. Thus $F''=0$.

Subtraction gives
\[
       [E]=(204-195+185-188+187)^0,\qquad \dim\End(E)=1 .
\]
For the second equality use the invariant $\dim\End-q$ above.
The scalar products on $7$-regular classes multiplied by $49$ are both $225$
for this character and $(m_{67}-m_{38}+m_{10}-m_{37}+m_{13})^0$,
the character of the corresponding simple module for the Monster in
Appendix~\ref{app:sevm9}.

To determine the factors of $204^0$ take the following ordinary
characters of block $73$.
\[
  185,\ 186,\ 187,\ 188,\ 194,\ 195,\ 196,\ 198,\ 204 .
\]
Their restrictions to the $7$-regular classes have rank $9$. Projecting the following
products to this block gives ten independent self-dual projective
characters orthogonal to all nine, by ordinary scalar products.
\[
 \begin{gathered}
 (19,186),(37,185),(39,185),(62,185),(65,185),\\
 (78,185),(101,185),(133,185),(243,2),(246,2).
 \end{gathered}
\]
Thus the bound from the space of dimension $19$ fixed by
duality gives exactly one new orbit. The calculation of $P_H$
from $Q_1,Q_2,Q_3$ below uses only the covers of $S,j,l$
and the decompositions of $187^0,188^0,201^0$ in this block.
It gives $[204^0:H]=1$. Before removing $3P_l$, the projective
$Q_3+3P_l$ has coefficients
$(0,0,0,2,0,0,2,3,3)$ on the nine characters in the stated order.
Its pairing with $V+T=(196-185-195)^0-H$ is zero. By
reciprocity the old factors on $204$ contribute just $2$,
from $H$, since $P_l$ omits $204$. The new orbit therefore
consists of a single self-dual simple $W$ of multiplicity $1$.
Since $pP=C_0$ and $pC_0=\soc P$, the quotient $P/C_0$ maps onto
$C_0/\soc P$. Thus $V,T$ each occur at least twice in $P$
and hence each occurs on $204$, and only
once since the product with indices $54,185$ after removing the
copies of $P_S,P_j$ contains both covers and has coefficient
$2$ at $204$.

The bimodules for $I,X_{\mathrm{M}}$ are self-dual as modules for
the direct products by Appendix~\ref{app:bm}. Hence the functors
commute with duality and $E$ is self-dual. It contains $W,V,T$.
No self-dual simple can occur in its head by the endomorphism
dimension. Since each of $V,T$ occurs once, one is the head and
the other the socle.
Now $g$ is nonzero at $V$, since $L'$ has no submodule $S$.
The map $dg$ cannot be invertible since $[L':S]=1$.
Hence it factors through $S$ by uniseriality of $C_0$.
Thus $d$ vanishes at $V$, which occurs only once in $L'$.
Thus the component at $V$ of $L'\oplus0$ survives in $X\oplus U_0\oplus E$
by injectivity of $C_0\to P$. Its image lies in $E$ and cannot
generate $E$, since $L'$ contains no $W$. Thus $\hd E=T$ and $\soc E=V$.
After omitting $X,Y_0,U_0,H,j,l$ this gives $E_0=T/W/V$.
Indeed restriction preserves the simple head and socle, as is
seen by restricting the cover and the injective envelope.
\item Before restriction the image of $R$ is $C_0=S/V/H/T/S$.
After omitting $H$ the middle is $r=V/T$.
For the corresponding module over the algebra of dimension
$452$ take the kernel of the quotient onto $5$ and divide
by the copy of $5$ in the socle. Both maps involving $S$
are nonzero modulo projectives. The corresponding spaces
of stable homomorphisms have dimension $1$.
\end{itemize}

\par
Omit $5,16$ and apply $R(7)$. Here $R(I)$ and $L(I)$ denote
right and left mutation at the complement of $I$, respectively.
Shift the resulting tilting complexes by $[1]$ for $R(I)$
and $[-1]$ for $L(I)$. For the complex $T'$ so obtained, apply
$\mathbf{R}\Hom(T',-)$.
The modules corresponding to $j,D_*$ now have layers $7$
and $7/18/7$. Omit $7$ and $j$ on the respective sides.
A direct argument shows that the restriction of $D_*$ is simple.
Its image is $18$, and the arrows from $18$ end at $8,13$,
once each. Indeed in the algebra at this stage the head of
the radical of the projective cover of $18$ is $8+13$,
by factoring the radical by the span of all products of
two basis elements of the radical starting at $18$.
Thus the restriction has no self-extension. It lifts by
restriction of the lattice with character $194+209$.
The constituent $194$ disappears since $194^0=Y_0+j$.
Only $209$ can remain, and the restriction is nonzero.
The vanishing of self-extensions makes reduction of lattice
endomorphisms surjective, by the coefficient sequence and
Nakayama's lemma as in Appendix~\ref{app:spinmarks}.
The single ordinary constituent thus gives endomorphism
dimension $1$. The restriction
is self-dual and all its composition factors are self-dual
by the seventeen products used above for $209$. A proper
simple quotient would embed in the module and give a nonzero
noninvertible endomorphism. This proves simplicity and gives
the module $Z$ whose cover is determined below.

Omit $18$, apply $R(17),R(8)$ and omit $8$. For this last
step the calculation for $\mathcal{L}_{c'}$
gives $8/(7+14)/8$ after the first four omissions. In block $73$
there is then a filtration with factors $j,l,j$, by the filtration with
middle $Y_0\oplus l$ above. Deleting $j$ leaves $l$.
Restriction is transitive and preserves the order of the
surviving factors of a uniserial module. Indeed for
an algebra $A$, an idempotent $e$ and a submodule $D'$ of
$eM$, $e(AD')=D'$. The algebra after these nine
omissions has dimension $367$.

The third application requires the restriction of $P_S$.
First omit $X,Y_0,U_0,H,j,l$, using the same notation $P,p,C_0$
for the restrictions. Then
\[
 [P]=3S+2V+2T+W,\qquad C_0=pP=S/V/T/S.
\]
Write $K_0=\ker p$. Then $K_0\cap C_0=\radm C_0$ and
$K_0/\radm C_0=W$. The component of $P$ at $W$ lies in $K_0$.
A radical element acting nontrivially from the component at $W$
to that at $V$ in $E_0$ must already act nontrivially on this
component at $W$ in $P$, since $E_0$ is a subquotient of $P\oplus L'$
and $L'$ has no $W$. Its image therefore generates $\radm C_0$.
It follows that $K_0=W/V/T/S$ and by duality $P/C_0=S/V/T/W$,
since the dual endomorphism also generates the radical of
$\End(P)$. Omitting $S,U,Z$ leaves a submodule $W/V/T$
and a quotient $V/T/W$ by the bottom $V/T$. Every adjacent
subquotient of length $2$ of this series is nonsplit. Induction
from the socle gives the uniserial restriction $V/T/W/V/T$.
Take the kernel
of the quotient onto $r$ and then divide it by the copy of $r$
at the bottom.
Here $r$ is nonsimple. By the uniserial structures the space of
maps to the indicated quotient and the space of maps from $r$
into the kernel each have dimension $1$. The corresponding spaces
of stable homomorphisms for $F_4(2){:}2$ also have dimension $1$. Hence both
maps are nonzero in the stable category.

\paragraph{The pair $V,T$ at $196$.}
Apply the following mutations in order.
\[
 L(19,23,24),\ R(9,19,22,24),\ L(20,24),\ L(9),\ R(22,24),\ L(9,24).
\]
This takes $W$ to $24$. Delete $24$ and apply
$R(9,15,19,22),L(3,9,22),R(9)$. The modules
$r,E_0$ are $V/T,T/V$ on the corner of block $73$ and correspond to $9/3,3/9$ in dimension
$743$. For each ordered pair of these two modules over the algebra for $F_4(2){:}2$,
both the homomorphisms and the stable homomorphisms form spaces of dimension $1$.
For $V/T,T/V$ the spaces of homomorphisms also have dimension $1$, so no
nonzero homomorphism between them factors through a projective.

In degrees $-5,\dots,0$ alternate $r,E_0$ starting with $r$,
using nonzero maps. Consecutive maps compose to zero, since each
factors through the socle of its target. Write $D_i$ for the
corresponding alternating terms $9/3,3/9$ and $C_m$ for the
complex of the first $m$ of these, shifted to end in degree $0$.
The map $C_m\to D_{m+1}$ given by the last differential is
nonzero in the stable category by restriction to $D_m$. Its cone is $C_{m+1}$.
For $2\le m\le5$ truncation at the cohomology in the two
extreme degrees gives a triangle
\[
    3[m-1]\longrightarrow C_m\longrightarrow\hd D_m
                    \longrightarrow3[m].
\]
By Tate duality for symmetric algebras $\sh(3[m-1],D_{m+1})$ is dual to
$\widehat{\Ext}^{m-2}(D_{m+1},3)$. The latter dimensions
for $m=2,3,4,5$ are $0,0,0,0$, by taking projective covers
and computing stable homomorphisms to $3$. Also $\hd D_m=\soc D_{m+1}$
contributes at most one dimension. The nonzero restriction
to the last term on each side thus gives isomorphisms between the successive
cones by the argument following Lemma~\ref{sev:split}.

The connecting morphism $3\to3[6]$ for $C_6$ is, up to sign,
the product of the six extension classes read from the right.
Starting with $u_0=1_3$, compose $u_{i-1}$ with the projective
cover of $\Omega^{i-1}3$ and lift through the head of $D_{7-i}$.
Restriction to the kernel gives $u_i$ with values in the socle.
With the multiplication table in dimension $743$ this gives
\[
\begin{array}{c|rrrrrr}
 i&1&2&3&4&5&6\\\midrule
 \ell(\Omega^i3)&51&131&236&252&360&502\\
 \soc D_{7-i}&9&3&9&3&9&3\\
 \operatorname{rank}u_i&1&1&1&1&1&0 .
\end{array}
\]
Hence $C_6\simeq 3\oplus3[5]$ already in the derived category.
Taking covers over the opposite algebra gives lengths
$51,32,141,139,74$ for the first five negative syzygies of $3$.
Since $74$ differs from $1$ and $360$, neither $[5]$ nor
$[10]$ fixes $3$ up to isomorphism in the stable category.

\paragraph{Splitting in the derived category.}
The image in the stable category of the complex over the corner
of block $73$ thus splits into two nonisomorphic nonzero indecomposables.
By the four dimensions computed above no nonzero map between terms
factors through projectives. Hence Lemma~\ref{ap:sevhand:split} and the
observation on cohomology following Lemma~\ref{sev:split}
give $T\oplus T[5]$ in the derived category. The Krull--Schmidt
theorem in the stable category and the
exclusion of these periods force $T$ to correspond to $3$,
since the reverse correspondence would give $3[10]\simeq3$.
The nonzero map $T\to r$ corresponds up to scalar to the socle
inclusion $3\to9/3$, so its cone $V$ corresponds to $9$.
This gives the first twelve pairs.

\paragraph{The projective characters.}
Here are details of the bounds needed on the remaining twelve
vertices. Work in the algebra of dimension $592$, whose
Cartan determinant is $995$. On the side of $2.\mathbb{B}$ write
$e$ for the sum of the twelve primitive idempotents and set
\[
        M_i=eP_i,\qquad K=M_j,\quad Y=M_l,\quad N=M_{Y_0}.
\]
Besides the projective characters above, use those of
block $74$ of $2.\mathbb{B}$ and block $3$ of the Baby Monster.
The argument uses the following equalities. Here $E$ now denotes the
simple module whose projective cover is given in the table.
\[
\begin{array}{ll}
 [K]=B+n(J+O),& [Y]=2B+C+(n+b)(J+O),\\
 P_j=194+198+209+221,&P_l=198+221+226,\\
 P_B=221+226+241,&P_C=226+238+239+241+245,\\
 P_H=188+196+201+204+231,&P_E=231+240+241+245,\\
 P_{U_0}=187+188+231+240,&P_W=204+231+245+vP_B,\\
 \multicolumn{2}{l}{P_{Y_0}=186+194+221+d(231)+(1+h)240+(1+d)241+h(245).}
\end{array}
\]
Here $J,O$ are the dual simple modules over $210,211$.
Their multiplicities are both $n$ on $221$ and both $b$ on
$226$. $n,v,d\in\{0,1\}$ and $0\le h\le 2+d$.
The projective $P_U$ has no constituent $198,221,226$.

To prove these bounds, write
$(u,w)$ for the projection of $\chi_u\chi_w$ to block $73$.
A prime denotes subtraction of all copies of $P_S,P_j,P_l$
from a projective character. By reciprocity the numbers to
subtract are its scalar products with $195$, $194-186$ and
$198-194+186$, respectively. The upper bounds below refer
to ordinary multiplicities.

First consider the following projective characters.
\[
\begin{aligned}
 Q_1&=((192+202)\otimes 2)_{73}-2P_S-P_j\\
    &=187+2(188)+196+201+204+209+221+2(231)+240+241+245,\\
 Q_2&=((5+47)\otimes185)_{73}\\
    &=186+187+188+194+221+223+224+226+2(231)\\
    &\hspace{16mm}{}+2(238)+2(239)+6(240)+5(241)+7(245),\\
 Q_3&=((P_S\otimes 2)_{73})'\\
    &=2(188+196+201)+3(204+221+226)+4(231+241)+240+2(245).
\end{aligned}
\]
Both block $74$ of $2.\mathbb{B}$ and block $3$ of the
Baby Monster have defect $1$ and seven real-valued ordinary characters
of distinct degrees. By the description of blocks with cyclic defect in
\cite[\S4.1.2, p.~2838]{ar170107097}, the inertial index $e$
satisfies $e+6/e=7$. Index $1$ would give equal degrees.
Thus each tree has six edges and exceptional multiplicity $1$.
Since all ordinary characters are real-valued, the real stem is the
whole tree, which is therefore a path. For block $74$ projection of the
following products with first factor of defect $0$ gives
\[
 \begin{array}{c|l}
 19,185&208+225\\
 35,185&222+234\\
 48,185&192+202\\
 52,185&222+225+2(234)\\
 203,2&189+208+225+234\\
 219,2&202+208+222+4(225)+3(234).
 \end{array}
\]
The degrees divided by $7$ are $-1$ modulo $7$ on
$189,192,222,225$ and $1$ on $202,208,234$. Hence every
edge joins the two sets. The first three sums give edges,
and the fourth forces $225+234$. Since $234$ now has both
neighbours, the fifth forces $189+208$. Likewise $225$ has
both neighbours, so in the sixth sum $202$ must be joined
to $222$. This proves projectivity of all the sums from
block $74$ used here.

For $5+47$ use block $3$ of the Baby Monster.
The degrees divided by $7$ have residues $5$ on $5,56,151,157$
and $2$ on $47,75,181$. The path alternates between the two
sets by divisibility of projective degrees by $49$.
Up to reversal there are $72$ orders. Starting with $u_0=0$
and taking $u_i=\chi_{r_i}(1)-u_{i-1}$ for the successive
vertices $r_i$, exactly four orders give $u_i>0$ for $1\le i\le6$
and $u_7=0$. All four start with $5,47$ when oriented from
the end with smaller index. Inflation preserves projectivity
since the central kernel has order $2$.

Both $P_H$ and $P_{U_0}$ occur once in $Q_1$.
Also $P_{U_0}$ occurs once in $Q_2$ and $P_H$ twice in $Q_3$.
Since $188^0=U_0+H$ and $201^0=H+U$, these give the bounds
\[
\begin{aligned}
 188+201&\le P_H\le\min\{Q_1-187-188,\lfloor Q_3/2\rfloor\},\\
 187+188&\le P_{U_0}\le\min\{Q_1-188-201,Q_2\}.
\end{aligned}
\]
In each range take the subcharacters vanishing on all
$7$-singular classes. For $P_H$ these are
$188+196+201+204+231+i(231+241)$ and for $P_{U_0}$ they are
$187+188+231+240+i(231+241)$, with $i=0,1$ in each case.
The coefficient of $231$ in $Q_1$ is $2$, so $i=0$ for both
covers. The remainder $209+221+241+245$ has no proper
nonzero subcharacter vanishing on the singular classes.
It is therefore indecomposable and equals $P_Z$, since
the simple module $Z$ occurs on $209$.

Recall how the calculation of the other
columns distinguishes indecomposable projectives from
sums of projectives. For a character supported on indices
at least $223$ and fixed by duality write
$(a_1,a_2,a_3,a_4,a_5)$ for its coefficients on
$223,226,229,231,240$. Vanishing on the singular classes
determines the coefficients on $238,241,245$ as
\[
       a_1+a_2+a_3,\qquad 2a_1+a_2+a_4,\qquad
       2a_1+a_2+2a_3+a_5 .
\]
Use the following nine products in order, each with the
subtractions indicated by a prime.
\[
\begin{gathered}
 (35,185)',\ (52,185)',\ (217,2)',\ (58,185)',\ (190,7)',\\
 (25,186)',\ (37,185)',\ (203,2)',\ (44,185)' .
\end{gathered}
\]
The first five vanish below $223$ and their determinant in
the five coordinates is $1$. By positivity every orbit sum of
indecomposable projective characters occurring in these five products
is supported on indices at least $223$. These orbit sums are independent,
so there are at most five. The determinant shows that there are five,
forming an integral basis in these coordinates. Allowing $221$
adds just one orbit, since the sixth product has coefficient
$1$ there and the subspace with coefficient
$0$ at $221$ already has dimension $5$. This orbit is a singleton. The eighth
product is $3(221+226+241)+2(231+240+241+245)$.
Its three copies of the new projective force the support
$221,226,241$ by the upper bounds and vanishing on the singular classes,
giving $P_B$.

After removal of all copies of $P_B$ the nine vectors are
the rows of
\[
\begin{pmatrix}
0&0&1&0&0\\1&0&1&1&3\\1&0&3&1&2\\
1&2&2&0&1\\2&1&4&1&3\\2&0&3&3&7\\
0&1&0&2&3\\0&0&0&2&2\\0&1&0&3&5
\end{pmatrix}.
\]
Among the rows with $a_1=0$ the rank is $4$, and the same
holds for $a_2=0$. Thus for each of $a_1,a_2$ exactly one orbit sum has
nonzero coefficient. These sums are distinct by row $7$. The second
has $a_2=1$ and $a_1=a_3=0$ by row $7$, and $a_4=a_5=0$ by row $4$,
where it occurs twice. This gives $P_C$.
Row $1$ gives the third unit vector. Rows $7,8,9$ span the
three coordinates $a_2,a_4,a_5$, so two orbit sums are
supported on $a_4,a_5$ alone.

An orbit consisting of two projectives has even entries on
all real characters. No nonempty sum of distinct self-dual
indecomposable projectives has all these entries even. Indeed
modulo $2$ the decomposition matrix has a left
inverse commuting with duality, obtained from the inverse
Cartan matrix since its determinant is odd. A vector fixed
by duality with zero coordinates at all real-valued characters lies in
the image of $1+*$, where $*$ denotes duality. The sum of the corresponding
basis vectors in the projective basis does not. The two columns on $a_4,a_5$
have determinant $\pm1$ by the integral basis property. Their
entries would both be even for a pair. Thus these orbit sums
are singletons, as is $P_C$ by its coefficient at $226$.
The rank on the real coordinates modulo $2$ is $3$, so the
other two orbits are pairs. In particular the first orbit
sum has even $a_5$. Row $4$ now forces this sum to have
$a_4=a_5=0$ and gives the fifth unit vector $P_F=240+245$, since after removing
the contributions at $a_1,a_2,a_3$ one unit of $a_5$ remains.
Row $8$ gives $231+241+\eta P_F$ for the remaining projective,
where $\eta=0,1$.

Use the sums $d(i,h)$ of minimum valuations defined above on
the indicated ordinary constituent. At $221$, $d(j,l)=1$ and $d(j,B)=2$.
The parity calculation for self-dual projective modules in
Appendix~\ref{app:spinmid} gives $d(l,B)=1$.
The same sum is $1$ at $226$ by Lemma~\ref{lem:orderpair}.
Since $l,C$ share only $226$, $d(B,C)=1$
there and hence at $241$ by the same lemma. At $241$ the projective
$231+241+\eta P_F$ shares only this constituent with $P_B$, giving
sum $2$. Parity therefore gives sum $1$ with $P_C$ at $241$. A second common
constituent with $P_C$ is necessary. Thus $\eta=1$ and
this projective is $P_E$.

Use the projective $189+208$ of block $74$ found above.
From $((189+208)\otimes 2)_{73}$ subtract $2P_S+P_j+P_{U_0}$
to obtain
\[
   186+194+209+3(221)+226+231+4(240)+4(241)+4(245).
\]
This contains $P_{Y_0}$ once. Since $Q_2$ also contains this
cover and omits $209$, the copy of $209$ here accounts for
$P_Z$. The other summands are $pP_B+sP_E+tP_F$.
Hence $p,s\le1$ and $s+t\le3$. The single $221$ in $Q_2$
forces $p=1$, since otherwise $P_{Y_0}$ contains $221$ twice. Now $d=1-s$ and $h=3-s-t$ give the bounds
for $P_{Y_0}$.

Subtracting $P_{Y_0}+P_{U_0}$ from $Q_2$ leaves a projective
supported on indices at least $223$, containing $223,224$
but neither $229$ nor $230$. Thus the orbit sum with $a_1=1$
has $a_3=0$. Duality splits the first and third unit vectors
into the pairs of projectives with characters
\[
     223+\rho+241+245,\qquad 229+f+245
\]
and their duals, with $\rho,f\in\{238,239\}$. The choices of
$\rho$ and $f$ need not be related here. Indeed in each pair of
dual columns $238,239$ occur once each, in different columns,
and the real constituents are divided equally.

For $W$ use $Q_3-2P_H$ and $(48,185)'-P_Z$. Both contain
$P_W$ once by the decomposition of $204^0$. The first is
\[
             204+3(221+226)+2(231)+240+4(241)+2(245),
\]
so the other summands are copies of $P_B,P_E,P_F$.
The second is $204+245-241+P_B+2P_C+P_E$.
In the first expression $P_W$ must contain $231$ since
there is only one $240$. In the second it can contain
$231$ at most once. Hence exactly one $P_E$ occurs in the
first, accounting for $240$. The coefficient at $221$
in the second bounds that of $P_W$ by $1$. This gives
$P_W=204+231+245+vP_B$.

Finally $(62,185)'$ has coefficient $1$ at $201$ and $0$ at
$188$, so contains $P_U$. It omits $198,221,226$.
The following calculation determines the dual pairs $A,A^*$ and $J,O$.
Adjoin to the first seven ordinary characters of the block either $199$ or
$210$. In both cases the sums with the dual characters have
rank $8$ on the regular classes. Eleven independent self-dual
projectives vanish at the eight indicated characters in each case. For $199$
take
\[
\begin{gathered}
 (19,186),(25,186),(35,185),(37,185),(39,185),(52,185),\\
 (58,185),(58,186),(62,185),(95,185),(242,2).
\end{gathered}
\]
For $210$ take $P_l$ and the following products after the indicated subtractions.
\[
\begin{gathered}
 (19,186)',(19,187)',(25,186)',(35,185)',(37,185)',\\
 (39,185)',(39,186)',(44,185)',(48,185)',(49,185)' .
\end{gathered}
\]
These ranks are obtained by ordinary scalar products for the
projectives, and evaluation on regular classes for the sums
with dual characters. By the same dimension bound as for $204$
each enlargement thus gives just one new orbit.
The covers $P_j,P_S$ exclude $j,S$ from both new reductions.
The products $(41,186),(41,185),(54,185)'$ vanish on both
and pair positively with $Y_0$, with $U_0,H$, and with both
$V,T$, respectively. Also $((192+202)\otimes4)_{73}$ has
coefficients $1,0,1$ at $185,199,210$. Thus $X$ is absent
from $199$ and occurs at most once on $210$. The differences
$199-200,210-211$ are independent on regular classes. Hence
the two new orbits are distinct pairs. The self-dual products
$(35,186),(190,8)$ vanish at $185$ and have coefficient $1$
at $199,210$, respectively. Thus each new reduction contains exactly
one of the two simples, with multiplicity $1$, and
\[
       199^0=A,\quad 200^0=A^*,\quad
       210^0=J+\delta X,\quad211^0=O+\delta X,
       \qquad \delta\in\{0,1\},
\]
up to interchange within each pair.
Since $(190,8)$ contains $P_J,P_O$ and has coefficient $2$
at $221$, $n\le1$.
For $A,A^*$ let $m,a$ be their multiplicities on $221,226$.
In $((202+222)\otimes2)_{73}$ the earlier summands are
$P_S,P_A,P_{A^*},P_U,P_W,3P_Z$ by the coefficients through $211$.
Writing $p',c'$ for the multiplicities of $P_B,P_C$,
the coefficients of $221,226$ therefore give
\[
       4=3+v+2m+p',\qquad 2=v+2a+p'+c' .
\]
Thus $2m\le1$ and $v+p'=1$, so $2a\le1$ as well.
This gives $m=a=0$. Restricting $P_j,P_l$ leaves the constituents
$221$ and $221+226$, respectively, giving the asserted
classes of $K,Y$.

By Appendix~\ref{app:spinmarks}, $\Ext^1(M_i,M_j)=0$
for all omitted indices. Thus the Hom dimensions are the ordinary
scalar products on the remaining constituents.
Indeed all these modules have lifts, and the coefficient exact
sequence and Nakayama's lemma show that all homomorphisms lift.
For example $K$ is self-dual and $\End(K)=k$ since only $221$
survives in its lift. The stable endomorphism algebra of $N$ has dimension $2$ with a
nonzero endomorphism of square zero factoring through $K$.
The stable endomorphism algebra is therefore local. Hence $N$
is indecomposable since it has no projective summands.
It has $2+d\le3$ factors $B$ and is self-dual.

In the full block let $B_i=\Omega^i L_\beta$, where
$\beta$ is the Brauer quotient of $Y_0$ at $Q$ of degree $52$
and $L_\beta$ has vertex $Q$ and Brauer quotient $P_\beta$.
Let $G=2.\mathbb{B}$. Take syzygies using projective covers over $\OO=W(k)$ and use the same notation
after reduction, since projective covers reduce to projective covers.
For each such simple $u$ of $\Norm_G(Q)/Q$,
$\Omega^2 L_u\simeq L_{\omega u}$, where $\omega$ gives the
action of $\Norm_G(Q)$ on $Q$ by conjugation, by the calculation
at the beginning of Appendix~\ref{app:spinmid}.
Thus the indices can be taken modulo $12$.
In the table in Appendix~\ref{app:spinodd}
the omitted simple modules occurring in the heads are $Y_0$
at $0,11$, $U,W$ at $4,7$ and $H$ at $5,6$, each once.
By Appendix~\ref{app:spinline} the characters of $B_0,B_6$
are $186+194,188+196$,
respectively, so their restrictions vanish. Thus $eB_1=N$
and $eB_7=M_H$. If the head of a module $M$ contains no
omitted simple module, all summands of its projective cover
$P$ restrict to projectives. The kernel remains in the radical
since $e(\radm A)e=\radm(eAe)$ for the block algebra $A$
and $P$ is a summand of a sum of copies of $Ae$.
The restriction of the cover is therefore minimal.

\enlargethispage{2pt}
Here are the details of the calculation for
$J,O$. One of these simples occurs once in each of the heads
of $B_2,B_3$, the other once in each of the heads of $B_8,B_9$.
Neither occurs at any other index modulo $12$. For $\psi=210$
or $211$ take an $\OO$-lattice $D_\psi$ with character $\psi$.
This is possible since $\psi$ has conductor $19$ and occurs once
in the projective $(190,8)$.
Its reduction has just one composition
factor other than $X$, namely the corresponding simple
module over $\psi$. Write $a,\beta,c$ for the simple modules
of $\Norm_G(Q)/Q$ of degrees $20,52,128$ chosen above. For $i=0,1$ and $0\le r<6$ let
\[
 u_{ri}=[\widehat{\mathrm{H}}^i(Q,D_\psi):\omega^r\beta].
\]
By adjunction at $Q$ the stable homomorphisms of lattices $B_{2r+i}\to D_\psi$
form a space of dimension $u_{ri}$ over $k$. Since this
space is a quotient of the lattice of maps and is killed
by $7$, the multiplicity of $\psi$ in $B_{2r+i}$ is at
least $u_{ri}$.

The stable homomorphisms from
$\OO[G/Q]$ to a lattice $D$ are $D^Q$ modulo the norm,
with the action of $\Norm_G(Q)/Q$ induced by right translation
on the $Q$-fixed cosets.
For maps in the other direction use the perfect pairing
with the corresponding Tate group of the dual lattice.
This pairing follows on the three types of $\OO Q$-lattices
in Appendix~\ref{app:th}. Only the trivial summands contribute
in degree $0$, where the pairing reduces to evaluation modulo
$7$. Composition in the stable category between summands of $\OO[G/Q]$
corresponds to composition on these Tate cohomology groups, since
the fixed cosets give the regular module of $\Norm_G(Q)/Q$. Thus a
projective summand of $\widehat{\mathrm{H}}^0(Q,D)$ splits the corresponding
summand of $\OO[G/Q]$ off $D$. The section and retraction compose to the
identity modulo projectives, hence to a unit on the
indecomposable summand. Apply this also to $\Omega^{-1}D$
for $\widehat{\mathrm{H}}^1(Q,D)$. The two splittings can be combined,
since $\widehat{\mathrm{H}}^1(Q,B_{2r})=0$ for every $r$, and likewise for
each $L_u$. For a lattice in block $73$ these groups lie over the local block
of $\Cent_G(Q)/Q$ in Appendix~\ref{app:inclusion}. Indeed the block idempotent
acts through its Brauer image, as the nontrivial $Q$-orbits
give relative traces and $7$ acts by zero. Thus the only
possible simple factors are the twists of $a,\beta,c$.

Let $d_0,f_0$ be the Brauer quotients at $Q$ of the lattices
of characters $2,3$ inflated from the Baby Monster. For $d_0$ use the
restriction to $Q$ as a permutation lattice and the simple
Brauer quotient of degree $10$ in
Appendix~\ref{app:spinline}. By the symmetric square calculation
for the local simple modules in Appendix~\ref{app:sevm9},
the second lattice is also permutation on $Q$ and $f_0$ is
simple of degree $19$. It is character $5$ of the Brauer
table of $2^2.\mathrm{L}_3(4).2^2$ in \cite{CTblLib}, as checked for
all possible paths in Appendix~\ref{app:spinodd}.
Projecting to the local block of $\beta$ gives
\[
 d_0\otimes c=a\oplus P_\beta\oplus 2P_c,\quad
 d_0\otimes\beta=a\oplus\beta\oplus P_c,\quad
 f_0\otimes\beta=a\oplus c\oplus P_\beta\oplus P_c ,
\]
where the projective covers in this formula are local.
Here are details of the local calculation. Use either order
$(36,39,41,37,38,42)$ or $(37,38,42,36,39,41)$ for
$a,\beta,c,\omega^3a,\omega^3\beta,\omega^3c$ as in
Appendix~\ref{app:spinline}. The split product
$(\chi_2\chi_{185})_{73}$ above gives $d_0\otimes a=a+\beta+c$
on this block, selecting characters $21,22$ for $d_0$.
Multiplying Brauer characters gives the three vectors
\[
 (1,2,4,1,2,1),\qquad (1,1,2,0,1,0),\qquad (1,2,3,1,1,1).
\]
To determine the summands, restrict to the normaliser of a
Sylow $7$-subgroup of $2^2.\mathrm{L}_3(4).2^2$. As in
Appendix~\ref{app:sevm9}, it is $(7{:}6)\times D_8$, obtained
by centralising the involution in the factor $\mathrm{PSL}_2(7)$
of the corresponding normaliser in $\mathrm{He}{:}2$.
Since the Sylow subgroup has order $7$,
restriction preserves the Green correspondent up to projectives.
On the faithful part the $D_8$ factor acts by its simple of
degree $2$, and on the inflated part by linear characters.
Thus degrees modulo $7$ give lengths $3,5,1$ on $7{:}6$
for $a,\beta,c$ and $3,5$ for $d_0,f_0$. The uniserial
module of length $h$ with head $\omega_0^j$, where $\omega_0$
gives the action of $C_6$ on $C_7$ in $7{:}6$, is self-dual exactly
when $2j+h-1=0\bmod 6$. The six self-dual simples above
therefore exhaust the self-dual nonprojective possibilities
on the faithful part. The tensor products of Jordan blocks of
sizes $(3,1),(3,5),(5,5)$ have sizes $3$, then $3,5,7$, then
$1,3,7,7,7$, by taking ranks of powers of the generator minus
$1$. The distinct lengths less than $7$ force each nonprojective
summand to be self-dual. Subtracting the possible simples
of these lengths from the three vectors and requiring
the remainders to be nonnegative integral combinations of the columns
of the Cartan matrix of the path gives precisely the decompositions above.

Tensoring $D_\psi$ by either lattice tensors its Tate groups
by the corresponding Brauer quotient, since the lattices are
permutation lattices on $Q$. A projective summand of a
subquotient splits off by projectivity and injectivity.
By ordinary scalar products $(\chi_2\psi)_{73}$ and
$(\chi_3\psi)_{73}$ each contain $\psi$ once. Thus no twist
of $c$ occurs in either Tate group, since the first product
would give two summands each containing $\psi$. Indeed the
same lower bound by adjunction holds for $c$ in place
of $\beta$. For $f_0\otimes\beta$ the $u_{ri}$ copies
of the corresponding twisted $P_\beta$ give $u_{ri}$ copies
of $B_{2r+i}$, each containing $\psi$ at least $u_{ri}$ times.
Thus $\sum_{r,i}u_{ri}^2\le1$.
On a generator of $Q$ the value of $\psi$ is $-72$, the
difference $\dim\widehat{\mathrm{H}}^0(Q,D_\psi)-\dim\widehat{\mathrm{H}}^1(Q,D_\psi)$.
As the remaining
factors have degree $20$,
\[
              -72\equiv52\sum_r(u_{r0}-u_{r1})\pmod {20}.
\]
Hence the only nonzero entry is $u_{r1}=1$ for some $r$.

By the second local product $\Omega^{2r+1}L_c$ occurs in
the projection of $\chi_2\psi$. This product omits
$209,221,231$. The shifts $1,11$ have
character $231+240$ and $5,7$ have character $209+221$,
by subtraction from $P_{U_0},P_j$ using the heads and socles
of $L_c,L_{c'}$.
Thus $r=1$ or $4$. Duality on $\widehat{\mathrm{H}}^1$ exchanges
$r$ and $-1-r$ modulo $6$, interchanging these choices.
Indeed cup product with the dual lattice pairs the two first
Tate groups perfectly into $\mathrm{H}^2(Q,\OO)$ of character
$\omega^{-1}$. Only the cyclotomic summands contribute, for
which this is the periodicity pairing by the augmentation
sequence of $\OO Q$.
The coefficient sequence for multiplication by $7$ gives
the two consecutive indices $2r,2r+1$ after reduction.
Indeed, write $h_t=[\widehat{\mathrm{H}}^t(Q,D_\psi):\beta]$. Then
$h_{2r+i}=u_{ri}$ by $\Omega^{2r}L_\beta\simeq L_{\omega^r\beta}$
and adjunction. Multiplication by $7$ kills Tate cohomology, so the
multiplicity of $\beta$ in degree $t$ after reduction is $h_t+h_{t+1}$.
The only other possible composition factor $X$ has
Brauer quotient $a$ and contributes zero at $\beta$ in
every degree by
adjunction. Thus the same two indices hold for the simple
module over $\psi$. They are independent of the lattice
since every nonzero homomorphism from a module without projective
summands to a simple module survives in the stable category. This
gives the multiplicities in the heads of the $B_i$.

\par
\paragraph{The equality $n=0$.}
Assume $n=1$. Self-duality and $\End(K)=k$ force $K=J/B/O$,
naming its head $J$. Neither $J$ nor $O$ is a quotient or submodule of $N$.
The multiplicities of $B$ in the head and socle of $N$ agree
and are disjoint, since $N$ is self-dual, indecomposable and
nonsimple. Thus $[N:B]\le3$ gives $\dim\Hom(B,N)\le1$.
As $\Hom(B/O,N)=\Hom(B,N)$, the sequence
$B/O\to K\to J$, with $\dim\Hom(K,N)=1$ and $\Ext^1(K,N)=0$, gives
$\Ext^1(J,N)=0$. Thus $O$ occurs at $8,9$, since $\Ext^1(N,O)=0$
and $eB_2=\Omega N$. Restrict the cover at $B_7$ to obtain
\[
 0\longrightarrow eB_8\longrightarrow M_U\oplus M_W\oplus P
   \longrightarrow M_H\longrightarrow0.                         \tag{1}
\]
Here $P$ is the restriction of the projectives at the remaining
vertices in the cover, with neither $J$ nor $O$ in its head.
Since $B_8$ has no omitted simple quotient, its restricted cover
is minimal and $\dim\Hom(eB_8,O)=1$. The module
$M_H$ has no $B$ factor, so $\Hom(B/O,M_H)=0$ and
$\Ext^1(J,M_H)=0$ by the exact sequence $0\to B/O\to K\to J\to0$, since
$\Ext^1(K,M_H)=0$. Also $M_H,M_U$ have no $J$ submodule.
Indeed $K$ surjects onto $J$ and has no map to either module,
since neither cover contains $221$. Dualising and
applying $\Hom(-,O)$ to (1) shows that $\Hom(M_W,O)$ has dimension
$1$. Thus $v=1$ by duality and $\dim\Hom(K,M_W)=v$.

For the pairs $W,j$ and $W,Y_0$, restriction gives isomorphisms
between the spaces of maps of projectives and the corresponding
spaces of maps on the corner, in both directions. Indeed the
stable homomorphisms vanish, so all homomorphisms factor through
projectives and lift by evaluation and duality. Every common constituent
survives, so the dimensions agree.

A nonzero $M_W\to K$ has zero component at $B$. If that
component were nonzero, so would be the corresponding component
of the dual map. Choose nonzero $a:P_B\to P_j$ and $c:P_j\to P_B$.
Each spans the corresponding space of maps and is nonzero at the
unique $B$ coordinate of $K$, by evaluation and duality. Thus
postcomposition by $c$ on maps $P_W\to P_j$
and precomposition by $a$ on maps $P_j\to P_W$ would both be injective
by the component at $B$. Dualising the former injection with
the symmetrising form gives a surjection $x\mapsto xc$ from maps
$P_B\to P_W$ to maps $P_j\to P_W$. But $ca$ is in the socle of
$\End(P_B)$, since its radical kills the one-dimensional space spanned by $a$.
Every such $x$ kills the socle of $P_B$, since otherwise the essential socle would
make $x$ a split injection. Thus
$xca=0$, contradicting the latter injection. Therefore $M_W\to K$
lands in $O$, and the opposite map factors through $J$. Both
products between $M_W,N$ via $K$ vanish by the absence of maps
from $O$ to $N$ and from $N$ to $J$.

At $221$ the projectives $P_W,P_j$ have just this constituent
in common since $v=1$, and the same holds for $P_l,P_{Y_0}$.
Thus $d(W,j)=d(l,Y_0)=2$. By the parity formula for the
three self-dual projective modules at $j,l,Y_0$ in
Appendix~\ref{app:spinmid} and the equality $d(j,l)=1$ above,
$d(j,Y_0)=1$. Choose integral maps attaining the four minima
for $W,j$ and $j,Y_0$. Both composites between $W,Y_0$
reduce to zero by the restriction isomorphisms. Hence both
are divisible by $7$ in the respective lattices of homomorphisms.
Their pairing under the symmetrising form is therefore divisible by $49$. But the only contribution is
at $221$, of valuation $2+1-2=1$. This excludes $n=1$.
Now $K=B$. Every map $M_W\to B$ factors through projectives
and hence vanishes, since a nonzero map would split the
projective cover of $B$ off $M_W$. Thus $v=0$.

\par
\paragraph{The multiplicity of $C$ in the head.}
By the calculation of the coefficient of $231$ in
Appendix~\ref{app:spinpivot}, $d=0$ independently of $b$.
The symbols $a,Y,N$ there denote $d,N,M_H$ here, respectively. That
argument uses the exclusions of $J,O$ from the head above
and of $A=199^0,A^*$ in Appendix~\ref{app:spinodd}.

Now let $a=\dim\Hom(N,C)$. To prove $a=0$, consider
the three ordinary components $240,241,245$. For the lattices of maps
$L_i=\Hom(\widehat P_i,\widehat P_{Y_0})$ let $g_r(L_i)$ be the length
of the quotient of the projection by the intersection at ordinary coordinate $r$.
The lattices of maps in the two directions pair perfectly, interchanging projection and intersection
under duality. When both multiplicities are $1$, $g_r=2-d(i,Y_0)$
with $d$ the sum of the minimum valuations in the two directions. At $241$ the sums for
$(B,Y_0),(B,C),(B,E)$ are $1,1,2$, respectively. For the first
value use $d(l,B)=1$, $d(l,Y_0)=2$ at $221$ and the two
common constituents $221,241$ of $P_B,P_{Y_0}$. Thus the sums for
$(C,Y_0),(C,E)$ are $2,1$. The latter is also $1$ at $245$ by
Lemma~\ref{lem:orderpair} applied to $P_C,P_E$. Since $g_{241}(L_C)=0$
and the only possible common constituents are $241,245$, the lattice
$L_C$ splits as the sum of its intersections with these
components. Its sublattice supported on $241$ is generated
by products through $B$. Indeed $d(C,B)+d(B,Y_0)=d(C,Y_0)$,
and composition gives the inequality between the corresponding
minima in each direction, so both inequalities are equalities.
Maps in the two directions
between $C,E$ attaining the minima at $r=241,245$ take the projection
of $L_E$ into this direct sum and then into the intersection of $L_E$,
with product of scalars equal to $7$ times a unit. Thus the
quotients of the projections by the intersections are killed
by $7$ and their dimensions are bounded by the respective
ranks $1,h$ of the projections. Hence
\[
         g_{241}(L_E)\le 1,\qquad g_{245}(L_E)\le h.
\]
For $240$ the sum $d(E,U_0)$ is $1$ by the proof of
the rank assertion in Appendix~\ref{app:spinpivot}.
The two maps attaining these minima can be chosen to give
a surjection onto $M_{U_0}$ and an injection from $M_{U_0}$
on restriction, since this module has simple head and socle $E$
by the calculation of the first cover in Appendix~\ref{app:spinmid}.
In each space of maps modulo $7$, attaining the minimum and
giving the required surjection or injection are nonempty open
conditions. Indeed the latter maps lift by evaluation or duality,
and attaining the minimum excludes a
proper linear subspace. The field $k$ is infinite.
The resulting maps into $L_E$ and its dual from $L_{U_0}$
and its dual are injective modulo $7$. Indeed restriction
for maps between $P_{U_0}$ and $P_{Y_0}$ is an isomorphism
in both directions by vanishing of the stable homomorphisms
and equality of dimensions. By saturation and rank the images
fill the lattices supported on $240$. Their pairing is the perfect pairing
multiplied by $7$ times a unit, giving $g_{240}(L_E)=1+h$.

The quotient of $L_E$ by the sum of its intersections with
the three components maps onto the quotient of the projection
at $240$ by its intersection and embeds in the sum of the
two other quotients. Thus $1+h\le g_{241}(L_E)+g_{245}(L_E)
\le1+h$ and both bounds are equalities.
Equality at $245$ gives the entire projection of $L_C$
there by products through $E$. This follows because multiplying back
gives $7$ times the projection of $L_E$, now equal to its
intersection. Hence the intermediate image equals the full
$245$ component of $L_C$, since the map back to the source is injective
on that component. For $h=0$ this component is zero.
The $241$ component can be corrected through $B$. Thus every vector
at $C$ in $N$ is generated through other vertices of the corner,
since precomposition through $P_B,P_E$ acts through radical
maps after reduction. This proves $a=0$.

\par
\paragraph{Absence of loops at $J,O$.}
The aim is to prove $\Ext^1_\Lambda(J,J)=\Ext^1_\Lambda(O,O)=0$
for the corner $\Lambda$ of block $73$ on twelve vertices.
By the calculation in dimension $422$ below, for the algebra
on the other side the commutator subspace has codimension $16$.
The first claim is that $\dim \Zent(\Lambda)=16$. Both algebras are symmetric,
so the dimension of the centre is the codimension of the commutator
subspace. Their Cartan determinants have absolute value $995$,
the order of the stable Grothendieck group, hence are prime to $7$.
The stable equivalence of Morita type induces an isomorphism of stable
centres. On each side the dimension lost on passing to the stable
centre is the rank of the Cartan matrix over $k$, here $12$, by
the argument in Appendix~\ref{app:fischer}, \S3, for the corner
with six simple modules. Thus the centres have equal dimension.

Lift $\Lambda$ by lifting its idempotent over $\OO$.
The ordinary constituents of the corner are $199,200,210,211$ and the
twelve characters from $221$ onwards in the block. They have conductors
prime to $7$ and degrees prime to $7$, by the ordinary table.
Each occurs once in some lifted projective and is therefore split.
Write $D_0$ for the resulting $16$ by $12$ decomposition matrix,
$\tau_r$ for the matrix trace at character $r$, and
$w_r=49\chi_r(1)/|2.\mathbb{B}|\in\OO^\times$. Restriction
of the symmetrising form on the group algebra gives
$t=7^{-2}\sum_r w_r\tau_r$.
Taking an invariant lattice shows that the reduction of $\tau_r$
is the sum of the traces on the simple modules with
multiplicities in row $r$.
The kernel of the reduction of $D_0^{\mathrm{t}}$ has dimension $4$ since
$D_0^{\mathrm{t}}D_0$ is the Cartan matrix. It contains $\bar w$ by
integrality of $t$ on the idempotents. Choose $u_1,u_2,u_3$
whose reductions complete $\bar w$ to a basis of this kernel.
For $u$ in their span, $\psi_u=7^{-1}\sum_r u_r\tau_r$ is
integral by the description of the reduced traces.

The eight covers $P_B,P_C,P_E,P_F$ and the two pairs starting
at $223,229$ have multiplicity-free ordinary characters. For such a cover
with support $S'$ write $L$ for the endomorphism ring of its lift.
By Lemma~\ref{lem:orderpair}, $L$ contains $49\OO^{S'}$ and
the inverse image in $L$ of the radical of $L/7L$ is
\[
 \left\{7y:y\in\OO^{S'},\quad
               \sum_{r\in S'}w_r y_r\in7\OO\right\}.
\]
If $c\bar t+\bar\psi_u$ vanishes on all eight of these radicals,
evaluation at a vector with a single nonzero coordinate $49$ gives
$c=0$. Evaluation at $7y$ then gives
$\bar u_r=\lambda\bar w_r$ on each support. These supports are
connected by intersections and cover all twelve characters from
$221$ onwards, so the same scalar works throughout. The other
four rows are unit rows on the four remaining columns.
Orthogonality to these columns gives the same proportionality
there. Hence $\bar u=0$ by the choice of basis.

Thus the four forms together with the traces on the twelve simple modules
form a basis of the linear forms vanishing on commutators.
A loop at $J$ or $O$ would give a nonzero such form supported at
this vertex. Indeed extend a nonzero functional on the corresponding
diagonal component of the radical modulo its square by zero on the
idempotents and the other components. This kills commutators
and vanishes on all eight radicals, so it would be a linear
combination of the traces on the simple modules. These vanish
on the entire radical, a contradiction.

\paragraph{Eliminating $b>0$.}
In dimension $422$ the modules corresponding to $K,Y$ are $13,13/14/13$.
This calculation precedes the deletion of $13$. Under the normalised
functor from the algebra on twelve vertices for $F_4(2){:}2$ to the
corner of block $73$, the image of $13/14/13$ is $Y$ itself.
As in the argument with the head and socle maps in
Appendix~\ref{app:spinline}, the correspondence of $13$ with $B$
gives one-dimensional spaces of homomorphisms to and from $B$,
nonzero in the stable category. The simple middle factor $14$ thus excludes any
projective summand in the image. Consequently
\[
 R_1=\ker(Y\to B)/\im(B\to Y)
\]
is the image of $14$, with class $C+b(J+O)$. It is
self-dual since the two maps are unique up to scalar. Deleting $13$ and $B$
preserves its endomorphisms, since $R_1$ has no $B$ factor.
On this smaller corner $R_1$ is the restriction of $P_l$ and
corresponds to the simple $14$. Its first self-extensions vanish
by the absence of a loop at $14$ after deleting $13$. Only character
$226$ survives, so lifting endomorphisms gives $\dim\End R_1=1$.
Every self-extension on the preceding corner still has no composition factor $B$,
so $R_1$ was rigid there too.

Suppose $b>0$ and order $J,O$ by occurrences at $2,3$ and $8,9$
respectively. The head of the nonsimple self-dual module $R_1$ can
involve just one of these two simples. A self-dual constituent or both
$J$ and $O$ would give a nonzero noninvertible endomorphism.
Use (1), which was obtained by restricting the cover of $B_7$
and holds independently of $n$. The projective $P$ has neither
$B$ nor $C$ in its head. Indeed, each
simple quotient of $B_7$ with nonzero restriction is a
quotient of $eB_7=M_H$ after restriction, and neither $P_B$ nor
$P_C$ shares a constituent with $P_H$. The table for the restricted covers gives
$\Hom(M_U\oplus M_W,R_1)=0$ by lifting to $\ker(Y\to B)$ using
$\Ext^1(M_U\oplus M_W,B)=0$ and then using the absence of common constituents with
$Y$. Also $\Ext^1(M_H,R_1)=0$, since $\Hom(M_H,B)=0$,
$\Ext^1(M_H,Y)=0$ and $\Ext^2(M_H,B)=0$. The last vanishing
is obtained by applying the formula for $\Ext^1$ in
Appendix~\ref{app:spinmarks} to $\Omega M_H,M_j$. Since $P$
also misses $J,O$ in its head, application of $\Hom(-,R_1)$
to (1) gives
$\Hom(eB_8,R_1)=0$. Yet $eB_8$ surjects onto $O$, forcing
$\soc R_1=J^u$.

$\Ext^1(eB_8,J)=0$ since $B_8,B_9$ have no deleted simple module in their heads and
$B_9$ does not contain $J$ in its head. Any $O$ submodule of $R_1/J^u$ would
allow $eB_8\to O$ to lift into $R_1$, impossible. There is no $J$
submodule either, since $\Ext^1(J,J)=0$ and $J^u$ is the
whole socle of $R_1$. The only possible socle of $R_1/J^u$ is
therefore its unique copy of $C$.
So $\hd(\radm R_1)=C$ by duality. The inclusion spans
$\Hom(\radm R_1,R_1)$ because a generator at the unique $C$
coordinate determines every map. Thus restriction of the
identity already spans this space. Applying $\Hom(-,R_1)$ to
the exact sequence for the quotient by the radical and using rigidity gives
$\Ext^1(O,R_1)=0$. Since $\Hom(O,R_1/J^u)=0$, the sequence with
submodule $J^u$ then gives $\Ext^1(O,J)=0$. An $O$ factor in $\radm^2R_1$ would give
a simple $O$ submodule. Indeed the cyclic submodule generated by
a vector at $O$ has simple head $O$ and cannot have a second
layer, since $C$ is absent and there are no extensions from $O$
to $J$ or $O$. This contradicts the socle. Thus
$R_1=O^b/C/J^b$ by the absence of a loop at $J$.

The correspondence with the simple $14$ for $F_4(2){:}2$ gives dimensions $1,0$ for
$\Ext^i(N,R_1)$ at $i=1,2$, since $14$ has multiplicities $1,0$
in the heads of the first two syzygies of the module corresponding
to $N$, as the calculation below shows.
Also $\Ext^3(N,J)=0$ since $eB_4=\Omega^3 N$ and
the cover of $B_4$ has no quotient $J$ even after restriction. Indeed its
only deleted projectives are at $U,W$ and their restrictions have no
maps to $J\subset R_1$.

\par
The multiplicities of $J,O$ give $\Hom(N,J)=\Hom(N,O)=0$ and
$\dim\Ext^i(N,J)=1$, $\Ext^i(N,O)=0$ for $i=1,2$.
Every map $N\to R_1$ lifts to $\ker(Y\to B)$, since
$\Ext^1(N,B)=0$, and $\Hom(N,Y)$ is exhausted by maps into
$B\subset Y$. Thus $\Hom(N,R_1)=0$. The quotient $R_1/J^b$ has
the same $\Ext^i(N,-)$ as $C$ for $0\le i\le2$, by applying
$\Hom(N,-)$ to the sequence with submodule $C$ and quotient
$O^b$. Applying $\Hom(N,-)$ to $0\to J^b\to R_1\to R_1/J^b\to0$
now gives, with $t=\dim\Ext^1(N,C)$,
\[
  0\longrightarrow k^a\longrightarrow k^b\longrightarrow k
   \longrightarrow k^t\longrightarrow k^b\longrightarrow0,
       \qquad \Ext^2(N,C)=0 .
\]
Since $a=0$ and $b>0$, injectivity of $k^b\to k$ gives
$b=1$, and exactness then gives $t=1$.

\paragraph{Restriction to the cyclic subgroup.}
The multiplicities of $B,C$ in the heads of $B_1,B_2,B_3$ are
$(1,0,0)$ and $(0,1,0)$. Indeed these are the dimensions of
$\Ext^i(N,B)$ and $\Ext^i(N,C)$ for $i=0,1,2$.
For $B=M_j$ use the vanishing of $\Ext^1(N,M_j)$ and
$\Ext^2(N,M_j)$ in Appendix~\ref{app:spinmarks} and the common
ordinary constituent $221$ of $P_{Y_0}$ and $P_j$ on the corner.
Neither occurs in $B_0,B_6$ or in the head of $B_7$. For a
self-dual simple $D$, duality followed by Tate duality
for symmetric algebras gives
\[
 \dim\sh(B_i,D)=\dim\sh(D,B_{-i})=\dim\sh(B_{-1-i},D).
\]
The full sets of indices are therefore $\{1,10\}$ and
$\{2,9\}$ for $B,C$, respectively.
For a module $D$ of the full block let $\nu(D)$ count the composition
factors $\omega^r\beta$ for $0\le r<6$ on restriction to
$\Norm_G(Q)$, with these simples inflated from the quotient by $Q$.
Let $x$ be the truncated logarithm of a generator of $Q$ and set
\[
  L_j=(\ker x\cap x^{j-1}D)/(\ker x\cap x^jD),\qquad
  \lambda_{jr}=[L_j:\omega^r\beta]\quad(1\le j\le7).
\]
The action on $x$ is by $\omega$. Since the norm has image
$x^6D$, the following identities hold in the Grothendieck group.
\[
 [\widehat{\mathrm{H}}^0(Q,D)]=\sum_{j=1}^6[L_j],\qquad
 [\widehat{\mathrm{H}}^1(Q,D)]=\sum_{j=1}^6[\omega^{-j}\otimes L_j].
\]
Indeed evaluation of a cocycle at the generator induces an
isomorphism from $\widehat{\mathrm{H}}^1(Q,D)$ to $\omega^{-1}\otimes(\ker x^6/xD)$. Filter
$D/xD$ by the images of $\ker x^j$. Multiplication by $x^{j-1}$
induces an isomorphism from the $j$th quotient, twisted by $\omega^{j-1}$, to
$L_j$. For if $x^{j-1}v=x^jw$, then $v-xw\in\ker x^{j-1}$.
The filtration of $x^iD/x^{i+1}D$ has the same pieces with
$j>i$, twisted by $\omega^i$. Thus
\[
 \nu(D)=\sum_{j=1}^7j\sum_r\lambda_{jr}.
\]
For $D$ simple, each occurrence counted by $\lambda_{jr}$ with
$j<7$ contributes at indices $2r,2(r-j)+1$ modulo $12$
in the heads of the $B_i$, by adjunction at $Q$. In each of
the following cases there is just one even and one odd
index, determining $j\in\{1,\ldots,6\}$ and hence $\nu(D)$
modulo $7$.
\[
 \begin{array}{c|ccccc}
 &Y_0&B&C&J&O\\\midrule
 \text{length}&1&5&3&6&6 .
 \end{array}
\]
Of the deleted simples only $Y_0,H,U,W$ occur in the heads
of the $B_i$. Among these only $Y_0$ occurs in $P_l$, once,
by the intersections with $198+221+226$ since $v=0$. The
restriction of $P_l$ to the corner has class $2B+C+J+O$.
Thus
\[
 \nu(P_l)\equiv1+2\cdot5+3+6+6=26\not\equiv0\pmod7 .
\]
But $P_l$ is free on $Q$, so only $j=7$ contributes to $\nu(P_l)$.
This contradiction excludes $b>0$.

\paragraph{Conclusion.}
$n=b=0$. On the twelve vertices $K=B$ corresponds
to $13$. On deleting this pair the restriction of $Y$ is $C$
and that of $13/14/13$ is $14$. The argument on restriction to
corners now gives all fourteen pairs simultaneously.

\par
\paragraph{Verification of the modules and maps.}
Obtain the twelve pairs from the original multiplication
tables, including the product of the six extension classes and the tables for maps between
restricted covers. Then follow $K$ and $Y$ simultaneously
to the algebra of dimension $422$. From dimension $298$
onwards, also follow the simple $14$ before deletion of
$13$. First apply left mutation at $11,17$ without shifting the
tilting complex. This takes the algebra of dimension $592$ to one of dimension $579$.
To reach dimension $298$, apply
\[
 L(10,12,15,17,19,20,21,22,23),\ R(10,20),\ L(21,22),
\]
then right mutation at $17,15$ and left mutation at $11$, in both
cases without shifting the tilting complex.
To reach dimension $422$, apply
\[
\begin{gathered}
 R(10,11,12,15,21,22,23),\ R(11,12,20,21,22),\\
 L(10,11,12,15,17,20,22),\ R(11,12,15,17,20,21,22),\\
 L(10,11,12,15,17,20,21,22,23).
\end{gathered}
\]
In all three algebras the pair is $13,13/14/13$.
The table gives the dimension and Cartan determinant in each case.
\[
\begin{array}{c|ccc}
 &\text{before}&\text{delete }13&\text{delete }13,14\\\midrule
 \text{first}&579,\ 995&465,\ 680&308,\ 480\\
 \text{second}&298,\ 995&289,\ 680&263,\ 480\\
 \text{third}&422,\ 995&413,\ 680&294,\ 480 .
\end{array}
\]
For the algebra $A$ of dimension $422$, $\sum_i\dim e_iAe_i=72$.
The span of the commutators $xy-yx$ with $x,y$ ranging over bases
of $e_iAe_j,e_jAe_i$, respectively, has dimension $56$.
The commutator subspace thus has codimension $16$, since
the spaces $e_iAe_j$ for $i\ne j$ consist of commutators with
idempotents. Modulo the square of
the radical after deletion of $13$ there is no loop at $14$.
Before deletion the successive heads of the projective
resolution of the module corresponding to $N$ are
\[
        13+19,\qquad12+14,\qquad12+17+21+23 .
\]

To recover the twelve corresponding modules over the original
algebra for $F_4(2){:}2$, reverse the mutations on the stable
categories, removing projective summands each time.
For the corner defined by $f$, recover a module
$M$ from $fM$ as the image of the natural map
\[
 Af\otimes_{fAf} fM\longrightarrow\Hom_{fAf}(fA,fM).
\]
Indeed before deletion no simple being omitted occurs in the
head or socle of a module still to be followed, by adjunction.
Thus evaluation onto $M$ is surjective and the map from $M$
to the coinduced module is injective. For verification in the
order $4,6,1,2,5,16,7,18,8,24,9,3$ the original lengths are
\[
       1,1,1,3,1,1,3,1,5,20,26,26 .
\]
Applying the mutations forwards gives the indicated simples at
deletion and zero multiplicities in the heads and socles of
the other modules at the vertices being omitted.
For the heads of the syzygies see Appendix~\ref{app:spinodd}.
The lift to a derived equivalence after these two further deletions is proved separately.
\par\endgroup

\clearpage\section{Restriction of the twelve projective covers}\label{app:spinmarks}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
Use the stable equivalences and the first twelve pairs of
Appendix~\ref{app:start} for block $73$ of $2.\mathbb{B}$ at $7$. In a
basic algebra of this block let $e$ be the sum of the
primitive idempotents at the twelve remaining vertices, and let
$\Lambda$ be the corner at $e$. Write $M_i=eP_i$ for the
restriction of the projective cover of a deleted simple $i$.
For an ordinary irreducible character $t$ let $d_{ti}$ be its multiplicity in the
character of the lift of $P_i$. Let $\mathcal{R}$ consist of
the characters $t$ with $d_{ti}\ne0$ for some remaining vertex $i$.
For all deleted vertices $i,j$,
\[
\boxed{
   \Ext^1_\Lambda(M_i,M_j)=0,\qquad
   \dim\Hom_\Lambda(M_i,M_j)=\sum_{t\in\mathcal{R}}d_{ti}d_{tj}.
}
\]
In particular, for the deleted simple $j=(194-186)^0$,
\[
  \dim\Hom_\Lambda(M_i,M_H)=d_{231,i},\qquad
  \dim\Hom_\Lambda(M_i,M_j)=d_{221,i}.
\]
Indeed among the constituents of the two projective characters
$188+196+201+204+231$ and $194+198+209+221$, only $231$
and $221$, respectively, survive restriction.

\paragraph{Homomorphisms in the stable category.}
$M_S=0$ since none of the constituents $195,196,204$ of $P_S$
survives. For the other indices the following lengths are those
of the corresponding modules without projective summands over
the algebra of dimension $592$ for $F_4(2){:}2$, before the further
mutations of Appendix~\ref{app:start}.
\[
\begin{array}{c|rrrrrrrrrrr}
i & X & Y_0 & U_0 & H & U & j & Z & l & W & T & V\\\hline
\ell &74&39&9&40&17&3&26&7&33&41&25
\end{array}
\]
For these eleven modules the stable endomorphism algebras have
dimension $1$ except at $Y_0,U_0$, where the dimension is $2$.
For distinct indices the spaces of stable homomorphisms have dimension $1$
in both directions for the following pairs.
\[
\begin{gathered}
 (X,H),\ (X,T),\ (X,V),\ (Y_0,j),\ (U_0,H),\\
 (H,U),\ (H,W),\ (H,T),\ (H,V),\\
 (j,Z),\ (j,l),\ (W,T),\ (W,V),\ (T,V).
\end{gathered}
\]
For all other pairs of distinct indices these spaces vanish. Of the composites of two
nonzero stable homomorphisms $M_i\to M_{i'}\to M_i$ with $i\ne i'$, only
those for $(i,i')=(Y_0,j),(U_0,H)$ are nonzero. Each has square
zero since the composite in the reverse order vanishes.

\par
\paragraph{Restriction of the projective covers.}
For $F_4(2){:}2$ take the projectives at $4,6,1,2$ in the
algebra of dimension $507$ just before deleting these four vertices. For
$5,16,7,18,8,24,9,3$ take each projective just before the
corresponding deletion. Restrict at that step and follow the
modules through the subsequent mutations and restrictions,
removing projective summands.

At each deletion use \cite[Lemma~3.4]{ar14127301} for the stable equivalence of Morita type
on the corners. The omitted simples correspond in both directions.
The algebras are split symmetric with no semisimple summands,
as in the restriction argument of Appendix~\ref{app:start}.
By that argument, the restrictions of the projective covers of the omitted
simples correspond in the stable categories. The same tensor identity applies
to the restrictions of earlier covers since no projective
summand over an omitted vertex is introduced on applying the
normalised functor to a module without projective summands.
The stable homomorphisms,
their compositions and the groups $\Ext^n$ for $n>0$ agree
under the resulting triangle equivalence.

To determine homomorphisms, choose
images of lifts of bases of the heads and impose, at each vertex,
the linear relations among the vectors obtained by applying paths.
For stable homomorphisms take the quotient by the span of compositions through
indecomposable projectives. For first extensions use the projective
cover $P(M)$ and the formula
\[
\dim\Ext^1(M,N)=
\dim\Hom(M,N)+\dim\Hom(\Omega M,N)-\dim\Hom(P(M),N).
\]
The formula follows by applying $\Hom(-,N)$ to the projective
cover sequence. For the eleven modules every entry is zero.
Applying the same formula with $M$ replaced by $\Omega M$ gives,
in particular, $\Ext^2(M_i,M_i)=0$ for every deleted vertex and
\[
 \Ext^2(M_H,M_j)=\Ext^2(M_{Y_0},M_j)=0
\]
for the simple $j$ over $194$.

\paragraph{Integral lifting.}
Use a splitting modular system with complete discrete valuation
ring $\mathcal{O}$, uniformiser $\pi$, fraction field $K$ and residue
field $k$. Lift the primitive idempotents of the basic block algebra,
so $\Lambda$ lifts to an $\mathcal{O}$-order $L$ and the modules $M_i$ lift
to the restrictions $U_i$ of the corresponding projective lattices.
A resolution by finite projective $L$-modules stays a projective
resolution modulo $\pi$, since its syzygies and $U_i$ are
$\mathcal{O}$-free. Thus
\[
 \Ext^1_L(U_i,U_j/\pi U_j)=\Ext^1_\Lambda(M_i,M_j)=0 .
\]
The coefficient sequence gives surjectivity of multiplication by
$\pi$ on the finite module $\Ext^1_L(U_i,U_j)$, hence this group is
zero by Nakayama's lemma. The same sequence now gives
\[
 k\otimes_{\mathcal{O}}\Hom_L(U_i,U_j)\simeq\Hom_\Lambda(M_i,M_j).
\]
The dimension is therefore the $\mathcal{O}$-rank of $\Hom_L(U_i,U_j)$.
After extension to $K$, restriction vanishes precisely on the simple
components outside $\mathcal{R}$. On each remaining component
the ordinary simple restricts to the unique simple of its matrix
corner, with the same multiplicities. This proves the
formula, including the case where a restricted cover is zero.

\par\endgroup

\clearpage\section{The projective cover of the second syzygy of \texorpdfstring{$L_c$}{the module for c}}\label{app:spinmid}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\newtheorem*{Appspinmidclaim}{Claim}
Let $G=2.\mathbb{B}$, $k=\overline{\mathbb{F}}_7$ and $\OO=W(k)$.
Use the first twelve pairs and the projective characters of
Appendix~\ref{app:start}, with $e$ the sum of the remaining
primitive idempotents. Let $Q$ be a subgroup of order $7$ in
a defect group of block $73$. Write $N_Q=\Norm_G(Q)$,
$\overline N_Q=N_Q/Q$ and $\omega$ for the character giving the
action on $Q$, so $gxg^{-1}=x^{\omega(g)}$ for a generator $x$ of $Q$.
For a simple $u$ of $\overline N_Q$ let $L_u$ be the indecomposable
trivial source module of vertex $Q$ whose Brauer quotient is the
projective cover of $u$, as in \cite[Theorem~3.2]{Broue85}.
Use the same notation for its trivial source lift. Let $c$
be the simple $\overline N_Q$-module of degree $128$ corresponding
to $187^0$, and set $C_i=\Omega^i L_c$ with character $\chi_i$.
Take the syzygies in a minimal projective resolution over $\OO G$
and denote their reductions also by $C_i$.

The character $\omega$ has order $6$ since $G$ has just one
class of elements of order $7$ by \cite{CTblLib}. In
$\overline N_Q=C_3\times (2^2.\mathrm{L}_3(4).2^2)$, as determined in
Appendix~\ref{app:spinline}, the central
$C_3$ acts nontrivially on $Q$, since the other factor
has no quotient of order $3$. The inverse image of the central
$C_3$ has order $21$, so contains an element of order $3$.
It acts by conjugation on each coset of $Q$ as an affine map
with linear part different from $1$, hence has a unique fixed
point there. Its centraliser thus gives a complement.
As a generator of the radical of $kQ$ take
$r=\sum_{h=1}^6(-1)^{h-1}(x-1)^h/h$.
It transforms by $\omega$ by the logarithm identity modulo $(x-1)^7$.
For a projective cover $P_u$ over $k\overline N_Q$, induction
from the complement gives the projective $kQ\otimes P_u$.
Multiplication by $r$ maps $kQ\otimes(\omega\otimes P_u)$
onto the kernel of the augmentation $kQ\otimes P_u\to P_u$.
The kernel of multiplication by $r$ is $r^6\otimes(\omega\otimes P_u)$ and $r^6$ is invariant.
Inducing to $G$ gives $\Omega^2 L_u\simeq L_{\omega u}$ in the stable category.
Indeed the induced module of the inflated $P_u$ is a summand of
$k[G/Q]$ with Brauer quotient $P_u$, by the fixed cosets.
Taking syzygies in minimal projective resolutions gives an
isomorphism of lattices over $\OO$. The second syzygy remains relatively $Q$-projective
by inducing a projective resolution over $\OO Q$. Its restriction
to $Q$ is permutation by the resolution of period $2$ of the trivial
lattice. Thus it is a trivial source lattice and is determined by
its reduction. In particular the indices may be read modulo $12$.
The modules $C_0,C_6$ correspond to $c,\omega^3c$.
By the calculation of $L_c,L_{c'}$ in Appendix~\ref{app:spinline},
their characters are $187+188,194+198$. All their composition
factors are deleted. Thus the table of heads in Appendix~\ref{app:spinodd}
and self-duality give the respective heads and socles $U_0,j$.
Subtracting from $P_{U_0},P_j$ gives
$\chi_1=231+240$ and $\chi_5=209+221$. Here the projective cover
of a module without projective summands is also the injective
envelope of its kernel, by minimality and symmetry.

No twist of $c$ occurs in the Tate cohomology of $Q$ in degrees
$0,1$ with coefficients in the lattices for $199,200,210,211$. For $210,211$ use
only the exclusion by tensoring with the lattice of character $2$ in
Appendix~\ref{app:start}. For $199,200$ use the first product
in Appendix~\ref{app:spinodd}, which is independent of the
present covers. By the coefficient sequence and periodicity the
same exclusion holds for the reductions in every degree, since
the twist after two syzygies is a power of $\omega$. By adjunction
at $Q$ there are no nonzero stable homomorphisms from any $C_i$ to these reductions,
or in the reverse direction by duality. In the reductions of $210,211$ the
possible additional copies of $185^0$ have the same vanishing since their
restriction to $Q$ is permutation with simple Brauer quotient
of degree $20$, and no twist of this quotient is a twist of $c$.
The long exact sequences of homomorphisms for the triangles of a
composition series in the stable category therefore give both vanishings
also for the simple modules over $210,211$. Nonzero maps to or from a
simple module survive in the stable category when the other module has
no projective summands. Thus none of the four simples occurs in a head or socle
of a $C_i$.

The table of heads in Appendix~\ref{app:spinodd} is computed on
the original algebra and uses no information about these covers.
Together with the projective characters in Appendix~\ref{app:start}
it leaves only $E,F$ in the head of $C_1$. This head contains $E$,
since otherwise the lift of a sum of copies of $P_F$ would map onto
the lattice $C_1$, whereas $231$ occurs in $\chi_1$ and not in $P_F$.
As $eC_0=0$, $eC_1=M_{U_0}$. This module is self-dual
and its endomorphism algebra has dimension $2$ by the restricted
character $231+240$ and Appendix~\ref{app:spinmarks}. In the stable category
the nonzero composite through $M_H$ has square zero, and the
endomorphism algebra still has dimension $2$. Thus the endomorphism
algebra is local. The module is nonsimple, so maps from its head
to its socle give endomorphisms independent of the identity.
If the head contains $u$ copies of $E$ and $v$ of $F$, these two
self-dual simples alone give $u^2+v^2$ such independent maps.
The quotient onto $E$ survives restriction. Hence $u=1,v=0$ in the
head of $M_{U_0}$. Since every
constituent of the head of $C_1$ survives, $P_E$ covers $C_1$.
Its restriction covers $M_{U_0}$, whose head and socle are both $E$.

In a minimal resolution the socle of $C_{i+1}$ equals the head
of $C_i$ up to isomorphism. Thus the table gives $Z$ once in the
socle of $C_5$ and no other deleted simple. Restricting
$0\to C_6\to P_j\to C_5\to0$ gives $eC_5=M_j$, since $eC_6=0$.
Its class is $B+n(J+O)$ in the notation of
Appendix~\ref{app:start}. The pair over $210,211$ is excluded,
so only $B$ remains to be considered.

At a common real-valued constituent of multiplicity $1$ use the
minimum valuations $m_{ij}$ for maps between the lifts of $P_i,P_j$
in that order and $d(i,j)=m_{ij}+m_{ji}$ of Appendix~\ref{app:start}, with
$v(7)=1$. The characters here have conductors prime to $7$
and degrees prime to $7$ by \cite{CTblLib}. Thus their values lie in
$\OO$, multiplicity $1$ gives split components, and the coefficients
of the matrix traces in the symmetrising form have valuation $-2$.
For distinct projectives $1\le d(i,j)\le2$. A single common
constituent gives $d=2$, and with two common constituents of
multiplicity $1$ the two sums are equal by the pairing argument of
Lemma~\ref{lem:orderpair}. For self-dual projective modules lift the
isomorphisms to their duals by projectivity and Nakayama's lemma.
On a fixed common constituent the resulting forms are scalar multiples
of one fixed form. Taking adjoints shows that $m_{ij}-m_{ji}$ is
the difference of the valuations of the two scalars. In particular,
for a fixed real-valued constituent of multiplicity $1$ throughout,
the sum of the $d$'s along a path has the parity of $d$ for its two ends.

At $221$, $d(j,B)=d(l,Z)=2$ from the unique common constituent
in each case, and $d(l,B)=1$ by Appendix~\ref{app:start}.
Hence $d(B,Z)=d(j,Z)=1$. Adding the differences of minima gives
\[
 m_{ZB}+m_{Bj}-m_{Zj}
   =\tfrac12\bigl(d(Z,B)+d(B,j)-d(Z,j)\bigr)=1.
\]
The product of maps $P_Z\to P_B\to P_j$ attaining the minima
has support only at $221$ and valuation $m_{Zj}+1=2-m_{jZ}$.
It survives reduction and then survives $P_j\to C_5$, since
the disjoint ordinary supports give $\Hom(P_Z,C_6)=0$ by projectivity. Thus the map
$P_B\to C_5$ is nonzero on the radical of $P_B$. Since $B$
occurs just once in $C_5$, this excludes $B$ from the socle.
It follows that $P_Z$
is its injective envelope. Subtraction now gives
\[
       \chi_2=\chi_4=241+245,\qquad \soc C_2=E,\quad \hd C_4=Z .
\]
By the table of heads, the exclusions above and the projective
characters in Appendix~\ref{app:start}, the only possible
constituents of $\hd C_2$ are $B,C,E,F$ and the two pairs over
$223,224$ and $229,230$.

\begin{Appspinmidclaim}
Up to interchanging the two ordinary characters $223,224$ there is a
simple $D$ with
\[
 P_D=223+\rho+241+245,\qquad\chi_3=223+\rho,\quad
 \rho\in\{238,239\}.
\]
In particular
\[
        \hd C_2=\hd C_3=\soc C_3=\soc C_4=D.
\]
For negative shifts the corresponding formulae hold after
dualising and interchanging the head and socle.
\end{Appspinmidclaim}

\paragraph{The common projective cover.}
The projective covers of $C_2,C_3$ have the same character
$\chi_2+\chi_3$ since $\chi_2=\chi_4$. They are isomorphic
by linear independence of the indecomposable projective
characters. Write $P$ for either cover. To prove its
indecomposability, use the two common constituents.

The two trivial source modules $C_2,C_4$ of vertex $Q$ have
Brauer quotients with different characters on the central $C_3$
of $\overline N_Q$, since these quotients are the projective
covers for $\omega c,\omega^2c$. Thus every map $C_2\to C_4$
factors through a projective. Indeed, on $k[G/Q]$ the basis
of maps indexed by the $Q$-orbits on $G/Q$ gives, modulo maps
through projectives, just the fixed cosets, since every other
orbit sum is a trace from $1$. Thus the space of stable homomorphisms
between summands is isomorphic to the space of homomorphisms between
their Brauer quotients.
Every such projective factorisation extends across
$C_2\hookrightarrow P_E$ and lifts along $P_Z\to C_4$ by
injectivity and projectivity of the intermediate projective.
Consequently composition gives a surjection
\[
                  \Hom(P_E,P_Z)\longrightarrow\Hom(C_2,C_4).
\]
The source has dimension $2$. The lattice of maps on the
right has rank $2$ by the common character $241+245$,
and its reduction embeds in the space of maps. The surjection
is therefore an isomorphism.

At $241$, $d(B,Z)=1$ by the calculation at $221$
and Lemma~\ref{lem:orderpair}, whereas $d(B,E)=2$. Thus $d(E,Z)=1$
at $241$ and hence also at $245$. By the same lemma, after
rescaling the two coordinates the lattice of homomorphisms from the
lift of $P_E$ to the lift of $P_Z$ has basis $(1,1),(0,7)$.
For class $2\mathrm{c}$
the scalars $|2\mathrm{c}|\chi(g)/\chi(1)$ of the class sum
on $241,245$ are $21,42$ modulo $49$, respectively, by \cite{CTblLib}.
Thus on reduction the first basis vector goes to $3$ times
the second and the second goes to zero. The isomorphism above
commutes with this action.

By minimality $\hd C_2$ and $\soc C_4$ have the same
multiplicities $m_i$ as the head of $P$. Hence
$\sum_i m_i^2\le2$. If $P$ were decomposable there would be
two distinct simple summands in its head and all maps
$C_2\to C_4$ would factor through the head of $C_2$.
But the class sum acts by zero on every simple in this block,
since its central character is zero modulo $7$ at $241$.
This contradicts the rank just computed. The cover is
indecomposable, and the four indicated heads and socles
are therefore isomorphic.

\par
\paragraph{The two embeddings.}
Both $241$ and $245$ occur in $P$. By Appendix~\ref{app:start}
the projectives at $B,F$ omit $245,241$, respectively.
The two covers at $229,230$ have characters $229+f+245$
and $230+f'+245$ with $\{f,f'\}=\{238,239\}$, so both omit
$241$. This leaves $P_C,P_E$ and the pair at $223,224$.

Suppose that $P$ is one of the two self-dual covers
\[
         P_C=226+238+239+241+245,\qquad
         P_E=231+240+241+245 .
\]
Both have multiplicity-free ordinary character. The minimal
projective resolution over $\OO G$ gives
\[
            0\to C_3\to P\to C_2\to0,\qquad
            0\to C_4\to P\to C_3\to0 .
\]
Dualising the second sequence and using the self-duality of
the projective lattice $P$ gives a second embedding
$C_3^\vee\hookrightarrow P$.
The two embeddings have lattice cokernels. In characteristic
$0$ their images have the same character, since
$\chi_3=\chi_P-241-245$ is self-dual. Hence the images coincide
over the fraction field, since the character is multiplicity-free. Both are saturated
sublattices of $P$, so their images must coincide integrally.

This is impossible. Since $L_c$ is self-dual,
$C_3^\vee\simeq C_{-3}$ on reduction. An isomorphism with
$C_3$ would give $L_c\simeq\Omega^6 L_c\simeq L_{\omega^3c}$ in the stable category.
Their Brauer quotients are the distinct projectives for
$c,\omega^3c$. Hence $P$ belongs to the pair over $223,224$.
Interchange $223,224$ if necessary and use the two characters
in Appendix~\ref{app:start}. Subtracting $241+245$ gives
$\chi_3=223+\rho$ as claimed. The assertion for negative shifts
follows by duality.

\paragraph{The corner on twelve vertices.}
Restricting the first three steps of a minimal projective resolution of $C_1$
gives the first three steps of one for $eC_1$. Indeed the cover of $C_1$
is $P_E$ and those of $C_2,C_3$ are $P_D$. Their heads all
survive, so each restricted projective is still indecomposable
with nonzero image. As $eC_1=M_{U_0}$,
\[
       eC_2=\Omega M_{U_0},\qquad
       eC_3=\Omega^2 M_{U_0},\qquad eC_4=\Omega^3 M_{U_0}.
\]
The simple head and socle of $eC_3$ are still $D$.
This conclusion follows from the restricted sequences alone.
\par\endgroup

\clearpage\section{\texorpdfstring{The projection onto the component at $231$}{The projection onto the component at 231}}\label{app:spinpivot}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\D\relax\newcommand{\D}{\mathbb{D}}
\newtheorem*{Appspinpivotresult}{Result}
Use the first twelve pairs and the projective characters of
Appendix~\ref{app:start} and work on the corner $\Lambda$ of
block $73$ on the twelve remaining vertices. For maps of lattices take
$k=\overline{\mathbb{F}}_7$ and $\mathcal{O}=W(k)$. For $M_i=eP_i$ as in
Appendix~\ref{app:spinmarks}, let
\[
              Y=M_{Y_0},\qquad N=M_H,\qquad T=M_{U_0}.
\]
These three modules are self-dual. The deleted simples are
$186^0,(188-187)^0,187^0$, respectively. Use the letter $T$ only for
this restriction of a projective module in the present appendix.
Let $A=199^0$, and let $\D$ be the duality induced by taking
contragredient modules, which preserves the set of remaining vertices.
Of the two simples over $210,211$ let $J$ be the one occurring
in the head of $\Omega^2L_\beta$ in Appendix~\ref{app:start},
where $\beta$ has degree $52$. Let $O=\D J$ and
$\mathcal{H}=\{A,\D A,J,O\}$. Write $d_i,f_i$ for the
multiplicities of $i\in\mathcal{H}$ on $231,240$, respectively.
\begin{Appspinpivotresult}
\[
\boxed{\begin{gathered}
 P_{Y_0}=186+194+221+(1+h)240+241+h(245),\qquad 0\le h\le2,\\
 1\le[\hd Y:E]\le d_J.
\end{gathered}}
\]
In particular $N$ is nonsimple.
\end{Appspinpivotresult}

\paragraph{The coefficient of $231$.}
Use the projective characters $P_{Y_0},P_H,P_E,P_{U_0}$
in Appendix~\ref{app:start} before determining the multiplicities
on $221,226$. Write $a$ for the coefficient denoted there by
$d$, so that
\[
 P_{Y_0}=186+194+221+a(231)+(1+h)240+(1+a)241+h(245),
 \qquad a\in\{0,1\},\quad 0\le h\le 2+a .
\]
The only possible common constituent of the restricted lifts
of $P_{Y_0},P_H$ is $231$. Hence $\dim\Hom(Y,N)=a$ by
Appendix~\ref{app:spinmarks}, where the corresponding space
of stable homomorphisms is zero.
Suppose $a=1$. Every map $Y\to N$ is the restriction of a
map $P_{Y_0}\to P_H$. Indeed it factors through a sum of the remaining
projectives. Maps from those projectives lift by evaluation at their
idempotents, and maps into them lift by duality. All these maps between
projectives of the full block then lift to the integral order.

\par
At $231$ use the minima $m_{ij}$ for maps from the lift of $P_i$ to
the lift of $P_j$, with $d(i,j)=m_{ij}+m_{ji}$ and $v(7)=1$ as in
Appendix~\ref{app:spinmid}. This character occurs once in each of
$P_E,P_H,P_{Y_0}$ under the assumption $a=1$. Then
\[
          d(E,H)=d(Y_0,H)=2,\qquad d(E,Y_0)=2.
\]
Indeed $E,H$ and $Y_0,H$ have just one common constituent in each
case. Taking adjoints for these three projective modules gives
even parity for $d(E,Y_0)$, since the differences of the valuations
of the forms sum to zero around the triangle. The bounds $1\le d\le2$
at $231$, of multiplicity $1$, therefore give $d(E,Y_0)=2$,
irrespective of the higher multiplicities elsewhere.

For the path $E\to Y_0\to H$ the excess over the minimum for
$E\to H$ is therefore
\[
 m_{E,Y_0}+m_{Y_0,H}-m_{E,H}
     =\tfrac12\big(d(E,Y_0)+d(Y_0,H)-d(E,H)\big)=1 .
\]
The equality uses the same telescoping of the differences of
minima. The two projectives at $E,H$ share only $231$, so the entire
product vanishes on reduction. Consequently every map $Y\to N$
has zero component at the $E$ coordinate. By the projective characters
in Appendix~\ref{app:start}, of the twelve remaining simple
modules only $E$ and those in $\mathcal{H}$ can occur on $231$,
and only $E,F$ and those in $\mathcal{H}$ on $240$. Hence
\[
  [N]=E+\sum_{i\in\mathcal{H}} d_i\,i,\qquad
  [T]=[N]+E+F+\sum_{i\in\mathcal{H}} f_i\,i .
\]
There is no quotient of $Y$ in $\mathcal{H}$. For $A,\D A$
this follows from Appendix~\ref{app:spinodd}, and for $J,O$
from the head of $B_1$ in Appendix~\ref{app:start}.
A nonzero image in $N$ with no composition factor $E$ would
have such a quotient. Thus $\Hom(Y,N)=0$, contrary to $a=1$.

\par
\paragraph{A simple quotient at $E$.}
This proves $\Hom(Y,N)=0$. By
Appendix~\ref{app:spinmid}, $\hd T=\soc T=E$.
Also $\dim\Hom(T,N)=1$ by Appendix~\ref{app:spinmarks}.
A nonzero map $g:T\to N$ is nonzero at $E$ since $T$ is
generated there. Its kernel contains just one copy of $E$,
as $T$ contains two and $N$ one. This nonzero kernel contains
the simple socle of $T$. Every map $Y\to T$ lands in $\ker g$.

$[Y:F]=1+2h$ by $P_F=240+245$, and
$\dim\Hom(Y,T)=1+h$ from the common component $240$.
All composites $T\to Y\to T$ vanish. Indeed
$\underline{\Hom}(Y,T)=0$, whereas $\End(T)$ and its stable
quotient both have dimension $2$ by Appendix~\ref{app:spinmarks}.
Thus every endomorphism of $T$ factoring through a projective
is zero.
Write $Y_F,T_F$ for the components at $F$. Let $s$ be the rank
of the map $\Hom(Y,T)\to\Hom_k(Y_F,T_F)$, whose image gives
$s$ independent linear forms on $Y_F$ since $[T:F]=1$.
The map $\Hom(T,Y)\to\Hom_k(T_F,Y_F)$ has rank $s$ by duality, using $\D F=F$.
Its image lies in the common kernel of the linear forms. Thus
$2s\le 1+2h$, giving $s\le h$. Some nonzero map $Y\to T$
therefore has zero component at $F$. Its image lies in
$\ker g$, with composition factors among $E$ and $\mathcal{H}$.
Since $Y$ has no quotient in $\mathcal{H}$, the image has $E$
in its head. Its socle is also $E$, and this factor occurs only
once. Projection onto $E$ therefore splits and the simple socle
forces the image to equal $E$.

\paragraph{The multiplicity of $J$ in $K$.}
Let $V$ be the submodule of $N$ generated by its $E$ coordinate,
$R=N/V$ and $K=\radm V$. Since $N$ contains $E$ once,
$V/K=E$ and $R,K$ are supported on $\mathcal{H}$.
$\Hom(Y,R)=0$ since $Y$ has no simple quotient
in $\mathcal{H}$, and $\Ext^1(Y,N)=0$ by
Appendix~\ref{app:spinmarks}. Thus $\Ext^1(Y,V)=0$.
Since $\Hom(Y,V)=0$, the sequence for $V\to E$ gives
\[
             \Hom(Y,E)\simeq\Ext^1(Y,K).
\]
Let $B_i=\Omega^iL_\beta$. Then $Y=eB_1$ and
$\Omega Y=eB_2$ by the restriction of the first two covers.
Since $B_2$ has no deleted simple quotient, the calculation of the
heads of the $B_i$ in Appendix~\ref{app:start} gives one copy of
$J$ and none of $O$ in $\hd(\Omega Y)$. The vanishings for
$A,\D A$ follow from Appendix~\ref{app:spinodd}. Hence
$\dim\Ext^1(Y,i)=[i=J]$ for $i\in\mathcal{H}$.
Applying the long exact sequence to a composition series of $K$
gives $1\le[\hd Y:E]\le[K:J]\le d_J$. Thus $N$ contains at
least $J$ as well as $E$.

\par
\paragraph{The filtration at $231$.}
Now use the maps between the projective lattices at $U_0,H$.
There is a filtration
\[
       \D R\ \subset\ V\ \subset\ N,\qquad V/\D R=E,\quad N/V=R,
\]
and a direct decomposition
\[
 \radm T/\soc T=L\oplus S,\quad
 0\longrightarrow R\longrightarrow L\longrightarrow \D R\longrightarrow0,
 \qquad [S]=F+\sum_{i\in\mathcal{H}} f_i\,i .
\]
In particular $K=\D R$ inside $N$ and $[R:O]\ge[\hd Y:E]$.

To compute the action at $E$ of the projection onto $231$ multiplied by $7$,
use the simple head of $T$. The space $\Hom(eP_E,T)$ has dimension $2$ and is cyclic
over $\End(eP_E)$ since $eP_E$ covers $T$. It is also the
reduction of $\Hom(\widehat P_E,\widehat P_{U_0})$ by
evaluation at the idempotent of $E$, with hats denoting
projective lifts. The two common constituents are $231,240$.
If $d(E,U_0)=2$ at $231$, it is also $2$ at $240$ by
Lemma~\ref{lem:orderpair}, and each coordinate projection of
the lattice equals its intersection with the corresponding axis.
The radical of $\End(eP_E)$ would then act trivially on
the reduction, since its lifts have scalar divisible by $7$
on both constituents. This contradicts cyclicity of a
module of dimension $2$ over a split local algebra.
Thus $d(E,U_0)=1$ on both constituents. Since $d(E,H)=2$,
taking adjoints gives $d(H,U_0)=1$ at $231$.

Choose maps between the two projective lifts at $U_0,H$ in
opposite directions attaining these minima. Their restrictions
$\widetilde g:\widetilde T\to\widetilde N$ and
$\widetilde f:\widetilde N\to\widetilde T$ have only the common
component $231$ left. The two products there are the same scalar
of valuation $1$. Multiplying one map by a suitable unit gives
\[
        \widetilde g\widetilde f=7\,1,\qquad
        \widetilde f\widetilde g=7\,e_{231},
\]
where $e_{231}$ is the central projection in characteristic
$0$. The second composite has rank $1$ at $E$ after reduction.
Indeed if the projection of $\Hom(\widehat P_E,\widehat P_{U_0})$
to $231$ has minimum $m$, the intersection has minimum
$m+1$ by the same lemma. Thus $7e_{231}$ maps this lattice
onto the intersection, a saturated sublattice of rank $1$.
Thus the reductions $g,f$ are nonzero, so this
$g$ may be used for the map above. Since $\dim\End(T)=2$ and $(fg)^2=0$,
the nonzero composite $fg$ spans the radical, as does the map
from the head to the socle. At every coordinate except $E$
the second product is therefore
zero on reduction. Dividing by $7$ shows that $e_{231}$
preserves the corresponding lattice in $\widetilde T$.
Each such lattice splits into its $231$ and $240$ parts.

Now $\im g=V$ since $T$ is generated at $E$ and $g$ is
onto at that coordinate. Dually $\D R$ is the largest submodule
of $N$ omitting $E$. This is $\ker f$, since $f$ is injective
at $E$ and every nonzero submodule of $T$ contains $E$.
At any other coordinate, on the $231$ lattices the two maps
are inverse to one another up to multiplication by $7$. Hence
their reductions are exact in both directions. For instance,
$\widetilde f x=7y$ implies $x=\widetilde g y$ there.
Thus $\im g$ and $\ker f$ agree away from $E$ and have dimensions
$1$ and $0$ at $E$, respectively. Since $fg$ has image the
simple socle, $V/\ker f\simeq E$, so $\ker f=K$.

\par
In $\radm T/\soc T$ no $E$ coordinate remains. On all other
coordinates take the reductions of the two lattice summands
for $231$ and $240$. They give submodules $L,S$, respectively,
since every lifted algebra element preserves the two ordinary
components. The image of $f$ contains $\soc T$ and lies in
$\ker g$ since $gf=0$. Moreover $f(V)=\soc T$, so that
$\im f/\soc T\simeq R$. On the $231$ coordinates the exactness
just proved gives this copy of $R$ as the kernel of $g$ on $L$,
with image $K=\D R$. On the $240$ coordinates $g$ vanishes
and $f$ has zero projection. Hence $S\simeq\ker g/\im f$
and its class follows from the constituent $240$.

\paragraph{Orthogonality.}
One has
\[
            \Hom(R,\D R)=\Ext^1(R,\D R)=0 .
\]
Indeed a nonzero map would give a nonzero endomorphism of $N$
with image in $\D R$, contrary to $\dim\End(N)=1$.
The map $\Ext^1(R,\D R)\to\Ext^1(N,\D R)$ induced by $N\to R$
is injective since $\Hom(V,\D R)=0$. The map from
$\Ext^1(N,\D R)$ to $\Ext^1(N,N)$ induced by $\D R\to N$ is
injective since every map $N\to N/\D R$
is a scalar multiple of the quotient. To see this, subtract a
multiple agreeing at the one-dimensional component at $E$.
The image of the difference omits $E$. Its inverse image in
$N$ both contains $\D R$ and omits $E$, so equals $\D R$ by maximality.
Finally $\Ext^1(N,N)=0$ by Appendix~\ref{app:spinmarks}.
\par\endgroup

\clearpage\section{\texorpdfstring{The simple modules $199^0$ and $200^0$}{The simple modules for 199 and 200}}\label{app:spinodd}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\PH\relax\newcommand{\PH}{\operatorname{PHom}}
\let\rk\relax\newcommand{\rk}{\operatorname{rank}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\newtheorem*{Appspinoddclaim}{Result}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
Let $G=2.\mathbb{B}$, $k=\overline{\mathbb{F}}_7$ and
$\mathcal{O}=W(k)$. In the basic algebra of block $73$ let $e$
be the sum of the primitive idempotents remaining after the
first twelve pairs of Appendix~\ref{app:start}. Write $A=199^0$.
Write $X_0=185^0$ for the simple denoted by $X$ in that appendix.
For $F_4(2){:}2$ use the algebra of dimension $422$ obtained
there by mutation, before deletion of $13,14$. Write $X$ for
either of the modules without projective summands corresponding
to $eA,eA^*$ under the stable equivalence. Write $M_i=eP_i$
for the restrictions of the projective covers and use the same symbols for the
corresponding modules without projective summands over the
algebra of dimension $422$. With the vertices ordered as
\[
                  10,11,12,13,14,15,17,19,20,21,22,23
\]
the module $M_{Y_0}$ for $Y_0=186^0$ has dimension vector
$(1,0,0,2,1,1,0,2,1,0,0,0)$. Both its head and its socle are
$13\oplus19$. It is distinct from $M_l=13/14/13$.

\begin{Appspinoddclaim}
For $j=0,1,2$ and $M=M_{Y_0}$, both choices of $X$ satisfy
\[
          \boxed{\st(\Omega^j M,X)=\st(\Omega^j X,M)=0.}
\]
The same assertion holds with $M=M_{U_0}$, with $U_0=187^0$.
\end{Appspinoddclaim}

In the following calculation assume $X_{13}=0$, where
$X_i$ is the space at vertex $i$. Write paths in order of traversal,
acting on the right. Thus for left modules, write the multiplication
in the opposite algebra. Use the arrows specified below and take the
first arrow whenever there is a choice. Set
\[
 y=(19,14,19)-(19,12,21,14,19),\qquad
 u=(17,12),\qquad v=(17,21)
\]
where there are two arrows from $17$ to $12$.
Then the following sequence
is exact at the three interior terms.
\[
 X_{19}\xrightarrow{y}X_{19}\xrightarrow{d_1}X_{12}\oplus X_{14}
 \xrightarrow{d_2}X_{12}\oplus X_{17}\oplus X_{21}\oplus X_{23}
 \xrightarrow{d_3}X_{17}\oplus X_{22}\oplus X_{23}.
\]
In the grading described below $y,d_1,d_2,d_3$ are homogeneous
of degrees $1,0,1,1$, respectively.

\par
\paragraph{Restriction to $Q$.}
Use $Q$, $\overline N_Q$, $\omega$ and $L_t$ as in
Appendix~\ref{app:spinmid}. For $t=a,b,c$ let
$B_j(t)=\Omega^j L_t$ in the full block, taking syzygies
in a minimal projective resolution. Here $a,b,c$ are the Brauer quotients of
$185^0,186^0,187^0$, of dimensions $20,52,128$,
respectively, as in Appendix~\ref{app:spinline}. Thus $b$
is denoted by $\beta$ in Appendix~\ref{app:start}.

These three simples and their twists by powers of $\omega$
exhaust the simple $k\overline N_Q$-modules belonging to the
Brauer image of the idempotent of block $73$. Indeed the quadratic
twist exchanges the two extensions of each degree in the table of
Appendix~\ref{app:spinline}. By
Appendix~\ref{app:inclusion} the Brauer idempotent at $Q$
maps to the single block $12$ of $\Cent_G(Q)/Q$. The sum
of the distinct $\omega$-twists of the block idempotent
containing $a,b,c$ in $k\overline N_Q$ is supported on
$\Cent_G(Q)/Q$, by comparing coefficients. It is a nonzero
central idempotent under that of block $12$, so equals it.

Let $\chi_i$ denote the $i$th ordinary irreducible character of $G$, and let $\widehat A$ be
a lattice of character $\chi_{199}$. Such a lattice exists since
the character has conductor $20$ by \cite{CTblLib} and occurs once in the
projective character $(35,186)$ of Appendix~\ref{app:start}. First exclude twists of
$b,c$ in $\widehat{\mathrm{H}}^i(Q,\widehat A)$ for $i=0,1$, independently
of the covers in Appendix~\ref{app:spinmid}. Inflate the lattice
of character $\chi_2$ for the Baby Monster in Appendix~\ref{app:spinline}.
It is a permutation lattice on $Q$ with simple
Brauer quotient $d_0$ of dimension $10$.
By the calculation of symmetric squares in
Appendix~\ref{app:sevm9}, the inflated lattice of
character $\chi_3$ is also permutation on $Q$ and its Brauer
quotient $f_0$ has dimension $19$. On the local factor
$2^2.\mathrm{L}_3(4).2^2$ the symmetric square of each of the four
Brauer characters of degree $10$ has composition factors
$1,5,9$ in the numbering of the Brauer table, of degrees
$1,19,35$. In terms of ordinary characters these are
$1^0,(5-3)^0,9^0$. Here the Brauer quotient commutes with tensor products
and the projection onto the symmetric square, given by half the sum
of the identity and the interchange of the two factors. Thus the factors of
$f_0$ occur among $5,9$ after removing the trivial
summand. Its dimension $19$ therefore gives the simple module
with Brauer character $(5-3)^0$.

For completeness this calculation works with each possible
path of the local block in Appendix~\ref{app:spinline}.
The Brauer characters of degree $10$ in blocks $11,12$ are of the form
$(u+v-w)^0$, where $u,v,w$ are ordinary characters of degrees
$36,64,90$ in the same block, by successive subtraction
along the paths. For each of the four paths in block $16$
keep the choices for which the product with the Brauer character
of each of the six edges has nonnegative coefficients in this block.
These coefficients are the scalar products with the sums of
the ordinary characters at the two ends of each edge.
Four choices remain in each case. Evaluating the symmetric
square on regular classes gives the same three factors for
all four.

Tensoring by the first lattice tensors the two Tate groups
by $d_0$. In degree $0$ multiply invariants modulo the norm
and use the trivial and free summands on $Q$. Projection
to the block acts by its Brauer idempotent since nonfixed
$Q$-orbits in a central element give traces. For degree $1$
apply this to a cosyzygy, since tensoring preserves projectives.
The same argument applies to the second lattice.

Tensoring $b,c$ by $d_0$ and projecting gives a nonzero
projective summand in each case, as verified below.
Twisting preserves this property. A projective summand
in a subquotient splits off in the full module by projectivity
and injectivity. By the integral splitting argument for the
Tate groups in Appendix~\ref{app:start},
a projective summand $P_u$ in degree $i$ would therefore
give a summand $\Omega^i L_u$ in the component of the tensor product
belonging to block $73$. Its rank is divisible by $7$ since relative $Q$-projectivity
expresses its identity map as a relative trace from $Q$, and
taking the ordinary trace gives a multiple of $|G:Q|$ in $\mathcal{O}$.
But scalar products with the ordinary characters of block $73$ give
$(\chi_2\chi_{199})_{73}=\chi_{245}$, irreducible of degree
$4$ modulo $7$. This proves the exclusion, also for the dual.
Only twists of $a$ remain.

The argument uses the two further products in the block of $a$,
with $P_c$ denoting the local projective cover,
\[
             d_0\otimes a=a\oplus b\oplus c,\qquad
             f_0\otimes a=a\oplus b\oplus P_c .
\]
The first formula follows by taking the Brauer quotient of
the splitting of $(\chi_2\chi_{185})_{73}$ in
Appendix~\ref{app:start}.

In the order $a,b,c,\omega^3a,\omega^3b,\omega^3c$ the
composition multiplicities in the second product are
$(1,1,2,0,1,0)$. Multiply the Brauer character of $a$ by Brauer character
$5$ and take scalar products with the six projective
characters of Appendix~\ref{app:spinline}. The component in this block
has dimension $380$. Its nonprojective part has dimension at most $72$.
Indeed for the Sylow subgroup of order $7$ of $2^2.\mathrm{L}_3(4).2^2$
the tensor of Jordan blocks of lengths $5,3$ gives lengths
$3,5,7$, as in Appendix~\ref{app:start}. The normaliser is
$(7{:}6)\times D_8$. Indeed use the centraliser in
$\mathrm{He}{:}2$ of the involution with $154$ fixed points
in the action of degree $2058$ of Appendix~\ref{app:spinline}.
For a Sylow subgroup of
order $7$ in this centraliser the normaliser and centraliser
orders there are $336,56$. The Sylow $2$-subgroup of the latter
is dihedral of order $8$. In the normaliser the centraliser
of this dihedral subgroup has order $84$ and contains an element
of order $6$ acting by cubing on the subgroup of order $7$.
This gives the direct product. The Green correspondence
calculation in Appendix~\ref{app:start} gives lengths
$3,5,1,3,5$ for $a,b,c,d_0,f_0$, respectively. In the Green
correspondence each of the lengths $3$ and $5$ occurs once in this product
with the faithful simple module for $D_8$. Since the product is
self-dual, the corresponding summands are self-dual. As there,
their dimensions are $20,52$.

The same calculation for $d_0$ tensored with $b,c$ gives
dimensions $380,888$ in this block for all four choices of the
simple module of degree $10$. The lengths $3,5$ give $3,5,7$ and
$3,1$ give $3$, so the respective nonprojective parts have
dimensions at most $72,20$. This proves the projective
summand assertion used above without choosing the extensions.

In $f_0\otimes a$ there is likewise a projective summand.
Of the columns of the Cartan matrix only that of $P_c$ is
bounded by the composition multiplicities above.
Removing it leaves $a,b$, which split since they are
nonadjacent on the path. This proves the second formula.
Of the four possibilities for $d_0$ the first formula leaves
two, namely Brauer characters $21,22$ for the path in \cite{CTblLib}.
For each path and either order of the six simple modules the two
possibilities, together with $f_0$, give the composition
multiplicities used in Appendix~\ref{app:start}.

Suppose $\omega^r a$ occurs in $\widehat{\mathrm{H}}^i(Q,\widehat A)$,
$i=0,1$. The second formula splits $B_{2r+i}(c)$ off the
lattice for $(\chi_3\chi_{199})_{73}$, by the second syzygy
formula of Appendix~\ref{app:spinmid}. By the first formula there is a
nonzero stable homomorphism from $B_{2r+i}(c)$ to the lattice
for $(\chi_2\chi_{199})_{73}$. Indeed by adjunction the space of such
homomorphisms is the space of maps from $P_{\omega^r c}$ to the
Tate group in degree $i$, which has a factor $\omega^r c$. Thus the character
of $B_{2r+i}(c)$ contains $245$. By Appendix~\ref{app:spinmid}
and duality all odd shifts and the shifts $0,6$ omit $245$.
Hence $i=0$ and $r\in\{1,2,4,5\}$.

The vanishing of integral $\widehat{\mathrm{H}}^1$ excludes cyclotomic
summands on $Q$ by the lattice decomposition of
Appendix~\ref{app:th}. Thus the restriction is a permutation
lattice and the trace $20$ at a generator counts its trivial
summands. Since each possible factor in degree $0$ has
dimension $20$, the Brauer quotient of $A$ is a single
$\omega^r a$. Consequently
\[
  [\hd B_j(t):A]=
       \begin{cases}
        1&t=a,\quad j\equiv2r-1,2r\pmod {12},\\
        0&\text{otherwise}.
       \end{cases}
\]
Indeed a map from a module without projective summands to a
simple module is zero if it factors through a projective. For $j=2s$
use adjunction in the stable category at $Q$ on $L_{\omega^s t}$. For $j=2s+1$ apply it
to $\Omega^{-1} A$, using
$\widehat{\mathrm{H}}^1(Q,A)\simeq\omega^{-1}\otimes\widehat{\mathrm{H}}^0(Q,A)$.
Here the coefficients are modular. Sending a generator to an
invariant vector defines a cocycle. Norms give coboundaries
and this induces an isomorphism on the trivial and free
summands. Changing the generator by inverse conjugation gives
the factor $\omega^{-1}$. For $A^*$ replace $r$ by $-r$ since
$a$ is self-dual.

The next table of deleted simples in $\hd B_i(t)$ is independent
of the calculation of the other heads and of the covers in
Appendix~\ref{app:spinmid}. Compute it over the original
algebra of dimension $502$ for $F_4(2){:}2$ as described below.
The numbers in the three columns correspond to the following simple modules, with a dash for an
empty list.
\[
       (X_0,Y_0,U_0,H,S,U,j,Z,l,W,V,T)
                 \leftrightarrow (4,6,1,2,5,16,7,18,8,24,9,3).
\]
\[
\begin{array}{c|ccc}
i&a&b&c\\\midrule
0&4,5&6&1\\
1&9&-&-\\
2,3&-&-&-\\
4&8,18,24&16,24&18\\
5&3,7&2&7\\
6&7,9&2&7\\
7&8,18,24&16,24&18\\
8,9&-&-&-\\
10&3&-&-\\
11&4,5&6&1
\end{array}
\]

\par
\paragraph{Restriction of projective resolutions.}
By the argument for $B_i$ in Appendix~\ref{app:start},
if $N$ has no deleted simple quotient then its projective
cover restricts to a projective cover. Thus
\[
     \Omega(eN)=e\Omega N,\qquad [\hd(eN):eA]=[\hd N:A].
\]
By Lemma~\ref{ap:lifting:lem:proj} for the opposite algebra,
restriction also preserves the absence of projective summands.

For $t=b,c$ the modules $B_0(t)$ have ordinary characters
$186+194$ and $187+188$ respectively, so $eB_0(t)=0$.
Hence all their composition factors are deleted. The table of heads
shows that their projective covers are $P_{Y_0},P_{U_0}$, so that
$eB_1(t)$ is the restriction of the corresponding cover. At $j=1,2,3$ the table gives
no deleted simple module in the head. It follows that
\[
  \Omega^i(eB_1(t))=eB_{1+i}(t),\qquad
        \Hom(\Omega^i(eB_1(t)),eA)=0,\quad 0\le i\le 2.
\]
This holds also with $A^*$ in place of $A$. On the corner of block $73$
the duality fixes $M_{Y_0},M_{U_0}$ and reverses
syzygies. Applying it and shifting both arguments gives the
vanishing in the other direction in the stable category.
The triangle equivalence now proves the claim without using a grading.

\paragraph{Restriction for the local simple module of degree $20$.}
Let $N=eB_2(a)$. Then
\[
         N\longrightarrow M_V\longrightarrow M_{X_0}
                         \longrightarrow\Omega^{-1}N
\]
is a triangle in the stable category. Indeed $B_0(a)$ has ordinary character
$185+195+196$ with only deleted factors. Restricting its cover
gives $eB_1(a)=M_{X_0}$ since $M_S=0$, and $P_V$ is the only summand
of the next cover at a deleted vertex. Thus the triangle follows
on removing the summands still projective after restriction. By the absence of deleted simple modules
from the heads in degrees $2$ and $3$,
\[
       \dim\st(N,eA)=[r=1],\qquad
       \dim\st(\Omega N,eA)=[r=2].
\]
For $A^*$ the dimensions are $[r=5],[r=4]$, respectively,
where brackets denote truth values $1,0$. By
Appendix~\ref{app:spinmarks}, $\dim\st(M_V,M_{X_0})=1$.
The map is nonzero. Indeed $B_2(a)$ has a projective presentation
using only projectives at the remaining vertices, by the
calculation of heads in degrees $2$ and $3$. Thus induction
recovers $B_2(a)$ from $N$ by right exactness, since it
recovers each projective in this presentation.
Restricting an induced module back to the corner gives the
original module. Thus a nontrivial decomposition of $N$ would
give one of $B_2(a)$. If the second arrow were zero, it would follow that
$N\simeq M_V\oplus\Omega M_{X_0}$ in the stable category, with both summands nonzero.
For the algebra of dimension $422$, take a basis of the maps
modulo those through projectives as in Appendix~\ref{app:spinmarks}.
A nonzero class has an injective representative, of rank $14$,
and its target $M_{X_0}$ has length $73$.
The syzygy of the quotient represents $N$. Its dimension vector
in the above order is $(8,3,3,0,6,3,3,4,5,4,3,3)$, of sum $45$.

\par
\paragraph{An exact sequence obtained from paths.}
Use the algebra of dimension $422$ and assume $X_{13}=0$.
Specify the arrows by giving a symmetrising form $s$.
Let the letters \texttt{A} to \texttt{L} denote, in order,
$10,11,12,13,14,15,17,19,20,21,22,23$.
The following pairs give the arrows, in the order of traversal.
Here \texttt{Gc} and \texttt{Kb} are the second arrows from
$17$ to $12$ and from $22$ to $11$, respectively.
\begin{center}\small\ttfamily
AG AI AL BA BE CJ DE ED EG EH EL FA GB GC Gc GF GJ\\
HC HE HF IB IH JA JE KB Kb KH KJ LB LC LK
\end{center}
For a closed path of positive length list the successive targets
up to cyclic permutation, using \texttt{c} and \texttt{b} only for those
second arrows. For instance \texttt{DEHE} represents
$(14,13,14,19,14)$. The nonzero values of $s$ on paths,
up to cyclic permutation, are as follows. The number preceding
each list is the common value in $\mathbb{F}_7$.
\par\begingroup\footnotesize\raggedright
\noindent\hangindent=1.8em\makebox[1.8em][l]{$1$}\texttt{ALBALB ALBELB BELBEL CJEHEH EGcJEH AGJAGcJ AGJEGcJ AGJELCJ
AGcJEGJ AGcJEHF CJEGJEL EGJEGcJ AGBAIHCJ AIBALKHF AIBELKHF
AIHCJEGB ALCJEHCJ ALKHEGcJ ALKHEHCJ ALKJELKB BELKJELK CJEHCJEH
AGcJALKHF AIHCJELKHF ALCJALKHCJ ALKHCJEHCJ ALKHCJELKB ALKHCJELKb
BELKHCJELK CJELKbELKH ALKHCJALKHCJ}\par
\noindent\hangindent=1.8em\makebox[1.8em][l]{$2$}\texttt{AIHEGB AGBAIHF AGBALKJ AGBELKJ AGJALCJ ALCJEGJ ALKJEGB BELKJEG
AGcJAGcJ AGcJEGcJ AGcJELCJ AIHCJEHF ALCJELKB ALCJELKb ALKBALKJ
ALKBELKJ BELCJELK CJEGcJEL CJELKbEL EGcJEGcJ AGcJELKHCJ
AIHCJALKHF ALKBALKHCJ ALKBELKHCJ ALKHCJALKb ALKbELKHCJ
CJEGcJELKH CJELCJELKH CJELKHCJELKH}\par
\noindent\hangindent=1.8em\makebox[1.8em][l]{$3$}\texttt{DEHE AGFAGF AIBAIB AGFAGcJ AGcJEGF AGCJELCJ ALCJALCJ ALCJALKJ
CJEGCJEL ELKJELKJ AGBALKHCJ AGBELKHCJ AIHCJALKB AIHCJALKb
ALKHCJEGB BELKHCJEG CJELKJELKH}\par
\noindent\hangindent=1.8em\makebox[1.8em][l]{$4$}\texttt{AIHEHF AGCJAGCJ AGCJEGCJ AGcJALCJ AGcJEHCJ ALCJALKB ALCJALKb
ALCJEGcJ ALKBELCJ ALKbELCJ CJEGCJEG CJEGcJEH CJEHCJEL CJELKHEH
EGcJELKH AGcJELKHF AGcJALKHCJ ALCJELKHCJ ALKHCJEGcJ ALKHCJELCJ
CJEHCJELKH ALKHCJELKHCJ}\par
\noindent\hangindent=1.8em\makebox[1.8em][l]{$5$}\texttt{DEDE AIHEGF AGFAIHF AIBAIHF AIBALKB AIBALKb AIBELKB AIBELKb
AGcJALKJ ALCJELCJ ALCJELKJ ALKBALKB ALKBELKB ALKJALKJ ALKJEGcJ
ALKJEHCJ ALKJELCJ BELKBELK AIHCJELKB AIHCJELKb ALKHCJALKJ}\par
\noindent\hangindent=1.8em\makebox[1.8em][l]{$6$}\texttt{AGJAGJ AGJEGJ EGJEGJ AGBALCJ AGBELCJ ALBALKb ALBELKb ALCJEGB
ALKHEGB ALKbELB BELCJEG BELKHEG BELKbEL AGBALKHF AGBELKHF
AGCJALCJ AGFAIHCJ AGcJELKJ AIHCJEGF ALCJEGCJ ALKJELKJ ALKbALKb
ALKbELKb CJELCJEL CJELKJEH CJELKJEL EGcJELKJ ELKbELKb ALKHCJELKJ
ALKJELKHCJ}\par
\endgroup

Indeed the path algebra modulo the radical of the pairing
$(p,q)\mapsto s(pq)$ is determined by this list. Cyclic
invariance makes the radical a two-sided ideal. To compute
the quotient, take all subpaths of the listed cycles, including
the trivial paths. All other paths pair to zero. For paths
from $i$ to $j$ form the matrix against the paths from $j$ to $i$.
Choose successive paths whose functionals are independent
of the preceding ones, in order of length and
within each length in lexicographic order, placing the second
arrows last. Pairing a product with the paths in the opposite
direction gives its coefficients in these bases by linear
equations. The $1120$ distinct cyclic permutations give $3888$
distinct subpaths. The sums of the ranks for fixed initial
vertex in the above order are
\[
  73,\ 31,\ 31,\ 6,\ 68,\ 21,\ 31,\ 27,\ 21,\ 41,\ 31,\ 41 .
\]
Thus the dimension is $422$. Every listed cycle has two steps
leaving $10$ or $14$, counted together. Giving those arrows
degree $1$ and the others degree $0$ makes the pairing
homogeneous, so the quotient is graded.

Let $J$ be the radical of the algebra of dimension $422$ obtained in
Appendix~\ref{app:start}, with multiplication as above.
In the multiplication tables over $\mathbb{F}_7$ choose the arrows
from $i$ to $j$ in $e_iJe_j$ forming a basis modulo $e_iJ^2e_j$.
One can start by extending
a basis of $e_iJ^2e_j$ by successive independent vectors from a
basis of $e_iJe_j$. For $13\to14$, replace the resulting
arrow $r$ by $r+3r(14,13)r$. Extend the idempotents by
successive independent paths as above, multiplying on the right
by arrows. The choices giving the table yield $92,238,92$
basis elements of degrees $0,1,2$ and $12,48,12$ respectively
among the closed paths in this basis.
For each of the $18574$ products of basis paths from $i$ to $j$
and $j$ to $h$ for which some path from $i$ to $h$ is nonzero,
all the coefficients outside
the sum of the two degrees vanish. The socles of the projectives generated in degree
$0$ are in degree $2$. For the $72$ unknown diagonal values of $s$, set
the values outside degree $2$ to $0$ and impose
$s(ax)=s(xa)$ for each arrow $a$ and each basis path $x$ in
the opposite direction. These equations have rank $71$.
Normalise $s$ by $s((14,13,14,19,14))=3$. Successive right
multiplication of nonzero paths by arrows gives the list above
and shows that $J^{13}=0$.

Conversely, for any bases used in computing the mutations
over $\mathbb{F}_7$, one can choose the arrows by requiring
the same values on closed paths of length at most $12$,
including length $0$. For each choice of representatives modulo
$J^2$ and of lifts in $J$ these are linear equations for $s$,
taken to be zero off the diagonal spaces. The choices are finite.
For a solution, the kernel of the map from the path algebra
is contained in the radical of the indicated pairing. Since the
arrows generate together with the idempotents and the two
dimensions are $422$, the kernel is exactly that radical.
For the modules one uses the same choice throughout, requiring
also the matrices from projective covers to injective envelopes
below and in Appendix~\ref{app:end}, up to the stated changes of
bases. These can be compared before evaluating on $X$, by choosing
lifts of bases of the heads and extending embeddings of the socles to
maps into the injective envelopes. Appendix~\ref{app:index}
specifies its local changes of bases separately.

For $M=M_{Y_0}$ augment the projective resolution at its right
end by the composite of the cover onto $M$ and the inclusion
of $M$ into its injective envelope. Apply $\Hom(-,X)$. At the
first interior term the homology is $\st(M,X)$ since a map
from $M$ through a projective extends over its injective
envelope. The next two homology groups are
$\Ext^1(M,X),\Ext^2(M,X)$. All three vanish by the claim.
The summands at $13$ disappear. The component from $19$
to $19$ of the initial composite is $y$ up to a nonzero scalar.
For the next three maps multiply on the right by the following
matrices, with $f=(12,21,10,17)$, $g=(12,21,10,23)$.
\[
 \begin{aligned}
     d_1&=((19,12),(19,14)),\\
     d_2&=\begin{pmatrix}
        3fu&5f&3fv&0\\0&(14,17)&0&(14,23)
          \end{pmatrix},\\
     d_3&=\begin{pmatrix}
        3f&4g(23,22)&g\\
        h&0&0\\6(21,10,17)&0&4(21,10,23)\\
        j'&0&0
          \end{pmatrix},\\
      h&=5(17,15,10,17)+(17,21,10,17)+(17,12,21,10,17),\\
      j'&=(23,12,21,10,17)-(23,22,19,14,17).
 \end{aligned}
\]
Order both the cover and the envelope of $M$ by
$19,13$. Before omitting $13$ the first two matrices are
\[
 \begin{pmatrix}
 y&3(19,14,13)\\
 4(13,14,19)&5(13,14,13)
 \end{pmatrix},\qquad
 \begin{pmatrix}
 (19,12)&(19,14)\\
 0&4(13,14)
 \end{pmatrix}.
\]
For the first matrix take the images of the two generators of
the projective cover in the envelope. On $M$ the generator at
$19$ maps to zero under $(19,12)$, and its image under $(19,14)$
is minus $4$ times the image of the generator at $13$ under
$(13,14)$. To check exactness, the four matrices, including
$d_2,d_3$, give maps of projectives by left multiplication on
paths starting at the respective column vertices. Successive
products are zero. Summing the ranks at the twelve vertices
gives $8,25,74,70$. The intermediate projectives have lengths
$33,99,144$, the sums of consecutive ranks. The three successive
kernels have heads
\[
             12\oplus14,\quad 12\oplus17\oplus21\oplus23,
                         \quad 17\oplus22\oplus23 ,
\]
as follows also by factoring out the images of the arrow maps
in each kernel. Every path in $d_2,d_3$ has exactly one step
leaving $10$ or $14$.

Let $Z$ be the deleted simple module corresponding to $209$.
For $M_Z$ the matrix from the cover to the envelope is the same as for $M_{Y_0}$ with $y$ replaced by
$4(19,14,19)-(19,12,21,14,19)$. For the module corresponding
to the restriction of $I$ of Appendix~\ref{app:spinline}, order
the summands of the envelope by $17,19,13$ and those of the cover
by $11,19,13$. The matrix is
\[
 \begin{pmatrix}
 0&(17,11,10,20,19)&0\\
 5(19,14,17,11)&3(19,14,19)&3(19,14,13)\\
 0&4(13,14,19)&2(13,14,13)
 \end{pmatrix}.
\]
These two matrices have ranks $11,17$ on the projectives.

For any grading of $X$ let $x_i=\sum_h(\dim X_i^h)t^h$ and
let $Y$ be the Laurent polynomial of $\im y$ in the degrees
of the target. Exactness gives the following polynomials
for the images of $d_1,d_2,d_3$, also in target degrees.
\[
  R_1=x_{19}-Y,\qquad R_2=t(x_{12}+x_{14}-R_1),\qquad
  R_3=t(x_{12}+x_{17}+x_{21}+x_{23}-R_2).
\]

\par
\paragraph{The highest degree.}
Let $d$ be the largest integer with $X^d\ne0$.
Write $x_i^h$ for the dimension of $X_i^h$.
Then $d_1$ is onto in degree $d$ and $d_2$ is onto from
degree $d-1$ to degree $d$, since $d_2,d_3$ raise degree.
In particular
\[
 X_{19}^d\longrightarrow X_{12}^d\oplus X_{14}^d,\qquad
 X_{17}^d\xrightarrow{(u,v)}X_{12}^d\oplus X_{21}^d
\]
are both surjective. Indeed the projection of $d_2$ onto
$X_{12}^d\oplus X_{21}^d$ is $3f(u,v)$ on $X_{12}^{d-1}$
and zero on $X_{14}^{d-1}$. Multiplication in the algebra gives
\[
 (19,14,17)u=(19,14,17)v=0,\qquad
 (19,12)fu=(19,12)fv=0.
\]
Thus the kernel of $(u,v)$ contains the image of $(19,14,17)$,
whose rank is at least that of $(19,14,17,11)$. The kernel of
$f(u,v)$ contains the image of $(19,12)$. Consequently
\[
   x_{12}^d+x_{21}^d\le
     \min\{x_{17}^d-\rk(19,14,17,11)_{d-1},
             x_{12}^{d-1}-\rk(19,12)_{d-1}\},
\]
where the subscripts denote the source degree. Also
$(14,17):X_{14}^{d-1}\to X_{17}^d$ is onto, since
$(21,10,17)=(21,14,17)$ so the entire corresponding
column of $d_2$ factors through that arrow.

\paragraph{Verification.}
To compute the heads in the table take the three modules corresponding to
$L_a,L_b,L_c$ in the original algebra for $F_4(2){:}2$.
Their radical layers are
\[
 (4+5+9)/(3+19)/(4+5+9),\quad (6+7)/8/(6+7),\quad
 (1+2)/3/(1+2).
\]
For the first two use the maps of Appendix~\ref{app:start}.
For the third the two nonsplit extensions in $U_0/H/U_0$
remain nonsplit by stable equivalence. The outer factors give
$1$ and the middle factor gives $2/3/2$, up to projectives.
Projective terms in the filtration split off by projectivity
and injectivity. On this support the only arrows entering or
leaving $1$ join it to $3$. Thus both are nonzero, and together
with the two maps on $2/3/2$ they can all be scaled to $1$.
There is no projective summand since the projectives on this
support have length greater than $5$.

Recover the twelve modules corresponding to the deleted simples
of block $73$ in reverse order through the equivalences of
Appendix~\ref{app:start}, omitting projective summands.
To undo each restriction take the image of the natural map from
induction to coinduction by Section~\ref{ap:lifting:back}, since the
omitted simples correspond in both directions. In the order
above the twelve lengths for the algebra of
dimension $502$ are
\[
                 1,1,1,3,1,1,3,1,5,20,26,26 .
\]
For each of the three modules take its first twelve shifts
starting at $0$ by taking successive kernels of covers.
Compute maps to each of the twelve modules modulo the
composites through projectives as in Appendix~\ref{app:spinmarks}.
The dimensions give the table since for block $73$ the targets
are simple and the sources have no projective summands.
\par\endgroup

\clearpage\section{\texorpdfstring{The projective cover of $186^0$}{The projective cover of the simple module for 186}}\label{app:spincover}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\pr\relax\newcommand{\pr}{\operatorname{pr}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\newtheorem*{Appspincoverresult}{Result}
Let $k=\overline{\mathbb{F}}_7$ and $\OO=W(k)$.
In block $73$ of $2.\mathbb{B}$ use the first twelve pairs
of Appendix~\ref{app:start}. Write $e$ for the sum of the
primitive idempotents at the twelve remaining vertices
of the basic algebra, and use the corresponding corner
of the order over $\OO$. Let $P_i$ be the projective cover
of $i$ in block $73$ and write $M_i=eP_i$, $Y_0=186^0$, $N=M_{Y_0}$.
Use the same letters for simple modules at these vertices and
their restrictions. The projective covers of the self-dual simple
modules $B,E,F$ have characters
$221+226+241$, $231+240+241+245$ and $240+245$, respectively.
Let $Q$ have order $7$ and let $\beta$ be the Brauer quotient
of $Y_0$ at $Q$, a simple $k[\Norm_{2.\mathbb{B}}(Q)/Q]$-module
of dimension $52$. Write $L_\beta$ for the trivial source
module of vertex $Q$ with Brauer quotient the projective
cover of $\beta$, and also for its trivial source lift.
\begin{Appspincoverresult}
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The projective cover of $Y_0$ has character
\[
P_{Y_0}=186+194+221+240+241.
\]
\item The module $N$ has head and socle both $B+E$.
\item The second syzygy in a minimal projective resolution of $L_\beta$
over $\OO[2.\mathbb{B}]$ has character
\[
                         226+231+241+245 .
\]
\end{enumerate}
\end{Appspincoverresult}

\paragraph{The possible generators.}
By the \hyperref[app:spinpivot]{projection at $231$},
\[
           P_{Y_0}=186+194+221+(1+h)240+241+h(245),
                  \qquad 0\le h\le2 .
\]
Of these constituents precisely those with index at
least $221$ occur on the corner. The following projective
characters are given in Appendix~\ref{app:start}.
\[
\begin{array}{c|l}
 B&221+226+241\\
 E&231+240+241+245\\
 F&240+245\\
 G&229+f+245\\
 G^*&230+f'+245
\end{array}
\qquad \{f,f'\}=\{238,239\}.
\]
The claim is that only these five simple modules can occur in
the head of $N$. The equality $eB_1=N$, where
$B_i=\Omega^i L_\beta$, and the heads in
Appendices~\ref{app:start} and~\ref{app:spinodd} exclude
the four simples over $199,200,210,211$. Indeed $B_1$ has
no deleted simple in its head, so its projective cover
restricts to a projective cover of $N$. In Appendix~\ref{app:start}
the projections at $240,241,245$ exclude
$C$, and the calculation at $221$ gives $n=0$, so $M_j=B$.

For the two simple modules over $223,224$ write $D,D^*$
in the order for which $\hd C_2=\soc C_4=D$ in the
notation of Appendix~\ref{app:spinmid}. Here $C_i=\Omega^i L_c$,
with $c$ the local simple of degree $128$. Write $T'=M_{U_0}$,
where $U_0=187^0$.
The dual of the cover sequence of $C_1$ and the sequence
for the injective envelope of $C_5$ give
\[
 0\longrightarrow T'\longrightarrow eP_E\longrightarrow eC_2^*
    \longrightarrow0,\qquad
 0\longrightarrow B\longrightarrow M_Z\longrightarrow eC_4
    \longrightarrow0.
\]
Here $eC_1=T'$ is self-dual and $eC_5=M_j=B$. By Appendix~\ref{app:spinmarks}
the first extension groups from $N$ to $T',B$ vanish.
Thus a map from $N$ to $D^*$ or $D$ lifts to the corresponding
middle term, since these simple modules embed in the quotients.
The lattices below show that both spaces of maps vanish.

\par
\paragraph{The lattice lifting $N$.}
Write $\widehat P_i$ for the projective lattice lifting $P_i$.
The components of the restriction $\widehat N$ of $\widehat P_{Y_0}$ are
\[
             L_i=\Hom(\widehat P_i,\widehat P_{Y_0}).
\]
Use lifted primitive idempotents. The ordinary characters
$221,231,240,241,245$ are rational and each occurs once
in at least one of $P_B,P_E$. Thus each is realised over
the fraction field, by applying its rational central
idempotent to that projective. Their degrees are prime
to $7$, so their coefficients in the symmetrising form on the group algebra have
valuation $-2$. First determine $L_E$ without any
assumption on the head of $N$.

Use subscripts on vectors over the fraction field to denote the
ordinary components. Write $A_r$ for the projection of $L_E$ to component $r$
and $S_r$ for its intersection with that component.
By the three projections in Appendix~\ref{app:start},
\[
 \begin{array}{c|ccc}
      r&240&241&245\\\midrule
      \operatorname{rank} A_r&1+h&1&h
 \end{array}
 \qquad S_r=7A_r\quad\text{for each }r.
\]
Indeed the products through $C$ on components $241,245$ give
$7A_r\subseteq S_r$, and the lengths of $A_r/S_r$ are
$1,h$ there. At $240$ the intersections in the two directions
pair perfectly after division of the pairing from the symmetrising
form by $7$, by Appendix~\ref{app:start}. Under the original pairing
the dual of the intersection in the opposite direction is
$A_{240}$, so $A_{240}=7^{-1}S_{240}$. This applies also
when $h=0$. The image of $L_E$ in the sum of the
three spaces $\bar A_r=A_r/7A_r$ is therefore the graph of an
isomorphism
\[
  \phi:\bar A_{241}\oplus\bar A_{245}\longrightarrow\bar A_{240}.
\]
Indeed projection to the components $241,245$ is injective
on that image by subtraction of vectors supported on single components, and projection
to $240$ is onto. Equality of dimensions gives both isomorphisms.
The lattice $L_E$ is precisely the inverse image of this graph.

\paragraph{The two simple quotients to be excluded.}
Write $I=\{241,245\}$. In $L_E$ the projection to $I$ is
$A_I=A_{241}\oplus A_{245}$ and the intersection is
$S_I=7A_I$ by the graph just proved. The same holds in
$L'_E=\Hom(\widehat P_{Y_0},\widehat P_E)$, with its own
projections. Indeed duality under the pairing from the symmetrising
form interchanges projections and intersections both on individual
components and on their sum. Thus the direct sum assertion and multiplication
by $7$ hold in the opposite direction too.

Compose maps from $\widehat P_E$ to $\widehat P_C$ and
back attaining the minimum valuations in both directions
on both constituents of $I$. For each minimum it suffices to
avoid a proper linear subspace in the reduction of the lattice
of maps. This is possible over the infinite residue
field. The endomorphism $\alpha$ of $\widehat P_E$ so
obtained acts by $7$ times a unit on both components and by
zero elsewhere, since $d(E,C)=1$ on each of the two common
constituents by Appendix~\ref{app:start}. The dual of the integral
cover sequence of $C_1$ restricts to a lift of the first exact
sequence above. Its sublattice lifting $T'$ is supported on
$231,240$, so $\alpha$ annihilates it. The image of $\alpha$ on $L'_E$ is exactly the intersection
with the components in $I$, a saturated lattice of rank $1+h$.
Since $L'_E$ has rank $2+2h$ and its reduction is
$\Hom(N,eP_E)$ by evaluation and symmetry, the kernel
on reduction has dimension $1+h$. It contains
$\Hom(N,T')$, of dimension $1+h$ by the common constituent $240$
and Appendix~\ref{app:spinmarks}.
If a map to $D^*$ lifts to $z:N\to eP_E$, then its composite
to $eC_2^*$ is zero at $E$. Thus the $E$ coordinate of
$z$ lies in that of $T'$ and $\alpha z$ vanishes there.
It vanishes everywhere since every nonzero submodule
of $eP_E$ contains the simple socle $E$. By the kernel
calculation $z$ maps into $T'$, excluding the quotient $D^*$.

For the second sequence $P_Z=209+221+241+245$. Take
$x:\widehat P_Z\to\widehat P_E$ and
$y:\widehat P_E\to\widehat P_Z$ attaining the opposite minima
on $I$. The product acts by $7$ times a unit on each of these
two components by Appendix~\ref{app:spinmid}. The sublattice
of $L_Z$ supported on $I$ is $L_E x$. Indeed for a vector
$w$ in this sublattice, $wy\in7A_I$. Hence both
components of $w$ are obtained by composition with $x$
from the corresponding projections of $L_E$, and the two
projections come from a single vector of $L_E$. The reverse inclusion
follows from the supports. This sublattice is saturated of
rank $1+h$.

In both directions restriction induces isomorphisms on
the spaces of maps between $P_{Y_0},P_Z$ and between $N,M_Z$.
Indeed the spaces of stable homomorphisms on the corner vanish by
Appendix~\ref{app:spinmarks}. Both maps in a factorisation
through a projective of the corner lift to the full block
by evaluation and symmetry, and the dimensions agree since
all common constituents survive. A lift $N\to M_Z$ of a
map to $D$ is zero at $E$ since neither $B$ nor $D$ contains
$E$. The corresponding map $P_{Y_0}\to P_Z$ therefore
annihilates all maps $P_E\to P_{Y_0}$ by composition.
It pairs to zero with the reduction of $L_E x$ by cyclicity
of the symmetrising form. The perfect pairing leaves dimension at most
$(2+h)-(1+h)=1$. The maps through the submodule $B=M_j$
already have dimension $1$ by Appendix~\ref{app:spinmarks},
since the restricted lifts for $N,M_j$ share only $221$.
Thus the map to $D$ vanishes.

Thus the coordinates at $B,E,F,G,G^*$ generate $N$. Otherwise
the quotient by the submodule they generate would have a
simple quotient outside this list. Nakayama's lemma gives
generation by the corresponding five lattices over the order.
Consequently an endomorphism over the fraction field which
preserves these lattices preserves $\widehat N$.

Choose bases lifting bases on the two summands
$\phi(\bar A_{241}),\phi(\bar A_{245})$. They give a decomposition
$A_{240}=X_1\oplus X_2$ of ranks $1,h$, and a projection $p$
onto $X_1$ along $X_2$. Extend $p$ to the fraction field.

\par
\paragraph{An idempotent over the fraction field.}
On each ordinary summand of $\widehat N$ over the fraction
field let $q$ act on the multiplicity space as follows.
\[
         \begin{array}{c|cccc}
           r&221&240&241&245\\\midrule
           q_r&1&p&1&0 .
         \end{array}
\]
Since $240$ occurs once in $\widehat P_E$, the multiplicity
space at $240$ is obtained by extending scalars in $A_{240}$.
Thus $q$ commutes with the action of the corner.
It preserves $L_E$ by the graph description and the
choice of $p$. It fixes $L_B$, supported on $221,241$,
and is zero on $L_G,L_{G^*}$, supported on $245$.

\paragraph{The coordinate at $F$.}
Take integral maps
\[
          \alpha:\widehat P_F\to\widehat P_E,\qquad
          \delta:\widehat P_E\to\widehat P_F
\]
attaining the minimum valuations of the projections in opposite directions at $240$.
The product of their scalars at $240$ has valuation $1$. Indeed
$d(U_0,F)=2$ by the unique common constituent and $d(U_0,E)=1$
by Appendix~\ref{app:spinpivot}. At $240$ the three
self-dual projectives have multiplicity $1$. The differences
of the minimum valuations in opposite directions are differences
of valuations of forms, by taking adjoints. Hence $d(E,F)$
is odd and therefore $1$, since it lies between $1$ and $2$
by Lemma~\ref{lem:orderpair}.
Use composition from right to left.

First let $x\in X_1$. Choose $y\in A_{241}$ such that
$\bar x=\phi(\bar y,0)$. Then $(x,y,0)\in L_E$, in the order
$240,241,245$. Composing with $\alpha$ shows
\[
                      (x\alpha_{240},0)\in L_F.                \tag{1}
\]
Conversely let $w=(w_{240},w_{245})\in L_F$.
Then $w\delta\in L_E$ and its $241$ coordinate is zero.
Thus $w_{240}\delta_{240}$ belongs to $A_{240}$ and reduces
into the summand $\bar X_2$. Consequently
\[
                   p(w_{240}\delta_{240})\in 7X_1.
\]
Since $\alpha_{240}\delta_{240}$ is $7$ times a unit, this
says $p(w_{240})\in X_1\alpha_{240}$ on the $F$ coordinate.
By (1) this proves $q(w)\in L_F$ without assuming that
$L_F$ splits along its two ordinary constituents.

\par
\paragraph{Indecomposability.}
All five generating lattices are preserved. The idempotent $q$
therefore splits $\widehat N$ into its image and kernel over
the order. Its image is nonzero on component $221$. For $h>0$ its
kernel is nonzero on component $245$ as well. Both summands are
lattices over $\OO$ of positive rank, so both would survive on reduction.
This contradicts indecomposability of $N$. Indeed,
the \hyperref[app:spinmarks]{calculation for the restrictions of the projective covers}
gives a stable endomorphism algebra of dimension $2$ with a nonzero
composite $N\to M_j\to N$ whose reverse composite vanishes.
This endomorphism has square zero, so together with the
identity it spans a local algebra. Since $N$ has no projective
summand by the argument on restriction to corners in Appendix~\ref{app:start},
a proper direct decomposition would give a nontrivial
idempotent in this algebra.
This proves $h=0$.

\paragraph{The projective cover of $B_1$.}
Now $[N:F]=1$ and $[N:G]=[N:G^*]=0$ by the projective characters above.
The simple $F$ cannot be in the head since self-duality
would force it to occur in the socle too, splitting it off.
Both $B$ and $E$ occur twice. Neither can occur twice in
the head. Otherwise the radical would contain no copy of that
simple, so a copy in the socle would split off.
The table in Appendix~\ref{app:spinmarks} gives a
nonzero map $N\to M_j=B$, and the projection at $231$ gives
a nonzero map $N\to E$. This proves the head and socle claims.

For the syzygies $B_i=\Omega^i L_\beta$ in a minimal projective resolution use the
same notation before and after reduction. Since $eB_1=N$
and $B_1$ has no deleted simple in its head, its projective
cover restricts to that of $N$. Hence its full cover is
$P_B\oplus P_E$. The module $B_0$ has character $186+194$
and cover $P_{Y_0}$. Subtraction gives
\[
       \chi_{B_1}=221+240+241,\qquad
       \chi_{B_2}=226+231+241+245 .
\]
\par\endgroup

\clearpage\section{\texorpdfstring{The decomposition numbers of $231$}{The decomposition numbers of 231}}\label{app:spineta}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\HH\relax\newcommand{\HH}{\widehat{\mathrm{H}}}
\let\om\relax\newcommand{\om}{\omega}
\newtheorem*{Appspinetaresult}{Result}
Let $k=\overline{\mathbb{F}}_7$ and $G=2.\mathbb{B}$.
Use the first twelve pairs of Appendix~\ref{app:start}
in block $73$, before deleting the next two simples.
Write $e$ for the sum of the remaining primitive idempotents
and $M_i=eP_i$ for the restriction of the projective cover of $i$ in block $73$.
Set
\[
 N=M_{Y_0},\quad H'=M_H,\quad T=M_{U_0},\qquad
            Y_0=186^0,\quad U_0=187^0.
\]
These are called $Y,N,T$, respectively, in the
\hyperref[app:spinpivot]{projection at $231$}.
Let $Q$ be a subgroup of order $7$,
$\om:\Norm_G(Q)/Q\to k^\times$ the conjugation character
and $\beta=Y_0(Q)$ the simple $k[\Norm_G(Q)/Q]$-module of degree $52$.
Of the dual pair over $210,211$ let $J$ be the one occurring in
the head of $\Omega^2L_\beta$ in Appendix~\ref{app:start}, and let
$O=J^*$. Write $A=199^0$, $A^*=200^0$,
$\mathcal{H}=\{A,A^*,J,O\}$ and $U=(201-188+187)^0$.
Take $B_i=\Omega^i L_\beta$ in a minimal projective resolution as in
Appendix~\ref{app:spincover}, also denoting their integral
lifts by $B_i$. Here $B=M_j$. Let $W$ be the simple at
$204$ paired with vertex $24$ in Appendix~\ref{app:start}.
In $H'$ let $V$ be the submodule generated by the $E$ coordinate,
$K=\radm V$ and $R=H'/V$.

\begin{Appspinetaresult}
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The decomposition numbers of $231$ satisfy
\[
[231^0:J]=[231^0:O]=[231^0:U]=1 .
\]
\item $V/K=E$, $R^*\simeq K$ and
\[
             [K:J]=1,\quad [K:O]=0,\qquad
             [R:J]=0,\quad [R:O]=1.
\]
\item The multiplicity of $E$ in the head of $B_i$ is $1$ for
$i\equiv1,10\pmod{12}$ and $0$ otherwise.
\end{enumerate}
\end{Appspinetaresult}
By Appendix~\ref{app:spinpivot},
$[H']=E+d_J(J+O)+d_A(A+A^*)$, where $d_J,d_A$ are
the multiplicities of $J,A$ respectively in $231^0$. The argument makes no assumption
on $d_A$.

\par
\paragraph{The first three heads.}
The \hyperref[app:spincover]{projective cover of $186^0$} gives
\[
  \hd N=B+E,\qquad \chi_{B_1}=221+240+241,\qquad
                   \chi_{B_2}=226+231+241+245 .
\]
By the \hyperref[app:spinodd]{table of heads}, $B_1,B_2,B_3$
have no deleted simple module in their heads. Thus $eB_1=N$, $eB_2=\Omega N$,
$eB_3=\Omega^2 N$, with the same head multiplicities at the remaining vertices.
By Appendix~\ref{app:start} the simple module $J$ occurs
once in each of the heads of $B_2,B_3$ and $O$ in neither.
The other two simple modules of $\mathcal{H}$ do not occur
in any of the three heads by Appendix~\ref{app:spinodd}.
For every $D\in\mathcal{H}$ it therefore follows that
\[
 \Hom(N,D)=0,\qquad
 \dim\Ext^1(N,D)=\dim\Ext^2(N,D)=[D=J].
                                                               \tag{1}
\]
Here and below extensions without a group subscript are
over the algebra on twelve vertices. Indeed a nonzero map
from $\Omega^iN$ to $D$ factoring through a projective
would split the projective cover of $D$ off $\Omega^iN$.
By minimality this is impossible for $i=1,2$. Thus the
two dimensions are the head multiplicities in $B_2,B_3$.

By the \hyperref[app:spinmarks]{calculation for the restrictions of projective covers}
and the characters of the projective covers,
\[
 \dim\Hom(N,T)=1,\quad \Hom(N,H')=0,\quad
 \Ext^1(N,T)=\Ext^1(N,H')=0 .
\]
The cover of $N$ is $eP_B\oplus eP_E$. The two multiplicities
at $B$ in $T,H'$ are $0$ and those at $E$ are $2$ and $1$.
Hence
\[
              \dim\Hom(\Omega N,T)=\dim\Hom(\Omega N,H')=1.
\]
The \hyperref[app:spinmid]{calculation for $C_1$} gives
$\hd T=\soc T=E$. Choose a nonzero map $g:T\to H'$,
which exists by the same table. Composing $g$ with a surjection
$eP_E\to T$ gives a nonzero map from the cover of $N$
which is zero on the other summand. Its restriction to $\Omega N$
remains nonzero since $\Hom(N,H')=0$.
Thus $g$ induces an isomorphism between these two one-dimensional spaces.
By Appendix~\ref{app:spinpivot}, $d_J\ge1$, and by Appendix~\ref{app:spinmarks} $\dim\End(H')=1$. Thus $H'$ is nonsimple
and indecomposable. The map $g$ kills $\soc T$, since otherwise
$H'$ would have a submodule $E$ and by self-duality a quotient $E$,
splitting off its single copy of $E$. A nonzero map $\Omega N\to E$
followed by the socle inclusion in $T$ would therefore
contradict the isomorphism. This proves
\[
                  [\hd B_2:E]=\dim\Ext^1(N,E)=0 .               \tag{2}
\]

\par
\paragraph{A map between consecutive syzygies.}
The claim is that for every module $X$ over the corner algebra supported on $\mathcal{H}$,
\[
\dim\Ext^1(N,X)=[X:J],\qquad
\dim\Ext^2(N,X)\le[X:J]. \tag{3}
\]
To prove additivity, restrict to $Q$.
Work with left modules. Write $Q=\langle g_0\rangle$ and
$x=\log g_0=\sum_{j=1}^6(-1)^{j-1}(g_0-1)^j/j$ in $kQ$.
Thus $x^7=0$ and conjugation multiplies $x$ by $\om$,
by the logarithm identity modulo $(g_0-1)^7$.
The six twists are distinct, since the direct factor of
order $3$ acts nontrivially on $Q$ and $\om^3$ interchanges
the two extensions of the corresponding simple module for $\Cent_G(Q)/Q$,
as in Appendix~\ref{app:spinline}.
For a simple $kG$-module $S$,
\[
 [\hd B_{2r+i}:S]=[\HH^i(Q,S):\om^r\beta],
 \qquad 0\le r<6,\quad i=0,1 .
\]
Indeed $\Omega^{2r}L_\beta\simeq L_{\om^r\beta}$ in a minimal
projective resolution by Appendix~\ref{app:spinmid}. Adjunction in the
stable category for $k[G/Q]$ gives $\HH^i(Q,S)$. The summand in
question gives the space of homomorphisms from the projective cover
of $\om^r\beta$, hence the composition multiplicity.
Since $B_{2r+i}$ has no projective summand, no nonzero map
from it to a simple module factors through a projective.

For any $S$ write
\[
 D_j=(\ker x\cap x^{j-1}S)/(\ker x\cap x^jS)
       \qquad (1\le j\le7).
\]
In the Grothendieck group of $k[\Norm_G(Q)/Q]$,
\[
 [\HH^0(Q,S)]=\sum_{j=1}^6[D_j],\qquad
 [\HH^1(Q,S)]=\sum_{j=1}^6[\om^{-j}\otimes D_j].
                                                               \tag{4}
\]
This is the calculation on restriction to the cyclic subgroup in
Appendix~\ref{app:start}, with $L_j$ there denoted here by
$D_j$. In degree $1$ evaluation on $x$ gives an isomorphism from the group to
$\om^{-1}\otimes(\ker x^6/xS)$.

In the minimal periodic resolution over $kQ$ take
$\Omega k=xkQ$ and $\Omega^2 k=x^6kQ\simeq k$.
The $Q$-map $\eta:k\to\Omega k$ sends $1$ to $x^6$.
It is invariant under $\Norm_G(Q)$ since $\om^6=1$.
On the cohomology of a module $S$, precomposition with $\eta$
gives
\[
 \HH^1(Q,S)\longrightarrow \HH^0(Q,S),\qquad
         s+xS\longmapsto x^5s+x^6S,\quad x^6s=0 .
\]
Indeed a map from $xkQ$ is evaluated on $x$.
The image of precomposition is $D_6=(\ker x\cap x^5S)/x^6S$.
For $\Omega^2\eta$ the formula is the same up to a common
twist. Indeed a lift of $\eta$ to the projective covers is
multiplication by $x^5$, and a lift of its first syzygy is
multiplication by $1$. The second syzygies therefore have
the same formula, with both Tate groups twisted by $\om^{-1}$.

Induce $\eta$ to a stable homomorphism $L\to\Omega L$ for
$L=k[G/Q]$. The stable endomorphism algebra of $L$
is $k[\Norm_G(Q)/Q]$ up to passage to the opposite algebra.
Indeed double cosets outside the normaliser have trivial
intersection of stabilisers and give maps through projective
modules, while the fixed cosets give the regular action
on the Brauer quotient. By invariance of $\eta$ the induced
map commutes with this action, using the induced action
on $\Omega L$. Under adjunction in the stable category its effect is the
formula above. Choose a primitive idempotent projecting onto
one copy of $L_\beta$, and use its syzygy on the target.
Taking the second syzygy of this component gives a map $B_2\to B_3$
whose action by precomposition is
\[
                       \Hom_G(B_3,J)\longrightarrow\Hom_G(B_2,J).
\]
This is an isomorphism. Among the six twists of $\beta$
the only factor in either $\HH^0(Q,J)$ or $\HH^1(Q,J)$
is $\om\beta$ once, by the heads in Appendix~\ref{app:start}.
By (4) its occurrence in $D_j$ contributes the twist
$\om^{1-j}\beta$ in degree $1$. The six twists are distinct,
so $j=6$. The image $D_6$ therefore accounts for the whole
multiplicity. After twisting both groups by $\om^{-1}$ the
map therefore induces an isomorphism on applying
$\Hom(P_\beta,-)$ over $k[\Norm_G(Q)/Q]$, with $P_\beta$
the projective cover of $\beta$ over this algebra.

\par
\paragraph{Restriction and naturality.}
Choose a representative $B_1\to B_2$ of the first
syzygy of the indicated component. Lift to the projective covers
in block $73$ and take the induced map $B_2\to B_3$ on the kernels.
It represents the homomorphism just used in the stable category.
Restriction gives the projective covers of $N,\Omega N$.
Therefore the two restricted maps are
\[
                 d:N\to\Omega N,\qquad
                     \Omega d:\Omega N\to\Omega^2 N
\]
with compatible choices of lifts.
Precomposition gives natural maps
\[
 \begin{aligned}
 \gamma_1(X)&:\Ext^1(N,X)\longrightarrow\st(N,X),\\
 \gamma_2(X)&:\Ext^2(N,X)\longrightarrow\Ext^1(N,X).
 \end{aligned}
\]
For modules supported on $\mathcal{H}$ the first target is zero
even in the module category, by (1).
These operations commute with the connecting maps in the second
variable, up to the sign of suspension. In detail use
$\Ext^2(N,-)=\Ext^1(\Omega N,-)$ and the map induced by $d$
in the first variable. By naturality, applying this map after the
connecting map from $\Hom(\Omega N,-)$ is the same as first
precomposing by $d$ and then applying the connecting map from
$\Hom(N,-)$. The connecting homomorphism vanishes on maps
from $\Omega N$ through projectives.

For each $D\in\mathcal{H}$ the map $\gamma_2(D)$ is injective.
For $D=J$ this follows from the preceding computation because
the spaces of module homomorphisms to $J$ from the two syzygies restrict
isomorphically, by the absence of deleted simple modules in the heads. For the other
three the source vanishes by (1).
Induct on the length of $X$, taking an exact sequence
$0\to X'\to X\to D\to0$ with $D$ simple.
$\Hom(N,D)=0$, so $\Ext^1(N,X')\to\Ext^1(N,X)$
is injective. The image of the connecting homomorphism from $\Ext^1(N,D)$ to
$\Ext^2(N,X')$ is killed by $\gamma_2(X')$ by naturality and
$\Hom(N,D)=0$. It vanishes by induction, proving additivity
of $\dim\Ext^1(N,-)$. Also a vector killed by
$\gamma_2(X)$ maps to zero in $\Ext^2(N,D)$.
Choose an element of $\Ext^2(N,X')$ mapping to it. This element is killed by
$\gamma_2(X')$, again by the injection on first extensions.
This proves (3).

\par
\paragraph{The multiplicity of $J$ in the quotient $R$.}
Use the filtration of the projection at $231$.
The modules $K,R$ are supported on $\mathcal{H}$, so
$\Hom(N,R)=0$ by (1) and a composition series. Since
$\Hom(N,H')=\Ext^1(N,H')=0$, the sequence with quotient
$R$ gives $\Hom(N,V)=\Ext^1(N,V)=0$.
The sequence $0\to K\to V\to E\to0$ gives
\[
        \Ext^1(N,K)\simeq\Hom(N,E)\simeq k.
\]
By (3), $[K:J]=1$.
Set $s=[\hd B_3:E]=\dim\Ext^2(N,E)$.
The same sequence and $\Ext^1(N,H')=0$ give
\[
 d_J-1=[R:J]=\dim\Ext^1(N,R)
          \le\dim\Ext^2(N,V)
\le\dim\Ext^2(N,K)+s\le1+s.                            \tag{5}
\]

\paragraph{The multiplicity of $231$ in $P_U$.}
Write $q=[P_U:231]$. By Appendix~\ref{app:spinmarks}
this is $\dim\Hom(M_U,H')$, at least $1$ by the nonzero
stable homomorphism from $M_U$ to $H'$. In the notation of
Appendix~\ref{app:start} the projection of the product
of the ordinary characters $62,185$ is projective, since $62$
has defect $0$ by \cite{CTblLib}. Its coefficients at $187,188,196,201,204,231$
are $0,0,0,1,0,2$, respectively. It therefore contains $P_U$
once by reciprocity with $U=(201-188+187)^0$. Thus $q=1$
or $2$.

The multiplicities of $E$ in the heads at $i$ and $11-i$
agree. Indeed for $E$ self-dual, taking duals interchanges
$\ker x/x^6E$ and $\ker x^6/xE$ since inversion takes $x$
to $-x$. Thus $\HH^1(Q,E)\simeq\om^{-1}\otimes\HH^0(Q,E)^*$.
Since $\beta$ is self-dual, each occurrence of $\om^r\beta$ in
degree $0$ corresponds to one of $\om^{-1-r}\beta$ in degree $1$.
This pairs the indices $2r$ and $-1-2r$ modulo $12$.
There is no such head at $B_0,B_6$ since they have only
deleted factors. Nor is there one at $B_7$ since $eB_7=H'$
and the single copy of $E$ in the nonsimple self-dual
indecomposable module $H'$ cannot be a quotient, as above. Thus the only
possible occurrences are $1,10$ once and $3,8$ with
multiplicity $s$, by (2).

The head of $B_7$ in block $73$ is precisely $U+W$.
Indeed its only possible factors in the head at the remaining
vertices are $E$ and the simples in $\mathcal{H}$, by restriction to
$H'$. The modules in $\mathcal{H}$ are excluded by the
calculation for $J,O$ in Appendix~\ref{app:start} and the
head multiplicities for $A,A^*$ in Appendix~\ref{app:spinodd}.
The table there gives $U,W$ once each among the deleted
simples. The character of $B_7$ is
$P_H-(188+196)=201+204+231$. By Appendix~\ref{app:start}
$P_W=204+231+245$, since $v=0$. Consequently
the coefficient of $231$ in $B_8$ is $q$.
Among the remaining vertices only $E$ and $\mathcal{H}$
can contribute to $231$. The heads of $B_2,B_8$ contain
no deleted simple module, so the contributions in their
covers come from $J,O$, respectively, and $s$ copies of
$E$ in the second cover. Subtraction and duality give
\[
          d_J-1=[\chi_{B_3}:231]=[\chi_{B_9}:231]=d_J+s-q .
\]
Here $B_3^\vee\simeq B_9$ also for the lattices obtained from a
minimal projective resolution, by periodicity in Appendix~\ref{app:spinmid}.
Consequently $s=q-1$ and (5) gives $1\le d_J\le1+q$.

\par
\paragraph{Lengths of the summands on restriction to the cyclic subgroup.}
Write $\nu(S)$ for the sum of the composition multiplicities
of the six inflated twists of $\beta$ in $S|_{\Norm_G(Q)}$.
Applying the filtration of $S/xS$ and its successive images
under $x^i$ as in Appendix~\ref{app:start} gives
\[
 \nu(S)=\sum_{j=1}^7 j\sum_{r=0}^5[D_j:\om^r\beta].
\]
For a projective $S$ only $j=7$ occurs, so $\nu(S)$
vanishes modulo $7$. For $j<7$ an occurrence of $\om^r\beta$
in $D_j$ gives $\om^r\beta$ in degree $0$ and $\om^{r'}\beta$
in degree $1$, where $r'=r-j$ modulo $6$ by (4). Thus $r-r'$ determines
$j\in\{1,\ldots,6\}$.

For $E$, with exponents between $0$ and $5$, the value $r=5$ occurs
once and $r=4$ with multiplicity $s$. Likewise $r'=0$ occurs once and
$r'=1$ with multiplicity $s$. Since all differences $r-r'$ are
positive, the sum of lengths is independent of the pairing.
This gives
\[
                  \nu(E)\equiv5+3s=2+3q\pmod7 .
\]
For a pair of indices $2r,2r'+1$ in the heads of the
$B_i$, use the two exponents $r,r'$. Thus the indices $2,3$
for $J$ and $8,9$ for $O$ give length $6$ in each case.
The simple modules $199^0,200^0$ contribute $0$ modulo $7$ by
Appendix~\ref{app:spinodd}. Among the omitted simple
modules only $Y_0,H,U,W$ contribute. For $Y_0$ the indices
$0,11$ give exponents $0,5$ and length $1$. For $H$ the
indices $6,5$ give exponents $3,2$ and length $1$, and for
each of $U,W$ the indices $4,7$ give exponents $2,3$ and
length $5$. This uses the heads in Appendix~\ref{app:start}.

The projective character
\[
                  P_H=188+196+201+204+231
\]
has no constituent in common with $P_{Y_0}$ by
Appendix~\ref{app:spinpivot}. The multiplicity of $H$
in $P_H$ is $5$. The common constituents with $P_U$ are
$201$ once and $231$ with multiplicity $q$, and those
with $P_W$ are $204,231$ once each. The class after
restriction is $[H']$.
Thus
\[
 \begin{aligned}
 0\equiv\nu(P_H)
   &\equiv 5+5(1+q)+10+(2+3q)+12d_J\\
   &\equiv 1+q-2d_J\pmod 7 .
 \end{aligned}
\]
If $q=2$, then this forces $d_J\equiv5$ modulo $7$, contradicting
$1\le d_J\le3$. Thus $q=1$ and $1\le d_J\le2$ gives $d_J=1$.
It follows that $s=0$ and $[R:J]=0$.
Since $K\simeq R^*$, $J$ and $O$ occur in the asserted layers.

The multiplicities of $J,O$ in $226^0$ do not enter the congruence.
\par\endgroup

\clearpage\section{\texorpdfstring{The trivial source modules $L_a$ and $L_{a'}$}{The trivial source modules for a and its quadratic twist}}\label{app:spinline}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\BB\relax\newcommand{\BB}{\mathbb{B}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
Let $k=\overline{\mathbb{F}}_7$ and $G=2.\BB$.
Use the numbering of CTblLib~\cite{CTblLib} in block $73$.
Let $Q$ have order $7$. For a simple $k[\Norm_G(Q)/Q]$-module $u$,
write $L_u$ for the indecomposable trivial source module with
vertex $Q$ and Brauer quotient $P_u$, the projective cover of $u$
\cite[Theorem~3.2]{Broue85}.
Use the same notation for its unique lift as a trivial source lattice.
Let $a,b,c$ be the Brauer quotients at $Q$ of the simple
modules $185^0,186^0,187^0$, respectively. The notation
$\beta$ was used for $b$ in Appendix~\ref{app:spineta}.
Their restrictions to $\Cent_G(Q)/Q$ are simple of dimensions
$20,52,128$ by the calculations of the values on the sections of
$7$-elements in Appendix~\ref{app:inclusion} and the permutation
modules in Appendices~\ref{app:bm} and~\ref{app:sevm9}.
Indeed $m_{10}^0,m_{15}^0,m_{13}^0$ are permutation modules on
$Q$, and the three images are summands of their restrictions.
The rational characters $185,186,187$ have simple reductions.
Thus each occurs once in the projective character of its reduction
and can be realised over the fraction field of $W(k)$ as in Appendix~\ref{app:th}.
Their lattices over $W(k)$ are permutation lattices on $Q$ by
the classification of $W(k)Q$-lattices there, since their reductions
have only Jordan blocks of lengths $1,7$.
The character of each Brauer quotient on the centraliser is therefore
the corresponding section at a generator of $Q$.
The direct factor of order $3$ in $\Norm_G(Q)/Q$ acts trivially
on the three simple quotients by self-duality. Write
$a',b',c'$ for the other extensions with this property.
Each is the tensor product of the corresponding unprimed
module with the quadratic character of $\Norm_G(Q)/\Cent_G(Q)$,
since restriction to $\Cent_G(Q)/Q$ gives a simple module.
The claim is that the ordinary character of $I=L_{a'}$ is
\[
                         194+196+221+231+241 .
\]
\paragraph{The three trivial source modules.}
Apply the summand $X_{\mathrm{M}}$ of restriction in
Appendix~\ref{app:start} to the three Monster modules with vertex
$Q$ in Appendix~\ref{app:sevm9}, of characters
$10+38,15+24,13+37$. Each has isomorphic simple head and
socle and a simple middle factor. The heads are
$m_{10}^0,m_{15}^0,m_{13}^0$, respectively.
Use $X_{\mathrm{M}}$ and its adjoint with all projective bimodule summands removed.
The adjoint takes $185^0,186^0,187^0$ back to the respective
simple modules. By adjunction the maps onto and from these simple
modules induced by the head and socle each span the corresponding
space of homomorphisms and are nonzero in the stable category.
Hence the first map is zero on any projective summand of the
image and the second has zero projection to it. Indeed the composite
with the idempotent of this summand in either case is zero in the stable
category and so is zero. Such a summand would survive on removing
both end factors.
The normalised functor takes the simple middle factor to an
indecomposable nonprojective module by
\cite[Lemma~3.1(1),(5),(6)]{ar14127301},
since the blocks have positive defect and split semisimple
quotients. Thus the image has no projective summand.
On restricting the Monster permutation module on cosets of
$Q$ to $G$, the stabilisers are trivial or conjugate in $G$
to $Q$, since $G$ has one class of elements of order $7$.
The three images are therefore indecomposable trivial source
modules with vertex $Q$.

\enlargethispage{4pt}
The Brauer construction gives
\[
 \st(L_u,V)\simeq\Hom_{k[\Norm_G(Q)/Q]}(P_u,V(Q))
\]
by Lemma~\ref{lem:linehom}, since $L_u(Q)=P_u$ and
the vertices have order $7$.
The maps to the three simple quotients now show that the images
are $L_a,L_b,L_c$, respectively. The Cartan matrix for these
six simple modules has diagonal entries $2$ and entries $1$
between neighbours in the order $c,b',a,a',b,c'$, with all
other entries zero. Indeed the dimensions of the spaces of stable homomorphisms
between any two such summands are the corresponding
Cartan entries. The entries for $a,b$ and $b,c$ vanish
by the Monster calculation of Appendix~\ref{app:sevm9}
and the stable equivalence. In the path computed below
the degrees are $128,52,20,20,52,128$. Since $c$ is not adjacent
to $b$, the neighbour of $c$ is $b'$. Since $a$ is not adjacent
to $b$, it must be next to $b'$. This fixes the
order up to reversal.

The module $L_c$ can be determined before finding the images of the
simple middle factors. The module $R_*$ of Appendix~\ref{app:th}
has vertex $Q$, trivial source and simple head $187^0$.
The map to its head is nonzero in the stable category, so the formula
above gives $R_*\simeq L_c$. In particular the character of $L_c$ is
$187+188$. Only characters $185$ through $188$ in the block have
degree at most $9254518784$, the dimension of this module,
and their restrictions to regular classes have rank $4$.
The ordinary character calculation for $L_b$ below uses
only this determination of $L_c$. After that calculation
Appendix~\ref{app:start} gives the simple images
$H=(188-187)^0$, $j=(194-186)^0$ of the middle factors
of the Monster modules with characters $13+37,15+24$,
respectively. Thus $L_b$ has layers $Y_0/j/Y_0$,
where $Y_0=186^0$.

The same argument with the Baby Monster and Monster modules
shows that the composite $X_{\mathrm{M}}I_{\mathrm{M}}$ takes
$\mathcal{L}_a,\mathcal{L}_b$ of Appendix~\ref{app:start}
to $L_a,L_b$, where $I_{\mathrm{M}}$ is the normalised summand of
induction denoted there by $I$. Thus in the stable category
$\mathcal{F} Y$ sends $L_a,L_b$ to modules with radical layers
$(4+5+9)/(3+19)/(4+5+9)$ and $(6+7)/8/(6+7)$,
respectively. Use the maps for the arrows given in that appendix.

\par
By the calculation of the second syzygy at the beginning
of Appendix~\ref{app:spinmid},
$\Omega^6 L_a\simeq L_{\omega^3a}=L_{a'}=I$ in a minimal projective resolution,
where $\omega$ is the conjugation character on $Q$.
Indeed $\omega^3$ is the quadratic character above.
On restriction to $Q$ the second syzygy preserves the nonprojective summands by
periodicity, so $I$ and $L_a$ have the same trace at a
generator of $Q$. Indeed the trace on a permutation
lattice equals the number of trivial summands on $Q$.

\paragraph{Tensor product.}
Inflate the Baby Monster lattice $b_2$ of degree $4371$ to $G$.
Its restriction to $Q$ is a permutation lattice. Its Brauer quotient
is simple of dimension $10$. The proof of both assertions works over the unramified ring of
Appendix~\ref{app:th} and its residue field.
The image of $Q$ in the Baby Monster is conjugate to a subgroup of
the Thompson group, since the Baby Monster has just one class of
elements of order $7$. Both possible fusions of conjugacy
classes from the Thompson group into the Baby Monster
in \cite{CTblLib} give the sum of characters $2,3$ of degrees $248,4123$
in different blocks, with values $3,7$ at $q\in Q^\times$.
By Appendix~\ref{app:th} the reduction in dimension $248$
restricts to $Q$ as three trivial modules and $35$ copies of $kQ$.
The same Jordan form follows from the \href{https://brauer.maths.qmul.ac.uk/Atlas/v3/matrep/ThG1-f7r248B0}{standard Thompson matrices}
$x,y$ in dimension $248$ over $\mathbb{F}_7$. For
$u=((xy)^3xy^2)^3$ the ranks of $(u-1)^i$, $0\leq i\leq7$,
are
\[
 248,\ 210,\ 175,\ 140,\ 105,\ 70,\ 35,\ 0.
\]
Thus $u$ has order $7$ and Jordan blocks $1^3,7^{35}$.
The block of defect $1$ containing $4123$ has seven real-valued
ordinary irreducible characters of degrees
\[
 4123,\ 2572752,\ 4123000,\ 11577384,\ 40199250,\
 81153009,\ 111321000 .
\]
For inertial index $e$ the number of characters is $e+6/e=7$.
If $e=1$, then all seven have the same reduction and hence the
same degree, which is impossible. Thus $e=6$. The full tree is a path since every vertex is real
(see \cite[\S4.1.2, p.~2838]{ar170107097}).
For an ordering of the seven degrees $d_i$ take
$u_0=0$ and $u_i=d_i-u_{i-1}$. Of the $7!$ orders, exactly eight
give $u_i>0$ for $1\le i\le6$ and $u_7=0$, counting reversals
separately. All eight have $4123$ at an end. Its reduction is therefore
simple. Its vertex has order $7$,
so Mackey's formula applied to induction from a source implies that all Jordan blocks
of length less than $7$ at $Q$ have the same length. On the unramified lattice the
indecomposable nonprojective summands are trivial or cyclotomic, of respective lengths
$1$ and $6$ on reduction and traces $1,-1$ at $q$, as in the
proof in Appendix~\ref{app:th}. Trace $7$ forces seven
trivial summands. On the lattice of degree $248$ the
Jordan blocks found above likewise exclude cyclotomic
summands. The whole lattice is therefore permutation on
$Q$, and its Brauer quotient has dimension $10$. Write
$\Cent_{2.\mathbb{B}}(Q)=Q\times L$ as in Appendix~\ref{app:inclusion}.
For a $7$-regular element $v$ of $L$, the section
$v\mapsto b_2(qv)$ is the Brauer character of this quotient.
The order and centraliser order of $qv$ are $7|v|$ and
$7|\Cent_L(v)|$, since the two commuting factors have coprime
orders. For columns $3,24$ of the ordinary table of $L$
these two conditions on the table of $G$ force the values
$-10,4$, respectively. On these classes, numbered $3,18$ in
the Brauer table, the irreducible Brauer characters of $L$ of
degree at most $10$ have the following values.
\[
 \begin{array}{c|r|rr}
 \text{Brauer character}&\text{degree}&3&18\\ \midrule
 1&1&1&1\\
 2&1&1&-1\\
 11&10&-10&4\\
 12&10&-10&-4
 \end{array}
\]
Thus the restriction of the quotient has Brauer character $11$
in block $7$, the reduction of ordinary character $15$. It is
therefore simple over the normaliser quotient.
For $u=c,b,b'$ the component of $b_2\otimes L_u$ in block
$73$ is a sum of modules with vertex $Q$ and projective modules.
Indeed $b_2$ is a permutation lattice on $Q$, so tensoring it with
the permutation lattice on $G/Q$ gives copies of that lattice and
of the regular lattice. At $Q$ the only possible block
of $L$ is block $12$ by Appendix~\ref{app:inclusion}, and
the direct factor of order $3$ of $\Norm_G(Q)/Q$ acts trivially.
Indeed it acts trivially on $b_2(Q)$ by self-duality and
on $P_u$ since its action there is determined by the head.
The Brauer quotient of the product is $b_2(Q)\otimes P_u$
before projection. It is projective, so its multiplicity
of $P_v$ is the dimension of Hom to $v$, namely
$[b_2(Q)\otimes v:u]$ by adjunction and self-duality of
$b_2(Q)$. This is the multiplicity of $L_v$ in the product.
In the order $(a,b,c,a',b',c')$ the two possible lists of
multiplicities are
\[
\begin{array}{c|cc}
 u&\mathrm{I}&\mathrm{II}\\ \hline
 c &(1,2,4,0,0,1)&(0,0,1,1,2,4)\\
 b &(1,1,2,0,1,2)&(0,1,2,1,1,2)\\
 b'&(0,1,2,1,1,2)&(1,1,2,0,1,2).
\end{array}
\]
Each column uses the same simple module of dimension $10$
in all three products. For the path with $i=48$, $j=42$
below, the two orders of the six Brauer characters in CTblLib
for $2^2.\mathrm{L}_3(4).2^2$ are
$(36,39,41,37,38,42)$ and $(37,38,42,36,39,41)$.

The following calculation gives the local Cartan matrix and the
possible orders of the characters. In the construction of
\cite[\S3, Table~1, pp.~123--124]{AW04},
the normaliser of $Q$ modulo $Q$ has a direct factor of
order $3$, acting faithfully on $Q$. The other factor is
the centraliser of a $2A$ involution in $\mathrm{He}{:}2$.
Indeed the parity condition on $7{:}6$ and $\mathrm{He}{:}2$
determines the $C_2$ coordinate of the complement
$C_6=C_2\times C_3$ and leaves its
$C_3$ coordinate arbitrary. In the
\href{https://brauer.maths.qmul.ac.uk/Atlas/v3/permrep/Hed2G1-p2058B0}{action of degree $2058$}
take an involution with $154$ fixed points, which determines
class $2A$. Its centraliser and the intersection of that
centraliser with $\mathrm{He}$ have orders $322560$ and
$161280$, respectively. On the orbit of length $224$ both actions are
faithful. Computing the ordinary tables and comparing character
values and power maps up to permutations of the characters
and classes gives the two tables
\texttt{2\^{}2.L3(4).2\^{}2} and \texttt{2\^{}2.L3(4).2\_2}
in \cite{CTblLib}.

For the first group the five blocks of defect $1$ have
numbers $1,2,11,12,16$. Each has seven real-valued ordinary irreducible characters
with no six equal degrees, so the inertial index is $6$
and the entire tree lies on the real stem by \cite[\S4.1.2, p.~2838]{ar170107097}.
For each path up to reversal,
require the degrees of the Brauer characters labelling the edges
to be positive, the sum of the two degrees at the ends of each
edge to be divisible by $7$, and the multiplicity of each corresponding
projective indecomposable character in the following projective
characters to be nonnegative. Use products of characters of defect $0$ with
ordinary irreducible characters and inductions of irreducibles from a point
stabiliser of order $1440$ and a Sylow $2$-subgroup of order
$1024$ in the action of degree $224$. Starting at an end, subtract
the Brauer character of the preceding edge from the ordinary character
at the vertex on regular classes, taking zero at the first step.
Require nonnegative multiplicities upon restriction
to cyclic subgroups of order prime to $7$. For each resulting
Brauer character multiplied by an ordinary character of defect $0$,
require nonnegative ordinary multiplicities. In the block containing
the Brauer character require also nonnegative multiplicities
of the projective indecomposable characters.
For the five paths together form the products of the
resulting Brauer characters, their symmetric and exterior
squares and their exterior powers of degrees $3$ to $5$
up to half the dimension. Require nonnegative scalar
products with the sum at each edge of each path. These
sums vanish on singular elements, so only the values
on regular elements enter the scalar products.
Before imposing the conditions on products of these
Brauer characters, the numbers of paths are $1,1,2,2,4$
in the order of blocks above. Four simultaneous choices
remain after imposing all the conditions. In block $16$
the ordinary characters in order along the path are
\[
 44,\ i,\ j,\ 40,\ 85-j,\ 97-i,\ 45,\qquad
 i\in\{48,49\},\quad j\in\{42,43\}.
\]
In all four cases successive subtraction gives Brauer characters of
degrees $128,52,20,20,52,128$ on the edges. For either orientation,
multiply each of the four Brauer characters of degree $10$ by
the Brauer character of each edge. Take the scalar product of
each result with the sum of the two ordinary characters at the
ends of the edge $u$. Each column of the preceding array occurs
twice for each of the four possible decomposition matrices.

\paragraph{Determining the ordinary characters.}
Write the restrictions to the $7$-singular classes in the basis
given by $185,186,187$. For each of the six modules $L_u$, in the column
of the Cartan matrix indexed by $u$ add the entries of each pair
of extensions. This gives the coordinates by the formula for the
character of a trivial source lattice.
In particular the coordinates for $L_b,L_{c'},L_a$ are respectively
$(1,2,1),(0,1,2),(3,1,0)$. The other coordinates used
below are
\[
\begin{array}{c|rrrrrrrrrr}
 &188&194&195&196&198&204&209&221&226&241\\ \midrule
 185&0&1&1&1&-1&-2&-1&1&0&-1\\
 186&1&1&0&1&0&-1&0&-1&1&0\\
 187&1&1&0&0&1&0&-1&-1&0&1
\end{array}
\]
The component of $b_2(187+188)$ in the block is
\[
 185+2(186)+4(187)+4(188)+3(194)+195+196+198 .
\]
After subtracting one $L_c$ no constituent occurs $4$ times, so column
$\mathrm{II}$ is impossible. Subtract $4L_c$ from the original
product. Only $186,194$ still occur at least twice, so the
coordinates of $L_b$ force $L_b=186+194$. After subtracting
$2L_b$ the remaining constituents are $185,194,195,196,198$.
To obtain the third coordinate of $L_{c'}$, both $194$
and $198$ are necessary. They already give $(0,1,2)$,
and all other constituents increase the first coordinate.
Thus $L_{c'}=194+198$ and the remaining
$185+195+196$ gives $L_a$, since these three constituents admit no
nonzero subcharacter vanishing on the singular classes.

From the component of $b_2(186+194)$ in the block subtract
$L_a+L_b+2L_c+2L_{c'}$. This gives
\[
 L_{b'}+\text{a projective character}
       =188+194+195+2(196)+198+204+209+221 .
\]
For the remaining calculation use $j$ and the cover of
$S=195^0$ proved in Appendix~\ref{app:start} from the
preceding characters of $L_a,L_b$. The simple module $S$ is a summand of the restriction of
$m_{10}^0$ by Appendix~\ref{app:bm}. It is therefore a
permutation module on $Q$. As for $185,186,187$, its lattice
over $W(k)$ is permutation on $Q$, so its Brauer quotient has dimension
$20$ by its character. Thus there is no nonzero map $L_{b'}\to S$,
since $b'$ has degree $52$ and a nonzero map to a simple
from a module without projective summands remains nonzero in the stable category.
In particular $195$ cannot occur in its lift. Projection
onto such a constituent, with the image as lattice, would give
a nonzero quotient on reduction. Subtract $P_S=195+196+204$.

The argument also excludes $194$. Write $D=\operatorname{rad} L_b$
over $k$. In the two sequences
\[
 0\to D\to L_b\to Y_0\to0,\qquad 0\to Y_0\to D\to j\to0
\]
apply $\st(L_{b'},-)$. The spaces with targets
$\Omega Y_0$ and $\Omega^{-1}Y_0$ vanish. Indeed adjunction in the
stable category for $k[G/Q]$ gives the summands selected by $P_{b'}$ in
$\widehat{\mathrm{H}}^{-1}(Q,Y_0)$ and $\widehat{\mathrm{H}}^1(Q,Y_0)$.
In degree $-1$ the kernel of the norm on coinvariants is
$Y_0(Q)=b$ by a permutation basis. More precisely, the natural
map from invariants to coinvariants induces this isomorphism,
as is seen on the trivial module and $kQ$. In degree $1$ the
cohomology is $b\otimes\Hom(Q,k^+)$, on which the factor of
order $3$ acts nontrivially. Since $\st(L_{b'},L_b)=0$
by the Cartan matrix,
$\st(L_{b'},D)=\st(L_{b'},j)=0$. A nonzero map to a
simple module from $L_{b'}$ cannot factor through a projective.
Also $\st(L_{b'},Y_0)=0$ since $Y_0(Q)=b$.
As $194^0=Y_0+j$, an occurrence of $194$ would give a
quotient $Y_0$ or $j$ by the same projection argument.
Among the remaining constituents $188,196,198,209,221$ the only
subcharacter with coordinates $(1,2,1)$ is $188+196$.
Indeed before excluding $194$ the sole other possibility is
$188+194+196+198+209+221$.
This proves the formulae for $L_{c'}$ and $L_{b'}$ used at $198$ and $204$
in Appendix~\ref{app:start}.

From the component of $b_2(188+196)$ in the block subtract
$L_b+2L_c+L_{b'}+2L_{c'}$ as in column $\mathrm{I}$. This leaves
\[
 2(194)+3(195)+4(196)+3(198)+3(204)+209+
                   4(221)+2(226)+231+241 .
\]
This is the character of $I$ plus a projective character.
Its value at a generator of $Q$ is $112$, the dimension
of $P_{a'}$.

The simple module $S$ is a quotient of $L_a$ by projection onto
the ordinary constituent $195$. This map survives in the stable category. The Brauer
quotient of $S$ therefore contains $a$ and has dimension $20$,
so it equals $a$. There is no nonzero map from $I=L_{a'}$ to
$S$. Thus $195$ does not occur in $I$.

\par
\paragraph{Determining the projectives.}
As $P_S=195+196+204$ and no other cover contains $195$,
subtract three copies to leave
\[
 R=2(194)+196+3(198)+209+4(221)+2(226)+231+241 .
\]
Let $P$ be the projective character $R-I$. The first claim is that
$231$ does not occur in $P$. Write $e$ for the sum of the primitive
idempotents at the twelve remaining vertices in the
basic algebra. After restriction to this corner the
calculation with the image of $\Omega^6 L_a$ gives
\[
 \dim\st(I,eP_H)=1,\qquad \Ext^1(I,eP_H)=0 .
\]
Here $I$ also denotes its restriction. Since the first extension
group vanishes, the coefficient sequence in Appendix~\ref{app:spinmarks}
shows that every homomorphism $I\to eP_H$ lifts to a map between
the lattices. Since the only ordinary
constituent of $eP_H$ is $231$, the nonzero space of maps
forces $231$ to occur in $I$. The calculation of these
dimensions below uses only $\Omega^6 L_a$, independently
of the character of $I$.

There are $11$ subcharacters of $R$ vanishing on the singular
classes and omitting $231$, including zero. For this count let
$x_i$ be the coefficient at $i$ and use the three coordinates
above. The equations are
\[
\begin{aligned}
 x_{194}+x_{196}-x_{198}-x_{209}+x_{221}-x_{241}&=0,\\
 x_{194}+x_{196}-x_{221}+x_{226}&=0,\\
 x_{194}+x_{198}-x_{209}-x_{221}+x_{241}&=0 .
\end{aligned}
\]
Of these $11$ characters, $194+209+221+241$ cannot be projective.
Indeed $194^0=Y_0+j$, and the projective covers of $Y_0,j$
contain $186,198$, respectively. The other $10$ characters
are the nonnegative sums of $P_j,P_l,P_B$ bounded by $R$,
with the projective characters of Appendix~\ref{app:start}.
Thus $I=R-rP_j-pP_l-tP_B$ with
$0\le r,t\le1$ and $0\le p\le2$. Ten triples give nonnegative
characters.

For the stable equivalences of Morita type on successive
corners, use \cite[Lemma~3.4]{ar14127301}, as in the argument on
restriction to corners in Appendix~\ref{app:start}. The algebras are split symmetric
without simple projectives, and at each deletion the
omitted simples correspond in both directions. Apply the
mutations there for the first twelve pairs to the image of
$\Omega^6 L_a$ on the side of $F_4(2){:}2$, and take the
restriction at each deletion, removing projective summands.
By the same argument, on restriction $I$ acquires
no projective summand, and its image under
the normalised functor has no projective summand at an
omitted vertex. Thus projective summands removed from the image
before restriction would still be projective after restriction.

After deleting $j$, and again after deleting $l$, let $v$ be the
dimension vector of the corresponding module for $F_4(2){:}2$,
written as a column with the vertices in increasing order.
Let $C$ be the corresponding Cartan matrix. This gives
\[
 \begin{array}{c|l|c}
 &v^{\mathrm{t}}&v^{\mathrm{t}}C^{-1}v\\ \midrule
 17&(0,2,1,1,1,1,1,1,0,1,2,2,0,0,0,0,0)&717/266\\
 15&(0,1,1,2,1,2,1,0,2,2,1,0,0,0,0)&857/323
 \end{array}
\]
Here the first column is the number of vertices.
The two norms at each step are congruent modulo $\mathbb{Z}$,
since $\dim\End-q$ is invariant by \S\ref{sev:start} and
endomorphism dimensions are integral. For block $73$ the Gram matrix
of the irreducible Brauer characters on regular classes is the inverse
of the Cartan matrix by Brauer reciprocity. Orthogonally projecting
off the span of the characters of the omitted simples gives the
inverse of the principal submatrix of the Cartan matrix on the
remaining vertices, by block inversion. For $17$ vertices use the restrictions to regular classes of
\[
 185,186,187,188,195,201,194 ,
\]
and for $15$ vertices adjoin $198,209$. These span the characters
of the corresponding deleted simples. Subtract the values in the last column
from the squared norms of the projections for block $73$.
The first congruence gives $r=1$. Indeed for $r=0$ the five differences in the order below
have numerators $7947,5021,3957,2095,1563$ over $266$.
For the five remaining pairs $(p,t)$, in the order
$(0,0),(0,1),(1,0),(1,1),(2,0)$,
the differences for $15$ vertices are
\[
       3713/323,\quad806/323,\quad2853/646,\quad-377/646,\quad1 .
\]
Only $(r,p,t)=(1,2,0)$ survives, proving the formula.

\par
\paragraph{A second module with constituent $241$.}
After twelve deletions the restriction of the lattice $I$ has
components $221,231,241$. The corresponding module for $F_4(2){:}2$
in the algebra of dimension $592$ has dimension vector
\[
 (2,7,2,5,7,3,4,1,3,1,2,4)
\]
in increasing order of vertices. Use the maps on the original
module given above and the restrictions of the projective covers in
Appendix~\ref{app:spinmarks}. Computing homomorphisms by imposing
the relations on lifts of bases of the heads, then factoring out
the span of composites through projectives, gives the following dimensions
for the corresponding modules on the corner of block $73$.
For the last column apply the same calculation to the first syzygy in the source.
Both columns agree in the two directions.
\[
 \begin{array}{c|cc}
 \text{pair}&\dim\st&\dim\Ext^1\\ \midrule
 I,eP_j&1&0\\
 I,eP_l&0&0\\
 I,eP_H&1&0\\
 I,eP_Z&0&0\\
 I,I&1&0
 \end{array}
\]
The lifting argument for
\hyperref[app:spinmarks]{restrictions of the projective covers} applies to
each pair since the restricted modules have integral lifts
and these first extensions vanish.
\par\endgroup

\clearpage\section{The integral comparison and duality}\label{app:integral}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\D\relax\newcommand{\D}{\mathscr{D}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\sh\relax\newcommand{\sh}{\underline{\Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\PH\relax\newcommand{\PH}{\operatorname{PHom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\pr\relax\newcommand{\pr}{\operatorname{pr}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\add\relax\newcommand{\add}{\operatorname{add}}
Let $p=7$, $k=\overline{\mathbb{F}}_7$, $\OO=W(k)$ and
$K=\operatorname{Frac}(\OO)$. Work with left modules. A lattice is a
module free of finite rank over $\OO$. A bar denotes reduction
modulo $p$. Underlined Hom denotes the quotient by the
maps which factor through projectives. For a symmetric order the
lattices form a Frobenius category. Indeed, dualising projectives
gives enough relatively injective objects, which are again projective.

\paragraph{The integral equivalence.}
Use the stable equivalence over $k$ and the first twelve
pairs proved in Appendix~\ref{app:start}. The functor is obtained from
a summand of restriction and two complexes of bimodules, followed
by mutations of projectives and passage to corners at corresponding
pairs of simples. The projectives of block $73$ of $2.\mathbb{B}$ undergo no mutation.
This appendix shows that tensoring with a single bimodule, free of finite rank over $\OO$
and projective on each side, induces the equivalence between the stable categories
of lattices for the corner of block $73$ and for an order associated with
$F_4(2){:}2$ whose reduction is the algebra of dimension $422$. Tensoring with the
dual induces the inverse. Reduction gives the original stable
functors on objects and maps. Conjugating contragredient duality on the
corner of block $73$ by this equivalence gives a functor induced by a Morita equivalence from
the opposite order composed with $\OO$-duality. The two projection
sequences of Appendix~\ref{app:index} use the same representative of
the middle term up to projective summands and the same stable self-duality.

The orders are constructed successively. This requires neither uniqueness
of the order with given reduction nor a lift of a given
anti-isomorphism on the arrows. Use the restriction of the
projective cover of $j$ in block $73$ before determining its layers.
Construct the anti-equivalence before determining which simple modules
of block $73$ correspond to $13,14$.

\subsection{Tensoring with a bimodule and its dual}

Let $A,B$ be symmetric $\OO$-orders whose reductions are split
basic algebras with no projective simple modules. Suppose that
$M$ is a $B$-$A$-bimodule, free of finite rank over $\OO$ and projective on both sides, and
that $\bar M\otimes_{\bar A}-$ induces a stable equivalence.
Write $N=\Hom_{\OO}(M,\OO)$. By symmetry, tensoring with $N$ is
both left and right adjoint to tensoring with $M$, compatibly with reduction. Thus $\bar N$ induces
the inverse, by adjunction in the stable categories. The claim is that
\[
    N\otimes_B M\simeq A\oplus P,\qquad
    M\otimes_A N\simeq B\oplus P'                                      \tag{1}
\]
as bimodules, with $P,P'$ projective over the respective
enveloping orders.

A projective summand on reduction lifts and splits. Lift the projective
by idempotents, its inclusion by projectivity and its retraction by
duality and symmetry. Their composite is invertible by Nakayama's lemma.
This also works for $B\otimes_{\OO} A^{\mathrm{op}}$, which is symmetric.
To normalise $M$, split off the lifts of all projective bimodule
summands of $\bar M$. Tensoring any such summand with a lattice
over $A$ gives a projective over $B$, as is seen first on the
free bimodule. Duality normalises $N$ at the same time. The omitted
terms in each tensor product in (1) are projective bimodules.
Indeed, if one factor is a free bimodule, this follows from
projectivity of the other factor on the remaining side, and
the property passes to summands. Thus it suffices to prove (1) for the
normalised bimodules.

\paragraph{Images of simple modules.}
By the normalisation argument of Section~\ref{ap:lifting:stable}
for the opposite algebras, neither $\bar M$ nor $\bar N$
introduces a projective summand on a simple module.

\paragraph{Proof of (1).}
Reduce the unit $A\to N\otimes_B M$ of the adjunction and evaluate it
at any simple $S$. The resulting map is an isomorphism in the stable
category. A representative of its stable inverse is a left inverse
in the module category, since $\End(S)=k$ and $S$ is nonprojective.
The complement is zero in the stable category, hence projective.
The simple left modules are the summands of $\bar A/\radm\bar A$.
Thus the reduced unit induces a monomorphism on the heads of
the right modules and splits on the right, since these modules are projective.
The same projectivity holds before reduction.
Lift this retraction using projectivity of the target and make
the composite the identity by Nakayama's lemma. The
cokernel $P$ is therefore a right projective lattice with
$\bar P\otimes_{\bar A}S$ projective on the left for every $S$.

For one primitive $e$ of each type, lift this left projective
into $\bar P e$ along $\bar P e\to\bar P\otimes_{\bar A}S_e$,
where $S_e$ is the head of $\bar A e$. Summing the resulting maps from the
tensor products $(\bar P\otimes_{\bar A}S_e)\otimes_k e\bar A$ gives an isomorphism on
the heads as right modules, hence an isomorphism of right projectives and
therefore of bimodules. Thus $\bar P$ is projective as a bimodule.
Lift it to a projective bimodule over $\OO$ and lift the
isomorphism from its reduction to $\bar P$. The resulting map
to $P$ is invertible by reduction, so $P$ is projective and the
unit splits as a bimodule map. The other unit
gives the second assertion. The result is an equivalence of stable
categories of lattices with the stated adjunction isomorphisms. If
the reduced functor induces a bijection on simple modules in the
stable categories, normalisation gives actual isomorphisms on
simples in both directions. Thus $\bar P\otimes_{\bar A} S=0$
for all simples $S$. Nakayama's lemma gives first $\bar P=0$ and
then $P=0$, and likewise $P'=0$.
Then the normalised functor is a Morita equivalence over $\OO$.

The argument over $k$ also applies to a bimodule given only over $k$.
In that case the splitting of the unit on right modules and the
description of its cokernel as a sum of tensor products prove (1)
directly over $k$.

\subsection{Restriction to corners and the projective covers of omitted simples}

Let $e$ in $A$ and $f$ in $B$ be sums of orthogonal primitive
idempotents. Use the same letters for their reductions.
Suppose the stable equivalence and its inverse induce mutually
inverse bijections between the simples annihilated by $e$ and those
annihilated by $f$. These are the simple modules omitted on restriction to the corners. After the
normalisation above they correspond as modules. Since
$f\bar M\otimes_{\bar A} S=0$ for each omitted $S$,
$fM\in\add(eA)$ on the right. Similarly $eN\in\add(fB)$,
whence $Me\in\add(Bf)$ on the left. It suffices to consider the heads of the reductions. Indeed, the multiplicities of the indecomposable
right projectives are the dimensions after tensoring with the
corresponding simple left modules. Thus $fMe$ and $eNf$ are separately projective,
and the pairing between $M$ and $N$ restricts to a perfect pairing between them. Evaluation gives
\[
 fMe\otimes_{eAe}eU\simeq f(M\otimes_AU),\qquad
 eNf\otimes_{fBf}fMe\simeq e(N\otimes_B M)e.                         \tag{2}
\]
For instance the first formula follows by taking summands of sums
of $eA$. Both formulas are natural on lattice maps.

In (1), the proof of Proposition~\ref{ap:lifting:prop:cuts}
on the opposite algebras shows that $\bar P$ belongs to
$\add(\bar A e\otimes_k e\bar A)$. Indeed the reduced composite
and its dual take each omitted simple to itself. Lifting the
projective summands gives $P\in\add(Ae\otimes_{\OO}eA)$.
Thus $ePe$ is projective over the enveloping order of $eAe$,
and likewise for $P'$. Hence
the identities in (1) can be restricted to corners, although the projective cover of an
omitted simple need not restrict to a projective.

On reduction apply Lemma~\ref{ap:lifting:lem:proj} and the
argument on projective summands after
Proposition~\ref{ap:lifting:prop:cuts} to the opposite algebras.
For a projective-free $\bar A$-module $U$, the restriction $eU$
is projective-free and every projective summand of $\bar M U$
remains projective on restriction by $f$. Thus in (2) these summands can be
discarded before or after restriction when computing
the image of $eU$ in the stable category. The covers of corresponding omitted
simples restrict to projective-free modules which correspond
in the stable categories, also after further normalisation.
The same assertions hold for the dual modules over the opposite
orders.

\subsection{Lifting the bimodules}

\paragraph{The three stable equivalences of blocks.}
For restriction from block $73$ of $2.\mathbb{B}$ to $C_2\times\mathrm{Th}$
with the nontrivial character of $C_2$ and projection to the principal
block of $\mathrm{Th}$, take the summand $Y$ of Appendix~\ref{app:inclusion}.
For the two summands with vertex $\Delta P$, the lifts of the
inverse images of the trivial module have characters $\chi_{187}$
and $\chi_{188}+\chi_{201}$.
Thus the requirement $Y(187^0)=k$ distinguishes the summands.
For $G=\mathrm{Th}$ and $F_4(2){:}2$, use the complexes from the
principal block of $G$ to that of the common Sylow normaliser $N$.
The Sylow subgroup $P$ is elementary abelian of order $49$,
so its normaliser controls fusion. Apply
\cite[\S6.2.1, Theorem~6.3]{Rouq01} over a finite extension of
$\OO$ containing the roots of unity required in
\cite[\S5, Hypothesis~2]{Rouq01}, and reduce to $k$. The construction below lifts
the resulting complexes over $\OO$. In both groups $N$ acts
transitively on the eight lines of $P$ by Appendix~\ref{app:start}.
Take as orbit representative the
subgroup $Q$ of order $7$ with centraliser of order $1176$ in
$\,{}^3D_4(2){:}3$. The differential is the map induced from the
local map at $Q$, followed by multiplication. Use the same local map and its
extension to the stabiliser of $\Delta Q$ for the two groups.
Indeed the two normalisers of $Q$ have orders $7056$ in $G$ and
$882$ in $N$ and coincide for the two choices of $G$ under the
isomorphisms in Appendix~\ref{app:th}. The formula there is
for right modules. To use it on the left, turn a $G$-$N$-term
$V$ into an $N$-$G$-term by setting
$n\cdot v\cdot g=g^{-1}vn^{-1}$ for $v\in V$. This preserves
the degrees and gives an isomorphism of tensor products via inversion in
the two group algebras. Compose the functor for $\mathrm{Th}$ with the inverse of the one for $F_4(2){:}2$,
as for the images in Appendix~\ref{app:start}.

Every term is a summand of a permutation module for a product of groups.
At $Q$ the term in degree $-1$ for the centralisers is the
regular bimodule of $Q$ tensored with a projective bimodule on
the complementary factors $\mathrm{L}_2(7)$ and $7{:}3$. Extension to
the stabiliser of $\Delta Q$ preserves the property by induction and
splitting over the product of the centralisers, whose index in
the stabiliser divides $6$ by its action on $Q$. Induction,
block projection, the sign idempotent and passage to summands
preserve it. As in the proof of Theorem~\ref{th:criterion}, the
idempotents defining the summands lift over $\OO$ and every homomorphism
between the summands lifts. In particular the actual differential can be lifted,
with no second differential to constrain it. Separate projectivity
lifts as in \S1.

For a two-term lift $d:L\to M$ in degrees $-1,0$, choose an
embedding $j:L\to I$ in a projective bimodule with lattice
quotient, by dualising a projective surjection. Set
$U=\operatorname{coker}((d,j):L\to M\oplus I)$. It fits in
$0\to M\to U\to I/jL\to0$, so is a lattice. On either side
the injection $(d,j)$ splits by relative injectivity of $L$,
so $U$ is separately projective. The complex with differential
$(d,j)$ maps quasi-isomorphically to $U$ in degree $0$ and
projects to the original complex with kernel $I$ in degree
$0$. After tensoring with a lattice the latter kernel is projective.
These statements persist after reduction. Use the adjoint for the reverse direction.
Lift primitive idempotents to obtain the basic orders.

\paragraph{Mutations for the algebra associated with $F_4(2){:}2$.}
For a standard derived equivalence from left $\bar B$-modules,
let $\bar L$ be its two-sided tilting complex considered on the
right over $\bar B$, represented there by a bounded complex of
projectives. Thus for derived Hom from a tilting complex of left
projectives, use its $\bar B$-dual, with the action of the
target algebra in the homotopy category. Lift the terms of $\bar L$ first.
Given the differential modulo $p^a$, $a\ge1$, take any
lift $d$. In the reduced endomorphism complex $d^2/p^a$ gives a
cocycle of degree $2$ by associativity. Since $\Hom(\bar L,\bar L[2])=0$
in the homotopy category, this cocycle is a boundary. In degree $1$ lift a
map giving the boundary term by term, using projectivity. The resulting
map $h$ satisfies $dh+hd\equiv d^2/p^a\pmod p$. Thus
$(d-p^a h)^2\equiv0\pmod{p^{a+1}}$. The limit gives a complex
$L$ over $B$.
In its endomorphism complex over $\OO$ split off the contractible
summands corresponding to unit entries of the differentials.
The remaining complex reduces to a complex with zero differential, hence
is concentrated in degree $0$. Thus $\Gamma=\End_{K^b}(L)$ is free
and commutes with reduction and extension of scalars to $K$. The
alternating sum of the traces on the projective terms, with values
in $B/[B,B]$, composed with the symmetrising form of $B$, makes $\Gamma$ symmetric.
Indeed the termwise perfect
pairings give an isomorphism from the complex to its dual with
alternating signs. The splittings give a perfect pairing in degree $0$.
Suppose that $K\otimes_{\OO} B$ is semisimple, as it is initially
by Maschke's theorem. Over an algebraic closure of $K$, each old
simple occurs in cohomology in at most one degree, since otherwise
there would be a nonzero shifted self-map. A simple occurring with
multiplicity $m$ in degree $i$ thus gives a matrix factor of size
$m$ in the generic endomorphism algebra, with its old trace
coefficient multiplied by $(-1)^i$. Hence generic semisimplicity
is preserved. A corner inherits the
symmetric pairing and the coefficients on its surviving factors.

The argument requires a two-sided lift inducing the given functor on reduction.
Let $\mathcal{E}$ be the nonpositive truncation of the differential
graded endomorphism algebra of $L$, with cycles in degree $0$.
Its inclusion in the full algebra and its projection to $\Gamma$
are quasi-isomorphisms, also on reduction by the preceding
splittings. Use $L$ with its left $\mathcal{E}$-action and form
the two-sided bar complex $\operatorname{Bar}(\Gamma,\mathcal{E},L)$.
It is bounded above, finite in each degree and termwise projective
over $\Gamma\otimes_{\OO} B^{\mathrm{op}}$. Bar length lowers total
degree, and the inner factors are free over $\OO$. Forgetting the
left action gives $L$ in the derived category, by replacing $\Gamma$
by $\mathcal{E}$ and using the unit contraction. The length filtration
is finite in each total degree. The same construction reduces to $k$.
On reduction $\bar L$ is perfect over $\bar{\mathcal{E}}$ on the
left. Indeed $\bar B\in\operatorname{thick}(\bar L)$, and applying
$\Hom_{\bar B}^\bullet(-,\bar L)$ gives the assertion since
$\Hom_{\bar B}^\bullet(\bar L,\bar L)$ is quasi-isomorphic to
$\bar{\mathcal{E}}$. After extension of scalars the complex
is therefore perfect on the left over $\bar\Gamma$. On right modules
its tensor functor sends the regular $\bar\Gamma$-module to $\bar L$
with the given endomorphism action. It is an equivalence by the
tilting argument in Appendix~\ref{app:lifting}, \S\ref{ap:lifting:tilt}.
By the uniqueness proved there the reduced bar complex is isomorphic,
in the derived category of bimodules, to the given two-sided tilting
complex. Hence tensoring with it on the left gives the given
equivalence on left modules.

Truncate the bar complex in a sufficiently low degree $m<0$,
using the cokernel of the incoming differential there. This
cokernel embeds in the next term and is free over $\OO$. The
same truncation is valid on reduction. Indeed in sufficiently low
degrees the images in the exact tail are free over $\OO$. On
either side the reduced complex is a bounded-above projective
resolution of a perfect complex, hence homotopy equivalent to a
bounded complex of projectives. A contracting homotopy in low
degrees therefore splits the reduced cokernel off a projective.
The lifting argument of \S1 gives separate projectivity over $\OO$.
The subcomplex in degrees above $m$ consists of projective
bimodules, so after tensoring it is zero in the stable category.
Realise the shift $[-m]$ of the lowest term by $-m$ successive
cosyzygies using projective bimodules and sequences split on
each side. Thus tensoring on the left with the resulting
$\Gamma$-$B$-bimodule induces on reduction the required stable
functor on left modules. Use its adjoint for the reverse direction.
Use the given isomorphism of the target algebra with $\bar\Gamma$,
so no algebra automorphism over $k$ has to be lifted to an
automorphism of an order fixed in advance.

\paragraph{Iteration.}
For each fixed pair of orders the isomorphisms of functors
are natural on the stable categories.
For the two-term complex the maps forgetting $I$ and passing to
the cokernel are maps of complexes of bimodules. Tensoring with
a lattice preserves the quasi-isomorphism to the cokernel by
one-sided splitting. The extra term $I$ gives a projective module
after tensoring. Both maps commute with every lattice map and
with reduction. The same holds for truncation of the bar complex
and for the connecting maps defining the shifts. In normalising,
the projection and inclusion of the remaining summand are inverse
natural transformations stably. The evaluation isomorphisms in
(2) are natural on actual lattice maps. At a deletion, first
form the bimodules in (2) and then use the stable categories
of the corners. Restriction by an idempotent need not by itself
induce a functor on stable categories.
It is therefore possible to tensor the bimodules and apply (2) at
each deletion, normalising first. The vertex numbers for $F_4(2){:}2$
refer to the algebra at the step when the pair is found.
\[
\begin{array}{c|rrrrrrrrrrrr}
\text{block }73&X&Y_0&U_0&H&S&U&j&Z&l&W&V&T\\ \midrule
F_4(2){:}2&4&6&1&2&5&16&7&18&8&24&9&3 .
\end{array}
\]
In the table $V,T$ are the two simple modules interchanged by duality at $196$. In subscripts
of restricted projective covers $T$ still denotes this simple. Otherwise
$T$ below denotes the restriction of the projective cover of $U_0$. The reductions
have no projective simples at any stage, by the argument on restriction to corners
of Appendix~\ref{app:start} for these blocks of positive defect.
Thus \S1 applies at every step. After the twelve deletions apply
the mutations for $F_4(2){:}2$ in
Appendix~\ref{app:start} through dimensions
\[
 592,\ 579,\ 297,\ 231,\ 216,\ 256,\ 298,\ 340,\ 236,\ 258,\ 341,\ 422 .
\]
Write $F$ for the resulting stable equivalence induced by tensor product.
The argument works on the successive corners and requires no theorem on lifting
their equivalences to the full algebras over $\OO$.

\subsection{The anti-equivalence on the second order}

Let $D$ denote contragredient duality on block $73$ of $2.\mathbb{B}$. It
restricts to a duality on the basic order and then on its corner. Indeed the sets of simple modules used to form the basic
order and the corner are closed under duality. Inversion therefore
takes each chosen sum of primitive idempotents to a conjugate,
as the corresponding projectives and also their complements are
isomorphic on reduction and these isomorphisms lift. Equivalently,
conjugate the duality by the basic Morita equivalences.
Then $FDF^{-1}$ on the stable category of lattices is ordinary
$\OO$-duality followed by a functor from the opposite order
for $F_4(2){:}2$ to the order itself, induced by a bimodule
projective on both sides. For this assertion dualise each tensor
product, using one-sided projectivity to write Hom as tensor with
the adjoint. These isomorphisms commute with reduction.

Determine its action on simples over $k$ using only the
calculations for $F_4(2){:}2$ and the first twelve pairs.

\paragraph{Three simple modules for the algebra associated with $F_4(2){:}2$.}
At dimension $298$ write $S,U$ temporarily for the images of
the restrictions of the projective covers of $j,l$ in block $73$. These covers are self-dual.
By (2) and the mutations of Appendix~\ref{app:start},
$S=13$ and $U=13/14/13$ up to projectives, with radical layers
listed from the head. The induced duality therefore fixes both.
For each of the four pairs
\[
 (S,U),\quad(U,S),\quad(S,14/13),\quad(13/14,S)
\]
the space of stable homomorphisms from the first module to the second has
dimension $1$. The maps are the inclusions or projections at the
simple ends. Thus duality interchanges the cokernel $13/14$
of $S\to U$ and the kernel $14/13$ of $U\to S$ in the stable
category. Applying the same argument to the other two maps fixes
$14$. At dimension $298$ this also gives
\[
 0\to U\to\Omega(13/14)\to19\to0,\qquad
 0\to19\to\Omega^{-1}(14/13)\to U\to0 .
\]
Here $\Omega(13/14)$ and $\Omega^{-1}(14/13)$ have layers
$(13+19)/14/13$ and $13/14/(13+19)$, respectively. In each
direction indicated between $U$ and one of these terms, the
spaces of maps and of maps through projectives have dimensions
$2$ and $1$. In each case the equations for module homomorphisms give a map
of rank $3$ linearly independent of the maps through projectives.
Thus the maps
in the two sequences span the corresponding spaces of stable
homomorphisms. Duality reverses the triangles and interchanges $\Omega$
and $\Omega^{-1}$, so it fixes $19$. The three simples
$13,14,19$ remain the simples at the same vertices at each mutation
from dimension $298$ to dimension $422$.

\paragraph{The self-dual module $I$.}
Take the trivial source module $L_a$ of Appendix~\ref{app:spinline}.
Its image under $\mathcal{F} Y$ has layers
$(4+5+9)/(3+19)/(4+5+9)$ with the arrow maps of
Appendix~\ref{app:start}. The module $L_a$ itself is self-dual. Indeed the two
irreducible Brauer characters of degree $20$ of $2^2.\mathrm{L}_3(4).2^2$
(numbers $36,37$ in CTblLib~\cite{CTblLib}) are real-valued.
Thus the corresponding simple modules and their projective
covers are self-dual. The direct factor of order $3$ in $\Norm_G(Q)/Q$
acts trivially here, where $G=2.\mathbb{B}$ and $Q$ is the vertex
of $L_a$. The Brauer construction commutes with duality on
$7$-permutation modules, so Brou\'e's correspondence
\cite[Theorem~3.2(3)]{Broue85} gives $D L_a\simeq L_a$.
By the formula $\Omega^2 L_u\simeq L_{\omega u}$ in
Appendix~\ref{app:spinmid} and $\omega^6=1$,
$\Omega^{-6}L_a\simeq\Omega^6L_a$ stably. Since $D\Omega^6 L_a\simeq\Omega^{-6}D L_a$ stably, the
representative without projective summands of $\Omega^6 L_a$ is self-dual.
Take this representative before any deletions and denote its
restriction by $I$, as in Appendix~\ref{app:spinline}. It remains
self-dual. This argument does not interchange a syzygy and
restriction by an idempotent.

\paragraph{Six objects fixed by the composite.}
Apply (2) to $FDF^{-1}$, using the opposite
algebra and omitting $13,14,19$ on both sides. In the resulting
algebra of dimension $254$, use the following anti-isomorphism
$\theta$. On the primitive idempotents it induces
\[
             \sigma=(11\ 17)(12\ 22)(15\ 20)(21\ 23).
\]
Write paths in the order in which the arrows are traversed. For
an arrow from $i$ to $j$ use the component with left idempotent
$e_j$ and right idempotent $e_i$, so that writing the action of
paths on the right amounts to using the opposite algebra.
In each component take the
first basis vectors of the radical independent modulo its square
and the preceding choices. Work over $\mathbb{F}_7$ before extending scalars to $k$.
For the mutations of Appendix~\ref{app:start}, start with the
basis and multiplication in dimension $502$ of
Appendix~\ref{app:bm}, using the vertex numbering of
Appendix~\ref{app:th}. Order the vertices by their numbers and
keep the order within each space of maps on passing to a corner.
For minimal approximations use the first independent maps modulo
compositions with radical maps among the approximating summands.
Order the components of a cochain by degree, source summand, target
summand and basis index, in this order. For a kernel use reduced row
echelon form, taking the successive unit vectors as the values
of the nonpivot coordinates.
For maps modulo homotopy take the first independent cycles modulo
boundaries. The radical of the endomorphism ring of one indecomposable summand is the kernel of the
residue map to $\mathbb{F}_7$.

For the initial right mutation use left mutation over the opposite
algebra and take the opposite of the resulting algebra. Use left mutation
directly for the change from dimension $592$ to $579$. For the other
mutations compute right approximations directly and left mutations by
passing to the opposite algebra. In particular, keep the order of
the two arrows from $17$ to $12$ and from $22$ to $11$. The table
gives the initial and terminal vertices and the images in these bases.
\[
\begin{array}{c|rrl@{\qquad}c|rrl}
x&\text{from}&\text{to}&\theta(x)&x&\text{from}&\text{to}&\theta(x)\\\midrule
\mathrm{a}&10&17&\mathrm{d}&\mathrm{m}&20&12&\mathrm{-s}\\
\mathrm{b}&10&20&\mathrm{f}&\mathrm{n}&20&15&\mathrm{3n+3ldbn}\\
\mathrm{c}&10&23&\mathrm{o}&\mathrm{p}&22&11&\mathrm{h-i}\\
\mathrm{d}&11&10&\mathrm{a}&\mathrm{q}&22&11&\mathrm{3h-i}\\
\mathrm{e}&12&21&\mathrm{w}&\mathrm{r}&22&12&\mathrm{-3r}\\
\mathrm{f}&15&10&\mathrm{b}&\mathrm{s}&22&15&\mathrm{2m}\\
\mathrm{g}&17&11&\mathrm{3g}&\mathrm{t}&22&21&\mathrm{-v+3veoah}\\
\mathrm{h}&17&12&\mathrm{p-q}&\mathrm{u}&23&11&\mathrm{3k-he-3koak}\\
\mathrm{i}&17&12&\mathrm{3p-q}&\mathrm{v}&23&12&\mathrm{3t}\\
\mathrm{j}&17&15&\mathrm{3l}&\mathrm{w}&23&22&\mathrm{2e+3eoak-2eoahe}\\
\mathrm{k}&17&21&\mathrm{u-2wp+2wq}\\
\mathrm{l}&20&11&\mathrm{3j}
\end{array}
\]
and the arrow $\mathrm{o}$ from $21$ to $10$ has image
\[
 \theta(\mathrm{o})=\mathrm{3c-2agdc-3akoc-2bldc+3cudc-3cwpdc} .
\]
Choose independent paths in increasing order of length,
breaking ties lexicographically within each pair of vertices. The numbers of
basis paths of lengths $0,\ldots,7$ are
$9,23,36,54,63,42,22,5$. Substitute the given images in reverse
order on each basis path, sending the idempotents by $\sigma$.
The resulting matrices have total rank $254$. For each of the $8392$
composable pairs of basis elements, expressing their product in
this basis and making the substitution gives the product of
their images in reverse order. This gives the anti-isomorphism over $\mathbb{F}_7$.

In dimension $422$ take the images under $F$ of the restrictions of
the projective covers in block $73$ and of $I$, without projective summands. On restriction
to the algebra of dimension $254$ write $N_i$ for the module
obtained from the cover at $i$. For the remaining module
keep the notation $I$.
Write $D_{14},D_{19}$ for the restrictions of the projectives
at $14,19$ just omitted. The induced anti-equivalence fixes
$N_{Y_0},N_Z,I,D_{14},D_{19}$ and exchanges $N_V,N_T$, by
duality on the projective covers in block $73$ and \S2. For the anti-equivalence
induced by $\theta$ the following table gives the length and the
dimension of the Hom space from the dual module to the image.
\[
\begin{array}{c|rrrrrrr}
\text{module}&N_{Y_0}&N_Z&I&D_{14}&D_{19}&N_V&N_T\\
\text{image}&N_{Y_0}&N_Z&I&D_{14}&D_{19}&N_T&N_V\\
\text{length}&3&5&10&49&18&11&11\\
\dim\Hom&1&1&1&11&3&2&2
\end{array}
\]
At vertex $i$ take the dual space at $\sigma(i)$ and for each
arrow $x$ the transpose of the action of $\theta(x)$. Solving
the linear equations for maps commuting with these arrows gives
the dimensions of the Hom spaces in the table. For these equations write the
images of basis vectors as rows and order the unknowns by vertex
and then by successive rows. There are $3,5,12,327,42,15,15$
unknowns, respectively. In each reduced row echelon form, setting
the nonpivot coordinates equal to the last unit vector gives
a map invertible on every vertex space. With different bases one
can determine which solutions over $\mathbb{F}_7$ are invertible at
every vertex. Thus the
covariant stable autoequivalence obtained by following the
induced anti-equivalence with the inverse of the one given by
$\theta$ fixes
the six objects $N_{Y_0},N_Z,I,D_{14},D_{19},N_V$. Conjugate
this autoequivalence by each mutation and apply (2) at each
deletion. Here apply (1) and (2) over $k$ only. The composite is
induced by a bimodule projective on both sides, since the two
vector space dualities cancel by tensor--Hom adjunction.
Conjugation by a mutation preserves this property by \S3.
\begin{enumerate}
\item The modules $N_{Y_0},N_Z$ have layers $15/10/20$ and
$12/21/10/23/22$. Unshifted right mutation at $(10,12,15,21,23)$
takes them to the simples $20,22$ in dimension $265$. Omit
these two vertices, writing $D_{20},D_{22}$ for the restrictions
of their projective covers. The dimension is now $189$. The
mutations $L(11,17,21),R(10,21)$ of Appendix~\ref{app:start}
give dimensions $138,169$ and take $I$ to the simple $21$.
Omitting $21$ leaves an algebra of dimension $138$.
\item In this algebra of dimension $138$, keep the notation $N_V,D_{19},D_{14}$
for the images without projective summands. For $M=N_V,D_{19}$ take
the identity of $M$ and representatives of a basis of $\sh(M,M)$, and form
linear combinations over $\mathbb{F}_7$. For each such endomorphism $h$, the image and kernel
of $h^{64}$ are complementary, since the chain of images stabilises
by this power for a module of length less than $64$. For $N_V$ this gives
summands of lengths $16,39$, with stable endomorphism rings
of dimensions $1,2$. In the second ring there is a nonzero
class represented by an endomorphism whose $64$th power is
zero, so this ring is local. The two summands are therefore fixed
separately, and the syzygy of the first is $15$. For $D_{19}$
the summands have lengths $3,26$ and their spaces of stable homomorphisms
have dimensions $\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)$
with sources indexing rows. This rules out an interchange.
The first summand, $(12+15)/11$, embeds in
$D_{14}=11/(12+15)/11$ with cokernel $11$. This embedding
spans the space of stable homomorphisms. Its cone is $11$, so the
autoequivalence fixes $11$.
Omit $11,15$. The first summand of $D_{19}$ restricts to $12$,
which is therefore fixed. Omit $12$.
\item On the three vertices $10,17,23$ the dimension is $24$.
$D_{20}=10/23$, $\Omega^{-1}D_{22}=10$ and
$\Omega D_{22}=17/23$. Thus $10$ is fixed. The fibre of
$D_{20}\to10$ gives $23$, and the cone of $23\to\Omega D_{22}$
gives $17$. Both simples are therefore fixed.
Each of the two spaces of stable homomorphisms is one-dimensional.
\end{enumerate}

Now reverse the deletions by the recognition argument in
Section~\ref{ap:lifting:back}, applied to the opposite
algebras for left modules. Thus simplicity on a corner gives
simplicity before the deletion, also for a permutation of
the remaining simples. To reverse a mutation, recall that
the covariant stable equivalence
is induced by tensoring with a bimodule projective on both sides.
If it fixes all simples, \S1 gives a Morita equivalence over $k$.
This Morita functor fixes each indecomposable projective and
thus fixes the inverse mutation complexes by uniqueness of minimal
approximations and their cones. Its derived conjugate fixes the old
projectives, hence the old simples by applying Hom from all shifts of the projectives.
Shifts commute with this argument. Reversing the steps first
shows that the covariant composite in dimension $254$ fixes
all the simples. Thus the induced anti-equivalence permutes
them by $\sigma$. Reversing the deletion of $13,14,19$ gives
$\sigma$ on the other nine vertices and fixes these three in
dimension $422$.

Apply normalisation and the last conclusion of \S1 to the bimodule
over $\OO$ inducing the equivalence from the opposite order. Composing the resulting Morita
equivalence with $\OO$-duality gives an exact anti-equivalence $\D$
on lattices. On the stable category it is naturally isomorphic to
$FDF^{-1}$. The explicit anti-isomorphism on the corner of
dimension $254$ was used to determine the permutation of the
simple modules. No comparison of the actions on arrows is needed.

On reduction $\D$ can be realised by vector-space duality and an
anti-isomorphism of the basic algebra of dimension $422$ permuting
the vertex idempotents. Indeed composition with vector-space
duality gives a Morita equivalence between basic algebras.
It takes the regular module to the regular module, since each
indecomposable projective occurs once. Choose the isomorphism
summand by summand and take endomorphisms.

\subsection{Ordinary characters, traces and lifting homomorphisms}

\paragraph{The decomposition matrices.}
For the order whose reduction has dimension $422$ take the vertices
$10,11,12,13,14,15,17,19,20,21,22,23$ in that order.
Counting matrix units over an algebraic closure of $K$ gives the Cartan
matrix $C=D_0^{\mathrm{t}} D_0$, where the entries in each row $d$ of $D_0$ are the ranks of
the lifted primitive idempotents on a simple module in characteristic
$0$. Computing $C$ from the algebra over $k$ gives determinant
$995$ and diagonal $(14,5,4,3,13,4,5,4,4,6,4,6)$.
Since $D_0 C^{-1}D_0^{\mathrm{t}}$ is an orthogonal projection,
$d C^{-1}d^{\mathrm{t}}\le1$. The same bound on any subset of columns with the
corresponding principal submatrix $C_0$ is necessary, by orthogonal
projection. For a partial row $v$ use the equivalent inequality
\[
 \det\begin{pmatrix}C_0&v^{\mathrm{t}}\\v&1\end{pmatrix}\ge0,
\]
since $C_0$ is positive definite. Adjoin coordinates in the stated order, allowing
the nonnegative integers with $d_i^2\le C_{ii}$ and imposing
the inequality for the initial set of columns at each step. The
successive numbers of nonzero possibilities are
\[
 3,8,12,21,39,51,51,40,43,31,21,16 .
\]
In these counts one must also extend the zero vector at each
step. The resulting nonzero rows are numbered from $0$ below.
\[
\begin{array}{r@{\ }l@{\qquad}r@{\ }l@{\qquad}r@{\ }l@{\qquad}r@{\ }l}
0&110010000001&4&110010000011&8&100001011000&12&211021111111\\
1&100010100100&5&110010000111&9&101010100100&13&000100000000\\
2&000000001000&6&000001000000&10&101010100101&14&000110000000\\
3&110000001000&7&100001100000&11&101010010111&15&000110010000
\end{array}
\]
Their outer products sum to $C$ and have rank $16$ modulo $7$
as vectors of matrix entries. They are therefore independent over
$\mathbb{Q}$. Hence every row occurs exactly
once. Since the lifted idempotents are defined over $\OO$,
Galois conjugates give the same row and thus coincide. The
Schur index divides the rank of each such idempotent over the
splitting field. Each row has an entry $1$, so all factors
split over $K$. Number the generic constituents by the
corresponding rows of $D_0$. Permuting
columns by $\sigma$ now forces the row permutation of $\D$ to be
\[
        (0\ 1)(2\ 6)(3\ 7)(4\ 9)(5\ 10).
\]
For the projective at $10$, inverse duality therefore sends the
intersection with component $7$ to the projection onto
component $3$ and the intersection with component $8$ to the
projection onto component $8$. Indeed an exact duality takes a saturated sublattice
on a given set of generic components, with quotient supported on
the complement, to the corresponding quotient on the permuted
components. The projective at $10$ is taken to itself by symmetry
and the permutation of the vertices.

For block $73$ of $2.\mathbb{B}$ the $16$ ordinary irreducible characters remaining after
passage to the corner are
\[
 199,200,210,211,221,223,224,226,229,230,231,238,239,240,241,245 .
\]
The first four have simple, pairwise distinct reductions on the
corner. Each other character occurs once in at least one of the projective characters
for $B,C,E,F$ and the dual pairs over $223,224$ and $229,230$
of Appendix~\ref{app:start}. The remaining characters of the block
have only composition factors annihilated by the idempotent of the corner. Taking the least common
multiple of the conductors of the values in CTblLib~\cite{CTblLib}
gives the following conductors in the stated order.
\[
 20,20,19,19,1,104,104,1,47,47,1,31,31,1,1,1 .
\]
Thus their values lie in $K$, which contains all roots of unity
of order prime to $7$. The entries of multiplicity $1$ again
give splitting. For the group algebra of a group $G$, use the
symmetrising form given by the coefficient of $1$. Its coefficient
on the matrix trace is $\chi(1)/|G|$. The $16$ degrees of the characters listed above
and the $27$ degrees in the principal
block of $F_4(2){:}2$ are all prime to $7$ by the ordinary
tables. Both group orders have $7$-part $49$. Hence the
coefficients have valuation $-2$, also after the changes of
order by \S3.

\paragraph{The trace pairing and the central idempotents.}
For lattices $U,V$ over either order $\Lambda$, write
$\PH_\Lambda(U,V)$ for the maps through projectives. After extending
scalars to $K$, pair maps in opposite directions by taking the matrix
traces of their composite on the multiplicity spaces, with the
coefficients of the symmetrising form above. Then
\[
 \PH_{\Lambda}(U,V)=\Hom_{\Lambda}(V,U)^\# ,
\]
where $\#$ denotes the dual lattice for this pairing. Compare
\cite[proof of Theorem~1.3, p.~284]{EGKL18}. Indeed for
$P=\Lambda$ the symmetrising form gives $\Hom_\Lambda(V,P)\simeq\Hom_{\OO}(V,\OO)$,
and evaluation at $1$ gives $\Hom_\Lambda(P,V)\simeq V$.
The pairing is evaluation, by cyclicity of the matrix trace.
Embed $U$ in a projective $P$ with lattice quotient. The sublattice
$\Hom(V,U)$ in $\Hom(V,P)$ is saturated. By additivity the
latter pairs perfectly with $\Hom(P,V)$ for any projective $P$.
Restricting the functionals gives exactly the maps through
$P$ by cyclicity of trace. Every factorisation through a projective extends
in this way by relative injectivity.

Suppose that $\bar U$ has no projective summand. Every
$h\in\PH_\Lambda(U,U)$ reduces into the radical of
$\End_{\bar\Lambda}(\bar U)$ by Krull--Schmidt. Hence some
power of $h$ belongs to $p\End_\Lambda(U)$ by saturation.
For each generic constituent $r$ choose a vertex whose lifted
idempotent has rank $1$ on $r$. The projection of $U$ at that
vertex onto component $r$ is a lattice in the generic
multiplicity space, stable under $h$. The action of $h$ on this
lattice is nilpotent modulo $p$, so its trace is divisible by $p$.
If $e_r$ is the generic central idempotent for $r$, the pairing
of $pe_r$ with $h$ is therefore integral, since the coefficient
of the matrix trace has valuation $-2$. Taking the dual lattice
again gives
\[
                       p e_r\in\End_{\Lambda}(U)
\]
for each $r$. No rigidity condition on $\bar U$ is needed.

For the choice of coordinates on component $8$, lift each arrow to
the corresponding space $e_j\Lambda e_i$ of the order and list
each path from its initial vertex.
The paths $(19,15,10,20,19)$ and $(19,12,21,10,23,22,19)$ have
supports contained in $\{8,12\}$ and $\{11,12\}$, respectively,
by intersecting the supports of their vertices. In the reduced
algebra, writing $\alpha,\beta$ for $(19,14,19)$ and
$(19,12,21,14,19)$, multiplication gives $5\alpha+4\beta$
and $\beta$ for the two paths. Their product is nonzero and
annihilates the radical, so spans the projective socle at $19$.
On each of these components the path acts at $19$ by a scalar
since the entry there is $1$. Each scalar has positive
valuation, since a power of the path lies in $p\Lambda$. The
product is supported only on $12$ and the symmetrising form takes
a unit value on it, since the reduced form is nonzero on the socle of
the endomorphism algebra at $19$. Thus both scalars on $12$ have valuation $1$.
The value of the form on each path is integral, so its scalar on the other
component, $8$ or $11$, also has valuation $1$. Choose a basis
on component $8$ at $19$ and
successively take its image along the first three arrows of the first path.
All four vertex spaces on component $8$ have dimension $1$. The last
arrow therefore acts by $p$ times a unit.

\paragraph{Lifting stable homomorphisms and their composites.}
For fixed lattice lifts $U,V$ there is an exact sequence
\[
 0\longrightarrow\sh_{\Lambda}(U,V)/p
 \longrightarrow\sh_{\bar\Lambda}(\bar U,\bar V)
 \longrightarrow\Ext^1_\Lambda(U,V)[p]\longrightarrow0 .                \tag{3}
\]
Here $[p]$ denotes the subgroup killed by $p$. Apply
$\Hom_\Lambda(U,-)$ to $0\to V\xrightarrow{p}V\to\bar V\to0$.
A projective resolution of $U$ reduces to a projective resolution
of $\bar U$ since its successive kernels are lattices. All maps
through projectives on reduction lift to maps through projectives,
using projectivity for maps out of a projective and duality for
maps into a projective. Taking the quotient by these maps gives (3).
If $\Ext^1_{\bar\Lambda}(\bar U,\bar V)=0$, the same coefficient
sequence and Nakayama give $\Ext^1_\Lambda(U,V)=0$, so all maps
lift. In particular, for two lifts of a rigid module the identity
on reduction lifts to an isomorphism.

For each image under $F$ choose a representative without projective
summands, using the splitting in \S1. Every isomorphism between
such representatives in the stable category is represented by an
isomorphism of lattices. Indeed its reduction is an isomorphism
in the stable category between projective-free modules, hence an isomorphism
since maps through projectives lie in the radical. Apply Nakayama's lemma.
For maps apply the tensor functor and compose with the chosen
inclusions and projections. In a composite the discarded term
factors through a projective integrally. Thus the induced maps on
stable homomorphisms commute with composition and reduction. By (1) and
(3) the images of the first arrows of (3) correspond in both directions.
This statement concerns the chosen lifts, with no uniqueness
assumption on arbitrary lifts of a nonrigid module.

\subsection{The two projections and the common pairing}

Let $e$ be the sum of the twelve remaining primitive idempotents
for block $73$ of $2.\mathbb{B}$. Let $\widehat T=eP_{U_0}$,
$\widehat Q=\pr_{240}\widehat T$ and
$\widehat Q'=\pr_{231}\widehat T$, taking the image lattices of
the two generic projections. Omit hats on reduction.
By the projective characters in Appendix~\ref{app:start},
$P_{U_0}$ has character $187+188+231+240$. The first two characters
vanish on the corner. Thus $\widehat T$ has support $231+240$,
and the projective at $E$ in the corner has support $231+240+241+245$.
In particular both projections are nonzero. By \S2 the restriction
$T$ of the cover of the omitted simple is projective-free. Its quotients $Q,Q'$
are projective-free as well, since a projective summand of a
quotient would split off $T$. This argument needs no information
about the head of $T$. The two ordinary characters $231,240$ are
self-dual. The self-dual projective
$P_{U_0}$ therefore gives, by restriction, a lattice isomorphism
$D\widehat T\simeq\widehat T$. Dualising a projection gives exactly
the saturated intersection on its generic support. Consequently
there are two sequences
\[
  0\to D\widehat Q\to\widehat T\to\widehat Q'\to0,\qquad
  0\to D\widehat Q'\to\widehat T\to\widehat Q\to0 .                     \tag{4}
\]
Both are exact also after reduction.

Write $\widehat T_g,\widehat X,\widehat X'$ for the representatives
without projective summands chosen for the images of $\widehat T,\widehat Q,\widehat Q'$.
The image $T_g$ has head $20$ and socle $15$. In the order of
vertices used in \S5, the dimension vectors on the $F_4(2){:}2$
side and their expansions in the rows of $D_0$ are
\[
\begin{array}{c|c|c}
\text{source}&\text{dimension vector}&\text{generic constituents}\\\midrule
 T&311022122111&8+12\\
 eP_H&211021111111&12\\
 I&211231121111&12+13+15
\end{array}
\]
For $I$ use the restriction of the lattice lift of the sixth
syzygy in Appendix~\ref{app:spinline}. For each of these lattices
the multiplicities on reduction are the sums of the rows on its
generic constituents, by taking ranks at the lifted idempotents.
Successive subtraction of rows leaving nonnegative coordinates
gives just the indicated expansion in each case. For each ordered
pair of the first two images, the maps from the first syzygy of
the source to the target are all restrictions of maps from the
projective cover. Thus $\Ext^1$ vanishes for all four pairs.
Apply $F$ to the two projections and take the components from
$\widehat T_g$ to $\widehat X,\widehat X'$ respectively. They reduce to
$z,z'$, each spanning the image of the first arrow of (3) for
the corresponding pair. Indeed, before applying $F$ both Hom
modules have rank $1$ over $\OO$ by the ordinary constituents, and the surjections
are nonzero in the stable category on reduction. If an epimorphism onto a nonzero module
from a projective-free source factored through a projective, the epimorphism could be
lifted to the projective cover of the target. By
Nakayama this would split that cover off the source.
Apply (3). Also, $\widehat Q'$ and $\widehat Q$ have no ordinary constituent in common, so
\[
               \sh_{\Lambda_g}(\widehat X',\widehat X)=0 .             \tag{5}
\]
This is a statement about the integral stable group, where
$\Lambda_g$ is the constructed order for $F_4(2){:}2$.

Apply the exact tensor functor on lattices to (4). Split off a projective
summand at the left end by relative injectivity and one at the right
by projectivity, in each case deleting the corresponding split
sequence from the middle as well. The remaining middle term is stably
isomorphic to $\widehat T_g$. By Krull--Schmidt and the lifted
splittings it is isomorphic to $\widehat T_g\oplus \widehat P(a')$
for some projective summand $\widehat P(a')$. The left term is
projective-free and stably isomorphic to $\D\widehat X$, hence
isomorphic to it. Thus the first sequence becomes
\[
 0\to\D\widehat X\xrightarrow{i}
     \widehat T_g\oplus\widehat P(a')\xrightarrow{\pi}
     \widehat X'\to0 .                                                \tag{6}
\]
Fix the stable isomorphism for $\widehat T_g$ once for both sequences.
To realise it, first split off projective summands and then adjust the
isomorphism on the remaining summand by an automorphism representing
the required stable automorphism, as in \S5. On $\widehat T_g$ the
component of $\pi$ represents the second projection. The component
of $i$ into $\widehat T_g$ is stably dual to the first projection,
using the stable self-duality of $\widehat T_g$. Indeed (4)
has this compatibility before applying the functor, and all
the changes through split sequences induce the identity in the stable category.
The same reasoning with primes exchanged gives the other sequence.

On reduction in (6) the head of $P(a')$ maps isomorphically
onto the quotient of $\hd X'$ by the image of $\hd T_g$.
Surjectivity follows by right exactness. If the induced map
had a kernel, a change of basis among isomorphic projective
summands would make one summand superfluous by Nakayama. Its
map to $X'$ would lift to the other summands in the middle term,
splitting a projective off the kernel, a contradiction. Moreover
$\pi$ kills the socle of $P(a')$, since an injection on a simple
socle would split off its projective from $X'$. At $10$ the head
and socle of $T_g$ vanish. Since $\D$ fixes the simple at $10$,
the two maps in (6) give the outer isomorphisms in
\[
 (\hd X')_{10}\simeq(\hd P(a'))_{10}\simeq
 (\soc P(a'))_{10}\simeq(\hd X)_{10}^* .
\]
Fixing a generator
of the socle of the indecomposable projective at $10$, use the
same map from head to socle on each copy for the middle
isomorphism. A change of basis among these copies induces the same
matrix on head and socle, since radical endomorphisms of the
indecomposable projective annihilate its socle and induce zero on
its head. This gives the perfect pairing used throughout
Appendix~\ref{app:index}. The two components involving $T_g$
are specified up to maps through projectives. Such maps between
modules without projective summands vanish on heads and socles
by the cover argument and its dual. Finally (5) implies that every
lattice map $\widehat X'\to\widehat X$ reduces to a map factoring
through a projective.

\par\endgroup

\clearpage\section{The images of the two projections}\label{app:index}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\D\relax\newcommand{\D}{\mathbb{D}}
\let\pr\relax\newcommand{\pr}{\operatorname{pr}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\st\relax\newcommand{\st}{\underline{\operatorname{Hom}}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\PH\relax\newcommand{\PH}{\operatorname{PHom}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\length\relax\newcommand{\length}{\operatorname{length}}
\let\tr\relax\newcommand{\tr}{\operatorname{tr}}
\let\LL\relax\newcommand{\LL}{\mathcal{L}}
\let\FF\relax\newcommand{\FF}{\mathcal{F}}
\newtheorem{Appindexlemma}{Lemma}
\newtheorem{Appindexproposition}[Appindexlemma]{Proposition}
\paragraph{The two projections.}
Let $p=7$, $k=\overline{\mathbb{F}}_7$, $\OO=W(k)$ and let $e$ be the idempotent for the $12$
remaining vertices of block $73$ of $2.\mathbb{B}$ in Appendix~\ref{app:start}.
Write $T=eP_{187^0}$ and $Q=\pr_{240}T$ for its projection on
the ordinary component $240$. Let $M$ be the module without projective summands
corresponding to the uniserial module $20/19/15/10$ for the algebra
of dimension $422$, with layers listed from the head. This appendix proves the
following assertions concerning the reductions of these lattices.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The length $b$ defined in (5) below belongs to $\{0,1\}$.
If $b=1$, then $M\simeq Q$.
\item If $b=0$, then every map representing a generator of
$\st(T,M)$ is nonzero on the socle. In this case
$\xi_3(T)=1$ and $M\not\simeq Q$.
\item If $b=0$, then the projections and intersections on component
$8$ at $20$ and $19$ give the alternatives (10) and (12).
The calculation at $10$ excludes (12) and gives (21).
\end{enumerate}
The first two assertions require neither the multiplicities in the
heads at vertex $10$ nor the ordinary character of the lift of $M$.

\paragraph{The stable equivalence on lattices.}
Apply Appendix~\ref{app:integral} to the first $12$ pairs
of Appendix~\ref{app:start}. Both orders are symmetric and split
over the fraction field. The coefficients of their symmetrising
forms on the ordinary matrix traces have valuation $-2$.
Number the ordinary constituents for $F_4(2){:}2$ starting at $0$ as in
Appendix~\ref{app:integral}.
The two tensor functors induce inverse equivalences on stable
categories of lattices and reduce to the given stable equivalences.
In particular (3) of Appendix~\ref{app:integral} applies to
the reduction of stable homomorphisms. Equations (4)--(6) there give
the two projection sequences with the same choice of duality
after cancellation of projective summands. Write $\D$ for the exact duality
on the corner of block $73$ and for the anti-equivalence constructed in
Appendix~\ref{app:integral} on the other order. Use its permutations
of the simple modules and ordinary constituents.
Subscript $g$ denotes a representative without projective summands
over the algebra of dimension $422$ for $F_4(2){:}2$. Hats are usually omitted on
lattices. Bars denote reduction where needed.

\paragraph{The four restricted modules.}
Let $A_6=L_{a'}$ be the representative of $\Omega^6L_a$ without
projective summands in the full block. Use the projective
characters in Appendices~\ref{app:start} and~\ref{app:spincover}
and the character of $A_6$ in Appendix~\ref{app:spinline}.
Restricting to the corner gives the following table, as in
\S\ref{gr:17.9.4}.
\[
\begin{array}{c|c}
 &\text{ordinary constituents in block }73\\ \hline
 T=eP_{187^0}&231,240\\
 Y=eP_{186^0}&221,240,241\\
 N=eP_H &231\\
 I=eA_6 &221,231,241
\end{array}
\]
None has a projective summand by Lemma~\ref{ap:lifting:lem:proj}
applied to the opposite algebra,
since $e$ kills the heads of the first three projectives and $A_6$
has no projective summand. The restrictions $T,Y,N$ are
self-dual, as are their reductions.
For $T,Y$ indecomposability and the heads and socles $E,B+E$,
respectively, follow from Appendices~\ref{app:spinmid}
and~\ref{app:spincover}. The stable endomorphism algebra of $I_g$
has dimension $1$ by the calculation below, so $I$ too is
indecomposable. By Appendix~\ref{app:spinpivot}, $N$ is a nonsimple
brick containing $E$ once.
Thus it has neither an $E$ head nor an $E$ socle.
By Appendix~\ref{app:spinmid}, $\Omega T=eC_2$ has simple head
with projective character $223+\rho+241+245$ up to the interchange
there. This head is absent on both $231$ and $240$.
The projective at $E$ has ordinary constituents $231,240,241,245$ and
neither $231$ nor $240$ meets $B,C$. The simples $B,C$ correspond
to $13,14$. As in \S\ref{gr:17.9.4}, $L_s=eP_l$ with layers
$B/C/B$ corresponds to $L=13/14/13$.

\subsection{Trace and the two projections in block $73$}
Work for the moment over either order. For lattices $A,D$ let
$\LL(A,D)=\Hom(A,D)$ and $\FF(A,D)=\PH(A,D)$, the sublattice
of maps factoring through projective lattices. Use the trace of the
composite on the multiplicity spaces over the fraction field, with the
coefficients of the symmetrising form. Write $\#$ for integral duality under
this pairing. By Appendix~\ref{app:integral},
\[
                   \FF(A,D)=\LL(D,A)^\#.                 \tag{1}
\]

By (3) of Appendix~\ref{app:integral}, reduction embeds
$\st_{\OO}(A,D)/p\st_{\OO}(A,D)$ into $\st_k(\bar A,\bar D)$
with image the stable homomorphisms which lift. Here the subscript denotes
the coefficient ring. Vanishing of $\Ext^1$
on reduction suffices for all maps to lift, also for the chosen
lifts on the side of $F_4(2){:}2$.

Suppose that the reductions are nonisomorphic indecomposable
nonprojective modules. The composite of any two maps in opposite directions
is radical on reduction. A power of it sends the lattice into $p$
times itself. Projecting onto a single coordinate in each simple
matrix component gives a lattice in the corresponding multiplicity
space on which the composite is nilpotent modulo $p$. Its trace
on each such space therefore lies in $p\OO$. Thus
$p\LL(A,D)\subseteq\FF(A,D)$ by (1). For any $A$ whose
reduction has no projective summand, the calculation with
central idempotents in Appendix~\ref{app:integral} gives
\[
               p e_h\in\End(A)                         \tag{2}
\]
for each primitive central idempotent $e_h$ over the fraction field.
More generally (1) gives a perfect pairing between $\st_{\OO}(A,D)$
and $\st_{\OO}(D,A)$ with values in the fraction field modulo $\OO$.
When $p$ annihilates these modules, the pairing is perfect over $k$ via
$p^{-1}\OO/\OO\to k$, $x+\OO\mapsto px+p\OO$.

\paragraph{The common projection.}
Write $Q=\pr_{240} T$, $Q'=\pr_{231} T$ integrally.
Their reductions have simple head $E$ with just one occurrence of
$E$. Thus they are bricks, and nonprojective since the projective
at $E$ is larger. Compare the projections on $240$ from $T,Y$
by determining the intersections with this component.

Choose generators over $\OO$ of the two Hom modules between the
projectives in the full block at $187^0,186^0$. Their only common ordinary constituent is $240$,
once on each side. By perfection their opposite product there is
$p^2$ times a unit. Normalise the product to $p^2$ and restrict to
the corner. On reduction both maps factor from head $E$ to socle
$E$, possibly by zero. Indeed the composite from the head of one
module onto $E$ and into the socle of the other spans the reduced
Hom space in each direction. There is a single common ordinary constituent of multiplicity
$1$, and $\Ext^1$ vanishes on reduction by the calculation
for $T_g,Y_g$ below. On the coordinates other than $E$ both
maps are divisible by $p$. Dividing the two maps there by $p$ gives
integral maps whose composites in both directions are $e_{240}$. Hence both projections
split there. At $E$ the projection modulo intersection has length at
most $1$ by (2) and multiplicity $1$. It must have length $1$ on both
modules, since otherwise the rational projector would split the
indecomposable lattice. Thus the two maps between the projections at
$E$ each land in the opposite intersection, $p$ times the projection.
Their product again shows that dividing by $p$ gives inverse
isomorphisms between the projected lattices. In particular on both $T,Y$
the operator $p e_{240}$ reduces to a nonzero map from the head
copy of $E$ to the socle copy.

For $D=T,Y$ write $\pi_D:D\twoheadrightarrow Q$ and
$i_D=\D\pi_D:\D Q\hookrightarrow D$ using the self-dualities.
The image of $i_D$ is the intersection with the ordinary component
on $240$, since it is saturated and duality fixes this constituent.
Thus $\pi_Di_D$ is generically an isomorphism with the same
colength $1$ on both modules, and these maps differ by a unit since
the generic module is simple. In particular there is an exact sequence
\[
        0\longrightarrow\D Q\xrightarrow{i_T} T
          \xrightarrow{\pi'} Q'\longrightarrow0 .        \tag{3}
\]
The map $\pi_T i_T$ embeds the lattice $\D Q$ in $Q$ with
cokernel $E$. The analogous inclusion of $\D Q'$ in $Q'$ has the
same cokernel. Indeed both quotients are isomorphic to $T$ modulo
the sum of the intersections with its two ordinary components.
Neither inclusion is injective on reduction.
Write $j:Q\to\D Q$ for $p(\pi_T i_T)^{-1}$, which is integral.
Two applications of the trace will be important.
\begin{enumerate}
\item $\pi_T i_T$ survives stably on reduction. Its pairing with
$j$ has valuation $-1$. The head of $Q$ is $E$, which occurs just
once in $Q$, and the reduction of $240$ also contains $F$. Thus $Q$ cannot have
socle $E$ and $Q\not\simeq\D Q$ on reduction. Thus $p$ annihilates
$\st_{\OO}(\D Q,Q)$ and reduction is injective on this module.
\item $i_Yj\pi_Y$ survives stably on reduction. It is a unit
multiple of $p e_{240}$ on $Y$. To prove nonvanishing in the stable category, pair with the
identity of $Y$. For $G=2.\mathbb{B}$ the symmetrising form taking the coefficient of $1$ gives
$p^2 t_h=49\chi_h(1)/|G|$ for the coefficient $t_h$ of the matrix trace on constituent $h$. The degrees in the ordinary table of
$G$ in CTblLib~\cite{CTblLib} give residues $2,6,6$ on $221,240,241$ respectively,
with sum $0$ modulo $p$.
The three scalar entries of each endomorphism of $Y$ agree modulo $p$
since each residue map factors through the same simple quotient $k$
of the local endomorphism algebra. Hence the trace of every
element of $p\End(Y)$ is integral, as is that of every endomorphism
factoring through a projective. But the trace of $p e_{240}$ has valuation $-1$.
\end{enumerate}
\subsection{Four uniserial modules and the index}
For the algebra of dimension $422$, let $D_1,D_2,D_3,D_4$ be the
uniserial modules of length $4$ whose layers run cyclically through
$15,10,20,19$, starting at these four vertices in order. They are
the four indecomposable projectives of the quotient by the ideal
generated by the other vertex idempotents and the radicals of
the four diagonal algebras. To choose
arrows between any two vertices, extend a basis of the radical
square in that space by the first independent basis vectors of
the radical in the order specified in Appendix~\ref{app:integral}
for the mutations of Appendix~\ref{app:start}. Write paths
in order of traversal and the action on the right, using the opposite algebra.
For a path $a$ from $i$ to $j$ and $v\in V_i$ write $va$ for
its image in $V_j$. Use
\[
\begin{gathered}
 c=(19,15),\quad b_0=(15,10),\quad \lambda=(10,20),\quad
 \nu=(20,19),\\ a=b_0\lambda,\quad
 f=(20,11),\quad g=(11,10,20),\quad r=(17,11).
\end{gathered}
\]
Use the same letters for lifts. As proved in the calculation
with central idempotents in Appendix~\ref{app:integral}, $ca\nu$
is supported on $8,12$ with valuation $1$ on both. Number
the positions on $8$ by $0,1,2,3$ at $19,15,10,20$ and use
the coordinates there in which $c,b_0,\lambda$ act as the
identity. Thus $\nu$ acts by $p$ times a unit.

Project each of the four projectives onto component $8$. The consecutive
steps from the generating vertex round the cycle are primitive
until the path reaches the generating vertex again. Indeed any path passing outside the four
positions is zero on this component, the only arrows remaining go forwards,
and idempotents and arrow lifts generate by Nakayama's lemma.
This gives lattices for $D_i$ with $p\OO$ at positions $<i$ and
$\OO$ elsewhere, allowing rescaling of $D_4$ to all $\OO$.
The duality for $F_4(2){:}2$ interchanges $D_2,D_3$ by reversal of factors
and the vertex permutation. In fact $\Ext^1(D_i,D_i)=0$ for each $i$
by the calculation below. Two lifts of such a module are isomorphic
since the identity on reduction lifts by the coefficient sequence.
Write $M,\D M$ for the modules without projective summands corresponding to
$D_3,D_2$ with the lifts obtained by the inverse stable equivalence on lattices.
The ordinary constituents of the lifts of $T_g,N_g,I_g,Y_g$ are respectively
\[
             (8,12),\quad (12),\quad(12,13,15),\quad(8,13,15).
\]
To see this, in the same order the dimensions of the endomorphism
algebras are $2,1,3,3$ and those of the stable endomorphism algebras
are $2,1,1,2$.
The group $\Ext^1$ vanishes for every ordered pair of these four modules. Hence the
ordinary character norms are $2,1,3,3$. For each norm $n$ add
$n$ distinct vectors of the table in Appendix~\ref{app:integral} in
all possible ways. Since $n<4$, no constituent can be repeated.
Only the sums indicated give the dimension vectors of the four modules.
The heads of $T_g,N_g,I_g,Y_g$ are respectively
$20,11,11+13+19,13+19$ and the socles are
$15,17,13+17+19,13+19$. These follow by taking the quotient by the
images of the arrows and the common kernel of the arrows, respectively.

For $Z=T_g$ take $i,j\in\{2,3\}$, and for $Z=Y_g$ take
$i,j\in\{1,2,3,4\}$. The spaces of stable homomorphisms between $Z$ and $D_i$
are one-dimensional in both directions, and
$\Ext^1(Z,D_i)=\Ext^1(D_i,Z)=0$. Each $\st(D_i,D_j)$ has dimension $1$. For generators,
the composites $Z\to D_i\to D_j$ and $D_i\to D_j\to Z$ are nonzero
stably exactly when $i\ge j$, and $D_i\to Z\to D_j$ exactly when
$i<j$. In particular the composites
\[
 Z\to D_3\to D_2,\qquad D_2\to Z\to D_3,\qquad
 Y_g\to D_4\to D_3,\qquad D_2\to Y_g\to D_4               \tag{4}
\]
are nonzero in the stable category. For $D_3^-=D_3/\soc D_3$ the
composite $D_3^-\to D_2\to Z$ spans $\st(D_3^-,Z)$ of dimension $1$.
It also follows that $\st(I_g,T_g)=0$ and
$\Ext^1(T_g,L)=0$ for $L=13/14/13$.
For these calculations solve the linear equations for maps commuting
with the arrows. Take the span of the composites through the $12$
indecomposable projectives. For each of the products just listed,
adjoining its matrix to this span increases the rank over $\mathbb{F}_7$
by $1$ precisely in the stated cases. For $\Ext^1$ use
the same quotient of Hom with the first argument replaced by the
kernel of its projective cover. The stable equivalence preserves
the dimensions of these spaces of stable homomorphisms and $\Ext^1$, and the products.

\paragraph{The index.}
For $D=T,Y$ let $\LL^+_D=\LL(D,M)$,
$\LL^-_D=\LL(M,D)$ and define $\FF^\pm_D$ likewise.
The reductions of $D,M$ are nonisomorphic since their stable
endomorphism algebras have dimensions $2$ and $1$ respectively.
The modules $\st_{\OO}(D,M)$ and $\st_{\OO}(M,D)$ have length $1$ by (1),
the annihilation by $p$ and surjectivity on reduction. For either Hom
lattice $V$ let $A(V)=e_{240}V$, $I(V)=A(V)\cap V$ and
$S(V)=\{v\in V:e_{240}v\in V\}$. Then
\[
       \length(V/S(V))=\length(A(V)/I(V))
                       =\operatorname{rank}_k(\overline{p e_{240}}|_V).
\]
Indeed $(p e_{240})V\subseteq V$ by (2) applied to $D$. The kernel
after reduction is $S(V)/pV$. All maps lift by the vanishing of
$\Ext^1$. A map between modules without projective summands
which factors through a projective kills the socle and induces zero on the head, by
splitting a projective summand otherwise. Hence
$\FF^\pm_D\subseteq S(\LL^\pm_D)$. By the description of the map of rank $1$ on
$D$, the rank for $\LL^+_D$ is the indicator $\xi_3(D)$ for the
existence of a map $D\to M$ nonzero on the socle copy of $E$. The
rank for $\LL^-_D$ is the indicator $\zeta_3(D)$ for the existence
of a map $M\to D$ reaching the head copy of $E$.
If $\xi_3(D)=1$, then $\FF^+_D=S(\LL^+_D)$ splits along $240$,
so $\LL^-_D$ splits too by (1). Thus the indicators sum to at most
$1$. Define $\xi_2(D)$ as for $\xi_3(D)$ with target $\D M$.
Then $\zeta_3(D)=\xi_2(D)$ by duality and
$\xi_2(D)\le\xi_3(D)$ by (4) since maps through projectives kill the
socle. Hence always $\zeta_3(D)=0$.

The intersections of $\LL^+_D,\LL^-_D$ with the component on $240$ are
\[
 I^+=\LL(Q,M),\qquad I^-=\LL(M,\D Q),
\]
independently of $D$. For the first lattice use coordinates on $Q$
via $\pi_D$. For the second use the same coordinates via
$\pi_D i_D$ on $\D Q$. This last choice is independent of $D$ up
to units. Use the trace pairing (1) in these coordinates for $\#$ in
the next formula. Since $\LL^-_D$ splits,
\[
             \pr_{240}\FF^+_D=(I^-)^\#\subseteq I^+,\qquad
             b=\length\big(I^+/(I^-)^\#\big)\in\{0,1\}.         \tag{5}
\]
Indeed the components are orthogonal for the trace pairing, so
$\FF^+_D=(\LL^-_D)^\#$ also splits. Its projection on $240$ is
its intersection there. Hence the quotient in (5) embeds in
$\LL^+_D/\FF^+_D$. If $b=1$, then a generator of this quotient
gives $w:Q\to M$ such that $w\pi_D$ survives stably for both $D$.
If $b=0$ and $\xi_3(T)=0$, then both lattices for $T$ split and
the maps in $\LL^+_T$ supported on $240$ factor through projectives. A
generator of $\st_k(\bar T,\bar M)$ may then be lifted to a map supported on $231$.

\subsection{A factorisation criterion}
Write $X,X'$ for the modules for the algebra associated with $F_4(2){:}2$ corresponding to $Q,Q'$ with their
lifts obtained by the stable equivalence on lattices. Let $Z=X$ or $X'$.

\paragraph{The entries at $13,14,19$.}
The simples $B,C$ correspond to $13,14$. Between a simple module and
a module without projective summands, every map factoring through
a projective is zero in either direction. Thus $Z$ has no head or
socle at $13,14$ since $Q,Q'$ contain neither $B$ nor $C$.
Further, $\st(L,Z)=\st(Z,L)=0$ since in the corner of block $73$
the composition factors of $L_s$ occur in neither $Q$ nor $Q'$.
For any module $V$, the matrix of the composite from its
projective cover through $V$ to its injective envelope, evaluated on $Z$
from the coordinates of the envelope to those of the cover, gives the values of the maps
$V\to Z$ factoring through projectives, by injectivity and projectivity.
For $L$ the only entry at $13$ acts by zero. Indeed, multiplying it
on the two sides by basis paths so that the product starts and ends
away from $13$ gives zero or an element of the projective socle,
by multiplication in the algebra of dimension $422$. This socle
annihilates $Z$, since a nonzero image of a projective socle would
split off the corresponding projective. Now $Z$ is generated and
cogenerated away from $13$, proving the assertion. Thus
$\Hom(L,Z)=0$. The opposite space vanishes too, by applying
this argument to the dual of $Z$ and using self-duality of $L$.
The kernel of the cover of $L$ is $19/14/13$ and the cokernel
of its embedding into its injective envelope is $13/14/19$. The
kernel is generated by the path $(13,14,19)$, unique up to scalar.
A vector in $Z_{13}$ killed by this path would give a map $L\to Z$,
so the action $Z_{13}\to Z_{19}$ is injective. Dually the path
$(19,14,13)$ acts surjectively. Their product $(19,14,13,14,19)$
lies in the projective socle, so $Z_{13}=0$.
In particular the ordinary constituents $13,14,15$ are absent.

There is no head at $19$. Indeed $\Hom(T,eP_B)=0$ since $B$ is
absent in $T$, and $\Ext^1(T,L_s)=0$ since $\Ext^1(T_g,L)=0$.
Applying $\Hom(T,-)$ to the sequence defining $\Omega^{-1}L_s$
gives $\Hom(T,\Omega^{-1}L_s)=0$. This also holds for the quotients
$Q,Q'$, so $\st(Z,\Omega^{-1}L)=0$.
A quotient $Z\to19$ would give a nonzero map to the socle of
$\Omega^{-1}L$, which cannot lift to its cover $P_{13}$ since
$Z_{13}=0$ and $P_{13}$ has simple socle $13$.

\paragraph{Maps to and from $N_g$.}
For each of the pairs $(U,V)=(N_g,I_g),(N_g,T_g)$ reduction gives
\[
 \dim\Hom(U,V)=\dim\st(U,V)=1,\qquad \Ext^1(U,V)=0
\]
and similarly with $U,V$ interchanged. For $F_4(2){:}2$
the only common constituent is $12$, with multiplicity $1$, and for block $73$ it is one copy of
$231$. On either side integral generators therefore have product
$p$ times a unit on the common component, by (1) and the fact that
the quotient by maps through projectives has length $1$.
Normalise this product to $p$ when needed.

Evaluation on the generator gives an isomorphism from $\LL(N_g,Z)$ to
the intersection with the component $12$ at $11$. This follows from cyclicity.
A map from a cyclic quotient over the fraction field of a projective with a single
copy of each constituent used at the generating vertex is specified
integrally by any lattice value supported on those constituents. Indeed the generic
map taking that value sends every translate of the generator into
the lattice. Similarly $\LL(T_g,Z)$ evaluates to the intersection
on $8+12$ at $20$.
The maps $N_g\leftrightarrows I_g$ act by precomposition on
$\LL(N_g,Z)$ and $\LL(I_g,Z)$ with both composites $p$, since
$Z$ omits constituents $13,15$. Their reductions on the two Hom lattices
are therefore exact in both directions. Indeed, if the first map
takes a lift to $p$ times a vector, then applying the second map and
cancelling $p$ expresses that lift as the image of the vector.

For $Z=X$ all lifts from $N_g,I_g$ factor through projectives since both
supports in block $73$ omit $240$. For $N_g,T_g,D_3^-$ the maps
from the covers to the injective envelopes have single entries
proportional to $r,a,afg$, respectively. To compute the entries
for the two directions between $N_g,I_g$, compose the cover of the
source with the map and the embedding of the target in its injective
envelope. Omitting the terms at $13$ in the cover and envelope
leaves only the following nonzero entries up to scalars.
\[
 \begin{array}{c|c|c}
 \text{map}&\text{socle of envelope, head of cover}&\text{path up to scalar}\\ \hline
 N_g\to I_g&19,11&caf\\
 I_g\to N_g&17,19&rg\nu .
 \end{array}
\]
The values of maps $N_g\to Z$ through projectives form $Z_{17}r$.
Precomposition by $I_g\to N_g$ takes such a value to its product
with $g\nu$ at the generator at $19$, up to a nonzero scalar,
and to zero at the other generators. The image under the opposite
precomposition is $Z_{19}caf$. Exactness therefore gives
\[
                 (Z_{17}r)\cap\ker(g\nu)=Z_{19}caf .      \tag{6}
\]

Equation (6) also holds for $Z=X'$. Indeed the reductions of the Hom
lattices contain all maps through projectives. To obtain exactness
on these subspaces at the term for $N_g$, it suffices that
precomposition by $N_g\to I_g$ be injective on the subspace of
$\st(I_g,X')$ consisting of classes which lift. Thus if a map lifts and its composite
factors through a projective, the map itself factors through a projective.
For the corresponding modules in block $73$, the subspace of $\st(I,Q')$
consisting of classes which lift has dimension at most $1$ by the ordinary characters.
The composite $N\to T\to Q'$ spans the corresponding one-dimensional
subspace of $\st(N,Q')$. Indeed, a generator of $\LL(N,T)$ reduces nontrivially and
has image in the intersection with the component for $231$. Projection into
$Q'$ is an isomorphism off $E$ on that intersection. The reduced
image cannot be supported only at $E$ since $N$ has no $E$ quotient.
The generator $T\to N$ factors integrally
through $Q'$ and is nonzero stably. Thus $\st_{\OO}(Q',N)\ne0$,
and (1) gives $\st_{\OO}(N,Q')\ne0$. Both Hom lattices have rank $1$,
so this composite spans the subspace of classes which lift.
If this subspace for $\st(I,Q')$ is nonzero, then
precomposition by $I\to N$ kills the line from $N$, since
$\st(I_g,T_g)=0$. It therefore vanishes between the two reduced
Hom lattices of rank $1$. The other precomposition is nonzero,
since the composites are multiplication by $p$, so it is injective
on the one-dimensional subspace in question.
This proves (6) also in this case.

\begin{Appindexlemma}
Let $z:T_g\to X$ represent the image of the projection $\pi_T$ in the stable category
and let $h:D_3^-\to T_g$ represent a generator of $\st(D_3^-,T_g)$.
Suppose that $zh$ factors through $D_4$ in the stable category,
allowing $zh$ to vanish there. Then $\pi_T$ factors stably through $M$.
\end{Appindexlemma}
\begin{proof}
The class of $z$ lifts, and any change by a map through a projective
lifts as well. Write $w$ for the value of $z$ at the generator at
$20$ on reduction. The space $\Hom(D_3^-,T_g)$ has dimension $1$
and a generator sends the generator at $20$ to that of $T_g$
multiplied by $fg$, by the same equations on arrows as for (4).
Every map $D_3^-\to D_4$ is supported at $20$ and so killed by
$\nu$. Since maps through projectives from $D_3^-$ have values in
$X_{15}afg$,
subtract a value in $X_{15}a$ from $w$ to arrange
$wfg\nu=0$. This changes $z$ by a map through a projective and
preserves liftability. Now $wf\in X_{17}r$ since this is
precomposition by $N_g\to T_g$ and every lift from $N_g$
factors through a projective. By (6) another subtraction from $X_{15}a$
arranges $wf=0$.

Lift this final representative to $\hat z$ and choose integral
generators $d:N_g\to T_g$, $l:T_g\to N_g$ with
$dl=p e_{12}$ on $T_g$ in ordinary map composition.
Then $\hat z d$ is divisible by $p$ and
$\hat z-(\hat z d/p)l$ is integral and supported on $8$.
The correction is stably zero by the same disjointness for $N_g$.
The projection of the cyclic lattice $T_g$ onto $8$ is exactly
the cyclic lattice $D_3$. Thus the adjusted map descends to $D_3$.
\end{proof}

\begin{Appindexproposition}
Let $b$ be the length in (5). Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b=1$, then $M\simeq Q$ as modules.
\item If $b=0$, then $\xi_3(T)=1$ and $M\not\simeq Q$.
\end{enumerate}
\end{Appindexproposition}
\begin{proof}
A lattice representative of the image of $\pi_Y$ under the stable
equivalence factors through $D_4$. Indeed the constituents
$13,15$ of $Y_g$ besides $8$ are absent in $X$, and the projection
onto $8$ is generated at $19$ since the other simple in the head,
$13$, is absent in the reduction of $8$.
For $b=1$ take $w$ from (5). The composite
$\pi_T\D(w\pi_T)$ is proportional to $\pi_Y\D(w\pi_Y)$
since the two maps $\pi_Di_D$ differ by a unit. For $F_4(2){:}2$
the image of $\D(w\pi_T)$ generates $\st(D_2,T_g)$.
Precomposing by $D_3^-\to D_2$ therefore gives a generator from
$D_3^-$ to $T_g$ by the calculation following (4). The expression
using $\pi_Y$ factors through $D_4$, so the lemma applies.
Hence $\pi_T$ factors stably through
$M$. Composing with $w$ gives a nonzero stable endomorphism on
$M$ in this factorisation, by $w\pi_T\ne0$ stably. Since
$\st(M,M)$ has dimension $1$, this endomorphism is invertible in
the stable category. Hence $M$ splits off $Q$ stably, and cancellation
gives the actual isomorphism.

Suppose $b=0$ and $\xi_3(T)=0$. By (5) take $d_T:T\to M$
supported on $231$ and generating $\st_k(\bar T,\bar M)$ on reduction.
Now $\pi_T\D d_T=0$ already generically,
and $\D d_T$ again gives a generator from $D_2$ to $T_g$ stably.
Thus the same lemma applies. But $\st_k(\bar T,\bar M)$
is a line and $d_T i_T=0$. This would kill $\pi_Ti_T$ stably,
contrary to the trace calculation above. Thus $\xi_3(T)=1$.
The projection $\pi_T$ survives stably since a surjection
from a module without projective summands onto a nonzero module cannot factor
through a projective, by lifting through the target cover and
Nakayama's lemma. Since $\pi_T$ kills the socle and so does every map
through a projective, $\xi_3(T)=1$ rules out $Q\simeq M$.
\end{proof}

\subsection{Two cases for component $8$}
Assume $b=0$ for the rest of this appendix. Choose a lift $d_T:T\to M$
of a generator of $\st_k(\bar T,\bar M)$. Its reduction is injective since it is nonzero
on the simple socle of $\bar T$. Hence $\D d_T$ is onto $\bar T$ on reduction.
In particular $\D M$ maps onto both $Q,Q'$ with nonzero kernel by
composition with $\pi_T$ and $\pi'$.
For $\widehat X$ write $P_i,J_i$ for projections and
intersections on component $8$ at positions $i=0,1,2,3$, and use primes
for $\widehat X'$. Let $P=P_0$, $P'=P'_0$. Both chains increase,
$pP_i\subseteq J_i$ by (2), and $pJ_3\subseteq J_0$.
Since there is no head at $19$, the incoming arrows generate
the coordinate there modulo $p$. Projection and Nakayama's lemma give
\[
        P=pP_3,\qquad P'=pP'_3.
\]
Only $\nu$ contributes to this projection. In particular
$P\subseteq J_3$, with the same assertion on the other side.

Normalise $\pr_8Y_g=D_4$ to all $\OO$. Its intersection with component $8$
is $(p\OO,\OO,\OO,\OO)$. Only at $19$ does $8$ meet either
of the other two constituents of $Y_g$. Equality with the projection there
would split the indecomposable lattice, and (2) gives the lower
bound. Therefore
\[
  \LL(Y_g,X)=J_0,\qquad \LL(X,Y_g)=pP^\vee,\qquad
  \FF(Y_g,X)=pP .                                         \tag{7}
\]
Here $P^\vee=\Hom_{\OO}(P,\OO)$. For the
second equality a functional must send $P$ into $p\OO$
and $P_3$ into $\OO$, equivalent conditions, and (1) gives
the last equality. In the corner of block $73$ the lattice $\LL(Y,Q)$ has rank $1$, and
$\pi_Y$ is nonzero in the stable category on reduction since it is onto.
The module $\st_{\OO}(Y,Q)$ is killed by $p$ since the reductions have different
heads. Thus $J_0/pP$ is a line generated by the value $t$
representing the image of $\pi_Y$ under the equivalence.
Similarly $J'_0=pP'$ by the disjoint supports of $Y,Q'$.
Hence $pJ'_3\subseteq pP'$ and $J'_3=P'$.

Normalise the projection of $T_g$ as $D_3$, so the generator
at $20$ projects to $1$. Write $u,u'$ for the projections there
of lifted representatives $z,z'$ of $\pi_T,\pi'$ for $F_4(2){:}2$.
For $\mathcal{U}=\widehat X_{20}\cap(8+12)$ the following hold
\[
     \pr_8\mathcal{U}=P_1+\OO u,\qquad
            u\notin P_1,\qquad u'\notin P'_1.               \tag{8}
\]
Indeed $\LL(T_g,X)$ evaluates to $\mathcal{U}$. The values of maps
through projectives are obtained by acting on $\widehat X_{15}$
with the entry of the map from the projective cover of $T_g$ to its
injective envelope. This entry reduces to a nonzero multiple of $a$.
It acts by a unit on $8$, since $a$ acts as the identity there and
every element of the order from $15$ to $20$ acts by an integral scalar
there, by the coordinates of $D_4$. The projections of the values of maps
through projectives thus form $P_1$. The module $\st_{\OO}(\widehat T_g,\widehat X)$ is
generated by the lift of $z$ since $\LL(T,Q)$ has rank $1$
and $\pi_T$ survives on reduction. This proves the equality in (8),
and similarly for $X'$. For the noninclusions use
\[
      \LL(D_2,X)=J_2,\quad \LL(X,D_2)=pP_1^\vee,\quad
                      \FF(D_2,X)=pP_1 .
\]
Here $D_2$ is cyclic at $10$. A functional must send $P_1$ into
$p\OO$ and $P_3$ into $\OO$, and the former suffices since
$P_1\supseteq P=pP_3$. Also $pJ_2\subseteq pP_1$ by (1) and
the annihilation by $p$, since $D_2$ and $X$ correspond to the
nonisomorphic modules $\D M$ and $Q$.
Precomposing $z$ by $D_2\to T_g$ gives $pu$ up to a unit. The
coefficient has valuation $1$ because $D_2\to T_g\to D_3$
survives by (4), and a map $D_2\to D_3$ has scalar divisible
by $p$ and is zero on reduction when the scalar belongs to $p^2\OO$.
The composite to $X$ survives since the corresponding map in the corner of block $73$,
$\D M\to T\to Q$, is onto. This proves (8) for $u$, and the
surjection to $Q'$ proves the assertion for $u'$.

For later use, for either $Z=X,X'$,
\[
                         Z_{19}cafg=0 .                   \tag{9}
\]
The maps $N_g\to T_g$ and $T_g\to N_g$ send the respective
generators to the target generators multiplied by $f,g$ up to
units on reduction. The same lifted paths give integral generators
of the Hom lattices. Indeed the first value is supported on component
$12$ since $11$ is absent on $8$, and the second lies in $N_g$
supported on $12$. Both therefore define integral maps by
cyclicity, and their reductions are nonzero. Their composite
shows that $fg$ acts by $p$ times a unit on $12$, and it kills
$8$. For a lift at $19$,
multiplication by $ca$ gives a value in $\mathcal{U}$ with
projection onto $8$ in $P\subseteq J_3$. Both components are therefore
integral separately and the subsequent $fg$ acts by zero on
reduction. The same proof applies with primes.

\paragraph{First possibility, $J_3>P$.}
Here $pP\subsetneq pJ_3\subseteq J_0$ and $J_0/pP$ has length
$1$ by (7). Thus $pJ_3=J_0$ and $v=t/p\in J_3$. The map
$D_3\to X$ with generator value $v$ at
$20$ realises the factorisation of $\pi_Y$ via
$Y_g\to D_4\to D_3$. Indeed $D_4\to D_3$ has scalar $p$ in the chosen
normalisation, producing $t$. Let $d:M\to Q$ be the corresponding
integral map in the corner of block $73$, modulo maps through projectives.
Its composite with a map $Y\to M$ is $\pi_Y$ in the stable category.
Then $\D d\,j\,d:M\to\D M$ survives stably on reduction, since
composing on the right with this map from $Y$ and on the left
with its dual gives the nonzero stable homomorphism
$i_Yj\pi_Y$. Hence $\D d\,j\,d$ represents a generator from $D_3$ to
$D_2$ on the other side. By (4) it is still nonzero after
precomposition by $d_T$. Thus $d\,d_T$ survives and is proportional
to $\pi_T$ stably, since $\Hom(T,Q)$ on reduction is a line by the
simple head of $T$ and multiplicity $1$ of $E$ in $Q$.
For $F_4(2){:}2$ the actual quotient $T_g\to D_3$ generates
$\st(T_g,D_3)$ on reduction. Thus composing it with the map defined
by $v$ gives a nonzero multiple of $z$ modulo maps through projectives.
On projecting the values at $20$ onto $8$, the maps through projectives contribute
$P_1$ by (8), and $pP_3\subseteq P_1$. Hence
$P_1+\OO u=P_1+\OO v$, with $v\notin P_1$.

Moreover $v\in P_2$. Otherwise $pv$ is primitive in $P_2$,
since $pv\in P\subseteq P_2$ and $v\notin P_2$. Some functional
in $pP_2^\vee$ therefore takes $v$ to $1$. It maps $\widehat X$ into
$D_3$ since $pP_3\subseteq P_2$, and retracts the map defined by $v$.
This would split off $D_3$, impossible by $M\not\simeq Q$. Hence
\[
 v\in J_3\cap P_2,\qquad v\notin P_1,\qquad
                       P_1+\OO u=P_1+\OO v .               \tag{10}
\]
The actual quotient $T_g\to D_3$ kills the socle at $15$, so
$z$ does too, since the factorisation holds in the stable category and
maps through projectives kill the socle. In the image of (3) under the stable equivalence on lattices the
component of the injection into $T_g$ is therefore zero on the head
by duality, even in the presence of the projective summand. Right
exactness on heads shows that $z'$ induces a nonzero map at $20$
on the head of $T_g$.

\paragraph{Second possibility, $J_3=P$.}
In this case
\[
                       t\notin pP_1+\OO pu .               \tag{11}
\]
Otherwise (8) gives a lifted value $w\in\mathcal{U}$ with
projection $t/p$. Since $fg$ acts on these two components as a unit times
$pe_{12}$ and $pe_{12}w=pw-t$, the reduction $\bar wfg$ is a
nonzero multiple of $\bar t$ at $20$. Indeed $pJ_3=pP$ and $t\notin pP$.
This value is killed by $\nu$ since $\nu$ acts on component $8$ by $p$
times a unit and $t\in J_0$. But $\bar w f\in X_{17}r$ by the lift
from $N_g$. Equations (6) and (9) then force $\bar wfg=0$.

Choose $d_Y:Y\to M$ lifting a generator of $\st_k(\bar Y,\bar M)$. The maps
$\pi_D\D d_D:\D M\to Q$ for $D=T,Y$ are represented for $F_4(2){:}2$
by $pu,t$ up to units. For $Y$ this uses the nonzero product
$D_2\to Y_g\to D_4$ in (4). A generator $D_2\to D_4$ has scalar
$1$ when $D_4$ is normalised to all $\OO$. The classes on reduction
are independent in the stable category by (8) and (11) since the values
of maps through projectives form $pP_1$ and $pJ_2\subseteq pP_1$.
Dually the reductions of $v_T=d_Ti_T$ and $v_Y=d_Yi_Y$ are
independent in $\st_k(\D\bar Q,\bar M)$. Here dualising the chosen
self-duality of $T$ or $Y$ can change the inclusion of $\D Q$
only by a unit, since it maps $\D Q$ isomorphically onto the
intersection with the single copy of $240$.

The two classes are therefore independent in $\st_{\OO}(\D Q,M)$ modulo
$p$. Choose a functional there vanishing on $v_T$ and nonzero on
$v_Y$, with values in $p^{-1}\OO/\OO$. By (1) it is represented
by a map $h:M\to\D Q$. Cyclicity of the trace and the fact that
$d_T$ generates $\st_{\OO}(T,M)$ show that $i_T h$ pairs to zero
with the whole of this group. On the other hand $h d_Y$ pairs
nontrivially with $i_Y$. Thus $i_T h=0$, $h d_Y\ne0$ stably over
the order. The triangle of (3)
gives a morphism $\Omega^{-1}M\to Q'$ in the stable category whose composite with
the connecting map $Q'\to\Omega^{-1}\D Q$ is $\Omega^{-1}h$.
Precomposing by $\Omega^{-1}d_Y$ therefore gives a nonzero element of
$\st_{\OO}(\Omega^{-1}Y,Q')$. To see that it remains nonzero on
reduction, write $\Pi_B=eP_B$ and $\Pi_E=eP_E$.
The injective envelope of $Y$ is $\Pi_B\oplus\Pi_E$, where $\Pi_B$
has ordinary constituents $221,226,241$. Thus the cosyzygy of $Y$ contains $231$ once and
has a head at $B$ since $Y$ is in the radical of its injective envelope.
The reductions of $\Omega^{-1}Y$ and $Q'$ are distinct and
indecomposable, so $\st_{\OO}(\Omega^{-1}Y,Q')$ is killed by $p$.

Apply the equivalence to the lattice maps just obtained. Since the socle of $D_3$
is $10$, take $\widehat P_{10}/\widehat D_3$ for its
cosyzygy, using a lift of the embedding into the injective
envelope. The embedding is saturated since it is injective on
reduction. The generator of the quotient maps to a vector
$x'\in\widehat X'_{10}$ with zero projection on $8$, since $D_3$
uses the sole copy of this constituent in the projective. Write
\[
              D_0=X'_{14}(14,19)+X'_{22}(22,19).
\]
The head of $\Omega^{-1}Y_g$ is $13+19$. In the matrix from its
projective cover to its injective envelope the two entries of
column $19$ generate the same left ideal as $(14,19),(22,19)$.
Indeed, multiplying each pair on the left by basis paths gives
ranks $3,1,2,1,4,1,1,3,1,2,2,2$ at the successive starting
vertices of Appendix~\ref{app:integral}, unchanged on combining
the two sets of products. Thus the values at the generator at
$19$ of maps through projectives are exactly $D_0$. The generator
at $13$ necessarily maps to zero. At $10$ adjoining $\lambda\nu$
raises the rank from $3$ to $4$, the dimension of the space of
paths $10\to19$. In the map from $\Omega^{-1}Y_g$ to the cyclic
quotient of $P_{10}$, lift the image of the generator at $19$ to
this path space. Modulo the left ideal above this lift is a multiple
of $\lambda\nu$. Since the composite to $X'$ must survive stably,
\[
                 \pr_8 x'=0,\qquad
                 \bar x'\lambda\nu\notin D_0 .             \tag{12}
\]
Thus (10) and (12) exhaust the possibilities.

\subsection{Flags for the annihilators}
The next step is to determine the relations on components $3,12$ needed for the two
annihilators at $10$.

\paragraph{Lifting at $11$.}
Let $B_i$ denote the minimal syzygies of $L_\beta$
as in Appendix~\ref{app:spineta}. There $B_6$ has character $188+196$
and head $H$. Hence $eB_6=0$ and $eB_7=eP_H=N$.
The full head of $B_7$ is $U+W$. The calculation $q=1$ in
Appendix~\ref{app:spineta} gives multiplicity $s=q-1=0$ for $E$ in
the head of $B_8$. No omitted simple occurs in this head by
Appendix~\ref{app:spinodd}. Hence the projective cover of $B_8$
restricts to a sum of projectives with heads different from $E$.
Let $K=eB_8$ and $M_i=eP_i$. Restricting the sequence for $B_7$ gives
\[
   0\longrightarrow K\longrightarrow M_U\oplus M_W
       \xrightarrow{\alpha}N\longrightarrow0,\qquad
                   \Hom(\bar K,E)=0.                       \tag{13}
\]
Determine the two components of $\alpha$ by restricting the maps
in the resolution defining $B_8$.
Write $r_U=201$, $r_W=204$. The characters of $P_i,P_H$ for
$i=U,W$ have just $r_i,231$ in common, each with multiplicity
$1$. These components are split over the fraction field, since the
characters $201,204,231$ are rational and occur once in $P_H$.
All maps of lattices $P_i\to P_H$ land in $B_7$, the saturated kernel
of $P_H\to B_6$, by the character of $B_6$. The Hom lattice in these
two coordinates cannot be the sum of its intersections with the
axes. Otherwise projecting the two components of the cover
onto $r_i$ would give integral maps into $B_7$, one of them zero.
Surjectivity would make this projection an idempotent on $B_7$
with nonzero image and kernel on reduction, contrary to
indecomposability.

On either common component let $d$ be the sum of the least valuations
of the projections of the two opposite Hom lattices. As in the proof of
Lemma~\ref{lem:orderpair}, their pairing is perfect, so the projection
modulo the intersection has length $2-d$. Indeed the coefficient of the
trace has valuation $-2$ on each common component. Also $d\ge1$, since
the composites on $P_H$ lie in the radical of its endomorphism ring
and hence have zero residue on each component. Thus $d=1$, since the
length is positive.
The component of the cover from
$P_i$ attains the minimum on $r_i$ since every map from $P_i$ into
$B_7$ lifts to the cover, the other summand misses $r_i$ and
endomorphisms of $P_i$ act there by integral scalars.
It attains the minimum on $231$ as well, since the projections
modulo the intersections are isomorphic and have length $1$.

After restriction only $231$ is common to the two ordinary
characters. The Hom lattices in the two directions have rank $1$
and the sum of their minima is at most $1$ by restriction. It is
positive since a unit composite on $N$ would split it off
$M_i$, contrary to the distinct indecomposable reductions in
Appendix~\ref{app:spinmarks}. Both inclusions of projected
lattices are therefore equalities. The components of the cover
remain nonzero on reduction and span the two spaces of stable
homomorphisms by the Hom calculation there. Write $U_g,W_g$ for the modules
corresponding to $M_U,M_W$. Their heads are $23,22$ respectively.
Solving for the maps to $N_g$ on these generators gives, up to
nonzero scalars, the generator of $N_g$ multiplied by
\[
                J^*=(11,10,23),\quad J=(11,10,23,22).
\]

For $D=Q,Q'$ a map $\bar N\to\bar D$ lifts whenever its
precomposition with $\alpha$ lifts. Indeed
$\Hom(\bar N,\D\bar D)$ consists of liftable maps.
By self-duality of $N$ it suffices to consider maps $\bar D\to\bar N$.
Precomposition embeds this space into $\Hom(\bar T,\bar N)$, a
line whose generator lifts through $Q'$. A map on this line factoring
also through $\bar Q$ would kill the kernel of $\bar T\to\bar Q$.
By the description of the cokernels after (3) the image of this kernel in $\bar Q'$
has quotient $E$, so it is the radical of $\bar Q'$. The map would
therefore factor through $E$, which is absent from the socle of
$\bar N$. Thus the dimension is $0$ for $Q$ and $1$ for $Q'$,
and all maps lift. The coefficient sequence gives
$\Ext^1_{\OO}(N,\D D)=0$ since the finitely generated torsion
group has no $p$-torsion.
Lift the precomposition to a map $\beta:M_U\oplus M_W\to D$.
Its restriction to $K$ is divisible by $p$. The image of
$\beta|_K/p$ lies in the sublattice $\D D\subset D$ found
after (3), since the quotient is $E$ and
$\Hom(\bar K,E)=0$. Since $\Ext^1_{\OO}(N,\D D)=0$, this map
extends to $\gamma:M_U\oplus M_W\to\D D$. Now $\beta-p\gamma$,
using the inclusion in $D$, descends to the required lift on $N$.

Consequently a map $N_g\to Z$ lifts if both precompositions lift.
Indeed the equivalence preserves the subspaces of stable homomorphisms
which lift, and maps through projectives lift. The two component maps are
determined stably up to nonzero scalars, which lift to units of $\OO$.
The value at the generator
then has a representative supported on $12$, since the support of
$\widehat N_g$ is $12$. For the two precompositions the source
lattices are cyclic with ordinary constituents
\[
       U_g:(5,10,11,12),\qquad W_g:(11,12)
\]
by the norm calculation. Thus $\Ext^1(U_g,U_g)=\Ext^1(W_g,W_g)=0$
and the endomorphism algebras have dimensions $4,2$. For norm $4$ a
constituent could also occur twice, but no doubled vector in the
table gives the required dimension vector. The
generators are at $23,22$ respectively, and each constituent occurs
there once. By cyclicity the precompositions lift whenever their values
lift with these supports. Thus for lifts $x_{23},x_{22}$ of the two values it suffices that
\[
  \pr_{0,4} x_{23}\in p\pr_{0,4}\widehat Z_{23},\qquad
  \pr_{4,5} x_{22}\in p\pr_{4,5}\widehat Z_{22}.
\]
These pairs account for all the other constituents at the two vertices.
Each inclusion allows a multiple of $p$ to be subtracted from the
lift to remove both components at once.

\paragraph{Components $3$ and $12$.}
The path $gf$ at $11$ is supported on $3,12$. Its scalar has
valuation $1$ on $12$ by the proof of (9), so integrality of the
trace and the two weights of valuation $-2$ give valuation $1$ on
$3$ as well. Choose coordinates making the two arrows of $g$ act
as the identity on $3$ and $g$ itself act as the identity from
$11$ to $20$ on $12$. Then $f$ acts on each component by $p$ times a
unit. In particular, writing
$L_i=\pr_3\widehat X_i$ and $H_i$ for the corresponding
intersections,
\[
             pL_{20}\subseteq L_{11}\subseteq L_{10}
                            \subseteq L_{20}              \tag{14}
\]
and likewise with primes.

For $Z=X,X'$ let $V=\widehat Z_{20}$, $F_i=\pr_i V$. Then
\[
      \pr_{2,3} V=F_2\oplus F_3,\qquad
                   V\cap(2+3)=pF_2\oplus pF_3 .           \tag{15}
\]
The kernel of $\widehat P_{20}\to\widehat T_g$ is the intersection
on $2+3$. At $20$ the local multiplicities are $1$ on $2,3,8,12$.
Write $t_i$ for the coefficients of the matrix traces and $c_i=p^2t_i$.
By Lemma~\ref{lem:orderpair} at vertex $20$,
$d=p(c_3e_2-c_2e_3)$ belongs to the kernel. Indeed a diagonal element
supported on $2,3$ has coordinates $py_2,py_3$ with $y_i\in\OO$ and
$c_2y_2+c_3y_3\in p\OO$, and every such pair occurs.
Thus $d,dfg$ span the kernel at $20$, since $dfg$ generates
$p^2\OO$ on component $3$ alone.
The only other positions of this kernel are $11,10$ on $3$.
Multiplication by $g,\lambda$ respectively maps them injectively
into the intersection at $20$ supported on $3$ alone. This
intersection is generated by $dfg$, reached from $df$ and
$df(11,10)$, respectively. Thus the kernel is cyclic on $d$.

Every map from this kernel to $\widehat Z$ extends across the
projective by $\Ext^1(T_g,Z)=0$ and the coefficient sequence.
For this vanishing, the simple head of $\Omega T$ is absent from
both $Q,Q'$, so there are no maps from $\Omega T$ to either
projection. Evaluation at $d$ therefore gives exactly
$p(c_3 e_2-c_2e_3)V$. It also gives every vector of
$V\cap(2+3)$ since the generic map taking $d$ to that vector is
integral by cyclicity. By (2) the intersection contains
$pF_2\oplus pF_3$. It equals $p(c_3 e_2-c_2e_3)V$, so division by
$p$ and the two units proves both assertions of (15).

For the unprimed lattice,
\[
                  H_{11}=pL_{11},\qquad L_{11}=pL_{20}.    \tag{16}
\]
Indeed a value at $11$ supported on $3$ reduces to an evaluation from
$11/10/20$, the reduction of the projection of $P_{11}$ on $3$
by the valuations of $g,f$. Factoring $N_g$ by the submodule
generated at vertices other than $11,10,20$ gives dimension $1$ at
each of these three vertices, with the arrows $11\to10\to20$ nonzero.
Thus $11/10/20$ is a quotient of $N_g$. There are no nonzero maps
to it from $U_g,W_g$ since it contains neither $23$ nor $22$. Both precompositions
therefore lift as zero. By the lifting criterion following (13),
the evaluation from $N_g$ lifts. It belongs to $X_{17}r$ by
the disjoint ordinary constituents of $N,Q$ in block $73$ and has a lift supported on $12$.
Subtracting this lift
gives the inclusion $H_{11}\subseteq pL_{11}$, with reverse
inclusion by (2). The same reduction is killed by $g\nu$
since $3$ has multiplicity $0$ at $19$. Equations (6),(9) show that it is
killed by $g$, so $H_{11}\subseteq p H_{20}$. Now
$H_{20}=pL_{20}$ by (15), proving (16) by (14).

\paragraph{Values at $20$ supported on component $12$.}
The following holds for both choices of $Z$.
\[
      \widehat Z_{20}\cap(12)\ \subseteq\
                 \pr_{12}\widehat Z_{11}.                  \tag{17}
\]
If $y$ at $20$ is supported on $12$, then it is an evaluation from $T_g$.
Precomposition by $D_2\to T_g$ vanishes integrally, since
$D_2$ uses only $8$. The image in the stable category of the projection to $Q$ or $Q'$
spans the subspace of $\st(T_g,Z)$ consisting of classes which lift
and has nonzero composite by (8). Hence $\bar y$ is the
value of a map through a projective, so $\bar y\in Z_{15}a$. Now
$af$ is proportional to $(15,10,17,11)$, giving $\bar yf\in Z_{17}r$,
and $\bar yfg=0$ since $fg$ acts by $p$ times a unit on $12$.
By (6), $\bar yf\in Z_{19}caf$. Since $Z$ has no head at $19$,
this lies in $Z_{11}gf$. Indeed the incoming arrows at $19$ start
at $14,20,22$. Prepending them to $caf$ gives respectively zero,
a multiple of $fgf$ and a multiple of $(22,11)gf$, using the first
arrow from $22$ to $11$ in the chosen basis. Thus there is some
$w\in\widehat Z_{11}$ such that $yf-wgf\in p\widehat Z_{11}$.
Projecting to $12$ and dividing by the scalar of $f$, of valuation
$1$, proves (17).
It follows that
\[
          \bar y\nu\in Z_{11}g\nu
                \ \subseteq Z_{14}(14,19)+Z_{22}(22,19).  \tag{18}
\]
Indeed by (17) choose $w\in\widehat Z_{11}$ with $\pr_{12}w=y$
in the coordinates of $g$. Then $wg\nu=y\nu$ since $g\nu$ uses only
component $12$. On reduction $g\nu$ is proportional to $J(22,19)$ by
multiplication of the paths. For $X'$ this shows that a vector at
$10$ whose image under $\lambda$ is supported on $12$ cannot satisfy (12).

\subsection{Passage through vertex $10$}
Let $j_0=(11,10)$, $\xi=(10,23)$ and $R=(10,17)$. Apply
the tensor functor on lattices to (3) and cancel the split projective
summands at its ends as in (6) of Appendix~\ref{app:integral}. This gives
\[
 0\longrightarrow\D\widehat X\longrightarrow
       \widehat T_g\oplus\widehat P(a')\longrightarrow
          \widehat X'\longrightarrow0 .                   \tag{19}
\]
The component of the injection into $\widehat T_g$ is stably
dual to $z$, and the component of the surjection from $\widehat T_g$
represents $z'$.
The head and socle of the copies of the projective at $10$ in
$\widehat P(a')$ give an isomorphism between
\[
       H'=(\hd X')_{10}\quad\text{and the dual of}\quad
       H_*= (\hd X)_{10}.
\]
Use the perfect pairing of $H_*$ and $H'$ constructed at the end of
Appendix~\ref{app:integral}, with the same socle generator on each
copy for the isomorphism from head to socle.

For lifts $w,w'$ at $10$ of $h\in H_*,h'\in H'$ define
\[
\begin{aligned}
 A&=\{h\in H_*:\pr_8w\in P_1+\OO u\},\\
 A'&=\{h'\in H':\pr_8w'\in P'_1\},\\
 B'&=\{h'\in H':\pr_3w'\in L'_{11}\}.
\end{aligned}
\]
These conditions are independent of the lifts. At $10$ the
incoming arrows have sources $11,15,21$. On component $8$ only $b_0$
contributes and on component $3$ only $j_0$ contributes. The multiples
of $p$ do not affect these conditions since $pP_2\subseteq P_1$
and $pL_{10}\subseteq L_{11}$ by (14), and likewise with primes.
In $A'$ one can therefore clear $8$ by subtracting an image of
$b_0$, and in $B'$ one can clear $3$ by $j_0$ without affecting
$8$. Define $\theta$ on $H_*$ by the arrow $\xi$ with target
\[
         X_{23}/\big((\radm X)_{10}\xi+X_{14}(14,23)\big).
\]
The claim is that
\[
      A'\subseteq A^\perp,\qquad \ker\theta\subseteq A,\qquad
                         (\ker\theta)^\perp\subseteq B'.   \tag{20}
\]

For $h'\in A'$ choose $w'$ with $\pr_8w'=0$. Lift the evaluation
$\widehat P_{10}\to\widehat X'$ at $w'$ through the epimorphism
in (19). On the intersection of $\widehat P_{10}$ with component $8$
the lift takes values in $\D\widehat X$. This intersection is
saturated and nonzero, so its reduction embeds in $P_{10}$
and contains the simple socle. Applying the inverse duality
gives a map $\widehat X\to\widehat D_2$. Indeed the intersection
becomes the projection of $\widehat P_{10}$ on component $8$, by
Appendix~\ref{app:integral}. On heads the resulting functional
is the one paired with $h'$, up to a common nonzero scalar, since
endomorphisms of $P_{10}$ act by the same residue on the head
and socle. The composite with $z$ is stably zero. Before applying
inverse duality the composite into $\widehat T_g$ extends over
$\widehat P_{10}$ by construction. The reduced composite
vanishes since $\Hom(T_g,D_2)$ and $\st(T_g,D_2)$ both
have dimension $1$. Indeed all maps lift by the vanishing of
$\Ext^1(T_g,D_2)$ before (4), and the only common ordinary
constituent is $8$, of multiplicity $1$. The functional therefore sends $u$ into
$p\OO$ by evaluation at $20$ and it sends $P_1$ into $p\OO$
by integrality at $15$. This proves the first inclusion.

For the path calculations use the algebra of dimension $422$
obtained by the mutations at the end of Appendix~\ref{app:start}.
Choose the arrows as for the four uniserial modules above.
Normalise $23\to22$ by the
identity $\xi D=5\lambda fgf$ below. Thus if the coefficient
is $3$, multiply this arrow by $4$. Use the same arrow in both
terms through $22$ in $B_*$ below. Multiplication of $J$ by a
unit does not affect the lifting condition. Scale $23\to12$ as in the calculation
of the two cycles at $23$ below.
The arrows in the table of cycles in Appendix~\ref{app:spinodd}
already have these two normalisations. Indeed, pairing $\xi D$
and $\lambda fgf$ with the paths from $11$ to $10$ gives
proportional rows with ratio $5$. The mixed product and the
square of the second cycle at $23$ both have value $1$ under the form
$s$ of that appendix.
With other initial bases the representatives may equivalently be
found over $\mathbb{F}_7$ by requiring simultaneously the bases
modulo the radical square, the path identities and the ranks
given here and in Appendix~\ref{app:seven}.

For the second inclusion let $D=(23,22,19,15,10,20,11)$.
Multiplication of paths gives $\xi D=5\lambda fgf\ne0$.
Of the products $(i,j,23)D$ with $j=10,14$ only those with
$i=11$ are nonzero, and both lie in the socle at $11$. This
annihilates the subspace factored out in the target of $\theta$ since $X$ has no head at $14$
and has no projective summand. The path $fgf$ has, up to a
unit, a lift supported on $3$ of valuation $2$. Indeed the
projection of $\widehat P_{11}$ on this component reduces to
$11/10/20$. In $P_{20}$ the right ideal generated by $fgf$
has dimension $1$ at $11,10,20$ and $0$ elsewhere, with
$fgfg\ne0$. This gives the embedding of $11/10/20$ into its
injective envelope. Lift the embedding from the projected
lattice to $\widehat P_{20}$ by relative injectivity and the
coefficient sequence. The opposite space of maps
acts on component $3$ by integral scalars and contains $g$ acting by
$1$ in the coordinates of (14). Perfection of the trace gives
$p^2\OO$ for the lattice of entries supported on this component alone.
The lifted composite is primitive because its reduction is
nonzero. Thus for a head class in $\ker\theta$ the vanishing
$\bar w\lambda fgf=0$ gives
$p^2\pr_3w\in pH_{11}=p^3L_{20}$ by saturation and (16).
Hence $\pr_3w\in pL_{20}=L_{11}$ and one can clear component $3$
by $j_0$. Now $w\lambda$ is supported on $8,12$, so (8)
shows that the head class lies in $A$.

For the third inclusion take $h'$ representing a functional
through $\theta$. Let
\[
 L_*=(10,17,21,10,17,21),\qquad
 B_*=(10,23,11)+(10,23,22)(u_1+u_2)-\lambda f ,
\]
where $u_i$ are the two arrows $22\to11$ in the chosen basis.
The claim is that $\bar w'L_*=0$. The functional on the target of
$\theta$ gives a vector in $(\D X)_{21}$ since duality
interchanges $21,23$. Under the anti-isomorphism of the basic
algebra from Appendix~\ref{app:integral} the arrows to $14,10$ correspond, up to nonzero scalars
and terms in the radical square, to $(14,23),\xi$. Every path
of length at least $2$ ending at $23$ takes $X$ into the
subspace factored out in the target of $\theta$, since the last arrow comes from $10$
or $14$. Thus this vector is killed by $(21,14)$ and gives the
paired functional along $(21,10)$ up to a nonzero scalar.
Lift $h'$ to the head generators of the copies of $P_{10}$ in
(19) on reduction. Multiplication gives $L_*(21,14)=0$ and
$L_*(21,10)$ a nonzero socle generator. Subtract from the value
of $L_*$ on this lift the image of the vector in $(\D X)_{21}$,
scaled to agree on the second arrow. The difference is killed
by both outgoing arrows, so lies in the socle at $21$. This
socle is in the projective summands since $T_g$ lacks it, and
thus maps to zero in $X'$. Changing the head representative
has no effect since $(11,10)L_*=(15,10)L_*=0$ and
$(21,10)L_*$ lies in the socle.

Now $\bar w'B_*$ defines a map from $N_g$. To verify this,
choose a generator $n$ of $N_g$
at $11$ and let $U_i=\ker(e_{11}A_{422} e_i\to(N_g)_i,\ a\mapsto na)$,
where $A_{422}$ is the algebra of dimension $422$ with multiplication
in order of traversal. Since the
composite of the cover and the embedding in $P_{17}$ has entry
$r$ up to scalar, $U_i$ is the kernel of left multiplication by
$r$. For each $i$, elimination gives
\[
 B_* U_i\ \subseteq\ L_* e_{21}A_{422} e_i.
\]
More explicitly, in increasing vertex order the dimensions of
the kernels $U_i$ are
\[
 (4,4,0,0,3,0,0,0,1,1,2,3).
\]
For each $i$ multiply a basis of $e_{21}A_{422} e_i$ on the left
by $L_*$. Adjoin the products of $B_*$ with a basis of $U_i$.
Before and after adjoining, the ranks are
$1$ at $10,21$ and $0$ elsewhere. This proves the inclusion,
so $\bar w'L_*=0$ suffices.
The same multiplication gives $j_0 B_*=0$ on reduction.
Consequently the product of the lifted entries belongs to
$p$ times the diagonal order at $11$. All multiplicities at $11$ are
at most $1$, so Lemma~\ref{lem:orderpair} applies.
Thus after division by $p$ the scalars have the same residue
$\epsilon$. On component $3$ only $-gf$ contributes since $23$ omits
that component. Its valuation is $1$, so $\epsilon\ne0$. Use the same
letter for a unit lift of this residue.

Apply the lifting criterion from (13) to this map. On the excluded components $0,4$
for $J^*$ and $4,5$ for $J$, $B_*j_0$ has the same scalars
as $j_0B_*$ since all local multiplicities here are $1$.
Thus the excluded projections of $w'B_* J^*,w'B_* J$ are
$p\epsilon$ times those of $w'\xi,w'\xi(23,22)$ up to $p^2$
times the separate projections. By (2) each of these errors
lies in $p$ times the joint projection in question. This gives
both lifting conditions, so $\bar w' B_*$ has a representative
supported on $12$. On $3$
this gives $p\epsilon_3\pr_3w'\in pL'_{11}$ for a unit
$\epsilon_3$. This proves the last inclusion in (20), without
any assertion of a primed equality in (16).

\paragraph{Excluding (12) and obtaining one representative.}
By (20), $A'\subseteq A^\perp\subseteq(\ker\theta)^\perp
\subseteq B'$. The head class of $x'$ in (12) belongs to $A'$.
Clear $3$ by subtracting an image of $j_0$. This preserves the
zero projection on $8$ and changes $\bar x'\lambda\nu$ by a
value of $g\nu$, hence by an element of $D_0$ by (18). But the
image of the new representative under $\lambda$ is supported on $12$,
contradicting (18) and (12).

It remains to consider (10). In this case $B'\subseteq A'$ as well.
Clear $3$ in a representative of a class in $B'$. Its
image under $\lambda$ is supported on $8,12$ and is thus an evaluation
from $\widehat T_g$. On reduction this map has image in the
radical. The stable homomorphisms which lift are spanned by
the class of $z'$, which is
nonzero on the head at $20$ by (10) and the argument following
it. Since maps through projectives vanish on heads here, the
evaluation factors on reduction through a projective. Its
projection on $8$ therefore belongs to $P'_1$ by (8), since
$pP'_3\subseteq P'_1$.
Consequently
\[
                 (\ker\theta)^\perp\subseteq B'\subseteq A'
                    \subseteq A^\perp,\qquad A=\ker\theta .
\]
Take a vector at $10$ with projection $v$ as in (10). Its
head lies in $A=\ker\theta$. In fact $X_{14}(14,23)$ is
contained in $(\radm X)_{10}\xi$. The sources of the arrows
into $14$ are $11,13,19,21$, and $X$ has no head at $14$.
Here $X_{13}=0$, the path $(19,14,23)$ vanishes, and
$(i,14,23)$ is proportional to $(i,10,23)$ for $i=11,21$.
Thus the representative can be changed by an element of the radical
so that its reduction is killed by $\xi$. Its projection on $8$ remains
$v$ modulo $P_1$. Its image under $\lambda$ has zero projection on $2$,
and the projection on $3$ lies in $pL_{20}$ by the calculation with
$fgf$. By the first equality in (15) subtract $p$ times
a lattice vector at $20$ to clear $3$ while keeping $2$ zero.
Subtract also the vector $v$ supported on $8$, integral at $20$
by (10). The difference is an evaluation from $\widehat T_g$
with projection in $P_1$, as $pP_3\subseteq P_1$. Its reduction
lies in $X_{15}a$ by (8). Indeed a nonzero class in the stable category on
reduction would be a nonzero multiple of the class of $z$, whose
projection is outside $P_1$ even modulo $pP_3$. Subtract the
corresponding image under $b_0$ from the representative at $10$.
This preserves the vanishing along $\xi$ since $b_0\xi=0$
on reduction.
This gives a single $w\in\widehat X_{10}$ with
\[
       \pr_8 w\equiv v\bmod P_1,\qquad y=w\xi/p\in\widehat
       X_{23},\qquad z_0=(w\lambda-v)/p\in\widehat X_{20}.
                                                               \tag{21}
\]

\subsection{Cancellation using the trace pairing}
Now use the trace pairing and multiplication of paths to
remove ordinary components of $w$ in (21).

\paragraph{Trace convention.}
Suppose all ordinary multiplicities at a vertex are at most
$1$. For a radical element in the diagonal order divide its
scalars by $p$ and reduce. By Lemma~\ref{lem:orderpair} these
coordinates are defined and have weighted sum zero with weights
$\omega_i=p^2t_i\bmod p$. Equal reductions of radical elements give
tuples differing by a constant, since dividing the difference by
$p$ gives an element of the diagonal order. The symmetrising
form on a product of two radical elements reduces to the scalar
product of the two tuples with these weights. Thus expressing
the products as multiples of one socle generator determines
their Gram matrix up to a common nonzero factor. Recall also
that an element of this order supported on a single component
has valuation at least $2$ there.

Use
\[
   d=(17,15),\qquad \delta=(23,22,19),\qquad
   n=(19,12,21,10),\qquad h_{10}=(23,12,21,10),\quad
   h_{11}=\delta n .
\]
On component $12$ choose bases at the one-dimensional positions
so that $r,g,\nu,c,j_0\xi$ all act by $1$. The nonzero
products $ca\nu$ and $gf$ on this component, together with
$rg\nu\ne0$ and $j_0\xi\delta=3g\nu$ on reduction, ensure
that all five scalars are nonzero. The five pairs of positions
form a tree, so these choices are simultaneous. Since the
space of maps $11\to19$ has rank $1$ and $g\nu$ is primitive,
$\delta$ acts by a unit. Similarly $rg\nu$ is primitive in the
space of rank $1$ from $17$ to $19$ by the calculation at (6).
Now $b_0\lambda$ and $f$ have valuation $1$ by the calculations
of $ca\nu$ and $gf$.

\paragraph{Two cycles at $23$.}
For the two cycles $h_{10}\xi,h_{11}\xi$, take their products
in pairs and read off the coefficients of the socle at $23$.
The mixed product and the square of the second cycle are both
nonzero. Scale the arrow $23\to12$ to make these two products
equal. The Gram matrix is then proportional to
\[
                       \begin{pmatrix}1&5\\5&5\end{pmatrix}.
\]
The supports are contained in $\{10,11,12\}$ and $\{11,12\}$.
The determinant is nonzero, so the first tuple
cannot omit $10$, as the space of elements of trace $0$ on $11,12$ has
dimension $1$. The second uses both $11,12$ since its square
has nonzero trace. Thus the two cycles divided by $p$ give an
invertible matrix on $10,11$. In particular $n\xi$
has valuation $1$ on component $12$.

\paragraph{A linear combination of cycles at $17$.}
Set $P_*=(17,21,10)$. Write $A_*,B_{**}$ for the two paths
$(17,12,21,10)$ in the order of the arrows $17\to12$.
Let $A_0=A_*R$, $B_0=B_{**}R$, $H_0=db_0R$, $P_0^*=P_*R$,
and $F_*=P_*+2A_*$. The claim is that $F_*R$ has valuation $1$ on both
$1$ and $9$.

At $17$ the constituents are $1,7,9,10,12$. Write $A,B,H_0',P^\circ$
for the tuples obtained from $A_0,B_0,H_0,P_0^*$ by division
by $p$ and reduction. Multiplication in the reduced algebra
gives $P_0^*=6B_0+H_0$ and, in this order, a Gram matrix
proportional to
\[
 \begin{pmatrix}
 6&0&0&0\\0&3&1&5\\0&1&1&0\\0&5&0&2
 \end{pmatrix}.
\]
$H_0'$ uses $7,12$ with both coordinates nonzero by the trace
and its square. Let $h=H'_{0,7}$. The tuples $A,B$ are supported
on $9,10,12$. Orthogonality to $H_0'$ gives $A_{12}=0$.
Since $\sum_i\omega_i A_i=0$ but $\sum_i\omega_i A_i^2\ne0$,
$A_9,A_{10}$ are
nonzero. Orthogonality to $A$ gives $B_9=B_{10}$.
Since $P^\circ$ omits $7$,
\[
    P^\circ=6B+H_0'-h\mathbf1,\qquad
    P^\circ_1=-h,\quad P^\circ_9=P^\circ_{10},\quad
    P^\circ_{12}=0
\]
where the last equality is orthogonality with $H_0'$.
Thus $(\omega_9+\omega_{10})P^\circ_{10}=\omega_1 h\ne0$.

Next, $A_{10}=-4P^\circ_{10}$.
The entry $U_*=(4P_*+A_*)\xi$ reduces to zero by the path relations.
Form $U_* h_{10}R$ at $17$, supported only on $10,12$.
Its trace belongs to $p\OO$ since $U_*$ reduces to zero.
On $12$, $U_*$ is divisible by $p$, as one sees by multiplying
by $\delta$ and using the primitive $rg\nu$. The scalar of
$h_{10}R$ there has valuation at least $2$. Indeed
$rj_0\xi h_{10}R$ is supported only on $12$ and $rj_0\xi$
acts there by $1$. Thus the product on $12$ has valuation
at least $3$. The trace condition forces the same bound on
$10$. On component $10$ the positions $17,10,23$ all have multiplicity
$1$, so the product is also the product of the scalars of
$(4P_*+A_*)R$ and $h_{10}\xi$. The scalar of $h_{10}\xi$ has valuation $1$.
It follows that $4P^\circ_{10}+A_{10}=0$.
Now
\[
      P^\circ_9+2A_9=P^\circ_{10}
          \left(1+8\omega_{10}/\omega_9\right)\ne0
\]
since $8=1$ in $k$ and $\omega_9+\omega_{10}\ne0$.
The coordinate at $1$ is $-h$, as required.

\paragraph{Removing $1$ and $9$.}
Since $\Hom(Q,N)=0$ as proved at (13),
$\st(X,N_g)=0$. Thus
\[
       \ker(r:X_{17}\to X_{11})\subseteq
         X_{17}\radm(e_{17}\Lambda e_{17})+X_{23}e_{23}\Lambda e_{17}
                                                               \tag{22}
\]
for the reduced algebra $\Lambda$ associated with $F_4(2){:}2$.
Indeed a minimal injective resolution of $N_g$ starts with
$P_{17}\to P_{17}^3\oplus P_{23}$ with entries in the radical, since
$\Omega N_g$ has head $11^3+21$ and duality fixes $N_g$ up to
isomorphism and exchanges $11,21$ with $17,23$.
Pair $\Hom(X,P_i)$ with $X_i$ using symmetry. Then
$\Hom(X,N_g)$ is the annihilator of the image of
$(X_{17})^3\oplus X_{23}\to X_{17}$ given by the presentation.
The maps factoring through projectives are exactly the image
of $\Hom(X,P_{11})$ under the cover of $N_g$. The composite of
this cover with the embedding into $P_{17}$ has entry $r$ up
to scalar, so their annihilator in $X_{17}$ is $\ker r$.
Since the two spaces of maps agree, this gives (22).

The reduced path identity
\[
    (\lambda\nu+2\xi\delta)(19,14,19)=2Rrg\nu
\]
gives $\bar wRrg\nu=0$. Indeed $\bar w\xi=0$ and
$\bar w\lambda=\bar v$ by (21), and $v$ is supported on $8$,
which omits $14$. Thus $\bar wRr\in X_{19}caf$ by (6).
The path $caf$ is proportional to $(19,14,17)r$. Subtracting
a value of $(19,14,17)$ from $\bar wR$ therefore gives an
element of $\ker r$. By (22),
$w_i R\in p\pr_i\widehat X_{17}$ for $i=1,9$, where
$w_i=\pr_iw$. Indeed $19,23$ omit these components and diagonal
radical entries act there by multiples of $p$.
Choose a vector $z_i$ at $17$ supported on $i$, a unit multiple of
$w_i R$, with $z_i F_*=p w_i$ by the calculation of $F_*R$.
This vector is integral by (2), and $\bar z_i r=0$.
Right multiplication by $F_*$ on $e_{23}\Lambda e_{17}$ has
rank $0$. On the radical at $17$ it has rank $1$ with image
spanned by $H_0 d b_0$. These ranks are obtained by multiplying
a basis of each space. Apply (22) to $\bar z_i$. Then
$\overline{p w_i}$ has a representative $q_i$ supported on $7$.
Indeed subtracting the scalar of $H_0$ on $12$ times the
identity from $H_0$ preserves its reduction, and the resulting
product with $d b_0$ is supported on $7$. Subtract
$(p w_i-q_i)/p$ for each $i$ from $w$. This clears $1,9$
and changes at most the component on $7$ besides. None of
these components meets $20$ or $23$, so (21) is preserved.

\paragraph{Eliminating the components containing $23$.}
There is a lattice entry $h:23\to10$ such that
\[
  (h\xi)_i=p\quad (i=0,4,5,10,11),\qquad
                    (h\xi)_{12}\equiv p\bmod p^2 .          \tag{23}
\]
Use $h_{10},h_{11}$ for $10,11$. For the three other positions
use $\alpha j_0,(23,22)u_1j_0,(23,22)u_2j_0$, where $\alpha$
lifts $(23,11)$ with support on $0,4$. Indeed the kernel of
$\widehat P_{23}\to\widehat U_g$ has precisely this support
by subtraction. Its reduction at $11$ has dimension $2$
and is killed by all paths to $12,13,15,17,19,20,21$. In
$e_{23}\Lambda e_{11}$ the space annihilated on the right
by these paths has dimension $2$ and contains $(23,11)$.
Indeed simultaneous right multiplication by bases of the
path spaces from $11$ to these vertices has rank $2$ on
the space $e_{23}\Lambda e_{11}$ of dimension $4$ and kills
$(23,11)$. Thus $(23,11)$
belongs to the reduced kernel. Lift it in the kernel to obtain
$\alpha$.
After multiplication of the three entries by $\xi$, calculate
the traces of their products by moving the initial
vertex to $11$. The cycles $j_0\xi\alpha$ and
$j_0\xi(23,22)u_i$ for $i=1,2$ have Gram matrix proportional to
\[
 \begin{pmatrix}5&0&2\\0&4&0\\2&0&2\end{pmatrix}.
\]
The first has nonzero square and after division by $p$ has
unit entries on $0,4$ by the trace condition. The last two
have support on $4,5,12$ and span the plane of weighted sum
zero after division by $p$ and reduction. Their projections to
$4,5$ are independent. Since $h_{10}\xi,h_{11}\xi$ give
independent columns on $10,11$ after division by $p$ and
reduction, the five columns on $0,4,5,10,11$ after division
by $p$ have determinant a unit. This gives the exact values
in (23). Only component $12$ remains at $23$, so trace integrality
for $h\xi-p e_{23}$ gives the last congruence.

\paragraph{The two directions on $12$.}
Use $B_i^{12}=\pr_{12}\widehat X_i$ at the
positions of multiplicity $1$. The paths $\delta,\nu$ give
$B_{23}^{12},B_{20}^{12}\subseteq B_{19}^{12}$.
Also $p B_{19}^{12}\subseteq B_{20}^{12}$ via $ca$.
In fact $pB_{19}^{12}\subseteq\widehat X_{20}\cap(12)$.
The component on $8$ of a value of $ca$ is in $P\subseteq J_3$
and can be subtracted separately. Also $g$ carries a vector at
$11$ to a vector supported on $3,12$, with component on $3$ in
$L_{11}=pL_{20}$ by (16). That component can be removed by
(15). Thus $B_{11}^{12}\subseteq\widehat X_{20}\cap(12)$,
giving equality in (17) for $X$.

In the ordinary simple module for component $12$ the component at
$10$ has dimension $2$. The
images of $b_0,j_0$ there form a basis over the fraction field.
Indeed the valuations of their entries after multiplication by
$\lambda,\xi$ are
\[
             \begin{pmatrix}1&\ge2\\0&0\end{pmatrix}
\]
in the order $b_0,j_0$. The bound on $b_0\xi$ follows by
multiplying by $\delta c$, since the resulting cycle is
supported only on $12$ and $\delta c$ acts there by a unit.
The determinant thus has valuation $1$. For any $h:23\to10$
the cycle $h\lambda f j_0\xi$ is also supported only on $12$.
Since $f j_0\xi$ has valuation $1$ there, $h\lambda$ has
valuation at least $1$. The same bound holds for $h\xi$ by
locality. Use $h$ from (23) and let $w_*=w-yh$.
By (21) and (23) only $3,7,8,12$ can remain. On $12$ the
image of $w_*$ under $\lambda$ belongs to $pB_{19}^{12}$ and its image under $\xi$
is $\pr_{12}(y)(p-(h\xi)_{12})\in p^2B_{19}^{12}$. Solving
first for the coefficient of $b_0$ by elimination and then
using the image under $\xi$ gives
\[
 \pr_{12}w_*=\beta b_0+\gamma j_0,\qquad
   \beta\in B_{19}^{12},\qquad
   \gamma\in p^2B_{19}^{12}\subseteq pB_{20}^{12}.
\]

On $3$ write $fg=p\eta$ with $\eta$ a unit. Subtract
$\eta^{-1} z_0 f j_0$ from $w_*$. Indeed $23$ omits $3$ and
$\lambda f j_0$ acts there by $p\eta$, so this kills the
component on $3$ by (21). The only other change is to
$\gamma$ by an element of $pB_{20}^{12}$. On $12$ write
$n=\sigma b_0+\tau j_0$. Here $n\xi$ has valuation $1$ and
$n\lambda$ has valuation at least $2$ since $n\lambda\nu$ is
supported only on $12$. The same two equations give
$\sigma\in\OO$ and $\tau\in p\OO^\times$. Thus subtracting
$x\nu n$ with suitable $x\in\widehat X_{20}$ clears $\gamma$,
keeping $\beta$ in $B_{19}^{12}$ and affecting no other component.
Subtracting an image of $c b_0$ from $19$ clears $\beta$,
changing the projection on $8$ only by $P$. This gives
\[
   w^\circ\in\widehat X_{10}\cap(7+8),\qquad
                      \pr_8 w^\circ\equiv v\bmod P_1 .      \tag{24}
\]

\paragraph{Duality and the contradiction.}
Let $R_i$ denote the projection of $\widehat P_{10}$ on component $i$.
Then $R_8=\widehat D_2$ and
\[
             \pr_{7,8}\widehat P_{10}=R_7\times_{10}R_8,
\]
the fibre product over the common head after reduction. On $7$
the only arrows between its positions are $R,d,b_0$ in cyclic
order. Their product has valuation $1$ by the calculation of
$H_0$. Hence the generators of $R_7$ occur successively at
$10,17,15$. Only $10,15$ are shared with $R_8$. At $15$ the
paths through $17$ and through $20,19$ give the two generators
separately. At $10$, in the coordinates of the cyclic generators,
the identity gives $(1,1)$ and the cycle on $8$ gives $(0,p)$
up to a unit. No larger image is possible since the residues
of the two entries agree by locality.

Suppose a head class of $X'$ at $10$ has a representative with
zero projection on $7$. Restrict its evaluation lift in (19)
to the intersection on $7$. As in (20), inverse duality gives
a map $\widehat X\to R_3$ representing the paired functional.
Indeed the vertex permutation fixes $10$ and takes $17,15$
to $11,20$, so the dual constituent is $3$. For each class in
$\ker\theta$ the calculation with $fgf$ and (16) makes it possible
to clear $3$ by $j_0$. Hence the functional kills $\ker\theta$.
The class in question belongs to $B'=A'$ by the equalities following (20). Thus it is also possible to
represent it with zero projection on $8$, so every lattice
map $\widehat X'\to R_8$ kills this class on heads.

It follows that every such lattice map lifts through the fibre
product. Indeed, choose coordinates on component $7$ in which the first
two arrows act as the identity. The arrow back to $10$ acts by
$p$ times a unit by the calculation of $H_0$ at $17$. Let
$V_i=\pr_7\widehat X'_i$ at these positions. Then
$pV_{15}\subseteq V_{10}\subseteq V_{17}\subseteq V_{15}$.
The kernel of $H'\to V_{10}/pV_{15}$ consists of the classes
admitting a representative with zero component on $7$, by
the sole incoming arrow $b_0$ on that component. Hence the given
functional on the head factors through
this quotient. Extend it to $V_{15}/pV_{15}$ and lift to
$V_{15}\to\OO$. Since $V_{10}\subseteq V_{17}\subseteq V_{15}$,
this gives a map to $R_7$ inducing the required functional on the head.

Choose a functional on $P'_3$ taking $u'$ to $1$ and
$P'_1$ into $p\OO$. This is possible by (8) since
$pP'_3=P'_0\subseteq P'_1$. It gives a map $\widehat X'\to R_8$
since $R_8$ has $p\OO$ at $19,15$ and $\OO$ at $10,20$.
Lift it as just proved and compose with the evaluation at (24),
which descends to the fibre product since $w^\circ$ is supported on $7,8$.
Precompose the resulting map $\widehat X'\to\widehat X$ with
the lift of $z'$. Its value at $20$ projects on $8$ to $v$
modulo $P_1$, since $\lambda$ acts there by $1$ and $7$ omits
$20$. Thus the reduction survives stably. Otherwise its value
would lie in $X_{15}a$ by (8), giving a projection in
$P_1+pP_3=P_1$, contrary to (10).
But $\st_{\OO}(\widehat X',\widehat X)=0$ by (5) of Appendix~\ref{app:integral}
since the ordinary constituents $231,240$ of $\widehat Q',\widehat Q$ are distinct. This contradiction
excludes $b=0$ and proves $Q\simeq M$ on reduction.

\paragraph{Conclusion.}
Thus $Q\simeq M$ on the corner with twelve vertices, as required in
Appendix~\ref{app:end}. The two components in (13) come from the
same projective cover. The two projection sequences and the
vanishing used in the last contradiction come from (4)--(6)
of Appendix~\ref{app:integral}. Hence the contradiction applies
to the chosen lifts of $X,X'$ without any assertion of uniqueness.

The ranks and the inclusions in ideals are computed over the prime
field and are unchanged by extension of scalars to $k$.
\par\endgroup

\clearpage\section{\texorpdfstring{A second proof that $b=1$ in block $73$ of $2.\mathbb{B}$ at $7$}{A second proof that b=1 in block 73 of 2.B at 7}}\label{app:seven}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\D\relax\newcommand\D{\mathbb{D}}
\let\radm\relax\newcommand\radm{\operatorname{rad}}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\pr\relax\newcommand\pr{\operatorname{pr}}
\let\indp\relax\newcommand\indp{\hyperref[app:index]{the appendix on the images of the two projections}}
\newtheorem*{Appseventhm}{Theorem}
\noindent
A second proof that $b\ne0$ uses the algebra modulo $7$
and the calculations through (21) of Appendix~\ref{app:index}.
It uses duality without fixing the images of the arrows.

\begin{Appseventhm}
Assume the hypotheses of \indp\ on the stable equivalence and the
four restricted modules $T,Y,N,I$. Then the length $b$ defined in (5)
of that appendix is $1$ and the module without projective summands
in the corner of block $73$ corresponding to $20/19/15/10$ is isomorphic
to the reduction of the projection of $eP_{187^0}$ on the ordinary component $240$.
\end{Appseventhm}

\paragraph{The two alternatives.}
Work on the twelve remaining vertices before deleting $13,14$.
Apply the \hyperref[app:integral]{equivalence on stable categories
of lattices} to the projections $Q,Q'$ of $\widehat T=eP_{187^0}$ on $240,231$
in that order. In (5) of \indp, $b$ is the length
of the lattice of maps supported on $240$ modulo the dual of
the corresponding lattice of maps in the other direction,
using the specified trace pairing. It belongs to $\{0,1\}$.
For $b=1$ the map $Q\to M$ and the factorisation
of $\pi_T$ through $M$ in the stable category give $M\simeq Q$ on reduction by the
proposition on the two cases for $b$ in \indp.

Suppose $b=0$. Every generator of the space of stable homomorphisms $T\to M$ on reduction is
nonzero on the simple socle, by the same proposition.
For $F_4(2){:}2$ write $X,X'$ for the images of the two projections
without projective summands. For $X$ write $P_i,J_i$ for the
projections onto and intersections with component $8$ at $19,15,10,20$
in order, starting at $0$. The equality $P_0=7P_3$ gives
$P_0\subseteq J_3$. Equality gives (12) of \indp, which
was excluded there immediately after (20).

In the remaining case $J_3>P_0$, take the map $d:D_3\to X$
on reduction constructed in (10), where $D_3=20/19/15/10$.
There exists a map $f:X\to\D X$ such that
\[
                         (\D d) f d\ne0.                   \tag{1}
\]
Indeed take for $f$ a representative of the image of the
class in the stable category of $j=7(\pi_T i_T)^{-1}:Q\to\D Q$ in \indp.
The proof of (10) there shows that the composite in (1) is
nonzero even in the stable category, since the equivalence
commutes with duality up to natural isomorphism.

\par
\paragraph{The relations in the basic algebra.}
Write $A$ for the basic algebra of dimension $422$ for
$F_4(2){:}2$. Use the following paths in order of traversal,
writing $\eta$ for the arrow called $f$ in \indp.
\[
\begin{array}{llll}
 \lambda=(10,20)&\nu=(20,19)&c=(19,15)&b_0=(15,10)\\
 R=(10,17)&r=(17,11)&j_0=(11,10)&\eta=(20,11)\\
 \xi=(10,23)&\tau=(21,10)&m=(17,15)&g=j_0\lambda .
\end{array}
\]
Take $e$ to be the reduction of the generator at $20$ used in
(10), and write $v=d(e)$ for the reduction of the vector there.
In addition to (1), use the following consequences of (6) and (21)
of \indp.
\[
   X_{17}r\cap\ker(g\nu)=X_{19}cb_0\lambda\eta,\qquad
        w\lambda=v,\quad w\xi=0\quad\text{for some }w\in X_{10}.
                                                               \tag{2}
\]
Here all vectors, arrows and equations are over $k$. The last
two equalities in (2) follow by reducing $w$ in (21) of \indp.

Only the inclusion from left to right in the first assertion
of (2) is needed. In fact this inclusion and the other
conditions in (2) hold for the representatives used below.
Let $J=\radm A$ and $A_{ij}=e_iAe_j$. The linear map
\[
 e_{10}Je_{10}\longrightarrow e_{10}J^2e_{20}\oplus e_{10}J^2e_{23},
       \qquad h\longmapsto(h\lambda,h\xi)
\]
has rank $9$. Indeed the two target summands have dimensions
$3,6$ and the pairs $(h\lambda,h\xi)$ for a basis of
$e_{10}Je_{10}$ span a space of dimension $9$. The classes of
$\lambda,\xi$ span the respective one-dimensional spaces
$e_{10}(J/J^2)e_{20},e_{10}(J/J^2)e_{23}$. Thus any other representatives
of nonzero classes have the form
$\alpha(e_{10}+h)\lambda,\ \beta(e_{10}+h)\xi$ with the same
$h$ and $\alpha,\beta\in k^\times$. If (2) was proved for
those representatives, replace $w$ by $\alpha w(e_{10}+h)$,
leaving $v$ fixed.
The three spaces $A_{17,11},A_{11,19},A_{19,11}$ have dimension
$1$, and $r,g\nu,cb_0\lambda\eta$ as used below are nonzero.
Thus an element of $X_{17}r$ killed by $g\nu$ is killed by
every element of $A_{11,19}$, and the image obtained on the
right of (2) lies in $X_{19}A_{19,11}=X_{19}cb_0\lambda\eta$.
This proves the required inclusion with these representatives.

\paragraph{A cyclic module.}
Let $K=\ker(e_{20}A\twoheadrightarrow D_3)$ with $e_{20}\mapsto e$.
Let
\[
         V=e_{10}A/(\xi A+\lambda K),\qquad u=[e_{10}].
\]
By (2), $u\mapsto w$ defines a map $V\to X$, since $v=d(e)$
is killed by $K$. In the order $10,11,12,13,14,15,17,19,20,21,22,23$
the dimension vector of $V$ is
\[
                 (5,1,1,0,3,2,3,1,1,2,0,1).
\]
Set $t=uRrj_0$. Multiplication in $V$ gives
\[
   uRr g\nu=0,\qquad t\lambda=0,\qquad
   t\xi\ne0,\qquad tJ^2e_{23}=0.
\]
The first identity and (2) give
$wRr\in X_{19}cb_0\lambda\eta$. The claim is that
\[
                    v\nu cb_0\in X_{21}\tau+X_{17}m b_0 .       \tag{3}
\]
Set
\[
 L_i=A_{i,21}\tau+A_{i,17}m b_0,\qquad
 L'_{10}=L_{10}+(\xi A+\lambda K)e_{10}.
\]
In $A_{10,10}$ the rank of $L'_{10}$ is $12$, and adjoining
$Rrj_0$ or both $Rrj_0,\lambda\nu cb_0$ gives rank $13$.
In $A_{19,10}$ the rank of $L_{19}$ is $3$ and adjoining
$A_{19,11}A_{11,10}$ leaves it unchanged. Thus
$\lambda\nu cb_0$ lies in $L'_{10}+kRrj_0$, and
$wRrj_0\in X_{19}L_{19}$ since $wRr\in X_{19}A_{19,11}$.
Evaluation at $w$ gives (3).

\par
\paragraph{Evaluation of the pairing.}
Use the exact anti-equivalence of Appendix~\ref{app:integral}.
On reduction it is vector-space duality followed by restriction
of scalars along an anti-isomorphism $\sigma$ permuting the vertex
idempotents as shown there. It fixes $10,19$ and interchanges
$20,15$ and $11,17$ and $21,23$.
Only this permutation and bijectivity on radical layers are needed.
No choice of the images of arrows or equality $\sigma^2=1$
is required.

Write $F(x,y)=f(x)(y)$, so
\[
            F(xh,y)=F(x,y\sigma(h)).
\]
By (1) the pairing restricted along $d$ is nonzero. Its
associated map $D_3\to\D D_3$ cannot vanish on the generator
$e$. Since $\sigma(e_{20})=e_{15}$, the resulting functional
is supported on the line $k e\nu c$ at $15$. Consequently
\[
                           F(v,v\nu c)\ne0.                   \tag{4}
\]

The space $e_{10}(J/J^2)e_{23}$ has dimension $1$.
Hence $\sigma^{-1}(\tau)$ is a nonzero scalar multiple
of $\xi$ modulo $J^2$. The identities $t\xi\ne0$ and
$tJ^2 e_{23}=0$ imply that $t\sigma^{-1}(\tau)$ spans the
line $V_{23}$. Choose $s\in k$ such that
\[
         (u+st)\sigma^{-1}(\tau)=0 .
\]
Make this choice in $V$, so it works also if the map to
$X$ kills $V_{23}$. Let $w'$ be the image of $u+st$. Then
$w'\lambda=v$ and $F(w',X_{21}\tau)=0$ by the pairing
identity. Furthermore $\sigma^{-1}(mb_0)$ is a product through
$20$, first from $10$ to $20$ and then to $11$. Every first
factor sends $u+st$ into $V_{20}=k u\lambda$, since
$u\lambda\nu cb_0\ne0$. The map $D_3\to V$ sending $e$ to
$u\lambda$ is well defined by the quotient. Hence all second
factors kill that line, since $D_3$ omits $11$. It follows
that $F(w',X_{17}m b_0)=0$.
Thus (3) implies $F(w',v\nu cb_0)=0$.

Finally $\sigma(\lambda)$ is a nonzero scalar multiple of
$b_0$ modulo $J^2$ since $e_{15}(J/J^2)e_{10}$ has dimension $1$. Since $e\nu c$ lies
in the penultimate radical layer of $D_3$,
$v\nu cJ^2=0$. Hence
\[
             F(v,v\nu c)=F(w',v\nu c\,\sigma(\lambda))=0 ,
\]
contradicting (4). This excludes the last possibility under
$b=0$, proving the theorem. \hfill$\square$

\paragraph{Verification of the path relations.}
In the multiplication table of dimension $422$, take the
arrows as in \indp. Let $I_0$ be the ideal generated by the
idempotents outside $20,19,15,10$ and the radicals of the
four remaining diagonal algebras. Form $I_0$ by taking the
span of the products of the generators on both sides by
basis elements. The quotient $e_{20}A/e_{20}I_0$ has successive
layers $20/19/15/10$ under $\nu,c,b_0$. Since $I_0$ kills
$D_3$ and both modules have dimension $4$, $K=e_{20}I_0$.
In the vertex order used for $V$ the dimensions of $Ke_i$
and of $(\xi A+\lambda K)e_i$ are given in that order by
\[
 \begin{array}{rrrrrrrrrrrr}
 3&2&1&0&2&1&1&1&3&1&1&1\\
 9&5&4&0&8&2&3&3&3&5&5&6 .
 \end{array}
\]
For the second line take the span of $\xi x,\lambda y$ for
basis elements $x$ of $A_{23,i}$ and $y$ of $Ke_i$. Adjoining
$Rrg\nu$ or $Rrj_0\lambda$ at the appropriate vertex does not
increase the rank. For $tJ^2e_{23}$ take a basis
of $e_{10}J^2e_{23}$ from the products of two radical
elements and multiply its six elements by $t$ on the left.
Adjoining $Rrj_0\xi$ at $23$
raises the rank from $6$ to $7$, and adjoining
$\lambda\nu cb_0$ at $10$ raises it from $9$ to $10$.
For the ranks involving $L_i$ use the products of basis
elements of the indicated spaces with $\tau,m b_0$. The ranks
are computed over $\mathbb{F}_7$ and are unchanged by extension
of scalars to $k$.
\par\endgroup

\clearpage\section{\texorpdfstring{The last ten simple modules of block $73$ of $2.\mathbb{B}$}{The last ten simple modules of block 73 of 2.B}}\label{app:end}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\PH\relax\newcommand{\PH}{\operatorname{PHom}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\let\rk\relax\newcommand{\rk}{\operatorname{rank}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\pr\relax\newcommand{\pr}{\operatorname{pr}}
\let\D\relax\newcommand{\D}{\mathbb{D}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\let\HH\relax\newcommand{\HH}{\mathbb{B}}
Starting with the equivalence and the pairs of
Appendix~\ref{app:start}, this appendix determines the remaining simple
modules for block $73$ of $2.\HH$ in characteristic $7$.
On reaching the algebra of dimension
$30$ for $F_4(2){:}2$, use the restricted covers at $B,F$
to obtain two further pairs of simple modules. The algebra
on the last two vertices has dimension $12$.

\paragraph{Notation.} Work first over $k=\overline{\mathbb{F}}_7$.
Use the stable equivalence of Morita type between the
faithful block $73$ and the principal block of $F_4(2){:}2$,
the pairs of simple modules and the mutations in Appendix~\ref{app:start},
and the isomorphism $M\simeq Q$ proved in Appendix~\ref{app:index}.
Appendix~\ref{app:seven} gives a second proof of the last step. Thus $B,C$ still correspond to $13,14$
in the algebra of dimension $422$ with twelve vertices for $F_4(2){:}2$.
In the stable categories take representatives without projective summands.
Let $e$ be the sum of the primitive idempotents at the twelve
corresponding vertices of the basic algebra of block $73$. Use the same letter for its lift
over $\OO=W(k)$. With $\widehat P_{187^0}$ the projective lift of the
cover of $187^0$, write
\[
 \widehat T=e\widehat P_{187^0},\qquad
 T=\overline{\widehat T},\qquad
 M\simeq Q=\overline{\pr_{240}\widehat T}.
\]
Here $\pr_{240}$ is the projection onto the ordinary component $240$.
Take its image lattice before reduction.
The module for $F_4(2){:}2$ corresponding to $M$ is $20/19/15/10$, with the
head first. Use the equality $b=1$ of Appendix~\ref{app:seven}
and the bimodules over $\OO$ of Appendix~\ref{app:integral}.
The geometric equivalence for the block of $F_4(2){:}2$ enters in passing
to the normaliser in Appendix~\ref{app:ascent}.

Use a subscript $g$ for the representative without projective summands
over the algebra for $F_4(2){:}2$. Its modules are written on
the right, with paths in order of traversal. For the faithful block
use left modules over the basic algebra.
\paragraph{The equivalence in dimension $422$.}
Use Appendix~\ref{app:start} through the algebra of dimension $422$,
with the pairs $B:13,\ C:14$ still present. Dimension $579$ occurs before
the final two sequences of mutations there. In particular the two
restricted covers at $j,l$ still correspond to $13,13/14/13$
in dimension $422$. The next step is to determine the six further images
on this algebra before taking its corner of dimension $294$.

In dimension $422$ let $K_g$ be the kernel of the map
$N_g\to T_g$ specified in \S1. It has layers $12/21/(10+14)/17$.
This appendix proves that the images of $E,F,J,O$
are $20/19/15,\ 10,\ K_g,\ \D K_g$, respectively, and determines
the image $X$ of one of $199^0,200^0$ before using
duality for the other. Here $\D$ denotes the duality induced
by that of block $73$. The calculation in \S4 gives $\D K_g$
and $\D X$ from its permutation of the vertices.
Write $\ell(I),r(I)$ for unshifted left and right mutation
at $I$, respectively. With the shifts of the tilting complexes
in Appendix~\ref{app:start}, the induced functors on stable
categories satisfy $\ell(I)=\Omega L(I^c)$ and
$r(I)=\Omega^{-1}R(I^c)$. This is (9) of Appendix~\ref{app:lifting}, with complement
in the current set of vertices.
Between successive rows of the table in \S4 apply the following functors
on the side of $F_4(2){:}2$, in the order indicated,
\[
\begin{gathered}
 \ell(15,19),\\
 \ell(10,15,17,19,22,23),\quad r(12,23),\quad\ell(21),\\
 r(10,15,21,23),\qquad
 \Omega^2,\qquad \Omega^{-2}.
\end{gathered}
\]
At each of the six deletions only restrict modules for the faithful block.
For $B,F$ follow the restrictions of their projective covers
from the steps at which the simple modules are deleted. These
restrictions correspond to the restrictions of the projective
covers at $13,10$, respectively. By Appendix~\ref{app:lifting} the argument
on restriction to corners in Appendix~\ref{app:start} applies also
after a mutation.

\subsection*{1. The modules $H$ and $K$}

Write $S,H,K$ for the modules in the corner of block $73$ corresponding
to $10,\ 20/19/15,\ K_g$, respectively. Thus $H$ now denotes a module of the corner. Write
$(188-187)^0$ for the omitted simple previously denoted by $H$. Set $N=eP_{(188-187)^0}$ over $k$.
By Appendix~\ref{app:integral} the duality on the stable
category for $F_4(2){:}2$ is induced by a duality on the
module category with
permutation
\[
                   (11\ 17)(12\ 22)(15\ 20)(21\ 23).
\]
The permutation fixes $10,13,14,19$. In the calculation of
Appendix~\ref{app:integral} one uses the restricted covers
corresponding to $13,13/14/13$. This permutation suffices
to compute the two duals in \S4.

\textbf{The module $H$.}
The projection $T\to M$ and the surjection $T_g\to M_g$
computed below are nonzero in the stable categories by the argument for
surjections in Appendix~\ref{app:integral}. The latter
surjection is unique up to scalars. Completing the maps to triangles
therefore shows that $R=\ker(T\to M)=\overline{\widehat T\cap231}$
corresponds to $R_g=\ker(T_g\to M_g)$. Neither kernel has a projective
summand, since it would split off the middle term. The head and socle of $T$ are both $E$.
Dualising the projection gives the inclusion of the intersection
with the component $240$, by (4) of Appendix~\ref{app:integral}.
By the calculation following (3) of Appendix~\ref{app:index},
the quotient of the projection on $240$ by the intersection is $E$.
Thus on reduction $\D M\hookrightarrow T\to M$ has kernel and
cokernel $E$, by the coefficient sequence.
Its image is $\radm M$, nonzero since $F$ occurs. For
$U=\D M_g$, the dimensions of $\Hom(U,M_g)$, $\Hom(\Omega U,M_g)$
and $\Hom(P(U),M_g)$ are $1,0,1$ by imposing the path
relations on the images of head generators, where $P(U)$ is
the projective cover. Thus $\Ext^1(\D M,M)=0$. Lifting homomorphisms
by (3) of Appendix~\ref{app:integral} and using the single common ordinary constituent $240$ gives
$\dim\Hom(\D M,M)=1$.

In fact $H$ has no simple submodule or quotient at
$199,200,210,211$. Here $i$ in this list denotes the simple
in the corner of block $73$, and $i^*$ its dual. Write $Z_i$ for
the module over the algebra of dimension $422$ corresponding to $i$ and
\[
 p_i(U)=\dim\PH(U_g,Z_i),
\]
where $\PH$ consists of the maps through projectives.
Use lifts corresponding under Appendix~\ref{app:integral}.
The simple $i$ lifts with a single ordinary constituent, by applying the
idempotent to the ordinary lattice. Let $m_r$ be the
multiplicity of constituent $r$ in the corresponding lift of $Z_i$,
with the numbering from $0$ in that appendix.

Consider the maps on the algebra of
dimension $422$. Compose module maps from right to left. Let $\lambda:N_g\to T_g$ and $\mu:T_g\to N_g$
be nonzero. They are unique up to scalars. Write $W_g=\im\lambda$
and let $W$ correspond to $W_g$ in the corner of block $73$. This $W$ is distinct
from the omitted simple denoted by $W$ in Appendix~\ref{app:start}.
The quotient $T_g\to M_g$ kills $W_g$, and
\[
 \im(\lambda\mu)=H_g,\quad\mu\lambda=0,\quad
 \im(\mu|_{R_g})=K_g,\quad W_g/H_g\simeq\D K_g.
\]
For these calculations take $M_g$ to be the quotient of the
projective at $20$ obtained by killing the vertices outside
$20,19,15,10$ and the radicals of the endomorphism algebras at those four vertices.
Solving for the images of lifts of generators of the heads subject to the path
relations gives spaces of homomorphisms of dimension $1$ in both directions
between $N_g,T_g$ and from $T_g$ to $M_g$. The ranks of
$\lambda,\mu,\lambda\mu,\mu\lambda$ are $8,8,3,0$.
The image of the third map has layers $20/19/15$.
On the kernel $R_g$ of the surjection, the restriction
of $\mu$ has rank $5$ and the restriction of $\lambda\mu$
has rank $0$. Thus $\mu(R_g)=\ker\lambda$ and
$\ker(\mu|_{R_g})=W_g$, since both $R_g,N_g$ have dimension $13$.
Also $\im\mu\simeq\D W_g$ by duality of the restricted covers.
Restricting $\lambda$ to $\im\mu$ gives kernel $K_g$ and
image $H_g$, so dualising gives the last quotient.
The uniserial $H_g$ is self-dual since its three successive
vertices are reversed and the arrows between them are unique.

The lifts of $N_g,T_g$ have characters $12,8+12$ by
Appendix~\ref{app:integral}. The lift of $M_g$ has character
$8$ by its dimension vector. The surjection to $M_g$ lifts,
since the scalar product of the ordinary characters and $\dim\Hom(T_g,M_g)$ both equal $1$.
Its kernel therefore lifts with character $12$. In the corner of block $73$
the lifts of $M,R$ have characters $240,231$, respectively. These lifts agree
with those used for the equivalence, by rigidity. Indeed the first
self-extension dimensions of $M_g,R_g$ are both $0$, by the
projective-cover calculation of Appendix~\ref{app:spinmarks}.
In fact for $U=M_g,R_g$ the dimensions of $\Hom(U,U)$,
$\Hom(\Omega U,U)$ and $\Hom(P(U),U)$, with $P(U)$ the projective
cover, are $(1,0,1)$ and $(1,1,2)$, respectively.
Thus for $N_g,T_g,R_g,M_g$ every map to $Z_i$ which lifts
factors through a projective. This follows by (3) of
Appendix~\ref{app:integral}, since the corresponding ordinary characters in
block $73$ have disjoint supports. Conversely every map which factors
through a projective lifts. Reduction of the lattices of maps therefore gives exactly
these subspaces, with
\[
 p_i(N)=p_i(R)=m_{12},\quad p_i(T)=m_{12}+m_8,\quad p_i(M)=m_8 .
\]

Both $\lambda,\mu$ lift since the ordinary and
modular Hom dimensions agree. Their composites are a scalar on
$\widehat N_g$ and the same scalar times the projector onto
$12$ on $\widehat T_g$. The scalar is divisible by $7$
since $\mu\lambda=0$. It has valuation $1$ since
$\lambda\mu\ne0$ and $7$ times the projector is integral
by Appendix~\ref{app:integral}. Rescale to make it $7$.
The lift of $\lambda$ lands in $\widehat R_g$ by disjoint
supports with $\widehat M_g$. Between $\widehat N_g$ and
$\widehat R_g$ both composites are therefore $7$.

For any map $a:U_g\to V_g$, precomposition on
$\PH(V_g,Z_i)$ has rank $\dim\PH(\im a,Z_i)$, since maps
from the image into a projective extend to $V_g$.
Between the Hom lattices from $\widehat N_g,\widehat R_g$
to the lift of $Z_i$, precomposition gives maps exact in both
directions after reduction. Indeed if one map takes $x$ to
$7y$, then the other takes $y$ to $x$. Hence
\[
 p_i(K)+p_i(W)=m_{12}.
\]
For the two Hom lattices from $\widehat N_g,\widehat T_g$,
the same argument shows that the kernel of precomposition by
$\mu$ on $\PH(N_g,Z_i)$ is contained in the image of
precomposition by $\lambda$. Thus the rank of their composite on $\PH(T_g,Z_i)$ is
$p_i(W)-(m_{12}-p_i(\D W))$. Since $\im(\lambda\mu)=H_g$, it follows that
\[
 p_i(W)+p_i(\D W)=m_{12}+p_i(H).
\]
Here $p_i(\D U)=p_{i^*}(U)$ by duality, since for a symmetric algebra
the dimensions of the spaces of maps through projectives in opposite
directions are equal. See the \hyperref[endm:ph]{trace pairing argument}
in Appendix~\ref{app:endm}. In particular $m_{12}$ is unchanged
on replacing $i$ by $i^*$, since $N_g$ is self-dual.

Apply the inverse stable equivalence to the triangles with middle terms $R_g,W_g$.
Representing the resulting extension classes by exact sequences gives
\[
 0\to W\to R\oplus P(d)\to K\to0,\qquad
 0\to H\to W\oplus P(r)\to\D K\to0,
\]
where $P(d)$ and $P(r)$ are projective, with the indicated
multiplicity vectors. The quantity $q-\dim\PH$ is invariant
by Appendix~\ref{app:start}, since the equivalence preserves stable homomorphisms.
Pair each sequence with $i$, using additivity of $q$. In the corner
of block $73$ every map to a simple module from a module without projective
summands vanishes if it factors through a projective. This gives
\[
 d_i=p_i(R)-p_i(K)-p_i(W)=0,\qquad
 r_i=p_i(W)-p_i(H)-p_{i^*}(K)=0.
\]
Since $\soc R=E$, the injections now exclude $i$ from both
$\soc W$ and $\soc H$. Duality excludes it from the head of $H$.
The composite $M_g\to H_g\to R_g$ is nonzero in the stable
category. The first arrow is the quotient by the socle, and
the second is inclusion via $W_g$. Their composite is nonzero
and $\dim\Hom(M_g,R_g)=\dim\st(M_g,R_g)=1$ by the same calculation.
In the corner of block $73$ every map $H\to R$ has image in $E$,
since the composition factors of $R/E$ are among the four excluded simples.
The sequence for the quotient $M_g\to H_g$ similarly gives
\[
 0\longrightarrow S\xrightarrow{(a,c)} M\oplus P
       \xrightarrow{(u,v)} H\longrightarrow0 .
\]
Since the composite through $H$ is nonzero in the stable category, there is a map $l:H\to E$
with $lu\ne0$, since $u$ spans $\st(M,H)$.
No component of $c$ can reach the head of an
indecomposable summand of $P$, since that summand would split
off $S$. Thus $lua=-lvc=0$. The head of $M$ is $E$,
so $a(S)\subseteq\radm M$. The duality fixes $10$, so $S$ is self-dual. Hence $a^\vee:\D M\to S$
kills $E$. The composite $aa^\vee$ is nonzero in the stable category. Indeed
on the other side it is the quotient from $10/20/19/15$ onto
$10$ followed by inclusion in $20/19/15/10$. Its rank is $1$
and its class is nonzero modulo compositions through the
indecomposable projectives. Hence $aa^\vee$ is a nonzero
multiple of $\D M\to T\to M$ and induces an isomorphism
$\D M/E\to\radm M$. Thus $a:S\to\radm M$ is split surjective
and is an isomorphism by indecomposability. Extend $ca^{-1}$ on
$\radm M$ to $h:M\to P$ by injectivity. The automorphism
$(m,p)\mapsto(m,p-h(m))$ of the middle term changes $(a,c)$ to
$(a,0)$, so $P$ is a summand of $H$. Therefore $P=0$ and $H\simeq E$.

\par
\subsection*{2. The form defined by the inverse of the Cartan matrix and the kernel $K$}

The columns of the ordinary character table on the $7$-singular classes
are orthogonal to the projective characters. On the $27$ ordinary
irreducible characters of the block in \cite{CTblLib} these columns
have rank $3$, so they span the whole orthogonal complement.
The sixteen ordinary irreducible characters of the corner are listed in Appendix~\ref{app:integral}.
The restrictions of the columns to those characters still have rank $3$
and are fixed by duality. The fixed space has dimension $11$ on
these characters and $8$ on projectives, since the twelve simple modules
form four dual pairs and four fixed points. The restricted columns are
orthogonal to all projective characters. Hence they span the orthogonal
complement of the projective characters within the fixed space.
Let $U$ have as columns three independent columns on $7$-singular classes, restricted as above. The columns are real since
they are fixed by duality. Thus the orthogonal projection onto the
span of the projective characters is
$1-U(U^{\mathrm{t}}U)^{-1}U^{\mathrm{t}}$ on this subspace. This projector gives
the form $q$ on reductions because $C=D^{\mathrm{t}}D$ for
the relevant decomposition matrix $D$.

For the corner and the full block, respectively, this gives
\[
995q_{(z,\epsilon_{240},y)}=
\begin{pmatrix}
1475&215&-270\\215&770&190\\-270&190&1520
\end{pmatrix},\qquad
49q_{(w,\epsilon_{185},v)}=
\begin{pmatrix}
345&-6&-190\\-6&46&-46\\-190&-46&242
\end{pmatrix}.
\]
Here $z=\epsilon_{231}-\epsilon_{210}-\epsilon_{211}$ and
$y=\epsilon_{199}+\epsilon_{200}$. For the full block let
\[
 \begin{aligned}
 v&=\epsilon_{196}-\epsilon_{185}-\epsilon_{195}-\epsilon_{188}
                   +\epsilon_{187},\\
 w&=z-2\epsilon_{187}-\epsilon_{201}-\epsilon_{204}
                   +\epsilon_{195}+\epsilon_{188}.
 \end{aligned}
\]
Write $\epsilon_r$ for the unit vector at character $r$. The norms of $20/19/15$
and $10$, computed independently from the $422$ Cartan matrix,
are $1475/995$ and $1815/995$, respectively. Both modules for $F_4(2){:}2$
are bricks. In this corner $E=(z-d_Ay)^0$ by
Appendix~\ref{app:spineta}, where $d_A=[231^0:199^0]$.
Both $E$ and $20/19/15$ have endomorphism algebras of dimension $1$.
The invariance of $q-\dim\End$ therefore gives
\[
 0=540d_A+1520d_A^2 .
\]
Thus $d_A=0$. Moreover $S=(\epsilon_{240}-z)^0$ in the
Grothendieck group. Its norm is $1815/995$ by the matrix,
so $\dim\End S=1$ also.

Now $N$ has layers $O/E/J$ and $f:N\to T$ has kernel $J$
by Appendix~\ref{app:spinpivot} and the multiplicities in
Appendix~\ref{app:spineta}. To choose a representative for the map
into $N$, use the following dimensions for the modules corresponding
to $K,N$ in dimension $422$. Compute homomorphisms between
$\ker\lambda$ and $N_g$ in both directions, and from the second syzygy of
$\ker\lambda$ to $\ker\lambda$. In each case subtract from the dimension
the rank of the map induced by the projective cover of the target. Its image
consists of all maps through projectives. This gives
\[
 \dim\st(K,N)=1,\qquad \st(N,K)=0,\qquad \Ext^2(K,K)=0.
\]
The last equality gives a lift $\widehat K$. Indeed the obstruction
to lifting the action modulo one further power of $7$ is a
cocycle of degree $2$ with coefficients in $\operatorname{End}_k(K)$
in the bar resolution. Its class is in $\Ext^2(K,K)$, so a
correction of the action solves the multiplicative equations.
Take the limit. By (3) of Appendix~\ref{app:integral} and
Nakayama's lemma $\st(\widehat N,\widehat K)=0$.
The formula for the dual lattice in that appendix then gives
$\st(\widehat K,\widehat N)=0$.

Let $t_0:K\to N$ represent a nonzero map in the stable category. Then $ft_0$
factors through a projective. Indeed $\Hom(N,T)$ has dimension $1$
by the calculation for restricted covers in Appendix~\ref{app:spinmarks},
and $\lambda$ spans $\st(N_g,T_g)$ of dimension $1$. Hence
$f$ corresponds to a nonzero multiple of $\lambda$ in the stable category.
The inclusion $K_g\to N_g$ is nonzero in $\st(K_g,N_g)$ by the
same calculation and hence spans it. Lift $ft_0$ to $u:\widehat K\to\widehat T$ through a
projective. Use the opposite maps of Appendix~\ref{app:spinpivot}
with $\widehat g\widehat f=7$ and
$\widehat f\widehat g=7e_{231}$. Since $gf=0$,
$w=\widehat g u/7$ is integral. Its reduction is zero in the stable category
by the vanishing just proved. Thus $t=t_0-\bar w$ represents
the same class, and $ft$ lifts to
\[
                  u-\widehat f w=e_{240}u .
\]
Consequently $\im ft$ lies in the intersection of the reductions
of the sublattices supported on the two individual ordinary components of $\widehat T$. For component $231$ use
$\im f$, and for component $240$ use this lift. This
intersection is $E$. Indeed the two lattices split at all other
vertices. At $E$ the image of their sum on reduction has dimension $1$
by the calculation of the quotient in \S1, and each of them has rank $1$
and is saturated. But $\Hom(K,E)=0$,
since $K_g,H_g$ have no composition factors in common, $E$ is simple
and $K$ has no projective summands. Therefore $ft=0$.

In $0\to K\to N\oplus P\to W\to0$ the socle of $P$ maps
to zero in $W$. Also $[\soc W:J]=0$ by \S1. Hence
$\soc N=J$ is in the image of $\soc K$ under $t$.
Indeed the component $K\to N$ in the sequence agrees with $t$ up
to a nonzero scalar and a map through a projective. Such a map
kills $\soc K$.
As $\im t\subseteq\ker f=J$, this splits $J$ off $K$, giving
$K=J$. Duality gives the other corresponding module.

\paragraph{The full block.}
Now compute the images under the inverse equivalences
in the algebra of dimension
$502$ of Appendix~\ref{app:start}. By
Section~\ref{ap:lifting:back}, just before a deletion the module
corresponding to a simple module of block $73$ that remains has
no simple submodule or quotient at a vertex to be deleted.
To reverse each deletion take the image of the natural map
from induction to coinduction given there for right modules.
Undo the mutations and shifts in reverse order, removing
projective summands at each step. In particular the last inverse functor undoes
the right mutation at all projectives except $2$ and the shift of the
tilting complex by $[1]$ in Appendix~\ref{app:start}.

For $E,J$ start with $H_g,K_g$. For the simple $W_0$ called
$W$ in Appendix~\ref{app:start} start with $24$ at the
corresponding deletion. The sets of vertices to adjoin successively for
the first two are
\[
 \{3,9\},\{24\},\{8\},\{18\},\{7\},\{5,16\},\{4,6,1,2\}.
\]
The lengths just after these
insertions are $48,120,9,14,14,14,14$ for $E$ and
$4,4,8,8,8,8,8$ for $J$. For the algebra of dimension $502$ one obtains
the following values by counting composition factors in the images,
computing their endomorphisms and inverting the Cartan matrix.
\[
 \begin{array}{c|rrr|r}
 &\text{length}&\dim\End&49q&49q\text{ for block }73\\\hline
 E&14&4&550&403\\
 J&8&1&44&44\\
 W_0&20&3&225&127
 \end{array}
\]
The last column uses the invariance of $q-\dim\End$.

Let $X_0=185^0$, $U_0=187^0$, $H_*=(188-187)^0$ and
$U=(201-188+187)^0$. The simple modules $V,V^*$ at $196$
have sum $v^0$. For $\psi=210$ or $211$,
$J=\psi^0-\delta X_0$ by Appendix~\ref{app:start}.
Likewise
\[
 204^0=W_0+195^0+H_*+V+V^*+aX_0 .
\]
The coefficients other than $a$ can also be read off by
pairing the projective characters in that appendix with
$204$. Thus $W_0=(204-196+(1-a)185)^0$. The projector for
the full block gives
\[
 44=44-2\delta+46\delta^2,\qquad
 127=127-102a+46a^2 ,
\]
so $\delta=a=0$ by integrality. With $x=[231^0:X_0]$,
$d=[231^0:V]$, the covers and Appendix~\ref{app:spineta}
give
\[
 231^0=E+J+O+U_0+H_*+U+W_0+xX_0+d(V+V^*).
\]
Thus $E=(w-x\epsilon_{185}-(d-1)v)^0$. Substituting in
$49q(E,E)=403$ gives, for $c=x-(d-1)$,
\[
 58=46c^2+12c+196(d-1)^2+392(d-1).
\]
The first two terms have nonnegative sum for integral $c$,
so $d\le1$. If $d=0$ then $46c^2+12c=254$, impossible
modulo $3$. Hence $d=1$ and $c=x=1$.
\par
\subsection*{3. The simple modules $199^0,200^0$ and their images for $F_4(2){:}2$ in dimension $422$}

\textbf{Multiplicities of ordinary characters.}
Let $A$ be one of $199^0,200^0$, and $X$ the corresponding
module in dimension $422$. Let $m$ give the multiplicities of the ordinary irreducible characters
in the lift of $X$ corresponding to the lift of $A$ with character $199$ or $200$. Use
primes for the other choice. Let $y=m_8$, $c=m_{11}$,
$\rho=m_{12}$. Write $D$ for the decomposition matrix in
Appendix~\ref{app:integral}, $d_i$ for its rows and $C=D^{\mathrm{t}}D$. The entries of $m$
are indexed by the rows $0,\ldots,15$ of $D$ and those of $v$ below
by the twelve vertices.
The first assertion is that
\[
 m=\epsilon_i+Dv,\qquad v\in\mathbb{Z}^{12},\quad i\in\{0,1\},
\]
with different indices for the two choices.

On $A+\D A,J+O$ the matrix of $995q$ is
$\left(\begin{smallmatrix}1520&150\\150&1180\end{smallmatrix}\right)$
by the projection on the fixed subspace in \S2. On the anti-invariant space
spanned by differences of dual ordinary characters the orthogonal complement of the projective
characters is a line. In the basis of differences for the
pairs at $199,210,223,229,238$ its generator can be written
$(a,b,\pm1,\pm1,1)$. Indeed the two pairs of covers at
$223,229$ give the last three entries up to scale by
Appendix~\ref{app:start}. The pairs of covers at $199,210$
then give integral first entries, since the four characters
$199,200,210,211$ restrict to distinct simples on the corner.
As $\dim\End K_g=1$ and $q(K_g,K_g)=693/995$ by direct
calculation of the endomorphisms and $C^{-1}$, it follows that
\[
 693=1180/4+(995/2)(1-b^2/(3+a^2+b^2)).
\]
Thus $(2b-a)(2b+a)=3$, so $|a|=|b|=1$. The same projection
gives
\[
 995q(A,A)=778,\qquad
 \{995q(A,J),995q(\D A,J)\}=\{137,-62\}.
\]
Now $[K_g]=d_9^{\mathrm{t}}$ and $995q(d_i^{\mathrm{t}},d_9^{\mathrm{t}})$ for $i=1,0$
is $137,-62$, respectively. Pairing with $d_9^{\mathrm{t}}$ modulo
$\mathbb{Z}$ distinguishes all classes modulo $C\mathbb{Z}^{12}$,
since $995q(d_9^{\mathrm{t}},d_9^{\mathrm{t}})=693$ is prime to $\det C=995$.
By invariance of $q$ modulo integers
$[X]=d_i^{\mathrm{t}}+Cv$ for the indicated $i$.

For $P=1-DC^{-1}D^{\mathrm{t}}$, both $P\epsilon_i$ and $Pm$ have
squared norm $217/995$. Indeed $995q(d_i^{\mathrm{t}},d_i^{\mathrm{t}})=778$
and $\dim\End X=\|m\|^2$ since $\End X$ is spanned by the identity and
maps through projectives, all of which lift. Apply invariance of
$q-\dim\End$ to $A,X$. Hence $m-\epsilon_i-Dv=P(m-\epsilon_i)$
is integral and has squared norm at most $4\cdot217/995<1$, proving the formula.

\textbf{The grading.}
Take the arrows and the grading of
Appendix~\ref{app:spinodd}, including the stated choice at
$13\to14$. The arrows out of $10,14$ have degree $1$, the
others degree $0$. The projective socles lie in degree $2$.
Consequently the part of a symmetrising form supported in
degree $2$ is still symmetrising, since its kernel contains
no nonzero right ideal.

The argument excluding loops at $J,O$ in Appendix~\ref{app:start}
applies also to $A,\D A$. Indeed a functional supported on
a loop at either vertex would vanish on the radicals of the same eight
endomorphism algebras and could not be a sum of traces of simple modules.
Thus $\Ext^1(X,X)=0$ by stable equivalence. Hence $X$ is
gradable. Indeed in the variety of module structures on the underlying
vector space the tangent space to the orbit under changes of basis
is the full tangent space, since a derivation defines a self-extension.
The stabiliser is open in the endomorphism
space, so the orbit is open. Rescaling the arrows by degree
therefore preserves the isomorphism class, since the scalars
doing so form a subgroup containing an open set. For a scalar
of finite order greater than $\dim X$ and prime to $7$, choose an isomorphism
from $X$ to the module obtained by rescaling the arrows. Its generalised
eigenspaces give a cyclic grading. Choose one eigenvalue in each orbit
under the scalar and number
its translates consecutively. Some residue is absent. Starting
the numbering just after it gives a grading by integers since
the arrows have degrees $0$ and $1$. Two gradings on an
indecomposable module agree up to isomorphism and shift.
Indeed in a pair of mutually inverse maps take the homogeneous
components. The identity is a sum of products of opposite
degrees, one of which is invertible by locality.
To construct a maximal order containing the lifted basic algebra, lift the arrows in their respective corners and use their products
as lifts of paths. Choose a basis of homogeneous paths. The claim is that the lifts
of these paths, each divided by $7^d$ for its degree $d$, form a basis
of a maximal order. For this use the restrictions of the four projective
covers at $185^0,Y_0,W_0,l$, the module
$L=\radm K_g=21/(10+14)/17$ and its dual.
The first four lift by restriction and the equivalence of Appendix~\ref{app:integral}. For $L$
use $\Ext^2(L,L)=0$, obtained by computing stable homomorphisms
from the second syzygy as for $K_g$, and lift as in \S2. The
following table gives the dimensions in degrees $0$ and $1$
in vertex order, writing $\mathrm{a}=10,\mathrm{b}=13$,
and the indices of the ordinary constituents with repetitions.
\[
\begin{array}{c|ccl}
 &0&1&\text{constituents}\\\hline
185^0&\mathrm{b}540\mathrm{a}4122610&011002524046&
    2,3,4,5,6,7,8,9,10,12,12,12\\
Y_0&100111010000&000100011000&8,13,15\\
W_0&311031010210&001000111012&11,12\\
l&000110000000&000100000000&13,14\\
L&100010000100&000000100000&1\\
\D L&110010000000&000000000001&0
\end{array}
\]
For the first five take the images of lifts of generators of the head
under paths of each degree. The sums are direct by the dimensions at
each vertex. The dual of $L$ has layers $11/(10+14)/23$.
Subtract nonnegative combinations of the sixteen
rows of $D$ from the sums of the two columns of dimensions. For
$185^0$ the possible sums of squares of multiplicities are
$23,23,18$. The stable endomorphism algebra has dimension $1$.
For homogeneous bases $b_i,b_i'$ dual with respect to the symmetrising form
in degree $2$, the maps through projectives are spanned by
$x\mapsto\sum_i f(xb_i)b_i'$ with $f$ a $k$-linear endomorphism of the underlying vector space. Indeed every
map to the algebra is obtained by the same formula with
$f$ a linear functional, by taking its composite with the
symmetrising form. These endomorphisms raise degree by at least $1$ since
the paired degrees add to $2$ and $f$ lowers degree by at most $1$.
Counting their possible images on the generators
at $15,17,20,20,22$ bounds the dimension of the endomorphism algebra by
$1+2+5+2\cdot4+4=20$. Hence only the sum $18$ is possible
by reduction of lattice endomorphisms. For the other five
modules the ordinary constituents with multiplicities follow from the composition
factors alone. In each reduction
one can take degrees $0$ and $1$ with degree $1$ absent at
$10,14$. The inverse image of the part in degree $1$ is invariant
under the lifted arrows of degree $0$. It is also invariant under the lifted
arrows of degree $1$ divided by $7$, since at their sources it is $7$
times the lattice and the arrows send the reduction into degree $1$.
Every ordinary irreducible constituent occurs in the table. Projecting these
lattices onto one copy of each simple module in characteristic $0$
embeds the algebra generated by the indicated elements in a product of full matrix
algebras over $\OO$. The determinant of the trace pairing on the product has valuation
$-2\cdot422$, since all matrix trace coefficients have valuation $-2$.
On the original order the pairing is perfect, so the colength of the
order in the product is $422$. Dividing the lifted paths by the indicated powers
of $7$ already accounts for length $238+2\cdot92=422$. Thus the resulting elements
are a basis of the product of matrix algebras.

Lift a homogeneous basis of $X$ in the vertex spaces.
For a lifted path of degree $d$ the block from degree $h$ to
degree $j$ can be made divisible by $7^s$ whenever
$s=h+d-j>0$. Indeed the assertion holds with exponent
$\min(s,1)$ on reducing the action. Suppose it holds with
exponent $\min(s,r)$ for $r\geq1$. For each $s>r$ divide
the indicated blocks by $7^r$ and reduce. They give a
derivation of degree $-s$. To see this, the differences
$h+d-j$ add under multiplication. For sum $s>r$, two positive
differences contribute valuation at least $r+1$, and a negative
difference contributes at least $1$ beside the other valuation at
least $r$. Only the terms with a zero difference remain.
On the algebra side a structure constant in degree $a$ for
a product of degrees $d,e$ has valuation at least $d+e-a$
by the basis of the maximal order and vanishes modulo $7$ if $a\ne d+e$.
For $a<d+e$ the difference for the action of this term is $s-(d+e-a)$,
so its contribution has valuation at least $r+1$. For $a>d+e$ the same
bound follows from vanishing modulo $7$ and the induction hypothesis.
This gives precisely the derivation rule. Each derivation
is inner by rigidity. Taking the degree $-s$ component of an
endomorphism inducing it gives a correction of that degree. This
component commutes with the primitive idempotents at the vertices since
the derivation vanishes on them. Change basis by the identity plus
$7^r$ times lifts of the corresponding homogeneous corrections
to cancel all these blocks modulo $7^{r+1}$. It suffices to take $r$ up to the difference between the greatest
and least degrees of $X$ plus $2$, the maximal path degree.

Multiplying the resulting basis vectors of degree $h$ by
$7^{-h}$ now gives a lattice over the product of matrix algebras.
On reduction filter it by degrees at most $j$. From now on a path of
degree $d$ acts on this filtered module by its lift divided by $7^d$
and reduced. It raises the filtration by at most $d$ and acts on the
associated graded module by the original path on $X$. The
projectors onto the ordinary components raise the filtration by at most $1$ by the
integrality of $7$ times the projectors on the original
lattice, Appendix~\ref{app:integral}. Indeed the matrix
entry of a projector from $h$ to $j$ acquires the factor
$7^{j-h}$. Its action on the associated graded module in
degree $1$ is the part in degree $1$ of the reduction of $7$
times the projector on the original lattice. The same change
of basis shows that a product of paths of total degree $d$
on the filtered module is given by its homogeneous expression
modulo paths of lower degree. Whenever a path has
the same rank on the associated graded module and on the
filtered module it is strict, since the inclusions for the
associated graded spaces of the kernel and image are equalities by dimension.
No bound on the difference between the largest and smallest degrees is needed.

\textbf{The ranks of the paths.}
The pairs of simple modules at $13,14$ exclude $13,14$ from the head
and socle of $X$. The restricted cover $13/14/13$ corresponds to $B/C/B$,
which has no factor $A$. Thus in the stable category all maps
between $13/14/13$ and $X$ vanish in both directions.
Since $X$ is generated and cogenerated away from $13$,
the argument with the cover and injective envelope of
$13/14/13$ in Appendix~\ref{app:index}, before (6), gives
$X_{13}=0$.
By the decomposition matrix $m_{13}=m_{14}=m_{15}=0$, whence
$v_{13}=v_{14}=v_{19}=0$.
Read paths from left to right. Set
\[
 \alpha=(19,14,19),\quad \beta=(19,12,21,14,19),\quad
 F=(12,21,10,17),\quad J_0=(11,10,23,22).
\]
In path expressions products are in order of traversal.
Write
\[
\begin{gathered}
 r=(17,11),\quad w=(19,12),\quad b=(22,19),\quad
 \gamma=(12,21,10,23,22),\\
 h=(19,15),\quad L=(15,10,20),\quad \nu=(20,19),\quad
 d=(17,15),\quad q=(15,10,17),\\
 f=(20,11),\quad g=(11,10,20),\quad c_0=(19,14,17),\quad
 T=rg\nu,\quad Y=\alpha-\beta,\quad Z=4\alpha-\beta .
\end{gathered}
\]
Here $F,T,L,q$ denote paths when applied to the vertex
spaces. For a module $D'$ take the composite from its
projective cover to its injective envelope and evaluate the
matrix of paths on $X$, from envelope to cover coordinates.
Its rank is $\dim\PH(D',X)$, by extension to the envelope.
For the restrictions of projective covers below, and for $I$
of Appendix~\ref{app:spinline}, this dimension is the scalar product of the
ordinary characters as in \S1, since the corresponding ordinary characters in
block $73$ have disjoint supports. Use the representatives of
Appendices~\ref{app:spinmarks} and~\ref{app:index}. The following are the
ordinary constituents and paths up to units, omitting entries involving $13$.
\[
\begin{array}{c|l|c|c}
 &\text{constituents}&\text{path}&\text{rank}\\\hline
 N&12&r&\rho\\
 eP_{U_0}&8,12&L&y+\rho\\
 eP_U&5,10,11,12&(21,10,23)&m_5+m_{10}+c+\rho\\
 eP_{W_0}&11,12&\gamma&c+\rho\\
 eP_{Y_0}&8,13,15&Y&y\\
 eP_{Z_0}&11,13,15&Z&c\\
 I&12,13,15&\text{entry }3\alpha\text{ at }19,19&\rho
\end{array}
\]
Here $Z_0$ is the omitted simple over $209$. For $I$ the rank is
that of the whole map. After omitting $13$ choose bases so
that the map $X_{17}\oplus X_{19}\to X_{11}\oplus X_{19}$ is
\[
       (u,v)\longmapsto(5vc_0r,\ uT+3v\alpha).
\]
For each row the ordinary constituents are determined by the dimensions
at the vertices alone. Indeed there is only one nonnegative integral solution
for the multiplicities in $D$. To compute the paths, map the
generators of the projective cover to lifts of a basis of the head.
Extend the embedding of the socle into the corresponding sum of
projectives by solving for a homomorphism on the whole module.
Taking the images of the generators gives the entries
in the table. In particular $Y,Z,3\alpha$ lift on the
vertex lattice at $19$ through the indicated modules and
are supported there on components $8,11,12$, respectively, since
$X_{13}=0$. Their scalars are divisible by $7$ by
nilpotence. Thus $Y,Z$ act up to units as $7e_8,7e_{11}$
on reduction by their ranks, where $e_i$ is the ordinary
projector. This assertion includes components of multiplicity $0$.

On $\im r$ one has
\[
 \ker(g\nu|_{\im r})=\im(c_0r).
\]
Indeed the spaces of homomorphisms between the representatives of $N,I$
are one-dimensional in both directions, with composite zero on $N_g$ and nonzero
on $I_g$. The lattices of homomorphisms have rank $1$. The same argument
with $7$ times the projector as in \S1 gives composites $7$
and $7e_{12}$ after rescaling. On maps into the lift of $X$
both are multiplication by $7$, since $13,15$ are absent.
Thus the reductions of the precompositions are exact.
Inserting the two maps between the covers and envelopes gives,
up to nonzero scalars, projection of the image of the matrix for $I$
to the $11$ coordinate and the map $x\mapsto(0,xg\nu)$ on $\im r$.
Indeed the composite from the cover of $N_g$ to the envelope of
$I_g$ through $N_g\to I_g$ gives $c_0r$ up to scalar, and the
opposite composite gives $T=rg\nu$ up to scalar. Consequently
$\rk T+\rk(c_0r)=\rho$.

\paragraph{The cycle at $19$.}
Let $\kappa=y+\rho$, $a_0=m_6+m_7$, $b_0=m_2+m_3$.
The equality $m=\epsilon_i+Dv$ gives $\kappa=a_0+b_0+c$.
The three spaces at $15,20,19$ have dimensions
$\kappa+a_0,\kappa+b_0,\kappa+c$. The paths
\[
             L\nu h,\quad\nu hL,\quad hL\nu
\]
have ranks $a_0,b_0,c$. Indeed the first two are, up
to units, the matrices from projective cover to injective envelope for
$\Omega^{-1}T_g$ and $\Omega T_g$ from \S1, respectively. Their ranks are the
dimensions at $15,20$ less $\kappa$, by applying $\Hom$ to
the envelope and cover sequences. Both $\Hom(T_g,X)$ and
$\Hom(X,T_g)$ have dimension $\kappa$, since the corresponding
module $T$ in the corner of block $73$ has head and socle $E$.
Finally $hL\nu=3Z$. Any four successive factors on this
cycle of length $3$ have zero product. Thus the operator on the
direct sum given by the three maps $L,\nu,h$ has fourth
power $0$ and cube of rank $\kappa$ in dimension $4\kappa$.
All its Jordan blocks have length $4$. In particular
\[
 \rk L=\rk h=\rk\nu=\kappa,\quad
 \ker h=\im Z,\; \im\nu=\ker Z,\quad
 \ker L=\im(L\nu h),\; \ker\nu=\im(\nu hL).
\]
For the individual ranks one can take starting vectors at
single vertices, by lifting a homogeneous basis of the
image of the cube for the grading by the three vertices.

Write $\mathcal{T}_i$ for the lattice of the lift
of $X$ at vertex $i$. On component $8$ choose bases at $19,15,10,20$ so that
the first three arrows of that cycle act as the identity.
The last acts by $7$ times a unit by
Appendix~\ref{app:integral}. Write $P$ for the projection
of $\mathcal{T}_{19}$ onto this component. The intersection is $7P$ by the
rank of $Y$. Write $Q_j,J_j$ for the projections and
intersections at the next three vertices, $1\le j\le3$.
Take $Q_0=P,Q_4=7^{-1}P,J_4=P$ and $A_0=0$. Then
\[
 A_j=7Q_j/7P\subseteq B_j=J_j/7P
\]
for $1\le j\le4$ are increasing flags in $P/7P$ by the arrows and the
integrality of $7e_8$. For the uniserial module of length $4$ starting
at step $j$, the matrix from projective cover to injective envelope acts on
component $8$ as the preceding arrow multiplied by $7$ and a unit,
and on no other component. Indeed the lift obtained by projecting
the corresponding projective onto component $8$ has this reduction
by the calculation preceding (4) in Appendix~\ref{app:index}.
Composing the matrix with the
other three arrows gives a nonzero element of the socle of the projective,
on which the symmetrising form takes a unit value. Hence the product in characteristic $0$ has valuation $2$,
$1$ more than the full cycle. Its rank on $X$ is therefore
\[
 \operatorname{length}_{\OO}(7Q_{j-1}/7J_j)
       =y+\dim A_{j-1}-\dim B_j .
\]
For $j=2,3$ the modules are $\D M_g,M_g$ and the ranks
are $y$ by \S1. Hence $A_1=B_2$, $A_2=B_3$, so all six
spaces at steps $1,2,3$ coincide.
\par
Write $s,s'$ for the socle multiplicities at $19$ for $X$
and its dual, respectively.
The first differential in
Appendix~\ref{app:spinodd} gives
$\ker(w,(19,14))=\im Y$. Thus $s=\dim(\im Y\cap\im Z)$.
The first and fourth ranks above are $\rk(Yh),\rk(\nu Y)$
by the same valuation calculation. Their deficiencies from
$y$ are $s$ and $s'$, respectively, since $\ker h=\im Z$ and
$\im\nu=\ker Z$. For the second deficiency use the transposes of
$Y,Z$ on the dual. The required transposition property is proved below.
The equality of the flags then gives $s+s'=y$.

In fact duality preserves $Y,Z$ up to a \emph{common} nonzero scalar
modulo the socle of the corner at $19$. It fixes the restrictions of the covers
at $Y_0,Z_0$, whose projective characters in block $73$
are real-valued by Appendix~\ref{app:start}, so each map from a projective cover to an injective envelope
is taken to itself up to automorphisms of the two ends. In the entry
at $19,19$ this only multiplies by a unit modulo the socle. Indeed the
square of the radical at $19$ and the products through $13$ are in the
socle, by multiplication of paths. Write $t=(19,14,13,14,19)$. In the
same basis the relations are
\[
     Y^2=2t,\qquad YZ=ZY=t\ne0,\qquad Z^2=0 .
\]
If duality multiplies $Y,Z$ modulo the socle by $a,b$, respectively,
applying it to $Y^2=2YZ$ gives $a^2=ab$. Thus $a=b$, proving the
assertion also for $\alpha=(Z-Y)/3$. The socle annihilates $X$
and its dual, so these identities give the asserted transposes.

In fact $\rk\alpha=c$. Let $U$ be the image of
$\mathcal{T}_{19}$ in the direct sum of the reductions of its three projections,
with spaces $P_8,P_{11},P_{12}$. Since $7$ times each
projection lies in $\mathcal{T}_{19}$, multiplication by $7$ induces
isomorphisms from the images of the spaces $P_i$ modulo $U$ onto the images of
$7e_i$ on reduction. Hence $U\cap P_8=U\cap P_{11}=0$,
$\dim(U\cap(P_8\oplus P_{11}))=s$ and
$\dim U-\dim(U\cap P_{12})=y+c-s'$ by the rank
of $(Y,Z)$, computed by transposing. Since $U$ projects onto $P_{12}$, the rank of
$7e_{12}$ is $y+c-s'-s=c$. The rank of $3\alpha=Z-Y$
is at least $c$, since subtraction on the image of $(Y,Z)$ has kernel
of dimension at most $s$. Its lift through $I$ is supported on $12$
on the vertex lattice of $X$, so equality holds. In fact the scalar
of this lift on component $12$ has valuation $1$, even if
$c=0$. Multiply the entry of the lift by the lifted cycle $hL\nu$.
Their common support in the algebra is contained in $\{12\}$, and
the product reduces to $(Z-Y)3Z=-3t$, on which the symmetrising form takes a unit value. The cycle has
valuation $1$ on $12$ and the coefficient of the trace has valuation
$-2$ by Appendix~\ref{app:integral}. Thus after division by $7$ the entry acts on
the filtered module by a nonzero scalar times the projection onto
$12$, with associated map $3\alpha$ in degree $1$.

\paragraph{The ranks of $F$ and $J_0$.}
The matrix calculation is needed because the list of ordinary constituents
alone gives only upper bounds. In order of traversal write
\[
 n=L\nu h,\quad M_0=\nu hL,\quad D_0=qd,\quad E_0=fg,
 \quad H_0=\nu h .
\]
Write $G,V,R$ for the spaces at $15,20,19$.
For the restriction of the projective cover of $185^0$, the matrix
from projective cover to injective envelope evaluated on $X$ is as follows, with
source vertices across the top and the target vertices
down the left.
Before the row operation the first row is
\[
       (2Fd,\ 3D_0+2n,\ 5D_0+n,\ 2H_0D_0,\ 0).
\]
Subtract twice the second row followed by $d$ from the first row.
The resulting matrix is
\[
 \begin{array}{c|ccccc}
    &12&15&15&20&11\\\hline
 15&0&2n&5D_0+n&2H_0D_0&0\\
 17&F&5q&0&0&0\\
 20&0&0&0&3M_0&5g\\
 20&0&0&L&5E_0+M_0&6g\\
 22&0&0&0&0&J_0
 \end{array}
\]
By the scalar product of the ordinary characters its rank is
$m_4+m_5+m_9+m_{10}+a_0+b_0+y+3\rho$.
The path products used below are
\[
 4hq=wF,\quad J_0 b=3g\nu,\quad D_0L=LE_0 .
\]
Products of two of $n,D_0$ at $15$, or of $M_0,E_0$ at
$20$, vanish on $X$ since the diagonal of degree $2$ is the
projective socle.

The claim is that $H_0D_0=0$ on $X$ and every vector in $\im E_0$
is the image under $L$ of a vector killed by $D_0$ and $n$. Use $p=7$
and the sum of the multiplicity spaces for the ordinary constituents $8,12$. Choose bases in which $h,L$ act as the identity, so the projections $P_0,B_0,N_0$
of the three lattices at $19,15,20$ onto this space satisfy
\[
 P_0\subseteq B_0\subseteq N_0,\qquad
 \mathcal{T}_{15}\cap(V_8\oplus V_{12})=P_0,\qquad
 \mathcal{T}_{20}\cap(V_8\oplus V_{12})=B_0 .
\]
Here $V_i$ denotes the multiplicity space for constituent $i$. Indeed
the two maps have full rank on reduction, so their images on the
lattices are saturated. The arrow $\nu$ acts by $p$ times a
unit on each of these two components, by the calculation in
Appendix~\ref{app:integral}. Since $A_3=B_1$,
$p e_8 N_0\subseteq P_0$ by the intersection at $15$.
Subtracting this component from $\nu N_0$ gives
$p e_{12}N_0\subseteq P_0$ as well.

The paths $D_0,E_0$ act on components $7,12$ and $3,12$,
respectively, by scalars divisible by $p$ by nilpotence.
Thus $H_0D_0$ has image in $pP_0$. For $E_0$ its
component on $12$ takes values in $p e_{12}N_0$. The
same vector at $15$ maps to it under $L$ and is killed on
reduction by $D_0,n$ since both take these vectors into
$pP_0$. The component on $3$ separately preserves the
lattice by integrality of $p e_3$. Its reduced image
is in $\ker\nu=\im M_0$ since component $3$ is absent at $19$.
For such values take the vectors given by $H_0$, since
$H_0D_0=H_0n=0$.

Now the first two columns have rank $\rk F+a_0$ since
$\ker n=hR$ and $4hq=wF$. The third adds $\kappa$ by its
$L$ entry and kills $\ker L$. The fourth adds $b_0$, since
$\ker M_0=\im L$ and the other entries on this kernel are
absorbed by the third column. On $\ker J_0$ the last
column gives values of $g$ in $\ker\nu=\im M_0$. Subtract
the fourth column to eliminate the first $20$ component.
The remaining $20$ component is a sum of values of
$E_0,M_0$. The former belong to the image of $\ker D_0\cap\ker n$ under $L$
by the claim. For $M_0$ use $H_0$, since $H_0D_0=H_0 n=0$.
Thus the third column eliminates what remains. The last
column adds exactly $\rk J_0$. Comparing with the known
rank gives
\[
 \rk F=m_9+m_{10}+\rho,\qquad
 \rk J_0=m_4+m_5+\rho ,
\]
since the ordinary constituents common to the vertices of each path
give these upper bounds.

\paragraph{The projection at $19$.}
Write $P_j,E_j,R_j$ for the subspaces of filtration degree at most $j$
at $17,12,19$ in the reduction over the product of matrix algebras.
Here and below $V_i$ denotes the reduction of the multiplicity space.
Use the same letters for paths acting on the filtered
module and for their maps on the associated graded module,
specifying the space when needed. A path of degree $1$
supported on component $i$ alone between two coordinates of multiplicity $1$
acts there by a scalar. In particular $c_0,g\nu$ are
nonzero on component $12$, since their products with $r$ are
nonzero and there is no path of degree $0$ in the corresponding
spaces. The path $r$ is strict and supported on $12$.

Set
\[
 A_j^*=\pr_{12}R_j,\quad B_j^*=R_j\cap V_{12},\quad
 Z_j=\pr_{12}P_j,\quad N_j=P_j\cap V_{12}.
\]
Then $Z_{j-1}+A_{j-1}^*\subseteq N_j$ by the bound on the
filtration degree of the projectors and by $c_0$. Also $Z_{j-1}\subseteq B_j^*$ by $T$.
Exactness of $c_0r,g\nu$ on $\im r$ gives
\[
 Z_j\cap B_j^*=Z_{j-1}+A_{j-1}^*.
\]
Indeed $\im r$ in degree $j$ is isomorphic to
$Z_j/Z_{j-1}$. Its kernel under $g\nu$ and its image
from $c_0r$ are the indicated spaces modulo $Z_{j-1}$.
In particular, for $u=\rk(T\bmod\im\alpha)$ and
$v'=\rk(c_0r|_{\ker\alpha})$,
\[
 u=\sum_j\dim Z_j/(Z_j\cap A_j^*),\qquad
 v'=\sum_j\dim B_j^*/(Z_j\cap B_j^*).
\]
Here $B_j^*\subseteq A_j^*$ and $\alpha$ represents projection onto
$12$ in degree $1$. By the intersection formula, the sum of the two
terms at $j$ is
\[
 \dim(Z_j+A_j^*)-\dim(Z_{j-1}+A_{j-1}^*)-\dim(A_j^*/B_j^*).
\]
The last dimensions sum to $\rk\alpha$. Thus $u+v'=\rho-\rk\alpha$.

Let $\psi=((14,17),(14,23))$ and $k=\dim\ker\psi$.
In $d_2$ of Appendix~\ref{app:spinodd} the two parts
on $12,14$ have ranks $\rk F,\rk\psi$. Their images
intersect in dimension $\rk c_0$ by exactness at $d_1$
and $wF=4c_0$. Indeed the intersection is obtained by applying
the first part to $\im w$, and this part has the same kernel as $F$.
Since $\ker d_1=\im Y$, counting dimensions gives
\[
 \rk c_0=\rho-k,\qquad \rk w=c+\rho-k .
\]
Moreover $(19,14)$ carries $\ker w$ onto $\ker\psi$,
on which $(14,19)$ is injective by absence of a socle
at $14$. Thus $\rk(\alpha|_{\ker w})=k$. In degree $j$
the $12$ component of an element of $\ker w$ lies in $N_j$
since $wF=4c_0$, and its image under $\alpha$ depends
only on this component modulo $B_j^*$. Consequently
\[
 k\le\sum_j\dim N_j/(Z_{j-1}+A_{j-1}^*)
    =\rho-\rk c_0-u=k-u ,
\]
where the middle equality counts $\rk c_0$ by
$\sum_j\dim A_j^*/N_j$. Here $N_j\subseteq A_j^*$
by applying $d$ and strictness of $h$ on components $8,12$.
Indeed $dL=6rg$ is nonzero on component $12$ since the further
product by $\nu$ is nonzero and there is no
path of degree $0$ from $17$ to $19$.
Hence $u=0$. Duality exchanges $T$ and $c_0r$ up to
units, since the spaces of paths between the respective vertices
are one-dimensional, and takes $\alpha$ to its transpose
up to a unit by the relation $Y^2=2YZ$ used above. Thus $v'$ is $u$ for the other module.
Hence $\rho=c$.

By \S1, $p_A(M)=y$. Also $p_A(H)=y$ by the
exact sequence $0\to S\to M\to H\to0$ with $S_g=10$, using invariance of $q-\dim\PH$ and
$\PH(10,X)=0$. Further $p_A(K)=m_9$ by the sole
ordinary constituent of the lift of $K_g$ and the disjoint supports
of the corresponding ordinary characters in block $73$.
The dual of the lift of $X$ is the corresponding lift of the other
module. By the row permutation in Appendix~\ref{app:integral},
$m'_9=m_4$, $m'_1=m_0$ and $y,c,\rho$ are unchanged.
Adding the two equations for $p_i(K)+p_i(W)$ for
$i=A,\D A$ in \S1 and subtracting the one for
$p_i(W)+p_i(\D W)$ gives $m_4+m_9=c-y$.
The formula for $m$ gives
$m_4+m_9=c-y+m_3+m_7$, so $m_3=m_7=0$.

\paragraph{The rank at $17$.}
Set $b_T=\rk T$, $z_T=\rk(FT)$. Then $z_T\le s$.
Indeed each arrow out of $19$ following $FT$ gives a path of
degree at least $2$. Among its possible targets only $12$
has a path of degree $0$ back to $12$, and at $12$ the
diagonal of degree $2$ acts by zero. This uses the homogeneous symmetrising form.

The claim is that $\ker T\subseteq\im F$. By the exactness on
$\im r$ proved above, $\ker T=\ker r+\im c_0$.
For the kernel of right multiplication by $r$ on the
left projective at $17$ the generators are
\[
 u_0F,\quad u_1F,\quad dq,\quad (23,12)F-(23,22,19)c_0 ,
\]
where $u_0,u_1$ are the two arrows $17\to12$. Indeed
multiplying by $r$ gives zero and the left multiples span
the kernel, both dimension vectors being
$(4,0,2,0,3,1,4,0,0,3,0,1)$. The image of multiplication
is the vector space dual of $N_g$ by trace duality. Tensor
this presentation with $X$. It gives $\Hom(X,N_g)^*$
as the quotient of $X_{17}$ by the images of these four
paths. Its dimension is $\rk r$ since $\st(X,N_g)=0$
by $N=O/E/J$. Thus the four images span $\ker r$ on $X$.
Now $c_0=hq$ and $wF=4c_0$. In the filtered module $d$
takes values on $7,12$, hence in the image of $h$ since
$m_7=0$. Strictness of $h$ gives the same inclusion
on the associated graded module, proving the claim.

Thus $b_T+b_T'=c$ by duality and exactness on $\im r$.
Moreover $m_1\le m_9$ since reduction of lattice maps from
$X$ into $\radm K_g$ gives $m_1$ independent maps into
$K_g$, all through projectives since $A\ne J$. Thus
\[
 c-y\le b_T+b_T'-z_T-z_T'=m_1+m_0
 \le m_9+m_4=c-y ,
\]
where $b_T-z_T=\dim X_{17}-\rk F$ by the claim. Hence
$m_1=m_9$, $z_T=s$ for each choice.

\textbf{Ranks in each degree.}
With the filtration at $17,12,19$ as above set
\[
 U=V_9\oplus V_{10},\quad W=V_{11}\oplus V_{12},\quad
 C_j=\pr_U E_j,\quad D_j=E_j\cap U .
\]
Here is the required calculation for the two arrows
$u_0,u_1$ from $17$ to $12$. The products
$(u_i F)(u_j F)$ at $17$ are multiples of the generator $Tc_0$
of the socle, with coefficients $\operatorname{diag}(2,1)$.
The products $(u_iF)dq$ have coefficients $0,5$. On the maximal
order take $49$ times the symmetrising form and reduce modulo $7$.
For the lifts of $u_iF,dq$ divided by $7$ the pairings have
the same entries up to a common unit, since the products have total degree $2$.
The two elements obtained from $u_iF$
have trace $0$ for this form by integrality in degree
$1$. Thus they span the plane of trace $0$ on components
$9,10,12$ by the nonsingular Gram matrix. Each trace
coefficient is nonzero. It follows that the two arrows
have independent values on any two components and that
$F$ is nonzero on each. The product with $dq$ uses only
component $12$, so $u_0$ vanishes there.

Let $\Phi:17\to12$ be the entry of the matrix from projective cover
to injective envelope for $K_g$. It is $u_0Fu_0$ up to a scalar by multiplication
on the projective at $17$. Its degree is $1$. In the reduction
of the maximal order the paths from $17$ to $12$ span a space of dimension $3$
with the two arrows in degree $0$. Subtract their linear
combination to obtain a representative supported on component
$9$ alone without changing the map of degree $1$ on $X$.
This map has rank $m_9$, so the representative is strict.
On $X$ the composite $F\Phi$ lies in the projective socle
at $12$ and acts by zero. Since $\dim X_{17}-\rk F=m_1=m_9$,
$\ker\Phi=\im F$.

By strictness $E_{j+1}\cap V_9=\pr_9 P_j$. The bound on the filtration
degree of the projectors and $u_0 P_j\subseteq D_j$ give $\pr_9 C_j=\pr_9 D_j$.
In fact $D_j=u_0P_j$. To see this use (13) in Appendix~\ref{app:index},
obtained by restriction of the sequence at $B_7$. It gives
$0\to eB_8\to eP_U\oplus eP_{W_0}\to N\to0$.
Neither $A$ nor $\D A$ occurs in the head of $N$ or of $eB_8$.
Indeed $N=O/E/J$, and the projective cover of $B_8=B_8(b)$
has no deleted summand and no summand at $A,\D A$ by the
head multiplicities in Appendix~\ref{app:spinodd}.
Hence neither restricted cover maps nontrivially to these simples.
By duality $\st(X,(eP_{W_0})_g)=0$. Right multiplication by $\gamma$
on the left projective at $12$ has kernel generated by
$u_0$. Indeed $u_0\gamma=0$ and both the kernel and
the span of the left multiples have dimension vector
$(2,0,2,0,2,0,2,0,0,2,0,1)$. As for $r$, tensoring gives
$\ker\gamma=\im u_0$ on $X$. On the filtered module $\gamma$ is
strict of rank $2c$ on components $11,12$, with kernel
$D_j$ in $E_j$. Lifting the equality on successive quotients by
descending the filtration proves the assertion.

The bound on the filtration degree of the projectors gives $C_{j-1}\cap V_{10}\subseteq
D_j\cap V_{10}$. Conversely suppose $u_0 p$ is supported on component
$10$, with $p\in P_j$. Then $\pr_9p=0$ and its class lies
in $\ker\Phi=\im F$. Since $F$ vanishes on component $1$, it follows that
$\pr_1p$ lies in $\pr_1P_{j-1}$, hence in $P_j$ as a vector supported on component $1$.
Subtract it. The remaining vector is supported on $10,12$,
so belongs to the image of $F$ on components $9,10,12$ of the filtered module.
By strictness there is a vector in $E_{j-1}$ mapping to it, with zero component
on $9$. Thus $u_0p\in C_{j-1}\cap V_{10}$. Telescoping gives
$\sum_j\dim(C_j/D_j)=m_{10}$.

Recall $w=(19,12)$ and $k=\dim\ker\psi$. Both $w$ and
$\gamma b$ are nonzero after division on components $11,12$.
For $12$ the products of degree $2$ $T w F$ and
$rJ_0 b c_0$ at $17$ have coefficients $4,3$, respectively,
relative to the generator $Tc_0$ of the socle. For $11$, multiplication gives
$w\gamma b=\beta=4\alpha-Z$. The same equality holds on the filtered
module. Indeed a difference of lower degree at $19$
is a scalar multiple of the identity and all these paths vanish
on $8$. Likewise on the filtered module $\alpha$ and $Z$ have zero components
at $11$ and $8$, respectively. To see this for $\alpha$, use the lift
of $3\alpha$ through $I$ above. After division by $7$ the two lifts of $3\alpha$
differ on reduction by a scalar multiple of the identity, zero on $8$.
For $c>0$ the action of $Z$ on the filtered module is nonzero on $11$ by its rank $c$.
This proves the assertion on $11$ whenever that component occurs.

Every vector in $E_j$ supported on $11$ or $12$ alone
belongs to $wR_j$. Indeed applying $\gamma b$ gives a
scalar multiple of the vector at $19$ in $R_{j+1}$.
Its class modulo $R_j$ is killed by $w$ and by $\alpha$,
since $\alpha$ preserves that component on the filtered module. By $d_2d_1=0$
its image at $14$ is killed by $\psi$ and by $(14,19)$,
so vanishes. Hence the class belongs to $\im Y$ by exactness.
As $Y$ is induced in degree $1$ by projection onto $8$
up to a unit, the vector differs from a vector supported on $8$ by an
element of $R_j$. Applying $w$ proves the assertion.
Consequently
\[
 E_j\cap V_{12}=\pr_{12}(R_j\cap(V_8\oplus V_{12})),
 \qquad E_j\cap W\subseteq wR_{j+1},
\]
where the second inclusion uses the bound on the filtration degree
of each projector. The loss of rank of $w$ on passing to
the associated graded module is $c+\rho-\rk w=k$.
In degree $j+1$ it is $\dim(E_j\cap W)/wR_j$ by the
second inclusion. Consider the following two sums.
\[
 k=\sum_j\dim (E_j\cap W)/wR_j,\qquad
 \mu=\sum_j\dim(\pr_W E_j)/wR_j .
\]
Subtracting gives $\mu-k=\sum_j\dim(C_j/D_j)=m_{10}$.
Count dimensions at $19$ and the ranks of $\alpha-\beta$
by target degree and $\gamma$ by source degree, giving
Laurent polynomials $x_{19},Y(t),G(t)$ respectively.
By strictness, $\dim\pr_W E_j$ is the sum of the
coefficients of $G(t)$ through degree $j$. Similarly
$\dim wR_j$ is the corresponding sum for $x_{19}-Y(t)$. Indeed
on the filtered module the kernel of $w$ at $19$ is $V_8$. The projection
onto $8$ has rank $y$ also in degree $1$, so it is strict and
$R_j\cap V_8=\pr_8R_{j-1}$.
Summing these differences gives the derivative at $1$
of $x_{19}-Y(t)-G(t)$ for $\mu$. Under duality the
polynomials become $\bar x_{19},t\bar Y,t^{-1}\bar G$
up to a common shift, with bars reversing degrees.
Indeed $Y,\gamma$ are the matrices from projective cover to injective envelope
for the self-dual restrictions of the covers at $186,204$ with
entries involving $13$ omitted. Duality therefore
transposes them up to changes of bases of the projectives.
After omitting $13$, the remaining changes at each end are at a single
vertex and therefore are scalars modulo the radical of the endomorphism
ring. This radical is concentrated in strictly positive degrees. Only the
scalars contribute to the terms of degree $1$.

For the grading used here set $\epsilon(i)=1$ for
$i=10,14$ and $0$ otherwise. Under an anti-isomorphism
taking the primitive idempotents to the indicated ones,
a path $i\to j$ of degree $d$
has image in degrees at least $d+\epsilon(j)-\epsilon(i)$.
Indeed the reversed image of each arrow has degree at least
the indicator of its old target. Taking terms of least allowed
degree gives an anti-isomorphism, by doing the same with the
inverse. Fix the idempotents in this way by inner
conjugation. It gives degree $-h-\epsilon(i)$ on the dual of the
space of degree $h$ at $i$. The resulting dual is isomorphic
to the actual one. Multiply each term by an indeterminate
raised to the excess over its lower bound. At each nonzero
value this only rescales the two gradings and the spaces at the vertices.
At $0$ there is still an anti-isomorphism and hence a rigid module.
Its orbit is open, so it is isomorphic to a module at a nonzero value in this family.
The shift contributes $0$ since the difference vanishes at $1$.
Thus $\mu+\mu'=G(1)-Y(1)=2c-y$. The expression $m=\epsilon_i+Dv$ gives
\[
 2m_{11}-y-m_{10}-m_5=1-m_{13}+m_{15}+m_{11}-m_{12}
                       -m_1+m_9-m_0+m_4 .
\]
Since $m_{13}=m_{15}=0$, $\rho=c$, $m_1=m_9$ and $m_0=m_4$,
this gives $k+k'=2c-y-m_{10}-m_5=1$.

\par
\textbf{The dimension of the kernel.}
The projective at $13$ has layers
$13/14/(13+19)/14/13$. The copy of $13/14/13$ in its
radical has quotient $14/19$ there, since the radical
has simple head. As $X_{13}=0$, this gives
\[
 \dim\Ext^1(13,X)=\dim\Hom(14/19,X)=k .
\]
In fact a vector in the common kernel of $(14,17)$ and $(14,23)$ comes from
$\ker(19,12)$ via $19\to14$. Its image at $19$ is in
$\im(\alpha-\beta)\cap\im(4\alpha-\beta)$, hence in the socle.
The absence of socle $14$ gives $k\le s$.
To see that one of the socles at $19$ vanishes, delete $B,C$
in block $73$ and $13,14$ for $F_4(2){:}2$, writing $f$ for
restriction. By the argument on restriction to corners in Appendix~\ref{app:start},
$V=fP_B$ corresponds to $fP_{13}$, which is simple at $19$ by the
layers just given. In this corner the products through $10$ at $19$
span a space of dimension $3$, the whole radical of the endomorphism
algebra there. Hence there is no loop at $19$ and $\Ext^1(V,V)=0$. Of the constituents
$221,226,241$ of $P_B$ only $241$ survives. Indeed $221,226$
both occur in $P_l$, which restricts on the twelve vertices to
$B/C/B$, and $241$ occurs in $P_E$. Thus the self-dual $V$ lifts
on $241$ with multiplicity $1$. Since its endomorphisms lift,
$\dim\End(V)=1$.
If both $X$ and $X'$ had a quotient
$19$, then the quotients would persist upon restriction and give nonzero
maps in the stable category since the restricted modules have no projective summands.
This would give injections of $A$ and $\D A$ into $V$.
Dualising the latter and composing with the former gives a
nonzero endomorphism of $V$ with proper simple image, impossible.
Thus one of $X,X'$ has no quotient at $19$, so by duality
the other has no simple submodule at $19$. Since $k\le s$, $k+k'=1$ and $s+s'=y$,
$y>0$ and exactly one choice has $k=1,\ s=y$.

\enlargethispage{4pt}
For this choice $\dim B_1=s=y$, so $A_1=B_1$ is full.
Thus $Q_1=7^{-1}P$ under the isomorphism on component $8$
given by $h$. Hence the cokernel of $h: X_{19}\to X_{15}$
maps onto $7^{-1}P/P$, of dimension $y$. Since $\rk h=\kappa$,
the cokernel has dimension $m_6+m_7$, and since $\rho=c$,
$m_2+m_3+m_6+m_7=y$. This gives $m_6=y,\ m_2=0$.

\textbf{An idempotent preserving the filtration.}
At $19$ only components $8,11,12$ occur. The maps of degree $1$
induced by their projections on the associated graded module are,
up to nonzero scalars, $\alpha-\beta,4\alpha-\beta,\alpha$ respectively. Their ranks are
$y,c,c$, so the projections are strict. The intersection of
the first two images has dimension $s=y$. Thus the first is
contained in the second, which equals the third by the linear
relation and equality of ranks. Set $P_i^l=\pr_i R_l$.
Strictness gives $R_l\cap V_i=P_i^{l-1}$. Sending a vector supported on one component
to its class in $R_{l+1}/R_l$ gives injections
\[
  \iota_i:P_i^l/P_i^{l-1}\to C^l,
\]
where $C^l$ is the image for $i=12$. The maps for $11,12$ are
onto. Hence a triple $u_i\in P_i^l$ belongs to $R_l$ exactly
when $\sum_i\iota_i(\bar u_i)=0$.

Since $k=1$, take $e\in E_j\cap W$ outside $wR_j$.
Set $n=j+1$. The path $(12,21,10,23,22,19)$ takes $e$
to a vector on $11,12$ in $R_n$. Its component on $12$
is nonzero modulo $P_{12}^j$, since otherwise subtracting an
element of $wR_j$ from $e$ leaves a vector supported on $11$,
already in $wR_j$. By the bound on the projectors each
component of $e$ lies in $E_n$, and the identity
proved above in the calculation of the ranks in each degree gives
\[
 E_n\cap V_{12}=\pr_{12}(R_n\cap(V_8\oplus V_{12})).
\]
Thus a vector in $R_n$ on $8,12$ has the same component on
$12$. By the description of $R_n$ the three chosen lines have
the same nonzero image in $C^n$. Take one functional there
nonzero on this line. Pull it back by the three injections
and extend to the multiplicity spaces. Project onto each
chosen vector, dividing by the value of the functional on that vector.
The three projections preserve the relation $\sum_i\iota_i(\bar u_i)=0$
at $n$, kill the earlier levels and have image in $R_{n+1}$.

Use the same projections at all vertices, taking zero on
the remaining components for now. Set $\nu=(20,19)$,
$\ell=(15,10,20)$ and $h=(19,15)$. Their ranks $y+c$ give
strictness. On the filtered module $\nu$ is injective
because $m_2=m_3=0$, so the projections preserve the levels at
$20$. Lift the chosen vector on $8,12$ first to $20$ and
then by $\ell$ to a vector at $15$ in level $j$.
Write $G_j$ for that level. The coefficient on the selected
line after applying $\ell$ vanishes on
$hR_j=G_j\cap(V_8\oplus V_{12})$, since both coordinates
are already in $P_i^j$. It therefore defines a functional on
$\pr_6G_j$, with value $1$ on the component of the lift. This
functional vanishes on $\pr_6G_{j-1}$ since $\ell\nu$ takes
$G_{j-1}$ into $R_j$. Extend it to $V_6$ and use it to project
onto the chosen component on $6$. This gives the required projection
on $G_j$. All three components of the lift occur separately in
$G_n$ since each projector raises the filtration by at most $1$. At $22,23$ use the paths $(22,19)$ and
$(23,22,19)$, respectively. These take level $n$ into $R_n\cap W$.
The projected image lies on the chosen line by the relation $\sum_i\iota_i(\bar u_i)=0$.
The vectors on that line occur by applying the corresponding
initial part of $\gamma$ to $e$. The earlier levels map into
$R_j$, and the two chosen lines occur
separately one level later. At $12,21$ apply the same argument at level
$j$ using $(12,21,10,23,22,19)$ and $(21,10,23,22,19)$. At $17,11$
only component $12$ contributes to the chosen projection. Its chosen line occurs at level $n$ by applying
$(12,21,10,17)$ and then $(17,11)$ to $e$. The paths $(17,15)$ and
$(11,10,20,19)$ send level $j$ into the part of $G_j$ or $R_n$ on
component $12$ alone, which the projection kills, since $m_7=m_3=0$.

At $14$ the incoming arrows from $11,19,21$ have degree
$0$. Their images span the space at $14$ on the associated
graded module since $X$ has no quotient at $14$ and $X_{13}=0$.
Thus they generate each filtration space by induction,
and the projections commute with these arrows since they
act on the multiplicity spaces.
At $10$ one coordinate each on $8,11$ and two on $12$ are
selected. The arrows to $20,23$ detect $8,11$, respectively.
On $12$ they are independent, since the image from $21$ is
killed at $20$ and survives at $23$, whereas that from $15$
survives at $20$. Indeed $(21,10,20)$ and $(15,10,23)$ are zero
by multiplication. This holds also after division, since neither
space has a path of degree $0$. Nonvanishing follows from $\gamma$
and $\ell$ on $12$. Thus the two maps give an isomorphism
on the four selected coordinates. Both have degree $1$.
At level $j$ each projected value lies on one line at level
$n$ at its target, and at level $j-1$ both values vanish.
Thus the projection kills level $j-1$ and has rank at most $2$
on level $j$.
The images of the two chosen vectors from $15,21$
attain this bound since they are independent on $8,11$.
Projecting their images separately onto $8,11,12$ gives
all four coordinates one level later.

This constructs an idempotent on the filtered module
which preserves its filtration. It commutes with the action of the
product of matrix algebras since it acts only on multiplicity spaces. The induced
idempotent on $X$ is nonzero, since an endomorphism strictly
lowering a finite filtration is nilpotent. It is the identity
by indecomposability. Comparing dimensions gives
$m_6=m_8=m_{11}=m_{12}=1$ and all other multiplicities $0$.

\par
\subsection*{4. The first twenty pairs of simple modules}

At $c=y=1$ the pair of maps from $10$ to $20,23$
is injective on both
modules. Indeed the two paths through $10$ from $15,21$
to $20,23$, respectively, have rank $2$, and both crossed
paths vanish. The dimension at $10$ is $4$. Thus the
module $S$ corresponding to $10$ has no quotient
at $199,200$ by vanishing of the corresponding spaces of stable homomorphisms.
The modules $K_g$ and $\D K_g$ corresponding
to $J$ and $O$ have socles $17$ and $22$, respectively.
Hence neither $J$ nor $O$ is a quotient of $S$.
By the covers of Appendix~\ref{app:start} and the class
of $S$ in \S2, only $F$ remains possible in the head,
with multiplicity $1$. It occurs also in the socle by self-duality.
It splits off, hence $S=F$.

Solving $m=\epsilon_i+Dv$ for $i=0,1$ with the decomposition
matrix of Appendix~\ref{app:integral} gives $i=1,\ v=e_{12}+e_{15}-e_{17}$
over the integers. The pairing with $d_9^{\mathrm{t}}$ modulo integers above
excludes $i=0$, and $D$ has full column rank. Henceforth denote the chosen simple
by $A$ and its dual by $\D A$. This specifies the order of
the two simples over $199,200$ without choosing one of two
conjugate ordinary characters by its table number. The paths
\[
 (17,11),\ (15,10,20),\ (21,10,23),\ \gamma,\ T,\ F,\ J_0
\]
have respective ranks $1,2,2,2,1,1,1$. In particular $g=(11,10,20)$
and $(21,10,17)$ are nonzero, since they are subpaths of $T,F$.
These ranks determine the module up to
isomorphism. Indeed the ranks allow a choice of bases so that $r$
acts as the identity between the lines at $17,11$ and the paths
$(12,21)$, $(21,10,23)$ and $(23,22)$ act as the identity
between the respective planes. Write $U$ for this common plane. Continue to write $b,w$ for the maps
from $U$ to $19$ and back, and $F$ for the map from
$U$ to $17$. Write $v$ for the second arrow $17\to12$.
Multiplying paths in these bases gives
\[
\begin{gathered}
 u_0=(17,21)=(23,11)=0,\qquad J_0=6v,\qquad
 (22,21)=3Fv,\\
 (22,11)_1=(22,11)_2=3F,\qquad (23,12)=2Fv=bw,\\
 dL=6g,\quad Lf=6q,\quad J_0b=3g\nu,\quad
 bh=5Fd,\quad f g\nu=3\nu\alpha,\quad wb=\beta .
\end{gathered}
\]
For example $(17,21)(21,10,23,22)=u_0\gamma=0$,
and $v(12,21,10,23)=6r(11,10,23)+5(17,21,10,23)$.
The composites of arrows through $14$ are as follows, with
the initial vertices on the left and the final vertices across the top.
\[
 \begin{array}{c|ccc}
 &17&23&19\\\hline
 21&F&4\,1_U&b\\
 11&0&J_0&0\\
 19&hq&0&\alpha
 \end{array}
\]
The arrows from $21,11$ have independent images by the
columns at $19,23$ once $b$ is injective and $J_0\ne0$.
They then give all three dimensions at $14$, and the
arrow from $19$ is determined since there is no socle at $14$.

Take a basis vector $p$ at $17$. Let $e_1=pv$ and
choose $e_2$ with $e_2 F=3p$. Let
$t=e_2 b$, $t'=thL\nu$. Then $th=pd$ and $t'=6pg\nu\ne0$,
while $e_1 b=3t'$. $t'h=0$ by the cycle relations,
so $e_1F=0$ by $bh=5Fd$. Thus $e_1,e_2$ are a basis
and $b$ is injective. On the line and plane at $11,12$,
these choices also determine $g$ once the basis at $20$
has been specified.

At $19$ the maps $Y,Z$ are independent. Otherwise
their transposes would have the same image, contrary
to $s'=0$. Their images agree since $s=1$, and this is
$\ker h=kt'$. Thus $\alpha$ is nonzero on $\im\nu=\ker Z$,
and the same holds for $\beta$. Now $t'$ spans $\im(FT)$, which
lies in the socle. Hence $t'w=0$. Also $tw=6e_1$ by $bw=2Fv$.
Since $\rk w=1$ and $\beta=wb$ is nonzero on $\im\nu$, it follows that
$(\im\nu)w=ke_1$. By surjectivity of $L$ choose $g_0$ at
$15$ with $a=g_0L\nu$ satisfying $aw=e_1$. The bases
\[
       (t,a,t'),\qquad(g_0,th,ah),\qquad(g_0L,thL)
\]
at $19,15,20$ determine the three maps around the cycle. Indeed $t$
is outside $\im\nu$ as $thL\nu\ne0$, and $ah$ spans
$\ker L$ by the strings of length $4$. These bases determine
$\beta=wb$, $\alpha=(Z+\beta)/4$, then $f$ by $fg\nu=3\nu\alpha$
and $q$ by $Lf=6q$. At $10$ use the two outgoing maps to
$20,23$ as coordinates. The arrows from $21,15,11$ are
specified by their composites with these maps, and the map
to $17$ by $F,q$, since the images from $21,15$ span.
This accounts for all arrows and proves uniqueness.

For these matrices take the kernel of the projective cover
and repeat on that kernel. The second kernel has head $21$,
middle layer $10+14$ and socle $17$, with each factor once.
Thus $\Omega^2 X\simeq21/(10+14)/17$.
The kernel of a nonzero map $N_g\to T_g$ is $K_g$. In each case the module is the
largest quotient of its projective cover on which the idempotents at the omitted
vertices and the radicals of the endomorphism rings
at the remaining vertices act as zero. The respective heads and
sets of remaining vertices are
\[
 (21,\{21,10,14,17\}),\qquad (12,\{12,21,10,14,17\}).
\]
Indeed quotient by the two-sided ideal generated by the indicated
idempotents and radicals. The dimensions of the two
quotients are $4,5$ by path multiplication. Write $A_{422}$ for the algebra
of dimension $422$. For a set $I$ of vertices let $J(I)$ be the
two-sided ideal generated by the $e_i$ for $i\notin I$ and the
$\radm(e_i A_{422} e_i)$ for $i\in I$. The anti-isomorphism realising
the duality in Appendix~\ref{app:integral} takes $J(I)$ to
$J(\sigma I)$, where $\sigma$ is the permutation in \S1.
Thus the largest quotient of the projective at $i$ on which
$J(I)$ acts as zero becomes the largest submodule of the injective
envelope at $\sigma(i)$ on which $J(\sigma I)$ acts as zero.
By symmetry
take in the projectives at $22,23$ the submodules of
vectors annihilated by the respective ideals
\[
  J(\{11,10,14,23,22\}),\qquad J(\{11,10,14,23\}).
\]
Their layers are $11/(10+14)/23/22$ and $11/(10+14)/23$.
The first is $\D K_g$. The second is $\D(\Omega^2 X)$, so its
second syzygy is $\D X$, since duality takes projective
covers to injective envelopes and $X$ has no projective summand.
For the successive mutations apply the approximations by
projective modules of Appendix~\ref{app:start} to these modules
and take the indicated corners. Immediately before each deletion,
the image of each simple module of block $73$ to be deleted has dimension $1$
and is supported at the vertex listed beside it in the table. The dimensions after
the mutations, before any further deletion, are $395$,
then $154,125,125$, then $55$, with determinants $480$,
then $610,610,610$, then $136$.
\begin{center}
\begin{tabular}{lrr}
\toprule
Pairs in order of deletion&dimension after deletion&determinant\\
\midrule
$B:13,\ C:14$&294&480\\
$E:20$&355&610\\
$J:22,\ O:11$&61&136\\
$\D A:19$&42&95\\
$A:12$&38&66\\
$F:10$&30&45\\
\bottomrule
\end{tabular}
\end{center}
The functors listed before \S1 include $\Omega^2$ before the fifth
deletion and $\Omega^{-2}$ before the sixth. In the order $15,17,21,23$
the Cartan matrix on the four remaining vertices is
\[
\begin{pmatrix}
4&2&2&1\\2&3&1&0\\2&1&4&2\\1&0&2&3
\end{pmatrix}.
\]
The restrictions at $B,F$ are $15/21/23$ and $21/15/17$.
The space of module homomorphisms from the first to the second
is zero, since no nonzero quotient of the first is a submodule of the second.

\par
\subsection*{5. The simultaneous mutations}

Consider the restrictions of the covers at $B,F$ to the corner
on the four remaining simple modules of block $73$.
Let $D$ be the head of $C_2$ in Appendix~\ref{app:spinmid}
and $G$ the simple over $229,230$ whose cover shares
the constituent $\rho$ over $238,239$ with $P_D$.
Set $d=\D D,\ g=\D G$. Thus
\[
 P_D=\eta+\rho+241+245,\quad P_G=\zeta+\rho+245,\quad
 P_B=221+226+241,\quad P_F=240+245 ,
\]
where $\eta\in\{223,224\}$, $\rho\in\{238,239\}$ and
$\zeta\in\{229,230\}$. No numerical choice between a pair
of conjugate characters is needed. Let $L_i$ be the restriction
of $P_i$ to $D,d,G,g$.

\textbf{Valuations of the entries of homomorphisms.}
At a common ordinary constituent write $m_{ij}$ for the least
valuation of the corresponding entry of a map $P_i\to P_j$
between the projective lattices. Set $\Delta(i,j)=m_{ij}+m_{ji}$.
The projective characters used here are multiplicity-free, and the
coefficients of the matrix traces have valuation $-2$ by the
ordinary character table. By Lemma~\ref{lem:orderpair}, for distinct
projectives $\Delta(i,j)>0$ and the projection modulo the
intersection with an axis has length $2-\Delta(i,j)$.
Thus a unique common constituent gives $\Delta(i,j)=2$.
For two common constituents these lengths agree.

Recall the two calculations involving $D$.
Every map $P_D\to P_E$ factors through the map
$P_D\to C_2\subset P_E$, since $C_1$ has ordinary constituents $231,240$
by Appendix~\ref{app:spinmid}.
The lattice of homomorphisms is cyclic over the endomorphism ring of $P_D$.
It cannot split into its two axes, since in that case the radical
would kill the reduction of dimension $2$. Thus $\Delta(D,E)=1$.
Likewise $\Delta(D,G)=1$. Indeed $C_3$ has ordinary constituents $\eta,\rho$,
head and socle $D$ and one occurrence of $G$. Generation
and cogeneration at $D$ give a composite taking a generator
through the coordinate at $G$ nontrivially to the socle.
Its lifted diagonal
entry vanishes on $\eta$. If it were divisible by $49$ on
$\rho$, then the same action on $C_3$ would come from a diagonal
element supported on $\rho$ alone, by trace duality. Such an
element reduces into the socle of the endomorphism ring since multiplication
by the radical gives a multiple of $7$ in the order. It
therefore maps the head into the socle in $P_D$ and annihilates the
proper quotient $C_3$ of $P_D$, a contradiction. The product on
$\rho$ thus has valuation $1$, forcing $\Delta(D,G)=1$.

Also $\Delta(E,U_0)=1$ by the calculation of the rank at
$231$ in Appendix~\ref{app:spinpivot}. The restriction of
$P_{U_0}$ has simple head $E$. All maps from $P_F$ to $P_{U_0}$ lift
through this cover on the corner, and dually for the reverse
maps. Evaluation at the remaining vertices gives isomorphisms from these spaces to the spaces of homomorphisms between the original projectives. At $240$ this gives
$2=\Delta(F,U_0)=\Delta(F,E)+\Delta(E,U_0)$.
Thus $\Delta(F,E)=1$ at $245$ as well.

Postcomposition with $P_D\to C_2\subset P_E$ maps
$\Hom(P_d,P_D)$ onto $\Hom(P_d,P_E)$ since $C_1$ omits $d$.
The maps here and below are integral. The two covers
$P_D\to C_2$ and $P_E\to C_1$ are taken on lattices.
The two lattices of homomorphisms have rank $2$ on the same axes $241,245$,
so the diagonal map is an isomorphism preserving the lengths
above. By duality $\Delta(d,E)=\Delta(D,E)=1$.
Thus $\Delta(d,D)=1$ and
$m_{dD}+m_{DE}=m_{dE}$ on both axes. At $245$ choose bases
with $m_{iF}=0$. Then all minima are nonnegative by composition.
Since $m_{FD}=m_{Fd}=2$ and $m_{FE}=1$,
$m_{ED},m_{Ed}\ge1$, whence $m_{DE}=m_{dE}=0$.
Thus $m_{dD}=0$ and $m_{Dd}=1$. On $L_F$ the action
from $i$ to $j$ is nonzero precisely when $m_{ji}=0$,
since precomposition acts on the one-dimensional coordinates
of maps into $P_F$, all of minimum valuation $0$. This
gives $D\to d$.

For the direction on $L_B$ check directly the
filtration on the component at $241$.
As $C_1$ omits $B$ as well, the same factorisation and its
dual give
\[
 m_{BD}+m_{DE}=m_{BE},\qquad m_{Ed}+m_{dB}=m_{EB}.
\]
The pairs $B,D$ and $B,E$ have only one common constituent each.
Consequently
\[
 m_{Dd}+m_{dB}-m_{DB}
   =1-m_{dD}-m_{Ed}-m_{DE}=1-\Delta(d,E)=0.
\]
Thus precomposition on $L_B$ acts nontrivially from $d$ to
$D$, and $L_B=d/D$.

By the preceding calculation for $F_4(2){:}2$, $\st(L_B,L_F)=0$.
Every map factoring through a projective lifts and the two restrictions
have no common ordinary constituent, so $\Hom(L_B,L_F)=0$.
Hence $L_F$ has no socle $d$. The radical acts trivially
on the diagonal at each one-dimensional coordinate. An
action from $d$ to $D$ was excluded above. At $245$,
$m_{dG}\le m_{dD}+m_{DG}\le1$ and $m_{Gd}\ge1$.
Indeed $d,G$ have only one common constituent, so the two minima
sum to $2$. Thus $d$ cannot reach $G$. This leaves only
$d\to g$ on $L_F$, and self-duality gives
$G\to D$. All four coordinates have dimension $1$, so
$L_F=G/D/d/g$. In fact a submodule containing any one
coordinate must contain all those following it.
Since paths are written in the order in which they are traversed, the least valuations
for paths from $i$ to $j$ are $m_{ji}$.

\textbf{Ratios of the coefficients of the matrix traces.}
Let $I$ be the support of one of the four projective
characters. By Lemma~\ref{lem:orderpair}, on the diagonal with this support
the coordinates agree modulo $7$ and there is one further congruence
from the symmetrising form modulo $49$. These give a sublattice
of colength $|I|$ in $\OO^I$.
Each further axis $\rho,241,\rho^*$ is shared by just two vertices.
The basis on it at one end relative to the other
can be chosen independently for each of the three axes.
By \cite{CTblLib} the residues of $49\chi(1)/|2.\HH|$ relative to $245$
on $241,238,239,229,230,223,224$ are $6,4,4,2,2,3,3$.
In particular $(6,4)$ occurs among the $25$ possible choices below.

Here is one integral description with paths written from left to right. Write the vertices
as $G,D,d,g$, the common axis as $0$ and the three further
shared axes as $1,2,3$, in order between consecutive vertices.
On $0$ the matrix of minima in traversal order is
\[
 \begin{pmatrix}0&0&0&0\\1&0&0&0\\2&1&0&0\\2&2&1&0\end{pmatrix}.
\]
Indeed the forward composites are nonzero on $L_F$, and
the preceding calculation gives the sums $\Delta(i,j)$.
Each vertex has one further axis belonging to that vertex alone. Normalise the coefficients
of the matrix traces by dividing by the coefficient on axis $0$. For
$c_1=c_3=y,\ c_2=x$ modulo $7$, use any integral unit
representatives. With $e_h$ the coordinate vectors, a diagonal
basis is the identity on the support, $49e_0$, and the vectors
$7(e_h-c_he_0)$ for its shared axes $h\ne0$. Indeed every
element can be reduced to zero on the axis belonging to this vertex alone by subtracting
a multiple of the identity. Its remaining coordinates are divisible
by $7$ and the trace gives exactly one further linear condition.
For a consecutive pair take the quotients of the two projections
by the intersections with the coordinate axes. They are
one-dimensional, and the lattice induces an isomorphism
between them.
Scale the additional axis at one end so the minima and
residues agree in the forward direction. Then the forward
basis can be chosen to be
$e_0+e_h,7e_h$, and the reverse basis is
$7(e_0-c_h^{-1}e_h),49e_h$ by duality. These changes of
basis are independent for the three additional axes. For
the remaining pairs the two bases are $e_0$ and
$49e_0$. The normalised coefficients on the four axes belonging to just one vertex are therefore
$-1-y,-1-x-y,-1-x-y,-1-y$ modulo $7$. Requiring all ratios
to be units gives $6\cdot5-5=25$ ordered choices for $(x,y)$.
Here $x,y$ range over the nonzero residues, with $y\ne-1$
and $x+y\ne-1$.

Compute the multiplication table by multiplying the
coordinates and expanding in these integral bases before
reducing. Use the right ideals generated by $7e_0$ from
$D$ to $d$ and $49e_0$ from $g$ to $G$ for $L_B,L_F$,
respectively. Indeed in the first case multiplication by
the reverse generator gives $49e_0$ at $D$, and the
second reverse basis element acts by zero. These are the
actions on $L_B$ up to choice of bases, since only the
leading coefficient on the additional axis acts there.
In the second case products with the three forward
generators give $49e_0$ at the successive targets. They
survive since elements of the opposite space supported on the
common coordinate alone have minimum valuation $2$. Thus the actions
are precisely those on $L_F$, obtained by taking the
coefficient on the common axis modulo $7$.

For block $73$ number the simple modules $d,g,D,G$ by $15,17,21,23$, respectively.
Apply $r(23)$ only to the algebra for block $73$, then $r(15,21)$ on both
sides. The approximations by projective modules give the following
results for the $25$ choices. After the first
mutation the layers are $15/21/23$ and $21/15/17$, with
the Cartan matrix of \S4. After the second, the layers
on both sides are $23$ and $17$, respectively, with
Cartan matrix
\[
 \begin{pmatrix}4&1&2&2\\1&3&2&0\\2&2&4&1\\2&0&1&3\end{pmatrix}.
\]
Restricting to $i=15,j=21$ gives Cartan matrix
$\left(\begin{smallmatrix}4&2\\2&4\end{smallmatrix}\right)$.
The new restrictions at $23,17$ have layers $i/j/i,j/i/j$
on each side.

\par
Thus on the four vertices the two pairs of \emph{modules} already
correspond under the restricted equivalence, namely
\[
 \begin{array}{c|cc}
 &\text{block }73&F_4(2){:}2\\ \midrule
 L_B&d/D&15/21/23\\
 L_F&G/D/d/g&21/15/17 .
 \end{array}
\]
Numbering the vertices $d,g,D,G=15,17,21,23$ on the left
assumes no correspondence of simples. If $\Psi$ denotes
the current stable equivalence and $U_{\mathrm{s}},U_{\mathrm{g}}$
denote the indicated changes on the two sides, then the new equivalence
is $U_{\mathrm{g}}\Psi U_{\mathrm{s}}^{-1}$. Thus the calculations of the
images of these modules show that the simples at $23,17$ correspond
in both directions under this equivalence. Restricting to the corner
as in Appendix~\ref{app:start}, now for the projectives at $23,17$
after the mutations, gives the two modules of length $3$
in the stated order. Their correspondence gives the dimensions of
the spaces of stable homomorphisms used below.

\subsection*{6. The common shift}

For $F_4(2){:}2$ the algebra is $R=C\otimes k[x]/(x^2)$, where $C$
is the path algebra of the oriented cycle of length $2$ modulo the ideal
generated by paths of length $3$.
Write $y$ for the sum of the two arrows. For the
presentation, take one element in each of the two
off-diagonal spaces with both alternating triple products
zero. Choose a loop at each vertex with sum $x$ such that
$x^2=0$, $xy=yx$. In the multiplication table
of \S5 the dimensions are as follows.
\[
 \dim\langle e_r,e_r x,e_r y^2,e_r xy^2\rangle=4,\qquad
 \dim\langle e_r y,e_r xy\rangle=2 \qquad (r=i,j).
\]
One can obtain the elements by enumerating the lines in
$e_iRe_j$ and $e_jRe_i$ over $\mathbb{F}_7$, then the
lines in the radicals of $e_iRe_i$ and $e_jRe_j$ and the six possible
relative scalars of the loops. On the restrictions at
$23,17$ one obtains $x=y^2$ and $x=-y^2$ respectively
for a choice of these bases. It suffices that $x$ acts by
$c_r y^2$ for a scalar $c_r$. Indeed the layers force the
two arrows to act successively from the head, and $x$ must
take the head generator into the socle by nilpotence.
Thus the two restrictions $N_r$ are $e_r C$ over $C$.
Let $S_s$ be the simple $R$-module at $s$. Write $X_s$ for the
module without projective summands representing the image in the
stable category of the simple module at $s$ in the corner of block $73$.
In that corner the two restrictions have
length $3$ and the projective covers of the simples have length $6$. Consequently
$\dim\st_R(N_r,X_s)=\dim\st_R(X_r,X_s)=\delta_{rs}$.
Indeed a nonzero map to a simple module factoring through a projective
would split off its projective cover. The argument requires no
isomorphism of this corner of block $73$ with $R$.

For $X=X_s$ and $d$ the action of $x$, let
$A=\End_C X,\ P=\PH_C(X,X)$. The order of $[X]$ in the
stable Grothendieck group is $6$, since the columns of
the inverse of the Cartan matrix on the two remaining vertices
for block $73$ are $(2,-1)^{\mathrm{t}}/6$ and $(-1,2)^{\mathrm{t}}/6$.
A projective restriction to $C$ would give order at most
$2$ since twice each column of the Cartan matrix of $C$
is a column of the Cartan matrix of $R$.
For $B(b)=db+bd,\ D(b)=db-bd$ the maps through projective
$R$-modules are exactly $B(P)$. More generally, between
two modules $U,V$ on which $x$ acts as $d_U,d_V$ these maps are
\[
        d_V b+b d_U,\qquad b\in\PH_C(U,V).
\]
Indeed use $Q\oplus Q$ with action $(a,b)\mapsto(0,a)$,
for $Q$ projective over $C$. Taking sums with $Q=C$
gives all finite sums of copies of $R$. The maps into and out of them have the
forms $u\mapsto(f d_Uu,fu)$ and
$(a,b)\mapsto ga+d_V gb$ with $f,g$ arbitrary $C$-maps.
The nilpotent $d$ is zero in $\st_R(X,X)\simeq k$,
so $d=B(g)$, $g\in P$. The map $h=1-2g$ anticommutes
with $d$. For sufficiently large $n$ the decomposition
$X=\ker h^n\oplus\im h^n$ is therefore a decomposition of
$R$-modules. Since $X$ is indecomposable and nilpotence of $h$
would make $g$ invertible in the proper ideal $P$, the map $h$ is invertible.
Left multiplication by $h$ shows that $B,D$ have equal ranks
$u$ on $A$ and $v$ on $P$. With $a=\dim A,\ p=\dim P$,
\[
  a-u-v=1,\quad 2u\le a-1,\quad 2v\le p,\quad a-p\ge1.
\]
Indeed $DB=BD=0$, and $\ker D/B(P)=\st_R(X,X)\simeq k$.
The bound $2u\le a-1$ uses
$1\in\ker D\setminus B(A)$ since $d\in P$. Adding the last three inequalities and
using $u+v=a-1$ forces equality throughout. In particular
$a-p=1$ and
$\ker B\cap P=D(A),\ \ker D\cap P=B(A)$ by inclusion
and equality of dimensions $p-v=u$.

Both recursions follow from these identities. First solve
$D(a_l)=a_{l-1}d$ from $a_0=1$. The right side is in
$\ker B\cap P$ since $d a_{l-1}d=0$ by the preceding
equation and $d^2=0$. Thus $a(t)=\sum_{l\ge0}a_lt^l$ solves
$da(t)=(1+t)a(t)d$ over $k[[t]]$ and has invertible constant term.
In a basis of the solution space over $k(t)$ the determinant is a
polynomial in the coordinates. It is nonzero since it takes a nonzero
value after extension to $k((t))$. As $k(t)$ is infinite there is
an invertible solution over $k(t)$. Specialise $1+t$ to a unit of
order larger than $\dim X$, avoiding finitely many values.
For a chosen value $q$ the generalised eigenspaces are
$C$-submodules, and $d$ sends the space at $\lambda$
into that at $q^{-1}\lambda$. Each orbit misses some
eigenvalue. Numbering consecutively after that gap gives
an integer grading with $d$ of degree $1$.

\par
Let $z=y^2$ acting on $X$. It is central, square zero and lies
in $P$ since $A/P=k$. Next solve
\[
 d b_l-(-1)^l b_l d=-z b_{l-1},\qquad b_0=1,
 \qquad \deg b_l=-l.
\]
Multiplying the preceding equation by $z$ gives the required
kernel condition with the opposite sign, using $z^2=0$
and $D(1)=0$ at the first step. The right hand side lies
in $P$, and taking the homogeneous component of degree
$-l$ of a solution still solves the equation. The grading is bounded,
so only finitely many $b_l$ are nonzero. Since $b_0=1$ and
the other terms lower the degree, every specialisation of this
polynomial is invertible. Thus
$(d+t z)b(t)=b(-t)d$, proving equal ranks for $d\pm c_r z$
and $d$ on each vertex, even when $d+c_r z$ has nonzero square.
Evaluating at the generator of $N_r$ gives
$\st_R(N_r,X)=\ker(d-c_r z)/\im(d+c_r z)$ on that vertex.
Indeed every $C$-map from $N_r$ factors through a
projective $C$-module. Thus $\delta_{rs}=\dim Xe_r-2\rk(d|_{Xe_r})$,
the dimension of the homology at $r$. The total homology
is therefore $S_s$, in a single degree.

Since $a-p=1$, exactly one indecomposable summand among
all terms of the bounded complex is nonprojective. Indeed
the projections onto such summands are independent modulo
$P$. The complex is minimal. Otherwise an invertible
component of a differential would split off the complex
$Q\xrightarrow{1}Q$ on a projective $C$-module $Q$, giving a
projective summand over $R$.
If there is more than one term, the two ends must be the degree
with nonzero homology and the degree containing the nonprojective summand.
Otherwise a split monomorphism or epimorphism gives a contractible direct
summand, using self-injectivity of $C$.
For homology at the right, replacing the left inclusion by its
cokernel shortens the complex and the original module is a syzygy
of the shorter one in the stable category. Indeed the
surjection from a direct sum of complexes of the form
$Q\xrightarrow{1}Q$ has the stated kernel, up to alternating signs.
To see this explicitly, suppose the terms are $X^0,\ldots,X^n$,
the unique nonprojective indecomposable summand lies in $X^0$, and the homology is at
$n>0$. For $1\le i\le n$ take $X^i\xrightarrow{1}X^i$
in degrees $i,i+1$. Their direct sum maps onto the shortened
complex by projection $X^1\to X^1/dX^0$ in degree $1$ and
$(a_i,b_{i-1})\mapsto a_i+d b_{i-1}$ in degrees $2$ through $n$.
Its kernel has terms $dX^0,X^1,\ldots,X^n$, with the last $n$
terms written in the $b$-coordinates. The first differential
is the inclusion, and the others are $-d$.
Thus forgetting the grading gives back $X$ after alternating
changes of sign. The middle module is $R$-projective because
each $X^i$ for $i>0$ is $C$-projective.

The same kernel computation can be repeated on the shorter
complex. Its first term need not be indecomposable and no
minimality is needed for this step. All later terms are
projective and the sequence is exact before the last term.
With one term left the module is its homology. Reversing
paths in $C$ and fixing $x$ gives the dual argument with
cosyzygies for homology at the left. Hence
$X_s\simeq\Omega^{n_s}S_s$, taking representatives without
projective summands. Take a minimal projective resolution over $C$ of the simple module at $i$. Tensor it with
the resolution of $k$ over the dual numbers by successive
multiplications by $x$. This is minimal by the radical
entries. In degree $l>0$ the summand from degrees $(1,l-1)$
covers the opposite vertex, so $\Ext^l_R(S_i,S_j)$ and
$\Ext^l_R(S_j,S_i)$ are nonzero, using also the resolution starting at $j$.
Since $\st_R(X_i,X_j)=\st_R(X_j,X_i)=0$, this forces $n_i=n_j$.

\subsection*{7. Projective summands at successive deletions}
In the restriction formula below write modules on the left.
This is the right module convention of Appendix~\ref{app:lifting}
applied to the opposite algebras. The correspondence sends $a v$
to $v a^{\mathrm{op}}$ and is covariant, so the cohomological
shifts are unchanged. To obtain the lift in the singularity category
of bimodules one can apply that appendix throughout, using its
diagram~(6) for each change of projectives on either side.

Let $F,G$ be the tensor functors for the stable equivalence of
Morita type, after splitting off all summands projective as bimodules.
Let $e,f$ be the sums of the idempotents for the remaining vertices.
By
\cite[Lemma~3.1(1),(5),(6), p.~71]{ar14127301}, the functors are biadjoint and send
simple modules to indecomposable modules. Since the algebras have no
semisimple summand, corresponding simples in the stable categories
therefore correspond as modules in both directions. Here the
semisimple quotients are separable since the field is splitting,
and all idempotents are Nakayama-stable by symmetry. To check the
assertion about semisimple summands, at the successive
stages of \S4 the least diagonal entries of the Cartan matrices
are $3,4,4,4,3,2,2,2,2,2,2,3$, including the intervening
mutations and counting the algebra only once when the functor is
a shift. Thus for $F_4(2){:}2$ every
diagonal Cartan entry is at least $2$ at each step. Before the
mutation on four vertices the diagonal entries for block $73$
are those at the corresponding vertices of the original algebra,
again all at least $2$.
Mutations preserve the absence of semisimple blocks here, also
seen directly in the final matrices.

\par
Let $N$ be the normalised $B$-$A$-bimodule for $F$. Apply
Proposition~\ref{ap:lifting:prop:cuts} and the calculation of
projective summands following it to the opposite algebras.
For a module $V$ without projective summands, $FV$ has none
at any deleted vertex. The image of the projective cover of a
deleted simple contains the corresponding cover once and no
other projective with deleted head. All remaining projectives
restrict to projectives. Also $eV$ has no projective summand
by Lemma~\ref{ap:lifting:lem:proj}. The tensor identity gives
\[
 fF(V)\simeq fNe\otimes_{eAe}eV.
\]
This is the functor inducing the
stable equivalence in \cite[Lemma~3.4, pp.~75--76]{ar14127301},
as seen by using $\operatorname{add}(Ne)=\operatorname{add}(Bf)$
in its proof. These
observations give the correspondence after restriction both for
the modules already considered and for the projective covers of
the simple modules just paired. In particular they apply to the
last two covers used above.

After composing with the shift $[n_i]$ the equivalence takes simple
modules to simple modules, so \cite[Proposition~3.3, p.~74]{ar14127301}
gives a Morita equivalence. Undo the shifts and mutations on both sides of the corner.
The deleted simples correspond in both directions, and the preceding argument has
just described the induced equivalence of the corners. Hence
\cite[Theorem~1.2, p.~62]{ar14127301} lifts the equivalence at the preceding step.
Repeat the argument, including the additional mutation for
block $73$. For the extension of a tilting complex from a corner
see \cite[proofs of Proposition~4.5 and Theorem~1.2, pp.~86--89]{ar14127301}.
To obtain a standard lift
representing the original bimodule in the singularity
category, use Appendix~\ref{app:lifting}. In particular
the cones in (6) there are perfect as bimodules before
and after restriction. Thus one can compose the two-sided
tilting complexes with the Morita bimodule using
the isomorphisms in (6) modulo perfect bimodules at each step.
There is no need to lift the two stable equivalences through the Thompson group
separately to derived equivalences.

\par
This lifts the stable equivalence $\mathcal{F} Y$
between block $73$ of $2.\HH$ and the principal block
of $F_4(2){:}2$.
Appendix~\ref{app:ascent} gives the equivalence with the Brauer
correspondent and proves compatibility with the Brauer map for
extensions of index prime to $7$.
\par\endgroup

\clearpage\section{\texorpdfstring{Passage to the full normaliser at $p=7$}{Passage to the full normaliser at p=7}}\label{app:ascent}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Br\relax\newcommand{\Br}{\operatorname{Br}}
\let\Out\relax\newcommand{\Out}{\operatorname{Out}}
\let\GL\relax\newcommand{\GL}{\operatorname{GL}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Syl\relax\newcommand{\Syl}{\operatorname{Syl}}
\let\BB\relax\newcommand{\BB}{\mathbb{B}}
\newtheorem*{Appascentresult}{Theorem}
Let $k$ be an algebraically closed field of characteristic $7$. Write
\[
 S=2.\BB,\qquad Z=\Zent(S)=\langle z\rangle,\qquad
 P\in\Syl_7(S),\qquad R=\Norm_S(P).
\]
In the numbering of CTblLib~\cite{CTblLib}, the ordinary character of $S$ numbered
$185$ belongs to block $73$. Let $b$ denote this block and $b^*$
its Brauer correspondent in $R$. Set $H=F_4(2){:}2$,
$D\in\Syl_7(H)$ and $N=\Norm_H(D)$. For the construction of the derived
equivalence take $k_0=\overline{\mathbb{F}}_7$. Let $f$ be the sum of
the twelve remaining primitive idempotents on the side of $S$
in Appendix~\ref{app:start}, before omitting the pairs at $13,14$.
Under the resulting stable equivalence with the algebra of
dimension $422$ for $H$, let $M$ be the $f k_0 S b f$-module without
projective summands corresponding to the uniserial module $D_3=20/19/15/10$, with the head first. Write $P_{187^0}$ for
the projective lattice covering $187^0$ over $W(k_0)$, and
lift $f$ to this coefficient ring. Let $Q$ be the reduction of
the image of $fP_{187^0}$ under projection onto the ordinary
isotypic component numbered $240$.

\begin{Appascentresult}
The following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The block $b$ has defect group $P\simeq C_7^2$, and
\[
 \boxed{\qquad b^*=\Br_P(b)=\frac{1-z}{2},\qquad
                  kRb^*\simeq M_2(kN).\qquad}
\]
\item There is a standard derived
equivalence between $kSb$ and $kRb^*$.
\item Let $T$ be a finite group with
$S\trianglelefteq T$ and $7\nmid|T:S|$. Then there is a standard
$T/S$-graded derived equivalence between $kTb$ and $k\Norm_T(P)b^*$
compatible with the Brauer map.
\end{enumerate}
\end{Appascentresult}

The assertion about $T$ is condition~\eqref{eq:brauercompat}. The group
$S$ is quasisimple, its centre is cyclic of order $2$, the central
character of $b$ is faithful and $P$ is noncentral.
For (ii) use the lift of $\mathcal{F} Y$ in
Appendix~\ref{app:end}. For (iii) extend the resulting
equivalence with the normaliser block.

\paragraph{Projection onto the isotypic component numbered $240$.}
In the notation at the beginning of Appendix~\ref{app:end},
$fP_{187^0}$ is $\widehat T$ and $Q$ is the reduction of
$\operatorname{pr}_{240}\widehat T$. The idempotent $f$ commutes
with the projection. The four restricted modules and the stable
equivalence on lattices are those of Appendix~\ref{app:index}.
Hence the theorem of Appendix~\ref{app:seven} gives $M\simeq Q$
and shows that the length denoted by $b$ in (5) of
Appendix~\ref{app:index} is $1$.
\par
\paragraph{The centraliser of $P$.}
Use bars for projection from $S$ to $\BB$.
By \cite[Proposition~5.1, Table~2 and proof of Lemma~5.2]{AW04} the following hold
\[
 \bar P=C_7^2,\qquad \Cent_{\BB}(\bar P)=\bar P\times V,\quad
 V=C_2^2,\qquad \Norm_{\BB}(\bar P)=(V\times U){.}2,
 \quad U=\bar P{:}(3\times 2\mathfrak{A}_4).
\]
Here $2\mathfrak{A}_4\simeq{\mathrm{SL}}_2(3)$.
The subdirect product construction of An and Wilson~\cite[\S3, Table~1 and p.~124]{AW04}
gives the exact sequence
\[
  1\longrightarrow V\times U\longrightarrow \Norm_{\BB}(\bar P)
      \longrightarrow C_2\longrightarrow 1.
\]
Although Table~2 and the proof of Lemma~5.2 in~\cite{AW04} use a colon,
this extension does not split. Indeed, consider the action on $\bar P$. The quotient of the normaliser
by $V\bar P$ acts faithfully on $\bar P$ and normalises the quaternion group of
order $8$ in the image of $U$.
For generators $i,j$ of this quaternion group in $\mathrm{GL}_2(7)$ one has
$i^2=j^2=-1$ and $ij=-ji$. Indeed the central involution must
be $-1$, since otherwise its two eigenlines would be invariant
and the group would be abelian. The centraliser consists of scalars since
$1,i,j,ij$ form a basis of the matrix algebra, as they have distinct
pairs of eigenvalues for conjugation by $i,j$. The inner automorphisms
together with conjugation by $1+i,1+j$ induce all automorphisms
of the quaternion group, since the last two induce distinct
transpositions on the three subgroups of order $4$ and the kernel
of this permutation action is inner. These two matrices have
determinant $2$, a square in $\mathbb{F}_7^\times$. Scalar
matrices also have square determinant. Hence every matrix in the
normaliser of the quaternion group has square determinant.
A nonscalar involution would have eigenvalues $1,-1$, and
$-1$ is a nonsquare in $\mathbb{F}_7$. The only involution
is therefore $-1$, which already belongs to the quaternion group.
An involution outside $V\times U$ would map to an involution
outside the image of $U$, a contradiction. The argument below uses
the description by a fibre product in
Appendix~\ref{app:inclusion}.

Since the inverse image of $\bar P$ is $P\times Z$, its unique
Sylow $7$-subgroup is $P$. Thus $\bar R=\Norm_{\BB}(\bar P)$.
The conjugation actions on $P$ and $\bar P$ agree, so
$\Cent_S(P)=P\times K$ for $K$ the inverse image of $V$.
In particular $K$ is normal in $R$, and
$|R|=2\cdot4\cdot49\cdot144=56448$.

To determine $K$, let $b_2$ be the block of $\BB$ containing
the second ordinary character. The coefficient of $x$ in $b_2$
is the reduction modulo $7$ of
$\sum_{\chi\in b_2}\chi(1)\chi(x^{-1})/|\BB|$.
The ordinary character table gives the following values. The orders
of the lifts follow from the fusion of classes under $2.\BB\to\BB$.
\[
\begin{array}{c|rrrrr}
 x&1&2A&2B&2C&2D\\\midrule
 |\Cent_{\BB}(x)|\bmod49&0&0&21&0&21\\
 {[x]b_2}\bmod7&2&5&2&2&5\\
 \text{orders above }x&1,2&2&2&4&2
\end{array}
\]
Each involution of $V$ centralises $\bar P$, so its class
is $2A$ or $2C$. The image of $b_2$ under the Brauer map is a sum of distinct
primitive idempotents of $kV$, since $k\bar P$ is local.
The coefficient of $1$ in each idempotent is $1/4=2$ in $k$.
The Brauer map preserves the coefficient of $1$, which is $2$
in $b_2$. Of the four idempotents exactly one must therefore
occur. Its character is nontrivial
since $b_2$ is nonprincipal and deleting nontrivial $\bar P$-orbits
preserves augmentation. Of the three involutions of $V$, only the
one in the kernel has coefficient $2$. Thus one lies in $2C$
and the other two in $2A$. The two involutions in $2A$ lift to
involutions whose product has order $4$ and square $z$.
They generate $K\simeq D_8$, dihedral of order $8$.

\par
\paragraph{Extending the representation of degree $2$.}
The unique irreducible $kK$-module $V_-$ on which $z$
acts by $-1$ has dimension $2$. All four linear characters
have $z$ in their kernels, leaving $8-4=4$ in the sum of the
squares of the degrees. Extend $V_-$ to $R$ in order to
describe $kRb^*$ as a matrix algebra.

By the calculation of the centralisers in
Appendix~\ref{app:inclusion}, after conjugation of $P$ into the
Thompson subgroup,
\[
       R=(P{:}E)\times_{C_2}D_{16},\qquad
       E=R/\Cent_S(P),\qquad |E|=144 .
\]
Indeed the construction of An and Wilson~\cite[\S3, Table~1,
pp.~123--124]{AW04} gives the two projections as in the proof
of Lemma~\ref{seven:large}. The kernel of the first projection
is $K$, and the second maps $K$ isomorphically onto $D_8\le D_{16}$.
Compose the second projection with either extension of the
faithful simple $kD_8$-module to $D_{16}$ in
Appendix~\ref{app:inclusion}. This gives an extension $\rho$
of $V_-$ to $R$ without requiring a splitting of the extension
of index $2$ above.

\par
\paragraph{The block algebra of $R$.}
Set $e=(1-z)/2$. This is the primitive central idempotent
of $kK$ for $V_-$. The isomorphism in
the proof of Lemma~\ref{seven:large} gives
\[
 kRe\xrightarrow{\ \sim\ }\End_k(V_-)\otimes_k k[R/K],
 \qquad re\longmapsto \rho(r)\otimes rK.
\]
Here $R/K\simeq P\rtimes E$ by the first projection, and
$E$ acts faithfully on $P$. Thus $e$ is a block of $kR$
by the argument for a faithful action in Appendix~\ref{app:stable}.

The ordinary character table of $S$ gives the following
triples for the $7$-blocks of full defect. The entries are the
block number, the least character number in the block and the sign
of the action of $z$, respectively.
\[
                   (1,1,+),\ (2,2,+),\ (4,7,+),\ (73,185,-).
\]
In particular $P$ is a defect group of $b$, so
$\Br_P(b)\ne0$. Since $be=b$, the image of $b$ under $\Br_P$ lies in
$k\Cent_S(P)e\simeq kP\otimes M_2(k)$, a single block.
Hence $\Br_P(b)=e$, and $b^*=e$ by Brauer correspondence.

By the proof of Lemma~\ref{seven:large}, $D\simeq C_7^2$,
$\Cent_H(D)=D$ and the image of $N/D$ in $\GL(D)$ is
$\Norm_{\GL(D)}(Q_8)$ of order $144$. The group $E$ normalises
$\Osub_2(3\times2\mathfrak{A}_4)$, the characteristic quaternion subgroup
of its subgroup $3\times2\mathfrak{A}_4$ of index $2$.
All copies of $Q_8$ in $\GL_2(7)$ are conjugate. Indeed
the bases $1,i,j,ij$ above have the same multiplication
table for all choices of generators of these quaternion groups, and every
automorphism of the matrix algebra is inner.
Choose an isomorphism $P\to D$ carrying the quaternion subgroup
of $E$ to $Q_8$ under conjugation. Then $E$ maps into
$N/D$, and the orders agree. Since $D$ is a normal Hall
subgroup of $N$, the Schur--Zassenhaus theorem now gives
$R/K\simeq P\rtimes E\simeq N$.

\par
\paragraph{The derived equivalence.}
By Appendix~\ref{app:end}, \S\S1--7, there is a two-sided
tilting complex from $kSb$ to the principal block of $kH$
inducing $\mathcal{F} Y$ on the stable categories. This uses
$M\simeq Q$ before deleting the two vertices $13,14$, as
above. By Appendix~\ref{app:torus}, \S\S5--6,
precomposing the two actions on the two-sided tilting complex
for $F_4(2)$ with conjugation by $t^{-1}$, where $t\in N$ represents
the outer automorphism of $F_4(2)$, preserves its isomorphism class
in the derived category of bimodules. The extension of index
$2$ there gives a derived equivalence between the principal
block of $kH$ and $kN$.
Composition with the Morita equivalence for $M_2(kN)$ gives
a two-sided tilting complex $X$ for $A=kSb$ and $L=kRb^*$.
It suffices to construct the complexes over
$\overline{\mathbb{F}}_7$, since both inverse identities hold
after extension of scalars. Centres commute with scalar
extension and remain local by nilpotence of the extended radical
and the scalar residue field.

\paragraph{Extensions of index prime to $7$.}
By Lyons~\cite[Theorem~1.1 and Table~1, entry $F_2=\mathrm{BM}$]{Lyons},
$\Out(\BB)=1$.
An automorphism of $S$ acting trivially modulo $Z$ differs
from the identity by a homomorphism $S\to Z$, trivial since
$S$ is perfect. Thus $\Out(S)=1$.
Let $T$ satisfy the hypotheses of the theorem and set $J=\Cent_T(S)$.
Then $T=SJ$, $\Norm_T(P)=RJ$ and $S\cap J=R\cap J=Z$.
The inclusion of $J$ in $T$ induces an isomorphism $J/Z\simeq T/S$.
Every degree has a representative $j\in J$. The homogeneous
unit $bj$ centralises $A$, and $\Br_P(bj)=b^*j$ centralises
$L$. The class of $bj$ is a unit of
$\overline{\mathcal{C}}(kTb)$, the quotient of the centraliser of $A$
by its graded Jacobson radical. Thus the support of this quotient is all of $T/S$.
For $rj\in \Norm_T(P)$ with $r\in R$ and $j\in J$, the simultaneous
action on $A,L$ is conjugation by $r$ on both sides. The complex
$X$ is therefore invariant, by left and right multiplication
by the corresponding units. Since $b$ is $T$-invariant and the
quotient by the support is trivial, Lemma~\ref{ta:inner}
gives the graded equivalence compatible with the Brauer map.
This proves~\eqref{eq:brauercompat}.\hfill$\square$
\par\endgroup

\clearpage\section{\texorpdfstring{The first eighteen projectives at $p=11$}{The first eighteen projectives at p=11}}\label{app:low}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\FF\relax\newcommand{\FF}{\mathbb{F}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\Sym\relax\newcommand{\Sym}{\operatorname{Sym}}
\let\tr\relax\newcommand{\tr}{\operatorname{tr}}
\let\rk\relax\newcommand{\rk}{\operatorname{rank}}
\let\G\relax\newcommand{\G}{\mathbb{M}}
\let\pr\relax\newcommand{\pr}{\operatorname{pr}}
\let\cL\relax\newcommand{\cL}{\mathcal{L}}
\let\cP\relax\newcommand{\cP}{\mathcal{P}}
\newtheorem*{Applowthm}{Theorem}
Work in the principal $11$-block of the Monster $\G$.
Number the ordinary irreducible characters $\chi_i$ as in the
GAP Character Table Library, CTblLib~1.3.11~\cite{CTblLib}.
Use these indices also for the ordinary characters in the
decomposition matrix and in columns of multiplicities. Write $r_i=\chi_i^\circ$ for the
restriction to the $11$-regular classes and denote a sum of ordinary
characters by the list of their indices, with repetitions.
A projective character is the ordinary character of a projective
lattice. Write PIM for a projective indecomposable module.
Use the same symbol for a PIM and the ordinary character of its projective lift,
and write $s(P)$ for the Brauer character of its simple head.

\begin{Applowthm}
The following hold in the principal block.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The following are the characters of $18$ distinct PIMs,
numbered as in the decomposition matrix with $45$ columns.
\[
\begin{array}{c@{\enspace}l@{\quad}c@{\enspace}l@{\quad}c@{\enspace}l}
 P_1&34,68,73&P_7&76,112,131,158&P_{13}&21,34,62,68\\
 P_2&68,73,93,162,168&P_8&173,181,183&P_{14}&9,22,32\\
 P_3&77,93,112,162&P_9&172,187,192,194&P_{15}&14,36,63,77\\
 P_4&36,62,77,93&P_{10}&10,21,36,62&P_{16}&6,10,62,78\\
 P_5&18,22,31&P_{11}&62,68,78,93&P_{17}&4,9,32,96\\
 P_6&31,63,76&P_{12}&63,76,77,112&P_{18}&78,93,162,175
\end{array}
\]
\item The Brauer characters
$r_1,r_2,r_3,r_4,r_6,r_{44},r_{45}$ and the following six
characters are distinct and irreducible.
\[
\begin{array}{lll}
 s(P_{14})=r_9-r_4,&s(P_{10})=r_{10}-r_6,&s(P_{15})=r_{14}-r_2,\\
 s(P_5)=r_{18}-r_3,&s(P_{13})=r_{21}-r_{10}+r_6,&
 r_{22}-s(P_5)-s(P_{14}).
\end{array}
\]
\item The projective covers of $r_4,r_6$ are $P_{17},P_{16}$,
respectively. The projective cover of $r_3$ has character
$[3,18,31,76,158,173]+xP_{12}$ with $x\in\{0,1\}$.
\end{enumerate}
\end{Applowthm}

The determination of the remaining projective characters requires the
lattice generated by twenty columns, the possible decompositions of
certain projective characters and their coefficients at the nonreal
ordinary characters. Start by bounding the number of PIMs whose
ordinary constituents belong to a given set. For $2.\mathbb{B}$
the calculation requires two projective characters in addition to those of defect
$0$. Derive both from products of ordinary characters of
$2.\mathbb{B}$.

Use the ordinary character tables, power maps and class fusions
of the GAP Character Table Library~\cite{CTblLib}, Brauer reciprocity and the
description of blocks with cyclic defect group by Brauer trees~\cite[\S4.1.2, p.~2838]{ar170107097}.
The calculation in Section~4 uses the complex Conway--Griess
algebra. It requires no integral form of the Moonshine module.

\par
\subsection*{1. Ordinary characters and projective characters}
Let $k=\overline{\FF}_{11}$, $\OO=W(k)$ and $K=\operatorname{Frac}\OO$.
Work first over a finite splitting extension of $K$.
Every ordinary representation over this extension admits a stable
lattice. The residue field is still $k$. Each PIM lifts to a
projective $\OO\G$-lattice by lifting a primitive idempotent.
Its scalar extension is the projective lift of the same PIM,
by uniqueness. Thus every projective character obtained over
the extension is the character of a projective lattice over $\OO$.

Let $b_j$ denote projection onto the $j$th block in the order
of the $11$-blocks of the Monster in GAP~\cite{GAP} and set $b=b_1$.
Write $\mathcal{I}$ for the indices of the $50$ ordinary irreducible
characters in the principal block. Their degrees are prime to
$11$, and $|\G|_{11}=121$. The restrictions of these characters to
the $11$-regular classes span a space of dimension $45$, the number
of simple modules by Brauer theory. Their values on the singular
classes form a matrix of rank $5$. The characters of the PIMs vanish on
these classes and are linearly independent by Brauer reciprocity
and the rank of the decomposition matrix. Thus the $45$ PIM
columns form a basis of the left nullspace, written as column
vectors. To obtain an integral matrix $Z$ with the same column
space over the cyclotomic field as the matrix of values on the
singular classes, take the reduced echelon form of the transpose
of the latter matrix and transpose back. The five nonzero columns
are rational since Galois automorphisms permute the singular classes
by power maps and hence preserve the reduced echelon form.
Omit the zero columns and multiply each remaining column by a
positive integer to make its entries integral. Every projective
character $v$ satisfies $v^{\mathrm{t}} Z=0$.

Write
\[
 q(a,b')=b(\chi_a\chi_{b'}),\qquad
 q(a,b',j,c)=b\big(b_j(\chi_a\chi_{b'})\chi_c\big),\qquad
 p_i(c)=b(P_i\chi_c).
\]
For every $q$ in the list $\cL_0$ in Section~2,
$121\mid\chi_a(1)$.
Since $\chi_a$ has defect $0$, tensoring and projecting onto a block
give projective characters. Form $p_i(c)$ only after establishing
that $P_i$ is projective. Use the subgroup tables
\texttt{2.B}, \texttt{2\^{}1+24.Co1}, \texttt{2\^{}(10+16).O10+(2)}.
Induce characters from these subgroups to $\G$ and project onto
$b$, using the fusions in CTblLib~\cite{CTblLib} and Frobenius reciprocity. For
the second and third subgroups the characters numbered $4$ and $1$,
respectively, have defect $0$. For $2.\mathbb{B}$ use character
$11$ of defect $0$ and the projective characters $[1,62]$ and
$[2,162]$ established in Section~2. Write $I_1,I_2$ for the
projections of the characters induced from these two sums.

The $44$ orthogonal characters in the principal block are rational
and the other $6$ have conductors prime to $11$. Thus all their
values lie in $K$, which contains all roots of unity of order prime
to $11$. The corresponding primitive central idempotents therefore
belong to $K\G$. In the $70$ products $q(a,b')$ listed in Section~2,
each $i\in\mathcal{I}$ occurs with multiplicity $1$ in at least one
product, by scalar products on the ordinary table. Applying the
idempotent for $\chi_i$ to a $K$-representation with this
projective character gives an absolutely irreducible
$K$-representation of character $\chi_i$.

\paragraph{When the Brauer tree is a path.}
Consider an $11$-block of defect $1$ with $11$ orthogonal ordinary
characters of distinct degrees. Its inertial index $e$ divides
$10$ and satisfies $e+10/e=11$. If $e=1$, the block is Morita equivalent
to the group algebra of its defect group. Thus there is only one
simple module and the Cartan entry is $11$. The $11$ positive decomposition
numbers have squares summing to $11$, so all are $1$. This contradicts
the distinct degrees. Hence $e=10$.
Each vertex corresponds to one ordinary character, and the projective
indecomposable character for an edge is the sum of the characters at its ends.
All vertices are real, so the whole tree is a path by the real
stem theorem~\cite[\S4.1.2, p.~2838]{ar170107097}.
For each vertex of a path the degree of the corresponding
character is the sum of the dimensions of the simple modules on the
incident edges. For each edge the sum of the two degrees must be
divisible by the order of a Sylow $11$-subgroup.

\par
\subsection*{2. Induction from the double cover of the Baby Monster and eleven PIMs}
Here $|2.\mathbb{B}|_{11}=11$. The principal block has $11$
orthogonal characters of distinct degrees. The projections onto this block of the
products with indices
\[
 (13,2),\ (15,4),\ (19,5),\ (47,3),\ (45,3),\ (19,4)
\]
are the sums on the $6$ successive pairs of $17,54,72,101,124,121,98$.
Each product is projective since its first factor has defect $0$.
Each sum must correspond to a single edge since every edge contributes
two constituents. Since the tree is a path,
fix its orientation by requiring these seven vertices to
occur consecutively in this order. Permute the entire chain as
one unit with $1,62,85,93$. For each list of degrees $d_1,\ldots,d_{11}$
set $t_0=0$, $t_i=d_i-t_{i-1}$ through $i=10$. Require $t_i>0$ for
$i>0$, $t_{10}=d_{11}$ and $11\mid d_i+d_{i+1}$ for every adjacent
pair. The unique order is the given chain followed by $93,85,62,1$.
This proves the first edge used for induction. The product $(13,7)$
projected onto the block containing character $2$ of $2.\mathbb{B}$ is $[2,162]$, proving the second.

Monster blocks $4$ and $5$ both have defect $1$ and $11$ orthogonal
characters of distinct degrees. In increasing order of degree they are
\[
\begin{array}{r|l}
4&8,15,37,64,65,97,133,140,145,155,157\\
5&11,13,28,29,58,67,70,87,111,114,118 .
\end{array}
\]
For each position $3$ to $10$ the degree exceeds the sum of the two
previous degrees. Every vertex except the largest must have a larger
neighbour, since otherwise the dimensions on the incident edges
would have sum smaller than its degree. Orient the ten edges
towards the larger degrees. Each of the ten vertices other than the
largest thus has exactly one outgoing edge. The two smallest vertices
cannot be adjacent by divisibility of the sum of their degrees.
They are therefore the two leaves of the path. Every subsequent
vertex except the largest has a smaller neighbour. In block $4$ the
sum of the degrees at $37,64$ fails the divisibility condition, so
these vertices are adjacent in some order to $8,15$. In block $5$,
vertex $28$ is adjacent to $11$ or $13$.

\paragraph{Recovering summands.}
Let $\cL_0$ consist of the characters $q(a,b')$ and $q(a,b',j,c)$
with argument tuples
$(35,2),\allowbreak\hspace{0pt plus 0.8em}(59,2),\allowbreak\hspace{0pt plus 0.8em}(39,3),\allowbreak\hspace{0pt plus 0.8em}(35,3),\allowbreak\hspace{0pt plus 0.8em}(50,2),\allowbreak\hspace{0pt plus 0.8em}(25,2),\allowbreak\hspace{0pt plus 0.8em}(16,16,9,2),\allowbreak\hspace{0pt plus 0.8em}(61,2),\allowbreak\hspace{0pt plus 0.8em}(25,3),\allowbreak\hspace{0pt plus 0.8em}(16,17,9,2),\allowbreak\hspace{0pt plus 0.8em}(52,2),\allowbreak\hspace{0pt plus 0.8em}(25,2,2,2),\allowbreak\hspace{0pt plus 0.8em}(35,3,6,2),\allowbreak\hspace{0pt plus 0.8em}(35,4,9,2),\allowbreak\hspace{0pt plus 0.8em}(50,2,4,2),\allowbreak\hspace{0pt plus 0.8em}(79,2),\allowbreak\hspace{0pt plus 0.8em}(25,2,6,2),\allowbreak\hspace{0pt plus 0.8em}(25,2,4,2),\allowbreak\hspace{0pt plus 0.8em}(80,2),\allowbreak\hspace{0pt plus 0.8em}(35,3,6,3),\allowbreak\hspace{0pt plus 0.8em}(26,4),\allowbreak\hspace{0pt plus 0.8em}(16,7),\allowbreak\hspace{0pt plus 0.8em}(69,2),\allowbreak\hspace{0pt plus 0.8em}(74,2),\allowbreak\hspace{0pt plus 0.8em}(47,3),\allowbreak\hspace{0pt plus 0.8em}(81,2),\allowbreak\hspace{0pt plus 0.8em}(51,3),\allowbreak\hspace{0pt plus 0.8em}(53,3),\allowbreak\hspace{0pt plus 0.8em}(83,2),\allowbreak\hspace{0pt plus 0.8em}(16,8),\allowbreak\hspace{0pt plus 0.8em}(88,2),\allowbreak\hspace{0pt plus 0.8em}(26,5),\allowbreak\hspace{0pt plus 0.8em}(26,6),\allowbreak\hspace{0pt plus 0.8em}(102,2),\allowbreak\hspace{0pt plus 0.8em}(39,4),\allowbreak\hspace{0pt plus 0.8em}(50,2,9,2),\allowbreak\hspace{0pt plus 0.8em}(59,3),\allowbreak\hspace{0pt plus 0.8em}(25,2,2,3),\allowbreak\hspace{0pt plus 0.8em}(115,2),\allowbreak\hspace{0pt plus 0.8em}(47,4),\allowbreak\hspace{0pt plus 0.8em}(69,3),\allowbreak\hspace{0pt plus 0.8em}(26,7),\allowbreak\hspace{0pt plus 0.8em}(51,4),\allowbreak\hspace{0pt plus 0.8em}(144,2),\allowbreak\hspace{0pt plus 0.8em}(50,3),\allowbreak\hspace{0pt plus 0.8em}(16,16,9,3),\allowbreak\hspace{0pt plus 0.8em}(35,4),\allowbreak\hspace{0pt plus 0.8em}(104,2),\allowbreak\hspace{0pt plus 0.8em}(94,2),\allowbreak\hspace{0pt plus 0.8em}(109,2),\allowbreak\hspace{0pt plus 0.8em}(35,6),\allowbreak\hspace{0pt plus 0.8em}(161,2),\allowbreak\hspace{0pt plus 0.8em}(132,2),\allowbreak\hspace{0pt plus 0.8em}(25,2,3,2),\allowbreak\hspace{0pt plus 0.8em}(16,17,9,3),\allowbreak\hspace{0pt plus 0.8em}(50,2,9,4),\allowbreak\hspace{0pt plus 0.8em}(170,2),\allowbreak\hspace{0pt plus 0.8em}(25,4),\allowbreak\hspace{0pt plus 0.8em}(74,6),\allowbreak\hspace{0pt plus 0.8em}(139,2),\allowbreak\hspace{0pt plus 0.8em}(55,7),\allowbreak\hspace{0pt plus 0.8em}(39,9),\allowbreak\hspace{0pt plus 0.8em}(164,4),\allowbreak\hspace{0pt plus 0.8em}(35,5),\allowbreak\hspace{0pt plus 0.8em}(52,3),\allowbreak\hspace{0pt plus 0.8em}(16,24),\allowbreak\hspace{0pt plus 0.8em}(61,3),\allowbreak\hspace{0pt plus 0.8em}(16,17),\allowbreak\hspace{0pt plus 0.8em}(25,5),\allowbreak\hspace{0pt plus 0.8em}(16,56),\allowbreak\hspace{0pt plus 0.8em}(47,51),\allowbreak\hspace{0pt plus 0.8em}(35,4,9,3),\allowbreak\hspace{0pt plus 0.8em}(25,2,6,3),\allowbreak\hspace{0pt plus 0.8em}(16,9,2,2),\allowbreak\hspace{0pt plus 0.8em}(25,7),\allowbreak\hspace{0pt plus 0.8em}(25,8),\allowbreak\hspace{0pt plus 0.8em}(16,19),\allowbreak\hspace{0pt plus 0.8em}(25,11),\allowbreak\hspace{0pt plus 0.8em}(16,71),\allowbreak\hspace{0pt plus 0.8em}(51,44),\allowbreak\hspace{0pt plus 0.8em}(26,89),\allowbreak\hspace{0pt plus 0.8em}(52,8),\allowbreak\hspace{0pt plus 0.8em}(50,11),\allowbreak\hspace{0pt plus 0.8em}(35,21),\allowbreak\hspace{0pt plus 0.8em}(16,86),\allowbreak\hspace{0pt plus 0.8em}(50,4),\allowbreak\hspace{0pt plus 0.8em}(39,39),\allowbreak\hspace{0pt plus 0.8em}(50,6)$.
By linear independence of the characters of the PIMs, the multiplicity
$m_v$ of a PIM with character $v$ extends to a linear functional
on their rational span. If a projective character $w$ has
$w_i<v_i$ for some $i$, then $m_v(w)=0$. For each $q$ in the
table below enumerate the nonzero integral vectors
$0\le v\le q$ with $v^{\mathrm{t}}Z=0$. Divide the coordinates into two sets and
combine the partial sums whose contributions to $v^{\mathrm{t}}Z$ cancel.
Suppose that $v$ is the character of a PIM
occurring in $q$ with multiplicity
$j>0$. Then $j\le\min_{v_i>0}\lfloor q_i/v_i\rfloor$.
The functional $m_v$ vanishes on $q-jv$, on every known projective
indecomposable character distinct from $v$ and on each $w\in\cL_0$ for which
$w\not\ge v$. If their span contains
$v$, then $m_v(v)=1$ excludes $j$. Discard $v$ when this
excludes every $j$. Write $q$ as a sum of the remaining
candidates, allowing repetitions. For each such
partition repeat the argument for each possible or known projective
indecomposable character, including all the other distinct characters in the kernel
of its multiplicity functional.
\[
\begin{array}{c|rrrr|l}
q&\text{vectors}&\text{remaining}&\text{partitions}&\text{final}&
 \text{new indices}\\\hline
(35,2)&1&1&1&1&1\\
(59,2)&1&1&1&1&8\\
(26,4)&5&3&1&1&9\\
(35,3)&5&3&1&1&7,2\\
(50,2)&11&5&2&1&3,11,12\\
(25,2)&17&3&1&1&5,6,4
\end{array}
\]

\par
\subsection*{3. Counting projective indecomposable characters with given support}
For $J\subseteq\mathcal{I}$ let $\cP(J)$ denote the set of PIMs supported
in $J$. Write $Z_J$ for the restriction of $Z$ to the indices in $J$.
Then $|\cP(J)|\le b(J)=|J|-\rk Z_J$. Any
projective characters supported there give a lower bound equal to their rank,
since each of their projective indecomposable summands is also supported there.
For each $h=1,2,3,4,6$, the $q(a,b')$ in $\cL_0$ with coefficient
$0$ at $h$ span a space of dimension $44$, and some $q(a,b')$ has
coefficient $1$ there. Hence exactly one of the $45$ projective indecomposable characters
contains $\chi_h$, with multiplicity $1$. By Brauer reciprocity the
five $r_h$ are irreducible, and their degrees distinguish them.

Let $\cL$ consist of the characters in $\cL_0$, the projections
onto $b$ of the five characters induced from the subgroups in
Section~1, the characters of the $11$ PIMs obtained in Section~2 and
the products $p_i(c)$ for these $11$ indices $i$. Here and in
the subsequent enlargements of $\cL$ take the pairs $(i,c)$
with $i$ in the specified set of indices from the following list.
$(5,1),\allowbreak\hspace{0pt plus 0.8em}(6,1),\allowbreak\hspace{0pt plus 0.8em}(3,1),\allowbreak\hspace{0pt plus 0.8em}(4,1),\allowbreak\hspace{0pt plus 0.8em}(7,1),\allowbreak\hspace{0pt plus 0.8em}(9,1),\allowbreak\hspace{0pt plus 0.8em}(10,1),\allowbreak\hspace{0pt plus 0.8em}(11,1),\allowbreak\hspace{0pt plus 0.8em}(12,1),\allowbreak\hspace{0pt plus 0.8em}(13,1),\allowbreak\hspace{0pt plus 0.8em}(2,1),\allowbreak\hspace{0pt plus 0.8em}(5,2),\allowbreak\hspace{0pt plus 0.8em}(5,3),\allowbreak\hspace{0pt plus 0.8em}(13,2),\allowbreak\hspace{0pt plus 0.8em}(1,2),\allowbreak\hspace{0pt plus 0.8em}(6,2),\allowbreak\hspace{0pt plus 0.8em}(4,2),\allowbreak\hspace{0pt plus 0.8em}(5,4),\allowbreak\hspace{0pt plus 0.8em}(10,2),\allowbreak\hspace{0pt plus 0.8em}(10,4),\allowbreak\hspace{0pt plus 0.8em}(14,2),\allowbreak\hspace{0pt plus 0.8em}(14,3),\allowbreak\hspace{0pt plus 0.8em}(15,2),\allowbreak\hspace{0pt plus 0.8em}(17,2)$.
The first $11$ indices in the principal block are
$1,2,3,4,6,9,10,14,18,21,22$.
Write $J$ for the indices of the real-valued ordinary characters
in this block, excluding the first five. The following
pairs of bounds agree, with lower bounds from $\cL$ alone.
\[
\begin{array}{r|rrrrr}
\text{indices removed from }J &\varnothing&9&10&9,10,14&
 9,10,14,18,21,22\\ \hline
 \text{rank}=b&34&33&33&31&28
\end{array}
\]
The $34$ PIMs are self-dual since their ordinary characters are.
The first five covers are also self-dual. The other $6$ form $3$ dual
pairs. Indeed the differences at $(44,45),(71,72),(89,90)$
lie in the projective span since $Z$ has equal entries at the two indices
of each pair in every column.
They span the negative eigenspace of duality there, forcing
$3$ pairs. Each PIM in a pair must contain a nonreal constituent,
since otherwise its character would be fixed by duality.
The following projective characters vanish on the first $11$
coordinates. The table gives their coefficients at the nonreal characters.
\[
\begin{array}{c|ccc}
 &44,45&71,72&89,90\\\hline
 q(115,2)&0,0&1,1&0,0\\
 q(69,3)&0,0&0,0&1,1\\
 q(16,9,2,2)&1,1&0,0&5,5
\end{array}
\]
Each of these three projective characters is self-dual, so the two
PIMs in any dual pair occur with equal multiplicities. The first
two characters in the table each contain one such pair, with one
nonreal constituent in the character of each PIM. At the nonreal characters,
the remaining pair has coefficients $[44]+u[89]+v[90]$ and the
dual vector, with $u+v\le5$. The characters of all six PIMs vanish on the
first eleven coordinates. For each of the five initial simple
modules there is a character in $\cL$ with positive coefficient at
the corresponding index and zero coefficients at $44,45$. The five
covers therefore omit $44,45$. It follows that $r_{44},r_{45}$
are irreducible.

By the first table of Section~3, exactly one of the characters
of the $34$ PIMs has nonzero
coefficient at $9$ and exactly one at $10$. Both coefficients are
$1$, since at each of these indices some character in $\cL$ supported
on $J$ has coefficient $1$. These PIMs are distinct. Indeed,
exactly $3$ of the $34$ have a constituent in $\{9,10,14\}$,
and the vectors $(w_9,w_{10},w_{14})$ for $w\in\cL$ supported
on $J$ span a space of dimension $3$. The character $p_5(2)$
is supported on $J$ and gives $(3,3,1)$. Thus neither of the
first two characters contains $\chi_{14}$, and the third
contains it once. Denote the Brauer characters of the corresponding
heads by $S_i$, for $i=9,10,14$, respectively. Since the $6$ PIMs
in dual pairs omit these constituents, Brauer reciprocity gives
\[
 r_i-S_i=\sum_{h\in\{1,2,3,4,6\}}a_h r_h,\qquad
 a_h\in\mathbb{Z}_{\ge0}.
\]
For every $w\in\cL$ the multiplicity of the cover of $S_i$ is
$w_i-\sum_h a_h w_h$. Requiring all these integers to be
nonnegative leaves the following possibilities for $r_i-S_i$.
\[
\begin{array}{c|l}
9&0,r_4,r_6\\
10&0,r_3,r_6,r_3+r_6\\
14&0,r_2,r_3,r_4 .
\end{array}
\]

\par
\subsection*{4. The discriminant for $\chi_{14}$}
Let $W$ be the $K$-representation of character $\chi_2$ and
dimension $d=196883$. Choose a nondegenerate invariant symmetric
form $(\ ,\ )$ on $W$. Since $\Sym^2 W$ has character $[1,2,4,5]$,
the space of invariant symmetric trilinear forms has dimension at
most $1$. The calculation below gives a nonzero such form over
$\mathbb{C}$, so this dimension is $1$ over $K$ as well. Choose a
nonzero form $C$ and define $M_a$ by $(M_a b,c)=C(a,b,c)$. The
operators $M_a$ are self-adjoint. Cyclic permutation and taking
adjoints show that $\tr(M_aM_bM_c)$ is symmetric in $a,b,c$. Then
\[
 \tr M_a=0,\quad \tr(M_aM_b)=s(a,b),\qquad
 \tr(M_aM_bM_c)=t C(a,b,c),\qquad
 s\ne0,\quad \frac ts=\frac{899}{4620-2/3}.
\]

To compute $s$ and $t$, first work over $\mathbb{C}$.
The complex Conway--Griess algebra has dimension $196884$ and
identity $e=\omega/2$, with $(e,e)=3$. The Monster acts faithfully,
fixing $e$~\cite[Introduction, \S1.1 and pp.~16--17]{Mat01}.
Thus $e^\perp$ has character $\chi_2$, the unique
nontrivial irreducible character of least degree. Write $W$
also for this space. For $a,b,c\in W$ the multiplication operators
on the whole algebra satisfy
\[
 \tr R_a=0,\qquad \tr(R_aR_b)=4620(a,b),\qquad
 \tr(R_aR_bR_c)=900(ab,c)
\]
by Norton's trace formulae in
\cite[Corollary~4.1]{Mat01}.
Take $C(a,b,c)=(ab,c)$. In the decomposition
$\mathbb{C}(e/\sqrt3)\perp W$ the diagonal blocks of $R_a$ are
$0,M_a$ and the off-diagonal blocks are
$(a,\cdot)/\sqrt3,a/\sqrt3$. Thus $s=4620-2/3\ne0$, so $C\ne0$.
The three terms in $\tr(R_aR_bR_c)$ involving the first summand
each contribute $C(a,b,c)/3$, giving $t=900-1$.
The invariant symmetric trilinear forms span a space of dimension
$1$. Rescaling the bilinear form by $u$ and the trilinear form by $v$ multiplies
both $s$ and $t$ by $v^2/u^3$. Thus $t/s$ is independent of these
choices. Compute the ratio over $\overline{\mathbb{Q}}$,
extend scalars to $\mathbb{C}$ to obtain its value, then extend to
an algebraic closure of $K$. This proves the identities for the
chosen forms over $K$.

In an orthonormal basis over an extension define $G,F$ by adding
$\delta_{ij}\delta_{kl}$ and $\sum_u C_{iju}C_{klu}$, respectively,
over the three pairings of four indices. They define two maps
$W\to\Sym^3W$ over $K$ by contracting the first index.
Use the form on $\Sym^3 W$ obtained by restriction from $W^{\otimes3}$.
The pairings of the two maps are scalar multiples of the form
on $W$, with matrix of scalars
\[
 H=\begin{pmatrix}3(d+2)&6s\\6s&3s^2+6st\end{pmatrix}.
\]
Indeed contracting all indices gives $dH$ by Schur's lemma.
For $G,G$ the result is $d^2$ if the two pairings coincide and $d$
otherwise. For $G,F$ the corresponding values are $0$ and $ds$,
by the traces of one operator and of a product of two operators.
For $F,F$ the three choices with equal pairings give $ds^2$ each.
Each of the other six gives $\sum_{i,j,k} C_{ijk}\tr(M_iM_jM_k)=dst$.
At the quoted normalisation $\det H=52527011040504\equiv44\bmod121$.
Any change of $s$ at the fixed ratio multiplies this by a square.

Now $\Sym^3W$ has character $[1,2,2,3,4,5,5,6,7,9,10,14]$.
Since $H$ is nonsingular, the two maps account for the whole
$W$-isotypic component. The determinant of its form is $(\det H)^d$
up to a square and has odd valuation. The following argument turns this calculation
into a statement about reductions.

\par
\subsection*{5. The projective covers for $S_9$, $S_{10}$ and $S_{14}$}
Suppose that the $K\G$-module of a lattice is a direct sum of
two submodules with no common composition factor on reduction.
The quotient of the lattice by the sum of its intersections with
the submodules has finite length and is a quotient of each of
the two projections of the lattice. If it were nonzero, a simple quotient
would occur in both reductions. Thus the lattice splits.
For an orthogonal irreducible representation with simple reduction,
scale the form to be integral on the lattice and nonzero modulo
$11$. The radical of the reduced form is zero by simplicity.
The resulting form is unimodular. This applies to $W$ and gives a
unimodular form on the symmetric cube of its lattice. Indeed, averaging
over the permutations of the three factors gives a self-adjoint
idempotent since $3!$ is a unit in $\OO$.

Among the other constituents of $\Sym^3 W$, only $\chi_{14}$
can contain $r_2$ on reduction, by Section~3 and the fact that
the characters $\chi_5,\chi_7$ lie outside the block. If $r_{14}$ did not contain
$r_2$, then the $W$-isotypic component would split off orthogonally.
Its form would be unimodular, contrary to the odd valuation of
its determinant. Hence $S_{14}=r_{14}-r_2$.
By Section~3, the reductions of the summand of character
$2\chi_2+\chi_{14}$ and its complement have no common composition
factor. Hence this summand splits off integrally and orthogonally.
Its determinant is a unit up to squares.
This forces $D_{14}=1$, where $D_{14}$ denotes the parity of
the valuation of the determinant of an invariant nondegenerate symmetric
form on the module of character $\chi_{14}$. Its even dimension makes
the parity independent of the chosen invariant form.

Let $q$ be the projection onto $b$ of the product of $\chi_2$ with
the character of the edge incident to $8$ in block $4$.
For either neighbour $37$ or $64$ this gives
$(q_3,q_6,q_{10})=(1,2,2)$. Since $q_3+q_6>q_{10}$,
this excludes $r_{10}-S_{10}=r_3+r_6$.

For $S_i=r_i-r_h$ with $r_0=0$, Brauer reciprocity gives
the multiplicity $m=w_i-w_h$ of the projective cover of $S_i$
in a projective character $w$, where $w_0=0$. For each
$w\in\cL$ with $m>0$
the coefficients of the cover are bounded by $\lfloor w/m\rfloor$
coordinatewise. Within these bounds enumerate the nonnegative
vectors orthogonal to $Z$ with coefficient $1$ at $i$ and $0$
at the first five indices. For $i=10$ there are no solutions for
$h=0,3$ and only $P_{10}$ for $h=6$. From each $w\in\cL$
subtract $(w_{10}-w_6)P_{10}$.
For $i=9$ this gives no solutions for $h=0,6$ and precisely
$P_{14},P_{14}+P_6$ for $h=4$.

For the edge joining $28$ to its smaller neighbour in block $5$
the analogous product has $(q_9,q_4,q_{32})=(2,0,1)$ or $(2,0,2)$
for neighbours $11$ and $13$, respectively. It contains two copies
of the cover at $9$. Both possibilities for this cover contain
$\chi_{32}$, excluding $11$. Thus $p=b([13,28]\chi_2)$ is projective.
Since $p_{76}=1$, the cover cannot be $P_{14}+P_6$.
This proves the assertion about $P_{14}$. Write $q=p_{14}(2)$.
Using $\cL\cup\{p,q\}$ after subtracting all copies of $P_{10},P_{14}$,
the system of bounds for $S_{14}$ now gives only $P_{15}$. In particular $q_{14}=1$,
$q_2=q_{68}=0$.

\par
\subsection*{6. The cover at $21$ and the equations modulo $2$}
Let $V=[21,34,62,68]$. Two ordinary identities are
\[
\begin{aligned}
 q(61,2)&=V+P_1+P_7+P_3+P_6+P_4+4P_{11}+5P_{12},\\
 q(50,2,9,2)&=3V+P_{10}+P_{14}+2P_{15}+5P_5
               +4P_6+2P_4+2P_{11}+2P_{12}.
\end{aligned}
\]
By the first identity $V$ is an integral linear combination of
projective indecomposable characters. A projective indecomposable character with negative coefficient in $V$ must occur
on the right of the first identity outside $V$ and at least $3$
times on the right of the second outside $3V$. Only $P_6$ satisfies
both conditions. But $V$ belongs to the rational span of the
$w\in\cL$ with $w\not\ge P_6$, by Gaussian elimination. Hence
$m_{P_6}(V)=0$. This proves projectivity. No integral vector $v$
with $0\le v\le V$, other than $0,V$, is orthogonal to $Z$, so $V=P_{13}$.

\paragraph{Determinant equations.}
Let $O$ be the set of indices of the $44$ orthogonal characters
in the principal block and let $d_h=\chi_h(1)$. For $h\in O$
fix a nondegenerate invariant symmetric form $B_h$ on the
representation of character $\chi_h$. Denote the valuation of
its determinant modulo $2$ by $D_h$. In odd dimension it is possible to
scale $B_h$ to make $D_h=0$. By Section~5, $D_{14}=1$.

Let $\mathrm{D}$ be the decomposition matrix and let $Q$ have
as columns the $70$ characters $q(a,b')$ in $\cL_0$.
Over $\FF_2$ Gaussian elimination gives $\rk(Q^{\mathrm{t}}Q)=45$. Since
$Q=\mathrm{D} U$ for an integral matrix $U$,
$\mathrm{D}^{\mathrm{t}}\mathrm{D}$ is invertible modulo $2$. Duality $*$
permutes the ordinary and the modular characters compatibly.
Hence $(\mathrm{D}^{\mathrm{t}}\mathrm{D})^{-1}\mathrm{D}^{\mathrm{t}}$ is an equivariant
left inverse of $\mathrm{D}$ modulo $2$.

In the principal block an indecomposable projective lattice
which is self-dual admits a unimodular
symmetric or alternating invariant form. Indeed, decompose a
self-duality into its symmetric and alternating parts. Since $2$
is a unit and the endomorphism ring is local, one part is invertible.
An alternating form would give even multiplicity at each $h\in O$,
since it induces an alternating form on the corresponding multiplicity
space. The remaining entries come in equal pairs. Thus the column
modulo $2$ would belong to the image of $1+*$. Its image under the
left inverse is a fixed basis vector, which cannot belong to the
image of $1+*$.

Consequently each self-dual projective lattice $P$ in the block
admits a unimodular invariant symmetric form, by taking orthogonal
sums and the hyperbolic form on each dual pair. Over $K$ its
restriction to the isotypic component for $\chi_h$, $h\in O$,
is the tensor product of $B_h$ and a form on the multiplicity space.
Write $\alpha_h(P)$ for the valuation of the determinant of this
last form modulo $2$. Two unimodular forms on $P$ differ by a
$\OO\G$-automorphism. It and its inverse preserve the projection
of $P$ onto each isotypic component. Its determinant there is the
$d_h$-th power of its determinant on the multiplicity space.
The former has valuation $0$, so the latter also has valuation $0$.
Thus $\alpha_h(P)$ is independent of the choice of form on $P$.

On a dual pair the hyperbolic form gives $\alpha_h=0$,
since the two off-diagonal determinants agree up to sign.
Orthogonal sums make $\alpha_h$ additive. The left inverse
recovers the multiplicities of all PIMs modulo $2$ from the ordinary
character modulo $2$. Hence each $\alpha_h$ on self-dual
projectives extends to a linear form on $\FF_2^{50}$.
If a self-dual projective character $v$ has coefficient $0$
at $h$, then $\alpha_h(v)=0$.

\par
\subsection*{7. Traces and decompositions of four projective characters}
Let $M$ be a lattice in the principal block with a unimodular
invariant symmetric form and character $m$. Define $\beta_h$
for $M$ as $\alpha_h(P)$ was defined for $P$. For self-dual
projective lattices $P,Q$ in the block, of characters $v,w$,
the following identities hold in
$\FF_2$, with all sums over $O$,
\[
\begin{aligned}
 \sum v_h\alpha_h(w)&=\sum w_h\alpha_h(v),&
 \sum d_h\alpha_h(v)&=\sum v_h D_h,\\
 \sum v_h\beta_h&=\sum m_h\alpha_h(v),&
 \sum d_h\beta_h&=\sum m_hD_h .
\end{aligned}
\]
The identities on the right follow by taking the determinants
of the forms on $P$ and $M$. The nonreal constituents occur in
hyperbolic pairs and contribute even valuations.

For the identities on the left consider the pairing
\[
 \Hom_{\OO\G}(P,M)\times\Hom_{\OO\G}(M,P)\longrightarrow\OO,
 \qquad (f,g)\longmapsto |\G|^{-1}\tr_{KP}(gf).
\]
For $P=\OO\G$ the normalised trace is the coefficient of $1$
in the group algebra. Taking this coefficient sends
$\Hom_{\OO\G}(M,\OO\G)$ isomorphically onto the $\OO$-dual of
$M$, and the pairing becomes evaluation. Thus the pairing
is perfect for finite direct sums of $\OO\G$ and hence for their direct summands.
The adjoint gives an integral isomorphism between the two Hom
spaces. Over $K$, on the summand corresponding to $h\in O$,
the form on the first Hom space sends the pair of matrices
$X,Y$ on multiplicity spaces to $(d_h/|\G|)\tr(Y^*X)$,
where $Y^*$ is the adjoint. The scalar $d_h/|\G|$ has valuation $-2$.
The factor $B_h$ cancels in the adjoint. On the space of
$m_h$ by $v_h$ matrices the remaining form is the tensor product
of the form on the multiplicity space in $M$ and the dual of
the form on the multiplicity space in $P$.
Its determinant has valuation $v_h\beta_h-m_h\alpha_h(v)$
modulo $2$. The nonreal constituents again contribute even valuations.
This gives the identity for $P,M$ and, on taking $M=Q$,
the identity for $P,Q$.

Use the $46$ projective characters consisting of $q$ with argument tuples
$(35,2),\allowbreak\hspace{0pt plus 0.8em}(26,4),\allowbreak\hspace{0pt plus 0.8em}(16,7),\allowbreak\hspace{0pt plus 0.8em}(39,3),\allowbreak\hspace{0pt plus 0.8em}(170,2),\allowbreak\hspace{0pt plus 0.8em}(69,3),\allowbreak\hspace{0pt plus 0.8em}(25,4),\allowbreak\hspace{0pt plus 0.8em}(74,6),\allowbreak\hspace{0pt plus 0.8em}(104,2),\allowbreak\hspace{0pt plus 0.8em}(139,2),\allowbreak\hspace{0pt plus 0.8em}(55,7),\allowbreak\hspace{0pt plus 0.8em}(39,9),\allowbreak\hspace{0pt plus 0.8em}(164,4),\allowbreak\hspace{0pt plus 0.8em}(35,5),\allowbreak\hspace{0pt plus 0.8em}(35,6),\allowbreak\hspace{0pt plus 0.8em}(52,3),\allowbreak\hspace{0pt plus 0.8em}(16,24),\allowbreak\hspace{0pt plus 0.8em}(61,3),\allowbreak\hspace{0pt plus 0.8em}(16,17),\allowbreak\hspace{0pt plus 0.8em}(25,5),\allowbreak\hspace{0pt plus 0.8em}(16,56),\allowbreak\hspace{0pt plus 0.8em}(47,51),\allowbreak\hspace{0pt plus 0.8em}(35,4,9,2),\allowbreak\hspace{0pt plus 0.8em}(50,2,9,2),\allowbreak\hspace{0pt plus 0.8em}(25,2,6,2),\allowbreak\hspace{0pt plus 0.8em}(25,2,3,2),\allowbreak\hspace{0pt plus 0.8em}(35,4,9,3),\allowbreak\hspace{0pt plus 0.8em}(16,17,9,3)$
and $p_i(c)$ with $(i,c)$ equal to
$(5,1),\allowbreak\hspace{0pt plus 0.8em}(6,1),\allowbreak\hspace{0pt plus 0.8em}(3,1),\allowbreak\hspace{0pt plus 0.8em}(4,1),\allowbreak\hspace{0pt plus 0.8em}(7,1),\allowbreak\hspace{0pt plus 0.8em}(9,1),\allowbreak\hspace{0pt plus 0.8em}(10,1),\allowbreak\hspace{0pt plus 0.8em}(11,1),\allowbreak\hspace{0pt plus 0.8em}(12,1),\allowbreak\hspace{0pt plus 0.8em}(13,1),\allowbreak\hspace{0pt plus 0.8em}(2,1),\allowbreak\hspace{0pt plus 0.8em}(5,2),\allowbreak\hspace{0pt plus 0.8em}(5,3),\allowbreak\hspace{0pt plus 0.8em}(13,2),\allowbreak\hspace{0pt plus 0.8em}(1,2),\allowbreak\hspace{0pt plus 0.8em}(6,2),\allowbreak\hspace{0pt plus 0.8em}(4,2),\allowbreak\hspace{0pt plus 0.8em}(5,4)$.
All are self-dual. Each product starts with a character of defect
$0$ or one of $P_1,\ldots,P_{13}$. Take for $M$ the principal
block summands of lattices with characters
\[
 \Sym^2\chi_2,\quad\Sym^2\chi_3,\quad\Sym^2\chi_4,\quad
 \bigwedge^2\chi_4,\quad\Sym^3\chi_4 .
\]
The reductions of the original lattices are simple, so take
unimodular forms before taking powers. Averaging over the symmetric
group, with or without the sign, gives self-adjoint idempotents
since $2!$ and $3!$ are units. The principal block idempotent is
also integral and self-adjoint.
There are $44\cdot50$ coefficients of the $\alpha_h$, $44$
unknowns $D_h$ and $5\cdot44$ unknowns $\beta_h$, one set for
each $M$. Impose the four identities above for the indicated
characters, $\alpha_h(v)=0$ when $v_h=0$, $\beta_h=0$ when
$m_h=0$, and $D_h=0$ for odd $d_h$. Gaussian elimination gives rank
$2074$ for this homogeneous system. For any further self-dual
projective characters $v$ the equations $\alpha_h(v)=0$ for
$v_h=0$ must be consistent with this system and $D_{14}=1$.

Write
\[
\begin{array}{lll}
 A=[174,181,183,189],&B_0=[173,187,194],& C=P_9,\\
 D=[162,168,175,189],&E=[169,174,183,192,194],& F=[22,31,32,76,131].
\end{array}
\]
All the irreducible constituents of the following four projective
characters are orthogonal.
\[
\begin{array}{c|l|rrr}
 &\text{ordinary identity}&\text{vectors}&\text{remaining}&\text{final partitions}\\\hline
 q(16,7)& A+B_0&5&4&2\\
 q(39,3)& C+D&9&3&2\\
 q(69,2)& A+C+D+E&165&28&10\\
 q(16,16,9,2)& F+P_4+P_6+P_{11}+P_{12}&215&30&8
\end{array}
\]
For each of the four characters $q$, enumerate the nonzero vectors
$v\le q$ with nonnegative integer entries and $v^{\mathrm{t}}Z=0$.
If the equations for the zero coefficients of $v$ are inconsistent or
the argument of Section~8 applies to $v$, exclude $v$.
Then write $q$
as a sum of the remaining vectors, allowing repetitions. The determinant
equations must hold simultaneously for all the parts, and the
distinct projective indecomposable characters, including $P_1,\ldots,P_{13}$, must be
linearly independent.

\par
\subsection*{8. The lattice generated by twenty columns and the supports of the PIMs}
For the third and fourth characters $q$ in the table of
Section~7 take $N=A+E$ and $N=F+P_6$, respectively.
Enlarge $\cL$ by $P_1,\ldots,P_{13}$ and all the listed
$p_i(c)$ with $i\le13$. In each case $q$ lies in the rational
span of the characters $w$ in this list with $w\not\ge N$.
If the character $v$ of a PIM satisfied $v\ge N$, then $m_v$ would
vanish on this span. Hence $v$ cannot occur in $q$.

For the first three characters in the table of Section~7, the
remaining partitions are precisely the set partitions of the
indicated summands, adding within each part and keeping $A,E$
separate for $q(69,2)$. Take the union of their parts with
$P_1,\ldots,P_{13}$, discarding repetitions and requiring linear
independence. This yields $23$ lists, each with the characters
of $4$ additional PIMs. The partitions of $q(16,16,9,2)$ consist of
\[
 G=F+cP_4+dP_{11}+fP_{12},\qquad c,d,f\in\{0,1\},
\]
together with $P_6$ and whichever of $P_4,P_{11},P_{12}$ are unused.
The integral span of $P_1,\ldots,P_{15}$ together with the $4$
additional characters and $G$ equals that of
$P_1,\ldots,P_{15},A,B_0,D,E,F$. Indeed the former lies in
the latter, and for all $23$ choices both Gram determinants are
$35640288$ after replacing $G$ by $F$. The squared index is $1$.

Start with the $16$ indices $i\in\mathcal{I}$ with $i\ge148$ and
successively add the indices below. For the first set $J$ the $4$
additional PIMs have support in $J$, as does $C$. Their characters
and $C$ are independent and belong to the span of $C,A,B_0,D,E$,
so they span it. Thus all five vectors may be used for the lower
bound of Section~3, without assuming that each is the character of a PIM.
In the last line likewise replace $G$ by $F$ since the
preceding lines include $P_4,P_{11},P_{12}$ in their span.
At each step the rank of all the columns obtained so far equals $b(J)$.
\[
\begin{array}{l|l|r}
 \text{indices added}&\text{characters added to the span}&|\cP(J)|\\\hline
 \ge148&P_8,C,A,B_0,D,E,\ q(74,2),q(81,2),q(53,3),&\\
 &q(83,2),q(16,8),q(26,5)&12\\
96,112,119,131&q(59,3),q(47,3),q(26,6),q(102,2)&16\\
91,\ 73&q(88,2),q(132,2)&18\\
31,34,63,68,76,77,93&P_1,P_2,P_3,P_6,P_7,P_{12}&24\\
62,78&P_{11},q(94,2)&26\\
36,32&P_4,q(104,2)&28\\
9,10,14,18,21,22&P_5,P_{10},P_{13},P_{14},P_{15},F&34
\end{array}
\]
For $96,112,119,131$ each of the four projective characters has only the indicated constituent of index less than $148$,
with coefficient $1$. Thus for each of these four indices a different
PIM contains the indicated character once and no other constituent of
index less than $148$. At $91$ and
then at $73$ the rank increases by $1$ each time. The coefficient
of $\chi_{91}$ in $q(88,2)$ and that of $\chi_{73}$ in $q(132,2)$
are both $1$. The only indices below $148$ in $q(88,2)$ are
$91,119,131$. Hence these are the only possible constituents
of index less than $148$ in the character of the PIM at $91$.
At $(62,78)$ the entries of $P_{11}$ and $q(94,2)$ are
$(1,1)$ and $(4,5)$, respectively.
Let $U$ be the single PIM besides $P_{11}$ added here and let
$m$ be its multiplicity in $q(94,2)$. Subtraction of the two
entries gives $m(U_{78}-U_{62})=1$, so $m=1$ and the entries
of $U$ are $(u,u+1)$. At $(36,32)$ the new PIM $T$ besides
$P_4$ has $\chi_{32}$ once and omits $\chi_{34}$, since the
entries at $32,34$ in $q(104,2)$ are $1,0$. The final addition
gives exactly $P_5,P_{10},P_{13},P_{14},P_{15},G$ by the rank
and their new entries.

\par
\subsection*{9. Heads at $18$, $21$ and $22$. The cover at $6$}
In each of the three projective characters in the second table
of Section~3 the paired PIMs contribute an even integer at each
real-valued character. The first $11$ coordinates vanish. In $q(16,9,2,2)$
the entries at $32,31,36$ are $1,0,0$. Thus it contains $T$,
which omits $31,36$. In $q(69,3)$ the entries at $78,93$
are both $1$, and $62,63,68,73,76,77,32$ are absent.
Among the $28$ PIMs supported on real-valued characters outside the first
$11$, the only ones that can contain $\chi_{78}$ are
$P_{11},U,T$. But $P_{11}$ contains $\chi_{62}$ and $T$
contains $\chi_{32}$. Thus $U$ occurs once and $u=0$. The PIMs $P_2,P_3,P_4,P_{11}$
all require absent constituents and $T$ requires $32$. Hence $U$ must
also contain $93$ once. The character $q(79,2)$
has only real-valued constituents, omits the first eleven characters and has entries
\[
  (q_{31},q_{32},q_{36},q_{62},q_{78},q_{91})=(0,0,1,6,6,0).
\]
It must contain $P_4$ at $36$, then $5$ copies of $P_{11}$ at
$62$ and one $U$ at $78$. Hence $U$ has zero coefficient at
$91$. The only indices below $112$ in $q(69,3)$ are
$78,89,90,91,93$. Since $U$ has only real-valued constituents, its only
indices below $112$ are $78$ and $93$.

Enlarge $\cL$ to include $P_1,\ldots,P_{15}$ and all the listed
$p_i(c)$ with $i\le15$. For
each of the five initial indices there is such a character $w$
with positive coefficient at that index and
$w_{21}-w_{10}+w_6=0$. Since the contribution from $P_{10}$ already
accounts for $w_{10}-w_6$ entries at $21$, all five initial covers
omit $21$. Thus $s(P_{13})=r_{21}-r_{10}+r_6$ by the successive bounds on the supports.
For each of the same five indices some listed character has positive
coefficient there and coefficient $0$ at $22$. Thus all five covers
omit $22$, and $r_{22}=s(P_5)+s(P_{14})+s(G)$.
In particular the $6$ heads at $9,10,14,18,21,22$ belong to
distinct PIMs among the $34$, different from the first $5$
covers and the $3$ dual pairs.

At $18$ only $P_5$ among the $34$ PIMs supported on $J$ can contribute.
For each of $1,2,4$ some listed character has positive coefficient
there and coefficient $0$ at $18$. Hence the corresponding covers
omit $18$.
Now $I_2$ contains each of $3,6,18$ once and omits $22$,
so contains no $P_5$. It follows that $r_{18}=s(P_5)+r_i$ with
$i=3$ or $6$. In $q(25,2,6,2)$ the entries at $4,6,9,18,22,131$
are $0,1,1,4,6,1$. If $i=6$, then this gives $3$ copies of
$P_5$ and one $P_{14}$, hence $2$ copies of $G$. This is impossible
since each $G$ contains $\chi_{131}$. Thus $s(P_5)=r_{18}-r_3$.

If $[15,64]$ were an edge in block $4$, then the projection of
$[15,64]\chi_2$ onto $b$ would have entries $(1,3,1)$ at $6,10,21$.
The multiplicity of $P_{13}$ would be $1-3+1=-1$. Thus $[8,64]$
is an edge by Section~2. Set $w=b([8,64]\chi_2)$.
From $p=b([13,28]\chi_2)$ subtract all copies of
$P_5,P_{10},P_{13},P_{14},P_{15}$. The remainder is $P_6+P_{16}$
as a sum of ordinary characters and contains the cover of $r_6$ once.
The only integral vectors $v$ with $0\le v\le P_6+P_{16}$ and
$v^{\mathrm{t}}Z=0$, besides zero and the sum itself, are $P_6,P_{16}$.
If the cover were the whole remainder, then
$w$, with entries $(1,2,2,3)$ at $3,6,18,31$, would contain one
$P_5$ and two copies of this cover. This would give a self-dual
projective character
\[
 z=w-P_5-2(P_6+P_{16})
\]
with zero coefficient at $31$. Modulo the homogeneous equations
of Section~7 the linear form $\alpha_{31}(z)+D_{14}$ reduces to
zero by Gaussian elimination. This gives $\alpha_{31}(z)=1$, a
contradiction. Thus $P_{16}$ is the cover of $r_6$.

\par
\subsection*{10. The remaining two projectives and a bound from the equations modulo $2$}
From $q=p_{14}(2)$ now subtract all copies of the same five projective characters
and $P_{16}$. The remainder $P_6+P_{17}$
contains the cover of $r_4$ once. The only integral vectors $v$
with $0\le v\le P_6+P_{17}$ and $v^{\mathrm{t}}Z=0$, besides zero and the sum,
are $P_6,P_{17}$. As $I_1$ has entries $(1,0)$ at $4,31$,
the cover is $P_{17}$.

From $p_{14}(3),w,p_{17}(2)$ subtract all copies of these six projective characters
and $P_{17}$, obtaining $v',w',u'$ respectively. Each contains
the cover of $r_3$ once. The first has zero coefficient at $175$ and the second is
\[
\begin{array}{c|rrrrrrrrrrrrrrrrr}
 h&3&18&31&36&62&63&68&76&77&78&93&112&131&158&162&173&175\\\hline
 w'_h&1&1&2&2&5&5&3&8&7&4&7&7&2&3&2&1&1
\end{array}
\]
Since $v'$ contains the cover of $r_3$ but omits $175$, this
cover cannot contribute to $175$ in $w'$. The other four initial
covers are absent from $w'$, as are all dual pairs since every
constituent is real. Thus the PIM contributing at $175$ belongs to
the $34$ PIMs of Section~8. The only possibilities are $U$ and
those supported on characters of index at least $112$. Indeed $T$, $G$
and the single additions at $96,91,73$ require missing constituents,
and none of $P_1,\ldots,P_{17}$ contains $\chi_{175}$.
Therefore consider the integral vectors $0\le v\le w'$ supported on
$78,93,112,131,158,162,173,175$ with entry $1$ at $175$ and equal
entries at $78,93$, both $0$ or both $1$. Orthogonality to $Z$
leaves only $[78,93,162,175]$. Since its entry at $78$ is $1$,
this is $U=P_{18}$.

Finally consider the integral vectors $Y$ with $0\le Y\le v',w',u'$.
Orthogonality to $Z$ and $Y_3=Y_{18}=1$ leave
five possibilities. If $Y$ is the character of the
cover of $r_3$, then both $Y$ and $u'-Y$ are self-dual projective
characters. Applying the equations of Section~7 simultaneously
at their zero coefficients leaves exactly $X$ and $X+P_{12}$, where
$X=[3,18,31,76,158,173]$. This proves the theorem.
\hfill$\square$

\paragraph{Independence of the subgroup fusions.}
It suffices to know the ordinary tables and the existence of the
three subgroups of the Monster. For each subgroup $H$ apply
\texttt{PossibleClassFusions} in GAP~4.16.0~\cite{GAP} to the ordinary
tables of $H$ and $\G$, without specifying any images in advance.
In the order of Section~1 this gives $64,128,4$ maps, respectively,
each determined on every class of $H$. For every such map $f$ form
\[
 \left(\frac1{|H|}\sum_{C\in\operatorname{Cl}(H)}
      |C|\,\eta(C)\overline{\chi_i(f(C))}\right)_{i\in\mathcal{I}}
\]
for the characters $\eta$ of Section~1. In each of the five
calculations this vector is independent of $f$. The inclusion of
$H$ gives one of the maps, so the vector is the required projection.
The other maps need not arise from inclusions.

The partition into blocks can also be checked directly. Join ordinary characters
when their inner product restricted to the $11$-singular classes is
nonzero. Each connected component lies in one block by block
orthogonality. For $H=\G,2.\mathbb{B}$ this gives $93,149$
components, respectively. For each component $J$ the ordinary
table gives
\[
 |H|_{11}^{-1}\sum_{\chi\in J}\chi(1)\chi(x^{-1})
\]
as an algebraic integer for every class representative $x$.
Thus the sum of the central idempotents for $J$ is integral at $11$.
Hence each component is a union of blocks and so is one block.

\paragraph{A variant without the Baby Monster.}
The four edges $[5,116],[7,95],[8,64],[13,28]$ in blocks
$2,3,4,5$, respectively, can also be obtained from the ordinary
Monster table alone. The calculation in
Appendix~\ref{app:period}, \emph{Edges of the Brauer trees},
uses only the ordinary table and the description of blocks of
defect $1$. It gives the four edges above without using any
of the inductions in this appendix.

Delete the three $2.\mathbb{B}$ inductions from $\cL$ and include
\[
 I_1^*=b([5,116]\chi_2),\qquad I_2^*=b([7,95]\chi_2).
\]
The ranks in the first table of Section~3 are unchanged. The three lists of
possible differences $r_i-S_i$, in order, now read
\[
 \{0,r_4,r_6\},\qquad \{0,r_3,r_4,r_6\},\qquad \{0,r_2\}.
\]
The discriminant argument is unchanged. From Section~5 onwards
adjoin $w=b([8,64]\chi_2)$ and $p=b([13,28]\chi_2)$ as well.
For $i=10$ the four systems of bounds with $h=0,3,4,6$ have respectively
$0,0,0,1$ candidates. For $i=9$ after subtraction of $P_{10}$
the three systems of bounds for $h=0,6,4$ have $0,0,1$ candidates. The unique
characters are again $P_{10}$ and $P_{14}$. The calculation for $i=14$
still gives $P_{15}$. In Section~6 the vector $V$ still belongs to the
rational span of the characters $w$ with $w\not\ge P_6$. The two exclusions
by linear dependence in Section~8 and the exclusions for the first
five covers in Section~9 also hold with this choice of characters. Finally $I_2^*$ has entries $(1,1,1,0)$ at
$3,6,18,22$ and $I_1^*$ has entries $(1,0)$ at $4,31$. They therefore
replace $I_2,I_1$ in Sections~9 and~10.

\paragraph{Character tables.}
The GAP Character Table Library~\cite{CTblLib} attributes the ordinary tables of
the Monster and $2.\mathbb{B}$ to the \emph{Atlas of Finite Groups}~\cite{Atlas85},
the table of the centraliser of a $2B$-involution to S.~Norton
and that of the fifth maximal subgroup to A.~Hulpke.
\par\endgroup

\clearpage\section{Restriction to subgroups of order \texorpdfstring{$11$}{11} and the first \texorpdfstring{$37$}{37} projectives}\label{app:period}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\rad\relax\newcommand\rad{\operatorname{rad}}
\let\F\relax\newcommand\F{\mathbb{F}}
\let\Z\relax\newcommand\Z{\mathbb{Z}}
\newtheorem{Appperiodlemma}{Lemma}
\newtheorem*{Appperiodtheorem}{Theorem}
\noindent
Write $G=\mathbb{M}$, $k=\overline{\F}_{11}$, $\OO=W(k)$ and $\pi=11$.
Work in the principal block $b$ of $\OO G$ and number ordinary
characters as in CTblLib~\cite{CTblLib}. Brackets denote a sum of ordinary
characters, with repetitions allowed. Unless a sum or multiplicity
is specified, a cover denotes the character of the projective cover
of a simple module. Let $Q$ be a subgroup of $G$ of order $11$.
For $h=2,32,73,91,96,119$ let $J_h$ denote the cover specified in the first subsection.
\begin{Appperiodtheorem}
In the principal $11$-block of the Monster the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The following nineteen covers are distinct from one another and from $P_1,\ldots,P_{18}$.
\[
\begin{array}{ccl@{\qquad}ccl}
\toprule
19&X&[3,18,31,76,158,173]&20&F&[22,31,32,76,131]\\
21&A&[174,181,183,189]&22&B&[173,187,194]\\
23&D&[162,168,175,189]&24&E&[169,174,183,192,194]\\
25&Y&[112,158,162,183,189]&26&W&[131,158,172,194]\\
27&Z_1&[175,181,189]&28&Z_2&[159,169,192]\\
29&Z_3&[148,169,174]&30&Z_4&[148,168,174,189]\\
31&Z_5&[158,173,183,194]&32&Z_6&[159,187,192]\\
\midrule
&J_{119}&[119,168,175]&&J_{73}&[73,119,148,168]\\
&J_{91}&[91,159,172,192]&&J_{32}&[32,91,96,131,172]\\
&J_2&[2,14,77,162,181,189]\\
\bottomrule
\end{array}
\]
\item Each $J_h$ belongs to the corresponding list in the second subsection under \emph{Bounds for the remaining covers}. The list for $J_{96}$ contains $616$ characters.
\end{enumerate}
\end{Appperiodtheorem}
Write $X,F,A,B,D,E,Y,W$ and $Z_1,\ldots,Z_6$ for the sums of ordinary characters in the table. The proofs of projectivity and indecomposability follow below. First use projective characters to bound the entries of the columns supported on characters of index at least $148$. Then work from both ends of short periodic resolutions. For $J_{32}$,
starting with the last two differentials avoids a classification
of the two possible constituents of multiplicity greater than $1$.
For $J_2$, once the other columns are known, it suffices to compare
dimensions of projections of spaces of homomorphisms. The argument does not
assume a description of the order, the complete decomposition matrix
or an equivalence with a block of the normaliser.
\subsection{The known projective characters and their restrictions}
\paragraph{The first eighteen covers.}
Recall the following conclusions of
\hyperref[app:low]{the calculation of the first eighteen covers},
Sections~1--10.
\[
\begin{array}{rl@{\quad}rl@{\quad}rl}
1&[34,68,73]&2&[68,73,93,162,168]&3&[77,93,112,162]\\
4&[36,62,77,93]&5&[18,22,31]&6&[31,63,76]\\
7&[76,112,131,158]&8&[173,181,183]&9&[172,187,192,194]\\
10&[10,21,36,62]&11&[62,68,78,93]&12&[63,76,77,112]\\
13&[21,34,62,68]&14&[9,22,32]&15&[14,36,63,77]\\
16&[6,10,62,78]&17&[4,9,32,96]&18&[78,93,162,175]
\end{array}
\]
Write $C=P_9$ and $r_i=\chi_i^\circ$. The five reductions at $1,2,3,4,6$ are simple. Denote the covers of $r_1,r_2$ by $J_1,J_2$. The covers of $r_3,r_4,r_6$ are $X+xP_{12},P_{17},P_{16}$, respectively.
The heads at $5,10,13,14,15$ are
$r_{18}-r_3,r_{10}-r_6,r_{21}-r_{10}+r_6,r_9-r_4,r_{14}-r_2$.
Use also the head $r_{22}-r_{18}+r_3-r_9+r_4$ with cover
$F+c_0P_4+d_0P_{11}+f_0P_{12}$. All four variables are binary.
In the notation of Appendix~\ref{app:low} the character $B$ is $B_0$. Use the decompositions of the projective characters $A+B,C+D,A+C+D+E$ in Section~8 of that appendix. Each summand is a sum of terms in
the corresponding expression, with $A$ and $E$ in different parts.
Removing repetitions and $C$ gives four further covers. There are exactly
twelve covers supported on the ordinary characters $h\ge148$. For each
$h=96,112,119,131$ there is one further cover $J_h$ with coefficient
$1$ at $h$ and all other constituents of index at least $148$.
Adjoining $91$ and then $73$ gives one more cover at each step, $J_{91}$ and $J_{73}$ respectively.
Each new cover has coefficient $1$ at the newly adjoined character and its remaining
support lies in the earlier set of indices. The cover $J_{32}$ has coefficient $1$ at $32$, is supported on real-valued characters of index greater than $6$ and omits $9,10,14,18,21,22,31,34,36$.

The last six covers form three dual pairs corresponding to the
nonreal characters $44,45$, $71,72$ and $89,90$. Each has coefficient
$1$ at its corresponding index and omits all principal block characters
from $1$ through $22$. For each cover of the pair at $44,45$ the only other possible nonreal constituents are $89,90$. The other pairs have no further nonreal entries. Throughout, a range
of indices includes only those in the principal block.

\paragraph{Determinants and the normaliser of $Q$.}
Use the determinant equations over $\F_2$ from Sections~6 and~7
of the calculation of the first eighteen covers, including $D_{14}=1$.
Take the matrix $Z$ of five columns spanning the space of columns of values on singular classes as in Appendix~\ref{app:low}. Fix for each real-valued character $h$ a nondegenerate invariant symmetric form, with determinant of even valuation in odd dimension. For a self-dual projective lattice $P$ with a unimodular invariant symmetric form, let $\alpha_h(P)$ denote the valuation modulo $2$ of the determinant of the form on the multiplicity space at $h$. This is linear in the projective character modulo $2$ and vanishes when $P$ omits $h$. If $h$ has odd multiplicity in both $P$ and $P'$, then $\alpha_h(P)-\alpha_h(P')$ is independent of the choice of form at $h$, since scaling that form changes both parities by the same amount.
The equations use the degrees and indicators
for the $46$ projective characters and five lattices of Section~7.
For each set of self-dual covers under consideration adjoin the equations
$\alpha_h(P)=0$ for the omitted real-valued characters and eliminate over $\F_2$.
If the equations force $D_{14}=0$, exclude this set of covers.

By \cite[\S11, p.~15]{Wil88},
if $Q\le G$ has order $11$, then $\Norm_G(Q)$ has shape $(11{:}5\times M_{12}){:}2$.
The ordinary Monster table has just one class of order $11$,
with centraliser order $1045440=11\cdot95040$.
For $x$ generating $Q$, a conjugation taking $x$ to any
$x^i$ with $1\leq i\leq10$ normalises $Q$. Thus the action
on $Q$ has image $\operatorname{Aut}(Q)=C_{10}$. Its kernel contains $Q\times H$ with $H=M_{12}$ and hence equals this subgroup by order. In particular $H$ is normal in $\Norm_G(Q)$ since it is the derived subgroup of $\Cent_G(Q)$. The ordinary character table of $H$ agrees, up to the order of characters and classes, with that computed from its natural action on $12$ points.

\paragraph{Restriction to $Q$.}
For $i=1,2,3,4,6$ let $L_i$ be an $\OO G$-lattice with character $\chi_i$.
By Appendix~\ref{app:low} the representations are defined over
$\operatorname{Frac}\OO$ and their reductions are simple. Scale
an invariant symmetric form to give an isomorphism with the dual
lattice. Indeed, scale to make the pairing integral and nonzero modulo
$\pi$ and apply simplicity and Nakayama's lemma.

The first theorem of Appendix~\ref{app:fiveres} at $11$
gives
\[
                 L_2|_Q\simeq\OO^{16}\oplus(\OO Q)^{17897}.
\]
Indeed any two invariant lattices affording one of the
$\chi_i$ are homothetic. After scaling an isomorphism over
the fraction field to have nonzero reduction, simplicity
makes the reduction an isomorphism, and the result follows by Nakayama's
lemma.
Now $b(L_2\otimes L_2)$ has constituents $1,2,3,4,6$ once each.
Their reductions are pairwise distinct simples, so the lattice
splits by Section~5 of Appendix~\ref{app:low}.
Consequently each $L_i$ is a direct summand of the tensor product.
It restricts to a sum of copies of $\OO$ and $\OO Q$ by
Krull--Schmidt, since the tensor product has a permutation basis
for $Q$ and both these lattices are indecomposable.

Throughout the character calculations vector inequalities compare ordinary multiplicities unless other coordinates are specified. Compute minors exactly or check that multiplication by the proposed inverse gives the identity over $\Z$.

\subsection{Bounding the covers before using resolutions}
\subsubsection{Edges of the Brauer trees}
The blocks of defect $1$ numbered $2,3,4,5,6,9$ have the following real stems. The two exceptional characters at one vertex are enclosed in round brackets.
\[
\begin{array}{cl}
2&5,116,134,137,130,117,92,30,23\\
3&7,95,120,151,178,190,171,141,66,33,19\\
4&8,64,97,133,155,157,145,140,65,37,15\\
5&11,58,67,111,118,114,87,70,29,28,13\\
6&12,43,57,98,138,(135,136)\\
9&20,24,38,46,49,(41,42)
\end{array}
\]
In block $2$ there are two additional leaves $99,100$ at $130$.
Indeed for inertial index $e$ the Brauer tree has $e+10/e$ ordinary characters. The four blocks with eleven characters have more than two distinct degrees, excluding $e=1$, and the two with seven characters have six distinct degrees, excluding $e=2$, since the exceptional degrees agree. Thus $e=10,5$ respectively. The only vertices moved by complex conjugation are the pair in block $2$. The two characters at each exceptional vertex for $e=5$ are conjugate. In block $2$ the two nonreal vertices are not adjacent by divisibility of the projective degree. Each has a fixed neighbour, necessarily the same one, and two such neighbours would give a cycle. Thus both are leaves. The fixed vertices form a path by the real stem theorem~\cite[\S4.1.2, p.~2838]{ar170107097}. A projective edge sum
has degree divisible by $121$. At the doubled vertex use a single degree
when solving for simple dimensions. After accounting for any extra leaves,
subtract the preceding edge dimension successively from the current vertex
degree, requiring positive next dimensions and final $0$. Up to reversing each path, this leaves $24,16,16,16,4,4$ trees. For projective characters apply the same recursion to the coefficients at the vertices, requiring nonnegative edge multiplicities, including $0$ at the final subtraction. Use the projections of $\chi_a\chi_b$ with $(a,b)$ equal to $(61,2),(16,9)$ for block $2$, $(52,3)$ for blocks $3,4$, $(25,4)$ for block $5$, $(52,4)$ for block $6$ and $(52,2)$ for block $9$. Each has a factor of defect $0$. Only the trees above remain.

\subsubsection{From $18$ to $26$ projective covers}
Take the projections onto the principal block of the five products
\[
 b_3(\chi_{25}\chi_2)\chi_2,\quad
 \chi_{50}\chi_3,\quad\chi_{79}\chi_2,\quad P_{16}\chi_2,\quad P_{17}\chi_2.
\]
Here $b_i$ denotes projection onto block $i$ in the numbering of Appendix~\ref{app:low}. These five characters are projective by the
defect $0$ condition or the projectivity of the first factor.
Subtract $P_i$ for $i=5,10,13,14,15,16,17$ with their known
multiplicities. For the cover involving $F$, subtract only the
contribution of $F$, leaving any additional copies of
$P_4,P_{11},P_{12}$. Denote the remainders by $a,b',c',d',e'$.
The five remainders omit $1,32,91$ and all six nonreal characters. At $2,3$ the first three remainders have zero entries and each of $d',e'$ has entries $(1,1)$. Thus the covers of $r_2,r_3$ cancel in $d'-e'$. For $a,b',c',d'-e'$ subtract the columns with indices
\[
                   6,1,4,11,18,2,3,12,7
\]
in order, using the current entries at $31,34,36,62,78,68,93,63,76$. The only other possible cover with a constituent of index below $96$ is $J_{73}$, which omits those nine characters. The coefficients subtracted are
\[
\begin{array}{c|rrrrrrrrr}
 a&4&0&6&5&0&1&2&7&1\\
 b'&1&1&3&4&1&0&3&5&2\\
 c'&0&1&1&5&1&1&4&6&4\\
 d'-e'&3&0&4&11&4&0&5&11&6
\end{array}
\]
All four results omit $73$. The first is $W+D$, and the next two have entries $(1,3)$ at $112,131$. Below $148$ the fourth is $-[96]+2[112]+2[131]$. The nine coefficients of the difference are nonnegative. Subtracting just these copies from $d'$ leaves a projective character containing at least two copies each of $J_{112},J_{131}$, since $d',e'$ both omit $73$.

Enumerate the integral vectors $0\le v\le W+D$ with $v_{131}=1$
and $v^{\mathrm{t}}Z=0$. For each $v$ and $W+D-v$ impose the equations at
omitted characters. This leaves $W+tD$ with $t=0,1$. From the second
and third results above subtract three copies of this character, and
from the remainder in $d'$ subtract two. Bound $J_{112}$ by the
coordinatewise minimum of the first two resulting vectors and half
the third rounded down. Among the nonnegative integral vectors within
this bound with entry $1$ at $112$, vanishing on singular classes leaves
$193,51$ candidates for $t=0,1$ respectively. Impose the equations for
omitted characters simultaneously on both characters under consideration
and the three remainders after subtracting $1,1,2$ copies of the
corresponding $J_{112}$. This gives
\[
 J_{112}=Y+uD,\qquad J_{131}=W+tD,\qquad
 t,u\in\{0,1\},\qquad t+u\le1.
\]

For a projective character $q$ and a nonzero vector $v\ge0$ write
$c(q,v)=\min_{v_i>0}\lfloor q_i/v_i\rfloor$.
This bounds the multiplicity in $q$ of any cover whose character
is at least $v$ in every coordinate.
Use the notation $q,p_i$ of Appendix~\ref{app:low}. The relations below
can be verified on the $50$ ordinary coordinates. Suppose that $D$ is
not a cover. Then $C+D$ is indecomposable by the description of its
summands in the first subsection. If $J_{131}=W$, then its multiplicity
in the projective character $W+D$ is $1$ by the entry at $131$. Thus $D$
would be a projective character, necessarily indecomposable since the
only integral vectors $0\le v\le D$ with $v^{\mathrm{t}}Z=0$ are $0,D$.
Consequently $J_{131}=W+D$ and $J_{112}=Y$.
In the ordered list
\[
\begin{gathered}
q(69,2),q(79,2),q(26,6),q(80,2),q(83,2),q(16,8),\\
q(50,3),q(16,16,9,3),p_6(2),q(35,4,9,3),q(16,7),
\end{gathered}
\]
the linear combination with coefficients $(2,1,4,6,-5,-2,-1,-3,-1,-2,2)$ equals $29(C+D)$ modulo the span of $P_1,\ldots,P_{15},F,Y,W+D$. None of the latter contributes to the multiplicity of $C+D$. Indeed $F$ differs from a distinct cover by a combination of $P_4,P_{11},P_{12}$, and $Y,W+D$ are distinct covers in this case. The bounds $c(q,C+D)$ in order are $1,2,3,2,0,1,1,3,1,0,0$. The positive terms therefore contribute at most $28$ copies, a contradiction.

Thus $D$ is a cover. If the part containing $D$ in $A+C+D+E$ includes
$A$ or $E$, then write $v=D+A$ or $D+E$. The part is $v$ or $v+C$.
The multiplicity of this cover in the expansion of $v$ is $1$ since $C$ is already a different cover. For two further relations replace the last character in the list of eleven by $q(74,2),q(47,3),q(88,2),p_1(2),q(94,2)$ in this order. In the resulting list of fifteen, the coefficient vectors for $6(D+A)$ and $6(D+E)$ modulo the span of $P_1,\ldots,P_{15},P_{18},F,Y,W+D,A+B,D$ are respectively
\[
\begin{gathered}
(0,11,0,39,4,0,5,0,-4,-35,3,6,-5,19,-14),\\
(1,4,0,6,1,0,0,0,-1,-5,-3,-1,0,1,-1).
\end{gathered}
\]
All the terms in that span have zero coefficient at the cover. Indeed $Y,W+D$ differ from their covers by multiples of $D$, and $A+B$ omits $162$. Summing the positive coefficients times $c(q,v)$ in each relation gives $3,5$ respectively, both less than $6$. Nor can $C+D$ be a cover, since $C,D$ are distinct covers. Thus $D$ occurs separately.

Suppose that $A+B$ is indecomposable. Denote it by $R$ and let $S=A$ or $A+C$
be the distinct summand forced in the other partition. In the final
two relations for $B,2A$, the span of the other terms is generated by $P_1,\ldots,P_{15},P_{18},D,E,Y,W,F$. The multiplicities of $R,S$ vanish on this span since $E$ or $E+C$ is the remaining part of the partition containing $E$. In the same list of fifteen characters the coefficient vectors for $B,2A$ modulo this span are respectively
\[
\begin{gathered}
(0,-1,0,4,0,0,1,-1,0,-3,1,1,0,1,-1),\\
(0,-1,0,3,0,0,1,0,0,-3,3,2,-1,3,-2).
\end{gathered}
\]
The coefficient of $R$ in $B$ is $1$ and that of $S$ in $2A$ is $2$. Among the projective characters with
positive coefficient in either relation, only the eleventh,
$b(\chi_{74}\chi_2)$, contains $A$ coordinatewise. Its coefficients
are $1,3$, respectively. It would therefore contain both $R$ and
$S$, although $c(b(\chi_{74}\chi_2),A)=1$.
Thus $A,B,D$ are covers and the remaining cover is $E+eC$ with $e$ equal to $0$ or $1$.

The subtractions at $31,34,36$ are made below. The remainder $e'$ has no $32,34,36$
and one $31$, already used by the cover of $r_3$. This excludes these
characters from $J_2$. The character $q=b(\chi_{16}\chi_{17})$ omits
$2,3,4,6,21,31,32,36$ and has one $1$ and one $34$. Only $P_1$ or $J_1$ can
give its $34$, since the contributions of dual pairs in this self-dual product are even.
The equations of Sections~6 and~7 of Appendix~\ref{app:low} give
$\alpha_{34}(q)+\alpha_{34}(P_1)=1$, so $q-P_1$ cannot be a projective character.
This gives the single $34$ in $J_1$.

\subsubsection{Six more covers supported on characters $j\ge148$}
Write $\mathcal{L}=(P_1,\ldots,P_{18},X,F,A,B,D,E,Y,W)$.
The following table gives the $36$ characters before subtraction, with indices $i$ for the remainders $Q_i$ below. Products in the table are projected onto the principal block.
\begingroup\small
\[
\begin{array}{rl@{\quad}rl@{\quad}rl}
21&q(74,2)&49&q(26,5)&104&q(79,2,9,3)\\
22&q(47,3)&50&q(26,6)&111&q(122,2)\\
27&q(81,2)&58&q(59,3)&122&q(126,2)\\
28&q(51,3)&60&q(94,2)&130&q(132,2)\\
31&q(53,3)&62&[31,63,76]\chi_{2}&143&q(25,2,2,5)\\
33&q(83,2)&65&q(102,2)&149&q(25,2,2,6)\\
34&q(16,8)&69&q(81,6,9,3)&2502&[9,22,32]\chi_{4}\\
36&q(55,3)&72&q(101,2)&2509&[4,9,32,96]\chi_{2}\\
40&q(88,2)&79&q(61,3)&2533&[15,37]\chi_{4}\\
42&q(50,3)&86&q(25,5)&2539&[64,97]\chi_{2}\\
43&q(79,2)&93&q(25,6)&2553&[28,29]\chi_{4}\\
46&[34,68,73]\chi_{2}&98&q(161,3,9,3)&2559&[70,87]\chi_{2}\\
\end{array}
\]
\endgroup
These characters are projective by the product rule, using the edges of the Brauer trees where necessary. They omit the trivial character and all six nonreal characters. Subtract the characters in the first line in order, with multiplicities given by the current entries in the second line. Thus $14-2$ and $34-1$ denote differences of entries.
\[
\begin{array}{c|rrrrrrrrrrrr}
 &16&17&X&5&10&13&14&15&F&6&4&1\\
 \hline
 &6&4&3&18&10&21&9&14-2&22&31&36&34-1
\end{array}
\]
The first nine multiplicities follow from the simple heads above. Subtracting $X,F$ in place of the corresponding covers leaves additional copies of $P_{12},P_4,P_{11}$. At $31,36,34$ only the stated columns can now contribute, by the exclusions for $J_2,J_{32}$ and the absence of $J_1$ and the nonreal pairs. Thus the remainders $Q_i$ are projective characters. In the rest of this subsection $Q$ denotes the matrix with rows $Q_i$ in increasing order of $i$.
For
\[
 i=21,22,27,31,33,34,36,43,49,65
\]
the remainders also omit $2,32$. Subtract $P_{11},P_{18},P_2,P_3,P_{12},P_7$ at $62,78,68,93,63,76$. The results omit $73,91,96,119$, so subtract $Y,W$ at $112,131$, leaving any additional copies of $D$. This gives ten projective characters supported on characters of index at least $148$, the rows of a matrix $U$.
Of the twelve covers on this support six are known up to $e$.
Write
\[
 K=(P_8,C,A,B,D,E),\quad
 \rho(v)=(v_{148},v_{158},v_{159},v_{168}-v_{162},
 v_{175}-v_{162},v_{169}+v_{181}-v_{183}).
\]
Then $\rho(K)=0$, and $R=\rho(U)$ has a unimodular minor on rows
$I=(1,2,4,5,8,10)$. Also $K$ has a unimodular minor on
$162,169,172,173,174,187$. Let $M$ be the matrix whose rows are the images
under $\rho$ of the six unknown covers, and $T$ the matrix of
their multiplicities in $U$. From $R=TM$, the matrix $M$
is unimodular and the columns $\ell=Rz$ of $T$ have integral $z$.

Bound each column $\ell$ by comparing multiplicities in linear combinations of projective characters.
For the following $30$ combinations $sQ$, determine $w,b$ by solving $sQ=w\mathcal{L}+bR_I^{-1}U_I$ on ordinary coordinates, extending the second term by zero below $148$. In order the combinations are
$-804Q_{79}+2Q_{98}-48Q_{122}-6Q_{130}+99Q_{149},\allowbreak\hspace{0pt plus 0.8em}3Q_{62}-Q_{104},\allowbreak\hspace{0pt plus 0.8em}-3Q_{62}+Q_{104},\allowbreak\hspace{0pt plus 0.8em}Q_{40}-Q_{42}-Q_{46},\allowbreak\hspace{0pt plus 0.8em}-Q_{40}+Q_{42}+Q_{46},\allowbreak\hspace{0pt plus 0.8em}Q_{62}-Q_{79},\allowbreak\hspace{0pt plus 0.8em}-Q_{62}+Q_{2553},\allowbreak\hspace{0pt plus 0.8em}-Q_{98}+6Q_{2553}+3Q_{2559},\allowbreak\hspace{0pt plus 0.8em}2Q_{42}-Q_{69}+2Q_{2553},\allowbreak\hspace{0pt plus 0.8em}-Q_{79}+Q_{2553},\allowbreak\hspace{0pt plus 0.8em}Q_{98}-6Q_{2553}-3Q_{2559},\allowbreak\hspace{0pt plus 0.8em}26Q_{79}-2Q_{93}+2Q_{122}-3Q_{149},\allowbreak\hspace{0pt plus 0.8em}-2Q_{42}+Q_{69}-2Q_{2553},\allowbreak\hspace{0pt plus 0.8em}Q_{79}-Q_{2553},\allowbreak\hspace{0pt plus 0.8em}6Q_{40}+Q_{58}-6Q_{60}-Q_{111},\allowbreak\hspace{0pt plus 0.8em}-2Q_{50}+Q_{69}-2Q_{2553},\allowbreak\hspace{0pt plus 0.8em}Q_{2502}-Q_{2509},\allowbreak\hspace{0pt plus 0.8em}Q_{62}-Q_{2553},\allowbreak\hspace{0pt plus 0.8em}-Q_{143}+6Q_{2553},\allowbreak\hspace{0pt plus 0.8em}-2Q_{42}-2Q_{62}+Q_{69},\allowbreak\hspace{0pt plus 0.8em}-2Q_{42}+Q_{69}-2Q_{79},\allowbreak\hspace{0pt plus 0.8em}-Q_{86}+Q_{2553},\allowbreak\hspace{0pt plus 0.8em}Q_{40}-Q_{42}-Q_{60},\allowbreak\hspace{0pt plus 0.8em}-2Q_{40}+2Q_{46}+Q_{69}-2Q_{2553},\allowbreak\hspace{0pt plus 0.8em}-Q_{2533}+2Q_{2553},\allowbreak\hspace{0pt plus 0.8em}-Q_{2502}+Q_{2509},\allowbreak\hspace{0pt plus 0.8em}-Q_{72}+Q_{93}+Q_{2559},\allowbreak\hspace{0pt plus 0.8em}Q_{40}-Q_{46}-Q_{2539}+Q_{2553},\allowbreak\hspace{0pt plus 0.8em}Q_{28}-Q_{42}-Q_{46},\allowbreak\hspace{0pt plus 0.8em}-Q_{42}+Q_{50}$.
Taking the multiplicity of an unknown cover annihilates $\mathcal{L}$, since the changes from the stated vectors to the corresponding covers involve only the first $26$ covers. The multiplicity in $sQ$ is therefore $bR_I^{-1}\ell_I=bz$. For every nonzero integral vector $v$ between $0$ and this cover the following inequality holds
\[
 bz\le\sum_i\max(s_i,0)c(Q_i,v).
\]
For an ordinary constituent $h$ of the cover, enumerate $\ell_I$ from $0$ to $U_{I,h}$ and extend by $RR_I^{-1}$. Count the nonzero $\ell$ between $0$ and $U_{\cdot,h}$ before and after the $30$ inequalities with $v=[h]$.
\[
\begin{array}{c|rrrrrrrrr}
 h&148&158&159&162&168&169&175&181&183\\ \hline
 \text{before}&7&11&59&19&109&327&833&359&2302\\
 \text{after}&3&10&21&13&45&53&536&1&101
\end{array}
\]
Express the columns of $U$ at $148,158,159$ as nonnegative integral combinations of their respective lists. For a summand $k\ell$ require the inequalities with $v=k[h]$. For each $\ell$ also require them with $v$ given by its three coefficients together and zero elsewhere. Take the union of the sets of columns used, counting each union once. Here and below require linear independence and, for six columns, determinant $\pm1$ for the corresponding $z$ columns. There are $2,29,84$ sets of sizes $3,4,5$ respectively.

At $162,168,175$ subtract the same column of multiplicities of $D$, bounded by these three columns and the column at $189$. The remainder at $162$ lies in $R\Z^6$, so is $0$ or one of the $19$ columns before the inequalities. This gives $20$ choices for the subtraction. Express the three remainders separately as above, using $v=k[h]$ for each summand. Adjoin the columns used to the earlier sets and again count each union once. This gives $57$ sets of size $5$ and $2152$ of size $6$. A missing sixth column must come from one of the last lists for $169,181,183$, since otherwise the corresponding row of $M$ would vanish.

Completing the sets this way gives $5325$ bases.
Invert the matrix with the six columns $z$ to recover $M$.
For each row $m$ of $M$ form a lower bound $v$ on the ordinary
multiplicities. Take the first three entries of $m$ at $148,158,159$
and set $v_{162}=\max(0,-m_4,-m_5)$, $v_{168}=v_{162}+m_4$,
$v_{175}=v_{162}+m_5$, $v_{183}=\max(0,-m_6)$, with zeros elsewhere.
Require $v\ge0$ and, for $v\ne0$, the $30$ inequalities above.
For the matrix with these rows $v$ require that its product on the
left by $T$ be bounded by $U$. This leaves $1346$ bases.

For each $(\ell,m)$ enumerate the entries at the six columns of the minor of $K$ from $0$ to $\min_{\ell_i>0}\lfloor U_{i,h}/\ell_i\rfloor$ at $h$. These entries and $\rho(v)=m$ determine $v$ among the vectors supported on the sixteen characters and annihilating $Z$. Indeed this space has dimension $12$, and the six rows of $K$ form a basis of the kernel of $\rho$ in it. Start with $mR_I^{-1}U_I$ and add a combination of $K$ using its minor. Require the same bounds at every entry and the $30$ inequalities at $v$. Impose the equations for omitted characters simultaneously on $v$, on $U_i-\ell_i v$ for $\ell_i>0$, and on $P_1,\ldots,P_{18},A,B,D$. Nine bases admit a choice for each row.

For each basis combine the six lists of possible rows into matrices $N$. Express $U-TN$ in $P_8,C,A,B,D,E+eC$, requiring nonnegative integral coefficients. Impose the equations for omitted characters on the six rows of $N$ and $E+eC$ together with the same $21$ covers. There are $261$ possibilities up to permutation of the six rows, counting the choice of $e$.

Adjoin the identity for $2Q_{50}+2Q_{2553}-Q_{69}$, obtained as for the first $30$. Now $s$ is the matrix of the $31$ combinations in order. For each possibility and each of the three choices of $(t,u)$ let $B'$ have rows
\[
 P_8,C,A,B,D,E+eC,Y+uD,W+tD
\]
followed by the six rows of $N$ in lexicographic order of their increasing lists of ordinary constituent indices, repeated according to multiplicity. Let $L$ be the matrix of their multiplicities in $Q$. The identities determine $sL$ by expressing $sQ$ in the first $32$ covers. Replacing the covers at $19,20$ by $X,F$ does not alter the coefficients sought. Require
\[
 (sL)_{ij}\le\sum_h\max(0,s_{ih})c(Q_h,B'_j).
\]
Since $L\ge0$ and $LB'\le Q$, it follows that
\[
 \langle A',sL\rangle\le\langle B'',Q\rangle
 \quad\text{if}\quad B''\ge0,\qquad s^{\mathrm{t}}A'\le B''(B')^{\mathrm{t}},
\]
where the pairing is the sum of products of corresponding entries. Use each of the following inequalities whenever this matrix condition holds. Write $a_{ij}=(sL)_{ij}$.
\[
\begin{aligned}
 a_{20,3}+a_{20,9}+a_{20,14}-a_{9,j}&\le (Q_{69})_{189}\qquad(j=12,11),\\
 a_{20,2}+a_{20,9}&\le (Q_{69})_{187}.
\end{aligned}
\]
The individual bounds exclude $312$ of the $783$ cases and the last three conditions exclude a further $84,18,24$, in order. There remain $115$ possibilities, each allowing all three choices of $(t,u)$. Reordering the six rows gives the following expressions. All variables are binary except that initially $0\le n\le2$.
\[
\begin{array}{lll}
 H_1=Z_1+aC,&H_2=Z_2+bC+cD,&H_3=Z_3+dC,\\
 H_4=Z_4+fZ_2+nC,&H_5=Z_5+gZ_2,&H_6=Z_6+lZ_2+mZ_5.
\end{array}
\]
Substitution gives $b,c\le g$, $b+d+e\le1$, $f+g\le1$, so $bf=0$. The remainder of the projection of $[29,70]\chi_2$ is
\[
\begin{aligned}
 &P_2+C+2D+W+Z_2+Z_4\\
 &\qquad=P_2+(W+tD)+H_4+(1-f)H_2+(1-b-n)C+(2-t-(1-f)c)D.
\end{aligned}
\]
Thus $b+n\le1$. This leaves $85$ tuples and hence $255$ cases.

\subsubsection{Bounds for the remaining covers}
Take $P_1,\ldots,P_{18}$ and the fourteen sums numbered $19$ to $32$ in the theorem, followed by these $13$ virtual characters.
\[
\begin{gathered}
[119,168,175], [96,169,172], [91,159,173], [73,148,162,169],\\
[32,148,158,189], [2,14,68,158,162,169], [71,62,148,169], [72,62,148,169],\\
[89,148,158], [90,148,158], [44,62,189], [45,62,189], [1,34,173].
\end{gathered}
\]
All $45$ vectors annihilate $Z$. Omitting columns $62,63,68,76,78$ gives determinant $-1$. The changes from the first $32$ vectors to the corresponding covers are unitriangular. For the other thirteen the first index gives an entry $1$ of the corresponding cover. To see that each difference is an integral combination of earlier vectors, let $H_0$ be the set of indices $h\ge148$ and $R_0$ the set of indices $h>6$ of real-valued characters. In order, sets $S$ containing the supports of the first five differences are
\[
\begin{gathered}
 H_0,\quad H_0,\quad H_0\cup\{96,112,119,131\},\quad
 H_0\cup\{91,96,112,119,131\},\\
 R_0\setminus\{9,10,14,18,21,22,32,36\}.
\end{gathered}
\]
Use $R_0$ for the next five, $R_0\cup\{89,90\}$ for the next two and all indices except $1$ for the last. Here $J_2\le Q_{2509}$ since its multiplicity is $1$, and $Q_{2509}$ omits the nonreal characters. For each $S$, counting the earlier vectors supported on $S$ gives $|S|-\operatorname{rank} Z_S$, with $Z_S$ the restriction to these rows. They are independent and span the kernel on this support over the rationals. Their integral span is saturated by the minor above. Hence all changes are unitriangular. The virtual characters can be used in expansions provided that the calculation includes the contributions of every later vector.

Let $M$ consist of the twenty vectors in positions $2,3,7,8,9,11,12,18,21,\ldots,32$ before the changes to the corresponding covers. The possible summands of the remainders $Q_i$ are
\[
 \mathcal{J}=(J_2,J_{32},J_{73},J_{91},J_{96},J_{119})
\]
and the twenty corresponding covers, by the characters already removed and the omitted constituents. The latter covers are nonnegative integral combinations of the rows of $M$. The projection
\[
 p(q)=(q_2,q_{32},q_{73}+q_{62}-q_{68},q_{91},q_{96},q_{119})
\]
kills $M$. Write $G'=p(Q)$. For $I=(2509,62,2559,46,58,50)$ the rows of $G'_I$ are
\[
 e_1+e_5,\quad e_2+e_4+e_5,\quad e_3+e_6,\quad e_4,\quad e_5,\quad e_6
\]
in the standard basis. Since $G'_I$ is an integral matrix times $p(\mathcal{J})$, both factors are unimodular. With $V=p(\mathcal{J})^{-1}\mathcal{J}$ one has
\[
 Q=G'V+BM,\quad B\ge0,\qquad U=(G'_I)^{-1}Q_I,\quad Q=G'U+LM.
\]
Thus $V=U-KM$ and $B=L+G'K$ for integral $K=(G'_I)^{-1}B_I$. To compute $L$ from $Q-G'U$ use the unimodular minor of $M$ on
\[
\begin{gathered}
 62,63,68,76,77,78,112,131,148,158,\\
 159,162,168,169,172,173,174,175,181,183.
\end{gathered}
\]
Since $Q-BM$ is the contribution from $\mathcal{J}$, the inequalities $B\ge0$ and $BM\le Q$ give
\[
 -G'K\le L,\qquad G'KM\le Q-LM.
\]
To verify the bounds below write these scalar inequalities as $A_0 z\le b_0$, with the $120$ entries of $K$ arranged in a column $z$. For each upper bound $v z\le n$ solve the following system over the rationals.
\[
 y\ge0,\qquad y A_0=v,\qquad y b_0\le n.
\]
The resulting nonnegative linear combination gives the bound. For a lower bound change signs.

The remainder $Q_{2509}$ omits $73$, as does $e'$ above. Thus among the covers in $\mathcal{J}$ it contains $J_2$ once and at most one $J_{96}$, with no others by its entries at $32,91,119$. The coefficient of $Q_{69}$ at $32$ is $2$, those at $2,73$ vanish, and its third projection
coordinate is zero. Thus $J_{32}$ omits $73$. Since the only other possible summands from $\mathcal{J}$ are $J_{91},J_{96},J_{119}$, whose third coordinates vanish, the third coordinate of $J_{32}$ vanishes too.

Now among $\mathcal{J}$ only $J_{73}$ can contribute to the third coordinate in the last five rows of $G'_I$. Thus $Q_{50},Q_{58},Q_{46}$ contain respectively $J_{119},J_{96},J_{91}$ once and no other cover in $\mathcal{J}$, by the entries at $91,96,119$. In particular $J_{91}$ omits $96,119$. Similarly $Q_{2559}$ contains $J_{73}$ and possibly one $J_{119}$. The second row of $G'_I$ gives $J_{32}$ once with at most one $J_{91}$ and one $J_{96}$. Hence
\[
 V=(J_2-\eta J_{96},J_{32}-\alpha J_{91}-\beta J_{96},
 J_{73}-\epsilon J_{119},J_{91},J_{96},J_{119}),
\]
where all corrections are binary. For the last four rows, indexed by $h=73,91,96,119$, the bounds on $K$ are given as follows. Write $V_h=v_h+\sum_j n_jM_j$ and take the constant terms
\[
\begin{aligned}
 v_{73}&=[73,148]-2[159]-3[162,168]-[169,172,173]\\
       &\qquad-4[175]-3[187,189,192]-2[194],\\
 v_{91}&=[91,172]-[187],\\
 v_{96}&=[96]-[148]-4[159]-3[169]-2[173,174]\\
       &\qquad-[183]-5[187]-6[192]-4[194],\\
 v_{119}&=[119,168,175]-[159,187,192].
\end{aligned}
\]
The $n_j$ range from $0$ to the indicated upper bounds, with all other entries $0$.
\[
\begin{array}{c|l|l}
 h&M_j&\text{upper bounds}\\ \hline
 73&C,B,D,W,Z_2,Z_5,Z_6&2,1,8,2,4,1,2\\
 91&C,D,W,Z_6&1,5,1,1\\
 96&C,B,D,E,Z_2,Z_3,Z_4,Z_5,Z_6&3,2,3,2,4,1,1,2,4\\
 119&C,D,Z_2,Z_6&1,3,1,1
\end{array}
\]
To verify these intervals apply the preceding system of linear equations and inequalities to both signs of each entry of $K_h$. Its upper bounds are the coefficients of $U_h-v_h$ in $M$, and subtracting the listed maxima gives its lower bounds. Apply the same system to the entries of $V_{73}=U_{73}-K_{73}M$ at $159,173,187,192,194$. Lower and upper bounds there are $(-1,0,-1,-2,-1)$ and $(3,1,1,4,4)$.

These last bounds leave $2376$ of the $4860$ choices at $73$. Use all of them, including those with negative entries, for the correction by $J_{119}$. At $91,96,119$ require nonnegativity among $48,43200,32$ choices respectively. At $73$ there are $630$ nonnegative choices without correction and $2682$ distinct nonnegative sums on adding one of the $20$ nonnegative choices at $119$. Imposing the determinant equations for omitted characters gives
\[
\begin{array}{c|rrrr}
 &73&91&96&119\\ \hline
\text{before imposing the equations}&3312&36&5968&20\\
\text{after imposing the equations}&1566&24&2440&16 .
\end{array}
\]
The determinant conditions include the equations for the omitted characters of the first
$18$ and of $A,B,D,E+eC$. Either $e$ gives the same enlarged system over the field of order $2$.
Every listed $J_{73}$ contains $119$. Also
$p(Q_{2553})=(0,1,0,1,1,0)$, and no candidate for $J_{91}$
or $J_{96}$ is at most $Q_{2553}$ in every coordinate.
The remainder obtained from $P_{16}\chi_2$ by subtraction has
projection $(1,0,0,0,0,0)$. Hence $\epsilon=\alpha=\beta=1,\eta=0$.
For $q$ in the span of $\mathcal{J}$ and $M$ write $w=q_{73}+q_{62}-q_{68}$. The multiplicities on $\mathcal{J}$ are
\[
 F(q)=(q_2,q_{32},w,q_{91}-q_{32},q_{96}-q_{32},q_{119}-w).
\]

Set $I=(P_2,P_3,P_7,P_{11},P_{12},P_{18},D)$.
Among the rows of $M$ only those in $I$ are bounded coordinatewise by $Q_{2553}$. Consequently
$J_{32}=Q_{2553}-vI$ with
\[
 (1,5,3,42,40,0,0)\le v\le(1,12,8,46,43,3,1).
\]
Indeed $73$ gives $v_1=1$. The upper bounds follow at $162,158,62,63,175,189$.
The remainder from $q(104,2)$ after removing the same twelve contributions has $J_{32}$ once and only
$4,3$ copies of $62,63$. The character $Q_{69}$ contains two
copies each of $J_{32}$ and $J_{119}$, and
$Q_{69}-2Q_{2553}-2J_{119}$ has coefficients
$-2,-10,-6$ on the first three elements of $I$ for every listed $J_{119}$.
These inequalities give the stated lower bounds on $v$. Enumeration leaves $4704$ nonnegative choices for $J_{32}$ and $3936$ satisfying the determinant equations. Since $F(Q_{98})=(0,6,3,0,0,0)$, the coordinates of $Q_{98}-6Q_{2553}-3J_{73}+6vI$ in $M$ must be nonnegative, hence remain so on replacing $v$ by its upper bound. This leaves $288$ possibilities for $J_{73}$.

Repeat the calculation with $F(Q)$ in place of $G'$, adjoining the remainder from $P_{16}\chi_2$ to $Q$ and using the same six rows for the minor. Recompute $U,L$ as above. Now $V=\mathcal{J}$, so the inequalities to use are $-F(Q)K\le L$ and $KM\le U$.
For the rows of $K$ corresponding to $2,96$, respectively, the lower and upper bounds in the order of $M$ are
\begingroup\small
\[
\begin{array}{rl}
2&(0,0,0,-2,-4,0,0,0,-2,-2,-2,-3,0,0,-3,-2,0,0,-2,-1),\\
 &(0,0,1,-1,-2,0,1,0,-1,-1,1,-2,1,1,-2,0,0,0,-1,1),\\
96&(0,0,0,7,9,0,0,0,8,9,0,4,0,0,9,3,3,1,4,1),\\
 &(0,0,0,7,12,0,0,0,8,11,3,5,0,0,9,6,4,2,6,5).
\end{array}
\]
\endgroup
Use the same system of linear equations and inequalities over $\mathbb{Q}$ on each signed coordinate. At $2,96$ there are respectively $110592,23040$ choices, leaving $4064,2988$ after nonnegativity and $864,1304$ after imposing the determinant equations.

Finally take any one representative from each list to form a matrix $B'$. For each of the $255$ cases write the six covers under consideration as $B'+sM'$, where $M'$ consists of the actual twenty covers in that case. Express $Q-F(Q)B'=TM'$ for all $37$ rows. Then $F(Q)s\le T$ by nonnegativity of cover multiplicities. Check each choice for one row of $s$ using the coordinatewise minima for the other five, which gives a necessary condition since $F(Q)\ge0$. Repeat with the reduced lists until unchanged. The unions over all cases have sizes
\[
 864,\quad3936,\quad288,\quad24,\quad616,\quad16.
\]
Only these lists of possible characters are used. In particular with
$R=J_{73}$, $S=J_{119}$, $J=J_{91}$ this gives
\[
\begin{array}{rl}
 R=&[73,119,148,168]+rC+jD+x'W+yZ_2+zZ_5,\\
 S=&[119,168,175]+iD+sC+kZ_2,\\
 J=&[91,159,172,192]+i'D+j'C+k'W.
\end{array}
\]
The upper bounds on these nonnegative coefficients in order are
$(1,5,2,3,1),(3,1,1),(5,1,1)$.

\subsection{Homomorphisms between projective lattices}
For projective lattices $P,L$ in the principal block use the perfect
pairing of $\Hom(P,L)$ with $\Hom(L,P)$ of Section~7 of
Appendix~\ref{app:low}. Its value is the trace of the composite
for the symmetrising form on $\OO G$ given by the coefficient of $1$.
Over the fraction field this trace on endomorphisms is
$\pi^{-2}\sum_h w_h\operatorname{tr}_h$, where
$w_h=\pi^2\chi_h(1)/|G|$ is a unit by Section~1 of the same appendix
and $\operatorname{tr}_h$ is the trace on the multiplicity space of $\chi_h$.

This subsection uses only covers with real ordinary constituents,
each with at least one constituent of multiplicity $1$. The real
constituents have Frobenius--Schur indicator $+1$. Each such cover
is self-dual by linear independence of projective characters, so
choose an invariant symmetric form giving an isomorphism
with its dual by Section~6 of Appendix~\ref{app:low}. On a constituent
of multiplicity $1$ the scalar of any integral endomorphism is
integral over $\OO$, hence in $\OO$. The scalars on all such
constituents have the same reduction since the endomorphism
ring has residue field $k$.

Consider diagonal endomorphisms supported on a set of constituents of multiplicity $1$. Every tuple of scalars in $\pi\OO$ with weighted sum in $\pi^2\OO$ gives such an endomorphism. Pairing with an arbitrary endomorphism gives an integral trace by the common residue condition, so this follows from perfectness. If there is a further constituent of multiplicity $1$ outside the set, then the conditions are also necessary, by the common residue and the trace. In particular a multiple of $\pi$ on one projection can be balanced by a multiple on another.

\subsubsection{Projection and factorisation}
Fix an ordinary character $h$ and the invariant form used to define $\alpha_h$. Let $P,L$ be distinct covers as above, with $h$ occurring once in $P$ and $m>0$ times in $L$. Write $b_P$ for the scalar multiplying this form on the summand of $P$ at $h$, and $\beta$ for the form on the multiplicity space in $L$. Write $U_P$ for the projection of $\Hom(P,L)$ onto this space, and $U_P^0$ for the sublattice obtained from maps supported only at $h$. Then
\[
 U_P^0=\pi^2 b_P U_P^\sharp,\qquad
 \beta(U_P,U_P)\subseteq \pi b_P\OO,\quad
 \pi U_P\subseteq U_P^0.
\]
Here $\sharp$ denotes lattice duality for $\beta$. Taking adjoints gives $\beta(U_P,-)/b_P$ for the projection of $\Hom(L,P)$. Trace duality against this projection gives the formula for $U_P^0$. Every endomorphism of $P$ factoring through $L$ is radical, so its scalar at $h$ lies in $\pi\OO$. This gives the inclusion for $\beta(U_P,U_P)$, whence $\pi U_P\subseteq U_P^0$. In particular $\beta/(\pi b_P)$ induces a nonsingular form on the quotient, since its radical modulo $\pi$ on $U_P$ has inverse image $U_P^0$.

Write $d_P(h)=\dim_k U_P/U_P^0$. This is the length of the quotient and is at most $m$. In a basis of $U_P$ the formula for $U_P^0$ gives
\[
 d_P(h)=m(2+v(b_P))-v(\det\beta)
 \equiv \alpha_h(L)+m\alpha_h(P)\pmod{2},
\]
where $v$ is the valuation with $v(\pi)=1$.
For $m=1$ write $\delta_{PL}=d_P(h)$. The least valuation
of a nonzero projection of a map $P\to L$ is
\[
 e_{PL}=\tfrac12(2-\delta_{PL}+v(b_P)-v(b_L)).
\]
A projection attaining the minimum generates the fractional ideal $\pi^{e_{PL}}\OO$. If the length is $0$, this ideal occurs as a direct summand of $\Hom(P,L)$. If the length is $1$, then a map attaining the minimum cannot factor through a third cover in which the constituent occurs once. Indeed $e_{PM}+e_{ML}\ge e_{PL}+1/2$ for such a cover $M$, so the increase is at least $1$. A radical endomorphism of either $P$ or $L$ also raises the valuation.

Suppose there are just two common constituents, both of multiplicity $1$ in both covers, and both quotients have length $1$. Modulo $\pi$ in the two fractional ideals, the image of $\Hom(P,L)$ projects onto both lines and contains neither line. Indeed it contains $\pi$ times each ideal separately, but no generator of either supported there. Thus its image is the graph of a nonzero scalar. A map attaining both minima generates $\Hom(P,L)$ over the endomorphism ring of the source if the source has a third constituent of multiplicity $1$. After a scalar multiple of the map, either coordinate can be varied independently by a multiple of $\pi$ in its ideal, by balancing at that third constituent.

If the target has such a third constituent, then composing the chosen map $P\to L$ with all maps $L\to P$ gives all diagonal maps on the target supported on this pair. The minimum valuations of the products at both constituents are $1$, and composing with maps $L\to P$ supported on a single constituent gives every multiple of $\pi^2$ there. Modulo these latter maps the weighted sum condition leaves a line. On a connected graph of constituents of multiplicity $1$, these pairs generate all tuples divisible by $\pi$ with weighted sum in $\pi^2\OO$ if the graph has at least two vertices. Eliminate leaves of a spanning tree successively and use the last edge for the remaining pair.

For $m=1$ the least exponent for maps $P\to L$ supported only at $h$ is $e_{PL}+\delta_{PL}$. Suppose a third cover $M$ has $h$ once, the three supports intersect only at $h$, and a chosen map $M\to L$ on two common constituents attains the minimum at $h$ with $\delta_{ML}=1$. If $\delta_{PM}+\delta_{PL}=1$ there, then
\[
 e_{PM}+e_{ML}=e_{PL}+\delta_{PL}.
\]
Thus all maps $P\to L$ supported only at $h$ factor through that map. The calculations of these lengths modulo $2$ use the equations at omitted characters and allow repetitions elsewhere.

\begin{Appperiodlemma}\label{ap:period:lem:omit}
Let $P,L$ be distinct covers and $N$ a direct sum of covers different from $L$, all as in this subsection. Suppose that all maps $P\to L$ factor through a fixed map $N\to L$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $h$ be a common constituent of $P,L$ occurring once in $P$ and at most once in each summand of $N$. If $P$ is not a summand of $N$, then
\[
 U_P=U_P^0=\sum_{M}\pi^{e_{PM}}U_M,
\]
where $M$ ranges over the summands of $N$ containing $h$.
The equality still holds on adding the terms for any further covers $M$ distinct from $P,L$ in which $h$ occurs once.
\item Suppose that no constituent of $P$ is repeated and that every common constituent of $P,L$ occurs at most once in each summand of $N$. If $P$ occurs $a$ times in $N$, with $a\ge0$, then at most $2a$ of the $d_P(h)$ are odd.
\end{enumerate}
\end{Appperiodlemma}

\begin{proof}
Fix $h$ as in (i) or (ii). The contributions through summands different from $P$ are totally isotropic
modulo the lattice of maps supported on that constituent in each projection. Indeed the product
$P\to M\to L\to M'\to P$ has valuation at least $2$ there.
For $M\simeq M'$ the middle composite is radical, and the two
outer valuations sum to at least $1$. For $M\not\simeq M'$ apply the
exponent formula to the three steps via $M,M'$ and round up $3/2$.
This is isotropy for the nonsingular form over the residue field induced by
$\beta/(\pi b_P)$.
If $P$ is absent from $N$, then the whole quotient $U_P/U_P^0$ is
totally isotropic and hence zero by nonsingularity. Factorisation
gives one inclusion in the formula for $U_P$ and composition of
arbitrary maps through $M$ gives the reverse inclusion.
For the last assertion consider the image of $\Hom(P,L)$ in the direct sum of the quotients $U_P/U_P^0$ over the common constituents. It is its own orthogonal complement for the sum of the forms $\beta/(\pi b_P)$ with weights $w_h$. Indeed orthogonality to this image means exactly that a lift to the direct sum of the $U_P$ pairs integrally under the trace with all adjoints, hence is in $\Hom(P,L)$. Thus the dimension of the image is $\sum_h d_P(h)/2$. The summands
different from $P$ contribute at most $\sum_h\lfloor d_P(h)/2\rfloor$.
Each copy of $P$ contributes at most one more dimension since the
residue of an endomorphism is the same on all its constituents of multiplicity $1$.
The difference of the two sums is half the number of quotients of odd length
and is at most $a$.
\end{proof}

Suppose a kernel is the intersection of a lattice with a sum of full isotypic spaces over the fraction field. The maps into the kernel are exactly the maps into the lattice supported on these spaces. If projection onto each part of a partition of this support takes every component of a surjection onto the kernel to an integral map, then each projection preserves the kernel by surjectivity. Such a nontrivial partition is impossible for an indecomposable kernel.

To show that chosen maps generate a kernel it suffices to factor every component of a minimal projective cover through them. A component factoring through a different indecomposable projective gives zero on the corresponding simple head. Take projective covers over $\OO G$. Reduction preserves minimality, and projective summands modulo $\pi$ lift by projectivity and split by relative injectivity on lattices. For an indecomposable nonprojective reduction the next minimal syzygy is again indecomposable and nonprojective by the stable syzygy equivalence over $k$. For an exact sequence $0\to K\to P\to L\to0$ with $P$ projective and no nonzero projective summand in $L$, the dual map $P^\vee\to K^\vee$ is a projective cover. Indeed the injective hull of the reduced kernel splits off the reduced middle term, and a complement would give a projective summand of the quotient.

\subsection{Restriction to a cyclic subgroup and periods}
For each leaf $i=5,7,8,11,12,20$ let $L_i$ be a lattice with
character $\chi_i$. The projective corresponding to the incident edge
lifts over $\OO$. The leaf character occurs once and has degree
different from that at the other end. It is therefore fixed by
the Galois group over $\operatorname{Frac}\OO$, and its Schur
index divides $1$. Since its reduction is simple, scaling an
ordinary isomorphism with the dual to have nonzero reduction
proves self-duality.

Each $L_i$ has vertex $Q$ up to conjugacy. Indeed it is relatively projective for a defect group of order $11$, and its degree is not divisible by $121$. The only indecomposable lattices for $Q$ over $\OO$ are the trivial, cyclotomic and regular lattices. To see this use
\[
 \OO Q=\OO\times_k\OO[\zeta_{11}].
\]
Each projection of a lattice has a basis over the corresponding valuation ring. The lattice contains the direct product of these projections multiplied by the respective maximal ideals. Its image modulo this product has surjective projections and hence is given by an isomorphism of two quotients of the residue spaces. Choosing bases splits this isomorphism into lines, giving copies of the regular lattice in addition to the two separate types.

By the Mackey formula applied to induction of a source, every indecomposable nonprojective summand on restriction to $Q$ is conjugate to the source. Its trace at a generator $x$ is $1$ for the trivial type and $-1$ for the cyclotomic type. The traces for $i=5,7,8,11,12,20$ are respectively $66,99,176,55,110,22$, so all six lattices have trivial source. They are summands of $\OO[G/Q]$. Since $L_2,L_3,L_4$ restrict to sums of copies of $\OO$ and $\OO Q$, the tensor identity shows that the products with any of these three are summands of permutation lattices induced from $Q$, with vertices contained in $Q$ up to conjugacy.

Write $N=\Norm_G(Q)$ and $\Gamma=N/Q$. By Brou\'e's correspondence~\cite[Theorem~3.2(3), pp.~405--406]{Broue85} the Brauer quotient gives a bijection from the indecomposable trivial source lattices of vertex $Q$ to the indecomposable projectives over $k\Gamma$, up to isomorphism. This accounts for every nonprojective indecomposable summand here, up to conjugacy. The principal block projects to the principal block of $H$ on this quotient by Brauer's third main theorem~\cite[Theorem~6.3.14]{Linck} and $\Cent_G(Q)=Q\times H$.

For any lattice $L$ whose restriction to $Q$ is a sum of copies of $\OO$ and $\OO Q$, its Brauer quotient on reduction is
\[
 \widehat{\mathrm{H}}^0(Q,L)=L^Q/\operatorname{Tr}_1^Q L.
\]
Indeed the two constructions agree on both kinds of summands by reduction of fixed points. Its Brauer character at an $11$-regular $z\in H$ is the trace at $xz$. Split into $z$-eigenspaces over $\OO$ and use that projective $\OO Q$-summands have trace $0$ at $x$. The order of $xz$ is $11|z|$ and $\Cent_G(xz)=Q\times \Cent_H(z)$ by coprimality. For each of the thirteen regular classes of $H$, all Monster classes with these two numbers give the same values on the principal ordinary characters.
To determine the Brauer tree of the principal block of $H=M_{12}$,
it suffices to use its ordinary characters $\psi_i$ in CTblLib order~\cite{CTblLib}. The principal block has indices $1,4,5,6,7,13,14$ and six different degrees, so the inertial index is $5$. The two characters of degree $16$ are conjugate at the exceptional vertex. All vertices lie on the real stem~\cite[\S4.1.2, p.~2838]{ar170107097}. The character $\psi_2$ has defect $0$. Its products with $\psi_2,\psi_7,\psi_6$ project to the pairs of degrees $(1,54),(54,144),(144,120)$ respectively. Each pair is an edge since neither single degree is divisible by $11$. The vertex of degree $1$ is a leaf by positivity of simple dimensions. The path therefore continues from $120$ through $45,(16,16)$ since $11\nmid120+2\cdot16$.

The five simple modules in order along the path have dimensions $1,53,91,29,16$. In particular the restrictions of $\widehat{\mathrm{H}}^0(Q,L_i)$ to $H$ for $i=1,2,3,4,6$ are simple of dimensions $1,16,29,53,91$, respectively. Indeed on the regular classes, comparing $\chi_i(xz)$ as above gives in order
\[
 \psi_1^\circ,\quad \psi_4^\circ,\quad
 (\psi_{13}-\psi_{14}+\psi_7-\psi_1)^\circ,\quad
 (\psi_7-\psi_1)^\circ,\quad
 (\psi_{14}-\psi_7+\psi_1)^\circ.
\]
These are the simple Brauer characters by successive subtraction on the tree.

Each simple is $\Gamma$-invariant since its dimension is unique in the block. It extends to $\Gamma$ since the quotient $\Gamma/H$ is cyclic. The extensions are permuted regularly by the ten linear characters of $\Gamma/H$. Inducing its projective cover from $H$ gives the ten covers of the extensions once each by reciprocity. Their restrictions are isomorphic by twisting, and the restriction of the induced module is ten copies of the original cover. Hence each restricts to that cover.
For a choice of self-dual extension, duality on the ten extensions corresponds
to inversion on these linear characters. There are exactly two
self-dual extensions in this case. They differ by the character of
order $2$, called the sign character.

Use the following products with principal projection understood.
The third column gives the multiplicities of the projective covers on restriction of the Brauer quotient to $H$, indexed by the dimensions of their simple heads. Write
\[
 O_0=[6,10],\quad T_0=[9,18,22],\quad X_0=[4,9],
 \quad X'_0=[10,21],\quad I_0=[3,18],\quad D_0=[2,14].
\]
\[
\begin{array}{c|c|l}
\text{notation}&\text{product}&\text{dimensions of heads}\\ \hline
G_0&7\cdot2&29,53,91\\
H^*_0&8\cdot2&29,53,3(91)\\
 &11\cdot2&91\\
U_0,V_0&12\cdot2,\ 20\cdot3&2(91)\\
U^*_0&12\cdot3&2(29),2(53),2(91)\\
V^*_0&20\cdot4&2(53)\\
R^*_0&O_0\cdot2&16,29,3(53),4(91)
\end{array}
\]
The dot denotes the ordinary product. To compute the third column take scalar products with the fifty principal ordinary characters and evaluate the resulting sum at $xz$ as above. Express these values in the five sums of ordinary Mathieu characters at the ends of the edges, counting both exceptional characters at their vertex. For $O_0,T_0,X_0,X'_0,I_0,D_0$ the resulting characters of $H$ are those of the projective covers of simples of dimensions $91,91,53,53,29,16$, respectively.

For an individual summand enumerate the ordinary characters bounded by the projected product, allowing each multiplicity from $0$ to its value in the product. Compare their values at all $xz$ with the required Mathieu projective character. In particular
\[
 G_0=[3,4,6,9,10,18],\qquad H^*_0=[3,4,6,6,9,9,10,10,18,18,22].
\]
In both products the only possibilities for $29,53$ are $I_0,X_0$ respectively. In $G_0$ the only possibility for $91$ is $O_0$. Thus $G_0=I_0+X_0+O_0$. The product with $11$ is $T_0$ and has no smaller character giving the same values for $91$. In each product a summand whose corresponding projective cover over $H$ occurs once is self-dual, since the product is self-dual and the corresponding simple of $H$ is self-dual. In particular $O_0,T_0$ give two different self-dual choices over $91$, distinguished by their ordinary characters. The argument below proves that the two occurrences of each of $I_0,X_0$ give isomorphic lattices.

For the leaves $12,20$ the Brauer quotient is indecomposable projective over $k\Gamma$. Its restriction to $H$ lies in blocks of defect $0$ since the nonprincipal Brauer idempotents are orthogonal to the principal one and all other blocks of $H$ have defect $0$. Thus the restriction is semisimple. Averaging an $H$-splitting over $\Gamma/H$ proves semisimplicity over $k\Gamma$, hence simplicity. The dimensions are $110,22$. A constituent over $H$ has multiplicity $1$ by cyclicity of its inertia quotient. The available dimensions are $11,55,66,99,176$, with only two simples of dimension $11$. Consequently both orbits have size $2$.

The sign character is trivial on the inertia group, so twisting by it fixes these simple quotients by Clifford theory. It therefore fixes the Brauer quotients of their tensor products after principal projection. Indeed the Brauer quotient commutes with tensor product here, as is seen on the copies of the trivial and regular modules on restriction to $Q$, and the projection acts by the principal idempotent of $H$. For a projective cover occurring twice on restriction to $H$ the two extensions must form a pair interchanged by this twist and preserved as a pair by duality. There is exactly one such pair. On the five pairs, indexed by $\Z/5\Z$, duality acts as $j\mapsto a-j$ for some $a$ and has a unique fixed point. At $91$ this pair consists of the two self-dual choices already found, so the nonprojective part of $U_0,V_0$ is $O_0+T_0$. Ordinary subtraction gives $U_0=O_0+T_0+P_5$. The pairs over $29,53$ contain the self-dual choices $I_0,X_0$, so $U^*_0$ contains $I_0$ and $V^*_0$ contains $X_0$.

Using $O_0$ from $G_0$ gives
\[
 R^*_0=[2,3,4,4,6,6,6,9,9,9,10,10,10,10,14,18,18,21,22].
\]
The only possibilities for $16,29$ are $D_0,I_0$, respectively. After subtracting both, the only possibilities for $53$ are $X_0,X'_0$ and for $91$ are $O_0,T_0$. No nonzero ordinary character bounded by $R^*_0$ vanishes on all $xz$, so no projective summand occurs. Ordinary subtraction gives
\[
 R^*_0=D_0+I_0+2X_0+X'_0+3O_0+T_0 .
\]
Here equality of ordinary characters alone need not give isomorphism of lattices. Each indecomposable summand of a permutation lattice remains indecomposable on reduction, since endomorphisms lift on the full permutation lattice by the basis of orbit sums and hence lift on the summand. For $[4,9]$ and $[6,10]$ the composition factors are $a,a,b$ where the covers of $a,b$ are respectively $P_{17},P_{14}$ in the first case and $P_{16},P_{10}$ in the second. Write $P_a$ for the cover of $a$. Both head and socle contain $a$. Indeed $4,6$ respectively force $P_a$ in the projective cover and in the cover of the dual, since $r_4,r_6$ are simple. The socle lies in the radical by indecomposability, so at least one end consists of $a$ alone. A quotient of $P_a$ with this ordinary character is unique up to isomorphism, since $P_a$ has no repeated constituent and the kernel is the saturated intersection with the complementary ordinary constituents. Apply the same argument to the dual for a simple socle. The self-dual summands in $G_0$ thus determine precisely $X_0,O_0$, including their repeated occurrences.

The remaining $X'_0$ occurs once in $R^*_0$, so is self-dual and gives the other self-dual choice over $53$. Likewise the single $T_0$ there is the self-dual choice over $91$ different from $O_0$. For $D_0,I_0,X'_0$ the head of the self-dual summand can contain only a repeated composition factor, since the composition factors are self-dual and the socle lies in the radical. The simple heads listed in the first subsection give the covers $J_2,X+xP_{12},P_{10}$, respectively, each once. For $I_0$ both constituents $3,18$ occur once in its cover, which suffices for uniqueness of the quotient by saturation, even before determining $x$. For $T_0$ the only repeated factors are the heads of $P_5,P_{14}$, each with multiplicity $2$. The constituents $18,9$ force both in its cover.

\paragraph{Period and upper bounds.}
For $i\ge0$ let $T_i,O_i,X_i,X'_i$ denote the $i$th minimal syzygies of $T_0,O_0,X_0,X'_0$, respectively, and also their ordinary characters. For either pair $(T_0,O_0)$ or $(X_0,X'_0)$, the tenth syzygy takes one to the other. In $N/H$ choose a complement to $QH/H$ by Schur--Zassenhaus. Its inverse image in $N$ is a complement to $Q$, so write $N=Q\rtimes\Gamma$. Let $\gamma$ be the Teichm\"uller lift of the action on $Q$, using left conjugation. In $\OO Q$ take
\[
 a=\frac{1}{10}\sum_{u\in(\Z/11\Z)^\times}\gamma(u)^{-1}(x^u-1),
\]
where $\gamma(u)$ denotes the lift of $u$. This is an eigenvector for $\gamma$ and generates the augmentation ideal by its linear term modulo $\pi$. For a projective $\OO\Gamma$-lattice $W$ inflated to $N$ there is the exact sequence
\[
 0\longrightarrow \gamma W\longrightarrow
 \OO Q\otimes\gamma W\xrightarrow{\,a\,}\OO Q\otimes W
 \longrightarrow W\longrightarrow0.
\]
The maps use the norm, multiplication by $a$ and augmentation. The two middle terms are induced projectives, and the sequence is minimal since both kernels reduce into the augmentation ideal of $kQ$ times the respective projective.

Let the projective $\OO\Gamma$-lattice $W$ lift one of the indecomposable projective $k\Gamma$-modules in the pair under consideration. Then $\operatorname{Ind}_N^G W$ is a summand of $\OO[G/Q]$, since $W$ is a summand of $\OO[N/Q]$. Its Brauer quotient at $Q$ is $W/\pi W$. Indeed the $Q$-fixed cosets of $G/Q$ are precisely $N/Q$, and the idempotent giving $W$ acts on their span by the same right multiplication after reduction. Each indecomposable summand has vertex conjugate to $Q$ or to $1$. Thus there is just one nonprojective summand, the lattice corresponding to $W/\pi W$ by~\cite[Theorem~3.2(3), pp.~405--406]{Broue85}. Inducing five successive copies of the exact sequence, with $W$ replaced in turn by $\gamma^j W$ for $0\le j<5$, computes the tenth syzygy up to projective summands. Since $\gamma^5$ is the sign character, the nonprojective summand at the other end corresponds to the other extension. Cancelling projectives gives the assertion about minimal syzygies. Duality interchanges minimal syzygies and cosyzygies, so in particular
\[
 O_5\simeq T_5^\vee,\qquad X'_5\simeq X_5^\vee.
\]
For $G_i,H_i^*,U_i,V_i,U_i^*,V_i^*$ take as first factor the character at distance $i$ from the stated leaf on the path in block $3,4,6,9,6,9$, respectively. At an exceptional vertex take both characters. The same convention applies to the product starting at $11$ in block $5$. Before reaching the last vertex each internal step has two composition factors on reduction. The simple module corresponding to the preceding edge occurs as the socle by the embedding into its projective cover, whose socle is simple. Hence the simple module corresponding to the next edge is the head, and the next syzygy has the character at the following vertex. None of these paths branches.

After tensoring and projecting, an exact sequence of two successive syzygies and the intervening projective stays exact with projective middle term. The middle term contains the projective cover of the quotient, and the kernel is its minimal syzygy plus a projective summand. Thus successive products give upper bounds for the minimal syzygies of the initial summands and consecutive sums give upper bounds for their projective covers. This also applies to $R_i^*=b(O_i\chi_2)$ by exactness.

\paragraph{The restrictions used for the bounds.}
These bounds use no cover with nonreal constituents. The first subsection gives
the restrictions of the five lattices to $Q$. For $L_2$
the argument used the first theorem of Appendix~\ref{app:fiveres},
and for the others the splitting of $b(L_2\otimes L_2)$
over $\OO$.
In a tensor product with a summand of the permutation lattice
induced from $Q$, the tensor identity requires only the
restriction of the second factor to $Q$.

\subsection{The period for $91$ and the multiplicity at $76$}
Let $B_i,N_i$ be the projective covers of $T_i,O_i$, respectively.
Write $W_i^*=T_i+O_i$ and $M_i=B_i+N_i$. The assertion is that
\[
\begin{array}{c|l|l|l|l}
 i&T_i&B_i&O_i&N_i\\\hline
 0 &[9,18,22]&P_5+P_{14}&[6,10]&P_{16}\\
 1 &[22,31,32]&F&[62,78]&P_{11}\\
 2 &[76,131]&P_7&[68,93]&P_2\\
 3 &[112,158]&Y&[73,162,168]&R+pD\\
 4 &[162,183,189]&A+D&R+pD-O_3&S+H_1+H_4\\
 5 &[168,174,175,181,189]&&[168,174,175,181,189]&
\end{array}.
\]
The remaining coefficients in $R,S$ and $p\in\{0,1\}$ are treated below.

\paragraph{The cover of $T_1$.}
The functional
\[
 \lambda(v)=v_{112}-v_{77}+v_{36}-v_{76}+v_{63}+v_{22}-v_{18}
\]
is nonnegative on every cover whose character is bounded coordinatewise by $V_4$.
Indeed, substitution gives nonnegative values for each of the first $32$ covers (including the possible corrections)
satisfying the bound.
For $J_{32}$ the functional vanishes on $Q_{2553}$ and on each character in $I$.
The remaining possible summands $R,S,J,J_{96}$ vanish at all seven positions.
Now $V_4-W_4^*$ is projective and $\lambda(V_4)=0$. Since $W_4^*\le U_4$
vanishes at the last six positions, $0\ge\lambda(W_4^*)=(W_4^*)_{112}$.
The projective $U_3+U_4$ omits $31$ and contains $63,76$ once each.
Only $P_{12}$ can contribute $63$, so it accounts also for $76$.
Since $P_{12}$ has no common constituent with $W_4^*$, it cannot occur in
$M_3$, whose dual covers $(W_4^*)^\vee$. Thus $W_3^*$ omits $31,63,76$.
Applying the same argument to $M_2$ excludes $P_6$, the only possible
summand of $U_2+U_3$ contributing $31$. Hence $W_2^*$ omits $31$.

Now
\[
 U_1+U_2=P_1+P_3+4P_4+P_5+4P_6+6P_{11}+7P_{12}+2P_{13}+F.
\]
Let $F'=F+c_0P_4+d_0P_{11}+f_0P_{12}$. Replacing $F$ by this
cover reduces the coefficients of $P_4,P_{11},P_{12}$ accordingly.
The only possible summands meeting $T_1=[22,31,32]$ are $F',P_5,P_6$.
The constituent $32$ requires $F'$ and any further summand would introduce $31$ in $T_2$.
Thus $B_1=F'$.

Consider consecutive differentials $L\xrightarrow{d}M\xrightarrow{e}N$
of a minimal projective resolution and an indecomposable summand $P$ of $M$.
Let $\pi y$ be an integral endomorphism of $P$, extended by zero on the
other summands, with $y$ defined over the fraction field. Suppose
$\pi yd$ vanishes modulo $\pi$. By exactness after reduction and injectivity
of $M/\pi M$, the reduction of $\pi y$ factors through the reduction of $e$.
Lifting the second map by projectivity of $N$ gives
$\pi y=ze+\pi w$ with $z:N\to M$ and $w\in\End(M)$.
On constituents of multiplicity $1$ in $P$ absent from $N$, the scalars
of $y$ therefore coincide with those of the $P$ component of $w$ and have equal residue, since $\End(P)$ is local with residue field $k$.
Apply this to $M_2\to M_1\to M_0$ with $P=F'$. If $f_0=1$, take $h=63$. If $f_0=0$ and $c_0=1$, take $h=36$.
On $F'$ take $\pi y$ with entry $\pi$ at $h$, balanced against $22$
and zero elsewhere. In $M_2$ the only possible
summand at $h$ is $P_{12}$ or $P_4$, respectively, and the quotient
at $h$ for maps into $F'$ has length $0$. Since $M_2$ omits $22$,
the projection onto $h$ of each component of $d$ with target $F'$ is
again an integral map, supported only at $h$.
Thus $\pi y$ kills the differential modulo $\pi$,
but $y$ has residues $1,0$ at $h,131$, both absent from $M_0$.
If $c_0=f_0=0$ and $d_0=1$, take $y$ to be projection onto $P_{11}$
in $F'=F+P_{11}$ over the fraction field. The supports are disjoint, and $\pi y$ is integral
by the weighted sum condition since the degree of $P_{11}$ is divisible by $\pi^2$.
Each possible summand of $M_2$ meets at most one of the supports.
Again $yd$ is integral, but the residues at $68,131$ differ. This proves $F'=F$.

\paragraph{Multiplicity $2$ at $76$.}
Write $I_1$ for the first syzygy of $I_0$.
Suppose $X'=X+P_{12}$ were the cover of $I_0$.
Then $I_1=X'-[3,18]=[31,63,76,76,77,112,158,173]$ as characters.
The projective cover of $I_1$ is a summand of both $G_1+G_2$ and $H^*_1+H^*_2$.
Together the bounds exclude $1,2$ and the three dual pairs. The first
bound omits all constituents of index less than $31$ and contains $32$ once. Only $J_{32}$ can
contribute it, and the cover of $X_1=[32,96]$ in the same product
requires this summand. The unique $31$ requires a copy of $P_6$ for $I_1$.
For maps into $X'$ the table gives the common constituents with $I_1$
and the lengths of the quotients at those of multiplicity $1$.
\[
\begin{array}{c|c|c|c}
&\text{length $1$}&\text{multiplicity $2$}&\text{length $0$}\\\hline
P_6&31,63&76&\\
P_7&112,158&76&\\
P_{12}&&76&63,77,112\\
Y+uD&&&112,158
\end{array}
\]
Every other component of the differential is supported on $\{77,112\}$ or on $\{158,173\}$.
At a fixed constituent the ordinary form may be rescaled and the bases changed on the multiplicity spaces. For multiplicities $1,m$ in $P,L$, rescaling by $\pi^s$ changes $v(b_P)$ by $-s$ and $v(\det\beta)$ by $-ms$. Thus the parity of $\alpha_h(L)+m\alpha_h(P)$ is unchanged. Keep the original forms in the determinant equations.
At $76$ normalise the valuations of $b_{P_6},b_{P_7},b_{P_{12}}$
to $0,0,1$. The determinant of the form $\beta$ on the multiplicity space of dimension $2$ has even valuation.

Write $U_{P_i}$ for the projection of $\Hom(P_i,X')$ at $76$.
For $i=6,7$, the length of $U_{P_i}/U_{P_i}^0$ is even and at most $2$.
If it were $0$ for $i=6$, projection onto $31,63$ would preserve $I_1$.
If it were $0$ for $i=7$, the same would hold for projection onto $31,63,76$.
Indeed in either case the table shows that the projection preserves
each component of the cover map as an integral map into $X'$.
Both decompositions contradict indecomposability. Thus $U_{P_i}^0=\pi U_{P_i}$
and $U_{P_i}=\pi U_{P_i}^\sharp$ for $i=6,7$.
Composing through $X'$ gives $\beta(U_{P_6},U_{P_7})\subseteq\pi\OO$
since all maps between $P_6$ and $P_7$ are supported on $76$, so $U_{P_6}=U_{P_7}=L$.
For $P_{12}$ all the other projections split off, so $U_{P_{12}}^0=U_{P_{12}}$.
For maps $P_6\to P_{12}$ the least valuation at $76$ is $0$, or $1$
for maps supported there. Composing with the adjoint of a map from
$P_{12}$ supported at $76$ therefore gives
$\beta(L,U_{P_{12}})\subseteq\pi^2\OO$. Thus $U_{P_{12}}\subseteq\pi L$,
with equality since both lattices equal $\pi^3$ times their dual.

For $i=6,7$ reduce $\Hom(P_i,X')$ modulo the sum of the sublattices of maps supported on a single constituent.
The result is the graph of an isomorphism $A_i:L/\pi L\to k^2$
with the two residues in the order of the table. Indeed projection
onto $L/\pi L$ is surjective and the dimension of the image in
$(L/\pi L)\oplus k^2$ is
$(2+1+1)/2=2$ by trace duality. Projection onto $k^2$ is injective
since when the two residues vanish one can subtract maps on
the other two constituents, leaving a map supported only at $76$. For the
unique $P_6$ component of the differential both residues $v,w$ are
nonzero. Otherwise projection
onto the corresponding constituent would preserve $I_1$. At $76$ choose an $\OO$-linear endomorphism of $L$ lifting the
operator $B'=A_7^{-1}\operatorname{diag}(0,1)A_7$. Use $0$ on $77,112$
and $1$ on $158,173$. Choose scalars on $31,63$ sending $(v,w)$
to $A_6 B' A_6^{-1}(v,w)$ modulo $\pi$. The resulting operator over the fraction field
takes each component of the differential into the lattice of integral maps.
In particular, it preserves $\pi L$ for $P_{12}$. It therefore preserves
$I_1$, whereas its residues at $112,158$ differ, contrary to the locality of $\End(I_1)$.
This proves $x=0$, so $I_1=[31,76,158,173]$.

\paragraph{The next two covers of $T$.}
Since $W_3^*$ omits $31$, the cover $B_2$ cannot contain $P_6$.
The only possible summands of $B_2$
under the bound $U_2+U_3$ are $P_7,P_{12},W+tD$. The bound omits $32,91,119$, excluding in particular $J_{32},J,R,S$, and $J_{96}$ contains neither $76$ nor $131$.
A summand $P_{12}$ of $B_2$ would introduce $63$ in $T_3$, contrary to the exclusion of $63$ from $W_3^*$.
For $\Hom(P_7,F)$ the quotients at $76,131$ both have length $1$.
Since $F$ and $P_7$ have only these two common constituents, a map attaining both minimum valuations generates the maps into $T_2$ from $P_7$, and those
from $W+tD$ factor through it, since at $131$ the quotients
for maps to $P_7,F$ have lengths $1,0$. This proves $B_2=P_7$.

To bound $B_3$, first use $Q^*=V_4+V_5$. It has entries $1,2,2,1$
at $18,22,32,96$, missing $1,2,3,4,6,9$ and all nonreal constituents.
Thus $18$ forces $P_5$, the remaining $22$ forces $F$ and the remaining
$32$ forces $J_{32}$, which contains $96$ once by the list for $J_{32}$. Since
$M_4=W_4^*+W_5^*\le U_4+V_5$ omits $32$ and is a summand of $Q^*$,
it omits $96$. Thus $T_4$ omits $96$, and $B_3=T_3+T_4$
cannot contain $J_{96}$.
Consequently only $Y+uD,W+tD,H_5,H_6$ can meet $T_3$ in $B_3$
by $T_4\le U_4$. In particular $B_3$ contains $Y+uD$, and $T_4$
omits $119,148$. Thus $B_4$ is supported on $131$ and constituents of index greater than
$148$, by the exclusions of $96,112$ and the support of $V_5$.
If $u=1$, the only possible summands of $B_4$ containing $168$ are
$D$ and $H_2$. At $168$ the quotient for maps from either into $Y+D$
has length $0$ whenever that summand can occur. On $Y+D$ balance
$\pi$ at $168$ against $112$. Since $B_4$ omits $112$, this endomorphism
kills the differential modulo $\pi$. The distinct residues after division
by $\pi$ at $168,183$, both absent from $P_7$, give the same contradiction
as for $F'$. Hence $u=0$.
A map $Y\to P_7$ attaining both minima at $112,158$ generates the maps from $Y$
into $T_3$. Maps from $W+tD,H_5,H_6$ into $T_3$ are supported at $158$
and factor through it. At $158$ the quotients for maps to $P_7,Y$
have lengths $1,0$ from $W+tD$ and $0,1$ from $H_5$ and, if $m=1$, also from $H_6$. For $m=0$, $H_6$ is disjoint from $T_3$. Thus $B_3=Y$.

\paragraph{The covers $B_4$ and $N_1,\ldots,N_4$.}
For $L_0=[32,91,96,131,172]$ the exact expansion is
\[
\begin{aligned}
Q^*={}&4P_3+4P_4+P_5+4P_6+5P_7+3C+7P_{11}+5P_{12}+2P_{18}+F\\
 &+ A+3D+W+Z_1+4Z_2+Z_4+4Z_5+[119,168,175]+L_0.
\end{aligned}
\]
Since $Q_{2553}-L_0=(1,9,8,46,43,2,1)I$, replacing $L_0$ by $J_{32}$
does not affect the coefficient of $Z_2$. Replacing $[119,168,175]$
by $S$ and expressing the $Z_i$ in terms of the $H_i$ gives
$4-f-4g-k$ as the coefficient of $H_2$. If $c=1$, then $g=1$,
so nonnegativity forces this coefficient to vanish. Thus for either
value of $c$ only $D$ can contribute $162$ in $B_4\mid Q^*$, using
also $B_4\le T_4+V_5$. If $t=1$ or $c=1$, consider maps to $Y$
from $W+D$ or $H_2$, respectively. The quotient at $162$ has length $1$.
A map attaining the minimum valuation there can be chosen with image
in $T_4$. For the first source the projection at $158$ splits off, and the second source omits $158$. Such a map cannot
factor at $162$ through $D$, in which $162$ occurs once. This proves
$t=c=0$ and leaves $67$ choices for the first $32$ covers.

To determine $N_1,N_2$ use the bounds $U_1+U_2,U_2+U_3$, respectively.
For $B_4$ use $T_4+V_5$ and the projective $Q^*$. Its expansion above
excludes $P_8,E+eC,H_3,H_6$ and contains $A,H_1,H_4,S$ once each.
In each line of the table the quotients at the two indicated constituents have
length $1$. The last column lists the other possible sources apart
from the target itself, with the common constituent in the kernel in round brackets.
\[
\begin{array}{c|c|c|l}
 \text{target}&\text{source}&\text{pair}&\text{other source}\\\hline
P_{16}&P_{11}&62,78&P_4,P_{13}\ (62)\\
P_{11}&P_2&68,93&P_1,P_{13}\ (68),\quad P_3,P_4,P_{18}\ (93)\\
Y&A&183,189&H_5\ (183)\\
Y&D&162,189&H_1\ (189)
\end{array}
\]
For each source in the last column the lengths of the quotients at
the indicated constituent for maps to the first two projectives sum to $1$. Thus every map
into the kernel from that source factors through the chosen pair.
At $P_{11}$ the diagonal maps on $68,93$ are also obtained by composition
with maps in the reverse direction. This proves $N_1=P_{11}$ and $N_2=P_2$.
For $B_4$ the constituents $183,162$ require $A,D$, respectively, since the maps from the other sources factor through the chosen maps. Thus $B_4=A+D$. Subtraction gives
$T_5$, and duality gives $O_5$.

The character $O_4$ is bounded by both $U_4,V_4$ and omits $96,112$.
Comparing $O_3+O_4$ with the lists of covers meeting $O_3$ leaves
$R,S,D$. The copy of $R$ required at $73$ accounts for the sole $119$
allowed by $V_4$, excluding $S$. At most one copy of $D$ is needed
since $\Hom(D,P_2)$ is cyclic over $\End(D)$ by the two quotients of length $1$ at $162,168$.
Now $N_4=O_4+O_5$ is a summand of $Q^*-B_4$. The bound on $O_4$
and the requirement that each summand meet $O_5$ leave only $S,H_1,H_4,D$.
The first three occur once each, forced by $119,181,148$, respectively.
To exclude $D$, use the dual cover $N_4^\vee\to T_5$. A map
$D\to T_5\subset A+D$ is determined by
its $D$ component, a diagonal supported on $168,175,189$.
Indeed $A$ meets $D$ only at $189$, where the chosen map to $Y$
is nonzero. The pairs with quotient of length $1$ of $H_1,H_4$ into $D$ are
$(175,189),(168,189)$, and into $A$ are $(181,189),(174,189)$.
For each of $H_1,H_4$ choose maps to $D,A$ attaining both minima. Their composites into $Y$
are supported at $189$ and have the same valuation there by the exponent
formula. Multiplying one map by a unit makes the sum zero. This gives
maps to $T_5$ whose $D$ components attain both minima on the indicated
pairs. Precomposition with maps from $D$ generates all diagonal
endomorphisms supported on $168,175,189$ since the two pairs connect these three indices and $162$ lies outside them.
Thus every map $D\to T_5$ factors through $H_1+H_4$, excluding $D$ from $N_4$.

\paragraph{Consequences.}
Comparing the coefficients in $N_3-O_3+O_5=N_4$ gives
\[
 x'=z=0,\quad r=s+a+n,\quad y=k+f,\qquad j+p=i+1.
\]
If $r=1$, the constituent $172$ occurs once in $R$ and once in exactly one of
$S,H_1,H_4$. At $172$ the valuations of $b_R$ and the corresponding
scalar for this other cover are congruent modulo $2$ by the equations
for the absent constituents, including those of $R,S$.
The same holds at $159$ if $y=1$. In either case the projection onto
that constituent splits off the maps $N_4\to N_3$ since $D$ omits it.
It would therefore split $O_4$, which also contains $119$.
Hence $s=a=n=0,\ k=f,\ y=2f$. In $V_4-W_4^*$ the coefficient
of $D$ is at most $2-i$. Indeed, subtracting $W_4^*$ from $V_4$ gives
the sum of
\[
 4P_3+4P_4+P_5+4P_6+5P_7+C+7P_{11}+5P_{12}+2P_{18}+F+W
\]
and $(2-i)D+(2-2f)Z_2+2Z_5+L_0$. Since $t=u=c=0$,
expressing $Z_2,Z_5$ in terms of $H_2,H_5,C$ adds no $D$. In $J_{32}-L_0$
the coefficient of $D$ in the basis $I$ is $1-v_7\ge0$.
This gives $i\le2$. The choice $i=0,j=1$ would have $N_3=R$,
impossible since a map $D\to P_2$ attaining the minimum at $162$ lands in $O_3$ and cannot
factor through $R$, which has multiplicity $1$ at $162$. Thus
\[
 (i,j)\in\{(0,0),(1,1),(1,2),(2,2),(2,3)\}.
\]

The only summands of $U^*_1+U^*_2$ containing $173$ are two copies of
$H_5$. Indeed, expanding $U_1^*+U_2^*-L_0$ in the first $32$ vectors without corrections gives coefficients $0,0,0,2,0$ on $P_8,X,B,Z_5,Z_6$. Of the $32$ characters only the first four of these five contain $173$, and the zero coefficient of $Z_6$ excludes $H_6$.
The correction $J_{32}-L_0$ is a combination of the
characters in $I$, none containing $173$. If $m=1$, a map $H_6\to X$ attaining both minima
on $158,173$ has image in $I_1$, and the quotient at $173$ has length $1$.
Since the cover of $I_1$ is a summand of $U^*_1+U^*_2$, the map would
have to factor at $173$ through the distinct cover $H_5$, in which
$173$ occurs once. Hence $m=0$. Finally $Q_{2559}$ has coefficient
$3-5f-g$ at $H_2$ after substitution of $R$ and the $H_i$, so $f=0$.
Exactly ten choices remain for the first $32$ covers.
The only coefficients that can be nonzero are $b,d,e,g,l$.
For $g=0$, $b=0$, $l\in\{0,1\}$ and $d+e\le1$.
For $g=1$, $l=0$ and $b+d+e\le1$.

\subsection{The period for $53$}
Write $M_i,M'_i$ for the projective covers of $X_i,X'_i$, respectively.
The dual of $M_4$ covers $X_5^\vee=X'_5$, even before
the intermediate terms of the resolution are determined.

For each of the ten choices reduce the equations for the absent constituents
of the first $32$ covers modulo the common homogeneous equations over $\F_2$ of Appendix~\ref{app:low}, Section~7.
In each case elimination gives rank $7$. A basis of the equations
for $b=d=e=g=l=0$ spans the equations for the other nine choices.
Hence all ten systems are equivalent.

\paragraph{From the ends to the middle.}
The first kernel $X_1=[32,96]$ lies in $P_{17}$. As in the calculation
at $76$, only $J_{32}$ can contribute $32$ in its cover. For maps from
$J_{32}$ to $P_{17}$ the common constituents are $32,96$ with quotient of length
$1$ at each. The weighted sum condition, balancing at $91$, shows that
one map attaining both minima generates over $\End(J_{32})$. The only other possible
source is $J_{96}$. It meets $P_{17}$ only at $96$, so the quotient
there has length $0$. Both $J_{32}$ and $J_{96}$ contain $96$ once. The quotient there for maps from $J_{96}$ to $J_{32}$
has length $1$ by the determinant equations. The valuation formula therefore gives the
required factorisation. Thus $M_1=J_{32}$ and $X_2=J_{32}-[32,96]$.

The support of $M_2$ lies in the intersection of the supports
of $X_2+H^*_3$ and $V^*_2+V^*_3$. Use the list at
$32$ for $X_2$. For $i=3,4$ the corresponding bounds for $M_i$
are $H^*_i+H^*_{i+1}$ and $V^*_i+V^*_{i+1}$. Together these
bounds exclude all constituents of index at most $36$, and the second bound
excludes the six nonreal constituents. The argument for $X+P_{12}$ also used $H^*_1+H^*_2$ since $G_2$ contains $89,90$. The first nonzero
entry of $V^*_5$ is at $119$. At each of the indicated indices the
possible summands of $M_2,M_3,M_4$ are as follows, with $i$ denoting $P_i$.
\[
\begin{array}{c|l@{\qquad}c|l}
62&11&78&11,18\\
63&12&96&J_{96}\\
68&2,11&131&7,W,J\\
76&7,12&162&2,3,18,D,Y,J,J_{96},R,S\\
77&3,12&&
\end{array}
\]
The bounds allow $R,S$ at $162$ until their determination below.

Every map $P_4\to M_4^\vee$ factors via $M_3^\vee$ since $P_4$
has no common constituent with $X_5^\vee$. A summand $P_3$ in $M_4$
would admit a map from $P_4$ attaining the minimum valuation at $77$,
where the quotient has length $1$. Through $P_3$ itself the differential
is radical by minimality, and through $P_{12}$ the valuation also increases.
This excludes $P_3$. Likewise the pair $63,77$ for $P_{15}\to P_{12}$
excludes $P_{12}$ by the minimum at $63$. Thus $X_4$ omits $63,77$
and is disjoint from $P_{15}$. Repeating the argument one step earlier
excludes $P_{12}$ from $M_3$, so $X_3$ omits $63$.

If $J_{32}$ contains $62$, take source $P_{10}$. All maps $P_{10}\to J_{32}$
land in $X_2$. At $62$ only $P_{11}$ can intervene in $M_2$, and
the valuations of $b_{P_{10}},b_{P_{11}}$ are congruent modulo $2$.
Normalise both to $0$. In the remaining calculations with lattices of homomorphisms
abbreviate $U_{P_i}$ to $U_i$, with target and constituent as specified in each case.
By Lemma~\ref{ap:period:lem:omit},
$U_{10}=U_{10}^0=\pi U_{11}$. Thus $\beta(U_{10},U_{10})\subseteq
\pi^3\OO$, since $\beta(U_{11},U_{11})\subseteq\pi\OO$. This gives
$U_{10}\subseteq\pi^3 U_{10}^\sharp=\pi U_{10}$, impossible in positive rank.

Suppose instead that $h=76$ or $77$ occurs in $J_{32}$. For $76$
take $(P,L',A')=(P_6,P_7,P_{12})$ and for $77$ take
$(P_{15},P_3,P_{12})$. In either triple normalise the valuations of
$b_P,b_{L'},b_{A'}$ to $0,0,1$. All maps $P\to J_{32}$ land in $X_2$.
Since $P$ is absent from $M_2$, the same lemma gives
$U_P=U_P^0=\pi^2 U_P^\sharp$. Represent a vector of this lattice by
a map supported at $h$ and lift it through $M_2\to X_2$.
The lift vanishes at $63$ since $M_2\to X_2$ is an isomorphism there
by the absence of $63$ in $X_3$. The maps $P\to A'$ are supported on
$63,h$ with both quotients of length $1$ and minimum valuation $0$
at $h$. The zero at $63$ therefore raises the valuation at $h$ to
at least $1$. The same lower bound holds for maps to $L'$ since
$b_P$ and $b_{L'}$ have equal valuation. Since the minimum valuation from $L'$ to $A'$ is $0$,
composition gives $U_{A'}\subseteq U_{L'}$. Thus $U_P\subseteq\pi U_{L'}$,
impossible as at $62$.
This excludes both $76$ and $77$ with any positive multiplicity.

The list for $J_{32}$ with $62,76,77$ absent consists exactly of
\[
                 L_0+i''P_{18}+j''D,\qquad 0\le i''\le2,\quad
                 0\le j''\le1 .
\]
Now $P_{13}$ has no common constituent with $X_2$. Every map from
$P_{13}$ into $M_2$ therefore factors through $M_3$. The minimum at $62$
for maps to $P_{11}$ excludes $P_{11}$ from $M_2$ since the quotient
has length $1$ and no other intermediate summand is possible. At $78$
all maps $P_{16}\to J_{32}$ land in $X_2$. Only $P_{18}$ remains as
intermediate summand, and the valuations of $b_{P_{18}}$ and
$b_{P_{16}}$ are congruent modulo $2$. The argument at $62$ gives $i''=0$.

\paragraph{Even multiplicity at $162$.}
Let $L$ be any of $J_{32},R,S,J$ containing $162$. All omit $112$
and only $J$ can meet $158$, with quotient of length $0$ for maps
to $Y$ there. Thus every projection at $162$ of a map $L\to Y$ is
attained by a map into $T_4$. Its cover $A+D$ has only $D$ at $162$.
Normalise the valuations of $b_D,b_Y$ to $0,1$.
The chosen map $D\to Y$ has valuation $0$ at $162$ and
its adjoint has valuation $1$. Taking adjoints in the factorisation
and using composition for the reverse inclusion gives $U_Y=\pi U_D$
for maps into $L$. Since $\beta(U_D,U_D)\subseteq\pi\OO$,
$\beta(U_Y,U_Y)\subseteq\pi^3\OO$. Hence $U_Y\subseteq\pi^3 U_Y^\sharp$.
The reverse inclusion follows from $U_Y^0=\pi^3 U_Y^\sharp$. Thus
\[
               U_Y=U_Y^0=\pi^3 U_Y^\sharp,\qquad
               U_D=\pi U_D^\sharp.
\]
For multiplicity $m$ at $162$, substitution in the determinant equations
gives $\alpha_{162}(L)+m\alpha_{162}(Y)\equiv m\pmod2$ on all four lists.
The left side is even since $U_Y=U_Y^0$. Thus $m$ is even, fixing
$J_{32}=L_0$ and leaving $i=j=0$ or $i=j=2$ for $S,R$.

In either case $N_3=R+D$. The component $D\to P_2$ attains both minimum valuations
at $162,168$. Indeed all maps from $D$ to $P_2$ land in $O_3$ and
form a cyclic $\End(D)$-module. If the component did not generate, it would
be a generator precomposed with an element of $\rad\End(D)$. Its
composite with the projection of $O_3$ onto its head would then be
zero, contrary to minimality. For $L=P_3$ this component maps
$\Hom(L,D)$ isomorphically onto $\Hom(L,O_3)$. Both spaces are
supported only at $162$. The quotients there for maps from $L$ to
$D,P_2$ have lengths $0,1$, respectively. Thus
$e_{LD}+e_{DP_2}=e_{LP_2}+1$, the minimum exponent for maps $L\to P_2$ supported only at $162$. For each map $L\to R$ there
is a unique map $L\to D$ making the composite to $O_3$ zero, so
projection induces an isomorphism $\Hom(L,O_4)\to\Hom(L,R)$.
Since $L$ has no common constituent with $H_1,H_4$, the component
$a:S\to R$ of the next differential induces a surjection
$\Hom(L,S)\to\Hom(L,R)$. Both spaces have rank $j$, so this is
an isomorphism. Trace duality gives an isomorphism
$\Hom(R,L)\to\Hom(S,L)$ by precomposition with $a$. Taking adjoints
gives an isomorphism $\Hom(L,R)\to\Hom(L,S)$ by postcomposition with $a^*$. Thus $a^*a$ acts invertibly on $\Hom(L,S)$. Yet $a^*a$
is in the radical of $\End(S)$ since $S,R$ are distinct indecomposables.
It acts nilpotently modulo $\pi$, forcing $j=0$.

\paragraph{Excluding further factorisations.}
It follows that $X_2=[91,131,172]$. In $M_4^\vee$, use $P_{13},P_1$
at $62,68$ to exclude $P_{11},P_2$, respectively, as above. Neither
source meets $X_5^\vee$, and both quotients have length $1$.
Likewise $P_{17}$ meets neither $X_2$ nor $X_5^\vee$. A map from
$P_{17}$ to $J_{96}$ of minimum valuation at $96$ excludes $J_{96}$
from $M_2$ and $M_4$. Only $J_{96}$ itself can intervene there and its
radical endomorphisms increase the valuation at $96$, which has multiplicity $1$.

Neither $P_{11}$ nor $P_{12}$ meets $X_2$, so neither occurs in $M_2$.
Hence $X_3,X_4$ omit $62,63,96$ and $M_3$ lacks $P_{11},P_{12},J_{96}$.
Now $P_6$ at $76$ excludes $P_7$ from $M_2,M_4$, and $P_{16}$ at $78$
excludes $P_{18}$ from $M_4$. In each case the only possible intermediate
summand of $M_3$ is the target itself. Since $P_2,P_3,P_{18}$ are disjoint
from $X_2$, this also excludes $68,76,77,78$ from $X_3,X_4$ and
$P_2,P_3,P_7,P_{18}$ from $M_3$.

The constituent $91$ forces $J$ into $M_2$. A map $W\to L_0$ attaining both minima at
$131,172$ has image in $X_2$. The quotient at $131$ has length $1$,
so $W$ is required too. The sole alternative, $J$, contains $131$
only if $k'=1$, and then with multiplicity $1$. Suppose $k'=1$ and take
maps $P_7\to W,J$ attaining the minima at $131$, where both quotients
have length $1$. Their composites into $X_2$ are supported only at $131$. If one
composite vanishes, take the corresponding map. Otherwise cancel the
composites by a linear combination. Order them by nondecreasing
valuation and multiply the first by an integral scalar, leaving the
coefficient of the second equal to $1$. In either case the resulting map lands in
$X_3$ and attains the minimum at $131$ in at least one component. Through $M_3$ this
is impossible since the only alternatives are $J,W$ and the component
between two copies of the same summand is radical. Thus $k'=0$.

If $J$ contains $162$, this is its only common constituent with $P_3$.
Normalise the valuations of $b_{P_3},b_D,b_Y$ to $0,0,1$
and project maps into $J$. Then $U_3=\pi^2 U_3^\sharp$. Products via
$D,Y$ give $\pi U_D$ since the exponents from $P_3$ to $D,Y$ are
$1,0$ and $U_Y=\pi U_D$. This is a proper sublattice of $U_3$ since
$\pi U_D=\pi^3(\pi U_D)^\sharp$ in positive rank. Every map to the
$J$ summand of $M_2$ from $P_3$ factors through $M_3$ since $P_3$
is disjoint from $X_2$. Only $D,Y,J$ can intervene at $162$, so
$U_3=\pi U_D+(\rad\End(J))U_3$ by minimality. Postcomposition preserves
$\pi U_D$ since the composite of a map $D\to J$ with an endomorphism of $J$ is again a map $D\to J$. This contradicts Nakayama's lemma on $U_3/\pi U_D$. Thus
$J=J_0+j'C$ with $J_0=[91,159,172,192]$.

\paragraph{The resolution of $X'_0$.}
The two summands of $V^*_0$ corresponding to $53$ are $X_0,X'_0$, since these are the two self-dual choices interchanged by the sign character. Thus $V^*_i$ also bounds $X'_i$. This gives
\[
\begin{array}{c|l|l|l}
i&X'_i&M'_i&\text{other sources}\\\hline
0&[10,21]&P_{10}&\\
1&[36,62]&P_4&11,13,15,16\\
2&[77,93]&P_3&2,11,12,15,18\\
3&[112,162]&Y&2,7,12,18,D\\
4&[158,183,189]&A+H_5&8,D,E+eC,H_1,H_4\ ;\ 7,X,W\\
5&[173,174,181,183,194]+gZ_2&&
\end{array}
\]
At steps $1$ to $4$ choose maps to the preceding projective
attaining both minima on pairs with both quotients of length $1$. The last
two pairs are $183,189$ and $158,183$. The last column lists the other
possible sources among the first $32$ covers apart from the preceding
projective itself, with integers denoting the $P_i$. Each source meets
the indicated kernel in one constituent. The lengths of the quotients for maps
to the preceding projective and to the chosen summand sum to $1$ there,
giving the factorisation. At step $4$ the two groups correspond to
$A,H_5$ in that order. Diagonal maps supported on the constituents of the kernel
factor through the chosen pairs since the graph on these constituents with the pairs as edges is connected.
Of the remaining covers, the bounds from $V^*$ and the lists of
possible characters leave only $J_{96}$ to consider.
At step $3$ no possible source meeting $112,162$ can have $32$.
Thus $X'_4$ omits $32$, hence so does $M'_4$ by $X'_5\le V^*_5$.
As $P_{17}$ is disjoint from $X'_3$, its maps into $M'_3$ factor through
$M'_4$. Only $J_{96}$ itself can intervene at $96$, so a map attaining
the minimum there excludes $J_{96}$ from $M'_3$. Thus $X'_4$ is as
stated and $M'_4$ omits $96$. The constituents $189,158$ require both $A,H_5$.

\paragraph{The middle terms.}
With $E'=E+eC$, the identities
\[
\begin{aligned}
 M_3&=M_2+M_4-X_2-X_5,\\
 X_2+X_5&=J+W+P_8+B+E'-H_5+(2g-1)H_2
             -(1+e+j'+(2g-1)b)C
\end{aligned}
\]
follow from exactness and $X_5^\vee=X'_5$, whose character is real.
The cover $B$ is disjoint from $X_2$ and absent from $M_2$. It occurs
at most once in $M_4$ since maps from $B$ into $X'_5\subset A+H_5$
are supported on $173,194$ in $H_5$, with both quotients of length $1$,
and are generated by one map over $\End(B)$. Hence the coefficient of
$B$ in $M_3$ is at most $1-1=0$.

If $j'=1$, a map $B\to J$ attaining the minimum at $187$ must factor via $M_3$
since $B$ is disjoint from $X_2$. This is impossible since the quotient
has length $1$ and each possible intermediate summand contains $187$
at most once. A component between copies of $J$ is radical by minimality.
Thus $J=J_0$. The maps to $L_0$ from $W,J_0$
attaining both minima at $131,172$ and $91,172$, respectively, suffice. All remaining candidates meet
$X_2$ only at $172$, where the quotients for maps to $L_0,W$ have
lengths $0,1$.
Consequently $M_2=W+J_0$ and $X_3=[158,159,172,192,194]$.

Suppose $g=1$. In the four choices with this value of $g$, $l=0$,
so $H_6$ contains $159$ only once. A map $J_0\to H_5$ attaining both minima
on $159,192$ has image in $X'_5$ since $J_0$ is disjoint from $Y$.
At $159$ the quotient has length $1$. Apart from $J_0$, only $H_2,H_5,H_6$
can intervene in the cover $M_4^\vee$. Each contains $159$ once,
and a component from $H_5$ to itself is radical. Thus $M_4$ must contain
$J_0$, and the identity for $M_3$ gives the same conclusion for $M_3$.
Maps $J_0\to X_3$ project injectively onto their $J_0$ components,
diagonal endomorphisms supported on $159,172,192$. Indeed the $W$ component can
occur only at $172$, where $W\to L_0$ is nonzero.
Each such map factors through $H_5+C$. A map $H_5\to J_0$ attaining both minima at $159,192$
has image in $X_3$. For $C$ take maps to $J_0,W$ attaining both minima at
$172,192$ and $172,194$. Their composites to $L_0$ are supported at
$172$ and have equal valuation since all four quotients there have
length $1$. Cancel them by a unit. Precomposition with maps from $J_0$
now generates the required diagonal endomorphisms since the pairs $159,192$ and
$172,192$ connect all three indices. Thus the head of $X_3$ cannot
contain the head of $J_0$, a contradiction.

Hence $g=0$ and $b=0$. Neither $H_6$ nor $J_0$ meets $X_5$, so
neither occurs in $M_4$ or, by the identity, in $M_3$. Since $H_6$ is
disjoint from $X_2$, its maps into $J_0$ factor through $M_3$. Only
$H_2$ can intervene at $159$. If $l=1$, the constituent $159$ occurs twice in $H_6$.
Normalise the valuations of $b_{J_0},b_{H_2}$ to $1,0$.
The quotient at $159$ for maps $H_2\to J_0$ has length $1$, so the
adjoints have valuation at least $1$. For maps into $H_6$ this gives
$U_{J_0}\subseteq\pi U_{H_2}$. As at $162$ this forces
$U_{J_0}=\pi^3 U_{J_0}^\sharp$, so the determinant has even valuation
in dimension $2$. The determinant equations give odd valuation. Thus $l=0$.

\paragraph{Two possible additions of $C$.}
For $d=1$ take $Z=H_3$, and for $e=1$ take $Z=E'$. These cases are
mutually exclusive. In either case $Z$ meets $L_0$ only at $172$ and
the quotients for maps from $Z$ to $W,J_0$ there have length $1$.
Choose maps to $W,J_0$ attaining the minimum at $172$. As for
$C$ above, all four quotients there have length $1$, so the
composites to $L_0$ cancel after rescaling one map by a unit.
The resulting map to $X_3$ forces $Z$ into $M_3$. Indeed
the only other possible intermediate summands at $172$ are $C,W$,
neither of which gives the minimum for the component to $W$ since
$172$ occurs once in $C$ and the differential from $W$ to $W$ is radical.

If $d=1$, then $E'=E$. For maps $H_3\to X'_5$ the components in
$A,H_5$ are supported only at $174,194$, respectively, with both
quotients of length $0$. Take maps $E\to A,H_5$ attaining both minima at
$174,183$ and $183,194$ and cancel the composites to $Y$ at $183$.
Precomposing with maps from $H_3$ gives all entries at $174$ since
the quotient for maps to $E$ has length $1$ there. The remaining
maps at $194$ factor via $B\to H_5$ since both quotients for
$H_3\to B\to H_5$ have length $1$ there. Thus $H_3$ is absent
from $M_4$ and hence from $M_3$ by the identity, a contradiction.

If $e=1$, project maps $E'\to X'_5$ onto $A$. Every map $E'\to A$
on $174,183$ occurs, since a map $E'\to H_5$ attaining the minimum
at $183$ allows cancellation of the composite to $Y$. Indeed the
quotients at $183$ in the two compositions all have length $1$,
so their minimum valuations agree. The quotient for maps to $A$
also has length $1$ at $174$, so the image is cyclic
over $\End(E')$ by balancing at $169$. The kernel consists of maps
into $H_5$ supported only at $194$.
Take adjoints at $194$, which occurs twice in $E'$. Normalise the
valuations of $b_{H_5},b_B$ to $0,1$. The elementary
divisors of the Gram matrices on $U_{H_5},U_B$ have valuations
$(1,2),(2,3)$, respectively. Indeed, for a scalar $b_P$ of valuation
$v$ they lie between $1+v$ and $2+v$ by the bound on the pairing
and the inclusion $U^0\subseteq U$, and their sum is odd in each case.
A map $H_5\to B$ attaining both minima at $173,194$ has valuation $0$ at $194$.
Since $E'$ omits $173$, composition gives
$U_B\subseteq U_{H_5}^0=\pi^2 U_{H_5}^\sharp$. The determinant of the Gram matrix
on the right has valuation $2\cdot 2\cdot 2-(1+2)=5$, as on the left, so equality holds. Taking adjoints
shows that every map in the kernel factors through $B\to X'_5$.
Indeed the adjoint $B\to H_5$ of the chosen map has image in
$X'_5$, since $173,194$ are absent from $Y$. Thus
$E'$ occurs at most once in $M_4$, and the identity for $M_3$ excludes
it from $M_3$, a contradiction. All the coefficients $b,d,e,g,l$ therefore vanish.

\subsection{The remaining $864$ possibilities for $J_2$}
Write $K$ for the first syzygy of $D_0$ and $N$ for its projective
cover. Then $K=J_2-D_0$ as characters. The decomposition of $R_0^*$
gives its first syzygy as
\[
 T=K+I_1+2X_1+X'_1+3O_1+T_1.
\]
Thus $R_1^*-T$ is projective. Moreover,
\[
 Q'=R_2^*+T-2L_0-3P_{11}-F,\qquad N\mid Q'.
\]
Indeed $R_2^*$ is the second syzygy of $R_0^*$ up to additional
projective summands. Thus $R_2^*+T$ is projective and contains the
cover of $T$. Subtracting the covers of $2X_1+3O_1+T_1$ leaves
the projective character $Q'$ containing $N$. For each of the $864$
choices solve for the coefficients of $R_1^*-T$ and $Q'$ on the first
$32$ covers by comparing the multiplicities of ordinary constituents. Both systems
have integral solutions in all $50$ coordinates. A negative coefficient in
at least one of these expansions excludes $288$ choices.

Discard from $Q'$ the summands disjoint from $K$. No $P_{15}$ remains.
For every other cover $P$ among the first $32$, all maps $P\to J_2$
land in $K$ since $P$ is disjoint from $D_0$. If $a$ is the multiplicity
of $P$ in the remaining bound, it bounds the multiplicity in $N$.
Every constituent of each of the first $32$ covers occurs once. Lemma~\ref{ap:period:lem:omit}
therefore allows at most $2a$ common constituents $h$ with
$\alpha_h(J_2)+[J_2:h]\alpha_h(P)=1$ in $\F_2$. This excludes
$536$ further choices.
Form a graph with one vertex for each constituent of $K$,
irrespective of multiplicity. For each possible summand $P$ of $N$,
take its common constituents with $K$. From this set remove each $h$ of multiplicity $1$
in $J_2$ for which the quotient for maps from $P$ has length $0$.
Join every two vertices left in the set. If the
graph is disconnected, projection onto any component preserves $K$.
Indeed, for each $P$ the projections onto the removed constituents split off individually,
and the rest of each map $P\to K$ is supported on a single component. Apply this
to the surjection $N\to K$. Indecomposability thus excludes $30$
more choices. Write $F_2=[2,14,77,162,181,189]$. The ten remaining choices are
$F_2$, $F_2+2D$ and the sums of either of these with one of
\[
 P_{12},\qquad P_{12}+W,\qquad P_{12}+W+Z_6,\qquad P_{12}+W+Z_6+Z_2.
\]
The last eight choices have multiplicity $2$ at $77$.

\paragraph{Multiplicity $2$ at $77$.}
Among the first $32$ projectives only $P_3,P_{15},P_4,P_{12}$ contain
$77$. Normalise the valuations of the corresponding scalars $b_P$ to $0,0,1,1$.
The determinant on the multiplicity space in $J_2$ has even valuation.
The projection onto $77$ splits off for maps from $P_4,P_{12}$. Indeed
$P_4$ meets $J_2$ only there and the other common constituents for $P_{12}$
are $63,76,112$, each of multiplicity $1$ with quotient of length $0$.
If the projection also split off for $P_3$, it would preserve $K$
since $P_{15}$ is absent from $N$. This would decompose $K$. Thus
$U_3/U_3^0$ has positive even dimension at most $2$, giving
\[
 U_3=\pi U_3^\sharp,\qquad
 U_i=\pi^3 U_i^\sharp=\pi U_3\quad (i=4,12).
\]
For the last equality, compose maps $P_3\to J_2$ with adjoints of
maps from $P_i$ supported at $77$. The resulting maps $P_3\to P_i$
are supported there and have valuation at least $1$. Since
$v(b_{P_i})=1$, this gives $\beta(U_3,U_i)\subseteq
\pi^2\OO$. Thus $U_i\subseteq\pi U_3$, with equality by duality.
At $77$ every composite $P_{15}\to N\to J_2$ has projection in $\pi U_3$
since the exponent from $P_{15}$ to $P_3$ is $1$ and those to $P_4,P_{12}$
are $0$. Composition $P_{15}\to J_2\to P_3$ gives
$\beta(U_{15},U_3)\subseteq\pi\OO$, so $U_{15}\subseteq U_3$.
If $U_{15}=U_{15}^0$, then $U_{15}=\pi^2 U_{15}^\sharp$ contains
$\pi^2U_3^\sharp=\pi U_3$ by reversing the inclusion under duality.
Equality is impossible since $\pi U_3=\pi^3(\pi U_3)^\sharp$ and both
lattices have positive rank. A map supported at $77$ with projection outside
$\pi U_3$ would land in $K$ and could not lift through $N$. Otherwise
$\dim_k(U_{15}/U_{15}^0)=2$ by the determinant equation modulo $2$, so $U_{15}=\pi U_{15}^\sharp=U_3$ by inclusion and duality. The other common constituents are $14,63$,
both of multiplicity $1$ with quotient of length $1$. As at $76$,
the residues give the graph of an isomorphism $U_3/\pi U_3\to k^2$.
Choose the residue $0$ at $14$ and nonzero at $63$, then subtract
a map supported at $14$ to make that entry $0$. The resulting map
lands in $K$ but its projection at $77$ lies outside $\pi U_3$, again
contradicting projectivity of $P_{15}$.

\paragraph{Excluding $F_2+2D$.}
Suppose $J_2=F_2+2D$. At each of the following indices consider the
projections of maps into $J_2$. In this table $T$ denotes a cover
absent from $N$. The numbers in round brackets give the valuations of
the scalars $b_P$, normalised at each index by $v(b_D)=0$.
\[
\begin{array}{c|l|l}
h&\text{possible summands in }N&\text{covers }T\text{ absent from }N\\\hline
168&D(0),P_2(1)&S(1),H_4(1)\\
175&D(0),P_{18}(1)&S(1),H_1(1)\\
189&D(0),A(0),Y(1)&H_1(1),H_4(1)
\end{array}
\]
Each $T$ in the last column is disjoint from $D_0$, so all its maps
to $J_2$ factor through $N$. By Lemma~\ref{ap:period:lem:omit},
$U_T=U_T^0=\pi^3 U_T^\sharp$. The exponents from $T$ to the listed
possible summands are all $1$. Every listed summand may be included
in the sum of that lemma, even if absent. Those of valuation $1$
have projections contained in $U_D$ since the exponent from $D$ is
$0$. Thus for both choices of $T$ at each $h$ the result is
\[
 U_T=\pi U_D\ (168,175),\qquad U_T=\pi(U_D+U_A)\ (189).
\]

Use the part of the resolution already determined
\[
 S+H_1+H_4\longrightarrow R+D\xrightarrow{q}O_3\subset P_2 .
\]
Each map $J_2\to\ker q$ lifts through $S+H_1+H_4$ by projectivity.
The adjoint of its $D$ component therefore has projection in $U_T$
at each indicated index. Indeed the adjoint maps from $D$ have
valuation at least $0$ and both choices of $T$ give
the same lattice. At $189$ every map $J_2\to D$ supported there
has image in $\ker q$ since $P_2$ omits $189$. Consequently
\[
      \pi^2 U_D^\sharp\ \subseteq\ U_T=\pi^3 U_T^\sharp
                    \ \subseteq\ \pi^2 U_D^\sharp ,
\]
where the last inclusion follows by dualising $\pi U_D\subseteq U_T$.
Equality gives $U_T=\pi U_D$ here too. Thus at all three indices
$U_D=\pi U_D^\sharp$ and $U_T=U_D^0$. The $D$ component of a map
to $\ker q$ is zero at $162$ since $R$ omits $162$ and $q|_D$
is nonzero there.

At $168$ normalise $b_R$ to valuation $0$ as well.
This is its only common constituent with $J_2$, so $U_R=\pi^2 U_R^\sharp$.
The exponent from $R$ to $D$ is $1$, giving $\pi U_D\subseteq U_R$.
Dualising gives $U_R\subseteq U_D$. The Gram determinants on $U_D,U_R$
have valuations $2,4$, respectively, so $U_D/U_R$ has length $1$.
The two quotients for maps $R\to P_2$ at $73,168$ have length $1$,
and every such map lands in $O_3$. As for $D\to P_2$ above, minimality
and cyclicity imply that the component $R\to P_2$ attains both minima. The
adjoints of the two components of $q$ have equal valuation at $168$.
Now take a map $D\to J_2$ zero at $162$ with projection in $U_R$ at $168$.
Its adjoint is the $D$ component of a map into $\ker q$. Indeed the
composite to $P_2$ is supported only at $168$, where the equal
valuations allow cancellation using $U_R=U_R^0$. Hence the original
map has zero residue at every common constituent.

The dimensions of $U_D/U_D^0$ at $168,175,189$ are $2,2,3$. Write
$u$ for the dimension at $162$, so $u\le3$. The image of $\Hom(D,J_2)$
in the sum of these four quotients has dimension $(u+7)/2$ by trace
duality as in Lemma~\ref{ap:period:lem:omit}. Requiring the residue at $162$
to vanish and that at $168$ to lie in $U_R/\pi U_D$ imposes at most
$u+1<(u+7)/2$ linear conditions. Lift a nonzero solution and subtract
a map supported at $162$ to make the entry there $0$. The resulting
map still has a nonzero residue, contradicting the preceding vanishing.
Hence $J_2=F_2$, as required.
\hfill$\square$
\par\endgroup

\clearpage\section{Integral restrictions on the last projective characters}\label{app:last}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\rad\relax\newcommand\rad{\operatorname{rad}}
\let\im\relax\newcommand\im{\operatorname{im}}
\let\prj\relax\newcommand\prj{\operatorname{pr}}
\let\st\relax\newcommand\st{\underline{\Hom}}
\newtheorem*{Applastlemma}{Lemma}
Work in the principal block of $G=\mathbb{M}$ over
$\OO=W(\overline{\mathbb{F}}_{11})$, with $\pi=11$ and residue
field $k$. Write $b$ for the block idempotent, $\chi_h$
for the ordinary character of the Monster numbered $h$ in CTblLib~\cite{CTblLib} and $P_i$
for the projectives numbered $1,\ldots,32$ in
Appendix~\ref{app:period}. In sums and maps of
projectives, $i$ stands for $P_i$. Brackets list ordinary constituents.
Write $J_h$ for the additional projective corresponding to $\chi_h$ and set
$S=J_1$. The three dual pairs are $R,r$ over $44,45$, $T,t$
over $71,72$ and $X,x$ over $89,90$. In the list of ordinary
characters either order of the two projectives in each pair is possible.

Use the first $37$ projective characters of
Appendix~\ref{app:period}, namely those of $P_1,\ldots,P_{32}$
and $J_2,J_{32},J_{73},J_{91},J_{119}$. These projectives are
self-dual. Also use the support bounds there for the eight
remaining characters. First determine $J_{96}$. The arguments
at $112$ and $93$, in that order, then determine $T,t$
independently of $S,R,r,X,x$. For the other two pairs the proof of
(9) below uses $a=m=0$ from Lemma~\ref{lem:am}. The proof
of that lemma uses the bounds preceding (9). With the four
characters in (9) known, determine $S$ using the corner
on the other $44$ projectives.

\paragraph{Trivial source lattices.}
Use the normaliser and the restrictions to $Q$ of
Appendix~\ref{app:period}. For $Q=\langle u\rangle$ of order
$11$ write $H_Q=M_{12}$ and $K_Q=\Norm_G(Q)/Q$. Then
$\Cent_G(Q)=Q\times H_Q$ and $K_Q/H_Q$ is cyclic of order $10$ by~\cite[\S11, p.~15]{Wil88} and the centraliser order.
The lattices for $\chi_1,\chi_2,\chi_3,\chi_4,\chi_6$ have
simple reductions and restrict to $Q$ as sums of copies of
$\OO$ and $\OO Q$. Their Tate groups in degree $0$ restrict
to the simple $H_Q$-modules of dimensions $1,16,29,53,91$,
respectively. Indeed their Brauer characters on $H_Q$ are
$z\mapsto\chi_i(uz)$ on the $11$-regular classes. For these
values use the columns of order $11|z|$ and centraliser
order $11|\Cent_{H_Q}(z)|$ in the Monster table, as under
\emph{Restriction to $Q$} in Appendix~\ref{app:syzygy}.
The proof uses only the local arguments there and under
\emph{Shifts and tensor products}, before the calculation with
the complete matrix.
The following self-dual trivial source lattices of vertex $Q$ are
listed in the order of the edges of the Brauer tree of $M_{12}$.
\[
\begin{array}{c|ccccc}
s&1&53&91&29&16\\\midrule
D_s^+ &[1,21,34]&[4,9]&[6,10]&[3,18]&[2,14]\\
D_s^- &\text{see~\ref{app:syzygy}}&[10,21]&[9,18,22]&[10,14,36]&[14,18,31,63].
\end{array}
\]
Here $D_1^+$ is the summand admitting the augmentation map.
For an indecomposable summand of $\OO[G/Q]$ with vertex $Q$, the Brauer
quotient at $Q$ is an indecomposable projective for $kK_Q$
by \cite[Theorem~3.2(2)--(3)]{Broue85}. If the summand belongs to
the principal block, its Brauer quotient restricts to $H_Q$ in
the principal block by \cite[Theorem~6.3.14]{Linck}. This restriction
is a single projective cover $\Phi_s$, with simple head of dimension
$s$, by the argument on the ten extensions in
Appendix~\ref{app:period}, \emph{Restriction to a cyclic subgroup and periods}.

The ordinary section $z\mapsto\chi(uz)$ on $11$-regular elements
of $H_Q$ gives the Brauer character of this restriction by
the permutation basis on $Q$. The first two steps of the
resolution over $\Norm_G(Q)$ under \emph{Period and upper bounds}
in Appendix~\ref{app:period}, applied as under \emph{Shifts and
tensor products} in Appendix~\ref{app:syzygy}, show that $\Omega^2$
twists the head of the projective Brauer quotient by the
character of the action on $Q$. Starting from a self-dual
choice, duality inverts this twist. Thus there are exactly
two self-dual choices and
\[
            D_s^-=\Omega^{10}D_s^+,\qquad
            \Omega^{20}D_s^+\simeq D_s^+ .
\]
All syzygies are minimal.

Write $\mathcal{T}$ for tensoring with the lattice of character
$\chi_2$ and projecting by $b$. The sections of
$\mathcal{T} D_{53}^-,\mathcal{T} D_{91}^-$ have multiplicities
$(0,3,3,1,1)$ and $(0,3,4,1,1)$ on the $\Phi_s$ in the order
above. Indeed multiply the ordinary characters by $\chi_2$, take
scalar products with the principal block characters and compare the
values at $uz$. Each summand over $16,29$ is self-dual by
uniqueness. The constituents $2,3$ are absent, so both products contain
$D_{16}^-,D_{29}^-$ once each. Shifting by $10$ gives the
corresponding assertion for the plus signs. Tensoring and
projection are exact and preserve projectives. Thus the
cover in each degree of a summand is a summand of the image
of the cover in that degree, by splitting off the redundant
projectives in the resulting resolution.

For the character calculations in Appendix~\ref{app:syzygy},
\emph{Restriction to $Q$}, the following argument explains why the first $37$ projective
characters and the support bounds suffice here. Among the first
$36$ ordinary characters, $b(\chi_{16}\chi_{17})$ contains only
$1,34$, once each. As a projective character containing $\chi_1$,
it contains $S$. Thus $S$ omits all the other characters through
$36$. The three dual pairs omit the first $22$ by
Appendix~\ref{app:period}, and $J_{96}$ omits the first $36$.
This proves that the calculations for disjoint composition factors in
the products $\chi_5\chi_2,\chi_7\chi_2$ there use only known entries.
In the component of the symmetric square of $\chi_5$ in the principal block no
known projective column occurs, and the only possibilities for
a further projective summand would give $S=[1]$ or $[1,34]$.
Both have nonzero section. Also, among these constituents only
$34$ besides $1$ can contain the trivial composition factor.
Thus the enumeration there of the summands of the symmetric square
applies. In the final calculation for $D_{16}^-$ only $P_{17}$
contains $4$, and only $P_{15},J_2$ contain $14$. This proves
the stated characters without using the character of $D_1^-$.

Let $V_i,L_i,U_i$ be the $i$th syzygies of
$D_{16}^+,D_{29}^+,D_1^+$, with covers $B_i,C_i,M_i$,
respectively. Indices are taken modulo $20$. Duality sends
a syzygy at $i$ to that at $-i$ and a cover at $i$ to that
at $19-i$, by dualising the minimal sequences.

For a $kG$-module $Z$ the stable homomorphisms from the reduction
of the $i$th syzygy to $Z$ form the component of $\widehat{\mathrm{H}}^i(Q,Z)$
selected by a primitive idempotent of $kK_Q$ corresponding to the
Brauer quotient of the initial lattice. This follows by adjunction
in the stable category for $k[G/Q]$ with target $\Omega^{-i}Z$. Indeed on restriction to
$Q$ the nonfixed orbits give projective modules, and the fixed
cosets give the regular module of $K_Q$. The right translations by
$K_Q$ consequently form a basis of the stable endomorphisms
and act by precomposition under the adjunction. When $Z$ is simple the
dimension counts the multiplicity of its cover. Indeed a
nonzero map to $Z$ through a projective would split off that
cover. In particular $S$ is absent from the four resolutions
over $16,29,53,91$. For $D_1^+$ it occurs once at $0,19$
only. The augmentation selects the trivial twist, and for
a permutation module on $Q$ the map from invariants to
coinvariants induces an isomorphism between the Tate groups in degrees $0,-1$
by inspection on $k$ and $kQ$. The ten
successive shifts by $2$ run through the ten twists.

Use the walks on the two Brauer trees in
Appendix~\ref{app:period} and the tensor products under
\emph{Shifts and tensor products} in Appendix~\ref{app:syzygy}.
Write $q_i$ for the principal projection of the product
at step $i$, starting at $0$. Then $q_i$ bounds the sum
of the indicated syzygy characters and $q_i+q_{i+1}$ the
sum of their covering characters. The walk
$20,24,38,46,49,[41,42]$ tensored with $\chi_4$ or
$\chi_3$ bounds both signs at $53$ or $91$, respectively.
The walk from $5$ tensored with $\chi_2$ bounds the sum
for $D_{53}^+,D_{91}^+,D_{16}^+$. In the first walk all six
nonreal constituents are absent. In the second, scalar products with
the nonreal characters give $71,72$ once each at $3,17$ only,
and $44,45$ once each at opposite positions $5,15$ in some
order. Each of $89,90$ occurs once at $2,18$ and twice at
$3,4,6,14,16,17$ only.

\subsection*{The algebra for the self-dual projective lattices and the character of $J_{96}$}
For a projective $i$ whose ordinary constituents all have multiplicity $1$
write $S_i$ for its support. Use the first $37$ columns, and
later the first $38$ after (3). Every ordinary constituent is
realisable over the fraction field by Appendix~\ref{app:low},
\S1. On choosing bases of the multiplicity spaces
view the spaces of maps between projectives as lattices in the
corresponding spaces over the fraction field of $\OO$. For arbitrary $\OO G$-lattices $L,N$ the
dual of $\Hom_{\OO G}(N,L)$ under $|G|^{-1}\operatorname{tr}(vu)$
consists of the maps $L\to N$ factoring through a projective
lattice. Apply the elementary trace argument given in
Section~1 of Appendix~\ref{app:positive}, under \emph{Maps
supported on a single constituent}. In particular the pairing is
perfect if either lattice is projective. For the projectives
under consideration its formula, up to a unit, is
$\pi^{-2}\sum_h d_hu_hv_h$, with $d_h=\chi_h(1)$, since
$|G|_{11}=11^2$. All these degrees are prime to $11$ by the
ordinary table. Lemma~\ref{lem:orderpair} gives
\[
 \End(i)=\OO {\bf1}+\pi\{v\in\OO^{S_i}\mid\textstyle\sum d_hv_h=0\bmod\pi\}.
 \tag{1}
\]

For $i\ne j$ and a common constituent $h$ let $b_{ij}$ be the
valuation of the projection of $\Hom(i,j)$ at $h$, suppressing
$h$ in the notation. By the same lemma the intersection
with the $h$-axis has valuation $2-b_{ji}$ and
$1\le b_{ij}+b_{ji}\le2$. A coordinate with sum $2$ splits off.
On the remaining components divide each entry by a generator
of the corresponding projection and reduce modulo $\pi$.
The two spaces of residues are orthogonal complements for
the resulting diagonal pairing. Both project onto each
coordinate, and neither contains a nonzero vector supported
on one coordinate.

Choose unimodular invariant symmetric forms on these projectives
as in Appendix~\ref{app:low}, \S6.
For a real constituent let $p_i$ be the valuation
of the form on its multiplicity space relative to a fixed
invariant form on the ordinary constituent. The adjoint of an
entry between two multiplicity spaces of dimension $1$ multiplies
it by the ratio of the target and source forms. Hence
$b_{ji}=b_{ij}+p_j-p_i$.
Thus $b_{ij}+b_{ji}=1$ just when the two parities differ.
The number of such constituents is even for each pair, since taking
adjoints gives an isomorphism of the two spaces of residues.

Fix parity $0$ on the first occurrence of each constituent. For each
pair $i,j$ sum $p_i+p_j$ over the common constituents and set the sum
equal to $0$ modulo $2$. Elimination gives ranks $102,105$
on $103,106$ variables for $37,38$ projectives, respectively.
For the nonzero solution each pair with differing parities
has exactly two common constituents and the parities differ on both.
Take $p_i=0,1$ by rescaling. Then $b_{ij}=1$ except when
$(p_i,p_j)=(0,1)$, in which case it is $0$. In one direction
of each such pair it is possible to arrange that $(1,1)$ spans the
space of residues by multiplying basis vectors by units. Indeed
the matrix with rows $e_{ih}-e_{jh}-e_{iq}+e_{jq}$ for the
ratios on common constituents $h,q$ has $67,69$ pivots equal
to $\pm1$, respectively, one for every ratio. Orthogonality
determines the space in the opposite direction. For the zero
solution the entries between distinct projectives range
independently over $\pi\OO$.

For a pair with sum $1$, a map attaining the minimum on
one component attains it on both. Each of its two projections
generates the corresponding fractional ideal.
Such a map generates the lattice over the source
endomorphism ring by (1), since one can balance the congruence
at a third component. For distinct projectives $i,j,l$ on a common
constituent write $d(i,j)=b_{ij}+b_{ji}$. Then
\[
 b_{ij}+b_{jl}-b_{il}
     =\tfrac12\bigl(d(i,j)+d(j,l)-d(i,l)\bigr)
\]
by taking adjoints. Suppose that $d(i,j)=d(j,l)=1$ and
$d(i,l)=2$. A composite attaining the two minima attains the
projected minimum at this constituent. Its component there,
with zeros elsewhere, is also a map of lattices since that
coordinate splits off for $d(i,l)=2$.

\paragraph{Computing covers.}
A nonsimple self-dual indecomposable module has socle in
its radical. Thus each self-dual simple in its head occurs
there at most half as often as in the whole module. For
$D_{53}^+,D_{53}^-,D_{91}^+,D_{91}^-$ this gives the covers
$17,10,16,5+14$, respectively, as for $X_0,X'_0,O_0,T_0$
just before \emph{Period and upper bounds} in
Appendix~\ref{app:period}.

For $5+14$ the common constituent $22$ has exponent $1$ in both
directions, with the two form valuations normalised equally.
Both components of the cover map at $22$ are nonzero and have the same
valuation in the ordinary target. Otherwise one component is zero or
can be eliminated by an elementary automorphism of the source.
The saturated kernel would split into two nonzero parts,
since $5,14$ also contain $31,32$, respectively. This is
impossible since the minimal syzygy of an indecomposable
nonprojective module is indecomposable by stable equivalence
and Krull--Schmidt. Therefore normalise the two
coefficients by units. For a chain of such common constituents one
can normalise successively if separating the chain at any common
constituent leaves nonzero kernels on both sides.

The calculation leading to (2) and (4) is as follows.
Let $\Lambda$ be the basic block order. For every projective
source $i$ under consideration take the kernel of composition
with the preceding map in the lattice of maps from $i$ into
the preceding projectives. At the first step use the ordinary
projections just described. Use (1) on the diagonal and
the projected ideals, residue generators and intersections
above off the diagonal. Eliminate the ordinary equations
one pivot at a time, choosing an entry of least valuation
in the remaining matrix. This computes the saturated kernel
before reduction. In its reduction divide out the span of all
composites $i\to j\to P$, where $P$ is the preceding projective
term, the first map is radical and the second belongs to the
kernel for $j$. All maps between distinct projectives are used,
and on the diagonal those of zero common residue. Lifts
of a basis of each quotient give the columns of the next
cover. Indeed $\Hom$ from a projective commutes with
reduction, covers lift by Nakayama's lemma and the kernels
are saturated.

Let $e$ be the sum of the idempotents used. If the full
cover uses only these projectives, the cover over $e\Lambda e$
is its restriction since
$e\rad(\Lambda)e=\rad(e\Lambda e)$. Its columns lift back
by evaluation at these idempotents. Otherwise the
computed head multiplicities are upper bounds, since every
simple quotient supported on $e$ survives. Take the next
kernel over $e\Lambda e$ as the restriction of the kernel over
$\Lambda$ only after proving equality for the preceding cover.

In degrees $0,1$ for $D_{91}^+$ the walk from $20$
excludes $96$ and the nonreal constituents. The trivial head is
absent by the Tate calculation. For the zero parity solution
the calculation at the first kernel $[62,78]$ gives
$4+10+2P_{11}+13+16+18$, again containing $16$. But the
simple reduction of $\chi_6$ occurs in the head in degree $0$.
Its Tate group in degree $0$ restricts to a single simple module
of dimension $91$. By the permutation restriction and the ten
twists it occurs in the heads only at $0,19$ modulo $20$.
Thus it is necessary to take the nonzero parity solution, also on
extending the list. For the first $37$ projectives this gives
\[
\begin{array}{c|ccccc}
 &0&1&2&3&4\\\midrule
 53^-&10&4&3&25&\\
 91^-&5,14&20&7&25&21,23\\
 91^+&16&11&2&23,J_{73}&27,30,J_{119}
\end{array}                                                     \tag{2}
\]
Commas here and below separate direct summands. The degree
at the top is counted from the indicated sign. The next step is to
show that $J_{96}$ does not occur at any of these steps.

\paragraph{Two induced characters.}
Write $J=J_{96}$. It contains $96$ once and otherwise only
constituents of index greater than $147$ by Appendix~\ref{app:period}. The remaining
seven projectives contain $1,44,45,71,72,89,90$, respectively.
Induce the trivial character of $2^{1+24}.\mathrm{Co}_1$ and
the nontrivial linear character of $3.\mathrm{Fi}_{24}'.2$ to $G$.
The corresponding tables are \texttt{2\textasciicircum{}1+24.Co1} and \texttt{3.F3+.2} in CTblLib~\cite{CTblLib}.
These subgroups have $11$-part $11$, and both linear characters
are trivial on a Sylow $11$-subgroup. Thus the induced lattices
are summands of sums of $\OO[G/Q]$, by induction from such
a Sylow subgroup and splitting by the index.
Taking scalar products after restriction with the two linear
characters, using the table fusions of these two maximal
subgroups, gives total multiplicities $33,348$ on the
principal block characters. On substituting the values at $uz$ the
sections are $\Phi_1+\Phi_{53}$ and $\Phi_{91}+\Phi_{29}$,
respectively. Each summand of vertex $Q$ is therefore
self-dual by uniqueness. Augmentation selects $D_1^+$ in the
first induction, and the missing $10$ excludes $D_{53}^-$.
In the second the missing $9,14$ exclude both minus signs.
Removing $D_1^+,D_{53}^+$ and $D_{91}^+,D_{29}^+$,
respectively, leaves projective characters.

Write $K=[96,172,187]$. The first projective character left after subtraction is
\[
  1+13+15+J_{119}+23+29+30+K
\]
in projective notation except for $K$. The absent $32$ leaves
only $J$ to contribute $96$. The multiplicities of $13,15,1,J_{119}$ on
$21,14,34,119$ are forced successively. Of the known columns only $23,29,30$ can occur
in the remainder. Thus $J=K+aP_{23}+b_0P_{29}+cP_{30}$ for
integers $a,b_0,c\le1$, with $a,b_0\ge0$ by $162,169$.
The component of $\chi_{25}\chi_6$ in the principal block is projective since
$\chi_{25}$ has defect $0$. It too omits $1,44,45,71,72,89,90$.
Elimination on the ordinary character coefficients gives rank $38$ for the
first $37$ characters together with $K$, and coefficients
$1,0,1$ at $K,29,30$, respectively, for this product.
Thus the product contains $J$ once and the coefficient of
$29$ after replacing $K$ by $J$ is $-b_0$. Hence $b_0=0$.

Starting at $D_{53}^-$ the characters through degree $2$
are $[10,21],[36,62],[77,93]$, all disjoint from $J$.
The third kernel has character $[112,162]$. If $J$ occurs
in its cover, the fourth kernel omits $32$ since no possible
cover meeting $[112,162]$ contains $32$. The fifth syzygy
also omits $32$ by the walk. Thus among the possible summands
of the fourth cover only $J$ can contain $96$. Take a map
$17\to J$ attaining the minimum on the sole common constituent
$96$. Its image in the third cover lies in the fourth kernel.
Lifting to the fourth cover would express its $96$ entry
through radical entries between copies of $J$, raising the
minimum valuation. This contradiction excludes $J$.
Starting at $D_{91}^-$ the first four characters are
$[9,18,22],[22,31,32],[76,131],[112,158]$, disjoint from
$J$. In degree $4$ the kernel $[162,183,189]$ and the bound
for the fifth syzygy both omit $96$. This proves the first
two lines of (2).

Suppose $a=1$. Every map $J\to3$ is supported at $162$.
It lifts through $25\to3$ on the kernel $[112,162]$ in
(2). The lift is zero at $112,158$, so lifts further
through $21+23\to25$ in the second line of (2). Indeed the
kernels in these projectives are the intersections with
the indicated rational subspaces, by saturation. The maps
$25\to3$ and $23\to25$ can be chosen to attain the minimum valuations on
$112,162$ and $162,189$, respectively, by (1) and the
cover calculation. Only $23$ contributes at $162$ in the
last lift. Taking adjoints gives the reverse factorisations.
Thus every composite $3\to J\to3$ has valuation at least $3$
at $162$. The two pairs of outer maps each contribute $1$,
and the radical middle composite $23\to J\to23$ contributes
at least $1$ more. This contradicts perfection of the trace
pairing on the sole common constituent. Thus $a=0$ and $c\ge0$ by
$168$.

Suppose $c=1$. The walk from $20$ with $\chi_3$ omits $174$
through degree $4$, so $J$ cannot appear in the first four
covers for $D_{91}^+$. The next kernel and the bound for the
fifth syzygy both omit $96$, giving the last line of (2).
For the hypothetical character $K+P_{30}$ the parity equations
have rank $109$ on $110$ variables. In the nonzero solution
the parities agree with those on $30$ at $148,168,174,189$.
They differ from those on $21,23$ on their respective common
constituents $174,189$ and $168,189$.

Choose maps $J\to21,23$ attaining the minimum valuations on these two pairs.
Their composites into $25$ are supported only at $189$,
with equal valuations since each route has two successive
pairs with opposite parities. After a unit scaling they cancel.
The resulting map lifts through the cover in degree $5$ for
$D_{91}^-$, namely $27+30+J_{119}$ by duality and the last
line of (2). Only $30$ contributes $174$. Here
$d(J,30)=2$ and $d(30,21)=d(J,21)=1$, so the composite
through $30$ has valuation at least $1$ above the projected
minimum for $J\to21$. This contradiction proves
\[
                 J_{96}=[96,172,187].                           \tag{3}
\]
With $38$ projectives the two resolutions over $53,91$ use
no other projectives by the walk and the absence of $S$. For
clarity the covers starting at the positive signs in degrees
$0$ through $9$ are
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c|ccccc}
 &0&1&2&3&4\\\midrule
53&17&J_{32}&26,J_{91}&9,28,31&8,22,24\\
91&16&11&2&23,J_{73}&27,30,J_{119}\\ \midrule
 &5&6&7&8&9\\\midrule
53&21,31&25&3&4&10\\
91&21,23&25&7&20&5,14
\end{array}
\]
They follow by the kernel calculation above, and the others
by duality. Subtracting the character of each syzygy from
that of its cover gives the character of the next syzygy.

\subsection*{The resolutions at $16$ and $29$ before determining the last pairs}
Set
\[
\begin{gathered}Q'=P_2,\quad B'=P_{18},\quad I=P_3,\quad D=P_{23},\\
 A=P_{21},\quad E=P_{24},\; F=P_{20},\;
 Y=P_{25},\quad W=P_{26},\quad H=P_{31}.\end{gathered}
\]
Write $\tau,\bar\tau$ for the indices $71,72$ in the order
corresponding to $T,t$. By Appendix~\ref{app:period} each of
$T,t,X,x$ contains its corresponding nonreal constituent once
and otherwise only real constituents of index greater
than $22$. The first factors in $\chi_{47}\chi_4,\chi_{26}\chi_7$
have defect $0$. Below $131$ the projections of the two products onto the principal block
are respectively
\[
 [71,72,76,93^2,112^5,119^3],\qquad [89,90,91,119^6].
\]
The absence of $1,44,45$ forces the indicated dual pair
in each product. The two columns have the same multiplicities
on real constituents, excluding $76$ in the first and $91$ in the
second. No known real column containing $93$ can occur in the first
product. Hence $T_{93}=1$. The second induction above, after
subtraction, contains $89,90$ but misses $119,1,44,45$,
so $X_{119}=0$. Thus the only further possibilities below
$131$ are $112,119$ for $T,t$.
Since $b(\chi_{16}\chi_{17})$ contains $1$ once and omits
$44,45$, so does $S$. The two latter ordinary characters
therefore reduce to distinct simple modules by the support
bounds.

By tensoring the covers in degree $1$ for $91^+$ and $53^-$,
respectively, $B_1,C_1$ are summands of $\mathcal{T} P_{11}$
and $B_{11},C_{11}$ of $\mathcal{T} P_4$. Both products omit
$1,44,45,71,72,89,90$. In degree $0$, $B_0=J_2,C_0=19$ by the
repeated composition factors corresponding to $J_2,P_{19}$. In $B_{10}$ only $5,6,15,19$
correspond to composition factors of multiplicity at least $2$.
The last is excluded by the absence of
$3$ in $q_{10}+q_{11}$ for the walk from $5$. The constituents $18,14$
require $5,15$. Without $6$ the kernel would split into
nonzero summands on the disjoint supports of $5$ and $15$.
Thus the cover uses $5,6,15$ with common constituents $31,63$
successively. For $C_{10}$ the composition factors corresponding
to $P_{10},P_{15}$ each occur twice. Both projectives are required
and share $36$. At each common constituent the two
coefficients may be normalised as before. The end summands
have nonzero kernels at $22,36$ in the first case and
$21,63$ in the second.
The calculation on the first $38$ projectives gives
\[
\begin{array}{c|cccc}
 &0&1&2&3\\\midrule
 16^+ &J_2&3,21,23&(2,18,24,25,30,J_{119})&\\
 16^- &5,6,15&4,12,20&3,7,11,J_{32}&(2,18,25,26,J_{91},J_{96})\\
 29^+ &19&6,7,31&(12,24,25,26)&\\
 29^- &10,15&4,12,13&1,3,7,11&(2,18,25,26)
\end{array}                                                       \tag{4}
\]
Round brackets denote upper bounds on the part in these $38$
projectives. To prove the two assertions in degree $2$ for
the resolutions starting at $D_{16}^-,D_{29}^-$, first consider the maps for $B_{11}$
and $B_{12}$. An entry $i(a,b)$ denotes a map to $i$
attaining the minimum valuations on the components $a,b$. Scale by units to cancel
on common components.
\[
\begin{array}{c|l@{\quad}c|l}
 B_{11}&\text{targets}& B_{12}&\text{targets}\\\midrule
 F&5(22,31),6(31,76)&J_{32}&F(32,131)\\
 12&6(63,76),15(63,77)&11&4(62,93)\\
 4&15(36,77)& I&12(77,112),4(77,93)\\
 &&7&F(76,131),12(76,112)
\end{array}
\]
Each of these maps generates the maps from its source to
the kernel over the endomorphism ring of its source. Indeed for
one pair this follows from (1). For two pairs meeting in
one component, the coefficients relative to the chosen entries
are congruent modulo $\pi$ on each pair. Cancellation gives
the same ratio at the common component, so there are three
coefficients with a common residue. They can be chosen
in (1) by balancing at a fourth component. The cancellations at
$31,63$ use the normalisations of the initial cover, those
at $77,76$ two routes with equal valuations by the formula
following (1). For a projective occurring once in the cover,
such a generator lifts to a map whose component at that projective
is a unit, since its image in the head is nonzero. Thus these maps can be used as
columns.

The bound $q_{12}+q_{13}$ from the walk from $5$ leaves
only $X,x$ besides the four summands in $B_{12}$. Their only
possible common constituent with $B_{11}$ is $131$ in $F$.
Every such map factors through $7\to F$ on $76,131$ by
the resolution for $D_{91}^-$. The other component
$7\to12$ vanishes after precomposition from $X,x$, since
they miss $76,112$. Thus neither extra summand occurs. With
all summands present, the four computed multiplicities
for $B_{12}$ are exact.

\paragraph{Excluding $112$ from $T,t$.}
At $93$ choose form valuations $0$ on $Q',B',4$ and $1$
on $I,11$. Use dual bases on $T,t$ and normalise so that
for $Z=T,t$ both exponents between $4$ and $Z$ equal $1$.
Indeed $93$ is their sole common constituent and the sums of the exponents in opposite directions
are $2$. A map $Z\to4$ lifts through $I\to4$ on $77,93$
by the $53^-$ resolution. Since $b_{I,4}=1$ it follows that
$b_{ZI}=0$ by lifting and composing in turn. Likewise a map $Z\to11$ lifts through
$Q'\to11$ on $68,93$ by $91^+$, so $b_{Z,11}=b_{Z,Q'}$.
By adjunction $b_{11,Z}=1+b_{Q',Z}$, and $11,Z$ have only
$93$ in common. Thus $b_{Z,Q'}+b_{Q',Z}=1$. The exponents
from $Q'$ to $T,t$ sum to $1$ by adjunction and are
nonnegative by precomposition from $4$. Choose the names
so that the first exponent is $0$. This gives
\[
\begin{array}{c|cc|cc}
 &\to T&\to t&T\to&t\to\\\midrule
 4&1&1&1&1\\
 Q'&0&1&1&0\\
 11&1&2&1&0
\end{array}                                                        \tag{5}
\]
These normalisations also show $b_{Tt}\ge1$ and $b_{tT}\ge0$,
by precomposition from $Q'$ and $4$ respectively.

Regard a map $Z\to12$, supported only at $112$, as a map
into the $12$ component of $B_{11}$. It lands in $V_{12}$
since $B_{10}$ misses $112$. Lift through the four columns
of $B_{12}$ above. For the component into $I$ remove
the entry at $93$ without changing $112$. For $t$ subtract
through $Q'\to I$ by (5), since $Q'$ misses $112$.
For $T$ the $93$ entry has positive valuation. Its continuation
to $4$ cancels the composite through $11$, where the first
map already has valuation at least $1$ and the two final
exponents agree. This entry can be subtracted on $93$ alone.
Indeed at a constituent of multiplicity $1$ in the target,
multiplication by $\pi$ takes the projection into the
intersection with the coordinate axis, as shown below.
The remainder into $I$ factors through $Y\to I$ on
$112,162$ by $53^-$.

The entry into $7$ at $131$ cancels the entry through $J_{32}$
on the way to $F$. Normalise the form valuations there to
$0$ on $F,W$ and $1$ on $7,J_{32}$. Both final exponents
into $F$ are $1$. A map $Z\to J_{32}$ has support contained
in $131,172$, so lifts through $W+J_{91}$ on the kernel
$[91,131,172]$ for $53^+$. Only $W$ contributes at $131$
and $b_{W,J_{32}}=b_{W,7}=0$ there. Thus after multiplying by a unit
subtract a map through $W$ with the given entry into
$7$ at $131$ without changing $112$. The remainder factors
through $Y\to7$ on $112,158$ by $91^-$. These subtractions
are made on separate components to determine their projections
at $112$.

At $112$ the form valuations are $0$ on $12,Y$ and $1$
on $I,7$. The two routes from $Y$ to $12$ therefore have
valuation $1$. The projection of $\Hom(Z,12)$ is contained
in $\pi$ times the projection of $\Hom(Z,Y)$, and similarly
for the reverse maps by applying this inclusion to $Z^\vee$
and taking adjoints. Any composite $Y\to Z\to Y$ is radical
and hence divisible by $\pi$ on the component of multiplicity $1$ at
$112$. Thus every composite $12\to Z\to12$ has valuation at
least $3$ there. Since this is the only common constituent, the
trace pairing takes values in $\pi\OO$. Perfection forces
both lattices to vanish, so $T_{112}=0$.

For the projection assertion used above, let $i$ be a
self-dual indecomposable projective with multiplicity $1$ on a common
real constituent $h$, and $Z$ an indecomposable projective
not isomorphic to $i$, of arbitrary multiplicity there.
A composite $i\to Z\to i$ acts on $h$
by a multiple of $\pi$. Multiplying the $h$ projection
of a map $Z\to i$ by $\pi$ and setting the other entries
to $0$ thus pairs integrally with every reverse
map. By perfection of the pairing this is a map of lattices.

For $C_{11}$ take $13\to10$ on $21,62$, $4\to10,15$
on $36,62$ and $36,77$, and $12\to15$ on $63,77$.
For $C_{12}$ take
\[
 \begin{array}{c|l}
 1&13(34,68)\\
 11&13(62,68),4(62,93)\\
 I&4(77,93),12(77,112)\\
 7&12(76,112).
 \end{array}
\]
The same argument with two or three congruent coefficients
applies, with cancellation at $36$ for $C_{11}$ and
$62,77$ for $C_{12}$. By tensoring the cover in degree $2$ for $D_{53}^-$, $C_{12}$ is a summand
of $\mathcal{T} I$, which omits $1,44,45$. The pair $X,x$
misses the preceding cover. Maps from $T,t$ into that cover
are supported only at $93$ in $4$. They lift through $I\to4$
and the other component $I\to12$ vanishes on precomposition since $T_{112}=0$.
Thus no further summand is needed. This proves (4), giving
\[
\begin{aligned}
 V_2&=[93,112,162,168,174,175,183,189],\\
 V_{13}&=[68,78,91,93,96,112,131,158,162,172],\\
 L_{13}&=[68,73,78,93,112,131,158,162].
\end{aligned}                                                       \tag{6}
\]

\paragraph{The pair on $44,45$.}
Let $\nu_s$ be the irreducible Brauer character of $M_{12}$ of
degree $s$. For $h=44,45$ and $z$ an $11$-regular element of
$M_{12}$, the ordinary tables give
\[
 \chi_h(uz)=\nu_1(z)-\nu_{16}(z),\qquad
 b(\chi_2\chi_h)=\chi_{174}.
\]
Take a lattice $N$ with character $\chi_{44}$, which occurs once in
its projective and has simple reduction. Its section is the
difference of the Brauer characters of
$\widehat{\mathrm{H}}^0(Q,N),\widehat{\mathrm{H}}^1(Q,N)$. Indeed split into
eigenspaces of the commuting regular element $z$ and apply
the cyclic lattice decomposition of Appendix~\ref{app:period}.
The trivial lattice, the cyclotomic lattice and $\OO Q$ give
traces $1,-1,0$ at $u$, respectively. Both integral Tate
groups are killed by $\pi$, so reduction gives
\[
 0\to\widehat{\mathrm{H}}^0(Q,N)\to\widehat{\mathrm{H}}^0(Q,N/\pi N)
       \to\widehat{\mathrm{H}}^1(Q,N)\to0 .
\]
Thus a factor over $16$ occurs in the middle term. The ten
even shifts detect all its extensions, so the corresponding
cover occurs in some even degree. The walk from $5$ allows
one of $44,45$ in $V_5$ and the other in $V_{15}$, once each.
Since $B_i$ has character $V_i+V_{i+1}$ and each of these constituents is
found in just its own cover, duality and subtraction give
$R$ once at $4,5$ and $r$ once at $14,15$, after naming
the two projectives.

To exclude this pair from $C_i$, use the covers of
$D_{53}^+$ above. Only degrees $4,5,14,15$ meet $174$,
once each. In degree $4$ only $E$ contributes this constituent.
In degree $2$ take the maps $W,J_{91}\to J_{32}$ attaining the minimum valuations
on $131,172$ and $91,172$. In degree $3$ take
$H\to W$, $9\to W,J_{91}$ and $28\to J_{91}$ attaining the minimum valuations on
$158,194$, then $172,194$ and $172,192$, then $159,192$,
respectively, cancelling at $172$. Hence the maps land in
the third kernel.
In the fourth term choose
$8\to H$ on $173,183$ and $E\to H,9,28$ on
$183,194$, $192,194$, $169,192$, cancelling at $194,192$.
In degree $3$ the projections at $159,158,172$ require
$28,H,9$, respectively, and in degree $4$, $169$ requires
$E$. The component of $8\to H$ of minimum valuation at $173$
cannot be obtained through $22$, since $8,22$ share only
$173$, so $d(8,22)=2$. Thus the indicated lifts are units
on the corresponding summands of the cover. The fifth kernel
contains a map from $A$ to $E,8$ attaining the minimum valuations on $174,183$ and
$181,183$, with cancellation at $183$.

Write $N_*=\mathcal{T} N$, so its dual is obtained from the dual of
$N$ and both have character $\chi_{174}$. On reduction a
map from the fourth syzygy to either lattice is detected by
precomposition with the component from $E$, since the other summands of the cover
omit $174$. It must vanish on the chosen $A\to E$.
Precomposition by this map on the two lattices of rank $1$
of maps to $N_*,N_*^\vee$ has valuations summing to $1$.
Indeed for a projective $P$ the trace divided by $|G|$
pairs $\Hom(P,N_*)$ perfectly with $\Hom(N_*,P)$, by evaluation
on $\OO G$ and passage to summands. Taking adjoints changes precomposition
on maps to $N_*^\vee$ into postcomposition on maps from $N_*$.
Transposition under the perfect pairing therefore gives the second
valuation as that of precomposition on maps to $N_*$ by the
adjoint $E\to A$. The composite on $174$ has
valuation $1$. Thus on at least one side precomposition
remains nonzero on reduction, and the two Hom dimensions
sum to at most $1$.

The self-adjointness of $\mathcal{T}$ now bounds the total number of the two
covers at degree $4$ over $16,29$ together by $1$, since
both fourth syzygies occur in the image under $\mathcal{T}$
of the fourth syzygy over $53$. The bound is attained at
$16$. In the resolution over $29$ the only possible degrees
are $4,5,14,15$ by the same adjunction at $174$. Absence in degree
$4$ therefore gives absence throughout by subtracting successive
characters at $44,45$ and applying duality.

\paragraph{Constituents of small index and degrees of Tate cohomology.}
The bound $q_{13}+q_{14}$ for $B_{13}$ omits $71,72,44,45$,
excluding $T,t,R,r$. In (4) and (6) the constituents $68,78,91,96,112$
therefore force $Q',B',J_{91},J_{96},Y$, respectively,
with only $W,X,x$ optional. By $B_6=B_{13}^\vee$ and
$V_7=V_{13}^\vee$ the entries of $V_6=B_6-V_7$ through
$112$ are exactly one $73$, one $93$ and possible $89,90$.
The only entry through $112$ in $V_5$ is the constituent at $44$ or $45$ by the
walk from $5$. Thus $B_5=V_5+V_6$ bounds the constituents
of $R$ through $112$, and duality gives the bound for $r$.

In the following calculation over $k$ use the same letters
for lattices and their reductions. For a $kG$-module $Z$ the support of
$\st(V_*,Z)$ consists of the degrees $i$ with $\st_{kG}(V_i,Z)\ne0$,
and similarly for $L_*$ in place of $V_*$. For a simple module it gives
the occurrences of its projective cover. Write $I_j=\{j,19-j\}$ modulo $20$.
In the Cartan matrix of $M_{12}$ the multiplicities for $16$ are
$(0,0,0,1,3)$ in the order $1,53,91,29,16$. Thus in the calculation for $V_i$ the
modules of either sign over $1,53,91$ have empty support.
For $29,16$ the support lies in $I_0\cup I_{10}$. Indeed a
sole relevant factor in the projective Brauer quotient is
self-dual. For three factors the head and socle account for
two with the same self-dual extension and the third must also
be self-dual. For $L_i$ the corresponding vector is $(0,0,1,2,1)$, with the
two factors at $29$ both accounted for by the head and
socle. Thus $D_{29}^+$ and $D_{29}^-$ have supports $I_0$
and $I_{10}$, respectively, for $L_i$.

If a simple factor occurs once, its support is contained in
the union of the support of the module and the degrees
adjacent to the supports of the other factors. Indeed take
the two short exact sequences defining this subquotient and use
the long exact sequences of stable homomorphisms, with a composition
series on either side. For a further restriction on the degrees apply
$\Hom(P,-)$ over $k$ from a projective to the minimal resolution
extended in both directions by periodicity.
If $\dim\Hom(P,P_i)=1$, a term containing $P_i$ must have
a neighbour with a nonisomorphic summand admitting a nonzero map
from $P$. Otherwise the line would consist of cycles with
zero projection of the boundaries, since the radical of
$\End(P_i)$ annihilates it.

For $V_i$, among the five simple reductions at
$1,2,3,4,6$ only the reduction at $2$ has nonempty support,
namely $I_0$. Apply these two restrictions in the following order
and remove degrees excluded by (4) and its dual.
\[
\setlength{\arraycolsep}{3pt}\begin{array}{c|cccccccc}
\text{projective}&10&13&14&1&15&5&4&20\\
\text{factor in}&91^+&53^-&53^+&1^+&16^+&29^+&29^-&91^-\\
\text{support bound}&\emptyset&\emptyset&\emptyset&\emptyset&I_{10}&I_{10}&I_{11}&I_{11}\\\midrule
\text{projective}&6&12&7&3&11&2&18\\
\text{maps from}&P_5&&P_6&P_{15}&P_{10}&P_{13}&P_{16}\\
\text{factor in}&&16^-&&&&&\\
\text{support bound}&I_{10}&I_{11}&I_{12}&I_1\cup I_{12}&I_{12}&I_{13}&I_{13}
\end{array}
\]
To find the composition factors take the scalar products of the
ordinary character of the indicated module with the known
projective characters. For example $D_{16}^-$ has the factors
at $5,6,15,19$ twice and those at $12,20,J_2$ once each.
When applying $\Hom(P,-)$ take the neighbours of
the union of the supports of the other projectives with a
common constituent. For example, besides $Q'$, $P_{13}$ has a common constituent with
only $1,4,10,11,13,16$ among the first $38$ projectives. Of these
only $4,11$ have nonempty support, contained in $I_{11}$
and $I_{12}$. After (4) and duality this leaves at most
$I_{13}$ for $Q'$.

These calculations use only the five characters $\chi_1,\chi_2,\chi_3,\chi_4,\chi_6$ and
$9,10,14,18,\allowbreak 21,22,\allowbreak 31,32,34,36,\allowbreak
62,63,68,\allowbreak 76,77,78$. The two tensor products and
the second induction exclude these constituents from $T,t,X,x$,
and the bound from $V_5,V_6$ excludes them from $R,r$. The trivial
factor has empty support. Thus no further entries of $S$
are needed.

Only $T,t$ can contain $93$ in $B_2$ by the table and the
walk. In $B_1$ take $I,D,A\to J_2$ attaining the minimum valuations on $77,162$,
$162,189$, $181,189$, respectively. These are the generators
by (1). Define $\phi_{168}:Q'\to V_2$ and
$\phi_{175}:B'\to V_2$ by the pairs $93,162$ into $I$
and $162,j$ into $D$, where $j=168,175$, respectively.
Scale to cancel at $162$.

At $93$ a lift of $\phi_{168}$ through $B_2$ must use $T$
with exponent $0$ into $I$, since the route through $t$
has positive valuation by (5). In the exact complex obtained
by applying $\Hom(P_4,-)$ this gives the full rank $1$ of
the differential in degree $2$. Indeed $4$ meets $V_2$
only at $93$ and $4\to T\to I$ reaches the intersection
with that axis in $\Hom(4,I)$. Any line from $t$ could
be made into a cycle by subtracting a multiple of the
line from $T$. No boundary can project onto this line,
since only $T,t$ contain $93$ in degree $3$,
$b_{Tt}\ge1$ and the endomorphism entries are radical.
Thus $t$ is absent. The walk has just one occurrence of
each of $71,72$ at step $3$ and neither at steps $2$ or $4$.
Consequently $T$ occurs once and $t$ is absent in each
of degrees $2$ and $3$.

In $B_5$ only $R$ can contain $93$, so $R_{93}=1$ by
$V_5+V_6$. Normalise the dual bases at $R,r$ as for $T,t$
relative to $4$. In degree $4$ only $R$ can contain $93$.
The component $R\to T$ has valuation $0$ there. Indeed,
after applying $\Hom(P_4,-)$, its image must contain the
line in degree $3$, whose outgoing differential comes from a
radical endomorphism of $T$.

The two components $Q',B'\to R$ in degree $6$ also have
valuation $0$. Indeed the maps $13\to Q'$ and $16\to B'$
on their respective common constituents $68,78$ lift through $B_7$ since
$V_6$ misses both constituents. In $B_7$ only $11$ contains them.
The two entries from $11$ therefore attain the minimum valuations on the
pairs extending to $93$, since both routes to $68,78$
use two pairs of opposite parities and must attain the
minimum. Precompose by $4\to11$ attaining the minimum valuations on $62,93$.
Both components are nonzero on reduction, since the routes
to $Q',B'$ have the minimum valuation $1$ at their sole
common constituent with $4$. The outgoing differential on these
two lines has rank $1$ by $V_6$ and kills this vector.
Thus both its coefficients are nonzero, as asserted.

Choose isomorphisms between the copies of $R$ and between
the copies of $T$ in consecutive degrees and compose the maps
$Q',B'\to R\to T\to V_2$. Their components into $I$ have
exponent $0$ at $93$, hence also attain their minima at
$162$. The components into $D$ must then attain the minima
at $162$ by cancellation into $J_2$, since $I,D$ have equal
form valuations there. The congruences on the two pairs
give nonzero components also at $168,175$, respectively.
In particular
\[
       R_{162},R_{168},R_{175},T_{162},T_{168},T_{175}\ \ge 1.      \tag{7}
\]

\paragraph{The same orientation over $29$.}
In the resolution over $29$, among the five simple reductions
at $1,2,3,4,6$ only the head of $P_{19}$ occurs in the heads
of the syzygies, in degrees $I_0$. The modules of either sign
over $16,91$ have support contained in $I_0\cup I_{10}$,
since each has one self-dual factor over $29$ in the
projective Brauer quotient. The signs over $1,53$ have empty
support and the factors of $D_{53}^+$ exclude $14$.
Applying (4) and duality as above gives the following
upper bounds in order.
\[
\setlength{\arraycolsep}{3pt}\begin{array}{c|cccccccc}
\text{projective}&10&15&13&1&5&4&F&6\\
\text{factor in}&91^+&16^+&53^-&1^+&29^+&29^-&91^-&\\
\text{maps from}&&&&&&&&P_5\\
\text{support bound}&I_{10}&I_{10}&I_{11}&I_{12}&\emptyset&I_{11}&\emptyset&I_1\\\midrule
\text{projective}&12&11&2&18&3&7\\
\text{factor in}&16^-&&&&&\\
\text{maps from}&&P_{10}&P_{13}&P_{16}&P_{15}&P_6\\
\text{support bound}&I_2\cup I_{11}&I_{12}&I_{13}&I_{13}&I_2\cup I_3\cup I_{12}
  &I_1\cup I_2\cup I_3\cup I_{12}
\end{array}
\]
For example in bounding the support for $F$ the other factors
of $D_{91}^-$ are at $5,14,19,17$. Only $19$ has nonempty
support. Thus before removing the known degrees one obtains
$I_0\cup I_{10}$ and the neighbours of $I_0$, leaving
nothing after (4). On applying $\Hom(P_{14},-)$ the only
possible summand left is $J_{32}$, with a single common constituent,
so it is absent. Applying $\Hom(P_{17},-)$ then excludes
$J_{96}$ in the same way.

In $C_{13}$ take maps from $Q',B'$ into $11,I$ attaining the minimum valuations
on $68,93$ or $78,93$, respectively, into $11$ and on
$93,162$ into $I$. Add $Q'\to1$ on $68,73$ and scale for
cancellation at $68,93$. These two projectives occur once by
(4) and (6), since they alone can contribute $68,78$.
Since the projections generate the corresponding fractional ideals, these
choices can be made in the cover.

In $C_1$ the maps $6,7,H\to19$ can be chosen to attain the minimum valuations
on $31,76$, $76,158$ and $158,173$. In $C_2$ take the
$12$ column on $63,76$ and $76,112$ into $6,7$, cancelling
at $76$. Only $12$ contributes at $63$ by (4). There
are also maps from $Y,W$ to $L_2$ on $112,158$ and
$131,158$ into $7$, completed on $158,183$ and $158,194$
into $H$ to cancel at $158$. These need not be columns
of the cover.

The bound in (4) excludes $7,I$ in $C_2$. Applying
$\Hom(P_6,-)$ gives dimension $2$ on both $C_2$ and $L_2$, so
$\Hom(P_6,L_3)=0$. Also $\Hom(P_6,C_4)=0$,
so $7$ is absent from degree $3$ by exactness. Applying
$\Hom(P_{15},-)$ gives dimensions $2$ and $1$ instead, again
$0$ in degree $4$. Thus $I$ occurs once in degree $3$.
Indeed the only possible summand left in that degree meeting
$15$ is $I$, with one common constituent.

Lift the chosen map from $Y$ to $C_2$. Use $I\to12,Y$
attaining the minimum valuations on $77,112$ and $112,162$. The two composites
into $C_1$ meet only at $112$ in $7$ and can be cancelled
after multiplying one by a unit. The resulting map into $L_3$ is zero
at $93$, since $12,Y$ omit it. It attains the minimum at $77$
and can be used as a column in $C_3$, since only $I$ there
contains $77$.

By (5), on applying $\Hom(P_4,-)$ the line for $t$ cannot
be hit by radical entries from $T,t$. For the line for $T$
use $\Hom(P_{11},-)$ instead. Indeed the exponents from
$11$ to $T,t$ are $1,2$ and $b_{tT}\ge0$. In degree $2$
any such line would be a cycle, since degree $1$ misses
$93$. The only other summand in degree $3$ containing $93$ is the
chosen $I$ with zero entry there. Thus both projectives are
absent at degree $2$. They are absent also in degree $3$,
since the only possible summands at $93$ in degree $4$ are $T,t$.

After applying $\Hom(P_{11},-)$ the image in degree $3$
must contain the line for $I$. Its $93$ entry has exponent $1$. Only $T$ in degree
$4$ can attain it, with an entry of exponent $0$ into $I$.
This also attains the intersection at $93$ on applying
$\Hom(P_4,-)$. For either functor an additional line could be
made a cycle by subtraction. It could not be hit for the
corresponding functor since degree $5$ can have only $T,t$ at $93$.
Thus there is exactly one $T$ and no $t$ in degree $4$.

The outgoing rank on these lines in degree $5$ is now
$0$ for both functors. After applying $\Hom(P_4,-)$ a line
for $t$ cannot be hit, even from $Q',B'$ in degree $6$. Indeed
$b_{Q't}=1$ and $b_{B't}\ge1$ by the route
$Q'\to T\to B'$ and adjunction, since $b_{Q'B'}=1$.
As degree $7$ omits both $71$ and $72$ by (4), ordinary
subtraction gives $1+w,w$ copies of $T$ in degrees $5$
and $6$, respectively, and no $t$ there. Thus in degree
$13$ there are $w$ copies of $t$. By (6), after applying
$\Hom(P_4,-)$ the outgoing map has rank $1$ here, attained by $Q'$
since $4\to Q'\to I$ has exponent $1$ at $93$. A line
from $t$ would again give a cycle after subtraction, and
degree $14$ gives only radical entries on that
line. Hence $w=0$.

Thus the two resolutions use the same projective.
The claim is that
\[
 C_{13}=Q'+B'+Y+\delta W+\mathcal{Z}^\vee,\qquad
 \delta=\mathbf1_{X_{131}=0}
\]
for a sum $\mathcal{Z}$ of $X,x$. By (4), (6) and the
exclusions above, $Y$ is required at $112$ and only
$W,X,x$ remain possible. Take the maps from $Y$ to $7,I$
attaining the minimum valuations on $112,158$ and $112,162$, cancelling at $112$.
These give a column by the argument with three coefficients.
A map $W\to L_{13}$ has only the component into $7$, on
$131,158$. A map attaining both minima generates the lattice of these maps by (1).

The following lattice calculation decides whether $W$ is
needed. At a real constituent of multiplicity $n$ in $Z$ and
multiplicity $1$ in one of the first $38$ projectives $i$,
use dual bases on $Z,Z^\vee$, where $(Z,Z^\vee)$ is one of the
three dual pairs. Write $A_i$ for the projection of $\Hom(Z,i)$
to this component and $A_i^0$ for the intersection of
$\Hom(Z,i)$ with that coordinate space. Use primes for
$Z^\vee$. The reverse
projection is $\pi^{p_i}A'_i$ by adjunction, up to a unit.
Thus the perfect trace pairing and the projection argument at $112$ give
\[
 A_i^0=\pi^{2-p_i}(A'_i)^\sharp,\qquad
 \pi A_i\subseteq A_i^0\subseteq A_i,
\]
where $\sharp$ denotes the dual under the ordinary pairing
of multiplicity spaces. Write $\nu$ for the valuation of
the determinant of a basis matrix and $w_i$ for the length of $A_i/A_i^0$.
Then
\[
 \nu(A_i)+\nu(A'_i)=n(2-p_i)-w_i,\qquad 0\le w_i\le n .
\]
In particular the length is the same for $Z$ and $Z^\vee$.
Take the valuations and lengths to be $0$ if $n=0$.

Suppose all maps from $Z$ and $Z^\vee$ to $i$ lift through
a sum of the known self-dual projectives. Suppose the maps
from these summands to $i$ attain the minima on pairs of
common constituents. At the component in question normalise the forms on
the contributing summands to have equal valuations, of
parity opposite to that for $i$. Then $A_i=A_i^0$.
Indeed using a lift and the adjoint of a lift gives
composites through $Z$ of the form
$i\to j\to Z\to l\to i$. The two outer exponents sum
to $1$. The middle composite has valuation at least $1$
by radicality for $j=l$ and by equal form valuations for
distinct $j,l$. Hence the trace contribution of this component
alone is integral against all reverse maps.

Apply this at $131$ with $p_F=p_W=0$ and $p_7=p_{J_{32}}=1$.
For any of the six projectives $Z$, the only possible
common constituent with $F$ is $131$, and those with $J_{32}$
are $131,172$. The kernels $[76,131]$ and $[91,131,172]$
in $F,J_{32}$ are covered by $7$ and $W+J_{91}$ in the
resolutions over $91^-,53^+$, respectively. Thus
\[
 A_F=\pi A_7,\qquad A_{J_{32}}=A_W\subseteq A_7,
 \qquad w_F=w_{J_{32}}=0 ,
\]
using also a map from $W$ to $7$ attaining both minimum valuations. The
determinant formula gives $w_7=w_W=n$ and
\[
 \operatorname{length}(A_7/A_W)+
 \operatorname{length}(A'_7/A'_W)=n .
\]
If $X_{131}>0$, choose $Z=X$ or $x$ with $A_W\ne A_7$.
A map to $7$ with projection outside $A_W$ already lands
in $L_{13}$, since it is supported on $131,158$. As
$A_W^0=\pi A_W=\pi^2(A'_W)^\sharp$, its projection pairs
with some reverse map from $W$ with valuation less than
$1$. The valuation is $0$ since $b_{W,7}=0$. The resulting
generator from $W$ factors through $Z$, so its composite
with every map to the simple head of $W$ is zero. Thus
$W$ is unnecessary.
If $X_{131}=0$, only $W$ can contain $131$.

\paragraph{Verifying the lengths of the quotients at $158,162$.}
For any of $Z=R,r,T,t,X,x$ now use $A_i$ at $162$ and
$B_i^*$ at $158$, with the same conventions on primes
and superscript $0$. Write
$m=Z_{162}, c=Z_{131},g=Z_{158},s=Z_{93}$.
At $162$ take form valuations $0$ on $J_2,Y,Q',B'$
and $1$ on $I,D$. At $158$ take $0$ on $19,Y$ and $1$
on $7,H$. The possible common constituents with $J_2,19$ are
$162,181,189$ and $158,173$, respectively. All maps to
them therefore lift through $I+D+A$ and $6+7+H$ by the
first kernels over $16,29$. Applying the preceding argument
with the lifts and their adjoints gives
\[
 A_{J_2}=A_{J_2}^0,\qquad B_{19}^*=(B_{19}^*)^0.
\]

In fact $A_{J_2}=\pi(A_I+A_D)=\pi A_D$. To see the
last equality note that the only possible common constituents
of $I$ and $Z$ are $93,162$. Any map to $I$ zero at $93$ lifts through
$Y\to I$ on $112,162$. The chosen maps $Y\to I,D$
both have exponent $0$ on $162$. For $T,R$ first
remove the $93$ entry using the maps into $V_2$ in the
proof of (7). They attain the minimum into $I$ at $93$,
and their $162$ entries into $I$ belong to $A_D$ by
cancellation into $J_2$. For $t,r$ use the adjoints of
the maps $Q'\to T,R$ of exponent $0$ at $93$, followed
by $Q'\to I$, and compare $Q'\to D$ at $162$. This covers
all cases since $X,x$ miss $93$. The determinant formula
now gives $w_D=m$ at $162$.

At $93$ the lift through $I\to4$ as in (5) gives length
$s$ for $I$, just as the lift through $7\to F$ gave $c$
for $7$ at $131$. These are also the lengths for $I$ at
$162$ and $7$ at $158$. Indeed each lattice has at most
two components, so both projection quotients are isomorphic to
the lattice modulo the sum of its two axis intersections.

Project the maps into $Y$ to $158,162$. The two separate
images are $(B_7^*)^0,A_I^0$ by the kernels $[112,158]$ in
$7$ and $[112,162]$ in $I$, since $Z$ misses $112$. The
intersections with the axes in this projection are
$\pi B_H^*,\pi A_D$. Indeed for zero entry at $162$ or
$158$ use respectively the kernels $[158,183,189]$ and
$[162,183,189]$ in $Y$, covered by $H+A$ and $D+A$ in
the resolutions of $D_{53}^-$ and $D_{91}^-$, respectively.
For the first cover see $M'_4=A+H_5$ under
\emph{The resolution of $X'_0$} in Appendix~\ref{app:period}
and for the second see (2) above. Applying duality to
$B_Y^*=(B_7^*)^0$ on the dual projective gives
$(B_Y^*)^0=\pi B_7^*$. This lies in $\pi B_H^*$, so
$B_{19}^*=\pi(B_7^*+B_H^*)=\pi B_H^*$ by the first
kernel over $29$. Hence
\[
 (B_7^*)^0/B_{19}^*\simeq A_I^0/A_{J_2}
\]
by the same argument with the two axes. For each quotient
add its length to that for the dual projective. The sums of the
determinant valuations for the numerators are $g+c,m+s$,
and those for the denominators $2g,2m$, respectively.
Thus for all six projectives
\[
                           g-c=m-s.                               \tag{8}
\]

\paragraph{Conclusion for $71,72$.}
Use the argument under \emph{The bounds on the character of
$T$ over $71,72$} in Section~\ref{minp:sec}. The spaces of
stable homomorphisms from the reductions of $L_5,L_6$ to those
of $V_3,V_2$, respectively, vanish. Indeed shifting and dualising
gives the corresponding spaces from the reductions of $V_2,V_4$
to that of $L_0$, and the Cartan matrix of $M_{12}$ allows
only degrees $0,9,10,19$. The cited argument lifts the
factorisations through projectives to $\OO$. This gives the required maps attaining the minimum valuations
into $V_2$ and in the dual of $C_{13}$, and $C_5$
contains none of $R,r,S$. Thus
$T_{168}=T_{175}=1$, $T_{131}=0$ and
$T_j\le (Y+\delta W+V_2)_j$ away from $\tau$
and the constituents of $Q',B'$.

Subtract $[\tau,93,162,168,175]$, whose section vanishes
by the ordinary table. The remaining vector is supported
on $158,162,172,174,183,189,194$ in this order. The
matrix of values at $uz$, for $z$ running over the
$11$-regular classes of $M_{12}$, has rank $5$ on all
principal block characters and rank $4$ on these seven. Its left
kernel on these seven characters over $\mathbb{Q}$ is spanned by
\[
 (1,0,0,1,1,1,1),\quad(0,1,0,0,1,-1,-1),\quad(0,0,1,-1,-1,0,0).
\]
Indeed substitution gives $0$ for all three and their
first three entries give the identity matrix. The first
two remaining multiplicities are equal by (8), since
$g=m-1$. Thus the first two coefficients agree and both
$189,194$ are absent.

For $Z=T,t$ compose a map to $Y$ with a map attaining both minima
$Y\to D$ on $162,189$. The composite is supported only
on $162$, so its entry belongs to $A_D^0=\pi A_D$ since
$w_D=m$. The exponents on $162$ from $Y$ to $D$ and back
are $0$ and $1$, respectively. Hence the $162$ entry of
the original map to $Y$ can be obtained through $D$ with
zero entry at $158$. The two isomorphic quotients used
in (8) therefore vanish for both $T$ and $t$. Thus $m=s=1$
and $g=0$. The remaining coefficient is $0$ by the
opposite signs at $172,174$, giving
\[
                       T=[\tau,93,162,168,175].
\]
Duality gives the fortieth projective.

\subsection*{The two pairs at $44,45,89,90$}
Now let $a,m$ denote the total multiplicities of $X,x$
in $B_2,B_{13}$, respectively. Use the upper bounds in (4)
as inequalities until $a=m=0$ has been proved. For the
calculation of $S$ first assume the two character formulae
\[
 R=[\rho,73,93,119,162,168,175],\qquad X=[\xi,169,192,194]            \tag{9}
\]
and their duals, where $\rho=44$ or $45$ and $\xi=89$ or $90$.
Below, under \emph{Derivation of (9) if $a=m=0$}, the argument derives these formulae
from $a=m=0$ without using the calculation of $S$.
Lemma~\ref{lem:am} proves $a=m=0$. For the implication
$m=0\Longrightarrow a=0$ its proof uses the exclusion of $a=1$
at the end of this appendix, independently of (9).

\subsection*{The cover of the trivial module}
The following calculation shows how (9) and the preceding forty projective characters
determine $S$.
Let $e$ be the sum of the primitive idempotents in the basic
order $\Lambda$ corresponding to the $44$ projectives other
than $S$. Over $e\Lambda e$ compute the terms of the
resolutions needed to determine $S$.

\paragraph{The covers in degrees $2$ and $13$.}
Under (9) neither $X$ nor $x$ has a constituent in common with
$V_2$ or $V_{13}$. Thus neither occurs in $B_2$ or $B_{13}$, and
the bound for $B_{13}$ in (4) is exact. It remains to show that
$J=J_{119}$ does not occur in $B_2$. Use the proof under
\emph{Removing $J=J_{119}$ from $B_2$} in Appendix~\ref{app:syzygy}.
It uses only $B_0,B_1$, the pairs defining $\phi_{168},\phi_{175}$
and the pair $168,175$ from $J$ to $D$, (1) on these projectives
and the vanishing $\st(V_{17},V_2)=0$ on reduction. The latter follows from
$\st(V_{15},V_0)=0$ since $15\notin I_0\cup I_{10}$.
In particular this exclusion is independent of (9).

Consequently $B_2$ uses only $Y,T,24,30$, at most once each.
The argument at $73$ also applies before (9) once
$R_{73}=1$ is known. Apply
$\Hom(P_1,-)$ to the resolution, where $P_1=[34,68,73]$. Both $B_2$ and $V_5$
miss these constituents, even if $X,x$ are allowed in $B_2$.
Only $G_0=J_{73}$ and $R$ can contribute in degrees $3,4$,
by the Tate bounds and the walk. The induced differential
from degree $4$ to degree $3$ is an isomorphism by exactness,
since the differential from degree $5$ factors through $V_5$.
On reduction a $G_0$ summand in degree $4$ would map to zero,
by minimality and the one-dimensional space of maps from $P_1$
to $G_0$. Thus $G_0$ is absent there. Since $R$ occurs once
in degree $4$ and is absent in degree $3$, $G_0$ occurs once
in degree $3$. In $B_5$ the single $73$ is exhausted by $R$.

At $73$ the component of $d_4$ is solely $R\to G_0$. If the
space of maps split there, the projection of $d_4$ onto
$73$ alone would be integral. For $d_4$ is the surjection onto
$V_4$ followed by its saturated inclusion. Thus the projector
onto the component at $73$ in $V_4$ would preserve the lattice, contrary
to indecomposability since $V_4$ also contains $93$.
At $119$ only $R,J$ are possible in $B_4$, and only $R$ in
$B_5$ by the bound on the self-dual summands of $B_{14}$ from (4) and $V_{14}$.
In detail this bound, computed one step after the now exact
$B_{13}$, is
\[
                3+2(9)+21+2(23)+28+31+G_0.
\]
Thus $V_5$ has a single $119$ since $V_6$ misses it.
Apply the argument under \emph{The length of the quotient for
$R,J$ at $119$} in Appendix~\ref{app:syzygy}, with $h=\rho$.
It uses just these multiplicities, (1) on $R$ and the degrees
modulo $11$. Splitting at $119$ would give a projection of $V_5$
onto $119$ or onto $119,\rho$, contradicting indecomposability.

\paragraph{Exponent calculation.}
At each constituent shared by two or more projectives choose
the first self-dual projective $a$ in the list containing it. For a dual pair let $p_i$
be the valuation of the pairing of the two multiplicity spaces,
relative to the fixed form on this constituent. Normalise the
bases by $p_a=0$ and $b_{ai}=0$ for $i\ne a$.
Then $p_i=b_{ia}=p_{i^\vee}\in\{1,2\}$ for $i\ne a$. For distinct
self-dual projectives $i,j$ different from $a$,
$b_{ij}=\mathbf{1}_{p_i\ge p_j}$, by adjunction and (1).
For each dual pair choose the common $p_i$ in $\{1,2\}$.
For each remaining unordered pair of distinct projectives,
up to duality, choose $b_{ij},b_{ji}$ subject to
\[
 \max(0,p_i-p_j)\le b_{ij}\le p_i,\quad
 b_{ij}+b_{ji}\in\{1,2\},\quad b_{j^\vee i^\vee}=b_{ij}+p_j-p_i,
 \quad b_{ik}\le b_{ij}+b_{jk}.
\]
At $93$ require $b_{4j}+b_{jR}=b_{4R}$ for $j=Q',B'$ by (7)
and its proof. Require $b_{RJ}+b_{JR}=1$ at $119$.
Use the table of factorisations under \emph{The two paths at
$93$} in Appendix~\ref{app:syzygy}, with sources among the $44$
projectives. The five rows use only the bounds above on the
covers and syzygies. In particular for the second row use
$V_3\le 25+T+24+30-V_2$. For a source $l$ and a listed target
$j$ take each indicated constituent common to $l,j$ and require
\[
                  b_{lz}+b_{zj}=b_{lj}
\]
for some listed summand $z\ne j$ if $l\ne j$,
the constituent is absent from the bound for the syzygy and
either its coordinate splits or all common constituents of
$l,j$ are absent. For a source on the list one can take $z=l$.

If the sum of the exponents along a directed cycle of length $2$
or $3$ is $1$ at one constituent, it must be $1$ at another
by (1) applied to a product of maps attaining the minima. For $Z=X,x$ the
resolution over $53$ gives another restriction. The calculation
with the $38$ self-dual projectives gives $31+9+28$ in degree $16$
and $26+J_{91}$ in degree $17$. The syzygy in degree $17$ is
$[158,159,172,192,194]$. Applying $\Hom(Z,-)$ to the differential
from degree $17$ to degree $16$ gives rank $2$ also after
reduction, from $192,194$. Apply the argument
under \emph{The two paths at $93$} in Appendix~\ref{app:syzygy} for these
terms. Starting from $5$, subtract for each target summand
the number of coordinates which split off and on which no
path attains the minimum, and a further $1$ if any other coordinate on
that summand misses the minimum. The result must be at
least $2$ for both $Z=X,x$.

First discard any choice at one index for which some cycle
of length $2$ or $3$ and sum $1$ involving at least one of $R,r,T,t,X,x$
cannot have sum $1$ at any other index. Repeat until
the lists no longer change. Then take one choice per index,
using only combinations in which each such cycle occurs
at least twice. This gives the first two counts below.
\[
\begin{array}{l|l|r|r}
 \text{indices}&\text{local choices}&\text{combinations}&\text{final}\\\midrule
73,119,93,162,168,175&4,5,1,453,227,139&3&1\\
169,192,194&17,37,2&22&2
\end{array}
\]
The last column uses the condition on the length of the quotient at $73$ and the rank condition respectively.
The two remaining choices on $169,192,194$ differ by exchanging
$X,x$. It is unnecessary to decide which of $X,x$ contains $89$.

\paragraph{Determining the lattices of homomorphisms.}
For a directed triangle of exponents summing to $1$ on a set $H$,
the three spaces of residues on $H$ satisfy
$\sum_{h\in H}d_hu_hv_hw_h=0$ for every choice of three vectors
by (1). When $|H|=2$, this makes the two entries proportional in
each space. Indeed one can fix each of the other vectors nonzero at
both entries since $k$ is infinite. For each of the $97$ unordered
pairs with exponent sum $1$ at some index and at least one self-dual projective, the space of residues in one direction
is a line. For two coordinates this follows by perfection,
and in the larger cases the triangles with $|H|=2$ connect all
entries in that direction.

On each chosen line use ratios to one fixed coordinate.
In comparing two solutions, reversing a line on two coordinates
inverts the quotient of the ratios by orthogonality. The
$28$ oriented triangles with exactly one of $R,r,T,t,X,x$
and nonempty $H$ have $|H|=2$ and give $28$ monomial
relations on $117$ ratios. For a triangle on $h,u$, the
product of the three ratios on $h$ against $u$ must equal
$-d_u/d_h$. Rescaling the bases of the multiplicity spaces
acts on the $ij$ ratio by the character
$e_{ih}-e_{jh}-e_{iu}+e_{ju}$, where $e_{ih}$ selects the
scalar at $i,h$. Form two integer matrices, one from the
coefficients of these characters and one from the exponents of
the relations. Successive elimination
at entries $\pm1$ gives $89$ and $28$ pivots respectively,
and their composite is zero. The kernel of the relations on
quotients of ratios is therefore a connected torus of dimension
$89$, equal to the image of the torus acting by changes of bases.
For a representative take discrete logarithms to base $2$ in
$\mathbb{F}_{11}^\times$ and solve modulo $2$ and $5$, using
the inhomogeneous constants above. Obtain opposite spaces by
taking orthogonal complements for the trace pairing.
For two distinct projectives among $R,r,T,t,X,x$ form the composites through each self-dual projective
at the indices where the three exponents sum to $1$. Interchanging $X,x$ if necessary, the ranks in both
directions are
\[
\begin{array}{c|rrrrrrr}
 &Rr&RT&Rt&rT&rt&Tt&Xx\\
 \to&3&0&2&2&3&2&1\\
 \leftarrow&3&3&2&2&0&2&2
\end{array}
\]
A lower bound of $0$ can be raised to $1$ since the space
projects onto each coordinate. The bounds then sum to the
number of indices with $b_{ij}+b_{ji}=1$ for each pair. Thus
orthogonality determines both spaces. To recover the lattice,
lift a basis of the residue space, adjoin $\pi$ times the
coordinate vectors in the columns without pivots and
adjoin the coordinate vectors for the summands which split off. Multiply
each coordinate by $\pi^{b_{ij}}$. With (1) on the diagonal
there are $496$ nonzero spaces of maps of total rank $921$.
For each ordered triple $i,j,l$ of projectives with a common
ordinary constituent and all choices of basis vectors $x,y,z$
for maps $i\to j\to l\to i$, the sum $\sum_h d_h x_h y_h z_h$
is divisible by $\pi^2$. This gives $46834$ products.

\paragraph{The resolution of $D_1^+$ in degrees $10$ to $19$.}
To determine the summands over $1$ apply $\mathcal{T}$ and compare sections.
The section of $\mathcal{T} D_{16}^+$ gives one each of
the five projectives $\Phi_s$. The ordinary character of $\mathcal{T} D_{16}^+$ is
the sum of the five characters for the plus signs.
The absent $22,36,31$ force the plus choices at $91,29,16$ and
the previous occurrence of $10$ forces $53^+$. There remain just $[1,21,34]$ on the
ordinary side. No projective summand can contain $1$ here, since
$S$ misses $21$ and neither $[1]$ nor $[1,34]$ has zero section.
Thus the unique summand over $1$ contains the trivial constituent
and is $D_1^+$ by augmentation. Shifting by $10$ now shows that
in $\mathcal{T} D_{16}^-$, after subtracting the four known minus
choices, what remains is $V=U_{10}$ plus projectives.

For $i=3,4$ let $N_i$ be a lattice of character $\chi_i$.
Use the principal block summands of $D_{29}^-\otimes_{\OO}N_3$,
$D_{53}^-\otimes_{\OO}N_4$ and the lattice induced from the
nontrivial linear character of $2^2.{}^2E_6(2).3.2$
(character $1$ in CTblLib~1.3.11~\cite{CTblLib}).
The subgroup order is divisible by $11$ just once and the
linear character is trivial on a Sylow $11$-subgroup.
Thus all three lattices are self-dual $11$-permutation
lattices with vertices of order at most $11$. Their sections
in the order $1,53,91,29,16$ have multiplicities
\[
 (1,3,4,1,1),\qquad (1,7,9,3,3),\qquad (1,1,1,1,1).
\]
Each has a unique summand over $1$, necessarily self-dual.
All three omit the trivial constituent, so this summand is $V$.
Let $v_h$ be the multiplicity of $\chi_h$ in $V$. The entries of the
three characters at $9,22,32$ are $(5,11,3)$, $(12,21,4)$ and $(1,1,1)$,
respectively. Thus $v_9,v_{22},v_{32}\le1$, and the minimum
also gives $0$ at $1,34,131,158,162,175$.
In $\mathcal{T} D_{16}^-$ less the four known minus choices,
the entries at $9,32,91,131,158$ are $2,3,1,2,1$.
The projective remainder after subtracting $V$ can use only
$7$ at $158$, then only $F$ for the remaining $131$.
No projective in this remainder can contribute at $91$.
Only $14$ can contribute at $9$, and only $14,F$ at $32$. Hence $v_{91}=1$ and $v_9=v_{32}\le1$.

The lattice $V$ has a perfect invariant symmetric form.
Indeed by locality of $\End(V)$ and odd characteristic,
the symmetric or alternating part of a self-duality is
invertible. The single orthogonal constituent $91$ excludes
the alternating case. At a constituent of multiplicity $1$ in both
$V$ and a self-dual projective $L$, write $a(V),a(L)$ for the
valuations of the forms on their one-dimensional multiplicity
spaces and $t$ for the valuation of the projection of
$\Hom(L,V)$. As in (1) the length of the
projection modulo the maps supported there is
$2-2t-a(V)+a(L)$ by adjunction and the perfect trace pairing. It is
$0$ or $1$ since a composite through $V$ is radical on $L$.

The only constituent common to $J_{91}$ and $V$ is $91$, so the
quotient there has length $0$. Since the forms for $J_{91}$ and $J_{32}$ at $91$
have opposite parities, the length of the quotient from $J_{32}$ is $1$ there.
The only other possible common constituent is $32$. The sum of the lengths of the quotients
is even, so $32$ occurs with quotient of length $1$. Thus $9$ occurs as well
since $v_9=v_{32}$. At $32$ the lengths of the quotients from $F,14,17$ are
$0,1,0$, respectively. Since $17$ meets $V$ only at $9,32$,
the quotient for $17$ at $9$ also has length $0$. The forms for $14,17$ have opposite
parities at $9$, whence the length of the quotient from $14$ is $1$ there.
The only further possible coordinate of $14$ is $22$, which
splits if present. Indeed for each of $J_{32},17,14$ all
constituents common to that projective and $V$ have multiplicity
$1$ in both. The sums of the projections and of the
intersections with the coordinate lines are dual under the trace pairing, with
the self-dual lattice of maps between them. Hence the sum
of the lengths is even.

The projector on $9,32,91$ therefore preserves each space of maps from
an indecomposable summand of the cover of $V$. Indeed Tate cohomology excludes $S$, and
by (9) and the product support only $F,14$ can meet $V$ both on
and off these three coordinates. For $F$ the coordinate at $32$
splits off, and for $14$ that at $22$ splits off if present.
It preserves $V$ by surjectivity of the cover. Indecomposability
gives $V=[9,32,91]$. Its reduction is self-dual,
indecomposable and nonsimple since the head of $14$ occurs
twice among its factors. The heads of $F,J_{91}$ each occur only
once and so cannot be in the head of $V$. Also $17$
cannot occur in the cover. Every map on reduction from $V$
to the simple of character $\chi_4^\circ$ lifts, since $V$ is a
summand of $\OO[G/Q]$ and fixed points lift for the restriction of
the lattice of character $\chi_4$, a sum of copies of $\OO$ and
$\OO Q$. But $\chi_4$ is absent in $V$. Hence $14,J_{32}$ are forced
by $9,91$ and each occurs just once by self-duality.

At $32$ use again the normalisation following (1). Indeed, with
$a=14$ in the exponent calculation the exponents from $14$ to $J_{32}$
and back are $0,2$. Multiplying the basis vector of $J_{32}$ at $32$
by $\pi^{-1}$ makes both exponents $1$. The two cover coefficients
there have equal valuation. Otherwise an elementary change
of summands clears one of them, splitting the saturated kernel
into two nonzero parts, contrary to indecomposability.
Normalise the coefficients to $1$ and compute saturated kernels
as for (2). From degrees $10$ through $18$ the Tate calculation
excludes $S$, so restriction to the $44$ projectives gives the
actual multiplicities up to interchanging the two projectives in each dual pair.
\[
\begin{array}{r|l}
i&M_i\\\midrule
10&14,J_{32}\\
11&20,26,J_{96}\\
12&6,7,9,31\\
13&8,12,24,25\\
14&3,21^2,23,29\\
15&27,30^2,T\\
16&23,J_{73},T^2\\
17&2,18,R,T\\
18&1,11,R
\end{array}
\]
Subtracting the character of $U_{18}$ from that of $M_{18}$ gives $U_{19}=[34,62,68,73,119]$.
In degree $19$ the cover over the algebra on $44$ projectives need no longer be minimal
for the full algebra. Instead, periodicity gives
$M_{19}=U_{19}+U_0=[1,21,34^2,62,68,73,119]$.
Only $S,P_1,P_{13}$ can occur. By duality $M_{19}\simeq M_0^\vee$.
The head of $P_1$ occurs only once as a composition factor of $U_0$,
so it cannot occur in the head of this nonsimple self-dual indecomposable module or
in its socle. The trivial constituent forces one copy of $S$.
Since the coefficient of $S$ at $34$ is at most $1$ by
$\chi_{16}\chi_{17}$, $P_{13}$ is also needed. Its multiplicity
is at most $1$ by the coefficient at $21$. This proves
\[
                             S=[1,34,73,119].
\]
The calculation of the order on the $44$ projectives uses
only the parts of the four resolutions specified above.

\subsection*{Derivation of (9) if \texorpdfstring{$a=m=0$}{a=m=0}}
Now assume only (1)--(8), the characters of $T,t$ and $a=m=0$.
In particular the argument uses neither (9) nor the calculation in the algebra
on $44$ projectives. Write $G_0=J_{73}$ and $J=J_{119}$. First
establish the properties of the resolutions and the lengths of the quotients used below.

\paragraph{Comparing the two presentations in degree $13$.}
Here $m=0$ suffices. At $68,78,91,96,112$ the five
summands of $B_{13}$ besides $W$ in (4) are forced.
Since $X,x$ are absent, $W$ alone can contain $131$.
Thus the bound on $B_{13}$ is exact. Continuing the calculation
on the first $38$ projectives one step gives the upper bound
\[
                     3+2(9)+21+2(23)+28+31+G_0
\]
on the self-dual summands of $B_{14}$. The calculation of Tate cohomology excludes $3$.
Subtracting the character of $V_{13}^\vee$ from that of
$B_{13}^\vee$ gives
\[
 V_6=[73,93,158,159,162^2,168,172^2,175,183,187,189,192,194].
\]
Among $44,45,71,72,89,90$ only $\rho$ occurs in $B_5$,
and just once, since $V_5$ has only $\rho$ through $112$
and $V_6$ has just $73,93$ there. Thus $R$ misses $89,90$.
Also $R_{119}\le1$ since $V_6$ misses $119$ and the walk
allows only one copy there in $V_5$.

Suppose $R_{73}=0$. In $B_{13}$ choose maps attaining both minima
on each of the following pairs, with the required cancellations.
\[
\begin{array}{c|cccc}
 &11&I&7&J_{32}\\\midrule
 Q'&68,93&93,162&&\\
 B'&78,93&93,162&&\\
 Y&&112,162&112,158&\\
 W&&&131,158&131,172\\
 J_{91}&&&&91,172\\
 J_{96}&&&&96,172
\end{array}
\]
For the last pair of projectives the parity calculation gives a quotient of length $1$ at each of $96,172$.
These are again generating pairs or triples, with the one spare
coordinate needed for a triple. For $C_{13}$ use the chosen $Q',B',Y,W$
maps into $L_{13}$, appending a redundant $W$ if needed.
Use \emph{identical} $I$ entries for $Q',B',Y$ and an identical $7$
entry for $W$. Indeed after those choices complete $Y$ into $7$
by cancellation at $112$ and $Q',B'$ into $11$ by cancellation
at $93$, then $Q'$ into $1$ by cancellation at $68$. Thus among the
entries common to these presentations at $131,158,162$ only the $158$ component from
$Y$ into $7$ may change, by a unit factor.

\enlargethispage{4pt}
Take the components of $r\to B_{13}$ in $d_{14}$ on the
first four sources in the table. Multiply the $W$ component
by the unit giving the change in the $158$ entry of the
$Y$ column and take the zero map on all other sources of $C_{13}$.
This gives a map to the kernel of the enlarged presentation
over $29$. Indeed $r$ misses $68,73,78,112$. The two
cancellations in $I$ persist, and cancellation at $93$ in
$11$ follows from that in $I$ since $L_{13}$ has one line
there. The $131$ component in $7$ was already zero since
$W$ alone contributed it. At $93$ the $Q'$ component has
exponent $0$ by (7) and adjunction. If $W$ was appended,
its map lifts through the cover, so the kernel is then
$L_{14}\oplus W$. Otherwise it is $L_{14}$. In either case
the map from $r$ lifts to a cover meeting $93$ only on $t$.
But $t\to r$ attains exponent $0$ by adjunction from
$R\to T$, so the reverse direction has positive exponent
since the composite is radical. As $t\to Q'$ has minimum
$0$ by (5), this is impossible.
Hence $R_{73}=1$ and $G_0$ cannot occur in $B_5$.

\paragraph{The count at $119$.}
The exclusion of $J$ from $B_2$ used only the first two
covers, (4) and the Tate vanishing, so applies before (9).
For the rest of this subsection also assume $a=0$.
Both $E$ and $30$ occur in $B_2$ since their maps to $A$ attain the minimum valuation
at $174$. Neither gives the other's leading
entry since $174$ is their sole common constituent. The columns
used are $E\to A$ on $174,183$ and $30\to A,D$ on
$174,189$ and $168,189$, with cancellation at $189$.
The $Y$ column uses $112,162$ to $I$, $162,189$ to $D$
and $183,189$ to $A$, and is necessary at $112$.
The coefficients satisfying the congruence generate each map space into $V_2$
as above. Thus
\[
 B_2=T+Y+E+30,\qquad
 V_3=[\tau,148,158,162,168,169,174,183,189,192,194].
\]
The argument with $P_1$ in the proof at $73$ now gives one $G_0$
in degree $3$ and none in degree $4$. At $119$ only $G_0,J$
are possible in degree $3$, only $J,R$ in degree $4$ and only
$R$ in degree $5$. Indeed the bound on the self-dual summands of
$B_{14}$ excludes $J$ at $5$. The other terms through degree $9$ miss
$119$.

Write $P=\prj_{119}J$ and
$\sigma(U)=\sum_{i=0}^{19}(-1)^i i\dim_k\st(\Omega^i\bar U,\bar P)$.
In block $2$ let $A_i$ be the successive syzygies of the
lattice at the leaf $5$. By the proof for blocks $2,4$ in
Section~\ref{minp:sec} these are all the indecomposable
nonprojective lattices, and
\[
 \dim_k\st(\bar A_j,\bar A_i)=\mathbf{1}_{i=j}+\mathbf{1}_{i=j+1}
 \quad\text{with indices modulo }20.
\]
By adjunction for tensoring with the lattice of character $\chi_2$,
the sum of $\sigma$ for $D_{16}^+,D_{53}^+,D_{91}^+$ is the
signed sum of the multiplicities in the projection of
$\chi_2\chi_{119}$ to block $2$. Give the vertex $5$ sign $+1$
and adjacent vertices opposite signs.
Indeed each nonprojective summand $A_i$ with $1\le i\le19$
contributes $(-1)^ii+(-1)^{i-1}(i-1)=(-1)^i$. The summand
$A_0$ is excluded by absence of $5$, and the two ends of
each edge contribute opposite signs to the sum for its projective
character. The projection is
$[99,100,116^2,117^4,130^8,134^9,137^9]$, with signed
sum $0$. The terms over $53$ miss $119$. For $91$ only
$G_0,J,J,G_0$
occur at $3,4,15,16$. The map $J\to G_0$ must attain the
minimum valuations at both $119$ and $168$. Indeed,
complete such a map by a map $J\to D$ on $168,175$ to obtain
a map into the preceding kernel by cancellation at $168$
in $Q'$. Only $J$ contributes to
$119$. Take form valuations $0$ on $J$ and $1$ on $G_0$
there. The minimum valuations at $119$ for $J\to G_0$
and $G_0\to J$ are therefore $0$ and $1$, respectively. Maps to $P$
lift through $J$ on projective sources. Thus on cochains to
$\bar P$ the map into degree $4$ has rank $0$, as the
composite has exponent $1$ instead of $0$. The reverse
map into degree $16$ has rank $1$ since the composite attains
the minimum $1$. Hence the contribution is $13-11-1=1$ and
$\sigma(V_0)=-1$.

Set $j=[B_3:J]$ and $e=R_{119}$. Subtracting the characters of successive syzygies gives
$[B_4:J]=1+j$. In cochains to $\bar P$ every column from $J$
vanishes, since all maps to $P$ lift through $J$.
Radical endomorphisms at a constituent of multiplicity $1$ also give zero.
Writing $t_i$ for the rank from $i-1$ to $i$ gives
\[
 -1=2+2j-2e-t_4+t_5-t_{16},\qquad
             0\le t_4,t_5\le e,\quad 0\le t_{16}\le1.
\]
Indeed the paired terms contribute $13(1+j)-11(1+j+e)+9e$.
In computing cohomology one subtracts $t_i$ in degrees
$i-1,i$, changing the sum by $-(-1)^i t_i$. Of the possible
differentials in degrees $14$ to $16$, the differential into $15$
is zero since $J$ gives zero and the only other possible
entry at $119$ is a radical endomorphism of $r$. There are no terms
across the ends of the period. Thus
$3+2j+t_5=2e+t_4+t_{16}\le4$, forcing $j=0$ and $e=1$.
At $73$ apply $\Hom(P_1,-)$ again. The map induced by
$d_4$ is an isomorphism and the map induced by $d_6$ is
onto since $d_5$ induces zero. Only $Q'$ in $B_6$ meets $73$.
Give $P_1,G_0$ weight $0$ there and $Q'$ weight $1$.
Normalise the lines of $R,r$ so the maps from $P_1$ have minimum
exponent $1$ at $73$. The exponents from $P_1$ to $G_0,Q'$ are $1,0$,
respectively. The two differentials therefore attain
exponents $0,1$ for $R\to G_0$ and $Q'\to R$. Hence
$Q'\to R\to G_0$ attains the minimum at $73$ and hence also
at $168$.

The projections of $\chi_2\chi_{89}$ and $\chi_2\chi_{90}$ to block $2$
are both $[134,137^2,130^2]$. Tensoring with the reduction of the lattice
for $\chi_2$ and projecting to block $2$ kills any trivial
composition factors. There are no $R,r$ factors since $m=0$. The other
two periods miss $89,90$, so the dimensions in the cyclic
block count the multiplicities of the cover of the simple on
$89$ in the resolution over $16$. The spaces of stable
homomorphisms in degrees $1,18$ vanish, excluding $A_2,A_{18}$.
Thus a projective summand has character $[134,137]$.
As $a=0$, the remaining $137$ cannot give $A_3$ or
$A_{17}$ and must occur together with $130$ in a projective summand.
The remaining $130$
gives one of $A_4,A_6,A_{14},A_{16}$. The middle two
would contribute in degree $6$ or $13$, excluded by $m=0$.
Thus after naming the dual pair there is one $X$ in each
of $B_3,B_4$ and no $x$ there. Write $\xi$ for the index
$89$ or $90$ occurring in $X$.

\paragraph{The cover in degree $3$.}
Use the four columns of $B_2$ with $T\to D$ fixed by (7).
Choose coordinates on $T$ at $162,168,175$ making this
component a unit at each index. Use weight $1$ on $D$ and
$0$ on $Q',B',30$ at the common constituents, and weight $1$ on
$G_0$ at $168$. The map $B_2\to V_2$ is the map $\phi$
of Section~2 of Appendix~\ref{app:positive}, with
$Q=Q'$, $B=B'$, $G=G_0$ and $O=9$ in the notation there.
Thus $V_3=\ker\phi$. Use the eight columns of $\delta$
in Section~3 of that appendix. Their construction and the
factorisations through them from the first $38$ projectives
and $T$ use only (1)--(8), as noted at the end of Section~4
there. In particular the entries in $T$ from $T,G_0$ have
valuation $1$ at $168$. For the latter, the component
$G_0\to Q'\to T\to D$ has valuation $1$ by the weights
above and (7).

The following argument explains why these columns and the actual $X$ column
suffice. The Tate bounds and the walk exclude the earlier
projectives. Also $J$ is excluded above and $J_{96}$ misses $V_3$.
To exclude $Y$, apply $\Hom(12,-)$. In $B_2$ only $Y$
contributes, on $112$, and this line maps injectively under
$d_2$ even on reduction since $V_3$ misses the support of
$12$. In degrees $3,4$ only $Y$ could contribute, and a
radical entry between its copies kills that line.
Exactness therefore excludes $Y$ in degree $3$.

By the same calculation in Section~3 every map to $V_3$ from
one of the first $38$ projectives or from $T$ factors through
$\delta$. The only possible further summand of $B_3$ is the
single copy of $X$ found above. Thus
\[
                   B_3\mid T+G_0+D+A+29+H+28+9+X.
\]
For each of $D,A,29,H,28,9$ which occurs, its component in
any minimal cover is nonzero on every common constituent with $V_3$.
Indeed a radical multiple of the generating column induces
zero on the corresponding head, as does the correction for
$29$ through $G_0$. This correction preserves the leading
coefficient at $148$.

\enlargethispage{3pt}
Project $d_5$ onto $\rho,119$. Here $V_6$ misses $119$ and
$V_5$ has both constituents and a third constituent by the degree calculation above.
The argument in the first two paragraphs under \emph{A split projection and the projective
cover of $s(X)$} in Section~\ref{minp:sec} gives a split
epimorphism $p:B_4\to R$ with $pd_5$ supported on $\rho,119$.
Take a section $i$. At every other index the image of $d_4i$
is disjoint from $d_4(\ker p)$ and has the multiplicity of $R$.
Indeed $d_4i(v)=d_4(w)$ with $pw=0$ implies
$i(v)-w\in\im d_5$, so $v=0$ there.

For any projection $q$ of $B_3$ other than that onto $G_0$,
$q d_4 i p d_5=0$ by support. Thus $q d_4 i p$ descends
to $V_4$ and extends to a map $q_0$ on $B_3$ by relative
injectivity. Now $q_0$ kills $d_4(\ker p)$ and $q-q_0$
kills $d_4i(R)$. Choose whichever has a unit on the original
summand, assigning it to the first or second family respectively.
Together with the projection onto $G_0$ these maps give an
isomorphism by locality and absence of repetitions. The first
family contains $T$ by $93$ and excludes $X$ since $d_4$ is
invertible on the ordinary space at $\xi$ and $R$ misses it.

Write $F$ for the first family. At each index $j>119$ other
than $148,162,168$ the kernel of $d_3$ on $F$ is exactly
$d_4i(R)$, since $G_0$ is absent. Thus
$R_j=F_j-\mathbf{1}_{F_j>0}(V_3)_j$ by the nonzero entries
just proved. At $162$ only $T,D$ can contribute, and $D$
has nonzero image if present, so $R_{162}=1$ by (7).
Since $d_4i(R)$ lies in $F+G_0$,
$R_{148}\le1+[F:29]$ and $1\le R_{168}\le2+[F:D]$.
For $F$ take $T$ together with each subset of $D,A,29,H,28,9$,
and in each case take every integer in each of these two intervals. Vanishing on the
singular classes leaves the first character in (9) and
its sums with $[148,168,173]$, $P_8$ or $P_{27}$.

Each candidate misses $158$, so the only possible common
constituent of $R$ and $19$ is $173$. Maps into $19$ thus lift through
the first kernel over $29$, where only $H$ contributes at
$173$. The projection of $\Hom(R,19)$ at $173$ is already the space of
maps supported there, and similarly for $r$. Applying the determinant
formula used in (8) to the map $H\to19$ attaining the minimum valuations on $158,173$
gives length $R_{173}$ for the projection of $\Hom(R,H)$ modulo
the maps supported at $173$.
This is at most $R_{158}+R_{183}+R_{194}$, since the
quotient embeds in the complementary projection modulo
the corresponding intersection. This quotient is killed by $\pi$
by (1) on $H$, balancing at the unused $158$.
This excludes the addition $[148,168,173]$.

The remaining candidates miss $148$ and have $R_{168}=1$.
Use the two columns from $T,G_0$ just constructed, lifting
them to $B_3$. Their entries in $T$ at $168$ both have
valuation $1$. Precompose with $R\to T,G_0$ from $d_4$.
Normalise the line of $R$ so $Q'\to R$ is a unit at $168$.
Both components then have exponent $0$ at $168$ since $Q'\to R\to G_0$ and $Q'\to R\to T\to D$ attain the minimum valuations.
The two maps into $V_3$ now meet only $168$ and cancel after
unit scaling since this is a single line. Thus their combination
lifts through $d_4$ to $l:R\to B_4$. At $93$ the lift of the
$T$ column to $B_3$ has a unit on $T$. Indeed $T$ alone
contains $\tau$, where $d_3$ is divisible by $\pi$ and the
constructed column has valuation $1$. Hence $pl$ is a unit by the minimum of
$R\to T$ at $93$. But $d_4l$ vanishes at $181$, so the image of $l$
there lies in $\ker d_4=\im d_5$, killed by $p$ at $181$.
Thus $R_{181}=0$, excluding the additions $P_8,P_{27}$.
This gives the first character in (9).

\paragraph{The multiplicity of $D$ in degree $14$.}
In $B_{13}$ use the six chosen columns. To map $D$ into $V_{14}$
take maps to $Q',B',Y$ attaining the minimum valuations on $162,168$, $162,175$ and
$162,189$, respectively.
At $162$ the three normalised coefficients satisfy one linear
equation with unit coefficients, because the three composites
into $I$ have valuation $1$. Modulo the radical of $\End(D)$
the plane of solutions modulo $\pi$ generates. Indeed take a basis by cancelling
the first pair against each of the other two. Any remaining
coefficients divisible by $\pi$ at $162$ can be obtained as
radical multiples of those maps. Independent corrections by
$\pi$ at $168,175,189$ are possible by diagonal balancing at
one of the other two coordinates among $168,175,189$ of $D$. The $r$ column
precomposed from $D$ by the adjoint of $R\to T\to D$ gives
a nonzero direction on that plane. In fact its components
to $Q',B'$ attain the minimum valuations by (7) and adjunction. Its component
to $Y$ vanishes outside $162$. This leaves at most one $D$
in $B_{14}$. A copy of $D$ is necessary since $V_6$ requires two
copies of $162$ and $r$ contributes just one copy. The column to
$Q',Y$ gives a direction independent of the direction through $r$
and can therefore be used.

Consequently the self-dual summands of $B_{14}$ are exactly
$D,H,28,9^2$ and possibly $A$, by $158,159,172$.
This gives the bounds
\[
 V_5\ \le\ [\rho,119,168,169,173,174,175,181,183,187,189,192^2,194^2],
 \qquad (V_5)_{112,131,158,162}=0 .
\]
Here and below an equality to $0$ with several subscripts denotes simultaneous
vanishing. Choose the maps from $H,28,9,9$ to $B_{13}$ as follows. For $H$ cancel at $158$
in $7$ between $Y,W$. For $28$ use the pair into $J_{91}$,
and for the two copies of $9$ use $W,J_{96}$ and $W,J_{91}$
respectively, cancelling at $172$ in $J_{32}$. They generate
the corresponding spaces of homomorphisms by the same pair and triple argument,
with a plane of solutions modulo $\pi$ on $9$ as for $D$. If $A$ occurs, use
its map to $Y$ attaining the minimum valuations on $183,189$.

\paragraph{Cohomology of the finite quotient.}
Set $N=I\cap162$, $E'=\pi\prj_{162}D$, $C=N/E'$ in the
coordinates of (8), so $E'\subseteq N$ by $D\to Y\to I$.
The map $Y\to I$ attaining the minimum valuations on $112,162$ sends the kernel of
$Y\to\prj_{112}Y$ onto $N$. The kernel of this surjection is
$Y\cap(158+183+189)$, covered by $H+A$ in the resolution over $53$.
The image of $D\to Y\to I$ is $E'$. Thus $C$ is the quotient of
$\ker(Y\to\prj_{112}Y)$ by the sum of the
images of the three maps from $D,H,A$.
There are no nonzero maps to $C$ from any of the $38$ self-dual projectives.
Indeed for each self-dual source compare the maps to $I$
supported on $162$ with the projected maps to $D$ multiplied by $\pi$.
The only projectives to consider are $I,D,J_2,Y,Q',B'$. The exponents
for the maps supported on $162$ are $2,1,1,1,1,1$, respectively,
equal to the exponents for the maps to $E'$. In this list use
the normalisation of (8) and (1) for $I$.
For $Z=R,T,X$ the sum of the lengths of $\Hom(Z,C)$ and
$\Hom(Z^\vee,C)$ is $Z_{162}-Z_{93}$ by the determinant
calculation of (8). Thus of the six projectives in the three
dual pairs only $X,x$ can have nonzero maps to $C$.

Write $\mathrm{H}^i(-)=\mathrm{H}^i\Hom(B_\bullet,-)$ over the integral order.
The claim is that $\mathrm{H}^4(C)=\mathrm{H}^{16}(C)=0$. First $\mathrm{H}^i(N)=0$ in both
degrees. Indeed $Y\cap(158+183+189)$ is a syzygy over $53$,
so has zero cohomology by the Cartan matrix calculation for $M_{12}$. The
integral assertion follows from the assertion on reduction by the
exact sequence for multiplication by $\pi$ and Nakayama's lemma.
Use the two exact sequences given by the kernel of
$Y\to\prj_{112}Y$ and its surjection onto $N$. Since $Y$
is projective, $\mathrm{H}^i(N)\simeq \mathrm{H}^{i-1}(\prj_{112}Y)$,
zero by the absence of $112$ in $V_3,V_{15}$.
Also $\mathrm{H}^5(E')=0$ since $V_5$ misses $162$.

For $\mathrm{H}^{17}(E')$ view $E'$ inside $U^*=\prj_{162}J_2$ as
the image of $\prj_{162}D$ under the component at $162$ of
$D\to J_2$, of valuation $1$ by (8). Every map from $B_{17}$ into $E'$ can be
realised in $J_2$ with support only at $162$.
Indeed the only sources there meeting $162$ are $t,Y$.
For $t$ this follows from $A_{J_2}=A_{J_2}^0$ in the proof of (8), and both
common coordinates of $Y,J_2$ are split. A cocycle therefore gives
a map $V_{17}\to J_2$ which extends across $B_{16}$.
Every map from $B_{16}$ into $J_2$ projects into $E'$.
To see this, the bound on $B_3$ and duality show that the
only relevant sources are $t,x,D$. Their maps into $J_2$
land in the first kernel, so lift via $I,D,A$.
For $t,x$ use $A_I\subseteq A_D$ at $162$ proved in (8).
For $D$ that inclusion follows from the map supported at
$162$, its sole common constituent with $I$. Thus the extension projects into $E'$,
as claimed, and the original cocycle is a boundary. This
proves $\mathrm{H}^4(C)=\mathrm{H}^{16}(C)=0$ by the exact sequence for $C$.

In degrees $2$ through $5$ there is no summand $S$, and the only
nonzero cochain spaces possible for $C$ come from a single copy
of $X$ in each of degrees $3,4$. Since $\mathrm{H}^4(C)=0$, the differential
between these two spaces is surjective. By minimality it is induced
by an element of $\rad\End(X)$. Such an element cannot act
surjectively on a nonzero module of finite length. Hence
$\Hom(X,C)=0$. The same argument in degrees $15,16$ using
$\mathrm{H}^{16}(C)=0$ gives $\Hom(x,C)=0$. It follows from (8) that $X_{162}=0$
without determining the trivial factors of $C$.

\paragraph{Bounds on the support of $X$.}
Use the remainder of the second induced character from the proof of (3).
Of the first $37$ columns, $24$ are nonzero on the indices at most
$119$ and remain independent on restriction to those indices.
This remainder omits $96,44,45,71,72$ and $1$. After the unique
subtraction, its entries at $131,148,162,168,169,172,192$ are
$6,3,18,18,17,19,27$. Thus on $X$ one has
\[
 X_{168}=0,\qquad
 \ell(X)=X_{169}+X_{172}-X_{148}-X_{192}-X_{131}\ge0.
\]
Indeed the remainder is $X+x$ plus columns vanishing through
index $119$. The differences $168-162$ and $\ell$ on the
remainder both vanish. On the latter columns $168-162$
vanishes except for $+1$ on $30$, while $\ell$ vanishes
except for $-1$ on $30,32$. Use $X_{162}=0$ and equality of
the multiplicities of $X,x$ at real-valued constituents.

Write $U=X-[\xi]$. For the two bounds on the multiplicities set
\[
 U_3=[148,158,169,174,192,194],\qquad
 U_5=[169,173,174,175,181,183,187,189,192^2,194^2].
\]
Here $V_4$ contains $\xi,93,119$. It is possible to arrange that the
$Y$ component of $d_3|_X$ is zero. Indeed its image has zero
projection on $112$, so the map lifts through $D,H,A$ by
$\Hom(X,C)=0$. Use their three columns into $V_3$, lifting
to $B_3$ whether or not these projectives occur in the cover.
Subtracting the resulting maps changes the inclusion of $X$
by maps through projectives not isomorphic to $X$ and hence preserves splitting.
The single lines of $V_3$ on $183,189$ are detected by the
projection onto $Y$ by the $A$ column. Thus the multiplicities
of the image of $d_3|_X$ off $\xi$ are bounded by $U_3$,
using also the omissions at $162,168$.

Suppose $U_j>(U_3)_j$. The kernel of $d_3$ on the multiplicity
space of this $X$ at $j$ is a nonzero subspace $L'$.
Choose a hyperplane $H'$ containing no translate of $L'$ by
a unit of $\End(X)$. Indeed choose a full invariant lattice
in this multiplicity space by applying the order to any full
lattice. Its reduction admits an invariant complete flag
since the order is split local. Take a vector in the saturated
intersection with $L'$ having nonzero reduction. At the first
step of the flag containing this reduction, take a linear form
vanishing on the preceding subspace but nonzero on the reduction.
The form is then nonzero on every translate of the reduction by
a unit. Lift the form and take its kernel for $H'$.

Let $X'$ be the saturated sublattice of $X$ defined by $H'$
on $j$ alone. Any map $V_4\to X'$ composed into $X$ extends
over $B_3$. Its $X,X$ entry is a nonunit since it takes $L'$
into $H'$. Thus it is divisible by $\pi$ at $\xi$. The rational
map $X'\to V_4$ equal to $\pi$ times inclusion at $\xi$ and
zero elsewhere pairs integrally with all reverse maps because
$d_\xi/|G|$ has valuation $-2$. By the description of the dual
under this pairing, the map factors through a projective lattice. Extend the first
factor over $X$ and lift the second to $B_4$. This gives
$s:X\to B_4$ with $d_4s$ supported on $\xi,j$ and equal to
$\pi$ at $\xi$. The entry of $d_4$ there is radical by minimality.
Thus it has valuation exactly $1$ and the entry of $s$ is a unit.

If $U_l>(U_5)_l$, apply the same argument to $d_4^\vee$,
since the image of $d_5^\vee$ on the copy of $x$ is bounded
away from $179-\xi$ by $U_5$. Dualising back gives $q:B_3\to X$
with unit entry at $\xi$ and $qd_4$ supported on $\xi,l$.
The weighted trace of $qd_4s$ cannot be integral if $j\ne l$ since
its only contribution would have valuation $-1$. Thus when
both bounds fail the excesses occur at a single common index.
More explicitly, fix that index $j$ and take each submultiset
$D_0$ of $[169,174,192,194]$ omitting $j$. In the section of
$[\xi]+D_0+m[j]$ solve for $m$ using a nonzero coordinate of the
section of $[j]$. Requiring all coordinates to vanish and
$m>\max\{(U_3)_j,(U_5)_j\}$ leaves only
$D_0=[169]$, $m=1$ and $j=96$ or $162$.
The remainder after induction omits $96$ and the preceding argument proves $X_{162}=0$.
This includes the possibility $X_{131}>0$, since then $X_{158}$
is positive by (8) and the two excesses over $U_5$ are distinct.

Suppose now that $U\le U_5$.
The summand $A$ in degree $14$ is necessary. A map
$A\to Y$ attaining both minimum valuations already has image
in the kernel. The only other possible
factorisation at $183$ would go through $H$ and would contribute an additional
power of $\pi$ since the single common constituent of $A,H$ splits off. For the quotient
$\Gamma=(Y\cap(183+189))/\im(A\to Y)$ use $D+A$ covering the
kernel on $162,183,189$ from (2). Every map $x\to\Gamma$
can therefore be lifted modulo $A$ via $D$ with zero component at $162$.
The component at $168$ also vanishes. Thus the map to $D$ together with
zero into $G_0$ lies in the kernel of $D+G_0\to Q'$ over $91$.
The cover there is $J+27+30$, and each of these maps into $D$
has composite into $Y$ factoring through $A$. For $J$ the
composite is zero and for $27,30$ the only possible constituent is $189$,
where the composite through $A$ generates the ideal supported there since both
spaces of maps have a quotient of length $1$. Thus $\Hom(x,\Gamma)=0$.

Thus $X$ misses $158,162,168$.
For a map $x\to V_{15}\subseteq B_{14}$ the components
in $D,A,H$ have composites into $Y$ summing to zero.
Indeed $r$ meets $Y$ only on $162$. The $D,H$ composites
are supported on $189,183$ respectively. By $\Hom(x,\Gamma)=0$
the first lifts through $A\to Y$. Splitting the $A$ component
accordingly gives maps to the kernels of $D+A\to Y$ and
$H+A\to Y$. The periods over $91,53$ give the following
covers of those kernels. Take maps attaining both minima on
each indicated pair and cancel at $189,183$, respectively.
\[
\begin{array}{c|ccc}
 &D&A&H\\\midrule
 J&168,175&&\\
 30&168,189&174,189&\\
 27&175,189&181,189&\\\midrule
 8&&181,183&173,183\\
 E&&174,183&183,194\\
 22&&&173,194
\end{array}
\]
In each kernel the chosen maps into $Y$ may be
obtained from the original ones by units on their sources,
using (1) with an unused coordinate.

Complete these six columns to maps into $V_{15}$. Those
from $27,8$ need no change. For $E,22$ add the pairs to
the first and second copies of $9$ on $192,194$ and
$187,194$ respectively. These cancel at $194$ in $W$,
since both paths attain the minimum for maps supported there. The other
composites to $J_{96},J_{91}$ vanish by support. For $J,30$
cancel at $168$ in $Q'$ by adding the maps
\[
 J\longrightarrow G_0\xrightarrow{(R\to G_0)^\vee}r,\qquad
 30\longrightarrow D\xrightarrow{(R\to T\to D)^\vee}r .
\]
In the first steps take maps attaining the minimum valuations on $119,168$ and $168,189$,
respectively. Both composites into $Q'$ have exponent $1$
by adjunction since the composites through $R$ attain the minimum valuations.
This agrees with the route through $D$ and no other
component remains.

Apply this to $d_{15}|_x$. Lift the maps from $x$ through
the two covers and subtract their completions, lifting
through $B_{15}$ by projectivity. The inclusion of $x$
remains split since the corrections factor through different
projectives. Its image under $d_{15}$ now misses every index in
$L=\{173,174,175,181,183,189\}$. Indeed the $D,A,H$ components
are zero and the only remaining possibility is $175$ in $r$,
detected by the $B'$ component of $d_{14}$.

For each occupied $l\in L$ the kernel on this copy of $x$
is thus nonzero at $l$. The preceding hyperplane argument
for $d_4^\vee$ gives $qd_4$ supported on $\xi,l$, of rank
at most $1$ on $l$ since the construction kills a hyperplane.
If $U_j>(U_3)_j$, the trace argument gives $j=l$. In particular $(qd_4)_l$ has rank $1$ since otherwise the
weighted trace would have valuation $-1$. If the excess
were at least $2$, choose the hyperplane for $s$
to contain the image of $(qd_4)_l$. This is possible by taking
a jump in the induced flag on the kernel $L'$
different from the jump of that image line, and lifting the
form to vanish on the saturated line. Then $(qd_4s)_l$
kills its own image and has trace $0$, again impossible.
Thus $U\le U_3+[l]$ for every occupied $l$ in the set above. Taking all submultisets of $U_3$ or $U_5$ with zero
section after adjoining $\xi$, and imposing these inequalities
in the second case, gives
\[
        [148,158],\qquad [169,192,194],\qquad [187,192,194].
\]
Only the middle vector satisfies $\ell\ge0$. This proves (9)
when $a=m=0$ and hence determines the last five projectives
under this hypothesis.

\subsection*{Excluding a single copy in degree $2$ when \texorpdfstring{$m=0$}{m=0}}
The assertion is that $m=0$ implies $a=0$, independently of (9) and of
the value of $X_{162}$. The extra bound comes from projecting
the spaces of maps from $R$ onto a single space of maps from $X$
by means of the first family in the partition. For $a=1$ this
avoids using the intervening bounds on the characters of $R,X$.

Assume $m=0$. Comparing the two presentations in degree $13$ gives $R_{73}=1$.
By (4), the bounds from Tate cohomology and the exclusion of $J$, the only
possible summands of $B_2$ besides the $a$ copies of $X,x$
are $T,Y,E,30$. Thus the argument using $\Hom(P_1,-)$
applies without change, giving one $G_0$ in degree $3$ and
none in degree $4$. The signed calculation at $119$ is also
unchanged since $X,x$ miss $119$. Hence $R_{119}=1$ and
$[B_3:J]=0$.

In the cyclic calculation at $89$, pairing $134$ with $137$
leaves at most one summand $A_3$ or $A_{17}$, so $a\le1$.
Suppose $a=1$. The remaining $137$ gives that summand, and
the two copies of $130$ give $A_4$ or $A_{16}$ since $m=0$.
Choose $X$ to be the projective in degree $2$ of the pair
over $89,90$. Each summand $A_j$ contributes at $j-1,j$.
Using reflection for the dual projective gives the following
summands from the three dual pairs for some $u,v\ge0$ with $u+v=2$.
\[
\begin{array}{c|cccc}
 &2&3&4&5\\\midrule
 &T+X&T+(1+u)X+vx&R+uX+vx&R
\end{array}
\]
Here $x$ denotes the dual projective and $\xi$ is the index $89$ or $90$ occurring in $X$.
As before all $S$ terms are absent and there is a retraction
$p:B_4\to R$ with $pd_5$ supported only on $\rho,119$.

\paragraph{The cokernel of the six columns.}
Keep $\mathrm{H}^i=\mathrm{H}^i\Hom(B_\bullet,-)$, and write $M=V_2$.
Consider the six columns in the exact sequence
\[
 0\longrightarrow K\longrightarrow P=Q'+B'+Y+E+30+J
     \xrightarrow{\phi} M\xrightarrow{\eta}\mathcal{B}\longrightarrow0.
\]
For $\phi$ take maps into $I,D,A$ attaining the minimum valuations on the following pairs,
with cancellations at $162$ and $189$ as in the construction of $B_2$.
\[
\begin{array}{r|ccc}
 &I&D&A\\\midrule
 Q'&93,162&162,168&\\
 B'&93,162&162,175&\\
 Y&112,162&162,189&183,189\\
 E&&&174,183\\
 30&&168,189&174,189\\
 J&&168,175&
\end{array}
\]
The columns span $M$ over the fraction field. Each generates
the space of maps from its source to $M$ over the endomorphism
ring of the source. Indeed the pairs impose equal residues
in units of the column, and each source has an unused coordinate
for balancing in (1). The bound on the self-dual summands of $B_2$
in (4) was computed before the Tate exclusions. It lists
exactly these six sources. Thus the columns generate on
restriction to the algebra on all $38$ self-dual projectives by
Nakayama's lemma. Consequently $\mathcal{B}$ has finite length
and $\Hom(L,\mathcal{B})=0$ on those projectives. Write
$b_L$ for the length of $\Hom(L,\mathcal{B})$. Then $b_X>0$
since $M$ has a quotient with projective cover $X$, killed
by precomposition with all six columns.

\paragraph{Maps from $T$ and $t$ to the quotient.}
The assertion is that
\[
 \mathrm{H}^{16}(\mathcal{B})=0,\qquad b_t=0,\qquad b_T=1,
 \quad\text{with the last equality obtained at }93.                 \tag{10}
\]
Let $f:T\to M$ be the covering column and $f_D$ its $D$ component.
At $168,175,189$ give $Q',B',J,30,27$ weight $0$ wherever
they meet $D$, of weight $1$. At $162$ give $Q',B',Y$ weight $0$ and $I,D$
weight $1$. Choose coordinates on $T$ at $162,168,175$ making
$f_D$ a unit at all three indices, using the opposite coordinates
on $t$. The two maps $Q',B'\to T$ in (7) are then units
at $162,168$ and $162,175$ respectively, and also at $93$.

Take the adjoints $t\to Q',B'$ and scale by units to cancel at
$93$ in $I$. Remove the remaining component at $162$ there via the
chosen column for $Y$ by (2), since $t$ misses $112$.
The result has only a $D$ component supported on $168,175$,
with both entries units. This map lifts through $J+30+27$
by the kernel of $D+A\to Y$ over $91$, with zero $A$ component.
The $J$ entry of that presentation can be taken to be $\phi_J$.
The maps from $30,27$ to $D$ attain the minimum valuations on $168,189$
and $175,189$, respectively. Complete these with maps into $A$
attaining the minimum valuations on $174,189$ and $181,189$, cancelling at $189$, and lift to the
cover where they are forced by $174,181$.

In the lift the terms through $30,27$ are divisible by a further power of $\pi$ on
$168,175$. In fact maps $t\to30$ and $t\to27$ are supported
only at $168$ and $175$, respectively. In each case the adjoint
followed by $f_D$ lies in a pair with quotient of length $1$
with zero entry at $189$. Thus the lift from $t$ into $J$
has both outer entries units. Adjust its two entries by diagonal
units equal to $1$ modulo $\pi$, balancing at $119$, to obtain
the whole cancellation through $J$. This gives a map $t\to K$
having unit $Q'$ component at $93$.

Break the presentation into two short exact sequences at
$\im\phi$. The groups $\mathrm{H}^{16}(M),\mathrm{H}^{17}(M)$ vanish since
the relative degrees $14,15$ are outside the Tate support
and the reduction sequence gives the integral vanishing.
As $P$ is projective it follows that
\[
 \mathrm{H}^{16}(\mathcal{B})\simeq \mathrm{H}^{18}(K)
 \simeq\st(M^\vee,K)
\]
over the integral order, using $V_{18}\simeq M^\vee$.
Every component of $M^\vee\to K\subset P$ is a diagonal
multiple of the corresponding adjoint $\phi_L^\vee$.
At $112$ the coefficient for $Y$ has zero residue, hence by
$183,174$ so do $E,30$. The coefficients for $Q',B',J$ are
related by the congruence at $93,175$, leaving at most one independent residue.
This residue is attained through $f^\vee$ followed by the
preceding map $t\to K$, since its $Q'$ component at $93$
has minimum valuation. After subtraction the coordinates are divisible
by $\pi$ relative to the adjoints. At each index the cancellation
equation has unit coefficients in these coordinates since the
two minimum exponents in each composite have sum $1$.
The sets of contributing columns at the indices admitting
cancellation are
\[
\begin{array}{c|ccccccc}
 &93&162&168&175&174&183&189\\\midrule
 &Q',B'&Q',B',Y&Q',30,J&B',J&E,30&Y,E&Y,30 .
\end{array}
\]
Each cancellation between two entries, multiplied by $\pi$,
factors through a projective. Indeed for
two summands $L,L'$ there use a diagonal of $L$ with value $\pi$
balanced at its unused coordinate, and cancel by a map from $L$
to $L'$ supported at the chosen index. This is possible since
the coordinate splits with exponent $1$ by equal parity.
Precompose with $\phi_L^\vee$ to remove the contribution at the
unused coordinate. These maps generate all remaining solutions, proving vanishing.

Any map from $t$ to $M$ may have its $I$ component cleared
first at $93$ through $Q'$ and then at $162$ through $Y$.
For the minimum at $93$ note that postcomposition from $I$ to
$4$ bounds the exponent into $I$ below by $0$. The remaining
pair into $D$ is obtained through $J$. To see this, pair
against the adjoint of $f_D$. Its entries at $168,175$
have valuation $1$ in the dual coordinates. First multiply
$f_D$ by a diagonal of $T$ with value $\pi$ at one of these indices and
balanced at $\tau$. Integrality of the trace divided by $|G|$
then gives integrality at that index. Using both entries without this change gives one
weighted residue relation. The pair through $J$ with both
entries units therefore generates by (1), using $119$ for
balancing. This proves $b_t=0$.
For $T$ all maps to $M$ are generated by $f$ over $\End(T)$.
Its component into $I$ attains the minimum valuations on $93,162$, since the projection at
$93$ is minimal and the quotient has length $1$. After clearing this pair,
both outer entries into $D$ are divisible by $\pi$, by
precomposition from $Q',B'$ and the congruences on $162,168$
and $162,175$ for maps into $D$. They can be given independently by diagonals of
$T$ balanced at $\tau$. Moreover the part zero at $93$ modulo
$\pi$ is given through the columns of $\phi$. First subtract
through $Q'$ at $93$ by (5), then through $Y$ at $162$.
The remaining outer entries each of valuation at least $1$
can be given as follows. For $168$ compose the map $T\to D$
with a map $D\to Q'$ attaining the minimum valuations at $162,168$, then with
$\phi_{Q'}$. Clear its $I$ projection through $Y$, leaving only
$168$ of exponent $1$. For $175$ use $B'$ identically.
The columns of $\phi$ all miss the leading coefficient at $93$,
proving (10).

\paragraph{The fourth cohomology.}
Moreover,
\[
                           \mathrm{H}^4(\mathcal{B})=0.                   \tag{11}
\]
The same argument gives
$\mathrm{H}^4(\mathcal{B})\simeq \mathrm{H}^6(K)\simeq\st(V_6,K)$ since the
relative degrees $2,3$ for $M$ vanish. Write a map $V_6\to K$
as a matrix $B_{13}^\vee\to P$ via $V_6\simeq V_{14}^\vee$.
The two kernel conditions come from the six columns at
degree $13$ for $m=0$ and the six columns of $\phi$.
At each index the rational space of matrices is the tensor
product of the two kernels. Round brackets below indicate
one equation on the enclosed positions.
\[
\begin{array}{r|cc|r|c}
 h& V_{14}&K&\dim&\text{opposite parity}\\\midrule
 73&Q'&Q'&1&G_0\\
 93&(Q',B')&(Q',B')&1&I\\
 158&(Y,W)&Y&1&H\\
 162&(Q',B',Y)&(Q',B',Y)&4&D\\
 168&Q'&(Q',30,J)&2&G_0\\
 175&B'&(B',J)&1&D\\
 183&Y&(Y,E)&1&H\\
 189&Y&(Y,30)&1&D\\
 192&J_{91}&E&1&28\\
 194&W&E&1&9
\end{array}
\]
For maps from the projective in the last column to each
indicated projective, the projection at $h$ modulo the maps
supported there has length $1$. Thus all the indicated
positions can be given weight $0$. The
coefficients in each equation are then units after a
common scaling. Let $\mathcal{U}$ be the direct sum of
the integral matrix spaces subject to these equations.
It has rank $14$. Maps between distinct indicated
projectives have exponent $1$ by equal parity. The
diagonals on $Q',B',Y$ are radical since they vanish at
$68,78,112$ respectively. Thus all matrices lie in
$\pi\mathcal{U}$.
Modulo $\pi^2\mathcal{U}$ the three diagonal trace equations
are independent after division by $\pi$, using $73,175,158$.
This leaves at most $11$ independent residues. Form $11$
products through the projectives $D,A,G_0,I,H,28,9$
with multiplicities $4,1,2,1,1,1,1$.
For three composites supported on the three pairs of a triple,
any two leading vectors are independent and all three satisfy
the same weighted trace equation. Read the entries at
$93,162,168,189,158,192,194$ in order to check independence
of the products modulo $\pi^2\mathcal{U}$.
They span at each index separately as well, using $G_0$ at $73$,
$D$ at $175$ and $A$ at $183$. Insert a diagonal of the
intermediate projective with value $\pi$ at the chosen index,
balanced where the first factor vanishes. This gives
$\pi^2\mathcal{U}$ by Nakayama's lemma. Thus every map
factors through a projective. The products and the calculation of
their rank are given in Section~\ref{minp:sec} under
\emph{Eleven products for $m=0$}.

\paragraph{The copies of $X$ in degrees $4$ and $16$.}
Use the dual cover sequences in opposite degrees, so
$d_{17}=d_3^\vee$. For $q=4,16$ and each copy of $X$ in $B_q$, take the rational
map $V_3\to V_q$ supported at $\xi$ given there by projecting
from $B_2$ onto $X$, including in that copy and applying $d_q$.
Every integral reverse map factors through projectives by
the Tate vanishing in relative degrees $1,13$. Indeed a
projective factorisation on reduction lifts by projectivity
and relative injectivity, so Nakayama's lemma gives integral
vanishing. Extending and lifting expresses the reverse map
as $d_3 z|_{V_q}$ for $z:B_{q-1}\to B_3$. At $\xi$ the
entries of $d_3$ and $z d_q$ are divisible by $\pi$ by
minimality since only copies of $X$ contribute. The trace
of the composite is therefore divisible by $\pi^2$.
By the description of the dual under trace divided by $|G|$,
the map factors through a projective lattice. Extend and lift
to obtain $L:B_2\to B_q$ with $d_q L|_{V_3}$ equal to
that map. Since $V_2$ misses $\xi$ and $d_q$ is injective
there ($V_5,V_{17}$ miss it), the entries of these $L|_X$
at $\xi$ give the corresponding coordinate inclusions.
They thus split simultaneously on passing to heads.

All coboundaries in degree $q$ with coefficients in $\mathcal{B}$
vanish on these split inclusions. Indeed lift a cochain on
$B_{q-1}$ to $h:B_{q-1}\to M$. Then $h d_q L$ kills $V_3$
since $M$ misses $\xi$, hence descends to an endomorphism
of $M$ with image in the radical by minimality. Modulo
projective factors it is a multiple of $\pi e_{93}$.
Indeed the endomorphism order of $V_0$ consists of pairs
of congruent entries at $2,14$. Locality gives the congruence,
and (1) on $J_2$ gives all such pairs by balancing at $77$.
Its dual under the trace pairing divided by $|G|$ contains $\pi$
times that order by divisibility of the total degree by $\pi$.
Equality follows since the quotient of $\OO^2$ by the order has
length $1$ and $d_2/|G|,d_{14}/|G|$ have valuation $-2$.
Hence its stable endomorphism ring, and therefore that of $M$,
has dimension $2$ over $k$.
Balancing on $77$ in $I$ gives $\pi e_{93}$ on $M$,
radical but stably nonzero since its trace divided by $|G|$ has valuation $-1$.
It thus spans the radical of the stable endomorphism ring. It kills the
$X$ column by support, and projective factors out of $M$
extend over $B_1$ with $\Hom(B_1,\mathcal{B})=0$.
This proves the assertion about coboundaries.

Suppose $v>0$. At $q=16$ choose one such $L$, take
$j:x\to B_3$ with $(L|_X)^\vee j=1$, and write $b=d_3j$,
$z=\prj_X b$. For $u_0:X\to\mathcal{B}$ the next differential
on $u_0j^\vee$ has only the $x$ component $u_0 z^\vee$,
since $b_t=0$ and the $38$ self-dual projectives give zero. If this
vanishes, (10) makes $u_0j^\vee$ a boundary. Restriction
to $L|_X$ then gives $u_0=0$. Hence precomposition by
$z^\vee$ is injective. But $d_{16}Lb=0$ since $b$ lands
in $V_3$ and $x$ misses $\xi$, so $Lb=d_{17}\kappa$ for
$\kappa:x\to B_{17}$. At $179-\xi$ the term $B_2$ is zero and
$d_{17}$ is injective by duality from $d_3$ at $\xi$.
Thus $w=\kappa^\vee|_X$ is radical. Dualising and composing with
$j$ gives $b^\vee L^\vee j=\kappa^\vee b$. Postcompose with
$u_0$. On the left use $(L|_X)^\vee j=1$ and $b_t=0$.
On the right every composite $T\to X\to\mathcal{B}$ vanishes
since it has zero residue at $93$ in (10). This gives
$u_0 z^\vee=u_0 w z$. Thus precomposition by $w$ is injective
on $\Hom(X,\mathcal{B})$, a nonzero module of finite length,
contrary to nilpotence of its action.
Hence $u=2,v=0$.

\paragraph{The final rank inequality.}
Partition $B_3=G_0+F+F'$ as before using $p$ with section $i$.
With repetitions use the pairs of maps $q_0,q-q_0$ as
before, where $q_0d_4=qd_4ip$. Modulo the radical in the
category of projectives take a basis for each multiplicity
space from the maps $q_0,q-q_0$, possible since their sums
give the original basis. This again gives an isomorphism of
the direct sums. Thus $d_4i$ misses $F'$ and $d_4(\ker p)$
misses $F$.
At $\xi$ the latter image has multiplicity $2$ and $G_0$
is absent, so $F$ contains at most one $X$. Use any map
$R\to\mathcal{B}$ and lift it to $M$. Precomposing with $p$
gives a cocycle since $M$ misses $\rho,119$. It is a coboundary
since $\mathrm{H}^4(M)=0$. Restrict to $i$ and project back to
$\mathcal{B}$. Only $F$ contributes, hence
\[
                              b_R\le1+b_X.
\]
On $\Hom(R,\mathcal{B})$ the residue at $93$ into $I$ is
well defined and maps onto $k$. Indeed two lifts differ
by a map through $\phi$, and only $Q',B'$ can affect
this coefficient. Their contributions are divisible by $\pi$ by
radicality of the composites along the leading steps in (7).
The composite $R\to T\to M$ has nonzero residue. Every
map through $X$ has zero residue.

In degree $4$ choose the two split copies of $X$ constructed
above as direct summands. The cochains supported on them meet
the boundaries trivially. By (11) their differential is
injective. Only $R$ contributes in degree $5$, and these
images factor through copies of $X$, so they lie in the
kernel of the residue just described. Taking lengths gives
$2b_X\le b_R-1\le b_X$, contrary to $b_X>0$. Thus $m=0$ suffices
for (9).

\subsection*{The other multiplicities}
The argument for $m>0$ in the proof of Lemma~\ref{lem:am}
uses Appendices~\ref{app:cyclicp}--\ref{app:positive}
and gives a contradiction. Once $m=0$, the preceding
inequality of lengths gives $a=0$. Thus (9) applies and the
calculation on the $44$ projectives determines $S$.
The upper bounds in (4) alone do not determine the covers.

The cyclic resolutions and the order on the self-dual projectives are described in Appendix~\ref{app:syzygy}. For the integral lattices of maps see Appendix~\ref{app:order}.
\par\endgroup

\clearpage\section{The multiplicities of the conjugate characters}\label{app:cyclicp}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\st\relax\newcommand\st{\underline{\Hom}}\let\Ext\relax\newcommand\Ext{\operatorname{Ext}}
\newtheorem*{Appcyclicptheorem}{Theorem}
Let $k=\overline{\mathbb{F}}_{11}$, $\OO=W(k)$ and $\pi=11$.
Work in the principal block of the Monster $G$ over $\OO$ with the
numbering of Appendix~\ref{app:last}. Consider the minimal complete
resolution with syzygies $V_i=\Omega^i[2,14]$, projectives
$B_i=P(V_i)$ and differentials $d_i:B_i\to B_{i-1}$.
Denote the simple head of an indecomposable
projective $P$ by $s(P)$. Choose $T$ over $71,72$ and $R$ over $44,45$
to be the projectives occurring in $B_2,B_4$, respectively.
By Appendix~\ref{app:last}, the character of $T$ is
$[\tau,93,162,168,175]$ for $\tau=71$ or $72$. Let $a,m$ be the sums of the
multiplicities of the two projectives over $89,90$ in $B_2,B_{13}$,
respectively. For $m>0$, $R$ omits $89,90$ by the equalities
$v=\sigma=0$ proved under \emph{The equalities $v=\sigma=0$} in Section~\ref{minp:sec}. Write $H_5=P_{31}=[158,173,183,194]$. For the module
\[
           C=(P_7\cap158)/(\pi\operatorname{pr}_{158} H_5)
\]
write $C_P=[C:s(P)]$, $E^i(-)=\mathrm{H}^i\Hom(B_\bullet,-)$ and
$c_i=\dim_k E^i(C)$. Set $Y=[112,158,162,183,189]$,
$L=\operatorname{pr}_{112}Y$ and $Y'=\ker(Y\to L)$.
By the two projections of $Y'$ onto the constituents $158,162$ in Section~\ref{minp:sec}, $C$
is a quotient of $Y'$ annihilated by $\pi$. Hence the lengths
of the cohomology groups of $C$ equal their dimensions over the
residue field. Write $r_i$ for the dimension of the image of the composite
\[
 E^{i-1}(L)\longrightarrow E^i(Y')\longrightarrow E^i(C),
\]
of the connecting homomorphism with the map induced by the
quotient.
Read the indices modulo $20$ and set $D=[162,168,175,189]$.
\begin{Appcyclicptheorem}
Suppose that $a=0$ and $m>0$. Let $X$ be a summand of $B_{13}$ over
$89,90$ and set $z=X_{162}$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $m=1$, $C_R=C_{X^\vee}$ and $R_{162}=1+z-c_{13}$.
\item $c_{14}=c_{13}$ and $c_i=0$ for $i\ne13,14$.
\item For $P=D,H_5$
\[
 [B_3:P]=1,\qquad [B_4:P]=c_{13}-r_{14},\qquad
 [B_5:P]=1+c_{13}-r_{14}.
\]
\item $r_{14}=c_{13}=0<z$.
\end{enumerate}
\end{Appcyclicptheorem}

\par
\paragraph{First counts.}
With $m>0$, $u+v=1+a-m$ by Appendix~\ref{app:same}.
As $a=0$, nonnegativity gives $m=1$ and $u=v=0$.
The only possible factors of $C$ are $s(X),s(X^\vee)$,
$s(R),s(R^\vee)$ and the trivial module, since
$C_T+C_{T^\vee}=T_{162}-T_{93}=0$. Also
\[
            C_X+C_{X^\vee}=z,\qquad
            C_R+C_{R^\vee}=R_{162}-1.
\]
Recall the part of the argument for $(*)$ and $(**)$ in Section~\ref{minp:sec}
needed here. The $c_i$ vanish outside $2,3,4,13,14,15$, with
\[
      c_3=c_2+c_4,\qquad c_{14}=c_{13}+c_{15}.
\]
For $i=3,4,5$ the multiplicities of $D$ and $H_5$ in $B_i$
are equal, with respective values
\[
  1+c_2+c_{15}-r_3,\qquad
  c_3+c_{14}-r_3-r_{14},\qquad 1+c_4+c_{13}-r_{14}.
\]
In the \hyperref[app:same]{calculation of the multiplicities in
the two resolutions} it now follows that $a=u=v=\sigma=0$. Hence $T$
is the only summand of $B_2,B_3$ among the seven projectives
corresponding to $1,44,45,71,72,89,90$. Thus $c_2=c_3=0$, whence $r_3=c_4=0$.
Now $[B_3:D]=1+c_{15}$. The eight maps of
Section~3 of Appendix~\ref{app:positive} give $[B_3:D]\le1$.
The proof uses only the calculations with $T$ and the first $38$ projectives.
The four columns of Section~2 there generate $V_2$ since the quotient by
their images has no composition factor from the first $38$ projectives
and the column on $T$ accounts for the only possible simple quotient among
the seven remaining heads. The kernel differs from $V_3$ only by projectives
among the first $38$. The cokernel of the eight maps has factors
only among the seven heads and no $s(T)$ by the calculations of
Section~3. It must therefore vanish, and the source contains $D$ once.
It follows that $c_{15}=0$ and $c_{14}=c_{13}$. Substitution
gives the three required multiplicities.

\paragraph{Projection onto a block with cyclic defect group.}
Let $F$ be tensor product with the reduction of the lattice for
$\chi_2$ followed by projection to block $2$ of CTblLib~\cite{CTblLib}. In this
block let $A_0$ be the simple module at the leaf with ordinary
character $\chi_5$ and set $A_i=\Omega^i A_0$. Write
$E_i(N)=\dim_k\st(A_i,N)$. By the description of the syzygies
of a leaf in Section~\ref{minp:sec},
\[
      E_i(A_j)=\mathbf1_{i=j}+\mathbf1_{i=j-1},
      \qquad E_i(F(C))=c_i.
\]
For the second equality, tensor product with the self-dual module
for $\chi_2$ preserves projectives and commutes with syzygies up to
projectives. Since $\pi C=0$, the complex $\Hom(B_\bullet,C)$ is also the complex of maps from the reduced resolution to $C$. By adjunction, tensor $A_0$ with the module for $\chi_2$
instead. The principal block component has the three summands
over $16,53,91$ of Appendix~\ref{app:last}. The first is the
reduction of $[2,14]$. The other two resolutions have no projective
whose head occurs in $C$, so only the first contributes.

The images of $s(R),s(R^\vee)$ are $A_5,A_{15}$,
respectively, by the projections at $99,100$ and the choice of $R$
in degree $4$ in Section~\ref{minp:sec}. The trivial module has zero image.
In the stable category
\[
                F(s(X))\simeq A_{14},\qquad
                F(s(X^\vee))\simeq A_6 .
\]

\par
Indeed the bounds on the first constituents in Appendix~\ref{app:last}
and the absence of $89,90$ from $R,R^\vee$ show that a lattice for
$\chi_{89}$ or $\chi_{90}$ reduces to a module with the corresponding
simple factor once and all remaining factors trivial. Since $F$ is
exact and annihilates the trivial module, its value on that simple
factor is the reduction of a lattice in block $2$. Every
indecomposable nonprojective lattice there is a syzygy of the leaf
by Section~\ref{minp:sec}. For $F(s(X))$ the only nonzero values
are $E_{13}=E_{14}=1$, and for $F(s(X^\vee))$ they are $E_5=E_6=1$,
by the multiplicities of $X,X^\vee$ in the $B_i$. The formula for
$E_i(A_j)$ proves these isomorphisms in the stable category.

\paragraph{The two possible nonsplit extensions.}
Apply $F$ to a composition series of $C$. Induction
along the resulting filtration shows that each nonprojective
indecomposable summand is isomorphic to one of
$A_5,A_6,A_{14},A_{15}$. For the induction step use
\[
          \dim\Ext^1(A_i,A_j)=E_{i+1}(A_j).
\]
Among $i,j\in\{5,6,14,15\}$ only $(5,6)$ and $(14,15)$
give nonzero groups, each of dimension $1$. The defining exact
sequence of the syzygy represents a nonzero class in each group,
so every nonsplit extension of one by the other in these directions
has projective middle term. Projective summands split off in either
variable. For a direct sum in the submodule, only copies of a single
$A_j$ can contribute, and a change of basis concentrates the class
on one copy. Thus each nonsplit extension removes one copy of each
of the two modules in its pair from the nonprojective summands.

Consequently $c_4-c_6=C_R-C_{X^\vee}$ and
$c_{13}-c_{15}=C_X-C_{R^\vee}$.
Since $c_4=c_6=c_{15}=0$, the first identity gives
$C_R=C_{X^\vee}$ and the second gives
$c_{13}=C_X-C_{R^\vee}$. Subtracting the two sums for the
composition multiplicities of $C$ yields $R_{162}=1+z-c_{13}$.
Since $c_4=c_5=c_6=c_{15}=0$, only $A_{14}$ can remain, so
$F(C)$ is isomorphic in the stable category to $A_{14}^{c_{13}}$.

For the last assertion the argument does not use the
character of $R$. The two composites to $H_5$ in Section~4 of
Appendix~\ref{app:positive} show that the kernel of the eight
maps above has no quotient $s(H_5)$. Applying $\Hom(-,s(H_5))$
to this presentation of $V_3$ plus projectives gives
$[B_4:H_5]=\dim_k\Ext^1_{\OO G}(V_3,s(H_5))=0$ by minimality.
Thus $c_{14}=c_{13}=r_{14}$. In particular every
class in $E^{14}(C)$ comes from $E^{14}(P_7\cap158)$, since
$Y'\to C$ factors through this intersection.

Choose the $X$ column in degree $13$ supported on $158$ as in
Section~\ref{minp:sec}. The hyperplane argument under
\emph{The restriction of the differential in degree $14$} in Appendix~\ref{app:count}
gives a split inclusion $l:X\to B_{14}$ with $d_{14}l$ supported
on $162$ and the constituent of $X$ in $\{89,90\}$. This argument uses only $z\ge1$
from the surjection of $C$ onto the quotient with head $s(X)$,
and the single occurrence of this constituent in $B_{13},B_{14}$.
\enlargethispage{\baselineskip}
Every boundary on $C$ vanishes on $l(X)$, since a map from
$B_{13}$ to $C$ lifts to $P_7\cap158$. A cocycle with values in
$P_7\cap158$ also vanishes there, since it factors through $V_{14}$.
Hence every cocycle on $C$ in degree $14$ vanishes on $l(X)$.
The differential into degree $15$ is therefore injective on the
cochains supported on this summand. Only $R^\vee$ in $B_{15}$
can map nontrivially to $C$, so $C_X\le C_{R^\vee}$. It follows
that $0\le c_{13}=C_X-C_{R^\vee}\le0$. This gives $r_{14}=0$
and $c_{13}<z$.
\hfill$\square$

For the conjugate pair see Appendix~\ref{app:same} and for the decomposition matrix Appendix~\ref{app:mat}.
\par\endgroup

\clearpage\section{The choice of conjugate pair in the two resolutions}\label{app:same}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\pr\relax\newcommand\pr{\operatorname{pr}}\let\len\relax\newcommand\len{\operatorname{length}}
\let\im\relax\newcommand\im{\operatorname{im}}\let\hd\relax\newcommand\hd{\operatorname{hd}}
\let\Ext\relax\newcommand\Ext{\operatorname{Ext}}
\newtheorem*{Appsametheorem}{Theorem}
Work in the principal block $\mathcal{A}$ of the Monster over
$\OO=W(k)$, where $k=\overline{\mathbb{F}}_{11}$ and $\pi=11$.
Write $B_i=P(V_i)$ and $C_i=P(L_i)$ for the covers of
\[
              V_i=\Omega^i D_{16}^+,\qquad L_i=\Omega^i D_{29}^+,
 \quad D_{16}^+=[2,14],\quad D_{29}^+=[3,18].
\]
For the six columns in degree $13$ and their projections use
Section~\ref{minp:sec} and (4)--(8) of Appendix~\ref{app:last}.
Let $R$ be the summand of $B_4$ containing $44$ or $45$.
Use the quotients $C,T_0$ of $Y^0,V_{13}$ in Section~\ref{minp:sec}. Write $Z=J_{89}$,
$c=Z_{131}$ and $N(P)=[P:Z]+[P:Z^\vee]$. Set
\[
       m=N(B_{13}),\quad n=N(C_{13}),\qquad a=N(B_2).
\]
Write $s(P)$ for the simple head of an indecomposable projective
$P$. Unless the integral block is specified, extensions are taken
over $\mathcal{A}/\pi\mathcal{A}$.
For $m>0$ let $X\in\{Z,Z^\vee\}$ be a summand of $B_{13}$, let
$h$ be the constituent of $X$ in $\{89,90\}$ and set $\sigma=R_{179-h}$.
\begin{Appsametheorem}
Suppose that $m>0$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $R_h=0$, and $X^\vee$ is absent from $B_{13},B_2,C_2,C_{13}$.
\item $a\le1$, $m\le2$, and there exist nonnegative integers $u,v$ with $u+v=1+a-m$ such that
\[
 \boxed{\begin{array}{c|ccccc}
   &B_2&B_3&B_4&B_5&B_6\\\midrule
 X&a&a+u&u&0&0\\
 X^\vee&0&v+\sigma&v&m-\sigma&m
 \end{array}}
\]
The terms in degrees $19-i$ are given by $B_{19-i}=B_i^\vee$.
There are no further occurrences of $X,X^\vee$ modulo $20$.
\end{enumerate}
\end{Appsametheorem}

\par
Let $W=[131,158,172,194]$ and $J=J_{96}$. Write $Y=[112,158,162,183,189]$ and $H_5=P_{31}$. Denote by $w_J(172)$ the
length of the projection of $\Hom(Z,J)$ at $172$ modulo the
sublattice of maps supported on this constituent. By the determinant
formula in Appendix~\ref{app:last} preceding (8), this length is the
same for $Z^\vee$.
\begin{Appsametheorem}
Suppose that $c=0$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $[C_{13}:S]\le[B_{13}:S]$ for $S=Z,Z^\vee$. In particular
\[
         m=0\quad\Longrightarrow\quad C_{13}=P_2+P_{18}+Y+W .
\]
\item If $m>0$, then
\[
 \boxed{0\le m-n\le
       \min\big\{Z_{172}-w_J(172),\
                         \dim\Ext^1(s(W),s(X))\big\},\qquad
          \Ext^1(s(X),s(W))=0 .}
\]
\item If $m>n$, then $Z_{172},Z_{194}>0$.
In particular, if $m=2$, then $n\le1$ and both entries are positive.
\end{enumerate}
\end{Appsametheorem}

\begin{proof}[Proof of the first theorem]
In Section~\ref{minp:sec}, under \emph{The projectives over $89,90$ in $B_{13}$},
the calculation of $\Ext^1$ after omitting the trivial simple
module excludes $X^\vee$ from all four covers. The calculation
there with Green's walk in block $2$ gives $R_h=0$ and the table.
Indeed the multiplicities at positions $3,4,14,16$ are
$a,u,m-\sigma,v$, respectively, and the $\sigma$ additional
subquotients contribute in degrees $13,16$. Counting $137$ and
$130$ gives $a\le1$ and $u+v=1+a-m$, so $m\le2$.
The walk in block $4$ gives $[C_{13}:X]\le1$, hence $n\le1$,
as required also in part \textup{(iii)} of the second theorem.
\end{proof}

\noindent\emph{Proof of the second theorem.}
\paragraph{The projective cover of the trivial module.}
First establish some omissions in $J_1$ before applying the calculation at
$131$ for all seven projectives. Write $U=D_1^+=[1,21,34]$ and
$M_i=P(\Omega^i U)$ as in Appendix~\ref{app:last}. The argument also shows
that $Y$ is absent from $M_1$. In the next argument the support of
a module $L$ over $k$ consists of the degrees $i$ modulo $20$ with
$\underline{\Hom}_{\mathcal{A}/\pi\mathcal{A}}(\Omega^i\bar U,L)\ne0$. Thus for $s(P)$
these are the degrees with $P$ in $M_i$. Write $s_j=s(P_j)$.

The first row of the Cartan matrix of $M_{12}$, in the order
$1,53,91,29,16$, is $(2,1,0,0,0)$. By the Tate calculation under
\emph{Trivial source lattices} in Appendix~\ref{app:last}, the support
is empty for the reductions of both signs at $16,29,91$ and for
the simple reductions of $2,3,4,6$. For $k$ it is $\{-1,0\}$.
At $53$ the trivial $M_{12}$-module occurs once. By self-duality the
cyclic quotient of order $10$ acts on this factor in degree $0$
by the trivial character or the character of order $2$, and
the tenth syzygy exchanges them. The plus sign cannot give degree
$0$, since $[4,9]$ and $[1,21,34]$ are disjoint and maps between the
reductions of these trivial source lattices lift. Indeed for permutation
lattices the orbit sums on pairs of basis elements lift, so the result
passes to direct summands. Thus $D_{53}^+$ gives $9,10$ and $D_{53}^-$ gives
$-1,0$. Here the two consecutive degrees come from invariants and
coinvariants on the trivial summands for the subgroup of order $11$.

The product $q=b(\chi_{16}\chi_{17})$ contains $J_1$ once, with
$1,34$ its only constituents through $36$, both of multiplicity $1$,
as in Appendix~\ref{app:last}. In fact $J_1$ contains $34$.
Otherwise, since it misses $21$, the projections of $U$ onto $1$
and onto $21,34$ would have no common composition factor on reduction.
Their quotients by the corresponding intersections with $U$ are
isomorphic and of finite length, so both would be zero. This would
split $U$, contrary to indecomposability.
Using the first $38$ projectives there, the only factors left
after omitting factors already known to have empty support are,
in order,
\[
\begin{array}{c|cccccc}
 &16^+&29^+&91^+&29^-&53^-&53^+\\\midrule
 &s_{15}&s_5&s_{10}&s_4&s_{13}&s_{14}.
\end{array}
\]
The long exact sequence in Tate cohomology therefore gives empty support for the
first four and the supports $\{-1,0\}$ and $\{9,10\}$ for
$s_{13}$ and $s_{14}$, respectively.
The factors of $\bar U$ are $2k+2s_{13}+s_1+s_{10}$. Its head
is $k+s_{13}$ by augmentation, self-duality and indecomposability.
Indeed a factor of multiplicity $1$ cannot be in the head,
and $J_1$ alone cannot cover $U$ since it misses $21$. Thus
$M_0=J_1+P_{13}$ and $M_1$ omits both.

Both $62,63$ occur once in $q$. For $h=62,63$ respectively take
$L=P_{16},P_{15}$. The determinant equations of
Appendix~\ref{app:period} give
\[
  \alpha_h(q)+\alpha_h(L)=D_{14}=1\quad\text{in }\mathbb{F}_2.
\]
For details, use the homogeneous system of rank $2074$ in
Section~7 of Appendix~\ref{app:low}. Adjoin a row with coefficient
vector $q+L$ modulo $2$ on the $50$ variables for $\alpha_h$,
coefficient $1$ on $D_{14}$ and all other coefficients $0$.
The ranks for $(h,L)=(62,P_{16}),(63,P_{15}),(34,P_1)$ are
$2074,2074,2074$ respectively, whereas adjoining $D_{14}$ alone
gives rank $2075$. The last pair will be used in
Appendix~\ref{app:count}. If $J_1$ contains $h=62$ or $63$, its multiplicity is $1$
and its parity is that of $q$ since $q-J_1$ omits $h$. Thus the
projection of $\Hom(L,J_1)$ modulo maps supported on $h$ has
length $1$ there. Since $L$ misses $U$, all these maps lift through
$M_1$. But neither $L$ nor $J_1$ occurs in $M_1$, and every
summand of $M_1$ containing $h$ has multiplicity $1$ at $h$.
By the exponent formula under \emph{Projection and factorisation}
in Appendix~\ref{app:period}, a composite through any such summand
has valuation at least $1$ above the minimum at $h$. Indeed the two lengths
in the factorisation have sum $1$ by parity, since the length for $\Hom(L,J_1)$ is $1$.
This calculation involves only the forms at $h$. This proves both omissions.

Since $D_{91}^-$ has empty support, and apart from factors of
empty support has $s_{20}$ once and $s_{14}$ twice, $P_{20}$
can occur only in degrees $8$ through $11$, by the two exact
sequences at the single factor $s_{20}$. Apply $\Hom(\bar P_5,-)$
to the reduced complete resolution. The only possible summands
giving nonzero terms are $P_6,P_{14},P_{20}$. The space for $P_6$
has dimension $1$, so $\operatorname{rad}\End(\bar P_6)$ acts by zero, and
$P_6,P_{14}$ have no common constituent. Exactness therefore requires
$P_{20}$ in a neighbouring degree for every $P_6$. Thus $P_6$ is
confined to degrees $7$ through $12$. The factors of $D_{16}^-$ are
$s_{12}$ once and otherwise only $s_6,s_{20}$ and factors of empty
support. Hence $P_{12}$ is confined to degrees $6$ through $13$.

Consider the following triples $(h,L,B)$ in order, using the first
two omissions below before considering $112$ and $96$.
\[
 (76,P_6,P_7),\qquad(77,P_{15},P_3),\qquad
 (112,P_{12},Y),\qquad(96,P_{17},J_{96}).
\]
In each case the only possible common constituent of $L,J_1$ is $h$,
and $L$ misses $U$. In $M_1$ the only possible contribution at $h$
is from $B$. To see the last assertion for the last two triples,
once $76,77$ are excluded apply $\Hom(\bar P_j,-)$ for $j=6,15,14$
in degrees $0$ through $3$. Only $P_7,P_3,J_{32}$, respectively,
can contribute, each at one constituent with multiplicity $1$. Thus each
is absent in degrees $1,2$ by exactness and minimality.

Every map $L\to J_1$ lifts through $M_1$, hence factors on $h$
through copies of $B$, and dually for the reverse map. Since
$L,B$ have just this common constituent, with multiplicity $1$, the two
outer projections have exponents summing to $2$. The middle
composite $B\to J_1\to B$ belongs to $\operatorname{rad}\End(B)$ and hence has positive valuation at $h$.
Thus the trace pairing on these maps between $L,J_1$ has values
in $\pi\OO$. Perfection proves the omission in each case. Finally
on applying $\Hom(\bar P_{12},-)$ in degrees $0,1,2$ only $Y$
contributes, only at $112$. Exactness as above excludes $Y$ in degree $1$.
\paragraph{Comparing the two terms in degree $13$.}
Assume henceforth that $c=0$. All seven projectives corresponding to
$1,44,45,71,72,89,90$ omit $131$. Indeed each misses $32,76,96,112$
and meets $P_{20}$ at most on $131$, by the preceding omissions
and the bounds of Appendix~\ref{app:last}. For any one of them
and its dual, the calculation of $\delta$ there applies. All maps
to $J_{32}$ lift through $W+J_{91}$ since a possible $91$ also
belongs to the kernel on $91,131,172$. At $131$ the lengths of the projections into $P_7$ modulo those
into $W$ therefore sum to the multiplicity at $131$, counting twice for
$J_1$. But every map to $P_7$ lands in $L_{13}$ on inclusion in
$C_{12}$, since $76,112$ are absent. By the formula for $C_{13}$
only $W$ can contribute $131$, and the chosen map from $W$ to $P_7$ has
exponent $0$ there. Thus both lengths are $0$.
Use $I=P_3$, $G=P_7$, $Q=P_2$, $B=P_{18}$. The six fixed projective summands of $B_{13}$ mapping to
$V_{13}$ are $Q,B,Y,W,J_{91},J$. Let $T_0$ be the cokernel
of the restriction of the covering map to their sum.
For $L_{13}$ the four fixed columns in $C_{13}$ are $Q,B,Y,W$
by the formula for $C_{13}$ with $\delta=1$ in Appendix~\ref{app:last}.
The table gives the two constituents on which each map attains the minimum valuations. The maps to $P_1$ occur only for $L_{13}$.
\[
\begin{array}{c|cccc}
 &P_1&P_{11}&I&G\\\midrule
 Q&68,73&68,93&93,162&\\
 B&&78,93&93,162&\\
 Y&&&112,162&112,158\\
 W&&&&131,158
\end{array}
\]
For $Q,B,Y,W$ choose the same pairs into $I,G$ in
both presentations up to unit factors. In fact after fixing $Q,B\to I$ scale
the maps to $P_{11}$ attaining both minima to cancel at $93$, and then the
map to $P_1$ in the second presentation to cancel at $68$. For
$Y$ fix the map to $G$ attaining both minima at $112,158$ and scale that to $I$ to cancel
at $112$. If this changes the latter by a unit between the two
presentations, it multiplies the resulting submodule of maps
on $162$ by a unit, which has no effect. The map from $W$ to $G$
in the first presentation is completed by scaling at $131$.

For $S=Z,Z^\vee$, the only possible components of a map into $L_{13}$
are the one into $I$ supported on $162$ and the one into $G$ supported on $158$.
Remove the latter using $Y$. This is possible by the
kernel on $112,158$ in $G$ covered by $Y$.
Maps to $I$ supported on $162$ land in both kernels.
Let $\mathcal{U}_S=\Hom(S,I\cap162)$ and write
$\mathcal{R}_{16,S},\mathcal{R}_{29,S}$ for the submodules
of these maps attained through the respective fixed columns.

For $V_{13}$ one first removes the component into $J_{32}$
through $W+J_{91}$ and proceeds as above. Thus by projectivity
and Section~\ref{minp:sec},
$\mathcal{U}_S/\mathcal{R}_{16,S}\simeq\Hom(S,T_0)$.
The $Q,B$ contributions here vanish at $73,93$,
so the same values are available from the second
presentation. A contribution from $Y,W,J_{91},J$ requires
cancellation at $158$ into $G$ and at $172$ into $J_{32}$.
Multiplying the map from $Y$ to $I$ by a unit changes neither the set of
possible cancellations at $158$ nor the resulting submodule at
$162$, since this part of the relation is independent of $Q,B$.
For the second presentation there is no requirement
at $172$. Thus
$\mathcal{R}_{16,S}\subseteq\mathcal{R}_{29,S}$.
More precisely the latter is obtained by allowing any map
$S\to W$ in the cancellation at $158$, and dropping
$J_{91},J$.

\par
Choose the additional columns of $B_{13}$ supported on $162$ by subtracting the other components through $W+J_{91}$ and $Y$. They also generate all the
maps needed from $Z,Z^\vee$ in $L_{13}$ modulo the
four fixed columns, by this inclusion. These are the only
remaining possible simple summands of the head, hence the same columns
with the four fixed ones present $L_{13}$. This proves
the two individual inequalities by passage to the head.

For precision, let $\mathcal{T}_S=\Hom(S,\hd T_0)$.
It is the quotient of $\mathcal{U}_S$ by $\mathcal{R}_{16,S}$ and by
composites through the additional columns with a radical map from $S$
to their source. Indeed these columns give the cover of $T_0$.
Likewise $\Hom(S,\hd L_{13})$ is the quotient by $\mathcal{R}_{29,S}$
and the same composites. Indeed the radical
of the presenting module maps onto the radical of $L_{13}$.
Thus every map from $S$ into the latter radical lifts to a map
into the former by projectivity, even if the presentation is
not minimal. The sources of the four fixed columns are
different from $S$.

Consequently when $m>0$ and $S=X$, the difference $m-n$
is exactly the rank of the following map.
\[
        \Hom(S,W)\ \longrightarrow\ \mathcal{T}_S .
\]
Compose with $W\to G$, lift the resulting map on $158$ through $Y\to G$
and compose with $Y\to I$ at $162$.
The result is well defined modulo $\mathcal{R}_{16,S}$, since a
change with entry $0$ at $158$ already gives a relation through $Y$ in
the first presentation. Equivalently, up to sign, compose with
$W\to G$, take the image in $C$ by the projection at $158$,
and project to $\hd T_0$.

\paragraph{The bound at $172$.}
The indicated map is zero whenever the $172$ projection
of $S\to W$ can be cancelled by the two columns on
$J_{91},J$. In particular this holds when it is in
$\pr_{172}\Hom(S,J)$. In that case $S$ misses $96$,
so no other coordinate is introduced in $J_{32}$.

\par
At $172$ take the valuations of the forms to be $0$ on $W,J$ and $1$ on
$J_{32}$. Both maps into $J_{32}$ have exponent $0$.
Since $S$ misses $32,91,96,131$, both projections land in the
lattice of maps to $J_{32}$ supported on $172$, which is the
whole space of maps to $J_{32}$. By the determinant formula in
the calculation preceding (8) in Appendix~\ref{app:last}, the determinant
valuations for the two sources $S,S^\vee$ sum to
$2Z_{172}-w_J(172)$ for $J$ and $Z_{172}$ for $J_{32}$.
For the two sources the lengths of
$\Hom(S,J_{32})$ modulo the image of $\Hom(S,J)$ under composition
with $J\to J_{32}$ therefore sum to $Z_{172}-w_J(172)$.
Since the target $\mathcal{T}_S$ is killed by $\pi$, the length for
$S=X$ bounds the rank above. In particular $Z_{172}>0$ if $m>n$.

In that case some map $S\to W$ has nonzero image in $C$.
Its $158$ projection does not belong to
$\pi L$, where $L=\pr_{158}\Hom(S,H_5)$. This projection lies
in $L$ since $W\to H_5$ attains the minimum exponent $0$. By
the calculation preceding (8) in Appendix~\ref{app:last}, the projection
$B_{19}^*$ is $\pi L$ and is attained by maps supported only at $158$. Hence the determinant valuations of $L$ and
its analogue for $S^\vee$ sum to $0$, since the form at $158$ on
$P_{19}$ has valuation $0$. The form on $H_5$ has valuation $1$,
so the quotient of $L$ by the maps supported on $158$ has length
$S_{158}$. By the projection argument under \emph{Excluding $112$
from $T,t$} in Appendix~\ref{app:last}, the latter maps contain
$\pi L$ since $H_5$ has multiplicity $1$ at $158$ and $S\not\simeq H_5$.
They therefore give exactly $\pi L$.
Thus by the perfect trace pairing the projection of $\Hom(H_5,S)$ is
$\pi L^\sharp$, with $\sharp$ denoting the ordinary dual lattice.
Some map $H_5\to S$ therefore gives a composite to $W$ of
valuation $1$ at $158$. This is the minimum valuation, so the composite attains the minimum also
at $194$, proving $Z_{194}>0$.

\paragraph{The bounds on $\Ext^1$ at $W$.}
The map from $\Hom(S,W)$ to $\mathcal{T}_S$ kills all
compositions of two radical maps between projectives.
Indeed if the intermediate projective $S'$ is one of the seven,
then $S'$ misses $131$. Thus the composite $S'\to W\to G$ has
only the constituent $158$ and gives a map to $\hd T_0$ by the same quotient.
Precomposition by a radical map to $S'$ kills it.
The known intermediate projectives at $158$ are
\[
                G,\ H_5,\ W,\ Y,\ X_3=[3,18,31,76,158,173].
\]
At $158$ take the valuations of the forms on the lines to be $0$
on $W,Y,X_3$ and $1$ on $G,H_5$.
The projections into $W$ from all these projectives
have exponent at least $1$, using $\operatorname{rad}\End(W)$
in the case of $W$. This follows from the pairs with
$G,H_5$ and single common constituents with $Y,X_3$.
The projections of maps from $S$ into each intermediate
are contained in the projection into $H_5$.
For $G$ this is the inclusion in the proof of (8) of
Appendix~\ref{app:last}. For $Y,W,X_3$ use maps attaining both minimum valuations
to $H_5$ on $158,183$, $158,194$ and $158,173$, respectively.
Each has exponent $0$ at $158$.
Thus every such composite gives zero already in $C$.

\par
Since the target is killed by $\pi$ and all radical maps between
the reduced projectives lift to radical maps, the rank is at most
the multiplicity of $s(S)$ in $\operatorname{rad}\bar W/\operatorname{rad}^2\bar W$. This is
$\dim\Ext^1(s(W),s(S))$.

For $\Ext^1(s(X),s(W))$ assume $m>0$. Then $W$ is absent in $B_5$ when $c=0$. Indeed apply
$\Hom(\bar P_{20},-)$ over $k$ in degrees $4,5,6$. Of the constituents
$22,31,32,76,131$ only $131$ can contribute, and only through $W$,
by the support table for $16$ in Appendix~\ref{app:last} and the
omissions at $131$ above. To exclude $J_{32}$ in these degrees apply
$\Hom(\bar P_{14},-)$, since no other summand meeting $P_{14}$ occurs in
degrees $3$ through $7$. The line for $W$ is annihilated by
$\operatorname{rad}\End(\bar W)$, so exactness excludes $W$ in degree $5$. By
duality $W$ is absent in $B_{14}$. Also $T_0$ has only
composition factors among the heads of the seven remaining projectives,
since it is a quotient of $C$ by Section~\ref{minp:sec}.
The kernel of $X^m\to T_0$ is a quotient of $V_{14}$ and hence of
$B_{14}$, so it has no quotient isomorphic to $s(W)$. Thus
$\Ext^1_{\mathcal{A}}(T_0,s(W))=0$. The kernel of a surjection
$T_0\to s(X)$ has no composition factor isomorphic to $s(W)$.
The long exact sequence gives $\Ext^1_{\mathcal{A}}(s(X),s(W))=0$.
An extension of modules over $\mathcal{A}/\pi\mathcal{A}$ which
splits over $\mathcal{A}$ splits over $\mathcal{A}/\pi\mathcal{A}$,
giving $\Ext^1(s(X),s(W))=0$ as asserted.
\hfill$\square$

The \hyperref[app:same]{table of multiplicities in the resolution}
concerns only the two projectives over $89,90$.
The remaining multiplicities are determined in Proposition~\ref{minp:positive} and Lemma~\ref{lem:am}, using Appendices~\ref{app:short}--\ref{app:positive}. For the simple modules see Appendices~\ref{app:mfirst}--\ref{app:mcheck}.
\par\endgroup

\clearpage\section{\texorpdfstring{The character of $R$ when $m>0$}{The character of R when m is positive}}\label{app:short}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\let\pr\relax\newcommand{\pr}{\operatorname{pr}}
\let\rk\relax\newcommand{\rk}{\operatorname{rank}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\radm\relax\newcommand{\radm}{\operatorname{rad}}
\let\D\relax\newcommand{\D}{\mathbb{D}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\newtheorem*{Appshortresult}{Result}
\let\len\relax\newcommand{\len}{\operatorname{length}}
\let\st\relax\newcommand{\st}{\underline{\Hom}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
Let $B_i$ be the terms of a minimal complete resolution of the
lattice $[2,14]$ for the Monster over $\OO=W(\overline{\mathbb{F}}_{11})$,
with $\pi=11$. Write $m,a$
for the total multiplicities of the pair over $89,90$ in
$B_{13},B_2$, respectively. Let $R$ be the projective over
$44,45$ occurring in $B_4$, and let $h$ be its constituent in $\{44,45\}$.
\begin{Appshortresult}
Suppose that $m>0$. Then $R=[h,73,93,119,162,168,175]$ and
$R^\vee=[89-h,73,93,119,162,168,175]$.
\end{Appshortresult}

\paragraph{The cases.}
Suppose $m>0$. The case $a=0$ is excluded in
Section~\ref{minp:sec}, under \emph{The multiplicities of
$H_1$ in $B_4$ and $B_{14}$}. Indeed the two multiplicities
in degrees $5,14$ are equal by duality, whereas the first
is zero and the second is positive. Thus $a=1$ by the count
in block $2$ in Appendix~\ref{app:same}.

Proposition~\ref{minp:positive}(ii) now gives the asserted
character, with $h=\rho$ in the notation there. For the two
parts of the argument see \emph{Proof that $C_R=0$} and
\emph{The character of $R$} in Section~\ref{minp:sec}.
\hfill$\square$
\par\endgroup

\clearpage\section{\texorpdfstring{The multiplicity of $\chi_{162}$ in $J_1$ and the simple quotients of $V_3$}{The multiplicity of character 162 in J1 and the simple quotients of V3}}\label{app:count}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\pr\relax\newcommand\pr{\operatorname{pr}}\let\im\relax\newcommand\im{\operatorname{im}}\let\End\relax\newcommand\End{\operatorname{End}}
\newtheorem*{Appcounttheorem}{Theorem}
\let\Ext\relax\newcommand\Ext{\operatorname{Ext}}\let\rad\relax\newcommand\rad{\operatorname{rad}}
\let\hd\relax\newcommand\hd{\operatorname{hd}}
Let $G$ be the Monster, $k=\overline{\mathbb{F}}_{11}$, $\OO=W(k)$
and $\pi=11$. In the principal
block consider the minimal complete resolution with syzygies
$V_i=\Omega^i D_{16}^+$ with $D_{16}^+=[2,14]$, covers $B_i=P(V_i)$ and differentials $d_i$.
Write $s(P)$ for the simple head of an indecomposable projective $P$
and $N_P=[N:s(P)]$ for a module $N$ of finite length. Let $a,m$
be the total multiplicities of the pair over $89,90$ in $B_2,B_{13}$,
respectively. For $m>0$ write $X$ for the
\hyperref[app:same]{projective occurring in $B_{13}$} and let
$x$ be its constituent in $\{89,90\}$. Set
\[
 \begin{gathered}
 I=P_3,\qquad H=H_5=[158,173,183,194],\qquad D=[162,168,175,189],\\
 A=[174,181,183,189],\qquad Y=[112,158,162,183,189],\\
 K=Y\cap(158+162+183+189),\quad P=\im(H+D+A\to K),\quad C=K/P
 \end{gathered}
\]
as in Section~\ref{minp:sec},
where each component of the map defining $P$ attains the minimum valuations on both common constituents.
Let $T_0$ be the quotient of $V_{13}$ by the images of the fixed
columns from $P_2,P_{18},Y,W,J_{91},J_{96}$ in that subsection.
The seven remaining projectives correspond to the constituents
$1,44,45,71,72,89,90$. Consider their simple heads.
The full subcategory of finite dimensional
$kG$-modules all of whose composition factors are among these
seven simple modules is a module category over a quotient of the block
algebra. It has projective covers.
For $m>0$ let $z=X_{162}$, $S=s(X)$ and $d=\dim\Ext^1_{kG}(S,k)$.
Denote by $M$ the projective cover of $S$ in this subcategory,
that is, the largest quotient of $\bar X$ with these composition factors.
\begin{Appcounttheorem}
Let $a,m$ be the multiplicities defined above. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The parameters satisfy
\[
                 \boxed{(a,m)\in\{(0,0),(1,0),(1,2)\}.}
\]
\item If $m>0$, then there exists an integer $\ell\ge0$ such that
\[
 \boxed{\begin{gathered}
 \hd C=S^z,\qquad \rad C=k^\ell,\qquad md\le\ell\le zd,\qquad
                   (J_1)_{162}=2\ell,\\
 T_0=M^m,\qquad \hd M=S,\qquad \rad M=k^d,\qquad
        \dim\Ext^1_{kG}(M,s(H))=z .
 \end{gathered}}
\]
Moreover, $\dim\Ext^1_{kG}(s(Y),S)=z$.
\end{enumerate}
\end{Appcounttheorem}
\par
\paragraph{Summands of the resolution.}
If $m=0$, the bound from $137$ in block $2$ in Appendix~\ref{app:last}
gives $a\le1$. Indeed after taking the projective summand on $134,137$ only one
$137$ remains for both positions $3,17$ together. Assume $m>0$.
By the \hyperref[app:cyclicp]{multiplicity formulae}, $m=1$ if
$a=0$. This case was already excluded in the proof in
Appendix~\ref{app:short}. Thus $a=1$.
Using the table in Appendix~\ref{app:same}, the equalities $v=\sigma=0$ in Proposition~\ref{minp:positive}, the character of $T$ in Appendix~\ref{app:last} and the
\hyperref[app:short]{character of $R$ for $m>0$} gives
precisely the summands in $(*)$ of
Appendix~\ref{app:positive} among the seven remaining
projectives, with $u=1+a-m\ge0$. In that table $r$ and $x$
denote $R^\vee$ and $X^\vee$, respectively.
Here $T=[t,93,162,168,175]$ and $R=[h,73,93,119,162,168,175]$
with $t\in\{71,72\}$ and $h\in\{44,45\}$.
Only $X$ contributes $x$ in these terms, once per copy.
Since $C_L+C_{L^\vee}=L_{162}-L_{93}$ for $L=T,R,X$ by
Section~\ref{minp:sec}, $C$ can have factors only $k,S,s(X^\vee)$.
In fact
\[
                           C_{X^\vee}=0,\qquad C_X=z\ge m .
\]
The vanishing is proved under \emph{The equalities $v=\sigma=0$}
in Section~\ref{minp:sec}, and $X$ misses $93$.
Since $T_0$ is a quotient of $C$ with head $S^m$, $z\ge m$.
By the argument under \emph{A split projection and the projective cover of $s(X)$} in Section~\ref{minp:sec}, the presentation on $X^m$ exhibits $T_0$ as the largest quotient of $\bar X^m$ supported on the seven heads. Thus $T_0=M^m$.
\paragraph{The multiplicity at $162$ in $J_1$.}
To compute $2C_{J_1}$ first exclude
$93$ from $J_1$. Use $U,M_i,s_j,q$ and the omissions proved
under \emph{The projective cover of the trivial module} in
Appendix~\ref{app:same}. It suffices to use $M_1,M_2$ in addition to
$M_0=J_1+P_{13}$.

There is one $P_1$ in $M_1$ and none in $M_2$. Indeed the stable
homomorphisms from $\bar U$ to $\bar U$ induce a space of dimension $1$
on composition with $\bar U\to k+s_{13}$, since the radical of
the endomorphism ring acts by zero on the two distinct simple
summands of the head. In the notation of Appendix~\ref{app:same}, the support of $\bar U$ is $\{-1,0\}$
by the projective cover of the trivial $M_{12}$-module, whose
two trivial factors are
its head and socle. Hence the exact sequence for the head gives
a one-dimensional space of stable homomorphisms from $\Omega\bar U$ to
$\rad\bar U$, and zero from $\Omega^2\bar U$. The socle has
support $\{-1,0\}$, and the middle factors are $s_1,s_{10}$,
the latter of empty support. This proves the assertion.

Apply $\Hom(\bar P_{10},-)$ to the reduced resolution. Only
$P_{13}$ in degrees $0,-1$ and possible copies of $P_{11}$
contribute. The latter give a single line each, so are confined
to degrees $1,-2$ by exactness. The map out of degree $0$ has
rank $1$, since its image consists of the maps to $\bar U$,
and the term has dimension $2$. Hence $M_1$ contains $P_{11}$
once. Choose its map to $P_{13}$ attaining both minima at $62,68$ with zero
component to $J_1$. This lands in $\Omega U$ and a lift to $M_1$
is a section, since only $P_{11}$ contributes $62$ there and
an element of $\rad\End(P_{11})$ cannot give the minimum at $62$.

In fact $J_1$ misses $68$. At $34$ the determinant
equations used in Appendix~\ref{app:same} give
$\alpha_{34}(q)+\alpha_{34}(P_1)=D_{14}=1$. Since $q-J_1$
misses $34$ and the pair $P_1,P_{13}$ has quotient of length $1$
there, the parities for $J_1,P_{13}$ coincide. Thus the $34$
projection splits off from $\Hom(P_{13},J_1)$, leaving only $68$.
At $68$ normalise the forms on $P_{13},P_2$ to valuation $0$,
possible since they have only this common constituent. Write $L_j$ for
the projection of $\Hom(P_j,J_1)$ at $68$ and $\beta$ for the
multiplicity form on $J_1$. By the projection formula of
Appendix~\ref{app:period}, $\pi^{-2}\beta$ is unimodular on
$L_{13}$ and $\beta(L_2,L_2)\subseteq\pi\OO$.

Every map $P_{13}\to J_1$ supported on $68$ lifts through $M_1$.
The only possible contributions at $68$ are from $P_1,P_{11},P_2$.
The component through $P_{11}$ is zero by choice. The lift to
$P_1$ must vanish on $34$, since $P_1$ alone contributes there
and $\Omega U$ has one copy of $34$. Hence it contributes only
to $\pi L_{13}$, by the congruence at $34,68$. The maps
through $P_2$ contribute to $\pi L_2$, which lies in $L_{13}$
by composition. Nakayama's lemma now gives $L_{13}=\pi L_2$.
Then $\beta(L_{13},L_{13})\subseteq\pi^3\OO$, impossible in
positive rank.

No $P_2$ occurs in $M_1$. Indeed a component $P_2\to P_{13}$ can
be removed through the chosen $P_{11}$, since the maps attaining both minima
on $68,93$ and $62,68$ give the minimum on the single common constituent
$68$ of $P_2,P_{13}$. In the exact complex obtained by applying
$\Hom(\bar P_{13},-)$ the corresponding line would then consist of
cycles, as $J_1$ misses $68$.
In degree $2$ only $P_2$ can contribute and $\rad\End(\bar P_2)$
cannot hit that line. Similarly $J_1$ misses $78$ by the argument
with the two outer projections in Appendix~\ref{app:same}, taking
$L=P_{16}$ and $B=P_{18}$. Indeed $P_{11}$ has zero component to
$J_1$, and $R,R^\vee$ miss $78$. Now in the complex obtained by applying
$\Hom(\bar P_{16},-)$ the line for a copy of $P_{18}$ in degree $1$ maps to zero, since
$M_0$ misses $78$. It cannot be hit from degree $2$, where only
$P_{18}$ can contribute. Thus $M_1$ omits $P_{18}$.

Next exclude $R$ from $M_1$. The functor $\mathcal{T}$ of
Appendix~\ref{app:last} applied to $D_{16}^+=[2,14]$ gives
an $11$-permutation lattice. Indeed $D_{16}^+$ is a direct summand of
$\OO[G/Q]$ for a subgroup $Q$ of order $11$. The lattice for $\chi_2$ restricts to $Q$ as a
direct sum of copies of $\OO$ and $\OO Q$ by Appendix~\ref{app:last}.
Thus by the tensor identity the tensor product before projection is
a summand of a direct sum of copies of $\OO[G/Q]$ and $\OO G$. The principal block projection has constituents
$1,2,3,4,6,9,10,14,18,21,34$,
each once, by ordinary scalar products. Thus $U$ occurs. Indeed
the occurrence of $1$ gives a trivial quotient by scaling an
ordinary projection to have image $\OO$. The projective $J_1$
cannot occur. Its character would have to be $[1,34]$ by the
calculation with $q$ in Appendix~\ref{app:same}, but this has degree
$8$ modulo $11$. Among indecomposable summands of the permutation module on cosets of
the subgroup, only $U$ admits a trivial quotient by augmentation. Thus
$\Omega\bar U$ occurs in $\mathcal{T}\bar V_1$ up to projectives.

Let $L_R$ be the lattice with character $[174]$ obtained by
applying $\mathcal{T}$ to a lift of $s(R)$. In the proof under
\emph{The pair on $44,45$} in Appendix~\ref{app:last}, the
occurrence of $R$ in $B_4$ forces precomposition with a map
$A\to P_{24}$ attaining both minima at $174,183$ to be zero modulo $\pi$ on
$\Hom(P_{24},L_R)$. Thus a map attaining the minima in the reverse direction induces a
nonzero map modulo $\pi$ on $\Hom(A,L_R)$, since the composite
has valuation $1$ at $174$ and both lattices have rank $1$. But
$B_1=I+D+A$ has only $A$ on $174$, and $P_{24}\to A$ lands in
$V_2$ since $V_1$ misses $174,183$. Thus $\Hom(\bar V_1,\bar L_R)=0$,
which excludes $R$ by tensor adjunction.

At $93$ only $T,T^\vee,R^\vee$ in $M_1$ can now have nonzero
components into $J_1$, by the choice of the map on $P_{11}$. In the normalisation of (5) in
Appendix~\ref{app:last} the exponents are
\[
\begin{array}{c|ccc}
 &T&T^\vee&R^\vee\\\midrule
 P_4&1&1&1\\
 P_{11}&1&2&2 .
\end{array}
\]
Indeed $R\to T$ and $P_2\to R$ have exponent $0$ by the proof of (7) there.
Thus $R^\vee\to P_2$ has exponent $0$ by adjunction. The same holds
for $R^\vee\to P_{11}$, since in the resolution of $D_{91}^+$ all such maps lift through the
map $P_2\to P_{11}$ on $68,93$, of exponent $0$ at $93$. The opposite
exponent is $2$ since $\Hom(R^\vee,P_{11})$ is supported only on
$93$. Here the valuations of the forms on $P_4,P_{11}$ are $0$ and $1$,
respectively, and the calculation uses dual bases on the conjugate pairs.

Write $L,L'$ for the projections of $\Hom(P_4,J_1)$ and
$\Hom(P_{11},J_1)$ at $93$. Both spaces of maps are supported
only there. For the multiplicity form $\beta$ at $93$,
$\pi^{-2}\beta$ on $L$ and $\pi^{-3}\beta$ on $L'$ are unimodular
by the pairing given by trace divided by $|G|$. All these maps lift through $M_1$. For each
summand $S'$ in the table occurring in $M_1$ let $v_{S'}$ be the
vector at $93$ of its map to $J_1$, taking copies separately.
Thus $L$ is generated by all $\pi v_{S'}$, and $L'$ by the
$\pi v_T$ and the $\pi^2v_{S'}$ for the other columns.

Each composite $T\to J_1\to (S')^\vee$ has positive valuation.
For $S'=T$ use the exponents from $P_2$ in (5), for $S'=T^\vee$
use $\rad\End(T)$, and for $S'=R^\vee$ compose further with $R\to T$
of exponent $0$. Hence $\beta(v_T,v_{S'})\in\pi\OO$ in every
case. Unimodularity on $L$ gives $\pi v_T\in\pi L$ for every
copy, whence $L'\subseteq\pi L$. This contradicts unimodularity
of $\pi^{-3}\beta$ on $L'$ in positive rank. Thus $J_1$ omits $93$.

Now apply the calculation at $162$ in the proof of (8) of
Appendix~\ref{app:last} to $J_1$. Indeed maps to $J_2$ have only
$162,181,189$, so lift through $I+D+A$. Maps to $I$ have only
$162$, so lift through $Y$ and give projections contained in those
to $D$. Thus the projection into $J_2$ at $162$ is attained by maps supported on $162$ and equals
$\pi\pr_{162}\Hom(J_1,D)$, by the same two lifts and trace pairing.
For the two dual sources the valuations of the determinants of
the projected lattices at $162$ sum to $(J_1)_{162}$ for $I$ and
to $2(J_1)_{162}$ for $J_2$. Thus the two lengths of the
first lattice modulo the second add to $(J_1)_{162}$, counting
$J_1$ twice.
Since $C\simeq (I\cap162)/(\pi\pr_{162}D)$ this gives
$2C_{J_1}=(J_1)_{162}$.
\paragraph{The restriction of the differential in degree $14$.}
The following construction requires only the $m$ copies of
$X$ in degrees $13,14$ as the sole sources of $x$, $z\ge1$, and
the choice of all $X$ columns of $d_{13}$ supported only at $158$.
Indeed the six fixed columns leave only entries at $162$ into $I$ and at $158$ into $P_7$. Subtracting through $Y$ removes the former, by the description of $C\to T_0$ in Section~\ref{minp:sec}.
Thus the whole multiplicity spaces at $x$ and $162$ in the
summand $X^m$ of $B_{13}$ lie in $V_{14}$ over the fraction field.
Take a hyperplane $U'$ in the multiplicity space at $162$,
allowing $U'=0$ if $z=1$. Let $X'$ be the inverse image in $X$
of the corresponding submodule under $\pr_{162}$. The argument
under \emph{Maps supported on a single constituent} in Section~1 of
Appendix~\ref{app:positive}, with $\xi=x$, gives a split inclusion
\[
 l:X^m\hookrightarrow B_{14},\qquad
 (d_{14}l)_x=\pi I_m,\qquad
 (d_{14}l)|_{(X')^m}\text{ supported on }x .
\]
It uses only the occurrences at $x$ and the choice of columns
just specified. In particular $l$ accounts for all $m$ copies
of $X$ and $d_{14}l$ is supported on $x,162$.

\paragraph{Action of the radical on $\Hom(X,C)$.}
Now $\Hom(B_{15},C)=0$ by $(*)$ of Appendix~\ref{app:positive}
and the composition factors of $C$. Moreover, $\pi C=0$,
$\Hom(D,C)=0$ and the length at $162$ for maps from $X$ to $D$
is $z$ by the calculation preceding (8) of Appendix~\ref{app:last}.
Thus the argument following the construction of $l$ in Section~1
of Appendix~\ref{app:positive} applies and gives
\[
                  \Hom(X,C)\rad\End(X)=0 .
\]

It remains to exclude a trivial quotient of $C$. The module
$\bar U$ for $U=[1,21,34]$ has a trivial quotient and no factor
$s(Y)$. Its first syzygy has no quotient $s(Y)$ by the calculation
with $\Hom(\bar P_{12},-)$ in Appendix~\ref{app:same}. Thus
\[
   \Ext^1_{kG}(k,s(Y))\hookrightarrow\Ext^1_{kG}(\bar U,s(Y))=0 .
\]
Duality gives $\Ext^1_{kG}(s(Y),k)=0$. For $Q=J_1,X$
\[
 \dim\Ext^1_{kG}(s(Y),s(Q))=\dim\Hom(C,s(Q)).
\]
Indeed every map $Q\to Y$ lands in $K$ and $\bar K$ is contained
in $\rad\bar Y$ since $Y/K$ is nonzero and torsion-free. The map from
$\bar K$ to $C$ induces an isomorphism on the $s(Q)$ components
of the heads since $P$ has no such quotient. As in
Section~\ref{minp:sec}, all products of two radical maps
$Q\to P'\to Y$ induce zero in the head of $C$. If $P'$ misses
$112$, the second map lands in $K$. For $P'=P_{12}$ the first
map is zero, and through $P_7$ the product misses $162$. Through
$I$ the projection at $162$ lies in $\pi\pr_{162}\Hom(Q,D)$ by
the inclusion proved above and the exponent $1$ of $I\to Y$
there. For $P'=Y$ the diagonal entry at $162$ belongs to $\pi\OO$. These products
give all maps from $\bar Q$ to $\rad^2\bar Y$ on reduction by
lifting through the radical of a projective cover of $\rad\bar Y$.
Conversely $\rad\bar K\subseteq\rad^2\bar Y$. This proves the
equality using $\rad\bar Y/\rad^2\bar Y$. In particular
$C$ has no trivial quotient.
Thus its projective cover is a sum of copies of $\bar X$. Every
map from $\bar X$ to $\rad C$ lifts to the radical of this cover,
so is zero by the vanishing of $\Hom(X,C)\rad\End(X)$ and lifting
from $\rad\End(\bar X)$ to $\rad\End(X)$. Hence $\hd C=S^z$. The remaining factors
are trivial, and $\rad C$ is semisimple since $\Ext^1_{kG}(k,k)=0$.
Write $\rad C=k^\ell$.

The quotient $M$ of $C$ has head $S$ and semisimple radical with
only trivial factors. Since the subcategory is closed under
extensions, projectivity there implies $\Ext^1_{kG}(M,k)=0$,
so the exact sequence for the head of $M$
gives $\rad M=k^d$. In the same subcategory the quotient
$C\to M^m$ splits, and the projective cover of $C$ is $M^z$.
Consequently $md\le\ell\le zd$. The equality for $Q=X$ now gives
$\dim\Ext^1_{kG}(s(Y),S)=z$.

\paragraph{The ranks of the two connecting homomorphisms.}
Write $c_i=\dim \mathrm{H}^i\Hom(B_\bullet,C)$ and use the ranks $r_i$
defined in Appendix~\ref{app:cyclicp} by the sequence $0\to K\to Y\to\pr_{112}Y\to0$ and the quotient $K\to C$. The radical acts trivially on $\Hom(X,C)$, so the
differentials of the cochain complex between consecutive degrees
listed in $(*)$ of Appendix~\ref{app:positive} vanish. In degrees
$1,5,12$, $\Hom(B_i,C)=0$, using $B_5=B_{14}^\vee$ and
$C_{X^\vee}=0$ at $5$. It follows that
\[
          c_2=az,\quad c_3=(a+u)z,\quad c_4=uz,\quad
          c_{13}=c_{14}=mz,\quad c_{15}=0.
\]
In particular $c_4+c_{13}=(1+a)z$.
By the computation at $112$ in Section~\ref{minp:sec},
$\mathrm{H}^{13}\Hom(B_\bullet,\pr_{112}Y)$ has length $1$. Projection from
the $Y$ summand generates it, since $V_{14}$ misses $112$ and the
two maps from degree $12$ give boundaries divisible by $\pi$.
Thus the image under the composite defining $r_{14}$ is represented by
projection of $d_{14}$ onto $Y$ followed by $K\to C$.
This composite vanishes on the $m$ copies of $X$ chosen by $l$,
since $d_{14}l$ has zero projection at $158$ and the quotient
to $C$ can be computed there. The remaining summands admit no
nonzero map to $C$. Thus $r_{14}=0$.

Write $N=P_7\cap158$ and $F=\pi\pr_{158}H$, so $C=N/F$.
Projection to $Y$ followed by $K\to N$ maps $V_{14}$ into $F$
by the preceding vanishing on $B_{14}$. Since $F$ is a nonzero quotient
of $H$, it has simple head $s(H)$. This gives a map
$V_{14}\to s(H)$. Let $K'$ be the kernel of the six fixed columns.
The restriction to $K'$ is nonzero. Indeed the map from $H$ to
$K'$ given by maps to $Y,W$ attaining both minima and cancelling at $158$
has composite to $P_7$ through $Y$ of valuation $1$ at $158$.
It is therefore onto $F$. Moreover $\Hom(H,K')$ is generated by
this map over $\End(H)$. Only $Y,W$ contribute and the ratios
of the entries on $158,183,194$ to those of the chosen map are
congruent, so balance the diagonal at $173$. Since maps
from $H$ to the head lift, this gives $\dim\Hom(K',s(H))=1$.

Projection of $V_{14}$ onto $X^m$ has kernel $K'$ and image
$\ker(X^m\to T_0)$. Applying $\Hom(-,s(H))$ and using the
nonzero restriction just proved gives
\[
 \dim\Ext^1_{\OO G}(T_0,s(H))=[B_{14}:H]-1,
\]
since $\Hom(X,s(H))=0$. The middle term of every such extension is killed by $\pi$,
as multiplication by $\pi$ would induce a map $T_0\to s(H)$,
necessarily zero. Thus the dimension is the same over $kG$. By
duality and $(**)$ in Section~\ref{minp:sec} it equals
$c_4+c_{13}$. Since $T_0=M^m$, it follows that
\[
 m\dim\Ext^1_{kG}(M,s(H))=c_4+c_{13}=(1+a)z .
\]
It remains to exclude $a=m=1$.

\paragraph{A simple quotient of $\bar V_3$.}
Assume $a=m=1$. Take the projective cover
$\alpha:B_2\to V_2$ with columns on $T,X,Y$
and possibly $E,P_{30}$, where $E=[169,174,183,192,194]$.
Use the maps from $Y,E$ among the six columns under
\emph{The cokernel of the six columns} in Appendix~\ref{app:last}. These two
columns use only the components into $I,D,A$ attaining both minimum valuations and cancellation
at $162,189$, independently of $m$. Take the map from $Y$
as a column of $\alpha$ since only $Y$ contributes at $112$ and
the map attains the minimum there. For the map from $E$ use a lift to $B_2$, whether or not $E$ occurs in the cover. The quotient $\bar V_2\to S$
lifts to a surjection $f:\bar V_2\to M$ since $\rad M=k^d$ and
$\Ext^1_{kG}(\bar V_2,k)=0$ by the absence of $J_1$ in $B_3$.

Every map $\bar H\to\ker f$ factors through the reduced $E$ column.
Indeed its composite into $\bar V_2$ lifts to $V_2$ by projectivity.
Only $183$ in $A$ contributes, and maps attaining both minima on each step through
$E$ give the minimum there since the two quotients have length $1$
and the projection of $\Hom(H,A)$ has quotient of length $0$. Also the $E$ column
is killed by $f$ as $M$ has no $s(E)$ factor. Thus $\ker f$ has
no quotient $s(H)$, giving an injection
\[
 \Ext^1_{kG}(M,s(H))\ \hookrightarrow\
 \Ext^1_{kG}(\bar V_2,s(H)).
\]
The last dimension is $[B_3:H]=1+z-r_3$ by the multiplicities in the resolution at $16$
and minimality. This forces $2z\le 1+z-r_3$,
hence $z=1$ and $r_3=0$. The injection is now an isomorphism.

To obtain a contradiction, construct a simple quotient of $\bar V_3$ outside its image.
The $Y$ projection of $V_3$ lands in $K$ since $B_2,V_2$
each have just one copy of $112$. Its composite to $C$
is zero. Indeed the projection from $B_2$ onto $\pr_{112}Y$
is a cocycle whose boundary through $Y$ is represented
by $d_3$ followed by projection to $K$. The projected class
on $C$ is zero by $r_3=0$. Every cochain boundary from
degree $2$ on $C$ vanishes since the radical of $\End(X)$ acts
trivially on $\Hom(X,C)$. The assertion follows since $B_3\to V_3$
is onto.
\par
Thus projection to $Y$ takes $V_3$ into $P$.
Projection of $P$ onto $158$ gives a nonzero quotient of $H$,
since $D,A$ miss $158$. Taking its head gives
\[
                     V_3\longrightarrow P\longrightarrow s(H).
\]
The second map is nonzero on the image of $H\to Y$ attaining
both minima at $158,183$.

Consider the following relation from $H$ between the chosen
columns $Y,E$ of $V_2$.
Explicitly map $H$ into $Y$ on $158,183$ and
into $E$ on $183,194$, attaining both minimum valuations in each case.
Their composites to $V_2\subset I+D+A$ meet only at
$183$ in $A$, where they have equal exponents since the quotient has length $1$ for both
factors of each composite. Choose unit scalings for cancellation.
Lift $Y$ to $B_2$ by its inclusion and the fixed $E$
column to $B_2$ by any lift. The resulting map
$H\to B_2$ lands in $V_3$. Its projection to $Y$
still attains the minimum valuations on $158,183$ since $E$ misses $158$.
The map to $s(H)$ is nonzero on this relation since its component
in $Y$ differs from the chosen map by an automorphism of $H$.

On the other hand every class from $\Ext^1_{kG}(M,s(H))$
vanishes on this relation. Indeed lift $\bar B_2\to\bar V_2\to M$
to the middle term of an extension of $M$ by $s(H)$. Both chosen
columns are killed by $f$ since $M$ has neither $s(Y)$ nor $s(E)$
as a factor. Thus the composites of the lift with the maps from
$\bar Y,\bar E$ to $\bar B_2$ land in $s(H)$ and are zero, since
neither projective has this head.
The representative on $\bar V_3$ is independent of the lift
since $\Hom(B_2,s(H))=0$.
Thus the map just constructed does not lie in the image, contrary
to surjectivity. This excludes $a=m=1$. Hence $m=1+a$ when
$m>0$, so the formula for
$m\dim\Ext^1_{kG}(M,s(H))$ gives the required dimension $z$.
\hfill$\square$
\par\endgroup

\clearpage\section{\texorpdfstring{The positive multiplicities in degree $13$}{The positive multiplicities in degree 13}}\label{app:positive}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\im\relax\newcommand{\im}{\operatorname{im}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\newtheorem*{Apppositivetheorem}{Claim}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\pr\relax\newcommand\pr{\operatorname{pr}}
\let\Ext\relax\newcommand\Ext{\operatorname{Ext}}
\let\hd\relax\newcommand\hd{\operatorname{hd}}
\let\cE\relax\newcommand\cE{\mathcal{E}}
\let\five\relax\newcommand\five{Appendix~\ref{app:last}}
Let $k=\overline{\mathbb{F}}_{11}$, $\OO=W(k)$, $\pi=11$
and let $\Lambda$ be the principal block of the Monster over
$\OO$. Write $B_i\to V_i$ for the projective covers in the
minimal resolution of $V_0=D_{16}^+$ of ordinary character $[2,14]$,
with $V_i=\Omega^iV_0$ and differentials $d_i:B_i\to B_{i-1}$.
Use the numbering
and (1)--(8) of Appendix~\ref{app:last}, including the first
$38$ projective characters and the pair over $71,72$.
An index $1\le i\le32$ in a sum of projectives denotes
$P_i$. For an indecomposable projective $F$ write $s(F)=\hd F$
and $h_F(U)=\dim_k\Hom_\Lambda(U,s(F))$. Omit the
subscript $\Lambda$ on $\Hom$. For an ordinary constituent
write $\pr$ with its index for projection onto its isotypic
component over the fraction field of $\OO$. In an expression
such as $Y\cap(158+162)$ intersect the lattice with the sum
of the corresponding isotypic components. Use the following notation.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{c|rrrrrrrrrrrrrr}
 & Q&B&I&A&D&E&Y&W&H&O&G&J&N&J'\\\hline
 &2&18&3&21&23&24&25&26&31&9&J_{73}&J_{119}&J_{91}&J_{96}
\end{array}
\]
The projectives beyond the first $38$ are $J_1,R,r,T,t,X,x$.
Here $J_1$ covers the trivial module, $r=R^\vee$, $t=T^\vee$
and $x=X^\vee$. Write $\rho,\tau,\xi$ for the indices
of $R,T,X$ in the pairs $44,45$, $71,72$, $89,90$.
Let $a,m$ be the total multiplicities of the pair over $89,90$
in $B_2,B_{13}$, respectively.

\paragraph{The terms of the resolution.}
Suppose that $m>0$, $0\le a\le1$ and $u=1+a-m\ge0$.
The argument uses the following terms and quotient.
Assume that $T=[\tau,93,162,168,175]$,
$R=[\rho,73,93,119,162,168,175]$, and that the summands among the
seven projectives outside the first $38$ are
\[
\begin{array}{c|cccccc}
i&2&3&4&13&14&15\\\hline
B_i&T+aX&T+(a+u)X&R+uX&mX&r+mX&r+u x.
\end{array} \tag{*}
\]
The part of $B_{13}$ on the first $38$ projectives is
$P'=Q+B+Y+W+N+J'$. Take the restriction
$p':P'\to V_{13}$ of the covering map as in
Section~\ref{minp:sec}, under \emph{The quotient $C$ of $Y^0$
and the surjection onto $T_0$}. At $162$ its components are
those from $Q,B,Y$ to $I$ and at $158$ those from $Y,W$ to $7$.
Each such map attains the minimum valuations on both common
constituents as in \five{}, following (4).
Consider the quotient
\[
 C=\frac{7\cap158}{\pi\pr_{158}H}
   \simeq\frac{I\cap162}{\pi\pr_{162}D}
 \twoheadrightarrow T_0=V_{13}/p'P'=M^m.
\]
Here $M$ is the projective cover of $s(X)$ in the full subcategory
of $k\otimes_{\OO}\Lambda$-modules whose composition factors are
among the seven remaining heads. Write $z=X_{162}$. The map onto $T_0$ is induced by
$7\cap158\subset V_{13}$. Subtracting the $Y$ column gives
the description on $I\cap162$.

\begin{Apppositivetheorem}
Suppose that $m>0$, that the multiplicities in the resolution
are given by $(*)$ and that $T_0\simeq M^m$. Suppose also that
$\pi C=0$, $[C:s(X)]=X_{162}\ge m$ and every other composition
factor of $C$ is trivial. Then neither $(a,m)=(0,1)$ nor
$(a,m)=(1,2)$ occurs.
\end{Apppositivetheorem}

For the application in Lemma~\ref{lem:am}, the case $a=0$ has
already been excluded by the argument in
Section~\ref{minp:sec}. If $a=1$, Proposition~\ref{minp:positive}
gives the character of $R$, the vanishing $v=\sigma=0$
and $T_0=M^m$. This gives $(*)$ by the table in
Appendix~\ref{app:same}. The two descriptions of $C$ in
Section~\ref{minp:sec} give $\pi C=0$. The composition
multiplicities required in the claim are proved there under
\emph{Multiplicities in the head when $m>0$}.

Under the same conditions the bound (1) below also holds for
$a=m=1$, when $u=1$. From Section~2 onwards consider the
two cases of the claim, both with $u=0$. In the earlier use
of Sections~2--4 in Section~\ref{minp:sec}, the calculations
of maps from the first $38$ projectives and $T$ are independent
of $u$ and the character of $R$, as explained at the end of
Section~4.

\par
\subsection*{1.\quad A lower bound from the constituent at $158$}
Use the resolution at $91^-$ in (2) of \five{} and that at $53^-$
in Appendix~\ref{app:period} under \emph{The resolution of $X'_0$}.
The maps from $Y$ to $7,I$ attaining both minimum valuations send
$Y'=Y\cap(158+162+183+189)$ onto $7\cap158,I\cap162$,
respectively. The kernels are the images of $D+A,H+A$,
respectively. For the valuations of the forms in \five{} at $162$ take $1$ on $I,D$ and $0$
on $Q,B,Y$, and at $158$ take $1$ on $7,H$ and $0$
on $19,Y,W$. The composites $D\to Y\to I$ and $H\to Y\to7$
then have valuation $1$ on $162$ and $158$, respectively,
and vanish elsewhere. Thus the quotient of $Y'$ by the sum
of the kernels gives both descriptions of $C$.

\paragraph{Maps supported on a single constituent.}
Since $7\cap158$ maps onto $T_0$, lift a projective cover of
$T_0$ with source $X^m$ through $7\cap158$ for the remaining columns
of $d_{13}$. Thus $V_{14}$ contains the entire components
of $X^m$ at $\xi,162$ over the fraction field. Take any hyperplane
in the multiplicity space of $X$ at $162$, allowing the zero
space for $z=1$. Let $X'$ be the inverse image in $X$ of the
corresponding submodule under $\pr_{162}$.
Every map $V_{14}\to X'$ composed with $X'\to X$ extends over
$B_{13}$ by relative injectivity. Each entry on $X^m$ is a nonunit
of $\End(X)$ since its image at $162$ lies in the proper submodule.
Projection onto the constituent $\xi$ of multiplicity $1$,
followed by reduction, is a surjective homomorphism $\End(X)\to k$.
By locality the entries at $\xi$ are divisible by $\pi$.

It follows that the rational maps $X'\to V_{14}$ supported on
$\xi$ with columns $\pi e_j$ pair integrally with the reverse
maps under trace divided by the group order. Indeed the product
on $\xi$ is divisible by $\pi^2$, and the $11$-part of the order
of the Monster is $121$.

For lattices $U,V$ the dual of $\Hom(V,U)$ under this pairing
consists of the maps $U\to V$ factoring through projectives. To see this,
write $\mathbb{M}$ for the Monster. The quotient of $\Hom_{\OO}(V,U)$
by $\Hom(V,U)$ is torsion-free, so every integral functional on $\Hom(V,U)$ extends
to $\Hom_{\OO}(V,U)$ and is given by pairing with an $\OO$-linear
$f:U\to V$ under ordinary trace. Under the normalised pairing
the same functional is given by $\sum_{g\in\mathbb{M}}gfg^{-1}$.
These sums factor through $\OO\mathbb{M}\otimes_{\OO}U$ by
$u\mapsto\sum_g g\otimes g^{-1}u$ and $g\otimes v\mapsto gf(v)$.
Conversely any factorisation through a finite direct sum of copies of $\OO\mathbb{M}$ gives
such a sum by taking the component at $1$ of the first map and
restricting the second to that copy. Projection onto the principal
block gives a projective $\Lambda$-lattice. The pairing is
nondegenerate over the fraction field by semisimplicity.

Thus the maps with columns $\pi e_j$ are integral and factor
through projectives. Extend the first maps over $X$ by relative
injectivity, since $X/X'$ is torsion-free, and lift the second to
$B_{14}$. Together these give
\[
 l:X^m\hookrightarrow B_{14},\qquad
 (d_{14}l)_\xi=\pi\,1_m,\qquad
 (d_{14}l)|_{(X')^m}\text{ supported on }\xi .
\]
Only the $m$ copies of $X$ contribute at $\xi$ in either term.
By minimality $(d_{14})_\xi$ is divisible by $\pi$. Thus $l_\xi$
is invertible over $\OO$, and the component of $l$ on $X^m$ is
invertible modulo the radical. Hence $l$ is a split inclusion
and accounts for all $m$ copies of $X$.

\paragraph{Action of the radical on $\Hom(X,C)$.}
The map $d_{14}l$ is supported on $\xi,162$, since $X'$ has
full rational components elsewhere. Every map $X^m\to C$
extends along $l$. Every map $B_{14}\to C$ kills $d_{15}$,
since $\Hom(B_{15},C)=0$ by $(*)$ and the composition factors of $C$. Only the vanishing of
these composites is needed for the following argument.
Let $f$ be an endomorphism of $X$ which is zero at $\xi$ and
singular at $162$. Choose the hyperplane to contain its image
there. Then $d_{14}l f^{\oplus m}=0$, so $l f^{\oplus m}$ lifts
through $d_{15}$. Applying the extensions to $B_{14}$ shows that
$\Hom(X,C)f=0$.
For an element of $\rad\End(X)$ subtract its scalar at $\xi$ times
the identity. The scalar is divisible by $\pi$, so this does
not change the action on $\Hom(X,C)$. On the lattice
$A_D=\pr_{162}\Hom(X,D)$ its action modulo $\pi$ is nilpotent,
since the radical of $\End(X)/\pi\End(X)$ is nilpotent.
The maps supported only at $162$ give $\pi A_D$. Indeed they
contain $\pi A_D$ by the projection argument for a constituent
of multiplicity $1$ in $D$ under \emph{Excluding $112$ from $T,t$} in \five{},
and the quotient has length $z=\operatorname{rank}_{\OO} A_D$ by the calculation
preceding (8) of \five{}. By the trace pairing
$\pr_{162}\Hom(D,X)=\pi A_D^\sharp$, where $\sharp$ denotes
duality for the ordinary pairing between the multiplicity space
and its dual. Products
through $D$ therefore give all matrices divisible by $\pi$ on
$A_D$. They vanish at $\xi$ and act trivially on $\Hom(X,C)$
since $\Hom(D,C)=0$. Start a basis of $A_D$ with a lift of a
nonzero kernel vector modulo $\pi$. Its image is divisible by
$\pi$. Subtracting a suitable such matrix makes this image zero,
so the endomorphism is singular at $162$. Thus the whole radical
acts trivially on $\Hom(X,C)$, and also on $\Hom(X,M)$ by
projectivity of $X$ and the surjection $C\to M$.
\par
Every map $X\to M$ lifts through $X\to M$. Since
$\End(X)/\rad\End(X)=k$, $\dim_k\Hom(X,M)=1$.
Thus $[M:s(X)]=1$. All composition factors of $\rad M$ are
trivial, so $\rad M$ is semisimple by perfectness of the Monster.

\paragraph{A lower bound from cohomology in degree $14$.}
Write $E^i(Z)=\mathrm{H}^i\Hom(B_\bullet,Z)$. Every cochain of degree
$14$ with values in $C$ is a cocycle. Each boundary is zero
on $l(X^m)$, since every cochain in degree $13$ lifts through
$7\cap158$ and $d_{14}l$ vanishes at $158$. All cochains of
degree $14$ vanish on the complement of $l(X^m)$, since this
complement has no summand $X$ or $J_1$. Hence $E^{14}(C)$ has
dimension $mz$. The map $E^{14}(7\cap158)\to E^{14}(C)$ is zero.
Indeed a cocycle with values in $7\cap158$ descends to $V_{14}$.
Its composite into $7$ extends to $B_{13}$, so its restriction
along $l$ is again zero by the support of $d_{14}l$.
The exact sequence for $7\cap158\to C$ therefore gives
\[
 k^{mz}\simeq E^{14}(C)\hookrightarrow E^{15}(Z_0),
 \qquad Z_0=\pi\pr_{158}H.
\]
The composite of a map $H\to19$ attaining both minima with
projection to $158$ has image $Z_0$. Write $U^0=19\cap158$ and
$U^*=\pr_{158}19$. Thus $Z_0\subseteq U^*$.
For the first $38$ projectives other than $19$ meeting $158$
the lattices of maps into $U^0,Z_0,U^*$ have exponents
\[
\begin{array}{c|ccc}
 &U^0&Z_0&U^*\\\hline
 Y,W&1&1&1\\
 H&2&1&1\\
 7&2&2&1
\end{array}
\]
Here $19$ and $J_1$ are absent in the resolution by the Tate
cohomology calculation in \five{}, and $7$ occurs only in degrees
$7,12$ modulo $20$ by the table of bounds from Tate cohomology
between (6) and (7) there. On each of the three dual pairs the
lattices of maps into $U^0,Z_0,U^*$ coincide. Indeed each projected map to $19$ at $158$ is attained by a
map supported at $158$ alone, and the projected lattice equals $\pi\pr_{158}\Hom(-,H)$ by the calculation
preceding (8).

Thus in degree $14$ the cochains for $Z_0$ and $U^*$ agree, so
$E^{15}(Z_0)\to E^{15}(U^*)$ is injective. Since the inclusion
$U^0\to U^*$ factors through the projective $19$, the induced map
on cohomology is zero. Hence $E^{15}(U^*)$ injects into
$E^{15}(U^*/U^0)$. The cochain module for $U^*/U^0$ in degree $15$ has dimension
$[B_{15}:H]$ over $k$, since $7$ is absent and $B_{15}$ is projective.
By duality $B_{15}\simeq B_4^\vee$, so
\[
                b=[B_4:H]=[B_{15}:H]\ge mz .                 \tag{1}
\]
Now suppose $u=0$, as in both cases of the claim.

\subsection*{2.\quad The four columns at degree $2$}
Let $\phi:P_0=T+Y+30+E\to V_2\subset I+D+A$ have the following
components. For $T$ take the column $f:T\to V_2$ of the cover
used for (7) of \five{}. For the components from $Y,30,E$ take
maps attaining both minimum valuations and scale them by units
to give cancellation into $J_2$.
\[
\begin{array}{c|ccc}
 &I&D&A\\\hline
 T&93,162&162,168,175&\\
 Y&112,162&162,189&183,189\\
 30&&168,189&174,189\\
 E&&&174,183
\end{array}
\]
\par
In the compositions leading to (7) of \five{} there are maps $q:Q\to T$ and $b':B\to T$
such that the components of $fq$ and $fb'$ attain both minima
in $I$ on $93,162$ and in $D$ on $162,j$, where $j=168,175$ respectively.
The claim is that a map $J\to D$ attaining both minima on $168,175$ also
factors through $\phi$. This argument needs only these maps,
the character of $T$ and the resolution at $91$.

Use the dualities on the first $38$ projectives in \five{}.
Consider $fqq^\vee$ and $fb'(b')^\vee$ on $t=T^\vee$.
To compare their components in $I$, precompose with
$f_I^\vee:I\to t$. The resulting endomorphisms of $I$ are
composites of maps attaining both minima in opposite directions on $93,162$. They have
valuation $1$ at both indices. After division by $\pi$ their
residues are proportional by the congruence in (1)
of \five{}. Hence insert diagonal units on $Q,B$ so that
the two components in $I$ cancel. Indeed first scale one component by a
unit and then correct the two entries independently on $Q$
by factors congruent to $1$, balancing at $68$. The cancellation
holds before precomposition, since $f_I^\vee$ is nonzero on
both constituents. The sum in $D$ now misses $162$ by cancellation
into $J_2$.

Lift this component paired with zero on $A$ through
\[
 J+30+27\longrightarrow\ker(D+A\longrightarrow Y)
\]
given by (2) of \five{} and duality between degrees $5$ and $4$
in the resolutions at $91^-$ and $91^+$. Indeed $D\to Y$
misses $168,175$. At $168$ only $Q$ contributes to the original
map and only $J,30$ to the lift. Denote the components of the
lift by $h_J,h_{30},h_{27}$, and the maps from $J,30$ to $D$
by $a_J,a_{30}$. Thus at $168$
\[
                 f_D q\,v q^\vee=a_J h_J+a_{30} h_{30}
\]
with $v$ a diagonal unit on $Q$.

Take adjoints and compose with $f_D$. At $168$ the valuations of the forms
are $0$ on $Q,J,30$ and $1$ on $D$. Thus the adjoint of $f_D q$
has valuation $1$ and the adjoints of $a_J,a_{30}$ have
valuation at least $1$. The left side after composition has
valuation $1$ since $f_D q$ has valuation $0$.
The map $f_D h_{30}^\vee:30\to D$ misses $189$, so its entry
at $168$ is divisible by $\pi$ by the relation on $168,189$.
Hence $f_D h_J^\vee$ has valuation $0$ at $168$. It attains
both minima on $168,175$. Since $J$ meets neither $I$ nor $A$,
this gives the required map to $V_2$.

\paragraph{Maps from the first $38$ projectives.}
For distinct projectives $i,j$ among the first $38$ with a
common constituent, let $d$ be the length of the quotient of the
projected lattice of maps by the maps supported there.
For maps $i\to j$ the minimum valuation $b_{ij}$ satisfies
$b_{ij}+b_{ji}=2-d$ and $b_{ji}=b_{ij}+p_j-p_i$, where $p_i,p_j$
are the valuations of the forms at this constituent, by (1) of \five{} and the adjoint formula there.
Thus for three distinct projectives at a common constituent, with lengths
$d_1,d_2$ for the two successive maps and $d$ for the direct map,
the valuation of the composite of maps attaining the minima
exceeds $b_{il}$ for a composite $i\to j\to l$ by $(2-d_1-d_2+d)/2$.
For a pair with quotient of length $1$ change the two
entries independently by $\pi$ times the projected ideals.
If all the diagonal entries are divisible by $\pi$, division by
$\pi$ leaves the single congruence in (1) of \five{}, with unit
coefficients. Suppose that for each edge of a tree on the indices
there is a composite supported on the two ends with both valuations
equal to $1$. After division the residues span the kernel of
the linear form, by successive removal of leaves. Multiplying a
composite by an endomorphism with valuation $1$ at one of the two
indices and at a third index, and zero elsewhere, gives a generator
of the multiples of $\pi^2$ supported on the first index.
\par
For each of $Q,B,Y,30,E,J$, precomposing its column with
endomorphisms of the source gives all maps from that projective
to $V_2$. Indeed the ratios to the chosen entries are integral.
They are congruent modulo $\pi$ on each pair and equal at
coordinates linked by cancellation. The pairs for each source
are connected by their common coordinates. In order, the indices
$68,78,158,148,169,119$ are available to balance the diagonal.

For $I,D,A$ projection onto the diagonal component determines
the map, since it is nonzero on each corresponding line of $V_2$.
The diagonal misses $77,181$ on $I,A$, respectively.
On $D$ cancellation at $162$ forces divisibility by $\pi$,
since a map $D\to I$ has valuation at least $1$ there and
the maps $I,D\to J_2$ have equal valuation. Thus each diagonal
is radical. Precompose with maps in the opposite direction attaining both minima.
The resulting edges on $I$ come via $Q,Y$, on $D$ via $Q,B,Y$
and on $A$ via $E,Y$. Each set of edges forms a tree on the
coordinates of the corresponding diagonal that occur in $V_2$.
For all others among the first $38$ projectives that contribute, the table gives
the source, index, intermediate column and component on which to
check the composite, in that order.
\[
\begin{array}{c|r|r|c@{\quad}c|r|r|c}
4,11&93&Q&I &7,12&112&Y&I\\
8,H&183&E&A&29&174&E&A\\
G&168&J&D&27&189,175&30,J&A,D\\
J_2&162,189&Q,30&I,A
\end{array}
\]
For the first $38$ columns, including (3) of \five{}, the parity
equations following (1) there have rank $105$ on $106$ variables after
fixing the parity of the valuation of one form per constituent. The nonzero solution gives
$(d_1,d_2,d)=(0,1,1)$ for $4,12,8,27,J_2$ and $(1,1,0)$
otherwise in this table. The excess is $1$ in the first case
and $0$ in the second, giving the full ideals of maps supported
at the indicated index. For $27$ first attain the entry at $189$.
The remaining difference is then supported at $175$ alone.
Use the indicated order also for $J_2$.
This proves that every composition factor of $V_2/\phi P_0$
is among the seven remaining heads. Moreover $\pi\,1_{V_2}$
factors through a projective. Indeed $V_0$ is a summand of
the permutation lattice on the cosets of a subgroup of order
$11$ by \five{}. The coset sum into the group algebra followed
by projection acts as $\pi$ on this permutation lattice, and
syzygy preserves maps vanishing in the stable category.
Extend the first map of the factorisation over $I+D+A$.
The resulting map from $I+D+A$ to $V_2$ factors through $\phi$
by the calculation above. Thus $\pi$ annihilates $V_2/\phi P_0$.

The quotient has head $s(X)^a$. Indeed the column $f$ accounts
for the single $T$ in $B_2$, and $P_0$ has no summand $X$.
If $a=0$, then $\phi$ is onto. If $a=1$, then the map
$V_2\to s(X)$ lifts to $M$ since $\rad M$ is a sum of trivial
modules and $B_3$ omits $J_1$. The lift is onto by Nakayama's
lemma and vanishes on $\phi P_0$ by the composition factors of $M$.
The induced surjection onto $M$ splits by projectivity in the
subcategory. Its source has simple head, so it is an isomorphism.

Let $K=\ker\phi$ and $N_X=\ker(X\to M)$. Adjoining $aX$ to
$P_0$ and lifting the cover of the quotient gives an epimorphism
onto $V_2$ with kernel $V_3^+$. By uniqueness of projective
covers, $V_3^+$ is $V_3$ plus projectives among the first $38$,
since the multiplicities of the other summands agree with those
in $B_2$. By uniqueness of projective covers take the
map $X^m\to T_0\simeq M^m$ to be the sum of $m$ copies of
$X\to M$, up to an automorphism of $X^m$. Projection onto
$X^a$ and the corresponding projection at degree $13$ give
\[
 0\to K\to V_3^+\to N_X^a\to0,\qquad
 0\to K'\to V_{14}\to N_X^m\to0,\qquad K'=\ker p'.         \tag{2}
\]
In each case a vector in the added summand is in the image of
the kernel precisely when it maps to zero in the quotient.
This gives both surjections in (2).

\subsection*{3.\quad The eight maps to $K$}
The four columns reach every constituent of $V_2$ in (6) of
\five{}. Subtracting its character from that of $P_0$ gives
the ordinary character of $K$, namely
\[[\tau,148,158,162,168,169,174,183,189,192,194].\]
The following table defines $\delta:P_8'\to K$, with source
the sum of the eight projectives in the first column.
\[
\begin{array}{c|cccc}
 & T & Y & 30 & E\\\hline
 T & \tau,168 &&168&\\
 G & 168 &&148,168&\\
 D & 162,168 &162,189&168,189&\\
 A &&183,189&174,189&174,183\\
 29 &&&148,174&169,174\\
 H &&158,183&&183,194\\
 28 &&&&169,192\\
 O &&&&192,194
\end{array}
\]
\par
Take the diagonal on $T$ supported on $\tau,168$, of valuation
$1$ at each index and satisfying (1) of \five{}. Use
$f_D$ followed by a map $D\to30$ attaining both minima to cancel at $168$.
Indeed $f_D$ misses $189$ and the composite $D\to30\to D$
has valuation $1$ at $168$, so a unit scaling suffices.
For the entries from $G,D$ to $T$ take maps to $Q$ attaining
both minima, followed by $q$. For all entries from $G,D,A,29,H,28,O$
to $Y,30,E$ shown in the table take maps attaining both minima.
The two composites from $G$ to $D$ via $Q,30$
have equal valuation at $168$ by the lengths $1,1,0$.

The three composites from $D$ to itself have valuation $1$ on
$162,168$, on $162,189$ and on $168,189$, respectively, and
are zero elsewhere. Divide by $\pi$ and reduce. They lie in
the kernel of the linear form on these three coordinates given by (1) of \five{}. Any two
are independent by their supports. Thus there is a relation with
all three coefficients nonzero. Lift the coefficients to units.
The sum is now divisible by $\pi^2$. To make it zero,
change one entry on each pair by an element of $\pi$ times
the projected ideal, using $D\to Q$ for the first pair. Vanishing in $D$ suffices at these constituents since each
corresponding component of $V_2$ has multiplicity $1$ and
projects nontrivially to $D$. The same calculation on $A$
uses $174,183,189$. For $29,H$ there is just one cancellation,
at $174,183$ respectively, with equal valuations. The last two
maps have support disjoint from that of $V_2$.

\paragraph{The first $38$ projectives and $T$.}
Let $L=K/\im\delta$. It has finite length since every ordinary
constituent of $K$ occurs in a nonzero entry of $\delta$.
For $G,D,A,29,H,28,O$ the corresponding column generates the
maps into $K$ over the endomorphism ring of the source, with
one correction for $29$. Indeed the ratios to the entries
in the chosen column are integral and congruent modulo $\pi$
on each pair where both minima are attained. At a common constituent the ratios agree since
the multiplicity in $K$ is $1$. For $G$ the component in $30$
determines both ratios. For $D$ the component in $T$ followed
by $f_D$ belongs to $\rad\End(D)$ and is supported on $162,168$.
The chosen composite has valuation $1$ at both indices. Thus the
congruence in (1) of \five{} makes the two ratios congruent
there. For $G,D,A,H,28,O$ balance the diagonal at
$73,175,181,173,159,172$, respectively.

All constituents of $29$ occur. Equate the coefficients at $169,174$
and balance at $148$. The remaining difference on $148$ has
ratio divisible by $\pi$ and comes from $29\to G\to30$
using the column from $G$. Indeed the lengths for the two
factors and the direct map are $0,1,1$, so the valuation increases by $1$,
and $29$ meets $G$ only at $148$.

For $T,Y,30,E$ the diagonal component determines the map
by the conditions on the one-dimensional spaces. It is radical for $T,Y$, since
$K$ misses $93,112$, respectively. For $30,E$ consider
the entry at $174$ in the component of $\phi$ with target $A$.
Only these two summands contribute there and both maps to $A$
attain the minimum. The only common constituent of $30,E$ is $174$. Thus
for the composite through the other summand the lengths are
$0,1,1$, giving valuation at least $1$ above the minimum.
A unit on the diagonal would give a term
of minimal valuation which could not cancel. Hence both these
diagonals are radical as well.
For each diagonal the following columns of $\delta$ give a tree.
Each edge consists of the two indices on which the composite
described below has valuation $1$. The composite on this diagonal
vanishes elsewhere.
\[
 T:(T,D),\quad Y:(H,D,A),\quad30:(G,D,A),\quad
 E:(28,O,29,H).
\]
For $T$ use its own column and precompose the $D$ column with
$f_D$. The resulting diagonal on $T$ at $162,168$ has the same
entries as the composite on $D$ in the opposite order, since
all these constituents have multiplicity $1$. The other trees
use maps in the opposite direction attaining both minima. Section~2 now gives generation
of all these diagonals. For the remaining maps the table lists the
source, index, intermediate column and component as in Section~2.
\[
\begin{array}{c|c|c|c@{\quad}c|c|c|c}
Q&162,168&D,G&Y,30&I&162&D&Y\\
7&158&H&Y&B&162&D&Y\\
19&158&H&Y&J_2&162,189&D,A&Y,Y\\
J&168&G&30&8&183&H&E\\
22&194&O&E&27&189&A&Y\\
W&158,194&H,O&Y,E&N,32&192&28&E
\end{array}
\]
The lengths are $1,1,0$ except for $I,7$, where they
are $0,1,1$ and the other common constituent $112$ is absent from $K$.
Thus the valuation of each indicated entry equals the minimum
for maps supported at that index alone in that component.
For $Q,J_2,W$ take the two indices in the listed order.
In particular the composite $J_2\to D\to Y$ attaining the minimum
at $162$ also has an entry at $189$. After obtaining the entry at
$162$, use $J_2\to A\to Y$ to correct the entry at $189$ alone.
This proves that all composition
factors of $L$ are among the seven remaining heads and that
$L$ has no factor $s(T)$.
\par
\subsection*{4.\quad Two independent composites to $H$}
Write $J_0=\ker\delta$. A map $H\to J_0$ is determined by
its diagonal in $H$. The only other possible components are
in $A,O$ at $183,194$, respectively, and are determined by
cancellation in $E$. The diagonal vanishes at $158$ since
only $H$ contributes at $158$. Thus it is divisible by $\pi$
and after division satisfies the congruence in (1) of \five{}
on $173,183,194$ modulo $\pi$.

First take maps from $E$ to $29,A,H,O,28$ attaining both minima
in each case. Their composites into $E$ give the edges in the cycle
\[
           169,\ 174,\ 183,\ 194,\ 192,\ 169 .
\]
After division by $\pi$ and reduction any four are independent
by successive removal of the leaves of the resulting path.
They lie in a space of dimension $4$ by that congruence, so
there is a relation with all coefficients nonzero. Lift the
coefficients to units and cancel the remaining discrepancies
exactly as in Section~3. Projection onto $E$ is injective on the
sum of these rational components of $K$. Thus the resulting map
from $E$ has image in $J_0$. Precompose it
by a map $H\to E$ attaining both minima. Its diagonal on $H$ is supported on
$183,194$, with exponent $1$ on both.

Next take maps from $22=[173,187,194]$ into
$H,O$ attaining both minima on $173,194$ and $187,194$, respectively. Their composites to $K$
are supported on $194$ since $K$ misses $173,187$.
The two composites to $E$ have the same valuation there by
the lengths $1,1,0$. Cancel by unit scalings, obtaining a map
$22\to J_0$. Precompose by a map $H\to22$ attaining both minima.
The resulting endomorphism of $H$ has valuation $1$ at
$173,194$. By the argument for a tree these two endomorphisms
generate all the possible diagonals over $\End(H)$, using the unused coordinate $158$.
Thus every map $H\to J_0$ is a sum of maps through $E$ and $22$.
If $J_0$ had a quotient $s(H)$, then the cover $H\to s(H)$
would lift to such a map. This is impossible since neither $E$
nor $22$ has a quotient $s(H)$. Hence $h_H(J_0)=0$.
With $\cE(-)=\Ext^1_\Lambda(-,s(H))$ this gives
\[
 \cE(\im\delta)=0,\qquad \cE(L)\twoheadrightarrow \cE(K).
                                                               \tag{3}
\]
Indeed apply $\Hom(-,s(H))$ first to the presentation of
$\im\delta$ with kernel $J_0$, then to
$0\to\im\delta\to K\to L\to0$.

If $a=0,m=1$, then $V_3^+=K$ has no simple quotient among
the seven remaining heads other than $s(T)$, by $B_3$.
Since all factors of $L$ are among these heads and none is $s(T)$,
$L=0$. Thus $\cE(V_3^+)=0$ by (3). Here the
factorisations through $\phi,\delta$ for the first $38$
projectives, the calculation of $\Hom(T,K)$ and the proof that
$h_H(J_0)=0$ are independent of $u$ and the character of $R$.
Only the summands of $B_2,B_3$ among the seven remaining projectives
are needed to deduce this vanishing from these calculations.
But $\dim_k\cE(V_3^+)=[B_4:H]=b\ge1$ by minimality and (1).

\subsection*{5.\quad The second kernel when $a=1,m=2$}
Let $I_0=Y\cap(183+189)$. It lies in $K'$ since $p'$ on $Y$
is supported on $112,158,162$. The claim is that $K'$ is
generated by $I_0$, images of maps from the first $38$
projectives and one image of $r$. This implies $h_r(K')\le1$,
since $r$ misses $183,189$ and therefore $\Hom(r,I_0)=0$.

Also $h_H(K')\le1$. As in the proof about $K'$ under
\emph{The ranks of the two connecting homomorphisms} in Appendix~\ref{app:count},
$\Hom(H,K')$ is cyclic over $\End(H)$. That argument uses only
the columns from $Y,W$, with cancellation at $158$ and adjustment
at $173$. By projectivity $\Hom(H,K')$ maps onto $\Hom(H,\hd K')$,
so the multiplicity of $s(H)$ in $\hd K'$ is at most $1$.
\par
\paragraph{Generation.}
Write $B_{14}=l(X^2)\oplus F$, where $F$ consists of summands
among the first $38$ projectives and one $r$. Write
$d_{14}|_F=(b_0,\mu)$ with target $P'+X^2$. Since $d_{13}$
on $X^2$ is supported at $158$, so is $p'b_0$.
Its composite to $C$ is zero since $\Hom(F,C)=0$.
Thus $p'b_0$ has image in $Z_0$, which is the image of
$p'\alpha$ for a map $\alpha:H\to Y$ attaining both minima, by Section~1.
Choose $v:F\to H$ with $p'\alpha v=p'b_0$. Then
$b_0-\alpha v$ has image in $K'$.

Any map from a projective to $K'$ lifts on inclusion into
$V_{14}$ through $B_{14}$. On projecting to $P'$ it is therefore
of the form
\[
 (b_0-\alpha v)w+\alpha v w+q'w',\qquad
 q'=\pr_{P'}d_{14}l,
\]
where $w,w'$ have targets $F,X^2$, respectively.
The map $q'$ is supported at $162$ since $P'$ misses $\xi$.
Its image is in $K'$ since $d_{13}$ on $X^2$ is supported
at $158$. Thus $\alpha v w$ also maps to $K'$ and must vanish
at $158$ since its only component is in $Y$. It has image in $I_0$.

On each copy of $X$, the entries of $q'$ in $Q,B$ lie in
$\pi A_D$. Indeed, composing each with a map into $D$ attaining
both minima, of valuation $0$ at $162$, gives a map supported at $162$
alone, so Section~1 applies. Also
\[
 \pr_{162}\Hom(X,Y)=\Hom(X,I\cap162)=A_D
\]
in the chosen bases of the multiplicity spaces for $Y,I,D$ at $162$. The first equality follows by lifting
through $Y\to I\cap(112+162)$ and using that $X$ misses $112$.
For the second, the middle lattice contains $\pi A_D$ and is
contained in $A_D$ by composition through $Y\to D$.
Its quotient by $\pi A_D$ has length $[C:s(X)]=z$, the rank
of $A_D$. This gives equality.

Consequently $Y\to D$ gives maps $X\to D$ supported on
$162,189$ with arbitrary entry in $A_D$ at $162$.
Use the two relations $D\to Q+Y,\ D\to B+Y$ in $K'$
with each component attaining both minima. Their composites under $p'$ are supported
at $162$ with equal valuations, so they cancel after multiplication by suitable units.
Precomposing by the maps from $X$ just obtained gives all the
required entries in $Q,B$, since the steps from $D$ to $Q,B$
have valuation $1$ at $162$ and vanish at $189$.
The remaining map has only a $Y$ component in $K'$ and is
supported on $183,189$. Taking the initial map from a projective
to $K'$ to be a projective cover proves generation.

\paragraph{Simple quotients among the seven remaining heads.}
For each remaining projective $F_1\ne T$, every map
$V_3^+\to s(F_1)$ factors through $N_X$.
Indeed by $B_3$ and (2) the space of such maps is zero
unless $F_1=X$, when it has dimension $1$.
It suffices to prove $h_X(N_X)>0$ since $V_3^+\to N_X$ is onto.
Here $\pi X\subseteq N_X$ and
$\pr_\xi N_X=\pi\pr_\xi X$. For the reverse inclusion in this
equality, cover $V_3^+$ by $B_3$ and the additional projectives
among the first $38$. Only $X$ contributes at $\xi$.
The composite from this summand to $N_X\subset X$ is a nonunit,
so it is divisible by $\pi$ at $\xi$. Dividing projection by
$\pi$ now gives a surjection $N_X\to\pr_\xi X$.
The latter is a nonzero quotient of $X$ with head $s(X)$,
as required. Since $V_3^+\to N_X$ is onto and $h_r(V_3^+)=0$, it follows that $h_r(N_X)=0$.
\par
The unique map up to scalars from $V_{14}$ onto $s(r)$ restricts
nontrivially to $K'$ since $h_r(N_X)=0$. It spans the maps
from $K'$ to $s(r)$ by the bound $h_r(K')\le1$. Thus (2) gives
$\Ext^1_\Lambda(N_X^2,s(r))\hookrightarrow\Ext^1_\Lambda(V_{14},s(r))$.
The target has dimension $1$ by $B_{15}$, whereas the source
has even dimension since it is a direct sum of two isomorphic
spaces. Hence the source is zero. By (2) and $h_r(V_3^+)=0$,
$h_r(K)=0$, and therefore $h_r(L)=0$.

\subsection*{6.\quad Two applications of the connecting homomorphism}
For a quotient $Z$ of $L$ push out the first sequence of (2)
by $K\to Z$, giving $\epsilon_Z\in\Ext^1_\Lambda(N_X,Z)$.
For every nonzero map $f:Z\to s(F_1)$,
$f_*\epsilon_Z\ne0$. Indeed $F_1$ must be among the seven remaining
projectives and differ from $T,r$. Vanishing would extend the
nonzero map $K\to Z\to s(F_1)$ to $V_3^+$, contrary to Section~5.

Suppose that $[Z:s(r)]\le1$. The $\OO$-length of
$\Ext^1_\Lambda(V_{14},Z)$ is at most $1$ since it is a
subquotient of $\Hom(B_{15},Z)$, of length $[Z:s(r)]$.
Thus the images of $(\epsilon_Z,0),(0,\epsilon_Z)$ in
$\Ext^1_\Lambda(V_{14},Z)$ are linearly dependent over $k$.
Lifting the coefficients to
$\OO$ gives $c,d$, at least one a unit, such that
$(c\epsilon_Z,d\epsilon_Z)$ is the boundary of a map
$v:K'\to Z$ by (2). Every nonzero $f:Z\to s(F_1)$ gives
$fv\ne0$ by naturality. Moreover $fv$ is nonzero on $I_0$
by the generators of $K'$, since $F_1$ is neither $r$ nor
one of the first $38$ projectives. Thus $I_0\to Z$ is onto,
since otherwise its cokernel would have a simple quotient.

If $L$ has a factor $s(r)$, then a composition series gives
a quotient $Z$ with $[Z:s(r)]=1$, by stopping at the first
such factor from the head. This is impossible since the
surjection from $I_0$ would contradict $\Hom(r,I_0)=0$.

For $Z=L$ it now follows that $\Ext^1_\Lambda(V_{14},L)=0$.
Choose $u_1,u_2:K'\to L$ with boundaries
$(\epsilon_L,0),(0,\epsilon_L)$, respectively. Write
$v=(u_1,u_2):K'\to L^2$. For a nonzero map $(f_1,f_2)$
from $L^2$ to a simple module the boundary of its composite
with $v$ is $((f_1)_*\epsilon_L,(f_2)_*\epsilon_L)$,
which is nonzero. As above this composite is nonzero on
$I_0$, so $I_0\to L^2$ is onto.

The restriction of $v$ to $I_0$ kills the image of a map
$A\to Y$ attaining both minima on $183,189$, since $\Hom(A,L)=0$. This image
has no quotient $s(H)$. The quotient of $I_0$ by the image has
no composition factor $s(H)$. Indeed maps from $H$ into $I_0$
are supported at $183$ and lift through $A$ by the lengths
$0,1,1$ for $H\to A\to Y$ and $H\to Y$. Thus the kernel of
$I_0\to L^2$ has no quotient $s(H)$. By the exact sequence
in $\Ext$ the map $\cE(L^2)\to\cE(I_0)$ is injective.
It factors through $v^*:\cE(L^2)\to\cE(K')$, so $v^*$ is injective.

Let $n=\dim_k\cE(N_X)$. By minimality
$\dim_k\cE(V_3^+)=[B_4:H]=b$.
By (3) lift a basis of the image of $\cE(V_3^+)\to\cE(K)$
to $\cE(L)$. There are at least $b-n$ such lifts by (2).
For each lift $\eta$ the Yoneda product
$\eta\epsilon_L\in\Ext^2_\Lambda(N_X,s(H))$ vanishes.
Indeed the image of $\eta$ in $\cE(K)$ extends to $V_3^+$,
and its boundary is this product. Thus $u_1^*\eta,u_2^*\eta$
extend to $V_{14}$, since the boundary of $u_i^*\eta$ for
the second sequence of (2) has this product in coordinate $i$
and zero in the other. The two families together are independent
by injectivity of $v^*$.
But $\cE(N_X^2)\to\cE(V_{14})$ has rank at least $2n-1$
since $h_H(K')\le1$. The minimal resolution gives
$\dim\cE(V_{14})=[B_{15}:H]=b$. In the exact sequence
\[
 \cE(N_X^2)\longrightarrow\cE(V_{14})\longrightarrow\cE(K')
\]
the second map therefore has rank at most $b-2n+1$.
Its image contains the two independent families just obtained,
each of dimension at least $b-n$. Consequently
\[
           2(b-n)\le b-2n+1,\qquad b\le1,
\]
whereas (1) gives $b\ge mz\ge4$ since $m=2$ and $z\ge m$.
This excludes the second case.\hfill$\square$

\par\endgroup

\clearpage\section{\texorpdfstring{The decomposition matrix at $p=11$}{The decomposition matrix at p=11}}\label{app:mat}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}

For the principal $11$-block of the Monster the decomposition
matrix $D$ has size $50\times45$. All $185$ nonzero entries
are $1$. For each column the table gives the indices of its nonzero entries and
the dimension of the corresponding simple module. The indices in
the last column refer to the ordinary irreducible characters of the Monster in
the GAP Character Table Library, CTblLib~1.3.11~\cite{CTblLib}. Denote the first
$32$ projectives by $P_i$. For the others the subscript in $J_i$
denotes the ordinary constituent used to distinguish the column. In particular
$J_1$ is the cover of the trivial module and has ordinary character
$\chi_1+\chi_{34}+\chi_{73}+\chi_{119}$.

\paragraph{Determination of the columns.}
Appendices~\ref{app:low} and~\ref{app:period} give the first
$37$ projective characters. In Appendix~\ref{app:last}, (3)
gives $J_{96}$ and the calculation following (8) gives
$J_{71},J_{72}$. By Lemma~\ref{lem:am} $a=m=0$, so the
derivation of (9) there gives $J_{44},J_{45},J_{89},J_{90}$.
In particular the columns at $x=89,90$ have support
$\{x,169,192,194\}$. With these $44$ characters the calculation
of the cover of the trivial module in the same appendix gives
$J_1$. Brauer reciprocity now gives $D$.
Duality interchanges the projective covers over $44,45$, those over
$71,72$ and those over $89,90$. All other projective covers are self-dual.

\paragraph{The Brauer characters and the Cartan matrix.}
Let $V$ be the matrix of values of the $50$ ordinary characters
on the $181$ classes of $11$-regular elements and set $C=D^{\mathrm{t}}D$.
The Smith normal form of $C$ has diagonal entries $1$ with
multiplicity $40$, $11$ with multiplicity $4$ and $121$ with
multiplicity $1$. Thus $D$ has rank $45$. The matrix of Brauer
characters is the unique solution $F=C^{-1}D^{\mathrm{t}} V$ of $DF=V$.
Calculation in GAP~\cite{GAP} with the ordinary table in CTblLib~\cite{CTblLib} gives $DF=V$ on all
$181$ classes, with cyclotomic integers as entries of $F$.
The projective characters vanish on the $13$ singular classes.
For the projective character $\Phi_j$ of column $j$ the scalar
products with the irreducible Brauer characters $F_i$ are
\[
 \frac{1}{|\mathbb{M}|}\sum_{g\in\mathbb{M},\ 11\nmid |g|}
       \Phi_j(g)\overline{F_i(g)}=\delta_{ji}.
\]

\par
\begin{center}
{\large The $45$ columns of the decomposition matrix}\\[3pt]
Every omitted entry is $0$.
\end{center}
\begingroup
\centering\small\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.016}
\begin{tabular}{rrrl}
\toprule
No.&Cover&Dimension of the simple module&Nonzero rows\\\midrule
1 & $P_{1}$ & $47\,126\,530\,610\,883\,549\,647$ & $34,68,73$ \\
2 & $P_{2}$ & $18\,134\,466\,817\,306\,076\,174\,440$ & $68,73,93,162,168$ \\
3 & $P_{3}$ & $83\,792\,457\,100\,534\,374\,960\,402$ & $77,93,112,162$ \\
4 & $P_{4}$ & $77\,315\,383\,838\,100\,852\,985$ & $36,62,77,93$ \\
5 & $P_{5}$ & $15\,178\,147\,587\,240\,492$ & $18,22,31$ \\
6 & $P_{6}$ & $28\,295\,458\,701\,245\,141\,345$ & $31,63,76$ \\
7 & $P_{7}$ & $79\,324\,304\,862\,444\,624\,284\,479$ & $76,112,131,158$ \\
8 & $P_{8}$ & $24\,925\,550\,535\,049\,081\,627\,596\,944$ & $173,181,183$ \\
\addlinespace[2pt]
9 & $P_{9}$ & $115\,091\,149\,503\,257\,119\,148\,212\,841$ & $172,187,192,194$ \\
10 & $P_{10}$ & $125\,491\,366\,952\,748$ & $10,21,36,62$ \\
11 & $P_{11}$ & $6\,488\,989\,282\,047\,417\,316\,111$ & $62,68,78,93$ \\
12 & $P_{12}$ & $7\,198\,613\,793\,985\,515\,164\,388$ & $63,76,77,112$ \\
13 & $P_{13}$ & $250\,972\,995\,765\,234\,752$ & $21,34,62,68$ \\
14 & $P_{14}$ & $36\,172\,350\,718\,673$ & $9,22,32$ \\
15 & $P_{15}$ & $1\,109\,944\,460\,319\,267$ & $14,36,63,77$ \\
16 & $P_{16}$ & $19\,360\,062\,527$ & $6,10,62,78$ \\
\addlinespace[2pt]
17 & $P_{17}$ & $842\,609\,326$ & $4,9,32,96$ \\
18 & $P_{18}$ & $107\,723\,887\,107\,536\,225\,325\,810$ & $78,93,162,175$ \\
19 & $P_{19}$ & $21\,296\,876$ & $3,18,31,76,158,173$ \\
20 & $P_{20}$ & $275\,354\,101\,867\,961\,912$ & $22,31,32,76,131$ \\
21 & $P_{21}$ & $53\,408\,329\,215\,463\,044\,387\,221\,707$ & $174,181,183,189$ \\
22 & $P_{22}$ & $51\,505\,587\,940\,843\,410\,925\,418\,819$ & $173,187,194$ \\
23 & $P_{23}$ & $64\,761\,155\,976\,048\,120\,648\,646\,604$ & $162,168,175,189$ \\
24 & $P_{24}$ & $34\,839\,441\,515\,102\,185\,955\,531\,829$ & $169,174,183,192,194$ \\
\addlinespace[2pt]
25 & $P_{25}$ & $1\,492\,370\,804\,726\,901\,057\,606\,859$ & $112,158,162,183,189$ \\
26 & $P_{26}$ & $8\,314\,681\,926\,783\,025\,797\,153\,225$ & $131,158,172,194$ \\
27 & $P_{27}$ & $60\,654\,670\,126\,072\,394\,133\,304\,722$ & $175,181,189$ \\
28 & $P_{28}$ & $50\,797\,910\,617\,797\,783\,418\,986\,452$ & $159,169,192$ \\
29 & $P_{29}$ & $17\,195\,153\,062\,798\,590\,852\,635\,675$ & $148,169,174$ \\
30 & $P_{30}$ & $20\,074\,341\,096\,772\,227\,047\,007\,600$ & $148,168,174,189$ \\
31 & $P_{31}$ & $48\,551\,017\,596\,855\,154\,682\,980\,161$ & $158,173,183,194$ \\
32 & $P_{32}$ & $10\,978\,601\,787\,850\,616\,006\,753\,712$ & $159,187,192$ \\
\addlinespace[2pt]
33 & $J_{2}$ & $196\,883$ & $2,14,77,162,181,189$ \\
34 & $J_{32}$ & $30\,540\,155\,511\,198\,234\,834$ & $32,91,96,131,172$ \\
35 & $J_{73}$ & $41\,221\,051\,975\,806\,100\,356\,725$ & $73,119,148,168$ \\
36 & $J_{91}$ & $261\,545\,081\,143\,849\,707\,233\,916$ & $91,159,172,192$ \\
37 & $J_{119}$ & $3\,961\,806\,106\,119\,129\,772\,398\,022$ & $119,168,175$ \\
38 & $J_{96}$ & $390\,978\,541\,681\,965\,337\,485\,440$ & $96,172,187$ \\
\addlinespace[2pt]
39 & $J_{44}$ & $640\,558\,364\,167\,263\,622\,626$ & $44,73,93,119,162,168,175$ \\
40 & $J_{45}$ & $640\,558\,364\,167\,263\,622\,626$ & $45,73,93,119,162,168,175$ \\
41 & $J_{71}$ & $42\,940\,402\,913\,709\,544\,921\,875$ & $71,93,162,168,175$ \\
42 & $J_{72}$ & $42\,940\,402\,913\,709\,544\,921\,875$ & $72,93,162,168,175$ \\
43 & $J_{89}$ & $260\,799\,524\,107\,083\,767\,968\,750$ & $89,169,192,194$ \\
44 & $J_{90}$ & $260\,799\,524\,107\,083\,767\,968\,750$ & $90,169,192,194$ \\
\addlinespace[2pt]
45 & $J_{1}$ & $1$ & $1,34,73,119$ \\
\bottomrule
\end{tabular}\par
\endgroup

\medskip
\noindent\small
The identity column of $F$ gives the dimensions in the table.
Multiplication of the ordinary degree vector by $D^{\mathrm{t}}$ gives
the dimensions of the projective covers. Complex conjugation
on the ordinary characters permutes the columns of $D$ according
to duality. The diagonal entries of $C$ count the nonzero entries in the
corresponding columns of $D$.
\par\endgroup

\clearpage\section{The ordinary characters of the syzygies}\label{app:syzygy}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\rad\relax\newcommand\rad{\operatorname{rad}}
\let\st\relax\newcommand\st{\underline{\Hom}}
\let\old\relax\newcommand\old{Appendix~\ref{app:order}}
\let\PiH\relax\newcommand\PiH{\mathcal{P}}
\noindent
This appendix uses the decomposition matrix and duality proved in Appendix~\ref{app:mat}. It also uses the local structure at a subgroup of order $11$, the restrictions of five lattices and the Brauer trees in Appendix~\ref{app:period}. First determine the algebra of endomorphisms of the sum of the $39$ self-dual projectives, using only the description of the lattices and the parity equations in \old. Short parts of resolutions and calculations in Tate cohomology then give necessary conditions on the remaining spaces of maps. Applying these conditions in \old\ determines the order. Only then compute the four complete periods over $1,16,53,91$ and compare the choices within the dual pairs.

\paragraph{Integral conventions.}
Use $G=\mathbb{M},\ k=\overline{\mathbb{F}}_{11},\ \OO=W(k),\ \pi=11$.
Use $S_i,b_{ij},C_{ij}$ and (1) of \old\ and the binary equations
there. The self-dual columns have real characters. The remaining columns form
three dual pairs $R,r$, $T,t$ and $X,x$. In each pair there are two
specified rows supported on just one column each. These are
rows $44,45$, $71,72$ and $89,90$, respectively, in some order
within each pair. An integer $i$ in a list of projectives denotes $P_i$.
Products of maps are in path order except in explicitly written compositions.
As an $\OO$-module each lattice is a finite direct sum of copies of $\OO$.
For a projective $P$ the functor $\Hom(P,-)$ on lattices
commutes with reduction. Thus it is possible to lift a minimal projective
cover modulo $\pi$. The lift is surjective by Nakayama's lemma,
and reduction preserves the exact sequence since the target is
free over $\OO$. By symmetry the projectives are injective in the
category of lattices. A projective summand modulo $\pi$ therefore
lifts to a summand, since the lifted inclusion has torsion-free cokernel.
In a minimal resolution the syzygies in both directions have no
projective summands. For an indecomposable nonprojective lattice
they are indecomposable by Krull--Schmidt, since the syzygy functor
is an equivalence of the stable category. If the quotient has no
projective summand, the middle projective on reduction is the
injective hull of the reduced kernel. Indeed a nonzero complement
to its injective hull would split off the quotient. Thus dualising
the sequence of the projective cover gives a minimal sequence in
the other direction. For a self-dual lattice $V_0$ without
projective summands write
\[
 V_i=\Omega^i V_0,\qquad B_i=P(V_i),\qquad
 V_{-i}\simeq V_i^\vee,\qquad B_{-1-i}\simeq B_i^\vee .
\]
Here $P(V_i)$ is the projective cover. Write $d_i:B_i\to B_{i-1}$ for the corresponding differential. These isomorphisms hold integrally. In calculations over $k$ use the same letters for reductions.

\paragraph{The parity equations.}
Every ordinary constituent of a self-dual projective is self-dual.
Indeed the only pairs of nonreal characters in the block are
$44,45$, $71,72$ and $89,90$ by the ordinary table~\cite{CTblLib},
and these six characters occur only in the other projectives.
For each of the self-dual constituents scale the
form on the ordinary module so that the valuation on the
multiplicity space of the first such projective is $0$, in the
column order of Appendix~\ref{app:mat}. For two distinct self-dual
projectives the sum of the differences of the valuations of these
forms over their common constituents is $0$ modulo $2$, as in \old.
Elimination gives rank $108$ on $109$ variables.

Suppose the zero solution holds. All the spaces of maps between distinct self-dual projectives then split as sums of their projections. Scale the bases so that the valuations of the forms are $0$, giving exponent $1$ for all these projections by adjunction. Let $e$ correspond to $P_{19}$, with support $3,18,31,76,158,173$. Only self-dual projectives have a constituent in common with it. In the reduced basic algebra with radical $J$, $eJe$ has dimension $5$ by (1) of \old. Products of two radical maps starting and ending at $e$ have coordinates divisible by $\pi^2$, so $\dim eJ^2e\le1$. Indeed the images of $\pi^2\OO^{S_{19}}$ modulo $\pi L_{ee}$ span a space of dimension $1$ by (1). An element of $\rad\End(P_{19})$ followed by a map to a different projective gives zero on reduction since the latter lattice splits into the separate projected ideals.
Let $a_n$ count copies of $P_{19}$ in degree $n$ of the minimal resolution of its simple head. In the space of maps from $P_{19}$ to this term consider the subspace of dimension $5a_n$ of maps into these copies with components in the radical. Composition with the differential has rank at most $a_{n-1}$ there, taking $a_{-1}=0$ at the augmentation. The space of cycles modulo maps with image in the square of the radical of the term therefore has dimension at least $4a_n-a_{n-1}$. Since the kernel lies in the radical of the term, these independent classes remain independent on passage to the head of the kernel. Hence $a_{n+1}\ge4a_n-a_{n-1}$ and $a_0=1$ gives $a_{n+1}\ge3a_n$ for $n\ge0$. On the other hand, tensoring the two cyclic
resolutions gives a resolution of the trivial module for
a Sylow subgroup $C_{11}^2$ by $n+1$ copies of its regular module in degree $n$.
Tensor this resolution with the restriction of the simple module
and induce to $G$. Each term has dimension bounded by a fixed multiple of $n+1$. The index is prime to $11$, so the simple module splits off its induced restriction. Its minimal resolution is therefore termwise a summand of this resolution, a contradiction.

\paragraph{Products of maps between self-dual projectives.}
On each component choose bases for which the valuations of the forms are $p_i\in\{0,1\}$ given by the nonzero parity vector. A basis change by a power of $\pi$ changes the valuation of the corresponding form by an even integer. By adjunction, between distinct self-dual projectives $b_{ij}$ is $0$ for $(p_i,p_j)=(0,1)$ and $1$ otherwise. This choice of bases differs from the later normalisation $b_{ai}=0$ in \old.

For each pair compare the two parities on every common constituent. In $71$ pairs there is a difference. Each of these has exactly two common constituents $h,q$ with different parities on both, and all other pairs have equal parities wherever they meet. For a pair of the first kind $C_{ij}$ is a line projecting onto both coordinates. In the direction $i<j$ make its two entries equal by unit changes of bases. Indeed form the integer matrix with rows $e_{ih}-e_{jh}-e_{iq}+e_{jq}$, where $e_{ih}$ is the coordinate vector at the incidence $(i,h)$. Successively clearing an entry $1$ or $-1$ by integral row and column operations gives $71$ pivots. Thus the required multiplicative equations on the units have a solution. The line $C_{ji}$ is the orthogonal complement of $C_{ij}$ for the diagonal form with coefficients $d_h,d_q$ modulo $\pi$. This determines all the lattices on the self-dual projectives without using any maps through the other projectives.

For each diagonal with first component $q$, use the identity, $\pi^2 e_q$ and $\pi(e_h-d_h d_q^{-1}e_q)$ for the components after the second, lifting the coefficient of $e_q$ modulo $\pi$. These span (1) of \old\ since $\pi^2\mid\sum_{h\in S_i} d_h$ and the second coefficient can first be removed by subtracting a scalar multiple of the identity.

\paragraph{Restriction to $Q$.}
Let $Q=\langle x_0\rangle$ have order $11$, and set $K=\Norm_G(Q)/Q$.
By Appendix~\ref{app:period}, $\Cent_G(Q)=Q\times H$ with $H=M_{12}$, $H$ is normal in $\Norm_G(Q)$ and $K/H=C_{10}$. For $i=1,2,3,4,6$ let $L_i$ be a lattice with character $\chi_i$. The restrictions of these lattices to $Q$ are sums of copies of $\OO$ and $\OO Q$, and their Tate cohomology in degree $0$ restricts to the simple $H$-modules of dimensions $1,16,29,53,91$, respectively. Use the Brauer trees of that appendix starting at the leaves $5,7,20$. The three lattices corresponding to these leaves have simple self-dual reductions, vertex $Q$ up to conjugacy and trivial source. Indeed their traces at $x_0$ are $66,99,22$, respectively, so on restriction to $Q$ the only indecomposable summand other than $\OO Q$ is $\OO$ as proved there.

Tensor these three lattices with the lattices $L_i$ and project to the principal block. By the tensor identity for induction and the restrictions to $Q$ the products are summands of permutation lattices, with vertices contained in $Q$ up to conjugacy. The same holds for the principal projection of the symmetric square of the first leaf since $2$ is a unit. An indecomposable summand remains indecomposable on reduction, by lifting maps on the permutation lattice using orbit sums. By Brou\'e~\cite[Theorem~3.2(2)--(3)]{Broue85}, each nonprojective indecomposable summand has Brauer quotient an indecomposable projective over $kK$. By Brauer's third main theorem~\cite[Theorem~6.3.14]{Linck}, its restriction to $H$ belongs to the principal block. The restriction is a single projective cover, with character $\Phi_s$, of a simple
module of dimension $s$, by the calculation of the ten extensions
under \emph{Restriction to a cyclic subgroup and periods} in
Appendix~\ref{app:period}.

Write brackets for ordinary character sums. For $11$-regular $z\in H$ the Brauer character at $z$ of the quotient is the ordinary trace at $x_0z$, by passing to $z$-eigenspaces and discarding summands isomorphic to $\OO Q$. As in Appendix~\ref{app:period}, use the ordinary table in CTblLib~\cite{CTblLib} and take the classes of order $11|z|$ and centraliser order $11|\Cent_H(z)|$. All classes satisfying both conditions give the same values. Compare these vectors of values with the characters of $\Phi_s$ in the order $1,53,91,29,16$.

The self-dual indecomposable summands of vertex $Q$ used below have the following ordinary characters.
\[
\begin{array}{c|ccccc}
 s&1&53&91&29&16\\\midrule
 D_s^+ &[1,21,34]&[4,9]&[6,10]&[3,18]&[2,14]\\
 D_s^- &[9,32,91]&[10,21]&[9,18,22]&[10,14,36]&[14,18,31,63].
\end{array}
\]
The two signs distinguish the two self-dual choices over each $s$. Once one exists, duality acts by inversion on its ten twists, fixing just that choice and its twist by the character of order $2$. The calculation determines the character of $D_1^-$ at the end of this appendix and the other entries by ordinary scalar products and the values at $x_0z$.
\begin{itemize}\setlength\itemsep{2pt}
\item The principal block components of $5\cdot2,\ 7\cdot2$ are
$D_{53}^++D_{91}^++D_{16}^+$ and $D_{53}^++D_{91}^++D_{29}^+$,
respectively. In either product the reductions for each pair of
ordinary constituents have no composition factors in common with
the reductions for the other pairs. Hence each pair splits off
over $\OO$, since the quotient of its projection by its intersection
would otherwise give a common simple factor. Its values at $x_0z$
give one indecomposable projective character of $H$, and it
contains no projective character of $G$ as a summand. It is
therefore indecomposable.
\item For the symmetric square project the character $g\mapsto(\chi_5(g)^2+\chi_5(g^2))/2$. The result is
\[
 [1,2,4,4,9,9,9,10,10,14,14,18,21,21,22,34,36].
\]
This character contains no indecomposable projective character. The multiplicities of the $\Phi_s$ are $(1,3,1,1,1)$. The summand containing $\chi_1$ maps onto the trivial lattice by scaling an ordinary functional. Realise the reduction as a summand of $k[G/Q]$, by its vertex and source. The projection onto it followed by the surjection to $k$ is a nonzero multiple of augmentation, by transitivity. On the Brauer quotient this composite is still nonzero, since it is the same multiple of augmentation on the fixed cosets, which give $kK$. Thus the Brauer quotient of the summand has trivial head. The summand must contain $34$ as well. Otherwise the trivial constituent would split by disjointness of factors, since only $34$ besides $1$ here can contain the trivial simple. This would contradict the vertex of the trivial module.

For each $s$ enumerate ordinary characters whose multiplicities are
bounded by those in this character and whose values at $x_0z$ equal
$\Phi_s(z)$. Require $1,34$ for $s=1$ and exclude $1$ otherwise.
The list sizes are $3,10,3,5,2$. Taking the required numbers
from these lists with repetition gives a unique multiset with this
character as sum, namely the characters of
$D_1^+,D_{53}^+,D_{16}^+,D_{53}^-,D_{91}^-,D_{29}^-$, with
the character of $D_{53}^+$ counted twice. Only the character
of the sum of these two summands is needed.
The summand over $1$ and the
three summands $D_{53}^-,D_{91}^-,D_{29}^-$ occur singly and
are self-dual.
\item Tensoring $D_{53}^-,D_{91}^-$ with $L_2$ and projecting to the principal
block gives multiplicities $(0,3,3,1,1)$ and $(0,3,4,1,1)$.
Each product is self-dual. Hence the unique summands over $29,16$
are self-dual. They must be $D_{29}^-,D_{16}^-$ since $\chi_3$
and $\chi_2$ are absent. Subtract the character of $D_{29}^-$ from both
characters. Enumerating ordinary characters bounded by both
differences with values $\Phi_{16}(z)$ at $x_0z$ gives
\[
\begin{gathered}
[4,18,18,31,62],\quad [6,10,14,31,62],\quad [14,18,31,63],\\
[9,14,62],\quad [9,14,18,22,31,62].
\end{gathered}
\]
In the first case $4$ splits off since $P_{17}$ omits $18,31,62$. In the second, fourth and fifth cases $14$ splits off since neither $P_{15}$ nor $J_2$ meets the other constituents there. These splittings contradict indecomposability. This proves the last entry.
\end{itemize}

\paragraph{Shifts and tensor products.}
Let $\alpha:K/H\longrightarrow\OO^\times$ be the
Teichm\"uller lift of the character of the action by conjugation on
$Q$. The ten extensions of the simple $H$-module of dimension $s$ are obtained from one
another by twisting by the powers of $\alpha$. Starting at a
self-dual choice, duality inverts the twist. Hence the other
self-dual choice corresponds to $\alpha^5$. For $s=1$ use
this twist to define $D_1^-$. The claim is that
$\Omega^{10}D_s^+\simeq D_s^-$ and $\Omega^{20}D_s^+\simeq D_s^+$.

The Green correspondent of $D_s^+$ over $\Norm_G(Q)$ is the
inflation $W$ of the projective $\OO K$-lattice lifting its
Brauer quotient, by~\cite[(3.4)--(3.5)]{Broue85}. The argument
under \emph{Period and upper bounds} in Appendix~\ref{app:period}
applies to every such $W$, with $\gamma=\alpha$. Indeed after
induction to $G$ the only nonprojective summand is $D_s^+$,
and $\Omega^2 W\simeq\alpha W$ over $\Norm_G(Q)$. Inducing the
successive exact sequences and cancelling projective summands
therefore gives the choices corresponding to $\alpha^5 W$ and
$W$ after $10$ and $20$ steps, respectively.

The principal block components of $20\cdot4,\ 20\cdot3$ contain
both $D_s^+$ and $D_s^-$ for $s=53,91$, respectively. Indeed
their values at $x_0z$ are $2\Phi_s(z)$. As proved for the
leaf $20$ in Appendix~\ref{app:period} under \emph{Restriction
to a cyclic subgroup and periods}, tensoring by $\alpha^5$
fixes each of the resulting Brauer quotients and interchanges
the two indecomposable projectives in it. On the five pairs,
indexed modulo $5$ by twisting from the pair of self-dual
choices, duality acts as $j\mapsto-j$. Only this pair is fixed,
as required by self-duality of the products.

Use the following walks on the Brauer trees, tensoring the corresponding lattices by the
indicated $L_i$ and projecting to the principal block. Write $q_i$ for the resulting
ordinary character at position $i$ starting at $0$.
\[
\begin{array}{c|l}
L_3,L_4&20,24,38,46,49,[41,42]\\
L_2&5,116,134,137,130,99,130,117,92,30,23,\\
   &\qquad 30,92,117,130,100,130,137,134,116,5
\end{array}
\]
At $130$ the edges to $137,117$ are opposite in the cyclic ordering. Indeed duality reverses that ordering, fixes the two edges and interchanges the two remaining edges. Thus the second walk is determined up to interchanging $99,100$. In block $2$ the exceptional multiplicity is $1$. In the description of Green's walk in Hiss and Lassueur~\cite[\S 3.5]{ar190807833}, each module encountered at a vertex is uniserial, with factors the incident edges in cyclic order ending at the edge just traversed. The projective cover uses the edge at its head. The kernel is the uniserial module at the other end of that edge with this edge in its socle, by the description of the two uniserial submodules with common socle in the projective cover. This applies also when one vertex is a leaf. Starting with the simple module corresponding to the leaf thus gives the stated walk on reduction. Subtracting the current character from the two vertex characters of the corresponding projective cover gives the next ordinary character integrally. In the first walk the same argument applies up to the exceptional vertex, where subtraction gives both exceptional characters.

Tensoring and projection preserve exactness and projectives, so $q_i$ contains the syzygies in the minimal resolutions of all the initial summands with only additional projectives. In particular, whenever both $q_i$ and $q_{i+1}$ occur in the table, for each of these summands $B_i\le q_i+q_{i+1}$, since $B_i$ is a summand of the intervening projective.

\paragraph{Calculation for the self-dual projectives.}
The projective covers at the first step are $J_1+13,\ 17,\ 16,\ J_2$ for
$D_1^+,D_{53}^+,D_{91}^+,D_{16}^+$, and $10,\ 5+14,\ 5+6+15$
for $D_{53}^-,D_{91}^-,D_{16}^-$.
Each reduction is indecomposable and not simple, so its socle lies in its radical. The module and its composition factors are self-dual. Hence only repeated factors can occur in the head, each at most once by the decomposition matrix. For $D_{16}^-$ the repeated factors include one additional possibility, the head of $P_{19}$. But $D_{16}^-$ is the tenth syzygy of $D_{16}^+$, and $q_{10}+q_{11}$ on the second walk omits $\chi_3$. Requiring every ordinary constituent of the quotient in the projective cover forces all listed summands except $P_6$. Omitting $P_6$ in the last case would leave $P_5+P_{15}$. The kernel would split into nonzero parts on the two summands by saturation, since their characters have no common constituent, contrary to indecomposability.

To normalise the initial maps use the argument under
\emph{Computing covers} in Appendix~\ref{app:last}. The common
constituents are $34$ for $J_1,13$, $22$ for $5,14$, and $31,63$
along $5,6,15$. Each pair meets on a single constituent, with
exponent $1$ in both directions. Separating the summands there
would leave nonzero kernels on both sides, since both sides
have constituents absent from the quotient. Thus the two entries have equal valuation, so
make all nonzero coefficients $1$ successively along each path.

Use the procedure there on the $39$ self-dual projectives. For
$P\to V_0$ sum the ordinary coordinates in $\Hom(P_i,P)$
over the summands of $P$ at each constituent of $V_0$, and
compute the kernel over $\OO$ before reducing. Thereafter
work over $k$, taking at each step a basis of the maps to the
kernel modulo precomposition by radical maps. For composition
multiply coordinates, pair with the opposite basis and divide
by $\pi^2$ before reducing. Solve using the invertible matrix of the
pairing. As proved there, the multiplicities obtained are upper
bounds. When the cover uses only these projectives the calculation gives
its restriction and that of its kernel.

Here are the terms used. $B_i$ is indexed from the indicated sign.
A bracket around the last term indicates only an upper bound on its
summands which are self-dual.
\[
\begin{array}{c|lllll}
 &0&1&2&3&4\\\midrule
53^+&17&J_{32}&26,J_{91}&9,28,31&8,22,24\\
53^-&10&4&3&25&21,31\\
91^+&16&11&2&&\\
91^-&5,14&20&7&25&21,23\\
16^+&J_2&3,21,23&[2,18,24,25,30,J_{119}]&&\\
16^-&5,6,15&4,12,20&3,7,11,J_{32}&2,18,25,26,J_{91},J_{96}
 &[3,9^2,21,23^2,28,31,J_{73}]
\end{array}
\]
The first walk omits all six constituents which occur on just one of the six projectives in the three dual pairs and on no other projective. The second has $71,72$ only at positions $3,17$, once each there, and $44,45$ once each at opposite positions $5,15$. For one of the six projectives to occur in $B_i$ its character must have a constituent in common with $V_i$ and be bounded by $V_i+q_{i+1}$, since $B_i=V_i+V_{i+1}$. For the second walk these conditions exclude all six at $1,11,12,13$, and leave just $T,t$ as possibilities at $2$. For example the ordinary constituents of $V_2,V_{13}$ are respectively
\[
 \{93,112,162,168,174,175,183,189\},\qquad
 \{68,78,91,93,96,112,131,158,162,172\},
\]
neither containing any constituent of $X$ or $x$. These conditions apply successively, computing each new $V_i$ by subtraction only after the preceding cover is known. This gives all terms outside brackets without computing the maps through the six projectives.

\paragraph{Bounds for the period of $16^+$.}
Until the complete periods are calculated, take $V_0=D_{16}^+$ and use indices modulo $20$. Work over $k$ for the next two arguments. For a $kG$-module $M$ write
\[
 c_i(M)=\dim_k\st(V_i,M),\qquad c(M)=\{i:c_i(M)>0\}.
\]
By adjunction in the stable category under \emph{Trivial source lattices}
in Appendix~\ref{app:last}, $c_i(M)$ counts the composition
factors of $\widehat{\mathrm{H}}^i(Q,M)$ isomorphic to the head of the
Brauer quotient of $V_0$. In particular $c_i(S)$ for a simple
module $S$ counts its projective cover in $B_i$.
Write $I_j=\{j,19-j\}$ modulo $20$. The last row of the
Cartan matrix for the principal block of $H$ is $(0,0,0,1,3)$, so
$c(D_s^\pm)$ is empty for $s=1,53,91$ and is contained in
$I_0\cup I_{10}$ for $s=16,29$, as under \emph{Constituents
of small index and degrees of Tate cohomology} in that appendix.

Apply the two arguments there, using composition factors and
exactness, in the order of the table of bounds for $V_i$ in that appendix. Use
the complete matrix here and exclude degrees by the covers
just computed and their duals. This gives the upper bounds
in that table. For example the projectives other than
$6$ with a constituent in common with $P_5$ are $5,14,19,20$. For the head of $P_6$
take the degrees adjacent to $I_{10}\cup I_{11}$ and remove
the excluded degrees, leaving $I_{10}$. For the heads of
$P_2,P_{18}$ the bound is $I_{13}$, so $B_2$ contains neither.
Also
\[
 \st(V_{17},V_2)\simeq\st(V_{15},V_0)=0
\]
since $15\notin I_0\cup I_{10}$.

\paragraph{Removing $J=J_{119}$ from $B_2$.}
Work again over $\OO$. Set $I=P_3,\ D=P_{23},\ A=P_{21}$. For the three components of $B_1\to J_2$ choose maps attaining the minimum exponents on $77,162$, on $162,189$ and on $181,189$, respectively. Each pair has quotient of length $1$ on both components. These maps land in $V_1$ since the quotient $V_0$ omits all the common constituents, and each generates the corresponding space of maps to $V_1$ by (1) of \old, using a third coordinate of the source to satisfy the congruence. Thus the three maps give a cover since the head multiplicities are already known.

Write $F=P_2+P_{18}+J$. Choose maps attaining both minima on the following pairs into $I+D+A$, with zero components to $A$.
\[
\begin{array}{c|cc}
  & I & D\\\midrule
 2 &93,162&162,168\\
 18&93,162&162,175\\
 J &&168,175 .
\end{array}
\]
The only cancellation needed for the image to lie in $V_2$ is at $162$. On this component the forms on $I,D$ have valuation $1$ and $P_2,P_{18},J_2$ have valuation $0$ in the normalisation for the self-dual projectives. Both routes from each of $P_2,P_{18}$ to $J_2$ therefore have exponent $1$. Multiplying one of the two maps in each of the first two rows by a unit gives the cancellation. Denote the resulting map by $\phi:F\to V_2$.

There is a diagonal isomorphism $\delta:F^\vee\to F$ with $\phi\circ\delta\circ\phi^\vee=0$. Indeed, compose each of the three maps to $I+D+A$ with its adjoint to obtain three endomorphisms of $I+D+A$. The nonzero diagonal entries on $I,D$ have valuation $1$ by the choice of maps and adjunction. At $162$ the maps into $I+D$ have image on the same line, with the ratio of the two coordinates a fixed unit by cancellation. The scalars of the forms on $I,D$ have the same valuation there. Thus the two diagonal entries on that component are in a fixed ratio given by a unit as well.

Read the entries at $93,162$ on $I$ and at $168,175$ on $D$. After division by $\pi$ and reduction they satisfy two independent equations by (1) of \old, since the equation for $I$ alone involves $93$ and that for $D$ alone involves $175$. The three vectors have supports
\[
 \{93,162,168\},\qquad\{93,162,175\},\qquad\{168,175\}.
\]
They are pairwise independent in a space of dimension $2$, so a dependence has three nonzero coefficients. Lift these coefficients to units. On each of the four components the remaining error is divisible by $\pi^2$. Cancel it by changing one coefficient there by a multiple of $\pi$, using a nonzero entry of valuation $1$. These changes are independent by (1), since its congruence can be satisfied using the other coordinates $68,78,119$ of $P_2,P_{18},J$, respectively. This gives the required isomorphism after using the self-dualities. At $162$ the products all factor through the same line and its dual, so the diagonal computation kills the entire product there. All other constituents of $V_2$ have multiplicity $1$.

Lift $\phi$ to $\Psi:F\to B_2$ through the cover $p:B_2\to V_2$. Suppose $J$ occurs in $B_2$. All maps $J\to V_2$ come from the pair $168,175$ into $D$, so the component of $\phi$ from $J$ generates them by (1) using the coordinate at $119$. Maps to the head lift by projectivity. Hence the simple head of $J$ occurs exactly once in the head of $V_2$ and the indicated map is nonzero on this quotient. Thus the component of $\Psi$ at $J$ is a unit. On reduction the map
\[
 S=\bar\Psi\circ\bar\delta\circ\bar\Psi^\vee:
       \bar B_2^\vee\longrightarrow\bar B_2
\]
is outside the radical of the category of projective modules. The two other contributions to the component at $J$ factor through different indecomposable projectives.

But $\bar p\circ S\circ\bar p^\vee=0$. Thus $\bar p\circ S$ factors through the dual quotient $q:\bar B_2^\vee\to\bar V_3^\vee\simeq\bar V_{17}$. The induced map to $\bar V_2$ factors through a projective by the Tate vanishing. Lift that projective factor through $\bar p$ to get $a:\bar V_3^\vee\to\bar B_2$ with $S-a\circ q$ landing in $\ker\bar p$. By minimality, this kernel is contained in the radical of $\bar B_2$. Also $q^\vee\circ a^\vee$ has image in the radical since $q^\vee$ is the kernel inclusion. Duality preserves the radical of the category of projective modules, so $a\circ q$ too is radical. This contradiction excludes $J$.

\paragraph{Naming the first two pairs.}
Only $T,t$ can now contribute $93$ in $B_2$ by the upper bound on the self-dual summands and the walk. For this paragraph use $T,t$ for the pair before fixing its order. At $93$ the valuations of the forms on $P_2,P_4$ are $0$ and those on $I,P_{11}$ are $1$. Normalise both directions between $P_4$ and each $S=T,t$ to exponent $1$. This is possible since $93$ is their only common constituent, so the two exponents sum to $2$. Adjunction gives $p_S=0$ in this normalisation.

In the period starting at $53^-$, all maps $S\to P_4$ lift through $I\to P_4$ since $V_1(53^-)$ misses $93$. The triangle inequality and the lift give $b_{S4}=b_{SI}+b_{I4}$, so $b_{SI}=0$. Similarly all maps $S\to P_{11}$ lift through $P_2\to P_{11}$ in the period starting at $91^+$, giving $b_{S,2}=b_{S,11}$ since $b_{2,11}=0$. Applying adjunction also to $S^\vee$ gives $b_{11,S}=b_{2,S}+1$. The only common constituent of $S,P_{11}$ is $93$, hence $b_{S,2}+b_{2,S}=1$. Now $b_{S,2}=b_{2,S^\vee}$, and $b_{2,S}\ge b_{4,S}-b_{4,2}=0$. Name $T$ by $b_{2,T}=0$.

Lift the component of $\phi$ from $P_2$ through $B_2$. The minimum exponent into $I$ at $93$ is $0$. Only a route through $T$ can attain it, and its component to $I$ has exponent $0$. The composite through this summand lands in $V_2$. Its component into $I$ also attains the minimum at $162$ by the congruence on $93,162$. Cancellation forces the component into $D$ to attain the minimum there, hence also at $168$ by the congruence on $162,168$ for $P_2,D$.

In degrees $2,3$ only $T,t$ can contribute at $93$. Apply
$\Hom(P_4,-)$ on reduction as in the proof of (7) under
\emph{Constituents of small index and degrees of Tate cohomology}
in Appendix~\ref{app:last}. The map in degree $2$ has rank $1$
and is nonzero on $T$ since the composite into $I$ has exponent
$1+0=1$, the minimum for a map supported at $93$ alone.
The inequality $b_{Tt}\ge b_{2,t}-b_{2,T}=1$ and minimality
exclude a boundary with nonzero projection onto a copy of $t$.
Thus $T$ occurs once in each of $B_2,B_3$, and $t$ in neither,
by exactness and the walk. Both are absent from $B_4$.

At position $5$ of the second walk exactly one constituent of index at most $112$ occurs, one of $44,45$, once. It cannot belong to a projective summand since $73$ is absent. The fifth syzygies at $53,91$ omit both constituents, by subtraction at degree $4$ for $D_{53}^-,D_{91}^-$ and duality. Thus the constituent occurs in $V_5$ and determines the choice of $R$. It is absent from $V_4,V_6$ by the walk. Consequently $R$ occurs once in $B_4,B_5$ and its dual $r$ once in $B_{14},B_{15}$. Neither occurs in degrees $2$ or $3$.

\paragraph{Two further common constituents.}
At $73$ the only possibilities in $B_3,B_4$ are $G_0=J_{73}$ and $R$ by the bounds on $c(S)$ and the walk. Both $V_3,V_5$ omit $73$, by the bound on $B_2$ and by the walk. Thus $B_3$ must contain $G_0$ since $B_4$ contains $R$ and $B_3$ does not.

To bound the multiplicity, the only possible targets of maps from $G_0$ to $B_2$ are $P_{30}$ on $148,168$ and $T$ on $168$. The component into $T$ is determined by cancellation in $D$ at $168$, since the component from $T$ to $D$ is nonzero there by the preceding composite from $P_2$. Thus $P_{30}$ must occur since $G_0$ occurs in $B_3$. Every map to $P_{30}$ can be corrected in this way. Indeed $G_0,D$ meet only at $168$ and the two steps through $P_2$ both have quotient of length $1$ there. Thus the sum of their least exponents equals the least exponent of a map $G_0\to D$. The second minimum is attained through $T$ as proved above. Thus the composite from $G_0$ through $P_2$ and $T$ attains the minimum at $168$, so maps through $T$ suffice for the correction. Hence $\Hom(G_0,V_3)$ is cyclic over $\End(G_0)$ by projection onto the pair $148,168$ for $P_{30}$, using $73$ for the congruence in (1). It follows that $G_0$ occurs just once in $B_3$.

The multiplicity of $73$ in $B_4$ is $1$, accounted for by $R$. Its multiplicity in $B_5$ is also $1$ since it occurs once in $V_6=V_{14}^\vee$. This excludes $G_0$ in both terms. At $119$ the remaining possibilities in $B_4$ are $R,J$, and in $B_5$ only $R$ remains by the bound on $B_{14}$.

\par
\paragraph{The length of the quotient for $R,J$ at $119$.}
Write $d_5=i\circ p:B_5\to V_5\to B_4$. At $119$ the multiplicity in $V_5$ is $1$ since $V_6$ misses it. Thus $B_5$ has only $R$ on this component and $B_4$ has $R$ and possibly copies of $J$. Write $h$ for the constituent among $44,45$ in $R$. For a rational endomorphism $z$ of $V_5$,
\[
 z\text{ preserves }V_5\quad\Longleftrightarrow\quad
 i\circ z\circ p\text{ is integral},
\]
by surjectivity of $p$ and saturation of $i$. The $R,R$ component of $d_5$ is radical so all its entries are divisible by $\pi$. Its entry at $h$ has valuation exactly $1$. Otherwise the projection onto $h$ alone would be integral by (1) of \old, splitting $V_5$, which also contains $119$.

Suppose the maps from $R$ to $J$ split at $119$. Keep the entry of $d_5$ there, multiply its entry at $h$ by $a\in\OO$ and set all others to $0$. Choose $a$ so that the $R,R$ component satisfies (1), since the entry at $h$ divided by $\pi$ is a unit. The components into $J$ are integral by the assumed splitting. Thus $V_5$ admits an integral endomorphism with scalars $1,a$ at $119,h$ and $0$ elsewhere. If $a$ is a nonunit, the factor $z-1$ is coprime over $\OO$ to $z(z-a)$, so a polynomial in this endomorphism projects onto $119$. If $a$ is a unit, $z$ is coprime to $(z-1)(z-a)$, giving the projection onto the two components. Both projections are proper. Indeed $V_0$ has degree $0$ modulo $11$, hence so does $V_5$ by successive subtraction, whereas $d_h+d_{119}\equiv7+8\not\equiv0\pmod{11}$. This contradicts indecomposability. The quotient at $119$ therefore has length $1$.

\paragraph{The two paths at $93$.}
Each of $4\to2\to R$ and $4\to18\to R$ attains
the minimum for maps from $4$ to $R$ at $93$. Duality and
the table determine $B_6,V_6,B_7$ from $B_{13},V_{14},B_{12}$.
The bound on $c(S)$ for the head $S$ of $P_3$ excludes $P_3$ in $B_5$, so $P_4$ meets only
$R$ there. Apply the argument for the two components
$Q',B'\to R$ in degree $6$ in the proof of (7) of
Appendix~\ref{app:last}, with $Q'=P_2$, $B'=P_{18}$.
Indeed $V_6$ misses $68,78$, and only $P_{11}$ contributes
there in $B_7$. The resulting vector in $\Hom(P_4,B_6)$ on
reduction has both entries nonzero and is killed by
$\Hom(P_4,d_6)$, of rank $1$ since
$\sum_{h\in S_{P_4}}[V_6:h]=1$. Thus both coefficients
are nonzero, proving the assertions.

For the remaining factorisations the last column gives possible intermediate summands of $B_{i+1}$ at the specified components for each target in $B_i$. Write $d_{i+1}:B_{i+1}\to B_i$ for the differential. A component through a copy of the target cannot attain a minimum, by minimality of the differential.
\[
\begin{array}{rl|l|l|l}
s&i&h&\text{target}&\text{in } B_{i+1}\\\midrule
16&1&\text{all shared}&3,21,23&25,T,24,30\\
 &3&73,93&T,G_0&R\\
 &13&168,175,194&2,18,26&r,9,21,23,28,31,G_0\\
91^-&3&162&25&21,23\\
53&14&169,192,194&21,31&8,22,24
\end{array}
\]
Here $V_3$ at $16$ is bounded by subtracting $V_2$ from the upper bound $25+T+24+30$ on $B_2$. For the first line consider every constituent of each target. On each line take a target $j$, a specified constituent $h$ of $j$ absent from $V_i$ or its indicated upper bound, and a source $l\ne j$ containing $h$ and not in the last column. Require
\[
 b_{lz}(h)+b_{zj}(h)=b_{lj}(h)
\]
for some listed $z\ne j$ containing $h$ whenever either $S_l\cap S_j$ contains no constituent of $V_i$ or of its indicated upper bound or $b_{lj}(h)+b_{jl}(h)=2$. Indeed in the first case every map $l\to j$ has zero composite to $V_i$. In the second a map supported only at $h$ attains the minimum and has zero composite. Such maps lift through $d_{i+1}$ by projectivity. For the later rank calculation at $53$ use $V_{17}=V_3^\vee$ with constituents $158,159,172,192,194$.

For the second walk use the same two conditions as in the calculation
with the self-dual projectives. Each summand of $B_i$ has a constituent
in common with $V_i$, and $B_i\le V_i+q_{i+1}$. For
$i=1,2,11,12,13,14$ the possibilities among the projectives in the three dual pairs are respectively
\[
 \varnothing,\quad \{T,t\},\quad\varnothing,\quad\varnothing,
 \quad\varnothing,\quad\{r\},
\]
using the name $r$ fixed above. The first four steps of the
resolution of $D_{16}^-$ through $B_{13}$ therefore give $V_{14}$
exactly, irrespective of the head of $V_{14}$. Both $V_{14}$
and $q_{15}$ miss $89,90$, although $q_{14}$ contains two
copies of each. In particular neither $X$ nor $x$ can contribute $194$ at this step.

For the rank calculation at $53$, duality gives
$B_{16}=B_3^\vee,\ B_{17}=B_2^\vee,\ V_{17}=V_3^\vee$.
For $Z=X,x$ the rank on applying $\Hom(Z,-)$ to
$d_{17}$ modulo $\pi$ is exactly
$\sum_{h\in S_Z}[V_{17}:h]=2$, from $192,194$.
Indeed the inclusion of $V_{17}$ into $B_{16}$ and the
surjection from $B_{17}$ give split exact sequences of
$\OO$-modules on applying $\Hom(Z,-)$, since the quotients are lattices over $\OO$. For each target summand $j$ a component on which no path attains the minimum gives zero residue in the projection of $L_{Zj}$. Each such coordinate that splits off reduces the rank bound by $1$. On the components where the quotient has length $1$ the residues lie in $C_{Zj}$, whose projection onto each coordinate is surjective. Thus if even one of these components is missed, the residues lie in a proper subspace of $C_{Zj}$. This reduces the bound by at least $1$ more, since reduction of the target lattice maps onto the direct sum of the residues on the coordinates which split off and $C_{Zj}$. The deductions add across target summands. No ranks in the resolution at $1$ are used.

Only a subset of the factorisations is needed in \old. If instead the calculation uses all $45$ projectives as possible sources and imposes all the factorisations just specified, including the two paths through $P_2,P_{18}$ at $93$, and the length condition at $119$, the enumeration in \old\ gives the following counts after removing all cases in which a cycle of exponent sum $1$ has no possible second occurrence. At $73,119,93,162,168,175$ the counts are $2,9,1,453,227,139$ with one simultaneous solution. At $169,192,194$ they are $17,37,2$ with $22$ solutions before the rank bound and two afterwards. The calculation below compares the choice of $X$ made in \old\ using maps to $P_{24}$ with $B_3$.

\paragraph{Recovery of the four periods.}
Use now the multiplication obtained in \old. For $s=1,16,53,91$ and $V_0=D_s^+$ repeat the calculation of the first kernel over $\OO$ and the successive projective covers, using all $45$ projectives.
Only the initial cover of $D_1^+$ has two summands. At their common constituent
$34$ the valuations of the forms on $P_{13}$ and $J_1$ have parity opposite to that of $P_1$,
so both are $1$ in the normalisation of \old.
Thus it is still possible to take the initial nonzero coefficients to be $1$.
For a product with coordinates $u_h$ paired with a vector with coordinates $v_h$, divide $\sum_h d_hu_hv_h$ by $121$, where $d_h=\chi_h(1)$, and reduce the quotient modulo $11$. The following table gives $B_i$ for $0\le i\le9$. Commas denote direct sums and superscripts denote multiplicities.
\begingroup\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|llll}
 i&s=1&s=16&s=53&s=91\\ \hline
 0&13,J_1&J_2&17&16\\
 1&1,11,r&3,21,23&J_{32}&11\\
 2&2,18,r,t&24,25,30,T&26,J_{91}&2\\
 3&23,J_{73},t^2&21,23,29,31,J_{73},T,X&9,28,31&23,J_{73}\\
 4&27,30^2,t&8,22,24,27,30,J_{119},R,X&8,22,24&27,30,J_{119}\\
 5&3,21^2,23,29&9^2,21,23,28,31,R&21,31&21,23\\
 6&8,12,24,25&2,18,25,26,J_{91},J_{96}&25&25\\
 7&6,7,9,31&3,7,11,J_{32}&3&7\\
 8&20,26,J_{96}&4,12,20&4&20\\
 9&14,J_{32}&5,6,15&10&5,14
\end{array}
\]
\endgroup
The other ten terms are $B_{19-i}=B_i^\vee$. The ordinary characters of the syzygies follow from $V_{i+1}=B_i-V_i$, starting with the characters of $D_s^+$. In particular $D_1^-$ has character $[9,32,91]$. The terms computed with all projectives agree with the earlier exact terms and satisfy the bounds on the self-dual summands. Degree $17$ at $1$ gives $2,18,R,T$, and degree $3$ at $16$ contains $X$. This distinguishes the projectives within the dual pairs up to simultaneous renaming of the corresponding conjugate ordinary characters.
\par\endgroup

\clearpage\section{The integral basic algebra}\label{app:order}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\rad\relax\newcommand\rad{\operatorname{rad}}
\let\proj\relax\newcommand\proj{\operatorname{pr}}
\let\rr\relax\newcommand\rr{\mathrm{r}}
\noindent
This appendix determines the integral basic algebra of the principal block of $\mathbb{M}$ at $11$ using Appendix~\ref{app:syzygy}. The description of the lattices and the parity equations below use only the decomposition matrix of Appendix~\ref{app:mat}, the ordinary degrees and duality. The growth argument and the short parts of the resolutions in Appendix~\ref{app:syzygy} give the further conditions used here. The calculation of the four complete periods uses the resulting order.

Let $\OO=W(\overline{\mathbb{F}}_{11})$, with fraction field $K$,
residue field $k$ and $\pi=11$. Here $v_\pi(|\mathbb{M}|)=2$.
Write $S_i$ for the set of ordinary constituents occurring in column $i$.
Each of the rows in the following three pairs occurs in a single column.
The three dual pairs of columns corresponding to rows $44,45$, $71,72$ and $89,90$
are denoted by $R,r$, $T,t$ and $X,x$, respectively.
The remaining $39$ projectives are self-dual and their characters are real-valued.
Within each dual pair the degrees on the two specified constituents are equal and the remaining entries of the columns agree. Use the smaller index for the capital letter in numerical calculations, allowing simultaneous exchange of those two indices and their columns. In the first two pairs take $R,T$ to be the projectives occurring respectively in degrees $5$ and $2$ of the period at $16$, as in Appendix~\ref{app:syzygy}. The choice of $X$ is specified below.
In lists of projectives the integer $i$ denotes $P_i$.

\paragraph{The lattices.}
The basic algebra splits over $K$. Indeed the lifted projective characters are Galois invariant, and the $50$ rows of the decomposition matrix are distinct. Thus every ordinary character in this block is fixed. Its central idempotent cuts out in a projective where it occurs a $K$-representation which is absolutely simple by multiplicity $1$. For each occurrence of an ordinary constituent choose an isomorphism from the corresponding simple $K$-module to the summand in the projective. Write $\Hom(i,j)$ for maps between the corresponding projectives. Then $L_{ij}=\Hom(i,j)$
is a full lattice in $K^{S_i\cap S_j}$. Multiplication
is coordinatewise, with $0$ in missing coordinates. Apply
Lemma~\ref{lem:orderpair} to the lifted primitive idempotents
for these projectives. All $d_h=\chi_h(1)$ are units. Multiplying
the coefficient of the identity by the unit $|\mathbb{M}|/\pi^2$
gives the perfect pairing on $L_{ij}$ and $L_{ji}$
\[
             (u,v)\longmapsto \pi^{-2}\sum_h d_hu_hv_h.
\]
Then $\pi^2\mid\sum_{h\in S_i}d_h$ and
\[
 L_{ii}=\OO\mathbf1+\pi\{u\in\OO^{S_i}:\textstyle\sum_h d_hu_h
                                  \equiv0\bmod\pi\}.
 \tag{1}
\]

For $i\ne j$ let $b_{ij}(h)$ be the valuation of the projection
of $L_{ij}$ to the coordinate $h\in S_i\cap S_j$. Its subideal
given by maps supported only at $h$ has exponent $2-b_{ji}(h)$.
The quotient has length $2-b_{ij}(h)-b_{ji}(h)\in\{0,1\}$.
For length $0$ the coordinate splits off. On the remaining
coordinates divide by $\pi^{b_{ij}(h)}$ and take residues.
The resulting space $C_{ij}$ determines the lattice on these
coordinates, since the original lattice contains all multiples of
$\pi^{b_{ij}(h)+1}$ supported at $h$ before division.
By the lemma $C_{ji}$ is the orthogonal complement of $C_{ij}$
for the diagonal form with weights $d_h$ modulo $\pi$.
Both spaces project onto every coordinate, so neither contains
a nonzero vector supported on just one coordinate.

\paragraph{Valuations of the forms.}
On each common ordinary constituent choose a nondegenerate invariant form. The ordinary character is self-dual, since the two entries in each dual pair agree on every such row and all the rows are distinct. Choose perfect invariant pairings of each projective with its dual and let $p_i=p_i(h)$ be the valuation of the scalar on the one-dimensional multiplicity space relative to the ordinary form.
$p_{i^\vee}=p_i$ by using transposed pairings.
Adjunction yields
\[
 b_{j^\vee i^\vee}=b_{ij}+p_j-p_i .
\]
For two self-dual projectives the valuations consequently have different parities exactly on components with $b_{ij}+b_{ji}=1$. Adjoint maps give isomorphisms between the two residue spaces for this pair, so they have equal dimension. Since they are orthogonal complements, the number of such components is even. Thus for each pair of distinct self-dual projectives
\[
 \sum_{h\in S_i\cap S_j}\bigl(p_i(h)-p_j(h)\bigr)\equiv0\pmod 2.
\]
Every constituent common to two columns occurs in a self-dual projective by the matrix. Scale the ordinary form to set $p_a=0$ at the first such projective $a$ on each component. For the $39$ self-dual projectives this gives $109$ remaining variables and elimination modulo $2$ gives rank $108$. The growth argument in Appendix~\ref{app:syzygy} excludes the zero solution without using $R,r,T,t,X,x$.

On each common component rescale the bases of the multiplicity spaces for all $i\ne a$ by powers of $\pi$ so that $b_{ai}=0$. For a self-dual $i$ this changes $p_i$ by an even number. Applying adjunction to $a\to i$ and $a\to i^\vee$ gives
\[
 p_i=b_{i^\vee a}=b_{ia}\in\{1,2\}\qquad(i\ne a).
\]
On self-dual projectives $p_i$ is thus fixed by parity. Between distinct self-dual projectives other than $a$, $b_{ij}=\mathbf1_{p_i\ge p_j}$. Composition of maps attaining their minima on the component gives the triangle inequality
$b_{ik}\le b_{ij}+b_{jk}$. Using $a$ as an intermediate vertex and applying the inequalities also to routes to and from $a$ gives
\[
           \max(0,p_i-p_j)\le b_{ij}\le p_i .
\]
For the enumeration it is useful to work with the following integers. On a
fixed component write
\[
       \delta_{ij}=2b_{ij}+p_j-p_i.
\]
The integers $\delta_{ai},\delta_{ia}$ both equal $p_i$,
whereas $\delta_{ij}$ and $\delta_{ji}$ need not in general
agree. These integers are unchanged by reversing an edge and dualising
both ends. They satisfy the triangle inequalities, and for $i\ne j$
\[
 \begin{gathered}
 |p_i-p_j|\le\delta_{ij}\le p_i+p_j,\qquad
 \delta_{ij}\equiv p_i+p_j\pmod 2,\\
                  \delta_{ij}+\delta_{ji}\in\{2,4\}.
 \end{gathered}
\]
Conversely $b_{ij}=(\delta_{ij}+p_i-p_j)/2$ is integral under these conditions and satisfies the stated bounds. For distinct self-dual projectives both $\delta_{ij}$ and $\delta_{ji}$ are $1$ if the parities differ and $2$ otherwise. For each dual pair on the component take $p_i=p_{i^\vee}$ equal to $1$ or $2$. Enumerate the two directed values within the pair and the values in both directions between $i$ and each self-dual projective. Adjunction determines those for $i^\vee$. Between two dual pairs $i,i^\vee$ and $j,j^\vee$ it suffices to choose both directions on $ij$ and $ij^\vee$. Impose the triangle inequalities once the three sides have been chosen. This exhausts the possibilities.

\paragraph{An order with the same decomposition matrix.}
Keep (1) and replace every off-diagonal lattice by
$\pi\OO^{S_i\cap S_j}$. This gives a different symmetric
order with exactly the same decomposition matrix and the same permutations of the rows and columns under duality.
Indeed products of two off-diagonal maps are divisible by $\pi^2$, the trace is still perfect, and transposition together with the dual permutations of projectives and ordinary characters gives the involution. The map to $k^{45}$ given by the diagonal residues has nilpotent kernel after reduction. Every product of three elements of the kernel has coordinates divisible by $\pi^3$, hence lies in $\pi$ times the order by (1). Thus these residues give the $45$ simple modules. The generic simple modules have the same dimensions at the primitive idempotents, giving the same decomposition numbers. In every off-diagonal position the product of two radical elements vanishes on reduction. Consequently all $947-185=762$ off-diagonal basis vectors contribute arrows, whereas the order computed below has just $144$ arrows in total. In particular, in this alternative order the kernel of the projection of $P_{17}$ onto the constituents $4,9$ has, on reduction, two independent maps from $J_{32}$ on $32,96$. Both survive in the head since no radical product contributes. For the Monster the next cover in the resolution of $D_{53}^+$ is $J_{32}$ with multiplicity $1$.

\par
\paragraph{Necessary conditions.}
Write $d_{i+1}:B_{i+1}\to B_i$ for a minimal differential and set $b_{ii}=0$. On a directed cycle of distinct projectives the sum of the $\delta$'s is twice the sum of the exponents. On every common component the exponent sum is at least $1$ by the triangle inequalities and the lower bound for opposite maps. If the sum of the $\delta$'s is $2$ on one component, it must be $2$ on at least one further component. Otherwise take maps attaining the minimum at the first component. Their product has valuation $1$ there and at least $2$ everywhere else, contradicting (1). Apply this for cycles of lengths $2$ and $3$, with both orientations of every triangle.

Consider a path $i\to z\to j$ at $h$ for which the three
projective characters contain $h$ and $\delta_{iz}+\delta_{zj}=\delta_{ij}$
there. The same equality holds with $b$ in place of $\delta$.
It suffices to impose the following $10$ conditions on paths. When two
choices for $z$ are listed on a line at least one suffices.
The degree is the index $n$ of the target term $B_n$, except
on the last two lines which specify the two paths separately.
\[
\begin{array}{c|cc|ccc}
 h&s&n&i&z&j\\\midrule
73&16&3&J_1&R&J_{73}\\
93&16&1&11&T&3\\
93&16&3&4&R&T\\
162&91^-&3&T&23&25\\
194&16&13&X,x&9,31&26\\
194&53&14&X,x&22,24&31\\\midrule
93&16& &4&2&R\\
93&16& &4&18&R
\end{array}
\]
The entry $X,x$ in the source column imposes a condition for each of the
two projectives separately. For each of the first six lines take the
summand $j$ of $B_n$. On the first line $S_i\cap S_j=\{73,119\}$ and both constituents are absent from $V_3$ since they are absent from $B_2$. On each other line the sole common constituent is $h$, absent from $V_n$ for the stated period. Thus every map from $i$ into this summand lifts through $B_{n+1}\to B_n$ by projectivity. A component through another copy of the target cannot give the minimum by minimality of the differential. The lists in Appendix~\ref{app:syzygy} leave just the indicated choices of $z$ on the given component. In particular at $194$ only $9,31$ in the upper bound for $B_{14}(16)$ contain this constituent. The last two lines follow from applying $\Hom(P_4,-)$ to consecutive differentials in that appendix.

There are two further conditions. First $R,J_{119}$ have a quotient of length $1$
at $119$. Second, for each $Z=X,x$ in the period at $53$,
the rank of $\Hom(Z,d_{17})$ on reduction is $2$. For each
target summand $j$ of $31+9+28$, start with the upper bound
$|S_Z\cap S_j|$. Consider the components on which no path through
$26$ or $J_{91}$ attains the minimum. Subtract $1$ for each
such component that is split and $1$ more if at least one such component
satisfies $b_{Zj}+b_{jZ}=1$.
The reason these deductions can be added is given under
\emph{The two paths at $93$} in Appendix~\ref{app:syzygy}.

\paragraph{Enumeration.}
The ordinary constituents of $R,r,T,t,X,x$, apart from those occurring in a single column, separate into the two sets below. A cycle involving one of these six projectives can have a second occurrence only within the same set. Count the arrays for each constituent as follows. Enumerate the $\delta_{ij}$ as above. Exclude an array if a directed cycle of length $2$ or $3$ through one of these projectives has sum $2$ for the $\delta_{ij}$ and its projectives have only one common constituent. Impose the $10$ conditions on paths and the condition on the length of the quotient at $119$. This gives the first count. Next exclude an array having such a cycle of sum $2$ if no remaining array on any other component gives the same sum on the cycle. Repeat until no further array is excluded. This gives the second count.
\[
\begin{array}{c|rrrrrr}
 h&73&119&93&162&168&175\\\midrule
 \text{first}&2&11&1&14252&9800&5481\\
 \text{second}&2&9&1&11267&9386&5481\\\midrule
 h&169&192&194&&&\\\midrule
 \text{first}&17&37&2&&&\\
 \text{second}&17&37&2&&&
\end{array}
\]
Choose one array per constituent of each set, excluding any choice in which a directed cycle of length $2$ or $3$ has sum $1$ for the $b_{ij}$ at exactly one constituent. At each step consider the constituents still to be chosen. On the last component where such a cycle can occur, require its occurrence if the count so far is $1$ and exclude it if the count is $0$. A count of at least $2$ imposes no further restriction. To reduce the enumeration, choose next a component with the fewest arrays satisfying these requirements. There is one solution on the first set and there are $22$ on the second. The rank bound at $53$ leaves two of the latter, interchanged by $X\leftrightarrow x$.

\paragraph{Relations among the residues.}
For three distinct projectives write
\[
 H(i,j,k)=\{h\in S_i\cap S_j\cap S_k:
              b_{ij}(h)+b_{jk}(h)+b_{ki}(h)=1\}.
\]
Equivalently the sum of the three values of $\delta$ is $2$.
All three edges have a quotient of length $1$ there. Indeed
$b_{ji}\le b_{jk}+b_{ki}$ and $b_{ij}+b_{ji}\ge1$, and similarly
for the other edges. Applying (1) to products gives
\[
 \sum_{h\in H(i,j,k)} d_h u_hv_hw_h=0
 \qquad(u\in C_{ij},\ v\in C_{jk},\ w\in C_{ki}).
 \tag{2}
\]
When there are two components, fixing two of the vectors nonzero
on both forces proportionality of the two entries of the third.
Such simultaneous nonvanishing is possible over the infinite field $k$.

\par
\paragraph{Distinguishing $X$ from $x$.}
Write $E=P_{24}$. First, $E$ occurs in
$B_2(16)$. In $B_1$ it meets only $P_{21}$, on the
constituents $174,183$, both with quotient of length $1$, and it misses $J_2$. Hence a
map attaining both minima on these two components has image in $V_2$ and lifts
through $B_2$. By the first row of the table of factorisations
in Appendix~\ref{app:syzygy}, the other possible summands of $B_2$
are $P_{25},T,P_{30}$. Each misses at least one constituent of
the pair, so every such composite has zero residue vector on
the pair. Thus $E$ occurs, and the upper bound on the self-dual
summands gives multiplicity $1$.

In both arrays each of $X,x$ has quotient of length $1$ with $E$ at all three common constituents $169,192,194$. In each array there is a unique $U\in\{X,x\}$ such that
\[
 H(U,E,P_{28})=\{169,192\},\qquad H(U,E,P_9)=\{192,194\}.
\]
By (2) the coordinates at $169$ and $194$ are each proportional to that at $192$, so $C_{UE}$ is a line. By adjunction and orthogonality $C_{U^\vee E}$ is a plane. On these same two pairs the paths from $U^\vee$ through $P_{28},P_9$, respectively, attain the direct minima to $E$ by the two arrays.

For $Y=U,U^\vee$ the only summand of $B_2(16)$ meeting $Y$ is $E$, and $Y$ misses $V_2$. Thus $\Hom(Y,V_3)=\Hom(Y,E)$ within $\Hom(Y,B_2)$. Likewise the maps from $P_{28},P_9$ to $E$ have image in $V_3$. To compute the head of $V_3$ divide by the sums of composites $Y\to P\to V_3$ with $P$ projective and the first map radical. For $U$ a factorisation through a projective missing one of the three constituents has zero residue on the whole line. The only projectives containing all three constituents are $U,E,U^\vee$. Through $U$ the first step is radical. Through $E$ the endomorphism into $E$ is radical since $V_3\subseteq\rad B_2$. Through $U^\vee$ the arrays give $b_{UU^\vee}+b_{U^\vee E}>b_{UE}$ on all three components. Thus the line survives in the head. For $U^\vee$ the two paths just described give independent vectors of the plane, by their distinct supports.

In either direction the lifts of generators of the residue space generate the full lattice by diagonal precomposition. For any coordinate choose a generator with nonzero residue there and use (1) to multiply that coordinate by $\pi$ and all others in the intersection by $0$, satisfying the congruence by means of the constituent occurring only in the source column. The resulting maps supported on the separate components thus factor through radical endomorphisms. It follows that $U$ occurs once in $B_3(16)$ and $U^\vee$ does not occur. Write $U=X$.

\paragraph{Determination of the spaces of residues.}
For $i\ne j$ let $E_{ij}$ be the set of common constituents with $b_{ij}+b_{ji}=1$. For each of the $101$ unordered pairs with $E_{ij}\ne\varnothing$ and at least one self-dual projective choose a direction in which $C_{ij}$ is a line. For two components this follows from orthogonality. Otherwise join two components of $E_{ij}$ whenever together they form $H(i,j,k)$ for some third projective $k$. By (2) connectivity forces proportionality of all coordinates. For every pair at least one direction gives a connected graph. Take the pairs in the column order of Appendix~\ref{app:mat}, reversing a pair only
when necessary. With $q=\min E_{ij}$, take as unknowns the
ratios of the coordinates at $h\ne q$ to the coordinate at
$q$. There are $121$ ratios. The following procedure determines them successively
and also constructs the lattices.

The incidence graph has the $45$ columns and $50$ ordinary
rows as vertices. Consider its edges by column, and within each column
by increasing ordinary index. Choose an edge if it joins distinct
components. This gives a tree with $94$ edges. Leave the bases of
the multiplicity spaces on this tree fixed. A change of basis by the unit
$\lambda_{ih}$ at each incidence multiplies a ratio on $ij$
by
\[
       \frac{\lambda_{ih}\lambda_{jq}}
            {\lambda_{jh}\lambda_{iq}}
               \pmod\pi .
\]
Take unordered pairs in lexicographic column order and their ratios in increasing order of $h$. Whenever exactly one of the four units is still undetermined, choose it to make the ratio $1$. This is possible since its exponent is $1$ or $-1$. Use each determination immediately. Four iterations fix $58,15,15,3$ new units respectively, accounting for all $91$ incidences outside the tree. Each residue lifts to a unit of $\OO$.

For $i=R,r,T,t,X,x$ in that order take the ordered pairs $(j,k)$ of distinct self-dual projectives in lexicographic order. There are $30$ triples with $H(i,j,k)\ne\varnothing$. Each has two components and uses only chosen directions or the reverse directions of lines on two components. On reversing a line on two components with ratio $u$ at $h$ relative to $q$ the new ratio is $-d_q/(d_h u)$ by orthogonality for the diagonal form with weights $d_q,d_h$. For each triple use generators of the three lines in (2). The quotient of the two nonzero terms is $-1$. Whenever only one ratio is unknown, it occurs to exponent $1$ or $-1$ and is determined uniquely. The first iteration determines $26$ ratios and the second the last four, giving uniqueness over $k$.
With the above choices the $121$ entries are
\[
\begin{array}{c|rrrrrr}
\text{value}&1&3&4&5&6&9\\\midrule
\text{number}&104&4&2&2&7&2 .
\end{array}
\]
The opposite spaces are the orthogonal complements for the diagonal forms with weights $d_h$.

Now let $i,j$ be distinct indices among the three dual pairs. For a self-dual projective $a$ choose vectors in $C_{ia},C_{aj}$ nonzero on all their respective coordinates whenever the two spaces are nonzero. For any lifts, the residue of the product in $C_{ij}$ has support exactly $H(i,a,j)$. Indeed at a component of $E_{ij}$ attaining the minimum means $b_{ia}+b_{aj}=b_{ij}$, equivalently $b_{ia}+b_{aj}+b_{ji}=1$. Then both steps have quotient of length $1$ by the triangle inequalities, and the residue is the product of the two chosen entries. On every other component of $E_{ij}$ it is zero. In each entry of the following
table use the indicated choices of $a$ from left to right.
Each new support contains a component absent from the union of the
preceding ones. Thus the indicated products are independent
irrespective of the values of their nonzero entries.
\[
\begin{array}{c|c|l|l}
 ij&|E_{ij}|&i\to j&j\to i\\\midrule
 Rr&6&3,23,J_{73}&J_1,J_{119},18\\
 RT&4&\varnothing&3,2,18\\
 Rt&4&3,23&2,18\\
 rT&4&2,18&3,23\\
 rt&4&3,2,18&\varnothing\\
 Tt&4&3,23&2,18\\
 Xx&3&24&9,28
\end{array}
\]
These are the only pairs among $R,r,T,t,X,x$ with $E_{ij}\ne\varnothing$. Where no $a$ is given, surjectivity onto a coordinate gives a lower bound of $1$. In each row the two lower bounds add to $|E_{ij}|$, the sum of the complementary dimensions. Hence the indicated products span in each direction where given. Taking orthogonal complements for the same diagonal forms determines the two remaining lines.

\paragraph{Uniqueness under changes of bases.}
Use all $185$ units scaling the bases of the multiplicity spaces, without first choosing a tree.
Let $G$ be the $121$ by $185$ integer matrix of their
exponents on the ratios.  Divide the triangle equations for two
solutions.  The constants cancel, also on reversing a line on two components.
Thus the vector of quotients of corresponding ratios lies in the kernel,
in multiplicative notation, of the $30$ by $121$ matrix $D$
obtained as follows.  For the two components $h,q$ of each of the
$30$ triangles subtract the exponent vector at $q$ from that
at $h$ on each of its three sides, and add.  Use the negative
exponent vector on reversing a line on two components and the zero vector
at the reference coordinate.

Matrix multiplication gives $DG=0$. Choosing an entry $1$ or $-1$, clearing its column and row by integral operations and continuing in the remaining submatrix gives $91$ pivots for $G$ and $30$ for $D$, with zero remainder. Consequently
\[
 \mathbb{Z}^{185}\xrightarrow{G}\mathbb{Z}^{121}
        \xrightarrow{D}\mathbb{Z}^{30}
\]
is split exact at the middle term. Indeed the image of $G$ is a direct summand and has the rank of the kernel of $D$. Tensoring with the abelian group $k^\times$ therefore gives exactly the required change of bases over the whole residue field.

\paragraph{Bases of the lattices.}
The following are bases for the order determined by the preceding conditions. Use increasing ordinary indices throughout. On a diagonal with last component $z$, take the identity, the vectors
\[
 \pi(e_h-d_h d_z^{-1}e_z)
 \quad\text{for }h\text{ other than the first and last},\qquad
 \pi^2e_z
\]
in that order. Here $e_h$ is a coordinate vector and the coefficient $-d_h d_z^{-1}$ is lifted from $k$. This gives a basis by (1). For $i\ne j$ take a matrix in reduced row echelon form whose nonzero rows are a basis of $C_{ij}$ on $E_{ij}$ and lift their entries. Use the lifted rows, extended by zero, in the positions of their pivots and use $\pi e_h$ in the other positions of $E_{ij}$. At each coordinate that splits off use $e_h$. Order these vectors by position and multiply each coordinate $h$ by $\pi^{b_{ij}(h)}$. These vectors generate the required lattice by reduction and elimination at the pivot positions. The products through self-dual projectives above can use vectors over $\mathbb{F}_{11}$, since fewer than $11$ coordinate hyperplanes must be avoided in each residue space. In all the bases use the representatives $0,\ldots,10$ for elements of $\mathbb{F}_{11}$.

The matrices of the pairing between $L_{ij}$ and $L_{ji}$ in these bases are integral and nonsingular modulo $11$. For each triple of columns with a common component multiply each pair of consecutive basis vectors coordinatewise and pair with every vector of the opposite basis. All $48038$ pairings are integral. This proves closure by perfectness. With empty triple intersection the product is zero.

For the second choice multiply the basis of the multiplicity space at $(i,h)$ by $\lambda_{ih}^{-1}$. The table lists all $\lambda_{ih}\ne1$ as pairs $(h,\lambda_{ih})$ for each column $i$. Keep the diagonal bases. Off the diagonal replace $C_{ij}$ by the space obtained by multiplying coordinate $h$ by $\lambda_{jh}/\lambda_{ih}$ modulo $\pi$. Use reduced row echelon form and construct the integral basis exactly as above, with unchanged exponents.
\[
\begin{array}{c|l}
 J_{119}&(168,3),(175,2)\\
 J_{73}&(148,4),(168,3)\\
 23&(168,9),(175,3)\\
 27&(181,4),(189,4)\\
 30&(168,9)\\
 R&(93,5),(119,4),(162,5),(175,4)\\
 T&(168,9),(175,3)
\end{array}
\]
To compare the two orders in the original coordinates multiply coordinate $h$ of the second basis in position $ij$ by $\lambda_{ih}/\lambda_{jh}$. Pair the resulting rows with the first basis in position $ji$. Each of the $511$ matrices is integral with unit determinant, proving equality of the lattices. Calculating the numerators modulo $11^3$ suffices since the denominator in the pairing is $11^2$.

To compute the product coefficients modulo $11$ in the second bases, pair each product with the opposite basis and multiply the resulting row by the inverse of the matrix of the pairing modulo $11$. There are $19835$ products on nonempty triple intersections and $7928$ are nonzero on reduction. The sum of the ranks of the $L_{ij}$ is $947$. The basis elements other than the $45$ identities span the radical after reduction by locality of the diagonal orders and indecomposability of the distinct projectives. In each position $ij$ take the dimension of the span of products of two basis elements in the radical. These dimensions sum to $758$, and on the diagonal each equals $|S_i|-1$. Thus there are $947-45-758=144$ arrows and no loops.

\paragraph{The resolutions in the two bases.}
Using either set of bases to compute projective covers as in Appendix~\ref{app:syzygy} gives the same projective multiplicities and hence, by subtraction, the same ordinary characters of the syzygies through all four periods. In degrees $16,17,18$ at $1$ the covers are respectively
\[
 P_{23}+J_{73}+2T,\qquad P_2+P_{18}+R+T,\qquad P_1+P_{11}+R .
\]
At $16$ neither $X$ nor $x$ occurs in degrees $2,13$. In degree $3$ $X$ occurs once and $x$ is absent. The cover in degree $5$ is
\[
 2P_9+P_{21}+P_{23}+P_{28}+P_{31}+R
\]
and the cover in degree $14$ is its dual. These calculations use the order only after it has been determined.
\par\endgroup

\clearpage\section{Cohomology and restriction to shifted cyclic subgroups}\label{app:pencil}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\HH\relax\newcommand\HH{\widehat{\mathrm{H}}}
\let\OO\relax\newcommand\OO{\mathcal{O}}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\End\relax\newcommand\End{\operatorname{End}}
\let\im\relax\newcommand\im{\operatorname{im}}
\let\FF\relax\newcommand\FF{\mathbb{F}}
\let\PP\relax\newcommand\PP{\mathbb{P}}
\let\MM\relax\newcommand\MM{\mathbb{M}}
\let\sch\relax\newcommand\sch{\mathcal{H}}
\let\cc\relax\newcommand\cc{\mathcal{C}}
\newtheorem{Apppencilthm}{Theorem}
\newtheorem{Apppencillem}{Lemma}
\noindent
This appendix determines the stable Jordan types of five modules for the
Monster at $11$ on the shifted cyclic subgroups used in
\hyperref[app:lines]{the construction of four local modules}. On the rational lines
the argument uses only ordinary character tables and the subgroup
structure. This calculation is used to determine the basic
algebra of the principal block. For the other lines the proof uses that
algebra to prove the vanishing of Tate cohomology with coefficients
in the simple module of dimension $196883$ in degrees $-29$ to $30$.
The Cartan matrix gives the positions of the five simple modules.

\paragraph{Notation.}
Let $p$ be an odd prime, $k=\overline{\FF}_p$ and $G$ a finite
group with a Sylow $p$-subgroup $P=\langle g,h\rangle\simeq C_p^2$. Take
$R=kP=k[X,Y]/(X^p,Y^p)$ with $X=\log g$, $Y=\log h$,
using $\log(1+z)=\sum_{i=1}^{p-1}(-1)^{i-1}z^i/i$.
For $[a:b]\in\PP^1(k)$ take $u=aX+bY$. Restrict to the
group algebra $k[u]$ of the shifted cyclic subgroup $\langle 1+u\rangle$.
The symbol $[d]$ denotes one Jordan block of size $d$ for $u$. In the stable
Jordan type omit the blocks $[p]$. Rational points
are those in $\PP^1(\FF_p)$. For $a,b\in\FF_p$,
$\log(g^a h^b)\equiv u\bmod (X,Y)^p$ by the logarithm
identity in total degrees less than $p$. For every nonzero linear
form $u$, $(X,Y)^p\subseteq u(X,Y)$, by completing
$u$ to a basis of the linear forms. Thus at a rational point
$g^a h^b-1$ is a unit times $u$ and restriction to the
corresponding subgroup gives the same Jordan type.

Let $E=\Norm_G(P)/P$. The map from $(X,Y)/(X,Y)^2$ to $(X,Y)$
given by the two logarithms is $E$-linear modulo $(X,Y)^p$
by the same identity. Averaging this map over the $p'$-group
$E$ changes each linear form only by an element of $(X,Y)^p$.
Consequently the linear forms in the two images under this section give the same ranks of
all powers at every point.

\begin{Apppencilthm}\label{ap:pencil:answer}
Let $G=\MM$, $p=11$, $P\in\operatorname{Syl}_{11}(G)$, $z\in\PP^1(k)$ and
let $F$ be the stable equivalence from the principal block to
$k\Norm_G(P)$ in Appendix~\ref{app:stable}. For $j=1,4,6,3,2$
let $D_j$ be the simple reduction of ordinary character $j$ of
$G$ in CTblLib~\cite{CTblLib}. Use the character tables and local
structure of Appendix~\ref{app:mfirst}.
Then the stable Jordan type at $z$ of $D_j$, and at nonrational
$z$ also of any representative of $F(D_j)$, is given by
\[
\begin{array}{c|rrrrr}
j &1&4&6&3&2\\\midrule
 z\in\PP^1(\FF_{11})&[1]&[1]^{53}&[1]^{91}&[1]^{29}&[1]^{16}\\
 z\notin\PP^1(\FF_{11})&[1]&[9]&[3]&[7]&[5]
\end{array}.
\]
\end{Apppencilthm}
\noindent
The argument at rational points is independent of the
\hyperref[app:syzygy]{calculation of projective covers}
used to determine the order.

\par
\subsection*{1. The restriction to a subgroup of order $11$}
Write $\chi_j$ for ordinary character $j$ of $G$. The five
reductions are simple and self-dual and admit lifts over $W(k)$.
For these assertions see Appendix~\ref{app:low} and the
calculation of simple reductions at the beginning of
\emph{The five restrictions to subgroups of order $11$}
in Appendix~\ref{app:mfirst}. Neither argument uses the
basic order. In part~3 of this appendix under \emph{The five vertices
from the Cartan matrix} the argument locates the simples in that order.

Let $Q=\langle q\rangle\le P$ have order $11$. By the
first theorem of Appendix~\ref{app:fiveres} and the splitting
of the tensor square under \emph{Restriction to $Q$} in
Appendix~\ref{app:period}, the five lattices restrict to sums
of trivial and free $W(k)Q$-modules. The number of trivial
summands is the trace at $q$. In the order $1,4,6,3,2$ these
traces are $1,53,91,29,16$. This proves the assertion at
rational points by the logarithm calculation above.
The calculation of the centralisers in Appendix~\ref{app:stable} gives
$\Cent_G(Q)=Q\times M_{12}$. For $11$-regular $h\in M_{12}$
the Brauer character of $\HH^0(Q,D_j)$ has value
$\chi_j(qh)$ at $h$ for each of the five characters, as under
\emph{Restriction to a cyclic subgroup and periods} in
Appendix~\ref{app:period}.

For $D_2$ the calculation uses only the ordinary
tables. The order and centraliser order of $qh$ are
$11|h|$ and $11|\Cent_{M_{12}}(h)|$, since $q$ and $h$ are powers
of $qh$. On every Monster class satisfying these conditions
$\chi_2(qh)=\psi_4(h)=\psi_5(h)$, where $\psi_j$ are the
ordinary characters of $M_{12}$. On columns $1$ to $13$ of the table of
$M_{12}$ these common values are
\[
 16,\ 4,\ 0,\ -2,\ 1,\ 0,\ 0,\ 1,\ 1,\ 0,\ 0,\ 0,\ -1 .
\]
In the principal block the degrees are
$1,16,16,45,54,120,144$. The rank of their restrictions to
regular classes is $5$. Multiply each character of defect $0$
by every ordinary irreducible of $M_{12}$ and project to this
block. The products with coefficient $0$ at $\psi_4$ have rank
$4$ and the gcd of all the coefficients at $\psi_4$ is $1$.
Thus the common restriction in degree $16$ is simple by the
argument with nonnegative coefficients at the beginning of \emph{The five restrictions to subgroups of order $11$} in Appendix~\ref{app:mfirst}.
It is therefore the Brauer character of the simple
$M_{12}$-module $\HH^0(Q,D_2)$, irrespective of its
extension to $\Norm_G(Q)/Q$.
This module restricts to $P/Q$ as $[11]+[5]$.
Indeed, by the argument under \emph{Blocks with cyclic defect
groups} in Appendix~\ref{app:stable}, on the normaliser
$11{:}5$ there is just one nonprojective indecomposable
summand and it restricts to a single Jordan block on $P/Q$.
Its length is $5$ since $16\equiv5\bmod11$.

\subsection*{2. A criterion away from the rational directions}
For a finite group $G$ with Sylow $p$-subgroup
$P\simeq C_p^2$ let $E=\Norm_G(P)/P$ and write $E_z$ for the
stabiliser of a point $z$ of $\PP^1(k)$ in $E$. Take the
generic Jordan type over $k(t)$ with $u=X+tY$.
Let $W_2(k)=W(k)/p^2 W(k)$.

\begin{Apppencilthm}\label{ap:pencil:criterion}
Let $G$ have a self-centralising Sylow $p$-subgroup
$P\simeq C_p^2$, let $s$ be a positive even integer with
$s\ge |E_z|$ for every $z\in\PP^1(k)\setminus\PP^1(\FF_p)$,
and let $M$ be a finite-dimensional $kG$-module.
Suppose that $M|_P$ lifts to a free $W_2(k)$-module with
$P$-action, that the restriction of $k(t)\otimes_k M$ to
$k(t)[X+tY]$ has exactly one nonprojective indecomposable summand and that
\[
          \HH^j(G,M)=0\qquad(1-s\le j\le s).
\]
Then the restriction at each nonrational point has exactly one nonprojective indecomposable summand.
\end{Apppencilthm}
The group $E$ acts faithfully on $P$ since $\Cent_G(P)=P$.
Set $V=\Omega_G^s M$. Dimension shifting gives
$\mathrm{H}^n(G,V)=\HH^{n-s}(G,M)=0$ for $1\le n\le 2s$.
Restriction to $k[u]$ takes a projective to a projective module
since $u$ is one of two linear generators of the augmentation ideal of $R$.
Since $s$ is even and the cyclic resolution has period $2$,
$V$ and $M$ have the same stable Jordan type at every point.
Multiplication by a second linear generator $v$ commutes
with $u$ and with the maps in the short exact
sequences defining the syzygies after restriction to $k[u]$. Thus the connecting isomorphisms on Tate cohomology
over $k[u]$ commute with $v$. So do the periodicity isomorphisms,
as they are given by repeating the maps $u,u^{p-1}$.
The same argument works for vanishing on any interval of
$2s$ consecutive degrees. An even syzygy shifts such an
interval into positive degrees, giving $s$ consecutive twists
in even degrees and $s$ in odd degrees.

\paragraph{Cochains.}
Let $B=k[b_X,b_Y]\subset \mathrm{H}^*(P,k)$, where $b_X,b_Y$ are the
images under the Bockstein of the basis dual to $g,h$
in $\mathrm{H}^1(P,\FF_p)$, extended to $k$.
They are the two cyclic periodicity classes of degree $2$
with the same normalisation.
Indeed in the integral cyclic resolution with odd differential
$g-1$ a lift of the cochain $1$
in degree $1$ to $\mathbb{Z}/p^2\mathbb{Z}$ has coboundary $p$
in degree $2$ by the norm map. Division by $p$ gives the cochain
$1$, and the same holds for $h$. These classes are unchanged on replacing $g-1,h-1$ by
$X,Y$. In one variable $X=z f(z)$ with $f(0)=1$, and the
change of resolution multiplies the odd maps by a unit with
constant term $1$ while $X^{p-1}=z^{p-1}$. More explicitly the chain map
to the resolution for $z$ has factors $f^i$ in degree $2i$ and
$f^{i+1}$ in degree $2i+1$, all inducing $1$ on the trivial
coefficients. Naturality of the Bocksteins gives the $E$-action
on $B$. In particular the action on its space of generators
is dual to the action on $k\otimes_{\FF_p}P$.

Tensor the two cyclic resolutions over $k$. The chain maps
for $b_X,b_Y$ lower the corresponding index by $2$
and are zero at a negative index. Their action on cochains is
multiplication by $b_X,b_Y$ respectively. The cohomology $\mathrm{H}^*(P,V)$ is the graded $B$-module
computed by the complex
\[
 V\otimes_k B\otimes_k\bigwedge(\xi_X,\xi_Y),\qquad
 d=X\xi_X+Y\xi_Y+b_X X^{p-1}\iota_X+b_Y Y^{p-1}\iota_Y .
\]
Here $\xi$ indicates exterior multiplication of degree $1$
and $\iota$ the dual contraction. This description follows also
by separating the even and odd indices in the differential of the tensor product.

\par
\paragraph{Sections and corestriction.}
Separate the even and odd degrees, giving $\mathrm{H}^{2i}(P,V)$
and $\mathrm{H}^{2i+1}(P,V)$ degree $i$ in their respective graded
$B$-modules, and give $b_X,b_Y$ degree $1$.
The terms of the associated complex of sheaves on $\PP^1=\operatorname{Proj} B$ are
\[
 \cc^{2i}=V\otimes(\OO(i)\oplus\OO(i-1)),\qquad
 \cc^{2i+1}=V\otimes\OO(i)^{\oplus 2}.
\]
Write $\sch^n$ for the cohomology sheaf in degree $n$.
By exactness of sheafification, $\sch^{2i+\epsilon}$ is the sheaf
associated to $\bigoplus_{j\ge0}\mathrm{H}^{2j+\epsilon}(P,V)$, twisted by $i$,
for $\epsilon=0,1$.
In particular $\sch^{n+2}=\sch^n(1)$ equivariantly for $E$.
The action on $\mathrm{H}^*(P,V)$ is compatible with multiplication by $B$
with its $E$-action. Hence the natural map from each
homogeneous component to the sections of the corresponding
twist is equivariant, regardless of the choice of resolution.
For $n\ge1$ this map
\[
                  \mathrm{H}^n(P,V)\longrightarrow \mathrm{H}^0(\PP^1,\sch^n)
                  \tag{1}
\]
is surjective. Indeed $\mathrm{H}^1(\cc^{n-1})=0$ since both twists
are at least $-1$. The image of $\cc^{n-1}\to\cc^n$
is a quotient of $\cc^{n-1}$ and hence has vanishing
$\mathrm{H}^1$ by cohomological dimension $1$. Thus the global
sections of the kernel of $\cc^n\to\cc^{n+1}$ map onto the sections
of $\sch^n$. These sections of the kernel are precisely the original cocycles
in degree $n$, by the formula for $\cc^n$. In particular
this argument applies at $n=1$, when the summand
$V\otimes\OO(-1)$ in $\cc^0$ has no global sections.

Suppose that $\sch^0$ or $\sch^1$ has torsion at a
nonrational point $z$. The stabiliser $I=E_z$ embeds in $k^\times$
by its action on the line representing $z$. Indeed an element fixing
a nonzero vector of this line also fixes its Frobenius conjugate,
which is linearly independent of it. Thus the fibre of $\OO(1)$
at $z$ has a faithful character of $I$. The socle of the torsion
at $z$ contains an $I$-eigenvector. Since $s\ge |I|$, one of the
$s$ consecutive twists of this sheaf in degrees $1,\ldots,2s$
makes its character trivial. A torsion sheaf of finite support is
the direct sum of its components at the points of its support. This
gives a nonzero $I$-fixed section supported at $z$.

Lift that section to $c\in \mathrm{H}^n(P,V)$ by (1). In the Mackey
formula for $\operatorname{res}_P^G\operatorname{cor}_P^G c$,
a term passing through a proper intersection of Sylow subgroups
vanishes near $z$. Indeed such an intersection has order $1$
or $p$. A nonzero $\FF_p$-linear combination of $b_X,b_Y$
restricts to zero there by naturality of the Bockstein and
annihilates the corresponding corestriction by the projection formula.
Its zero is rational. The other terms sum to
$\sum_{e\in E} e c$, using the left action by conjugation
on cohomology, since $P$ acts trivially. Only elements of $I$
send the support of the chosen section back to $z$.
The germ of the sum at $z$ is therefore $|I|$ times the germ of the chosen
section. This is nonzero because $p\nmid |E|$. This contradicts
$\mathrm{H}^n(G,V)=0$. Thus at every nonrational point the two cohomology
sheaves have stalks without torsion over a discrete valuation ring,
so these stalks have bases over the local ring.

\paragraph{Fibres.}
Take $z=[a^p:b^p]$ and use this representative to trivialise
the twists. As $z$ runs over the nonrational points, so does $[a:b]$.
The calculation applies also at the generic
point after adjoining $p$th roots, which preserves ranks.
Write $u=aX+bY$ and complete to a basis $u,v$.
In the differential on the fibre, the term given by exterior multiplication is
$u\xi_u+v\xi_v$ and the coefficients of the two contractions are $f_1,f_2$
with
\[
              uf_1+vf_2=a^p X^p+b^pY^p=u^p
\]
as a polynomial identity before quotienting. Indeed the
coefficients of the contractions are transformed by the inverse transpose of
the matrix taking $X,Y$ to $u,v$. Since $u$ and $v$ are coprime in
the polynomial ring, $(f_1,f_2)=(u^{p-1},0)+T(v,-u)$ for
a polynomial $T$.

\par
Write $D=u\xi_u+v\xi_v+u^{p-1}\iota_u$ and
$A=T\iota_u\iota_v$. Then $A^2=ADA=0$ and
\[
 (1+A)D(1-A)=D+T(v\iota_u-u\iota_v)
\]
by the exterior identities. Let $C^\bullet$ be the Tate cochain complex
for $V$ over $k[u]$ with alternating maps $u,u^{p-1}$. After conjugation to $D$ write an element as
$w+\xi_v z'$. The differential on the fibre is
$(w,z')\mapsto (dw,vw-dz')$ on $C^n\oplus C^{n-1}$, where $d$ is
the differential of $C^\bullet$. In both even and odd degrees
the cohomology of the fibre has dimension
\[
 \dim\ker(v\mid \ker u/u^{p-1}V)
       +\dim\ker(v\mid \ker u^{p-1}/uV).                       \tag{2}
\]
Indeed one term is a cokernel, of the same dimension as the
corresponding kernel. At the generic point the two Tate groups
in (2) have dimension $1$, so $v$ acts as zero by nilpotence.
Hence both cohomology sheaves have rank $2$. At a nonrational
closed point let $\tau$ be a uniformiser. Multiplication
by $\tau$ is injective on each term of the complex at that
point, and the quotient complex is the fibre. Since the next
cohomology module has no $\tau$-torsion, the cohomology of
the fibre is the quotient by $\tau$ of the cohomology at the
point. Thus (2) equals $2$ there as well.

\paragraph{The lift over $W_2(k)$.}
At such a point take $u=X+tY$, $v=Y$, where $t^p\ne t$.
The claim is that $v$ acts as zero on both Tate groups in (2).
By the connecting isomorphisms it suffices to work on $M$.
Lift $u$ to $\tilde u\in W_2(k)P$ using the same
polynomials in $g-1,h-1$ and any lift of $t$. In $R$
\[
\tilde u^p/p\bmod p=YU+uW,\qquad U\in R^\times,\quad W\in R.
\]
Indeed $\tilde u^p$ is $0$ modulo $p$ and its quotient by
$p$ is unique modulo $p$ by freeness of the lifted group
ring over $W_2(k)$. The linear part of the quotient
is $-X-t^pY$. In fact
$(g-1)^p/p$ has linear part $-(g-1)$ by $g^p=1$, and multiplying
by a unit with constant term $1$ to take the logarithm leaves this
linear term. Mixed binomial terms have no linear part.
Modulo $u$ this gives $(t-t^p)Y$ to first order, as required.

Let $w\in\ker u^{p-1}$ and choose a lift $\tilde w$ to the
given free $W_2(k)$-module. Write
$\tilde u^{p-1}\tilde w=p\tilde y$. Multiplication by
$\tilde u$, division by $p$ and reduction give
$(YU+uW)w=uy$, where $y$ is the reduction of $\tilde y$.
Hence $Yw\in uM$ since $U$ is a unit commuting with $u$.
The same proof applies to the transposes on the linear
dual, which give an action of the commutative group ring
and also lift. The dual of $\ker (u^{\mathrm{t}})^{p-1}/u^{\mathrm{t}}M^*$
is $\ker u/u^{p-1}M$ by taking annihilators. The action
dual to $Y^{\mathrm{t}}$ is $Y$, so $Y$ acts as zero on both
Tate groups over $k[u]$. Each nonprojective Jordan block
contributes $1$ to each group and each block of size $p$ contributes
$0$. As (2) equals $2$, this proves
Theorem~\ref{ap:pencil:criterion}.

Formula (2) alone counts Jordan blocks for $v$ on the two
Tate groups, and a single block can have dimension greater
than $1$.

\par
\subsection*{3. Applying the criterion}
For $\MM$, $\Cent_G(P)=P$ and
$E=C_5\times\mathrm{SL}_2(5)$ by the calculation of
the normalisers in Appendix~\ref{app:stable}. Thus $E$
has order $600$. The action of the perfect group $\mathrm{SL}_2(5)$
in dimension $2$ is irreducible, since a reducible action would be a
sum of two trivial representations. Its centraliser consists of scalars
by Schur's lemma. Hence the scalar subgroup of $E$ is its centre, of
order $10$, and the projective image is $\mathfrak{A}_5$. The stabiliser of a nonrational
point is cyclic by the injectivity proved in part~2 of this appendix.
Its projective image has order $1,2,3$ or $5$. In the last
case a generator lifts to an element of order $5$ in
$\mathrm{SL}_2(5)$. This element has two distinct one-dimensional eigenspaces,
both rational since $5$ divides $11-1$, a contradiction.
Thus each such stabiliser has order at most $30$.

\paragraph{The generic Jordan type of $D_2$.}
Use the deformation $u=X+tY$ over $k[[t]]$. At $t=0$ choose
generators of the summands $[11]$ for $X$ and a basis of the remaining
$16$ trivial summands. For each such generator $w$ replace the old basis of its summand by
$w,uw,\ldots,u^{10}w$. This still gives a basis
together with the remaining vectors, by reduction at $t=0$.
The resulting chains of length $11$ span a free submodule
over $k[[t]][u]/(u^{11})$. The quotient is free of rank $16$
over $k[[t]]$. On it $u$ has matrix $tB(t)$ where $B(0)$ is
the action of $Y$ on $\ker X/X^{10}D_2$. Indeed on each
remaining basis vector $w$, $uw=tYw$, and at $t=0$
the component of $Yw$ on the summands $[11]$ is in their socle
since $XYw=0$. Thus $B(0)$ represents $Y$ on $\HH^0(\langle g\rangle,D_2)$.
By part~1 of this appendix, $h$ acts on this space with blocks $[11]+[5]$.
As $Y=\log h$ is $h-1$ times a unit, $B(0)$ has the same type.
Also $B(t)^{11}=0$ by cancellation of
$t^{11}$. No power can have larger rank than for $[11]+[5]$,
the largest partition of $16$ with parts at most $11$.
A nonzero minor at $t=0$ remains nonzero over $k((t))$, so
$B(t)$ and $tB(t)$ both have this type over $k((t))$.
The submodule generated by the chains splits over $k((t))[u]/(u^{11})$ by
injectivity. Extension from $k(t)$ preserves ranks, giving
the generic stable Jordan type $[5]$.

\paragraph{A projective resolution of the trivial module.}
Use the second bases of Appendix~\ref{app:order},
multiplying maps in path order. Composition with the
identity maps fixes every basis vector for which the composition is defined. For all
$665700$ composable triples $a,b,c$ of basis vectors,
$(ab)c$ and $a(bc)$ have the same coefficients. No product
involving a basis vector other than an identity has a
nonzero coefficient at an identity. Thus these $902$ vectors span an ideal.
Starting with their span and taking the span of its products
with these same vectors at each step gives the dimensions
\[
            902,\ 758,\ 518,\ 380,\ 280,\ 210,\ 147,\
             93,\ 56,\ 36,\ 21,\ 9,\ 0 .
\]
The quotient is $k^{45}$, so this ideal is exactly the radical.
Write $P(i)$ for the projective at vertex $i$. In the
minimal resolution of the simple at $J_1$, the projectives
at the following five vertices occur in degrees $0$ to
$64$ precisely as follows, once in each indicated degree.
The proof below shows that their heads are $D_j$ for the stated $j$.
\[
\begin{array}{ccl}
 j&\text{vertex}&\text{degrees}\\\midrule
1 &J_1&0,\ 39,\ 40,\ 59,\ 60\\
 4 &P_{17}&10,\ 11,\ 50,\ 51\\
 6 &P_{16}&21,\ 22,\ 61,\ 62\\
 3 &P_{19}&32,\ 33\\
 2 &J_2&43,\ 44,\ 54,\ 55
\end{array}
\]

\par
For $X'\subset P'$ with $P'$ projective, take
$\Hom(P(i),X')\subseteq\Hom(P(i),P')$ at each vertex $i$,
starting with $X'=\operatorname{rad}P(J_1)$. To obtain
the head at $i$, divide by the span of the composites of
the basis elements of $\Hom(P(i),P(j))$ in the radical with maps $P(j)\to X'$.
Lifts of bases of the quotients give a projective cover.
In the multiplication table the columns obtained by composing
with all basis elements of the spaces of maps from $P(i)$ into this cover span $\Hom(P(i),X')$
at each $i$. The relations between the columns give the
kernel at $i$. Their coefficients on the identities at $i$
are $0$, as required for minimality. Iteration gives the
table. For example, the first five kernels, starting with
$\operatorname{rad}P(J_1)$, have dimensions
$14,47,76,21,56$ over $k$.

From the decomposition matrix of Appendix~\ref{app:mat},
duality, the local structure and the restrictions in part~1 of this appendix,
the \hyperref[app:syzygy]{calculation of projective covers}
gives the conditions used to determine the
\hyperref[app:order]{integral order}. This determination uses
neither the resolution just computed nor restriction at a
nonrational point.

\paragraph{A second resolution and its products.}
Also resolve the simple at $J_1$ over the opposite algebra.
For this, calculate the multiplication modulo $11$ directly
from the second bases of Appendix~\ref{app:order}.
Then compare the products in cohomology with those
obtained by restriction to $P$.

Let $B_{ij}$ be the matrix whose rows are the basis vectors for the lattice
of maps from $P(i)$ to $P(j)$ on the common ordinary constituents.
For $i,j,l$ with a common constituent multiply two basis vectors
in positions $ij,jl$ coordinatewise, using $0$ for missing
coordinates. Write the result on the common constituents of $i,l$
and multiply on the right by $B_{il}^{-1}$ over the rationals.
The coefficients belong to $\mathbb{Z}_{(11)}$. Of the $19835$ pairs
of basis vectors for such triples, $5770$ give zero before
reduction and $7928$ give nonzero products modulo $11$.
For the latter the coefficients are the same as those
obtained by pairing with the opposite lattice, and the two calculations give
zero on reduction for every other pair.

This time take covariant representable functors
$H_i(t)=\Hom(P(i),P(t))$. Passing to the opposite algebra by
vector space duality interchanges the two arguments of
$\operatorname{Ext}$. Taking contragredient modules for the group interchanges
them back since the five modules are self-dual.

Starting with the surjection from $H_{J_1}$ onto its head, take projective covers of the
successive kernels through the differential in degree $121$.
For the coordinates below order vertices by
\[
 P_1,\ldots,P_{32},J_2,J_{32},J_{73},J_{91},J_{119},J_{96},
 R,r,T,t,X,x,J_1 .
\]
At each vertex order coordinates first by summand and then
by basis position. Reduce by Gaussian elimination with pivots
from left to right. For the kernel take the basis whose
coordinates at the free variables are the successive unit vectors.
For the head keep, in this order, the successive independent
images of these basis vectors modulo the radical. They
give the columns of the new cover in vertex order.
An entry from $H_j$ to $H_i$ is a map $u:P(i)\to P(j)$.
On evaluation at $t$ it sends $v:P(j)\to P(t)$ to $v\circ u$.

All entries are radical by construction. One can also see
nilpotence of the ideal spanned by the basis vectors other than identities from
the diagonal lattices. A product of three radical endomorphisms
at one vertex has all coordinates divisible by $\pi^3$,
where $\pi=11$. It vanishes on reduction since the lattice
contains $\pi^2$ times each coordinate axis. A path of
length $135$ visits some vertex at least four times and so
contains three consecutive radical endomorphisms there,
each a composite along part of the path.

Write $Q_n$ for these terms, $\partial_n$ for the maps and
$\partial_0$ for the augmentation. Evaluation at each
vertex $t$ gives
\[
 \partial_n(t)\partial_{n+1}(t)=0,\qquad
 \operatorname{rank}\partial_n(t)+
 \operatorname{rank}\partial_{n+1}(t)=\dim Q_n(t)
 \qquad(0\le n\le120).
\]
These $5445$ pairs of equalities give exactness through
degree $120$. Counting the summands through degree $64$
gives the table for the five vertices.

To compute products, for $r=39,40,59,60$ take the projection
$F^r_0:Q_r\to Q_0$ onto the unique summand at $J_1$.
Its composite with the augmentation is a cocycle by
minimality. Lift successively by
\[
 \partial_i F^r_i=F^r_{i-1}\partial_{i+r},\qquad
 F^r_i\colon Q_{i+r}\longrightarrow Q_i,\qquad 1\le i\le120-r .
\]
For each source summand evaluate on its identity. Solve
with pivots from left to right and all free variables set to
$0$. Exactness gives a solution, and by naturality equality
on the identities gives equality at all vertices. For a
word in the four degrees, start at its total degree and
apply the lifts in the order written, ending with the
augmentation. The lifts are maps between resolutions, so
composition computes the Yoneda product. Since the resolution is minimal, it suffices
to give the values on the identities of summands at $J_1$.

There are $29$ words of total degree at most $120$, including
the empty word. Those with a repeated odd degree give zero.
Interchanging adjacent letters gives the sign $-1$ for
two odd degrees and $1$ otherwise. In each degree through
$120$ the words in nondecreasing order with no repeated
odd degree give a basis. The degrees with nonzero cohomology,
listed with their multiplicities, are
\[
 0,\ 39,\ 40,\ 59,\ 60,\ 79,\ 80,\ 98,\ 99,\ 99,\ 100,\
 119,\ 119,\ 120,\ 120 .
\]
Evaluating on the identities of the summands at $J_1$ in
the order of the resolution gives the following coordinates
modulo $11$ in the three cases of dimension $2$.
\[
\begin{array}{c|cc|cc}
 &\text{word}&\text{vector}&\text{word}&\text{vector}\\\midrule
 99 &(39,60)&(1,2)&(40,59)&(7,7)\\
119 &(39,40,40)&(0,2)&(59,60)&(3,0)\\
120 &(40,40,40)&(0,2)&(60,60)&(3,0).
\end{array}
\]

\paragraph{The cohomology ring of the group.}
Restriction gives an isomorphism $\mathrm{H}^*(G,k)\simeq \mathrm{H}^*(P,k)^E$.
Indeed it is injective by corestriction. If $L\le P$ and
$L^g\le P$, then $P^g$ and $P$ are Sylow subgroups of
$\Cent_G(L^g)$ since $P$ is abelian. Thus right multiplication
of $g$ by an element of this centraliser gives an element
of $\Norm_G(P)$ inducing the same conjugation on $L$. For
an invariant class the term for $PgP$ in the double coset
formula for restriction after corestriction is therefore that
class multiplied by $|P:P\cap P^g|$. The sum of these indices
is $|G:P|$, a unit, proving surjectivity onto the invariants.

Let $V=k\otimes_{\mathbb{F}_{11}}P^\vee$ and $S=\operatorname{Sym}(V)$,
where $P^\vee$ denotes the linear dual over $\mathbb{F}_{11}$.
The cohomology ring of $P$ is $S\otimes\bigwedge V$, with the exterior copy
in degree $1$ and its Bockstein in degree $2$. Regard this as the
algebra of polynomial differential forms, using ordinary polynomial
degree for the coefficients.

A point stabiliser in the projective image $\mathfrak{A}_5$ is cyclic.
Indeed in coordinates taking the point to infinity it is a group of affine
transformations, and the kernel of the homomorphism taking
the linear coefficient consists of translations. There is
no element of order $11$ in $\mathfrak{A}_5$. Each of the $10$ subgroups
of order $3$ and the $15$ of order $2$ fixes two points,
since a lift of its generator has two distinct one-dimensional eigenspaces. Cyclicity
of the stabiliser excludes a common point for two distinct
subgroups of the same order. Subgroups of orders $2$ and
$3$ cannot share a point either, since $\mathfrak{A}_5$ has no element
of order $6$. Form $A$ and $B$ by multiplying linear forms
vanishing on the corresponding lines, one per line, for the
two sets of $20$ and $30$ points respectively. Each product
is invariant up to a character, trivial on the perfect group
$\mathrm{SL}_2(5)$ and on the scalars by the degrees.
Thus $A,B$ are invariant.

As they have no common factor, $A,B$ form a regular sequence.
The quotient $S/(A,B)$ has Hilbert series
$(1-t^{20})(1-t^{30})/(1-t)^2$. Homogeneous lifts of a basis
generate $S$ over $k[A,B]$ by induction on degree, so $A,B$
are algebraically independent by dimension. The Hilbert series
then shows that these $20\cdot30=600$ lifts form a basis.
Thus $[\operatorname{Frac} S:k(A,B)]=600=|E|$.
The action of $E$ is faithful, so the fixed field is
$k(A,B)$. Now $S^E=k[A,B]$ by integrality of $S$ over
the integrally closed ring $k[A,B]$.

The coefficient of $dA\wedge dB$ is nonzero. At a nonzero
point of a line on which $A$ vanishes, the differential of
$A$ is nonzero by simplicity of the linear factor. It
annihilates the radial vector, whereas $dB$ takes the
nonzero value $30B$ on that vector. The six subgroups
of order $5$ in $\mathfrak{A}_5$ give $12$ distinct rational lines
since the stabilisers are cyclic and elements of order $5$
have their eigenvalues in $\FF_{11}$. For each such line multiply
a lift of order $5$ by a scalar to fix that line pointwise.
Choose eigenvectors $x,y$ on the dual plane such that $y$
vanishes on the line. The resulting element fixes $x$
and multiplies $y$ by a primitive fifth root. In an
invariant $2$-form every term $x^i y^j\,dx\wedge dy$
has $j+1\equiv0\bmod 5$. The coefficient of
$dx\wedge dy$ is therefore divisible by $y^4$. The product of the fourth powers of all
$12$ linear factors has degree $48$, exactly the degree
of the coefficient of $dA\wedge dB$.
Consequently every invariant $2$-form is an invariant polynomial
times $dA\wedge dB$. Wedging an invariant $1$-form with $dA$ and
with $dB$ now shows that its coefficients in the basis $dA,dB$
over the fraction field belong to $k[A,B]$. This proves
\[
 \mathrm{H}^*(G,k)\simeq k[A,B]\otimes\bigwedge(dA,dB),\qquad
 (|A|,|B|,|dA|,|dB|)=(40,60,39,59).
\]
In each of these four degrees the cohomology has
dimension $1$. Hence, with the trivial module at $J_1$,
the four nonzero classes from the resolution give these
generators up to nonzero scalars. The products through
degree $120$ agree with this description.

This calculation also determines which projective covers the trivial module without an
initial ordering of the vertices. At each vertex $i$ resolve the
head of $H_i$ by the same construction, starting with
$\operatorname{rad}H_i$, until the first positive degree
$n$ in which $H_i$ occurs. At each vertex the columns
of the cover map have the same rank as a basis of the
preceding kernel, and adjoining this basis does not change
their rank. Thus the image equals that kernel.
By minimality, $n$ is the least positive degree in which
the simple at $i$ has a nonzero self-extension. The values are
\[
\begin{array}{c|cccccc}
i & J_1 & P_{16},P_{17},P_{19} & X,x & J_2 & R,r,T,t &\text{remaining }34\\\midrule
 n &39&21&20&10&9&2 .
\end{array}
\]
For extensions of a simple module by itself, passage to the opposite algebra preserves
these dimensions for every vertex. The trivial module has no
positive self-extension through degree $21$, so it must be at $J_1$.

\paragraph{The five vertices from the Cartan matrix.}
To locate the five simple modules it suffices to know the dimensions
of the spaces of homomorphisms between projectives and the ordinary
character table. Write $C$ for the Cartan matrix in any order
and let $\mathcal{S}$ be a set of representatives of the
$11$-singular classes of $G$. For the ordinary characters in
the principal block form the Gram matrix on regular classes
\[
 \Gamma_{ij}=\delta_{ij}-
 \sum_{g\in\mathcal{S}}
 \frac{\chi_i(g)\chi_j(g^{-1})}{|\Cent_G(g)|}.
\]
It has rank $45$, the number of simple modules.
In the order $1,4,6,3,2$ the diagonal entries of
$121\Gamma$ are $112,107,106,109,116$.
To apply the argument under \emph{The five restrictions to subgroups of order $11$} in Appendix~\ref{app:mfirst},
multiply the three characters of defect $0$ numbered
$16,26,51$ by every ordinary irreducible and project to the
principal block. For each of the five indices the products
vanishing at that index have rank $44$, and the gcd of all
the coefficients there is $1$. Thus each of the five characters
reduces to a simple by the argument there. These are distinct by their degrees
and self-dual by rationality. Lifting a primitive idempotent
for the unique projective cover at each such character over $W(k)$ and applying the rational
central idempotent of that character over $\operatorname{Frac}W(k)$
realises the character over that field, by multiplicity $1$.
In particular $D_2$ has dimension $196883$ and lifts over
$W(k)$. This calculation uses no multiplication in the
basic algebra.

The Gram matrix of irreducible Brauer characters on regular
classes is $C^{-1}$. Indeed the projective indecomposable
characters have coefficient matrix $C$ in the basis of irreducible Brauer characters
and are dual to that basis for the scalar product.
Thus the five entries of $121\Gamma$ just calculated are
diagonal entries of $121C^{-1}$. Inverting $C$ gives the
following complete list of repeated diagonal values of
$121C^{-1}$, with the vertices and their diagonal entries
in $C$ in the same order.
\[
\begin{array}{c|ccc|ccc}
112&J_1&T&t&4&5&5\\
109&P_{19}&R&r&6&7&7\\
116&J_2&X&x&6&4&4 .
\end{array}
\]
The values $107,106$ occur at $P_{17},P_{16}$, respectively.
Inversion on class functions preserves the principal block.
The differences of conjugate characters for the three pairs
$(44,45),(71,72),(89,90)$ vanish on singular classes, by the
ordinary table. They therefore remain independent on regular
classes. The $-1$ eigenspace of inversion on the span of
the principal block Brauer characters consequently has
dimension at least $3$. Thus duality interchanges at least
three pairs of vertices. Each pair must agree on both
diagonals, so these pairs are precisely $T,t$, $R,r$ and
$X,x$. The five self-dual simple modules in the order
$1,4,6,3,2$ therefore correspond to
$J_1,P_{17},P_{16},P_{19},J_2$, independently of the
resolution.

\paragraph{Conclusion.}
By minimality the absence of $J_2$ in degrees $0$ to $42$
gives $\operatorname{Ext}^n_{kG}(k,D_2)=0$ throughout
that range, hence also $\HH^n(G,D_2)=0$, including at $0$.
Tate duality pairs degree $n$ with degree $-1-n$ for
$D_2^\vee\simeq D_2$, giving vanishing for $-43\le n\le42$.
Reduction of the unramified lift modulo $11^2$ gives
the required lift of $D_2|_P$. Thus the generic stable Jordan type $[5]$
and the vanishing for $-29\le n\le30$ give the hypotheses of
Theorem~\ref{ap:pencil:criterion} with $s=30$.
At every nonrational point there is one nonprojective
indecomposable summand. Its length is $5$ since
$\dim D_2\equiv5\bmod 11$. The other blocks have size
$11$, so the partition is maximal among all partitions
of this dimension with parts at most $11$.

At such a point the map $k[t]/(t^{11})\to kP$, $t\mapsto u$,
is flat by the choice of linear coordinates and defines a
$\pi$-point of $P$. Its Jordan type on both factors of
$D_2\otimes D_2$ is maximal. By
\cite[Theorem~4.2(1)]{CFP08},
restriction of this tensor product is isomorphic to the tensor
product of the restrictions. A tensor factor which is projective
contributes only blocks of size $11$. For the remaining $[5]\otimes[5]$
let $J$ be a nilpotent Jordan block of size $5$. With
$T=J\otimes1+1\otimes J$, the ranks of the powers of both
$T$ and $T+J\otimes J$ for exponents $0$ through $9$ are
\[
                   25,\ 20,\ 16,\ 12,\ 9,\ 6,\ 4,\ 2,\ 1,\ 0 .
\]
Thus the stable type of the square is $[1]+[3]+[5]+[7]+[9]$.
By the integral splitting in part~1 of this appendix, also proved in
Appendix~\ref{app:mfirst}, the principal block component of $D_2\otimes D_2$ is the
direct sum of the five simple modules, once each. In the
order $j=1,4,6,3,2$ their dimensions are congruent to $1,9,3,7,5$
modulo $11$, so each contributes at least one nonprojective Jordan block.
There are only five such blocks in the entire square.
Consequently each simple contributes one, of length given
by its dimension modulo $11$.

Finally consider the complex in (3) of Appendix~\ref{app:stable}.
Its term in degree $0$ acts by ordinary restriction. The term
in degree $-1$ is a summand of copies of the permutation
bimodule on $(G\times \Norm_G(P))/\Delta Q$. After tensoring
with $D_j$ it is therefore a summand of copies of
$\operatorname{Ind}_Q^{\Norm_G(P)}(D_j|_Q)$. On restriction
to $P$ the Mackey formula gives induction from rational
lines. For each such line $\langle q'\rangle$ and each
nonrational point, $q'-1$ and $u$ have independent linear
parts, so they generate $R$ as a truncated polynomial algebra.
Induction from $\langle q'\rangle$ consequently gives a projective
$k[u]$-module. After restriction to $k[u]$ the term in
degree $-1$ is therefore projective. Since restriction takes projectives to projectives,
it induces a functor on stable categories. In the triangle
of the two terms, the negative term now vanishes, so the
image of $D_j$ is isomorphic to $D_j|_{k[u]}$ in the stable category of $k[u]$.
This proves Theorem~\ref{ap:pencil:answer}.

\paragraph{Character tables.}
The ordinary tables used here are those of \texttt{M},
\texttt{2\^{}1+24.Co1}, \texttt{Co1}, \texttt{2\^{}11:M24},
\texttt{M24} and \texttt{M12} in CTblLib~\cite{CTblLib}. For the two normal
$2$-subgroups use the columns above the identity under
the quotient maps to $\mathrm{Co}_1$ and $M_{24}$ respectively.
\par\endgroup

\clearpage\section{Four local modules from Tate cohomology}\label{app:lines}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\newtheorem*{Applinesresult}{Theorem}
\newtheorem{Applineslemma}{Lemma}
\let\MM\relax\newcommand{\MM}{\mathbb{M}}
\let\F\relax\newcommand{\F}{\mathbb{F}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\E\relax\newcommand{\E}{\operatorname{Ext}}
\let\HH\relax\newcommand{\HH}{\widehat{\mathrm{H}}}
\let\Sym\relax\newcommand{\Sym}{\operatorname{Sym}}
\let\om\relax\newcommand{\om}{\Omega}
Let $k=\overline{\F}_{11}$, $G=\MM$, $P\simeq C_{11}^2$ a Sylow
subgroup of $G$ and $N=\Norm_G(P)=P\rtimes E$. Use right modules,
right conjugation on $P$ and the stable equivalence $F$
of Appendix~\ref{app:stable}. Choose the coordinates
$x,y$ by averaging the section given by the logarithms over $E$ as in Appendix~\ref{app:pencil}. Then
\[
 R=kP=k[x,y]/(x^{11},y^{11}),\qquad kN=R\rtimes E .
\]
Let $\delta$ be the determinant character on the span of $x,y$.
For tensor products of $kN$-modules in this appendix use the
cocommutative Hopf algebra structure with $x,y$ primitive and the
elements of $E$ group-like. This coproduct is compatible with $x^{11}=y^{11}=0$
and the linear action of $E$. It specifies the symmetric powers below.
The proof assumes no compatibility of $F$ with this coproduct.

In $\E_R^*(k,k)=\bigwedge(\xi_x,\xi_y)\otimes k[b_x,b_y]$
take generators dual to the variables and the two
relations $x^{11}=y^{11}=0$, in degrees $1$ and $2$, respectively. For a linear character
$\alpha$ of $E$ denote by $k_\alpha$ the corresponding $kN$-module
with $P$ acting trivially. Let $X_0$ be the middle term of the extension
\[
 0\to k_\delta\to X_0\to\om^2 k\to0,\qquad
                  z=\xi_x b_y-\xi_y b_x.                       \tag{1}
\]
Here $z$ represents the class in $\E^1_{kN}(\om^2 k,k_\delta)$ by
dimension shifting and restriction to $R$. Indeed the two pairs of
generators transform by the dual representation and its Frobenius
twist. The classes $b_x,b_y$ are distinguished from $\xi_x\xi_y$
by internal degree $-11$ for the grading with $\deg x=\deg y=1$.
The two representations agree in the chosen basis since the matrices of $E$
have entries in $\F_{11}$. Thus $z$ has character $\delta^{-1}$ and
gives an invariant with coefficients in $k_\delta$. Restriction
induces an isomorphism from $\E^3_{kN}(k,k_\delta)$ onto these invariants by averaging
since $11\nmid |E|$. Unless otherwise specified, syzygies are over $kN$.
\begin{Applinesresult}
Let $G$ and $F$ be as in Theorem~\ref{ap:pencil:answer} of
Appendix~\ref{app:pencil}.
Let $\chi_i$ be the ordinary character of the Monster numbered $i$
in CTblLib~\cite{CTblLib} and $D_i$ its simple reduction for the five indices below. Write
$S_r=D_i$ with the following indices.
\[
\begin{array}{c|ccccc}
 i&1&4&6&3&2\\\hline
 r&0&1&2&3&4 .
\end{array}
\]
For each $r$ there is an integer $n$ such that in the stable category
\[
 \boxed{ F(S_r)\simeq
 \om^{2n-(r\bmod 2)}\big(\Sym^r X_0\otimes k_{\delta^{-\lfloor r/2\rfloor}}\big). }
\]
\end{Applinesresult}
For $r=0$ one can take $n=0$ since $F$ fixes the trivial module.
For the other four modules construct a graded map from an even
syzygy of a one-dimensional module which is nonzero in the stable
category on restriction to every $k[u]$. The extensions between
successive factors are determined by homogeneous polynomials with
the $12$ rational directions as their only zeros, all simple.

\par
\paragraph{The three conditions on the local module.}
For $u\ne0$ in the span of $x,y$ write $R_u=k[u]\simeq k[t]/(t^{11})$
and $\mathcal{T}_u(M)=\ker(u:M\to M)/u^{10}M$. Here $u$ also denotes
the operator $m\mapsto mu$, so that $uM=Mu$. Choose $v$ in the
same span independent of $u$. Adding a multiple of $u$ to $v$ does not
change its action on $\mathcal{T}_u(M)$. For $1\le l\le5$ consider
the following conditions on a finite-dimensional $kN$-module $M$.
\begin{enumerate}
\item The module is graded with $x,y$ of degree $1$ and $E$ in
degree $0$. Grading shifts $\langle a\rangle$ raise degrees by $a$.
\item At every $[u]\in\mathbb{P}^1(k)\setminus\mathbb{P}^1(\F_{11})$ the restriction to $R_u$
has a single nonprojective indecomposable summand of length $l$.
\item At every $[u]\in\mathbb{P}^1(\F_{11})$ there are $l$ trivial summands besides
the free ones. The operator $v$ on $\mathcal{T}_u(M)$ is one
Jordan block of length $l$.
\end{enumerate}
Take $M$ to be the representative of $\om^{r\bmod2}F(S_r)$ without
projective summands and set $l=r+1$. At the nonrational points the
nonprojective indecomposable summands for $F(S_r)$ have lengths
$1,9,3,7,5$ by Theorem~\ref{ap:pencil:answer}. Restriction to $R_u$ preserves projectives since
$R$ is free over $R_u$. A syzygy replaces length $d<11$ by $11-d$,
giving $1,2,3,4,5$ after the indicated shifts.

For the third condition take $Q$ of order $11$ in $P$. Here $H$
denotes its pointwise stabiliser in $E$, the group $C_5$ of
Appendix~\ref{app:stable}, and $J=\Cent_N(Q)/Q=(P/Q)\rtimes H$.
By (7) and the argument following it under \emph{Total degrees}
in \S\ref{ap:stable:eleven}, $M$ restricts to $Q$ as $l$ trivial
summands apart from free summands. As a $kJ$-module,
$\HH^0(Q,M)$ is uniserial of length $l$ with top
$\kappa^{-\lfloor r/2\rfloor}$, where $\kappa=\delta|_H$.
Indeed $H$ fixes $Q$ pointwise, so its character on $P/Q$
is $\kappa$. That argument uses only the five restrictions
in Appendix~\ref{app:mfirst} and the action on Tate cohomology
before the determination of the shift.

At the point corresponding to $Q$, $u$ and $q-1$ generate
the same ideal of $R$, where $Q=\langle q\rangle$, by the
calculation with logarithms under \emph{Notation} in
Appendix~\ref{app:pencil}. The kernels and the images of
the tenth powers therefore coincide for these two operators.
Modulo $u$, every $v$ independent of $u$ generates the augmentation ideal
of $k[P/Q]$. Hence $v$ acts by a single Jordan block on
$\mathcal{T}_u(M)=\HH^0(Q,M)$. The socle has $H$-character
$\kappa^{l-1-\lfloor r/2\rfloor}=\kappa^{\lfloor l/2\rfloor}$.

\par
\paragraph{A grading of $M$.}
For the first condition, consider the basic algebras $A$ of the
principal block of the Monster and $B$ of $kN$. Choose the primitive
idempotents defining $B$ in $kE$, since the ideal generated by $x,y$
is nilpotent with quotient $kE$. The idempotents have degree $0$,
so the Morita equivalence preserves gradings. Let $S$ be a simple
$A$-module and take the representative $V$ of its image under the
stable equivalence with no projective summands. Let $L$ be a
$B$-$A$-bimodule inducing the inverse equivalence, projective
on each side. To obtain $L$, compose the inverse in
Appendix~\ref{app:stable} with the two Morita equivalences. For $\lambda\in k^\times$
the automorphism of $kN$ scaling $x,y$ by $\lambda$ and fixing $kE$
restricts to an automorphism of $B$. Write $V_\lambda$ for the corresponding
twist of $V$ and apply $L$ to $V_\lambda$.
The module $V_\lambda\otimes_B L$ varies algebraically in
$\lambda\in k^\times$ on fixed vector spaces at the vertices of $A$.
Indeed for each primitive idempotent $e$ of $A$ decompose the left
projective $B$-module $Le$ into indecomposable summands $Bf$, with
$f$ in the chosen system of idempotents. Tensoring
gives the fixed spaces $Vf$, and the entries describing the right
$A$-action are obtained by evaluating fixed elements of $B$ on $V_\lambda$.
At $\lambda=1$ the module is $S$ plus a projective by stable
equivalence and Krull--Schmidt. Write the projective part as a
sum of modules $eA$ and keep the image of each generator $e$ fixed
at its vertex as $\lambda$ varies. This gives a homomorphism from
the direct sum which remains injective on an open neighbourhood
of $1$ by the nonvanishing of a maximal minor. It splits by self-injectivity.
The dimension vector of the complement is that of $S$, so the
complement is isomorphic to $S$ since $A$ is basic. Thus $V_\lambda$
is isomorphic to $V$ in the stable category on this neighbourhood and hence isomorphic
by cancellation of projectives. The Morita equivalence back to $kN$ commutes
with twisting since the chosen idempotents are fixed. Twisting also
preserves minimal projective covers, so $M$ is isomorphic to its
twist on the same neighbourhood.

The open neighbourhood contains an element $\lambda$ of order greater
than $\dim M$, since $k$ is infinite and there are only finitely many
roots of unity of bounded order. Choose an isomorphism $T:M\to M_\lambda$
and view it as an invertible linear operator. It commutes with $E$ and
satisfies $T(mx)=\lambda T(m)x$ and $T(my)=\lambda T(m)y$. Thus $x,y$
take the generalised eigenspace for $a$ to that for $\lambda a$.
On the set of eigenvalues draw an arrow for each nonzero such action.
In the underlying undirected graph count each arrow as $1$ when
traversed forwards and $-1$ backwards. The sum along any closed
walk is $0$. Indeed it suffices to check simple cycles and a
single arrow followed by its reverse. The sum for a simple cycle
has absolute value at most $\dim M$ and is divisible by the
order of $\lambda$. Thus summing along a path from a chosen vertex
in each component gives well-defined integer degrees,
with both $x$ and $y$ of degree $1$. Since $E$ preserves each
generalised eigenspace, this is the required grading of $M$.
In particular the argument applies when $M$ is the first syzygy
of the representative of $F(S_r)$ without projective summands.

\par
\paragraph{A line bundle from the cochain complex.}
Now consider any $M$ satisfying the three conditions. Work in
the stable category of graded modules, with maps of degree $0$. The coefficient of
$x^{10}y^{10}$ at the identity of $E$ in the product defines a
homogeneous Frobenius form on $kN$. Indeed $x^iy^jg$ pairs with
$g^{-1}x^{10-i}y^{10-j}$ for $g\in E$, giving dual bases. Hence the
projective objects in the category of graded modules are precisely the injective objects, and it is possible to take
syzygies of either sign.

\begin{Applineslemma}\label{ap:lines:lem:line}
There are integers $n,a$, a linear character $\alpha$ of $E$, and
a graded homomorphism
\[
                \om^{2n} k_\alpha\langle a\rangle\longrightarrow M
\]
whose restriction is nonzero in the stable category of every $R_u$.
\end{Applineslemma}

\begin{proof}
Use the tensor product over $k$ of the periodic resolutions for $x,y$,
with differentials alternating between the variable and its tenth
power. The complex computing $\E_R^*(k,M)$ is
\[
 M\otimes\bigwedge(\xi_x,\xi_y)\otimes k[b_x,b_y],\qquad
 D=x\xi_x+y\xi_y+b_x x^{10}\iota_x+b_y y^{10}\iota_y ,
\]
where $\xi$ denotes exterior multiplication on the left and $\iota$
denotes contraction. Thus $D^2=b_x x^{11}+b_y y^{11}=0$. Give the
exterior variables internal degree $-1$ and the polynomial variables
internal degree $-11$. The differential has internal degree $0$ and
cohomological degree $1$. The corresponding sheaves on
$\mathbb{P}^1=\operatorname{Proj} k[b_x,b_y]$ for the polynomial grading are
\[
 \mathcal{C}^{2j}=M\otimes(\OO(j)\oplus\xi_x\xi_y\OO(j-1)),
 \qquad
 \mathcal{C}^{2j+1}=M\otimes(\xi_x\OO(j)\oplus\xi_y\OO(j)).
\]
Take these terms for all integers $j$. Their global sections give the
ordinary cochain complex, zero in negative degrees. Give $\OO(j)$
internal degree $-11j$ before adding the degrees from $M$ and the
exterior factors. Thus the cohomology sheaves satisfy
$\mathcal{H}^{i+2}=\mathcal{H}^i(1)$ with internal degrees lowered by $11$.

Consider the fibre at $[a^{11}:b^{11}]$, with $u=ax+by$ and
$v=cx+dy$ independent of $u$. These points exhaust the projective
line. Use the indicated representative $(a^{11},b^{11})$ to
trivialise the fibres of the twists $\OO(j)$. In the basis of exterior generators
dual to $u,v$ the complex on the fibre is isomorphic to the periodic complex
with differential
\[
                u\xi_u+u^{10}\iota_u+v\xi_v .
\]
Use the calculation under \emph{Fibres} in Appendix~\ref{app:pencil}
with $p=11$. It uses only the polynomial identity before truncation
and applies also at rational points. If $D_0$ denotes this
differential, the differential before conjugation is
$(1+A)D_0(1-A)$, where $A=T\iota_u\iota_v$ and the coefficients
of $\iota_u,\iota_v$ are $(u^{10}+vT,-uT)$ for $T$ homogeneous of degree $9$.
On removing two exterior factors the polynomial degree increases
by $1$, so the change in internal degree is $9+2-11=0$.

\par
In positive degrees evaluate a cochain at $(a^{11},b^{11})$,
apply $1-A$ and project onto the summands without $\xi_v$.
This gives the usual restriction on cohomology.
Indeed in the tensor product resolution use exterior generators
$e_x,e_y$ and divided powers of $t_x,t_y$, dual to the cochain basis.
Then $\partial e_x=x$, $\partial t_x=x^{10}e_x$ and similarly for $y$.
Let $e_u=ae_x+be_y$, $e_v=ce_x+de_y$. The chain map from the cyclic
resolution takes the exterior generator to $e_u$ and in degree $2$
is given by
\[
 t_u\longmapsto a^{11}t_x+b^{11}t_y+T e_u e_v.
\]
Write $s=a^{11}t_x+b^{11}t_y$. Then
$\partial s=(u^{10}+vT)e_u-uT e_v$, so the image above has
differential $u^{10}e_u$. In degree $2j$ for $j\ge1$ use
$s^{(j)}+T e_u e_v s^{(j-1)}$, where
$s^{(j)}=\sum_{i=0}^j a^{11i}b^{11(j-i)}t_x^{(i)}t_y^{(j-i)}$.
For odd degree multiply the image by $e_u$. The chain identities
follow from $\partial s^{(j)}=(\partial s)s^{(j-1)}$ and the
vanishing of exterior products of degree $3$. Since
$\iota_u\iota_v(\xi_u\xi_v)=-1$, evaluation on cochains is precisely
the application of $1-A$ followed by projection.

The summands with $\xi_v$ form a shifted copy of the Tate cochain
complex for $M$ over $R_u$. The quotient is this cochain complex itself, with
connecting map given by $v$. In even and odd degrees its cohomology
spaces are, respectively,
\[
 \ker u/u^{10}M,\qquad \ker u^{10}/uM .
\]
At rational points projection from invariants to coinvariants induces
an isomorphism of these spaces as modules for $v$, since the nonprojective summands are
trivial. Elsewhere both spaces are one-dimensional and the nilpotent
operator $v$ acts as zero. Thus in both parities $v$ has one-dimensional
kernel and cokernel. The long exact sequence gives cohomology on each fibre
of dimension $2$ in every degree. Both differentials have constant
rank, since neither rank can exceed its generic value and their sum
is constant. Locally a nonvanishing minor of full rank splits off the
image of each differential. Hence the $\mathcal{H}^i$ are vector
bundles of rank $2$ and cohomology commutes with taking fibres.

The rank of $u^{10}$ equals the number of free cyclic summands,
namely $(\dim M-l)/11$ at every point. The rank on each graded part
is therefore constant by the same argument. A Jordan basis for $u$
can be chosen homogeneous, by choosing complements in the graded
kernels and images degree by degree. The rank of $u^{10}$ on $M_j$
counts free summands starting in degree $j$. Subtracting their
Hilbert series leaves degrees $d,\ldots,d+l-1$ at a nonrational point,
where $d$ is the degree of the head of the summand of length $l$. Thus $d$
is independent of the point. At a rational point these degrees are
occupied by the $l$ trivial summands, which $v$ maps successively to one another on
$\mathcal{T}_u(M)$ since it is homogeneous of degree $1$.

\par
In cohomological degree $0$, projection onto cyclic cohomology has
image $\ker(v|\mathcal{T}_u(M))$ of internal degree $d+l-1$. Its
kernel is the cokernel of $v$ in cyclic degree $-1$ with the extra
factor $\xi_v$. The top of the nonfree summand at a nonrational point,
or the first of the $l$ trivial summands at a rational point, contributes
degree $d$. The cyclic cochain in degree $-1$ adds $11-1$ and
$\xi_v$ adds $-1$, giving $d+9$. Since $l\le5$, the two degrees are
distinct. The internal grading splits $\mathcal{H}^0$ into subbundles,
since the differential preserves it. Thus the part of degree $d+l-1$
is a line bundle projecting nontrivially in every fibre.
By $\operatorname{Pic}(\mathbb{P}^1)\simeq\mathbb{Z}$ write it
as $\OO(-n)$. Its twist in $\mathcal{H}^{2n}$ is trivial, of internal degree
$a=d+l-1-11n$, with a one-dimensional space of sections.

To lift a nonzero section even when $n$ is negative, choose $q\ge0$
with $n+q>0$ and let $M'=\om^{2q}M$ in the graded category. For a
projective module the complex of sheaves is exact, since each cyclic
restriction is free and the same fibre calculation gives zero cohomology.
The connecting isomorphisms for a projective resolution of $M$ give
$\mathcal{H}^{2n}(M)\simeq\mathcal{H}^{2n+2q}(M')$ preserving internal
degrees.
On each fibre projection to cyclic cohomology commutes with the
connecting isomorphisms, since the change of basis and projection are
natural in the coefficient module. For $i\ge1$ the map from
ordinary cohomology onto the global sections of $\mathcal{H}^i(M')$
is surjective in each internal degree by the proof of (1) under
\emph{Sections and corestriction} in Appendix~\ref{app:pencil}.
Indeed the twists in $\mathcal{C}^{i-1}(M')$ are still at least $-1$
in each internal degree.

In internal degree $a$ the simultaneous restriction of
$\E_R^{2n+2q}(k,M')$ thus factors through the one-dimensional
space of sections just obtained. A nonzero section is nowhere zero,
and its projection to cyclic cohomology is nonzero at every point.
Consequently the image is one-dimensional and nonzero at every
$R_u$. Its kernel is $E$-invariant since $E$ permutes the subalgebras
$R_u$ and preserves the grading. By semisimplicity choose an
$E$-invariant complement and let $\alpha$ be its character. Replacing
the source $k$ by $k_\alpha$ multiplies the character by $\alpha^{-1}$,
giving an invariant class. Averaging lifts it to $kN$ without changing
its internal degree. Restriction preserves projectives and commutes
with syzygies in the stable category. Applying $\om^{-2q}$ and shifting the source by
$\langle a\rangle$ gives the required graded map.
\end{proof}

\par
\paragraph{Successive quotients.}
Make the map of Lemma~\ref{ap:lines:lem:line} injective by adjoining
to it a graded embedding of the source into a projective module.
For $l>1$ the quotient satisfies the three conditions with $l-1$.
Indeed the source restricts to $R_u$ as a trivial module plus free
summands since the cyclic resolution has period $2$. Split off the latter. The remaining map
from the trivial module has a nonzero component in the socle of the
nonfree part of the target. The components in free summands can be
removed by extending a map from this socle line by injectivity.
Taking the quotient leaves one nonprojective summand of length $l-1$
at a nonrational point and $l-1$ trivial summands at a rational point.
At a rational point the sequence over $R_u$ splits, so taking Tate
cohomology in degree $0$ gives a short exact sequence compatible with $v$. On the
one-dimensional group $\mathcal{T}_u(C)$ for the source $C$, $v$
is nilpotent, hence zero. The image of $\mathcal{T}_u(C)$ in $\mathcal{T}_u(M)$ is therefore the kernel of $v$ on
$\mathcal{T}_u(M)$, so the quotient again has a single Jordan block for $v$.
For $l=1$ the quotient is free on restriction to every $R_u$. The algebra
automorphism of $kP$ taking $g-1,h-1$ for generators $g,h$ of $P$ to
$x,y$ gives, by restriction of scalars, a module satisfying the hypothesis of
\cite[Lemma~11.8]{Dade78}. Hence the quotient
is free over $kP$. As $|N:P|$ is prime to $11$, the quotient is a
summand of the induction of its restriction to $P$ and thus projective over $kN$.
It is also graded projective, since the component of degree $0$ of a
splitting of a graded surjection is a graded splitting.

This gives triangles, starting at $M_0=M$,
\[
 C_i\longrightarrow M_i\longrightarrow M_{i+1}
       \longrightarrow C_i[1],\quad
 C_i=\om^{2n_i}k_{\alpha_i}\langle a_i\rangle,\quad 0\le i<l,
 \qquad M_l\simeq0.
\]
Write $[1]=\om^{-1}$. For $0\le i<l-1$, if a projective summand
has been added to $M_{i+1}$, add its identity map to the
surjection onto $M_{i+1}$. Take the inverse image of $C_{i+1}$
under this surjection, using the embedding $C_{i+1}\to M_{i+1}$.
The middle term of
this extension of $C_{i+1}$ by $C_i$ satisfies the three conditions
for length $2$. Indeed at a nonrational point the map into the
cyclic quotient of length $l-i-1$ includes its socle after splitting
off free summands. The inverse image of this socle in the block of
length $l-i$ has length $2$. At a rational point the sequences over $R_u$
split. The induced map on Tate cohomology in degree $0$ embeds the cohomology
of this middle term in $\mathcal{T}_u(M_i)$ with image
$\ker v^2$, the inverse image of $\ker v$ on
$\mathcal{T}_u(M_{i+1})$. This follows from the two short exact
sequences on Tate cohomology, with the identity on the submodule
from $C_i$ and an injection on the quotients. Thus $v$ has a single
block of length $2$. Free summands cause no change since maps from
a free summand lift across the surjection and extensions with a
free quotient split.

\par
\paragraph{Determining the adjacent extensions.}
Write $b=n_{i+1}-n_i$. Forgetting internal degrees and restricting to
$R$, the extension class belongs, by dimension shifting, to
$\HH^{2b+1}(P,k)$ with the character twist $\alpha_i\alpha_{i+1}^{-1}$.
Classes of negative degree in Tate cohomology restrict to zero over every $R_u$. To see this,
let $\gamma$ have degree $t<0$ and take $A=b_x,B=b_y$. For every
$m>0$ multiplication by $B^m$ onto degree $t$ is surjective. It is
dual by Tate duality to multiplication from degree $-t-1\ge0$ by
$B^m$, injective since ordinary cohomology is free over $k[A,B]$.
Here $\HH^0(P,k)=\mathrm{H}^0(P,k)$ since $11$ divides $|P|$.
Choose $h$ so that $t+2h>0$. For each $m$ choose $\eta$ with
$B^m\eta=\gamma$, and choose $s$ large enough that $A^{h+s}\eta$
has positive degree. In ordinary cohomology it follows that
$A^s(A^h\gamma)=B^m(A^{h+s}\eta)$. Since $A,B$ are relatively prime and
ordinary cohomology is free over $k[A,B]$, $B^m\mid A^h\gamma$.

As this holds for every $m$, $A^h\gamma=0$, and similarly
a power of $B$ kills $\gamma$. Restriction preserves products since
it preserves projectives and composition in the stable category.
On $u=cx+ey$ the two classes of degree $2$ restrict to $c^{11},e^{11}$
times the generator in degree $2$ by the chain map above. At
least one is invertible in Tate cohomology over $R_u$, as required.

The extension is nonsplit at a nonrational point by the block of
length $2$, so $b\ge0$. Write its class as
$\xi_x f(b_x,b_y)+\xi_y g(b_x,b_y)$. On $u=cx+ey$ it evaluates to
\[
                 c f(c^{11},e^{11})+e g(c^{11},e^{11})           \tag{2}
\]
where $f,g$ are homogeneous of degree $b$. Indeed the chain map of
Lemma~\ref{ap:lines:lem:line} in odd degree uses the exterior generator
$c e_x+e\,e_y$ and divided powers of $c^{11}t_x+e^{11}t_y$. This calculation
also works over the dual numbers since the two forms remain polynomial
coordinates when independent on reduction, hence form a regular
sequence before truncation. The extension splits at
a rational point and is nonsplit elsewhere. Thus the zeros of (2)
are precisely the $12$ rational directions.

Each zero is simple. At a rational direction replace $u$ by $u+s v$
over $D=k[s]/(s^2)$. Extension of scalars to $D$ followed by restriction
to $D[u+s v]\simeq D[t]/(t^{11})$ takes projectives to free modules
since $u+s v,v$ are coordinates. Use the exact category of modules
free over $D$ with sequences split over $D$. The cyclic algebra is
symmetric over $D$ by the coefficient of $t^{10}$. Hence its free
modules are projective-injective in this category, and the trivial
module $D$ has the usual resolution of period $2$. Thus even syzygies
of the trivial module are isomorphic to $D$ in the stable category. Any two such isomorphisms
differ by units of $D$, since a map $D\to D$ through the cyclic algebra
is zero. Thus (2) computes the restricted extension up to a unit. A multiple zero would give
zero in $D$, so the middle term would be isomorphic in the stable category to a direct sum of two
trivial modules.

\par
For a sum of trivial and free cyclic modules over $D$, reduction
modulo $s$ maps the kernel of $t$ onto the kernel of its reduction.
An isomorphism in the stable category gives an isomorphism after adjoining relative
projective summands, by Krull--Schmidt. These summands are free,
since induction from a free $D$-module gives a free cyclic module
and the cyclic algebra is local. Thus the same surjectivity holds
for a module isomorphic to a sum of trivial modules in the stable category.
Write $M_{\mathrm{mid}}$ for the middle term over $k$. A vector $w\in\ker u$
in this module has a lift $w+s w'$ killed by $u+s v$ only if
$uw'=-vw$. But the map
\[
 \ker u/u^{10}M_{\mathrm{mid}}\ \longrightarrow\ M_{\mathrm{mid}}/uM_{\mathrm{mid}}
\]
is injective since all nonprojective cyclic summands are trivial.
As $v$ acts nontrivially on the source, choose $w$ with
$vw\notin uM_{\mathrm{mid}}$. This contradicts surjectivity.

Over the algebraically closed field the homogeneous polynomial (2)
therefore has degree $11b+1=12$. Hence $b=1$ and (2) is proportional
to $ce^{11}-ec^{11}$. The monomials contributed by $f$ and $g$ have
different exponents of $c$ modulo $11$, so the class of the extension of $C_{i+1}$ by $C_i$ is
$z$ of (1) up to a nonzero scalar and shifts. Its internal degree
before shifting is $-12$ and its character is $\delta^{-1}$. A map
of degree $0$ requires $a_{i+1}-a_i=-12$, and invariance requires
$\delta^{-1}\alpha_i\alpha_{i+1}^{-1}=1$. Thus
\[
 n_i=n_0+i,\qquad a_i=a_0-12i,\qquad
                   \alpha_i=\alpha_0\delta^{-i}.                 \tag{3}
\]

\paragraph{Uniqueness.}
For $j>i+1$ the graded extension group
$\E^1_{\mathrm{gr}}(C_j,C_i)$ vanishes in internal degree $0$. Indeed for $t=j-i$ ordinary
cohomology in degree $2t+1$ has internal degree $-11t-1$, different
from the required $a_j-a_i=-12t$. Taking $E$-invariants preserves
vanishing. Starting from $M_l=0$ stably and applying
$\E^1_{\mathrm{gr}}(-,C_i)$ to the triangles in descending order gives
$\E^1_{\mathrm{gr}}(M_j,C_i)=0$ for every $j\ge i+2$. Hence the restriction
\[
 \E^1_{\mathrm{gr}}(M_{i+1},C_i)\longrightarrow
                       \E^1_{\mathrm{gr}}(C_{i+1},C_i)
\]
is injective. This proves uniqueness in the stable category for given $n_0,a_0,\alpha_0$
by descending induction. Indeed, suppose the isomorphism between the
two sequences from $M_{i+1}$ onwards has been constructed, compatibly
with the maps from $C_{i+1}$. The two restrictions differ at most by
a nonzero scalar since both are represented by $z$ up to scalar.
Rescale $C_i$ to make them agree. By injectivity the extension classes
agree, so the isomorphism extends to the triangles at $M_i$.

\par
\paragraph{The extension in (1) and its symmetric powers.}
Grade (1) by placing $k_\delta$ in degree $12$ and keeping the
usual grading of $\om^2 k$. This is possible since $z$ has internal
degree $-12$. Formula (2) for $z$ gives $ce^{11}-ec^{11}$, so the
cyclic restrictions have the required types for $l=2$. At each
rational direction the zero is simple, hence the extension over the
dual numbers is nonsplit. The claim is that $v$ must act nontrivially
on $\mathcal{T}_u(X_0)$.
Lift generators of the free summands of the special fibre. The
resulting map from a free cyclic module is split injective over $D$
by reduction, so it splits over the cyclic algebra by relative
injectivity. On the remaining free $D$-module of rank $2$ the matrix
of $u+s v$ is $s$ times the action of $v$ on $\mathcal{T}_u(X_0)$.
Indeed, lift a basis of the two trivial summands in $\ker u$. The
coefficient of $s$ in the image of a lift $w+s w'$ is $vw+uw'$,
whose projection onto the trivial summands is that of $vw$. This
projection maps their span isomorphically onto $\mathcal{T}_u(X_0)$.
If the action were zero, the middle term would thus be isomorphic in the stable category to a sum
of two trivial modules over $D$. The injection of the trivial line
would reduce to a nonzero map in the stable category because the sequence splits
on the special fibre. One of its two coordinates would be a unit
of $D$, giving a retraction in the stable category and splitting the extension. This
contradiction proves the third condition for $X_0$.

Now $\Sym^r X_0$ satisfies the conditions for $l=r+1$. Each $R_u$
is a Hopf subalgebra since $u$ is primitive. Tensor products with a
free factor are free. Since $r!$ is a unit, averaging the permutations
splits off the symmetric power. The direct sum of all tensor summands
involving a free factor is invariant under the permutations, so its
image under averaging is free. At a nonrational point this leaves the
symmetric power of a block of length $2$.
For a basis $a,b$ with $ua=b$, $ub=0$,
\[
 u(a^{r-j}b^j)=(r-j)a^{r-j-1}b^{j+1}\qquad(0\le j<r),
 \qquad u(b^r)=0 .
\]
These coefficients are nonzero since $r<11$, giving a single
block of length $r+1$. At a rational point tensoring invariant
representatives induces an isomorphism
$\mathcal{T}_u(X_0)^{\otimes r}\to\mathcal{T}_u(X_0^{\otimes r})$. To see that the map is
well defined, replace one representative by $u^{10}w$. Since $u$
annihilates all the other factors, the resulting tensor is $u^{10}$
times the tensor with $w$ in that position. The map is an isomorphism
since the free summands contribute zero and the assertion holds on
the trivial summands.
This isomorphism commutes with permutations and with the action of $v$ by
the coproduct with $u,v$ primitive. Thus the same formula holds for
$v$ on $\mathcal{T}_u(\Sym^r X_0)$, and the symmetric
power has $r+1$ trivial cyclic summands besides the free ones.

The $r$-th symmetric power of the injection in (1) gives a map
$k_{\delta^r}\langle12r\rangle\to\Sym^r X_0$. At a nonrational
point the injection in (1) is nonzero in the stable category of $R_u$. Otherwise it
would have zero projection to the block of length $2$, since a
map from $k$ through a free cyclic module takes values in the
image of $u^{10}$. The quotient would still contain that block, contrary to the restriction of
$\om^2 k$. Thus the $r$-th power of the generator maps to a nonzero
multiple of $b^r$ in the block of length $r+1<11$, and at
a rational point it gives the power of a nonzero vector in the space
$\mathcal{T}_u(X_0)$. Hence the map is nonzero in the stable category of every $R_u$. Use it as the first map of the sequence of triangles for
$\Sym^r X_0$. The first triple in (3) for this module is
$(0,12r,\delta^r)$. With $n_0,a_0,\alpha_0$ as for $M$, applying
$\om^{2n_0}$, shifting by $\langle a_0-12r\rangle$ and tensoring with
$k_{\alpha_0\delta^{-r}}$ gives the sequence (3) for $M$. These
operations preserve triangles and commute with syzygies in the stable category.
They preserve the extension classes between successive factors up to nonzero scalar
under dimension shifting. Thus
uniqueness gives $M$ up to projective summands.

On Tate cohomology in degree $0$, the first map to $M$ sends the cohomology of its source
isomorphically onto the socle of $\mathcal{T}_u(M)$ at a rational point. Since $H$
fixes $u$, the cyclic resolution of period $2$ preserves the
$H$-character under even syzygies. Hence
$\alpha_0|_H=\kappa^{\lfloor l/2\rfloor}$. By Appendix~\ref{app:stable},
$E=C_5\times{\mathrm{SL}}_2(5)$ with the second factor perfect. Moreover
$\kappa=\delta|_H$ has order $5$. Indeed an element fixing $Q$ and
acting trivially on $P/Q$ is unipotent on $P$, hence trivial in
the faithful action of the $11'$-group $E$.
Thus the linear characters of $E$ are the powers of $\delta$ and are
distinguished by restriction to $H$. Since $l=r+1$, this gives
$\alpha_0\delta^{-r}=\delta^{-\lfloor r/2\rfloor}$. Forgetting the
grading and applying $\om^{-(r\bmod2)}$ proves the theorem.
\hfill$\square$
\par\endgroup

\clearpage\section{\texorpdfstring{Thirteen simple modules at $p=11$}{Thirteen simple modules at p=11}}\label{app:mfirst}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\st\relax\newcommand{\st}{\underline{\operatorname{Hom}}}
\let\rad\relax\newcommand{\rad}{\operatorname{rad}}
\let\soc\relax\newcommand{\soc}{\operatorname{soc}}
\let\hd\relax\newcommand{\hd}{\operatorname{hd}}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Cone\relax\newcommand{\Cone}{\operatorname{Cone}}
\let\Sym\relax\newcommand{\Sym}{\operatorname{Sym}}
\let\TT\relax\newcommand{\TT}{\widehat{\mathrm{H}}}
\let\OO\relax\newcommand{\OO}{\mathcal{O}}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\ii\relax\newcommand{\ii}{\mathrm{i}}
\paragraph{Summands of permutation modules.}
This appendix determines the images of thirteen simple modules under one
stable equivalence. First find summands of permutation modules
and the action of the normaliser of a subgroup of order $11$.
To obtain the images of the simples it is also necessary to determine which
maps of complexes remain nonzero in the stable category. Use
the ordinary character tables, the Brauer character table of $M_{12}$,
the normalisers below and the decomposition matrix of
Appendix~\ref{app:mat}. For points of $\mathbb{P}^1(k)$ outside $\mathbb{P}^1(\mathbb{F}_{11})$ apply
Theorem~\ref{ap:pencil:answer}, proved using the basic order
determined in Appendix~\ref{app:order}. The calculation of the five
restrictions to a subgroup of order $11$ does not use that order.

Let $G=\mathbb{M}$, $k=\overline{\mathbb{F}}_{11}$, $\OO=W(k)$,
$P\simeq C_{11}^2$ a Sylow subgroup of $G$, $N=\Norm_G(P)=P:E$ and
$E=C_5\times{\mathrm{SL}}_2(5)$. Use right modules. For $0\le i\le4$
write $S_i$ for the simples in the following table and for $1\le i\le4$ write $Z_i$ for the other four simples.
\[
\begin{array}{c|rrrrr}
 i&0&1&2&3&4\\\hline
 \text{index of the character lifting }S_i&1&4&6&3&2\\
 \text{cover of }S_i&J1&P17&P16&P19&J2\\
 \text{cover of }Z_i&-&P14&P10&P5&P15
\end{array}
\]
The order of the $S_i$ corresponds to the edges of the Brauer tree of
$M_{12}$, starting at $0$. Omit subscripts in the names of the
covers in Appendix~\ref{app:mat}, writing for example $P17$ for $P_{17}$
and $J1$ for $J_1$, to distinguish them from projectives over $kN$ below.
Use the ordinary character numbers in CTblLib~\cite{CTblLib}. Thus
$S_4$ is $D_2$ in Appendix~\ref{app:pencil} and has dimension
$196883$. Write $s_{13},s_F,s_1,s_4$ for the simples with covers
$P13,P20,P1,P4$, respectively. Let $Q$ be a line in $P$ with
generator $q$. Write
\[
 H=\Cent_G(Q)/Q=M_{12},\quad K=\Norm_G(Q)/Q,\quad
 H_0=\Cent_N(Q)/Q=C_{11}:C_5,\quad J=\Norm_N(Q)/Q .
\]
As in Appendix~\ref{app:stable} under \emph{Centralisers and normalisers}, the two centralisers split off $Q$, and $K/H\simeq J/H_0=C_{10}$
via the action on $Q$. The complement $E_Q$ in $J$ acts on coordinates
along and across $Q$ by $\alpha,\beta$ respectively, with
$\alpha^5=\beta^5$ and both of order $10$. Here and below the action
on operators is right conjugation.

\subsection*{The five restrictions to subgroups of order $11$}
The following calculation of simple reductions does not
use the full decomposition matrix. Multiply each of the
$86$ characters of defect $0$ by all $194$ ordinary
irreducible characters. The products are projective. For
each $j$ from $1$ to $7$ restrict their coefficient vectors
to the block of $\chi_j$. The vectors with entry $0$ at $j$ are
nonnegative combinations of the columns of the decomposition matrix
with entry $0$ at $j$, by Brauer reciprocity.
If their rank is $l-1$, where $l$ is the number of simples
of the block, exactly one column has nonzero entry at $j$.
Indeed the full decomposition
matrix has full column rank since the restrictions of ordinary
characters span the space of class functions on the regular classes. It is block diagonal,
so the $l$ columns are independent. Row $j$ is nonzero since $\chi_j(1)>0$.

Taking scalar products and computing the ranks
gives the following numbers. The last line is the gcd of
the coefficients at $j$ in all $16\,684$ products.
\[
\begin{array}{c|rrrrrrr}
j&1&2&3&4&5&6&7\\\midrule
\text{number vanishing at }j&16598&9584&6389&4610&3415&3409&2711\\
\text{rank}&44&44&44&44&9&44&9\\
\gcd&1&1&1&1&1&1&1
\end{array}
\]
Thus in the case of rank $l-1$ the unique nonzero entry is $1$.
The characters $\chi_j$ can then be afforded over $\operatorname{Frac}\OO$.
Indeed the projective covers of the simples are defined over $\OO$ by idempotent
lifting. Since each $\chi_j$ is rational its Schur index
over this field divides every one of these coefficients.

By Brauer's third main theorem~\cite[Theorem~1.15]{Sam14} the subsection of the principal
block at $q$ uses the principal block of $\Cent_G(Q)$. As shown below,
$\Cent_G(Q)\simeq Q\times H$ and the principal block of $H$ has five
simples. There is only one class of elements of order $11$ and
$P$ has exponent $11$, so this is the only nontrivial subsection
up to conjugacy. Hence $l=50-5=45$ by Brauer's
formula~\cite[Theorem~1.37]{Sam14}. For $j=5,7$ the
block of $\chi_j$ has defect $1$ and eleven ordinary characters.
The rank gives $e=l\ge10$ since some column contains $\chi_j$, and
$e+10/e=11$ gives $e=10$ by~\cite[Theorem~8.6]{Sam14}. All seven reductions are therefore
simple, and rationality gives self-duality over the fraction field.
Multiplying an isomorphism to
the dual over the fraction field by a scalar gives a map of
lattices nonzero on reduction. It is then an isomorphism on
reduction by simplicity, and hence an isomorphism of lattices.

For the restriction of the character of degree $196883$ to $Q$
use the component of conformal weight $2$ of the $\mathbb{Z}[1/2]$-form of the
moonshine module of Borcherds and Ryba~\cite[Theorem~3.2]{BR96}.
By \cite[Theorem~4.7]{BR96}, $\TT^1$ vanishes for class $11$A.
The component of weight $2$ is a graded summand, so the same vanishing
holds there and after extension to $\OO$. The action on this
component of dimension $196884$ is nontrivial
\cite[Introduction and pp.~16--18]{Mat01}. By the ordinary degrees
the constituents are $1$ and $\chi_2$. They have distinct simple
reductions and split over $\OO$ by Section~5 of
Appendix~\ref{app:low}. By the classification of $\OO Q$-lattices
in Appendix~\ref{app:period}, under \emph{Restriction to a cyclic subgroup
and periods}, vanishing of odd Tate cohomology leaves
only trivial and free summands. Applying the argument with the
tensor square under \emph{Restriction to $Q$} in
Appendix~\ref{app:period} gives the same description on
$Q$ for all five characters.

The lattices with characters $\chi_5$ and $\chi_7$ have trivial
source by the argument under \emph{Restriction to a cyclic subgroup
and periods} in Appendix~\ref{app:period}, since their values at
$q$ are $66,99$, respectively. Both are therefore summands of
$\OO[Q\backslash G]$.

For a lattice with character $\chi$ whose restriction to $Q$
is a sum of trivial and free lattices, reduction commutes with
Tate cohomology in even degrees. At an $11$-regular element $h\in H$ the
Brauer character of this cohomology is $\chi(qh)$. This follows by
the calculation under \emph{Restriction to a cyclic subgroup and periods}
in Appendix~\ref{app:period}. Since $q$ and $h$ are powers of $qh$,
$|qh|=11|h|$ and $|\Cent_G(qh)|=11|\Cent_H(h)|$. In the order of the
regular classes of $H$ in CTblLib~\cite{CTblLib} the possible columns of the character table of the Monster are
\[
 34,\ 74,\ 75,\ 109,\ 110,\ \{132,133\},\ \{132,133\},\
 147,\ 162,\ 163,\ \{179,180\},\ \{179,180\},\ 192 .
\]
Both choices in each pair give the same five traces.
Comparing them with the restrictions of the characters of $H$ to the regular classes
gives for $T_i=\TT^0(Q,S_i)$ the alternating sum along
the following path from vertex $0$ to vertex $i$, with sign
$+$ at vertex $i$.
\[
                 1,\quad54,\quad144,\quad120,\quad45,\quad(16,16).
\]
The five edges correspond to the simple $M_{12}$-modules of
dimensions $1,53,91,29,16$. The path can be checked using ordinary
characters.
Let $\rho_i$ be the ordinary characters of $M_{12}$ in
the order of CTblLib~\cite{CTblLib}.  The ordinary irreducible characters of the principal block have degrees
$1,54,144,120,45,16,16$ in the order used below.  Their
restrictions to the regular classes have rank $5$, and the two
characters of degree $16$ restrict identically.  In the Brauer tree of this block
there are five edges and the two characters of degree $16$ form the exceptional
vertex.  Indeed two different vertices of a tree with more than
one edge cannot have the same incident edges.

The characters $\rho_2,\rho_8$ have degrees $11,55$ and defect
$0$.  Hence the following are projective characters.  For the
exterior and symmetric powers use that $3!$ is a unit.  Their
components in the principal block in the stated order, by ordinary scalar products,
are
\[
\begin{array}{c|rrrrrrr}
 &1&54&144&120&45&16&16\\ \hline
 \rho_2^2                  &1&1&0&0&0&0&0\\
 \rho_2\rho_7              &0&1&1&0&0&0&0\\
 \rho_2\rho_6              &0&0&1&1&0&0&0\\
 \bigwedge^3\rho_2         &0&0&0&1&1&0&0\\
 \operatorname{Sym}^2\rho_8&1&4&3&0&1&1&1 .
\end{array}
\]
Thus the first four projective characters give individual edges.
In the last calculation the vertex of degree $45$ occurs without
its known neighbour of degree $120$.  It must be incident with
the one remaining edge, necessarily the edge to the exceptional
vertex. This proves the asserted path.
Each $T_i$ is consequently simple on $K$. Since $S_i$ is
self-dual and its restriction to $Q$ is a sum of trivial and
free modules, $T_i$ is the image of the invariants in the
coinvariants. Dualising this map gives $T_i\simeq T_i^\vee$.

\subsection*{Trivial source modules from two ordinary characters}
To distinguish extensions of the same simple $H$-module to $K$,
consider a summand $L$ of a sum of copies of $k[Q\backslash G]$.
For any $kG$-module $V$
\[
 \st_G(L,V)\simeq\Hom_K(L[Q],\TT^0(Q,V)),\qquad L[Q]=\TT^0(Q,L).
 \tag{1}
\]
For the permutation module itself, (1) follows by the adjunction in the stable category
between induction and restriction. Its $Q$-fixed cosets are just
the cosets represented by elements of $\Norm_G(Q)$. These span
the regular right $kK$-module. Under adjunction the map in (1)
is evaluation on the coset $Q$ followed by $K$-linear extension.
The other $Q$-orbits have size $11$ and contribute zero to Tate cohomology.
Taking summands proves (1). In particular the nonprojective indecomposables in
this additive category correspond bijectively to the indecomposable
projectives over $kK$. Idempotents lift to the integral permutation
module, since the endomorphism ring reduces onto the modular one
by lifting the sums over orbits on pairs of cosets. Isomorphic reductions of two summands have
isomorphic lifts by lifting both inverse maps and using Nakayama.
This also shows that an indecomposable integral summand stays
indecomposable on reduction.

Consider the components of $\chi_7\chi_2$ and $\Sym^2\chi_5$ in the principal block.
By the restrictions to $Q$ above and the tensor identity for induction,
the corresponding lattices are summands of sums of copies of
$\OO[Q\backslash G]$ and $\OO G$. Here the symmetric square splits
off the tensor square since $2$ is a unit. Neither lattice has a
projective summand. Indeed by Appendix~\ref{app:mat}, for each
product and each column of the decomposition matrix there is a nonzero
entry in a row with coefficient $0$ in the product.
Thus both lattices are summands of sums of copies of $\OO[Q\backslash G]$
by Krull--Schmidt.
On restricting $\TT^0$ of these lattices to $H$ the multiplicities of the projective indecomposables
at the five edges are respectively
\[
                      (0,1,1,1,0),\qquad (1,3,1,1,1).
\]
This is checked by the values at $qh$ and linear independence of
projective characters on regular classes, so no other blocks can
contribute. Each projective indecomposable over $K$ involved
restricts to one projective indecomposable over $H$, by the
calculation of the ten extensions under \emph{Restriction to a
cyclic subgroup and periods} in Appendix~\ref{app:period}.
Here the extensions of the simple modules are the twists of
$T_i$ by the characters of $K/H$.

For each product enumerate the vectors of multiplicities of the ordinary irreducible characters
bounded componentwise by those of the product. Group them
according to which single projective character of $H$ they give on
the section. The two choices in each pair of columns of the Monster table again
give equal values on all the constituents. In the second product the summand containing $\chi_1$
gives the first projective and contains $\chi_{34}$, as proved
for this symmetric square under \emph{Restriction to $Q$} in
Appendix~\ref{app:syzygy}.
For the five projectives in order the numbers of possible vectors
before requiring their sum to give the product are $(0,1,1,1,0)$
and $(3,14,3,8,2)$, respectively. In the second list the condition
that $\chi_1$ occurs only in the summand giving the first projective
leaves $(3,10,3,5,2)$. Requiring the sum with the specified multiplicities
to give the product leaves a unique decomposition up to order in
each case.

\[
\begin{array}{c|l|l|l}
 &\text{ordinary character indices}&\hd=\soc&\text{other factors}\\\hline
 M_1&4,9&S_1& Z_1\\
 M_2&6,10&S_2& Z_2\\
 M_3&3,18&S_3& Z_3\\\hline
 M_0&1,21,34&k+s_{13}&Z_2+s_1\\
 M_4&2,14&S_4&Z_4\\
 B_1&10,21&Z_2&S_2+s_{13}\\
 B_2&9,18,22&Z_1+Z_3&S_1+S_3+s_F\\
 B_3&10,14,36&Z_2+Z_4&S_2+S_4+s_4
\end{array}
\]
The second product also contains two summands on $[4,9]$ which
need not be distinguished. In this table $B_i$ always denotes a
trivial source module. The argument uses similar symbols later for lifts to the derived category.

To prove the assertions about the head and socle, observe that each named
summand is unique in its product with the indicated rational character.
Thus it is self-dual. So are its composition factors. Indeed
the reductions of the characters at $9,10,18,14$ give this
first for $Z_1,Z_2,Z_3,Z_4$, respectively. Use $21,34,22,36$
in turn for $s_{13},s_1,s_F,s_4$.
Being indecomposable of length greater than $1$, each summand
has socle in its radical. Only repeated factors can enter its head,
and then at most once. All must occur since a projective cover
lifts to a surjection onto the lattice by projectivity and
Nakayama's lemma. For $M_i$ with $1\le i\le4$ the sole repeated
factor is $S_i$, so the module has simple head and socle and is uniserial of length $3$. For $M_0$ the two possible columns are required
at $1,21$, for $B_1$ the sole column is required at $10$, and
for $B_2,B_3$ the two possible columns are required at $9,18$
and $10,14$, respectively. Finally the columns $P10,P1$
have disjoint supports, so there are no extensions in either
direction between their heads. Thus
$\rad M_0/\soc M_0=Z_2\oplus s_1$.

Apply (1) to the surjections $M_i\to S_i$, which are nonzero in the stable category because
a map to a simple factoring through a projective would split off
its cover. Thus $M_i[Q]$ covers $T_i$. In each case $B_i[Q]$
lies above the same edge as $M_i[Q]$, is self-dual, and is different
by the different ordinary characters and the lifting assertion after
(1). Hence it covers $T_i\otimes\alpha^5$, the only other self-dual
extension. This determines the actual sign without any period
convention.

\subsection*{The stable equivalence and the action on a line}
Use the differential in (3) of Appendix~\ref{app:stable},
including its lift to the normaliser of $\Delta Q$. Write $C=[U\to V]$ for the
complex denoted there by $[bV\to bkG]$, in degrees $-1,0$, and let
$F=-\otimes_{B_0(kG)}C$ on the stable category. This is the construction of
\cite[\S6.2.1, Theorem~6.3]{Rouq01} after reduction to $k$, with
the Rickard equivalence for the blocks with cyclic defect groups specified in Appendix~\ref{app:stable}.
In the notation here this equivalence is from $H$ to $H_0$,
and its extension is from $K$ to $J$ on the parts over these blocks.
In particular the group denoted by $J$ under \emph{Blocks with cyclic defect groups}
of Appendix~\ref{app:stable} is $H_0$ here.
The same appendix proves the tensor identities for this differential
and constructs the bimodule giving $F$. On the trivial module the term
in degree $-1$ is zero. Indeed $W_0=0$ in the construction of the local
projective cover there, so (5) of that appendix gives
$k\otimes_{B_0(kG)} U=0$. The term in
degree $0$ gives $k$. Thus $F(k)\simeq k$ without any further
shift. Use this same functor throughout the calculations of
restrictions, shifts and images of simple modules.

\paragraph{Coordinates for the action of $E$.}
The following convention relates the right action to the matrices
in the calculations. Represent the right conjugation $u\mapsto s^{-1}us$
on the plane by a matrix $R(s)$ on columns. Then
$R(st)=R(t)R(s)$. Thus a representation $\rho$ of the matrix
group gives the right action $v s=\rho(R(s))v$ on columns.
In particular the matrix $2\,{\mathrm{Id}}$ represents the element
acting by multiplication by $2$ on the right. The exponent of $2$
in its eigenvalue is the exponent specifying the scalar action. For the two eigenvectors
on a fixed line and its complement the weights are $\alpha,\beta$
in this convention. The right coset $E_Qs$ gives the line
$R(s)\langle x\rangle$, which explains the use of left matrix
multiplication on the induced modules.

Wilson~\cite[\S11, p.~15]{Wil88} gives the two normalisers. To deduce the
centralisers also use the uniqueness of the class of elements
of order $11$ in $G$ and $\Cent_{M_{12}}(Y)=Y$ for $|Y|=11$.
Since all nonidentity powers of $q$ are conjugate,
$|\Norm_G(Q):\Cent_G(Q)|=10$, and the kernel of the action of $\Norm_G(Q)$
on $Q$ is $Q\times M_{12}$. A Sylow subgroup containing $Q$
is $Q\times Y$, hence self-centralising. The action of $E$ on
the plane is faithful and transitive on nonzero vectors. For the
latter assertion, two Sylow subgroups containing the same element
of order $11$ are conjugate in its centraliser since both are
abelian.

For completeness the matrices can be chosen, over $\mathbb{F}_{11}$,
to be
\[
  g_0=\begin{pmatrix}4&0\\0&3\end{pmatrix},\qquad
  g_1=\begin{pmatrix}1&1\\-2&-1\end{pmatrix},\qquad 2\,{\mathrm{Id}}.
\]
Indeed the determinant on $\mathrm{SL}_2(5)$ is trivial by perfection. Choose a
generator of a subgroup of order $5$ giving eigenvalues $4,3$.
In the projective $\mathfrak{A}_5$ choose an involution whose product with
this $5$-cycle has order $3$, as for $(12345),(12)(34)$.
They generate $\mathfrak{A}_5$, since a proper subgroup of order divisible
by $30$ would have index $2$. Take the lift of the involution
whose product with $g_0$ has trace $1$. Its square is $-{\mathrm{Id}}$, so the two
lifts generate the factor $\mathrm{SL}_2(5)$. Trace $0$, determinant $1$ and
the trace of $g_0g_1$ determine $g_1$ up to diagonal conjugation.
Neither eigenspace of $g_0$ is fixed by $g_1$, so this plane is absolutely irreducible.
Thus the central $C_5$ acts faithfully by scalars and generates
the full scalar group with $-{\mathrm{Id}}$.
By transitivity take $Q$ to be the first axis.
Its stabiliser has order $50$ and so equals
$\langle g_0,2\,{\mathrm{Id}}\rangle$. The two characters $\alpha,\beta$ have
order $10$ with equal fifth powers.

Let $W$ denote this plane. The second plane $W'$ is given on the
first two matrices by
\[
 \operatorname{diag}(5,9),\qquad
 \begin{pmatrix}8&1\\1&-8\end{pmatrix},
\]
and has the same scalar action. Indeed conjugation of the abstract
$\mathrm{SL}_2(5)$ by a matrix of nonsquare determinant interchanges
the two classes of elements of order $5$, as is seen on upper unitriangular
matrices. It fixes the centre, so extends by the identity on
scalars. The new eigenvalues are the squares of the old ones,
and the same trace and determinant calculation gives these matrices.

The symbols $0,\ldots,5,\mathrm{A},\mathrm{B},\mathrm{C}$ on the
factor $\mathrm{SL}_2(5)$ denote respectively
\[
  \operatorname{Sym}^rW\ (0\le r\le5),\quad
  W',\quad\operatorname{Sym}^2W',\quad W\otimes W'.
\]
Here is a short check of completeness. For the lifted character on
the factor $\mathrm{SL}_2(5)$ let $d$ be its degree and $b_4,b_3,b_5,b'_5$ its
values at order $4$, order $3$ and the two classes of order $5$.
The two central elements and the pairs of classes differing by the
central involution give the numerator of the squared norm as
\[
  2d^2+30b_4^2+40b_3^2+24(b_5^2+(b'_5)^2).
\]
These counts follow by lifting the cycle types of $\mathfrak{A}_5$.
For $W$ the four values are $0,-1,a,a'$ with $a,a'$ the roots of
$u^2+u-1$, and $W'$ exchanges $a,a'$. With
$h_0=1,h_1=u,h_{i+1}=uh_i-h_{i-1}$ the values on $\Sym^i W$
are $h_i$ at the four entries. Substitution gives $120$ in
each of the nine cases. Characters of equal degree differ
on the centre or the classes of elements of order $5$, and the squares of the
degrees sum to $120$. Character orthogonality applies since the
order is prime to $11$. Twisting by $\delta^j$ for
$\delta=\det W$, $0\le j<5$, gives all five scalar actions
for each symbol, since $\delta(2\,{\mathrm{Id}})=2^2$. Write
$rt$ for the symbol $r$ with scalar eigenvalue $2^t$,
$0\le t<10$, and $P_{rt}$ for its projective cover over
$kN$. Thus $t$ has the parity of the tensor degree of the
symbol. These are all $45$ simples by inflation, since $P$
is a normal $11$-subgroup. Their covers are induced from $E$.

Take $x,y$ by averaging the section given by the logarithms as in
Appendix~\ref{app:pencil}. Along $Q$ the ideal $(x)$
is $(q-1)$, and modulo this ideal $y$ is the logarithm of
the chosen generator of $P\cap H$. Indeed averaging changes the
logarithms by elements of $(\rad kP)^{11}\subseteq(q-1)\rad kP$,
so $x$ is $q-1$ times a unit. Thus for the copies of
$kP/(x)$ with generator of weight $\beta^j$, and the maps given
by powers of $y$, use the same generators as in the calculation
with permutation modules. Take the ordinary tensor product
of modules for the Monster.

For the action on Tate cohomology take a
$kG$-module $S$ in the principal block. The term in degree $-1$
after tensoring is the induction from $\Norm_N(Q)$ of
$S\otimes_{k\Cent_G(Q)}\widetilde U$ by (5) of Appendix~\ref{app:stable}.
Here $\widetilde U$ is projective over the group algebra of
$\Norm_{G\times N}(\Delta Q)/\Delta Q$, hence on restriction to the
centralisers it is projective over
$kQ\otimes k[H\times H_0^{\mathrm{op}}]$.
As in the proof of (6) there, on restriction to $Q$ the terms for
all cosets other than $\Norm_N(Q)$ are free, since the other lines
intersect $Q$ trivially. On the term for $\Norm_N(Q)$ there is a natural
isomorphism
\[
 \TT^j(Q,S)\otimes_{kH}(\widetilde U)_Q
 \ \longrightarrow\
 \TT^j(Q,S\otimes_{k\Cent_G(Q)}\widetilde U).
 \tag{2}
\]
For fixed $u\in\widetilde U$, apply Tate cohomology for $Q$ to
$s\mapsto s\otimes u$, using the common central $Q$-action.
An element of $Q$ acts trivially on Tate cohomology, so the result factors
through central coinvariants and is balanced over $H$. The map
is an isomorphism for the free module of the algebra just given,
hence on summands. Naturality under simultaneous conjugation
proves full equivariance, including the change of cyclic
cohomology generator in odd degree. This avoids requiring an
equivariant choice of a decomposition of $\widetilde U$ into
tensor products. On this coset the differential is the lift of
the local map followed by the inclusion into the restriction of the term in degree $0$. By (2) the induced map on Tate cohomology is obtained by tensoring with the
map on $Q$-coinvariants, as in (6) of Appendix~\ref{app:stable}. In particular there is no multiplication
by the total number of cosets. The construction is compatible
with cup products in cyclic cohomology.

In each degree of Tate cohomology the resulting two terms give
the Rickard equivalence for the blocks of $H,H_0$, with the action
of $K/H\simeq J/H_0$. This induces an equivalence of bounded
derived categories for the sums of blocks of $K,J$ over these
two blocks. Indeed restriction gives the equivalence on $H,H_0$.
Use projective resolutions over the extensions, which restrict
to projective resolutions. The complexes of maps over the
extensions are the invariants of the restricted complexes of maps
under the quotient. Taking these invariants is exact, and induction
commutes with the equivalence by the tensor identity. Every object
is a summand of its restriction followed by induction since $10$
is invertible. The image of the fully faithful functor is closed under direct summands since idempotents split in the bounded derived category. Equivalently one can work with the bimodule
induced from the fibre product over the common quotient. This
argument does not require a splitting of either extension.

By (1) of Appendix~\ref{app:stable} write
$T_i|_{H_0}=W_i\oplus G_i$, with $W_i$ projective and $G_i$
the unique nonprojective indecomposable summand. Take this decomposition over $J$ as in the construction of the differential there. Tensoring
the chosen differential with $T_i|_H$ uses just the head of its
source as a left module. The resulting map is the projective
cover of $W_i$ for even $i$, and of $W_i\oplus G_i$ for
odd $i$, followed by inclusion. Cancelling the identity on
$W_i$ leaves $G_i$ or $(\Omega G_i)[1]$, respectively.
Take the extension $T_i$ in degree $0$ of Tate cohomology.
In degree $j$ there is the additional twist by
$\alpha^{-\lceil j/2\rceil}$ as in \S\ref{ap:stable:eleven}.
On $H_0$, with $\kappa=\beta|_{C_5}$, the lengths of the $G_i$
are $d_i=1,9,3,7,5$ in order, by restriction to the Sylow
normaliser in $H$ and dimension modulo $11$. Self-duality
gives head $\kappa^{-(d_i-1)/2}$. Taking the syzygy adds $d_i$
to the exponent of $\kappa$ in the head and changes the length to $11-d_i$.
Thus with $\epsilon_i=i\bmod2$ the stalk is in degree
$-\epsilon_i$, of length $i+1$ and head
$\kappa^{-\lfloor i/2\rfloor}$ on the pointwise stabiliser.

By the argument following (7) in \S\ref{ap:stable:eleven},
$\Omega^{\epsilon_i}F(S_i)$ has on each subgroup of order $11$
exactly $i+1$ trivial summands apart from free summands, and at $Q$ the element $y$ acts on
Tate cohomology by a single Jordan block of length $i+1$.

\subsection*{The other directions and the shift}
Apply the \hyperref[app:lines]{theorem on the four local
modules} at the nonrational points. The coordinates $x,y$ are the
elements obtained by averaging above.
For the generic Jordan type of $S_i$ use the argument under
\emph{The generic Jordan type of $D_2$} in Appendix~\ref{app:pencil}
with $u=x+ty$. Form the chains for $u$ from the generators
of the free summands for $x$ as there. The quotient has rank $\dim T_i$ over $k[[t]]$. The matrix $B(0)$
there represents $y$ on $T_i$. By $T_i|_{H_0}=W_i\oplus G_i$
its blocks have sizes $d_i$ once and $11$ with multiplicity
$(\dim T_i-d_i)/11$. This again gives the largest possible
ranks of the powers, and the generic stable Jordan type is $[d_i]$.

For the assertion at \emph{every} nonrational point apply
Theorem~\ref{ap:pencil:answer}. The calculation there for the module of dimension
$196883$ gives a single nonprojective Jordan block of length $5$.
The argument on the tensor square uses maximal Jordan type
and distinguishes the five principal summands by their
dimensions modulo $11$. The term of $C$ in degree $-1$
comes by induction from rational lines, so after tensoring
it is free over $k[ax+cy]$ at every nonrational point $[a:c]$. Thus the same types
hold for $F(S_i)$.

Hence $\Omega^{\epsilon_i}F(S_i)$ satisfies
the two conditions
on Jordan blocks in Appendix~\ref{app:lines}, with $l=i+1$.
Here an odd syzygy replaces the length $d_i$ by $11-d_i$.
Use the grading argument there for the normalised stable
equivalence of Morita type. Only the action of the pointwise
stabiliser on the top is needed to determine the twist.
The result of that appendix gives the twisted symmetric power up to
an even syzygy.

Let $\delta$ be the determinant and define $X_0$ by
$\xi_x b_y-\xi_y b_x$ as in that appendix. The claim is that in the stable category
\[
 F(S_i)\simeq\Omega^{-i-12\epsilon_i}\Sym^i X_0
                    \otimes k_{\delta^{-\lfloor i/2\rfloor}} .
\]
Indeed let $r=\lfloor i/2\rfloor$. The pointwise stabiliser
acts on the socle by $\kappa^{i-r}$, so the exponent of
the determinant is $t=-r$ modulo $5$. For $i=0$ the
assertion follows from $F(k)=k$. For $1\le i\le4$ use the
calculation under \emph{Determining the shift} in
\S\ref{ap:stable:eleven}. It uses precisely the
restrictions above, the symmetric power description and
self-duality of $S_i$. In particular it does not use the
character of the full stabiliser. For $t=-r$ the formula there
gives the exponents $b=-13,-2,-15,-4$ in order. The coproduct with $x,y$ primitive
is used only for $kN$-modules. No compatibility of $F$
with tensor products or duality is required.

In the bounded derived category of $kN$ use the
coproduct on $R=kP=k[x,y]/(x^{11},y^{11})$ with $x,y$ primitive and the usual
signs for tensor products of complexes. Denote its duality
by $(-)^\vee$. The kernel of the map $(x,y):R^2\to R$ presenting
$\Omega^2 k$ has generators
\[
 a=(x^{10},0),\qquad b=(-y,x),\qquad c=(0,y^{10}).
\]
In $X_0$ the submodule $k_\delta$ has degree $12$, so the
lift of $b$ in degree $2$ has weight $\delta$. Map the projective cover
of $k_\delta$ to $X_0$ by this lift. Its kernel is its socle,
since this is the annihilator of $b$ and annihilates the
lift by degree. The cokernel has dimension $3$. Modulo
$k_\delta$ the two remaining generators transform as
the Frobenius twist of $W$, isomorphic to $W$. Multiplication
from this copy of $W$ to $k_\delta$ is nonzero since the
relation $ya+x^{10}b=0$ represents $b_x\xi_y$ in the tensor product of the two cyclic
resolutions and has nonzero coefficient in the extension.

Dualise this map and tensor by $k_\delta$. The resulting
complex $T=[X_0^\vee\otimes k_\delta\to P_{00}]$ in
degrees $0,1$ has $\mathrm{H}^0T=B=R/(\rad R)^2$, $\mathrm{H}^1T=k$.
Indeed the former has head $k$ and radical $W$, by the
cokernel calculation. In
$L_{ab}=\Sym^a T\otimes\Sym^b(T^\vee)$ for $0\le a\le3$,
$0\le b\le2$ let $A_{ab}$ be the kernel of the sum $C$ of the
contractions over all pairs. It is a direct summand. Indeed let $I$
insert the tensor in $T\otimes T^\vee$ corresponding to $1_T$,
followed by symmetrisation. Then $CI-IC=(2+a+b)1$ in bidegree $(a,b)$.
Contracting the two inserted factors gives $\dim T^0-\dim T^1=2$,
and contracting just one of them gives $a+b$ in all. On a vector of bidegree $(i,j)$ killed by $C$,
the operator $CI^h$ acts as $h(1+i+j+h)I^{h-1}$. These
coefficients are units for $h>0$, $i+h\le3$, $j+h\le2$.
Thus the image of $I$ from bidegree $(a-1,b-1)$ splits off
by induction, with complement $A_{ab}$.

In the stable category $T\simeq\Omega^{-2}X_0$ by the duality below,
and $T^\vee\simeq X_0\otimes k_{\delta^{-1}}$. Hence
$A_{ab}\simeq\Omega^{-2a}\Sym^{a+b}X_0\otimes k_{\delta^{-b}}$
in the stable category. Indeed the defining extension of $X_0$ gives
$\bigwedge^2 X_0\simeq\Omega^2 k_\delta$ there. On the
associated graded objects the two factors of the extension
are invertible of even degree. Thus multiplication and
insertion of the exterior square have the matrices for
two ordinary variables. In bidegree $(a,b)$ multiplication
has a section obtained by averaging over the choices of $a$ out
of $a+b$ factors. Its kernel is the image of multiplication by
the determinant on the component of bidegree $(a-1,b-1)$,
by injectivity and dimension. These maps preserve the
filtrations, with the induced filtration on the alternating
square, and $a+b<11$. The triangles for successive quotients
therefore give this decomposition in the stable category. Cancelling
$L_{a-1,b-1}$ gives the formula, taking a term with a
negative index to be zero. The five representatives $Y_i$ are
$A_{00},A_{10}[11],A_{11},A_{21}[11],A_{22}$.

\paragraph{A second determination of the shift for $S_4$.}
For $S_4$ the shift can be determined using only duality and the
description in Appendix~\ref{app:lines}. For the normaliser use
the coproduct with $x,y$ primitive and set
\[
 M_{4,-2}=\Sym^4 X_0\otimes k_{\delta^{-2}} .
\]
The pointwise stabiliser acts on the socle by $\kappa^2$ on
the indecomposable summand of length $5$. This already fixes the twist, since
$\delta$ restricts to a generator of its character group.
Thus $F(S_4)\simeq\Omega^b M_{4,-2}$ in the stable category for some even $b$.

The dual of the defining extension gives
$X_0^\vee\simeq\Omega^{-2} X_0\otimes k_{\delta^{-1}}$ in the stable category.
Indeed after the shift and twist it suffices to compare two
nonzero extensions of $\Omega^2 k$ by $k_\delta$. Their space
is one-dimensional, since in degree $3$ the fixed space is
$(U^*\otimes U^*\otimes\det U)^E$ for the absolutely irreducible
two-dimensional module $U=kx+ky$ defined over $\mathbb{F}_{11}$. Even syzygies
act by tensoring with even syzygies of $k$. Interchanging two
copies of the same even syzygy of $k$ acts as the identity in the stable
category. Indeed invertibility makes the interchange a scalar,
and restriction to the Hopf subalgebra $k[x]$ shows that this scalar is $1$.
Since symmetrisation splits, $M_{4,-2}^\vee\simeq\Omega^{-8}M_{4,-2}$
in the stable category. For $n>0$ the dimensions of
$\operatorname{Ext}^n_{kN}(k,F(S_4))$ and
$\operatorname{Ext}^n_{kN}(k,F(S_4)^\vee)$ agree. Indeed the latter
is the dimension of $\operatorname{Ext}^n_{kN}(F(S_4),k)$, and the
equality follows over $kG$ from $F(k)=k$ and self-duality
of $S_4$. This uses no compatibility of $F$ with tensor products
or dualities.

These dimensions are unbounded. To see this for $M_{4,-2}$, use the
map $k_{\delta^2}\to M_{4,-2}$ from the fourth power of the first line
in $X_0$. On restriction to every shifted cyclic subgroup it is nonzero in the stable category by the symmetric power
calculation. Thus the induced map on cohomology is injective on
\[
        (k[b_x,b_y]\otimes k_{\delta^2})^E
\]
in positive degrees. Indeed choose a direction $[a:c]$ with
the given homogeneous polynomial nonzero at $(a^{11},c^{11})$.
Its cyclic restriction is a nonzero scalar times a power of
the periodicity class in degree $2$, so its composite is nonzero.
Here restriction to $P$ gives an isomorphism of cohomology with the indicated
invariants on taking the polynomial part, since $11\nmid |E|$.
A nonzero homogeneous polynomial of character $\delta^{-2}$
exists by interpolating on an orbit of a vector with trivial stabiliser and applying
the idempotent of $kE$ associated with $\delta^{-2}$. Multiply it by the monomials of degree $m$
in two independent invariants of the same degree. Such invariants
are obtained by multiplying translates of two linear forms from
distinct $E$-orbits in the projective space of linear forms. Their ratio is nonconstant, so these
$m+1$ products are independent. This proves unboundedness, which
persists after any fixed shift.
Now equality of these dimensions for $\Omega^b M_{4,-2}$ and
$\Omega^{-b-8}M_{4,-2}$ would give eventual periodicity if $2b+8\ne0$.
Hence $b=-4$. As in \S\ref{ap:stable:eleven}, the character of $E_Q$ on the head is therefore
$\alpha^4\alpha^{-2}(\alpha\beta)^{-2}=\beta^{-2}$,
with no choice of an extension by a scalar character.

\subsection*{Cones of the maps for the subgroups of order $11$}
The character of $E_Q$ on the head of the image of $T_i$ under the local Rickard equivalence, after undoing the shift,
is $\omega_i=\alpha^{5\epsilon_i}\beta^{-\lfloor i/2\rfloor}$.
Indeed the cohomology is concentrated in column $-\epsilon_i$, so in total degree $-\epsilon_i$ only degree $0$ of Tate cohomology
contributes by (2). Apply \emph{The character of the stabiliser
on the top} in \S\ref{ap:stable:eleven} to the actual extension
$T_i$. A change of extension by a character of $K/H$ cancels
between the two factors in the construction of the differential.
Tensoring with $T_i$ introduces its twist once. With right
conjugation the even shift in $\Omega^{\epsilon_i}Y_i$ contributes
$\alpha^{-\lfloor i/2\rfloor-6\epsilon_i}$.

Let $I_j$ be obtained by inflating the projective cover over $kJ$ of the simple module
of character $\beta^j$ to $\Norm_N(Q)$ and inducing
to $N$. The complexes below have terms in degrees $-1,0$.
The single term $I_{-2}$ is in degree $0$.
\[
\begin{array}{c|c@{\qquad}c|c}
 M_0&I_1\xrightarrow{y}I_0&
 M_4&I_{-2}\\
 M_1&I_6\xrightarrow{y^2}I_4&B_1&I_1\xrightarrow{y^2}I_{-1}\\
 M_2&I_2\xrightarrow{y^3}I_{-1}&B_2&I_7\xrightarrow{y^3}I_4\\
 M_3&I_7\xrightarrow{y^4}I_3&B_3&I_2\xrightarrow{y^4}I_{-2}
\end{array}
\]
Indeed use the computation under \emph{Permutation modules and
the signs of ordinary characters} in Appendix~\ref{app:stable}.
There $L'/Q$ is the group denoted here by $J$. Apply (1) over $N$ to both terms
of the image of each trivial source module and use (2) for the
differential. Inflating and
inducing the five complexes computed there gives the entries
for $M_i$. Twisting by $\alpha^5=\beta^5$ adds $5$ to both
indices modulo $10$, giving the entries for $B_1,B_2,B_3$.
For a complex of two terms it suffices to take the cone of a
single map. The cone of an identity map is zero, and isomorphic
arrows have isomorphic cones. This argument concerns only two
terms and makes no assertion about replacing the differentials
of a longer complex separately by their classes in the stable category.

For $i=1,3$ the Dickson invariant gives
a triangle $J_i\to Y_i\to F(M_i)\to$, and for $i=2,4$ a triangle
$J_i[-1]\to F(M_i)\to Y_i\to$, with
\[
 (J_1,J_2,J_3,J_4)=(A_{01}[-11],A_{20}[22],A_{12}[-11],A_{32}[11]).
\]
Here are details of these triangles. For $i=1,2,3$ let
$L$ be the cone of the class
\[
 k_{\delta^{-1}}[-24]\longrightarrow k,\qquad
 b_xb_y^{11}-b_x^{11}b_y .
\]
It has the required weight since the matrices are defined
over $\mathbb{F}_{11}$. Before induction write $I(\lambda)$
for $R/(x)$ with generator of weight $\lambda$ over $P:E_Q$.
The factor $b_y$ gives the class
$k_{\beta^{-1}}[-2]\to k$ with cone
\[
 L_Q=[I(1)\xrightarrow{y} I(\beta^{-1})]
 \qquad\text{in degrees }0,1
\]
by the cyclic resolution in $y$. The factorisation through
$b_y$ gives a map $L|_{P:E_Q}\to L_Q$ by the identity on
$k$. On restriction to $P$ the fibre is generated by shifts
of the cones of the other eleven linear factors, by the
octahedral axiom. The cones belonging to different lines
are orthogonal in all shifts in the stable category. Indeed $R/(v)$ is
free over $k[u]$ for linearly independent $u,v\in kx+ky$, so use
adjunction from $k[u]$ for $R/(u)$. By adjunction the map
to $L_Q$ gives a map from $L$ to the induction of $L_Q$.
Over $P$ it induces isomorphisms on the spaces of stable homomorphisms from all
shifts of the twelve cones. Since they generate both
objects there, it is an isomorphism in the stable category over $P$,
hence also over $N$, since restriction
to $P$ detects projectivity.

In the stable category represent $Y_i[-\epsilon_i]$ by a module $V$.
On tensoring $L_Q$ with $V$ replace the original polynomial
variable by $y-y_V$ where $y_V$ acts on $V$. The substitution
preserves the eleventh powers and weights. Now $y$ acts on
the polynomial factor and $x$ acts on $V$. Split the $x$-chains
of lengths $11$ and $1$ equivariantly by lifting bases of eigenvectors
for $E_Q$. Those of length $11$ give projectives. On removing them
in the stable category the component of $y_V$ on the remaining chains
is its action on $\ker(x|_V)/x^{10}V$, a single Jordan block of length $i+1$.
Cancelling the $i$ unit entries of $y-y_V$
expresses the successive generators as powers of $y$ on
the first generator and leaves
\[
 I(\omega_i\beta^i)\xrightarrow{y^{i+1}}
 I(\omega_i\beta^{-1})
 \qquad\text{in degrees }0,1.
\]
For odd $i$ shifting this by $[1]$ and inducing gives the
formula for $F(M_i)$ above. For $i=2$ first twist by $k_\delta[23]$.
Indeed $[22]$ on the pair acts by $\alpha^{-11}$ by the
resolution of period $2$ on $x$ tensored with the pair. Indeed the
two terms are free over $k[y]$, so tensoring them with the free terms
of the resolution on $x$ gives projectives. Thus the net effect is
$[1]$ and the character $\beta$.
Consequently the triangles follow by tensoring the triangle
for $L$ by $Y_i$ for odd $i$ and by $Y_2\otimes k_\delta[23]$
for $i=2$, using the formulas for $A_{ab}$ in the stable category.

For $i=4$ take $V_{10}=\Sym^{10}X_0$. At a nonrational
point $[a:c]$ the extension class restricts with coefficient
$ac^{11}-ca^{11}\ne0$. Thus $X_0$ has just one nonprojective
Jordan block there, of length $2$. The tenth symmetric power of this summand
has length $11$, since the ten consecutive coefficients
are units. Summands with a free factor are free. At the
rational point $x$, $y$ acts on $\TT^0(Q,V_{10})$ by a single
Jordan block of length $11$, with head of weight
$\alpha^{10}=1$, and the restriction has eleven trivial
summands besides free ones. Lift a generator of this quotient
to an $E_Q$-fixed vector killed by $x$. The map induced from
$I(1)$ to $V_{10}$ is an isomorphism in the stable category on every rational
line by conjugacy, since the other cosets give free modules.
Both sides are free at every nonrational point. Apply Dade's
lemma~\cite[Lemma~11.8]{Dade78} to the cone as in Appendix~\ref{app:lines}. Thus
$V_{10}\otimes k_{\delta^{-2}}[16]$ represents $I_{-2}$,
since the shift contributes $\alpha^{-8}$.

Write $K'=k_\delta$ and $B'=\Omega^2k$. Multiplication and
averaging give a triangle in the stable category
\[
 (K')^{\otimes5}\otimes\Sym^5 X_0\longrightarrow V_{10}
 \longrightarrow\Sym^4 X_0\otimes (B')^{\otimes6}\longrightarrow .
\]
Indeed the first map is injective. Average over the choices of
four factors for $\Sym^4 X_0$. Projecting the last
six factors of this average to $B'$ kills its image.
On filtering by the number $l$ of factors in $K'$ the
induced map on each successive quotient is given in the stable category by the scalar
$\binom{10-l}6/\binom{10}6$ for $0\le l\le4$. These are
units, since interchange acts trivially on tensor powers
of $B'$ in the stable category and $10!$ is invertible. On the rational
line the tenth power of a vector mapping to the nonzero
Tate class of $B'$ still projects nontrivially. Twisting
by $k_{\delta^{-2}}[16]$ and using $\delta^5=1$ gives the
fourth triangle and nonvanishing of its second arrow.

For $i=1,3$ use the arrow $Y_i\to F(M_i)$, and for
$i=2,4$ use $F(M_i)\to Y_i$.  For the first three indices,
vanishing of this arrow would split $J_i$ into two nonzero
summands in the stable category. But there $J_i$ is isomorphic to $Y_i\otimes
k_{\delta^{-1}}[-24]$ for odd $i$ and $Y_i\otimes k_\delta[24]$ for
$i=2$, hence indecomposable.  For $i=4$ nonvanishing follows
instead from the projection on Tate cohomology just computed.  These arrows
are therefore the images, up to nonzero scalar, of the socle
inclusions for odd $i$ and the head quotients for even $i$.
The quotient by the socle in the odd cases and the radical
in the even cases have length $2$ and no projective summand.
The respective maps onto the head and from the socle are again unique
up to scalar in the stable category. Consequently
\[
 C_i=\begin{cases}
 \Cone(J_i[1]\to Y_i)[-1]&i=1,3,\\
 \Cone(Y_i\to J_i[-1])&i=2,4
 \end{cases}
\]
represents $F(Z_i)$. Here each arrow is any generator
in the bounded derived category of $kN$-modules. Indeed on removing the
shifts the degrees are $21$ for $i\le3$ and $10$ for $i=4$.
For both arguments the cohomology of the unshifted $A_{ab}$
lies in $[-1,1]$, since an odd generator occurs at most once
in each symmetric power of $T$ or $T^\vee$. Thus in the Hom
calculation the tensor of the dual source with the target
has cohomology in $[-2,2]$. By truncation and the agreement
of ordinary and complete cohomology in positive degrees,
the two spaces of maps agree in the required degrees.

For the remaining maps the following table lists the pairs of
components in degrees $-1,0$.
\[
\begin{array}{c|c|c}
 &\text{components}&\text{cone in the stable category}\\\hline
 M_2\to B_1&(y,1)&D[1]\\
 B_2\to M_1\oplus M_3&(y,1),(1,y)&O\\
 M_2\oplus M_4\to B_3&(1,y),(0,1)&E[1]
\end{array}
\]
Here $D,O,E$ are the complexes in the bounded derived category specified below at
the indices $21,22,36$. The context distinguishes the complex $E$ from the
group $E$. After taking Tate cohomology in degree $0$ the
component of degree $0$ sends the generator modulo the
image of the differential to $1$ or $y$. In every case
this is nonzero in the target quotient. It survives on
the associated graded of total Tate cohomology since only
two columns occur. Cancelling the identity maps in the
cones gives the following representatives in the stable category
\[
 D=[I_2\xrightarrow{y} I_1],\qquad
 O=[I_6\xrightarrow{y^3} I_3],\qquad E=I_{-1},
\]
with the last term in degree $0$ in each case. To obtain
these representatives from the complexes below,
first truncate by terms, removing projectives from
the ends. Each such change has perfect cone. Then take
the class of the arrow between the two remaining terms in the stable category. For $O$ this
avoids projection onto a pair of terms which need not be
a chain map. The common shift $[8]$ cancels $\alpha^4$
by the cyclic resolution on $x$.

Over $kG$ every nonzero component into one
of the uniserial $M_i$ in the table has image its radical.
Indeed a proper smaller image would lie in the socle,
which does not occur in the head of the source, and the
whole target is excluded for the same reason. Dually each
component out of such an $M_i$ has kernel its socle.
The two radicals are jointly covered since their tops are
distinct. The two quotients embed jointly since their
simple socles are distinct.
Write $S_o=S_1\oplus S_3$, $S_e=S_2\oplus S_4$ and similarly
for $Z$. The kernels and cokernels in order are
\[
 (S_2,V_D),\qquad (V_o,S_o),\qquad(S_e,V_e)
\]
with $\hd V_D=Z_2,\ \soc V_o=Z_o,\ \hd V_e=Z_e$, and the
other factors $s_{13},s_F,s_4$, respectively. These follow
by subtraction of the factors in the table, since the images
lie in the target radical or annihilate the source socle.
Factoring each map through its image gives the triangles
used below.

\paragraph{Uniqueness of the components.}
It remains to check that the maps just constructed come from the required
maps of $kG$-modules under the fixed functor $F$. Work in the
stable categories and write $L_i^0=M_i$ and $L_i^1=B_i$ whenever
these are defined. If edges $i,j$ are adjacent on the Brauer tree of $M_{12}$,
(1) gives
\[
 \dim_k\underline{\operatorname{Hom}}_G(L^a_i,L^b_j)
 \leq \dim_k\operatorname{Hom}_H(P(T_i|_H),P(T_j|_H))=1 ,
\]
where $P(-)$ denotes projective cover. Indeed the two Brauer
quotients restrict to these indecomposables. The bound is attained
for each component above. Indeed the
nonzero map on the cokernel in column $0$ of the total
Tate complex survives on the
associated graded. Thus each component is the image under $F$ of a
nonzero class of ordinary module maps, unique modulo projectives
and up to a scalar. Each map with two components has two different
summands at one end, so the scalars are absorbed independently.

For instance, let $D_G$ be the fibre of the resulting map
$M_2\to B_1$. Then $F(D_G)\simeq D$ and
\[
  \underline{\operatorname{Hom}}_G(S_2,D_G)
     \ \xrightarrow{\ \sim\ }\
  \underline{\operatorname{Hom}}_G(S_2,M_2).
\]
Indeed $\st_G(S_2,B_1[-1])$ and $\st_G(S_2,B_1)$ vanish by duality
and (1). The groups $\TT^{-1}(Q,S_2)$ and $\TT^0(Q,S_2)$
restrict to the same simple $H$-module $T_2|_H$, since $H$
centralises $Q$ and $S_2|_Q$ is trivial modulo free summands.
Thus neither admits a nonzero map from $B_1[Q]|_H$, which covers $T_1|_H$.
The right side is spanned by the inclusion of the socle. Factoring the
ordinary map through its image gives a triangle
$S_2\to D_G\to V_D[-1]\to S_2[1]$ in which the first arrow maps
to this socle inclusion. Hence its cone is independent of any
completion to an octahedron. The same argument for $E$ uses the
two inclusions into the socle of $M_2\oplus M_4$, and for $O$ it uses
the two projections from $M_1\oplus M_3$ onto the simples in the head.
At the next step the modules have no projective summands, so each
map to or from a specified simple again spans the corresponding
space of homomorphisms.
It remains to prove that the chosen generators in the derived
category have nonzero images in the stable category.

\paragraph{Representatives in the derived category.}
The following constructions specify $D,E,O$ and the complex $M=M_{13}$ used
below for $M_0$. The projective terms matter for maps in
the bounded derived category. Write $I_{r,s}$ for the
induction of $I(\alpha^r\beta^s)$, so $I_{0,s}=I_s$.
A triple $(v,n,d)$ gives a summand in cochain degree $n$
whose generators have internal degree $d$. For $v=rt$ as above
the summand is $P_{rt}$. A quadruple $(i,j,h,c)$ adds $c$
times the basis map numbered $h$ from summand $i$ to summand $j$.
Both lists of summands and bases of maps are numbered
starting at $0$. All entries are over $\mathbb{F}_{11}$.

Use the matrices $g_0,g_1,2\,{\mathrm{Id}}$ above, with monomials
in each symmetric power in order of increasing second
exponent, and the first index varying slowest on a tensor
product. For the induced modules, for the slopes
$0,1,\ldots,10,\infty$, take these matrices carrying the
first axis to the respective lines, in the order $(m_{11},m_{12},m_{21},m_{22})$.
\[
\begin{array}{rrrr}
(1,0,0,1)&(9,1,9,6)&(5,10,10,7)&(5,5,4,2)\\
(4,4,5,8)&(9,9,1,6)&(7,5,9,5)&(9,7,8,10)\\
(10,4,3,9)&(1,1,9,10)&(6,9,5,4)&(0,2,5,0)
\end{array}
\]
If $g$ takes the line for $m$ to that for $m'$, apply
$(m')^{-1}gm$ on the first copy to compute the map between
these copies. Use increasing powers of $y$ on each copy.
On the copy indexed by $m$ use $m^{-1}x,m^{-1}y$ for the
actions of $x,y$, respectively.

For a projective source $P_v$ take all maps of $E$-modules
from its generating space to the target, using the three
generating matrices. With a projective target take increasing
polynomial degree $d$ separately, using
$x^{d-j}y^j$ for $0\le d-j,j\le10$ in increasing order of $j$,
with the index in the generating space varying faster than $j$.
With an induced target use the ordered basis above in one
system. In both cases list the target coordinates first and
the source index last, varying fastest. For a source $I_{r,s}$
take the $\alpha^r\beta^s$-space in the kernel of $x$ on
the target using $g_0,2\,{\mathrm{Id}}$. In a projective target
order the monomials $x^{10}y^j$ by increasing $j$ before
the generating space index. In an induced target only the
last power of $y$ is allowed off the first copy. In each
system use Gaussian elimination with the columns in the specified
order. Take the basis obtained by setting the variables in the
columns without pivots successively to the columns of the identity.
Extend by the module action. The following lists then give
the differentials.

\begingroup\small\raggedright
\smallskip\noindent
The summands of $D$ are
$(I_1,0,0),$ $(I_2,-1,1),$ $(\mathrm{11},-1,0),$ $(\mathrm{31},-1,0),$
$(\mathrm{51},-1,0),$ $(\mathrm{B4},-3,3),$ $(\mathrm{22},-2,1),$ $(\mathrm{42},-2,1),$
$(\mathrm{C2},-2,1),$ $(\mathrm{20},0,-1),$ $(\mathrm{22},-2,1),$ $(\mathrm{31},-1,0),$
$(\mathrm{22},-3,11),$ $(\mathrm{31},-2,10).$

\noindent
The nonzero coefficients of its differential are
$(1,0,0,5),$ $(2,0,0,1),$ $(2,9,0,3),$ $(3,0,0,4),$ $(3,9,0,7),$
$(4,0,0,5),$ $(5,7,0,9),$ $(5,8,0,6),$ $(6,1,0,5),$ $(6,2,0,5),$
$(6,3,0,6),$ $(6,11,0,7),$ $(7,1,0,5),$ $(7,4,0,10),$ $(8,1,0,3),$
$(8,4,0,7),$ $(10,1,0,10),$ $(10,2,0,5),$ $(10,3,0,7),$ $(11,0,0,6),$
$(11,9,0,1),$ $(12,6,1,7),$ $(12,6,2,2),$ $(12,7,0,9),$ $(12,7,1,6),$
$(12,7,2,3),$ $(12,8,0,6),$ $(12,8,1,8),$ $(12,10,1,9),$ $(12,10,2,6),$
$(12,13,0,2),$ $(13,1,0,2),$ $(13,2,0,3),$ $(13,2,1,4),$ $(13,3,1,6),$
$(13,3,2,4),$ $(13,3,3,6),$ $(13,4,1,3),$ $(13,4,2,9),$ $(13,4,3,8),$
$(13,11,1,1),$ $(13,11,2,2),$ $(13,11,3,6).$

\smallskip\noindent
The summands of $E$ are
$(I_{-1},0,-1),$ $(\mathrm{08},-1,-2),$ $(\mathrm{08},-2,8),$ $(\mathrm{13},1,-17),$
$(\mathrm{13},0,-7),$ $(\mathrm{19},1,-11),$ $(\mathrm{20},0,-10),$ $(\mathrm{26},0,-4),$
$(\mathrm{28},3,-22),$ $(\mathrm{28},2,-12),$ $(\mathrm{39},2,-21),$ $(\mathrm{39},1,-11),$
$(\mathrm{39},1,-11),$ $(\mathrm{40},0,-10),$ $(\mathrm{59},-1,-1).$

\noindent
The nonzero coefficients of its differential are
$(0,5,0,3),$ $(0,11,0,3),$ $(0,12,0,7),$ $(1,7,0,3),$ $(1,13,0,8),$
$(2,14,0,7),$ $(3,10,0,8),$ $(4,3,1,5),$ $(4,11,0,7),$ $(4,12,0,9),$
$(5,9,0,3),$ $(5,10,0,9),$ $(5,10,1,4),$ $(6,5,0,2),$ $(6,11,0,3),$
$(7,11,0,9),$ $(7,12,0,6),$ $(9,8,1,3),$ $(9,8,2,9),$ $(10,8,0,3),$
$(11,9,0,8),$ $(11,10,1,4),$ $(11,10,2,8),$ $(11,10,3,3),$ $(12,9,0,10),$
$(12,10,1,7),$ $(12,10,2,1),$ $(12,10,3,3),$ $(13,3,0,5),$ $(13,11,0,8),$
$(13,12,0,9),$ $(14,0,0,1),$ $(14,4,0,5),$ $(14,4,1,7),$ $(14,6,0,6),$
$(14,6,1,4),$ $(14,7,0,5),$ $(14,13,0,3),$ $(14,13,1,5),$ $(14,13,2,9),$
$(14,13,3,5),$ $(14,13,4,6).$

\smallskip\noindent
The summands of $O$ are
$(I_{4,3},-8,47),$ $(I_{4,6},-9,50),$ $(\mathrm{11},-11,51),$ $(\mathrm{17},-9,47),$
$(\mathrm{A9},-6,29),$ $(\mathrm{A9},-7,39),$ $(\mathrm{20},-10,50),$ $(\mathrm{B6},-5,26),$
$(\mathrm{B6},-6,36),$ $(\mathrm{31},-11,51),$ $(\mathrm{37},-7,37),$ $(\mathrm{C0},-8,40),$
$(\mathrm{40},-10,50),$ $(\mathrm{46},-5,26),$ $(\mathrm{46},-6,36),$ $(\mathrm{55},-4,25),$
$(\mathrm{57},-7,37).$

\noindent
The nonzero coefficients of its differential are
$(0,10,0,5),$ $(0,16,0,10),$ $(1,0,0,4),$ $(1,11,0,10),$ $(2,6,0,9),$
$(3,0,0,1),$ $(3,11,0,4),$ $(4,7,0,3),$ $(4,13,0,6),$ $(5,4,1,9),$
$(5,14,0,7),$ $(6,1,0,8),$ $(6,3,0,3),$ $(7,15,0,3),$ $(8,7,1,5),$
$(8,7,2,1),$ $(8,13,2,3),$ $(9,6,0,2),$ $(9,12,0,9),$ $(10,4,0,10),$
$(10,14,0,1),$ $(11,5,0,5),$ $(11,10,0,4),$ $(11,16,0,4),$ $(11,16,1,6),$
$(12,1,0,3),$ $(12,3,0,1),$ $(13,15,0,4),$ $(14,7,1,5),$ $(14,7,2,5),$
$(14,13,1,8),$ $(14,13,2,2),$ $(14,13,3,8),$ $(14,13,4,7),$ $(16,4,0,1),$
$(16,4,1,8),$ $(16,8,0,1),$ $(16,14,0,7).$

\smallskip\noindent
The summands of $M$ are
$(I_0,0,0),$ $(I_1,-1,1),$ $(\mathrm{11},-2,1),$ $(\mathrm{17},-3,7),$
$(\mathrm{17},-4,17),$ $(\mathrm{20},-1,0),$ $(\mathrm{22},-3,2),$ $(\mathrm{22},-4,12),$
$(\mathrm{31},-2,1),$ $(\mathrm{31},-2,1),$ $(\mathrm{31},-3,11),$ $(\mathrm{33},-3,3),$
$(\mathrm{33},-4,13),$ $(\mathrm{40},-1,0),$ $(\mathrm{44},-3,4),$ $(\mathrm{44},-4,14),$
$(\mathrm{51},-2,1),$ $(\mathrm{51},-2,1),$ $(\mathrm{51},-3,11),$ $(\mathrm{B0},-1,0),$
$(\mathrm{B4},-4,14),$ $(\mathrm{C2},-2,2),$ $(\mathrm{C2},-3,12),$ $(\mathrm{C6},-5,16),$
$(\mathrm{08},-3,8),$ $(\mathrm{17},-2,7),$ $(\mathrm{08},-4,18),$ $(\mathrm{17},-3,17),$
$(\mathrm{08},-2,-2),$ $(\mathrm{17},-1,-3),$ $(\mathrm{08},-3,8),$ $(\mathrm{17},-2,7),$
$(\mathrm{C6},-6,16),$ $(\mathrm{55},-5,15),$ $(\mathrm{A3},-4,13),$ $(\mathrm{C6},-7,26),$
$(\mathrm{55},-6,25),$ $(\mathrm{A3},-5,23).$

\noindent
The nonzero coefficients of its differential are
$(1,0,0,2),$ $(2,1,0,1),$ $(2,5,0,5),$ $(3,16,0,4),$ $(3,16,1,8),$
$(3,17,0,2),$ $(3,17,1,5),$ $(3,21,0,9),$ $(4,3,1,10),$ $(4,14,1,3),$
$(4,18,0,9),$ $(4,18,1,6),$ $(4,22,0,2),$ $(5,0,0,3),$ $(6,2,0,5),$
$(6,8,0,4),$ $(6,9,0,6),$ $(7,6,1,4),$ $(7,6,2,8),$ $(7,10,0,10),$
$(7,11,0,10),$ $(7,11,1,7),$ $(7,14,0,9),$ $(7,14,1,8),$ $(8,1,0,5),$
$(8,5,0,4),$ $(8,13,0,10),$ $(9,1,0,3),$ $(9,5,0,3),$ $(9,13,0,8),$
$(10,2,0,10),$ $(10,2,1,4),$ $(10,8,1,3),$ $(10,8,2,4),$ $(10,8,3,7),$
$(10,9,1,10),$ $(10,9,2,1),$ $(10,9,3,7),$ $(10,16,0,7),$ $(10,16,1,3),$
$(10,16,2,5),$ $(10,16,3,8),$ $(10,17,0,10),$ $(10,17,1,2),$ $(10,17,3,2),$
$(10,21,0,7),$ $(10,21,1,3),$ $(10,21,2,6),$ $(11,8,0,6),$ $(11,9,0,3),$
$(11,16,0,3),$ $(11,17,0,6),$ $(12,6,1,1),$ $(12,6,2,8),$ $(12,10,0,4),$
$(12,11,1,6),$ $(12,11,2,6),$ $(12,11,3,2),$ $(12,14,0,10),$ $(12,14,1,2),$
$(12,14,2,9),$ $(12,18,0,7),$ $(13,0,0,5),$ $(14,2,0,7),$ $(14,8,0,3),$
$(14,9,0,6),$ $(14,16,0,9),$ $(14,16,1,6),$ $(14,17,0,3),$ $(14,17,1,3),$
$(14,21,0,3),$ $(15,3,0,8),$ $(15,6,1,2),$ $(15,6,2,2),$ $(15,10,0,3),$
$(15,11,1,5),$ $(15,11,2,10),$ $(15,11,3,3),$ $(15,14,1,2),$ $(15,14,2,3),$
$(15,14,3,5),$ $(15,14,4,9),$ $(15,18,0,10),$ $(15,18,1,7),$ $(15,22,0,6),$
$(16,1,0,2),$ $(16,13,0,2),$ $(16,19,0,4),$ $(17,13,0,5),$ $(17,19,0,9),$
$(18,2,0,2),$ $(18,2,1,3),$ $(18,8,0,8),$ $(18,8,1,4),$ $(18,8,2,9),$
$(18,9,0,3),$ $(18,9,1,3),$ $(18,9,2,8),$ $(18,16,1,9),$ $(18,16,2,9),$
$(18,16,3,6),$ $(18,16,4,3),$ $(18,16,5,8),$ $(18,16,6,6),$ $(18,16,7,3),$
$(18,17,1,4),$ $(18,17,2,2),$ $(18,17,3,8),$ $(18,17,4,3),$ $(18,17,6,3),$
$(18,17,7,7),$ $(18,21,0,8),$ $(18,21,1,8),$ $(18,21,2,10),$ $(18,21,3,4),$
$(19,0,0,10),$ $(20,3,0,4),$ $(20,6,0,2),$ $(20,6,1,7),$ $(20,11,0,10),$
$(20,11,1,10),$ $(20,14,0,1),$ $(20,14,1,5),$ $(20,14,2,7),$ $(20,18,0,1),$
$(20,22,0,7),$ $(21,1,0,5),$ $(21,13,0,9),$ $(21,19,0,6),$ $(22,2,0,1),$
$(22,9,0,2),$ $(22,9,1,2),$ $(22,9,2,4),$ $(22,16,1,8),$ $(22,16,2,3),$
$(22,16,3,9),$ $(22,16,4,7),$ $(22,17,1,7),$ $(22,17,2,5),$ $(22,17,4,9),$
$(22,21,1,5),$ $(22,21,2,7),$ $(23,7,0,4),$ $(23,12,0,10),$ $(23,15,0,10),$
$(23,20,0,2),$ $(24,25,0,10),$ $(3,25,0,6),$ $(18,25,0,1),$ $(26,27,0,1),$
$(4,27,0,1),$ $(28,29,0,1),$ $(16,29,0,3),$ $(17,29,0,5),$ $(25,29,1,1),$
$(30,31,0,10),$ $(3,31,0,10),$ $(22,31,0,6),$ $(27,31,1,1),$ $(32,33,0,10),$
$(33,34,0,10),$ $(32,23,0,5),$ $(33,7,0,9),$ $(33,12,0,6),$ $(33,15,0,6),$
$(33,20,0,6),$ $(34,3,0,6),$ $(34,11,0,8),$ $(34,11,1,5),$ $(34,14,0,4),$
$(34,14,1,8),$ $(34,18,0,8),$ $(34,22,0,1),$ $(35,36,0,1),$ $(36,37,0,1),$
$(35,32,1,4),$ $(35,32,2,4),$ $(35,32,3,10),$ $(36,23,0,6),$ $(36,23,1,4),$
$(36,23,2,9),$ $(36,23,3,3),$ $(36,33,1,10),$ $(36,33,2,6),$ $(36,33,3,8),$
$(37,7,0,8),$ $(37,12,0,6),$ $(37,12,1,1),$ $(37,15,0,2),$ $(37,15,1,1).$

\par\endgroup

For verification, on each source generator sum the
composites of two maps through all summands in the next degree. In a
projective target discard monomials with either exponent
at least $11$. In an induced target act separately in
each of the twelve copies. All sums vanish, and for each
nonzero entry its polynomial degree is the source internal
degree minus the target internal degree. In $D,M$ the two
induced terms form subcomplexes with arrows $5y,2y$,
respectively, and perfect quotient. In $E$ only $I_{-1}$
remains after discarding projective terms at the ends.
In $O$ the remaining arrow is $4y^3$ from $I_{4,6}$ to
$I_{4,3}$, as required with the shift $[8]$.

\subsection*{Morphisms in the derived and stable categories}
Here $\Hom^n(X,Y)=\Hom_{D^b(kN)}(X,Y[n])$. Here are the
details of the rank calculations. For $T'=D,E,O$ take the
successive truncations by cohomology of the unshifted $A_{ab}$,
both in the bounded derived category and after passage to
the stable category. The second pages for maps into and out
of $T'$ have terms
\[
 \Hom^{n+e}(\mathrm{H}^e A_{ab},T'),\qquad
 \Hom^{n-e}(T',\mathrm{H}^e A_{ab}),
\]
respectively, with morphisms in the stable category for the second calculation.
The differentials change $(n,e)$ by $(1,r-1)$ and $(1,1-r)$
respectively on page $r$. By the tensor formula
\[
 \mathrm{H}^e L_{ab}=\bigoplus_{\substack{i,j=0,1\\i-j=e}}
     \Sym^{a-i}B\otimes(\Sym^{b-j}B)^\vee .
\]
Here a symmetric power with negative exponent is zero. For $A_{ab}$ subtract the contributions of $L_{a-1,b-1}$
by additivity. Only $e=-1,0,1$ occur. Thus the filtration
is finite also for the calculation with complete resolutions.

For maps out of $T'$ resolve $I_{r,s}$ at the first coset
by free $R$-modules with generators of weights
$\alpha^{r+\lceil l/2\rceil}\beta^s$ in resolution degrees
$l\ge0$, then induce. The arrows towards degree $0$ are
$x,x^{10}$ alternately, starting with $x$ at $l=1$.
For maps into $T'$ start by embedding by $x^{10}$, take
$\alpha^{r-\lceil l/2\rceil}\beta^s$ in coresolution degree
$l\ge0$ and use $x,x^{10}$ alternately starting at $0$.
Lift each horizontal map between these columns by the same
polynomial in $y$, with opposite signs for the vertical differentials in the two
columns. Keep the original projectives. For example on
embedding, compose the maps from projective terms with the embedding
and divide the maps to projective terms on the first copy by $x^{10}$.
To extend, divide the negative of each remaining entry of
the square of the differential by the next signed vertical differential,
taking the indicated weight space. This is possible by
exactness, since the preceding equation makes each entry
annihilated by the complementary power. Equivalently lift
the maps to or from the projective terms one degree at a
time by projectivity or injectivity.

For a coefficient module $U'$ use the images of the
generators for maps from projectives. For a map to a
projective take the coefficient of $x^{10}y^{10}$. Its
inverse on a map $f$ of $E$-modules to the generating space
is given by
\[
 v\longmapsto\sum_{s,t=0}^{10}x^{10-s}y^{10-t}f(x^sy^tv).
\]
In each case form the cochain matrices
$\partial_n(f)=d_Y f-(-1)^n f d_X$ from the indicated
source $X$ to the target $Y$. Subtract the ranks of
$\partial_{n-1},\partial_n$ from the dimension of the
$n$th space. To compute a rank on cohomology, append the
images of a basis of cycles to the columns of the boundary
matrix and take the increase of rank.

For the complete calculation omit the projective terms at
the ends and extend the periodic columns in both directions.
Use maps of resolutions which are the identity in the degrees
where the resolutions agree, extending by projectivity or
injectivity. This gives the map from derived morphisms to
morphisms in the stable category on each coefficient module,
by truncation in those degrees and dimension shifting. The map is
natural for the differentials of the truncation sequences.

Here are the positions used for the first arrows in the three
factorisations. Each pair gives $(n,e)$ before shifting
$A_{ab}$. The abutment in each indicated total degree
has dimension $1$.
\[
\begin{array}{c|c|c|c}
 T& ab& A_{ab}\to T & T\to A_{ab}\\\hline
 D&11&(0,-1)&(0,0)\\
 E&11,22&(0,0)&(0,1)\\
 O&10,21&(-11,0)&(11,0)
\end{array}
\]
For $E$ and $O$ the ordinary and complete second pages
agree at the listed positions, and the maps between them
have full rank. To see the ranks of the differentials,
use adjunction on the first coset. On $\TT^n(Q,-)$
the consecutive weights for $A_{ab}$ are
\[
       \alpha^{-\lceil n/2\rceil}\beta^h,\qquad -b\le h\le a,
\]
by the formula for $A_{ab}$ in the stable category and the resolution on $x$.
They are linked successively by $y$. For $E$ take the
$\beta^{-1}$-space. For $O$ take the $\beta^3$- and
$\beta^6$-spaces with arrow $y^3$, the latter space
contributing to total degree $n+1$.
For $E$ on $11,22$ this leaves dimension $1$ in degrees
$-1,0$ modulo $20$. For $O$ on $10,21$ only the $\beta^6$-space
contributes, for $h=1$ and $\lceil n/2\rceil\equiv5\bmod10$.
It leaves dimension $1$ in degrees $10,11$ modulo $20$.
In the opposite direction replace the total degree by its
negative minus $1$ by duality in the stable category.

The following are all the differentials on the second page meeting a
space of dimension $2$ in the table. Superscripts give
multiplicities.
\[
\begin{array}{c|c}
 A_{22}\to E &(0,0)^2\to(1,1)\\
 A_{21}\to O &(-11,0)^2\to(-10,1)\\
 O\to A_{21} &(11,0)^2\to(12,-1)
\end{array}
\]
The map to the complete calculation has rank $1$ on each of these targets.
Each target must die and has no other possible differential
in the complete calculation. Thus each arrow has rank $1$
also in the ordinary calculation. No third differential
meets $e=0$. For maps from $E$ the terms at $(0,1)$ have
neither a second nor a third differential, since $(1,0)$
and $(1,-1)$ are absent. In the other cases of dimension
$1$ for $E,O$ no arrows meet these positions on either page.

For maps out of $D$ use the same calculation on $A_{11}$
with the $\beta$- and $\beta^2$-spaces and arrow $y$.
The map at $(0,0)$ survives.
For the map into $D$ one must also check the image of the
class at $(0,-1)$. It is represented on the projective
$P_{11}$ in degree $-1$.
On $B$ in that degree its functional is projection onto
$W$ as an $E$-module, using the socle coefficient above.
The map $P_{11}\to I_1$ has constant term $(0,2)$ on the
first coset. Lift it to the projective cover there. The
composite lands in $xR\otimes\beta$ and takes the trivial
Jordan block of length $1$ for $x$ generated by $y$ to $2x^{10}y^{10}$. This is nonzero
modulo norms since $x^{10}(xR)=0$. Indeed restrict first
to $P_{11}$ and its two targets in $D$, then project off
the projective target. Mapping the resulting pair to the
projective cover followed by $I_1$ computes just this class
in $\Omega I_1$. The map $I_1[-1]\to D[-1]$ preserves
it, since $\st_N(B,\Omega I_2)=0$ by adjunction and the
absence of the socle weight $\beta^2$ in $B$.

\paragraph{Morphisms of low degree in the derived category.}
The following procedure computes the remaining ranks in the derived category,
including those for cones. One can use the following uniform
procedure. For a bounded source $X$ construct a projective
resolution $f:Z\to X$ downwards. At step $a$ map a projective
onto
\[
 \{(v,w)\in X^a\oplus Z^{a+1}:d_Xv=f(w),\ d_Zw=0\}.
\]
Take the two components as $f$ and $d_Z$. A projective cover
is obtained by choosing an $E$-linear section of the quotient by the radical,
then extending over $R$. Surjectivity on pairs gives
surjectivity on cohomology by taking $w=0$, and injectivity
by lifting a pair when $f(w)$ is a boundary. For maps of
degree $n$ into a bounded $Y$ beginning in degree $b$, stop
after constructing $Z^{b-n-1}$. This suffices for the three
cochain spaces in the rank formula. Degrees less than $b$
minus the last degree of $X$ give zero. For composition
lift cocycles to maps of resolutions downwards by the same
equations. To form a bounded cone, take a chain map to the
shifted bounded target and truncate its resolved source far
enough below the cohomology and the first target term,
taking the quotient by boundaries at the truncation.

For $T$ itself one may use the triangle with terms
$B,T,k[-1]$. Its connecting class, shifted by $1$, is
\[
 k\longrightarrow W[2]\longrightarrow B[2],
       \qquad b_x\otimes x+b_y\otimes y .
\]
Indeed $T$ is indecomposable in the stable category by the formula for $Y_1$,
so the class is nonzero. The scalar matrices give
$\mathrm{H}^1(N,k)=\mathrm{H}^2(N,k)=0$, and $\mathrm{H}^2(N,W)$ has just the
indicated invariant line. Thus the class is determined
up to scalar. Form the symmetric powers by averaging with
the tensor signs and remove the image of insertion as above.

For maps between the $A_{ab}$ with $a,b\le2$ one can use
smaller matrices. For maps from $L_{ab}$ to $L_{cd}$ take
the cohomology of $L_{ab}^\vee\otimes L_{cd}$ as coefficients.
It has $p=b+c$ factors from $T$ and $q=a+d$ from $T^\vee$
before symmetrising. Write $z$ for the basis of $\mathrm{H}^1(T)$ and
let $U_x,U_y$ send $z$ to $x,y$ respectively and vanish on
$B$. Sum these operators over the factors with the usual
signs for tensor products of complexes, using negative transposes on duals. For the second
page use the cohomology of
\[
 \left(\bigwedge(\xi_x,\xi_y)\otimes k[b_x,b_y]
       \otimes \mathrm{H}^e(L_{ab}^\vee\otimes L_{cd})\right)^E,
       \qquad d=\xi_x x+\xi_y y .
\]
Indeed the tenth powers vanish on at most eight factors,
and the correction of degree $9$ in changing generators in
the resolution in two variables also acts as zero. Both pairs
of generators thus transform by $W^*$, since the matrices
are over $\mathbb{F}_{11}$. The second differential is
induced by $b_xU_x+b_yU_y$ up to a common sign. This follows
by taking the tensor product of the truncation filtrations
of the individual factors. The adjacent connecting maps
are the signed sums of the class above and its dual,
and multiplication by each polynomial generator shifts
the corresponding periodic resolution by $2$.

Take kernels and images on the invariants using the three
generating matrices. For $p-q$ at most $-2$, equal to $-1,0,1$, or at
least $2$, respectively, the resulting bounds on total degree through
which the third page is zero are
$-3,-2,0,11,11$, with just the following exception.
For $p=q$ in degree $0$ the dimension is
$1+\min(a,b,c,d)$. For $p-q\ge2$ extend the vanishing
through degree $17$ by the calculation in the stable category in
\S\ref{ap:stable:eleven}. Indeed for $12\le j\le17$
the spaces of morphisms in the derived and stable categories agree by the bounds on cohomology.
Applying the decomposition of tensor powers of $X_0$
by multiplication and averaging before symmetrising, for
$0\le h\le\lfloor(p+q)/2\rfloor$ one needs cohomology
in degree $n=j+2p-2h$ of
$\Sym^{p+q-2h}X_0\otimes k_{\delta^{h-q}}$.
Here $n-2(p+q-2h)\ge8$. The two end columns in that
calculation give the upper bound
\[
 g(\lceil j/2\rceil+p-h,p-h)+
 g(\lfloor j/2\rfloor+h-q-1,h-q-1),\qquad
 g(s,t)=\dim(\Sym^s W^*\otimes k_{\delta^t})^E .
\]
The first term has $1\le p-h\le4$ and polynomial degree
less than $12(p-h)$, and the second has polynomial degree
strictly between $0$ and $12$. Both vanish. Thus for
the nine $A_{ab}$ with shifts in the table beginning
$00,11,19,28$ below, the only nonzero maps in nonpositive degrees
are scalar multiples of identities. At equal differences
the lower summands and the identity maps already account
for the entire bound by the calculation of composition factors below.

Let $\mathcal{S}$ consist of $Y_0,\ldots,Y_4,C_1,\ldots,C_4$.
For $L,L'\in\mathcal{S}$ the rank calculation gives
$\dim\Hom^n(L,L')=[n=0][L=L']$ for $n\le0$.
Here and below brackets around a condition have value
$1$ if it holds and $0$ otherwise. For $i,j=2,4$ the
additional entries are
\[
\begin{aligned}
 \dim\Hom^1(L,Y_i)&=[L=C_i],&
 \dim\Hom^1(C_i,L)&=[L=Y_i],\\
 \Hom^2(L,Y_i)&=0,&\Hom^3(C_i,Y_j)&=0 .
\end{aligned}
\]
For $i,j=1,3$ reverse all arrows. The lines are generated
by the connecting morphisms. Set
$I_D=\{2\}, I_E=\{2,4\}, I_O=\{1,3\}$ for the following
table. For $T'=D,E$ and $L\in\mathcal{S}$ the table lists all nonzero
spaces in the indicated ranges by giving their degrees. Each is a line.
For $T'=O$ reverse both arrows.
\[
\begin{array}{c|cc}
 &L=Y_i,\ i\in I_{T'}&L=C_i,\ i\in I_{T'}\\\hline
 \Hom^{\le1}(L,T')&0&1\\
 \Hom^{\le0}(T',L)&0&-1
\end{array}
\]
For $i=2,4$ this also gives
$\Hom^1(T',Y_i)=\Hom^2(C_i,T')=0$ for $T'=D,E$,
and $\Hom^1(Y_i,O)=\Hom^2(O,C_i)=0$ for $i=1,3$.
In taking the cones for $C_i$ the lines in their column
come from the $Y_i$ column by the connecting morphisms.

Write
\[
 \begin{aligned}
 V(T')&=\Cone\Big(\bigoplus_{i\in I_{T'}}Y_i\longrightarrow T'\Big)[1]
       &&(T'=D,E),\\
 V(O)&=\Cone(O\to Y_1\oplus Y_3)[-2].
 \end{aligned}
\]
For $T'=D,E$ the components $V(T')\to C_i$ restrict along
$T'[1]\to V(T')$ to the generators, whose composites with
$C_i\to Y_i[1]$ give the lines for maps out of $T'$.
For $O$ the maps $C_i\to V(O)$ followed by $V(O)\to O[-1]$
give the generators, detected by precomposition with
$Y_i[-1]\to C_i$. Indeed applying the two tables to the
triangles defining $V(T')$ gives, for $n\le0$,
\[
 \Hom^n(L,V(T'))=0,\qquad
 \dim\Hom^n(V(T'),L)=[n=0]\sum_{i\in I_{T'}}[L=C_i]
\]
for $T'=D,E$, and the reverse statements for $O$.
All these components are therefore nonzero in the stable category by the
calculation of the maps between $T'$ and the $Y_i$. Their scalars can be absorbed independently
on the sums. Denote the fibres for $D,E$ by $B_D,B_E$ and
the cone for $O$ by $B_F$. They represent the images of
$s_{13},s_4,s_F$, respectively.

In either direction all maps in nonpositive degrees between
these three objects and $\mathcal{S}$ vanish. For instance
for $T'=D,E$ it remains to prove injectivity of
\[
 \bigoplus_{i\in I_{T'}}\Hom^1(C_i,L)\longrightarrow
        \Hom^1(V(T'),L).
\]
Only $L=Y_i$ can occur. Restricting to $T'[1]$ gives the
nonzero class of a map from $T'$ to $Y_i$. Use the reversed arrows for $O$.

Here are further details for distinct pairs among $B_D,B_E,B_F$.
Between $D,E$ in either direction the calculation gives zero
in negative degrees and a line in degree $0$. For example
the dimensions of the cochain spaces and ranks of their differentials
from $D$ to $E$ in degrees $-2,\ldots,6$ are
\[
 (1,8,39,89,114,90,48,17,3),\qquad
 (1,7,31,58,56,34,14,3,0).
\]
The termwise calculation suffices through degree $0$.
A positive extension can occur only between induced terms.
To contribute in nonpositive total degree it would have to be
a first extension from $I_{-1}$ in $E$ to $I_2$ in $D$.
The subgroup fixing $y$ acts on the generator of the first syzygy
by $\alpha$ and acts trivially on the first copy of $I_2$.
The other copies restrict to free $kQ$-modules.
In each direction, adjoining the composite through $Y_2$ to the
boundaries in degree $0$ increases their rank by $1$.

For more detail on the product $E\to Y_2\to D$, take the
projective and injective replacements $P^\bullet\to E$
and $D\to J^\bullet$ above. One can use
$A=\End^\bullet_k(T)=Y_2\oplus k$, since $\Hom(E,k)=0$.
For this calculation realise $T^0$ by the ideal $(x,y)$
in $k[x,y]$ modulo $(x^{11},y^{11})(x,y)$, with one extra
vector $w$ fixed by $E$ such that $xw=x^{11},yw=y^{11}$. Map to
$T^1=R$ by reduction, killing $w$. Place polynomials in
degree their ordinary degree minus $10$ and $w$ in degree
$0$. This gives the required connecting class, by lifting
the two power relations and the commutativity relation.
Take bases of chain maps
$P^\bullet\to A$, $(J^\bullet)^\vee\to A$ of internal
degrees $0$ and $9$ respectively. Pair them by the alternating sum of the traces
of composition to get maps $f:P^\bullet\to J^\bullet$.
For maps $c:J^\bullet\to P^\bullet$ of internal degree
$11$ supported in cochain degrees $-2,\ldots,3$, the
equations for $c$ to commute with the differentials in degrees $-3,\ldots,2$ leave $83$ dimensions
from $205$ coordinates. On this space the functionals
\[
 c\longmapsto\sum_i(-1)^i[x^{10}y^{10}]\,
          \operatorname{tr}_R(f^ic^i)
\]
span a space of dimension $1$, using the matrices of the generators above.
They vanish on maps homotopic to zero by cyclicity of the trace
and the fact that $c$ commutes with the differentials. This detects the product.
For $D\to Y_2\to E$ interchange $D,E$ and use internal degrees $1,10$
for the two maps into $A$. Take $c$ of internal degree $9$ supported
in cochain degrees $-2,\ldots,0$. The corresponding equations leave
$31$ dimensions from $48$ coordinates, and the functionals again span
a space of dimension $1$.

For $T',T''$
distinct in $\{D,E\}$ the triangles give, for $n\le0$,
\[
 \Hom^n(B_{T'},B_{T''})\simeq
 \Hom^n(V(T'),V(T''))\simeq\Hom^n(T',V(T'')[-1])=0 .
\]
Indeed $\Hom^1(C_i,V(T''))=0$ by the bounds in degrees
$2$ and $3$, and the last equality uses the product
through $Y_2$.

Between $O$ and each of $D,E$ the complexes of homomorphisms have zero cohomology through
degree $6$ in both directions. For positive extensions of terms,
only maps into $O$ in extension degrees $7,8$ can contribute, by
the weights in the periodic resolution. From a source $I_s$,
$s=1,2,-1$, choose generators for the two $\operatorname{Ext}$ groups to $I_{4,6}$ and $I_{4,3}$ in either
extension degree by sending the first generator to
$y^{s+4}$ and $y^{s+7}$ on the first coset. The arrow $4y^3$
induces an isomorphism between these lines.
For maps from $O$ to $V(T')$
use also $\Hom^{\le3}(O,Y_i)=0$ for even $i=2,4$,
and $\Hom^{\le3}(Y_j,T')=\Hom^{\le4}(Y_j,Y_i)=0$
for $j=1,3$, by degrees and the coefficient calculation.
Thus $\Hom^{\le0}(V(O),V(T'))=0$. In the other direction
the shifts and the two preceding tables for $\mathcal{S}$ give
$\Hom^{\le0}(V(T'),V(O))=0$. For $i=2,4$ and $j=1,3$ use also
$\Hom^2(C_i,C_j)=0$. Indeed with $R_i=J_i[-1]$
and $R_j=J_j[1]$ the same calculation gives
$\Hom^1(R_i,Y_j)=\Hom^2(R_i,R_j)=0$, and
$\Hom^1(Y_i,C_j)=0$ by the table. Thus
$\Hom^1(B_{T'},C_j)=0$ since $\Hom^1(V(T'),C_j)=0$.
Since $\Hom^1(C_i,V(O))=0$ as well, the defining triangles
give vanishing through degree $0$ in both directions
between $B_F$ and $B_D,B_E$.

\paragraph{The quotient of the radical of $M_0$ by its socle.}
Use $M=M_{13}$ as specified above and let $J'=k\oplus B_D$.
In the list for $M$ first keep $24$, then $32$, then all
$38$ summands with the corresponding entries of the differential.
Projection from the second to the first has kernel with terms
in $\operatorname{add}(P_{08}\oplus P_{17})$. Inclusion of
the second into the third has cokernel with terms in
$\operatorname{add}(P_{\mathrm{C6}}\oplus P_{55}\oplus
P_{\mathrm{A3}})$. Thus both maps are stable isomorphisms.
For the calculation in the derived category use all $38$ summands.
For $L\in\mathcal{S}$ this gives
\[
\begin{aligned}
 \dim\Hom^n(M,L)=\dim\Hom^n(L,M)&=[L=k][n=0] &&(n\le3),\\
 \dim\Hom^n(M,D)&=[n=1] &&(n\le7),\\
 \dim\Hom^n(D,M)&=[n=-1] &&(n\le7).
\end{aligned}
\]
Between $M$ and $E$ there are no nonzero maps in either direction through degree
$7$, and likewise between $M$ and $O$ through degree $6$. For example for $M$ to
$O$ the dimensions and ranks from degree $-11$ onwards are
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rrrrrrrrrrrrrrr}
2&23&65&99&116&143&187&211&198&165&121&73&40&20&5\\
2&21&44&55&61&82&105&106&92&73&48&25&15&5&0
\end{array}
\]
\endgroup
on the complexes of terms. For the derived calculation
the only positive extension degrees that can contribute through total degree
$6$ are $7$ and $8$. Indeed
$\lceil l/2\rceil\equiv4\bmod5$ is necessary in degree $l$
by the generating weights. In each of these two degrees the
target differential sends $y^4,y^5$ to $4y^7,4y^8$
respectively for the two source weights. Thus the complexes
in these two degrees are exact.

The two lines at $k$ are given by the augmentation on $I_0$
and the sum of the socle vectors in its twelve copies. They
remain nonzero in the stable category. Indeed $I_0\to k$ survives by (1) over $N$
and $k\to I_0$ by duality. The first is the restriction of the
augmentation to $I_0$. The second remains nonzero on composing with
$I_0\to M$ since $\st_N(k,I_1)=0$ by (1) and duality and
$[I_1\to I_0]\to M$ is an isomorphism in the stable category.
Adjoining the product $D[1]\to M\to D[1]$ to the boundaries increases their
rank by $1$. The dimensions and outgoing
ranks on the endomorphism complex of the terms of $D$,
starting at degree $-3$, are
\[
 (6,42,125,180,125,42,6),\qquad(6,36,89,89,36,6,0).
\]
Again the weights exclude any contribution of positive
extensions through degree $0$. Thus $\dim\End D=2$,
and its radical has nonzero image in the stable category, as follows. Write
$D\xrightarrow{i}F(M_2)\xrightarrow{f}F(B_1)\to$
for the stable triangle. Let
$u:Y_2\to D$ be a lift of the socle inclusion and $\pi:F(M_2)\to Y_2$ the
quotient. Then $iu\pi$ survives by (1) and duality since
the composite of the quotient $M_2[Q]\to T_2$ with the inclusion
$T_2\to M_2[Q]$ is nonzero. On the projective $kK$-modules
$M_2[Q],B_1[Q]$, composition followed by the trace and the
symmetrising form given by the coefficient of $1$ in $kK$ pairs
the two spaces of homomorphisms in opposite directions
nondegenerately. Hence postcomposition with $f$ is injective on
the line of maps from $F(B_1)$ to $F(M_2)$.
If $u\pi i$ vanished, $u\pi$ would factor through $f$,
but all maps from $F(B_1)$ to $D$ become zero after
composition with $i$. This contradicts $iu\pi\ne0$.
By the comparison on the two spaces of maps between $D$ and $Y_2$, the corresponding product in the derived category gives a nonzero
square-zero element in $\End D$, since the reverse product
on $Y_2$ vanishes stably and $\End Y_2=k$. This proves
the assertion on the radical. As the composite through $M$
is nonzero in this local endomorphism ring, it survives stably,
so both maps involving $D[1]$ survive. Under the isomorphisms on spaces of maps in the derived category
using $D[1]\to V(D)\leftarrow B_D$, the corresponding maps to and
from $B_D$ also survive. Indeed $\st(\bar M,\bar Y_2[1])=0$ by (1)
and $\st(\bar C_2,\bar M)=0$ by the socle calculation.
Bars denote images in the stable category.

First realise the twelve objects in $\mathcal{S}$ and
$B_D,B_F,B_E$ as distinct simples over one symmetric algebra,
by the computation below omitting the insertion of $s_1$.
Thus between any two of them the map on morphisms induced by passage to the stable category is
injective in degree $0$ and an isomorphism in every positive
degree, since positive extensions over that algebra are
computed by morphisms in the stable category.

Choose the maps $p:M\to J'$ and $j:J'\to M$ with all
components nonzero. They correspond to the head and socle,
so $pj=0$ by the injection in degree $0$. In the triangle
$R'\to M\xrightarrow{p}J'\to$ the map $j$ lifts uniquely
to $J'\to R'$ since $\Hom^{-1}(J',J')=0$. Stably $R'$
represents $\rad M_0$, and the lift gives the actual socle
inclusion. Indeed no nonzero map from a simple to $\rad M_0$
can factor through a projective, since $\rad M_0$ has no projective summand.
Let $H'$ be the cone of $J'\to R'$ in the ordinary
derived category. Stably it represents $Z_2\oplus s_1$.
Writing $R''=\Cone(j)$ gives also a triangle
$H'\to R''\to J'\to$ by the octahedral axiom.

For each of the twelve objects $L$ the maps
$\Hom(J',L)\to\Hom(M,L)$ and $\Hom(L,J')\to\Hom(L,M)$
are isomorphisms by the preceding table and the triangles
for $B_D,B_F,B_E$. All four spaces of maps vanish
in negative degrees. Consequently
\[
 \begin{aligned}
 \Hom(H',L)&\hookrightarrow\Hom(R',L)\hookrightarrow\Hom^1(J',L),\\
 \Hom(L,H')&\hookrightarrow\Hom(L,R'')\hookrightarrow\Hom^1(L,J'),
 \end{aligned}
\]
with zero groups on the left in negative degrees. All
nonzero maps on the left survive stably by the isomorphism
in degree $1$. Thus only $L=C_2$ contributes. In this case
both pairs of injections are isomorphisms since the maps
between $J'$ and $C_2$ in degree $0$ vanish, as do the
maps between $M$ and $C_2$ in degrees $0$ and $1$.
Both extension spaces are nonzero. Indeed the quotient
of $\rad M_0$ onto $Z_2$ and the inclusion of $Z_2$ into
$M_0/\soc M_0$ remain nonzero in the stable category since neither module has a projective summand. They
give nonzero connecting maps since $M_0$ has no head or
socle factor $Z_2$. The two maps on $H'$ therefore compose
invertibly on $C_2$ as $\End C_2=k$ and the image
of $H'$ in the stable category has exactly one copy of $Z_2$. Splitting off this
summand gives the required representative of $s_1$ in the derived category, with
zero maps in both directions through degree $0$ against
the preceding twelve objects.

\subsection*{Mutations and completion of tilting complexes}
Use the basic algebra of $kN$ with the projectives and
maps described above. The last three of the five sequences of mutations
below give $98$, $227$ and $350$ indecomposable summands,
respectively, counted over all degrees and all remaining
positions after cancelling contractible summands. In each
case exactly one space of maps is nonzero, of dimension $1$.
For the targets $O,M,E$, before shifting, the triples of
position, cohomological degree and internal degree are respectively
\[
       (46,-5,26),\qquad (\mathrm{A5},-2,35),\qquad (44,-1,4).
\]
Completing the changes of projectives at each step gives
the required family for the first
thirteen simple modules.

To count the coordinates in the spaces of maps, let $A_{ij}$ be the
number of copies of the original projective $j$ in
all terms of the $i$th complex, ignoring shifts, and let $C$
be the Cartan matrix of $kN$. The $45$ complexes contain
$1\,471$ summands in total. Summing all entries of $ACA^{\mathrm{t}}$
gives $4\,876\,521$ as the total dimension of the spaces of cochains, counting both directions.
Compute the differentials on these spaces, using
symmetry for the reverse direction.

\paragraph{Recognition of the simples.}
The following argument explains why these calculations apply to the tilting generator
used in the next appendix. Work in the ordinary derived category
for the normaliser. Suppose that the objects chosen so far are
simple modules in degree $0$ and that $Z$ is orthogonal to each of them
in both directions in all nonpositive degrees. Complete a basic tilting
generator on the remaining positions to one on the full algebra by
Proposition~\ref{ap:lifting:prop:complete} in
Appendix~\ref{app:lifting}. The chosen simples remain simple in
degree $0$. Suppose that the sum of the dimensions of the spaces
of maps from the remaining projectives to $Z[n]$ is $1$ for $n=0$
and $0$ otherwise.
In the new heart any cohomology of $Z$ outside degree $0$ is
supported on the old positions. A lowest negative cohomology
would give, from its socle and truncation, a map in negative degree
from an old simple to $Z$. A highest positive cohomology gives
the dual contradiction. Thus $Z$ is in the heart with just one
composition factor outside the old positions. Its head and socle
avoid the old positions, so it is simple. This proves the
assertion for the completed tilting complex.

For the actual completion, if $Q$ denotes the remaining family
and a left mutation replaces it by $Q'$, replace each preceding projective
$V$ by a triangle
\[
 V\longrightarrow V'\longrightarrow L\longrightarrow V[1]
\]
using a right approximation by sums of $Q'$ for the last arrow.
Indeed the mutation triangles give
$\Hom(V,Q'[n])=0$ for $n>0$ and $\Hom(Q',V[n])=0$ for $n>1$.
The approximation gives vanishing of the latter group in degree $1$ for $V'$.
The triangle now gives vanishing of maps in positive degrees from $V'$ to $Q'$
and from $V$ to $V'$, hence from $V'$ to $V'$, taking direct
sums over all old positions. Symmetry gives vanishing in negative degrees.
The triangles give generation, and the maps from $L$ vanish in all
degrees with target any of the preceding simple modules. The dual rule works for right
mutation. For the shift $Q\mapsto Q[1]$ the same proof applies
with $Q'=Q[1]$, and dually for $[-1]$. Passing to the basic
tilting complex preserves these dimensions of spaces of maps.

The matrix operations are as follows.
For a left mutation at a set of positions, take for each
selected $X$ the cone of a minimal left approximation by
the unchanged summands. For each unchanged $Y$ take a
homogeneous basis of $\Hom(X,Y)$ modulo the span of the
composites through unchanged summands in which the last map belongs to the radical.
Use representatives as the components to copies of $Y$.
This generates all maps by Nakayama's lemma and is minimal
by independence in the quotient. Use the dual procedure
and the fibre for right mutation. For the approximations
in the completion triangles use the indicated new family
in the same way.

Between two nonisomorphic indecomposable summands all maps
belong to the radical. For an endomorphism of nonzero
internal degree use nilpotence by boundedness. In internal
degree $0$ choose, in one term of the minimal complex,
an original projective occurring at a fixed internal degree
with multiplicity $r$ prime to $11$. Such a multiplicity
exists since the class of the indecomposable complex belongs to
a basis of the Grothendieck group of perfect complexes. Pass to
the heads in that term and divide the trace on the multiplicity space by $r$. Homotopies
give zero on heads and the radical acts nilpotently, so
this gives the image of the endomorphism modulo the radical.

In forming cones shift each copy in the approximation
to give maps of internal degree $0$, starting with
generators in degree $0$ on the original projectives.
For a unit entry $u$ write the differential in block form as
$\left(\begin{smallmatrix}u&a\\ b&c\end{smallmatrix}\right)$.
Cancel the two corresponding summands and replace $c$ by $c-bu^{-1}a$.
To remove repeated
copies of an unchanged indecomposable $Q_b$ in a complex
$X$ obtained in the completion, use the rank of composition
\[
 \Hom(Q_b,X)\times\Hom(X,Q_b)\longrightarrow
       \End(Q_b)/\rad\End(Q_b).
\]
The rank counts precisely the copies of $Q_b$ by the
Krull--Schmidt theorem. Take the cone of the split injection
given by representatives of a basis modulo the kernel in $\Hom(Q_b,X)$.
It splits since projection onto these copies gives an
invertible matrix modulo the radical. Maps to the preceding
simples distinguish the remaining summands.

For the first nine positions the cumulative shifts of the remaining
projectives are as follows.
\[
 \begin{array}{c|rrrrrrrrr}
  \text{position}&00&11&19&28&20&39&22&31&40\\ \hline
  \text{shift}&0&11&-2&-4&0&-2&13&11&0
 \end{array}
\]
In the table position $(a+b,a-b\bmod10)$ corresponds to
$A_{ab}$ with $0\le a,b\le2$. Its new factor is
$\Sym^{a+b} W\otimes k_{\delta^{-b}}$ in degree $0$,
before shifting. Indeed in the cohomology formula the
Clebsch--Gordan formula for the factors with exponents
$i\le a,j\le b$ gives the positions for
$(i-h,j-h)$, $0\le h\le\min(i,j)$. All but the top
one have already appeared and subtracting the contribution of
$L_{a-1,b-1}$ leaves the new factor with multiplicity $1$. For the nine shifted
objects the rank calculation above gives only scalar
identities in degrees $\le0$. Thus each successive
restriction leaves just the new simple shifted as in the
table, and the recognition argument applies.

Keeping the five $Y_i$, introduce $C_1,C_3,C_2$ and the
object $U$ in that order, with cumulative shifts $-8,-8,8,0$
relative to this first family. For example the position
$19$ changes from $A_{01}[-2]$ to the restriction of
$A_{01}[-10]$ in $C_1$. Here $U$ denotes the object
at $28$. To construct it, start with
$A_{02}[-4]$. For $j=7,6,\ldots,0$ take the cone of the
evaluation given by bases of maps from $A_{01}[-10+j]$ and
$A_{12}[-10+j]$ to the current object. Then for
$j=4,3,\ldots,0$ take the fibre of the map given by a basis
of maps from the current object to $A_{20}[21-j]$. This $U$
is unrelated to the term in degree $-1$ of the bimodule complex defining $F$.
All the maps used to construct $U$ become zero on restriction away from the preceding positions.

The following argument gives the additional bounds for maps involving $U$ in the derived category.
Write $R_i=J_i[1]$ for odd $i$, $R_i=J_i[-1]$ for even
$i$, and $L_0=A_{02}[-4]$. Denote the object after the
first set of cones by $U^+$. With $j=1,3$, $Y_e=Y_0,Y_2,Y_4$
and $Y_o=Y_1,Y_3$, the following entries give upper bounds
through which the groups are zero. Use the ranks of the differentials
above, shifting the source and target before forming the
matrices.
\[
\begin{array}{c|rrrrrr}
 &L_0&R_j&R_2&Y_e&Y_o&R_4\\\hline
 L_0&-1&17&-5&16&5&6\\
 R_j&-8&-1&0&1&-1&0\\
 R_2&22&28&-1&18&8&9\\
 Y_e&1&8&-1&&&\\
 Y_o&12&18&0&&&\\
 R_4&11&17&0&&&
\end{array}
\]
The first column lists the sources. Among the $R_j$ for odd $j$ there
are only scalar identities through degree $8$, and the
same holds through degree $1$ for $R_2$. Thus each evaluation
kills the maps at its step and the preceding bounds
still hold. For instance $\Hom^{\le-8}(R_j,L_0)=0$ gives
$\Hom^{\le0}(R_j,U^+)=0$ after the eight evaluations.
Likewise $\Hom^{\le-5}(U^+,R_2)=0$ gives
$\Hom^{\le0}(U,R_2)=0$. Using the two sets of triangles,
the bounds for $U$ as source against the last five columns
are $0,0,2,0,0$, and for $U$ as target they are $0,0,0,1,0$.
Thus the $C_i$ triangles give orthogonality in both
directions through degree $0$ with $\mathcal{S}$.

For the additional objects the calculation in the derived category
gives, for $L=B_D,B_F,B_E$,
\[
\begin{gathered}
 \Hom^{\le0}(U,L)=\Hom^{\le0}(L,U)=0,\qquad
 \Hom^1(U,J')=\Hom^1(B_D,U)=0,\\
 \Hom^{\le3}(U,M)=\Hom^{\le0}(M,U)=0,\qquad
 \Hom^1(k,U)\hookrightarrow\Hom^1(M,U).
\end{gathered}
\]
The following details give the bounds used here. In the same
calculation one obtains
\[
\begin{gathered}
 \Hom(R_j,L_0)=0,\qquad \Hom^{\le1}(Y_o,R_2)=0,\\
 \dim\Hom^9(Y_2,R_j)\le1,\qquad
 \dim\Hom(R_j[7],L_0)\le1\qquad (j=1,3).
\end{gathered}
\]
In particular there is no contribution from the evaluation
at $j=0$ in forming $U^+$. Thus the bounds for maps from $U$
to $R_j,Y_e$ can be increased to $1,3$, respectively, and
that for maps from $Y_o$ to $U$ to $2$.
Between $R_j,R_2$ on one side and $D,E,O,M$ on the other
all groups vanish through degree $8$ in either direction.
The same holds with $L_0$ in place of $R_j,R_2$ except in
degrees $3,4$ from $E,M$ to $L_0$ and $5,6$ from $L_0$ to $O$.
For $i=2,4$, the triangles for $C_i$ give
$\Hom^{\le1}(C_i,U^+)=\Hom^{\le0}(C_i,R_2)=0$,
hence $\Hom^{\le1}(C_i,U)=0$.
For $X=D,E,M$ this gives
\[
 \Hom^{\le3}(U,X)=\Hom^{\le0}(X,U)=0.
\]
Indeed in passing to $U^+$ the largest shift of $R_j$ is $7$.
In passing from $U^+$ to $U$ the last bound needed for maps
into $X$ is $\Hom^8(R_2,X)=0$, from $R_2[-4]$.
For $T'=D,E$ this gives
$\Hom^{\le1}(U,V(T'))=\Hom^{\le0}(V(T'),U)=0$
from the triangles with $Y_2,Y_4$. Taking the fibres
over the $C_i$ gives the required bounds for $B_D,B_E$
through degree $0$ and also $\Hom^1(U,B_D)=0$.

In addition, for $O$, $\Hom^9(O,R_j)=0$, since $O$
is concentrated in degrees at most $-4$ and $R_j[9]$ has
no negative cohomology. Thus $\Hom^{\le1}(O,U)=0$.
Together with $\Hom^{\le2}(Y_o,U)=0$ this gives
$\Hom^{\le0}(V(O),U)=0$. In the other direction the bounds
give $\Hom^{\le0}(U,V(O))=\Hom^{\le1}(U,C_j)=0$ for $j=1,3$.
Taking the cone of $C_1\oplus C_3\to V(O)$ proves the assertions
for $B_F$.

Consider the product needed for $\Hom^1(B_D,U)=0$.
Since $\Hom^1(V(D),U)=0$, it suffices to prove injectivity of
\[
  \Hom^2(C_2,U)\longrightarrow\Hom^2(D[1],U)
\]
along $D[1]\to V(D)\to C_2$.
Now $\Hom^{\le1}(C_2,R_2)=0$ since
$Y_2\to R_2$ generates $\Hom(Y_2,R_2)$.
Consequently passage from $U$ to $U^+$ induces an injection
on the source. Since $\Hom^{\le2}(R_2,U^+)=0$, the resulting
map for $U^+$ is
\[
  \Hom^1(Y_2,U^+)\longrightarrow\Hom^1(D,U^+),
\]
up to the isomorphism induced by $C_2\to Y_2[1]$.
For $X=Y_2,D$, $\Hom^{\le8}(X,R_j)=\Hom^1(X,L_0)=0$.
Thus only the first evaluation contributes, giving injections
\[
 \Hom^1(X,U^+)\hookrightarrow
 \bigoplus_{j=1,3}\Hom^9(X,R_j)\otimes_k\Hom(R_j[7],L_0).
\]

Let $\eta:T\to k[-1]$ be induced by the augmentation in degree $1$.
The maps $Y_2\to R_1[9]$ and $R_1[7]\to L_0$ given by
$\eta\otimes 1$ and multiplication by $\eta^\vee$, respectively,
compose after shifting to a map $Y_2\to L_0[2]$ nonzero on
$\mathrm{H}^1$. Indeed on $B^\vee$ it inserts the generator of
$\mathrm{H}^{-1}(T^\vee)$. By exactness for the first evaluation and
the dimension bounds above, every nonzero element in the image
for $X=Y_2$ therefore has a nonzero component at $j=3$.

Multiplication by $\eta^\vee$ followed by projection to the
summand $A_{12}[-1]$ gives a map $Y_2\to R_3[9]$.
On $\mathrm{H}^0$ this is the quotient
$B\otimes B^\vee\to(B\otimes B^\vee)/k1_B$ up to a nonzero
scalar. Indeed $\mathrm{H}^0(Y_2)$ consists of $(a,\operatorname{tr} a)$ in
$(B\otimes B^\vee)\oplus k$, and the copy of $L_{01}$
in $L_{12}$ contributes $k1_B$ in degree $-1$.
Since $D$ is concentrated in nonpositive degrees, every map
$D\to Y_2$ factors through $\tau_{\le0}Y_2$, and its component
in $\Hom(D,\mathrm{H}^0Y_2)$ is its map on $\mathrm{H}^0$. For a generator this
map is nonzero by the surviving term $(0,0)$ above.
Its image in $B\otimes B^\vee$ cannot be contained in $k1_B$, as
$\Hom(\mathrm{H}^0D,k)=\Hom(D,k)=0$.
Thus precomposition with $D\to Y_2$ is injective on the
line at $j=3$, proving the required injectivity.

For the injection with source $\Hom^1(k,U)$ take $X=k,M$. The long exact sequences give
\[
 \Hom^1(X,U)\hookrightarrow\Hom^1(X,U^+)
 \simeq\bigoplus_{j=1,3}
   \Hom^9(X,R_j)\otimes_k\Hom(R_j[7],L_0).
\]
Indeed $\Hom^{\le0}(X,R_2)=0$ by the triangle for $C_2$,
and $\Hom^{\le2}(X,L_0)=\Hom^{\le8}(X,R_j)=0$ by degrees.
Thus only the first evaluation contributes. The augmentation
$M\to k$ is onto on $\mathrm{H}^0$. Precomposition therefore gives
an injection on $\Hom^9(-,R_j)$ since $R_j[9]$ has no
negative cohomology.

For the quotient of $\rad M_0$ by $\soc M_0$ the
bounds for maps involving $M$ and $J'$, the equality $\Hom^1(B_D,U)=0$ and
the injection $\Hom^1(k,U)\hookrightarrow\Hom^1(M,U)$ imply $\Hom^{\le0}(R',U)=0$
and $\Hom^{\le0}(U,R'')=0$ by the two triangles through
$M$. This gives vanishing through degree $0$ in both directions between $U$ and $H'$ and hence
between $U$ and the summand of $H'$ representing $s_1$.

For the next five changes the following table gives the
objects left by restriction, before shifting the remaining projectives.
The first column gives the corresponding simple Monster module.
\[
\begin{array}{c|c|c|r}
 &\text{object}&\text{position}&
       \text{cumulative shift}\\ \hline
 s_{13}&D[1]&51&2\\
 Z_4&A_{32}[10]&\mathrm{C2}&10\\
 s_F&O[-1]&46&4\\
 s_1&M_{13}&\mathrm{A5}&2\\
 s_4&E[1]&44&2
\end{array}
\]
At each step restrict the defining triangles away from the positions already used.
Start with the $36$ projectives left after omitting all nine
positions above, in particular $28$. A plus sign denotes left
mutation at the indicated position and a minus sign denotes
right mutation. Each tuple indicates simultaneous mutation of its summands.
Use minimal approximations by the unchanged summands. The five
sequences, read from left to right in the order of the preceding
table, are as follows. After each sequence omit the position
given in the first column of the following table.
\begingroup\small\medmuskip=1mu
\[
\begin{array}{c|l}
51&\mathtt{+(53\,B4)\ +B4\ +B2\ +08\ +17\ +26\ +35\ +37}\\
 &\mathtt{+44\ +46\ +48\ +53\ -55\ +57\ +59\ +A1\ +A5\ -B4}\\
 &\mathtt{+B8\ +C0\ +C2\ +B2\ +53\ +C4\ +C6\ +42\ +42\ +51\ -B2}\\[2pt]
\mathrm{C2}&\mathtt{+B2\ -53\ -53\ -53\ -53\ +B2\ -C4\ -B4}\\
 &\mathtt{+C6\ -42\ +33\ +42\ +C6\ -33\ +42}\\[2pt]
46&\mathtt{-B8\ -57\ +33\ +42\ +42\ +55\ -C0\ -53\ -B2}\\
 &\mathtt{+C4\ +55\ -59\ -B8\ -B2\ -48\ -53\ -57\ -C6}\\
 &\mathtt{-42\ +C4\ +C6\ +A7\ +A7\ -46\ -A7}\\[2pt]
\mathrm{A5}&\mathtt{+(33\,42\,C4\,C6)\ -A7\ +A5\ +C0\ +C0\ +C0\ -A5}\\
 &\mathtt{+C0\ +A5\ +A7\ +A7\ -C0\ -C0\ +A5\ +A5}\\
 &\mathtt{-(08\,C4\,C6)\ -(08\,C4\,C6)}\\[2pt]
44&\mathtt{-04\ -B8\ +A7\ +C4\ -C6\ -C6\ +C4\ -08\ -44}\\
 &\mathtt{-33\ +C4\ -08\ -15\ -17\ -57\ -59\ -A9\ -53\ +37}\\
 &\mathtt{+55\ +B2\ +C0\ -A3\ -24\ -26\ -B0\ +37\ +A7\ +17}\\
 &\mathtt{+15\ +B2\ +B6\ +C6\ +37\ +A7\ +55\ -(33\,42\,A1\,B0\,C4)}\\
 &\mathtt{-35\ -35\ +A1\ -B4\ -C4\ -C4\ -(02\,17\,48\,53\,C8)}\\
 &\mathtt{-C8\ -B8\ -57\ -44\ -44\ +44\ +(17\,57\,B8)\ -02\ -02\ -02}
\end{array}
\]
\endgroup
In the first sequence the $36$ complexes have $138$
summands after cancellation. For $D$ the only class is at
$(51,-1,20)$. With $D[1]$ as target and the projectives
shifted by $[2]$ its degree becomes $0$.

In the second sequence stop before the last $+42$. At
this point the remaining complexes have $146$ summands.
After restriction away from the first nine positions the
only cohomology of $A_{32}$, listed from head to socle, is
\[
             \mathrm{H}^{-1}=42/33,\qquad \mathrm{H}^0=51/42/33 .
\]
Indeed only $\Sym^3 W$ in the first factor of $L_{32}$
contributes. With $j$ factors $W^\vee$ the only surviving
summand is $\Sym^{3+j} W\otimes k_{\delta^{-j}}$ for
$0\le j\le2$. Acting by $y$ on $x^3\otimes(y^\vee)^j$
gives the next highest vector with coefficient $-j$ and
one more factor $k$. This proves the asserted arrows,
including their nonzero product in $\mathrm{H}^0$. In the cochain
calculation take the maps
$P_{33}\to P_{42}\to P_{51}$ of degree $1$ to act by $1$ on the successive
spaces, and use their composite in degree $2$. These
three spaces of homogeneous maps are lines by the Clebsch--Gordan
formula, since the invariant symmetric powers in positive
degrees at most $10$ are zero by the series in
\S\ref{ap:stable:eleven}. Higher degrees cannot act between
the same factors since both $x$ and $y$ decrease $j$ by $1$.
With internal
degrees $11,12$ and $0,1,2$ on the two lists, the only
classes for $\mathrm{H}^{-1}[1]$ and $\mathrm{H}^0$ are respectively
$(42,0,11)$ and $(\mathrm{C2},0,1)$. The truncation triangle
therefore gives both in degree $0$ with $42$ as submodule.

To see that the extension is nonsplit, complete at this
intermediate step with the shift $[10]$. By the same lowest
and highest cohomology argument as above, $C_4$ is in the
heart, with head and socle avoiding the old positions.
Restriction to the remaining idempotent preserves its
endomorphism ring by the argument under \emph{Restriction
to complementary idempotents} in Appendix~\ref{app:onan}.
Indeed the description as the image of induction in coinduction
is functorial in the restriction. Since $\End C_4=k$, the restricted module has head
$\mathrm{C2}$ and socle $42$. The minimal left approximation
at $42$ has targets $08,\mathrm{C2},33$ once each.
The map from the projective at $42$ to the module factors
through the projective at $\mathrm{C2}$ by projectivity.
Thus the approximation induces a surjection between lines,
so all maps from its cone to shifts of the module vanish. This explains the final $+42$.

For $O$ the degree $-5$ becomes $-4$ on $O[-1]$ and is
cancelled by the projective shift $[4]$. To obtain first
the twelve simples used in the calculation of $(\rad M_0)/\soc M_0$,
omit $46$ and use the following sequence on the $33$ positions
in place of the last two sequences.
\begingroup\small\medmuskip=1mu
\[
\begin{array}{l}
\mathtt{-B8\ -35\ -04\ -15\ -17\ -57\ -44\ -C4\ -59\ +B2\ -A9}\\
\mathtt{+55\ +C8\ -C6\ +33\ -B0\ -33\ +A5\ +B2\ +08\ +33\ +A3}\\
\mathtt{+55\ +53\ -A7\ +37\ -(24\,44\,B0\,C4\,C6)\ +C6\ -35\ -A1}\\
\mathtt{-33\ -33\ +17\ +48\ +C4\ +44\ -(26\,37\,53\,A7\,B4)}\\
\mathtt{+A7\ +C0\ +26\ +(37\,48\,53\,A7)\ +(08\,57\,A3\,B8)}\\
\mathtt{-(02\,15\,17\,A3\,B6\,B8)\ -(57\,A5)\ -A3\ +B6\ -A3\ -02\ -02\ -02}
\end{array}
\]
\endgroup
There are $456$ summands and for $E$ only the line at
$(\mathrm{B6},-1,16)$. This gives $B_E$ with cumulative
shift $[2]$, proving the separate assertion for twelve.
For the $33$ positions after omitting $46$ use
the last two sequences in the original table. In the
quotient $(\rad M_0)/\soc M_0$ the objects $k,B_D,C_2$ are already absent, leaving
$M_{13}$. The classes for $M_{13}$ and $E[1]$ both
have degree $-2$ before the projective shift $[2]$.

This realises all thirteen objects simultaneously as simple modules in degree $0$.
In restricting the stable equivalence by the idempotent,
omit only these thirteen positions. Keep the projective
corresponding to $U$ and the other $31$. Omit the common
shift $[2]$ of this family of projectives.
The endomorphisms act by precomposition, as proved for morphisms
in Appendix~\ref{app:lifting}.
\par\endgroup

\clearpage\section{\texorpdfstring{The simple modules at steps $14$ to $39$}{The simple modules at steps 14 to 39}}\label{app:mmiddle}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand{\Hom}{\operatorname{Hom}}
\let\RHom\relax\newcommand{\RHom}{\mathbf{R}\Hom}
\let\End\relax\newcommand{\End}{\operatorname{End}}
\let\Ext\relax\newcommand{\Ext}{\operatorname{Ext}}
\let\thick\relax\newcommand{\thick}{\operatorname{thick}}
\let\sHom\relax\newcommand{\sHom}{\underline{\Hom}}
\let\mm\relax\newcommand{\mm}[1]{\mathtt{#1}}
\newtheorem*{Appmmiddleresult}{Conclusion}
\newtheorem*{Appmmiddlelemma}{Lemma}
\begin{Appmmiddleresult}
Let the basic order be as in Appendix~\ref{app:order} and
the first thirteen pairs for the equivalence of Appendix~\ref{app:stable}
as in Appendix~\ref{app:mfirst}.
Then the following hold for the successive changes of projectives
and restrictions described below.
\begin{enumerate}
\item[(i)] Pairs $14$ to $39$ in the table of cumulative shifts in
Section~\ref{minp:sec} correspond under the successive equivalences,
each independently of later pairs.
\item[(ii)] After step $39$ the projectives for the Monster and for
the normaliser have common shifts $[6],[-1]$, respectively.
Both remaining Cartan matrices have determinant $160$.
\end{enumerate}
\end{Appmmiddleresult}
The table occurs under \emph{Multiplication in the order and
images under restriction}. At each step use the equivalence obtained from the
preceding one by the changes of projectives and the
restriction of bimodules in Appendix~\ref{app:lifting}.
The following argument explains why these functors give the actions used in the
calculation. On either side begin with the algebra and the
projectives of Appendix~\ref{app:mfirst}. After a change with
a basic tilting complex $\bigoplus_i T_i$ use the spaces of maps of degree $0$
between these objects modulo homotopy. At a deletion take the
full subcategory on the remaining positions. The resulting
multiplication is that of the corner algebra, since a map between
remaining projectives is unchanged on passing to that corner.

At each mutation the indicated positions determine the new
summands up to isomorphism. For instance two minimal left
approximations factor through each other. Both composites
on their targets are invertible by minimality, so a comparison
of the targets induces an isomorphism on the cones. The same
applies to mutation at a direct sum, using the additive closure
of the unchanged summands. A single choice therefore suffices in all
the computations at a step. More explicitly, if another choice
gives $T_i'$ and $u_i:T_i\to T_i'$ are isomorphisms in the
homotopy category, a map of projectives and a vector in
$\Hom(T_j,Z[n])$ transform as follows.
\[
 \alpha:T_i\to T_j\ \longmapsto\ u_j\alpha u_i^{-1},
 \qquad z:T_j\to Z[n]\ \longmapsto\ z u_j^{-1}.
\]
The product of the new maps is $(z\alpha)u_i^{-1}$.
Thus all products and actions agree, including those on
restrictions of projective covers. The same formula applies with an
isomorphism on the target $Z$. When replacing a minimal
complex of projectives by an isomorphic minimal complex use an actual isomorphism
of complexes, since a homotopy equivalence is invertible on
the heads of all terms and hence on the terms.

For a composite of changes the isomorphisms on the projectives
and their maps therefore yield an isomorphism of the standard derived equivalences,
by uniqueness in Section~\ref{ap:lifting:tilt}.
This also applies when the calculation of the maps is made in
the original category on the thick subcategory generated by
the current projectives, using the standard equivalence at
each change before passing to the next corner.

Here is a way to carry out the comparisons using only the
current algebra on each side. Begin with the restrictions
of the projective covers of the first thirteen simples and
the two periodic modules specified at steps $19$ and $20$. For the latter
use the change to the first full family before restricting.
At each further change apply the complexes of maps from
the new family to the module under consideration. If several
degrees occur, take cones from covers at the highest positive
degree and fibres to injective envelopes at the lowest
negative degree as described below under \emph{The action
on morphisms}. Perform each operation on the object before
taking cohomology. When only degree $0$ remains, compute the
module by precomposition. Remove projective summands and
restrict. Introduce the restrictions of the projective covers of the newly
deleted simples at this point. Each of these operations can
be applied to any number of corresponding pairs, since (1)
of Appendix~\ref{app:lifting} applies to all modules.

The computations below also use shorter representatives. In
the same corner two modules which are isomorphic in the
quotient by the perfect complexes become isomorphic after
removing projective summands, by Krull--Schmidt. One may
omit a correction across a deletion when its projective
terms still belong to the remaining family, provided the
result of the correction before restriction is a module
with no projective summand at the
deleted position. The proofs of these two assertions are
given at the respective deletions. For a morphism in the
stable category form its cone before deletion and
apply the procedure to that cone. Thus there is no need to choose the
image under the stable equivalence of an individual map
of projective modules.

Use the cohomology of complexes of maps. The calculation
on stable Grothendieck groups at the end of this appendix
checks the parities of the relative shifts independently.
It does not determine the simple modules.

\subsection*{Restriction after deleting a simple module}
All modules are right modules over split finite-dimensional symmetric
algebras. Use cohomological shifts, so $[-1]=\Omega$ in the
stable category. As in Appendix~\ref{app:lifting}, the selected
simple modules are those to be deleted. The remaining positions
index the indecomposable projectives of $eAe$, where $e$ is the sum of the remaining idempotents of the algebra $A$.
There are three distinct operations.
\begin{enumerate}
\item Let $T$ be the sum of the remaining projectives, or
any tilting generator of the thick subcategory which they
generate. The functor $\RHom(T,-)$ sends $\thick(T)$ to
perfect complexes over $\End(T)$. Thus a map whose cone
belongs to $\thick(T)$ induces an isomorphism in the
stable category of $\End(T)$ after evaluation.
\item To delete a position, take a representative without
projective summands. One may leave in any summands which remain
projective after restriction. By Section~\ref{ap:lifting:rules}
one can apply the shift after restriction if the covers or
envelopes giving it omit the deleted position. It does not follow that
an approximation using that position can be discarded.
\item Consider the projective cover of a simple module in one of the preceding pairs, over
the full algebra. Lifting the next change of projectives modifies
it by triangles involving only perfect complexes on the
remaining positions. By (7) and the argument preceding it in
Section~\ref{ap:lifting:rules}, the restriction of the new projective represents
the image of the old restriction in the stable category and has no
projective summand.
\end{enumerate}

\paragraph{Restriction of a projective cover.}
By the calculation following Proposition~\ref{ap:lifting:prop:cuts}
in Appendix~\ref{app:lifting}, the restrictions of the
projective covers of two corresponding simples correspond
under the induced stable equivalence. Here one applies the multiplication isomorphism (1)
of that appendix to the cover.
Equivalently one can apply it to the radical, since the
simple quotient vanishes on restriction. This gives the same
isomorphism by naturality for the inclusion of the radical.

Proposition~\ref{ap:lifting:prop:complete} of
Appendix~\ref{app:lifting} applies at step $34$ on the Monster
side and at subsequent changes on both sides. The simple
modules at the positions being changed need not yet correspond.
Indeed, the approximations in that proof use the chosen
family on the remaining positions. Thus each change
preserves the spaces of maps to the omitted simples. The stable
equivalence on the new corner is the one induced by the chosen
tilting complex by Lemma~\ref{ap:lifting:lem:roof} of
Appendix~\ref{app:lifting}, including when both
sides change. Thus lift such a change before determining
the corresponding simple module.

\paragraph{Vanishing between two restricted objects.}
Suppose that a simple $S$ of $A$ is deleted, and write $e$ for
the sum of the remaining idempotents. Let $X,Y$ be
objects of the bounded derived category of $A$-modules with $\Hom(X,S[j])=\Hom(S,Y[j])=0$ for $j<0$.
Suppose that at least one of these groups also vanishes for $j=0$.
By the first argument in Section~\ref{ap:lifting:morph},
restriction induces an isomorphism on $\Hom(X,Y[j])$ for $j<0$.
If both groups vanish for $j=0$, it also gives an isomorphism
for $j=0$ and an injection for $j=1$. Indeed, in the triangle
there, the cone $Z$ has cohomology only in strictly negative
degrees. For maps to $Y[1]$ truncate sufficiently far
to the left as there. The truncation is built by extensions
from $S[a]$ with $a\ge1$, so $\Hom(Z,Y[1])=0$, giving
injectivity.

For degree $0$ let $E=\RHom(T,-)$ with $T$ as above.
By the adjunction in (7) of Appendix~\ref{app:lifting},
$E$ is restriction followed by the equivalence given by $Te$.
Thus if $\Hom(X,Y)=0$ and $\sHom(EX,EY)=0$ in the stable
category of $\End(T)$, the second criterion in
Section~\ref{ap:lifting:morph} gives $\Hom(EX,EY)=0$
in the derived category. For example, $\sHom(EX,EY)=0$ if
$EX,EY$ correspond to distinct simple modules under a stable equivalence.
This uses the known equivalence, without assuming that the
objects are simple in the new heart.

\subsection*{Steps $14$ to $23$ of the correspondence}
Start with the family after the first thirteen pairs in
Appendix~\ref{app:mfirst}, keeping $U$. Let $f$ be the number
of pairs of corresponding simple modules already found when a cover is restricted, and $c$ the
common shift omitted from the local complexes at that step.
The projectives for the Monster do not change at these steps. The column headed $C_i$
gives the corresponding local projective after the first $f$ pairs.
The number after each simple module specifies the only ordinary character
contributing to the remaining entries of the corresponding column of the Cartan matrix for the Monster.
\[
\begin{array}{c|cc|cc|c|rr|cr|r}
i&f&c&\text{cover}&C_i&\text{simple}&\#G_i&d_i&
    j&n_i&h_i\\ \hline
14&13&2&P_{10}&Z_2&s_{11}\ (62)&90&1&\mm{04}&0&1\\
15&14&1&P_{14}&Z_1&a_{32}\ (32)&51&-1&\mm{53}&0&2\\
16&15&2&P_{13}&s_{13}&s_2\ (68)&72&0&\mm{B8}&-1&3\\
17&15&2&P_5&Z_3&s_6\ (31)&53&-2&\mm{02}&-1&5\\
18&15&2&P_{16}&Y_2&s_{18}\ (78)&148&0&\mm{B4}&0&2
\end{array}
\]
For example $P_{13}$ still has two composition factors isomorphic to $s_{11}$ before
step $14$. Steps $16$ to $18$ give three distinct simple modules
after the same restriction. By the argument for restrictions of projective covers
above, their images in the stable category are represented by the restrictions of the three $C_i$.

Start with the five indicated summands of the full family
at $13$. For the last four apply the shift $[-1]$ followed
by the $18$ mutations at step $14$. For the last three
continue with $[1]$ and the $23$ mutations at step $15$.
Remove $\mm{04}$ and $\mm{53}$ from the family used for
approximations at the respective ends. When the new common
shift is suppressed, a shift $[1]$ replaces an earlier
summand by the fibre of a right approximation, and $[-1]$
uses the dual cone. For a left mutation take a right
approximation to the earlier summand shifted by $[1]$
through the new summands at the changed positions and
take its fibre. Use the dual operation for a right mutation.
Remove copies of the remaining projectives by pairing maps
in opposite directions modulo the radical of each projective
endomorphism ring, as in Appendix~\ref{app:lifting}.
In giving the total number of terms of a local representative
count the indecomposable summands of its terms with multiplicity over
all degrees. For a family sum these numbers over its complexes.
Each module induced from a line stabiliser as below counts once.
The construction above gives a single completion containing $C_{16},C_{17},C_{18}$,
with $197,117,197$ terms, respectively. In particular the map induced by
$u:C_i\to C_l$ at a remaining projective $T_a$ is
$v\mapsto uv$ on $\Hom(T_a,C_i)$, computed modulo homotopy.
This fixes the action even when this space has dimension
greater than $1$.

For each $i$ choose a perfect complex $G_i$ with the
indicated number $\#G_i$ of indecomposable summands counted
over all terms, before common shifts. The
conditions on these choices are given below. Set $X_i=G_i[-d_i]$.
For $i=14,16,17,18$ express $X_i$ in the coordinates at
$f$ using only remaining projectives apart from one $C_i$ in degree $0$.
For $i=15$ first express $G_{15}$ in the coordinates at $13$
and then delete $\mm{04}$.
At $14$ take $G_{14}$ to be the cone of
$C_{14}\to T_{\mm{57}}\oplus T_{\mm{B4}}$, with components
of internal degrees $105,118$, respectively. In the other four
calculations the triangles
\[
 V_r[-r]\longrightarrow G_r'\longrightarrow G_{r-1}'
                 \longrightarrow V_r[1-r]
\]
start with $G_i$ and end with zero. For $i=15,16,17,18$
the only summand outside the remaining family occurs once, in
$V_r$ for $r=0,0,2,0$, respectively. Reading
backwards and taking cones of complexes proves the assertion on
terms. In particular restriction gives the required object in the stable category.

\paragraph{Recovering the projectives in reverse order.}
The calculation checks the expressions for the $G_i$ and the
changes of projectives as follows. In the original coordinates form
cones of homogeneous cycles and cancel pairs joined by an invertible component of the differential,
updating the differential by subtracting the product through
the inverse of the invertible component. At level $j$ take a
map $L\to B[j]$ from a sum of the specified projectives and
replace $B$ by the cone shifted by $[-j]$. For a minimal
right approximation take generators modulo boundaries and
composites with radical maps between those projectives. For
the assertion on terms alone it suffices to reach zero with
the stated occurrences of the omitted summand.

Here are more details for reproducing the choices at steps
$14$ to $23$. One can work throughout over $\mathbb{F}_{11}$.
For each shorter complex whose differential is to be found,
list multisets of triples consisting of an original position,
a cohomological degree $r$ and a shift $t$ of the internal grading, with the given
total number of summands. The bounds $|r|\le 100$ on cohomological
degrees and $|t|\le 1000$ on shifts of the internal grading suffice for these
choices. Use projectives except for $M,L$ in degrees $1,2$
at step $19$ and $Q$ in degree $0$ at step $20$. These are
the modules induced with characters $\beta^6,\beta^5,\alpha\beta^3$,
respectively, as under \emph{Composition on generators}.
Keep these terms also in their successive corrections, with
the indicated shifts. Each of these induced modules is
indecomposable. Indeed on restriction to the defect group
it has twelve pairwise nonisomorphic indecomposable summands,
one for each line. The complement permutes their isomorphism
classes transitively. For the differential use all matrices
of internal degree $0$ between consecutive terms in the
bases described there. Require that the differential square to zero and cancel invertible
components before counting summands. For a map not fixed by
an approximation, solve the chain map equations and try the
linear combinations of a basis modulo homotopy in the indicated
degree, or in each degree in the finite support if the degree
is unspecified. For a cone with one unspecified sum of shifted
projectives of the family, its multiplicity is bounded by
the sum of the sizes of the other complex $Z$ and the cone after cancellation
in the original coordinates. Indeed take $Z$ and the sum of
projectives minimal before forming the cone. Modulo the radical
of the additive category the rank of the differential is at most
the size of $Z$. Each cancellation removes two summands. A summand
having zero component survives, so its shifts are bounded
by the terms of the cone after cancellation. The same applies to fibres.
Impose the cone, product and cohomology conditions below
together, using the same complexes in all comparisons. In
particular the sizes alone are insufficient. To compare two
minimal complexes one can require a chain map invertible on
each term. For projective terms it suffices to check invertibility on their heads.

When only a change by cones and fibres on a given family
$T$ is specified, one can decide whether two objects are related by such changes without a
bound on the number of triangles. For both objects first
remove nonzero degrees on evaluation at $T$ by the
approximations above. Between the resulting complexes seek chain maps
in both directions whose composites are the identities modulo
homotopy and maps through sums of summands of $T$. This is a
finite calculation, using the span of products of basis maps for the
factorisations. Indeed formula~(3) of Appendix~\ref{app:lifting}
applies also in the homotopy category of bounded complexes
of modules modulo $\thick(T)$. Its proof by truncating objects
of $\thick(T)$ uses only vanishing outside degree $0$ on
evaluation and the duality for maps to and from perfect
complexes. The latter holds for homotopy classes as well,
by duality of the complexes of maps. Thus the existence of such maps is
equivalent to isomorphism in this quotient. For sufficiency
one can also split off summands in the additive closure of
$T$. All remaining factorisations through it are radical,
so the two remaining complexes are homotopy equivalent.
In particular the isomorphism holds in the derived category
modulo $\thick(T)$, as required. For objects defined over
$\mathbb{F}_{11}$ no field extension is needed to find the
isomorphisms in question. Indeed the finitely many coefficients
of an isomorphism and its inverse over $k=\overline{\mathbb{F}}_{11}$,
including those of the homotopies and factorisations, belong to
some finite extension of $\mathbb{F}_{11}$. Restricting scalars gives
an isomorphism of the same number of copies on the two sides,
so Krull--Schmidt applies, also after removing the summands
in the additive closure of $T$.

For $i=14$ start with the $90$ terms of $G_{14}$ and use
the family after the first thirteen pairs of simple modules. The first cone has $113$ terms
and the next is zero. The only additional projective is $Z_2$
at level $-1$.
For $i=15$ the restriction of $P_{14}$ is already the simple
$a_{32}$ after the first thirteen pairs of simple modules. With $Z_1$ as the only additional
projective, the numbers of terms starting from $G_{15}$ are as follows.
\[
\begin{array}{c|rrrrrrrr}
j&3&2&1&0&-1&-2&-3&\text{remainder}\\\hline
\#&51&44&34&38&71&28&8&0
\end{array}
\]
The only $Z_1$ is at level $0$. Thus the evaluations of
$G_{14}[-1],G_{15}$ at the family after thirteen pairs
are isomorphic in the stable category to the images of the distinct simple modules
$s_{11},a_{32}$. The spaces of maps between these complexes
in both directions in the full category vanish in all degrees.
For restriction, the ordinary constituents of $P_{10}$ and
$P_{14}$ are disjoint. Thus the
criterion below for a zero Cartan entry applies, giving
vanishing through degree $0$ on the corner. Hence
one may delete $\mm{04}$. In particular $G_{15}[2]$
has shift $[1]$ relative to the new family, whose shift is $[1]$.

For $i=16,17,18$ start at step $15$ with the $C_i$.
For a calculation in reverse order at step $14$ start with $B=C_i[1]$.
At $h=-2,-1$ replace $B$ by the fibre of a minimal left approximation $B\to L[-h]$
with $L$ in the additive closure of the family at step $14$ excluding $\mm{04}$.
Call the result $Y_i$. Here are the sizes.
\[
\begin{array}{c|rrr}
i&16&17&18\\\hline
C_i&197&117&197\\
h=-2&309&122&284\\
Y_i&220&56&210
\end{array}
\]
Now use successive right approximations as at step $15$ for $Y_i[-1]$ using the family at step $13$ with the single
additional projective $s_{13},Z_3,Y_2$, respectively.
In each case the remainder is zero and the additional
projective occurs just once at level $0$. In full coordinates
$Y_i[1]$ therefore agrees with the indicated projective shifted by $[2]$
modulo the thick subcategory generated by the $32$ remaining projectives.

Evaluation of $Y_i$ on the family at step $14$ before deletion
is concentrated in degree $0$, as is evaluation of $C_i$
on the family at step $15$ before deletion. A projective summand
at $\mm{53}$ is impossible since the minimal complex at that
position has a term multiplicity exceeding the corresponding
multiplicity in $C_i$. The same applies at $\mm{04}$ for $Y_{17}$.
For $Y_{16},Y_{18}$ at $\mm{04}$ compose pairs of homogeneous maps
in opposite directions with total internal degree $0$.
The $682$ traces for $Y_{16}$ and the $464$ for $Y_{18}$
all vanish. Explicitly, choose an indecomposable projective whose multiplicity
in some cohomological degree is prime to $11$ in the minimal complex at
$\mm{04}$, and take the trace on its multiplicity space modulo the
radical. This is invariant under homotopy, is nonzero on
the identity and vanishes on products of nonzero total
internal degree. A splitting after evaluation would give
an identity composite over the full algebra by the two adjunctions.
Thus both restrictions are legitimate. The fibre corrections
disappear in the stable category of the first corner and the relative
shift is exactly the one used at step $15$.
Thus the restrictions of $C_{16},C_{17},C_{18}$ are determined
independently of the bases chosen for the intervening mutations.
It remains to check that $\Hom(C_i,C_l[n])=0$ for $i,l\in\{16,17,18\}$
and $n\ne0$. Starting from $G_{16},G_{17},G_{18}$ gives zero
at the end of each calculation. The corresponding projectives
$C_{16},C_{17},C_{18}$ occur at levels $0,2,0$, respectively.

\paragraph{Maps between the three complexes.}
Compute the maps between distinct complexes. Work over the full
algebra after the first fifteen pairs of simple modules, and let $R$ denote restriction to
the $30$ remaining positions. For distinct $i,l\in\{16,17,18\}$
write $K_{il}$ for the kernel of restriction on $\Hom(C_i,C_l)$.
Restriction is surjective. Indeed the $RC_i$ are modules
by the calculation above. Each map between distinct $RC_i$
is zero in the stable category by the correspondence with distinct
simple modules on the Monster side, hence factors through a remaining projective.
Both factors lift by the two adjunctions. Thus the cone of
\[
 \RHom(C_i,C_l)\longrightarrow\RHom(RC_i,RC_l)
\]
has cohomology $K_{il}$ in degree $-1$ and zero in all
other degrees at most $0$, since
$\Ext^1(C_i,C_l)=0$ in the full algebra. Here and below
use the natural map induced by restriction. Its cone is
unchanged, up to isomorphism, on replacing one argument
by a map with cone in the thick subcategory of remaining
projectives. Indeed the map for this third term
is an isomorphism by the two adjunctions. Apply this to
the successive triangles above, replacing $C_i,C_l$ by
$X_i,X_l$.

The calculations in both directions are
\[
\begin{array}{c|rr|c}
\{i,l\}&\dim\Hom(C_i,C_l)&\text{restriction rank}&
                    \dim\Hom(X_i,X_l[n])\\ \hline
16,17&114&114&0\\
17,18&71&71&0\\
16,18&160&159&[n=0].
\end{array}
\]
For the last pair, generators of the two kernel lines have nonzero
product in both orders. To check the table, take maps modulo
boundaries with differential $d u-(-1)^{|u|}u d$ in the original
local projective bases. For each $u$ form the column of the composites $uv$
for basis elements $v\in\Hom(T_a,C_i)$ at all $30$ remaining positions, reducing each composite modulo
boundaries. With the internal gradings of $C_{16}$ and $C_{18}$
before shifting, $K_{16,18}$ lies in degree $31$ and $K_{18,16}$
in degree $-11$. Compose their generators in both
orders and reduce modulo boundaries in the two endomorphism
spaces. Both products have nonzero remainder in internal
degree $20$.

For this last pair work with complexes of projectives in the
coordinates of the common tilting family containing
$C_{16},C_{17},C_{18}$. Let $u$ generate $K_{il}$. It kills all maps
from remaining projectives, and every map to a remaining projective
kills it, by restriction and the two adjunctions. Thus $u$ extends
by zero to a chain map $X_i\to X_l$ restricting to zero. A null
homotopy would express its $C_i\to C_l$ entry as a sum of maps
through remaining projectives in degrees $1,-1$. Every element of
$K_{li}$ would annihilate it, contrary to the product calculation.
Hence this map spans the space of maps in degree $0$ before restriction. In the exact
sequence
\[
 0\longrightarrow\Hom(RX_i,RX_l[-1])\longrightarrow K_{il}
 \longrightarrow\Hom(X_i,X_l)\longrightarrow
                 \Hom(RX_i,RX_l)\longrightarrow0
\]
the middle arrow is therefore an isomorphism. Hence for all three
pairs the restricted objects are orthogonal in both directions
in all degrees at most $0$.

\paragraph{Reduction to a single quotient.}
For the last pair it suffices instead to show that one
quotient is nonzero. Write
$H_{il}=\Hom(C_i,C_l)$ and let $P_{il}$ be the subspace of maps
through sums of the $30$ remaining projectives. The lifting of
factorisations just proved gives
$H_{il}=P_{il}+K_{il}$. Under the perfect trace pairing
$H_{il}\times H_{li}\to k$, one has $K_{il}=P_{li}^{\perp}$.
Indeed a map is orthogonal to all products through a remaining
projective $A$ if and only if it annihilates $\Hom(A,C_i)$, by
nondegeneracy on the pair $A,C_l$. Hence
$\dim K_{il}=\dim H_{il}-\dim P_{li}$ and
$\dim P_{il}\geq\dim P_{li}$. Interchanging $i$ and $l$
gives equality, so $H_{il}=P_{il}\oplus K_{il}$. Thus the
pairing on $K_{il}\times K_{li}$ is nondegenerate. As above its elements
extend by zero to maps between the two complexes. This gives
an injection into $\Hom(X_i,X_l)$, since a boundary at the
distinguished entry factors through projectives at the remaining positions.

An independent computation gives zero Hom spaces before restriction except
for the line in degree $0$ from $16$ to $18$ and its dual.
In the original homogeneous bases the former has internal degree
$31$. For maps $C_{16}\to C_{18}$ in this internal degree
the spaces of cycles and boundaries have dimensions $2940$
and $2829$. Adjoin to the boundaries the $33716$ products
of pairs of basis maps through the $30$ remaining positions
of total degree $31$. The rank increases by only $110$.
Thus $H_{16,18}/P_{16,18}\ne0$. By the pairing both kernels
are nonzero, so the injections are onto in every pair. The
vanishings in degrees $-1$ and $0$ follow from the exact
sequence. No choice of the two kernel maps is needed.

Apply the following criterion at $14$ and again below.
Suppose the Monster projectives at two deleted positions have
zero Cartan entry between them. On modules supported on the deleted
simples the normalised tensor functors are inverse equivalences.
Indeed both functors are exact and send each of these simples
to the corresponding simple. The extra projective bimodule functors
in the composites vanish on these simples and hence on their
extensions. The two quotient algebras obtained by killing the
remaining idempotents therefore have equal Cartan entries at
corresponding positions. The entry in question is $0$ even before
taking the quotient on the Monster side. Consequently on the
local side every map between the two projectives, in either
direction, factors through remaining projectives. The trace
pairing above now shows that both restriction maps are
injective. If the restrictions have no nonzero stable homomorphisms between
them, then restriction is an isomorphism through degree
$0$, also after the replacements just described.

Once the image of $X_{16}$ is simple, the images of $X_{17}$ and
$X_{18}$ can be restricted unchanged. Indeed their positive degrees
can be removed by projective covers and their negative degrees
by injective envelopes, all away from the simple being removed.
At a top degree $p>0$ the head avoids that simple by the vanishing
to it in degree $-p$, and at a bottom degree $q<0$ the socle
avoids it by the vanishing from it in degree $q$. The corrections
preserve these vanishings and stay perfect on restriction. A projective
summand in the resulting module is likewise away from the deleted
position, by degree $0$. The mixed vanishing argument above
preserves the orthogonality between the two remaining objects,
so the argument can be repeated at $17$.

For each family before applying its common shift,
$\Hom(T'_a,G_i[n])$ vanishes except for a line at $(a,n)=(j,n_i)$
in the first table. In the original coordinates the object is
$G_i[c-d_i]$. Thus $\Hom(T'_a[h_i],G_i[c-d_i])$ is the required
line at $a=j$ exactly when $c-d_i-h_i=n_i$. This gives the
successive changes $-1,1,1,2,-3$ and a common shift $[2]$ after
step $18$. The following table gives the mutations of the remaining
projectives at each step. Use the conventions of
Appendix~\ref{app:mfirst} and omit the common shifts.
\begingroup\small\medmuskip=1mu
\[
\begin{array}{c|l}
14&\mathtt{-26\ -57\ +53\ +17\ +17\ +24\ +04\ +55\ -B4\ +B8}\\
 &\mathtt{-02\ +35\ -17\ -B8\ -A1\ +04\ +53\ +57}\\[2pt]
15&\mathtt{-17\ -A7\ +C0\ +55\ +U\ +A1\ -37\ -C4\ +B6\ -C6}\\
 &\mathtt{-B2\ +B0\ +57\ -17\ -17\ -53\ -53\ +C6\ +26\ +26}\\
 &\mathtt{+26\ -53\ +26}\\[2pt]
16&\mathtt{+26\ +26\ -35\ +B2\ -B4\ -02\ -U\ -U\ -B8}\\
 &\mathtt{-(17\,57\,A1\,B0)\ -(17\,57\,A1\,B0)}\\
 &\mathtt{+(02\,17\,33\,57\,B0)\ +(26\,B0\,B2\,C6)\ -26}\\
 &\mathtt{+(17\,57\,B0\,B2)\ -(17\,57\,B0\,B2\,B8)}\\
 &\mathtt{-(B4\,C0)\ -33\ +(17\,B0\,B4\,B8)\ -(17\,35\,B0)}\\
 &\mathtt{-(24\,B0)\ -(24\,B0)\ +B0\ +B8\ -24}\\[2pt]
17&\mathtt{+(26\,C0)\ -B0\ +(24\,A9)\ +(24\,B2\,C0\,C6)}\\
 &\mathtt{+(57\,B0)\ +(17\,35)\ +(02\,B4)\ +(A1\,B6)}\\
 &\mathtt{-(02\,17\,35\,C0)\ +(24\,B2)\ -(37\,57\,A7\,A9)}\\
 &\mathtt{+(24\,B0)\ +02\ -B2\ +(37\,C0)\ -(55\,B2\,C0)}\\
 &\mathtt{-C4\ -A7\ +17\ +17\ +17}\\[2pt]
18&\mathtt{+(55\,B2\,C0)\ -(B0\,B4\,C4)\ +(A9\,C4)}\\
 &\mathtt{+(17\,C4)\ -(17\,A9\,C4)\ +17\ +(33\,B4\,C4)}\\
 &\mathtt{-(26\,55\,B2)\ +(24\,A1\,B0)\ -C0\ -B6\ +(15\,26)}\\
 &\mathtt{-(26\,37\,B2)\ +A7\ +A1\ -42\ -(A1\,B6\,C4)}\\
 &\mathtt{-(37\,B4\,U)\ +C6\ -(06\,42\,A1\,C0)\ -U}\\
 &\mathtt{+(A3\,A7\,C6)\ -35\ +A3\ +(26\,55)\ +C0\ -26\ +08}\\
 &\mathtt{+26\ +26\ +26\ +26}
\end{array}
\]
\endgroup

For steps $19,20$ use respectively the periodic modules
$\Omega^{10}M_0,\Omega^{10}M_4$. Their characters, and
the arrows on the induced modules on the local side, are
specified below under \emph{The action on morphisms}.
At $13$ their restrictions have composition multiplicities
$2a_{32}+a_{91}$ and $2s_6+s_{12}$. Thus on the Monster
side the restrictions become simple at $15,17$, respectively.
The projective socles act by zero on the initial modules
and those of the remaining projectives survive restriction,
so no projective summand has to be removed on this side.

Here are the mutations. At $19$ use the complex $U_{91}$
described below. For $20,21$ make all the mutations before
deleting either $\mm{A7}$ or $\mm{C6}$.
\begingroup\small\medmuskip=1mu
\[
\begin{array}{c|l}
19&\mathtt{-(06\,24\,A7\,C6)\ +(08\,37\,42\,B2)\ -(33\,42)}\\
 &\mathtt{-08\ -08\ +A1\ +A1\ -(08\,42)\ -(08\,42)}\\[2pt]
20,21&\mathtt{-(26\,A3\,A7)\ -24\ -A3\ +26\ -06\ -(42\,08)\ -06}\\
 &\mathtt{+U\ +U\ +U\ +U}
\end{array}
\]
\endgroup
Consider the restriction maps for the two periodic modules,
omitting a common $[2]$ on the local side. For the first
take a representative $B$ of $52$ terms with the two induced
modules in degrees $1,2$ and the map between them given
by multiplication by $Y$. In the full family at $13$ and
the families before the deletions at $14,15$ remove positive
and negative cohomology by the successive approximations above.
Use relative shifts $0,1,0$ on this representative, respectively.
The approximations in nonzero degrees omit the positions
to be deleted. In degree $0$ the deleted summands
occurring in the left and right approximations are
$Z_1$ at $13$, of respective degrees $61,-51$,
and $\mm{53}$ at $15$, of degrees $37,-27$. Here one takes
the two approximations in degree $0$ after removing the negative
and the positive degrees respectively. They bound the socle
and head at the deleted positions, since corrections away from
those positions preserve maps from and to the corresponding
simples. A projective summand at one of these positions would
require opposite internal
degrees, which neither pair has.

For the correction at $15$ let $P$ be the sum of the $30$
remaining projectives. Take a complex $Q_0$ of
$16$ terms. It lies in $\thick(P)$ by the
successive cone construction above. The levels $1,0,-1,-2,-3$ use
the following sources and leave the indicated numbers of terms.
\[
\begin{array}{c|r}
 \mm{C6}&41\\
 24+\mm{B2}+\mm{B4}&83\\
 13+35+48+59+\mm{B0}&108\\
 13+33+2(42)+2(48)+57+59+\mm{A1}+\mm{C8}&74\\
 17&0
\end{array}
\]
Successively replace the current $B$ by the fibre of
$B[n]\to Q_0^m$ shifted back by $[-n]$, using a basis
of maps in the indicated internal degree $d$. The triples
$(n,d,m)$ are $(-1,-20,1),(0,-10,2),(1,0,1)$, giving
$50,58,74$ terms. Write $U_{91}$ for the result. The
corrections give isomorphic objects in the stable category after evaluation at $P$.

For $M,N$ equal in either order to $U_{91}$ and one of
$G_{16},G_{17}[2],G_{18}$, the full groups
$\Hom(M,N[j])$ vanish for all $j$. Write $F=\RHom(P,-)$.
For $a=\inf FN$, $b\ge\sup FM$ take successive fibres of
left approximations to sums of summands of $P$ in degrees
$a,\ldots,b+1$ as in the calculation at $22,23$ below.
If $E$ is the final fibre, then the numbers of terms are
\[
\begin{array}{c|rrrr}
 N&U_{91}&G_{16}&G_{17}[2]&G_{18}\\\hline
 a&-1&-3&-5&-3\\
 b&1&3&3&3\\
 \#E&105&341&109&540
\end{array}
\]
In the first column use the common upper bound $1$ for $b$.
Computing maps into $E$ gives $\Hom(M,E[j])=0$ for $j\le1$
in all six cases. In each pair at least one complex is perfect.
Let $Z$ be the cone of $E\to N$. Since $\inf FE\ge b+2$,
$\Hom(FM,FE[j])=0$ for $j\le1$. For $j\le0$ this gives
\[
 \Hom(FM,FN[j])\simeq\Hom(FM,FZ[j])
 \simeq\Hom(M,Z[j])=0.
\]
Indeed $Z\in\thick(P)$, and the last equality follows from
the triangle and the vanishing of the groups of maps from $M$
to $N[j]$ and $E[j+1]$. After evaluation the groups of maps
in degrees at most $0$ remain zero through $16,17,18$.
Thus the line in degree $1$ at $\mm{A1}$ after the nine
mutations gives the corresponding simple module at $19$ with relative shift $[-1]$.

For the second periodic module the issue is the deletion
of $s_6$, which occurs twice before restriction. The following are
the calculations for the chosen representatives. At $13$ use the
module in the full heart represented, with the common shift $[2]$
omitted, by a complex of $74$ terms with one induced module whose generator is
of character $\alpha\beta^3$. None of its terms contains $P_{08}$.
In cohomological degree $-1$ the multiplicities of $P_{08}$
in the minimal complexes for the projective covers corresponding to
$S_0,\ldots,S_4,Z_1,\ldots,Z_4,s_{13},s_F,s_1,s_4$,
in that order and with the same shift omitted, are
\[
             4,7,3,10,3,\quad5,3,5,4,\quad4,1,5,1.
\]
Thus none of these covers splits off on evaluation. Indeed,
a splitting would lift to maps of complexes since the cover is
represented by a bounded complex of projectives and injectives.
Their composite on this minimal complex would be homotopic to
the identity, hence invertible in each degree. This would split
off $P_{08}$ in degree $-1$, which is impossible.
Restriction on maps between this module and the projectives
corresponding to $P_{10},P_{14},P_{13}$ has ranks $26,42,13$
in both directions, equal to the full dimensions. On the Monster
side the two restrictions have disjoint composition factors in each case.
Thus restriction is an isomorphism in nonpositive degrees,
since at least one argument is projective before restriction.
The changes to this representative of the periodic module through the
$30$ remaining positions give a complex of $134$ terms.
In the full category the groups of maps in either
direction between this complex and shifts of
$G_{14}[-1],G_{15},G_{16}$ vanish.
At the first two deletions these isomorphisms give
vanishing in nonpositive degrees. With $G_{16}$ this gives
vanishing in negative degrees after both deletions, since
at $14,15$ vanishing is needed only in negative degrees
against the restricted projective for $P_{13}$.

For degree $0$ at $16$ use the family $T$ before its shift
$[1]$, so $G_{16}$ evaluates to $S[1]$ with $S$ simple at
$\mm{B8}$. Let $B$ be the evaluation of the
complex of $134$ terms. It has highest cohomology in degree $0$. Take
the fibre $J$ of the map from the projective at $\mm{B8}$
to the sum at
\[
02,15,35,42,57,\mm{A1},\mm{A7},\mm{A9},\mm{B4},2(\mm{C8})
\]
with $\mathrm{H}^0(J)=S$. Its only other cohomology is in degree
$1$. Hence $\Hom(B,S[1])$ injects into $\Hom(B,J[1])$.
The space $\Hom(J[1],B)$ has dimension $3$ and is spanned
by composites through the projective at $\mm{A7}$, of
internal degrees $-2,-2,8$. These annihilate the image
under the trace pairing since $S[1]$ has no maps to that
projective. Thus $\Hom(B,S[1])=0$. After applying the shift again
and reducing to a module, this excludes a projective summand
at $\mm{B8}$. The corrections use only projectives at the other positions because the groups of maps in negative degrees vanish. Thus they preserve the spaces of maps in both directions. The reverse group is zero by the stable
equivalence, since the source module lacks $s_2$ and a map
from a simple through a projective would split off its
injective envelope.

Before deleting $s_6$ use the representative of $339$ terms
obtained by further cones and fibres on the remaining
positions. In the unshifted family at $17$ write $B'$ for
its evaluation, with cohomology in $[-6,-1]$, and $S'$ for
the simple at $\mm{02}$. Now $G_{17}[2]$ evaluates to
$S'[3]$. At $13$ for the projective corresponding to $P_5$
and the periodic module the dimensions of maps, restriction
ranks, dimensions through remaining projectives and ranks
on those subspaces are $31,30,30,29$ in both orders.
Consequently the cone of the restriction map has cohomology of dimension
$1$ at $-1$, none below, and dimension $d-1$ at $0$,
where $d$ is the corresponding dimension of the space of stable homomorphisms
after restriction. The groups of maps between the two new
representatives in the full category have dimension $2$ at
$0$ and vanish elsewhere. The description of this cone
in nonpositive degrees persists at the
intervening deletions. At $14,15$ the restricted $P_5$ on the
Monster side is already $s_6$. Its local image without projective
summands has no maps to or from the simple being removed, by
vanishing in the stable category and the splitting argument just given.
At $16$ use the orthogonality of $X_{16}$ and $X_{17}$.
For the representative of the periodic module the same vanishing conditions in both directions
through degree $0$ hold at all three deletions. Thus each
restriction is an isomorphism through degree $0$ and injective
in degree $1$ on maps between the two objects.
Thus only degree $-1$ remains to be excluded among negative
degrees.

Use the complexes of projectives
\[
 (35+\mm{A1}\longrightarrow\mm{A7}\longrightarrow02),
 \qquad(02\longrightarrow15+17)
\]
with $02$ in degree $0$. Denote them by $R,I$. Both
have $\mathrm{H}^0=S'$, with further cohomology only in degrees
$-2,1$ respectively. This gives $\Hom(R[4],B')=0$,
and $\Hom(I[2],B')$ has a basis of four products through
projectives at $\mm{U},\mm{B0},\mm{B0},42$ shifted by $[1]$.
By truncation $\Hom(S'[4],B')$ injects into the first
space and $\Hom(B',S'[2])$ into $\Hom(B',I[2])$. The
second image pairs to zero with all four products, so both
required groups vanish. After applying $[3]$ again to the
family and reducing to a module, the dimension of the
space of homomorphisms from $S'$ is $2-1+(d-1)=d$ by the long exact
sequence for restriction. The space of stable homomorphisms still has dimension $d$.
Indeed, on the Monster side both modules have no factors at
the intervening deleted positions. Their homomorphisms are
unchanged. Maps through a remaining projective lift by the
two adjunctions and maps through a deleted projective are zero.
Thus no copy of the deleted projective splits off.

At $18$ use a representative of $384$ terms, obtained
over the $28$ positions before deletion, with no maps to or from any
shift of $G_{18}$ in the full category. The initial restriction
rank at $13$ against the projective for $P_{16}$ is $20$
in both directions, the full dimension. The groups of maps in
both directions against each intervening simple vanish in negative degrees. For
$G_{18}$ they vanish also in degree $0$ at $16,17$, and for the
representative of the periodic module at $14,15,16$. This preserves
vanishing in negative degrees. In the stable category the two objects now correspond to distinct
simple modules on the Monster side, so the argument in degree $0$ above applies.

After deleting $\mm{B4}$ use two cones from the projective
at $37$ shifted by $[2],[3]$ to obtain $312$ terms. Before
deleting $\mm{A1}$ take seven fibres of maps to the
projective at $33$ shifted by $[5],[5],[4],[4],[4],[4],[3]$.
This gives $584$ terms. There are no maps to or from any
shift of $U_{91}$ in the full category. Here both arguments have nonprojective terms.
To compute the derived complex of maps, resolve the
modules induced from the stabiliser of the chosen line by inducing the resolution with maps
$X,X^{10}$ and the corresponding character twists. The
copies for the other eleven lines are free over $k[X]/(X^{11})$.
Only the copy indexed by the identity coset contributes to
$\Ext^m$ for $m>0$. Write $\alpha^r$
for the twist in a fixed resolution degree. For maps from
the generators of weights $\beta^5,\beta^6$ to the module
of weight $\alpha\beta^3$, the respective exponents of $Y$
are $(2,3)$ for $r\equiv1$ and $(7,8)$ for $r\equiv6$
modulo $10$, using $\alpha^5=\beta^5$. For maps to the
terms of weights $\beta^6,\beta^5$, in that order, they are
$(7,8)$ for $r+1\equiv0$ and $(2,3)$ for $r+1\equiv5$
modulo $10$. For all other congruence classes these
$\Ext^m$ groups between terms are zero. Multiplication by $Y$
lifts to the resolutions by multiplication by $Y$ in each degree.
Thus it induces an isomorphism between the two lines in each
nonzero case. Consequently in the spectral sequence for $\RHom$
the rows for $m>0$ vanish from the second page onwards. At $13$
the ordinary restriction ranks between the two initial
modules are $42$ in both directions, equal to the dimensions.
Thus restriction is injective on maps and, for the new
representatives, the groups in negative degrees vanish.
At each deletion through $18$ both have zero groups in
negative degrees against the simple removed.
In degree $0$ the only possible exception for the first is at $15$, and for the
second at $17$. Thus vanishing in negative degrees persists
and the argument in degree $0$ again applies.

On the $26$ positions after deleting $\mm{A1}$ take seven
cones from the projective at $37$ shifted successively by
$[3],[3],[2],[3],[3],[4],[4]$, leaving $333$ terms. In
the family for steps $20,21$ take cones of maps from sums
of projectives in levels $1,0,-1,\ldots,-6$, including
$\mm{A7},\mm{C6}$ since both positions still occur. The
successive numbers of terms are
$369,413,425,563,485,339,199,85$. All these changes have
perfect cones on the current corner. The single line at
$\mm{A7}$ in degree $-6$ gives the simple after shifting
the family by $[6]$ relative to the suppressed $[2]$.

For $s_7$ use the restriction of $P_6$ after step $19$.
On the Monster side the action on the three factors can
be read from the original multiplication table. In
$\Hom(P_{12},P_6)$ start with basis vector $0$, numbering
from $0$. Precompose successively with basis vector $0$
from $P_7$ to $P_{12}$ and in the opposite direction.
The first product is $-1$ times basis vector $0$ and the
second is $-1$ times basis vector $1$ of the original
space. Thus the radical square acts nontrivially. The
analogous products for $P_{15}$ with $P_3$ in place of
$P_7$ have coefficients $1,1$. The local action in the
first case is computed under \emph{The module of length $3$}. The layers
are $s_{12}/s_7/s_{12}$ and
$S_{\mm{A7}}/S_{\mm{C6}}/S_{\mm{A7}}$. Once the outer simples
correspond, take the cone of the inclusion of the socle and the fibre of the
induced head projection. The two morphisms are determined up to
a nonzero scalar in the stable category. Indeed a nonzero simple
inclusion or quotient through a projective would split off its
injective envelope or projective cover, and the relevant projective
has diagonal entry $4$. Thus this step uses no assumption on $s_7$.

\paragraph{The module of length $3$.}
This module can also be obtained from the projective at step $17$.
Use the bases of polynomial matrices in the original local category.
Start with the projective
$p$ of $23$ terms at $\mm{02}$, the families $R,V$ of $28,27$
projectives before the next two deletions and the family $T'$
before the twentieth, omitting the common shifts. Form the
cones of three left approximations through $R$ and one through
$V$. They have $158,214,131,245$ terms, respectively, and the
targets of the four maps are
\[
\begin{array}{l}
33+57,\\
13+15+2(48)+57+59+2\mm{A9}+\mm{B6}+\mm{C8},\\
13+15+48+55+59+\mm{B6},\\
2(55).
\end{array}
\]
Before and after each operation the groups of maps to the
summands of the family vanish outside degree $0$. This gives
left approximations by the Hom sequence of the triangle.
After the third cone the vanishing holds for both families.
The argument does not infer minimality from the sizes.
In cohomological degree $0$ the minimal complex $R_{\mm{B4}}$
contains two copies of $P_{\mm{A3}}$, and $V_{\mm{A1}}$ contains
one copy of $P_{57}$.
In that degree $P_{\mm{A3}}$ and $P_{57}$ are absent from the
complexes of $131$ and $245$ terms, respectively. Thus neither
evaluation has a projective summand at the deleted position.

Work modulo the thick subcategory of the $26$ remaining
projectives immediately after $19$. All the targets above
except $R_{33}$ belong to this subcategory. Let $X$ be the cone
of the first component $p\to R_{33}$. Thus the fourth cone
is isomorphic to $X[3]$ in this quotient. Form $W$ by taking the cone of
a map $V_{37}\to X$ of internal degree $25$. Write $D$ for
the cone of $V_{24}\to V_{17}+V_{26}+V_{\mm{C4}}$ of degrees
$-13,-52,0$ on the three components. The cone $G$ of
$D\to W[-1]$ in internal degree $32$ has $28$ terms and
$G[4]$ represents $X[3]$ in the same quotient.
Indeed $W$ agrees with $X$ in the quotient, and $D$
belongs to the subcategory being factored out. The
chain map from $G$ to the representative of $28$ terms
used for the action below preserves the internal grading and is invertible modulo the radical on each term. Since the
omitted shift after $19$ is $[1]$, the calculation in full
coordinates is from $T'[8]$ to $G[5]$. Equivalently
one computes maps from $T'[6]$ to $G[3]$.
Without the shift $[6]$, the only lines are in degree $-6$,
at $\mm{A7}$ of weights $45,55$ and at $\mm{C6}$ of weight
$54$. Starting with a generator in degree $45$ one can
precompose with maps of internal degrees $9,1$ in succession.
Both composites are nonzero modulo homotopy.

Alternatively, the multiplicities after restriction are $2,1$ at
$12,7$ on the source and $2,1$ at $\mm{A7},\mm{C6}$ on the target.
The corresponding diagonal Cartan entries are $4,4$ and $4,9$.
Hence neither module has a projective summand. Once $12$ corresponds
to $\mm{A7}$, restriction by the remaining idempotents leaves the
two simples at $7$ and $\mm{C6}$. Thus they correspond independently
of both scalar choices in the argument with the layers.

\paragraph{The representative of $a_{96}$.}
Let $V$ be the complex of $138$ terms used below for the
eight fibres. Consider the restrictions at steps $14$ and $15$.
At $13$ apply the successive cone construction to $V$ on all $32$ positions with the
single additional projective $\mm{Y1}$ for $P_{17}$.
The sizes starting in level $4$ are
\[
138,142,132,173,304,138,54,13,0 .
\]
The only occurrence of $\mm{Y1}$ is at level $0$, so $V$
agrees with this projective modulo the thick subcategory generated by the $32$ remaining projectives.

At step $14$ use $V[1]$ in the original coordinates, and at step $15$ $V$.
In each case work before the respective deletion.
First take cones of maps from sums $L[-h]$ in decreasing
positive levels $h$. Then take fibres of maps to $L[-h]$
in increasing negative levels. Use only summands surviving
the deletion. The levels and successive sizes are
\[
\begin{array}{c|l|l}
 &h&\text{sizes after each step}\\\hline
14&3,2,1,-4,-3,-2,-1&142,132,119,124,176,300,280\\
15&4,3,2,1,-3,-2,-1&160,140,188,418,423,461,520
\end{array}
\]
Evaluating the resulting complexes gives modules of lengths $1640,4926$
respectively. No minimality assertion about the chosen
maps is required.

To rule out a projective summand at either deleted position, take maps from
$G_{14}$ and $G_{15}$, respectively, in the category of perfect
complexes over the original algebra. For each summand $T_a$ of the corresponding family the space
$\bigoplus_n\Hom(G_i,T_a[n])$ is one-dimensional on the deleted summand and
zero on all the others. The corrections therefore leave these
spaces unchanged. All maps from $G_{14}$ to shifts of $V$ vanish.
The maps from $G_{15}$ to $V$ form two lines in
cohomological degree $0$ with internal degrees $-112,-102$,
and precomposition by the radical element of degree $10$ takes the first
line nontrivially to the second. This follows by multiplication
modulo boundaries. Thus neither space of maps admits a one-dimensional
direct summand under precomposition, the second by indecomposability under this
nilpotent operator. A splitting after evaluation lifts by the
two adjunctions, and would give such a summand. On the Monster side $P_{17}$
has remaining multiplicities $2,1$ at $J_{32},J_{96}$ already
at $13$. The diagonal entries there are $5,3$. Thus
there is no projective summand and restriction leaves
$a_{96}$ after step $15$. In fact the calculation gives
an isomorphism with the lifted projective modulo the
remaining perfect complexes at each stage. Before the
deletion both the corrected complex and the lift agree
modulo the thick subcategory generated by the family
before deletion. Both evaluate to modules. By (3) of
Appendix~\ref{app:lifting} an isomorphism in this quotient
lifts to maps inverse modulo maps through sums of that
family. On splitting off all summands in the family the
lifted maps are isomorphisms, since such factorisations
are then radical. No summand removed is at the deleted
position, by the preceding calculations and the indecomposability of
the lifted projective. All summands removed and all
the corrections belong to the thick subcategory generated
by the family after deletion. This gives the isomorphism
first at $14$ and then at $15$. The evaluation of $V$
represents $a_{96}$ after these two restrictions with
relative shifts $[1],[0]$, respectively.
In the full category all maps between $V$ and shifts of
$G_{16},G_{17},G_{18}$ vanish in both directions.

\paragraph{The shift by $7$ at steps $22$ and $23$.}
Use the $24$ positions after deleting $\mm{A7},\mm{C6}$.
The three right mutations at $33$ use neither of these
positions in their approximations. They can also be made
before the deletions. The sources have $11,11,24$ summands
respectively and the fibres have $321,403,498$ terms.
Write $V'$ for the resulting family on $24$ positions.
Three more mutations, each at a direct sum, then give $T$. The sequence is
\begingroup\small\medmuskip=1mu
\[
\begin{array}{c|l}
22,23&\mathtt{-33\ -33\ -33}\\
 &\mathtt{-(06\,08\,17\,33\,42\,55\,57\,A3\,U\,15\,24\,26\,35\,37\,B0\,B2\,B6\,C0\,C4)}\\
 &\mathtt{+(06\,08\,17\,33\,42\,57\,A3\,U\,13\,35\,48\,55)}\\
 &\mathtt{+(06\,08\,17\,33\,42\,A3\,U\,24\,B2)}
\end{array}
\]
\endgroup
Suppress $[2]$ as at steps $19$ to $21$. For the representative
of $s_3$ start with the evaluation of the restricted $P_{15}$,
as described below. Write $Y'$ for the complex of $87$ terms
before deleting $\mm{A7},\mm{C6}$. Starting with $Y'[-6]$,
take four successive cones of maps to sums of summands of
$V'$. In order, the targets are
\[
 26+\mm{A9},\quad\mm{A9},\quad\mm{C4},\quad26,
\]
with maps of internal degrees $(-44,33),43,28,-24$. The sizes are
$83,96,112,127$. Write $G$ for the last cone. Thus $G[2]$
agrees with $Y'$ modulo $\thick(V')$.

For $a_{96}$ start with $W_{-4}=V$ of $138$ terms. For
$-3\le n\le4$ take the fibre $W_n$ of $W_{n-1}\to L_n[1-n]$.
The summands of $L_n$ in $V'$ and the sizes after cancellation are
\[
\begin{array}{r|l|r}
 n&L_n&\#W_n\\\hline
 -3&\mm{C8}&143\\
 -2&\mm{A9}+2\mm{C8}+59&163\\
 -1&2\mm{C8}+48+13+2(59)+3\mm{A9}&212\\
 0&59+13+55+48+2\mm{A9}+\mm{C8}+\mm{B0}&260\\
 1&55+2\mm{B0}+\mm{B2}&238\\
 2&\mm{B0}+2\mm{B2}&190\\
 3&\mm{B2}+24&160\\
 4&24&168
\end{array}
\]
Thus $W=W_4$ agrees with $V$ modulo $\thick(V')$.
Compare both representatives with the simple being
removed in both directions at six successive deletions
starting after $15$. Terms built from projectives remaining
after a deletion are orthogonal to that simple in all
degrees.
First compute the restrictions at $15$. For
$P_{15}$ the local projective has $211$ terms. In the
successive cone construction at levels $1,0,-1,-2$ take the
sources $\mm{B0}$, this projective,
$13+17+2(48)+\mm{C8}$ and $48$. Starting with $26$ terms
this gives $122,95,5,0$. Write $Y''$ for this
complex of $26$ terms. Compare $V,Y''$ with
$G_{16},G_{17}[2],G_{18}$. In the full category
the groups of maps between the two lists vanish in all
degrees in both directions. For $V$ the
support of the ordinary character of $P_{17}$ is disjoint from those of $P_{13},P_5,P_{16}$
and $P_{15}$. Use the criterion for a zero Cartan entry.
For the projective giving $Y''$, restriction against the
three projectives has ranks $277,157,175$ in both directions,
equal to the full dimensions. The restriction of $P_{15}$
has factors $s_6,2s_{12},s_3$. The only common simple $s_6$
is neither a quotient nor a submodule. Indeed the products
above with $P_6$ in place of $P_3$ have coefficients $1,-1$.
Thus restriction on the $30$ positions gives vanishing
through degree $0$ for all six pairs. This persists
through $16,17,18$ by the restriction argument.

At $a_{91}$ the spaces of maps in the full category between $V$
and the complex $U_{91}$ of $74$ terms have dimension $2$ in
each direction.
Write $F$ for evaluation on the $30$ positions at step $15$.
For $(M,N)=(V,U_{91}),(U_{91},V)$ write $b=\sup FM$. Starting at
$r=\inf FN$, take successive fibres of left approximations
by remaining projectives shifted by $[-r]$, increasing $r$
through $b+1$. If $E$ is the last fibre and $C$ the cone of
the composite $E\to N$, then duality for the symmetric algebra makes each approximation
injective on the cohomology in degree $r$ after applying $F$. Thus
$\inf FE\ge b+2$, and $C$ belongs
to the thick subcategory of the $30$ projectives. Hence for
$j\le0$ the triangle and the two adjunctions give
\[
 \Hom(FM,FN[j])\simeq\Hom(FM,FC[j])\simeq\Hom(M,C[j]).
\]
The cones have $112,88$ terms. The degrees on the right,
with multiplicities before imposing $j\le0$, are $1,3,4,4,5$
and the empty list. For the complex $Y''$ of $26$ terms in place of
$V$, the corresponding fibres have $105,393$ terms and
$\Hom(M,E[j])=0$ for $j\le1$ in both orders. Thus restriction
is an isomorphism through degree $0$ and is injective in degree $1$
in this pair. Indeed the kernel of $\Hom(M,N[1])\to\Hom(M,C[1])$
is zero, and $\Hom(FM,FN[1])\to\Hom(FM,FC[1])$ is injective
since $\inf FE\ge b+2$. These comparisons persist
through the first three deletions by the vanishing in both directions
through degree $0$ against the deleted simple. For the correction before
deleting $a_{91}$ let $P'$ be the family after the nine
mutations at $19$, before its relative shift $[-1]$. Take
the cone of the nonzero map
$P'_{\mm{A1}}[-1]\to Y''$ of internal degree $-41$, unique
up to a scalar. This leaves $60$ terms, with no maps to or from
any shift of $U_{91}$ in the full category. Restriction is an
isomorphism in every degree with $P'_{\mm{A1}}$. In the sequence
for maps from $U_{91}$ to the cone, the map induced by
$P'_{\mm{A1}}[-1]\to Y''$ is therefore an isomorphism through
degree $0$ and injective in degree $1$ after restriction.
The reverse sequence uses only the isomorphisms through degree $0$.
This proves vanishing in nonpositive degrees in the corner
in both directions. The correction uses the projective at the
deleted position and has to precede the deletion.

For the last two restrictions use the representative
of $s_{12}$ with $85$ terms and the complex of $28$ terms for the module with
layers $s_{12}/s_7/s_{12}$. Both are orthogonal to $V$ in
the full category. For the first, the calculation at $13$ uses
the projective corresponding to $P_{17}$ and the
complex of $74$ terms representing the module for $\Omega^{10}M_4$. In both directions the
restriction has rank $40$, the full dimension. This gives
vanishing in negative degrees. It persists since the groups
in nonpositive degrees against the deleted simples vanish
for $V$ at $16$ to $19$ and for the representative of the periodic module
at $14,15$. For the second, use $G[3]$ in the notation
of the calculation for the module of length $3$, with $[2]$ suppressed as
above. Start at $16$, since this complex belongs to the
thick subcategory generated by the $29$ remaining projectives.
Modulo the thick subcategory generated by the projectives remaining after the respective deletions
at $17,18,19$, it is isomorphic to $p[3]$, the third cone and
the fourth cone shifted by $[-1]$, respectively. Each evaluates to a module in the corresponding
heart, so the groups in negative degrees against the
deleted simple vanish. Since $V$ also has vanishing in degree $0$,
the groups between the two still vanish in negative degrees.

In both cases the groups of maps in degree $0$ to and from
$V$ vanish in the stable category since $a_{96}$ is absent
on the Monster side. Lifting the two factors of a map through
a perfect complex gives vanishing in the derived category
as well. Hence delete $\mm{A7}$, then $\mm{C6}$,
using the same argument in degree $0$ after the first deletion.
This proves both vanishings through degree $0$ for $W$.
For $s_3$, change the complex of $60$ terms through the $26$
remaining projectives to one of $24$ terms, then take cones
from projectives in levels $1,0,\ldots,-5$ giving
$165,114,430,178,193,110,87$ terms. The last complex $Y'$
evaluates to a module of length $191$ with multiplicities
$3,5$ at $\mm{A7},\mm{C6}$. Their projectives have diagonal
entries $4,9$. Thus neither can split off. Exact restriction
gives lengths $188,183$ and on the Monster side leaves just
$s_3$. Vanishing in negative degrees at both deletions
follows from the standard $t$-structure.

Finally there are no maps between $G[2]$ and $W$ in either
direction in any degree in the full category. At $15$ they agree modulo $\thick(P)$
with the two projectives corresponding to $P_{15},P_{17}$.
The zero Cartan entry between them gives injectivity of
restriction, hence vanishing in negative degrees between
the two evaluations. The six successive restrictions preserve
this vanishing without assuming the correspondence at positions $26,24$.
In degree $0$ now use the distinct simple modules on the Monster side $s_3,a_{96}$
and the vanishing in the full category. At the final family $T[3]$, with
$[2]$ still suppressed, the cohomological degrees in the
table below change from $-1,4$ to $-1-2+3=0,4+3=7$.
Thus $G[2]$ and $W$ give $S_{26}$ and $S_{24}[-7]$,
respectively. Hence
\[
 \Ext^j(S_{24},S_{26})=
 \Hom(S_{24}[-7],S_{26}[j-7])=0\qquad(0\le j\le7).
\]
The projectives in places $0,\ldots,6$ therefore survive deletion
of $26$. Restricting $\Omega^7 S_{24}$ and then changing the
remaining projectives by $[-7]$ gives $S_{24}$ on the corner.
The full shift is $2+3-7=-2$.

\paragraph{The resolution of $s_3$ after step $21$.}
Take a minimal resolution of $s_3$ in the remaining corner of the
Monster algebra. In degrees $0,\ldots,6$ its projective terms
have $1,2,5,7,8,8,12$ summands, respectively, and none is
$J_{96}$. Here and below take the head modulo the images of
the basis elements other than the identities, map projectives onto chosen representatives
and take kernels at each vertex by Gaussian elimination. For
$0\le j\le7$ the stable equivalence and Tate
duality on the Monster side give
\[
 \sHom(S_{24},S_{26}[j])
 \simeq \sHom(a_{96},s_3[j-7])
 \simeq \sHom(s_3,a_{96}[6-j])^* .
\]
For $j=7$ the middle group is zero since the simples are
distinct. For $0\le j\le6$ use the resolution just given
in the last group. This proves the vanishing of
$\Ext^j(S_{24},S_{26})$ as well, since for $j>0$ it is
computed by stable homomorphisms and $S_{24},S_{26}$ are distinct.

One can also compare the choices of maps in the four cones
and eight fibres, starting with the complexes of $87$ and
$138$ terms, respectively. For the two choices used here,
the complexes of $127$ terms agree up to graded isomorphism,
as do those of $168$ terms. To see this, solve $df=fd$
in degree $0$ between the respective complexes and require
that the matrices of $f$ modulo the radical have full rank
on each graded term, as below.

\paragraph{Cohomology of the complexes of maps.}
From the terms and differentials of the final complexes,
calculate all graded cohomology groups of maps
to the specified objects. Omitting the common shifts on both sides
gives just the following lines. The internal degrees depend on the
choice of generators.
\[
\begin{array}{c|rrrrrrrrr}
\text{step}&14&15&16&17&18&19&20&22&23\\\midrule
\text{position}&04&53&\mm{B8}&02&\mm{B4}&\mm{A1}&\mm{A7}&26&24\\
\text{degree}&0&0&-1&-1&0&1&-6&-1&4\\
\text{internal}&-98&34&7&73&4&21&47&24&-67
\end{array}
\]
Step $21$ follows from the argument using the middle layer above.
For step $20$ the inducing character is $\alpha\beta^3$, distinct
from the two characters for step $19$.

\paragraph{Composition on generators.}
To check the coordinates and the changes of representatives, use
the linearised variables $X,Y$ of Appendix~\ref{app:pencil} with
the convention on columns in Appendix~\ref{app:mfirst}. A projective
induced from a module $V$ for the complement has a basis
over $k[X,Y]/(X^{11},Y^{11})$ given by a $k$-basis of $V$.
A homogeneous map from it is determined by the images of this basis. Impose the equations for equivariance under the complement
on those images, in the given degree. For the module induced from the line stabiliser
with generator of weight $\chi$, use the twelve copies of $k[Y]/Y^{11}$ indexed
by the lines. A map out of this module is instead determined by
the image of $1$ in the copy indexed by the identity coset. It must be killed by $X$
and have character $\chi$ under the line stabiliser. These conditions
suffice by induction. In a projective the annihilator is $X^{10}$
times the projective. In another such induced module it is the entire
copy for the identity coset together with the socles of the other eleven copies,
since $X$ acts there by nonzero multiples of the local variable.
For a coset representative $g$ the image of the element $Y^i$ of its copy is obtained
by applying $(gY)^i$ to the translate by $g$ of the chosen image.

Thus maps can be multiplied just by evaluating the second on the
images defining the first. For this calculation denote by
$L,M,Q$ the induced modules whose generators have weights
$\beta^5,\beta^6,\alpha\beta^3$, respectively.
The nine calculations use $44$ indecomposable projectives and $L,M,Q$.
Of the $47^2$ spaces of maps between these modules omit those
from $Q$ to $L,M$ and from $L,M$ to $Q$. This leaves $2\,205$
spaces. There are $1\,823$
basis maps occurring in the differentials. Count each composable
pair with at least one such factor once, provided that both factors
and the product belong to spaces in
the list. This gives $354\,079$ pairs. Evaluation on the
generators gives $120\,874$ nonzero products and $233\,205$
zeros.

For the restrictions of $J_1,P_1$ compare two choices of
representatives after $18$ and after $21$. In the third comparison
use the complexes at $22$ for $J_1$ and at $23$ for $P_1$.
Each entry gives the number of projective summands and the
number of nonzero coefficients of the chain map $f$.
\[
 \begin{array}{c|rr}
 \text{comparison}&J_1&P_1\\\midrule
 1&(172,858)&(263,1364)\\
 2&(463,544)&(684,1605)\\
 3&(54,54)&(660,2830)
 \end{array}
\]
For each entry the source and target have identical multisets
of triples (vertex, cohomological degree, shift of the internal grading).
Both differential squares and $d_{\mathrm{target}} f-fd_{\mathrm{source}}$
are zero on generators. The constant coefficient matrices of $f$
have full rank separately at every triple. All remaining entries
have positive polynomial degree, so any product of $21$ of them
is zero. Inverting the constant matrices and then using a finite
geometric series gives an isomorphism of complexes of graded modules. Hence
one may also use the representatives when computing
the induced actions on morphisms.

\subsection*{Changes on both sides}
In this section $D_i$ denotes the restriction of the current
projective at position $i$. In particular $D_1$ and $D_{J_1}$
are different. This convention applies throughout.

\paragraph{Steps $24$ and $25$.}
Let $N$ be the restriction of $J_1$ after $23$. To determine
the shift of its image, start before deleting $26$ with
the representative of $54$ terms just considered. Its
evaluation has length $5$, with factors at
$35,35,\mm{C0},57,15$. These survive deletion of $26$.
After the additional shift $[7]$ on the representative,
take successive fibres of left approximations in degrees
$-7,\ldots,-1$. The targets, with their shifts suppressed,
and the numbers of terms left are
\[
\begin{array}{c|rrrrrrr}
 &35&\mm{A9}&\mm{C8}&59&59&\mm{U}&
  13+\mm{C8}+48+\mm{A9}+\mm{U}+42\\\hline
 &56&67&72&75&78&95&229
\end{array}
\]
At $75$ terms the evaluation consists of one line in
degree $-3$ at $59$. The remaining three targets avoid
$24$. The final module has no projective summand since
these are successive minimal injective envelopes. Hence
after deleting $24$ the image of $N$ is isomorphic to $S_{59}[3]$ in the stable category.

Adding the four projective terms on the Monster side
as below gives degree $-4$ at $t$ before the shift $[1]$
of the family, hence $s'_t[3]$. Thus the shifts cancel.
At $25$ use the representative $Q$ constructed below.
With the local $[2]$ suppressed the family is $A[-4]$.
For $s'_{25}$ the shift on evaluation of $Q$ at $A$ is
$6+4+1=11$, including the $[1]$ on the Monster side.
On the $21$ local positions left after deleting $59$ the
mutations, omitting the common shift, are
\begingroup\small\medmuskip=1mu
\[
\begin{array}{c|l}
25&\mathtt{-(06\,08\,17\,33\,A3\,B2\,42\,55\,B0\,B6)}\\
 &\mathtt{+(06\,08\,17\,33\,A3\,42\,48)\ -(57\,B2)\ +57\ +57}\\
 &\mathtt{-(06\,08\,17\,A3\,B2\,15\,37\,48)}\\
 &\mathtt{+(06\,08\,17\,A3\,B2\,48\,U)}\\
 &\mathtt{+(06\,08\,A3\,B2\,15\,33\,42\,B6\,C0\,C4\,U)}\\
 &\mathtt{+(06\,08\,A3\,B2\,13\,15\,17\,33\,35\,42\,48\,B0\,B6\,C0\,C4\,U)}
\end{array}
\]
\endgroup
After these nine mutations the only line is in degree $5$.
Raising the relative shift of the projectives by $6$ changes
$11$ to $5$ in the evaluation and the full shift on local
projectives from $[-2]$ to $[4]$.

\paragraph{From $P_{12}$ to the representative of $s_{25}$.}
As at steps $22$ and $23$, omit the
common local shift $[2]$. Let $D$ be the
complex of $27$ terms representing the projective at $\mm{A7}$ before deletion in step $20$ and
$T$ the family on $24$ positions before deleting $26$.
The restriction of $P_{12}$ has composition factors
$2s_3+s_{25}$ after step $21$ and just $s_{25}$ after step $22$.
The local representative is $D[6]$. Starting with $D$,
take four successive fibres of maps to sums of $T_i[-h]$
for $h=-1,0,1,2$. The sizes are $65,61,103,275$.
For the last object $E$ the module
$Z=\RHom(T[3],E[6])=\RHom(T,E[3])$ has length $648$ in degree $0$ only.
It has no projective summand at $26$ or $24$. At $26$ the
two directions have internal degrees $29,39$ and $-9,-19$,
so no composite has degree $0$. At $24$ the minimal complex
has a summand in some degree with multiplicity exceeding its multiplicity in
$E[3]$.

In the Monster corner after step $21$ the projective terms for the
restricted $P_{12}$ in degrees $0$ through $6$ are
\[
 P_3,\quad T,\quad J_{119}+T,\quad R,\quad R,\quad
 J_{119}+r,\quad P_{27}+J_{73}+2r ,
\]
where $T$ here denotes the Monster projective.
All omit $J_{96}$. With $P_{12}e$ denoting this restriction,
the stable equivalence and Tate duality give
\[
 \sHom(S_{24},Z[j])
 \simeq \sHom(a_{96},P_{12}e[j-7])
 \simeq \sHom(P_{12}e,a_{96}[6-j])^*=0
 \qquad(0\le j\le6).
\]
In degree $0$, a nonzero map from $S_{24}$ through a projective
would split off its injective envelope, which has just
been excluded. Thus $\Ext^j(S_{24},Z)=0$ in this range.
Restriction away from $26$ preserves the terms of the
resolution of $S_{24}$ through place $7$ as projectives,
by the vanishing through degree $7$ above. By adjunction
the cochain spaces and differentials agree up to and including
the map into degree $7$. Thus $\Ext^j(S_{24},Z)$ still vanishes
for $0\le j\le6$, with both arguments restricted. Hence the seven
successive envelopes for the shift omit $24$.

Let $A$ omit both positions from $T$. Here $V$ denotes the
complex of $122$ terms and $Q$ its correction of $191$ terms, no
longer the induced module. To compare with $E[3]$ take the fibre $B$
of $V[3]\to A_{57}[1]$ of internal degree $30$.
It has $154$ terms. The fibre of
$A_{\mm{B2}}\to B[1]$ of internal degree $-35$,
after the corresponding shift of the internal grading, is
isomorphic to $E[3]$. Finally the map of weight $0$
$Q\to V$ has a cone of $95$ terms. The successive cone construction for this complex on $A$
in levels $5,4,3,2$ uses
\[
 37,\quad \mm{B2},\quad 48+\mm{A9}+\mm{C0}+\mm{C4},
 \quad57
\]
and has successive sizes $134,99,36,0$.
These maps give isomorphisms between $E,V,Q$ modulo $\thick(A)$,
with the shifts just specified. After the shift $[-7]$ the
remaining local family is $A[-4]$, and $\RHom(A,Q)[10]$
represents $s_{25}$.

\paragraph{Deletion of $\mm{59}$.}
Let $N=J_1e$ in the Monster algebra after step $23$. The complex
\[
 P_8\longrightarrow P_{21}\longrightarrow P_{30}
      \longrightarrow J_{73}\longrightarrow N
\]
in degrees $-4,\dots,0$ has differential given by the first
basis vector in each space of maps, using $J_1$ at the last step.
It contains $N$ with perfect quotient. The composites of two maps
vanish since the source and target of each have no ordinary constituent in common.
On the Monster side make the eight successive mutations
\[
 -r,\quad -(r,t),\quad -(r,t),\quad -(r,t),\quad
 +8,\quad -22,\quad +31,\quad -r .
\]
Here a plus sign denotes a left mutation, a minus sign a right
mutation. The pair $(r,t)$ denotes mutation at their direct sum. After each
change verify that all maps between summands in
nonzero degrees vanish. Each triangle uses only unchanged terms on the
approximating side, so it preserves generation and gives an
approximation by the Hom sequence. Cancel the isomorphic pairs
before applying the common shift.
The only cohomology on evaluation of the complex of five terms is the line at $t$ in
degree $-4$. The only occurrence of $P_{25}$ in this family
is the stalk at $25$. Thus in the shifted family the two
new simple classes at $t,25$ correspond to $N[-3],s_{25}[1]$
in the stable category before the change of projectives.

Let $H=\RHom(A,Q)$ on the $22$ local positions before
applying the common shift and write $S=S_{\mm{59}}$.
Thus $H[11]$ and $S$ correspond to $s_{25}[1]$ and $N[-3]$
in the preceding stable category on the Monster side.
The cohomology of $H$ is in degrees $4,5,6$, without $S$.
For $-6\le n\le0$, $\sHom(S,H[11+n])=0$.
For $n=0$ this follows from the distinct simples. For $n<0$
the dual of this space is
$\sHom(s_{25},N[-5-n])$. In degrees $0,1$ use the first
two projectives $P_{25},P_{21}+P_{23}+P_{31}$, all missing
the support of $N$. In negative degrees use duality again
and the first four projective terms for $N$, namely
$r,r+t,J_{73}+t,P_{30}$, which omit $25$.

\enlargethispage{4pt}
To see why the derived maps vanish as well, the
map $T_{\mm{59}}\to T_{\mm{U}}$ of internal degree $1$ induces surjections
onto the maps from $T_{\mm{59}}$ to the five positions
$06,17,37,\mm{A3},\mm{B2}$ by postcomposition. Their ranks
are $4,5,1,2,2$. These five positions form the support of
$\mathrm{H}^6(H)$. All maps from $T_{\mm{59}}$ to these projectives
therefore belong to the square of the radical. Hence
$\Ext^1(S_i,S)=0$ for these $i$, since the multiplicity
of $S$ in the first radical layer of the projective at $i$
counts the irreducible maps from the projective at $59$.
Thus the term in degree $1$ of the minimal injective
resolution of $S$ misses these positions.
Any map $S\to H[11+n]$ through a perfect complex factors
through the finite complex obtained by deleting all terms of
this injective resolution above some degree $m$.
To see this, represent the first arrow by a
chain map from the resolution to a bounded complex of injectives
and take $m$ above its last term. The term in degree $0$
has no maps to $H[11+n]$ by absence of $S$, and the term
in degree $1$ can contribute only at $n=-6$, where the
surjections just checked exclude it. Higher terms have no maps
by the cohomological bound. Thus the map from $\Hom(S,H[11+n])$ to $\sHom(S,H[11+n])$ is
injective. For $n\le-7$ $\Hom(S,H[11+n])=0$ follows by truncation
and the absence of $S$ in degree $0$. In the reverse direction
vanishing in nonpositive degrees follows from the degrees of
$H[11]$. Thus it is possible to restrict away from $\mm{59}$ without choosing
lifts of maps in the stable category. Computing maps from the $1943$ terms
of the last local family to the corrected representative gives
just one line, at $37$ in degree $5$ and weight $-40$.

\paragraph{Steps $26$ to $29$.}
At step $26$ the $39$ original vertices are all those other
than $00,11,19,20,22,31$. Calculate on generators as above.
For each ordered triple of these vertices
compose each basis map in the first space of homomorphisms with
each basis map in the second, including identities. This gives the
multiplication table used to compute the chain maps at step $26$. Of the
$416\,254$ pairs, $146\,400$ give nonzero maps. All other
products vanish on the generators.

At step $26$ use $D_4$. Here is the local calculation of
its restriction. Begin at step $13$ with the complex of $8$ terms
representing its image. With the successive changes of family at
$14,15,16,17,18,19,21$ apply the relative shifts
$1,-1,-1,-2,3,1,-7$ to the successive representatives,
removing cohomology outside degree $0$ and splitting off
projectives before restriction. The numbers of terms are
$36,66,133,159,92,379,773$. At the last change the
positive degrees $10,\dots,1$ give successively
\[
 737,722,594,622,175,124,64,387,766,773.
\]
The last three approximations omit $\mm{A7},\mm{C6}$,
so use the complex of $64$ terms and shift by $[3]$
at $22$. The left approximation at $-1$ uses
$26+\mm{B6}$ and gives $200$ terms with evaluation a
module of length $332$ without projective summands.
After deleting $26$ and shifting by $[7]$, take the
left approximation at $-7$ into $24$. Denote the result
by $X$, of $110$ terms. The only cohomology is in
degree $-6$ with four lines at $15,\mm{B2},\mm{C0},24$.
The six remaining envelopes omit both $24$ and $59$,
and give complexes of $142,468,301,469,871,2134$ terms.
Thus $X$ suffices after both deletions.

Before deleting $37$ at $25$ the evaluation of $X[-6]$
on the family without its common shift consists of three
lines in degree $2$ at $\mm{C0},\mm{B6},\mm{B2}$. The
two covers use $\mm{C0}$ and $15+\mm{C0}$ and give
a module of length $23$ without projective summands.
Both omit $37$. Now take the left mutation at the sum of the projectives at
$\mm{B2},\mm{B6}$, with targets
$57+\mm{C0}+\mm{C4}$ and $\mm{C0}+\mm{C4}$ respectively.
Both cones have zero evaluation against $X[-6]$,
leaving $S_{\mm{C0}}[-2]$.

On the Monster side write $Y=P_4[-1]$ and use the
remaining family after $25$ without the common shift.
At $n=1$ replace $Y$ by the cone of $T\to Y[n]$
shifted by $[-n]$. At $n=-2,-1$ replace the current
$Y$ by the fibre of $Y[n]\to L$ shifted by $[-n]$,
using $L=r$ and $L=24+27+30+J_{119}+R+r$, respectively.
After cancellation this gives the representative of
$D_4$. Neither $t$ nor $25$ occurs in the three sums used here.
Thus modulo the thick subcategory generated by the remaining projectives $P_4[-1]$ suffices. Use
\[
 +(31,r),\quad +(31,r),\quad +(31,r),\quad -31,\quad +r,\quad -T .
\]
Evaluation on $P_4$ gives just the line at $R$ in degree
$0$. The extra shift $[1]$ of the family and the $[-1]$
on $P_4$ give $s'_R[-2]$, as required.

At step $27$ start with the restriction of the original
$P_7$ after $23$. At $24$ evaluation on the Monster family
before its shift gives a module $U$ with factors
$2s'_{25}+2s'_{26}+s'_8+s'_{22}$. Indeed $P_{25},P_{26}$
occur as stalks and the two occurrences of $P_{31}$
are in degree $0$ in the summands at $8,22$.
For the local representative let $C$ be the summand at
$\mm{C6}$ before the deletions at $20,21$, after the three
right mutations at $33$, and $P$ the summand at $26$
before the deletion at $22$, shifted by $[1]$. Take the
fibre $L$ of a map $C\to P$ of internal degree $-40$,
choosing a homotopy class inducing a nonzero map by
precomposition on the lines of maps to the
complex $G$ of $127$ terms for $s_3$. For the choice used here $L$ has
$151$ terms, and the full groups between $L$ and either
$G$ or the representative $W$ of $a_{96}$ with $168$ terms
vanish in every degree in both directions.

Here is why $L[6]$ can be used at both deletions. Before
deleting $\mm{C6}$ the representative of $s_3$ with $87$ terms
evaluates to a module with neither head nor socle at
$\mm{C6}$, by the stable equivalence and the bound $5<9$
excluding a projective summand. Thus restriction on maps
between it and the projective at $\mm{C6}$ is injective
in both directions. Replacing them by $G[2]$ and $L[6]$
uses only the remaining projectives. Hence the groups of maps between their evaluations
after deletion vanish in negative degrees. For $W$ use
vanishing in nonpositive degrees against the deleted simple
and the corresponding vanishing in negative degrees for $L[6]$.
Before deletion the full groups of maps compute the groups
after evaluation since $L$ belongs to the thick subcategory
generated by that family. For degree $0$ after deletion
check vanishing in the stable category on the Monster side
and lift both factors of any map through a perfect complex.
Indeed after $21$ the restriction of
$P_7$ has factors $s_3,2s_{25},s_{31},2s_{26}$. In the
original bases, start with the map of index $0$ from $P_{25}$ to $P_7$
and precompose with maps of index $0$ along
$25,3,25$ or $25,31,25$. The two products have coefficients
$1,-1$ in the first case and $1,1$ in the second, ending at
basis vector $1$ in each case. Thus neither of the single
factors at $3,31$ occurs in the head or socle. In particular
there are no maps to or from $s_3$, and $a_{96}$ is absent
even after deleting $3$. Thus the vanishings through degree $0$ hold
at $26$ and then at $24$. After step $23$ the restriction of $P_7$
therefore has image $\RHom(A,L)[10]$. After the change at $24$
the image of $U$ is $\RHom(A,L)[11]$.

Before deleting $S_{59}$, start with $L$ and take successive
fibres of maps to sums of $A_i[-n]$ for $n=-1,0,1$.
The respective sums, omitting the shifts, are
$\mm{C0}+\mm{C4},2\mm{A9}+\mm{B2},\mm{U}$.
There remain $185,80,79$ terms. Write $K$ for the last
complex and $J=\RHom(A,K)[2]$. This module has factors
\[
 2(06)+4(08)+3(17)+2(33)+3(42)+48+55+59+
 \mm{A3}+\mm{B2}+\mm{C8}+3\mm{U}.
\]
For $S=S_{59}$ the required vanishing is $\Ext^j(S,J)=0$ through degree
$9$. The first two envelopes use $48+\mm{U}$ and
$2(13)+42+3(48)+\mm{A9}+2\mm{C8}$, so omit $59$.
For $2\le j\le7$ use the four fibres ending at $S[3]$
in the calculation of $N$ above, restricted away from
$24$. Write $D$ for the
evaluation on $A$ of the initial complex of $54$ terms.
In the triangle for the fibre of $Z\to P_i[-n]$,
a new map from the fibre to $J[j+3]$ requires a map from
$P_i[-n]$ to $J[j+4]$, so $j=-n-4$. This requires $i=35,\mm{A9}$,
both absent from $J$. Thus $\Hom(S,J[j])$ is a quotient
of $\Hom(D,J[j-4])$. The first four projectives in a
resolution of $D$ use only $15,35,\mm{C0},37,\mm{B0}$,
again absent. In degrees $9,8$ use $\sHom(S,J[9])$
and $\sHom(J[9],S)^*$ respectively, by Tate duality in the
second case. Indeed $J[9]$ corresponds to $U$ in the stable
category, so both groups vanish since $U$ omits $t$.

At $25$ continue from $K$ in degrees $2,3,4$ with targets
$55,2(55)+\mm{A9},37+48+55$. The sizes are $85,116,137$.
Call the result $Y$. The evaluation with relative shift
$[5]$ has length $285$. At $37$ the two sets of internal
degrees for a splitting are $-39,-49$ and $59,69$, with
no opposite pair. On the source the multiplicity $2$
is below the diagonal $5$ at $25$. Thus after restriction
the source module has factors $2s'_{26}+s'_8+s'_{22}$
and is represented locally by evaluating $Y[5]$ on the
family without its common shift.

Before the deletions at $26$ evaluation of the restriction of $U$ on the unshifted
Monster family gives a module $U_1$ with these four
factors. The local evaluation of $Y$ has only degree
$5$ and omits $\mm{C0}$. The extra $[1]$ of the Monster
family gives $U_1[-1]$. This syzygy can be taken before restricting
since the projective cover of $U_1$ omits $R$.
Thus on the remaining local family $T$, with the usual
$[2]$ suppressed, $U_1$ after restriction corresponds
to $\RHom(T[2],Y[8])$.

Use the complex
\[
 P_7\longrightarrow P_{26}\longrightarrow P_9\longrightarrow P_{32}
\]
in degrees $0$ to $3$ with all maps of index $0$.
Evaluation on the remaining Monster family gives $U_1$
followed by three projectives. Only degree $3$ has
cohomology, a quotient of $P_{32}$ with layers $32/28$.
The right mutation at $32$ with source $9+28$ leaves
only the line at $28$ in that degree. Thus the new simple
represents $U_1[3]$. Let $Y_5=Y$ and take the fibre $Y_{n+1}$
of $Y_n\to L_n[-n]$ for the following sums in $T$.
\[
\begin{array}{c|l|r}
 n&L_n&\#Y_{n+1}\\\hline
5&13+48+2\mm{A9}+\mm{U}&264\\
6&06+13+17+48+\mm{B0}&527\\
7&06+35+48+\mm{A3}+4\mm{A9}+\mm{B0}+\mm{C8}&686\\
8&2(42)+\mm{A3}+3\mm{A9}+\mm{C4}+\mm{C8}&460\\
9&08&225
\end{array}
\]
The only line in $\RHom(T,Y_{10})$ is at $08$ in degree
$10$ and weight $-98$. In $\RHom(T[2],Y_{10}[11])$ it
is in degree $1$. Reducing the local shift by $1$ moves
it to degree $0$ and gives full shift $[3]$.

To determine the simple at step $28$, first work on the $19$
positions after step $26$. Take the cone of a map
$D_3\to D_{25}\oplus D_4$ whose two components are nonzero
in the stable category and shift the cone by $[1]$.
Each space of stable homomorphisms is one-dimensional. As proved below under
\emph{The two maps at step $28$} and
\emph{The earlier shifts in the calculation at step $28$},
after the change and restriction at $27$ the corresponding complex of $160$ terms
has a line in degree $-1$ at $06$ and one at each of
$06,33,\mm{A3},\mm{B6},\mm{C4}$ in degree $0$.
The left mutation at the sum of the projectives at $06,33,\mm{B6},\mm{C4}$
leaves only $06,\mm{A3}$ in degree $0$. Right mutation
at $\mm{A3}$ through $06+15+35+48+\mm{A9}+\mm{C4}$
leaves $06$ of weight $-50$, without a common shift.

At $29$ consider $D_1[2]$. Starting with the current lift
of the first projective, take two cones with targets
$31+r$ and $31$. Neither uses $23$. The sizes are $11,1$,
leaving $P_1$ in degree $0$. Take the right mutation
at the sum of $31,r,J_{73}$ through the respective
sums $J_{119}+T,2J_{119}+T,30+J_{119}+T$. Evaluation on
$P_1$ leaves the simple at $T$.

For $D_1$ start with the local representative of $210$
terms with the relative shift included. Make temporary
copies of $35,\mm{C8}$ denoted by $B,C$. Take four cones
of minimal left approximations of the representative
through the successive sets
\[
 \{15,\mm{A9}\},\quad\{15,B,\mm{A9}\},\quad
 \{15,B,\mm{A9}\},\quad\{C\}.
\]
At the first of these four steps also replace $B$ by its cone
through $15,\mm{A9}$. At the first three steps replace $C$ by
its cone through $\mm{A9}$. At each step form all cones using
the objects at the start of that step. The four sizes are
$250,256,213,251$. The final representative agrees with
the first shifted by $[4]$ modulo the remaining perfect
complexes, since all four targets belong to this thick
subcategory.

For the original $17$ summands take the right mutation
at the sum of $17,33,42,48,\mm{A3},\mm{B6},\mm{C4},\mm{U}$.
Then take four left mutations and one right mutation,
at each mutation changing all positions except those listed.
\[
\begin{array}{l}
 15,\mm{A9}\\
 15,35,\mm{A9}\\
 15,35,\mm{A9}\\
 15,35,48,\mm{B6},\mm{C4},\mm{C8}\\
 13,15,35,48,55,\mm{A9}
\end{array}
\]
The evaluation on the $251$ terms has just three lines
at $\mm{A9},\mm{B2},\mm{C8}$ before the last change
and only $\mm{A9}$ of weight $-56$ afterwards, all in
degree $0$. For $D_1[2]$ shift the representative by
$[-2]$ and the family by the same amount. This changes
the full shift on local projectives from $[3]$ to $[1]$.

\paragraph{Steps $30$ to $33$.}
For $30$ write $W=\Omega^{-1}D_7$ on the $18$
positions after $27$, and use the same letter for its
successive images. The injective envelope of $D_7$ is
given by $P_7\to P_8+P_9+P_{23}$ with components of
indices $2,1,1$ in the full algebra at $27$. On restriction
the map has rank $34$, the length of $D_7$, whose socle consists
of one line at each of $8,9,23$. Thus $W$ has no projective summand. On
deleting $23$ it has no factors at $31,r,J_{73},J_{119},T$.
The three right mutations at $29$ add only one line at
$J_{73}$ coming from $30$. The resulting module has
length $24$ and omits $T$.

After removing $T$ the fibre of $P_7\to P_{23}$ represents
$W[-1]$ on evaluation, since $8,9$ are still projective
and the four summands in the full family at $7,8,9,23$ have not changed.
Use the complex in degrees $-2,\ldots,1$
\[
 P_{32}\longrightarrow P_9+P_{24}
       \longrightarrow P_7\longrightarrow P_{23}
\]
with maps $(b_0,5b_0+b_2),(b_0,b_1),b_1$, where $b_i$
is the map of index $i$ in the corresponding basis. Both
products vanish and the quotient by the last two terms
is perfect on restriction. The three mutations
$+(8,21,24,32),+X,-22$ give just the line at $X$ in
degree $-1$. Thus $W[-1]$ goes to $s_X[1]$.

After step $28$ the image of $W$ on the local side is
$S[-7]$ with $S=15/\mm{A3}$, as proved below.
At $29$ the relative shift of projectives decreases by
$2$, so the required shift is $[-5]$. Before deleting $\mm{A9}$ the
evaluation on $S$ has cohomology only in degrees $0$
and $1$, with just the line at $33$ in degree $1$.
Use successive minimal right approximations at
$1,0,-1,-2,-3,-4$. The first covers that last line.
The next five are projective covers of modules. None
uses $\mm{A9}$ and the successive lengths of the cohomology modules are
$1017,1383,513,489,800,369$. Hence after deletion it is still possible to
evaluate on $S$ with shift $[-5]$. Right mutation
at $33,35,42,\mm{A3},\mm{B0},\mm{B2},\mm{C4},\mm{C8},\mm U$
simultaneously leaves only $15,33$, and right mutation at
$33$ leaves $15$, in degree $0$. Since $W[-2]$ represents
$s_X$, the relative shift on local projectives is $[-7]$.

At $31$ work first on $16$ positions. As shown below
under \emph{Cohomology calculations}, the maps of index
$2$ in $D_R\to P_{31}\to D_T$ give a projective cover of $D_T$
and an inclusion $D_R\to\Omega D_T$ with cone $s_{31}$.
Indeed the terms have lengths $12,22,9$ and the second map
is surjective. The inclusion spans $\sHom(D_R,\Omega D_T)$.
The corresponding morphism
in the stable category on the normaliser side has cone $K[1]$ by the calculation below under
\emph{The kernel at step $31$}. Here $K\subset P_{15}$
has factors at $15,33,\mm{B2},\mm{C4}$. In the new family
on the Monster side at $30$, $P_{31}$ occurs only in the
stalk complex $P_{31}$. Thus $s_{31}$ remains simple after
deletion of $X$.

The local mutations at $30$ give evaluations on $K$ of
lengths $12,9$ in degree $0$. The relative shift $[-7]$
on the projectives makes the shift on the last module
$[8]$. The eight successive injective envelopes have
$1,8,11,16,56,110,170,345$ summands. The first is at
$\mm{C8}$ and none uses $15$, although $15$ occurs in
the module. After deleting $15$ take the right mutation at
$33+35+42+\mm{A3}+\mm{B0}+\mm{U}$. Evaluation
of the six approximations on $K$ gives isomorphisms in
dimensions $1,1,1,2,1,1$. This leaves the line at
$\mm{C8}$ and gives the relative shift $[8]$ on the local projectives.

For $32$ take $D=D_{J_{32}}$. The following is the
representative used for its second syzygy. On $18$
positions take $B=D_{J_{91}}$ and use the two cones
\[
 C=\operatorname{Cone}(D_{25}\to\Omega^2B),\qquad
 \operatorname{Cone}(s_{23}\to C)\simeq\Omega^2D
\]
in the stable category. The space $\Hom(D_{25},\Omega^2B)$
has dimension $4$ and the subspace of maps factoring through
projectives has dimension $3$. Adjoin the injective envelope
$D_{25}\to P_8\oplus P_{23}$ to a map of rank $18$
representing the remaining line. The cokernel has length $40$.
Splitting off $P_8$ leaves a module of length $15$ with one
$s_{23}$ in the socle. Its quotient by that line is isomorphic
to $\Omega^2D$ by a map of rank $14$ between modules of
length $14$. The inclusion of $s_{23}$ is nonzero in the stable category.
Indeed, the first
two terms of a minimal projective resolution of $D$ are $P_{21}+P_{24}+x$
and $P_{21}+P_{24}$, as below. Thus
$[\Omega^2D:s_{23}]=[D:s_{23}]-[x:s_{23}]=1-0=1$.
The module of length $15$ has multiplicity $2$ at $s_{23}$, whereas
$P_{23}$ has multiplicity $4$. Hence the injective envelope of $s_{23}$ cannot
split off, as it would if the inclusion factored through a projective.
Neither choice of nonzero scalar affects the result.

Use the local projective at $\mm{A1}$ for $B$ at $19$.
The changes at $21,22,23,25,26$ with relative shifts
$-7,3,7,-6,0$ on the representatives give, after removal
of cohomology outside degree $0$ and projective summands,
$538,771,650,495,495$ terms. For the shift at $27$ the
first envelope omits $08$. Thus after deleting $08$ the
last representative gives $B[-1]$. Use the summand at
$37$ from step $25$ for $D_{25}[-1]$. For the two cones
shifted by $[-1]$ the local maps have internal degrees
$6,79$. In the first map reduce the target by two covers
to $388$ terms and take the cone from the $49$ terms
at $37$. Take a left approximation of the cone by the summand
at $06$ shifted by $[1]$. Its fibre has $644$ terms. For the second map reduce the source for
$s_{23}[-1]$ by the cover at $\mm{A3}$ to $123$ terms.
In both maps the source and target evaluate to modules in
degree $0$. In the indicated internal degree the space of
maps has dimension $16$ and the products through the
family span $15$ dimensions.
Precomposition from $\mm{C8}$ in degrees $1,11$ in the
first case and from $13$ in degree $-53$ in the second
gives ranks $6,0$ on the product spaces and $7,1$ on
the full spaces. In each case take a map which increases the rank
when adjoined to the products. Its evaluation cannot
factor through the remaining projectives. Indeed, both factors
would lift by the two adjunctions. The composite of the lifts
and the chosen map would agree after precomposition by maps
from the remaining summands. Taking the component of the
indicated internal degree would contradict the increase
in rank. Thus both maps are nonzero in the stable category.
The resulting representative of $\Omega^3D$ has $535$
terms.

Shift this representative by $[1]$ at $28$ and use the
left approximation in degree $-1$ through
$13+55+4\mm{A9}+3(48)+17+\mm U$. This gives $520$
terms and a module of length $1400$ with no projective
summand. It has $125$ factors at $06$. On the
source the two covers for $\Omega^2D$ use only $21,24,x$
and $21,24$ respectively. They omit $23$ and $T$ and
remain unchanged at $29$. Thus the two projective terms
survive both deletions. Before deleting $\mm{A9}$ shift
the $520$ terms by $[2]$ and use right approximations at
$2,1$ and left approximations at $-3,-2,-1$. From the
result of $2395$ terms split off
$12\mm{A9}+4(35+48+55+\mm{C8})$. The $679$ remaining
terms give a module of length $402$ without $\mm{A9}$.

At $30$ shift the $679$ terms by $[9]$, accounting for
the second syzygy and the change of family by $[-7]$.
The degrees $-10,-9$ have lengths $39,333$. Successive
left approximations at $-10,\ldots,-4$ give
$1309,1364,2148,1926,823,524,320$ terms. Only degree
$-3$ remains, with lines at $15,33,\mm{A3},\mm{C4}$
of weights $-131,-133,-103,-102$. These changes must
precede deletion of $15$. The first three covers of $D$
on the Monster side have sources
\[
 21+24+27+29+J_{73},\quad21+27+29+2J_{73},\quad
 21+27+30+J_{73}.
\]
They omit $X$, so the last three lines represent the image
of $\Omega^3D$ after deletion. Their order
$Q=\mm{C4}/33/\mm{A3}$ follows from the action computed
below under \emph{The changes of coordinates at $30$--$32$}.

At $31$ the shift on $Q$ changes from $[3]$ to $[-5]$.
Take right approximations at $0,-1,-2,-3,-4$. The first
uses $\mm{C4}$, the others give projective covers and all
omit $\mm{C8}$. The resulting lengths are
$139,406,437,1448,736$. On the Monster side represent $D$ by
$27\to J_{32}\to24$ in degrees $-1,0,1$ with maps of
indices $1,15$. The composite vanishes and the two outer
terms are projective on restriction. The mutations
$-(8,22,24),-x,-x,-x$ give $s'_{27}[1]$ both before
and after deleting $31$, which occurs only as a stalk.
They use the sources
$21+26+x,9+2(26)+29+32+x,21+29+J_{73}+x$
for the mutation at $8+22+24$ and $24,27+J_{73},27$ thereafter.
On the local side use
\[
 +(33,35,42,48,\mm{A3},\mm{B0},\mm{B2},\mm U),
 \qquad -(33,\mm{B0},\mm{C4}).
\]
The first mutation leaves the three lines of $Q$ in
degree $0$. The three right approximations from
$\mm{A3},\mm U,\mm{A3}$ leave only the line at $\mm{A3}$.
For $s'_{27}$ the required shift is therefore $-5-1=-6$.

\paragraph{The map from the seventh projective cover.}
For the local calculation with $W$, start with the
complex $Y$ of $137$ terms above and write $R$ for the family
before deleting $37$. In the notation of step $27$, the restriction
at $24$ of the projective cover at $7$ represents $U[-1]$.
Indeed, its lift has the original $P_7$ in degree $1$ and
$P_{25}+P_{26}$ in degree $0$.
The shift commutes here with restriction since $U$ has
no $t$ factor. Set
\[
 D=\operatorname{Cone}(R_{37}+R_{\mm U}\to Y[5])[-5]
\]
using degrees $-49,-28$. This leaves $128$ terms.
On the family $B$ at $26$ use the same $D$. At $27$ form
\[
 X=\operatorname{Cone}(D[4]\to B_{06}+B_{\mm U})[-5]
\]
with degrees $30,28$. This leaves $393$ terms. The targets
omit $08$, so $X$ and $D$ agree modulo the remaining
perfect complexes after this deletion.

Let $C$ denote the $18$ local projectives at $28$,
without the common shift, and $C_*$ those left after
deleting $06$. For the next two changes take sums $L_n$
from $C$ and for the last seven from $C_*$. Let $V_4=D$
and form
\[
 V_{n+1}=\operatorname{Cone}(V_n[n]\to L_n)[-n-1].
\]
Here are the sums and the numbers of terms after cancellation.
\[
\begin{array}{r|l|r}
 n&L_n&\#V_{n+1}\\\hline
4&42+\mm{A9}+\mm{C8}+\mm U&244\\
5&06+13+48+2\mm{A9}+\mm U&379\\
6&13+17+42+3(48)+57+\mm{B0}&639\\
7&3(48)+57+\mm{A3}+\mm{B0}&1208\\
8&15+48+2\mm{A3}+\mm{B2}+\mm{C4}&1956\\
9&2(15)+35+3(42)+3(48)+2(55)+57&\\
 &\qquad+3\mm{A9}+2\mm{B2}+3\mm{C4}+2\mm{C8}&1661\\
10&33+2(42)+2(48)+55+57+3\mm{A9}+\mm{B2}+\mm{C4}+\mm{C8}&1086\\
11&33&355\\
12&15&341
\end{array}
\]
For the four deletions at $25$ to $28$ the evaluations
of $D[4],D[4],X[5],V_6[6]$ are concentrated in degree
$0$ with lengths $329,362,830,1213$. The additional
shift from $5$ to $6$ accounts for $W=\Omega^{-1}D_7$.
At the deleted positions $37,\mm{C0},08,06$ the sets of
internal degrees are respectively
\[
 \{-29,-39\},\quad\varnothing,\quad
 \{-58,-68,-78\},\quad\{-20,-30\}.
\]
By graded symmetry, a retraction requires two degrees
differing by $20$. The only possibility is $08$ with
initial degree $-78$. There the minimal complex of $X[5]$
lacks $195$ terms of the required shifted projective,
counted with multiplicity. Thus none splits off.

Consequently $E_6$ represents the image of the restriction
of $W$, where
$E_n=\RHom(C_*,V_n[n])$ for $6\le n\le13$.
Evaluation gives seven triangles
\[
 E_n\longrightarrow P_n\longrightarrow E_{n+1}
               \longrightarrow E_n[1]\qquad (6\leq n\leq12),
\]
where $P_n$ is a sum of projectives in degree $0$. Evaluation
gives modules in degree $0$ for $E_6$ and $E_{13}$. The long
exact sequences show successively that each $E_n$ has zero positive
cohomology. A nonzero cohomology group in degree $j<0$ would
persist at the next step in degree $j-1$ and hence give negative
cohomology of $E_{13}$. Thus the triangles give short exact
sequences of modules. In particular the last gives a surjection
onto $E_{13}$ from the single projective at $15$, generated in
internal degree $-91$. The other line is at $\mm{A3}$ in degree
$-73$. Of the five basis elements from $\mm{A3}$ to $15$ one has degree
$18$ and four have degree $28$. Only the first has the required
degree $-73-(-91)=18$. It must act nontrivially by surjectivity,
so the module is $15/\mm{A3}$.
Finally $E_{13}[-7]$ represents $E_6$ modulo projectives.

For an explicit check on the cancellations in the cones separate the
cancelled sources from the cancelled targets and write $M$ for the
block of the differential between them. Its constant term
$M_0$ in the polynomial variables is invertible separately
for each original projective and shift. Every
product of $21$ factors of positive degree vanishes in the original
algebra, so
\[
 M^{-1}=\sum_{j=0}^{20}
 (-M_0^{-1}(M-M_0))^jM_0^{-1}.
\]
Extend this inverse by zero to $h$ of cohomological degree $-1$.
Then $h^2=0$ and $hdh=h$ by the definition of $M$.
Thus $dh$ and $hd$ are orthogonal idempotents and
$1-dh-hd$ projects to the reduced complex.
For these seven cones the numbers of cancelled pairs
are respectively $116,175,590,1195,1218,791,28$. Composing
the inclusion of the final projective with this projection gives
the same nonzero map on the line of degree $18$. More explicitly,
with one choice of bases the projected inclusion, a generator
of the space of maps of degree $18$ and their composite have $45,42,45$
nonzero entries. The ranks of the boundary spaces are
$62,167,1700$ respectively, and adjoining the specified vector
in each case increases the rank by $1$.

\paragraph{The restricted cover at step $33$.}

For step $33$ start at step $24$ with
the exact sequence
\[
 0\longrightarrow D_t\longrightarrow P_{31}
      \longrightarrow P_{30}\longrightarrow D_{J_1}\longrightarrow0 .
\]
The maps have indices $14,0,0$ in the full family at
$24$ and ranks $86,17,13$. The calculation appears below
under \emph{The exact sequence at step $33$}. Thus
$D_{J_1}$ represents $D_t[2]$ and corresponds to the restricted
cover at $59$ shifted by $[2]$. Continue to use the
restriction of the projective cover at $J_1$ over the current full algebra. Its
image on the local side through step $27$ is computed below under
\emph{Restriction of $J_1$ up to step $27$}.

At $28$ evaluate the five lines there on the changed
family. In the left approximation of $06$ only the
component to $\mm{A3}$ meets the support. Its degree
$-7$ map acts with coefficient $3$ from weight $44$
to weight $37$. Hence $06$ disappears. Evaluation after the two
mutations at step $28$ gives cohomology only in degree $0$.
Therefore compute the multiplicities by Euler
characteristics. The left mutation gives $1-1,1,1-1,1$
at $06,33,\mm{B6},\mm{C4}$, respectively. The right mutation
at $\mm{A3}$ gives $0+2+0+0+0+1-1=2$, using the source
$06+15+35+48+\mm{A9}+\mm{C4}$. Thus the module $M$ has factors
$2(15)+33+2\mm{A3}+\mm{C4}$. At $29$ before deleting
$\mm{A9}$ its evaluation has lengths $28,2$ in degrees
$0$ and $1$. The relative shift on $M$ is $[2]$.
The left approximations in degrees $0$ and $1$ both use
$15$, in degrees $-6,4$ internally.
They omit $\mm{A9}$. Before the relative shift, the
successive fibres have cohomology of length $7$ in degree
$1$ and of length $26$ in degree $2$, respectively, and no
other cohomology.

At $30$ evaluation on $M$ gives length $5$ in degree
$0$. The shift on $M$ is now $[2+7]=[9]$. Use the
successive injective envelopes
\[
\begin{array}{c|rrrrrrrrr}
 n&0&1&2&3&4&5&6&7&8\\\hline
 \text{summands}&1&1&7&10&8&32&84&152&293\\
 \text{copies at }15&1&0&0&0&0&0&0&0&0\\
 \text{new length}&19&198&421&462&990&2953&5926&11151&22703
\end{array}
\]
The first map into $15$ has degree $-6$ and must be made
before restriction. Restrict the resulting module of
length $19$ by removing the two factors at $15$ and
call the result $V$. The remaining eight envelopes
use the remaining projectives. After deletion the image
of $D_{J_1}$ is therefore $V[8]$.

The local shift at $31$ cancels this $[8]$. Evaluation
of $V$ has degree $0$ only, with factors
$33+42+\mm{A3}+\mm{B2}+2\mm{C8}$. At $\mm{C8}$ the
diagonal entry is $31$, so no such projective splits
off. On the Monster side the current restriction at
$30$ has factors $2s_{31}+s_r$ and restricts to $s_r$
on removing $31$. At $32$ the projective at $r$ occurs
only in the stalk complex at $r$, so $s_r$ is still simple after
deleting $27$.

Evaluation of $V$ at $32$ has cohomology only in degree
$1$ with factors $42+\mm{A3}+\mm{B2}+\mm{C4}$.
The shift on evaluation increases by $6$. The five
envelopes in degrees $1,\ldots,5$ have $1,4,12,26,44$
summands respectively, none at $\mm{A3}$. After deletion
use the module on the three remaining lines with shift
$[6-1]=[5]$. Of the basis maps between projectives, apart
from the identities, only the following act nontrivially by
precomposition.
\[
 42\xrightarrow{5}\mm{B2},\qquad
 42\xrightarrow{2}\mm{C4},\qquad
 \mm{C4}\xrightarrow{10}\mm{B2}.
\]
All three coefficients are $1$. The numbers above the arrows denote basis
indices. The right approximations for the mutation at
$\mm{B2}+\mm{C4}$ have sources $13+42+55+57+\mm{U}$
and $33+42$, respectively. Their components from $42$ have indices
$5,2$, so both induce isomorphisms on evaluation.
Thus only the line at $42$ remains. On raising the common shift
by $5$, the simple at $42$ corresponds to the simple at $r$.

\paragraph{The two families from step $24$ onwards.}
Here are the mutations used in the calculations through step
$39$, omitting common shifts. Use the convention of
Appendix~\ref{app:mfirst}. A bar over a set indicates mutation
of its complement among the positions then present. Write
$\mm{J73},\mm{J119}$ for $J_{73},J_{119}$. At a step with no
entry the family in question is unchanged apart from the shift
and deletion. On the Monster side the mutations are
\begingroup\small\medmuskip=1mu\thinmuskip=1mu\thickmuskip=2mu
\[
\begin{array}{c|l}
24&-\mm{r}\;-\mm{(r\,t)}\;-\mm{(r\,t)}\;-\mm{(r\,t)}\;+\mm{8}\;-\mm{22}\;+\mm{31}\;-\mm{r}\\
26&+\mm{(31\,r)}\;+\mm{(31\,r)}\;+\mm{(31\,r)}\;-\mm{31}\;+\mm{r}\;-\mm{T}\\
27&-\mm{32}\\
29&-\mm{(31\,r\,J73)}\\
30&+\mm{(8\,21\,24\,32)}\;+\mm{X}\;-\mm{22}\\
32&-\mm{(8\,22\,24)}\;-\mm{x}\;-\mm{x}\;-\mm{x}\\
34&+\mm{(8\,22\,24\,29)}\;-\overline{\mm{(29\,30\,J73\,J119\,x)}}\\
&+\overline{\mm{(9\,26\,29\,32\,J119)}}\;+\overline{\mm{(9)}}\;-\overline{\mm{(29\,32\,J73)}}\;-\overline{\mm{(29\,30)}}\\
&-\overline{\mm{(29\,32)}}\;+\overline{\mm{(29\,30\,32\,J73)}}\;-\overline{\mm{(29\,J73)}}\;+\overline{\mm{(29\,32)}}\;-\overline{\mm{(30\,32)}}\\
&-\overline{\mm{(9\,32)}}\;+\overline{\mm{(9\,24\,30)}}\;-\overline{\mm{(29)}}\;+\overline{\mm{(29\,J73)}}\;-\overline{\mm{(24\,29\,30\,J73)}}\\
&-\overline{\mm{(8\,9\,29\,30\,J73)}}\;-\overline{\mm{(8\,32)}}\;+\mm{21}\;-\mm{24}\;+\mm{22}\;+\mm{26}\;-\mm{x}\\
&-\mm{9}\;+\mm{22}\;+\mm{24}\;+\mm{J119}\;+\mm{J119}\;+\mm{22}\;+\mm{24}\;+\mm{22}\;-\mm{21}\\
&-\mm{J73}\\
35&+\mm{(21\,24\,26\,32\,J73)}\;-\mm{(26\,30\,J73\,x)}\;-\overline{\mm{(9\,22\,32)}}\\
&+\overline{\mm{(9\,24\,29\,J119)}}\;-\mm{22}\;-\mm{21}\;+\mm{22}\;+\mm{22}\;-\mm{J73}\;+\mm{21}\\
&+\mm{24}\;+\mm{9}\;+\mm{29}\\
37&-\mm{26}\;+\mm{29}\;+\mm{22}\;+\mm{9}\;+\mm{29}
\end{array}
\]
\endgroup
On the normaliser side, in addition to the nine mutations at
step $25$ given above, use
\begingroup\small\medmuskip=1mu\thinmuskip=1mu\thickmuskip=2mu
\[
\begin{array}{c|l}
26&+\mm{(B2\,B6)}\\
28&+\mm{(06\,33\,B6\,C4)}\;-\mm{A3}\\
29&-\mm{(17\,33\,42\,48\,A3\,B6\,C4\,U)}\;+\overline{\mm{(15\,A9)}}\;+\overline{\mm{(15\,35\,A9)}}\\
&+\overline{\mm{(15\,35\,A9)}}\;+\overline{\mm{(15\,35\,48\,B6\,C4\,C8)}}\\
&-\overline{\mm{(13\,15\,35\,48\,55\,A9)}}\\
30&-\mm{(33\,35\,42\,A3\,B0\,B2\,C4\,C8\,U)}\;-\mm{33}\\
31&-\mm{(33\,35\,42\,A3\,B0\,U)}\\
32&+\mm{(33\,35\,42\,48\,A3\,B0\,B2\,U)}\;-\mm{(33\,B0\,C4)}\\
33&-\mm{(B2\,C4)}\\
34&-\overline{\mm{(57)}}\;+\mm{B2}\;-\mm{U}\;-\mm{33}\;-\mm{17}\;-\mm{57}\;-\mm{B0}\;+\mm{35}\;+\mm{B2}\;+\mm{13}\\
35&-\overline{\mm{(17\,33\,35\,48\,57)}}\;+\overline{\mm{(13\,33\,48\,B6\,C4\,U)}}\\
&+\overline{\mm{(13\,33\,48\,B6\,C4\,U)}}\;-\mm{B2}\;+\mm{17}\;-\mm{B0}\\
38&-\mm{(17\,48\,57\,B0\,B2)}\;+\mm{(17\,57\,B0\,B2)}\;+\mm{(17\,35\,57\,B0\,B2)}\\
&+\mm{(B0\,B2)}\;+\mm{(35\,B2)}\;+\mm{(B2\,C4)}\;+\mm{C4}\;+\mm{(17\,33\,B0)}
\end{array}
\]
\endgroup
For each approximation take bases of the spaces of maps to
the unchanged summands modulo postcomposition with radical
maps between these summands, or dually for a right approximation.
Lift the bases to cochain maps and cancel isomorphisms after
forming the cone or fibre. For example, the successive approximations at step $30$
on the Monster side are
\[
\begin{array}{ll}
 8\to22+26+J_{73}+x,&21\to22+27+J_{73},\\
 24\to22+29+J_{73}+x,&32\to9+X,\\
 \multicolumn{2}{l}{X\to22+29+32+x,}\\
 \multicolumn{2}{l}{9+26+X\to22.}
\end{array}
\]
The first four arrows are the components of a single left approximation.

\paragraph{Step $34$.}
Start with the pair of projectives at $20$ and at the
position of $s_F$ in Appendix~\ref{app:mfirst}. After
restriction at step $13$ follow the two modules through the
successive changes of projectives and deletions. More explicitly,
at each change evaluate on the shifted projectives. Reduce
to a module by the triangles obtained from approximations described below
under \emph{The action on morphisms}. Remove projective summands
before restricting, except for those known to remain projective.
To detect a summand at a vertex consider the action of the socle of
the projective there. A nonzero action gives a map from the
projective, injective on its essential socle and hence split
injective. These operations give the images in the stable category under the
same functor at each step.

On the Monster side there is no change of projectives
through step $23$. After step $19$ the factors of the
restriction are $2s_7+s_{12}+s_{26}$, by the Cartan column.
Deleting $12,7$ leaves $s_{26}$. At steps $24$ and $26$ the
old projective at $26$ occurs only once in the new family,
at $26$ in degree $0$ before the relative shift $[1]$.
Thus each time the old simple goes to the new one shifted by
$[-1]$. To follow the new simple apply $[1]$ to the image
before restricting. At the other steps through $29$ the simple
is unchanged. The argument does not require a choice of image at $26$.

Here are intermediate dimensions for the calculation on the
normaliser side. The description specifies where the calculation requires
a representative of the image in the stable category. Write $T$ for
the family at the step in question before its deletion and
without the common shift. Evaluate a perfect complex
over the original algebra by $\RHom(T,-)$. The shifts
of these evaluations for the current $s_{26}$ are
\[
 \begin{array}{c|rrrrrr}
 \text{step}&24&25&26&27&28&29\\ \hline
 \text{shift}&5&-1&0&1&1&3
 \end{array}
\]
Here the initial $4$ before step $24$ uses the common shift
$[-2]$ at step $23$ and the convention of suppressing $[2]$.
For example the next two changes add $1$ and subtract $6$.
The triangles used to remove cohomology each have a perfect term. Hence at each
stage they preserve the specified object in the singularity
category, with the indicated shifts. Remove split copies
at the omitted position before restricting, as above.

At step $29$ make the corrections to the unshifted evaluation
by fibres at degrees $-4$ through $2$ and cones at degrees
$6,5,4$. Finally remove split projective summands at
$\mm{A9}$ by a cone in degree $3$. The numbers of projective
summands used in these operations are respectively
\[
             1,8,26,53,86,111,107,\qquad 1,16,44,24 .
\]
Before and after the last cone the unshifted evaluation has
cohomology only in degree $3$. The initial length is $6171$,
with multiplicities $23,58,40,9$ at $\mm{A9}$ in internal
degrees $-57,-47,-37,-27$. The projective at $\mm{A9}$ has
length $14$. Removing the $24$ copies leaves length
$6171-24\cdot14=5835$, with
multiplicities $8,19,7$ at $\mm{A9}$ in internal degrees
$-57,-47,-37$. The endomorphism algebra of $T_{\mm{A9}}$
has dimensions $1,2,1$ in degrees $0,10,20$ and is zero
in all other degrees. Indeed, for each internal degree take
the alternating sum of the dimensions of the cochain spaces,
since the summand has no maps to nonzero cohomological shifts of itself. Thus the radical
consists of the components of positive degree and annihilates every map of degree $20$.
To count the split summands use a nonzero map of degree $20$.
On one occurrence of the original projective at $59$ take
a nonzero map from its head to its socle, composed with the
projection and inclusion. Take zero on the other summands.
This gives a cochain map by minimality. The symmetrising form
on the original algebra takes a nonzero value on the alternating
sum of the traces on the projective terms modulo commutators.
For a null homotopic map this value is zero.
Applying $\Hom$ from the cone of this endomorphism to the representative
before the last correction gives dimensions $106,106$ in degrees
$3,4$. These are the dimensions of the kernel and cokernel of
precomposition on a space of dimension $23+58+40+9=130$.
Thus the rank is $130-106=24$, with contributions $15,9$
from degrees $-57,-47$. This rank counts the split copies,
since a nonzero socle action splits off a copy and has rank $1$
on each copy.
After the correction the same calculation gives dimensions
$34,34$ on a space of dimension $8+19+7=34$. Thus no further
copy splits off. Deletion leaves length $5835-34=5801$.

Write $W$ for the image on the Monster side at step $30$.
The maps $22\to26\to8$ between the new projectives induce
isomorphisms on the lines obtained by evaluation against the old
simple. Indeed use projection from the fibre and inclusion
into the cone on their common term $26$. Thus $W$ has layers
$8/26/22$ from the head. For the local calculation after
step $29$ one may further take cones of maps into degree $3$
from the remaining projectives
\[
  2P_{15},\ 13P_{55},\ 2P_{48},\ 14P_{35},\
       P_{57},\ 6P_{\mm{C8}},\ 2P_U
\]
in order. This leaves cohomology of length $1667$ in degree $3$
alone. For $h=3,2,1,0,-1$ successively, shift the current
complex by $[h]$, take the cone of a map from the indicated
sum of projectives and shift the cone by $[-h]$. The sums,
with subscripts giving internal degrees of generators, are
\[
\begin{gathered}
 3(13_7)+2(48_{-8})+4(35_{-41})+55_9+
 17_{11}+3\mm{B0}_{-36}+3(42_{-4}),\\
 48_2+35_{-31}+\mm{B0}_{-26}+U_{-8}+42_6,\qquad
 57_1+U_2,\qquad 48_{12}+13_{27},\qquad 48_{22}.
\end{gathered}
\]
The unshifted evaluations after these operations, still on
the family after step $29$, have cohomology of lengths
$746,215,137,40,54$ in degrees $2,1,0,-1,-2$ respectively
and zero in the other degrees. For the last representative the evaluation on $T$ at
step $30$ has length $39$ in degree $-2$ alone, with no
factor at $15$. The local projective shift changes by $[-7]$.
Thus the shift for $W$ is $[3+7]$ and the shift for
$\Omega^{12}W$ is $[-2]$, giving this module in degree $0$.

Let $f$ omit $X$ and $e$ omit $31$. The source module after
step $31$ is represented by
\[
    (\Omega^{-8}((\Omega^{12}W)f))e
\]
using representatives without projective summands before restriction.
One may replace the module before applying $e$ by
$\Omega^{-3}((\Omega^7W)f)$. Indeed by lifting bases of
the heads the lengths of $\Omega^i W$ for $7\le i\le11$
are $378,239,474,1073,1367$, with no $X$ in their heads.
The five cover sequences therefore restrict to projective
presentations, giving the equality stably. Starting with
$(\Omega^7W)f$ the lengths through the three cosyzygies are
$331,233,166,381$. Restriction by $e$ leaves length $370$.
On the normaliser side the shift $[8]$ of the projectives
at step $31$ is cancelled by the eight cosyzygies. The
evaluation with shift $[-2]$ now has length $91$ in degree
$0$ and multiplicity $5<31$ at $\mm{C8}$. No projective
at that position can split off. Deletion leaves length $86$.

Let $V$ represent the fourth syzygy of the image of the
module of length $370$ after the changes at step $32$ and let
$g$ omit $27$. The lengths of $V,\Omega V,\Omega^2 V$ are
$230,722,1688$. The first two heads omit $27$, so
$(\Omega^2 V)g\simeq\Omega^2(Vg)$ stably. On the normaliser
side the unshifted evaluation has length $33$ in degree $0$
with multiplicity $7<80$ at $\mm{A3}$. The shift $[-6]$
of the projectives adds $[6]$ to this evaluation. Thus after
deletion the local module of length $26$ corresponds to
$\Omega^2(Vg)$.
At step $33$ the change $[5]$ of projective shift on the
normaliser side subtracts $5$ from the exponent on the module.
Taking five cosyzygies on both sides pairs $\Omega^{-3}(Vg)$
with the unshifted local module. The lengths on the Monster
side starting at $Vg$ are $224,297,178,198$. The last has
neither head nor socle at $r$. On the other side the
multiplicity $3<27$ excludes a split projective at $42$.
After restriction the lengths are $187,25$.

Denote the module of length $187$ by $Z$. To evaluate it at
step $34$ use the representative of $Z[-5]$ obtained from
$\Omega Z$ of length $165$ in degree $4$ by adding projectives.
More explicitly evaluate $\Omega Z[-4]$ on the unshifted family
and use the triangles obtained from approximations to reduce to a module.
For the representative in the calculation all terms apart
from $\Omega Z$ are projective, and the spaces of maps from
the unshifted family give one line in degree $0$ at $8$
and zero elsewhere. Thus the projective shift $[5]$ takes
$Z$ to $s_8$ stably. The calculation for $55$ follows below.

\paragraph{The last two restrictions at step $34$.}
The local calculation starts with the module of length $86$.
It uses the action of maps between five graded projectives
which persist through both changes. Keep the internal degrees
and write $P_{a,j}$ for the projective at $a$ with generator in
internal degree $j$. In the local algebra after step $31$ take
\[
 P=P_{55,39}\oplus P_{17,51}\oplus P_{57,21},\qquad
 U=P_{13,57},\quad V=P_{57,31}.
\]
Take maps from the three summands of $P$ to the module
of length $86$ by taking vectors at the indicated degrees and
vertices. Its values at $U,V$ are lines. The spaces from
$U,V$ to each summand of $P$ are also lines. Choose the
three vectors so that the linear forms given by composition
have coefficients $(0,1,1)$ and $(1,0,1)$, respectively, up to rescaling.
These conditions
determine the three lines. Indeed the spaces of choices
before imposing them have dimensions $2,2,1$. On each of
the first two spaces the two composites give independent
linear forms. On the last both are nonzero.
To check generation, factor $P$ by the sum of the images of
the maps from $U,V$ in the kernels of the respective linear forms and
of all maps from $P_{55,49}$ and $P_{\mathtt{B6},30}$. The target
vanishes at the latter two positions, so the map factors
through this quotient.
The resulting module of length $86$ has socle on
$(48,42)$ and $(\mathtt U,22)$ only, by taking the common kernels
of the radical maps. At each of these graded positions both
the quotient and the target have dimension $1$. Evaluation on
either projective gives zero first cohomology for the fibre of
the map from $P$, so the induced map is onto at both positions.
It is therefore injective on the socle.
It is an isomorphism by equal lengths.
The summands of $P$, and $U,V$, remain fixed in the next two changes, suppressing
the common shifts. Hence these evaluations and composites are unchanged.
Indeed, maps between the fixed projectives still act by precomposition.
On restriction evaluate at the same remaining idempotents.
This argument uses the actual modules
with the remaining projective summands still present.
No map between independently chosen representatives in the stable category is
being specified.

In each of the next two corners form the natural map at a
graded projective $L$,
\[
 \operatorname{Hom}(L,P)\ \longrightarrow\
 \operatorname{Hom}(U,L)^*\oplus\operatorname{Hom}(V,L)^*,
 \qquad b\longmapsto \bigl(c\mapsto\lambda_U(bc),
                              c\mapsto\lambda_V(bc)\bigr).
\]
Here Hom has degree $0$ and the star denotes vector space
duality. The two linear forms are denoted by $\lambda_U,\lambda_V$. A change of
basis in one of the six lines can be absorbed by rescaling
the two target lines and the $17,55$ generators independently
relative to the generator at $57$. This map
factors through evaluation of the module at $L$, since its
entries first apply $P\to M$ and then precompose with $c$,
where $M$ denotes the module at this stage. This factorisation
is natural in $L$. Sum the ranks over all internal shifts. Order the
positions after the first deletion as
\[
 13,17,33,35,42,48,55,57,\mathtt{B0},\mathtt{B2},
 \mathtt{B6},\mathtt{C4},\mathtt U
\]
and omit $42$ after the second. The two vectors of ranks are
\[
 (1,2,2,2,3,1,2,2,1,2,0,5,3),\qquad
 (1,2,2,2,1,2,2,1,9,0,0,3).
\]
For each position form the $3$ by $2$ blocks of products and
apply the two linear forms $\lambda_U,\lambda_V$.
First evaluate the module of length $86$ on the family
for step $32$. The remaining dimension $26$ agrees with the
first rank sum. Thus the first map in the factorisation is
surjective and the second injective at each graded projective.
By naturality the image is isomorphic as a module
to the required restriction. Evaluating this image at step
$33$ and deleting $42$ leaves length $25$, again the rank sum.
Thus the second image is the required module. Its value at $57$ in degree
$21$ is a line. Take the fibre of a nonzero map from $P_{57,21}$
to this module. All such fibres are isomorphic. Modulo perfect
complexes the fibre represents the module shifted by $[-1]$.
Under the ten successive mutations at step $34$ its evaluations
have lengths $14,10,8,7,6,5,4,3,2,1$ in degree $0$ alone.
The final line is at $55$, so shifting the local projectives by
$[1]$ gives $s_{55}$, as required.

\paragraph{Steps $35$ to $39$.}
At step $35$ use the restrictions $D_8,D_{55}$ of the
projectives of the pair just obtained. On the Monster side
evaluate the restriction of the complex
in degrees $-1,0,1$ given by
\[
 P_8\oplus P_{32}\xrightarrow{\left(\begin{smallmatrix}
 -b_1&0\\5b_2&5b_1\end{smallmatrix}\right)}
 P_{29}\oplus P_{24}
 \xrightarrow{(0,\,-b_1)} P_{29}.
\]
Here rows index targets and $b_i$ is map $i$ in the
corresponding basis, starting at $0$. Only $D_8$ in
degree $-1$ need not be projective, so this represents
$D_8[1]$. On the normaliser side apply the first three
approximations also to $D_{55}$, taking in order the fibre
of a map from $17$, then cones of maps to $13$ and to $U$.
The internal degrees of the maps before translating are
$12,-18,27$. The resulting objects represent successively
$D_{55}[-1],D_{55},D_{55}[1]$ modulo perfect complexes.
Their evaluations and those under the last three mutations
have lengths $16,14,4,3,2,1$, in degree $0$. The final
lines on the two sides are at $21,U$. The shifts $[-1]$ of
both families of projectives thus give the stated pair.

The calculation of $D_1[2]$ before deleting $T$ at step $29$ does
not by itself give the image of $D_1$ at step $36$. Just
after step $29$ there is an exact sequence
\[
  0\longrightarrow D_1\longrightarrow P_{31}
     \longrightarrow D_T\longrightarrow0
\]
on the sixteen positions. As $D_T$ corresponds to
$D_{\mm{A9}}$, the local image of $D_1$ there
is therefore isomorphic to $D_{\mm{A9}}[-1]$.

Here are details of its subsequent evaluation. At step
$30$ the local projective shift changes by $[-7]$,
so the shift on the evaluation is $[6]$. The unshifted
evaluation of the summand at $\mm{A9}$ has lengths
$6,8$ in degrees $-1,0$. Taking the cone of a nonzero map from $55$
in cohomological degree $0$ with generator of internal degree $66$ leaves length $63$ in degree $-1$, with
no factor at $15$. Thus the module is to be used with
shift $[7]$. The seven envelopes omit $15$ by the calculation
with $D_1$ below, so this description survives restriction.
At step $31$ the shift becomes $7-8=-1$.
In the unshifted evaluation the length is $164$.
Use the cover from $\mm{C8}$ with generator of internal degree $19$.
The projective at $\mm{C8}$ is unchanged by the mutation. The kernel of the cover has length $300$, with multiplicity $20$
at $\mm{C8}$ and no projective summand. Hence
deletion leaves length $280$.

At step $32$ evaluation before the shift gives lengths
$138,11$ in degrees $0,1$. Use left approximations from
degree $0$ through degree $5$, with $4,2,4,12,28,54$
summands respectively. They omit $\mm{A3}$. The first
leaves length $65$ in degree $1$ and the others give
cosyzygies. The last has no projective summand, so after
restriction it is equivalent to use the first result with
shift $[5]$. It loses $14$ factors at $\mm{A3}$.
At step $33$ the shift cancels. The length is $51$
in degree $0$, including $7<27$ at $42$, leaving
length $44$.

At the next two steps the following table gives
cohomology before the indicated shift, writing $(n,l)$ for
length $l$ in degree $n$. For $R_n$ take the
cone from a cover in degree $n$ and for $L_n$ the fibre
of the map to an envelope there.
\[
\begin{array}{c|l|l}
  &\text{positions}&\text{cohomology}\\ \hline
34&&(-1,18),(0,5),(1,1)\\
 R_1&13&(-1,18),(0,43)\\
 R_0&13,48,55,57&(-1,82)\\ \hline
35&&(-1,3),(0,30),(1,3),(2,14)\\
 R_2&57&(-1,3),(0,30),(1,37)\\
 L_{-1}&13&(0,63),(1,37)\\
 L_0&13,48,\mm{C4},U&(1,88)
\end{array}
\]
In the first result a generator at $55$ of internal degree
$56$ generates a projective of length $14$. In the second
a generator at $U$ of degree $19$ generates a projective
of length $23$. In each case the map from the projective
has full rank on each component, so the copy splits.
The remaining degrees at $55$ are $66,66,66$ and those
at $U$ are $19,29,29$. In both cases the socle of the
projective, of degree $20$ relative to its generator, acts
by zero, excluding a second copy. After the respective
deletions the lengths are $65,62$. Split off the projective
of length $30$ generated at $\mm{B0}$ in degree $1$ in the
first case and that of length $29$ generated at $\mm{C4}$
in degree $25$ in the second. Thus the module before step $35$
has length $35$, and its image has length $33$ and is
generated at $13$ in degree $54$. The projective at $13$
has length $34$, so the kernel is its simple socle.
Hence the module is isomorphic to $s_{13}[1]$ in the stable category.
On the Monster side the restriction $D_1$ at step $34$ is $s_{21}$. The sole occurrence of
$P_{21}$ in the unshifted family of step $35$ is in degree $0$
at $J_{73}$. The relative shift $[-1]$ gives $s_{J_{73}}[1]$.
Its envelope survives deletion of $21$. The two common
module shifts therefore cancel.

At step $37$ both restrictions split. On the Monster side
restrict $P_{J_{73}}$. The factors of the two summands are
$s_9+s_{29}$ and $s_9+s_{22}+s_{24}+2s_{29}$. After the five
mutations the summands give $s_{22},s_{24}$ in this order.
On the normaliser side $D_{13}=N\oplus s_{\mm{B6}}$,
where in the order
$17,33,35,48,57,\mm{B0},\mm{B2},\mm{B6},\mm{C4}$ the
multiplicities of $N$ are $(4,3,0,3,3,8,4,0,2)$.
By \eqref{eq:stablecartan}, the stable equivalence preserves
modulo $1$ the quadratic forms defined by the inverse Cartan
matrices. On the two summands in the given order the residues are
$258/490,397/490$ on either side. In particular, both summands
are nonzero in the stable category. By Krull--Schmidt the two
summands on the normaliser side are indecomposable in that category.
The residues therefore pair $24$ with $\mm{B6}$ and $22$ with $N$.

Since $N$ has zero component at $\mm{B6}$, it restricts to
a representative of the image of $s_{22}$. For step $38$
use $N\to P_{48}$ in degrees $0,1$, induced by the first
basis map $13\to48$ of internal degree $15$, placing the generator of $P_{48}$ in internal degree $-15$. This complex
is isomorphic to $N$ in the stable category. After the eight mutations evaluation
gives just $s'_{48}$ in degree $0$.

To obtain step $39$, just after deleting $24,\mm{B6}$ use
\[
 0\to D_{24}\xrightarrow{b_1}P_{29}
        \xrightarrow{b_0}P_x\to s_x\to0,\qquad
 D_{\mm{B6}}=s_{\mm{B2}} .
\]
The consecutive maps on the left have zero composite
and ranks $23,5$ by multiplication. These are the
length of $D_{24}$ and the length of the radical of $P_x$,
and their sum is the length of $P_{29}$. Thus the sequence
is exact and $D_{24}=\Omega^2s_x$. In the family at step
$38$ the old projective at $\mm{B2}$ occurs only at that
position, once in degree $-4$. Its simple therefore becomes
$s'_{\mm{B2}}[-4]$. Consequently before removing $22,48$
the pair is $s_x,\Omega^2s'_{\mm{B2}}$.
The second cover needed for this syzygy omits $48$ since
\[
 \Ext^1(s'_{\mm{B2}},s'_{48})
   \simeq\sHom(\Omega^{-1}s_x,s_{22})=0.
\]
Here $\Omega^{-1}s_x=P_x/s_x$ has simple head $s_x$. Thus both
covers remain projective under restriction. The local projective
shift $[-2]$ cancels the two syzygies.

\paragraph{The original projectives at steps $26$ to $30$.}
For the Monster start with the family on $22$ positions after the
eight changes at step $24$, before deletion. Complete it by the
other $23$ complexes of the full lift. Each added complex has
just one term outside the original corner, namely the omitted
projective in degree $1$. Thus the complexes together generate,
since the original stalks follow by truncation. For the complete
family the spaces of maps in nonzero degrees vanish by the
cochain calculation. For each subsequent change write the maps
as matrices in the basic algebra and compute the square of the
differential of each cone before cancellation. At a
unit entry $a$ the remaining block $D$ becomes $D-ca^{-1}b$
for the incoming and outgoing blocks $b,c$. This calculation
inverts $a$ in the full endomorphism algebra of its projective.
There are $101$ triangles and $323$ cancellations, counting
the corrections to the lifts and the $21$ triangles with zero approximating object. At steps $26$, $27$ and $29$
one can compare the resulting full families by comparing all
terms and differential entries after the cancellations.
Every simultaneous change uses only unchanged positions on
the approximating side. Thus the triangles preserve generation,
and the vanishing of maps in nonzero degrees gives the
approximations. For example, for a cone $C$ on a map
$P\to L$ the obstruction to factoring a map $P\to Q$ to
an unchanged summand lies in $\Hom(C,Q[1])=0$. For a
fibre use the dual argument. For the correction at $4$
start with $P_4[-1]$. Take the cone of the map from $T$ in degree $1$
and fibres to $r$ and $24+27+30+J_{119}+R+r$ in degrees
$-2,-1$ respectively. These sums omit $t,25$. The two
initial cones at step $29$ use no $23$ and reduce the
calculation with the first projective to $P_1$.

For the normaliser continue the polynomial calculation
in the original algebra. The following table gives the results
before applying the common shifts. The calculation at $26\mathrm{a}$
precedes deletion of $37$ and mutation at $\mm{B2},\mm{B6}$. Each triple
gives the position, cohomological degree and internal degree of
one line. The two middle columns give the dimension of the space
of cochains and the sum of the ranks of the differentials.
\[
\begin{array}{c|r|r|l}
 \text{step}&\text{dimension}&\text{sum of ranks}&\text{lines}\\\midrule
25&579083&289541&(37,5,-40)\\
26\mathrm{a}&330109&165053&
   (\mm{B2},-4,-2),(\mm{B6},-4,12),(\mm{C0},-4,26)\\
26&365619&182809&(\mm{C0},-4,26)\\
27&827407&413703&(08,10,-98)\\
28&781929&390964&(06,0,-50)\\
29&1530505&765252&(\mm{A9},0,-56)
\end{array}
\]
Evaluating the representative of $320$ terms on the sixteen positions at step $30$ gives
$2293280$ coordinates, with the sum of the ranks equal to $1146638$, leaving four lines
in degree $-3$, at $15,33,\mm{A3},\mm{C4}$ in internal degrees
$-131,-133,-103,-102$. The calculations with $D_4$ and
$s_{26}$ use two complexes of $110$ terms with $452$ and $436$
differential entries. Before applying the shifts, evaluation
of either complex on the $20$ projectives at step $26$ gives
only the line at $\mm{C0}$ in bidegree $(-4,26)$. Thus the
evaluations give the same shifted graded simple in the derived
category of this corner. In the calculation with $s_{26}$,
compute the maps in both directions between this simple and a separate
representative of the image of $s_{26}$. For each calculation
one multiplies the component maps to check that $d^2=0$ and takes
ranks in each bidegree. For a separate count use the complexes
of the table and the calculation at $30$, including both complexes at
step $26$. Include also the family after the first mutation
at $28$ and the representatives of $D_1$ with $660$ and $210$
terms described below. On the $39$ original vertices occurring
in these complexes the differentials
involve $2002$ distinct basis maps. Of the $309097$ ordered
composable pairs with at least one of these maps, $109458$
have nonzero product.

\paragraph{The representative of $D_1$ at step $29$.}
Start with the local summand corresponding to $P_1$ at step $13$
and follow its restriction through the changes of projectives.
Use $R_n,L_n$ as in the calculation at step $36$, cancelling
isomorphisms and removing projective summands before deletion by
the pairing in opposite directions. Count the original
projective terms. A change $[h]$ in the common shift of the
local projectives contributes $[-h]$ to the representative.
After steps $20,21$ there are $684$ terms. At $22$ apply $[3]$
and take fibres at $-5,\ldots,-1$, leaving successively
$653,949,464,139,73$ terms. The last evaluation has length $182$
in degree $0$ without projective summands. After deletion of $26$
apply $[7]$.
The seven fibres at $-7,\ldots,-1$ give
$101,112,171,322,660,1610,1925$ terms. All targets omit $24$
and the last two omit $59$ as well. The final evaluation is a
module of length $4070$ without projective summands. Thus after
deleting $24,59$ use the complex of $660$ terms, since
the targets of the last two approximations remain projective.

At $25$ apply $[-6]$ and take $R_n$ for $n=6,5,\ldots,1$,
leaving $1097,980,443,192,210,227$ terms. At $26$ the evaluation
has lengths $43,1$ in degrees $0,1$. Take $R_1$ from $\mm{B6}$. Of the $388$ terms, $137$ belong to a split
copy of the summand at $\mm{C4}$. At $27$ shift the remaining
$251$ terms by $[1]$. The evaluation has length $42$ in
degree $-1$. Take $L_{-1}$ to $2(15)+\mm{B6}$.
This leaves the $210$ terms used above. The module lengths
before the three deletions are $44,47,403$, respectively.
Deleting $08$ leaves length $350$. At $28$ the evaluation has
lengths $523,4$ in degrees $0,1$. The cover at $\mm{B6}$
in degree $1$ leaves length $523+720-4=1239$ in degree $0$
without projective summands. Since $\mm{B6}$ survives deletion
of $06$, the complex of $210$ terms still represents the
required image in the stable category.

\paragraph{The earlier shifts in the calculation at step $28$.}
The following argument shows why one may use the projective at $26$ for
the calculation with the three projective covers. Immediately after
step $22$, let $E$ be its restriction to the remaining
idempotents on the normaliser side and $D_3$ the corresponding
restriction on the Monster side. In these coordinates the
stable equivalence takes $a_{96}$ to $S_{24}[-7]$.
For $0\le i<7$, Tate duality gives
\[
 \sHom(S_{24},E[i])
 \simeq\sHom(a_{96},D_3[i-7])
 \simeq\sHom(D_3,a_{96}[6-i])^*=0.
\]
Indeed the first seven covers for $D_3$ have respectively
$2,5,7,8,8,13,23$ summands, with no $J_{96}$. These numbers
come from lifting bases of the heads to the successive kernels.
Thus all the indicated ordinary extension groups vanish.
A nonzero map from a simple to a module without projective
summands cannot factor through a projective. Thus the first
seven terms in the minimal injective resolution of $E$ avoid $24$.

Restrict this resolution at $24$. None of the successive
modules acquires a projective summand, since the two
adjunctions would give a splitting over the full algebra.
In particular the restricted sequences still give minimal
envelopes. Write $Y$ for the last cosyzygy after restriction.
By the shift at $23$ this is the stable image of the current
$D_3$. Under this same equivalence $N=J_1e$ has image
$S_{59}[3]$. Thus for $0\le i<7$
\[
 \sHom(\Omega^iY,S_{59})\simeq\sHom(D_3,N[i-3])=0.
\]
Here is the calculation for the last equality. For
modules $A,B$ in the Monster corner after step $23$ write
$h_j=\dim\Hom(\Omega^j A,B)$ and $p_j=\dim\Hom(P_j,B)$,
where $P_j$ covers $\Omega^j A$. The equations on generators give
\[
 \begin{array}{c|c|c}
 (A,B)&(h_j)_{j\ge0}\text{ to the required order}&(p_j)\\\midrule
 (D_3,N)&0,0,1,2&0,1,3,4\\
 (N,D_3)&0,2,2&2,4,2
 \end{array}
\]
Thus $h_0=0$ in both cases. The equality $h_j+h_{j+1}=p_j$
holds for $(D_3,N)$ when $0\le j\le2$ and for $(N,D_3)$ when
$0\le j\le1$. The image of $\Hom(P_j,B)$
in $\Hom(\Omega^{j+1}A,B)$ has dimension $p_j-h_j$.
This proves the claimed vanishing for $0\le i-3\le3$ in the first
case and for $0\le 2-i\le2$ in the second, which covers
$-3\le i-3<0$ by Tate duality. Reading the restricted
injective resolution backwards now shows that its first seven terms
avoid $59$ as well. Consequently the two deletions leave
all seven triangles valid modulo remaining projectives.
Thus use the projective at $26$ shifted by $[7]$
after step $24$, and by $[1]$ after the next relative shift
of $[-6]$.

\paragraph{Corrections and splittings in this calculation.}
For the evaluation on the local side, begin with the projective
at $26$ shifted by $[1]$. Compare the complexes by
cochain isomorphisms preserving the grading. For each listed component of
an approximation, compute the homogeneous cochain maps modulo
boundaries. Take a linear combination in each resulting space,
form the cone or fibre, and cancel the summands joined by
isomorphisms. To compare with the next complex compute the cochain
maps in degree $0$. A map is an isomorphism if it
induces an isomorphism on the head of each term, by Nakayama's
lemma. When the graded terms agree, it suffices to check the rank over
$\mathbb{F}_{11}$ on each multiplicity space.
The nonzero lengths in the table are listed in order of
increasing cohomological degree, starting at the indicated degree.
\[
\begin{array}{c|r|r|l}
 \text{family}&\text{terms}&\text{first degree}&\text{lengths}\\\midrule
 25&68&-2&5,104,4,10\\
 &169&-2&5,104,359\\
 &193&-1&365,359\\
 &251&0&1079\\
 &167&0&370\\\midrule
 26&167&0&408,2\\
 &376&0&1020\\
 &215&0&596
\end{array}
\]
For step $25$ take the cone from $\mm{C4}$ in degree $1$,
then fibres of the maps to $57$ and to
$\mm{C8}+55+4\mm{A9}+37+\mm{B2}$ in degrees $-2,-1$.
The respective internal degrees of the maps are $-52,49$ and
$68,51,67,69,64$, with $67$ for each of the four maps.
For step $26$ take the cone from $\mm{B2}$ in degree $1$
and internal degree $-64$.
The changes from $251$ to $167$ terms and from $376$ to $215$
terms are obtained by splitting off summands.
Write $T_i(d)$ for the shift which adds $d$
to the internal degrees of the terms of $T_i$. The
summands removed are respectively
\[
 T_{35}(-81)+T_{\mm{C8}}(-78)+4T_{\mm{A9}}(-77),\qquad
 T_{\mm{C0}}(-36)+T_{\mm{C4}}(-42).
\]
The isomorphisms to the direct sums of these and the remaining
complexes induce maps on heads of ranks $251,376$.
Afterwards the multiplicities of the terms exclude any shift of the
internal grading of $37$ or $\mm{C0}$, respectively, as a summand. A retraction on
evaluation lifts since one argument is a projective for the family
before deletion, using symmetry for the map to that projective. An ungraded
retraction also gives a graded one up to shift, by taking
opposite homogeneous components and reducing the composite
modulo the radical of the local endomorphism ring. In particular
one must split off $\mm{C0}$ before its deletion.

The projective at $37$ in the family at step $25$ gives the
local representative $B$ of $D_{25}$. Its evaluation at step
$26$ has length $282$ in degree $0$ and no component at
$\mm{C0}$. For $D_4$ the local image before that deletion
is $S_{\mm{C0}}[-2]$. Composites through $15,\mm{B2}$ span spaces of dimensions
$2,1$ in internal degrees $10,20$ respectively. Together
they span the radical of the endomorphism ring at $\mm{C0}$.
Thus there is no loop. A projective cover of the radical of
$P_{\mm{C0}}$ uses only the remaining projectives. Restriction
therefore takes the second syzygy of the simple to the first
syzygy of $D_{\mm{C0}}$ in the stable category. The minimal right approximation
to $\mm{C0}$ uses $15+\mm{B2}$ with maps of internal degrees $-25,-18$.
Its fibre $W$ has $257$ terms and gives this syzygy on evaluation.

For step $27$ the change on the Monster side fixes $s_{23}$
since the replacement at $32$ uses only $9,28$. The relative
shift $[-1]$ of the local projectives adds $[1]$ to the
representative of $s_{23}$ with $115$ terms constructed below.
The three corrections give sizes $127,123,465$,
with cohomology concentrated successively in degrees $-2,-1,0$
of lengths $421,330,804$. Take fibres to $55$, to
$3\mm{A9}+35+48+15$ and to $\mm{A3}+06$ at degrees
$-3,-2,-1$ respectively. The internal degrees of the maps are
$61$, then $77,81,48,71$ with $77$ repeated three times,
then $53,70$. All avoid $08$. Even without the grading,
term multiplicities exclude a split summand at $08$.
The same argument excludes a split at $\mm{C0}$ in the calculation with
the projective at $37$. For the complex of $160$ terms used
at step $28$ keep only the $\mm{A3}$ component in the
last correction. The discarded term at $06$ is still perfect
after deletion of $08$. Thus the two complexes have isomorphic images in the stable category.
The nine comparisons of cones and fibres,
including this shortening, give maps of full rank on heads, namely
$169,193,251,376,257,127,123,465,160$.
The two direct sum decompositions were compared separately.

\paragraph{The two maps at step $28$.}
On the nineteen remaining positions let $X,B,W$ represent
$D_3,D_{25},D_4$ in the calculation with three covers, keeping
the original internal degrees. Each of the spaces of maps from
$D_3$ to $D_{25}$ and to $D_4$ has dimension $5$, with
a subspace of dimension $4$ of maps factoring through projectives.
The cone of a pair of maps with nonzero classes, shifted by $[1]$,
is $s_{23}$ in the stable category. To see this on the full lift, evaluate the three
projectives by composition on the nineteen remaining summands,
reducing the products of chain maps modulo boundaries.
Solve the equations for module homomorphisms, then take the span of the composites
through each remaining projective. Choose nonzero classes
in both quotients. Add maps through projectives to the two
representatives so that the map to the direct sum is injective
and there is a map of rank $14$ to $P_{23}$ killing its image.
These conditions hold simultaneously. This gives
\[
 0\longrightarrow D_3\longrightarrow D_{25}\oplus D_4
   \longrightarrow P_{23}\longrightarrow s_{23}\longrightarrow0 .
\]
The dimensions are $33,26+21,15,1$, the first two ranks $33,14$,
and the remaining coordinate is at $23$. Thus the unshifted
cone represents $\Omega s_{23}$. The two scalars can be
changed independently by an automorphism of the direct sum.
Changing representatives gives an isomorphic cone in the stable category.

For the corresponding maps on the normaliser side take $X$
to be the last complex of $215$ terms above, together with
$B,W$. Their evaluations on the nineteen remaining projectives
are modules of lengths $596,282,617$. In internal degrees $69,46$
respectively the spaces of cochain maps $X\to B,X\to W$
modulo homotopy are one-dimensional. In either case the only
possible intermediate remaining summand in this degree is $U$.
For maps to $U$ the internal degree is $48$ and the dimension
is $11$. For maps from $U$ the respective degrees are $21,-2$,
both with dimension $1$. In each case all
$11$ products are null homotopic. There is a map from
$\mm{C8}$ of degree $-58$ for which precomposition is nonzero on each line. Hence both
maps remain nonzero in the stable category.
Indeed maps from a projective into an evaluation lift by the
definition of evaluation, and maps in the other direction lift by
the duality for a symmetric algebra. The projective factorisations
are therefore exactly the evaluations of the composites computed above
in those degrees. The same conclusion holds on forgetting the
grading, by taking homogeneous components.

The composites from $\mm{C8}$ have internal degrees $11,-12$.
Shift the internal gradings of the two targets by $-69,-46$ so that the maps
from $X$ have degree $0$. The cone shifted by $[1]$ has
$115$ terms after cancellation. The space of maps from it
to the representative used for step $27$ is one-dimensional
modulo homotopy in bidegree $(0,0)$. Both minimal complexes
have the same graded terms and a generator gives rank $115$
on heads, hence an isomorphism by Nakayama's lemma.

\paragraph{The action on morphisms.}
Throughout, use the functor fixed in Appendix~\ref{app:stable},
followed by the specified changes on the two sides. For a tilting
family $T$, the component at $i$ of $\mathrm{H}^n\RHom(T,Z)$ is
$\Hom(T_i,Z[n])$. Maps between the $T_i$ act by precomposition
in the homotopy category when both objects are perfect, and in
the derived category in general.
This follows by taking the inverse images of the projective stalks
under the standard equivalence. In particular, if there is just one
cohomological degree this action determines the object there.
In more than one degree the approximation triangles are taken on
the complexes themselves. For instance, an approximation at the
highest positive cohomology is obtained from a projective cover in
that degree by the same evaluation formula. Taking the cone
removes the highest positive cohomology, and dually one
takes the fibre of a map to an injective envelope at the lowest
negative degree. If the groups of maps to and from the simple
being removed vanish in negative degrees, these corrections
use only remaining projectives. Indeed a quotient of the highest cohomology or
a subobject of the lowest gives a map by truncation, and the corrections
preserve the spaces of maps in both directions in all degrees, since the projectives used
are also injective and have neither head nor socle at the deleted
position. It follows that the resulting module has no projective
summand there if either group in degree $0$ vanishes or if
the quotient map from that group to the space of homomorphisms in the stable category is injective. Otherwise
the corresponding inclusion of a socle or projection to a head
would be a nonzero map through a projective.

In particular the maps for the two periodic modules at steps
$19$ and $20$ are determined. In the
\hyperref[app:syzygy]{calculation of the ordinary characters of the syzygies},
$M_0,M_4$ are the reductions of $D_1^+,D_{16}^+$, respectively.
Indeed over each of the two edges there are only two self-dual
trivial source modules of vertex $Q$ up to isomorphism,
and their lifts have distinct
ordinary characters.
Thus $\Omega^{10}M_0,\Omega^{10}M_4$ have lifts $D_1^-,D_{16}^-$
with characters $[9,32,91]$ and $[14,18,31,63]$,
respectively. In the notation of Appendix~\ref{app:mfirst}
the projective resolution along $Q$ has alternating maps
$x,x^{10}$. Thus $\Omega^2$ multiplies the generating character
of the inducing module by $\alpha^{11}=\alpha$ and $\Omega^{10}$
multiplies it by $\alpha^5=\beta^5$. For the image
of $M_0$ this takes the terms of $I_1\to I_0$ to $I_6,I_5$.
By (1) of Appendix~\ref{app:mfirst} applied to $N$,
$\sHom_N(I_6,I_5)$ has dimension $1$. Indeed in the projective
over $k[\Norm_N(Q)/Q]$ at $\beta^5$ the weight
$\beta^6$ occurs just at $y$, since $\beta$ has order $10$ and
the exponents run from $0$ to $10$.
The syzygy functor preserves nonzero maps in the stable category, so taking the shifted
triangle gives the map used in the calculation up to a nonzero scalar.
For $M_4$ it takes $I_{-2}$ to $I_3$ in degree $0$.
The one nonprojective term in the second representative has
generator of character $\alpha\beta^3$, and shifting by $[2]$
removes the factor $\alpha$, giving the same object.
On the source side the two restrictions immediately after step $13$ have
vectors of composition multiplicities $2a_{32}+a_{91}$ and $2s_6+s_{12}$, respectively.
Exact restriction leaves only $a_{91}$ after step $15$ and $s_{12}$
after step $17$.

\paragraph{The changes of coordinates at $30$--$32$.}
The mutations listed above determine the summands up to isomorphism,
by uniqueness of minimal approximations and their cones.
To compare the gradings of two corresponding indecomposable
summands, decompose an isomorphism and its inverse
into homogeneous components. The products in degree $0$ sum to the
identity, so some such product is a unit in the local endomorphism
ring. The corresponding homogeneous map is a split monomorphism
between indecomposables, hence an isomorphism up to a shift of the
internal grading. If the graded dimensions of the spaces of maps agree,
these shifts are equal whenever the space of maps is nonzero.
Indeed, multiplying a nonzero Laurent polynomial by a nontrivial power of the variable changes it. For example,
at step $30$ comparing the graded dimensions for all $225$ ordered pairs gives
the same relative degrees on $33,\mm{A3},\mm{C4}$, since
there are nonzero maps between each pair.

Another way to determine the actions is to use the multiplication
tables at steps $28,29,30$, numbering basis maps from $0$.
Suppose a module has dimension $1$ at each
position in $I$ and is zero elsewhere. Every map through a position
outside $I$ acts as zero. So does a homogeneous endomorphism of
nonzero degree, since it is nilpotent and acts on a line.
For a quotient of $P_v$ the component at $i\in I$ is a quotient of
$\Hom(P_i,P_v)$. Therefore factor out composites through
positions outside $I$ and composites with such endomorphisms at
$i$ or $v$. For a submodule of $P_v$ take the common kernel
of precomposition from outside $I$ and of precomposition with
such endomorphisms at $i$. This gives the following coordinates.
\[
\begin{array}{c|c|c|c|c}
 \text{table}&\text{module}&I&\text{initial dimensions}&
 \text{surviving indices}\\\hline
 28&\text{quotient of }P_{15}&15,\mm{A3}&4,5&0,0\\
 29&\text{submodule of }P_{15}&15,33,\mm{B2},\mm{C4}
   &4,10,3,3&3,9,2,2\\
 30&\text{quotient of }P_{\mm{C4}}&33,\mm{C4},\mm{A3}
   &12,6,11&0,0,0
\end{array}
\]
For the quotients the indicated index denotes a coordinate
functional, up to scale. All spaces left are one-dimensional.
For example the only nonidentity basis map acting nontrivially
at step $28$ is $\mm{A3}\to15$ of index $0$.
At step $29$ they are the maps $15\to33,15\to\mm{B2},
15\to\mm{C4},\mm{C4}\to33$ of indices $4,0,0,0$. They act
by $1$ on the indicated coordinates, by multiplication.
At step $28$ the surjection from the seventh cover gives
the head $15$, and at $29$ the calculation below gives the
embedding $K\subset P_{15}$. Thus the modules are determined
up to isomorphism under the graded isomorphisms above.

At step $30$ the internal degrees and indecomposability also determine the head.
The internal degrees on $33,\mm{A3},\mm{C4}$ are $-133,-103,-102$.
For a projective map $i\to j$ take the space of homogeneous maps of degree
$g_i-g_j$ and quotient it by products through other positions outside
the three. In the directions
\[
 33\to\mm{A3},\quad33\to\mm{C4},\quad
 \mm{A3}\to33,\quad\mm{A3}\to\mm{C4},\quad
 \mm{C4}\to33,\quad\mm{C4}\to\mm{A3}
\]
the dimensions go from $(2,1,3,1,1,1)$ to $(0,1,1,1,0,0)$.
The surviving maps have indices $0,2,0$, respectively, and the
composite $\mm{A3}\to33\to\mm{C4}$ is the third of these.
This module is indecomposable. Indeed the evaluation before
deletion represents $D_{J_{32}}$ with shift $[3]$ on the
local module, and three syzygies cancel this shift. They
commute with deletion here since the first three covers on
the Monster side omit $X$, as computed below. The module
on the three lines is thus the image of $\Omega^3 D_{J_{32}}$
after deletion. The source calculation with the fifteen
positions takes $D_{J_{32}}$ to a shift of a simple, so this
image is indecomposable in the stable category.
No projective can split off this module, by the diagonal entries.
If either of the first two surviving maps acted by zero,
the composite would also act by zero and one of the three
lines would be a direct summand. Thus both maps act nontrivially.
Precomposition gives the order $\mm{C4}/33/\mm{A3}$ and
rescaling gives all three coefficients equal to $1$.

\paragraph{The kernel at step $31$.}
Write $W_i$ for the summands before deletion of $\mm{A9}$,
omitting the common shift, and evaluate on
$V=\bigoplus_{i\ne\mm{A9}}W_i$. To obtain the representative
$Y$ of $D_R$ start with the summand at $\mm{C0}$ just before
its deletion at step $26$. The shifts to apply to the current
evaluation and the degrees for its successive corrections are
\[
\begin{array}{c|r|l|r}
 &\text{shift}&\text{degrees}&\text{length before deletion}\\ \hline
 27&1&-1&1195\\
 28&0&1,-1&1225\\
 29&2&2,1,-3,-2,-1&120
\end{array}
\]
For positive degrees use cones from projective covers and
for negative degrees fibres to injective envelopes. Split off
projective summands before deleting. The last result has no
factor at $\mm{A9}$. Set
$U=\Hom(V,Y)$ and $D=\Hom(V,W_{\mm{A9}})$. Both evaluations
are concentrated in degree $0$. Their lengths are $120,10$,
respectively. Here and in the following computations the Hom
spaces of complexes are taken modulo homotopy.

Consider homogeneous cochain maps
\[
 Y\xrightarrow{b} W_{\mm{C8}}
       \xrightarrow{g} W_{\mm{A9}},\qquad
 Y\xrightarrow{a} W_{15}
\]
of internal degrees $42,19,65$, respectively. The following
are ranks on evaluation, omitting shifts of the internal grading.
\[
\begin{array}{c|c|c}
\text{map}&\text{rank}&\text{kernel on }U\\ \hline
g&10&\text{---}\\
b&116&15_{-45}+33_{-37}+\mm{B2}_{-8}+\mm{C4}_{-6}\\
(a,b)&120&0
\end{array}
\]
The subscripts give the internal degrees before the common
shift by $65$. For the kernel of $b$ the entries give composition
multiplicities. In fact $gb=0$ modulo homotopy, since
$\Hom(Y,W_{\mm{A9}})=0$. Thus the second rank is bounded by
$126-10$, where $126$ is the length of $P_{\mm{C8}}$.

To verify the ranks, use the symmetric
pairing. The dual of an evaluation map at $i$ is precomposition
on maps into $W_i$, with paired internal degrees adding to $20$.
For $g$ use a generator of the space of maps of degree $19$. The ten
basis maps from $W_{\mm{A9}}$ to the remaining summands remain
independent modulo boundaries on precomposing with $g$.
For $b$ and $a$ lower bounds suffice. Take a nonzero class
for $b$ in degree $42$ and choose $a$ in the
space of dimension $2$ in degree $65$ so that the joint rank is $120$. For
this last calculation consider the two basis vectors and their
linear combinations up to scalar over $\mathbb{F}_{11}$. On maps
$Y\to W_i$ take dual vectors annihilating boundaries, checking
their independence by pairing with cycles. Compose these linear
forms with precomposition by $b$, or by $(a,b)$. To find the
rank on cycles, append the resulting forms as rows to the matrix
of the differential out of degree $0$ and subtract the rank
of the differential. For $b$ this
leaves a deficiency of $1$ at precisely the four
coordinates, and for the pair there is no deficiency. The upper
bound just proved makes these ranks exact.

Use the same letters for the maps on evaluation. Since $g$
is a surjection from an indecomposable projective, its kernel
is $\Omega D$. Hence
\[
 0\longrightarrow K\longrightarrow U
       \xrightarrow{b}\Omega D\longrightarrow0,\qquad
K\hookrightarrow P_{15}\quad\text{by }a .
\]
This yields a description of the cone of $(a,b)$.
Write $M=P_{15}/a(K)$. Since $b$ maps onto $\Omega D$,
the inclusion of the first summand gives an isomorphism
\[
 M\simeq(P_{15}\oplus\Omega D)/(a,b)U .
\]
Replacing $\Omega D$ by $P_{\mm{C8}}$ in the quotient
gives an extension of $D$ by $M$. For $b$ with target
$\Omega D$ the short exact sequence above gives an isomorphism
of its cone with $K[1]$ in the stable category. The embedding in $P_{15}$
determines $K$ by the table at $29$. It also gives a simple
socle. Thus $K[1]$ is indecomposable in the stable category, since $K$ is
nonprojective by its length. If the class of $b$ were zero there, its cone
would be isomorphic to $\Omega D\oplus U[1]$. Both summands are nonzero
since $\sHom(D_R,\Omega D_T)$ has dimension $1$ on the Monster side.
Thus the class of $b$ spans $\sHom(U,\Omega D)$. Its cone must
correspond to $s_{31}$ by the calculation on the Monster
side below. The three mutations at step $30$ leave that
simple fixed, since $31$ does not occur in any of the
approximations. The two unshifted local mutations take
$K$ to modules of lengths $12$ and $9$ successively.
The latter has just one factor at $15$. The local projective
shift $[-7]$ now gives $[8]$ on this module, including
the shift on the cone. The eight envelopes omit $15$ by
the calculation below, and the local projective shift $[8]$
at step $31$ cancels them.

\paragraph{The exact sequence at step $33$.}
Use the unshifted source complexes $V_i$ at step $24$ and write
$W=(J_{73}\to J_1)$ in degrees $0,1$. This is the additional
summand for $J_1$ before the common shift $[1]$.
The last thirteen entries of $V_{31}$ form the subcomplex $V_t$,
with quotient $L=(P_8\to P_{21})$ in degrees $-1,0$.
Take the cone $Y$ of $L\to V_{30}=P_{30}$, using the
map $P_{21}\to P_{30}$ in degree $0$. Then map $Y$ to $W$
by $P_{30}\to J_{73}$ in degree $0$. In this calculation
all arrows have index $0$ in the original
table. Its composites of consecutive arrows are zero. The last cone is, up to signs,
the complex of $5$ terms used at step $24$ shifted by $[-1]$, using $J_1$ before
restriction. Its evaluation on each remaining $V_i$ is zero in
every degree by the calculation at step $24$, since $i\ne t$.
Hence $Y$ and $W$ have the same evaluation on the remaining
summands. The evaluations of $V_t,V_{31},V_{30},W$ are
concentrated in degree $0$ since all four belong to the full
tilting family. By the triangle $V_t\to V_{31}\to L\to$ the evaluation
of $L$ can have cohomology only in degrees $-1,0$. By the
triangle $L\to V_{30}\to Y\to$ it can have cohomology
only in degrees $0,1$. It is therefore concentrated in
degree $0$. Splicing the two short exact sequences gives
\[
 0\longrightarrow D_t\longrightarrow P_{31}
 \longrightarrow P_{30}\longrightarrow D_{J_1}\longrightarrow0.
\]
In particular this is the sequence for the actual restricted covers
at step $24$. Computing directly with these summands in the
original algebra gives ranks $86,17,13$ and exactness at each of
the $21$ idempotents.

\paragraph{Restriction of $J_1$ up to step $27$.}
Keep the original summand at $59$ and form cones without
cancelling contractible summands. Its evaluation at step $25$
has length $21$ in degree $0$. The required shift is
$2-6=-4$. In the order
\[
 (0,\mm{C8},-1),\quad(-1,35,-4),\quad
 (-2,15,6),\quad(-3,15,16)
\]
use a nonzero cohomology class from the indicated projective
summand to the current complex. The first entry is the
cohomological degree and the last the internal degree. Each
indicated space has dimension $1$. In degree $h$ take the
cone from the projective shifted by $[-h]$, adjusting the
internal degree. This gives a complex of $119$ terms. Its
evaluation has length $14$ in degree $-4$ only and no
factor at $37$. The same complex at step $26$ has length $14$
in degree $-4$ only and multiplicity $1$ at $\mm{C0}$,
whose projective has diagonal entry $4$. In particular neither
of these deletions removes a projective summand.

At step $27$ the required shift is $[-3]$. Use the line of
maps from the current complex to the summand at $15$
in cohomological degree $4$ and internal degree $-16$.
Taking the fibre gives the next correction. The
$161$ terms now give only
\[
 \mm{06}_{37}+15_{16}+15_{26}+\mm{A3}_{44}+\mm{B6}_{37}
\]
in degree $-3$, with no factor at $08$. These operations
give the required objects in the stable category since each cone or fibre only
changes the evaluation by a perfect complex before the relevant
deletion and the resulting module has no projective summand
at the deleted position. On the five graded lines, precompose cohomology
representatives by homogeneous maps between the projectives and reduce
modulo boundaries. With suitable choices of representatives the
diagonal change of basis to the module at step $27$ has coefficients
$1,10,1,4,1$ over $\mathbb{F}_{11}$ in the indicated order. This
change of basis includes the action on the two occurrences
of $15$.

\paragraph{Cohomology calculations.}
For each pair of complexes first check that the differentials
square to zero. On the $\Hom$ complex use Gaussian elimination on the columns
modulo $11$, storing only the nonzero entries. For a map $f$ of cohomological
degree $n$ take the differential
$d_{\mathrm{out}} f-(-1)^n f d_{\mathrm{in}}$ and subtract
the two adjacent ranks from the dimension of the space of cochains.
The arrows are listed in the order in which a path follows them. These calculations use
the original multiplication or that at the preceding step.
\begin{itemize}
\item In the original algebra the four evaluations at $24,26,27,29$
use $8\to21\to30\to J_{73}\to J_1$, $P_4$,
$7\to26\to9\to32$, and $P_1$, respectively. The positions and degrees of the unique
one-dimensional spaces before the common shifts are $(t,-4),(R,0),(28,3),(T,0)$.
\item At step $30$ the evaluation of the seventh cover after correction
gives $(X,-1)$. On the sixteen remaining positions the
sequence $D_1\to P_{31}\to D_T$ with both maps of basis
index $2$ is exact, with ranks $13,9$. Replacing $D_1$ by
$D_R$ and using map $2$ gives ranks $12,9$, with zero
composite and homology $s_{31}$ at the middle term. Thus
$0\to D_R\to\Omega D_T\to s_{31}\to0$ is exact. Every
map from $D_R$ to $P_{31}$ lifts uniquely by evaluation and
symmetry, and has image in this kernel since there are no maps
$P_R\to P_T$ in the full algebra. Products through the remaining
projectives with the image of the second map contained in
the kernel of $P_{31}\to D_T$ span the maps $R\to31$ of
indices $0$ and $1$. The space of maps has dimension $3$,
so the map of index $2$ generates the quotient. Thus
$\dim_k\sHom(D_R,\Omega D_T)=1$, and the cone is as asserted
at step $31$.
\item At step $32$ the complex $27\to J_{32}\to24$ with
arrows $1,15$ gives $(27,-1)$. For the restriction of
$J_1$ at step $30$ the only factors are $2s_{31}+s_r$,
and after deleting $31$ the only occurrence of the old
projective at $r$ is the unchanged stalk complex through step $32$.
The restriction from $1$ at step $34$ gives $(21,0)$, as
does the correction from $8$ at step $35$. At the latter
step $P_{21}$ occurs once in degree $0$ at $J_{73}$.
\item For the splittings at step $37$ take in the spaces
of maps to $J_{73}$ coordinate $1$ at $9$ and coordinate
$2$ at $29$. All other coordinates give the second summand.
Multiplying by the basis maps between the remaining positions
preserves each subspace. On the other side multiplication
between the component at $\mm{B6}$ and all other components
is zero in both directions. At step $38$ the complex induced
by $13\to48$ has its sole line at $(48,0)$. For the sequence
at step $39$ the ranks on $9,22,26,29,30,32,J_{119},x$ are
$(8,4,1,4,2,3,1,0)$ and $(1,1,0,1,0,0,1,1)$.
\end{itemize}

\paragraph{A check using resolutions on the Monster side.}
Suppose that $s_u$ and $S_v$ have just been shown to correspond, before
deletion. Suppose also that this stable equivalence takes $M$
to $Y[h]$, where $M,Y$ have no projective summands and $h>0$.
For $0\leq i<h$ one has
\[
 \begin{aligned}
 [\operatorname{soc}\Omega^{-i}Y:S_v]
 &=\dim_k\sHom(S_v,Y[i])\\
 &=\dim_k\sHom(s_u,\Omega^{h-i}M)
  =[\operatorname{hd}\Omega^{h-i-1}M:s_u].
 \end{aligned}
\]
Indeed a map from a simple to a module without projective
summands cannot factor nontrivially through a projective,
since it would embed the injective hull. The kernel of a minimal
projective cover of such a module contains the socle of the cover.
Otherwise the covering map would be injective on the simple
socle of some indecomposable summand and hence split injective
on that summand. The algebras are
symmetric. Thus the first $h$ envelopes on the normaliser side use
$v$ with the multiplicities of $u$ in the first $h$ covers
on the Monster side, in reverse order. If $Y[h]$ is replaced
by $Y[-h]$, the inverse equivalence sends $Y$ to $M[h]$, so the
same calculation compares covers of $Y$ with envelopes of $M$.

The table gives the length just before each operation on
the Monster side, beginning with $M$. The projective at $u$
is absent from each cover or envelope, except for one copy
in the last cover of $D_{J_1}$ for $u=X$.
\[
\begin{array}{c|c|c|l}
 u&M&\text{operation}&\text{lengths}\\ \hline
 T&W&\text{envelope}&24,34,47,21,20\\
 X&s_{31}&\text{cover}&1,37,116,314,518,694,1465,3223\\
 X&D_1&\text{cover}&20,50,141,397,728,1395,2948\\
 X&D_{J_1}&\text{cover}^{*}&3,35,86,49,71,57,47,175,150\\
 X&D_{J_{32}}&\text{cover}&115,152,60\\
 31&D_{J_{32}}&\text{envelope}&105,97,11,117\\
 27&D_1&\text{cover}&17,9,56,243,531\\
 27&s_r&\text{cover}&1,25,209,597,918
\end{array}
\]
Here $W$ is the cokernel in the calculation with the seventh projective cover.
The entries can be computed by choosing generators modulo the
radical, evaluating the corresponding projectives on these
generators and restricting the matrices of the actions to the kernel,
or doing the same in the opposite algebra. These checks apply
after reducing to a module by the initial approximation triangles.
For $W$ the first local correction uses $33$, leaving five
covers. For $D_{J_{32}}$ before deleting $31$ the unshifted
local evaluation has lengths $2,4$ in degrees $-1,0$. Taking
the cone of the cover at $\mm{C4}$ in degree $0$ leaves length
$139$ in degree $-1$, with multiplicity $8<31$ at $\mm{C8}$.
This leaves four covers for the shift $[-5]$.
For $D_{J_1}$ before deleting $X$ the first of the $9$ local
envelopes uses $15$ once, and the other eight omit it. This
explains the asymmetry of the correction at that step.

\subsection*{The action on the stable Grothendieck groups}

Starting with the stable equivalence of Appendix~\ref{app:stable},
compute the homomorphism at each deletion using only the
preceding pairs and the changes of projectives. This calculation
does not use an isometry on ordinary characters. It applies also to corners
whose Cartan determinant is prime to $11$.

\paragraph{The initial homomorphism.}
Fix a generator $x$ of $Q$. In the notation of
Appendix~\ref{app:stable}, $\Cent_G(x)=Q\times H$ with $H=M_{12}$
and $\Cent_N(x)=Q\times J$ with $J=Y\rtimes T$, $|T|=5$.
Let $\lambda$ be the character of $T$ such that
$\lambda^2=\kappa$, where $\kappa$ gives the action on $Y$.
Write $D$ for the $45$ by $5$ matrix whose row at a simple
module of $N$ gives its restriction to $T$ in the order
$\lambda^j$, $0\le j<5$.

The Grothendieck group of the stable category is the cokernel of
the Cartan matrix, by the exact sequences giving the triangles.
Here the Cartan matrix of $kN$ is $I+DD^{\mathrm{t}}$. Indeed on
the complement $E$ the permutation module $kP$ is
$k\oplus k[T\backslash E]$ by transitivity, and the projective
covers are induced from $E$. Tensor this permutation module with
each simple and apply reciprocity. Multiplication by $D^{\mathrm{t}}$
induces an isomorphism from the first cokernel to that of
$I+D^{\mathrm{t}}D$, with inverse induced by $-D$, since both
composites differ from the identity by the corresponding
matrices defining these cokernels, up to sign. From the weights of Appendix~\ref{app:mfirst},
\[
 I+D^{\mathrm{t}}D=11I+22\mathbf1\mathbf1^{\mathrm{t}}.
\]
For a simple module with scalar exponent $a$ add $a$ to the weights
of the $\mathrm{SL}_2(5)$ factor and reduce modulo $5$. Indeed
a generator of $T$ acts on the plane with weights $1,\lambda^2$,
so its scalar part can be chosen to act by $\lambda$, leaving
weights $\lambda^{-1},\lambda$ on the factor $\mathrm{SL}_2(5)$. The two
irreducible representations of degree $2$ on that factor have exponents $\pm1,\pm2$
respectively. Alternatively, column orthogonality gives
diagonal entries $32$ and off-diagonal entries $22$ for
$D^{\mathrm{t}}D$. The four nonidentity elements of $T$
are in distinct classes by their determinants. Each has
centraliser of order $50$ in $E$, since a nontrivial
element of order $5$ in $\mathrm{SL}_2(5)$ has centraliser
of order $10$ by the Jordan form over $\mathbb{F}_5$.
Thus the diagonal and
off-diagonal entries are respectively $(600+4\cdot50)/25$
and $(600-50)/25$. The class of a vector in $\mathbb{Z}^5$
is determined by its coordinates modulo $11$ and their sum
modulo $121$.
These congruences annihilate the columns. The first four
residues and the sum can be chosen independently and
determine the last residue, so the index is $11^4\cdot121$,
equal to the determinant.

For an ordinary character $\chi$ in the block write
\[
             \chi(xh)=\sum_{i=0}^4 n_i\varphi_i(h)
             \qquad (h\in H\text{ of order prime to }11)
\]
in the irreducible Brauer characters on the five edges of
the principal block of $M_{12}$, starting at the
trivial end. The stable class of the image of the reduction of
$\chi$ is represented by
\[
       \sum_{i=0}^4 n_i(-1)^i
          \sum_{j=0}^{i}\lambda^{2(j-\lfloor i/2\rfloor)} .       \tag{9}
\]
Here characters of $T$ stand for coordinate vectors.

To prove this, take a splitting modular system and lift the
two terms of (3) in Appendix~\ref{app:stable}. Lift the
projective module for $\Gamma/\Delta Q$, induce and
apply the block idempotent. Only the alternating sum is
needed. Tensoring with a lattice of character $\chi$ gives a
virtual lattice for $N$. Compute the trace at $xt$ for $t\in T$
by (5) of the same appendix. The cosets for the induced term
are indexed by lines of $P$. Nonfixed cosets make no contribution.
For a fixed line different from $Q$ the lattice is projective
on $\langle x\rangle$, since it is a summand of a lattice
induced from that line on restriction to $P$, and $Q$ meets
the line trivially. As $t$ commutes with $x$ and has order
prime to $11$, each $t$-eigenspace is still projective on
$\langle x\rangle$ and has trace $0$ at $x$.

On the coset for $Q$ the regular bimodule on $Q$ gives the
identity functor. Over the fraction field decompose the
restriction to $Q\times H$
according to the characters of $Q$. On each summand one computes
the character on $T$ and multiplies it by the value of the
corresponding character of $Q$ at $x$. Individual summands can
involve other blocks of $H$. On all $H$-modules take ordinary
restriction in degree $0$ and the correction on the principal
block alone in degree $-1$. The resulting map on characters,
evaluated on $T$, factors through restriction to the
$11$-regular classes of $H$, since both terms give exact
functors on reduction. For the correction this uses uniqueness
of lifts of the projective module on $H\times J$. The
weighted sum on these regular classes lies in the span of
the five principal block Brauer characters, as verified below.
By (1) of Appendix~\ref{app:stable}, the image of edge $i$
has sign $(-1)^i$ and factors with characters
$\kappa^{j-\lfloor i/2\rfloor}$ for $0\le j\le i$. Substitution
of $\kappa=\lambda^2$ gives (9).

Finally let $\eta$ denote the virtual character obtained on $N$.
The values $\eta(xt)$ and $\eta(t)$ have the same reduction
modulo the maximal ideal, since each eigenvalue of $x$ reduces
to $1$. Fourier inversion on $T$ is integral since its order is
a unit. It gives the same five coefficients modulo
$11$, since the coefficients of (9) are integers as checked below.
As $E$ is transitive on $P-\{1\}$, the multiplicity of the
trivial character on restriction to $P$ is
$(\eta(1)+120\eta(x))/121\in\mathbb{Z}$. Thus
$\eta(1)-\eta(x)$ is divisible by $121$. This proves the
assertion about the stable class.

\paragraph{Deletion of one pair.}
Let $A,B$ denote the two Cartan matrices. With multiplicities
in columns let $X,Y$ be the matrices of tensoring with the
normalised bimodule from the Monster side to the normaliser side
and with its dual in the reverse direction. Let
$R=A^{-1}, S=B^{-1}$. Adjunction on projectives gives
$XA=BY^{\mathrm{t}}$, so
\[
                W=SX=Y^{\mathrm{t}}R .
\]
The map $v\mapsto Sv\bmod\mathbb{Z}$ embeds the cokernel
of $B$ in a sum of copies of $\mathbb{Q}/\mathbb{Z}$. Thus
$W$ modulo integral matrices specifies the homomorphism on stable Grothendieck groups.
Let the rows of $a,b$ give the coordinates of the new projectives
in the respective old bases. Under evaluation the multiplicity columns
are multiplied on the left by $a,b$. The Cartan matrix of the target algebra becomes $bBb^{\mathrm{t}}$,
and the map on multiplicity columns becomes $bXa^{-1}$
modulo columns of projective classes in the new basis. Hence $W$ becomes
$b^{-\mathrm{t}}Wa^{-1}$ modulo integral matrices.

Order the positions so that the two simples to be deleted
come first, and suppose they correspond. The first columns
of $X,Y$ are exactly the first unit vectors by the normalisation
in Appendix~\ref{app:lifting}. Thus before passing to residues
$W$ has the first column of $S$ and the first row of $R$.
In particular $S_{11}=R_{11}>0$. Write $J$
for the remaining indices. The new matrix on classes of simple modules is
$X_{JJ}$ modulo columns of projective classes by (1) of that appendix.
Indeed each remaining simple restricts to the corresponding
simple, and normalising the restricted bimodule changes its
action only by projective modules. Thus
the new value of $W$ is
\[
 (B_{JJ})^{-1}X_{JJ}
 \equiv W_{JJ}-S_{J1}R_{1J}/S_{11}\pmod{\mathbb{Z}}.            \tag{10}
\]
Indeed $X=BW$ and $(B_{JJ})^{-1}B_{J1}=-S_{J1}/S_{11}$.
The correction uses entries of $R,S$ before reduction modulo the
integers. Restriction need not preserve projectives, but the images
of the two simples determine exactly the row and column required.

\paragraph{The action on classes of simple modules.}
Use the ordinary tables of $\mathbb{M}$ and $M_{12}$ in
CTblLib~1.3.11~\cite{CTblLib} (\texttt{M} and \texttt{M12}). For the thirteen $11$-regular classes of $H$
the order of $xh$ and the order of its centraliser in $G$ are
obtained by multiplying the corresponding orders in $H$ by
$11$. Indeed $x$ is a power of $xh$ and $\Cent_G(x)=Q\times H$.
Where the two orders allow more than one class, all fifty
characters in the block agree on the alternatives. In the table of $H$
the nonexceptional characters, starting at the trivial end, are
$1,7,14,13,6$ and the exceptional pair is $4,5$. The Brauer
character at the first edge is trivial. Subtract the Brauer character
at the preceding edge from each successive nonexceptional character
on the regular classes. The five degrees are $1,53,91,29,16$, and
the last Brauer character agrees with both exceptional characters on these classes.
Solving for the five coefficients and substituting gives
the expansion preceding (9) at all $650$ entries, with
integral coefficients. For example, characters $1,2,3$ of
the Monster give $(1,0,0,0,0)$, $(0,0,0,0,1)$ and
$(0,0,0,1,0)$ before applying (9).
In increasing order of indices of ordinary characters take each row of the
decomposition matrix of the Monster which increases the rank. The
resulting $45$ by $45$ matrix has determinant $\pm1$. Thus (9) determines
the homomorphism on all $45$ classes of simple modules. To represent the
five coordinates by modules of the normaliser, one may take the
five linear characters.

At each step form $a,b$ from the signed multiplicities of
the projective terms. In the two original bases express each
of the old and new families in terms of the other, checking
integrality in both directions. Compare the first column and row of $W$
modulo integers with those of $S,R$, respectively, before applying
(10). Take simultaneous pairs one at a time in the chosen
order, as allowed by (1) of Appendix~\ref{app:lifting}, stopping
before deletion of the last pair. Both congruences hold for all
$45$ pairs. The order of a simple class is the least positive
integer $d$ such that $d$ times the corresponding column of
the inverse Cartan matrix is integral. For example,
the orders of the classes to be removed in the last six steps
are $160,111,65,84,55,4$. At no step is the order less than $4$,
so with the preceding choices fixed these congruences detect a change
of parity of the relative shift.

For either direction compare the same column modulo integers
with each column of the inverse Cartan matrix of the other algebra and
its negative, using $W$ or $W^{\mathrm{t}}$ as appropriate.
The following are all the additional possibilities. A minus
sign denotes the class of an odd shift.
\[
\begin{array}{c|c|c|c}
\text{step}&\text{given simple}&\text{corresponding simple}
                             &\text{other possibilities}\\\midrule
5&Y_4&J_2& X,\ x\\
34&8&55&-U\\
37&\mm{B6}&24&-x
\end{array}
\]
This explains the importance of the individual isomorphisms.
Before the changes at $34,37$ one can also use $W$ on the pairs
of modules employed there. The pair of lengths $187,25$ and the
two pairs of lengths $5,1$ and $2,27$ satisfy the congruences
in both directions. These are necessary conditions on the specified
functor. They do not detect an even shift or distinguish modules
with the same class.

\subsection*{An integral condition on the order of the deletions}
At each deletion take the vector of the projective being removed
in the original basis. Each coefficient is the alternating sum of
its multiplicities in the terms of the complex, including the sign
of the common shift. List the vectors in the order of deletion.
After $q$ deletions complete the list by the rows of any
integral basis of the remaining Grothendieck group of projectives, expressed
in the original basis. The full matrix is unimodular by
induction, since the next change of projective basis is
unimodular on the current complement. In the calculation
also express each remaining basis in the later vectors
and conversely, checking that these expressions are integral.
In each case the remaining Gram matrix in the current
basis agrees with the matrix of dimensions of the spaces
of maps between the projectives.

Write $A,B$ for the two Gram matrices on the resulting lists.
For any $q$ use subscripts $[q]$ for leading principal blocks.
By elimination from the last row upwards, write
\[
 A=L_A\Delta_A L_A^{\mathrm{t}},\qquad
 B=L_B\Delta_B L_B^{\mathrm{t}}
\]
with upper unitriangular $L_A,L_B$ and positive diagonal
$\Delta_A,\Delta_B$. These matrices exist since the original
Cartan matrices are positive definite. To compute the leading
blocks it suffices to know the first $q$ vectors and the
span of the remainder. Indeed $((A^{-1})_{[q]})^{-1}$ is
the Schur complement of the block on the remaining positions in $A$,
with decomposition given by the leading blocks of
$L_A,\Delta_A$. Equivalently it is the Gram matrix
after projecting away the rational span of the rows after the first $q$.

\begin{Appmmiddlelemma}
Let $1\leq q\leq45$. Suppose that the first $q$ pairs correspond
under the successive equivalences induced by the same initial
functor, with the specified shifts. Then the following hold.
\begin{enumerate}
\item[(i)] $(\Delta_A)_{[q]}=(\Delta_B)_{[q]}$.
\item[(ii)] The matrix $H_q=(L_A)_{[q]}(L_B)_{[q]}^{-1}$ is integral
and equal to the identity on each diagonal block of positions
chosen simultaneously.
\end{enumerate}
\end{Appmmiddlelemma}
\begin{proof}
Work with the full basic algebras obtained by lifting the changes
of projectives up to the choice of pair $q$, before deleting that
pair, as in Appendix~\ref{app:lifting}. Denote their
Cartan matrices by $C,D$ and use columns of multiplicities.
For the matrices $F,G$ of tensoring with the normalised bimodule
and its dual, respectively, \eqref{eq:stablecartan} gives
\[
 F^{\mathrm{t}}D^{-1}F=C^{-1}GF=C^{-1}+N
\]
with $N=C^{-1}(GF-I)$ integral. By normalisation the two functors
take the first $q$ simple modules to the corresponding simple modules
in both directions. Thus the first $q$ columns of $GF-I$ and of $N$ vanish.
The first $q$ columns of $F$ are the corresponding unit
vectors, so the two leading $q$ by $q$ blocks of $C^{-1},D^{-1}$
are equal. Without fixing any columns, the identity also shows
that the equivalence preserves the pairings defined by the inverse
Cartan matrices modulo integers, as used at step $37$.

A projective carried forward from its deletion differs from
the one in the list by an integral combination of strictly
later positions, by the triangles in the lift. No other position
chosen at the same time occurs in this combination. Thus, modulo
the span of the rows after the first $q$, the projectives
of the two full algebras in these positions have coordinate
matrices $U_A,U_B$ in the first $q$ vectors. These matrices
are integral and upper unitriangular with identity diagonal blocks.
On each side project onto the orthogonal complement of the span
of the remaining rows. Inverting the equal leading blocks of $C^{-1},D^{-1}$ gives
\[
 U_A((A^{-1})_{[q]})^{-1}U_A^{\mathrm{t}}
 =
 U_B((B^{-1})_{[q]})^{-1}U_B^{\mathrm{t}}.
\]
In the two triangular decompositions the upper unitriangular
factors are $U_A(L_A)_{[q]}$ and $U_B(L_B)_{[q]}$. By uniqueness
they agree, as do the diagonal factors. This gives
$H_q=U_A^{-1}U_B$.
\end{proof}

\paragraph{Results.}
To compute $L_A,\Delta_A$ start with $C=A$. For $i$ in
decreasing order take $\delta=C_{ii}$ as the corresponding
diagonal entry, set $(L_A)_{ji}=C_{ji}/\delta$ for $j<i$, and
replace $C_{jh}$ by $C_{jh}-C_{ji}C_{ih}/\delta$ for $j,h<i$.
Perform the same calculation for $B$. Over $\mathbb{Q}$ the
diagonals agree and the entries of the indicated $H_q$ are
integral for $13\le q\le39$, with identity diagonal blocks
on the simultaneous choices.
The largest absolute value of an entry in $H_{39}$ is $81$. The remaining
determinants after steps $13$ through $39$, in order, are
\[
\begin{gathered}
277968,\ 230144,\ 199344,\ 155458,\ 126617,\ 103215,\ 81115,\\
64448,\ 56576,\ 42164,\ 35479,\ 29493,\ 23769,\ 17020,\\
12196,\ 9828,\ 6788,\ 5036,\ 3464,\ 2397,\ 1521,\\
1164,\ 807,\ 490,\ 397,\ 209,\ 160 .
\end{gathered}
\]
Now keep the first thirteen relative signs fixed. Suppose
the first change of relative sign is at $k\in\{14,\ldots,39\}$.
Changing signs by a diagonal matrix $S$ replaces $L$ by
$SLS$ and leaves $\Delta$ fixed. Thus, up to signs on the
outside, the matrix whose entries must be integral is $L_A E L_B^{-1}$ on the first $k$ positions with
$E$ the diagonal matrix of relative signs. Column $k$ differs from the
original by $-2(L_A)_{\cdot k}$. For $k=14,\ldots,39$ the
least positive integers $d$ such that $2d(L_A)_{\cdot k}$ is
integral are, respectively,
\[
\begin{gathered}
17373,\ 7192,\ 49836,\ 77729,\ 126617,\ 20643,\ 81115,\\
4028,\ 14144,\ 21082,\ 35479,\ 9831,\ 23769,\ 4255,\\
3049,\ 2457,\ 1697,\ 1259,\ 1732,\ 799,\ 507,\ 194,\\
807,\ 245,\ 397,\ 209 .
\end{gathered}
\]
Each integer exceeds $1$. Thus at the first change
integrality fails independently of any later signs. Given
the first thirteen signs this determines the parity of the
relative shift through step $39$. An even shift leaves the class unchanged.

\paragraph{The ordinary characters.}
Using all the positions, check the signs independently of
any previously computed isometry. Let $M,N$ have as rows the signed
vectors of projectives in the two original bases. Form $A,B$ as above.
If the unitriangular matrix on a final segment $J$ is $U$, the
only possible row of $H$ at the immediately preceding position
$i$, beyond its diagonal entry, is
\[
 (A_{iJ}U^{-\mathrm{t}}-B_{iJ})B_{JJ}^{-1}.
\]
Indeed, writing this row as $h$, the cross terms in
$A=HBH^{\mathrm{t}}$ give $A_{iJ}=(B_{iJ}+hB_{JJ})U^{\mathrm{t}}$.
Beginning with the empty segment, check that $h$ is integral
and that $A_{ii}=B_{ii}+2hB_{Ji}+hB_{JJ}h^{\mathrm{t}}$
at each extension. This gives the full $H$.

Write $D_G,D_N$ for the two decomposition matrices, using on the
second side the identity matrix followed by the five rows of
$D^{\mathrm{t}}$ from the restriction to $T$ above.  These last
rows come from the five extensions of a fixed nontrivial
linear character of $P$ to its inertia group, followed by
induction. Indeed the contragredient action is also transitive
on nonzero vectors, by orbit counting, and the stabiliser of
a suitable character is $T$ since $T$ fixes a nonzero linear
form on the plane. Tensor an extension trivial on $T$ with
each of the five linear characters of $T$. Restriction to $E$
and reciprocity give precisely these five rows. The map on row vectors of projectives in the
original bases is $F=M^{-1}HN$. Its dual on columns of composition
multiplicities is $F^{-1}$, since the pairing of a projective
row with a column of composition multiplicities is their product. By
matrix multiplication $D_GF^{-\mathrm{t}}$ consists of the fifty rows of
$D_N$ in some order with signs.  Moreover each row, multiplied
by $D$, gives (9) modulo $11$ in each coordinate and modulo
$121$ in the sum.  Here (9) is evaluated independently from the
ordinary tables. Since the first
independent rows of $D_G$ form a unimodular matrix, this checks
the image of every simple class under the homomorphism of stable
Grothendieck groups. It does not
distinguish different modules in the same class.

\paragraph{Agreement of the two isometries.}
Through step $39$ one may complete the lists by the current
bases on the six remaining positions. In the full calculation
the subsequent six rows span the same two respective lattices.
Thus the projections on the first $39$ positions are unchanged,
and uniqueness of triangular decomposition gives agreement
of the leading block of $H$ with $H_{39}$.
\par\endgroup

\clearpage\section{\texorpdfstring{The last four simple modules at $p=11$}{The last four simple modules at p=11}}\label{app:mlast}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}\let\End\relax\newcommand\End{\operatorname{End}}
\let\RHom\relax\newcommand\RHom{\mathbf{R}\Hom}\let\add\relax\newcommand\add{\operatorname{add}}
\let\ma\relax\newcommand\ma[1]{\mathtt{#1}}
\newtheorem*{Appmlastresult}{Proposition}
Use right modules over basic algebras which are symmetric
over an algebraically closed field $k$ of characteristic $11$.
In the stable category $[1]=\Omega^{-1}$. This appendix gives the two
algebras and the two pairs of modules needed for the last
four simple modules explicitly.
The corresponding modules for the group blocks are determined in
Appendix~\ref{app:mcheck}.

\paragraph{The two algebras.}
Write $s$ for the Monster and $g$ for the normaliser.
Use vertices $a,b,c,d$ in the order of the columns of the
table in the proposition below. Write paths of maps between
projective modules in the order of traversal.
The first column gives the directions of the arrows in the second.
The last two columns give their indices, starting
at $0$, in the bases of maps of projectives used in
Appendix~\ref{app:mcheck}.
\[
\begin{array}{c|c|c|c}
 &\text{arrows}&s&g\\\midrule
 a\to c&\mathrm{A,B}&2,5&0,1\\
 b\to c&\mathrm{C,D}&1,4&0,1\\
 c\to a&\mathrm{E,F,G,H}&2,3,4,5&0,1,2,3\\
 c\to b&\mathrm{I,J,K}&3,4,5&1,2,3\\
 c\to d&\mathrm{L}&2&0\\
 d\to b&\mathrm{M}&0&0\\
 d\to d&\mathrm{N}&3&1
\end{array}
\]
Let $P$ be the path algebra. Define linear forms $\lambda_s,\lambda_g$
on $P$ by the following tables. Each path in the right column has the value in the left column,
as do its cyclic permutations.
All other paths, including those of length $0$, have value $0$.
{\small
\[
\begin{array}{r|l}
\lambda_s&\text{paths}\\\midrule
1&\mathrm{AFAF,BFBF,BICF,CICLM,CIDLM,CLMDJ,CLMDK,DJDLM,DKDLM}\\
2&\mathrm{AGBH,AJCH,BIDG,CICI,CIDJ,DJDJ,CLMCLM,CLMDLM,DLMDLM}\\
3&\mathrm{AFBH,AKCF,DKDK}\\
4&\mathrm{NN,AEAE,AGBF}\\
5&\mathrm{CI,DJ,AEBF,AKCH,CIDK,DJDK}\\
6&\mathrm{BH,AFBF,AKDG}\\
7&\mathrm{DK,BFBH}\\
8&\mathrm{AF,CLM,DLM,AFAG}\\
9&\mathrm{AG,AGAG,AJDG,BHBH,BICH}\\
10&\mathrm{AE,BF,AJCF}
\end{array}
\]
\[
\begin{array}{r|l}
\lambda_g&\text{paths}\\\midrule
1&\mathrm{NN,AEBG,AICF,CICJ}\\
2&\mathrm{AFBH,AICH,AKCF,CJCK,DIDI}\\
3&\mathrm{AJCH,BKDF,CKDI}\\
4&\mathrm{AEAF,AHBH,AIDF,AKCH,BGBG}\\
5&\mathrm{CICK,CJDI}\\
6&\mathrm{AJDF,BHBH}\\
7&\mathrm{AHAH,AHBG,AJCF,BKCH,CIDI,CJCJ}\\
8&\mathrm{AEAE,AEAH,AKDF,CICI,DJDJ,CLMDJ,CLMCLM}\\
9&\mathrm{AFAH,AFBG,BGBH,BKCF}\\
10&\mathrm{AFAF,CKCK}
\end{array}
\]
}
For $t=s,g$ let $I_t=\{u\in P\mid\lambda_t(uP)=0\}$.
Cyclic invariance makes $I_t$ a two-sided ideal and gives a
symmetrising form on $P/I_t$. All paths of length at least $7$
lie in $I_t$. Take the algebra $(P/I_t)^{\mathrm{op}}$.
For a right module over this algebra a map of projectives
$i\to j$ acts from the component at $j$ to that at $i$ by
precomposition.

For each ordered pair $i,j$ and each path $u\colon i\to j$
of length at most $6$, form
the vector $(\lambda_t(uv))_v$ indexed by the paths $v:j\to i$
of length at most $6$. Only subpaths of cyclic permutations of
the listed cycles can contribute. In order of increasing length,
breaking ties alphabetically, take each vector outside the span
of those preceding it. To multiply, express the vector for the
concatenation in this basis. The dimensions give the matrix $D$
below on both sides.
The paths of positive length span the radical, since they
generate a nilpotent ideal and the quotient by it is $k^4$,
by the independence of the paths of length $0$ modulo
those of positive length verified below.
For $X$ take two basis vectors at $d$ and for $L$ one each at
$c,b$, in that order. In each case a single arrow sends the first
basis vector to the second and kills the second. It is $\mathrm{N}$
for $X$ and $\mathrm{D}$ for $L$. All other arrows act by zero.
For each $i,j$, omitting the vectors for $u$ of length $0$ or
$1$ decreases the dimension of the span by the number of such
paths.
Thus $I_t$ acts by zero on both modules. Denote them by
$X_t,L_t$ for $t=s,g$.
\begin{Appmlastresult}
Let $\Phi$ be a stable equivalence of Morita type from
$(P/I_s)^{\mathrm{op}}$ to $(P/I_g)^{\mathrm{op}}$ sending
$X_s,L_s$ to $X_g,L_g$, respectively, in the stable category.
Then the following simple modules correspond under $\Phi$
in the stable category.
\[
\begin{array}{c|cccc}
      &a&b&c&d\\\midrule
  \text{Monster}&9&26&30&32\\
  \text{normaliser}&\ma{C4}&57&33&35
\end{array}
\]
\end{Appmlastresult}

\paragraph{An isomorphism of the two algebras.}
There is an isomorphism $P/I_s\longrightarrow P/I_g$ fixing the
vertices and carrying the two given modules to their counterparts.
In particular the hypothesis of the proposition is realised for
these algebras. The isomorphism also allows the calculations with
cones below to be made in just one algebra.

Let $\mathfrak{r}$ be the ideal of $P$ generated by the arrows.
On $P/\mathfrak{r}^7$ fix the vertices
and define $\theta$ by the following substitutions, with paths
written in the order of traversal.
\[
\begin{array}{c|l@{\qquad}c|l}
 u&\theta(u)&u&\theta(u)\\\midrule
 \mathrm{A}&9\mathrm{A}+5\mathrm{B}+6\mathrm{AEA}+7\mathrm{AEB}
              +\mathrm{AFA}+3\mathrm{AFB}&\mathrm{E}&7\mathrm{G}\\
 \mathrm{B}&7\mathrm{A}+4\mathrm{AEA}&\mathrm{F}&6\mathrm{E}+3\mathrm{F}+9\mathrm{G}+2\mathrm{H}\\
 \mathrm{C}&\mathrm{C}+5\mathrm{CFA}+4\mathrm{CLMC}&\mathrm{G}&5\mathrm{F}+7\mathrm{G}+3\mathrm{H}\\
 \mathrm{D}&\mathrm{C}+4\mathrm{D}+6\mathrm{CFA}+\mathrm{CFB}+4\mathrm{CLMC}
      &\mathrm{H}&5\mathrm{E}+5\mathrm{F}+9\mathrm{G}+7\mathrm{H}\\
 \mathrm{I}&7\mathrm{I}+4\mathrm{J}+6\mathrm{K}+6\mathrm{LM}
      &\mathrm{L}&\mathrm{L}\\
 \mathrm{J}&4\mathrm{I}+7\mathrm{J}+\mathrm{K}&\mathrm{M}&\mathrm{M}\\
 \mathrm{K}&\mathrm{I}+7\mathrm{J}+8\mathrm{K}&\mathrm{N}&4\mathrm{N}
\end{array}
\]
The determinants on the seven spaces of arrows modulo $\mathfrak{r}^2$,
in the order of the first table, are
$9,4,2,4,1,1,4$ in $k$. Thus $\theta$ induces a surjection
on every $\mathfrak{r}^i/\mathfrak{r}^{i+1}$ for $0\le i<7$ by multiplication,
so it is an automorphism. On $P/\mathfrak{r}^7$
\[
                    \lambda_g\theta=4\lambda_s .
\]
Indeed both sides vanish on paths between different vertices and on
the trivial paths. For each closed path $u_1\cdots u_j$ of arrows,
multiply the indicated sums in succession, omitting any path
which is not an initial segment of a cyclic permutation in the
table for $\lambda_g$. Multiply the remaining coefficients by
the values of $\lambda_g$ and sum modulo $11$. Dividing by $4$
gives the entries of the table for $\lambda_s$, including all
cyclic permutations, and zero elsewhere. The counts are
\[
\begin{array}{c|rrrrrr}
 j&1&2&3&4&5&6\\\midrule
 \text{closed paths}&1&29&7&401&151&5681\\
 \text{nonzero values}&0&17&6&92&30&12 .
\end{array}
\]
It follows that $\theta(I_s/\mathfrak{r}^7)=I_g/\mathfrak{r}^7$.
On restricting $X_g,L_g$ along the induced isomorphism of opposite
algebras, the only nonzero arrow actions are those of $\mathrm{N}$
and $\mathrm{D}$, respectively, each multiplied by $4$.
Multiplying the second basis vector by $4$ gives $X_s,L_s$.
It remains to prove that every stable equivalence as in the
proposition has the same effect on the simple modules.

\paragraph{Two pairs of modules.}
Consider the successive stable equivalences of Morita type
obtained by the first $41$ changes and restrictions as in
Appendix~\ref{app:mcheck}. Let $M_s,M_g$ be the modules obtained
from the projective covers at $22,48$ by these changes of
projectives, removal of projective summands and restrictions.
They correspond in the stable category after deletion of
pair $41$.
Let $K_s,K_g$ be the restrictions of the summands $K,K'$ in
Appendix~\ref{app:mcheck} after the changes at step $41$.
The shift $[2]$ of the projectives for the normaliser
cancels the shift $[2]$ of $K'$, since
$\RHom(T[2],-) \simeq \RHom(T,-)[-2]$. Thus the two images
correspond before restriction. The multiplicities at the
omitted vertices $J_{119},\ma{B0}$ are $4$ and $1$,
respectively, less than the diagonal Cartan entries $17$ and $21$.
No projective at either omitted position can split off. Any other
projective summand restricts to a projective. Hence $K_s,K_g$
correspond by the restriction argument of Appendix~\ref{app:mcheck}.

\enlargethispage{2pt}
Leave the projectives for the Monster unchanged and shift
the four remaining projectives for the normaliser by $[-1]$.
The total shifts are now $[6],[0]$, respectively. The last shift
applies $\Omega^{-1}$ to the images for the normaliser. Hence the
following pairs correspond under the resulting stable equivalence.
\[
\begin{array}{c|cc|c}
 &s&g&\text{radical layers from the top}\\\midrule
 X&\Omega^{-3}M_s&\Omega^{-4}M_g&d/d\\
 L&\Omega K_s&K_g&c/b
\end{array}
\]
For the first pair the last two vectors in each list of cosyzygies
in Appendix~\ref{app:mcheck} are $(0,2,3,2)$ and $(0,0,0,2)$.
The last module cannot be $d\oplus d$, whose syzygy has vector
$(0,4,6,6)$ by the Cartan matrix. Use minimal cosyzygies
of modules without projective summands. There is only one loop at
$d$, so the nonsplit extension is $X_t$ on each side $t=s,g$.

For the second pair use the calculation of the second syzygy
of the cone for the normaliser in Appendix~\ref{app:mcheck}.
Of the maps from $P_{57}$ to $P_{\ma{B0}}$ only the second
map in the basis acts nontrivially on $K'$. At step $41$ the two maps
from $P_{57}$ to $T_{33}$ of indices $0,1$ have components
\[
          (b_0(57,\ma{B0}),0),\qquad (b_1(57,\ma{B0}),0)
\]
in $P_{\ma{B0}}\oplus P_{\ma{C4}}$. Indeed these span the
part of degree $64$ in the grading, since the degrees from $57$ to
$\ma{B0}$ are $57,57,67,67,67,67,67$ and the degree to
$\ma{C4}$ is $53$. The shifts of the two terms are $7,21$.
Homotopies factor through $P_{33}$, the maps to which have
degrees $74,74$. Thus in the order above the result is precisely
$\mathrm{C},\mathrm{D}$. The line at $\ma{B0}$ survives in the
evaluation at $T_{33}$ since $K'$ vanishes at $33$ and
$\ma{C4}$. Precomposition gives zero for $\mathrm{C}$ and a
nonzero map for $\mathrm{D}$. This proves $K_g\simeq L_g$.
For the Monster, $\Omega K_s$ has factors $b,c$ and is
a submodule of the indecomposable projective at $b$ by the
sequence with middle term $P_{26}$ in Appendix~\ref{app:mcheck}.
Thus it has simple socle $b$ and head $c$.

To distinguish the extensions with layers $c/b$ compute
$Y_t=\Omega^{-4}X_t$ over $(P/I_t)^{\mathrm{op}}$ for
$t=s,g$. Take linear forms on the space at each vertex whose
restrictions are a basis
of the dual of the socle there. A form $\ell$ at $i$ gives the
component of the embedding into the injective hull at $P_i$.
On a vector $x$ at $j$ its value is the element $z$ in the path
space from $j$ to $i$ determined by
$\lambda_t(wz)=\ell(wx)$ for all paths $w$ from $i$ to $j$,
where $wx$ denotes precomposition. The matrices of these
equations in the chosen bases of paths are nonsingular by
the symmetrising form. This defines a
homomorphism by associativity of multiplication. The sum of these
maps is an isomorphism on socles and hence an injective envelope.
Taking cokernels gives the following vectors on either side.
\[
\begin{array}{c|c|c}
 r&v(\Omega^{-r}X_t)&v(\operatorname{soc}\Omega^{-r}X_t)\\\midrule
 0&(0,0,0,2)&(0,0,0,1)\\
 1&(0,2,3,2)&(0,1,0,0)\\
 2&(1,2,3,0)&(1,1,0,0)\\
 3&(4,3,9,2)&(1,0,1,0)\\
 4&(6,4,13,1)&(2,2,1,0)
\end{array}
\]
Taking sums of images of arrows twice in succession gives
\[
 v(\operatorname{rad}Y_t)=(5,4,12,1),\qquad
 v(\operatorname{rad}^2Y_t)=(4,3,8,1).
\]
From the head at $c$ to the $b$-space of the second radical layer
the ranks of $\mathrm{C},\mathrm{D}$ are $0,1$. Both spaces have
dimension $1$. No other head constituent maps to this line,
since the only other constituent is $a$ and there is no arrow
from $b$ to $a$. Thus $Y_t$ has a quotient $L_t$. Indeed, divide
out the other components of the second layer and then the simple
summand $a$ in the resulting quotient of $Y_t/\operatorname{rad}^2Y_t$.
An epimorphism $Y_t\to L_t$ cannot factor through a projective,
since it would lift to an epimorphism onto the projective cover
of $L_t$ and $Y_t$ has no projective summand.

Under the equivalence after the last shift,
$\Omega K_s$ corresponds to $K_g\simeq L_g$. Apply its
inverse to the epimorphism $Y_g\to L_g$. This gives a
nonzero morphism $Y_s\to\Omega K_s$ in the stable category.
Any representative is surjective, since
the only nonzero proper submodule of $\Omega K_s$ is $b$ and
the head of $Y_s$ has no constituent $b$. It induces isomorphisms
on the head at $c$ and at $b$ in the second radical layer.
Hence only $\mathrm{D}$ acts nontrivially on $\Omega K_s$,
giving $\Omega K_s\simeq L_s$.

\par
\paragraph{Recovering the simple modules.}
\begin{proof}[Proof of the proposition]
For each pair below let $C(U,V)$ be the cone of a nonzero
morphism $U\to V$ in the stable category and let
$F(U,V)=\Omega C(U,V)$. Take representatives without
projective summands. In each case the space of morphisms from
$U$ to $V$ in this category has dimension $1$, as verified
below. Rescaling the map gives an isomorphic cone. A stable equivalence
of Morita type therefore preserves both constructions since it
takes triangles to triangles. In the order $a,b,c,d$ the two algebras have
the same Cartan matrix $D$. Its adjugate is given alongside it.
\[
 D=\begin{pmatrix}
 4&1&6&0\\1&4&6&2\\6&6&16&3\\0&2&3&4
 \end{pmatrix},\qquad
 65D^{-1}=\begin{pmatrix}
 84&53&-54&14\\53&76&-48&-2\\-54&-48&44&-9\\14&-2&-9&24
 \end{pmatrix}.
\]
Here $\det D=65$. To distinguish
summands write
\[
 q(Y)=65\,v(Y)^{\mathrm{t}} D^{-1}v(Y)\pmod {65},
\]
where $v$ lists multiplicities in the order given.
This residue depends only on the isomorphism class in the
stable category and is preserved by the equivalence, by the
calculation at the end of Section~\ref{ap:lifting:morph}.

The decompositions on both sides are obtained by the
method described below. First decompose $F(\Omega^{-4}X,L)$.
\[
\begin{array}{c|c|c|c}
Y&v(Y)&q(Y)&\dim\underline{\Hom}(\Omega Y,L)\\\midrule
 W&(0,1,2,1)&44&1\\
 V&(3,1,5,0)&20&0\\
 V'&(3,1,5,0)&20&1
\end{array}
\]
Each summand has stable endomorphism ring $k$. The unreduced
values of the three numerators are $44,150,150$. Although the last
two have the same vector, the last column distinguishes them.
Consequently each summand corresponds to its counterpart. Write
$R=\Omega V$, of vector $(1,0,1,0)$. Next decompose
$F(\Omega^{-2}L,R)$.
\[
\begin{array}{c|c|c}
 &v&q\\\midrule
 S&(1,0,2,0)&44\\
   &(2,0,3,0)&19\\
   &(1,3,5,1)&26
\end{array}
\]
The three numerators are $44,84,156$, respectively. Again each
summand has stable endomorphism ring $k$.
The residue $44$ distinguishes $S$. On both sides set
\[
 \begin{aligned}
 C_0&=C(R,S),& A_0&=F(R,C_0),& B_0&=F(L,C_0),\\
 U&=F(W,C_0),& U'&=C(B_0,U),& D_0&=C(C_0,U').
 \end{aligned}
\]
The modules $C_0,A_0,B_0$ are simple at $c,a,b$, respectively.
The radical layers of $U$ are $d/c/b$ and those of $U'$ are
$d/c$. Finally $D_0$ is simple at $d$.
This proves the four correspondences in the proposition.
\end{proof}

For the group blocks the lifting theorem in
Appendix~\ref{app:lifting} gives a lift of the shift preserving
the previous $41$ pairs. The argument with heads and socles
in Section~\ref{ap:lifting:back} gives the last $4$ pairs over the full
algebras. With all $45$ pairs accounted for, the original stable
equivalence lifts to a standard derived equivalence.

By Lyons~\cite[Theorem~1.1 and Table~1, entry $F_1$]{Lyons} the Monster has trivial
outer automorphism group. As its centre is trivial, it follows that
\eqref{eq:brauercompat} holds by the direct product argument in
Section~\ref{minp:sec} immediately before
\emph{Multiplication in the order and images under restriction}.

\par
\paragraph{Verification of the two decompositions.}
All vector space computations are over $\mathbb{F}_{11}$.
The ranks are unchanged on scalar extension.

The actions on $X,L$ respect the relations since every
product of two arrows acts by zero and
$I_t\subseteq\mathfrak{r}^2$. For modules $A,B$ use column
vectors. To find the matrices $f_i$ of a homomorphism solve
$f_iA(u)=B(u)f_j$ for each $u\colon P_i\to P_j$ in
the chosen basis. Quotient by the restrictions of maps
from the injective hull of $A$, since
a map from $A$ to a projective extends over that hull.
For each of the eight morphisms used to form cones the
spaces of homomorphisms and of stable homomorphisms both
have dimension $1$. The dimensions of the domains and
codomains are
\[
\begin{array}{c|rr}
 &\text{domain}&\text{codomain}\\\midrule
 \Omega^{-4}X\to L&24&2\\
 \Omega^{-2}L\to R&20&2\\
 R\to S&2&3\\
 R\to C_0&2&1\\
 L\to C_0&2&1\\
 W\to C_0&4&1\\
 B_0\to U&1&3\\
 C_0\to U'&1&2
\end{array}
\]
The five maps used for $F$ are surjective, and the three used
for $C$ are injective, by the ranks of their component matrices.
Thus one may also take the kernels of the former and the cokernels
of the latter, up to projective summands.

To compute $C(A,B)$ use the cokernel of the map from $A$
into $I(A)\oplus B$ combining the inclusion into an injective envelope with the
chosen morphism. For each vector in a basis of the head at $i$,
lift it to the module and check whether the resulting map from $P_i$
is injective on the socle. An injection splits. Conversely,
a projection onto a summand $P_i$ must be nonzero on some such
vector modulo the radical. The resulting composite on $P_i$ is
invertible by Nakayama's lemma. Thus remove all projective
summands. Use the kernel of a projective cover to compute
$F(A,B)$. The two modules to decompose have respective
vectors $(6,3,12,1)$ and $(4,3,10,1)$. Their endomorphism
rings in the stable category have dimensions $6$ and $9$.

To split a module $Y$, solve the endomorphism equations over
$\mathbb{F}_{11}$. For an endomorphism $u$ take $T=u^{32}$. Since
$\dim Y\le22$, the kernels of $T$ and $T^2$ agree, giving
$Y=\ker T\oplus\operatorname{im} T$. Take $0<\operatorname{rank}T
<\dim Y$ and repeat on the summands. The following are possible
choices of the dimensions at the successive splittings, in each
case splitting the larger summand next.
\[
\begin{array}{c|cc}
 & F(\Omega^{-4}X,L)&F(\Omega^{-2}L,R)\\\midrule
 s&22=18+4,\quad18=9+9&18=3+15,\quad15=10+5\\
 g&22=13+9,\quad13=4+9&18=5+13,\quad13=10+3
\end{array}
\]
It suffices to take linear combinations over $\mathbb{F}_{11}$
of representatives of a basis of the endomorphism ring
in the stable category, obtained by reduction modulo maps
factoring through projective modules. Since $Y$ has no projective summand,
the class of a projection onto a nonzero proper summand
in this ring is neither zero nor a unit.
Every representative of this class has a power of intermediate
rank. Indeed, an invertible representative would give a unit,
and a nilpotent representative would give a nilpotent idempotent,
necessarily zero. The stable endomorphism rings of the
six summands obtained at the end have dimension $1$, also
after scalar extension.

\paragraph{Verification by a symmetrising form.}
It is also possible to compute the maps factoring through projective
modules directly for both algebras. Use column vectors
at each vertex and
write $M(a)\colon M_j\to M_i$ for the action of $a\colon i\to j$.
Let $a^*\colon j\to i$ be the element of the dual basis
corresponding to $a$ under the symmetrising form. For each fixed
$j$ take the image of
\[
 \operatorname{Hom}_k(M_j,N_j)\longrightarrow
 \bigoplus_i\operatorname{Hom}_k(M_i,N_i),\qquad
 f\longmapsto\left(\sum_{a:i\to j}N(a)fM(a^*)\right)_i .
\]
The sum of these images is precisely the space of maps through
projectives. Indeed, a map $f$ of rank $1$ is the product of a
functional on $M_j$ and a vector of $N_j$.  These specify
arbitrary maps $M\to P_j$ and $P_j\to N$ by symmetry and
evaluation, and the formula is their composite.
Maps of rank $1$ span the domain.

For $t=s,g$ invert the matrices of the pairings given by $\lambda_t$
between the maps from $P_i$ to $P_j$ and those from $P_j$ to $P_i$
in the chosen bases of paths. To represent $F(U,V)$ one
can use the kernel of $U\oplus P_V\to V$ formed from the
chosen map and a projective cover of $V$. This kernel is
isomorphic to $\Omega C(U,V)$ in the stable category.
For $C(U,V)$ use the cokernel obtained with an injective
hull. Both symmetrising forms give dimension $1$ for
each of the eight spaces of stable homomorphisms and
dimensions $0,1$ for the spaces of stable homomorphisms
from $\Omega V,\Omega V'$ to $L$, respectively.

\par\endgroup

\clearpage\section{\texorpdfstring{The last six simple modules at $p=11$}{The last six simple modules at p=11}}\label{app:mcheck}
\begingroup
\setcounter{equation}{0}
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thesubsection}{\arabic{subsection}}
\setlength{\emergencystretch}{4em}
\theoremstyle{plain}
\let\Hom\relax\newcommand\Hom{\operatorname{Hom}}
\let\st\relax\newcommand\st{\underline{\Hom}}
\let\rad\relax\newcommand\rad{\operatorname{rad}}
\let\soc\relax\newcommand\soc{\operatorname{soc}}
\let\ma\relax\newcommand\ma[1]{\mathtt{#1}}
\let\co\relax\newcommand\co{\mathcal{C}}
\paragraph{The remaining modules.}
Use the $39$ pairs of Appendices~\ref{app:mfirst}
and~\ref{app:mmiddle}, with the successive stable equivalences
of Morita type induced from the original one by the operations
of Appendix~\ref{app:lifting}. Determine pairs $40$ and $41$
by evaluation on the two new families of projectives. At
each restriction use the same bimodule without projective
bimodule summands for all the modules being compared. Then
determine the two algebras and the modules used in
Appendix~\ref{app:mlast}.

Work with split basic algebras over an algebraically
closed field $k$ of characteristic $11$. They are symmetric
and have no simple projective modules. The ranks below are
calculated over $\mathbb{F}_{11}$ and persist under scalar
extension.

\paragraph{Projective summands under restriction.}
Let $A$ be such an algebra. Fix a complete set of orthogonal
primitive idempotents and write $P_i=iA$ for each of them.
Choose $z_i$ spanning $\soc P_i\subseteq iAi$. For any right
module $Y$ the multiplicity $m_i(Y)$ of $P_i$ as
a direct summand is given by
\[
   m_i(Y)=\operatorname{rank}(z_i:Yi\longrightarrow Yi).
\]
This is the calculation with the socle in
Section~\ref{minp:sec} under \emph{Multiplication in the order
and images under restriction}. In particular, if $e$ is a sum
of the chosen primitive idempotents and $i\le e$, the same
$z_i$ spans the socle of $iAe$ and $(Ye)i=Yi$. Thus a
module without projective summands still has none on
restriction to $eAe$. A projective at a deleted vertex,
however, can restrict to a nonprojective module.

Let $M$ and its $k$-dual $M^\vee$ induce mutually inverse
stable equivalences of Morita type between $A$ and $B$. By symmetry
the functors $\Phi=-\otimes_A M$ and $\Psi=-\otimes_B M^\vee$ are
adjoint in both orders. Remove the summands of $M$ which are
projective as bimodules and their duals from $M^\vee$, as in
Section~\ref{ap:lifting:stable}. This leaves the induced
functors on the stable categories unchanged, and the image
of each simple module in either direction has no projective
summand. Thus simple modules corresponding in the stable
categories now go to one another up to isomorphism of modules.
Write $S_i=iA/i\rad A$.

Let $e,f$ be the nonzero sums of the remaining primitive
idempotents after deleting corresponding pairs of simples. The
quotients by the radicals are split, hence separable, and the
simples killed by $e$ and $f$ correspond in both directions.
By Hu and Xi~\cite[Lemma~3.4, pp.~75--76]{ar14127301}, applied to the opposite
algebras, there is an induced stable
equivalence of Morita type on the corners. Use $eMf$ as in
Proposition~\ref{ap:lifting:prop:cuts} of Appendix~\ref{app:lifting}.
By (1) of that appendix the natural isomorphism is
\[
 (Ye)\otimes_{eAe}eMf\ \simeq\ Y\otimes_A Mf=(\Phi Y)f,
\]
where the map sends $ye\otimes emf$ to $ye\otimes emf$
in the tensor product over $A$,
so it commutes with every module homomorphism $Y\to Y'$.
For a fixed bimodule and two successive deletions with
no intervening change of projectives, the two multiplication
maps for nested idempotents agree with the single map for
the smaller idempotents. This is an isomorphism of functors
on modules. Removing projective bimodule summands in between
preserves the induced functor on the stable categories by
Proposition~\ref{ap:lifting:prop:cuts}. A map factoring
through a module in $\operatorname{add}(eA)$ still factors
through a projective after restriction. A map factoring through
an omitted projective need not have this property.

By the argument following Proposition~\ref{ap:lifting:prop:cuts},
if $Y$ has no projective summand, every projective summand of
$\Phi Y$ is at a remaining vertex and restricts to a projective.
For a pair $S_i,S_j$ just deleted, the same argument shows that
the restrictions $P_i e,P_j f$ of their projective covers
correspond in the stable categories. Denote such a
restricted cover, or its image after subsequent equivalences
and restrictions, by $D_i$ or $D_j$, respectively.

\par
\paragraph{Representatives before restriction.}
For a tilting complex $T$ the derived equivalence $\mathbf{R}\Hom(T,-)$
induces an equivalence of singularity categories.
In a triangle with one term perfect, the other two terms
become isomorphic up to shift. Take the cone or the
fibre so as to preserve the isomorphism class in the stable
category. Before each deletion remove the projective
summands of the resulting module in degree $0$.
For the modules obtained from $22,48$ the projectives
used before each deletion are as follows. At step $39$ the
relative shift $[-2]$ of the projectives for the normaliser
gives two successive cosyzygies. The injective hulls are
$P_{33}$ and $P_{17}\oplus P_{33}\oplus P_{57}$.
At step $40$ for the Monster kill $\mathrm{H}^1$ using $P_9$
and split off $P_{29}$. For the normaliser kill
$\mathrm{H}^1$ using $P_{\ma{B0}}$, then $\mathrm{H}^{-1}$ using $P_{33}$,
and split off
$P_{17}^{\,2}\oplus P_{33}\oplus P_{57}$. Use cones from
projective covers in positive degrees and fibres of maps to
injective envelopes in negative degrees, as in
Section~\ref{ap:lifting:rules}. Before these corrections
at step $40$ the dimension vectors of the cohomology
modules are as follows, with the six coordinates in the
orders given below.
\[
 \begin{array}{c|ccc}
    &-1&0&1\\\midrule
 22&0&(3,2,4,5,8,5)&(1,0,0,0,1,0)\\
 48&(0,1,0,0,1,1)&(14,9,4,9,21,5)&(0,1,0,0,2,1)
 \end{array}
\]
To calculate the corrected modules work over the preceding
corner. For a map from a shifted projective use a cycle from
the corresponding shifted complex into the module. For a map
to a shifted projective use the dual calculation on the complex
already obtained by the first correction. In either case one
can solve the equations for a chain map by requiring that the
differential of the cone or fibre have square zero, keeping
the two diagonal parts fixed. Choose a solution killing the
indicated cohomology on evaluation. On the remaining
cohomology in degree $0$ compute
the action by precomposition with the same cycles as for the
products. Thus the criteria for splitting below apply to these modules.

For each of the resulting modules determine whether there are further projective
summands. At $i$ solve for the common annihilator in $iAi$ of the
radical of $A$ acting on the right and take a generator $z_i$.
The corresponding linear combination of the action matrices has rank
$0$ at every vertex for the following modules. Here
$H,K,L_0$ are defined in the calculation of the two
cones below.
\[
\begin{array}{l|c|l}
\text{before deletion}&\text{module}&\text{multiplicities}\\\midrule
\ma{B2}&48&(14,12,5,9,32,2,10)\\
29&22&(3,2,3,4,7,3)\\
17&48&(5,6,2,4,14,3)\\
J_{119}&22&(3,2,5,1,7)\\
\ma{B0}&48&(7,1,3,9,2)\\
J_{119}&H,K,L_0&(0,0,0,0,1),\ (1,3,5,2,4),\ (0,1,1,0,1)
\end{array}
\]
In the first row the vertices are ordered as
$17,33,35,57,\ma{B0},\ma{B2},\ma{C4}$. In the next two
rows use $9,26,30,32,J_{119},29$ and
$17,33,35,57,\ma{B0},\ma{C4}$, respectively. In the last
three rows omit $29$ for the Monster and $17$ for the
normaliser. The module before deletion of $\ma{B0}$ is
calculated after shifting the projectives for the
normaliser by $[2]$. At the earlier deletion of $x$ for
the Monster restrict the module obtained by
restricting the projective cover at $22$.
The restriction of this cover has no projective summand by
Lemma~\ref{ap:lifting:lem:proj}.

\paragraph{Steps $40$ and $41$.}
Write $b_h(i,j)$ for the map $P_i\to P_j$ of index $h$, counting
from $0$ in the current basis, and write $J=J_{119}$. At step $40$
for the Monster replace $P_9,P_J$ by the complexes
\[
 [P_J\xrightarrow{b_0(J,29)}P_{29}],\qquad
 [P_J\xrightarrow{b_0(J,9)}P_9]
\]
in degrees $-1,0$. They generate together with the unchanged
projectives, since the first recovers $P_J$ and the second
then recovers $P_9$.

For the normaliser use the complexes obtained by
simultaneous right mutation at $35,\ma{B0},\ma{C4}$, left
mutation at $33$ and simultaneous left mutation at
$\ma{B0},\ma{C4}$. The calculation gives them after cancellation and
checks generation and vanishing directly. Write $B=\ma{B0}$,
$C=\ma{C4}$ and let $P_{i,h}$ denote $P_i$ with the grading
shifted so that the generator has degree $h$.
Let $U_r=P_{17,r+77}^{\,2}\oplus P_{57,r+57}$ and set
\[
\begin{gathered}
  q_i=b_i(33,17),\quad p_0=b_0(33,57),\quad
  a_i=b_i(17,B),\quad t=b_0(57,B),\\
  v_{\pm}=(-q_2,8q_1,\pm p_0)^{\mathrm{t}},\qquad
  w=(a_0,a_1,t),\qquad w'=(a_1-a_2,0,0).
\end{gathered}
\]
In degrees $-1,0,1$ take the following terms and differentials.
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c|ccc|cc}
 &-1&0&1&d^{-1}&d^0\\\midrule
 33&P_{33,0}&U_7\oplus P_{17,84}&P_{B,7}
       &(v_+^{\mathrm{t}},0)^{\mathrm{t}}&(w,a_2)\\
 B&P_{33,-7}^{\,2}&U_0^{\,2}&P_{B,0}
       &\operatorname{diag}(v_+,v_-)&(w,w')\\
 C&P_{33,-21}&P_{C,0}\oplus U_{-14}&P_{B,-14}
       &(0,v_+^{\mathrm{t}})^{\mathrm{t}}&(b_0(C,B),w)
\end{array}
\]
At $35$ take $P_{57,42}\xrightarrow{b_0(57,35)}P_{35,0}$
in degrees $0,1$, leaving $17,57$ unchanged. Products in the
preceding corner give $wv_+=w'v_-=0$. For generation
forget the grading. From the complex at $33$ to that at $B$ take
minus the inclusion in the first copy in degree $-1$, minus the
identity in degree $1$ and minus the inclusion of $U_7$ in the
first copy in degree $0$. Map the extra $P_{17}$ to the first
$P_{17}$ of the second copy minus the second $P_{17}$ of the
first copy. This is a chain map since $(a_1-a_2)-a_1=-a_2$.
In its cone cancellation leaves one $P_{33}$ and terms at
$17,57$. This recovers $P_{33}$ and then $P_B,P_C,P_{35}$.

The description by mutations can also be checked directly. Omit
shifts of the grading in writing the maps, translating each
component of an approximation to degree $0$. The first right approximations
at $35,B,C$ have the following maps.
\[
 b_0(57,35),\qquad
 (a_0,a_1,a_2,t)\colon P_{17}^3\oplus P_{57}\longrightarrow P_B,
 \qquad b_0(17,C).
\]
Write $B_1,C_1$ for the last two fibres. The left approximation
at $33$ maps to $B_1$ by the column
$(-q_2,8q_1,0,p_0)^{\mathrm{t}}$ in degree $0$. Its cone is the row at
$33$ above, denoted by $T_{33}$. Order the four summands of
degree $0$ in that row as in $B_1$, with $P_{57}$ last.
For the final left approximations use the following components.
\begin{itemize}
\item From $B_1$ project to the second $P_{17}$ and to $P_{57}$.
Take also two maps to $T_{33}$. One is the inclusion into
the last two terms. The other sends the first $P_{17}$ to
the third minus the second, vanishes on the other summands
in degree $0$, and has component $b_1(B,B)$ in degree $1$.
\item From $C_1$ map to $T_{33}$ by the inclusion into the
third $P_{17}$ in degree $0$ and by $b_0(C,B)$ in degree $1$.
\end{itemize}
To check minimality sum the dimensions of the spaces of maps
from the unchanged summands in a right approximation, or to
them in a left approximation, modulo homotopy. In the order
$35,B,C,33,B_1,C_1$ the sums are $6,38,13,20,24,6$.
The subspaces of composites with radical maps between the
unchanged summands have dimensions $5,34,12,19,20,5$,
respectively. For these ranks multiply basis cycles and
reduce modulo boundaries, taking on each unchanged summand
the endomorphisms with zero scalar part on the head of an
indecomposable projective occurring just once in a given
term of the complex.
Adjoining the indicated components gives the
full dimensions in each case. Thus their classes form bases
modulo the radical. For the cone at $B_1$ first cancel the
projection onto the second $P_{17}$, then the component from
the first $P_{17}$ to the third in the map to $T_{33}$ which
is not the inclusion. Cancel the components of the inclusion
in the order $P_{57},P_B$, third $P_{17}$. Order the two
remaining copies of $P_{33}$ with the one from the second
map to $T_{33}$ first. This gives $v_+$ followed by $v_-$.
At $C_1$ cancel the inclusion of $P_{17}$. This gives
the three rows and the complex at $35$ above.

For each direct sum $T$ form the complex of homomorphisms
from $T$ to itself, with differential
$u\mapsto d_T\circ u-(-1)^r u\circ d_T$ in degree $r$.
For the Monster the dimensions in degrees $-1,0,1$ are
$18,176,18$ and both differentials have rank $18$. For
the normaliser the dimensions in degrees $-2$ to $2$ are
$152,1047,1945,1047,152$ and the ranks are
$152,895,895,152$. Thus the cohomology vanishes outside degree $0$.

For these two changes of projectives take the following
bases. In each cohomological degree order the coordinates
first by the summand in the target, then by the summand in
the source and finally by the index of the map in the
preceding basis.
For the two complexes replacing $9,J$ list the summands as
$(29,J)$ and $(J,9)$, respectively. For the normaliser, list
the terms in the three rows above as
\[
\begin{array}{c|l}
 33&33,B,17,17,17,57\\
 B&33,B,17,17,57,33,17,17,57\\
 C&C,33,B,17,17,57
\end{array}
\]
with repeated summands in order and the extra $17$ in the
first row placed before $57$. At $35$ list $35,57$.
At step $41$ use $(32,26,30)$ and $(32,26,J)$ for the
Monster and $(33,B,C)$ for the normaliser. The two projectives
in cohomological degree $0$ at $33$ have generators of
degrees $7,21$. Work separately in each degree of the
grading, taking $0$ first and then the other degrees in
increasing order. Eliminate the boundaries in
cohomological degree $0$ starting with the last coordinate.
More precisely, in the matrix of the preceding differential
take each row independent of those already taken, starting
from the bottom. Set the corresponding coordinates to zero.
In the matrix of the next differential, restricted to the
remaining coordinates, take each column independent of
those already taken, starting from the left. For each
column not taken, in order, set its coordinate to $1$ and
those of the other columns not taken to $0$. Solve for
the coordinates of the chosen columns so as to obtain a
cycle. For endomorphisms start instead with
the identity and subtract from each cycle its scalar part
times the identity. The scalar part is the coefficient of
the identity at the first summand, averaged over its copies
of the same degrees. This average is defined since there
are fewer than $11$ copies. By minimality a null-homotopic
endomorphism induces zero on the heads of the terms. Thus a
nilpotent endomorphism in the homotopy category induces a
nilpotent matrix on these copies of the simple head, of
trace zero. For the Monster take the first independent
vectors after subtraction. For the normaliser omit the
first vector with nonzero scalar part before subtraction. Independence
and spanning can be checked by adjoining the vectors to
the boundaries. To multiply, compose and reduce modulo the
same boundaries. At steps $40,41$ for the Monster the counts are
$1147,1199$ nonzero products out of $3984,5001$, respectively,
before deletion. For the normaliser the counts are $943,501$ out
of $3062,1332$ after deletion.
For the complexes of homomorphisms into the restricted covers at
$x,\ma{B2}$ the dimensions in degrees $-1,0,1$ are
$(0,3,2)$ and $(6,11,4)$, with ranks $(0,2)$ and $(6,4)$,
respectively. On the unchanged summands $P_{29},P_{17}$
there is one line in degree $0$ in each case, accounting for all
the cohomology. The cumulative shifts of projectives are
$[6],[-1]$. This gives pair $40$.

After deletion of $29,17$, $D_{29}$ corresponds to $D_{17}$
and, since all $z_i$ act by zero before these deletions,
$D_{22}$ corresponds to $D_{48}$. In the two orders of the
last five positions given
above, the Cartan matrices are
\[
 C_s=\begin{pmatrix}
 4&1&1&2&7\\1&4&1&3&5\\1&1&5&3&4\\2&3&3&5&7\\7&5&4&7&17
 \end{pmatrix},\qquad
 C_g=\begin{pmatrix}
 5&1&2&9&3\\1&4&2&4&0\\2&2&4&7&1\\9&4&7&21&5\\3&0&1&5&4
 \end{pmatrix}.
\]
Both determinants are $111$. In the stable categories take
the cones of nonzero morphisms $D_{29}[1]\to D_{22}$ and
$D_{17}[1]\to D_{48}$. For the Monster the space of
homomorphisms has dimension $4$ and those factoring through
projective modules form a subspace of dimension $3$.
For the normaliser the same dimensions occur after applying
$\Omega$ to both arguments. Thus the space of stable
homomorphisms has dimension $1$ in each case.

For the decomposition of the first cone let
$W=\Omega^{-1}D_{29}$. The vectors of $D_{29},W,D_{22}$ are
$(3,1,2,3,7)$, $(3,3,2,4,7)$ and $(3,2,3,4,7)$, respectively.
Choose a $k$-basis of $\Hom(W,D_{22})$ consisting of
matrices over $\mathbb{F}_{11}$, starting with a basis
of the subspace of dimension $3$ of maps factoring through
projective modules. Add all $11^3$ linear combinations over
$\mathbb{F}_{11}$ of the first three vectors to the fourth.
Among the resulting maps there is one, $f$, whose components
have ranks $3,2,2,3,6$ and which has the properties below.
Write $L_0=\ker f$ and $H=\operatorname{coker} f$.
In the embedding $W\to P_{26}\oplus P_J$ into the injective hull, the
component $h$ into $P_{26}$ is injective on the simple socle
of $L_0$. Hence $(h,f)$ is injective. Its cokernel
$Y$ represents the cone of $f$, since $P_{26}$ is zero in the
stable category. Also $K=P_{26}/h(L_0)$ represents
$\Omega^{-1}L_0$. Here $H,K$ have vectors $(0,0,1,1,1)$
and $(1,3,1,2,4)$, respectively. The space
$\Hom(H\oplus K,Y)$ has dimension $4$. Among the linear
combinations over $\mathbb{F}_{11}$ of a basis chosen as
above there is a map whose components have ranks $1,3,2,3,5$,
the full dimensions. Thus $Y\simeq H\oplus K$.

Let $Z$ be the second cone, for the normaliser. First
calculate $\Omega Z$ using $D_{17}\to\Omega D_{48}$.
The two arguments have vectors $(4,2,4,9,2)$ and $(3,2,3,7,2)$.
Adjoin the embedding of $D_{17}$ into
$P_{33}\oplus P_{57}\oplus P_{\ma{B0}}$ and remove one copy of
$P_{\ma{B0}}$ from the cokernel. The remaining module has vector
$(6,3,5,14,4)$ and head $33+57$. The kernel of its projective
cover has vector $(1,0,1,2,0)$. The only nonzero radical actions are those of
$b_0(33,\ma{B0})$ and $b_1(57,\ma{B0})$. Together they have rank
$2$ on the space at $\ma{B0}$, whence $\Omega^2 Z\simeq H'\oplus K'$.
Thus the original cones are $H\oplus K$ and $(H'\oplus K')[2]$
in the stable categories. The radical layers, from the top, are
$32/30/J_{119}$ for $H$, $(32+J_{119})/26$ for $L_0$,
$\ma{B0}/33$ for $H'$ and $\ma{B0}/57$ for $K'$.
For each of these four modules the spaces at the vertices
where it is nonzero are one-dimensional. The arrows acting
nontrivially connect these vertices. Every endomorphism is
therefore scalar, and the multiplicities exclude a projective
summand. In the stable category $K$ is indecomposable as
well, since it is isomorphic to $\Omega^{-1}L_0$. Thus it is possible to
apply the Krull--Schmidt theorem in the stable categories
to the two decompositions.
Let $v$ denote the column of composition multiplicities.
The values of $v^{\mathrm{t}} C_s^{-1}v$ for $H,K$ are $65/111,266/111$,
and those of $v^{\mathrm{t}} C_g^{-1}v$ for $H',K'$ are $65/111,44/111$.
In particular the residues of the two summands modulo integers
are distinct. By the adjunction calculation at the end of
Section~\ref{ap:lifting:morph}, the equivalence preserves
these residues. A shift by $1$ acts by $-1$ on the stable
Grothendieck group, so it also preserves them. Hence $H$
corresponds to $H'[2]$ and $K$ to $K'[2]$.

At step $41$ take for the Monster
\[
\begin{aligned}
 T_{32}&=[P_{26}\oplus P_{30}
        \xrightarrow{(b_0(26,32),b_1(30,32))}P_{32}],\\
 T_{30}&=[P_{26}\oplus P_J
        \xrightarrow{(b_0(26,32),u)}P_{32}],\qquad
 u=3b_1+3b_4+3b_5-b_6
\end{aligned}
\]
in degrees $0,1$, where the maps in $u$ go from $P_J$ to $P_{32}$.
The other projectives are unchanged. Recover $P_{32}$ from
$T_{30}$ and then $P_{30}$ from $T_{32}$. For the normaliser
replace only $P_{33}$ by
\[
 T_{33}=[P_{33}\xrightarrow{(b_0(33,\ma{B0}),b_0(33,\ma{C4}))^{\mathrm{t}}}
 P_{\ma{B0}}\oplus P_{\ma{C4}}]
\]
in degrees $-1,0$. These complexes again generate. In the complexes
of endomorphisms of the two direct sums the dimensions in degrees
$-1,0,1$ are $(56,251,56)$ and $(27,205,27)$, with both
differentials of rank $56$ and $27$, respectively. Thus the
cohomology vanishes in nonzero degrees. For the Monster the
dimensions in degrees $-1,0$ and the rank of the differential
in the complexes of homomorphisms into $H,K,L_0$ are
\[
\begin{array}{c|ccc}
 &H&K&L_0\\\midrule
 T_{30}&(1,1,1)&(2,7,2)&(1,2,1)\\
 T_{32}&(1,1,1)&(2,4,2)&(1,1,1)
\end{array}
\]
by concatenating the matrices of the two components. For the
normaliser, $b_0(33,\ma{B0})$ acts invertibly between the two
nonzero spaces of $H'$, so the evaluation at $T_{33}$ is acyclic.
Shifting all the projectives for the normaliser by $[2]$
cancels the shifts of $H',K'$. Thus $H,H'$ give the simple
modules at $J,\ma{B0}$ respectively, pair $41$. The evaluation
of $K'$ has vector
$(1,0,1,1,0)$, too small at every vertex to contain a projective.
For $D_{48}$ the evaluation before the shift replaces the space
at $33$ by the kernel of a surjection of dimensions $14+3\to6$.
In the order $33,35,57,\ma{B0},\ma{C4}$ the projective
cover is $P_{33}\oplus P_{\ma{B0}}$. Its kernel has vector
$(22,5,9,24,8)$ and head $57+\ma{B0}+\ma{C4}$.
The shift of the projectives by $[2]$ acts by $\Omega^2$
on the evaluation of $D_{48}$ in the stable category. The kernel of the
next projective cover has vector $(7,1,3,9,2)$ as above.
The ranks of the $z_i$ and the multiplicities for $K'$ now
give both correspondences after restriction.

\par
\paragraph{The final shift and the choice of bases.}
Use the notation $M_s,M_g,K_s,K_g$ and the two pairs of
corresponding modules in the table under \emph{Two pairs of
modules} in Appendix~\ref{app:mlast}. For the normaliser the
final shift $[-1]$ of the projectives acts by $\Omega^{-1}$
on the images. The cumulative shifts are $[6],[0]$.
In the order $a,b,c,d$ of Appendix~\ref{app:mlast}
the successive cosyzygies, starting with the module itself,
have the following vectors.
\[
\begin{array}{c|cc}
 r&\Omega^{-r} M_s&\Omega^{-r} M_g\\\midrule
 0&(3,2,5,1)&(2,3,7,1)\\
 1&(6,4,13,1)&(3,2,5,1)\\
 2&(0,2,3,2)&(6,4,13,1)\\
 3&(0,0,0,2)&(0,2,3,2)\\
 4&-& (0,0,0,2)
\end{array}
\]
To compute the socles take the common kernels of the actions
of the radical at each vertex. For the Monster the successive
socles before the last module are $2a+b,c,d$. For the
normaliser they are $a+b,2a+b,c,d$. Subtracting the vector
of the module from the sum of the Cartan columns for its
injective hull gives the next vector. To calculate the action
on the quotient, embed the module into this hull
using linear forms dual to a basis of the socle, as in the
calculation with $Y_t$ in Appendix~\ref{app:mlast}.
The last two vectors in each column give the nonsplit extension
at $d$ in Appendix~\ref{app:mlast}. For the second pair the sequence
\[
 0\longrightarrow L_0\longrightarrow P_{26}
      \longrightarrow K\longrightarrow0
\]
remains exact on evaluation since the cohomology of each term
is concentrated in degree $0$. It remains exact also on
restriction to the four vertices, where $P_{26}$ is still an
indecomposable projective of length $13$. The kernel has factors
$c,b$ once each, so it is a proper submodule and lies in the
radical of $P_{26}$. Thus the surjection is a projective cover. This gives
$\Omega K_s$ as the evaluation of $L_0$ on the four
vertices. The argument under \emph{Two pairs of modules}
in Appendix~\ref{app:mlast} determines the actions of
$\mathrm{C},\mathrm{D}$ from this evaluation and the two
correspondences after the final shift.

To compare multiplication with Appendix~\ref{app:mlast}, compose
the chain maps, reduce modulo homotopy and omit the vertices
$J,\ma{B0}$. Write the values of a linear form on each diagonal
space in the order of the bases, starting with the identity,
and take zero on the other spaces. The following choices give
the two forms used there.
\[
\begin{array}{c|c|c}
 &s&g\\\midrule
 a&(0,6,6,3)&(0,0,0,7)\\
 b&(0,10,5,7)&(0,0,0,7)\\
 c&(0,1,0,0,0,2,6,10,0,9,0,6,3,0,0,0)&
     (0,\ldots,0,3)\\
 d&(0,1,0,0)&(0,0,0,1)
\end{array}
\]
For each algebra, successive multiplication by a basis of the
radical gives dimensions $60,46,25,12,6,3,0$ for its powers,
starting with the radical. The $14$ arrows
of Appendix~\ref{app:mlast} give a basis of the radical modulo
its square.
Together with the idempotents they generate, by nilpotence.
Multiplying paths by one arrow at a time, all products of
length $7$ vanish. Among the paths of lengths $0$ through $6$,
the two forms take nonzero values on $157$ and $137$ paths,
respectively, counting cyclic permutations separately.
These values give the two tables of cycles. The resulting maps from the path
algebra onto the opposite endomorphism algebras have kernels
contained in $I_s,I_g$, respectively. Each endomorphism algebra
has dimension $64$, the sum of the entries of $D$. Since the
path pairings have rank $64$, these inclusions are equalities.

\paragraph{A second calculation of stable homomorphisms.}
For each pair $(Y,Z)$ in this calculation choose a projective
cover $P_Z\to Z$. The image of $\Hom(Y,P_Z)\to\Hom(Y,Z)$
consists precisely of the maps factoring through projective
modules, since every map from a projective to $Z$ lifts
through the cover.
Since $A$ is symmetric, $iA$ is the $k$-dual
of $Ai$ and $\dim_k\Hom(Y,iA)=\dim_k Yi$. Applying $\Hom(Y,-)$
to the kernel sequence of the cover gives
\[
 \dim\st(Y,Z)=\dim\Hom(Y,Z)-\sum_i [\operatorname{hd} Z:S_i]\dim Yi
                +\dim\Hom(Y,\Omega Z).
\]
For a second calculation of $\Hom(Y,Z)$ it suffices to impose the
homomorphism equations just for the $14$ arrows. Using projective
covers in the formula gives the same dimensions of spaces of
stable homomorphisms as the calculation with injective hulls.
For the two modules to be
decomposed in Appendix~\ref{app:mlast}, the three terms on the
right for endomorphisms have dimensions $(14,37,29)$ and
$(12,37,34)$, giving $6$ and $9$.
For each of the eight maps whose cones occur in this construction, the spaces of
homomorphisms and of stable homomorphisms are one-dimensional
and the map is nonzero.
For the two summands $V,V'$ of residue $20$ the triples for
$(\Omega V,L)$ and $(\Omega V',L)$ are $(0,1,1)$ and $(2,17,16)$,
giving $0$ and $1$. This distinguishes the two summands in the
first decomposition with equal residues. Each of the six stable
endomorphism rings has
dimension $1$. Thus the four simple modules $(9,26,30,32)$ correspond
to $(\ma{C4},57,33,35)$ in this order. By the lifting theorem of
Appendix~\ref{app:lifting} the final shift lifts while preserving
the previously selected simple modules in degree $0$. By
Lemma~\ref{ap:lifting:lem:roof} and
Proposition~\ref{ap:lifting:prop:cuts} there, the resulting
stable equivalence on the full algebras induces the one just
used on the corners. By the argument under \emph{Recognition}
in Section~\ref{ap:lifting:back}, the four pairs on the
corners therefore correspond simultaneously over the full
algebras. After removal of projective bimodule summands,
the bimodule for this stable equivalence of Morita type
between the transformed algebras sends every simple module
to a simple module. Neither algebra has a nonzero semisimple
direct summand. Thus by Hu and Xi~\cite[Proposition~3.3,
$(2)\Rightarrow(1)$, p.~74]{ar14127301}, applied to the
opposite algebras, this bimodule gives a Morita equivalence.
Undoing the changes of projectives gives the derived
equivalence for the original blocks.
\par\endgroup

\makeatletter
\let\toclevel@section\toclevel@part
\addtocontents{toc}{\protect\let\protect\l@section\protect\l@part}
\makeatother

\end{document}